\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,mathrsfs,microtype}
\DeclareMicrotypeSet[expansion]{romantext}{encoding=T1,family=lmr}
\UseMicrotypeSet[expansion]{romantext}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate
\fi
\hypersetup{bookmarksnumbered,bookmarksdepth=3,
 pdftitle={Stability of BKL oscillations in vacuum without symmetry}}
\newtheorem{principal}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\dd}{\mathrm d}
\newcommand{\g}{\mathbf g}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ep}{\varepsilon}
\newcommand{\op}{\mathrm{op}}
\newcommand{\one}{\mathbf 1}
\newcommand{\lie}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cL}{\mathcal L}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cW}{\mathcal W}
\newcommand{\cY}{\mathcal Y}
\newcommand{\MM}{\mathfrak M}
\newcommand{\cx}{\mathfrak t}
\newcommand{\RR}{\mathbb R}
\newcommand{\NN}{\mathbb N}
\newcommand{\TT}{\mathbb T}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\xx}{\mathbf x}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cM}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cX}{\mathcal X}

\newcommand{\state}{\mathsf z}
\newcommand{\av}{\mathrm{av}}
\newcommand{\SI}{\mathfrak S}
\newcommand{\II}{\mathcal I}
\newcommand{\hg}{h_{\mathrm G}}
\newcommand{\gauss}{\mu_{\mathrm G}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Scal}{Scal}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\cof}{cof}
\DeclareMathOperator{\Lip}{Lip}
\newcommand{\articlelink}[2]{#2}
\newcommand{\cO}{\mathcal O}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\subexp}{\mathsf B}
\newcommand{\tinyerr}{\mathsf E}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\sgn}{sgn}

\allowdisplaybreaks[2]
\newcommand{\contentsheading}[1]{\par\addvspace{4pt}\noindent
  \textit{#1}\par\nobreak\vspace{1.5pt}}
\newcommand{\contentspart}[1]{\addtocontents{toc}{\protect\contentsheading{#1}}}
\newcommand{\readingpart}[1]{%
  \bookmark[level=0,dest=section.\number\numexpr\value{section}+1\relax]{#1}}
\newcommand{\manuscriptcontents}{\clearpage
  \pdfbookmark[2]{Contents}{contents}%
  {\setlength{\baselineskip}{13.55pt}\tableofcontents}\clearpage}
\title[Stability of BKL oscillations in vacuum]{Stability of BKL oscillations\\ in vacuum without symmetry}
\date{}
\begin{document}
\begin{abstract}
On every closed connected oriented three-manifold we
construct a nonempty open set of vacuum Cauchy data in
$H^q\times H^{q-1}$ for each sufficiently large finite
integer $q$. No point of the initial surface admits a
nonzero local spacetime Killing field. For every datum
there are timelike and null geodesics on which the Weyl
speciality index makes infinitely many transverse crossings
of both $(-\infty,0)$ and $(1,\infty)$ in finite affine
time. The Kretschmann scalar takes arbitrarily large
values of both signs. These geodesics occur at every
initial speed from rest to light. Waves propagating
across a reversal of the shear change the direction
of fastest contraction and produce a new reversal
at a smaller scale.

For data on the three-torus we can arrange that each
maximal globally hyperbolic development has a Cantor
family of singular endpoints distinguished by their
chronological pasts. Along every causal geodesic
to any one of them the speciality index has the whole
Riemann sphere as its cluster set and every transverse
Jacobi volume tends to zero. The positive and negative
parts of the Kretschmann scalar have a common upper growth
exponent in inverse remaining affine time. At each endpoint
the possible exponents are exactly $22/9$, $30/11$ and $4$
for massive particles and for light.

We can prescribe successive wave amplitudes and recover
them from the length of one Jacobi field. We also realize
the oscillations inside a black hole with a Schwarzschild
exterior.

For any $\epsilon>0$ we obtain infinite tails of ordinary
Bianchi II transitions on a set of limiting positions
of relative volume greater than $1-\epsilon$. This holds
for generic data in a second Sobolev open set and for
every datum in a Besov ball of finite order. In Gevrey
balls we can match entire sequences of era lengths by
moving the launch points.
\end{abstract}
\maketitle
\raggedbottom
\setcounter{secnumdepth}{2}
\setcounter{tocdepth}{1}
\readingpart{The Cauchy problem and curvature observations}
\contentspart{The Cauchy problem and curvature observations}
\section{Introduction}\label{s:intro}

In a nonflat Kasner universe two directions contract and one
expands. A small spatial twist of the expanding direction
can reverse the expansion and transfer it to another direction.
Belinskii, Khalatnikov and Lifshitz \cite{BKL,BKL2} predict
that in vacuum this change will take place infinitely often.
The twist responsible for each new passage must be found
in the geometry left by the preceding one.

Consider the vacuum equations $\Ric(\g)=0$ in four
spacetime dimensions, with data on a regular spacelike
surface. A finite sequence of well separated curvature
pulses persists under small perturbations of the data.
The neighbourhood given by continuous dependence can
shrink to a point as the number of pulses increases.
There is a second difficulty. Even if pulses occur
arbitrarily late in one spacetime, each freely falling
observer may see only finitely many of them.

We construct a Sobolev open set in which every datum
gives infinitely many transitions along individual
timelike and null geodesics. The choice of geodesic
can depend on the datum. In fact one can choose a
singular endpoint first and obtain the oscillations
on \emph{every} geodesic arriving there. A change in
the direction of fastest contraction brings a new
spatial gradient into play at each return. We also
study the stronger requirement that all sufficiently
late transitions approach spatially homogeneous
Bianchi II solutions.

\subsection{What an observer measures}

The Weyl tensor provides a way to count transitions along a
curve without first choosing a spatial frame. Let $\cW$ be
its complex operator on self-dual two-forms and put
\[
 \II=\tr\cW^2,\qquad \cJ=\tr\cW^3,\qquad
 \SI=6\cJ^2/\II^3 .
\]
The speciality index $\SI$ is real and belongs to $[0,1]$ in
a nonflat Kasner solution. Its use in the BKL dynamics goes
back to Cherubini et al.~\cite{Cherubini}. Bini et al.~\cite{Bini}
traced its excursions into the complex plane during a transition.
We count a transverse crossing
of the negative real axis as a \emph{passage}. A transverse
crossing of the real axis above one ends an \emph{era}.
An era length counts the passages since the preceding
ending or the initial slice. Complex conjugation preserves
both counts. On an ordinary Bianchi II transition there
is one passage, followed by one ending precisely on
the branch which changes era (Lemma~\ref{l:read}).
The same tests apply to a spatially varying signal.
They measure the shape of the Weyl spectrum. To
measure the size and sign of the curvature we use
the Kretschmann scalar $K=R_{abcd}R^{abcd}=8\Re\II$.

\subsection{An open set of vacuum data}

Write $\mathcal C^q$ for the pairs $(\gamma,K_{\rm g})$ on
$\TT^3$ of class $H^q\times H^{q-1}$, with $\gamma$ Riemannian
and $K_{\rm g}$ symmetric, satisfying
\[
 \Scal_\gamma+(\tr_\gamma K_{\rm g})^2-|K_{\rm g}|_\gamma^2=0,
 \qquad
 \Div_\gamma K_{\rm g}=\dd\tr_\gamma K_{\rm g}.
\]
We use $K_{\rm g}=\tfrac12\lie_n\gamma$ with $n$ pointing towards
contraction. Give $\mathcal C^q$ the relative Sobolev topology.
One may throughout take instead the subset of mean curvature
$-1$ with its relative topology. All genericity statements
refer to the indicated neighbourhood in the chosen space.

\begin{principal}[Curvature transitions for every datum]\label{t:central-observers}
For every sufficiently large finite integer $q$ there
is a nonempty open set in $\mathcal C^q$ with the
following property. For \emph{each} datum in this set
the vacuum development contains a continuum of future
incomplete null geodesics and a continuum of future
incomplete unit timelike geodesics along which
\begin{enumerate}
\item the speciality index crosses the negative real
axis transversely infinitely many times,
\item the Kretschmann scalar satisfies
\[
          \liminf_{\lambda\uparrow\lambda_*} K=-\infty,
          \qquad
          \limsup_{\lambda\uparrow\lambda_*} K=+\infty
\]
at the finite affine endpoint $\lambda_*$.
\end{enumerate}
For each prescribed initial energy
$E=-\g(n,\dot\gamma)\ge1$ one still obtains a
continuum of the timelike geodesics. In particular
they can all be launched orthogonally to the
initial surface. For light and separately for
each $E$, the set of launch points has
non-$\sigma$-finite one dimensional Hausdorff
measure. No point of the initial surface admits
a nonzero spacetime Killing germ. The open set
contains smooth data of mean curvature $-1$.
\end{principal}

The proof of Theorem~\ref{t:central-observers} in
Section~\ref{s:central-observers} uses passages near
the flat end of the Kasner family. Their values of
$\SI$ tend to zero. Later in the same return the
curvature propagates across a region where the shear
changes sign. The index now crosses both cuts at a
positive distance from the Kasner interval. This part
of the signal can vary widely even among observers
leaving the same point at the same speed.

Write $\Delta=\lambda_*-\lambda$ for the remaining
affine time. Give the initial velocity relative to $n$
by a spatial vector $r v$ with $|v|_\gamma=1$,
$0\le r\le1$. Thus we use the initial tangent
$n+r v$, rescaling by $E=(1-r^2)^{-1/2}$ for
unit timelike normalization when $r<1$.

\begin{principal}[Launches, eras and the singular end]\label{t:central-physics}
Fix $0<r_*<1$. One can take the open set
$\mathcal U$ in Theorem~\ref{t:central-observers}
and a nonempty open set $V\subset\TT^3$ so that
for every datum in $\mathcal U$ the following hold.
\begin{enumerate}
\item At every $w\in V$ and every $r\in[r_*,1]$
there is a Cantor set of directions $v$ giving
the geodesics of Theorem~\ref{t:central-observers}.
For each datum there is also a set $S$ of launch
points that work simultaneously at all speeds
from rest to light. The set contains a continuum
of compact sets at pairwise positive distance,
each of positive length on an embedded $C^1$ arc.
For $0<r\le1$ the Cantor set conclusion holds
whenever $\dist_\gamma(w,S)<c r$, with a uniform
$c>0$.
\item One may instead prescribe the velocity vector
in a fixed orthonormal frame on the initial
surface, including zero velocity. The launch points
include a continuum of compact sets at pairwise positive distance, each
of positive length on an embedded $C^1$ arc.
\item Along these geodesics there are infinitely
many era endings and arbitrarily long strings of
passages between endings. For each positive integer
$m$ we can find arbitrarily late intervals with
$\II\ne0$, $\Re\SI\le-c_m$ and $m$ consecutive
passages, and arbitrarily late endings with
$\SI\ge1+c_m$, where $c_m>0$. At the indicated
crossings
\[
                     \Delta|\partial_\lambda\Im\SI|\ge c_m .
\]
\item One can take the cluster set of $\SI$ to
be the whole Riemann sphere on each of these
geodesics. The passage and ending values are
then dense on the respective cuts in every
remaining interval of affine time.
\item Every transverse Jacobi volume tends to zero,
with area on the screen for light. For fields
vanishing at a common sufficiently late point,
the length has infinite upper limit for all
initial derivatives outside a hyperplane
in the rest space or on the screen.
In every $C^1$ isometric embedding of the development into a
spacetime of the same dimension with continuous
Lorentzian metric, these geodesics leave every
compact set as $\Delta\downarrow0$.
\end{enumerate}
\end{principal}

The launch statements of Theorem~\ref{t:central-physics}
are proved in Theorems~\ref{t:launch-directions},
\ref{t:central-curves} and~\ref{t:central-volume}
and Corollary~\ref{t:central-speed-band}.
Theorems~\ref{t:central-passages} and~\ref{t:central-eras}
give the crossings. We obtain the full range in
Theorem~\ref{t:speciality-range} and the assertions
about separation and escape in
Theorems~\ref{t:central-collapse}, \ref{t:central-stretch}
and~\ref{t:continuous-end}.

\subsection{Observers arriving at the same singular endpoint}
\label{s:common-endpoint}

We can compare observers by asking which events
can send them a signal. In the maximal globally
hyperbolic development we say that a future
inextendible causal curve $\gamma$ arrives at $P$ if
its chronological past $I^-(\gamma)$ equals $P$.
With $d$ denoting Lorentzian distance, put
\[
              T_P(p)=\sup_{q\in P} d(p,q).
\]
For the endpoints below, $T_P(p)$ is the greatest
proper time available from $p\in P$ to the endpoint.

\begin{principal}[A common singular endpoint]\label{t:one-endpoint}
One can choose the open set of
Theorem~\ref{t:central-physics} so that for every
datum there is a Cantor family of distinct endpoints
$P$ with the following properties.
\begin{enumerate}
\item Every future inextendible causal curve in
$\overline P$ arrives at $P$. There is a sequence
of spacelike sections which each such curve crosses
from some index on. They give arbitrarily long
strings of consecutive passages and infinitely many
era endings. On each curve $K$ takes arbitrarily
large values of both signs.
\item Every causal geodesic arriving at $P$ has
finite future affine length. On each such geodesic
the cluster set of $\SI$ is the whole Riemann
sphere. The transverse crossing values are dense
in both cuts on every tail. Every transverse Jacobi
volume tends to zero, with arbitrary twist.
\item From every $p\in P$ a timelike geodesic to $P$
realizes $T_P(p)$. From every $p\in\partial P$
an achronal null geodesic goes to $P$. On any
smooth spacelike Cauchy surface, every continuous
field of future causal directions gives a geodesic
to $P$ from some point of the surface.
\end{enumerate}
\end{principal}

For the construction, Theorem~\ref{t:ideal-past}
identifies the curves arriving at one endpoint with
the curves traversing a given sequence of regions of
shear reversal. Theorems~\ref{t:causal-passages}
and~\ref{t:all-spectra} give the common sections
and the range on every geodesic. The volume
assertion is Theorem~\ref{t:ideal-strength}.
The last part follows from Theorems~\ref{t:ideal-past}
and~\ref{t:launch-field}. In particular one can
choose the initial surface and the field of velocities
after choosing the endpoint.

On a smooth spacelike Cauchy surface record the
launch point and velocity, using directions for light. For a
single $P$ the resulting set of launches is
homeomorphic to a closed three-ball with the
light rays on its boundary. Its coordinates are
the asymptotic momentum $b\in\RR^3$ and the mass
$\mu\ge0$, normalized by $|b|^2+\mu^2=1$
(Theorems~\ref{t:all-rays}, \ref{t:one-unique}
and~\ref{t:ray-size}). For the whole Cantor family
one can arrange that the union of \emph{all}
timelike launches has Hausdorff dimension four
and that of the light rays has dimension three
(Theorem~\ref{t:tree-size}). The launches with
$b=0$ form a set of dimension at most one
(Proposition~\ref{p:rest-size}).

The rate of curvature growth depends on how the
geodesic approaches $P$. Write $K_\pm=\max\{\pm K,0\}$.
We can choose the family so that for each $P$
there are a line $V_1$ and a plane $V_2$ through
the origin, $V_1\subset V_2$, such that
\[
  \limsup_{\Delta\downarrow0}
     \frac{\log(1+F)}{\log(1/\Delta)}
   =\begin{cases}
         22/9  & b\notin V_2,\\
         30/11 & b\in V_2\setminus V_1,\\
         4     & b\in V_1
     \end{cases}
     \qquad (F=|\II|,\ K_+,\ K_-).
\]
All three powers occur for both light and massive
particles (Theorems~\ref{t:ray-powers}
and~\ref{t:phase-growth}). Off the line each
geodesic eventually maximizes proper time to
the endpoint or generates its null boundary.
On the line every point has infinitely many
future conjugate points, even on the geodesic
of zero asymptotic momentum
(Theorems~\ref{t:second-max}, \ref{t:line-conjugate}
and~\ref{t:rest-conjugate}).

Fix the first return as in Theorem~\ref{t:synchronous}.
There is an open ball on the initial surface such
that for each $P$ exactly one causal geodesic goes
from each point of the ball to $P$. These geodesics
are timelike and for fixed $P$ form a $C^1$
congruence without focal points
(Theorem~\ref{t:observer-tube}). The intrinsic
diameter $D$ of a section at equal remaining
proper time $r$ tends to zero, with
$\log D/\log r$ accumulating on the whole
interval $[1/2,1]$ (Theorem~\ref{t:synchronous-shape}).
Thus an entire ball of observers can approach a
single endpoint while the rate of contraction
changes indefinitely.

\subsection{Reading the waves along one geodesic}
\label{s:measuring-returns}

Fix a launch point and a positive speed as in part 1
of Theorem~\ref{t:central-physics}. By choosing the
direction alone we can prescribe any sequence of
wave amplitudes $a_j$ in a fixed nondegenerate
interval $J\subset(0,1)$. Theorem~\ref{t:central-record}
defines the amplitude by a measurement of $\SI$
before a tidal peak. One can also recover $a_j$
up to $o(1)$ and a shift of the numbering from
the relative depths of successive tidal minima,
without a clock. For a finite alphabet this gives
every sufficiently late letter. One can independently
prescribe on which side of the real axis the
speciality index passes one near each minimum
(Theorem~\ref{t:valley-record}). The ordered
values of $|\II|$ and $|\cJ|$ give the amplitudes
as well (Theorem~\ref{t:intrinsic-record}).

The observers in this construction have curvature
exponent $22/9$. The largest values of
$\Delta^{22/9}|\II|$ on each return occur during
the change of axis. The strongest tides in units
of remaining time occur earlier, during propagation
across the shear reversal. Write $\mathcal T$ for the norm of
$J\mapsto R(J,\dot\gamma)\dot\gamma$ on the
rest space or the screen. Then
\[
   \lim_{\Delta\downarrow0}\Delta^{22/9}|\II|=0,\qquad
   0<\limsup_{\Delta\downarrow0}\Delta^2\mathcal T<\infty .
\]
At the corresponding critical powers $|\II|^{9/22}$
is integrable in affine time and $\sqrt{\mathcal T}$
is not. Theorems~\ref{t:affine-curvature},
\ref{t:affine-tides} and~\ref{t:central-force}
locate the two maxima and determine the logarithmic
corrections to these tests.

In $u=-\log\Delta$ mark the times when
$\Delta^2\mathcal T$ exceeds a small fixed
threshold. Choose $u_j$ in each successive
group of marks as in Section~\ref{s:central-record}.
Let $v_j$ maximize
$\Delta^{22/9}|\II|$ between $u_j$ and $u_{j+1}$.
Then
\[
           v_j\sim\tfrac32 u_j,\qquad
           \log u_{j+1}\sim\tfrac13 u_j .
\]
Theorem~\ref{t:central-clock} gives the corrections
at every order in iterated logarithms. The small
tidal force in units of remaining time at $v_j$
determines $u_{j+1}$ to relative error tending
to zero (Theorem~\ref{t:central-shape}).

Between these two peaks, at $u\sim7u_j/6$,
the observer comes close to a repeated principal
null direction of a Petrov type II limit.
On the geodesics with the full range in part 4
of Theorem~\ref{t:central-physics}
we can have
\[
       \liminf_{\Delta\downarrow0}
              \frac{\log\mathcal T}{\log(1/\Delta)}=\frac{13}7 .
\]
Theorems~\ref{t:least-tide} and~\ref{t:grazing}
resolve this minimum and its dependence on the
duration of the measurement.

The phase of $\II$ at $v_j$ can be used to
read the wave amplitude. On a choice of the
observers realizing any prescribed sequence
$a_j$ of Theorem~\ref{t:central-record}, write
\[
       \frac{\II(v_{j-1})}{|\II(v_{j-1})|}
                    =(\sech Y_j+i\tanh Y_j)^2 .
\]
In a fixed orientation the $Y_j$ are real and
bounded, and
\[
           a_j=\frac2\pi\log\cosh(Y_{j+1}-Y_j)+o(1).
\]
The same amplitude can be recovered from the
times of four events, using two successive
scalar maxima and a level crossing on each of
two declining tidal peaks. One can
also prescribe the bounded part of the spacing
of the $v_j$ in a whole interval
(Theorems~\ref{t:central-rapidity},
\ref{t:central-timing} and
Corollary~\ref{c:central-timing-choice}).

\subsection{Two spacetime limits}

The pair of phases has a geometric meaning.
In length units adapted to the wave, the
spacetime around the observer has limits in
$C^6$. Even for a massive observer the limiting
trajectory is a light ray. Each limiting metric
has exactly two independent local Killing fields. With the ray marked, even a
germ of the limiting metric up to scale
determines the limiting pair $(Y_j,Y_{j+1})$
up to simultaneous reversal. One geodesic can
have a two parameter family of such limits
(Theorems~\ref{t:wave-geometry} and~\ref{t:wave-pairs}).

The symmetries of this limit need not persist
in the spacetime being observed. We can choose
the open set so that at each sufficiently late
return all the observers going to a given endpoint
cross a region where four scalars formed from the
Weyl tensor and its first derivative give local
coordinates. The Weyl tensor and its first two
derivatives distinguish every pair of events
in the union of these regions along one chain
(Theorem~\ref{t:fourth-direction} and
Corollary~\ref{c:fourth-separation}).

Use now the remaining affine time at a tidal
peak as the unit of length. The observer stays
timelike or null according to the initial
velocity. On this smaller scale the limits
are vacuum plane waves. Each extends analytically
to a geodesically complete spacetime, even
though the original observer reaches a strong
curvature singularity. The limiting phase pairs
still distinguish the waves, now without marking
the observer or the origin of time
(Theorem~\ref{t:plane-waves}). For both massive
particles and light, these waves and Minkowski
space exhaust the local $C^2$ limits along the
geodesic in units of remaining affine time
(Theorem~\ref{t:observer-limits}).
The magnitude of the tide on any open interval
of the plane wave suffices to identify it
(Theorem~\ref{t:scalar-force}).

One can dispense with a direct measurement of
the Weyl tensor. Take a single Jacobi field vanishing
at a sufficiently late point with initial derivative
outside the hyperplane of Theorem~\ref{t:central-physics},
part 5.
Its length in affine time determines the
amplitudes and even the times $v_j$ and the pairs $(Y_j,Y_{j+1})$ up to
simultaneous reversal of each pair, with errors
tending to zero (Theorem~\ref{t:length-record}).
For light the direction of separation on an
oriented parallel screen resolves the signs
(Theorem~\ref{t:oriented-record}).
The key is that a weak tide makes the squared
length nearly quadratic in affine time. Where
this approximation fails we can read the motion
of the wave from the shape of the length curve.

\subsection{Bianchi II profiles and the role of spatial gradients}

Along these same histories we can arrange for
individual transitions to approach the Bianchi II
solution on intervals expanding in both directions
from the centre of the transition. They occur
near the flat end of the Kasner family. The
approximation in Theorem~\ref{t:central-pulses}
resolves the change in the normalized curvature
relative to its vanishing size.
With a different choice of the geodesics we
obtain such a profile at \emph{every} sufficiently
late return (Theorem~\ref{t:successive-pulses}).
Later on each return a pair of crossings on
opposite cuts approach one another. The magnitude
of the index at either crossing grows as the
inverse cube of their separation in $u$.
The length of one Jacobi field locates both
crossings with an error smaller in order than
their separation (Theorem~\ref{t:double-length}).

The full range of the speciality index comes
from a later part of the return. A component
of the Weyl tensor drops out of the quadratic
trace to leading order and survives in the
cubic trace.
In a translated logarithmic time $s$,
\[
          \SI=\left(1-\tfrac32 w^2+\tfrac12 w^3\right)^2+o(1),
                    \qquad w=e^{s+i\theta}.
\]
The choice of observer lets us vary the angle
$\theta$ on successive visits to this regime.
The sector $|\theta|<\pi/6$ already maps onto
the complex plane. Thus a single observer sees
every possible limiting triple of Weyl eigenvalues
up to a common complex factor and permutation.
This range can be attained in the limit while
the observer remains at points of Petrov type I
throughout the late tail. In fact the smallest
eigenvalue modulus and the least separation
of the three eigenvalues both tend to infinity
(Theorems~\ref{t:trace-growth} and~\ref{t:weyl-spectrum}).
Corollary~\ref{c:neighbouring-cuts} gives a
relation between three neighbouring real
crossings which distinguishes this part of
the signal from a succession of Bianchi II
transitions.

\subsection{Where the oscillations can occur}

The initial torus in Theorem~\ref{t:central-observers}
can be replaced by any closed connected oriented
three-manifold. In each of finitely many prescribed
disjoint coordinate balls we obtain the launches of
Theorem~\ref{t:central-physics}. The observers from
different balls are causally unrelated after launch
and their wave amplitudes can be prescribed
independently. The open set contains analytic data
of mean curvature $-1$ (Theorem~\ref{t:central-closed}).
For a dense $G_\delta$ of data, nine curvature
scalars distinguish all events to the future of
the initial surface. If the fundamental group
is infinite they do so throughout the maximal
globally hyperbolic development
(Theorem~\ref{t:sobolev-separation}).

There is also an asymptotically flat construction
on $\RR^3$ with all these observers inside a black
hole of prescribed mass. The oscillations persist
on an open set of vacuum data. For the members
that keep the exterior data fixed from a sphere
just inside the throat, future null infinity is
complete and the exterior and event horizon to
the future of the slice are Schwarzschild
(Theorem~\ref{t:central-hole}).

\subsection{The stability questions}\label{s:guide}

Other transitions can intervene between successive
Bianchi II profiles, as in Theorem~\ref{t:successive-pulses}.
In an \emph{ordinary tail} the profiles account for
the entire late record. At each transition the
rescaled geometry approaches a spatially homogeneous
solution whose incoming Kasner parameter determines
the next one. An observer can then compare the sequence
of era lengths with the prediction of the BKL map.
Whether one such geodesic exists for every member
of some nonempty Sobolev open set remains open
(Section~\ref{s:ordinary-question}).

To make this comparison we use harmonic time,
$\Box_{\g}t=0$, with $t=0$ and unit normal derivative
on the initial surface unless specified otherwise.
For Theorems~\ref{t:central-observers}--\ref{t:one-endpoint}
we choose the initial lapse locally and renew the
harmonic coordinates.
Transport spatial labels along the normals to the time
levels, which can be accelerated. The limiting label
$\xi$ of a geodesic at the singular end generally differs
from its launch point. We measure labels by the initial
Riemannian volume normalized to one.

Three choices enter a comparison of two developments.
One can fix the initial position and momentum, follow a
population whose members may move, or search the whole
space for the next passage. These choices give different
answers even when the error is measured on the same
regular surface.

\medskip\noindent\emph{A second Sobolev open set.}
Theorems~\ref{t:main}--\ref{t:observation} below concern
perturbations in every direction allowed by the vacuum
constraints. On a set of limiting positions of relative
volume greater than $1-\epsilon$, a history either runs
through infinitely many ordinary Bianchi II transitions
or settles to a single nonflat Kasner state. The latter
requires at least four independent conditions at an
unknown point of a three dimensional space. This excludes
a last passage for generic data. We can then move observers
to preserve all their era lengths, including unbounded
ones.

\medskip\noindent\emph{Ordinary peaks for every datum.}
In Section~\ref{s:strips} a second region of the initial
torus connects different readings of the same history.
A circuit forces the count to advance. Theorems~\ref{t:range}
and~\ref{t:slices} locate ordinary transitions at a common
late time and give exact Weyl crossings outside a small
exceptional set of times. Theorem~\ref{t:forced} describes
what must separate regions with different final counts.
For analytic data Theorem~\ref{t:returns} gives infinitely
many exits at almost every position on each prescribed
disk of constant incident angle. An exit can involve
spatial structure. Outside a set of angles of arbitrarily
small dimension the exits eventually form an ordinary
Bianchi II sequence almost everywhere on the disk.
Theorem~\ref{t:width} extends this conclusion to data
admitting sufficiently wide analytic approximations.

\medskip\noindent\emph{Radiation at one finite order.}
Theorem~\ref{t:all-octaves} gives infinitely many ordinary
transitions on a set of relative volume greater than
$1-\epsilon$ for every datum in an open ball in
$B^s_{2,\infty}\times B^{s-1}_{2,\infty}$, for large finite
$s$. One can fix the strength of incoming gravitational
waves in infinitely many frequency bands by bounding the
energy of the perturbation separately in each band.
The test for a final Kasner state uses only a fixed
number of derivatives, even when one of the contracting
directions has arbitrarily small optical decay.
Theorem~\ref{t:bounded-jets} uses the integer order
Sobolev norm $W^{s,\infty}\times W^{s-1,\infty}$.
Here the energy in each successive band must tend to
zero. Waves concentrated on a shrinking portion of
the initial surface suffice. For each datum in the
ball the labels with infinitely many ordinary eras
form a residual set of full Hausdorff dimension in
a compact population of volume greater than $1-\epsilon$.

\medskip\noindent\emph{Stability of the entire record.}
Sections~\ref{s:balls}--\ref{s:pairedextremes} use a
separate construction with four freely variable functions
at constant mean curvature. Theorems~\ref{t:spectral-main}--\ref{t:clock-balls}
give stability for every member of the respective balls.
Theorem~\ref{t:ordinary-balls} uses ordinary derivative
bounds at a fixed radius. Now we can retain relative
volume greater than $1-\epsilon$ even on the set of
initially normal geodesics, a set of zero phase volume.
These geodesics leave the surface orthogonally and can
subsequently depart from the transported normal lines.
A smooth change of launch points matches all era lengths.
In phase space the matching is symplectic. Additional
control at a sparse set of derivative orders suffices to
compare the signals in remaining time and curvature.
For generic members of the balls of
Theorems~\ref{t:spectral-main} and~\ref{t:ordinary-balls},
curvature invariants distinguish every pair of points
in the maximal globally hyperbolic development
(Theorem~\ref{t:point-separation}).

\medskip\noindent\emph{Holding the observer fixed.}
Under unrestricted smooth perturbations even a spatial
H\"older bound on a shrinking neighbourhood of one
observer is unstable (Theorems~\ref{t:regularity-main}--\ref{t:null}).
For regular oscillatory reference histories,
Theorems~\ref{t:prediction}--\ref{t:profiles} give the
duration of agreement, the possible rates of prediction
and their spatial distribution. Theorem~\ref{t:ballaccuracy}
applies this comparison to the spectral and analytic
balls and to the balls of Theorem~\ref{t:clock-balls}.
In terms of the continued fraction denominators $q_j$
of a retained history, the number of complete eras
guaranteed by the curvature
test of Section~\ref{s:ballaccuracy} against any smooth
vacuum error below $\delta$ in a sufficiently high
finite order is
\[
                    \max\{j:q_j^2\le\log(1/\delta)\}+O(1).
\]
A last passage can even be arranged while keeping the
data on an open emission region unchanged
(Theorem~\ref{t:frozenregions}).

\medskip\noindent\emph{From a finite record to an infinite one.}
Theorem~\ref{t:openregion} realizes any infinite list
and its finite truncations on the same connected open
region, for all causal directions. Theorem~\ref{t:recurrence}
recovers recurrent transitions near analytic Kasner ends.
In Theorem~\ref{t:all-observers} every future inextendible
causal curve sees an infinite sequence of curvature
excursions. Theorems~\ref{t:repeated-spikes}
and~\ref{t:rotating-light} exhibit two ways spatial
structure can sustain such a sequence.

\manuscriptcontents

\subsection{A large population with ordinary transitions}

The next open set is constructed separately. We fix
the desired volume and allow exceptional data for
the assertion of an infinite ordinary sequence.

\begin{principal}[Oscillations in vacuum]\label{t:main}
Fix $\epsilon>0$ and $0<r_-<r_+<\infty$. For all sufficiently
large finite integers $q$ there is a nonempty open set $\mathcal U\subset\mathcal C^q$
with the following properties.
\begin{enumerate}
\item No point of the initial surface admits a nonzero
spacetime Killing germ. For every datum in $\mathcal U$ there
is a compact set $G$ of limiting spatial labels of volume
greater than $1-\epsilon$. Each label is reached by incomplete
timelike and null geodesics with $|\II|\to\infty$. In a fixed
initial orthonormal frame one can prescribe any initial
three-velocity in the closed unit ball, allowing the launch
point to vary.
\item At each selected label the normal and the associated
geodesics have the same list of passages and endings, with at
least one passage. Either the list contains infinitely many
complete eras or the solution converges to a nonflat Kasner
state in a shrinking neighbourhood of the label.
\item On a dense $G_\delta$ of data in $\mathcal U$ the
records at all selected labels have infinitely many complete
eras. This holds almost surely for every Gaussian probability
of full support in local Hilbert coordinates and all its
translates, on restricting to $\mathcal U$. It holds also
on a dense $G_\delta$ in the smooth topology on the smooth
data in $\mathcal U$.
\item The associated geodesics over the selected labels occupy a fraction greater than $1-\epsilon$
of the initial phase volume in
$r_-<|\pi|_{\gamma(0)}<r_+$, where $\pi$ is the covariant
spatial momentum of a unit mass particle or a light ray.
For light one can use initial volume times solid angle.
On this population the map taking a launch to its limiting
position and covector is a homeomorphism preserving
Liouville volume. Every covector over every selected label
occurs, with zero omitted for light.
\item For each prescribed initial velocity there is also
a set of \emph{launch points} of Hausdorff dimension
greater than $3-\epsilon$ on which the map to limiting
positions is bi-Lipschitz. The same alternative holds,
with bounded era lengths. For the generic data in part 3
these geodesics too undergo infinitely many transitions.
For smooth data the dimension is three if the bound on
era lengths may vary. With the derivative growth bound
\eqref{e:beam-weight} the launch points have positive
volume when unbounded era lengths are admitted.
\end{enumerate}
At successive transitions of every infinite oscillation the
rescaled spacetimes approach Bianchi II metrics on embedded
regions of increasing size in space and time, as specified in
Proposition~\ref{p:models}.
\end{principal}

The geodesics include observers initially at rest. One may
also prescribe a continuous velocity field evaluated at the
point of launch. For parts 1--4 take the common set $G_*$
of Theorem~\ref{t:liouville} as $G$.
Even a vanishing terminal covector singles out a unique
massive particle at each such position. For a light ray the
covector also fixes the scale of the affine parameter.

Prescribing the velocity amounts to sampling a set of phase
volume zero. Take one launch per label in
any part of $G$ of positive volume, with a Lipschitz field
of directions on the closed velocity hemisphere. Even this
set of launches has infinite Hausdorff measure in dimension
$(1+\sqrt5)/2$ for light and $d_1=1.69484\ldots$ for
massive particles (Theorem~\ref{t:launch}). The golden
ratio comes from optimizing two rates of geodesic separation
over the Kasner circle. For part 5 we follow a whole field
of velocities through the transitions. This gives the
larger dimension on a set where the era lengths stay bounded
(Theorem~\ref{t:congruence}). Almost every oscillating
label in $G$ has unbounded era lengths. To follow a beam
through such eras we use successively more derivatives.
Theorem~\ref{t:smooth-beam} gives launch volume as close
to one as desired for a prescribed derivative bound. This
covers every Gevrey order and allows much faster growth of
derivatives. Positive launch volume at \emph{every} prescribed
velocity under the finite Sobolev hypothesis alone remains
open.

The size of the exceptional set in Theorem~\ref{t:main} has
consequences for perturbations chosen \emph{after} the solution.
Call a selected label at which the second alternative in part 2
occurs terminal. We use the constraint coordinates of
Section~\ref{s:lift}, obtained by a fixed linear projection of
the difference from a smooth datum onto the kernel of its
constraint differential. Write $\mathcal H_q$ for this kernel.

\begin{principal}[Simultaneous perturbations]\label{t:strength}
In the neighbourhood of Theorem~\ref{t:main} one has the
following conclusions, increasing $q$ if necessary.
\begin{enumerate}
\item For a given Lipschitz family parametrized by a compact
metric space of Hausdorff dimension $j$, a generic translation
in $\mathcal H_q$ leaves at most $j$ terminal positions for
every member in the neighbourhood. The parameters with at
least $m$ terminal positions have Hausdorff dimension at most
$j-m$, with a negative bound meaning emptiness. Generic here
has both meanings of part 3 in the Hilbert space.
\item There are complementary closed infinite dimensional
subspaces of $\mathcal H_q$ such that, for a residual set of
centres, every displacement in either subspace leaves at most
a set of Hausdorff dimension zero of terminal positions.
\item For a residual set of centres one can allow all
displacements of a sufficiently high fixed Sobolev order
$q'>q$ simultaneously. The terminal positions then have
Hausdorff dimension at most $1+\epsilon$, and for smooth
displacements at most zero.
\end{enumerate}
In parts 2 and 3 the perturbed data must stay in $\mathcal U$.
In all three parts one can therefore retain oscillations on a
set of volume greater than $1-\epsilon$.
\end{principal}

In part 2 one can divide the space into countably many
orthogonal summands and use all but any one of them at once.
In part 3 the centre itself can have exactly the original
regularity $q$. Theorems~\ref{t:subspaces} and
\ref{t:translations} give the probability versions and a
combination of the two statements. In particular part 3
allows displacements dense in the original space.

For a particular Gaussian law we can give a Fourier criterion
at the original order. Almost every centre admits, simultaneously,
every displacement whose coefficients vanish in some sequence
of annuli $N_i<|n|<N_i^{p_i}$ with $N_i,p_i\to\infty$.
The terminal positions then have Hausdorff dimension at most
zero. The annuli can be chosen after seeing the centre. In
Theorem~\ref{t:gaps} even the vanishing condition is replaced
by approximation along a subsequence.

There is also a smooth centre at which one may add
perturbations of \emph{every} Gevrey order while keeping
a large volume of launches with infinite oscillations.
For instance, fix $C$ and any finite $p\ge1$. One may
use all perturbations satisfying
$\|\partial^j f\|_\infty\le\delta\exp(C(1+j)^p)$ for
all $j$, with $\delta>0$ sufficiently small depending
on $C,p$. The same centre works for all these choices.
Theorem~\ref{t:smooth-shifts} gives a weaker restriction
on the perturbations and a time estimate for observations
about each new datum. Even for shifts of unrestricted size
in this class, as long as the new datum stays in $\mathcal U$,
the oscillations persist on a set of launches of positive
volume.

\subsection{Comparing two observations}

In the BKL description the era lengths are the continued
fraction digits of a real number $y>1$. Changing this number
by any nonzero amount ultimately changes the list. There is
a spatial counterpart to this sensitivity. By moving a little
on the torus one can compensate for a change in the gravitational
field and preserve the entire list.

\begin{principal}[Matching and spatial resolution]\label{t:physical}
Fix $0<\alpha<1$. The order in Theorem~\ref{t:main} can be
chosen so that the following hold.
\begin{enumerate}
\item For each datum the era lengths on the oscillatory
part of $G$ are the digits of a $C^{1,\alpha}$ function
$y>1$ with nonzero differential there. With normalized volume
on any measurable subset of this part of positive volume,
almost every label has all the Gauss word frequencies.
\item For two data as in part 3 of Theorem~\ref{t:main} at
sufficiently small Sobolev distance $\delta$, there is a
diffeomorphism of the initial torus at $C^{1,\alpha}$ distance
$O(\delta^c)$ from the identity, $c>0$, matching all the era
lengths on a set of volume greater than $1-\epsilon$ in both
populations. The first population can be fixed in advance,
with a loss tending to zero as $\delta\to0$. The laws of
the full lists then converge in total variation.
On matched normals compare the curves of elapsed proper time
and speciality index, folded into the upper half plane, at
equal arclength. Their uniform distance, the loss of volume
from the first population and the total variation distance
between the two laws are bounded by
\[
       C\exp\!\left(-\frac{c|\log\delta|}
                             {(\log|\log\delta|)^M}\right)
\]
for fixed $c,C,M>0$. Fix the first datum. With a further
volume loss tending to zero one can also match geodesics
of any fixed initial velocity. The launch points approach
each other, as do the curves using elapsed affine time,
uniformly at equal arclength. With the derivative bound
of Theorem~\ref{t:smooth-beam} on the first datum the
displayed rate holds also for a set of launches of
volume greater than $1-\epsilon$, allowing $M$ to increase.
\item In any population as in part 1 let $d_n$ be the distance
in the initial metric to the nearest disagreement in the
first $n$ era lengths. Let $h_n$ be the rate of loss of relative
volume per unit normal proper time at the $n$th ending. Then
almost surely
\[
 \lim_{n\to\infty}\frac{-\log d_n}{n}
 =\lim_{n\to\infty}\frac{-\log h_n}{n}
 =\frac{\pi^2}{6\log 2}.
\]
The distance has the same exponent if each era is recorded
only by whether it has length one. On each associated
geodesic the count $n(t)$ of complete eras up to time $t$
satisfies almost surely
\[
   \lim_{t\to\infty}\frac{1}{n(t)}
             \log\!\left(\frac{4t}{\log|\II(t)|}\right)
                     =\frac{\pi^2}{6\log2}.
\]
\end{enumerate}
\end{principal}

The last formula uses only the present curvature and the
time function determined by the regular initial surface.
At a terminal label the ratio inside the logarithm instead
has a finite limit. Theorem~\ref{t:two-clocks} gives the
same test using remaining affine length and the local rate
of harmonic time. The fluctuations of the era counts at a
given reading cancel those of the logarithmic spatial
resolution, to leading order (Corollary~\ref{t:inverse-clock}).

For a prescribed velocity field we can also fix a population
on the launch surface before perturbing the data. On the
sets of dimension greater than $3-\epsilon$ with bounded
digits, the loss of Hausdorff measure and the error of
the entire observation are $O(\delta^c)$. The launch
points are matched by a diffeomorphism that can be
taken close in any prescribed finite order by choosing
$q$ accordingly. With the derivative bound on both data
one obtains a smooth diffeomorphism on a population of
large volume, with the displayed logarithmic correction
to the power estimate (Theorem~\ref{t:beam-coupling}).
Even if only the reference datum satisfies this bound
and the perturbation produces a last passage, the
comparison up to the common arclength remains valid
(Theorem~\ref{t:beam-match}).

At almost every launch of part 4 of Theorem~\ref{t:main}
the logarithm of the energy measures the largest logarithmic
contraction of spatial lengths on the normal slices to
within $O(\log\log S)$ at depth $S$. At each selected label
this estimate holds for every nonzero terminal covector
outside a set of directions of Hausdorff dimension at most
one. With normal volume fraction $N$ and remaining affine
length $\ell$ we obtain $\liminf\log\ell/\log N\ge4/3$
(Theorem~\ref{t:liouville}). For the two sets of beams
above, allowing a range of momenta also makes it possible
to match the launches by a symplectic map
(Theorem~\ref{t:canonical}).

One may also start counting after an era chosen from the
observations so far. After skipping $l$ further eras the
joint law of the history up to that choice and the entire
remaining list approaches the product of the history law
and the stationary Gauss law. The convergence in total
variation is uniform in the choice of stopping rule
after the prescribed initial run
(Theorem~\ref{t:stopped-mix}).

The difference between recording a number and recording one
bit becomes apparent during a very long era. In units of
the contraction rate the distance to a different number
stays bounded, while the distance to a different bit can
grow in proportion to the era length. We obtain the joint law of these
ratios and the fluctuations of all three logarithms in
Sections~\ref{s:resolution} and \ref{s:fluctuations}. The
same large digits that control the extremes in the second
experiment leave a distinctive trace in the Weyl curve.
Most of the excess arclength occurs in the preceding era.
Section~\ref{s:lengths} computes the fraction on each side
of the ending.

\subsection{How long does the next era take?}

An observer could see many transitions by the time a nearby
observer has seen two. We give a bound in terms of remaining
affine length $\ell$, using a particular Gaussian law with
full support at order $q$. Its precise weights are given in
\eqref{e:law-weight}. Take fixed units for logarithms.

\begin{principal}[Duration of an observation]\label{t:observation}
For almost every datum under this law or any given translate,
restricted to $\mathcal U$, at almost every selected label
the number $n$ of complete eras and the number $J$ of passages
on each associated geodesic satisfy
\[
             n=(\log|\log\ell|)^{1+o(1)},\qquad
             J=(\log|\log\ell|)^{1+o(1)}
                      \qquad(\ell\downarrow0).
\]
For every sufficiently small $\delta$ put $Z=\log|\log\delta|$.
One can choose a reference population of volume greater
than $1-\epsilon$ in which at least
\[
            (2\log 2-o(1))\,\frac{Z}{(\log Z)^2}
\]
complete eras are preserved with the same lengths under
\emph{all} perturbations of size at most $\delta$ in
$\mathcal U$. The launch points and velocities may be held
fixed or also perturbed by $\delta$.
\end{principal}

Theorem~\ref{t:clock} gives both sides of the count with
logarithmic errors and also uses the curvature as a clock.
Theorem~\ref{t:protected} gives a more precise lower bound
for the common count, including the number of passages and
the accuracy of the crossing times. Its main input is a
finite time version of the four conditions for a last
transition. Almost every centre for this law retains both
count estimates under all perturbations of a sufficiently
high fixed Sobolev order at once. In particular the finite
prediction holds throughout an ordinary Sobolev ball about
each such shifted datum (Corollary~\ref{t:shifted-clocks}).
On a fixed set of launches of dimension greater than
$3-\epsilon$ with bounded era lengths, the same prediction
reaches at least $cZ$ eras (Corollary~\ref{t:beam-clock}).

\subsection{What the era lengths tell us about the metric}

A list of era lengths gives the order in which the
directions exchange their roles. It leaves out the time
spent waiting for a small twist to grow. To see what this
omission costs, consider the spatial return of
Theorem~\ref{t:disk}. Its coordinates are an incident
angle $u$ with bounded continued fraction digits and a
point $y$ of a transverse disk. Write $N$ for the lapse
in harmonic time, equal here to the local volume relative
to the initial slice.

For suitable analytic data of mean curvature $-1$,
almost every $y$ works for \emph{all} prescribed angles
$u$ in the family. At these positions the transitions
are eventually ordinary and the lapse satisfies
\[
                         -\log N(t)\asymp\sqrt t .
\]
One may include countably many specified transverse lines
(Theorem~\ref{t:sharp-returns} and
Corollary~\ref{c:sample-ordinary}). The lower bound extends
to every prescribed position under a derivative bound
allowing growth well beyond finite Gevrey order
(Theorem~\ref{t:slower-jets}). Smoothness alone allows
much longer waits. Fix any one interior position $(u,y)$.
In the neighbourhoods of Theorem~\ref{t:rough-returns},
smooth data for which $-\log N(t)=o(\sqrt t)$ at that
position are dense.

We can also measure the waits by averaging in $\log t$.
Write the three principal lengths of the spatial metric
as $e^{-\beta_i}$ and divide $\beta$ by the radial factor
$\sqrt{\mathcal R}$ of Theorem~\ref{t:radialclock}.
On the regular tails of Theorem~\ref{t:phaselaw}, counts
of finite strings of era lengths per unit of logarithmic
resolution determine the limiting time distributions of
this triple and its velocity in $\tfrac12\log t$.
These distributions are invariant under the geodesic flow
with reflections in a hyperbolic triangle. Long visits to
the cusp can take a positive fraction of the observation
time outside every fixed compact set.

The loss of mass in a limiting time distribution has a
spatial signature. In every nonempty relatively open part
of the population of Theorem~\ref{t:many}, the observers for whom
all vague limits have prescribed mass $c\in[0,1]$ form a
set of Hausdorff and packing dimension $(5+c)/2$
by \eqref{e:escapedimension}. Conditioning on a positive
prediction rate selects a probability distribution in the
triangle. Distinct rates select mutually singular laws
(Corollary~\ref{c:conditionalphase}). Even a single typical
record gives access to the probabilities of fluctuations
by repeating the measurement at increasing resolutions
(Theorem~\ref{t:recordfluctuations}).

\subsection{Oscillations along every causal curve}

Instead of selecting the observers within one development
we can select the development by prescribing its incident
Kasner parameter everywhere. Choose any irrational $U>1$
with bounded continued fraction digits, for example the
golden ratio. The gravitational field can still vary in all
three directions.

\begin{principal}[All observers]\label{t:all-observers}
On every closed connected oriented three-manifold there
are analytic vacuum data without local spacetime Killing
fields near the initial surface for which
every future inextendible causal curve from that surface
undergoes infinitely many curvature excursions
\eqref{e:curvature-test}. Every future causal geodesic
has finite affine length and transverse Jacobi volumes
decay at least as a positive power of the remaining
affine parameter. No such curve has an endpoint in a
continuous Lorentzian extension. The incident parameter in
Section~\ref{s:disks} is $U$ everywhere and almost every
limiting position has an infinite ordinary Bianchi II tail.
\end{principal}

On the three-torus Theorem~\ref{t:all-positions} gives
the oscillations on a dense $G_\delta$ in a chart of analytic free coframes
satisfying momentum at the prescribed velocity.
One can specify any homotopy class of the initial
eigenframe (Theorems~\ref{t:hopf-data} and~\ref{t:closed-space}).
The system
evolves to arbitrarily large harmonic time at all points
of the manifold. The number of completed excursions tends
to infinity uniformly over the observers. The tidal
and boundary assertions are Theorem~\ref{t:jacobi-collapse}.
Here the transverse measure is a volume in the rest frame
for massive particles and an area on the screen for light.

The construction starts with a series for the metric
weighted by its determinant. It is particularly useful
to look at the squared volume alone. At a given position
write it as
\[
                     Z(t)=\sum_{r>0}c_r e^{-2rt}.
\]
A finite number of transitions leaves a positive slowest
rate. For an infinite sequence the rates with nonzero
coefficients accumulate at zero. In particular a term
of very high spatial order, invisible in the initial
volume to any given precision, can decide the question
of a last transition.

Two facts make this test effective. First, the series
converges. When time integration would entail a small
divisor, a finite change of Kasner state lowers the order
of the coefficient to be estimated
(Theorem~\ref{t:convergent}). Second, an ordinary Kasner
state supplies a distinguished rate. At sufficiently
late ordinary states its coefficient is the square of
a signed determinant, even at a periodic angle where
other rates can coincide (Theorem~\ref{t:fixed-direction}).
If the digits are at most $A$, the vanishing of $A+3$
successive determinants after a nonzero one imposes at
least four independent conditions in the sense of
Proposition~\ref{p:ordinary-restart}. This is how we
retain the slow rates at every position.

\subsection{An observer at a succession of spikes}

At a zero of the growing twist the neighbouring points
can undergo ordinary transitions of opposite signs.
Near this position one may have to retain spatial
derivatives even in the limit of small remaining time.
The transition then has a spatial profile. For instance
the observer at the centre can go directly between
two Kasner states that would take several ordinary
transitions to connect.

Theorem~\ref{t:repeated-spikes} gives a geodesic with an
infinite sequence of such transitions. At alternate visits
the leading terms of the incoming twist along the slow
direction are quadratic and cubic. Each time the other
contracting direction takes over. In harmonic time the
ratio of consecutive transition times tends to
$(2+\sqrt3)^2$. The sequence survives small continuous
perturbations of a family of vacuum data in a fixed finite
Sobolev norm. Both the member of the family and the
position of the observer may change. Two coordinates on
a disk of fixed incident angle and three parameters of the
family control the five lower derivatives of the twist,
including its value. We use the same five variables for
the entire sequence.

Theorem~\ref{t:spike-line} places these profiles along
whole circles in a development with excursions on every
causal curve. Another mechanism is possible when the
two contracting directions have the same Kasner exponent.
All three entries of the transverse Hessian of the twist
can now persist. As its axes rotate, timelike and null
geodesics see the ratio $\Im\II/\Re\II$ alternate in sign
with a fixed period in $\log\Re\II$, up to a decaying
error. After varying the position it takes exactly two
conditions on nearby initial data to stay in the
neighbourhood giving this signal
(Theorem~\ref{t:rotating-rigidity}). A geodesic can also
see arbitrarily many rotations followed by an arbitrarily
long interval at a prescribed Kasner speciality index
(Theorem~\ref{t:elliptic-disk}).

The location of a spike matters even if ordinary
transitions are observed on a closed curve around it.
In Theorem~\ref{t:compact-circuit} the two signs of the
ordinary transition give independent counts around a torus
of constant incident angle. At every late time each of
several disks contains a spike. Yet every causal curve
approaching the singularity in this neighbourhood has
a last Kasner state. To distinguish these examples from
one infinite record we need information about how the
regions of different final counts meet.

\subsection{Relation to earlier work}

In spatial homogeneity the Bianchi IX attractor theorem of
Ringstr\"om \cite{Ring} gives a dynamical basis for transitions.
Reiterer and Trubowitz \cite{RT} construct homogeneous orbits
with quantitative control over infinitely many of them.
The Gauss statistics of the era map \cite{Sinai,DL} also
occur for section measures of the vacuum Bianchi IX flow
\cite{LiIX}. Here the sampling measure is spatial volume
in a single inhomogeneous solution.

For vacuum solutions without symmetry, numerical evidence
of local oscillatory behaviour was found by Garfinkle
\cite{Garfinkle}. The dynamical picture of Heinzle, R\"ohr
and Uggla \cite{HUR} describes the sequences of transitions
under assumptions on the approach to the singularity.
In Gowdy symmetry W.~Li \cite{LiG} shows how bounces can
occur on the way to a limiting Kasner state. Zhao
\cite{Zhao} constructs open sets of Gowdy data with a
prescribed finite number of bounces, counted by comparison
with Bianchi II regions. Thus the question of a last
transition arises even after a long sequence of bounces.

In the regime of stable Kasner asymptotics, Fournodavlos, Rodnianski
and Speck \cite{FRS} treat open sets of Cauchy data in the
subcritical range and polarized $U(1)$ perturbations in four
dimensional vacuum. In the latter dimension the growing spatial
bracket is crucial for our problem. The constructions of
Fournodavlos and Luk \cite{FL} and Athanasiou and Fournodavlos
\cite{AF} give vacuum solutions approaching a Kasner state from
specified asymptotic data. A local region with such behaviour
is precisely the possibility we have to test repeatedly.

Previous work on curvature observations and prescribed
oscillations \cite{Tidal,Prescribed,Spatial} gives solutions
with specified sequences, and families in which the continued
fraction parameter is a free spatial function. Here the
data on the Cauchy surface are perturbed before the function
is known. Two problems arise. We must recover the function
with enough accuracy to differentiate it in the original
coordinates. We must also decide whether the observer will
ever see the next digit. For the second question even a
precise approximation on any fixed number of transitions
may give very little information.

\subsection{How a reversal reproduces itself}

The solutions of Theorem~\ref{t:central-observers}
repeatedly approach the flat Kasner state. In that
state two directions have constant length and the
third contracts linearly in proper time. Light can
still travel a long way in the third direction.
Near the flat state the gravitational field arriving
along this direction can determine whether it will
remain the direction of fastest contraction.

\emph{A pair of incoming waves.}
On a regular part of the initial slice we take
the leading perturbations of the velocity and
the spatial bracket to be the two components
of a complex number. In suitable labels their
profile, up to a common phase, starts as
\[
                    h x+i h^{3/2}\eta .
\]
Here $h$ is small. The third optical vector is
approximately $h^2\partial_x$, and the other two
are much smaller. The signal reaching the observer
comes from an interval in $x$ across which the
real part changes sign. The precise hypotheses
are in Section~\ref{s:shear-return}, and
Section~\ref{s:central-entry} realizes them by
solving the vacuum constraints.

\emph{Which way will the metric contract?}
For a first calculation suppress the two small
optical derivatives. The resulting problem is a
Gowdy wave map into the hyperbolic plane.
Two transports from opposite sides of the interval
determine the cosine of $\pi$ times the limiting
velocity. The phases on the two sides move at
different rates as we vary the centre and $\eta$.
Their interference gives a sequence of minima
with odd integral velocity
(Sections~\ref{s:gowdy-ends}--\ref{s:odd-speeds}).
We need velocity one. An Ernst transformation
reduces the question to distinguishing zero from
the positive even integers. By Theorem~\ref{t:widom}
the transformed velocity is twice the nullity of a
Toeplitz operator. We prove injectivity at selected
minima by removing the two large phases from the
jump of its analytic factors
(Section~\ref{s:central-gap}).

\emph{Keeping all three spatial directions.}
The approximation must last long enough for the
old fast direction to give way to a transverse one.
Sections~\ref{s:harmonic-slab}--\ref{s:shear-return}
compare the full vacuum evolution on this interval
with exact wave maps. We keep track of contraction
along a single normal to control the largest
velocity on a whole cone. This allows a fixed
number of derivatives at every return.

A new shear reversal will be visible only if the
new fast direction crosses the curve of minima.
Two pieces of information are needed. The
determinant of Section~\ref{s:widom} gives the
optical length left after propagation. The mixed
components of the momentum constraint give the
inclination of the new direction in the old
labels. Together these determine the slope of
the next reversal. Sections~\ref{s:central-projection}--\ref{s:axis-slope}
show that the same estimates hold again at a scale
$\bar h$ with $3\log(1/\bar h)\sim\mathscr A h^{-2}$.
The constant $\mathscr A$ is given by
\eqref{e:action-constant}. It is independent
of the choice of minimum.

\emph{Following one observer.}
We now have many possible places to repeat the
construction. A geodesic must enter one of them
with momentum pointing the right way. Even an
initially stationary particle acquires the required
momentum from a quadratic term in the initial
twist. We solve the position problem backwards
over successively longer finite chains. Varying
the centre along the curve of minima lets us keep
one more initial coordinate fixed. This is the
step that gives an open region of launch points
in Section~\ref{s:central-volume}.

\emph{The size of the oscillations.}
The limiting profile first becomes visible when
the area in the fitted solution is of order
$h/\log(1/h)$ in its initial units. At this scale
the two waves leave a spatial gradient of finite
strength. A spatial translation acts by a hyperbolic
isometry on the Ernst solution. The signed distance
$f$ from its axis obeys
\[
                  f''+t^{-1}f'+\sinh f\cosh f=0
\]
in a rescaled area variable $t$. Its oscillations
give long runs of passages. A logarithmic correction
to the gradient provides a second scale for the
era endings. The two scales are analysed in
Sections~\ref{s:central-profile}--\ref{s:central-eras}.
The freedom in choosing $\eta$ at each minimum is
still visible in $f$ and can be read from the
curvature on the geodesic.

\emph{From one observer to a common endpoint.}
Trace the past of the next reversal back through
the two waves. The possible paths of a signal
are confined to a narrow region in the two
transverse directions. At selected phases the
limiting speciality index depends on time alone.
Its transverse crossings persist as spacelike
sections across the whole region. Every causal
curve reaching the next reversal must pass
through them. Repeating this argument gives
the common crossings in Theorem~\ref{t:one-endpoint}.
The different rates of growth of $K$ arise when
we convert the time of the wave to the affine
time left on each geodesic.

\subsection{How ordinary transitions occupy a large volume}

The seed in Section~\ref{s:seed} is a large, nearly flat
three-torus with a small variation of its initial shape
operator. Two derivatives play different roles. A derivative
of an eigenvector starts the first transition. A derivative
of a ratio of eigenvalues separates the histories at nearby
points. A finite test on the same data excludes local
symmetries. For the general question of local Killing initial
data see \cite{BCS}.

\emph{Following the solution.}
In an optical frame the vacuum equations form a symmetric
system with speeds at most one. In a nearly Kasner region
the frame contracts in all directions, so a fixed region
of the original labels grows in optical size. One direction
can contract very slowly near a flat Kasner state. The estimate
of Proposition~\ref{p:window} uses two different orders of
differentiation. We let a smooth auxiliary solution absorb the
low frequencies and control the difference from the true
solution at a fixed order, uniformly through changes of the
slow direction. Sections~\ref{s:sampling} and \ref{s:geometry}
turn these local estimates into a measure on histories and
geodesics in a single development.

\emph{Recovering the angle.}
Errors which are small along a curve need not be small on the
scale separating two curves. We correct the velocities so that
their errors are nearly quadratic in the latter scale.
Section~\ref{s:angle} shows how this gives a differentiable
angle across the gaps in the surviving set of positions.
Section~\ref{s:volume} then proves the volume alternative.
The local estimate behind it, Proposition~\ref{p:wing}, is
proved in Sections~\ref{s:axis}--\ref{s:wing-proof}. A finite
expansion of the velocities suffices unless one and the same
axis has been slow for most of the elapsed time. In this case
we obtain two of the required quantities by integration on
a spatial segment.

\emph{Testing a possible last transition.}
Near a limiting Kasner state the twist grows at rate $2$
in suitable units. Each derivative in the two contracting
spatial directions of the metric costs $u$ or $1/u$ in this
rate, with $u\ge1$. The number of monomials with nonnegative
rate is thus
\[
       \#\{(a,b)\in\NN_0^2:au+b/u\le 2\}\ge4 .
\]
This count agrees with the twist modes in Petersen's
linear analysis of the exact Kasner spacetime \cite{Petersen}.
Here the limiting state, the time function and the position
of the observer all vary with the data. We obtain the
conditions on the nonlinear constraint manifold by comparing
pairs of solutions and making independent vacuum variations
on a late slice (Sections~\ref{s:terminal-tube}--\ref{s:joint}).
The counting argument in Section~\ref{s:generic} proves part 3 of
Theorem~\ref{t:main} and part 1 of Theorem~\ref{t:strength}.

\emph{Measuring launches.}
In Section~\ref{s:liouville} we compare the fields on two
small regions as their centres vary on the initial surface.
The long direction near a flat Kasner point requires a
separate estimate. The area of its transverse plane
satisfies a wave equation with two characteristic speeds.
Differentiating that equation gives an integrable bound on
the force in the geodesic Hamiltonian. This allows phase
volume to pass to the singular limit. To recover a unique
launch even for rays almost orthogonal to the fastest
direction, we estimate the length of a late geodesic arc
after pulling it back to a regular slice
(Section~\ref{s:fullterminal}).
Section~\ref{s:congruence} treats a velocity field prescribed
on the initial surface.

\emph{The duration of a wait.}
The simultaneous perturbation estimates occupy
Sections~\ref{s:subspaces}--\ref{s:translations}.
For Theorem~\ref{t:observation} we need to quantify how much
the previous transitions cost when making the four variations.
Sections~\ref{s:retiming}--\ref{s:delays} do this by following
a path on a spacelike surface from the observation back to a
regular region with no Killing fields. For many long waits
we use local groups of observations at successive times in
the wait. The volume carried by a group contracts so fast
that a bound on the number of groups also bounds the total
volume of observers still waiting.

\emph{Returning to observations.}
Sections~\ref{s:alignment}--\ref{s:phase} match the
curvature signals and allow the sampling to resume from the
same spatial regions after changing the data. The last two estimates in
Theorem~\ref{t:physical} use a telescoping product of the
velocity changes at an era ending. The same product measures
the derivative of a continued fraction branch. This gives
a direct comparison of a spacetime measurement with a
distance on the initial surface.

\emph{The role of spatial regularity.}
In Theorem~\ref{t:main} the comparison takes place
on successive optical balls, with a new choice of scale
after each wait. Convergence on those balls makes a
statement about a sequence of local geometries. A
modulus of continuity on a prescribed family of larger
balls in the original labels, as in \eqref{e:holder},
asks for control between different histories as well.
Section~\ref{s:spatialinstability} explains the instability
of this extra condition. In particular, the regularity
assumption in Definition~\ref{d:regular} for the sharp
prediction results must be checked on the reference
solution. It is verified for the populations of
Theorem~\ref{t:ballaccuracy}.

In using the volume estimates below we take the error in
Theorem~\ref{t:alternative} sufficiently small compared with
$\epsilon$ to allow intersections and passage to compact
subsets. We take an intermediate exponent $\alpha_*$
strictly between $\alpha$ and one. All derivative orders
required of the Cauchy data are fixed before choosing the
size of the initial torus.
\section{Time, curvature and propagation}\label{s:equations}

A useful spatial unit at a late event is the distance light can
travel in unit coordinate time. Both the size of a gravitational
wave and the number of its derivatives needed in a comparison depend
on the choice of this unit. We first give the equations in which the
unit can be changed without changing the estimates.

\subsection{Normal transport}

On a regular region take $\Box_{\g}t=0$, with $t=0$ and
positive normal derivative on the initial slice. We take
this derivative equal to one unless we specify an initial
lapse. Carry the spatial coordinates along the unit normal
$n$. Thus
\[
 \g=-N^2\dd t^2+\gamma,\quad
 n=N^{-1}\partial_t,\quad \sqrt{\det\gamma}=\alpha(x)N,\quad
 K_{\rm g}=\tfrac12\lie_n\gamma
\]
where the last derivative is restricted to tangent vectors.
Positive $t$ points towards contraction. Write $e_i$ for an
ordered orthonormal spatial frame, Fermi transported along $n$, and
$\Omega$ for its dual coframe, with one covector in each row. Put
\begin{equation}\label{e:fields}
 \begin{aligned}
 D_i&=N e_i,& k_{ij}&=N K_{\rm g}(e_i,e_j),&
 c_{ijm}&=N\gamma([e_i,e_j],e_m),\\
 \ell&=\log N,& A_i&=D_i\ell,&
 b_j&=\Div_\alpha D_j,\qquad s=A+b .
 \end{aligned}
\end{equation}
Here $\Div_\alpha$ uses the measure $\alpha(x)\,\dd x$.
The rows of $D$ form an orthonormal frame for the optical metric
$N^{-2}\gamma$. Write $D^j f$ for the array of all ordered words of
length $j$ in these rows, acting on scalar components. We use
Euclidean inner products on arrays. Repeated frame indices are
summed unless specified otherwise. We write $|f|_{D,j}$
for the pointwise sum of norms through order $j$ and
$\|f\|_{D,j}$ for the corresponding square sum in $L^2$,
including the undifferentiated term.

Set $h=-\tr k$ and $\cG(k)=k+hI$. With a prime denoting
differentiation at fixed labels we have
\begin{equation}\label{e:transport}
 \begin{gathered}
 \ell'=-h,\qquad \Omega'=k\Omega,\qquad D=N\Omega^{-t},\qquad
 D'=-\cG(k)D,\qquad \alpha|\det D|=N^2,\\
 b_j=c_{iji},\qquad
 [D_i,D_j]=c_{ijm}D_m+A_iD_j-A_jD_i,\qquad
 A'_i=-(\cG(k)A)_i-D_i h.
 \end{gathered}
\end{equation}
Indeed the time equation is $\partial_t(\sqrt{\det\gamma}/N)=0$,
the spatial components of $e_i'$ are $-k_{ij}e_j$, and
$\Div_\alpha D_j=N\Div_\gamma e_j$. The superscript $-t$ denotes
inverse transpose.

It will be convenient to dualize the skew indices of the bracket.
Write
\begin{equation}\label{e:B}
 \begin{gathered}
 B_{ij}=\tfrac12\epsilon_{iab}c_{abj},\qquad W=(k,B,s),\\
 [D_i,D_j]=\epsilon_{ijl}\cC(W)_{lm}D_m,\qquad
              \cC(W)_{lm}=B_{lm}+\epsilon_{lim}A_i .
 \end{gathered}
\end{equation}
We take $\epsilon_{123}=1$ in the displayed order of the axes.
Unless a common orientation is specified, we use the same order
for $\cW$. A constant orthogonal change of axes $R$
commutes with the evolution and takes $B$ to $(\det R)RBR^t$.
If $\det R=-1$ the Weyl matrix in the new orientation is
$R\overline{\cW}R^t$. For a change depending on position the
brackets must include the derivatives of $R$.

Changing to $\tau=p(t-t_*)$ divides $N,D,W$ by $p>0$.
We often use this freedom to normalize one eigenvalue of $k$ to
one.

\subsection{Using the constraints}

Let $\Gamma_{ijk}=N\gamma(\nabla_{e_i}e_j,e_k)$ be the scaled
spatial connection. With $R(X,Y)=[\nabla_X,\nabla_Y]-\nabla_{[X,Y]}$
set $\cR_{ijkl}=N^2\gamma(R(e_i,e_j)e_k,e_l)$. Directly from the
connection formula and the spatial vacuum equations,
\begin{equation}\label{e:R}
 \begin{aligned}
  2\Gamma_{ijk}&=c_{ijk}-c_{jki}+c_{kij},\\
  \cR_{ijkl}
    &=(D_i-A_i)\Gamma_{jkl}-(D_j-A_j)\Gamma_{ikl}\\
    &\quad+\Gamma_{jkm}\Gamma_{iml}-\Gamma_{ikm}\Gamma_{jml}
                     -c_{ijm}\Gamma_{mkl},\\
  k'_{ij}&=-\cR_{mijm}+D_i A_j-\Gamma_{ijm}A_m .
 \end{aligned}
\end{equation}
In the last line $\ell'=\tr k$ cancels the trace term of the
second fundamental form equation. The constraints become
\begin{equation}\label{e:constraints}
 \begin{aligned}
 |k|^2-h^2=N^2\Scal_\gamma
   &=\tfrac12(\tr B)^2-|\Sym B|^2-\tfrac32 |b|^2
                               -2D_i b_i+2 A_i b_i,\\
 D_i\cG(k)_{ij}&=(\cG(k)A)_j+
              \Gamma_{iim}k_{mj}+\Gamma_{ijm}k_{im}=:M_j .
 \end{aligned}
\end{equation}
For the first line contract \eqref{e:R}, using
$c_{ijm}=\epsilon_{ija}(\Sym B)_{am}
-(b_i\delta_{jm}-b_j\delta_{im})/2$. The mixed contraction
vanishes, and the symmetric part can be diagonalized. The second
line expands the divergence of $\cG(k)/N$.
The trace equation gives a useful scalar wave equation,
\begin{equation}\label{e:Hwave}
 (-\ell)''=|k|^2-h^2-\Div_\alpha\big((D_i\ell)D_i\big).
\end{equation}

Differentiating the brackets gives
\begin{equation}\label{e:bracket}
 \begin{aligned}
 c'_{ijm}&=-h c_{ijm}-k_{ia}c_{ajm}-k_{ja}c_{iam}+k_{ma}c_{ija}
                               -D_i k_{jm}+D_j k_{im},\\
 B'_{ij}&=(kB+Bk)_{ij}-\epsilon_{iab}D_a k_{bj}.
 \end{aligned}
\end{equation}
In particular a positive diagonal velocity can amplify the
corresponding diagonal bracket. The variable $s$ is useful because
$b'=-\cG(k)b-M$ by \eqref{e:transport} and \eqref{e:constraints}.
Consequently
\begin{equation}\label{e:sym}
 \begin{aligned}
 k'_{ij}&=-D_m c_{m(ij)}+D_{(i}s_{j)}+\cQ_{ij}(W,W),\\
 c'_{ijm}&=-D_i k_{jm}+D_j k_{im}+\cQ_{ijm}(W,W),\\
 s'_j&=D_i k_{ij}-(\cG(k)s)_j-2M_j .
 \end{aligned}
\end{equation}
Parentheses denote symmetrization by averaging. In matrix form
$W'=\cA_W(D)W+\cQ(W,W)$, with constant symmetric principal
matrices for $|W|^2=|k|^2+\tfrac12|c|^2+|s|^2$. In fact at a
covector $\xi$ the map $L_\xi$ from $k$ to the last two components
satisfies
\[
 |L_\xi k|^2=
 \tfrac12\sum_{i,j,m}(\xi_i k_{jm}-\xi_j k_{im})^2
                    +|k\xi|^2=|\xi|^2 |k|^2 .
\]
The other block is its transpose. All speeds are causal.

For later use denote the linearization of the quadratic terms
at a constant diagonal $K$ with $B=s=0$ by $\cL_K$.
Writing $\sigma_i=K_i-\tr K$ and the variations in lower case,
we obtain, with no summation in the first two lines,
\begin{equation}\label{e:reaction}
 \begin{aligned}
  (\cL_K W)_{k,ij}&=0,\\
  (\cL_K W)_{B,ij}&=(K_i+K_j) B_{ij},\\
  (\cL_K W)_{s,j}&=-\sigma_j s_j-2\sigma_j A_j
                        +2\sum_i(K_j-K_i)c_{iji}.
 \end{aligned}
\end{equation}
Thus the $s$ diagonal is $-3\sigma_j$. This factor of three
comes from using the momentum equation.

\subsection{Local use of the equations}\label{s:local}

We use the vacuum Cauchy theorem and uniqueness in the maximal
globally hyperbolic development \cite{Cauchy,CBG,Sbierski,ChMGH}.
In particular we can identify developments at different
Sobolev orders above the uniqueness threshold by
\cite[Theorem~1.1 and the remarks following it]{ChMGH}.
On regular compact sets one can first use wave coordinates, solve the
scalar wave equation for $t$ and transport the labels and frame.
We take the data order sufficiently high for these operations.
On any fixed regular time interval they are continuous in the data
and differentiable with a fixed loss of derivatives. One way to see
the latter assertion is to write the wave equations in first order
form. In an $H^l$ algebra, $l>5/2$, subtraction costs one derivative
on the background when the principal matrices are differenced.
Subtracting the linearized equation once more bounds the remainder
in $H^{l-2}$ by the squared $H^l$ change in the data on a common
interval with bounded $H^l$ solutions. This follows by the product
estimate and the difference energy, first for the difference in
$H^{l-1}$ and then for the remainder. Apply the same argument to
transport and use the chain rule for changing coordinates on a
smaller region. Finitely many such operations suffice. For fixed
target order one may leave ten extra derivatives at each operation.
Continuation through several regular intervals uses the same
linearized equations over their union.

In a region with a boundary moving inward faster than light,
\eqref{e:sym} and \eqref{e:transport} have uniqueness without
incoming data, by integrating the difference energy.
We can also use a solution of these equations to continue the
vacuum solution there. On a finite regular interval with bounded
fields and inverses and sufficiently many derivatives the equations
give limits on smaller closed regions. The limits satisfy the
constraints and bracket identities by continuity from the vacuum
side. Restart the vacuum problem and use uniqueness. Equivalently
one can approximate the terminal data in one lower norm and use
the uniform local existence time of the symmetric equations
\cite{Kato}. Throughout we leave a strict spatial margin when using
this argument. Only the fixed finite order used for local
continuation is required of the physical fields.
\section{A transition as seen in the Weyl tensor}\label{s:transition}

\subsection{The reflection}

The vacuum solutions with $W=(K,0,0)$ constant and $D$ spatially
constant have $|K|^2=(\tr K)^2$. On the contracting half of this
cone, away from a repeated or zero eigenvalue, order the axes so that
\begin{equation}\label{e:K}
 K=K(p,u)=p\diag(1,-1-u^{-1},-1-u),\qquad p>0,\qquad u>1 .
\end{equation}
We use the same letter for a diagonal matrix and its diagonal.
In units $p=1$ the three optical contraction rates are
\begin{equation}\label{e:sigmas}
 \sigma=(2+u+g,u,g),\qquad g=u^{-1}.
\end{equation}
One rate can be arbitrarily small. The growing bracket in
\eqref{e:reaction} has rate two regardless of $u$.

Keep just this bracket $B_{11}=c$ and let $k$ be diagonal.
Take $A=b=0$ and all the frame components of $W$ spatially constant.
With $J_1=\diag(1,-1,-1)$ the exact equations reduce to
\[
    k'=-\tfrac12 c^2 J_1,\qquad c'=2k_1 c .
\]
Consequently the transition centred at $\tau=T$ in the time
normalized by $p$ is
\begin{equation}\label{e:pulse}
 \begin{gathered}
 z=2(\tau-T),\quad x=\tanh z,\quad
 k_*=K(1,u)-(1+x)J_1,\qquad c_*=\pm2\sech z,\\
 h_*=u+g-x,\qquad
 \cG(k_*)=\diag(u+g-2x,u,g).
 \end{gathered}
\end{equation}
This is the vacuum Bianchi II solution. Indeed one takes a
Heisenberg frame on one slice with $[D_2,D_3]=c_* D_1$,
the other brackets zero, and evolves by \eqref{e:transport}.
The constraints are preserved directly. Translating the centre
orders the incident coefficient by
$c_*=\pm4e^{-2T}e^{2\tau}+O(e^{6(\tau-T)})$ on the incoming side.

For a vector of diagonal velocities the outgoing operation before
reordering is the reflection
\begin{equation}\label{e:reflection}
 \mathsf S_1 v=v-2v_1(1,-1,-1)^t,\qquad
 \mathsf S_1^t \mathsf G\mathsf S_1=\mathsf G,\qquad
 \mathsf G=I-\one\one^t,\quad \one=(1,1,1)^t .
\end{equation}
The new positive velocity is $p(1-g)$. Ordering the two negative
ones gives the map
\begin{equation}\label{e:map}
 F(u)=
 \begin{cases}
  u-1,&u>2,\\
  (u-1)^{-1},&1<u<2 .
 \end{cases}
\end{equation}
Successive subtractions through the first inversion form an era.
Starting at an irrational $y>1$, the lengths of the eras are its
continued fraction digits, including the integer part. A main
issue below is to find such a $y$ given a solution in which
\eqref{e:pulse} is only approximate.

\subsection{Two real cuts}

Use the complex trace free Weyl operator $\cW$ on self-dual
two-forms, normalized as electric plus $i$ times magnetic part in
an orthonormal frame. Changing orientation conjugates the operator.
We use the observer independent quantities
\begin{equation}\label{e:read}
  \II=\tr\cW^2,\qquad
  \SI=\frac{6(\tr\cW^3)^2}{(\tr\cW^2)^3}.
\end{equation}
Call a transverse crossing by the speciality index $\SI$ of
$(-\infty,0)$ a \emph{passage}, and a transverse crossing of
$(1,\infty)$ an \emph{ending}. Endings separate eras.
Here and below a polynomial bound in
\begin{equation}\label{e:V}
 V(u)=2+u+(u-1)^{-1}+|u-2|^{-1}
\end{equation}
allows $u$ to tend to either end of either branch.

\begin{lemma}\label{l:read}
On \eqref{e:pulse} there is one passage. It is followed by
one ending if $1<u<2$ and none if $u>2$. Their values are
respectively
\begin{equation}\label{e:readings}
   -\frac{27u^4}{4(u^2-1)^3},\qquad
    \frac{27u^2}{4(u^2-1)^3}.
\end{equation}
The count holds on any interval containing $|z|\le C\log V$ for
a sufficiently large absolute $C$. It persists under $C^1_z$
errors of size $\ep\le 1/P(V)$ in $N^2\cW$ in normalized time.
The errors in the phases and values are at most $P(V)\ep$ and
$P(V)^{-1}\le |N^4\II|\le P(V)$, increasing the polynomial if
necessary. For a Kasner interval with the same accuracy there are
no crossings and the bounds for $\II$ still hold.
\end{lemma}

\begin{proof}
By Gauss and Codazzi the two parts of $N^2\cW$ in the model are
\[
 (\tr k)k-k^2+\tfrac12c^2 J_1,\qquad
 \tfrac c2\diag(k_2+k_3-2k_1,k_1-k_3,k_1-k_2)
\]
up to the magnetic sign. For example the first component of the
curl uses $\Gamma_{231}=c/2$ and $\Gamma_{321}=-c/2$.
With $\omega=x-i\sech z$ the second and third eigenvalues are
$\omega(\omega-u)$ and $\omega(\omega-g)$ up to conjugation.
Their ratio and the index are therefore
\begin{equation}\label{e:ratio}
 r=-u(\tanh v+i\sech v),\qquad
 v=z-\log\frac{u+1}{u-1},\qquad
 \SI=\frac{27r^2(1+r)^2}{4(1+r+r^2)^3}.
\end{equation}
There is a convenient way to count the crossings that is insensitive
to a small error in an almost real eigenvalue. For any such ratio
put $X=|r|^2$, $Y=|1+r|^2$, $D_0=|1+r+r^2|^2$. Expansion gives
\begin{equation}\label{e:ties}
 \begin{aligned}
 2D_0&=(X-Y)^2+(X-1)^2+(Y-1)^2,\\
 4D_0^3\Im\SI&=27\Im r\,(X-Y)(X-1)(Y-1)(XY+X+Y).
 \end{aligned}
\end{equation}
Real eigenvalue ratios give $\SI\in[0,1]$, by the discriminant
of the trace free cubic. In a tie of two moduli we can scale the
pair to $e^{\pm i\theta}$. If the remaining modulus is $b$,
then $\SI=27b^2/(4(b^2-1)^3)$. In the model $X=u^2$ and
$Y=1+u^2-2u\tanh v$ decreases. The tie $Y=X$ occurs at
$\tanh v=1/(2u)$, followed for $u<2$ by $Y=1$ at $\tanh v=u/2$.
This gives \eqref{e:readings}.

The denominating eigenvalue has modulus at least $1-g$.
The three gaps divided by its modulus are $|r-1|,|2+r|,|1+2r|$,
bounded below by $1/V$. Also $2D_0\ge(u^2-1)^2$.
Simple root estimates thus give $C^1$ errors bounded by
$P(V)\ep$ in the ratio. Outside $|z|\le C\log V$ the squared
moduli have inverse polynomial separations by their endpoint
values. Inside, $|Y'|$ in the phase variable and $|\Im r|$ have
inverse polynomial lower bounds. Equations \eqref{e:ties} now
prove the assertion, including transversality. The Kasner case
uses the incoming endpoint. Finally $N^4\II$ is twice the square
of the denominating eigenvalue times $1+r+r^2$.
\end{proof}

In applying the lemma it suffices to approximate $W$ in the
transported frame and to bound its first two optical derivatives.
Indeed the electric and magnetic parts are quadratic expressions
in $W$ plus terms linear in $DW$ by Gauss and Codazzi. A derivative
along a causal path parametrized by harmonic time is
$\partial_t+v^iD_i$, $|v|\le1$. Equations
\eqref{e:transport} and \eqref{e:sym} give the required derivative
of the matrix with a polynomial loss.
\section{Two observables on a spatial segment}\label{s:segment}

Near a flat Kasner point the distance that light can
travel in one direction may remain appreciable as the
other two optical lengths become small. We retain the
spatial dependence along an entire segment in this
direction. Up to errors of second transverse order the
equations have the integrable structure of the hyperbolic
Ernst equation. For background on the spectral parameter
in that problem see \cite{LM}. We will use a unitary
matrix on a real interval, with a centring condition
that keeps the spatial label fixed.

\subsection{Transport of a transverse plane}

Choose one optical axis $\iota$. Rotate the frame to
keep the plane of the other two axes fixed in the
spatial labels. Let $O$ be the rotation from the Fermi
axes, using $\Omega$ now for its angular velocity.
With primes in harmonic time the rule is
\begin{equation}\label{e:common-rotation}
 X=OD,\qquad K=O k O^t,\qquad O'=\Omega O,\qquad
       \Omega_{ij}=(\one_{\{j=\iota\}}-\one_{\{i=\iota\}})K_{ij}.
\end{equation}
The absence of a component along $X_\iota$ in the
time derivative of each other row follows from
\eqref{e:transport}. We also allow $\iota=0$, which
keeps $O$ constant. At a change of $\iota$ we keep
$O$ continuous.

We distinguish a longitudinal axis numbered three.
Usually $\iota=3$. Keeping the two choices separate
will let us estimate a transverse derivative even
after a change of slow direction. Below $a,b=1,2$,
and $X=X_3$ when used as a single derivative. Put
\begin{equation}\label{e:transverse}
 \begin{gathered}
 K=\begin{pmatrix}H&v\\v^t&l\end{pmatrix},\qquad
 \Omega=\begin{pmatrix}J&\chi v\\-(\chi v)^t&0\end{pmatrix},\qquad
 \chi_{ab}=\delta_{ab}(\one_{\{\iota=3\}}-\one_{\{\iota=a\}}),\\
 P=H-(\tr k)I-J,\quad c=-\tr H,\quad
 R=(I-\chi)v,\quad S=(I+\chi)v,\\
 X_a'=-P_{ab}X_b-R_a X,\qquad X'=-cX-S_bX_b .
 \end{gathered}
\end{equation}
For variations of this rotation put $\omega=(\delta O)O^t$.
Then
\begin{equation}\label{e:segment-rotation}
        \omega'=[\Omega,\omega]+\delta\Omega,\qquad
           \delta K=[\omega,K]+O\,\delta k\, O^t .
\end{equation}
For $\iota=3$ this gives the self coefficient $lI-H$ on
$\omega_{\perp3}$, with all other homogeneous terms bounded
by $C|v||\omega|$.

Use the actual brackets of this moving frame and lapse derivatives,
\[
 [X_1,X_2]=r_b X_b+Z X,\qquad
 [X_a,X]=M_{ab}X_b+\zeta_a X,\qquad
        \alpha_i=X_i\log N .
\]
Here $r$ is a row, $Z_{12}=-Z_{21}=Z$, $Z_{aa}=0$.
Differentiation of these identities gives
\begin{equation}\label{e:plane-eq}
 \begin{aligned}
 v'&=Jv+(lI-H)\chi v+(O k' O^t)_{\perp3},\\
 \alpha_a'&=-P_{ab}\alpha_b-R_a\alpha_3+X_a\tr k,\\
 r'&=-(\tr P)r+rP+ZS^t+X_2 P_{1\cdot}-X_1 P_{2\cdot}
                                     +R_1 M_{2\cdot}-R_2 M_{1\cdot},\\
 Z'&=2l Z+r R+R_1\zeta_2-R_2\zeta_1+X_2 R_1-X_1 R_2,\\
 \zeta_a'&=-P_{ab}\zeta_b-X_a c-S_b Z_{ab}+M_{ab}R_b+X R_a .
 \end{aligned}
\end{equation}
The last longitudinal derivative is important when the slow
axis changes. The momentum equation \eqref{e:constraints} in
this frame gives
\begin{equation}\label{e:plane-mom}
 X v_a=-X_b(H_{ba}-\delta_{ba}\tr k)
              +(H-lI)_{ab}\zeta_b+C_a(\alpha_\perp,r)+E_a .
\end{equation}
Here $C_a$ is linear with coefficients depending on $K$, and
$E_a$ is a sum of $v$ times connection coefficients or
$\alpha_3$. Indeed the terms
$\Gamma_{33b}H_{ba}+\Gamma_{3a3}l$ give
$(H-lI)_{ab}(\zeta_b-\alpha_b)$ and the all-transverse
connection uses just $r,\alpha_\perp$. At $K=-e_\iota e_\iota^t$,
$\iota\ne0$, the coefficient of $\zeta$ becomes
\[
                  -P+(I-\chi)(H-lI).
\]
It is $-I$ for $\iota=3$, and for $\iota=1,2$ it has entry
$-2$ along $\iota$ and $-1$ in the other direction. The
corresponding diagonal rates of $v$ are $-1,-1$ or $-1,0$.
Thus a new slow direction does not amplify a previously
controlled tilt.

We group the terms by their number of transverse
derivatives, up to an arbitrary integer $p\ge2$.
In the following arrays all transverse words of the specified
length are included. Put
\begin{equation}\label{e:layers}
 \begin{gathered}
  Y_1=(v,\alpha_\perp,r,\zeta,Z),\\
  \mathcal L_j=\left(X_\perp^j(W,O),\ X_\perp^{j-1}Y_1,\
                    X_\perp^{j-2} Z\ \text{if }j\ge2\right),
                                  \qquad 1\le j\le p .
 \end{gathered}
\end{equation}
Twist $Z$ is thus estimated both once and twice. We call $j$
the transverse order. The external derivatives on an array are
full $D$ words.

\subsection{Area and shear without a symmetry assumption}

Use \eqref{e:transverse} in the current units,
writing $t$ for time. Recall $c=-\tr H$. Define
\begin{equation}\label{e:areas}
 \begin{aligned}
 \mathsf V&=M^t+\alpha_3 I=\mathsf S+\mathsf K,\quad
    \mathsf S^t=\mathsf S,\quad\mathsf K^t=-\mathsf K,\qquad
                       d=\tr\mathsf S=\Div_\mu X,\\
 \mathsf P&=-\operatorname{tf} H,\qquad
 \mathsf R=-\operatorname{tf}\mathsf S,\qquad
 \mathsf Q_t=-J,\qquad \mathsf Q_x=-\mathsf K .
 \end{aligned}
\end{equation}
Here $\operatorname{tf}$ subtracts half the two-dimensional
trace times the identity, $\mu$ is the harmonic density,
and $d$ denotes the divergence only in the segment calculation.
Indeed $\mathsf V_{ba}=\bar c_{a3b}$ for the physical brackets
in this rotating frame. Write
$\nabla_t=\partial_t+[\mathsf Q_t,\cdot]$,
$\nabla_x=X+[\mathsf Q_x,\cdot]$. We use $\mathcal R_2$
for errors bounded, on a region with the required fixed
derivative bounds, by a constant times
\begin{equation}\label{e:R2}
    \sup|\mathcal L_2|_{D,1}+
                       \big(\sup|\mathcal L_1|_{D,2}\big)^2 .
\end{equation}
For the local calculations in this section take $V\ge2$
to bound the optical derivatives of $W,O$ through the
orders in use. Here and below $P(V)$ denotes a polynomial
bound which may increase with the number of derivatives.

\begin{lemma}\label{l:currents}
In the notation \eqref{e:areas},
\begin{equation}\label{e:area-wave}
 \begin{aligned}
       c'&=-X d-d^2+\mathcal R_2,\qquad
       d'=-X c-cd+\mathcal R_2,\\
  \mathsf Q_x'-X\mathsf Q_t+c\mathsf Q_x+
       [\mathsf Q_t,\mathsf Q_x]+[\mathsf P,\mathsf R]
           &=\mathcal R_2,\\
  \nabla_t\mathsf R-\nabla_x\mathsf P+c\mathsf R
           &=\mathcal R_2,\qquad
  \nabla_t\mathsf P-\nabla_x\mathsf R-d\mathsf R=\mathcal R_2 .
 \end{aligned}
\end{equation}
For the six fields on the left, denoted together by $F$,
$|X_\perp F|\le C|\mathcal L_1|_{D,1}$.
\end{lemma}

\begin{proof}
Use $P_*=H-(\tr k)I-J$ for the matrix called $P$ in
\eqref{e:transverse}. Differentiating $[X_a,X]$ gives
\[
 M'=-P_* M+M P_*-c M+X P_*+\mathcal R_2 .
\]
The omitted terms are $-X_a S_b+\zeta_a S_b-S_h[X_a,X_h]^b$
with $S=(I+\chi)v$ and $h=1,2$. Since
$\alpha_3'=-c\alpha_3-S_b\alpha_b+X\tr k$, we get
\begin{equation}\label{e:Vprime}
      \mathsf V'=X(H+J)+[H+J,\mathsf V]-c\mathsf V+\mathcal R_2 .
\end{equation}
For the velocity equation the moving connection satisfies
\[
 \bar\Gamma_{a3b}=\mathsf S_{ab}-Z_{ab}/2,\quad
 \bar\Gamma_{3ab}=\mathsf K_{ab}-Z_{ab}/2,\quad
 \bar\Gamma_{ab3}=-\bar\Gamma_{a3b}.
\]
The all-transverse connection and $\bar\Gamma_{33a}$ are of
first transverse order with transverse derivatives of second
order. In \eqref{e:R} the two contractions are
\[
 \begin{aligned}
 \bar{\mathcal R}_{3ab3}
    &=(-X\mathsf S+\alpha_3\mathsf S+
         [\mathsf K,\mathsf S]-\mathsf S^2)_{ab}+\mathcal R_2,\\
 \sum_{h=1,2}\bar{\mathcal R}_{habh}
    &=(-d\mathsf S+\mathsf S^2)_{ab}+\mathcal R_2 .
 \end{aligned}
\]
The first line retains the products
$-\mathsf S\mathsf K-(\mathsf S-\mathsf K)\mathsf S$, the
second the sum of
$\bar\Gamma_{ab3}\bar\Gamma_{h3h}
 -\bar\Gamma_{hb3}\bar\Gamma_{a3h}$. Here $X Z$ too is of
second order by \eqref{e:layers}. The lapse Hessian leaves
$\alpha_3\mathsf S$ and the rotation contributes $[J,H]$
up to products of $v$. Consequently
\[
          H'=X\mathsf S-[\mathsf K,\mathsf S]+d\mathsf S+
                                        [J,H]+\mathcal R_2 .
\]
Taking traces, skew and trace free symmetric parts here and
in \eqref{e:Vprime} proves the equations. The transverse bound
follows since $F$ uses only $W,O$ and one derivative of $O$.
Commute the transverse letter past $X$ by
$[X_a,X]=M_{ab}X_b+\zeta_a X$.
\end{proof}

\subsection{The interval and its centre}

Assume $c-|d|\ge\sigma>0$ with $1/V\le\sigma\le1$,
on a neighbourhood containing the flows below.
It suffices to have optical length $2/\sigma$
on each side along the integral curve of $X$,
with an open margin.

On the product with the interval $0\le s\le\pi$ put
$z=\cos s$, $a_s=\sin s$. Define
\begin{equation}\label{e:segment}
 \begin{gathered}
   \Delta=c-zd,\qquad p=-a_s/\Delta,\qquad q=(d-zc)/\Delta,
    \qquad Z_s=\partial_s+pX,\quad Z_t=\partial_t+qX,\\
   B_s=p\mathsf Q_x+i(\mathsf P+z\mathsf R)/\Delta,\qquad
   B_t=\mathsf Q_t+q\mathsf Q_x-i a_s(d\mathsf P+c\mathsf R)/\Delta .
 \end{gathered}
\end{equation}
The matrices are in $\mathfrak{su}(2)$ and $B_t$ is real
skew at both ends. Follow the $Z_s$ curve at fixed $t$
through $(\theta,x)$ over the whole interval. It lies on a
single $X$ line and has spatial length at most $2/\sigma$.
Denote averaging along it with measure $\dd s/\pi$ by
brackets $\langle\cdot\rangle$. Solve along this curve
\begin{equation}\label{e:segment-ode}
 \rho_s=p d\rho,\qquad w_s=p\rho,\qquad
 (\rho,w)(\theta)=(1,0),\qquad U_s=-B_s U,\quad U(0)=I_2 .
\end{equation}
Here the subscripts on the unknowns are ordinary derivatives.
As functions of the base point and base angle put
\begin{equation}\label{e:observables}
     I=\langle w\rangle,\qquad A_*=\langle\Delta^{-1}\rangle,
       \qquad J_*=\tfrac12\tr(U(\pi)U(\pi)^t).
\end{equation}
The transpose is ordinary transpose. The trace is real in
$[-2,2]$ by unitarity and determinant one.

There is a unique angle $\theta_*$ with $I=0$. In fact
\begin{equation}\label{e:anchor}
 (\partial_\theta+p X)I=-p(1+d I),\qquad
 \partial_\theta I=\sin\theta\, A_*,\qquad
                         1+d I+X I=\Delta A_* .
\end{equation}
The first identity changes the base along the same curve.
For the second take a flow parameter $l$ with $X=\partial_l$
and $l=0$ at $x$. On that line choose $r_l=d r$,
$r(0)=1$, $y_l=r$, $\xi_l=c r$. Along the curve
$\xi-r\cos s$ is constant, $\rho=r$ and $w=y-y(0)$.
At fixed $s$ the derivative of $y$ with respect to this
constant is $\Delta^{-1}$. At the base the derivative of
the constant with respect to $\theta$ is $\sin\theta$,
proving the formula. The last identity follows by elimination.
These arguments work on the parametrized line even if it
returns to the same spatial point. We have $I(0)<0<I(\pi)$
since $p<0$ in the interior. At the zero both $\sin\theta_*$
and $\partial_\theta I$ have inverse polynomial bounds.
Indeed integrating from either endpoint over length
$\sqrt{\sigma}/(1+\sup |d|)$ keeps $\rho$ bounded below
and gives an inverse polynomial lower bound for the absolute
endpoint average. Use $A_*\le1/\sigma$ in \eqref{e:anchor}.

Define the two observables
\begin{equation}\label{e:centred}
              (\mathcal C,\mathcal J)=(A_*^{-1},J_*)|_{\theta_*}.
\end{equation}
A rotation $L$ of the transverse frame conjugates
$\mathsf P,\mathsf R$ and adds $-(\partial_t L)L^t,-(X L)L^t$
to the conjugated $\mathsf Q_t,\mathsf Q_x$, respectively.
Thus $U(\pi)$ is multiplied by real orthogonal matrices at
its ends and both observables are unchanged. Reversing $X$
replaces $s$ by $\pi-s$ and $w$ by $-w$, and takes the
complex conjugate of the inverse transport, again preserving
the two numbers. Under a change of time unit $\mathcal C$
has velocity degree one and $\mathcal J$ is unchanged.

\subsection{Conservation at a fixed spatial label}

\begin{proposition}\label{p:segment}
Along a fixed label, with the hypotheses above,
\begin{equation}\label{e:segment-bound}
 \begin{aligned}
 |(\mathcal C,\mathcal J)'|
       &\le e^{P(V)}
        \left(\sup|\mathcal L_2|_{D,1}
                    +(\sup|\mathcal L_1|_{D,2})^2\right),\\
          |(\mathcal C,\mathcal J)|_{D,j}&\le e^{P(V)} .
 \end{aligned}
\end{equation}
The suprema may be taken over the centred segment.
For the second estimate take the bounds on $W,O$
through order $j+2$.
When the transverse errors vanish, the two observables are
exactly conserved through arbitrary changes along the line.
\end{proposition}

\begin{proof}
First, \eqref{e:area-wave} implies
\begin{equation}\label{e:lax}
 \begin{aligned}
 [Z_t,Z_s]&=\mathcal R_2 X-p S_a X_a,\\
 Z_t B_s-Z_s B_t+[B_t,B_s]&=\mathcal R_2,\\
 Z_t(\Delta^{-1})-Z_s(-a_s d/\Delta)&=\mathcal R_2 .
 \end{aligned}
\end{equation}
In the first line the longitudinal coefficient is
$Z_t p-cp-Z_s q$. For details of the second line let $A,B$
be the coefficient rows of $B_t,B_s$ on
$(\mathsf Q_t,\mathsf Q_x,\mathsf P,\mathsf R)$ with indices
$0,1,2,3$. Substitution gives the undifferentiated coefficients
\[
 Z_t B-Z_s A+(0,-c B_1,0,d B_2-c B_3)=\mathcal R_2
\]
by the first two scalar equations, including the last line
of \eqref{e:lax} in component two. The derivative row is
$qB-pA+(B_1,0,B_3,B_2)=0$. In order $01,23,02,13,03,12$
the commutator coefficients from the evolution are
$(-B_1,-B_1,-B_2,B_2,-B_3,B_3)$, cancelling $A\wedge B$.

For a field in \eqref{e:segment}, differentiation of its
values along the interval by $Z_t$ at the base agrees with
evaluation of $Z_t$ along the interval up to $\mathcal R_2$.
Indeed the difference between the transported base vector
and the pointwise vector starts at zero and is the integral
of the transported commutator in \eqref{e:lax}, up to sign.
Along the interval a transverse vector $X_a$ propagates with
bounded transverse coefficients and with longitudinal
coefficient bounded by $C\sup|\mathcal L_1|_{D,1}$. This
follows from
\[
       [X_a,pX]=p M_{ab}X_b+(p\zeta_a+X_a p)X,\qquad
       [X,pX]=(X p)X .
\]
Since $S_a$ is of first order and the transverse derivatives
of the fields have the first order bound of Lemma~\ref{l:currents},
this proves the assertion. All constants here and below can
be taken at most $\exp P(V)$ by ordinary differential
inequalities on $[0,\pi]$. Commuting the flow with any fixed
number of spatial derivatives gives that same type of bound,
using the bracket coefficients and the lower bound for
$\Delta$. This also proves the separate derivative assertion
by implicit differentiation of the zero in \eqref{e:anchor}.

Write a dot for $Z_t$ at the base with fixed $\theta$.
The last line of \eqref{e:lax} gives $\dot A_*=\mathcal R_2$
by integration, since $a_s$ vanishes at the endpoints.
The matrix equation gives
$\dot U(\pi)=-B_t(\pi)U(\pi)+U(\pi)B_t(0)+\mathcal R_2$
by variation of constants. Thus $\dot J_*=\mathcal R_2$.

It remains to follow the centre. Set $b_0=-c+qd$.
The area equations give $Z_t(pd)=Z_s b_0+\mathcal R_2$.
Differentiating the first two integrals in
\eqref{e:segment-ode} therefore gives
\[
 \dot\rho(s)=\rho(s)(b_0(s)-b_0(\theta))+\mathcal R_2,\qquad
 \dot w(s)=\rho(s)q(s)-q(\theta)-b_0(\theta)w(s)+\mathcal R_2 .
\]
For the second equality use $Z_t p=cp+Z_s q+\mathcal R_2$.
Now $\rho q=-\partial_s(\rho\sin s)$ exactly, so averaging
gives $\dot I=-q-b_0 I+\mathcal R_2$. At the zero,
\eqref{e:anchor} yields
\[
      0=(\partial_t+\theta_*'\partial_\theta)I
         =-(q+p\theta_*')(1+X I)+\mathcal R_2,\qquad
                    1+X I=\Delta A_* .
\]
The last factor is bounded below by an inverse polynomial.
Thus $q+p\theta_*'=\mathcal R_2$. Both $A_*,J_*$ are constant
under change of base along $Z_s$. Their derivatives at the
moving angle and fixed spatial point consequently equal
$\mathcal R_2$, giving \eqref{e:segment-bound}.
\end{proof}
\section{The equations with one or two spacelike symmetries}
\label{s:reductions}

We use exact solutions with symmetry to follow the
propagation of the gravitational field in the direction
along which the optical scale stays large. We give the
normalizations since a change of time or of transverse
frame affects the reading of the area and shear.

\subsection{Two commuting fields}

Use the local metric
\[
 e^{(L+\tau)/2}(-e^{-2\tau}\dd\tau^2+\dd x^2)
 +e^{-\tau}\{e^P(\dd y+Q\dd z)^2+e^{-P}\dd z^2\}.
\]
With $\partial=e^{-\tau}\partial_x$ put
$(V,W,X,Y)=(P_\tau,e^P Q_\tau,\partial P,e^P\partial Q)$,
here using $W$ for a scalar. The vacuum equations read
\[
 \begin{array}{ll}
 V_\tau=\partial X+W^2-Y^2,& W_\tau=\partial Y-VW+XY,\\
 X_\tau=\partial V-X,& Y_\tau=\partial W+(V-1)Y-XW,\\
 L_\tau=-V^2-W^2-X^2-Y^2,&\partial L=-2(VX+WY).
 \end{array}
\]
A useful transformation combines two operations
\cite{RW,Lim}. Write $\widehat P,\widehat Q$ for
the result of inverting $Q+i e^{-P}$ by negative
reciprocal. Follow this by the Ernst transformation
\[
 P^+=\tau-\widehat P,\qquad
 Q^+_\tau=-e^{2(\widehat P-\tau)}\widehat Q_x,\qquad
 Q^+_x=-e^{2\widehat P}\widehat Q_\tau .
\]
The first step preserves the target metric. The two
derivatives in the second are compatible by the equation
for $\widehat Q$, and substitution gives the same system.
For $f=e^P Q$, let $c_f=(f^2-1)/(1+f^2)$,
$s_f=2f/(1+f^2)$. The iteration is
\begin{equation}\label{e:gowdy}
 \begin{aligned}
 (V,W,X,Y)^+&=(1-c_fV-s_fW,s_fX-c_fY,-c_fX-s_fY,s_fV-c_fW),\\
 \partial_\tau f(\tau,0)&=V f+W,\qquad
                    \partial_r f=X f+Y,\qquad r=e^\tau x .
 \end{aligned}
\end{equation}

In harmonic time $t$ with $\tau=gt$, $g>0$ constant,
the lapse is $g e^{(L+\tau)/4-\tau}$.
In the upper triangular coframe in order $y,z,x$,
\[
 k=\frac g2\begin{pmatrix}V-1&W&0\\W&-1-V&0\\0&0&(1+L_\tau)/2\end{pmatrix},
 \qquad B=g\begin{pmatrix}Y&-X/2&0\\-X/2&0&0\\0&0&0\end{pmatrix},
 \qquad D_3=g\partial .
\]
The frame rotation rate in the first plane is $g W/2$.

\subsection{One spacelike field}

With fibre coordinate $\xi$ and cyclic base
coordinates $\zeta,\chi$ for the orientation $y,z,x$, use
\[
 \g=\lambda(\dd\xi+\alpha)^2+\lambda^{-1}h,\qquad
 h=-H^2\dd t^2+h_{ij}\dd x^i\dd x^j,\quad
 H^2=\det(h_{ij}),\quad S^{ij}=H^2 h^{ij}.
\]
The twist equation $\dd\alpha=\lambda^{-2}*_h\dd\omega$
is
\begin{equation}\label{e:twist-invert}
 \omega_t=\lambda^2(\partial_\chi\alpha_\zeta-\partial_\zeta\alpha_\chi),
 \quad
 (\alpha_{\zeta,t},\alpha_{\chi,t})
   =\lambda^{-2}(S^{\chi j}\omega_j,-S^{\zeta j}\omega_j).
\end{equation}
Keep $h$ and replace $\omega+i\lambda$ by its negative
reciprocal. The reduced equations are the wave map to
$(\dd\lambda^2+\dd\omega^2)/\lambda^2$ coupled to $h$
with Ricci tensor half the pullback metric \cite{BM}.
Thus the new form is recovered by the same closed
equation, locally with zero time component.

\readingpart{An infinite sequence for every datum in a Sobolev open set}
\contentspart{The velocity at a shear reversal}
\section{A common endpoint at high Gowdy velocity}\label{s:gowdy-ends}

The limiting speed can jump at a Gowdy spike. We show
that any such jump requires nearby speeds below one.
For $P=v\tau+O(1)$ with uniform remainder and $v>1$,
Chae and Chru\'sciel prove asymptotic polarization, the
constancy of $Q_\infty$ \cite[Proposition~3.1]{CCG}.
Our criterion uses the pointwise speed alone.
It applies also to a map on the line periodic up to a
target isometry, as occurs on following a closed spatial
direction in a varying transverse basis.

\begin{theorem}\label{t:gowdy-ends}
Let $(P,Q)$ solve the first four Gowdy equations of
Section~\ref{s:reductions} on $[\tau_0,\infty)\times I$
for an open interval $I$, with regularity $C^N$, $N\ge6$.
Suppose that
\[
 v(x)=\lim_{\tau\to\infty}(V^2+W^2)^{1/2}\ge1
 \quad\text{on a dense subset of } I .
\]
Then $Q+i e^{-P}$ tends to a single point of
$\RR\cup\{\infty\}$ on $I$. In any fixed chart making
this point finite, the limits
\[
 P-v\tau\longrightarrow\phi,\qquad e^P(Q-q)\longrightarrow0,
 \qquad (V,W,X,Y)\longrightarrow(v,0,0,0)
\]
hold uniformly on compact subintervals, with
$v,\phi\in C^{N-4}(I)$ and $q$ constant. In particular any
target isometry realizing a period must fix this point.

On intervals with $v\le M$, $N\ge k+M+5$, $k,M\ge1$
integers, the limits of $P-v\tau,P_\tau,Q,e^{2P}Q_\tau$
exist exponentially in $C^k$ on compact subintervals.
\end{theorem}

The proof lowers the speed at a chosen label, following the
transformations of Rendall and Weaver \cite{RW}. On returning
to the given solution, cancellations in the intervening
transformations could leave a different high speed on nearby
intervals. A polynomial transport equation detects such a
cancellation. Its singular exponent at the reduced speed
is strictly less than one.

\subsection{Reduction at one label}

We recall the velocity and low speed estimates
\cite{RingG,CCG}, giving details to keep track of finite
regularity. Write $D=e^{-\tau}\partial_x$, $U=(V,W)$,
$J=(X,Y)$ in the orthonormal target frame. On shrinking
intervals with ends moving inwards at speed $e^{-\tau}$,
the maximum of $|U\pm J|$ over both signs is nonincreasing.
Indeed the covariant equations are
\[
  \nabla_\tau U=\nabla_D J,\qquad
  \nabla_\tau J=\nabla_D U-J .
\]
All available optical derivatives stay bounded. Commuting
$\nabla_D^i$ into the equations along
$\partial_\tau\mp D$ gives diagonal $-i-1/2$ and coupling
$1/2$ for the two signs, with bounded lower orders by
$[\nabla_\tau,\nabla_D]=-\nabla_D+R(U,J)$.

Put $E=(|U|^2+|J|^2)/2$, $F=U\cdot J$. On
$x=x_*+e^{-\tau}s$ average in $s$ with probability measure
$\dd s/(\pi\sqrt{1-s^2})$ on $(-1,1)$. Since
$E_\tau=DF-|J|^2$ and $F_\tau=DE-F$,
\[
       \frac{\dd}{\dd\tau}\langle E+sF\rangle
                    =-\langle |J|^2\rangle .
\]
Every limit under time translation in $(\tau,s)$ thus has
$J=0$ and $\nabla_D U=0$. Compactness in $C^1$ up to
$|s|=1$ follows from the derivative bounds and the equations.
Hence $|U|\to v(x_*)$ uniformly on this cone, and $v^2/2$
is the decreasing limit of continuous averages in $x_*$.
In particular $v\ge1$ everywhere under the hypotheses of
the theorem. At the centre $V_\tau=v^2-V^2+o(1)$ gives
$V\to\pm v$, $W\to0$, with the same limits on the cone.
For $v>0$ the positive sign gives a finite limit of $Q$
by integration. The negative sign gives endpoint $\infty$
and $e^P Q\to0$ by \eqref{e:gowdy}.

Use the current matrices
\[
 H=e^P\begin{pmatrix}1&Q\\Q&Q^2+e^{-2P}\end{pmatrix},
 \quad A=H^{-1}H_\tau,\quad B=H^{-1}H_x,\qquad
 A_\tau=e^{-2\tau} B_x .
\]
For a solution with $0\le V(\infty,x_*)=v(x_*)<1$, we
need a limit $A_\infty$ on a neighbourhood of $x_*$.
In the positive speed case we also use the expansions
\[
  P-h\tau\to\phi,\qquad V\to h,\qquad Q\to q,\qquad
                  R=e^{2P}Q_\tau\to r ,
\]
with $q$ allowed to vary. The errors here and for $A$ are
exponentially small locally in $C^{N-4}$.

If $V\to v(x_*)>0$, choose a late cone section where
$V\pm X$ are close to $v(x_*)$ and $W\pm Y$ small.
Enlarge it slightly by continuity so the shrinking intervals
contain a fixed neighbourhood. The equations for $W\pm Y$
have diagonal $-1/2$ and coupling $1/2-V\mp X$, of modulus
below $1/2$ by a fixed margin. Thus these variables decay
exponentially, keeping $V\pm X$ close by the integrable
forcing $W^2-Y^2$. The same bounds, with boundedness in
place of closeness, hold through $N-2$ ordinary spatial
derivatives. Indeed at each order the suprema $a,b$ for
the differentiated pairs $V\pm X,W\pm Y$ satisfy the
upper differential bounds
\[
 a'\le C e^{-\eta\tau}(1+b),\qquad
 b'\le-\eta b+C e^{-\eta\tau}(1+a)
\]
for some $\eta>0$ by induction. First bound $a+b$, then
integrate for $b$. Now $X_\tau+X=DV$ gives decay of $X$,
and integration gives the expansions for $V,P,Q$. For
$R=e^{2P}Q_\tau$ use $R_\tau=e^{-2\tau}(e^{2P}Q_x)_x$
and $0<h<1$. These expansions give $A_\infty$ throughout
the neighbourhood.

If $v(x_*)=0$, make $|U\pm J|\le\ep$ in the same way.
Ordinary derivatives through $N-2$ grow at most like
$C e^{C_N\ep\tau}$, since the linear part is nonexpanding
and the highest derivatives in the quadratic terms have
coefficients $O(\ep)$. This bound persists for $e^{\pm P},Q$
and their derivatives by integration, increasing $C_N$.
Taking $\ep$ sufficiently small yields in $C^{N-4}$
\[
 A=A_\infty+O(e^{-7\tau/4}),\qquad
 H=\bar H e^{\tau A_\infty}+O(e^{-3\tau/2}).
\]
Indeed integrate the equations for $A$ and
$H e^{-\tau A_\infty}$. The eigenvalues of $A_\infty$ are
$\pm v$, so $e^{\pm\tau A_\infty}$ has norm bounded by
$C(1+\tau)e^{\ep\tau}$ by $A_\infty^2=v^2\id$.
Differentiating by variation of constants gives the same
estimate with higher polynomial powers. Since $HA$ is
symmetric, moving half of $e^{-\tau A_\infty}$ to the
left as a transpose changes the product by $o(1)$ by
the same formula. Thus $\bar H$ is positive definite of
determinant one and $\bar H A_\infty$ is symmetric. In
particular $A_\infty=0$ wherever $v=0$.

\subsection{Returning from low speed}

Fix $x_*$ for the given solution. Choose a chart whose
infinite endpoint avoids the endpoint there and every
endpoint constant on an open interval. The latter set is
countable. Number the given solution $m=\lfloor v(x_*)\rfloor$.
Apply the inverse of \eqref{e:gowdy} successively down to
solution zero, using the Ernst transformation followed
by inversion. At $x_*$ the solutions so obtained satisfy
\[
 V_j\to h_j^*=v(x_*)-m+j\quad (0\le j\le m),\qquad
 e^{P_j}Q_j\to0\quad (j<m,\ h_j^*>0).
\]
Indeed the Ernst step from $j+1$ gives $V\to-h_j^*$ and $W\to0$,
so for $h_j^*>0$ inversion reverses the sign and preserves
the vanishing of $e^P Q$. At speed zero both components
remain small. Work on a connected neighbourhood where
solution zero has the estimates just proved and $v_0<1$.

Write
\[
 A_{0,\infty}=\begin{pmatrix}a_0&b_0\\r_0&-a_0\end{pmatrix}.
\]
We record the consequence of $b_0=0$ on this neighbourhood.
If $h_0^*>0$, then $q_0(x_*)=0$, so
$b_0=q_0(2h_0-q_0r_0)=0$ forces $q_0=0$ nearby.
For any positive slope $h$ with the above expansions,
integration gives
\[
                  e^{2P}(Q-q)\longrightarrow-r/(2h)
\]
with the same orders of convergence. Thus for $q_0=0$
inversion gives expansions with slope $-a_0$, using also
$(e^{2P}Q)_\tau=2Ve^{2P}Q+R$.
If $h_0^*=0$, inversion gives
$\widehat R_0=-(A_0)_{12}=O(e^{-7\tau/4})$. By the slow
growth bounds $\widehat Q_{0,\tau}$ decays exponentially
and $\widehat V_0=-(A_0)_{11}+\widehat Q_0\widehat R_0$
converges exponentially to $-a_0$, again giving the
expansions. In either case the Ernst step gives
\begin{equation}\label{e:gowdy-first}
              V_1\to1+a_0>0,\qquad P_1-(1+a_0)\tau\to\phi_1
\end{equation}
exponentially in $C^{N-4}$. Since $R_1=-\widehat Q_{0,x}$
and $Q_{1,x}=(A_0)_{12}$, the other two expansions hold
in $C^{N-5}$, with constant $q_1$.

For $m=1$ the required $b_0=0$ follows directly.
Shrink the neighbourhood so that $|U_0|<1$ uniformly
at late times by the cone bound. Thus $V_1$ has positive
limit. Wherever $v>1$, $Q_{1,x}=e^{\tau-P_1}Y_1\to0$.
At $v=1$ the inverse transformation gives $v_0=0$, so
$A_{0,\infty}=0$. This proves the result locally for
$v(x_*)<2$, including exponential decay of $Y_1$ by
differentiating the formula for $e^{2P_1}(Q_1-q_1)$.

\subsection{The finite product}

For general $m$ we use the spectral parameter of the
hyperbolic Ernst equation \cite{LM}. For $w\ne0$ and
large $\tau$ put
\[
 \begin{gathered}
 s=e^{-2\tau},\qquad d=(w^2-4s)^{1/2}\sim w,\qquad
 \zeta=(w+d)/2,\\
 \alpha=(w/d-1)/2,\qquad\beta=1/d,\qquad
 \mathcal D=\partial_x+2\partial_w .
 \end{gathered}
\]
Define
\[
 \Lambda_j=\frac{Q_j}{Q_j^2+e^{-2P_j}},\qquad
 N_j=\begin{pmatrix}1&Q_{j+1}\\
       -\Lambda_j&\zeta-\Lambda_j Q_{j+1}\end{pmatrix},
 \qquad L=N_0\cdots N_{m-1}.
\]
For $C_j=\alpha A_j+s\beta B_j$, $E_j=\alpha B_j+\beta A_j$,
\begin{equation}\label{e:gowdy-product}
 \begin{aligned}
 L_\tau&=(C_0+m\alpha\id)L-L C_m,\\
 \mathcal D L&=(E_0+m\beta\id)L-L E_m .
 \end{aligned}
\end{equation}
Indeed for one factor use $j,j+1$ in place of $0,m$
and multiplicity one. Both identities follow by multiplying
out with $Q_{j+1,x}=(A_j)_{12}$,
$Q_{j+1,\tau}=s(B_j)_{12}$, $R_{j+1}=\Lambda_{j,x}$,
$P_{j+1}=\tau-P_j-\log(Q_j^2+e^{-2P_j})$ and
\[
 \zeta_\tau=2\alpha\zeta,\quad \mathcal D\zeta=2\beta\zeta,
 \quad\zeta\beta=1+\alpha,\quad\zeta\alpha=s\beta .
\]

The column
\[
 Z=\zeta^{-1} L\binom{-Q_m}1
    =N_0\cdots N_{m-2}\binom01
\]
has monic lower entry of degree $m-1$ in $\zeta$ and
upper entry of smaller degree. The first $m-1$ coefficients
of $Z_1/Z_2$ at $w=\infty$ have $C^1$ limits $g_i$,
indexed by $w^{-i-1}$ for $0\le i\le m-2$, on the full
neighbourhood. Indeed start with $G_{m-1}=0$ and descend by
\begin{equation}\label{e:gowdy-series}
 G_j=\frac{Q_{j+1}+G_{j+1}}
              {\zeta-\Lambda_j(Q_{j+1}+G_{j+1})}
\end{equation}
so $G_0=Z_1/Z_2$. For $[C](G)=C_{12}+2C_{11}G-C_{21}G^2$
the one-factor temporal identity gives
\[
 (G_j)_\tau=[C_j](G_j)+O(w^{j-m}).
\]
The error starts at order $w^{-1}$ and the derivative
of \eqref{e:gowdy-series} in $G_{j+1}$ is $O(w^{-1})$.
Now integrate for solution zero in order, since $C_0$
is coefficientwise exponentially small in $C^1$ by the
low speed estimates.

All these limits vanish at $x_*$. In fact at that label
the coefficients up to any fixed order in $Q_j+G_j$
for $1\le j<m$ are bounded by
$\exp((-h_j^*+o(1))\tau)$ by descending induction.
Every extra factor of $\Lambda_j$ in the geometric series
is paired with $Q_{j+1}+G_{j+1}$, and
$|\Lambda_j|\le e^{P_j}/2$, $h_{j+1}^*=h_j^*+1$.
This also gives vanishing for $G_0$ when $h_0^*=0$.

\subsection{Detecting a change of speed}

On a dense open subset either the expansions already
proved on $\{v<2\}$ hold, or $V_m\ge3/2$ locally uniformly
at late times. Indeed on the complement of the closure
of $\{v<2\}$ use Baire's theorem for the closed sets with
$V_m\ge3/2$ or $V_m\le-3/2$ after an integer time.
The negative alternative has empty interior by the choice
of chart. The same choice ensures finite endpoints in
the first case.

On this dense open set $Z$ converges to a polynomial
$Z_\infty$ in $w$ with no common root off zero. To see
this, put $\Psi=e^{-P_m}L(1,0)^t$ and omit the subscript
$m$ on $V,W,X,Y$. With
$u=\alpha V+e^{-\tau}\beta X$, $z=\alpha W+e^{-\tau}\beta Y$,
\eqref{e:gowdy-product} gives
\[
 \begin{aligned}
 Z_\tau&=(C_0+((m-2)\alpha+u)\id) Z
                          -\zeta^{-1}(W+z)\Psi,\\
 \Psi_\tau&=(C_0+(m\alpha-V-u)\id)\Psi-\zeta z Z .
 \end{aligned}
\]
For any fixed complex $w\ne0$ remove $C_0$ by a common
left fundamental matrix converging to an invertible limit.
The two rows then solve identical scalar pairs.
On a late half-line $V\ge1/2$, the forcing coefficient
$z=O(e^{-\tau})$ and the diagonal errors are integrable.
Integrating first the damped equation bounds the integral
of $|\Psi|$ by a constant times its initial size plus
$O(e^{-\tau_1})\sup|Z|$ for starting time $\tau_1$.
Thus $Z$ is bounded and converges locally uniformly.
For one row in the transformed system the limiting first
component is a nonzero functional of its data, since data
$(1,0)$ at late $\tau_1$ give limit $1+o(1)$ as
$\tau_1\to\infty$. The two initial rows are independent
by $\det L=\zeta^m$. Hence the limiting column never
vanishes for $w\ne0$. Evaluation at distinct parameters
gives coefficient convergence, preserving the degree
and leading coefficient of the lower entry.

In fact $\Psi=O(e^{-\tau})$ locally. This follows directly
for $V\ge3/2$, and for $v<2$ use the exponential decay
of $Y$ and $V-v$. The spatial equation reads
\[
 \mathcal D Z=(E_0+((m-2)\beta+\alpha e^\tau X+\beta V)\id) Z
                 -\zeta^{-1}((1+\alpha)e^\tau Y+\beta W)\Psi .
\]
The last term tends to zero pointwise and stays locally
bounded. Thus the polynomial coefficients have locally
Lipschitz limits, and the limiting equation holds weakly
by dominated convergence. Remove the largest common power
$w^l$ from $Z_\infty$, further restricting to a dense open
set where $l$ is locally constant. Write
$Z_*=w^{-l}Z_\infty=(p,t)^t$, $n=m-1-l$. The denominator
$t$ is monic of degree $n$, $\deg p<n$, and $p/t$ has
first $m-1$ coefficients $g_i$ at infinity. We obtain
\begin{equation}\label{e:gowdy-end-polynomial}
 w\mathcal D Z_*=(A_{0,\infty}-\ell\id)Z_*,\qquad
                       \ell=m-v-2n\quad\text{a.e.}
\end{equation}
At $w=0$ we have $Z_*\ne0$, so $\ell$ has a continuous
representative with $|\ell|=v_0<1$. In particular $2n<m$.
The coefficient equations now give $C^1$ regularity.

Suppose the largest occurring $n$ is positive and use
this value in
\[
                 \Delta_n=\det(g_{i+j})_{0\le i,j<n}.
\]
On the dense set this determinant is nonzero exactly
at degree $n$. Indeed a kernel vector gives a polynomial
of degree below $n$ whose product with $p/t$ has its
first $n$ negative powers zero. Its remainder modulo the
denominator must vanish. This is impossible at degree $n$
by coprimality, and at smaller degrees one can use the
denominator itself.

On a component of $\Delta_n\ne0$, reconstruct $t$ by
requiring the first $n$ negative powers of
$t\sum_{i=0}^{2n-1}g_i w^{-i-1}$ to vanish and take $p$
to be the polynomial part. The system has determinant
$\Delta_n$, so $Z_*$ is $C^1$ and still coprime everywhere
by the same test. Thus \eqref{e:gowdy-end-polynomial} holds
throughout by continuity, reading $\ell$ from $Z_*(x,0)$.
Its coefficients extend Lipschitz continuously to any
interior endpoint $x_1$ of the component. In fact the
derivative of each coefficient is a bounded matrix times
the next higher one, starting from the constant leading
vector.

At $x_1$ a common root $w_1$ would propagate along
$w=w_1+2(x-x_1)$ by uniqueness if $w_1\ne0$. If $w_1=0$,
choose a fixed norm making $\|A_{0,\infty}(x_1)\|<1$
by self-adjointness in a suitable metric. Along this
characteristic the equation has norm bound
$c/|x-x_1|$ with $c<1$, since $|\ell|=v_0<1$.
The Lipschitz bound $O(|x-x_1|)$ for a vanishing vector
still gives uniqueness by integration. Both alternatives
contradict coprimality inside. Thus $\Delta_n$ stays
nonzero at $x_1$, impossible since such an endpoint must
exist towards $x_*$ where all the $g_i$ vanish.

It follows that $n=0$ everywhere on the dense set.
Now $Z_*=(0,1)^t$, so $b_0=0$ by
\eqref{e:gowdy-end-polynomial} and $v=m+a_0$ almost
everywhere there. Thus $b_0=0$ and $v\ge m+a_0$ on
the full neighbourhood by continuity and upper
semicontinuity respectively.

\subsection{Uniform recovery}

By \eqref{e:gowdy-first}, $v_1=1+a_0$ locally.
Each further transformation gives
$v_{j+1}=|1\pm v_j|\le1+v_j$, so equality must hold
throughout. Hence $V_j\to v_j=j+a_0$ for $1\le j\le m$,
and $f_j=e^{P_j}Q_j\to0$ for $1\le j<m$ since inversion
must reverse the sign before each Ernst step.

These speeds are continuous. Thus the decreasing cone
averages converge uniformly on compact subintervals.
The same compactness argument as before, now allowing the
centre to vary, gives $J_j\to0$, $|U_j|\to v_j$ and
$V_{j,\tau}=v_j^2-V_j^2+o(1)$ uniformly. Convergence to
the positive sign is uniform as well. For any sufficiently
small $\delta>0$ one cannot cross $v_j-\delta$ downwards
at late times, so use pointwise convergence and a finite
cover. Thus $W_j\to0$ uniformly. Integrating
$f_{j,\tau}=V_j f_j+W_j$ from infinity gives uniform
decay of $f_j$ for $1\le j<m$. Now
\[
          P_{j+1}=\tau+P_j-\log(1+f_j^2)
\]
gives $P_m-v\tau\to\phi_1$. Integration gives $Q_m\to q$
and $e^{P_m}(Q_m-q)\to0$ uniformly. Also
$Q_{m,x}=e^{\tau-P_m}Y_m\to0$ uniformly since $v\ge1$,
so $q$ is constant.

With the additional regularity, repeat the expansion
argument leading to \eqref{e:gowdy-first} at each step
using $q_j=0$ for $1\le j<m$. Each step costs at most
one derivative from $R_{j+1}=-\widehat Q_{j,x}$.
The endpoints agree on overlaps, and a change of chart
finite there preserves the conclusions by the inversion
formulas. Connectedness proves Theorem~\ref{t:gowdy-ends}.
\section{A zero of the transverse shear near a flat velocity}
\label{s:shear-crossing}

The two shears at the ends of a short spatial interval can
point in opposite directions even if the initial field is
very smooth. We study the spectral reading $\mathcal J$ of
Section~\ref{s:segment} across such a reversal. Where the
shear passes close to zero, the two modes of the unitary
transport exchange a small fraction of their amplitudes.
The phase of this exchange varies on a different spatial
scale from the phase of either mode. Together the phases
force many extrema with the exact values $1$ and $-1$.

Use the notation of \eqref{e:areas}--\eqref{e:centred},
choosing a smooth initial orthonormal frame with the
third axis close to the fast contracting direction.
The centre in $\mathcal J$ is a spatial label.
In particular the statement about a circle of extrema
below concerns a circle of labels.

\begin{theorem}\label{t:shear-crossing}
Fix an integer $j\ge1$, $\epsilon>0$ and a positive
integer $n$. In high fixed finite Sobolev order there
is a nonempty open set of vacuum data on $\TT^3$ with
\[
                    \sup |W-W_T|_{D,j}<\epsilon
\]
at unit initial lapse, where
$W_T=(\diag(0,0,-1),0,0)$. For each sign the set
$\{\mathcal J=\pm1\}$ contains at least $n$ disjoint
embedded circles, with definite Hessian on transverse
disks. The spectral segments are regular in a
neighbourhood of the circles. One can use trace $-1$
throughout.
\end{theorem}

There is an index at each of these extrema which persists
under time evolution as long as the scalar reading on
a surrounding circle stays away from both endpoints.
We first explain this observation.

\subsection{An index of the segment}

Let $U$ be the transport from one end of the segment
to the other, in either direction, fixed continuously.
Write $S(v)$ for the real symmetric trace free matrix
with first row $(\Re v,\Im v)$. Then
\[
             U U^t=\mathcal J I+i S(v),\qquad
                        |v|^2=1-\mathcal J^2 .
\]
Indeed $U\in{\rm SU}(2)$. For its first row $(A,B)$,
\begin{equation}\label{e:shear-components}
    \mathcal J=1-2\big((\Im A)^2+(\Im B)^2\big)
             =-1+2\big((\Re A)^2+(\Re B)^2\big).
\end{equation}
Consequently a definite transverse Hessian at either
endpoint gives an invertible differential of $v$ on
the disk. Its index on a small circle is $1$ or $-1$.
Rotations at the ends of the segment do not change this
index, since they extend over the disk.

In fact use the degree of $(\mathcal J,v)$ as a map
to the unit sphere at each pole separately. A small
disk around one of our extrema has degree of modulus
one at the corresponding pole. As long as the segments
on the disk continue and the boundary reading avoids
this value of $\mathcal J$, the degree persists.
Thus some centre still gives that same value. It
suffices, for example, to bound the integrated scalar
error in \eqref{e:segment-bound} on the boundary alone.

\begin{corollary}\label{c:shear-index}
On a small transverse disk about a minimum in
Theorem~\ref{t:shear-crossing} suppose the segments
continue with boundary reading uniformly separated
from $-1$. They cannot approach constant Kasner
segments uniformly on the disk, even with continuous
variation of the Kasner velocity over the disk and
allowing endpoint rotations. Here the distinguished
axis is to be principal and $c>0$ in the limit.
On a disk about a maximum with boundary reading
uniformly separated from $1$, such a limit must
have a zero of transverse shear.
\end{corollary}

\begin{proof}
For a constant Kasner segment $U=\exp(i\pi S(q))$
up to endpoint rotations, where $S(q)=\pm\mathsf P/c$.
Rotations extending over the disk do not affect
the two degrees. Thus the limiting sphere map is
\[
          \left(\cos(2\pi |q|),\
                     \sin(2\pi |q|)\,q/|q|\right)
\]
with continuous extension at zero. Its degree at
the negative pole is always zero. Indeed the boundary
of the disk maps under $q$ into one component of the
plane with the half-odd-integer circles removed.
Deform this boundary loop to zero in the central
component, or to a loop about zero at a fixed integer
radius in any other component. Use a radial extension
of the loop to the disk, which gives the same degree
since the target of $q$ is a plane. For each turn the
latitude angle runs from zero to a multiple of $2\pi$,
covering the sphere equally often in both directions.
This proves the first assertion. For the positive
pole, if $q$ never vanished, one could deform $q$
radially to a constant radius between the consecutive
nonnegative integers bounding the boundary radii,
keeping the argument fixed throughout the disk.
The resulting map misses the positive pole, again
impossible.
\end{proof}

\subsection{The scales at a simple zero}

Here is the count giving Theorem~\ref{t:shear-crossing}.
Use flow coordinates with $X=h^3\partial_y$ for small
$h>0$, and let $b$ be a transverse coordinate.
Write
\[
              y=h x,\qquad b=h^{3/2}\eta,\qquad
              L=\log(1/h).
\]
For $|x|\le2$ and $\eta$ in compact subsets of $(0,\infty)$
assume, in the notation of \eqref{e:segment},
\begin{equation}\label{e:shear-entry}
 \begin{aligned}
 \mathsf P&=S(hx+i h^{3/2}\eta+h^2 p_2 x^2)+O(h^{2+\nu}),\\
 c&=h^2x^2+h^3(\eta^2+c_3 x^3)+O(h^{3+\nu}),\\
 d&=O(h^{3+\nu}),\qquad
          |\mathsf R|+|\mathsf Q_x|=O(h^{2+\nu}).
 \end{aligned}
\end{equation}
The subscript on $\mathsf Q_x$ still denotes the spatial
connection in \eqref{e:areas}. We take a complex $p_2$,
real $c_3$, $\nu>0$ and bounds through four derivatives
in $x,\eta$. All estimates below are uniform for bounded
coefficients and errors at fixed $\nu$.

Use the value $\lambda$ of $z=\cos s$ at $x=0$ to
parametrize the segments. From \eqref{e:segment},
\begin{equation}\label{e:shear-z}
 \frac{\dd z}{\dd x}=\frac{c-zd}{h^2},\qquad
 z=\lambda+x^3/3+h(\eta^2 x+c_3 x^4/4)+O(h^{1+\nu}) .
\end{equation}
We can decrease $\nu$ to be below $1/2$. The endpoints
$x_\pm$ with $z=\pm1$ lie inside $|x|<2$ for $|\lambda|$
small. Also $c>|d|$ throughout. Write $x_*$ for the
centred label in these units and normalize $\rho$
of \eqref{e:segment-ode} by $\rho(0)=1$ in $x$.
Then $\rho_x=d\rho/h^2$ and $z_\lambda=1/\rho$.
The centring equation says that the average of a
primitive of $\rho$ at $x(s)$ equals its value at $x_*$.
Thus differentiation and a change of variable give
\begin{equation}\label{e:shear-centre}
   -\pi\rho(x_*)\,\partial_\lambda x_*=
     \int_{x_-}^{x_+}\frac{\dd x}{\sqrt{1-z^2}}
                           =\frac{\pi h^2}{\mathcal C}.
\end{equation}
This integral is bounded above and below by positive
constants by the simple roots at the ends.

Let $t_\pm$ solve $\lambda+t_\pm^3/3=\pm1$. Put
\begin{equation}\label{e:shear-actions}
 \begin{gathered}
    g_\lambda(t)=(1-(\lambda+t^3/3)^2)^{-1/2},\qquad
    F_\pm(\lambda)=\int_0^{t_\pm}t g_\lambda(t)\,\dd t,\\
    F=F_+-F_-,\qquad G=F_++F_- .
 \end{gathered}
\end{equation}
Both $F_\pm$ are positive and smooth for $|\lambda|<1$,
by scaling the ends of integration to fixed values.
In particular $F'(0)<0$. To see the sign, put $D=3^{1/3}$
and change variables on $[-D,D]$ by
$t\mapsto t-\lambda t^2/D^4+O(\lambda^2)$ to match the
moving ends exactly. Differentiation gives
\[
             F'(0)=-D\int_{-D}^D
              \frac{(t/D)^2 g_0(t)}{1+(t/D)^2+(t/D)^4}\,\dd t .
\]

\begin{proposition}\label{p:shear-count}
For sufficiently small fixed $\lambda_0,\eta_0>0$
consider the centres given by
$|\lambda|\le\lambda_0$, $\eta_0\le\eta\le2\eta_0$.
For either sign the number giving $\mathcal J=\pm1$
is asymptotic as $h\to0$ to
\begin{equation}\label{e:shear-count}
 \frac{L}{\pi^2 h}
    \int_{-\lambda_0}^{\lambda_0}|F'(\lambda)| g_\lambda(0)
                      \,\dd\lambda
    \int_{\eta_0}^{2\eta_0}\eta\,\dd\eta .
\end{equation}
At each such centre the Hessian in $(y,b)$ is definite
with determinant comparable to $h^{-7} L^2$.
\end{proposition}

\subsection{The phase of the exchange}

We prove the proposition. Write $\sigma_3=S(1)$,
$\sigma_1=S(i)$ and integrate from $x_-$ to $x_+$,
thus reversing the transport of \eqref{e:segment-ode}.
Its generator in $x$ is
\begin{equation}\label{e:shear-generator}
  -\frac{\mathsf Q_x}{h^2}
       +\frac{i(\mathsf P+z\mathsf R)}{h^2\sqrt{1-z^2}} .
\end{equation}
The following two phases will serve as coordinates,
with bounded smooth functions $a_0,b_0$ specified below,
\begin{equation}\label{e:shear-phases}
    \alpha=\frac{F(\lambda)}h+a_0(\lambda),\qquad
    \beta=\frac{G(\lambda)}h+
          \frac{g_\lambda(0)}2\eta^2 L+b_0(\lambda).
\end{equation}
For any sufficiently large fixed $N$ and small $\eta_0$
the first row of the transport satisfies
\begin{equation}\label{e:shear-reading}
 \begin{aligned}
     A&=e^{i\alpha}+E_1,\qquad
     B=i\eta\sqrt{\pi g_\lambda(0)}\,e^{i\beta}+E_2,\\
     \|E_1\|_{C^1}+\|E_2\|_{C^1}
         &\le C\eta_0/N+C_N\eta_0^2+o(1)
                                  \qquad(h\to0).
 \end{aligned}
\end{equation}
The derivatives here are in $\alpha,\beta$. They
are bounded combinations of $h\partial_\lambda$ and
$(\eta_0 L)^{-1}\partial_\eta$ for small $h$ at fixed
$\eta_0$, by $F'<0$ on the chosen interval.

\smallskip\noindent\emph{Outside the crossing.}
Take $|x|\ge a=N\sqrt h$. To differentiate on either
outer interval set
\[
    x=\pm a+(x_\pm\mp a)u,\qquad 0\le u\le1,\qquad
                   1-z^2=(1-u)b_\pm(u).
\]
Then $b_\pm\asymp1$ and at fixed $u$
\[
   |x_\lambda|+h^{-1}|x_\eta|\le C u\le C'|x|,\qquad
   |\partial_\lambda b_\pm|+h^{-1}|\partial_\eta b_\pm|
                                                       \le C .
\]
Indeed \eqref{e:shear-z} gives $(x_\pm)_\lambda=O(1)$
and $(x_\pm)_\eta=O(h)$. The parameter derivatives
of $1-z^2$ vanish at $u=1$, so one $u$ derivative in
\eqref{e:shear-z} suffices for division by $1-u$.
The same estimates hold with $a=0$.

Use first the displayed terms of $\mathsf P$
in \eqref{e:shear-entry}, retaining
the exact $z$ in the denominator. Before multiplication
by $i/\sqrt{1-z^2}$ the matrix in \eqref{e:shear-generator}
is then $D_3\sigma_3+D_1\sigma_1$ with
\[
          D_3=x/h+x^2\Re p_2,\qquad
          D_1=\eta/\sqrt h+x^2\Im p_2 .
\]
Diagonalize by a rotation through half the arctangent
of $D_1/D_3$. Its size and total variation on each outer
interval are $O(\eta_0/N+\sqrt h/N)$. Indeed its derivative
in $x$ is bounded by $C(\sqrt h\,\eta_0+h)/x^2$. These bounds
also hold with one phase derivative for sufficiently
small $h$, since the motion of $x$ costs at most
$C|x|$ and $(\eta_0 L)^{-1}\le\eta_0$ eventually.
The signed diagonal entry has expansion
\[
 \sgn(x)\sqrt{D_3^2+D_1^2}
              =D_3+\frac{\eta^2}{2x}+\mathcal E .
\]
In the measure $\dd x/\sqrt{1-z^2}$ the integrated
absolute error is $O(\eta_0^4/N^2)+o(1)$. For instance
the fourth order remainder is bounded by
$C h(\eta_0+\sqrt h)^4/|x|^3$, and the cross terms
in $D_1^2/(2D_3)$ have integrals tending to zero.
The same bounds apply through one phase derivative.

For clarity define $D_\pm(\lambda)$ by differentiating
at $h=0$ the integrals
\[
       \int_0^{t_\pm(h)}
       \frac{x+h x^2\Re p_2}
       {\sqrt{1-(\lambda+x^3/3+h c_3x^4/4)^2}}\,\dd x ,
\]
where $t_\pm(h)$ are the corresponding roots. The
integrals of the two main diagonal terms from zero
to $x_\pm$ for $D_3$, and from $\pm N\sqrt h$ to
$x_\pm$ for $\eta^2/(2x)$, have sum
\[
       F_\pm/h+D_\pm+g_\lambda(0)\eta^2 L/4
                                +O_N(\eta_0^2)+o(1).
\]
For $D_3$ use Taylor expansion after fixing the ends.
The term $h\eta^2 x$ in \eqref{e:shear-z} costs
$O(\eta_0^2)$ after division by $h$. For the other
integral subtract the value of the weight at zero
to integrate the logarithmic term explicitly.
Removing the central part of the $D_3$ integral
subtracts $g_\lambda(0)N^2/2+o(1)$ on each side.
The estimates hold with the same derivatives.

Consequently the propagators on the two outer intervals
are diagonal up to the error allowed in
\eqref{e:shear-reading}. The positive interval uses
the phase just obtained and the negative interval its
corresponding negative. To check the differentiated
error, all partial integrals of the diagonal terms have
bounded phase derivatives. In fact before rescaling the
derivatives their costs are $O(1/h)$ in $\lambda$ and
$O(1+\eta_0 L)$ in $\eta$ by the same integrals.
Conjugate the equation by the diagonal propagator.
The rotation derivative then has the stated small
integral also after one phase derivative, by the total
variation estimate. Variation of constants proves the
claim, including the endpoint rotations.

\smallskip\noindent\emph{At the crossing.}
Put $x=\sqrt h\,t$, $|t|\le N$, and $g=g_\lambda(0)$.
The generator in $t$ is
\[
                  i g(t\sigma_3+\eta\sigma_1)+o(1).
\]
Integrate to first order in $\eta$ about the diagonal
solution. The first row is
\[
   \left(1,\ i\eta g e^{ig N^2}
                    \int_{-N}^N e^{-ig t^2}\,\dd t\right)
                              +O_N(\eta_0^2)+o(1).
\]
This Taylor estimate holds also for the indicated
derivatives since $N$ is fixed. The integral equals
$\sqrt{\pi/g}\,e^{-i\pi/4}+O(1/N)$ by the Fresnel
integral and integration by parts. For the phase
derivatives the differentiated tail at fixed $N$
costs $O_N(h)$ since $g$ depends only on $\lambda$.

The discarded terms in \eqref{e:shear-generator}
cost $O(h^\nu)$ in integral norm, also with one
phase derivative in the scaled intervals. The
propagators already estimated on all subintervals
have bounded phase derivatives. Thus conjugating by
these propagators and integrating includes the
discarded terms with error $o(1)$. Multiplication
of the three transports cancels the terms in $N^2$
and gives \eqref{e:shear-reading} with
\[
              a_0=D_+-D_-,\qquad b_0=D_++D_- -\pi/4 .
\]

\smallskip\noindent\emph{Counting.}
For $\mathcal J=1$ use the imaginary parts of the
two readings, dividing the second by
$\eta\sqrt{\pi g_\lambda(0)}$. These are as close as
desired in $C^1$ to $(\sin\alpha,\cos\beta)$ by taking
$N$ large, then $\eta_0$ small and $h$ small.
For $\mathcal J=-1$ the real parts similarly give
$(\cos\alpha,-\sin\beta)$. Each pair has one simple
zero near each of the corresponding lattice points
and no other zeros. Indeed outside small fixed boxes
one of the components stays separated from zero.
Inside each box use degree and closeness of the
derivative to a fixed invertible matrix. This applies
across the edges of the parameter region by using
slightly larger intervals throughout.

The phase image has area given by integrating
$|\alpha_\lambda|g_\lambda(0)\eta L$ and perimeter
$O(1/h)$. The number of lattice cells meeting its
boundary is $O(1/h)$ by covering the boundary by
unit arcs. Division of the area by $\pi^2$ gives
\eqref{e:shear-count}. The Jacobian in $(y,b)$
of either pair of components at its zeros has modulus
comparable to $Lh^{-7/2}$ by \eqref{e:shear-centre}
and \eqref{e:shear-phases}. Formula
\eqref{e:shear-components} gives the Hessian claim.
This proves Proposition~\ref{p:shear-count}.

\subsection{Vacuum data}

We realize \eqref{e:shear-entry} on a rectangular
torus with coordinates $(b,w,y_0)$ of period $2\pi$.
Use the flat metric with orthonormal axes
\[
           h^6\partial_b,\quad h^6\partial_w,\quad
                                     h^3\partial_{y_0}.
\]
Let $m$ be a large fixed positive integer and put
\[
       P_0=m^{-1}\big(\sin(m y_0)+i\sin(m b)\cos(m y_0)\big).
\]
From $\diag(1,1,-2)/3$ subtract the symmetric tensor
with transverse block $S(P_0)$, entry
$-h^3\cos(m b)\sin(m y_0)/m$ in position $23$,
and remaining entries zero apart from symmetry.
The resulting $\sigma$ is trace free and divergence
free. In the second row the $b$ and $y_0$ derivatives
cancel, and the other two divergences vanish directly.

Use conformal factor $\phi$ with trace $-1$, so
\[
     -8\Delta\phi+\tfrac23\phi^5-|\sigma|^2\phi^{-7}=0,
      \qquad
     \phi=(1+3|P_0|^2)^{1/12}+O_m(h^6).
\]
The estimate holds through any fixed number of ordinary
derivatives by the maximum principle and successive
differentiation. Indeed the displayed
approximation has residual $O_m(h^6)$ in all these
orders and the scalar derivative of the nonlinear
term is uniformly positive near it.

With initial lapse one take the conformally rescaled
axes. We have
\[
   \mathsf P=\phi^{-6}S(P_0),\qquad
   c=\tfrac23(1-\phi^{-6}),\qquad
   d=4h^3\phi^{-3}\partial_{y_0}\phi,\qquad
   \mathsf R=\mathsf Q_x=0 .
\]
Here the two transverse bracket coefficients in
\eqref{e:areas} have equal diagonal entries and no
off-diagonal entries. Use $y=\int_0^{y_0}\phi^2\,\dd y_0$
at fixed $b,w$. Then $X=h^3\partial_y$ and the Taylor
expansions give \eqref{e:shear-entry} with $p_2=c_3=0$.
Taking $m$ large and $h$ sufficiently small gives the
required proximity to $W_T$.

The data are independent of $w$. Each transverse zero
therefore gives a whole coordinate circle. For fixed $h$
the construction of the segment near these circles is
smooth with strict margins. Under small perturbations
use the perturbed metric to orthonormalize the initial
axes. The implicit function theorem for $v$ on the
transverse disks continues any prescribed finite list
of the circles, with definite Hessians by
\eqref{e:shear-components}. This proves
Theorem~\ref{t:shear-crossing}.
\section{The velocity selected by a segment}\label{s:odd-speeds}

The minimum $\mathcal J=-1$ leaves a choice of Gowdy
velocities $1,3,5,\ldots$. At speed one the contracting
Kasner direction passes from the distinguished axis into
its transverse plane. Each higher choice costs at least
two more conditions. We give the count in one fixed
space of initial profiles, including the profiles at
which the speed jumps.

\subsection{A path on the sphere}

Consider first a flat section of the Gowdy cone
$z=e^\tau(\xi-\xi_c)$, $-1\le z\le1$. Use $U=(V,W)$
and $R=(X,Y)$ of Section~\ref{s:reductions}, expressed
in a frame parallel in $z$, with the frame at $z=1$
parallel in time. Write $J$ for rotation by $\pi/2$.
The equations for $A_\pm=U\pm R$ are
\begin{equation}\label{e:odd-system}
 \begin{aligned}
  (\partial_\tau+(z\mp1)\partial_z)A_\pm
          &=\mp R-\Omega J A_\pm,\\
   \Omega_z&=-\det(U,R),\qquad \Omega(\tau,1)=0 .
 \end{aligned}
\end{equation}
Indeed the connection of the original target frame
on $\partial_\tau+z\partial_z,\partial_z$ has coefficients
$W,Y$, with curvature $\det(U,R)$.

In $\mathfrak{su}(2)$ use the inner product
$-\tr(AB)/2$. On $z=\cos s$ solve
\[
          T_s=\tfrac i2 S(U+zR)T,\qquad T(0)=I,
        \qquad \gamma(s)=T^{-1}JT,\qquad F=\gamma(\pi).
\]
This is a unit sphere path with $\gamma(0)=J$ and
$\mathcal J=J\cdot F$. In fact $T^{-1}J=JT^t$, and
the equation is \eqref{e:segment-ode} with
$\mathsf P=-S(U)/2,\mathsf R=-S(R)/2$, $c=1,d=0$.
As the cone shrinks the endpoint $F$ stays fixed.
For example the time equation
\[
       T_\tau=-\tfrac12\big(\Omega J+
                       i\sin s\, S(R)\big)T
\]
is compatible by \eqref{e:odd-system} and the matrix
at $s=\pi$ commutes with $J$. In the parallel frame
$e(v)=T^{-1}iS(Jv)T$ along the path,
\[
       \gamma_s=e(U+zR),\qquad
       \gamma_\tau=-\sin s\, e(R).
\]
In particular the endpoint is a submersion from
$\mathcal H=H^1([-1,1],\RR^4)$ to the sphere. Varying
$U$ in a short interval near $\pi$ gives both endpoint
directions, since the first variation for a unit mass
concentrating at $\pi$ in $\dd s$ tends to $e(v)(\pi)$.

\begin{theorem}\label{t:odd-speed}
For either pole $F=\pm J$ every solution from $\mathcal H$
converges to a constant $(U,R)=(a,0)$ with $|a|=n$
a nonnegative integer of the indicated parity
$(-1)^n=\pm1$. Convergence in $\mathcal H$ has every
exponential rate below $1/2$.

The set of profiles giving $n$ is a smooth submanifold
of codimension $\max(n-1,0)$ within the codimension two
pole. Its closure consists of exactly the profiles of
the same parity with speeds at least $n$.
\end{theorem}

The spatial integral in the parallel frame allows the
same norm at all velocities. The growing part of the
linearized equation enters through an operator gaining
one derivative.

\subsection{Convergence and the number of conditions}

The characteristics in \eqref{e:odd-system} give a smooth
local flow in $\mathcal H$ in the sense of smooth
dependence at fixed time, by iteration of the semilinear
integrals. No boundary data enter. The maximum $M$ of
$|A_\pm|$ is nonincreasing. With
$D^2=\sum_\pm\|\partial_z A_\pm\|_2^2$ one has
\begin{equation}\label{e:odd-damping}
        D'\le-\tfrac12D+C M^2\|R\|_2 .
\end{equation}
Indeed differentiation of the transport speeds gives
$-1$, integration by parts costs $1/2$, and the spin
itself drops out. This gives global existence. The
identities and estimates for smooth data extend by
approximation.

The cone energy used in Section~\ref{s:gowdy-ends}
is now the energy of the path,
\[
    E=\frac1{2\pi}\int_0^\pi
       (|\gamma_s|^2+|\gamma_\tau|^2)\,\dd s,
    \qquad E'=-\frac1\pi\int_0^\pi |R|^2\,\dd s .
\]
Thus $D\to0$ by \eqref{e:odd-damping}, and
$\|R\|_2\to0$ by uniform continuity in time.
Consequently the profiles approach the circle of
constants $|a|^2=2E(\infty)$, with the circle reduced
to a point if $a=0$. The stationary paths are great
circle arcs of speed $|a|$, giving
\[
          F=\cos(\pi |a|)J+
              i\sin(\pi |a|)\,S(Ja/|a|),
\]
with the continuous value at zero. This proves the
parity assertion and upper semicontinuity of the speed.
Away from the poles the fixed endpoint also determines
the direction of $a$, so there is convergence to one
constant in $\mathcal H$ in that case.

Linearize at $a=(n,0)$, with $(u,r)$ denoting the
perturbation of $(U,R)$. In the component perpendicular
to $a$ the equations are
\begin{equation}\label{e:odd-linear}
       u_\tau=r_z-zu_z+n^2\int_1^z r(v)\,\dd v,
       \qquad r_\tau=u_z-zr_z-r .
\end{equation}
In the other component set $n=0$ in these equations.
The space of polynomials of degrees at most $N,N-1$
respectively is invariant. For $1\le j\le N$ the
diagonal block on $u_j,r_{j-1}$ in increasing powers is
\[
         \begin{pmatrix}-j&n^2/j\\j&-j\end{pmatrix}.
\]
There is also the constant $u$ with rate zero.

Here are details that allow the count on these
polynomials in the space $\mathcal H$. Let $S(t)$
denote the linear evolution and $S_0(t)$ its version
without the integral operator $K$ of
\eqref{e:odd-linear}. Work modulo the displayed
polynomial space, writing $H^i$ for the induced
quotient at order $i$. At each order $1\le i\le N+1$
the free evolution $S_0(t)$ has bound $C_i e^{-t/2}$.
Indeed each derivative of order $l\ge1$ has damping
$l-1/2$ as in \eqref{e:odd-damping}. In
$r_\tau+r=u_z-zr_z$ the entire right hand side
therefore decays at rate $1/2$ in $L^2$, giving
the same bound for $r$ by integration. Only a constant
$u$ needs to be removed before passing to the quotient.

At order $N+1$ use the equivalent quotient norm given
by the sum of
\[
       B=\|\partial_z^{N+1}(u,r)\|_2,\qquad
       C_*=\|\partial_z^N r\|_2 .
\]
Then $B'\le-(N+1/2)B+n^2 C_*$ and
$C_*'\le-(N+1)C_*+2 B$. This proves exponential
decay for $N$ large. Descend by the identity
\[
        S(t)=S_0(t)+\int_0^t S(t-l)K S_0(l)\,\dd l .
\]
Since $K$ maps the quotient at $i$ to the quotient
at $i+1$, this proves decay with every rate below
$1/2$ down to order one.

Thus the time one map has $n-1$ growing directions
for $n\ge1$, with rates $n-j$, $1\le j<n$.
The nondecaying subspace is read inside the polynomials.
Indeed sum the inputs from the quotient to these
components from the future to obtain an invariant
decaying complement. The series converges because the
induced evolution on the quotient decays exponentially,
whereas negative iterates on the nondecaying polynomial
space have at most polynomial growth.
The generalized space at zero rate has dimension
three for $n>0$, two for $n=0$. The two independent
rows of $\dd F$ are invariant, hence vanish on growing
and decaying vectors. On fixing $F$ only the tangent
to the circle of constants remains neutral when
$n>0$, and none when $n=0$.

For $n>0$ divide locally by the common rotations of
$U,R$, using the argument of the mean of $U$.
On the pole this leaves a hyperbolic fixed point.
The small orbits staying close for all future times
form a smooth graph over the decaying space. Indeed
in the time one equations sum the nonlinear remainder
for the decaying components from the initial time
and for the growing components from infinity. These
sums are a contraction in a small ball both for the
supremum norm and with a weight $e^{a_*t}$ for any
fixed $0<a_*<1/2$. This proves the graph assertion
and exponential convergence. The rotation increments
are bounded by the distance to the fixed point,
giving the same convergence on lifting the quotient.
The proof at zero omits the rotations.

Every nearby profile of limiting speed $n$ stays close.
In fact $E(0)-n^2/2$ then bounds the total dissipation,
so \eqref{e:odd-damping} keeps $D$ small. The estimate
for $\|R\|_2$ with input $\|U_z\|_2$ still holds,
and the energy keeps the mean velocity close to the
circle. This identifies the local graph with the
stated level set.

At any other profile of this speed take a sufficiently
late section of the cone. The finite time solution map
is a submersion. To see this for its differential,
extend terminal data by a bounded extension in $H^1$
to the line and solve the linear equations backwards.
Extend the lower order terms by a bounded extension
after evaluating them on the interval. The affine
transport speeds give bounded evolution for this
finite time. Restriction of the initial variation
gives a right inverse by forward uniqueness. Since
$F$ is preserved, the same holds on its level sets.
This proves the submanifold and convergence assertions.

For the closure statement it remains to decrease the
speed by two at arbitrarily small cost for $n\ge2$.
Use a target chart with $V\to n$ at the centre.
Such a chart exists by the convergence in the parallel
frame. Indeed one can align the two frames there at a
late time. Their relative angle thereafter satisfies
$\theta'=-n\sin\theta+O(e^{-a_*\tau})$.
Apply the Ernst step
$(V,W,X,Y)\mapsto(1-V,-Y,-X,-W)$.
The transformed $\widehat V$ tends to $1-n<0$ and
$e^{\widehat P}\widehat Q\to0$ by the scalar equation
in \eqref{e:gowdy}. Now change
$Z=\widehat Q+i e^{-\widehat P}$ to
$Z/(1+\epsilon Z)$ for a small real $\epsilon\ne0$.
The rotation of the two component pairs tends to
$-I$ at the centre. Applying the Ernst step once
more gives $V\to 2-n$ there and $W\to0$. All the
operations on the initial cone section are continuous
in $\mathcal H$ by one spatial integration and the
target formulas. They return the original data at
$\epsilon=0$. This proves the required approximation
and finishes Theorem~\ref{t:odd-speed}.

\subsection{Removing one turn}

Near a profile of speed one we can recover a smooth
two component velocity through the minimum. Use the
chart in the preceding argument and apply the Ernst
step once. In a parallel frame the resulting solution
has the form
\begin{equation}\label{e:odd-zero}
     (\widehat U,\widehat R)=(p,0)+O(e^{-a_*\tau}),
          \qquad \mathcal J=-\cos(\pi |p|),
\end{equation}
where $p$ depends smoothly on the initial profile.
The estimate holds in $\mathcal H$ also through any
fixed finite number of parameter derivatives of a
smooth family, for $a_*<1/2$ on a sufficiently small
neighbourhood.

Indeed the transformed profile tends to zero at the
minimum. At zero the endpoint map on constants is
locally invertible. On every nearby endpoint level
subtract the corresponding constant. The time one
map on these deviations has exponentially decaying
linear powers at zero by the proof above. The forward
sum with weight $e^{a_*\tau}$ is again a contraction,
now with the endpoint as parameter. This proves the
estimate and its differentiated version. To check
the sign use the original triangular target frame
on the flat section. There
\[
  2T_s=\left(\sin s\,YJ+i(V+zX)S(1)
                          +i(W+zY)S(i)\right)T .
\]
By substitution the transformed matrix is
$\widehat T=\exp(i s S(1)/2)JTJ^{-1}$.
At $\pi$ this changes the sign of $\mathcal J$.
In particular definite Hessian of $\mathcal J$ on
a transverse disk gives a simple zero of $p$ there.

\subsection{An open choice of the contracting direction}

At a spatial label of unrestricted initial data we
can evolve the segment by the exact equations in one
spatial variable. This defines an observation on the
initial data. The comparison with the physical
evolution in three variables requires separate
control of the transverse errors in \eqref{e:area-wave}.

Here are the precise initial conditions for this
observation. Use the centred segment where $c>|d|$.
On it take a graph $\tau=h(z)$ with
$h(1)=0$, $h'=-d/\Delta$. Use a temporal gauge,
writing the connection on the target frame as
$\omega J$, $\omega(\partial_\tau)=0$. Read
\begin{equation}\label{e:odd-graph}
 \begin{aligned}
   -\tfrac12 S(U)&=(c\mathsf P+d\mathsf R)/(c^2-d^2),\\
   -\tfrac12 S(R)&=(d\mathsf P+c\mathsf R)/(c^2-d^2),
       \qquad \omega_z J/2=\mathsf Q_x/\Delta .
 \end{aligned}
\end{equation}
Here $\omega_z$ is the spatial coefficient of the
connection form. Since $p=-\sin s/\Delta$ and
$z=\cos s$ in \eqref{e:segment}, the vector $X$
on the segment corresponds to
$\Delta(\partial_z+h'\partial_\tau)
=-d\partial_\tau+\Delta\partial_z$.
Along the graph the equation for
$T$ is exactly \eqref{e:segment-ode}, since the coefficient
of $R$ in $U+zR$ changes to
$z-(1-z^2)d/\Delta=(cz-d)/\Delta$.

Evolve $A_\pm$ as in \eqref{e:odd-system}, replacing
$\Omega$ by $(z\mp1)\omega_z$ and using
$\partial_\tau\omega_z=\det(U,R)$. On a later flat
section rotate to the parallel frame with the rotation
fixed at $z=1$. Thus $J\cdot F=\mathcal J$ of the
original segment. The finite passage to the flat
section is regular. Indeed
$1-(z\mp1)h'=(c\mp d)/\Delta>0$, and the maximum
bound on the two $A_\pm$ persists. With the graph
and its connection fixed, the differential in $U,R$
alone still maps onto the flat profiles in $\mathcal H$.
For all three fields before fixing the connection
use the same extension and backward solution as
above. Restriction to the graph is bounded in $H^1$
by the characteristic integrals, since intersection
with it has bounded differential and inverse differential
for each of the speeds $z\mp1,0$. Finally a rotation
depending only on $z$, zero at $z=1$, can remove any
variation of the initial connection by integration,
without changing the flat output in the parallel frame.

At speed one the collapsed line $\ell$ in the
initial transverse plane has the following meaning.
Identify that plane isometrically with the Killing
plane of the Gowdy model at the original label, using
the initial frame in \eqref{e:odd-graph}. In the
metric of Section~\ref{s:reductions} with a chart
giving $V\to1$, the line is the kernel of
$\dd y+Q_\infty\dd z_{\rm K}$, where $z_{\rm K}$ denotes
the second Killing coordinate. In fact $P-\tau$ has
a finite limit at the centre and $Q\to Q_\infty$.
The line varies smoothly on this stratum. In the
parallel frame the limiting constant depends smoothly
on the graph of decaying solutions, by the weighted
contraction and summation of rotation increments.
The scalar angle equation at the centre has strictly
negative linearization at its limit, and integration
of $Q_\tau=e^{-P}W$ gives the same smooth dependence.
The initial chart is fixed locally by the target value
and frame at the label.

\begin{theorem}\label{t:resolved-shear}
In Theorem~\ref{t:shear-crossing} one may also require
on the chosen circles with $\mathcal J=-1$ that
the evolution of each segment have speed one and that
$\ell$ make a positive angle with the tangent to the
circle, equivalently $\dd F(\ell)\ne0$.
This holds on a nonempty open set
in the full vacuum constraints, containing data of
trace $-1$.
\end{theorem}

\begin{proof}
We give the variations of the initial geometry since
the number of growing components in a segment is
unbounded as the flat velocity is approached.
Start with the rectangular tori of
Section~\ref{s:shear-crossing}. Their data are invariant
under the involution
\[
            (b,w,y_0)\longmapsto(-b,-w,\pi/m-y_0).
\]
The chosen segments are disjoint from their images.
Use invariant variations and keep the trace fixed for
the construction.

The differential of the constraints with the trace
adjoined has a bounded right inverse at these data,
from orders $(j-2,j-2,j-1)$ to $(j,j-1)$ for large
$j$. Indeed first correct the trace algebraically.
For the momentum use a trace free symmetric gradient
with the divergence equation. Its adjoint obstruction
consists of conformal Killing fields, all translations
on this conformally flat torus, hence zero in the
invariant space. Finally change the conformal factor,
keeping the transverse trace free tensor and the
constant trace in the conformal prescription fixed.
This preserves momentum and gives an invertible scalar
operator by the positive potential in the conformal
equation of Section~\ref{s:shear-crossing}. These
right inverses persist in a neighbourhood.

Use as initial axes the orthonormalization of the
$b,w$ coordinate plane followed by its unit normal
$X$. At any one of the segments, variations in the
constraints give dense range in $\mathcal H$ for the
differential of the flat profile. We prove this also
at nearby sufficiently regular invariant data.
In a flow box for $X$ use a phase $\varphi$ constant
on the flow lines and zero on the chosen line, with
nonzero differential. Write $\xi$ for its unit
gradient and $\eta$ for a perpendicular unit vector
in the transverse plane. Use a wave $e^{iL\varphi}$
in the metric and second form with respective amplitudes
$L^{-1}A,B$, taking real parts. Choose either of the
polarizations, with an arbitrary smooth scalar factor,
\[
        A=\eta\otimes X+X\otimes\eta,\qquad
        B=\eta\otimes\eta-X\otimes X ,
\]
identifying vectors and covectors by the metric.
The unused amplitude is zero. Use cutoffs in the box
and add the reflected variations.

These waves can be taken tangent to the constraints
with only lower order corrections. In fact the leading
symbols, up to nonzero scalar factors, are
\[
    \tr A-A(\xi,\xi),\qquad
         B(\xi,\cdot)-(\tr B)\xi,\qquad \tr B .
\]
They vanish for the stated choices and are jointly
onto. Solve in descending powers of $L$ by this same
symbol at each order. After any required finite decrease
of the residual use the bounded right inverse to make
the correction $o(1)$ in the indicated Sobolev norms.
This procedure takes only finitely many additional
orders of the background for each fixed $j$.

Along the unperturbed line the phase is constant, so
the lower order corrections vanish in the limit also
through fixed low orders of differentiation along it.
The first polarization varies $\mathsf V_{ba}$ to
leading order by an arbitrary multiple of
$\xi_a\eta_b$, using the phase factor $i$ as needed.
Indeed the variation of the normal is
$-L^{-1}A(X,\cdot)$ times the wave, and the leading
term in the bracket differentiates this in direction
$a$. The second polarization varies the transverse
velocity by a multiple of $\eta\otimes\eta$.
The variation of the flow line itself tends to zero.
As the directions vary in any open arc, the first
matrices span the trace free matrices and the second
span the symmetric matrices. Thus one may vary
$\mathsf P,\mathsf R$ freely with zero limiting
variations of $c,d,\mathsf Q_x$. The spanning choices
can be made on short subintervals and combined by
a partition of unity. This proves density by
\eqref{e:odd-graph} and the submersion to a flat section.

Work in compact tubes about the chosen circles.
Only finitely many speeds at the pole are possible
by the maximum bound. Remove the odd speeds $n\ge3$
in descending order. At each step the set of labels
with this speed and $F=-J$ is compact by upper
semicontinuity and the previous exclusions. The
codimension in $\mathcal H$ is $n+1>3$. By density
the differential in the data covers the normal space.
Finitely many variations suffice by compactness.
Integrate them to a disk in the constraints by the
implicit function theorem. In its product with the
three labels the inverse image has codimension $n+1$,
so its projection to the disk is null. Compactness
excludes new intersections outside the chosen charts
for small changes. This removes the level by an
arbitrarily small perturbation.

At the remaining pole the additional condition of
tangency to $\ell$ imposes two more equations. Indeed
use local sphere coordinates for $F$ and a smooth unit
representative of the line, extended off the pole
locally. The waves above divided by $L$ have zero
limiting variation of the profile, and in its
derivative along $\ell$ give the original variations
multiplied by $i\,\dd\varphi(\ell)$. To see this,
on neighbouring lines the oscillatory factor can
be taken outside the linearized integrals since it
is constant along each line. Differentiating their
coefficients gives only lower orders. The correcting
remainder can again be made small through these
derivatives. The directions with $\dd\varphi(\ell)\ne0$
still contain an open arc. Thus the two derivatives
of the endpoint in this direction are free in addition
to its two values. The same projection argument
excludes tangency.

All the choices require just finitely many disks at
fixed torus and segment scales. One can reserve the
orders for the wave construction backwards through
this finite list, starting with smooth data. The
conclusion is open already at a fixed low order
sufficient for two label derivatives of the profile
in $\mathcal H$ and for Theorem~\ref{t:shear-crossing}.
Indeed the higher speeds stay excluded by compactness
and upper semicontinuity, while the minima and the
strict line condition persist by the implicit function
theorem. This openness allows arbitrary perturbations
in the vacuum constraints.
\end{proof}
\section{A second family of shear reversals}\label{s:second-shear}

Consider a minimum of $\mathcal J$ at which the contracting
direction passes from the longitudinal axis into the
transverse plane. Near the minimum the two components of
the velocity $p$ in \eqref{e:odd-zero} have a second use.
They give the two entries of a shear reversal along the
new axis. One comes from the second fundamental form and
the other from a spatial bracket. We follow this change
of direction in the vacuum evolution.

Work in harmonic time with a smooth positive initial
lapse, transporting the labels along the normals. At
each of two times use a specified orthonormal frame to
observe $\mathcal J$. The two frames will be given below.
Call a minimum with value $-1$ simple on a disk if the
Hessian restricted to the disk is positive definite.

\begin{theorem}\label{t:second-shear}
For any positive integer $n$ there are vacuum data on
$\TT^3$, depending on a small $\varepsilon>0$, with
$n$ disjoint circles of simple minima on the initial
surface. Use fixed transverse disks to these circles.
At time
\[
                        T=20\log(1/\varepsilon)
\]
the principal axis of fastest contraction has changed
by a right angle, up to an error tending to zero,
in Fermi transport along the original labels. The
distinguished axes used for the two observations
agree with these principal axes up to $o(1)$.
Within label distance $O(\varepsilon^{1/3})$ of
each original circle there are at least
\[
                c_*\,\varepsilon^{-1/3}\log(1/\varepsilon)
\]
disjoint circles of simple minima for the new axis,
where $c_*>0$ is independent of $\varepsilon$.
Here label distances use fixed coordinates on the
initial torus. At both observations the segments are
regular.

On each transverse disk take a meridian enclosing
the corresponding new minima at time $T$, of radius
comparable to $\varepsilon^{1/4}$. It can be chosen
so that $\II$ and $\SI$ both have winding of modulus
two on it. There are two points on the meridian at
which every causal geodesic through the event sees
a passage. Every future inextendible timelike
geodesic has finite proper length from the initial
surface.

These assertions, with strict margins on the counts
and distances, hold on nonempty open sets in the
vacuum constraints at a fixed high finite Sobolev
order.
\end{theorem}

The choice of scale in the second count will be
$(a_*\varepsilon)^{1/3}$, where $a_*$ is the size of the derivative
of the new shear in a direction of bounded nonzero
length. The factor $\varepsilon$ measures the optical
speed in that direction. We first explain how to
separate it from the scale of the initial reversal.

\subsection{Realizing a family of cones}

Take a spacelike Killing coordinate $A$ and use the
reduction of \eqref{e:twist-invert}. Write the target
as $\Phi=(\widehat P,\widehat Q)$ with
\[
       \lambda=e^{-\widehat P},\qquad
       \omega=-\widehat Q,\qquad
       \dd\widehat P^2+e^{2\widehat P}\dd\widehat Q^2 .
\]
The base coordinates are $y,B=b/\varepsilon$, where
$y,b$ have fixed periods. Also put $A=a/\varepsilon$
with $a$ of fixed period. At $\varepsilon=0$ in the
equations, $b$ will be a parameter. The desired
solution in this limit has base metric
\begin{equation}\label{e:second-base}
       e^{L_0/2}(-e^{-2\tau}\dd\tau^2+\dd\xi^2)
                                   +e^{-2\tau}\dd B^2 .
\end{equation}
Here $\Phi$ is any local Gowdy solution in $(\tau,\xi)$
and $L_0$ is its metric function from
Section~\ref{s:reductions}. The full metric is the
Ernst transform with $P=\tau-\widehat P$ and Killing
coordinates $A,B$. Indeed use $\zeta=B,\chi=\xi$ in
\eqref{e:twist-invert} and the connection $Q\,\dd B$.

We prescribe arbitrary smooth initial fields
$\Phi,\mathcal U=\partial_\tau\Phi$ at $\tau=0$ on
a rectangle in $(\xi,b)$, with $\mathcal U$ nowhere
zero. The following construction gives exact vacuum
data converging to the required family, through
arbitrarily many fixed orders of ordinary derivatives.
The comparison of frame coefficients uses the
coordinates $(\xi,b,a)$, so the two transverse
optical vectors tend to zero.

Use periods large enough to contain the rectangle
and its disjoint reflections in $\xi,b$. Extend the
fields periodically, even in $b$ and invariant under
reflection of $\xi$ accompanied by reversal of
$\widehat Q$. They can be constant off slightly
larger rectangles with $\Phi=0$, $\mathcal U$ in
the first target direction and $|\mathcal U|>0$
everywhere. To extend the vector use its logarithmic
length and a lift of its angle on the rectangle.
Choose $c_0>0$ by
\[
  \partial_\xi\log c_0=\tfrac12\mathcal U\cdot\Phi_\xi,
       \qquad y=\int_0^\xi\frac{\dd\xi'}{c_0(\xi',b)},
\]
with the multiplicative constant fixing the $y$ period.
The integrand in the first equation is odd in $\xi$.
Put
\[
   \Pi=c_0\mathcal U,\quad
   k_0=c_0(|\mathcal U|^2+|\Phi_\xi|^2)/4,\qquad
   f=\tfrac12\Pi\cdot\Phi_y,\quad
   g=\tfrac12\Pi\cdot\Phi_b .
\]
Here $\Phi_b$ in the definition of $g$ is taken
at fixed $y$.
We have $(c_0)_y=f$. Arrange also
\begin{equation}\label{e:second-average}
          \partial_b\int k_0\,\dd y=\int g\,\dd y .
\end{equation}
In fact the right hand side is odd in $b$. The
left integral before differentiation equals
$\int(|\mathcal U|^2+|\Phi_\xi|^2)\,\dd\xi/4$.
Increase $|\mathcal U|^2$ in a spare region with
$\Phi=0$ by an even bump in $\xi$ times an even
positive function of $b$. This leaves $c_0,y,g$
unchanged. Using a primitive of the right hand side
plus a sufficiently large constant gives the claim.

On the base use the flat initial metric
$\dd y^2+\dd B^2$, target data $(\Phi,\Pi)$ with
$\Pi$ the unit normal derivative, and second form
$\left(\begin{smallmatrix}-k&w\\w&-c\end{smallmatrix}\right)$
in order $y,B$. By the reduced Ricci equation the
constraints are
\begin{equation}\label{e:second-constraints}
 \begin{aligned}
   c_y+\varepsilon w_b&=f,\qquad
    w_y+\varepsilon k_b=\varepsilon g,\\
    kc-w^2&=(|\Pi|^2+|\Phi_y|^2+
                          \varepsilon^2|\Phi_b|^2)/4 .
 \end{aligned}
\end{equation}
Start with $k=k_0$, $w=\varepsilon w_1$,
$c=c_0+\varepsilon^2 c_2$, choosing periodic
primitives of zero $y$ mean by
\[
           (w_1)_y=g-(k_0)_b,\qquad
                          (c_2)_y=-(w_1)_b .
\]
These exist by \eqref{e:second-average}. Only the
scalar equation has an error, of order $\varepsilon^2$.

For the correction add
\[
            (u_{yy},-\varepsilon u_{yb},
                       \varepsilon^2 u_{bb}+d)
\]
to $(k,w,c)$, with $d$ constant and $u$ of zero mean.
This preserves the first two equations. We give
the uniform estimate for the scalar linearization
since the lengths of the two periods are very
different. Write $\nabla_\varepsilon=(\partial_y,
\varepsilon\partial_b)$ and $H=\nabla_\varepsilon^2 u$.
The linearization is
\[
       M:H+kd,\qquad M=\begin{pmatrix}c&w\\w&k\end{pmatrix}.
\]
The eigenvalues of $M$ have fixed positive lower and
upper bounds. With $\chi=\tr M/|M|^2$ we have
$|I-\chi M|\le\rho<1$ in Frobenius norm. Thus
\[
       (1-\rho)\|H\|_2\le\|\chi M:H\|_2
\]
by $\|H\|_2=\|\tr H\|_2$. Evaluating at the extrema
of $u$ gives $|d|\le\|M:H+kd\|_\infty/\inf k$.
Commuting ordinary derivatives into the estimate
therefore gives, for each fixed large $j$,
\begin{equation}\label{e:shear-elliptic-inverse}
   \|H\|_{H^j}+|d|\le C_j\|M:H+kd\|_{H^j}
\end{equation}
in the fixed coordinates $(y,b)$. The same argument
applies on the straight path from $(I,1)$ to $(M,k)$.
For each positive $\varepsilon$ the Hessian norm
is equivalent to the $H^{j+2}$ norm on zero mean
functions. Continuation from the Laplacian gives
surjectivity. The quadratic remainder is bounded
by $C_j(\|H\|_{H^j}+|d|)^2$ with the corresponding
difference bound. Hence the correction is
$O(\varepsilon^2)$ in \eqref{e:shear-elliptic-inverse}.

The spatial connection can be taken as $Q\,\dd B$,
with $Q_y=-e^{2\widehat P}\Pi^{\widehat Q}$.
This has a periodic primitive by the target reflection.
Its time derivatives in the gauge with zero time
component are given by \eqref{e:twist-invert}. This
lifts the data to the three-torus. Indeed one may
solve the reduced Einstein and wave map equations
locally in wave coordinates, and the twist equation
preserves the zero flux on the torus. Equivalently
the local lifts to vacuum give the constraints on
the initial surface. Choose harmonic time $\tau$
on the lift with initial lapse
$e^{\widehat P/2}/c_0$. For $\varepsilon=0$ this is
the areal clock of \eqref{e:second-base}, since
$e^{L_0/4}=1/c_0$ initially by the equation for $c_0$.
The two diagonal entries of the base second form
are then $-k_0,-c_0$ directly from \eqref{e:second-base}.
In the unit frames of this prescription the initial
fields $W,D$ of \eqref{e:fields} differ from their
limiting ones by $O(\varepsilon)$ through the required
orders. Every $B$ derivative of a coefficient carries
the factor $\varepsilon$, and the mixed second form
on the base has this same order.

\subsection{The first minima}

Fix a small $h_0>0$. On the initial rectangle put
$\Phi=0$ and use the two target components as one
complex number, taking
\[
   \mathcal U=\frac{2(x+i\sqrt{h_0}\,b)}
                    {h_0(x^2+h_0 b^2)},\qquad
        \xi=\xi_0+x^3/3+h_0 b^2 x .
\]
Take $|x|\le2$ and $b$ in a small fixed interval
$[b_0,2b_0]$, enlarging the rectangle a little if
necessary. We use flat cone sections about centres
$\xi_c$ near $\xi_0$. In the formula for $T$ in
Section~\ref{s:odd-speeds} the spatial current
vanishes. In the variable $x$ this gives precisely
the shear transport of \eqref{e:shear-generator}
up to complex conjugation, with
$\lambda=\xi_0-\xi_c,\eta=b,p_2=c_3=0$.
Proposition~\ref{p:shear-count} gives at least $n$
simple maxima with value one if $h_0$ is small
enough. These are minima with value $-1$ in the
lift by the last calculation of \eqref{e:odd-zero}.

Perturb the prescribed $\Phi,\mathcal U$ slightly
so that the speed of the solution before the Ernst
step is zero at all the selected maxima. Here the
label space has dimension two, and the higher even
speeds have codimension at least three by
Theorem~\ref{t:odd-speed}. We can therefore use the
descending argument of Theorem~\ref{t:resolved-shear}.
In this case all profile variations are available
directly. Along an interval prescribe the two components
of $\Phi_\xi$ in a parallel frame by integrating the
frame and curve equations, fixing the value and
frame at the right endpoint. The components of
$\mathcal U$ are free. Smooth variations on the segment
extend to the rectangle with a cutoff and suffice
by density. The prescription at the start of the
proof then applies to the perturbed family.

Keep $h_0$ and the resulting family fixed. Write
$p(\xi,b)$ for the two component limit of the target
velocity in the parallel gauge of each cone. The
argument at zero in \eqref{e:odd-zero} shows that
this is smooth and has a simple zero at each selected
centre. The signed components in the original target
frame will be denoted by $r,q$, so
\[
       r=\widehat P_\tau,\qquad
         q=e^{\widehat P}\widehat Q_\tau .
\]
At a zero of $p$ these converge exponentially to zero
and their differential in the labels converges to
an invertible matrix. Indeed the rotation from the
parallel frame at the centre converges exponentially
there, and its first label derivatives grow at most
linearly there by the angle equation. The product
of this growth with the decaying velocity tends to
zero.

\subsection{Comparison in the changing frame}

We give the estimates on small fixed label disks about
the selected zeros. Use a star for the limiting fields,
with $b$ a parameter. We may rotate the initial Fermi
frames smoothly on the disks. In the limit the two
Killing directions rotate only within their plane.
The angular speed is $W/2$ in terms of the scalar
$W=-e^{-\tau+\widehat P}\widehat Q_\xi$ in
Section~\ref{s:reductions}, up to sign.

Here and below $\sigma>0$ can be taken arbitrarily
small by shrinking the disks and using sufficiently
many fixed derivatives. On the disks, for large
$\tau$, the fields $W^*$ are close to the flat state
with the fast contraction in the $B$ direction of
the triangular coframe. They and the rotations into
that coframe have bounds $C e^{\sigma\tau}$ through
any prescribed fixed number of ordinary derivatives.
The scalar $W$ just displayed and $X=-e^{-\tau}
\widehat P_\xi$ are $O(e^{-(1-\sigma)\tau})$ in
those orders. These bounds follow from the low speed
calculation at zero in Section~\ref{s:gowdy-ends},
including $b$ among the differentiated parameters.
In fact $|r|,|q|$ stay small there. For the lapse use
$L_{0,\tau}=-|\widehat U|^2-|\widehat R|^2$ with the
two target currents as in \eqref{e:odd-graph}.
We can take Fermi axes agreeing in the limit with
the triangular axes by integration of the decaying
angular speed. In these frames the sole nonzero
limiting optical vector is $e^{-\tau}\partial_\xi$.

Write
\[
                  Y=W-W^*,\qquad Z=D-D^*
\]
for differences in the Fermi system. Here $W$ again
denotes the full array and the vector field coefficients
use $(\xi,b,a)$. We claim on smaller disks that through
time $T$,
\begin{equation}\label{e:second-close}
      \|(Y,Z)\|_{C^{10}}\le C\varepsilon e^{2\delta\tau},
                       \qquad |Z|\le C\varepsilon ,
\end{equation}
where $\delta>0$ is as small as required, chosen
before $\sigma$. There is no loss of regularity from
the inverse frame in this comparison. The limiting
fields solve \eqref{e:sym}, \eqref{e:transport}
with the two transverse vectors set to zero, and the
exact fields are independent of $a$. On every fixed
time interval the difference is $O(\varepsilon)$
in any required fixed orders. Indeed the Gowdy
family is regular there by the characteristic bounds,
and the symmetric difference energy in the fixed
coordinates applies on the whole torus. For positive
$\varepsilon$ the frame stays invertible as long
as the fields remain bounded on a finite interval
by \eqref{e:transport}.

For the longer comparison start at a large fixed
$\tau_0$ on the disks. Put $\beta=1/40$ and
$0<\delta\ll\beta$. With $0<d_*<\delta/10$ use
the temporary bounds
\begin{equation}\label{e:second-bootstrap}
   |Y|+e^{d_*\tau}|Z|\le C_0\varepsilon e^{\delta\tau},
     \qquad |(Y,Z)|_{C^1}\le \varepsilon^{1/2}.
\end{equation}
Thus $|D|\le 2e^{-\beta\tau}$ up to $T$ for
sufficiently small $\varepsilon$. Retreat the disk
boundaries at speed $4e^{-\beta\tau}$, with $\tau_0$
large enough to retain a fixed interior.

Let $E_j$ be the sum of the ordinary $H^j$ norms of
$Y,e^{d_*\tau}Z$ on these disks. At a large order
$j$ the symmetric energy gives
\begin{equation}\label{e:second-energy}
        E_j'\le C E_j+C_j e^{\sigma\tau} E_{j-1},
\end{equation}
where $C$ is independent of $j$. Choose $\sigma$
small after $j$ and take $\tau_0$ sufficiently large.
For details, in the equation for $Y$ the principal
part is $\cA_W(D)Y$. Its commutator costs at most
\[
     C_j\big(\|\partial Z\|_\infty\|Y\|_{H^j}
                      +\|\partial Y\|_\infty\|Z\|_{H^j}\big)
\]
by the product estimate since $D^*$ is spatially
constant. The term $\cA_W(Z)W^*$ costs
$C_j e^{(\sigma-d_*)\tau} E_j$. In the reactions
the highest derivative on the difference has a
bounded coefficient independent of $j$. A derivative
on the background leaves the second term of
\eqref{e:second-energy}. Products of differences
are small by \eqref{e:second-bootstrap}. In
\[
      Z'=-\cG(k)Z-\cG(k-k^*)D^*
\]
the last term has the factor $e^{(d_*-1)\tau}$ after
weighting. The product of $k-k^*$ with $Z$ is still
small in the weighted estimate. All disk constants
are uniform since the radii are bounded below.

Interpolation bounds the last term of
\eqref{e:second-energy} by $E_j+C'_j e^{j\sigma\tau}E_0$.
Take $j\sigma<\delta$ and take $C_0$ large enough
to dominate the initial $E_j(\tau_0)/\varepsilon$.
It follows that $E_j\le C_j C_0\varepsilon e^{C'\tau}$
with $C'$ independent of $j$. By interpolation with
$E_0$ and embedding in two dimensions,
\[
        \|(Y,Z)\|_{C^{10}}\le C_j C_0\varepsilon
                                           e^{2\delta\tau}
\]
for $j$ chosen sufficiently large. This improves
the $C^1$ bound.

For the first bound in \eqref{e:second-bootstrap}
use the equations at fixed labels. The constant
reaction on $(Y,e^{d_*\tau}Z)$ at the flat state
has upper spectral rate at most $d_*$ by
\eqref{e:reaction}. Choose an equivalent norm giving
upper rate $\delta/3$. The closeness to the flat
state keeps it below $\delta/2$, apart from
integrable couplings of sizes
$C e^{(\sigma-d_*)\tau},C e^{(d_*-1)\tau}$.
The input from $\cA_W(D)Y$ is bounded by
$C_j C_0\varepsilon e^{-(\beta-2\delta)\tau}$.
Its integral with the growth weight thus costs
an arbitrarily small fraction of the first bound
by taking $\tau_0$ large. The constants multiplying
$C_0$ here can be fixed before $\tau_0$, using
the background bounds on the original disks.
Take $C_0$ large after $\tau_0$ to absorb the
initial term. This proves the improvement and
continuation by Section~\ref{s:local}.

Finally the least eigenvalue of $\cG(k^*)$ is
bounded below by $-C e^{-(1-\sigma)\tau}$.
Indeed in triangular axes the $B$ entry is
$(r^2+q^2+X^2+W^2)/4$ and the mixed entry is
$W/2$ in the Gowdy notation. Integrating for $Z$
with $|Y|$ integrably small proves the second
bound of \eqref{e:second-close}.

\subsection{The new segment}

We take the triangular axes of the limiting solution
at time $T$, using the very same rotation from the
Fermi frame on the exact solution. At entry take the
initial axes in order $A,B,\xi$, and now take the
order $A,\xi,B$. Write $X_{\rm n}$ for the new third
vector, acting in the fixed labels. The comparison
is now made on the time $T$ section. We have
\begin{equation}\label{e:second-direction}
    |X_{\rm n}|\le C\varepsilon,\qquad
    X_{\rm n} b=\varepsilon
                    \big(e^{L_0/4}+o(1)\big).
\end{equation}
The first bound follows from \eqref{e:second-close}.
For the second follow the column $D b/\varepsilon$
by the transport equation. With $k^*$ it is precisely
the column for the $B$ coordinate in the limiting
metric, read in the Fermi frame. In the triangular
frame its third entry is $e^{L_0/4}$ by
\eqref{e:second-base}. The initial columns agree, and
the estimate for the least eigenvalue used above
gives the $o(1)$ error by integration.
At each zero of $p$ the exponential in
\eqref{e:second-direction} has a strictly positive
limit since the target currents decay there.

Put
\[
        d_0=(r^2+q^2)/4,\qquad
                  P_*=\tfrac12(-r+i q).
\]
At each original zero of $p$ the value of $P_*$
is $O(e^{-T/4})$ by \eqref{e:odd-zero}. Its label
differential tends to an isomorphism there. Consequently
$P_*$ has a zero within $O(e^{-T/4})$, with differential
and inverse uniformly bounded at the zero. Here and
in what follows the ordinary derivatives through
order eight of $P_*$ and $X_{\rm n}/\varepsilon$
are bounded by $C\varepsilon^{-\nu}$, with $\nu$
as small as desired by \eqref{e:second-close}.
In particular the second derivative bound suffices
for the preceding assertion about the zero.

Work on the label disk with the vector field induced
by $X_{\rm n}/\varepsilon$, all coefficients being
independent of $a$. At the new zero put
\[
       a_*=\varepsilon^{-1}|X_{\rm n}P_*|,
             \qquad h=(a_*\varepsilon)^{1/3}.
\]
Then $a_*$ has fixed positive upper and lower bounds
by \eqref{e:second-direction}. Take flow coordinates
$y_*,b_*$ with origin there and
$X_{\rm n}=h^3\partial_{y_*}$ on functions independent
of $a$. Choose the base curve so that after a constant
rotation of the complex plane the linear part of
$P_*$ is $y_*+i b_*$. In
$y_*=h x,\ b_*=h^{3/2}\eta$ this gives, after that
rotation,
\begin{equation}\label{e:second-expansion}
         P_*=h x+i h^{3/2}\eta+h^2 p_2 x^2
                                       +O(h^{5/2-\rho}),
                    \qquad |p_2|\le C h^{-\rho}.
\end{equation}
Here $\rho=1/20$ suffices and the estimates hold
through four derivatives in $x,\eta$ on the rectangles
of Proposition~\ref{p:shear-count}. Indeed the
parametrized flow uses length $O(h)$ and its first
derivative equation costs $O(h\varepsilon^{-\nu})$
in integral norm. Further derivatives have at most
fixed powers of $\varepsilon^{-\nu}$ by the same
equation. Take $\nu$ small enough for these powers
to cost at most $h^{-\rho}$ in the Taylor estimates.

In the new frame \eqref{e:areas} gives
\begin{equation}\label{e:second-shear}
 \begin{aligned}
    \mathsf P&=\tfrac12(r-d_0)S(1)+O(h^{3-\rho}),\\
    \mathsf R&=-\tfrac12 q S(i)+O(h^{3-\rho}),
                 \qquad \mathsf Q_x=\tfrac12 q J+O(h^{3-\rho}),\\
           c&=d_0+O(h^{4-\rho}),\qquad d=O(h^{4-\rho}).
 \end{aligned}
\end{equation}
Here $r,q$ in the first two lines are in the original
target frame, before the constant rotation in
\eqref{e:second-expansion}. For the first two lines
use \eqref{e:second-close} and the formula for the
triangular fields in Section~\ref{s:reductions}.
In fact the limiting diagonal entries in the new
order are
\[
      -r/2,\qquad r/2-d_0-(X^2+W^2)/4,\qquad r/2-1 .
\]
The only bracket needed to leading order is the
coefficient $q$ in the $A$ direction of the bracket
in order $\xi,B$. In passing to the rotating frame
its spatial derivatives are taken with the actual
optical vectors, with the same comparison error.
The estimates for the first two lines of
\eqref{e:second-shear} apply also before scaling
the labels, with arbitrarily small losses in the
exponents.

For the improved trace estimates use the constraints.
At this section all the optical vectors have size
$O(h^{3-\rho})$ through the required derivatives,
and the lapse gradient and the three frame divergences
have this same bound. For the latter use the limiting
bracket just described, which has no contraction.
In the scalar constraint of \eqref{e:constraints}
subtract the equation on the limiting fields.
The linear part at the flat state on the left is
$-2c$, and the other algebraic differences cost
$O(h^{4-\rho})$ since $|r|+|q|=O(h)$.
The divergence derivatives cost $O(h^{6-2\rho})$.
For the third momentum constraint the left side
$D_i\cG(k)_{i3}$ has size $O(h^{4-\rho})$. Indeed
the mixed velocities and their label derivatives
are $O(h^{3-\rho})$, and the ordinary first derivatives
of $c$ are $O(h)$ up to the small derivative losses,
using the unscaled comparison with $d_0$.
The connection terms on the right at the flat
velocity give $d$, and inserting the leading diagonal
velocity correction with the sole leading bracket
gives zero. The remaining terms are $O(h^{4-\rho})$.
All product estimates here use $\nu$ sufficiently
small for the sum of the losses to be below $\rho$.
This proves the last line of \eqref{e:second-shear},
including the scaled derivatives.

Finally, writing $\mathcal T$ for the transport
matrix, conjugate the segment equation by the change
$\mathcal T\mapsto\exp(i s S(1)/2)J\mathcal T J^{-1}$ of
\eqref{e:odd-zero}. The two terms from $q$ produce
one constant shear component, while the diagonal
shift cancels $d_0$ to leading order. Explicitly
the new equation is
\[
      \frac{\dd\widehat{\mathcal T}}{\dd s}
         =-\frac{i S(P_*)+O(h^{3-\rho})}{\Delta}
                                         \widehat{\mathcal T} .
\]
This follows by matrix multiplication, using
$\Delta-d_0=O(h^{4-\rho})$. The constant rotation in
\eqref{e:second-expansion} is now allowed by conjugation.
The scalar reading has changed sign. Thus we need
maxima with value one for this last equation.

By \eqref{e:second-expansion}, $c$ has the expansion
in \eqref{e:shear-entry} with $c_3=2\Re p_2$.
In particular $c>|d|$ throughout the segments with
$\eta$ in the prescribed positive interval. The
proof of Proposition~\ref{p:shear-count} applies
also to $|p_2|+|c_3|\le C h^{-\rho}$ here. For
detail, the phase shifts $a_0,b_0$ and their fixed
derivatives now cost $O(h^{-\rho})$, so the phase
Jacobian has the same leading term. The Taylor
remainder after division by $h$ in the diagonal
integrals is $O(h^{1-2\rho})$ in addition to the
errors from \eqref{e:second-expansion}. The extra
off-diagonal term $x^2\Im p_2$ costs
$O(h^{1-\rho})$ in the variation of the outer
rotation and $O(h^{1/2-\rho}+h^{1-2\rho})$ in the
integrals of the quadratic phase correction. On
$|x|\le N\sqrt h$ its integral tends to zero.
These estimates apply also to the phase derivatives
as in \eqref{e:shear-reading}. The matrix error in
the last equation has integral $O(h^{1-\rho})$
by \eqref{e:shear-generator}, since the change to
$x$ cancels $\Delta$. Thus the count and the simple
zeros persist.

The resulting minima lie within $O(h)$ in the
original labels by the flow coordinates. The initial
minima themselves have moved by $O(\varepsilon)$
under the lift from the limiting family. At entry
the $\xi$ direction has strictly fastest contraction
in that family by the large size of $|\mathcal U|$
in the prescribed rectangle. At the final section
the $B$ direction has this property up to $o(1)$
by \eqref{e:second-shear} and the diagonal formula.
The former direction stays orthogonal in Fermi
transport to the entire limiting Killing plane.
This proves the claimed change of principal axis.
Independence of $a$ gives circles of minima.

\subsection{The Weyl readings around the minima}

On each transverse disk use the meridian
\[
          r-iq=R e^{i\theta},\qquad R=\varepsilon^{1/4},
\]
at time $T$. The coordinate and derivative bounds
for $P_*$ show that this curve encloses the smaller
rectangle used for the second count. For the
curvature calculation put $w=r-iq$ and use the
algebraic part of Gauss and Codazzi with diagonal
velocity
$(-r/2,r/2-d_0,r/2-1)$ and bracket $c_{231}=q$.
By the formula in Lemma~\ref{l:read}, the three
diagonal entries of this approximation to $N^2\cW$
are, up to conjugation,
\[
       w/2+O(R^2),\quad -w/2+O(R^2),\quad
                                     w^2/4+O(R^3).
\]
The last entry uses
$d_0(1-r/2)-q^2/2$ for the electric part.
Consequently the two readings in this approximation
are
\begin{equation}\label{e:second-weyl}
        N^4\II=w^2/2+O(R^3),\qquad
                      \SI=27w^2/16+O(R^3)
\end{equation}
through a $\theta$ derivative. The remainders have
derivatives $O(R^2)$ in $r,q$.

By \eqref{e:second-close} the matrix error is
$O(\varepsilon^{1-\nu})$, including one time
derivative and one ordinary label derivative taken
separately. Indeed the optical derivatives of the
fields have this same bound, and for the time
derivative use \eqref{e:sym} and the frame equations.
The rotations used in \eqref{e:second-shear} have
exponentially small time derivative in the limiting
comparison. All these estimates apply also on the
larger meridian since they use the unscaled comparison.
Here $\nu$ may again be arbitrarily small. The
first and second matrix differentials of $\SI$ cost
$O(1)$ and $O(R^{-2})$ along the segment between the
two matrices, by \eqref{e:read}, since the cubic trace
is $O(R^4)$ there. As the time derivative of the
approximating matrix is $O(R^2)$, this preserves
\eqref{e:second-weyl} and gives
\[
       \partial_\tau\SI=\tfrac{27}{8} i q w^2+o(R^3),
                   \qquad |D\SI|=o(R^3).
\]
Indeed the target equations give
$r_\tau=q^2+O(e^{-T})$, $q_\tau=-rq+O(e^{-T})$
at fixed labels, using the small bounds on the
spatial currents and their optical derivatives.

Both windings now follow from \eqref{e:second-weyl}.
In particular $\II$ must vanish somewhere inside
the meridian. The negative real crossings of $\SI$
on it are near $\theta=\pm\pi/2$, where the time
derivative of its imaginary part has magnitude
comparable to $R^3$. The derivative along any causal
geodesic there has the same sign in increasing
harmonic time. This proves the assertion about
passages.

The initial mean curvature is bounded above by
a strictly negative constant. Indeed in the limiting
family the trace in the areal clock is
$-(3+V^2+W^2+X^2+Y^2)/4$ and the initial lapse
is bounded. If the upper bound in unit normal time
is $-c<0$, the proper time from the initial torus
is at most $3/c$. A maximizing timelike segment from
the compact Cauchy surface is normal and has no
interior focal point, while the normal expansion
obeys $\dot\theta\le-\theta^2/3$ by the vacuum
Raychaudhuri equation.

For each fixed $\varepsilon$ the construction now
uses only finite regular intervals and strict
inequalities. Continuing the frames from their
initial values by Fermi transport and the prescribed
rotations, the implicit function theorem on the
disks and continuous dependence prove the open
assertion of Theorem~\ref{t:second-shear}.
\section{The speed and the shear at a multiple pole}
\label{s:gram-shear}

The scalar $\mathcal J$ detects the parity of an integral
speed. To distinguish the speeds at a pole we use a
matrix of moments. Its rank gives the exact speed.
Its determinant in the even case also gives the change
in optical length in the region surrounding a spike.
We keep the direction of the shear in this calculation,
since that direction enters the spectral transport
after a change of axes.

Use the Gowdy variables of Section~\ref{s:reductions} and
the matrices $H_i,A_i,B_i$ of Section~\ref{s:gowdy-ends}.
Number the solutions $0,\ldots,j$, with each step an
inversion followed by the Ernst transformation as in
\eqref{e:gowdy}. Put $t=e^{-\tau}$ and write $\ell_i$
for the metric function called $L$ in the Gowdy line
element. Choose the additive constants by
\[
       \ell_{i+1}=\ell_i+\log t+2\log(H_i)_{22}.
\]
This follows for both derivatives from the equations for
$L$, since the inverted $P$ is $\log(H_i)_{22}$.
Let $Z_i=Q_i+\mathrm i e^{-P_i}$ and $U_i=V_i+\mathrm i W_i$.

We use the product $L=N_0\cdots N_{j-1}$ of
\eqref{e:gowdy-product}. At infinity take the quotient
of the two entries of its second column,
\begin{equation}\label{e:gram-moments}
       G(\zeta)=\frac{L_{12}}{L_{22}}=
        \sum_{k=0}^{j-1} c_k\,\zeta^{-k-1}
                                   +O(\zeta^{-j-1}).
\end{equation}
Thus we keep also the coefficient depending on the last
integration constant $Q_j$. The coefficients through
$c_{j-2}$ agree with the construction in
\eqref{e:gowdy-series}, in the variable $\zeta$.

\begin{theorem}\label{t:gram-shear}
Let solution zero have limiting speed zero at a label.
On a neighbourhood all the $c_i$ have limits $g_i$.
Write
\[
    A_{0,\infty}=\begin{pmatrix}a&b\\ r&-a\end{pmatrix}.
\]
The limits satisfy, with $g_{-1}=0$,
\begin{equation}\label{e:gram-x}
 \partial_x g_k=\one_{\{k=0\}} b+2(k+a)g_{k-1}
                  -r\sum_{s+l=k-2}g_s g_l .
\end{equation}
At each label there with limiting speed zero for
solution zero, the limiting speed for solution $j$ is
\begin{equation}\label{e:gram-speed}
 v_j=j-2\operatorname{rank}
       (g_{\alpha+\beta})_{0\le\alpha<\lfloor j/2\rfloor,\,
                          0\le\beta<\lceil j/2\rceil}.
\end{equation}
In particular the full speed $j$ occurs precisely at
the common zeros of $g_0,\ldots,g_{j-2}$ on this set.

For $j=2m\ge2$ define
\[
 K=(g_{i+l})_{0\le i,l<m},\quad D=\det K,\quad
 w_i=g_{i+m},\quad z^t=(0,g_0,\ldots,g_{m-2}).
\]
Here $z$ has length $m$, with just the entry zero for
$m=1$. Use the coordinate vectors $e_0,\ldots,e_{m-1}$.
For $D\ne0$ define the real matrix $B$ by
\[
  d=-K^{-1}(a' e_{m-1}+b'w),\qquad
  B\binom{a'}{b'}=\binom{z^t d+b'g_{m-1}}{d_0}.
\]
Then $\det B=1$. For some $\sigma>0$, throughout
$|D|\ge t^\sigma$ in this neighbourhood,
\begin{equation}\label{e:gram-effective}
\begin{aligned}
 \ell_{2m}&=\ell_0+4\log|D|+O(t),\\
 H_{2m}&=B^t H_0 B+O(t),\\
 U_{2m}&=
 \frac{B_{11}+\overline Z_0 B_{21}}{B_{11}+Z_0 B_{21}}\,
                         U_0+O(t).
\end{aligned}
\end{equation}
For any prescribed finite number of ordinary derivatives,
including derivatives in auxiliary parameters, one can
retain these estimates by shrinking the neighbourhood
and decreasing $\sigma$. The required differentiability
of the solutions and the choice of $\sigma$ for that
number of derivatives can be made independently of $j$.
The constants in the bounds may depend on $j$ and on
the solutions.
\end{theorem}

A profile of integral speed $j$ can always be placed in
this description locally. Change the target chart so
that its limiting endpoint is finite, and descend $j$
times by the construction of Section~\ref{s:gowdy-ends}.
For example the first even case gives
\[
       Z_2=g_1-g_0^2/Z_0+O(t)
\]
in the indicated region, with $\sigma$ taken sufficiently
small. In this case the angle correction to the shear
depends only on $Z_0$.

\subsection{A Gram determinant on a circle}

Use the mean inner product on $|\zeta|=t$ with matrix
$H_0$. For two real vector polynomials $P=\sum v_k\zeta^k$
and $Q=\sum w_k\zeta^k$ this is
\[
                   (P,Q)_t=\sum_k t^{2k}v_k^t H_0 w_k .
\]
Write $[\,\cdot\,]_+$ for the polynomial part at infinity
and $\Gamma_j$ for the Gram matrix of the $j$ vectors
\[
                R_k=\binom{[G\zeta^k]_+}{\zeta^k},
                                  \qquad 0\le k<j .
\]
Use $\det\Gamma_0=1$. The exact formulas are
\begin{equation}\label{e:gram-exact}
  e^{P_j}=t^{j-2}\frac{\det\Gamma_{j-1}}{\det\Gamma_j},
  \qquad \ell_j=\ell_0+j(2-j)\log t+2\log\det\Gamma_j .
\end{equation}
To see this, use the second columns
$C_i=N_0\cdots N_{i-1}(0,1)^t$, $0\le i\le j$.
Their bottom entries are monic of degree $i$.
By \eqref{e:gowdy-series} the quotient of the entries
agrees with $G$ through order $\zeta^{-i}$, so $C_i$
differs from $R_i$ by a combination of the preceding
vectors. Direct multiplication gives
\[
    N_i^* H_i N_i=t H_{i+1},\qquad
                (0,1)H_i N_i=(0,\zeta(H_i)_{22})
                    \quad (|\zeta|=t).
\]
Hence $C_i$ has squared norm $t^i(H_i)_{22}$ and is
orthogonal to every later column. Indeed the integrand
for a later column has a factor $\zeta$ followed by a
polynomial. Multiplication of the squared norms gives
\eqref{e:gram-exact}, since $e^{P_j}=1/(t(H_{j-1})_{22})$.

The whole target metric has the variational expression
\begin{equation}\label{e:gram-min}
   (a',b') H_j\binom{a'}{b'}
     =t^{-j}\min_{\deg q<j}
       \left\|\binom{[G(q+b'\zeta^j)]_++a'}{q+b'\zeta^j}
                                                  \right\|_t^2 .
\end{equation}
In fact the first column of $L$ too is orthogonal to
the preceding $C_i$, by the same product calculation.
It is the derivative of $C_j$ with respect to $Q_j$
at fixed earlier solutions. The only coefficient of
\eqref{e:gram-moments} affected is $c_{j-1}$, with
derivative one by \eqref{e:gowdy-series}. Thus $L(a',b')^t$
is an admissible polynomial attaining the minimum.
Its squared norm gives the formula.

\subsection{Which minors give the speed?}

Work near a zero of the limiting speed of solution zero.
Given $\eta>0$, use the estimates of
Section~\ref{s:gowdy-ends} on a sufficiently small
neighbourhood. In any prescribed fixed number of ordinary
derivatives they give
\[
 |H_0|+|H_0^{-1}|+|B_0|+|Z_0|+e^{P_0}=O(t^{-\eta}),
 \qquad A_0=A_{0,\infty}+O(t^{2-\eta}).
\]
Here and in using these estimates we may first reduce
the growth exponent to allow for a fixed number of
products. The estimate for $A_0$ follows by integrating
$(A_0)_\tau=t^2\partial_x B_0$. Extra parameters commute
with the equations and obey the same estimates as
ordinary label derivatives. Use the small velocity proof
there with these derivatives included.

Use $w=\zeta+t^2/\zeta$ as independent spectral variable
for a moment. Put $[C](G)=C_{12}+2C_{11}G-C_{21}G^2$
for a trace free matrix. By \eqref{e:gowdy-product},
as identities through order $w^{-j}$,
\[
  \partial_\tau G=[\alpha A_0+t^2\beta B_0](G),\qquad
  (\partial_x+2\partial_w)G=[\alpha B_0+\beta A_0](G).
\]
Indeed the error from the term at the far end of the
product contains the derivative of its projective action,
$\det L/L_{22}^2=O(w^{-j})$, multiplied by a series
starting at order $w^{-1}$. In particular the temporal
equation gives successively
$c_i=g_i+O(t^{2-\eta})$, with the stated derivatives,
since $\alpha$ starts with $t^2/w^2$ and the change of
spectral variable makes an $O(t^2)$ correction to the
coefficients. Taking limits in the spatial equation gives
\eqref{e:gram-x}.

At a fixed label with speed zero for solution zero,
$H_0,H_0^{-1},A_0,t B_0$ are bounded. We may replace
$c_i$ by $g_i$ and $H_0$ by the identity in
$\det\Gamma_j$ at a cost of bounded positive factors,
even when several minors vanish. The following argument
explains why the errors in the moments cannot lower
the speed. Use series at infinity through order $w^{-j}$
and solve
\[
   \partial_\tau R=(\alpha A_0+t^2\beta B_0) R,\qquad
                   R(\infty,w)=\id .
\]
The coefficient of $w^{-k}$ in $R-\id$ is $O(t^k)$
for $k\ge1$. This follows by induction and integration
from infinity, since the same bound holds in the
generator. Thus $G$ is the quotient of the entries of
$R(w)(g(w),1)^t$ to the required order, where
$g(w)=\sum_{k=0}^{j-1}g_k w^{-k-1}$.

On vector polynomials of degree less than $j$ take the
linear map
\[
           P\longmapsto [ R(w) P(w)]_+,\qquad
                                w=\zeta+t^2/\zeta ,
\]
using polynomial part in $\zeta$. In the coefficient norm
with weights $t^k$ this map and its inverse are bounded.
It is triangular with identity diagonal and the entry
from degree $l$ to degree $k<l$ is $O(t^{l-k})$.
It takes the columns defined by $g$ to the columns defined
by $G$ up to a triangular change with unit diagonal.
In fact for column $l$ the relation
$P_1-g P_2=O(w^{-1})$ passes to the corresponding
relation with $G$, and the lower entry stays monic of
degree $l$. This proves the determinant comparison.

Consider now the coefficient matrix with moments $g_i$
and identity metric. Let $h_l$ be the rank of the first
$l$ pairs of rows, in order of increasing degree. By
eliminating the lower entries one finds
\[
 h_l=l+r_l,\qquad
 r_l=\operatorname{rank}
       (g_{\alpha+\beta})_{0\le\alpha<l,\ 0\le\beta<j-l}.
\]
The minimum sum of row degrees of a nonzero maximal
minor is $\sum_{l=1}^{j-1}(j-h_l)$. Indeed at least
$j-h_l$ rows of degree at least $l$ are required,
and retaining successive independent rows gives equality
simultaneously. The Gram determinant is a sum of squares,
so its order in $t$ is twice this sum.

The rectangular ranks satisfy
$r_l=\min(l,j-l,r_{\lfloor j/2\rfloor})$. To prove this
note $r_l=r_{j-l}$. Once $r_l<l$, the left kernel,
viewed as polynomials of degree below $l$, and its
multiple by the variable both lie in the next left
kernel. Their sum has dimension at least one greater,
by the highest degree. Thus $r_{l+1}\le r_l$ from the
first deficiency onwards. Every earlier rank is full.
At the first deficient index $l$ one also has
$r_l\le l-1$. Reflection about the middle then gives
the assertion. Consequently $\sum_{l=1}^{j-1}r_l=
r_*(j-r_*)$, where $r_*=r_{\lfloor j/2\rfloor}$.
Substituting in \eqref{e:gram-exact} gives
\[
          \ell_j=\ell_0+(j-2r_*)^2\log t+O(1).
\]
Since $\partial_\tau\ell_i\to-v_i^2$ by the cone energy
argument of Section~\ref{s:gowdy-ends}, this proves
\eqref{e:gram-speed}.

\subsection{The direction on the two sides}

Let $j=2m$. In \eqref{e:gram-min} use the first $m$
pairs of unweighted coefficients as coordinates for the
minimization. Their linear part in $q$ is a square matrix
$M$. Its determinant up to sign is $D(t)$, the determinant
of $K$ with $c$ in place of $g$. Indeed the lower entries
first give the coefficients of $q$ through degree $m-1$.
The top entries in reverse order give the Hankel system
for the other coefficients. Thus on $|D|\ge t^\sigma$
the inverse costs $O(t^{-\sigma})$, by cofactors and
the estimates for the moments.

Use now the weighted norm with matrix $H_0$ on each
coefficient, splitting degrees below $m$ from the
remaining degrees. The homogeneous subspace of the
minimization is the graph of a map $T$ from the first
part to the second with norm $O(t^{1-\sigma-\eta})$.
Indeed every input weight is at least $t^{m-1}$ and
every output weight at most $t^m$. The Gram determinant
therefore satisfies
\[
    \det\Gamma_{2m}
       =t^{2m(m-1)} D(t)^2\det(\id+T^*T),
\]
where $\det H_0=1$ was used at each degree. This proves
the first estimate in \eqref{e:gram-effective}.

Set the first $m$ pairs of coefficients in the affine
problem equal to zero. The resulting $q$ is
$\zeta^m\sum_{l<m} d_l\zeta^l$ with $d$ exactly as
in the theorem using the current moments. Reading degree
$m$ gives $B(t)(a',b')^t$ with this same substitution.
All higher coefficients are $O(t^{-\sigma})$ for unit
input. For a vector $(0,v)$ in the splitting just used,
its squared distance to the graph is
$(v,(\id+TT^*)^{-1}v)_t$. After division by $t^{2m}$
we can therefore use just the term of degree $m$ with
error $O(t^{2-C(\eta+\sigma)})$ for an absolute $C$.
Replacing $B(t)$ by $B$ costs another error of this
kind. This proves the second assertion.

Here $\det B=1$ follows already from the polynomial
calculation. For any fixed real moments with $D\ne0$
and $H_0=\id$ one can prescribe all the $c_i=g_i$
on a single section algebraically. Indeed each is
$Q_{i+1}$ plus a function of the preceding entries by
\eqref{e:gowdy-series}. Choose the $P_i$ successively
by the inversion and Ernst formula. The determinant of
the resulting $H_{2m}$ is one, whence $(\det B)^2=1$
by the limit. As a rational function $\det B$ thus has
constant sign. Taking just $g_{m-1}=1$ and all other
moments zero gives $B(a',b')^t=(b',-a')^t$.

The action $H_0\mapsto B^t H_0 B$ sends $Z_0$ to
\[
       \frac{B_{12}+Z_0 B_{22}}{B_{11}+Z_0 B_{21}} .
\]
Its derivative transports the complex orthonormal
velocity by the phase in \eqref{e:gram-effective},
since $\partial_\tau Z_0=-\mathrm i e^{-P_0}U_0$ and
$B$ is independent of $\tau$. To bound the errors here
one can recover $Z$ from $H$ as $(H_{12}+\mathrm i)/H_{11}$
and $U$ from its first time derivative. The positive
matrices and their inverses in the comparison cost
$O(t^{-C(\eta+\sigma)})$, using determinant one.

For clarity, after any fixed $k$ derivatives all the
errors just used are $O(t^{2-C_k(\eta+\sigma)})$, with
$C_k$ independent of the size of the matrices. Indeed
the coefficients of the finite linear systems and
their derivatives are bounded before the weights are
inserted. Differentiating an inverse inserts at most
one more inverse at each differentiation. In $T$ the
factor $t$ from the separation of the weights persists
also under $\partial_\tau$. The graph determinant has
the same error bound relative to one, by expanding at
$T=0$, where the first variation vanishes. The constants
in these estimates can depend on the matrix sizes.
First choose $\eta,\sigma$ sufficiently small for the
required derivatives, including one extra for the
velocity. This completes the proof of
Theorem~\ref{t:gram-shear}.
\contentspart{Optical length and the direction of contraction}
\section{A determinant for the optical length}
\label{s:widom}

Both the integer speed and the loss in optical length
can be found on the original Gowdy segment. The
operator for the calculation acts on two complex
components, independently of the size of the velocity.
At a positive pole of $\mathcal J$ the dimension of
its kernel is half the speed. When the kernel vanishes
a Fredholm determinant tells us how small the optical
vector for the next segment has become.

We use the linear system for the hyperbolic Ernst
equation as in Section~\ref{s:gowdy-ends}. Relations
between a metric coefficient and a tau function occur
also for the stationary axisymmetric Ernst equation
\cite{KN}. Our determinant is a Widom constant
in the sense of \cite{CGL}. Here the jump has moving
square root singularities. To compute the change in
the determinant we vary the currents first and take
a residue at each moving endpoint.

\subsection{Two transports on the initial section}

Work on $|x|\le t=e^{-\tau}$ with initial time zero
and centre $x=0$. Use $U=(V,W)$, $R=(X,Y)$ in the
triangular target frame, the matrix $S$ of
Section~\ref{s:shear-crossing}, and the metric function
$\ell$ of Section~\ref{s:gram-shear}. All the statements
below hold for $C^6$ initial currents. They apply also
to sections brought to these coordinates by a change
of the area and space units.

For $-2<w<2$, $w\ne0$, set $x=\cos s-w/2$ on the
initial section. Start with $T=\id$ at $s=\arccos(w/2)$
and integrate
\begin{equation}\label{e:widom-halves}
  T_s=\tfrac12\big(\sin s\,YJ+\mathrm i S(U+\cos s\,R)\big)T
\end{equation}
to $s=0$ if $w>0$, to $s=\pi$ if $w<0$.
With these end values put
\[
       K(w)=T^tT\quad (0<|w|<2),\qquad
       K(w)=\id\quad (|w|\ge2).
\]
Thus $K$ is symmetric and special unitary. At zero,
composition of the two halves gives
\begin{equation}\label{e:widom-match}
     \tfrac12\tr\big(K(0+)K(0-)^{-1}\big)=\mathcal J .
\end{equation}
In particular the halves join continuously at a positive
pole, that is, at $\mathcal J=1$.

Let $P_+$ denote orthogonal projection on the upper
Hardy space on the line. In Fourier coordinates it
retains nonnegative frequencies. For a matrix $K$ write
$T(K)=P_+ K|_{\ran P_+}$, with multiplication on
columns, and use the Fredholm determinant
\[
                       D(K)=\det(T(K)T(K)^*).
\]
For our continuous jumps the operator inside the
determinant is the identity minus a positive trace class
operator, as verified below.

\begin{theorem}\label{t:widom}
Suppose $\mathcal J=1$. The limiting speed $v$ at
the centre and the limiting length factor are
\begin{equation}\label{e:widom}
       v=2\dim_{\mathbb C}\ker T(K),\qquad
       \lim_{\tau\to\infty}
          e^{(\ell(\tau,0)-\ell(0,0))/4}=\sqrt{D(K)} .
\end{equation}
In particular the length factor is positive exactly at
speed zero. The jump and both quantities are determined
by the two initial currents alone.
\end{theorem}

The length in this assertion is the one occurring in
\eqref{e:second-direction}. The half transports can
also be used for the velocity differential needed in
\eqref{e:second-expansion}. We give that formula after
the proof.

\subsection{The jump at finite time}

Use a spectral variable $w$ off the real line, and take
$d=(w^2-4t^2)^{1/2}\sim w$ at infinity. The matrix
$G(\tau,w)$ is defined at $x=0$ by
\begin{equation}\label{e:widom-G}
 \partial_\tau G=\mathcal A G,\qquad G(0,w)=\id,\qquad
 \mathcal A=-\tfrac12 W J+
          \frac{w S(U)+2t S(R)}{2d}.
\end{equation}
It has determinant one. In fact for
\[
      E=\begin{pmatrix}e^{P/2}&Q e^{P/2}\\0&e^{-P/2}\end{pmatrix},
      \qquad H=E^t E,
\]
this is the temporal equation with generator
$\alpha A+t^2\beta B$ of \eqref{e:gowdy-product}
in the frame $E$. Indeed $E A E^{-1}=S(U)$,
$t E B E^{-1}=S(R)$ and
$E_\tau E^{-1}=(S(U)-W J)/2$.
In particular $G(\tau,\infty)=E(\tau)E(0)^{-1}$.
Away from the centre the spectral argument in the
generators is $w+2x$. The spatial generator is
\[
       -\frac{YJ}{2t}
         +\frac{(w+2x) S(R)+2t S(U)}
                        {2t\sqrt{(w+2x)^2-4t^2}} .
\]
Compatibility follows from the equations for $A,B$,
or by substituting the four current equations.

Use boundary values $G_\pm$ from the upper and lower
half planes and define
\[
                      K_\tau=G_-^{-1}G_+ .
\]
For $|w|<2t$ the two boundary values are complex
conjugates and unitary by \eqref{e:widom-G}. Thus
$K_\tau=G_+^t G_+$. Once $|w|>2t$ the temporal
generator is real and the jump stops changing. At the
crossing $|w|=2t$ we can instead integrate first along
the initial section to $w+2x=\pm2$ and then along
$w+2x=\pm2t$. The first transport for the upper value
is \eqref{e:widom-halves}, the second a real rotation,
since the singular terms cancel in the characteristic
direction. This computation is valid by taking the
limit from nonreal $w$. On the first segment the
endpoint singularity is integrable and on the second
the singular terms together are $O(|\Im w|^{1/2})$
on each fixed finite time interval. We have proved
\begin{equation}\label{e:widom-exterior}
             K_\tau=K\quad(|w|\ge 2t).
\end{equation}

Here are some regularity details for the determinant
calculation. On every finite time interval $G$ and its
inverse are bounded up to the two banks of the real
line, with continuous boundary values separately.
Indeed an inverse square root in \eqref{e:widom-G}
is integrable uniformly through each crossing.
At fixed positive time the only possible singularities
of the first $w$ derivative on the two banks are of
inverse square root order at $\pm 2,\pm 2t$.
At the moving endpoints one has, with
$L=G_w G^{-1}$,
\begin{equation}\label{e:widom-res}
                    L=\mathcal A/w+O(1).
\end{equation}
To see these assertions differentiate $G(\tau,t z)$
at fixed $z$. In the ordered integrals use time
$\tau-r$, so the spectral quotient in each generator
depends on $z e^{-r}$. Differentiation acts only on
the smooth currents and on the limit $r=\tau$.
The latter contribution costs at most an inverse
square root at $\pm2$ in $w$. Thus away from those
two points $(\partial_\tau-w\partial_w)G$ is bounded,
giving the assertions by \eqref{e:widom-G}. Near
$w=0$ the two branches are separately regular.
The same bounds hold after a smooth variation of
the currents.

A continuous matrix on the compactified line with
these bounds belongs to $H^{1/2}$ on the circle under
the Cayley change of variable. For instance the
difference quotient for a square root on a half
interval has square bounded by $C/(x+y)$ at positive
distances $x,y$ from the endpoint. Across the endpoint
use continuity and the same bound. Under the unitary
Cayley change the two Hardy spaces become the
nonnegative and negative Fourier modes. The two
off-diagonal blocks of multiplication are
Hilbert--Schmidt, since the sum of their squared norms
is $\sum |n|\,|\widehat K_\tau(n)|^2$ in the matrix
Euclidean norm. Consequently
\[
       T(K_\tau)T(K_\tau)^*
          =\id-P_+ K_\tau P_- K_\tau^*|_{\ran P_+}
\]
differs from the identity by a trace class operator.
The same holds for $K$ when its two limits at zero
agree. In both cases $P_-=\id-P_+$.

\subsection{The change in the length}

We prove the finite time identity
\begin{equation}\label{e:widom-finite}
                 \log D(K_\tau)=
                    \tfrac12(\ell(\tau,0)-\ell(0,0)).
\end{equation}
At finite time $T(K_\tau)$ is invertible by the
factorization $T(G_-^{-1})T(G_+)$. Each factor has
inverse given by the inverse symbol. With $F=K_\tau$
we also have $F^{-1}=G_-^t G_+^{-t}$ by symmetry.
Let $\delta$ denote variation in a smooth family of
the temporal currents and put $B=\delta G\,G^{-1}$
in this calculation. We use
\begin{equation}\label{e:widom-var}
\begin{aligned}
 \delta\log D(F)
   &=\frac{1}{2\pi\mathrm i}\int_{\RR}
            \tr\big((L_++L_-)(B_+-B_-)\big)\,\dd w\\
   &=-\frac{1}{2\pi\mathrm i}\int_{\RR}
            \tr\big((L_+-L_-)(B_++B_-)\big)\,\dd w .
\end{aligned}
\end{equation}

For the first equality, take the trace of
\[
        T(F)^{-1}T(\delta F)+
                 T(\delta F^{-1})T(F^{-1})^{-1},
\]
obtained by conjugating the logarithmic derivative of
the product. The differentiability in trace norm follows
from the two off-diagonal blocks, using the same bounds
for variations. By factorization the two terms are
\[
   T(G_+^{-1})T(G_-\,\delta F),\qquad
   T((\delta F^{-1})G_+^t)T(G_-^{-t}).
\]
The products of the respective symbols sum to zero.
For $T(a)T(b)-T(ab)$ the trace is
$-\sum_{n>0}n\tr(\widehat a(n)\widehat b(-n))$ by
the two off-diagonal blocks. If $a$ extends to the upper
half plane or $b$ to the lower one as here, it equals
$-(2\pi\mathrm i)^{-1}\int\tr(a' b)\,\dd w$.
Indeed the formula holds by Fourier series for smooth
symbols, then by radial approximation using the integrable
derivative and continuity. On the second term integrate
by parts. Substitution gives the first equality. The
second follows by integrating $\tr(L B)$ separately
in the two half planes, using $L=O(w^{-2})$ at
infinity and the endpoint bounds above.

In the second integral the integrand vanishes on
$|w|<2t$. There the difference is imaginary symmetric
and the sum real skew. It tends to zero also from the
exterior at the moving endpoints. In fact the leading
term in \eqref{e:widom-res} is real on the exterior.
The remaining term has continuous limits on each
bank by differentiation at fixed $z$, so its difference
at the endpoint is imaginary symmetric. On the exterior
we have
\[
 \partial_\tau(L_+-L_-)=[\mathcal A,L_+-L_-],\qquad
 \partial_\tau B_\pm=\delta\mathcal A+[\mathcal A,B_\pm].
\]
The commutators cancel in the trace. Differentiating
the second integral in \eqref{e:widom-var} now gives
\[
  \partial_\tau\delta\log D(F)
     =-\frac{2}{2\pi\mathrm i}\int_{\RR}
           \tr(L_+\delta\mathcal A_+-L_-\delta\mathcal A_-)
                                                     \,\dd w .
\]
Indeed the new integrand is zero in the interior by
unitarity, since the trace of a product of two
anti-Hermitian matrices is real. The differentiation
on the exterior can first be integrated in time,
using the zero boundary value and the integrable
inverse square roots for the derivative.

By \eqref{e:widom-res} the analytic integrand
$\tr(L\,\delta\mathcal A)$ has a simple pole term at
$w=2\epsilon t$, $\epsilon=\pm1$, with coefficient
\[
           \frac14(U+\epsilon R)\cdot
                                 \delta(U+\epsilon R).
\]
All remainders have at most inverse square root size.
Close the contours in the two half planes, indenting
at these two points. The integral of the difference
divided by $2\pi\mathrm i$ is the sum of the coefficients,
since the upper indentation is clockwise. Thus
\[
   \partial_\tau\delta\log D(F)=
                       -\tfrac12\delta(|U|^2+|R|^2).
\]
This calculation works for arbitrary smooth temporal
currents, so one can integrate from zero currents by
scalar multiplication. At $\tau=0$ the determinant
is one. For continuity there, $G\to\id$ uniformly
by the integrated square root bound, and its boundary
derivatives are uniformly bounded in $L^p$ for
$1<p<2$ on the circle by the fixed $z$ calculation.
These bounds give convergence in $H^{1/2}$ by compact
embedding. The equation for $\ell$ proves
\eqref{e:widom-finite}.

We will need the first trace formula also when the
variation is specified directly on the real line.
Suppose $F$ is symmetric and special unitary, with
$F-\id$ compactly supported in $W^{1,p}$, $1<p<2$.
This allows the square root ends above. Suppose
$\Gamma_+=\Gamma_- F$ with $\Gamma_\pm-\id$ in the
respective square integrable Hardy spaces and
$\det\Gamma_\pm=1$. Put $L_\pm=(\partial_w\Gamma_\pm)
\Gamma_\pm^{-1}$. For variations through such jumps
differentiable in the uniform and $H^{1/2}$ norms on
the circle we have
\begin{equation}\label{e:widom-symbol}
  \dd\log D(F)[\delta F]=\frac1{2\pi\mathrm i}\int_{\RR}
    \tr\big((L_++L_-)\Gamma_-\,\delta F\,\Gamma_+^{-1}\big)
    \,\dd w .
\end{equation}
Indeed the preceding trace calculation uses only
$B_+-B_-=\Gamma_-\,\delta F\,\Gamma_+^{-1}$.
In the second Toeplitz product there, place the
derivative on $\Gamma_-^{-t}$ by parts before
removing the radial approximation. This only
requires uniform and $H^{1/2}$ convergence for
the symbol containing $\delta F$, since the
derivative of the other symbol converges in
$L^1$.

To check the regularity of the factors, fix $w_0$
and in the coordinate $s=(w-w_0)/r$ multiply
$F(w)F(w_0)^{-1}-\id$ by a smooth cutoff equal to
one near zero and supported in $|s|<1$. The result
$a$ tends to zero in $W^{1,p}$ as $r\to0$, since the
derivative of $F$ costs at most $r^{1-1/p}\|F'\|_p$.
The Hardy projections are bounded on this algebra
by their $L^p$ bounds and commutation with the
derivative. Thus
\[
      Z_-=\id-P_-(Z_-a),\qquad Z_+=\id+P_+(Z_-a)
\]
have solutions uniformly close to the identity with
$Z_\pm-\id$ small in $W^{1,p}$. The matrices
$\Gamma_+ F(w_0)^{-1}Z_+^{-1}$ and $\Gamma_- Z_-^{-1}$
join analytically near $w_0$ by their matching local
$L^2$ traces. Hence the factors and their inverses
are locally $W^{1,p}$ on the banks. At infinity they
are regular by the Cauchy formula for the compactly
supported jump difference. This gives the bounded
analytic factors and integrable derivatives used in
\eqref{e:widom-symbol}.

\subsection{Counting the kernel}

First suppose that $v=0$. By Theorem~\ref{t:odd-speed}
the two currents on the centre line are $O(t^\alpha)$
for $0<\alpha<1/2$. Hence $G(\tau,w)$ converges to a
bounded invertible matrix $G_\infty(w)$, uniformly
on the two closed half planes separately. Indeed the
integral of the norm of the generator on each remaining
unit time interval is bounded by $C e^{-\alpha\tau}$
with its own initial time $\tau$, uniformly in $w$.
Thus $K=G_{\infty,-}^{-1}G_{\infty,+}$, giving
invertibility of $T(K)$. Also $K_\tau\to K$ in
$H^{1/2}$. To check this it remains by
\eqref{e:widom-exterior} to work on $w=t z$, $|z|\le2$.
The derivative in $z$ of $G_\pm(\tau,t z)$ costs
$C t^\alpha (2-|z|)^{-1/2}$ there, by integrating
\[
   C t^\alpha e^{-(1-\alpha)r}
                     (1-z^2 e^{-2r}/4)^{-3/2},\qquad
                                   0\le r\le\tau .
\]
The two halves of $K(t z)$ have derivatives $O(t)$
by \eqref{e:widom-halves}. The difference vanishes
at both ends, so the square root estimate for the
$H^{1/2}$ seminorm, invariant under this dilation,
applies also after extension by zero.
This gives convergence in trace norm of the products
minus the identity and proves the length assertion in
this case.

For $v=j=2m>0$ choose a target chart giving $V_j\to j$
at the centre as in Theorem~\ref{t:odd-speed}. This
conjugates the jump by a fixed real rotation, since
the connection transforms with the frame. Descend
from solution $j$ to solution zero by the inverse
steps of \eqref{e:gowdy}. Each step preserves the
regularity of the initial currents, using spatial
integration for the coordinates and algebraic
formulas for the currents. The signs of the poles
alternate as in the proof of \eqref{e:odd-zero}.
At the centre we have
\[
       V_i\longrightarrow i\quad(0\le i\le j),\qquad
       e^{P_i}Q_i\longrightarrow0\quad(1\le i<j).
\]
Indeed from $V_{i+1}\to i+1$ the Ernst transformation
gives velocity tending to $(-i,0)$. For $i>0$ the
scalar equation for $e^P Q$ gives decay to zero,
so inversion restores the positive sign. At $i=0$
the speed stays zero.

Write $Y_i$ for the temporal fundamental matrix in the
original basis, with generator $\alpha A_i+t^2\beta B_i$
and value $\id$ initially. The product equation
\eqref{e:gowdy-product} gives
\[
  Y_0(\tau,w)\zeta(0,w)^{-m}L(0,w)
        =\zeta(\tau,w)^{-m}L(\tau,w)Y_j(\tau,w),
\]
where $L$ again denotes the product of the $N_i$.
Since solution zero has speed zero, $Y_0$ has a
bounded invertible limit by the preceding argument
and convergence of its target frame. Set
\[
   Z(w)=Y_0(\infty,w)\zeta(0,w)^{-m}
                              L(0,w) E_j(0)^{-1}.
\]
It has determinant one and bounded boundary values
on compact intervals. For real $w\ne0$ the prefactor
of $Y_j$ on the right in the product identity is
real and invertible at all sufficiently late times.
Hence $Z_+=Z_- K$.

The first row of $Z$ is $O(w^{-m})$ and the second
$O(w^m)$ at infinity. To see the gain on the first
row put $r(B)=B_{12}/B_{22}$. At each finite time,
with $L=L(\tau,w)$ and $Y_j=Y_j(\tau,w)$,
\[
 r\big(Y_0(\tau,w)L(0,w)\big)-r(L)
     =\frac{(\det L)(Y_j)_{12}}{L_{22}(L Y_j)_{22}}
     =O(w^{-j-1}),
\]
since $Y_j(\tau,\infty)=\id$ and $L_{22}$ has leading
term $w^j$. The first $j-1$ coefficients of $r(L)$
in powers of $w^{-1}$ tend to zero. Indeed they are
unchanged by dropping the last factor $N_{j-1}$,
since each map in \eqref{e:gowdy-series} has derivative
$O(w^{-1})$ in its argument. Starting with $G_{j-1}=0$,
each coefficient of $G_i$ for $0\le i\le j-2$ is
$O(e^{-(i+1)\tau+o(\tau)})$ by descending induction.
Use $Q_{i+1}=O(e^{-(i+1)\tau+o(\tau)})$ and
$|\Lambda_i|\le e^{P_i}/2$ with $P_i=i\tau+o(\tau)$.

By uniform convergence of $Y_0$ near infinity this gives
$r(Y_0(\infty,w)L(0,w))=O(w^{-j})$.
In $Y_0(\infty,w)L(0,w)$ the lower
right entry has leading term $w^j$, so the upper
right entry is bounded. The determinant $\zeta(0,w)^j$
gives boundedness also of the upper left entry.
This proves the row bounds.

The kernel has the dimension of the space of Hardy
rows $f_\pm$ in the respective half planes satisfying
$f_+=f_-K$. Indeed for a column $a$ in the kernel
take $f_+^t=Ja$, $f_-^t=J K a$, using $K^t J K=J$.
This is reversible. Each such pair gives an entire
row by joining $f_\pm Z_\pm^{-1}$. The matching
boundary values give holomorphic continuation by
integration on rectangles, using local $L^2$
convergence to the boundary. At infinity $f_\pm$
are $O(w^{-1})$, since they are the two values of
the Cauchy integral of their compactly supported
difference, by Hardy projection. The row bounds and
determinant one imply that the entire row is $(p,0)$
for a polynomial $p$ of degree less than $m$.
Conversely every such polynomial times the first
row of $Z$ gives a Hardy pair by the same bounds.
This proves the speed formula.

Finally $T(K)^*$ has the same nullity, since
$K^{-1}=J K J^{-1}$ by symmetry. Thus $D(K)=0$
when $m>0$, in agreement with
$\ell_\tau\to-4m^2$. This finishes the proof of
Theorem~\ref{t:widom}.

\subsection{Recovering the velocity differential}

At a zero speed use the unique bounded factors
\[
           \Gamma_+=\Gamma_- K,\qquad
             \Gamma(\infty)=\id
\]
analytic with bounded inverses on the two half planes.
Indeed $\Gamma=G_\infty(\infty)^{-1}G_\infty$ gives
such a pair, continuous on each closed half plane.
Uniqueness follows by taking the quotient. The
upper triangular matrix $M$ with positive diagonal
specified by
\[
          M^t M=
        \big(\Gamma_+(0)\Gamma_+(0)^*\big)^{-1}
\]
is real, since $M=E(\infty)E(0)^{-1}$ by unitarity
at zero. Thus the factors recover the limiting target
point as well. Put $C=M\Gamma_+(0)$.

In a differentiable family of segments through this
one, write $\delta U_\infty$ for the limit of
$\delta U(\tau,0)$ in the triangular target frame.
Then
\begin{equation}\label{e:widom-shear}
  \delta\big(K(0+)-K(0-)\big)
               =-\mathrm i\pi C^t S(\delta U_\infty) C .
\end{equation}
The differentiation precedes the limit on the velocity
side. In fact the small velocity estimates of
Section~\ref{s:gowdy-ends} give convergence of the
differentiated velocity at the zero, since $A_0$ in
that calculation has exponentially small value there
and its derivative converges. The same limit holds on
the shrinking interval by the bounds on ordinary
derivatives, and $\delta R\to0$ there.

For the formula, go first to time $\tau$ at the
centre, then use the two half transports on that
section, starting at $s=\pi/2$. This gives $K(0\pm)$
by taking $w\to0\pm$ in the calculation of
\eqref{e:widom-exterior}. Both half transports equal
$\id+O(e^{-\alpha\tau})$ at the given member, and
the common first transport tends to $C$ on the upper
bank. Its derivative grows at most polynomially by
the temporal equation at $w=0$ and the differentiated
bounds above. Hence it contributes zero in the limit
of the differentiated difference. The two remaining
terms in $T^tT$ are the integrals of
$\mathrm i S(\delta U_\infty)$ from $\pi/2$ to
$0,\pi$, respectively, proving \eqref{e:widom-shear}.
\section{The direction of the new optical vector}\label{s:gram-tilt}

When the determinant $D$ in Theorem~\ref{t:gram-shear}
vanishes, the transverse speed in \eqref{e:second-direction}
can tend to zero. At the same time the new axis can
tilt into the old longitudinal direction. We calculate
this effect to first order in the transverse scale.
At a simple case of rank loss the tilt alone can
produce all the new minima of Theorem~\ref{t:second-shear}.

\subsection{The mixed equation on the base}

Use a parameter $\beta=\varepsilon B$ as in
Section~\ref{s:second-shear}. Put $u=\ell/4$,
$t=e^{-\tau}$ and write $\Phi=(P,Q)$ for the
Gowdy map into the hyperbolic plane. In the base
metric of \eqref{e:second-base} allow the term of
first order in $\varepsilon$,
\begin{equation}\label{e:tilt-base}
     e^{2u}\big(-t^2\dd\tau^2+
                  (\dd x+\varepsilon S\dd B)^2\big)
                                       +t^2\dd B^2 .
\end{equation}
The fields are functions of $(\tau,x,\beta)$.
The optical vector in the second spatial direction,
projected to functions of $x,\beta$, is
$\varepsilon e^u(\partial_\beta-S\partial_x)$.

Define
\[
          C=S_\tau/2+(1+u_\tau)S .
\]
The equations for the coefficient of first order
are exactly
\begin{equation}\label{e:tilt-mixed}
 \begin{aligned}
       C_x&=u_{\tau\beta}+u_\beta+
                            \tfrac12\Phi_\tau\cdot\Phi_\beta,\\
       C_\tau&=t^2\big(u_{x\beta}+
                              \tfrac12\Phi_x\cdot\Phi_\beta\big).
 \end{aligned}
\end{equation}
Indeed let $\gamma$ be the spatial metric of the
base and $N=t e^u$ its lapse. The mixed entry
$k^x{}_B$ of $k=\gamma^{-1}\gamma_\tau/2$ is
$\varepsilon C$ to this order. The $B$ component
of the momentum equation is
\[
   \partial_i k^i{}_B-\Gamma^l_{iB}k^i{}_l
        -\partial_B\tr k+(\tr k)\partial_B\log N
                         =\tfrac12\Phi_\tau\cdot\Phi_B .
\]
Using $\Gamma^l_{iB}k^i{}_l=\varepsilon u_\tau u_\beta$
to first order gives the first line. For the other
use
\[
  \partial_\tau k^x{}_B=N\nabla^x\nabla_B N+
                       \tfrac12 N^2\partial^x\Phi\cdot\Phi_B ,
\]
since the spatial Ricci endomorphism in two dimensions
is scalar. The first term on the right is
$\varepsilon t^2 u_{x\beta}$ at this order.
All other equations, including the target equation,
have zero linear correction by reflection of $B$
and reversal of $\varepsilon$. The two derivatives
in \eqref{e:tilt-mixed} are compatible by the Gowdy
equations. Thus $C$ is fixed up to a function of
$\beta$, and $S$ by one further time integration.

These equations also give the first variation at
each fixed finite time for the family constructed
in Section~\ref{s:second-shear}, with $x=\xi$.
In fact the change $y=y(x,\beta)$ in the initial
spatial metric gives $S=y_\beta/y_x$, and the only
first variation of the base second form in the
orthonormal frame is its mixed entry. The target
data and initial lapse are independent of
$\varepsilon$. One can use the reduced equations
in harmonic time since $N=\sqrt{\det\gamma}$, or
lift \eqref{e:tilt-base} by \eqref{e:twist-invert}
through first order. In the latter calculation the
twist equations are compatible to this order by
the target equation. The lifted frame equations
then have error $O(\varepsilon^2)$ on any compact
time interval, with the same initial error. In computing
brackets the spatial derivatives are $\partial_x$
and $\varepsilon\partial_\beta$ on the coefficients,
and the frame in the unscaled $x,B,A$ coordinates
has bounded inverse on such an interval. The symmetric
difference estimate of Section~\ref{s:second-shear}
therefore gives the stated variation.

\subsection{A formula valid at rank loss}

Use the sequence of maps from Section~\ref{s:gram-shear},
each now depending on $\beta$. Take $C_i,S_i$ for the
corresponding base equations \eqref{e:tilt-mixed}.
For solution zero define a primitive
\begin{equation}\label{e:tilt-primitive}
     (\mathcal A_0)_x=(A_0)_{11},\qquad
     (\mathcal A_0)_\tau=t^2(B_0)_{11}.
\end{equation}
It exists locally by the current equation. Write
$K_+=(g_{i+l+1})_{0\le i,l<m}$.

\begin{theorem}\label{t:gram-tilt}
Near a zero of the limiting speed $v_0$ of solution
zero, put $j=2m\ge2$ and
\[
  E=\exp\big(2(u_j-u_0)\big),\qquad
  L_*=1-v_0^2/4 .
\]
There are limits $C_{0,\infty},\mathcal A_{0,\infty}$.
For a function $\kappa$ of $\beta$ set
\begin{equation}\label{e:tilt-theta}
  \Theta=D(C_{0,\infty}-m\partial_\beta\mathcal A_{0,\infty}
                +\kappa)
         +\tfrac12\tr\big((\operatorname{adj} K)
                                           \partial_\beta K_+\big).
\end{equation}
With $\kappa$ chosen to match the additive constants
of \eqref{e:tilt-mixed}, for each small $\nu>0$ one has
on a sufficiently small neighbourhood
\begin{equation}\label{e:tilt-smooth}
     E=D^2+O(t^{2-\nu}),\qquad
     EC_j=D\Theta+O(t^{2-\nu}),\qquad
     ES_j=\frac{D\Theta}{L_*}+O(t^{2-\nu}).
\end{equation}
The bounds hold also through any fixed number of
ordinary label and parameter derivatives, given
sufficient finite regularity. In particular where
$|D|\ge t^\sigma$ with small $\sigma>0$, the signed
optical vector in units $\varepsilon e^{u_0}$ is
\begin{equation}\label{e:tilt-vector}
    \sgn(D)\sqrt E\,(\partial_\beta-S_j\partial_x)
            =D\partial_\beta-\frac{\Theta}{L_*}\partial_x+O(t).
\end{equation}
Its leading term extends across $D=0$.
\end{theorem}

\begin{proof}
Define $\mathcal A_i$ by \eqref{e:tilt-primitive}
at every step. Choose the additive constants so that
\begin{equation}\label{e:tilt-step}
 \begin{aligned}
    \mathcal A_{i+1}&=x+\mathcal A_i-\Lambda_i Q_{i+1},\\
    2(C_{i+1}-C_i)&=\Lambda_i\partial_\beta Q_{i+1}
                                      -\partial_\beta\mathcal A_i .
 \end{aligned}
\end{equation}
To check these formulas, inversion sends
$\mathcal A_i$ to $-\mathcal A_i$, $Q_i$ to
$-\Lambda_i$ and leaves $C_i$ unchanged.
For the Ernst step alone write $F$ for the new
second target coordinate, so
$F_x=-e^{2P} Q_\tau$, $F_\tau=-t^2 e^{2P}Q_x$.
The primitive changes to $x-\mathcal A+Q F$,
using $(A)_{11}=P_\tau-Q e^{2P}Q_\tau$.
Also $u$ changes by $(2P-\tau)/4$. In the first
equation of \eqref{e:tilt-mixed} twice the change
of the right side is
\[
    P_{\tau\beta}-Q_x F_\beta+F_x Q_\beta
              =-\partial_x(Q F_\beta)+\partial_\beta (A)_{11}.
\]
In the second it is
$-\partial_\tau(Q F_\beta)+t^2\partial_\beta (B)_{11}$.
This gives \eqref{e:tilt-step}. Restoring any other
constants in $C_j$ adds just $\kappa$.

For the chosen constants summation gives
\begin{equation}\label{e:tilt-sum}
  2(C_j-C_0)+j\partial_\beta\mathcal A_0
    =\sum_{i=0}^{j-1}
       \big(\Lambda_i\partial_\beta Q_{i+1}
          +(j-i-1)\partial_\beta(\Lambda_i Q_{i+1})\big).
\end{equation}
Individual terms on the right may be large even
when their sum has a limit. We now express the sum
in a single Gram matrix.

Use the inner product with $H_0$ averaged on the
circle $|\zeta|=t$. Let
\[
    v_i=((G\zeta^i)_+,\zeta^i)^t,\quad v_{-1}=0,
       \qquad \Gamma=(\langle v_i,v_l\rangle)_{0\le i,l<j},
\]
where $G$ is \eqref{e:gram-moments}. Thus $v_i=R_i$
and $\Gamma=\Gamma_j$ in the preceding section.
On this basis
define a linear operator into vector polynomials by
\begin{equation}\label{e:tilt-operator}
       T v_i=\partial_\beta v_{i+1}
            +t^2\partial_\beta v_{i-1}
            +\zeta H_0^{-1}(\partial_\beta H_0)v_i .
\end{equation}
With $\Upsilon_{il}=\langle v_i,Tv_l\rangle$, the
right hand side of \eqref{e:tilt-sum} is
$\tr(\Gamma^{-1}\Upsilon)$.

Indeed write $p_i=N_0\cdots N_{i-1}e_2$,
$r_i=N_0\cdots N_{i-1}e_1$ with the usual two
coordinate columns here. The $p_i$ are the monic
orthogonal polynomials of Section~\ref{s:gram-shear}.
Write $p_i=\sum_{l\le i} a_{il}v_l$. Then
\[
   r_{i+1}=r_i-\Lambda_i p_i,\qquad
   p_{i+1}=\zeta p_i+Q_{i+1}r_{i+1}.
\]
Thus $a_{ii}=1$, $a_{i,i-1}=-\sum_{h<i}\Lambda_h Q_{h+1}$
and $\sum_l a_{il} c_l=Q_{i+1}$. For the last equality
use $\zeta v_l=v_{l+1}-c_l e_1$ in the second relation
and compare the component outside the span of the $v_l$.
Also $\langle p_i,e_1\rangle=\Lambda_i\|p_i\|^2$
since $r_{i+1}$ is orthogonal to $p_i$.

Use \eqref{e:tilt-operator} to compute
\[
 \begin{split}
    T p_i={}&\zeta H_0^{-1}\partial_\beta(H_0 p_i)
             +e_1\partial_\beta Q_{i+1}
             -\sum_l(\partial_\beta a_{il})v_{l+1}\\
           &\quad +t^2\sum_l a_{il}\partial_\beta v_{l-1}.
 \end{split}
\]
Taking the inner product with $p_i$ cancels the
first and last terms. In fact multiplication by
$\zeta$ has adjoint $t^2\zeta^{-1}$ on the circle.
The polynomial part of $\zeta^{-1}p_i$ is
$\sum_l a_{il}v_{l-1}$, orthogonal to $p_i$.
Differentiate this orthogonality, including the
metric $H_0$. The remaining two terms divided by
$\|p_i\|^2$ give
$\Lambda_i\partial_\beta Q_{i+1}-\partial_\beta a_{i,i-1}$,
omitting the second term at $i=0$. Summing proves
the trace identity.

Here we need the trace times the determinant.
By \eqref{e:gram-exact},
$E=t^{-2m(m-1)}\det\Gamma$. Use the coefficient of
$s$ in $\det(\Gamma+s\Upsilon)$ for the trace
numerator. In the Cauchy--Binet expansion of both
determinants the lowest power from the circle weights
is $t^{2m(m-1)}$, using both rows at each of the
degrees $0,\ldots,m-1$. Every other term has at
least two further powers of $t$.

To compute the leading coefficients, form the square
matrix of these low rows of the columns $v_i$, taking
first the second components in increasing degree and
then the first components in decreasing degree.
Its block form is
\[
                 \begin{pmatrix}I&0\\ *&K(t)\end{pmatrix},
                  \qquad K(t)=(c_{i+l})_{i,l<m}.
\]
The metric contributes determinant one. In the varied
columns the first term of \eqref{e:tilt-operator}
changes the last block by
$(\partial_\beta c_{i+l+1})_{i,l<m}$.
The middle term has the extra $t^2$. The last term
multiplies the low rows by a strictly degree raising
matrix, so has zero contribution to the first
variation of the determinant. This argument uses
only multilinearity, including when the low matrix
is singular.

For any $\eta>0$ on a sufficiently small neighbourhood
the low fields $H_0^{\pm1}$ cost $O(t^{-\eta})$ and
$c_i-g_i=O(t^{2-\eta})$, by the low speed and current
estimates in Section~\ref{s:gram-shear}. The same
orders apply with the required derivatives.
Thus the two normalized determinants, taking the
coefficient of $s$ for the second, equal
\[
          D^2,\qquad
          D\,\tr\big((\operatorname{adj}K)\partial_\beta K_+\big)
\]
up to $O(t^{2-\nu})$ by choosing $\eta$ small first.
The limits in \eqref{e:tilt-primitive} and
\eqref{e:tilt-mixed} for the low solution have the same
accuracy by their time equations. This proves the
first two formulas of \eqref{e:tilt-smooth}.

Finally
\[
          \partial_\tau(E S_j)+2(1+u_{0,\tau})E S_j=2E C_j,
                \qquad u_{0,\tau}=-v_0^2/4+O(t^{2-\eta}).
\]
The last estimate follows from the low current and
the spatial derivative bounds. The damping can be
made arbitrarily close to two by shrinking the
neighbourhood. Integrate, first taking smaller losses
in the preceding estimates. Differentiation gives
the same conclusion by induction, since the
coefficient derivatives are bounded. This proves
\eqref{e:tilt-smooth}. Division gives
\eqref{e:tilt-vector}, with $\sigma$ taken small for
the number of derivatives used.
\end{proof}

\subsection{A second reversal caused by the tilt}

For $m=1$ the limiting vector in \eqref{e:tilt-vector}
can be read in the actual vacuum evolution even at
$D=0$. We use the order of limits in
Theorem~\ref{t:second-shear}, with observation at
$T=20\log(1/\varepsilon)$.

\begin{proposition}\label{p:tilt-reversal}
In the construction of Section~\ref{s:second-shear}
take solution two as the target data for the lift.
Suppose the parallel velocity of solution zero has
a simple zero as a function of $(x,\beta)$, and there
\[
                         g_0=0,\qquad
                         \partial_\beta g_1\ne0 .
\]
Then the second family of minima and the passages
of Theorem~\ref{t:second-shear} occur about this label.
The limiting collapsed line in the Killing plane
is the $A$ direction, tangent to the circle of labels.
There are examples with arbitrarily many such circles
and the right angle change of fastest contraction
in that theorem.
\end{proposition}

\begin{proof}
Choose the spatial connection along $\dd B$ in
the lift to be $-\Lambda_1$ initially. The Ernst
step is involutive on fixing its additive constant,
so at order zero the physical Gowdy map is the
inversion of solution one. Use Killing coordinates
$-B,A$ to bring it back to solution one. Its limiting
speed is one at the label by Theorem~\ref{t:gram-shear}.
The map on undoing the Ernst step is the inversion
of solution zero, so the parallel velocity still
has a simple zero. Also $Q_1\to g_0=0$ at the label,
giving the asserted collapsed line.

In this chart the comparison of
\eqref{e:second-close} applies verbatim. It uses
only the speed zero of the map before the Ernst
step, the small optical speeds in the two Killing
directions, and the $O(\varepsilon)$ initial errors.
For the optical vector $X_{\rm n}$ of
\eqref{e:second-direction} we now claim, on projection
to the two label coordinates,
\begin{equation}\label{e:tilt-physical}
   \frac{X_{\rm n}(T)}{\varepsilon e^{u_0(T)}}=
                D\partial_\beta-\frac{\Theta}{L_*}\partial_x+o(1)
\end{equation}
uniformly on a small fixed disk. Use the metric
functions of Section~\ref{s:gram-shear} throughout,
so in particular $u_0$ is unchanged by target inversion.

First the left hand side has a continuous uniform
limit. In the rotating frame of the comparison its
time derivative for $\tau\le T$ at late times is
bounded by
\[
            C\big(e^{-(1-\eta)\tau}
                                +\varepsilon e^{\eta\tau}\big)
\]
with $\eta<1/40$. In fact the diagonal rate of the
limiting optical row is $u_{0,\tau}$, and its
off-diagonal terms in the Killing plane are
$O(e^{-(1-\sigma)\tau})$. The difference of the
velocity matrices costs $O(\varepsilon e^{2\delta\tau})$
by \eqref{e:second-close} and multiplies vectors of
size $O(t+\varepsilon)$. The two rows in the Killing
plane are $O(\varepsilon)$ and $e^{-u_0}\le C e^{\sigma\tau}$,
with $\sigma,\delta$ sufficiently small. This proves
the derivative bound. Thus we may first take the
finite time variation and then let time tend to
infinity, by integration of this bound.

It suffices to compute on $D\ne0$. Indeed
$\partial_x D=(A_{0,\infty})_{12}$ has nonzero
differential at the label. To see this, the derivative
of the limit current there ranges over all trace
free matrices self-adjoint for the limiting target
metric. In a parallel frame this is just the derivative
of the two component velocity written as a symmetric
matrix. In returning to the target coordinates the
conjugating frame at the label has an invertible
limit and its first label derivatives grow at most
polynomially, by the angle equation and integration
of the target velocity. They multiply an exponentially
decaying current. The entry $12$ is a nonzero
functional on this two dimensional space.

Use \eqref{e:tilt-base} for solution two and the
connection $\varepsilon\gamma\,\dd x-\Lambda_1\dd B$
through first order. The optical rows of the lift
in the directions $A,B$, the latter orthogonal
to $A,x$, project to zero and
$\varepsilon e^{u_2}(\partial_\beta-S_2\partial_x)$,
respectively. The rotation into the new slow direction
at order zero uses the coefficient
\[
             \frac{Q_1}{\sqrt{Q_1^2+e^{-2P_1}}}
\]
on the second row, by the change of Killing coordinates
above. Since $E=Q_1^2+e^{-2P_1}$, this gives
$Q_1(\partial_\beta-S_2\partial_x)$ after division
by $\varepsilon e^{u_0}$.

For clarity, changing from these triangular rows
to the rotation prescribed in \eqref{e:second-close}
does not change the limit on $D\ne0$. At any fixed
such label the derivative of the relative rotation
in $\varepsilon$ grows at most like $C e^{\eta\tau}$
for small $\eta$. Indeed the first variations of
the spin in the triangular coframe are bounded by
a constant times
\[
        e^{u_2+\tau}|(S_2)_\tau|
                  +e^{-P_2-u_2}|\gamma_\tau| .
\]
These terms follow by differentiating the two
spatial forms $\dd x+\varepsilon S_2\dd B$ and
$\dd A+\varepsilon\gamma\dd x-\Lambda_1\dd B$.
Use $(S_2)_\tau=O(t^{2-\nu})$ from
\eqref{e:tilt-smooth} and its time equations at
$D\ne0$, and
$\gamma_\tau=e^{2P_2+2u_2}(\partial_\beta-S_2\partial_x)Q_2$
from \eqref{e:twist-invert}. The target factors and
derivatives have arbitrarily small growth exponents
there by \eqref{e:gram-effective}. Integration gives
the stated bound since the rotation has skew generator.
The only nonzero projected row at order zero is
$t\partial_x$, so the correction tends to zero.
Now $Q_1\to D$, proving \eqref{e:tilt-physical}
by Theorem~\ref{t:gram-tilt} and continuity.

At the selected label \eqref{e:tilt-physical} gives
the nonzero vector $-(\partial_\beta g_1)\partial_x/2$
in the indicated units. This replaces the lower
bound from \eqref{e:second-direction}. The flow
coordinates, trace estimates and curvature calculation
of Section~\ref{s:second-shear} now give the conclusions.

For examples prescribe the inversion of solution
zero initially near $x=\beta=0$, on an interval
containing $[-1,1]$, by
\[
        P=M x^2,\quad Q=0,\quad V=-M+\delta x,\quad
                  W=\beta\chi(x),
\]
where $M>2$ and $\delta>0$ is small.
For $\beta=0$ the solution is polarized. In the
parallel frame the phase of its endpoint on the
sphere equals $\pi\delta x_c$ at centre $x_c$,
since the average of $V+zX$ is $\delta x_c$.
In fact $V=\delta x-M e^{-2\tau}$ on $\beta=0$,
so the speed vanishes at the origin.
Choose $\chi$ supported close to the
end $z=-1$ so the endpoint derivative in $\beta$
is nonzero in the perpendicular direction, by the
endpoint variation of Section~\ref{s:odd-speeds}.
This gives the simple zero.

Use $Q_1=0$ on $\beta=0$ and choose the derivative
of the additive constant in $Q_2$ to make
$\partial_\beta g_1\ne0$. Indeed $c_1=Q_2+\Lambda_0 Q_1^2$.
On $\beta=0$ the second velocity has
$V_2=2+M-\delta x$, so the target velocity for
the lift is nonzero on a sufficiently thin rectangle.
At the centre the physical velocity in the original
Killing chart has $V=-1-M$ and $X=Y=W=0$.
Thus the $x$ axis contracts fastest. Take rectangles
with disjoint $\beta$ intervals for simultaneous
prescriptions in Section~\ref{s:second-shear}.
The additive constant of the connection can then
be chosen separately on each rectangle. This
proves the proposition.
\end{proof}
\section{Transverse transport by variation of the jump}
\label{s:widom-tilt}

To determine the direction after one change of axes
we need a derivative of the length as well as its value.
The appropriate variation of the jump is particularly
simple. Multiply its transverse derivative by the
spectral parameter. The multiplier vanishes at the very
point where the two halves can separate under variation.

Use the notation of Section~\ref{s:widom}, including
the frame $E$, and initial sections parametrized by
$\beta$. Write $\delta=\partial_\beta$ at fixed
$(\tau,x)$, $u=\ell/4$, and $C$ for the mixed
coefficient of \eqref{e:tilt-mixed} at $x=0$. Let
\[
     B_0=\delta E(0)E(0)^{-1},\qquad
     G(\tau,\infty)^{-1}G(\tau,w)
          =\id+w^{-1}M_\tau+O(w^{-2}).
\]
For the determinant use the differential on unitary
jumps. The tangent $w\delta K_\tau$ is obtained for
example by varying the parameter on the right hand side
of \eqref{e:widom-G} by a multiple of $w$ in the
bounded spectral interval when computing the jump.

\begin{theorem}\label{t:widom-tilt}
At every finite time one has
\begin{equation}\label{e:widom-tilt}
  4(C(\tau)-C(0))=
       \dd\log D(K_\tau)[w\delta K_\tau]+2\tr(M_\tau B_0).
\end{equation}
At a zero speed this holds through the limit with
$K$ and the coefficient $M$ of $1/w$ in the normalized
factor $\Gamma$ of Section~\ref{s:widom}. The derivative
$\delta K$ in that formula is taken separately on the
two half intervals of \eqref{e:widom-halves}.

Write $s_*$ for the smallest singular value of $T(K)$
and $P_*=P_- K|_{\ran P_+}$. With $\|\cdot\|_2$ on
operators denoting the Hilbert--Schmidt norm, put
\[
   J_*=(1+\|P_*\|_2)^2
     \big(1+|C(0)|+|B_0|+\|w\delta K\|_\infty+
                         \|P_- (w\delta K)P_+\|_2\big).
\]
There is an absolute constant $c$ such that
\begin{equation}\label{e:widom-loss}
 e^{u(\infty)-u(0)}(1+|C(\infty)|)
               \le c J_*\,\sqrt{D(K)}/s_* .
\end{equation}
The same estimate holds at finite times with the
corresponding jump and coefficient. Thus at most one
small singular value is lost on passing from the
length to the transverse component of the vector.
\end{theorem}

Here a singular value below one is counted with
multiplicity. The quotient in \eqref{e:widom-loss}
is the product of the singular values with a smallest
one removed. This product is continuous even at
rank loss, by the trace norm continuity of the two
off-diagonal blocks multiplied together.

\begin{proof}
Keep $L=G_w G^{-1}$ and $B=\delta G\,G^{-1}$ in the
proof of \eqref{e:widom-var}, and denote the value at
$w=\infty$ by a subscript $*$. In particular
\[
    B_*=\delta E(\tau)E(\tau)^{-1}-G_* B_0G_*^{-1}.
\]
Set $N=G_* M_\tau G_*^{-1}$, so
$L=-N/w^2+O(w^{-3})$. By \eqref{e:widom-symbol}
with $\Gamma=G_*^{-1}G$ the weight $w$ multiplies
$B_+-B_-$ in the first formula of \eqref{e:widom-var}.
Transferring to the second gives
\begin{equation}\label{e:widom-weight}
 \dd\log D(K_\tau)[w\delta K_\tau]
 =-\frac{1}{2\pi\mathrm i}\int_{\RR}
       w\,\tr\big((L_+-L_-)(B_++B_-)\big)\,\dd w
        +2\tr(N B_*).
\end{equation}
Indeed $w\tr(LB)$ now has coefficient $-\tr(N B_*)$
at order $1/w$, which accounts for the last term by
closing the two contours.

As in the unweighted calculation differentiate the
integral using the exterior equations. At the two
moving endpoints the pole coefficients are now
multiplied by $\pm 2t$. Their contribution to the
derivative, including the factor $-2$, is
\[
                -2t\,\delta(U\cdot R)=4t^2\delta u_x.
\]
The coefficient of $1/w$ in $w\tr(L\,\delta\mathcal A)$
contributes $-2\tr(N\,\delta\mathcal A_*)$.
For the last term of \eqref{e:widom-weight} use
\[
      N_\tau=t S(R)+[\mathcal A_*,N],\qquad
      \partial_\tau B_*=\delta\mathcal A_*+
                                          [\mathcal A_*,B_*].
\]
Hence the derivative of the entire right hand side is
\[
 \begin{aligned}
  4t^2\delta u_x+2t\tr(S(R)B_*)
    &=4t^2\big(\delta u_x+\tfrac12\Phi_x\cdot\delta\Phi\big)
                                      -2\partial_\tau\tr(M_\tau B_0).
 \end{aligned}
\]
Here $M_\tau$ is the expansion coefficient at time
$\tau$, with $\partial_\tau M_\tau=G_*^{-1}t S(R)G_*$.
The equation for $C$ proves \eqref{e:widom-tilt}.

At a zero speed $M_\tau\to M$ by convergence of the
normalized factors near infinity. The weighted variation
converges uniformly and in $H^{1/2}$. Indeed on the
exterior it already agrees with its limit. On $w=t z$
inside, the bounds used for \eqref{e:widom-finite}
and the small velocity estimates after differentiation
give $O(t^{-\eta})$ for $\delta G_\pm(\tau,t z)$ and
$O(t^{-\eta}/\sqrt{2-|z|})$ for its $z$ derivative,
for any small $\eta>0$. This follows also by variation
of constants in the unitary system with differentiated
currents $O(t^{-\eta/2})$. Multiplication by $t z$
gives convergence by the square root estimate.
The jump $K$ has bounded one-sided first derivatives
near zero also after variation. These facts justify
the limit in the determinant differential.

To estimate the coefficient at infinity, write
$\Gamma_\pm=\id+r_\pm$. Then
\[
                 P_-(r_- K)=-P_-(K-\id).
\]
On rows in the lower Hardy space the operator on
the left has inverse of norm $1/s_*$, by conjugate
transposition and invertibility of $T(K)^*$.
Thus $\|r_-\|_{L^2}\le C/s_*$, since the jump is
unitary and supported relative to the identity on
a fixed interval. The Cauchy integral of
$(\id+r_-)(K-\id)$ now gives $|M|\le C/s_*$. The
same proof applies at finite times.

Finally compute the determinant with $T(K)^*T(K)$,
equal to $\id-P_*^*P_*$. The product in the opposite
order is unitarily equivalent by polar decomposition.
On the spectral subspace of singular values at most
$1/2$ the rank is at most $2\|P_*\|_2^2$. In each
unit eigenvector of singular value $s$ the diagonal
entry of the variation of $T(K)^*T(K)$ is bounded by
$2s\|w\delta K\|_\infty$. On the other subspace the
inverse costs at most four, and the trace norm of
the variation is at most
$2\|P_*\|_2\|P_-(w\delta K)P_+\|_2$.
These estimates in the logarithmic derivative prove
\eqref{e:widom-loss}.
\end{proof}

There is a useful form of the estimate for the signed
extension through a spike. In the notation of
\eqref{e:tilt-theta} at a zero of $v_0$ one has
\begin{equation}\label{e:widom-cofactor}
 e^{u_{0,\infty}-u_j(0)}
                  (|D|+|\Theta|)
       \le c J_*\prod_{l\ge2}s_l ,
\end{equation}
where the singular values, ordered from the smallest,
and the right hand side are calculated from solution
$j=2m$ on its initial segment. Indeed for $D\ne0$
this is \eqref{e:tilt-smooth} and \eqref{e:widom-loss}.
To pass to $D=0$ keep solution zero fixed and vary
the integration constants of the successive steps.
All the $g_i$ at the centre can be varied freely.
In fact in order $i$ the initial $c_i$ changes by
the change in $Q_{i+1}$, and its temporal derivative
in the variable $w$ depends only on lower orders.
The lower order terms in the change of spectral
variable have the same triangular property.
Consequently one can arrange $D\ne0$ arbitrarily
nearby. The transverse families and the constants
in the mixed equation vary continuously in this
approximation. For the jumps the two halves always
agree at zero by \eqref{e:gram-speed} and
\eqref{e:widom-match}. The square root estimates give
continuity in the norms used above. This proves
\eqref{e:widom-cofactor}, including the case of a
single vanishing singular value, where the direction
can come entirely from the tilt.
\section{Loss of optical length at a shear reversal}
\label{s:shear-length}

The large velocities on the two flanks of a shear
reversal give a uniform upper bound on the transverse
speed after the reversal. The direction of the final
Kasner axis can be sensitive to the profile and the
limiting speed can jump. We will obtain the bound on
the entire family of segments. In the determinant a
prescribed number of the smallest singular values can
even be discarded.

Use the cone in the preceding two determinant calculations
with area coordinate $t=e^{-\tau}$. Let $A_\pm=U\pm R$
be its two null currents. We may start on a spacelike
graph $t=T(x)$ through $(1,0)$, up to the two sides
$x=\pm t$ of the cone. Take $0<h\ll1$,
$\|T-1\|_{C^1}=o(1)$, and assume
\begin{equation}\label{e:length-entry}
      \frac{c}{h(|x-a|+h^{3/2})^{1/3}}
          \le |A_\pm| \le
      \frac{C}{h(|x-a|+h^{3/2})^{1/3}},\qquad
                             |a|\le1/4
\end{equation}
on the graph, with fixed positive constants $c,C$.
The two currents need not point in the same direction.

\begin{theorem}\label{t:shear-length}
There exist $c_*,\theta>0$ independent of $h$ such
that at the centre
\begin{equation}\label{e:length-through}
   \ell(\tau)-\ell(0)\le -c_* h^{-2}
                      \qquad(\tau\ge\theta).
\end{equation}
For $K_\tau$ of Section~\ref{s:widom} let
$s_1\le s_2\le\cdots\le1$ be the singular values
of $T(K_\tau)$ below one, appending ones as needed.
There is $b>0$ such that for all $\tau\ge\theta$
\begin{equation}\label{e:length-many}
         \prod_{l> \lfloor b/h\rfloor} s_l
                                      \le e^{-b/h^2}.
\end{equation}
The same holds for $K$ at any positive pole.

Suppose also that the graph, the currents in an
orthonormal frame and its connection on the graph
are bounded in $C^3$ by a fixed power of $h^{-1}$,
including derivatives in $\beta$. Take the same
bound for $B_0,C(0)$ of Theorem~\ref{t:widom-tilt}.
At every zero speed the two components of the
limiting optical vector satisfy
\begin{equation}\label{e:length-vector}
       e^{u(\infty)-u(0)}(1+|S(\infty)|)
                                        \le e^{-b'/h^2}
\end{equation}
for some $b'>0$, with $u=\ell/4$ and $S$ as in
\eqref{e:tilt-base}. At an even speed the left hand
side may be replaced by the one in
\eqref{e:widom-cofactor}. These estimates are for the
one variable evolution and its transverse variation.
\end{theorem}

The assumptions on the sizes in \eqref{e:length-entry}
hold in the calculation of Theorem~\ref{t:second-shear}.
Indeed in the scaled coordinate $y$ called $x$ in
\eqref{e:second-expansion} the two denominators $c\pm d$
in \eqref{e:odd-graph} are comparable to $h^2(y^2+h)$,
and the two numerator lengths to $h\sqrt{y^2+h}$.
For the latter use the orthogonality of the two
leading matrices in \eqref{e:second-shear}. An
Ernst step changes each length of $A_\pm$ by at
most one. In area coordinates the graph slope has
modulus $|d|/c=o(1)$ and
$\dd x/\dd y=Tc/h^2\asymp y^2+h$. Thus
$|x-a|\asymp |y|^3+h|y|$ with $a$ the location of
$y=0$. Use the area unit at the centre so $T(0)=1$
and take the original interval of $\lambda$ small.
The same comparisons apply to \eqref{e:shear-entry}.

\begin{proof}
First take a small $\theta>0$ and use
$e^{-\theta}\le t\le T(x)$. Set
$\alpha=x-t$, $\gamma=x+t$. Along a characteristic
of constant $\gamma$ the current $A_-$ in a
parallel frame satisfies
\[
   \frac{\dd A_-}{\dd\tau}+\tfrac12 A_-=\tfrac12 A_+,
                 \qquad \frac{\dd\alpha}{\dd\tau}=2t .
\]
On a characteristic of constant $\alpha$ interchange
the two currents and use $\dd\gamma/\dd\tau=-2t$.
On the graph let $M_-(\gamma)$ be the size of $A_-$
and $M_+(\alpha)$ that of $A_+$. For any
subinterval of length $l\le1$ the integral of either
function is bounded by $C l^{2/3}/h$, by
\eqref{e:length-entry} and the slope bound.

At the peak the damping acts on a current of size
$h^{-3/2}$, so we integrate it exactly.
Let $B$ be the maximum deviation of either
current from its value at the graph, parallel
transported along its own characteristic and
multiplied by $e^{-(\tau-\tau_{\rm in})/2}$, where
$\tau_{\rm in}$ is the time on the graph. For $A_-$
the deviation is bounded by the integral of
$(M_+(\alpha)+B)/(4t)$ in $\alpha$, and likewise
for $A_+$ in $\gamma$. Thus
\[
                  B\le C\theta^{2/3}/h+C\theta B.
\]
For all small enough $h$ the characteristic lengths
and the times $\tau-\tau_{\rm in}$ are at most
$C\theta$. By decreasing $\theta$ we therefore
keep both currents above $c'/h$.
Integration of
$-\ell_\tau=(|A_+|^2+|A_-|^2)/2$ at the centre
gives \eqref{e:length-through}. We have also proved
\begin{equation}\label{e:length-domination}
 |A_-|\le M_-(\gamma)+C/h,\qquad
 |A_+|\le M_+(\alpha)+C/h .
\end{equation}

There is a better estimate for the spectral factors
than for the reciprocal of the length. At $\tau=\theta$
we have, uniformly in the closed half planes,
\begin{equation}\label{e:length-factor}
       |G(\theta,w)|+|G(\theta,w)^{-1}|\le e^{C_1/h}.
\end{equation}
Indeed on the centre line each $h M_\pm$ in
\eqref{e:length-domination} has a bounded $L^p$
norm for $2<p<3$. The coefficient matrices per
unit current in \eqref{e:widom-G} have bounded
$L^{p/(p-1)}$ norms, since the only singularity in
the time variable has inverse square root order.
Apply H\"older's inequality in the integral equation.

For a later time write $\widehat K$ for the jump of
the remaining temporal transport, starting with the
identity at $\theta$. Then
\[
   T(K_\tau)=T(G_-(\theta)^{-1})\,T(\widehat K)\,
                                             T(G_+(\theta)).
\]
The equality is exact by the two analytic factors.
By \eqref{e:length-factor} and the minimax principle
each singular value is at least $e^{-2C_1/h}$ times
the corresponding one of $T(\widehat K)$. On the
other hand, by \eqref{e:widom-finite} the product of
\emph{all} singular values is exactly
\[
             e^{(\ell(\theta)-\ell(0))/4}\sqrt{D(\widehat K)}.
\]
Indeed we can use the area unit at $\theta$ for
the remaining transport, which acts by a positive
dilation of the spectral variable and hence by a
unitary change on the Hardy spaces. Dividing out
the first $k$ estimates gives
\[
              \prod_{l>k}s_l
           \le \exp(-c_* h^{-2}/4+2C_1 k/h).
\]
This proves \eqref{e:length-many}. The same argument
works for the final jump at speed zero by the
convergence in Theorem~\ref{t:widom}. At any positive
even speed use the approximation in the proof of
\eqref{e:widom-cofactor}, with fixed $h$ and slight
slack in \eqref{e:length-entry}. Equivalently one
can use Theorem~\ref{t:odd-speed} after passage to
a flat section, extending the small variations back
to the graph. The approximations can be taken with
uniform bounds on the first derivatives for each
fixed $h$ by using the successive changes of integration
constants.

To prove \eqref{e:length-vector}, the jump at a
positive pole has $J_*$ bounded by a power of $h^{-1}$.
In fact the initial half transports can be computed
on the given graph instead of the flat initial section.
Use $z=(x+w/2)/T(x)$ up to the corresponding endpoint
$z=\pm1$. The same characteristic calculation as for
\eqref{e:widom-exterior} applies. The change of variable
has derivative $(1-zT')/T$ bounded above and below.
In $s=\arccos z$ the generator is anti-Hermitian and
has polynomial bounds with its first two derivatives
in $s,w,\beta$. The moving initial value $s=\arccos(w/2)$
introduces at most an inverse square root in the first
$w$ derivative, including after one parameter derivative.
A rotation from the chosen target frame into the
triangular frame at the base point requires only its
value there. We can take the frames equal there,
integrating the connection along the graph.
Variation of constants is unitary, so the resulting
bounds are polynomial as well. At zero the factor
$w$ in $w\delta K$ allows the same estimates for the
two off-diagonal blocks, as in Section~\ref{s:widom}.
Now apply \eqref{e:widom-loss} or
\eqref{e:widom-cofactor} and \eqref{e:length-many}.
At speed zero we used $S(\infty)=C(\infty)$ by the
scalar equation for $S$ and $u_\tau\to0$.
\end{proof}

\subsection{Comparison before the loss of length}

The two separate bounds \eqref{e:length-domination}
also give an estimate for derivatives of the solution.
Assume polynomial bounds in $h^{-1}$ for the covariant
derivatives of the initial map through a fixed order
$k+2$, including parameter derivatives. Include the
corresponding derivatives of the graph and normal data.
Up to $\tau=\theta$ every covariant derivative of the
map of orders one through $k$ is then bounded by
\begin{equation}\label{e:length-jacobi}
                             e^{C_k/h}.
\end{equation}
Here derivatives are in $(\alpha,\gamma,\beta)$,
without contraction with the shrinking optical frame.

Indeed $\nabla_\alpha\Phi_\gamma$ is a bounded linear
combination of $\Phi_\alpha,\Phi_\gamma$ on this region,
with smooth scalar coefficients. A variation $Z$ obeys
the corresponding linear equation with the extra term
$\mathrm{Riem}(Z,\Phi_\alpha)\Phi_\gamma$ up to sign.
For translation derivatives there are also terms from
the scalar coefficients. Choose
\[
        p(\alpha)=C/h+C M_+(\alpha),\qquad
        q(\gamma)=C/h+C M_-(\gamma)
\]
dominating $|\Phi_\alpha|,|\Phi_\gamma|$, respectively.
Indeed $\partial_\alpha$ is a multiple of
$\partial_\tau+t\partial_x$, so it reads $A_+$.
The coefficient of the curvature term costs $pq$.
Use the lengths $p\,|\dd\alpha|,q\,|\dd\gamma|$
and the norm
\[
          |Z|+|\nabla_\alpha Z|/p+|\nabla_\gamma Z|/q.
\]
On a characteristic of constant $\alpha$ the derivative
of $\nabla_\alpha Z/p$ per unit of the new length costs
at most a constant times this norm plus the source
divided by $pq$. The other characteristic gives the
same estimate for the other derivative, since the
commutator adds a curvature term with the same bound.
The total length ranges are $O(1/h)$. Integration
on successive strips of small fixed width in
$\int p\,\dd\alpha-\int q\,\dd\gamma$, increasing on
both future characteristics, gives \eqref{e:length-jacobi}.
Apply the same argument to successive derivatives of
the variation equation. Commuting covariant derivatives
introduces further products of derivatives controlled
at the preceding stage, since at that stage we also
bounded both first null derivatives of the variation.
The initial derivatives are recovered on the graph
by its strict spacelike bound and the equation.
This proves the estimate.
\section{A pointwise estimate for variations at all speeds}
\label{s:jacobi-cone}

The velocity at a point of a Gowdy cone may be much
larger than the velocity at an adjacent point. A
transverse derivative of the map can then be large
even in the intrinsic norm of the hyperbolic plane.
We give a pointwise bound with the weight supplied
by the base metric. The constant in this bound uses
an initial integral of the \emph{first} power of the
speed. In particular it can be used after the loss
of length in Theorem~\ref{t:shear-length}.

Write $D=e^{-\tau}\partial_x$, $U=\Phi_\tau$,
$R=D\Phi$, $A_\pm=U\pm R$, and $u=\ell/4$. Use
$z=e^\tau(x-x_*)$ on a fixed cone. The characteristic
directions are
\[
       L_\pm=\partial_\tau\mp D
            =\partial_\tau|_z+(z\mp1)\partial_z,\qquad
       \nabla_{L_\pm} A_\pm=-\tfrac12(A_\pm-A_\mp).
\]
In particular the current transported in one direction
measures the derivative of the map in the other.
For a variation $Z$ of $\Phi$ at fixed coordinates set
\begin{equation}\label{e:jacobi-size}
 \mathcal N(Z)=e^{u-\tau}\left(
       |Z|+\sum_{\pm}\frac{|\nabla_{L_\mp} Z|}{1+|A_\pm|}
                                    \right).
\end{equation}
All norms in the target are intrinsic. Put
\[
       \dd\mu=\frac{\dd z}{\pi\sqrt{1-z^2}},\qquad
       H(\tau)=\int\sum_{\pm}(1\pm z)
                             \sqrt{1+|A_\pm|^2}\,\dd\mu .
\]

\begin{theorem}\label{t:jacobi-cone}
For any $\tau_1\ge\tau_0$ on the cone one has
\begin{equation}\label{e:jacobi-bound}
 \sup_{|z|\le1}\mathcal N(Z)(\tau_1,z)
    \le C\exp\big(C(H(\tau_0)-H(\tau_1))\big)
                  \sup_{|z|\le1}\mathcal N(Z)(\tau_0,z)
\end{equation}
with an absolute constant. Here $H$ is nonincreasing.
The estimate holds for arbitrary smooth solutions of
the linearized equation, including on the two boundary
characteristics.
\end{theorem}

The exponent of time in the weight cannot be decreased.
On a geodesic of the target with speed two we have
$u_\tau=-1$, and a normal Jacobi field can grow as
$e^{2\tau}$. There is already an integral inequality
at this weight. Set $p=\nabla_\tau Z$, $q=\nabla_D Z$,
$E=4|Z|^2+|p|^2+|q|^2$, $F=2p\cdot q$ and
$\omega=e^{2u-2\tau}$. Then
\begin{equation}\label{e:jacobi-energy}
         \partial_\tau(\omega E)-D(\omega F)
                                  \le-2\omega |q|^2.
\end{equation}
Indeed
\[
 \nabla_\tau p-\nabla_D q=VZ,\qquad
 V=|U|^2\id-U\otimes U-|R|^2\id+R\otimes R,
       \qquad \nabla_\tau q=\nabla_D p-q .
\]
Put $a=|U|^2+|R|^2$, $b=2U\cdot R$. Then
$4u_\tau=-a$, $4D u=-b$ and
\[
   \|4\id+V\|\le 4+\sqrt{a^2-b^2}
                       \le\sqrt{(4+a)^2-b^2}.
\]
The first bound follows from the two eigenvalues
$(|U|^2-|R|^2\pm\sqrt{a^2-b^2})/2$ of $V$.
After division by $\omega$ it suffices to absorb
$2p\cdot (4\id+V)Z+b\,p\cdot q$ by $(4+a)E/2$,
which follows by completing squares.

\subsection{A convex integral on the cone}

For $f(A)=\sqrt{1+|A|^2}$ put
\[
       d_f(B,A)=f(B)-f(A)-\dd f_A(B-A).
\]
In a parallel frame at the point, the transport
equation gives
\[
        L_\pm f(A_\pm)=\tfrac12\big(f(A_\mp)-f(A_\pm)
                                      -d_f(A_\mp,A_\pm)\big).
\]
In the integral defining $H$, integration by parts
in $z$ cancels the first difference on the right
since $(z\mp1)(1\pm z)$ vanishes at both ends.
More precisely
\begin{equation}\label{e:jacobi-entropy}
         -H'=\tfrac12\int\sum_{\pm}
                      (1\pm z)d_f(A_\mp,A_\pm)\,\dd\mu .
\end{equation}

Choose a fixed smooth positive $m(a)$, constant
near zero and equal to $a$ on $a\ge1$. Let $J$ be
rotation through $\pi/2$ in the target. Use the pairs
\[
       Y_\pm=\big(\nabla_{L_\mp} Z,\ J A_\pm\cdot Z\big),
       \qquad g_\pm=e^{u-\tau}\frac{|Y_\pm|}{m(|A_\pm|)} .
\]
The curvature of the target gives
\begin{equation}\label{e:jacobi-pairs}
 \nabla_{L_\pm}Y_\pm
       =-\tfrac12(Y_\pm-Y_\mp)+
         \begin{pmatrix}0&J A_\pm\\(J A_\pm)^t&0\end{pmatrix}
                                        Y_\mp .
\end{equation}
Indeed the curvature term in the variation of
$\nabla_{L_\pm} A_\pm$ contributes
$(J A_\mp\cdot Z)J A_\pm$ on the right. This accounts
for the first component, and differentiating the
scalar gives the second.

In the following formulas take $A=A_\pm$, $B=A_\mp$,
$a=|A|$, $b=|B|$. Write $a'=(A\cdot B/a-a)/2$ where
$a>0$, with the derivative of $m$ set to zero near
$a=0$. We have
\begin{equation}\label{e:jacobi-majorant}
 \begin{aligned}
    L_\pm g_\pm&\le -d_\pm g_\pm+c_\pm g_\mp,\\
    d_\pm&=\tfrac32+b^2/4+(\log m)'(a)a',&
    c_\pm&=(\tfrac12+a)m(b)/m(a).
 \end{aligned}
\end{equation}
Here $L_\pm u=-b^2/4$. Write $v_\pm=(c_\pm-d_\pm)_+$.
These two possible growth rates are bounded, since
$d_\pm\ge c b^2-C$ and $c_\pm\le C(1+b)$.
Moreover
\begin{equation}\label{e:jacobi-growth}
             v_\pm\le C\min\{d_f(A,B),d_f(B,A)\}.
\end{equation}
For $a,b\ge1$ there is a cancellation to second order,
\[
         c_\pm-d_\pm=-\tfrac14(b-2)^2+
                        \frac{b}{2a}\left(1-\frac{A\cdot B}{ab}\right).
\]
On the rest of any compact set the positive part vanishes
near the diagonal, since its only possible contact there
is at $a=b=2$. This proves the estimate on compact sets
by strict convexity with positive Hessian. We need only
consider $b$ bounded. As $a$ tends to infinity both
remainders in \eqref{e:jacobi-growth} are bounded away
from zero uniformly there. For example
$d_f(B,A)=f(B)-(1+A\cdot B)/f(A)$ has lower limit at
least $f(B)-b$. Thus
\begin{equation}\label{e:jacobi-budget}
                \int (v_++v_-)\,\dd\mu\le -C H' .
\end{equation}

\subsection{Two successive characteristic integrations}

To use the space integral in \eqref{e:jacobi-budget}
we must retain the change of direction in
\eqref{e:jacobi-majorant}. Write $i=+,-$, $j=-i$,
$\epsilon_\pm=\pm1$ and
\[
          q_i(s;\tau,z)=\epsilon_i+(z-\epsilon_i)e^{s-\tau}
\]
for the backward characteristics. The integrating
factor on any one of them satisfies
\begin{equation}\label{e:jacobi-damping}
 \exp\left(-\int_s^\tau d_i\right)=
 e^{-3(\tau-s)/2-\int_s^\tau b^2/4}
                          \frac{m(a(s))}{m(a(\tau))}
                  \le C e^{-(\tau-s)} .
\end{equation}
In fact $a'\ge-(a+b)/2$ implies
\[
 a(s)\le e^{(\tau-s)/2}\left(a(\tau)
              +\tfrac12\int_s^\tau e^{-(\tau-r)/2}b(r)\,\dd r\right),
\]
and the last integral is bounded by the square
root of $\int_s^\tau b^2$.

Solve $L_i r_i=-d_i r_i+v_i$ with zero initial
values at $\tau_0$. We have $0\le r_i\le C$ by
\eqref{e:jacobi-damping}. The quantities
$w_i=g_i/(1+r_i)$ satisfy
\[
 L_i w_i\le-\bar d_i w_i+\bar c_i w_j,\qquad
 \bar d_i=\frac{d_i+v_i}{1+r_i},\qquad
 \bar c_i=\frac{c_i(1+r_j)}{1+r_i}.
\]
Here $\bar d_i\ge0$ grows at least quadratically in
$b$ for large $b$, while $\bar c_i\le C(1+b)$. Hence
\[
          \bar c_i\le\tfrac12\bar d_i+C,\qquad
          (\bar c_i-\bar d_i)_+\le C r_j .
\]
For the second estimate the positive part can occur
only for bounded $b$, where we use $c_i\le d_i+v_i$.

On a slab $I=[A,B]$ of sufficiently small absolute
width let $M$ be the maximum of both $w_i$ on its
initial section. Along a characteristic,
\[
        \int_A^\tau e^{-\int_s^\tau\bar d_i}
                           \bar c_i(s)\,\dd s
               \le\tfrac12+C(B-A)\le\tfrac34 .
\]
Integrate the inequality for $w_i-M$ with source
$\bar c_i(w_j-M)+C M r_j$. Absorbing three quarters
of the supremum of the positive parts gives
\begin{equation}\label{e:jacobi-slab}
 \sup_I w_i\le(1+C b_I)M,\qquad
 b_I=\sup_{i,\tau\in I,\,|z|\le1}
              \int_A^\tau r_j(s,q_i(s;\tau,z))\,\dd s .
\end{equation}

By \eqref{e:jacobi-damping} the last integral is
bounded by a constant times
\[
 \int_{\tau_0}^\tau \int_{\max(A,\lambda)}^\tau
      e^{\lambda-s}v_j\big(\lambda,
                         q_j(\lambda;s,q_i(s;\tau,z))\big)
                                               \,\dd s\,\dd\lambda .
\]
For fixed $\lambda$ the spatial argument is
\[
      y=\epsilon_j+(\epsilon_i-\epsilon_j)e^{\lambda-s}
                                         +(z-\epsilon_i)e^{\lambda-\tau}.
\]
Its Jacobian in $s$ has modulus $2e^{\lambda-s}$,
exactly the damping up to a factor two.
Furthermore $|y-\epsilon_j|\le2e^{-(A-\lambda)_+}$.
Thus changing from $\dd y$ to $\dd\mu(y)$ gives
\[
        b_I\le C\int_{\tau_0}^B e^{-(A-\lambda)_+/2}
                                      (-H'(\lambda))\,\dd\lambda
\]
by \eqref{e:jacobi-budget}. Use consecutive slabs
of the same small width, shortening the last as
needed. The geometric sum and \eqref{e:jacobi-slab}
bound both $g_i$ throughout the cone by the right
hand side of \eqref{e:jacobi-bound}. Finally at fixed
$x$, writing $W=e^{u-\tau}|Z|$, we have
\[
  \partial_\tau W\le-\left(1+\frac{a^2+b^2}{8}\right)W
                               +C(1+a+b)\max_i g_i .
\]
The vertical segment stays in the cone going
backwards. Integration proves Theorem~\ref{t:jacobi-cone}.
All norm inequalities on characteristics can be read
with upper right derivatives at zeros.

\begin{corollary}\label{c:jacobi-reversal}
Under \eqref{e:length-entry} and the initial derivative
bounds of \eqref{e:length-jacobi} through order four,
let $u_*$ be the supremum of $u$ on the initial graph.
For $Z=\partial_\beta\Phi$ or $\partial_x\Phi$,
\[
       \sup_{\tau\ge\theta,\,|x|\le e^{-\tau}}
                    e^{-u_*}\mathcal N(Z)\le e^{-c_1/h^2}
\]
for a constant $c_1>0$ independent of the final speed.
\end{corollary}

\begin{proof}
The lower bounds for both currents up to $\theta$
in the proof of Theorem~\ref{t:shear-length} give
$u(\theta,x)\le u_*-c_2/h^2$ on this section by
vertical integration. Also $H(\theta)\le C/h$ by
\eqref{e:length-domination}. Indeed a translate of
$|x|^{-1/3}$ has uniformly bounded integral against
the arcsine measure on this fixed interval, by
H\"older with conjugate exponents $5/2$ and $5/3$.
Use \eqref{e:length-jacobi} and
Theorem~\ref{t:jacobi-cone}.
\end{proof}
\section{Scattering on a neighbourhood of a pole}
\label{s:small-angle}

At a positive pole the limiting optical length in
Theorem~\ref{t:widom} can be nonzero. At every nearby
nonintegral speed the length tends to zero. The factor
responsible for this difference is universal. We
remove it on the initial segment and estimate the
remaining length and direction through a prescribed
number of derivatives, including where the limiting
speed jumps.

Use the two half transports of Section~\ref{s:widom},
with $u=\ell/4$. On a neighbourhood of $\mathcal J=1$
take $C\in{\rm SU}(2)$ and a real trace free symmetric
matrix $P$ with
\begin{equation}\label{e:small-angle-data}
 K(0-)=C^t C,\qquad K(0+)=C^t e^{i\pi P} C,\qquad
          v=\|P\|_{\op}=\pi^{-1}\arccos\mathcal J\le1/100 .
\end{equation}
These choices are smooth locally except of course
for the norm at zero. Indeed one can continue $C$
from a fixed choice by the symmetric square root
near the identity after conjugating the first form
to the identity. Then use the principal logarithm
in the second equation. Write
\[
        C_0=e^{i\pi P/4} C,\qquad
        \varphi(w)=\begin{cases}
             \sgn(w)\arccos(|w|/2)& (0<|w|<2),\\
             0&(|w|\ge 2).
                      \end{cases}
\]
The constant velocity jump
\[
                    K^c=C_0^t e^{i\varphi(w)P} C_0
\]
agrees with $K$ at both banks of the discontinuity.
Write $T_F=T(F)$, $H_F=P_- F|_{\ran P_+}$,
$L_F=iJ T_F$, with $J$ the real rotation through
$\pi/2$. The matrices $F$ used here are symmetric
and special unitary. Hence
\[
        L_F^*=L_F,\qquad L_F^2=T_F^* T_F=\id-H_F^*H_F .
\]
In particular $\|H_{K^c}\|\le\pi v/2$, by subtracting
the constant matrix at infinity. We will use
\begin{equation}\label{e:small-angle-det}
         \mathcal D=\det\big(L_K^2 (L_{K^c}^2)^{-1}\big).
\end{equation}
Only the difference from the constant velocity
calculation has to be of trace class.

For precision about the estimates, let $A\ge2$
bound the size of $K$ through three derivatives
on each half interval, using $\sqrt{2-|w|}$ as
coordinate near its outer end. Include the same
bounds after parameter derivatives through $k+1$
when estimating $k$ derivatives, and include
$|B_0|,|C(0)|$ of Section~\ref{s:widom-tilt} and
their derivatives for calculations involving
the transverse direction. For the estimates on
the factors use the local square root choice of
$C$ above, or include the derivatives of the
chosen $C$ in $A$. We distinguish the
matrix $C$ of \eqref{e:small-angle-data} from
the mixed scalar $C(\tau)$ by its argument.
These bounds are polynomial in the corresponding
bounds for the initial currents and graph with
strict spacelike margin, by the unitary transports.
The parameters are taken on a fixed finite
dimensional patch.

\begin{theorem}\label{t:small-angle}
The determinant \eqref{e:small-angle-det} exists and
has a local signed square root $d$ smooth to the
available order. At every centre
\begin{equation}\label{e:small-angle-limit}
         \lim_{\tau\to\infty} e^{u(\tau)-u(0)+v^2\tau/4}
                                      = |d| .
\end{equation}
The actual limiting speed is $v$ where $L_K$ is
invertible and is at least $2-v$ elsewhere.
In the first case the mixed scalar has a finite
limit. With $M$ the coefficient at infinity of
the normalized jump factor as below, it is given by
\begin{equation}\label{e:small-angle-mixed}
 4(C(\infty)-C(0))=
       \dd\log\mathcal D[w\delta K]+2\tr(M B_0).
\end{equation}
Here the two endpoint values in
\eqref{e:small-angle-data} stay fixed in the
differential. Both $d C(\infty)$ and $d M$ extend
smoothly through rank loss with the same local
choice of sign.

Under \eqref{e:length-entry} with the initial bounds
for \eqref{e:length-jacobi} through order six and
$A$ bounded by a fixed power of $h^{-1}$, for each fixed $k$
and small enough $h$,
\begin{equation}\label{e:small-angle-size}
 \|d\|_{C^k}+\|d C(\infty)\|_{C^k}+\|d M\|_{C^k}
                                         \le e^{-b/h^2}
\end{equation}
for some $b>0$. The norms indicate bounds on the
jets, allowing local choices of sign.
\end{theorem}

The coefficient in the signed limiting direction
is $d C(\infty)/(1-v^2/4)$ by the equation for
$S$ in Section~\ref{s:gram-tilt}. Thus the derivative
estimate applies also to this coefficient. We give
a quantitative description of when the limiting
velocity is reached before proving the determinant
claims.

\subsection{A quantitative time of approach}

Suppose $L_K$ invertible, and put
$s=1/\|L_K^{-1}\|$. We use constants polynomial
in $A/s$, with exponents allowed to depend on the
number of differentiations. There is a unique pair
of matrix factors
\[
       \Gamma_\pm-\id\ \text{in the respective Hardy spaces},
                    \qquad \Gamma_+=\Gamma_- K .
\]
As in the estimate for $M$ in Section~\ref{s:widom-tilt}
solve for the rows of $\Gamma_-=\id+r_-$ by
\begin{equation}\label{e:small-angle-factor}
          P_-(r_-K)=-P_-(K-\id).
\end{equation}
The $L^2$ bounds on $r_\pm$ are $O(1/s)$.
Parameter derivatives through order $k$ have
polynomial bounds by the differentiated equation.
The determinant has no jump, hence is one.
Indeed the local $L^1$ convergence to the boundary
of products suffices for joining by rectangles.
At infinity the Cauchy representation of $r_\pm$
by the compactly supported jump gives
$\Gamma=\id+w^{-1}M+O(w^{-2})$. Conjugation across
the real line gives the original solution by
symmetry and uniqueness.

Near zero factor out the exact power
\begin{equation}\label{e:small-angle-power}
      \Gamma_+(w)=B_+(w)(-w)^{-P/2} C,\qquad
                   -\pi<\arg(-w)<0 ,
\end{equation}
using conjugation for the lower half plane.
There is a real matrix $B$ of determinant one with
\begin{equation}\label{e:small-angle-holder}
 B_\pm(w)=B+O\big((A/s)^N |w|^{3/4}\big),
                         \qquad |w|\le A^{-N}
\end{equation}
up to the banks of the real line centrally, enlarging
$N$ as needed. The estimates for the difference
hold also after $w\partial_w$ and through $k$ parameter
derivatives. The matrices $B,B^{-1}$ have polynomial
bounds with these parameter derivatives.

Here are details of the local factorization. Divide
out the power and constants in \eqref{e:small-angle-power}.
The new jump differs from the identity by
$O(A|w|^{1-v})$, since its two constant limits have
been removed. Through two Euler derivatives on
each side of zero and the parameter derivatives it
costs at most $C_k A^{N_k}|w|^{9/10}$, absorbing
powers of the logarithm. Cut this difference off
at radius $r=A^{-N}$, retaining it on the half
radius. In $w/r$ the resulting difference $a$
is small in $C^{3/4}$, also with one Euler derivative.

Solve for factors $Z_\pm$ of $\id+a$ close to
the identity by iterating
$Z_-=\id-P_-(Z_- a)$, $Z_+=Z_-(\id+a)$.
The projections on compactly supported
$C^{3/4}$ functions are bounded in this H\"older
norm, and commute with dilations. For the bound
one subtracts the value at the centre of the Cauchy
kernel on a symmetric interval, splitting the
difference at two points at twice their separation.
Outside that distance use the difference of the
kernels. These estimates also give H\"older control
up to the real axis. Differentiating in dilation
and parameters proves the corresponding bounds for
$Z_\pm$. Alternatively the differentiated dilation
estimate follows by applying the iteration to both
$a$ and its Euler derivative. This controls the
derivative also inside the two half planes. Indeed
for $q=Z_-a$ and the Cauchy integral $\mathcal C$
we have
\[
       w\partial_w\mathcal C[q](w)=\mathcal C[s q'(s)](w).
\]
Here $s q'(s)$ is H\"older and vanishes at zero,
so $q'$ is integrable and the identity follows by
parts. The last integral tends to zero from both
sides at zero since $\int q'=0$.
Thus $B_\pm Z_\pm^{-1}$
join on the half radius. Their local boundary
convergence is in $L^1$ by Cauchy--Schwarz with the
small power, including at zero. The analytic matrix
on the disk has polynomial bounds on the quarter
radius, also through the parameter derivatives.
Indeed its area $L^1$ norm has such a bound by
the parallel line $L^2$ bounds for $r_\pm$ and
the small power, and the cost of the disk estimate
is polynomial. This proves \eqref{e:small-angle-holder}
by shrinking the radius, and the properties of
$B$ follow by conjugation and the determinant.

\begin{proposition}\label{p:small-angle-time}
For $t=e^{-\tau}\le(s/A)^N$ there is a real rotation
$O$ such that
\begin{equation}\label{e:small-angle-time}
 \begin{aligned}
    O^t G(\tau,\infty)B t^{-P/2}&=\id+O_1,\\
    O^t S(U)O&=-P+O_2,\qquad O^t S(R)O=O_3,\\
    M_\tau&=M+t O_4,\qquad
       |O_j|\le (A/s)^N t^{2/3}\quad (1\le j\le4).
 \end{aligned}
\end{equation}
Here and in the proof the exponent in the upper
bound can be fixed first and the exponent in the
time restriction then increased. The errors satisfy
the same estimates through $k$ parameter derivatives.
Thus it suffices to wait a multiple of
$\log(A/s)$ for an accurate velocity reading.
\end{proposition}

\begin{proof}
By \eqref{e:widom-exterior} the product $G\Gamma^{-1}$
is analytic off the slit $[-2t,2t]$ and regular at
infinity. Use the disk coordinate
\[
    \zeta=(w-\sqrt{w^2-4t^2})/(2t),\qquad
                     w=t(\zeta+\zeta^{-1}).
\]
Consider in the disk
\[
       Y=G\Gamma^{-1} B\,[t(1+\zeta^2)]^{-P/2}.
\]
On its boundary $w=2t\cos\theta$. There $G$ is
unitary and \eqref{e:small-angle-power} gives
\begin{equation}\label{e:small-angle-circle}
  Y^*Y=[t(1+\bar\zeta^2)]^{-P/2}
       B^t B_\pm^{-*}|w|^P B_\pm^{-1}B
                       [t(1+\zeta^2)]^{-P/2}.
\end{equation}
The right side is the identity with $B_\pm$
replaced by $B$, since $t|1+\zeta^2|=|w|$.
It differs from the identity in $C^{3/5}$ by
at most $(A/s)^N t^{7/10}$, also through one
$\tau$ and $k$ parameter derivatives.
Indeed the estimates of \eqref{e:small-angle-holder}
apply to the error and its angular derivative
multiplied by $|\cos\theta|$. The three powers in
\eqref{e:small-angle-circle} together cost
$O(|w|^{-2v})$ with logarithms allowed after
differentiation. For the mixed time and angle
estimate use two Euler derivatives in
\eqref{e:small-angle-holder}, valid by the same
argument since three initial derivatives are
available. At $\zeta=\pm1$ the two values agree,
by unitarity of the jump.

On the right of \eqref{e:small-angle-circle} one can
therefore solve for a factor $Y_0$ close to the
identity analytic on the disk and with upper
triangular value of positive diagonal at zero.
Indeed the linearization $Z\mapsto Z^*+Z$ is
invertible on the analytic subspace with upper
triangular constant coefficient of real diagonal,
by Fourier projection. The same H\"older bound
for projection applies on the circle. The inverse
function theorem gives the factor and the stated
bounds for $Y_0-\id$ and its derivatives. It is
real under conjugation by uniqueness.

The quotient $Y Y_0^{-1}$ is a constant rotation.
Indeed it has unitary boundary values and both it
and its inverse are in the disk Hardy space of
exponent two. At the only possible singularities
$\zeta=\pm i$ they grow at most as distance to
the power $-v$, by \eqref{e:small-angle-power}
and the finite time bounds for $G$. Comparing
the boundary values of the inverse and the adjoint
leaves only the constant term. Reality and positivity
of the determinant at zero give the assertion.

Writing this rotation as $O$, we have
\[
        G=O Y_0(\zeta)[t(1+\zeta^2)]^{P/2} B^{-1}\Gamma.
\]
Evaluate at zero in the disk for the first formula
in \eqref{e:small-angle-time}. Take twice the
symmetric part of $\partial_\tau G(\tau,\infty)
G(\tau,\infty)^{-1}$ for the velocity formula. The
derivative of the rotation contributes nothing.
At the next order at infinity the identity gives
\[
 M_\tau=M+t B t^{-P/2}
             Y_0(0)^{-1}Y_0'(0)t^{P/2}B^{-1}.
\]
Use $t S(R)=G(\tau,\infty)(\partial_\tau M_\tau)
G(\tau,\infty)^{-1}$ for the remaining current.
In fact, with $Z=Y_0(0)^{-1}Y_0'(0)$,
\[
 O^t S(R)O=Y_0(0)\big(\partial_\tau Z-Z+[P/2,Z]\big)
                         Y_0(0)^{-1}.
\]
The powers of $t$ cancel here. In $O_4$ they
cost at most $t^{-v}$ up to logarithms, leaving
the asserted exponent.
\end{proof}

We will also use the resulting estimate on the
jump on the short interval. Introduce
\[
          K_\tau^c=C_0^t e^{i(\varphi(w)-\varphi(w/t))P} C_0 .
\]
To compute its determinant, diagonalize $P$ by
a real rotation and take $S(U)=-P$, $R=0$ in
these axes. Then $W=0$ and integration of
\eqref{e:widom-G} gives the displayed exponential.
The constant unitary factors preserve the singular
values of the Toeplitz operator. On $w=2t\cos\theta$,
$0<\theta<\pi$, we have
\begin{equation}\label{e:small-angle-cap}
       K_\tau(w)=C^t e^{i(\pi-\theta)P} C+
                   O_{C^{3/5}(\theta)}((A/s)^N t^{2/3}).
\end{equation}
Indeed on the upper bank $\zeta=e^{-i\theta}$.
The two powers in $G$ and $\Gamma$ give
$e^{i(\pi-\theta)P/2}$ when $B_+$ is replaced
by $B$, and $O$ cancels from $G_+^t G_+$.
Apply the same H\"older estimates as in
\eqref{e:small-angle-circle}. The same formula
holds for $K_\tau^c$ with error $O(A^N t)$.
These estimates include the parameter derivatives.

\subsection{The two determinants}

We first record two operator estimates. Transfer the
line to the unit circle by the unitary Cayley change
of Section~\ref{s:widom}. Then $H_K-H_{K^c}$ is trace
class, with trace norm bounded by a polynomial in $A$.
The same holds after parameter derivatives. More
precisely, let $P_n$ select the first $n$ nonnegative
modes in both components. Then
\begin{equation}\label{e:small-angle-tail}
 \|(H_K-H_{K^c})(\id-P_n)\|_1\le C A^N n^{-1/2}.
\end{equation}
Here $\|\cdot\|_1$ denotes the trace norm. In fact a
Fourier coefficient of index $j\ne0$ of the symbol
difference is bounded by $C A^N |j|^{-3/2}$. The
difference is continuous, with derivative bounded
by a constant times inverse square root distance
to the endpoints, and second derivative at most
of order distance to the power $-3/2$. Integrate
by parts once, then a second time away from
intervals of size $1/|j|$ about the singularities.
Columns of indices $n$ through $2n-1$ of the
difference have combined Hilbert--Schmidt norm
$O(A^N n^{-1/2})$. To get the trace norm one must
also use the localization at the singularities.

Indeed subtract a smooth function agreeing with
the difference at the singular points. Localize
the rest at dyadic distances $l$ from each such
point. Up to $C A^N$, each term has $L^1$ norm
at most $l^{3/2}$ and its second derivative has
$L^1$ norm at most $l^{-1/2}$. Include the smooth
terms at $l=1$. For columns from $m$ through
$2m-1$ and rows of negative frequencies of moduli
$p$ through $2p-1$, direct Fourier integration of
the term costs at most
\[
             C\sqrt{mp}\min\{l^{3/2},(m+p)^{-2}l^{-1/2}\}
\]
in trace norm. The matrix integrand is of bounded
rank. After two integrations by parts use also
$j^{-2}=\int_0^\infty r e^{-jr}\,\dd r$ for the
sum $j$ of the two frequency moduli, retaining
bounded rank at each $r$. Summing first over
dyadic blocks with given largest side and then
over the largest sides at least $n$ gives
$C\sqrt l\min\{1,(nl)^{-1}\}$. Summation in $l$
proves \eqref{e:small-angle-tail}. In particular
\eqref{e:small-angle-det} is defined and smooth.

The second estimate is
\begin{equation}\label{e:small-angle-hs}
 \|H_{K_\tau}-H_{K_\tau^c}-H_K+H_{K^c}\|_2
                             \le (A/s)^N t^{2/3}
\end{equation}
when $L_K$ is invertible and $t$ is sufficiently
small. The symbol vanishes outside $[-2t,2t]$.
Inside it has the bound in \eqref{e:small-angle-cap},
in the angular norm there, and is zero at both ends.
This controls its $H^{1/2}$ seminorm including after
extension by zero. Indeed near an end, at scaled
distances $x,y$ the squared difference quotient is
bounded up to the common factor by
$|x-y|^{-4/5}(\sqrt x+\sqrt y)^{-6/5}$, integrable
on the square. The exterior contribution costs
the integral of the square divided by the distance
to the end. The seminorm is invariant under the
dilation. The estimate holds also with parameter
derivatives.

The finite model has
\[
         \|H_{K_\tau^c}\|\le \pi v/2,\qquad
         \|H_{K_\tau^c}\|_2^2
                  \le-\log D(K_\tau^c)= v^2\tau/2 ,
\]
by the range of the phase and
\eqref{e:widom-finite}. Both sets of Hankel
operators and their adjoints converge strongly
to the respective limits by bounded convergence
of the symbols. Consequently
\[
  (L_{K_\tau}^2-L_{K_\tau^c}^2)(L_{K_\tau^c}^2)^{-1}
           \longrightarrow (L_K^2-L_{K^c}^2)(L_{K^c}^2)^{-1}
\]
in trace norm. To see this, expand the difference
of squares in the Hankel operators. The error
from \eqref{e:small-angle-hs} costs a factor at
most $C(1+\sqrt\tau)$ by Hilbert--Schmidt
multiplication. For the fixed trace class
difference use finite rank approximation and
strong convergence, also of the uniformly
bounded inverses. Taking determinants proves
\eqref{e:small-angle-limit} in the invertible case.

If $L_K$ is singular the limiting speed must
be at least $2-v$. Indeed the convergence to
the circle of constant velocities in
Section~\ref{s:odd-speeds} holds before assuming
integrality. The possible speeds satisfy
$\cos(\pi v_{\rm actual})=\mathcal J$. If the
speed were $v$, take a sufficiently late flat
section. Its two currents then have norm at most
$1/50$ in supremum, so the jump for the remaining
evolution is close to the identity by the half
transports in a parallel frame. Its Toeplitz
operator is invertible. The two analytic factors
from the preceding finite evolution preserve this
property as in Theorem~\ref{t:shear-length},
a contradiction. The left side of
\eqref{e:small-angle-limit} therefore tends to zero,
as required since the relative determinant vanishes.
In the invertible case the speed was already found
in Proposition~\ref{p:small-angle-time}.

For the weighted variation keep the model fixed.
The symbol $w\delta K$ has the trace class Hankel
bound \eqref{e:small-angle-tail}, since it vanishes
at zero. The difference $w\delta(K_\tau-K)$ has
the estimate of \eqref{e:small-angle-hs} with
right side $(A/s)^N t$, by the cap formula,
the zero endpoint values and the factor $w$ at
the inner discontinuity. Thus the differentials
of the relative operators for these variations
converge in trace norm by the same proof, using
strong convergence also of the multiplication
operators for the variations and their adjoints.
The finite relative determinant differs from
$D(K_\tau)$ by a constant in this variation.
Now \eqref{e:widom-tilt} and
Proposition~\ref{p:small-angle-time} prove
\eqref{e:small-angle-mixed}.

\subsection{Signed minors and a bound through rank loss}

We give the details of two estimates for the
relative determinant. They account respectively
for differentiation at small eigenvalues and
for truncation of the velocity profile. Denote
the successive lower minimax values of $|L_K|$
by $s_j$, counting multiplicities. They are at
most one and include the lower edge of the essential
spectrum if necessary. For an invertible operator
put
\[
                       D_r=\frac{\sqrt{\mathcal D}}
                                          {s_1\cdots s_r}.
\]
For any fixed $k$ the derivatives of order at
most $k$ of the signed root cost at most $C A^N D_k$.
For its products with $C(\infty)$ and $M$ they
cost at most $C A^N D_{k+1}$.

To prove this use the fixed spectral projection
at the point of evaluation onto $|L_K|\le1/2$.
Its rank $l$ is polynomially bounded in $A$, by
\eqref{e:small-angle-tail} and the small norm
of the model Hankel operator. On this fixed
splitting write at nearby profiles
\[
        L_K=\begin{pmatrix}a&b^*\\b&c\end{pmatrix},\qquad
                 F=a-b^*c^{-1}b .
\]
The large block $c$ has uniformly bounded inverse
and the Schur complement $F$ is Hermitian.
With $L_0=\diag(\id,c)$,
\begin{equation}\label{e:small-angle-root}
       d=\det F\ \sqrt{\det(L_0^2(L_{K^c}^2)^{-1})}
\end{equation}
gives a smooth signed root. Indeed $L_K-L_0$
has finite rank, and the factor from the
large block has positive determinant by similarity
to a strictly positive operator.

In detail, the finite rank determinant of
$L_K L_0^{-1}$ equals $\det F$ by elimination.
Use it twice in the relative determinant, once
after conjugation, to obtain the square of
\eqref{e:small-angle-root}. Logarithmic derivatives
of the positive factor cost only polynomials in
$A$ by the trace class estimate for the difference
and uniform invertibility. In a diagonal basis for
$F$ at the point, differentiating the finite
determinant through order $k$ omits at most $k$
singular values from its product. The remaining
minors have size at most $k$ with polynomial bounds
and the number of terms is polynomial in $l$ for
fixed $k$. This proves the first estimate. The
same argument works for one additional derivative
in direction $w\delta K$. Use the family
\[
          K\exp(\lambda X),\qquad X=w K^{-1}\delta K .
\]
It is symmetric and special unitary since $X$ is
trace free and skew Hermitian and $X^t K=KX$.
The matching constants at zero are unchanged.
In this family the three derivatives in the
spectral coordinate still require only $k+1$
parameter derivatives of the original jump.
This controls the differential in
\eqref{e:small-angle-mixed} since
$d\,\dd\log\mathcal D=2\,\dd d$.

The coefficient $M$ is a bounded integral of
$(\id+r_-)(K-\id)$ by the Cauchy formula.
Conjugate transposition in \eqref{e:small-angle-factor}
uses $(T_K^*)^{-1}$, hence only one $L_K^{-1}$.
In the block inverse one has at most one $F^{-1}$,
so multiplication by $\det F$ gives ordinary
cofactors. This both extends $d M$ and proves
its estimate with one extra small singular value
removed. Equation \eqref{e:small-angle-mixed}
now also gives the smooth extension and bound
for $d C(\infty)$. These extensions are on the
space of jumps. In particular they can be
restricted to families contained in the singular
locus.

We next show, for every integer $r\ge0$ and an
invertible operator, that
\begin{equation}\label{e:small-angle-global}
                         D_r\le C A^N e^{C r}
\end{equation}
with absolute constants using just the bounds on
the jump itself and its first three spatial
derivatives in the stated coordinates. Replace
the first $r$ eigenvalues of $L_K^2$ which are
at most $1/4$ by one, or all such eigenvalues
if fewer. Denote the resulting operator by $B_1$,
and $L_{K^c}^2$ by $B_2$. The square root of their
relative determinant bounds $D_r$ up to $2^r$.
Choose $n$ polynomial in $A$ so the right side
of \eqref{e:small-angle-tail} is at most one.
On the complement of $P_n$ the compressions of
$B_1,B_2$ then differ by at most $C+r$ in trace
norm. Their relative determinant is bounded above
by $e^{C(1+r)}$ since $B_2$ is uniformly positive.

It remains to compare the two Schur complements
on the finite space $P_n$. Indeed elimination
of the off-diagonal entries uses triangular
identity plus finite rank matrices of determinant
one and gives the product of the two determinant
ratios. The first complement is at most the
identity. The second is uniformly positive and
the trace of its difference from the identity
in modulus is at most
\[
           C\|H_{K^c} P_n\|_2^2\le C\log(2+n).
\]
For the first inequality write out the Schur
complement of $\id-H_{K^c}^*H_{K^c}$. For the
second use the $C/|j|$ bound on the nonconstant
Fourier coefficients from bounded variation.
This proves \eqref{e:small-angle-global}.

\subsection{Uniform smallness after the reversal}

Under \eqref{e:length-entry} take the flat section
at $\theta$ in Theorem~\ref{t:shear-length}. Use
a hat for the remaining segment and take the area
unit there. For its jump one can take
$\widehat A\le e^{C/h}$ in \eqref{e:small-angle-global},
by \eqref{e:length-jacobi} and the unitary equations
on the section. In fact one can use a parallel frame
there and differentiate the half transports at fixed
angular variable, using the square root coordinate
for the initial endpoint of integration.

The number $v$ is the same on the two sections
by preservation of $\mathcal J$. If $L_K$ is
invertible then so is $L_{\widehat K}$ by the
analytic factors. By \eqref{e:small-angle-limit}
and the minimax comparison in
Theorem~\ref{t:shear-length},
\[
   D_r\le \exp\big(u(\theta)-u(0)+v^2\theta/4+Cr/h\big)
                                            \widehat D_r .
\]
Thus for $0\le r\le b_0/h$ with $b_0>0$ sufficiently
small one has $D_r\le e^{-2b/h^2}$, by
\eqref{e:length-through} and \eqref{e:small-angle-global}.
The derivative estimates now give
\eqref{e:small-angle-size} at invertible points.

For completeness, every other segment is approximable
by such segments with the same $v$. Indeed for actual
limiting speed $n\ge 2-v$ the two Ernst steps and
intervening fractional linear transformation at the
end of the proof of Theorem~\ref{t:odd-speed} lower
the speed to $|2-n|$. For nonintegral $n$ the fixed
endpoint gives convergence in the parallel frame
as shown there. At a late time align the first
triangular axis with the limiting vector at the
centre. The relative angle satisfies
$\theta'=-n\sin\theta+o(1)$ and tends to zero,
giving $V\to n$ in this chart. The first Ernst
step gives velocity tending to $1-n<0$, so the
rotation after a nonzero variation tends to $-I$.
The second step gives $2-n$ in that component.
The two steps preserve $\mathcal J$ together.
Repeat finitely often to obtain speed $v$, which
gives invertibility as already proved.

The approximation works directly on the initial
graph $t=T(x)$. In triangular Gowdy coordinates
$(P,Q)$ with $R=(X,Y)$ each Ernst step uses
\[
   \frac{\dd}{\dd x}\big(\widehat Q|_{\rm graph}\big)
                     = e^P(T'Y-W)
\]
and the new currents are algebraic in the old
ones. Choose each change of chart at the given
centre and keep it fixed in the parameters.
Match the value of $Q$ at the base point after the
second step and return to the original chart.
At each fixed $h$ the changes therefore approximate
the original profiles also through the prescribed
parameter derivatives. Continuity in
\eqref{e:small-angle-root} and
the cofactor formulas proves the asserted estimates
at rank loss. This completes the proof of
Theorem~\ref{t:small-angle}.
\section{The area around a spike of arbitrary integral speed}
\label{s:pole-disk}

A simple extremum of the segment reading need not
give the smallest possible speed at its centre.
Nevertheless the relative area occupied by the
smallest speed on a disk about this centre tends
to one. There are quantitative bounds on the
optical length there. We obtain them at one fixed
regularity, even when the power of the radius in
the bound is larger than the number of derivatives
available.

Use a family of Gowdy cones with centre coordinate
$x$ and one parameter $\beta$. Work on a common
regular section, using the same area unit and the
longitudinal coordinate of the Gowdy equations.
Use $K,d,v$ as in Section~\ref{s:small-angle}, with
\[
       s(x,\beta)=\inf_{\|f\|=1}\|T(K(x,\beta)) f\| .
\]
The variable of the jump is suppressed. Suppose
$\mathcal J(0,0)=1$ and $1-\mathcal J$ has positive
definite Hessian at this point. Let the actual
limiting speed there be $2m$.

\begin{theorem}\label{t:pole-disk}
For each $\delta>0$ there are $c,r_0>0$ such that
on a fraction greater than $1-\delta$ of every
disk $x^2+\beta^2<r^2$, $0<r<r_0$, one has
\begin{equation}\label{e:pole-disk}
 \begin{gathered}
       s(x,\beta)\ge c r^{2m},\qquad
       |d(x,\beta)|\ge c r^{m(m+1)},\\
       v_{\rm actual}(x,\beta)=v(x,\beta)\asymp r .
 \end{gathered}
\end{equation}
The order of differentiability required of the
Cauchy data is finite and independent of $m$.
Constants may depend on the data and on $\delta$.
On this part of the disk a time $O(1+|\log r|)$
suffices for the velocity estimate of
Proposition~\ref{p:small-angle-time} with an
error smaller than any prescribed power of $r$,
allowing the constant in the time to depend on
the power.

These conclusions hold uniformly for all nearby
families after recentring on their simple pole.
Keep the same integer $m$ in the bounds, even if
the speed at the displaced pole has fallen.
\end{theorem}

One may use this statement at a simple minimum by
first making an Ernst transformation. The estimates
then refer to the transformed currents and optical
length. The rank of the exceptional central profile
enters both powers in \eqref{e:pole-disk}. We first
explain why a small finite matrix reads the singular
values of the jump near this profile.

\subsection{Reduction of the singular values to moments}

The assertion is immediate for $m=0$. For $m\ge1$
put the given solution at position $j=2m$ in
Section~\ref{s:gram-shear} by descending from
the central profile. In the resulting solution
zero the speed at the origin is zero. Thus its
jump has invertible Toeplitz operator throughout
a neighbourhood. The transfer steps and changes
of chart on a regular section require just integration
and smooth operations, with no loss at each step in
the order of the currents. In particular one may
allow a fixed number of derivatives in the parameter
throughout. Denote the moment matrix of that section
by $K_{\rm g}$ here, to distinguish it from the jump,
so
\[
      K_{\rm g}=(g_{i+l})_{0\le i,l<m},\qquad
        g_0(0,0)=\cdots=g_{2m-2}(0,0)=0 .
\]

\begin{proposition}\label{p:pole-moments}
In a neighbourhood of the centre the $m$ smallest
singular values of $T(K)$ are comparable individually
in increasing order with the singular values of
$K_{\rm g}$. All further singular values are bounded
below. In particular
\begin{equation}\label{e:pole-comparison}
                      |d|\asymp|\det K_{\rm g}|.
\end{equation}
\end{proposition}

\begin{proof}
Use the matrix $Z$ of the kernel calculation in
Section~\ref{s:widom}, now at the nearby points.
More explicitly, with $Y_i,L,\zeta$ as there,
\[
 Z(w)=Y_0(\infty,w)\zeta(0,w)^{-m}
                                  L(0,w) E_j(0)^{-1}.
\]
Here $Y_0(\infty)=E_0(0)^{-1}\Gamma_0 E_0(0)$ by
the normalized factorization in the proof of
Proposition~\ref{p:small-angle-time}. Indeed the disk
coordinate tends to zero at every fixed nonreal
$w$, and the factor normalized at infinity tends to
$\Gamma_0$. The convergence holds also on the open
banks away from zero. Consequently $Z_+=Z_- K$
by the same product identity as at the pole.
The factors are bounded near zero by $C |w|^{-1/100}$
by \eqref{e:small-angle-power}, and have locally
$L^2$ continuous boundary values in the parameters.
The determinant is one.

At infinity
\begin{equation}\label{e:pole-columns}
 \begin{aligned}
    Z_{22}&=\lambda w^m+O(w^{m-1}),\qquad
       \lambda\ne0,\qquad Z_{21}=O(w^{m-1}),\\
    Z_{12}/Z_{22}&=\sum_{i=0}^{2m-2} g_i w^{-i-1}
                                              +O(w^{-2m}).
 \end{aligned}
\end{equation}
In fact the first column of $L$ has degree at most
$j-1$, and adding a multiple of it to the second
changes the quotient after transport only by
$O(w^{-j})$, by the determinant. The expansion of
the transported quotient is exactly the one used
to prove \eqref{e:gram-x}.

For a polynomial $p=\sum_{l<m}p_l w^l$, take
\[
       q=-[p Z_{12}/Z_{22}]_+,\qquad h=[(p,q)Z]_+ ,
\]
where the brackets denote polynomial part at
infinity. The vector $h$ is a linear image of
$K_{\rm g}(p_l)$ by an injection depending continuously
on the profile. Indeed $K_{\rm g}(p_l)$ consists of
the coefficients of $w^{-1},\ldots,w^{-m}$ in
$p Z_{12}/Z_{22}+q$. Multiply this last series by
$Z_{22}$ and take polynomial part for $h_2$. This
is an invertible triangular operation. For $h_1$
use $Z_{21}$ in place of $Z_{22}$, since the
additional $p/Z_{22}$ has zero polynomial part.
In particular if $h\ne0$ its leading coefficient
has first component zero.

Consider the map on pairs of Hardy rows
\[
             (f_+,f_-)\longmapsto f_+-f_- K
\]
with values in $L^2$ on the line. By splitting the
range into the two Hardy spaces and eliminating
the upper component it is equivalent by uniformly
bounded invertible changes to the direct sum of the
identity and right multiplication by $K$ projected
onto the lower space, up to sign. Conjugate
transposition identifies the latter with $T(K)^*$.
The rows
\[
               f_\pm=(p,q)Z_\pm-h
\]
belong to the respective Hardy spaces and their
image is $h(K-\id)$. At the centre these pairs span
the kernel by Section~\ref{s:widom}.

At the centre the injection just described followed
by $h\mapsto h(K-\id)$ maps onto a complement of
the range. Indeed if the latter expression is in
the range, add $h$ to the solving rows, obtaining
a pair $F_\pm$ with the homogeneous jump and
polynomial part $h$. The rows before adding $h$
are $O(1/w)$ at infinity by the compact support of
their difference. The determinant of $F$ with
the first row of $Z$ has no jump and vanishes at
infinity since the first row is $O(w^{-m})$ here.
It is entire by joining the products, hence zero.
But the first row has leading coefficient with
nonzero first entry at order $w^{-m}$ by determinant
one and \eqref{e:pole-columns}. This is incompatible
with the leading term of any nonzero $h$ in the
injection. The cokernel has dimension $m$ by
self-adjointness of $L_K$, proving the assertion.

Keep a fixed complement to the kernel in the
domain, adjoining the displayed $m$ pairs at each
nearby point. In the target take the image of this
fixed complement and the $m$ vectors given by the
injection. These splittings are uniformly invertible
by continuity. They put the map in block diagonal
form with blocks an isomorphism and $K_{\rm g}$.
This proves the singular value comparisons and
\eqref{e:pole-comparison}, the latter by
\eqref{e:small-angle-root} with a fixed spectral
gap about the kernel at the centre.
\end{proof}

\subsection{Spatial variation of a polynomial subspace}

Write the limiting matrix of solution zero as
\[
       A=A_{0,\infty}=\begin{pmatrix}a&b\\ c&-a\end{pmatrix}.
\]
It vanishes at the origin and its first variation
satisfies
\begin{equation}\label{e:pole-quad}
 A^{(1)}(X,B)=X A_x(0,0)+B A_\beta(0,0),\qquad
               -\det A^{(1)}(X,B)>0\quad((X,B)\ne0).
\end{equation}
Indeed $-\det A=v^2$ by \eqref{e:small-angle-time}
for solution zero and the invariance of $\mathcal J$
through the even number of steps. Now use the
Hessian hypothesis. The required fixed differentiability
of $A$ and of all the $g_i$ follows from the small
velocity estimates used for \eqref{e:gram-x}.

Take $x=rX$, $\beta=rB$. On the vector space
\[
    \mathcal V=\big(\RR[z]/z^{2m}\big)^2,\qquad
    \omega(f,g)=[z^{2m-1}]\det(f,g)
\]
the alternating form is nondegenerate. Denote by
$V$ the Lagrangian subspace of vector polynomials
of degree less than $m$. The second Lagrangian
subspace we need is
\begin{equation}\label{e:pole-module}
 \begin{aligned}
   \mathcal L_r(X,B)
        &=\{(G p,p)^t:\ p\in\RR[z]/z^{2m}\},\\
   G&=\sum_{i=0}^{2m-2}r^{-i-1}g_i(rX,rB)z^{i+1}.
 \end{aligned}
\end{equation}
It is closed under multiplication by $z$, a property
retained under limits of subspaces. Equip $\mathcal V$
with the Euclidean norm of the coefficients.
For subspaces of the indicated dimension put
\[
          \Delta(L,V)=\min_{f\in L,\,|f|=1}\dist(f,V).
\]
A lower bound on $\Delta(\mathcal L_r,V)$ is also
a lower bound on the smallest singular value of
\[
          \widetilde K=(r^{-i-l-1}g_{i+l}(rX,rB))_{i,l<m}.
\]
In fact choose $p$ of degree less than $m$. In
$G p$ the coefficients of degrees $m$ through
$2m-1$ are exactly the image by $\widetilde K$
of its reversed coefficient vector, and
$|(G p,p)^t|\ge|p|$.

The important simplification is that we can keep
$\mathcal L_r(0,B)$ fixed and vary the other
subspace by only $O(r)$. Use $w=1/z$ in
\eqref{e:pole-module}. Equation \eqref{e:gram-x}
reads, modulo $w^{-2m}$,
\[
     (\partial_X+2\partial_w)G
          =w^{-1}(b+2aG-cG^2).
\]
Along $w=w_0+2X$ this is the projective action of
\begin{equation}\label{e:pole-Y}
 \partial_X Y=\frac{z}{1+2Xz}A(rX,rB)Y,\qquad
                        Y(0)=\id,\qquad z=1/w_0 .
\end{equation}

Thus $\mathcal L_r(X,B)$ is obtained by applying
$Y(X)$ to $\mathcal L_r(0,B)$ and then translating
back. The translation in truncated polynomials can
be taken to be
\[
               f(z)\longmapsto
            (1-2Xz)^{m-1} f\left(\frac z{1-2Xz}\right).
\]
The multiplier is a unit, so it does not change the
subspace. This map preserves $V$ and has uniformly
bounded norm and inverse for $X$ in a bounded interval.
It even preserves $\omega$, by taking the coefficient
of $z^{2m-1}$ on each monomial in the determinant.
Hence the desired separation is comparable to that
between $\mathcal L_r(0,B)$ and $Y(X)^{-1}V$.
Both are Lagrangian since $\det Y=1$.

We claim the following uniform estimate. On any fixed
bounded interval in $X$, for $B$ in a compact subset
of $\RR\setminus\{0\}$ and for any $\epsilon>0$,
\begin{equation}\label{e:pole-separation}
               \Delta(\mathcal L_r(X,B),V)\ge c r
\end{equation}
apart from a set of $X$ of length at most $\epsilon$,
for all sufficiently small $r$. The initial
subspace in this calculation can be \emph{any}
Lagrangian subspace closed under multiplication
by $z$.

\subsection{The first variation on the intersection}

Take any sequence $r\to0$, passing to a subsequence
with $B\to B_*\ne0$ and $L_r=\mathcal L_r(0,B)\to L$.
Identify the two nearby subspaces as graphs of
symmetric matrices over $V$ using a Lagrangian
complement common to $L$ and $V$. For example,
a symplectic basis can be chosen with $V$ spanned
by the first half and $L$ spanned by the common
directions and the duals of the remaining ones.
Indeed the pairing on the two quotients by the
intersection is nondegenerate, so one can pair
their bases first and complete in the symplectic
orthogonal. The sums of the corresponding basis
vectors and duals give a common complement.
Use the pairing $\omega$ to identify it with
$V^*$.

The difference of graphs is of the form
\[
                  H_r+r R(X)+o(r)
\]
uniformly on the interval, where $H_r$ represents
$L_r$. Its smallest singular value is comparable to
the separation before translation by the uniform
bounds on the graphs. By \eqref{e:pole-Y},
\begin{equation}\label{e:pole-R}
 R'(X)(f,g)=\det\big(\widehat f(X),
                          A^{(1)}(X,B_*)\widehat g(X)\big),
 \qquad \widehat f(X)=(-2X)^{m-1}f(-1/(2X))
\end{equation}
for $f,g\in V$, with polynomial evaluation at zero.
In fact this is the coefficient of $z^{2m-1}$ in
$z\det(f,A^{(1)}g)/(1+2Xz)$.

Pass to a further subsequence with orthonormal
eigenbases of $H_r$ converging and with every
eigenvalue divided by $r$ having a finite or infinite
limit. The limiting eigenvectors of finite rescaled
eigenvalue span a space $S\subset L\cap V$.
After division by $r$ the block on the remaining
directions has uniformly vanishing inverse, since
$R$ is bounded. Eliminating this block leaves on
$S$ a matrix converging uniformly to
\[
                     H_*+R(X)|_S
\]
with $H_*$ constant and symmetric. If $S=0$
there is nothing more to prove.

For $f,g\in S$ we have $\det(f(z),g(z))=0$
identically. Indeed all its coefficients through
degree $2m-1$ vanish by pairing $z^i f$ with $g$
in $L$. Thus all the $\widehat f$ for $f\in S$
are scalar polynomial multiples of one nonzero
polynomial vector $p(X)$. Take any nonzero such
vector in the image and remove the common factor
of its entries. The assignment of the multiplying
polynomial to $f$ is linear and injective.
The polynomial
\[
                    \det(p(X),A^{(1)}(X,B_*)p(X))
\]
is not identically zero. Otherwise the matrix
would have a rational eigenvalue. Its square would
be the strictly positive quadratic
$-\det A^{(1)}(X,B_*)$ with two distinct complex
roots, impossible.

On each interval between roots the change in
$R|_S$ over every nontrivial subinterval is
strictly definite by \eqref{e:pole-R}. Indeed each
quadratic form integrates the displayed polynomial
times a polynomial square. All the ordered eigenvalues
are therefore strictly monotone there. The limiting
matrix is singular at only finitely many points on
the bounded interval. Away from arbitrarily small
neighbourhoods of these points the rescaled difference
of graphs has uniformly bounded inverse, by the block
elimination above. This proves \eqref{e:pole-separation},
since on a failing sequence we could have required
$c$ to tend to zero.

Apply the estimate on $[-1,1]$ with $\eta\le |B|\le1$.
Since
\[
         K_{\rm g}= r\,\diag(r^i)\,\widetilde K\,\diag(r^i)
\]
we obtain the two lower bounds in \eqref{e:pole-disk}
by Proposition~\ref{p:pole-moments}. In the determinant
the two diagonal matrices contribute $r^{m(m-1)}$,
the scalar multiplier $r^m$ and the remaining
determinant at least $(cr)^m$. Taking $\eta$ and
then $\epsilon$ sufficiently small proves the area
claim by integration. Equation \eqref{e:pole-quad}
gives the comparison with $r$ and
Theorem~\ref{t:small-angle} and
Proposition~\ref{p:small-angle-time} complete the
pointwise conclusions. For uniformity, the pole
continues by the implicit function theorem for
the two components of $P$ in
\eqref{e:small-angle-data}. Make the same changes
of chart and descending transformations on the
initial sections as for the original family. The
transformed velocity is still small and vanishes
at the new pole by preservation of $\mathcal J$.
All the splittings in Proposition~\ref{p:pole-moments}
persist by the same open conditions. The scaled
initial moments in \eqref{e:pole-module} were
unrestricted in \eqref{e:pole-separation}. It
suffices that the first variation matrices in
\eqref{e:pole-quad} stay in a compact set satisfying
the strict condition and that the first order
expansions have uniform remainder, which follows
by retaining two derivatives of $A$. This proves
the uniform assertion and finishes the proof of
Theorem~\ref{t:pole-disk}.

\subsection{The powers on the central line}

Suppose $\partial_x b(0,0)=b_1\ne0$ in the descended
chart. On $\beta=0$ the powers are attained. In
fact \eqref{e:gram-x} gives
\[
              g_i(x,0)=
        \frac{2^i b_1}{(i+1)(i+2)}\,x^{i+2}
                                          +o(|x|^{i+2}).
\]
This follows by integration in increasing order
starting with $\partial_x g_0=b$. After removing
$x^2$ and the diagonal factors $x^i$ the limiting
matrix is definite, since the coefficients are
the moments of $b_1(1-y)\,\dd y$ in powers of
$2y$ on $[0,1]$. Thus by comparison of quadratic
forms and Proposition~\ref{p:pole-moments} the
small singular values in decreasing order within
this group are comparable to
$|x|^2,|x|^4,\ldots,|x|^{2m}$. No Taylor expansion
to order $2m$ was needed.
\section{Passage through a pole of speed three}
\label{s:horizontal-reading}

There is a way to insert a high velocity spike into
the change of axes of Section~\ref{s:second-shear}.
The new segment can pass close to the spike. Its
transport sees the same two phases as in the regular
change of axes. The reason is an exact invariance
of both segment readings under the hyperbolic plane
action for a spacelike Killing field.

\subsection{Horizontal segments}

Use the reduction \eqref{e:twist-invert} with Killing
coordinate $A$, $\lambda=e^{-P}$, $\omega=-Q$. On
a time section take an oriented orthonormal frame
for the base spatial metric, with optical vectors
$Y_0,X$, and lift horizontally. Use as first axis
in the full metric the unit vector along the Killing
field and as second and third the corresponding unit
horizontal vectors. Thus $X$ also denotes the third
optical vector on the lift. On invariant functions
it acts by the original base vector. We take it
as distinguished in Section~\ref{s:segment}.

\begin{proposition}\label{p:horizontal-reading}
For this choice the centred observations
$(\mathcal C,\mathcal J)$ are invariant under every
orientation preserving isometry of the target
$Q+i e^{-P}$ for which the transformed lift is
defined. The projected segment and its centring
angle are unchanged. This holds with arbitrary
dependence on both base coordinates.
\end{proposition}

\begin{proof}
Use the two component vectors
\[
        U=(V,W)=(P_\tau,e^P Q_\tau),\qquad
        R=(L,Y)=(X P,e^P X Q).
\]
Here $\tau$ denotes harmonic time with zero shift.
If $k^h$ is the scaled second form on the base,
then $c=-k^h_{11}$ in order $Y_0,X$. Indeed the
vertical velocity is $-V/2$ and the horizontal block
is $k^h+V I/2$. The harmonic density is the base
harmonic density times $\dd A$, so $d$ is the
corresponding divergence of $X$ on the base. This
proves the statements about the segment and
$\mathcal C$.

With the orientation of \eqref{e:twist-invert} in
order $A,Y_0,X$, the mixed velocity in positions
$12$ is $-Y/2$. The physical bracket coefficients
in positions $131,231,132$ are $-L/2,-W,0$.
In fact these entries follow by differentiating
the vertical length and using the time and spatial
components of the twist equation. In a base unit
frame at a point, with lapse $N_h$, the spatial
curvature of the connection has entry
$Q_\tau/(\lambda^2 N_h)$ in order $Y_0,X$,
and its time derivative in the first base direction
is $-X Q/\lambda^2$. Consequently
\[
    2\mathsf P=S(V-c+iY),\qquad
    2\mathsf R=S(L+d+iW),\qquad
    2\mathsf Q_x=-WJ .
\]
Write $T$ for the transport of \eqref{e:segment-ode}
and apply the same change as in \eqref{e:odd-zero}.
Direct multiplication gives
\begin{equation}\label{e:horizontal-generator}
  \widehat T=e^{i s S(1)/2}JTJ^{-1},\qquad
  2\Delta\,\widehat T_s=
      \big(\sin s\,YJ+i S(U+zR)\big)\widehat T .
\end{equation}
An isometry of the target rotates $U,R$ through
an angle $\theta$ and sends $Y$ to $Y-X\theta$,
since $Y$ is the connection coefficient on $X$
in the target frame. Thus the transport changes by
the rotation $e^{\theta J/2}$ at the two ends,
with its inverse at the starting end. This preserves
the reading. The sign reversal of $\mathcal J$
in passing from $T$ to $\widehat T$ occurs on
both sides of the comparison.
\end{proof}

\subsection{The circles around a spike}

Use the data of Proposition~\ref{p:tilt-reversal} and
suppose in addition $g_1=0$ at the selected label.
Invert the target of solution two by negative
reciprocal and lift, keeping the base metric. We
use the periodic construction with the reflections
of Section~\ref{s:second-shear}. Target inversion
commutes with the target reflection there, so the
transformed spatial connection again has a periodic
primitive in the initial prescription. The lifted
vacuum solution exists throughout the comparison
region, since the original fibre length is positive
on each finite regular interval and the twist
equation preserves the prescribed connection flux.
Use the same time and base labels on the two lifts.

\begin{theorem}\label{t:horizontal-spike}
For the transformed data the initial minimum comes
from a pole of speed three in the limiting Gowdy
family. About it one still has at least
$c_* \varepsilon^{-1/3}\log(1/\varepsilon)$ disjoint
circles of simple minima for the second observation
at time $T$, within $O(\varepsilon^{1/3})$ in labels.

One can arrange arbitrarily many such initial circles
and, on the time $T$ section, two points of each
transverse disk with passages in all causal directions
at distance comparable to $\varepsilon^{1/4}$ from
the original circle. The minima and passages persist
on open sets in the full vacuum constraints, and
the timelike geodesics from the initial surface have
finite future proper length.
\end{theorem}

\begin{proof}
At order zero the physical Gowdy map after the change
is solution three. The hypotheses $g_0=g_1=0$ and
\eqref{e:gram-speed} give speed three. Changing the
Killing coordinates or inserting an additive constant
of the target in this description does not change
the speed. At the initial section use the horizontal
$x$ direction. Proposition~\ref{p:horizontal-reading}
preserves the initial simple minimum.

To use the same invariance at time $T$ we need a
horizontal direction close to the new contracting
axis of the original solution. We do this before
inverting. Write $D_1,D_2,D_3$ for the optical rows
rotated as in \eqref{e:tilt-physical}, so $D_3=X_{\rm n}$.
On disks of radius $O(\varepsilon^{1/4})$ we have
$|D_3 x|\ge c\varepsilon$ by \eqref{e:tilt-physical}
and continuity of its leading term. The factor
$e^{u_0(T)}$ has a fixed positive lower bound here since
$u_{0,\tau}=-v_0^2/4+O(t^{2-\nu})$ and $v_0$ vanishes
to first order at the centre.

On these disks, with arbitrarily small $\nu>0$ as
in Section~\ref{s:second-shear}, we have
\begin{equation}\label{e:horizontal-small}
                  D_1,D_2=O(\varepsilon^{2-\nu})
\end{equation}
in the fixed labels through eight derivatives. Indeed
the optical equations in the rotating frame have
damping as close as desired to one on these two
rows. The coefficient of the third row in their
equations is
$O(e^{-(1-\sigma)\tau}+\varepsilon e^{2\delta\tau})$
by the limiting spin and \eqref{e:second-close}.
The third row costs $C\varepsilon e^{2\delta\tau}$
since its limit at fixed time is zero. Integration
from the fixed late section $\tau_0$ gives the bound
$C(e^{-(1-\eta)\tau}+\varepsilon^2 e^{\eta\tau})$
for arbitrarily small $\eta$ by the preceding choices.
For ordinary derivatives use the same integration
in increasing order. The differentiated damping
matrix costs at most $C e^{\eta'\tau}$ with $\eta'$
as small as desired, multiplying a lower derivative
of these same rows. This proves \eqref{e:horizontal-small}.

Now take as third direction the unit optical gradient
of $x$ up to sign. It is horizontal and differs from
the previous choice by $O(\varepsilon^{1-\nu})$
in frame components through the required derivatives,
by \eqref{e:horizontal-small} and \eqref{e:second-close}.
Rotate the first two rows by the same small rotation.
The change of third optical vector in label coordinates
is $O(\varepsilon^{3-\nu})$ since the coefficient of
the third row changes quadratically. The trace $c$
changes by $O(\varepsilon^{2-\nu})$ since the mixed
velocities with the third row are
$O(\varepsilon^{1-\nu})$. The divergence $d$ changes
by $O(\varepsilon^{3-\nu})$. In all these estimates
we first take smaller losses in the factors.
Thus the hypotheses for the flow coordinates and all
the estimates of \eqref{e:second-shear} still hold.
The new minima follow in this horizontal frame,
which we may rotate in its transverse plane to put
the Killing direction first. By
Proposition~\ref{p:horizontal-reading} the entire
count passes to the inverted solution.

\smallskip\noindent\emph{Passages.}
Use the examples at the end of
Proposition~\ref{p:tilt-reversal}. On $\beta=0$
choose the second integration constant so that
$Q_2=0$. Then $g_1=0$ there. Use the first derivatives
in $\beta$ of the two constants to make
$\partial_\beta g_0,\partial_\beta g_1$ both
nonzero at the centre. On the meridian
\[
                  r-i q=R e^{i\theta},\qquad
                          R=\varepsilon^{1/4},
\]
where $r,q$ are the components for the inversion
of solution zero as in Section~\ref{s:second-shear},
use small fixed arcs about $\theta=\pm\pi/2$.
On these arcs $|\beta|$ is comparable to $R$ since
$q$ vanishes for $\beta=0$ and the velocity has
invertible differential. Thus $|g_0|,|g_1|$ are
comparable to $R$ on both arcs.

We check the curvature there since target inversion
need not preserve the Weyl readings. In the original
lift let $a$ be the three coframe components of
$\partial_A$ in the rotated frame used for
\eqref{e:horizontal-small}. At time $T$ they satisfy
\begin{equation}\label{e:horizontal-fibre}
      a=\big(e^{-P/2}g_0,0,0\big)+O(\varepsilon^{1-\nu}),
                \qquad \omega=-Q_2+O(\varepsilon^{1-\nu}),
\end{equation}
where $P$ in the first entry belongs to the inversion
of solution zero. Indeed the comparison coframe
in the Killing plane has entries
$e^{-P/2}(-\dd B+Q_1\dd A)$ and $t e^{P/2}\dd A$.
The error for $a$ follows by integrating the coframe
equation with \eqref{e:second-close}. The largest
eigenvalue of its symmetric coefficient is arbitrarily
small on the late disks. For the twist, use
$\omega_\tau$ equal up to orientation to
\[
      \sum_{i,j,k}\epsilon_{ijk}a_i
                         (D_j a_k-c_{jkl}a_l/2).
\]
This is the spatial curl of the Killing one-form
paired with the Killing vector and multiplied by
the lapse, as also follows by evaluation in a frame
with vertical first vector. It has no inverse powers
of $|a|$. Integrate the difference from the limiting
equation using the estimate just proved for $a$.
Both estimates apply through fixed low ordinary
derivatives by the same integrations, decreasing
the initial growth exponents.

On the arcs $P$ and the second coordinate of its
target stay bounded. Indeed the speed there in this
low solution is $O(R+e^{-\tau/4})$ through time $T$
by \eqref{e:odd-zero}. Also $Q_2=g_1-\Lambda_0 Q_1^2+
O(t^{2-\nu})$ by \eqref{e:gram-moments}.
Thus $\lambda=|a|^2$ is comparable to $R^2$ and
$|\omega|$ to $R$. The angle $\varphi$ of the
rotation of target components under inversion
satisfies
\begin{equation}\label{e:horizontal-angle}
      |\varphi|+|\partial_\theta\varphi|\le C R,\qquad
      |\partial_\tau\varphi|\le C R^2 .
\end{equation}
For the first estimate use $\varphi=\pm2\arctan
(\lambda/\omega)$ and \eqref{e:horizontal-fibre}.
The derivatives of the low coordinates in $\theta$
are bounded since ordinary derivatives cost at most
$C e^{\sigma T}$ and the meridian has speed $O(R)$
in the labels. For the second estimate
$|\lambda_\tau|+|\omega_\tau|\le C R^3$. This follows
from the vertical velocity and the bracket formula
below.

In fact, taking the horizontal third direction as
above, the unit Killing vector makes angle
$O(\varepsilon^{1-\nu}/R)$ with the first line of
the original frame by \eqref{e:horizontal-fibre}.
It suffices to use the appropriate constant signs
on each arc. The resulting rotation in the first
plane changes the diagonal model for $k$ and the
bracket with entry $c_{231}=q$ by
$O(\varepsilon^{1-\nu})$, since it multiplies entries
of size $O(R)$. The initial tilt to the horizontal
third direction costs the same error. For the
brackets one also differentiates the rotation. Its
ordinary derivatives of order $1\le i\le3$ cost at most
$C_i\varepsilon^{1-\nu}/R^{i+1}$ from normalizing
$a$, and each optical derivative carries the factor
$O(\varepsilon)$ up to small losses.

Thus in the vertical frame $V=r$ and $W=q$ up to
signs and errors $O(\varepsilon^{1-\nu})$, and both
spatial target currents are of the error size.
Here use the vertical velocity and $231$ bracket
of Proposition~\ref{p:horizontal-reading}. The two
spatial derivatives of $P$ in optical units are
read from the brackets with two vertical indices,
and the two derivatives of $Q$ in the target frame
from the mixed velocities. This also proves the
time bound used in \eqref{e:horizontal-angle}.

Invert the target. In the same horizontal directions
all changes in the fields are now given by the
rotation of the time and spatial target currents.
Indeed the horizontal velocity has the added scalar
$V/2$, the horizontal brackets differ from the base
brackets by derivatives of $P/2$, and the lapse
gradient has the same addition. The remaining
entries are just the vertical formulas above.
Consequently the transformed fields again have the
diagonal model and the single bracket, with $r,q$
rotated through $\pm\varphi$ and errors
$O(\varepsilon^{1-\nu})$. The quadratic term $d_0$
is unchanged. Their first two optical derivatives
cost $O(\varepsilon^{1-\nu})$. For these estimates
all coefficients are invariant along the fibre,
the projected optical vectors are unchanged, and
the first two ordinary derivatives of $\varphi$
cost at most $C_i\varepsilon^{-\nu}R^{1-i}$ by
\eqref{e:horizontal-fibre}.

Apply the Weyl calculation of \eqref{e:second-weyl}.
In taking a time derivative one may use the evolution
equations at this section in the frame continued by
Fermi transport. The algebraic model has exactly
the Bianchi II rates $r'=q^2,\ q'=-rq$, with the
rotated values used here, and the optical derivative
errors give matrix errors $O(\varepsilon^{1-\nu})$
also after one time derivative. Hence on each arc
the sign change of $\Im\SI$ across the negative
axis persists by \eqref{e:horizontal-angle}. At
any zero there its time derivative has magnitude
comparable to $R^3$, while $|D\SI|=o(R^3)$.
This gives the two passages for all causal directions.

The initial trace bound follows by the same formula
as in Section~\ref{s:second-shear} for the new
limiting Gowdy metric. The compact surface argument
there applies unchanged. Finally the simple minima
and the strict causal crossings persist under full
perturbations by continuing the specified frames
and using the finite time comparison. This proves
the theorem.
\end{proof}
\section{A passage from the new circles}\label{s:flat-passage}

The count after the change of axes used only the spatial
transport on one section. We now follow the observers
starting on those circles. The time needed for a
curvature transition there tends to infinity as the
transverse speed tends to zero.

\begin{theorem}\label{t:flat-passage}
In the examples of Theorems~\ref{t:second-shear}
and~\ref{t:horizontal-spike}, about each of the first
circles one can select at least
$c_*\varepsilon^{-1/3}\log(1/\varepsilon)$ of the new
circles so that every future inextendible causal
geodesic from every point of each selected circle
sees a passage. At this crossing
\[
                     -\SI\asymp\varepsilon^{2/3}.
\]
The displacement in the two base labels by then is
$O(\varepsilon^{2/3}\log(1/\varepsilon))$, using the
normal transport below from the observation section.
The assertions hold on open sets of vacuum data at a
fixed high finite Sobolev order.
\end{theorem}

We will allow either component of the initial shear
to be small compared with its length. When the bracket
is the small component the approach to the passage
takes an extra logarithmic factor. This case occurs
in the examples with a spike.

\subsection{An energy at the flat velocity}

Starting on the observation section with its lapse,
use a time $s$ with normal transport of labels and Fermi
transport of the frame. Put
\begin{equation}\label{e:flat-clock}
       \rho=1+\tr k,\qquad \ell'=2\tr k+1,\qquad
       D'=(\rho I-\cG(k))D,\qquad
       A'=(\rho I-\cG(k))A+2D\tr k .
\end{equation}
Here $\ell=\log N$ as before. For local existence
one can first solve the scalar equation for $s$ on
the vacuum spacetime. Its Hessian on $(n,n)$ minus
twice its spatial trace equals $-N^{-2}$, with
$N=(-\g^{-1}(\dd s,\dd s))^{-1/2}$ and $n=-N\nabla s$.
This equation is strictly hyperbolic while $\dd s$
is timelike. The two Hessian terms are $-\ell'/N^2$
and $-2\tr k/N^2$ before subtraction.

Write $U=(k,B,A)$ and $U_T=(\diag(0,0,-1),0,0)$.
For $k,B$ use \eqref{e:R}, \eqref{e:bracket} with
the respective additions $\rho k,\rho B$ to the
right hand sides.

\begin{proposition}\label{p:flat-dissipation}
By adding constraints the equations for $U$ take the form
\[
      U'=\mathcal A(D)U+\mathcal L(U-U_T)
                   +\mathcal Q(U-U_T,U-U_T),
\]
with constant coefficients and a positive inner product
in which all three principal matrices are symmetric
and $\langle Z,\mathcal L Z\rangle\le0$.
\end{proposition}

\begin{proof}
Use the constraints
\[
 \begin{aligned}
 H&=\tfrac12\big(|k|^2-(\tr k)^2-N^2\Scal_\gamma\big),
             \qquad P_j=D_i\cG(k)_{ij}-M_j,\\
 F_{ij}&=D_i A_j-D_j A_i-c_{ijm}A_m,\\
 J_l&=\sum_{\rm cyc(i,j,k)}
     \big((D_i-A_i)c_{jkl}+c_{jkm}c_{iml}\big).
 \end{aligned}
\]
Use \eqref{e:constraints} to express $H,P$ in the fields.
The last two constraints vanish by the scalar commutator
and Jacobi identities. Write $d_i=B_{ii}$,
$b_{ji}=c_{iji}$ without summation and
$v_j=(A_j,b_{ji},b_{jl})^t$ with $i<l$ the other two
indices. Take the squared norm
\[
 \begin{gathered}
 \begin{aligned}
  &3(k_{11}^2+k_{22}^2)+k_{33}^2+6k_{12}^2
           +4(k_{23}^2+k_{31}^2)\\
  &\qquad+2(|d|^2-d_1d_2)+\sum_j v_j^t M^{(j)}v_j,
 \end{aligned}\\
 M^{(1)}=M^{(2)}=
 \begin{pmatrix}3/2&-1&-1\\-1&2&1\\-1&1&4\end{pmatrix},
 \quad M^{(3)}=
 \begin{pmatrix}1/2&-1&-1\\-1&4&1\\-1&1&4\end{pmatrix}.
 \end{gathered}
\]
The three matrices are positive by their principal minors.
Set $M^{(j)}z_j=(2,2,4)^t$ for $j=1,2$ and
$M^{(3)}z_3=(0,4,4)^t$. Add $z_j P_j$ to the equation
for $v_j$. Symmetrize the two indices of the original
$k$ equation and make the additions
\[
 \begin{array}{c|c}
     k_{ii}&\lambda_i H,\quad
                    \lambda=(-5/3,-5/3,-3)\\
     k_{ij}\quad (i,j,l)\ {\rm cyclic}&
            w_i(F_{ij}+J_l),\quad w=(0,-1/4,1/4).
 \end{array}
\]
To check the transpose relation, the principal terms
going from $k$ to $d_i,v_j$ are respectively
\[
   -D_j k_{li}+D_l k_{ji},\qquad
   \begin{pmatrix}
            2D_j\tr k\\ D_j k_{ii}-D_i k_{ij}\\
                           D_j k_{ll}-D_l k_{lj}
   \end{pmatrix}+z_j D_m\cG(k)_{mj}
\]
using cyclic order in the first expression and $i<l$
in the second. Multiplying by the weights and transposing
the symbols gives for $k_{ii}$ and cyclic $k_{ij}$
\[
 \begin{aligned}
 &D_i(A_i+b_i)+\sum_{j\ne i} D_j b_{ji}
                                      +\lambda_i D_m b_m,\\
 &\tfrac12\big(D_i(A_j+b_{jl})+D_j(A_i+b_{il})
                  +D_l(d_i-d_j)\big)\\
 &\qquad+w_i\big(D_i(A_j-b_{jl})-D_j(A_i-b_{il})
                                                     +D_l d_l\big).
 \end{aligned}
\]
These are just the principal terms after the additions.

At $U_T$ the algebraic linear parts of $H,P_a,P_3$,
for $a=1,2$, are $u=k_{11}+k_{22},-A_a+b_{a3},-b_3$
in the variations, where $b_j=\sum_i b_{ji}$.
Inserting them gives, with $a'$ the other transverse index,
\begin{equation}\label{e:flat-dissipation}
 \begin{split}
   \langle Z,\mathcal L Z\rangle
        ={}&-u^2-(2u+k_{33})^2-4d_3^2-4b_3^2\\
            &-\sum_{a=1,2}\big(7 A_a^2/2+2 b_{aa'}^2\big).
 \end{split}
\end{equation}
\end{proof}

For this system we retreat boundaries faster than a
fixed multiple of the optical speed, including the
speed $\sqrt2$ of the clock. The restart argument of
Section~\ref{s:local} applies with this retreat.

\subsection{The approach with a small bracket}

Here is a local estimate in three spatial dimensions.
In a fixed ball in coordinates $z$ about zero let
$h\downarrow0$, $\delta=1/100$. Suppose the initial data
in the clock \eqref{e:flat-clock} obey
\begin{equation}\label{e:flat-start}
 \begin{aligned}
  k&=\diag(-r_0/2,r_0/2-a^2/4,r_0/2-1)
                                      +O(h^{5/2-\delta}),\\
  B&=\diag(q_0,0,0)+O(h^{5/2-\delta}),\qquad
                                A=O(h^{5/2-\delta}),\\
  D_3&=O(h^{3/2}),\qquad D_\perp=(D_1,D_2)=O(h^4),\\
  a&=(r_0^2+q_0^2)^{1/2}\asymp h,\qquad
              -r_0,\,|q_0|\ge c h^{3/2},\qquad
                \partial_z(r_0,q_0)=O(h^{3/2}).
 \end{aligned}
\end{equation}
Use large fixed finite orders in the ordinary derivatives
for all the bounds. The coefficient estimates on $D$
refer to the $z$ coordinates. Use the comparison
\begin{equation}\label{e:flat-rapidity}
 \begin{gathered}
   \alpha=\arsinh(-r_0/|q_0|),\qquad
      \theta=a s-\alpha,\qquad
      r=a\tanh\theta,\qquad
                q=(\sgn q_0)a\sech\theta,\\
      a_*=a(0),\qquad
          s_e=(1+\alpha(0))/a_*,\qquad R=e^{a_*s}.
 \end{gathered}
\end{equation}
We have $r'=q^2$, $q'=-r q$, $s_e=O(h^{-1}\log(1/h))$
and $e^{as}\asymp R\le C h^{-1/2}$ up to $s_e$.
Also $|\partial_z(r,q)|\le C h^{3/2}R$ by varying
these two equations, since the rate is at most
$a+C|q|$ and $\int |q|\,\dd s\le\pi$.
All positive derivatives of $\theta$ in $z$ up to
the given order are bounded by \eqref{e:flat-start}.

We claim existence up to $s_e$ on a smaller ball,
with the following bounds. Put
\[
 \begin{aligned}
  H_0&=\diag(-r,r)/2,\qquad Z_0=\diag(q,0),\\
  E&=(k_{\perp\perp}-H_0,B_{\perp\perp}-Z_0,A_3),\\
  V&=(k_{\perp3},B_{\perp3},B_{3\perp},A_\perp).
 \end{aligned}
\]
Then
\begin{equation}\label{e:flat-error}
 \begin{aligned}
   |E|&\le C h^2(1+s h)R,\qquad
                   \rho=\rho(0,z)e^{-s}+O(h^2),\\
   |V|&\le C h^{5/2-\delta},\qquad
         |B_{33}|\le C(h^{5/2-\delta}e^{-s}+h^{9/2}),\\
   D_3&=D_3(0,z)+o(h^{3/2}),\qquad |D_\perp|\le C h^{15/4}.
 \end{aligned}
\end{equation}

For the proof take the temporary bounds
\[
 \begin{gathered}
   |E|\le h^{2-2\delta}R,\qquad |V|\le h^{9/4},\qquad
   |D_\perp|\le h^{7/2},\\
   \mathcal U=\big((U-U_T)/h,D/h^{3/2}\big),\qquad
   |\mathcal U|\le C_0,\qquad |\partial_z\mathcal U|\le C_1
 \end{gathered}
\]
with large fixed constants. Shrink the ball at speed
$C h^{3/2}$, sufficient for the principal matrices.
Only $o(1)$ of the radius is lost.

First we justify differentiating the temporary smallness
bounds at a cost of $h^{-\delta}$. For the ordinary $H^m$
norm $F_m$ of $\mathcal U$, using the preceding energy
on the moving balls, we have
\[
          F_m'\le C h F_m+C_m h F_{m-1}
\]
with $C$ independent of $m$. Indeed the constant reactions
have nonpositive symmetric part, for $D$ by its diagonal
rate $(-1,-1,0)$. Divergence and commutator terms cost
$C_m h^{3/2}F_m$ by the first derivative bounds. In a
quadratic reaction the terms with all derivatives on
one factor cost $C h F_m$. Distributing at least one to
each costs $C_m h F_{m-1}$ by the product estimate on
the two first derivatives. Interpolating the last term
against $h F_m+C'_m h F_0$ gives
$F_m\le C_m h^{-C'}$ for $C'$ independent of $m$.
Consequently any of the pointwise bounds by a power
of $h$ used below, including a factor $R$, holds through
two derivatives with the indicated loss if $m$ is large
enough. This follows by interpolation on balls of radii
bounded above and below. For differences from the model
use also \eqref{e:flat-rapidity} at order $m$.

We next use the equations before the constraint additions.
The trace satisfies $\rho'=-\rho+O(h^2)$, since
$D U=O(h^{5/2})$. The first two rows of $D$ have
damping at least $1/2$ with input $O(h^{9/4}h^{3/2})$.
For $D_3$ the diagonal rate is
$\rho+\tr k_{\perp\perp}$ with absolute integral
$O(h^{1/2-2\delta}\log(1/h))$. These facts give the
trace and optical estimates, including a power gain
in the difference for $D_3$.

Under simultaneous reversal of the first two axes the
odd components of $U$ are precisely $V$. Write
$V=(v,Y)$ with $v=k_{\perp3}$. The algebraic terms
in their equations are
\[
    \rho v+O(h)|Y|,\qquad
                  (-I+O(h))Y+O(h)|v|,
\]
respectively, by \eqref{e:R}, \eqref{e:bracket}
and \eqref{e:flat-clock}. Spatial terms cost
$C(h^{3/2}|\partial_z V|+h^{9/2})$ by parity.
Using $|\partial_z V|\le C h^{9/4-\delta}$ gives
$|Y|\le C(h^{5/2-\delta}e^{-s/2}+h^{13/4})$.
Integration for $v$ gives the claimed bound on $V$.
The equation for $B_{33}$ has rate $-2+O(h)$ with
input $O(|V|^2+|D_\perp|h)$, proving its estimate.

It remains to improve $E$. The temporary bound on
$E$, the trace estimate and the preceding estimates
give $|\partial_z U|\le C h^{3/2}R$. Here one
differentiates the model directly and uses interpolation
only on the smaller terms. Thus all spatial terms cost
$C h^3 R$. For the algebraic ones we obtain
\[
  |E|'\le \big(a+C|q|+C|\rho|+C|E|\big)|E|
                                +C h|\rho|+C h^3 R .
\]
Indeed the spatially constant bracket $Z_0$ gives
$H_0'$ in the transverse Ricci equation. Its variation
costs $C(|q|+|E|)|E|$ apart from the errors from
$V,B_{33}$. The term
$H_0(B_{\perp\perp}-Z_0)+(B_{\perp\perp}-Z_0)H_0$
has rate at most $|r|$, and the diagonal rate on $A_3$
is the one for $D_3$. The other bracket and odd
component errors are bounded by $C h^3 R$.
Integrating with the factor $R^{-1}$ proves
\eqref{e:flat-error}. This improves all the temporary
bounds. In particular the first derivative bound follows
from the direct model estimates and the gains just proved
on the remainders, choosing $C_0,C_1$ large before
taking $h$ small.

\subsection{The small longitudinal eigenvalue}

For $c h^{-1/2}\le s\le s_e$ put $w=r-i q$ and
$M=N^2\cW$. Up to conjugation we have
\begin{equation}\label{e:flat-weyl}
 \begin{aligned}
     M_{\perp\perp}&=\tfrac w2\diag(1,-1)
                                     +O(h^{2-2\delta}R),\\
     M_{33}&=w^2/4+O(h^{3-2\delta}R),\qquad
                      M_{\perp3}=O(h^{9/4}).
 \end{aligned}
\end{equation}
These estimates hold through one $z$ derivative. On
taking an $s$ derivative the two diagonal block errors
gain a factor $h$, and the mixed bound still holds.

For detail, $|E'|\le C h^{3-2\delta}R$ by the same
component equations, and $|\rho'|\le C h^2$ here.
The derivatives of $V,B_{33}$ are bounded by
$C h^{9/4},C h^{9/2}$ respectively. Optical derivatives
of $U$ cost $O(h^3 R)$, with $O(h^{9/2})$ for a
transverse derivative. After a time derivative these
last two bounds still hold by \eqref{e:flat-clock}
and the equations for $U$, using interpolation on
the remainders. This gives the first and mixed
estimates by Gauss and Codazzi.

For the longitudinal entry use the vacuum identity
\[
          \Re M_{33}=-\cR_{1221}-k_{11}k_{22}+k_{12}^2 .
\]
Only transverse derivatives occur here and in the
$33$ component of the curl of $k/N$. In the latter
the only bracket multiplying $k_{33}$ is $B_{33}$.
The other odd terms in both expressions occur in
pairs. The model therefore gives the leading terms
$(r^2-q^2)/4$ and $-rq/2$ by Lemma~\ref{l:read},
with errors and derivatives as claimed.

Using $\tr M^3=3\det M$ now gives
\[
     \SI=27 w^2/16+O(h^{3-2\delta}R),\qquad
     \partial_s\SI=\tfrac{27}8 i q w^2+o(h^3),
                    \qquad |D\SI|=o(h^3).
\]
Indeed the mixed entries contribute $O(h^{11/2})$
to the determinant even after time differentiation,
and $|\tr M^2|\asymp h^2$.

Every causal geodesic from $z=0$ stays within
$C h^{3/2}s$ of the origin up to $s_e$. Take a
small fixed $\eta>0$ and times
\[
     a_*s_-=\alpha(0)-\min(\eta,\alpha(0)/2),\qquad
     a_*s_+=\alpha(0)+\eta .
\]
We have $\alpha(0)\ge c h^{1/2}$ and the change in
$\theta$ from the motion in $z$ is bounded by
$C h^{3/2}s$. Thus on this interval $\Re\SI<0$
and the derivative of $\Im\SI$ along the geodesic
has constant sign and magnitude comparable to $h^3$.
At the two ends $\Im\SI$ has opposite signs. In
checking the earlier sign when $\alpha(0)<2\eta$,
use $R=O(1)$ there, so the error is $o(h^{5/2})$.
This proves a passage with $-\SI\asymp h^2$.

\subsection{Selecting the circles}

In Theorem~\ref{t:second-shear} take the two signs
of $\lambda$ away from zero in
Proposition~\ref{p:shear-count}, for example
$\lambda_0/2\le|\lambda|\le\lambda_0$. The centred
$x_*$ then has size comparable to one and sign
opposite to $\lambda$, by \eqref{e:shear-centre}
and the odd limiting centring at zero. We can also
use either sign of $\eta$, by reflection of the
imaginary component in the transport. Each of the
four rectangles contributes the stated order of
minima by the same phase count.

Before the constant rotation in \eqref{e:second-expansion}
the leading shear is a rotation of
$h x_*+i h^{3/2}\eta$. Choose the signs to have
$-r_0,|q_0|\ge c h^{3/2}$ with $r_0=r,q_0=q$
on the observation section. Indeed one of the two
projections of the first term has size comparable to
$h$. Choose the sign of the second term to reinforce
the smaller projection and if necessary reverse
both signs. This works on a whole rectangle since
the signs of the two contributions to that projection
depend only on the rotation and the two chosen signs.

Use balls of radius a small fixed multiple of $h^{3/2}$
in the original labels about the minima, scaling by
$h^{3/2}$ to obtain $z$. The estimates
\eqref{e:second-close}, \eqref{e:second-shear} and
\eqref{e:horizontal-small} give \eqref{e:flat-start}
on these balls. Indeed the last estimate uses only
the decays in the changing frame, which hold also
for the original family. The unscaled first derivative
of $(r,q)$ is bounded on the balls by its bound at
the original zero and the second derivative estimate.
Higher derivatives incur arbitrarily small power
losses before scaling. One can use any required fixed
number of derivatives in those estimates by increasing
the initial order and decreasing the growth exponents
in \eqref{e:second-energy}.

For Theorem~\ref{t:horizontal-spike} use the examples
with $\partial_\beta g_0,\partial_\beta g_1\ne0$.
In these examples $q=Q_1=0$ on $\beta=0$ in the
low description of the shear, and both $g_0,g_1$
vanish there. The column estimate used in
\eqref{e:second-direction}, now in the Killing chart
$-B,A$, gives
\[
     \varepsilon^{-1}X_{\rm n}\beta
                =e^{u_0}Q_1+O(\varepsilon^{1-\nu}).
\]
Indeed the column in the limiting metric has this
third entry, and integration of \eqref{e:second-close}
for the column costs $O(\varepsilon^{1-\nu})$.
The small rotation to the horizontal third direction
preserves the estimate. Hence the flow from the
base curve in \eqref{e:second-expansion} changes
$\beta$ by $O(h|\beta|+h\varepsilon^{1-\nu})$
over length $O(h)$. The base curve is transverse
to $\beta=0$ by \eqref{e:tilt-physical}. It follows
that $|\beta|\asymp h^{3/2}$ at the selected minima
and on sufficiently small scaled balls there.
Consequently $|q|\asymp h^{3/2}$ and one sign of
$\lambda$ gives $-r\asymp h$.

On these balls $|g_0|,|g_1|\asymp h^{3/2}$.
In \eqref{e:horizontal-fibre} the leading length
and the twist are therefore both of order $h^{3/2}$.
The rotation to the vertical direction in the first
plane costs $O(h^{3/2-\nu})$, and the target inversion
rotates the currents through $O(h^{3/2})$. These
estimates include the scaled derivatives, since
division by $g_0$ or $g_1$ costs $O(h^{-3/2})$
also in these norms. As in \eqref{e:horizontal-angle},
the first rotation multiplies entries of size $O(h)$
in the plane, while its optical derivatives cost
$O(h^{3-\nu})$. The tilt of the third axis costs
$O(\varepsilon^{1-\nu})$. Thus the transformed
$k,B,A$ satisfy \eqref{e:flat-start}, taking the
losses small first. The projected optical rows
are unchanged by inversion in horizontal axes.
For the remaining coordinate one may work on the
cover of the Killing circle and rescale this coordinate
by a constant to make its coefficients arbitrarily
small. All fields are independent of it.

In both constructions the displacement estimate
follows by restoring the factor $h^{3/2}$ to the
bound $C h^{3/2}s_e$. Finally for each fixed
$\varepsilon$ the simple minima and the crossings
with the strict causal bounds persist by finite
time continuity on compact sets. This proves
Theorem~\ref{t:flat-passage}.
\contentspart{Propagation of a reversal in three spatial dimensions}
\section{Following the new direction over an area time}
\label{s:harmonic-slab}

At a shear reversal the two principal time scales are
different. The bracket changes by a fixed fraction in
time of order $h^{-1}$. A null ray takes time of order
$h^{-2}$ to traverse a fixed fraction of the segment.
We now follow the full vacuum solution on this longer
scale. At the far section the six quantities entering
the segment can all be matched exactly by solutions
in one space dimension. Their initial profiles differ
from the measured ones by less than the accuracy
needed for the count.

Use harmonic time $t$ starting on the observation
section and the rotation of \eqref{e:common-rotation}
with $\iota=3$ throughout. Thus $X=X_3$ and
$X_\perp=(X_1,X_2)$ satisfy
\[
       X'=-cX-2v_a X_a,\qquad
       X_\perp'=-P X_\perp,\qquad
       P=H+\kappa I,\qquad \kappa=-\tr k ,
\]
in the notation of \eqref{e:transverse}. We take
$O(0)=I$ in the chosen initial frame. Put
\[
      F=(c,d,\mathsf P,\mathsf R,\mathsf Q_x),\qquad
      V=(v,\alpha_\perp,r,\zeta,Z)
\]
as in \eqref{e:areas}, \eqref{e:layers}. The component
$r$ here is the bracket in \eqref{e:plane-eq}.
Let $U=(k,B,A)$ in the original Fermi frame, as in
Section~\ref{s:flat-passage}.

\begin{theorem}\label{t:harmonic-slab}
Take a fixed box of spatial labels $(x,\beta_1,\beta_2)$
with $0$ interior to the $x$ interval. Suppose for a
small $h>0$ the initial vacuum fields satisfy
\begin{equation}\label{e:slab-entry}
 \begin{gathered}
   X=h^2\partial_x,\qquad X_\perp=O(h^4),\qquad
              U-U_T=O(h),\\
   c,d=O(h^2),\qquad V=O(h^{5/2-1/100}).
 \end{gathered}
\end{equation}
Use sufficiently many fixed ordinary derivatives in
these bounds. Suppose the inverse frame and the
harmonic density and its reciprocal are bounded by
a fixed power of $h^{-1}$, allowing constant
normalization of the density.

On any strictly smaller box the solution exists to
$t_*=\theta h^{-2}$ for $\theta>0$ sufficiently small
independent of $h$. Throughout this interval
\begin{equation}\label{e:slab-long}
    |\mathsf P|+|\mathsf R|\le C h,\qquad
    |c|+|d|\le C h^2,\qquad
    |\kappa-1|+|\alpha_3|+|\mathsf Q_x|
                                      \le C(h+h^2t).
\end{equation}
There is a change of spatial labels preserving $x$,
of size $O(h^4)$ from the identity, in which a family
$(\widetilde F,\widetilde X=\widetilde\omega\partial_x)$
solves \eqref{e:area-wave} exactly with zero errors,
$\mathsf Q_t=0$ and
$\widetilde\omega'=-\widetilde c\,\widetilde\omega$.
It satisfies
\begin{equation}\label{e:slab-match}
 \begin{aligned}
    (F,X)&=(\widetilde F,\widetilde X) \quad(t=t_*),\\
    |F-\widetilde F|+h^{-2}|X-\widetilde X|
                        &\le C h^4 e^{-t/3}
                                     \quad(0\le t\le t_*).
 \end{aligned}
\end{equation}
Here one may prescribe any fixed finite order of
ordinary derivatives, including in the two parameters
$\beta_1,\beta_2$.

If initially $c-|d|\ge c_0 h^3$ for some $c_0>0$,
the family is realized by vacuum Gowdy metrics.
On the terminal section the full rotating fields
differ from theirs, with the two transverse optical
vectors set to zero, by $O(e^{-b/h^2})$ for some
$b>0$ through the prescribed derivatives.
\end{theorem}

The regularity used here does not depend on the
velocity in area units, which can exceed $1/h$.
The proof keeps a small part of the transverse
contraction in each differentiated equation. The
remaining loss of volume is paid for by this same
contraction when estimating the terms omitted from
the one dimensional equations.

\subsection{The harmonic energy}

We give a variant of Proposition~\ref{p:flat-dissipation}
for the original harmonic time. For any $L\ge3$ there
are constant symmetric principal matrices in an inner
product with
\begin{equation}\label{e:slab-harmonic}
        \langle Z_0,\mathcal L Z_0\rangle
                   \le (L+1)^{-1}|Z_0|^2
\end{equation}
at $U_T$. Use the same constraint additions as in
that proposition with
\[
 \begin{gathered}
   \lambda=(-1-1/L,-1-1/L,-2),\qquad
     w=\frac{L-1}{2(L+1)}(0,-1,1),\\
   M^{(a)}z_a=(L-1,2,L+1)^t\quad(a=1,2),\qquad
                   M^{(3)}z_3=(0,L+1,L+1)^t .
 \end{gathered}
\]
Use weights $(L,L,1,2L,L+1,L+1)$ on $k$ in the order
$11,22,33,12,23,31$. On the three diagonal brackets
use the matrix
\[
 \tfrac12\begin{pmatrix}
 L+1&1-L&0\\1-L&L+1&0\\0&0&L+1
 \end{pmatrix}.
\]
On $v_a,v_3$ of that proof use respectively
\[
 M^{(a)}=\begin{pmatrix}
 L&-1&-1\\-1&2&1\\-1&1&L+1
 \end{pmatrix},\qquad
 M^{(3)}=\begin{pmatrix}
 1&-1&-1\\-1&L+1&1\\-1&1&L+1
 \end{pmatrix}.
\]
These matrices are positive. The same transpose check
applies with $D_j\tr k$ in place of $2D_j\tr k$.
The reaction form in \eqref{e:flat-dissipation} becomes
\[
 -(L+1)u^2-2u k_{33}-(L+1)(d_3^2+b_3^2)
                 -\sum_{a=1,2}\big((2L-1)A_a^2+2b_{aa'}^2\big),
\]
giving \eqref{e:slab-harmonic}. We can thus make
the growth as small as required with one fixed
retreat factor for the whole interval.

\subsection{Equations on the two characteristics}

Write $\nabla_x=X+[\mathsf Q_x,\cdot]$ on matrices.
For $\sigma=\pm1$, \eqref{e:area-wave} and the
trace equation read
\begin{equation}\label{e:slab-null}
 \begin{aligned}
 (\partial_t+\sigma X)(c+\sigma d)
       &=-\sigma d(c+\sigma d)+E,\\
 (\partial_t-\sigma\nabla_x)(\mathsf P+\sigma\mathsf R)
       &=(d-\sigma c)\mathsf R+E,\\
 \mathsf Q_x'&=-c\mathsf Q_x-[\mathsf P,\mathsf R]+E,\\
 (\partial_t+\sigma X)(\kappa+\sigma\alpha_3)
       &=-2c\kappa+\tfrac32 c^2+|\mathsf P|^2
                               -(d+\sigma c)\alpha_3+E.
 \end{aligned}
\end{equation}
Here and below $E$ denotes possibly different errors.
In the last line use \eqref{e:Hwave} and the equation
for $X\log N$ in the moving frame. In all four equations
the errors are sums of terms of the forms
\begin{equation}\label{e:slab-errors}
       V V,\quad X_\perp V,\quad X Z,\quad
            Z \ \text{times a field}.
\end{equation}
Indeed the omitted terms of \eqref{e:Vprime} have
the first two forms. In the curvature calculation of
Lemma~\ref{l:currents} retain the $Z$ terms in the
connection. All other omitted connections have a
factor in $V$ and occur in pairs or under $X_\perp$.
The trace uses in addition the transverse part of
the divergence and $|v|^2$.

Two features of these equations will be useful.
For longitudinal derivatives of the shear use
\begin{equation}\label{e:slab-commute}
   [\partial_t,\nabla_x]=-c\nabla_x-2v_a X_a+
                      [-[\mathsf P,\mathsf R]+E,\cdot].
\end{equation}
In particular the coefficient from the connection is
quadratic in the two small shears. For transverse
derivatives we use the damping in \eqref{e:plane-eq}.
The algebraic rates at the constant point on $V$
are $-1$, with $-2$ on $Z$. In fact $Z'=2lZ$ exactly.
In moving components the only spatial inputs for $V$
are constant combinations of
\begin{equation}\label{e:slab-vinputs}
            X_\perp(F,\kappa,\alpha_3,Z).
\end{equation}
For $v$ the differentiated terms in
$\bar{\mathcal R}_{b a3 b}$ are
$X_b\bar\Gamma_{a3b}-X_a\bar\Gamma_{b3b}$
and the Hessian uses $X_a\alpha_3$. Use
$\bar\Gamma_{a3b}=\mathsf S_{ab}-Z_{ab}/2$.
The other rows follow from \eqref{e:plane-eq} with
$R_a=0$. The remaining algebraic terms contain
a component of $V$ times a deviation from the
constant point.

\subsection{The first logarithmic interval}

Let $t_0=A_0\log(1/h)$ for a large fixed $A_0$.
We work on boxes retreating on each side at speed
$C_* h^2$, with $C_*$ sufficiently large for the
principal matrices, under $|X|\le2h^2$ and
$|X_\perp|\le h^3$. We always use a fixed spatial
margin, taking $\theta$ small after the constants in
the estimates. All orders in this proof are fixed.
On $[0,t_0]$, in the ordinary label derivatives,
\begin{equation}\label{e:slab-first}
 \begin{aligned}
  U-U_T,\ O-I&=O(h),\qquad c,d=O(h^2),\qquad
                          X=h^2(\partial_x+o(1)),\\
  |V|&\le C h^{5/2-1/100}e^{-(1-\delta)t},\qquad
  |X_\perp|\le C h^4 e^{-(1-\delta)t},\\
  |Z|&\le C h^{9/2-1/100}e^{-(2-\delta)t}.
 \end{aligned}
\end{equation}
Here $\delta>0$ can be arbitrarily small. The improved
initial bound for $Z$ follows by applying
$[X_1,X_2]=r_b X_b+Z X$ to $x$.

For details take the ordinary symmetric energy of
$(U-U_T,D/h)$, first with these fields bounded in
$C^1$ by $h^{1/2}$. The coupling of their equations
is small since $D(0)=O(h^2)$. More explicitly, after
the constant reactions all products are quadratic,
and the commutators differentiate a coefficient $D$.
The first derivative product estimate and
\eqref{e:slab-harmonic} give rate at most
$(L+1)^{-1}+C_L h^{1/2}$ at any one chosen large
order. Taking $L$ sufficiently large depending on
$A_0$ gives $O(h^{9/10})$ through the required
orders by embedding. In the equations before the
constraint additions the constant reaction on $U$
is diagonal with nonpositive spectrum. Spatial terms
and quadratic errors are now $O(h^{9/5})$ through
one fewer derivatives. This gives $U-U_T=O(h)$ by
integration. In the rotation equation the linearization
on $O-I$ sends the $a3$ entry to its negative and
the $3a$ equation receives the $a3$ entry. The forcing
from $k$ enters this same damped pair with opposite
signs, giving $O-I=O(h)$ as well. Equivalently use
the $a3$ entry and the sum of the two entries as
coordinates.

Now integrate for $X_\perp$, then for $V$ with
\eqref{e:slab-vinputs} and the scalar equation for
$Z$. The damping rates are within $O(h)$ of the
stated constant rates. Finally the first equation
in \eqref{e:slab-null} and the equation for $X$ give
the first line of \eqref{e:slab-first}. For the
differentiated area equations on this interval even
the bound $X(c,d)=O(h^3)$ suffices. One may leave
additional fixed derivatives in the first energy for
these operations. This proves the estimates and the
retreat bounds by continuation.

\subsection{Differentiation with part of the contraction removed}

Fix an integer $k_0\ge12$, larger by eight than the
desired final order, increasing it if necessary.
Put $m=2k_0$. For a small fixed $\gamma>0$ use
\[
    \nu=1-\gamma,\qquad
    Y=(e^{\nu t}X_1,e^{\nu t}X_2,X),\qquad
                   V_\nu=e^{\nu t}V .
\]
Use $|\,\cdot\,|_{Y,j}$ for all ordered words of
length up to $j$ in these rows. On $[t_0,t_*]$
take the temporary pointwise bounds
\begin{equation}\label{e:slab-bootstrap}
 \begin{gathered}
  |F,\kappa-1,\alpha_3|_{Y,k_0+1}
   +|V_\nu|_{Y,k_0}+|O-I|_{Y,k_0+2}\le\epsilon,\qquad
                   |c|+|d|\le C_0 h^2 .
 \end{gathered}
\end{equation}
Take $\epsilon$ sufficiently small after $\gamma$
and $C_0$ large. In \eqref{e:slab-first} use
$\delta<\gamma/2$. The original Fermi fields
$U-U_T$ are then small through $k_0$ derivatives
under \eqref{e:slab-bootstrap}, since rotation of
the brackets uses one derivative of $O$. The
mixed fields in $V$ at order $k_0+1$ will be
estimated by the energy.

There is an energy $\mathcal E$ equivalent to the
sum of the $L^2$ norms in harmonic measure of
\[
        |U-U_T,O-I|_{Y,m},\qquad |V_\nu|_{Y,m-1},
\]
with $\mathcal E'\le\gamma\mathcal E$ on the moving
box. To see this, the slots of $Y$ evolve with rates
$-\gamma,-\gamma,0$ up to small coefficients. The
principal commutator on the Fermi equations uses
\[
 [Y_i,D_j]=(Y_i O_{lj})X_l+O_{lj}[Y_i,X_l].
\]
Expressed in $Y$, the bracket on the right has
coefficients among $M,r,\zeta,e^{\nu t}\zeta,e^{\nu t}Z$
up to signs and factors at most one. Thus all new
coefficients are small. When differentiated $m-1$
times they use at most $m$ derivatives of $U,O$
and $m-1$ of $V_\nu$. Here $M$ uses $U,O$ and one
derivative of $O$. Count a differentiated $V_\nu$
of order $l$ as degree $l+1$, and use the derivative
order itself for $U,O$. A principal commutator
replaces two letters by one letter and a coefficient
of degree at most one. Thus products have total
degree at most $m+1=2k_0+1$. At most one factor
has degree above $k_0$, and all the others are
controlled pointwise.

For $V_\nu$ at the top order use the Fermi expression
for $(Ok'O^t)_{\perp3}$ in \eqref{e:plane-eq}.
Freeze the rotation at the point in \eqref{e:R}.
In the Ricci term $\cR_{ia3i}$ only transverse
$i$ contribute, and the lapse Hessian uses $X_a$.
The differentiated terms therefore use only $X_\perp U$. Every all-transverse
connection and every bracket with both inputs transverse
is a combination of $V,X_\perp O$ with bounded
rotation coefficients. Thus after weighting, this
equation uses $V_\nu,Y_\perp(U,O)$, with coefficients
depending on $U,O$. The same is true of the other
transport equations. This choice avoids a second
derivative of the rotation. Their constant rates
are at most $-\gamma$.

Apply \eqref{e:slab-harmonic} with rate below
$\gamma/8$ and use the norm for the rotation described
after \eqref{e:slab-first}. Successively small fixed
weights on the rotation and $V_\nu$ absorb the
linear inputs from earlier rows. All other terms
cost $C\epsilon\mathcal E$, including the divergence
of the Fermi rows. The retreat covers the boundary
terms. This proves the energy inequality.

For $A_0$ large enough it follows that
\begin{equation}\label{e:slab-weak}
     |U-U_T,O-I|_{Y,m-2}+|V_\nu|_{Y,m-3}
                                               \le e^{6\gamma t}.
\end{equation}
Indeed the initial energy costs at most a fixed
power of $h^{-1}$ by \eqref{e:slab-first}. The
inverse of $Y$ costs $C h^{-C} e^{2\gamma t}$ by
its time equation and the initial inverse bound.
Apply $H^1\subset L^6$ and then $W^{1,6}\subset
L^\infty$, rescaled on ordinary balls of radius
$c h^C e^{-2\gamma t}$ with the interior cone at
the side. Only the algebraic inverse is needed to
bound the ordinary gradient of each differentiated
field. The cost is $C h^{-C'}e^{3\gamma t}$
including the density. The powers here can be fixed
before $A_0$. The large $L$ used during the first
logarithmic interval affects the constant and the
fixed retreat factor only.

\subsection{Closing the pointwise estimates}

The errors in \eqref{e:slab-null} through $k_0+1$
derivatives in $Y$ now cost at most $C e^{-t/2}$
by \eqref{e:slab-errors}, for $\gamma$ small.
In particular $|V|_{Y,k_0+2}\le e^{-(1-7\gamma)t}$.
We choose $A_0$ large enough that all the integrals
of these errors from $t_0$ are $O(h^{10})$.

First take pure $X$ derivatives, through order
$k_0+1$. For the area equations the maximum $B$ of
these norms, including order zero, satisfies
\[
       B(t)\le C h^2+C\int_{t_0}^t(B^2+e^{-s/2})\,\dd s .
\]
This follows along the two characteristics using
$[\partial_t,X]=-cX-2v_a X_a$. It gives $B\le C h^2$
for $\theta$ small. For the corresponding maximum $S$
of the shear norms use $\nabla_x$ in place of $X$.
By \eqref{e:slab-commute} the inequality becomes
\[
       S(t)\le C h+C\int_{t_0}^t
                           (B S+S^3+e^{-s/2})\,\dd s ,
\]
giving $S\le C h$. In both estimates the transverse
term in the commutator is covered by the error since
it has $v_a$ as a factor. The connection is skew
on the two characteristics. Since the bracket of the
two shears is skew and commutes with $\mathsf Q_x$,
its ordinary $X$ derivatives are bounded by $C S^2$.
Thus the last two equations of \eqref{e:slab-null}
give $C(h+h^2t)$ for $\mathsf Q_x,\kappa-1,\alpha_3$
through the same $X$ orders. This also converts the
shear bounds to ordinary $X$ derivatives.

For words with at least one transverse letter there
is damping of at least $\gamma$ from the slots, up
to small errors. Apply these words to
\eqref{e:slab-null}, now writing the shear equations
with $X$ and the skew connection separately. In
addition to the time commutators the spatial ones use
\[
             [Y_a,X]=M_{ab}Y_b+e^{\nu t}\zeta_a X .
\]
Consequently the commuted terms are bounded by
$C\epsilon$ times the sum of the mixed norms and
$|V_\nu|_{Y,k_0}$, apart from the constant input
$-2c$ in the trace equation and the exponentially
small errors. In fact retaining a transverse slot
preserves a mixed derivative, and removing one
introduces a component of $V_\nu$. Derivatives on
the other coefficients leave products with a mixed
factor or a component of $V_\nu$. At most $k_0$
derivatives fall on the latter.

Use also the transport equations for $V_\nu$ through
$k_0$ derivatives, this time in the moving expressions
\eqref{e:slab-vinputs}. They have damping at least
$\gamma$, with bounded linear input from the mixed
norms and an exponentially small term from $Y_\perp Z$.
Thus one can take the maximum of the characteristic
norms and transport norms with successively smaller
fixed weights on the trace pair and $V_\nu$. Its
upper rate is at most $-\gamma/2$ with additive error
$C e^{-t/2}$, taking $\epsilon$ small after these
weights. This follows also by integrating each row
with the damping and taking the weighted maximum.
All these norms are $o(1)$.

Finally differentiate $O'=\Omega O$ using
$|\Omega|_{Y,k_0+2}\le C e^{-(1-7\gamma)t}$.
In the slot terms only $k_0+1$ derivatives fall on
the field coefficients. Pure $X$ words have rate
bounded by $C h^2$ using the area estimates, with
the exponentially small transverse commutator.
Mixed words again have the slot damping, with
$C\epsilon$ errors multiplying mixed derivatives.
This gives $|O-I|_{Y,k_0+2}=o(1)$. These estimates
improve \eqref{e:slab-bootstrap} for small $\theta$
and then small $h$. The transverse vectors contract
at rate at least $1-C\epsilon$, and
$X^x/h^2$ remains within $C\theta+o(1)$ of one.
Thus the retreat and continuation hold up to $t_*$.

\subsection{Matching at the far section}

We record explicitly the cost of returning to
ordinary derivatives. Through a prescribed order
$j\le k_0-2$ each field and each coefficient of $Y$
costs at most $C h^{-C_j} e^{C_j\gamma t}$ on the
long interval. Indeed $Y'=A_*Y$ with
$|A_*|_{Y,k_0}\le C\gamma$. Commuting the $Y$ words
into this matrix equation gives the stated bound
first in $Y$ derivatives, by the slot equations.
Differentiate the matrix inverse and expand
$\partial=Y^{-1}Y$ to obtain the ordinary bound,
using \eqref{e:slab-bootstrap} for the fields.
The exponents $C_j$ can be fixed independently of
$\gamma,A_0$. Given any small $\eta>0$, take
$\gamma$ small and $A_0$ large so this bound is
at most $e^{\eta t}$, also for $X^x/h^2$ and
its reciprocal. In particular $X_\perp,V$ with
ordinary derivatives are bounded by $h^6 e^{-3t/4}$
for $t\ge t_0$.

Write $X=\omega(\partial_x+p^i\partial_{\beta_i})$.
Then
\[
     (p^i)'=-2\omega^{-1}v_a(X_a^{\beta_i}-p^i X_a^x).
\]
Using \eqref{e:slab-first} and the preceding estimates
gives $p(t_*)=O(h^4)$ and
$p(t)-p(t_*)=O(h^4 e^{-t})$ in the ordinary norms.
Use the flow of
$\partial_x+p^i(t_*)\partial_{\beta_i}$ from $x=0$
to change the two parameter labels. On the new box
\[
            X=\omega\partial_x+O(h^6 e^{-t}),
\]
with equality to the first term at $t_*$. Thus
$F,G=\omega/h^2$ satisfy, in the new labels,
\begin{equation}\label{e:slab-forced}
 \begin{aligned}
 F'&=h^2 G\,\mathcal B\partial_x F+\mathcal Q_0(F,F)+f,\\
 G'&=-cG+g,\qquad
               |f|+|g|\le C h^4 e^{-t/2}
 \end{aligned}
\end{equation}
through the desired order and one more. The constant
matrix $\mathcal B$ has characteristic speeds $0,\pm1$,
with the combinations in \eqref{e:slab-null}.
The error estimate follows from \eqref{e:slab-errors},
\eqref{e:slab-first} and
$\omega'=-c\omega-2v_a X_a^x$. We also have
\[
           h^2|\partial_x F|+h^2|\partial_x G|
                                             \le C(h+\theta).
\]
For $G$ differentiate $G'=-cG+g$ by $X$ and use
$|Xc|\le C h^2$ and the transverse decay.

Solve \eqref{e:slab-forced} without $f,g$ backwards
from the terminal values. Use a further margin of
order $\theta$ in $x$ for this solution. In the
difference equation use the new speed as principal
coefficient. The other terms on the $F$ row are
bounded by $C(h+\theta)$ times the differences, up
to their squares and the forcing. There is a bounded
input from this row into $G$. Weighting the latter
by a small fixed constant gives backward growth rate
less than $1/8$ for sufficiently small $\theta$.
Thus the difference is $O(h^4 e^{-t/2})$ by
integration from $t_*$.

The same argument applies in order of increasing
total number of derivatives and, within each order,
of increasing number of parameter derivatives. In
the speed commutator a single $x$ derivative of the
coefficient costs $C(h+\theta)$, while a parameter
derivative leaves fewer parameter derivatives on
the transported term. All terms involving earlier
norms cost at most $C e^{2\eta t}$ times those norms.
One may first assume the differences small in $C^1$
and bounded through the order used. At each induction
step the decay exponent in the source decreases by
at most $2\eta$. Choose $\eta$ so the final exponent
is still above $1/3$. Integration gives
\eqref{e:slab-match} and proves backward continuation.

\subsection{The corresponding Gowdy family}

Under the last hypothesis of the theorem
$c\pm d\ge c' h^3$ throughout, by the first equation
of \eqref{e:slab-null} and the integrated errors.
The same holds for the matched family. For clarity
drop tildes in this family and define $\kappa,\alpha_3$
by
\begin{equation}\label{e:slab-constraints}
   f_\sigma(\kappa+\sigma\alpha_3)
     =\sigma X f_\sigma+\tfrac34 f_\sigma^2+
              \tfrac12|\mathsf P-\sigma\mathsf R|^2,\qquad
              f_\sigma=c+\sigma d .
\end{equation}
These are the scalar and longitudinal momentum
constraints. Indeed in their sum the curvature term
uses $-2 Xd+2\alpha_3 d-d^2-|\mathsf S|^2$.
The momentum equation is
$X c=c\alpha_3+d\kappa-3cd/2+\langle\mathsf P,\mathsf R\rangle$,
using the Euclidean matrix inner product.
Differentiation by $\partial_t+\sigma X$ in
\eqref{e:slab-constraints} gives the last line of
\eqref{e:slab-null} with zero error. In particular
$(\log N)'=-\kappa,\ X\log N=\alpha_3$ are compatible.

Take a two dimensional coframe matrix $E_0$ solving
$E_0'=H E_0,\ X E_0=\mathsf V E_0$, compatible
by \eqref{e:Vprime}. Then for fibre coordinates $y$
the metric
\[
      N^2(-\dd t^2+\omega^{-2}\dd x^2)+|E_0\,\dd y|^2
\]
has the specified fields and $V=0$. In fact
$H=-\mathsf P-c I/2$, $l=c-\kappa$ and
$X$ differentiates the log area by $d$.
The transverse evolution and the trace equation
are exactly \eqref{e:slab-null}, while the mixed
equations vanish. This proves the vacuum assertion.
The area gradient is timelike by the strict inequality
on $c,d$.

On the terminal section the actual constraints have
only exponentially small additions to
\eqref{e:slab-constraints}, since $V,X_\perp$ and
their ordinary derivatives are exponentially small.
The fields in the right hand side agree exactly
with the matched family. Dividing by $f_\sigma$
and differentiating costs at most a fixed power
of $h^{-1}$ times $e^{C_j\eta t_*}$ by the ordinary
estimates, taking $\eta$ small first. This proves
the remaining comparison in Theorem~\ref{t:harmonic-slab}.

\subsection{Circles reached after a passage}

The scale $h$ below is that of
\eqref{e:second-expansion} at each of the original
circles. In particular $h\asymp\varepsilon^{1/3}$.

\begin{corollary}\label{c:slab-circles}
In both constructions of Theorem~\ref{t:flat-passage},
at harmonic time $T+\theta h^{-2}$ there are at least
$c_* h^{-1}\log(1/h)$ disjoint circles of simple
minima about each original circle. Use the third
direction transported as in Theorem~\ref{t:harmonic-slab}.
Every causal geodesic reaching one of these circles
from the initial surface has already seen a passage
since $T$, of size $-\SI\asymp h^2$. These conclusions
persist in open sets of vacuum data.
\end{corollary}

\begin{proof}
Use the rectangle in $x,\eta$ of
\eqref{e:second-expansion}, with fixed margins at
the sides and $|\eta|$ bounded away from zero.
Take the transverse frame of the observation at $T$.
For the untransformed family the assumptions
\eqref{e:slab-entry} follow from
\eqref{e:second-shear}, \eqref{e:horizontal-small}.
In particular scaling the two base labels costs at
most $h^{-3/2}$ times arbitrarily small power losses.
The initial $X$ on the base is $h^2\partial_x$.
For the family with a spike use the last calculation
of Theorem~\ref{t:flat-passage}. The estimate
$|\beta|\asymp h^{3/2}$ there holds on the whole
rectangle, since it used just the transverse base
curve and the flow over length $O(h)$. Thus the
velocity and bracket errors from the displayed
model in \eqref{e:flat-start} are $O(h^{5/2-1/100})$
also with ordinary derivatives in $x,\eta$.
In taking these derivatives the leading $g_0,g_1$
retain the factor $\beta$. The horizontal invariance
in Proposition~\ref{p:horizontal-reading} preserves
$c,d$. In particular $c-|d|\ge c_0 h^3$ in both
examples.

Here are details concerning the third label.
Work on the cover of the Killing circle. All frame
and inverse coefficients can be taken polynomially
bounded in $h^{-1}$ with the required derivatives.
Before the inversion this follows by integration
of the frame and inverse equations up to $T$ using
\eqref{e:second-close}. Differentiation adds only
fixed powers by induction. After inversion the
fibre length and its inverse have polynomial bounds
by \eqref{e:horizontal-fibre}. Choose a local spatial
connection by integrating its curvature in one
coordinate on the observation section. This curvature
has the same type of bound by \eqref{e:twist-invert},
using the base metric and the transformed currents.
The lapse and its inverse are likewise polynomially
bounded, so the density bound follows. Rescale the
fibre label by a power of $h$ to make its coefficients
$O(h^6)$ in all three optical vectors. Then subtract
the primitive in $x$ of its $X$ coefficient divided
by $h^2$. This gives $X=h^2\partial_x$ also on the
cover and preserves the other hypotheses. All
estimates descend since the fields are invariant
under fibre translations.

Apply Theorem~\ref{t:harmonic-slab}. On the first
section of the matched family restore the exact flow
speed $h^2$ by changing $x$ with derivative
$h^2/\widetilde\omega(0)$ and fixing zero.
The total changes in the initial profiles are
$O(h^4)$ through four derivatives. The phase count
of Theorem~\ref{t:second-shear} still applies.
Indeed the shear generator has the same leading
numerator with an error $O(h^{5/2-1/100})$ allowed
also in the spike example, and the area and
divergence retain their accuracy in
\eqref{e:second-shear}. The additional numerator
error costs $O(h^{1/2-1/100})$ on integration in
$x$ by \eqref{e:shear-generator}, also in the
phase derivatives. Use the signs selected in
Theorem~\ref{t:flat-passage}, with fixed small
interior margins in the intervals of $\lambda,\eta$.

By the conservation in Proposition~\ref{p:segment}
the centred readings in the matched family remain
unchanged at each of these labels throughout.
The segments continue inside the rectangle. Indeed
$\omega/h^2$ is bounded and their endpoints travel
on the two characteristics by \eqref{e:segment},
\eqref{e:lax} with zero errors, so their motion
costs at most $C\theta$ in $x$. Take $\theta$ small
relative to the initial margins. At the final time
the actual segment fields and vector agree exactly
with these by \eqref{e:slab-match}. This proves
the count and simplicity on the terminal section.

Follow a causal geodesic back to $T$. Its motion
in the scaled labels is bounded by $C\theta$.
Thus its position at $T$ still has the two lower
bounds and the sign in \eqref{e:flat-start}, by
the choice of interior rectangles. There is room
there for the balls used in Theorem~\ref{t:flat-passage}.
We check that the passage obtained in that theorem
occurs before the terminal time.

On each such ball in the clock \eqref{e:flat-clock}
solve for harmonic time $t$ with $t=0,\ t_s=1$
on the observation section. For
$z_0=t_s-1$, $z_i=D_i t$, the equations are
\[
  z_0'=D_i z_i+b_i z_i+\rho(1+z_0),\qquad
  z_i'=D_i z_0+(\rho I-\cG(k))_{ij}z_j .
\]
Indeed $\sqrt{\det\gamma}/N$ has logarithmic
derivative $-\rho$. In the ordinary $H^2$ energy
on the shrinking balls the rate and the input
are bounded by $C(h e^{-s}+h^{4/3})$. To see this
use \eqref{e:flat-error} with the two derivative
estimates there. The model bracket has no contraction,
and $R\le C h^{-1/2}$. Thus $b_i,D_i$ and the last
row of $\cG(k)$ are $O(h^{4/3})$ in $C^2$. In the
first two rows the transverse block is $I+O(h)$,
whose differentiated errors multiply only the
damped components. This gives the asserted energy
bound, integrably small through $s_e$.
Consequently $t_s=1+o(1)$ and $D t=o(1)$. The
harmonic normals stay inside the comparison balls
on a smaller interior since their label speeds
are at most $C h^{3/2}$ there. By uniqueness this
clock agrees with the harmonic one already constructed.
The passage thus occurs by $t\le 2s_e=o(h^{-2})$.
Finite time continuity and the strict margins on
the compact families of causal directions give the
open assertion.
\end{proof}
\section{Curvature energy at large velocity}\label{s:optical-energy}

On the new segment the largest contraction in area
units can be of order $h^{-3}$. An energy estimate
exponential in the maximum contraction would then
cost more than the transverse decay in
Theorem~\ref{t:harmonic-slab}. We give an estimate
whose exponential rate is independent of this
contraction. It uses the full vacuum equations
and allows the direction of contraction to depend
on space and time.

Use harmonic time, $\kappa=-\tr k$, and the variables
of Section~\ref{s:equations}. Suppose that at each
point there is an orthonormal frame with
\begin{equation}\label{e:optical-cone}
 \begin{aligned}
   k&=\begin{pmatrix}H&v\\v^t&-\kappa-\tr H\end{pmatrix},
                    &|\tr H|+|v|+|A_\perp|&\le B_*,\\
   |H|^2&\le B_*(\kappa+B_*),
                    & |A_3|&\le\kappa+B_* .
 \end{aligned}
\end{equation}
For instance the Gowdy family in area time has
$c=1,d=0$, so by \eqref{e:slab-constraints}
\[
   \kappa\pm A_3=\tfrac34+
                     \tfrac12|\mathsf P\mp\mathsf R|^2,
            \qquad H=-\tfrac12 I-\mathsf P .
\]
Thus $B_*$ can be taken absolute there at every
velocity and in a fixed neighbourhood in the fields.

\begin{theorem}\label{t:optical-energy}
Suppose \eqref{e:optical-cone} holds on a closed
slice evolving over $[0,T]$, or in a region retreating
at least as fast as light. For any integer $r\ge1$
put $U=(k,B,A)$ in a Fermi frame and
\[
                 M=1+\sup_{[0,T]}|U|_{D,\lfloor r/2\rfloor},
\]
where the supremum includes space. In the harmonic
measure, for $0\le t\le T$,
\begin{equation}\label{e:optical-energy}
  \|(k,A)(t)\|_{D,r}+\|B(t)\|_{D,r-1}
             \le C e^{Ct} M^C\|U(0)\|_{D,r}.
\end{equation}
Here $C$ depends only on $r,B_*$. In particular
no derivatives of the direction used in
\eqref{e:optical-cone} enter the rate.
\end{theorem}

The energy giving this bound has a simple form
before returning to the spatial frame. Write $C$ for
the spacetime Weyl tensor in the next calculation,
and use the spacetime covariant derivatives
\[
        C_m=N^{m+2}\nabla^m C,\qquad
        T_m=N^{m+1}\nabla^{m+1}t .
\]
Use positive component norms in an orthonormal frame
with first vector $n$. For $P_m=\|C_m\|_2$,
$Q_m=\|T_m\|_2$ one has
\begin{equation}\label{e:optical-triangular}
 \begin{aligned}
 P_m'&\le C_* P_m+
            C_*\sum_{i+j=m-1}\big\|\,|C_i|\,|C_j|\,\big\|_2,\\
 Q_m'&\le C_* Q_m+
            C_*\sum_{\substack{i+j=m-1\\ i\le\max(0,m-2)}}
                                 \big\|\,|C_i|\,|T_j|\,\big\|_2 ,
 \end{aligned}
\end{equation}
where $C_*$ depends only on the order and $B_*$.
The difference of two orders between the largest
curvature index on the second line and $m\ge2$
comes from the contracted Bianchi identity.

\subsection{Two stress tensors}

We give the calculation of \eqref{e:optical-triangular}.
Write $0$ for contraction with $n$ and raise spacetime
indices with $\g$. On a Weyl field $W$ use the
Bel--Robinson tensor
\[
     \mathcal T_{\alpha\beta\gamma\delta}
       =W_{\alpha\mu\gamma\nu}W_\beta{}^\mu{}_\delta{}^\nu+
         {}^\star W_{\alpha\mu\gamma\nu}
                       {}^\star W_\beta{}^\mu{}_\delta{}^\nu ,
\]
with the star in the first pair. On a covector $p$ use
$\mathcal T_{\alpha\beta}=p_\alpha p_\beta-
\g_{\alpha\beta}p_\lambda p^\lambda/2$.
Use polarization for two fields. Denote their
components with all but the first two arguments equal
to $n$ by $E,F_i,S_{ij}$ in positions $00,0i,ij$.
For either tensor
\begin{equation}\label{e:optical-stress}
 \begin{gathered}
 |F|\le E,\qquad |S|\le C_* E,\qquad
            J=E-S_{33}\ge0,\\
         |F_\perp|+|\operatorname{tf}S_{\perp\perp}|
                                           \le C_*\sqrt{EJ}.
 \end{gathered}
\end{equation}
For the covector $E$ is half the squared component
norm and $J=|p_\perp|^2$. For the Weyl field let
$D_0,D_1$ be the two symmetric trace free matrices
$W_{0i0j},{}^\star W_{0i0j}$. Then
\[
   E=|D_0|^2+|D_1|^2,\qquad
   F_i=\pm2\epsilon_{ijk}(D_0)_{jl}(D_1)_{kl},\qquad
                  S=E I-2(D_0^2+D_1^2).
\]
These formulas and symmetry in the positions of
the normal arguments follow by substitution using
$W_{ij0k}=\pm\epsilon_{ijl}(D_1)_{lk}$ and
$W_{ijkl}=-\epsilon_{ijp}\epsilon_{klq}(D_0)_{pq}$.
Here $E$ is one eighth the squared component norm.
Now $J$ is twice the squared norm of the last rows.
For a symmetric two by two matrix $L$,
$\operatorname{tf}(L^2)=(\tr L)\operatorname{tf}L$.
Apply this to the two transverse blocks, whose
traces are the negatives of the $33$ entries.
This proves \eqref{e:optical-stress}.

For curvature take $W_I=\nabla_I C$, with $I$ an
ordered list of $m$ derivative indices. For the clock
take $p_{\alpha I}=\nabla_\alpha(\nabla_I t)$.
In the stress sum contract corresponding indices in
$I$ with
\[
                   e^{\alpha\beta}
                       =\g^{\alpha\beta}+2 n^\alpha n^\beta .
\]
Thus in an adapted orthonormal frame the sum uses
every component with positive sign. Let $b=3$ for
curvature and $b=1$ for the clock. Integrate the
divergence of the current
\[
       -N^{2m+b}\mathcal T^\alpha{}_{\beta_1\cdots\beta_b}
                            n^{\beta_1}\cdots n^{\beta_b}.
\]
Its energy on a slice in harmonic measure is
$N^{2m+b+1}E$, giving the squares on the left
of \eqref{e:optical-triangular} up to constant
factors. The side flux has the required sign
by \eqref{e:optical-stress}.

\subsection{Cancellation of the large contraction}

First differentiate the weights and normal arguments,
leaving the fields themselves fixed covariantly.
The spacetime measure is $N^2\,\dd t\,\dd\mu$
with $\mu$ the harmonic measure. After extracting
$N^{2m+b+1}$, the lapse and the $b$ normal arguments
give
\begin{equation}\label{e:optical-deform}
           -b(\kappa E+k_{ij}S_{ij})
                         -2m(\kappa E+A_i F_i).
\end{equation}
Indeed $N\nabla\ell=\kappa n+A_i e_i$ and
$N\nabla^\alpha n^\beta=-n^\alpha A_i e_i^\beta+
k_{ij}e_i^\alpha e_j^\beta$. The accelerations
from the $b$ normals cancel the same number of lapse
powers. By \eqref{e:optical-cone} and
\eqref{e:optical-stress} the first term is bounded
above by
\[
       -b\kappa_+ J+C_* E+C_*\sqrt{\kappa_+ E J},
                          \qquad \kappa_+=\max(\kappa,0).
\]

In each derivative slot the differentiation of
$e^{\alpha\beta}$ contributes
\[
     4\sum_i A_i E(W_0,W_i)
              -4\sum_{i,j} k_{ij} F_i(W_0,W_j).
\]
Here $W_i$ means the array with the chosen slot
fixed to $i$, using the same notation for the clock.
The terms with a transverse flux cost at most
$C_*(E+\sqrt{\kappa_+ E J})$ by polarization of
\eqref{e:optical-stress}. The mixed velocities and
transverse accelerations are bounded. For the remaining
large terms put $\alpha=A_3$. Since the forms
$E\pm F_3$ are positive semidefinite and
$\kappa\pm\alpha\ge-B_*$, we have
\[
 \begin{split}
     2|\alpha E(W_0,W_3)+\kappa F_3(W_0,W_3)|
       &\le \sum_{i=0,3}
          \big(\kappa E(W_i)+\alpha F_3(W_i)\big)+C_* E\\
       &\le \kappa E+\alpha F_3+C'_* E .
 \end{split}
\]
For the first inequality expand twice the bilinear
form as $(\kappa+\alpha)(E+F_3)-
(\kappa-\alpha)(E-F_3)$ and apply Cauchy--Schwarz.
Thus the second term of \eqref{e:optical-deform}
pays for every such slot. Absorb the remaining square
roots by the negative multiple of $\kappa_+ J$.
The resulting upper rate is independent of $\kappa$.

\subsection{Derivative orders}

For the divergence terms with a derivative of the
fields, the curvature stress uses only the divergences
of $W_I$ and its dual, multiplied by $W_I$. Indeed
with the last two normal arguments fixed this is
the ordinary two-form stress calculation in the
first pair, summed over the remaining spatial index.
The clock stress uses the divergence and the
antisymmetric derivative of $p_{\alpha I}$. Commute
the vacuum Bianchi equations with $\nabla_I$.
Each commutator replaces two derivatives by curvature,
so the resulting terms have the first order count
of \eqref{e:optical-triangular}. For the clock,
the antisymmetric derivative contributes curvature
times $\nabla^m t$. In commuting $\Box_{\g}$ past
one derivative, the derivative of curvature is its
divergence, zero in vacuum. The other terms are
curvature times a derivative of the argument, with
$\Box_{\g}\nabla t=0$. Induction gives exactly the
second order count there. Restoring the lapse powers
introduces no residual factor. For example the
product on the first line has total power
$i+2+j+2=m+3$, accounting also for the lapse
in time differentiation. This proves
\eqref{e:optical-triangular}.

To return to the spatial derivatives take the
curvatures through $r-1$ and the clock through
$r+1$. A component of $C_i$ is a polynomial in
the optical derivatives of $U$ of total derivative
order at most $i+1$. For $T_j$, $j\ge1$, the bound
is $j-1$. In fact Gauss and Codazzi give the first
assertion at $i=0$, while $N^2\nabla^2 t$ gives
$k,A$ up to signs and the trace. Each covariant
derivative in the frame adds at most one derivative,
using \eqref{e:R}, \eqref{e:bracket} and
\eqref{e:transport} for time derivatives. Conversely
$D^j(k,A)$ uses $T_{j+1}$ and polynomials of total
derivative order at most $j-1$ in $U$ apart from
the leading differentiated term. This follows by
expanding the $j$ spatial derivatives of the Hessian.

Every product on the right of
\eqref{e:optical-triangular} at these orders has
one factor bounded by a power of $M$, since the
two derivative counts sum to at most $r$. Use
$|T_0|=1$ at order zero. The other factor is in
a preceding energy, first taking all the curvature
rows and then the clock rows. Integration in this
order costs at most $C e^{Ct}M^C$, including the
initial change of variables. The initial polynomials
have no constant term for $C_i,T_j$ with $j\ge1$.

Finally the Fermi spatial connection has transport
equation
\[
    \Gamma_{ijk}'=-\cG(k)_{il}\Gamma_{ljk}
       +N^2\g(R(n,e_i)e_j,e_k)+A_j k_{ik}-A_k k_{ij}.
\]
This follows by commuting $\nabla_n$ and
$\nabla_{e_i}$ on $e_j$ with $\nabla_n e_j=A_j n/N$.
Each $D$ slot adds $-\cG(k)$, bounded above by a
constant under \eqref{e:optical-cone}. At order $j$
the forcing uses $C_j$, $D^j(k,A)$ and products of
lower derivatives. All these products have at most
one factor above $\lfloor r/2\rfloor$. Thus successively
recover $D^j(k,A)$ and $D^j\Gamma$ through $r-1$,
then $D^r(k,A)$ alone. Using the bracket formula in
\eqref{e:R} proves \eqref{e:optical-energy}.
\section{The vacuum evolution on a fixed part of the cone}
\label{s:fixed-area}

An area coordinate resolves the motion of the ends
of the segment. It can also give very large velocities
on a thin part of the initial profile. We keep harmonic
time to continue the comparison beyond
Theorem~\ref{t:harmonic-slab}. In this clock both
null currents remain small even as the large velocities
travel across the cone.

Use the hypotheses of Theorem~\ref{t:harmonic-slab}
including $c-|d|\ge c_0h^3$. Write $s=h^2t$. In
the matched family put
\[
    G=\widetilde\omega/h^2,\qquad
    g=\widetilde c/h^2,\qquad b=\widetilde d/h^2 .
\]
Introduce area and longitudinal coordinates $\rho,\xi$
by
\begin{equation}\label{e:fixed-area-coordinates}
 \begin{aligned}
  \rho_s&=-g\rho,&G\rho_x&=b\rho,\\
  \xi_s&=-b\rho,&G\xi_x&=g\rho .
 \end{aligned}
\end{equation}
Use $\rho=1,\xi=0$ at $s=x=0$. The equations are
compatible by \eqref{e:area-wave}. Consider a strip
\begin{equation}\label{e:fixed-area-strip}
          \xi+\rho\ge a_-,\qquad
          \xi-\rho\le a_+,\qquad a_-<a_+ ,
\end{equation}
with the two characteristic sides starting strictly
inside the initial $x$ interval. We take fixed interior
margins in the two parameters and allow a fixed
enlargement in $a_\pm$ at entry.

\begin{theorem}\label{t:fixed-area}
Fix $0<S<\infty$ and a finite integer $j\ge1$.
For sufficiently high fixed initial order the full
vacuum solution continues on
\eqref{e:fixed-area-strip} to $s=S$. From $s=\theta$
of Theorem~\ref{t:harmonic-slab} through $S$, its
frame fields satisfy
\begin{equation}\label{e:fixed-area-bound}
        \|(U,D)-(\widetilde U,\widetilde D)\|_{C^j}
                                           \le e^{-b_0/h^2}
\end{equation}
for some $b_0>0$. Use ordinary label derivatives,
Fermi transport in the frames at $s=\theta$ and
zero transverse vectors on the matched side.

In the shear reversals of Corollary~\ref{c:slab-circles}
one may take the strip to contain the entire family
of selected segments. For every fixed $\tau_0>0$,
some $S$ independent of $h$ carries the comparison
past $\rho=e^{-\tau_0}$. The third Fermi direction
at $s=S$ still gives at least $c_*h^{-1}\log(1/h)$
circles of simple minima about each original circle,
persisting under perturbations in the full vacuum
constraints.
\end{theorem}

\subsection{Bounds in the matched family}

In this subsection omit tildes. We use a fixed
number of derivatives. All constants may depend
on $S$. The area equations are
\[
    (\partial_s\pm G\partial_x)(g\pm b)
                  =\mp b(g\pm b),\qquad G_s=-gG .
\]
Consequently $\max(g\pm b)$ over both signs and
the spatial interval cannot increase and the minimum
cannot decrease. In particular $G,\rho$ are bounded
above and below by positive constants. The density
$\mu_0=\rho/G$ is independent of $s$, and
\[
                   G_x=b-G\partial_x\log\mu_0 .
\]
At entry $\partial_x\log\mu_0=(b-G_x)/G$ has
bounded ordinary derivatives. Thus $G_x$ is bounded.
Differentiating the characteristic equations first
in $x$ gives uniform bounds through every required
order. At order $l$ in $x$ the coefficient derivatives
of $G$ use at most $l-1$ derivatives of $b$.
For parameters differentiate also the equation
for $G$. The terms with a highest parameter
derivative on the speed use the already bounded
first $x$ derivatives. Induction gives the same
bounds for all the mixed derivatives.

The endpoints of the strip move with speeds
$G,-G$ in $s$. They remain separated, since the
difference of their $\xi$ values is at least
$a_+-a_-$ and $\xi_x$ is bounded. In the estimates
we may use finitely many parameter boxes with
initial endpoints in $x$ constant on each box.
Indeed at the centre of a box use half the given
enlargement in $a_\pm$. The initial values of
$\xi\pm\rho$ there have uniformly bounded parameter
derivatives at fixed $x$. Thus boxes of fixed small
size suffice, leaving margins on both sides by
the upper bounds on $(\xi\pm\rho)_x$. Following
these endpoints by characteristics gives sides
with bounded derivatives in the parameters and
uniform embedding and interpolation constants.

For the shears apply \eqref{e:slab-null} in the
original $t$ units with zero errors. The skew
terms do not change the norms and the remaining
coefficients are $O(h^2)$. Hence
$|\mathsf P|+|\mathsf R|\le C h$ up to $S$.
The same holds through any fixed number of
$\nabla_x$ derivatives. In fact in the commutator
\eqref{e:slab-commute} at order $l$ the terms
involving $[\mathsf P,\mathsf R]$ use derivatives
of order at most $l-1$. By induction these products
are $O(h^3)$. This gives the assertion on the
whole interval.

At $s=0$ the fitted trace pair differs from the
vacuum pair by $O(h)$, also after one optical
derivative. Indeed insert the vacuum pair into
\eqref{e:slab-constraints} for the fit. The residual
is $O(h^4)$ with ordinary derivatives, by
\eqref{e:slab-first}, the transverse terms of the
constraints and \eqref{e:slab-match}. Division by
$h^2(g\pm b)$ costs at most $C h^{-3}$, and
$|X\log(g\pm b)|\le C h$. Now integrate for
$\mathsf Q_x,\kappa,A_3$ as in the proof of
\eqref{e:slab-long}. We obtain
\begin{equation}\label{e:fixed-area-reference}
   |U|+h^2|\partial_x U|\le C,\qquad
   \kappa\ge-C h,\qquad
              \|U\|_{C^l}\le e^{C_l/h}.
\end{equation}
For the lower bound use \eqref{e:slab-constraints}
and $|X\log(g\pm b)|\le C h$ by the lower bound
of order $h$ on $g\pm b$. For the ordinary derivative
estimate differentiate the shear and connection
equations together. At highest order the coefficient
from $\mathsf Q_x$ acting on the differentiated
shear is skew. The other couplings cost $C h$,
since they contain a shear, an area rate or a
derivative of the speed $h^2G$. Integration costs
$e^{C/h}$ at each fixed order. Use the last row
of \eqref{e:slab-null} for the remaining fields,
or use \eqref{e:slab-constraints}. These bounds
also prove continuation of the matched family on
the indicated region.

\subsection{Additional derivatives at the first comparison time}

We need a high derivative estimate whose order
can be chosen \emph{after} $\theta$. We record
the dependence since a loss in the ordinary
derivatives on passage to the new labels could
otherwise use up the transverse decay.

In the proof of Theorem~\ref{t:harmonic-slab}
fix the low orders there, taking the final order
larger than $j+8$. The number $\gamma$ in the
fields $Y$ can be chosen as small as desired before
fixing $\theta$. At $t_*=\theta h^{-2}$, in the
final straightened labels and rotating frame, we
then have for every further fixed order $n$
\begin{equation}\label{e:fixed-area-high}
          \|(U,D)(t_*)\|_{C^n}
              \le C_n h^{-C_n} e^{C\gamma(n+1)t_*}
\end{equation}
with an absolute coefficient $C$ in the exponent.
The terminal error in the fixed low orders can
be taken at most $e^{-t_*/2}$ by the estimates
there, taking $\gamma$ small enough. In fact
$V,X_\perp$ cost $h^6e^{-3t_*/4}$ and the recovery
of $\kappa,A_3$ costs only powers of $h^{-1}$
and $e^{C_j\eta t_*}$.

Here are details of \eqref{e:fixed-area-high}.
Give $Y^l(U-U_T,O-I)$ degree $l$ and $Y^l V_\nu$
degree $l+1$. Denote the energy through degree
$p$ in the proof of \eqref{e:slab-weak} by $E_p$.
For $p\ge 2k_0$ one has
\[
              E_p\le C_p h^{-C_p}
                              \exp(20\gamma(p-8)t).
\]
To prove this by induction use the same fixed
weights at each order. The linear terms on the
top order cost at most $2\gamma p E_p$. Indeed the
terms from a single slot have norm bounded by
$C_*\epsilon$, apart from its nonpositive constant
rate. On the array of ordered derivatives this
acts on that slot tensored with identities on the
others. There are $p$ choices. A term with all
$p-1$ exterior derivatives on a coefficient
in $[Y_i,D_j]$ can arise at top degree only from
the innermost commutator. It still has the small
factor $YU$. The constant couplings between field
rows are the same as at $2k_0$. Thus taking
$\epsilon$ small in \eqref{e:slab-bootstrap} suffices
independently of $p$.

The remaining products have total degree at most
$p+1$ with each degree at most $p-1$. Put a highest
factor in $L^2$. For the others of degree $l>k_0$
use the two embeddings in \eqref{e:slab-weak}
with $E_{l+2}$. When such a second factor occurs
$l+2\le p-1$. Its exponential cost is at most
$20\gamma(l-5)t$ in the exponent, by induction
or \eqref{e:slab-weak}. Orders up to $k_0$ have
the pointwise bounds already proved. Consequently
the source has a strictly smaller exponent than
$20\gamma(p-8)t$, including when only one high
factor occurs. Integration gives the estimate.
The starting bounds at $t_0$ use
\eqref{e:slab-first} at the increased order.

It follows by the same embeddings that every
positive $Y$ order $l$ of the fields costs at most
$C_l h^{-C_l}e^{C\gamma l t}$. The coefficient
matrix in the equation for $Y$ has size at most
$2\gamma$ with the same derivative bounds.
Commuting $l$ letters into this equation gives
at most $2(l+1)\gamma$ on the top order and
products with derivative orders summing to $l$
on the others. Thus the vector coefficients obey
the same type of bound. For $Y^{-1}$ allow $l+1$
in the exponent by differentiating the inverse.
Expanding ordinary derivatives now costs at most
$C\gamma l t$ in the exponent for $l\ge1$, since
there are at most $l$ inverse factors and $l$
differentiations. In the straightening flow the
first derivative of the vector used there is
bounded. A flow derivative of order $l\ge2$
costs at most $C\gamma(l-1)t_*$ in the exponent
after increasing $C$. Indeed a product of $q$
flow derivatives of total order $l$ uses $l-q$
in this count and $q\le2(q-1)$ for $q\ge2$.
This proves \eqref{e:fixed-area-high}, allowing
one derivative for the rotation of the brackets.

\subsection{An ordinary derivative comparison}

Return to tildes for the matched family. Set
$\lambda=t_*/2$ and reset the Fermi frames at
$t_*$ as in the theorem. On the larger strip
assume temporarily that
\begin{equation}\label{e:fixed-area-bootstrap}
         \|(U,D)-(\widetilde U,\widetilde D)\|_{C^j}
                                                   \le e^{-\lambda/3},
\end{equation}
increasing $j$ to at least three. To justify energy
estimates use a box in the two parameters retreating
with an additional speed $e^{-\lambda/5}$ in $s$,
and move the two characteristic sides inward with
the same additional speed. These changes cover the
speed errors by the derivative bounds on the sides
and cost $o(1)$ of the margins. We use the causal
symmetric system \eqref{e:sym} here.

Scale the columns in the energy, putting
\[
         \widehat D=(h^{-2}D^x,e^{\lambda/4}D^{\beta_1},
                                      e^{\lambda/4}D^{\beta_2}).
\]
For the ordinary $H^n$ energy norm $F_n$ of
$(W,\widehat D)$ in coordinate volume one has
\begin{equation}\label{e:fixed-area-estimate}
                F_n'\le C_S F_n+e^{C_{S,n}/h}
\end{equation}
with $C_S$ independent of $n$, for sufficiently
small $h$ depending on $n$. Indeed $W,\widehat D$
are bounded in value, with $C^2$ norm at most
$e^{C/h}$ by \eqref{e:fixed-area-reference}.
In the principal commutator the terms with one
derivative on $D$ cost $C_n h^2 F_n$, since
$\partial D=O(h^2)$. For all derivatives on $D$
use
\[
       h^2|\partial_x W|+e^{-\lambda/4}|\partial_\beta W|
                                                           \le C_S .
\]
This is where the separate longitudinal estimate
in \eqref{e:fixed-area-reference} is needed.
The other top terms are bounded reactions independent
of the order. In a remaining product with derivative
orders $i,l\ge2$ and $i+l\le n+1$, interpolate
each factor between $C^2$ and $H^n$. The powers of
$F_n$ are $(i-2)/(n-2),(l-2)/(n-2)$, summing to
less than one, with integrability exponents twice
their reciprocals. The same strict gain holds for
a first derivative multiplying order at most $n-1$.
All these terms together cost at most
$F_n+e^{C_{S,n}/h}$. This proves
\eqref{e:fixed-area-estimate}.

Consequently, for $J=j+5$ and any prescribed
small $\delta>0$,
\begin{equation}\label{e:fixed-area-weak}
                \|(U,\widehat D)\|_{C^J}\le e^{\delta\lambda}.
\end{equation}
In fact the log cost at order $n$ is at most
\[
       C\gamma(n+1)t_*+\lambda/4+C_S S h^{-2}
                                                    +O_{S,n}(1/h)
\]
by \eqref{e:fixed-area-high}. Interpolate with
the low norm before embedding. The power of the
high norm is at most $(J+2)/n$. First choose
$\gamma$ small depending on $J,\delta$, then
$\theta$ as in Theorem~\ref{t:harmonic-slab},
and finally $n$ large. This proves
\eqref{e:fixed-area-weak} at a fixed finite order.

\subsection{Improvement by transport}

Rotate again with $\iota=3$ from $O(t_*)=I$.
We show that the errors in \eqref{e:slab-null}
remain exponentially small. We give the details
since the longitudinal velocity in
\eqref{e:fixed-area-reference} has no strict lower
bound independent of $h$.

First $O-I$ is $O(e^{-\lambda/4})$ in value.
Indeed the off-diagonal part of a variation
$\omega=(\delta O)O^t$ in the $a3$ positions has
self coefficient $lI-H$ by \eqref{e:segment-rotation}.
In the reference solution this is bounded above
by $C h I$ since $l=c-\kappa$. The other linear
couplings of $\omega$ cost $C|v|$, with bounded
input from $\delta k$. Integrating the difference
from the identity using \eqref{e:fixed-area-bootstrap}
therefore costs at most $e^{C_S/h}$, first assuming
the asserted smallness. Differentiation and
\eqref{e:fixed-area-weak} give $\|O\|_{C^J}
\le e^{C_J\delta\lambda+O_{S,J}(1/h)}$, by integration
in increasing derivative order. Here and below the
coefficient $C_J$ of $\delta\lambda$ depends only
on the number of differentiations. Products add
their costs, and the homogeneous transport costs
$O_{S,J}(1/h)$ in the exponent.

The transverse columns $D^\beta$ and the transverse
rows $X_\perp$ in the rotating frame have upper
rates $C h$, by the same lower bound for $\kappa$
and the small shear. Hence both have $C^J$ bounds
$e^{-\lambda+C_J\delta\lambda+O_{S,J}(1/h)}$
from their entry sizes. Use successively the scalar
equation for $Z$, the equations for
$\alpha_\perp,r,\zeta$, and the equation for $v$.
Their diagonal rates too are at most $C h$.
For $r$ the two eigenvalues are those of $-P$,
and $2l\le C h$ for $Z$. Terms containing $Z v$
use the improved estimate for $Z$ and the weak
one for $v$. All spatial inputs in
\eqref{e:slab-vinputs} have a transverse row.
Thus in $C^{J-2}$ the same exponential bound
holds for $V$, and then for $O-I$ by integration
of its equation. Here the loss of two derivatives
allows one in \eqref{e:slab-vinputs} and one for
the moving brackets.

Taking $\delta$ sufficiently small, the errors of
\eqref{e:slab-null} cost at most $e^{-4\lambda/5}$
through $j+1$ derivatives. This includes replacing
$X$ by $X^x\partial_x$ in these equations and using
$(X^x)'=-c X^x$ up to an error of that size.
Compare first the area equations for
$(c,d,X^x)/h^2$ in $s$ with the matched ones.
Their differences through $j$ derivatives cost
at most $e^{-3\lambda/4}$ by the uniform derivative
bounds on the reference area solution and
characteristic integration. The polynomial losses
from division by $h^2$ are harmless here.

Now subtract the two shear and connection systems
in the original $t$ units. As in
\eqref{e:fixed-area-reference}, at highest order
the skew connection drops out, with remaining
couplings $O(h)$ and input from the area differences.
When differentiating the differences, terms of
lower order use at most $e^{C_j/h}$ by the
reference bounds and \eqref{e:fixed-area-bootstrap},
including the small rotation just estimated.
Consequently the differences are $O(e^{-2\lambda/3})$
through order $j$. The same calculation for the
last equation of \eqref{e:slab-null} uses only
rates $O(h^2)$ on the trace pair. Changing back
to the Fermi frame proves \eqref{e:fixed-area-bound}
with error at most $e^{-\lambda/2}$. This improves
\eqref{e:fixed-area-bootstrap} and proves continuation
on the required strip.

\subsection{Reaching an area section}

In the two examples use the labels of
Corollary~\ref{c:slab-circles}. At entry the
matched solution has
\[
       g\asymp x^2+h,\qquad |b|/g=o(1),\qquad
                     G=1+o(1).
\]
Thus $\rho=1+o(1)$ and $\xi=x^3/3+o(1)$ initially.
The constants $a_\pm$ may enclose the whole
small interval of centres with room on both
sides. To check the amount of harmonic time
needed, view $s$ as a function of $(\rho,\xi)$.
By harmonicity in the metric at the end of
Theorem~\ref{t:harmonic-slab} it satisfies
\[
       s_{\rho\rho}+\rho^{-1}s_\rho-s_{\xi\xi}=0 .
\]
The initial curve $\rho=T(\xi)$ has slope $b/g$.
On it $s=0$ and
\[
        |s_\rho|=\frac{g}{\rho(g^2-b^2)},\qquad
                         \dd\xi=\frac{\rho g}{G}\,\dd x .
\]
In particular the normal derivative has bounded
integral independent of $h$. The function
$\sqrt\rho\,s$ solves the ordinary wave equation
with potential $1/(4\rho^2)$. Integrating over
characteristic triangles from the graph and then
using Gronwall bounds its supremum by a constant
depending only on the given lower bound for $\rho$
and the initial integral. The triangles lie in
the strip because its sides are characteristic.
Taking $S$ larger than the resulting bound for $s$
at $\rho\ge e^{-\tau_0}$ proves the assertion.

Finally, on the matched family the centred readings
are conserved. The error in the actual readings
on the last section is exponentially small through
two derivatives in the centred labels. For detail,
use $x$ along the interval. The other labels solve
$\dd\beta/\dd x=X^\beta/X^x$ and
the spectral coordinate $z$ solves
$\dd z/\dd x=(c-zd)/X^x$. Their coefficient
differences from the matched ones are exponentially
small by \eqref{e:fixed-area-bound}, while the
reference coefficients have bounded derivatives.
Also $(c-|d|)/X^x\ge c' h$. Thus solving for the
endpoints and changing to $\arccos z$ cost at most
fixed powers of $h^{-1}$. For the centred angle
use \eqref{e:anchor} locally on the given segment.
In $s$ units, with $z_*=\cos\theta_*$ at the base,
one has $\partial_{z_*}I=-A_*$ and along the segment
\[
       w(z_*)=0,\qquad
       c_1\le \frac{\dd w}{\dd z}=\frac{\rho}{c-zd}\le C/h .
\]
Here $\rho$ of \eqref{e:segment-ode} stays bounded
above and below since the integral of $|d|$ in
flow length is bounded. Thus $I=0$ implies
$1-|z_*|\ge c_2 h$ by comparing the two signs
of $w$ in its average. This gives the implicit
estimate using only a polynomially small margin
at the ends. The transport is unitary
so the remaining fixed derivatives cost at most
$e^{C/h}$ by \eqref{e:fixed-area-reference}.
Use $j\ge5$ in the comparison. The two real
components in \eqref{e:shear-components} therefore
retain their simple zeros, with the phase margins
of Proposition~\ref{p:shear-count}. Continuity
on the compact family of segments gives the open
assertion of Theorem~\ref{t:fixed-area}.
\section{Continuing the vacuum solution until the speeds are bounded}
\label{s:long-cone}

The time taken by the large velocities to leave a cone
can depend on the entire profile. We give a comparison
that continues as long as the mean square velocity on the
cone is large. On every such interval we can still fit
an exact Gowdy family to the six fields on the last
section. Its change from the earlier fit at entry is
exponentially small.

Use Section~\ref{s:fixed-area}, and now measure all
velocities and optical vectors in $s=h^2t$ units.
Fix a section $s=s_0$ as in that section and a compact
set of centres $(x_0,\beta_0)$ with regular centred
segments. Require on the fitted segments, with fixed
margins, that
\[
                   G,\ g\pm b\asymp1 .
\]
For the examples of Corollary~\ref{c:slab-circles}
one can use all the selected centres with room to spare.
Indeed take $s_0$ large enough that $\rho<1/8$. With the
centres in $|\xi_c|\le1/4$, both $\xi\pm\rho$ are then
in $[-1/2,1/2]$ on the segments. The two characteristics
in the area equations start away from $x=0$ since
initially $\rho=1+o(1)$ and $\xi=x^3/3+o(1)$.

Start the rotation \eqref{e:common-rotation} at $s_0$
from the Fermi axes of Theorem~\ref{t:fixed-area}, with
$\iota=3$. Use the actual centred segment
\eqref{e:segment} through the fixed label $(x_0,\beta_0)$
at each $s$. Put
\begin{equation}\label{e:long-aperture}
 \begin{gathered}
     f_\sigma=c+\sigma d,\qquad
     S_\sigma=\frac{\mathsf P-\sigma\mathsf R}{f_\sigma},
       \qquad \sigma=\pm1,\\
     M(s)=\max_{\text{segment},\sigma}|S_\sigma|,
     \qquad \Lambda(s)=h^{-2}+
                 \int_{s_0}^s(1+M(l)^2)\,\dd l .
 \end{gathered}
\end{equation}
Use the Euclidean matrix norm here. In the Gowdy
equations $\sqrt2|S_\sigma|$ is the magnitude of the
corresponding null current in area units.

\begin{theorem}\label{t:long-cone}
For any fixed finite order $j\ge2$, take sufficiently
high fixed initial regularity. There are $a,\epsilon>0$
independent of $h$ such that the following holds at every
one of the centres. The vacuum evolution continues on
a neighbourhood of the segment up to and including the
first section $s_1$ with
\begin{equation}\label{e:long-duration}
                  s_1-s_0=\epsilon\Lambda(s_1).
\end{equation}
If there is no such section it continues on every finite
interval. In particular the assertion covers at least
$\epsilon h^{-4}$ further units of the original harmonic
time. Throughout, $f_\pm\asymp1$, $M\le C/h$ and
\begin{equation}\label{e:long-decay}
            \|V,X_\perp\|_{C^j}\le e^{-a\Lambda}.
\end{equation}
At a finite last section $M(s_1)\le C/\sqrt\epsilon$
independently of $h$.

On any of these intervals ending at $s_f$, straighten
$X$ at each time by keeping $x$ and taking the other
labels $y$ constant along $X$, with $y=\beta$ at
$x=x_0$. There is a vacuum Gowdy family with $y$ as
parameters, $\widehat X=\widehat q\,\partial_x$, which
satisfies with $q=X^x$
\begin{equation}\label{e:long-fit}
 \begin{aligned}
       (\widehat F,\widehat q)&=(F,q) && (s=s_f),\\
       \|(\widehat F,\widehat q)-(F,q)\|_{C^j}
            &\le e^{-a\Lambda} && (s_0\le s\le s_f).
 \end{aligned}
\end{equation}
These are ordinary spatial derivatives on a neighbourhood
of the segment, including parameter derivatives. The
neighbourhood can depend on $s_f$. At $s=0$ this family
differs from the fit of Theorem~\ref{t:harmonic-slab}
by at most $e^{-a/h^2}$ through the same orders.

If \eqref{e:long-duration} is never reached then
$\sqrt2 M$ converges to a speed $v$ with
$v^2\ge 2(\epsilon^{-1}-1)$ and $\mathcal J$ tends to
$\cos(\pi v)$.
\end{theorem}

In particular all the circles of simple minima counted
in Theorem~\ref{t:fixed-area}, with the lower bound
there on their number, persist in the moving frame to
$s_0+\epsilon h^{-2}$. We prove this after the estimates.

\subsection{The largest current and the lapse}

Here is the estimate that permits the long interval.
For an exact Gowdy cone, use a flat area section
$z=e^\tau(\xi-\xi_c)$ as in \eqref{e:odd-system}.
Write $m(\tau)=\sup_{z,\pm}|A_\pm|$. Suppose a scalar
$p_0$ satisfies
\[
   L_\pm p_0=\tfrac14|A_\mp|^2,\qquad
             L_\pm=\partial_\tau+(z\mp1)\partial_z .
\]
For every causal path $\gamma$ across an interval
$[0,T]$ of the cone one has
\begin{equation}\label{e:long-integral}
 \left(\int_0^T m^2\,\dd\tau\right)^{1/2}
     \le 2\sqrt{p_0(\gamma(T))-p_0(\gamma(0))}+C m(0).
\end{equation}
The path may end anywhere on the last section.

In fact the scalar part of \eqref{e:odd-system} reads
\[
  L_\pm |A_\pm|^2+\tfrac12|A_\pm|^2
                   =2 L_\pm p_0-2|R|^2 .
\]
Integrate on each characteristic with the factor
$e^{-(\tau-l)/2}$. On the right replace $p_0$ by its
value along $\gamma$ after integrating by parts. With
$\omega(l)=\operatorname{osc}_z p_0(l)$ the cost is at most
\[
     2\omega(\tau)+2e^{-\tau/2}\omega(0)
              +\int_0^\tau e^{-(\tau-l)/2}\omega(l)\,\dd l .
\]
Now take the supremum and integrate in $\tau$. The
contribution of the path is at most four times the
increase in $p_0$ since it is nondecreasing along the
path. Also $|\partial_z p_0|\le m|R|/2$. The cone
energy identity following \eqref{e:odd-damping} gives
\[
    \omega(0)\le C m(0)^2,\qquad
    \int_0^T\omega(l)\,\dd l
           \le C m(0)\left(\int_0^T m(l)^2\,\dd l\right)^{1/2}.
\]
The quadratic inequality gives \eqref{e:long-integral}.

In harmonic coordinates the required scalar is
\begin{equation}\label{e:long-pressure}
       p_0=-\log N+\tfrac12\log(f_+f_-)-\tfrac34\tau .
\end{equation}
Indeed $(\partial_s+\sigma X)\tau=f_{-\sigma}$ and
$(\partial_s+\sigma X)\log(f_+f_-)=
2\sigma X\log f_{-\sigma}$. Use
\eqref{e:slab-constraints} to obtain
$(\partial_s+\sigma X)p_0=f_{-\sigma}|S_{-\sigma}|^2/2$.
The estimate thus relates the largest velocity on the
whole interval in space to contraction at a single label.

\subsection{Scales and spatial intervals}

Put $L=h^{-2}$, $k=j+6$, $J=k+6$. On the fixed larger
region at $s_0$, $f_\pm,q$ have bounded derivatives
through $J$, and $|F,\kappa,\alpha_3|\le C L$,
$|\mathsf P,\mathsf R|\le C\sqrt L$. We also have
\begin{equation}\label{e:long-first}
        |\nabla_x(\mathsf P,\mathsf R)|\le C L^{3/2},
           \qquad |X W|\le C L^2,\qquad
                  \|(W,D)\|_{C^J}\le e^{C_J/h}.
\end{equation}
These follow from the longitudinal estimates in the
proof of \eqref{e:fixed-area-reference}, changing units.
The error in \eqref{e:fixed-area-bound} can be taken
at most $e^{-6b_* L}$ through $J$ derivatives, with
$b_*=\theta/32$ for $\theta$ of
Theorem~\ref{t:harmonic-slab}. In particular this
bounds $X_\perp,V$ and $X^\beta$ after allowing a
factor two. At any further fixed order $n$ we use
\begin{equation}\label{e:long-high-start}
 \log(1+\|(W,D)\|_{H^n})
        \le C\gamma(n+1)\theta L+C_0 L+O_n(1/h)
\end{equation}
by \eqref{e:fixed-area-high} and
\eqref{e:fixed-area-estimate}. The coefficient of
$\gamma(n+1)$ is independent of the order, and
$\gamma$ can be fixed before $\theta$. The constants
in the initial value and longitudinal bounds may be
taken independently of $\theta$ for small $h$.
Indeed the fit changes the entering fields by
$O(h^4)$ in the original units and the estimates
on the fixed interval use their leading bounds.

Write
\[
 p=X^\beta/q,\qquad B_i=D_i^\beta-pD_i^x,\qquad
       X=q(\partial_x+p\cdot\partial_\beta).
\]
Here $B_i$ denotes a two component row, separate
from the bracket variable in $W$. The two transport
equations that keep track of the tilt are
\begin{equation}\label{e:long-tilt}
 \begin{aligned}
   p'&=-2v_a O_{ai}B_i/q,\qquad
              q'=-cq-2v_a X_a^x,\\
   B_i'&=-\cG(k)_{il}B_l-p'D_i^x .
 \end{aligned}
\end{equation}
Primes are at fixed original labels. Also
$B_i=O_{ai}(X_a^\beta-pX_a^x)$, $a=1,2$.
Let $\beta=\Psi(s,x,y)$ solve $\Psi_x=p(s,x,\Psi)$,
$\Psi(s,x_0,y)=y$.

Denote the $x$ interval of the centred segment by
$I(s)$. On $y=\beta_0$ it is cut out by $|z|\le1$,
where
\[
             q z_x=c-zd,\qquad z(x_0)=\cos\theta_*
\]
with $\theta_*$ given by \eqref{e:anchor}. We use
the slightly larger region
\begin{equation}\label{e:long-tube}
 \begin{gathered}
   x\in I^+(s)=\{|z|\le1+e^{-\delta\Lambda/4}\},
                       \qquad |y-\beta_0|_\infty\le e^{-\delta\Lambda}.
 \end{gathered}
\end{equation}
Both intervals in $x$ are defined on the central
line, independently of $y$.

Choose $a$ a sufficiently small fixed multiple of
$b_*$. Take $\eta>0$ small depending on $k$ and
then $0<\delta\ll\eta a$. The order $n$ will be
large, chosen before $\delta$. Take $\epsilon$
sufficiently small after all these choices. For
the continuation argument impose temporarily
\begin{equation}\label{e:long-assume}
 \begin{aligned}
  \|V,X_\perp\|_{C^{k+2}}&\le e^{-6a\Lambda},&
    \|p,O-I\|_{C^{k+2}}&\le e^{-4aL},\\
  \|(W,D)\|_{C^k}&\le e^{\delta\Lambda/10},&
  \|(W,D,p,O)\|_{C^J}&\le e^{\eta a\Lambda}.
 \end{aligned}
\end{equation}
Take all these norms in $(x,\beta)$. Assume also
uniform positive lower and upper bounds for $f_\pm$,
uniform $C^k$ bounds for $c,d,q$, and $M\le C/h$,
with room in the constants. These assumptions hold
at $s_0$ by the initial estimates.

Here and below $s-s_0\le\epsilon\Lambda(s)$.
Consequently $q^{-1}\le C e^{C(s-s_0)}$ by
\eqref{e:long-tilt}, integrating first with the
upper bound for $c$. Indeed
$\int_{s_0}^s e^{C(l-s_0)-a\Lambda(l)}\,\dd l$
is exponentially small in $L$ since $\Lambda'\ge1$.
We also have $\Psi-y=O(e^{-4aL})$ through $k+2$
derivatives, by the equation in $x$ on the bounded
interval. Differentiating it in $s$ and using
\eqref{e:long-tilt} gives
\[
                  \|\Psi_s\|_{C^{k+1}}\le e^{-9a\Lambda}.
\]
In the coordinates $(x,y)$ the equations for $F,q$
are therefore \eqref{e:slab-null} for the first three
rows and $q_s=-cq$, with $X=q\partial_x$ and errors
bounded by $e^{-5a\Lambda}$ through $k+1$ derivatives.
This follows from \eqref{e:slab-errors} including the
cost of a derivative of $O$ in the moving brackets.
The same bound through $k$ derivatives holds for
the errors in \eqref{e:slab-constraints}. In fact
the extra scalar and longitudinal constraint terms
use transverse derivatives of the mixed fields or
products containing a mixed field, as in the terminal
calculation of Theorem~\ref{t:harmonic-slab}.

We check the moving boundary. On $I^+$,
$q\asymp q(s,x_0,\beta_0)$ since
$\partial_z\log q=q_x/(c-zd)$ is bounded on the
central line. The length of $I^+$ is thus comparable
to this value of $q$. At fixed $x$ on the same line
\begin{equation}\label{e:long-z}
                        z_s=cz-d+O(e^{-4a\Lambda}).
\end{equation}
For the proof keep $y=\beta_0$ fixed in the
straightened coordinates. Write $E$ for errors
of size $O(e^{-4a\Lambda})$. Here
$[\partial_s,X]=(-c+E)X$ by the bound on $1/q$.
Use $\rho,w$ of \eqref{e:segment-ode}, so
$X\log\rho=d$, $Xw=\rho$ and $(\rho,w)=(1,0)$
at $x_0$. Since $Xz=c-zd\asymp1$ we have
$\rho\asymp1$ and $w_z\asymp1$. In particular
$1-|\cos\theta_*|\gtrsim1$ by the zero average
of $w$, and \eqref{e:anchor} continues the centre
using just the margin in $I^+$.

Put $e=z_s-cz+d$ and $c_0=c(s,x_0,\beta_0)$.
Differentiating the three spatial equations at
fixed $x$ and using the area equations gives
\[
      (\log\rho)_s=c_0-c+E,\qquad
            w_s=c_0 w+E,\qquad X(\rho e)=E .
\]
Indeed $X((\log\rho)_s+c)=E$, $X(w_s-c_0w)=E$
and $Xe=-de+E$, with bounded integration length.
At fixed $z$ the derivative of $w$ is therefore
\[
   c_0 w+\sqrt{1-z^2}\,\partial_z(\rho\sqrt{1-z^2})
                     -\frac{e(x_0)}{c-zd}+E .
\]
Its average in $\dd z/(\pi\sqrt{1-z^2})$ vanishes,
as do those of the first two terms. Thus $e(x_0)=E$,
which proves \eqref{e:long-z} throughout $I^+$.

At $z=1+\Delta$, $\Delta=e^{-\delta\Lambda/4}$,
the end thus moves to the left with speed at least
$q(1+c_*\Delta)$ for some $c_*>0$. Indeed its
signed speed is $q(d-cz+\Delta')/(c-zd)$ up to
the small error. The other end moves to the right
with the same lower bound. The change in $q$ across
the $y$ box is $O(e^{-\delta\Lambda})$. Its sides
retreat faster than the speed in $y$ since
$D_i y=B_i\partial_\beta y$ and the time derivative
of $y$ is bounded by $C|\Psi_s|$. Thus
\eqref{e:long-tube} retreats strictly faster than
light and contains each fixed label of a later
section on all the preceding ones.

\subsection{Matching from the last section}

Fix any $s_f$ in the interval under consideration.
Take the $y$ box at $s_f$ throughout this calculation.
We claim that on $I^+(s)$ the exact fit exists with
terminal equality and error at most
\begin{equation}\label{e:long-backward}
                e^{-3a\Lambda(s)}\quad\text{in } C^k(x,y).
\end{equation}
The estimate uses the interval length only through
\begin{equation}\label{e:long-cost}
       \int_{s_0}^{s'}(1+M)\,\dd s
                         \le 2\sqrt\epsilon\,\Lambda(s')
                    \qquad (s'\le s_f).
\end{equation}
On the enlarged region $|\mathsf P|+|\mathsf R|
\le C(1+M)$ by the spatial derivative bounds of
\eqref{e:long-assume} and the two margins in
\eqref{e:long-tube}.

For detail solve for the differences, backwards
from zero. In these equations extend the known
coefficients and errors in $x$ to the line. Keep
their value bounds up to fixed factors, and keep
first derivatives of $c,d,q$ bounded. This can be
done by a finite reflection at each end matching
derivatives through $k+1$, interpolating to the
constant end value over a fixed fraction of the
interval length. For the first derivative use the
difference from that end value in the cutoff term.
Only spatial derivatives of the extensions occur.
Each further fixed derivative costs at most a
factor $C_k e^{C_k(s-s_0)}$ beyond the bounds in
the interval, since its length is comparable to $q$.
The difference equations on the line are obtained
by extension after subtraction, so no equation is
required of the extended background outside the
interval.

For the area differences use the two speeds
$\pm(q+\delta q)$, writing $\delta q$ for the
difference of the speeds with sign $+$. The
undifferentiated couplings are bounded, including
$\delta q\,\partial_x f_\sigma$. For the other
three fields \eqref{e:slab-null} gives couplings
of size $C(1+M)$ on their differences after
dropping the skew action of the connection.
The extra inputs from the area differences use
at most one spatial derivative of the background.
Thus in both calculations the backward propagator
from $s'$ costs at most $e^{C\sqrt\epsilon\,\Lambda(s')}$
by \eqref{e:long-cost}, first assuming the
differences small in $C^1$.

For the derivatives again take increasing total
order and then increasing number of $y$ derivatives.
A single $x$ derivative of the speed costs a bounded
rate and a single $y$ derivative uses an earlier
norm of the differentiated field. At highest
order on the speed itself use the same bounded
coupling in the area calculation, and the already
estimated area differences in the shear calculation.
Every other input is an error or contains a difference
already estimated, with cost at most
\[
                C_k e^{C_k(\eta a\Lambda+s-s_0)}
\]
from the background and the extensions. This also
bounds products with lower derivatives of differences,
under the bound one through order $k$. At each
induction step the decay coefficient in the source
therefore decreases by at most
$C_k(\eta a+\sqrt\epsilon)$, allowing also the time
integral since $\Lambda'\ge1$. Choose $\eta$ and
then $\epsilon$ so the total loss is less than $2a$.
This proves \eqref{e:long-backward} and backward
continuation. Positivity of $\widehat f_\pm$ gives
the vacuum family by \eqref{e:slab-constraints}
and the coframe construction there.

The fit extends back to the first section $s=0$.
At $s_0$ its differences from the earlier fit,
identifying $y$ with $\beta$, are at most
$e^{-2aL}$ through $k$ derivatives by
\eqref{e:long-backward} and the change of labels.
Extend these differences from the interval at
$s_0$, which has length bounded below. Apply
the same backward calculation on the earlier strip
of Theorem~\ref{t:fixed-area} with its matched
solution for background. Its area coefficients have
bounded derivatives and its shears in $s$ units
are $O(1/h)$. Thus the entire cost at each order
is at most $e^{C_k/h}$ on the fixed time interval,
by \eqref{e:fixed-area-reference}. Positivity of
the area rates follows there from their lower
bound of order $h$. This proves the entry assertion.

\subsection{Estimates on the fitted cone}

We give the bounds needed from the exact solution.
For now suppress hats. On the moving interval
$f_\pm$ are bounded above and below by their
initial extremal values by the area equations.
The sides retreat faster than the characteristics
by the margin in \eqref{e:long-z} and
\eqref{e:long-backward}. We also have uniform
$C^k(x,y)$ bounds on $c,d,q$ for arbitrarily long
times.

To check this last assertion introduce $\rho,\xi$
by \eqref{e:fixed-area-coordinates}, using $c,d,q$
for $g,b,G$ and normalizing at $s=s_0,x=x_0$.
Then $\mu_0=\rho/q$ is independent of $s$. With
$\tau=-\log\rho$, the inverse function
$s=s(\tau,\xi,y)$ satisfies
\[
    s_{\tau\tau}=e^{-2\tau}s_{\xi\xi},\qquad
           s_\tau-\sigma e^{-\tau}s_\xi=1/f_\sigma .
\]
The two null derivatives satisfy a transport pair
with coupling half their difference towards each
other. The same is true after differentiation in
$(\xi,y)$, giving uniform bounds through order $k$.
On the initial graph use the values $1/f_\sigma$
and the transport equations to solve successively
for derivatives transverse to the graph. This uses
only the bounded data through $k$ derivatives for
$f_\pm,q$ since the graph is uniformly spacelike.

For clarity, through order $k-1$ in $(\xi,y)$ one has
$e^{-\tau}s_\xi=O((1+|\tau|)e^{-\tau})$ by integration
of $s_\tau$. Writing $A=s_\tau$, $B=e^{-\tau}s_\xi$, use
\[
         A_\tau=e^{-\tau}B_\xi,\qquad
         B_\tau=e^{-\tau}A_\xi-B
\]
to get this decay for derivatives of $A,B$ up to
total order $k$ containing at least one $\tau$
derivative. The derivatives of $\tau$ at fixed
$s$ in $(\xi,y)$ have at most polynomial growth
in $s-s_0$ by the implicit equation and the lower
bound for $A$. Hence derivatives of $f_\pm$ in
these variables at fixed $s$ are bounded. Finally
$\xi_s=-d\rho$ at fixed $(x,y)$ has an integrable
right hand side through these derivatives, since
$\rho\le C e^{-c_*(s-s_0)}$. Differentiating this
ordinary equation proves the assertion in $(x,y)$,
using also $q=\rho/\mu_0$.

The exact segment through $(x_0,\beta_0)$ on the
central line is contained in $I^+$ at every time.
Indeed the equations for $z$ and \eqref{e:anchor}
give a change at most $e^{-2a\Lambda}$ in $z$
on passing to the fit. Their coefficients in the
rescaled interval of length comparable to one
are bounded, as is the inverse derivative of the
anchoring equation. The exact segment is given by
$\xi-\rho z=\xi_c$ with constant $\xi_c$, by the
exact version of \eqref{e:long-z}. In particular
its two ends are characteristic.

Return to hats. In the exact solution one has
\begin{equation}\label{e:long-S}
 (\partial_s+\sigma\widehat\nabla_x)\widehat S_\sigma
    =\tfrac12\widehat f_{-\sigma}
                      (\widehat S_{-\sigma}-\widehat S_\sigma).
\end{equation}
So the corresponding maximum $\widehat M$ is
nonincreasing. By \eqref{e:long-backward} and
the small displacement of the ends,
$|\widehat M-M|\le e^{-a\Lambda}$.
This gives the asserted upper bound for $M$ and
improves the area assumptions by taking $s_f$
arbitrary, using the uniform bounds for the inverse
of $\Psi$.

For each original label $w=(x,\beta)$ in the final
region set
\[
              H(s_f,w)=\int_{s_0}^{s_f}\kappa(s,w)\,\dd s .
\]
We claim
\begin{equation}\label{e:long-gain}
       \Lambda(s_f)\le C_1\big(L+H(s_f,w)\big),
            \qquad b_*L+H(s_f,w)\ge 20a\Lambda(s_f).
\end{equation}
First use $w=(x_0,\beta_0)$. On the exact segment
the graph of each $s$ section has bounded variation
in $\tau$, by $q\tau_x=-d$ in the fitted variables.
The value $\tau_c(s)$ at $x_0$ increases with
derivative bounded above and below. Between the
initial and final graphs use flat $\tau$ sections
and \eqref{e:long-integral}. Explicitly, outside
intervals of bounded length at the two ends,
$\sqrt2\widehat M(s)\le m(\tau_c(s)-C)$ for a
fixed $C$, by monotonicity of the maximum on
flat sections. The end intervals cost $O(L)$
in the integral of the square. Along $x_0$ the
increase in \eqref{e:long-pressure} between the
flat sections is bounded by its total increase
from $s_0$ to $s_f$, hence by
\[
                  C+\int_{s_0}^{s_f}\widehat\kappa(s,x_0,\beta_0)\,
                                                             \dd s .
\]
Here and below we identify the central $y$ with
$\beta_0$. The constraints and \eqref{e:long-backward}
give $|\kappa-\widehat\kappa|+
|\alpha_3-\widehat\alpha_3|\le e^{-2a\Lambda}$
on that line. We obtain
$\Lambda\le C(L+H)$ at the centre, absorbing
$s_f-s_0\le\epsilon\Lambda$.

For other fixed labels replace the fields at each
time by their values on $y=\beta_0$ at the same $x$.
The cost per unit time is $O(e^{-\delta\Lambda/2})$
by the transverse width and \eqref{e:long-assume}.
In the fit the integral of $\widehat\kappa$ changes
by at most $C L$ between $x_0$ and $x$. Indeed at
either end its primitive $-\log\widehat N$ has
oscillation at most $C L$ on $I^+$ since
$|\widehat\alpha_3|\le C L$ by the constraints
and the length is comparable to $\widehat q$.
This gives $\Lambda\le C(L+H)$ with an enlarged
constant, using also $H\ge-C\epsilon\Lambda$ since
$\kappa\ge-C$ by \eqref{e:slab-constraints}.
Taking the convex combination of
$H\ge\Lambda/C_1-L$ and $H\ge-C\epsilon\Lambda$
with weights $b_*/2,1-b_*/2$ gives the second
bound of \eqref{e:long-gain}. We can fix $a/b_*$
sufficiently small independently of $\theta$.

\subsection{Longitudinal derivatives and ordinary derivatives}

Introduce the scalar function $K$ by
\[
     K(s_0)=C_* L,\qquad K'=\nu(1+M^2-K).
\]
Take $C_*$ large and $\nu>0$ sufficiently small
compared with the lower bound for $c$. By monotonicity
of $\widehat M$ and the comparison with $M$, at every
time
\begin{equation}\label{e:long-K}
       1+M^2\le 2K,\qquad K\le C L,\qquad
                     \int_{s_0}^s K(l)\,\dd l\le C\Lambda(s).
\end{equation}
We will use the two different derivative estimates
\begin{equation}\label{e:long-two}
       |W|\le C K,\qquad |X W|\le C K^2,\qquad
                      \|W\|_{C^k}\le e^{\delta\Lambda/20}.
\end{equation}

For the first two we can work in the exact fit up
to an arbitrary $s_f$. Omit hats for this calculation.
We have $|\mathsf P|+|\mathsf R|\le C\sqrt K$
on $I^+$ by the width estimate and
\eqref{e:long-backward}. Integrate for $\mathsf Q_x$
in \eqref{e:slab-null} to obtain $|\mathsf Q_x|\le C K$.
Apply $\nabla_x$ to \eqref{e:long-S}. The mixing
of the two differentiated rows still does not increase
their maximum. The commutator \eqref{e:slab-commute}
gives damping $c$ and input at most $C K^{3/2}$.
Since $K'\ge-\nu K$, the initial bounds
\eqref{e:long-first} thus give
\[
  |\nabla_x(\mathsf P,\mathsf R)|+|X(\mathsf P,\mathsf R)|
                                           \le C K^{3/2}.
\]
One more application of $X$ to the connection equation
gives damping $2c$ on $X\mathsf Q_x$ with input
$C K^2$. Now use \eqref{e:slab-constraints} for
the same value and derivative bounds on
$\kappa,\alpha_3$ as for $\mathsf Q_x$. These
prove the first two estimates in \eqref{e:long-two}
on returning to the full fields. Indeed in the
straightened labels $X=q\partial_x$, and the
constraints and \eqref{e:long-backward} allow
one derivative in the comparison. For the Fermi
brackets include the derivatives of $O$, bounded
by \eqref{e:long-assume}.

For ordinary derivatives use the actual equations
\eqref{e:slab-null} pulled back by $\Psi$. Through
order $k$ their errors are exponentially small,
also in the last row. Differentiate the shear and
connection rows together in the order used for
\eqref{e:long-backward}. At highest order the skew
action drops out and the remaining homogeneous rate
is at most $C_k(1+M)$, by the uniform derivative
bounds for the area variables. Products with
earlier derivatives are integrated successively.
By \eqref{e:long-cost} and \eqref{e:long-first}
this gives through order $k$ a bound
\[
                     \exp(C_k/h+C_k\sqrt\epsilon\,\Lambda).
\]
The same bound with an enlarged constant follows
from the last row of \eqref{e:slab-null} since
the trace pair has bounded homogeneous coefficients.
The transformation back to the Fermi frame uses
one additional derivative of $O$, already bounded.
Choosing $\epsilon$ sufficiently small gives the
last estimate in \eqref{e:long-two}. This improves
the first ordinary derivative assumption on $W,D$
since $D$ is given by $O,q,p,X_\perp$.

\subsection{A high derivative estimate in the original labels}

The component $p$ of the third direction can have a
nonzero limit. There is no small upper bound of
order $e^{-a\Lambda}$ for this component in the
argument. We use the exact subtraction defining
$B_i$ in \eqref{e:long-tilt} to retain the small
coefficient of a transverse derivative. This avoids
differentiating a sequence of changes of spatial
labels.

Use the original $(x,\beta)$ and take the sum of
the squared $L^2$ norms in coordinate volume on
\eqref{e:long-tube} of the following fields,
$|\alpha|\le n$, writing $E_n$ for its square root,
\[
     \partial^\alpha W,\qquad
       \frac{K}{q}\partial^\alpha D^x,\qquad
        K\partial^\alpha O,\qquad
       e^{2\delta\Lambda}\partial^\alpha(B_i,p).
\]
We claim
\begin{equation}\label{e:long-high}
              E_n'\le (C K+C_n) E_n+e^{C_n\delta\Lambda},
\end{equation}
with the coefficient of $K$ independent of $n$.

Use \eqref{e:sym} with the boundary just checked.
The logarithmic derivatives of the weights cost
at most $C K$ by \eqref{e:long-K} and
\eqref{e:long-tilt}. A single derivative on a
principal coefficient costs $C_n$ because the
first derivatives of $D$ are bounded. For all
the derivatives on that coefficient the three
top terms in the commutator with $D_i$ are
\[
  (\partial^\alpha D_i^x)XW/q,\qquad
  (\partial^\alpha B_i)\partial_\beta W,\qquad
           D_i^x(\partial^\alpha p)\partial_\beta W .
\]
The first term costs $C K$ by the second bound
in \eqref{e:long-two}. The other two are bounded
by the weighted energies since
$|\partial_\beta W|\le e^{\delta\Lambda/10}$.
The reaction terms in the $W,D^x,O$ equations cost
at most $C K$ at top order by $|D^x|\le C q$ and
$|W|\le C K$. In \eqref{e:long-tilt}, every top
coupling into the last two weighted fields from
the first three retains a factor $B_i$ or $v$.
Both have size at most $C e^{-6a\Lambda}$. This
pays for the weights and divisions by $q$, also
when differentiating $q=O_{3i}D_i^x$ in the
denominator.

Here are details for interpolation on the thin
domains. They have uniform interior cones up to
radius $r=c_*e^{-\delta\Lambda}$, since
$\Psi-y$ is small in $C^1$ and the length of
$I^+$ is much larger than $r$. Thus all ordinary
interpolation estimates used in
\eqref{e:fixed-area-estimate} hold with a loss at
most $C_n r^{-C_n}$. For instance for $2<i<n$,
at a point $w$ and $0<l\le r$ one has
\[
 |\partial^i u(w)|\le C_n\left(
    l^{2-i}\|u\|_{C^2}+l^{n-i}\mathcal M(|\partial^n u|)(w)
                                                         \right),
\]
where $\mathcal M$ is the maximal function on
$\RR^3$ after extension by zero. Average Taylor's
formula for $\partial^i u(w)$ from points in a
ball of radius comparable to $l$ in the cone,
using a smooth averaging kernel. Integration by
parts gives the first term. At each fraction of
the distance to $w$ the average in the remainder
is bounded by the indicated maximal function.
Optimizing $l$ and using the $L^2$ maximal inequality
gives the stated interpolation with power
$(i-2)/(n-2)$ and integrability twice its reciprocal.
For a supremum bound one can use instead
$l^{n-i-3/2}\|\partial^n u\|_2$ in the remainder
when $n-i>3/2$, by integrating the Taylor weight.

Expand the remaining products, including those
obtained by differentiating $1/q$. The total
derivative order is at most $n+1$, no single
order exceeding $n-1$. Hence the powers of
$E_n$ from interpolation sum to less than one.
All weights, divisions by $q$ and $C^2$ norms
cost at most $e^{C_n\delta\Lambda}$, taking
$\epsilon\ll\delta$. Young's inequality gives
\eqref{e:long-high}.

By \eqref{e:long-high}, \eqref{e:long-K} and
\eqref{e:long-high-start},
\[
  \log(1+E_n)\le
   C\gamma(n+1)\theta L
            +\big(C_2+C_n(\delta+\epsilon)\big)\Lambda+O_n(1/h).
\]
At entry the divisions defining $p$ and the
products defining $B_i$ satisfy this same bound
by ordinary interpolation. To estimate $C^J$ use
the supremum interpolation above with power at
most $(J+2)/(n-4)$, allowing $e^{C_n\delta\Lambda}$
for the low norms and the domain. Recover
$D^\beta=B+pD^x$ by the product rule. Choose
$\gamma$ sufficiently small before $\theta$,
which is possible since $a/\theta$ is fixed.
Then choose $n$ large, $\delta$ small depending
on $n$, and $\epsilon$ small last. This improves
the last bound of \eqref{e:long-assume}, for one
fixed finite initial order.

\subsection{Contraction and the last section}

It remains to close the bounds on the mixed fields.
At a fixed label use \eqref{e:plane-eq} with $\chi=I$.
The rates on $X_\perp,\alpha_\perp,r,\zeta$ are
bounded above by
\[
                         -\kappa+C\sqrt K ,
\]
since the two eigenvalues on $r$ are those of
$-P$ in \eqref{e:transverse}. The rate $2l$ on
$Z$ satisfies the same bound by $\kappa\ge-C$.
So does the matrix $lI-H$ in the $v$ equation,
with $H$ here the transverse block of the velocity.

Integrate first for $X_\perp,Z$, next for
$\alpha_\perp,r,\zeta$, then for $v$. In the
intermediate rows use $Z$ already estimated in
the terms containing $Zv$. In the last row
$(O k' O^t)_{\perp3}$ uses the transverse inputs
\eqref{e:slab-vinputs} and products with
$\alpha_\perp,r,\zeta,Z$, by the mixed Ricci
calculation there. In particular it needs no
derivative of $v$. Thus through order $k+2$,
\begin{equation}\label{e:long-mixed}
  |\partial^{\le k+2}(V,X_\perp)(s,w)|
    \le \exp\left(-5b_* L-H(s,w)
                    +C_k(\eta a+\sqrt\epsilon)\Lambda(s)\right).
\end{equation}
Indeed keep $e^{-H(s,w)}$ in every transport
integral, including the one with the stronger
damping for $Z$. The remaining exponential in
each homogeneous propagator costs at most
$C\sqrt\epsilon\,\Lambda(s)$ in the exponent
by \eqref{e:long-K} and Cauchy--Schwarz. In the
induction on ordinary derivatives every differentiated
coefficient and every other factor in the spatial
inputs costs at most $e^{C_k\eta a\Lambda}$ by
the weak bound in \eqref{e:long-assume}, allowing
one more derivative for the rotation of the brackets.
This gives \eqref{e:long-mixed} by adding the
costs in the finite induction, absorbing powers
of $1+s-s_0$.

Use \eqref{e:long-gain} and take $\eta$ and
$\epsilon$ small as above. The right side of
\eqref{e:long-mixed} is at most $e^{-10a\Lambda}$.
Integration of the rotation equation and
\eqref{e:long-tilt} now improves the remaining
bounds for $O-I,p$ in \eqref{e:long-assume}.
This completes the continuation argument. On
each finite interval the spatial margins are
positive and the inverse frame remains bounded
by \eqref{e:transport}, so Section~\ref{s:local}
applies. The intervals and the labels $\Psi$
depend continuously on the solution by their
ordinary equations and \eqref{e:anchor}.

At a finite $s_1$, $M(s_1)\le M(s)+e^{-aL/2}$
for all preceding times by \eqref{e:long-S}.
Averaging the square gives the terminal bound.
If the interval is infinite, take a sequence of
fits with $s_f$ tending to infinity. On
$y=\beta_0$ their data at $s_0$ have a convergent
subsequence through order $k-1$ by
\eqref{e:long-backward}. The limit gives an exact
solution on every finite part of the central
cone by the characteristic equations and the same
bounds. Its segment remains inside $I^+$, and its
maximum differs from $M$ by at most $e^{-a\Lambda}$.
On flat sections the convergence of the current
magnitudes to a common speed $v$ follows from
\eqref{e:odd-damping} and the cone energy, before
the restriction to a pole in Theorem~\ref{t:odd-speed}.
Thus $\sqrt2 M\to v$ and the duration inequality
gives the stated lower bound. The exact reading
is $\cos(\pi v)$. The error in the reading tends
to zero by \eqref{e:long-backward}, the centring
equation and unitarity. Indeed the coefficients of
the interval transport are bounded by $C L$ and
their first spatial derivatives by $e^{\delta\Lambda/5}$,
so the small change of the interval costs $o(1)$.

Finally consider the count on the common interval
$s_f-s_0\le\epsilon L$. At any fixed centre use
one fit of \eqref{e:long-fit} also for all nearby
centres at $s_f$. This is possible since the
terminal equality holds on a neighbourhood of
the entire segment. The actual reading there
equals the initial reading of that fit at the same
$(x,y)$ by Proposition~\ref{p:segment}. The
coordinate $y$ at $s_f$ differs from $\beta$
by $O(e^{-4aL})$ through $k$ derivatives. At the
initial section the unitary transport in the fit
differs from the earlier one by an exponentially
small amount through two derivatives including
the centre variables, by the entry assertion and
the endpoint estimates of Theorem~\ref{t:fixed-area}.

These local identities give uniform $C^2$ closeness
of the scalar readings, so each of the smaller
disks in Proposition~\ref{p:shear-count} retains
an interior minimum with positive Hessian. Its
value is exactly $-1$. To see this use the local
identity at that minimum. The two real components
of the initial transport in \eqref{e:shear-components}
still have invertible differential on the disk
near the zero, with the polynomial margins there.
Their squared length is $(1+\mathcal J)/2$, whose
stationarity therefore forces both components to
vanish. Uniqueness near each simple minimum and
the implicit function theorem give the circles.
This proves Theorem~\ref{t:long-cone} and the count.
\section{A return to the shear reversal}\label{s:shear-return}

We now give two conditions for returning to the same
class of Cauchy data at a much smaller scale. One
concerns the spectrum on the entering segment. The
other asks that the new direction cross the curve
of minima. The regularity in this result stays fixed
under iteration.

Use labels $(x,\eta,\zeta)$ on $[-2,2]\times[-1,1]^2$,
and write $\beta=(\eta,\zeta)$. We specify an observation
in an orthonormal spatial frame with a positive lapse.
Let $\rho_*=1/20$. At scale $h$ require the following
estimates with a fixed number $m$ of ordinary derivatives,
\begin{equation}\label{e:return-entry}
 \begin{aligned}
   P_0=\tfrac12(-r+iQ)
      &=e^{i\varphi}(h x+i h^{3/2}\eta+h^2p_2x^2)
                                   +O(h^{5/2-\rho_*}),\\
   k&=\diag(-r/2,r/2-u,r/2-1)+O(h^{3-\rho_*}),\\
   B&=\diag(Q,0,0)+O(h^{3-\rho_*}),\qquad A=O(h^{3-\rho_*}),\\
   c&=u+O(h^{4-\rho_*}),\qquad d=O(h^{4-\rho_*}),\\
   D_3&=h^2(\partial_x+O(h^5)),\qquad
      D_\perp=O(h^4),\qquad D_\perp^x=O(h^{9/2}).
 \end{aligned}
\end{equation}
Here $u=|P_0|^2$, $\varphi,p_2$ are constant with
$|p_2|\le h^{-\rho_*}$, and $B$ is the bracket matrix
of \eqref{e:B}. In addition take
\begin{equation}\label{e:return-top}
 \begin{gathered}
       |\partial\log N|\le h^{-2},\qquad
       \|(W,D)\|_{H^n}+\|D^{-1}\|_\infty+
            \|\alpha,\alpha^{-1}\|_\infty\le h^{-R}
 \end{gathered}
\end{equation}
for fixed $n>m$ and $R$, with a constant normalization
allowed for the harmonic density $\alpha$. One can take
the constants in the $O$ bounds to be one. The observations
in Theorem~\ref{t:second-shear} give these estimates
for small $h$ and large $R$. For the transverse vectors
use \eqref{e:horizontal-small}, with the third label
on the cover as in Corollary~\ref{c:slab-circles}.
The lapse derivative follows by integrating the trace
equation for $\log N$ with \eqref{e:second-close}.

Use harmonic time $t$ from the observation and write
$s=h^2t$. Keep the same moving plane throughout, using
\eqref{e:common-rotation} with $\iota=3$ from $t=0$.
As in Corollary~\ref{c:slab-circles}, the fitted family
from Theorem~\ref{t:harmonic-slab} has at least
$c_* h^{-1}\log(1/h)$ simple minima of value $-1$
on $\zeta=0$. One can take either sign of $\eta$,
with its modulus in $[\eta_0,2\eta_0]$ for sufficiently
small fixed $\eta_0>0$. One can also take the phase
parameter $\lambda$ in a fixed interval arbitrarily
close to either endpoint of $(-1,1)$. Indeed $F$ in
\eqref{e:shear-actions} is real analytic there and
$F'(0)\ne0$, so we can take any closed subinterval
with $|F'|$ bounded below, decreasing $\eta_0$ if
necessary. The proof of \eqref{e:shear-reading}
applies on that interval. The initial straightening
of $D_3$ costs $O(h^5)$ in the labels. The change at
the fitting time costs $O(h^4)$ as before. The errors
in \eqref{e:return-entry} after these changes are
within those allowed in \eqref{e:second-expansion},
\eqref{e:second-shear}. In particular we use the
change of sign of the reading at the end of the
calculation there. For the centres and their
differentials below use the labels of the fitted
family, transported along the normals.

At one of these minima take the entering profile
of the fitted solution and make the Ernst step
of Section~\ref{s:odd-speeds} to a positive pole.
The target chart before the step can be chosen
freely. Put
\[
               s_{\min}=\inf_{\|b\|=1}\|T(K)b\|
\]
for the jump of the transformed solution at that
centre. We will first assume
\begin{equation}\label{e:return-spectrum}
                      s_{\min}\ge e^{-\sigma_0/h^2}.
\end{equation}

\begin{theorem}\label{t:shear-return}
There are fixed orders $m,n$, a fixed $R$ and
$\epsilon,\sigma_0,\sigma_1>0$ for which the
following holds for small $h$. Under
\eqref{e:return-entry}--\eqref{e:return-spectrum}
the actual simple minimum near the chosen one
continues on $\zeta=0$ from the fixed section
$s_0$ of Theorem~\ref{t:long-cone} to a section
$s_*$ where, at the current minimum,
\begin{equation}\label{e:return-stop}
                   s_*-s_0=\tfrac14\epsilon\Lambda_*,
                       \qquad \Lambda_*=\Lambda(s_*).
\end{equation}
Use \eqref{e:long-aperture} at its fixed spatial
label $w_*$. In $s$ units put
\[
        \Pi=\int_0^{s_*}\kappa(s,w_*)\,\dd s,
               \qquad g_*=c(s_*,w_*).
\]
Then $\Pi\asymp\Lambda_*$, $g_*\asymp1$. The vacuum
solution continues near this label up to
\begin{equation}\label{e:return-final}
                       s_f=s_*+20\Pi/g_* .
\end{equation}
By then the fastest contracting direction has passed
from the original third axis to its transverse plane,
up to $o(1)$ in Fermi transport.

For the second condition use the labels $y$ of
\eqref{e:long-fit} at $s_*$. Let $L_*$ be the tangent
line in $y$ to the projection of the curve of actual
minima. Let $Y$ be the unit combination of $X_1,X_2$
corresponding to the smaller eigenvalue of the
transverse velocity block there. This eigenvalue is
simple. Suppose
\begin{equation}\label{e:return-projection}
           \operatorname{dist}(Y^y,L_*)\ge
                      e^{-\sigma_1\Lambda_*}\|X_\perp^y\|.
\end{equation}
At $s_f$ there is then a new observation satisfying
\eqref{e:return-entry}, \eqref{e:return-top} with the
same orders and constants, on a box about $w_*$ at
a scale $\bar h$ satisfying
\begin{equation}\label{e:return-size}
                  |\log(1/\bar h)-\Pi/3|\le\Pi/100 .
\end{equation}
The new third axis agrees to $o(1)$ with the new
direction of fastest contraction.
\end{theorem}

The first condition can use an exponentially small
singular value. The projection test only uses the
solution at a regular section. The proof will keep
track of the full contraction before that section,
since an upper bound on transverse lengths alone
would not determine the new scale.

\subsection{Keeping the original order}

We give the regularity details first. The spatial
charts in \eqref{e:long-fit} will only be used to
fixed low orders. The top norm stays in the
original labels and Fermi frame of the observation
until the final rescaling. In particular we can
allow a derivative of a coordinate change or a
rotation in a low order comparison.

It suffices to propagate $(W,D)$ in $H^n$. Indeed
on a regular section in the normal labels
\[
   \partial\ell=D^{-1}A,\qquad
   \gamma=N^2D^{-1}D^{-t},\qquad K_{\rm g}=ND^{-1}kD^{-t}.
\]
Thus $\ell$ has one further spatial derivative
and the geometric data belong to $H^n$. At a finite
continuation time with bounded $H^n$ norm and bounded
inverse frame, \eqref{e:transport} also bounds $\ell$
in value. The equations give limits in $H^{n-1}$
on compact interior boxes. Weak compactness and
exhaustion give the same $H^n$ bound on the whole
limiting open section, with the constraints and
frame identities preserved by the interior convergence.

We explain the restart up to the retreating faces.
The sections used for the energies are Lipschitz
domains, given by boxes and changes of labels with
bounded first derivatives and inverses at each
fixed finite stage. Extend $(W,D,\ell)$ in $H^n$
to a neighbourhood of the closed section, keeping
$D$ invertible. No uniform extension bound is needed.
Solve \eqref{e:sym} together with the time equations
for $D,\ell$ in \eqref{e:transport} locally by the
symmetric Cauchy theorem \cite{Kato}.
Also solve the reduced Einstein equations in wave
coordinates with the extended geometric data,
initial lapse $N$ and zero initial shift, imposing
the wave gauge initially \cite{Cauchy}. Transport
the spatial labels and frame in this second solution.
The cones agree initially, so for a short time the
faces retreat strictly faster than light for both
solutions. For faces determined by the segment
below one can use the first solution to continue
them, by the strict spatial margin and
$\partial_\theta I>0$ in \eqref{e:anchor}.
Propagation of the wave gauge from the constrained
open section gives a vacuum solution throughout
this region, irrespective of the extension outside.
Uniqueness in Section~\ref{s:local} at a fixed lower
order identifies its fields with the $H^n$ solution.
This applies also at the first section.

To justify the top order energies one can mollify
the differentiated equations on slightly smaller
retreating boxes. The commutator
of the mollifier with $a\partial_i$ tends to zero
in $L^2$ on $L^2$ inputs for $C^1$ coefficients,
by the uniform bound from integration by parts and
density. This argument uses the constraints of the
vacuum fields before mollification.

Fix for instance $j=50$ for the output in
Theorem~\ref{t:long-cone}. Take $m$ large enough
for the initial bounds in the first logarithmic
interval and for the energy \eqref{e:slab-weak}
with the low orders in that theorem. This choice
can precede $\gamma,\theta,n$ in the proofs of
Sections~\ref{s:harmonic-slab}--\ref{s:long-cone}.
Indeed $k_0$ there can be fixed first, and the
increase of order after $\theta$ uses only polynomial
initial bounds at higher orders. Let $\nu>0$ be
arbitrarily small after $m$. We may take the
constants in those proofs so that on the last
region of \eqref{e:long-tube}, at any time $s$
in the continuation interval, the following hold.
Write $\Pi(s,w)=\int_0^s\kappa(l,w)\,\dd l$ at a
fixed label, with the fields in $s$ units. We have
\begin{equation}\label{e:return-budget}
 \begin{aligned}
       c_1\Lambda(s)&\le\Pi(s,w)\le C_1\Lambda(s),\\
   |\partial^{\le j}(V,X_\perp)(s,w)|
                         &\le e^{-(1-\nu)\Pi(s,w)},\\
        |D^{-1}(s,w)|&\le e^{(1+\nu)\Pi(s,w)} .
 \end{aligned}
\end{equation}
Moreover in the original labels and Fermi frame
\begin{equation}\label{e:return-high}
 \log(1+\|(W,D,O)\|_{H^n})
    \le C\gamma(n+1)\theta h^{-2}
               +(C_2+C_n(\delta+\epsilon))\Lambda(s)+o(h^{-2})
\end{equation}
with $C,C_2$ independent of $n$. Here $\delta$ is
the width exponent of \eqref{e:long-tube}. We can
take $c_1$ a fixed multiple of $\theta$.

For the first line of \eqref{e:return-budget},
the contraction up to $s=\theta$ is
$(1+O(\theta)+O(h))\theta h^{-2}$ by
\eqref{e:slab-long}. On $[\theta,s_0]$ the rate
is between $-C/h$ and $C h^{-2}$ by
\eqref{e:fixed-area-reference}. Use
\eqref{e:long-gain} and \eqref{e:long-two} for the
rest. To obtain the next two lines, keep
$e^{-\Pi(s,w)}$ in the transport as in
\eqref{e:long-mixed}. On the first interval the
fields $V,X_\perp$ with the required ordinary
derivatives have bounds
\[
        C h^{-C}\exp\big(-(1-C_j\gamma)t\big)
\]
by the bounds on $V_\nu,Y$ in the proof of
\eqref{e:slab-match}, where the weight denoted by
$\nu$ there is $1-\gamma$. On $[\theta,s_0]$
the excess over $-\kappa$ in the rates in that
transport costs $O(1/h)$ in the exponent.
Indeed the shears are $O(1/h)$, and for the
$Z$ row use $\kappa\ge-C/h$. Derivatives of the
remaining factors cost $e^{C_j/h}$ by
\eqref{e:fixed-area-reference} and the comparison.
Now use the induction of \eqref{e:long-mixed}
from $s_0$, this time starting with the full
previous contraction. For the inverse use
\eqref{e:transport}. The largest eigenvalue of $k$
has upper bound $C h$ in the original $t$ units
up to $s_0$, and $C\sqrt K$ in $s$ units thereafter.
These give \eqref{e:return-budget} on decreasing
$\gamma,\theta$ and the loss coefficients in
\eqref{e:long-mixed}.

We justify the top estimate without a change of
labels. On the first logarithmic interval, ordinary
differentiation of the symmetric equations gives
polynomial bounds through $H^n$ by the low order
bounds and the product estimate. In the argument
of \eqref{e:fixed-area-high} take the last degree
$p=n$. The commuted equations and their harmonic
measure are unchanged by the initial straightening
of $D_3$. Thus one can use that straightening for
the low order estimates and take all the energies
of words in the original chart. The top words
$Y^n(W,O)$ and $Y^{n-1}V_\nu$
use no extra derivative in the initial norm, since
$O(0)=I$. The top coefficients $Y^n Y_i$ obey the
same type of estimate in $L^2$, by the differentiated
slot equation there with input $Y^n(k,O)$. Indeed
the slots use only the rotated velocity, and the
term with all $n$ derivatives on it multiplies an
undifferentiated vector coefficient. Use the
$L^2$ bounds at the last two orders in expanding
ordinary derivatives. Indeed the products have
total differentiated order at most $n$ and at most
one order above $n-2$. For the others use the two
embeddings in \eqref{e:slab-weak}. The inverse
matrices in $\partial=Y^{-1}Y$ cost at most
$C h^{-C} e^{2\gamma t}$ each, with at most $2n$
of them after differentiating the inverses.
Changing from harmonic to coordinate volume costs
only a power of $h^{-1}$. This proves the bound
$C_n h^{-C_n}e^{C\gamma(n+1)\theta h^{-2}}$ in
$H^n$ for $W,D,O$ at $s=\theta$.

From this point use \eqref{e:long-high} in the
original labels, including the equations for $O,p$
there. For $\theta\le s\le s_0$ take $K=C h^{-2}$
and the constant weight $e^{2\delta/h^2}$ in the
last two rows of that energy. The low order changes
of labels and of the Fermi frame made at $s=\theta$
have bounded derivatives through all the orders
needed in its coefficients. In fact $p=O(h^4)$ and
$O-I=o(1)$ through these orders, using the first
interval and then the integrable bounds on $v$
and $p'$ in \eqref{e:long-tilt}. Thus
$|X W|\le C h^{-4}$, $|\partial D|\le C$ and
$|\partial_\beta W|\le e^{C/h}$ in the original
labels by \eqref{e:fixed-area-reference}. Also
$|B_i|+|v|$ in \eqref{e:long-tilt} is exponentially
small in $h^{-2}$ by the moving frame estimates.
These are the bounds required for \eqref{e:long-high}
on the fixed interval.

Continue the same moving plane at $s_0$. Equivalently
in the low order proof of Theorem~\ref{t:long-cone}
start with the rotation already found at $s_0$
in the comparison frame. It differs from the identity
by an exponentially small amount in $h^{-2}$ by
the transport improvement in Section~\ref{s:fixed-area}.
In the original labels and frame $p,O-I$ have instead
the small bounds just given at $s=\theta$, with
exponentially small subsequent changes. The proof
of \eqref{e:long-high} uses only bounded low
derivatives of these two fields, since all top
couplings in \eqref{e:long-tilt} retain $B_i$ or $v$.
For the low estimates recovered from interpolation,
one can keep the top energy in the original labels.
Indeed in either frame the commuted equations and
the moving brackets up to the prescribed low orders
only need the weak bound for the original $W,D,O,p$,
by the product rule. After the changes at $s=\theta$
this first gives the \emph{unweighted} weak bounds,
allowing a fixed extra derivative in the interpolation
for the brackets and the new label coefficients.
For the new transverse columns use
$(D^\beta)'=-\cG(k)D^\beta$ in $t$ units. Their
initial $C^J$ norm is at most $e^{-\lambda}$,
and the upper rate is $C h$ as in the transport
following \eqref{e:fixed-area-weak}. With unweighted
loss $\delta'\lambda$ on the derivatives of $k$,
successive integration costs at most
$C_J\delta'\lambda+O_J(1/h)$ in the exponent.
This gives \eqref{e:fixed-area-weak} also with the
weight $e^{\lambda/4}$ on those columns.
The constants of interpolation
on the thin regions are as before by the bounded
$C^1$ changes of coordinates. This proves
\eqref{e:return-high} and closes the estimates
through $s$ with only the top order $n$ in
\eqref{e:return-top}.

In particular we can make the right side of
\eqref{e:return-high} less than $\nu n\Pi(s,w)$.
With $m$ and then $\nu$ fixed, choose the loss
in \eqref{e:fixed-area-weak} and the parameter
$\eta$ of \eqref{e:long-assume} sufficiently small.
This can precede the choice of $\gamma$ and then
$\theta$, since $a/\theta$ in \eqref{e:long-gain}
and $c_1/\theta$ are fixed. In particular require
$\eta a+\gamma\theta\ll c_1\nu$.
The order $n$ can now be taken arbitrarily large.
Indeed the cost
$C_2\Lambda$ divided by $n\Pi$ then becomes small,
and we take $\delta$ small depending on $n$, then
$\epsilon$ small, with $\sqrt\epsilon\ll\delta\ll c_1\nu$.
The two tolerances $\sigma_0,\sigma_1$ may be
decreased after this choice. The polynomial
initial exponent $R$ affects only the lower order
costs here. The first logarithmic time can be taken
large enough for any fixed $R$ as in
\eqref{e:slab-weak}. In making this choice one
can use a separate retreat speed on
$[0,A_0\log(1/h)]$. Its cost in the labels is
$O_{A_0}(h^2\log(1/h))$, leaving the choice of
$\theta$ independent of $A_0$ and $R$ since after
that time the symmetrizer in \eqref{e:slab-harmonic}
need only give rate below $\gamma/8$.
The initial estimates used
after this time still have the same leading bounds
for sufficiently small $h$.

\subsection{Reaching speed one at the minimum}

Continue the actual minimum from $s_0$ for as long as
$s-s_0\le\epsilon\Lambda(s)/4$ at its current label.
We explain both this continuation and the use of
\eqref{e:return-spectrum}. In the time test for
Theorem~\ref{t:long-cone} one follows a fixed label
back to $s_0$. By \eqref{e:long-S} and the comparison,
$(l-s_0)/\Lambda(l)$ for $s_0\le l\le s$ is at most
twice $(s-s_0)/\Lambda(s)$ on each such interval.
Indeed the integrated square of a nonincreasing
function has nonincreasing average, and the error
in $M$ is exponentially small. There is therefore
a strict margin in the time test throughout the
continuation.

At each current minimum the fit on its segment has
the same reading on a neighbourhood at that time.
Its initial profile differs through the prescribed
derivatives from the first fit by at most
$e^{-a/h^2}$, reducing $a$ if necessary. The minimum
stays within $e^{-a/(2h^2)}$ of the chosen one and
its two transverse Hessian eigenvalues have inverse
polynomial bounds. This follows from the last
argument of Theorem~\ref{t:long-cone}, using the
two initial components in \eqref{e:shear-components}.
All first and second derivatives of these initial
components in the labels have polynomial upper bounds
by the segment equations and unitarity. The same
holds for the first derivative of the zero curve.

For use with \eqref{e:return-spectrum} we record
the size of the initial data in area coordinates.
The rate $c-|d|$ in $s$ units is at least a fixed
multiple of $h$. The coordinate changes in
\eqref{e:fixed-area-coordinates} and their initial
inverses thus cost at most fixed powers of $h^{-1}$
through the required orders. In passing to a
triangular gauge we can fix the unimodular coframe
at the centre up to an orthogonal matrix. The
remaining choice of a target translation and
dilation does not affect the two currents. The
coframe and inverse along the initial line have
bounds $e^{C/h}$, since the symmetric part in
$q\partial_x E_0=\mathsf V E_0$ is $O(1/h)$ and
the other part is skew. Ordinary derivatives
through order $i$ have bounds $e^{C_i/h}$ by
successive differentiation. Triangularization,
the Ernst step, and the half transports defining
the jump thus cost at most $e^{C_i/h}$ through
these orders, also on the spacelike graph of the
initial data. The estimate includes a variation
of the data.

For derivatives in the cone centre $\xi_c$ and
in $y$, keep the support of the jump fixed.
On the entering graph take $\xi(x_{\rm in})=\xi_c$,
$t_{\rm in}=\rho(x_{\rm in})$ and use
\[
       z=\frac{\xi-\xi_c+t_{\rm in} w/2}{\rho},\qquad
                    z_x=\frac{c-zd}{q}\gtrsim h
                    \quad (|z|\le1).
\]
This positive dilation of the spectral variable
preserves the singular values by unitary equivalence.
In $\arccos z$ the inverse square root in the
generator cancels against the Jacobian. The unitary
transport starts at $\arccos(w/2)$ and ends at
$0$ or $\pi$. From that end to the centre line
the characteristic transport is a real rotation
as in \eqref{e:widom-exterior}, so the same jump
formula holds on the graph. Thus the estimates follow by
differentiating on each half interval, including
in the coordinates $\sqrt{2-|w|}$ at the outer
ends. The same normalization replaces $\tau$ by
$\tau+\log t_{\rm in}$ in \eqref{e:small-angle-time}.

Consequently the lower bound in
\eqref{e:return-spectrum} persists with a factor
$1/2$ on the fit at any current minimum. Use the
same target normalization for both fits. The centre
is $\xi-\rho\cos\theta_*$ at entry, with the
variation bounds of \eqref{e:anchor} as in
Theorem~\ref{t:fixed-area}. Thus the supremum
change in the symbol, which bounds the change
in Toeplitz operator norm, is at most
$e^{C/h-a/(2h^2)}$.
We choose $\sigma_0$ sufficiently small after
$\epsilon$. This argument applies also to nearby
centres at distance at most $e^{-C\sigma_0/h^2}$
for a sufficiently large fixed $C$, in the domain
of the fitted family.

On each such fit use the area coordinate $t_a=e^{-\tau}$
normalized at the entering centre. The area clock at a
fixed label satisfies $\tau_s=c$. For $s-s_0\ge
\epsilon h^{-2}/8$, the segment on that section
has $\tau\ge c_2\epsilon h^{-2}$ for a fixed $c_2>0$.
Its coordinates $\xi$ differ from the centre by
at most $e^{-\tau}$. Thus Proposition~\ref{p:small-angle-time}
applies to the transformed solution at every point
there. The centre matrix $P$ of \eqref{e:small-angle-data}
vanishes at the minimum, and its derivatives are at
most $e^{C_i/h}$. In particular the transformed
currents are exponentially small in $\epsilon h^{-2}$
on the segment, so the physical $M$ is bounded by
two there. The same estimate holds on all the earlier
sections of this fit above the indicated lower time.
By the comparison it also bounds the actual $M$ there,
allowing an arbitrarily small increase.

It follows that at each current minimum
\[
            \Lambda(s)\le C h^{-4}+C(s-s_0)
\]
with an absolute bound on the second coefficient.
Thus \eqref{e:return-stop} must be reached in finite
time. For clarity, a continuation ending earlier
has uniform positive spatial margins for fixed $h$,
by \eqref{e:long-tube} and the last bound. On bounded
intervals the estimates of Theorem~\ref{t:long-cone}
give bounded fields and inverse frame on these
neighbourhoods. Taking a limit point of the centres
and applying local continuation and the implicit
function theorem at its simple minimum extends the
branch. This proves the assertion about $s_*$.
It also gives $K(s_*)\le C$ with $C$ independent
of $\epsilon$, by the equation for $K$ and the
bounded speed on the last half of the interval
in \eqref{e:return-stop}.

\subsection{The comparison near speed one}

Use the fit at $s_*$. In this calculation $q_*=q(s_*,w_*)$
and $r_*=\exp(-\delta\Lambda_*)$. We have
\begin{equation}\label{e:return-aperture}
    e^{-C\epsilon\Lambda_*}\le q_*\le e^{-c_3\epsilon\Lambda_*},
     \qquad |\widehat d(s_*)|\le C(1+s_*)q_* .
\end{equation}
These follow from the area equations and the inverse
clock calculation in the proof of Theorem~\ref{t:long-cone}.
Use scaled labels
\[
          z=(x-x_*)/q_*,\qquad b=(y-y_*)/r_*,
                  \qquad w_*=(x_*,y_*) ,
\]
keeping the straightening at $s_*$ fixed, and write
$v=g_*(s-s_*)$ for time. In this subsection measure
all fields in $v$ units. Thus $0\le v\le20\Pi$.
Our comparison region can start on the full segment
with an extra margin comparable to
$\Delta_*=\exp(-\delta\Lambda_*/4)$ in $z$,
and with $|b|_\infty\le1/2$.

For the exact family use the same initial $x$
to normalize $\rho,\xi$ for every $y$. Let
$\xi_c$ be the centre of its segment at $y=y_*$.
Continue the family on the characteristic strip
\eqref{e:fixed-area-strip} with
\[
                   a_\pm=\xi_c\pm c_5 q_*\Delta_*
\]
for a sufficiently small fixed $c_5>0$. In fact
$(\xi\pm\rho)_x=(\widehat c\pm\widehat d)\rho/\widehat q
\asymp1$ in $s$ units
from $s_0$ onwards. The two unextended ends at
$s_*$ have $\xi+\rho=\xi_c$ and $\xi-\rho=\xi_c$,
respectively. The extra length in $x$ covers this
strip for all the stated $b$, since the variation
in $\xi\pm\rho$ across the parameters is
$O(r_*)=o(q_*\Delta_*)$ by the inverse clock bounds.
The area estimates and the maximum principle
\eqref{e:long-S} continue the exact solution on
every finite part of the strip. On the central
line the anchored segment keeps $x_*$ inside it
by \eqref{e:anchor} and conservation of the centre.
Thus a fixed fraction of the added length on
either side of $x_*$ persists, also for the nearby
parameters by the same derivative bounds. In
particular the limit of $\xi$ at fixed labels
used below is defined on an open box.

Denote the fields of this family by $W^0,D^0$,
setting the transverse optical vectors equal to zero.
In the old order
of the axes the only nonzero row of $D^0$ is the
third. Use the triangular axes of the solution
before transforming it to the positive pole, called
$A,B$ in Theorem~\ref{t:second-shear}. Choose the
Fermi frame of comparison to agree with these axes
at $v=0$. The same initial rotation is made in the
full solution. At that time its third axis is $X$
and the last row agrees exactly with the one in
the fit. The change in the other fields satisfies
\begin{equation}\label{e:return-initial-gap}
           \|(W-W^0,D-D^0)(0)\|_{C^{25}(z,b)}
                                        \le e^{-(1-C\nu)\Pi}.
\end{equation}
Indeed use \eqref{e:return-budget} for the transverse
rows and the mixed fields. The constraints
\eqref{e:slab-constraints} recover the trace pair
with errors bounded by products involving these
fields or their derivatives. Also $\Pi(s_*,w)$
differs from $\Pi$ by $O(1)$ on this box. For the
longitudinal oscillation of the lapse at $s_*$
use $|\alpha_3|\le C K(s_*)$ on $I^+$. For its
transverse variation use $\partial_\beta\log N$
from integrating $\partial_\beta\kappa$, bounded
by $e^{\delta\Lambda_*/4}$ by \eqref{e:long-two}.
In this last estimate the cost before $s_0$ is
at most $e^{C/h}$ by the fit and the constraints
with $c-|d|\gtrsim h$ in $s$ units. The entering
lapse has the bound in \eqref{e:return-top}.
We give the rotation bounds below, including
the cost of the spatial derivatives in transforming
the brackets.

We record the estimates for $W^0,D^0$ on the part
of the exact evolution reached from this box.
All the area formulas in this paragraph refer to
$s$ units. There is a constant $c_4>0$ such that
with $\chi=e^{-c_4\epsilon\Lambda_*}$ the transformed
currents in triangular coordinates satisfy
\begin{equation}\label{e:return-weak-current}
 \begin{aligned}
        \|U_{\rm E},R_{\rm E}\|_{C^{25}(z,b)}
                                         &\le\chi,\\
        \|R_{\rm E}\|_{C^{25}(z,b)}&\le\chi e^{-v/2}.
 \end{aligned}
\end{equation}
Here E denotes the solution at the positive pole.
For detail, the initial cone coordinates of all
points used are within $C(q_*+r_*)$ of the chosen
centre in $(\xi,y)$, by the area bounds. The same
holds for their future coordinate limits. In
\eqref{e:small-angle-time} the powers of $A/s_{\min}$
cost at most $e^{C_j\sigma_0/h^2+C_j/h}$.
Also $|P|=O((q_*+r_*)e^{C/h})$ and
$\tau=O(\Lambda_*)$. The rotation in that formula
has this same type of derivative bound in $\xi,y$.
Indeed $G(\tau,\infty)$ is triangular with positive
diagonal. Thus the orthogonal factor is found by
triangularizing $B t_a^{-P/2}(\id+O_1)^{-1}$.
The matrix and its inverse have the stated bounds
by \eqref{e:small-angle-holder} and
$\tau|P|=o(1)$. The same estimates for time
derivatives of the currents follow from the
Gowdy equations. For derivatives in $z,b$ each
positive order introduces at least one factor
$q_*$ or $r_*$, with at most polynomial losses
in $1+s$ in the coordinate derivatives by the
inverse clock calculation. Finally the rate
$\tau_v$ is within $O(\chi)$ of one throughout.
Indeed $c/g_*$ differs from one at $v=0$ by
$O(q_*+r_*)$ and $c_s=-X d-d^2$ costs a polynomial
in $1+s$ times the exponentially decreasing $q$.
This gives \eqref{e:return-weak-current} on taking
$\sigma_0$ sufficiently small.

In the triangular axes the physical solution has
$(V,W,X,Y)=(1-V_{\rm E},-Y_{\rm E},-X_{\rm E},-W_{\rm E})$
in area coordinates. The rotation rate of those
axes relative to Fermi transport is bounded in
the same norms by $C\chi e^{-v/2}$, using $d$
as well in changing from area to harmonic time.
The rotation at $s_*$ from the moving plane to
these axes has derivatives through order $26$
bounded by $e^{C_j\delta\Lambda_*}$ in the
unscaled labels. To see this, fix the triangular
coframe at $x_*$ by the entering chart. The rotation
there is obtained by triangularizing the physical
coframe transported to $s_*$. One can equivalently
follow the angular equation along this line from
the entering section. We give the estimate since
the undifferentiated angle may turn many times.

At fixed $x$ the angular equation has right hand
side a linear combination of the entries of the
shear after rotation, by triangularity of the
coframe. Thus its angle derivative costs at most
$C|\widehat{\mathsf P}|$. The integral of this
coefficient up to $s_*$ is at most
$C/h+C\sqrt\epsilon\,\Lambda_*$ by
\eqref{e:long-cost}. The derivatives of its
coefficients cost at most $e^{C_j/h}$ on the fixed
interval and $e^{C_j\delta\Lambda_*}$ on the rest
by \eqref{e:long-two} and the fit. Induction on the
derivatives gives the stated bound since
$\sqrt\epsilon\ll\delta$. In the $z$ direction the
first two derivatives at $s_*$ are even bounded
by a fixed constant. Use the transformation of
$\mathsf Q_x$ under rotation, $q\asymp q_*$,
and the bounds $|\mathsf Q_x|+|X\mathsf Q_x|\le C$
from $K(s_*)\le C$, together with
\eqref{e:return-weak-current} in the triangular
gauge. This proves the rotation bounds needed in
\eqref{e:return-initial-gap}.

In the $v$ units the comparison Fermi fields now
satisfy, writing $W_B$ for the flat state with
$k=\diag(0,-1,0)$,
\begin{equation}\label{e:return-flat}
  \|W^0-W_B\|_{C^{22}}\le C\chi,\qquad
  |D^0|\le C e^{-(1-C\chi)v},\qquad
  \|\partial D^0\|_{C^{21}}\le C\chi e^{-v/2}.
\end{equation}
For $W^0$ use \eqref{e:slab-constraints} and the
triangular fields in Section~\ref{s:reductions},
including the rotation just estimated and its
spatial derivative. For $D^0$ the coefficient is
$q/(q_*g_*)$ in $z$ for the third row. Its positive
derivatives are small by the area bounds, using
polynomial growth of derivatives of $\log q$.
The constant $c_4$ in $\chi$ can be decreased
in these estimates.

We claim on a smaller region extending at least
$c\Delta_*$ on each side of $z=0$ and a fixed
distance in $b$ at $v=20\Pi$ that
\begin{equation}\label{e:return-flat-gap}
      \|(W-W^0,D-D^0)\|_{C^{16}(z,b)}
                                    \le e^{-(1-C\nu)\Pi}.
\end{equation}
First use the causal energy \eqref{e:sym} up to
$v_0=\delta\Lambda_*$. Follow the two sides of
the reference strip separately at each $b$, adding
inward speed $e^{-\Pi/2}$ there and on the parameter
faces. The slopes of the characteristic sides in
$b$ are $O(r_*/q_*)$ by implicit differentiation.
They stay bounded for the displaced sides as well
by \eqref{e:return-flat}. Hence this retreat covers
also the flux from the transverse velocities and
retains a fixed fraction of the margin since the
derivative of the reference speed is integrably
small. For the rest of the interval use the
symmetric equations of \eqref{e:slab-harmonic},
permuting the axes and choosing the constant
rate at the flat state below $\nu$. The additional
retreat now costs at most
$C_\nu e^{-v_0/2}+C_\nu\Pi e^{-\Pi/2}=o(\Delta_*)$
by \eqref{e:return-flat}. Both systems apply to
the reference fields, since setting the transverse
vectors to zero gives solutions of all the frame
equations and constraints.

In detail let $E$ be the $H^{20}$ norm of the
differences using the relevant constant inner
products. Under $E\le e^{-3\Pi/4}$ the first
growth rate is bounded. The second is at most
\[
                    2\nu+C_\nu e^{-v/2}.
\]
Indeed the linear reactions on the difference
of the optical vectors at the flat state have
nonpositive rates, with input bounded by
$C|D^0|\,|W-W^0|$. The terms from positive
derivatives of the reference and deviations from
the flat state cost $C_\nu\chi$ by
\eqref{e:return-flat}. Products of differences
and the principal commutator on the differences
cost at most $C_\nu e^{C\delta\Lambda_*}E$ in
the rate, by interpolation as in
\eqref{e:long-high}. This also gives the pointwise
bounds needed for the retreat. Integrating and
embedding costs at most $C\nu\Pi$ in the exponent
in addition to \eqref{e:return-initial-gap},
since $\delta\ll c_1\nu$. This proves
\eqref{e:return-flat-gap} and continuation to
\eqref{e:return-final}.

We need two further features of this comparison.
All derivative estimates through order $15$ in
\eqref{e:return-flat-gap} hold also in the unscaled
labels, allowing an enlarged constant in $C\nu\Pi$.
The original Fermi frame and labels obey, on the
same regions,
\begin{equation}\label{e:return-original}
 \begin{gathered}
     |W|\le C,\qquad |\partial D|\le C e^{-v/2}
                                  + e^{-\Pi/2},\\
    |(\partial_x+p_*\partial_\beta)W|\le C/q_*,
        \qquad |\partial_\beta W|\le e^{C\delta\Lambda_*},
 \end{gathered}
\end{equation}
where $p_*=p(s_*,x,\beta)$ is frozen in these
labels. For $D$ the reference row in the original
frame uses only the original third direction at
$s_*$, whose derivatives are bounded. The subsequent
rotation into triangular axes is within the
transverse plane. Thus for its contribution to
$D$ one only differentiates that third direction,
the coefficient $q/g_*$ and the frozen tilt.
For the brackets use the first two $z$ derivatives
of the initial rotation just bounded, and the
ordinary derivatives of the rotation for the
transverse terms. The change from the fitting
labels to the original ones has bounded low
derivatives, and the frozen combination in
\eqref{e:return-original} differentiates at fixed
$y$. This gives \eqref{e:return-original}.

Consequently the top order $H^n$ of $(W,D)$ at
$s_f$ in the original frame and labels still has
logarithm at most
\begin{equation}\label{e:return-high-final}
                    C\nu n\Pi+C'\Pi+C_n\delta\Lambda_* .
\end{equation}
Indeed repeat \eqref{e:long-high} with $K=1$,
constant denominator $q_*$ in the second row,
and $B_i=D_i^\beta-p_* D_i^x$. Use a constant
weight $e^{C_*\delta\Lambda_*}$ on $B_i,p_*$ with
$C_*$ larger than the constant in the last
estimate of \eqref{e:return-original}. The tilt
is fixed and $B_i$ evolves by the homogeneous
column equation, remaining exponentially small
by \eqref{e:return-flat-gap}. The commutator with
all derivatives on the coefficients again costs
a bounded rate by \eqref{e:return-original}.
Terms with one derivative on $D$ now give an
integrable rate $C_n(e^{-v/2}+e^{-\Pi/2})$.
The remaining interpolation terms cost at most
the energy norm plus $e^{C_n\delta\Lambda_*}$,
including the change of the spatial margins.
At $v=0$ the incoming norm has logarithm at most
$\nu n\Pi$. Forming the weighted fields, including
$p_*=(OD)_3^\beta/(OD)_3^x$ there, costs at most
a further $C_n\delta\Lambda_*$ in the logarithm.
Indeed products of total order at most $n$ cost at
most one power of the incoming norm by the same
interpolation, with $q^{-1}\le e^{C\epsilon\Lambda_*}$.
This proves \eqref{e:return-high-final} with $C$
absolute and $C'$ independent of $n$.

On an interior box about $w_*$ we obtain in the
original frame and labels
\begin{equation}\label{e:return-algebraic}
               \|(W,D)\|_{C^{m+15}}\le e^{C_m\nu\Pi},
\end{equation}
with $C_m$ independent of $n,\nu$. Indeed take a
fixed fraction of the final margins $q_*\Delta_*$
and $r_*$ in $x,y$. Fix $A>2C+4$ with $C$ from
\eqref{e:return-high-final}. Each point then
has a ball of radius $l=e^{-A\nu\Pi}$ inside
the comparison region by \eqref{e:return-aperture}
and the bounded first derivatives of the change
of labels. The Taylor estimate in the proof of
\eqref{e:long-high}, now using the value bound,
gives for $u=(W,D)$ and $i\le m+15$
\[
     |\partial^i u|\le C_n\big(
       l^{-i}\|u\|_\infty+l^{n-i-3/2}\|u\|_{H^n}\big).
\]
The first norm is bounded by \eqref{e:return-flat}--%
\eqref{e:return-original}. Take $n\ge2(m+17)$
with $\nu n\ge C'+1$ and $C_n\delta\le c_1\nu$
in \eqref{e:return-high-final}. The second term
in parentheses is then at most one. The first
gives \eqref{e:return-algebraic} for small $h$.

\subsection{The new direction}

Use the triangular axes of the comparison solution
at $s_f$, in the order $A,\xi,B$, and apply the same
rotation to the actual Fermi axes. Take the new
lapse to be the lapse for the clock $s$ divided by
$\widehat c(s_f)$ in those units. Use bars for fields
after these changes. For now make the exact rotation
and lapse change at low orders. Their coefficients
have derivatives through order $14$ bounded by
$e^{C\nu\Pi}$ in the original labels. Put
\[
        P_1=\tfrac12(-r_1+i Q_1),\qquad
                 (r_1,Q_1)=(V_{\rm E},W_{\rm E})\big|_{s_f}.
\]
At $w_*$ we have
\begin{equation}\label{e:return-differential}
 \begin{aligned}
     |P_1|&\le e^{-6\Pi},\\
      \partial^2\mathcal J(s_*)&=
           4\pi^2(\partial P_1)^t\partial P_1+O(e^{-6\Pi}),
 \end{aligned}
\end{equation}
using the two real components for the differential.
Indeed in the fit the reading at fixed labels is
$-\cos(\pi\|P\|_{\op})$ for the matrix of
\eqref{e:small-angle-data} at the corresponding
cone centre. Its coordinate $\xi_c$ is the limit
of $\xi$ at the label since $|\xi-\xi_c|\le
e^{-\tau}$ on the anchored segment. The difference
at $s_f$ with derivatives is bounded by a polynomial
in $1+s_f$ times $e^{-\tau}$ by integrating
$\xi_s=-d e^{-\tau}$ in the fit. Now apply
\eqref{e:small-angle-time} at $v=20\Pi$ and use
terminal equality at $s_*$ for the reading.
Both functions use the same labels.

The two transverse rows at the new observation
satisfy, in unscaled labels through $12$ derivatives,
\begin{equation}\label{e:return-small-rows}
          |\bar D_\perp|\le e^{-(2-C\nu)\Pi},
               \qquad |\bar D_3|\le e^{-(1-C\nu)\Pi}.
\end{equation}
The last bound follows from \eqref{e:return-flat-gap}.
For the first keep the final rotation fixed in
time in the Fermi equations. The row in the $B$
direction of the comparison vanishes identically.
The mixed entries with this direction in its
velocity are bounded by $e^{C\nu\Pi}e^{-v/2}$,
also through these derivatives, by
\eqref{e:return-weak-current} and the integral of
the angular rate from $v$ to $20\Pi$. Thus in
the other two rows of \eqref{e:transport} we have
damping at least $1-C\chi$ and input at most
\[
            e^{-(1-C\nu)\Pi}e^{-v/2}+e^{-(2-C\nu)\Pi}.
\]
Integration gives \eqref{e:return-small-rows}.
For derivatives use successively the same
integrals, with a factor at most $e^{C\nu\Pi}$
per differentiated coefficient.

We now use \eqref{e:return-projection}. At $s_*$
the eigenvector for the smaller eigenvalue is
within $C\chi$ of the $B$ axis by
\eqref{e:return-flat}. In the $y$ columns of
\eqref{e:transport} the initial third entry
vanishes. At $s_f$ the $B$ component before
normalization therefore differs from its initial
one by at most $C(1+\Pi)\chi$ times the initial
norm of the two columns. Indeed the constant
coefficient at $W_B$ has zero row there and
nonpositive rates elsewhere. The rotation to the
final triangular axes costs $O(\chi)$ as well.
The clock and lapse changes are bounded above and
below. Thus for $\sigma_1$ sufficiently small
compared with $c_4\epsilon$, \eqref{e:return-projection}
gives
\[
    \operatorname{dist}(\bar D_3^y,L_*)\ge
        c e^{-\sigma_1\Lambda_*}\|X_\perp^y\|
                                     \ge e^{-(1+C\nu)\Pi}.
\]
The last bound uses the inverse frame estimate in
\eqref{e:return-budget} on the $y$ covectors,
taking $\sigma_1\ll c_1\nu$. The distance to the
full tangent line in $(x,y)$ is at least the
projected distance. Hence by the polynomial lower
bounds for the nonzero Hessian eigenvalues and
\eqref{e:return-differential},
\begin{equation}\label{e:return-new-h}
     e^{-(1+C\nu)\Pi}\le
             \bar h^3:=|\bar D_3 P_1(w_*)|
                                   \le e^{-(1-C\nu)\Pi}.
\end{equation}
Here the Hessian error in \eqref{e:return-differential}
is multiplied by $|\bar D_3|^2$. The upper bound
uses also the derivative estimates for the currents.

\subsection{The smaller observation}

The triangular fields give in these axes, with
$u_1=|P_1|^2$,
\begin{equation}\label{e:return-new-fields}
 \begin{aligned}
   \bar k&=\diag(-r_1/2,r_1/2-u_1,r_1/2-1)
                                      +O(e^{-(1-C\nu)\Pi}),\\
   \bar B&=\diag(Q_1,0,0)+O(e^{-(1-C\nu)\Pi}),\qquad
   \bar A=O(e^{-(1-C\nu)\Pi}).
 \end{aligned}
\end{equation}
The formulas follow as in \eqref{e:second-shear},
now with \eqref{e:return-flat-gap}. Indeed all terms
from $R_{\rm E}$ and from the departure from an
area section are $O(e^{-6\Pi})$ through $12$
derivatives. The change of lapse in $\bar A$ uses
one optical derivative, bounded by
\eqref{e:return-small-rows}. These estimates are
in the original spatial labels.

Write $Z=\bar D_3/\bar h^3$, $\omega=ZP_1(w_*)$,
so $|\omega|=1$. Choose constant vectors $E_1,E_2$
such that at $w_*$
\[
              E_1P_1=i\omega,\qquad
                        E_2P_1=0,\qquad |E_2|=1 .
\]
These and the inverse of the basis $(Z,E_1,E_2)$
there cost at most $e^{C\nu\Pi}$ by
\eqref{e:return-differential} and
\eqref{e:return-new-h}. Take the flow of $Z$ for
length $\bar h\,\bar x$ from
\[
             w_*+\bar h^{3/2}(\bar\eta E_1+\bar\zeta E_2).
\]
It stays well inside the last box since
$q_*\Delta_*$ and $r_*$ are much larger than
$\bar h e^{C\nu\Pi}$. The map and its inverse
before the two scalings have derivatives through
order $12$ bounded by $e^{C\nu\Pi}$ by the equation
of the flow on this short interval. In these labels
$\bar D_3=\bar h^2\partial_{\bar x}$ and
\[
       P_1=\omega\big(\bar h\bar x+i\bar h^{3/2}\bar\eta
                           +\bar h^2 p_2\bar x^2\big)
                          +O(\bar h^{5/2} e^{C\nu\Pi}),
                \qquad |p_2|\le e^{C\nu\Pi}
\]
by Taylor expansion. In particular
\begin{equation}\label{e:return-second}
  p_2=\tfrac12\bar\omega Z^2 P_1(w_*),\qquad
        2\Re p_2=Z\log|\bar D_3 P_1|(w_*).
\end{equation}
For $\bar D_\perp$ the loss in the $\bar x$
coefficient is bounded by $\bar h^{-1}e^{C\nu\Pi}$
and in the remaining coefficients by
$\bar h^{-3/2}e^{C\nu\Pi}$. Thus
\eqref{e:return-small-rows} suffices in all three.

For the area rates the improved errors in
\eqref{e:return-entry} follow from the constraints.
In the scalar constraint of \eqref{e:constraints}
the displayed diagonal terms of \eqref{e:return-new-fields}
give $-Q_1^2/2$ on both sides. The linear difference
at the flat state is $-2(\bar c-u_1)$ and the
remaining algebraic errors are
$O(\bar h^4 e^{C\nu\Pi})$ on the rescaled box.
The derivative of the divergence costs
$O(\bar h^6 e^{C\nu\Pi})$ by the unscaled bounds,
since the displayed bracket has zero contraction.
In the third momentum constraint the constant
velocity gives the divergence $\bar d$, and a
diagonal velocity with the sole displayed bracket
gives no additional term. Here
$\partial\bar c=O(\bar h e^{C\nu\Pi})$ in the
original labels by \eqref{e:return-new-fields}
and $|P_1|=O(\bar h)$, while derivatives of the
mixed velocities are $O(\bar h^3 e^{C\nu\Pi})$.
The left side of the momentum constraint therefore
costs $O(\bar h^4 e^{C\nu\Pi})$. These estimates
hold through nine derivatives in the scaled
labels. Each positive derivative brings a factor
at most $\bar h e^{C\nu\Pi}$ when applied to the
unscaled fields.

We finish by specifying the actual rotation and
chart to preserve the top order. Use Taylor
polynomials of degree ten at the centre for the
change of frame from the original Fermi axes and
for the factor multiplying the lapse. Project the
matrix back to the orthogonal group by polar
decomposition. Use the Taylor polynomial of the
flow map of the same degree before the scalings.
All three are regular on the smaller box, with
the same jets through degree ten at the centre.
Use the corresponding polynomial for $P_1$.
This leaves the estimates through degree eight
at the centre unchanged, including the derivative
in the bracket transformation. For higher orders
and the Taylor remainders use \eqref{e:return-algebraic}.
In more detail, after the polynomial changes but
before the two scalings, derivatives through $m+1$
of all these fields cost at most $e^{C_m\nu\Pi}$.
A derivative of order $i$ after scaling therefore
costs at most $\bar h^i e^{C_m\nu\Pi}$, with an
extra factor at worst $\bar h^{-3/2}$ for vector
coefficients. Thus orders $i\ge9$ and the
remainders from order eight have size at most
$\bar h^{15/2} e^{C_m\nu\Pi}$, sufficient even
for the error in the third vector. This proves
\eqref{e:return-entry} through $m$ derivatives
by taking $\nu$ small.

At a change of harmonic time we prescribe the
new initial lapse $\bar N=L N$ on the section.
For a change of axes $\bar e_i=O_{ia}e_a$ the
new fields, before pulling back by the label map,
are
\[
 \begin{aligned}
   \bar D&=LOD,\qquad \bar k=LOkO^t,\qquad
   \bar A=LO(A+D\log L),\\
   \bar c_{ijm}
     &=L O_{mb}\big(O_{ia}O_{jd}c_{adb}
                +O_{ia}D_a O_{jb}-O_{ja}D_a O_{ib}\big).
 \end{aligned}
\]
The density pulls back from $\alpha/L$. In particular
the derivatives in these formulas fall on the smooth
changes just constructed. The physical data still
satisfy the constraints.

Finally the same changes through order $n+1$
cost at most fixed powers of $\bar h^{-1}$
since the maps were made from polynomials of
fixed degree with the stated derivative and
inverse bounds. The ordinary product and chain
rules with \eqref{e:return-high-final} give a
polynomial $H^n$ bound with exponent independent
of the entering $R$. The inverse frame costs a
fixed power as well by \eqref{e:return-budget}
and bounded velocity through the final comparison.
The lapse gradient in the original labels costs
at most $e^{C\nu\Pi}$ by integration of the trace,
so the required bound follows on rescaling.
For the harmonic density use the lapse change
and the label Jacobian, or use the determinant
of the optical frame and the small oscillation
of the new lapse on the box. Taking a single
large $R$ proves \eqref{e:return-top}. This
finishes Theorem~\ref{t:shear-return}.

\subsection{The other two directions at a return}

The second diagonal bracket at the new observation
measures the component of the bracket of the two
former transverse directions along the former axis.
It is much smaller than the general error in
\eqref{e:return-new-fields}.

\begin{proposition}\label{p:return-plane}
With the fixed orders chosen sufficiently large
in Theorem~\ref{t:shear-return}, the new observation
can also be required to satisfy
\begin{equation}\label{e:return-plane}
             \bar B_{22}=O(\bar h^{6-\rho_*}),\qquad
                            \bar V=O(\bar h^{60-\rho_*}).
\end{equation}
For two nonzero constants $d_1,d_2$ we have, in
the new labels,
\begin{equation}\label{e:return-rows}
 \begin{aligned}
    d_1^{-1}\bar D_1
     &=\partial_{\bar\zeta}
       +O(\bar h^{1/2-\rho_*})\partial_{\bar x}
       +O(\bar h^{1-\rho_*})\partial_{\bar\beta},\\
    d_2^{-1}\bar D_2
     &=\partial_{\bar\eta}
       +O(\bar h^{1/2-\rho_*})\partial_{\bar x}
       +O(\bar h^{1-\rho_*})\partial_{\bar\beta},\\
   \bar h^{a_i+\rho_*}&\le |d_i|\le\bar h^{a_i-\rho_*},
                  \qquad a_1=123/2,\quad a_2=117/2 .
 \end{aligned}
\end{equation}
The bounds are through the same $m$ derivatives
as \eqref{e:return-entry}.
\end{proposition}

\begin{proof}
Keep the order $A,\xi,B$ from $s_*$ onwards and
use the rotation \eqref{e:common-rotation} with
$\iota=3$ in this order, starting in the same
triangular axes as before. For the fitted solution
this gives exactly the triangular axes throughout.
Indeed its first two optical rows point along the
fixed $A$ and $x$ directions and have no mutual
rotation. This verification can be made with the
two fibre vectors of the Gowdy metric before
setting them to zero on the labels.

The actual rotation differs from the comparison
rotation by $O(e^{-(1-C\nu)\Pi})$ through the
required low derivatives. Use \eqref{e:return-flat-gap}
and the variation equation
\eqref{e:segment-rotation}. The off-diagonal block has
self coefficient $lI-H\le(-1+C\chi)I$, with $H$
the new transverse velocity. The remaining homogeneous
couplings cost $C\chi$, first assuming the difference
bounded by $\chi$. Their integral is small. Differentiate
in increasing order as before, allowing $e^{C\nu\Pi}$
per coefficient. This proves the assertion, and
\eqref{e:return-flat-gap} still holds in the moving
frames through one fewer derivatives, including the
change in the brackets.

Use the $v$ units of \eqref{e:return-flat} until
changing lapse at the end. Write $E=e^{-\Pi}$
and allow a factor $e^{C\nu\Pi}$ in the following
bounds on the original labels. By \eqref{e:transverse},
\begin{equation}\label{e:return-damped}
 \begin{aligned}
     X_1&=O(E e^{-v}),\qquad X_3=O(E),\\
     X_2&=b_2(v)X_2(0)+O(E^2e^{-v}),\qquad
                  b_2(v)=\exp\left(-\int_0^v P_{22}\,\dd v'\right).
 \end{aligned}
\end{equation}
In fact the first two rows have damping $1-O(\chi)$,
and $P_{12}=H_{12}=O(E)$ since this component
vanishes in the fit. The entering first row costs
$O(E)$ by \eqref{e:return-budget}. Thus we first
obtain the bound for $X_1$ from the common damping,
then the more precise formula for $X_2$. Also
$b_2(v)\asymp e^{-v}$. The $X_3$ bound follows
from comparison, and the estimates hold through
the required derivatives by the same integration.
For $V$ the argument of \eqref{e:long-mixed}
now gives $O(e^{-v})$. Indeed all the diagonal
rates are at most $-1+C\chi$ and all spatial inputs
use a transverse vector.

For the bracket use $M_{12}=-B_{22}$ in the
notation of \eqref{e:transverse}. At $v=0$ this is
up to sign the old $Z$, since rotating the two old
transverse vectors in their plane leaves the third
component of their bracket unchanged up to sign.
It is $O(E^2)$ through the required derivatives.
Indeed $Z'=2(c-\kappa)Z$ in the old frame,
$\int_0^{s_*}c\,\dd s=O(1+\epsilon\Lambda_*)$,
and differentiated coefficients have the bounds
used in \eqref{e:return-budget}. Now the equation
preceding \eqref{e:Vprime}, including its omitted
terms, gives with $S_2=2K_{23}$
\[
   M_{12}'=2H_{22}M_{12}+(M_{11}-M_{22})H_{12}
                 + X_3 H_{12}-X_1 S_2+\zeta_1 S_2-S_2 r_2 .
\]
Every input costs $O(E^2)$. In fact in the fit
the $A,B$ vectors commute, $[X_1,X_2]$ is parallel
to $X_1$, and $[X_2,X_3]$ has no $X_2$ component.
Thus $M_{11},M_{22},\zeta_1,r_2$ vanish in the fit,
as do $H_{12},S_2$. Use \eqref{e:return-damped}
for the differentiated terms. Since $|H_{22}|\le
C\chi$, this proves $M_{12}=O(E^2)$ at the last
section, including the derivatives. The change of
lapse only multiplies this off-diagonal bracket
by a bounded function.

Use the actual terminal rotation in place of the
comparison rotation in the smaller observation.
This preserves \eqref{e:return-new-fields} and the
projection bound by the estimates above. For the
latter, the change in the $y$ columns of the last
row is bounded by $C E$ times the entering column
norm with the allowed loss. This is much smaller
than the lower bound required in
\eqref{e:return-projection}.

At $w_*$ choose the vector $E_1$ of the new chart
in the span of $Z$ of \eqref{e:return-second}
and $T=X_2(0)$. This is possible with the same
bounds on the basis. Indeed $T$ is parallel to
$\partial_x$ at fixed $y$, of length comparable
to $q_*$ in these coordinates. The projected
distance bound for $Z$ and \eqref{e:return-differential}
give
\[
        |\Im(\bar\omega\,TP_1)|\ge e^{-C\nu\Pi}.
\]
Explicitly this imaginary part is the determinant
of the differential of $P_1$ on $Z,T$. The two
nonzero singular values are bounded below by
powers of $h$ and its kernel is within $O(e^{-5\Pi})$
of the tangent to the minimum curve. A unit tangent
has projection to $y$ bounded below in norm by a
power of $h$, by the transverse Hessian estimates.
This gives the bound by taking the volume with
that tangent. Subtract the real component times
$Z$ from $T$ and divide by the imaginary component
to get $E_1$.

By \eqref{e:return-damped}, before the label
scalings the second row at the centre now has
$\eta$ component of size $e^{-20\Pi}$ up to the
allowed losses in both directions, and $\zeta$
component $O(E^2e^{-20\Pi})$. The first row costs
$O(Ee^{-20\Pi})$. Make a constant final rotation
in this plane of size $O(E)$ to annul its $\eta$
component at the centre. This preserves the improved
bound on $M_{12}$ because $M_{11}-M_{22}=O(E)$
and $M_{21}$ is bounded. The determinant of the
three rows before scaling has magnitude $e^{-42\Pi}$
up to the same losses. Indeed its rate in
\eqref{e:transport} is $-2\kappa$, the original
determinant and its inverse cost only powers of
$h^{-1}$, and the basis change obeys the preceding
estimates. The third row is $\bar h^3$ along the
flow parameter. Hence the $\zeta$ component of
the first row has magnitude $e^{-21\Pi}$ up to
the same losses.

Take $d_1,d_2$ to be these two principal entries
at the centre after division by $\bar h^{3/2}$.
The $x$ entries are divided by $\bar h$, giving
the extra factor $\bar h^{1/2}$. Variation over
the box costs another factor $\bar h$ relative
to the respective row bounds by the ordinary
derivative estimates of \eqref{e:return-damped}.
Together with \eqref{e:return-new-h} this gives
\eqref{e:return-plane} and \eqref{e:return-rows}
on choosing $\nu$ sufficiently small.

For the polynomial choices at the end of the
proof of Theorem~\ref{t:shear-return}, use degree
$80$ in place of ten. Take $j=160$ in place of
$50$ and the order in the low comparison energy
\eqref{e:return-flat-gap} to be $110$ in place
of $20$, retaining $100$ derivatives for the
transport calculations. These are fixed choices
before $m$. The same interpolation gives a cost
at most $\bar h^{77}e^{C_m\nu\Pi}$ for derivatives
and remainders beyond order $78$, including the
inverse label scaling. Thus both improved estimates
hold through order $m$.
\end{proof}
\contentspart{The two conditions for a return}
\section{The speed at a central reversal}
\label{s:central-gap}

We distinguish one sequence of minima among the
many minima near a shear reversal. On it the two
large phases on either side agree as real numbers
to leading order, including the bounded shift due
to the bending of the initial shear. We show that
the speed is one on this sequence. In particular
the higher odd integers allowed by
Theorem~\ref{t:odd-speed} can all be excluded in
a single estimate.

Use the hypotheses and notation of
Section~\ref{s:shear-return}. Fix $M_0<\infty$.
Assume in addition at entry
\begin{equation}\label{e:central-hyp}
           |\Re p_2|\le M_0,\qquad
                     |B_{22}|\le h^{4-\rho_*}.
\end{equation}
The latter bound can have a fixed constant. It
holds, for instance, in the horizontal frame with
first axis along a Killing field. No improvement
in the bound on $\Im p_2$ is required. In the
phase $\alpha$ of \eqref{e:shear-phases} take
$c_3=2\Re p_2$.

\begin{theorem}\label{t:central-gap}
For $\eta_0>0$ sufficiently small depending on $M_0$,
and $h$ sufficiently small, the first fit of
Section~\ref{s:shear-return} has at least
$c(\eta_0)\log(1/h)$ simple minima on $\zeta=0$ with
\[
         \eta_0\le |\eta|\le 2\eta_0,\qquad
               |\alpha|\le C\eta_0,\qquad |\lambda|\le C h .
\]
One may prescribe the sign of $\eta$ and the
parity of the integer nearest to $\beta/\pi-1/2$
in \eqref{e:shear-phases}.
At all these minima one can take
\begin{equation}\label{e:central-gap}
                 s_{\min}\ge \exp(-C/h)
\end{equation}
in \eqref{e:return-spectrum}. In particular their
physical Gowdy speed is one and the vacuum evolution
continues through the change of direction in
Theorem~\ref{t:shear-return}.
\end{theorem}

The selection follows directly from
\eqref{e:shear-reading} by taking the zeros near
$\alpha=0$, $\beta=\pi/2\bmod\pi$ as in the proof
of Proposition~\ref{p:shear-count}. The $\eta^2$
term in the second phase gives the logarithmic
count. Throughout the proof $C$ in the phase
bounds can be any fixed sufficiently large constant.
We give the proof of the spectral estimate.

\subsection{The two outer transports}

Use the original time units on the fitted initial
section, where $X=\omega\partial_x$,
$\omega/h^2=1+O(h^4)$, after the coordinate changes
in Section~\ref{s:shear-return}. We may use the
whole interval $[-2,2]$ for the initial profiles.
Indeed the fit is available, for example, through
$|x|\le 19/10$ on taking $\theta$ small. Extend
its errors in the initial estimates to $[-2,2]$
by a fixed smooth cutoff outside $|x|\le 9/5$.
All the cut ends used in the two outward transports
below lie in $|x|<9/5$ whenever the cut meets the
starting point. The extra real transport cancels
from the jump. Normalize $\xi,\rho$
as in \eqref{e:fixed-area-coordinates}. For the
spectral variable use
\[
             z=\frac{\xi(x)+\lambda+w}{\rho(x)} .
\]
Thus $w$ has been rescaled by a positive constant
relative to Section~\ref{s:widom}, which gives
unitary equivalence on the Hardy spaces.
The initial point of the temporal calculation is
$\xi=-\lambda$, say $x=x_c$. Along the graph,
\begin{equation}\label{e:central-graph}
 \begin{aligned}
   \rho&=1+O(h^{2-\rho_*}),\\
   \xi&=x^3/3+h(\eta^2 x+\tfrac12\Re p_2\,x^4)
                                      +O(h^{3/2-\rho_*}),\\
   \xi'&\asymp x^2+h\eta^2 .
 \end{aligned}
\end{equation}
These estimates follow by integration of the
initial equations and \eqref{e:slab-match}.
In particular $x_c=O(h^{1/3})$.

We use the spatial transport for the Ernst transform.
Take the triangular coframe of the physical solution
aligned with the original transverse axes at $x_c$.
The rotation to this coframe through the entire
interval is $O(h^{2-\rho_*})$. Indeed in
$X E_0=\mathsf V E_0$ the lower left entry of
$\mathsf V$ is $-B_{22}$ before fitting, and the
fitting costs $O(h^4)$. Its diagonal difference is
$O(h^{3-\rho_*})$ and the upper right entry $O(h)$.
Equating the rotated lower left entry to zero gives
for the rotation angle
\[
        |\theta'|\le C(h^{2-\rho_*}
               +h^{1-\rho_*}|\theta|+h^{-1}\theta^2) .
\]
Integration gives the claim.

Put
\[
     D_3=x/h+x^2\Re p_2,\qquad
     D_1=\eta/\sqrt h+x^2\Im p_2,\qquad
     d(z)=\sqrt{z^2-1}\sim z .
\]
After a constant target rotation the spatial
generator in $x$ is
\begin{equation}\label{e:central-lax}
        \frac{D_3\sigma_3+D_1\sigma_1}{d(z)}
                     +\mathcal E(x,w),\qquad
   |\mathcal E|\le C h^{1-\rho_*}
          + C \frac{h^{1/2-\rho_*}+h^{1-\rho_*}|z|}{|d(z)|}.
\end{equation}
Indeed use \eqref{e:horizontal-generator} in
the triangular coframe, with the Ernst currents
in the original time units. Before the constant
rotation they have
$V+iW=-2P_0+O(h^{3-\rho_*})$ and
$L+iY=O(h^{3-\rho_*})$, by
\eqref{e:return-entry} and the preceding angle
estimate. On the upper bank inside the cut,
$1/d(z)=-i/\sqrt{1-z^2}$. This gives the equation
there since $z_x=\Delta/\omega$. Off the cut
the formula follows from the spatial and temporal
generators of Section~\ref{s:widom}, or by analytic
continuation in $w$ at each $x$. The generator is
real outside the cut on the real line.

On either closed half plane of $w$ the integral
of $|\mathcal E|$ in $x$ is $o(1)$ uniformly, with
the corresponding one-sided boundary values.
For bounded $w$ use
\[
 \int_{-2}^2\frac{\dd x}{|d(z)|}\le C_{\eta_0}h^{-1/4},
       \qquad
 \int_{-2}^2\frac{|x|\dd x}{|d(z)|}\le C .
\]
Near either root the real distance to that root
in the denominator before taking the square root
is bounded below by a constant times
$|x-x_0|(x^2+x_0^2+h\eta^2)$, using
\eqref{e:central-graph} and the closest point $x_0$
for the real part. Splitting at $|x|=\sqrt h$
proves the bounds. Hence every transfer and its
inverse have norm at most $e^{C/h}$, up to and
including the two banks.

Let $C_R,C_L$ be the transports from $x_c$ to
$\sqrt h,-\sqrt h$, respectively. Let $G_R,G_L$
be the remaining transports out to $2,-2$. Use
$R$ for $\Re w\ge0$ and $L$ for $\Re w\le0$.
In particular on the two open real half axes
the jump of Section~\ref{s:widom} satisfies
\begin{equation}\label{e:central-inner}
                 K=C_-^{-1} G_-^{-1} G_+ C_+
\end{equation}
using the corresponding side and denoting boundary
values by subscripts $+,-$. Indeed on going outwards
from $x_c$ the segment goes to the nearest end with
the corresponding sign, beyond which the transport
is real. The formula also gives the identity outside
the original support. The argument of
\eqref{e:widom-exterior} applies along the graph
since the two sides are characteristic. On the
imaginary axis the quotient obeys
\begin{equation}\label{e:central-middle}
          C_L C_R^{-1}=I+O(\eta_0)+o(1).
\end{equation}
There the middle interval $|x|\le\sqrt h$
has $z=w+O(h+h^{2-\rho_*}|w|)$. The integral
of the leading diagonal is $o(1)$ by oddness,
its absolute integral is bounded, and the
off-diagonal has integral norm $O(\eta_0)+o(1)$.

Write $D(a)=\diag(a,1/a)$, and let $U(b),L(b)$
be the upper and lower unit triangular matrices
with remaining entry $b$. Use
\[
    A(x)=\sgn(x)\sqrt{D_3^2+D_1^2},\qquad
    I_R(w)=\int_{\sqrt h}^{2}\frac{A(x)}{d(z)}\,\dd x,
    \qquad
    I_L(w)=\int_{-\sqrt h}^{-2}\frac{A(x)}{d(z)}\,\dd x .
\]
On their respective sides, separately in the
upper and lower half planes, we have analytic
factorizations
\begin{equation}\label{e:central-gauss}
 \begin{aligned}
    G_R&=L(r_R)D(a_R)U(b_R),&
    a_R&=e^{I_R}(1+O(\eta_0)+o(1)),\\
    G_L&=U(r_L)D(a_L)L(b_L),&
    a_L&=e^{I_L}(1+O(\eta_0)+o(1)),\\
    |b_R|+|r_R|,\ |b_L|+|r_L|&\le C\eta_0+o(1).
 \end{aligned}
\end{equation}

To prove this, diagonalize as for
\eqref{e:shear-generator}. The rotation and its
total variation are $O(\eta_0)+o(1)$. On the right,
the real part of $1/d(z)$ has the sign of
$\Re z$ or is zero. A negative part can occur
only for $0\le x\le C h^{1/3}$ and then has size
$O(h)$, uniformly in the imaginary part. Thus
$\Re I_R$ can decrease by at most $o(1)$ along
any subinterval of integration. On the left the
same holds for $-\Re I_L$ in the outward direction.
Divide the propagator out to each point by the
scalar exponential of the corresponding growing
integral, $e^{I_R}$ or $e^{-I_L}$ with moving
limit of integration. The unperturbed diagonal
system now has bounded forward propagation and
one constant entry equal to one. The remaining
generator has integral norm $O(\eta_0)+o(1)$.
Variation of constants, including the end rotations,
gives \eqref{e:central-gauss} by division by
the nonvanishing entry.

There is an additional bound on the real line.
On either open half axis $G_-^{-1}G_+$ is unitary
and its two off-diagonal entries are $O(\eta_0)+o(1)$.
In fact if the initial point of the outer interval
is already outside the cut this matrix is the
identity. Otherwise stop at the cut endpoint,
discarding the common real factor. The remaining
transport is unitary and within $O(\eta_0)+o(1)$
of a diagonal matrix by the same rotation argument.

\subsection{The real part of a scalar integral}

For $s>0$ put
\[
       \phi(s)=\Im I_R(s+i0),\qquad
       \phi(-s)=\Im I_L(-s+i0).
\]
Both are nonpositive and vanish for $s>1+O(h)$.
Their difference at zero is $O(\eta_0)+o(1)$ by
the outer phase calculation in
Section~\ref{s:shear-crossing}. Indeed that
calculation with $N=1$ gives
$-\phi(0+)+\phi(0-)=\alpha+O(\eta_0^2)+o(1)$.
The common logarithm and the two central
subtractions cancel.

Change $\phi$ by a constant times a fixed smooth
cutoff on $[0,1/8)$ equal to one near zero, so that
the two values at zero agree. Keep the same notation
for the resulting continuous function. We claim
that the holomorphic function
\begin{equation}\label{e:central-scalar}
         H(w)=\frac1\pi\int_{\RR}
                              \frac{\phi(s)}{s-w}\,\dd s
\end{equation}
satisfies, on either bank,
\begin{equation}\label{e:central-sign}
 \begin{gathered}
       |\Re H|\le C/h,\qquad |\Re H(i y)|\le C,\\
       \Re H(s)\ge-C\quad(0<s<2),\qquad
       \Re H(s)\le C\quad(-2<s<0).
 \end{gathered}
\end{equation}
Here and below the constants in the order one
bounds are independent of sufficiently small
$\eta_0$ once $h$ is sufficiently small after it.

For the proof compare $\phi$ with the even function
$\phi_0$ made by using on the right
\[
       \rho=1,\quad \lambda=0,\quad
       \xi_0=x^3/3+h\eta^2 x,\quad
       A_0=h^{-1}\sqrt{x^2+h\eta^2}.
\]
This comparison function is nondecreasing on
the positive half line. In fact, for $0\le s<1$
its negative before truncation at $\sqrt h$ is
\[
   \int_0^{1-s}
   \frac{f(u)\dd u}{\sqrt{(1-s-u)(1+s+u)}},
       \qquad f(\xi_0(x))=\frac1{h\sqrt{x^2+h\eta^2}} .
\]
Here
\[
  -u f'(u)/f(u)=
     \frac{x^2(x^2/3+h\eta^2)}{(x^2+h\eta^2)^2}\le3/8 .
\]
On putting $u=(1-s)v$, the factor $(1-s)^{1/2}$
therefore gives strict decrease. The deleted
integral increases up to the point where the
truncated function becomes zero.

The comparison estimates we need are
\begin{equation}\label{e:central-comparison}
  \|\phi-\phi_0\|_{L^1}
    +\|\phi-\phi_0\|_{\Lip([-1/4,1/4])}\le C,\qquad
  h\|\phi,\phi_0\|_{C^{1/6}}\le C .
\end{equation}
Here are details to cover the outer ends. On the
right set $u=\xi+1-\rho$ so that with $v=s+\lambda$
the weight in $-\phi$ is
\[
    \frac{A(x)\rho(x)}{u'(x)\sqrt{2\rho(x)-1+u+v}}
                           \frac{\dd u}{\sqrt{1-u-v}} .
\]
Only $u+v<1$ is used. For $x\ge\sqrt h$ we have
$u\asymp x^3$, $u'\asymp x^2$, and
\[
 \frac{A(x)}{u'(x)}
    =f(u)\left(1+O\big(h x+h^{3/2-\rho_*}/x^2\big)\right).
\]
Indeed $u-\xi_0=O(hx^4+h^{3/2-\rho_*}x)$
with the corresponding derivative bound. In
$A$ the imaginary perturbation has relative
effect $O(h^{3/2-\rho_*}+h^{2-2\rho_*})$.
Replacing $\rho$ by one in the smooth factors
costs the same relative bound.

The absolute change of the density before the
last inverse square root has bounded integral in
$u$, since
\[
         \int_{\sqrt h}^2
                (h x+h^{3/2-\rho_*}/x^2)x\,\dd x/h\le C .
\]
The change of lower limit has the same bound
by the estimate for $u-\xi_0$. Integration first
in $s$ gives a bounded $L^1$ error. For
$|s|\le1/4$ the change and its first derivative
are bounded, by using $1-u-v$ as variable near
the upper limit, where the density error also
has a bounded derivative.

Near zero continue the right integral smoothly
to negative arguments before translating $v$
to $s$. Its first two derivatives cost $O(1/h)$
there by the same change at the upper end.
Thus translation costs $O(|\lambda|/h)$ in the
local Lipschitz norm on the right and, by
monotonicity on $s>0$, also in $L^1$ on that
half line. The reflected integral gives the
left estimate. The cutoff matching the values
at zero now gives the two-sided Lipschitz bound.
For the Hölder bound the density multiplied by $h$ is
bounded by $C u^{-1/3}$, also after differentiating
the smooth weight in $v$. On a length $l$ next
to the moving upper limit the integral is
$O(l^{1/6})$ by scaling. On successive lengths
$2^j l$ the difference for a shift $l$ gains
$O(2^{-j})$ from the kernel. Summing and using
continuity at zero proves \eqref{e:central-comparison}.

For $s>0$ the real boundary value of the comparison
integral is
\[
       \frac{2s}{\pi}\int_0^\infty
              \frac{\phi_0(r)-\phi_0(s)}{r^2-s^2}\,\dd r
                                                     \ge0 .
\]
On $1/8\le s\le2$ this is at least $c/h$, by
using fixed intervals near zero and outside the
support and $\phi_0(1/16)\le-c'/h$.
By \eqref{e:central-comparison} the error is
$o(1/h)$ uniformly. Indeed $h(\phi-\phi_0)$
tends to zero in $C^{1/12}$ by interpolation,
and one can subtract its central value in the
principal value integral over distance one.
For $|s|\le1/8$ the error is bounded by $C$
by the local Lipschitz and global integral
estimates. The same error bound holds on the
imaginary axis by subtracting the constant at
zero over a symmetric interval. The real part
there vanishes in the comparison. These estimates
and the maximum principle give \eqref{e:central-sign}.

\subsection{Removing the large off-diagonal entries}

Put $\sigma=\exp H$. On the real line
$\sigma_+/\sigma_-=\exp(2i\phi)$. We use a disk
$|w|<R_0/h$, with $R_0$ a large fixed number,
divided into quadrants, and the exterior of the
disk. For a pair of Hardy rows satisfying
\[
                      f_+=f_- K+g
\]
change the unknown in the two right quadrants to
\[
            Y=f C_R^{-1}U(-b_R)D(\sigma)^{-1}.
\]
In the two left quadrants use
$Y=f C_L^{-1} L(-b_L)D(\sigma)^{-1}$. Outside
the disk take $Y=f$. The multipliers and their
inverses have norm at most $e^{C/h}$. On every
arc of this contour the new equation has the form
\begin{equation}\label{e:central-small}
          Y_+=Y_-(I+E)+g_1,\qquad
    \|E\|_\infty\le C\eta_0+C/R_0+o(1),\qquad
          \|g_1\|_2\le e^{C/h}\|g\|_2 .
\end{equation}

In fact, on the positive diameter the homogeneous
jump by \eqref{e:central-inner} and
\eqref{e:central-gauss} is
\[
       D(\sigma_-)
        \begin{pmatrix}a_+/a_-&0\\ k&a_-/a_+\end{pmatrix}
                              D(\sigma_+)^{-1},
                   \qquad k=(G_-^{-1}G_+)_{21}.
\]
Here the right side transports are understood.
The diagonal is within $O(\eta_0)+o(1)$ of the
identity by the definition of $\phi$. The $21$
entry is $k e^{-2\Re H}$ and is small by
\eqref{e:central-sign} and the real line bound
after \eqref{e:central-gauss}. It vanishes beyond
the cut. On the negative diameter the $12$ entry
is small by the opposite sign.

On the imaginary diameter the jump from left to
right is
\[
       D(\sigma)L(b_L) C_L C_R^{-1} U(-b_R)D(\sigma)^{-1}.
\]
This is where it is essential that the two starting
points of the outer transports are close in the
$x$ coordinate. Equation \eqref{e:central-middle}
and boundedness of both $|\sigma|$ and its reciprocal
give the estimate. Finally on the circle all
transports are $I+O(1/R_0)+o(1)$ by direct integration
of \eqref{e:central-lax}. There $|H|\le C/R_0$.
This proves \eqref{e:central-small}.

For completeness, include the real rays outside
the disk in the contour. The Cauchy projections
from its arcs to all the banks have bounded norms
on $L^2$, independently of the radius by dilation.
On each line or circle this is the Hardy projection
bound. At the intersections the cross kernels are
bounded by $C/(u+v)$ in the distances to the
intersection, bounded on $L^2$ by the Schur
test with weight $u^{-1/2}$. The remaining cross
terms have square integrable kernels after scaling.
For our piecewise analytic $Y$ the boundary values
are given by applying the Cauchy projections to the
differences. Indeed the original Hardy functions
restricted to each piece have square integrable
traces, also on transverse arcs by the same kernel
estimate applied to their Cauchy representations.
The Cauchy formula on each piece follows first
for rational Hardy functions with poles off the
closed half plane, then by approximation since
all multipliers are bounded and continuous to the
separate banks. Sum over the pieces.

Take $R_0$ sufficiently large, $\eta_0$ sufficiently
small, and then $h$ small. We can absorb the
$Y_- E$ term in \eqref{e:central-small}, so
\[
                \|f_+\|_2+\|f_-\|_2\le e^{C/h}\|g\|_2 .
\]

Apply this with $f_+^t=Ja$,
$f_-^t=J P_- K a$ for any upper Hardy column $a$.
Then $g^t=K^t J P_+ K a$ and $\|g\|_2=\|T(K)a\|_2$.
This proves \eqref{e:central-gap}. Theorems
\ref{t:widom} and \ref{t:shear-return} now apply.

We record a further consequence for the normalized
factor $\Gamma$ of Section~\ref{s:widom}. Apply
the same transformations to its rows, now keeping
the identity at infinity. The differences of
boundary values determine $Y-I$, and
$\|E\|_2\le C h^{-1/2}$ by support. Absorption
as before gives $\|Y_\pm-I\|_2\le C h^{-1/2}$.
Taking the coefficient at infinity in the Cauchy
integral gives
\begin{equation}\label{e:central-infinity}
      \Gamma=I+M/w+O(w^{-2}),\qquad |M|\le C/h .
\end{equation}
Indeed the jump differences have $L^1$ norm
$O(1/h)$. The estimate holds also in the spectral
units of Section~\ref{s:widom} and before the
constant target rotation since the central area
is bounded above and below.
\section{Which transverse direction becomes the new axis}
\label{s:central-projection}

The change of axes at a minimum involves two small
transverse vectors of quite different lengths. The
direction that survives can be read from a single
entry of the coefficient at infinity of the Ernst
factor. We use this to check the projection in
Theorem~\ref{t:shear-return}.

\begin{theorem}\label{t:central-projection}
Take a minimum of Theorem~\ref{t:central-gap}.
Suppose the entering rows satisfy
\eqref{e:return-plane} and \eqref{e:return-rows},
omitting the bars. In the $(\eta,\zeta)$ order
of the straightened coordinates $y$ at $s_*$
we have
\[
 L_*=\RR(o(1),1),\qquad
 Y^y=\gamma(1,o(1)),\qquad
          |\gamma|\asymp\|X_\perp^y\| .
\]
In particular the new observation of
Theorem~\ref{t:shear-return} exists and satisfies
Proposition~\ref{p:return-plane}.
\end{theorem}

\subsection{Relative transport in the actual plane}

We record a more precise estimate for the transverse
columns. Use the moving plane of
Section~\ref{s:harmonic-slab} continuously from
entry onwards, as in Section~\ref{s:shear-return}.
Work in the labels following
the changes in Theorem~\ref{t:harmonic-slab}, with
\[
       p=X^\beta/X^x,\qquad q=X^x,\qquad
       B_a=X_a^\beta-p X_a^x\quad (a=1,2).
\]
Use the fit of \eqref{e:long-fit} ending at $s_*$.
Along each fixed label use the parameters $y$ of
the straightening at $s_*$ throughout this fit.
Let $A_*$ denote the transfer from entry to $s_*$
for $A'=\widehat{\mathsf P} A$, the shear of the
fit in the moving frame. Use the identity as
initial matrix.

\begin{proposition}\label{p:central-transport}
Under the entering estimates of
Theorem~\ref{t:central-projection}, the error in
\eqref{e:slab-match} is $O(h^{90}e^{-t/3})$.
At $w_*$ through three ordinary label derivatives
with $s_*$ fixed, the matrix of the two rows satisfies
\begin{equation}\label{e:central-right}
 B(s_*)=\exp\left(-\int_0^{s_*}(\kappa-c/2)\,\dd s\right)
                 A_*\big(I+O(h^{90})\big)B(0)
\end{equation}
with all vectors and rates in $s$ units.
\end{proposition}

\begin{proof}
On the first interval of
Section~\ref{s:harmonic-slab} we may take
\[
       |X_\perp|+|V|\le h^{57}e^{-3t/4},\qquad
                           |Z|\le h^{109}e^{-3t/4}
\]
in $t$ units with any required fixed derivatives.
Indeed straighten $D_3$ first, using its flow
from $x=0$ at speed $h^{-2}D_3$ to obtain
$D_3=h^2\partial_x$. All three labels change by
$O(h^5)$ by \eqref{e:return-entry}. Initially
$X_\perp,V=O(h^{58})$, and taking the $x$ component
of the bracket of the two transverse vectors gives
$Z=O(h^{114})$. Now use the same integrations as
for \eqref{e:slab-first}, with $Z'=2lZ$ and
\eqref{e:slab-vinputs}. These bounds continue up
to $\theta h^{-2}$ by the ordinary derivative
estimates preceding \eqref{e:slab-forced}, taking
$A_0$ larger there. Indeed any fixed power of $h$
can be gained from $e^{-t/8}$ after $A_0\log(1/h)$.
Thus the tilt from this interval changes the
parameters by $O(h^{100})$. In
\eqref{e:slab-forced} the errors are
$O(h^{90}e^{-t/2})$ by \eqref{e:slab-errors}.
The same integration backwards proves the
assertion for \eqref{e:slab-match}.

By \eqref{e:transverse} and \eqref{e:long-tilt},
\begin{equation}\label{e:central-transport}
 B'=\left(-(\kappa-c/2)I+\mathsf P+
                         2X_\perp^x v^t/q\right)B .
\end{equation}
Remove the scalar term and conjugate the difference
from the fitted generator by the fitted transfer
up to each time. We bound this conjugated error
in $C^3$ at the chosen label.

Up to $t=\theta h^{-2}$ the generator difference
in $t$ units is
$O(h^{90}e^{-t/3}+e^{-c_0/h^2})$, including the
last term of \eqref{e:central-transport}. Indeed
use the preceding estimates and the extension
of the last fit to entry. The straightening at
$s_*$ differs from the identity by
$O(e^{-c_0/h^2})$ after the initial changes of
labels, by \eqref{e:long-tilt} and the estimates
following it. Here and below $c_0>0$ can decrease
a fixed number of times. The conjugation costs
$C e^{t/12}$. In fact the undifferentiated shear
is $O(h)$ by \eqref{e:slab-long}. Through order
three its derivatives cost $C$ on the first
logarithmic interval and at most $e^{\delta_0 t}$
afterwards with arbitrarily small $\delta_0$,
by the ordinary bounds used for the matching.
Differentiate the matrix equation and integrate,
allowing a factor $C(1+t)e^{\delta_0 t}$ per
derivative in addition to $e^{Cht}$.
For the additive error $e^{-c_0/h^2}$ use instead
the uniform cost $e^{C/h}$, obtained by the same
integration with \eqref{e:fixed-area-reference}
for the derivatives of the fitted shear.
Thus the integrated error is $O(h^{90})$.

From $\theta$ to $s_0$ in $s$ units, all errors
are exponentially small in $h^{-2}$ and conjugation
costs at most $e^{C/h}$ by
\eqref{e:fixed-area-reference}. Here the moving
plane differs from the Fermi frame used in
\eqref{e:fixed-area-bound} by $O(e^{-c_0/h^2})$.
Indeed the input to its rotation is exponentially
small by that estimate. The linear rate on the
off-diagonal block is bounded above by $C/h$
in $s$ units, using $lI-H$ and the lower bound
on $\kappa$ in \eqref{e:fixed-area-reference}.
Differentiation through the fixed orders costs at
most $e^{C/h}$ additionally, by successive integration.
Thus in applying the estimates from $s_0$ we can
use the rotation already attained on that section,
as in the proof of \eqref{e:return-high}.

For $s\ge s_0$ the difference of generators in
$s$ units costs $O(e^{-a\Lambda/2})$ by
\eqref{e:long-fit}, \eqref{e:long-decay} and
$q^{-1}\le C e^{C(s-s_0)}$. In using $y$ frozen
at $s_*$ we have also used the estimate on
$\Psi_s$ following \eqref{e:long-tilt}.
The change from the current parameters, with
derivatives, costs at most $e^{-7a\Lambda(s)}$
by integration and inversion. Derivatives of the
fields through order four cost at most
$e^{\delta\Lambda/4}$ by the bounds in
Section~\ref{s:long-cone}, with $\delta$ small
compared with $a$. Conjugation costs at most
\[
    \begin{aligned}
    &\exp\left(C/h+C\delta\Lambda(s)
                   +C\int_{s_0}^s(1+M(l))\,\dd l\right)\\
    &\hspace{15mm}\le \exp\left(C/h+C(\delta+\sqrt\epsilon)\Lambda(s)\right)
    \end{aligned}
\]
by \eqref{e:long-aperture} and the time test.
Here $M(l)$ denotes the size of the null currents.
Indeed the shear is $O(1+M(l))$, and each derivative
of the transfer or inverse costs at most an extra
$C(1+s)e^{\delta\Lambda/4}$ by differentiation of
the equation. Take $\epsilon$ sufficiently small
after $a$ as in Theorem~\ref{t:long-cone}. Integration
of \eqref{e:central-transport} now gives
\eqref{e:central-right}.
\end{proof}

\subsection{The shear of the two Killing coordinates}

\begin{proof}[Proof of Theorem~\ref{t:central-projection}]
We first check the uniformity of \eqref{e:shear-reading}
used to select the minima and to differentiate
their location. Here $\Re p_2$ is bounded but
$|\Im p_2|$ can be as large as $h^{-\rho_*}$.
On $|x|\ge N\sqrt h$ the term $x^2\Im p_2$ in
$D_1$ changes the diagonalizing angle and its
total variation by $O(h^{1-\rho_*})$. Its change
in the signed eigenvalue is bounded by
\[
       C\big(h^{1/2-\rho_*}|x|+h^{1-2\rho_*}|x|^3\big),
\]
by subtracting the two squared eigenvalues and
using $|D_3|\gtrsim |x|/h$. Both estimates hold
through one phase derivative with fixed endpoints
as in Section~\ref{s:shear-crossing}. On the
middle interval this term costs $O_N(h^{3/2-\rho_*})$
in integral norm. The change in the expansion
of $z$ is absorbed in $O(h^{3/2-\rho_*})$ by
\eqref{e:central-graph}. Thus the phase estimates
apply with the same $o(1)$ precision.

Consider now the curve of minima. At fixed
$\lambda,\eta$ a derivative in $\zeta$ costs
$O(h^{1/2-\rho_*})$ in the unitary transfer at entry.
Indeed the derivative of the numerator of the shear
in \eqref{e:shear-generator} costs $O(h^{5/2-\rho_*})$
before division by $h^2$. The derivative of $z$
costs $O(h^{3/2-\rho_*})$, by
\eqref{e:return-entry} and \eqref{e:shear-z}, since
$\partial_\zeta c=O(h^{7/2-\rho_*})$.
Use the fixed endpoint coordinates of
Section~\ref{s:shear-crossing}. The same bounds
hold for the last fit by \eqref{e:slab-match} and
\eqref{e:long-fit}. At the selected zeros the two
phase derivatives give a uniformly invertible
matrix at fixed $\eta_0$ by \eqref{e:shear-reading}.
Their inverse change to $\lambda,\eta$ is bounded.
Thus the tangent has $\eta$ component $o(1)$ for
unit $\zeta$ component. These parameter coordinates
are the straightened $y$ at $s_*$ for the last fit,
and the reading there agrees with the actual one
on a neighbourhood. This proves the assertion for
$L_*$.

The estimates \eqref{e:central-gap} and
\eqref{e:central-infinity} apply on this fit.
Indeed at the minimum the entering profiles and
parameters differ from the first ones by
$O(e^{-c_0/h^2})$ by the comparison in
Section~\ref{s:shear-return}. This holds for the
jumps in supremum norm with a decreased $c_0>0$.
Hence the coefficients at infinity change by
at most $O(e^{-c_0/(2h^2)})$, using
\eqref{e:small-angle-factor} and the Cauchy formula.

Use area time $\tau$ with $t_a=e^{-\tau}$ equal
to one at the entering point $x_c$ over the cone
centre $\xi_c$. Denote by $P,Q$ the physical
Gowdy coordinates and by a hat the Ernst transform.
Normalize the triangular matrices $E,\widehat E$
as in Section~\ref{s:widom}, both identity at
that point, with the physical axes aligned there
as in Section~\ref{s:central-gap}. In the variable
of \eqref{e:widom-G} and the target frame before
constant rotation we have, on $\xi=\xi_c$,
\begin{equation}\label{e:central-Q}
                    Q(\tau,\xi_c)=-(M_\tau)_{21}.
\end{equation}
Indeed for the transformed currents
$\widehat R=(\widehat X,\widehat Y)$ the normalized
transfer gives
\[
       \partial_\tau M_\tau
          =t_a\widehat E^{-1} S(\widehat R)\widehat E .
\]
Its lower left entry is $t_a e^{\widehat P}\widehat Y
=-\partial_\tau Q$ by
$P=\tau-\widehat P$ and $W=-\widehat Y$.
Both sides of \eqref{e:central-Q} start at zero.
Changing back to these conventions in the estimate
on $M$ uses only an orthogonal conjugation and a
bounded constant rescaling of the spectral variable.

At $s_*$ the area time at $w_*$ satisfies
$\tau\gtrsim\epsilon\Lambda_*$. By
\eqref{e:small-angle-time}, at this time on the
centre line
\[
       |Q|\le C/h,\qquad
       |\widehat P|\le C/h .
\]
For the second bound the power in the first line of
\eqref{e:small-angle-time} is zero and the matrix
$B$ there and its inverse cost at most $e^{C/h}$.
The estimates extend to $w_*$ since
$|\xi-\xi_c|\le t_a$ there. In detail the
transformed currents on this interval are
$O(e^{-c_1\tau})$ by the argument of
\eqref{e:return-weak-current} for some $c_1>0$.
Integrate $t_a\partial_\xi\widehat P=\widehat X$,
then $t_a e^P\partial_\xi Q=-\widehat W$.
In particular $P(s_*,w_*)\ge\tau/2$.

Write $P_i,Q_i$ for the physical triangular
coordinates at the entering point of the fixed
label $w_*$. We have
\begin{equation}\label{e:central-initial}
        |P_i|\le C,\qquad |Q_i|\le C/h,\qquad
                 R_i=I+O(h^{2-\rho_*}),
\end{equation}
where $R_i$ rotates the entering axes to triangular
ones. In fact use the triangularization preceding
\eqref{e:central-lax}. Along the initial graph the
diagonal difference of the spatial generator of
the coframe, in $x$ units, is $O(h^{1-\rho_*})$
after rotation. The upper entry is $O(1/h)$.
These entries are $\partial_x P$ and
$e^P\partial_x Q$, respectively.

Finally rotate to the triangular axes at $s_*$.
By the coframe equation $E_0'=H E_0$ in
Section~\ref{s:harmonic-slab}, the rotated $A_*$
is $E(s_*)^{-t}E(0)^t R_i$, using the physical
unimodular coframes at the fixed label. Its rows
before the factor $R_i$ are
\[
 e^{-P/2}(e^{P_i/2},0),\qquad
 e^{P/2}\big(e^{P_i/2}(Q_i-Q),e^{-P_i/2}\big).
\]
Thus after division by $e^{P/2}$ the second row
of the transfer in \eqref{e:central-right}, omitting
the scalar exponential, is $(O(1/h),e^{-P_i/2}+o(1))$
in these axes. The first row is exponentially small.
Now apply these rows to the entering $B$.
The two initial straightenings cost $O(h^4)$ in
the labels. By \eqref{e:return-rows} the first
entering row costs $O(|d_1|)=o(h|d_2|)$ and the
second is $d_2(1+o(1),o(1))$, apart from the
common time change. The projected columns at
$s_*$ are exactly those in $y$, by the anchoring
of the straightening. The smaller eigenvalue
direction is within $O(\chi)$ of the second
triangular axis by \eqref{e:return-flat}.
This proves the assertion for $Y^y$ and the
projection bound.
\end{proof}
\section{Variation of the optical length at a central reversal}
\label{s:central-variation}

At the minima of Theorem~\ref{t:central-gap} there
can be an exponentially large inverse in the
calculation of the length. We prove polynomial
estimates for its logarithmic derivatives and for
the change of the mixed momentum. In particular
one power of $h^{1/2}$ is gained over the scale
$h^{-2}$ of the incoming longitudinal velocity in
area units. This gain will allow us to determine
the direction after a return.

Use one of the central minima of
Theorem~\ref{t:central-projection}. Work with the
Gowdy fit, including the possibility of the last fit
in Theorem~\ref{t:shear-return}, at its corresponding
minimum. Indeed an exponentially small change in
the initial bounds of Section~\ref{s:central-gap}
has no effect on the proof there. Fix $x_c$ at
the selected point, and on nearby profiles normalize
$(t,\xi)=(1,0)$ at $x_c$ on the initial section,
with $t$ denoting area. Use the same physical
triangular axes at that label as in
Section~\ref{s:central-gap}. The two initial
triangular coframes, physical and Ernst transformed,
may be normalized to the identity at $x_c$.
In what follows the currents, metric function
$u=\ell/4$ and mixed coefficients $C_i$ are for the
Ernst transform. Use the two parameter derivatives
$\partial_i$ at fixed area and space coordinates,
where the parameters are $\eta,\zeta$. Set
\[
           \Gamma(w)=I+M/w+N/w^2+O(w^{-3})
\]
in the spectral units of Section~\ref{s:widom}.

\begin{theorem}\label{t:central-variation}
At the chosen minimum write $u_\infty$ for the
constant term at the centre, after adding
$v^2\tau/4$ as in \eqref{e:small-angle-limit}.
Use $C_{i,\infty}$ in the sense of
\eqref{e:small-angle-mixed}. Then
\begin{equation}\label{e:central-variation}
 \begin{aligned}
 |\partial_i(u_\infty-u(0))|+
              |C_{i,\infty}-C_i(0)|&\le C h^{-3/2},\\
       |\partial_j(C_{i,\infty}-C_i(0))|&\le C h^{-7/2},\\
          |\partial^{\le2}M|+h|\partial^{\le2}N|&\le C h^{-2}.
 \end{aligned}
\end{equation}
\end{theorem}

There are two difficulties with differentiating the
spectral formula. The growing exponential of
Section~\ref{s:central-gap} occurs on opposite sides
of the contour in the two half planes. We remove
its contribution to the trace by Cauchy's theorem.
The other difficulty is a square root singularity
which can pass through the thinnest part of the
reversal. Here it matters that a large variation
transverse to the current can be effected by a
rotation. Its contribution to the phase is smaller
than the estimate by absolute values in the
transport equation.

\subsection{Estimates on the graph}

For the proof use $w$ equal to \emph{half} the
spectral parameter of Section~\ref{s:widom}. The
additional rescaling relative to
Section~\ref{s:central-gap} is the central area
there, $1+O(h^{2-\rho_*})$. In particular all
the estimates there hold. We have
\[
                z=(w+\xi)/t,\qquad t=e^{-\tau}.
\]
Write $r=|x|+\sqrt h$, $l=h^{3/2}$ and retain the
fixed constant rotation of \eqref{e:central-lax}
when estimating the spatial generator. Until
specified otherwise a derivative in $x$ is along
the original graph.

For a first derivative we will also use the variation
\begin{equation}\label{e:central-shift}
       \delta_i=\partial_i+v_i\partial_\xi,\qquad
       v_i=\partial_i\big(\xi|_{x=0}\big),\qquad
             |v_i|\le C h |x_c| .
\end{equation}
On the right the derivative of the coordinate
function is taken on the initial section in the
labels. This removes a translation of the narrow
central interval. The estimates for the currents
on the graph are
\begin{equation}\label{e:central-current}
\begin{aligned}
     |U|&\asymp (h r)^{-1},& |R|&\le C h^{1-\rho_*}r^{-3},\\
    |\delta_i U|&\le C h^{-1/2}r^{-2},&
           |\delta_i R|&\le C h^{1-\rho_*}r^{-4},\\
    |\delta_i |U||&\le C r^{-3},\\
    |\partial^j U|&\le C h^{-1/2-j/6}r^{-2},&
       |\partial^j R|&\le C h^{1-\rho_*-j/6}r^{-4}
                                      \qquad (j=1,2).
\end{aligned}
\end{equation}
Upper bounds hold with up to two additional
$x$ derivatives, at cost $r^{-1}$ each.
All variations of currents in these formulas are
taken in the indicated spacetime coordinates and
then evaluated on the fixed graph.

We give the details of the changes of variables.
In \eqref{e:fixed-area-coordinates} we have
$g\asymp r^2$, $b=O(h^{2-\rho_*})$,
$\xi_x\asymp r^2$, and
\[
 |(\partial^j \xi)_x|\le C h,\qquad
              |(\partial^j\tau)_x|\le C h^{2-\rho_*}
                         \qquad(j=1,2)
\]
in labels. Here $x_c=O(h^{1/3})$.

The two currents in $s$ units on the time and
longitudinal vectors are $g U-bR$ and $gR-bU$.
By the triangularization in
Section~\ref{s:central-gap} they have sizes
comparable to $r/h$ and at most $C h^{1-\rho_*}$,
respectively. The same upper bounds hold for label
derivatives in the two parameters, and for positive
orders the first improves to $C h^{-1/2}$.
The derivative of its \emph{norm} is $O(1/r)$.
Indeed by \eqref{e:return-entry} its leading vector
is twice $(D_3,D_1)$ of \eqref{e:central-lax} up
to sign, and the leading derivative points in the
second direction. The error with derivatives is
$O(h^{1/2-\rho_*})$. Solving the two equations for
$U,R$ gives the first line of
\eqref{e:central-current}, and the next two lines
for derivatives taken in labels. For $R$ in labels
one even has the first line upper bound through
the two parameter derivatives.

In the conversion to fixed $\xi,\tau$, the shift
of $x$ costs at most $C h r^{-1}$ after
\eqref{e:central-shift}, and at most $C h^{5/6}r^{-1}$
without it, since $|x_c|/r\le C h^{-1/6}$.
The remaining time displacement costs at most
$C h^{2-\rho_*}$. On the graph a time derivative at
fixed $\xi$ of $U,R$ costs at most
$C/(h^2 r^2), C/(h r^4)$, respectively.
Indeed write $t\partial_\xi$ as the tangential
derivative divided by $\xi_x/t$ plus a multiple
of $\partial_\tau$ of size $O(h^{2-\rho_*}/r^2)$.
In the current equations the quadratic terms in
the second equation have a factor $R$. Solving
for the time derivatives gives the stated bounds.
For the variation of the norm we use that the
quadratic term $(W^2,-VW)$ in the first equation
is perpendicular to $U$. Thus
\[
  |\partial_\tau |U||\le t|\partial_\xi R|+|R|^2
           \le C h^{1-\rho_*}r^{-6}.
\]
In the last step use the graph derivative of $R$
and the bound just proved for $\partial_\tau R$.
The time displacement therefore contributes at
most $C h^{3-2\rho_*}r^{-6}\le C r^{-3}$.

These bounds persist through one parameter derivative
in labels. A second time derivative costs at most
a further $C/(hr)$ by the same equations, using
$r^{-3}\le 1/(hr)$. This proves the two first
derivative estimates in spacetime. For a second
parameter derivative each repeated shift acting
on a coefficient costs at most $C h^{-1/6}$,
since the spatial cost is $C h^{5/6}/r^2$ and
the time cost $C h^{2-\rho_*}/(hr)$. The same
bounds follow on differentiating the shift
coefficients, by the displayed graph estimates.
This proves \eqref{e:central-current}.

Write $\mathcal A$ for the spatial generator on
this graph. In the original triangular frame,
\begin{equation}\label{e:central-generator}
  2\mathcal A=
    -(Y\xi_x/t+W\tau_x)J+
    \frac{S(U+zR)\xi_x/t+S(zU+R)\tau_x}{d(z)} .
\end{equation}
The currents are varied at fixed spacetime point
in this formula. We may keep the entire graph
fixed throughout the calculation of derivatives
at a single profile. Indeed one can take the
currents of nearby solutions on the same graph,
using local existence across it. Spatial transport
from a fixed point to the cut endpoint gives
the same jump by compatibility and reality of the
subsequent characteristic transport. This also
explains the use of fixed endpoints in differentiating
the traces below.

\subsection{Bounds for the differentiated transports}

We use the quadrants and the circle of radius
$R_0/h$ in Section~\ref{s:central-gap}. Put
$p=3/2$, $p'=3$, and write $\partial_w$ as a
subscript $w$. On each real half axis inside the
circle use its outer transport $G$ and
$K_o=G_-^{-1}G_+$. Denote by $b_o$ the corresponding
$b_R$ or $b_L$ of \eqref{e:central-gauss}.

The bounds on the real intervals needed in the
proof are
\begin{equation}\label{e:central-outer}
 \begin{aligned}
    \|(K_o)_w,(b_o)_w,H_w\|_{L^p}&\le C h^{-5/4},\\
    \|\delta_i K_o,\delta_i b_o\|_{L^{p'}}&\le C h^{-1/4}
                                  \quad (|w|\le 2).
 \end{aligned}
\end{equation}
On the imaginary diameter and on the two arcs of the
circle in the corresponding half plane,
\begin{equation}\label{e:central-outer-side}
  \|(1+|w|)((b_o)_w,H_w)\|_{L^p}\le C h^{-5/4},
             \qquad \|\delta_i b_o\|_{L^{p'}}\le C h^{-1/4}.
\end{equation}
We also give estimates with the ordinary parameter
derivatives, which will be used to differentiate
the mixed momentum. Throughout the estimates the
function $H$ is frozen at the original profile.

Here is a proof with the powers at the outer ends.
On the right take $s=w\ge0$ real. Put
$u=t(\sqrt h)-\xi(\sqrt h)-t(x)+\xi(x)$,
$D=t(\sqrt h)-\xi(\sqrt h)-s$. Thus $u$ increases
from zero outwards, $u+l\asymp x^3$, and
\[
                    z-1=(u-D)/t .
\]
On the left reflect $x,\xi,w$ and use the same
notation. On the bounded spectral interval it
suffices to consider the singularity at $u=D$,
since $z$ on the right stays away from $-1$.
In variable $u$ the singular generator is a smooth
coefficient times $(u-D)^{-1/2}$, with the appropriate
boundary value. The coefficient and its first $u$
derivative have bounds
\[
           C h^{-1}(u+l)^{-1/3-j},\qquad j=0,1 .
\]
The same bounds apply to the regular part and
after differentiating smooth weights in $s$.

The derivative in $s$ of a transfer, divided by its
scalar growth bound in \eqref{e:central-gauss}, is at
most
\begin{equation}\label{e:central-root-weight}
 C h^{-1}
   \begin{cases}
       l^{-1/3}|D|^{-1/2},& |D|\le l,\\
       |D|^{-5/6},& |D|>l .
    \end{cases}
\end{equation}
In fact for $D>0$ fix $u-D$ near the moving
singularity, using a cutoff of width comparable
to $D$ which is zero near $u=0$. Differentiation
there costs $C/D$ times the bound for the smooth
coefficient, including the derivative of the
Jacobian. On the complement one can differentiate
the kernel at fixed $u$, at cost $C/|u-D|$.
For $D<0$ use the latter throughout. Integration
gives \eqref{e:central-root-weight}, also if the
transfer stops at the moving singularity.
The growth factors on the two parts of each
variation of constants integral multiply to the
growth factor on the entire interval, up to a bounded
constant by the proof of \eqref{e:central-gauss}.
Division thus gives the same bound for $(b_o)_w$.
Use the stopped unitary transfer for $(K_o)_w$.
The $L^p$ norm of \eqref{e:central-root-weight}
is at most $C h^{-1}l^{-1/6}=C h^{-5/4}$.

This argument applies to the scalar integral
defining $\phi$ as well. Hence the Cauchy projections
of $\phi'$ give the same $L^p$ estimate for $H_w$,
including on the imaginary diameter. Here we use
the $L^p$ boundedness of the Cauchy projections on
a line or circle for $1<p<\infty$. For the cross
terms at an intersection, the bound with kernel
$(u+v)^{-1}$ used in Section~\ref{s:central-gap}
holds in the same range by Minkowski's inequality
and $\int_0^\infty v^{-1/p}(1+v)^{-1}\dd v<\infty$.

On the imaginary diameter the $w$ derivative
of the transfer after division costs at most
$C/(h(1+|w|)^2)$. Near zero the root is still
in the interior of the outer interval. For
$w=s+i y$ on the right, differentiate in $s$ at
fixed $y$, using the same change of variable near
$u=D$ as in \eqref{e:central-root-weight}. It
fixes $u-D+i y$, so the singular factor costs
only $|u-D|^{-1/2}$ uniformly down to either bank.
Here $D\asymp1$ and the cutoff has fixed width.
Reflection gives the estimate on the left.
For $|y|\ge 1$ direct integration suffices, as on
the circle and for all sufficiently large $|w|$.
In the latter region $H_w$ has the same bound.
This proves the assertions about spectral derivatives.

For $\delta_i$ on the outer intervals split the
variation of $U$ into the component along $U$
and an infinitesimal rotation. The latter is
realized on the two by two matrices by the
commutator with $\theta J$, where
\[
       |\theta|\le C\sqrt h/r,\qquad
                |\theta'|\le C\sqrt h/r^2
\]
by \eqref{e:central-current}. Use this commutator
on the whole generator in \eqref{e:central-generator}.
Its effect on the transfer after division is
bounded by a constant times the endpoint values
of $|\theta|$ and the integral of $|\theta'|$,
by integration by parts. In the remainder the
component along $U$ costs at most $C/r^3$ in
place of $U$. In place of $R$ the bound is
$C h^{1-\rho_*}/r^4$. The variation in the skew
coefficient $W\tau_x$ costs at most
$C h^{3/2-\rho_*}/r^2$. Thus for $|w|\le2$
on the real intervals the bound for the normalized
variation is at most a constant times
\begin{equation}\label{e:central-rotation-bound}
    1+\int_0^{C_0}\frac{\dd u}{(u+l)\sqrt{|u-D|}}
       \le C\frac{1+\log(1+|D|/l)}{\sqrt{l+|D|}} .
\end{equation}
Use $u+l\asymp r^3$ and split at
$|D|/2,2|D|$. Its $L^{p'}$ norm is bounded by
$C l^{-1/6}$, as claimed.

On the imaginary diameter and outer circle the
bound by rotation is
$C(1+\log(1/h)/(1+|w|))$. For $|w|\ge h^{-1/2}$
use the direct integral bound instead,
\[
           C(h^{-1/2}/|w|+h^{1/2-\rho_*}).
\]
Together these give \eqref{e:central-outer-side}.

We spell out cruder bounds for differentiating
again. In the following estimates $\partial$
denotes the ordinary parameter derivatives on
the fixed graph. On the bounded real intervals
and the other arcs we have
\begin{equation}\label{e:central-higher}
  |\partial^j b_o|+|\partial^j K_o|\le C h^{-11j/12},
                                  \qquad j=1,2 ,
\end{equation}
using $K_o$ only on its half axis. Indeed by
\eqref{e:central-current} the absolute integral
for one insertion of the $j$-th derivative of
the generator costs
\[
 C h^{-1/2-j/6}
       \int_0^{C_0}\frac{(u+l)^{-2/3}\dd u}{\sqrt{|u-D|}}
                  +C h^{1/2-\rho_*-j/6}
                           \le C h^{-3/4-j/6}.
\]
This gives the estimate, including two insertions
of the first derivative. After one parameter
derivative the spectral derivative bounds above
cost at most an additional $C h^{-11/12}$.
Indeed for the insertion differentiated also
in $w$ use the same cutoff argument as for
\eqref{e:central-root-weight}, since the coefficient
bound from \eqref{e:central-current} is at most
$C h^{-1/6}$ times the original one, also for
its first $u$ derivative in the stated weights.

On the imaginary diameter and circle the direct
integral bound per insertion is
\begin{equation}\label{e:central-far}
       C h^{-j/6}\big(h^{-1/2}/(1+|w|)
                                      +h^{1/2-\rho_*}\big).
\end{equation}
We may use \eqref{e:central-higher} also in
$L^{21/20}$ and in $L^3$ there, by this bound.
The corresponding estimates hold on the same arcs
for the transfers between $x_c$ and $\pm\sqrt h$,
including any subinterval. Indeed for
$|x|\le C h^{1/3}$ the real part of the diagonal
exponent of the outer intervals on the imaginary
axis is bounded, by $|\Re z|\le C h$ and the
bound on the real part of $1/d(z)$ used earlier.
Across $|x|\le\sqrt h$ even the absolute integral
is bounded there. The $w$ derivatives of these
middle transfers have the improved bound
$C h^{-1/3}/(1+|w|)^2$ before parameter
differentiation by the shorter interval.

\subsection{Logarithmic derivatives of the factors}

Perform the transformations of
\eqref{e:central-small} on the rows of $\Gamma$.
Write $Y_0$ for the new matrix, $J_0$ for its jump,
so $Y_{0,+}=Y_{0,-}J_0$. In particular $Y_0$
has determinant one. We keep $H$ fixed and vary
the other multipliers with the profile. All
computations of derivatives are at the central
minimum. We have
\begin{equation}\label{e:central-jump-norms}
 \begin{aligned}
  \|(1+|w|)(J_0)_w\|_{p}
                                  &\le C h^{-5/4},\\
  \|(1+|w|)\partial(J_0)_w\|_{p}
                                  &\le C h^{-5/4-11/12},\\
  \|\partial^j J_0\|_{\infty}
       +\|\partial^j J_0\|_{21/20}&\le C h^{-11j/12}
                                     \qquad (j=1,2).
 \end{aligned}
\end{equation}

On a real half axis use the triangular jump of
Section~\ref{s:central-gap}. Its entries before
the two scalar multipliers are entries of
\[
                U(b_-) K_o U(-b_+)
\]
on the right and the corresponding lower triangular
conjugation on the left. The entry that would be
enlarged by the multipliers is identically zero,
also under variation. The other entries acquire
only bounded factors, whose derivatives cost
$C|H_w|$ on the two banks. On the imaginary
diameter apply \eqref{e:central-outer-side} and
\eqref{e:central-far} since the scalar multipliers
are bounded there. On the circle the same argument
applies with the separate middle transports.
This proves \eqref{e:central-jump-norms}.

Let $Z_0=Y_0^{-1}(Y_0)_w$. Then on the contour,
\begin{equation}\label{e:central-log}
    \|(1+|w|)Z_0\|_p\le C h^{-5/4},\qquad
    \|w\partial Z_0\|_p\le C h^{-5/4-11/12}.
\end{equation}
Indeed
\[
  Z_{0,+}=J_0^{-1} Z_{0,-} J_0+J_0^{-1}(J_0)_w .
\]
The boundary values are recovered from the
differences by the Cauchy integral, both for $Z_0$
at the minimum and for $w Z_0$, the latter also
through parameter differentiation. At infinity
$Z_0=O(w^{-2})$. At zero use
\eqref{e:small-angle-power}--\eqref{e:small-angle-holder}.
At the pole the power is absent and the bound on
the derivative is $O(|w|^{-1/4})$ for the original
factor, with constants which here may depend on $h$.
The scalar integral costs at most a logarithm in
the derivative at zero, and the outer and middle
transports have bounded one-sided derivatives there
for fixed $h$.

After a parameter derivative it suffices that
$w Z_0$ have at most logarithmic growth at zero,
which follows from the same formulas.
At a real cut endpoint the singularity in the
spectral derivative is at most of inverse square
root order, including on approach from either open
half plane. Indeed for the transports use the
cutoff at $u=D$ when $|y|\le |D|$ as above, and
$|u-D+i y|\gtrsim u+|y|$ otherwise. Here $D$
is measured from the endpoint of the relevant
interval and constants may depend on $h$. For
$H_w$ the density $\phi'$ has a one-sided term
proportional to the inverse square root, with a
H\"older remainder, by the integral for $\phi$.
The Cauchy integral of that term has the same
order by the substitution of a squared variable.
For $\Gamma$ the bound follows by
dividing by the appropriate spatial transport
through the endpoint. The quotient has no jump
there and extends across the real interval by
the Hardy joining argument of Section~\ref{s:widom}.
These arguments justify the Cauchy formulas by
indentation, including for the moving factors
since the graph and cut endpoints are held fixed.
Now the conjugation differs from the identity
by an arbitrarily small operator on matrices
by \eqref{e:central-small}. Absorption in $L^p$
gives \eqref{e:central-log}, using the equation
multiplied by $w$ for the differentiated estimate.

With $Y_0^{-1}\partial Y_0$ the calculation uses
$\partial J_0$ instead of $(J_0)_w$. The same proof
in $L^{21/20}$ gives bounds $C h^{-11j/12}$ for
this logarithmic derivative with $j-1$ further
derivatives, $j=1,2$. The jump differences have
support of length $O(h^{-1})$, so their $L^1$
norms cost only an additional $C h^{-1/21}$.
In the exterior of the circle the first two
coefficients of this logarithmic derivative are
$\partial M$ and $\partial N-M\partial M$ in
the corresponding spectral units. The Cauchy
formula bounds them with an additional $C/h$ for
the second. Undifferentiated, $|M|+h|N|\le C/h$
by the argument of \eqref{e:central-infinity}.
Since $11/12+1/21<1$, this proves the last line
of \eqref{e:central-variation}.

\subsection{Moving the reference point of the trace}

We next estimate the two differentials in
\eqref{e:small-angle-limit} and
\eqref{e:small-angle-mixed}. For an initial
label $x$ let $T(x,w)$ be transport from $x_c$
and put
\[
        F(x,w)=\Gamma(w)T(x,w)^{-1},\quad
        W=F_w F^{-1},\quad Z=F^{-1} F_w,\quad
                     B=\delta F\,F^{-1}.
\]
Here $W,B$ are matrices local to the calculation.
Take $x$ in the middle region between the three
points $x_c,\pm\sqrt h$, and let $\delta$ be a
variation of the currents on the fixed graph.
For $\epsilon=\pm1$ and $k=0,1$ put
\begin{equation}\label{e:central-trace}
 \mathcal F_\epsilon^k(x)=
  \frac1{2\pi i}\int_{\epsilon w>0} w^k
        \tr\big((W_++W_-)(B_+-B_-)\big)\,\dd w .
\end{equation}
Subscripts on matrices inside the trace refer
to banks of the spectral line. We use $k=0$
only at the pole. With $k=1$ we can work also
at nearby profiles. The difference $B_+-B_-$
requires only the variation of the jump, since
for $K_x=F_-^{-1}F_+$ it equals
$F_-(\delta K_x)F_+^{-1}$. Here $K_x$ denotes
the jump at the reference point $x$, not a derivative.

At $x_c$ the sum of the two traces is
\begin{equation}\label{e:central-differential}
       \mathcal F_+^k(x_c)+\mathcal F_-^k(x_c)
                    =\dd\log\mathcal D[w^k\delta K].
\end{equation}

For $k=0$ the model contributes zero to this first
variation at the pole, since its Hankel operator
then vanishes. For $k=1$ the model is held fixed.
For clarity, first cut the variation off near zero
and the outer ends. Formula \eqref{e:widom-symbol}
applies directly to continuous jumps, with the
normalized factors since a constant left factor
does not affect the trace. To justify it also for
a discontinuous $K$ with the variation supported
away from the singular points, smooth the jump in
a shrinking interval about zero, in the symmetric
unitary chart there. For fixed $h$ and profiles
sufficiently close to the pole this can be done
keeping all inverses uniformly bounded, by
comparison in supremum norm with the \emph{pole}
jump. The Toeplitz operators and their adjoints
converge strongly, hence so do the bounded inverses.
The normalized factors converge in boundary $L^2$
after subtraction of $I$ by \eqref{e:small-angle-factor},
and with derivatives on the support of the variation.
For the last assertion divide the new factors
locally on the right by the old ones. The quotients
are holomorphic across the interval with local
$L^2$ convergence, by the identical jumps there.
In the logarithmic derivative of $L_K^2$ the
variation of the Hankel operator is trace class,
giving convergence of the traces.

For $k=1$ the discarded parts of the variation
go to zero in Hankel trace norm by the localization
proof of \eqref{e:small-angle-tail}, since the
variation vanishes at all three singular points.
For $k=0$ at the pole use that $H_K$ itself is
trace class, so strong convergence of the bounded
variations and their adjoints suffices. In
\eqref{e:central-trace} the discarded integrals
tend to zero by the local power and square root
estimates used for \eqref{e:central-log}. This
proves \eqref{e:central-differential}.

For $k=1$ we can also differentiate the integral
once in a parameter. Near zero, at fixed $h$,
$F$ and $F^{-1}$ cost $O(|w|^{-v/2})$ by
\eqref{e:small-angle-power}, with a factor
$|w|^{-1}$ for a spectral derivative and
$1+|\log|w||$ per parameter derivative.
Thus the weighted integrand and its derivative
are bounded by
$C_h|w|^{-2v}(1+|\log|w||)^2$ there.
The outer ends are fixed under variation.

The rule for moving $x$ is
\begin{equation}\label{e:central-move}
  \frac{\dd\mathcal F_\epsilon^k}{\dd x}=
   -\frac1{\pi i}\int_{\epsilon w>0} w^k
        \big[\tr(Z\,\delta\mathcal A)\big]_-^+\,\dd w .
\end{equation}
Indeed $\partial_x F=-F\mathcal A$, so
$\partial_x W=-F\mathcal A_w F^{-1}$ and
$\partial_x B=-F\delta\mathcal A F^{-1}$.
To track the cut, factor
\[
  F(x,w)=\big(\Gamma(w)T(2\epsilon,w)^{-1}\big)
                      \big(T(2\epsilon,w)T(x,w)^{-1}\big).
\]
The first factor extends holomorphically across
$\epsilon w>0$ by \eqref{e:central-inner} and
Hardy joining. In the second, transport from $x$
out to $2\epsilon$ is real beyond the cut end.
Thus inside the cut the two values of $F$ are
a common left matrix times conjugate unitary matrices.
In this conjugation the sum of the two values of
$F\mathcal A_w F^{-1}$ is real skew, as is the
sum with $\delta\mathcal A$ in place of
$\mathcal A_w$. The differences $B_+-B_-$ and
$W_+-W_-$ are imaginary symmetric in the same
conjugation, by variation of the two unitary
transports. Thus the first differentiated term
is zero, and the second is twice the difference
of the two traces with negative sign. Outside the
cut both differences vanish.

At the moving endpoint $w_e=\epsilon t-\xi$,
$W_++W_-$ is bounded on the inside because the
leading inverse square roots cancel, and
$B_+-B_-$ vanishes to square root order since
the graph is fixed. There is therefore no
boundary term. One can differentiate first with
the end deleted and pass to the limit since the
remaining singularity on the right of
\eqref{e:central-move} is integrable. More precisely
there
\begin{equation}\label{e:central-edge}
              Z=\mathcal A/w_e'+O(1).
\end{equation}
To see this, differentiate $F$ keeping $w-w_e$
fixed. The factor from a fixed spatial point
farther out has no jump in this neighbourhood.
In the transfer back to $x$, measure the integration
variable by the difference of the two cut ends.
The singular denominator now has a fixed square
root, so differentiation is bounded.

Substituting $\partial_x F=-F\mathcal A$ gives
\eqref{e:central-edge}. Hence the two traces in
\eqref{e:central-move} have the same simple pole
term and remainders of at most inverse square
root order.

Move the two integrals to their respective
$x=\epsilon\sqrt h$. We claim that the costs are
\begin{equation}\label{e:central-movement}
 \begin{aligned}
  |\mathcal F_\epsilon^k(x_c)-
              \mathcal F_\epsilon^k(\epsilon\sqrt h)|
                              &\le C h^{-3/2} &&(\delta=\delta_i),\\
  |\partial_j(\mathcal F_\epsilon^1(x_c)-
              \mathcal F_\epsilon^1(\epsilon\sqrt h))|
                              &\le C h^{-7/2} &&(\delta=\partial_i).
 \end{aligned}
\end{equation}
In \eqref{e:central-move} use Cauchy's theorem in
the two quadrants on that side, indenting at
$w_e$ as in \eqref{e:widom-res}. We need only
the residue, the imaginary diameter and the two
circular arcs. At zero the indentations vanish
by the local estimates above, with the weight
$w$ when differentiating.

Put $a_\epsilon=\xi_x/t+\epsilon\tau_x$, so
$w_e'=-t a_\epsilon$. By \eqref{e:central-generator}
and \eqref{e:central-edge} the coefficient of
$(w-w_e)^{-1}$ in $w^k\tr(Z\,\delta\mathcal A)$ is
\[
      -\frac{\epsilon w_e^k a_\epsilon}{4}
       (U+\epsilon R)\cdot\delta(U+\epsilon R).
\]
For $\delta_i$ use $a_\epsilon\asymp r^2$ and
$U\cdot\delta_i U=|U|\delta_i|U|$. By
\eqref{e:central-current} this term and the cross terms
are bounded by $C/(h r^2)$. Their integral in
$x$ is at most $C h^{-3/2}$. For the second
line use the absolute estimates including one
additional derivative, giving an integral bounded
by $C h^{-3/2-1/3}(1+|\log h|)$.

On the imaginary diameter and the corresponding
arcs we have, uniformly in this middle region,
\begin{equation}\label{e:central-side}
  \|(1+|w|)Z\|_p\le C h^{-5/4},\qquad
     \|w\partial_j Z\|_p\le C h^{-5/4-11/12}.
\end{equation}
Indeed to pass from $Y_0$ to $F$ on these arcs
one multiplies on the right by uniformly bounded
matrices with bounded inverses, by
\eqref{e:central-sign} and the transport bounds
following \eqref{e:central-far}. Their weighted
spectral derivatives have the stated $L^p$ bound,
with the extra $C h^{-11/12}$ after parameter
differentiation. Thus \eqref{e:central-log}
gives \eqref{e:central-side}. On these arcs
$|d(z)|\gtrsim 1+|w|$. Thus for $|x|\le C h^{1/3}$
equations \eqref{e:central-current} and
\eqref{e:central-generator} give
\[
  |\delta_i\mathcal A|\le C\left(
          \frac{h^{-1/2}}{1+|w|}+h^{1-\rho_*}r^{-2}\right),
  \qquad
  \int\|\delta_i\mathcal A\|_{p'}\,\dd x
           \le C(h^{-1/6}+h^{1/6-\rho_*}) .
\]
With $\partial^j$ instead of $\delta_i$ the
integral costs at most a further $C h^{-j/6}$
for $j=1,2$ by \eqref{e:central-current}.
Hölder's inequality now proves
\eqref{e:central-movement}.

\subsection{The trace on the two outer intervals}

It remains to estimate \eqref{e:central-trace}
at the two new starting points. We give the
calculation for $x=\sqrt h$ and $w>0$.
Interchanging the two components and using the
negative half axis gives the other calculation.
On this half axis
\[
              F=Y_0 D(\sigma) U(b_o),\qquad
                    K_x=K_o .
\]
The single entry $b_o$ has an analytic continuation
in the two quadrants. Put
\[
       P=U(b_o)^{-1}\delta U(b_o),\qquad
                 B_a=F P F^{-1}.
\]

For $[D]=D_+-D_-$ and $\{D\}=D_++D_-$
the integrand without $w^k$ splits as
\begin{equation}\label{e:central-trace-split}
 \tr(\{W\}[B])=
     2[\tr(ZP)]-\tr([W]\{B_a\})
                         +\tr(\{W\}[B-B_a]).
\end{equation}
This identity isolates the term in which the
scalar factor could have made the estimate
exponentially large.

In the first term move the integral to the imaginary
diameter and the arcs of the circle, using analyticity
on the two quadrants. There is no pole contribution
since $P$ is bounded at the cut end and $Z$ has at
most an inverse square root singularity there.
Equations \eqref{e:central-side} and
\eqref{e:central-outer-side} bound this integral
for $\delta_i$ by $C h^{-5/4}h^{-1/4}$.
For $\partial_j$ acting on the integral with
$\delta=\partial_i$ and $k=1$ use
\eqref{e:central-higher} in $L^3$ on these arcs.
The cost is at most $C h^{-5/4-11/6}$.

For the second term use
\[
      [W]=F_- (K_o)_w K_o^{-1} F_-^{-1}
                =F_+ K_o^{-1}(K_o)_w F_+^{-1}.
\]
Pair each term in $\{B_a\}$ with the expression
using the same bank. The conjugations cancel
in the trace, so only the product of $(K_o)_w$
and $\delta b_o$ needs a bound. It vanishes
outside $|w|\le2$. Apply \eqref{e:central-outer}
for the first variation. For the second use
\eqref{e:central-higher} and the spectral
derivative estimate following it, at the same
costs as for the first term.

For the third term, keep $\sigma$ frozen under
variation. In the frame of $Y_{0,-}$ the difference
$[B-B_a]$ is $(\delta J_0)J_0^{-1}$, and in that
of $Y_{0,+}$ it is $J_0^{-1}\delta J_0$. Both
are lower triangular, vanish outside $|w|\le2$,
and their diagonal entries are bounded by
\[
                 C(|\delta K_o|+|\delta b_{o,+}|
                                      +|\delta b_{o,-}|).
\]
The lower left entry has the same bound times
$e^{-2\Re H}$. This follows by multiplying out
the jump as for \eqref{e:central-jump-norms}.
In the frame of $Y_0$ on each bank,
\[
              Y_0^{-1} W Y_0= Z_0+
                H_w\sigma_3+\sigma^2(b_o)_w
                     \begin{pmatrix}0&1\\0&0\end{pmatrix}.
\]
The only large scalar factor $\sigma^2$ is thus
paired in the trace with $e^{-2\Re H}$. The first
variation is bounded again by $C h^{-3/2}$, using
\eqref{e:central-log}. Under a further parameter
derivative the same triangular identities hold
with the scalar factors unchanged. Equations
\eqref{e:central-higher}--\eqref{e:central-log}
give the bound $C h^{-5/4-11/6}$ with weight $w$.
This completes the calculation for
\eqref{e:central-trace-split}.

\subsection{Returning to fixed spatial coordinates}

Together with \eqref{e:central-movement} the estimates
give
\[
  |\dd\log\mathcal D[w^k\delta_i K]|\le C h^{-3/2},
    \qquad
  |\partial_j(\dd\log\mathcal D[w\partial_i K])|
                                          \le C h^{-7/2}.
\]
The latter proves the second line of
\eqref{e:central-variation}, since the initial
coframe for the ordinary parameter derivative
is constant.

For the first line we must undo the translation
in \eqref{e:central-shift}. For the variation
$\partial_\xi$ the mixed equations are solved by
$C=u_\tau$, up to an additive constant. Indeed
$u_\xi=-\Phi_\tau\cdot\Phi_\xi/2$ and
$u_{\tau\tau}=t^2(u_{\xi\xi}+|\Phi_\xi|^2/2)$.
Both $u_\tau$ and $u_\xi$ tend to zero at the
pole by the low velocity estimates. The limiting
$\xi$ derivative of the constant term is also zero
there by the differentiated estimates, since
$\partial_\xi v^2=0$. Thus in undoing the translation
in \eqref{e:small-angle-limit} and
\eqref{e:small-angle-mixed} the cost is at most
\[
        C |v_i| \big( |U|^2+|R|^2+ |M|\,|R|\big)
                                  \le C h^{-3/2}
\]
at $x_c$. Here the coframe derivative in
\eqref{e:small-angle-mixed} costs $C|R|$ at
unit area. We used $|v_i|\le C h r(x_c)$,
\eqref{e:central-current} and $|M|\le C/h$.
Restoring the factor two in the spectral variable
changes only the constants in the bounds. This
proves Theorem~\ref{t:central-variation}.
\section{The leading loss of optical length}
\label{s:central-action}

To leading order the loss in length is the same
at all the central minima. The phases determine
where a reversal can occur, but only one real
function is needed to compute the loss. In terms
of \eqref{e:shear-actions} put
\begin{equation}\label{e:action-number}
  F_0(w)=
   \begin{cases}F_+(|w|)&|w|<1,\\0&|w|\ge1,\end{cases}
  \qquad
  \mathscr A=\frac1{2\pi^2}
    \iint_{\RR^2}
       \left(\frac{F_0(w)-F_0(v)}{w-v}\right)^2\,\dd w\,\dd v .
\end{equation}

\begin{theorem}\label{t:central-action}
In the setting of Theorem~\ref{t:central-variation},
uniformly at the selected minima,
\begin{equation}\label{e:central-action}
       h^2\big(u(0)-u_\infty\big)
          =-\tfrac12 h^2\log D(K)
                       \longrightarrow\mathscr A\in(0,\infty).
\end{equation}
\end{theorem}

The identity follows from Theorem~\ref{t:widom}
at the positive pole, using the spectral bound
\eqref{e:central-gap}. For the limit we deform
the transport to a diagonal one. Simply deleting
its off-diagonal entries can separate the two
values of the jump at zero. The determinant
calculation would then fail. We keep the two
values together by three small changes near
the middle of the segment. On the outer intervals
we keep the eigenvalues of the leading generator
fixed.

\subsection{A deformation through continuous jumps}

Work on the fixed entering graph in the units
of \eqref{e:central-graph}, with the constant
rotation of \eqref{e:central-lax}. For
$0\le b\le1$ replace the spatial generator by
\begin{equation}\label{e:action-deform}
 \begin{aligned}
  \mathcal A_b&=
  \frac{P_b\sigma_3+bD_1\sigma_1+
           h^{-1/2}\sum_{j=1}^3 a_j B_j(x/\sqrt h)}
       {d(z)}+b\mathcal E ,\\
  P_b&=\sgn(x)\sqrt{D_3^2+(1-b^2)\chi(x/\sqrt h)D_1^2}.
 \end{aligned}
\end{equation}
Here $\chi$ is a smooth even cutoff, zero for
$|x/\sqrt h|\le1/2$, one for $|x/\sqrt h|\ge1$
and between zero and one. Each $B_j$ is a fixed
smooth bump in $(-1,1)$ times $\sigma_3$ or
$\sigma_1$. We take $a_j(1)=0$. The generator
has the same form
\[
          \ell J+\frac{S(\mathbf p)+z S(\mathbf q)}{d(z)}
\]
as \eqref{e:central-generator}, with real skew
part and real two-component coefficients.
The jumps $K_b$ defined by \eqref{e:central-inner}
are thus symmetric special unitary.

At $w=0+i0$ let $V_b$ be the transfer from
the left end of the cut to the right. The
original $V_1=W_R W_L^{-1}$ is a real rotation
within $O(\eta_0)+o(1)$ of $I$. Indeed at the
pole the two products $W_j^t W_j$ agree, and
the difference of the two outer phases at zero
is $O(\eta_0)+o(1)$ as in
Section~\ref{s:central-gap}. The same estimate
of the distance to $I$ holds at every $b$ with
the controls $a_j$ set to zero. On the outer
intervals the rotation and its total variation
are still $O(\eta_0)+o(1)$ and their diagonal
integrals are unchanged. On $|x|\le\sqrt h$
the leading diagonal integrates to $o(1)$ by
oddness up to $o(1)$ errors in integral norm.

We choose $a_j$ so that
\[
                       V_b=\exp(b\log V_1).
\]
Indeed the differential in the three controls
is uniformly invertible for a suitable choice
of bumps. Up to unitary left and right factors
it suffices to work on $|y|=|x|/\sqrt h\le1$,
where the generator in $y$ without controls is
$-iy\sigma_3+O(\eta_0)+o(1)$. For this diagonal
model the differential, translated to the identity,
consists of integrals of $-i B_j$ conjugated by
$\exp(i y^2\sigma_3/2)$ up to a common rotation.
Use one bump times $\sigma_3$ and two times
$\sigma_1$, of integral one and concentrated
near $y=0,3/4$ for the latter pair. Their two
directions off the diagonal are independent since
the phases differ by $9/16$. Second derivatives
in the controls are bounded by unitarity.
The implicit function theorem gives a unique
small choice throughout, with
\[
              |a_j|\le C\eta_0+o(1),\qquad |a_j'|\le C .
\]
For the derivative in $b$, the middle generator
has bounded derivative in integral norm.
On the outer intervals the angle diagonalizing
the leading part has bounded derivative in $b$,
also in total variation in $x$. This follows
from $D_1/D_3$ and the fixed eigenvalues.
Differentiate the transport in these axes.

In particular $K_b$ is continuous at zero
throughout. At $b=0$ only the diagonal control
is needed. The signed phase over the entire
interval, before adding that control, is small
as a real number by the outer phase estimate
and the central cancellation. Thus the small
diagonal correction makes it zero. The symbol
is now
\begin{equation}\label{e:action-diagonal}
                 K_0=D(e^{2i\Phi_h}) .
\end{equation}
Here $\Phi_h$ is the integral of the first diagonal
entry of $\mathcal A_0(x,w+i0)$ divided by $i$ from
$x_c$ to the appropriate cut end, taken within
the cut and set to zero outside the support of
the jump. Its two values at zero agree exactly.

\subsection{The cost of the deformation}

We claim
\begin{equation}\label{e:action-cost}
        \left|\frac{\dd}{\dd b}\log D(K_b)\right|
                      \le C h^{-3/2}(1+|\log h|) .
\end{equation}
We give the details for applying the variation
calculation of Section~\ref{s:central-variation}
to these generators. Only the first variation
and the weight $k=0$ are needed. For fixed $h$
the jumps and their $b$ derivatives have the same
piecewise regularity as \eqref{e:central-inner}.
Indeed the cut endpoints are fixed under this
variation. There is a square root at each outer
end of the support, as is seen by using the
square root of the distance to the moving end
in each stopped transport. Thus the jumps vary
differentiably in $W^{1,p}$ for $1<p<2$ at fixed
$h$, hence in the uniform and $H^{1/2}$ norms.

The scalar integral $H$ in the factorization
can be kept \emph{unchanged}. The outer eigenvalues
are precisely $\pm A/d(z)$ of \eqref{e:central-gauss}
and the added term $b\mathcal E$ obeys the same
bounds as before. The middle calculation on the
imaginary diameter changes by $O(\eta_0)+o(1)$
in integrated coefficients, with the same bounds
on the large circle. Consequently
\eqref{e:central-small} and \eqref{e:central-gap}
hold uniformly. Thus $T(K_b)$ stays invertible
by continuation from $b=1$, since it is norm
continuous with a common positive lower bound
at fixed $h$. Equation~\eqref{e:small-angle-factor}
gives the normalized factors, and
\eqref{e:widom-symbol} applies.

Write $r=|x|+\sqrt h$. For the above coefficients
we have
\[
 \begin{aligned}
    |\mathbf p|&\le C r/h, &|\partial_b\mathbf p|&\le C h^{-1/2},\\
     |\mathbf q|+|\ell|&\le C h^{1-\rho_*},
       &|\partial_b\mathbf q|+|\partial_b\ell|
                                    &\le C h^{1-\rho_*}.
 \end{aligned}
\]
An $x$ derivative costs at most $C/r$.
For the second line use the bound for the
longitudinal current $g R-b_{\rm g} U$ in the proof
of \eqref{e:central-current}, where $b_{\rm g}$
denotes the graph coefficient called $b$ there.
This is the cancellation in \eqref{e:central-lax}.
For the first line use the time current and the
cutoffs in \eqref{e:action-deform}.
These are the bounds for the spectral derivatives
in \eqref{e:central-outer} and
\eqref{e:central-outer-side}. For the $b$ variation
on $|x|\ge\sqrt h$, the derivative of the leading
term is a commutator with a rotation of size
$O(\sqrt h/r)$ and derivative $O(\sqrt h/r^2)$,
again since its eigenvalues are fixed.
After commuting this rotation the remainder costs
only the bound on $\mathcal E$. Thus integration
by parts as for \eqref{e:central-rotation-bound}
gives both outer estimates for $\partial_b$,
using the direct bound
$C(h^{-1/2}/|w|+h^{1/2-\rho_*})$
at $|w|\ge h^{-1/2}$. In particular the first
bounds of \eqref{e:central-jump-norms} and
\eqref{e:central-log}, and the estimate for $Z$
in \eqref{e:central-side}, hold as stated. The
derivative at zero in the Cauchy argument there
uses just continuity of the jump and the separate
smooth banks, by the local factorization of
\eqref{e:small-angle-holder} with zero power.

Move the traces to $\pm\sqrt h$ as in
\eqref{e:central-move}. The identity uses
skew symmetry and the form of $\mathcal A_b$,
so holds for this entire path. At each
$x$ in the middle region the residue at the
moving end is bounded in modulus by
\[
        C\frac{(|\mathbf p|+|\mathbf q|)
                       (|\partial_b\mathbf p|+|\partial_b\mathbf q|)}
                    {|w_e'|}\le C h^{-3/2}/r
\]
by \eqref{e:central-edge} and $|w_e'|\asymp r^2$.
This integrates to the right side of
\eqref{e:action-cost}. The costs on the imaginary
diameter and circle are still $O(h^{-3/2})$.
Indeed the derivative of the generator costs
$C(h^{-1/2}/(1+|w|)+h^{1-\rho_*})$ there and
the $x$ interval has length $O(h^{1/3})$.
Finally the proof of \eqref{e:central-trace-split}
uses just the preceding outer and logarithmic
derivative estimates, giving $O(h^{-3/2})$
for the traces at the two new starting points.
This proves \eqref{e:action-cost}.

\subsection{The diagonal determinant}

For a real phase $\Phi=\Phi_h$ use the normalized
factor $D(e^{aH_\Phi})$ for $D(e^{2ia\Phi})$,
$0\le a\le1$, with $H_\Phi$ given by
\eqref{e:central-scalar}. In \eqref{e:widom-symbol}
the logarithmic derivative of the determinant
is $(4a/\pi)\int \Phi(\Re H_\Phi)'\,\dd w$.
Integrating in $a$ and symmetrizing gives
\[
      \log D(K_0)=-\frac1{\pi^2}
         \iint_{\RR^2}
            \left(\frac{\Phi(w)-\Phi(v)}{w-v}\right)^2
                                                 \,\dd w\,\dd v .
\]
Indeed for a smooth phase subtract its value
at $w$ in the differentiated Cauchy integral
and use symmetric deletion at the diagonal.
Approximate in $W^{1,p}$ with fixed compact
support to obtain the identity here.

Finally $h\Phi_h\to-F_0$ in $H^{1/2}(\RR)$.
For fixed $0<|w|<1$ the limit follows directly
in the defining integral by fixing the simple
cut end and using $hP_0\to x$, $x_c\to0$ in
the notation of \eqref{e:action-deform}. The
controls contribute $O(h)$ at fixed $w$. The phases multiplied by $h$ are bounded in
$W^{1,p}$ for every $1<p<6/5$. We give the
estimate also for the original jump,
\begin{equation}\label{e:action-sobolev}
       \|h\Phi_h\|_{W^{1,p}}+h\|(K_b)_w\|_p\le C_p,
                                      \qquad 0\le b\le1 .
\end{equation}
Put $d=1-w$
in spectral units with right end one. Use
$s=1-t+\xi$ along the graph, with $t$ the area,
normalized to one at $x_c$ and with $\xi=0$ there.
The phase integral or the stopped transport is
then from $0$ to $d$ with a factor $(d-s)^{-1/2}$
in the singular part. After multiplication of
the generator by $h$, the remaining coefficient
and its $d$ derivative are bounded by $C A^{-1/3}$,
where $A=h^{3/2}+|s-s(0)|$ and $s(0)$ is the
value at the shear zero $x=0$. An $s$ derivative
costs $C/A$, by $s_x\asymp r^2$ and the above
bounds on the coefficients. With
$l=\tfrac12\min(d,h^{3/2}+|d-s(0)|)$
differentiate at fixed $d-s$ on the last
length $l$, at fixed $s$ elsewhere. The last
length and the common boundary cost $C l^{-5/6}$.
On $d-s\asymp R\ge l$ use the bound
$C R^{-3/2} R^{2/3}$ from integration of
$A^{-1/3}$. Summing gives $C l^{-5/6}$ throughout.
For the transfer, variation of constants costs
just the integral of the varied coefficients
by unitarity. The regular skew term has bounded
integral after multiplication by $h$, and it
obeys the same coefficient estimates. Reflect
for the left half. This proves \eqref{e:action-sobolev}.
Compact embedding
now gives the claim.

Since $F_0$ is nonconstant, its integral in
\eqref{e:action-number} is positive. Combining
the diagonal determinant with \eqref{e:action-cost}
proves Theorem~\ref{t:central-action}.
\subsection{Evaluation of the optical constant}

The leading loss of optical length is determined by the
slope of the action at the centre. In fact
\begin{equation}\label{e:action-constant}
       \mathscr A=\frac13\left(\frac23\right)^{2/3}
                     \mathrm B(1/3,1/3),
       \qquad -F_+'(0)\mathscr A=\frac{2\pi}{9}.
\end{equation}
To see this, write \eqref{e:shear-actions} as
\[
    F_+(u)=3^{-1/3}\int_u^1
         \frac{(v-u)^{-1/3}}{\sqrt{1-v^2}}\,\dd v ,
            \qquad 0\le u<1 .
\]
Putting $v=u+(1-u)y$ shows that $F_+$ decreases
to zero. Write $\psi=-F_+'$ and expand
$F_0(w)=\int_0^1\psi(u)\one_{|w|<u}\,\dd u$
in \eqref{e:action-number}. For two nested
intervals the product of the indicator differences
is nonnegative. Its integral against
$\dd w\,\dd v/(w-v)^2$ for radii $u,r$ equals
\[
       4\log\frac{u+r}{|u-r|}
        =8\int_0^{\min(u,r)}
             \frac{t\,\dd t}{\sqrt{(u^2-t^2)(r^2-t^2)}} .
\]
Thus
\[
       \mathscr A=\frac4{\pi^2}\int_0^1 t J(t)^2\,\dd t,
       \qquad J(t)=\int_t^1\frac{\psi(u)}{\sqrt{u^2-t^2}}\,\dd u .
\]

Put $\beta_y=\int_0^y[r(1-r)]^{-2/3}\,\dd r$,
$\beta=\beta_1$ and $C=(2/3)^{1/3}\pi/\beta$.
For $s>0$ integrate the moment of $\psi$ by parts
and use the integral for $F_+$ above. This gives
\[
 \begin{aligned}
    \int_0^1 t^s J(t)\,\dd t
       &=\tfrac12\mathrm B\big((s+1)/2,1/2\big)
                      \int_0^1 u^s\psi(u)\,\dd u\\
       &=\frac{s}{4\cdot3^{1/3}}\,\mathrm B\big((s+1)/2,1/2\big)
           \mathrm B(s,2/3)\,\mathrm B(s/2+1/3,1/2)\\
       &=C\left[\tfrac12\mathrm B\big((s+1)/2,1/3\big)\right]^2
 \end{aligned}
\]
by the duplication formula. Use convolution on $(0,\infty)$
with measure $\dd t/t$ and put
$f(t)=t(1-t^2)^{-2/3}$ on $(0,1)$, zero elsewhere.
The bracket is the moment of $f$ against $t^s\,\dd t/t$.
Thus $tJ(t)=C(f*f)(t)$ by uniqueness of moments
on $[0,1]$, including $s=0$ by continuity.
The first and last moment formulas now agree for
$s>-1$ by integration. Multiply by $(s+1)^2$
and let $s\downarrow-1$. Since $\psi$ is continuous
at zero, we obtain $\psi(0)=C$.

Write $\check f(t)=f(1/t)$. By Tonelli,
$\|f*f\|_2^2=\|f*\check f\|_2^2$, since both
are $(f*f*\check f*\check f)(1)$.
For $y=t^2<1$, substitution of $r=y(1-v)/(1-yv)$
gives
\[
   (f*\check f)(t)=\frac{\sqrt y}2\int_0^1
        [(1-v)(1-yv)]^{-2/3}\,\dd v
      =\frac{\sqrt y\,\beta_y}{2[y(1-y)]^{1/3}} .
\]
By invariance under inversion,
\[
    \|f*\check f\|_2^2
       =\frac14\int_0^1\beta_y^2\beta_y'\,\dd y
       =\frac{\beta^3}{12}.
\]
Hence $\mathscr A=4C^2\beta^3/(12\pi^2)$,
which proves \eqref{e:action-constant}.
\section{The component along the former axis}
\label{s:angular-transfer}

The new optical vector has a component along the
old longitudinal direction. A small component already
present at entry is multiplied by the ratio of the
two time scales. To retain this term we calculate
the mixed equations in both transverse directions.
They give the direction and its first derivatives
in the full vacuum solution.

\subsection{The mixed momentum}

Let $t_a=e^{-\tau}$, and use $(\tau,\xi)$ as area
coordinates. Write $\Phi=(P,Q)$ for the physical
Gowdy map, $\widehat\Phi=(\widehat P,\widehat Q)$
for its Ernst transform. We use
\[
 \begin{aligned}
    P&=\tau-\widehat P,&
    Q_\tau&=-t_a^2 e^{2\widehat P}\widehat Q_\xi,&
    Q_\xi&=-e^{2\widehat P}\widehat Q_\tau,\\
    \ell&=u+\widehat P/2,&
    u_\tau&=-\tfrac14\big(|\widehat\Phi_\tau|^2+
                                t_a^2|\widehat\Phi_\xi|^2\big),&
    u_\xi&=-\tfrac12\widehat\Phi_\tau\cdot\widehat\Phi_\xi .
 \end{aligned}
\]
Thus $\ell$ here is the logarithmic scale of the
two dimensional Lorentz metric. The spatial metric
on each fibre is $\cH=t_a H_{\rm p}$, where
$H_{\rm p}$ is the unimodular matrix of $\Phi$
as in Section~\ref{s:widom}. We allow dependence
on two parameters $y$. Use a frame $L_A,L_B$ on
the parameter space, with dual forms $\omega^i$ and
\[
       [L_A,L_B]=fL_A+gL_B,\qquad
       [L_i,L_j]=f_{ij}^k L_k,\qquad \partial_i=L_i .
\]
In particular the frame is independent of $\tau,\xi$.

For the calculation of the first order terms
use the metric
\begin{equation}\label{e:angular-metric}
  e^{2\ell}(-t_a^2\dd\tau^2+\dd\xi^2)
   +\cH_{ij}\big(\omega^i/\ep+\ep B^i\big)
                  \big(\omega^j/\ep+\ep B^j\big),
      \qquad B^i=B^i_\tau\dd\tau+B^i_\xi\dd\xi .
\end{equation}
Take the coefficient of $\ep$ in the frame
$\partial_\tau,\partial_\xi,\ep L_i$. Define the
covector $\cT$ and the divergence $\cD$ by
\[
 \begin{aligned}
  \cT&=\tfrac12 e^{-2\ell}\cH
                            (\partial_\tau B_\xi-\partial_\xi B_\tau),\\
   (\cD J)_i&=\partial_j J^j{}_i-f_{jk}^k J^j{}_i
                                           -f_{ji}^k J^j{}_k .
 \end{aligned}
\]
The first order vacuum equations are
\begin{equation}\label{e:angular-equations}
 \begin{aligned}
    \partial_\xi\cT_i&=\partial_i(\ell_\tau+\ell)
       +\tfrac12\Phi_\tau\cdot\partial_i\Phi
       -\tfrac12\cD(H_{\rm p}^{-1}\partial_\tau H_{\rm p})_i,\\
    \partial_\tau\cT_i&=t_a^2\big(\partial_i\ell_\xi+
                  \tfrac12\Phi_\xi\cdot\partial_i\Phi\big)
       -\tfrac12\cD(t_a^2 H_{\rm p}^{-1}\partial_\xi H_{\rm p})_i .
 \end{aligned}
\end{equation}

Indeed one can put $B_\tau=0$ and $B_\xi=0$ on
a chosen time slice, with $B_\tau=0$ also nearby.
Changing $y$ by $\ep^2 F^i L_i$ changes the two
coefficients by $-\partial_\tau F^i,-\partial_\xi F^i$
to this order. The lapse is $t_a e^\ell$ and equals
the spatial volume density up to a factor independent
of $\tau$. Write $\cK_\mu=\cH^{-1}\partial_\mu\cH/2$
also for parameter indices. On this slice the
mixed component $k^\xi{}_i$ of the scaled second
form is $\ep\cT_i$ and its diagonal blocks are
$\ell_\tau,\cK_\tau$. The momentum equation gives
the first line, since
\[
 \tr(\cK_\tau\cK_i)=\tfrac12\Phi_\tau\cdot\partial_i\Phi,
           \qquad \cD(\id)=0 .
\]
Here the divergence of the transverse endomorphism
in the fibre metric contributes
$(\cD\cK_\tau)_i-\tr(\cK_\tau\cK_i)$, by
$\det\cH=t_a^2$ and the torsion identity.
The remaining metric and lapse terms give
$-\ell_\tau\partial_i\ell+
(\ell_\tau-1)\partial_i\ell$ on the divergence side.

For the evolution use Codazzi on the surfaces
$\xi=\text{const}$ with second form
$e^{-\ell}\cK_\xi$ of trace zero. The coefficient
of the mixed spatial Ricci component is
\[
   (\cD\cK_\xi)_i-\tr(\cK_\xi\cK_i)
                          -(\partial_j\ell)(\cK_\xi)^j{}_i .
\]
The mixed lapse Hessian divided by the lapse gives
$\partial_i\ell_\xi-(\partial_j\ell)(\cK_\xi)^j{}_i$.
Their difference with the factor $t_a^2$ gives
the second line. All diagonal equations have even
parity in $\ep$. With the right side subtracted
from the left, the two residuals in
\eqref{e:angular-equations} are the first order
coefficients of $\Ric_{\tau i}$ and $t_a^2\Ric_{\xi i}$,
respectively, in the scaled frame.

\subsection{Projection on the contracting direction}

Consider the line $\xi=0$ and normalize both
triangular target frames to the identity at
$\tau=0$ there, for every parameter. Let $C_i$
solve the second equation of \eqref{e:tilt-mixed}
with $\partial_\beta=\partial_i$, $\Phi$ there
equal to $\widehat\Phi$, and $C_i(0)=0$. For the
Ernst solution use the expansion of
\eqref{e:widom-G} at infinity
\begin{equation}\label{e:angular-coefficients}
 G(\tau,\infty)^{-1}G(\tau,w)
    =I+\frac{M}{w}+\frac{N_2}{w^2}+O(w^{-3}),
      \qquad m=M_{11},\qquad n=(N_2)_{21}.
\end{equation}
Use the original spectral units of that equation.
Define
\[
            \cL=L_B-Q L_A,\qquad S=\cT_B-Q\cT_A .
\]
At every time, writing $J_i=\cT_i(0)$, one has
\begin{equation}\label{e:angular-integral}
 \begin{split}
     S={}&J_B-QJ_A+C_B-Q C_A\\
         &+\tfrac12\big(\partial_A n+m\partial_A Q
                            -Q\partial_A m\big)-f m-g n .
 \end{split}
\end{equation}

To prove this, write $\widehat H$ for the unimodular
matrix of $\widehat\Phi$. Direct expansion gives
\[
 \partial_\tau M=t_a^2\widehat H^{-1}\partial_\xi\widehat H,
 \qquad
 \partial_\tau N_2=t_a^2\widehat H^{-1}\partial_\tau\widehat H
                                          +(\partial_\tau M)M.
\]
Thus $M_{21}=-Q$ and
\[
  m_\tau=t_a^2\widehat P_\xi+\widehat Q Q_\tau,\qquad
  n_\tau=-t_a^2 Q_\xi-m Q_\tau+Q m_\tau .
\]
The matrix
\[
       J_{\rm p}=
       \begin{pmatrix}
          -m+Q\widehat Q & -n-Qm+Q^2\widehat Q\\
          -\widehat Q & m-Q\widehat Q
       \end{pmatrix}
\]
has derivative $t_a^2 H_{\rm p}^{-1}\partial_\xi H_{\rm p}$.
Also twice the difference of the first terms on
the right in the evolution of $\cT_i$ and $C_i$,
including the scalar products, is
\[
   t_a^2\partial_i\widehat P_\xi
     -\widehat Q_\tau\partial_i Q+Q_\tau\partial_i\widehat Q
      =\partial_\tau\big(\partial_i m-\widehat Q\partial_i Q\big).
\]
It follows that
\begin{equation}\label{e:angular-unprojected}
       2(\cT_i-J_i-C_i)=\partial_i m-\widehat Q\partial_i Q
                                            -(\cD J_{\rm p})_i .
\end{equation}
Taking the stated combination gives
\eqref{e:angular-integral}. In particular all terms
in $\widehat Q$ cancel.

At a zero of the Ernst speed there is also a
simple formula for the longitudinal derivative.
Using limiting values at this point we have
\begin{equation}\label{e:angular-longitudinal}
        Q_\xi=u_\xi=0,\qquad
          S_\xi=\cL u-\partial_A Q+f+gQ .
\end{equation}
Here and below the value and first derivatives
of $u$ at infinity refer to
$u+v^2\tau/4$ of \eqref{e:small-angle-limit}.
For the verification put $V=1-\widehat P_\tau$.
The physical temporal current is
\[
 H_{\rm p}^{-1}\partial_\tau H_{\rm p}
    =\begin{pmatrix}
       V+Q\widehat Q_\xi & 2QV+Q^2\widehat Q_\xi+Q_\tau\\
       -\widehat Q_\xi & -V-Q\widehat Q_\xi
     \end{pmatrix}.
\]
In the first line of \eqref{e:angular-equations}
the projected divergence of this matrix equals
\[
   2V\partial_A Q-\cL V-\widehat Q_\xi\cL Q
       -2(f+gQ)V+\partial_A Q_\tau-2gQ_\tau .
\]
The terms with $\widehat Q_\xi$ cancel against
the scalar product, and $\cL V$ cancels the
derivative of $\widehat P_\tau$. At zero speed
$V\to1$, $u_\tau$ and its first derivatives tend
to zero, and $Q_\xi\cT_A$ tends to zero. In fact
the terms with decaying currents here decay
exponentially by \eqref{e:small-angle-time}, whereas
the other factors, including $\cT_A$ by
\eqref{e:angular-unprojected}, grow at most
polynomially in $\tau$. This proves
\eqref{e:angular-longitudinal}. The first derivatives
in the parameters of \eqref{e:angular-integral} also
have limits, with $M,N_2$ given by $\Gamma$ of
Section~\ref{s:small-angle}. For the second coefficient
this follows by taking one further term at infinity
in the disk formula for $G$ there, since
$\zeta=t_a/w+O(w^{-3})$. For $C_i$ use
\eqref{e:small-angle-mixed} and its evolution equation.

\subsection{The entering component}

In harmonic coordinates use $q,c,d,N$ in $s$ units
as in Section~\ref{s:long-cone}. For now take an
exact Gowdy family. Let $E$ solve
\[
            E_s=H E,\qquad q E_x=\mathsf V E,
               \qquad \det E=t_a,\qquad \cH=E^t E
\]
in the moving frame, where $H$ is the transverse
velocity block of \eqref{e:transverse}.
The two dimensional metric is
\[
 N^2(-\dd s^2+q^{-2}\dd x^2)
       =e^{2\ell}(-t_a^2\dd\tau^2+\dd\xi^2),
             \qquad N=t_a e^\ell\sqrt{c^2-d^2}.
\]
Normalize $t_a=1,\xi=0,E=I$ at $s=0,x=x_c$
with $x_c$ fixed for all $y$. Thus after rotating
to triangular axes we have the normalization
just used, choosing the integration constant in
$\widehat Q$ accordingly.

To compute the mixed momentum with initial
longitudinal components take the optical vectors
through first order to be
\begin{equation}\label{e:angular-vectors}
       X=q(\partial_x+\ep^2 p^i L_i),\qquad
       T=\ep N E^{-t}(L+a\partial_x),
          \qquad p_s=-2N E^{-1}v/q .
\end{equation}
Here $T$ denotes the two transverse rows, $a_i$
is independent of $s$ and $\ep v$ is the mixed
velocity. The temporal equations
\eqref{e:transverse} hold to first order with
$\iota=3$, the size of the derivatives being
measured in $\partial_x,\ep L_i$. In particular
the terms quadratic in $\ep$ in $X$ are needed
for this calculation.

The coframe in space is
\[
      (N/q)(\dd x-a_i\omega^i),\qquad
                   E(\omega/\ep-\ep p\,\dd x)
\]
to this order. In \eqref{e:angular-metric} this
gives
\[
  B=-p\,\dd x+e^{2\ell}\cH^{-1}
                   (t_a^2 U\,\dd\tau-V_0\,\dd\xi),
  \qquad
  \binom{U_i}{V_{0i}}=(L_i+a_i\partial_x)\binom{\tau}{\xi},
\]
where $L_i$ in the last expression acts at fixed
$s,x$, and $\dd x$ in $B$ is taken at fixed $y$.
Consequently
\begin{equation}\label{e:angular-twist}
 \begin{split}
   \cT={}&\frac{t_a}{N}E^t v
                -\tfrac12(\partial_\tau V_0+t_a^2\partial_\xi U)\\
         &-(\ell_\tau I-\cK_\tau^t)V_0
                              -t_a^2(\ell_\xi I-\cK_\xi^t)U .
 \end{split}
\end{equation}
Indeed the Jacobian of $(\tau,\xi)$ in $s,x$
is $t_a(c^2-d^2)/q$. At the initial point the
mixed momentum becomes
\begin{equation}\label{e:angular-entry}
    J_i=\frac{v_i}{N}
         +q^{-1}\big(((\kappa-c)I+H)a\big)_i
         +L_i\left(\frac12\log\frac{c+d}{c-d}\right).
\end{equation}
In fact the part of $B$ from $a$ is simply
$-(N/q)^2\cH^{-1}a\,\dd x$ on the base. Its
contribution to $\cT$ is
\[
   \frac{t_a}{q}\big((\kappa-c)I+\cK_s^t\big)a .
\]
For the rest $L_i\tau,L_i\xi$ vanish at the
initial point and
$\partial_\tau(L_i\xi)+\partial_\xi(L_i\tau)
=2(d L_i c-c L_i d)/(c^2-d^2)$ there.
This proves \eqref{e:angular-entry}. The
coefficient of $a$ is of order $h^{-2}$ at a
shear reversal.

\subsection{The optical vector in the full solution}

We use the hypotheses of
Theorem~\ref{t:central-projection}, with
$|\partial\log N|\le1$ at entry through eight
ordinary derivatives. Follow the moving plane
continuously from entry as in
Theorem~\ref{t:shear-return}. Use the fit ending at
$s_*$ and its parameters $y$. The centre
$x_c$ on the entering profile is the point over
the cone centre of this fit, the one used for
\eqref{e:central-Q}. Keep this number fixed
in the above normalization for the neighbouring
profiles. By a constant homothety take the
entering lapse in the original $t$ units to be
one at $(x_c,y_*)$.

On the final labels use coordinates $(\xi_\infty,y)$,
where $\xi_\infty$ is the limit of the area
coordinate $\xi$ at a fixed label in the fit.
Thus $\xi_\infty=0$ at $w_*$, and
$\partial_x\xi_\infty\asymp1$ by the area equations.
All the following formulas for vectors use these
label coordinates.

\begin{theorem}\label{t:angular-transfer}
For a choice of frame $L_A,L_B$, normalization
of the fitted lapse and initial $J$ given by
\eqref{e:angular-entry} up to $O(h^{75})$ through
one parameter derivative,
at $w_*$ the new third vector satisfies
\begin{equation}\label{e:angular-output}
      e^{-u(\infty)}\bar D_3
                 =\cL-S\partial_{\xi_\infty}+O(h^{70})
\end{equation}
also through one ordinary derivative, with the
same absolute error bound. On the right use
\eqref{e:angular-integral} in the limit, and
\eqref{e:angular-longitudinal} for the longitudinal
derivative. Here and in \eqref{e:angular-output}
the limits are taken at zero Ernst speed.

At the initial point we have
\begin{equation}\label{e:angular-input}
 \begin{aligned}
 d_1^{-1}L_A&=\partial_\zeta+O(h^{1-\rho_*}),&
 d_2^{-1}L_B&=\partial_\eta+O(h^{1-\rho_*}),\\
 d_2^{-1}J_A&=O(h),&
 d_2^{-1}J_B&=h^{-2}d_2^{-1}D_2^x+O(h^{-1}) .
 \end{aligned}
\end{equation}
The entry $D_2^x$ is in the original time units.
The normalized frame coefficients have bounded
parameter derivatives through order two, and
the last line has first parameter derivatives
bounded respectively by $C h$ and
$C h^{-3/2-\rho_*}$. Also
$|\partial_y u(0)|\le C$.
\end{theorem}

\begin{proof}
We verify the mixed equations with small errors
relative to the optical length. This relative
accuracy is needed even when the absolute error in
the velocity is already exponentially small.
Distinguish the mixed column $v$ from the time
$\upsilon=g_*(s-s_*)$ of the last comparison.
Use an intermediate section
\[
            \upsilon=\omega_0\Pi,\qquad s=s_c,
\]
where $\omega_0>0$ is small, chosen before $\nu$
in \eqref{e:return-budget}. We keep the old moving
plane up to this section. All estimates below
need only a fixed number of spatial derivatives.

\smallskip\noindent\emph{Relative transverse columns.}
Use the straightening at the current time, anchored
at $x_*$, so that $X=q\partial_x$ and the time
derivative at fixed normal labels is
$\partial_s+b\partial_y$. Write $T=X_\perp$ in
this paragraph and put
\[
          W=T^y/N,\qquad T^x=T^y a^0 .
\]
Here $a^0$ is a column indexed by the coordinate
parameters. Denote the fitted fields by a subscript
$\rm g$, taking $E$ for its coframe with the
normalization above. Choose $N_{\rm g}=N$ at
$s_*,x_*$ for every $y$, and define the parameter
frame by the rows of
\[
                     L=(E^t W)(s_*,x_*,y).
\]
Compare with the vectors of \eqref{e:angular-vectors}
using $N_{\rm g},q_{\rm g}$ and $a=L a^0$, keeping
$v$ equal to the measured mixed column. The
identities used in the comparison are
\begin{equation}\label{e:angular-relative}
 \begin{aligned}
 q W_x&=-\mathsf V^t W,\\
  (\partial_s+b\partial_y)W
                 &=-H W+(T b)/N .
 \end{aligned}
\end{equation}
They follow from the $y$ columns of the bracket
$[T_a,X]$ and \eqref{e:transverse}. Taking the
brackets of $\partial_s+b\partial_y$ with $X,T$
gives
\begin{equation}\label{e:angular-drift}
 \begin{aligned}
      q\partial_x b&=2v^t T^y,\qquad b(s,x_*,y)=0,\\
      (\partial_s+b\partial_y)a_i^0
          &=-(\partial_{y^i}b^j+a_i^0\partial_x b^j)a_j^0 .
 \end{aligned}
\end{equation}
In fact the second equation follows by substituting
$T^x=T^y a^0$ in the transport of the $x$ column.
Thus $a^0=O(h^{1/2-\rho_*})$ initially by
\eqref{e:return-rows} and throughout by the
integrable drift bounds below. Its time derivative
costs at most a constant times the size of $b$
and its first derivatives, with the same estimate
after spatial differentiation at the required orders.

Here are the bounds for comparison, through three
derivatives in $x,y$. On $0\le s\le\theta$,
with $t=s/h^2$, they are
\begin{equation}\label{e:angular-early}
 \begin{aligned}
  |N_{\rm g}/N-1|&\le C h^{76}e^{-t/5},\\
  |E^t W-L|+|W-E^{-t}L|&\le C h^{120}e^{-t/5},
          \qquad |b|\le C h^{98}e^{-t/5},
 \end{aligned}
\end{equation}
allowing also an additive $e^{-b_0/h^2}$ in each
bound. On $\theta\le s\le s_0$ the bounds are
$e^{-b_0/h^2}$, and on $s_0\le s\le s_*$ they
are $e^{-b_0\Lambda(s)}$, for some $b_0>0$.
On $s_*\le s\le s_c$ they are
$e^{-\Pi+C\omega_0\Pi}$. In these comparisons
one only needs the shrinking intervals of the
fit and the parameter derivatives on its central
profile.

To see the estimates, integrate first on $x=x_*$
in time, then at each time in $x$. For $\log N$
use the rates $-\kappa,\alpha_3/q$ with the drift
in the time derivative. For $E^t W$ use
\eqref{e:angular-relative}. The derivatives of
this product contain only differences of the two
generators multiplying $E^t,W$ and the drift terms.
In particular there is no large propagator acting
on the difference in the spatial comparison.

For clarity we supply the sizes in these integrations.
On the first interval the errors in $F,q$ in $s$
units are $O(h^{88}e^{-t/3})$ up to an exponentially
small addition, by Proposition~\ref{p:central-transport}
and the extension in \eqref{e:long-fit}. This holds
also for the required extra derivatives. The same
proposition and \eqref{e:long-tilt} give
$b=O(h^{100}e^{-t/2})$. Through four derivatives
the constraints \eqref{e:slab-constraints} give
errors in $\kappa,\alpha_3$ of order at most
$h^{79}e^{-t/4}$, with the same convention for
exponential errors. Indeed the denominator is
at least $c_* h$ in $s$ units and has bounded
derivatives. Subtract before dividing, using
$O(h^{-2}e^{\gamma' t})$ on the fields and the
products \eqref{e:slab-errors} for the constraint
errors. Here $\gamma'$ can be as small as desired
by the ordinary derivative bounds in
Section~\ref{s:harmonic-slab}. We use the same
freedom for each of a fixed number of factors.
The logarithmic lapse derivatives in $x,y$ cost
at most $C e^{\gamma't}$ by integrating its time
equation in the original units.

The further bounds needed here are
\[
     |E|+|E^{-1}|\le C h^{-1}e^{\gamma't},\qquad
        |T/N|+|V/N|\le C h^{57}e^{\gamma't}.
\]
For $E$ the initial spatial transfer and its inverse
cost $O(h^{-1})$, also after differentiation.
Indeed the upper entry of its generator costs
$O(h^{-1})$, the lower one $O(h^{4-\rho_*})$
by \eqref{e:return-plane}, and the diagonal entries
are bounded. Conjugate by $\diag(h,1)$. Thereafter
use $H=O(h)$ in the original units and integrate
the differentiated equations successively.
For the second bound on the logarithmic interval
use \eqref{e:slab-vinputs} with the initial bounds
\eqref{e:return-plane}, \eqref{e:return-rows}.
Removing the common damping by $N$ costs at most
$C(1+t)^C e^{Cht}$ there by the same triangular
integrations as for \eqref{e:slab-first}.
Afterwards use the estimates preceding
\eqref{e:slab-forced} with the common decay rate
as close to one as desired and
$N^{-1}\le C h^2 e^{(1+C\theta+Ch)t}$, increasing
$A_0$ in the logarithmic time. These bounds give
the powers in \eqref{e:angular-early}.

On the fixed interval from $\theta$ the errors
in the fields and the drift are exponentially small
in $h^{-2}$ by \eqref{e:fixed-area-bound} and the
rotation estimate in Proposition~\ref{p:central-transport}.
The excess in the rates over $-\kappa$ for $V,T$
costs $O(1/h)$ in the exponent by
\eqref{e:fixed-area-reference}. For the longer
interval from $s_0$ use \eqref{e:long-fit}, the
constraints and the drift estimate after
\eqref{e:long-tilt}. In particular, on these two
intervals the cost of $E,E^{-1},V/N,T/N$ and
the positive derivatives of $\log N$ is at most
\[
   \exp\big(C\gamma'\theta h^{-2}+C/h+
                    C(\delta+\sqrt\epsilon)\Lambda(s)\big),
\]
omitting the last term before $s_0$. Use
\eqref{e:long-cost} for the coframe and retain
the common damping as in \eqref{e:return-budget}
for the two transports. Equivalently after division
by $N$ their diagonal rates are bounded above
by $C\sqrt K$, using $2c-\kappa$ for $Z/N$.
All these costs are absorbed in the errors by
choosing $\gamma',\delta,\epsilon$ sufficiently
small in the comparisons. In the integrations
from later times use $\Lambda'\ge1$.

Finally up to $s_c$ use \eqref{e:return-flat-gap}
in the unscaled labels. On returning to the old
moving plane its difference bound becomes
$e^{-\Pi+C\omega_0\Pi}$, by integrating the
rotation equation on an interval of length
$O(\omega_0\Pi)$ with bounded velocity and
successive differentiation. Derivatives of the
reference fields cost at most $e^{C\nu\Pi}$ here.
Also $q^{-1},N^{-1}e^{-\Pi},E,E^{-1}$ cost at
most $e^{C\omega_0\Pi}$, by \eqref{e:return-aperture}
and the temporal equations. In particular $T,V$
are bounded by $e^{-\Pi+C\omega_0\Pi}$ and the
drift and the change of parameters since $s_*$
by $e^{-2\Pi+C\omega_0\Pi}$ by \eqref{e:long-tilt}.
The same integrations apply with these bounds,
proving the last assertion after
\eqref{e:angular-early}.

At $s=0,x=x_c$ the coframe is the identity.
Thus $L$ is the entering $T^y/N$ up to $O(h^{120})$.
The initial straightenings cost at most $O(h^5)$
in $x$ and $O(h^4)$ in the parameters. This proves the first
line of \eqref{e:angular-input} and gives
$a_i=T_i^x/N+O(h^{120})$ there. Use
\eqref{e:angular-entry} in the fitted geometry,
with $v$ taken from the actual solution. In $s$
units
\[
     \kappa_{\rm g}=h^{-2}+O(h^{-1}),\quad
     q_{\rm g}=1+O(h^4),\quad
     |H_{\rm g}|\le C/h,\quad
                (H_{\rm g})_{12}=O(h^{1-\rho_*}).
\]
Also $|d_{\rm g}|/c_{\rm g}=O(h^{1-\rho_*})$
and $|\partial_y\log c_{\rm g}|\le C$ initially,
by \eqref{e:return-entry}. The second line of
\eqref{e:angular-input} follows, using
$|d_1/d_2|\le h^{3-2\rho_*}$ and
$|v/N|\le C h^{60-\rho_*}$ there. The differentiated
bounds follow in the same way, and the formula for
$N_{\rm g}$ in terms of $\ell$ gives the initial
bound on $\partial_y u$.

\smallskip\noindent\emph{Accuracy of the mixed momentum.}
Evaluate \eqref{e:angular-twist} in this fitted
geometry with $v$ as above, holding $a$ fixed in
the time differentiation in the formula. We claim
that the two errors in \eqref{e:angular-equations}
integrated in $\tau$ on $\xi=0$ are $O(h^{75})$
in absolute value, also after one parameter
derivative. On the last section both errors are
$O(e^{-\Pi/2})$.

We give the error calculation since an absolute
comparison of velocities followed by division by
the lapse would be insufficient. At each time
freeze $a$ as a function of $x,y$ and use
\eqref{e:angular-vectors} as a first order metric
with these data. One can choose $p$ by its time
equation, with value zero on this slice. The only
first order residuals in the harmonic frame are
the mixed velocity equation and transverse momentum
constraint. In fact the vector equations give the
prescribed second form and rotation, and the
order zero equations hold. Write $\cE_{\rm v}$
and $\cE_{\rm m}$ for the errors in the first line
of \eqref{e:plane-eq} and the corresponding
constraints \eqref{e:plane-mom}, using \eqref{e:R}
and \eqref{e:constraints} before making estimates.
Take their signs to be those of the first order
coefficients of $N_{\rm g}^2\Ric(e_3,e_a)$ and
$N_{\rm g}^2\Ric(n,e_a)$, respectively, with $n$
the unit normal. We write $\cE$ for the pair.

To compare with the true equations put
$\ep=1$ in the first order terms. Compute the
brackets from the rows. In the $y$ columns,
since $X=q\partial_x$, the coefficient $r$ in
\eqref{e:plane-eq} is
\[
            (T_1 T_2^y-T_2 T_1^y)(T^y)^{-1}.
\]
The $x$ column of $[T_a,X]$ gives
$q\zeta_a=T_a q-q\partial_x T_a^x-M_{ab}T_b^x$.
These formulas and $\alpha_a=T_a\log N$ apply
also to the first order terms in the fitted geometry.

On the first interval $|W^{-1}|\le C h^{-63}e^{\gamma't}$
through three derivatives, by
\eqref{e:angular-early} and $W^{-1}$ compared with
$L^{-1}E^t$. Substitution gives differences of
size at most $C h^{100}e^{-t/7}$ through two
derivatives for
\[
             r/N,\qquad \zeta/N,\qquad \alpha_\perp/N
\]
with the respective lapses. For instance in $r/N$
the inverse difference costs
$C h^{120-126}e^{-t/6}$ but multiplies two factors
of size $C h^{57}e^{\gamma't}$. The additive
exponentially small errors in
\eqref{e:angular-early} are understood throughout.
In the two mixed equations the differentiated
terms are those of \eqref{e:slab-vinputs} and
$Xv$ in the constraint. All coefficients of
degree zero in transverse quantities cost at
most $C h^{-2}e^{\gamma't}$ and their changes
at most $C h^{76} e^{-t/5}$. The terms omitted
at first order involve $Z$ or its derivative
as well as a transverse row or mixed field,
or have at least three transverse factors.
This follows also by parity under reversal of both
transverse axes. Use $|Z|\le h^{109}e^{-3t/4}$
as in Proposition~\ref{p:central-transport}.
The drift correction to the time derivative
costs $|b\partial_y v|$. Consequently
$|\cE/N_{\rm g}|\le C h^{94}e^{-t/8}$ through
one derivative. The same substitutions on the
later intervals give the exponential errors after
\eqref{e:angular-early}, decreasing $b_0$ and
increasing $C$ if necessary. For the inverse on
these intervals use $L^{-1}E^t$ again.

We spell out the change of variables for these
errors. Omit the subscript $\rm g$ on the fitted
fields and put
\[
  \Delta=c^2-d^2,\qquad
  \cA=\frac{t_a}{q}\big((\kappa-c)I+\cK_s^t\big).
\]
In the order of \eqref{e:angular-equations} the
residuals are
\[
 \begin{aligned}
  \Delta\,\mathfrak r_\xi
     &= E^t(c\cE_{\rm m}+d\cE_{\rm v})/N
                        +(d/t_a)\cA\,\partial_s a,\\
  \Delta\,\mathfrak r_\tau
     &= t_a E^t(d\cE_{\rm m}+c\cE_{\rm v})/N
                        +c\cA\,\partial_s a .
 \end{aligned}
\]
Indeed $\ep L_i=E_{ai}e_a-\ep a_i\partial_x$ at
$p=0$. Changing the base coordinates in this
identity adds only longitudinal and normal terms
of first order, paired against vanishing zeroth
order Ricci components. Now
$\Delta\partial_\tau=c\partial_s+qd\partial_x$
and $t_a\Delta\partial_\xi=d\partial_s+qc\partial_x$.
The two last terms restore the time dependence
of $a$ in the expression $\cA a$ computed after
\eqref{e:angular-entry}.

On the first interval the
change and one parameter differentiation at fixed
$\tau,\xi$ together cost less than $C h^{-12}$,
since $c\pm d\gtrsim h$ and the
area variables have bounded derivatives in $s,x,y$.
In this cost one can include a time derivative
of the subtracted equations. It uses one extra
spatial derivative and at most $C h^{-2}e^{\gamma't}$
for each of two factors, by
\eqref{e:slab-null}, \eqref{e:plane-eq} and
\eqref{e:angular-relative}.
For the last terms, differentiating the first
equation of \eqref{e:angular-drift} gives
$\partial_s b=O(h^{96}e^{-t/6})$ through one
spatial derivative, up to an exponentially small
addition. The second equation and $a=L a^0$
then give $|\partial_s a|+|\partial_s^2 a|
\le C h^{150}e^{-t/6}$ with the same convention.
The drift equations preserve the exponential
estimates on the later intervals. From $s_0$
the inverse area and speed cost at most
$C e^{C(s-s_0)}$, with the
same type of bound for derivatives. Up to $s_*$
these factors are absorbed by $\epsilon\ll b_0$.
Afterwards their cost is at most $e^{C\omega_0\Pi}$.
Choosing $\omega_0$ small proves the claim by
integration. The path $\xi=0$ stays in the
comparison regions since it is a timelike line
inside the fitted cone.

\smallskip\noindent\emph{Reading the vector.}
Work on $s=s_c$ at the point of $\xi=0,\ y=y_*$.
In this paragraph omit the subscript $\rm g$ on
the fitted fields, and use triangular axes for
$T,v$. At this point
\[
      t_a\le e^{-\omega_0\Pi/2},\qquad
       |\xi-\xi_\infty|+|d|^2
                          \le C(1+\Pi)^C t_a^2 ,
\]
also with ordinary derivatives, by the inverse
clock estimates and the area equations. Hence
the point and $w_*$ are separated by at most
$C(1+\Pi)^C t_a^2$ in the labels. At the point
$e^u=e^{-\Pi+O(C\nu\Pi)}$. Indeed up to $s_*$
the logarithmic lapse change on the central label
is $-\Pi$ up to bounded errors by the comparison.
There $|\widehat P|\le C/h$ and
$|\log t_a|\le C\epsilon\Lambda_*+C$.
From then to $s_c$ the rate of $u$ at the
centre is exponentially small by
\eqref{e:small-angle-time}.

More precisely, at $\xi=0$ all the estimates in
\eqref{e:small-angle-time} have costs at most
$e^{C/h}$ through the required derivatives by
\eqref{e:central-gap}. Thus $u_\tau,Q_\tau$
and the spatial Ernst current in optical units
are $O(e^{-c\omega_0\Pi})$ at $s_c$ through one
derivative. For $u_\tau$ this uses the vanishing
of the first derivative of the squared limiting
speed. Values and first parameter derivatives of
$u,Q,C_i,M,N_2$ agree with their limits at this
accuracy, using the evolution for $C_i$ and
the disk formula as above.
Include the integral of the time equation error
up to this section in $J_i$, a change of
$O(h^{75})$ through one parameter derivative by
the preceding comparison. Then
\eqref{e:angular-integral} gives the projected
$\cT$ to accuracy $O(e^{-c\omega_0\Pi})$ with
these derivatives. The longitudinal derivative
has the same accuracy by the momentum equation
and \eqref{e:angular-longitudinal}. In particular
the term $Q_\xi\cT_A$ is exponentially small by
\eqref{e:angular-unprojected}. In passing from
fixed time to the section, derivatives of its time
coordinate cost at most a polynomial in $1+\Pi$,
and the time derivatives in this calculation are
exponentially small.

Put $Y=(-Q,1)^t$. In triangular axes
$E Y=(0,t_a e^{\widehat P/2})^t$, and
\[
     \cK_\tau Y=(Q_\tau/2,0)^t+
                             (-1+\widehat P_\tau/2)Y .
\]
Therefore \eqref{e:angular-twist} gives, through
one derivative,
\begin{equation}\label{e:angular-B}
       S=\frac{t_a^2 e^{\widehat P/2}}{N}v_B
                   -Y^t V_0+O(e^{-c\omega_0\Pi}).
\end{equation}
Indeed $\partial_\tau V_0$ is exponentially
small by $\xi_s=-t_a d$, and the terms
multiplying $t_a^2$ in the second part of the
formula cost at most $e^{C/h}(1+\Pi)^C$ after
projection. Use $\cK_\xi Y=(Q_\xi/2,0)^t+
\widehat P_\xi Y/2$.

We now compare the two choices of axes at $s_c$.
Keep $s_*,s_c,s_f$ fixed when differentiating
in the labels. Through one derivative the required
vector at $s_f$ is
\begin{equation}\label{e:angular-rotation}
         \bar D_3=\frac1c\left(T_B-\frac{v_B}{c}X\right)
                        +O(e^{-\Pi-c'\omega_0\Pi}),
\end{equation}
using the actual rows at $s_c$ in $s$ units.
We justify the precision in this rotation.
Allow a factor $e^{C\nu\Pi}$ on the estimates
in the next calculation. Use a Fermi frame oriented
by the final triangular comparison axes, in the
order $A,B,\xi$. The first two optical rows are
$O(e^{-\Pi})$ by \eqref{e:return-flat-gap},
since they vanish in the reference solution.
The same is true of $T_A,T_B$ at $s_c$. In fact
\eqref{e:angular-early} and its last interval
estimate give, up to $O(e^{-2\Pi+C\omega_0\Pi})$,
\[
       T_A=N e^{\widehat P/2}(L_A+a_A\partial_x),
       \qquad
       T_B=\frac{N e^{-\widehat P/2}}{t_a}
                             Y^t(L+a\partial_x).
\]
The change of parameter labels from $s_*$ costs
less than the stated error. Since $X^x\asymp t_a$,
the two entries mixing the third direction with
the plane in the relative rotation are therefore
$O(e^{-\Pi}/t_a)$. This holds also for their
derivatives, using the $x$ coefficients in the
same comparison. The rotation within the plane
is $O(e^{-c'\omega_0\Pi})$ by the integral of
the triangular angular rate from $s_c$, as in
\eqref{e:return-weak-current}, and the earlier
bound on the old frame rotation error.

Write $\theta$ for the coefficient of the old
third direction in the Fermi $B$ axis. The
$B,\xi$ velocity in the Fermi frame is
$O(e^{-\Pi})$ by comparison. In old triangular
axes the $A,B$ velocity is $O(e^{-c'\omega_0\Pi})$,
and the difference of the third and $B$ diagonal
entries is $c+O(e^{-c'\omega_0\Pi})$. Indeed
the fitted difference is $c(1+u_\tau)$ up to
terms with $d$ or a time derivative of
$\log(c^2-d^2)$, all exponentially small by
the area estimates. Conjugating the velocity
between the frames first gives $|v|\le C e^{-\Pi}/t_a$
and then
\[
            v_B+c\theta=O(e^{-\Pi-c'\omega_0\Pi}/t_a),
\]
decreasing $c'>0$. Multiplication by $X$ gives
the desired precision on the Fermi row at $s_c$.

This row changes by at most $O(e^{-\Pi-c'\omega_0\Pi})$
on the rest of the interval. Indeed in
\eqref{e:transport} the $B,B$ and $B,A$
coefficients are $O(e^{-c'\omega_0\Pi})$ with
one derivative. For the diagonal use that its
leading term in the comparison is $c$ times
the squared Ernst speed divided by four. The
limiting coordinate of this label is within
$C(1+\Pi)^C t_a(s_c)^2$ of the pole. The
$B,\xi$ coefficient costs $O(e^{-\Pi})$ and
the $\xi$ row is $O(e^{-c'\omega_0\Pi})$.
Now integrate and use the final lapse change,
since $c(s_f)-c(s_c)$ is exponentially small.
The final rotation in Proposition~\ref{p:return-plane}
costs $O(e^{-2\Pi})$ on the row. This proves
\eqref{e:angular-rotation}, taking $\nu$ small
enough compared with $\omega_0$.

Finally $X\xi=c t_a$ up to the comparison error,
and $N e^{-\widehat P/2}/(t_a c)=
e^u\sqrt{1-d^2/c^2}$. Thus in $(\xi,y)$ on
$s_c$, \eqref{e:angular-rotation} gives
\[
   e^{-u}\bar D_3=\sqrt{1-d^2/c^2}\left(
       \cL+\left(Y^t V_0-\frac{t_a^2e^{\widehat P/2}}{N}v_B\right)
                   \partial_\xi\right)+O(e^{-c'\omega_0\Pi})
\]
on decreasing $c'>0$. The coefficient in parentheses is $-S$ to the
required accuracy by \eqref{e:angular-B}.
Replacing $\xi$ by $\xi_\infty$ costs exponentially
little, using the bound through two derivatives
on their difference. One can move the evaluation
of the final row back to $w_*$ at the same
precision by \eqref{e:return-small-rows} through
two derivatives. The remaining exponential error
after division by $e^{u(\infty)}$ is smaller than
$h^{70}$, also after differentiation. This proves
the theorem.
\end{proof}
\section{Propagation of the inclination}
\label{s:axis-slope}

The entering longitudinal component in
\eqref{e:angular-entry} has two effects. It makes
the new direction almost parallel to the former
axis in the spatial labels, even as the direction
of contraction turns through a right angle in
the orthonormal frame. It also makes the new
quadratic coefficient depend almost entirely on
the longitudinal variation of the reading.

Fix $M_0=1$ in \eqref{e:central-hyp} and take a
sufficiently small fixed $\eta_0$ as in
Theorem~\ref{t:central-gap}. Use the entry conditions
\eqref{e:return-entry}, \eqref{e:return-top},
\eqref{e:return-plane} and \eqref{e:return-rows}
with the orders of Proposition~\ref{p:return-plane}.
Write
\[
                         a_2=d_2^{-1}D_2^x .
\]

\begin{theorem}\label{t:axis-slope}
There are constants $R_0,h_0>0$ such that, if
$0<h<h_0$ and throughout the entering box
\begin{equation}\label{e:axis-slope}
        |\Re p_2|\le1,\qquad
        |a_2|\ge R_0\sqrt h,\qquad
                   \|\partial\log N\|_{C^8}\le1 ,
\end{equation}
then at every central minimum of
Theorem~\ref{t:central-gap} the new observation
of Theorem~\ref{t:shear-return} satisfies all
the same conditions. Write $a_2^\circ$ for the
value at the entering point of \eqref{e:angular-input}
and $u_\infty=u(\infty)$ in \eqref{e:angular-output}.
Then
\begin{equation}\label{e:axis-slope-gain}
 \begin{aligned}
      |\Re\bar p_2|&\le C h^{1/3},&
           \frac{|\bar a_2|}{\sqrt{\bar h}}
             &\asymp\frac{|a_2^\circ|}{h^3\log(1/h)},\\
      \bar h^3&\asymp e^{u_\infty}\frac{|d_2 a_2^\circ|}{h^3},&
                       |Z^\beta|&\le C h^{3/2}|Z^x|
 \end{aligned}
\end{equation}
with $Z$ in the entering labels as in
\eqref{e:null-tilt}. More precisely,
\begin{equation}\label{e:axis-direction}
       |Z|\asymp h,\qquad
       |Z^\eta|\ge c h^{3/2+\rho_*}|Z|,\qquad
       |Z^\zeta|\le C h^{1-\rho_*}|Z^\eta| .
\end{equation}
In particular the inclination
divided by the square root of the scale tends
uniformly to infinity in modulus.
\end{theorem}

\begin{proof}
The entry assumptions give the remaining hypothesis
on $B_{22}$ of \eqref{e:central-hyp}. Apply
Theorems~\ref{t:central-gap} and
\ref{t:central-projection}. Use the coordinates
$(\xi_\infty,y)$ of Theorem~\ref{t:angular-transfer},
writing $\xi$ for $\xi_\infty$. All estimates on
the fitted profiles below are at the selected pole.

\smallskip\noindent\emph{Size and variation of the slope.}
Put
\[
          Y=\frac{e^{-u_\infty}}{d_2}\bar D_3
                         =b\partial_\xi+Y^y\cdot\partial_y .
\]
By \eqref{e:angular-longitudinal}, \eqref{e:angular-input}
and Theorem~\ref{t:central-variation}, we have
\begin{equation}\label{e:axis-slope-variation}
 \begin{aligned}
  b&=-h^{-2}a_2^\circ+O(h^{-3/2}),&
    |b_\xi|+|\partial_y u_\infty|&\le C h^{-3/2},\\
  |\partial_y b|&\le C h^{-7/2},&
               \partial_\xi u_\infty&=0,\\
  |Y^y|+|\partial_y Y^y|&\le C,&
                           |\partial_\xi Y^y|&\le C h^{10}.
 \end{aligned}
\end{equation}
Indeed $f/d_2,g/d_1$ and their first derivatives
are bounded by the frame estimates there. In
\eqref{e:angular-integral} use $|m|+|Q|\le C/h$
by \eqref{e:central-infinity} and
\eqref{e:central-Q}. The first and second derivatives
in $y$ cost at most $C h^{-2}$, and $n$ costs at
most $C h^{-3}$ through order two by
\eqref{e:central-variation}. Every term with a
derivative $\partial_A$ has the additional small
ratio $|d_1/d_2|\le h^{3-2\rho_*}$ on division by
$d_2$. The same applies to $C_A$, since the mixed
variation is linear in the parameter direction.
Thus the variation $C_B/d_2$ costs $O(h^{-3/2})$
and all the terms after the first line of
\eqref{e:angular-integral} together cost $O(h^{-1})$
in these units. One more parameter differentiation
gives the bound stated for $\partial_y b$. For
$b_\xi$ the momentum equation in
\eqref{e:angular-longitudinal} uses only the first
derivatives in $y$. Finally the error in
\eqref{e:angular-output} divided by $d_2$ costs
less than $h^{10}$ through one derivative.

Choose $R_0$ larger than twice the constant in
the first error in \eqref{e:axis-slope-variation}.
Consequently $|b|\asymp h^{-2}|a_2^\circ|\gtrsim h^{-3/2}$.
The change between $(\xi,y)$ and the entering labels has
bounded first derivative and inverse, and
$\partial_\xi x\asymp1$. This follows as in
\eqref{e:null-end}, since the normalizations of
the area and the origin in $\xi$ have bounded
derivatives in $y$. Also $\partial_x y=O(h^4)$
by the straightening estimates in
Section~\ref{s:shear-return}. By \eqref{e:angular-output}
and \eqref{e:angular-input},
\[
          Y^y=(1,0)+O(h^{1-\rho_*})
\]
since $|Q d_1/d_2|\le C h^{2-2\rho_*}$. Returning
to the entering labels costs $O(h^4|b|)$ in
these components, with $|b|\le C h^{-3/2-\rho_*}$
by \eqref{e:return-rows}. Thus $Y^\beta$ has
the same estimate and $|Y^x|\asymp |b|$.
This proves the directional bounds for $Z$,
which is a multiple of $Y$.

\smallskip\noindent\emph{The second longitudinal derivative.}
Use the transport at entry for the fit ending at
$s_*$. Change the sign of the reading as at the
end of Section~\ref{s:second-shear}, and take the
imaginary parts of the first row in
\eqref{e:shear-reading} as a real vector $R$.
Then in a neighbourhood of the pole,
\begin{equation}\label{e:axis-reading}
              \cJ(s_*)=-1+2|R|^2 .
\end{equation}
At the pole $R=0$, and
\begin{equation}\label{e:axis-phase}
 \begin{gathered}
            |R_\xi|\asymp h^{-1},\qquad
                         |R_{\xi\xi}|\le C h^{-5/3},\\
 |\partial_y R|\le C h^{-1/2},\qquad
 |\partial_y R_\xi|\le C h^{-3/2},\qquad
                         |\partial_y^2 R|\le C h^{-1}.
 \end{gathered}
\end{equation}

For the upper bounds other than that on $R_{\xi\xi}$
use the generator \eqref{e:shear-generator}
on the two intervals parametrized by $x/|x_\pm|$
as in \eqref{e:shear-reading}. In the initial
normalization of \eqref{e:central-graph}, indicated
by the subscript $\mathrm{in}$, we have
\[
      \lambda=-\xi_{\rm in}(x_c,y)-\rho_{\rm in}(x_c,y)\,\xi .
\]
Thus $\lambda_\xi=-1+O(h^{2-\rho_*})$. The parameter
derivatives in $y$ of $\lambda$ at fixed $\xi$
through order two are $O(h)$ by
\eqref{e:central-graph}. Thus the generator after
one or two derivatives in $h\partial_\xi$ and
$\sqrt h\,\partial_y$ has bounded integral norm.
In fact the weight after removal of the inverse
square root at each end has bounded derivatives,
with parameter derivatives of order $O(h)$,
and the shear divided by $h^2$ has derivatives
in $y$ of size $O(h^{-1/2})$. Differentiate
the unitary propagation to obtain the bounds.
The lower bound on $|R_\xi|$ follows from
\eqref{e:shear-reading}, since $|\cos\alpha|$
is close to one and $|F'|$ is bounded below.

To estimate $R_{\xi\xi}$ retain the entire middle
transfer on $|x|\le h^{1/6}$. Its first two
derivatives in $h\partial_\xi$ are $O(h^{1/3})$.
Indeed $|z|\le1/2$ there, so either derivative
of the generator has integral norm bounded by
\[
          C\int_{-h^{1/6}}^{h^{1/6}} (|x|+\sqrt h)\,\dd x .
\]
Use unitarity again. On the outer intervals keep
the full diagonal phases $\theta_\pm$, integrating
the signed eigenvalue from $\pm h^{1/6}$ out to
$x_\pm$ with the weight $(1-z^2)^{-1/2}$. Then
the two entries of the first row have the form
\[
        A_{\rm m} e^{i(\theta_+-\theta_-)},\qquad
        B_{\rm m} e^{i(\theta_++\theta_-)}
\]
up to $O(h^{1/3})$ through two derivatives in
$h\partial_\xi$, where $A_{\rm m},B_{\rm m}$
are the entries of the middle transfer.

In fact fix both ends by an affine change on each
outer interval. The first two $\lambda$ derivatives
of $x$ cost $O(|x|)$. The diagonalizing angle
and its total variation cost $O(h^{1/3})$ also
with these derivatives, since the two coefficients
of \eqref{e:central-lax} satisfy for $0\le j\le3$
\[
  |\partial_x^j(D_1/D_3)|
        \le C |x|^{-j}(\sqrt h/|x|+h^{1-\rho_*}|x|).
\]
The weight with the endpoint singularity removed
and the diagonal eigenvalue multiplied by $h$
have bounded ordinary $\lambda$ derivatives through
order two. Thus the first and second derivatives
in $h\partial_\xi$ of every partial diagonal
integral cost respectively $O(1)$ and $O(h)$.
The integrated errors from \eqref{e:return-entry}
cost $O(h^{1/2-\rho_*})$ with these derivatives.
Conjugating by the diagonal propagation as in
\eqref{e:shear-reading} gives the asserted error.

It follows that the second derivative of each
imaginary part in $h\partial_\xi$ equals the
negative square of the corresponding phase
derivative times that imaginary part, up to
$O(h^{1/3})$. At $R=0$ this gives the remaining
bound in \eqref{e:axis-phase}.

\smallskip\noindent\emph{The quadratic coefficient.}
Write $D=\bar D_3$.
The estimates \eqref{e:axis-slope-variation} and
\eqref{e:axis-phase} give
\[
        |YR|\asymp |b|/h,\qquad
        |Y^2R|+|(Yu_\infty)YR|\le C h^{1/3}|b|^2/h^2 .
\]
Indeed the second longitudinal derivative has
just been estimated. Among the terms differentiating
$b$, the bounds relative to $|b|^2/h^2$ are
$O(h^{-1/2}/|b|+h^{-5/2}/|b|^2)=O(\sqrt h)$. The same
first term suffices for the derivative of
$u_\infty$. Thus $|D^2R|\le C h^{1/3}|DR|^2$.

For $P_1$ of \eqref{e:return-differential} we have
\[
           \cJ(s_*)=-\cos(2\pi |P_1|)+O(e^{-6\Pi})
\]
through three derivatives in the labels by the
same comparison as in that equation, using
\eqref{e:small-angle-time} also for the third
derivative. For the polynomial choices at the
last section only the jets at the centre are used.
Take two and three derivatives in $D$ and use
\eqref{e:axis-reading}. Since $|P_1|\le e^{-6\Pi}$
at the centre and $\bar h^3=|DP_1|$ satisfies
\eqref{e:return-new-h}, this gives
\[
   \pi|DP_1|=(1+o(1))|DR|,\qquad
   \pi^2\Re(\overline{DP_1}D^2P_1)
                =DR\cdot D^2R+O(h|DP_1|^3) .
\]
For example the third derivatives at zero of
the two quadratic terms are twelve times the
corresponding inner products. All errors with
a factor $P_1$ are exponentially small even after
division by $|DP_1|^3$, by the derivative bounds
of Section~\ref{s:shear-return}. This proves the
bound on $\Re\bar p_2$ by \eqref{e:return-second}.
Also $\bar h^3=|DP_1|\asymp |d_2| e^{u_\infty}|b|/h$,
so $|Z|=|D|/\bar h^3\asymp h$.

\smallskip\noindent\emph{Inclination on the smaller box.}
The Hessian comparison also gives
$|\partial_\xi P_1|\asymp1/h$ and
$|\partial_y P_1|\le C h^{-1/2}$ by
\eqref{e:axis-phase}. In particular
\[
    |\Re(\overline{YP_1}\,\partial_\xi P_1)|\asymp |b|/h^2,
    \qquad
    |\Im(\overline{YP_1}\,\partial_\xi P_1)|
                                      \asymp\log(1/h)/h .
\]
For the real part use $YP_1=b\,\partial_\xi P_1+O(h^{-1/2})$.
For the imaginary part take the determinant of
the Hessian comparison on $Y,\partial_\xi$.
Indeed $|\det(R_\xi,R_\eta)|\asymp\log(1/h)/h$
by the phase Jacobian in \eqref{e:shear-phases},
the simple zero estimates of \eqref{e:shear-reading}
and $|\lambda_\xi|\asymp1$. The projection of
the kernel of $\dd R$ is $L_*=\RR(o(1),1)$ by
Theorem~\ref{t:central-projection}, and $Y^y=(1+o(1),o(1))$
by \eqref{e:angular-input} and $|Q|\le C/h$.
Hence replacing $R_\eta$ by $YR$ preserves this
order of the determinant.

Take $T=X_2(0)$ in the order and time units
of \eqref{e:return-damped}, so it is parallel to
$\partial_\xi$ at the centre in our coordinates.
With $\omega=ZP_1$ as in \eqref{e:return-second},
the choice of $E_1$ in Proposition~\ref{p:return-plane}
gives exactly
\[
       T=\Re(\bar\omega\,TP_1)Z+\Im(\bar\omega\,TP_1)E_1 .
\]
The imaginary coefficient has magnitude at
least $e^{-C\nu\Pi}$ by the proof of that proposition.
Hence at the centre
\[
       \frac{\bar a_2}{\sqrt{\bar h}}=
            \frac{\Re(\bar\omega\,TP_1)}
                 {\Im(\bar\omega\,TP_1)}+o(1) .
\]
Indeed \eqref{e:return-damped} gives the second
row up to a scalar and an error exponentially
small compared with both the row and the lower
bound for the imaginary coefficient. The last
constant rotation of the two short directions
has the same precision. The two chart scalings
then supply the factor $\sqrt{\bar h}$. The
variation of the ratio over the smaller box is
$O(\bar h e^{C\nu\Pi})$ by the derivative estimates
used for \eqref{e:return-rows}. Since $T$ is
parallel to $\partial_\xi$ and $D$ to $Y$, the
preceding two estimates give the stated growth
of the inclination.

Finally the new lapse satisfies the derivative
bound in \eqref{e:axis-slope}. Indeed integrate
the trace equation through nine derivatives in
the original labels and use the final lapse
change of Section~\ref{s:shear-return}. The cost
before scaling is at most $e^{C\nu\Pi}$ in these
derivatives by the comparison estimates there,
and every positive order gains at least a factor
$\bar h$ on scaling. This finishes the proof.
\end{proof}

\subsection{The size of the return}

At a central minimum we can bound the loss of
optical length from above and below. The loss
is distributed over many singular values of
comparable logarithmic size.

\begin{corollary}\label{c:central-scale}
Under the hypotheses of Theorem~\ref{t:axis-slope},
on the fit ending at $s_*$,
\begin{equation}\label{e:central-scale}
     \log(1/\bar h)\asymp\Pi\asymp\Lambda_*\asymp h^{-2},
                   \qquad t_f=s_f/h^2\asymp h^{-4}.
\end{equation}
More precisely, for $\mathscr A$ in
\eqref{e:action-number},
\begin{equation}\label{e:axis-action}
           3 h^2\log(1/\bar h)\longrightarrow\mathscr A .
\end{equation}
Here $t_f$ is the elapsed harmonic time from
one observation to the next. For the positive pole
of the Ernst transform, write $s_j$ for the singular
values of $T(K)$ as in Theorem~\ref{t:shear-length}.
There exist $c,C>0$ independent of $h$ such that
\[
      e^{-C/h}\le s_1\le s_{\lfloor c/h\rfloor}
          \le e^{-c/h},\qquad \#\{j:s_j\le1/2\}\le C/h .
\]
\end{corollary}

\begin{proof}
Use the spectral units of Section~\ref{s:central-variation}.
By \eqref{e:action-sobolev} the jump satisfies
$\|K_w\|_p\le C_p/h$ for $1<p<6/5$.
Consequently $\|K(\cdot+v)-K\|_2^2\le
C\min(1,(|v|/h)^p)$ by boundedness of $K$.
The commutator of the Hardy projection with $K$
has kernel proportional to the difference quotient,
so its Hankel block satisfies
\[
 \|H_K\|_2^2=\sum_j(1-s_j^2)
    \le C\int_{\RR}\|K(\cdot+v)-K\|_2^2\,\frac{\dd v}{v^2}
    \le C/h .
\]
This gives the upper count. For $s_j\ge e^{-\mu/h}$
we have $-\log s_j\le C(1+\mu/h)(1-s_j^2)$.
By Theorem~\ref{t:central-action},
\[
          -\sum_j\log s_j=u(0)-u_\infty
                           =(\mathscr A+o(1))h^{-2}.
\]
Thus for $\mu>0$ sufficiently small the terms
with $s_j<e^{-\mu/h}$ account for at least half
of this sum. Each costs at most $C/h$ by
\eqref{e:central-gap}, proving the lower count.
For the order of the loss alone one can also
combine this spectral bound and the Hankel
estimate with \eqref{e:length-many}. Its entry
bounds \eqref{e:length-entry} follow from
\eqref{e:central-current} and the graph slope bound.

The entering normalization of
Theorem~\ref{t:angular-transfer} gives
$|u(0)|=O(\log(1/h))$. Since $d_2,a_2^\circ$
and their reciprocals have polynomial bounds,
\eqref{e:axis-slope-gain} gives \eqref{e:axis-action}.
The remaining assertions follow
from \eqref{e:return-size}, \eqref{e:return-budget}
and \eqref{e:return-final}.
\end{proof}

\subsection{A common time for a curve of minima}

The section on which we change directions can be
chosen before locating the individual minima.
This permits comparisons of observers occupying
different parts of a single curve.

\begin{corollary}\label{c:central-time}
Under the hypotheses of Theorem~\ref{t:axis-slope}
we may replace \eqref{e:return-stop} by
\begin{equation}\label{e:central-time}
   s_*=s_0+\tfrac15\epsilon h^{-2},\qquad
           h^{-2}\le\Lambda_*\le C h^{-2}.
\end{equation}
The upper constant is independent of the small
parameters $\nu,\delta,\epsilon$ in the comparison.
The conclusions from Theorem~\ref{t:shear-return}
through Corollary~\ref{c:central-scale} hold with
this choice, retaining \eqref{e:return-final}.
All estimates apply uniformly for $|\zeta|\le1/4$
in place of $\zeta=0$. A central minimum selected
in a fixed interior subinterval of the allowed
$|\eta|$ interval at $\zeta=0$ continues over
this range with
\begin{equation}\label{e:central-tangent}
         |\partial_\zeta x_*|\le C h,\qquad
                  |\partial_\zeta\eta_*|\le C h^{1/2-\rho_*}
\end{equation}
at the common section, in the entering labels.
\end{corollary}

\begin{proof}
The time in \eqref{e:central-time} is covered by
Theorem~\ref{t:long-cone} at every label in the
comparison, since $\Lambda\ge h^{-2}$. In particular
we have the actual minima and can fit at this time.
The change of the entering profiles and centres is
exponentially small as in Section~\ref{s:shear-return}.
Hence \eqref{e:central-gap} applies and the spectral
calculation in Corollary~\ref{c:central-scale} gives
at the centre of each fit
\[
        0\le u(0)-u(\tau,0)\le u(0)-u_\infty\le C h^{-2}.
\]
This calculation uses only the entering graph.
In particular it precedes any comparison beyond
the chosen section.

Use the two points of $\xi=0$ at $s_0,s_*$ in
the fitted solution, with the normalization in
Section~\ref{s:angular-transfer}. Their area times
are between zero and $C(1+s_*)$, since at fixed
$\xi$ the rate is $(c^2-d^2)/c$. By the equation
for $u$ the Ernst coordinate satisfies
\[
       |\widehat P(\tau,0)|
            \le 2\sqrt{\tau(u(0)-u(\tau,0))}\le C h^{-2}.
\]
Thus the logarithm of the fitted lapse
$t_a e^{u+\widehat P/2}\sqrt{c^2-d^2}$ changes by
at most $C h^{-2}$ between these two points.
On either section the oscillation of this logarithm
over the segment is at most $C h^{-2}$ as well,
by $|\alpha_3|\le C h^{-2}$ and the length bound
in units of $q$ in the proof of \eqref{e:long-gain}.
Comparing at the fixed central label by
\eqref{e:long-backward} and the constraints gives
$H(s_*,w_*)\le C h^{-2}$ in \eqref{e:long-gain}.
This proves \eqref{e:central-time}. The constants
used here are those of the entering profiles,
the fixed area interval and \eqref{e:long-gain}.
Only the smallness threshold for $h$ needs to
depend on the subsequent choices of losses.

Consequently $s_*-s_0\asymp\epsilon\Lambda_*$.
On the last quarter of this interval we have
$s-s_0\ge\epsilon h^{-2}/8$, so the argument
preceding \eqref{e:return-aperture} gives bounded
$M$ there and $K(s_*)\le C$. The aperture bounds
and \eqref{e:return-weak-current} follow as before
with $\chi=e^{-c_4\epsilon\Lambda_*}$, decreasing
$c_3,c_4$ if needed. These are the only uses of
the lower bound on the time. The upper time test,
\eqref{e:return-budget} and \eqref{e:return-high}
still hold. Thus the last comparison, the row
estimates of Proposition~\ref{p:return-plane}
and the proof of Theorem~\ref{t:axis-slope}
apply unchanged.

Finally one can translate the centre of the
$\zeta$ interval anywhere in $|\zeta|\le1/4$,
using fixed interior margins in the initial box.
At fixed $\lambda,\eta$ the derivative of the
entering transport in $\zeta$ is
$O(h^{1/2-\rho_*})$ as in the proof of
Theorem~\ref{t:central-projection}. The two phases
therefore vary at this rate on the selected curve
by the inverse estimate of \eqref{e:shear-reading}.
By \eqref{e:shear-phases} the derivatives of
$\lambda,\eta$ are respectively $O(h^{3/2-\rho_*})$
and $O(h^{1/2-\rho_*}/\log(1/h))$. The derivative
of $x_*$ in $\lambda$ is bounded by
\eqref{e:shear-centre}, and at fixed $\lambda$
the derivatives in $y$ cost $O(h)$ by the
argument of \eqref{e:null-end}.
The fixed interior margin thus suffices throughout.
The change from the first to the terminal fit
preserves these estimates by the differentiated
comparison at entry. The changes of labels from
the entering chart are $O(h^4)$ in $C^1$, so one
can use $\zeta$ in either chart as parameter,
starting with a slightly larger interval.
\end{proof}

The transverse size of the next observation
admits a description independent of the choice
of axes on the final section.

\begin{lemma}\label{l:central-spacing}
On a curve of Corollary~\ref{c:central-time}
put $r(\zeta)=\bar h(\zeta)^{3/2}$. There is a
positive $C^1$ function $r_0$ with
\begin{equation}\label{e:central-spacing}
           r_0/r=1+O(\chi),\qquad
                 |\partial_\zeta\log r_0|\le e^{C\nu\Pi},
            \qquad \chi=e^{-c_4\epsilon\Lambda_*}.
\end{equation}
\end{lemma}

\begin{proof}
Use entering labels throughout. Write
$H_*=\partial^2\cJ(s_*,w_*)$ for the Hessian
of the actual reading. Let $D_i^f$ be the three
optical vectors in the original Fermi frame in
$s$ units at $(s_f,w_*)$. Take
\[
       r_0^4=\frac{1}{4\pi^2 g_*^2}
                     \sum_i H_*(D_i^f,D_i^f).
\]
Indeed the sum is invariant under the final
rotation. The lapse change divides each row by
$\widehat c(s_f)=g_*(1+O(\chi))$, as in the
proof of \eqref{e:return-weak-current}. Hence
by \eqref{e:return-differential} the third row
gives $(1+O(\chi))|\bar D_3P_1|^2$ up to
$O(e^{-6\Pi})$. The other two rows contribute
$O(e^{-(4-C\nu)\Pi})$ by \eqref{e:return-small-rows}.
This proves positivity and the first estimate
by \eqref{e:return-new-h}.

Locally the same fit at $s_*$ computes the reading
at all nearby labels. Thus $H_*$ and its derivative
along the curve have polynomial bounds in $h^{-1}$
by \eqref{e:axis-reading} and \eqref{e:axis-phase}.
Indeed the third derivatives of the squared length
at a zero use only first and second derivatives
of $R$, and the change to the entering labels
through order two has polynomial cost by the
centring equation at entry.
By \eqref{e:long-two}, integration of the trace
and \eqref{e:central-tangent},
\[
       |\partial_\zeta\Pi|+|\partial_\zeta g_*|
                  +|\partial_\zeta s_f|\le e^{C\delta\Lambda_*}.
\]
Here the cost up to $s_0$ is at most $e^{C/h}$
as in \eqref{e:return-initial-gap}.

Each final point lies in the interior of a
regular solution by the spatial margins in
\eqref{e:return-flat-gap} and local continuation.
We can therefore differentiate the original
Fermi rows along this graph. At fixed $s_f$
their first derivatives cost at most
$e^{-(1-C\nu)\Pi}$ by \eqref{e:return-small-rows},
undoing the rotation and lapse change whose
derivatives cost at most $e^{C\nu\Pi}$. The
same bound holds for their time derivatives by
\eqref{e:transport}. Since $\delta\Lambda_*\ll\nu\Pi$,
the derivative of $r_0^4$ is bounded by
$e^{-(2-C\nu)\Pi}$. Division by the lower bound
from \eqref{e:return-new-h} proves
\eqref{e:central-spacing}.
\end{proof}

\readingpart{Observers through successive changes of axis}
\contentspart{From vacuum Cauchy data to freely falling observers}
\section{A shear reversal on a regular vacuum slice}
\label{s:central-entry}

The shear and its twist can be prescribed to the
required accuracy on a small part of the torus.
The two have quite different spatial scales. We
use a transverse shear of the coordinate frame
to set the twist, and solve the momentum constraint
before making a conformal change of metric. We keep
a quadratic term in the twist. Its sign will
determine the initial deflection of a geodesic
launched orthogonally to the slice.

\begin{theorem}\label{t:central-entry}
Fix the orders $m<n$, $R\ge70$ and a choice
$\delta_0\in\{0,1\}$. For all
sufficiently large finite $q$ and all sufficiently
small $h>0$, a nonempty open set in $\mathcal C^q$
admits observations satisfying \eqref{e:return-entry},
\eqref{e:return-top}, \eqref{e:return-plane} and
\eqref{e:return-rows} at scale $h$, with
$\varphi=0$ and $p_2=i\delta_0$. One can take
\begin{equation}\label{e:central-inclination}
 \begin{aligned}
  d_1&=h^{123/2},\qquad d_2=h^{117/2},\\
  d_2^{-1}D_2^x&=2 h^{1/2-1/100}+O(h^{3/2-1/100}),
              \qquad N=1+hx+O(h^2),\\
  -\tr k&=N+O(h^5)
 \end{aligned}
\end{equation}
through $m$ derivatives. The set contains smooth
data of mean curvature $-1$.
\end{theorem}

\begin{proof}
Take angles $(a,b,y)$ and put $L=2h^{-1/100}$.
Choose smooth periodic functions $f(y),g(b),T(b)$
equal to $y,b,b^2$ near zero, respectively, with
$f,g$ small in absolute value. Let $\Lambda$ be
a fixed smooth positive function of a circle
variable with $\Lambda(0)=1$. Set
\[
 \begin{aligned}
  z&=a+U,\qquad U=\frac{f(y)T(b)}{L^2}
                    +\frac{2\delta_0 f(y)^3g(b)}{3L},\\
  F&=\Lambda(z)f(y)-\tfrac32\Lambda(z)^2 f(y)^2,\\
  s&=\tanh(F+g),\qquad
  C=(1+s)e^{-2g}=(1-s)e^{2F}.
 \end{aligned}
\]
Use the metric $\widetilde\gamma$ making these
three fields orthonormal,
\[
 E_1=h^{63}\partial_a,\quad
 E_2=h^{60}L(\partial_b-U_b\partial_a),\quad
 E_3=h^3 C\partial_y .
\]
The first two commute. Their brackets with $E_3$
are
\[
  [E_i,E_3]=b_i E_3+\delta_{i2}w E_1,\qquad
            b_i=E_i\log C,\qquad w=C L U_{by} .
\]
In this frame
$\sigma=\diag(1/3+s,1/3-s,-2/3)$ is trace free
and divergence free. Indeed the three components
of its divergence are
\[
           E_1 s-(1+s)b_1,\qquad
          -E_2 s-(1-s)b_2,\qquad 0 .
\]
They vanish by the two expressions for $C$,
since $E_1g=E_2 F=0$. By \eqref{e:constraints}
the scalar curvature is
\[
   \widetilde R=-w^2/2+
                   2\sum_{i=1}^2(E_i b_i-b_i^2).
\]

Take $\gamma=\phi^4\widetilde\gamma$ and
$K_{\rm g}=\phi^{-2}\sigma-\gamma/3$ as covariant
tensors. The vacuum equations on the slice reduce to
\[
 -8\widetilde\Delta\phi+G(\phi)=0,\qquad
 G(t)=\widetilde R t+\tfrac23 t^5-
                      (\tfrac23+2s^2)t^{-7}.
\]
The positive root $\phi_0$ of $G$ is unique by
monotonicity of $G(t)/t$. It and $G'(\phi_0)$
are bounded above and away from zero, with uniform
bounds for all fixed numbers of coordinate derivatives.
There is a smooth solution with
\begin{equation}\label{e:central-conformal}
          \phi=\phi_0+O(h^6)
\end{equation}
in any prescribed finite number of these derivatives.

To see the uniformity, the inverse of
$-8\widetilde\Delta+G'(\phi_0)$ is bounded on
each fixed ordinary $H^j$. Multiply the equation
by the volume density with its constant factor
removed, $C^{-1}$. The energy of a function $v$
controls the squares of
\[
   \|v\|_2,\qquad h^3\|\partial_y v\|_2,\qquad
            h^{63}\|\partial_{a,b}v\|_2 .
\]
The two blocks of the divergence form coefficients
in $y$ and $(a,b)$ are $O(h^6)$ and $O(h^{120}L^2)$
with all fixed derivatives. Commute $j$ coordinate
derivatives and integrate once by parts. The
commutator of the second order term is then bounded
in the energy pairing by the square root of the
differentiated energy times
$O(h^3+h^{57}L^2)\|v\|_{H^j}$. The potential costs
only lower derivatives in this commutator. Absorption
and induction prove the bound, using ordinary elliptic
solvability at fixed $h$. Now
$\widetilde\Delta\phi_0=O(h^6)$ in $H^j$, and
the nonlinear remainder is uniformly quadratic
there for $j\ge2$. Contraction followed by Sobolev
embedding gives \eqref{e:central-conformal}.

Use the frame $\phi^{-2}E_i$ and the lapse
\[
     N=\left(\tfrac23+\phi^{-6}(\tfrac13-s)\right)^{-1}.
\]
We have chosen $f,g$ small enough that $|s|<1/3$.
Thus $k_{11}+k_{33}=-1$. Put $r=-2k_{11}$ and
$Q=B_{11}=N\phi^{-2}w$. The Hamiltonian constraint
and the curvature formula give
\[
 2(k_{11}^2-c)=N^2\Scal_\gamma
     =N^2\phi^{-4}\left(\widetilde R
               -8\phi^{-1}\widetilde\Delta\phi\right)
     =-Q^2/2+O(h^6).
\]
This gives $c=|P_0|^2+O(h^6)$ in
\eqref{e:return-entry}. The divergence in
\eqref{e:areas} is $d=4D_3\log\phi$, since
$C^{-1}E_3$ has constant components. Also
\[
 B_{22}=0,\quad
 B-\diag(Q,0,0)=O(h^3),\quad A=O(h^3),\quad
                                      V=O(h^{60}L).
\]
Indeed $v=Z=0$, and the other components of $V$
use only $b_i$ and transverse derivatives of the
two scalar factors $\phi,N$.

Use the chart determined by
\begin{equation}\label{e:central-entry-chart}
 \begin{gathered}
 a=h^{3/2}\zeta,\qquad b=L h^{3/2}\eta,\qquad
 h x=b+\int_0^y\frac{\phi^2}{NC}(a,b,t)\,\dd t .
 \end{gathered}
\end{equation}
Here $D_3=h^2\partial_x$ exactly. The box of
Section~\ref{s:shear-return} lies in $|y|\le 4h$.
All subsequent bounds have any fixed number of
derivatives in the box, by uniform smooth inversion
in the variable $y/h$. We have
\[
 \begin{aligned}
 s&=y+b-\tfrac32y^2+O(h^{5/2}),&
 \phi&=1+\tfrac14y^2+O(h^{5/2}L),\\
 N&=1+s+O(h^2),& NC&=1+2y+O(h^2).
 \end{aligned}
\]
For the second expansion use
$w=2C(b/L+\delta_0 y^2)$ and
\eqref{e:central-conformal}. Thus the two real
components of the shear satisfy
\[
 \begin{aligned}
 k_{11}&=N\big(\phi^{-6}(\tfrac13+s)-\tfrac13\big)
     =b+y-y^2+O(h^{5/2}L)=h x+O(h^{5/2}L),\\
 Q/2&=NC\phi^{-2}(b/L+\delta_0 y^2)
                =h^{3/2}\eta+\delta_0 h^2 x^2+O(h^{5/2}L).
 \end{aligned}
\]
The same expansions give $d=O(h^4)$ and the
lapse expansion of \eqref{e:central-inclination}.
Here $-\tr k=N$ by constant mean curvature.

Finally $x_a=O(1)$ and $x_b=h^{-1}+O(1)$ at
fixed $y$. With $\nu=N\phi^{-2}=1+O(h)$ the
transverse rows are
\[
 \begin{aligned}
  d_1^{-1}D_1
      &=\nu\big(\partial_\zeta+h^{3/2}x_a\partial_x\big),\\
  d_2^{-1}D_2
      &=\nu\big(\partial_\eta-LU_b\partial_\zeta
            +h^{3/2}L(x_b-U_b x_a)\partial_x\big).
 \end{aligned}
\]
This gives \eqref{e:central-inclination} and
\eqref{e:return-rows}. In particular
$D^{-1}=O(h^{-123/2})$ and the harmonic density
$N^2/|\det D|$ after a constant normalization
is bounded above and away from zero. The
ordinary $H^n$ norms in \eqref{e:return-top} are
bounded.

At fixed small $h$ keep the chart and lapse fixed
and orthonormalize the same frame after a perturbation
of the data. Take $r,Q$ from the new $k_{11},B_{11}$
as above. All bounds have room for a sufficiently
small perturbation in $\mathcal C^q$ by Sobolev
embedding, for instance with $q\ge n+5$.
\end{proof}

\subsection{Excluding local Killing fields}

\begin{corollary}\label{c:central-entry-killing}
The open set in Theorem~\ref{t:central-entry} may
be chosen with no spacetime Killing germ at any
point of the initial slice. The finite Sobolev
order can again be chosen independently of $h$.
\end{corollary}

\begin{proof}
We give a test using the ordinary angles
$\xi=(a,b,y)$. For $I=\Re\tr\cW^2$ and
$J=\Re\SI$, invariance of the scalars and metric
under a Killing field $u n+Y$ gives
\[
 u=-YI/(nI),\qquad
 \lie_Y\gamma+2u K_{\rm g}=0,\qquad YJ+u\,nJ=0 .
\]
Insert the formula for $u$ in the metric equation.
Differentiating the symmetric gradient and adding
two permutations of the three indices and subtracting
the third expresses all second derivatives of $Y$
in terms of $(Y,\partial Y)$. Form twelve linear
tests on this array from the six metric equations
and the derivatives
\[
     \partial_i\quad(1\le i\le3),\qquad
     \partial_i\partial_j\quad(1\le i<j\le3)
\]
of the scalar equation. Multiply their determinant
by a sufficiently high power of
$(nI)|\tr\cW^2|^2$ to clear denominators, with one
factor to spare. Denote the result by $\mathcal D$.
All normal derivatives in it are given by the vacuum
equations. A nontrivial Killing germ forces
$\mathcal D$ to vanish on an open set. Indeed where
the factor is nonzero the vanishing of the array
would imply vanishing of the field and its first
derivative by the formula for $u$ and the Killing
equation.

For an analytic choice of free functions take
$\Lambda=1$, $f(y)=k^{-1}\sin(ky)$,
$g(b)=k^{-1}\sin(kb)$ for a large fixed integer
$k$, and $T(b)=2(1-\cos b)$. The previous expansions
are unchanged to the stated orders, with
$w=2C(b/L+\delta_0 y^2)+O(h^{7/2})$. Use an extra
parameter $0\le t\le1$. Replace the original $U$ by
$(1-t)U$ in $z$ and in the frame,
and replace $F,g$ by
\[
  (1-t)F+t\big(F_*+\mu(\sin z+\sin y)\big),\qquad
  (1-t)g+t\mu\sin b ,
\]
where $F_*>0$ and $|\mu|$ are small constants.
The two identities $E_1 g=E_2 F=0$ still hold.
For $t=O(h^6)$ these changes preserve all estimates
in Theorem~\ref{t:central-entry}.

The determinant has an asymptotic expansion in
$h^{1/100}$ starting at a finite, possibly negative,
power, with real analytic coefficients in
$(\xi,t,\mu)$. It holds through every fixed number
of angle derivatives, uniformly in the parameters.
Indeed the equation for $\phi$ determines such an
expansion successively by division by the leading
value of $G'(\phi_0)$. The Laplacian starts at
order $h^6$. Substitution of each truncation and
the inverse estimate proving
\eqref{e:central-conformal} bound the error by the
next power. The metric, its inverse, the volume
form and its inverse use only fixed powers of
$h^{1/100}$ and smooth analytic expressions in the
remaining factors with $\phi,C$ away from zero.

Some coefficient is nonzero. To see this take
$t=1$ and calculate at $\mu=0$. We then have
a homogeneous Kasner slice with distinct
eigenvalues, $I>0$, $nI=4I$ and $nJ=0$. In the
leading term as $h\to0$, the Kasner velocity
at $t=1$ is
\[
 -\tfrac13{\rm Id}+(1+3s^2)^{-1/2}
                  \diag(\tfrac13+s,\tfrac13-s,-\tfrac23).
\]
For the three entries $k_i$ of this matrix,
the Kasner relations and \eqref{e:ratio} give
\[
          J=\tfrac{27}{4}k_1 k_2 k_3
            =\tfrac{27}{4}s^2+O(s^4).
\]
Indeed the electric eigenvalues are
$-k_i(1+k_i)=-k_j k_l$ for distinct $i,j,l$,
and the magnetic part vanishes. Thus the
derivative of $J$ is nonzero at $s=\tanh F_*$
for all sufficiently small $F_*>0$. Hence
\[
 \left.\partial_\mu J\right|_{\mu=0}
    =c_*\sum_{i=1}^3\sin\xi_i+O(h^3),\qquad c_*\ne0 .
\]
The error holds through three angle derivatives.
Indeed at $t=1$ we have $w=0$ and each spatial
frame derivative or bracket costs $O(h^3)$ in
Gauss and Codazzi. At the homogeneous slice the
$\mu$ derivative of \eqref{e:central-conformal}
has the same $O(h^6)$ error by the inverse estimate
applied to $8\widetilde\Delta\partial_\mu\phi_0$.

The six scalar rows vanish at $\mu=0$. In their
first variations $Y$ is affine by the recursion
on the homogeneous slice, and $u\,nJ$ contributes
zero since both factors vanish. At
$\xi=(\pi/2,\pi/2,\pi/2)$ the varied rows are
therefore, up to $O(h^3)$ in the coefficients,
\[
      -c_*Y^i,\qquad
      -c_*(\partial_iY^j+\partial_jY^i)\quad(i<j).
\]
At $\mu=0$ we have
\[
     \gamma=\phi^4\diag(h^{-126},h^{-120}L^{-2},h^{-6}C^{-2}).
\]
Divide metric row $ij$, $i\le j$, by $\gamma_{ii}$.
The diagonal rows are $2\partial_iY^i$ without
summation. The other rows tend to $\partial_jY^i$
since $\gamma_{jj}/\gamma_{ii}=O(h^6 L^{-2})$ for
$i<j$. The twelve limiting forms are independent.
As the factor clearing denominators is a nonzero
constant here, the coefficient of $\mu^6$ in the
expansion of $\mathcal D$ at $t=1$ is
$(c+O(h^3))\gamma_{11}^3\gamma_{22}^2\gamma_{33}$
with $c\ne0$ and the metric evaluated at $\mu=0$.

Fix $\mu$ so some coefficient is nonzero at $t=1$.
By analyticity in $t$ its Taylor series at zero
has a nonzero term. Substituting $t=\delta h^6$
in the expansion now gives a first nonzero
coefficient for some fixed $0<\delta<1$. Indeed at
each power the coefficient is a polynomial in
$\delta$, with different Taylor orders separated by
different powers of $\delta$. This first nonzero
coefficient is analytic on the torus, so at every
point some angle derivative of it is nonzero.
By compactness a fixed finite order suffices, also
for the rescaled determinant for all small $h$.
This condition persists in a neighbourhood for
sufficiently high finite $q$ and excludes a Killing
germ everywhere on the slice.
\end{proof}
\section{Null observers through successive changes of axis}
\label{s:null-returns}

The points counted on a segment need not be the
labels of an observer on the surface where the
segment was first measured. A null geodesic can
move the entire distance from one end to the
centre. We use both possible signs of longitudinal
momentum and follow their effect on the next
observation. This permits the phase parameter
$\lambda$ of \eqref{e:shear-z} to be arbitrarily
close to zero.

Consider successive applications of
Theorem~\ref{t:shear-return}. On each entering
segment of its first fit denote the endpoints
by $x_\pm$ as in \eqref{e:shear-z}. Fix compact
inner intervals in $|\lambda|<1$ with $|F'|$
bounded below and take $\eta_0\le|\eta|\le2\eta_0$
as there. At either end $|x_\pm|\asymp1$.
Say that an end is favourable if, there,
\begin{equation}\label{e:null-favourable}
                   -r,\ |Q|\ge c_* h^{3/2}
\end{equation}
with the fields in \eqref{e:return-entry}.
The choice of a sign of $\eta$ always allows a
favourable end, uniformly in the rotation
$e^{i\varphi}$. Indeed choose the sign of $x_\pm$
and that of $\eta$ to reinforce the smaller of the
two projections of $e^{i\varphi}h x_\pm$, reversing
both if necessary to give positive real part.
This applies on whole intervals of $\lambda,\eta$
as in Theorem~\ref{t:flat-passage}.

\begin{theorem}\label{t:null-returns}
Fix $0<\omega<1/2$ and choose the small losses in
Theorem~\ref{t:shear-return} sufficiently small
depending on $\omega$. Suppose there is an infinite
sequence of observations given by that theorem
such that, with $Z$ of \eqref{e:return-second}
in the entering labels,
\begin{equation}\label{e:null-tilt}
                         |Z^x|\ge h^{1/2-\omega}|Z|.
\end{equation}
If infinitely many of the chosen segments have a
favourable end then a null geodesic of finite affine
length sees infinitely many passages, with
$-\SI\asymp h^2$ on the corresponding subsequence.
It is future inextendible.
\end{theorem}

Only a sign test on a covector is needed from
\eqref{e:null-tilt}. We derive the transfer including
its two spatial derivatives of the end position
in the transverse directions.

\subsection{The incident covector}

Use the clock $s$ of one observation, the original
labels $w=(x,\beta)$ and a canonical spatial covector
$\pi$. The null Hamiltonian and equations in this
clock are
\begin{equation}\label{e:null-optics}
    H=|D\pi|,\qquad u_i=D_i\pi/H,\qquad
    w'=u_i D_i,\qquad
    \pi_j'=-u_i(\partial_j D_i)\pi .
\end{equation}
Indeed the future null equation for the spacetime
covector gives time component $-H$. These equations
are unchanged by a rotation of the optical rows,
since the derivative of the rotation contributes
a skew quadratic form. At entry assume
\begin{equation}\label{e:null-sign}
           \sgn\pi_x=\sigma,\qquad
           |\pi_\beta|\le h^{1/2-\omega/2}|\pi_x|.
\end{equation}
Consider any such geodesic reaching the next
observation box. The faster than light retreat
in the comparisons puts its entire previous
segment inside their regions. We claim that
\begin{equation}\label{e:null-conclusion}
 \begin{gathered}
      x(0)=x_{-\sigma}+O(h^2),\qquad
      \beta(0)=\beta_*+O(h^2),\\
      \sgn\pi_x(s_f)=\sigma,\qquad
           |\pi_x(s_f)|\asymp|\pi_x(0)|,\qquad
      |\pi_\beta(s_f)|\le C h^{1/2-\omega/2}|\pi_x(s_f)|.
 \end{gathered}
\end{equation}
Here $\beta_*$ is at the chosen minimum, and the
end coordinates are at the first fit. Changes of
labels of size $O(h^4)$ in Section~\ref{s:shear-return}
are immaterial in the first line and preserve the
orders of the covector estimates.

On $[0,s_*]$ use the exact fit made at $s_*$ in
Theorem~\ref{t:long-cone}, with its $y$ argument
fixed at the centre. Denote its speed by $\widehat q$,
keeping both $y$ derivatives when taking the gradient.
We have
\begin{equation}\label{e:null-flow-cost}
    \int_0^{s_*}\big(\|\partial\widehat q\|_\infty
              +\|\partial^2\widehat q\|_\infty\big)\,\dd s\le C .
\end{equation}
This follows on $[s_0,s_*]$ from exponential decay
of $\widehat q$ and polynomial growth of derivatives
of its logarithm by the inverse clock argument.
The earlier interval has bounded length and the
area coefficients there have bounded derivatives.

For clarity, with $X=q(\partial_x+p\partial_\beta)$
in the fitting labels at $s=\theta$, the actual
coefficients along the geodesic satisfy
\[
  |q-\widehat q|+|\partial q-\partial\widehat q|
        +|p|+|\partial p|+
                q^{-1}(|X_\perp|+|\partial X_\perp|)
                    \le
         \begin{cases}
              C h^2& (0\le s\le s_0),\\
              e^{-c/h^2}&(s_0\le s\le s_*).
         \end{cases}
\]
In the second interval use the tube width in
\eqref{e:long-tube} to evaluate $q$ and its
derivatives at the central $y$ with exponentially
small error, since their second derivatives are
bounded. Then use \eqref{e:long-backward}, including
the derivatives of the straightening, and use
\eqref{e:long-decay} for the last term. On the
first interval $q$ has a positive lower bound
and $p=O(h^4)$ through one derivative. The
transverse rows and their first derivatives are
$O(h^2)$ in $s$ units by the first logarithmic
estimate and the subsequent transverse contraction
in Theorems~\ref{t:harmonic-slab}, \ref{t:fixed-area}.
Thus the change in $\beta$ there is $O(h^2)$.
Use the first fit, \eqref{e:slab-match} and
\eqref{e:fixed-area-bound} for $q$, again using
two bounded derivatives of the area coefficients.
In these comparisons $\widehat q$ is evaluated
at the same $x$ as the geodesic. The argument
only needs the narrow family at $s_*$ on its
central line.

Normalize $|\pi_x(0)|=1$. As long as $|\pi|$
is bounded and $\sigma\pi_x$ is bounded below,
\eqref{e:null-optics} now gives
\begin{equation}\label{e:null-transport}
               x'=\sigma\widehat q+e,\qquad
         \pi'=-\sigma\pi_x\,\partial\widehat q+E,
               \qquad \int_0^{s_*}(|e|+|E|)\,\dd s\le C h^2 .
\end{equation}
For example the transverse components of $u$ in
the rotating frame cost $C|X_\perp|/q$ and the
third differs from $\sigma$ by at most the square
of this bound. The second interval has length
$O(h^{-4})$ by the proof of \eqref{e:return-stop}.
The bounds assumed on $\pi$ improve with sufficiently
large margins by the scalar equation for $\pi_x$,
then those for $\pi_\beta$, using
\eqref{e:null-flow-cost}. These estimates do not
require control of spatial derivatives of $\pi$.

On the remaining interval $[s_*,s_f]$ the motion
and the relative change of the covector in the
original labels are $O(e^{-c\epsilon\Lambda_*})$.
In fact one has the stronger version of
\eqref{e:return-original} in the $v$ units,
\[
    |D|+|\partial D|
        \le C(1+s_*)^C q_* e^{-v/2}+e^{-\Pi/2}.
\]
For the comparison row use the coefficient
$\widehat q/g_*$ in the original labels and
differentiate its logarithm as in
\eqref{e:null-flow-cost}. The derivatives of
the frozen tilt and of the old third direction
are bounded. For the errors use
\eqref{e:return-flat-gap} before the scaling to
$z,b$, allowing the cost of the initial rotation.
Integrate \eqref{e:null-optics} and use
\eqref{e:return-aperture}. In particular $x(s_*)$
is exponentially close to $x_*$ since the next
observation box has that property.

For the unperturbed equations of
\eqref{e:null-transport} take the null
characteristic ending at $x_*$ and its transported
covector. The quantities $x(0)$ and $\pi(s_*)$
differ from the corresponding characteristic
values by $O(h^2)$ by \eqref{e:null-flow-cost},
integrating first backwards in $x$ and then
forwards in $\pi$. If the ends of the exact
interval are used in this comparison the segment
between the two $x$ values lies in that interval
with its extra margin. Indeed the fitted
characteristics are slower than its inward sides
on $[s_0,s_*]$, and there is a fixed margin in
the earlier strip.

The invariant of this characteristic is $\xi+\sigma\rho$.
Hence the initial position as a function of the
terminal labels differs from $x_{-\sigma}$ by
$O(h^2)$ through one derivative. To see this,
$\xi+\sigma\rho$ at $s_*$ differs from the limiting
centre coordinate through one derivative by at most
$C(1+s_*)^C q_*$, using the area equations as in
\eqref{e:return-differential}. At entry invert
$\xi+\sigma\rho$ at the indicated end, where its
derivative is bounded below. The change of the
initial fit is exponentially small.

The endpoint derivatives needed here are
\begin{equation}\label{e:null-end}
          \partial_{x_*}x_\pm\asymp1,\qquad
               |\partial_\beta x_\pm|\le C h .
\end{equation}
For the first use \eqref{e:shear-centre}. For the
second, initially
$\partial_\beta(\xi,\rho)=O(h)$ at fixed $x$
by \eqref{e:return-entry} and the area equations,
with $\partial_\beta(\rho/q)=O(h)$ as well.
The possibly large derivative of $x(z)$ in the
middle of the segment is integrable. At fixed
centre coordinate its magnitude is bounded by
$C h/(\partial_x\xi-z\partial_x\rho)$. In the
centering integral use $\dd z=
(\partial_x\xi-z\partial_x\rho)\,\dd x/\rho$.
The denominator cancels and
$\int_{x_-}^{x_+}(1-z^2)^{-1/2}\dd x$ is bounded.
Thus the derivative of the average of a primitive
of $\rho/q$ costs $O(h)$. The derivative of this
average with respect to the centre coordinate is
bounded below by the same integral calculation.
Consequently the centre coordinate at fixed $x_*$
has derivative $O(h)$, proving \eqref{e:null-end}.

The characteristic covector is the pullback of
its initial value by the map from terminal to
initial labels. Its value is therefore
\[
       \pi_x(0)\,\dd x_{-\sigma}
                    +\pi_\beta(0)\,\dd\beta+O(h^2)
\]
in the normalization above. This proves
\eqref{e:null-conclusion}.

\subsection{Two signs and an infinite sequence}

The covector on the next box is obtained by the
transpose differential of the chart at the end of
Theorem~\ref{t:shear-return}. The new $x$ column
is $\bar h(Z+O(\bar h e^{C\nu\Pi}))$ with $Z$
at the centre. The two other columns have size at
most $\bar h^{3/2}e^{C\nu\Pi}$. Also
$|Z|\ge e^{-C\nu\Pi}$ by $|ZP_1|=1$ there.
By \eqref{e:null-tilt}, \eqref{e:null-conclusion}
and the fact that $\Pi\gtrsim h^{-2}$,
\begin{equation}\label{e:null-next}
   \begin{aligned}
      \sgn\bar\pi_x&=\sigma\,\sgn Z^x,\qquad
               |\bar\pi_x|\ge \bar h^{\,2}|\pi_x(0)|,\\
      |\bar\pi_\beta|&\le \bar h^{1/2-\omega/2}|\bar\pi_x| .
   \end{aligned}
\end{equation}
Here one takes $\nu$ small compared with $\omega$
in the estimates of that theorem. A change of clock
on the observation surface does not change the
spatial covector. Thus the two choices of sign are
permuted at every step.

We explain why both initial choices give null
geodesics through all the observations. Launch
from the first box with covector $\sigma\,\dd x$
and variable position. For a finite list of boxes
the map to position on the last one has degree of
modulus one on its interior. Indeed, follow a
target point on the new box backwards along the
normal labels through the preceding step. The
degree of the position map over this moving target
is invariant in the step. All rays reaching it
remain in the interior of the preceding domains
by their strict retreat, so there is no loss of
preimages at the boundary. More explicitly, use
the open set of initial labels and times on which
the rays have continued inside these domains. The
preimages of the target path are compact in that
set by the positive margins and ordinary continuation
of the null equations on compact time intervals.
One can therefore apply homotopy invariance on
short successive time intervals in fixed open
subsets of the initial labels containing the
preimages. This proves the degree assertion by
induction from the identity, since changing the
chart can only reverse the degree.

Now take a convergent subsequence of initial
positions for rays reaching arbitrarily many
boxes. On each finite initial part of the evolution
there are again positive margins, by taking the
rays to reach at least one further box. The limit
gives a ray through the whole sequence. This
construction uses the positions alone and allows
caustics of the null congruence.

By \eqref{e:null-next} the two limiting rays
have opposite incident signs at every observation.
Hence at least one starts from a favourable end
infinitely often, up to the errors in
\eqref{e:null-conclusion}. On each such occasion
use a small fixed ball in coordinates
\[
          ((x-x_{-\sigma})/\sqrt h,\ \beta-\beta_*)
\]
at the entering surface. All the bounds of
\eqref{e:flat-start} hold on that ball after
decreasing its radius, by \eqref{e:return-entry}
and \eqref{e:null-favourable}. In particular the
loss $h^{-1/2}$ in the first coefficient of
$D_\perp$ is covered by the bound on $D_\perp^x$.
The local proof of Theorem~\ref{t:flat-passage}
and the clock comparison in
Corollary~\ref{c:slab-circles} give a transverse
passage with $-\SI\asymp h^2$ before $s=\theta$.

Finally keep the same affine normalization on
successive pieces. Let $N_0$ be the supremum of
the entering lapse in $t$ units and $p_0=|\pi_x(0)|$.
The affine length of the step is at most
\begin{equation}\label{e:null-affine}
                         C h^{-4}N_0^2/p_0 .
\end{equation}
Indeed the length element is $N_s^2\,\dd s/|D\pi|$
in $s$ units. Through $s_0$ we have $N_s\le
C h^{-2}N_0$ by the first interval contraction
and the lower bound on $\kappa$ in the fixed
interval comparison. From there to $s_*$ we gain
$e^{-c_1\Lambda}$ in the lapse by \eqref{e:return-budget}.
On both parts $|D\pi|\ge c q p_0$ by the proof of
\eqref{e:null-transport}, with $q^{-1}$ bounded
on the first and at most $C e^{C\epsilon\Lambda}$
on the second. In $v$ units on the remaining part
the lapse is bounded by
$C h^{-2} N_0 e^{-\Pi-(1-C\chi)v}$, while
$|D\pi|^{-1}\le C p_0^{-1} e^{(1+\nu)\Pi+(1+C\chi)v}$
by the inverse frame equation and
\eqref{e:return-flat-gap}. These estimates prove
\eqref{e:null-affine}. Also
$\bar N_0\le C h^{-2}N_0 e^{-19\Pi}$. By
\eqref{e:return-size} and \eqref{e:null-next}
the bounds in \eqref{e:null-affine} have finite sum.

At the passages $|\II|\ge c h^2 N_0^{-4}$
by \eqref{e:flat-weyl}, since the lapse in
\eqref{e:flat-clock} is decreasing. This lower
bound tends to infinity by the same estimates.
Thus the chosen ray is future inextendible,
proving Theorem~\ref{t:null-returns}.
\section{Null and timelike observers at central reversals}
\label{s:central-rays}

When the segment is nearly centred, both ends
give almost the same linear transport of a null
covector. We can then dispense with a lower bound
on the tilt of the new axis. To do so we specify
the covectors at the last observation of a finite
sequence and integrate backwards. In this direction
the error at an observation depends only on the
smaller scales to come.

\begin{theorem}\label{t:central-rays}
Suppose there is an infinite sequence of observations
as in Theorem~\ref{t:shear-return} with
\begin{equation}\label{e:central-rays}
                          |\lambda|\le h^{3/4}
\end{equation}
at each step. Choose the losses in that theorem
sufficiently small. For sufficiently small initial
scale there are two null geodesics of finite affine
length through all the observations, with opposite
signs of the incident longitudinal momentum at each.
If infinitely many of the segments have a favourable
end, at least one of these geodesics is future
inextendible and sees infinitely many passages with
$-\SI\asymp h^2$ on that subsequence of passages.
\end{theorem}

\begin{proof}
We first give the estimate for one step in the
entering labels. Write $\pi^f$ for the covector at
$s_f$ before the change of chart, $\pi^i$ for the
one at entry. Suppose a ray reaches the new box with
\begin{equation}\label{e:central-cone}
                 |\pi^f_x|\ge h^{3/4}|\pi^f|.
\end{equation}
Then the incident sign $\sigma$ equals the sign at
$s_f$. Both the position conclusion of
\eqref{e:null-conclusion} and the following estimate hold
\begin{equation}\label{e:central-back}
       \pi^i=L^{-1}\pi^f+O(h^{3/4}|\pi^f|),\qquad
            L=\diag(a,1,1),\qquad a\asymp1 .
\end{equation}
The same $a$ works for both signs.

To verify the estimate set $|\pi^f|=1$. Integrate
backwards with $|\pi|\le C_0$ and
$\sigma\pi_x\ge c_0 h^{3/4}$, first for large $C_0$
and small $c_0$. The change up to $s_*$ is
exponentially small as in Section~\ref{s:null-returns}.
In the earlier interval the transverse components
of $u$ in \eqref{e:null-optics} now cost $O(h^{5/4})$
up to $s_0$ and $O(e^{-c/h^2})$ afterwards. This
uses $q^{-1}|X_\perp|=O(h^2)$ on the first part
and the exponential bound on the second. Also
$|u_3-\sigma|$ costs the square of these bounds.
Thus \eqref{e:null-transport} still holds with
integrated error $O(h^2)$. The equation for $\pi_x$
and \eqref{e:null-flow-cost} give
$\sigma\pi_x\asymp|\pi_x^f|$ throughout. Indeed the
additive error after the integrating factor is
$O(h^2)$, with constant allowed to depend on the
temporary bounds. Integration for $\pi_\beta$ then
improves those bounds for small $h$.

Comparison with the fitted characteristic as in
\eqref{e:null-end} gives the position assertion and
\[
       \pi^f=\pi_x^i\,\dd x_{-\sigma}
                        +\pi_\beta^i\,\dd\beta+O(h^2).
\]
At either end
$\partial_{x_*}x_\pm=a+O(h^{3/4})$. Indeed the root
equations are $\xi(x_\pm)\mp\rho(x_\pm)=-\lambda$
with the normalization of \eqref{e:fixed-area-coordinates}.
Here $x_\pm=\pm3^{1/3}+O(h^{3/4})$ by
\eqref{e:central-rays} and the entry estimates,
since $h|p_2|\le h^{1-\rho_*}$. Consequently
$\xi'(x_\pm)\mp\rho'(x_\pm)=3^{2/3}+O(h^{3/4})$.
Use $a=-3^{-2/3}\partial_{x_*}\lambda$ and
\eqref{e:null-end} to obtain \eqref{e:central-back}.

\smallskip\noindent\emph{Choosing one covector for all the scales.}
Index the observations by $j\ge0$ and write $h_j$
for their scales. Use $C_j$ for the derivative
at zero of the chart from the next observation
box to the present labels, including all spatial
rescalings. At any point of that box the derivative
has the form
\[
                   (I+O(h_{j+1}^{1/2})) C_j .
\]
In fact before the factors $h_{j+1},h_{j+1}^{3/2},
h_{j+1}^{3/2}$ on the three columns, the matrix
and its inverse cost at most $e^{C\nu\Pi}$ and
the variation costs at most $h_{j+1} e^{C\nu\Pi}$
by the construction after \eqref{e:return-new-h}.
Use $L_j$ from \eqref{e:central-back} and set
\[
             T_0=I,\qquad T_{j+1}=C_j^t L_j T_j .
\]
With the Euclidean operator norm,
\begin{equation}\label{e:central-condition}
               \|T_j\|\,\|T_j^{-1}\|
                           \le h_j^{-1/2-1/32}.
\end{equation}
Indeed the factor at step $j$ has condition number
at most $h_{j+1}^{-1/2-1/64}$ by
\eqref{e:return-size}, taking $\nu$ sufficiently
small. Since $\Pi\gtrsim h_j^{-2}$ the earlier
factors fit in the remaining power by induction.

Let $e=(1,0,0)^t$. Choose a unit vector $b$ such that
\begin{equation}\label{e:central-bands}
              |e^t T_j b|\ge h_j^{1/8}|T_j^t e|
                                      \qquad(j\ge0).
\end{equation}
This is possible since the excluded bands on the
unit sphere have total relative area at most
$\sum_j h_j^{1/8}<1$.

\smallskip\noindent\emph{Backwards from the last box.}
At the centre of box $n$ start two rays backwards
with covectors $\pm T_n b$. They remain in the
preceding domains by the strict retreat in the
comparisons. In the entering labels of box $j$
write the respective covectors as $T_j b_j$.
We claim
\begin{equation}\label{e:central-error}
       |b_j-(\pm b)|\le C\sum_{l=j}^{n-1}h_l^{7/32}.
\end{equation}
This also fixes the longitudinal signs to those
of $\pm e^t T_j b$.

Indeed assume the estimate at $j+1$. Undoing the
chart gives in the preceding labels
\[
       \pi^f=(I+O(h_{j+1}^{1/2}))L_j T_j b_{j+1}.
\]
By \eqref{e:central-bands} the first component
of $L_j T_j b_{j+1}$ has absolute value at least
$c h_j^{1/8}|T_j^t e|$. This is at least
$c h_j^{1/8+1/2+1/32}\|T_j\|$ by
\eqref{e:central-condition}. Since the exponent is
less than $3/4$, this lower bound still gives
\eqref{e:central-cone} after the change of chart. Thus
\eqref{e:central-back} and \eqref{e:central-condition}
give
\[
       |b_j-b_{j+1}|
          \le C h_j^{3/4}\|T_j^{-1}\|\|T_j\|
          \le C h_j^{7/32} .
\]
This proves \eqref{e:central-error} with a fixed
constant, choosing the initial scale small enough
that the sum with that constant is less than
$h_j^{1/8}/2$ for every $j$.

Take limits of the two sets of initial positions
and covectors on a common subsequence. As in
Section~\ref{s:null-returns}, the margins on
each finite part give rays through every box.
The opposite signs persist by \eqref{e:central-bands}
and \eqref{e:central-error}. The longitudinal
momentum at the next observation satisfies
\[
  |e^t T_{j+1} b_{j+1}|
       \ge \tfrac12 h_{j+1}^{1/8}|T_{j+1}^t e|
       \ge 2 h_{j+1}^2 \|T_j\| .
\]
For the last inequality use
$|C_j e|\ge h_{j+1}^{1+1/32}$ and
\eqref{e:central-condition}, again absorbing the
earlier scale. This gives the momentum lower
bound in \eqref{e:null-next}. The proof of
\eqref{e:null-affine} applies since we have
$|D\pi|\gtrsim q|\pi^i_x|$ up to $s_*$ and the
same lower bound for $|\pi|$ in terms of
$|\pi^i_x|$ throughout the final interval.
Thus both rays have finite affine length.
At each favourable step one of the two rays
starts at the required end up to the error
of \eqref{e:null-conclusion}. The passage and
inextendibility assertions now follow as in
Theorem~\ref{t:null-returns}.
\end{proof}

\subsection{Observers of prescribed initial energy}

The contraction of the lapse is also enough to
carry massive observers through all the boxes.
The energy needed at the first observation may
depend on its scale.

\begin{corollary}\label{c:central-timelike}
Under the hypotheses of Theorem~\ref{t:central-rays},
suppose infinitely many segments have a favourable
end. For every sufficiently large $E$ there is
a future inextendible unit timelike geodesic
of finite proper time through the observations,
with initial energy $-\g(n,\dot\gamma)=E$ relative
to the normal of the first section. It sees infinitely
many passages with $-\SI\asymp h^2$.
\end{corollary}

\begin{proof}
Let $N_0$ be the supremum of the initial lapse in
$t$ units on a step. In the entering labels we have
\begin{equation}\label{e:central-mass}
 \begin{aligned}
  \sup_{0\le s\le s_*} N_s/q+
                  \int_0^{s_*}|\partial N_s|\,\dd s
                               &\le C h^{-2}N_0,\\
     \int_{s_*}^{s_f}|\partial N_s|\,\dd s
                               &\le C N_0 e^{-\Pi/2}.
 \end{aligned}
\end{equation}
These bounds hold along the paths in the preceding
proof. The first term follows from the bounds
used for \eqref{e:null-affine}. For the integrals
we give the details since the gradient of the
lapse need not stay small in the labels.

Up to $s=\theta$ use $t$ units. We have
$\kappa\ge 3/4$ by \eqref{e:slab-long} and
$|\partial\kappa|\le C e^{\gamma_0 t}$ with
$\gamma_0>0$ as small as needed. Indeed on the
first logarithmic interval use \eqref{e:slab-first},
then the ordinary derivative bounds preceding
\eqref{e:slab-forced}, increasing the logarithmic
constant to absorb the polynomial loss. Thus
\[
    |\partial\log N_t|\le C(h^{-2}+e^{\gamma_0 t})
\]
by \eqref{e:return-top} and the trace equation.
Integration against $N_t\le N_0 e^{-3t/4}$ gives
the required bound since $N_s\,\dd s=N_t\,\dd t$.
From $\theta$ to $s_0$ the additional cost in
the logarithmic derivative is at most $e^{C/h}$
by \eqref{e:fixed-area-reference} and
\eqref{e:fixed-area-bound}, while
$N_s\le h^{-2}N_0 e^{-\theta/(2h^2)}$.

Next \eqref{e:long-two} and \eqref{e:return-budget}
give $|\partial\log N_s|\le e^{c_1\Lambda/2}$
and $N_s\le h^{-2}N_0 e^{-c_1\Lambda}$ to $s_*$.
Here $c_1$ is a fixed multiple of $\theta$, so
we may take $\gamma_0\theta<c_1/8$ and
$\delta\ll c_1$. Use $\Lambda'\ge1$ to integrate.
Finally from $s_*$ onwards the logarithmic derivative
costs at most $e^{\Pi/4}$ on decreasing the losses
in these estimates. Indeed integrate
\eqref{e:return-original}, using
$q_*^{-1}\le C e^{C\epsilon\Lambda_*}$ and
$\Pi\ge c_1\Lambda_*$. With the lapse bound in
$v$ units from the proof of \eqref{e:null-affine}
this proves \eqref{e:central-mass}.

Use the unit mass Hamiltonian in the same clock,
\[
     H=(|D\pi|^2+N_s^2)^{1/2},\qquad u_i=D_i\pi/H .
\]
In \eqref{e:null-optics} the equation for $\pi'$
has the extra term $-N_s\,\partial N_s/H$ of
magnitude at most $|\partial N_s|$. For the finite
construction with terminal box $n$ take terminal
covectors $\pm R T_n b$. For all sufficiently
large $R$, uniformly in $n$ and $j\le n$,
\[
                   N_{0,j}\le R h_j^{10}\|T_j\| .
\]
In fact this holds at $j=0$ by choice of $R$.
The induction follows from
$N_{0,j+1}\le C h_j^{-2}N_{0,j} e^{-19\Pi_j}$
as in \eqref{e:null-affine}, since the least
singular value of $C_j^t L_j$ is at least
$h_{j+1}^2$.

Write the covectors at entry as $R T_j b_j$.
In descending induction, \eqref{e:central-error}
at $j+1$ and \eqref{e:central-condition} give
\[
   |\pi^f|\ge cR h_j^{1/2+1/32}\|T_j\|,
          \qquad N_{0,j}/|\pi^f|\le h_j^9 .
\]
Thus after division by $|\pi^f|$ the extra term
has integral $O(h_j^7)$ by \eqref{e:central-mass},
exponentially small on the last interval. On
$[0,s_*]$ the additional error in $u_3$ while
$\sigma\pi_x\ge c_0 h_j^{3/4}|\pi^f|$ is at most
\[
                C\big(N_s/(q|\pi_x|)\big)^2
                                            \le C h_j^{12}.
\]
This preserves the integrated errors in
\eqref{e:null-transport} and proves
\eqref{e:central-back} and \eqref{e:central-error}
as before.

At the initial section $|\pi|\asymp R$ uniformly,
so the normal energy $H/N_s$ is between $cR$ and
$CR$ for constants of this section. It depends
continuously on $R$ for the finite construction.
For each sign and each large prescribed energy
choose $R$ giving that energy by the intermediate
value theorem. These $R$ stay in a fixed compact
interval as $n$ increases. Taking a common subsequence
gives the two geodesics with opposite incident
signs at each observation. The length estimate
\eqref{e:null-affine} holds for their proper time
since $N_s^2/H\le N_s^2/|D\pi|$. The passage
estimate applies to causal geodesics, so one of
the two has the asserted passages and is future
inextendible by the same curvature bound.
\end{proof}

\begin{corollary}\label{c:central-kretschmann}
On the geodesics with infinitely many passages
selected in Theorem~\ref{t:central-rays} and
Corollary~\ref{c:central-timelike}, the Kretschmann
scalar has lower limit $-\infty$ and upper limit
$+\infty$ at the finite affine endpoint.
\end{corollary}

\begin{proof}
In vacuum the scalar is $8\Re\II$ by contraction
of the electric and magnetic parts. On a favourable
step use the clock and rapidity of
\eqref{e:flat-rapidity}. Take the times
$a_*s=\alpha(0)$ and $a_*s=\alpha(0)+1$.
The displacement estimate after \eqref{e:flat-weyl}
gives $\theta=o(1)$ and $\theta=1+o(1)$ respectively
on the geodesic. By that same formula,
\[
        \frac{2 N^4}{a^2}\Re\II
                        =1-2\sech^2\theta+o(1).
\]
The two limiting values have opposite signs.
Both absolute values of $\Re\II$ are at least
$c h^2 N_0^{-4}$, which tends to infinity by
the lapse estimate following \eqref{e:null-affine}.
\end{proof}

\subsection{Deflection of an initially normal geodesic}
\label{s:central-normal}

We can remove the lower bound on the energy in
the open set of Section~\ref{s:central-entry}.
At rest there is no longitudinal momentum to
transport. The first part of the evolution creates
it. For constant mean curvature data the leading
contribution from the spatially varying lapse
integrates to zero. The first effective impulse
comes from the spatial curvature of the slice.

\begin{theorem}\label{t:central-normal}
Use the open set of Theorem~\ref{t:central-entry}
with $\delta_0=1$ and an infinite sequence of
central minima as in Theorem~\ref{t:axis-slope},
taking $\eta>0$ at the first step. For each
$1\le E<\infty$ there are two unit timelike
geodesics of initial normal energy $E$ through
all these observations. Their longitudinal
momenta on every entering section after the
first have opposite signs. At $E=1$ both
geodesics are initially normal.
If infinitely many steps have a favourable
end, at least one geodesic has the infinite
sequence of passages and both curvature limits
of Corollary~\ref{c:central-kretschmann} at a
finite future endpoint.
\end{theorem}

\begin{proof}
We use mass $\mu$ in the interval $[0,1]$ and
normalize the initial normal energy to one.
For $\mu>0$ the unit timelike tangent then has
normal energy $E=1/\mu$. For $\sigma=\pm1$
launch from the region
\begin{equation}\label{e:central-launch}
    1<-\sigma x<7/4,\qquad
    \pi(0)=\sigma P\,\dd x,\qquad
     P=\frac{\sqrt{1-\mu^2}}{|\dd x|_{\gamma(0)}} .
\end{equation}
Here $x$ is the label in
\eqref{e:central-entry-chart}. The Hamiltonian
in $t$ units is $H=(|D\pi|^2+\mu^2N^2)^{1/2}$.
We first estimate the covector on a logarithmic
interval, uniformly up to both ends of the mass
interval.

\smallskip\noindent\emph{The first impulse.}
Take $T=A_0\log(1/h)$ with $A_0\ge100$ fixed
and put $\kappa_0=-\tr k(0)$. All estimates on
$[0,T]$ for the fields below hold through two
ordinary derivatives. We write $Q=B_{11}(0)$.
The first logarithmic estimates \eqref{e:slab-first}
give
\begin{equation}\label{e:central-deflect}
 \begin{aligned}
    \partial_t\tr k&=Q^2/2+O(h^4(1+t)^2),\\
    \int_0^T N(t,w)\,\dd t
        &=1+Q(w)^2/2+O(h^4)
 \end{aligned}
\end{equation}
at fixed spatial labels $w=(x,\beta)$.
Indeed $D=O(h^2)$ and $k-\diag(0,0,-1)=O(h)$.
The frame equation and
\eqref{e:slab-first} give the same estimates
with all the extra fixed derivatives needed here.
For $A$ and $B$ in the Fermi frame use
\eqref{e:transport} and \eqref{e:bracket}, whose
spatial inputs are $O(h^3)$. The constant reactions
are diagonal with nonpositive rates. Thus
$A=O(h^{3-\rho_*}(1+t))$ and $B=O(h^{3/2})$.
Subtracting $\diag(Q,0,0)$ gives error
$O(h^{5/2}(1+t))$ since it has zero constant
reaction. In \eqref{e:Hwave} the scalar curvature
in lapse units is therefore
$-Q^2/2+O(h^4(1+t)^2)$ by \eqref{e:constraints},
including the derivative of $b_i$. This proves
the first line.

In particular
\[
 N(t,w)=N(0,w)e^{-\kappa_0 t}
     \left(1+\tfrac14 Q^2 t^2+O(h^4(1+t)^4)\right).
\]
Integrate and use $N(0,w)=\kappa_0+O(h^5)$
and $\kappa_0=1+hx+O(h^2)$ from
\eqref{e:central-inclination}. This gives the
second line of \eqref{e:central-deflect}. We
also have
\[
 |\partial\log N|\le C h(1+t),\qquad
 |\partial^2 N|\le C h^2(1+t)^4 e^{-3t/4}.
\]

Along a geodesic the displacement up to $t$ is
$O(h^2t)$. In the moving frame the derivative
of the optical matrix costs $O(h^4(1+t))$,
by $X'=-cX-2v_a X_a$, \eqref{e:slab-first}
and the initial estimates. Consequently
$|\pi|\le C(P+\mu h)$ throughout, since the
lapse force costs at most $\mu|\partial N|$.
Using
\[
  \left|\mu^2 N\partial N/H-\mu\partial N\right|
                 \le |\partial\log N|\,|D\pi|
\]
and the bound on $\partial^2 N$ to evaluate
$\partial N$ at the initial label, we obtain
\begin{equation}\label{e:central-impulse}
 \pi(T)=\sigma P\,\dd x-\tfrac12\mu\,\dd(Q^2)
                  +O\big((h^3P+\mu h^4)(1+T)^3\big).
\end{equation}
Here the differential is on the entering slice.
In particular it suffices to retain the first
two terms of the initial twist,
\[
   Q=2h^{3/2}\eta+2h^2 x^2+O(h^{5/2-\rho_*}),\qquad
       Q\partial_x Q=8h^{7/2}\eta x+o(h^{7/2}).
\]
For any geodesic reaching the next box,
$\beta(0)=\beta_*+O(h^2)$ independently of the
incident direction, by the bounds on transverse
displacement in Section~\ref{s:null-returns}.
Thus $\eta(0)\ge\eta_0/2$. On the closure of
the launch interval in \eqref{e:central-launch},
\begin{equation}\label{e:central-deflected}
   \sigma\pi_x(T)\asymp P+\mu h^{7/2}=:p,\qquad
                        |\pi(T)|\le C h^{-1/2}p .
\end{equation}
The sign of the impulse reinforces either initial
sign, including the limit $P=0$ on both intervals.

\smallskip\noindent\emph{Transport of the sign.}
The remaining lapse force is negligible. More
precisely on the part starting at $s_T=h^2 T$
in $s$ units,
\[
    \sup_{s_T\le s\le s_*}N_s/q
           +\int_{s_T}^{s_f}|\partial N_s|\,\dd s
                                         \le h^{30}.
\]
Use the proof of \eqref{e:central-mass} starting
at $T$, with $N(0,w)\asymp1$ and the exponential
decay up to $\theta$ in $s$ units.

By \eqref{e:central-deflected} we may apply
\eqref{e:null-transport} forward from $s_T$,
dividing $\pi$ by $|\pi(T)|$. Indeed the
longitudinal fraction is at least $c h^{1/2}$,
so under half this lower bound up to fixed
factors the transverse components of $u$ cost
$C h^{3/2}$ up to $s_0$ and exponentially little
thereafter. The mass divided by $|\pi(T)|$
costs at most $C h^{-7/2}$. Thus the integrated
errors are $O(h^2)$ as in \eqref{e:central-back}
and the scalar transport preserves the lower
bound up to a fixed factor by
\eqref{e:null-flow-cost}. On the last interval
use the exponentially small changes of
Section~\ref{s:null-returns}, including the
last term of \eqref{e:central-mass}. Comparison
of positions now gives
\begin{equation}\label{e:central-first-end}
  x(0)=x_{-\sigma}+O(h^2(1+T)),\qquad
  \sigma\pi_x^f\asymp p,\qquad
                   |\pi_\beta^f|\le C h^{-1/2}p .
\end{equation}
The extra position error allows the whole
displacement of both curves up to $s_T$.

At this first change of labels we use
$|Z^\beta|\le C h^{3/2}|Z^x|$ for the vector
in \eqref{e:return-second}. Indeed in $(\xi,y)$
the ratio is bounded by $C/|b|\le C h^{3/2}$
by \eqref{e:axis-slope-variation}. The original
transverse labels change by $O(h^4)$ in $C^1$
and $\partial_\xi x\asymp1$.
Hence
$|\pi^f(Z)|\asymp p|Z|$, with sign
$\sigma\sgn Z^x$. Using the columns of the
chart as in \eqref{e:null-next} gives all
three assertions there, with $p$ in place of
$|\pi_x(0)|$. Fix for instance $\omega=1/4$.

For all subsequent steps
\[
                    \mu N_0\le h^{10}|\pi_x(0)|
\]
in the units of the current step. Indeed it
holds at the next entry by $p\ge \mu h^{7/2}$
and the lapse estimate after \eqref{e:null-affine}.
Under this bound the proof of
\eqref{e:null-conclusion} applies with mass
$\mu$. After division by $|\pi_x(0)|$ the extra
force has integral $O(h^8)$ and the error in
$u_3$ is $O(h^{16})$ by \eqref{e:central-mass}.
Here the additional error estimate on $u_3$ is
needed only up to $s_*$. We obtain \eqref{e:null-next}
again by \eqref{e:axis-slope-gain}, which also
proves the induction for the mass. In particular
the two signs are permuted in the same way for
all $\mu$.

\smallskip\noindent\emph{Varying the mass.}
Fix a finite list with at least two observations
and a target in the interior of the last box.
For $\mu=0$ the position map has degree of
modulus one by Section~\ref{s:null-returns},
since scaling the null covector leaves the
positions unchanged. All its preimages lie in
the interval \eqref{e:central-launch} by
\eqref{e:null-conclusion}.
As $\mu$ increases to one, no preimage can
reach either end of this interval, since
$x_{-\sigma}=-\sigma 3^{1/3}+o(1)$ in
\eqref{e:central-first-end}. The transverse
labels remain interior by the first step
displacement estimate. The remaining margins
are uniform in $\mu$ by the strict retreat.
On each fixed finite part
$|\pi'|\le C(|\pi|+\mu)$ keeps $|\pi|+\mu$
bounded above and away from zero, including
in the null limit. Thus the preimages are
compact in the domain
of the homotopy, as in the degree argument
there. This gives a preimage for every mass
and each launch interval.

For each fixed $\mu>0$ take a common subsequence
of the two initial positions as the list grows.
The estimates give the two geodesics as in
Theorem~\ref{t:null-returns}, with opposite
incident signs at every observation from the
second onwards. The first step has finite
proper time by regularity on a compact region.
From the second step onwards sum
\eqref{e:null-affine}, since the proper time
element is $\mu N_s^2\,\dd s/H$ in the current
normalization.
At least one of the geodesics starts at a
favourable end infinitely often under the last
hypothesis. The proof of
Corollary~\ref{c:central-kretschmann} then gives
both curvature limits and inextendibility.
\end{proof}
\section{Separation of freely falling observers}
\label{s:central-beam}

The longitudinal optical vector becomes shorter
than one of the transverse vectors during a return.
Both are then very small. We use their lengths
to control the sensitivity of the geodesic flow
to its initial direction, including the displacement
along the curve of minima.

\begin{theorem}\label{t:central-beam}
Use a curve of minima and the common section of
Corollary~\ref{c:central-time}. Consider two rays
of the same mass $0\le\mu\le1$, each reaching a
next observation box associated to a point of
the curve.
Assume \eqref{e:null-sign} with the same sign and
$\mu N_0\le h^{10}|\pi_x(0)|$ for each ray, with
$N_0$ as in \eqref{e:central-mass}. In the entering
labels write $[f]$ for the difference in $f$ between
the rays and set
\[
  P=\max_{\rm rays}|\pi(0)|,\qquad
  d(s)=|[w(s)]|+|[\pi(s)]|/P,\qquad
  \Delta=d(0).
\]
For $a_1=a/2$ with $a$ of Theorem~\ref{t:long-cone},
taking the subsequent losses sufficiently small,
we have
\begin{equation}\label{e:central-beam}
     d(s)\le C\Delta,\qquad
     |[\zeta(s)]-[\zeta(0)]|\le C h^2\Delta
\end{equation}
up to $s_0$. If $\Delta\le e^{-a_1/h^2}$, the
estimates hold up to $s_*$. If in addition the
rays reach the same next box, they hold up to
$s_f$ before the change of labels. In these bounds
one can also divide the covector difference by
$\max_{\rm rays}|\pi(s)|$.
\end{theorem}

\begin{proof}
Set $p=\pi/P$, $m=\mu/P$. The estimates in
\eqref{e:null-transport} and the mass comparison
after \eqref{e:central-first-end} give
\[
          \sigma p_x(s)\asymp |p(s)|\asymp |p(0)|
\]
throughout, including the last interval by
\eqref{e:return-original} and its refinement in
Section~\ref{s:null-returns}. In particular on
one of the rays $\sigma p_x\gtrsim1$.

In either time unit below put
\[
       U=(Dp,mN),\qquad H=|U|,\qquad u=U/H .
\]
On a spatial path between the two positions of
length at most $C|[w]|$ let $A$ bound the
derivatives of $D,mN$ through order two, including
their values, and $B$ those of the $\zeta$ column
of $D$ through order one. Put $H_+=\max_{\rm rays}H$.
The equations of the two rays give
\begin{equation}\label{e:central-beam-cost}
 \begin{aligned}
    |[w']|+|[p']|&\le C A(1+A/H_+)d,\\
             |[\zeta']|&\le C B(1+A/H_+)d .
 \end{aligned}
\end{equation}
Indeed $|[u]|\le2|[U]|/H_+$ and the
Hamilton equations pair $u$ with $\partial_p U$
and $-\partial_w U$, respectively. We can use
any common rotating frame as in
\eqref{e:null-optics}. Thus it suffices to bound
the integrals of the two coefficients by $C$
and $C h^2$.

\smallskip\noindent\emph{The fixed interval.}
Up to $s_0$ use the moving frame of
Section~\ref{s:harmonic-slab}. In $s$ units
$X^x\asymp1$ with bounded derivatives through
order two by \eqref{e:slab-match},
\eqref{e:fixed-area-bound} and the area estimates
there. The other two rows and $X^\beta$ are
$O(h^2)$ through two derivatives by
\eqref{e:slab-first}, the transverse decay and
the straightening estimates. Here and below we
return the coefficients to the entering labels,
using changes of size $O(h^4)$ in the fixed low
orders. Also $mN_s=O(h^8)$ through order two.
Indeed in the proof of \eqref{e:central-mass}
the bound $C e^{\gamma_0 t}$ for derivatives of
$\kappa$ applies also in order two up to
$\theta h^{-2}$. Use \eqref{e:axis-slope} initially
and absorb the two logarithmic derivatives in
the lapse decay. On $[\theta,s_0]$ the additional
cost $e^{C/h}$ is absorbed as well.

These estimates hold on a neighbourhood of each
ray of fixed radius. In fact we can use slightly
larger strips in \eqref{e:fixed-area-strip} and
fixed parameter margins. At $s_0$ the central
segments are interior with fixed margins. Going
back, the speeds of the longitudinal sides are
those of the fitted characteristics. Their spatial
derivatives are bounded and the errors in the
speeds, including transverse motion, are $O(h^2)$.
Thus a fixed margin persists by scalar comparison.
Up to $\theta$ take the fixed margins of the
initial box, using \eqref{e:null-conclusion}.
For $\Delta$ small enough we can consequently
use straight intervals between the positions,
first while the separation is less than this
radius. We have $H_+\gtrsim1$, $A\le C$ and
$B\le C h^2$, so integration of
\eqref{e:central-beam-cost} proves both estimates
and preserves the margin. For larger $\Delta$
use bounded positions and momenta and the
individual displacements $O(h^2)$ in $\zeta$.

\smallskip\noindent\emph{The shrinking intervals.}
Suppose $\Delta\le e^{-a_1/h^2}$. Write $L=h^{-2}$.
From $s_0$ to $s_*$ use the region
\eqref{e:long-tube} of the first ray. We check
that the ray has a margin much larger than
$e^{-a_1 L/2}$ in this region.

At $s_*$ we can start the last comparison with
only a fixed small fraction of the available
extra length in $x$, as in the proof of
\eqref{e:return-flat-gap}. The fitted segment
agrees with the actual one there by
\eqref{e:long-fit}. The faster than light retreat
keeps the ray in this smaller comparison.
Thus the margin at this section is at least
$c q_* e^{-\delta\Lambda_*/4}$ in $x$ and
$e^{-\delta\Lambda_*}/2$ in the current parameters
$y$. Along the ray $|y'|\le C e^{-a\Lambda}$
by \eqref{e:long-decay} and the estimate of
$\Psi_s$ after \eqref{e:long-tilt}. Hence at
least half the parameter margin persists. The
distance $l$ in $x$ to either end of $I^+(s)$
satisfies $l'\le C l$. Indeed the inward speed
there exceeds the maximal ray speed at that
$x$ for all the parameters in the tube, by the
boundary estimate following \eqref{e:long-z},
and the spatial derivative of the speed at fixed
$y$ is bounded. This costs at most $e^{C\epsilon L}$
in propagating the lower bound backwards. Now
use $q_*^{-1}\le e^{C\epsilon\Lambda_*}$ and
$\Lambda_*\le C L$ in \eqref{e:central-time},
taking $\delta,\epsilon$ sufficiently small.
The changes between these coordinates and the
entering labels have bounded derivatives and
inverses. This proves the asserted margin.

While $d\le e^{-a_1 L/2}$ the same region thus
serves for both rays and the interval joining
them, by uniqueness in the overlapping domains.
On it write $q=X^x$ in the fitting labels.
We have
\[
 \begin{gathered}
 q\le C e^{-c(s-s_0)},\qquad q^{-1}\le C e^{C(s-s_0)},\\
 |\partial\log q|+|\partial^2\log q|\le C(1+s)^C .
 \end{gathered}
\]
These bounds follow from \eqref{e:long-fit} and
the inverse clock calculation of
Section~\ref{s:long-cone}, as in
\eqref{e:null-flow-cost}. In particular $q$ is
comparable along the joining interval. Also
$mN_s$ with two derivatives costs at most
$C e^{-c_1\Lambda/2}$ by \eqref{e:return-budget}
and integration of the trace equation using
\eqref{e:long-two}. The cost before $s_0$ in the
logarithmic derivatives is at most
$C e^{2\gamma_0\theta L+C/h}$, absorbed by taking
$\gamma_0$ small since $c_1$ is a fixed multiple
of $\theta$.

By \eqref{e:long-decay} and \eqref{e:long-tilt},
including the initial changes of labels, the
transverse coefficients of $X/q$ cost $O(h^4)$
through two derivatives. Thus
\[
  H_+\gtrsim q,\qquad A\le C(1+s)^C q,\qquad
               B\le C h^4(1+s)^C q .
\]
Integration of \eqref{e:central-beam-cost} proves
\eqref{e:central-beam} to $s_*$ and improves the
temporary bound on $d$.

\smallskip\noindent\emph{The change of axes.}
For the same next box use $v=g_*(s-s_*)$ and
the Fermi axes of \eqref{e:return-flat-gap}.
In the entering labels we can take
\begin{equation}\label{e:central-beam-final}
         A\le C(1+\Pi)^C q_*e^{-v}
                                +e^{-(1-C\nu)\Pi}.
\end{equation}
In fact the only nonzero reference row has
coefficient $\widehat q/g_*\asymp q_*e^{-v}$
in the unscaled fitting labels. Use
$\widehat c/g_*=1+O(\chi)$ and the same polynomial
bounds for derivatives of $\log\widehat q$ as
before. The error estimate holds in the unscaled
labels, and the frozen straightening has bounded
derivatives. The lapse bound following
\eqref{e:null-affine} applies also with two
derivatives at cost $e^{C\nu\Pi}$, by integration
of the trace as in Theorem~\ref{t:axis-slope}.

Here too we may join the two positions within
the comparison. In the scaled coordinates $z,b$
of Section~\ref{s:shear-return} the end positions
are $O(e^{-\Pi/4})$ from zero by the chart bounds.
The speed in $b$ is $O(e^{-\Pi/2})$ throughout,
so $|b|=O(e^{-\Pi/4})$ as well.
In $z$ the speed in modulus is bounded by the
reference speed at $b=0$ up to $O(e^{-\Pi/5})$,
by \eqref{e:return-flat} and
\eqref{e:return-flat-gap}. Comparing backwards
with the two characteristic ends, the distance
to the reference interval is $O(e^{-\Pi/6})$,
since it contains zero and the spatial derivative
of the speed is integrable. Up to $v_0=\delta\Lambda_*$
the comparison retains an extra margin of order
$\Delta_*=e^{-\delta\Lambda_*/4}$ in $z$, much
larger than these errors. Afterwards both positions
have $|z|=O(e^{-v_0/2})=o(\Delta_*)$, by the
same speed bounds. Interpolate in the unscaled
$(x,y)$ labels, whose change back to the entering
labels has bounded derivative and inverse.

For a lower bound on $H_+$ use the moving rows
in order $A,\xi,B$ of \eqref{e:return-damped}.
Up to $v=3\Pi/4$ the second row gives
$H_+\gtrsim q_*e^{-v}$. Indeed its leading
direction is the old longitudinal one, and
the relative error is exponentially small by
\eqref{e:return-aperture}. For later times
both positions are within $C e^{-\Pi/4}$ of
$w_*$ by integrating \eqref{e:central-beam-final}
back from the last box. At $w_*$ the equation
for the third row gives
\[
   X_3(v)=b_3(v) X_3(20\Pi)
                +O(e^{-2v+C\nu\Pi}),\qquad b_3(v)\asymp1 .
\]
Indeed its diagonal rate is $O(\chi)$ and the
other terms are products of mixed velocities
and the two damped rows, each bounded by
$e^{-v+C\nu\Pi}$ in the proof of
\eqref{e:return-damped}. The row derivative is
bounded by $e^{-(1-C\nu)\Pi}$ there as well.
At the centre the terminal row is a bounded
positive multiple of $\bar h^3 Z$ with multiplier
bounded away from zero. Since
$|Z|\ge e^{-C\nu\Pi}$ and
$|Z^\beta|\le C h^{3/2}|Z^x|$ by
\eqref{e:axis-slope-gain}, this gives on the
last part
\[
                       H_+\ge e^{-(1+C\nu)\Pi}.
\]
In particular the error from moving the row to
the ray is negligible on this scale.

With $B\le A$ the integral of either coefficient
in \eqref{e:central-beam-cost} is consequently
at most
\[
               C(1+\Pi)^C q_*+e^{-\Pi/3}=o(h^2).
\]
For the first part use $q_*\ge e^{-\Pi/20}$ on
decreasing $\epsilon$. For the last use
$A\le C(1+\Pi)^C e^{-3\Pi/4}$.
Integration proves the remaining assertion.
\end{proof}
\section{The length occupied by the launch points}
\label{s:central-positions}

The freedom to choose a minimum extends along
a curve. At a return the new interval along
this curve is very short even compared with
the distance travelled in the new longitudinal
direction. We will measure its length by a
projection that removes this motion. The loss
in the projection is summable over infinitely
many returns.

\subsection{The coordinate along a curve of minima}

Use the curve and common section of
Corollary~\ref{c:central-time}. Put $b=1/4$ and
parametrize the curve in the entering labels by
\[
             w_*(z)=(x_*(z),\eta_*(z),z),
                 \qquad |z|\le b .
\]
Retain $r(z)=\bar h(z)^{3/2}$ of
Lemma~\ref{l:central-spacing}. For two observers
as in Theorem~\ref{t:central-beam} at the entering
section put
\begin{equation}\label{e:central-distance}
    d_h=\max\big\{|\delta\zeta|,h^{1/50}\Delta\big\},
   \qquad
    \Delta=|\delta w|+
             \frac{|\delta\pi|}{\max_{\rm rays}|\pi|} .
\end{equation}
Here $\delta$ denotes the difference of the two
values, with all labels from the current observation.
The weight will allow changes of the other two
coordinates of the box.

\begin{proposition}\label{p:central-distance}
Under the hypotheses of Theorem~\ref{t:central-beam},
let the two next observations correspond to $z,z'$
on this curve. Suppose the observers enter their
respective boxes with $|\bar\zeta|\le b+C\bar h^2$.
They satisfy
\begin{equation}\label{e:central-separation}
            |z-z'|\le C d_h+
                  (b+C h^{1/20})(r(z)+r(z')) .
\end{equation}
If their next observation is the same then
\begin{equation}\label{e:central-same}
             r(z)d_{\bar h}\le(1+C h^{1/20})d_h .
\end{equation}
\end{proposition}

\begin{proof}
We use the original labels of the observation at
scale $h$ unless indicated otherwise. At $s_*$
write $X=q(\partial_x+p_*\partial_\beta)$ with
$\beta=(\eta,\zeta)$. Near $w_*(z)$ take
$y=(y^1,y^2)$ constant on the intervals of $X$,
equal to $\beta$ at $x=x_*(z)$. In particular
\[
    \dd y|_{w_*}=\dd\beta-p_*(w_*)\dd x,
    \qquad
        \|p_*\|_{C^1}+\|y-\beta\|_{C^2}\le C h^4 .
\]
This follows from the straightenings of
Sections~\ref{s:harmonic-slab} and \ref{s:long-cone}.
An earlier change of the transverse labels at the
base of these intervals is immaterial, since we
can compose with its inverse there.

\smallskip\noindent\emph{The projection.}
With the final optical rows $D_i^f$ of
Lemma~\ref{l:central-spacing} put at $w_*(z)$
\[
       \lambda(z)=
        \frac{\sum_i (D_i^f y^2)(D_i^f y^1)}
             {\sum_i (D_i^f y^1)^2},
        \qquad L_z=\dd y^2-\lambda(z)\dd y^1 .
\]
The expression is unchanged by rotation of the
rows and multiplication by the same scalar. We
claim
\begin{equation}\label{e:central-project-length}
 \begin{aligned}
 |\lambda|&\le C h^{1/4},\qquad
                 |\partial_z\lambda|\le e^{C\nu\Pi},\\
          |L_z Z|+|L_z E_1|&\le e^{-\Pi},\qquad
                  |L_z E_2|=1+O(h^{1/4}).
 \end{aligned}
\end{equation}
Here $Z,E_1,E_2$ are the columns of the next
chart before scaling, with $E_1$ chosen as
in Proposition~\ref{p:return-plane}.

In fact \eqref{e:axis-direction} gives
$|Z y^1|\gtrsim h^{5/2+\rho_*}$ and
$|Z y^2|\le C h^{1/4}|Z y^1|$. At the centre
the new third row is $\bar h^3 Z$. Thus the
denominator in $\lambda$ is at least
$e^{-(2+C\nu)\Pi}$ by \eqref{e:return-new-h}.
Using \eqref{e:return-small-rows} on the other two
rows gives
\[
           \lambda=\frac{Zy^2}{Zy^1}+O(e^{-(2-C\nu)\Pi}).
\]
The coefficient of $Z$ in the expression of
$E_1$ in terms of $Z,X$ costs at most
$e^{C\nu\Pi}$, and $X y=0$. Also $E_2$ is a
unit vector within $O(e^{-5\Pi})$ of the tangent
line of the curve by \eqref{e:return-differential}.
Use \eqref{e:central-tangent} for its components.
Finally the derivatives of the three rows along
the curve cost at most $e^{-(1-C\nu)\Pi}$ by
the proof of \eqref{e:central-spacing}, and
$\dd y|_{w_*}$ has bounded derivative there.
This proves \eqref{e:central-project-length}.

\smallskip\noindent\emph{A common observation.}
First let both rays enter the same box.
We may take $\Delta\le e^{-a_1/h^2}$, with
$a_1$ as in Theorem~\ref{t:central-beam}.
Otherwise \eqref{e:central-same} follows from
boundedness of $d_{\bar h}$ and the upper
bound on $r(z)$ in \eqref{e:return-size},
taking $a$ small compared with $c_1$ in
\eqref{e:return-budget}.

For positions $w_f$ at $s_f$ the chart gives
\[
       \delta w_f=
          (Z,E_1,E_2)\diag(\bar h,r,r)\,\delta\bar w
                  +O(\bar h e^{C\nu\Pi}|\delta w_f|).
\]
Indeed in the variables before scaling the
derivative of the chart differs from the central
matrix by $O(\bar h e^{C\nu\Pi})$ on the box.
Use the inverse bound $e^{C\nu\Pi}$ for this
matrix to absorb the error.
Applying $L_z$ and using
\eqref{e:central-beam} gives
\[
  r|\delta\bar\zeta|
    \le (1+C h^{1/4})|\delta\zeta(0)|
                        +C h^{1/4}\Delta .
\]
For the remaining positions use
$r|\delta\bar w|\le e^{C\nu\Pi}\Delta$.
For the covectors, differentiation of the same
chart gives
\[
  \frac{|\delta\bar\pi|}{\max|\pi(0)|}
      \le \bar h e^{C\nu\Pi}\Delta,\qquad
  \max|\bar\pi|\gtrsim \bar h^2\max|\pi(0)|.
\]
The first estimate uses the second derivative
of the chart before scaling, and the second
follows from \eqref{e:null-next}. Multiplication
of the remaining bounds by $\bar h^{1/50}$ in
\eqref{e:central-distance} now gives
\eqref{e:central-same}, taking $\nu$ small.

\smallskip\noindent\emph{Two different observations.}
For a preliminary bound use the transverse labels
$\widetilde\beta$ of the first fit, differing
from $\beta$ by $O(h^4)$ in $C^2$. Along either
ray,
\[
 |\widetilde\beta(w(s_0))-\widetilde\beta(w_*(z))|
                                         \le e^{-2a_1/h^2}
\]
with its respective centre. Indeed between $s_0$
and $s_*$ the transverse components of $X/q$
in these labels are bounded by $e^{-4a/h^2}$
and the two other rows by \eqref{e:long-decay}
with the stronger exponent in \eqref{e:long-assume}.
The derivative of $y$ along the remainder of
the ray costs at most $e^{-(1-C\nu)\Pi}$
in $v$ units.
For this use \eqref{e:return-budget} on
$D y$ at $s_*$, where $X y=0$, and then
\eqref{e:transport} with \eqref{e:return-flat}
and \eqref{e:return-flat-gap}. In the
$\widetilde\beta$ labels straightening at
$s_*$ costs only $O(e^{-4a/h^2})$, taking
$\widetilde\beta$ as the values on the base
line. Finally $|w_f-w_*|\le\bar h e^{C\nu\Pi}$.
These estimates prove the preliminary bound.
Since the second component of
$\widetilde\beta(w_*(z))$ has derivative
$1+O(h^4)$, it follows by \eqref{e:central-beam}
at $s_0$ that
\[
       |z-z'|\le C d_h+C e^{-2a_1/h^2}.
\]
In particular \eqref{e:central-separation}
holds if $\Delta\ge e^{-a_1/h^2}$.

For smaller $\Delta$ we have $|z-z'|\le
C e^{-a_1/h^2}$. Hence on the intervening
interval of centres $\Pi$ varies by $o(1)$,
by the estimate $|\partial_z\Pi|\le
e^{C\delta\Lambda_*}$ in
Lemma~\ref{l:central-spacing}. Here $\delta$
is the width exponent in \eqref{e:long-tube},
taken small after $a_1$ using
\eqref{e:central-time}. Write
\[
              y_S=y(w(s_*)),\qquad
                 \beta_*=(\eta_*(z),z)
\]
using for each ray the straightening based at
its own centre. Then
\begin{equation}\label{e:central-base-change}
     \delta y_S=\delta\beta(s_*)+
                     O(h^4(\Delta+|z-z'|)).
\end{equation}
Indeed the margin at $s_*$ in the proof of
\eqref{e:central-beam} is much larger than
$e^{-a_1/h^2}$, both at the ray and at the
centre. Use the straightening of the first
ray at both positions. The second base value
is then obtained by following the same integral
curve of $X$ between the two base sections in
$x$. The extra cost is $C h^4|x_*(z)-x_*(z')|$,
which proves \eqref{e:central-base-change}.

For each ray, Taylor expansion of $y$ on the
next box and the bound on the motion in $y$
after $s_*$ give
\[
  y_S-\beta_*=
         \dd y|_{w_*}\big(\bar h\bar x Z+
                  r\bar\eta E_1+r\bar\zeta E_2\big)
                         +O(\bar h^2 e^{C\nu\Pi}).
\]
In particular the left side is at most
$\bar h e^{C\nu\Pi}$ in norm. Let
$\ell_z=(-\lambda(z),1)$. Applying the
projection and \eqref{e:central-project-length}
gives
\[
        |\ell_z(y_S-\beta_*)|\le
                          (b+C h^{1/4})r(z).
\]
We may use the first projection also on the
second ray with an extra error bounded by
$\bar h(z') e^{C\nu\Pi}|z-z'|$. Since
$|\ell_z\delta\beta_*|\ge(1-C h^{1/4})|z-z'|$,
subtraction and \eqref{e:central-base-change}
give \eqref{e:central-separation} by
\eqref{e:central-beam} at $s_*$. This completes
the proof.
\end{proof}

\subsection{Distributing the observers along the curve}

We next give the choice of a finite set of centres
on each such curve. The very rapid decrease of
scale permits nearly all of its length in $z$
to be retained. Choose the intervals
\[
           [z-B r_0(z),z+B r_0(z)],\qquad
             B=b+2 h^{1/40},
\]
with adjacent intervals touching, starting at
$-b$ and stopping before exceeding $b$.
Here $r_0$ is from Lemma~\ref{l:central-spacing}.
The endpoints are strictly increasing functions
of $z$, since $|\partial_z r_0|$ is exponentially
small by \eqref{e:central-spacing} and
\eqref{e:return-size}. The radii also have a
strictly positive minimum for fixed $h$, so the
list is finite and it leaves a gap of at most
$2B\max r_0$ at the right end. Denote the
chosen centres and radii in the actual return
by $z_i,r_i=r(z_i)$. Thus
\begin{equation}\label{e:central-list}
 \begin{aligned}
  |z_i-z_k|&\ge (b+h^{1/40})
        \left(r_i+r_k+2\sum_{i<l<k}r_l\right)
                                            &&(i<k),\\
  p_i=\frac{r_i}{\sum_l r_l}
                     &\le(1+C h^{1/40})r_i .
 \end{aligned}
\end{equation}
The second line follows by summing the lengths
and using $r_0/r=1+O(\chi)$.

Start at one observation and at every stage
choose a curve of central minima and a list
as above. Each point of the list gives a new
observation. Give the set of infinite choices
the probability obtained by assigning conditional
probabilities $p_i$ at each stage. A finite
initial string determines an observation with
scale $h$ and weight
\[
              R=\prod r_i
\]
where the product is over the choices already
made. The probability of this string is at
most $C R$, since $\bar h\le e^{-c/h^2}$ and
thus the product of the losses in
\eqref{e:central-list} is bounded.

\begin{proposition}\label{p:central-length}
Consider any subset of the infinite choices.
For each of them suppose we have a geodesic of
the same mass through the corresponding boxes,
as in Theorem~\ref{t:central-beam} at each
observation, with a common incident sign at
the first observation. If the initial distances
$d_h$ in \eqref{e:central-distance} are pairwise
at most $\rho$, the subset has outer probability
at most $C\rho$.
\end{proposition}

\begin{proof}
The incident signs agree as far as the choices
agree by \eqref{e:null-next} and its massive
version. Moreover the next entering
$|\bar\zeta|$ is at most $b+C\bar h^2$ by
\eqref{e:null-conclusion} applied to the next
step. Thus \eqref{e:central-same} can be iterated.
At a common observation of weight $R$ the
distances there are at most $C\rho/R$.

The assertion holds for a singleton since the
probabilities of its initial strings tend to
zero. For two or more choices go to the first
observation where the subset
meets at least two of the next boxes. Put
$u=\rho/R$. Let $i,k$ be the extreme indices
met. Comparing \eqref{e:central-separation} and
\eqref{e:central-list} gives
\begin{equation}\label{e:central-extreme}
   h^{1/40}(r_i+r_k)+\sum_{i<l<k}r_l\le C u .
\end{equation}
Thus the intermediate boxes together have
probability at most $C R u=C\rho$. The two
extreme boxes might be wider than the interval
being tested. For each of them it suffices to
go forward just once more.

Indeed in box $i$ the distances are at most
$C u/r_i$ by \eqref{e:central-same}, while
$u/r_i\gtrsim h^{1/40}$. Every radius in
the next list is much smaller than this lower
bound by \eqref{e:central-scale}. Comparing
the extreme indices in that list as before,
the sum of all the radii met is at most
$C u/r_i$, now including both extremes.
This is also true if only one index is met.
Multiplication by $C R r_i$ gives the desired
bound. The same applies to box $k$.
All the covers used here are by finite strings,
so no measurability of the selected geodesics
is needed.
\end{proof}
\section{An infinite sequence for every datum in a Sobolev open set}
\label{s:central-observers}

The essential point in iterating a shear reversal
is that the two components of the shear exchange
their roles. The velocity across the old segment
selects the twist along the new one. The mixed
momentum determines how rapidly this new twist
varies. We now combine the estimates with the
choice of a freely falling observer.

\begin{proof}[Proof of Theorem~\ref{t:central-observers}]
Fix the orders and constants of
Theorem~\ref{t:axis-slope}. Use the common section
of Corollary~\ref{c:central-time} and the small
losses of Theorem~\ref{t:central-beam} and
Proposition~\ref{p:central-distance}, increasing
the initial order if necessary.
In particular we take $R\ge70$ in the polynomial
bounds of \eqref{e:return-top}. The choice of an
upper threshold for $h$ can be made last. Use
Theorem~\ref{t:central-entry} and
Corollary~\ref{c:central-entry-killing} with
$\delta_0=1$ at one sufficiently small fixed $h$. By
\eqref{e:central-inclination} the initial
inclination divided by $\sqrt h$ is greater
than $R_0$ of \eqref{e:axis-slope}. This gives
the required nonempty relatively open set,
including in the constant mean curvature
constraint space.

At any observation satisfying these estimates
take the sign of $\eta$ giving a favourable end
in \eqref{e:null-favourable}. Take two disjoint
closed intervals of positive length with a fixed
gap inside $\eta_0<|\eta|<2\eta_0$ of that sign.
At the first step use the positive sign, which
gives a favourable right end since $\varphi=0$.
Each contains a central minimum by the proof of
Theorem~\ref{t:central-gap}, since the second
phase spans an interval of length comparable to
$\log(1/h)$ there. Fix one such choice well inside
each interval. By Corollary~\ref{c:central-time}
each minimum continues along a curve over
$|\zeta|\le1/4$ in the same interval. Both curves
have $|\lambda|\le C h$. At every point of either
curve the speed on the fitted segment
is one by \eqref{e:central-gap} and the surviving
direction is transverse to the minima by
Theorem~\ref{t:central-projection}.

Theorem~\ref{t:shear-return} and
Proposition~\ref{p:return-plane} give the next
observation in the actual vacuum solution. The
initial bound on the real quadratic coefficient
and the lower bound on the inclination propagate
by Theorem~\ref{t:axis-slope}. The regularity
orders are unchanged and
\[
                       \bar h\le e^{-c/h^2}
\]
by \eqref{e:central-scale}. Use a single minimum
on $\zeta=0$ for the first step. At each
subsequent observation use either curve, with
the list of centres in \eqref{e:central-list}.
The choices can be made once at every vertex
of this finitely branching tree.

All observations lie in the maximal development
of the \emph{same} datum. To see this, take a
finite branch and a short regular collar on
both sides of the original torus, extending the
initial lapse smoothly off the first box. At the
future edge of the collar retain just the open
section of the first shrinking domain. Similarly
at each restart keep the preceding domain up to
the restart time and on that slice keep just the
open base of the next domain. Local geometric
uniqueness gives charts across these interfaces.
Each interface is included only once. The strict
retreat of the sides forces a past directed causal
curve from the interior to reach the base if
continued. Iterating over the finite branch gives
a development with the original torus Cauchy.
It embeds in the maximal development by
\cite{CBG,Sbierski,ChMGH}, working at a common
integer Sobolev order as in Section~\ref{s:local}.
Uniqueness fixing the Cauchy
surface identifies these embeddings on common
initial parts of branches.

For each infinite path take the two geodesics
of Theorem~\ref{t:null-returns} for light or
Theorem~\ref{t:central-normal} for any prescribed
$E\ge1$. In both cases use the launches of
\eqref{e:central-launch} with $\mu=0$ or $1/E$,
respectively. The tilt hypothesis follows from
\eqref{e:axis-slope-gain}. From the second
observation onwards these geodesics meet all the
hypotheses of Theorem~\ref{t:central-beam} for
comparisons with the same incident sign. The
mass and momentum bounds are preserved under
the changes of chart as in the proofs of those
theorems. At least one of the two geodesics
starts at a favourable end infinitely often.
Select one such geodesic for every path. The
transverse passages, finite affine length and
both unbounded curvature limits follow from
the same theorems and
Corollary~\ref{c:central-kretschmann}. In particular
the geodesic cannot extend through the finite
endpoint in a regular spacetime.

\smallskip\noindent\emph{The set of launches.}
Fix the mass. Fix also an infinite binary
sequence specifying which curve to take at each
stage after the first, leaving the position on
that curve free to range over its list.
We show that the selected launch points for
this sequence have positive one dimensional
Hausdorff measure.

At the first launch, for either sign in
\eqref{e:central-launch}, the covector is a
Lipschitz function of position. On reaching the
second observation the distance
\eqref{e:central-distance} is bounded by a constant
times the original distance between the launch
points with this sign. Indeed this is propagation
on a fixed regular compact region. The rays reach
a compact interior part of the second box by
\eqref{e:null-conclusion}, and hence have positive
margins throughout the first step. The covectors
there have a positive lower bound by
\eqref{e:central-deflected} and the first change
of chart, or \eqref{e:null-next} for light. Thus
the bound follows from differentiable dependence of
the geodesic flow on the initial phase point. The
incident sign on the second box is fixed for
each launch interval.

Apply Proposition~\ref{p:central-length} from
the second observation onwards to the paths
whose selected launch points lie in a given
ball of radius $\rho$, separately for each
initial sign. The outer probability of all
these paths is at most $C\rho$. Summing over
a cover proves the asserted positive measure.

The sets of launch points obtained for two
different binary sequences have positive
distance from one another. To see this, it
suffices to compare launches with the same
sign, since the two launch intervals are
separated. Follow the paths to their first
different choice. If this is a difference of
curves, the $\eta$ coordinates at this observation
are separated by the fixed gap up to $O(h^2)$ by
\eqref{e:null-conclusion}. For two different
centres on one list, \eqref{e:central-separation}
and \eqref{e:central-list} give a positive
lower bound for $d_h$. Pull back either bound
by \eqref{e:central-same} and the first step
estimate. Only finitely many comparisons are
needed, since the first different choice occurs
no later than the first disagreement of the
two binary sequences.

A set of finite one dimensional Hausdorff
measure can have intersection of positive
outer measure with at most countably many of
these sets. Indeed the outer measures add
for any finite number of the intersections
by positive separation. Thus their union
cannot have $\sigma$-finite measure. We also
obtain the cardinality of the continuum even
after identifying affine reparametrizations
of light rays, since there is a launch for
every binary sequence and the initial phase
space is finite dimensional.
\end{proof}

The passages detected in this proof have
$-\SI\asymp h^2$ at the successive selected scales.
The real curvature test in
Corollary~\ref{c:central-kretschmann} retains both
signs at arbitrarily large absolute curvature.
The geometry between these measurements includes
propagation across a whole spatial interval. It
is this propagation that supplies the next
reversal.
\section{Prescribing the direction of launch}
\label{s:launch-directions}

Directions at distinct points of the initial
slice can be compared using a spatial frame.
We give a choice for which the result on the
length occupied by the observers holds at every
velocity. The frame will be fixed on the whole
open set, up to orthonormalization in the initial
metric.

\begin{theorem}\label{t:launch-directions}
One can choose the open set of
Theorem~\ref{t:central-observers} and a smooth
frame $F$ on $\TT^3$ with the following property.
For each datum use the orthonormal frame
\[
              e=F\big(\gamma(F_i,F_j)\big)^{-1/2},
\]
writing the frame vectors as columns and using
the positive square root. Fix $u\in\RR^3$ with
$|u|\le1$. From each point launch the geodesic
with initial tangent
\[
                         n+u^i e_i .
\]
The launch points giving the infinite sequence
of passages and the curvature limits of
Theorem~\ref{t:central-observers} at a finite
future affine endpoint form a set of
non-$\sigma$-finite one dimensional Hausdorff
measure. For $|u|<1$ the unit timelike tangent
has initial energy $(1-|u|^2)^{-1/2}$.
\end{theorem}

The important freedom at the first observation
is to launch in two cones of directions, one
at each end of the segment. Both cones have
opening bounded below in the physical metric,
even though the components of the corresponding
covectors in the spatial labels can differ by
many powers of the scale.

\begin{proof}
Use the initial slice of
Section~\ref{s:central-observers}, with
$\delta_0=1$ in Theorem~\ref{t:central-entry}.
Fix the smooth reference datum in
Corollary~\ref{c:central-entry-killing}. Write
$F^0$ for its orthonormal frame $\phi^{-2}E_i$
on the whole torus. On nearby data use its
orthonormalization $e^0$ as in the theorem and
the same initial lapse $N$. These are the axes
used for the evolution. We shall choose $F$ by
rotating $F^0$ on disjoint parts of the initial
slice.

Keep the chart \eqref{e:central-entry-chart}.
We can require the initial optical rows
$D_i=N e_i^0$ to differ from the reference rows
by at most $h^{200}$ through $m$ derivatives by
decreasing the open neighbourhood at fixed $h$.
Write $\nu_0=N\phi^{-2}$ using the reference
conformal factor, and $b_0=L U_b$ in the notation
of that chart. In $(x,\eta,\zeta)$ we have
\[
 \begin{aligned}
 D_3&=h^2\partial_x+O(h^{200}),\\
 D_1/d_1&=\nu_0(\partial_\zeta+a_1\partial_x)
                                       +O(h^{130}),\\
 D_2/d_2&=\nu_0(\partial_\eta-b_0\partial_\zeta
                         +a_2\partial_x)+O(h^{130}),
 \end{aligned}
\]
where $a_1,a_2$ are bounded, $b_0=O(h^{5/2})$
through two derivatives and $d_2/d_1=h^{-3}$.
Indeed $b_0$ is a bounded multiple of
$f(y)T'(b)/L+2 f(y)^3g'(b)/3$ by the construction
there. We keep $\eta>0$ on the first curve of
minima, with $|\zeta|\le1/4$.

\smallskip\noindent\emph{The first change of direction.}
Put $r=|u|$, $\mu=\sqrt{1-r^2}$ and use the
Hamiltonian of Section~\ref{s:central-normal}.
For a point $w_*=(x_*,\beta_*)$ on the first
curve, consider a ray reaching its next box
from $1<-\sigma x<7/4$ at entry, $\sigma=\pm1$.
For a spatial covector write
$B(\pi)=d_2|\pi_\eta|+h^{-1/2}d_1|\pi_\zeta|$.
Take initial covectors of length $r$ in $\gamma$
with
\begin{equation}\label{e:launch-cone}
       \sigma\pi_x(0)\asymp h^{-2}r,\qquad
       B(\pi(0))\le C h^{-1/2}r .
\end{equation}
We include $\pi(0)=0$ at $r=0$. Put
$p=h^{-2}r+\mu h^{7/2}$. Before changing labels
at the next box the covector $\pi^f$ satisfies
\begin{equation}\label{e:launch-transfer}
 \begin{aligned}
     x(0)&=-\sigma 3^{1/3}+O(h),&
          \beta(0)&=\beta_*+O(h^2),\\
     \sigma\pi_x^f&\asymp p,&
          \pi_\beta^f&=\pi_\beta(0)+O(h^{-1/2}p).
 \end{aligned}
\end{equation}

For the proof take $T=A_0\log(1/h)$ as in
Section~\ref{s:central-normal}, with $A_0\ge100$.
On $0\le t\le T$ use the moving frame from
entry and put $B_t=(e^{-3t/4}+h^{35})B$.
For any covector in these labels,
\[
 \begin{aligned}
    |D\pi|&\le C\big(h^2|\pi_x|+B_t(\pi)\big),\\
    |(\partial D)\pi|&\le C\big(h^4(1+t)|\pi_x|+B_t(\pi)\big).
 \end{aligned}
\]
Indeed the short rows evolve by the same damped
matrix on each column. The initial bounds on
their $\eta,\zeta$ columns are $C d_2,C h^{-1/2}d_1$.
They retain these bounds times $e^{-3t/4}$
through one derivative by \eqref{e:slab-first}.
Their $x$ column has the bound of the $\eta$
column. For $X$ use $X'=-cX-2v_a X_a$ and
$|v|\le h^{57}e^{-3t/4}$ with one derivative by
Proposition~\ref{p:central-transport}. Thus
$X^\beta=O(h^{110})$ and
$\partial X^x=O(h^4(1+t))$.

The covector equation first gives
\[
       |\pi(t)-\pi(0)|\le C(h^{-1/2}r+\mu h).
\]
In fact the lapse force costs at most
$\mu|\partial N|$, and the integral of the
bound for $|(\partial D)\pi(0)|$ is $O(h^{-1/2}r)$.
The coefficient on the difference has bounded
integral. Substituting this estimate back into
the two row bounds gives, with $Q=B_{11}(0)$,
\[
  \pi(T)=\pi(0)-\tfrac12\mu\,\dd(Q^2)+
                  O\big(h^{-1/2}r+\mu h^4(1+T)^3\big).
\]
Indeed the error in replacing the lapse force
by $-\mu\partial N$ costs
$|\partial\log N|\,|D\pi|$ as in
\eqref{e:central-impulse}. Use
$|\partial\log N|\le C h(1+t)$ to integrate
this error. For the remaining force use
\eqref{e:central-deflect} at the initial label,
since the displacement $O(h^2 t)$ with the
bound on $\partial^2 N$ there costs $O(\mu h^4)$
after integration.
Since $\beta(0)=\beta_*+O(h^2)$ by the bound on
transverse travel alone, the impulse reinforces
the first component as in \eqref{e:central-deflected}.
Thus $\sigma\pi_x(T)\asymp p$ and
$|\pi_\beta(T)-\pi_\beta(0)|\le C h^{-1/2}p$.
In particular $|\pi(T)|\le C h^{-60}p$ by
\eqref{e:launch-cone}.

From $s=h^2T$ to $s_*$ we may still use
\eqref{e:null-transport} after dividing the
covector by $p$. To see this in the original
labels, the tilt $X^\beta/X^x$ costs $O(h^{100})$
through one derivative by \eqref{e:long-tilt}
and the first interval estimate above. In
$s$ units the short rows divided by $X^x$
cost at most $C h^{75}$ with one derivative.
Up to $\theta$ use $h^6 e^{-3t/4}$ in $t$ units
after $T$ as in Section~\ref{s:harmonic-slab},
and subsequently use the exponential estimates
in \eqref{e:fixed-area-bound} and
\eqref{e:long-decay}. These bounds absorb
$h^{-60}$, and the lapse estimates after
\eqref{e:central-deflected} absorb $p^{-1}$.
Integrate first for $\pi_x$ using
\eqref{e:null-flow-cost}, then for the change
of $\pi_\beta$, as in \eqref{e:null-transport}.
This preserves $\sigma\pi_x\asymp p$ with
$|\pi-\pi(T)|\le C p$ by continuation. In the
last interval the exponentially small relative
change still costs $o(p)$ in absolute value.
The position estimate of \eqref{e:central-first-end}
now applies, with $x_{-\sigma}=-\sigma 3^{1/3}+O(h)$
by \eqref{e:central-graph}. This proves
\eqref{e:launch-transfer}.

\smallskip\noindent\emph{Two cones of physical velocities.}
At this minimum take $Z$ in the entering labels
as in \eqref{e:axis-direction}. We wish to impose
the additional sign condition
\begin{equation}\label{e:launch-sign}
            \sigma Z^x\,\pi_\beta(0) Z^\beta\ge0 .
\end{equation}
For a velocity $r v$ in the frame $e^0$,
$|v|=1$, the initial covector satisfies
$D\pi(0)=N r v$. The row formulas above give
\[
 \begin{split}
 \pi_\beta(0) Z^\beta
   ={}&\frac{N r Z^\eta}{\nu_0 d_2}
       \left(v_2+h^{-3}
               (Z^\zeta/Z^\eta+b_0)v_1\right)\\
      &+O(h^{-2}r |Z^\beta|).
 \end{split}
\]
Here $b_0$ is evaluated at the launch point.
By \eqref{e:launch-transfer} and the derivative
bound on $b_0$, replacing the coefficient of
$v_1$ by
\[
       m_\sigma=h^{-3}\big(Z^\zeta/Z^\eta+
                        b_0(-\sigma 3^{1/3},\beta_*)\big)
\]
costs $O(\sqrt h)$. Let $n_\sigma$ be the unit
vector parallel to $(m_\sigma,1)$ with positive
second component. Thus it suffices to have
\begin{equation}\label{e:launch-angle}
    \sigma v_3\ge1/4,\qquad
    \sigma\sgn(Z^x Z^\eta)\,n_\sigma\cdot(v_1,v_2)\ge1/4 .
\end{equation}
In fact the first inequality already ensures
\eqref{e:launch-cone} by the initial rows.
The second then gives \eqref{e:launch-sign}
since $|Z^\beta|\asymp |Z^\eta|$.

Cover the unit sphere by finitely many caps of
Euclidean radius $1/8$. Assign a distinct fixed
value of $\zeta$ in $(-1/4,1/4)$ to each cap.
For each of these minima take the two launch
regions
\[
         1<-\sigma x<7/4,\qquad
                        |\beta-\beta_*|<d ,
\]
with $d>0$ fixed small enough to give disjoint
closures, taking $h$ sufficiently small after
the choice of the caps. On each region rotate
$F^0$ by a constant matrix in $\mathrm{SO}(3)$
which takes the centre of its cap to
\[
       2^{-1/2}\sigma\big(\sgn(Z^x Z^\eta)n_\sigma,1\big)
\]
in the old frame. Use the reference datum here.
The inequalities \eqref{e:launch-angle} hold
with room on the entire cap. Extend the rotations
smoothly to the identity on disjoint larger
regions, using paths of rotations. This defines
$F$. Orthonormalization by the positive square
root commutes with these right rotations.

We check that the same rotations work for
all nearby data. The simple minima at fixed
$\zeta$ vary continuously by the positive
Hessian in $x,\eta$ and the common section in
Corollary~\ref{c:central-time}. Thus $s_f$ and
the original Fermi rows $D_i^f$ there vary
continuously as well by local evolution on
regular regions. For $a=x,\zeta$,
\[
       \frac{\sum_i (D_i^f)^a(D_i^f)^\eta}
            {\sum_i ((D_i^f)^\eta)^2}
                   =Z^a/Z^\eta+O(e^{-\Pi})
\]
by \eqref{e:return-small-rows},
\eqref{e:return-new-h} and \eqref{e:axis-direction},
as in the proof of \eqref{e:central-project-length}.
Hence we retain \eqref{e:launch-angle} on
shrinking the open neighbourhood, keeping the
launch regions fixed. This uses only finitely
many minima. The frame used to prescribe $u$
now depends on the individual datum only through
the metric at the point of launch.

\smallskip\noindent\emph{Transport to the next observation.}
For $r>0$ choose a cap containing $u/r$ and
use both its launch regions. In either region
deform the initial covector of
\eqref{e:central-launch} to the one just chosen,
by linear interpolation followed by normalization
to length $r$. The normalization factor is
bounded since the two unit directions have
third components of the same sign bounded
away from zero. The bounds \eqref{e:launch-cone}
hold throughout. So does \eqref{e:launch-sign}
for rays reaching the next box, since the
interpolation merely multiplies the transverse
covector by a nonnegative scalar. At $r=0$ use
the zero covector in both regions of any cap.

Now \eqref{e:launch-transfer} gives
\[
      \sigma\,\sgn(Z^x)\,\pi^f(Z)\ge c p |Z^x| .
\]
Indeed the transverse error costs at most
$C h^{-1/2}p |Z^\beta|=O(hp |Z^x|)$ by
\eqref{e:axis-slope-gain}. Since $|\pi^f|\le C h^{-60}p$
and $|Z^x|\asymp h$, the chart gives
\[
 \begin{aligned}
     \bar\pi_x&=\bar h\,\pi^f(Z)+o(\bar h h p),\\
     |\bar\pi_\beta|&\le
            C\bar h^{3/2} e^{C\nu\Pi}h^{-60}p .
 \end{aligned}
\]
This gives \eqref{e:null-next} with $p$ in place
of $|\pi_x(0)|$, taking $\omega=1/4$ and $\nu$
sufficiently small since $\bar h\le e^{-c/h^2}$.
In particular
$\mu\bar N_0\le\bar h^{10}|\bar\pi_x|$
as in Section~\ref{s:central-normal}.

For every finite sequence from this first
minimum the position map to the last box
has degree of modulus one on each launch
region. At the beginning of the deformation
this follows from Theorem~\ref{t:central-normal}
and its proof, since all the preimages in
the respective launch intervals are inside
the chosen regions. During the deformation
\eqref{e:launch-transfer} keeps them away from
the boundary. Compactness follows as in the
same proof by the strict retreat on each
finite part. Thus the degree is preserved.

Taking limits gives the two observers through
every sequence, with opposite incident signs
from the second observation onwards. Choose
the subsequent curves and lists as in
Section~\ref{s:central-observers}. For each
path at least one of the two observers sees
infinitely many passages, with the stated
curvature limits and finite affine length.
For fixed $u$ its initial covector is a
Lipschitz function of position, and the
momentum at the second observation is bounded
away from zero. Thus the proof there using
Proposition~\ref{p:central-length} applies on
these two separated launch regions. This
gives the asserted measure of launch points.
\end{proof}

\subsection{The image of an initial velocity field}

The large change in the covector on passing to
the smaller spatial chart has a useful consequence.
In this chart the variation of momentum with
position, relative to its magnitude, is small.

\begin{proposition}\label{p:launch-graph}
Use the open set of Theorem~\ref{t:launch-directions}.
Fix $u$ and either launch region used for it.
The position map $w(0)\mapsto\bar w$ has a unique
$C^1$ inverse on the interior of the next box.
This holds also at any first central minimum with $\eta>0$
for a fixed velocity $r v$ in $e^0$ satisfying
\eqref{e:launch-angle} on the corresponding region
and for
\eqref{e:central-launch} with $0\le\mu\le1$ at
either end. In each case the covectors in the
next box satisfy
\begin{equation}\label{e:launch-graph}
          |\delta\bar\pi|/\max|\bar\pi|\le|\delta\bar w|
\end{equation}
for any two points in its interior.
\end{proposition}

\begin{proof}
Use $\delta$ for a variation in a unit direction
of the initial position, keeping the minimum and
all sections fixed. Keep $r=\sqrt{1-\mu^2}$,
$p=h^{-2}r+\mu h^{7/2}$, and put $J=\delta w$,
$a=\delta\pi$ and $a_0=a(0)$. By the initial
rows, in each case,
\[
          |(a_0)_x|\le C h^{-2}r,\qquad
                         B(a_0)\le C h^{-1/2}r .
\]
Indeed the components in $e^0$ have bounded
derivatives times $r$, and the bounds for the
inverse rows used in \eqref{e:launch-cone} hold
through one derivative.

First work in $t$ units to $T$. For
$U=(D\pi,\mu N)$ the Hamiltonian satisfies
\[
           H=|U|\gtrsim r+\mu(e^{-t}+h^{11/2}).
\]
In fact $N\asymp e^{-t}$ by the proof of
\eqref{e:central-deflect}. Up to $3\log(1/h)$
this suffices for $r\le C_0\mu h^3$. Otherwise
the first bound on $|\pi(t)-\pi(0)|$ gives
$\sigma\pi_x\gtrsim r h^{-2}$ for large $C_0$.
After this time the impulse formula up to $t$
has an additional error $O(\mu h(1+t)e^{-t})$
from the omitted lapse integral, so
$\sigma\pi_x\asymp p$ throughout. In using
the longitudinal component of $D\pi$ the term
from $X^\beta=O(h^{110})$ is negligible.

Write $\partial$ for a label derivative at fixed
covector. The bounds on $(\partial D)\pi$ above
hold also for $(\partial^2 D)\pi$ by the same
transport. Thus
\[
 \begin{aligned}
   |\partial U|&\le C(1+t)
             \big(h^{-1/2}r+\mu h^5+\mu h N\big),\\
   |\partial^2 U|+|\partial U|^2/H
       &\le C(1+t)^4\big(h^{-1}r+\mu h^2\big).
 \end{aligned}
\]
For the square use the three lower bounds on
$H$ separately. The second line bounds the
spatial Hessian of $H$. For the mixed derivative
applied to a covector $b$ use
\[
     |H_{w\pi} b|\le |(\partial D)b|
                      +|\partial U|\,|Db|/H .
\]
Consequently, while $|J|\le2$,
\[
  |a'|\le C(1+T)^4\big(h^{-1}r+\mu h^2+
                                   h^{3/2}|a-a_0|\big).
\]
Here $|Da_0|+|(\partial D)a_0|\le C h^{-1/2}r$
and $|\partial U|/H\le C(1+T)h^{-1/2}$.
Integration gives
$|a-a_0|\le C(1+T)^5(h^{-1}r+\mu h^2)$.
Now $|H_{\pi\pi}a|\le C h^2 |Da|/H$, so
$|J'|\le C(1+T)^5 h^{1/2}$. This closes the
bound on $J$ and gives $J(T)=J(0)+o(1)$.

From $s=h^2 T$ to $s_*$ put
$S=\diag(1,h^{60},h^{60})$, $P=S\pi/p$ and
$q=X^x$ in $s$ units. On the ray
$|P|\le C$, $\sigma P_x\asymp1$ and initially
$|\delta P|\le C h^{-2}$. In a neighbourhood
of these values,
\[
       \mathcal H(w,P)=H(w,p S^{-1}P)/p
                =q\big(\sigma P_x+O_{C^2(w,P)}(h^{15})\big).
\]
Indeed the tilt and short row bounds after
\eqref{e:launch-transfer} hold through two
derivatives. Also $\mu N_s/(pq)=O(h^{20})$
through this order by the proof of
\eqref{e:central-mass}, starting at $T$ and
using the two derivative estimates for the
lapse in Section~\ref{s:central-beam}.
The equations are $w'=S\mathcal H_P$ and
$P'=-S\mathcal H_w$. The integral of the
absolute values of $q$ and its first two
derivatives is bounded by \eqref{e:null-flow-cost}
and the comparison, as in the proof of
Theorem~\ref{t:central-beam}. Thus Gronwall gives
$|J|+|\delta P|\le C h^{-2}$, and in the position
variation we may use just the leading Hamiltonian
with integrated error $O(h^{13})$. Its position
equation is $w'=(\sigma q,0,0)$, with bounded
linearized propagator and inverse. It follows
that $J(s_*)=A J(0)+o(1)$ with $A,A^{-1}$
bounded.

On the last interval use $v$ units and the
unweighted covector $\pi/p$. The Hessian of
the Hamiltonian with mass $\mu/p$ is bounded by
\[
         C h^{-120}(B_*+B_*^2 p/H),
\]
where $H$ still uses mass $\mu$ and $B_*$
is the right side of \eqref{e:central-beam-final}.
This follows from $|\pi|/p\le C h^{-60}$.
The lapse term with mass $\mu/p$ satisfies
the same coefficient bound $B_*$ by its
exponential decay. As in the proof there,
$H/p\gtrsim q_*e^{-v}$ up to $3\Pi/4$ and
$H/p\ge e^{-(1+C\nu)\Pi}$ thereafter. For
the first bound the old tilt is $O(h^{100})$.
For the second use $|\pi^f(Z)|\gtrsim p h$,
with $|\pi-\pi^f|/p\le e^{-\Pi/2}$ on this last
part by integration of $C h^{-60}B_*$. The
polynomial factors are absorbed in the exponential
errors of that proof. The Hessian bound therefore
has integral smaller than every fixed power
of $h$. Since $|a(s_*)|/p\le C h^{-62}$ we
obtain
\[
        J(s_f)=A J(0)+o(1),\qquad |a(s_f)|\le C h^{-62}p .
\]

This proves local invertibility in the entering
labels. Moreover $A$ has positive determinant,
since it is the propagator of the position
equation $w'=(\sigma q,0,0)$. Thus every preimage
has the same orientation, including the common
change of chart. The degree has modulus one by
the deformation above. For a direction satisfying
\eqref{e:launch-angle} in $e^0$ the same deformation
applies directly, with the region centred at the
chosen minimum. This proves existence and uniqueness
of the inverse throughout the interior.

The chart from $\bar w$ to $w_f$ has
first and second derivatives at most
$\bar h e^{C\nu\Pi}$ and $\bar h^2 e^{C\nu\Pi}$,
respectively. Pulling back $\pi^f$ by this chart
and using $|\bar\pi_x|\gtrsim\bar h h p$ gives
\[
      |\partial_{\bar w}\bar\pi|/|\bar\pi|
                    \le C h^{-63}\bar h e^{C\nu\Pi}=o(1).
\]
Along the segment joining two points of the box
the oscillation of $\log|\bar\pi|$ is therefore
$o(1)$. Integration along this segment proves
\eqref{e:launch-graph}.
\end{proof}
\section{Launch points on regular arcs}
\label{s:central-curves}

The length in Theorem~\ref{t:central-observers}
can be detected by sampling along curves on the
initial surface. At each turn the displacement
along the new axis exceeds the transverse size
of the new observation. We show that two nearby
observers with the same incident sign make almost
the same displacement along that axis.

\begin{theorem}\label{t:central-curves}
The open set in Theorem~\ref{t:central-observers}
can be chosen so that for each datum, for light
and separately for every initial energy $E\ge1$,
the launch points in that theorem include a
continuum of compact sets at pairwise positive
distance. Each set has positive length and lies
on an embedded $C^1$ arc. This conclusion holds
also for each prescribed velocity in the frame
of Theorem~\ref{t:launch-directions}.
\end{theorem}

We use the same construction with a little more
space between successive centres. Put
\[
                 g_h=(\log(1/h))^{-1/2}.
\]
In choosing the intervals in
Section~\ref{s:central-positions} take $B=b+2g_h$.
Then \eqref{e:central-list} and
\eqref{e:central-extreme} hold with $g_h$ in
place of $h^{1/40}$. Proposition~\ref{p:central-length}
continues to hold since $g_{\bar h}\le C h$
by \eqref{e:central-scale}.

\subsection{Position on the next section}

Consider the two observers of
Theorem~\ref{t:central-beam}, reaching boxes
on the same list. Use $\delta$ for differences,
with $\delta w,\delta\pi$ taken at entry unless
a time is specified. Write $w_f$ for position
at the end of the step in the entering labels,
using each observer's own $s_f$. We shall impose
the condition
\begin{equation}\label{e:central-curve-graph}
                  |\delta\pi|/\max|\pi|\le|\delta w|.
\end{equation}
We first give two estimates independent of this
condition. For $\Delta\le e^{-a_1/h^2}$ we have
\begin{equation}\label{e:central-curve-inverse}
   \delta x_f=\ell\,\delta x+O(h|\delta\beta|+h^2\Delta),
       \qquad \delta\beta_f=\delta\beta+O(h^2\Delta),
       \qquad \ell\asymp1 .
\end{equation}
Up to $s_0$ the same estimates hold for all
sufficiently small $\Delta$ with a threshold
independent of $h$.

\smallskip\noindent\emph{Dependence on the transverse labels.}
In the notation of Section~\ref{s:central-beam}
write $q=X^x$ and let $K=C(1+s)^C$, allowing
the constants to increase. In the regions used
to compare the two rays up to $s_*$,
\begin{equation}\label{e:central-curve-speed}
      |\partial_x q|\le Kq,\qquad
          |\partial_\beta q|\le hKq,\qquad
                  \int_0^{s_*}K q\,\dd s\le C .
\end{equation}
For the extra factor $h$ use \eqref{e:return-entry}
at entry. In $s$ units $c,d,q$ have parameter
derivatives $O(h)$ in fixed low orders. Indeed
the cross term between $x$ and $i\sqrt h\,\eta$
in $|P_0/h|^2$ vanishes. The estimate persists
in the fitted data by \eqref{e:slab-match} and
\eqref{e:long-fit}, and up to $s_0$ by the
differentiated area equations in
Section~\ref{s:fixed-area}. For the later fit
use the inverse clock in Section~\ref{s:long-cone}.
The derivatives in a parameter of the two
inverse null speeds $1/f_\pm$, at fixed area
coordinates, have initial size $O(h)$ including
the change of initial graph. They obey the same
transport pair, so this bound persists. Inversion
gives $|\partial_y\log\rho|\le hK$ at fixed
$s,\xi$, since $s_\tau$ is bounded below.
In integrating $\xi_s=-d\rho$
at fixed $x$, both the coefficient of the
variation and the forcing divided by $h$ are
bounded by $K\rho$. Thus $\partial_\beta\xi=O(h)$
and $q=\rho/\mu_0$ gives the claimed bound.
Use \eqref{e:long-backward} and
\eqref{e:long-tilt} to return to the actual
speed and the entering labels. In particular
$\partial_\beta\xi_\infty=O(h)$ also in the
normalization of Theorem~\ref{t:angular-transfer},
where $x_c$ is held fixed.

Through $s_*$ we have $|\delta w(s)|\le C\Delta$
by \eqref{e:central-beam}. In the moving frame
the unit vector $u$ used in its proof has
components off the longitudinal axis of size
$O(h^2)$, including the mass component. Thus
$u_3=\sigma+O(h^4)$ and
$|\delta u_3|\le C h^2|\delta u|$. By the
estimates for $A,H_+$ in that proof,
$|\delta u|\le K\Delta$. Consequently
\[
   \delta x'=\sigma\delta q+O(h^2 Kq\Delta),
              \qquad |\delta\beta'|\le h^2 Kq\Delta .
\]
Using \eqref{e:central-curve-speed} on the joining
interval gives \eqref{e:central-curve-inverse}
up to $s_*$ by the scalar variation formula,
and likewise up to $s_0$ with the fixed threshold.

\smallskip\noindent\emph{Two final times.}
For the remaining interval with
$\Delta\le e^{-a_1/h^2}$ we can use the
comparison for the earlier of the two final
times. Indeed, for the centres $z,z'$ we have
\[
     |z-z'|\le C g_h^{-1}\Delta,\qquad
           |\delta s_f|\le e^{C\delta_{\rm w}\Lambda_*}|z-z'|
\]
by \eqref{e:central-list}, \eqref{e:central-separation}
and the proof of Lemma~\ref{l:central-spacing}.
Here $\delta_{\rm w}$ denotes the small width exponent
of \eqref{e:long-tube}. The variation of $\Pi$
is $o(1)$ as in the proof of
\eqref{e:central-base-change}. In the extra time
the second ray moves by at most
$e^{-(1-C\nu)\Pi}|\delta s_f|=o(h^2)\Delta$
by \eqref{e:central-beam-final}. At the earlier
time its distance to the first centre in the
scaled coordinates of \eqref{e:return-aperture}
is thus at most $e^{-a_1/(2h^2)}$. Here we take
the losses and $a$ as in
Proposition~\ref{p:central-distance}.

The proof of \eqref{e:central-beam-final} now
applies to both positions in the first region.
Indeed in the comparison with the characteristic
ends the second ray has $|b|\le e^{-a_1/(3h^2)}$
in the scaled transverse coordinates. This error
is still $o(\Delta_*)$ after integration by
\eqref{e:return-flat}. The lower bound on $H_+$
uses only the first ray, since both initial
covectors have size comparable to the larger
one. Thus integration of
\eqref{e:central-beam-cost} on the common part
costs $o(h^2)\Delta$ in the difference of
displacements. This proves
\eqref{e:central-curve-inverse}.

\smallskip\noindent\emph{Larger separations.}
Put $L=h^{-2}$. For one ray we claim
\begin{equation}\label{e:central-curve-end}
       x(s_0)=a_\sigma(z)+O(e^{-aL}),\qquad
                       |\partial_z a_\sigma|\le C h ,
\end{equation}
where $a_\sigma$ is the endpoint of incident
sign $\sigma$ on the centred segment at $s_0$
in the first fit, expressed in the entering
labels. More precisely, let $(\widetilde x,\widetilde
\beta)$ be the labels of that fit. Transform
$w_*(z)$ to these labels, find the end at the
same $\widetilde\beta$, and take $a_\sigma$ to
be its $x$ coordinate under the inverse change.
The change in the longitudinal coordinate alone
can be $O(h^5)$. The derivative bound follows from
\eqref{e:null-end} and \eqref{e:central-tangent}
by transporting the endpoint up to $s_0$ with
\eqref{e:central-curve-speed}, since both changes
of labels differ from the identity by $O(h^4)$
in $C^1$.

To see the precision in \eqref{e:central-curve-end},
use first the fit ending at $s_*$. Along the
ray from $s_0$ to $s_f$ the transverse labels
of the first fit vary by $O(e^{-3aL})$, by
\eqref{e:long-assume} and the estimates preceding
\eqref{e:central-base-change}. Keep $\widetilde x$
as longitudinal coordinate throughout, since the
straightening of \eqref{e:long-fit} preserves it.
In the later fit
we may therefore evaluate the longitudinal speed
at the central parameter, with error $O(e^{-2aL})$.
Until $s_*$ the ray follows this speed with sign
$\sigma$ to the same accuracy by
\eqref{e:long-backward} and \eqref{e:return-budget}.
Beyond $s_*$ use \eqref{e:return-flat-gap}.
In the Fermi frame the reference optical matrix
has only the longitudinal row. At the ray's
own position compare $U$ in
\eqref{e:central-beam-cost} with the vector
obtained from this matrix with zero mass
component. In units $|\pi(0)|=1$ their difference
costs $e^{-(1-C\nu)\Pi}$. Division by
the length of the reference vector costs at most
$C/\widehat q$ since $|\pi_x|\asymp1$ and the
frozen tilt is small. Multiplication by the
reference row cancels this loss. Returning to
the central parameter therefore leaves an error
$O(e^{-2aL})$ in the longitudinal velocity.

The invariant $\xi+\sigma\rho$ consequently
changes by $o(e^{-aL})$, since its $x$ derivative
is bounded. At $s_f$ its distance from the cone
centre is $o(e^{-aL})$ by
\eqref{e:return-differential} and its proof,
using also $|w_f-w_*|\le\bar h e^{C\nu\Pi}$.
At $s_0$ its $\widetilde x$ derivative is bounded below.
The change of fit there costs $O(e^{-2aL})$
by the comparison following \eqref{e:long-backward}
and the regular centring equation. Thus the errors
in both $\widetilde x$ and $\widetilde\beta$ are
$O(e^{-aL})$. Applying the inverse change proves
\eqref{e:central-curve-end}.

\subsection{A cone for the differences of position}

Assume \eqref{e:central-curve-graph}. We will
show for two distinct paths with a fixed binary
sequence as in Section~\ref{s:central-observers}
that
\begin{equation}\label{e:central-curve-cone}
           |\delta x|\le \sqrt h\,|\delta\zeta|,
         \qquad |\delta\eta|\le C g_h|\delta\zeta| .
\end{equation}
Here the comparisons begin at an observation
where the incident signs agree. Each ray has the
entry estimates of Theorem~\ref{t:central-beam}
there and at all subsequent observations.

For $\Delta>e^{-a_1 L}$ we obtain the stronger
bounds $O(h)$ and $O(h^{1/2-\rho_*})$ for the
two slopes. Indeed for $\Delta$ below the fixed
threshold use \eqref{e:central-curve-inverse} at
$s_0$ and \eqref{e:central-curve-end}. In the
transverse estimate use
$\widetilde\beta(w(s_0))=\widetilde\beta(w_*(z))
+O(e^{-aL})$ from Section~\ref{s:central-positions},
with $\widetilde\beta-\beta=O(h^4)$ in $C^1$.
This gives
\[
 \begin{aligned}
      |\delta x|&\le C h(|z-z'|+|\delta\beta|)+C h^2\Delta,\\
      |\delta\beta-\delta\beta_*|&\le
                       C h^2\Delta+C h^4|z-z'| .
 \end{aligned}
\]
Above the fixed threshold these bounds follow
directly from \eqref{e:null-conclusion} and
\eqref{e:null-end}, including the mass estimate
after \eqref{e:central-first-end}. Since
$\Delta\le2|\delta w|$, we have
$\Delta\le C|z-z'|$ and the asserted slopes
follow from \eqref{e:central-tangent}. In particular
two paths continuing into the same box must
have $\Delta\le e^{-a_1 L}$.

\smallskip\noindent\emph{Propagation of the graph.}
For these smaller differences
\eqref{e:central-curve-inverse} gives
$|\delta w_f|\asymp\Delta$. If the next box is
the same then \eqref{e:central-curve-graph}
holds again. In fact
\[
    \max|\bar\pi|\ge c h\bar h\max|\pi|,\qquad
    \frac{|\delta\bar\pi|}{\max|\pi|}\le
     \bar h e^{C\nu\Pi}\Delta,\qquad
    \Delta\le \bar h e^{C\nu\Pi}|\delta\bar w| .
\]
The first estimate uses $|Z^x|\asymp h$ and
\eqref{e:axis-slope-gain} in the proof of
\eqref{e:null-next}. The others follow from
the chart bounds in the proof of
\eqref{e:central-same}. Thus the comparison
can proceed to the first different choice of
centres.

\smallskip\noindent\emph{The two transverse columns.}
We need the following sizes in the entering
labels,
\begin{equation}\label{e:central-curve-columns}
 \begin{aligned}
    |E_1^\beta|&\le C g_h^2,&
              |E_1^x|&\le C\sqrt h\,g_h^2,\\
    |E_2^\eta|&\le C h^{1/2-\rho_*},&
              |E_2^x|&\le C h,\qquad |E_2|=1 .
 \end{aligned}
\end{equation}
For $E_2$ use the tangent estimate as in
\eqref{e:central-project-length}. For $E_1$
use the coordinates $(\xi_\infty,y)$ of
Section~\ref{s:axis-slope}. Write $b_1$ for
the longitudinal coefficient $b$ of
\eqref{e:axis-slope-variation}. Then
$|Z^y|\le C h/|b_1|$. By the real and imaginary
part estimates in the proof of
\eqref{e:axis-slope-gain}, writing $\xi=\xi_\infty$,
\[
 \partial_\xi=A Z+B E_1,\qquad
          |A|\asymp h^{-1},\qquad
          |B|\asymp\log(1/h)/|b_1| .
\]
This gives $|E_1^y|\le C g_h^2$. Since
$|E_1 P_1|=1$, $|\partial_\xi P_1|\asymp h^{-1}$
and $|\partial_y P_1|\le C h^{-1/2}$, it also
gives $|E_1^\xi|\le C\sqrt h\,g_h^2$.
Use $\partial_\beta\xi_\infty=O(h)$ from
\eqref{e:central-curve-speed}, $\partial_x\xi_\infty
\asymp1$ and the small change of transverse labels
to obtain \eqref{e:central-curve-columns}.

\smallskip\noindent\emph{The signed longitudinal displacement.}
For distinct centres we compare the displacements
using the final trace rate to normalize the
optical vectors. With the Fermi rows $D_i^f$ of
Lemma~\ref{l:central-spacing} and $\kappa^f$ in
the same units put
\[
    J_i=D_i^f/\kappa^f,\qquad
    R^4=\frac1{4\pi^2}\sum_i H_*(J_i,J_i),\qquad
    U=\frac{\sum_i J_i^x J_i}{\sqrt{\sum_i(J_i^x)^2}},
\]
where $H_*=\partial^2\cJ(s_*,w_*)$. The two
expressions for $R,U$ are invariant under rotation
and change of lapse. In the next observation
the rate at the centre is $1+O(e^{-(1-C\nu)\Pi})$
by \eqref{e:return-differential} and
\eqref{e:return-new-fields}. Consequently
\[
 \frac Rr=1+O(e^{-(1-C\nu)\Pi}),\qquad
       U=\sgn(Z^x)\bar h^3 Z+O(e^{-(2-C\nu)\Pi}).
\]
For the first use the proof of \eqref{e:central-spacing}
with this rate. For the second use
\eqref{e:return-small-rows} and $|Z^x|\asymp h$.
In the original units $\kappa^f\asymp1$ and
$|\partial_z\kappa^f|\le e^{C\nu\Pi}$ by
\eqref{e:return-original}, the evolution equations
and the bound on $\partial_z s_f$ in that proof.
It follows as there that
\[
      |\partial_z\log R|\le e^{C\nu\Pi},\qquad
                    |\partial_z U|\le e^{-(1-C\nu)\Pi}.
\]

At the next observation we have
$\bar x=-\sigma\sgn(Z^x)3^{1/3}+O(\bar h)$
by \eqref{e:null-next}, \eqref{e:null-conclusion}
and \eqref{e:central-graph}, since
$|\bar\lambda|\le C\bar h$ and
$|\Re\bar p_2|\le1$. Thus the chart gives
\begin{equation}\label{e:central-curve-shift}
 \begin{aligned}
   w_f&=w_*(z)+F_\sigma(z)+
           r(\bar\eta E_1+\bar\zeta E_2)
                         +O(\bar h^2 e^{C\nu\Pi}),\\
   F_\sigma&=-\sigma 3^{1/3} R^{-4/3}U,\qquad
           |\partial_z F_\sigma|\le e^{-(1/3-C\nu)\Pi}.
 \end{aligned}
\end{equation}
In particular the longitudinal term can be
subtracted between observations without choosing
continuous orientations for the axes.

Let $d=|z-z'|$ at the first different choice and
suppose $\Delta\le e^{-a_1 L}$. Since
$d\ge(b+g_h)(r(z)+r(z'))$ and
$|\bar\zeta|\le b+C\bar h^2$,
\eqref{e:central-curve-shift} gives
\[
      |\delta\zeta_f|\ge c g_h d,\qquad
      |\delta\eta_f|\le C g_h^2 d,\qquad
      |\delta x_f|\le C\sqrt h\, g_h^2 d .
\]
Indeed the most the two $E_2$ terms can remove
from $d$ is $(b+o(g_h))(r(z)+r(z'))$. The other
bounds use \eqref{e:central-curve-columns} and
\eqref{e:central-tangent}. As $\Delta\asymp
|\delta w_f|\le C d$, \eqref{e:central-curve-inverse}
gives \eqref{e:central-curve-cone}.

Finally suppose the two paths take the same box
and \eqref{e:central-curve-cone} holds there.
In the differential of the chart used for
\eqref{e:central-same}, the longitudinal term
$\bar h Z\delta\bar x$ has size at most
$C h r|\delta\bar\zeta|$. The $E_1$ term has
the same bound up to a fixed factor since
$g_{\bar h}\le C h$. Thus
\[
          \delta w_f=r E_2\delta\bar\zeta+
                                  O(h r|\delta\bar\zeta|).
\]
By \eqref{e:central-curve-inverse} and
\eqref{e:central-curve-columns} the slopes at
entry are $O(h)$ and $O(h^{1/2-\rho_*})$.
This preserves \eqref{e:central-curve-cone}
with room and completes the backward induction.

\subsection{Arcs on the initial surface}

\begin{proof}[Proof of Theorem~\ref{t:central-curves}]
Fix either prescription for the launch and a
binary sequence as in Section~\ref{s:central-observers}.
Give the paths the probability of
Section~\ref{s:central-positions} with the enlarged
spacing above. At each stage the incident sign
is determined by the initial choice of launch
region and the finite sequence of boxes by
\eqref{e:null-next} and its first step versions.
Thus for each launch region the paths seeing
infinitely many favourable ends form a Borel
set. The two sets cover all paths. In one of
them take a compact subset of positive probability.
Here one uses the topology of agreement on
finite initial strings.

Take all launches in this region through these
paths. They form a compact set. Indeed, in a
convergent sequence of paths each finite part
is eventually fixed, and the rays reach compact
interior subboxes there by \eqref{e:null-conclusion}
and the corresponding estimates on the first step.
The strict retreat and compactness argument in
Section~\ref{s:central-normal} therefore apply
on each finite part. Every path has a launch by
the construction for the prescribed velocity or
energy. These launch points have positive length
by Proposition~\ref{p:central-length}, as in the
proof of Theorem~\ref{t:central-observers}.
For different binary sequences the sets still
have positive distance by the same proof.

By Proposition~\ref{p:launch-graph} position
in the second box gives coordinates satisfying
\eqref{e:central-curve-graph}. On a compact
neighbourhood of the image the inverse has
bounded derivative, so the image has positive
length. In these
coordinates \eqref{e:central-curve-cone} places the
set on a Lipschitz graph over $\zeta$. Indeed two
launches through the same path agree here, since
at every further step the bound
$\Delta\le\bar h e^{C\nu\Pi}|\delta\bar w|$
contracts the position difference on pulling it
back. The projection on $\zeta$ thus has positive
Lebesgue measure.

For completeness, extend the graph function by
linear interpolation across gaps. On a compact
subset of the projection of positive measure its
derivative exists, is continuous and the difference
quotients converge uniformly to it as the increment
tends to zero, by almost everywhere differentiability
and Lusin's and Egorov's theorems. Interpolate
the values and derivatives on the complementary
intervals by cubics. On a gap of length $l$ the
derivative of the cubic differs from the derivative
at its left endpoint by at most a constant times
the largest difference between the endpoint
derivatives and the secant slope. This tends uniformly to zero
with $l$, giving a $C^1$ graph. We can restrict
to a short interval retaining positive measure
so that this graph stays inside the coordinate
neighbourhood. Pulling back to the initial surface
gives the required regular arc and compact set.
\end{proof}
\subsection{The transverse direction at launch}

In the first box the twist of the initial frame
and the shear of the Killing coordinates in the
fit contribute at the same order to the angle in
\eqref{e:launch-angle}. The latter contribution
can be found by looking at spectral distances of
order $1/h$. Put
\[
       a=\left(\frac4\pi\int_0^{3^{1/3}}
                   x\arccos(x^3/3)\,\dd x\right)^{1/2}.
\]
In particular $0<a<3^{1/3}$.

\begin{proposition}\label{p:launch-slope}
Use the first box of Section~\ref{s:launch-directions},
with $\varphi=0$, $p_2=i$. Uniformly along the
first curves of central minima with
$\beta_*=(\eta_*,\zeta_*)$, $\eta_0\le\eta_*\le2\eta_0$,
for both incident signs,
\begin{equation}\label{e:launch-slope}
       \sqrt h\,m_\sigma
          =-2\eta_*(\sigma 3^{1/3}+a)+o(1).
\end{equation}
Thus $|m_\sigma|\asymp h^{-1/2}$ and
$\sgn m_\sigma=-\sigma$.
\end{proposition}

\begin{proof}
Let $Q_\infty$ be the limit in \eqref{e:central-Q}
for the fit at the common section. We first have
\begin{equation}\label{e:launch-twist}
      \frac{Z^\zeta}{Z^\eta}
            =-b_0(x_c,\beta_*)-h^3 Q_\infty+o(h^{5/2}).
\end{equation}
Indeed the first straightening costs $O(h^{198})$
in these labels since $D_3=h^2\partial_x+O(h^{200})$.
The tilt up to the first fit costs $O(h^{100})$
by the proof of Proposition~\ref{p:central-transport},
and the subsequent change is exponentially small.
These bounds include first derivatives. By
\eqref{e:angular-early} at $x_c$ the rows $L_A,L_B$
equal the transverse components of the first
two entering optical vectors divided by the lapse, up to
$O(h^{120})$ in the straightened labels.
Thus in parameter coordinates these rows are,
up to a common factor comparable to one,
\[
       d_1(0,1),\qquad d_2(1,-b_0(x_c,\beta_*))
\]
with errors $O(h^{90})$ by the launch formulas.
Use $L_B-Q_\infty L_A$ in \eqref{e:angular-output},
with $Q_\infty=O(1/h)$ and $d_1/d_2=h^3$. After
division by $d_2=h^{117/2}$ even the $O(h^{70})$
error in that equation is $O(h^{11})$.
In returning to the original labels the longitudinal
component divided by $d_2$ costs at most
$C h^{-3/2-\rho_*}$ by \eqref{e:axis-slope-variation},
so its contribution to the transverse components
is negligible. This proves \eqref{e:launch-twist}.
By \eqref{e:central-entry-chart},
\[
          b_0=L U_b=2h^{5/2}x\eta+o(h^{5/2}),
\]
since $y=h x+O(Lh^{3/2})$ in that chart.
As $x_c=O(h^{1/3})$, it remains to prove
$\sqrt h\,Q_\infty=2a\eta_*+o(1)$.

\smallskip\noindent\emph{The coefficient at infinity.}
Use $\Gamma,M$ of \eqref{e:central-infinity} in
the rotated axes of \eqref{e:central-lax}.
Here the constant rotation is through $\pi/2$
modulo $\pi$, since $V+iW=-2P_0+O(h^{3-\rho_*})$
and $\varphi=0$. Undoing it gives $-M_{12}$ in
position $21$. Also the spectral parameter in
\eqref{e:widom-G} is $2w/\rho(x_c)$, by the
normalization of the area at $x_c$ and the
argument $w+2x$ in the spatial generator there.
Thus \eqref{e:central-Q} and \eqref{e:small-angle-time}
give
\[
               Q_\infty=2M_{12}/\rho(x_c),
                    \qquad \rho(x_c)=1+o(1).
\]

Set $v=hw$ and write $\mathcal D=D(e^{H(w)})$
with $H$ from \eqref{e:central-scalar}.
For $v$ on compact sets away from zero,
\[
                    H(v/h)=a^2/(2v)+o(1).
\]
Indeed by \eqref{e:central-comparison} the limit
of $-h\int\phi/\pi$ is that for $\phi_0$. Integrate
first in the positive spectral variable $s$ in
the comparison integral. The weight
$(1-(s+\xi_0)^2)^{-1/2}$ integrates to
$\arccos\xi_0$ for $\xi_0<1$, giving the formula
by evenness and dominated convergence.

Keep $R_0$ large and fixed as in
\eqref{e:central-small}. In the right and left
halves of $|v|<R_0$ put, respectively,
\[
        X_R=U(b_R)C_R,\qquad X_L=L(b_L)C_L .
\]
Use $X=I$ outside the disk. For fixed $v\ne0$,
on the corresponding sides,
\begin{equation}\label{e:launch-outer}
 \begin{aligned}
     X_R&=I+\sqrt h\,\frac{\eta_*}{v}
                  \int_0^2 e^{-x^2/v}\,\dd x\, e_{12}
                      +o(\sqrt h),\\
     X_L&=I+O(\sqrt h),\qquad (X_L)_{12}=o(\sqrt h),
 \end{aligned}
\end{equation}
where $e_{12}$ is the matrix unit. Indeed the
generator in \eqref{e:central-lax} is
\[
           \frac{x\sigma_3+\sqrt h\,\eta_*\sigma_1}{v}
                      +O_v(h^{1-\rho_*})
\]
uniformly in $x$. Thus $C_R,C_L=I+O_v(h^{2/3})$.
In $G_R$ divide on the left by the diagonal
propagator from $\sqrt h$. The upper entry
of the perturbation acquires the factor
$e^{-(x^2-h)/v}$. Integrating once gives the
stated term in $b_R=(G_R)_{12}/(G_R)_{11}$,
and the calculation for $G_L$ only requires
$b_L=O_v(\sqrt h)$. The estimates are uniform
on the circle.

\smallskip\noindent\emph{Integration over the right half disk.}
Take $Y(v)=\Gamma(v/h) X^{-1}\mathcal D^{-1}$, extending
the diagonal change of \eqref{e:central-small}
also to the exterior. Orient the circle positively
and the imaginary diameter downwards, taking the
plus side on the left of each oriented arc.
In $Y_+=Y_-(I+E)$ the jumps on these arcs are
respectively
\[
      \mathcal D X^{-1}\mathcal D^{-1},\qquad
      \mathcal D X_L X_R^{-1}\mathcal D^{-1}.
\]
On the circle $E=O(\sqrt h)$ by \eqref{e:launch-outer}
and boundedness of $H$ there. On both diameters
we have the same jumps as in \eqref{e:central-small},
with support of length $O(h)$ in $v$ on the real
one. Thus $\|E\|_\infty$ is small enough for
absorption with the same choices of constants.

On the imaginary diameter $|E|\le C y^{-1/2}$
for $2\le y=|\Im w|\le R_0/h$. To see this,
use $|d(z)|\gtrsim y$ in \eqref{e:central-lax}.
The integrated error is
$O(h^{1-\rho_*}+h^{1/2-\rho_*}/y)=O(y^{-1/2})$.
Up to $|x|=\min(2,\sqrt{hy})$ the diagonal
has bounded absolute integral and the other
entry costs $O(y^{-1/2})$. Beyond this point
the diagonalizing angle and its total variation
are $O(y^{-1/2})$ since
$D_1/D_3=\sqrt h\,\eta_*/x+hx$.
The divided propagator estimate in the proof of
\eqref{e:central-gauss} gives this bound on
$b_R,b_L$. The middle transfer $C_L C_R^{-1}$
differs from the identity by $O(1/y)$ by direct
integration on $|x|\le\sqrt h$. Use now
\eqref{e:central-sign}.

Consequently in $v$ units
$\|E\|_2^2=O(h\log(1/h))$. The Cauchy estimate
of Section~\ref{s:central-gap} gives
$\|Y_--I\|_2\le C\|E\|_2$. The exterior diagonal
factor leaves the off-diagonal coefficient
unchanged, so the jump difference $Y_- E$ gives
\[
      h M_{12}=-\frac1{2\pi i}\int E_{12}\,\dd v
                              +O(h\log(1/h)).
\]
On the imaginary diameter $E/\sqrt h$ is dominated
by $C|v|^{-1/2}$. The real diameter contributes
$O(h)$ and the left semicircle $o(\sqrt h)$ to
the integral. On the boundary of the right half
disk $\Omega$, \eqref{e:launch-outer} gives the
same leading term from $-e^{2H}b_R$ on both arcs.
By dominated convergence, taking a subsequence
with $\eta_*$ convergent if necessary,
\[
     \sqrt h\,M_{12}=\frac{\eta_*}{2\pi i}
          \int_{\partial\Omega}
             \left(\int_0^2 e^{(a^2-x^2)/v}\,\dd x\right)
                        \frac{\dd v}{v}+o(1).
\]
Truncate the diameter at $|v|=\delta$ before
interchanging integrals. For $x<a$ close by
the small semicircle on the left, enclosing the
residue one. For $x>a$ close on the right,
excluding zero. Each added integral is bounded
in modulus by $\pi$ and tends to zero for
$x\ne a$ by exponential decay off the endpoints.
Dominated convergence gives
$\sqrt h\,M_{12}=a\eta_*+o(1)$, as required.
\end{proof}
\section{Common launch points for all speeds}
\label{s:central-volume}

A geodesic launched orthogonally to the initial
surface acquires a longitudinal momentum from
the lapse gradient before it reaches the reversal.
We shall keep this momentum nearly fixed even
for a ray launched at the speed of light. To
reach a sphere of velocities of arbitrarily small
radius, we will move the centre of a sufficiently
late observation along its curve of minima.

\begin{theorem}\label{t:central-volume}
Use the open set of Theorem~\ref{t:launch-directions}
with sufficiently small initial scale. For each
datum there is a set $S$ of launch points for the
observers starting at rest in
Theorem~\ref{t:central-observers}. It contains
a continuum of compact sets at pairwise positive
distance, each of positive length on an embedded
$C^1$ arc. There is a relatively open set
$\mathcal O\subset\TT^3\times(0,1]$ containing
\begin{equation}\label{e:all-speeds}
        \{(w,r):0<r\le1,\quad \dist_\gamma(w,S)<c r\}
\end{equation}
for a uniform $c>0$. At every $(w,r)\in\mathcal O$
a Cantor set of initial directions $v$,
$|v|_\gamma=1$, give geodesics from $w$ with
tangent $n+r v$ having the infinite passages
and curvature limits of
Theorem~\ref{t:central-observers} at a finite
future affine endpoint.
\end{theorem}

The proof uses three freedoms. At launch the
longitudinal velocity and one transverse
component control two coordinates at the next
observation. A change of centre is available
at every step to adjust the third coordinate.

\subsection{Keeping a prescribed coordinate}

Write
\[
  \mathcal B=\{|x|\le7/4,\ |\beta|_\infty\le2/3\},
                  \qquad x_\sigma^0=-\sigma 3^{1/3}.
\]
On this inner box at some observation take a
$C^1$ graph of covectors satisfying
\eqref{e:null-sign} with sign $\sigma$,
$\mu N_0\le h^{10}|\pi_x|$ and
\begin{equation}\label{e:fixed-coordinate-graph}
                      \|{\rm d}\pi\|\le|\pi| .
\end{equation}
Here and below use a fixed mass and the Euclidean
norms of the labels. On the graph we wish to
prescribe the value of a $C^1$ function $F$.
It suffices that $F$ be defined in the part
$|x-x_\sigma^0|\le h^{3/4}$ of the box.
Suppose there that
\begin{equation}\label{e:fixed-coordinate-cone}
  F_\zeta\ne0,\qquad
  |F_x/F_\zeta|\le h^{-1/2},\qquad
                      |F_\eta/F_\zeta|\le 1/50 .
\end{equation}
An admissible value is any value assumed at
\begin{equation}\label{e:fixed-coordinate-centre}
    |x-x_\sigma^0|\le h^{3/4},\qquad
                |\eta|\le1/2,\qquad |\zeta|\le1/16 .
\end{equation}

\begin{proposition}\label{p:fixed-coordinate}
For each admissible value there is a Cantor
set of points of this level in $\mathcal B$
giving observers through infinitely many central
observations. The sign and the mass conditions
continue to hold from step to step, with sign
given by \eqref{e:null-next}.
\end{proposition}

\begin{proof}
Use the two curves of minima as in
Section~\ref{s:central-observers}, allowing all
$|z|\le1/4$ on each. First take any one of
these centres. The position map from the graph
has a unique inverse on the whole next inner
box. To see existence, at zero mass interpolate
from $\sigma\,\dd x$ to the given covectors
and then increase the mass to $\mu$. The degree
has modulus one by Section~\ref{s:null-returns}.
Indeed during the deformation all preimages
satisfy \eqref{e:null-conclusion}, by the mass
estimate \eqref{e:central-mass} as used after
\eqref{e:central-first-end}. In particular they
have
\begin{equation}\label{e:fixed-coordinate-position}
    x=x_\sigma^0+O(h),\qquad
    \beta=(\eta_*(z),z)+O(h^2)
\end{equation}
by \eqref{e:central-graph}. This gives compactness
in the interior of $\mathcal B$ with the same
strict margins on the evolution as in the degree
argument there.

At the given graph the differential taking
position to $w_f$ before the change of labels has
the form
\begin{equation}\label{e:fixed-coordinate-diff}
      \delta x_f=\ell\,\delta x+O(h|\delta w|),
      \qquad \delta\beta_f=\delta\beta+O(h^2|\delta w|),
                         \qquad \ell\asymp1 .
\end{equation}
This is \eqref{e:central-curve-inverse} for
infinitesimal differences at a single centre.
One can also differentiate the position equations
there directly, using \eqref{e:fixed-coordinate-graph}
for the initial variations. Thus all preimages
are regular with the same orientation. This proves
uniqueness and gives a $C^1$ inverse. Moreover
\begin{equation}\label{e:fixed-coordinate-inverse}
             |\delta w|\le\bar h^{1/2}|\delta\bar w|
\end{equation}
by the chart estimate of
Section~\ref{s:central-positions}. The resulting
covectors satisfy \eqref{e:fixed-coordinate-graph}
again by the calculation after
\eqref{e:central-curve-cone}, using
\eqref{e:null-next} for their signs and
\eqref{e:null-affine} for the lapse.

Thus the inverse uses only the stated part of
the box by \eqref{e:fixed-coordinate-position}.
Let $\bar F$ be $F$ composed with this inverse.
To check \eqref{e:fixed-coordinate-cone} for
$\bar F$, first differentiate in the old terminal
labels $w_f$. By \eqref{e:fixed-coordinate-diff}
we have
\[
   \frac{\delta F}{F_\zeta}
      =O(h^{-1/2})\delta x_f+O(1)\delta\eta_f
                              +(1+O(\sqrt h))\delta\zeta_f .
\]
Now use the three columns of the chart. Before
multiplication by $\bar h,\bar h^{3/2},\bar h^{3/2}$
they are $Z,E_1,E_2$ up to errors
$O(\bar h e^{C\nu\Pi})$. By \eqref{e:axis-direction}
and \eqref{e:central-curve-columns} the three
values of this last linear form on these columns
before scaling are respectively
\[
      O(\sqrt h),\qquad
       O(1/\log(1/h)),\qquad \pm1+o(1).
\]
This proves the cone bound on the entire next box.

We now choose $z$ on either curve. Use the
following point on the final section in the old
labels,
\[
                w_f^0(z)=w_*(z)+F_\sigma(z),
\]
where $F_\sigma$ is the signed displacement of
\eqref{e:central-curve-shift}. This point is
continuous in $z$ and lies in
\eqref{e:fixed-coordinate-centre} for the next
observation, with its new sign. Indeed the image
of $(x_{\bar\sigma}^0,0,0)$ differs from it by
$O(\bar h^2 e^{C\nu\Pi})$ by the calculation of
\eqref{e:central-curve-shift}. Applying the inverse
chart gives errors $O(\bar h e^{C\nu\Pi})$ in
$\bar x$ and $O(\bar h^{1/2} e^{C\nu\Pi})$
in $\bar\beta$. The point is thus well inside
the chart.

The unique preimage of $w_f^0(z)$ varies
continuously. In fact the final time varies
continuously by Lemma~\ref{l:central-spacing}
and its proof, and we have local inversion in
the original labels by \eqref{e:fixed-coordinate-diff}
and the interior margins along the ray.
At $z=\pm1/4$ the two preimages give values of
$F$ on opposite sides of the prescribed one.
To see this, join a point of
\eqref{e:fixed-coordinate-centre} giving that value
to either preimage by a straight segment.
By \eqref{e:fixed-coordinate-position} the change
of $\zeta$ has modulus at least $1/6$, while
\[
           h^{-1/2}|\delta x|+|\delta\eta|/50
                          \le O(h^{1/4})+2/50 .
\]
The derivative along the segment therefore has
the sign of $F_\zeta\delta\zeta$ throughout.
At an intermediate $z$ the value agrees exactly.
It is then admissible for $\bar F$.

Repeat with both choices at each observation.
The two compact preimages are disjoint by the
gap between the $\eta$ intervals in
\eqref{e:fixed-coordinate-position}. Their
iterated preimages have diameters tending to
zero by \eqref{e:fixed-coordinate-inverse}.
Each infinite binary choice thus determines a
point of the level, since the nested compact
sets all meet the level. This gives a continuous
injection of the binary sequence space and
proves the assertion.
\end{proof}

\subsection{The first direction after the impulse}

Use the initial frame $e^0$ and the chart
\eqref{e:central-entry-chart} of
Section~\ref{s:launch-directions}. We prove
the inclusion of \eqref{e:all-speeds} in $\mathcal O$
with label distance and constant $c_0 d_1/2$,
where $d_1=h^{123/2}$, $d_2=h^{117/2}$ at the
first observation. A further fixed change in
the constant suffices for the physical distance,
since the chart has fixed interior margins at
this scale.

Start with a central minimum with $\eta>0$
at $z=\zeta_*=0$. We can use either incident
sign $\sigma$ by Proposition~\ref{p:launch-slope}.
Take $\sigma=-1$ and use
$W(z)=w_*(z)+F_\sigma(z)$ of
\eqref{e:central-curve-shift}. By
Proposition~\ref{p:launch-graph} there is
a unique launch $w^\circ$ at rest on this side
reaching $W(0)$. This is an interior point of
the next box as in the proof of
Proposition~\ref{p:fixed-coordinate}.

Use $T=A_0\log(1/h)$ with $A_0\ge120$.
On this normal ray let
\[
        p=|\pi_x(T)|\asymp h^{7/2},\qquad
            \lambda=h^2p\asymp h^{11/2}
\]
by \eqref{e:central-deflected}. The parameter
$a$ below specifies the longitudinal momentum
at $T$. We use the initial transverse components
and the mass as independent variables. Thus
\begin{equation}\label{e:launch-variables}
 \begin{gathered}
       h^2\pi_x(T)=\sigma\lambda e^a,\qquad
       D\pi(0)=N(b_1,b_2,b_3)^t,\\
       b=(b_1,b_2,\mu),\qquad
           |a|\le1,\quad 1/2\le |b|\le 2 .
 \end{gathered}
\end{equation}
Take $|w_0-w^\circ|\le h^2$ at launch.
We claim that these conditions determine
$b_3$ uniquely in $[-1/10,1/10]$, with
\begin{equation}\label{e:launch-third}
       |b_3|+|{\rm d}_{w_0,a,b} b_3|\le K h,\qquad
                              K=C(1+T)^C .
\end{equation}
Here and below $K$ may increase from line to line.

On $[0,T]$ the bound $|\pi(t)-\pi(0)|\le K h^{-1/2}$
of Section~\ref{s:launch-directions} uses
only the upper bounds in \eqref{e:launch-cone},
with $r$ replaced by a constant. This gives
opposite signs of the error in \eqref{e:launch-variables}
at the two endpoints and $|b_3|\le K h^{3/2}$
at all solutions, since initially
$h^2\pi_x=N b_3+O_{C^1}(h^{100})$.
In the moving frame write
\[
   \rho=e^{-t},\quad X=D_3\pi,\quad
   A=\rho^{-1}(D_1\pi,D_2\pi,\mu N),\quad
   U=(D\pi,\mu N),\quad H=|U| .
\]
At a solution
\begin{equation}\label{e:slow-ray}
 \begin{gathered}
   A=b+O(Kh),\qquad
   X=\sigma\lambda e^a+O(Kh^{3/2}(\rho+\lambda)),\qquad
                              H\asymp\rho+\lambda .
 \end{gathered}
\end{equation}

In fact, at fixed spatial labels, through two
derivatives,
\[
  D_\perp(t)/\rho=(I+O(Kh))D_\perp(0),\qquad
  N/\rho=1+O(Kh)
\]
by the common evolution of the two short rows
in \eqref{e:slab-first} and the proof of
\eqref{e:central-deflect}. The displacement
$O(h^2 T)$ costs at most $K h^{3/2}$ in $A$
since $|\partial_w D_\perp(0)\pi(0)|\le C h^{-1/2}$
by the initial rows. The change in $\pi$ costs
$K d_2 h^{-1/2}$. For the third row,
$D_3^x=h^2(1+O(Kh^2))$ and $D_3^\beta=O(h^{110})$
through two derivatives as in
Proposition~\ref{p:launch-graph}. Hence
\[
  |(h^2\pi_x)'|\le K\big(h^4|h^2\pi_x|
                        +h^{3/2}\rho+h^{48}\big).
\]
Integrate backwards from $T$ and use
$|\pi_\beta|\le C/d_1$ to obtain \eqref{e:slow-ray}.

First vary $w_0,b,b_3$ freely in a unit
direction at a solution, writing $J=\delta w$,
$P=\delta\pi$ and $P_0=P(0)$. We have
\[
     \sup |P-P_0|\le K h^{-1},\qquad
                       \sup H|J|\le K .
\]
Indeed, at fixed covector,
$|\partial_w^i U|\le K h^{-1/2}H$ for $i=1,2$
by the same row bounds and $|h^2\pi_x|\le C H$.
Also $|P_0|\le C/d_1$ and
$|D P_0|+|(\partial_w D)P_0|\le K h^{-1/2}$
by inversion at launch. Thus $H_{ww}$ and
$H_{w\pi}$ cost $K h^{-1}H$ and $K h^{3/2}$
respectively. The mixed Hessian applied to
$(P_0,\delta\mu)$ costs at most $K h^{-1}$.
With $B=\sup|P-P_0|$ and $M=\sup H|J|$, the
variational equations give
\[
 B\le K(h^{-1}(1+M)+h^{3/2}B),\qquad
 M\le K(1+h^{3/2}M+h^4 B).
\]

For the second inequality use
$H(t)\le C H(l)$ for $l\le t$ and
\[
 |\delta H_\pi-H_{\pi w}J|
       \le C h^2(|D P|+N|\delta\mu|)/H .
\]
Absorption proves the estimates. In particular
$\delta(h^2\pi_x(T))=N(0,w_0)\delta b_3+O(Kh)$.
Every solution is a positive crossing as $b_3$
increases. This proves uniqueness and
\eqref{e:launch-third}.

Now vary $w_0,a,b$ in a unit direction,
imposing \eqref{e:launch-variables}. We show
\begin{equation}\label{e:launch-variation}
 \begin{aligned}
    J-J(0)&=O(Kh^{3/2}),\\
    \delta X&=\sigma\lambda e^a\delta a+O(Kh H),&
                    \delta A&=\delta b+O(Kh).
 \end{aligned}
\end{equation}
Set $L=\sup(|J|+h^2|P_x|/H)$. The bounds
on $P-P_0$ and the damped rows give
$|\delta U|/H\le K h^{-1/2}(1+L)$.
Differentiating the velocity and force gives
\[
      |J'|\le K h^{3/2}(1+L),\qquad
             h^2|P'|\le K h H(1+L).
\]
For the latter use also
$|\delta(\partial_w U)|\le K h^{-1/2}H(1+L)$
from the differentiated rows. Integrate the
first inequality forwards and the $x$ component
of the second backwards from the prescribed
value at $T$. This gives $L\le C+K h(1+L)$
and the first two bounds in \eqref{e:launch-variation}.
For $\delta A$, compare the initial rows
acting on $\pi(0)$ at $w(t)$ and at $w_0$.
The difference after variation costs at most
\[
    K h^{-1/2}(|w(t)-w_0|+|J-J(0)|)\le K h .
\]
Use $D_\perp(t)/\rho$ as above and
$d_2 |P-P_0|\le Kd_2 h^{-1}$ to conclude.

\subsection{The displacement in three directions}

Write $\zeta'=\zeta+b_0(w^\circ)\eta$ and put
\[
           [w]=\big(x/h^2,\eta/d_2,\zeta'/d_1\big).
\]
Use variations satisfying
$|\delta w_0|\le h^2$ and $|\delta a|+|\delta b|\le1$.
We claim
\begin{equation}\label{e:launch-displacement}
      [J(T)-J(0)]=
        \left(\sigma\delta(a-\log|b|),
           \delta\frac{b_2}{|b|},\delta\frac{b_1}{|b|}\right)+o(1).
\end{equation}
In these units the $\eta,\zeta'$ columns of
$D_\perp(t)/\rho$ are $(0,1)^t,(1,0)^t$
up to $O(Kh)$ also under variation. In the
last column the cost of freezing $b_0$ is
bounded by $K h^{-1/2}(|w-w^\circ|+|J|)\le K h$,
using \eqref{e:launch-variation}. Thus in
integrating the variation of $w'=D^tD\pi/H$
we need only differentiate
\[
       \int_0^T
      \frac{(\sigma\lambda e^a,\rho^2 b_2,\rho^2 b_1)}
             {\sqrt{\lambda^2 e^{2a}+\rho^2|b|^2}}\,
      \dd t
\]
by \eqref{e:slow-ray} and \eqref{e:launch-variation},
with error at most $K h$. The first integral
is $\sigma$ times the change of
$\arsinh(\lambda e^{a+t}/|b|)$ and the other
two use
\[
       \int_{e^{-T}}^1 \frac{\rho\,\dd\rho}
                 {\sqrt{\lambda^2 e^{2a}+\rho^2|b|^2}}
                         = |b|^{-1}+o_{C^1}(1).
\]
This proves \eqref{e:launch-displacement}.

We use two families near $w^\circ$, with
$|z|\le 10d_1$. In the first let
\begin{equation}\label{e:slow-small}
   \mu=1,\quad |a|+|b_1|+|b_2|\le h^{90},\qquad
                    |w_0-w^\circ|\le d_1 h^{90}.
\end{equation}
In the second let
\begin{equation}\label{e:slow-sphere}
 \begin{gathered}
   r=\sin\alpha,\quad \mu=\cos\alpha,\quad
                  0<\alpha\le\pi/2,\qquad
   |a|,|b_2|\le r/4,\qquad |w_0-w^\circ|\le d_1 r,\\
            b_1=\pm\sqrt{r^2-b_2^2-b_3^2}.
 \end{gathered}
\end{equation}
The sign is chosen so that
$\sigma Z^x Z^\eta m_\sigma b_1>0$. Here
$\sgn(Z^x Z^\eta)$ is constant along the
curve by the continuous quotient of optical rows
in the proof of \eqref{e:launch-angle} and
\eqref{e:axis-direction}. For $|b_1|$ between
$r/2$ and $r$, \eqref{e:launch-third} gives
$|b_3|\le K h r$ since $b_3=0$ on the
normal ray at $w^\circ$. Interpolate to that
ray with the transverse entries proportional
to $\sin\alpha$. Thus the last equation of
\eqref{e:slow-sphere} determines $b_1$ uniquely
in this range by contraction, and its derivatives
in $w_0,a,b_2,\alpha$ are bounded. In particular,
on the sphere,
\[
       |b|^2=1-b_3^2=1+O_{C^1}(Kh^2).
\]

For either family and every ray arriving in
the second box, in the old terminal labels
\begin{equation}\label{e:slow-transport}
 \begin{aligned}
  \sigma\sgn(Z^x)\,\pi^f(Z)&\gtrsim hp,\qquad
                |\delta\pi^f|/p\le h^{-C},\\
         J_f^x&=\ell J^x(T)+O(|J^\beta(T)|+h^9),\qquad
                          \ell\asymp1,\\
         J_f^\beta&=J^\beta(T)+O(h^{75}).
 \end{aligned}
\end{equation}
The variations are as in \eqref{e:launch-displacement}.
Here $J_f$ uses the terminal time of a fixed
centre. A variation of $z$ of size at most one
contributes less than every power of $h$ through
the change of final time, by
Lemma~\ref{l:central-spacing} and
\eqref{e:central-beam-final}.

To prove the estimates, follow
Proposition~\ref{p:launch-graph} after $T$,
now with $S=\diag(1,h^{66},h^{66})$.
The initial $S\pi/p$ and its variation are
bounded by \eqref{e:launch-variables} and the
bounds for $P$, since $p d_1\asymp h^{65}$.
The short rows relative to the long row cost
$O(h^{75})$ and the tilt $O(h^{100})$ through
two derivatives. Thus the relative $C^2$
error from the longitudinal Hamiltonian is
$O(h^9)$ up to $s_*$, including derivatives
in $\mu$. This gives $\sigma\pi_x\asymp p$,
$|\pi-\pi(T)|\le Cp$ and the two position
estimates through $s_*$, since in the transverse
equation there is the extra factor $h^{66}$.
The changes of momentum beyond $s_*$ are smaller
than every power by integration of
\eqref{e:central-beam-final}.

For \eqref{e:slow-small} we have
$|\pi_\beta^f|\le C h^3$ by
\eqref{e:central-deflected}, the size of the
initial covector and $|P-P_0|\le K h^{-1}$.
On \eqref{e:slow-sphere} the same comparison
with the normal ray gives
\[
        \pi_\beta^f=\pi_\beta(0)+O(h^3+Kh^{-1}r).
\]
Here $\pi_\beta(0)Z^\beta$ has sign $\sigma\sgn Z^x$
and modulus at least $c h^{-1/2}r|Z^\eta|/d_2$
by the calculation of \eqref{e:launch-angle}
and \eqref{e:launch-slope}. In particular the
replacement of $b_0(w_0)$ in that calculation
costs $O(\sqrt h)$ in $m_\sigma$ by
\eqref{e:launch-transfer} for $w^\circ$ and
\eqref{e:central-tangent}. Use
$|Z^\beta|\le C h^{3/2}|Z^x|$ to conclude
the lower bound in \eqref{e:slow-transport}
for both families. This justifies the integrated
Hessian estimate on the last interval as in
Proposition~\ref{p:launch-graph}, with $h^{-132}$
in place of $h^{-120}$, also for variations
of the mass. This proves \eqref{e:slow-transport}.

Whenever an inverse in the terminal labels
costs at most a fixed power of $1/h$ in these
parameters at constant mass, we therefore
obtain a graph satisfying
\eqref{e:fixed-coordinate-graph} in the next box,
with the required sign and mass bounds. Indeed
$|\bar\pi_x|\gtrsim h\bar h p$, and its full
relative derivative costs at most
$h^{-C}\bar h e^{C\nu\Pi}$ as in
Proposition~\ref{p:launch-graph}.

\subsection{Continuation from rest to light}

First prescribe the position
\[
                   w_0=w^\circ+d_1 r\,\xi,\qquad
                   |\xi|\le c_0
\]
with $c_0>0$ a small fixed constant. On
\eqref{e:slow-sphere} solve
\[
       [w_f-W(z)]=0
                 \quad\text{for}\quad (a,b_2,z/d_1).
\]
At any solution the matrix in these variables is
\begin{equation}\label{e:slow-matrix}
 \begin{pmatrix}
    \sigma\ell &0&0\\
    0&1&0\\
    0&\partial_{b_2}b_1&-1
 \end{pmatrix}+o(1),\qquad |\partial_{b_2}b_1|\le1/2 .
\end{equation}
Indeed \eqref{e:launch-displacement} and
\eqref{e:slow-transport} give the first two
columns. For the third use \eqref{e:central-tangent}
and \eqref{e:central-curve-shift}, with the
change of time estimated in \eqref{e:slow-transport}.
At fixed values of the three unknowns the
$\alpha$ derivative in the first two rows is
$o(1)$, and in the last row its modulus is at
most $3/2$ for small $c_0$. Here
$|\partial_\alpha b_1|\le 5/4$ and the scaled
displacement of the launch contributes at most
$2c_0$ to the last row.

To start at $\alpha=0$, divide both the
unknowns and the equation by $r$, taking
$|a|,|b_2|\le r/4$, $|z|\le 10 d_1 r$.
At fixed $h$ the resulting system extends
continuously, with continuous derivative in
the divided unknowns, to zero. In fact before
imposing the sphere all maps are $C^1$ at the
normal ray, which reaches an interior point.
For $b_1/r$ the limiting equation still has
derivative bounded away from zero, since the
limiting $b_3/r$ is the differential in
\eqref{e:launch-third} applied to the divided
increments. In the first two rows the limiting
map is
\[
         (\sigma\ell(0)\,a/r,b_2/r)+o_{C^1}(1)
\]
on this fixed rectangle by the same differential
calculation. In the third it is
$\pm\sqrt{1-(b_2/r)^2}+\xi^\zeta-z/(d_1r)+o_{C^1}(1)$.
This gives an interior solution by inversion,
and hence a local branch. Along it
\[
    |{\rm d}a/{\rm d}\alpha|+|{\rm d}b_2/{\rm d}\alpha|
          =o(1),\qquad |{\rm d}z/{\rm d}\alpha|\le2d_1 .
\]
Since $\alpha\le\pi r/2$, the branch stays
in the interior of the indicated parameter
ranges. The solutions stay in a compact part
of the regular evolution by the strict margins
of Section~\ref{s:central-normal} applied at
$W(z)$. More explicitly, after $T$ the
longitudinal speed has the same comparison
as in \eqref{e:launch-transfer}, and up to
$T$ the whole displacement is $O(h^2 T)$.
Thus continuation reaches $\alpha=\pi/2$.

If $r\ge h^{100}$, keep this $z$ and the
speed fixed, and free the launch coordinate
$\zeta_0$ in place of $z$. The same matrix
with $+1$ in the last entry gives the inverse
in $(a,b_2,\zeta_0/d_1)$. Hence
\begin{equation}\label{e:slow-inverse}
     |\delta a|+|\delta b_2|+|\delta\zeta_0|/d_1
               \le C|\delta w_f|/d_1,\qquad
        \delta\zeta_0=\delta\zeta_f+o(1)|\delta w_f|.
\end{equation}
These estimates continue the inverse to the
whole next inner box. Lift straight segments
in that box from the point corresponding to
$W(z)$. The cost in parameter space is at most
$C\bar h e^{C\nu\Pi}/d_1=o(h^{100})$, less
than the available margins. Compactness as
above and uniqueness of each lift give a $C^1$
inverse on the box. Apply
Proposition~\ref{p:fixed-coordinate} with
$F=\zeta_0$ and the specified launch value.
The cone follows from \eqref{e:slow-inverse}
using the chart columns as in that proposition,
and the value is admissible by construction.
The Cantor set on this level gives a Cantor
set of directions, by uniqueness of the geodesic
with given initial position and velocity.

\subsection{Measuring small velocities at later observations}

We now fix the launch point and use unit
mass, allowing all three components of
velocity to vary. Denote the initial velocity
relative to $n$ in the frame $e^0$ by
\[
       V=\frac{(b_1,b_2,b_3)}
                    {\sqrt{1+b_1^2+b_2^2+b_3^2}} .
\]
In \eqref{e:slow-small} invert at fixed $w_0$
for $(a,b_2,b_1)$ in terms of $w_f$. In the
scaled coordinates the derivative of the
forward map is $\diag(\sigma\ell,1,1)+o(1)$
by \eqref{e:launch-displacement} and
\eqref{e:slow-transport}. In particular,
writing $\mathbf e_1=(1,0,0)$ in velocity space,
\begin{equation}\label{e:slow-vector}
   d_1\,\delta V=\mathbf e_1\delta\zeta_f+o(1)|\delta w_f|
                                     \quad(w_0\text{ fixed}).
\end{equation}
Starting at the normal ray, we can invert at
$W(z)$ throughout
\[
     |w_0-w^\circ|\le 2d_1 h^{100},\qquad
                                      |z|\le 3d_1 h^{100},
\]
and then on the whole next inner box. In fact
inversion costs at most $C/d_1$ in $w_0,w_f$
and along $W(z)$, including the change of time.
The total cost along straight segments in these
parameters and then in the box is $O(h^{100})$.
This gives the continuation with room in
\eqref{e:slow-small}, as for \eqref{e:slow-inverse}.
At fixed second box coordinates $w_2$,
\begin{equation}\label{e:slow-launch-cost}
   d_1\|\partial_{w_0}V\|\le C,\qquad
     d_1\|\partial_{w_0}\pi_2\|/|\pi_2|\le h^{-C}
\end{equation}
by \eqref{e:slow-transport} and the chart bounds.

For the normal launches keep $z=0$ on the
first curve and from the second observation
use Section~\ref{s:central-curves} with
$b=10^{-4}$ in place of $1/4$ in the lists.
The length proof there works for any fixed
$b>0$ this small. The intervals being filled
and the widths in \eqref{e:central-list}
both carry the same factor $b$ and the losses
$O(g_h/b)$ are still summable. We may use
either curve at every choice. Indeed both
incident signs see the passages by
Theorem~\ref{t:central-passages} below.
This gives $S$ of the stated size using only
the specified first side. For any $w_N\in S$,
Proposition~\ref{p:launch-graph} gives
\[
             |w_N-w^\circ|\le C h_2 e^{C\nu\Pi}
                                     =o(d_1 h^{100}).
\]
Here $h_j$ denotes the scale at observation
$j$ of this normal ray, with $h_1=h$.
At $w_0=w_N$ and its actual $w_2$, the inverse
above returns $V=0$. Indeed the normal launches
vary continuously along any segment from the
reference point in box two with the same
bound. Their $a$ is $o(h^{100})$ throughout,
by the forward estimate for $P-P_0$ and
continuation while $|a|\le1$. The inverse built
by lifting the segments is continuous jointly in
$(w_0,w_2)$ by local inversion along each lift.
It agrees with the normal solutions at the
reference point and hence all along their path
by local uniqueness.

Put $w_0=w_N+d_1\tau$, $|\tau|\le h^{100}$.
Carry $V$ forward as a function of position
on each successive graph, using the inverse
in Proposition~\ref{p:fixed-coordinate}.
We use the normal ray's sequence of centres up
to any observation $j\ge2$ and can vary the
last centre to obtain the following box. Put
\[
        L_1=1/d_1,\qquad L_{j+1}=L_j h_{j+1}^{3/2},
\]
using the actual next scale also for a changed
centre. Write $V_j(\tau,w_j)$ for $V$ expressed
in box $j$. We claim uniformly in the number
of observations
\begin{equation}\label{e:velocity-scale}
 \begin{aligned}
  L_j^{-1}{\rm d}_{w_j}V_j
        &=n_j\,\dd\zeta+
           o(1)\big(h_j^{-1/2}|\dd x|+|\dd\beta|\big),
       \qquad n_j\in\{\mathbf e_1,-\mathbf e_1\},\\
                     \|\partial_\tau V_j\|&\le C .
 \end{aligned}
\end{equation}
The first error denotes a bound on the norm
on each vector. In particular the leading
coefficient retains its size over all the steps.

For the first estimate apply the three columns
of the chart to \eqref{e:slow-vector}, then use
\eqref{e:fixed-coordinate-diff} before applying
the next three columns at each further step.
More explicitly, at scale $k=h_j$ consider
a vector valued linear form
\[
           A k^{-1/2}\dd x+B\,\dd\eta+C_1\,\dd\zeta,
                 \qquad |A|+|B|+|C_1|\le 2.
\]
After inversion into the old terminal labels
its $\zeta_f$ coefficient changes by $O(\sqrt k)$
and the other two are $O(k^{-1/2}),O(1)$.
By \eqref{e:axis-direction} and
\eqref{e:central-curve-columns}, in the same
notation at the next scale, after division
by $h_{j+1}^{3/2}$,
\[
  \bar A=O(\sqrt k),\qquad
  \bar B=O(1/\log(1/k)),\qquad
        \bar C_1=\pm C_1+O(k^{1/2-\rho_*}).
\]

Only the last error accumulates and its sum
is $o(1)$ by \eqref{e:central-scale}.

To prove the second estimate put
$Q_j=\sup\|\partial_\tau\pi_j\|/|\pi_j|$
at fixed $w_j$. The inverse to $w_{j+1}$
held fixed costs at most $C Q_j$ in $w_j$.
Indeed Theorem~\ref{t:central-beam} gives
this bound for the direct variation of $w_f$
at fixed $w_j$, and \eqref{e:fixed-coordinate-diff}
has bounded inverse. Hence the total relative
covector variation before the chart is at most
$C Q_j$ by \eqref{e:fixed-coordinate-graph}
and the same theorem. With $w_{j+1}$ fixed
the chart matrix does not vary. Its norm
is at most $C h_j h_{j+1}$ by
\eqref{e:axis-direction} and
\eqref{e:central-curve-columns}, and
$|\pi_{j+1}|\gtrsim h_j h_{j+1}|\pi_j|$.
Thus $Q_{j+1}\le C Q_j$. The additional
cost for $\partial_\tau V_{j+1}$ is at most
$C Q_j L_j h_j^{-1/2}$. These costs have sum
$o(1)$ by \eqref{e:slow-launch-cost} and
\eqref{e:central-scale}. This proves
\eqref{e:velocity-scale}.

\subsection{Reaching a sphere of any smaller radius}

Let $0<r<h^{100}$ and $|\tau|\le c_0 r/2$.
Choose $j\ge1$ along the normal ray so that
\[
       L_{j+1}/100\le r\le L_j/100 .
\]
Move the centre of step $j$ on its curve from
the normal choice $z_N$, keeping all earlier
centres fixed. Call the resulting next weight
$L'(z)=L_j\bar h(z)^{3/2}$. On the final
section at this step use the point
$W(z)=w_*(z)+F_\sigma(z)$ with the incident
sign of that step. Let $g(z)$ be the initial
velocity of its preimage under the inversions
above. Then, with $n_1=\mathbf e_1$,
\begin{equation}\label{e:slow-slide}
 \begin{aligned}
       |g(z_N)|&\le (b+o(1))L_{j+1}+C|\tau|,\\
       g'(z)&=L_j(n_j+o(1))
                  \qquad(|z-z_N|\le2r/L_j).
 \end{aligned}
\end{equation}
For the first line take $\tau=0$ and compare
with the normal ray in box $j+1$. There its
$\zeta$ coordinate has modulus at most
$b+O(h_{j+1}^2)$ and its $x$ coordinate is
$x^0_{\bar\sigma}+O(h_{j+1})$. Use
\eqref{e:velocity-scale} and the location of
$W$ in the proof of
Proposition~\ref{p:fixed-coordinate}, then vary
$\tau$. For the second line use
\eqref{e:central-tangent} and
\eqref{e:central-curve-shift}. The change of
terminal time costs less than every power of
$h_j$ in position. Thus the preimage in box
$j$ for $j\ge2$ has derivatives
$O(h_j),O(h_j^{1/2-\rho_*}),1+O(h_j^2)$ in
the three coordinates by
\eqref{e:fixed-coordinate-diff}.

Use \eqref{e:velocity-scale} again.
For $j=1$ the claim follows directly from
\eqref{e:slow-vector}, since $z_N=0$ and
$2r/L_1\le 2d_1 h^{100}$.
On the indicated interval we also have
\[
             L'(z)\le(1+o(1))L_{j+1}+o(r).
\]
Indeed replace $\bar h^{3/2}$ by $R$ of
\eqref{e:central-curve-shift}, with relative
error $o(1)$ and absolute derivative $o(1)$.

For small $c_0$ and $h$, $|g(z_N)|<r/20$.
Moving in the positive direction, choose $z$
with $|g(z)|=r$ and $n_j\cdot g(z)>0$ by
\eqref{e:slow-slide}. The component perpendicular
to $\mathbf e_1$ still has size less than $r/10$.
On this next box write $V=V_{j+1}$ and
$V^\perp=V-(n_j\cdot V)n_j$. On the slab
$|x-x_{\bar\sigma}^0|\le\bar h^{3/4}$
the oscillation of $V^\perp$ is
$o(L'(z))=o(r)$ by \eqref{e:velocity-scale}.
Thus the function
\[
            F=n_j\cdot V-\sqrt{r^2-|V^\perp|^2}
\]
is regular there, with differential divided
by $L'(z)$ of the form
$\pm\dd\zeta+o(1)(\bar h^{-1/2}|\dd x|+|\dd\beta|)$.
Its value zero at $W(z)$ is admissible.
Proposition~\ref{p:fixed-coordinate} gives
a Cantor set on $|V|=r$ as required.

For $h^{100}\le r\le1$ the same condition
on $\tau$ gives $|w_0-w^\circ|\le c_0 d_1 r$,
so the earlier argument applies. Take the union of
these open balls and those from the first
construction for $r>h^{100}$. All the rays
have finite remaining affine length by
\eqref{e:null-affine} and its massive version,
and the passages and curvature limits follow
from Theorem~\ref{t:central-passages} and
Corollary~\ref{c:central-both}. This proves
Theorem~\ref{t:central-volume}.

\begin{corollary}\label{t:central-speed-band}
Given $0<r_*\le1$, one can choose the open
set of data and a nonempty open set $V\subset\TT^3$
such that $V\times[r_*,1]\subset\mathcal O$
for every datum.
\end{corollary}

\begin{proof}
Choose $h^{100}<r_*$. The first construction
works in the ball of label radius $c_0d_1 r_*$
about $w^\circ$. Its centre varies continuously
with the data. Indeed the first minimum is
simple at $z=0$, the final section and $W(0)$
are continuous by the formulas in
Section~\ref{s:central-curves}, and the normal
position map there has invertible differential
by Proposition~\ref{p:launch-graph}. Decrease
the open neighbourhood at this fixed scale.
\end{proof}

\begin{corollary}\label{c:central-volume-open}
There is a nonempty open set on the initial
surface on which each point has a set of initial
unit mass velocities of Hausdorff dimension at
least one giving the observers of
Theorem~\ref{t:central-volume}. This set of
velocities has non-$\sigma$-finite length, even
when restricted to a bounded interval of energies.
\end{corollary}

\begin{proof}
Take a product of open sets in position and
speed in $\mathcal O$ with speed bounded away
from zero and one. At each position the
Lipschitz function giving speed has uncountable
fibres over the entire interval. On a set of
finite length it has finite fibres almost
everywhere, by the coarea inequality. Indeed
cover by sets of diameter tending uniformly to
zero with bounded total diameter. The sum of
the indicators of intervals covering their
images, of lengths bounded by a constant times
the diameters, has bounded integral. Its lower
limit bounds the fibre cardinality from above.
A countable union therefore cannot suffice.
\end{proof}
\section{An open ball of observers with the same history}
\label{s:synchronous}

Keep the entire sequence of observation boxes fixed.
By varying the velocity of launch we can send observers
from an open ball through this sequence. Their remaining
proper time determines the velocities. This allows us to
synchronize the observers by moving the initial surface.

\begin{theorem}\label{t:synchronous}
After shrinking the open set of Theorem~\ref{t:central-volume}
there is an open ball $B$ on the initial surface common
to all the data. For each datum fix the first return
as in the construction from rest in that theorem.
From the second box onwards take any finitely branching
tree of central observations as in
Section~\ref{s:central-observers}.

For each infinite path $\omega$ there is a positive
$T_\omega\in C^2(\overline B)$ such that the unit
timelike geodesic from each $w\in B$ with tangent
\begin{equation}\label{e:synchronous-launch}
 U_\omega=\sqrt{1+|\nabla_\gamma T_\omega|_\gamma^2}\,n
                        +\nabla_\gamma T_\omega
\end{equation}
follows $\omega$ and has future proper time exactly
$T_\omega(w)$. It has the passages and curvature limits
of Theorem~\ref{t:central-observers}. The map
$\omega\mapsto T_\omega$ is continuous in $C^2(\overline B)$
for the topology of agreement on finite initial strings.
With the separated lists of \eqref{e:central-list},
the tangents at each $w$ distinguish all the paths.

For each path there is also a $C^2$ spacelike Cauchy
surface in a collar of the initial surface. On an open
ball of this surface all the future unit normal
geodesics follow $\omega$ and have the same finite
future proper time. One can take the ball over a
fixed coordinate ball in the collar.
\end{theorem}

\begin{proof}
Continue the chosen first minimum with $\eta>0$ at
$z=0$ from the reference datum, and take $\sigma=-1$
as in Section~\ref{s:central-volume}.
This fixes the second box and the reference normal
launch $w^\circ$. At the fixed initial scale $h$,
take a closed ball about the reference datum's
$w^\circ$ lying in
\[
                 |w-w^\circ|<d_1 h^{100}
\]
for every datum, by the continuity used in
Corollary~\ref{t:central-speed-band}. We work on this
ball, allowing a further reduction of radius.

\smallskip\noindent\emph{Dependence on the launch point.}
Put $\tau=(w-w^\circ)/d_1$ and take mass one.
Use the inverse constructed in \eqref{e:slow-vector}
and its proof at fixed $w$ on the whole second
inner box $\mathcal B$.
Iterate the graph inversion of
Proposition~\ref{p:fixed-coordinate}, with the
centres already specified by $\omega$. Thus at
each observation $j\ge2$ the initial velocity
$V_j(\tau,w_j)$ in $e^0$ and the current covector
$\pi_j(\tau,w_j)$ are $C^1$ functions on the product
of our parameter ball and $\mathcal B$. In particular
$|V_j|\le C h^{90}$ by \eqref{e:slow-small} and
\eqref{e:launch-third} at the normal launch.

Write $w_j=I_j(\tau,w_{j+1})$ for one inversion.
With $L_j$ as in \eqref{e:velocity-scale} and
$Q_j=\sup\|\partial_\tau\pi_j\|/|\pi_j|$ on the
product we have
\[
 \begin{aligned}
 \|\partial_{w_{j+1}}I_j\|&\le h_{j+1}^{1/2},&
 \|\partial_\tau I_j\|&\le C Q_j,\\
 \|\partial_{w_j}V_j\|&\le C L_j h_j^{-1/2},&
 Q_j&\le C^j h^{-C}.
 \end{aligned}
\]
Indeed \eqref{e:fixed-coordinate-inverse} and
the differential estimates of \eqref{e:velocity-scale}
use only the fixed boxes and the graph, independently
of the choice of a normal ray there. The initial
bound for $Q_2$ is \eqref{e:slow-launch-cost}.

Stop in box $m$ at its origin. Write $w_i^m$ for
the positions obtained by successive inversions
and $V^m(\tau)=V_m(\tau,0)$. For fixed $i$ the
$w_i^m$ converge uniformly in $\tau,\omega$ as
$m\to\infty$ by the contraction of the $I_j$ in
position. Hence so do the velocities, since
$V^m=V_i(\tau,w_i^m)$. For the derivatives the
chain rule at successive inversions gives
\begin{equation}\label{e:synchronous-tail}
 \big\|\partial_\tau V^m-
       (\partial_\tau V_i)(\tau,w_i^m)\big\|
         \le C\sum_{j=i}^{m-1}Q_j L_j h_j^{-1/2}.
\end{equation}
The sum tends to zero uniformly as $i\to\infty$,
since $L_j h_j^{-1/2}\le h_j/d_1$ and
\eqref{e:central-scale} holds at every step.
For fixed $i$ the functions $\partial_\tau V_i$
are uniformly continuous on the product, with only
finitely many choices up to that depth. Thus the
derivatives also converge uniformly. We obtain a
$C^1$ velocity field depending continuously in
$C^1$ on the path. Its $C^1$ bound is uniform
over the data at fixed $h$ by \eqref{e:velocity-scale}.

\smallskip\noindent\emph{The proper time as a potential.}
The limiting ray goes through every prescribed box
by the compact interior margins on each finite part.
Let $T^m$ be the proper time to the fixed terminal
point in box $m$ for the velocity $V^m$. From box
$i\ge2$ onwards the total time, also for the finite
segments, is bounded by the sum over the remaining steps
\[
         C\sum_j h_j^{-4}N_{0,j}^2/|\pi_{j,x}|
                   \le C\sum_j h_j^6 N_{0,j}
\]
by \eqref{e:null-affine} and the mass bound.
This tends uniformly to zero by the lapse estimate
following \eqref{e:null-affine}. On each fixed
finite part the proper times converge by continuous
dependence. Hence $T^m$ converges uniformly to the
future proper time $T_\omega$ of the limiting ray,
which is inextendible by Theorem~\ref{t:central-passages}
and Corollary~\ref{c:central-both}.

Let $U^m$ be the initial unit tangent. The first
variation with fixed terminal point gives
\[
                  \dd T^m=\g(U^m,\cdot)|_{T\TT^3}.
\]
The right side converges in $C^1$. This proves
\eqref{e:synchronous-launch} and the claimed
continuity in $C^2$, since the finite approximations
depend only on finite initial strings.

If two paths first separate at different curves,
the gap in $\eta$ in \eqref{e:fixed-coordinate-position}
precludes a common ray. At different centres on
one list the same conclusion follows from
\eqref{e:central-separation} and \eqref{e:central-list}.
Thus different paths in this tree require different
tangents at the same point.

\smallskip\noindent\emph{Normal launch.}
Write $X(w,s)$ for the geodesic with initial
tangent $U_\omega(w)$ at signed proper time $s$.
In a Gaussian collar $(t,y)$ of the original
surface use spatial coordinates centred at $w_b$,
the centre of our ball, and orthonormal there for
the reference datum. Write $w$ in these coordinates.
For small $|s|$ the map
$(s,w)\mapsto X(w,s)$ is an embedding on a smaller
ball. Indeed its differential at $s=0$ differs
from the identity by $O(h^{90})$ in these
coordinates, and stays uniformly close to it
by the $C^1$ bound on the tangents and regular
local evolution. We may take a common collar
and ball by Section~\ref{s:local}.

The geodesic equation and unit speed give
$\partial_s\g(X_s,\partial_w X)=0$. Thus
$\g(X_s,\partial_w X)=\dd T_\omega$ throughout.
Take a small fixed $\varepsilon>0$, with $h^{90}\ll
\varepsilon$, and a sufficiently small radius $a$
in the spatial coordinates.
For $|w-w_b|<a$ use the section
\[
       s=T_\omega(w)-c_\omega,\qquad
       c_\omega=T_\omega(w_b)-\varepsilon a .
\]
Its tangent vectors are orthogonal to $X_s$ and
the proper time left on each ray is $c_\omega$.
Since $|\dd T_\omega|\le C h^{90}$, the section
lies just to the future of the initial surface.
It is a $C^1$ graph $t=f(y)$ over at least the
concentric ball of radius $a/2$, by the preceding
differential bound and the displacement $O(\varepsilon a)$.
Its unit normal is $C^1$, so $f$ is $C^2$.

By reducing $a$ we have $|f|\le C\varepsilon a$
and $|\dd f|\le C\varepsilon$ there, using the small
initial velocity and the normal along the graph.
Multiply $f$ by a cutoff supported in this ball
and equal to one on the ball of radius $a/4$,
with derivative bounded by $C/a$. The resulting
graph is spacelike and Cauchy. In fact $t$ minus
the extended graph function has timelike gradient
in the collar. Every component of an inextendible
causal curve in the collar traverses its full time
interval by compactness and the bound on spatial
speed. There is exactly one such component since
the original surface is Cauchy. The graph therefore
meets the curve exactly once.

For a fixed datum we can even keep the same $c_\omega$
for all paths agreeing with a given one through
sufficiently many observations. Indeed continuity
makes the change in $T_\omega(w_b)$ smaller than
$\varepsilon a/4$, which leaves room for the same
construction.
\end{proof}
\subsection{Uniqueness from the launch ball}

The observation boxes are easy to reach for a
causal path with freely chosen acceleration. From
the ball of Theorem~\ref{t:synchronous} a geodesic
has to make almost the entire longitudinal journey
at the speed of light. The delay in reaching this
speed singles out its initial velocity.

\begin{proposition}\label{p:launch-unique}
From each $w\in\overline B$ to each point of the
inner box $\mathcal B$ of any observation $m\ge2$
on the prescribed path there is exactly one future
causal geodesic up to parametrization. It is
timelike and maximizes proper time in the maximal
development. Its initial unit tangent and its
length converge in $C^1(\overline B)$ and
$C^2(\overline B)$ respectively to $U_\omega$
and $T_\omega$, uniformly over the target points
of the successive boxes.
\end{proposition}

\begin{proof}
We use the fact that the entire causal past of a
point of the successor box, back to entry, stays
in the comparison regions. This is the retreat
argument of Section~\ref{s:central-beam}, given
for arbitrary controls in \eqref{e:continuous-past}
below. The same statement holds in the maximal
development. Indeed any backward causal path stays
in the embedded region by the same bounds until
it reaches entry. An earlier exit would contradict
the interior margins, using compactness on the
finite interval. In particular all intermediate
entries belong to $\mathcal B$ by
\eqref{e:continuous-past}. We shall prove that
every geodesic to the second box has the initial
velocity of the inverse in \eqref{e:slow-vector}.
All the subsequent inversions are already unique
on this graph by Proposition~\ref{p:fixed-coordinate}.

\smallskip\noindent\emph{The latest possible start of the fast motion.}
As in \eqref{e:launch-variables} take $T=A_0 L$,
$L=\log(1/h)$, with $A_0\ge1000$ sufficiently
large. Use $t$ from entry to $T$ and $s=h^2t$
from then to $s_*$. Use the rotation with
$\iota=3$ on the initial interval, keeping the
matched frame on the fixed strip and the long
tube. In the original labels on
$[h^2T,s_*]$ write the longitudinal row
$D_3=q(\partial_x+p_*\partial_\beta)$. We will use
\begin{equation}\label{e:unique-rows}
  \|p_*\|_{C^2}\lesssim h^{100},\qquad
    \|(D_\perp,N_s)/q\|_{C^2}\le h^{400},\qquad
              \int_{h^2T}^{s_*}\|q\|_{C^2}\,\dd s\le C ,
\end{equation}
where the derivatives are in position. These
are the estimates following \eqref{e:launch-transfer}
and in Proposition~\ref{p:launch-graph}, with the
two damped rows and the lapse taken smaller.
Indeed up to $\theta$ the rows in $t$ units are
bounded with derivatives by $h^6 e^{-3t/4}$
in the proof of \eqref{e:slab-match}. For the
lapse start with $N_0\asymp1$ and integrate
its logarithmic rate using
the derivative bounds in the proof of
Theorem~\ref{t:central-beam}. Both estimates can
absorb any fixed power by taking $A_0$ large.
After $\theta$ use \eqref{e:fixed-area-bound}
and \eqref{e:long-decay} with \eqref{e:central-mass}
and its proof, using also the bound on the
reciprocal speed there. The tilt retains the
fixed error from the initial interval. Indeed
in the equation for $X^\beta/X^x$ in the proof
of \eqref{e:slab-match}, $v_a$ and $X_a$ cost
$O(h^{57}e^{-3t/4})$ and $O(h^{117/2}e^{-3t/4})$
respectively on the first part by the proof of
\eqref{e:launch-transfer}. This leaves ample
room even after division by $h^2$, and the
subsequent change in matched labels is
exponentially small.

For a point of box two lift backwards with the
spatial velocities $u_i$ in the optical frame
as in \eqref{e:continuous-past}. Write $w_\sigma(T)$
for the resulting position at $T$ when the
control on $[h^2T,s_*]$ is $\sigma e_3$ and the
later control is zero. For an arbitrary control
$|u|\le1$ we have
\begin{equation}\label{e:unique-front}
  \begin{aligned}
    \sigma(x(T)-x_\sigma(T))&\ge -h^{300},\\
    |w(T)-w_\sigma(T)|&\le h^{300}
           \quad\text{if }|u-\sigma e_3|\le h^{310}
                       \text{ on }[h^2T,s_*] .
  \end{aligned}
\end{equation}
One can vary the terminal point throughout the
box at cost smaller than every power of $h$ by
\eqref{e:continuous-contraction} and its proof.
Likewise for a change of the control after $s_*$
by \eqref{e:central-beam-final}.

Thus first set the control after $s_*$ to zero.
Interpolate the earlier control linearly from
$\sigma e_3$ to $u$, with fixed endpoint at
$s_*$. At each intermediate control
the differential $P(s)$ of the backward position
flow from $s$ to $h^2T$ is bounded and
$P(s)^x{}_x\ge c>0$. Indeed the bound follows
by \eqref{e:unique-rows}, and discarding all but
the velocity $u_3 q\,\partial_x$ in the linearized
equation changes its propagator by $O(h^{100})$.
Its first diagonal entry is an exponential with
bounded exponent. Thus $\dd x(P(s) D_3)\ge c' q$.
The variation of position at $T$ is
\[
   -\int_{h^2T}^{s_*}P(s)
                   \big((u_3-\sigma)D_3+u_\perp D_\perp\big)\,\dd s .
\]
This proves \eqref{e:unique-front}.

\smallskip\noindent\emph{Measuring the delay.}
For any candidate geodesic write $D\pi(0)=N(b_1,b_2,b_3)^t$
with the normalization $|b|^2+b_3^2=1$,
$b=(b_1,b_2,\mu)$. Let $k=h^2\pi_x(T)$.
On $[0,T]$ we have, with $\rho=e^{-t}$ and
$K=C(1+T)^C$,
\begin{equation}\label{e:unique-delay}
 \begin{aligned}
       k&=N(0)b_3+O(Kh^{3/2}),\\
       A&=\rho^{-1}(D_\perp\pi,\mu N)=b+O(Kh),\\
       X&=D_3\pi=k+O\big(Kh^{3/2}(|k|+\rho)+Kh^{48}\big).
 \end{aligned}
\end{equation}
These estimates use only the upper bounds on
the initial velocity. Indeed the proof of
\eqref{e:slow-ray} first gives
$|\pi(t)-\pi(0)|\le K h^{-1/2}$, then the second
line by the transverse row transport. Integrate
the inequality for $(h^2\pi_x)'$ there back from
$T$ retaining $Kh^{48}$. No lower bound for
$|k|$ has yet been used.

If $\sigma k\ge h^{12}$ the control on
$[h^2T,s_*]$ satisfies the second hypothesis of
\eqref{e:unique-front}. In fact
$|\pi(T)|\lesssim h^{-62}$ and
$\sigma\pi_x(T)\ge h^{10}$. Thus
$|\pi|\lesssim h^{-62}$ persists by the covector
equation with \eqref{e:unique-rows}.
For $\pi_x$ the same equation is linear with
coefficient $-u_3\partial_x q$ of bounded integral
norm and forcing of integral norm $O(h^{38})$.
Consequently $\sigma\pi_x\asymp|k|/h^2$ and
$H_s\gtrsim q h^{10}$. Substitution gives the
control bound, including the mass component.

In particular this applies to the reference
normal ray from $w^\circ$ with $k=\sigma\lambda$
as in \eqref{e:launch-variables}. For
$|k|\ge h^{12}$, integrating \eqref{e:unique-delay}
gives
\begin{equation}\label{e:unique-travel}
       \frac{x(T)-x(0)}{h^2}
           =\sgn k\left(T+
                \log\frac{2|k|}{|k|+\sqrt{|k|^2+|b|^2}}\right)
                                               +O(Kh).
\end{equation}
Indeed $H\asymp |k|+\rho$ since
$|k|^2+|b|^2=1+O(Kh)$. The longitudinal
integral is that of $k/\sqrt{k^2+\rho^2|b|^2}$
as in \eqref{e:launch-displacement}. The lower
endpoint $\rho=e^{-T}$ costs $O(e^{-2T}/k^2)$.
On the reference ray the travel in direction
$\sigma$ in these units is
$T-(11/2)L+O(1)$.

By the first line of \eqref{e:unique-front}
and the launch bound $|w_0-w^\circ|\le d_1 h^{100}$
every candidate must travel at least this far
up to $o(1)$. This excludes $\sigma k\le-h^{12}$.
If $|k|<h^{12}$ then $|b|\sim1$ and
\eqref{e:unique-delay} gives $X/H=o(1)$ up
to $8L$.
Even at full speed thereafter the travel is
at most $T-(8-o(1))L$ since
$D_3^x/h^2=1+O(Kh^2)$ and the two short rows
cost $o(h^2)$. Thus $\sigma k\ge h^{12}$ and
\begin{equation}\label{e:unique-position}
         |w(T)-w^\circ(T)|\le 3 h^{300}
\end{equation}
by \eqref{e:unique-front}, writing $w^\circ(T)$
for the reference position.

It follows from \eqref{e:unique-travel} that
$k=\sigma\lambda(1+O(Kh))$. In fact comparison
of the logarithms first gives $|k|\asymp\lambda$,
then the two denominators agree to $O(Kh)$.
For the two short directions use the same
integration in the scaled coordinates $[w]$
of \eqref{e:launch-displacement}. The displacement
in the last two coordinates is
\[
            \frac{(b_2,b_1)}{|k|+\sqrt{k^2+|b|^2}}+O(Kh)
\]
since $|b|\sim1$. Compare with the reference ray
to obtain $|b_1|+|b_2|\le Kh$. Also $|b_3|\le Kh$
by \eqref{e:unique-delay}. Thus the geodesic is
timelike. Return to unit mass by multiplying
the covector by $1/\mu=1+O(Kh^2)$.

In the variables of \eqref{e:launch-variables}
we now have $|a|+|b_1|+|b_2|\le Kh$. At fixed
$w_0$ the map $(a,b_2,b_1)\mapsto[w(T)]$ on
this ball has derivative $\diag(\sigma,1,1)+o(1)$
by \eqref{e:launch-displacement} at unit mass.
The cost of changing $w_0$ from $w^\circ$ is
$O(h^{100})$ in these coordinates by
\eqref{e:launch-variation}.
Consequently \eqref{e:unique-position} forces
$|a|+|b_1|+|b_2|\le C h^{100}$. In particular
all candidates are in \eqref{e:slow-small}.

\smallskip\noindent\emph{Two putative solutions.}
Suppose two geodesics reach the same terminal
point from the same $w_0$. Denote differences by
brackets with a subscript $\delta$, and put
$p=\lambda/h^2$, $S=\diag(1,h^{66},h^{66})$,
$P=S\pi/p$. We have
\begin{equation}\label{e:unique-initial}
              |[P(T)]_\delta|
                   \le h^{-140}|[w(T)]_\delta|.
\end{equation}
Indeed the last inverse estimate bounds the
difference of parameters by $C d_1^{-1}$
times the difference of positions in unscaled
labels. The derivative cost for $\pi(T)$
in these parameters is at most $C/d_1$ by the
proof of \eqref{e:launch-third}. Here
$d_1^2 p\asymp h^{253/2}$.

Interpolate at the terminal point by a straight
segment of unit mass spatial covectors in the
old labels. The two solutions satisfy
\[
     \sigma\pi_x^f\asymp p,\qquad |\pi_\beta^f|\le C h^3,
        \qquad \sigma\sgn(Z^x)\pi^f(Z)\gtrsim hp
\]
by \eqref{e:slow-transport} and its proof. These
bounds persist on the segment. Follow each ray
backwards. Through the last interval in $v$ the
flow in $(w,P)$ is the identity up to errors in
value and differential smaller than every power
of $h$ by the last Hessian estimate in
Proposition~\ref{p:launch-graph}.
Indeed use the integral bound on the rows and
their first derivatives to preserve the terminal
bounds on momentum up to negligible errors.
The two lower bounds on $H_v$ in that proof now
hold on every intermediate ray. The bounds on
position used there follow from the terminal
point and the integrated speed, independently
of how the covector was obtained. The inverse
powers from $S^{-1}$ are absorbed by exponential
decay.

On $[h^2 T,s_*]$ the scaled Hamiltonian is
\[
 \mathcal H=H_s(w,p S^{-1}P)/p
             =\sigma D_3 S^{-1}P+q\,O_{C^2(w,P)}(h^{300})
\]
for bounded $P$ with $\sigma P_x\asymp1$.
In fact the tilt now costs $O(h^{34})$, while
the short rows and mass are negligible by
\eqref{e:unique-rows}. These momentum bounds
persist backwards as before, or directly from
$P'=-S\mathcal H_w$ by first integrating the
leading scalar equation for $P_x$. Together
with $w'=S\mathcal H_P$ the linearized equations
have bounded integral cost. In a variation of
the final covector with position fixed, the
position variation is $O(h^{300})|\delta P^f|$
throughout, since the leading Hamiltonian is
linear in $P$. In the remaining linearized
equation the leading term is
$-\sigma\partial_x q\,\delta P_x$ in the first
component and zero in the other two, up to
integral cost $O(h^{34})|\delta P^f|$. Hence
\[
       \delta P(T)=\diag(\ell,1,1)\delta P^f
                     +O(h^{34})|\delta P^f|,\qquad
                                             \ell\asymp1 .
\]
Integrating along the straight segment gives
$|[P(T)]_\delta|\gtrsim |[P^f]_\delta|$ and
$|[w(T)]_\delta|\lesssim h^{300}|[P^f]_\delta|$.
By \eqref{e:unique-initial} the two covectors must
agree. This proves uniqueness.

Since the inverse already supplies the geodesic,
it maximizes by the Avez--Seifert theorem
\cite[Theorem~4.123]{Minguzzi}. Finally we can
use any fixed terminal point of the inner box
in the proof of \eqref{e:synchronous-tail}.
The contraction and the derivative tail estimate
are uniform in this point, and the first variation
still has no terminal term. This proves both
convergences.
\end{proof}
\addtocontents{toc}{\protect\newpage}
\contentspart{Curvature and tidal compression in affine time}
\section{The height at a central reversal}
\label{s:central-height}

The limiting velocity at the positive pole of the
Ernst solution vanishes. We now bound the height
reached there uniformly as the initial shear scale
tends to zero. This determines the contribution of
the Ernst coordinate to the lapse during the change
of axis.

\begin{theorem}\label{t:central-height}
Take the last fit of Corollary~\ref{c:central-time}
at a central minimum, with $\eta_0$ sufficiently
small and fixed. Normalize the two triangular
coframes to be the identity at $x_c$ on the
entering graph as in \eqref{e:central-Q}. Write
$\xi=0$ for the cone centre and $\tau_*$ for the
area time at $w_*$ on $s=s_*$. Then
\begin{equation}\label{e:affine-height}
             b=\exp(\widehat P(\tau_*,0)/2),
                    \qquad b+b^{-1}\le C .
\end{equation}
\end{theorem}

We work in the spectral variable $w$ of
Section~\ref{s:central-gap}. As in the proof of
\eqref{e:central-Q}, its estimates apply to this
fit. At the pole the power in
\eqref{e:small-angle-power} vanishes. Thus
$B_+=\Gamma_+ C^{-1}$ and $B_-=\Gamma_-\bar C^{-1}$
with $C$ as in \eqref{e:small-angle-data}. We
shall prove, with $l_h=h/\log(1/h)$,
\begin{equation}\label{e:height-local}
       |B|+|B^{-1}|+
         \|B_\pm(l_h\,\cdot)\|_{C^{3/4}(|\cdot|\le1/2)}\le C
\end{equation}
on the respective closed half disks, also through
twelve Euler derivatives $w\partial_w$. The jump of
$Y$ in \eqref{e:central-small} is small, but its
effect could accumulate over $\log(1/h)$ scales.
The cancellation we need comes from the agreement
of the two values of $K$ at zero.

\subsection{The growing rows}

Retain the transports and triangular matrices of
\eqref{e:central-gauss}. Put
\[
  p_R=e^{-I_R}a_R,\qquad p_L=e^{I_L}/a_L,\qquad
  T=L(b_L)C_L C_R^{-1}U(-b_R).
\]
For $w$ in the corresponding closed quadrant,
$r=|w|\le\delta$ with $\delta>0$ small and fixed,
we claim
\begin{equation}\label{e:height-rows}
       (p_j,b_j)(w)=(p_j,b_j)(0^\pm)+O((r+h)^{1/4}),
                      \qquad j=R,L,
\end{equation}
where $0^\pm$ indicates the upper or lower bank.
The same estimate holds for $T$ on the imaginary
axis. To see this split the outer intervals at
\[
             |x|=x_0=\sqrt h\,(r+h)^{-1/4}.
\]
Up to this point the transport at $0^\pm$ is
unitary. The change in the generator in integral
norm is at most
\[
              C(r x_0^2/h+h^{1/2-\rho_*})
\]
by \eqref{e:central-lax}, since $z$ stays away
from the two roots. The same bound holds for
the change of the corresponding part of $I_j$.
Variation of constants therefore gives this bound
on the change of the inner transport, also after
division by its growing exponential. This argument
applies as well to $C_L C_R^{-1}$, for which only
the interval $|x|\le\sqrt h$ occurs.

Beyond $x_0$ the diagonalizing rotation and its
total variation are
$O(\sqrt h/x_0+h^{1-\rho_*})$ by the formula for
$D_1/D_3$. The integral of $|\mathcal E|$ is
$O(h^{1/2-\rho_*})$, since the roots now have
$|x|$ bounded below. By the propagation estimate
in the proof of \eqref{e:central-gauss}, the first
row on the right, divided by $e^{I_R}$ for this
part of the interval, is $(1,0)+O((r+h)^{1/4})$.
On the left the second row divided by $e^{-I_L}$
is $(0,1)+O((r+h)^{1/4})$. Multiplying back by
the inner transports gives \eqref{e:height-rows},
since the full divided rows are $p_R(1,b_R)$
and $p_L(b_L,1)$ and $p_j$ are close to one.

At $0^+$ let $W_R,W_L$ denote the upper transports
from $x_c$ out to the two ends of the cut. Write
$\psi_j=\Im I_j(0^+)$ before the matching of the
phase at zero. Stopping the same calculation at
the ends with $x_0=h^{1/4}$ gives, in row notation,
\begin{equation}\label{e:height-ends}
 \begin{aligned}
       (W_R)_{1\cdot}&=e^{i\psi_R}p_R(1,b_R)C_R+O(h^{1/4}),\\
       (W_L)_{2\cdot}&=e^{-i\psi_L}p_L(b_L,1)C_L+O(h^{1/4}).
 \end{aligned}
\end{equation}
All right hand factors here are taken at $0^+$.

We also record the decay on the long part of the
imaginary diameter. For $2\le y=|\Im w|\le R_0/h$,
\begin{equation}\label{e:height-far}
                  T=I+O(y^{-1/2}+h^{1/2-\rho_*}).
\end{equation}
Indeed split at $|x|=\min(2,\sqrt{hy})$. Up to
there the absolute integral of the leading diagonal
is bounded since $|d(z)|\gtrsim y$, and that of
the off-diagonal is $O(y^{-1/2}+h^{1-\rho_*})$.
On $|x|\le\sqrt h$ the diagonal costs just $O(1/y)$.
Beyond the split the rotation and its variation
are $O(y^{-1/2}+h^{1-\rho_*})$. Thus both $b_j$
have the error bound in \eqref{e:height-far}
by the same row estimate.

\subsection{Cancellation at the pole}

With the matched phase $\phi$ of
\eqref{e:central-scalar} put
\[
       \theta_R=\psi_R+\arg p_R(0^+)-\phi(0),\qquad
       \theta_L=\psi_L-\arg p_L(0^+)-\phi(0).
\]
Both are $O(\eta_0)+o(1)$. Write
\[
       T(0^\pm)=U(u_\pm)D(1/q_\pm)L(v_\pm),
             \qquad q_\pm=T(0^\pm)_{22}.
\]
The two sets of coefficients are conjugate and
the factors are within $O(\eta_0)+o(1)$ of the
identity. We have
\begin{equation}\label{e:height-phase}
            q_\pm=|q_+|e^{\pm i(\theta_L-\theta_R)}
                                       +O(h^{1/4}).
\end{equation}
Indeed $W_R^tW_R=W_L^tW_L=K(0)$ and the transports
are special unitary. Thus $W_L W_R^{-1}$ is a real
rotation. Its $22$ entry is the determinant of
the two rows in \eqref{e:height-ends}. Multiplying
both rows on the right by $C_R^{-1}U(-b_R)$
gives for this determinant
\[
             |p_R p_L|e^{i(\theta_R-\theta_L)}q_+
                                      +O(h^{1/4}).
\]
It is real and close to one, proving
\eqref{e:height-phase}.

We use two bounds for $\sigma=e^H$. In the right
quadrants $|\sigma^{-2}|\le C$ and in the left
quadrants $|\sigma^2|\le C$ by \eqref{e:central-sign}
and the maximum principle. On the real rays beyond
$|w|=2$ the signs follow directly from $\phi\le0$.
Moreover for $0<s<\delta$ on either bank,
\begin{equation}\label{e:height-decay}
      |\sigma(s)^{-2}|+|\sigma(-s)^2|
                         \le C e^{-c s\log(1/s)/h}.
\end{equation}
In fact $\phi_0'(s)\ge c/h$ on a fixed right
neighbourhood of zero. In the monotonicity proof
for \eqref{e:central-comparison} the exponent
$1/2-3/8$ gives this lower bound before truncation,
since the full integral is at least $c'/h$ there.
Truncation increases the derivative. In the even
comparison integral for $\Re H(s)$ use just the
interval from $s$ to the end of this neighbourhood.
The integrand including the prefactor is bounded
below there by $c s/(h(r+s))$ in the integration
variable $r$. The error in $\Re H$ is bounded by
\eqref{e:central-comparison}. This proves
\eqref{e:height-decay} on decreasing $\delta$.

Take $\delta$ also small enough that the correction
to $\phi$ on $(0,\delta)$ is constant. For the
normalized factor $\Gamma$ use $Y$ of
\eqref{e:central-small}, with $Y(\infty)=I$.
In $|w|<\delta$ set
\[
 \widetilde Y=
  \begin{cases}
      Y L(-v_\pm\sigma^{-2})D(e^{\mp i\theta_R})
                                      &(\Re w>0),\\
      Y U(u_\pm\sigma^2)D(|q_+|^{-1}e^{\mp i\theta_L})
                                      &(\Re w<0),
  \end{cases}
\]
using the upper signs above the real line.
Elsewhere keep $\widetilde Y=Y$. Since all the
new multipliers are $I+O(\eta_0)+o(1)$, the jump
$I+\widetilde E$ satisfies
$\|\widetilde E\|_\infty\le C(\eta_0+R_0^{-1})+o(1)$
including on the new circle. For $0<r=|w|<\delta$
we have
\begin{equation}\label{e:height-jump}
      |\widetilde E|\le C(r+h)^{1/4}
                             +C e^{-c r\log(1/r)/h}.
\end{equation}
Indeed on the imaginary diameter the original jump
from left to right is $D(\sigma)T D(\sigma)^{-1}$.
Replacing $T$ by $T(0^\pm)$ costs $O((r+h)^{1/4})$
by \eqref{e:height-rows}. The two triangular
factors then cancel exactly and the diagonal is
$I+O(h^{1/4})$ by \eqref{e:height-phase}. On
each real half diameter the original diagonal
is $D(e^{2i\theta_j})+O((r+h)^{1/4})$ by
\eqref{e:height-rows} and the formula following
\eqref{e:central-small}. The new constant diagonals
cancel its leading term. All triangular corrections
there and the original off-diagonal satisfy
\eqref{e:height-decay}.

\subsection{Summation over the spectral scales}

On the contour $\Sigma$ including both circles
the Cauchy projections have uniform $L^2$ bounds
as in Section~\ref{s:central-gap}. The kernel
between the circles has square integral
$O(\delta h/R_0)$. Take the radii
\[
          r_j=\delta\,2^{j+1/2},\qquad
          l_h\le r_j\le R_0/(2h),\qquad w_j=e^{i\pi/4}r_j .
\]
Divide $\Sigma$ into annuli $A_j$ with radii from
$r_j/\sqrt2$ to $\sqrt2 r_j$, assigning common
boundaries once and extending the extreme annuli
to zero and infinity. Then
\begin{equation}\label{e:height-sum}
          e_j=r_j^{-1/2}\|\widetilde E\|_{L^2(A_j)},
                          \qquad \sum_j e_j\le C .
\end{equation}
For the inner annuli \eqref{e:height-jump} gives
$C((r_j+h)^{1/4}+\sqrt{l_h/r_j})$. Indeed the
integral of the exponential over $(0,\delta)$
is $O(l_h)$ by splitting at $\sqrt h$. For the
outer annuli use \eqref{e:height-far} and
\eqref{e:central-sign} to get
$C(r_j^{-1/2}+h^{1/2-\rho_*})$, since the real
jump vanishes beyond $|w|=2$. The circles and
the bounded number of intervening annuli cost
$O(1)$.

Since $\det\widetilde Y=1$, for each $j$ the matrix
\[
           Z(w)=\frac{\widetilde Y(w_j)^{-1}
                               \widetilde Y(w)-I}{w-w_j}
\]
has a removable pole and vanishes at infinity.
Its jump difference is $Z_-\widetilde E+
\widetilde E/(w-w_j)$. By the Cauchy estimate
and absorption as in \eqref{e:central-infinity},
\[
   \|Z_\pm\|_2\le C\|\widetilde E/(w-w_j)\|_2
           \le C r_j^{-1/2}\sum_k 2^{-|j-k|/2}e_k .
\]
Here $|w-w_j|\gtrsim r_j+|w|$ on $\Sigma$.
In particular $\|(w-w_j)^{-1}\|_{L^2(\Sigma)}
\le C r_j^{-1/2}$. Evaluating the Cauchy integral
at $w_{j-1}$ when that radius occurs, we get
\[
    |\widetilde Y(w_j)^{-1}\widetilde Y(w_{j-1})-I|
                    \le C\sum_k 2^{-|j-k|/2}e_k .
\]
At the largest radius $Y(w_j)$ is bounded by
the $O(1/h)$ integral bound on its jump difference
in the proof of \eqref{e:central-infinity}.
Multiplication in order of decreasing radii
and \eqref{e:height-sum} now give
$|\widetilde Y(w_j)|\le C$ throughout.

We will need bounds on disks of radius comparable
to $l_h$, with control of the dependence on the
constant of proportionality.
For $R\ge1$ fixed and $h$ sufficiently small,
\begin{equation}\label{e:profile-growth}
          \|Y(l_h\,\cdot)\|_{L^2(|v|<R,\dd^2v)}\le C R .
\end{equation}
Here $C$ is independent of $R$. Take
$r_j\asymp Rl_h$ and use $\|Z_\pm\|_2\le C r_j^{-1/2}$
to obtain the area bound
$\int_{|w|<R l_h}|Z|^2\,\dd^2w\le C$. Indeed the
Cauchy integral from either diameter has the same
$L^2$ estimate on parallel lines by the Hardy
projection bound. For the two circles use
Cauchy--Schwarz and their distance from this disk.
The multipliers relating $Y$ and $\widetilde Y$
and their inverses are bounded on the disk.

For $|w|\le Rl_h$ all right multipliers taking
$Y$ back to $\Gamma$ are bounded by $e^{C R}$.
For $C_R,C_L$ the change from the unitary value
at $0^\pm$ on the corresponding bank costs
$O(Rl_h/h)$ by \eqref{e:central-generator},
since the path stays strictly inside the cut
at zero. The change of $\Re H$ from zero costs
at most $C R l_h(1+|\log l_h|)/h$ by the local
Lipschitz bound $C/h$ on $\phi$. Indeed subtract
$\phi(0)$ on a fixed symmetric interval and
difference the kernels outside $|s|\le 2Rl_h$.
Inside, subtract also the value at $\Re w$
and integrate the constant explicitly.

We have $K(0)=C^t C$. For $1\le j\le13$ the
$j$th derivative of $K$ on each side of zero
costs at most $C_j h^{-j}$ here. To see this
fix the moving cut end by a change of variable
supported near that end, away from $x=0$.
The simple root has bounded derivatives by
\eqref{e:central-graph}. The generator and its
derivatives then cost $C_j/h$ in integral norm,
with a fixed inverse square root at the end.
Use \eqref{e:central-generator} and the two
combinations $g U-bR$, $gR-bU$ there, whose
fixed label derivatives are $O(1/h)$ near that
end by \eqref{e:return-entry} and triangularity.
Indeed for $a=\tan\theta$ the triangularization
preceding \eqref{e:central-lax} gives
$a'=\alpha+\beta a+\delta a^2$, where
$\alpha,\beta=O(h^{1-\rho_*})$ and
$\delta=O(h^{-1})$ with the indicated derivatives.
Starting from the small angle there, the
derivatives of $a$ of orders $1\le i\le13$ are
$O(h^{1-i\rho_*})$ by induction. The required
orders are within the comparison with $j=50$
in Section~\ref{s:shear-return}.
Off that neighbourhood only the spectral
coefficients need differentiation. The claim
follows by differentiating the unitary transport.

In $v=w/l_h$ the jump $\bar C K(l_h v) C^{-1}$
of $B_\pm$ therefore differs from $I$ by
$O_R(l_h/h)$ in the Lipschitz norm, including
twelve Euler derivatives. Cut off the difference
in $|v|<R$, retaining it on the half disk,
and remove the jump by the factors of
\eqref{e:small-angle-holder}. They tend to $I$
in $C^{3/4}$ through twelve Euler derivatives by
commutation with dilations. The analytic matrix
left on the half disk has area $L^2$ norm at most
$e^{C'R}$ by \eqref{e:profile-growth} and the
multiplier bounds. Take $R=2$ and use interior
estimates and $\det B=1$ for \eqref{e:height-local}.
Taking all fixed $R$ and then a diagonal sequence
gives a further conclusion. The matrices
\begin{equation}\label{e:height-entire}
              F_h(v)=B^{-1}B_\pm(l_h v)
\end{equation}
converge after extraction on all closed half disks
in $C^{3/4}$ through twelve Euler derivatives to a
single entire matrix of exponential type, real on
the real axis by conjugation.

The rotations and bounded change of spectral
units in \eqref{e:central-Q} preserve these bounds
at zero. Since $\tau_*\gtrsim\epsilon h^{-2}$,
\eqref{e:central-gap} and \eqref{e:small-angle-time}
give a uniform bound on the triangular coframe
of the Ernst solution at $(\tau_*,0)$. Its
diagonal entries give \eqref{e:affine-height}.
\subsection{The angle of the two transports}

The relative rotation at the pole measures the
exchange of the two modes near the shear zero.
The large phases accumulated outside this region
drop out of its limiting magnitude.

\begin{proposition}\label{p:central-angle}
Under the hypotheses of Theorem~\ref{t:central-height}
write $(d_h,b_h)$ for the second row of
$W_L W_R^{-1}$ in \eqref{e:height-ends}. Then
\begin{equation}\label{e:central-angle}
     b_h=e^{-\pi\eta^2/2}+O(h^{1/3}),\qquad
     |d_h|^2=1-e^{-\pi\eta^2}+O(h^{1/3}).
\end{equation}
\end{proposition}

\begin{proof}
Let $U_N$ be the transfer from $-N$ to $N$ for
\[
         \Psi'=i(u\sigma_3+\eta\sigma_1)\Psi .
\]
Take $N=h^{-1/3}$. On $|x|\le\sqrt h\,N=h^{1/6}$
put $x=\sqrt h\,u$. As in \eqref{e:shear-generator},
the generator above agrees with the conjugate of
the upper bank generator in increasing $u$ up to
$O(h^{1/3})$ in integral norm. Indeed at $w=0$
in \eqref{e:central-lax} we have $z=O(\sqrt h)$
by \eqref{e:central-graph}. Replacing
$(1-z^2)^{-1/2}$ by one costs $O(h N^2)$.
The quadratic terms on this interval and
$\mathcal E$ on the entire cut cost
$O(h^{1/2-\rho_*})$ by the simple roots at its ends.
On both outer intervals the diagonalizing rotation
and its total variation are $O(1/N)$, as in
\eqref{e:height-rows}. By unitarity
$\overline{W_R W_L^{-1}}=D_+ U_N D_-+O(1/N)$
for diagonal unitary $D_\pm$. Since $b_h>0$ by
the proof of \eqref{e:height-phase}, this gives
$b_h=|(U_N)_{11}|+O(1/N)$.

We give the Landau--Zener calculation in these
units by a contour integral as in Majorana's
method \cite[Appendix~A.3]{IvakhnenkoShevchenkoNori}.
Put $q=\eta^2/2$, $\gamma=e^{i\pi/4}$ and use
the principal logarithm in
\[
    \binom{A(u)}{B(u)}
       =\int_{\gamma\RR_+}
          \binom{2u+t}{\eta}\,t^{-iq}
                      e^{iut+it^2/4}\,\dd t .
\]
Integration by parts gives $A'=i\eta B$ and
$B'=i\eta A-2iuB$, so $\Psi=e^{iu^2/2}(A,B)^t$
is a solution. At $u=N$ the factor
$e^{iut}$ has modulus $e^{-N|t|/\sqrt2}$,
so $B(N)=O(1/N)$.
At $u=-N$ subtract the integral on the ray
$-\gamma\RR_+$ oriented outwards. On reflection
the argument decreases by $\pi$. The difference
is an integral over the whole line, which we
translate to $t=2N+\gamma s$. This crosses no
cut, and the indentation at zero costs arbitrarily
little since $t^{-iq}$ is bounded. Thus
\[
    \binom{A(-N)-e^{-\pi q}A(N)}{B(-N)+e^{-\pi q}B(N)}
      =\gamma e^{-iN^2}\int_\RR
            \binom{\gamma s}{\eta}(2N+\gamma s)^{-iq}
                                  e^{-s^2/4}\,\dd s .
\]
The power can be replaced by $(2N)^{-iq}$ at
cost $O(1/N)$ since $|2N+\gamma s|\gtrsim N$.
The first Gaussian moment vanishes, while the
second component has modulus $2\sqrt\pi|\eta|+O(1/N)$.
Thus the constant norm of $\Psi$ is nonzero for
$\eta\ne0$, and $A(0)=2i$ for $\eta=0$. By
continuity the norm is bounded below on compact
$\eta$ intervals, hence so is $|A(N)|$ for large
$N$. Taking the first component
in $\Psi(-N)=U_N^*\Psi(N)$ gives
$(U_N)_{11}=e^{-\pi q}+O(1/N)$. The rotation
identity $d_h^2+b_h^2=1$ completes the proof.
\end{proof}
\subsection{The inclination and the sign of the return}

The angle also fixes the leading coefficients in
Theorem~\ref{t:axis-slope}. The two parities in
Theorem~\ref{t:central-gap} give opposite signs
for the new inclination. For the signs below we
keep the order $A,\xi,B$ and the choice of axes in
Proposition~\ref{p:return-plane}. Put
\[
   \gamma=-F_+'(0),\qquad g=\sqrt3\,\gamma,\qquad
   B_\eta=e^{-\pi\eta^2/2},\qquad
   D_\eta=\sqrt{1-B_\eta^2},\qquad
   c_\eta=\frac{2\gamma B_\eta}{\pi}.
\]

\begin{proposition}\label{p:axis-constant}
Use the common section of Corollary~\ref{c:central-time}
and the normalization of Theorem~\ref{t:angular-transfer}.
Let $n$ be the nearest integer to $\beta/\pi-1/2$
in \eqref{e:shear-phases}, $L=\log(1/h)$ and
$\epsilon_2=\sgn(d_2 a_2^\circ)$. Uniformly as $h\to0$,
\begin{equation}\label{e:axis-constant}
 \begin{gathered}
    g_*\to g,\qquad Z^x\sim-\epsilon_2\,\frac{h}{g c_\eta},
    \qquad \partial_{x_*}x_\pm\to g/3^{2/3},\\
    \bar d_2\bar a_2^\circ\sim
       -\epsilon_2\,c_\eta\,\frac{e^{-20\Pi-\tau_*}}{h\bar h}.
 \end{gathered}
\end{equation}
Along successive returns,
\begin{equation}\label{e:axis-constant-gain}
     \bar h^3\sim c_\eta e^{u_\infty}
                       \frac{|d_2 a_2^\circ|}{h^3},
     \qquad
     \frac{\bar a_2}{\sqrt{\bar h}}\sim
        (-1)^n\frac{\pi c_\eta a_2^\circ}{|\eta| D_\eta h^3 L}.
\end{equation}
Here $\sim$ means that the ratio tends to one.
\end{proposition}

In particular $\epsilon_2$ alternates. The incident
sign $\sigma$ in \eqref{e:null-next} therefore
reverses after every two returns.

\begin{proof}
The speed $q$ in $s$ units is $1+o(1)$ at entry.
The conserved reading
$\mathcal C$ of the fit gives
\[
    g_*^{-1}+o(1)=\frac1\pi\int_{x_-}^{x_+}
         \frac{\dd x}{q\sqrt{1-z^2}}
       \longrightarrow
    \frac1\pi\int_{-3^{1/3}}^{3^{1/3}}
         \frac{\dd x}{\sqrt{1-x^6/9}}
       =\frac{\mathrm B(1/6,1/2)}{\pi\,3^{2/3}}=\frac1g .
\]
Indeed at $s_*$ we have $c=g_*+o(1)$ and $d=o(1)$
throughout the segment by \eqref{e:return-aperture}
and the area bounds. At entry use \eqref{e:segment}
and the simple roots of \eqref{e:central-graph}.
The last equality follows from \eqref{e:action-constant}
by duplication and reflection. At $w_*$,
\[
   q_*=(1+o(1))e^{-\tau_*},\qquad
   \partial_x\xi_\infty=g_*e^{-\tau_*}/q_*+o(1)=g+o(1)
\]
by constancy of $t_a/q$ and the differentiated
estimate for $\xi-\xi_\infty$ in the proof of
\eqref{e:angular-rotation}. At the entering ends
$\partial_x(\xi\mp t_a)=3^{2/3}+o(1)$
by \eqref{e:central-graph}.
This gives the endpoint formula as in \eqref{e:null-end}.

Now write $\xi=\xi_\infty$ as in Section~\ref{s:axis-slope}.
For nearby centres use $U=\overline{W_R W_L^{-1}}$,
the conjugate of the upper transport across the cut
in the axes of \eqref{e:central-lax}.
Write $(A,B)$ for its first row and
$R=(\Im A,\Im B)$. At the pole $R=0$ and
\[
      A=B_\eta+o(1),\qquad
      B=-(-1)^n\sgn(\eta) D_\eta+o(1)
\]
by \eqref{e:central-angle} and \eqref{e:shear-reading}.
Indeed the conjugated generator has the leading
sign in \eqref{e:shear-generator} and its integrated
error is $o(1)$. We claim, at the pole,
\begin{equation}\label{e:axis-constant-phase}
       h R_\xi=(2\gamma A,0)+o(1),\qquad
       L^{-1}R_\eta=(0,\eta B)+o(1).
\end{equation}
Here the parameter derivative keeps $\xi$ fixed.

Split the transport at $|x|=\sqrt{hL}$. In the
middle the two scaled derivatives of the generator
have integral norms $o(1)$. For the second use
$C h^{-1/2}$ before division by $L$. On the outer
intervals use the phases $\theta_\pm$ as in the
proof of \eqref{e:axis-phase} with this new cutoff.
The diagonalizing rotations and their total
variations are $O(L^{-1/2})$ also after either
scaled derivative, by the bounds for $D_1/D_3$.
For the phases we have
\[
     h\partial_\xi\theta_\pm=-F_\pm'(0)+o(1),
     \qquad
     \partial_\eta\theta_\pm=\tfrac12\eta L+o(L).
\]
For the first use the simple end coordinates of
\eqref{e:shear-reading} and $\lambda_\xi=-1+o(1)$.
For the second the motion of $x$, the Jacobian and
the smooth part of the weight cost $O(1)$ in the
integral since $\lambda_\eta=O(h)$. Differentiating
the signed eigenvalue at fixed $x$ gives
$\eta/x+O(h/|x|^3+h^{1/2-\rho_*}|x|+h)$.
The logarithm comes from integrating $\eta/x$
with the weight at zero. These estimates bound
the scaled derivatives of all partial phases, so
the same conjugation by diagonal propagation as
in \eqref{e:axis-phase} gives errors $o(1)$ with
both derivatives. The two entries acquire phases
$\theta_+-\theta_-$ and $\theta_++\theta_-$,
respectively, proving \eqref{e:axis-constant-phase}.

To keep track of orientation start the two halves
at the point of the entering graph over each centre.
This point cancels from $U$. With $C=W_L$ in
\eqref{e:small-angle-data} we have
$e^{i\pi P}=\overline{U^t U}$, so at the pole
\[
                \dd P=-\frac2\pi U^t S(\dd R).
\]
Left multiplication by this real rotation $U^t$
preserves orientation on the symmetric trace free
matrices, as does conjugation by the rotations in
\eqref{e:small-angle-time}. The coordinate
$P_1=(-V_{\rm E}+iW_{\rm E})/2$ reverses it.
Thus $\dd P_1$ is $\dd R/\pi$ followed by an
orthogonal map of negative determinant, up to an
exponentially small error. Indeed apply
\eqref{e:small-angle-time} at $s_f$ as in the
proof of \eqref{e:return-differential}. Derivatives
of the conjugating rotation multiply $P=0$ at
the pole.

Let $b_1$ denote $b$ in \eqref{e:axis-slope-variation}
and use $Y$ of that calculation. At the pole we get
\[
   |\partial_\xi P_1|\sim c_\eta/h,\qquad
   YP_1=b_1\partial_\xi P_1+O(L),\qquad
   \Im(\overline{YP_1}\,\partial_\xi P_1)
                  \sim \frac{c_\eta\eta B L}{\pi h}.
\]
Indeed $Y^y\to(1,0)$ and $R_\zeta=O(1)$ by the
$\zeta$ derivative at fixed $\lambda,\eta$ in
Section~\ref{s:central-projection} and $\lambda_\zeta=O(h)$.
Now $-h^2 b_1$ has the sign of $a_2^\circ$ and
is asymptotic to it along successive returns,
since $|a_2^\circ|/\sqrt h\to\infty$ by
Theorem~\ref{t:axis-slope}. The formula for
$\bar h^3$ follows from
$\bar D_3=d_2e^{u_\infty}Y$. Dividing the real
part of $\overline{YP_1}\,\partial_\xi P_1$ by
its imaginary part gives the inclination as in
the proof of \eqref{e:axis-slope-gain}.

Finally $Z^\xi\sim-\epsilon_2 h/c_\eta$
by \eqref{e:return-second}. The transverse
coefficients are $o(h)$, so the derivative of
$\xi_\infty$ gives the stated $Z^x$. The second
row $T_2=X_2(0)$ of \eqref{e:return-damped}
in $v$ units is $(q_*/g_*)\partial_x$ at fixed
$y$, hence $(1+o(1))e^{-\tau_*}\partial_\xi$.
In the new basis its coefficient along $Z$ is
therefore
\[
      \Re(\bar\omega\, T_2P_1)\sim
                  -\epsilon_2 c_\eta e^{-\tau_*}/h ,
           \qquad \omega=ZP_1 .
\]
The multiplier in \eqref{e:return-damped} is
$(1+o(1))e^{-20\Pi}$ since $P_{22}=1+O(\chi)$
and $\Pi\chi=o(1)$. The final lapse change from
$v$ units has ratio $1+o(1)$. Before division
by $\bar h$ the errors from the transport, the
rotation and variation across the box are
$O(\bar h e^{-(20-C\nu)\Pi})$ by the proof of
\eqref{e:return-rows}. This is negligible since
$\tau_*\le\Pi/20$, proving \eqref{e:axis-constant}.
\end{proof}
\section{Curvature in the remaining affine time}
\label{s:affine-curvature}

The most rapid growth of curvature in affine time
occurs during the change of axis. At that stage the
velocity of the fitted solution is already close
to one. The two optical vectors that exchange roles
contribute comparable amounts to the energy of
the observer for a short interval. This determines
a critical power for the integral of the curvature
along the geodesic.

\begin{theorem}\label{t:affine-curvature}
For the geodesics with infinitely many passages
constructed in Theorems~\ref{t:central-observers},
\ref{t:launch-directions}, \ref{t:central-curves}
and~\ref{t:central-volume}, write
$\Delta=\lambda_*-\lambda$ for the remaining
affine time, and $K=R_{abcd}R^{abcd}$. Then
\begin{equation}\label{e:affine-signs}
     \liminf_{\Delta\downarrow0}\Delta^2 K=-\infty,
     \qquad
     \limsup_{\Delta\downarrow0}\Delta^2 K=+\infty .
\end{equation}
For the complex invariant $\II=\tr\cW^2$ we have
\begin{equation}\label{e:affine-exponent}
  \limsup_{\Delta\downarrow0}
       \frac{\log(1+|\II|)}{\log(1/\Delta)}=\frac{22}{9},
       \qquad \lim_{\Delta\downarrow0}\Delta^{22/9}|\II|=0 .
\end{equation}
Every value in $[2,22/9]$ is a subsequential limit
of this quotient. For $a>0$,
\begin{equation}\label{e:affine-integral}
     \int^{\lambda_*}|\II|^a\,\dd\lambda<\infty
                        \quad\Longleftrightarrow\quad a\le9/22 .
\end{equation}
At equality put $L_1=\log(1/\Delta)$,
$L_{i+1}=\log L_i$ and
$W_m=(L_1\cdots L_m)^{5/11}$.
For every fixed $m\ge1$,
\begin{equation}\label{e:affine-critical}
 \int^{\lambda_*} W_m|\II|^{9/22}\,\dd\lambda<\infty,
           \qquad \Delta W_m|\II|^{9/22}\longrightarrow0 .
\end{equation}
With the extra weight $L_m^\epsilon$ for any
$\epsilon>0$ the integral diverges and the upper
limit is infinite.
\end{theorem}

We prove the assertions for any causal geodesic
through the successive central observations of
Section~\ref{s:central-observers} satisfying
\eqref{e:null-sign} and $\mu N_0\le h^{10}|\pi_x(0)|$
from some step onwards. For \eqref{e:affine-signs}
we first use a favourable end infinitely often.
Corollary~\ref{c:central-both} will give both
signs for every such history. We use the common times
\eqref{e:central-time} and take the small losses
there sufficiently small.

Normalize the last fit as in
Theorem~\ref{t:central-height} and retain its
notation $\tau_*,b$ for the area time and the
exponential of half the Ernst height.

\subsection{Energy and affine length}

Keep a single affine normalization on the
geodesic. Use subscripts on $N,H$ to indicate
time units. For example in the entering time
$t$ the Hamiltonian is
$H_t=(|D\pi|^2+\mu^2N_t^2)^{1/2}$ and
$\dd\lambda/\dd t=N_t^2/H_t$. Write
\[
   p=|\pi_x(0)|,\quad L=\log(1/h),\quad
   \cB=3\log(1/\bar h),\quad T=\tau_*+v,\qquad
                        v=g_*(s-s_*).
\]
Here $\cB\asymp\Pi\asymp h^{-2}$ by
\eqref{e:central-scale}. As in
Theorem~\ref{t:central-beam} we have
$\sigma\pi_x\asymp|\pi|\asymp p$ in the
entering labels throughout the step. We shall
use
\begin{equation}\label{e:affine-transfer}
 \begin{aligned}
   e^{-\Pi+\tau_*}&\asymp h^2 e^{u_\infty} b,
       &\Pi&=\cB+\tau_*+O(L),\\
   \bar N_0&\asymp N_0 h^{-2}e^{-21\Pi},
       &\bar p&\asymp h\bar h p ,\\
   |\bar d_2\bar a_2^\circ|&\asymp
              \frac{e^{-20\Pi-\tau_*}}{h\bar h} .
 \end{aligned}
\end{equation}

For the first comparison take the entering
$t$ lapse to be one at $x_c$ by a constant
homothety as in Theorem~\ref{t:angular-transfer}.
The fitted $s$ lapse at $(s_*,w_*)$ agrees with
the actual one, comparable to $h^{-2}e^{-\Pi}$
by \eqref{e:axis-slope}. By
\eqref{e:angular-metric} the former is
\[
     e^{-\tau_*+u+\widehat P/2}\sqrt{\widehat c^2-\widehat d^2}
                    \asymp e^{-\tau_*+u_\infty} b .
\]
Indeed $\widehat c\asymp1$, $|\widehat d|=o(1)$.
At $\xi=0$ the difference $u-u_\infty$ is
exponentially small by \eqref{e:small-angle-time}.
The same holds for the changes in $u,\widehat P$
over $|\xi|\le e^{-\tau_*}$ by their spatial
equations as after \eqref{e:central-Q}. This proves
the comparison. Now use \eqref{e:affine-height}
and \eqref{e:axis-slope-gain}, in particular
$-u_\infty=\cB+O(L)$.

Return to the original metric. At fixed
labels in the last box the initial contraction
to $s_*$ is $\Pi+O(1)$ as in
\eqref{e:return-initial-gap}. In $v$ units
the subsequent logarithmic rate of the lapse
is $-1+O(\chi)$ by \eqref{e:return-flat} and
\eqref{e:return-flat-gap}, with $\Pi\chi=o(1)$.
The last lapse change has bounded ratio and
inverse. This gives the second line of
\eqref{e:affine-transfer} for the lapse.
For $\bar p$ use the proof of \eqref{e:null-next}
and $|Z^x|\asymp |Z|\asymp h$ by
\eqref{e:axis-direction}.

For the last line consider the second optical
row. At $w_*$ its initial vector $T_2=X_2(0)$ in
$v$ units is parallel to $\partial_\xi$ and has
size comparable to $q_*\asymp e^{-\tau_*}$ as in
Proposition~\ref{p:return-plane}. In the basis
$(Z,E_1,E_2)$ of the new chart the first component
satisfies
\[
        |\Re(\bar\omega\, T_2P_1)|\asymp q_*/h .
\]
Indeed $|\partial_\xi P_1|\asymp h^{-1}$ and
the ratio of the first to the second component
tends to infinity in modulus by the inclination
calculation in Theorem~\ref{t:axis-slope}.
By \eqref{e:return-damped} this component is
multiplied by a factor comparable to $e^{-20\Pi}$
before division by $\bar h$ in the chart.
The error from the transport, final rotation,
and variation over the smaller box together
is $O(\bar h e^{-(20-C\nu)\Pi})$ before division,
by the estimates for \eqref{e:return-rows}.
It is negligible since $\tau_*\le\Pi/20$.
This proves the last comparison throughout
the smaller box.

Consequently, on successive observations,
\begin{equation}\label{e:affine-entry}
   -\log p=(1+o(1))L,\qquad
       (63-o(1))L\le-\log N_0\le 67L .
\end{equation}
Indeed $\tau_*\le C\epsilon h^{-2}\le\cB/20$
by \eqref{e:central-time} for small $\epsilon$,
and the logarithmic scales preceding each new
one sum to lower order.

Throughout $0\le v\le20\Pi$ we claim
\begin{equation}\label{e:affine-switch}
 \begin{aligned}
      N_v&\asymp N_0 e^{u_\infty} b e^{-T},\\
      H_v&\asymp p\big(e^{-T}+h e^{-\cB}\big),\\
      \Delta&\asymp N_v^2/H_v .
 \end{aligned}
\end{equation}
The first estimate follows from the same lapse
calculation. For the second, $q_*\asymp e^{-\tau_*}$
by constancy of the ratio of area to longitudinal
speed in the fit. The second row of
\eqref{e:return-damped} has contraction with
$\pi$ of magnitude comparable to $p e^{-T}$.
Indeed its initial direction in the entering
labels is $\partial_x+O(h^4)$, and the error
in that equation is negligible relative to
$q_* e^{-v}$. The first row contributes less.
The third row is negligible up to $v=3\Pi/4$.
After this time the proof of
\eqref{e:central-beam-final} gives this row on
the ray as a multiple of $\bar h^3 Z$ at $w_*$
plus $o(h\bar h^3)$, with multiplier bounded
above and below in modulus. In fact the error
at the centre is $O(e^{-2v+C\nu\Pi})$ and the
displacement costs $O(e^{-(1-C\nu)\Pi-\Pi/4})$.
Both are sufficient by \eqref{e:return-size}.
Now use \eqref{e:axis-slope-gain} and
\eqref{e:axis-direction}. The mass term is
negligible by \eqref{e:affine-entry} and the
lapse estimate.

To prove the length estimate we first establish
its counterpart near entry,
\begin{equation}\label{e:affine-early}
   \Delta\asymp N_t^2/(h^2 p)
                  \qquad(0\le t\le\theta h^{-2}/2).
\end{equation}
By \eqref{e:null-affine} the entire length after
this step is bounded by $C\bar h^{-4}\bar N_0^2/\bar p$,
using \eqref{e:affine-transfer} to sum. On the
last interval the first two lines of
\eqref{e:affine-switch} give exponential decay
of $N_v^2/H_v$ at least at rate one up to
bounded factors. Thus at $s_*$ the remaining
length is at most $C N_s^2 e^{\tau_*}/p$.

Between $s=\theta$ and $s_*$ we have on the ray
\[
   (\log N_s)'\le-\kappa+|A|
       \le\begin{cases}
         C/h&(\theta\le s\le s_0),\\
         C&(s_0\le s\le s_*).
       \end{cases}
\]
Indeed apply \eqref{e:slab-constraints} with
$X f_\sigma$ bounded and $f_\sigma$ bounded
below by $c h$ on the first interval and by a
positive constant on the second. The transverse
errors are exponentially small by
\eqref{e:fixed-area-bound} and \eqref{e:long-fit}
with the mixed field estimates. Using
$H_s\gtrsim q p$, $q^{-1}\le C e^{C\epsilon h^{-2}}$
and the length bound at $s_*$ yields
\begin{equation}\label{e:affine-intermediate}
        \Delta\le N_t^2\exp(C/h+C\epsilon h^{-2})
               \qquad(\theta\le s\le s_*) .
\end{equation}
On $0\le s\le\theta$ the logarithmic rate
of $N_t$ along the geodesic in $t$ is between
$-2$ and $-1/2$ by \eqref{e:slab-long}, and
$H_t\asymp h^2p$. Thus \eqref{e:affine-intermediate}
extends back to $s=\theta/2$, and for the earlier
half the contribution from $s\ge\theta$ is negligible
on taking $\epsilon$ small compared with $\theta$.
Integration, using one unit of $t$ for the lower
bound, proves \eqref{e:affine-early}.

Apply \eqref{e:affine-early} at the next entry.
By \eqref{e:affine-transfer} the resulting length
is comparable to $N_v^2/H_v$ at $v=20\Pi$.
Integrating backwards, with the first two
lines of \eqref{e:affine-switch}, proves the last
line there on the whole interval.

\subsection{The critical power}

At the two times used in
Corollary~\ref{c:central-kretschmann} we have
$N_t^4|K|\gtrsim h^2$ with opposite signs of $K$.
Indeed the clock comparison at the end of
Section~\ref{s:harmonic-slab} gives lapse ratio
$1+o(1)$ and $t=O(h^{-1}\log(1/h))$.
Thus $\Delta^2|K|\gtrsim h^{-2}p^{-2}$ there by
\eqref{e:affine-early}. This proves
\eqref{e:affine-signs}.

Write $Y=-\log N_t$ up to $s_*$.
On $s\le\theta$ we have $N_t^4|\II|\le C$
by Gauss and Codazzi, using \eqref{e:slab-first}
and the bounds through one optical derivative
in the proof of \eqref{e:slab-long}. On the
rest of the interval up to $s_*$ a polynomial
bound in $1/h$ suffices, by
\eqref{e:fixed-area-reference}, \eqref{e:long-two}
and the transverse decay. On $s\le\theta/2$
the quotient in \eqref{e:affine-exponent} is
therefore at most
\[
                  \frac{4Y+O(1)}{2Y-(3+o(1))L}
\]
by \eqref{e:affine-entry} and \eqref{e:affine-early}.
Here $Y\ge60L$ and at $t=h^{-1/2}$ we have
$L=o(Y)$. For $\theta/2\le s\le s_*$ the
same quotient is at most $11/5$ for small $h$,
since $Y\gtrsim\theta h^{-2}$ and
\eqref{e:affine-intermediate} has $C\epsilon$
arbitrarily small compared with $\theta$.

On the last interval \eqref{e:affine-switch}
gives, uniformly,
\begin{equation}\label{e:affine-logs}
    -\log N_v=\cB+T+O(L),\qquad
    -\log\Delta=2\cB+2T-\min(T,\cB)+O(L).
\end{equation}
Also $N_v^4|\II|\le C$ by \eqref{e:return-flat}
and \eqref{e:return-flat-gap}. For $T\le11\cB/20$
this bounds the quotient by $124/51+o(1)$.
In particular everywhere so far there is a
uniform gap below $22/9$.

We now show that
\begin{equation}\label{e:affine-late}
             N_v^4|\II|\asymp\bar h^2
                   \qquad (T\ge11\cB/20).
\end{equation}
Use the fit made at $s_*$. At the last point
of the ray, $v=20\Pi$, the modulus of
$P_1=(-V_{\rm E}+i W_{\rm E})/2$ is comparable
to $\bar h$ by the expansion following
\eqref{e:return-new-fields} and $|\bar x|\asymp1$
at the next entry by \eqref{e:null-conclusion}.
The area time on the ray is $T+O(1)$ by the
estimate of $\tau_v$ in the proof of
\eqref{e:return-weak-current}. Its position in
the entering labels differs from the last one by
at most
\[
    C(1+\Pi)^C\big(e^{-T}+e^{-(1-C\nu)\Pi}\big)
\]
by \eqref{e:central-beam-final}. The cone
coordinate $\xi$ differs from its limit at
each label by $O((1+\Pi)^C e^{-T})$ as in
\eqref{e:return-differential}. The limits have
bounded first derivatives by \eqref{e:null-end}
and the centring calculation there.

Consequently the matrix $P$ in
\eqref{e:small-angle-data} varies by $o(\bar h)$
between these points. Its derivatives cost at most
$e^{C/h}$ and the lower bound
$s_{\min}\ge e^{-C/h}$ persists, by the comparison
of nearby jumps following \eqref{e:return-spectrum}
and \eqref{e:central-gap}. In
\eqref{e:small-angle-time} the error is at most
$C e^{C/h-2T/3}=o(\bar h)$ since
$2T/3-\cB/3\ge\cB/30$ and $\cB\asymp h^{-2}$.
The rotations in that estimate preserve the norm,
so comparison with the last point gives
\[
             |U_{\rm E}|\asymp\bar h,\qquad
                             |R_{\rm E}|=o(\bar h).
\]
Use the triangular axes and lapse $N_s/\widehat c$
as in \eqref{e:return-new-fields}, with
$r_1=V_{\rm E}, Q_1=W_{\rm E}$ at the current point.
The errors there are now $o(\bar h)$. Indeed
$|\widehat d|\le C(1+\Pi)^C e^{-T}$ by the
area equations, and the optical derivatives of
the fields cost at most
$e^{C\nu\Pi}(e^{-T}+e^{-\Pi})$ by the unscaled
derivative estimates of \eqref{e:return-weak-current}
and \eqref{e:return-flat-gap}. The same estimate
covers derivatives of the triangular rotation
and lapse change. These errors are $o(\bar h)$
for small $\nu$ by \eqref{e:return-size}.
The leading Weyl matrix is $O(\bar h)$, so
\eqref{e:second-weyl} gives, up to conjugation,
\[
       (N_s/\widehat c)^4\II
         =\tfrac12(V_{\rm E}-i W_{\rm E})^2+o(\bar h^2).
\]
Its modulus is comparable to $\bar h^2$ and
$\widehat c/g_*\asymp1$. This proves
\eqref{e:affine-late}.

Put $y=e^{-T}/(h e^{-\cB})$. By
\eqref{e:affine-switch} and \eqref{e:affine-late},
\[
 \begin{aligned}
     \Delta|\II|^{9/22}
       &\asymp \frac{\bar h^{9/11}N_v^{4/11}}
                           {p(e^{-T}+h e^{-\cB})}\\
       &\asymp
         \frac{1}{p h}
          \left(\frac{N_0 h^4 b}{|d_2 a_2^\circ|}\right)^{4/11}
                         \frac{y^{4/11}}{1+y}.
 \end{aligned}
\]
For the second line use \eqref{e:axis-slope-gain}.
With the steps indexed by $j$, write
\[
    S_j=\frac{N_0 h^4 b}{|d_2 a_2^\circ|},\qquad
    R_j=\frac{S_j^{4/11}}{p h},\qquad h=h_j .
\]
The integral of $|\II|^{9/22}$ on this late part
and the maximum of $\Delta|\II|^{9/22}$ there
are both comparable to $R_j$. Indeed
$\dd\lambda\asymp\Delta\,\dd v$, $\dd v=-\dd y/y$
and the interval contains $1\le y\le2$.

The factor $R_j$ obeys a simple recurrence.
By \eqref{e:affine-transfer} and
\eqref{e:axis-slope-gain},
\[
   \frac{\bar N_0}{|\bar d_2\bar a_2^\circ|}
       \asymp \frac{N_0\bar h}h e^{-\Pi+\tau_*}
       \asymp N_0\bar h h e^{u_\infty} b
       \asymp \bar h^4 S_j .
\]
Thus by the height bound \eqref{e:affine-height},
\begin{equation}\label{e:affine-recur}
        S_{j+1}\asymp h_{j+1}^8 S_j,\qquad
        R_{j+1}\asymp h_{j+1}^{10/11}R_j .
\end{equation}
In particular $R_j=h_j^{10/11+o(1)}$ by
\eqref{e:central-scale}. Throughout the late
part $L_1\asymp h_j^{-2}$ by \eqref{e:affine-logs},
so $L_i\asymp h_{j+1-i}^{-2}$ for each fixed
$i$. Iterating \eqref{e:affine-recur} gives
\[
             W_m R_j\asymp_m R_{j-m}.
\]
These bounds sum. With the extra factor
$L_m^\epsilon$ they tend to infinity since
$\log L_m\asymp h_{j-m}^{-2}$. This proves both
claims at the critical power, including
\eqref{e:affine-critical}. On the earlier parts
the uniform gap below $22/9$ already gives
integrability and decay with any of these weights.

Finally, for $1\le y\le2$ we have
$T=\cB+O(L)$. By \eqref{e:affine-logs} and
\eqref{e:affine-late} on this whole interval
\[
      -\log\Delta=3\cB+O(L),\qquad
             \log|\II|=\tfrac{22}{3}\cB+O(L).
\]
Its affine length is $\exp(-3\cB+O(L))$.
This proves divergence for $a>9/22$ and
attainment of the upper exponent along a
sequence. Continuity from the earlier times
$t=h^{-1/2}$ gives the remaining subsequential
limits. This proves Theorem~\ref{t:affine-curvature}.
\section{The tidal force along the observer}
\label{s:affine-tides}

The tidal force has a different critical power
from the scalar invariant in
Theorem~\ref{t:affine-curvature}. Its integral
at that power receives a large contribution
from the initial part of each step, when the
observer is travelling towards the reversal.
The force from the final change of axis makes
only a summable contribution.

Let $\mathcal T$ denote the norm of the operator
$J\mapsto R(J,\dot\gamma)\dot\gamma$ on the rest
space, or on the screen
$\dot\gamma^\perp/\RR\dot\gamma$ for light.
The dot is differentiation in the affine
parameter $\lambda$. As before write
$\Delta=\lambda_*-\lambda$.

\begin{theorem}\label{t:affine-tides}
Along the geodesics of
Theorem~\ref{t:affine-curvature},
\begin{equation}\label{e:affine-tides}
      \limsup_{\Delta\downarrow0}
            \frac{\log(1+\mathcal T)}{\log(1/\Delta)}=2 .
\end{equation}
For $a>0$ and $b\in\RR$ the integrals near the
endpoint satisfy
\[
 \begin{aligned}
       \int^{\lambda_*}\mathcal T^a\,\dd\lambda<\infty
             &\quad\Longleftrightarrow\quad a<1/2,\\
       \int^{\lambda_*}\frac{\sqrt{\mathcal T}}
                  {|\log\Delta|^b}\,\dd\lambda<\infty
             &\quad\Longleftrightarrow\quad b>3/4 .
 \end{aligned}
\]
\end{theorem}

We first estimate how soon the high velocities
have left the cone of the fitted solution. We
shall use the last fit of the step, centred at
the selected minimum. Put $t_a=e^{-\tau}$ and
use $\xi=0$ for the cone centre, with the
normalization of Section~\ref{s:affine-curvature}.

\subsection{From the centre to both characteristics}

Use $A_\pm=U\pm R$ in the notation of
Section~\ref{s:jacobi-cone} for the Ernst
solution at the positive pole. With
$D_a=t_a\partial_\xi$, on the entire cone
$|\xi|\le t_a$ we have
\begin{equation}\label{e:affine-quiet}
       |A_\pm|+|\nabla_{D_a} A_\pm|
              \le C h^{-C} e^{-3\tau/4}
              \qquad(\tau\ge C_0\log(1/h)).
\end{equation}
Here $C_0$ can be increased after the exponent
on the right has been fixed.

At $\xi=0$ use \eqref{e:height-local}. In
\eqref{e:small-angle-power} this gives
\[
  |B_\pm(w)-B|+|w\partial_w B_\pm(w)|
                  \le C(|w|/l_h)^{3/4}
                            \qquad (|w|\le c l_h)
\]
with the corresponding H\"older bounds.

Since $P=0$, the powers in
\eqref{e:small-angle-circle} are absent.
On putting $w=2t_a\cos\theta$ the difference
from the identity is thus bounded by
$C h^{-C}t_a^{3/4}$ in $C^{1/2}$ on the circle,
also through one $\tau$ derivative. Indeed the
two banks agree in this expression at the two
ends by unitarity. Apply the factorization on
the disk and take the coefficients at zero
as in the proof of \eqref{e:small-angle-time}.
Only $B$ and its inverse occur from the
constant factors, both bounded by \eqref{e:height-local}. Thus
$|A_\pm(\tau,0)|\le C h^{-C}t_a^{3/4}$ for
$t_a\le h^{C_1}$ with $C_1$ fixed sufficiently
large.

To propagate this estimate write $t=t_a$ for
the moment and $F_\pm=t^{-1/2}A_\pm$. Then
\[
       \nabla_{\partial_t\pm\partial_\xi}F_\pm
                                      =-F_\mp/(2t).
\]
On $0\le\xi$, $t-\xi\ge d>0$, $t+\xi\le h^{C_1}$
let $M_\pm$ be the suprema of $t^{-1/4}|F_\pm|$.
Integrate from the axis at $t-\xi$ for $F_+$
and from the axis at $t+\xi$ for $F_-$.
This gives
\[
     M_+\le C h^{-C}+2M_-,
       \qquad M_-\le C h^{-C}+2(2^{1/4}-1)M_+ .
\]
The product of the two coefficients is below
one. Letting $d\downarrow0$ proves the bound
up to the characteristic by continuity. Reverse
the roles for $\xi\le0$.

On a fixed flat section after $s_0$ the
currents and their first optical derivatives
cost only powers of $1/h$. Indeed
\eqref{e:long-two} and its proof give such
bounds in the moving frame. The transformation
to the triangular frame uses a rotation whose
first derivatives in $\partial_s,X$ are bounded
by $C(|H|+|\mathsf V|)$ by triangularity of
the coframe, with $H,\mathsf V$ of
\eqref{e:areas}. The time derivatives of the
shears follow from \eqref{e:area-wave}. Now
use $f_\pm\asymp1$ to change to area coordinates
and the linear current formulas after
\eqref{e:return-weak-current} for the Ernst step.
The current maximum cannot increase. Commuting
$\nabla_{D_a}$ through the equations in
Section~\ref{s:jacobi-cone} gives at least unit
damping of the maximum of the two differentiated
currents, with source at most $C\max|A_\pm|^3$.
In fact the transport directions have commutator
$-D_a$ with $D_a$, the mixing still has
nonpositive rate and the curvature commutator
is cubic. Thus the maximum stays polynomially
bounded, then decays as asserted by integration
from $\tau=C_1\log(1/h)+\log 2$. This proves
\eqref{e:affine-quiet}.

\subsection{A longitudinal measurement}

In a clock $t$ write $\dot\gamma=(H_t/N_t)(n+u)$
in the normal and spatial frame, and put
\[
                  F_t=(N_t^2/H_t)^2\mathcal T .
\]
Thus $\sqrt{\mathcal T}\,\dd\lambda=\sqrt{F_t}\,\dd t$.
The quantity $F_t$ is the norm of the matrix
\[
    N_t^2\g(R(S_j,n+u)(n+u),S_i),\qquad
     S=I-\frac{u u^t}{1+\sqrt{1-|u|^2}},
\]
where $S_i$ are the spatial columns. Indeed for a
timelike tangent add $u_i(n+u)/\sqrt{1-|u|^2}$
to the columns to obtain an orthonormal rest frame.
For light $S$ projects onto the screen in the slice.

Return to the entering harmonic time $t$, $s=h^2 t$.
We claim that
\begin{equation}\label{e:affine-incident}
         F_t\le C h\quad(0\le s\le s_*),\qquad
         F_t\ge c h\quad(\theta/4\le s\le\theta/2).
\end{equation}
In the exact fitted solution the longitudinal
measurement has a useful formula. Put
$L_\sigma=\mathsf P+\sigma\mathsf R$ and
$l=\partial_t+\sigma X$. Then, for $i,j=1,2$,
\begin{equation}\label{e:affine-sachs}
 \big(\g(R(e_j,l)l,e_i)\big)_{ij}
    =(\partial_t+\sigma\nabla_x)L_\sigma+
       (2\kappa-2\sigma\alpha_3-2c+\sigma d)L_\sigma .
\end{equation}
Indeed the null field has acceleration
$(c-2\kappa+2\sigma\alpha_3)l$ by the metric
following \eqref{e:slab-constraints}. Its
screen derivative $H+\sigma\mathsf S$ has trace
$-c+\sigma d$ and trace free part $-L_\sigma$.
The curvature matrix is the acceleration
coefficient times the screen derivative minus
its covariant derivative along $l$ and its square.
Taking trace free parts gives the formula since
the curvature trace vanishes. Here we use the
frame of \eqref{e:slab-null}, so the screen
connection acts by $\sigma[\mathsf Q_x,\cdot]$.

Through $s_0$ the fit has
$|L_\sigma|+|\nabla_x L_\sigma|\le C h$
and $|\kappa|+|\alpha_3|\le C$ by the estimates
for \eqref{e:slab-long} and
\eqref{e:fixed-area-reference}. The shear is
transported on the opposite characteristic, so
\eqref{e:slab-null} gives
\[
  (\partial_t+\sigma\nabla_x)L_\sigma
       =2\sigma\nabla_x L_\sigma+(d-\sigma c)\mathsf R .
\]
Thus \eqref{e:affine-sachs} is $O(h)$.
Up to $\theta$, in fixed neighbourhoods of
$x=\pm 3^{1/3}$ we have in addition
\[
     |L_\sigma|\ge c h,\qquad
             |\nabla_x L_\sigma|\le C(h^2+\theta h).
\]
In fact at entry $|L_\sigma|^2=(r^2+Q^2)/2+O(h^3)$
by \eqref{e:return-entry} and \eqref{e:areas}.
Hence $|L_\sigma|\gtrsim h$ initially in slightly
larger neighbourhoods separated from $x=0$.
The characteristic displacements cost $O(\theta)$
and the change of norm along the transport
characteristic costs $O(\theta h)$. The initial
covariant derivative is $O(h^2)$, and commuting
once by \eqref{e:slab-commute} costs $O(h^3)$
per unit time along that characteristic.
Since $|\kappa-1|+|\alpha_3|\le C(h+\theta)$,
the right side of \eqref{e:affine-sachs} is
$2L_\sigma+O(h^2+\theta h)$ in this region.
Taking $\theta$ small compared with the initial
lower bound in units of $h$ gives the claim
for the fit.

Between $s_0$ and $s_*$ use the bounds of
\eqref{e:long-two} in the fit. In $s$ units
the right side of \eqref{e:affine-sachs} is
at most $C K^{3/2}$ for the majorant $K$ there,
since $|\nabla_x(\mathsf P,\mathsf R)|\le C K^{3/2}$
by the proof of that estimate. Conversion to
$t$ units gives $C h^4 K^{3/2}\le C h$.

For the comparison on the actual ray the
curvature in $N_t$ units is bounded, by the
optical derivative bounds used in
Section~\ref{s:affine-curvature}. In the moving
frame $|u-\sigma e_3|+\sqrt{1-|u|^2}\le C h^2$
by \eqref{e:null-transport} and
\eqref{e:central-mass}. Thus the replacement
by the longitudinal measurement costs $O(h^2)$.
On the first logarithmic interval
\eqref{e:slab-first} already gives $F_t\le C h$
by Gauss and Codazzi. Thereafter the error in
the longitudinal curvature from passage to the
fit is $O(h^2)$ as well. Indeed use
\eqref{e:slab-match} with one further derivative,
recovering the trace pair by
\eqref{e:slab-constraints}. The costs are fixed
powers of $1/h$ and $e^{\gamma' t}$ for arbitrarily
small $\gamma'$ as in \eqref{e:angular-early},
absorbed by taking the logarithmic interval
long enough. The mixed and transverse terms
obey the same bounds there. From $\theta$ on
use \eqref{e:fixed-area-bound} and
\eqref{e:long-backward} with the same constraints.
This proves \eqref{e:affine-incident}, since on
the indicated lower interval the ray stays in
the chosen region by \eqref{e:null-conclusion}
and the displacement bound.

\subsection{Integration along the geodesic}

From $s_0$ to $s_*$ the ray stays within
$C e^{-a_*/h^2}$ in the fitting labels of the
endpoint of its incident sign on the exact
central segment, for a fixed $a_*>0$.
Indeed the proof of \eqref{e:central-curve-end}
bounds both the change of the transverse labels
and the departure of $\xi+\sigma\rho$ from the
centre coordinate by this amount throughout.
The $x$ derivative of $\xi+\sigma\rho$ is
bounded below there. By \eqref{e:long-two} the
cost of this displacement in curvature in $s$
units is still exponentially small, taking the
losses as in Section~\ref{s:central-curves}.

Consequently, with $L=\log(1/h)$, for $A$ a
sufficiently large fixed constant,
\begin{equation}\label{e:affine-tail}
    F_s\le C h^8\quad(A L\le s\le s_*),\qquad
    F_v\le C\chi\quad(0\le v\le20\Pi).
\end{equation}
For the first, on the characteristic the area
time increases at rate $f_{-\sigma}\asymp1$.
By \eqref{e:affine-quiet} the Ernst currents
and one optical derivative are $O(h^8)$ there.
In the triangular area frame the physical
currents therefore agree to this precision
with $(V,W,X,Y)=(1,0,0,0)$, by the formulas
after \eqref{e:return-weak-current}. In area
lapse units the curvature is $O(h^8)$ by
\eqref{e:angular-metric} and Gauss and Codazzi,
since these constant currents give the flat
state. The ratio of lapses $\sqrt{c^2-d^2}$
and the normal boost factor $c/\sqrt{c^2-d^2}$
are bounded. For the second estimate use
\eqref{e:return-flat} and \eqref{e:return-flat-gap}.

We also record a bound on the conversion to
affine time on the intermediate interval,
\[
      \Delta H_t/N_t^2\le e^{C/h}
                           \qquad(\theta/2\le s\le s_*).
\]
From $s_0$ onwards compare on the same characteristic.
The logarithmic lapse rates differ by an exponentially
small amount, using \eqref{e:long-two} as above
and $u_3=\sigma+O(e^{-a_*/h^2})$ there, decreasing
$a_*$ if needed. Thus up to a constant normalization
$N_s^2/H_s$ is comparable to the fitted
$N_s^2/(q p)$ with $p=|\pi_x(0)|$. The latter
is proportional up to bounded factors to
$\exp(-2p_0-\tau/2)$ by \eqref{e:long-pressure}
and $q\asymp e^{-\tau}$. Since $p_0$ cannot
decrease on the characteristic, integration
using \eqref{e:affine-switch} at $s_*$ gives
$\Delta\le C N_s^2/H_s$ back to $s_0$.
For $\theta\le s\le s_0$ use $q\asymp1$ and
the lapse rate bound $C/h$ in the proof of
\eqref{e:affine-intermediate}. On $s\le\theta$
the lapse decreases exponentially in $t$ units.
This proves the conversion bound.

On the intermediate interval
$\log(1/\Delta)\gtrsim h^{-2}$ by
\eqref{e:affine-early}. Elsewhere the ratio
$\Delta H/N^2$ is bounded in the respective
time units by \eqref{e:affine-early} and
\eqref{e:affine-switch}. Thus
\eqref{e:affine-incident} and \eqref{e:affine-tail}
give the upper bound in \eqref{e:affine-tides}
and integrability for $a<1/2$. On
$\theta/4\le s\le\theta/2$ we have
$\Delta^2\mathcal T\asymp h$ and
$\log(1/\Delta)\asymp h^{-2}$. This gives
the lower bound in \eqref{e:affine-tides}.

Finally for $3/4<b<1$ integrate in $t$ up to
$s=A L$. For $s\le\theta/2$ we have
$\log(1/\Delta)\asymp L+t$ by
\eqref{e:affine-entry} and \eqref{e:affine-early}.
Use the lower bound $c h^{-2}$ afterwards.
By \eqref{e:affine-incident} the contribution
to the logarithmically weighted integral is
at most $C h^{2b-3/2}(1+L)$. The rest costs at
most $C h^2$ by \eqref{e:affine-tail} in $s,v$
units. These estimates sum by \eqref{e:central-scale}.
For $b=3/4$ the interval
$\theta/4\le s\le\theta/2$ alone contributes at
least a fixed positive constant at every step
by \eqref{e:affine-incident}. This gives the
logarithmic threshold and divergence at $a=1/2$.
The remaining cases follow by monotonicity of
the weight and finiteness of the affine length.
This proves Theorem~\ref{t:affine-tides}.
\section{The rate of tidal compression}
\label{s:central-collapse}

The size of the tidal force alone gives little
information about the volume of a small freely falling
body. The stretching can change direction many times.
Here the changes of axis allow us to compute the
compression from one return to the next. For light
the same calculation gives the area of a pencil of rays.

Use the affine parameter and remaining time $\Delta$
of Section~\ref{s:affine-curvature}. Write $V_J$ for
the volume of three Jacobi fields orthogonal to the
tangent, or the area of two on the screen for light.
Put $L_1=\log(1/\Delta)$ and $L_{i+1}=\log L_i$,
using each expression sufficiently near the endpoint.

\begin{theorem}\label{t:central-collapse}
On the geodesics of Theorem~\ref{t:affine-curvature}
every such $V_J$ tends to zero. More precisely, for
each fixed integer $m\ge1$ put
\[
             Q_m=L_1^{3/2}\prod_{i=2}^m L_i^2 .
\]
Then
\begin{equation}\label{e:central-collapse}
         Q_m V_J\longrightarrow0 .
\end{equation}
If the Jacobi fields vanish at a common sufficiently
late point and their affine derivatives there are
independent in the rest space or on the screen, then
$V_J$ is positive thereafter and for every $\epsilon>0$
\begin{equation}\label{e:central-optimal}
       \limsup_{\Delta\downarrow0} L_m^\epsilon Q_m V_J
                                          =+\infty .
\end{equation}
\end{theorem}

Thus the singularity is strong in the sense of
Tipler \cite{Tipler}. The upper bound also applies
to Jacobi fields with twist. Even the first
logarithmic power in \eqref{e:central-collapse}
cannot be replaced by a larger one.

\begin{proof}
We need only \eqref{e:null-sign} and the mass
bound of Theorem~\ref{t:central-beam} on the
successive observations from some step onwards.
All phase variations below preserve the mass
$\mu$. On a step put $p=|\pi_x(0)|$ and use
$(\delta w,\delta\pi/p)$ for the variation at
fixed time in the entering labels. The divisor
$p$ is evaluated on the central geodesic.

\smallskip\noindent\emph{An invertible family of variations.}
In these variables the fundamental matrix and
its inverse are bounded by a fixed constant at
every time in the step. In fact
\eqref{e:central-beam-cost} on the ray gives an
integrable bound for the norm of the linearized
generator with integral at most $C$. In the
notation there we use $p$ in place of $P$ for
normalization, a change by a bounded factor.
In particular, writing $D_t$ in the original
$t$ units,
\begin{equation}\label{e:central-hessian}
   \int_{\rm step}\frac{\|D_t\|^2}{H_t}\,\dd t
                                                \le C/p .
\end{equation}
The integral is unchanged on passing to $s$ or
$v$ units. The bounds use the coefficients on
the ray, so for this linear estimate one needs
no assumption on how long neighbouring rays
continue through the sequence.

The block taking $\delta\pi(0)/p$ to $\delta w$
is $o(1)$ throughout. Indeed in $s$ units the
input in the position equation is given by
\[
       p\,\partial_\pi^2 H_s
           =\frac{p}{H_s}D_s^t(I-uu^t)D_s,\qquad
                            u=D_s\pi/H_s .
\]
Up to $s_*$ the transverse rows divided by $q$
are $O(h^2)$, $\mu N_s/(pq)=O(h^8)$ and
$1-u_3^2=O(h^4)$ in the moving frame by
\eqref{e:null-transport} and \eqref{e:central-mass}.
The displayed matrix therefore has integral norm
$O(h^4)$ by \eqref{e:central-hessian}. After $s_*$
the entire generator has integral norm $o(1)$
as proved after \eqref{e:central-beam-final}.
Integration of the position equation proves
the block estimate.

Consequently a graph of variations
$|\delta\pi(0)|/p\le|\delta w(0)|$ over all
three position variables remains a graph with
slope bounded by $C$, and
$|\delta w|\asymp|\delta w(0)|$. Indeed the
top left block is uniformly invertible by the
inverse bound on the full matrix and the small
upper right block. The changes of spatial chart
restore the slope bound one. To see this let
$B=\partial w_f/\partial\bar w$ be the differential
of the chart in Section~\ref{s:shear-return}.
By \eqref{e:axis-direction}, the chart estimates
and \eqref{e:affine-transfer},
\[
    \|B\|\asymp \bar p/p\asymp h\bar h,\qquad
                  \|\partial_{\bar w} B\|
                             \le \bar h^2 e^{C\nu\Pi}.
\]
Since $\delta w_f=B\,\delta\bar w$ on this
graph, differentiating $\bar\pi=B^t\pi^f$ gives
\[
  \frac{|\delta\bar\pi|}{\bar p}
      \le C\frac p{\bar p}
       \big(\|B\|^2+\|\partial_{\bar w}B\|\big)
       |\delta\bar w|=o(1)|\delta\bar w|.
\]
Here we take the loss $\nu$
sufficiently small in \eqref{e:return-size}.

\smallskip\noindent\emph{Reduction to one Jacobi matrix.}
At a sufficiently late entry $\lambda_0$ vary the
initial position with the canonical covector $\pi$
fixed. Write $X$ for the resulting three by three
matrix of variations in the current labels at
fixed current time. It is invertible by the graph
estimate. In the timelike case project the affine
Jacobi fields to the rest space. In the null case
start with an orthonormal basis in the label norm
of the plane $\ker\pi$ and pass to the screen.
For each affine variation field $\mathcal Y$ in this
family,
\[
   \frac{\dd}{\dd\lambda}\g(\mathcal Y,\dot\gamma)
             =-\tfrac12\delta(\mu^2)=0 .
\]
Thus the rest projection subtracts a constant
multiple of the tangent and for light the chosen
fields remain orthogonal to it.
The resulting Jacobi matrix $J_0$ in a parallel
frame has zero Wronskian
$J_0^t\dot J_0-\dot J_0^t J_0$. Indeed initially
this skew form is the exterior derivative of
the momentum form on the slice, which vanishes
for constant covector components. Projection
along the affine tangent leaves the form unchanged
since the mass is fixed.

Synchronizing the variations at the same current
time adds only multiples of the tangent. Thus in
the timelike case the squared length corresponding
to a column $Y$ of $X$ is
$|Y|_\gamma^2+\pi(Y)^2/\mu^2$. For light the
selected two dimensional space maps onto the
current $\ker\pi$, and the squared length is
$|Y|_\gamma^2$. Hence $J_0$ is invertible and
\[
                \|J_0^{-1}\|\le
                 \|X^{-1}\|\,\|D_t\|/N_t .
\]
By \eqref{e:central-hessian} and
$\dd\lambda=N_t^2\,\dd t/H_t$ the integral of
$\|J_0^{-1}\|^2$ over the step is bounded by
$C\|X_{\rm in}^{-1}\|^2/p$, with $X_{\rm in}$
taken at entry.
On the next step this bound decreases by a
factor at most $C h\bar h$, since
$\bar X_{\rm in}=B^{-1} X_f$. The integral to
$\lambda_*$ is therefore finite.

By the Jacobi equation and the zero Wronskian,
every Jacobi matrix in the same parallel frame
has the form
\[
    J(\lambda)=J_0(\lambda)
     \left(C_0+\int_{\lambda_0}^{\lambda}
             (J_0^t J_0)^{-1}\,\dd\lambda'\, C_1\right)
\]
with constant matrices $C_0,C_1$. Thus
$V_J/V_{J_0}$ has a finite limit. For the fields
in \eqref{e:central-optimal} we can start the
integral at their common zero, with $C_0=0$ and
$C_1$ invertible. The integral is positive
definite thereafter, including at the limit,
so the ratio stays positive with positive limit.

\smallskip\noindent\emph{Transfer of the volume.}
Write $A_X$ for the Euclidean volume of the
selected position variations, or their Euclidean
area for light. Use the actual harmonic density
$\alpha=\sqrt{\det\gamma}/N_t$ without any
constant normalization. The length formulas give
\begin{equation}\label{e:central-jacobi}
       V_{J_0}=
       \begin{cases}
         \alpha H_t A_X/\mu &(\mu>0),\\
         \alpha H_t A_X/|\pi| &(\mu=0).
       \end{cases}
\end{equation}
For light use that on $\ker\pi$ the metric area
factor is $\sqrt{\det\gamma}|\pi|_\gamma/|\pi|$,
where the denominator uses the label norm.

Throughout the step $A_X$ stays comparable
to its entering value by the graph estimate.
The density has bounded ratio on the whole
box by $\alpha=N_t^2/|\det D_t|$ at entry,
\eqref{e:return-rows} and \eqref{e:axis-slope}.
Also $|\pi|\asymp p$ and $H_t\le C h^2p$,
with two sided comparison through $s=\theta/2$
by the proof of \eqref{e:affine-early}.
Write $W_j$ for $V_{J_0}$ at entry to step $j$.
It follows that $V_{J_0}\le C W_j$ on that
step and $V_{J_0}\asymp W_j$ at $s=\theta/2$.

The new density at the change of chart is
comparable to $\alpha h^2|\det B|$ by the lapse
change after \eqref{e:return-original}.
The volume $A_X$ is multiplied by
$|\det B|^{-1}$ in the timelike case. For
light the factor is
\[
                   \frac{|B^t\pi^f|}{|\pi^f|\,|\det B|} .
\]
Thus the determinant cancels in both cases.
By \eqref{e:affine-transfer} and
\eqref{e:central-jacobi},
\begin{equation}\label{e:central-compression}
           W_{j+1}\asymp\bar h^2\frac{\bar p}{p} W_j
                      \asymp h_j h_{j+1}^3 W_j ,
         \qquad h=h_j,\quad \bar h=h_{j+1}.
\end{equation}

Since $\log(1/h_{j+1})\asymp h_j^{-2}$, this
gives $W_j=h_j^{3+o(1)}$. On step $j$,
$L_1\le C h_j^{-2}$ by applying
\eqref{e:affine-entry} and \eqref{e:affine-early}
at the next entry. At $s=\theta/2$ we have
$L_1\asymp h_j^{-2}$ by the exponential decay
of the lapse up to that section. Hence for any
fixed $m$ and large $j$,
\[
   L_i\le C_m h_{j-i+1}^{-2}\quad (1\le i\le m)
\]
with two sided comparisons at $s=\theta/2$.
Apply \eqref{e:central-compression} over $m$
steps. We obtain
\[
       Q_m V_{J_0}\le C_m h_{j-m} W_{j-m}
\]
again with two sided comparison at that section.
The right side tends to zero, while multiplication
by $L_m^\epsilon$ there makes it tend to infinity
since $\log L_m\asymp h_{j-m}^{-2}$. The ratio
formula for arbitrary $J$ proves both assertions.
\end{proof}
\contentspart{The limiting metric and the size of the oscillations}
\section{A local test for a continuous boundary}
\label{s:vertical-limit}

An example of Ori \cite{Ori} shows that a strong
curvature singularity in the sense of Tipler can
occur at a continuous nondegenerate metric.
To test for a continuous extension we use an
open family of timelike curves. Parallel
coordinate lines in a nearly Minkowskian chart
carry a transverse interval to one of nearly the
same length. In the spacetime where the curvature
is measured these lines may all approach the
speed of light. In that case the length comparison
forces a whole null hypersurface to have zero
second fundamental form. This gives a test even
when individual null geodesics have zero tidal
force.

\begin{proposition}\label{p:vertical-limit}
Let $G$ be a smooth vacuum metric of Petrov type
I at a point of a four dimensional coordinate
ball $D$. There is an $\ep>0$ such that on $D$
the relation
\[
          G_1=F^*G_2,\qquad
     \|G_1-G\|_{C^0(D)}+\|G_2-m\|_{C^0(F(D))}<\ep
\]
is impossible for a $C^1$ local diffeomorphism
$F$ into $\RR^4$ and continuous metrics.
Here $m=\diag(-1,1,1,1)$ and type I means that
the self-dual Weyl matrix has distinct eigenvalues.
\end{proposition}

\begin{proof}
Suppose we have such maps $F_j=(T_j,X_j)$ and
metrics $G_{1j},G_{2j}$ with errors tending to
zero. Take Gaussian coordinates $(t,x)$ for $G$
on a smaller region throughout which the Weyl
eigenvalues are distinct. Thus
$G=-\dd t^2+\gamma(t,x)$. Orient time so that
$T_j$ increases to the future, taking a subsequence.
We work strictly inside a convex normal neighbourhood
of $G$ with uniform bounds on causal speeds in $t$.
In particular curves with $X_j$ constant, called
verticals below, can be followed in either direction
for a fixed short time in $t$ from points of a
smaller box. Use the local inverse and the speed
bound for continuation. Along a vertical
$0<\dd T_j/\dd t\le C$ by comparison of proper
times.

\smallskip\noindent\emph{Vertical intervals.}
The change of $T_j$ along each such interval
tends to zero uniformly. Indeed suppose some
intervals have changes converging to $d>0$.
Translate their images to start at zero, and
take a small closed ball inside the Minkowski
diamond between $0$ and $(d,0)$. Every point
of this ball has a lift between the vertical
tips. Moreover strictly timelike related pairs
in the ball have lifts connected by the lift
of their straight segment, for large $j$ depending
on the pair.

For the first assertion deform the vertical
segment between its tips into the polygon through
the specified point, using the target time as
parameter and linear interpolation in space.
All slopes stay in a strict timelike cone of $m$.
The deformation lifts with both endpoints fixed.
Indeed lifting is open by local inversion, and
the endpoints vary in discrete fibres. Every
lift is timelike, so it stays in a compact
subset of the source box by the speed bound
and the short $t$ interval. This gives closedness
by continuation, or by compactness of the paths
parametrized by target time using the inverse
derivative bound on that compact set at fixed $j$.
For the second assertion use the polygon through
both points. Inserting an intermediate vertex
by the same deformation with one vertex held
fixed preserves its lift. This argument requires
the metric estimate only on the image.

Pass to limits of the lifts on a countable dense
set in the ball. If $p,q$ in this set are strictly
timelike related, the time separation in $G$
of their limits $u_p,u_q$ equals the Minkowski
separation of $p,q$. Indeed the lifted segment
has length tending to that separation. For an
upper bound on its length compare first with
$G-\delta\,\dd t^2$ for fixed small $\delta>0$.
All the lifts are causal for this metric for large
$j$ and their lengths can only increase under
the comparison. Use the convex neighbourhood
bound, then let $\delta$ tend to zero. Here the
boxes may be taken small enough at the start
for a common convex neighbourhood estimate by
smooth dependence of the exponential maps.
Conversely the timelike geodesic of $G$ joining
the limits, with its endpoints adjusted to the
lifts, stays timelike and its length converges.
Its image has length bounded above in the limit
by the Minkowski separation, by comparison with
$m-\delta\,\dd T^2$ in the same way.

These identities would give a flat open subset
in the source. To see this choose five affinely
independent points in the dense set strictly to
the past of a smaller open ball. The differences
of squared Minkowski intervals from these points
determine position by four affine equations.
Using the signed squared intervals of $G$ from
the corresponding lifts in these equations thus
gives a smooth map $P$ on the convex neighbourhood
with $P(u_p)=p$ in the smaller ball. The closure
of these lifts is compact and its image covers
the smaller ball. Choose a regular value there by
Sard's theorem. Near the value the lifts lie in
finitely many inverse branches by compactness.
On one such branch the corresponding points are
dense in an open set, by taking the closures of
these finitely many sets. The identities for
timelike pairs persist there by continuity.
Differentiating along timelike lines shows that
the branch is an isometry, a contradiction.

\smallskip\noindent\emph{The null hypersurface.}
Every limit of verticals on a short interval
in $t$ is now a null geodesic up to parametrization.
Indeed it is causal by uniform metric convergence
and the speed bound, using slightly wider cones
as above. Two strictly timelike related limit
points would give connecting curves of lengths
bounded below, impossible in the images since
the time differences tend to zero. Thus the
curve follows a generator of the light cone
between any two of its points.

Through a fixed interior point take the graphs
$T_j=\mathrm{const}$. They are given by
$t=f_j(x)$ on a common disk and are uniformly
Lipschitz there. In fact $\partial_t T_j\ge c>0$
by the timelike norm of $\partial_t$, and
$|\partial_x T_j|\le C\partial_t T_j$ by the
cone bound. Pass to a uniform limit $t=f(x)$.
It is locally achronal by the same cone comparison.
Through every point of this graph there is a
null geodesic in the graph extending a fixed
short time in both directions on a smaller disk.
Indeed take a limit of verticals from corresponding
points. Their change in $T_j$ is $o(1)$, so their
distance in $t$ from the graph at the same $x$
is $o(1)$ by the lower bound on $\partial_t T_j$.

Consequently $f$ is $C^{1,1}$. The light cones
from the two ends of a generator segment give
upper and lower supporting graphs, tangent to
each other at the intermediate point. Their
second derivatives are uniformly bounded near
that point by the fixed separation from the ends.
Thus $f$ is differentiable with a uniform quadratic
Taylor bound, giving a Lipschitz differential.
There is a unique future generator direction $k$
at each point with $\dd t(k)=1$. It is Lipschitz.
In particular verticals starting on the approximating
graphs converge locally uniformly to the generator
flow, by compactness and uniqueness.

\smallskip\noindent\emph{Transverse lengths.}
At a point where the differential of $f$ is
differentiable take a spatial vector $v$ with
$\dd f(v)=0$. On the graphs consider the arcs
\[
               (f_j(x+s v),x+s v),\qquad 0\le s\le l .
\]
In the target their Euclidean spatial lengths
are at most
\[
   \int_0^l\sqrt{\gamma(f(x+s v),x+s v)(v,v)}\,\dd s+o(1)
\]
since $T_j$ is constant and the time component
can only reduce the length in $G$. Transport
these arcs along verticals to any fixed nearby
section $t=t_1$. The transported arcs are $C^1$
since $(t,X_j)$ is locally invertible with
$C^1$ inverse along each vertical, on which
$\dd t$ never vanishes. The spatial curves in
the target are unchanged. On the new section
the lengths in $G_{1j}$ are at most $1+o(1)$ times the
same Euclidean lengths, since
$G_{2j}\le(1+o(1))|\dd X|^2$ as quadratic forms.
On that section $G_{1j}\ge(1-o(1))\gamma(t_1)$
by uniform convergence and positive definiteness.
Thus the bound passes to the distance in
$\gamma(t_1)$ between the limiting endpoints.

Let $l\downarrow0$. The variation $J(t_1)$ of
the generator at fixed $t_1$ in the chosen
direction has
\[
           |J(t_1)|_{\gamma(t_1)}
                       \le |v|_{\gamma(f(x))} .
\]
The derivative exists by smooth dependence on
the initial point and direction. Equality holds
at $t_1=f(x)$ where $J=(0,v)$. Taking the
derivative in $t_1$ there gives
$G(\nabla_J k,J)=0$, since the flow and variation
derivatives commute. This holds for all $v$
as above at almost every point.

The null second fundamental form is symmetric
and kills the generator. It therefore vanishes
almost everywhere. Indeed it is a nonzero
multiple of the covariant Hessian of $t-f(x)$
restricted to the graph. Its vanishing expresses
all second derivatives of $f$ as smooth functions
of $x,f,\dd f$, almost everywhere. As $\dd f$
is Lipschitz these are also its weak derivative
equations, so $f$ is smooth by iteration.

On this hypersurface $\nabla_V k$ is a multiple
of $k$ for every tangent vector $V$. It follows
that $R(V,W)k$ is also a multiple of $k$ for
all tangent $V,W$. In an orthonormal frame write
$k$ up to scale as $n+w$ and take spatial unit
vectors $a,b$ with $(a,b,w)$ oriented orthonormal.
The electric and magnetic decomposition gives,
with a choice of magnetic sign,
\[
       \cW(a+i b,a+i b)=0,\qquad
                              \cW(a+i b,w)=0 .
\]
The first follows by taking the screen components
of $R(a,k)k,R(b,k)k$ and the second from those
of $R(a,b)k$. Thus $a+i b$ is a null eigenvector
of the complex symmetric matrix $\cW$. This is
impossible for three distinct eigenvalues, since
the three eigenvectors form an orthogonal basis
for the nondegenerate complex bilinear form.
\end{proof}
\section{A spatial profile at the central reversal}
\label{s:central-profile}

There is a scale at which the renewed spatial
gradient has a finite nonzero limit. Its size
comes from a corner of the phase on the spectral
line. In the Ernst solution a spatial translation
then acts by an isometry of the hyperbolic plane.
The distance to the axis of this isometry undergoes
oscillations which we shall measure in the physical
curvature.

Use the exact fit at the common section of
Corollary~\ref{c:central-time}, on the central
line in its parameter labels. Use the area units
of \eqref{e:central-graph} and write $\xi_c$
for the constant centre of the fitted segment.
Put
\begin{equation}\label{e:profile-scale}
    l_h=\frac h{\log(1/h)},\qquad
    T=\frac{t_a}{l_h},\qquad
    X=\frac{\xi-\xi_c}{l_h},\qquad t_a=e^{-\tau}.
\end{equation}
Here $X$ is a coordinate. We take $h\to0$ with
$\eta_0$ sufficiently small and fixed, keeping
a fixed bound in \eqref{e:central-hyp}. The final fit satisfies
the same initial estimates as in
Section~\ref{s:central-gap}, since the further
change is exponentially small by \eqref{e:long-fit}.
We use the Gowdy development of its entering
graph. On any fixed compact set of $T>0$, $X\in\RR$,
the two characteristics back to this graph
meet it near $x=\pm 3^{1/3}$ by \eqref{e:central-graph}.
Thus the fit available on $|x|\le19/10$ in
Section~\ref{s:central-gap} suffices. For each $h$
the maximum principle for the two null currents
in \eqref{e:odd-system} and then differentiation
give continuation on each finite part of the strip.

\begin{theorem}\label{t:central-translation}
After extraction with $|\eta|\to\eta_*$ the two currents of the Ernst
solution in the triangular frame converge in
$C^{10}$ on compact subsets of $T>0$, $X\in\RR$.
The speed of translation
is fixed by the outer action $F_+$ of
\eqref{e:shear-actions}. In coordinates $(f,q)$ on the target
with metric $\dd f^2+\cosh^2 f\,\dd q^2$ take
\begin{equation}\label{e:profile-translation}
 \begin{gathered}
    f=f(t),\qquad q=aX,\qquad t=aT,\qquad a=-4F_+'(0)/\pi>0,\\
    f''+t^{-1} f'+\sinh f\cosh f=0,\qquad
               \cosh f(0)=e^{\pi\eta_*^2/2},\qquad f'(0)=0 .
 \end{gathered}
\end{equation}
The limiting currents are those of this wave map.
The placement of its coordinates on the hyperbolic
plane may depend on the subsequence.
\end{theorem}

In the further limit $\eta_0\downarrow0$ the
map follows a geodesic in $X$. We record the
local physical geometry in that limit. Here
$o(1)$ means an error which can be made arbitrarily
small by taking $\eta_0$ small, then $h$ small.

\begin{proposition}\label{p:central-profile}
For some fixed $T_0>0$, on a fixed neighbourhood
of $(T_0,0)$ in \eqref{e:profile-scale}, the
physical Gowdy metric after constant rescaling
of lengths and a linear change of fibre coordinates
is within $o(1)$ in $C^2$ of the family
\begin{equation}\label{e:profile-metric}
 \begin{aligned}
  &e^{p(X)+a^2 T^2/4}(-\dd T^2+\dd X^2)
      +e^{-p(X)}(\dd Y+bT^2\dd Z/2)^2
      +T^2 e^{p(X)}\dd Z^2,\\
  &p(0)=0,\qquad p''=b^2 e^{-2p},\qquad
          (p')^2+b^2 e^{-2p}=a^2 .
 \end{aligned}
\end{equation}
The parameters range over a compact set with
$a>0$. The metrics are vacuum of Petrov type I
throughout the neighbourhood.
\end{proposition}

\subsection{The corner of the phase}

Use the variable $w$ and the integral $H$ of
Section~\ref{s:central-gap}. At $w=l_h v$, locally
uniformly in the upper half plane, we have
\begin{equation}\label{e:profile-corner}
 H(l_h v)-H(0+i0)=c_h v+o(1),\qquad
      c_h=\frac{2h}{\pi}\phi_0'(0+)
                 \longrightarrow c=-\frac{2}{\pi}F_+'(0)>0 .
\end{equation}
Indeed \eqref{e:central-comparison} gives an error
$O(|w|(1+|\log|w||))$ in this difference from
replacing $\phi$ by the even $\phi_0$. After
subtraction of $\phi_0(0)$ the resulting integral is
\[
       \frac{2w}{\pi}\int_0^\infty
             \frac{\phi_0(s)-\phi_0(0)}{s^2-w^2}\,\dd s .
\]
On a fixed right neighbourhood of zero we have
$-h\phi_0\to F_+$ in $C^2$. Indeed its integral is
\[
  \int_{\sqrt h}^{x_+(s,h)}
  \frac{\sqrt{x^2+h\eta^2}\,\dd x}
       {\sqrt{1-(s+x^3/3+h\eta^2 x)^2}},
\]
where $x_+(s,h)$ is the positive root at the
upper end. Near this simple root use
$\sqrt{x_+(s,h)-x}$ as variable. Away from it
differentiate at fixed $x$, with a bound
$C(x+\sqrt h)$ on the integrand and its first
two derivatives. Reflection gives $2F_+'(0)=F'(0)<0$.
The linear term in the integral for $H$ thus
gives \eqref{e:profile-corner}, with an error
$O(|w|/h)$ before replacing $\log(1/|w|)$ by
$\log(1/h)$.

\subsection{Normalization inside the cut}

At $w=0$ take the transports $W_R,W_L$ of
\eqref{e:height-ends} in the axes of
\eqref{e:central-lax}. By
Proposition~\ref{p:central-angle} the second
row $(d,b)$ of the real rotation $W_L W_R^{-1}$
satisfies
\begin{equation}\label{e:profile-angle}
               b\longrightarrow e^{-\pi\eta_*^2/2},
                           \qquad |d|\asymp\eta_0 .
\end{equation}

Use $\Gamma$ of \eqref{e:small-angle-factor}.
In \eqref{e:small-angle-power} the power is zero.
We may take $C=W_R$, since the ambiguity in
factoring $K(0)=C^t C$ with $C\in{\rm SU}(2)$
is a left rotation. Write
$C_+=C$, $C_-=\bar C$, $B_\pm=\Gamma_\pm C_\pm^{-1}$
and $B=B_\pm(0)$. Taking subsequences with
$(d,b)\to(d_*,b_*)$, we claim
\begin{equation}\label{e:profile-fixed}
    F_h(v)=B^{-1}B_\pm(l_h v)\longrightarrow e^{v A},
       \qquad A=c\begin{pmatrix}1&0\\-2d_*/b_*&-1\end{pmatrix}.
\end{equation}
Convergence holds on each closed half disk in
$C^{3/4}$ through twelve Euler derivatives
$v\partial_v$. Rotations of the normalization
only conjugate $A$ by a rotation.

By \eqref{e:height-entire} every sequence has a
subsequence with an entire limit $F$ of exponential
type, with $F(0)=I$, determinant one and reality
on the real axis. It remains to identify this limit.

\subsection{The two eigenvectors}

In the upper right quadrant
\[
                  \Gamma=Y D(e^H) U(b_R) C_R.
\]
By \eqref{e:height-rows} and \eqref{e:height-ends}
the first row of $U(b_R) C_R C^{-1}$ tends in
direction to $(1,0)$, locally uniformly in $v$.
Indeed at $0+i0$ it is parallel up to $o(1)$
to the first row of $W_R C^{-1}=I$ and the
change at $l_h v$ is $o(1)$, as for $C_R$ in
Section~\ref{s:central-height}. In the upper
left quadrant the second row of $L(b_L) C_L C^{-1}$
likewise tends in direction to $(d_*,b_*)$.
All the factors in these two products have
constant limits after extraction.

Consequently by \eqref{e:profile-corner}, on
the two upper quadrants we have respectively
\[
                    F(v)=Y_*(v) D(e^{cv}) V ,
\]
where $V$ is constant on each quadrant with
the row directions just proved. Indeed after
extraction $Y(l_h v)$ converges locally uniformly
there by \eqref{e:profile-growth}. Absorb the limit
of $B^{-1}$ into $Y_*$ and that of $D(e^{H(0+i0)})$
into $V$. Put
\[
            W=\begin{pmatrix}1&0\\d_*&b_*\end{pmatrix},
                    \qquad A=c W^{-1}\sigma_3 W .
\]
In the right quadrant $VW^{-1}$ is lower
triangular and in the left quadrant it is upper
triangular. Thus
\[
         F(v)e^{-vA}=Y_*(v)D(e^{cv})VW^{-1}D(e^{-cv})W
\]
is bounded there by $C|Y_*(v)|$. The off-diagonal
factor is respectively $e^{-2cv}$ and $e^{2cv}$.
By \eqref{e:profile-growth}, Fatou's lemma and
reality, this entire matrix has area $L^2$ norm
at most $C R$ on every disk of radius $R\ge1$
centred at zero. It is therefore constant by
interior estimates. Its value at zero is $I$,
proving \eqref{e:profile-fixed}.

In particular in the further limit $\eta_0\downarrow0$,
allowing rotations and taking subsequences, we have
\begin{equation}\label{e:profile-factor}
             B^{-1}B_\pm(l_h v)\longrightarrow
                             \exp(c v S_*)\qquad (|v|\le2)
\end{equation}
for a real symmetric trace free $S_*$ with
$S_*^2=I$, by \eqref{e:profile-angle}.

\subsection{Moving the cut}

The initial jump was calculated at $X=0$.
For a different $X$ the spectral cut can pass
entirely to one side of zero. We keep the
starting point on the graph fixed and change
which of the two ends supplies the jump on the
short interval between $0$ and $-X$ in $v=w/l_h$.
All estimates will be uniform for bounded $X$.

To undo the constant rotation $R_h$ of
\eqref{e:central-lax}, conjugate $K,\Gamma$
by $R_h^t$ and replace $C$ by $C R_h$.
This replaces
$B_\pm,B$ by $R_h^t B_\pm,R_h^t B$ and leaves
$F_h$ unchanged. Use these original axes below.
Let $G_h(T,X,v)$ be the transport of
\eqref{e:widom-G} from $x_c$ along the entering
graph to $\xi=\xi_c+l_h X$, then at this $\xi$
to $t_a=l_h T$. The spectral argument in the
square root there is $2l_h(v+X)$ in the present
area units. At infinity the transport is upper
triangular with positive diagonal.

For small real $w$ write $K_R(w),K_L(w)$ for
$W^t W$ with $W$ the upper transport from $x_c$
to the right or left cut end on the graph.
Both exist on a fixed neighbourhood of zero.
By the simple end calculation following
\eqref{e:profile-growth}, their derivatives of
order $1\le j\le13$ cost at most $C_j h^{-j}$
on both sides of zero. Write $z=v+X$ and let
$K^X(v)$ equal $K(l_h v)$ except between $0$
and $-X$, where we take $K_R(l_h v)$ if $z>0$
and $K_L(l_h v)$ if $z<0$. Thus near this
interval the choice of end depends only on
the sign of $z$.

For fixed $h$ the transport is bounded up to
both banks by integrability of the inverse
square roots on the spacelike graph and in time.
On $|z|<T$ the boundary values of $G_h$ are
unitary, since the whole path is inside the cut
for bounded $X,T$ and sufficiently small $h$.
On $|z|>T$ we have
\[
                   G_{h,-}^{-1}G_{h,+}=K^X(v).
\]
Indeed if the vertical part crosses an end,
go to that crossing by way of the point on
the entering graph where
$w+\xi-\xi_c=\sgn(z)t_a$. The characteristic
transport is a real rotation as in
\eqref{e:widom-exterior}. If the vertical part
starts outside and $x_c$ is inside, only the
portion of the graph up to the crossing contributes.
When $x_c$ is already exterior on that side all
transport up to the first end, if any, is real
and the jump is $I$.
These alternatives follow from strict monotonicity
of $\xi\pm t_a$ along the graph.

Put $L=\log(1/h)$. The change of jump is $O(1/L)$
in supremum norm since $K_R(0)=K_L(0)$. Take
\[
       \Gamma^X(v)=\mathcal Q(v)\Gamma(l_h v),\qquad
       \mathcal Q_+=\mathcal Q_-\,\Gamma_-(l_h v)K^X(v)\Gamma_+(l_h v)^{-1}.
\]
The jump for $\mathcal Q$ differs from $I$ by $O(1/L)$
on a bounded interval by \eqref{e:profile-fixed}
and \eqref{e:height-local}, and is $I$ elsewhere.
Hardy projection as in \eqref{e:small-angle-factor}
gives $\mathcal Q_\pm-I$ of Hardy $L^2$ norm $O(1/L)$.
By uniqueness and joining determinants,
$\mathcal Q$ is real under conjugation and has
determinant one.

Take $C^X,P^X$ as in \eqref{e:small-angle-data}
for the two limits of $K^X$ at $-X$, with
$C^X=C+O(1/L)$ and $P^X=O(1/L)$. Write
\[
       \Gamma^X(v)=B^X_+(v)(-z)^{-P^X/2}C^X,
                      \qquad -\pi<\arg(-z)<0 ,
\]
and use conjugation below. On each fixed half
disk about $-X$,
\begin{equation}\label{e:profile-shift}
       B^X_\pm(v)=B e^{v A}+o(1)
\end{equation}
in $C^{3/4}$ through twelve derivatives $z\partial_z$,
with $A$ as in \eqref{e:profile-fixed}.
Indeed $K^X$ uses a single smooth branch on
each side of $-X$, even across the old division
at $v=0$ when $X\ne0$. After removing the
power and the constant matrices the jump
differs from $I$ by $O(L^{-1}|z|^{9/10})$ through
thirteen Euler derivatives, using the bounds for
$K_R,K_L$. Cut it off on a larger disk and remove
it by factors $I+O(1/L)$ in the indicated norms
as in \eqref{e:small-angle-holder}. The remaining
matrix joins analytically across the diameter by
local $L^1$ convergence. It differs from $B e^{vA}$
by $o(1)$ in area $L^1$, by \eqref{e:profile-fixed},
the parallel line $L^2$ bounds for $\mathcal Q-I$ and
integrability of the small powers. Interior
estimates give \eqref{e:profile-shift}.

\subsection{Recovery of the map}

Choose the rotation $O_h$ making $B O_h^t$ upper
triangular with positive diagonal. With the common
real value $D_X=B^X_\pm(-X)$ define the disk factor
\[
   Y_h^X=G_h(\Gamma^X)^{-1} D_X
          (1+\zeta^2)^{-P^X/2}D_X^{-1}B O_h^t,\qquad
              v+X=T(\zeta+\zeta^{-1})/2 .
\]
The product $G_h(\Gamma^X)^{-1}$ joins across
the exterior of the slit by the jump identity
and local $L^2$ traces, since the inverse of
$\Gamma^X$ is its adjugate. Thus $Y_h^X$ is
holomorphic on the disk,
with upper triangular value of positive diagonal
at zero. The power there equals $I$. For $X=0$
we have $\mathcal Q=I$, $P^X=0$. Use $A$ from now on
for the limit of the conjugates by $O_h$ of
the matrix in \eqref{e:profile-fixed}, passing
to a subsequence. Then
\begin{equation}\label{e:profile-product}
           (Y_h^X)^*Y_h^X\longrightarrow
             e^{-v A^t}e^{-v A},\qquad v=-X+T\cos\theta .
\end{equation}
This holds in $C^{1/2}$ through eleven time
derivatives on compact intervals of positive
$T$. To see it, put $Z=(B^X_\pm(v))^{-1}D_X$
and $D=(1+\zeta^2)^{-P^X/2}$. Between the constant
outer factors the product is
\[
                     D^*Z^*|z|^{P^X}Z D .
\]
With $Z=I$ it is $(T/2)^{P^X}$. The difference
is $O(|\cos\theta|^{2/3})$ near either zero of
the cosine, also through eleven time derivatives
and one angular derivative multiplied by
$|\cos\theta|$. Indeed $Z-I$ vanishes to order
$3/4$ with its Euler derivatives by \eqref{e:profile-shift},
and the powers cost at most $C|z|^{-2\|P^X\|_{\op}}$.
The two banks agree in the product at $\zeta=\pm1$
by unitarity of $K^X$. Thus \eqref{e:profile-shift}
away from the two zeros gives convergence in the
stated norm by interpolation.

We construct the limiting factor directly.
Use the hyperbolic plane of matrices $H=E^t E$
of Section~\ref{s:widom}. The isometries
$H\mapsto e^{X A^t} H e^{X A}$ translate along
a geodesic with speed $a=2c$, by diagonalizing
$A$ over the reals. Take coordinates $(f,q)$
given by signed distance to this geodesic
and arclength on it, with $q$ increasing in
the direction of translation. For instance for
the diagonal generator use
\[
               P=q+\log\cosh f,\qquad Q=e^{-q}\tanh f .
\]
These give the stated metric and translation
action directly. Take the initial point on the
line $X=0$ to be $H=I$ at $T=0$, with $q=0$
there. The speed of its orbit is
$\|A+A^t\|_{\op}=a/|b_*|$. Thus
$|\tanh f(0)|=|d_*|$, so that $\cosh f(0)=1/b_*$
as asserted.

The map \eqref{e:profile-translation} now solves
the wave map equations, by substitution in these
coordinates. The solution of its scalar equation
exists and is smooth at zero by integrating
$(t f')'=-t\sinh f\cosh f$ twice and iterating
on a short interval. Smoothness follows also
by differentiating
$f'(t)=-t\int_0^1 r\sinh f(rt)\cosh f(rt)\,\dd r$.
It continues for all positive times since
$f'^2+\sinh^2 f$ is nonincreasing.
At $T=0$ its triangular frame satisfies
\[
                 E(0,X)^t E(0,X)=e^{X A^t}e^{X A}.
\]

For this map solve the system of \eqref{e:widom-G}
in $(T,X)$ with spectral parameter $2v$, starting
with $G^0(0,X,v)=E(0,X)$. This is regular for
nonreal $v$. Indeed $U=O(T^2)$ and $R=O(T)$
for the temporal and spatial currents. The
spatial equation holds initially by
$E_X E^{-1}=(S(R)-YJ)/(2T)$ with the limiting
values, in the notation of Section~\ref{s:widom}.
It therefore holds throughout by compatibility.
At fixed $X$ temporal integration gives a
holomorphic solution with holomorphic inverse
off $[-X-T,-X+T]$, regular at infinity with
value $E(T,X)$. On either bank inside that slit
the boundary product is $e^{-v A^t} e^{-v A}$.
Indeed integrate first at $X=-v$ and then in
space to $X$. Both generators are skew Hermitian
on these intervals and the initial product is
the one displayed above. This boundary calculation
follows by approaching the real parameter from
either half plane. On the vertical line $X=-v$
the generator in $T$ remains bounded in this
approach. The horizontal integral has at most
an inverse square root at either end. Likewise
at fixed $X$ the two banks have bounded continuous
values up to the ends by temporal integration.
Near $T=0$ the only additional factor in its
integrable bound is
$T/|\sqrt{(v+X)^2-T^2}|$, with integral $O(\delta)$
on $0<T<\delta$ uniformly in $v$.

Thus $G^0(T,X,v)$ is the normalized analytic
factor of the limiting product in
\eqref{e:profile-product}. Multiply the product
on the left and right by its inverse adjoint
and inverse. The resulting product tends to
$I$, so the factorization near $I$ in the proof
of \eqref{e:small-angle-time} gives
$Y_h^X\to G^0$ on the disk, through the indicated
time derivatives. Here the model factor and
its inverse are smooth in $T$ on compact positive
intervals as disk functions, uniformly for bounded
$X$, by integrating at fixed $(v+X)/T$ and scaling
the integration variable by $T$. Their boundary
regularity also follows by reflection using the analytic product
in \eqref{e:profile-product}. For uniqueness,
$Y_h^X$ and its inverse grow at most as distance
to $\{\pm i\}$ to the power $-\|P^X\|_{\op}$,
by the local form of $\Gamma^X$ and the finite
time bounds. Thus the Hardy argument of
\eqref{e:small-angle-time} again gives a constant
rotation, fixed by triangularity at zero.

The value and first derivative at zero recover
the two currents as in \eqref{e:small-angle-time}.
Explicitly, write $Y_h^X=Y_0+Y_1/v+O(v^{-2})$
at infinity in $v$. At fixed $v,X$ the right factors
of $G_h$ are independent of time through order
$1/v$ since $\zeta^2=O(v^{-2})$. Thus with
$\partial_\tau=-T\partial_T$, \eqref{e:widom-G} gives
\[
   (\partial_\tau Y_h^X)(Y_h^X)^{-1}
          =\tfrac12(S(U)-WJ)+\frac{T}{2v}S(R)+O(v^{-2}),
\]
and hence
\[
 \begin{aligned}
    S(U)&=2\operatorname{sym}((\partial_\tau Y_0)Y_0^{-1}),\\
    S(R)&=(2/T)Y_0\partial_\tau(Y_0^{-1}Y_1)Y_0^{-1}.
 \end{aligned}
\]
This gives convergence through ten time derivatives
uniformly on the stated compact sets. The current
equations of Section~\ref{s:reductions} express
$T\partial_X(U,R)$ in terms of $U,R$ and their
first time derivatives. Repeated substitution
therefore gives all mixed derivatives through
order ten, proving Theorem~\ref{t:central-translation}.

\subsection{The geodesic limit}

Upon taking $\eta_0\downarrow0$ the model factor at $X=0$
becomes $\exp(-cT\zeta O S_* O^t)$ by
\eqref{e:profile-factor}, where $O$ is the limiting
rotation. Thus at $X=0$ the Ernst currents obey
\begin{equation}\label{e:profile-axis}
          U_{\rm E}\to0,\qquad
          S(R_{\rm E})\to 2c T\,O S_* O^t
\end{equation}
through four derivatives.

The convergence on each fixed rectangle in $T>0$
follows also in this further limit by continuous
dependence of the model on its initial point
and generator.
After a constant shift and scaling of the
upper half plane coordinates take
$\widehat P=\widehat Q=0$ at $(T_0,0)$. The
limit of the Ernst map is independent of $T$
and follows the geodesic of speed $a=2c$ in
$X$ prescribed by \eqref{e:profile-axis}.
Indeed this map is a solution with precisely
the two currents on the line. Thus its first
coordinate is $p(X)$ with the equations in
\eqref{e:profile-metric}, and
$e^{2p}\partial_X\widehat Q=b$.

Use now the formulas before \eqref{e:angular-metric}.
The additive constant in $u$ can be chosen so
that its limit is $a^2 T^2/8$. The normalized
physical twist tends to $bT^2/2$ up to a constant.
Explicitly, if $P_c$ is the original value of
$\widehat P$ at the chosen point, replace
$\widehat P,\widehat Q$ by
$\widehat P-P_c,e^{P_c}(\widehat Q-\widehat Q_c)$.
For the physical twist use $(Q-Q_0)/(l_h e^{P_c})$,
with $Q_0$ chosen to remove the constant. Thus
if $u$ is shifted by $-u_0$, divide lengths by
$\lambda=l_h e^{u_0+P_c/2}$ and put
\[
      \dd y+Q_0\dd z=\lambda e^{P_c/2}\dd Y,\qquad
                 \dd z=\frac{\lambda e^{-P_c/2}}{l_h}\dd Z ,
\]
where $y,z$ are the two original fibre coordinates.
This gives convergence
to \eqref{e:profile-metric}, which is vacuum by
the same equations.

Finally put $j=T p'/2$, $k=T b e^{-p}/2$,
$D=j^2+k^2$ in this calculation. In the triangular
axes, using $-\log T$ as time, the scaled second
form and the spatial brackets are
\[
        \begin{pmatrix}0&-k&0\\-k&-1&0\\0&0&-D\end{pmatrix},
              \qquad c_{311}=-c_{322}=j
\]
with the other brackets zero up to skew symmetry.
Thus $A_3=j$ and $T\partial_X(j,k)=(2k^2,-2jk)$.
Gauss and Codazzi give, up to conjugation,
\[
 N^2\cW=(j+i k)^2
       \begin{pmatrix}
           -1&-i(j-i k)&0\\
           -i(j-i k)&2&0\\
           0&0&-1
       \end{pmatrix}.
\]
Indeed the scaled spatial Ricci entries are
$2k^2-j^2,j^2-2k^2,-2j^2$ and the magnetic
part has diagonal $(-2jk,4jk,-2jk)$ and
$12$ entry $-jD$. The eigenvalues are distinct
for $0<D<1$. Since $c$ is bounded above and away
from zero we may fix $T_0$ and a common rectangle
with this property. This proves
Proposition~\ref{p:central-profile}.
\subsection{The height and the next shear phase}

The direction of translation in the limiting
profile determines the phase of the next observation.
To find it in the entering axes we match the
spectral factor through the scales between
$l_h$ and $1/\log(1/h)$.

Keep the coframes of Theorem~\ref{t:central-height}.
Write $(d_h,b_h)$ for the second row in
\eqref{e:profile-angle}, and use $B$ in the axes of
\eqref{e:profile-fixed}, before undoing $R_h$. Put
\[
     N_h=\frac1{\sqrt{b_h}}
           \begin{pmatrix}1&0\\d_h&b_h\end{pmatrix},
       \qquad \epsilon_2=\sgn(d_2 a_2^\circ).
\]

\begin{proposition}\label{p:height-limit}
In the setting of Proposition~\ref{p:axis-constant},
let $\omega=ZP_1=e^{i\bar\varphi}$ be the new phase
in \eqref{e:return-entry}. For any limit in
Theorem~\ref{t:central-translation}, writing its
spatial current as a complex number, we have
\begin{equation}\label{e:height-return}
        r_*=\lim_{T\downarrow0}R_*(T,0)/T,\qquad
        \omega=\epsilon_2\,\overline{r_*}/|r_*|+o(1).
\end{equation}
When $d_h\to d_*$, the signed distance in the
coordinates obtained from the diagonal model by
an orientation preserving isometry satisfies
$\tanh f(0)=-d_*$.
With $E_h=|\Re p_2|+(\log(1/h))^{-1/4}$ we have
$|\lambda|\le Ch E_h$, $B=\pm N_h+O(E_h)$ and
\begin{equation}\label{e:height-phase-map}
 \begin{aligned}
     e^{\widehat P(\tau_*,0)}
          &=\frac{1-d_h\sin\varphi}{b_h}+O(E_h),\\
     \omega&=\epsilon_2\,
       \frac{-b_h\cos\varphi+i(\sin\varphi-d_h)}
                 {1-d_h\sin\varphi}+O(E_h).
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Write $\theta_h$ for the angle of $O_h$, so that
$R_h^t B O_h^t$ is upper triangular with positive
diagonal. At the pole the rotation in
\eqref{e:small-angle-time} with $C=W_R R_h$ in
the original axes is $O_h+O(h)$, both at $\tau_*$
and at the final time used for $P_1$. Indeed
$G(\tau,\infty)R_h^t B O_h^t$ is upper triangular
with positive diagonal and within $O(h)$ of a
rotation, hence equals $I+O(h)$. Here $P=0$ and
the errors are exponentially small by
\eqref{e:central-gap} and $\tau_*\gtrsim\epsilon h^{-2}$.
In particular
\begin{equation}\label{e:height-gauge}
       G(\tau_*,\infty)=O_h B^{-1}R_h+O(h).
\end{equation}
By \eqref{e:profile-fixed} and the value of
$E(0,X)^t E(0,X)$ in the model, $S(r_*)=A+A^t$
in the limiting axes. Thus along the extraction
\[
             r_*=\frac{2c}{b_h}e^{2i\theta_h}(b_h-i d_h)+o(1).
\]
In fact with $M_*=\lim N_h O_h^t$ the generator
is $A=c M_*^{-1}\sigma_3 M_*$. In the diagonal model
the point $H=I$ becomes
\[
    M_*^{-t}M_*^{-1}=\frac1{b_*}
                  \begin{pmatrix}1&-d_*\\-d_*&1\end{pmatrix}.
\]
This is $q=0$, $\tanh f=-d_*$ in the coordinates
following \eqref{e:profile-product}.

For the velocity differential take $U=W_R W_L^{-1}$
at the pole, the real rotation with first row
$(b_h,d_h)$. The choice $C=W_R$ in the rotated
axes conjugates the differential with $C=W_L$
in the proof of \eqref{e:axis-constant-phase} by
$U$. Thus $\dd P=-(2/\pi)S(\dd R)U^t$ there.
Undoing $R_h$ on the right of $C$ leaves $P$
unchanged. In \eqref{e:axis-constant-phase} the
error for $h R_\xi$ is $O(L^{-1/2})$ with
$L=\log(1/h)$. Indeed, retaining $b_h$ in the
leading term, the rotation error and its total
variation are of this order. On $|x|\le\sqrt{hL}$
the integrated cost of $h\partial_\xi$ is $O(hL)$.
On the outer intervals use $\lambda_\xi=-1+O(h^{2-\rho_*})$
and $h A(x)=x+O(h x^2+h/|x|)$ in the notation of
\eqref{e:central-gauss}. The integral error in
the scaled phase derivative is $O(hL)$, using
\eqref{e:central-graph} and fixing the simple
end, where the estimates hold also in $C^1$.
Thus
$h\,\partial_\xi P=-(4\gamma b_h/\pi)\sigma_3 U^t+O(L^{-1/2})$,
where $\sigma_3 U^t=S(b_h-i d_h)$. Hence
\[
      h\,\partial_\xi P_1
        =-\frac{2\gamma b_h}{\pi}
          e^{-2i\theta_h}(b_h+i d_h)+O(L^{-1/2})
\]
by \eqref{e:small-angle-time} and the comparison
in \eqref{e:return-differential}, since
$P_1=-\overline{V_{\rm E}+iW_{\rm E}}/2$.
Use $Z^\xi\sim-\epsilon_2 h/c_\eta$ from the proof
of Proposition~\ref{p:axis-constant}, $Z^y=O(h^{5/2})$
and $|\partial_y P_1|\le C h^{-1/2}$ from
Section~\ref{s:axis-slope}. Normalizing by
$|\omega|=1$ gives \eqref{e:height-return} and
\[
   \omega=\epsilon_2 e^{-2i\theta_h}(b_h+i d_h)+O(L^{-1/2}).
\]

\smallskip\noindent\emph{Reflection of the growing rows.}
We need summable errors when the height factors
are multiplied over many steps. Write
$J=\sigma_1$. Use $p_R,p_L,b_R,b_L,T$ of
Section~\ref{s:central-height}, and put
$X_R=U(b_R)C_R$, $X_L=L(b_L)C_L$ so that
$T=X_L X_R^{-1}$. In matrix formulas $L(v)$
still denotes the lower triangular matrix.

On the imaginary axis up to $|w|=2L^6$, and
on the real banks $|w|\le1-L^{-6}$, we have
\begin{equation}\label{e:height-mirror}
 \begin{aligned}
  (p_L,b_L)(-\bar w)&=\overline{(p_R,b_R)(w)}+O(L^{-10}),\\
              q=T_{22}&=\bar q+O(L^{-10})
                                      \quad(w\in i\RR).
 \end{aligned}
\end{equation}
Here $w$ is on the right and we take the appropriate
bank at zero. On each imaginary half diameter $T$
can be approximated to the same accuracy by
functions of $C^1$ norm at most $L^C$.

Indeed with $x=\sqrt h\,u$, stop the divided
rows of \eqref{e:central-gauss} at $|u|=L^{12}$.
Beyond this point the rotation and its total
variation are $O(L^{-12})$, and the integral
of $|\mathcal E|$ is $O(h^{1/4-\rho_*})$ by
\eqref{e:central-lax}. The divided propagation
argument there thus bounds the truncation
error by $O(L^{-12})$. On the retained interval
use the equation with generator
\[
            (u\sigma_3+\eta\sigma_1)/d(w)
\]
and the corresponding dividing exponentials.
The integral errors are $O(h^{1/4-\rho_*} L^C)$.
In fact $|z-w|\le Ch L^C$, and $1/d$ and
its derivative cost powers of $L$ only, with
the stated boundary values. The divided
propagators for this comparison are bounded on
each outer interval by the same diagonalization,
so these errors persist by variation of constants.
For $T$ one can start both transports at zero
since the change cancels. The comparison on the
imaginary axis is then unitary before division.
Differentiating it there costs at most a power
of $L$, also for the dividing phases.

Since $d(-\bar w)=-\overline{d(w)}$, reflection
exchanges the comparison transports by
$X\mapsto J\bar X J$ and takes their exponents
to negative conjugates. This proves the first
formula. On the imaginary axis $q$ consequently
agrees with $|X_{11}|^2-|X_{12}|^2$ to the stated
precision, using for $X$ the corresponding
approximation of $X_R$ with start at zero.
This proves \eqref{e:height-mirror}.
By \eqref{e:height-phase}, $\theta_L-\theta_R$
and thus $\psi_R-\psi_L$ are $O(L^{-10})$ as
real numbers, since both differences were small.

Set $p=|\Re p_2|$. Before translation the error
in \eqref{e:central-comparison} on each side in
$L^1$ and locally in $C^1$ at zero is
$O(p+h^{1/2-\rho_*}L)$. Indeed in that calculation
the term $hx$ in the relative error carries
the factor $p$, including at the simple end
after fixing the root. At $x=\sqrt h$ the change
of lower limit costs $O(h^{2-\rho_*})$ times a
density bounded by $C h^{-3/2}$ near $s=0$
or after integration in $s$.
Write $\Phi_h$ for the smooth continuation of
$\phi_0|_{[0,1/4]}$ across zero by the right
integral in the proof of \eqref{e:profile-corner}.
We obtain
\[
    \psi_R-\psi_L=\Phi_h(\lambda)-\Phi_h(-\lambda)
                            +O(p+h^{1/2-\rho_*}L).
\]
Since $\Phi_h'\ge c/h$ near zero and translation
costs $O(|\lambda|/h)$ in the same norms, evenness
of the comparison after matching at zero gives
\begin{equation}\label{e:height-centre}
      |\lambda|/h+|\Re H(0+i0)|\le C(p+L^{-10}).
\end{equation}
Here we used the principal value argument in
\eqref{e:central-sign} with the improved error.

\smallskip\noindent\emph{The factor away from the origin.}
Use $Y$ from \eqref{e:central-small} for $\Gamma$,
continuing the diagonal change to the exterior
by $Y=\Gamma D(\sigma)^{-1}$ there. On the outer
circle $X_R,X_L=I+O(\sqrt h)$, since at $w=v/h$,
$|v|=R_0$, the generator is $x\sigma_3/v+O(\sqrt h)$
and $x_c=O(h^{1/3})$. This makes the jump there
$I+O(\sqrt h)$. Use $w_j$ as in \eqref{e:height-sum}
with $r_j\asymp L^{-1}$. For $w=w_j,-\bar w_j$
we claim
\begin{equation}\label{e:height-diagonal}
 \begin{aligned}
     Y\sigma_3Y^{-1}&=\sigma_3+O(L^{-2}),\\
     Y^\#Y^{-1}&=I+O(L^{-2}),
       \qquad Y^\#(w)=J\overline{Y(-\bar w)}J .
 \end{aligned}
\end{equation}

On the annuli in the proof of \eqref{e:height-sum},
cutting the last one at the outer circle, we have
\[
      \|Y_\pm\|_{L^4(A_k)}\le C r_k^{1/4},\qquad
      \|Y\|_{L^4(|w|\le r_k,\dd^2w)}
                          \le C r_k^{1/2}
                       \quad(r_k\le 8 L^6).
\]
For the first estimate repeat that proof with
$Z=(Y(w_k)^{-1}Y-I)/(w-w_k)$. The bound
$|Y(w_k)|\le C$ follows from the one for
$\widetilde Y$ since the multipliers are bounded.
The Cauchy projections are bounded also on $L^4$
by the Hardy projection bound on each line or
circle and Minkowski's inequality for the cross
kernel $(u+v)^{-1}$, putting $v=ut$.
Take $\eta_0$ small enough for absorption also
in this norm. Thus
$\|Z_\pm\|_4\le C\|E/(w-w_k)\|_4\le C r_k^{-3/4}$,
the series for the solution agreeing with that
in $L^2$. The area estimate follows by the parallel
line argument in \eqref{e:profile-growth}, using
Hölder's inequality for the contribution from the
outer circle. These estimates apply also to the
inverses by determinant one.

Apply Cauchy's formula to the two products in
\eqref{e:height-diagonal} with their values at
infinity subtracted. The formula follows as in
\eqref{e:central-small}, approximating the Hardy
factors in $L^2$ and passing to products in local
$L^1$. Each annulus with jump errors bounded by
$\epsilon$ times quadratic expressions in the
traces costs at most $C\epsilon r_k/(r_k+r_j)$.
Thus $|w|\le2L^{-6}$ costs $O(L^{-5})$, and the
imaginary tails $|w|\ge L^6$ and the outer circle
cost $O(L^{-3})$ by \eqref{e:height-far} and the
circle estimate above. On the real line the two
intervals $||w|-1|\le L^{-6}$ likewise cost
$O(L^{-3})$ by Hölder's inequality. Elsewhere
on the real line the jump for $Y$ is, to
$O(L^{-10})$, diagonal, unitary and even.
Indeed for $0<s\le 1-L^{-6}$ outside the deleted
part at zero the diagonal at $\pm s$ is
$D(p_R(s+i0)/\overline{p_R(s+i0)})$ to this
accuracy by \eqref{e:height-mirror} and the bound
on the matching correction. The off-diagonal is
negligible by \eqref{e:height-decay} and the
strict sign away from zero in the proof of
\eqref{e:central-sign}. Beyond $1+L^{-6}$ the jump
vanishes. Hence these real intervals contribute
$O(L^{-10}\log L)$ to either formula.

On the imaginary axis write $T=U(u)D(1/q)L(v)$.
The right and left traces satisfy
\[
 \begin{aligned}
     Y_R L(-v\sigma^{-2})&=Y_L U(u\sigma^2)D(1/q),\\
     Y^\#_R L(\bar u\bar\sigma^2)&=
                         Y^\#_L U(-\bar v\bar\sigma^{-2})D(1/\bar q).
 \end{aligned}
\]
In both products take first the traces multiplied
by the respective triangular factors. Their
jumps have the required $O(L^{-10})$ coefficient
by \eqref{e:height-mirror}. Use a smooth cutoff
to $L^{-6}\le |w|\le2L^6$ equal to one between
$2L^{-6}$ and $L^6$.

The difference from the original products is
linear in the triangular entries on each side.
On the right the resulting integrals pair
$u,v$ or their conjugates with analytic factors
quadratic in $Y,Y^\#$, times the Cauchy kernel
and one of
\[
              \sigma(w)^{-2},\qquad
                           \overline{\sigma(-\bar w)}^2 .
\]
On the left the last factors are inverted. Replace
the coefficients by the $C^1$ approximations above
at a cost $O(L^{-10}\log L)$. Extend them with
the cutoff constantly in the horizontal direction
and then cut off smoothly at width $\sqrt h$.
In this strip the indicated powers of $\sigma$
are bounded by
\[
                 C\exp\big(-c|\Re w|/(hL^C)\big).
\]
Indeed $\Re H\ge-C$ throughout the right quadrants
and $\Re H\ge c/h$ on $[1/4,1/2]$.
After squaring the quadrant, the Poisson kernel
for that interval gives harmonic measure at
least $c|\Re w|/L^C$ in the strip on the support
of the cutoff. Use the opposite sign on the left.

The Cauchy--Green formula now gives a bound
$O(h^{1/4}L^C)$ for each such integral. In fact
the kernel with pole at either evaluation point
costs $O(L)$ and the analytic products have area
$L^2$ norm at most $L^C$. The differentiated
coefficients cost powers of $L$, over area
$O(\sqrt h L^6)$, and the derivative of the
horizontal cutoff is absorbed by exponential
decay. The formula up to the diameter follows
by the local Hardy trace convergence used above.
This proves \eqref{e:height-diagonal}.

\smallskip\noindent\emph{Matching at the origin.}
At $0^+$ the two rows of $L(v_+)X_R$ are the
first of $X_R$ and the second of $X_L$ divided
by $q_+$. Thus by \eqref{e:height-ends} and
determinant one,
\begin{equation}\label{e:height-match}
     L(v_+) X_R W_R^{-1}
           =D(\sqrt{b_h}\,e^{-i\psi_R}/p_R)N_h+O(h^{1/4}).
\end{equation}
On the left use
$U(-u_+)X_L=D(1/q_+)L(v_+)X_R$. These identities
yield an improvement of \eqref{e:height-jump} to
\[
     |\widetilde E|\le C(r+h)^{1/4}
                  +C\min(r/h,1)e^{-c r\log(1/r)/h}.
\]
Indeed only the off-diagonal on the real line
needs checking, for $r\le h$. At $s=r$ its
coefficient before the exponential of $-2\Re H$
is, up to a unit scalar, the lower entry of
\[
     L(v_-)X_R(s-i0) K(s) X_R(s+i0)^{-1} L(-v_+).
\]
At zero this is $O(h^{1/4})$ by \eqref{e:height-match},
$K(0)=\bar W_R^{-1}W_R$ and reality of $N_h$.
Its change is $O((r+h)^{1/4}+r/h)$ by
\eqref{e:height-rows} and the derivative estimates
for $C_R,K$ following \eqref{e:profile-growth}.
The upper entry at $s=-r$ is treated in the same
way with $U(-u_\pm)X_L$.

Extend the dyadic argument of \eqref{e:height-sum}
down to a smallest radius $r_m\asymp l_h/L^4$.
The second term of the improved bound contributes
$O(1/L)$ to the sum of the $e_k$. Below $\sqrt h$
sum $C(r_k/h)e^{-cL r_k/h}$, and above $\sqrt h$
use the exponential directly. The same bound
covers the innermost disk by $r_m/h=O(L^{-5})$.
The adjacent point estimate there also holds
between $w_j,-\bar w_j$ by the same Cauchy bound
for $Z$. Hence for $r_j\asymp L^{-1}$ and either
$w=w_j$ or $w=-\bar w_j$,
\[
       |\widetilde Y(w)-\widetilde Y(w_m)|
           \le C\sum_{i=m}^j\sum_k 2^{-|i-k|/2}e_k
           \le C L^{-1/4}.
\]
Indeed the terms $(r_k+h)^{1/4}$ inside the small
circle sum with weight $O(\min(1,\sqrt{r_j/r_k}))$,
and the remaining outer terms cost $O(\sqrt{r_j})$.

At $w_m$ use \eqref{e:height-local} and
\[
      \widetilde Y=\Gamma X_R^{-1}L(-v_+)
                              D(e^{-H-i\theta_R}).
\]
Here $B_+(w_m)=B+O(L^{-3})$, and $H(w_m)-H(0+i0)$
costs $O(r_m(1+|\log r_m|)/h)$ by the local
Lipschitz argument following \eqref{e:profile-growth}.
Using \eqref{e:height-match} and cancelling the
constant phase, we find at both evaluation points
\[
         \widetilde Y(w)=B N_h^{-1}
            D(|p_R(0^+)|/\sqrt{b_h})+O(p+L^{-1/4})
\]
by \eqref{e:height-centre}. There the triangular
corrections to $Y$ are negligible by the same
harmonic measure bound as above. By
\eqref{e:height-diagonal} the two matrices
$\widetilde Y(w)$ are diagonal up to $O(L^{-2})$,
and the moduli of the $11$ entries of $Y$ at the
two points are reciprocal to this accuracy.
Since the extra diagonal on the left has first
entry of modulus $1/|q_+|$, the common $11$ entry
$a$ of the leading term satisfies
\[
         |a|^2=1/|q_+|+O(p+L^{-1/4})
               =|p_R(0^+)|^2/b_h+O(p+L^{-1/4}),
\]
using the determinant in \eqref{e:height-phase}
and reflection of the rows. Reality and determinant
one give $B=\pm N_h+O(p+L^{-1/4})$.

Finally the rotation $R_h$ in \eqref{e:central-lax}
has angle $\vartheta=(\pi-\varphi)/2$ modulo $\pi$
since $V+iW=-2P_0+O(h^{3-\rho_*})$ at entry.
The first column of $N_h^{-1}R_h$ is represented
up to sign by $z/\sqrt{b_h}$ with
\[
             z=(b_h-i d_h)\cos\vartheta+i\sin\vartheta .
\]
By \eqref{e:height-gauge} the squared height factor
is $|z|^2/b_h+O(E_h)$ and $e^{-2i\theta_h}=z^2/|z|^2+O(E_h)$.
Now $|z|^2=1-d_h\sin\varphi$ and
$(b_h+i d_h)z^2=-b_h\cos\varphi+i(\sin\varphi-d_h)$.
Substitution in the formula for $\omega$ proves
\eqref{e:height-phase-map}.
\end{proof}
\subsection{The limit of the spacetime around the observer}
\label{s:wave-geometry}

The observer crosses the wave very close to a
null characteristic. A neighbourhood of the
observer thus samples both sides of the cone
used to find the reversal. We recover the
metric on this neighbourhood, including both
transverse directions. The limit has precisely
two local Killing fields, even where the
incident transitions approach Bianchi II.

Use the model of Theorem~\ref{t:central-translation}
in its limiting triangular axes, with Ernst
coordinates $(p,r)$ equal to $(0,0)$ at
$T=X=0$. Define $\upsilon$ and $A$ by
\begin{equation}\label{e:wave-potential}
 \begin{aligned}
  2\upsilon(T)&=\tfrac12\int_0^{aT}
                t\big(f'(t)^2+\cosh^2 f(t)\big)\,\dd t,\\
  A_T&=T e^{2p} r_X,\qquad
       A_X=T e^{2p}r_T,\qquad A(0,X)=0 .
 \end{aligned}
\end{equation}
The two equations for $A$ are compatible by
the wave map equation. In the coordinates
of \eqref{e:profile-scale} put
\begin{equation}\label{e:wave-metric}
  g_*=e^{2\upsilon+p}(-\dd T^2+\dd X^2)
       +e^{-p}(\dd Y+A\,\dd Z)^2+T^2 e^p\,\dd Z^2 .
\end{equation}

\begin{theorem}\label{t:wave-geometry}
Along any of the geodesics of
Theorem~\ref{t:affine-curvature} take a subsequence
of successive observations with $h\to0$
as in Theorem~\ref{t:central-translation} with
fixed incident sign $\sigma$. There are length
units $\lambda_h$ with
\[
           h^2\log(1/\lambda_h)\longrightarrow\mathscr A
\]
and embeddings into the development, defined
eventually on every compact subset of
$(0,\infty)\times\RR^3$, in which the metric
divided by $\lambda_h^2$ converges in $C^6$ to
\eqref{e:wave-metric}. In these coordinates the
geodesic converges locally in $C^1$, parametrized
by $T$, to
\[
              X=-\sigma T,\qquad Y=Z=0 .
\]
This limiting geodesic is null also for timelike
observers. Alternatively the embeddings can
centre on the normal through any point of the
successor box. These curves converge to
$X=Y=Z=0$.

The limit is vacuum, is of Petrov type I on a
nonempty open set and has local Killing algebra
spanned by $\partial_Y,\partial_Z$ on every
connected open set. It extends analytically
through $T=0$ in the coordinates
$T\cosh Z,T\sinh Z,X,Y$.
\end{theorem}

\begin{proof}
\emph{Choice of units.}
Use the last fit, at its central parameter,
normalized as in Section~\ref{s:angular-transfer}.
Thus $t_a=1,\xi=0$ at $x_c$ on the initial
graph, and $\xi_c=0$. This only changes the
area units in \eqref{e:profile-scale} by a
factor tending to one. Denote the actual lapse
in entering $t$ units at this point by $N_0$.
First divide all lengths by $N_0$, matching
the fitted and actual $s$ lapses at $(s_*,w_*)$.
Use a circle subscript for the limits of the
fitted fields at $t_a=0$ on $\xi=0$, in particular
$u_\circ=u_\infty$. Put
\begin{equation}\label{e:wave-normalize}
 \begin{aligned}
   p_h&=\widehat P-\widehat P_\circ,&
   r_h&=e^{\widehat P_\circ}(\widehat Q-\widehat Q_\circ),\\
   \upsilon_h&=u-u_\circ,&
   A_h&=(Q-Q_\circ)/(l_h e^{\widehat P_\circ}),\\
   \lambda_h&=N_0 l_h e^{u_\circ+\widehat P_\circ/2}.
 \end{aligned}
\end{equation}
In this length unit and with the constant
change of fibre coordinates at the end of
Section~\ref{s:central-profile}, the fitted
metric $g_h$ is exactly \eqref{e:wave-metric}
with the subscripted coefficients.
Here $\widehat P_\circ$ is bounded by
\eqref{e:affine-height} and
\eqref{e:small-angle-time}. Also $u(0)=O(\log(1/h))$
by the lapse formula after
\eqref{e:angular-longitudinal}, the polynomial
bounds for $c\pm d$ and their reciprocals and
\eqref{e:angular-early}. The scale law follows
from \eqref{e:central-action} and \eqref{e:affine-entry}.

By the disk estimate in the proof of
\eqref{e:affine-quiet}, both Ernst currents on
$X=0$ are $O(T^{3/4})$ for all sufficiently
small $T$ uniformly in $h$. Indeed with
$v=T\cos\theta$ on the unit circle
the product in \eqref{e:small-angle-circle}
differs from $I$ by $O(T^{3/4})$ in $C^{1/2}$
with one time derivative $T\partial_T$, by
\eqref{e:height-local}. Thus one may integrate
from zero on this line, then in $X$ on any
fixed compact set of positive $T$.
Theorem~\ref{t:central-translation} gives
$C^6$ convergence of all four coefficients
to those in \eqref{e:wave-metric}. For
$\upsilon$ use the equations preceding
\eqref{e:angular-metric}, with the two
limiting currents orthogonal and of lengths
$aT|f'|,aT\cosh f$.

\smallskip\noindent\emph{Comparison on both sides of the characteristic.}
We prove more precisely that for any fixed
$C>1$ and $B>0$ one can achieve
\begin{equation}\label{e:wave-accuracy}
 \begin{gathered}
      \|\lambda_h^{-2}\g-g_h\|_{C^6}\le e^{-\gamma/h^2},
      \qquad h^B\le T\le C,\\
                |X|\le CT,\qquad
                          |Y|,|Z|\le C\log(1/h) ,
 \end{gathered}
\end{equation}
for some $\gamma>0$. The metric on the left is
pulled back by the embeddings constructed below.
We call errors bounded by $e^{-\gamma/h^2}$
exponentially small, allowing $\gamma$ to decrease.
Multiplication by $\exp(o(h^{-2}))$ preserves
this accuracy.

Use the normal labels after the change at
$s=\theta$ and the moving plane continued
from entry. On a fixed neighbourhood of
$(x_*,\beta_*)$ the solution is available from
$s_0$ to $C_B\log(1/h)$ for any fixed $C_B$.
Indeed at $s_0$ use all the centres in a closed
neighbourhood as in the beginning of
Section~\ref{s:long-cone}. Each centre stays
in its own tube up to at least
$s_0+\epsilon h^{-2}$ by Theorem~\ref{t:long-cone}.
These solutions agree on overlaps. The
intersection retreats strictly faster than
light, so uniqueness in Section~\ref{s:local}
applies, first for a short time and then by
continuation. The union is again a development
when attached to the preceding sections as in
Section~\ref{s:central-observers}. Indeed a past
curve from any of its points can be followed
to the base in the tube containing that point.
This also places the resulting coordinate
neighbourhood in the maximal development.

Write $L=\log(1/h)$. On this time interval
$q^{-1}\le C e^{C s}$, $q=X_3^x$, while
$V,X_\perp$ and the tilt $p^{\rm ax}=X_3^\beta/q$
are exponentially small. We distinguish this
tilt from the Ernst coordinate $p$. The
ordinary derivatives needed below of $W,D$
in the normal labels cost at most
$e^{C_B'(1+L)/h}$. In fact in the low order
calculation of \eqref{e:long-two} use $M\le C/h$
and integrate only for time $O(1+L)$.
The same calculation works in the continued
moving plane by Proposition~\ref{p:central-transport}.
We use these estimates through eight derivatives,
allowing one further derivative for the equations.

On the line $\beta=\beta_*$ compare $F,q$
with the extension in $x$ of the central
profile of the last fit. At $s_0$ the
differences are exponentially small by
\eqref{e:long-backward} and its extension argument.
They remain so on a smaller fixed neighbourhood.
Indeed in the normal labels the extra terms
from $q p^{\rm ax}\partial_\beta$ are exponentially
small, as are the errors in the equations for
$F,q$ by \eqref{e:slab-errors}. Subtract the
equations as in \eqref{e:long-backward}, now
forwards. The area equations have bounded
rates, and the shear and connection equations
cost $C(1+h^{-1})$ in the rate after dropping
the skew part. The change of speed multiplies
derivatives of the known solution. In increasing
order of $x$ derivatives the estimates cost at
most $e^{C_B'(1+L)/h}$ in all, using the
area estimates first and absorbing a small
difference by continuation. For the spatial
margin one can start at a sufficiently late
fixed $s_0$ since $q$ decays exponentially
in $s-s_0$ and is comparable to the area.
More explicitly, the fixed neighbourhood can
be chosen by a fixed margin in the limiting
centre coordinate $\xi_\infty$, since
$\partial_x\xi_\infty\asymp1$. The characteristic
range from $s_0$ onwards is bounded by a constant
times the area at $s_0$, by
\eqref{e:fixed-area-coordinates} and the inverse
clock estimates in Section~\ref{s:long-cone}.
Take a slightly larger initial range of centres.
The same comparison gives the trace pair from
\eqref{e:slab-constraints}. Time derivatives
follow from the equations.

Straighten $X_3$ at each $s$, anchoring
$y=\beta$ at $x=x_*$ as in
\eqref{e:angular-drift}. This changes the labels
by exponentially little through the required
orders. On any exponentially narrow strip about
$y_*=\beta_*$ the same comparison holds through
the $s,x$ derivatives with the fit frozen at
$y_*$, by the derivative bounds on the actual
solution alone. For derivatives in $y$ we use the
size bounds on the individual fields until the
transverse rescaling below. In the lapse itself we
need one initial comparison on the line $x=x_*$.
It is supplied there at $y_*$ by
\eqref{e:angular-early}. For changes of parameter
the positive derivatives of $\log N_s$ cost at
most $e^{C_B'(1+L)/h}$ through order six.
Indeed the derivatives of $\kappa$ up to $s_0$
cost at most $e^{C/h}$ on this neighbourhood.
Use the first fit with \eqref{e:fixed-area-reference},
the constraint comparison in the proof of
\eqref{e:angular-early} up to $\theta$, and
\eqref{e:fixed-area-bound} thereafter. For the
two extra derivatives of the constraint comparison
the denominator in $s$ units is at least $c_*h$,
with bounded derivatives. Each additional derivative
of its reciprocal costs at most another factor $C/h$,
absorbed by the powers in that proof. Now
integrate the trace equation at fixed normal
labels, using \eqref{e:axis-slope} initially.

Use the frozen fitted $(T,X)$ for functions of
$s,x$ throughout. The region of
\eqref{e:wave-accuracy} is contained in this
comparison for $C_B$ sufficiently large.
Indeed $c\pm d\asymp1$ in the fit, $q\asymp t_a$
and $\xi_x\asymp1$ there. At $x_*$,
\[
       |\xi(s,x_*)-\xi_c|\le C(1+s)t_a(s,x_*)^2+C q_*
\]
by integrating $\xi_s=-d t_a$ from $s_*$,
using $|d|\le C(1+s)t_a$ by the inverse clock
calculation. Thus $X/T=o(1)$ on this line,
and $|x-x_*|\le C' t_a$ in the region.
Here $\partial_x\log t_a=O(1+s)$, so $t_a$
is comparable along the whole joining interval
at fixed $s$.

Both coordinate changes through the required
orders cost at most powers of $h^{-1}$. On this
region the fitted Ernst currents are bounded
independently of $h$. Use convergence at a fixed
larger $T$ on a sufficiently wide interval and
the maximum principle for the null currents.
Their ordinary derivatives cost powers of
$h^{-1}$ by integration of the differentiated
current equations, with bounded rates in
$\log T$ for the highest derivatives.
Thus $g_h$, its inverse and the fitted optical
rows in these coordinates have polynomial
bounds with their derivatives. For the rows take
triangular fibre axes, using the boost between
the two normals with velocity $-d/c$.
In these axes the fitted velocity and connection
coefficients in $s$ units are bounded in value,
since they use only the currents, the area
coefficients and their first optical derivatives.

\smallskip\noindent\emph{The two transverse directions.}
In the straightened labels the actual optical
frame consists of
\[
  \partial_s+b\partial_y,\qquad q\partial_x,\qquad
      T^x\partial_x+\mathcal B\partial_y ,
\]
writing the transverse pair together and using
$b$ for the drift in \eqref{e:angular-drift}.
Rotate the pair by the angle that makes the
frozen fitted pair triangular. The angle is a
function of $s,x$ only. Its derivatives cost
at most $\exp(o(h^{-2}))$ by triangularity
as in the proof of \eqref{e:affine-quiet}, using
the estimates on $H,\mathsf V$ and the inverse
speed. Thus the comparison of the velocity
and connection coefficients, with derivatives,
persists after rotation.

Let $s_r$ be the time with $T=1$ at $x_*$.
Use as $y_r$ the straightened parameter at $s_r$
of the observer, or of the indicated normal.
It differs from $y_*$ by an exponentially small
amount by the comparison before \eqref{e:affine-tail}
or by \eqref{e:return-size} and the change of
labels. Write $\mathcal B_{\rm g}$ for the
corresponding transverse coefficient of $g_h$
in $Y,Z$. Set
\begin{equation}\label{e:wave-chart}
    y=y_r+P_h(Y,Z)^t,\qquad
    P_h^t=\mathcal B_{\rm g}(s_r,x_*)^{-1}
                           \mathcal B(s_r,x_*,y_r).
\end{equation}
We have
\[
       \|P_h\|\le e^{-\gamma/h^2},\qquad
       \|P_h\|\|P_h^{-1}\|\le e^{C(1+L)/h}.
\]
The first estimate uses \eqref{e:long-decay}.
For the second use \eqref{e:central-transport}
at the fixed normal label $(x_*,y_r)$, where
the projected columns are exactly those in
the straightening. The scalar rate has no
effect on the condition number. The remaining
generator costs $O(1/h)$ in $s$ units up to
$s_r$ by \eqref{e:slab-long},
\eqref{e:fixed-area-reference} and the bound
on $M$ in Section~\ref{s:long-cone}, with
the mixed term integrable. At entry the cost
is polynomial by \eqref{e:return-rows}.
The rotation and the fitted matrix at the
reference point have bounded condition numbers.

At $s_r,x_*$ the difference
$\mathcal B P_h^{-t}-\mathcal B_{\rm g}$ is
therefore exponentially small through six
derivatives in $Y,Z$. Indeed the value at the
origin agrees exactly and each derivative
gains a factor $\|P_h\|$ multiplying an
exponentially small derivative of $\mathcal B$. The extra
factor $O(L)$ in the transverse range is
absorbed in the exponential estimate.
To transport this comparison use
\eqref{e:angular-relative} and
\eqref{e:angular-drift}. Before rotation they
read
\[
 \begin{aligned}
   \partial_s\mathcal B
       &=\big(-\kappa I-H+2T^x v^t/q\big)\mathcal B
                                            &&(x=x_*),\\
   q\partial_x\mathcal B
       &=(\alpha_3 I-\mathsf V^t)\mathcal B .
 \end{aligned}
\]
In the first line the drift vanishes for
all $y$ on this line, and $q\partial_x b=2v^t\mathcal B$.
Include the derivatives of the rotation on
both sides. The generators then differ from
the corresponding fitted generators by
exponentially small errors. The latter are
bounded, and the interval in $s$ has length
$O(1+L)$, the interval in $\dd x/q$ bounded
length. Integrate first at $x_*$ in $s$ and
then in $x$, multiplying the equations on the
right by $P_h^{-t}$. This proves the same
comparison everywhere through six derivatives.
Indeed differentiated coefficients cost at most
$\exp(o(h^{-2}))$ at each lower order insertion,
and derivatives in the direction of integration
are recovered from the equations.

The spatial equation for $b$ now gives the
same exponential smallness for $bP_h^{-t}$,
since $v$ is exponentially small. For the
lapse ratio use the identical integrations
with rates $-\kappa,\alpha_3$ for its logarithm
in the two directions. Thus both the optical
rows and the ratio of the rescaled lapse to
the fitted lapse have the asserted accuracy.
Inverting the frame costs only powers of
$h^{-1}$ in the fitted metric. This proves
\eqref{e:wave-accuracy}. All the changes of
variables are injective. For the area and
space coordinates use $c\pm d>0$ and strict
monotonicity of $\xi$ on the level sets of
$t_a$. The formula for the embeddings is the
same on overlapping rectangles.

On a compact interval of $T>0$ the actual
geodesic has $X=-\sigma T+o(1)$ by the
comparison preceding \eqref{e:affine-tail}.
Here changing $x$ by an exponentially small
amount costs only a polynomial in the
projection to $T,X$. The velocity in the
optical frame tends to $\sigma e_3$ by
\eqref{e:null-transport} and the mass bound.
Thus $\dd X/\dd T\to-\sigma$ by
\eqref{e:fixed-area-coordinates}, and
$\dd(Y,Z)/\dd T\to0$ by the frame comparison,
since $\dd T/\dd s$ is bounded away from zero
there. This keeps the geodesic in the charts
by continuation from $s_r$. For the normal
through the successor box the label differs
from $w_*$ by $O(e^{-\Pi/4})$ in the labels
at $s_*$. Use the estimate for $\xi(s,x_*)$
and $d=o(1)$ instead, with zero spatial
velocity. This gives the other limit.

\smallskip\noindent\emph{Inhomogeneity and extension of the limit.}
Vacuum follows by convergence. The solution
$f$ is analytic in $t^2$ at zero, since the
iteration after \eqref{e:profile-product}
also converges on a small complex disk. Thus
$p,r,\upsilon$ are analytic in $T^2,X$, and
$A,e^{2\upsilon}-1$ are divisible by $T^2$.
For $v=T\cosh Z$, $w=T\sinh Z$ use
\[
   T^2\dd Z=v\dd w-w\dd v,\qquad
   T\dd T=v\dd v-w\dd w,\qquad
   -\dd T^2+T^2\dd Z^2=-\dd v^2+\dd w^2 .
\]
This gives analytic coefficients across the
two null planes and determinant $-e^{4\upsilon+2p}$
there. In particular the limiting light ray
continues through their intersection.

It suffices to find scalar curvature invariants
with differential of rank two at one point.
First put $f=0$ and use the Weyl matrix at
the end of Section~\ref{s:central-profile}.
For $z=(j-i k)^2$ in that calculation,
\[
             \SI=\frac{27(2-z)^2}{4(3-z)^3},
                  \qquad |z|=a^2T^2/4 .
\]
At $T=T_0,X=0$ with $0<|z|<1$, the rational
function has nonzero derivative. For $k\ne0$,
$\partial_X\arg(j-i k)=b e^{-p}\ne0$ and the
real and imaginary parts give rank two. For
$k=0$, $p'=\pm a$, so $\partial_T\SI\ne0$
and $\partial_X\log|\II|=-2p'\ne0$.
The rank and the distinct eigenvalues persist
for sufficiently small $\eta_0$ by compactness
of the rotations defining the model.

After clearing denominators the nonzero
minor is analytic, so the rank is two on
a dense open set. Every local Killing field
is therefore tangent to the fibres. The mixed
Killing equations make its two components
independent of $T,X$. On each flat fibre it is
affine with linear part skew for the fibre
metric. A nonzero such linear part fixes a
positive definite form up to scale in dimension
two. The fibre metrics cannot be proportional
on any open set, since their determinant is
$T^2$ and their first entry has a finite
positive limit at $T=0$, by analyticity.
Only the translations remain.
\end{proof}
\section{The amplitude of the curvature oscillations}
\label{s:central-amplitude}

The passages on the incident side have
$-\SI\asymp h^2$. The oscillation of the index
on a full return is much larger. The observer
travels close to one edge of the cone, where a
small velocity gradient can compete with the
spatial profile of Section~\ref{s:central-profile}.
The two contributions to the Weyl matrix then
have a cancellation in its quadratic trace.

\begin{theorem}\label{t:central-amplitude}
Take $\eta_0$ sufficiently small and fixed.
For each geodesic of Theorem~\ref{t:affine-curvature}
the cluster set of the speciality index contains
$0$, $1$ and, for some nonzero complex $z$, the
whole curve
\begin{equation}\label{e:amplitude-curve}
        \left(1-\tfrac32 z^2 v^2+\tfrac12 z^3 v^3\right)^2,
                      \qquad 0<v<\infty .
\end{equation}
In each sufficiently late step there is a point
with $|\SI|\ge e^{c/h^2}$ for some fixed $c>0$.
In particular
\[
   \limsup_{\Delta\downarrow0,\ \II\ne0}
           \frac{\log(1+|\SI|)}{\log(1/\Delta)}>0 .
\]
These assertions use only points where $\II\ne0$.
For the tidal force of Theorem~\ref{t:affine-tides},
\begin{equation}\label{e:amplitude-tide}
  \liminf_{\Delta\downarrow0}\Delta^2\mathcal T=0,\qquad
  \limsup_{\Delta\downarrow0}\Delta^2\mathcal T>0 .
\end{equation}
\end{theorem}

Write $L=\log(1/h)$ and use $T,X$ of
\eqref{e:profile-scale}. In the triangular frame
of the Ernst solution write $U,R$ for its velocity
and spatial current, identifying pairs with complex
numbers. The cone is $|X|\le T$.

\subsection{The logarithmic term on the axis}

We will use the expansion
\begin{equation}\label{e:amplitude-axis}
 \begin{aligned}
      U(T,0)&=T^2 u+O(B(T)),\\
      R(T,0)&=T(r+s\log T)+O(B(T)),\\
      B(T)&=T^3+L^{-1}T^{7/4},\qquad
              |r|\asymp1,\quad |s|\asymp L^{-1}.
 \end{aligned}
\end{equation}
Here $s$ is a complex coefficient, and the
errors hold also through three Euler derivatives
$T\partial_T$ for $0<T\le T_1$ with $T_1$
sufficiently small and fixed. The number $u$
can be made arbitrarily small by taking
$\eta_0$ small, then $h$ small.

Use the normalized factors of
\eqref{e:profile-factor}, denoted by $F_\pm(v)$
in this calculation. Their jump
$J(v)=\bar C K(l_h v)C^{-1}$ has $J(0)=I$ and
on the two half intervals
\[
        J(v)=I+i v H_{\sgn v}+O(v^2/L^2),
               \qquad |H_\pm|\le C/L .
\]
Indeed use the differentiated transport of
Section~\ref{s:central-height}. The $H_\pm$
are real symmetric and trace free by symmetry
and unitarity. We have
\begin{equation}\label{e:amplitude-slope}
                          |H_+-H_-|\asymp1/L .
\end{equation}
In fact use $W_R,W_L$ of \eqref{e:profile-angle},
now as functions of $w$ with fixed starting
point and moving cut ends. At zero we have
\[
 h W_R' W_R^{-1}\to i\gamma\sigma_3,\qquad
 h W_L' W_L^{-1}\to-i\gamma\sigma_3,\qquad
                 \gamma=-F_+'(0)>0
\]
by \eqref{e:shear-actions}. Indeed use the split
at $|x|=h^{1/6}$ in the proof of
\eqref{e:axis-phase} for each half. The middle
transport from $x_c$ costs $O(h^{1/3})$ after
$h\partial_w$, and the outer one has just the
diagonal phase up to $o(1)$ with this derivative.
The real phase in the first diagonal entry,
multiplied by $-h$, tends in $C^1$ near zero to
$F_+$ or $F_-$, respectively. This follows by
fixing the end as there, since $h D_3\to x$,
$h D_1\to0$ and $\lambda\to0$ in
\eqref{e:central-lax}. The two derivative signs
are opposite by reflection.

Thus with $C=W_R(0)$ and
$O_*=\lim W_L(0) W_R(0)^{-1}$, differentiating
$K=W^t W$ gives
\begin{equation}\label{e:amplitude-direction}
        L(H_- - H_+)\to
        -2\gamma(O_*^t\sigma_3 O_*+\sigma_3)
            =-\frac{4\gamma b_*^2}{c}\operatorname{sym} A .
\end{equation}
Here the axes are those of \eqref{e:profile-fixed}.
In particular this gives \eqref{e:amplitude-slope}.

We keep terms through degree nine to allow
ordinary differentiation near either null plane
of Theorem~\ref{t:wave-geometry}. For real $v$
near zero the two values of
$F_\pm^{-*} F_\pm^{-1}$ agree and have the
common expansion
\begin{equation}\label{e:amplitude-jump}
  I-2v(D+S\log|v|)+v^2 E+\sum_{j=3}^9 v^j E_j
                    +O(|v|^{10}+L^{-1}|v|^{7/4}),
\end{equation}
where $S=(H_- - H_+)/(2\pi)$ and the
other coefficients are real symmetric and bounded.
The error holds in $C^{1/2}$ on each rescaled
annulus, including eleven Euler derivatives.
Here are details of the remainder. Remove the
local jump as in the proof of
\eqref{e:height-entire}. Its factors differ
from $I$ by $O(1/L)$ in $C^{3/4}$ in the scaled
variable $v$, also with the Euler derivatives.
The remaining analytic matrix and its derivatives
are uniformly bounded by the area estimate and
the normalization at zero there. In particular
$F_\pm(0)=I$, and the jump difference
$F_-(J-I)$ equals $iv H_{\sgn v}$ up to
$O(L^{-1}|v|^{7/4})$ in these annular norms.

Use its Cauchy integral on a fixed interval
about zero, adding a bounded analytic matrix.
The linear density contributes the common
singular part $v S\log|v|$ and the opposite
imaginary parts $\pm i v H_{\sgn v}/2$ on the
two banks, up to analytic terms. For the
remainder density subtract the constant and
linear terms of its Cauchy integral. The error
is $O(L^{-1}|v|^{7/4})$. Indeed on lengths
comparable to $|v|$ use the rescaled H\"older
bound for the Cauchy projection. For smaller
lengths integrate the subtracted kernel
$v^2/(x^2(x-v))$ directly, and for larger ones
sum $C L^{-1}|v|^2 l^{-1/4}$ on dyadic lengths
$l$. The argument applies after Euler
differentiation by commutation with dilation,
using a fixed cutoff. This proves
\eqref{e:amplitude-jump} by multiplication and
conjugation symmetry. Products involving $v^2$
times a logarithm divided by $L$ are absorbed
in the stated error.

We may take the polynomial part to be the
Taylor polynomial of a positive matrix of
determinant one. Indeed divide it near zero
by the positive square root of its determinant.
The change is within the remainder since the
original product has determinant one and
$\tr S=0$.

Put $B_n(T)=T^n+L^{-1}T^{7/4}$.
On the circle $v=T\cos\theta$ the error is
$O(B_{10}(T))$ in $C^{1/2}$ with the Euler derivatives.
Indeed a localization to $|\cos\theta|\asymp 2^{-j}$
costs $C 2^{j/2}B_{10}(2^{-j}T)$ in this norm, summable
up to both zeros of the cosine. Factor the
product by the analytic factor $Y_0(\zeta)$
of \eqref{e:small-angle-circle}, where here
and below $Y_0'$ denotes the $\zeta$ derivative.
Then
\[
 \begin{aligned}
   Y_0(0)&= I+T^2 E_0+\cdots+O(B_{10}(T)),\\
   Y_0'(0)&=-T(D+S\log T+c_0 S)+T^3 E_1+\cdots+O(B_{10}(T))
 \end{aligned}
\]
where the omitted polynomials are even and odd
respectively, of degree at most nine. All coefficients
are bounded and $c_0$ is real and universal.
Indeed the linear term in the product has zero
mean and its first Fourier coefficient gives the
first order term in the second line. Through
degree nine all further contributions involving
$S$ are $O(L^{-1}T^2(1+|\log T|)^9)=O(B_{10}(T))$.
For the polynomial part $T\mapsto-T$ takes the
factor at $\zeta$ to the factor at $-\zeta$
by uniqueness. This gives the displayed parity.
The first order factor without $S$ is
$I-T\zeta D$, so that
\[
               E_0+E_0^t=E/2-D^2 .
\]
The tenth order remainder costs
$C T^{10}(1+|\log T|/L)^{10}=O(B_{10}(T))$ by the smooth
factorization of \eqref{e:small-angle-circle}.

Apply the reconstruction after \eqref{e:profile-product}.
The factor $Y_h^0$ there has boundary product
conjugated by $O_h$. Thus $D,S$ and the symmetric
part of $E_0$ are conjugated by this rotation.
Since $\zeta=T/(2v)+O(v^{-3})$ at infinity,
the resulting coefficients in \eqref{e:amplitude-axis}
are
\[
 \begin{aligned}
     S(u)&=-4O_h(\operatorname{sym}E_0)O_h^t,\\
     S(r)&=2O_h\big(D+(c_0+1/2)S\big)O_h^t,\qquad
     S(s)=2O_h S O_h^t ,
 \end{aligned}
\]
where on the left $S(\cdot)$ is the current
matrix. The eleven Euler derivatives in the product
give ten for the currents. By the same parity
there are polynomials in $T^2$ with bounded
coefficients giving
\begin{equation}\label{e:amplitude-cubic}
 \begin{aligned}
   U(T,0)&=T^2(u+\cdots)+O(B_{10}(T)),\\
   R(T,0)&=T(r+s\log T+T^2r_3+\cdots)+O(B_{10}(T)),
 \end{aligned}
\end{equation}
again retaining all degrees below ten.
In particular on each
subsequence of \eqref{e:profile-fixed},
\begin{equation}\label{e:amplitude-alignment}
       r\to r_*=\lim_{T\downarrow0}R_*(T,0)/T,\qquad
       Ls\to-k_*r_*,\qquad k_*=\frac{2\gamma b_*^2}{\pi c}=b_*^2=e^{-\pi\eta_*^2} ,
\end{equation}
where $R_*$ is the model current in
Theorem~\ref{t:central-translation}. Indeed $S(r_*)$
is $2\operatorname{sym} A$ in the final axes, by
the model value at zero, and $D$ tends to
$\operatorname{sym} A$ before the rotation by
\eqref{e:profile-fixed}. Use \eqref{e:amplitude-direction}
for the second limit.
To identify $D,E$ one can first take the limit
in \eqref{e:amplitude-jump} at each fixed $v\ne0$,
then expand $e^{-v A^t}e^{-v A}$ at zero, since
the limiting remainder is $O(|v|^3)$. In the
further limit of \eqref{e:profile-factor} this
gives $D\to c S_*$ and $E\to 2c^2 I$.
Hence $E_0$ tends to zero
and $|r|$ to $2c$, as for the explicit disk
factor of Section~\ref{s:central-profile}.
This proves all the assertions of
\eqref{e:amplitude-axis}.

\subsection{Across the two characteristics}

Set $Q(a)=(\Im a)^2-i\Re a\Im a$ and put
\[
  U^0=T^2u-X s,\qquad
  R^0=T(r+s\log T)+TX\big(Q(r)-2u\big).
\]
On $|X|\le T$, $T+|X|\le T_1$ we claim
\begin{equation}\label{e:amplitude-cone}
            U=U^0+O(B(T)),\qquad R=R^0+O(B(T))
\end{equation}
also through three derivatives in
$T\partial_T,T\partial_X$.
In the triangular frame the equations read
\[
 \begin{aligned}
  -T U_T&=T R_X+Q(U)-Q(R),\\
  -T R_T&=-R+T U_X+i\Im(\bar U R).
 \end{aligned}
\]
In fact we can retain the regular terms of
degree below ten on
$|X|\le CT$ for any fixed $C$, taking $T_1$
sufficiently small. There are polynomials
$U^\circ,R^\circ$ in $T,X$ of total degree
at most nine, with bounded coefficients, such
that
\begin{equation}\label{e:milne-regular}
 \begin{aligned}
  U&=U^\circ-Xs+O(E_{10}),&
     U^\circ&\in T^2\mathbb C[T^2,X],\\
  R&=R^\circ+Ts\log T+O(E_{10}),&
     R^\circ&\in T\mathbb C[T^2,X],\\
  E_{10}&=T^{39/4}+L^{-1}T^{7/4}.
 \end{aligned}
\end{equation}
These errors hold through four derivatives in
$T\partial_T,T\partial_X$. The coefficients
converge along the subsequence to the Taylor
coefficients of the model. In particular with
$u_0=u$ and
\[
  r_1=Q(r)-2u_0,\qquad u_1=-2r_3-i\Im(\bar u_0 r),
              \qquad 2r_2=\dd Q(r)[r_1]-2u_1 ,
\]
the expansions through degree three, with
$B_*=T^{15/4}+L^{-1}T^{7/4}$, are
\begin{equation}\label{e:milne-currents}
 \begin{aligned}
  U&=-Xs+T^2(u_0+Xu_1)+O(B_*),\\
  R&=T(r+s\log T+Xr_1+X^2r_2+T^2r_3)+O(B_*).
 \end{aligned}
\end{equation}
To prove \eqref{e:milne-regular} start with
the polynomial parts of \eqref{e:amplitude-cubic}.
Successively determine the coefficients of
$X^{j+1}$ from those through $X^j$ by solving the
two current equations for $T\partial_X(R,U)$
and discarding degrees ten and above. The first
right hand side $-TU_T-Q(U)+Q(R)$ is divisible
by $T^2$ on the regular polynomials. In the
second, $R-TR_T-i\Im(\bar U R)$ is divisible by
$T^3$ since the terms linear in $T$ cancel.
Thus the two divisibilities and parities persist.
The linear terms with $s$ solve the linear
equations and all their products with currents
cost $O(L^{-1}T^{7/4})$. Substitution therefore
leaves a residual $O(B_{10}(T))$ with the scaled
derivatives. The same equations give errors
$O(B_{10}(T))$ on the axis through nine mixed
derivatives, by induction on the number of
$X$ derivatives. The convergence of the initial
coefficients follows by taking subsequences in
\eqref{e:amplitude-cubic}, passing to the limit
at each fixed $T$ and then comparing coefficients
at zero. The recursion gives the other coefficients.

Choose a small fixed $T_0$ so that $|U\pm R|$
are sufficiently small on $|X|\le 2T_0$ at
$T=T_0$, by Theorem~\ref{t:central-translation}.
Their ordinary derivatives through order ten
are bounded there. The maximum principle and
the small velocity estimate in
Section~\ref{s:gowdy-ends} give
$|\partial_X^{10}(U,R)|\le C' T^{-1/4}$ on
$|X|\le T_0+T$ down to zero. In fact in time
$-\log T$ the differentiated null equations have
arbitrarily small upper growth rate at highest
order, with products of lower derivatives as
sources. Taking this rate below $1/80$ gives
$O(T^{-j/40})$ at orders $1\le j\le10$ by
induction. Taylor expansion in $X$ now gives
\eqref{e:milne-regular} including four scaled
spatial derivatives, decreasing $T_1$ depending
on $C$. The equations recover the time derivatives.

\subsection{The cancellation in the quadratic trace}

Take the physical triangular axes in area units
and put $M=N_{\rm area}^2\cW$. With the magnetic
sign of \eqref{e:profile-metric}, on $X=-\sigma T$
we obtain
\begin{equation}\label{e:amplitude-matrix}
 \begin{aligned}
    M&=m_0 T^2\diag(1,-2,1)
           +\frac{\sigma T s}{2}
                \begin{pmatrix}
                 1&i\sigma&0\\ i\sigma&0&0\\0&0&-1
                \end{pmatrix}
           +O(B(T)),\\
    m_0&=-u/2-r^2/4,\qquad |m_0|\asymp1 .
 \end{aligned}
\end{equation}
We give the curvature calculation also for use
at finite $T$. Write $f+i g=U/2$, $j+i k=R/2$
and $D=(|R|^2+|U|^2)/4$ here. The physical
second form in area lapse units, the acceleration
and the nonzero brackets up to skew symmetry are
\[
  \begin{pmatrix}-f&-k&0\\-k&f-1&0\\0&0&f-D\end{pmatrix},
  \qquad A_3=j-\tfrac12\Re(\bar U R),\qquad
  c_{311}=-c_{322}=j,\quad c_{321}=2g .
\]
In particular the scaled spatial Ricci entries
$11,22,33,12$ are
\[
      T j_X-A_3 j+2g^2,\quad
      -T j_X+A_3 j-2g^2,\quad
      -2(j^2+g^2),\quad T g_X-(A_3+2j)g .
\]
Gauss and Codazzi give the exact entries
\begin{equation}\label{e:amplitude-weyl}
 \begin{aligned}
   M_{11}&=(D+1)U/2-U^2/2-|R|^2/4+T R_X/2+(j-A_3)R/2,\\
   M_{33}&=(U^2-2U-R^2)/4,\\
   M_{12}&=-i(D R+T U_X)/2+(i\Re U-3\Im U)R/4
                                      +i(j-A_3)(1-U/2).
 \end{aligned}
\end{equation}
The other off-diagonal entries vanish. In taking
the curl the longitudinal derivative on a scaled
component is $T\partial_X-A_3$ before adding the
connection terms. By \eqref{e:amplitude-cone},
$j-A_3$, $U^2$, $UR$ and $D(|U|+|R|)$ cost
$O(B(T))$ on the small triangle. Substitution
now gives \eqref{e:amplitude-matrix}.

These measurements apply on the actual observer
with the indicated errors for
$e^{-b_{\rm cut}/h^2}\le T\le T_1/2$, taking $b_{\rm cut}>0$
sufficiently small. Indeed in the last fit
the observer follows $X=-\sigma T$ to within
$O(e^{-a_*/h^2})$ in the fitting labels as in
the proof of \eqref{e:affine-tail}. The spatial
derivative costs in comparing curvature are
absorbed there. We can take $b_{\rm cut}$ small enough
that this interval precedes the common section
\eqref{e:central-time} and the remaining exponential
errors are $o(T^3)$ throughout. Here the measured
$T$ is the one on the fitted characteristic at
the same harmonic time. The lapse ratio
and boost between the two normal frames are
bounded. Use the triangular axes at the fitted
point for the comparison, allowing conjugation
of the whole formula if the orientation changes.

Write $w=m_0 T^2$, $b=\sigma T s/2$. In the
displayed part of \eqref{e:amplitude-matrix}
the quadratic trace and determinant are
\[
                   6w^2,\qquad -2w^3+3w b^2-b^3 .
\]
At $T=1/(L v)$ for any fixed $v>0$ the error
in the matrix is $o(L^{-2})$. Thus the reading
equals the expression of \eqref{e:amplitude-curve}
up to $o(1)$ with $z=\sigma Ls/(2m_0)$ or its
conjugate. These parameters have a nonzero
subsequential limit. Taking the same subsequence
for each $v$ gives the curve and its limit $1$
as $v\downarrow0$. The value $0$ is approached
at entry by \eqref{e:return-entry} and
\eqref{e:null-conclusion}.

At $T=L^{-3/2}$ the error in the quadratic
trace is $O(B(T)(|w|+|b|))=o(|w|^2)$ and
the determinant is $-b^3(1+o(1))$.
Here $|b/w|\asymp\sqrt L$, giving
$|\SI|\asymp L^3$. From there down to
$T_*=e^{-b_{\rm cut}/h^2}$ we still have
$\det M=-b^3(1+o(1))$. At $T_*$,
\[
 \frac{|\tr M^2|}{|b|^2}
        \le C\left(|w/b|^2+B(T_*)/|b|\right)
        \le C T_*^{3/4}.
\]
Thus $|\SI|\ge c' T_*^{-9/4}$ there if the
denominator stays nonzero. If a zero intervenes,
take points approaching the first zero, since
the numerator stays nonzero. The bound in affine
time follows from $\log(1/\Delta)\le C/h^2$
up to the common section by \eqref{e:affine-switch}
and \eqref{e:affine-transfer}.

Finally take $T$ in a fixed small interval
inside $(0,T_1/2)$. By \eqref{e:amplitude-matrix}
the null transverse measurement on the
longitudinal axis in area units has norm
comparable to $T^2$. Indeed the first matrix
gives the difference $3w$ of the first two
entries and the other terms are smaller.
The observer has this direction up to $o(1)$
by \eqref{e:null-transport} and the mass bound.
Thus $F$ of Section~\ref{s:affine-tides} in
the harmonic units of \eqref{e:long-fit} is
bounded below. The ratio of remaining affine
length to its rate in those units is bounded
below as well. On a shorter interval one can
integrate over a fixed amount of harmonic time,
since $T$ has bounded logarithmic rate, the
lapse has bounded logarithmic rate by the
current estimates and the Hamiltonian remains
comparable to $q|\pi_x(0)|$. This gives the
positive upper limit in \eqref{e:amplitude-tide}.
For the lower limit use
\eqref{e:affine-incident} and \eqref{e:affine-early}.
This proves Theorem~\ref{t:central-amplitude}.

\section{Curvature near the Milne horizon}
\label{s:milne}

The limiting wave extends analytically across the
two null planes of Theorem~\ref{t:wave-geometry}.
For bounded $Z$ the curvature of the approaching
waves first differs by order one from that of
the extension at $T\asymp1/\log(1/h)$. The spatial dependence
at this scale explains the cancellation in
\eqref{e:amplitude-matrix} on the two characteristics.

Take the subsequence and the fitted metric $g_h$
of \eqref{e:wave-normalize}, with limit $g_*$
in \eqref{e:wave-metric}. Use the regular coordinates
\[
 v=T\cosh Z,\qquad w=T\sinh Z,\qquad X,Y,
 \qquad \omega=v\,\dd w-w\,\dd v,\qquad
 \Theta=v\,\dd v-w\,\dd w .
\]
Put $\gamma=-\dd v^2+\dd w^2+\dd X^2$ and
$L=\log(1/h)$. Write $u_0,r,s$ for the three
complex coefficients $u,r,s$ of \eqref{e:amplitude-axis}
in the area units of \eqref{e:wave-normalize}.
This change amounts to replacing $T$ in that
expansion by $\rho(x_c)T$ with $\rho(x_c)\to1$.
In particular $Ls\to s_*=-e^{-\pi\eta_*^2}r_*\ne0$
by \eqref{e:amplitude-alignment}. Define
\begin{equation}\label{e:milne-wave}
 \mathcal H_s=(\Re s)X\log T\,(\gamma-\dd Y^2)
       +(\Im s)\left(\log T-\tfrac12+\frac{X^2}{T^2}\right)
                                             \omega\,\dd Y .
\end{equation}

\begin{theorem}\label{t:milne}
For any fixed $C>1$, take $0<T\le T_1$,
$|X|\le CT$, $|Y|,|Z|\le C$, with $T_1$ small.
In the regular coordinates there are polynomials
$J_h$ of degree at most three, converging to
the cubic Taylor polynomial of $g_*$ at the
origin, such that
\begin{equation}\label{e:milne-expansion}
  |\partial^j(g_h-J_h-\mathcal H_s)|
       \le C'\big(T^{15/4}+L^{-1}T^{7/4}\big)T^{-j},
                                      \qquad 0\le j\le3 .
\end{equation}
The metrics converge uniformly down to $T=0$.
On restricting to $T\ge T_{\min}(h)>0$ the
necessary and sufficient conditions for convergence
to $g_*$ in the indicated norms are
\begin{equation}\label{e:milne-thresholds}
 \begin{array}{ccc}
     C^1 & C^2 & C^3\\ \hline
     \log(1/T_{\min})=o(L) & L T_{\min}\to\infty
                                    & L T_{\min}^2\to\infty .
 \end{array}
\end{equation}

In the triangular frame of $g_h$ put $z=X/T$,
$q=s/(2T)$ and $m=-u_0/2-r^2/4$. Up to complex
conjugation the Weyl matrix is
\begin{equation}\label{e:milne-curvature}
 \cW=m\diag(1,-2,1)+q
   \begin{pmatrix}-z&i&0\\i&0&0\\0&0&z\end{pmatrix}
                         +O(T+L^{-1}T^{-1/4}).
\end{equation}
In particular whenever $LT\to0$,
\begin{equation}\label{e:milne-invariants}
 LT\big(|\II|^{1/2}+|\det\cW|^{1/3}\big)
   =\tfrac12|Ls|\left(\sqrt{2|z^2-1|}+|z|^{1/3}\right)+o(1).
\end{equation}
The metric and scalar invariant assertions apply
also to $\lambda_h^{-2}\g$ on $T\ge h^B$ for any
fixed $B>0$.
\end{theorem}

There is a linearized vacuum wave at the scale
of the $C^2$ threshold. Indeed let $J_h^\sharp$
be $J_h$ minus
$\log L\big((\Re s)X(\gamma-\dd Y^2)+(\Im s)\omega\,\dd Y\big)$.
In metric components, \eqref{e:milne-expansion} gives
\begin{equation}\label{e:milne-linear}
 L^2(g_h-J_h^\sharp)(\,\cdot\,/L)
      \longrightarrow \mathcal H_{s_*}
                 \quad\text{in }C^3_{\rm loc}(v>|w|).
\end{equation}
In the Minkowski metric $\gamma+\dd Y^2$ the
trace reversal replaces $\gamma-\dd Y^2$ in
\eqref{e:milne-wave} by $-2\dd Y^2$. The resulting
tensor is divergence free since its coefficients
are independent of $Y$ and
$(w\partial_v+v\partial_w)T=0$. Its components
solve the flat wave equation. Indeed
$\Box(X\log T)=0$, and for
$H=\log T-1/2+X^2/T^2$ one has
$\Box H=2H_T/T$, giving $\Box(vH)=\Box(wH)=0$.
Thus $\mathcal H_{s_*}$ solves the linearized
vacuum equation in harmonic gauge. The change
of $\II$ on the axis detects its curvature.

\begin{proof}
Use \eqref{e:milne-currents} in the new area
units, still writing $r_1,r_2,r_3,u_1$ for the
corresponding coefficients. They converge to
those of the model by first taking a subsequence
at fixed $T$ and then comparing Taylor coefficients
at zero in \eqref{e:amplitude-cubic}. Put
$E_1=T^{15/4}+L^{-1}T^{7/4}$.

\smallskip\noindent\emph{Regular coordinates.}
In the normalization \eqref{e:wave-normalize},
the three potentials satisfy
\[
 \begin{aligned}
    T(p_h)_T&=-\Re U,& T(p_h)_X&=\Re R,\\
    T(\upsilon_h)_T&=(|U|^2+|R|^2)/4,&
    T(\upsilon_h)_X&=-\Re(\bar U R)/2,\\
    (A_h)_T&=e^{p_h}\Im R,&
    (A_h)_X&=-e^{p_h}\Im U .
 \end{aligned}
\]
Integrate first from zero on the axis and
then in $X$. With the same derivative convention,
\[
 \begin{aligned}
    p_h&=P+(\Re s)X\log T+O(E_1),\qquad
    \upsilon_h=V+O(E_1),\\
    A_h/T^2&=F+\tfrac12(\Im s)
              \big(\log T-\tfrac12+X^2/T^2\big)+O(E_1/T),
 \end{aligned}
\]
where
\[
 \begin{aligned}
    P&=\Re\big(Xr+X^2r_1/2+X^3r_2/3+T^2(Xr_3-u_0/2)\big),\\
    V&=T^2\big(|r|^2/8-X\Re(\bar u_0 r)/2\big),\\
    F&=\Im\big(r/2-Xu_0-X^2(u_1+u_0\Re r)/2
                           +T^2(r_3-r\Re u_0/2)/4\big).
 \end{aligned}
\]
For instance the $X^2/T^2$ term comes from $-Xs$
in the time current. All products of the singular
corrections with an extra power of $T$ in the
metric are absorbed using
$L^{-1}T^2(1+|\log T|)^3=O(E_1)$.

In the regular coordinates the metric is
\[
 g_h=e^{p_h}\left[\gamma+(e^{2\upsilon_h}-1)
                    (\dd X^2-\Theta^2/T^2)\right]
       +e^{-p_h}\left(\dd Y+(A_h/T^2)\omega\right)^2 .
\]
Use $P,V,F$ in place of $p_h,\upsilon_h,A_h/T^2$
and truncate at degree three to obtain $J_h$.
This is analytic before truncation since $V$
is divisible by $T^2=v^2-w^2$. Its Taylor
coefficients converge to those of $g_*$ by the
current expansions. Both one-forms $\Theta,\omega$
have coefficients $O(T)$ for bounded $Z$, and
each regular derivative costs at most $C'/T$
by the coordinate formulas. This proves
\eqref{e:milne-expansion}.

\smallskip\noindent\emph{Curvature and the thresholds.}
Use \eqref{e:amplitude-weyl} with
\eqref{e:milne-currents} and divide by
$T^2 e^{2\upsilon_h+p_h}$, the squared lapse
in time $-\log T$. The linear terms with $s$
in the diagonal are $Xs(-1,0,1)/2$ before
division and the $12$ entry contains $iTs/2$.
This proves \eqref{e:milne-curvature}.
The quadratic trace and determinant of its
displayed part are
\[
       6m^2+2(z^2-1)q^2,\qquad
               -2m^3+(1+2z^2)mq^2+zq^3 .
\]
This gives \eqref{e:milne-invariants}. Its spatial
factor is bounded away from zero, so even at
fixed small $h$ the fitted metric has unbounded
curvature invariants as $T\downarrow0$. At
$T=t/L$ for fixed $t>0$ we have $q\to s_* /(2t)$.
On $X=0$ the limiting quadratic trace therefore
differs from its value at the origin of the
model by $-s_*^2/(2t^2)$.

The uniform convergence and the sufficient
conditions in \eqref{e:milne-thresholds} follow
from \eqref{e:milne-expansion} at small $T$ and
compact convergence elsewhere. On a subsequence
with $LT_{\min}$ bounded, take $t$ larger than
this bound. The change of the quadratic trace
excludes $C^2$ convergence. For $C^1,C^3$ use the pair
of derivatives $\partial_X(g_h)_{YY}$ and
$2\partial_v(g_h)_{Yw}$ on $X=w=0$. The contribution
of \eqref{e:milne-wave} is
\[
       \big(-(\Re s)\log T,\ (\Im s)(\log T+1/2)\big).
\]
At $T=T_{\min}\to0$ this proves necessity for
$C^1$. Its second $v$ derivative has norm
$|s|/T^2$, so taking $T=t/\sqrt L$ gives necessity
for $C^3$ in the same way, since the differentiated
error tends to zero there. Finally on $T\ge h^B$
the change to regular coordinates and the curvature
calculation cost only powers of $1/h$. Thus
\eqref{e:wave-accuracy} gives the assertions for
the vacuum development.
\end{proof}

\subsection{Approach to either null plane}
\label{s:milne-side}

Away from the intersection of the planes a
derivative transverse to the horizon costs two
powers of $1/T$. The metric itself can now have
different limits at the same point. Its largest
second derivatives cancel from the curvature.

For $\epsilon=\pm1$ put
\[
       V=v+\epsilon w,\qquad W=v-\epsilon w,\qquad
       VW=T^2,\qquad z=X/T .
\]
Use the coordinates $V,W,X,Y$ and compare the
metrics and their curvature tensors in these
coordinates. Write $k_*=e^{-\pi\eta_*^2}$, so
$s_*=-k_*r_*$.

\begin{theorem}\label{t:milne-side}
Fix $0<V_0<V_1$, $B,C>0$ and take $T_1$ sufficiently
small. On
\[
    V_0\le V\le V_1,\qquad |z|,|Y|\le C,\qquad
    h^B\le T_{\min}\le T\le T_1 ,
\]
the following are necessary and sufficient for
the indicated uniform convergences, both for
$g_h$ and for the rescaled vacuum metrics
$\lambda_h^{-2}\g$ of Theorem~\ref{t:wave-geometry}.
\begin{equation}\label{e:milne-side-thresholds}
 \begin{array}{ll}
    g_h\longrightarrow g_* \text{ in } C^0
         &\log(1/T_{\min})=o(L),\\
    g_h\longrightarrow g_* \text{ in } C^j,\quad 1\le j\le4
         &L T_{\min}^{2j}\longrightarrow\infty,\\
    \mathrm{Riem}(g_h)\longrightarrow\mathrm{Riem}(g_*)
                 \text{ in } C^0
         &L T_{\min}^3\longrightarrow\infty .
 \end{array}
\end{equation}
If $T\to0$ and $\log(1/T)/L\to\beta$, put
$r_\beta=(1+k_*\beta)r_*$. Up to $o(1)$ the
components equal those of $g_*$ at $W=X=0$ except for
\begin{equation}\label{e:milne-side-values}
        g_{WY}=-\frac{\epsilon V}4\Im r_\beta+o(1),
        \qquad
        g_{WW}=-\frac{V^2}{16}(\Re r_\beta)^2+o(1).
\end{equation}

At $T=t L^{-1/3}$, for fixed $t>0$, the curvature
difference has just the following limiting block,
up to the curvature symmetries. With
$R_{iWWj}=g(R(\partial_i,\partial_W)\partial_W,\partial_j)$,
\begin{equation}\label{e:milne-side-curvature}
   \big(R_{iWWj}(g_h)-R_{iWWj}(g_*)\big)_{i,j=X,Y}
      =\frac{V^2 z}{4t^3}
        \begin{pmatrix}
          \Re s_*&\epsilon\Im s_*\\
          \epsilon\Im s_*&-\Re s_*
        \end{pmatrix}+o(1).
\end{equation}
\end{theorem}

\begin{proof}
Since $|Z|=|\log(V/T)|=O(1+L)$, we may work
with $g_h$ by \eqref{e:wave-accuracy}. The
coordinate changes and their derivatives cost
only powers of $1/h$. Put
\[
   F_h=A_h/T^2,\qquad K_h=(e^{2\upsilon_h}-1)/T^2,\qquad
   E=T^{35/4}+L^{-1}T^{3/4}.
\]
The errors below hold through four derivatives
in $T\partial_T,T\partial_X$ at fixed $V$,
and $\partial_V$ at fixed $T,X$. Thus an ordinary
$W$ derivative costs $O(T^{-2})$, an $X$
derivative $O(T^{-1})$ and a $V$ derivative $O(1)$.

Define $p^\circ,\upsilon^\circ,A^\circ$ by the
integrations used for \eqref{e:milne-expansion},
first from zero on the axis and then in $X$,
using just $U^\circ,R^\circ$ of
\eqref{e:milne-regular}. Define $F^\circ,K^\circ$
and $g_h^\circ$ from these potentials as above.
The divisibilities in \eqref{e:milne-regular}
give analytic functions of $T^2,X$ for all the
potentials, with $A^\circ,\upsilon^\circ$ divisible
by $T^2$. In particular $g_h^\circ$ is smooth in
the regular coordinates.

For $D=r+s(\log T-1/2)$ put
\[
   F_s=\tfrac12\Im(D+sz^2),\qquad
   K_s=\tfrac14\big(|D|^2+|s|^2/4\big)
                   +\tfrac12z^2\Re\big(\bar s(D+s/2)\big),
\]
and use subscripts zero for these expressions
at $s=0$. Then
\begin{equation}\label{e:milne-side-potentials}
 \begin{aligned}
    p_h-p^\circ&=(\Re s)X\log T+O(TE),\\
    F_h-F^\circ&=F_s-F_0+O(E),\\
    K_h-K^\circ&=K_s-K_0+O(E).
 \end{aligned}
\end{equation}
Indeed the first two lines follow as for
\eqref{e:milne-expansion}. For the last, the
leading terms in $2\upsilon_h/T^2$ come from
\[
   \frac1{2T^2}\int_0^T t|r+s\log t|^2\,\dd t
        +\frac1{T^2}\int_0^X x\Re\big(\bar s(r+s\log T)\big)
                                                   \,\dd x .
\]
This is $K_s$. The quadratic terms matter when
$|\log T|$ is comparable to $L$. The errors
$O(TE)$ in the two currents enter the quadratic
integrands multiplied by $O(T(1+|\log T|/L))$.
The factor $1+|\log T|/L$ is bounded on the
stated range and costs only a bounded factor
also after integration from zero against any
fixed power $t^\alpha$, $\alpha>-1$, relative
to the integral of that power. All other terms
involving $s$ after subtraction have an extra
factor $T$, and
$T(1+|\log T|)^2/L=O(E)$. This includes the
change from $2\upsilon_h$ to $e^{2\upsilon_h}-1$.

In these coordinates
\[
     \omega=\tfrac{\epsilon}2(W\,\dd V-V\,\dd W),
     \qquad \Theta^2=\omega^2+T^2\dd V\,\dd W .
\]
Consequently
\begin{equation}\label{e:milne-side-metric}
  g_h-g_h^\circ
    =2(F_s-F_0)\omega\,\dd Y
        +(F_s^2-K_s-F_0^2+K_0)\omega^2+O(E).
\end{equation}
The smooth metrics $g_h^\circ$ converge through
four ordinary derivatives by convergence of
the polynomial coefficients. Their limit differs
from $g_*$ by $O(T^{35/4})$ with the stated
scaled derivatives, by taking $h\to0$ at fixed
$T$ in \eqref{e:milne-side-metric}. This difference
therefore tends to zero with four ordinary
derivatives as $T\to0$. We obtain
\eqref{e:milne-side-values} since
$F_s^2-K_s\to-(\Re r_\beta)^2/4$.

On $T\ge c L^{-1/(2j)}$ the leading terms of
\eqref{e:milne-side-metric} are linear in $s$,
up to $O(L^{-2}(1+|\log T|)^2)$.
For $H=\log T-1/2+z^2$ they are
\[
        H\big((\Im s)\omega\,\dd Y
                    -\tfrac12\Re r\,\Re s\,\omega^2\big).
\]
In particular $\partial_W^j H=
(-1)^{j-1}(j-1)!W^{-j}(1/2-jz^2)$.
At $T=t L^{-1/(2j)}$, with $t>0$ fixed,
\begin{equation}\label{e:milne-side-jet}
 \begin{aligned}
  \partial_W^j(g_h-g_*)&=
    (-1)^{j-1}(j-1)!(V/t^2)^j(1/2-jz^2)\,\mathcal B+o(1),\\
  \mathcal B&=-\tfrac{\epsilon V}2\Im s_*\,\dd W\,\dd Y
          -\tfrac{V^2}8\Re r_*\,\Re s_*\,\dd W^2 .
 \end{aligned}
\end{equation}
Every other derivative of order at most $j$
tends to zero on the difference, since it
costs at most $O(T^{1-2j})$ on the scaled bounds.
The error $O(E)$ after $j$ derivatives tends
to zero even with the full cost $T^{-2j}$.
These estimates at small $T$ and compact
convergence elsewhere prove sufficiency in the
first two lines of \eqref{e:milne-side-thresholds}.
For necessity take a subsequence where the
respective condition fails with a fixed margin.
Use \eqref{e:milne-side-values} at $T_{\min}$
for the first, and \eqref{e:milne-side-jet} at
$z=0$ with $t$ sufficiently large for the
second. The changes are nonzero since
$s_*=-k_*r_*\ne0$.

Finally take $T\ge c L^{-1/3}$. The first
derivatives converge, so the terms quadratic
in the connection converge. In the second
derivatives of the metric, antisymmetry of
the curvature excludes three or more indices
$W$, counting the component and derivative
indices together. For components without $W$
use the more precise consequences of
\eqref{e:milne-side-potentials}. In $g_h-g_h^\circ$
the $XX,YY$ entries are respectively
$\pm(\Re s)X\log T+O(TE)$ and all others
without $W$ are $O(TE)$. For the $VW$ entry
the change in $e^{p_h}$ costs $O(E)$ and at
most one $W$ derivative occurs. Thus the remainders
after two derivatives cost at most $O(E/T^3)$,
also for entries containing $W$ by
\eqref{e:milne-side-metric}. This tends to zero
as $T\to0$ in the stated range. The surviving
terms in $R_{XWWX}$ and $R_{XWWY}$ are
\[
   -\tfrac12\partial_W^2\big((\Re s)X\log T\big)
                     =\frac{X\Re s}{4W^2},\qquad
   \tfrac12\partial_W\partial_X
           \big(-\epsilon V(\Im s)H/4\big)
                     =\frac{\epsilon X\Im s}{4W^2},
\]
with the opposite diagonal term in $R_{YWWY}$.
The remaining terms from the displayed part of
\eqref{e:milne-side-metric} cost at most
$O((1+|\log T|)/(LT^2))$. This yields
\eqref{e:milne-side-curvature} and the last
criterion, using any fixed $0<|z|\le C$ for
necessity.
\end{proof}

\section{Passages of finite amplitude in every return}
\label{s:central-passages}

For fixed $\eta_0$ the small motion perpendicular
to the geodesic of Proposition~\ref{p:central-profile}
has a direct effect on the observer. Each change
of axis produces a succession of resolved passages.
The number that can be distinguished in a single
step tends to infinity.

\begin{theorem}\label{t:central-passages}
For each positive integer $m$ there is $c_m>0$
such that in every sufficiently late step the
observer has an interval with $\II\ne0$,
$\Re\SI\le-c_m$ and $m$ consecutive transverse
crossings of the negative real axis. At the
crossings
\begin{equation}\label{e:central-passages}
             \Delta\,|\partial_\lambda\Im\SI|\ge c_m .
\end{equation}
This holds on every central history satisfying
\eqref{e:null-sign} and $\mu N_0\le h^{10}|\pi_x(0)|$
from some step onwards, for either incident sign.
The intervals contain no era ending.
\end{theorem}

\subsection{Convergence on the incident characteristic}

Take a subsequence as in
Theorem~\ref{t:wave-geometry} with fixed
incident sign $\sigma$. On any compact interval
of positive $T$ the Weyl matrix in area lapse
units along the observer converges in $C^1$ to
that of \eqref{e:wave-metric} on $X=-\sigma T$,
using the orientation of the comparison.
Indeed the metric converges through three
derivatives and the parametrized curve through
one. For the fitted metric this also follows
directly from Theorem~\ref{t:central-translation}
and \eqref{e:amplitude-weyl}. One can measure
$T$ on the fitted characteristic at the same
harmonic time, since the positions and velocities
in the fitting labels agree to exponential
accuracy as before \eqref{e:affine-tail}. On
the characteristic $T'=-f_{-\sigma}T$ in $s$
units with $f_{-\sigma}\asymp1$. We have
$\Delta|\partial_\lambda T|\gtrsim1$ by the
local integration at the end of
Section~\ref{s:central-amplitude}, using bounded
currents on a slightly larger interval.
Thus a transverse crossing at nonzero quadratic
trace in the limiting wave persists with a
positive lower bound in \eqref{e:central-passages}.

\subsection{Oscillations of the limiting index}

In the model use $t=aT$ and put
$E=f'^2+\sinh^2 f$. Then $E'=-2f'^2/t$ and
\[
        (E+ff'/t)'=
          -\frac{f'^2+f\sinh f\cosh f}{t}
          -\frac{2ff'}{t^2}.
\]
Since $f\sinh f\cosh f\ge\sinh^2 f$ we obtain
$E=O(t^{-1})$ by integration for $t\ge2$.
The difference of these two potential terms
is now $O(E/t)$. The same identity therefore
gives $E\asymp t^{-1}$, since $E$ cannot vanish
by uniqueness and $f(0)\ne0$. In the polar
coordinates
$(f,f')=\varrho(\sin\psi,\cos\psi)$ we have
$\psi'=1+O(1/t)$, $\varrho\asymp t^{-1/2}$.

On $X=-\sigma T$ the complex Ernst currents
of the model satisfy, with a sign $\nu$,
\begin{equation}\label{e:passage-currents}
 \begin{aligned}
  R&=t(\nu-i\sinh f)+O(t e^{-t}),\\
  U&=-t f'(\tanh f+i\nu\operatorname{sech}f)+O(t e^{-t}).
 \end{aligned}
\end{equation}
The errors hold also after differentiation in
$t$ along this line, and the partial $X$ derivatives
of both currents are $O(t e^{-t})$ with the
same convention. In fact in the diagonal
coordinates of Section~\ref{s:central-profile}
these formulas are exact with $\nu=1$.
Writing $z=Q+i e^{-P}=e^{-q}(\tanh f+i\operatorname{sech} f)$
for that point of the upper half plane, an
orientation preserving target isometry multiplies
the currents by
$(c_0\bar z+d_0)/(c_0 z+d_0)$ for real
$c_0,d_0$ not both zero. This follows from
$\dd P+i e^P\dd Q=i\,\dd z/\Im z$.
At $q=-\sigma t$ that factor is $1$ or
$\bar z/z$ up to the stated exponential accuracy.
The latter changes $\nu$ to $-1$. A reflection
can be included by changing the sign of $f$.

In the model $\Re(\bar U R)=0$ by orthogonality
of the $f,q$ coordinates. Thus $A_3=j$ in
\eqref{e:amplitude-weyl}. With $D=(|R|^2+|U|^2)/4$
we obtain, through one $t$ derivative,
\[
      \tr M^2=-D^2 R^2/2+O(t^5),\qquad
          \det M=-D^2 R^4/16+O(t^7).
\]
Here $U=O(\sqrt t)$ and $D=t^2(1+O(t^{-1}))/4$
by \eqref{e:passage-currents}. Thus the limiting
index satisfies
\begin{equation}\label{e:passage-oscillation}
                t^2\SI=-27+54i\nu f(t)+O(t^{-1})
\end{equation}
with the same derivative estimate, up to complex
conjugation.

For all sufficiently large $t$ the real part
is negative. Near each large multiple of $\pi$
in the phase $\psi$ the imaginary part has one
simple zero. Indeed on $|\psi-n\pi|\le\pi/4$
the derivative of $f$ has fixed sign and
magnitude comparable to $t^{-1/2}$, and off
these intervals $|f|\gtrsim t^{-1/2}$. Choose
a compact interval enclosing $m$ such crossings
with nonreal endpoint values. The $C^1$
convergence just proved gives all assertions
on this interval with a positive margin for
the extracted subsequence. If the uniform
assertion of Theorem~\ref{t:central-passages}
failed, take a sequence of steps with $h\to0$
failing it for $c_m\downarrow0$. The same
extraction gives a contradiction. This proves
the theorem.

\subsection{Both signs of the curvature scalar}

\begin{corollary}\label{c:central-both}
The two unbounded limits in \eqref{e:affine-signs}
hold for all the histories of
Theorem~\ref{t:central-passages}, independently
of the favourable end condition.
\end{corollary}

\begin{proof}
In the model $\Re\tr M^2$ is negative at large
$t$ by the estimate before
\eqref{e:passage-oscillation}. For a positive
value use first the geodesic limit of
\eqref{e:profile-metric}. Put $D=t^2/4$,
$p_0=\sigma p'(0)/a$ in that formula, and set
\[
       y=2\tanh^2(\operatorname{arctanh} p_0-t)-1,
\]
using $y=1$ for $p_0=\pm1$. Indeed along
$X=-\sigma T$ the signed ratio $\sigma p'/a$
is the indicated hyperbolic tangent. Thus
$(j^2-k^2)/D=y$, and
\[
            \Re\tr M^2=2D^2(3(2y^2-1)-Dy).
\]
For $p_0\le0$ take $t=5/2$, giving $y>0.94$.
For $p_0\ge\tanh 2$ take $t=1/10$, giving
$y>0.8$. In the remaining cases take
$t=\operatorname{arctanh} p_0$, giving $y=-1$.
Each choice gives strict positivity. By continuity
and compactness of the geodesic directions the
existence of such a point persists for small
$\eta_0$ in \eqref{e:profile-translation}.

On extraction as before both measurements
therefore persist on the observer. In harmonic
$s$ units $\Delta H_s/N_s^2$ is bounded below
at each of them and $H_s\asymp q|\pi_x(0)|\to0$
by \eqref{e:affine-entry} and $q\asymp t_a$.
The ratio of the two lapses is bounded above
and below. This proves the corollary.
\end{proof}

\section{Era endings for both incident directions}
\label{s:central-eras}

The oscillations in \eqref{e:passage-oscillation}
give long strings of passages wholly in the
left half plane. To count eras we also look
near the first oscillation of the limiting
profile and on the smaller scale of
\eqref{e:amplitude-curve}.

\begin{theorem}\label{t:central-eras}
Every observer of Theorem~\ref{t:central-passages}
sees a transverse era ending in each sufficiently
late step, for either incident sign. For some
fixed $\epsilon>0$ one can require
\[
       \SI\ge1+\epsilon,\qquad
                  \Delta|\partial_\lambda\Im\SI|\ge\epsilon
\]
at the ending. Thus all launch populations of
Theorems~\ref{t:central-observers},
\ref{t:launch-directions}, \ref{t:central-curves},
\ref{t:central-volume} and
Corollary~\ref{c:central-volume-open} see
infinitely many era endings interspersed with
arbitrarily long strings of passages free of
era endings.
\end{theorem}

\subsection{The two scales}

Take subsequences as in the proof of
Theorem~\ref{t:central-passages}. Reversing
$X$ reverses $R,r_*,s$
and the incident sign, leaving the index
unchanged up to conjugation. Thus we may
use the edge $X=-T$. In the model one may
reverse both $f$ and $q$ to preserve orientation.
Put $\delta=f(0)$. By \eqref{e:profile-translation}
and the upper half plane coordinates in the
proof of \eqref{e:passage-currents},
\[
     r_*=a(1-i\sinh\delta)e^{i\theta_0},\qquad
          \lim u=i a\sinh\delta\, r_*/2 .
\]
Indeed the two currents for the diagonal
generator at $X=0$ are multiplied by the
same phase at $T=0$ under the target isometry.
Use $f''(0)=-\sinh\delta\cosh\delta/2$. The
coefficient $u$ of \eqref{e:amplitude-axis}
converges to this leading coefficient of
$U_*(T,0)$ by first fixing $T$, then taking
$T\downarrow0$. Hence by \eqref{e:amplitude-alignment}
the parameter of \eqref{e:amplitude-curve} is
\begin{equation}\label{e:era-argument}
                 z=\frac{2 k_*}{r_*+i a\sinh\delta}
\end{equation}
up to conjugation.

The convergence to \eqref{e:amplitude-curve}
is in $C^1$ on compact intervals of $v>0$.
Indeed \eqref{e:amplitude-cone} gives the expansion
of \eqref{e:amplitude-matrix} through
$T\,\dd/\dd T$ along the characteristic.
The passage to the actual observer still costs
exponentially little with this derivative, since
$1/T=O(L)$ here. Also
$\Delta|\partial_\lambda v|\gtrsim1$ by the
same integration in $s$ as for the first scale,
using the bounded currents of \eqref{e:amplitude-cone}
and $v'=f_{-}v$ on the characteristic.

\subsection{The direction of the gradient}

\begin{proof}[Proof of Theorem~\ref{t:central-eras}]
Write $p_0=\Re r_*/|r_*|$. We prove that for
sufficiently small $\eta_0$ at least one of
the two limiting profiles gives the crossing,
for every $p_0\in[-1,1]$.

\smallskip\noindent\emph{Small real component.}
For $|p_0|\le3/5$ use the model on the
first scale. We show the crossing in the
geodesic limit. It then persists for all small
$\eta_0$ by compactness and smooth dependence
on $\delta$ on compact positive time intervals.
By the Weyl matrix of Proposition~\ref{p:central-profile},
with $q_1=(j-i k)^2$, $D=|q_1|=t^2/4$,
\[
     \SI=\frac{27(2-q_1)^2}{4(3-q_1)^3},
      \qquad
       \frac{\Re q_1}{D}
          =2\tanh^2(t-\operatorname{arctanh}p_0)-1 .
\]
For $0<D\le1$ the nonreal values of $q_1$
with this index real satisfy
\[
       \frac{\Re q_1}{D}
              =\frac D4+\frac{D}{2(9+\sqrt{81-8D^2})}.
\]
Indeed on clearing denominators and dividing
by $\Im q_1$ the equation for $x=\Re q_1$ is
$16x^2-(8D^2+18)x+D^4+5D^2=0$.
Only the smaller root lies on the circle, and
it is simple. The value of the index there is
above one. This follows near zero by expansion
and continues since $\SI=1$ has only real
preimages. On $0<t\le2$ the left side starts
negative and ends above $2/5$, whereas the
right side stays below $3/10$. At equality the
derivative of the left side exceeds one and
that of the right side is below $1/3$.
This proves the transverse crossing.

\smallskip\noindent\emph{Positive real component.}
For $p_0\ge3/5$ put $c_1=\Re z/|z|$.
Then $c_1>1/2$ by \eqref{e:era-argument}
for $\eta_0$ small enough. If $c_1<1$, write
$G=1-3z^2v^2/2+z^3 v^3/2$. At
\[
            |z|v=\frac{6c_1}{4c_1^2-1}
\]
the imaginary part of $G$ has a simple zero and
\[
           G+1=
         \frac{2(c_1^2-1)(8c_1^2+1)^2}{(4c_1^2-1)^3}<0.
\]
Thus $G^2$ crosses above one on the second scale.

\smallskip\noindent\emph{Real argument.}
If $c_1=1$, then $\Im r_*=-a\sinh\delta$, so
$r_*=a(1-i\sinh\delta)$. The target isometry
therefore preserves the direction of the currents
at $T=0$, $X=0$. In the isometry formula following
\eqref{e:passage-currents} this requires $c_0=0$.
The formulas there are exact with $\nu=1$,
and $R_X=U_X=0$. We use the first scale near
$t_*=2\sqrt3$. Write $I=\tr M^2$. At $\delta=0$
\[
          I=\frac{t^4}8(3-t^2/4),\qquad
          \det M=\frac{t^6}{64}(2-t^2/4).
\]
The zero of $I$ at $t_*$ moves off the real
axis to first order. In fact if
$J=\partial_\delta f|_{\delta=0}$, substitution
in \eqref{e:amplitude-weyl} gives
\[
     \partial_\delta I(t_*,0)=-54 i\sqrt3\,J'(t_*) .
\]
Here $\partial_\delta U=-i t J'$ and
$\partial_\delta R=-i t J$ at zero. The linear
equation for $J$ gives
\[
       -J'(t_*)=\sqrt3\sum_{j\ge0}
                   \frac{(-3)^j}{j!(j+1)!}>0 ,
\]
since the sum through $j=3$ is positive and
the remaining terms alternate with decreasing
magnitude. Write $\partial_t I(t_*,0)=A\ne0$
and $\partial_\delta I(t_*,0)=iB$ with $B>0$.
At $t=t_*+|\delta|w$ the index multiplied by
$|\delta|^3$ tends on compact intervals in $C^1$
as $\delta\to0$ of either sign to
\[
            \frac{54\det M(t_*,0)^2}
                     {(Aw+i\,\sgn(\delta) B)^3}.
\]
This crosses the positive real axis transversely
at $Aw=-B/\sqrt3$. Since $\delta$ is small and
nonzero by \eqref{e:profile-translation}, the
model index crosses above one.

\smallskip\noindent\emph{Negative real component.}
It remains to treat $p_0\le-3/5$. Suppose the
crossing in the model fails along a sequence
with $\delta\to0$, $\delta\ne0$. If $p_0$ tends
after extraction to a value strictly above $-1$,
use the geodesic limit again, now with the larger
root
\[
          \frac{\Re q_1}{D}
            =\frac{4D^2+9+\sqrt{81-8D^2}}{16D},
                        \qquad 3<D\le31/10 .
\]
This root gives index above one. Indeed as
$D\downarrow3$ we have
$q_1=3+(1\pm i\sqrt3)(D-3)+O((D-3)^2)$, so the
real index tends to positive infinity. As before
it cannot equal one on this nonreal branch.
The right side decreases strictly from one to
below $0.998$. The left side increases strictly
and starts below one, ending above $0.998$ by
$p_0\le-3/5$. This again gives a simple crossing.

Thus $p_0\to-1$. Reverse $X$ once more so that
the real component tends to the positive direction
and we travel on $X=T$. In these axes the phase
$\theta_0$ of the target isometry at the origin
tends to zero. Write
$\rho=(\theta_0^2+\delta^2)^{1/2}$ and extract
$\theta_0/\rho\to b_1$, $\delta/\rho\to b_2$.
On compact positive $t$ intervals we have in $C^1$
\[
 \begin{aligned}
      R&=t+i\rho t(\alpha-b_2 J)+o(\rho),&
         U&=i\rho t b_2 J_1+o(\rho),\\
      T R_X&=-i\rho t^2\alpha+o(\rho),&
         T U_X&=o(\rho),
 \end{aligned}
 \qquad \alpha=b_1 e^{-t},\qquad J_1=-J'.
\]
Indeed in the isometry formula the ratio
$c_0/d_0$ tends to zero and the linear change of
phase is $\theta_0 e^{-aX}$ on bounded sets.
The remaining first order terms come from $f$.
At $t=t_*$ the coefficient of $\rho$ in $I$ is
\[
                54i\big(2\alpha(t_*)+\sqrt3\,b_2 J_1(t_*)\big).
\]
If this is nonzero the scaling at $t_*$ used
above, with $\rho$ in place of $|\delta|$,
gives the crossing. Thus $b_2\ne0$ and
\[
         \alpha(t)/b_2=\beta(t)
                  :=-t_* J_1(t_*)e^{t_*-t}/4 .
\]

Even in this case there is a crossing just
before the zero of $I$ in increasing $t$. To see
it, put $D_0=\det M|_{\rho=0}$ and $I_0=I|_{\rho=0}$.
At first order the imaginary part of the index
on $3<t<t_*$ has, up to a smooth nonvanishing
factor, coefficient
\[
            C(t)=t^3\beta(t)+(12-t^2)tJ(t)
                                  +(5t^2-24)J_1(t).
\]
Indeed if $D_1,I_1$ are the imaginary coefficients
of $\det M,I$ at order $\rho$, the three matrix
entries give
$2D_1 I_0-3 I_1 D_0=b_2 t^{11} C(t)/4096$.
The limiting real index exceeds one throughout
this interval since $9/4<t^2/4<3$.

We have $C(t_*)=0$ and
\[
 \begin{aligned}
 C'(t_*)&=12J(t_*)+(36-2t_*)J_1(t_*)\in(-1/10,0),\\
 C''(t)&=(t^3-3t+24/t)J+(12-48/t^2)J_1
                          +t(t^2-6t+6)\beta .
 \end{aligned}
\]
In fact $-0.375<J(t_*)<-0.374$ and
$0.152<J_1(t_*)<0.153$ by stopping the alternating
series through orders six and seven in
$t_*^2/4$ for $J,J_1/t_*$. On the interval
$[t_*-1/20,t_*]$ we have $J<-0.32$, $J_1<0.22$
by $J^2+J_1^2\le1$ and $J_1'=J-J_1/t$.
Thus $C''<-6$ there, using $|\beta|<0.15$.
It follows that $C(t_*-1/20)<0$ while $C$
is positive just to the left of $t_*$. Strict
concavity gives a simple zero in the interior.
The first order expansion holds in $C^1$ on
a compact interval about this zero and gives
the required transverse crossing, a contradiction.

This completes the proof for all limiting
directions. In each case the crossing persists
with a positive margin on the extracted sequence.
The contradiction argument at the end of the
proof of Theorem~\ref{t:central-passages} gives
fixed margins. The last assertion follows by
taking the long strings of that theorem between
the endings of earlier and later steps.
\end{proof}
\section{The largest tide in units of the remaining time}
\label{s:central-force}

The power two in Theorem~\ref{t:affine-tides}
leaves open the size of the peaks. A large shear
on a ray has two effects. It contributes to the
curvature and shortens the remaining affine time.
We show that the second effect prevails throughout
the approach to the spatial profile.

\begin{theorem}\label{t:central-force}
Under the hypotheses of Theorem~\ref{t:central-amplitude}
there are constants $0<c<C$ such that on every
sufficiently late step
\begin{equation}\label{e:force-peak}
          c\le \max_{\rm step}\Delta^2\mathcal T\le C .
\end{equation}
For any fixed positive threshold, the points
where $\Delta^2\mathcal T$ exceeds it lie, from
some step onwards, in a compact interval of
$0<T<\infty$ in \eqref{e:profile-scale}. Use
the fitted incident characteristic at the same
harmonic time to measure $T$.
\end{theorem}

We shall also give the limiting peak in terms of
the translated wave map of
Theorem~\ref{t:central-translation}. The main
estimate is a lower bound for the current on
the ray. We obtain it from the outward derivative
of a subharmonic function at the moving end of
the spectral cut.

\subsection{Affine length on the characteristic}

Use the fit of Section~\ref{s:central-profile},
setting $\xi_c=0$ by translation. Write $t=e^{-\tau}$
for the area and use $s$ for harmonic time as in
Section~\ref{s:long-cone}. On $\xi=-\sigma t$ put
\[
   L=\partial_\tau+\sigma t\partial_\xi,\qquad
   A=L\Phi,\qquad
   k_0=\tfrac12(1+|A|^2),\qquad
   \zeta=N_{\rm area}^2/t ,
\]
where $\Phi$ is the physical Gowdy map. Thus $L$
is differentiation in $\tau$ on the characteristic.
The area lapse is $t e^\ell$ in
\eqref{e:angular-metric}. The equations for $\ell$
give
\begin{equation}\label{e:force-length}
       L\log\zeta=-k_0 .
\end{equation}
In fact $4L\ell=1-|A|^2$. The longitudinal tidal
measurement in area lapse units is
\begin{equation}\label{e:force-screen}
        F_{\rm a}=\tfrac12|\nabla_L A+(k_0-1)A| .
\end{equation}
Here the derivative is covariant in the hyperbolic
plane and we use the operator norm. Indeed the
screen derivative of $L$ is $(-I+S(A))/2$ in
the triangular axes, by the coframe formula after
\eqref{e:widom-G}. Its trace is $-1$ and the
acceleration of $L$ is $-k_0 L$. Taking the trace
free part as in \eqref{e:affine-sachs} gives
\eqref{e:force-screen}. In these axes the screen
connection acts on $S(A)$ by commutation with
$(\Im A)J/2$, giving the connection term
$i(\Im A)A$ on the current.

On $\theta\le s\le s_*$ write $f=f_{-\sigma}$
in the fit, so $\dd\tau/\dd s=f$. Write $\tau_b$
for the value of $\tau$ on this characteristic
at $s_*$. With $F_s$ on the actual geodesic as
in Section~\ref{s:affine-tides}, we have
\begin{equation}\label{e:force-transfer}
\begin{aligned}
     F_s&=f^2 F_{\rm a}+O(e^{-a/h^2}),\\
     \mathcal R_h(\tau):=\frac{f\Delta}{\dd\lambda/\dd s}
       &=(1+o(1))\int_\tau^{\tau_b}
                 e^{-\int_\tau^v k_0\,\dd u}\,\dd v
                   +O\big(e^{-\int_\tau^{\tau_b} k_0\,\dd u}\big)
\end{aligned}
\end{equation}
for some $a>0$. In particular $\mathcal R_h\le C$
and $\Delta^2\mathcal T=(\mathcal R_h/f)^2F_s$.

Here are the comparison details. From $s_0$
onwards use the displacement and direction
estimates in the proof of \eqref{e:affine-tail}.
They hold back to $\theta$ as well. Indeed
at $s_0$ the last fit extends back with
exponentially small change from the first fit
by the proof of \eqref{e:long-backward}.
In the labels of the first fit on $[\theta,s_0]$
the transverse speeds and the errors in the
longitudinal speed are exponentially small by
\eqref{e:fixed-area-bound} and the mass bound,
using also the lapse estimate in the proof of
\eqref{e:affine-intermediate}. The fitted speed
has bounded first derivatives, so the displacement
estimate persists by backwards integration.
The cost $e^{C/h}$ in comparing curvature is
absorbed. Thus the direction in the moving frame
is $\sigma e_3$ up to exponentially small errors
and the fitted longitudinal vector is $f L$.
This gives the first line of \eqref{e:force-transfer}.

For the second, along the actual ray
$\dd\log H_s/\dd s=-\kappa-k(u,u)$ by
\eqref{e:transport}, since the total derivative of
the Hamiltonian is its explicit time derivative.
Hence the logarithmic derivative of $N_s^2/H_s$
is $-2\kappa+2\sigma\alpha_3+c$ in the fit up to
an exponentially small error. This is exactly
the logarithmic derivative of $f\zeta$ there,
since
\[
       f\zeta=\frac{N_s^2}{t f_\sigma},\qquad
       \frac{\dd}{\dd s}\log f_\sigma=-\sigma d .
\]
The interval has at most polynomial length.
Thus $(\dd\lambda/\dd s)/(f\zeta)$ is constant
up to a factor $1+o(1)$ on the whole interval.
Integrate using \eqref{e:force-length} and
$\mathcal R_h(\tau_b)\le C$ by
\eqref{e:affine-switch}. This proves the comparison.

\subsection{The part reached directly from the entering graph}

Put $\omega=2t$. For a sufficiently small fixed
$\delta>0$, on the part with $\omega\ge1-\delta$
we have
\begin{equation}\label{e:force-first}
                    \Delta^2\mathcal T\le C h .
\end{equation}
We first consider $s\ge\theta$. Take
$A_{\rm E}=L\widehat\Phi$ for the Ernst solution,
so in triangular axes
\[
        A=(1-\Re A_{\rm E},-\sigma\Im A_{\rm E})
\]
by the formulas following \eqref{e:return-weak-current}.
We prove $f k_0\gtrsim h^{-2}$ even for
$\omega\ge1-2\delta$.

Take $\sigma=1$, reflecting the graph for the other
sign. The opposite characteristic meets the
entering graph at a point $x_0$ with
$\xi(x_0)=1-\omega+O(h^{2-\rho_*})$. Along it
the current $A_{\rm E}$ is transported towards
the other null current at rate $1/2$ in $\tau$,
as in Section~\ref{s:jacobi-cone}. At its foot
the initial norm $a_0$ satisfies
\[
   a_0\asymp \frac{1}{h(|x_0|+\sqrt h)},\qquad
                  f\asymp (|x_0|+\sqrt h)^2
\]
by \eqref{e:central-current}, \eqref{e:central-graph}
and the area transport equation for $f$ along
this opposite characteristic.
Here the second comparison holds all the way
to the ray, since this part has bounded length
in $s$ by Theorem~\ref{t:fixed-area}.

For $\omega\ge 1+2\delta$ the maximum of the
two initial norms on the past interval of this
point of the ray is $(1+o(1))a_0$. Indeed
throughout that interval $x\le x_0$ is bounded
away from zero and both norms multiplied by $h$
are $2/|x|+o(1)$ by \eqref{e:central-lax} and
\eqref{e:central-generator}. This maximum cannot
increase. Integrating the transport equation
therefore gives
\[
                 |A_{\rm E}|\ge (2\sqrt t-1-o(1))a_0 .
\]
For $|\omega-1|\le 2\delta$ the integral of the
opposite current in the same equation costs at
most $C/h$, with $C$ independent of $\delta$.
Indeed for the Ernst currents $U,R$,
\[
  \partial_\tau(|U|^2+|R|^2)-t\partial_\xi(2U\cdot R)
                                                   =-2|R|^2 .
\]
The initial energy is $O(h^{-2})$ by
\eqref{e:central-current} and $\xi_x\asymp x^2+h$,
with a uniformly spacelike graph. The flux on
the opposite side is the integral of
$t|U-R|^2$ in $\tau$. Use Cauchy--Schwarz
and $t$ bounded below. Since
$|x_0|\le C(\delta+h)^{1/3}$ here, taking
$\delta$ small gives $|A_{\rm E}|\gtrsim a_0$
in this case too. This proves the lower bound
for $f k_0$.

In \eqref{e:force-transfer} integrate first up to
$\omega=1-2\delta$ in $s$ units. We have $f\gtrsim h$
and $|\dd f/\dd s|\le C$ there by the area bounds.
Thus for $\omega\ge1-\delta$,
\[
  \frac{\mathcal R_h}{f}\le C\int_0^\infty
          (1+v/h)e^{-c v/h^2}\,\dd v+O(h^{-1}e^{-c_\delta/h^2})
                  \le C h^2 .
\]
For the tail use the fixed separation in $s$
and $\mathcal R_h\le C$. Now $F_s\le C h^{-3}$
by \eqref{e:affine-incident}. This proves
\eqref{e:force-first} back to $\theta$, which we
take small enough to be in this range. It extends
to entry by the exponential lapse decay and the
Hamiltonian comparison on $[0,\theta]$ used for
\eqref{e:affine-early}.

\subsection{A scalar integral at the moving end}

For $0<\omega\le 1-\delta$ put
\[
                  M=\frac{\omega}{h}(1+\log(1/\omega)).
\]
We claim that for $M$ sufficiently large
\begin{equation}\label{e:force-current}
           |A_{\rm E}|\asymp M,\qquad
                         |L A_{\rm E}|\le C M^3
\end{equation}
in triangular components. We continue with
$\sigma=1$. Reflection changes $\xi,w$ to
$-\xi,-w$ and exchanges the two halves of the
spectral line. Keep the Ernst map under this
reflection, so that its spatial current changes
sign. The physical twist coordinate changes sign
up to a constant, a reflection of one fibre axis.
We use $w$ in the units of
\eqref{e:central-graph}, so the spectral cut at
the point of the ray is $[0,\omega]$.

Let $P(x)=\Re H(x+i0)$ for the scalar function
of \eqref{e:central-scalar}. For the reflected
calculation use $-P(-x)$, corresponding to
reflection of $\phi$. We need the lower bound
\begin{equation}\label{e:force-phase}
 \begin{aligned}
  I(\omega)&=\frac1\pi\int_0^\pi
        \frac{P(\omega)-P(\omega\cos^2(\theta/2))}{1-\cos\theta}
                                    \,\dd\theta\\
           &=\frac1\pi\int_0^\omega P'(x)
                           \sqrt{\frac{x}{\omega-x}}\,\dd x
              \ \ge c_\delta M .
 \end{aligned}
\end{equation}
The equality is integration by parts. On
$0<x\le1-\delta/2$ we have
\begin{equation}\label{e:force-corner}
     h P'(x)=\left(\frac{2\gamma}{\pi}+o(1)\right)\log(1/x)
                         +O_\delta(1),\qquad
     h |H''(x+i0)|\le C_\delta/x ,
\end{equation}
where $\gamma=-F_+'(0)>0$ in \eqref{e:shear-actions}.
Indeed $h\phi$ tends
to $-F_+(|x|)$, extended by zero outside $[-1,1]$,
in $L^1$ and through three derivatives on the
separate half intervals up to $1-\delta/3$.
Use \eqref{e:central-comparison} and fix the
simple moving root as for \eqref{e:profile-corner}.
Away from the root the derivatives act on smooth
spectral weights. In the Cauchy integral subtract
the two one-sided linear terms near zero. Their
slope difference gives the logarithm and the
remaining density has Lipschitz first derivative.
For the second bound the linear terms give a
simple pole and the piecewise smooth second
derivative contributes at most a logarithm.
The imaginary part has derivative $\phi'$ on
the upper bank. This proves \eqref{e:force-corner},
and hence \eqref{e:force-phase} for small $\omega$.

On compact subintervals of $(0,1)$ put
$\psi=-F_+'$. In the limit the last integral
in \eqref{e:force-phase} gives
\begin{equation}\label{e:force-positive}
   \lim_{h\to0}\pi h I(\omega)
     =\int_\omega^1\psi(u)\sqrt{\frac u{u-\omega}}\,\dd u
        -\int_0^1\psi(u)\sqrt{\frac u{u+\omega}}\,\dd u .
\end{equation}
In fact insert the Cauchy integral of the derivative
of the limiting density, using
\[
      \frac1\pi\int_0^\omega
        \sqrt{\frac{x}{\omega-x}}\frac{\dd x}{z-x}
                          =\sqrt{\frac z{z-\omega}}-1
\]
with the square root tending to one at infinity.
Take real parts from off the line. The constant
cancels, and the inverse square root at $\omega$
is integrable. Convergence is locally uniform by
the preceding derivative bounds.

The difference in \eqref{e:force-positive} is
strictly positive. Indeed in the integral for
$F_+(u)$ substitute $x^3/3=(1-u)v$ and
differentiate. With $a=1-v$ this expresses $\psi$
as a positive mixture of
\[
         (1-u)^{-5/6}
               \frac{1+a(1-u)}{(2-a(1-u))^{3/2}},
                            \qquad 0\le a\le1 .
\]
In the first integral put $u=\omega+(1-\omega)y$
and in the second $u=y$. For each such density
the ratio of integrands is smallest at $a=1$,
since $u>y$ in the first. Using $y+\omega\ge u$
it is bounded below by $b(u)/b(y)$ where
\[
         b(y)=\frac{y(2-y)}{(1+y)^{3/2}(1-y)^{1/3}} .
\]
Its logarithmic derivative is at least
$2(1-y)+1/(3(1-y))-3/2>0$. This proves
\eqref{e:force-phase} on the remaining intervals.

\subsection{The derivative at the end of the cut}

Use the Ernst transport $G$ of \eqref{e:widom-G}
from the initial point $x_c$ to the point of the
ray, and the central factor $\Gamma$ of
\eqref{e:small-angle-factor}. Keep the constant
rotation of \eqref{e:central-lax}. The point of
the ray lies strictly in the future cone of the
initial point, since $\omega\le1-\delta$. Along
a timelike path between them the spectral intervals
are nested. Thus $G$ is unitary on either bank of
$[0,\omega]$ and has the same jump $K$ as $\Gamma$
on the rest of the line, by \eqref{e:widom-exterior}.
Consequently
\[
                    \cD=G\Gamma^{-1} C_0
\]
is analytic off $[0,\omega]$, including at infinity,
for any constant invertible matrix $C_0$. The
matching traces give continuation across the line
as for \eqref{e:small-angle-factor}. The two
boundary values are continuous separately up to
the ends and agree at each end. For $G$ use the
integrable inverse square root along the path.
For $\Gamma$ use the zero power at the pole and
the smooth jump near $\omega$.

We give the bounds needed to choose $C_0$.
Write $d=\omega/M$, take $w_0=\omega+i d$
and put $C_0=Y(w_0)$ for $Y$ of \eqref{e:central-small}.
Use operator norms and put
\[
              p(x)=\log\|\Gamma_+(x)^{-1} C_0\| .
\]
The lower bank gives the same function by unitarity.
For large $M$ we have
\begin{equation}\label{e:force-factor}
 \begin{aligned}
      |p(x)-P(x)|&\le C(1+\log M) &&(0\le x\le\omega),\\
      |p(x)-p(\omega)|&\le C|x-\omega|/d
                                      &&(|x-\omega|\le c d),\\
      \log\|C_0^{-1}\Gamma(w)\|&\le C M
                                      &&(|w-\omega|\le c_\delta\omega).
 \end{aligned}
\end{equation}
For reflection take the factors at $-w$,
interchanging the two banks and replacing the
jump by $K(-x)^{-1}$. In this case use the lower
triangular factor on the left and $-P(-x)$ in
the comparisons.

Apply the Cauchy estimate used for
\eqref{e:profile-growth} to the original
$Y$ on the contour of \eqref{e:central-small},
with only the outer circle. Thus
\[
    Z(w)=\frac{C_0^{-1}Y(w)-I}{w-w_0}
\]
has boundary norms bounded by $C d^{-1/2}$,
since $\|(w-w_0)^{-1}\|_2\le C d^{-1/2}$ on
the contour. For $d\le r\le 3\omega$ this gives
\[
        \|C_0^{-1}Y\|_{L^2(|w-\omega|<r,\dd^2w)}
                                      \le C r (r/d)^{1/2}.
\]
Indeed use the parallel line estimates on both
diameters as for \eqref{e:profile-growth} and
$|w-w_0|\le2r$.

On the real line near $\omega$ the jump of $Y$
and its inverse have bounded $C^2$ norms in units
of $d$. On $l_h/2\le x\le 1-\delta/2$ they have
these bounds in units of $l_h$. In fact in
\eqref{e:central-small} use \eqref{e:force-corner}
and $\Re H\ge-C$ on the right. The first two
derivatives of $b_R$ and the ratios $a_+/a_-$
cost at most $C_j h^{-j}$. Use the change
fixing the root in \eqref{e:central-root-weight},
now away from the outer ends. The integral norms
of each differentiated generator cost $C_j/h$.
In variation of constants the scalar growth factors
multiply to the total one and cancel on division.
The stopped unitary transfer gives the same
bounds on $K$ through order four as in the proof
of \eqref{e:height-entire}.

On a disk of a small fixed fraction of the given
scale one can therefore remove the jump by bounded
local factors, with bounded inverses and one
derivative in those units. Indeed divide out
the constant jump at the centre, cut off and
use the small jump construction of
\eqref{e:small-angle-holder} in $C^{1,1/2}$.
The Cauchy projections commute with ordinary
derivatives on the compactly supported densities.
The remaining analytic matrix is bounded on a
smaller disk by the area norm divided by the radius.
Near $\omega$ this gives a constant bound on
$C_0^{-1}Y$ and its inverse, with one derivative
in units of $d$, using determinant one. On the
rest of $[l_h,\omega]$ the bound is polynomial
in $M$, since
\[
        \omega/l_h\le M(1+\log M).
\]
The same value bounds hold off the line on
$|w-\omega|\le c_\delta\omega$ by the disk estimates,
using just the area bound away from the line.

On $|w|\le 2l_h$ all right multipliers taking
$Y$ to $\Gamma$ are bounded as in the proof of
\eqref{e:profile-growth}. Here apply the area
estimate directly to $C_0^{-1}\Gamma$ after
removing its continuous jump near zero in $C^{1/2}$.
This again costs only a polynomial in $M$.
On $[l_h,\omega]$ use
\[
               \Gamma=Y D(e^H)U(b_R) C_R
\]
in the notation of \eqref{e:central-gauss}.
The last two factors and their inverses are
bounded on this real interval since $C_R$ is
unitary. The diagonal norm is $e^{P+O(1)}$.
Near $\omega$ we obtain
\[
      \|\Gamma^{-1}C_0\|\asymp e^P,\qquad
      \|\partial_x(\Gamma^{-1}C_0)\|\le C e^P/d ,
\]
using also $|\partial_x C_R|\le C/h$ on the
bank. This gives the Lipschitz estimate.
For complex $w$ in the last disk of
\eqref{e:force-factor} we have $|\Re H(w)|\le C M$
by the same subtraction as in \eqref{e:force-corner}
and $|\Re H(0+i0)|\le C$. The norm of $C_R$ costs
at most $e^{C\omega/h}$ by \eqref{e:central-lax},
varying from the real bank inside the original
cut. This proves \eqref{e:force-factor}.

\smallskip\noindent\emph{The first three coefficients.}
Use the local variable $z=\sqrt{w/\omega-1}$,
positive for $w>\omega$. On a fixed small
right half disk in $z$ we have
\begin{equation}\label{e:force-analytic}
                     \log\|G\|\le C M .
\end{equation}
Indeed $|P|\le C M$ throughout the slit by
\eqref{e:force-corner}. Thus $\log\|\cD\|\le C M$
on its two banks by \eqref{e:force-factor} and
unitarity of $G$, hence throughout the exterior
by the maximum principle. Now use the last
bound in \eqref{e:force-factor}.

We need a constant bound on the smaller scale
$1/M$. Consider the nonnegative function
\[
                      V=\tfrac12\log(\tr(G^*G)/2).
\]
It vanishes on the imaginary diameter and is
continuous across the positive real radius since
the jump is unitary. It is subharmonic separately
above and below that radius. At $z=x>0$ the jump
of its normal derivative costs at most
$C\|\partial_x [K(\omega(1+x^2))]\|\le C M x$.
Indeed differentiate the jump tangentially,
use holomorphy on each bank and cancel the terms
with the undifferentiated unitary matrix.

Let $B$ be harmonic on the half disk with boundary
values one on the semicircle and zero on the
diameter. Then, for $z=x+i y$,
\[
                   V\le C M\big(B+x(1-|y|)\big).
\]
In fact the Laplacian of $-x|y|$ is $-2x$ times
line measure on the real radius. Thus the
difference is subharmonic for $C$ large enough
and the boundary comparison follows from
\eqref{e:force-analytic}. Since $B=O(x)$ near
zero, $G$ is bounded for $|z|\le c/M$.

Reflect by $G(z)=G(-\bar z)^{-*}$ into the left
half disk, using unitarity on the diameter.
The extension has the same real jump
$K(\omega(1+z^2))$ on both sides of zero since
$K^{-*}=K$. In units of $1/M$ this jump differs
from its value at zero by $O(1/M)$ through four
derivatives, by the bounds on $K$ above.
Remove it locally as before, now in $C^{3,1/2}$.
The Taylor coefficients $G_j$ at zero on the
upper bank therefore satisfy
\[
                 \|G_j\|\le C M^j,\qquad 0\le j\le3 .
\]
At fixed $w$ we have $\partial_\tau z=(1+z^2)/(2z)$.
Thus \eqref{e:widom-G} and the spatial equation
give on the ray
\begin{equation}\label{e:force-lax}
  \partial_\tau G+\frac{1+z^2}{2z}\partial_z G
     =\left(-\tfrac12(\Im A_{\rm E})J+
               \frac{\sqrt{1+z^2}}{2z}S(A_{\rm E})\right)G .
\end{equation}
The current matrix here includes the fixed
conjugation in \eqref{e:central-lax}. Comparing
the pole and the next two coefficients gives
\[
      G_1=S(A_{\rm E})G_0,\qquad
           |G_0'|\le C M^2,\qquad |G_1'|\le C M^3 .
\]
One can first integrate \eqref{e:force-lax} in
$\tau$ at fixed nonreal $z$ and use the uniform
Taylor bounds on compact time intervals. Since
$G_0$ is unitary this proves the upper bounds
in \eqref{e:force-current}.

\smallskip\noindent\emph{The lower bound.}
Map the unit disk to the slit exterior by
\[
                 w=\frac{\omega(1+\chi)^2}{4\chi},
                 \qquad z=\frac{1-\chi}{2\sqrt\chi}
                            \quad\text{near }\chi=1 .
\]
The outward radial derivative of $\cD$ at $1$ is
$-S(A_{\rm E})\cD(1)/2$ since $\Gamma$ has a bounded
derivative on each bank near $\omega$ and $w'(1)=0$.
The boundary values of $\log\|\cD\|$ are
$p(\omega\cos^2(\theta/2))$. By subharmonicity,
\begin{equation}\label{e:force-hopf}
      \frac{|A_{\rm E}|}{2}\ge
      \frac1\pi\int_0^\pi
       \frac{p(\omega)-p(\omega\cos^2(\theta/2))}
            {1-\cos\theta}\,\dd\theta .
\end{equation}
Indeed subtract the Poisson majorant at radius
$r$ from the value at $1$, divide by $1-r$ and
let $r$ increase to one. The numerator in the
integral is $O(M\theta^2)$ near zero by
\eqref{e:force-factor}, and the radial difference
quotient has upper limit at most $|A_{\rm E}|/2$
by the matrix derivative.

Replacing $p$ by $P$ in \eqref{e:force-hopf}
costs at most $C\sqrt M(1+\log M)$. Use the
Lipschitz bounds in \eqref{e:force-factor} and
\eqref{e:force-corner} for $\theta\le c/\sqrt M$
and the first line of \eqref{e:force-factor}
on the rest. The lower bound of
\eqref{e:force-phase} now proves
\eqref{e:force-current}.

\subsection{The limiting peak}

For $\omega\le1-\delta$ the rate $f$ is bounded
above and below. Indeed up to $s_0$ the foot
$x_0$ is separated from zero, and afterwards use
the bounds of Section~\ref{s:long-cone}. When
$M$ is large we have $F_{\rm a}\le C M^3$ by
\eqref{e:force-screen} and \eqref{e:force-current}.
Also $k_0\gtrsim M^2$, and this persists with a
fixed smaller constant for one further unit of
$\tau$ since $M$ decreases at most exponentially.
This unit is available since $t$ at $\tau_b$
is exponentially small. Thus
$\mathcal R_h\le C M^{-2}$ by
\eqref{e:force-transfer}. We obtain
\[
                 \Delta^2\mathcal T\le C/M .
\]
In particular the measurement tends to zero if
$T=t/l_h\to\infty$, using also \eqref{e:force-first}.
For $T\to0$ use \eqref{e:amplitude-matrix}
in the fit and \eqref{e:force-transfer}. Beyond
$s_*$ it tends uniformly to zero by
\eqref{e:affine-tail} and \eqref{e:affine-switch}.

Finally take any subsequence with fixed incident
sign and limiting model as in
Section~\ref{s:central-passages}. On compact
positive $T$ intervals $\Delta^2\mathcal T$
converges uniformly to
\begin{equation}\label{e:force-model}
       F_{\rm a}(T)\left(
           \int_0^\infty
                 \exp\left(-\int_0^v k_0(T e^{-u})\,\dd u\right)
                                                       \dd v
                        \right)^2 ,
\end{equation}
where $F_{\rm a},k_0$ are now taken on $X=-\sigma T$
in the physical solution obtained by the Ernst
transformation of \eqref{e:profile-translation}.
Indeed the currents and their first derivatives
converge there as proved in that section. For
the integral in \eqref{e:force-transfer} use
$k_0\ge1/2$ and $\tau_b-\tau\to\infty$.
The positive lower bound on a fixed small $T$
interval follows as in \eqref{e:amplitude-tide}.
Thus the step maxima converge on this subsequence
to the maximum of \eqref{e:force-model}. The
estimates at the two ends and subsequence
compactness give Theorem~\ref{t:central-force}.
\contentspart{What one observer can measure}
\section{Prescribing a sequence of curvature amplitudes}
\label{s:central-record}

An observer can distinguish different sequences
of reversals using only the Weyl tensor and a clock.
The peaks of the tidal force separate the
observations. Before each peak the speciality
index oscillates near the negative real axis.
We use the relative sizes of its real and imaginary
parts there to measure an amplitude. In one
development, at one position and speed, we can
prescribe the successive amplitudes independently.

Put $u=-\log\Delta$, up to an additive constant,
and define a bounded scalar along the observer by
\begin{equation}\label{e:record-scalar}
       P(u)=\min\left\{1,\frac{3\sqrt3}{4}
                   \frac{(\Im\SI)^2}{|\SI|^{5/2}}\right\},
\end{equation}
taking zero when $\II=0$ or $\SI=0$.
Mark the times when $\Delta^2\mathcal T\ge c_0$
for a fixed small $c_0>0$. Group the marks by
joining any two within a fixed distance $D_0$
in $u$, and taking the resulting equivalence
classes. We show below that the late groups
have bounded diameter and their gaps tend to
infinity. Choose any one time $u_j$ in each
successive group. For $R>0$ write
\begin{equation}\label{e:record-read}
              P_j(R)=\frac1R\int_R^{2R}P(u_j-v)\,\dd v .
\end{equation}

\begin{theorem}\label{t:central-record}
In Corollary~\ref{t:central-speed-band} there are
constants $c_0,D_0>0$, a nondegenerate closed
interval $J\subset(0,1)$ and numbers $R_j\to\infty$,
$R_{j+1}/R_j\to1$, with the following property.
For every datum and every sequence $a_j\in J$ one
can require in addition that the late groups can
be numbered so that
\begin{equation}\label{e:record-claim}
                       P_j(R_j)-a_j\longrightarrow0 .
\end{equation}
This holds for a Cantor set of directions at
each prescribed position and speed in $\mathcal O$
of Theorem~\ref{t:central-volume}. With the initial
velocity prescribed instead, including zero,
it holds on a set of launch points as in
Theorem~\ref{t:central-curves}.
\end{theorem}

For a finite alphabet in $J$ a single sufficiently
large $R$ in \eqref{e:record-read} suffices to
identify every sufficiently late letter by rounding.
Both observations are invariant under affine
reparametrization. Changing the first group used
to start the count amounts to an integer shift.

\subsection{A connection formula}

Write $\delta=f(0)$ for the initial displacement
in \eqref{e:profile-translation}. We need
\begin{equation}\label{e:record-connection}
        \lim_{t\to\infty} t(f'^2+\sinh^2 f)
            =\frac4\pi\log\cosh\delta=2\eta_*^2 .
\end{equation}
This is a case of the connection formula of
Novokshenov for the third Painlev\'e equation,
applied to the radial sine-Gordon solution $2i f$
with regular origin, see \cite{ItsProkhorov}.
Here we give a direct derivation. The same
two mode equation occurs twice, first near the
zero of the entering shear and then in the wave
travelling towards the observer.

Use $t=aT$, $x=aX$ and let $X=x+i\epsilon$,
$d=\sqrt{X^2-t^2}\sim X$ at infinity, $\epsilon>0$.
Write $J_{\rm r}$ for rotation by $\pi/2$.
The following linear system is the Lax pair
in a frame parallel in time,
\begin{equation}\label{e:record-transfer}
 \begin{aligned}
    2\Psi_t&=\frac{Xf'\sigma_1-t\cosh f\,\sigma_3}{d}\Psi,\\
    2\Psi_x&=\left(
          \sinh f\,J_{\rm r}
            +\frac{X\cosh f\,\sigma_3-tf'\sigma_1}{d}\right)\Psi .
 \end{aligned}
\end{equation}
Indeed the compatibility condition reduces to
$tf''+f'+t\sinh f\cosh f=0$. Take
$\Psi(0,x)=\exp(\delta\sigma_1/2)\exp(x\sigma_3/2)$,
which solves the spatial equation at zero.

Take $\epsilon\downarrow0$, first in the time
equation at $x=0$, whose coefficients are bounded
there on compact intervals, then in the spatial
equation at fixed $t>0$. Since
$|d|\ge\sqrt{|x^2-t^2|}$ the solution continues
across both ends. Both equations preserve the
Gram matrix on these paths up to the ends of
the cut. Thus on $|z|=|x/t|\le1$,
\[
      \Psi^*\Psi=e^{\delta\sigma_1}.
\]
For $|x|>t$ we can also integrate first in time.
As $|x|\to\infty$ with $t$ fixed this gives
$\Psi e^{-x\sigma_3/2}\to e^{f(t)\sigma_1/2}$.
Consequently the second column decays at positive
infinity, and the first at negative infinity.

Let $V_t$ be the unitary transfer from $z=-1$ to $z=1$.
By the energy estimate preceding
\eqref{e:passage-currents}, $|f|+|f'|=O(t^{-1/2})$.
Outside the interval the generator is a positive
scalar times $\sigma_3+O(t^{-1/2})$ uniformly.
Thus the second column at $z=1$ is within
$O(t^{-1/2})$ in direction of the second axis.
Indeed for a vector $(v_1,v_2)$ the cone
$|v_1|\ge C t^{-1/2}|v_2|$ is forward invariant
for $C$ large and $|v_1|$ grows there. Apply
this first for $z>1$ and then take the limit.
At $z=-1$ the first column is close to the
first axis by the same argument backwards.
Transporting these two columns to $z=1$ gives
determinant one, and both have squared norm
$\cosh\delta$. Hence
\[
             |(V_t)_{11}|=(\cosh\delta)^{-1}
                                    +O(t^{-1/2}).
\]

Inside the interval put $y=\sqrt{t/2}\,z$ and
$N=t^{1/6}$. On $|y|\le N$ the generator in $y$ is
\[
        -iy\sigma_3+
            \sqrt{t/2}\left(\sinh f\,J_{\rm r}+i f'\sigma_1\right)
\]
up to an error of integral norm $O(N^4/t)$,
by expanding the square root. A constant diagonal
unitary conjugation and complex conjugation give
the equation of Proposition~\ref{p:central-angle}
with parameter $\sqrt{t(f'^2+\sinh^2 f)/2}$.
On either remaining interval the diagonalizing
rotation and its total variation are $O(1/N)$.
Indeed the off-diagonal to diagonal ratios are
linear combinations of $1/z$ and
$\sqrt{1-z^2}/z$ with coefficients $O(t^{-1/2})$.
Unitarity and the calculation of $(U_N)_{11}$
in that proposition therefore give
\[
         |(V_t)_{11}|=\exp\big(-\pi t(f'^2+\sinh^2 f)/4\big)
                                              +O(t^{-1/6}).
\]
This proves \eqref{e:record-connection}. In fact
the error in that limit is $O(1/t)$ uniformly
for the compact interval of $|\delta|$ in use.
Indeed with $E=f'^2+\sinh^2 f$ we have
\[
     (tE+ff')'=\sinh^2 f-f\sinh f\cosh f-ff'/t
                    =O(t^{-2}) .
\]

\subsection{Reading the amplitude in affine time}

Take $c_0$ below the lower bound in
\eqref{e:force-peak}. All marks of a sufficiently
late step lie in a fixed compact interval of
$t=aT>0$ by Theorem~\ref{t:central-force}.
Recall the time ratio $\mathcal R_h$ of
\eqref{e:force-transfer}. We have
\[
                -\frac{\dd u}{\dd t}=\frac1{t\mathcal R_h} .
\]
On compact positive intervals the right side
converges after extraction to $1/(t\mathcal R(t))$
where $\mathcal R$ is the integral in
\eqref{e:force-model} in the variable $t$.
It is bounded above and below there by positive
constants uniformly over the limiting family.
Thus all the marks within a step are in a
bounded interval of $u$. Successive such intervals
are separated by gaps tending to infinity. Indeed
the next observation already costs a time
$\gtrsim\bar h^{-2}$ in $u$ before $s=\theta/2$,
by \eqref{e:affine-early} and the lapse rate.
Taking $D_0$ larger than the diameter bound gives
exactly one late group per step.

We claim that uniformly as the step scale tends
to zero,
\begin{equation}\label{e:record-average}
       \limsup_{h\downarrow0}\big|P_j(R)-\eta^2\big|
                  \le C R^{-1/4}\qquad(R\ \text{large}).
\end{equation}
Here $\eta$ is the coordinate of the selected
minimum in this step and $j$ denotes its group.
Fix $R$ and extract as in
Section~\ref{s:central-passages}, also taking a
limit of the marked point in $t$. The limiting
distance $v=u_j-u$ from the mark satisfies
\begin{equation}\label{e:record-clock}
       v'(t)=t/2+O(1),\qquad v(t)=t^2/4+O(t)
                                      \quad(t\to\infty)
\end{equation}
uniformly in the model. Indeed the Ernst
characteristic current has squared norm
$t^2(1+f'^2+\sinh^2 f)$ by orthogonality of the
two target coordinates. Thus $k_0=t^2/2+O(t)$
after the Ernst transformation, by the formula
for $A$ after \eqref{e:force-first} with the
two Ernst components. In the integral for
$\mathcal R(t)$ the first unit of integration
gives $2/t^2+O(t^{-3})$. At integration variable
$w\le1$ replacing the integrand by $e^{-t^2 w/2}$
costs at most $C(t^2 w^2+tw)e^{-c t^2 w}$,
and the rest is exponentially small since
$k_0\ge1/2$. This proves \eqref{e:record-clock}.
In particular $R\le v\le2R$ corresponds to an
interval with $t\asymp\sqrt R$, and for fixed
$R$ its two endpoints are limits of the endpoints
in the actual observations.

On this interval the expansion
\eqref{e:passage-oscillation} holds uniformly
in the model outside one interval of length
$O(\log R)$ in $t$. Indeed in the isometry
formula following \eqref{e:passage-currents} omit
the values for which the ratio $|c_0 z/d_0|$
is between $R^{-6}$ and $R^6$, with no omission
if either coefficient is zero. Here $c_0,d_0$
refer only to that formula and $|z|=e^{\sigma t}$.
The errors in replacing the rotation factor by
$1$ or $\bar z/z$, including its first derivatives,
are then $O(R^{-6})$. Thus the calculation of
the index gives, with the phase $\psi$ used
before \eqref{e:passage-currents},
\[
   P=t f(t)^2+O(t^{-1/2})
          =2\eta_*^2\sin^2\psi+O(t^{-1/2}).
\]
Indeed $|\SI|\sim 27/t^2$ and
$\Im\SI=\pm54 f/t^2+O(t^{-3})$. Use the error
bound in the proof of \eqref{e:record-connection}
and $|\sinh^2 f-f^2|\le C t^{-2}$.
There is no truncation here since $2\eta_*^2<1/2$.

The omitted part contributes at most
$C R^{-1/2}\log R$ to the average, also in the
upper limit along the extracted sequence.
Off this part both $\II$ in area lapse units
and $\SI$ are nonzero in the limit, so the
integrands converge. Integrate $\sin^2\psi$
against $v'(t)\,\dd t$ on the whole interval.
The mean differs from $1/2$ by $O(R^{-1/2})$.
In fact use \eqref{e:record-clock} and
$\cos(2\psi)=(\sin(2\psi))'/2+O(1/t)$, then
integrate by parts. This proves
\eqref{e:record-average} by arbitrary extraction.

\subsection{Choosing the successive minima}

Choose $J$ in the interior of
$[\eta_0^2,4\eta_0^2]$. At each sufficiently
late observation we can take two disjoint
curves as in Section~\ref{s:central-observers},
both with
\begin{equation}\label{e:record-select}
                  \big|\eta^2-a_j\big|\le C L^{-1/2},
                           \qquad L=\log(1/h) .
\end{equation}
Indeed take two intervals of $|\eta|$ of length
$L^{-1/2}$ on opposite sides of $\sqrt{a_j}$,
each at distance $L^{-1/2}$ from it. For the same
choice of sign as there, the second phase in
\eqref{e:shear-phases} varies by $\gtrsim\sqrt L$
over the middle half of either interval at
$\alpha=0$. This follows from
$|\lambda|=O(h)$, $F'(0)\ne0$ and the term
$\eta^2 g_\lambda(0)L/2$. Thus the construction
in Theorem~\ref{t:central-gap} gives a minimum
on each, and the motion in \eqref{e:central-tangent}
is $o(L^{-1/2})$ over the entire curve.
The gap between the two curves dominates the
$O(h^2)$ errors in \eqref{e:fixed-coordinate-position}.

This leaves the launch constructions intact.
For a prescribed velocity we still have the same
lists and the same separation on each individual
curve. For any two different binary sequences
the positive gap at the first difference suffices
in the proof of Theorem~\ref{t:central-curves},
which uses only finitely many such comparisons
for this pair. In Proposition~\ref{p:fixed-coordinate}
the choice of the third coordinate is made on
each of the two curves in turn. Thus the Cantor
sets of directions persist at the prescribed
positions and speeds. In each construction we
start the prescription after the finite initial
choices and number the groups by the corresponding
steps.

Finally the estimate \eqref{e:record-average}
for a fixed integer $R$ holds with $2C$ in place
of $C$ at all sufficiently small scales, uniformly
under the incident conditions of
Theorem~\ref{t:central-passages}. Indeed the
argument used only the uniform estimates on one
step with the remaining length comparison of
\eqref{e:force-transfer}. The absolute normalizations
of lapse and momentum cancel in the ratios.
In detail one can rescale $(\pi,\mu)$ together
at the start of the step to set $p=1$, preserving
$\Delta^2\mathcal T$ and all differences of $u$.
In \eqref{e:affine-switch} the mass comparison
then uses just $\mu N_0\le h^{10}$ and the lapse
estimate there. This normalization also applies
to \eqref{e:affine-intermediate}.
By \eqref{e:central-scale} we can therefore choose
strictly increasing integers $j_R$ so that this
bound holds for all $j\ge j_R$ of a chain.
Set $R_j=R$ on $j_R\le j<j_{R+1}$, assigning
arbitrary positive values to the first finitely
many terms. Equations \eqref{e:record-average}
and \eqref{e:record-select} give \eqref{e:record-claim}.
The ratio condition makes any fixed shift in
the window indices negligible for the averages
of a bounded function. Changing the marked point
costs at most $2D_0/R_j$ in the average. For a finite alphabet
take the error with $R$ fixed below one third
of the least spacing and use \eqref{e:record-select}
once more. This proves Theorem~\ref{t:central-record}.

\subsection{The spacing of the peaks}

The amplitudes in Theorem~\ref{t:central-record}
can be varied independently. The times of the
observations obey a common law. Keep the marked
times $u_j$ in the logarithmic variable
$u=-\log\Delta$. Between the $j$th and the next
mark choose any time $v_j$ maximizing
$\Delta^{22/9}|\II|$. Write $\log_i$ for the
$i$th iterated logarithm.

\begin{theorem}\label{t:central-clock}
For the observers of Theorem~\ref{t:central-record}
with any affine normalization,
\begin{equation}\label{e:peak-spacing}
          \frac{\log u_{j+1}}{u_j}\longrightarrow\frac13,
              \qquad
          \frac{v_j}{u_j}\longrightarrow\frac32 .
\end{equation}
More precisely, for every fixed integer $m\ge2$,
\begin{equation}\label{e:peak-clock}
 \begin{aligned}
  u_j-3\log u_{j+1}
        &=7\sum_{i=1}^m\log_i u_j+\log_2 u_j+o(\log_m u_j),\\
  v_j-u_j&=\tfrac32\log u_{j+1}-\log_2 u_j+O(1).
 \end{aligned}
\end{equation}
At a marked point in a step of scale $h_j$
the absolute leading coefficient is
\begin{equation}\label{e:peak-coefficient}
                  h_j^2 u_j\longrightarrow2\mathscr A
\end{equation}
with $\mathscr A$ of \eqref{e:action-number}.
\end{theorem}

\begin{proof}
Number the steps to agree with the groups.
Return to the notation of
Section~\ref{s:affine-curvature}, with
$h=h_j$, $L_j=\log(1/h_j)$, $\bar h=h_{j+1}$.
At any mark in this step we have
\begin{equation}\label{e:record-peak-time}
 \Delta\asymp\frac{N_0^2 b^2 e^{2u_\infty}}p\,l_h
                \asymp\frac{\bar h^6}{L_j}\,Q_j,
       \qquad Q_j=\frac{S_j^2}{p h},
       \qquad S_j=\frac{N_0 h^4 b}{|d_2 a_2^\circ|}.
\end{equation}
To see the first comparison recall that
$\mathcal R_h\asymp1$ at the mark. From this
point to $s_*$ on the fitted characteristic,
\[
               \int |k_0-1|\,\dd\tau\le C .
\]
Indeed $|k_0-1|\le C(|A_{\rm E}|+|A_{\rm E}|^2)$.
The Ernst currents are bounded on compact
positive intervals of $T$ and are
$O(T(1+|\log T|))$ at small $T$ by
\eqref{e:amplitude-cone}. Since $f_{-\sigma}$
is bounded above and below and
$\tau_b=\tau_*+O(1)$, the comparison of affine
densities in \eqref{e:force-transfer} and
\eqref{e:force-length} gives
\[
       \Delta\asymp l_h e^{\tau_*}
          \left.\frac{\dd\lambda}{\dd s}\right|_{s_*}.
\]
Here the difference of the two area times at
$s_*$ is bounded by the slope of that section
over the segment, as in \eqref{e:affine-transfer}.
Now use \eqref{e:affine-switch} at its initial
point, then \eqref{e:axis-slope-gain} for the
second comparison in \eqref{e:record-peak-time}.

By \eqref{e:affine-recur} and \eqref{e:affine-transfer}
we have $Q_{j+1}\asymp h_{j+1}^{14}Q_j$. Hence
\[
           u_j=6L_{j+1}+14\sum_{k\le j}L_k+\log L_j+O(j),
\]
where the summation starts at any fixed sufficiently
late step. Since $L_j=o(L_{j+1})$, this gives
\eqref{e:peak-coefficient} by \eqref{e:axis-action}
and $\log u_j=2L_j+O(1)$. In particular
$2L_{j+1-i}=\log_i u_j+O_i(1)$ for each fixed
$i\ge1$. The earlier terms together with the
$O(j)$ error are $o(L_{j+1-m})$ by
\eqref{e:central-scale}. Substitution gives the
first line of \eqref{e:peak-clock}.

Finally the maximum defining $v_j$ occurs
where $y=e^{-T}/(h e^{-\cB})\asymp1$, now with
$T$ as in \eqref{e:affine-switch}. Indeed on
the late interval \eqref{e:affine-late} we have
\[
          \Delta|\II|^{9/22}\asymp R_j'
                 \frac{y^{4/11}}{1+y},\qquad
          R_j'=\frac{S_j^{4/11}}{ph}
                          =h^{10/11+o(1)}
\]
by \eqref{e:affine-recur}. Before this late
interval in either step the product is $o(R_j')$.
On $s\le\theta/2$ this follows from
\eqref{e:affine-early} and $N_t^4|\II|\le C$,
giving $C N_t^{4/11}/(h^2p)$ with $N_t\le h^{60}$
in the respective step.
On the rest up to
$T=11\cB/20$ use $\log(1/\Delta)\gtrsim h^{-2}$
and the uniform exponent gap in the proof of
Theorem~\ref{t:affine-curvature}. Only the first
of the two late intervals lies between the marks.
This proves the asserted location of the maximum.
By \eqref{e:affine-switch} its remaining time
satisfies
\[
        e^{-v_j}\asymp
           \frac{N_0^2 b^2 e^{2u_\infty}}{p}\,h\bar h^3
                       \asymp e^{-u_j} L_j\bar h^3 ,
\]
using the same choice of origin for $u$ throughout.
Taking logarithms proves the second line of
\eqref{e:peak-clock}. Both limits in
\eqref{e:peak-spacing} follow.
\end{proof}

\subsection{Predicting the next peak from a local measurement}

At the maximum of the normalized scalar invariant
the tidal force has already become small in units
of the remaining time. Its size there determines
the leading time of the \emph{next} large tidal
force. Both measurements have universal profiles
through this part of the change of axis.

\begin{theorem}\label{t:central-shape}
Use the times in Theorem~\ref{t:central-clock}.
Fix $u=-\log\Delta$ in any affine normalization.
Write $z=\exp(v_j-u)$ and $r=1+4z/7$.
As $j\to\infty$, uniformly on compact subintervals
of $0<z<\infty$,
\begin{equation}\label{e:record-shape}
 \begin{aligned}
   \frac{\Delta^{22/9}|\II|(u)}
       {e^{-22v_j/9}|\II|(v_j)}
     &\longrightarrow z^{4/9}\left(\frac{9}{7+2z}\right)^2,\\
    \sqrt{u_{j+1}}\,\Delta^2\mathcal T(u)
     &\longrightarrow
       3^{1/3}\sqrt{2\mathscr A}\,\frac{1+r^2}{(1+r)^2}.
 \end{aligned}
\end{equation}
In particular
\begin{equation}\label{e:record-forecast}
         u_{j+1}\sim
            2\mathscr A\,3^{2/3}\left(\frac{85}{162}\right)^2
              \big(e^{-2v_j}\mathcal T(v_j)\big)^{-2}.
\end{equation}
\end{theorem}

There is also an integral form of the first limit.
Take $W=W_m$ from \eqref{e:affine-critical}
for any fixed $m$, or $W=1$. Then
\begin{equation}\label{e:record-total}
 \frac{\displaystyle\int_{u_j}^{\infty}
       W(u)|\II|^{9/22}(u)e^{-u}\,\dd u}
      {W(v_j)|\II|^{9/22}(v_j)e^{-v_j}}
   \longrightarrow
     \int_0^\infty z^{2/11}\left(\frac{9}{7+2z}\right)^{9/11}
                                      \frac{\dd z}{z}.
\end{equation}

\begin{proof}
Use the optical rows in the order $A,\xi,B$ of
\eqref{e:return-damped}, and write $v$ for harmonic
time in the units of \eqref{e:affine-switch}.
Take $v_0$ where $e^{-T}=h e^{-\cB}$.
At $v_0$ put
\[
   a_i=|X_i\pi|,\qquad n_0=N_v,\qquad
              y=\frac{a_2}{a_3}e^{v_0-v},\qquad R=\sqrt{1+y^2}.
\]
Here $a_2\asymp a_3\asymp ph e^{-\cB}$ by
the proof of \eqref{e:affine-switch}. On each
bounded interval of $v-v_0$ we have
\[
 \frac{|X_2\pi|}{a_3}=y+o(1),\qquad
 \frac{|X_3\pi|}{a_3}=1+o(1),\qquad
 \frac{H_v}{a_3}=R+o(1),\qquad
 \frac{N_v}{n_0}=e^{v_0-v}+o(1).
\]
Indeed the second row has factor $e^{v_0-v}(1+o(1))$
over this interval by \eqref{e:return-damped},
and the third row has factor $1+o(1)$ up to
$o(h e^{-\cB})$ by the calculation after
\eqref{e:central-beam-final}. The first row and
the mass term are negligible. The label speed
and the relative variation of $\pi$ are
$O(e^{-c\Pi})$ by the same derivative estimates
and the Hamilton equations. In particular the
lapse gradient costs $o(1)$ along this motion,
so the trace gives the last estimate.

Integrating $\dd\lambda/\dd v=N_v^2/H_v$ gives
\[
    \Delta=\frac{n_0^2 a_3}{a_2^2}\big(R-1+o(1)\big),
           \qquad
    \frac{\Delta H_v}{N_v^2}=\frac{R}{R+1}+o(1).
\]
In fact $\int_0^y y'\,\dd y'/\sqrt{1+(y')^2}=R-1$
and the remaining length from $v_0+D$, $D>0$,
is bounded by $C(n_0^2/a_3)e^{-2D}$ by
\eqref{e:affine-switch} for all large $j$.

In \eqref{e:affine-late} we now have
\[
                   N_v^4|\II|=(2\cdot3^{2/3}+o(1))\bar h^2 .
\]
Indeed the comparison there with the terminal
point has error $o(\bar h)$ in the norm of the
Ernst velocity, and $\widehat c/g_*=1+o(1)$.
At the next entry $|\bar x|\to 3^{1/3}$ by
\eqref{e:null-conclusion} and \eqref{e:central-graph}.
Thus $|P_1|/\bar h\to3^{1/3}$.
It follows that up to a common factor the quantity
$\Delta|\II|^{9/22}$ has profile
\[
          (R-1)y^{-18/11}
             =(R-1)^{2/11}(R+1)^{-9/11}.
\]
Its unique maximum is at $R=11/7$. The maximizing
times stay in a bounded interval of $v-v_0$ by
the proof of Theorem~\ref{t:central-clock}.
Thus $R\to11/7$ there and $z=(R-1)/(4/7)+o(1)$
on every bounded interval. Strict monotonicity
of the limiting change of variable gives the
same convergence on compact intervals of $z>0$.
This gives the scalar profile.

For the force use the screen formula preceding
\eqref{e:affine-sachs}. The spatial velocity
relative to the normal differs by $o(1)$ from
a unit vector $d$ with $d_1=0$ and $|d_3|=1/R$.
The matrix $N_v^2\cW$ is
$\diag(b,-b,0)+o(\bar h)$ with $|b|\sim3^{1/3}\bar h$,
by the same Weyl calculation. In the screen
basis $e_1,d\times e_1$ the two diagonal entries
of this complex matrix are $b,-b d_3^2$ to
leading order and the mixed entry vanishes.
The longitudinal measurement has diagonal entries
$\pm(1+d_3^2)\Re b$ and off-diagonal entry
$\pm(1+d_3^2)\Im b$ to this order, by the electric
and magnetic decomposition. Hence
\[
             (N_v^2/H_v)^2\mathcal T
                 =3^{1/3}\bar h(1+R^{-2})+o(\bar h).
\]
The second limit and \eqref{e:record-forecast}
follow by \eqref{e:peak-coefficient} in the next step.

Finally on the late part of the present step
the normalized integrand in \eqref{e:record-total},
in measure $\dd y/y$, is bounded by
$C_m y^{4/11}/(1+y)$ by the proof of
\eqref{e:affine-critical}. Here $y$ differs by
a bounded positive factor from the variable
used there. On compact intervals $W(u)/W(v_j)\to1$.
The uniform exponent gap on all the earlier
parts bounds their total from $u_j$ on by
$C e^{-c u_j}$. Later changes of axis have
vanishing relative contribution by
\eqref{e:affine-recur}, also after the fixed
number of logarithmic weights. Dominated
convergence gives \eqref{e:record-total}.
\end{proof}
\subsection{The phase of the next reversal}

Two observations after a tidal peak determine the
phase of the quadratic Weyl invariant through the
change of axis and into the next step. The first
detects the splitting of a double eigenvalue.
The cubic invariant then distinguishes the two
square roots of the phase.

Use the times of Theorem~\ref{t:central-clock}
with $u=-\log\Delta$ in any affine normalization.
Write $\operatorname{ph}(w)=w/|w|$ for $w\ne0$.
Take the two readings at
\[
       u_j^{(2)}=u_j+\tfrac34\log_2 u_j,\qquad
       u_j^{(3)}=u_j+\tfrac32\log_2 u_j .
\]
Put
\begin{equation}\label{e:phase-probes}
  \begin{aligned}
   \Theta_j&=\operatorname{ph}\big((\II(1-\SI))(u_j^{(2)})\big),
   &z_j&=-\frac{\operatorname{ph}\big(\det\cW(u_j^{(3)})\big)}
                     {\Theta_j},\\
   \ell_j&=\frac{162}{85}e^{-2v_j}\mathcal T(v_j),
   &\Phi_y(z)&=\frac{z+\tanh(y/2)}{1+z\tanh(y/2)} .
  \end{aligned}
\end{equation}

\begin{theorem}\label{t:central-phase-forecast}
For the observers of Theorem~\ref{t:central-record}
the readings \eqref{e:phase-probes} are defined
for all large $j$. With either fixed orientation,
$z_j^2=\Theta_j+o(1)$ and, for every fixed $C>0$,
uniformly on $v_j-C\le u\le C/\ell_j$,
\begin{equation}\label{e:phase-forecast}
   \operatorname{ph}(\II(u))=\Phi_{\ell_j u}(z_j)^2+o(1),
   \qquad
   \frac{\SI(u)}{\ell_j^2}=\frac{27}4\Phi_{\ell_j u}(z_j)^2+o(1).
\end{equation}
In particular the first reading alone gives
$\operatorname{ph}(\II)=\Theta_j+o(1)$ throughout
the profile \eqref{e:record-shape} and at the
next entry. Along any subsequence with
$\Re z_j\le-c$ and $|\Im z_j|\ge c$ for some
$c>0$, there is a passage in the next step at
a time $w_j$ with
\[
         \ell_j w_j=\operatorname{arctanh}(-\Re z_j)+o(1),
         \qquad -\SI(w_j)\sim\tfrac{27}4\ell_j^2 .
\]
\end{theorem}

\begin{proof}
For one step use the orientation of
\eqref{e:amplitude-weyl} in the axes $A,B,\xi$.
All phase formulas conjugate together on changing
orientation, since $\Phi_y$ has real coefficients.
Write $h=h_j$, $\bar h=h_{j+1}$ and $L=\log(1/h)$.
In the units of \eqref{e:profile-scale}, from the
mark to the common section we have
\[
                     e^{u_j-u}\asymp T .
\]
Indeed $\int|k_0-1|\,\dd\tau\le C$ as in the
proof of \eqref{e:record-peak-time}. Thus the affine
density in $\tau$ is comparable to a constant times
$e^{-\tau}$ by \eqref{e:force-length} and the
comparison of densities in \eqref{e:force-transfer}.
Here the density is $(\dd\lambda/\dd s)/f_{-\sigma}$
with $\tau$ evaluated on the fitted characteristic
at the same harmonic time $s$. At the section it is
comparable to the remaining time by
\eqref{e:affine-switch}, since $f_{-\sigma}\asymp1$.
Integrate backwards and use $T\asymp1$ at the mark.
By \eqref{e:peak-coefficient}
the two readings therefore have $T\asymp L^{-3/4}$
and $T\asymp L^{-3/2}$, well before the section.

In \eqref{e:amplitude-matrix} put $w=m_0 T^2$,
$b=\sigma Ts_h/2$, with $s_h$ the logarithmic coefficient
of \eqref{e:amplitude-axis}. At the first reading
$|b/w|\asymp L^{-1/4}$ and
$B(T)/|w|=O(L^{-3/4}+L^{-13/16})=o(|b/w|^2)$.
Thus for the matrix in area lapse units
\[
   \tr M^2=6w^2+o(|b|^2),\qquad
   \det M=-2w^3+3wb^2+o(|w||b|^2).
\]
Since $\SI=54(\det M)^2/(\tr M^2)^3$, we get
$(\tr M^2)(1-\SI)=18b^2(1+o(1))$.
At the second reading $|w|+B(T)=o(|b|)$, giving
$\det M=-b^3(1+o(1))$. Positive lapse factors
drop out of the phases. Consequently
\begin{equation}\label{e:phase-direction}
            \Theta_j=(s_h/|s_h|)^2+o(1),\qquad
            z_j=\sigma s_h/|s_h|+o(1).
\end{equation}

We next identify this direction at the last
point of the ray in the step. Denote the complex
Ernst currents in the fit by $U,R$. By
\eqref{e:height-return} and \eqref{e:amplitude-alignment},
\[
            \omega=-\epsilon_2\overline{s_h}/|s_h|+o(1).
\]
Indeed along each extraction the limiting
direction of $s_h$ is $-r_*/|r_*|$. The next
incident sign is $-\epsilon_2\sigma$ by
\eqref{e:null-next} and \eqref{e:axis-constant}.
Hence $\bar x=\epsilon_2\sigma 3^{1/3}+o(1)$
by \eqref{e:null-conclusion} and \eqref{e:central-graph}.
The expansion before \eqref{e:return-second} gives
\begin{equation}\label{e:phase-entry}
   U(s_f)=-2\overline{P_1(s_f)}
         =-2\bar h\bar x\,\bar\omega+o(\bar h)
         =2\ell_j z_j+o(\bar h),
\end{equation}
where $\ell_j\sim 3^{1/3}\bar h$ by
\eqref{e:record-forecast} and \eqref{e:peak-coefficient}.

To follow the direction back to $u=v_j-C$, write
$T'=\tau_*+v$ in the notation of \eqref{e:affine-switch}.
Over this interval $T'\ge\cB-O(L)$ by the
location of the maximum and the length estimate
there. The proof of \eqref{e:affine-late} gives
$|U|\asymp\bar h$, $|R|=o(\bar h)$.
At fixed $\tau$ the derivatives in $\xi$ and
the two parameters cost at most $e^{C_1\nu\Pi}$
by the unscaled estimates for \eqref{e:return-weak-current}.
Along the ray the speeds in these variables
are bounded by
$e^{C_1\nu\Pi}(e^{-T'}+e^{-\Pi})$ by
\eqref{e:central-beam-final} and $\xi_s=-d e^{-\tau}$
in the fit. Also $\dd\tau/\dd v=O(1)$.
The first current equation after
\eqref{e:amplitude-cone} now gives
\[
     \left|\frac{\dd U}{\dd v}\right|
          \le C_2\bar h^2+e^{C_2\nu\Pi}(e^{-T'}+e^{-\Pi}).
\]
Its integral is $o(\bar h)$ since
$\cB=3\log(1/\bar h)\asymp\Pi$ and $\nu$ is small.
Thus $U=2\ell_j z_j+o(\bar h)$ throughout the interval.

In \eqref{e:amplitude-weyl} the differentiated
terms $e^{-\tau}\partial_\xi(U,R)$ are now
$o(\bar h^2)$. Thus the entries in order $A,B,\xi$
are
\[
    M_{11}=U/2-U^2/2+o(\bar h^2),\qquad
    M_{22}=U^2/4+o(\bar h^2),\qquad
    M_{33}=-U/2+U^2/4+o(\bar h^2),
\]
with off-diagonal entries $o(\bar h^2)$.
The comparison \eqref{e:return-flat-gap} through
one derivative costs $O(e^{-(1-C_2\nu)\Pi})=o(\bar h^2)$
in the Weyl matrix by Gauss and Codazzi. Here
the change from harmonic to area units uses
a bounded boost and a positive lapse ratio
bounded above and below. This gives
$\operatorname{ph}(\II)=\operatorname{ph}(U^2)+o(1)$
and $\SI=27U^2/16+o(\bar h^2)$ on the actual ray.
At entry into the next step the value of $u$
is $O(\Pi)$ by \eqref{e:affine-logs}. Thus
$\ell_j u=o(1)$ so far.

It remains to follow the turn in the next step.
Use the clock of \eqref{e:flat-clock}, denoted
here by $S$, starting from this entry. Write
$r_0,q_0$ for $r,Q$ of \eqref{e:return-entry}
there. Use the solution
\[
        r'=q^2,\qquad q'=-rq,\qquad
        a^2=r^2+q^2=r_0^2+q_0^2
\]
with prime denoting $\partial_S$.
In the ball of Section~\ref{s:flat-passage}
with coordinates
$((x-x(0))/\sqrt{\bar h},\beta-\beta(0))$
about the ray, \eqref{e:flat-start} holds
apart from the lower bounds on the separate
components $-r_0,|q_0|$. We have $a\sim2\ell_j$
uniformly. For $0\le S\le C_3/\bar h$ with
any fixed $C_3$ the estimates \eqref{e:flat-error}
hold without these two bounds. Indeed the
solution for $(r,q)/\bar h$ is a smooth flow
on a bounded time interval in $\bar h S$.
All positive spatial derivatives of $(r,q)$
through the orders in that proof are
$O_{C_3}(\bar h^{3/2})$. This replaces the
rapidity estimates there, with $e^{a_* S}$
and $\int |q|\,\dd S$ bounded. The energy and
component estimates then apply unchanged.
The value estimates in \eqref{e:flat-weyl}
hold down to $S=0$ with error $o(\bar h^2)$
in the longitudinal entry. Indeed $\rho=O(\bar h)$
suffices for the transverse block. The vacuum
identity for the longitudinal entry uses only
the transverse block of $k$. In its magnetic
part the only bracket multiplying $k_{33}$ is
$B_{33}=o(\bar h^2)$ by \eqref{e:flat-error}.

The new order $A,\xi,B$ reverses our orientation.
Thus $r-iq$ of \eqref{e:flat-weyl} becomes
$r+iq$ in the orientation used here. In fact the
bracket $c_{321}=W_{\rm E}$ becomes $c_{231}=q_0$
to leading order, giving magnetic entry
$-q_0/2+O(\bar h^2)$ in position $11$ with
the new orientation by Lemma~\ref{l:read}.
With $Z=(r+iq)/a$ we obtain
\[
   \operatorname{ph}(\II)=Z^2+o(1),\qquad
   \SI=\tfrac{27}{16}a^2 Z^2+o(\bar h^2),\qquad
   \partial_S Z=-i a(\Im Z)Z .
\]
The last equation at fixed labels has solution
$\Phi_{aS}(Z(0))$. At the initial point
$r_0+i q_0=U(s_f)+o(\bar h)$ by \eqref{e:return-new-fields},
so $Z(0)=z_j+o(1)$ by \eqref{e:phase-entry}.
The displacement in the ball is
$O_{C_3}(\sqrt{\bar h})$, so
the same approximation by $\Phi_{aS}(z_j)$
holds along the geodesic.

Finally the clock comparison at the end of
Section~\ref{s:harmonic-slab} gives
$\dd t/\dd S=1+o(1)$ on the ray for the entering
harmonic time $t$. It uses the same bounds
\eqref{e:flat-error} through two derivatives.
By \eqref{e:slab-long} the logarithmic rate of
$N_t$ there is $-1+O_{C_3}(\bar h)$. Thus
\eqref{e:affine-early} gives $u=2t+O_{C_3}(1+\Pi)$.
It follows that $aS=\ell_j u+o(1)$, proving
\eqref{e:phase-forecast} on taking $C_3$ large
enough. Under the two stated sign and size
conditions the initial data satisfy all of
\eqref{e:flat-start}. The passage constructed
after \eqref{e:flat-weyl} has $aS=\alpha(0)+o(1)$,
since $\Re Z$ vanishes to leading order there.
Now $\alpha(0)=\operatorname{arctanh}(-\Re z_j)+o(1)$
by \eqref{e:flat-rapidity}, proving the last assertion.
\end{proof}
\subsection{Recovering the amplitude from event times}

The bounded part of the spacing between two
successive maxima of $\Delta^{22/9}|\II|$ measures
both the amplitude and the height of the intervening
wave. One more time separates the two. We use
the time when the tidal force in units of the
remaining time falls to a specified level after
its peak.

Use $u=-\log\Delta$, the times $u_j,v_j$ of
Theorem~\ref{t:central-clock} and put
\[
       \widehat h_j=(2\mathscr A/u_j)^{1/2},\qquad
       \widehat L_j=\log(1/\widehat h_j),\qquad
       c=2\gamma/\pi,\qquad \alpha=3^{2/3}.
\]
Choose any time $\widetilde u_j$ satisfying
\begin{equation}\label{e:timing-level}
   e^{-2u}\mathcal T(u)=\frac{2}{\log(u/(2\mathscr A))},
   \qquad
   \tfrac13\log\widehat L_j\le u-u_j
                        \le\tfrac23\log\widehat L_j .
\end{equation}
Write $\eta_j$ for the selected minimum coordinate
and $b_j^2=e^{\widehat P(\tau_*,0)}$ for the height
in \eqref{e:affine-height}, both in step $j$.

\begin{theorem}\label{t:central-timing}
For the observers of Theorem~\ref{t:central-record},
\begin{equation}\label{e:central-timing}
   \mathcal D_j:=
    \log\frac{c^3 e^{v_{j-1}-v_j}}
              {\alpha\widehat h_{j+1}^9\widehat h_j^5}
        =\log b_j^2+\tfrac{3\pi}{2}\eta_j^2+o(1).
\end{equation}
The times in \eqref{e:timing-level} exist for
all large $j$. Put
\begin{equation}\label{e:timing-inversion}
      \mathcal Y_j=\frac{48}{49}\widehat L_j^3
                      \widehat h_{j+1}^6 e^{2(v_j-\widetilde u_j)},
      \qquad
      q_j^5+\mathcal Y_j^2 q_j^2
                    =2\mathcal Y_j^2 e^{-\mathcal D_j},
\end{equation}
taking the unique positive root. Then
\[
     -\frac1\pi\log q_j=\eta_j^2+o(1)=a_j+o(1),
     \qquad
     |\sin\varphi_j|=\frac{|1-q_j^2 e^{\mathcal D_j}|}
                               {\sqrt{1-q_j}}+o(1),
\]
where $\varphi_j$ is the entering phase in
\eqref{e:return-entry}. Once the events have
been marked, the two sequences $\widetilde u_j,v_j$
suffice. One can compute $\widehat h_j,\widehat L_j$
from $\widetilde u_j$ in place of $u_j$.
\end{theorem}

With the phase readings of \eqref{e:phase-probes}
one can omit the extra time whenever $|\Re z_j|$
is bounded below. On such a subsequence
\begin{equation}\label{e:timing-phases}
     \mathcal D_j+\log\frac{|\Re z_j|}{|\Re z_{j-1}|}
                        =\tfrac{3\pi}{2}\eta_j^2+o(1).
\end{equation}
If this lower bound holds for all late $j$, the
mean of $2\mathcal D_j/(3\pi)-a_j$ on any block
of late observations tends to zero as the block
length tends to infinity, by telescoping.

\begin{proof}
Use $h=h_j$, $\bar h=h_{j+1}$, $L=\log(1/h)$,
$c_j=c_{\eta_j}$ of Proposition~\ref{p:axis-constant}.
By \eqref{e:peak-coefficient} we have
$\widehat h_j\sim h$ and $\widehat L_j=L+o(1)$.

\smallskip\noindent\emph{The two optical rows.}
Use the notation of \eqref{e:affine-switch} and put
$\mathcal N=N_0 b_j e^{u_\infty}$. We can use the
entering lapse $N_0$ at the point $(x_c,y_*)$ of
Theorem~\ref{t:angular-transfer} in place of its
supremum. Indeed on each new box the oscillation
of the logarithm of the lapse is $o(1)$. The
derivative bound $e^{C\nu\Pi}$ in the old labels
at the end of Theorem~\ref{t:shear-return} is
multiplied by the diameter $O(\bar h e^{C\nu\Pi})$
of the new box in those labels.

Along the ray, with $T'=\tau_*+v$, we have
\begin{equation}\label{e:timing-lapse}
       N_v\sim\mathcal N e^{-T'},\qquad
       \bar N_0\sim\mathcal N e^{-\tau_*-20\Pi}.
\end{equation}
Indeed at $v=0$ and $w_*$ the fitted lapse agrees
with the physical one. The calculation in
\eqref{e:affine-transfer} gives the first equivalent
there since $\sqrt{\widehat c^2-\widehat d^2}/g_*
=1+o(1)$ and the changes in $u,\widehat P$ from the
axis are $o(1)$. At fixed labels and along the
ray the logarithmic rate in $v$ is $-1+O(\chi)$
by \eqref{e:return-flat} and \eqref{e:return-flat-gap},
including the acceleration term along the ray.
Use $\Pi\chi=o(1)$, compare the two lapses on the
terminal box and recall that the last lapse change
has ratio $g_*/\widehat c=1+o(1)$.

In the entering labels throughout the last interval,
\[
                 |\pi_x|\sim p\,g/\alpha .
\]
This follows from the pullback by the endpoint
map after \eqref{e:null-end}, with the mass estimate
of \eqref{e:central-mass}, and the endpoint derivative
in \eqref{e:axis-constant}. The second optical row
in order $A,\xi,B$ is
\[
               X_2(v)=\frac{e^{-T'}}g(\partial_x+o(1)).
\]
Indeed $q_*\sim e^{-\tau_*}$ and $g_*\to g$
by the proof of Proposition~\ref{p:axis-constant}.
The displacement from $w_*$ on this interval is
exponentially small and the spatial derivatives
of $\log\widehat q$ at the common section cost
only powers of $1+\Pi$ in the fitting labels,
as in \eqref{e:null-flow-cost}.
Use the initial direction as in
\eqref{e:affine-switch} and $P_{22}=1+O(\chi)$
in \eqref{e:return-damped}.

Take $v_0$ with $e^{-\tau_*-v_0}=h\bar h^3$
and put $A_i=|X_i\pi|(v_0)$. At this time the
third row on the ray is $\bar h^3 Z(w_*)+o(h\bar h^3)$.
Indeed the multiplier after \eqref{e:central-beam-final}
is $1+o(1)$ by the diagonal rate $O(\chi)$ and
the last lapse ratio. The errors are negligible
as in \eqref{e:affine-switch}. Thus
\begin{equation}\label{e:timing-momenta}
 \begin{aligned}
      A_2&\sim p h\bar h^3/\alpha,
       &A_3&\sim p h\bar h^3/(\alpha c_j),\\
      H_v(0)&\sim p e^{-\tau_*}/\alpha,
       &\bar p&\sim p h\bar h/(\alpha c_j).
 \end{aligned}
\end{equation}
Here the contraction with $Z$ uses
$|Z^x|\sim h/(g c_j)$ and \eqref{e:axis-slope-gain}.
The last formula uses the new longitudinal column
in the proof of \eqref{e:null-next}.

At the maximum $R\to11/7$ in the proof of
Theorem~\ref{t:central-shape}. The factor $R-1$
in the length formula there gives
\begin{equation}\label{e:timing-maximum}
   e^{-v_j}\sim\frac47\,\frac{N_v(v_0)^2 A_3}{A_2^2}
       \sim\frac47\,\frac{\alpha\mathcal N^2}{p}
                              \frac{h\bar h^3}{c_j}
       \sim\frac{4\alpha}{7}\,\frac{\bar h^9 Q_j}{c_j^3}.
\end{equation}
In the last step use \eqref{e:record-peak-time}
and $\mathcal N\sim S_j\bar h^3/(h c_j)$ by
\eqref{e:axis-constant-gain}. Moreover
\eqref{e:timing-lapse}, \eqref{e:timing-momenta}
and the last line of \eqref{e:axis-constant} yield
\[
       S_{j+1}\sim\frac{\bar h^8 S_j b_{j+1}}{c_j^2},
       \qquad
       Q_{j+1}\sim\frac{\alpha\bar h^{14}Q_j b_{j+1}^2}{c_j^3}.
\]
Taking the ratio of \eqref{e:timing-maximum} to
its predecessor gives \eqref{e:central-timing}.

\smallskip\noindent\emph{The declining tidal force.}
Return to $T$ of \eqref{e:profile-scale}.
On the interval in \eqref{e:timing-level},
$L^{-2/3}\lesssim T\lesssim L^{-1/3}$ by the
comparison at the start of the proof of
Theorem~\ref{t:central-phase-forecast}. Uniformly
there,
\begin{equation}\label{e:timing-tail}
     e^{-u}\sim\frac{\alpha\mathcal N^2}{p}\frac hL T,
     \qquad
     e^{-2u}\mathcal T(u)\sim 3|m_0|T^2 .
\end{equation}
For the first equivalent evaluate the affine
density in $\tau$ at the common section. It is
\[
       \frac{g_*}{f_{-\sigma}}\frac{N_v(0)^2}{H_v(0)}
                         \sim\frac{\alpha\mathcal N^2}p e^{-\tau_b}
\]
by \eqref{e:timing-lapse} and \eqref{e:timing-momenta}.
Indeed $f_{-\sigma}/g_*=1+o(1)$ there and
$\tau_b-\tau_*=o(1)$ by \eqref{e:return-aperture}
and the area equations over a segment of
length $O(q_*)$. Up to that section
$\int_\tau^{\tau_b}|k_0-1|\,\dd\tau'=o(1)$
by \eqref{e:amplitude-cone}, and
$\tau_b-\tau\to\infty$. Thus
\eqref{e:force-length} and the density comparison
in \eqref{e:force-transfer} give the same
equivalent at $\tau$ with $e^{-\tau}=hT/L$
and $\mathcal R_h=1+o(1)$. This proves the
length formula. In \eqref{e:amplitude-matrix}
only $m_0 T^2\diag(1,-2,1)$ contributes to
leading order. The longitudinal screen norm
is the modulus of the difference of the first
two entries, giving the second formula by
\eqref{e:force-transfer}.

Since $|m_0|\asymp1$, the two endpoints lie on
opposite sides of the level. At every such time
$3|m_0|T^2 L\to1$. By \eqref{e:timing-maximum}
and \eqref{e:timing-tail},
\[
       e^{v_j-\widetilde u_j}\sim
                    \frac{7c_j T}{4 L\bar h^3},
                \qquad \mathcal Y_j\sim c_j^2/|m_0|.
\]

\smallskip\noindent\emph{Separating height and amplitude.}
Extract a limiting model with
$B_{\eta_j}\to B$, $d_h\to d$ and
$e^{i\varphi_j}\to e^{i\varphi}$. Put $x=d\sin\varphi$,
so $B^2+d^2=1$. The coefficient $u$ of
\eqref{e:amplitude-axis} converges to the
coefficient $u_*$ of $T^2$ for the model.
Indeed take the limit there at fixed $T$ and
then let $T\downarrow0$. In the diagonal
coordinates of \eqref{e:passage-currents} we have
\[
      r_*=a(1-i\sinh\delta),\qquad
      u_*=\tfrac i2 a\sinh\delta\,r_*,
      \qquad a=2c,\qquad \delta=f(0).
\]
Indeed $U=-t f'(\tanh f+i\sech f)$ in these
coordinates, and $f''(0)=-\sinh\delta\cosh\delta/2$
by \eqref{e:profile-translation}. The relation
between the two coefficients persists in the
final axes since a target isometry preserving
orientation multiplies them by the same unit
complex number. By Proposition~\ref{p:height-limit},
$\sinh\delta=-d/B$ and in these axes
\[
          r_*=\frac{2c}B
               \frac{-B\cos\varphi+i(d-\sin\varphi)}{1-x}.
\]
It follows from \eqref{e:amplitude-matrix} that
\[
     |m_0|\longrightarrow \tfrac14|r_*|\,|r_*-2icd/B|
                   =\frac{c^2}B\sqrt{\frac{1+x}{1-x}}.
\]
Consequently
\[
      \mathcal Y_j^2\longrightarrow B^6\frac{1-x}{1+x},
        \qquad e^{\mathcal D_j}\longrightarrow\frac{1-x}{B^4},
\]
the latter by \eqref{e:height-phase-map}.
Eliminating $x$ gives the limiting equation
of \eqref{e:timing-inversion} with root $B^2$.
Its left side is strictly increasing on the
positive axis. Hence $q_j\to B^2$ along every
such extraction and $1-q_j^2 e^{\mathcal D_j}\to x$.
Since $|d|$ is bounded below, this proves both
reconstructions by \eqref{e:record-select}.
Replacing $u_j$ by $\widetilde u_j$ in the scales
has relative cost $o(1)$ by \eqref{e:timing-level}.

Finally $|\Re z_{j-1}|=|\cos\varphi_j|+o(1)$
by \eqref{e:phase-entry} and \eqref{e:return-entry}
at the entering end. Thus \eqref{e:height-phase-map}
gives $|\Re z_{j-1}|=b_j^2|\Re z_j|+o(1)$.
Substitution proves \eqref{e:timing-phases}.
\end{proof}
\section{Individual phases and Bianchi II profiles}
\label{s:central-pulses}

The phase of $\II$ at a maximum of $\Delta^{22/9}|\II|$
contains information about both adjacent returns.
In particular two consecutive phases measure
the amplitude in the intervening wave.
Choose an orientation once along the geodesic and put
\begin{equation}\label{e:central-rapidity}
     Y_j=\operatorname{arctanh}\Im
               \sqrt{\operatorname{ph}(\II(v_{j-1}))},
     \qquad d(a)=\operatorname{arcosh}\big(e^{\pi a/2}\big).
\end{equation}
Take the square root with positive real part.
Thus the phase in \eqref{e:central-rapidity} is
$(\sech Y_j+i\tanh Y_j)^2$. Reversing orientation
changes the signs of all the $Y_j$.

\begin{theorem}\label{t:central-rapidity}
Keep the launch conclusions of Theorem~\ref{t:central-record}.
One can choose the observers for any prescribed
sequence $a_j\in J$ so that $Y_j$ is defined
and bounded for all large $j$ and
\begin{equation}\label{e:central-two-phases}
    P_j(R_j)=\frac{2}{\pi}\log\cosh(Y_{j+1}-Y_j)+o(1)
                  =a_j+o(1).
\end{equation}
More generally one can prescribe $Y_j=y_j+o(1)$
for any real sequence with
$|y_{j+1}-y_j|\in d(J)$.
In this case \eqref{e:central-two-phases} holds with
$a_j=d^{-1}(|y_{j+1}-y_j|)$.
On every central history from
Theorem~\ref{t:central-entry} with the incident
conditions of Theorem~\ref{t:affine-curvature}
from some step on, $Y_j$ is defined for all
large $j$ and
\[
        |Y_j|=O(j),\qquad
        \frac2\pi\log\cosh(Y_{j+1}-Y_j)=\eta_j^2+o(1).
\]
\end{theorem}

\subsection{Propagation of the phase}

Write $\iota_j=1$ if the chosen orientation
agrees with the entering axes of step $j$ in
\eqref{e:flat-weyl}, with $w=r-iq$, and
$\iota_j=-1$ otherwise. Start on the right with
$\sigma_1=-1$. At each step with $-\sigma_j\cos\varphi_j>0$
put
\begin{equation}\label{e:central-signed}
              y=-\iota_j\sigma_j\operatorname{arctanh}
                                    (\sin\varphi_j).
\end{equation}
Use $\bar y$ for the next such value. We have
$y=0$ initially. The sign condition persists and
uniformly over the subsequent choices
\begin{equation}\label{e:central-add}
 \begin{aligned}
      \bar y&=y+\iota_j\sigma_j\operatorname{arctanh}d_h+o(1),
       & b_j^2&=\frac{\cosh\bar y}{\cosh y}+o(1),\\
       d_h&=-(-1)^n\sgn(\eta) D_\eta+o(1),
       &|\bar y-y|&=d(\eta^2)+o(1).
 \end{aligned}
\end{equation}
Here $b_j$ is the height factor of
Theorem~\ref{t:central-height} and $d_h$ is the
entry of the rotation in Proposition~\ref{p:central-angle}.

Indeed $\sigma_{j+1}=-\epsilon_2\sigma_j$ by
\eqref{e:null-next} and \eqref{e:axis-constant}.
For the launch step use \eqref{e:slow-transport}
at a prescribed position, \eqref{e:launch-sign}
and its transport at a prescribed velocity, and
\eqref{e:central-first-end} at rest.
The order $A,\xi,B$ after $A,B,\xi$ gives
$\iota_{j+1}=-\iota_j$.
The small final rotations and the polynomial
changes of frame preserve this sign. Now use
the two components in \eqref{e:height-phase-map}
and the hyperbolic subtraction formulas. The sign
of $d_h$ follows from the first row of the inverse
rotation in the proof of \eqref{e:axis-constant-phase}.
All errors tend to zero uniformly over successive
choices. The improvement needed for the inclination
and $\Re p_2$ follows from \eqref{e:axis-slope-gain},
with \eqref{e:central-inclination} and $p_2=i$
at the first step.

To see the uniformity even when the phase
approaches the imaginary axis put $L_j=\log(1/h_j)$,
$B_j^*=\prod_{i=1}^j b_i$ and $B_0^*=1$.
From \eqref{e:height-phase-map},
\begin{equation}\label{e:height-product}
 \left|(B_j^*)^2|\cos\varphi_{j+1}|-
       (B_{j-1}^*)^2|\cos\varphi_j|\right|
                            \le C^{j} L_j^{-1/6}.
\end{equation}
Indeed $b_j$ and its inverse have uniform bounds
and $|\Re p_{2,j}|\le C h_{j-1}^{1/3}$ after the
first step. By \eqref{e:central-scale} the sum
on the right is less than $1/2$ for small initial
$h$. Since $\cos\varphi_1=1$,
\begin{equation}\label{e:phase-away}
       (B_j^*)^2|\cos\varphi_{j+1}|\asymp1,\qquad
          |\cos\varphi_j|\ge e^{-C j}.
\end{equation}
Thus the error in the real part of
\eqref{e:height-phase-map} is too small to
affect its sign. It also follows that taking
the hyperbolic arctangent in the imaginary part
costs at most $e^{C j}$ in the error. This leaves
a summable bound $O(e^{C j} L_j^{-1/6})$ in the
first two comparisons of \eqref{e:central-add},
with a relative error for the second. The argument
for the phases uses no geodesic. On any path
one can use the auxiliary signs
$\sigma_j=-\sgn\cos\varphi_j$ in
\eqref{e:central-signed} and \eqref{e:central-add}.

At entry, by \eqref{e:return-entry} and
\eqref{e:null-conclusion},
\[
      \frac{P_0}{3^{1/3}h}=-\sigma_j e^{i\varphi_j}+o(1).
\]
Here $\sigma_j$ in the last display is the actual
incident sign and can be either sign.
Squaring the phase, conjugating for $\iota_j=-1$
and using \eqref{e:flat-weyl} at entry as justified
in the proof of Theorem~\ref{t:central-phase-forecast}
gives $(\sech y+i\tanh y)^2+O(\sqrt h)$ for
$\operatorname{ph}(\II)$, with $y$ defined using
the auxiliary sign. The error uses
$x=-\sigma_j3^{1/3}+O(h)$ and \eqref{e:return-entry}.
This phase agrees with that at $v_{j-1}$ to
$O(\sqrt h)$ as well. Indeed in the proof of
\eqref{e:phase-forecast} the integral of the bound
on $\dd U/\dd v$ from that maximum to entry is
$O(h^2\log(1/h))$, with $h$ the new scale,
and the error in the quadratic trace in area
lapse units is $O(h^3)$. By \eqref{e:phase-away}
this gives $Y_j=y+o(1)$ and $|Y_j|=O(j)$.
Thus the changes in \eqref{e:central-add} can be
measured in a fixed spacetime orientation.

\subsection{Choosing a signed change}

Put $I=d((\eta_0^2,4\eta_0^2))$. For any desired
change with modulus in a fixed compact subinterval
of $I$, take the corresponding target for $\eta^2$
in \eqref{e:record-select}. We may always take
$\eta>0$.
By Theorem~\ref{t:central-gap} the two
intervals there each supply a curve with the
required parity $n$. Their separation in $\eta$
is bounded below by $c L^{-1/2}$. Formula
\eqref{e:central-add} therefore gives the desired
change with a uniform error tending to zero, at
every point of either curve.

For a sequence of targets $y_j$, prescribe at
the current observation the change $y_{j+1}-y$
from its actual value \eqref{e:central-signed}.
Then $\bar y-y_{j+1}=o(1)$ independently of the
previous errors. Use a slightly larger compact
subinterval of $I$ to accommodate these errors.
The same argument permits target increments with
moduli at distance $o(1)$ from $d(J)$, beginning
sufficiently late. In all cases
$\eta^2=d^{-1}(|y_{j+1}-y_j|)+o(1)$, giving the
amplitude assertion by \eqref{e:record-average}.
For a prescribed amplitude sequence alone, start
a target at zero and at each step add $d(a_j)$
with sign towards zero, either sign at zero.
The targets stay within $\max d(J)$.

Here is how to start the prescription. Use
$\sigma_1=-1$ in the launch regions of
Section~\ref{s:launch-directions} and in the
choice of the open sets in
Section~\ref{s:central-volume}. In the latter
argument use normal launches with bounded $y$.
For instance after the first centre choose the sign
of the change towards zero using a fixed
interior modulus. This keeps $|y|\le 2\sup I$
for any length of the chain if the initial
scale is sufficiently small. We can also choose
the normal launches themselves with the desired
bounded prescription, using the full lists
with the shorter range in $z$ there. At positive
speed we depart from such a chain after a finite
number of steps. Moving the centre in
\eqref{e:slow-slide} still leaves $y$ bounded
at the next observation since the estimates
hold along the whole curve.
We may prolong this initial choice to make
the uniform errors as small as required.
From any finite value one can reach the first
target, to the allowed accuracy, in a finite
number of further steps. In fact two changes
of opposite signs with moduli in $d(J)$ can have
any sum in a neighbourhood of zero. Divide the
required displacement into sufficiently many
equal parts and use the correction above at
each step, including the intermediate targets.
Once there the uniform estimate above allows
arbitrary further growth of the targets subject
to the increment condition. Number the late groups
from the start of the prescribed sequence.

One may also require
\begin{equation}\label{e:phase-sine}
             |\sin\varphi_j|\ge 1/(j+1)
\end{equation}
for all sufficiently large $j$. Indeed shift each
target of modulus less than $4\epsilon_j$ to
$4\epsilon_j$ in modulus, with $\epsilon_j\to0$
chosen sufficiently slowly to dominate both
$1/(j+1)$ and the uniform error in reaching that
target. The new moduli of the increments are
within $o(1)$ of $d(J)$, and
$|\sin\varphi_j|=\tanh|y|$ in \eqref{e:central-signed}.

As in the proof of Theorem~\ref{t:central-record},
the choice is made anew on each box before
following either curve. For a prescribed position
and speed the argument of Proposition~\ref{p:fixed-coordinate}
applies on each curve. For a prescribed velocity
take the full lists on each. In the latter case
use the right launch region for each cap in
\eqref{e:launch-angle}, also keeping the right
interval at zero velocity. The length and
separation arguments of Section~\ref{s:central-curves}
apply since the first separation between curves
still dominates $O(h^2)$. The crossings for
either incident sign follow from
Theorem~\ref{t:central-passages}. This proves
Theorem~\ref{t:central-rapidity}.

\subsection{Prescribing the timing}

The leading law \eqref{e:peak-spacing} leaves
room for independent choices within the bounded
part of the spacing.

\begin{corollary}\label{c:central-timing-choice}
For the same launch sets there is a nondegenerate
interval $K$ such that for every sequence
$t_j\in K$ one can obtain
$\mathcal D_j=t_j+o(1)$ in \eqref{e:central-timing}.
\end{corollary}

\begin{proof}
Put $F(x)=\log\cosh x$.
By \eqref{e:central-timing} and \eqref{e:central-add}
the timing for bounded targets is
\begin{equation}\label{e:central-timing-phase}
   \mathcal D_j=3F(y_{j+1}-y_j)+F(y_{j+1})-F(y_j)+o(1).
\end{equation}
Take $s=d(\eta_0^2)$ and
$K=[5s^2/2,7s^2/2]$. Starting at zero,
maintain $x=|y_j|\le2s$. Choose a change of
modulus $l$ towards zero to obtain
\[
          3F(l)+F(l-x)-F(x)=t_j .
\]
For $21s/20\le l\le 39s/20$ the left side is
$2l^2-lx+O(s^4)$. Its two endpoint values
bracket $K$ uniformly for $0\le x\le2s$,
and $|x-l|\le2s$. Since $\sup I/s\to2$ as
$\eta_0\downarrow0$, we can take $J$ such
that $d(J)$ contains this whole range of $l$.
Apply Theorem~\ref{t:central-rapidity}.
\end{proof}

For these observers even the $u_j,v_j$ alone
recover the wave amplitudes. The same is true
when the amplitudes are prescribed and the changes
are always taken towards zero. To see this, write
$s_-=\min d(J)$, $s_+=\max d(J)$ and take
$\eta_0$ small enough that $s_+<2s_-$,
as is possible also with the interval just used.
In the timing construction one can replace the
bound $2s$ on $x$ by $39s/20$ by induction.
In either case $x\le s_+$, $l\ge s_-$, so
$\mathcal D_j$ lies eventually in a compact
subinterval of $(0,\infty)$ of size $O(s^2)$,
by $2l^2-lx\ge s_-(2s_--s_+)$, choosing
the endpoints with fixed relative margins.

For $0\le x\le s_+$ and $t$ in this interval
let $l(x,t)$ be the positive root of
$3F(l)+F(l-x)-F(x)=t$. There is exactly one by
strict convexity. Its size is $O(s)$ and
\[
        \partial_x l=
          \frac{\tanh(l-x)+\tanh x}{3\tanh l+\tanh(l-x)}
                          \ \in (0,1).
\]
Indeed the denominator is positive by convexity.
For $x>l$ we have
$l\tanh(x-l)\le F(x)-F(x-l)<3F(l)$, so
$\tanh x\le \tanh l+3l/2<3\tanh l$ for small $l$.
The case $x\le l$ is immediate.
Starting at any sufficiently late step with
$X_j=0$, iterate
\[
       X_{j+1}=\min\{s_+,|X_j-l(X_j,\mathcal D_j)|\}.
\]
These maps have a common Lipschitz constant
strictly below one by compactness. The true
$|y_j|$ follows the same recursion up to $o(1)$
by \eqref{e:central-timing-phase}. Consequently
$X_j-|y_j|\to0$ and
$d^{-1}(l(X_j,\mathcal D_j))=P_j(R_j)+o(1)$.
Any affine normalization gives the same recovery.

\subsection{A Bianchi II transition between successive waves}

A small nonzero $Y_j$ with the choice of
incident side made above has a geometric
consequence. The observer sees a nearly flat
Bianchi II transition with a long interval of
approach to the peak. The whole waveform can be
resolved even as its size tends to zero.

Write $\kappa=-\tr k$. Use the lapse and the
axes of \eqref{e:flat-clock} in each entering
box. In the notation of \eqref{e:flat-rapidity}
at the point of entry write
\[
      p=a_*/2,\qquad u_{\rm B}=1/p,\qquad
      \alpha_*=\alpha(0),\qquad z=2p s-\alpha_*,
                \qquad \varepsilon=\sgn q_0(0).
\]
For this statement take the increasing direction
of $s$. Compare with \eqref{e:pulse} at parameter
$u_{\rm B}$ and with sign $\varepsilon$.
Set $B_*=\diag(c_*,0,0)$ and
$W(z)=\tanh z-i\varepsilon\sech z$.

\begin{theorem}\label{t:central-pulses}
For every prescribed amplitude sequence in
Theorem~\ref{t:central-record} we can require
\eqref{e:central-two-phases} and the following
properties. On every sufficiently late step
$p\sim 3^{1/3}h$, $\inf\alpha_*>0$ and with
$L=\log(1/h)$ we have
\[
       \alpha_*=o(L),\qquad \limsup_j\alpha_*=\infty .
\]
On
\begin{equation}\label{e:central-pulse-window}
                  2p h^{-1/2}-\alpha_*\le z\le L/10
\end{equation}
along the ray the fields satisfy, in $C^1_z$,
\begin{equation}\label{e:central-pulse}
 \begin{aligned}
     \frac{(k,B,A)}{\kappa}
         &=\frac{(k_*,B_*,0)}{h_*}+o(p\sech z),\\
     \frac{N^2\cW}{p\kappa^2}
         &=W(z)\diag(1,-1,0)+o(\sech z),\\
     \frac{N^2\cW_{33}}{p^2\kappa^2}
         &=W(z)^2+o(\sech z).
 \end{aligned}
\end{equation}
Here the Weyl tensor is written in the entering
orientation. The same estimates hold at fixed
spatial labels on a smaller ball in the coordinates
following \eqref{e:null-next}. The errors and
their indicated derivatives divided by the stated
bounds tend uniformly to zero.

There is precisely one passage on
\eqref{e:central-pulse-window}, at time $w_j$
in $u=-\log\Delta$. Define
\[
     p_j^{\rm obs}=\sqrt{-4\SI(w_j)/27},\qquad
     Z=p_j^{\rm obs}(u-w_j).
\]
Then $p_j^{\rm obs}\sim p$ and
\begin{equation}\label{e:central-pulse-time}
        p_j^{\rm obs} w_j=\alpha_*+o(1)
             =\arsinh(1/|\sinh Y_j|)+o(1).
\end{equation}
In terms of measurements along the ray,
\begin{equation}\label{e:central-pulse-read}
 \begin{aligned}
   \frac{\SI(u)}{-\SI(w_j)}
       &= W(Z)^2+o(\sech Z),\\
   \frac{e^{-2u}\II(u)}{-e^{-2w_j}\II(w_j)}
       &= W(Z)^2+o(\sech Z),\qquad
   \frac{\Delta^2\mathcal T}{p_j^{\rm obs}}
             =\tfrac12+o(1).
 \end{aligned}
\end{equation}
The first two estimates hold in $C^1_Z$,
up to simultaneous conjugation. In particular
along a subsequence the intervals of comparison
exhaust the entire real line.
\end{theorem}

\begin{proof}
We first choose the targets. Split the sequence
of changes into finite blocks of lengths tending
to infinity. On each block start at zero and
give $d(a_j)$ the sign towards zero at each step.
Subtract the linear interpolation from zero to
the final value on the block. The adjusted path
returns to zero, stays within $2\max d(J)$ and
the change in each increment is at most
$\max d(J)$ divided by the block length.

Next choose $\rho_j\downarrow0$ so slowly that
$\rho_j\ge1/(j+1)$ and the uniform errors in the
control of \eqref{e:central-signed}, the reading
$Y_j$ and the entry expansion for $P_0/h$ are
$o(\rho_j)$. This is possible by
\eqref{e:central-scale} and the uniform estimates
above. Increase the absolute values of targets
below $\rho_j$ to $\rho_j$ with either sign at
zero. Start with sufficiently long blocks and
sufficiently small $\rho_j$ after a finite
initial segment. The moduli of the changes are
still $d(a_j)+o(1)$ inside a compact subinterval
of $I$. Use the construction of
Theorem~\ref{t:central-rapidity}. Then
$|Y_j|\gtrsim\rho_j$ and $Y_j\to0$ along the block
ends. By the entry expansion and $-\sigma_j\cos\varphi_j>0$
we have
\[
     -r_0(0)\asymp h,\qquad
     |q_0(0)|\gtrsim h\rho_j,\qquad
     \alpha_*=\arsinh(1/|\sinh Y_j|)+o(1).
\]
Here the relative error in the small component
is $o(1)$. This proves all the assertions about
$\alpha_*$, since $\log(j+1)=o(L)$.

\smallskip\noindent\emph{The expanding interval.}
Use a fixed small ball in labels
$\xi=((x-x(0))/\sqrt h,\beta-\beta(0))$
about entry. The hypotheses \eqref{e:flat-start}
hold with the improved component bounds just
obtained, since the variation of $(r_0,q_0)$
is $O(h^{3/2})$. Use the estimates
\eqref{e:flat-error} and \eqref{e:flat-weyl} up to
$2p s=\alpha_*+L/9$. Their proofs extend to
this time. Indeed $R=e^{2ps}\le h^{-1/6}$,
$\int |q|\,\dd s\le\pi$ and
$\partial_\xi\theta=O(\sqrt h(L+\rho_j^{-1}))$,
with higher derivatives bounded as before.
These are the bounds on the model used in both
arguments. The total motion in $\xi$ is
$O(\sqrt h L)$ and $|\theta-z|=O(\sqrt h(L+\rho_j^{-1}))$
on the whole ball. The clock comparison at the
end of Section~\ref{s:harmonic-slab} also applies
through this longer interval. The comparison takes
place within the regular evolution of the step.

In \eqref{e:central-pulse}, and for
\[
                      \frac{4\SI}{27p^2}=W(z)^2+O(h^{1/5}),
\]
all the normalized errors, dividing the first
in \eqref{e:central-pulse} by $p$, are
$O(h^{1/5})$ in $C^1_z$ for $s\ge h^{-1/2}$.
Here are details of the orders.
The model transverse components divided by $p$
are $\diag(-\tanh z,\tanh z)$ for the velocities
and $\diag(2\varepsilon\sech z,0)$ for the
brackets at $\xi=0$. Expanding $h_*^{-1}$
in \eqref{e:pulse} costs $O(p)$ in this
comparison. The normalized third velocity is
determined by the trace. The even component
errors from \eqref{e:flat-error} after division
are $O(h^{1-2\delta}R)$ also for one $z$ derivative
by the estimates following \eqref{e:flat-weyl}.
Use here $|\kappa-1|+|\kappa'|=O(h^2)$.
The odd components cost at most $O(h^{1/4})$
including the time derivative after rescaling.
The same orders hold for the two Weyl estimates
by \eqref{e:flat-weyl}. In the determinant,
after division by $p^4$, terms with two mixed
entries cost at most $C h^{1/2}$ even with one
$z$ derivative. This gives the asserted estimate
for $\SI$. For derivatives along the ray, the
additional term is bounded by $C\sqrt h$ times
one label derivative. The normalized label
derivatives are bounded by the spatial estimates
in the same formulas, using again the trace.
These bounds are $o(\sech z)$ for the errors
since $\sech z\gtrsim h^{1/9}$.

Now $W^2$ has negative real part near zero,
with a simple zero of its imaginary part there,
and positive real part for $|z|\ge1$.
Thus there is precisely one passage on the
stated interval, at $z=O(h^{1/5})$, and
$p_j^{\rm obs}/p=1+O(h^{1/5})$.

\smallskip\noindent\emph{The observer's clock.}
In the frame of \eqref{e:flat-clock} write
$\dot\gamma=E(n+v)$, $E>0$, $|v|\le1$.
Use a dot here only for affine differentiation.
Along the ray
\[
 \begin{aligned}
  \frac{\dd\log E}{\dd s}&=-k(v,v)-A\cdot v,\\
  \frac{\dd v}{\dd s}&=-kv+k(v,v)v+O(|A|+|B|).
 \end{aligned}
\]
These are the normal and spatial projections
of the geodesic equation, using Fermi transport
and the spatial connection in the orthonormal
frame. Initially $|v_\perp|+\mu/E=O(h^2)$ by
\eqref{e:null-sign}, \eqref{e:return-entry}
and the mass bound. Hence $|v_\perp|+\mu/E=O(h)$
throughout. Indeed while $|v_3|\ge3/4$ the
first equation gives growth rate at least $1/2$
and the second gives transverse damping at least
$1/2$ with input $O(h)$. This improves the
condition on $v_3$ by $1-|v|^2=\mu^2/E^2$.

For $s\ge h^{-1/2}$, \eqref{e:flat-error} and
the trace give $|1+k_{33}|+|A|=O(h^{7/4})$.
Consequently
\[
  \frac{\dd\log E}{\dd s}=1+O(h^{7/4}),\qquad
  \frac{\dd\log N}{\dd s}=-1+O(h^{7/4}),
\]
the latter by \eqref{e:flat-clock} with the term
$A\cdot v$ from the motion. Both errors are
$O(h)$ before this interval.
At $z=L/9$ the remaining length is comparable
to $\dd\lambda/\dd s=N/E$ by \eqref{e:affine-early}
and $\dd t/\dd s=1+o(1)$ along the ray.
Integrating backwards to $z\le L/10$ thus gives
\[
      \frac{\dd u}{\dd s}=\frac{N}{E\Delta}
             =2+O(h^{7/4})\qquad (s\ge h^{-1/2}),
\]
with error $O(h)$ down to zero. Indeed the
terminal contribution is exponentially small
on this shorter interval. Since $u(0)=O(L)$
by \eqref{e:affine-entry} and \eqref{e:affine-early},
we obtain $pu=2ps+O(hL)$ there. This proves
\eqref{e:central-pulse-time}. It also gives
$Z-z=O(h^{1/5}L)$ in $C^1_z$.

The logarithmic derivative of $\Delta^2/N^4$
in $s$ is $O(h^{7/4})$ on the interval.
Thus after division by its value at the
passage this factor is $1+O(h^{3/4}L)$ in
$C^1_z$. Apply \eqref{e:central-pulse} in
$\II=\tr\cW^2$ to get the two complex readings
in \eqref{e:central-pulse-read}.
Finally use the rest space matrix preceding
\eqref{e:affine-incident}. At $v=\pm e_3$ the
leading electric and magnetic parts in the
first Weyl estimate give, on the screen, the
trace free symmetric matrix with diagonal
$2p(\Re W,-\Re W)$ and off-diagonal
$\pm 2p\Im W$ in lapse units.
Its norm is $2p$. The replacement of $v$ by
$\sigma e_3$ costs $O(hp)$ in this matrix.
Multiplication by $(\dd u/\dd s)^{-2}$ now gives
the last reading of \eqref{e:central-pulse-read}.
\end{proof}

When the amplitudes agree in successive pairs one
can take $y_{2k}=0$ and $y_{2k+1}=d(a_{2k})$ before
the small adjustment by $\rho_j$. The interval
then exhausts the line at every other return.
Conversely the two phase formula
\eqref{e:central-two-phases} and
\eqref{e:central-pulse-time} preclude
$\alpha_*\to\infty$ at both ends of a step with
amplitude bounded below in this construction.
\subsection{Which spacetime the observer sees}
\label{s:wave-pairs}

Two consecutive phases suffice to distinguish
the limiting geometries of Theorem~\ref{t:wave-geometry}
with the light ray specified. One of the two
parameters records where the observer crosses
the wave.

\begin{theorem}\label{t:wave-pairs}
For the bounded prescriptions of
Theorem~\ref{t:central-rapidity}, the limits in
Theorem~\ref{t:wave-geometry}, up to local
homothety carrying the limiting ray to the
limiting ray, correspond one to one to the
limit points
\[
             (Y_j,Y_{j+1})\longrightarrow (y,\bar y)
\]
modulo simultaneous reversal of both signs.
It suffices to compare germs along any open
segment of the ray. If the ray is omitted,
the classes are distinguished by
\[
   \begin{cases}
       |\bar y| & (y=0),\\
       \sgn(y)(\bar y-y) & (y\ne0)
   \end{cases}
\]
with the two cases disjoint. A single geodesic
can have a two parameter family of distinct
limits with the ray specified, and a continuum
even with the ray omitted.
\end{theorem}

\begin{proof}
In the limit write $x=\sigma a X$ and $t=aT$,
so the incident ray has $x=-t$. Let $f$ solve
\eqref{e:profile-translation} with
$f(0)=\bar y-y$. In these variables the height is
\begin{equation}\label{e:wave-height}
 \begin{aligned}
 D(t,x)&=(\cosh y\cosh x+\sinh x)\cosh f(t)
                                +\sinh y\sinh f(t),\\
 e^p&=D(t,x)/\cosh\bar y,\qquad
                   e^{\widehat P}\longrightarrow D(t,x)/\cosh y.
 \end{aligned}
\end{equation}

Indeed take fixed $\sigma,\iota$ on a
subsequence and put $R_*=\lim R_h$ for the
rotations of \eqref{e:central-lax}. The
limiting Ernst matrix in the initial axes is
\begin{equation}\label{e:wave-matrix}
 R_*^t
  \begin{pmatrix}
     e^{\sigma x}\cosh f&-\iota\sigma\sinh f\\
     -\iota\sigma\sinh f&e^{-\sigma x}\cosh f
  \end{pmatrix}
 R_* .
\end{equation}
The middle matrix is the diagonal model after
\eqref{e:profile-product}, with signed distance
$-\iota\sigma f$ by \eqref{e:central-add} and
Proposition~\ref{p:height-limit}. To obtain the
model normalized to $I$ at the origin one pulls
it back by $\lim N_h O_h^t$. The further pullback
to the initial axes is by $\lim O_h B^{-1}R_h$
by \eqref{e:height-gauge}. Indeed this upper
triangular factor restores the coframe at the
origin in \eqref{e:wave-normalize}. As $B=\pm N_h+o(1)$
the product is $R_*$ up to sign. The first row
and column of \eqref{e:wave-matrix} give
\[
       e^{\widehat P}\widehat Q\longrightarrow
          \iota\,\frac{\sinh y\sinh x\cosh f-\sinh f}{\cosh y}
\]
and the height in \eqref{e:wave-height}, using
$\cos\varphi\to-\sigma\sech y$ and
$\sin\varphi\to-\iota\sigma\tanh y$ in the angle
of $R_h$ at the end of the proof of
Proposition~\ref{p:height-limit}.

By Theorem~\ref{t:wave-geometry} a local
homothety must preserve the two dimensional
orbits. Its action on the translation algebra
is a constant invertible matrix, so the square
root of the determinant of the orbit metric
in these generators changes by a constant
factor. Thus $T'=\alpha T$ with $\alpha>0$.
The orthogonal metric on the quotient is
conformal to $-\dd t^2+\dd x^2$, so
$x'=\pm\alpha x+x_0$. Consequently
\[
 e^{2\upsilon_2(\alpha T)}D_2(\alpha t,\pm\alpha x+x_0)
            =C e^{2\upsilon_1(T)}D_1(t,x),\qquad C>0 .
\]
The identity extends analytically. Comparing
the exponential rates in $x$ gives $\alpha=1$.
The coefficient of a growing exponential in
either representation is proportional to
$e^{2\upsilon}\cosh f$. Its logarithm, up to a
constant, is
\[
       t^2/4+\tfrac1{64}\sinh^2 f(0)\,t^4+O(t^6).
\]
Indeed with $F=\sinh f(0)\cosh f(0)$ the wave
equation gives
\[
   f=f(0)-Ft^2/4+F\cosh(2f(0))t^4/64+O(t^6).
\]
Thus $|\bar y-y|$ is determined.

With the ray marked one has $x'=x$. Comparing
the coefficients of $e^{-x}$ and $e^x$ gives
the ratio $(\cosh y-1)/(\cosh y+1)$, hence
$|y|$. The constant term in $x$ now fixes
$\sinh y\sinh f(0)$, giving the pair up to the
stated reversal.

Without the ray the presence of just one
exponential still distinguishes $y=0$.
For $y\ne0$ use
\[
  \frac{D(t,x)}{|\sinh y|}=
       \cosh(x+x_y)\cosh f(t)+\sgn(y)\sinh f(t),
  \qquad x_y=\operatorname{arctanh}(\sech y).
\]
The minimum in $x$ fixes the centre up to
translation and reflection. Comparing the
constant term with the coefficient of the
centred hyperbolic cosine gives the signed
parameter asserted in the theorem.

Conversely equality of the indicated parameters
gives, after the allowed change of $x$,
$\upsilon_2=\upsilon_1$ and $p_2=p_1+c$ for
a constant $c$. The two pullbacks of the
hyperbolic metric agree since they equal
$\dd f^2+\cosh^2 f\,\dd x^2$. Subtracting
$\dd p^2$ gives $\dd r_2=\pm e^{-c}\dd r_1$
with a single sign by analyticity. Thus
$A_2=\pm e^c A_1$ by \eqref{e:wave-potential},
allowing for reflection. Taking $Z_2=Z_1$,
$Y_2=\pm e^c Y_1$ with the corresponding sign
multiplies the whole metric by $e^c$.

Finally take a sequence of pairs dense on
every tail in a closed rectangle with interior
in $y>0$, $\bar y-y\in d(J)$. Connect the end
of each pair to the start of the next by
boundedly many allowed changes as in the proof
of Theorem~\ref{t:central-rapidity}. The resulting
bounded prescription realizes all these limits.
\end{proof}
\subsection{Stretching during the collapse}
\label{s:central-stretch}

The vanishing volume in Theorem~\ref{t:central-collapse}
can accompany unbounded growth in length. We can
determine which initial separations undergo this
stretching and how their lengths vary across
each transition.

Use a parallel frame in the rest space or on
the screen and let $J$ be a matrix of Jacobi
fields as in Section~\ref{s:central-collapse}.
For a real linear form $l$ on the space of
coefficients of the columns
write $l^2$ for the quadratic form $x\mapsto l(x)^2$.

\begin{theorem}\label{t:central-stretch}
On the geodesics constructed in the proof of
Theorem~\ref{t:central-pulses}
there are fixed real linear forms $\mathfrak a,\mathfrak b$,
with $\mathfrak b=0$ for light, such that
\begin{equation}\label{e:central-stretch}
   J^t J=\mathfrak b^2+\mathcal L\,\mathfrak a^2+o(1),
   \qquad
   \begin{cases}
      \mathcal L=\sinh(p_j^{\rm obs} w_j)\sech Z
                      &\text{on \eqref{e:central-pulse-window}},\\
      \mathcal L=\sech Y_{j+1}&\text{at }v_j .
   \end{cases}
\end{equation}
The error is absolute and uniform. For the
fields of \eqref{e:central-optimal}, $\mathfrak a$
is nonzero and, in the timelike case, the two
forms are independent.
\end{theorem}

Thus for these fields the length of every
combination outside one hyperplane has infinite
upper limit. Every matrix in the half line
$\mathfrak b^2+r\mathfrak a^2$, $0\le r<\infty$,
occurs as a limit of Gram matrices during the
Bianchi II transitions. Indeed the coefficient
at the passages is unbounded by
\eqref{e:central-pulse-time} and at the far ends
of the intervals it tends to zero.

\begin{proof}
Write $\mathrm G=N D^{-t}$ for the spatial coframe
in the entering labels and
\[
              F_j=N_0/|d_1|,\qquad
              L_j=\log(1/h_j).
\]
Take $N_0$ at $(x_c,y_*)$ as in the proof of
\eqref{e:timing-lapse}. Use $h=h_j$, $\bar h=h_{j+1}$.
In this proof $y_j$ denotes the actual signed
parameter \eqref{e:central-signed}.

\smallskip\noindent\emph{The long direction.}
We first show that in the change of axes,
uniformly from $s_*$ to $s_f$ along the ray,
\begin{equation}\label{e:stretch-transfer}
 \begin{aligned}
       F_j^{-2}\mathrm G^t\mathrm G
                    &=b_j^{-2}\dd\zeta^2+O(h^{1/4}),\\
       F_{j+1}&=\bar h^{3/2}F_j b_j^{-1}(1+O(h^{1/4})).
 \end{aligned}
\end{equation}
The first estimate also holds at the fixed label
$w_*$. To see it, use the straightening $(x,y)$
at $s_*$ and the normalization $N_0=1$ in
\eqref{e:angular-relative}. In these units we have
for any spatial displacement
\begin{equation}\label{e:stretch-metric}
 \frac{|\mathrm G\,\delta w|^2}{N_0^2}
   = |W^{-t}\delta y|^2+
           (N_s/q)^2|\delta x-(a^0)^t\delta y|^2 .
\end{equation}
Here $N_s,W$ on the right use the normalization.
Indeed the rows of the optical frame divided by
the lapse are $(W a^0,W)$ and $(q/N_s,0)$.

By \eqref{e:central-mass} and the bound on $a^0$
after \eqref{e:angular-drift}, the last row
costs $O(h^{-2})$. For the other two use
$W^{-t}=E L^{-t}$ up to exponentially small
errors by \eqref{e:angular-early}. In the
triangular axes
\[
   E=\begin{pmatrix}
     e^{-\widehat P/2}&Q e^{-\widehat P/2}\\
     0&t_a e^{\widehat P/2}
   \end{pmatrix},\qquad
   d_1 L^{-t}\dd y=
           \binom{\dd\zeta+O(h^{1-\rho_*})}{O(h^{3-2\rho_*})}.
\]
Use \eqref{e:angular-input}, the orders of
$d_i$ in \eqref{e:return-rows} and the change
of parameters of size $O(h^4)$. At $s_*$ we have
$e^{\widehat P/2}=b_j+O(\chi)$ and $Q=O(h^{-1})$
by \eqref{e:central-Q} and \eqref{e:return-weak-current},
decreasing the exponent in $\chi$ if necessary.
These bounds apply over the initial segment
with the margin used for the ray. Indeed the
oscillation from the axis costs $O(\chi)$ by
integration of the currents, also for $Q$ by
the Ernst equations. The parameters of the ray
in the scaled box have size $O(e^{-\Pi/4})$
as in the proof of \eqref{e:central-beam-final}.
This change can be absorbed by the derivative
bounds $e^{C\nu\Pi}$ for the coframe and its
inverse following \eqref{e:angular-early}.

Thus in the order $A,B,\xi$ the coframe
$\mathrm G/F_j$ at $s_*$ is
$\pm b_j^{-1}e_A\dd\zeta+O(h^{1/2})$. At any
fixed label used from now until $s_f$ the
Fermi coframe solves
\[
            \partial_v\mathrm G=
                   \big(\diag(0,-1,0)+O(\chi)\big)\mathrm G
\]
by \eqref{e:return-flat} and \eqref{e:return-flat-gap}.
Since $\Pi\chi$ is exponentially small this proves
the first line of \eqref{e:stretch-transfer}.

On every late entering box,
\begin{equation}\label{e:stretch-entry}
              \mathrm G/F_j=\pm e_1\dd\zeta+O(h^{1/2}).
\end{equation}
This follows by inverting the rows in
\eqref{e:return-entry} and \eqref{e:return-rows}.
The lapse ratio to $N_0$ is $1+O(h^{1/2})$ by
the proof of \eqref{e:timing-lapse}, since the
variation is at most $h e^{C\nu\Pi_{\rm prev}}$
with $\Pi_{\rm prev}$ from the preceding step.
At $w_*$ the new $\bar\zeta$ column of the chart
is $\bar h^{3/2} E_2$ with
$|E_2^\zeta|=1+O(h^{1-2\rho_*})$ by
\eqref{e:central-curve-columns}. Compare its
length at $s_f$ by the two formulas, using
\eqref{e:stretch-entry} in the new box. This
proves the second line of \eqref{e:stretch-transfer}.

\smallskip\noindent\emph{A convergent component.}
The height in \eqref{e:central-add} has summable
relative errors. In fact by \eqref{e:height-phase-map},
$\cos\varphi_j=-\sigma_j\sech y_j$ and boundedness
of $y_j$ we have
\begin{equation}\label{e:stretch-height}
       b_j^2=\frac{\cosh y_{j+1}}{\cosh y_j}
                      (1+O(L_j^{-1/6})).
\end{equation}
Here $|\Re p_{2,j}|\le C h_{j-1}^{1/3}\le C L_j^{-1/6}$
by \eqref{e:axis-slope-gain} and \eqref{e:central-scale}.
Fix a late entry $j_0$ and put
\[
        r_j=\prod_{k=j_0+1}^j h_k^{3/2}.
\]
Consequently there is $A_0>0$ with
\begin{equation}\label{e:stretch-product}
       F_j\sqrt{\cosh y_j}/r_j=A_0(1+O(L_j^{-1/6})).
\end{equation}
The bound on the tail follows from
$L_{j+1}\asymp h_j^{-2}$.

Use the variations defining $J_0$ in the proof of
Theorem~\ref{t:central-collapse}, starting at
$j_0$. Let $X_j$ be their position matrix at
entry and $X(s)$ the matrix later in that step,
in the same labels. By the graph estimate and
the linearized bound in \eqref{e:central-beam},
\[
         \|X(s)\|\le C\|X_j\|,\qquad
        \dd\zeta\,X(s)=\dd\zeta\,X_j+O(h^2\|X_j\|).
\]

Put $B=\partial w_f/\partial\bar w$ as in that
proof of collapse. The change of chart gives
\[
 \begin{aligned}
     \bar h^{3/2}\|B^{-1}\|&\le C/h,\\
     \bar h^{3/2}\dd\bar\zeta\,B^{-1}
                       &=\pm\dd\zeta+O(h^{1/4}).
 \end{aligned}
\]
Indeed before scaling, the first two inverse
rows at $w_*$ are the real and imaginary parts
of $\bar\omega\,\dd P_1$ by the choice of
$Z,E_1,E_2$ in \eqref{e:return-second}. These
cost $O(1/h)$ by the proof of \eqref{e:axis-slope-gain}.
For the third use \eqref{e:central-project-length}
and $\dd y=\dd\beta+O(h^4)$. The error from
moving over the new box before the two scalings
is at most $\bar h e^{C\nu\Pi}$ by the derivative
bounds for the flow chart.

It follows from $X_{j+1}=B^{-1}X(s_f)$ that
$r_j\|X_j\|\le\prod_{j_0\le k<j}(C/h_k)=h_j^{-o(1)}$,
and after taking successive signs,
\begin{equation}\label{e:stretch-component}
       \pm r_j\dd\zeta\,X_j=l+O(h_j^{1/8})
\end{equation}
for a fixed form $l$. Indeed consecutive
differences are $O(h^{1/4}r_j\|X_j\|)$, summable
with the indicated tail, uniformly for late
$j_0$.

For the other component take mass $\mu=1$ in
proper time or $\mu=0$ for light and write
$p_j=|\pi_x(0)|$ on step $j$. At fixed
current time
\[
       (\pi\,\delta w)'=-\mu^2\delta(N^2/H),
       \qquad H=(|D\pi|^2+\mu^2N^2)^{1/2}.
\]
This follows by differentiating
$\pi w'-H=-\mu^2N^2/H$ and using Hamilton's
equations. Thus $\pi X=0$ for light. For unit
mass the following bound suffices.
The change of $\pi X$ throughout a step is
$O(h^8 p_j\|X_j\|)$. In fact the integrand
is bounded by
\[
          2|\delta N|+(N/H)^2|\delta H| .
\]
Apply \eqref{e:central-mass} to the first term.
For the second use $N/H=O(h^8)$ up to $s_*$
and $\int|\delta H|\le C p_j\|X_j\|$ by the
coefficient bounds of \eqref{e:central-beam-cost},
with an exponentially small factor on the last
interval by \eqref{e:central-beam-final}.
The pairing is unchanged by a change of labels.
Thus $\pi X$ has a finite limit $l_0$, with
error $O(h_j^6)$ by \eqref{e:affine-entry} and
$\|X_j\|\le h_j^{-3/2-o(1)}$. Moreover the error
at the starting point divided by $p_{j_0}$ tends
to zero for late starts.

Take $\mathfrak a=A_0 l$ and $\mathfrak b=l_0$,
putting $l_0=0$ for light. By \eqref{e:null-sign}
the two forms for unit mass are independent
since after scaling they are close up to sign
to $\dd\zeta,\dd x$ at the starting point.
Likewise $l$ is nonzero on the initial plane
$\ker\pi$ for light. The length formula preceding
\eqref{e:central-jacobi} reads
\[
       J_0^t J_0=X^t\mathrm G^t\mathrm G X+(\pi X)^2 .
\]
By \eqref{e:stretch-transfer}--\eqref{e:stretch-component}
we get \eqref{e:central-stretch} for $J_0$
throughout $s_*\le s\le s_f$ with coefficient
$\sech y_{j+1}=\sech Y_{j+1}+o(1)$. This includes
the maximum at $v_j$ by \eqref{e:timing-maximum}.

\smallskip\noindent\emph{The interval of approach.}
For the Bianchi II transition switch to the
clock $s$ of \eqref{e:flat-clock}, with its own
transported labels starting at the same entry.
Use $p,z,\alpha_*$ of \eqref{e:central-pulse-window},
and let $L=L_j$. In the whole ball used in that
proof up to $z=L/10$, from $s=0$,
\[
       k=\diag(-p\tanh z,p\tanh z,k_{33})+O(h^{7/5}),
                        \qquad k_{33}\le-1/2.
\]
Indeed \eqref{e:flat-error} applies and the
variation of $a,\theta$ costs $O(h^{3/2})$ and
$O(\sqrt h(L+\rho_j^{-1}))$, respectively.

Here $\rho_j$ is the lower bound used in
choosing the targets. At fixed labels
$\partial_s\mathrm G=k\mathrm G$. The diagonal
propagator and the true one cost $O(h^{-1/12})$
since $p s\le L/12$ and the integrated error
is $O(h^{2/5}L)$. In the variation of constants
formula the product of the two bounds on
complementary intervals still costs $O(h^{-1/12})$,
using $e^{p(s_2-s_1)}$ on each interval up to
a bounded factor. Thus \eqref{e:stretch-entry} gives
\begin{equation}\label{e:stretch-pulse}
       \mathrm G/F_j=\pm\sqrt{\cosh\alpha_*\,\sech z}\,
                                  e_1\dd\zeta+O(h^{1/4}).
\end{equation}

We check the variations in this clock. In the
original unscaled labels
\[
   |D|\le C h^2,\quad D_3^x\asymp h^2,\qquad
        |\partial^i D|\le C h^{2-i/2-\delta}\quad (i=1,2),
                      \qquad \delta=1/100 .
\]
Indeed the third row in scaled labels retains
its leading term by \eqref{e:flat-error}.
Its $\beta$ components cost $O(h^{15/4})$
by the initial bounds and the homogeneous column
equation, with bounded forward propagation by
the integrated third rate and transverse damping
in that proof. Use the interpolation there and
the cost $h^{-1/2}$ per unscaled derivative.
The lapse and two derivatives cost $O(h^{-4}N_0)$
by integration of \eqref{e:flat-clock} with
the same bounds on the derivatives of $k$.

Consequently $H\asymp h^2p_j$ and
$|\pi-\pi(0)|\le C h^{1/2-\delta} L p_j$ along
the ray, by integrating $|\pi'|\le
C h^{3/2-\delta}|\pi|+C\mu h^{-4}N_0$ and
using \eqref{e:affine-entry}. Hence
\[
    |H_{w\pi}|\le C h^{3/2-\delta},\qquad
    p_j|H_{\pi\pi}|\le C h^2,\qquad
              |H_{ww}|/p_j\le C h^{1-2\delta}.
\]
In the variables $(\delta w,h^{4\delta}\delta\pi/p_j)$
the linearized generator therefore has integral
norm $o(1)$. Using the position equation once
more yields
\[
        X(s)=X_j+O(h^{2/5}\|X_j\|).
\]
The estimate for the change of $\pi X$ holds
here as well by the same identity, since
$N_0/p_j\le h^{60}$ on late steps.

At entry the complex shear expansion gives
\[
       \sinh\alpha_*=1/|\sinh y_j|+O(\sqrt h\,\rho_j^{-2}).
\]
In fact it suffices to take the ratio of the
real and absolute imaginary parts of $P_0$ in
\eqref{e:return-entry}, using $|x(0)|\asymp1$.
Since $\cosh\alpha_*=O(j+1)$ we obtain
\[
    \frac{\cosh\alpha_*}{\cosh y_j}\sech z
                 =\sinh(p_j^{\rm obs} w_j)\sech Z+o(1)
\]
by $Z-z=O(h^{1/5}L)$ and $p u=2ps+O(hL)$
in the proof of \eqref{e:central-pulse-time}.
Now use \eqref{e:stretch-pulse} with
\eqref{e:stretch-product} and \eqref{e:stretch-component}.
The factor $O(j+1)$ is absorbed even in the
$O(L_j^{-1/6})$ error. This proves
\eqref{e:central-stretch} for $J_0$.

Finally, in the integral formula for $J=J_0 M$
in Section~\ref{s:central-collapse}, the tail
of $M$ from step $j$ costs at most
$C\|X_j^{-1}\|^2/p_j$ using the full position
matrix. This decreases at least geometrically,
indeed by a factor $O(h_jh_{j+1})$ or less
at each step. Thus we may multiply the forms
on the right by the limiting matrix, with
$o(1)$ absolute error even at the maxima of
the coefficient in \eqref{e:central-stretch}.
The limiting matrix is invertible for the fields
in \eqref{e:central-optimal}. This proves the theorem.
\end{proof}
\subsection{A single separation measures the amplitudes}
\label{s:length-record}

There is also a waveform for the length during
the spatially varying part of a return. Even
without the direction of separation or a curvature
measurement it determines the amplitude of
the wave.

\begin{theorem}\label{t:length-record}
In Theorem~\ref{t:central-stretch} fix a combination
of the Jacobi fields outside $\ker\mathfrak a$
and let $g(u)$ be its squared length. From any
tail of $g$ in affine time one can recover the
successive $a_j$, the times $v_j$ and the phase
pairs $(Y_j,Y_{j+1})$ up to $o(1)$ and a shift of
the numbering. Each pair is determined up to a
common change of sign. For \eqref{e:central-optimal}
at least one member of any initial basis suffices.
For a finite alphabet one
recovers every sufficiently late letter.
\end{theorem}

The recovery applies also to the bounded
prescriptions in Theorem~\ref{t:central-rapidity}.
Indeed the construction of the forms and the
estimate at $v_j$ use only boundedness of the
signed parameter and the choice of incident
side, as does the argument below.

\smallskip\noindent\emph{Lengths in the translated wave.}
For two real numbers $y,\bar y$ solve the
equation in \eqref{e:profile-translation} with
$f(0)=\bar y-y$, $f'(0)=0$. Define
\begin{equation}\label{e:length-shape}
 \begin{aligned}
  D(t)&=(\cosh y\cosh t-\sinh t)\cosh f(t)
                                  +\sinh y\sinh f(t),\\
  \Psi(t)&=\tfrac12\int_0^t z(f'(z)^2+\cosh^2 f(z))\,\dd z,\\
  I(t)&=\frac1{\cosh\bar y}\int_0^t D(z)e^{\Psi(z)}\,\dd z,
        & G_{y,\bar y}(I(t))&=\frac1{D(t)} .
 \end{aligned}
\end{equation}
Here $D(0)=\cosh\bar y$ and $D>0$ since
$\cosh y\cosh t-\sinh t\ge|\sinh y|$ with the
left side positive. Since $\Psi(t)\ge t^2/4$
and $f$ is bounded, $I$ increases onto $[0,\infty)$.

Put $a=2c$ as in \eqref{e:profile-translation}
and use $\widehat h,\widehat L$ of
Theorem~\ref{t:central-timing}. Then with
\[
       R=\frac{4a\widehat L_j\widehat h_{j+1}^3}
                  {7c\,\sech(Y_{j+1}-Y_j)} e^{v_j-u}
\]
we have, uniformly on fixed compact intervals
of positive $R$,
\begin{equation}\label{e:length-wave}
     J^t J=\mathfrak b^2+
                 G_{Y_j,Y_{j+1}}(R)\mathfrak a^2+o(1).
\end{equation}
Every such interval lies within bounded distance
in $u$ from $u_j$, and conversely any bounded
interval about $u_j$ stays in such a compact set.

To see this take a subsequence with
$(Y_j,Y_{j+1})\to(y,\bar y)$, $\sigma_j=\sigma$
and $\iota_j=\iota$. Use $t=aT$ and the incident
characteristic $X=-\sigma T$ of the last fit.
By \eqref{e:wave-height} at $x=-t$ the Ernst
height there satisfies
\begin{equation}\label{e:length-height}
                     e^{\widehat P}\longrightarrow D(t)/\cosh y .
\end{equation}

For $t$ in compact positive intervals, apply
\eqref{e:stretch-metric} at the corresponding
harmonic time on the ray. We still have
$Q=O(h^{-1})$, by integrating the Ernst equations
from the end near $s_*$ with bounded height
and currents. The displacement from the fitted
characteristic is exponentially small by the
proof of \eqref{e:force-transfer}, absorbed
by the coframe bounds in \eqref{e:angular-early}.
Thus as at $s_*$ we have
\[
       F_j^{-2}\mathrm G^t\mathrm G=
             e^{-\widehat P}\dd\zeta^2+O(h^{1/4})
\]
with $\widehat P$ evaluated on the characteristic.
By \eqref{e:stretch-product}, \eqref{e:stretch-component}
and the same variation estimates this gives the
coefficient $1/D(t)$ of $\mathfrak a^2$ in
the limiting Gram matrix.

For the time change, $k_0$ in \eqref{e:force-length}
converges to
\[
                  1+tD'(t)/D(t)+t\Psi'(t).
\]
Indeed the first component of the physical
current on the characteristic is $1+t(\log D)'$.
Subtracting one from this component gives a
pair of squared norm $t^2(f'^2+\cosh^2 f)$
by the Ernst equations and the metric in
\eqref{e:profile-translation}. Hence the density
comparison of \eqref{e:timing-tail} gives
\[
     e^{-u}\sim \frac{\alpha\mathcal N^2}p
                 \frac h{a L} I(t)
\]
in the notation there. Explicitly, relative to
the density with $k_0=1$ the factor at $t$ is
the exponential of the integral of $k_0-1$
from the terminal $t_b$ to $t$ in $\dd t/t$.
It tends to $D(t)e^{\Psi(t)}/D(0)$, using
\eqref{e:amplitude-cone} at the lower end and
$t_b\to0$. The remaining length at that end is
negligible by \eqref{e:affine-switch}.
Divide by \eqref{e:timing-maximum} and use
$c_j\sim c\,\sech(Y_{j+1}-Y_j)$ to obtain
$R\to I(t)$. All these comparisons are uniform
on fixed compact positive intervals, and the
limit is strictly increasing. The marks $u_j$
lie in such an interval of $t$ by
Theorem~\ref{t:central-force}. This proves
\eqref{e:length-wave} and both interval assertions
by compactness.

\begin{proof}[Proof of Theorem~\ref{t:length-record}]
\emph{Identifying the shape.}
Consider any function of the form
\begin{equation}\label{e:length-fit}
      m(r)=b+d\,G_{y,\bar y}(\ell r),\qquad
      d,\ell>0,\quad b\ge0,\quad
      A=\tfrac2\pi\log\cosh(\bar y-y)\in J .
\end{equation}
On any open subinterval of $r>0$ it determines
all its parameters up to changing the signs
of $y,\bar y$ together.

Indeed the functions are real analytic for
$r>0$, so it suffices to prove uniqueness using
the whole positive axis. Put $\epsilon=1$ for
$y\ne0$ and $\epsilon=-1$ for $y=0$. For a
constant $C_y>0$ we have
\[
       D(t)=C_y e^{\epsilon t}\cosh f(t)
                             \big(1+O(e^{-t})\big)
\]
also through one derivative of the relative error.
Thus $\epsilon$ is determined by whether $m$
has finite limit or tends to infinity. Let $b_0$
be this limit in the first case and zero in the
second. We claim
\begin{equation}\label{e:length-recover}
  A=\limsup_{x\to\infty}x
    \left|\frac{\dd}{\dd x}
          \log |m(e^{x^2/4})-b_0|+\epsilon\right| .
\end{equation}

By \eqref{e:record-connection} with its error
bound,
\[
 \begin{aligned}
    f'^2+f^2&=2A/t+O(t^{-2}),\\
    (\log I')'&=t/2+A+\epsilon+O(1/t).
 \end{aligned}
\]
It follows that $I'/I=t/2+A+\epsilon+O(1/t)$.
For example, differentiate $I'/(t/2+A+\epsilon)$
at large $t$ to get $I'(1+O(t^{-2}))$.
Integration gives a relative $O(t^{-2})$ error
since the part below $t/2$ is exponentially small.
For $I(t)=\ell e^{x^2/4}$ we therefore have
\[
         x=t+2(A+\epsilon)+O(t^{-1}\log t),\qquad
                    \dd t/\dd x=1+O(t^{-2}\log t).
\]
The expression inside the absolute value in
\eqref{e:length-recover} is consequently
$-f f'+o(1/t)$. The angle of $f-i f'$ has
derivative $1+O(1/t)$ by the differential
equation. Hence $\limsup t|ff'|=A$, as claimed.
The same large $t$ formulas show that $m$
cannot be a quadratic polynomial on any interval.
It is nonconstant, with at most subpower growth
at infinity.

Suppose two sets of parameters give the same
function. They have the same $A,\epsilon$, so
the functions $f$ agree up to sign and $\Psi$
is the same. With $I_i(t_i)=\ell_i r$ we have
$t_2-t_1\to0$ as $r\to\infty$ by the expansion
for $x$. If $y=0$, then $|\bar y|$ is already
known and both functions $D$ agree. Comparison
at infinity gives the same $d$, comparison at
zero the same $b$, and differentiation at zero
the same $\ell$ since $D'(0)=-\cosh(\bar y-y)$.

For $y\ne0$ we know $b=b_0$. Set
$P_i(t)=D_i(t)/D_i(0)$. We have
\[
     P_i(t_i)=\frac{m(0)-b}{m(r)-b},\qquad
     P_i(t)\sim\frac{\cosh y_i-1}{2\cosh\bar y_i}e^t .
\]
Thus the two leading coefficients agree.
In fact $\log(P_1(t)/P_2(t))=O(e^{-t})$
because $\cosh f$ is common. Since
$(\log P_2)'\to1$, $t_2-t_1=O(e^{-t_1})$.
Now $I_1(t)/I_2(t)\to1$ by integration of
$P_i e^\Psi$, and $I_2'/I_2=O(t)$ gives
$\ell_1=\ell_2$. Differentiating $P_i(t_i)$
at $r=0$ gives $-\ell_i\cosh(\bar y_i-y_i)/\cosh\bar y_i$.
This determines $|\bar y|$, and the common
leading coefficient gives $|y|$. Together with
$|\bar y-y|$ they determine the pair up to
simultaneous reversal. Evaluation at zero now
also fixes $d$.

\smallskip\noindent\emph{Locating the observations by length.}
When the tide is small the separation vector
is almost affine over a fixed factor in remaining
time, so its squared norm is nearly quadratic.
For the given record put
\[
   D_0(u)=
   \frac{\inf_{\deg P\le2}\|g(u-\log r)-P(r)\|_{C[1,2]}}
        {1+\|g(u-\log r)\|_{C[1,2]}} .
\]

At the times $u_j$ this stays bounded below
by a positive constant. Indeed each subsequence
admits a further limit of the squared length
on this interval of the form \eqref{e:length-fit}
by \eqref{e:length-wave}. Here $d>0$ by the
choice of the field. Conversely for every
fixed threshold $d_0>0$, any sufficiently late
$u$ with $D_0(u)\ge d_0$ lies within bounded
distance of some $u_j$. To see this, in a
parallel frame the second derivative of the
field with respect to $r$ costs at most
\[
       \sup_{1\le r\le 2}(\Delta^2\mathcal T)(u-\log r)
                   \,\|g(u-\log r)\|_{C[1,2]}^{1/2}.
\]
Linear interpolation of the vector and squaring
give a bound on $D_0(u)$ by a constant times the
tidal supremum. Apply Theorem~\ref{t:central-force}
and the interval comparison above.

A threshold can be obtained from the record itself.
Take half of
\[
              \liminf_{U\to\infty}
                      \sup_{U\le u\le e^U}D_0(u).
\]
This is positive by \eqref{e:peak-spacing}, since
every such late interval contains a mark $u_j$.
It gives a detection on every late return.
Indeed with $U=u_j/4$ the interval includes only
the $j$th group and is arbitrarily far from the
two adjacent ones, again by \eqref{e:peak-spacing}.
Group the detections by joining those at distance
less than the square root of the earlier time.
Eventually there is exactly one resulting group
per return.

Choose any detection in each group and fit
\eqref{e:length-fit} on $1\le r\le2$ in the
uniform norm. One may take the least integer
$n\ge1$ for which the minimum errors with
\[
       b,|y|,|\bar y|\le n,\qquad n^{-1}\le d,\ell\le n
\]
tend to zero. Such a bound exists by
\eqref{e:length-wave}, boundedness of the phases
and the interval comparison, using the prescribed
increments up to $o(1)$ to keep $A$ in $J$.
Every minimizing choice therefore recovers the
phase pair up to simultaneous reversal, $A=a_j+o(1)$
and the value $\ell$ of $R$ at the chosen
detection, all with errors tending to zero.
Otherwise a subsequence with distinct limits
for the fitted and true parameters would
contradict uniqueness. In the definition of $R$
we may use the detections in place of $u_j$
to compute the scales $\widehat h_j,\widehat L_j$.
Solving for $v_j$ thus recovers this time to
$o(1)$ as well.
The use of \eqref{e:length-recover} was only for
this uniqueness. The measurement uses lengths
on bounded intervals of logarithmic time
without differentiation. Rounding proves the
last assertion.
\end{proof}
\subsection{The direction of separation}
\label{s:oriented-record}

In a parallel frame the separation traces a curve.
Its turning measures the amplitude directly. The
sense in which it turns also relates the signs
of the phases across successive returns, even
when an intervening phase is zero.

\begin{theorem}\label{t:oriented-record}
In Theorem~\ref{t:length-record} let $\mathbf z(u)$
be the chosen Jacobi field in a parallel orthonormal
frame. Take one detection $U_j$ per group as in
that theorem. For every fixed $L>0$ the curve is
regular on $[U_j-L,U_j]$ for all sufficiently large
$j$. Its total curvature satisfies
\begin{equation}\label{e:oriented-turning}
 \begin{gathered}
    \mathcal K_j(L)=\int_{U_j-L}^{U_j}
       \left|\frac{\dd}{\dd u}
           \frac{\mathbf z'(u)}{|\mathbf z'(u)|}\right|\,\dd u ,
       \\
    \limsup_{j\to\infty}
      \left|\mathcal K_j(L)-
          \frac{4\sqrt{10}}{\pi}\sqrt{a_j}\,L^{1/4}\right|
                   \le C\qquad(L\ge1).
 \end{gathered}
\end{equation}
For light, with the screen oriented, the record
$\mathbf z(u)$ determines the signed $Y_j$ up to $o(1)$
and a shift of the numbering. For timelike observers
this holds up to one common sign for the entire
sequence if the combination is also outside
$\ker\mathfrak b$.
\end{theorem}

Thus for a finite alphabet one can read the
letters by total curvature on sufficiently long
intervals of fixed logarithmic length. For the
fields of \eqref{e:central-optimal}, the recovery
of the signs excludes at most two hyperplanes
of initial directions.

\begin{proof}
\emph{Transport in the rest space.}
Orient the rest space by placing the unit tangent
first in the spacetime orientation. For a null
tangent proportional to $n+w$ with spatial unit
direction $w$, place $n,w$ first, in this order.
Thus in the entering axes the screen transverse
to $\sigma e_3$ has the orientation of $e_1,e_2$
with sign $\iota\sigma$.

Write the tangent direction as $n+w$ also in
the timelike case and put $\rho=\sqrt{1-|w|^2}$.
Along the ray let
\[
       C_{ij}=\g(\nabla e_j,e_i),\qquad
       b_i=\g(\nabla n,e_i)
\]
be the connection forms evaluated on the curve.
The connection matrix in the rest space is
\begin{equation}\label{e:oriented-boost}
             C+\frac{b w^t-w b^t}{1+\rho}.
\end{equation}
Indeed for $\rho>0$ use the boosted basis
$E_i=e_i+w_i(n+K)/(1+\rho)$ with
$K=(n+w)/\rho$. Differentiation using
$\nabla K=0$ gives \eqref{e:oriented-boost}
in the convention $\g(\nabla E_j,E_i)$.
For light the same matrix makes $w$ parallel
by the geodesic equation and induces the screen
connection on $w^\perp$. In fact on a spatial
representative $v\perp w$ the correction subtracts
$w(b\cdot v)$ from its spatial derivative, removing
$(b\cdot v)(n+w)$ from its spacetime derivative.

Take a subsequence as in \eqref{e:wave-height}
and Theorem~\ref{t:wave-geometry}. Use the
parameter $r=e^{U_j-u}$ and pass to a limit
$\ell>0$ of $R$ in \eqref{e:length-wave} at $U_j$.
Thus $I(t)=\ell r$ in the limit. On compact
positive intervals of $r$ the limiting curve,
in suitable constant oriented axes, is
\begin{equation}\label{e:oriented-curve}
     z(r)=c_*D(t)^{-1/2}e^{i\theta(t)},\qquad
     \mathbf z_{\rm lim}=(\Re z,\Im z,\mathfrak b)
\end{equation}
with the last component omitted for light.
Here $|c_*|=|\mathfrak a|$ and the forms are
evaluated on the chosen combination. Put
\[
       B=\cosh y\cosh t-\sinh t,\qquad
       p=\sinh y/B,\quad v=B'/B,\qquad
       F=\cosh f,\quad g=\sinh f .
\]
We use $t$ derivatives for these functions and
for the angle, which satisfies
\begin{equation}\label{e:oriented-angle}
            2\theta'=g+\frac{p-v f'}{F+pg}.
\end{equation}

To see the direction in \eqref{e:oriented-curve},
use the position variations $X$ of
Section~\ref{s:central-collapse}, in proper time
for unit mass. Their components in the boosted
frame are
\[
                \mathrm G X+\frac{w\,\pi X}{1+\rho}
\]
since $w^t\mathrm G X=\rho\pi X$. For light
$\pi X=0$. In the triangular axes the first
term has only its first row to leading order.
Indeed the calculation of \eqref{e:length-wave}
uses $W^{-t}=E L^{-t}$ up to exponentially
small errors, and the second row of the triangular
$E$ and the two entries of $d_1 L^{-t}\dd y$
are given after \eqref{e:stretch-metric}.
Hence by \eqref{e:stretch-product} and
\eqref{e:stretch-component} this term is
$\pm D^{-1/2}e_1\mathfrak a+o(1)$, with one
sign on each interval. The other term tends
to $\sigma e_3\mathfrak b$ by the convergence
of $\pi X$ there. The limiting multiplier in
$J=J_0 M$ at the end of the proof of
Theorem~\ref{t:central-stretch} gives the same
formulas for general Jacobi fields.

For the rotation, compare \eqref{e:oriented-boost}
first in the moving axes with the fitted connection
on the characteristic at the same harmonic time.
The errors are exponentially small by the comparison
in \eqref{e:force-transfer}. Indeed $w-\sigma e_3$
and $\rho$ are exponentially small, and the
connection uses just the frame brackets, lapse
gradient, velocity and frame rotation. In the
fit $b$ is longitudinal and $C$ has only the
transverse block. Apply the same rotation to
triangular axes on both curves. In $\tau$ the
screen rate is then $\Im A/2$ by
\eqref{e:force-screen}, with $A$ the physical
null current there. Since $\dd\tau=-\dd t/t$
and $\Im A=\sigma t e^{\widehat P}\widehat Q'$
on the characteristic, the oriented angle obeys
$2\theta'=-\iota e^{\widehat P}\widehat Q'$ in
the limit. The $12$ entry of \eqref{e:wave-matrix}
at $x=-t$ gives
\[
       \widehat Q=-\iota\,
          \frac{\sinh y\sinh t\,F+g}{D}.
\]
Differentiating gives \eqref{e:oriented-angle}.
Here the third axis in \eqref{e:oriented-curve}
is the limiting direction $\sigma e_3$.

Convergence in parallel axes holds in $C^2(r)$
after taking a subsequence of the initial rotations.
Indeed $r$ is affine and the matrix coefficient
of the Jacobi equation converges uniformly on
each such interval. In \eqref{e:force-transfer}
keep the matrix before taking its norm, using
the columns $S_i$ preceding \eqref{e:affine-incident}.
Dividing by $f_{-\sigma}^2$ gives convergence
in area units to the screen matrix
of \eqref{e:force-screen} with an extra zero row
and column for unit mass. The factor converting
this matrix to $r$ units is $\mathcal R_h^2/r^2$,
which converges by the proof of \eqref{e:force-model}.
Thus the second derivatives converge as well.

\smallskip\noindent\emph{Total turning.}
We have $p^2+v^2=1$. From \eqref{e:oriented-angle},
\begin{equation}\label{e:oriented-tangent}
    2z_t/z=e^{i\psi}(F+i f'),\qquad
    e^{i\psi}=\frac{-v+i(g+pF)}{F+pg},\qquad
    \psi'=2\theta'-g .
\end{equation}
The last identity follows from $v'=p^2$ and
$p'=-vp$. In particular $z_t$ never vanishes.
Using the equation for $f$ gives
\[
       (\arg z_t)'=3\theta'-2g-
                        \frac{F f'}{t(F^2+f'^2)} .
\]
Put $t_0=\log\coth(|y|/2)$, with $t_0=\infty$
at $y=0$. Then $v=\tanh(t-t_0)$,
$|p|=\sech(t-t_0)$. Uniformly for $t\ge1$,
\[
       (\arg z_t)'=
       -\tfrac12\big(f+3\sgn(t-t_0) f'\big)
                  +O(t^{-3/2}+\sech(t-t_0)).
\]
By \eqref{e:record-connection}, writing
$A_0=(2/\pi)\log\cosh(\bar y-y)$, we have
$|f-i f'|^2=2A_0/t+O(t^{-2})$. The argument
$\alpha=\arg(f-i f')$ has derivative $1+O(1/t)$.
On each side of $t_0$ the leading term is thus
$\sqrt{5A_0/t}\cos(\alpha+\alpha_\pm)$ with a
constant phase shift, up to an integrable error.
Replacing $|\cos(\alpha+\alpha_\pm)|$ by its
mean $2/\pi$ costs $O(1)$ on
integration, by using the bounded primitive
of the difference and the argument derivative
estimate. Thus the total turning up to $t$ is
$4\sqrt{5 A_0 t}/\pi+O(1)$. The signed turn
stays bounded by the same argument with mean
zero. Both estimates are uniform even as $y\to0$.

Since $\log I(t)=t^2/4+O(t)$ uniformly by
\eqref{e:length-shape}, the interval in
\eqref{e:oriented-turning} runs between bounded
$t$ and $2\sqrt L+O(1)$ in the limit. Apply the
$C^2$ convergence for each fixed $L$, using
$a_j\to A_0$ on the subsequence. This proves
\eqref{e:oriented-turning} and regularity.

\smallskip\noindent\emph{Recovering the signs.}
Every open arc of the limiting curve spans its
affine plane. Otherwise analyticity would put
the whole curve on a line, contrary to its
unbounded turning. For timelike observers the
perpendicular from the origin to this plane
thus selects the normal with sign $\sgn\mathfrak b$
relative to \eqref{e:oriented-curve}. This sign
is fixed for all steps. Subtract the foot and
orient the plane by this normal. The resulting
complex curve is $z$ up to rotation, with
conjugation if $\mathfrak b<0$.

In fact any open arc with its parameter $r$
determines both signed phases in this orientation.
Set $d=\bar y-y$, $q=\sech\bar y+i\tanh\bar y$.
For $z$ as in \eqref{e:oriented-curve} one has
at $r=0$
\begin{equation}\label{e:oriented-read}
  \frac{z_r}{z}=\frac{\ell}2\cosh d\,q,\qquad
       i q\left(\frac{z z_{rr}}{3z_r^2}-1\right)=\tanh d .
\end{equation}
Indeed $e^{i\psi(0)}=q$, $f''(0)=-\sinh d\cosh d/2$
and $I''(0)=-\cosh d/\cosh\bar y$. Substitution
in \eqref{e:oriented-tangent} gives
$z_{rr}/z_r=3\ell(\cosh d\,q-i\sinh d)/2$.
Thus the phase of the first ratio gives $q$,
whose square is the limiting phase of $\II$ at
$v_j$ by \eqref{e:central-rapidity}. The second
formula recovers $d$. Conjugation reverses both
signs.

These evaluations prove uniqueness by analyticity.
As in the proof of Theorem~\ref{t:length-record}
one fits on $1\le r\le2$ in the uniform norm,
including rotations and, for unit mass, a
positive distance of the plane from zero in
$[1/n,n]$. Use the bounds there on
$|c_*|^2,\ell,|y|,|\bar y|$. A fixed compact
range with vanishing fit error exists by
\eqref{e:oriented-curve}. Uniqueness of the
signed pair on every limiting arc proves the
claimed recovery.
\end{proof}
\subsection{The spacetime in units of the remaining time}
\label{s:plane-waves}

Take the remaining affine time at an observation
as the unit of length. For unit timelike observers
this is the time left on their own clock.
At a large tidal peak this unit is much smaller
than the length unit of Theorem~\ref{t:wave-geometry}.
The observer traverses a finite part of the wave
in one new unit of time. We will see the Penrose
limit of the wave on this scale, also for
timelike observers.

For a null geodesic the tidal matrix in a
parallel screen gives the profile of the Penrose
limit up to sign \cite{BBOP}. For singularities
of power law type Blau et al.~\cite{BBOP2}
found conditions under which the leading profile
is proportional to the inverse square of the
remaining affine time. In the examples here
the inverse square is the sharp upper order.
After rescaling, every limiting profile is
regular at the time corresponding to the
singularity.

Use the bounded prescriptions of
Theorem~\ref{t:central-rapidity}. For $b>0$
set $r=\Delta/b$ and let
\[
       Q_b(r)=b^2 R(\,\cdot\,,\dot\gamma)\dot\gamma
              \big|_{\Delta=br}
\]
in a parallel rest frame or screen, using the
original affine parameter for the dots.
For a limiting pair $(y,\bar y)$ take the
null ray of \eqref{e:wave-metric} with $x=-t$
as in \eqref{e:wave-height}. Let $Q_{y,\bar y}$
be its two dimensional tidal matrix in a parallel
screen in the affine parameter $I(t)$ of
\eqref{e:length-shape}. This is affine since
the quotient conformal factor on the ray is
proportional to $I'(t)$.

\begin{theorem}\label{t:plane-waves}
As $b\downarrow0$ the matrices $Q_b$ are
precompact in $C^0_{\rm loc}(0,\infty)$.
Up to constant orthogonal changes of frame
their limits are zero and
\begin{equation}\label{e:plane-profiles}
          Q(r)=\ell^2 Q_{y,\bar y}(\ell r),
                    \qquad 0<\ell<\infty ,
\end{equation}
with a zero row and column appended in the
timelike case. Here $(y,\bar y)$ runs over
all limit points of $(Y_j,Y_{j+1})$.

With the two dimensional block in
\eqref{e:plane-profiles} form the metrics
\begin{equation}\label{e:plane-metric}
      2\,\dd r\,\dd V+|\dd z|^2-
           \big(\mu^2+z^t Q(r)z\big)\,\dd r^2 ,
\end{equation}
taking $\mu=1$ for unit mass and $\mu=0$ for light.
These are nonflat vacuum plane waves with
geodesically complete analytic extensions to
$r\in\RR$. At either end of the extension
\begin{equation}\label{e:plane-infinity}
        \lim_{|r|\to\infty}2r^2\sqrt{\log|r|}\,
                                    \|Q(r)\|=1
\end{equation}
in operator norm. Their local homothety classes, even
with the geodesic and the origin of $r$ omitted,
are in one to one correspondence with the pairs
$(y,\bar y)$ modulo simultaneous reversal.
\end{theorem}

Thus the two parameter family in
Theorem~\ref{t:wave-pairs} survives the passage
to plane waves. The change in scale also
preserves enough of the geometry to identify
a preferred cross section $r=0$ intrinsically
in the complete wave.

\begin{proof}
\emph{The possible times.}
If $-\log b$ goes to infinite distance from
the set of marks $\{u_j\}$, then $Q_b\to0$
on compact positive intervals. Indeed by
Theorem~\ref{t:central-force} a fixed lower
bound for $\Delta^2\mathcal T$ puts $T$ in a
compact positive interval, hence $u$ within
bounded distance of a mark by the proof of
\eqref{e:length-wave}. Such gaps exist by
Theorem~\ref{t:central-clock}.

Otherwise extract a subsequence with
$-\log b=u_j+O(1)$ and limiting pair $(y,\bar y)$.
Take a further subsequence so the limit of
Theorem~\ref{t:wave-geometry} exists and $R$
in \eqref{e:length-wave} at $\Delta=b$ tends
to $\ell>0$. Then $I(t)=\ell r$ in the limit.
All $\ell>0$ are attained by multiplying $b$
by constants. Also
\[
       h_j^2\log(1/b)\to 2\mathscr A,\qquad
                \epsilon=b/\lambda_{h_j}\to0 .
\]
In the charts of Theorem~\ref{t:wave-geometry}
write $G=\lambda_{h_j}^{-2}\g$, and $\Gamma(r)$
for the observer. The convergence of the curve
in $r$ is in $C^1$ on each such interval.
Indeed it holds in $T$, and the change of
parameter converges with its derivative by
the affine density calculation in
\eqref{e:length-wave}. Higher derivatives follow
by the geodesic equation.

\smallskip\noindent\emph{The parallel screen.}
Use a parallel frame $K=\Gamma',N,E_1,E_2$
for $G$ with
\[
     G(K,K)=-\mu^2\epsilon^2,\qquad
     G(K,N)=1,\qquad G(N,N)=0 ,
\]
and an orthonormal pair perpendicular to $K,N$.
It can be chosen convergent, by first choosing
$N$ at $r=1$ on a null direction transverse to
the limiting ray. Thus $G(R(E_j,K)K,E_i)$
converges to \eqref{e:plane-profiles}.
For $\mu=1$ complete the rest frame with
$K/\epsilon+\epsilon N$. In curvature entries
one can replace this vector by $\epsilon N$
by skew symmetry. This gives precisely the
assertion for $Q_b$, since the two factors of
$K$ account for $b^2$ and orthonormal frame
components of this endomorphism are unchanged
by constant metric rescaling.

\smallskip\noindent\emph{Extension of the profile.}
Take $\ell=1$ by an affine change, absorbing
the constant in $\dd r^2$ by a shear of $V$.
In a parallel screen along the incident ray
consider the two Jacobi fields induced by
$\partial_Y,\partial_Z$ in the wave metric.
In complex coordinates they are
\begin{equation}\label{e:plane-pair}
    Z_1=e^{-p/2}e^{i\theta},\qquad
        Z_2=(A\pm iT e^p)Z_1,\qquad
              \det(Z_1,Z_2)=\pm t/a .
\end{equation}
Here $\theta$ is the angle of
\eqref{e:oriented-angle}, using its orientation
and a constant rotation. Indeed the first
field is along the first triangular axis and
the other components follow from
\eqref{e:wave-metric}.

The even solution $f$ extends analytically over
the whole real line. The functions in
\eqref{e:plane-pair} do also, using signed $T$
and \eqref{e:wave-potential}. The function $I$
is a real analytic diffeomorphism of $\RR$
onto itself. Indeed
\[
     I'(t)=\exp\big(t^2/4+O(1+|t|)\big)
\]
by \eqref{e:record-connection}, the boundedness
of $f$ and $|\log D(t)|\le C+|t|$.
In two dimensions the symmetric trace free
matrix $Q_{y,\bar y}$ acts on $\zeta\in\mathbb C$ by
\[
          \zeta\longmapsto
            -\frac{Z_1''(r)}{\overline{Z_1(r)}}\bar\zeta ,
                       \qquad r=I(t) .
\]
This proves analyticity for all real $r$,
and the Jacobi equation continues to hold for
both fields. At $r=0$ the coefficient is nonzero
by \eqref{e:oriented-read}. The extended plane
wave is complete. Along any geodesic $r$ is
affine, the transverse equation is linear with
smooth coefficients and the last equation gives
$V$ by integration.

For \eqref{e:plane-infinity} put
$H=2\partial_t Z_1/Z_1$. By
\eqref{e:oriented-tangent} and
\eqref{e:record-connection}, $|H|\to1$ and
$\partial_t H$ stays bounded. Moreover
$(\log I')'=t/2+O(1)$, so $I/I'\sim2/t$
by comparison with the derivative of $2I'/t$.
Thus
\[
   r^2\|Q(r)\|=\left(\frac{I}{I'}\right)^2
    \left|\tfrac12\partial_t H+\tfrac14 H^2
                          -\tfrac12 H(\log I')'\right|
       \sim |t|^{-1}.
\]
Since $\log|I(t)|\sim t^2/4$, this is the
claimed formula. Its coefficient is unchanged
by affine scaling.

\smallskip\noindent\emph{Recognizing the wave.}
A homothety of germs of nonflat plane waves
here identifies their profiles up to an affine
change of $r$ and a constant orthogonal change
of screen. Indeed $\partial_V$ is parallel and
where $Q$ is nonzero it spans the common kernel
of the curvature endomorphisms since $Q$ is
invertible. Thus $\dd r$ is preserved up to
a constant. The classes of $\partial_{z_i}$
in the screen of $\partial_V$ are parallel in
every direction, and contraction with two
vectors of unit $r$ component gives $Q$ on
that screen.

Suppose then that two profiles agree on an
interval after such a change, including the
square of the affine slope. They agree on
the entire real line. The two pairs of fields
\eqref{e:plane-pair} now solve the same Jacobi
equation. Each satisfies
\[
     |Z_i(r)|\le |r|^{o(1)},\qquad
     |Z_i'(r)|\le |r|^{-1+o(1)}
                        \qquad (|r|\to\infty).
\]
In fact the fields and their $t$ derivatives
cost at most $e^{C(1+|t|)}$ by
\eqref{e:wave-potential} and
\eqref{e:oriented-angle}, since the Ernst map
has bounded speed on the characteristic.
Use the estimate of $I'$ above.

All mutual Wronskians are therefore zero,
being constant and tending to zero. The
Wronskian is symplectic on the four dimensional
space of solutions, so the two pairs span the
same plane. Its determinant of evaluation, up
to a constant factor, recovers $t$ by
\eqref{e:plane-pair}. In particular it singles
out $r=0$. If the affine change is now
$r_2=\alpha r_1$, we have $I_2(c t)=\alpha I_1(t)$
for some nonzero $c$. Since $I_i'(0)=1$ and
$I_i''(0)<0$, we get $\alpha=c>0$.

In this plane of solutions $\RR Z_1$ is
distinguished by decay as $r\to-\infty$.
Indeed $D(t)\gtrsim e^{-t}$ there, and no
independent solution in the plane can decay
by the determinant formula. Thus the phase
of the first ratio and the second identity
in \eqref{e:oriented-read} give the
same signed pair in an oriented comparison.
A reflection reverses both signs.

Conversely \eqref{e:oriented-angle} and the
formula for $Q_{y,\bar y}$ show that simultaneous
reversal gives the reflected profile. All the
changes of scale in \eqref{e:plane-profiles}
are realized by inverse scalings of $r,V$.
This proves the classification.
\end{proof}
\subsection{All scales of the observer's clock}
\label{s:observer-limits}

The magnification that produces \eqref{e:plane-metric}
can be performed in the original spacetime.
This works even in the long gaps between the waves,
including the times when the scalar curvature
invariants grow most rapidly.

\begin{theorem}\label{t:observer-limits}
For the observers of Theorem~\ref{t:plane-waves}
and every sequence $b\downarrow0$ there is
a subsequence with embeddings on which $b^{-2}\g$
converges in $C^2$ on compact subsets of
$(0,\infty)\times\RR\times\RR^2$. The actual
geodesic is $V=0,z=0$ with $r=\Delta/b$.
The limits so obtained are precisely
\eqref{e:plane-metric} with the profiles of
Theorem~\ref{t:plane-waves}, including $Q=0$.

For both timelike and null observers these
exhaust the germs of $C^2$ limits along the
parametrized geodesic, up to local isometry.
\end{theorem}

\begin{proof}
The construction uses Fermi coordinates as in
the Penrose limit \cite{BFW}. There are two
points to check here. We need neighbourhoods
of a definite size in the magnified metric
even during the change of axes. Also, the
tidal matrices between two waves are controlled
in the uniform norm. A change of transverse
coordinates will give convergence of two
derivatives of the metric using this control.

\smallskip\noindent\emph{Size of the available neighbourhoods.}
Work on a fixed compact interval of $r>0$
containing $1$ in its interior. In a harmonic
clock $t$ of the construction put
\[
     E=H_t/N_t,\qquad d=\Delta H_t/N_t^2,\qquad
           \mathcal E=E|_{r=1},\qquad \rho=\mathcal E^{-1}.
\]
Here $E$ is the energy in the normal frame
and $|\dd t/\dd r|=d/r$. We give the bounds
used below. In these bounds a small power means
at most $C\mathcal E^{C_0\delta_0}$, where
$\delta_0>0$ can be fixed sufficiently small
in choosing the losses of the construction.
The exponent constant $C_0$ is independent of
$\delta_0$ and of the compact interval. Finite
products cost small powers.

After passing to a subsequence we can use
a single harmonic clock on the interval.
We have $\mathcal E\to\infty$, and
\begin{equation}\label{e:observer-cost}
 \begin{gathered}
     d,\ d^{-1},\ E/\mathcal E,\ \mathcal E/E,\quad
           \frac{b\mathcal E}{N_t},\ \frac{N_t}{b\mathcal E},
       \\
      \|(W,D)\|_{C^8},\qquad
              \text{reciprocal of the coordinate margin}
 \end{gathered}
\end{equation}
all cost small powers. Use the original Fermi
axes in this clock and ordinary derivatives
in time and normal labels in neighbourhoods
of the indicated size.

First stay in one step away from the interfaces
with the preceding and following ones. Up to
$s=h^2t=\theta/2$,
\[
                d\asymp1,\qquad E\ge h^{-50}e^{t/2}
\]
by \eqref{e:affine-entry}, \eqref{e:affine-early}
and the lapse decay there, with $H_t\asymp h^2p$.
On the rest of the step $E\ge e^{c\theta/h^2}$
for some fixed $c>0$. In fact up to $s_0$ use
the same Hamiltonian bound and the lapse
estimate before \eqref{e:affine-intermediate}.
Up to $s_*$ use \eqref{e:return-budget} and
$H_s\asymp p q$ with $q\gtrsim e^{-C(s-s_0)}$
and $s_*-s_0\le C\epsilon h^{-2}$, taking
$\epsilon$ small. Thereafter use
\eqref{e:affine-switch}, which gives the
stronger bound $\log E\ge\cB-O(\log(1/h))\ge\Pi/2$.

On $\theta/2\le s\le s_*$ the quantities
$d,d^{-1}$ cost only powers of $1/h$.
The upper bound follows up to $\theta$ by
the proof of \eqref{e:force-first} and
thereafter from \eqref{e:force-transfer}
since $f\gtrsim h$. For the lower bound integrate
the affine density for a unit of $t$, or up to
$s_*$ and use the bound there. Its logarithmic
derivative is bounded, by the bounds on $k,A$
in $t$ units of \eqref{e:slab-long},
\eqref{e:fixed-area-reference} and
\eqref{e:long-two}. From $s_*$ on,
$g_*h^2d\asymp1$ by \eqref{e:affine-switch}.

The ratio of any two $H_t$ on this interval
of $r$ is bounded independently of $h$.
One only needs to check the portion after $s_0$.
From $s_0$ to $s_*$, $|\dd s/\dd r|\le C/r$
by \eqref{e:force-transfer} with $f\asymp1$,
and $q$ is comparable to the fitted area on
the ray as in the proof of \eqref{e:affine-tail}.
Thus $q$ varies by a bounded factor there.
After $s_*$ the interval in $v$ has bounded
length, so use \eqref{e:affine-switch} again.
The first line of \eqref{e:observer-cost}
now follows from $E^2=d H_t/\Delta$ and
$b E/N_t=d/r$. If the interval reaches
$s=\theta/2$ from below, its earlier part
has bounded length in $t$.

For the second line the fixed margins up
to $s_0$ were verified after
\eqref{e:central-beam-cost}. The fields have
bounded derivatives on the first logarithmic
interval by \eqref{e:slab-first} and cost at
most $C e^{\delta_0 t}$ up to $\theta$ by
the ordinary derivative estimates preceding
\eqref{e:slab-match} in its proof. From
$\theta$ to $s_0$ use the bound $e^{C/h}$
from \eqref{e:fixed-area-reference} and the
comparison. From $s_0$ to $s_*$ use
\eqref{e:long-two} and its proof, with the
margin calculation following
\eqref{e:central-beam-cost}. The costs are
bounded by $e^{C/h+C(\delta+\sqrt\epsilon)\Lambda_*}$.

For the last interval use \eqref{e:return-flat},
\eqref{e:return-flat-gap} and the margins after
\eqref{e:central-beam-final}. Returning to the
original labels and axes costs $e^{C\nu\Pi}$,
by \eqref{e:return-aperture} and the rotation
bounds in the proof of \eqref{e:return-original}.
If the interval meets this part, the energy
ratios just proved give $\log\mathcal E\ge\Pi/3$.
Time derivatives follow throughout by the
equations. Since $\Lambda_*\asymp\Pi\asymp h^{-2}$,
the choices of the losses in the proof of
\eqref{e:return-high} give the stated bounds.
In particular one takes $\nu$ small compared
with $\delta_0$ and the width and duration
exponents small compared with $\theta\nu$.
The spatial margins give spacetime margins
of the same kind by the bounds on the speeds
of the sides, working on a slightly larger
compact interval of $r$.

\smallskip\noindent\emph{An interval crossing a change of clock.}
If $b$ is comparable to the remaining time
at a restart, we use the preceding clock
throughout. At most one restart is involved,
by \eqref{e:affine-entry} and
\eqref{e:affine-transfer}. Write $\Delta_f$
for the remaining time at $v_f=20\Pi$.
We have
\[
            \Delta_f\sim N_v(v_f)^2/(2H_v(v_f)).
\]
Indeed in the new entering clock the affine
density divided by its initial value tends
to $e^{-2t}$ for bounded $t$, by
\eqref{e:slab-first} and \eqref{e:null-transport}.
The contribution beyond a large fixed $t$
is uniformly small in these units by
\eqref{e:affine-early} and the lapse decay.
The two lapses have ratio tending to one on
the interface by \eqref{e:timing-lapse}, and
$H/N$ agrees there.

For any fixed additional time in $v$ the old
harmonic solution continues on a neighbourhood
of the observer with the bounds above. To see
this, on the terminal box of \eqref{e:return-flat-gap}
rescale a fixed fraction of its margins to one.
The data there approach $W_B,D=0$ through
twelve derivatives, since rescaling the optical
rows costs at most $C/\Delta_*$ against
$O(e^{-\Pi/2})$. Thus the symmetric system
\eqref{e:sym}, \eqref{e:transport} continues on
a smaller fixed box for this fixed time, with
convergence through eight derivatives. Indeed the
constant fields solve the system, the coefficients
of spatial derivatives tend to zero, and the
usual difference energy at order eleven has
bounded rate close to these fields. One can
use an arbitrarily small fixed strict retreat
speed and identify the vacuum solution at low
order as in Section~\ref{s:shear-return}. The
lapse follows by transport. Return to
the original labels as before. This continuation
embeds by the same finite domain argument as in
Section~\ref{s:central-observers}.

In this extension the ray starts tangent in
the limiting spatial direction of contraction
by \eqref{e:null-next} and \eqref{e:affine-switch}.
It stays so to $o(1)$ by the geodesic equation
in the frame, since the limiting state is flat
with $k_{22}=-1$. Thus the affine density ratio
again tends to $e^{-2(v-v_f)}$. This covers
every fixed fraction of $\Delta_f$ by taking
the extra time sufficiently large, and proves
\eqref{e:observer-cost} also across the restart.
If the ratios of $b$ to the two bounding restart
times tend to zero and infinity respectively,
no extension is needed.

\smallskip\noindent\emph{Local charts in the normal frame.}
Set $m=b\mathcal E$, $G=m^{-2}\g$. At each
point of the ray there are coordinates centred
there, orthonormal there for $G$ in the normal
frame, such that the metric and its inverse
through seven derivatives cost small powers
on a ball whose reciprocal radius costs a small
power. We give the details since the ordinary
inverse optical frame can be large.

With $N_*$ the lapse at that point use the
fields $F_a=(m/N_*)(\partial_t,D_i)$ and the
time one flow $\Phi(u)$ of $u^a F_a$ from the
point. By \eqref{e:observer-cost} the fields
and their bracket coefficients in this frame
through eight and seven ordinary derivatives
respectively cost small powers. The same holds
for $F_a\log N_t$ by \eqref{e:fields} and
\eqref{e:transport}. Choose a ball of parameters
of inverse radius a sufficiently large small
power. The flow then stays in the available
region, and the matrix of $\dd\Phi$ in $F_a$
is close to the identity with derivatives
through seven costing small powers. Indeed
along the flow each variation in that frame
starts at zero and solves an inhomogeneous
linear equation with constant unit input and
coefficient the bracket with $u^aF_a$ up to
sign. This coefficient is small, and the
differentiated equations give the bounds in
order. The same integration controls the
logarithm of the ratio $N_t/N_*$, giving the
metric estimates.

For injectivity first observe that the central
point has just one preimage. A nonconstant
flow curve cannot return to its start, since
the ordinary derivative of $u^aF_a$ is small
and the velocity differs from its initial value
by less than half the initial speed. If two
points of the concentric ball of one tenth the
radius have the same image, lift the image of
the radial path from the first point to zero,
starting at the second. The lift stays in
the ball since its speed is at most twice
the original parameter speed by the frame
estimate on $\dd\Phi$. It too ends at zero,
so uniqueness of lifting gives injectivity.

\smallskip\noindent\emph{Parallel transport.}
Write $\Gamma(r)$ for the geodesic. In $G$
take the parallel frame $K=\Gamma',N,E_i$ of
the preceding proof, now with $\epsilon=\rho$.
Choose it bounded in the normal frame at $r=1$,
possible since $|K^0|=E/\mathcal E$.
All its entries in the normal frame cost
small powers throughout the compact interval.
Here one must avoid exponentiating a large
connection bound.

In fact for any one of the vectors $Z$ let
$a_0=G(K,Z)$, $c_0=G(Z,Z)$, both constant
and bounded. Put $k=|K^{\rm sp}|$ in the
normal frame. Then $k^2=(K^0)^2-\mu^2\rho^2$,
so $k,k^{-1}$ cost small powers. Decompose
\[
          Z^{\rm sp}
           =\frac{a_0+K^0 Z^0}{k^2}K^{\rm sp}+Z_\perp .
\]
Writing $P$ for varying small powers we have
\[
           |Z_\perp|^2\le P(1+|Z^0|).
\]

Indeed the coefficient of $(Z^0)^2$ in this
square is nonpositive. In the normal frame the
time equation of parallel transport is
$(Z^0)'=A\cdot Z^{\rm sp}$ with $|A|\le P$
by \eqref{e:observer-cost}. The equation for $K$
gives $k'/k=K^0(A\cdot K^{\rm sp})/k^2$.
Consequently
\[
            |(Z^0/k)'|\le P(1+|Z^0/k|^{1/2}) .
\]
Integration proves the assertion.

\smallskip\noindent\emph{The narrow tube.}
Use the Fermi map
\[
        (r,w,x)\longmapsto
        \exp_{\Gamma(r)}\big(wN+x_i E_i\big).
\]
In the local charts just proved the map and
its derivatives through order six cost small
powers, on balls of inverse radius a small
power around each $(r,0,0)$. This follows from
the geodesic and parallel equations, restricting
the interval and the velocities by small powers
so that the linearized equations have bounded
propagators. More explicitly, the ray and its
frame have derivatives through six bounded by
successive differentiation, staying in the chart
on an interval of reciprocal length a small
power by the velocity bound. In the exponential
the initial velocity is as small as needed
against the Christoffel symbols and their
first derivatives. Thus the flow and its first
variation are bounded up to time one, and the
higher derivatives follow by induction.
The inverse differential at the centre costs
a small power by the frame Gram matrix. By
the derivative bounds the map is injective on
balls as above after a further reduction.

Now set $w=\rho^2V$, $x=\rho z$, taking $V,z$
in any fixed bounded set. This gives an embedding
over the full compact interval. Indeed the time
$t$ at the image differs from $t(\Gamma(r))$
by at most $P\rho$, since $\dd t$ costs a small
power in each chart. Equal images therefore
require $r$ parameters within $P\rho$ of each
other by \eqref{e:observer-cost}. Local injectivity
then suffices.

As in the null Fermi expansion \cite{BFW},
all connection coefficients vanish at $w=x=0$,
by the geodesic equation for the exponential
and parallel transport. In particular
\[
   \partial_{x_i}\partial_{x_j}G_{rr}
                       =-2G(R(E_j,K)K,E_i)
                          \quad(w=x=0),
\]
since the mixed terms with $r$ derivatives in
the curvature vanish. Thus with $Q^{(b)}$
denoting this curvature matrix before the
factor $-2$, the rescaled metric is
\begin{equation}\label{e:observer-fermi}
    b^{-2}\g=2\,\dd r\,\dd V+|\dd z|^2-
           \big(\mu^2+z^t Q^{(b)}(r)z\big)\dd r^2
                                      +O_{C^2}(P\rho).
\end{equation}
Indeed $b^{-2}\g=\rho^{-2}G$, and the Taylor
error uses at most three transverse derivatives
and two $r$ derivatives of the metric. For
timelike observers the remaining entries of
$Q_b$ in the completed frame are $O(P\rho)$
by the skew symmetry argument above. Thus,
after extraction and a constant choice of axes,
$Q^{(b)}\to Q$ locally uniformly for the
appropriate two dimensional limit in
Theorem~\ref{t:plane-waves}.

\smallskip\noindent\emph{Two derivatives from the tidal force.}
To keep the limiting profile and absorb the
difference in the spatial metric solve
\[
       A''+Q^{(b)}A=A^{-t}Q,\qquad A(1)=I,\quad A'(1)=0 .
\]
On every fixed compact interval solutions
exist for all sufficiently small $b$ in the
subsequence, and $A\to I$ in $C^2$ by continuous
dependence. The third and fourth derivatives
of $A$ cost small powers by the bounds on the
first two derivatives of $Q^{(b)}$.
Since $A^t A''$ is symmetric, so is $A^t A'$.
Substitute
\[
            z=A y,\qquad V=V'-\tfrac12 y^t A^t A'y
\]
in \eqref{e:observer-fermi}. The cross terms
cancel, the quadratic coefficient becomes
$-Q$, and the transverse metric becomes $A^t A$.
The error still tends to zero in $C^2$.
All uses of small powers above require only
finitely many fixed operations. Take $\delta_0$
small enough that every product $P\rho$ used
here is $O(\sqrt\rho)$. Exhausting by compact
sets proves the claimed convergence.

\smallskip\noindent\emph{Uniqueness as a germ.}
Suppose that another choice of embeddings gives
a $C^2$ limit along the same parametrized curve.
Via the two embeddings compare parallel frames
converging in their respective coordinates. It
suffices that the constant relative matrices
be bounded. Indeed pass to a convergent subsequence
of the matrices and use exponential coordinates
at a point of the curve. They converge in $C^1$
on a fixed small ball in each metric by the
geodesic equation, and the transition in these
coordinates is linear. This gives an isometry
of the limits carrying the parametrized
geodesic to itself.

On overlapping balls along the curve the
isometries agree by their value and differential
at a common point of the curve.

Take frames adapted to the tangent $K$ in the
metrics $b^{-2}\g$. For unit mass the relative
matrices belong to a compact group. For light,
use Proposition~\ref{p:nearby-light} below.
At $r=1$ use the normal frame $n,w,e_1,e_2$
of that proposition and put
\[
 K=-b\mathcal E(n+w),\qquad
     N_1=b(n-w)/(2\mathcal E),\qquad Z_i=b e_i .
\]
Here $e_i$ are perpendicular to $w$ in the
slice. These vectors are bounded in our
convergent chart, by the initial choice of
the parallel frame in \eqref{e:observer-fermi}.
Indeed both the scale substitution and the
last change of coordinates at $r=1$ preserve
this choice. If the preceding clock was extended
through a restart and $r=1$ is after it, the
two normal frames are still related by a bounded
Lorentz transformation. They agree up to a
rotation at the interface, then the two
connection integrals along the ray are bounded
since the elapsed times in the two respective
clocks are bounded with bounded coefficients.
Thus one can use the new normal for the initial
choice as well.

In the other chart take a bounded null
companion to $K$ with pairing one. It has
the form
\[
        N_2=N_1+a_i Z_i-\tfrac12|a|^2K .
\]
Suppose $|a|\to\infty$. Launch a geodesic with
initial vector $2N_2/|a|^2$. In the other chart
the initial vector tends to zero. The geodesic
therefore stays in a compact neighbourhood of
the initial point for every fixed bounded
parameter interval, with velocity tending
uniformly to zero. Its screen tidal norm tends
uniformly to zero by the curvature bound in
that chart. Indeed representatives of unit screen
vectors can be taken spatial in a bounded local
orthonormal frame.

But in the original metric this initial
vector has normal energy
$b\mathcal E(1+1/(\mathcal E^2|a|^2))$ and
direction within $O(1/(\mathcal E|a|))$ of $w$.
Proposition~\ref{p:nearby-light} puts a
uniformly positive tidal norm within bounded
parameter time on the very same geodesic,
a contradiction. Thus $a$ is bounded, and the
remaining coefficients are bounded as well by
the null frame pairings. This completes the
proof of Theorem~\ref{t:observer-limits}.
\end{proof}
\subsection{Light rays through a late observation}
\label{s:nearby-light}

Fix a point $\Delta=b$ of one of our light
rays. The group fixing the tangent is noncompact.
One might therefore obtain other spacetime limits
by varying the rest of the frame, especially in
the gaps where the limiting tidal force vanishes.
We will use the next large curvature seen by
nearby rays to control this freedom.

\begin{proposition}\label{p:nearby-light}
In the normal frame at $\Delta=b$ write the
future tangent of the light ray as
$\mathcal E(n+w)$. For every fixed $C$ and
all sufficiently small $b$, each light ray from
this event with tangent $\mathcal E(n+\widetilde w)$,
\[
             |\widetilde w-w|\le C/\mathcal E,
\]
reaches a point with $b^2\widetilde{\mathcal T}\ge c$
within affine time $C' b$. Here $c>0$ and
$C'<\infty$ are independent of $b$ and the ray,
and the tidal force uses the indicated initial
normalization.
\end{proposition}

\begin{proof}
Use tildes for quantities on the new ray.
We compare at equal harmonic time. In any one
clock set $E=H/N$, $l=N/E$ and
$F=l^2\mathcal T$. Thus $l$ is the affine
density and $F$ depends only on the curvature
in lapse units and on $w$.
In an orthonormal frame use the connection
matrices $\mathcal C(w)$ in the spatial block,
evaluated on $N(n+w)$, with the column index
denoting the vector being differentiated.
Then
\begin{equation}\label{e:nearby-light}
 \begin{aligned}
     (\log E)'&=-\alpha\cdot w-k(w,w),&
     (\log N)'&=-\kappa+\alpha\cdot w,\\
     w'&=-(I-ww^t)(\alpha+kw)-\mathcal C(w)w .
 \end{aligned}
\end{equation}
Here $k$ is in the chosen axes and
$\alpha$ is the optical gradient of $\log N$.
These are the time and space components of
the geodesic equation and the lapse law.
Position evolves with velocity $\sum w_i X_i$
in normal labels, where the $X_i$ are the
optical rows.

\smallskip\noindent\emph{Near entry.}
In the moving frame up to $s=h^2t=\theta/2$
all the coefficients in the direction equation
in $t$ units are within $O(h+\theta)$ of the
flat ones with $k=-e_3 e_3^t$ and zero
connection in the spatial block. The error in
the vector field at $\sigma e_3$ is
$O(h^2)$ since it involves only the mixed
fields $V$. Use \eqref{e:slab-first},
\eqref{e:slab-long} and \eqref{e:slab-match}
with the transverse bounds there. Thus
a direction within $O(h^2)$ of $\sigma e_3$
stays so, by the strictly negative linearization
on its tangent plane. Both rays satisfy this
initial bound at any starting point in
$s\le\theta/4$ by \eqref{e:null-transport}
and \eqref{e:observer-cost}.

The new ray stays in the same fixed neighbourhood
of the entering end used in \eqref{e:affine-incident}
since its label displacement up to $s=\theta/2$
costs $O(\theta)$ and its initial position is
within $O(\theta+h)$ of that end. At $\theta/2$
we have $\widetilde F_t\gtrsim h$ by the proof
of that estimate. Indeed the lower bound there
holds throughout the neighbourhood for the
longitudinal direction and changing the direction
costs $O(h^2)$. Meanwhile
$(\log\widetilde l_t)'\le-1$ by
\eqref{e:nearby-light}. The initial density
is comparable to $b$ by \eqref{e:affine-early},
so the duration is $O(b)$ and at the indicated
point $b^2\widetilde{\mathcal T}\to\infty$.

\smallskip\noindent\emph{Propagation towards the wave.}
We give the comparison for any start between
$\theta/4$ and $s_*$, in $s$ units.
In the proof of \eqref{e:observer-cost} we
have $\mathcal E\ge e^{c\theta/h^2}$ also from
$\theta/4$ onwards. On the original ray
$w=\sigma e_3+O(e^{-c'\theta/h^2})$ up to $s_*$
with $c'>0$, by the transverse row estimates
in \eqref{e:null-transport} and
\eqref{e:return-budget}. Use the moving frame
and let $D$ in this paragraph denote the sum
of the distances of the two positions in
entering labels and of the two transverse
directions $w_\perp$. We claim
\begin{equation}\label{e:nearby-comparison}
      D(s)\le\frac{C'}{\mathcal E}
           \exp\big(C'/h+C'\sqrt\epsilon\,\Lambda_*\big).
\end{equation}

For clarity the transverse equation in these
axes follows directly from
$(X_a\pi)'=X_a'\pi+w_i[X_i,X_a]\pi$ and
$(\log H)'=-\kappa-k(w,w)$. With $M$ the bracket
matrix preceding \eqref{e:plane-eq}, it reads
\[
     w_a'=-k_{ab}w_b+k(w,w)w_a-w_3 M_{ab}w_b
                -w_3^2\zeta_a+w_b[X_b,X_a]\pi/H .
\]
Here $J=0$ in \eqref{e:transverse}, and $a,b$
are transverse indices. Use $w_3=\sigma
\sqrt{1-|w_\perp|^2}$. For exponentially small
$w_\perp$ the largest eigenvalue of the symmetric
part of the linearization is at most
\[
         -\kappa+\sigma\alpha_3+
            C\big(|c|+|d|+|\mathsf P|+|\mathsf R|\big)+o(1).
\]
Indeed $k_{33}=c-\kappa$ and the symmetric part
of $M$ is $\mathsf S-\alpha_3 I$. Spatial
derivatives of the right hand side cost at most
a constant times $|\partial V|$ plus
$|w_\perp|$ times first derivatives of the
coefficients.

Take temporarily $D\le e^{-c_2\theta/h^2}$ for
$c_2>0$ small compared with $c,c'$.
The last spatial derivative bound is then
exponentially small by the ordinary derivative
estimates in \eqref{e:observer-cost} and the
transverse estimates of \eqref{e:slab-match},
\eqref{e:fixed-area-bound} and \eqref{e:long-decay}.
The margins there suffice for joining the positions.
The position equation costs bounded rates in
$s$ by the row and derivative bounds in the
proof of Theorem~\ref{t:central-beam}.

The angular rate is negative up to $\theta$
by \eqref{e:slab-long}, bounded above by $C/h$
up to $s_0$ and by $C(1+M(s))$ thereafter, now
using $M(s)$ of \eqref{e:long-aperture}. For
the last two bounds use \eqref{e:slab-constraints}
with sign $-\sigma$ as in the proof of
\eqref{e:affine-intermediate}. Finally
\[
           \int_{s_0}^{s_*}(1+M(s))\,\dd s
                               \le C\sqrt\epsilon\,\Lambda_*
\]
by Cauchy--Schwarz. This proves
\eqref{e:nearby-comparison} and improves the
temporary bound. Here and below we take
$\delta,\sqrt\epsilon$ small enough compared
with $c_2\theta$. The first line of
\eqref{e:nearby-light} now gives
$\widetilde l_s/l_s=1+o(1)$ throughout by
integration of the differences, using the
same ordinary derivative bounds.

Fix a small $T_c>0$ in the limiting wave for
which $\Delta^2\mathcal T\gtrsim1$ by
\eqref{e:force-model} and \eqref{e:amplitude-tide}.
If the start precedes this event, the comparison
up to it gives the proposition. Indeed $F_s$
changes by $o(1)$ by the curvature derivative
bounds from \eqref{e:observer-cost}, and $l_s$
at this event is comparable to the remaining
time there by \eqref{e:force-transfer}.
The perturbed duration is at most $(1+o(1))b$.

\smallskip\noindent\emph{After the wave.}
From $T_c$ to $s_*$ the original energy
satisfies $\log E\ge0.99\cB$, taking the small
losses sufficiently small. Indeed at $s_*$
use \eqref{e:affine-switch}. The logarithmic
rate on the intervening interval of $s$ is
bounded on the ray. To see this on the fitted
characteristic, the Ernst currents are bounded
by \eqref{e:amplitude-cone}, hence so are the
physical currents. Use $f_\pm\asymp1$ and
$X f_\pm=O(1)$ in \eqref{e:slab-constraints},
then compare as in \eqref{e:force-transfer}.
The duration is at most $C\epsilon h^{-2}$.

For the remaining comparison use the coordinates
of \eqref{e:return-flat-gap}, in particular
$v=g_*(s-s_*)$. Let $v_i$ be the starting
value if the observation is in this last
interval and zero if it is earlier. At $v_i$
the sum $D_v$ of position and direction
differences in the scaled labels and Fermi axes
satisfies
\[
                       D_v(v_i)\le e^{-0.95\cB}.
\]
For an earlier start this follows from
\eqref{e:nearby-comparison}. The label scaling
and initial rotation cost at most
$e^{C\nu\Pi+C(\delta+\sqrt\epsilon)\Lambda_*+C/h}$
by \eqref{e:return-aperture} and the rotation
bounds for \eqref{e:return-initial-gap}.
For a start in the last interval use
$\log E\ge\cB-O(\log(1/h))$ from
\eqref{e:affine-switch} directly.

On the following interval up to
$\min(v_i+11\cB/20,20\Pi)$ we have
\[
              D_v(v)\le C e^{v-v_i}D_v(v_i)
                                \le e^{-0.39\cB}.
\]
Indeed the field of directions in
\eqref{e:nearby-light} differs in $C^1$ by
$O(\chi)$ from $w_2 e_2-w_2^2 w$. For this
field the scalar product of a difference in
directions with the difference of their rates
is at most the squared distance, by $|w|=1$.
The position equation costs an additional
$O(e^{-v/2}+e^{-\Pi/2})$ in the rate by
\eqref{e:return-flat} and \eqref{e:return-flat-gap}.
Integrate, using $\Pi\chi=o(1)$. The margin
estimates after \eqref{e:central-beam-final}
permit this comparison by continuation.
Thus $\widetilde l_v/l_v=1+o(1)$ by
\eqref{e:nearby-light}, and
$|\widetilde F_v-F_v|=o(\bar h)$ by the bounded
first derivatives of the curvature in lapse
units in the scaled labels.

Take
\[
        v'=\max(11\cB/20-\tau_*,v_i+\cB/5).
\]
If $v'\le20\Pi$, the original ray has
$F_v(v')\gtrsim\bar h$. Indeed by the calculation
of \eqref{e:affine-late}, in the axes $A,\xi,B$
the Weyl matrix in lapse units is
$\diag(B_0,-B_0,0)+o(\bar h)$ with
$|B_0|\asymp\bar h$. The first component of the
direction is $o(1)$ by the optical row comparison
in \eqref{e:affine-switch}. Thus the screen
norm is $(1+w_3^2)|B_0|+o(\bar h)$ as in
\eqref{e:record-shape}.

Now $l_v(v_i)\le C b$, and
$l_v(v')/l_v(v_i)\le C e^{v_i-v'}$ by
\eqref{e:affine-switch}. Thus within affine
time at most $(1+o(1))b$ the new ray has
\[
        b^2\widetilde{\mathcal T}
                    \gtrsim e^{2\cB/5}\bar h\to\infty .
\]

In the remaining case $v_i>20\Pi-\cB/5$,
\eqref{e:affine-switch} gives
$\log\mathcal E\ge18\Pi$. The same comparison
therefore gives $D_v(20\Pi)\le e^{-17\Pi}$.
In the new axes and labels the differences
are $o(\bar h^2)$, since the inverse spatial
change costs at most $\bar h^{-3/2}e^{C\nu\Pi}$
and the rotations cost $e^{C\nu\Pi}$ through
one derivative by the change of chart in
Section~\ref{s:shear-return}. Thus the new
ray enters in the required fixed neighbourhood
and with transverse direction $O(\bar h^2)$.
Its new affine density is at most $C b$ since
the ratio of lapses at the change of clock
tends to one. The argument near entry now
applies at scale $\bar h$, completing the proof.
\end{proof}
\subsection{Reading the plane wave from the magnitude of the tide}
\label{s:scalar-force}

The leading term at infinity in
\eqref{e:plane-infinity} is universal. The next
term measures the incident amplitude. The
operator norm alone distinguishes all the waves.

\begin{theorem}\label{t:scalar-force}
For the nonzero profiles of Theorem~\ref{t:plane-waves} put
\begin{equation}\label{e:scalar-profile}
    r(t)=\alpha I(t)+\beta,\qquad
    q(r(t))=\alpha^{-2}\|Q_{y,\bar y}(I(t))\|,\qquad
                     \alpha\ne0 .
\end{equation}
On any open interval $q$ determines $\alpha,\beta$
and $(y,\bar y)$ up to simultaneous reversal of
the two phases.

For the actual observers of that theorem any
tail of $\mathcal T$ in affine time determines
the successive phase pairs up to this reversal
for each pair, the amplitudes $a_j$ and the times
$v_j$, with errors $o(1)$ and up to a shift of
the numbering.
\end{theorem}

\begin{proof}
The square of $q$ is real analytic on $\RR$,
so for uniqueness we may use both ends of the
line. Keep $B,p,v,F,g$ of \eqref{e:oriented-angle}
and put
\[
   H=2\partial_t Z_1/Z_1,\qquad n=\Psi'=t|H|^2/2,\qquad
   L=2i g+\frac{i f'}{t(F+i f')}.
\]
By \eqref{e:oriented-tangent} and the equation
for $f$, $H'/H=i\Im H-L$. Also
$r''/r'=n-\Re H$. Thus \eqref{e:plane-pair} gives
\begin{equation}\label{e:scalar-norm}
        2r'(t)^2 q(r(t))=|H|\,|n+L-3H/2| .
\end{equation}

Write $t=\epsilon s$ with $\epsilon=\pm1$,
$s\to+\infty$, and set
$A=(2/\pi)\log\cosh(\bar y-y)$. We have
\[
     B(\epsilon s)=C_\epsilon e^{\nu s}(1+O(e^{-2s})),
      \qquad C_\epsilon=(\cosh y-\epsilon)/2,\quad \nu=1 ,
\]
except for $y=0$, $\epsilon=1$, when $C_+=1$,
$\nu=-1$. In particular $p=O(e^{-s})$ and
$v=\epsilon\nu+O(e^{-2s})$. By
\eqref{e:record-connection} with its error bound
and the calculation of \eqref{e:length-recover},
\[
 \begin{aligned}
   |H|&=1+A/s+O(s^{-2}),&
   |n+L-3H/2|&=s/2+A+3\nu/2+O(s^{-1}),\\
   |r'/r|&=s/2+A+\nu+O(s^{-1}),&
   x:=2\sqrt{\log|r|}&=s+2(A+\nu)+O(s^{-1}\log s).
 \end{aligned}
\]
Indeed $\Re H=-D'/D=-\epsilon\nu+O(s^{-1})$,
$\Re L=O(s^{-2})$ and both imaginary parts
are $O(s^{-1/2})$. Consequently for $M(r)=r^2q(r)$
\begin{equation}\label{e:scalar-tail}
   M(r)=\frac1s-\frac{A+\nu}{s^2}+O(s^{-3}),
      \qquad x^2(M(r)-1/x)\longrightarrow A+\nu .
\end{equation}
The larger of the two limits is $A+1$.
This determines $A$ and the two exponents $\nu$.

Suppose now two representations agree. Choose
the common sign in each so that $f(0)\ge0$.
Then $f,\Psi$ are the same. At either end of
the $r$ axis take the corresponding signs
$\epsilon_i$ and set $R_i(s)=r_i(\epsilon_i s)$.
We claim that
\[
             \frac{|\alpha_i|C_{\epsilon_i}}{\cosh\bar y_i}
\]
is the same for both. Indeed $|R_i'|$ is this
constant times $e^{\Psi(s)+\nu s}F(s)(1+O(e^{-s}))$.
Integrating from $0$ to $s$ and splitting at
$s/2$ gives $|R_i|$ as this constant times the
integral of $e^{\Psi+\nu s}F$, with relative
error $O(e^{-s/2})$.
Moreover the right side of \eqref{e:scalar-norm}
agrees up to $O(e^{-s})$. In fact replacing
$p,v$ by $0,\epsilon_i\nu$ in \eqref{e:oriented-tangent}
costs this much in $H$ and leaves $|H|$ unchanged.
Changing $\epsilon_i$ then takes $H,L,n$ to
their negative conjugates. It follows that
\[
              M(R_1(s))-M(R_2(s))=O(e^{-s/2}).
\]
If the constants differed we could arrange
$|R_2(s)/R_1(s)|\to c>1$. Iterate the map
$R_1(s)\mapsto R_2(s)$ until the modulus first
exceeds $|R_1(s)|^2$. This costs $O(s^2)$
iterations, with the argument of $R_1$ increasing.
The total change in $M$ would be $o(1/s)$,
whereas by \eqref{e:scalar-tail} its value
decreases by a factor tending to $\sqrt2$.
This proves the claim.

For $y=0$ the different exponents distinguish
the ends. Otherwise $C_- > C_+$ and the ratio
of the two constants gives $|y|$. Thus the
sign of $\alpha$ and $\alpha/\cosh\bar y$
are fixed in all cases.

It remains to exclude opposite nonzero values
of $y$ for the same $f(0)>0$. Write $S=\sinh y$
for the first and use subscripts $+,-$ for
the two representations. Since
$D_\pm=BF\pm Sg$, the difference $r_+-r_-$ is
a constant plus a nonzero multiple of
\[
     \int_0^t e^{\Psi(z)}g(z)\,\dd z
          =\frac{e^\Psi}{n}
             \big(g-g'/n+O(t^{-5/2})\big)\qquad(t\to+\infty).
\]
Indeed the derivative of the first two terms
is $e^\Psi(g+O(t^{-5/2}))$ since $n'=O(1)$ and
$g,g',g''=O(t^{-1/2})$. Integrate using $n\sim t/2$.
The integral oscillates with unbounded amplitude
by \eqref{e:record-connection} and the angle of
$f-i f'$ used in \eqref{e:length-recover}.
Hence $r_+=r_-$ at arbitrarily large $t$, where
$g=g'/n+O(t^{-5/2})$ and $|g'|\asymp t^{-1/2}$.

At these coincidences put $w=Sg/(BF)$. By
\eqref{e:scalar-norm} we obtain
\[
  \log\frac{q(r_+)}{q(r_-)}
     =-4w+3w'/n+O(e^{-t}t^{-5/2})
     \sim-\frac{Sg'}{BFn}.
\]
Indeed the real parts of $n+L-3H/2$ are $n+O(1)$
and differ by $3w'/(1-w^2)$, while their
imaginary parts are $O(t^{-1/2})$ and differ by
$O(e^{-t})$. Thus the logarithm cannot vanish.
The contradiction fixes $y$, hence
$\bar y$ and $\alpha$. A difference in $\beta$
would give a nonzero period, impossible by
\eqref{e:plane-infinity}.

Finally apply the detection and fitting argument
at the end of Theorem~\ref{t:length-record}
with $D_0(u)=\Delta^2\mathcal T$ instead.
The bounds and localization required there
are exactly Theorem~\ref{t:central-force}.
At any detection set $b=e^{-u}$ and fit
\eqref{e:scalar-profile} with $\beta=0$,
$\alpha=1/\ell>0$ to $b^2\mathcal T$ at
$\Delta=br$, $1\le r\le2$. Theorem~\ref{t:plane-waves}
and the uniqueness just proved give the pair
and $\ell$ to $o(1)$ by the same compactness
argument. Now use \eqref{e:central-two-phases}
and the expression for $R$ in \eqref{e:length-wave}
to obtain $a_j$ and $v_j$.
\end{proof}
\section{The range of the Weyl eigenvalues along one geodesic}
\label{s:speciality-range}

The speciality index describes the three complex
eigenvalues of the Weyl operator up to permutation
and a common complex factor. Indeed their polynomial
is $\lambda^3-\II\lambda/2-\det\cW$.
If $\II\ne0$ one can normalize $\II$ to one,
leaving a common sign, and if $\II=0$ there
is a single further class of nonzero triples.
All these shapes occur as limits along one
freely falling observer.

\begin{theorem}\label{t:speciality-range}
With the launch sets of Theorem~\ref{t:central-record},
for every prescribed sequence $a_j\in J$ the
observers can be chosen with all the conclusions
of Theorem~\ref{t:central-pulses} and the following
properties.
\begin{enumerate}
\item The cluster set of $\SI$ at the finite affine
endpoint is the whole Riemann sphere.
\item The values of $\SI$ at transverse passages
are dense in $(-\infty,0)$, and those at transverse
era endings are dense in $(1,\infty)$, on every
tail. Near each prescribed value in these intervals
one may use a sequence of crossings with
$\Delta|\partial_\lambda\Im\SI|$ bounded below.
\end{enumerate}
All the limits can be taken with $|\II|\to\infty$.
\end{theorem}

There is an order to the readings giving this
range. A polynomial of degree three describes
them in the time separating the tidal peak
from the subsequent maximum of the normalized
quadratic invariant. We first give its dependence
on the phase and timing measurements.

\subsection{The two invariant traces}

Put
\[
 \begin{aligned}
    \Xi&=\II/|\II|,\qquad
    \Psi=\sqrt{54}\det\cW/|\II|^{3/2},&
    G(w)&=1-\tfrac32w^2+\tfrac12w^3,\\
    U_j&=\widetilde u_j+
         \tfrac12\log\frac{\widehat L_j}{3\mathcal Y_j},&
    F(y)&=\arctan(\sinh y).
 \end{aligned}
\]
Here $\widetilde u_j,\widehat L_j,\mathcal Y_j$
are as in \eqref{e:timing-level} and
\eqref{e:timing-inversion}. For the bounded
phase prescriptions of Theorem~\ref{t:central-rapidity}
write
\begin{equation}\label{e:speciality-angle}
       \theta_j=-\arctan\frac{\sinh y_j}
                                   {\cosh(y_{j+1}-y_j)},
       \qquad \omega_j=F(y_{j+1})-\theta_j .
\end{equation}
The same notation will be used for bounded
targets with $|y_{j+1}-y_j|=d(a_j)+o(1)$.

\begin{proposition}\label{p:speciality-polynomial}
At $u=U_j+s$ on every fixed compact interval of
$s$, uniformly in $C^1$,
\begin{equation}\label{e:speciality-polynomial}
 \begin{aligned}
       \Xi&=e^{2i\omega_j}+o(1),\qquad
       \Psi=e^{3i\omega_j}G(w)+o(1),\\
       \SI&=G(w)^2+o(1),\qquad w=e^{s+i\theta_j}.
 \end{aligned}
\end{equation}
On these intervals $\Delta^2|\II|\to\infty$.
\end{proposition}

\begin{proof}
Use $T=1/(Lv)$ for $v$ in compact subintervals
of $(0,\infty)$ as in the proof of
Theorem~\ref{t:central-amplitude}. Take a
subsequence on which $(y_j,y_{j+1})\to(y,\bar y)$
and $\iota=\iota_j,\sigma=\sigma_j$ are fixed.
Write $B=\sech(\bar y-y)$, $d=\iota\sigma\tanh(\bar y-y)$
and $x=d\sin\varphi$ with $\varphi$ the limiting
entering angle. Then $B_{\eta_j}\to B$, $d_h\to d$,
$\sin\varphi=-\iota\sigma\tanh y$ and
$\cos\varphi=-\sigma\sech y$.
Throughout this calculation express complex
currents in the entering axes, conjugating for
$\iota=-1$ when passing to the invariant readings.

Put $a=2c$ with $c=2\gamma/\pi$.
By \eqref{e:height-return}, \eqref{e:height-phase-map}
and the calculation of $m_0$ in the proof of
Theorem~\ref{t:central-timing},
\begin{equation}\label{e:speciality-coefficients}
 \begin{aligned}
      r_*&=\frac{a\sigma}B(\sech\bar y+i\iota\tanh\bar y),\\
      D_*&=r_*+ia\sinh\delta
          =\frac{a\sigma}{1-x}(\sech y+i\iota B\tanh y),
            \qquad m_0\longrightarrow m=-r_*D_*/4 .
 \end{aligned}
\end{equation}
Indeed $\sinh\delta=-d/B$ in these axes.
With $s_h$ the coefficient called $s$ in
\eqref{e:amplitude-axis}, we have
\[
       z_h=\frac{\sigma Ls_h}{2m_0}
                   \longrightarrow z=\frac{2\sigma B^2}{D_*}
\]
by \eqref{e:amplitude-alignment}. Now replace
$z,m$ by their conjugates if $\iota=-1$.
In the chosen orientation
\[
       \operatorname{ph} z=e^{i\theta},\qquad
       \operatorname{ph} m=-e^{i\omega},\qquad
       |m|\,|z|^2=\frac{c^2B^2}{|m|}=\lim\mathcal Y_j ,
\]
where $\theta,\omega$ are the limits in
\eqref{e:speciality-angle}. For the modulus
identity use $|r_*|=a/B$.

In \eqref{e:amplitude-matrix} the quadratic
trace and the determinant are
\[
     6m_0^2T^4+o(T^4),\qquad
            -2m_0^3T^6 G(z_h v)+o(T^6)
\]
in the entering axes, also through one logarithmic
derivative by the proof following
\eqref{e:era-argument}. The errors in comparison
with the actual ray are exponentially small.
The lapse units cancel in $\Xi,\Psi$.
Thus these give \eqref{e:speciality-polynomial}
with argument $e^{i\theta}|z|v$ in the limit.

The first equivalent in \eqref{e:timing-tail}
holds from $T=1/(Lv)$ to the time $\widetilde u_j$
as well. The same proof applies since
$\int_\tau^{\tau_b}|k_0-1|\,\dd\tau'=o(1)$
and $\tau_b-\tau\to\infty$ throughout.
Since $3|m|LT^2\to1$ at $\widetilde u_j$, we obtain
\[
    e^{u-\widetilde u_j}\sim
         v\sqrt{L/(3|m|)},\qquad
    e^{u-U_j}\sim |z|v,\qquad
    \frac{\dd\log v}{\dd u}=\mathcal R_h\longrightarrow1
\]
using \eqref{e:force-transfer}. This proves
the claimed convergence, by arbitrary extraction.
Finally the two lapse units are comparable,
$\Delta\asymp N_s^2/H_s$ in harmonic units
and $H_s\asymp|\pi_x(0)|\,t_a$ as in the
proof of Corollary~\ref{c:central-both}.
Thus
\[
          \Delta^2|\II|\asymp
          \frac{T^4}{|\pi_x(0)|^2\,t_a^2}
                 \asymp\frac1{h^2|\pi_x(0)|^2}
\]
by \eqref{e:profile-scale}. Use \eqref{e:affine-entry}.
\end{proof}

In particular the single length in
Theorem~\ref{t:length-record} recovers the
three readings \eqref{e:speciality-polynomial}
on bounded intervals of $s$, up to simultaneous
conjugation on each return and errors tending
to zero. Indeed $B=\sech(\bar y-y)$ and
$x=-\tanh(\bar y-y)\tanh y$ in the proof have
no sign ambiguity. Thus the length determines
$\mathcal Y_j$ to $o(1)$ by
$\mathcal Y_j^2\to B^6(1-x)/(1+x)$ along each
extraction, as in \eqref{e:timing-inversion}.
Using the recovered $v_j$ in that formula gives
$\widetilde u_j$ and then $U_j$ to $o(1)$.
Reversing the phase pair changes the signs
of both angles in \eqref{e:speciality-angle}.

\subsection{Choosing the direction in the complex plane}

The argument of $w$ can range over any compact
subinterval of $(-\pi/2,\pi/2)$ while we prescribe
\emph{all} the amplitudes $a_j$.
More precisely, let $j_k$ be increasing integers
with $j_{k+1}-j_k\to\infty$. We can require
$\theta_{j_k}=\theta_k^*+o(1)$ for any sequence
of angles in that subinterval, simultaneously
with \eqref{e:record-claim} and
Theorem~\ref{t:central-pulses}.

Indeed set
\[
          y_{j_k}=-\arsinh\big(e^{\pi a_{j_k}/2}
                                        \tan\theta_k^*\big)
\]
and prescribe zero at a middle step of each gap.
On each resulting block use the signed sums
starting at zero in the proof of
Theorem~\ref{t:central-pulses}, with the same
linear correction to end at zero. Add the linear
interpolation of the two prescribed values on
the block. The targets stay bounded and the change
in each increment is $O(1/N)$ on a block of
length $N$. Make the same small adjustment by
$\rho_j$ as there, keeping the middle targets
tending to zero. Thus the control applies and
\eqref{e:speciality-angle} gives the required angles.

If the amplitudes are prescribed only at the
selected steps, the gaps may instead be a
fixed sufficiently large integer. Take at each
such step the indicated target and follow it by
a change of size $d(a_{j_k})$. Connect to zero
and then to the next target by pairs of opposite
changes as in the proof of
Theorem~\ref{t:central-rapidity}. A fixed even
number of changes suffices for each connection
since all target values are bounded. This gives
a common odd gap. The intermediate amplitudes
are those determined by the moduli of the changes.
Apply the same adjustment by $\rho_j$ after
choosing these amplitudes.

\begin{proof}[Proof of Theorem~\ref{t:speciality-range}]
Choose a sequence $\theta_k^*$ with every tail
dense in $[-\pi/3,\pi/3]$. Every complex number
is of the form $G(w)^2$ with $|\arg w|<\pi/6$.
Indeed take a square root with nonnegative real
part and solve $G(w)$ equal to that root.
There is a root $w=x+i b$ with $x>2$,
since on $x=2$ we have $\Re G=-1-3b^2/2$,
and for positive real right hand side there
is such a root. Continuation in the closed
right half plane preserves the count there.
Now
\[
           2\Re G=(x-1)(x^2-2x-2-3b^2),
\]
so $3b^2<x^2$. Along a subsequence of the selected
steps with $\theta_j\to\arg w$, take $s=\log|w|$
in \eqref{e:speciality-polynomial}. This gives
every finite value. A diagonal choice also gives
infinity, always with $|\II|\to\infty$.

For a negative value take $G(w)$ purely imaginary
and nonzero in this construction. The logarithmic
radial derivative of $G(w)^2$ is
\[
              3G(w)\big(w^2+2G(w)-2\big).
\]
Its imaginary part is nonzero since
$x^2-b^2-2>0$ by the formula for $\Re G$.
For a value $l>1$ take instead
$G(w)=-\sqrt l$. There is one real root below
$-1$ and two nonreal roots with $x>2$.
For the latter $b^2=3x(x-2)$ and hence
$|\arg w|<\pi/3$. The imaginary part of the
derivative is again nonzero since $xb\ne0$.
In each case the crossing persists with the
asserted derivative bound by $C^1$ convergence
and $\partial_u=\Delta\partial_\lambda$.
\end{proof}

The proof also allows one to ask for crossings
in a prescribed order. For any sequence of
values in a compact subset of
$(-\infty,0)\cup(1,\infty)$, one may require
a crossing within $o(1)$ of the indicated value
at each selected step. The crossing is on the
prescribed cut and the derivative bound can be
taken uniform over the sequence by compactness.
The gaps here are between the selected steps.
There are other crossings in between. The dense
readings of Theorem~\ref{t:speciality-range}
can be retained by inserting additional targets
in the gaps tending to infinity.

\subsection{Keeping the complex phase of the eigenvalues}

If only a common \emph{positive} scale is removed,
the eigenvalue triples with $\II\ne0$ are
parametrized by $(\Xi,\Psi)$ in the product of
the circle and the complex plane. There are
three real parameters to observe. They correspond
to two consecutive phases and a time within one
return.

\begin{corollary}\label{c:speciality-interior}
With the same launch conclusions we can choose
the observers in Theorem~\ref{t:speciality-range}
so that the cluster set of $(\Xi,\Psi)$ has
nonempty interior. Here we allow the amplitude
sequence to be chosen in the construction.
\end{corollary}

\begin{proof}
Choose the selected pairs $(y,\bar y)$ with
every tail dense in a small rectangle where
$\bar y-y$ is in the interior of $d(J)$.
Use the connection by pairs of opposite changes
above, interleaving these choices with the
angles used for Theorem~\ref{t:speciality-range}.
For fixed $\bar y$,
\[
       \partial_y\left(\frac{\sinh y}{\cosh(\bar y-y)}\right)
                        =\frac{\cosh\bar y}{\cosh^2(\bar y-y)}>0 .
\]
Thus $(y,\bar y)\mapsto(\theta,\omega)$ in
\eqref{e:speciality-angle} is locally invertible.
For fixed $\omega$, varying $(s,\theta)$ gives
an open set of complex values in the second
formula of \eqref{e:speciality-polynomial},
since $G'(w)=3w(w-2)/2$. Take a neighbourhood
with $w\ne2$. The resulting open set of pairs
consists of cluster values by the same subsequence
argument.
\end{proof}
\subsection{An ending between two passages}

The value at a single passage always admits a
Bianchi II interpretation by \eqref{e:readings}.
The neighbouring crossings give a further test.

\begin{corollary}\label{c:neighbouring-cuts}
Along each geodesic chosen in the proof of
Theorem~\ref{t:speciality-range}, for each $P<0$
there are arbitrarily late intervals on which
$\SI$ meets the real axis just three times, always
transversely. In order these are a passage, an ending
and a passage with readings $P_-,E,P_+$, where $P_+\to P$.
The limits of the other two readings and of both
spacings in $u=-\log\Delta$ are determined by $P$
as follows. Take the unique $X>1+\sqrt3$ with
\[
      P=-\frac{(X^2-2X-2)(4X^2-8X+1)^2}{27},
      \qquad t=\sqrt{\frac{X^2-2X-2}{3X^2}},
      \qquad A=\frac6{3-t^2}.
\]
Writing $u_-,u_E,u_+$ for the crossing times, we have
\begin{equation}\label{e:neighbouring-cuts}
 \begin{aligned}
    P_-&\longrightarrow -\tfrac14 t^2(3+t^2)^2,
        &E&\longrightarrow (A-1)^2(4A^2-8A+1)^2,\\
    u_E-u_-&\longrightarrow\log A,
        &u_+-u_E&\longrightarrow\log(X/A).
 \end{aligned}
\end{equation}
The intervals can extend arbitrarily far in $u$
on both sides of the three crossings.
\end{corollary}

Thus even when the Bianchi II parameter inferred
from $P_-$ by \eqref{e:readings} is arbitrarily
large, the next crossing can be an ending. In fact
the first limiting reading lies in $(-25/27,0)$.
An ending in a succession of complete Bianchi II
transitions requires the preceding passage to
have reading below $-4$, since the incident
parameter lies between one and two.
The same observers see the Bianchi II profiles of
Theorem~\ref{t:central-pulses} earlier in the return.

\begin{proof}
Take the angle $\theta=\arctan t\in(0,\pi/6)$ in
\eqref{e:speciality-polynomial}. Along $w=x(1+it)$
we have
\[
   2\Re G=(x-1)((1-3t^2)x^2-2x-2),\qquad
   2\Im G=t x^2((3-t^2)x-6).
\]
The only positive zeros of $\Im(G^2)$ are therefore
$1,A,X$ in that order, since $2<A<9/4$.
All are simple. Substitution gives the three
readings above and $s=\log(x\sec\theta)$ gives
the spacings. The magnitude of $P$ increases
strictly from zero to infinity with $X$.

On any fixed compact interval of $s$ containing
the three limiting times in its interior, the same
count holds along a subsequence with $\theta_j\to\theta$
by $C^1$ convergence. Away from small neighbourhoods
of the three zeros the imaginary part stays away
from zero. Taking successively larger intervals
and a diagonal subsequence proves the corollary.
\end{proof}

One can approach either endpoint of the range of
$P$ by the same diagonal choice. For example as
$t\downarrow0$ we may require errors $o(t^2)$
in the readings, giving
\[
       \frac{(P_-,E-1,P_+)}{t^2}
                 \longrightarrow (-9/4,12,-9(1+\sqrt3)^2).
\]
There is also a phase measurement. For fixed
$\theta$ the intervals can be chosen so that
the changes of continuous arguments of
$\det\cW,\SI$ and the cubic discriminant
$\II^3(1-\SI)/2$ tend respectively to
\[
                 3\theta-2\pi,\qquad
                 6\theta-4\pi,\qquad 4\theta-3\pi .
\]
Indeed the limiting functions $G$ and $1-G^2$
are nonzero on the ray. Thus the changes of
argument converge on each fixed interval by
\eqref{e:speciality-polynomial}, and we may include
them in the diagonal choice. In
\[
     2G=(w-1)((w-1)^2-3),\qquad
     4(G^2-1)=w^2(w-2)^2(w+1)(w-3)
\]
each factor $w-b$ contributes $\theta-\pi$ for
$b>0$, $\theta$ for $b<0$ and zero for $b=0$.
Taking $-\theta$ reverses all three changes
while preserving the readings and spacings.
The two positive discriminant zeros have different
meanings. Up to a common factor the limiting
eigenvalues are
\[
       1-w,\qquad
             \tfrac12\big(w-1\pm\sqrt{3(3-w)(1+w)}\big),
\]
the roots of $\lambda^3-3\lambda+2G=0$.
Two analytic branches cross at $w=2$,
whereas $w=3$ is a square root branch point.
\section{Reading the amplitudes without a clock}
\label{s:intrinsic-record}

The order of the observations suffices if we
measure the sizes of both Weyl traces. On the
approach to a reversal the logarithm of the
curvature and a multiple of $1/|\SI|$ have
opposite quadratic terms. Their sum retains a
linear term which measures the amplitude.

\begin{theorem}\label{t:intrinsic-record}
For the observers of Theorem~\ref{t:central-record}
the ordered values of
\[
                 |\II|,\qquad |\cJ|,\qquad
                    \cJ=\tr\cW^3
\]
on any tail determine a sequence equal to
$a_j+o(1)$ up to a fixed integer shift. For a
finite alphabet they determine every sufficiently
late letter up to this shift. The reconstruction
uses any fixed unit of curvature and requires
no initial marking or restriction on the phases.
\end{theorem}

\begin{proof}
Use the two readings
\[
       H=\log\frac{|\II|+|\cJ|^{2/3}}{H_0},
       \qquad Q=\frac{9|\II|^3}{4|\cJ|^2}
                 =\frac{27}{2|\SI|}
\]
with $H_0>0$ fixed. Take $H=-\infty$ at a common
zero, $Q=0$ where only $\II$ vanishes and
$Q=+\infty$ where only $\cJ$ vanishes.
We use $Q$ only at finite levels of $H$.

\smallskip\noindent\emph{Recognizing the steps.}
Write $h=h_j$, $L=\log(1/h)$ and
$\cB_j=3\log(1/h_{j+1})$. By \eqref{e:axis-action},
\[
       \cB_j\sim\mathscr A/h^2,\qquad
       \cB_{j+1}\sim\mathscr A e^{2\cB_j/3}.
\]
We first establish the bounds
\begin{equation}\label{e:intrinsic-upper}
 \begin{aligned}
       H&\le C\cB_j &&\text{throughout the step},\\
       H&\le 4\cB_j+O(L) &&\text{up to any fixed small }
                                  T=T_0>0 .
 \end{aligned}
\end{equation}
Here $T$ decreases as in \eqref{e:profile-scale}.
Use the fitted characteristic of
Section~\ref{s:central-force} and put $t=aT$.
Normalize the fitted harmonic lapse to agree
with the actual one at $s_*$ on the two rays.
They agree to relative error $o(1)$ back to
$s=\theta$, since their logarithmic rates
$-\kappa+\sigma\alpha_3$ agree up to exponentially
small errors as in \eqref{e:force-transfer}.
The fitted lapse is $N_{\rm area}\sqrt{f_+f_-}$.
By \eqref{e:timing-lapse} and the comparison
at the common section in \eqref{e:timing-tail},
$N_{\rm area}(\tau_b)\asymp\mathcal N e^{-\tau_b}$
where $\mathcal N=N_0 b_j e^{u_\infty}$ and
$-\log\mathcal N=\cB_j+O(L)$ by
\eqref{e:affine-transfer} and \eqref{e:affine-entry}.
Thus \eqref{e:force-length} gives
\begin{equation}\label{e:intrinsic-lapse}
      \frac{\dd\log N_{\rm area}^4}{\dd t}
               =\frac{2(1+k_0)}t,\qquad
      N_{\rm area}\asymp\mathcal N l_h T
                       \quad(T\le T_0).
\end{equation}
Indeed $\int|k_0-1|\,\dd\tau\le C$ there by
\eqref{e:amplitude-cone}.

The area lapse increases with $T$, $f_\pm\gtrsim h$
and the entering lapse decreases up to $\theta$
by the proof of \eqref{e:affine-intermediate}.
Gauss and Codazzi bound the Weyl matrix in
harmonic lapse units by a power of $1/h$ up to
$s_*$ as in the proof of \eqref{e:affine-exponent}.
This gives both bounds so far since $\tau_b=O(\cB_j)$.
After $s_*$ use \eqref{e:affine-logs} and the
bounded matrix in $v$ lapse units by
\eqref{e:return-flat} and \eqref{e:return-flat-gap}.

At the first attainment of $H=x$ read
$W(x)=3^{2/3}\mathscr A Q/2$. Uniformly on
\[
       C_1\cB_{j-1}\le x\le c_1\sqrt{\cB_j}
                 \qquad\text{we have}\qquad
                     W(x)\sim\cB_j
\]
for $C_1$ large and $c_1>0$ small. Indeed all
earlier steps are excluded by \eqref{e:intrinsic-upper}.
In the clock $S$ of \eqref{e:flat-clock} from
entry to $S=1/h$, the proof of
Theorem~\ref{t:central-phase-forecast} gives
\[
      |\SI|\sim\tfrac{27}4\,3^{2/3}h^2,\qquad
      N_S^4|\II|\sim 2\cdot3^{2/3}h^2 .
\]
Thus $H=4S+O(L)$ by \eqref{e:flat-clock} and
\eqref{e:flat-error}, since the lapse has
logarithmic rate $-1+O(h)$ along the ray.

Retain the dyadic numbers $n=2^k$, $k\ge1$,
for which both $W(n^{1/12})$ and $W(n^{1/4})$
belong to $[n/2,2n]$, discarding missing readings.
At least one argument belongs to the displayed
intervals for all large $n$. Indeed in a gap
$c_1\sqrt{\cB_j}\le x\le C_1\cB_j$ the cube $x^3$
belongs to the next interval. Thus every late
retained $n$ is comparable to some $\cB_j$,
and then both arguments are in its interval.
Conversely every dyadic in
$[0.7\cB_j,1.5\cB_j]$ is retained, and there is
at least one. Grouping successive retained numbers
with ratio at most ten gives one late group per
step. From any member take
$\widehat{\cB}_j=W(n^{1/12})\sim\cB_j$.

\smallskip\noindent\emph{A reference level in each step.}
Put $H_j^\circ=-4\log(\mathcal N l_h)-\log H_0
=4\cB_j+O(L)$. On $e^{-b_{\rm cut}/h^2}\le T\le T_0$
we have
\begin{equation}\label{e:intrinsic-tail}
       H=H_j^\circ+2\log^+\!\frac1{LT}+O(1).
\end{equation}
In fact for $M=N_{\rm area}^2\cW$ the sum
$|\tr M^2|+|\tr M^3|^{2/3}$ is comparable to
$T^4+(T/L)^2$. In \eqref{e:amplitude-matrix}
the quadratic trace has leading term $6w^2$
of size $\asymp T^4$ when $LT$ is bounded below,
with relative error $O(T+L^{-1}T^{-1/4})$
there. When $LT\to0$, the determinant is
$-b^3(1+o(1))$ with $|b|\asymp T/L$, and the
quadratic trace is $o(|b|^2)$. Use
\eqref{e:intrinsic-lapse} to conclude.

Fix $0<\delta<2b_{\rm cut}/\mathscr A$.
By \eqref{e:intrinsic-upper} and
\eqref{e:intrinsic-tail} the first attainment of
$H=(4+\delta)\widehat{\cB}_j$ lies in this range
with $LT\to0$. Go back to the last equality
$|\II|=|\cJ|^{2/3}$ before it and call the level
there $H_*$. Indeed at $T=L^{-1/2}$ we have
$|\SI|\to1$, whereas for $LT\to0$ the cubic term
dominates. The last equality has $T\asymp1/L$
since $|\SI|\to1$ also for $T\to0$, $LT\to\infty$.
Thus $H_*=H_j^\circ+O(1)$.

\smallskip\noindent\emph{The linear term.}
Extract a limiting model with $|\eta_j|\to\eta_*$
as in Section~\ref{s:central-passages}. We work
on fixed compact intervals of $t>0$ and then take
them large. Write $U,R$ for the limiting currents,
$D=(|R|^2+|U|^2)/4$ and $V=R^2-U^2$. Orthogonality
gives $|V|=4D$. Uniformly over the target isometries,
$R=O(t)$, $U=O(\sqrt t)$, with the same bounds
for $\partial_X$ at large $t$. Indeed the rotation
following \eqref{e:passage-currents} has bounded
$X$ derivative since $|c_0 z+d_0|\gtrsim |c_0 z|+|d_0|$.
Hence \eqref{e:amplitude-weyl} gives
\[
    M_{11}=\tfrac12 D U+O(t^2),\quad
    M_{33}=-V/4+O(\sqrt t),\quad
    M_{12}=-i D R/2+O(t^{3/2}).
\]
Here $M_{22}=-M_{11}-M_{33}$, giving
$M_{11}M_{22}-M_{12}^2=D^2V/4+O(t^{9/2})$,
so that
\[
    \tr M^2=-D^2 V/2+O(t^{9/2}),\qquad
    \det M=-D^2 V^2/16+O(t^{13/2}).
\]
Thus $|\SI|=27(1+O(t^{-3/2}))/(4D)$.
Using $4D=t^2(1+f'^2+\sinh^2 f)$ and the
$O(1/t)$ remainder proved after
\eqref{e:record-connection} we obtain
\begin{equation}\label{e:intrinsic-linear}
      Q=2D+O(\sqrt t)=t^2/2+\eta_*^2 t+O(\sqrt t).
\end{equation}

The two limiting traces have no common zero on
the intervening compact range starting at $T_0$
for $\eta_0$ sufficiently small. Indeed in the
geodesic limit at the end of
Section~\ref{s:central-profile} the two factors
after removing nonzero multiples are
$3-(j-i k)^2$ and $2-(j-i k)^2$. This calculation
applies at $X=-\sigma T$ as well by the explicit
model \eqref{e:profile-translation}. Use continuity
in the model, including the compact parameter
$[c_0:d_0]$ of the rotation. Thus $H-H_j^\circ$
stays bounded there. At large $t$ the sum of
the two normalized sizes is comparable to $t^6$
by the trace estimates. Since
$k_0=1+2D-\Re(U+\sigma R)=t^2/2+O(t)$, integration
of \eqref{e:intrinsic-lapse} gives
\[
                       H-H_*=-t^2/2+O(t)
\]
in the limit, uniformly in the model.

For large fixed $r$ take the last occurrences of
$H=H_*-(kr)^2/2$ before the reference point,
$k=1,\ldots,6$, and denote the readings by $Q_k$.
These levels are attained by continuity from
$t=7r$ to the reference point. Extract the six
points as well. By the compact bounds and
\eqref{e:intrinsic-tail}, their limiting coordinates
satisfy $t_k=kr+O(1)$.
Of the three intervals $[t_k,t_{k+1}]$ for
$k=1,3,5$, at least two avoid the one exceptional
interval of length $O(\log r)$ in the proof of
\eqref{e:record-average}. On each such interval
$\Re(U+\sigma R)=\sigma\nu t+O(1)$ for a fixed
$\nu=\pm1$ by \eqref{e:passage-currents}.
Thus on writing $t_-=t_k$, $t_+=t_{k+1}$ the
limiting difference of levels satisfies
\[
   H(t_-)-H(t_+)=\tfrac12(t_+^2-t_-^2)
          +2(\eta_*^2-\sigma\nu)(t_+-t_-)+O(1).
\]
Here \eqref{e:intrinsic-lapse} gives the two main
terms and the normalized sizes have bounded ratio.
Subtracting the difference in \eqref{e:intrinsic-linear}
therefore gives
\[
       (k+\tfrac12)r-\frac{Q_{k+1}-Q_k}{r}
                        =\eta_*^2-2\sigma\nu+O(r^{-1/2}).
\]
Take the median of the distances of these three
expressions to $\{-2,2\}$. Since $\eta_*^2<1$,
the resulting reading $A_j(r)$ satisfies
\[
      \limsup_{j\to\infty}|A_j(r)-\eta_j^2|\le C r^{-1/2}
\]
by arbitrary extraction. Missing readings in any initial groups
may be assigned zero.

For each fixed $r$ the bound with $2C$ holds at
all sufficiently small scales for any reference
point in the indicated range $T\asymp 1/L$.
Indeed the model estimates are uniform as in
Theorem~\ref{t:central-record}, and only differences
of $H$ enter this calculation. Since
$h_j^2\widehat{\cB}_j\to\mathscr A$ we may take
$r$ to be an integer tending to infinity sufficiently
slowly with the measured $\widehat{\cB}_j$.
Now use \eqref{e:record-select}.
For a finite alphabet fix $r$ large enough and
round to the nearest letter.
\end{proof}
\section{The least tidal force between successive peaks}
\label{s:least-tide}

The observer sees a long decline in
$\Delta^2\mathcal T$ after each large wave.
It ends before the change of axis. The tide
passes through a sharp minimum when the observer
is close to a repeated principal null direction.
The Weyl tensor there approaches Petrov type II
after normalization. The time of this event
is asymptotic to $7u_j/6$ in the logarithmic clock.

Put $P(u)=e^{-2u}\mathcal T(u)$ and let
$P_b(u)$ be its mean over $[u-u^{-b},u+u^{-b}]$,
$b\ge0$. Write $P_\infty=P$ for the pointwise
reading. We keep $\eta_0$ fixed and sufficiently
small.

\begin{theorem}\label{t:least-tide}
For every observer of Theorem~\ref{t:affine-curvature}
and every fixed $b<\infty$ we have, between
consecutive marks of Theorem~\ref{t:central-clock},
\begin{equation}\label{e:least-tide}
          -\log P_b(u)=\min\{u-u_j,u_j/6\}+O_b(\log u),
                           \qquad u_j\le u\le u_{j+1}.
\end{equation}
For any prescribed sequence of amplitudes the
observers of Theorem~\ref{t:speciality-range}
can be chosen so that this also holds for $b=\infty$.
In particular on each of these geodesics
\begin{equation}\label{e:least-exponents}
  \liminf_{\Delta\downarrow0}
       \frac{\log\mathcal T}{\log(1/\Delta)}=\frac{13}7,
       \qquad
  \limsup_{\Delta\downarrow0}
       \frac{\log\mathcal T}{\log(1/\Delta)}=2 .
\end{equation}

The sharp logarithmic corrections at the lower
power change at $b=5/4$. In the same ranges put
\[
   (\alpha,\alpha')=
     \begin{cases}
            (1-b,1)&0\le b\le5/4,\\
            (-1/4,3/4)&5/4<b\le\infty .
     \end{cases}
\]
Then for every fixed integer $m\ge1$,
\begin{equation}\label{e:least-logs}
    \liminf_{u\to\infty}
      \frac{\log P_b(u)+u/7-\alpha\log u
                 -\alpha'\sum_{i=2}^m\log_i u}{\log_{m+1}u}
            =\alpha' .
\end{equation}
For the pointwise reading the minimum of
$\Delta^{13/7}\mathcal T$ between marks is
unique from some step onwards.
\end{theorem}

Thus the least growth rate of the tide can
be resolved on any fixed fraction of the
remaining affine time. Resolving the depth
of the minimum to leading order requires a
shorter measurement. We first identify its
scale and then exclude competing minima
over the rest of the interval.
\subsection{The shift of the incident characteristic}
\label{s:grazing-clock}

The ray has to reach an end of the next segment.
Its displacement from the incident characteristic,
negligible in the wave of Theorem~\ref{t:wave-geometry},
is therefore comparable to the area at a later
time. We determine this time and the direction
from which the observer approaches the new axis.

Use $h=h_j$, $\bar h=h_{j+1}$, $L=\log(1/h)$ and
the last fit of the step, with the labels $w$
straightened at $s_*$ and then held fixed along
the normals. Denote their transverse pair by $y$.
Normalize the area coordinates as in
Section~\ref{s:angular-transfer}, keeping the same
initial point $x_c$ for nearby parameters. Thus
$\xi_\infty(w_*)=0$. At each point of the ray
use the member of the fit at its own $y$ to read
$t_a,\xi$ and $T=t_a/l_h$, $l_h=h/L$.
Write $w_f$ for its labels at $s_f$, $\bar x$ for
its longitudinal coordinate in the next box and
$(\xi_f,y_f)=(\xi_\infty(w_f),y(w_f))$.

Regard $P_1$ of \eqref{e:return-differential} as
a function of $(\xi_\infty,y)$ at $s_f$. Put
\begin{equation}\label{e:grazing-scale}
 \begin{gathered}
      \omega=ZP_1(w_*),\qquad
      a=\partial_{\xi_\infty}P_1(w_*),\qquad
      A=\Re(\bar\omega a),\qquad
      \beta=\frac{\Im(\bar\omega a)}{A},\\
      D=-\frac{\sigma\bar h\bar x A}{l_h|a|^2},
      \qquad x=T/D .
 \end{gathered}
\end{equation}
Here $x$ denotes the time ratio. The projection
in $D$ retains the component of the terminal
velocity along its longitudinal derivative.

\begin{proposition}\label{p:grazing-clock}
For the geodesics of Theorem~\ref{t:affine-curvature},
with $\epsilon_2,c_\eta$ of
Proposition~\ref{p:axis-constant}, we have
\begin{equation}\label{e:grazing-inclination}
 \begin{gathered}
    A\sim-\epsilon_2 c_\eta/h,\qquad
    \beta\sim\sqrt{\bar h}/\bar a_2,\qquad
    |\beta|\asymp h^3 L/|a_2^\circ|,\\
    D\sim-\sigma\xi_f/l_h\sim 3^{1/3}L\bar h/c_\eta .
 \end{gathered}
\end{equation}
On each compact subinterval of $0<x<\infty$
the ray satisfies
\begin{equation}\label{e:grazing-track}
 \begin{aligned}
      \xi+\sigma t_a&=\xi_f+O(\bar h^{5/2}),&
            y&=y_f+O(\bar h^{5/2}),\\
      \xi_\infty(w)&=\xi+O(\bar h^{3/2}) .
 \end{aligned}
\end{equation}

Take the axes of Proposition~\ref{p:return-plane}
in the order $A,B,\xi$, triangular for the fit.
Apply to both frames the longitudinal boost
to the fitted area normal. For the actual metric put
\[
      N_{\rm area}=N_v g_*/\sqrt{\widehat c^2-\widehat d^2}
\]
with $N_v$ the actual lapse in $v=g_*(s-s_*)$
and the fitted coefficients in $s$ units.
Then $N_{\rm area}^2\cW$ agrees with the matrix
of \eqref{e:amplitude-weyl} in the fit up to
$O(\bar h^{5/2})$. For spatial velocity $\mathbf u$
in either the harmonic or the area frame,
\begin{equation}\label{e:grazing-direction}
   \mathbf u=\left(0,-\frac{\sigma\epsilon_2\bar h^2}
                        {3^{1/3}x},\sigma\right)+o(\bar h^2),
       \qquad \sqrt{1-|\mathbf u|^2}=O(\bar h^{5/2}).
\end{equation}

For some $\delta>0$ the remaining affine time satisfies
\begin{equation}\label{e:grazing-time}
 \begin{gathered}
   \frac{\Delta H_v}{N_v^2}=1+O(\bar h^\delta),
       \qquad \frac{N_{\rm area}}{N_v}=1+O(\bar h^\delta),\\
   \frac{\Delta(xD)}{\Delta(D)}=x+O(\bar h^\delta).
 \end{gathered}
\end{equation}
The estimates on these intervals include two
derivatives in $T\partial_T$. For $u_D=-\log\Delta(D)$
and marks $u_j,v_j$ as in Theorem~\ref{t:central-clock},
\begin{equation}\label{e:grazing-date}
   u_D=v_j-2\log(1/\bar h)-\log(7\cdot3^{1/3}/4)+o(1),
            \qquad \frac{u_D}{u_j}\longrightarrow\frac76 .
\end{equation}
\end{proposition}

\begin{proof}
\emph{The endpoint.}
By the chart after \eqref{e:return-new-fields}
and \eqref{e:null-next},
\[
    w_f=w_*+\bar h\bar x Z(w_*)+
                     O(\bar h^{3/2}e^{C\nu\Pi}),\qquad
    \bar x=-\sigma\sgn(Z^x)3^{1/3}+o(1).
\]
Indeed the ends at the next entry are given by
\eqref{e:central-graph} and \eqref{e:null-conclusion}.
By Proposition~\ref{p:axis-constant},
$Z^\xi\sim-\epsilon_2 h/c_\eta$ in the
$(\xi_\infty,y)$ coordinates. Since $|\omega|=1$
and $\omega=Z^\xi a+Z^y\partial_y P_1$, the
bounds \eqref{e:axis-slope-gain} and
$|\partial_yP_1|\le C h^{-1/2}$ in the proof
there give the asymptotic for $A$. The ratio
of real to imaginary parts in that proof is
exactly $1/\beta$, since $X_2(0)$ in the order
$A,\xi,B$ is parallel to $\partial_{\xi_\infty}$.
This gives the two estimates for $\beta$.
Taylor expansion of $\xi_\infty$ now gives
the last line of \eqref{e:grazing-inclination}.
Here and below $\nu$ in \eqref{e:return-budget}
is taken sufficiently small.

\smallskip\noindent\emph{Following the ray.}
Write $\mathcal B=3\log(1/\bar h)$ and
$T'=\tau_*+v$. We allow fixed powers of $1/h$
and $e^{C\nu\Pi}$ in a bound denoted by $E=e^{-\Pi}$,
as in \eqref{e:return-damped}. In particular such
errors are $O(\bar h^{11/4})$ by
\eqref{e:affine-transfer}. We use $O(\chi)$
as in \eqref{e:return-weak-current}, allowing
a decrease of its exponent, so that
$\chi=O(\bar h^\delta)$ for some $\delta>0$.
Along the ray
\[
             t_a=e^{-T'}(1+O(\chi)).
\]
Indeed at $v=0$ the displacement from $w_*$
is $O((1+\Pi)^C q_*+\bar h e^{C\nu\Pi})$ by
\eqref{e:central-beam-final}. The derivatives of
$\log t_a$ at fixed time cost only powers of
$1+\Pi$ by the inverse clock estimates. At fixed
labels $\tau_v=1+O(\chi)$ throughout the comparison.
The total displacement is $O((1+\Pi)^C q_*+E)$.
In particular the intervals in question have
$T'=\mathcal B/3+O(L)$.

The spatial velocity in labels, with $v$ as
time, differs from the fitted longitudinal
velocity of sign $\sigma$ by $O(E)$ all the
way to the last section. Indeed in the order
$A,\xi,B$ compare the optical momentum with the
one from the single fitted row, using
\eqref{e:return-flat-gap} in the moving axes.
The difference costs $O(pE)$, including the
mass term by \eqref{e:affine-switch}. Normalizing
the vector costs at most $C/(p\widehat q)$,
since $|\pi_x|\asymp p$ also in the straightened
labels. The fitted row supplies the factor
$\widehat q$ again. Thus $y$ and $\xi+\sigma t_a$
have derivatives $O(E)$ by
\eqref{e:fixed-area-coordinates}. For $T'\ge\mathcal B/4$
the labels are inside the terminal margins of
\eqref{e:return-flat-gap}, by integrating
\eqref{e:central-beam-final} back from $w_f$. There
$|\xi_\infty(w)-\xi|\le C(1+\Pi)^C t_a^2$
by integrating $\xi_s=-\widehat d t_a$ at fixed
labels, using $|\widehat d|\le C(1+s)^C t_a$.
Integration back from $v=20\Pi$ proves
\eqref{e:grazing-track}.
In particular on the stated intervals
$|w-w_*|=O(h\bar h)$, since $|Z|\asymp h$
and the change to $(\xi_\infty,y)$ has bounded
inverse differential.

We detail the differentiated estimates. On
$\mathcal B/4\le T'\le\mathcal B/2$ the normalized
optical momentum has components off the longitudinal
direction of size $O(E/t_a)$, since $H_v\asymp p t_a$.
This estimate includes two $v$ derivatives.
In fact the Hamilton equations give
$|\pi'|/p+|w'|\le C e^{C\nu\Pi}t_a$ by
\eqref{e:return-damped} and the lapse estimates
after \eqref{e:central-beam-final}. The same
bound holds for second derivatives. For this
use $(\log H_v)'=-\kappa-k(\mathbf u,\mathbf u)$,
the trace and acceleration equations for the
lapse and the row transport. The bounds in
\eqref{e:return-damped} persist under two time
derivatives by these equations, with the fitted
row of order $t_a$ up to the same losses.
This gives the asserted bounds by differentiation
in order. The longitudinal component is therefore
$\sigma+O((E/t_a)^2)$ with these derivatives,
and the label velocity comparison holds also
with one derivative. The fixed label estimate
for $\xi_\infty-\xi$ differentiates by the same
integral and the inverse clock bounds. Also
$(\log T)'=-1+O(\chi)$ with two derivatives by
the area equations. This proves monotonicity
and the claimed derivative estimates in
\eqref{e:grazing-track}. These also give
$O(h\bar h)$ for the first two derivatives of
$w$, using the polynomial bounds for the second
derivatives of $\xi_\infty$.

Gauss and Codazzi in $v$ units use only the
frame fields and their first optical derivatives.
Thus \eqref{e:return-flat-gap} in the moving
axes gives an error $O(E)$ with two derivatives
along the ray, using the equations for the time
derivatives. The parameter can equally be held
fixed at $y_f$ at the same time and longitudinal
label. Indeed $y-y_f=O(E)$ with two derivatives,
while ordinary derivatives of the comparison
fields cost $e^{C\nu\Pi}$ as in the proof of
\eqref{e:return-original}.
The harmonic normal has velocity
$-\widehat d/\widehat c=O(\chi)$ relative to the
area normal, and $\widehat c/g_*=1+O(\chi)$.
Applying this change of frame and lapse proves
the Weyl comparison and the lapse ratio.

\smallskip\noindent\emph{The transverse component.}
Still use the order $A,\xi,B$ for the optical rows.
In the equation for $X_3$ the off-diagonal input
is $O(Ee^{-v})$. Indeed $K_{23}$ vanishes in the
fit and $X_1=O(Ee^{-v})$ by \eqref{e:return-damped}.
The diagonal rate is $O(\chi)$. Integrate back
from the last section at $w_*$ and use the
$O(E)$ derivative bound for $X_3$ to move to
the ray at cost $O(E h\bar h)$.
The final lapse change has ratio $1+O(\chi)$.
We obtain
\[
       X_3(v)=\bar h^3 Z(w_*)+o(h\bar h^3).
\]
The differentiated errors obey the same bound
by the row equation and the estimates for
$w',w''$ above. Now $\pi_x\sim\sigma p g/3^{2/3}$
and $H_v\sim p t_a/3^{2/3}$ by the calculation
of \eqref{e:timing-momenta}, also with the scaled
derivatives by the velocity and energy equations.
Use \eqref{e:axis-constant}, $|Z^\beta|\le C h^{3/2}|Z^x|$
and $t_a\sim 3^{1/3}h\bar h x/c_\eta$.
This gives \eqref{e:grazing-direction}, since
$\mu N_v/H_v=O(\bar h^{5/2})$ and the boost
multiplies the transverse velocity and this
mass ratio by $1+O(\chi)$.

\smallskip\noindent\emph{The clock.}
Up to $T'=\mathcal B/2$ from our intervals,
$(\log(N_v^2/H_v))'=-1+O(\chi)$ with one
derivative by \eqref{e:return-flat} and the
direction bounds. Integration gives the first
formula of \eqref{e:grazing-time}, since the
tail from $\mathcal B/2$ costs an exponentially
small fraction by \eqref{e:affine-switch}.
Differentiating the ratio gives the two derivative
bounds. Since $(\log T)'=-1+O(\chi)$, the last
formula follows as well. Finally \eqref{e:timing-lapse}
and $H_v\sim p t_a/3^{2/3}$ give
\[
     \Delta(D)\sim\frac{3^{2/3}\mathcal N^2}{p}l_h D
           \sim \frac{7\cdot3^{1/3}}4\,\bar h^{-2}e^{-v_j}
\]
by \eqref{e:timing-maximum}. The marking and
timing calculations apply to each such history,
since they use only Theorem~\ref{t:central-force}
and the estimates for individual returns.
Use
\eqref{e:axis-action}, \eqref{e:peak-spacing} and
\eqref{e:peak-coefficient} for \eqref{e:grazing-date}.
\end{proof}
\subsection{A tidal minimum near Petrov type II}
\label{s:grazing-tide}

As the observer moves away from the characteristic,
two contributions to the tidal force nearly
cancel. At the same time
two Weyl eigenvalues approach one another. The
inclination in the next observation determines
both how close they come and the depth of the
tidal minimum.

Use Proposition~\ref{p:grazing-clock} and put
\[
    \Delta_D=\Delta\big|_{T=D},\qquad
    \rho=\Delta/\Delta_D,\qquad
    W_0=\sigma\bar a\,l_h D,\qquad \zeta=1+i\beta .
\]
Thus $|W_0|\sim 3^{1/3}\bar h$. Use the magnetic
sign of \eqref{e:amplitude-weyl}, conjugating
the complex readings for the opposite orientation.

\begin{theorem}\label{t:grazing}
On every compact subinterval of $\rho>0$ in
each sufficiently late step we have, for some
$\ep>0$,
\begin{equation}\label{e:grazing-profile}
 \begin{aligned}
   \frac{\Delta^2\mathcal T}{|W_0|}
       &=\sqrt{(\rho-1)^2+\beta^2}+O(\bar h^\ep),\\
   \SI&=F(\rho/\zeta)+O(\bar h^\ep),\qquad
       F(z)=\frac{27z^4(1+z)^2}{4(1+2z)^3}.
 \end{aligned}
\end{equation}
The Weyl tensor is of type I throughout.
At $\rho=1$ each limit in the normalization
of \eqref{e:grazing-matrix} is of type II.
Every positive real value of $\SI$ occurs as
a limit on every such history, with
$\Delta^2|\II|\to\infty$.

Near $\rho=1$ the following minima and the
crossing of $\Re\SI=1$ are unique. Their times are
$\rho=1+c\beta^2+o(\beta^2)$, in order of
decreasing remaining time,
\begin{equation}\label{e:grazing-events}
 \begin{array}{c|cccc}
    &\min\mathcal T&\Re\SI=1&\min\Delta^2\mathcal T&\min|\SI-1|\\ \hline
    c&2&71/36&0&-35/36
 \end{array} .
\end{equation}
The minimum $\mathcal T_-$ of $\mathcal T$ is
preceded by a local maximum $\mathcal T_+$ at
$\rho=2-2\beta^2+o(\beta^2)$.
We have
\begin{equation}\label{e:grazing-minimum}
    \frac{\mathcal T_-}{4\mathcal T_+}
       \sim\frac{\min\Delta^2\mathcal T}{|W_0|}
       \sim\frac{\min|\SI-1|}{3}
       \sim|\beta|\sim\frac{\sqrt{\bar h}}{|\bar a_2|}.
\end{equation}
At any of the four events $\Im\SI\sim-3\beta$.
\end{theorem}

Thus the inclination can be measured even
from the spacing of two events. For example,
if $\Delta_1,\Delta_2$ refer to the first two
in \eqref{e:grazing-events}, then
$36(\Delta_1/\Delta_2-1)\sim\bar h/\bar a_2^2$.

\begin{proof}
\emph{The terminal gradient.}
In the last fit write $U,R$ for the Ernst
currents at the parameters $y$ of the observer.
Keep $\xi$ in the units of
$t_a=e^{-\tau}$ and recall $x=T/D$. We claim
along the observer, through two derivatives
in $x$,
\begin{equation}\label{e:grazing-currents}
 \begin{aligned}
   U/2 &=-\bar h\bar x\,\bar\omega
                      +\sigma\bar a\,t_a+O(\bar h^{1+\ep}),\\
   U_\xi&=-2\bar a+O(\bar h^\ep),\qquad
   (R,R_\xi)=O(\bar h^{3/4}).
 \end{aligned}
\end{equation}
In particular the first term keeps the full
displacement of the observer, including the
change in $y$.

At fixed normal labels $w$ use the current equations
after \eqref{e:amplitude-cone} in the form
\[
 \begin{aligned}
    g_* U_v&=\widehat c\big(t_a R_\xi+Q(U)-Q(R)\big)
                                -\widehat d\,t_a U_\xi,\\
    g_* R_v&=\widehat c\big(-R+t_a U_\xi+i\Im(\bar U R)\big)
                                -\widehat d\,t_a R_\xi .
 \end{aligned}
\]
The derivatives in $\xi$ are at fixed $\tau,y$.
Use labels within $C\bar h$ of $w_*$, increasing
$C$ for the compact interval. They remain in
the comparison by \eqref{e:return-aperture}
and \eqref{e:return-flat-gap}.
Through six derivatives the currents cost at
most $e^{C\nu\Pi}$ by \eqref{e:return-weak-current}
and its proof in unscaled labels. This includes
changing to area coordinates since
$\partial_{w^1}\xi\asymp1$ in the longitudinal label,
$\widehat c\asymp1$ and the derivatives of
$\log t_a$ cost powers of $1+\Pi$ by the
inverse clock estimates.

In the second equation the damping is
$1+O(\chi)$, with $|U|\le\chi$ and
$t_a\le C e^{-v}$. Integration gives
$R=O(e^{-v+C\nu\Pi})$ through four derivatives.
Indeed the terms with a factor $t_a$ can be
estimated directly, and in each successive
label derivative the remaining sources contain
a lower derivative of $R$. Use the equation
for time derivatives. Here and below $C$ in
this cost can increase a fixed number of times.
On our interval and thereafter to $v_f=20\Pi$
we have
\[
      v\ge\log(1/\bar h)-\tau_*-O(L),\qquad
                  \tau_*\le\tfrac3{20}\log(1/\bar h)
\]
by \eqref{e:grazing-scale} and the proof of
\eqref{e:affine-entry}. This gives the bound
for $R$ in \eqref{e:grazing-currents} for small
$\nu$.

Now integrate the first equation backwards
from $U(v_f,w)=-2\overline{P_1(w)}$. This
terminal value is $O(\bar h e^{C\nu\Pi})$ by
\eqref{e:return-differential}. The sources
other than $Q(U)$ are $O(\bar h^{3/2})$ since
$|\widehat d|\le C(1+\Pi)t_a$. Using
$|Q(U)|\le\chi |U|$ and $\Pi\chi=o(1)$ gives
$|U|\le C\bar h e^{C\nu\Pi}$. Substituting
back yields
\[
       U(v,w)+2\overline{P_1(w)}=O(\bar h^{4/3}).
\]
With one label derivative the error is
$O(\bar h^{1/2})$ since a differentiated
quadratic term retains one small factor.
The same estimates hold through two $v$
derivatives by the equations. The change
from $\xi$ to $\xi_\infty$ at fixed labels
costs $O(t_a e^{C\nu\Pi})$ also with one label
derivative by integration of $\xi_v$ as in
\eqref{e:return-differential}. In differentiating
at fixed $\tau$ the additional $v$ derivative
has coefficient bounded by $e^{C\nu\Pi}$.

Finally \eqref{e:grazing-track} and the chart
before \eqref{e:return-second} give
\[
   P_1(w)=P_1(w_f)-\sigma a\,t_a+O(\bar h^{1+\ep})
     =\bar h\bar x\,\omega-\sigma a\,t_a+O(\bar h^{1+\ep}) .
\]
Indeed the second derivatives cost at most
$e^{C\nu\Pi}$ and the change in the labels
and its first two $x$ derivatives cost $O(\bar h)$.
Thus two derivatives along the curve preserve
the stated errors, using the crude higher
derivative bounds when two label derivatives
occur. This proves \eqref{e:grazing-currents}.

\smallskip\noindent\emph{The two measurements.}
Put $M=N_{\rm area}^2\cW$ in the frame of
\eqref{e:grazing-direction}. Since
$W_0\zeta=-\bar h\bar x\,\bar\omega$,
substitution in \eqref{e:amplitude-weyl}
with $T\partial_X=t_a\partial_\xi$ gives
\begin{equation}\label{e:grazing-matrix}
   \frac{M}{W_0}=
   \begin{pmatrix}
      \rho+\zeta&i\sigma\rho&0\\
      i\sigma\rho&0&0\\
      0&0&-\rho-\zeta
   \end{pmatrix}
     +O_{C^2}(\bar h^\ep).
\end{equation}
We used Proposition~\ref{p:grazing-clock}
to pass to the actual curvature and
\eqref{e:grazing-time} to replace $x$ by $\rho$.
The trace of the square and determinant of the
displayed matrix are $2\zeta(\zeta+2\rho)$ and
$-\rho^2(\zeta+\rho)$. This gives the index
in \eqref{e:grazing-profile} through two
derivatives. Since $F$ increases strictly
from zero to infinity with positive derivative
on the positive axis,
$\Im\SI=-\beta\rho F'(\rho)+o(|\beta|)$.
Here every fixed power of $|\beta|$ dominates
the errors by \eqref{e:grazing-inclination}
and the polynomial bounds in \eqref{e:return-rows}.
This proves type I and the assertion on
limiting values, since
$\Delta^2|\II|\asymp\bar h^2/H_v^2\asymp
1/(h p)^2$ by \eqref{e:affine-switch}.
At $\rho=1$, $\beta=0$ the upper block has a
double eigenvalue one with a single eigenvector,
giving type II. More precisely, near one let
$\lambda_\pm$ denote the approaching pair of Weyl
eigenvalues and $\lambda_3$ the remaining one.
Then
\[
     \frac{(\lambda_+-\lambda_-)^2}{\lambda_3^2}
        =\frac{(\zeta-\rho)(\zeta+3\rho)}{(\zeta+\rho)^2}
                             +O_{C^2}(\bar h^\ep).
\]
Indeed the left side is $2\II/\lambda_3^2-3$
and the third root stays simple. Thus the
relative eigenvalue separation is asymptotic
to $\sqrt{|\beta|}$ at all four events.

For the null direction $n+\sigma e_3$ in the
area frame, the $11,12$ entries of the tidal
matrix in area lapse units are $\Re Z,\sigma\Im Z$
where
\[
         Z=M_{11}-M_{22}+2i\sigma M_{12}.
\]
Indeed in this convention the magnetic part
is the curl of $K_{\rm g}$, so the mixed terms
in the $11$ entry give $-2\sigma\Im M_{12}$.
The matrix is trace free. By \eqref{e:grazing-matrix}
we have $Z/W_0=\zeta-\rho+O_{C^2}(\bar h^\ep)$.
For the actual ray use the spatial columns in
the proof of \eqref{e:affine-incident}.
By \eqref{e:grazing-direction} and
\eqref{e:grazing-time} the change of direction,
the normal boost and the conversion to
$\Delta^2\mathcal T$ together cost
$O_{C^2}(|W_0|\bar h^\ep)$ in the matrix.
This proves the first line of \eqref{e:grazing-profile}.

\smallskip\noindent\emph{Separating the minima.}
Write $B=(\rho-1)^2+\beta^2$.
The square of the first reading in
\eqref{e:grazing-profile} is the maximum
of two $C^2$ branches, each
$B+O_{C^2}(\bar h^\ep)$, decreasing $\ep$
if necessary. Indeed the unperturbed eigenvalues
after normalization are $0,\pm\sqrt B$.
Differentiating the simple roots costs only
powers of $1/|\beta|$. For the square of
$\Delta_D^2\mathcal T/|W_0|$ replace $B$ by
$B/\rho^4$. Both pairs of branches are
strictly convex near one, as are their maxima.
Their minima are within $O(\bar h^\ep)$ of
the respective model minima by the derivative
bounds. The stationary points of $B/\rho^4$
are $(3\pm\sqrt{1-8\beta^2})/2$. The larger
gives the preceding maximum, which persists
in the same way by the derivative signs on
either side.

Finally $F(1)=1$, $F'(1)=3$ and $F''(1)=35/6$.
At $\rho=1$ we obtain
\[
    \Re\SI-1=-71\beta^2/12+o(\beta^2),\qquad
    \tfrac12\partial_\rho|\SI-1|^2
                          =35\beta^2/4+o(\beta^2).
\]
The derivatives of these expressions tend to
$3$ and $9$ there. This proves the remaining
locations and values in \eqref{e:grazing-events}
and \eqref{e:grazing-minimum}.
\end{proof}
\subsection{A lower bound from the entering graph}
\label{s:incident-lower}

Near entry the incident shear alone gives the
leading tide. Farther along the ray its direction
may turn. We estimate the loss from this turning
by transporting the tidal matrix itself.

\begin{proposition}\label{p:incident-lower}
On every sufficiently late step of
Theorem~\ref{t:affine-curvature} write $t_{\rm h}=s/h^2$
for entering harmonic time. Use $f,\omega,\delta$
as in the proof of \eqref{e:force-first}. Then
\begin{equation}\label{e:incident-lower}
 \begin{aligned}
    \Delta^2\mathcal T\asymp F_{t_{\rm h}}&\asymp h
                                      &&(0\le s\le\theta),\\
    \Delta^2\mathcal T\asymp F_{t_{\rm h}}&\asymp h\sqrt f,
       \qquad \mathcal R_h/f\asymp h^2
                                      &&(s\ge\theta,\ \omega\ge1-\delta).
 \end{aligned}
\end{equation}
In particular $\Delta^2\mathcal T\gtrsim h^{3/2}$
throughout this part of the step.
\end{proposition}

\begin{proof}
Up to $\theta$ the ray stays in the neighbourhood
of $x=-\sigma 3^{1/3}$ used for \eqref{e:affine-incident},
by \eqref{e:null-conclusion} and displacement $O(\theta)$.
The fitted matrix there is
$2L_\sigma+O(h^2+\theta h)$ with $|L_\sigma|\gtrsim h$,
as proved using \eqref{e:affine-sachs}. The $O(h^2)$
comparison with the actual observer in that proof
extends to the first logarithmic interval as well.
Indeed Proposition~\ref{p:central-transport} gives
error $O(h^{90})$ in \eqref{e:slab-match} and
$|V|+|X_\perp|\le h^{57}$ with derivatives there.
The trace pair errors are $O(h^{79})$ in $s$ units
by the constraint calculation for \eqref{e:angular-early}.
Thus passage to the fit in Gauss and Codazzi in
$t_{\rm h}$ units costs less than $h^2$ by
\eqref{e:slab-first}. The direction error is $O(h^2)$
as in \eqref{e:affine-incident}.

Throughout \eqref{e:incident-lower} we have
$\Delta/(\dd\lambda/\dd t_{\rm h})\asymp1$.
For the upper bound use the proof of
\eqref{e:force-first}. The ratio is
$h^{-2}\mathcal R_h/f$ from $\theta$ onwards,
and the exponential lapse decay with
$H_{t_{\rm h}}\asymp h^2 p$ extends the bound
back to entry as in \eqref{e:affine-early}.
For the lower bound integrate for one further
unit of $t_{\rm h}$. The logarithmic derivative of
$N_{t_{\rm h}}^2/H_{t_{\rm h}}$ is bounded by
\eqref{e:transport}, \eqref{e:slab-long} and
\eqref{e:fixed-area-reference} with \eqref{e:fixed-area-bound}.

Now take $s\ge\theta$ and return to area time
$t=e^{-\tau}$. In the fit put $\bar L=\partial_\tau-
\sigma t\partial_\xi$, $B=\bar L\Phi$ and
\[
        \mathfrak F=\nabla_L A+\tfrac12(|A|^2-1)A
\]
for the physical map of \eqref{e:force-screen}.
In a parallel complex frame along $\bar L$,
\begin{equation}\label{e:incident-transport}
      \nabla_{\bar L}\mathfrak F+\tfrac32\mathfrak F
                             =\tfrac34(A^2\bar B-A).
\end{equation}
Indeed $\nabla_{\bar L} A=(B-A)/2$,
$\nabla_L B=(A-B)/2$, $[\bar L,L]=\bar L-L$
and the curvature term in commuting the derivatives
on $A$ is $\langle A,B\rangle A-|A|^2 B$.

Write $a=e^{\tau/2}A$ and choose the frame so that
$a=a_0>0$ at the foot $x_0$ of this opposite
characteristic on the entering graph. With
$r_0=|x_0|+\sqrt h$ we have $a_0\asymp(h r_0)^{-1}$
and $f\asymp r_0^2$ as in \eqref{e:force-first}.
At the foot,
\[
      |\nabla_L A|\le C\big(a_0^2+h^{-1}r_0^{-4}\big)
                                                  =o(a_0^3).
\]
In fact the ordinary triangular components have
$x$ derivative $O(h^{-1}r_0^{-2})$ there by
\eqref{e:central-current} and the relation between
physical and Ernst currents in the proof of
\eqref{e:force-first}. The tangent to the graph
has coefficients of size comparable to $r_0^2$
in $L,\bar L$ by \eqref{e:fixed-area-coordinates}
and \eqref{e:central-graph}. Use the equation for
$\nabla_{\bar L} A$ and allow $O(a_0^2)$ for the
frame connection.

The length $l$ traced by $a$ satisfies
\[
       l=\tfrac12\int e^{\tau/2}|B|\,\dd\tau
                         \le(\sqrt2-1+o(1))a_0 .
\]
For $\omega\ge1+2\delta$ use the maximum bound
$(1+o(1))a_0$ for the two currents in the proof
of \eqref{e:force-first} and $t\ge1/2$.
For $|\omega-1|\le2\delta$ the flux estimate there
gives $l\le C/h$ and $r_0\le C(\delta+h)^{1/3}$,
so it suffices to take $\delta$ small. The change
from Ernst to physical currents costs at most one
in either norm.

Since $\dd a=e^{\tau/2} B\,\dd\tau/2$, integration
of \eqref{e:incident-transport} gives
\[
       e^{3\tau/2}\mathfrak F
          =\tfrac12 a_0^3+\tfrac32\int a^2\,\dd\bar a
                                              +o(a_0^3).
\]
For $a=x+i y$ the real part of the integrand is
$\dd(x^3/3+xy^2)-2y^2\,\dd x$. Since $|y|$ is
bounded by the length already traced,
\[
    \Re(e^{3\tau/2}\mathfrak F)
       \ge \tfrac12(a_0-l)^3-l^3+o(a_0^3)
                                              \gtrsim a_0^3 ,
\]
using $\sqrt2-1<1/(1+2^{1/3})$. The same integral
is bounded in modulus by $(a_0+l)^2l$.
Thus $F_{\rm a}\asymp a_0^3$ and
\eqref{e:force-transfer} gives
$F_{t_{\rm h}}=h^4F_s\asymp h r_0$.
\end{proof}

\begin{corollary}\label{c:incident-dual}
On the same characteristic, for $s\ge\theta$
and $\omega\ge9/10$ the opposite current and
tide satisfy
\[
   |B|\asymp h^{-1},\qquad |\mathfrak F_-|\asymp h^{-3},
   \qquad \mathfrak F_-=\nabla_{\bar L} B+
                          \tfrac12(|B|^2-1)B .
\]
This holds for both the physical and the Ernst map.
\end{corollary}

\begin{proof}
Use a parallel frame along $L$ and set
$b=e^{\tau/2}B/C_h$, with $b=1$ initially and
$C_h\sim2/(3^{1/3}h)$ as in \eqref{e:force-first}.
We show that $b$ traces length $l<0.93$.
Interchanging the two directions in
\eqref{e:incident-transport} then gives
\[
    e^{3\tau/2}\mathfrak F_-/C_h^3
           =\tfrac12+\tfrac32\int b^2\,\dd\bar b+o(1),
\]
using the same initial derivative estimate as above.
Write $b=x+i y$, $a=\int|\dd x|$, $p=\int(\dd x)_+$.
Then $x=1-a+2p$ at the endpoint, and
$2\sup|y|\le \sqrt{l^2-a^2}+|y|$ with the last value
also at the endpoint. Indeed $\int|\dd y|\le\sqrt{l^2-a^2}$.
Thus the real part is at least
\[
   \tfrac12 x^3+\tfrac32 xy^2-3p\sup|y|^2+o(1)
       \ge \tfrac12 x^3-p(l^2-a^2)+o(1)
\]
by completing the square using $x\ge2p$.
This is uniformly positive since for $p>0$
\[
     a^2+\frac{(1-a+2p)^3}{2p}
              \ge a^2+\tfrac{27}4(1-a)^2
              \ge\tfrac{27}{31}>0.93^2 .
\]
At $p=0$ use $x\ge1-l$. The upper bounds
and the lower bound on $|B|$ follow at once.

To bound $l$, reflect to $\sigma=1$ and put
$r=\tau$, $z=2e^{-r}-1$, $R=\log(20/9)$.
On the opposite characteristic from time $r$
back to the graph at time $r_0$, the flux bound
in the proof of \eqref{e:force-first} gives
\[
    C_h^{-2}\int_{r_0}^r e^{-v}|B|^2\,\dd v
       \le\int_{-1}^{-z}|\xi|^{-2/3}\,\dd\xi+o(1)
       =3(1-\sqrt[3]z)+o(1)
\]
with the real cube root. Indeed on the graph
$|A|/C_h,|B|/C_h\to|\xi|^{-1/3}$ away from zero.
The squares are uniformly integrable by
\eqref{e:central-current} and \eqref{e:central-graph},
since the normalized energy in $\dd x$ has bounded
density in the initial label $x$. The flux correction
from the slope is $o(1)$ since $|R_{\rm E}|=o(|U_{\rm E}|)$
on the graph for the Ernst currents. Changing to
physical currents alters either null norm by at most one.

Now $2C_h l=\int e^{r/2}|A|\,\dd r$. Transport
$e^{r/2}A$ from $r_0$ and use Cauchy--Schwarz
first on each opposite characteristic, then in $r$.
Since $r_0=o(1)$ uniformly, we get
\[
   l\le \tfrac12\int_{-1/10}^1
                   \frac{|z|^{-1/3}}{1+z}\,\dd z
      +\tfrac14\left(\int_0^R\frac{e^{2r}-1}2\,\dd r
                \int_0^R 3(1-\sqrt[3]z)\,\dd r\right)^{1/2}+o(1).
\]
For the first term the same uniform integrability
applies since $|\dd z|\lesssim|\dd\xi|$ on the graph.
It is less than $0.73$, and the two factors under
the root are less than $0.59$ and $1.08$.
Use $\int_0^1 z^{-1/3}/(1+z)\,\dd z=\pi/\sqrt3-\log2$
and bound $(1+z)^{-1}$ by $1-z/2$ on $[0,1]$
and $1-10z/9$ on $[-1/10,0]$.
This gives the asserted length bound.
\end{proof}
\subsection{The tide at a moving end of the cut}
\label{s:screen-bound}

There are two terms of cubic size in the
longitudinal tide \eqref{e:force-screen}. Their
relative sign is decisive for a lower bound.
We shall read their sum from a contraction on
a spectral half plane.

\begin{proposition}\label{p:screen-bound}
On the fitted characteristic of
Section~\ref{s:central-force}, as $M\to\infty$
with $0<\omega\le1-\delta$, one has
\begin{equation}\label{e:screen-bound}
         F_{\rm a}\ge (3/16-o(1))|A_{\rm E}|^3 .
\end{equation}
Consequently on the observer in this range
$\Delta^2\mathcal T\asymp 1/M$ for $M$ large.
\end{proposition}

\begin{proof}
Keep $G,G_j,p,\cD$ and $z=\sqrt{w/\omega-1}$
of \eqref{e:force-factor}--\eqref{e:force-hopf},
using reflection as there. Write $Z=Mz$ and
take a subsequence along which
\[
       H(Z)=\lim G(Z/M)G_0^{-1},\qquad
       H_j=\lim M^{-j}G_jG_0^{-1}\quad(0\le j\le3),
\]
where the argument of $G$ is $z$.
Here $H$ is entire with Taylor coefficients $H_j$,
$H(0)=I$, $\det H=1$ and $H$ is unitary on
the imaginary axis. It is real on the real axis.
Indeed the estimate on $V$ following
\eqref{e:force-analytic} gives a uniform bound on
each fixed disk in $Z$ after the reflection there.
After right division by the respective upper
and lower values at zero the jump differs
from the identity by $O(1/M)$ through four
derivatives. Remove this small jump as there
and use interior estimates, then take a diagonal
subsequence. The two sides were complex conjugates
on the positive real axis before passage to the limit.

\smallskip\noindent\emph{A contracting direction.}
There exists a real unit vector $u$ such that
\begin{equation}\label{e:screen-contraction}
            |H(Z)u|\le e^{-c_\delta\Re Z}
                         \qquad(\Re Z\ge0).
\end{equation}
To see this take $Z>0$ on the upper bank.
Write $\chi$ for the disk coordinate
of \eqref{e:force-hopf}, so that
$\chi=1-2Z/M+O_Z(M^{-2})$.
The Poisson majorant of $\log\|\cD\|$ gives
\begin{equation}\label{e:screen-interior}
       \log\|\cD(w)\|\le p(\omega)
                -\frac{2\Re Z}{M} I(\omega)+o(1)
\end{equation}
with $I$ of \eqref{e:force-phase}.
In fact subtract $p(\omega)$ in the Poisson
integral. On $|\theta|\le c_1 M^{-1/2}$,
with $c_1>0$ sufficiently small, the
boundary difference is $O(M\theta^2)$ and
the kernel is bounded by $C_Z M/(1+M^2\theta^2)$.
This part costs $O_Z(M^{-1/2})$. Elsewhere use
\[
    \frac{1-|\chi|^2}{|e^{i\theta}-\chi|^2}
      = \frac{2\Re Z}{M(1-\cos\theta)}
                   (1+O_Z(M^{-1/2})) .
\]
Replacing $p$ by $P$ now costs
$O_Z(M^{-1/2}(1+\log M))$ by \eqref{e:force-factor}.
The corresponding difference of $P$ is
$O(M\theta^2)$ on the whole circle by
\eqref{e:force-corner}, proving
\eqref{e:screen-interior}.

Choose a unit vector $v$ realizing the operator
norm of $\Gamma_+(\omega)^{-1}C_0$. Since
$w=\omega+O_Z(\omega/M^2)$, the local estimates
in the proof of \eqref{e:force-factor} give
\[
  e^{-p(\omega)}
  \big\|\big(\Gamma_+(w)^{-1}-\Gamma_+(\omega)^{-1}\big)
                                              C_0\big\|=o(1).
\]
Indeed the derivative bound there costs
$C e^{P(w)} M/\omega$ and
$P(w)-P(\omega)=O_Z(1/M)$.
Take a limit $u$ of
$e^{-p(\omega)}G_0\Gamma_+(\omega)^{-1} C_0 v$.
It has norm one. Since $\cD=G\Gamma^{-1} C_0$,
\eqref{e:screen-interior} and \eqref{e:force-phase}
give \eqref{e:screen-contraction} on the positive
real axis. The real and imaginary parts
of $u$ must be dependent, since otherwise
the real matrix $H(x)$ would tend to zero as
$x\to+\infty$ in contradiction to its determinant.
Remove a phase to make $u$ real. Since $H$ is
unitary on the imaginary axis and of exponential
type by the bound on $V$, the estimate extends
to the right half plane. Indeed apply the maximum
principle in each quadrant to $e^{c_\delta Z}H(Z)u$
times $\exp(-\epsilon(e^{\mp i\pi/4}Z)^{3/2})$,
then let $\epsilon\downarrow0$.

\smallskip\noindent\emph{The third coefficient.}
Set $f(Z)=H(Z)u$, $a=H_1u$, $d_2=H_2u$,
$d_3=H_3u$. The kernel on the right half plane
\[
           \frac{1-f(W)^*f(Z)}{\bar W+Z}
\]
is positive. For example multiplication by
the row $f^t$ from two copies of the Hardy
space to one is contractive by
\eqref{e:screen-contraction}. Apply its adjoint
to linear combinations of the reproducing
kernels $(\bar W+Z)^{-1}$.
On the real axis the quotient is regular at
$(0,0)$ since $f(-x)^t f(x)=1$ by unitarity
on the imaginary axis and reality. In particular
$u\cdot d_2=|a|^2/2$. Taking the value and first
difference quotient at positive points tending
to zero gives the positive semidefinite matrix
\[
       \begin{pmatrix}
         -u\cdot a&-|a|^2/2\\
         -|a|^2/2&u\cdot d_3-a\cdot d_2
       \end{pmatrix}.
\]
Thus $u\cdot d_3-a\cdot d_2\ge |a|^3/4$.

Put $B=S(A_{\rm E})$. We have $G_1=B G_0$,
so $H_1$ is symmetric and
$|a|=\lim |A_{\rm E}|/M>0$ by
\eqref{e:force-current}. In \eqref{e:force-lax}
the constant and linear coefficients give
\[
 \begin{aligned}
       2 G_0'&=B G_1-2 G_2+O(M),\\
       2 G_1'&=B G_2-3 G_3+O(M^2) .
 \end{aligned}
\]
Consequently
\[
     M^{-3}\left(B'+\tfrac12|A_{\rm E}|^2B\right)
                    \longrightarrow \tfrac32(H_1 H_2-H_3) .
\]
The quadratic form on $u$ is at most $-3|a|^3/8$.
The change from $A_{\rm E}$ to $A$ in
\eqref{e:force-screen} is an isometry followed
by a constant translation. Both the translation
and the connection cost $O(M^2)$ in the cubic
expression. This proves \eqref{e:screen-bound}.
Finally $\mathcal R_h\asymp M^{-2}$ by
\eqref{e:force-transfer}, using
\eqref{e:force-current} over the next $M^{-2}$
units of $\tau$ for the lower bound, and the
upper bound at the end of Section~\ref{s:central-force}.
The errors in the comparison are exponentially
small and $M=O(1/h)$, proving the assertion
on the actual observer.
\end{proof}
\subsection{A possible zero within a tidal peak}
\label{s:peak-zeros}

The limiting tidal matrix can vanish at a single
point of the wave. We locate that point and show
that even a short average detects the wave there.

Use $t=aT$, $x=\sigma aX$ in \eqref{e:wave-metric}
and write $\delta=f(0)$ in \eqref{e:profile-translation}.
On the incident ray $x=-t$ the Ernst height is
$e^{p_{\rm E}}=D(t)/D(0)$ with
\[
     B=\cosh t-\beta\sinh t,\quad D=BF+\gamma g,
     \quad F=\cosh f,\quad g=\sinh f,\quad
                        \beta^2+\gamma^2=1 .
\]
Indeed on the unit hyperboloid the height
exponential is a positive null linear form
(the sum of the first two coordinates in
adapted axes). Use the coordinates
$(F\cosh x,F\sinh x,g)$ and normalize the form
to one at the origin of the wave. This allows all
placements in Theorem~\ref{t:wave-geometry}.
For the prescriptions of Theorem~\ref{t:central-rapidity}
we have
\[
       (\beta,\gamma)=(\sech y,\tanh y),\qquad
                         \delta=\bar y-y
\]
by \eqref{e:wave-height}. Write $\mathcal M$ for
the limit of $\Delta^2\mathcal T$ in \eqref{e:force-model}.

\begin{proposition}\label{p:peak-zeros}
For sufficiently small $|\delta|$ there are analytic
functions $t_0(\delta),y_0(\delta)$ such that on
every compact interval of $T>0$,
\begin{equation}\label{e:peak-distance}
   \mathcal M\asymp |t-t_0(\delta)|
       +|\beta-\sech y_0(\delta)|+|\gamma-\tanh y_0(\delta)|.
\end{equation}
With $J=J_0(3)$ and $J'=J_0'(3)$ for the Bessel
function of order zero,
\begin{equation}\label{e:peak-zero}
 \begin{aligned}
   y_0(\delta)&=c_0\delta+O(\delta^3),
       &0<c_0&=e^{-3}\big(J/3-7J'/9\big)<1/100,\\
   t_0(\delta)&=3-c_1\delta^2+O(\delta^4),
       &c_1&=\tfrac32(J^2+J'^2)
               +\tfrac23\big(J'^2+(2J+J'/3)^2\big).
 \end{aligned}
\end{equation}
For all the observers of Theorem~\ref{t:affine-curvature},
take $\eta_0$ sufficiently small and fix
$K\Subset(0,\infty)$. In $u=-\log\Delta$ on
sufficiently late steps, whenever $T(u)\in K$,
\begin{equation}\label{e:peak-window}
      \frac{1}{2\rho}\int_{u-\rho}^{u+\rho}
          e^{-2v}\mathcal T(v)\,\dd v\ge c_K\rho
                           \qquad(0<\rho\le1).
\end{equation}
\end{proposition}

\begin{proof}
We compute the matrix $M=N_{\rm area}^2\cW$ also
for use with the invariant traces. Reflect to $\sigma=1$.
Put $\ell=tf'$, $k=tF$, $d=(\ell^2+k^2)/4$ and
\[
        w=c-i s=\frac{-B'-i(Bg+\gamma F)}{BF+\gamma g}.
\]
Then $|w|=1$ and $w_x=i(Fs-g)w$, using
$B(-x),B'(-x)$ for the spatial derivative.
Up to conjugation the Ernst currents are $R=kw$,
$U=-i\ell w$. Indeed the height gives the real
parts, and the two directions are orthogonal in
the metric $\dd f^2+F^2\dd x^2$. With $V=(\ell,k,0)^t$
and $P=\tfrac34 VV^t-dI$, substitution in
\eqref{e:amplitude-weyl} gives
\begin{equation}\label{e:peak-matrix}
   M=w^2 P-iwQ,\qquad
   2Q=\begin{pmatrix}
        d\ell+tkg+\ell & dk-t\ell g & 0\\
        dk-t\ell g & -d\ell-tkg & 0\\
        0&0&-\ell
       \end{pmatrix}.
\end{equation}

Put $I(0)=0$, $I'=e^\Psi D/D(0)$ with $\Psi$
of \eqref{e:length-shape}. Set $n=\Psi'=2d/t$
and $L=2i g+i f'/(t(F+i f'))$. Then
\[
    H=\bar w(F+i f'),\qquad
    Z=n+L-\tfrac32 H,\qquad
    \mathcal M=\tfrac12(I/I')^2|H|\,|Z| .
\]
Indeed by \eqref{e:peak-matrix} the complex screen
entry $M_{11}-M_{22}+2i M_{12}$ is
$t^2\overline{HZ}/2$. Use the length factor
$I/(tI')$ of \eqref{e:force-model} as verified below.

As $\Re L=f'^2/(t|H|^2)\ge0$ and $|H|\ge1$,
a zero of $Z$ requires $t\le3$. The formulas
are analytic through $t=0$, also in $\delta$ by
the iteration after \eqref{e:profile-product}.
At $\delta=0$ we have $2Z=t+3(B'-i\gamma)/B$.
Its sole zero for $t\ge0$ is $t=3$, $\beta=1$,
$\gamma=0$. Near this point use $(\beta,\gamma)=
(\sech y,\tanh y)$. The differential of $2Z$ in
$(t,y)$ is $\dd t-3i e^3\,\dd y$. The implicit
function theorem and compactness give
\eqref{e:peak-distance}, since $I/I'$ is positive
on compact positive intervals. In particular the
matrix has nonzero derivative at its zero.

Reversing $(y,\delta)$ conjugates $Z$, so $t_0$
is even and $y_0$ odd. Linearizing the wave
equation gives $f=\delta J_0(t)+O(\delta^3)$.
At $t=3$ the linear part of $\Im Z$ is
$(J/2-7J'/6)\delta-3e^3y/2$. The terms through
degrees eight and ten of the alternating series
for $J_0$ and their derivatives give
$-.261<J<-.256$, $-.341<J'<-.326$.
At the zero, $\Im H=2\Im L/3$ and
\[
   t|H|^2+2f'^2/(t|H|^2)=3\sqrt{|H|^2-(\Im H)^2}.
\]
Using $|H|^2=1+\delta^2(J^2+J'^2)+O(\delta^4)$,
$\Im L=\delta(2J+J'/3)+O(\delta^3)$ gives
\eqref{e:peak-zero}.

For the window take any sequence with $T(u)\in K$
and pass to a limiting wave and centre $t_*>0$.
In $r=e^{u-v}$ the curves converge with one
derivative on $[e^{-1},e]$ to the ray with
$I(t)=r I(t_*)$. Indeed in \eqref{e:force-transfer}
$k_0$ tends to $1+tD'/D+t\Psi'$ as in the proof
of \eqref{e:length-wave}. Hence
$\mathcal R_h\to I/(tI')$ and
$\dd\log r/\dd t=1/(t\mathcal R_h)$ in the fitted
clock. The integral $I$ increases from zero to
infinity. The actual chart time agrees to $o(1)$
through one derivative by the velocity and
displacement comparison in Theorem~\ref{t:wave-geometry}.

In parallel frames the matrices with norms
$e^{-2v}\mathcal T(v)$ therefore converge in
$C^1$ in $v-u$ to the limiting matrix of norm
$\mathcal M$, with an extra zero direction for
unit mass. Indeed use the parallel screen argument
of Theorem~\ref{t:plane-waves} with $b=e^{-u}$.
The limiting tangent is null, so for unit mass
$b/\lambda_h\to0$ by taking its squared norm.
The affine geodesic and parallel transport
equations and $C^4$ metric convergence give the
extra derivative, also in entries with the
additional vector replaced by $(b/\lambda_h)N$.
Multiply the matrices in $r$ units by $r^2$.

If the average divided by $\rho$ tended to zero,
the half widths would have to tend to zero and
the limiting matrix vanish at the centre. Some
entry then has derivative bounded away from zero
throughout the shrinking windows. Pairing the
values at $u\pm w$, $0<w<\rho$, bounds the sum
of their norms below by a positive multiple of
$w$, a contradiction upon integration.
\end{proof}

\subsection{Zeros of the two Weyl traces}

Use $\mathcal I_2=\tr M^2$ and $\mathcal I_3=\det M$
in the same area lapse units.
For the actual readings take $N_{\rm area}=N_s/\sqrt{f_+f_-}$
with the fitted coefficients at equal harmonic time.
Keep the circle of placements $(\beta,\gamma)$ above.
For either invariant the two placements at which
it vanishes give the same time in the wave.

\begin{proposition}\label{p:trace-zeros}
Put $t_2^*=2\sqrt3$, $t_3^*=2\sqrt2$.
For sufficiently small $|\delta|$ each model
invariant $\mathcal I_\nu$, $\nu=2,3$, has
exactly two zeros in $(0,\infty)\times S^1$,
given by analytic functions
\[
    t=t_\nu(\delta)=t_\nu^*+O(\delta^2),\qquad
    (\beta,\gamma)=P_{\nu,\epsilon}(\delta)
           =(\epsilon,0)+O(\delta),\qquad\epsilon=\pm1 .
\]
On every compact positive time interval,
\begin{equation}\label{e:trace-distance}
   |\mathcal I_\nu|\asymp |t-t_\nu(\delta)|+
       \min_{\epsilon=\pm1}|(\beta,\gamma)-P_{\nu,\epsilon}(\delta)| .
\end{equation}
Write $P_{\nu,+}=(\sech y_\nu,\tanh y_\nu)$. Then
\begin{equation}\label{e:trace-slopes}
    0<y_\nu'(\delta)<1/50,\qquad
    y_\nu'(0)=e^{-t_\nu^*}\left(
          \tfrac{\nu-2}2 J_0(t_\nu^*)-\tfrac{t_\nu^*}4 J_0'(t_\nu^*)\right).
\end{equation}
For $\delta\ne0$ and any one placement at most one
of $\mathcal M,\mathcal I_2,\mathcal I_3$ vanishes
anywhere on the limiting ray.

For every observer in Proposition~\ref{p:peak-zeros},
whenever $T(u)\in K$ as there, the actual readings satisfy
\begin{equation}\label{e:trace-window}
    \frac1{2r}\int_{u-r}^{u+r}
          \log^-|\mathcal I_\nu(v)|\,\dd v
          \le C_K+\log(1/r),\qquad 0<r\le1,
\end{equation}
where $\log^-z=\max(0,-\log z)$ and $\log^-0=+\infty$.
\end{proposition}

\begin{proof}
By \eqref{e:peak-matrix} the two polynomials
have the common form
\begin{equation}\label{e:trace-placement}
\begin{aligned}
  Z_2&=\mathcal I_2/w^3,\qquad
  Z_3=\mathcal I_3/\big(w^4(dw-i\ell/2)\big),\\
  Z_\nu&=(A_\nu-C_\nu)c-i\big((A_\nu+C_\nu)s+E_\nu\big),\\
  A_2&=6d^2,\qquad C_2=\tr Q^2,\qquad
  E_2=2\tr(PQ)=3d(d\ell-tkg)+3\ell^3/4,\\
  A_3&=2d^2,\qquad C_3=C_2/2-\ell^2/4,\qquad
  E_3=E_2/2-d\ell .
\end{aligned}
\end{equation}
Since $|f|=O(|\delta|)$ and
$|f'|\lesssim|\delta|\min(t,1)$ by the energy
and the equation, $|\ell|\lesssim|\delta|d$ and uniformly
for all $t>0$
\[
       C_\nu/A_\nu=d/(5-\nu)+O(\delta^2),\qquad
       |E_\nu|/(A_\nu+C_\nu)=O(|\delta|).
\]
Hence a zero requires $s=O(|\delta|)$ and
$A_\nu=C_\nu$, the latter fixing $t$ near
$t_\nu^*$ independently of placement.

At $\delta=0$ these conditions give just the
two points stated. At either point with $x=-t$,
$\dd s=e^{\epsilon t_\nu^*}\dd\gamma+J_0(t_\nu^*)\,\dd\delta$
since $f=\delta J_0(t)+O(\delta^3)$. Thus
\[
   \dd(Z_\nu/A_\nu)=-2\epsilon\,\dd t/t_\nu^*
      -2i\left[e^{\epsilon t_\nu^*}\dd\gamma+
       \left(\tfrac{t_\nu^*}4J_0'(t_\nu^*)-
                       \tfrac{\nu-2}2J_0(t_\nu^*)\right)\dd\delta\right].
\]
The implicit function theorem gives the zeros,
\eqref{e:trace-distance} and the slopes. The terms
through degree twelve in the alternating series
for $J_0$ and their derivatives give
$0.004<y_2'(0)<0.005$ and $0.010<y_3'(0)<0.012$.
These are separated from $0.008<y_0'(0)<0.009$
by the bounds in the proof of \eqref{e:peak-zero}.
On the negative branch the slopes of $\gamma$
are $e^{2t_\nu^*}y_\nu'(0)$, also distinct since
$e^{4(\sqrt3-\sqrt2)}>3$. Thus all five placements
are distinct for sufficiently small nonzero $\delta$.

Finally the convergence in the proof of
\eqref{e:peak-window} applies in $C^1$ to the two
invariants in the constant units $\lambda_h$
by Theorem~\ref{t:wave-geometry}. The area lapse
divided by $\lambda_h$ stays bounded above and
below by \eqref{e:wave-normalize} and the lapse
comparison preceding \eqref{e:intrinsic-lapse}.
In the limit the clock has nonzero derivative and
each zero on a ray is simple. Thus on $[u-1,u+1]$
the length where $|\mathcal I_\nu|<b$ is at most
$C_K b$. Indeed after extraction a real component
in constant units is strictly monotone with
derivative bounded away from zero near a limiting
zero, and the modulus is bounded below elsewhere.
Integrating $\min(2r,C_K e^{-z})$ for $z>0$ gives
\eqref{e:trace-window}.
\end{proof}
\subsection{The decline and the change of axis}

We give the remaining estimates for
Theorem~\ref{t:least-tide}. As usual $h=h_j$,
$\bar h=h_{j+1}$, $L=L_j=\log(1/h)$ and
$\cB=3L_{j+1}$. Put $T'=\tau_*+v$ at and
after $s_*$. Read $T=t_a/l_h$ on the fitted
characteristic up to $s_*$ and as in
Proposition~\ref{p:grazing-clock} thereafter.
The two readings agree to relative $o(1)$
at $s_*$. From any fixed small $T$ down to
$T'=3\cB/5$ we have
\begin{equation}\label{e:decline-clock}
   \Delta\asymp e^{-u_j} T,\qquad
   \Delta_D\asymp e^{-u_j}D\asymp\bar h^7 Q_j ,
\end{equation}
where $D$ is from \eqref{e:grazing-scale} and
$Q_j$ from \eqref{e:record-peak-time}. Indeed
apply the density comparison in the proof of
\eqref{e:timing-tail} up to the common section.
There the remaining length is comparable to
the density by \eqref{e:affine-switch}. Beyond
it use the same equation with
$H_v\asymp p e^{-T'}$.

We claim that as $T\to0$ in this interval,
\begin{equation}\label{e:decline-force}
   P(u)\asymp
   \begin{cases}
       T^2 & LT\to\infty,\\
       T/L & LT\to0,\quad T/D\to\infty,\\
       \bar h & T/D\to0 .
   \end{cases}
\end{equation}
If $T/D$ stays in a compact positive interval,
use \eqref{e:grazing-profile} instead.
The last comparison in \eqref{e:decline-force}
persists to the next entry.

First work up to $s_*$. By \eqref{e:amplitude-matrix}
the complex longitudinal tide of
Theorem~\ref{t:grazing} on the characteristic
in area units is
\begin{equation}\label{e:decline-complex}
      3m_0T^2-\tfrac12\sigma T s_h+
                  O(T^3+L^{-1}T^{7/4})
\end{equation}
with $s_h$ the coefficient in
\eqref{e:amplitude-axis}, $|s_h|\asymp1/L$.
Here $\mathcal R_h\asymp1$ by the same density
estimate. Use \eqref{e:force-transfer}, taking
$\epsilon$ small enough that $e^{-a/h^2}=o(e^{-2\tau_*})$.
Indeed the rates of exponential smallness in
that comparison can be kept fixed while
$\tau_*=O(\epsilon h^{-2})$. In
\eqref{e:central-curve-end} the errors are
bounded using \eqref{e:long-decay} and
\eqref{e:return-budget}, with
$\Lambda\ge h^{-2}$ and losses at most
$C(\delta+\sqrt\epsilon)\Lambda$ in the
exponents. The terminal displacement is
$O(\bar h e^{C\nu\Pi})$ with
$\cB\sim\mathscr A/h^2$.
This proves the first two comparisons up to
the common section.

From $s_*$ to $T'=3\cB/10$ use the velocity
comparison in the proof of \eqref{e:grazing-track}.
It gives $|\xi+\sigma t_a|+|y-y_*|=O(\bar h)$
throughout. Return to the central parameter
and the characteristic at the same area time.
The error in the area matrix costs at most
$C\bar h e^{C\nu\Pi}$ by the estimates for
\eqref{e:return-weak-current} in unscaled
coordinates. In fact one can join the two
points inside the margin by
\eqref{e:return-aperture}, or apply
\eqref{e:small-angle-time} directly with
parameter derivatives on the joining segment.
This error is $o(T/L)$ since $t_a\gtrsim\bar h^{9/10}$.
The same holds for the cost of replacing
the actual direction by the longitudinal null
direction, using $O(e^{-(1-C\nu)\Pi}/t_a)$ as in
the proof of \eqref{e:grazing-direction}. The
boost tends to the identity and
$\Delta H_v/N_v^2\asymp1$. Thus
\eqref{e:decline-complex} gives the second
comparison here too.

On the overlapping interval
$\cB/7\le T'\le3\cB/5$ we can use the full
displacement. In the notation of
\eqref{e:grazing-matrix}, for some $\ep>0$,
\begin{equation}\label{e:decline-matrix}
   \frac{N_{\rm area}^2\cW}{W_0}=
     \begin{pmatrix}
       x+\zeta&i\sigma x&0\\
       i\sigma x&0&0\\
       0&0&-x-\zeta
     \end{pmatrix}
       +O\big((1+x)\bar h^\ep\big),
                       \qquad x=T/D .
\end{equation}
To verify the uniform error put $d=t_a+\bar h$.
The estimates for \eqref{e:grazing-track} give
$|w-w_*|\le C d$ and
\[
       \xi_\infty(w)=\xi_f-\sigma t_a+
              O\big((t_a^2+e^{-\Pi})e^{C\nu\Pi}\big).
\]
Indeed the terminal margin in the original labels
exceeds $Cd$ since $\tau_*\le\cB/20$ and the
remaining losses can be arbitrarily small.
Taylor expansion gives
\[
     P_1(w)=\bar h\bar x\,\omega-\sigma a\,t_a
               +O\big((d^2+\bar h^{3/2})e^{C\nu\Pi}\big).
\]
In the proof of \eqref{e:grazing-currents}
we have $R=O(e^{-v+C\nu\Pi})$ with its derivatives
and
\[
     e^{-2v}/t_a\lesssim e^{2\tau_*-T'}\le e^{-3\cB/70}.
\]
Thus backward integration at fixed labels gives
$U=O(d e^{C\nu\Pi})$ and then
\[
   U+2\overline{P_1(w)}=O\big((d^2+e^{-2v})e^{C\nu\Pi}\big),
       \qquad U_\xi+2\bar a=O(d e^{C\nu\Pi}).
\]
For the derivative the differentiated $Q(U)$
costs $O(d e^{C\nu\Pi})$, and the change of
longitudinal coordinate and of time costs the
same as in that proof. The errors in
\eqref{e:amplitude-weyl} after retaining
$U,TU_X$ to first order are therefore
$O(d\bar h^\ep)$, including comparison with the
actual curvature by \eqref{e:return-flat-gap}.
Since $|W_0|(1+x)\gtrsim d$ this proves
\eqref{e:decline-matrix}.

The direction is longitudinal up to $o(1)$
throughout this interval. This gives
$P\asymp\bar h(1+x)$ if $x\to\infty$ or
$x\to0$. Finally for $T'\ge11\cB/20$
apply \eqref{e:affine-late} and the screen
calculation of \eqref{e:record-shape}.
The first component of the direction is $o(1)$
by \eqref{e:return-damped} and \eqref{e:affine-switch}.
Hence the screen factor multiplying the modulus
of the diagonal entry stays between $1-o(1)$
and $2+o(1)$ for the entire change of axis.
This proves \eqref{e:decline-force}.

There is one further range where the two terms
in \eqref{e:decline-complex} can cancel. For
$LT$ in a fixed compact subinterval of
$(0,\infty)$,
\begin{equation}\label{e:decline-average}
     \frac1{2r}\int_{u-r}^{u+r}P(v)\,\dd v
                         \gtrsim r/L^2,\qquad 0<r\le1 .
\end{equation}
Indeed write $q=LT$. In units of $L^{-2}$
the complex expression in \eqref{e:decline-complex}
equals
\[
                  3m_0 q^2-\sigma Ls_h q/2+o(1)
\]
in $C^1$ on these compact intervals, also for
the longitudinal screen of the actual metric.
Use the derivative comparison after
\eqref{e:era-argument}. The change to the
actual direction here costs exponentially
little through one derivative by the same
transport estimates. One may take the two
transverse components of the matrix with
spatial columns in Section~\ref{s:affine-tides},
after boosting to the area frame, and remove
the positive affine density factor, bounded
above and below after normalization. Equivalently
the longitudinal screen gives the two components
up to an exponentially small error in $C^1$.
The relation $\dd\log q/\dd u=-\mathcal R_h$
has $\mathcal R_h\to1$ by \eqref{e:timing-tail}
and its proof. Thus the full windows stay in a
larger compact interval, and in the limit the
polynomial has at most a simple zero there.
The last argument of Proposition~\ref{p:peak-zeros}
proves \eqref{e:decline-average}.

\subsection{Pointwise observations}

We can keep the zeros of the tide and the two
Weyl traces at a distance from the observer while
retaining the full range of the index. Use the bounded
phase targets $y_j$ of
Section~\ref{s:speciality-range}, with
$\delta_j=y_{j+1}-y_j$. Choose the sequence
$\rho_j\downarrow0$ of the proof of
Theorem~\ref{t:central-pulses} sufficiently slow.
In the adjustment of those targets we can ensure
\begin{equation}\label{e:decline-avoid}
     \dist\big(y_j,\{0,y_0(\delta_j),
                            y_2(\delta_j),y_3(\delta_j)\}\big)\ge\rho_j .
\end{equation}
In fact using the original increments first,
move each target by at most $7\rho_j$ to stay
at least $3\rho_j/2$ from all four exceptional values.
The increments then change by at most $14\rho_j$
and all three slopes have modulus less than $1/50$
by \eqref{e:peak-zero} and \eqref{e:trace-slopes}.
The prescribed crossings and amplitude sequence
are unaffected to $o(1)$, and the intermediate
targets at the ends of the blocks still tend
to zero.

On compact positive intervals of $T$ this gives
\begin{equation}\label{e:decline-compact}
                P,\ |\mathcal I_2|,\ |\mathcal I_3|\gtrsim\rho_j
\end{equation}
by \eqref{e:peak-distance} and \eqref{e:trace-distance}.
Indeed $\beta=\sech y_j$ stays bounded below,
so only the positive branch of either zero is relevant.
On compact positive intervals of $LT$ we get
$P\gtrsim\rho_j/L^2$, since the distance of
$\sigma Ls_h/(2m_0)$ from the real axis is
bounded below by $c|y_j|$ up to $o(\rho_j)$
by \eqref{e:speciality-coefficients} and
\eqref{e:speciality-angle}.
Here we take $\rho_j\ge1/(j+1)$ slowly decreasing
enough that the errors in these convergences
are $o(\rho_j)$ in the respective units, including
the error in following the targets. This is
possible as in \eqref{e:record-average}, since
the convergence after extraction holds for
every sequence of bounded targets with the same
bound, and one may exhaust the two half lines by
countably many compact intervals. Only these
limiting approximations and the error in
\eqref{e:central-add} need this precision.
The changes of size $O(\rho_j)$ in the targets
themselves are included before applying the
phase control.

\subsection{The lower growth rate}

\begin{proof}[Proof of Theorem~\ref{t:least-tide}]
Write $u_D=u_{D,j}$ for the time
in \eqref{e:grazing-date} and $\beta_j$ for
the inclination ratio in \eqref{e:grazing-scale}.
We use first the following orders, with the sum
starting at a fixed late step,
\begin{equation}\label{e:decline-multipliers}
 \begin{aligned}
   u_j&=6L_{j+1}+O(L_j),&
   u_D&=7L_{j+1}-\log Q_j+O(1),\\
   -\tfrac17\log Q_j&=2\sum_{k\le j}L_k+O(j),&
    \log|\beta_j|&=-\tfrac52 L_j-\tfrac12\sum_{k<j}L_k+O(j).
 \end{aligned}
\end{equation}
The first three follow from \eqref{e:record-peak-time}
and \eqref{e:decline-clock}, since
$Q_{j+1}\asymp h_{j+1}^{14}Q_j$.
For the last, \eqref{e:grazing-inclination}
and \eqref{e:axis-slope-gain} give
\[
        |\beta_j|\asymp h_j^{5/2}L_j|\beta_{j-1}|.
\]
Indeed the inclination estimate for the preceding
step holds throughout its output box, so that it
applies to $a_2^\circ$ in this step. Use
$\log L_j=2L_{j-1}+O(1)$ by \eqref{e:axis-action}.

\smallskip\noindent\emph{Between the marks.}
We verify \eqref{e:least-tide} along arbitrary
sequences of observations. The half width is
$r=u^{-b}$, interpreted as zero for the pointwise
conclusion with \eqref{e:decline-avoid}.
In a bounded interval of $u-u_j$ the variable
$T$ stays in a compact positive interval by
the integral clock in the proof of
Proposition~\ref{p:peak-zeros}. There use
\eqref{e:peak-window} or the pointwise estimate
above, with \eqref{e:force-peak} for the upper bound.
For $T\to0$ and $LT$ bounded below,
$u-u_j=O(\log L)$ by \eqref{e:decline-clock}.
Use \eqref{e:decline-average} and
\eqref{e:decline-force}, or again the
pointwise bound. In all cases we obtain
$|\log P_b|=O_b(\log u)$.

In the rest of the decline up to the minimum,
if $T/D\to\infty$ and $LT\to0$, we have
$P_b\asymp T/L$ and $u-u_j=-\log T+O(1)$.
Indeed the time interval being averaged changes
$T$ by at most a bounded factor by
\eqref{e:decline-clock}. At bounded $u-u_D$,
\eqref{e:grazing-profile} gives
\begin{equation}\label{e:decline-minimum}
       e^{u/7}P_b(u)\asymp
             Q_j^{-1/7}\big(|\beta_j|+r+|u-u_D|\big).
\end{equation}
Here $\rho=e^{u_D-u}$, so that averaging
$|\rho-1|$ gives the last two terms up to
bounded factors. At $u-u_D\to+\infty$ we have
$P_b\asymp\bar h$ through the next entry and
up to $s=\theta/2$ of the next step. This
follows from \eqref{e:decline-force} and
\eqref{e:incident-lower}, using \eqref{e:affine-switch}
at the change of clock. This proves
\eqref{e:least-tide} so far by
\eqref{e:decline-multipliers} and $D\asymp L\bar h$.

For the rest up to $u_{j+1}$ we have
$u\gtrsim\bar h^{-2}$ and $u_j=O(\log u)$.
The force $P_b$ is bounded above and bounded
below by a fixed power of $1/u$.
Indeed up to the next wave use Propositions
\ref{p:incident-lower} and~\ref{p:screen-bound}
with $M\le C/\bar h$. If the distance in $u$
to the next mark tends to infinity these estimates
apply on the whole averaging interval, since
$T\to\infty$ implies $M\to\infty$ on the second
range. At bounded distance use the estimates
on compact positive $T$ intervals again. This
proves \eqref{e:least-tide}, and hence
\eqref{e:least-exponents} since the largest
relative loss is $1/7$, attained at
$u=7u_j/6$ to leading order.

\smallskip\noindent\emph{Logarithmic orders.}
It suffices to consider $u/u_j\to7/6$ by
\eqref{e:least-tide}. At bounded $u-u_D$
the smallest order in \eqref{e:decline-minimum}
is attained at $u_D$ up to constant factors.
When $|u-u_D|\to\infty$ with $u/u_j\to7/6$,
\eqref{e:decline-clock} and \eqref{e:decline-force}
give
\[
   e^{u/7}P_b(u)\asymp Q_j^{-1/7}
   \begin{cases}
          e^{6(u_D-u)/7}&u<u_D,\\
          e^{(u-u_D)/7}&u>u_D .
   \end{cases}
\]
Thus throughout this range the logarithm is
at least
\begin{equation}\label{e:decline-sharp}
     -\tfrac17\log Q_j+
        \log\big(|\beta_j|+u^{-b}\big)-O(1),
\end{equation}
with equality up to $O(1)$ at $u_D$.

Now $\log_i u=2L_{j+1-i}+O_i(1)$ for each fixed
$i\ge1$ as in the proof of \eqref{e:peak-clock}.
In \eqref{e:decline-sharp} the term $u^{-b}$
dominates for $b\le5/4$, including equality
because of the negative sum in
$\log|\beta_j|$ in \eqref{e:decline-multipliers}.
For $b>5/4$ the inclination term dominates.
Substitution gives in both cases
\[
       2\alpha L_j+2\alpha'\sum_{k<j}L_k+O(j)
        =\alpha\log u+\alpha'\sum_{i=2}^{m+1}\log_i u
                       +o(\log_{m+1} u).
\]
This proves \eqref{e:least-logs}.

Finally for $b=\infty$ every minimizer between
marks has $\rho\to1$, by the strict loss away
from $u_D$ in the preceding estimates.
The branch argument of Theorem~\ref{t:grazing}
now applies to
$\rho^{-2/7}((\rho-1)^2+\beta_j^2)$.
Strict convexity gives uniqueness, and
differentiation gives
\[
       \rho=1+\beta_j^2/7+o(\beta_j^2),\qquad
       \min_{[u_j,u_{j+1}]}\Delta^{13/7}\mathcal T
                         \sim 3^{1/3}\bar h|\beta_j|\Delta_D^{-1/7}.
\]
\end{proof}
\subsection{Two successive tidal minima}
\label{s:valley-record}

The ordered values of the tidal force alone
determine the wave amplitudes. Two successive
drops from a running maximum give one amplitude.
The side on which the speciality index passes
one carries a further sign. One can choose
this sign independently at each return.

Use the local events of Theorem~\ref{t:grazing}.
Write $C_j$ for the crossing of $\Re\SI=1$
there and take $\mathcal T_{+,j}$ to be the
largest peak near $\rho=2$. Fix an orientation
along the ray and put
\[
     r_j=\frac{\mathcal T_{-,j}}{4\mathcal T_{+,j}},
     \qquad s_j=-\tfrac13\Im\SI(C_j),\qquad
     I_j=|\II(C_j)|,\qquad
     f(a)=\sqrt{a(e^{\pi a}-1)} .
\]

\begin{theorem}\label{t:valley-record}
For every observer of Theorem~\ref{t:grazing},
the ordered values of $\mathcal T$ on any tail,
in any fixed units, determine $\eta_j^2+o(1)$
up to an integer shift. No clock or prior
marking is needed. In particular for a finite
alphabet one recovers every sufficiently late
prescribed amplitude.
These same observations determine $v_j$ to
$o(1)$ up to a common additive constant, and
$b_j^2,|\sin\varphi_j|$ to $o(1)$. For bounded
phase prescriptions they determine each pair
$(Y_j,Y_{j+1})$ to $o(1)$ up to simultaneous sign.

More precisely, define $\widetilde h_j>0$ by
any of the three readings
\begin{equation}\label{e:valley-units}
  \frac{\mathscr A}{3\widetilde h_j^2}\in
    \left\{\frac1{13}\log\frac{\mathcal T_{+,j}}{\mathcal T_{+,j-1}},
    \quad \frac1{14}\log\frac{I_j}{I_{j-1}},
    \quad \frac25\log\frac1{|s_{j+1}|}\right\}.
\end{equation}
For $q_j=r_j$ or $q_j=|s_j|$ the selected
coordinate $\eta_j$ satisfies
\begin{equation}\label{e:valley-inverse}
   f(\eta_j^2)=
     \frac{2\gamma}{\widetilde h_j^{5/2}\log(1/\widetilde h_j)}
                    \frac{q_j}{q_{j-1}}+o(1),\qquad
   \sgn(s_j s_{j-1})=-(-1)^{n_j},
\end{equation}
where $n_j$ is the integer of
Proposition~\ref{p:axis-constant}.
Thus for the amplitude prescriptions one recovers
$a_j+o(1)$ even from three successive values
of $\SI$ at the indicated crossings.

One can prescribe the signs of $s_j$ arbitrarily
on the late steps with all the conclusions of
Theorem~\ref{t:central-rapidity} or
Theorem~\ref{t:speciality-range}, including
the pointwise conclusion of Theorem~\ref{t:least-tide}
in the latter case.
The ordered complex Weyl traces on any tail
suffice to locate the crossings without a clock,
up to the choice of the first step.
\end{theorem}

\begin{proof}
Use $L_j=\log(1/h_j)$. In the orientation of
the entering axes, \eqref{e:flat-weyl} and
\eqref{e:amplitude-weyl} both use the curl of
$K_{\rm g}$ for the magnetic part. The rotation
to the triangular axes $A,B,\xi$ preserves
orientation. Thus with $\iota_j$ of
\eqref{e:central-signed} we have
\[
      s_j\sim\iota_j\beta_j,\qquad
      r_j\sim|\beta_j|,\qquad \iota_{j+1}=-\iota_j .
\]
By \eqref{e:grazing-inclination} the entering
$a_2^\circ$ satisfies $\sqrt{h_j}/a_2^\circ\sim\beta_{j-1}$.
Indeed the variation of $a_2/\sqrt{h_j}$ over
the new box is $o(1)$ by the inclination
calculation in the proof of \eqref{e:axis-slope-gain},
while its modulus tends to infinity. Hence
\eqref{e:axis-constant-gain} gives
\begin{equation}\label{e:valley-transfer}
     \frac{\beta_j}{\beta_{j-1}}\sim
        (-1)^{n_j}\frac{f(\eta_j^2)}{2\gamma}
                                    h_j^{5/2}L_j .
\end{equation}
In particular $-\log|s_{j+1}|\sim5L_{j+1}/2$
since $|\log|\beta_j||=O(L_j)$ and
$3h_j^2 L_{j+1}\to\mathscr A$.

By \eqref{e:grazing-date} and
\eqref{e:peak-coefficient}, $u_D\sim7L_{j+1}$.
Thus $\log\mathcal T_{+,j}\sim13L_{j+1}$
by \eqref{e:grazing-profile} and
$\log I_j\sim14L_{j+1}$ by
$\Delta^2 I_j\asymp(h_j p)^{-2}$ at $C_j$.
This proves $\widetilde h_j\sim h_j$ in every case and
gives \eqref{e:valley-inverse}. The function $f$
is strictly increasing on the positive axis and
$\eta_j^2=a_j+o(1)$ in the prescriptions.

\smallskip\noindent\emph{Recognizing the drops.}
Let $M$ be the running supremum of $\mathcal T$.
Keep the readings for which
\[
            z=\log M>e,\qquad \mathcal T\le M/\log z .
\]
Group them by joining any two for which the
larger $z$ does not exceed the square of the
smaller and taking the equivalence classes.
In each late group the largest retained $M$ is
$\mathcal T_{+,j}$, and the smallest $\mathcal T$
at that $M$ is $\mathcal T_{-,j}$.

To prove this use the interval from $s=\theta/2$
of step $j$ to the corresponding point of the
next step. Throughout it $z\gtrsim L_{j+1}$.
Indeed on the incident part with $T\to\infty$
we have $u\gtrsim h_j^{-2}$ by the lapse decay
up to $\theta/2$ and \eqref{e:affine-early},
and $\Delta^2\mathcal T\gtrsim h_j^{3/2}$ by
\eqref{e:incident-lower} and
Proposition~\ref{p:screen-bound}. Then use
monotonicity of $M$.

Put $V_j=e^{2u_D}\bar h$ and $b=u-u_D$.
Up to $u=u_j+2\log L_j$ we have
$\log M\le(12+o(1))L_{j+1}$ by
\eqref{e:force-peak} and \eqref{e:decline-multipliers},
so $M=o(V_j)$. From there to the end of
the interval,
\[
  \frac{\mathcal T}{V_j}\asymp
    \begin{cases}
       e^b & b\to-\infty,\\
       e^{2b} & b\to+\infty .
    \end{cases}
\]
Indeed for $b\to-\infty$ we have $L_j T\to0$,
$T/D\asymp e^{-b}$ and $\Delta^2\mathcal T\asymp T/L_j$
by \eqref{e:decline-clock} and \eqref{e:decline-force}.
For $b\to+\infty$ use the last part of
\eqref{e:decline-force} and \eqref{e:incident-lower}
at the next entry.

For bounded $b$ the profile of $\mathcal T/V_j$
is $3^{1/3}|\rho-1|/\rho^2+o(1)$, $\rho=e^{-b}$.
Thus on a fixed small neighbourhood of $b=0$
the running maximum is $\mathcal T_{+,j}$.
The minimum is retained by \eqref{e:grazing-minimum}
since $|\beta_j|\log L_{j+1}\to0$.
No later point outside this neighbourhood is
retained, since $\mathcal T/M$ stays bounded
below there by the same estimates.
Nor can an earlier point with this same $M$
give a smaller value, by the profile between
the peak and the minimum. This proves the rule
since the retained $z$ are between $cL_{j+1}$
and $14L_{j+1}$ and $L_{j+2}/L_{j+1}^2\to\infty$.

With the first scale of \eqref{e:valley-units},
\[
    \Delta_D^2\sim\frac{3^{1/3}\widetilde h_{j+1}}
                               {4\mathcal T_{+,j}} .
\]
Thus \eqref{e:grazing-date} recovers $v_j$ in
the corresponding affine units. In \eqref{e:central-timing}
use $\widetilde h$ in place of $\widehat h$ to obtain
$\mathcal D_j$, hence $\log b_j^2$, to $o(1)$.
Indeed the ratio of \eqref{e:timing-maximum}
to its predecessor holds before any amplitude selection.
By \eqref{e:height-phase-map},
\[
     d_h\sin\varphi_j=1-\exp(\mathcal D_j-2\pi\eta_j^2)+o(1).
\]
Since $|d_h|=D_{\eta_j}+o(1)$ is bounded below,
this gives $|\sin\varphi_j|$. For bounded targets
the left side is
$-\tanh(Y_{j+1}-Y_j)\tanh Y_j+o(1)$ by
\eqref{e:central-signed} and \eqref{e:central-add}.
Knowing $|Y_{j+1}-Y_j|=d(\eta_j^2)+o(1)$ now
determines the pair up to sign.

\smallskip\noindent\emph{Locating the crossings.}
For the Weyl traces take $H$ and the estimates
$\widehat{\cB}_j\sim\cB_j=3L_{j+1}$ from the proof
of Theorem~\ref{t:intrinsic-record}. Its dyadic
test uses only the entry and curvature estimates.
Before the first attainment of
$H=11\widehat{\cB}_j/2$ take the unique point with
\[
     H\ge\tfrac{23}5\widehat{\cB}_j,\qquad
                    \Re\SI=1,\qquad |\SI|\le2 .
\]
Indeed earlier steps are excluded by
\eqref{e:intrinsic-upper}. Up to $s_*$ we have
$H\le4\cB_j+4\tau_*+O(L_j)$ by
\eqref{e:intrinsic-lapse} and the polynomial
curvature bound in lapse units. Thereafter
$H\le4\cB_j+4T'+O(L_j)$ by
\eqref{e:timing-lapse}. Thus $T'\ge\cB_j/7$
at every candidate. Since $T'\sim\cB_j/3$
at $C_j$, the stopping level cannot be reached
before it, and $H(C_j)\sim14\cB_j/3$.
At $T'=3\cB_j/5$
we have $H\sim(4+12/5-2/3)\cB_j$ by
\eqref{e:decline-matrix}, above the stopping level.
In this range the index tends to zero for
$x\to0$ and to infinity in modulus for
$x\to\infty$, since after division by $x$ the
limiting matrix in the latter case has zero
quadratic trace and nonzero determinant.
On compact positive intervals uniqueness
follows from \eqref{e:grazing-profile}.

\smallskip\noindent\emph{The extra sign.}
With the tidal record a single additional sign
at each minimum suffices, since there
$\sgn s_j=-\sgn\Im\SI$ by Theorem~\ref{t:grazing}.
In the bounded phase prescriptions one may also
read $Y_{j+1}$ up to $o(1)$ by using $\II(C_j)$
in place of $\II(v_j)$ in \eqref{e:central-rapidity}.
Indeed $W_0\zeta=-\bar h\bar x\,\bar\omega$,
so \eqref{e:grazing-matrix} and \eqref{e:phase-entry}
give the same phase to $o(1)$ by \eqref{e:phase-forecast}.
Thus \eqref{e:central-add} measures
\[
      \iota_j\sigma_j\sgn\eta_j
           =\sgn\big((Y_{j+1}-Y_j)s_js_{j-1}\big).
\]
Conversely at each box choose the parity of
$n_j$ for the desired sign of $s_j$ using
\eqref{e:valley-transfer}. The sign of the
entering inclination is already fixed on the
box. Choose the sign of $\eta_j$ to give the
required signed change in \eqref{e:central-add}.
Theorem~\ref{t:central-gap} supplies both
choices independently in each of the two
intervals used for \eqref{e:record-select},
reflecting the intervals together if necessary.
Their separation and the uniform phase errors
are unchanged. Thus the launch construction
and all the target sequences, including the
adjustment in \eqref{e:decline-avoid}, apply
with the additional signs.
\end{proof}
\section{Curvature invariants along the entire geodesic}
\label{s:trace-growth}

The Kretschmann scalar passes through zero
infinitely often by \eqref{e:affine-signs}.
The loss of curvature suggested by these zeros
disappears if we use both complex traces of
the Weyl tensor. In fact their combined size
\[
           \mathfrak K=|\II|+|\cJ|^{2/3},
              \qquad \II=\tr\cW^2,\quad \cJ=\tr\cW^3 ,
\]
grows faster than the inverse square of the
remaining affine time. Even the quadratic trace
on its own measures a definite fraction of the
growth on short intervals. Its lowest power
occurs midway between a large wave and the
minimum of the normalized tide.

For $u=-\log\Delta$ and consecutive marks of
Theorem~\ref{t:central-clock} put
\[
  \begin{aligned}
      d(u)&=\max\{0,\min(u-u_j,7u_j/6-u)\},\\
      s(u)&=2\min\{(u-7u_j/6)_+,u_j/3\},
                          \qquad u_j\le u<u_{j+1}.
  \end{aligned}
\]
Write $\langle F\rangle_b$ for the mean of $F$
on $[u-u^{-b},u+u^{-b}]$, $b\ge0$, with
$\langle F\rangle_\infty=F(u)$. We continue to
take the fixed amplitude bound $\eta_0$
sufficiently small.

\begin{theorem}\label{t:trace-growth}
On every geodesic of Theorem~\ref{t:affine-curvature}
we have pointwise
\begin{equation}\label{e:trace-growth}
     \log\mathfrak K=2u+s(u)+O(\log u),\qquad
                 \Delta^2\mathfrak K\longrightarrow\infty .
\end{equation}
For every fixed finite $b$,
\begin{equation}\label{e:trace-rates}
 \begin{aligned}
    \langle\log|\II|\rangle_b
         &= 2u+s(u)-d(u)+O_b(\log u),\\
    \langle\log^+|\SI|\rangle_b
         &= 3d(u)+O_b(\log u).
 \end{aligned}
\end{equation}
For any prescribed amplitudes the observers of
Theorem~\ref{t:speciality-range} can be chosen
so that \eqref{e:trace-rates} and
Theorem~\ref{t:least-tide} both hold for
$b=\infty$ as well. Then $\II$ is nonzero
throughout the late tail and
\begin{equation}\label{e:trace-powers}
 \begin{aligned}
      \liminf_{u\to\infty}\frac{\log|\II|}u&=\frac{25}{13},
       &\limsup_{u\to\infty}\frac{\log|\II|}u&=\frac{22}{9},\\
      \limsup_{u\to\infty}\frac{\log^+|\SI|}u&=\frac{3}{13}.
 \end{aligned}
\end{equation}
The limits of the pairs of quotients along
subsequences fill the two line segments
joining $(25/13,3/13)$ to $(2,0)$ and $(2,0)$
to $(22/9,0)$. For the averaged logarithms
these statements hold for all the geodesics.
\end{theorem}

The logarithmic corrections to the three lower
or upper powers associated with the loss of
curvature can also be given explicitly.

\begin{corollary}\label{c:trace-logarithms}
For any row of the table
\[
 \begin{array}{c|rr}
     F & \alpha & \alpha'\\ \hline
    \log\mathfrak K-2u & 7/4 & 2\\
    \langle\log|\II|\rangle_b-25u/13 &40/13&33/13\\
    3u/13-\langle\log^+|\SI|\rangle_b &42/13&21/13
 \end{array}
\]
and every fixed $m\ge1$,
\begin{equation}\label{e:trace-logarithms}
    \liminf_{u\to\infty}
       \frac{F-\alpha\log u-\alpha'\sum_{i=2}^m\log_i u}
                {\log_{m+1}u}=\alpha' .
\end{equation}
The last two rows apply with $b=0$ for all these
observers, and with $0\le b\le\infty$ for those
chosen for the pointwise conclusion.
\end{corollary}

The lower orders in the first and second rows
are attained at very different times. In the
first row one of the characteristics comes
from the centre of the entering graph. In the
second the observer has passed through the wave
and a term from the next reversal first becomes
visible in $\II$. We start with the approach to
the wave.
\subsection{A moment of the phase on the cut}
\label{s:cut-moment}

The screen estimate at the moving end used
the sign of an Abel integral. The other end
stays fixed during the entire observation. To
obtain a bound there we need a different moment,
whose weight changes sign. Let $p$ be the real
part on the line of the Cauchy integral
\eqref{e:central-scalar} with density $-F_0$
of \eqref{e:action-number}, thus the limit
of $hP$ in \eqref{e:force-phase}.

\begin{proposition}\label{p:cut-moment}
For $0<\omega\le9/10$ put
\[
      K(s)=\frac{2(1-s)}{(1-s/2)^{3/2}}
                                  -\frac1{\sqrt{1-s}} .
\]
Then for an absolute $c>0$,
\begin{equation}\label{e:cut-moment}
      \int_0^1 p(\omega s)K(s)\,\frac{\dd s}{s^{3/2}}
               \ge\omega\big(0.88+c\log(9/(10\omega))\big).
\end{equation}
\end{proposition}

\begin{proof}
With $\psi=-F_+'$ we have
\[
     p(x)=\frac1\pi\int_0^1\psi(t)
                   \log\left|\frac{t+x}{t-x}\right|\dd t .
\]
Indeed integrate the Cauchy transform by parts.
For $-1<\Re z<1$ write
$D(z)=\int_0^\infty x^{z-1}p(x)\,\dd x$. Then
\[
  D(z)=\frac{\tan(\pi z/2)}z\int_0^1 t^z\psi(t)\,\dd t,
       \qquad
  D(z-2)=\frac{(z-1/3)^2}{(z-1)(z-2)}D(z).
\]
For the first equality integrate the logarithm
by parts and use the reflection formula. For
the second use the beta integral in the proof
of \eqref{e:action-constant}. The moment of
$\psi$ is a constant times
\[
       \Gamma((z+1)/2)\Gamma((z+2)/2)/\Gamma(z/2+5/6)^2.
\]
Thus $D$ is integrable on the imaginary axis by
Stirling's formula. In Mellin inversion move
the line to $\Re z=-2N$. The integral there is
$O(x^{2N})$ for $0<x<1$, uniformly in $N$,
since the multiplier in the recurrence has
modulus at most one on $\Re z\le0$.
The horizontal integrals vanish by the same
gamma estimates in each fixed strip.
The double poles at the negative odd integers
give, with $k=2\gamma/\pi$,
\[
       p(x)=k\sum_{n\ge0}a_n x^{2n+1}
                       \big(b_n+\log(1/x)\big).
\]
The residue of the moment of $\psi$ at $-1$
is $\psi(0)=\gamma$. Expanding there and using
the multiplication and reflection formulas
for the logarithmic derivative of $\Gamma$
gives
\[
 \begin{aligned}
   a_0&=1,\qquad b_0=1+\tfrac32\log3+\pi/(2\sqrt3)-\log2,\\
   a_{n+1}&=\frac{(m+1/3)^2}{(m+1)(m+2)}a_n,\qquad
   b_{n+1}=b_n+\frac1{m+1}+\frac1{m+2}-\frac2{m+1/3},
                     \qquad m=2n+1 .
 \end{aligned}
\]
Both sequences decrease and $b_n>3/2$. Indeed
$b_1=b_0-2/3$ and for $n\ge1$ the drop is at
most $7/(3(2n+4/3)^2)$, with sum at most
$14/25$ by integral comparison.

Divide the left side of \eqref{e:cut-moment}
by $k\omega$. The $n=0$ term has slope
\[
      \int_0^1 K(s)s^{-1/2}\,\dd s
                    =4\sqrt2(\pi/2-1)-\pi>0
\]
in $\log(1/\omega)$. All the other terms
are nondecreasing in the same variable.
Indeed $K$ changes sign once from positive to
negative and $\int_0^1 K(s)s^{1/2}\,\dd s<0$,
since $2(1-s)/(1-s/2)^{3/2}\le2$.
After removing $K(s)s^{1/2}$ and a positive
constant, the derivative in $\log\omega$ has
factor
\[
        s^{2n-1}\big(2n(b_n-\log(\omega s))-1\big),
\]
positive and increasing for $n\ge1$. This
proves the monotonicity.

We give the elementary bounds at $\omega=9/10$
for clarity. Set $z_n=2n+1/2$, $b_n'=b_n+\log(10/9)$,
$A_n=a_n(9/10)^{2n}$. For the positive part of
the weight expand $(1-s/2)^{-3/2}=\sum c_j s^j$,
$c_0=1$, $c_{j+1}/c_j=(j+3/2)/(2j+2)$.
Keeping $n,j\le6$ gives the lower bound
\[
    \sum_{n,j=0}^6
       \frac{2 A_n c_j}{r(r+1)}
              \left(b_n'+\frac1r+\frac1{r+1}\right)>17.54,
                        \qquad r=z_n+j .
\]
For the subtracted term put
\[
    D_n=A_n\mathrm B(z_n,1/2)
      \left(b_n'+2\log2+
              \sum_{l=1}^{2n}\left(\frac1l-\frac1{l-1/2}\right)\right).
\]
By differentiation of the beta integral its
contribution is $\sum D_n$, with
$D_{n+1}\le(81/100)D_n$. Here
$\sum_{n=0}^6 D_n<14.78$ and
$81D_6/19<0.068$. These finite inequalities
follow by substitution, for example enclosing
$\pi,\sqrt3,\log2,\log3,\log(10/9)$ to
$10^{-6}$ and using
$\mathrm B(2n+1/2,1/2)=\pi\binom{4n}{2n}/16^n$.
Finally $k>0.329$ by \eqref{e:action-constant}.
Indeed expanding the beta integral on the half
interval gives
\[
       (4/3)^{1/3}/k=\sum_{j\ge0}d_j/(j+1/3)<3.34,\qquad
         d_0=1,\quad d_{j+1}/d_j=(j+2/3)/(2j+2),
\]
using the terms through six and twice the next
one. Together these bounds give \eqref{e:cut-moment}.
\end{proof}
\subsection{The tide at the fixed end of the cut}
\label{s:fixed-end}

Along the ray one end of the slit stays at $w=0$.
Here the norm in \eqref{e:force-factor} is small
compared with its values farther along the slit. To see a
contraction we follow one column of the transport
from the left and estimate the cost of continuing
it past the centre.

\begin{proposition}\label{p:fixed-end}
On the fitted characteristic, for $0<\omega\le9/10$
and $M\to\infty$, the opposite current and tide of
Corollary~\ref{c:incident-dual} satisfy
\begin{equation}\label{e:fixed-end}
       |B|\asymp M,\qquad |\mathfrak F_-|\asymp M^3 .
\end{equation}
This holds for both the Ernst and the physical map.
In fact $|\mathfrak F_-|\ge(3/8-o(1))|B|^3$.
\end{proposition}

\begin{proof}
Use the notation of Section~\ref{s:central-force}
with $\sigma=1$. For the other sign reflect
$\xi,x,w$ and conjugate by $J$ to retain the
triangular conventions of \eqref{e:central-gauss}.
Always match the two values of $\phi$ at zero
by changing the positive side. After reflection
this changes $-H(-w)$ only by the Cauchy integral
of a bounded multiple of a fixed smooth cutoff.
All estimates in \eqref{e:force-corner} and
\eqref{e:force-factor} still hold.

\smallskip\noindent\emph{A column from the left.}
Use the transports $C_L,G_L$ and the integral
$I_L$ on the left part of the entering graph,
defined also for $\Re w>0$ by the same path.
With $e_1=(1,0)^t$ put
\[
       V(w)=G(w) C_L(w)^{-1} G_L(w)^{-1}e_1
                                  \exp(I_L(w)-H(w)).
\]
This vector is analytic across the negative real
axis by \eqref{e:central-inner} and the equality
$\Im I_L=\phi$ on the upper bank there. In particular
the two traces agree at zero. On $0\le x\le\omega$,
\begin{equation}\label{e:fixed-column}
     \log|V_\pm(x)|=-P(x)+b(x),\qquad
                   |b|+h|b'|\le C .
\end{equation}
Indeed $G$ and $C_L$ are unitary and
$b=\log|e^{I_L} G_L^{-1} e_1|$. The proof of
\eqref{e:central-gauss} applies on this real interval
as well. The only exit from the cut along the left
path is at $z=-1$ in \eqref{e:central-lax}, so
$\Re I_L$ is nonincreasing along the path.
The vector inside the last norm has size comparable
to one and derivative $O(1/h)$, also just to the
left of zero. Indeed the root stays in a compact
subinterval of $(-2,0)$. After fixing it as in
the proof of \eqref{e:force-factor}, the derivative
of the generator has integral norm $O(1/h)$ and
the growth factors in variation of constants
cancel against $e^{\Re I_L}$.

Let $\widetilde P$ be the bounded harmonic extension
of $P$ from both banks of $[0,\omega]$ to the
exterior. Thus
$\log\|\cD\|\le\widetilde P+C(1+\log M)$ by
\eqref{e:force-factor}. We estimate $V$ on
$w=\omega(1+i y)$, $y\ge0$. The other half of the
line gives the same norms by conjugation. Put
\[
    E_h(y)=2\int_{-2}^{-\sqrt h}|A(x)|
        \left(\Re\frac1{d(z)}\right)_+\,\dd x
\]
with $A(x)$ the signed eigenvalue in
\eqref{e:central-gauss} and $z=(\xi(x)+\lambda+w)/\rho(x)$.
For $|w|\le R_0/(2h)$,
\begin{equation}\label{e:fixed-line}
       \log |V(w)|-\widetilde P(w)
              \le E_h(y)+C(1+\log M+\log(1+y)).
\end{equation}
In fact the Hermitian part of the leading generator
in \eqref{e:central-lax} has norm
$|A(x)|\,|\Re(1/d(z))|$. Adding $\Re I_L$ in
the inverse transfer gives
$\log\|e^{I_L}G_L^{-1}\|\le E_h(y)+o(1)$.
In $G=\cD C_0^{-1}\Gamma$ use
$\Gamma=Y D(e^H)U(b_R) C_R$. The scalar $e^{-H}$
keeps the diagonal bounded by \eqref{e:central-sign}
and the maximum principle on the right.
The middle transfer $C_R C_L^{-1}$ is bounded
by direct integration since $|\Re z|\le 9/10+o(1)$
there. Finally $C_0^{-1}Y$ costs only a polynomial
in $M$ and $1+y$. Near $\omega$ use the local
bound in the proof of \eqref{e:force-factor}.
Elsewhere apply the Cauchy formula there to
$(C_0^{-1}Y-I)/(w-w_0)$, at distance at least
$c\omega/M$ from the contour. Beyond the stated
radius we use $C/h$ for the right hand side,
by the transfer bounds and the Cauchy formula
for $\Gamma-I$ with boundary norm at most $e^{C/h}$.
Here $\|C_0^{-1}\|=\|C_0\|\le 1+C(hd)^{-1/2}$
by determinant one and the Cauchy formula for $Y-I$
at $w_0$, with $d=\omega/M$ as in \eqref{e:force-factor}.
In particular $d\gtrsim h/(1+\log(1/h))$.

\smallskip\noindent\emph{The cost of continuation.}
We claim
\begin{equation}\label{e:fixed-cost}
      2\sqrt2\int_0^\infty E_h(y)
                       \frac{y\,\dd y}{(1+y^2)^{3/2}}
                    \le 0.86\,\omega/h+o(M).
\end{equation}
If $\omega\to0$, the positive part occurs only for
$|x|\le C(\omega+h)^{1/3}$ and is $O(\omega+h)$
uniformly in $y$. Thus $E_h\le C(\omega+h)^{5/3}/h=o(M)$.
For $\omega$ bounded away from zero, $h E_h$ is
bounded and, up to $o(1)$ for each fixed $y$, equals
\[
     2\int_0^\omega(3r)^{-1/3}
            \Re\frac1{d(\omega-r+i\omega y)}\,\dd r .
\]
Use \eqref{e:central-graph} with $r=-x^3/3$.

To integrate this expression let $g_q(t)=(q^2+t^2)^{-1/2}$
and $g=g_1$. For $0\le x<1$,
\[
 \int_0^\infty\Re\frac1{d(x+i\omega y)}
                       \frac{y\,\dd y}{(1+y^2)^{3/2}}
  =\frac{\omega}{2}\sum_{j\ge0}
     \frac{x^{2j+1}}{(2j+1)!}
      \int_{\RR}g_\omega^{(j+1)}(t)g^{(j+1)}(t)\,\dd t .
\]
Indeed for $t=\omega y$ the measure becomes
$-\omega g_\omega'(t)\,\dd t$. Expand $1/d$ at
$it$ from the upper side, using $1/d(it)=-i g(t)$.
The real part at order $2j+1$ has coefficient
$(-1)^{j+1}g^{(2j+1)}(t)/(2j+1)!$, and the even
powers do not contribute. Extend each even
integrand to the line and integrate by parts $j$
times. The expansion converges uniformly for
$x\le9/10$ since the branch points have distance
at least one. Cauchy--Schwarz bounds the last
integral by $\omega^{-j-3/2}\|g^{(j+1)}\|_2^2$.
For these norms expand
\[
  \int_\RR g(t)g(t+v)\,\dd t
   =\int_0^1\frac{\dd u}
    {\sqrt{u(1-u)}\sqrt{1+u(1-u)v^2}},
\]
obtained by combining the two denominators with
the beta integral and completing the square.
The coefficient of $v^{2j+2}$ on the left is
$(-1)^{j+1}\|g^{(j+1)}\|_2^2/(2j+2)!$.
Thus after integration in $r$, the left side of
\eqref{e:fixed-cost} multiplied by $h/\omega$ is
at most $\sum_{j\ge0}c_j\omega^{j+1/6}+o(1)$, where
\[
 c_j=\frac{2\sqrt2}{3^{1/3}}\,
       \frac{(3/2)_j}{j!}\,
       \mathrm B(2/3,2j+2)\,
       \mathrm B(j+3/2,j+3/2).
\]
Here $\mathrm B$ is the beta function and $(a)_j$
the rising factorial. We have $c_0<0.694$,
$c_1<0.120$ and
\[
    \frac{c_{j+1}}{c_j}
       =\frac{(j+3/2)^3}{(j+2)(2j+8/3)(2j+11/3)}<\tfrac14 .
\]
This proves \eqref{e:fixed-cost}.

\smallskip\noindent\emph{The inward derivative.}
Put $P_0(s)=P(\omega s)-P(0)$, and let $K(s)$
denote the weight in Proposition~\ref{p:cut-moment}.
For fixed $Z>0$ and $\epsilon=Z/M$ we obtain
\begin{equation}\label{e:fixed-inward}
\begin{aligned}
 \log\frac{|V(-\omega\epsilon^2)|}{|V(0)|}
  &\le -\frac{\epsilon}{\pi}
    \left(\int_0^1 P_0(s)K(s)\,\frac{\dd s}{s^{3/2}}
             -0.86\,\omega/h\right)+o(1)\\
  &\le -cZ+o(1).
\end{aligned}
\end{equation}
For the first inequality apply the Poisson
majorant to $\log |V|-\widetilde P$, subtracting
its value at zero. Use the right half disk
\[
        \zeta=\sqrt{\frac{-w}{2\omega-w}},
        \qquad \Re w<\omega,\quad w\notin[0,\omega].
\]
The evaluation point is $\epsilon/\sqrt{2+\epsilon^2}$.
The inward derivatives of harmonic measure at
zero on the diameter $iv$ and the arc $e^{i\theta}$
are respectively
\[
      \frac1\pi(v^{-2}-1)\,\dd v,\qquad
      \frac2\pi\cos\theta\,\dd\theta ,
\]
by reflection in the diameter. Both banks of the
diameter give $-2P_0(s)+b(\omega s)-b(0)$ with
$s=2v^2/(1+v^2)$ by \eqref{e:fixed-column}.
For $v>0$ we have
\[
     \sqrt2(v^{-2}-1)\,\dd v
           =\frac{1-s}{(1-s/2)^{3/2}}\frac{\dd s}{s^{3/2}},
\]
giving the first term of $K(s)$.
The arc has $|y|=|\cot\theta|$, giving the factor
$2\sqrt2$ in \eqref{e:fixed-cost} by \eqref{e:fixed-line}.
Finally add back $\widetilde P(-\omega\epsilon^2)-P(0)$,
which by the disk map of \eqref{e:force-hopf} at $-1$ is
\[
   \frac{\epsilon}{\pi}\int_0^1 P_0(s)
                 \frac{\dd s}{s^{3/2}\sqrt{1-s}}+o(1).
\]
These first order evaluations are uniform.
Indeed $|P_0(s)|\le CM s(1+\log(1/s))$ by
\eqref{e:force-corner}, while the difference of
$b$ is $O(\min(1,Ms))$. The diameter kernel divided
by $\epsilon$ is bounded by $C/v^2$, giving the
expansions by dominated convergence, likewise for
the disk at $-1$. On the arc the divided kernel
converges uniformly relative to $\cos\theta$.
The part with $|w|>R_0/(2h)$ costs $O(\epsilon\omega)$.

If $\omega$ stays away from zero, the second
inequality in \eqref{e:fixed-inward} follows from
\eqref{e:cut-moment} by convergence of $hP$.
For $\omega\to0$, $P_0(s)/M\to(2\gamma/\pi)s$
by \eqref{e:force-corner}. The limit moment is
positive by the same formula for $p$ at zero
and \eqref{e:cut-moment}.

\smallskip\noindent\emph{The first and third coefficients.}
Now take $z=\sqrt{-w/\omega}$. As in the proof of
Proposition~\ref{p:screen-bound} we can take limits
of $G(Z/M)G_0^{-1}$ in this variable, including
the first three Taylor coefficients. Here the
upper $z$ bank uses the lower $w$ bank.
To check the initial bound \eqref{e:force-analytic},
on $|w|<\omega/2$ the area norm of $C_0^{-1}\Gamma$
is at most $\omega e^{CM}$ by the area estimate
for $C_0^{-1}Y$ and the right multipliers there.
Indeed $|\Re H|\le CM$ and $C_L,C_R$ cost at most
$e^{C\omega/h}$ by variation from the real line.
Use disks of radius $c\omega/M$ to get the pointwise
bound on a smaller disk, removing the real jump as
in \eqref{e:force-factor}. The jump is continuous
at the pole with one-sided derivatives $O(1/h)$,
so the removal in $C^{1/2}$ suffices. Now use
$\log\|\cD\|\le CM$. The jump on the real $z$ radius
involves only the smooth negative half of the
spectral line. The barrier and reflection following
\eqref{e:force-analytic} apply with the same bounds.

In \eqref{e:fixed-inward} the vector multiplying
$G$ on the right differs from its value at zero
on that bank by $O_Z((1+\log M)/M)$ by the
derivative estimates after
\eqref{e:fixed-column} and \eqref{e:force-corner}.
Since $|V(0)|\asymp1$, any limit of $V(0)/|V(0)|$
therefore gives a real contracting direction for
the limiting matrix on $Z>0$, hence on the right
half plane as in \eqref{e:screen-contraction}.

For the coefficient identities move the point
along $\bar L$ from the past, taking
$z^2=-(w+\xi+t)/(2t)$, so
$\bar L z=(1+z^2)/(2z)$ at fixed $w$.
Equation~\eqref{e:force-lax} holds with $\bar L$
and $B_{\rm E}=\bar L\widehat\Phi$ in place of
$L$ and $A_{\rm E}$. The past approach keeps the
entire exterior radius on $w\le0$, so the Taylor
comparison up to the endpoint uses just the
one-sided smooth jump. At fixed $h$ its bounds
are locally uniform by continuity of the transports
to the separate banks and the same jump removal.
Thus $G_1=S(B_{\rm E})G_0$. Contraction gives
$|B_{\rm E}|/M\ge c+o(1)$ by differentiation at
zero, and the three coefficients give the upper
bounds as in \eqref{e:force-current}. The positive
kernel calculation of Proposition~\ref{p:screen-bound}
now gives the stated cubic lower bound, since
$|\mathfrak F_-|$ is twice the corresponding
screen norm. Again the connection and the change
to physical currents cost only $O(M^2)$ in this
expression.
\end{proof}
\subsection{The product of the two null tides}
\label{s:trace-incident}

There is a simple reason to consider both ends
of the cut. The dominant term of the scalar
$\II$ on approach to the wave is a product
of the tides for opposite directions of
propagation. This is true even as one foot
of the characteristic triangle passes through
the shear minimum.

Write $M_{\rm a}=N_{\rm area}^2\cW$ in the fit.
Take $\sigma=1$ by reflection, allowing a conjugation
of the complex readings. Use the two physical
currents $A,B$ and the complex tides $\mathfrak F$,
$\mathfrak F_-$ of Section~\ref{s:incident-lower}.
We have
\begin{equation}\label{e:trace-product}
   \begin{aligned}
     m=(M_{\rm a})_{33}&=(A\bar B-1)/4,\\
     \tr M_{\rm a}^2&=\tfrac32 m^2+\tfrac18\mathfrak F
                                          \overline{\mathfrak F_-},\\
     \det M_{\rm a}&=\tfrac14 m\big(m^2-
                       \tfrac14\mathfrak F\overline{\mathfrak F_-}\big).
   \end{aligned}
\end{equation}
Indeed $A=1-U-R$, $\bar B=1-U+R$ in
\eqref{e:amplitude-weyl}. In the same axes the
difference of the first two diagonal entries
plus or minus $2i(M_{\rm a})_{12}$ is respectively
$-\mathfrak F/2$ and $-\overline{\mathfrak F_-}/2$.
This follows from the screen calculation in
\eqref{e:force-screen} in the two directions,
or by substitution using the current equations
after \eqref{e:amplitude-cone}. The other two
off-diagonal entries vanish. Multiplication gives
\eqref{e:trace-product}.

In fact, up to $T$ in any sufficiently large
fixed compact interval of positive times, the
actual observations satisfy
\begin{equation}\label{e:trace-incident}
\begin{array}{c|cc}
 & (ph)^2\Delta^2|\II| & |\SI|\\ \hline
   0\le s\le\theta
                  &\asymp 1 &\asymp h^2\\
   s\ge\theta,\quad\omega\ge1-\delta
                  &\asymp r_0 &\asymp h^2 r_0\\
   0<\omega\le1-\delta,\quad M\ \text{large}
                  &\asymp (1+\log(1/\omega))^2 &\asymp M^{-2}
\end{array}
\end{equation}
Here $M=(\omega/h)(1+\log(1/\omega))$,
$r_0=|x_0|+\sqrt h$ and $\delta$ is fixed and
sufficiently small as in \eqref{e:force-first}.
The same first column holds for $\mathfrak K$
in place of $|\II|$.

For the second and third ranges, the comparison
of affine densities in \eqref{e:force-transfer}
gives
\begin{equation}\label{e:trace-unit}
          \frac{\Delta}{N_{\rm area}^2}
                  \sim\frac{\alpha\mathcal R_h}{p t_a},
                    \qquad \alpha=3^{2/3}.
\end{equation}
Indeed $(\dd\lambda/\dd s)/(f\zeta)$ there is
asymptotic to $\alpha/p$ at the common section by
the proof of \eqref{e:timing-tail}. Use the fitted
lapse normalization in \eqref{e:intrinsic-lapse}.
The actual traces in these units agree with the
fitted ones to exponentially small errors, by
the same comparison of points and frames in
\eqref{e:force-transfer}.

For $\omega\ge1-\delta$, the proof of
Proposition~\ref{p:incident-lower} and
Corollary~\ref{c:incident-dual} give
\[
     |A|\asymp(h r_0)^{-1},\quad |B|\asymp h^{-1},
        \quad\mathcal R_h\asymp (h r_0)^2 .
\]
For $0<\omega\le1-\delta$ and $M$ large we have
\[
     |A|\asymp |B|\asymp M,\qquad\mathcal R_h\asymp M^{-2}
\]
by \eqref{e:force-current}, Proposition~\ref{p:screen-bound},
Corollary~\ref{c:incident-dual} and
Proposition~\ref{p:fixed-end}.
In both cases $|\mathfrak F|\asymp |A|^3$ and
$|\mathfrak F_-|\asymp |B|^3$ by the same estimates.
Consequently
\[
    |\tr M_{\rm a}^2|\asymp |AB|^3,\qquad
       |\det M_{\rm a}|\asymp |AB|^4.
\]
This proves the two lines since $\omega=2t_a$ and
$|\SI|\asymp |AB|^{-1}$.

For $s\le\theta$ the two feet stay away from
zero, $f_\pm\asymp1$, $t_a\asymp1$ in the first
fit and both currents have size comparable to
$1/h$ by transport from the graph as in
\eqref{e:force-first}. The two null measurements
in $t_{\rm h}=s/h^2$ units are comparable to $h$
by the proof of \eqref{e:affine-incident} for
both signs, since the point lies near one of
$x=\pm3^{1/3}$.
The null vectors in that calculation are
$h^2 f_{\mp}$ times the corresponding area
vectors. Thus the two cubic estimates above
hold, giving
\[
      N_{t_{\rm h}}^4|\II|\asymp h^2,\qquad
      N_{t_{\rm h}}^6|\cJ|\asymp h^4
\]
since $N_{t_{\rm h}}^2/N_{\rm area}^2\asymp h^4$
in the fit. The error in the Weyl matrix in
$t_{\rm h}$ lapse units is $o(h^2)$ by the fit
estimates at the start of the proof of
Proposition~\ref{p:incident-lower}. Here the
direction of the observer does not enter the
comparison. As the matrix is $O(h)$ the two
orders persist. Now
$\Delta\asymp N_{t_{\rm h}}^2/(p h^2)$ by that
proposition and its proof.

On every compact positive interval of $T$, the
corresponding estimate is
\begin{equation}\label{e:trace-compact}
                (p h)^2\Delta^2\mathfrak K\asymp L^2 .
\end{equation}
Indeed the two limiting traces have no common
zero by the proof of \eqref{e:intrinsic-linear}.
Use \eqref{e:trace-unit} with $t_a=hT/L$ and
$\mathcal R_h\asymp1$ by the integral in
\eqref{e:force-transfer}.
\subsection{The change of the matrix along the displaced ray}

For the quadratic trace the error in
\eqref{e:decline-matrix} can be too large even
at leading order. We compare directly with
the exact solution on the central characteristic
and retain just the first variation due to
the next box.

Use the notation of \eqref{e:grazing-scale}
and \eqref{e:decline-clock}, with
$\mathcal N=N_0 b_j e^{u_\infty}$ and
$\alpha=3^{2/3}$ as in \eqref{e:timing-lapse}.
Write $M_c(T)$ for \eqref{e:amplitude-weyl}
at $X=-\sigma T$ in the fit at the central
parameter. Both arguments use the same area
unit $t_a(x_c)=1$ on the entering graph as in
Section~\ref{s:milne}. Derivatives of $M_c$
are along $X=-\sigma T$.
For the actual $M=N_{\rm area}^2\cW$
use the axes and lapse of
Proposition~\ref{p:grazing-clock}. Up to $s_*$
use the same prescription with the area boost
at the point of the central characteristic at
equal harmonic time and
$N_{\rm area}=N_s/\sqrt{f_+ f_-}$, with the
$f_\pm$ evaluated there.

As $T\to0$, up to and including $T'=3\cB/5$,
we have
\begin{equation}\label{e:trace-clock}
       \Delta\sim\frac{\alpha\mathcal N^2}p t_a,\qquad
       N_{\rm area}\sim\mathcal N t_a,\qquad
       \frac{\dd\log T}{\dd u}\longrightarrow-1,
                      \qquad t_a=l_h T.
\end{equation}
With $W_0,\zeta$ of Theorem~\ref{t:grazing}
and some $\ep>0$,
\begin{equation}\label{e:trace-shift}
  M-M_c(T)=
    \begin{cases}
          o(T^{5/2}) &\text{up to }T'=\cB/8,\\
          W_0\zeta\diag(1,0,-1)+O(\bar h^{1+\ep})
                          &\cB/8\le T'\le3\cB/5 .
    \end{cases}
\end{equation}
The errors here and in the ratios in
\eqref{e:trace-clock} hold through two
$T\partial_T$ derivatives, using the respective
clocks on either side of $s_*$.

For the clock, first work from $s_*$ onwards.
The proof of \eqref{e:grazing-time} applies
through $T'=3\cB/5$, with the tail now estimated
from $T'=2\cB/3$. In fact throughout this longer
interval $t_a\asymp e^{-T'}$,
$e^{-(1-C\nu)\Pi}/t_a\le e^{-\cB/4}$, and
the differentiated velocity and lapse estimates
there apply without change. In
\eqref{e:timing-momenta} the same second row gives
$H_v\sim p t_a/\alpha$ uniformly. This and
\eqref{e:timing-lapse} prove \eqref{e:trace-clock}
on this part. Use the energy equation and
$(\log T)'=-1+O(\chi)$ in $v$ units for
derivatives.
Near $v=0$ one can use the scaled labels of
\eqref{e:return-flat-gap}. The label velocity
and its first derivative are bounded there by
the row equations and $H_v\asymp p e^{-T'}$.

Up to $s_*$ the proof of \eqref{e:timing-tail}
applies. If $\tau_b-\tau$ stays bounded, retain
the tail with $\mathcal R_h(\tau_b)=1+o(1)$
from the estimate just proved. Thus
$\mathcal R_h=1+o(1)$ for all $T\to0$ before
this section. The logarithmic rate of the
fitted area lapse in $\tau$ on the characteristic
is $-(1+k_0)/2$ by \eqref{e:force-length}.
Here $k_0\to1$ with two derivatives and the
deviation has integral $o(1)$ by
\eqref{e:amplitude-cone}. The logarithmic rates
of the true and fitted lapses in harmonic time
agree to exponentially small errors as in
\eqref{e:intrinsic-lapse}. This proves the
remaining lapse estimate and the derivative
statements, using also the rate of the affine
density in \eqref{e:force-transfer}. In these
comparisons one may differentiate twice in $s$.
Indeed the frame comparison and the estimate
of displacement in the proof of \eqref{e:affine-tail}
include the velocity error with its first
derivative by the transport equations. Derivatives
of the fields are controlled by \eqref{e:long-fit}
and the higher derivative estimates of
Section~\ref{s:long-cone}, using the evolution
equations for time derivatives. The cost of a
fixed power of $1/t_a$ is absorbed as in the
proof of \eqref{e:decline-complex}, since
$\tau_b=O(\epsilon h^{-2})$. This gives as well
$M-M_c=o(T^{5/2})$ up to the common section.

On the remaining part use the last fit.
The displacement in $(\xi,y)$ at equal $t_a$
is
\[
       (\xi+\sigma t_a,y-y_*)=(\xi_f,y_f-y_*)
                                     +O(e^{-(1-C\nu)\Pi})
\]
with two scaled derivatives by the proof of
\eqref{e:grazing-track}. The bound on the
difference of the two velocities in labels
has this precision even near $v=0$, since the
factor $t_a$ from the longitudinal row cancels
the cost of normalizing momentum.
The central characteristic and the displaced
ray are inside the margins of the same fit.
In particular their transverse separation
is $O(\bar h)$ and their difference in longitudinal
labels at fixed area costs $O(\bar h e^{C\nu\Pi})$,
using \eqref{e:fixed-area-coordinates} and
the inverse clock estimates as in
\eqref{e:decline-force}. One may evaluate the
fitted fields directly in $(\xi,y)$ by
\eqref{e:small-angle-time} even at the initial
section of this comparison. With ordinary
derivative costs at most $e^{C\nu\Pi}$, the
matrix difference therefore costs
$O(\bar h e^{C\nu\Pi})$. This suffices up to
$T'=\cB/8$, since $t_a\gtrsim\bar h^{3/8}$.

From $T'=\cB/8$ onwards the first derivative
of $U$ at equal area is
\[
  \partial_{(\xi,y)} U
      =-2\partial_{(\xi_\infty,y)}\overline{P_1}(w_*)
                                            +O(\bar h^\ep)
\]
along the segment joining the two arguments,
including two scaled derivatives along each
interpolated curve. Indeed the calculation for
\eqref{e:decline-matrix} applies since now
$e^{-2v}/t_a\lesssim e^{-\cB/40}$. Differentiating
the equation for $U$ once in either label retains
at least one small factor in the quadratic terms,
and $\xi_\infty-\xi=O(t_a^2 e^{C\nu\Pi})$
with ordinary derivatives at fixed $v$.
The first time derivative of the current
is small by the same equation, also after
one label derivative and a further time derivative.
In taking derivatives along the interpolated
curves, any higher spatial derivatives cost at most
$e^{C\nu\Pi}$ with a factor $O(t_a+e^{-(1-C\nu)\Pi})$
from the motion in $(\xi,y)$. These estimates
give the formula, decreasing $\ep$ if necessary.

Consequently the change of $U/2$ is
$-\bar h\bar x\,\bar\omega+O(\bar h^{1+\ep})$
by the endpoint calculation of
Proposition~\ref{p:grazing-clock}.
The changes of $R$, $t_a U_\xi$ and $t_a R_\xi$
are $O(\bar h^{1+\ep})$ as well, using the
damping of $R$ with ordinary derivatives and
the factor $t_a$ in the last two expressions.
Since $U,R=O(\bar h^\ep)$, substitution in
\eqref{e:amplitude-weyl} gives
\eqref{e:trace-shift}.
\subsection{Two scales of cancellation in the quadratic trace}
\label{s:trace-curves}

On the characteristic the square and the mixed
product of the term linear in $T s_h$ in
\eqref{e:amplitude-matrix} both have zero trace.
The next product involves a logarithmic correction
to the Ernst current. It overtakes the regular
term in $\II$ at $T$ of order $L^{-2}$.
Much later, the displacement towards the next
segment overtakes this product. We can locate the
largest speciality indices by resolving both changes.

Keep the notation of \eqref{e:trace-clock} and
\eqref{e:trace-shift} and put
\[
     B=L_{j+1}=\log(1/\bar h),\qquad
     \mu=-\log T,\qquad
     \mathcal A_2=T^4+L^{-2}\big(T^3(1+\mu/L)+TD+D^2\big).
\]
Use $r,s_h$ for the coefficients $r,s$ in
\eqref{e:amplitude-axis}, in the present area units.
On a subsequence with the limits in
\eqref{e:profile-angle} and \eqref{e:amplitude-alignment}
and fixed $\sigma$, write
\[
       k=b_*^2,\qquad \Omega_*=-c d_*/b_*,
       \qquad D_*=r_*+2i\Omega_*,
       \qquad m=-r_*D_*/4 .
\]
Here $c=2\gamma/\pi$, so $|r_*|=2c/b_*$ and
$Ls_h\to-k r_*$. The symbol $D$ without a subscript
still denotes the time in \eqref{e:grazing-scale}.
Use the orientation of \eqref{e:amplitude-weyl}
and conjugate complex readings upon reversal.

\begin{proposition}\label{p:trace-gap}
For the observers of Theorem~\ref{t:affine-curvature},
as $T\to0$ up to $T'=3\cB/5$,
\begin{equation}\label{e:trace-composite}
 \begin{gathered}
    \tr M^2=6m^2T^4
      -\tfrac32\sigma s_h^2 T^3(D_* -s_h\mu)
      +s_h^2(TD+D^2/2)+o(\mathcal A_2),\\
    |\tr M^2|+|\det M|^{2/3}
        \asymp \big(T^2+(T+D)/L\big)^2 .
 \end{gathered}
\end{equation}
The error in the first line includes two
$T\partial_T$ derivatives. If $D/T\to0$ and $LT\to0$,
$\det M\sim-(\sigma T s_h/2)^3$ with the same derivatives.
\end{proposition}

\begin{proof}
\emph{The second term on the axis.}
We need one logarithmic coefficient beyond
\eqref{e:amplitude-jump}. In the factor $F_h$
of \eqref{e:profile-fixed} use the same area rescaling
as in Section~\ref{s:milne}, replacing $v$ by
$\rho(x_c)v$, and conjugate by $O_h$ as in
\eqref{e:profile-product}. Write $J$ for rotation
by $\pi/2$ and $S(z)$ for the current matrix,
so $J S(z)=S(i z)$. On the real line near zero
put $q=\log|v|$ and take $\mathcal L_\pm=\log F_{h,\pm}$
near the identity. Write $\ell=\sgn v$ for the
branch of the jump. Its logarithm is
\[
    \log(F_{h,-}^{-1}F_{h,+})
        =i v H_\ell+i v^2 K_\ell+O(|v|^3),
        \qquad H_\ell=O(L^{-1}),\quad K_\ell=O(L^{-2}),
\]
with real symmetric trace free coefficients by
unitarity and symmetry. The bounds follow from
the derivatives of $K_R,K_L$ in
Section~\ref{s:central-profile}. We keep seven
Euler derivatives in these expansions.

By the Cauchy calculation of \eqref{e:amplitude-jump},
\[
     \mathcal L_\pm=v(P+\Omega_h J+S_0 q\pm i H_\ell/2)
                             +O(|v|^{7/4}),\qquad
     S_0=(H_--H_+)/(2\pi)=S(s_h)/2
\]
with $P$ real symmetric trace free and $\Omega_h$ real,
both bounded. Comparing at fixed $v$ then letting
$v\to0$ in \eqref{e:profile-fixed} gives
$\Omega_h\to\Omega_*$ from the skew part
of the generator. In the jump of
$\operatorname{sym}\mathcal L$ the quadratic
coefficient is $i(K_\ell+\Omega_h J H_\ell)$.
Indeed in the logarithm of the product the
commutator enters with factor $1/2$, and the
commutator of two symmetric matrices is skew.
The remainder is $O(|v|^{11/4})$.
Thus the coefficient of $v^2 q$ in
$\operatorname{sym}\Re\mathcal L_\pm$ is
$\Omega_h J S_0+O(L^{-2})$. Here one subtracts
the Taylor polynomial through degree two in
the Cauchy integral of the remainder, exactly as
for \eqref{e:amplitude-jump}, now with kernel
$v^3/(x^3(x-v))$. This leaves $O(|v|^{11/4})$
in the same rescaled H\"older norms.

The real symmetric boundary product
$F_{h,\pm}^{-*}F_{h,\pm}^{-1}$ consequently has
trace free part
\[
   -2v(P+S_0 q)+v^2\big(P_2+(-4\Omega_h J S_0+O(L^{-2}))q\big)
                                     +O(|v|^{8/3})
\]
with $P_2$ bounded. In fact $\mathcal L_\pm^2$
is scalar, and the mixed product
$\mathcal L_\pm^*\mathcal L_\pm$ contributes
$-2\Omega_h J S_0$ to the indicated coefficient.
The scalar part is fixed by determinant one.

Put $v=T\cos\theta$ in this product and take the
disk factor as in \eqref{e:amplitude-cubic}.
The linear term of the factor has only odd Fourier
indices with real symmetric trace free coefficients.
Thus the mean of its product with its adjoint is
scalar. The second order term has only even indices,
and twice the trace free symmetric part of its
constant coefficient is the mean of the displayed
quadratic term. Since the mean of $\cos^2\theta$
is $1/2$, recovery by $-T\partial_T$ at the disk
centre and by the first Fourier coefficient gives
\begin{equation}\label{e:trace-axis}
 \begin{aligned}
    U(T,0)&=T^2 u(q)+O(T^{8/3}),&
               u(q)&=u_0+u_1q,\qquad q=\log T,\\
    R(T,0)&=T C(q)+O(T^{8/3}),&
               C(q)&=r+s_h q,\qquad
                   u_1=2i\Omega_h s_h+O(L^{-2}).
 \end{aligned}
\end{equation}
Indeed the velocity uses twice the symmetric part
of the logarithmic derivative, giving
$S(u_1)=4\Omega_h J S_0+O(L^{-2})$. The errors follow
by the same circle estimates and smooth factorization
as for \eqref{e:amplitude-cubic}, through five Euler
derivatives. The coefficient $u_0$ here tends to
$i\Omega_* r_*$ by comparing at fixed $T$
with the model and then letting $T\downarrow0$,
as in the calculation following \eqref{e:timing-tail}.

\smallskip\noindent\emph{The product with the linear tide.}
For this calculation abbreviate $s_h$ to $s$.
The current equations after \eqref{e:amplitude-cone}
give, on $|X|\le T$,
\[
 \begin{aligned}
   U&=-sX+T^2u+X^2V+O(T^{8/3}),&
                 V&=u_1+i s\Im C,\\
   R&=TC+TXd+O(T^{8/3}),&
                 d&=Q(C)-2u-u_1 .
 \end{aligned}
\]
In fact on the axis $TU_X=-Ts+O(T^{8/3})$ and
$TR_X=T^2d+O(T^{8/3})$. Differentiating gives
$T^2R_{XX}=O(T^{8/3})$ and
$2V=-d'(q)+i\Im(\bar s C)$. The Taylor remainder
is sufficient for mixed scaled derivatives through
order three with at most two Euler derivatives.
Indeed ordinary derivatives of spatial order
$j\le5$ cost $O(T^{-j/40})$ by the proof of
\eqref{e:milne-regular}. Hence the bound $O(T^{-3/40})$
at spatial order three persists through two
Euler derivatives by the equations.

Write $M_c=(\sigma Ts/2)N+T^2 M_2+O(T^{8/3})$,
where $N$ is the second matrix of \eqref{e:amplitude-matrix}.
Substitution at $X=-\sigma T$ in \eqref{e:amplitude-weyl}
gives
\[
 \begin{aligned}
  \tr(N M_2)
   &=u-V-\tfrac34s^2+\tfrac12(d-Q(C))
              -\tfrac12(\Re s+3i\Im s)C-\Re(\bar s C)\\
   &=-\tfrac32(u_1+sC+s^2/2).
 \end{aligned}
\]
Here $\tr N^2=0$ and $\det N=-1$. The entries of
$M_2$ cost $O((1+\mu/L)^2)$ and for $\mu=o(L)$
they tend to those of $m\diag(1,-2,1)$, with
derivatives of positive order tending to zero.
For $\mu\gtrsim L$ the whole term
$T^4\tr M_2^2$ is $o(\mathcal A_2)$.
This gives the first two terms of
\eqref{e:trace-composite} for $M_c$ using
\eqref{e:trace-axis}. Errors $o(T^{5/2})$ in the
matrix cost $o(\mathcal A_2)$, since
$T^{7/2}/L\le (T^4+T^3/L^2)/2$ and
$T^{1/2}(1+\mu/L)^2=o(1)$.

Up to $T'=\cB/8$ the terms containing $D$ are
negligible. Thereafter \eqref{e:trace-shift}
adds to the trace
\[
         2\sigma Ts W_0\zeta+2(W_0\zeta)^2+o(\mathcal A_2).
\]
Indeed $T$ is now exponentially small in $B$,
and $W_0\zeta\sim\sigma s D/2$ by
\eqref{e:grazing-inclination}, \eqref{e:height-return}
and $k|r_*|=2\lim c_\eta$. This proves the trace
expansion with both derivatives.

For $D/T\to0$ and $LT\to0$ the first matrix
$(\sigma Ts/2)N$ dominates, proving the determinant
formula. For $LT$ bounded below the trace is
asymptotic to $6m^2T^4$, and for $T/D$ bounded
it is asymptotic to $s^2(TD+D^2/2)$. These three
ranges give the second line of \eqref{e:trace-composite}.
\end{proof}

\smallskip\noindent\emph{The two profiles.}
Set
\[
 \begin{aligned}
    T_{\rm o}&=\frac{4k^2}{|D_*|L^2},
       &\nu_{\rm o}&=\operatorname{ph}(\sigma\overline{D_*}),\\
    T_{\rm i}&=D\kappa,\qquad
       \kappa=\sqrt{\frac{2}{3^{4/3}B\bar h}},
       &\nu_{\rm i}&=\operatorname{ph}(\sigma r_*).
 \end{aligned}
\]
By \eqref{e:height-return} and \eqref{e:height-phase-map}
the two phases are those of
\[
   -\sigma(\cos\varphi-i b_*\sin\varphi),\qquad
   -\sigma(b_*\cos\varphi+i(\sin\varphi-d_*)),
\]
respectively, with the limiting entering angle.
Thus $\nu_{\rm i}$ is real exactly at
$\sin\varphi=d_*$, and $\nu_{\rm o}$ at $\sin\varphi=0$.
In either case its sign is that of $-\sigma\cos\varphi$.
For bounded phase prescriptions with limits $y,\bar y$,
in the chosen spacetime orientation they are
\[
         \nu_{\rm o}=e^{i\theta},\qquad
         \nu_{\rm i}=\sech\bar y+i\tanh\bar y
\]
by \eqref{e:speciality-angle} and
\eqref{e:speciality-coefficients}. In particular
the phases equal one precisely at $y=0$ and
$\bar y=0$, respectively.

On compact positive intervals of $x=T/T_{\rm o}$,
\begin{equation}\label{e:trace-outer}
     \frac{\tr M^2}{6m^2T^4}\longrightarrow1-\frac{\nu_{\rm o}}x,
       \qquad
     \frac{\SI}{L^6}\longrightarrow
          \frac{\nu_{\rm o}^6}
               {256 k^6 x^3(x-\nu_{\rm o})^3}.
\end{equation}
On compact positive intervals of $z=T/T_{\rm i}$,
\begin{equation}\label{e:trace-inner}
     \frac{\tr M^2}{s_h^2TD}\longrightarrow1-\nu_{\rm i}z^2,
       \qquad
     \frac{\SI}{\kappa^3}\longrightarrow
          \frac{27z^3}{32(1-\nu_{\rm i}z^2)^3}.
\end{equation}
All limits hold in $C^2$, using reciprocals at
poles. Indeed substitute in \eqref{e:trace-composite}
and use $\SI=54(\det M)^2/(\tr M^2)^3$.
In \eqref{e:trace-inner} we have $\mu\sim B/2$ and
\[
       \tfrac34 k |r_*|B D\kappa^2/L\longrightarrow1
\]
by \eqref{e:grazing-inclination}. These are the only
two scales where the trace can be $o(\mathcal A_2)$.
In fact $|D_*-s_h\mu|\asymp1+\mu/L$ since
$2|\Omega_*|=|d_*|\,|r_*|$.
Between the scales the cubic term dominates,
as follows by comparing $T^2(1+\mu/L)$ with $D$,
using $\mu\sim B/2$ whenever these two orders
are comparable.

The first profile has a separate local peak
in modulus when $C_{\rm o}=\Re\nu_{\rm o}>2\sqrt2/3$.
Indeed $x^2|x-\nu_{\rm o}|^2$ has derivative
$2x(2x^2-3C_{\rm o}x+1)$. The peak is at the
larger root and a local minimum at the smaller,
up to $o(1)$ in $x$. Below the threshold the
limiting modulus is strictly decreasing with
nonvanishing derivative. At equality it has a
stationary inflection.

The second peak is present for every phase.
The limiting modulus in \eqref{e:trace-inner}
is
\[
              \tfrac{27}{32}(z^2+z^{-2}-2C_{\rm i})^{-3/2},
                          \qquad C_{\rm i}=\Re\nu_{\rm i}.
\]
It is largest at $z=1$. For $C_{\rm i}=-1$
it is finite there, whereas for $C_{\rm i}=1$
the limit has a pole. A complementary profile
measures the depth of the loss in $|\II|$. Set
\begin{equation}\label{e:trace-depth}
 \begin{aligned}
    A_j&=\left(\frac{2\alpha c_\eta}{p h}\right)^2
              \Delta_D^{-1/13}\kappa^{-14/13},\\
    \frac{\Delta^{25/13}|\II|}{A_j}
       &\longrightarrow z^{-14/13}|1-\nu_{\rm i}z^2|.
 \end{aligned}
\end{equation}
This follows by \eqref{e:trace-clock} since
$N_{\rm area}^2\sim\Delta p\,l_h T/\alpha$ and
$\Delta\sim\Delta_D\kappa z$. The squared profile
has its unique minimum at the positive root of
\[
                       6z^4+C_{\rm i}z^2-7=0 .
\]
Each stated nondegenerate extremum persists uniquely
near its limiting location. Use $C^2$ convergence
of the square in \eqref{e:trace-depth} and of the
inverse modulus to the power $2/3$ for the two
index profiles, allowing an infinite peak if the
trace vanishes.

\smallskip\noindent\emph{Uniform lower bounds.}
The two profiles also control the trace without
any phase restriction. Put
\[
      H(u)=\log^+\frac{\mathcal A_2}{|\tr M^2|},
      \qquad \log^+x=\log\max(1,x).
\]
Take the decline from a sufficiently small fixed
$T_0>0$ through $T'=3\cB/5$. For windows contained
in this interval,
\begin{equation}\label{e:trace-floor}
 \begin{aligned}
    \frac1{2r}\int_{u-r}^{u+r}H(v)\,\dd v
         &\le C+\log(1/r) &&(0<r\le1),\\
    |\tr M^2|&\gtrsim \rho_{j+1}\mathcal A_2
                          &&\text{with \eqref{e:decline-avoid}} .
 \end{aligned}
\end{equation}
In the second line take $\rho_j$ sufficiently
slowly decreasing as there. For the first,
outside fixed compact intervals of the two
ratios $x,z$ we have $|\tr M^2|\gtrsim\mathcal A_2$
by dominance of the respective terms. On those
intervals the real part of the normalized trace
in either profile has derivative bounded away
from zero near every possible zero. The normalizing
moduli are comparable to $\mathcal A_2$ there.
By \eqref{e:trace-clock} and compactness the
length in $u$ of $\{H>b\}$ is therefore at most
$C e^{-b}$ for large $b$. This includes fixed
small $T$, where the limiting trace is
$6m^2T^4+O(T^5)$ by \eqref{e:amplitude-matrix}.
Integrating $\min(C e^{-b},2r)$ above a fixed
level proves the first line.
For the second, in \eqref{e:trace-outer} and
\eqref{e:trace-inner} the distances of the
target phases from the real axis are bounded
below by constant multiples of $|y_j|$ and
$|y_{j+1}|$ on bounded target sets. Take the errors
in these approximations to be $o(\rho_{j+1})$
by the same uniform extraction as for
\eqref{e:decline-avoid}, slowing the sequence
before adjusting the targets.

In particular with $b=\max(0,\min(\mu,B-\mu))$
we have
\begin{equation}\label{e:trace-logs}
 \begin{aligned}
   \log|\II|&=2u+2(\mu-B)_+-b+O(L+H),\\
   \log^+|\SI|&=3b+O(L+H),\\
   \log\big(|\II|+|\tr\cW^3|^{2/3}\big)
                  &=2u+2(\mu-B)_++O(L).
 \end{aligned}
\end{equation}
The first two lines are used off zeros of $\II$.
Indeed $u=6B+\mu+O(L)$ by \eqref{e:decline-multipliers}
and \eqref{e:decline-clock}, while
$-2\log N_{\rm area}=u+\mu+O(L)$ by
\eqref{e:trace-clock}, using the same comparison
up to bounded factors for fixed small $T$.
Further,
$-\log\mathcal A_2=\min(3\mu,\mu+B,2B)+O(L)$.
For the second line use the determinant equivalent
whenever $b\ge L$, and the upper bound in
\eqref{e:trace-composite} otherwise.
Thus the lowest ratio of $\log|\II|$ to $u$
and the highest ratio of $\log^+|\SI|$ to $u$
in the decline are $25/13$ and $3/13$ in the limit,
both at $\mu/B\to1/2$. This holds for fixed width
means of the logarithms by \eqref{e:trace-floor},
and pointwise with \eqref{e:decline-avoid}, since
$\rho_{j+1}\ge1/(j+2)$.
The same lower rate holds for the logarithm
of the mean of $|\II|$, by Jensen's inequality
and $|\tr M^2|\lesssim\mathcal A_2$.

With \eqref{e:decline-avoid}, the maximum of
$|\SI|$ and minimum of $\Delta^{25/13}|\II|$
throughout this decline occur at the second scale.
Indeed the logarithmic estimates first give
$\mu\sim B/2$ for either extremum. If $z\to0$
or $z\to\infty$ there, then
$|\tr M^2|\asymp |s_h|^2TD(1+z^2)$ by
\eqref{e:trace-composite}. Hence $|\SI|/\kappa^3$
tends to zero and $\Delta^{25/13}|\II|/A_j$ to
infinity. Thus both extrema are unique on every
sufficiently late decline. Put
$C_{{\rm i},j}=\sech y_{j+1}$ and let $z_j$ be the positive
root of $6z_j^4+C_{{\rm i},j} z_j^2-7=0$. We obtain
\begin{equation}\label{e:trace-extremes}
 \begin{aligned}
    \max|\SI|&\sim\frac{27\kappa^3}{32[2(1-C_{{\rm i},j})]^{3/2}},\\
    \min\Delta^{25/13}|\II|&\sim
         A_j z_j^{-14/13}\big|1-e^{i F(y_{j+1})}z_j^2\big|
 \end{aligned}
\end{equation}
with $F$ of \eqref{e:speciality-angle}. Indeed
the normalized trace in \eqref{e:trace-inner}
differs from the target by $o(\rho_{j+1})$ on
compact positive intervals, giving relative
errors $o(1)$ even for $y_{j+1}\to0$.
\subsection{The growth rates}

\begin{proof}[Proof of Theorem~\ref{t:trace-growth}]
Consider the interval from entry on step $j$
to the next entry. As before write
$L=\log(1/h_j)$ and $B=\log(1/h_{j+1})$.
In addition to \eqref{e:decline-multipliers} we use
\begin{equation}\label{e:trace-momentum}
            -\log(ph)=2\sum_{k\le j} L_k+O(j)
\end{equation}
by the transfer of $p$ in \eqref{e:affine-transfer}.

Up to the marked wave, \eqref{e:trace-incident}
and \eqref{e:trace-compact} give
\[
       \log(\Delta^2\mathfrak K)=4L+o(L)
\]
through $s=\theta$. Thereafter the right hand
side is $O(L)$, bounded below by $(7/2-o(1))L$.
At entry $u\asymp L$ by \eqref{e:affine-entry}
and \eqref{e:affine-early}. At $s=\theta$ we have
$u\gtrsim h^{-2}$ by the lapse decay. Hence
$4L$ agrees with $s(u)$ to within $O(\log u)$
through $s=\theta$, since
$u_{j-1}=6L+O(L_{j-1})$. In fact the error
in the first display is $O(L_{j-1})$ by
\eqref{e:trace-momentum}. From $\theta$ to
the wave we have $L=O(\log u)$.
On this approach $\log^+|\SI|$ is bounded
except possibly on compact positive intervals
of $T$. There use Proposition~\ref{p:trace-zeros}
for the logarithmic loss in the quadratic trace.
It costs $O_b(\log u)$ in the mean for $b<\infty$,
and $O(\log(j+1))$ pointwise with
\eqref{e:decline-avoid}.
This controls both readings since
\[
          \mathfrak K=|\II|\big(1+(|\SI|/6)^{1/3}\big)
\]
off the isolated zeros.

On the decline use \eqref{e:trace-logs} and
\eqref{e:trace-floor}. Here $u_j=6B+O(L)$,
$u=6B+\mu+O(L)$ and $L=O(\log u)$, giving
\eqref{e:trace-growth} and \eqref{e:trace-rates}
up to $T'=3\cB/5$. For the divergence in
\eqref{e:trace-growth} we have more precisely
\begin{equation}\label{e:trace-decline}
         (ph)^2\Delta^2\mathfrak K
                    \asymp 1+(LT)^2+(D/T)^2
\end{equation}
by \eqref{e:trace-clock} and
\eqref{e:trace-composite}.

Finally for $T'\ge11\cB/20$ we have
$\mathfrak K\sim|\II|\asymp\bar h^2/N_v^4$
and $\SI=o(1)$ by the leading diagonal matrix
in the proof of \eqref{e:affine-late}.
Thus \eqref{e:affine-switch} gives
\[
  \begin{aligned}
       u&=6B+2T'-\min(T',3B)+O(L),\\
       \log(\Delta^2\mathfrak K)&=2\min(T',3B)-2B+O(L).
  \end{aligned}
\]
This completes the estimates to the next entry.
All comparisons hold across the ends of the
averaging intervals used in the proof. In fact
one can enlarge the compact $T$ intervals as in
the proof of \eqref{e:least-tide}, and the
sublevel estimates apply also to parts of a
window by integration with the full width
as denominator.
The slopes in $u$ of the three comparison
functions are bounded between marks, and
the jumps at the marks cost $O(\log u)$.
This proves \eqref{e:trace-rates}.

Since $s d=0$, the two segments follow at once.
Indeed $d/u$ ranges from zero up to $1/13$ at
$u=13u_j/12$, while $s/u$ ranges from zero up
to $4/9$ at $u=3u_j/2$. This proves also
\eqref{e:trace-powers}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{c:trace-logarithms}]
Between entries the minimum of
$\Delta^2\mathfrak K$ is comparable to
$\sqrt h/(ph)^2$ by \eqref{e:trace-incident},
\eqref{e:trace-compact}, \eqref{e:trace-decline}
and the estimate on the last interval.
This order is attained for $x_0=0$, since the
opposite characteristic foot crosses zero.
At such a point $u\asymp h^{-2}$, and throughout
the step $u\lesssim h^{-2}$. By
\eqref{e:trace-momentum} the logarithm of the
minimum is
\[
            \tfrac72 L_j+4\sum_{k<j}L_k+O(j).
\]
Using $\log_i(h^{-2})=2L_{j+1-i}+O_i(1)$
gives the first row as in \eqref{e:least-logs}.

For the other two rows it suffices by
\eqref{e:trace-rates} to consider
$u/u_j\to13/12$. Put $z=T/(D\kappa)$ as in
\eqref{e:trace-inner}, so that $\mu\sim B/2$.
The two respective comparison quantities are
\[
          \log A_j,\qquad
             -\log\big((\Delta_D\kappa)^{3/13}\kappa^3\big).
\]
In fact before averaging, subtracting these
quantities from the corresponding expressions
in the table gives respectively
\[
 \begin{aligned}
      \log\big(z^{-14/13}(1+z^2)\big)+O(1+H),\\
      \log\big(z^{-42/13}(1+z^2)^3\big)+O(1+H)
 \end{aligned}
\]
by \eqref{e:trace-composite}, \eqref{e:trace-clock}
and $\Delta\sim\Delta_D\kappa z$. Here
$\mathcal A_2\asymp |s_h|^2 TD(1+z^2)$.
Both logarithms are bounded below and are
bounded at $z=1$, also on averaging windows
centred there. By \eqref{e:trace-floor} the
error costs $O(1)$ for $b=0$ and $O(\log(j+2))$
for every $b$ with \eqref{e:decline-avoid}.

Use $\log\kappa=(B-\log B)/2+O(1)$,
$\log B=2L+O(1)$ and
$\log\Delta_D=-7B+\log Q_j+O(1)$.
By \eqref{e:trace-depth}, \eqref{e:decline-multipliers}
and \eqref{e:trace-momentum} the two comparison
quantities are
\[
      \frac{80L_j+66\sum_{k<j}L_k}{13}+O(j),
       \qquad
      \frac{84L_j+42\sum_{k<j}L_k}{13}+O(j).
\]
Since $u\asymp h^{-2}$ this proves
\eqref{e:trace-logarithms}.
\end{proof}
\section{The three Weyl eigenvalues}
\label{s:weyl-spectrum}

All three eigenvalues can diverge along the
same observer, even the one that becomes small
compared with the other two near a change of
axis. We determine the rate for this third
eigenvalue. Its minimum relative to the critical
power occurs when the spatial derivative in
the magnetic curvature first loses its influence
on the determinant.

Write $W_+\ge W_2\ge W_-$ for the three moduli
of the eigenvalues of $\cW$, and set
\[
       G=\min_{i\ne j}|\lambda_i-\lambda_j|,
         \qquad \lambda_i\ \text{the complex eigenvalues of }\cW .
\]
Use $s(u),d(u)$ and the averaging convention
of Section~\ref{s:trace-growth} and put
\[
            n(u)=\min\{s(u),u_j/6\}
                            \qquad (u_j\le u<u_{j+1}).
\]
Thus $n$ first reaches its maximum at $5u_j/4$.

\begin{theorem}\label{t:weyl-spectrum}
For every geodesic of Theorem~\ref{t:affine-curvature}
and every fixed $0\le b<\infty$,
\begin{equation}\label{e:weyl-spectrum}
 \begin{aligned}
        \log W_+ &=u+s(u)/2+O(\log u),
                      & W_2&\asymp W_+,\\
        \langle\log G\rangle_b&=u+s(u)/2+O_b(\log u),\\
        \langle\log W_-\rangle_b&=u+s(u)/2-n(u)+O_b(\log u),\\
        \langle\log|\cJ|\rangle_b&=3u+3s(u)/2-n(u)+O_b(\log u),\\
        \langle\log|\SI|\rangle_b&=3d(u)-2n(u)+O_b(\log u).
 \end{aligned}
\end{equation}
With the pointwise choices in Theorem~\ref{t:trace-growth},
taking $\rho_j$ in \eqref{e:decline-avoid}
sufficiently slowly decreasing, these formulas
hold also for $b=\infty$. The observers then have
Petrov type I everywhere on the late tail, with
\[
           W_-\to\infty,\qquad
           \Delta G\to\infty,\qquad
           \Delta^3|\cJ|\to\infty .
\]
In particular $\SI$ can have cluster set the
whole sphere while omitting $0,1,\infty$ on this tail.
The lower and upper limits of the logarithms
divided by $u$ are given by
\begin{equation}\label{e:weyl-exponents}
  \begin{array}{c|ccccc}
       &W_+,W_2&G&W_-&|\cJ|&|\SI|\\ \hline
     \liminf &1&1&14/15&3&-4/15\\
     \limsup &11/9&11/9&10/9&32/9&3/13
  \end{array}
\end{equation}
with the same convention on averaging.
\end{theorem}

\begin{corollary}\label{c:weyl-logarithms}
For those pointwise observations the law
\eqref{e:trace-logarithms} also holds with
\[
 \begin{array}{c|rr}
     F & \alpha & \alpha'\\ \hline
    \log G-u& 3/8 & 7/8\\
    \log|\cJ|-3u & 2 & 3\\
    \log W_- -14u/15&22/15&22/15\\
    \log|\SI|+4u/15&28/15&28/15
 \end{array}.
\]
The last three rows hold on every geodesic in
the theorem on taking means of the logarithms
over $[u-1,u+1]$.
\end{corollary}

Three algebraic facts reduce the proof to the
discriminant and the determinant. We have
\begin{equation}\label{e:weyl-algebra}
   W_+\asymp W_2\asymp\sqrt{\mathfrak K},
      \qquad W_-\asymp|\cJ|/\mathfrak K,
      \qquad \frac{G^2}{W_+^2}
              \asymp\frac{|\II^3-6\cJ^2|}{\mathfrak K^3}.
\end{equation}
Indeed the eigenvalues sum to zero and their
product is $\cJ/3$. At least two mutual distances
are comparable to $W_+$, and the squared product
of the three distances equals $|\II^3-6\cJ^2|/2$.
The first comparison follows by compactness on
$W_+=1$ since the two traces determine the
characteristic polynomial. Thus
\eqref{e:trace-incident} already gives separation
on approach to the wave. A small value of
$G/W_+$ can only occur near $\SI=1$.
\subsection{The two null screens and algebraic speciality}
\label{s:discriminant-peak}

Use the area units and placements of
Proposition~\ref{p:trace-zeros}. Write
\[
   \operatorname{Disc}M=\tfrac12\mathcal I_2^3-27\mathcal I_3^2 .
\]
In the limiting wave the only possible coincidence
of eigenvalues occurs when the tide in one of the
two longitudinal null directions vanishes.

\begin{proposition}\label{p:discriminant-peak}
For all sufficiently small $|\delta|$ the limiting
wave is of type I on the incident ray except at
$t=t_0(\delta)$ for two placements, where it is
of type II. For $\delta\ne0$ and any one placement
at most one of the two null tides and the two
traces vanishes anywhere on the ray.

For the observers of Theorem~\ref{t:affine-curvature},
on each compact interval $K\Subset(0,\infty)$ in $T$
and every sufficiently late step the actual Weyl
tensor is of type I with at most one exception,
necessarily of type II. For $T(u)\in K$ we have
\begin{equation}\label{e:discriminant-peak}
 \begin{aligned}
  \frac1{2r}\int_{u-r}^{u+r}\log^-|\operatorname{Disc}M(v)|\,\dd v
        &\le C_K+\log(1/r) &&(0<r\le1),\\
  |\operatorname{Disc}M(u)|&\gtrsim_K\rho_j
                         &&\text{with \eqref{e:decline-avoid}} .
 \end{aligned}
\end{equation}
Thus the latter observers see type I throughout $K$.
The same estimates hold with
$|1-\SI|/\sqrt{1+|\SI|^2}$, continued by one at infinity.
\end{proposition}

\begin{proof}
In the model of \eqref{e:peak-matrix} put
\[
     Z_\pm=M_{11}-M_{22}\pm2i M_{12},\quad
     V_\perp=Z_+ Z_-,\quad m=M_{33}.
\]
The eigenvalues are $m,(-m\pm\sqrt{V_\perp})/2$, so that
$16\operatorname{Disc}M=V_\perp(9m^2-V_\perp)^2$.
The longitudinal eigenvalue stays simple. Indeed
write $\zeta_\pm=\ell\pm ik$, $q=2\ell+tkg$. Then
\[
 \begin{aligned}
   Z_\pm&=w\big[\tfrac34w\zeta_\pm^2-
                      i\big((d\mp itg)\zeta_\pm+\ell/2\big)\big],\\
   (9m^2-V_\perp)/w^2
       &=4d^3+(d+t^2g^2)\ell^2+q^2-3\ell q\\
       &\qquad+iw\big[6d(d\ell-q)+3\ell^3/2\big]\\
       &=(4+O(|\delta|))d^3 .
 \end{aligned}
\]
The last bound is uniform for $t>0$. Indeed
$\ell=O(|\delta|\min(t^2,t))$ and
$(tf')'=-tFg$ gives
\[
    q=2\int_0^t z\big((Fg)(t)-(Fg)(z)\big)\,\dd z
                 =O(|\delta|\min(t^4,t^2)).
\]

For fixed $t$ use circle coordinates $v=B'/B$,
$p=\gamma/B$ on the placements. Indeed
\[
    v^2+p^2=1,\qquad
    (\beta,\gamma)=\frac{(\sinh t-v\cosh t,p)}
                           {\cosh t-v\sinh t}.
\]
The reflection $R_t$ changing $v$ to $-v$ sends
$w$ to $-\bar w$ and hence $Z_\pm$ to $\bar Z_\mp$.
By \eqref{e:peak-distance} the two screens thus vanish
respectively at $P_{0,+}=(\sech y_0,\tanh y_0)$ and
$P_{0,-}=R_{t_0}P_{0,+}$, both at $t_0$. On compact
positive intervals,
\[
   |\operatorname{Disc}M|\asymp |t-t_0|+
          \min_{\epsilon=\pm1}|(\beta,\gamma)-P_{0,\epsilon}|.
\]
Indeed $R_t$ depends smoothly on $t$ and the two
placements stay separated. At either zero only
one screen vanishes, so the transverse block has
a single eigenline, giving type II. The derivative of
$\gamma$ in $\delta$ at zero for $P_{0,-}$ is
$e^6 y_0'(0)$, between $3.3$ and $3.7$ by
\eqref{e:peak-zero} and its proof. For $P_{3,-}$
it is below $3.2$ and for $P_{2,-}$ above $4$ by
\eqref{e:trace-slopes} (the same series give
$y_3'(0)<0.011$). Thus all six placements are
distinct for small nonzero $\delta$.

Every limiting zero is simple along the ray.
The $C^1$ comparison in constant units used for
\eqref{e:trace-window} gives the first bound in
\eqref{e:discriminant-peak} and at most one actual
zero on $K$, by strict monotonicity of one component
near the only possible limiting zero. At such a
limit $I,M,M^2$ are linearly independent, an open
condition. Hence an actual coincidence there also
has type II, since the third eigenvalue stays separate.

Under \eqref{e:decline-avoid} the placements stay
in a compact subset of $\beta>0$. Thus in the fit
$|Z_-|$ and $|9m^2-V_\perp|$ stay bounded below by the
limiting calculation. For $|Z_+|$ use the lower
bound on the tide in \eqref{e:decline-compact}
and \eqref{e:force-transfer}, with $\mathcal R_h\asymp1$.
The exponentially small errors in the traces as in
\eqref{e:trace-unit} give the second bound.
Finally $|\mathcal I_2|^3+|\mathcal I_3|^2\asymp1$
on compact intervals by \eqref{e:trace-distance}
and the distinct limiting times. This gives the
assertion for the index.
\end{proof}
\subsection{Separation of the Weyl eigenvalues through the wave}

The first matrix in \eqref{e:amplitude-matrix} has
a repeated eigenvalue. Its splitting within the
limiting wave competes with the term linear in $T$
already at $T\asymp L^{-1/3}$. The phase deciding
this competition is the same one that controls
the cubic of \eqref{e:speciality-polynomial}.

For the three eigenvalues of $M=N_{\rm area}^2\cW$ put
\[
     g(M)=\frac{\min_{i<j}|\lambda_i-\lambda_j|}
                    {\max_i|\lambda_i|},\qquad
     A=\min\big(1,T^2+1/(LT)\big).
\]

\begin{proposition}\label{p:discriminant-wave}
Fix $\eta_0>0$ sufficiently small. For every
observer of Theorem~\ref{t:affine-curvature}
take the interval from any fixed $T_0>0$ down to
$T'=3\cB/5$ on each sufficiently late step.
The Weyl tensor is of type I with at most five
exceptions. We have $g(M)\lesssim A$ and for
windows contained in this interval
\begin{equation}\label{e:discriminant-wave}
 \begin{aligned}
    \frac1{2r}\int_{u-r}^{u+r}
        \log^+\frac{A}{g(M)}\,\dd v
        &\le C+\log(1/r) &&(0<r\le1),\\
    g(M)&\asymp\sqrt{|\rho-1|+|\beta_j|}
                             &&(1/2\le\rho\le2).
 \end{aligned}
\end{equation}
Here $\rho=\Delta/\Delta_D$ and $\beta_j$ is the
inclination in \eqref{e:grazing-profile}. With
\eqref{e:decline-avoid} and $\rho_j$ decreasing
sufficiently slowly, $g(M)\gtrsim\rho_j A$ outside
this last range. The observer then sees type I
throughout the interval, with a unique minimum
of the relative separation given by
\begin{equation}\label{e:discriminant-minimum}
           \min g(M)\sim\sqrt{|\beta_j|},\qquad
           \rho_{\min}=1+\beta_j^2/4+o(\beta_j^2).
\end{equation}
\end{proposition}

\begin{proof}
Write $R_M=\max_i|\lambda_i|$. Since the sum of
the eigenvalues is zero, the larger two differences
are comparable in modulus to $R_M$. Thus
\[
             |\operatorname{Disc}M|\asymp R_M^6 g(M)^2 .
\]
Here $R_M\asymp T^2+(T+D)/L$ by
\eqref{e:trace-composite} and the absence of
simultaneous zeros in \eqref{e:trace-compact}.
On compact positive intervals of $T$ use
Proposition~\ref{p:discriminant-peak}. For the
fitted matrix keep its notation $V_\perp$, writing
\[
   \operatorname{Disc}M=V_\perp J^2,\qquad
   J=\frac{9M_{33}^2-V_\perp}4
    =(M_{11}-M_{33})(M_{22}-M_{33})-M_{12}^2 .
\]
For $1/T=O(L)$ the comparison with the fitted
characteristic costs exponentially little through
two logarithmic derivatives by the proof of
\eqref{e:trace-shift}. In this range all powers
of $1/t_a$ there are absorbed, as also in
\eqref{e:wave-accuracy}.

\smallskip\noindent\emph{Splitting near the end of the wave.}
First consider the model in \eqref{e:peak-matrix}.
Put $F_0=\cosh\delta$, $G_0=\sinh\delta$.
By \eqref{e:profile-translation} the coefficients
in the proof of Proposition~\ref{p:discriminant-peak} satisfy
\[
 \begin{gathered}
    \ell=-F_0G_0t^2/2+O(t^4),\qquad d=F_0^2t^2/4+O(t^4),\\
    q=-F_0G_0(F_0^2+G_0^2)t^4/8+O(t^6).
 \end{gathered}
\]
In $4J/w^2$ the coefficient multiplying $iw$
therefore vanishes at order six and the other
term is $F_0^2 t^6/16+O(t^8)$. With the incident
sign restored, $r_*=\sigma a F_0 w(0)$ up to
conjugation. Comparing $M_{33}=-dw^2+i\ell w/2$
with $M_{33}/T^2\to m=-r_*D_*/4$ gives
\[
    J/T^6\longrightarrow a^4 r_*^2/64,\qquad
    \sigma D_*=a(F_0 w(0)+iG_0)
                =a\,\frac{F_0\beta-i\gamma}{F_0+\gamma G_0}
\]
in the same orientation as $w$, conjugating the
formulas together upon reversal.

Now let $T\to0$ with $LT\to\infty$. Along any extraction
as in \eqref{e:trace-composite}, with $k=b_*^2$, we have
\begin{equation}\label{e:discriminant-split}
 \begin{aligned}
     J&=\frac{a^4r_*^2}{64}T^6+3\sigma m k r_* T^3/L
                                    +o(T^6+T^3/L),\\
     g(M)&=\frac{a^4T^2}{24|D_*|^2}
               \left|1-\frac{48\sigma k D_*}{a^4 LT^3}\right|
                                    +o(A).
 \end{aligned}
\end{equation}
The first formula includes two logarithmic derivatives.
To see why no term of order five is needed, use
the current equation at fixed $X$ in
\eqref{e:amplitude-weyl}. With its local notation,
\[
   M_{11}-M_{33}
     =(1-T\partial_T/2)U-Q(U)/2+DU/2-3U^2/4+(j-A_3)R/2 .
\]
The operator kills every $T^2$ term of the regular
polynomial in \eqref{e:milne-regular} with arbitrary
coefficient in $X$. Hence at $X=-\sigma T$ the
regular parts of $M_{11}-M_{33},M_{12},M_{22}-M_{33}$
start at degrees four, three and two. Their
coefficients converge to those of the model.
The additional terms in the first difference are
$\sigma T s_h+o(T^4+T/L)$, and in $M_{12}$ they are
$O(T/L)+o(T^3)$. Indeed $T s_h\log T=o(T)$,
$U=O(T^2)$, and the remainder in \eqref{e:milne-regular}
is $o(T^4+T/L)$ also after scaled differentiation.
Now $M_{22}-M_{33}\sim-3mT^2$ and
$Z_\pm\sim3mT^2$. This proves the first line using
$Ls_h\to-k r_*$. The two larger differences have
modulus asymptotic to $3|m|T^2$ and $R_M\sim2|m|T^2$.
The discriminant therefore gives the second line
since $m=-r_*D_*/4$.

The two terms in $J$ can cancel only at
$LT^3\asymp1$. For bounded targets the phase of
$\sigma D_*$ is $e^{-i\theta}$ in the chosen
orientation by \eqref{e:speciality-coefficients}.
Thus the exceptional value is $y=0$.
On the next scale, $q=LT$ in a compact positive
interval, put $\chi=2\sigma k/(q D_*)$. From
\eqref{e:amplitude-matrix} we have in $C^2$
\[
     \frac{\operatorname{Disc}M}{m^6T^{12}}
          \longrightarrow
            27\chi^2(\chi-2)^2(3-\chi)(1+\chi).
\]
The phase of $\chi$ is now $e^{i\theta}$, giving
the same exception. In both formulas a nonreal
phase at distance at least $c\rho_j$ from the
real axis gives $g(M)\gtrsim\rho_j A$.
Indeed use \eqref{e:decline-avoid} and take the
errors in the normalized discriminants to be
$o(\rho_j^2)$ on compact positive intervals of
$LT^3$ and $LT$, as in \eqref{e:decline-compact}.

Finally for $LT\to0$ we have $g(M)\asymp1$ if
$T/D\to\infty$ by the determinant equivalent and
trace in \eqref{e:trace-composite}. For $T/D\to0$
use the diagonal limit of \eqref{e:decline-matrix}.
For $T/D$ in a compact positive interval use
$\rho\sim T/D$ and \eqref{e:grazing-matrix}.
The discriminant has just a simple zero at
$\rho=1$ in the limit, and the separation formula
after \eqref{e:grazing-matrix} gives the second
line of \eqref{e:discriminant-wave}.

\smallskip\noindent\emph{Counting coincidences.}
Away from fixed compact positive intervals of
$T,LT^3,LT,T/D$ the estimates give $g(M)\asymp A$.
On these intervals divide $\operatorname{Disc}M$ by
$1,L^{-16/3},L^{-12},|W_0|^6$, respectively,
each comparable to $R_M^6 A^2$ there. The limiting
zeros are simple on the first and last intervals.
On the middle two they have order at most two
by the formulas above, with $C^2$ convergence
in $L^{1/3}T$ or $LT$. Near each zero a real
projection of the normalized discriminant has
first or second derivative bounded away from zero.
Thus a simple zero permits at most one actual
coincidence and a double zero at most two.
On the last interval there is none by
Theorem~\ref{t:grazing}. A zero on either middle
interval requires $\gamma=0$ by the formula for
$\sigma D_*$. This excludes a zero on the first
interval since $\delta\ne0$ by \eqref{e:profile-translation}
and both exceptional
placements there have $\gamma\ne0$ by
Proposition~\ref{p:discriminant-peak}.
For $\beta=1$ we can have a double zero on the
scale $LT^3$, then the double and simple zeros
$\chi=2,3$. For $\beta=-1$ only $\chi=-1$ is
possible. This proves the bound of five by extraction.

The length where $g(M)<bA$ is $O(b)$ for
small $b$, uniformly by extraction. Indeed a
function with second derivative bounded below
by a positive constant spends length $O(b)$
in $[-Cb^2,Cb^2]$, by splitting at slope $\pm b$.
These lengths remain comparable in $u$ by
\eqref{e:trace-clock} and the clock calculation
for \eqref{e:peak-window}. Integrating
$\min(2r,C e^{-z})$ for $z>0$ gives the first
line of \eqref{e:discriminant-wave}.

With \eqref{e:decline-avoid} the minimum must
have $\rho\to1$, since $A\gtrsim L^{-2/3}$ and
$\sqrt{|\beta_j|}=o(\rho_j L^{-2/3})$ by
\eqref{e:decline-multipliers}. Near one the
simple third root has largest modulus. Thus
with $\zeta=1+i\beta_j$ we have
\[
    g(M)^4=\big((\rho-1)^2+\beta_j^2\big)
         \frac{|\zeta+3\rho|^2}{|\zeta+\rho|^4}
                                              +O_{C^2}(\bar h^\ep)
\]
by the same separation formula. The fraction
and its derivative at one tend to $1,-1/2$.
Strict convexity near one and differentiation
give \eqref{e:discriminant-minimum}.
\end{proof}
\subsection{A third cancellation after the wave}
\label{s:determinant-valley}

We follow the determinant down to the change
of axis. As in \eqref{e:trace-shift} take
$M=N_{\rm area}^2\cW$. Keep the notation
of \eqref{e:grazing-matrix} and
\eqref{e:trace-inner}. Write
\[
     w=|W_0|\sim3^{1/3}\bar h,\qquad
         x=T/D,\qquad z=x/\sqrt w .
\]
The two cancellations of the quadratic trace
occur with $x\to\infty$. The one to be resolved
here occurs with $x\to0$.

For $T\to0$ and $x\to\infty$ the two regimes
in \eqref{e:amplitude-matrix} give
\[
      |\det M|\asymp
         \begin{cases}
           T^6 & LT\to\infty,\\
           (T/L)^3 & LT\to0 .
         \end{cases}
\]
Use also \eqref{e:trace-shift} and
Proposition~\ref{p:trace-gap}. On compact positive
intervals of $LT$ we have the profile
\begin{equation}\label{e:determinant-wave}
  \frac{\det M}{m_0^3T^6}
      =-2+3q^2-q^3+o(1),\qquad
         q=\frac{\sigma L s_h}{2m_0}\frac1{LT} .
\end{equation}
This holds through two scaled derivatives by
\eqref{e:amplitude-cone}. Its roots $1,1\pm\sqrt3$
are real and simple. For $x$ in compact positive
intervals \eqref{e:grazing-matrix} gives
$|\det M|\asymp w^3$.

For $x\to0$, through $T'=3\cB/5$, we claim
\begin{equation}\label{e:determinant-tail}
       \det M=-W_0^3\big(x^2+W_0+o(x^2+w)\big),
\end{equation}
including two $T\partial_T$ derivatives. On
the rest of the step the formula holds in
value with just $W_0$ in the parentheses up
to $o(w)$.

Indeed $U/2\sim W_0$ and
$t_a U_\xi=-2\sigma W_0 x+O(t_a\bar h^\ep)$
by the calculation of \eqref{e:decline-matrix}.
Here $t_a=O(h\bar h x)$ and $\zeta\to1$.
Use the same differentiated estimates as in
\eqref{e:trace-shift} for two derivatives.
They give also
\[
   |R|+|R_\xi|\lesssim e^{-v+C\nu\Pi}
                           \lesssim t_a \bar h^{-1/5},
\]
since $\tau_*\le 3B/20$. In \eqref{e:amplitude-weyl}
it is essential to retain a quadratic term in
the middle diagonal entry. With
$D_{\rm E}=(|U|^2+|R|^2)/4$ it reads
\[
     M_{22}=\frac{U^2}4-\frac{D_{\rm E}U}2
             +\frac{R^2+|R|^2}4
             -\frac{t_a R_\xi}2-\frac{(j-A_3)R}2
             +O(\bar h^{5/2}) .
\]
The last error is from the actual metric, by
the Gauss and Codazzi comparison in the proof
of \eqref{e:grazing-track}.
Therefore
\[
 \begin{aligned}
      M_{11}&\sim -M_{33}\sim W_0,\qquad
           M_{22}=W_0^2+o\big(w(w+x^2)\big),\\
      M_{12}&=i\sigma W_0 x+o\big(w(x+\sqrt w)\big),\qquad
           M_{13},M_{23}=O(\bar h^{5/2}).
 \end{aligned}
\]
For example $|R|^2=O(\bar h^{8/5}x^2)=o(w x^2)$.
This proves \eqref{e:determinant-tail}.

For $T'\ge11\cB/20$ the same fixed label
estimates apply in value. Indeed the velocity
comparison up to the final time in the proof
of \eqref{e:grazing-track} gives
$|w_{\rm ray}-w_f|\lesssim(t_a+e^{-\Pi})e^{C\nu\Pi}$
in the old normal labels. The current at these
labels still satisfies $U/2\sim W_0$ by backward
integration as in \eqref{e:grazing-currents}.
Now $t_a\lesssim\bar h^{33/20}$, so that
$t_a U_\xi=o(\bar h^{3/2})$ even using the
crude derivative bound $e^{C\nu\Pi}$.
The error $O(\bar h^{5/2})$ in the actual
entries holds throughout by \eqref{e:return-flat-gap}
in the moving axes and the estimate of $\widehat d$
in \eqref{e:affine-late}. This proves the
remaining assertion.

\smallskip\noindent\emph{The smallest eigenvalue.}
On compact positive $z$ intervals, $W_0/w\to-\nu_{\rm i}$
by \eqref{e:trace-composite} and its proof. Hence
\begin{equation}\label{e:determinant-profile}
   \frac{\det M}{-W_0^3 w}\longrightarrow z^2-\nu_{\rm i},
          \qquad
   \frac{\SI}{w^2}\longrightarrow\frac{27}4(z^2-\nu_{\rm i})^2 .
\end{equation}
The limit of $M/W_0$ is $\diag(1,0,-1)$.
Thus the simple eigenvalue of $M$ with smallest
modulus divided by $W_0w$ tends to $z^2-\nu_{\rm i}$,
by dividing the determinant by the other two
eigenvalues. Recall that $\Delta\sim\Delta_* z$
with $\Delta_*=\Delta_D\sqrt w$ by \eqref{e:trace-clock}.
In particular
\begin{equation}\label{e:determinant-depth}
 \begin{aligned}
    \frac{\Delta^{14/15} W_-}{B_j}
          &\longrightarrow z^{-16/15}|z^2-\nu_{\rm i}|,
      & B_j&=\frac{\alpha w^{3/2}}{p l_h D}\Delta_*^{-1/15},\\
    \frac{\Delta^{-4/15}|\SI|}{C_j}
          &\longrightarrow z^{-4/15}|z^2-\nu_{\rm i}|^2,
      & C_j&=\tfrac{27}4 w^2\Delta_*^{-4/15}.
 \end{aligned}
\end{equation}
The convergences in \eqref{e:determinant-profile}
and \eqref{e:determinant-depth} hold in $C^2$,
taking squares in the first line of
\eqref{e:determinant-depth}. The two minima
in that equation are nondegenerate for the
smooth expressions and occur at the unique
positive roots of
\[
           7z^4+(\Re\nu_{\rm i})z^2-8=0,
        \qquad 14z^4-13(\Re\nu_{\rm i})z^2-1=0
\]
respectively. This follows by differentiation.
The limiting curve of $\SI$ in
\eqref{e:determinant-profile} is a parabola for
$\Im\nu_{\rm i}\ne0$, degenerating to a real
curve at $\nu_{\rm i}=\pm1$.

For use with the logarithms let
\[
          \mathcal A_3=T^6+(T/L)^3+w^3(x^2+w).
\]
From fixed small $T$ to the last section,
$|\det M|\lesssim\mathcal A_3$. As in
\eqref{e:trace-floor}, for any window of half
width $r\le1$ in this interval,
\begin{equation}\label{e:determinant-floor}
 \begin{aligned}
   \frac1{2r}\int_{u-r}^{u+r}
         \log^+\frac{\mathcal A_3}{|\det M|}\,\dd v
                             &\le C+\log(1/r),\\
        |\det M|&\gtrsim \rho_{j+1}\mathcal A_3
                         &&\text{with \eqref{e:decline-avoid}} .
 \end{aligned}
\end{equation}
Indeed possible small ratios occur only on
compact intervals of $LT$ or of $z$ as in the
two profiles. The roots there are simple,
and $\dd\log T/\dd u\to-1$, giving the first
estimate by the same sublevel argument.
For the second the distance to the roots in
\eqref{e:determinant-wave} is bounded below
by a multiple of $|y_j|$, up to $o(\rho_{j+1})$,
since the phase of $q$ tends to the phase in
\eqref{e:speciality-angle}. In
\eqref{e:determinant-profile} use
$|\Im\nu_{\rm i}|=|\tanh\bar y|$ and $y_{j+1}$
in the same way. Here, as in
\eqref{e:trace-floor}, the sequence in the phase
adjustment is taken sufficiently slow.
\subsection{Growth and separation}

\begin{proof}[Proof of Theorem~\ref{t:weyl-spectrum}]
The first line of \eqref{e:weyl-spectrum} follows
from \eqref{e:trace-growth} and \eqref{e:weyl-algebra}.
For the second it suffices to bound the mean of
$\log^+(W_+/G)$ by $O_b(\log u)$. Indeed $G\le2W_+$
and $u+s(u)/2$ changes by at most $O(\log u)$
in a window. For $|\SI|\le1/2$ the ratio is
bounded. This applies on approach to the wave
outside a compact interval of $T$ by
\eqref{e:trace-incident}, and on the final interval
$T'\ge11\cB/20$ by \eqref{e:affine-late} and its
proof. In between use \eqref{e:discriminant-peak}
and \eqref{e:discriminant-wave}, noting
$A\gtrsim L^{-2/3}$ and $L\asymp\log u$ there.
For $b=\infty$ with \eqref{e:decline-avoid},
use also $\log(1/|\beta_j|)=O(L)$ by
\eqref{e:decline-multipliers}. In particular the
eigenvalues then stay distinct.

It remains to estimate the third trace. We show
\begin{equation}\label{e:spectrum-loss}
  \left\langle\log\frac{|\cJ|}{\mathfrak K^{3/2}}\right\rangle_b
                             =-n(u)+O_b(\log u).
\end{equation}
This gives the other three lines by
\eqref{e:weyl-algebra} and $\SI=6\cJ^2/\II^3$.

Up to $s=\theta$ the quotient in
\eqref{e:spectrum-loss} is comparable to $h$
by \eqref{e:trace-incident} and
$n(u)=u_{j-1}/6=L+O(\log u)$.
The rest of the approach costs only $O_b(\log u)$
in the logarithm since $L=O(\log u)$ there.
Use \eqref{e:trace-incident} and then
\eqref{e:trace-window} and \eqref{e:decline-compact}
on compact intervals.

From fixed small $T$ to $T'=3\cB/5$, the quotient
is bounded above by a constant times
\[
     \frac{\mathcal A_3}{\big(T^2+(T+D)/L\big)^3}
                    \asymp\min(1,x^2+w).
\]
The loss for the reverse bound in logarithms
is $O_b(\log u)$ by \eqref{e:determinant-floor}.
Since $-\log x=u-7u_j/6+O(L)$, the logarithm
of the last expression is $-n(u)+O(L)$.
Thereafter \eqref{e:determinant-tail} and
\eqref{e:affine-late} give a quotient comparable
to $w\asymp\bar h$ while $n(u)=B+O(L)$.
This proves \eqref{e:spectrum-loss} including
overlapping windows as in the proof of
\eqref{e:trace-rates}.

The exponents follow by evaluating the ratios
at $u/u_j=1,13/12,7/6,5/4,3/2$ and in the limit
$u/u_j\to\infty$ on a step. On each intervening
interval they are monotone or constant to within
$o(1)$. The two divergence assertions at the
borderline powers follow below.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{c:weyl-logarithms}]
For the gap, take the pointwise choices.
Off $1/2\le\rho\le2$ the bounds just used give
$G/W_+\gtrsim\rho_j L^{-2/3}$ or a constant
lower bound. Throughout the step
$\Delta W_+\ge\exp((7/4-o(1))L)$ by the proof
of Corollary~\ref{c:trace-logarithms}.
On the indicated interval $G/W_+$ can be as
small as order $\sqrt{|\beta_j|}$, while
$\Delta W_+\asymp1/(p h)$. More precisely,
near $\rho=1$ we have
\[
 \left(\frac{p l_h D}{\alpha w}\Delta G\right)^4
    =(1+o(1))\,\frac{((\rho-1)^2+\beta_j^2)
                    ((1+3\rho)^2+\beta_j^2)}{\rho^4}
                                              +O(\bar h^\ep)
\]
where the two errors hold through two derivatives.
Use the squared eigenvalue difference in the proof
of \eqref{e:grazing-profile}, \eqref{e:grazing-time}
and \eqref{e:trace-clock}. Differentiation and
strict convexity near one give
\begin{equation}\label{e:spectrum-minimum}
     \min_{\rm step}\Delta G
          \sim \frac{2\alpha c_\eta}{p h}\sqrt{|\beta_j|},
        \qquad \rho=1+\tfrac54\beta_j^2+o(\beta_j^2)
\end{equation}
at the unique minimum. Indeed its logarithm is
\[
            \tfrac34 L_j+\tfrac74\sum_{k<j}L_k+O(j)
\]
by \eqref{e:trace-momentum} and
\eqref{e:decline-multipliers}, strictly below
the competing orders. This proves the first row
by $u\asymp h^{-2}$ there and $u\lesssim h^{-2}$
throughout.

For $|\cJ|$ on the three intervals of
\eqref{e:trace-incident} we have respectively
\[
  (p h)^3\Delta^3|\cJ|\asymp h,\qquad
       h r_0^2,\qquad
       \frac h\omega(1+\log(1/\omega))^2 ,
\]
by taking the square root of $|\SI||\II|^3/6$.
The least order here is $h^2$, attained at
$x_0=0$ also throughout a window of fixed width
centred there. In fact
$|\dd x_0/\dd u|\lesssim \mathcal R_h/r_0^2
\lesssim h^2$ by the derivative of the
characteristic coordinate on the graph.

From compact positive $T$ through $T'=3\cB/5$
the logarithm of the left hand side stays above
$-O(1+\log(j+2))$, in both senses of the
corollary. Indeed use \eqref{e:trace-compact}
and Proposition~\ref{p:trace-zeros} with
\eqref{e:decline-compact}, then
\eqref{e:trace-decline} and \eqref{e:determinant-floor},
since
\[
       \big(1+(LT)^2+x^{-2}\big)^{3/2}
                                \min(1,x^2+w)\gtrsim1.
\]
From $T'=3\cB/5$ to the next entry,
$\Delta^3|\cJ|\asymp\bar h^4/H_v^3$ by
\eqref{e:affine-switch} and \eqref{e:determinant-tail}.
This is exponentially large in $B$. Windows
crossing the entry satisfy the corresponding
lower bound of the new step. Thus the lowest
logarithmic order of $\Delta^3|\cJ|$ comes from
$-3\log(ph)-2L=4L_j+6\sum_{k<j}L_k+O(j)$.
This gives the second row.

For the last two rows we may restrict to
$u/u_j\to5/4$ by \eqref{e:weyl-spectrum}.
With $z$ of \eqref{e:determinant-profile},
subtract $\log B_j$ and $\log C_j$ respectively.
By \eqref{e:determinant-tail} and
\eqref{e:trace-clock} the remainders are
\[
           \log\big(z^{-16/15}(1+z^2)\big),\qquad
           \log\big(z^{-4/15}(1+z^2)^2\big)
\]
up to $O(1+\log(j+2))$ in either sense of the
corollary by \eqref{e:determinant-floor}.
Both remainders are bounded below up to this
error and attain its order or less at $z=1$.
For the pointwise choices the corresponding
minima between marks are unique for large $j$.
Indeed away from compact intervals of $z$,
when $u/u_j\to5/4$, the unlogged ratios in
\eqref{e:determinant-depth} tend to infinity by
\eqref{e:determinant-tail}. On compact intervals
use the strict minima in \eqref{e:determinant-depth}.
Finally $\Delta_*\asymp\bar h^{15/2} Q_j$ gives
\[
   \log B_j=\tfrac{44}{15}\sum_{k\le j}L_k+O(j),
     \qquad \log C_j=\tfrac{56}{15}\sum_{k\le j}L_k+O(j).
\]
This proves the last two rows.
\end{proof}
\subsection{Integrability at the upper powers}
\label{s:spectrum-integral}

The distinction between the largest and the
smallest eigenvalues persists in the integral
test. At their critical powers the larger two
are integrable and the smallest is not.

\begin{corollary}\label{c:spectrum-integral}
On every geodesic of Theorem~\ref{t:weyl-spectrum}
let $a,b\ge0$, $a+b>0$ and put
\[
       F=W_+^a W_-^b,\qquad D=\frac{11a+10b}{9},
                      \qquad c=\frac{5a-2b}{11a+10b}.
\]
Then $\int F^p\,\dd\lambda$ near the singular end
is finite for $0<p<1/D$ and infinite for $p>1/D$.
For $p=1/D$ it is finite exactly when $c>0$.
This last test holds also after multiplying the
integrand by
\[
             V_m=\left(\prod_{i=1}^m L_i\right)^c ,
       \qquad L_1=u,\quad L_{i+1}=\log L_i ,
\]
for any fixed $m\ge1$. With a further factor
$L_m^\epsilon$ the integral diverges and with
$L_m^{-\epsilon}$ it converges, for every
$\epsilon>0$. The same tests distinguish infinite
upper limit from convergence to zero for $\Delta$
times the integrand.

In particular $|\cJ|^{9/32}$ is integrable, with
$c=1/4$. More generally, for a nonzero polynomial
in $\II,\cJ$ homogeneous of positive degree for
weights $2,3$, take the term $\II^i\cJ^k$ with
least $k$. The tests for the modulus of this
polynomial are those for $a=2i+2k$, $b=k$.
\end{corollary}

\begin{proof}
The upper bound on $\log W_-$ implicit in
\eqref{e:weyl-spectrum} holds pointwise for
every history. Indeed the only losses in the
proof of \eqref{e:spectrum-loss} are for lower
bounds. Thus outside $T'\ge11\cB/20$ in each
late step we have $\log F\le(D-\epsilon_0)u$
for some $\epsilon_0>0$. In this assertion we
include the approach from entry, where
$u\ge(120-o(1))L$ by \eqref{e:affine-entry}.
On the last interval set
\[
        y=\frac{e^{-T'}}{h\bar h^3},\qquad
        \nu=2-\frac{2(a+b)}D=\frac{4a+2b}{11a+10b}.
\]
Here $W_+\asymp\bar h/N_v^2$ and
$W_-\asymp\bar h^2/N_v^2$ by
\eqref{e:affine-late} and \eqref{e:determinant-tail}.
Since $N_v\asymp S_j\bar h^6 y$ by the proof of
\eqref{e:timing-maximum}, \eqref{e:affine-switch}
gives
\[
      \Delta F^{1/D}\asymp R_j(\nu)\frac{y^\nu}{1+y},
       \qquad R_j(\nu)=\frac{S_j^\nu}{p h},
\]
with $p$ on the right the entering momentum.
In fact $(a+2b)/D+6\nu=3$.
As $0<\nu<1$, the maximum and integral in $u$
are both comparable to $R_j(\nu)$, already on
$1\le y\le2$. Use $|\dd u|\asymp|\dd y|/y$.

By \eqref{e:affine-recur} and $4\nu-1=c$,
\[
     \frac{R_{j+1}(\nu)}{R_j(\nu)}
           \asymp \bar h^{2c},\qquad
             V_m R_j(\nu)\asymp_m R_{j-m}(\nu)
\]
as in the proof of \eqref{e:affine-critical}.
These give the tests except in the case $c=0$
at the critical power without the extra factor.
Here $\nu=1/4$ and the equivalents in
\eqref{e:timing-momenta} and after
\eqref{e:timing-maximum} give
\[
      \frac{R_{j+1}(1/4)}{R_j(1/4)}
             \sim 3^{2/3}c_{\eta_j}^{1/2} b_{j+1}^{1/4}.
\]
The right side exceeds one by a fixed amount
for sufficiently small $\eta_0$ by
\eqref{e:height-phase-map} and $2\gamma/\pi>0.329$
in the proof of Proposition~\ref{p:cut-moment}.
This gives divergence also at equality.

Finally $|\II|\lesssim W_+^2$,
$|\cJ|\asymp W_+^2 W_-$ and $W_-\le W_+$.
Thus the indicated monomial bound applies to
every term of the polynomial. On the final
interval $|\II|\asymp W_+^2$ and $\SI=o(1)$,
so the other terms are negligible relative to
the term of least $k$. This gives the same lower
bounds.
\end{proof}
\section{The size of a prescribed history at launch}
\label{s:launch-gauges}

Even for a prescribed sequence of amplitudes
there are many choices of the curve of minima
at each return. Two such curves can be resolved
at a much coarser scale than the width of the
next observation. This accounts for a difference
of one logarithm between Hausdorff and packing
measure on the initial surface.

For $0<t<1$ put $\ell_0(t)=1/t$ and
$\ell_{i+1}(t)=\max\{1,\log\ell_i(t)\}$.
Given any sequence $A_i\ge1$ tending to infinity,
use the gauges
\begin{equation}\label{e:launch-gauges}
       g_{p,d}(t)=\frac{t^d}{D_p(t)},\qquad
       D_p(t)=\prod_{i\ge1}
          \max\{1,\ell_{i+p-1}(t)/A_i\},\qquad p=1,2 .
\end{equation}
Only finitely many factors differ from one at
any scale. The gauges are doubling and equal
$t^{d+o(1)}$ as $t\downarrow0$. Indeed the slope
of $\log D_p$ in $\ell_1$ is $O(1/\ell_1)$,
by summing $1/(\ell_1\cdots\ell_i)$ while
$\ell_i>1$.

\begin{theorem}\label{t:launch-size}
Choose $S,\mathcal O$ in Theorem~\ref{t:central-volume}
as in the proof of Theorem~\ref{t:central-rapidity}.
For every datum as in Theorem~\ref{t:central-record}
consider either of the following sets of launches.
\begin{enumerate}
\item Fix any velocity $u$, $|u|\le1$, in the
frame of Theorem~\ref{t:launch-directions} and
vary the initial position. Take $d=1$.
\item Fix any $(w,r)\in\mathcal O$ of
Theorem~\ref{t:central-volume}, $0<r\le1$, and
vary the unit direction $v$ in the initial
tangent $n+rv$ at $w$. Take $d=0$.
\end{enumerate}
Prescribe any amplitudes $a_j\in J$ and any
signs of $s_j$ in Theorem~\ref{t:valley-record}.
For each sequence $(A_i)$ as above there is a
compact set $E$ of such launches realizing the
prescriptions with the full range of
Theorem~\ref{t:speciality-range} and the
pointwise conclusions of
Theorems~\ref{t:trace-growth} and~\ref{t:weyl-spectrum}.
It carries a probability $\mu$ such that on
all Borel subsets $F\subset E$,
\begin{equation}\label{e:launch-measures}
          \mathcal H^{g_{2,d}}(F)\asymp\mu(F)
                        \asymp\mathcal P^{g_{1,d}}(F).
\end{equation}
Here $\mathcal P$ denotes packing measure.
The Hausdorff and upper box dimensions of $E$
are both $d$. For positions $E$ also contains
a family of compact sets of positive length
on regular arcs as in Theorem~\ref{t:central-curves}.
At rest one can take $E\subset S$ in \eqref{e:all-speeds}.
The same size conclusion holds
for the bounded phase prescriptions of
Theorem~\ref{t:central-rapidity} with arbitrary
signs of $s_j$.
\end{theorem}

In particular the set of launches realizing
each prescription has non-$\sigma$-finite measure
for both gauges in \eqref{e:launch-measures}.
Indeed take the compact set for $(\sqrt{A_i})$.
The ratios of its gauges to those for $(A_i)$
tend to zero by considering arbitrarily long
finite products. A set of finite measure in
the larger gauge therefore has zero measure
in the smaller one.
For packing measure apply this first to the
packing sums on each member of a countable
cover of finite total premeasure. The same
non-$\sigma$-finiteness holds with
\[
     \frac{t^d}{\prod_{i=2}^m\ell_i(t)}
       \quad\text{for Hausdorff measure},\qquad
     \frac{t^d}{\prod_{i=1}^m\ell_i(t)}
       \quad\text{for packing measure}
\]
simultaneously for all fixed $m\ge2$.

\begin{proof}[Proof of Theorem~\ref{t:launch-size}]
Start after the finite initial choices in
Theorem~\ref{t:central-rapidity}, using the right
launch region there. For positions
use Proposition~\ref{p:launch-graph}, then the
inverses of Proposition~\ref{p:fixed-coordinate}
on the inner boxes. For directions we start on
the admissible level of that proposition obtained
in Section~\ref{s:central-volume}. This includes
arbitrarily small positive speeds by
\eqref{e:slow-slide}. The number of initial steps
and the comparison constants may depend on $r$.
On the fixed initial part the distance
\eqref{e:central-distance} at its end is bounded
by a constant times launch distance. Conversely
the inverse to the launch data is Lipschitz in
position on this box, restricted to the level
in the second case. These facts follow from the
$C^1$ inverses there and the regular geodesic
flow on the compact initial part, with nonzero
momentum at its end. At a fixed speed the
conversion to unit direction costs a factor $1/r$.

\smallskip\noindent\emph{The number of curves.}
Number the remaining steps from one. Along
each path write
\[
     L_j=\log(1/h_j),\qquad
     R_j=\prod_{k=1}^j h_k^{3/2},\qquad
     Q_j=\prod_{i=1}^j\max\{1,2L_{j+1-i}/A_i\},
                      \qquad Q_0=1 .
\]
Uniformly when $\log(1/t)\asymp L_j$ we have
\begin{equation}\label{e:launch-products}
             D_1(t)\asymp Q_j,\qquad D_2(t)\asymp Q_{j-1}.
\end{equation}
Indeed $\log L_{k+1}=2L_k+O(1)$ by
\eqref{e:central-scale}. Thus
$\ell_i(t)=2L_{j+1-i}+O(1)$ for $2\le i\le j$,
with bounded error by contraction of the logarithm.
The relative errors are summable even after
truncation at the thresholds $A_i$, and the
remaining product is bounded in terms of the
first scale. This applies in particular to $t=R_j$.

At each box of step $j$ take
$m_j=\lfloor Q_j/Q_{j-1}\rfloor$ curves,
using two on a finite initial part. In fact
\[
       L_j^{1/2}\le Q_j/Q_{j-1}=o(L_j)
\]
uniformly at late steps. For the lower bound
use $Q_j\ge2L_j/A_1$ and
$Q_{j-1}\le\prod_{k<j}2L_k=L_j^{o(1)}$.
For the upper bound put $X_i=2L_{j+1-i}$,
$X_{j+1}=1$. The quotient is the product of
$\max(A_i,X_i)/\max(A_i,X_{i+1})$.
Each factor decreases weakly with $A_i$.
For any $B>1$, replace a fixed initial part
of $(A_i)$ by one and the rest by $B$, starting
where $A_i\ge B$ thereafter. The resulting
upper bound telescopes to $2L_j/B$ for large $j$.
Rounding therefore gives
$\prod_{k\le j}m_k\asymp Q_j$.

Choose the parity of $n$ and the sign of $\eta$ as in
Theorem~\ref{t:valley-record}. In an interval
of width $C m_j/L_j$ about the required $|\eta|$
we obtain $m_j$ curves with gaps at least $c/L_j$.
Indeed at $\alpha=0$ in \eqref{e:shear-phases}
the derivative of $\beta$ in $|\eta|$ is
comparable to $L_j$. Use a fixed sufficiently
large spacing among the phase values of the
chosen parity. The bounded phase displacements
in Theorem~\ref{t:central-gap} cost $O(1/L_j)$
in $\eta$, and \eqref{e:central-tangent} costs
$o(1/L_j)$ along the curves.
Correct from the actual phase at each box as
in \eqref{e:central-add}. The additional error
$O(m_j/L_j)$ tends uniformly to zero. In
\eqref{e:decline-avoid} take $\rho_j$ tending
to zero sufficiently slowly that this error
and the preceding one are also $o(\rho_j^2)$.
Thus the same targets and all the stated
readings remain available.

\smallskip\noindent\emph{The two scales of a choice.}
Give these curves equal probabilities.
For directions take one compatible centre
on each curve by Proposition~\ref{p:fixed-coordinate}.
For positions take the lists of
Section~\ref{s:central-curves} with their
probabilities in \eqref{e:central-list}.
Write $r_i=\bar h(z_i)^{3/2}$ on such a list,
so $R_{j+1}=R_j r_i$ on choosing $i$.
The sum of the $r_i$ is $1+O(L_j^{-1/2})$
by construction. These errors are summable.
Thus the set $E_j$ of launches with a given
prefix reaching box $j$ has mass
\begin{equation}\label{e:launch-prefix}
       \mu(E_j)\asymp R_j^d/Q_{j-1},\qquad
       \mu(E_{j+1})\asymp R_{j+1}^d/Q_j .
\end{equation}
Here $R_1$ is fixed. The nested inverses give
a compact set of launches by
\eqref{e:fixed-coordinate-inverse}. Distinct
paths separate by \eqref{e:fixed-coordinate-position}
for different curves and \eqref{e:central-extreme}
for different centres on a list.
For positions, restricting to the first two
curves at each box retains every list on those
curves. The proof of Theorem~\ref{t:central-curves}
therefore gives the stated family on arcs.
For the launches at rest keep the first centre
of Section~\ref{s:central-volume} and take
$b=10^{-4}$ on the lists. We may include all
these compact sets for the amplitude and sign
prescriptions in the same $S$. The targets in
Theorem~\ref{t:speciality-range} have a common
bound, so the continuation from each such normal
ray and the inclusion \eqref{e:all-speeds} apply
with the same constants.
For arbitrary bounded phase prescriptions take
the union over integer bounds on the targets,
using the delayed start in the proof of
Theorem~\ref{t:central-rapidity} for each bound.
The launch constant in \eqref{e:all-speeds}
uses only the uniform estimates before departure
from a normal ray. After departure one can again
prepare for any fixed bound. Thus the union can
be used for $S$ with the same $c$.

For the upper distance bound use the norm
$|w|_h=\max\{|x|/\sqrt h,|\eta|,|\zeta|\}$.
On a common inverse branch
\[
       |\delta w|_h\le
       (1+C/L_j)\bar h^{3/2}|\delta\bar w|_{\bar h}.
\]
Indeed for a unit variation in the new norm
the column $\bar h Z$ contributes $O(h\bar h^{3/2})$
by \eqref{e:axis-direction} before inversion
in \eqref{e:fixed-coordinate-diff}.
By \eqref{e:central-curve-columns} the other
columns together cost at most $1+C/L_j$ in
$\beta_f$ and $O(h+\sqrt h/L_j)$ in $x_f$,
in units $\bar h^{3/2}$. Invert and integrate
on the box. The entering positions of the
selected paths have bounded diameter in this
norm by \eqref{e:fixed-coordinate-position}.
Consequently
\begin{equation}\label{e:launch-diameters}
     \operatorname{diam} E_j\le C R_j,\qquad
     \dist_{\rm launch}(P_i,P_k)\le C R_j|z_i-z_k|
                                  \quad(i\ne k)
\end{equation}
for any launches $P_i,P_k$ through distinct
centres of one list. For the second bound,
the entrance point giving $w_f^0(z)$ in
Proposition~\ref{p:fixed-coordinate} has bounded
speed in this norm by the calculation of
\eqref{e:slow-slide}. Every path through $z_i$
is within $C r_i$ of this point in the same norm
by the inverse bound, since their next $x$
coordinates differ by $O(\bar h^{3/4})$.
Use $r_i+r_k\lesssim|z_i-z_k|$.

Conversely for launches in a ball of radius
$t$ with common prefix to step $j$,
\eqref{e:central-same} gives
$d_{h_j}\lesssim u=t/R_j$.
Two different curves require
$u\gtrsim h_j^{1/50}/L_j$. On any one list
with extreme indices $i<k$ met by the ball,
\eqref{e:central-extreme} gives
\begin{equation}\label{e:launch-split}
      L_j^{-1/2}(r_i+r_k)+\sum_{i<l<k}r_l\lesssim u .
\end{equation}
In particular if $u$ exceeds every radius
in the lists, the mass met on each curve is
at most $Ct^d/Q_j$, including the case of
one centre.

\smallskip\noindent\emph{Covers and disjoint balls.}
Take the first split among all paths met by
the ball. If it is between curves at step $j$,
then $u$ exceeds all list radii, so summing
over the curves gives mass at most
$Ct^d/Q_{j-1}$. Here $\log(1/t)\lesssim L_j$.
For a split within one list the bound is
$Ct/Q_j$. Indeed \eqref{e:launch-split} gives
this for the intervening boxes and in either
extreme box $u/r_i\gtrsim L_j^{-1/2}$ exceeds
all the next radii. Apply the preceding estimate
there and sum over its curves. In this case
$\log(1/t)\lesssim L_{j+1}$ along either extreme
path. Thus by \eqref{e:launch-products} and
monotonicity,
\[
                \mu(B_t)\lesssim g_{2,d}(t).
\]
Singletons have zero mass. Conversely by
\eqref{e:launch-diameters} each prefix has a
cover of cost bounded by a constant times its
mass, using all descendants at any later level.
This proves the Hausdorff comparison on prefixes
and hence on Borel sets, since every relatively
open set is a disjoint countable union of prefixes.

For a ball centred on $E$ choose $j$ along its
path with $C_0R_{j+1}\le t<C_0R_j$, taking
$C_0$ larger than the diameter constant.
The ball contains $E_{j+1}$ and, for positions,
all boxes of the same list with
$|z_k-z_i|\le c t/R_j$. Their radii including
$r_i$ sum to at least $c' t/R_j$.
Indeed $|r_0'|=o(1)$ by \eqref{e:central-spacing}
and \eqref{e:return-new-h}. Thus adjacent radii
are comparable by the touching intervals in
Section~\ref{s:central-positions}. Consecutive
gaps are therefore bounded by a constant
times either radius. Sum up to the first
excluded centre on the longer side of the list,
taking $c C_0$ small. Thus in both cases
\[
           \mu(B_t)\gtrsim t^d/Q_j\gtrsim g_{1,d}(t).
\]
On the other hand for
$t_j=c R_j h_j^{1/50}/L_j$ with $c$ small,
the ball of radius $5t_j$ meets only the chosen
curve at step $j$. Indeed an earlier split
on a list at step $k$ costs at least
$c' L_k^{-1/2}R_{k+1}$ in launch distance and
a split between curves costs still more.
Since $t_j/R_j$ exceeds all current list radii,
\[
            \mu(B_{5t_j})\lesssim t_j^d/Q_j
                                      \asymp g_{1,d}(t_j).
\]

The first bound controls the total gauge cost
of disjoint balls centred on any prefix by its
mass at sufficiently small radii, since this
prefix has positive distance from the others.
It also gives the upper box dimension bound by
taking equal radii. For the reverse comparison
on any subset use the balls of radii $t_j$ below
an arbitrary cutoff. Take a maximal disjoint
selection in each successive dyadic size range,
from large to small, keeping the previous balls.
The fivefold dilates cover the subset. Thus the
packing cost is at least a constant times its
outer mass by the second bound. This passes to
the infimum over countable covers defining packing measure,
and proves \eqref{e:launch-measures}.
\end{proof}

\begin{corollary}\label{c:launch-slices}
For the same prescriptions the set of velocities
at any fixed $w$, over any nonempty open interval
of speeds with $(w,r)\in\mathcal O$, has
non-$\sigma$-finite $\mathcal H^{g_{2,1}}$ measure.
The set of pairs of positions and velocities
has non-$\sigma$-finite $\mathcal H^{g_{2,4}}$
measure over any open ball of timelike velocities
in the given frame. Over any open patch of a
sphere of fixed positive speed up to and including
light the corresponding gauge is $g_{2,3}$.
\end{corollary}

\begin{proof}
Project onto speed in the first case and velocity
in the others. At each fixed $r>0$ multiplication
of the unit direction by $r$ preserves the
measure conclusion by doubling.
For a Lipschitz projection to
$k$ dimensions a set of finite
$\mathcal H^{g_{2,d+k}}$ measure has slices of
finite $\mathcal H^{g_{2,d}}$ measure almost
everywhere. Indeed a covering ball of diameter
$t$ contributes at most $g_{2,d}(t)$ on a set
of parameters of volume $O(t^k)$. Sum and use
Fatou's lemma along covers of bounded cost with
diameters tending uniformly to zero. Apply this
to each member of a countable cover and use the
non-$\sigma$-finiteness on every slice.
\end{proof}
\section{A Bianchi II profile in every return}
\label{s:successive-pulses}

In Theorem~\ref{t:central-pulses} we can follow
the entrance into a Bianchi II transition for
an arbitrarily long rescaled time on a subsequence.
To do so on every return, we let the transverse
motion of the Ernst map tend to zero. The two
adjacent real crossings near a zero of the
Kretschmann scalar then approach one another.
We shall see that their values on the two cuts
tend to infinity in modulus.

\subsection{Letting the transverse motion tend to zero}

Smaller values of $|\eta|$ require greater precision
at a single observation. The rapid decrease of the
scale supplies this precision at fixed regularity.

\begin{proposition}\label{p:central-diminishing}
The orders $m,n,q$, the exponent $R$ and all
loss exponents in the central construction can
be fixed independently of the following sequence. Let
$\varepsilon_i\downarrow0$ be positive with
$\varepsilon_1$ sufficiently small. After the
finite choices at launch we may use
$\eta_0=\varepsilon_i$ on successive finite blocks
of observations, provided each change to a smaller
value is made sufficiently late. Each block can
be prolonged arbitrarily.

At each observation in these blocks one may
specify a parity and a target for $|\eta|$
in a prescribed compact
subinterval of $(\varepsilon_i,2\varepsilon_i)$,
using either sign of $\eta$. Two separated curves
are available as in \eqref{e:record-select}. We
retain the launch conclusions of Theorems~\ref{t:central-curves},
\ref{t:central-volume} and Corollary~\ref{t:central-speed-band},
the finite affine endpoint and the crossings and
curvature limits in Theorem~\ref{t:central-observers}.
On each block we may prescribe a positive tolerance
for the errors in \eqref{e:central-add} for bounded
$y$. On prescribed compact intervals of $T>0$
we may likewise prescribe the accuracy of comparison
with the family \eqref{e:profile-translation} at
parameter $|\eta|$ on the incident characteristic.
This holds in $C^1_T$ for the Ernst currents,
the Weyl matrix in area lapse units and
$\log(\Delta(T)/\Delta(T_0))$ with $T_0$ in the
interval, and in $C^0_T$ for \eqref{e:force-model}.
\end{proposition}

\begin{proof}
Use $C_i$ for constants allowed to depend on the
block. To fix the top order in \eqref{e:return-high}
we need a uniform coefficient of $h^{-2}$ on the
fixed time interval. On a slightly enlarged
parameter interval the entering lower bound is
$c-|d|\gtrsim\varepsilon_i^2 h^3$.
Run Theorem~\ref{t:harmonic-slab} through
\eqref{e:slab-match} on the original fixed box,
restricting the parameters only for the Gowdy
realization by \eqref{e:slab-constraints}. This
keeps $\theta$ fixed. The $O(h^4)$ residual in
the proof of \eqref{e:fixed-area-reference},
after division, costs $O_i(h)$ in the trace pair
and its first optical derivative. Here
$X\log(c\pm d)=O_i(h)$. Thus their initial bounds
are uniform for $h$ small enough on this block.

The bounds for $G,\rho$ and the ordinary
derivatives of the area fields on $0\le s\le S$
use only the upper bounds at entry. Hence
$|U|+h^2|\partial_x U|\le C_S$ in
\eqref{e:fixed-area-reference} with $C_S$
independent of $i$. Indeed propagate the
longitudinal shear estimates with
\eqref{e:slab-commute} and integrate the last
two rows of \eqref{e:slab-null} and their first
optical derivatives, with zero errors. The
lower bound $\kappa\ge-C_i h$ costs only
$e^{C_i/h}$ in the transport. In
\eqref{e:fixed-area-estimate} the interpolation
constants on the narrower parameter boxes occur
on terms sublinear in the top norm, so after
absorption they too cost at most $e^{C_{i,n}/h}$.
The extra retreat in these parameters is
exponentially small.

We can take $S=s_0$ independent of $i$. In the
inverse clock argument of Section~\ref{s:fixed-area}
the initial integral of $|s_\rho|$ in $\xi$
is bounded by $2\int G^{-1}\dd x$, since
$|b|/g=o_i(1)$. From each point of the segment
at $s_0$ both characteristics go back to entry
with $|x|$ bounded below uniformly, as in
Section~\ref{s:long-cone}. Thus $f_\pm\asymp1$
there with uniform derivative bounds. In particular
the constants multiplying $\Lambda$ in
\eqref{e:return-budget} and \eqref{e:return-high}
can be kept fixed, absorbing $C_{i,n}/h$ into
$o_i(h^{-2})$. The choices following
\eqref{e:return-high} give common orders and
losses, including the order needed for the
final changes of chart. All the spectral and
angular estimates use fixed derivative orders.

\smallskip\noindent\emph{One return.}
Write $L=\log(1/h)$. In the two intervals of
width $L^{-1/2}$ of \eqref{e:record-select}
the second phase spans at least
$c\varepsilon_i\sqrt L$ at $\alpha=0$. This
suffices for either parity. The inverse estimate
in \eqref{e:shear-reading} and the motion in
\eqref{e:central-tangent} may use $C_i$, since
the latter is still $o_i(L^{-1/2})$. In
\eqref{e:central-small} the small part costs
$C\varepsilon_i+C/R_0+o_i(1)$ with fixed outer
radius parameter $R_0$, and
$e^{-C_i/h}$ suffices in \eqref{e:return-spectrum}.
Thus we may use the common section
\eqref{e:central-time}. Its upper bound is uniform
after decreasing the threshold for $h$ on each
block. Indeed \eqref{e:central-action} on the
entering graph gives $u(0)-u_\infty\le2\mathscr A h^{-2}$
in the proof of Corollary~\ref{c:central-time}.
In particular
\[
       c h^{-2}\le\Pi\le C h^{-2},\qquad
                         \bar h\le e^{-c/h^2}.
\]
The lower bound for the inclination in
\eqref{e:axis-slope} may be increased to
$|a_2|/\sqrt h\ge A_i$, and we may impose
$|\Re p_2|\le t_i$ for any $0<t_i\le1$.
At fixed $i$ choosing $A_i$ large, $t_i$ small
and then $h$ sufficiently small gives the
required accuracy in \eqref{e:central-add}
by Proposition~\ref{p:height-limit}. This use
of a limit is uniform by extraction, since a
failure would give $h\to0$, $\Re p_2\to0$
and $|a_2|/\sqrt h\to\infty$.

For the next block index $k\in\{1,i,i+1\}$ require
in advance that
\begin{equation}\label{e:diminishing-transfer}
  C_i h^{1/3}\le t_k,\qquad
     \frac{A_i}{C_i h^{5/2} L}\ge A_k,\qquad
                        e^{-c/h^2}\le H_k ,
\end{equation}
where $H_k$ is the threshold for working at
index $k$. The first two inequalities suffice
by \eqref{e:axis-slope-gain}. The other entry
bounds have the original constants by
Theorem~\ref{t:shear-return} and
Proposition~\ref{p:return-plane}.

\smallskip\noindent\emph{The observers.}
For both launch prescriptions the first change
of labels can be made at the fixed first bound.
At subsequent steps the estimates
\eqref{e:null-conclusion}, \eqref{e:null-next}
and $\mu\bar N_0\le\bar h^{10}|\bar\pi_x|$
propagate as before. Indeed the speed estimate
\eqref{e:null-flow-cost} is uniform by the area
bounds just proved, $|Z^x|\asymp h$ by
\eqref{e:axis-constant}, and the transverse
error in $\pi^f(Z)$ costs at most
$C_i h^{3/2}|\pi^f||Z^x|$. The strict powers
of $\bar h$ in the chart and the lapse decay
absorb every fixed $C_i$.

For a prescribed velocity use the lists of
Section~\ref{s:central-curves} with $g_h=L^{-1/2}$.
We detail the estimates where a loss at each
level could accumulate. In
\eqref{e:central-separation} the coefficient of
$d_h$ can be kept uniform. Indeed the term from
the last coordinate is $|\delta\zeta(0)|$ with
coefficient $1+O_i(h^{1/4})$, and the other
errors in the projection cost $O_i(h^{1/4})\Delta$
by \eqref{e:central-beam} and
\eqref{e:central-project-length}. The same
argument for larger separations uses the
preliminary estimate at $s_0$, with error
$O_i(h^2)\Delta+O_i(e^{-2a_1/h^2})$. Here
$\Delta$ denotes the initial distance of
\eqref{e:central-distance}. Thus its weight
$h^{1/50}$ suffices. Require
$C_i h^{1/20}+C_k\bar h^2\le g_h^2$ for the
remaining errors in \eqref{e:central-separation}
and \eqref{e:central-same}. The loss in
\eqref{e:central-list} is $1+Cg_h$ with a common
$C$ since $r_0/r=1+o_i(g_h)$. The product of
these factors is bounded since $g_{\bar h}\le Ch$.
This gives Proposition~\ref{p:central-length}.

In \eqref{e:central-curve-cone} allow the
second slope bound $C_i g_h$. Require
$C_i C_k g_h^2\le1$. In particular the
$O_k(\bar h)$ error in the next incident
$\bar x$ costs at most
$C_i C_k\bar h^{1/2}e^{C\nu\Pi}=o(\sqrt h\,g_h^2)$
in units of $r$ in \eqref{e:central-curve-shift}.
At the first different centres the longitudinal
slope is therefore $O_i(\sqrt h\,g_h)$. On returning
through a common box the $E_1$ column in
\eqref{e:central-curve-columns} contributes at
most $C_i C_k g_h^2 g_{\bar h}$ in units of
$r|\delta\bar\zeta|$, thus $O(h)$. The longitudinal
column costs $O(h)$ as before. The resulting slopes
$O_i(h),O_i(h^{1/2-\rho_*})$ preserve the cone.
Thus the arc construction applies. The gap at
the first different curves need only dominate
$C_i h^2$.

For prescribed position and speed,
\eqref{e:fixed-coordinate-diff} and the chart
give inverse derivative and relative momentum
derivative bounded by
$C_i h^{-1}\bar h e^{C\nu\Pi}\le\bar h^{1/2}$.
The latter bound also works for finite differences
in a common box in \eqref{e:central-curve-graph}.
The three coefficients for
\eqref{e:fixed-coordinate-cone} are
$O_i(\sqrt h),O_i(1/L),\pm1+o_i(1)$ before
scaling. After multiplication by
$\bar h,\bar h^{3/2},\bar h^{3/2}$ the two
ratios are bounded by $\bar h^{-1/2}$ and
$1/50$. The errors in
\eqref{e:fixed-coordinate-position} are
$O_i(h),O_i(h^2)$, smaller than $h^{3/4}$ and
the gap in $\eta$, respectively. In the new
labels $w_*+F_\sigma$ of \eqref{e:central-curve-shift}
differs from $(x_{\bar\sigma}^0,0,0)$ by at most
$C_i e^{C\nu\Pi}$ times $\bar h$ longitudinally
and $\bar h^{1/2}$ transversely, within
\eqref{e:fixed-coordinate-centre}. Hence
Proposition~\ref{p:fixed-coordinate} applies
at each step.

For common launch points take the shorter lists
of normal launches in Section~\ref{s:central-volume}.
In \eqref{e:velocity-scale} the error added to
the leading vector costs $C_i h^{1/2-\rho_*}$,
summable on requiring $C_i\le h^{-1/8}$. The same
requirement on the constants in the proof for
$\partial_\tau V_j$ gives
$Q_{j+1}\le h_j^{-1/8}Q_j$ and the additional
cost is at most $Q_j L_j h_j^{-5/8}$. This series
still has sum $o(1)$ since
$L_{j+1}/L_j=h_{j+1}^{3/2}$ and
$h_{j+1}\le e^{-c/h_j^2}$. The errors
$O_i(\sqrt h),O_i(1/L)$ can be made uniformly
small by the thresholds on each block, as
can the errors in \eqref{e:slow-slide}. Hence
we may also use normal rays through these blocks
before prescribing a positive speed.

\smallskip\noindent\emph{Optical and curvature estimates.}
The comparisons in \eqref{e:affine-transfer}
have uniform constants by \eqref{e:axis-constant},
\eqref{e:height-phase-map} and the bounds for
the speed and lapse, since $c_\eta\asymp1$
and $D_\eta$ stays away from one. In particular
\eqref{e:null-affine} sums uniformly and
\eqref{e:affine-entry} follows along each chain
since $L=o(\log(1/\bar h))$. The only
change in the proof of \eqref{e:affine-early}
and \eqref{e:affine-switch} is to allow $C_i/h$
in the exponent of \eqref{e:affine-intermediate},
absorbed by the first contraction. Thus
\eqref{e:force-transfer} holds with a uniform
bound on the terminal contribution. For a
fixed block the compact interval convergences
in the proofs of Theorems~\ref{t:central-passages}
and~\ref{t:central-force} are uniform in the
sense of distance to the corresponding model
family, by extraction and continuous dependence
in \eqref{e:profile-translation}. For the clock,
\[
      \frac{\dd\log\Delta}{\dd T}
           =\frac1{T\mathcal R_h}
\]
by \eqref{e:force-transfer}. The limit of
$\mathcal R_h$ is the integral in
\eqref{e:force-model}, with tail at most
$2e^{-v/2}$ beyond $v$. It has a positive lower
bound by integration up to $v=1$, uniform on
each fixed compact interval even as
$\varepsilon_i\downarrow0$, since the limiting
currents there and on the enlarged interval
are bounded. Thus the change of time and its
inverse remain regular also at zeros of $K$.
These arguments use only the incident bounds
and therefore allow
any subsequent choices. At fixed $i$ we may
also require a transverse passage and both
signs of $\Re\tr M^2$ with positive margins
depending on $i$, by the same extraction and
Corollary~\ref{c:central-both}. The entering
lapses $N_0$ remain bounded by
\eqref{e:affine-transfer}. At the two measurements
the area lapse is comparable to
$N_s\le C_i N_0 h^{-2}e^{-c/h^2}$ by
\eqref{e:return-budget}. Thus we may require
both signs of $K$ with modulus at least $i$
by decreasing $H_i$.

Finally choose $A_i$ nondecreasing, $t_i,H_i$
nonincreasing and $H_i$ small enough for all
conditions with $k=i$ or $1$, also requiring
$h^{1/4}\le\varepsilon_i$.
The last inequality in \eqref{e:diminishing-transfer}
then follows by taking $H_i$ small. For $k=i+1$
the additional requirements hold below some
positive threshold depending on this pair
alone. By the uniform decrease of scale a
finite number of repetitions suffices on
every branch simultaneously. In particular
the initial scale requires only the first
bound, by \eqref{e:central-inclination} and
$\Re p_2=0$ at launch. If this scale has already
been fixed for $\varepsilon_1$, repeat there
also before imposing any finer first tolerance,
using the same argument with unchanged amplitude
interval.
\end{proof}
\subsection{Two crossings near a zero of the curvature scalar}

Use the constants
\begin{equation}\label{e:double-crossing}
   t_*=2\sqrt3,\qquad
   R_*=\frac{e^{t_*-3}}{t_*}\int_0^{t_*}e^{-r+r^2/4}\,\dd r,
   \qquad
   H=9t_*^2 R_*,\qquad D=54\cdot27^2 .
\end{equation}
We work in $u=-\log\Delta$, with $u$ increasing
towards the endpoint.

\begin{theorem}\label{t:successive-pulses}
For every datum in the open set of
Theorem~\ref{t:central-physics} one can obtain the
following histories with the launch conclusions
of parts 1 and 2 there, choosing $S$ for these
histories. On every sufficiently late
return there is a Bianchi II transition in the
sense of \eqref{e:central-pulse} and
\eqref{e:central-pulse-read}, now with
$\alpha_*\to\infty$ along the whole sequence.
Later on the same return the Kretschmann scalar
has a simple zero at a time $u_j^0$. There are
positive numbers $\varrho_j\to0$ such that on
compact real intervals of $z$, up to conjugation,
\begin{equation}\label{e:double-index}
 \begin{aligned}
     \varrho_j^3\SI(u_j^0+\varrho_j z)&\longrightarrow
                                 \frac{D}{(Hz+i)^3},\\
     \Delta^2\mathcal T(u_j^0+\varrho_j z)&\longrightarrow
                                  3(t_*-3)R_*^2 .
 \end{aligned}
\end{equation}
The first convergence holds in $C^1$, the second
in $C^0$. One can take $\varrho_j=\epsilon_j l_j$
for a common positive sequence $\epsilon_j\to0$
and arbitrary $l_j$ in a nondegenerate compact
interval of positive numbers.
\end{theorem}

Thus the observer sees an ending and a passage
at successive times $e_j<u_j^0<p_j$ with
\begin{equation}\label{e:double-gap}
 \begin{gathered}
      u_j^0-e_j\sim p_j-u_j^0\sim\frac{\varrho_j}{\sqrt3\,H},\\
       \SI(e_j)\sim-\SI(p_j)\sim
                      \frac{D}{H^3(p_j-e_j)^3}.
 \end{gathered}
\end{equation}
Indeed the two zeros of the imaginary part in
\eqref{e:double-index} are simple, at
$Hz=\pm1/\sqrt3$. At both crossings
$\Delta|\partial_\lambda\Im\SI|\asymp\varrho_j^{-4}$.
The quadratic trace stays nonzero between them.
The tidal force in units of the remaining time
has a positive finite limit across the pair.

\begin{proof}
\emph{The model at the zero.}
Use $t=aT$ and reverse $X$ if needed so that
the incident characteristic is $X=-T$. Use
$\delta=f(0)$ after this change and write
\[
       r_*=a(1-i\sinh\delta)e^{i\theta_0}
\]
in these axes as in the proof of
Theorem~\ref{t:central-eras}. Write $I=\tr M^2$
in area lapse units. Near $(t_*,0,0)$ in the
variables $(t,\theta_0,\delta)$ we have
\begin{equation}\label{e:double-expansion}
 \begin{aligned}
       I&=-9t_*(t-t_*)+i(A\theta_0+B\delta)+O(r^2),\\
       \det M&=-27+O(r),\qquad r=|t-t_*|+|\theta_0|+|\delta|,\\
       A&=108 e^{t_*},\qquad B=-54\sqrt3\,J'(t_*),
                   \qquad 0<B<A/50 ,
 \end{aligned}
\end{equation}
where $J$ is the regular linearized solution
in that proof. The model is smooth here. The
constant term and the $t,\delta$ derivatives
were computed there, including the bounds for
$J'(t_*)$. For the remaining derivative use
\eqref{e:profile-metric} at $\delta=0$. Write
$j+i k=(t/2)e^{i\beta}$ in the Weyl formula
of Proposition~\ref{p:central-profile}. On the
incident characteristic the target isometry
gives $\partial_{\theta_0}\beta|_0=e^t$
by the multiplier following \eqref{e:passage-currents}.
Thus
\[
       I=2(t/2)^4 e^{4i\beta}
                       \big(3-(t/2)^2 e^{-2i\beta}\big)
\]
gives the coefficient $iA$.

Let $y,\bar y$ be the targets in two successive
observations and suppose both tend to zero.
In the model with the corresponding limiting
parameters, before the possible reversal of $X$
we have \eqref{e:speciality-coefficients}.
Reversal multiplies $r_*$ and $\delta$ by $-1$.
Consequently, in the axes with $X=-T$,
\[
      \delta=-\iota(\bar y-y),\qquad
      \theta_0=\iota y+O(y^2+\bar y^2).
\]
Indeed the new $r_*/a$ equals
$1+i\iota\bar y+O(y^2+\bar y^2)$.
Hence the first order imaginary term in
\eqref{e:double-expansion} is
\[
                    i\iota\big((A+B)y-B\bar y\big).
\]

\smallskip\noindent\emph{Choice of displacement.}
In Proposition~\ref{p:central-diminishing} take
$\varepsilon_i$ decreasing to zero with
$\varepsilon_{i+1}/\varepsilon_i\ge9/10$.
Write $\epsilon_j$ for its value on the block
containing step $j$. Require on each block
$h\le\varepsilon_i^{100+i}$ and error at most
$\varepsilon_i^2$ in the phase control and in
the comparison with the corresponding model on
a fixed compact neighbourhood of $t_*$. We may
use here the explicit direction of $r_*$ in
\eqref{e:speciality-coefficients}. For fixed
$\varepsilon_i$ the model determined by the
entering phase, the parity, the incident sign
and $\eta$ is unique in the current variables.
Indeed \eqref{e:height-return} and
\eqref{e:height-phase-map} give $r_*$ including
its modulus, while $\tanh f(0)=-d_*$.
Relative to the diagonal solution a target
isometry at one point is fixed by this direction
up to translation and positive scaling of the
upper half plane, which preserve the currents.
Thus extraction as in
Proposition~\ref{p:central-diminishing} gives
the stated precision. All these choices can be
made for the entire parameter intervals, before
specifying the numbers $l_j$.

Take $l_j/(A+B)$ arbitrarily in $[1.3,1.5]$
and prescribe the targets
\begin{equation}\label{e:double-targets}
     y_j=(-1)^j\epsilon_j x_j,\qquad
     (A+B)x_j+B\,\frac{\epsilon_{j+1}}{\epsilon_j}x_{j+1}=l_j .
\end{equation}
There is a solution with $1.1\le x_j\le1.6$.
Indeed solving for $x_j$ on the right hand
side defines a contraction of this closed box
in the supremum norm into itself.
We have
\[
       2.09\le |y_{j+1}-y_j|/\epsilon_j\le3.2 .
\]
Since $d(\eta^2)=\sqrt\pi\,|\eta|+O(|\eta|^3)$
in \eqref{e:central-rapidity}, these changes
are attainable with fixed relative margins
inside $\epsilon_j<|\eta|<2\epsilon_j$.
Use the same right launch and correction from
the actual phase as in
Theorem~\ref{t:central-rapidity}. The first
target can be reached by pairs of changes at
the initial bound, before numbering the steps.
The error in $y$ from the preceding choice is
$O(\epsilon_j^2)$, absorbed in the available
margin. This gives the required observers for
all the launch prescriptions, with
$-\sigma\cos\varphi>0$ throughout.
At positive speed we may follow a normal launch
arbitrarily far before moving the centre in
\eqref{e:slow-slide}. Return to the first bound
using $k=1$ in \eqref{e:diminishing-transfer}
and use the pairs of changes there. The sequence of
block lengths after this preparation can be
taken common by \eqref{e:diminishing-transfer}.

In particular $-r_0(0)\asymp h$,
$|q_0(0)|\asymp h\epsilon_j$,
$p\sim 3^{1/3}h$ and
\[
           \alpha_*=\log(1/\epsilon_j)+O(1)=o(L).
\]
All the estimates from the expanding interval
in the proof of Theorem~\ref{t:central-pulses}
apply, using \eqref{e:affine-entry} and
\eqref{e:affine-early} as justified in
Proposition~\ref{p:central-diminishing}.
In particular the left end of
\eqref{e:central-pulse-window} now tends to
$-\infty$ without passing to a subsequence.

\smallskip\noindent\emph{The crossing times.}
Use the same area lapse units on the actual ray,
evaluating the lapse on the fitted characteristic
at the common harmonic time. The real part of
$I$ vanishes precisely when $K$ vanishes.
By \eqref{e:double-expansion}, with the indicated
$C^1$ accuracy, this gives a simple zero at
$t=t_*+O(\epsilon_j^2)$. Denote its time by
$u_j^0$. By \eqref{e:double-targets}, at that
point
\[
     I=\pm i\epsilon_j l_j+O(\epsilon_j^2),
          \qquad \partial_t I=-9t_*+O(\epsilon_j),
          \qquad \det M=-27+O(\epsilon_j).
\]
The derivative and determinant estimates persist
on $|t-t_*|\le C\epsilon_j$ for any fixed $C$.

At $\delta=\theta_0=0$ the physical wave map
on this characteristic has real current
$1-t$ along the direction $L$ in
\eqref{e:force-length}. Indeed in
\eqref{e:profile-metric} we have $p(X)=aX$,
$b=0$ and the physical first coordinate is
$-\log T-aX$ up to a constant.
Consequently
\[
           k_0=1-t+t^2/2,\qquad F_{\rm a}=t^2|3-t|/4
\]
by \eqref{e:force-screen}. The integral in
\eqref{e:force-model} at $t_*$ is $R_*$,
by the substitution $r=t_*e^{-v}$.
Thus $\dd t/\dd u=-t\mathcal R_h\to-t_*R_*$
throughout these shrinking intervals, and
$\Delta^2\mathcal T\to3(t_*-3)R_*^2$.
For $\varrho_j=\epsilon_j l_j$ we conclude that
$I/\varrho_j=Hz\pm i+o(1)$ in $C^1_z$, on the
intervals in \eqref{e:double-index}. The determinant
tends to $-27$ there in the same norm. This gives
\eqref{e:double-index} and completes the proof.
\end{proof}

The profiles \eqref{e:central-pulse} and
\eqref{e:double-index} occur at very different
stages of a return. In the first the observer
sees the homogeneous solution to leading order.
In the second, even in the limit of zero
transverse motion, the gradient along the
translation axis in \eqref{e:profile-metric}
has finite size. The two large real crossings
survive as a consequence of this gradient.

\subsection{The tidal profile in affine time}

The two crossings approach the same point on a
tidal profile with two distinct peaks. To resolve
the peaks keep $v=u-u_j^0$ unscaled. Put
\[
      H_0(t)=\int_0^t e^{-r+r^2/4}\,\dd r,\qquad
      w(t)=\frac{H_0(t)}{H_0'(t)},\qquad
      \mathcal F(t)=\tfrac14|3-t|w(t)^2 .
\]

\begin{corollary}\label{c:successive-tide}
In Theorem~\ref{t:successive-pulses} write
$\mathcal F_j(v)$ for $\Delta^2\mathcal T$ at
$u=u_j^0+v$, extended by zero outside the step.
One may also require, uniformly on $\RR$,
\begin{equation}\label{e:successive-tide}
        \mathcal F_j(v)\longrightarrow
           \mathcal F\big(H_0^{-1}(H_0(t_*)e^{-v})\big).
\end{equation}
The limit has two local maxima, one on either
side of zero. The later one is higher. With
$t_{\rm p}$ the unique maximizer of $\mathcal F$
on $(0,3)$, any time $u_j^{\rm max}$ of maximum
$\Delta^2\mathcal T$ on the step satisfies
\[
        \mathcal F_j(u_j^{\rm max}-u_j^0)\longrightarrow
                         \mathcal F(t_{\rm p}),\qquad
        u_j^{\rm max}-u_j^0\longrightarrow
                     \log\frac{H_0(t_*)}{H_0(t_{\rm p})}.
\]
\end{corollary}

\begin{proof}
On block $i$ take a compact interval of $t=aT>0$
containing $[1/i,i]$ and $t_*$, outside which
$\Delta^2\mathcal T\le\varepsilon_i$ for small
enough $h$ on the block. This is the localization
in Theorem~\ref{t:central-force}, whose proof uses
the subsequent steps only through the length
bounds in Proposition~\ref{p:central-diminishing}.
Apply that proposition on this interval with
tolerance $\varepsilon_i$ for the tide and clock,
again before prescribing the $l_j$.

The model tails are uniform. Indeed the Ernst
current $A_{\rm E}$ along $X=-T$ satisfies
\[
      |A_{\rm E}|^2=t^2(1+f'^2+\sinh^2 f),\qquad
                |\nabla_L A_{\rm E}|\le C(t+t^2).
\]
Use \eqref{e:profile-translation} in $(f,q)$
with $q=-t$, $L=-t\,\dd/\dd t$ and the decrease
of $f'^2+\sinh^2 f$. In triangular components
$A=1-A_{\rm E}$, so the connection formula after
\eqref{e:force-screen} gives the same derivative
bound for $A$. Since $k_0-1=O(t+t^2)$ we have
$F_{\rm a}\le C(t+t^3)$
and $k_0\gtrsim1+t^2$. Splitting at $\log 2$
in \eqref{e:force-model} bounds the integral by
$C/(1+t^2)$. The model tide is therefore at most
$C\min(t,t^{-1})$.

On compact positive intervals the model converges
to the one with $\delta=\theta_0=0$. The integral
in \eqref{e:force-model} is then $w(t)/t$ by
the substitution used for $R_*$. This gives
$\mathcal F(t)$ for the tide and
$\dd u/\dd t\to-1/w(t)=-(\log H_0)'$ for the clock.
Since $t\to t_*$ at $v=0$, inversion gives
\eqref{e:successive-tide} on compact intervals.
The tail bounds and monotonicity of the clock
give uniform convergence on the line.

Finally $w'=1+(1-t/2)w$. With $x=t-3$ we have
\[
   4\mathcal F'=\sgn(x)wP,\qquad P=2x+(1-x-x^2)w
                    \qquad(x\ne0).
\]
At any zero of $P$,
$P'=(-x^2+x-3)/(x^2+x-1)$ has sign $-\sgn x$.
Since $\mathcal F$ vanishes at $0,3$ and at
infinity, each interval has exactly one maximum.
The one for $t>3$ has $x>7/8$, since
\[
       w(31/8)<e^{1/8}H_0(4)
          \le \tfrac43 e^{1/8}(1+2/e)<112/41
\]
gives $P>0$ there. Here use
$H_0(4)=4e^{-1}\int_0^1 e^{r^2}\,\dd r$ and
convexity of the exponential. At that maximum
\[
       \mathcal F=\frac{x^3}{(x^2+x-1)^2}
          <\frac{2744}{1681}<\frac{16}9<\mathcal F(2),
\]
by decrease of the fraction for $x\ge7/8$ and
$\mathcal F(2)=(\int_0^1e^{r^2}\,\dd r)^2$.
Since $3<t_*<31/8$ the assertions follow from
the uniform convergence.
\end{proof}

\begin{corollary}\label{c:successive-collapse}
For these observers one can retain
\eqref{e:central-collapse} and
\eqref{e:central-optimal} at every fixed order.
\end{corollary}

\begin{proof}
In the proof of Theorem~\ref{t:central-collapse}
allow constants $C_i\ge1$ on the $i$th block.
The fundamental matrix and its inverse on a
step have this bound by \eqref{e:central-beam-cost}.
The upper right block still tends to zero at
fixed $i$, so the graph estimate follows on taking
the block threshold small. The new slope is at
most one and the bound on the integral of
$\|J_0^{-1}\|^2$ decreases by at least a factor
two on passing to the next step. Indeed these
two conditions use strict powers of $\bar h$
and constants from at most two adjacent blocks,
as in \eqref{e:diminishing-transfer}. This gives
the same ratio formula for all Jacobi volumes.

Include in $C_i$ the constants for
\eqref{e:central-compression}, and for the
comparison with $W_j$ on the step and at
$s=\theta/2$. Prolong each block to at least
$i$ steps and take the entering threshold on
block $i$ small enough for
$C_i+C_{i+1}\le h^{-1/i}$, dropping a finite
initial part if necessary. Then
$W_j=h_j^{3+o(1)}$ by the same recurrence.
The bounds for $L_k$ use only
$\log(1/h_{j+1})\asymp h_j^{-2}$ and
\eqref{e:affine-entry}, with the first fixed
interval of contraction. On the last $m$
steps the total cost in comparing $Q_m V_{J_0}$
with $h_{j-m}W_{j-m}$ is at most
$h_{j-m}^{-o(1)}$ for fixed $m$, since they
meet at most two adjacent blocks eventually.
This proves both estimates as before.
\end{proof}

\subsection{Resolving the pair by geodesic deviation}

Each of the two real crossings can be located
from one separation alone, with an error small
compared with their shrinking gap. The combination
of two neighbouring Bianchi II transitions
gives the scale of that gap.

\begin{theorem}\label{t:double-length}
For the histories of Theorem~\ref{t:successive-pulses}
one may require, in addition to
Corollaries~\ref{c:successive-tide} and
\ref{c:successive-collapse}, the following.
With the same conclusions on $\mathfrak a,\mathfrak b$
as in Theorem~\ref{t:central-stretch}, the formula
\eqref{e:central-stretch} holds on the Bianchi II
intervals, now with $\mathcal L(w_j)\to\infty$.
On compact intervals of $v$ we have
\begin{equation}\label{e:double-length}
   (J^t J)(u_j^0+v)=\mathfrak b^2+e^{t(v)}\mathfrak a^2
                                          +O(\epsilon_j^2),
          \qquad t(v)=H_0^{-1}\big(H_0(t_*)e^{-v}\big).
\end{equation}
From any tail of the squared length $g$ of
one combination outside $\ker\mathfrak a$
in affine time one can recover
$e_j,u_j^0,p_j$ with errors $o(\varrho_j)$ and
$\SI(e_j),\SI(p_j)$ with relative errors $o(1)$.
\end{theorem}

\begin{proof}
\emph{Accuracy through successive blocks.}
Use the freedom in Proposition~\ref{p:central-diminishing}
and take the thresholds for these estimates
before choosing $l_j$. The proof of
\eqref{e:stretch-transfer} applies with constants
$C_i$ on each block. Take all such constants,
including those for the variation estimates,
bounded by $L_j^{1/1000}$ there, increasing the
starting threshold for $L_j$ as necessary.
The adjacent constants can be included by
\eqref{e:diminishing-transfer}. Thus
\eqref{e:stretch-height} and \eqref{e:stretch-product}
hold with errors $O(L_j^{-1/8})$, using
$|\Re p_{2,j}|\le C_{i'} h_{j-1}^{1/3}$
with $i'$ the preceding block index.
In the proof of \eqref{e:stretch-component}
the factors $C/h_k$ can be replaced by $h_k^{-2}$,
and the differences still cost $O(h_j^{1/8})$.
The integral tail for $J=J_0 M$ decreases at
least geometrically by Corollary~\ref{c:successive-collapse}.
All these errors, even after multiplication by
$\cosh\alpha_*=O(1/\epsilon_j)$, are $o(\epsilon_j^2)$
since $\epsilon_j^{-1}=O((10/9)^j)$ and
$L_{j+1}\asymp h_j^{-2}$. The calculation in
\eqref{e:stretch-pulse} uses
$\epsilon_j$ in place of $\rho_j$, giving
the asserted formula on the Bianchi II intervals.

On each fixed compact interval of positive $t$
use the proof of \eqref{e:length-height} with
the actual signed parameters of consecutive
steps. As in \eqref{e:double-expansion} the
comparison can be made to accuracy $\epsilon_j^2$
on a sequence of enlarging compact intervals.
Indeed at each fixed block the convergence follows
by extraction for the whole parameter range,
including the value of the height from
\eqref{e:height-gauge}. For the time change
use the ratio of remaining times on the compact
interval in Proposition~\ref{p:central-diminishing}.
In \eqref{e:length-shape} we have
$y,\bar y=O(\epsilon_j)$. Hence $f,f'=O(\epsilon_j)$
by the energy inequality and
\[
       D(t)=e^{-t}+O(\epsilon_j^2),\qquad
            \Psi(t)=t^2/4+O(\epsilon_j^2),\qquad
            I(t)=H_0(t)+O(\epsilon_j^2)
\]
on compact intervals. The simple zero used in
\eqref{e:double-index} is at $t=t_*+O(\epsilon_j^2)$.
Inverting the ratio of remaining times from that
point proves \eqref{e:double-length}.

\smallskip\noindent\emph{Finding the events.}
By the first comparison of \eqref{e:record-peak-time}
at $t_*$ we may require
\[
         h_j^2 u_j^0\to 2\mathscr A,\qquad
                (\log u_{j+1}^0)/u_j^0\to 1/3 .
\]
Indeed at fixed block index the comparison gives
$u_j^0=6L_{j+1}+O_i(L_j)$ by \eqref{e:affine-entry}
and the powers in \eqref{e:return-rows}.
Use \eqref{e:axis-action} to accuracy tending
to zero on the successive blocks.
The same detections as in the proof of
Theorem~\ref{t:length-record} now give times
$u_j^{\rm d}=u_j^0+O(1)$ from the length alone.
The limiting squared length in \eqref{e:double-length}
is nonquadratic in $e^{-v}$ by its subpower
growth at infinity. The required uniform
smallness of the tide outside compact intervals
of $v$ is \eqref{e:successive-tide}.

Write $b,d$ for the values of $\mathfrak b^2,\mathfrak a^2$
on the chosen combination, so $d>0$. Compute
\[
      k_j=3^{1/3}\sqrt{2\mathscr A/u_j^{\rm d}},\qquad
      m_j=\sqrt{\log(1/k_j)},\qquad
      M_j=\max_{1/m_j\le k_j u\le m_j} g(u).
\]
Here $k_j\sim p$ for the parameter of the
Bianchi II transition. This entire interval
lies inside \eqref{e:central-pulse-window} and
contains the passage $w_j$ for large $j$, since
$\alpha_*\to\infty$ and $\alpha_*=o(m_j)$.
By \eqref{e:central-stretch} and the targets
\eqref{e:double-targets},
\begin{equation}\label{e:double-separation}
   g\big(1/(m_j k_j)\big)\to b+d,\qquad
   g(m_j/k_j)\to b,\qquad
             M_j\sim\frac{d}{\epsilon_j x_j}.
\end{equation}
In fact $Z=p_j^{\rm obs}u-p_j^{\rm obs}w_j$ and
$p_j^{\rm obs}w_j=\alpha_*+o(1)$, so the two
endpoint coefficients tend to one and zero.
At the passage the coefficient is asymptotic to
$1/(\epsilon_j x_j)$ by the entry expansion
and the phase accuracy $O(\epsilon_j^2)$.

Thus the constants $b,d$ themselves are measured.
Take a time nearest $u_j^{\rm d}$ at which
$g=b+d e^{t_*}$. By \eqref{e:double-length}
there is such a time, and every nearest choice
has error $O(\epsilon_j^2)$ from $u_j^0$ since
the limiting function is strictly decreasing
with nonzero derivative. Finally,
\begin{equation}\label{e:double-length-gap}
         \varrho_j\sim d\left(
                   \frac{A+B}{M_j}+\frac B{M_{j+1}}\right)
\end{equation}
by \eqref{e:double-targets} and
\eqref{e:double-separation}, with the constants
of \eqref{e:double-expansion}. Now apply
\eqref{e:double-gap}. This proves the stated
precision for both crossing times and both
values of the speciality index.
\end{proof}

\readingpart{The geometry of a singular endpoint}
\contentspart{Causal curves and the singular endpoint}
\section{The continuous boundary at a sequence of reversals}
\label{s:continuous-end}

A continuous endpoint would place the wave
about a normal of Theorem~\ref{t:wave-geometry}
in a single chart with arbitrarily small metric
oscillation. We show how to bring this entire
neighbourhood into the chart by controlling
the past of the observer.

\begin{theorem}\label{t:continuous-end}
Take $\eta_0$ and then the initial scale sufficiently
small in Theorem~\ref{t:central-observers}. Under
any $C^1$ isometric embedding of the development
into a spacetime of the same dimension with
continuous Lorentzian metric, every geodesic
constructed in Theorems~\ref{t:central-observers},
\ref{t:launch-directions}, \ref{t:central-curves}
and~\ref{t:central-volume} leaves every compact
set towards its finite affine end. This conclusion
about escape holds for any future causal curve
through a chain of the same observation regions,
as the number of observations tends to infinity.
It holds also with the choices of
Theorem~\ref{t:successive-pulses}, prolonging
the blocks if necessary.
\end{theorem}

\subsection{A neighbourhood of the normal through the last box}

Fix any point of the successor box on $s=s_f$.
Follow its normal backwards. In the coordinates
of Theorem~\ref{t:wave-geometry} it is $C^1$ close
to $X=Y=Z=0$ near $T=T_0$. The metrics in units
of $\lambda_h$ approach the compact family of
\eqref{e:wave-metric}, of Petrov type I there.
Both statements are uniform over the choice of
terminal point, by the subsequence assertion of
that theorem. Subtract the three spatial coordinates
of the normal at each $T$ to place it exactly
on the time axis. Translate the chosen point
at $T_0$ to the origin and use a constant linear
change preserving the time axis to make the
limiting metric equal to $m$ there. These changes
and their inverses have uniformly bounded first
derivatives. We obtain $C^0$ approximation on
a fixed ball by a compact family of smooth
vacuum metrics of type I at its centre.

By Proposition~\ref{p:vertical-limit} there
is therefore a fixed $\ep>0$ such that these
neighbourhoods cannot be mapped isometrically
into a chart with metric within $\ep$ of $m$.
Indeed otherwise we could take a convergent
subsequence of the model metrics and translate
and rescale the image coordinates by the same
length unit as on the source. This conclusion
holds after making the parameter ball any
smaller fixed size, with its own $\ep$.

\subsection{Past paths with a prescribed direction in the frame}

We give the control on the past of a successor
box needed to place the neighbourhood in an
extension chart. Prescribe any measurable
spatial velocity $u$ in the closed unit ball,
depending only on time. Use the frames of
Section~\ref{s:central-beam}, including the
change at $s_*$. Lifting backwards from a point
of the successor box by
\[
                       w'=u_i D_i(s,w)
\]
gives a causal path down to the entering section.
Conversely a causal path followed backwards from
the box has this description almost everywhere
in time.
Its entering labels satisfy
\begin{equation}\label{e:continuous-past}
              |x|\le 7/4,\qquad
          |\beta-\beta_*|\le C h^2,\qquad
                            |\eta|\ge\eta_0/2 .
\end{equation}
Moreover for fixed $u$ the map from the
successor labels to the entering labels has
Lipschitz constant at most
\begin{equation}\label{e:continuous-contraction}
                       C\bar h e^{C\nu\Pi}\le1/2 .
\end{equation}

Indeed the retreat estimates used in
Section~\ref{s:central-beam} up to the lower
bounds on $H_+$ apply to all these paths. On
the last interval the comparison of the position
in $z,b$ with the characteristic ends uses only
$|u|\le1$. On $[s_0,s_*]$ the sides of
\eqref{e:long-tube} retreat faster than light.
On the earlier interval the fixed strip of
\eqref{e:fixed-area-strip} has a fixed margin
for the backward characteristics from the
central segment. The speed errors there are
$O(h^2)$ and the first derivatives of the
fitted speed are bounded. Thus all these paths
remain in the comparison. The transverse speed
integrates to $O(h^2)$ in the entering labels
by the bounds before \eqref{e:null-transport}
and \eqref{e:central-beam-final}. For $x$ compare
with both extreme speeds $\pm\widehat q$ as
in \eqref{e:null-flow-cost}. The entering ends
are $\pm3^{1/3}+O(h)$, which proves
\eqref{e:continuous-past}.

The integral of the spatial derivative bound
on the rows is at most a constant by
\eqref{e:null-flow-cost}, the estimates just
after it and \eqref{e:central-beam-final}.
Differentiating the position equation at fixed
$u$ thus gives a bounded derivative in the
old terminal labels. Composing with the change
from the successor labels gives
\eqref{e:continuous-contraction} by the chart
estimate used for \eqref{e:central-curve-inverse}.
Here the entire successor box is available.

In particular all the entering points in
\eqref{e:continuous-past} satisfy
\[
                     |\II|\gtrsim h^3/N_0^4\to\infty .
\]
Indeed $|P_0|\gtrsim h^{3/2}$ in
\eqref{e:return-entry}. The first two diagonal
entries of the scaled Weyl matrix are opposite
to leading order with this magnitude and an
$O(h^2)$ error by the calculation of
\eqref{e:second-weyl}. The lapse estimate in
\eqref{e:affine-entry} holds uniformly here.
Indeed the comparison for $\bar N_0$ in
\eqref{e:affine-transfer} uses fixed labels
throughout the last box, and the entering
lapses have bounded ratio by \eqref{e:axis-slope}.

For the blocks of Theorem~\ref{t:successive-pulses}
use $\eta_0=\varepsilon_i$ in
\eqref{e:continuous-past}. All the comparisons up
to this point are on one step. On each block take
the threshold in Proposition~\ref{p:central-diminishing}
small enough that the transverse displacement
is at most $\varepsilon_i/2$ and the contraction
in \eqref{e:continuous-contraction} at most $1/2$.
On the fixed rectangle of
Proposition~\ref{p:central-profile} first make
the errors relative to the translating model
at most $\varepsilon_i$ by the same choice of
threshold. The models approach the compact
geodesic family as $\varepsilon_i\to0$.
The change putting the normal on the time
axis still costs $o(1)$ in the comparison.
Thus the compact family and the
fixed size of the neighbourhood are unchanged.
Now $|P_0|\gtrsim\varepsilon_i h^{3/2}\ge h^{7/4}$
at entry. The $O(h^2)$ error still
gives $|\II|\gtrsim h^{7/2}/N_0^4\to\infty$.

\subsection{Placing the neighbourhood in a single chart}

Suppose events on the curve at increasingly
late steps accumulate at a point $p$ of an
extension as in the theorem. Take such a
subsequence $P_j$, indexing by the step just
entered. The point $p$ is outside the image.
Otherwise the region between the compact initial
surface and a compact neighbourhood of the
limiting event in the development is compact by
global hyperbolicity. This contradicts the curvature
bound just proved at earlier entries.

Use coordinates Minkowskian at $p$ on a box
missing the image of the initial surface. Choose
the box small enough for the metric bound of
Proposition~\ref{p:vertical-limit} on the
neighbourhood constructed above. Pass to a
subsequence with common time orientation.
Choose $Q$ a short vertical distance to the past
of $p$. For large $j$ the straight interval
from $Q$ to $P_j$ is uniformly timelike. It
lifts by going backwards from $P_j$, since the
part of the development between $P_j$ and the
initial surface is compact and the chart misses
that surface. The midpoints have lifts in a
fixed compact subset as well. Indeed the limiting
midpoint is strictly to the past of $P_j$ in the
chart for large $j$, so lies in the image by
the same lifting argument.

Every such path followed backwards through the
preceding steps crosses their entering sections
as long as the path continues, by
\eqref{e:continuous-past}. This follows starting
at $P_j$ by adjoining the portion of the given
curve from $P_j$ to the next observation.
Fix a sufficiently late step $i$ independent
of $j$. Its entry on the lifted interval must
be after the midpoint. Otherwise extend the
backward path to the initial surface if necessary.
The entry would lie in the compact region between
that surface and the compact set of lifted
midpoints, impossible for all sufficiently
large $i$ by the uniform curvature bound.

On step $j-1$ deform the prescribed velocity
of this path to zero by scalar multiplication
with the terminal event held fixed. Continue
backwards to entry $i$ keeping all intervening
velocity functions fixed. The deformation is
continuous and the change of position at entry
$i$ tends uniformly to zero by
\eqref{e:continuous-contraction}. That section
is fixed and the entries lie in a compact part
of it. Thus their images stay in the chart
and vary by $o(1)$ there. Join them to $Q$
by straight timelike intervals in the chart,
lifting as before. These intervals stay uniformly
timelike because the original entries are after
the midpoint.

All images of the resulting paths from $Q$ to
$P_j$ remain in the chart. This holds initially,
is open in the deformation and is closed by
the chart cone bound. In fact the endpoints
are so close to $p$ compared with the size
of the box that any causal connection inside
it stays in a compact subbox. We have therefore
placed in the chart the entire normal of
step $j-1$ through its chosen terminal point.

Finally in the coordinates about this
normal take two points on the time axis on
opposite sides of the origin. The intervals
from the first to any point of a smaller
fixed ball and from there to the second are
timelike, by the uniform metric comparison and
the value $m$ at the origin. Deform the normal
between these points into each such broken
interval by moving the middle vertex. The
same chart argument puts the whole smaller ball
in the chart. Taking this fixed size in the
choice of $\ep$ gives the contradiction to
Proposition~\ref{p:vertical-limit}, and proves
Theorem~\ref{t:continuous-end}.
\section{Passages common to all causal curves}
\label{s:causal-passages}

At certain phases the limiting wave has a speciality
index depending on time alone. A transverse crossing
then gives a spacelike section in the actual spacetime.
We show that these sections extend across the entire
region from which the next observation can be reached.
Even an observer free to accelerate must cross them.

\begin{theorem}\label{t:causal-passages}
Take $\eta_0$ sufficiently small and keep the launch
sets and conclusions of Theorem~\ref{t:speciality-range}.
Given any amplitude sequence $a_j\in J$ and any
increasing sequence of indices $j_k$ with
$j_{k+1}-j_k\to\infty$, the chains of the observers
can be chosen with the following property.

For every integer $m\ge1$ there is $c_m>0$ such that at
each sufficiently late step $j=j_k$ all future
causal curves from the entering section to the
successor box cross the same spacelike sections
of $\Im\SI=0$ in the following order.
\begin{enumerate}
\item There are $m$ consecutive passages in an
interval with $\II\ne0$ and $\Re\SI\le-c_m$.
\item In a later interval there is an ending at
$\SI\ge1+c_m$ followed by a passage at $\SI\le-c_m$,
with no intervening real value. At these two
crossings respectively,
\[
         K\le-c_m\lambda_h^{-4},\qquad
         K\ge c_m\lambda_h^{-4},
\]
where $\lambda_h$ is the length unit of
Theorem~\ref{t:wave-geometry}.
\end{enumerate}
All these crossings are transverse, with
$|\II|\ge c_m\lambda_h^{-4}$. Thus on every causal
curve through the successive boxes $K$ has upper
and lower limits $+\infty$ and $-\infty$.

There is a smooth function $\mathcal E$ with
$\mathcal E'<0$ on a neighbourhood of $J$ such that
at the indicated ending
\begin{equation}\label{e:causal-reading}
                         \SI=\mathcal E(a_j)+o(1)
\end{equation}
uniformly over these curves. In particular one can
read the selected amplitudes without a clock.
\end{theorem}

Transversality here has a meaning independent of
parametrization. In a neighbourhood of each section,
for one fixed sign and every nonzero future causal
vector $v$, we have
\begin{equation}\label{e:causal-transverse}
           \pm\dd(\Im\SI)(v)\ge c_m|\dd T(v)|>0
\end{equation}
in the coordinates of \eqref{e:profile-scale}.
Thus the conclusion applies to locally Lipschitz
causal curves, using the decreasing $T$ as parameter
after omitting constant pieces.

\begin{proof}
\emph{The part of the wave seen from the successor.}
Use the frozen central fit and the straightened
parameters $y$ in the proof of
Theorem~\ref{t:wave-geometry}. In particular $T,X$
are functions of $s,x$ alone. Follow any causal path
back from the successor box. On $[s_0,s_*]$ it
remains in \eqref{e:long-tube} by the proof of
\eqref{e:continuous-past}. For some $\gamma>0$,
uniformly on these paths,
\begin{equation}\label{e:causal-wave}
       |y-y_*|\le e^{-\gamma/h^2},\qquad
       -\frac{\dd T}{\dd s}\asymp T,\qquad
       |X|\le T+e^{-\gamma/h^2}.
\end{equation}
Indeed write $G,g,b$ for the coefficients of
\eqref{e:fixed-area-coordinates} in the central fit.
Then $g\pm b\asymp1$ and $|x'|/G\le1+e^{-\gamma/h^2}$
almost everywhere. For the latter use
\eqref{e:long-decay}, \eqref{e:long-backward} on
the central line and the bounded parameter derivatives
of $q$ across \eqref{e:long-tube}. The cost of
$G^{-1}\le C e^{C\epsilon/h^2}$ is absorbed by
taking $\epsilon$ small after the width exponent.
Hence
\[
  T'/T=-g+b x'/G,\qquad
           (X\pm T)'=T(g\pm b)(x'/G\mp1).
\]
At $s_*$ both $T$ and $|X|$ are exponentially
small by \eqref{e:return-aperture} and the centred
interval there. Integrating backwards proves
\eqref{e:causal-wave}, decreasing $\gamma$.
At $s_0$ we have $T\asymp1/l_h$. Thus every
fixed compact interval of positive $T$ is traversed
at $s=O(\log(1/h))$.

On such an interval, take $|X|$ bounded by twice
its upper endpoint and $|y-y_*|<e^{-\gamma/(2h^2)}$.
The metric comparison \eqref{e:wave-accuracy}
holds locally throughout this product, with uniform
errors. In fact at each point use $y_r=y$ in
\eqref{e:wave-chart}. The proof there used only
exponential closeness of $y_r$ to $y_*$, first
comparing the fields on that strip and then
normalizing the transverse rows at $s_r,x_*$.
In particular the point has $Y=Z=0$ in its chart,
with the same $T,X$ and length unit in all charts.
The orientation sign is constant across the strip
by continuity of the invertible matrices $P_h$.

\smallskip\noindent\emph{The phase at the selected steps.}
In the construction of Theorem~\ref{t:speciality-range}
use zero targets at the $j_k$ and the dense angle
targets halfway between them. Both lengths in each
gap tend to infinity, so the same interpolation
and adjustment by $\rho_j$ apply. At the selected
steps $\sin\varphi_j\to0$ by \eqref{e:central-signed}
and $\eta^2=a_j+o(1)$ by \eqref{e:central-add}.

Extract any limit of these steps as in
Theorem~\ref{t:wave-geometry}, with $a_j\to b_0\in J$.
Write $a$ for the speed in \eqref{e:profile-translation}
and $\delta=f(0)$. By \eqref{e:axis-slope-gain},
\eqref{e:height-return} and \eqref{e:height-phase-map},
\[
      r_*=a\big(-\lim\cos\varphi_j-i\sinh\delta\big),
                       \qquad |\delta|=d(b_0)
\]
with $d$ as in \eqref{e:central-rapidity}.
Indeed $|r_*|=a/\lim b_h$ and
$\tanh\delta=-\lim d_h$. Reversing $X$ and
both $q,f$ if necessary gives
$r_*=a(1-i\sinh\delta)$. The multiplier of the
diagonal currents at the origin is therefore one.
In the isometry formula after \eqref{e:passage-currents}
this forces $c_0=0$. Thus at \emph{every} $X$,
with $t=aT$,
\[
 R=t(1-i\sinh f),\qquad
 U=-t f'(\tanh f+i\sech f).
\]
By \eqref{e:amplitude-weyl} the entire matrix
$M=N_{\rm area}^2\cW$ of the model in area lapse
units depends only on $t$. This holds in particular
for $I=\tr M^2$ and the index
$S=54(\det M)^2/I^3$. Changing the sign of
$\delta$ conjugates $I,S$, so we take $\delta>0$.

\smallskip\noindent\emph{Two adjacent crossings.}
Use $t_*=2\sqrt3$ and the real argument calculation
in the proof of Theorem~\ref{t:central-eras}.
With $A=I_t(t_*,0)=-18\sqrt3$, $I_\delta(t_*,0)=iB$,
$B>0$, and $D=\det M(t_*,0)=-27$, we have
\begin{equation}\label{e:causal-pair}
\begin{aligned}
 \delta^{-1}I(t_*+\delta w,\delta)&=Aw+iB+O(\delta),\\
 \delta^3 S(t_*+\delta w,\delta)&=
             \frac{54D^2}{(Aw+iB)^3}+O(\delta)
                   \qquad (|Aw|\le B).
\end{aligned}
\end{equation}
Both left sides extend smoothly through $\delta=0$
by division of $I$ by $\delta$ along this family.
Indeed the integral equation for \eqref{e:profile-translation}
is a smooth contraction for small $t$ uniformly in
the initial value near zero, and ordinary smooth
dependence applies thereafter.
In the future direction $Aw$ increases. The two
simple real crossings of the last limiting expression
occur at $Aw=-B/\sqrt3,B/\sqrt3$, with positive
and negative values respectively. The real parts
of $I$ have opposite signs there, negative first.
Both crossings persist with this order and with
no other real value between them for small positive
$\delta$.

Define $\mathcal E(b_0)$ by the first crossing
of the model for $\delta=d(b_0)$. The implicit
function theorem gives
\[
    \mathcal E(b_0)=\delta^{-3}
           \left(54D^2\left(\frac{\sqrt3}{2B}\right)^3
                   +O(\delta)\right)
\]
with the factor in parentheses smooth down to zero.
This proves the strict decrease and $\mathcal E>1$
for small $\eta_0$. The second crossing is negative.
For the earlier string use a compact interval of
large $t$ as in \eqref{e:passage-oscillation}. There
$I\ne0$, $\Re S$ is strictly negative and we can
enclose $m$ consecutive simple passages with nonreal
endpoint values.

\smallskip\noindent\emph{Spacelike sections.}
In the local charts above, on the two compact
intervals just obtained, $\SI$ converges in $C^1$
to $S(t,\delta)$ up to conjugation, and
$\lambda_h^4\II$ to $N_{\rm area}^{-4}I$ with the
same convention. Here $N_{\rm area}=T e^{\upsilon+p/2}$
in \eqref{e:wave-metric} is bounded above and away
from zero on the product. The model cone and
metric convergence give
\[
        |\dd X(v)|+|\dd Y(v)|+|\dd Z(v)|
                              \le C|\dd T(v)|
\]
for every causal vector. The spatial derivatives
of the limiting index vanish. Thus in small time
intervals about the simple zeros of $\Im S$ we get
\eqref{e:causal-transverse}. The end values have
opposite imaginary signs throughout the spatial
product. At each fixed $X,y$ this gives one zero,
forming a spacelike graph over the product since
the differential has timelike dual. Outside these
small intervals on the two windows the imaginary
part stays away from zero. By \eqref{e:causal-wave}
each curve traverses both windows within the
product and crosses every graph exactly once.

The bounds for $\II$ and $K=8\Re\II$ and the
reading \eqref{e:causal-reading} follow by the same
convergence. The pair can always be selected using
$|A(t-t_*)|\le B d(a_j)$ by the strict margins
in \eqref{e:causal-pair}. For fixed $m$ the margins
can be chosen uniformly by compactness of $J$ and
smooth dependence of the models. The argument
applies after extraction from every subsequence,
which proves the theorem.
\end{proof}

The same sections and reading occur on any central
chain along a subsequence with $\sin\varphi_j\to0$,
taking the actual $\eta^2$ for $a_j$. Indeed the
model argument uses only this phase limit and the
fixed small range $\eta_0\le|\eta|\le2\eta_0$.

\subsection{Measuring the amplitude on every return}

Away from the preceding phase the index varies
across the wave. We can compensate for the unknown
position of the observer by measuring also the
argument of the quadratic trace. This allows the
whole sequence of amplitudes to be read on
spacelike sections.

\begin{theorem}\label{t:causal-amplitudes}
With the launch sets of Theorem~\ref{t:central-record}
and any prescribed $a_j\in J$, one can choose the
chains with the conclusions of Theorem~\ref{t:central-pulses}
and the following property. At every sufficiently
late step all future causal curves from entry to
the successor box cross three common spacelike
sections of $\Im\SI=0$. They give an ending followed
by two passages with no other real value between
these crossings.

The bounds of Theorem~\ref{t:causal-passages} on
transversality, distance from the endpoints of the
cuts and $|\II|$ hold with a fixed positive constant.
The signs of $K$ are $-,+,+$ respectively, with
$|K|\gtrsim\lambda_h^{-4}$. There is a smooth function
$\mathcal R$ of two real variables such that at
the indicated ending
\begin{equation}\label{e:causal-inversion}
          \mathcal R\left(\SI,\frac K{8|\II|}\right)
                          =a_j+o(1)
\end{equation}
uniformly over all these curves.

The arbitrarily long strings of
Theorem~\ref{t:causal-passages} can be retained on
a subsequence. If $a_{2k}=a_{2k+1}$ one may take
all the even steps.
\end{theorem}

\begin{proof}
\emph{An interval of phases.}
Use the control in Theorem~\ref{t:central-rapidity}.
We first prove the assertion about the three
sections whenever the limiting pairs $y,\bar y$
of consecutive targets satisfy
\begin{equation}\label{e:causal-angle}
   |y|\le 2\max d(J),\qquad
   |\bar y-y|\in d(J),\qquad y(\bar y-y)\le0 .
\end{equation}
Here $d$ is defined in \eqref{e:central-rapidity}.
As in \eqref{e:speciality-coefficients}, reverse
$X$ and both $q,f$ for $\sigma=-1$. In the resulting
axes, before any conjugation,
\[
 \begin{aligned}
 \delta&=-\iota(\bar y-y),&
 r_*&=a(1-i\sinh\delta)e^{i\theta_0},\\
 \theta_0&=\iota\big(F(\bar y)-F(\bar y-y)\big),&
 F(y)&=\arctan(\sinh y).
 \end{aligned}
\]
Indeed the phase of the spatial current at the
origin is $\iota F(\bar y)$ and the diagonal
model there has phase $\iota F(\bar y-y)$.
Thus $\delta\theta_0\ge0$.

Put $q=aX$ and $\alpha=-2(c_0/d_0)e^{-q}$ in
the isometry formula after \eqref{e:passage-currents}.
The exact currents are
\begin{equation}\label{e:causal-currents}
\begin{aligned}
 R&=t(1-i\sinh f)\Omega,&
 U&=-t f'(\tanh f+i\sech f)\Omega,\\
 \Omega&=\frac{2-\alpha(\tanh f-i\sech f)}
                   {2-\alpha(\tanh f+i\sech f)} .
\end{aligned}
\end{equation}
At the origin $\Omega=e^{i\theta_0}$, so $d_0\ne0$
and
\[
       \alpha(0)=\frac{2\cosh\delta\tan(\theta_0/2)}
                             {1+\sinh\delta\tan(\theta_0/2)} .
\]
In particular $\alpha$ has the sign of $\theta_0$.
Simultaneous reversal of $\delta,\alpha$
conjugates $I=\tr M^2$ and $H=\det M$. Thus on
$|q|\le4$ we may take
\[
               \delta\asymp\eta_0,\qquad
                          0\le\alpha\le C\eta_0 .
\]

\smallskip\noindent\emph{Counting the three sections.}
Set $D=t^2/4$, $J_0=\partial_\delta f|_{\delta=0}$,
$J_1=-J_0'$ and $u=\delta t J_1$. On a compact
interval slightly larger than $2\le D\le3$ we have
\begin{equation}\label{e:causal-traces}
\begin{aligned}
 I&=I_0+iD^2\big(3u+4(6-D)\alpha+4(D-3)\delta J_0\big)
                                          +O(\eta_0^2),\\
 H&=H_0+iD^3\big(u+4(3-D)\alpha+2(2D-3)\delta J_0\big)
                                          +O(\eta_0^2),\\
 I_0&=2D^2(3-D),\qquad H_0=D^3(2-D).
\end{aligned}
\end{equation}
Indeed the linear parts of $R,U$ are
$it(\alpha-\delta J_0),iu$, and those of
$TR_X,TU_X$ are $-it^2\alpha,0$. Substitution
in \eqref{e:amplitude-weyl} gives the two formulas,
with errors through two derivatives in $t,q$.
Consequently
\[
\begin{aligned}
 \Im(H^2\bar I^3)&=H_0 I_0^2 D^5 C+O(\eta_0^2),\\
 C&=(5D-6)u+4D^2\alpha+4D(3-D)\delta J_0 .
\end{aligned}
\]
Here $C\gtrsim\eta_0$ throughout. In fact on
$2\le D\le3$ we have $-0.38<J_0<0$ and
$tJ_1$ decreases, with $3J_1(3)>1$ and
$t_*J_1(t_*)>0.52$. These follow by stopping the
alternating series of $J_0$ and $2J_1/t$ through
powers five and six of $D$, using $J_1>0$ and
$(tJ_1)'=tJ_0$. Positivity of $2J_1/t$ already
follows from the sum through degree three.
Split at $D=9/4$ to obtain the bound, which
persists on a slightly larger interval.

Near $t_*=2\sqrt3$ put $t=t_*+\eta_0 w$. Then
\[
    I/\eta_0=Aw+iB(q)+O(\eta_0),\qquad
    B(q)=54(2\alpha+\sqrt3\,\delta J_1(t_*))/\eta_0
                      \asymp1 ,
\]
where $A$ is as in \eqref{e:causal-pair}.
Thus $I\ne0$ here and throughout the interval
by \eqref{e:causal-traces}. As in \eqref{e:causal-pair}
we obtain the ending and the passage with opposite
signs of $K$. Their times have $q$ derivatives
$O(\eta_0)$ since $B$ has bounded derivative.
There are no other crossings near $t_*$ since
$\Im(H^2\bar I^3)/\eta_0$ has strictly negative
second derivative there.

Near $t_0=2\sqrt2$ this last function has a single
simple zero, at $t=t_0+O(\eta_0)$ with $q$ derivative
$O(\eta_0)$ by the simple factor $H_0$. Here
$\Im H\gtrsim\eta_0$ by \eqref{e:causal-traces},
since $t_0 J_1(t_0)+2J_0(t_0)>0$. As $I$ is
close to the positive $I_0(t_0)$, at the zero
$H/I^{3/2}$ is purely imaginary and nonzero,
giving the second passage and positive $K$.
The estimate for $C$ excludes any other real
value between the three.

All three graphs are spacelike, since their
slopes tend uniformly to zero with $\eta_0$ and
the cone of \eqref{e:wave-metric} has
$|\dd q|\le|\dd t|$. Fix $\eta_0$ small.
The uniform comparison on the product in the
preceding proof applies with $|q|\le4$, containing
the paths by \eqref{e:causal-wave}. The imaginary
part has a simple zero in $t$ along each graph,
so the sections persist under the $C^1$ comparison
with \eqref{e:causal-transverse} and the claimed
bounds, by compactness of the limiting pairs.

\smallskip\noindent\emph{Recovering the displacement.}
Regard $t,\alpha,\delta$ as independent unknowns
at a point, using $T\partial_X=-t\alpha\partial_\alpha$
in \eqref{e:causal-currents}. The real differential of
\[
     (t,\alpha,\delta)\longmapsto
          \left(I/|H|^{2/3},\Im H/|H|\right)
\]
is invertible at $(t_*,0,0)$. In fact $I_t=A$,
$\Im I_\alpha=108$, $\Im H_\alpha=0$ and
\[
       \Im H_\delta=54\big(\sqrt3 J_1(t_*)+3J_0(t_*)\big)
                             \ne0
\]
by \eqref{e:causal-traces} and the bounds in
Theorem~\ref{t:central-eras}. At the ending we
are in the neighbourhood of inversion. The two
normalized traces are unchanged by the lapse
and length units. To obtain them take
\[
          k=K/(8|\II|),\qquad Z=k+i\sqrt{1-k^2}.
\]
This chooses the orientation with $\Im I>0$,
corresponding to $\delta>0$ above. The inputs
to the inverse are
\[
        (54/\SI)^{1/3}Z,\qquad -\Im\sqrt{Z^3},
\]
since $H/|H|$ is near $-1$ and the square root
near $1$ is used. Apply the inverse and take
$2\log\cosh\delta/\pi$ to define $\mathcal R$.
This proves \eqref{e:causal-inversion} by convergence
to the models, since $\eta^2=a_j+o(1)$.

\smallskip\noindent\emph{The targets.}
It remains to obtain \eqref{e:causal-angle}
together with returns to arbitrarily small $|y|$.
Start at zero and at step $j$ change the target
towards zero by $d(a_j)$, allowing an error
tending to zero in this modulus. The absolute
value thus evolves by $x\mapsto|x-l|$, where $l$
is the chosen modulus. On a block allow
$|l-d(a_j)|\le\epsilon$ with $\epsilon$ small.
Until zero can be reached again, the interval of
attainable $x$ grows in length by $2\epsilon$
per step. Indeed its difference with the interval
of moduli avoids zero, so taking absolute value
preserves length. All these intervals lie in
$[0,2\max d(J)]$. We can therefore arrange a
return on each sufficiently long block, letting
$\epsilon$ tend to zero on successive blocks.
For equal pairs prescribe zero at the even steps
and use the exact changes of opposite signs on
each pair, taking $y_1=d(a_1)$ if needed.

Apply the small adjustment by $\rho_j$ as in
Theorem~\ref{t:central-pulses}. This preserves
\eqref{e:causal-angle} for all limiting pairs
and gives $\sin\varphi_j\to0$ on the return
subsequence. Thus the long strings also follow
by the preceding theorem.
\end{proof}

For a fixed length of string the selected phase
can vary over an open interval. More precisely, fix
$m$ and a closed interval $J'$ in the interior of
$J$. At every even step we can prescribe independently
$a_{2k}\in J'$ and a phase target $y_{2k}\in(0,\epsilon_m)$,
obtaining the $m$ consecutive passages there as well
as the three sections and reading
\eqref{e:causal-inversion} at every late step.
Indeed, set
\[
          y_{2k+1}=y_{2k}-d(a_{2k}),\qquad
          d(a_{2k+1})=d(a_{2k})+y_{2k+2}-y_{2k}.
\]
For $\epsilon_m$ small, the successive changes
lie in the required range in modulus and satisfy
\eqref{e:causal-angle}. The earlier string persists
at each even step by the strict margins on a compact
interval in the proof of Theorem~\ref{t:causal-passages},
using compactness of $J'$.

The phase targets can also be read to $o(1)$ if we
fix a known target at the beginning of each of a
sequence of blocks of pairs. Their lengths may tend
to infinity. Indeed, the difference of the two
successive readings of $d(a)$ in each pair gives
$y_{2k+2}-y_{2k}$ up to a uniform $o(1)$. The error
bound can be taken common to the target choices by
the same compactness argument and the uniform phase
control. Let the block lengths grow slowly enough
that the sum of the error bounds on a block tends
to zero. Summing the differences from its first
target gives the assertion.

\subsection{The sharp frequency of common strings}

\begin{proposition}\label{p:causal-density}
On a central chain let $\mathcal J$ be an infinite
set of steps. The following are equivalent.
\begin{enumerate}
\item $\sin\varphi_j\to0$ along $\mathcal J$.
\item For each $m$ there exist a compact interval
of positive $T$ and a constant $c_m>0$ such that
at every sufficiently late step of $\mathcal J$
each causal curve from entry to the successor
box has at least $m$ passages in the interval
with $\SI\le-c_m$, $|\II|\ge c_m\lambda_h^{-4}$
and \eqref{e:causal-transverse}.
\end{enumerate}
The upper density of such a set is at most $1/2$.
Every density in $[0,1/2]$ is attained.
\end{proposition}

\begin{proof}
The forward implication, including a common
compact interval by compactness of the amplitude
range, follows from Theorem~\ref{t:causal-passages}
and the observation after its proof.

Conversely extract a limiting wave with entering
angle $\varphi$ such that $\sin\varphi\ne0$.
There is a line in this wave on which the Weyl
matrix is real. To locate it choose $\chi=\pm1$
with $-\chi\cos\varphi\ge0$, reversing $X,q,f$
if $\chi=-1$. Put $d_*=\lim d_h$, $b_*=\lim b_h$.
In these axes $\tanh\delta=-\chi d_*$ and
\[
   \frac{r_*}a=\frac{|\cos\varphi|
                    -i\chi(\sin\varphi-d_*)/b_*}
                        {1-d_*\sin\varphi},
    \qquad
   \frac{c_0}{d_0}=\frac{\chi\sin\varphi}{1+|\cos\varphi|}.
\]
The first formula follows from \eqref{e:height-return}
and \eqref{e:height-phase-map}. The second follows
by substituting in \eqref{e:causal-currents} at
the origin, where the unit multiplier determines
the real projective ratio uniquely.

Set $q_0=\log|c_0/d_0|$, so
$|q_0|=\operatorname{arcosh}(1/|\sin\varphi|)$.
On $q=q_0$, with $e=\sgn(c_0/d_0)$, we have
\[
          R=-ie t\cosh f,\qquad U=-e t f'.
\]
The $q$ derivatives are respectively real and
purely imaginary since only the unit multiplier
varies. Thus $M$ in \eqref{e:amplitude-weyl} is
real symmetric and
\[
  4M_{33}=t^2(f'^2+\cosh^2 f)+2e t f'\gtrsim t^2 .
\]
Indeed $|f|\le|\delta|$ by the energy identity,
so integrating \eqref{e:profile-translation}
gives $|t f'|\le t^2\sinh|\delta|\cosh\delta/2$.
Hence $I>0$ and $0\le S\le1$ by the discriminant
of the real eigenvalue triple.

Fix $t_1>|q_0|$ and take the timelike path
\[
           q=q_0\min(1,t/t_1),\qquad Y=Z=0.
\]
On any compact interval $[l,r]$ of positive $t$
we can use this very path in the charts of
Theorem~\ref{t:wave-geometry} centred on the
normal through a successor point. At $l$ join it
linearly to the normal at a fixed sufficiently
small positive time. The limiting join is strictly
timelike since $|q(l)|<l$, so the same holds in
the actual metric. Continue back from $r$ by
the normal as in \eqref{e:continuous-past}.

On the linear part $0\le t\le t_1$ the function
$\Im(H^2\bar I^3)$ is real analytic through
both endpoints by \eqref{e:profile-translation}
and \eqref{e:causal-currents}. It has only finitely
many simple zeros, including when it vanishes
identically. This number bounds $m$ independently
of the chosen interval. Indeed for fixed $m$
extract limits of the passage times on this path.
The trace bound keeps $I$ nonzero there, and the
negative margin excludes $t\ge t_1$. By $C^1$
convergence and \eqref{e:causal-transverse}
the limits are simple zeros and distinct, since
near a simple zero the imaginary part remains
strictly monotone. This proves the converse.

By \eqref{e:height-phase-map}, whenever
$\sin\varphi_j\to0$ we have
$|\sin\varphi_{j+1}|=|d_h|+o(1)$ bounded below.
Thus $\mathcal J$ eventually has no adjacent
indices. For sharpness take any infinite subset
of the even indices with the desired density.
Prescribe zero there, a small fixed positive
target $\epsilon$ at the other even steps,
and $-l_0$ at every odd step, with both $l_0$
and $l_0+\epsilon$ in $d(J)$. Apply
Theorem~\ref{t:central-rapidity}. The limiting
pairs also satisfy \eqref{e:causal-angle}.
\end{proof}
\subsection{A curvature clock for every causal curve}
\label{s:universal-wave}

For an arbitrary central chain the real cuts of the
index can depend on the path across the wave. There
is nevertheless a common oscillation. It can be
measured at a point from the two traces and their
first two covariant derivatives.

Where $\II$ and $\SI$ are finite and nonzero put
\begin{equation}\label{e:universal-clock}
 \begin{aligned}
    Q&=\sqrt{27/|\SI|},&
    \theta&=\tfrac12\arg(-\SI),\\
    g_\sharp&=2^{5/2}|\II|^{1/2}\g/Q,&
    D&=Q^{-1}\nabla^\sharp\log|\II| .
 \end{aligned}
\end{equation}
Here the gradient uses $g_\sharp$. Define
\begin{equation}\label{e:universal-scalar}
 \begin{aligned}
    R&=\tfrac14\big(1+\Re(\SI/|\SI|)\big)
                -\tfrac12 g_\sharp^{-1}(\dd\theta,\dd\theta),\\
    \mathscr Z&=\tfrac Q2\big((D^2\theta-iD\theta)^2
                                      +(R+iDR)^2\big).
 \end{aligned}
\end{equation}
Only derivatives of the local argument occur.
Both $Q$ and $\mathscr Z$ are independent of
orientation and of the length unit.

\begin{theorem}\label{t:universal-wave}
Fix sufficiently small $\eta_0>0$. On every central
chain with $\eta_0\le|\eta_j|\le2\eta_0$, consider
all future causal curves from entry to the successor
box at step $j$. For each compact interval
$J'\Subset(0,1)$, at every sufficiently late step
each curve attains every value of $|\SI|$ in $J'$
at points of type I with $|\II|\gtrsim_{J'}\lambda_h^{-4}$.

There is a smooth increasing function $\psi$ tending
to infinity such that, with
\[
    L_{\II}=\log(2+|\II|^2),\qquad
    r_h=\psi(8\mathscr A/h^2),
\]
at every sufficiently late step the wave contains
a region of type I in which all
these curves cross the common spacelike sections
\begin{equation}\label{e:universal-window}
             Q/\psi(L_{\II})=v,\qquad 2\ge v\ge1 ,
\end{equation}
once each in decreasing order of $v$. Throughout
this region $|\II|\to\infty$, $Q=v r_h+o(1)$ and
for a continuous function $\Theta$,
\begin{equation}\label{e:universal-phase}
      \mathscr Z=\eta_j^2\exp\big(i(\Theta(\eta_j^2)-2Q-\eta_j^2\log Q)\big)+o(1).
\end{equation}
The error differentiated on any causal vector
is $o(1)$ times the absolute differential of $Q$
on that vector. The errors are uniform over the region.

Thus every curve reads $\eta_j^2+o(1)$ from $|\mathscr Z|$.
The argument increases through
$2r_h+\eta_j^2\log 2+o(1)$ radians. For each
$|z|\le\eta_0^2/2$ the curves cross
$(2/\pi+o(1))r_h$ consecutive common spacelike
sections of $\Re\mathscr Z=z$, transversely.
\end{theorem}

\begin{proof}
\emph{The oscillation in the limiting geometry.}
Use $t=aT,x=aX$ and write $F=\cosh f,g=\sinh f$,
$b=\eta_*^2$. With $E=f'^2+g^2$ we have
\[
              E'=-2f'^2/t,\qquad tE=2b+O(1/t).
\]
Indeed for $t\ge2$, $Y=tE+ff'\asymp tE$ satisfies
$Y'=g^2-fgF-ff'/t=O((Y^2+Y)/t^2)$. Since $Y(2)$
is small, integration first gives a uniform bound
and then the rate by \eqref{e:record-connection}.
Thus $f$ and its derivatives of any fixed order
are $O(t^{-1/2})$ at infinity.

In \eqref{e:peak-matrix} allow arbitrary $x$,
writing
\[
   B=\cosh x+\beta\sinh x,\qquad
   w=c-is=\frac{B_x-i(Bg+\gamma F)}{BF+\gamma g},
   \qquad \beta^2+\gamma^2=1 .
\]
This is the same null linear form on the
hyperboloid. Up to conjugation the matrix formula
holds everywhere, with $\ell=tf'$, $k=tF$ and
$4d=t^2(1+E)$. We have
\begin{equation}\label{e:universal-angle}
   |w|=1,\qquad
   \dd\arg w=-cf'\,\dd t+(Fs-g)\,\dd x,\qquad
   \dd p=sf'\,\dd t+cF\,\dd x .
\end{equation}
In particular all the following estimates are uniform
in $x$ and the placement, including $\gamma=0$.
Subscripts on errors count ordinary $t,x$ derivatives.

For $I=\tr M^2,H=\det M$, \eqref{e:trace-placement}
gives as $t\to\infty$
\[
 \begin{aligned}
   I&=-2d^3w^2(1+O_{C^3}(t^{-3/2})),&
   H&=-d^4w^4(1+O_{C^3}(t^{-3/2})),\\
   \SI&=-\frac{27w^2}{4d}(1+O_{C^3}(t^{-3/2})),&
   Q&=t+b+O_{C^3}(t^{-1/2}).
 \end{aligned}
\]
Indeed $C_2=2d^3+O_{C^3}(t^4)$,
$C_3=d^3+O_{C^3}(t^4)$, $E_\nu=O_{C^3}(t^{9/2})$
in that formula, and $d'=tF^2/2$.
In \eqref{e:wave-metric} we have
$\II=I/(T e^{\upsilon+p/2})^4$, with $\upsilon_t=d/t$.
Consequently on the base
\[
 \begin{aligned}
  g_\sharp&=\frac{2^{5/2}|I|^{1/2}}{Qt^2}
          (-\dd t^2+\dd x^2)
      =(1+O_{C^2}(t^{-1}))(-\dd t^2+\dd x^2),\\
  \dd\log|\II|&=-t\,\dd t+O_{C^2}(1).
 \end{aligned}
\]
Thus $D=\partial_t+O_{C^2}(t^{-1})$ in these
coordinates. Use $\dd\theta=\dd\arg w+O_{C^2}(t^{-3/2})$,
choosing the orientation for this calculation.
By \eqref{e:universal-angle},
\[
 \begin{aligned}
    D^2\theta-iD\theta&=c(g+i f')+O_{C^1}(t^{-1}),\\
    R&=\tfrac12\big(s^2-(Fs-g)^2\big)+O_{C^2}(t^{-1})
                    =sg+O_{C^2}(t^{-1}),\\
    R+iDR&=s(g+i f')+O_{C^1}(t^{-1}).
 \end{aligned}
\]
Here $c_t=-sc f'$ and $s_t=c^2 f'$. The two
squares in \eqref{e:universal-scalar} remove the
dependence on the unknown angle, giving
\[
             \mathscr Z=\tfrac t2(g+i f')^2+O_{C^1}(t^{-1/2}).
\]

Put $\Phi=\arg((g+i f')^2)$, continued from zero
at $t=0$. The energy is positive since $b>0$.
By \eqref{e:profile-translation},
\[
  \Phi'=-2F-\frac{\sin\Phi}{t}
       =-2-\frac bt-\frac{b\cos\Phi+\sin\Phi}{t}+O(t^{-2}).
\]
The tail integral of $e^{i\Phi}/t$ is $O(t^{-1})$
by $(e^{i\Phi})'=-2i e^{i\Phi}+O(t^{-1})$.
Thus $\Phi+2t+b\log t$ has a continuous limit
in $b$, independent of the sign of $f(0)$ by
odd symmetry. Adding $2b$ to this limit defines
$\Theta(b)$. This proves \eqref{e:universal-phase}
in the model with $\eta_j^2=b$ and error $O_{C^1}(t^{-1/2})$.

\smallskip\noindent\emph{Transfer to the whole causal region.}
On each fixed positive compact $t$ interval
use the product neighbourhood after \eqref{e:causal-wave}.
By Theorem~\ref{t:wave-geometry} and the recentering
there, in units $\lambda_h$ we can approximate the
metric in all the indicated charts by a single model
with $b=\eta_j^2$, to $o(1)$ in $C^5$. Indeed along any
subsequence giving a limit one may replace its $b$
by $\eta_j^2$ by continuous dependence. On this fixed
product the components of a causal vector in the
centred chart are bounded by a constant times
$|\dd t|$ on that vector. Thus where defined with
denominators bounded away from zero the scalar
comparisons hold also with one derivative on these
vectors normalized by $|\dd t|=1$.

At small $t$ we have $|\SI|\to1$ uniformly.
Indeed $m=M_{33}=-w(dw-i\ell/2)$ has
$|m|\asymp t^2$ and $9m^2-V_\perp=O(t^6)$ by
the proof of Proposition~\ref{p:discriminant-peak},
so $I\sim6m^2$ and $H\sim-2m^3$. At large $t$ we
have $|\SI|\to0$. Between fixed such times $I,H$
have no common zero, since their possible zero
times are separated by \eqref{e:trace-placement}
and its proof. Hence the continuous reading
$54|H|^2/(|I|^3+54|H|^2)$, equal to
$|\SI|/(1+|\SI|)$, gives the first assertion by
comparison and compactness. Wherever $|\SI|\in J'$
on this product, $I$ stays away from zero and
the Weyl discriminant is nonzero in the limit.

Finally fix $t_1$ large and put $A(h)=8\mathscr A/h^2$.
For every sufficiently large integer $n$ choose
$A_n$ so large that for $A(h)\ge A_n$ on
$t_1\le t\le4n$, $|x|\le8n+1$ in the same strip
the errors in $Q,\mathscr Z$ and their indicated
derivatives are at most $1/n$, and
$|\log(\lambda_h^4|\II|)|\le A(h)/n$ by the
nonvanishing of $I$. We may also require
$|\dd L_{\II}|\le Cn$ on the normalized vectors,
by the formula for $\dd\log|\II|$ and the model
cone $|\dd x|\le|\dd t|$. Take $A_{n+1}\ge4A_n$
and interpolate $\psi(A_n)=n$ smoothly in the
logarithm, with $0\le u\psi'(u)\le C$.

For $A_n\le A(h)<A_{n+1}$ we have
$n\le r_h\le n+1$ and $L_{\II}/A(h)\to1$
by $h^2\log(1/\lambda_h)\to\mathscr A$.
Thus $\psi(L_{\II})=r_h+o(1)$
and $Q\,\dd\psi(L_{\II})=o(1)$ on the normalized
vectors. Between $t=r_h/2$ and $t=3r_h$ we have
$\dd Q=\dd t+o(1)$ there. Hence the levels
\eqref{e:universal-window} are spacelike graphs
over the spatial product, using the timelike lines
of fixed $x,y$. They are traversed as claimed by
\eqref{e:causal-wave}. This proves the uniform
formula and derivative bound, with $|\SI|<1$
throughout. The change of argument follows by
continuous lifting of \eqref{e:universal-phase}.
For the last assertion take the full half periods
of the leading cosine strictly inside the common
$Q$ range, omitting the two ends. For each $z$
the leading crossing in each such half period has
slope bounded away from zero uniformly. The
value and derivative comparisons give exactly one
spacelike graph there, crossed by every curve.
\end{proof}
\subsection{Three independent curvature measurements}
\label{s:rank-three}

The limiting wave has only two independent scalar
coordinates. Farther towards the singular end a
third coordinate appears in the undifferentiated
Weyl tensor. The two real directions of the shear
reversal are both needed to detect it.

\begin{theorem}\label{t:rank-three}
On every chain of Theorem~\ref{t:universal-wave},
at each sufficiently late step all the causal curves
in that theorem cross a region of type I where
\begin{equation}\label{e:rank-three}
      \operatorname{rank}_{\RR}\dd(\tr\cW^2,\det\cW)\ge3 .
\end{equation}
The local Killing algebra has dimension at most one.
Any nonzero Killing germ there is spacelike.

In this region the scalar
\[
      \mathfrak D=\left|\tfrac12(\tr\cW^2)^3
                            -27(\det\cW)^2\right|^{1/6}
\]
has timelike gradient and increases towards the future.
Take any readings $A_{j-1},A_j$ of $|\II|^{1/2}$
in the two successive regions \eqref{e:universal-window}.
After the second reading all the curves cross, in
increasing order of $\alpha$, the common spacelike
sections
\begin{equation}\label{e:rank-three-clock}
     \mathfrak D=A_j(A_j/A_{j-1})^\alpha,\qquad
                            0.08\le\alpha\le0.14 .
\end{equation}
\end{theorem}

\begin{proof}
Use $T'=\tau_*+v$, $L=\log(1/h)$, $\cB=3\log(1/\bar h)$ and
the fitted coordinates of Section~\ref{s:grazing-clock}.
Write $w=(\xi_\infty,y)$ for the fixed labels
and $r=e^{T'}\xi_\infty$.
Consider the product in $T',r,y$ given by
\begin{equation}\label{e:rank-three-region}
    \cB/7\le T'\le3\cB/10,\qquad
    |r|\le6/5,\qquad |y-y_*|\le\bar h .
\end{equation}
It is within the terminal margins of
\eqref{e:return-flat-gap} since $\tau_*\le\cB/20$
and the losses in those margins can be taken
arbitrarily small. Write $O_1$ for bounds including
one derivative in $\partial_v,t_a\partial_w$.
We allow a fixed exponent $\ep>0$ to decrease.
As in the proof of \eqref{e:grazing-track},
\[
        t_a=e^{-T'}(1+O_1(\bar h^\ep)),\qquad
            \xi-\xi_\infty=O_1((1+\Pi)^C t_a^2).
\]
Indeed use $\tau_v=1+O(\chi)$, the polynomial
label bounds for $\log t_a$ and integration of
$\xi_v=-\widehat d t_a/g_*$ at fixed labels.

All the indicated curves traverse this product
in its spatial interior. At the successor section
their labels are within $o(\bar h)$ of $w_*$
by the chart after \eqref{e:return-new-fields}
and $|Z|\asymp h$. Integrate
\eqref{e:central-beam-final} backwards as in
\eqref{e:continuous-past}. Throughout the interval
from $\cB/7$ to the successor the paths are
within the terminal margins. By
\eqref{e:return-flat-gap} the transverse speed is
$O(e^{-(1-C\nu)\Pi})$, and for any causal vector
normalized by $\dd v=1$,
\begin{equation}\label{e:rank-three-speed}
     |\dot\xi_\infty|\le (1+O(\bar h^\ep))t_a
                                  +O(e^{-(1-C\nu)\Pi}).
\end{equation}
Indeed in the single fitted row the speed is
$\widehat q/g_*$ in the longitudinal label, and
$\widehat q\partial_x\xi=\widehat c t_a$.
Use $\widehat c/g_*=1+O(\chi)$ and the differentiated
estimate for $\xi-\xi_\infty$. These estimates
also apply along the integration back from the
successor by the same fixed label bounds. Hence
$|y-y_*|=o(\bar h)$ and $|r|\le1+o(1)$ in our interval.

With $a$ of \eqref{e:grazing-scale} put
\[
       z=\frac{\overline{P_1(w)}}{\bar a t_a},
                      \qquad q=\frac{\bar a t_a}{N_{\rm area}^2}.
\]
The axis calculation in Theorem~\ref{t:axis-slope} gives
\begin{equation}\label{e:rank-three-slope}
       |a|\asymp h^{-1},\qquad
       |\Im(\bar a\,\partial_\eta P_1(w_*))|
                                  \asymp \log(1/h)/h .
\end{equation}
Indeed the determinant of the two derivatives
agrees in magnitude, up to the constant factor and
exponentially small error in the Hessian comparison
\eqref{e:return-differential}, with the phase
determinant on $\partial_\xi,\partial_\eta$
in that calculation. Thus $z=r+O(\bar h^\ep)$ in
\eqref{e:rank-three-region}, by Taylor expansion
with $e^{C\nu\Pi}$ bounds and $\bar h/t_a\lesssim\bar h^{1/10}$.
Also
\begin{equation}\label{e:rank-three-lapse}
  \log|q|=2\cB+T'+O(L),\qquad
  \partial_v\log|q|=1+O(\bar h^\ep),\qquad
  t_a\partial_w\log|q|=O(\bar h^\ep).
\end{equation}
Use \eqref{e:affine-transfer}, \eqref{e:affine-entry}
and the lapse calculation in
Proposition~\ref{p:grazing-clock}. The logarithmic
rate of $N_v$ is $-1+O(\chi)$, the change to
$N_{\rm area}$ has ratio $1+O_1(\bar h^\ep)$
and the unscaled label derivatives of $\log N_v$
cost at most $e^{C\nu\Pi}$ by integration of the
trace.

The calculation of \eqref{e:decline-matrix} now
gives throughout the product, up to conjugation,
\begin{equation}\label{e:rank-three-matrix}
         \cW/q=
          \begin{pmatrix}
            -z&i&0\\ i&0&0\\0&0&z
          \end{pmatrix}+O_1(\bar h^\ep).
\end{equation}
For detail, $R=O(e^{-v+C\nu\Pi})$ through four
unscaled derivatives as in that proof. Integrate
backwards from $-2\overline{P_1(w)}$ at $20\Pi$
with $w$ fixed. Since $|w-w_*|=O(t_a)$ at the
point of evaluation, one obtains there
\[
  U+2\overline{P_1(w)}
       =O_1((t_a^2+e^{-2v})e^{C\nu\Pi}),\qquad
  U_\xi+2\bar a=O_1(t_a e^{C\nu\Pi}).
\]
In fact a label derivative of the quadratic
term in $U$ retains one factor $O(t_a e^{C\nu\Pi})$,
and two derivatives cost $e^{C\nu\Pi}$.
Use the equations for the time derivative and
the preceding coordinate estimates for the change
to fixed $\tau$. Since $e^{-2v}/t_a\lesssim e^{-3\cB/70}$,
substitution in \eqref{e:amplitude-weyl} proves
\eqref{e:rank-three-matrix}. Gauss and Codazzi
cost only one derivative in \eqref{e:return-flat-gap}
before taking the indicated derivative.

In the three directions $\partial_v,t_a\partial_{\xi_\infty},
t_a\partial_\eta$, the differential of
$(\log|q|,\Re z,\Im z)$ has determinant of magnitude
$\asymp h\log(1/h)$ by \eqref{e:rank-three-slope}
and \eqref{e:rank-three-lapse}. The leading pair of
complex traces in \eqref{e:rank-three-matrix} is
\[
               (2q^2(z^2-1),q^3z).
\]
Its complex Jacobian in $q,z$ is $-4q^4(2z^2+1)$.
Thus on dividing the rows of its differential by
$q^2,q^3$ it is uniformly invertible in
$(\dd q/q,\dd z)$. Since $\dd q/q=\dd\log|q|$
and the errors in these rows are $O(\bar h^\ep)$,
this proves \eqref{e:rank-three}.

The discriminant divided by $q^6$ is
$(z^2-4)(2z^2+1)^2+O_1(\bar h^\ep)$ and stays
away from zero. Along any of the normalized causal
vectors, \eqref{e:rank-three-speed} gives
$\dot z=r+u+o(1)$ for some real $|u|\le1$. Thus
\[
   \frac{\dd}{\dd v}\log\mathfrak D
      =1+\frac{r(5-2r^2)(r+u)}{(4-r^2)(1+2r^2)}+o(1)
      \ge 7/12+o(1).
\]
Indeed the fraction is nonnegative for $|r|\ge1$
and otherwise at least $-5|r|(1-|r|)/3$.
At fixed $r,y$ the derivative is $1+o(1)$
since then $\partial_v z=o(1)$. The levels in
\eqref{e:rank-three-clock} therefore give spacelike
graphs over $r,y$, since $\log A_j\sim 2\cB$ and
$\log A_{j-1}=o(\cB)$ by \eqref{e:axis-action}
and Theorem~\ref{t:universal-wave}.

Finally a Killing field annihilates the traces.
At a zero its derivative has image in their common
kernel, hence rank at most one. Skew symmetry forces
that derivative to vanish, so the germ is zero.
Evaluation is therefore injective into a space of
dimension at most one tangent to a spacelike level.
\end{proof}
\section{A fourth curvature coordinate}\label{s:fourth-direction}

The transverse scale of the entering shear can vary
along the curve on which it vanishes. The change is
small in the entering box. Its effect on optical
length is large, and carries over to the scale at
the next reversal. This gives a way to exclude the
last possible local symmetry in Theorem~\ref{t:rank-three}.

\begin{theorem}\label{t:fourth-direction}
The nonempty open set of Theorem~\ref{t:central-entry}
can be chosen, still with Corollary~\ref{c:central-entry-killing},
so that on every central chain, throughout
\eqref{e:rank-three-region} at every sufficiently late
step, there are four independent local scalar coordinates
formed from the Weyl tensor and its first derivative.
In particular there is no spacetime Killing germ at
any point of these regions.

More precisely, use the local branch of
\[
     (\tr\cW^2,\det\cW)=(2q_\#^2(z_\#^2-1),q_\#^3z_\#)
\]
close to \eqref{e:rank-three-matrix}. The four
coordinates are
\begin{equation}\label{e:fourth-coordinates}
 \log|q_\#|,\quad \Re z_\#,\quad \Im z_\#,\quad
 B_\#=\tfrac12\log\frac{-\g^{-1}(\dd\log|q_\#|,\dd\log|q_\#|)}
                             {|q_\#|^2}.
\end{equation}
\end{theorem}

We take $\eta_0$ sufficiently small and fixed as in
Theorem~\ref{t:axis-slope}. All the estimates below
use the ordinary derivatives of the return theorem.
The main issue is to differentiate the action
\eqref{e:central-action} in a direction in which
the two large phases stay almost fixed.

\subsection{Motion of a minimum}

Write $\rho=\rho_*=1/20$, $L=\log(1/h)$. At entry
take $p=e^{-i\varphi}P_0/h$. The extra information
we use is
\begin{equation}\label{e:fourth-entry}
 \begin{gathered}
   \partial_\zeta p=(3h^{3/2}H_*+i\psi)x+O(h^{2-\rho}),
       \qquad |\partial_\zeta(c-|P_0|^2)|+|\partial_\zeta d|
         \le h^{9/2-\rho},\\
     |\psi|\le h^{3/2-\rho},\qquad 1/2\le |H_*|\le h^{-\rho}.
 \end{gathered}
\end{equation}
Here $H_*,\psi$ are real constants and the bounds
can be taken through three further label derivatives.
In the seed of Theorem~\ref{t:central-entry} take
$\Lambda'(0)=3$. For instance $\Lambda(z)=e^{3\sin z}$
works also in the analytic argument of
Corollary~\ref{c:central-entry-killing}, since the
test at $t=1$ there is unchanged. In
\eqref{e:central-entry-chart} the leading change of
$k_{11}$ is $3h^{3/2}y$ per unit $\zeta$. The
change of $y$ at fixed $x$ costs $O(h^{7/2})$
by differentiating the integral, since the $a$
derivatives of $\phi,N,C$ are $O(h)$ there.
Thus $H_*=1$, $\psi=0$ suffice, using
$y=h x+O(h^{3/2-1/100})$. The area rate bound follows
from the constraint estimate and $d=4D_3\log\phi$
with \eqref{e:central-conformal}. These estimates
have room for perturbation at fixed $h$, including
the analytic change with $t=O(h^6)$.
The same choice works in each initial box in
Theorems~\ref{t:central-closed} and~\ref{t:central-hole}.
Indeed the periodic tensor still has norm bounded
away from zero, the two approximations on the
closed manifold preserve any fixed finite order
accuracy on the boxes, and the connected sum
preserves them exactly.

At each subsequent entry use $P_1$ as in
\eqref{e:return-second}. Taylor expansion in the
chart there gives \eqref{e:fourth-entry} with
\begin{equation}\label{e:fourth-renew}
        \bar H_*=\tfrac13 E_2\log|\bar D_3P_1|(w_*)
\end{equation}
provided the lower bound on its modulus holds.
Indeed the linear term in $\partial_{\bar\zeta}P_1$
along $\bar x$ is
$\bar h^{5/2}\bar x E_2(ZP_1)$, and the constant
at $\bar x=\bar\eta=\bar\zeta=0$ is zero. The
other terms cost $O(\bar h^3 e^{C\nu\Pi})$.
For the second line, in unscaled labels the
errors $c-|P_1|^2,d$ cost $O(e^{-(1-C\nu)\Pi})$
with derivatives by \eqref{e:return-new-fields}
and the bracket formula. Each derivative in
$\bar\zeta$ supplies $\bar h^{3/2}e^{C\nu\Pi}$.
This reasoning uses only the jets and remainders
controlled after \eqref{e:return-second}. The
upper bounds follow with room by taking $\nu$
small. The estimates apply on the last fit at
entry as well, by Proposition~\ref{p:central-transport}
and the two straightenings there.

Use $(\xi_\infty,\eta,\zeta)$ on the final labels.
At the selected minimum parametrize the curve of
minima by $\eta$. Its tangent and parameter part
will be denoted by
\begin{equation}\label{e:fourth-tangent}
  D=\partial+\sigma\partial_{\xi_\infty},\qquad
  \partial=\partial_\eta+\gamma\partial_\zeta,\qquad
  \kappa_0=\frac{\gamma\sqrt h\,H_*}{L}.
\end{equation}
We claim that this parametrization is regular and
\begin{equation}\label{e:fourth-motion}
       \kappa_0=\eta/G(0)+o(1),\qquad |\sigma|\le C hL ,
\end{equation}
where $G$ is the sum of the two actions in
\eqref{e:shear-actions}.

To check this, at fixed $\lambda$ apply
\[
      \frac1{\sqrt h H_*}\partial_\zeta+
                         \frac{G(0)}{\eta L}\partial_\eta
\]
to the reading vector $R$ of \eqref{e:axis-reading},
using the sign change after \eqref{e:second-shear}.
The result is $o(1)$. Here are details of the
cancellation. For the first summand change the
integration variable infinitesimally by
$x\mapsto(1+2h\,\dd s)x$ and remove the constant
change in argument from $\psi$ by a target rotation.
The latter just rotates the imaginary parts, zero
at the pole. At fixed new variable, the variation
of the numerator times $\dd x/h^2$ in
\eqref{e:shear-generator} is then $-x\sigma_3\,\dd x$
up to $O(h^{1/2-2\rho})\dd x$, by \eqref{e:fourth-entry}.
The variation of $z$ is $O(h^{3/2-2\rho})$ by
\eqref{e:shear-z}, since $6h x^2$ in the rate
cancels the dilation. These estimates hold with
the first $x$ derivative. Fix the simple cut ends
as in \eqref{e:shear-reading}.

Split at $|x|=\sqrt{hL}$. The combined variation
on the middle interval is $o(1)$ in integral
norm. Outside, the diagonalizing angle and its
total variation are $o(1)$, also under this
derivative. The variation of each outward signed
diagonal phase is
\[
              -F_\pm(\lambda)+G(0)/2+o(1)=o(1).
\]
Indeed the second summand differentiates
$\eta^2/(2x)$ in the phase integral, giving
$G(0)g_\lambda(0)(L-\log L)/(2L)+o(1)$.
The integrated fourth order remainder and its
variation cost $O(1/L)$ as in the proof of
\eqref{e:shear-reading}. All partial phase variations
are bounded, so conjugation by the diagonal
propagator proves the assertion. Inverting the
phase differential at the zero as in
Theorem~\ref{t:central-projection} now gives
$\dd\eta/\dd\zeta=(G(0)/\eta+o(1))\sqrt h H_*/L$
and $\dd\lambda/\dd\zeta=o(h^{3/2}|H_*|)$.
Use the formula for $\lambda$ preceding
\eqref{e:axis-phase} together with the initial
graph equations to obtain \eqref{e:fourth-motion}.

\subsection{The derivative of the action}

Use the notation of Section~\ref{s:central-variation},
in particular its spectral units, and keep $x_c$
fixed in the initial normalization. We will prove
\begin{equation}\label{e:fourth-action}
       D u_\infty=
       \big(2\kappa_0\mathscr A+O(\eta_0^2)+o(1)\big)L/h .
\end{equation}
The constant in $O(\eta_0^2)$ is independent of
sufficiently small $\eta_0$. Terms tending to zero
may depend on this choice. We give the cancellation
at the cut ends explicitly. Estimation of the
two contributions there separately by absolute
values would cost more than $L/h$.

\smallskip\noindent\emph{Variation on the fixed graph.}
Use $\delta=\partial+v\partial_\xi$ with $v$ as
in \eqref{e:central-shift} for $\partial$.
Write $r=|x|+\sqrt h$, $\mu^2=x^2+h\eta^2$.
For the Ernst currents on this graph we have
\begin{equation}\label{e:fourth-current}
 \begin{aligned}
  |U|&=\frac2{h\mu}\big(1+O(h^{1-\rho}r+h^{3/2-\rho}/r)\big),\\
  \delta |U|&=\frac{2\eta(x^2-h\eta^2)}{\mu^5}
                 -\frac{2\kappa_0 L}{\mu}
                    +O(h^{1/2-3\rho}r^{-2}),\\
  |\delta U|&\le C h^{-1/2}r^{-2},\\
  |\delta R|&\le C h^{-2\rho}
       (h^{1/2}r^{-2}+hr^{-3}+h^{4/3}r^{-4}).
 \end{aligned}
\end{equation}
An $x$ derivative costs $C/r$.
For the verification, in labels
\[
 \begin{aligned}
  \partial p&=i\sqrt h+(3\kappa_0 hL+i\gamma\psi)x
                                  +O(h^{3/2-2\rho}),\\
  \partial g&=2h\eta+6\kappa_0 hL x^2
                                  +O(h^{3/2-2\rho}r),
            \qquad |\partial b|\le C h^{2-2\rho},
 \end{aligned}
\]
where $g,b$ are the area rates of
\eqref{e:central-current}. Here $g=|p|^2+O(h^{2-\rho})$,
and the derivative of this error is $O(h^{2-2\rho})$
by \eqref{e:fourth-entry}. Integrating the rates
and dividing by $\xi_x$ gives the shift of $x$
\[
         -2h(\eta x+\kappa_0 Lx^3)/\mu^2
                                      +O(h^{3/2-2\rho}).
\]
The remaining change of time costs
$O(h^{2-2\rho}(r+h^{1/3}))$ since
$|x_c|\le C h^{1/3}$. Use the two combinations
$gU-bR,gR-bU$ of \eqref{e:central-current}.
The first has norm $2|p|/h+O(h^{1-\rho})$,
the second is $O(h^{1-\rho})$. Their errors
after differentiation cost $O(h^{1/2-2\rho})$ by
\eqref{e:fourth-motion} and the triangularization
in \eqref{e:central-lax}. Thus in labels
\[
       \partial|U|=-2(\eta+3\kappa_0 L x^2)/\mu^3
                            +O(h^{1/2-3\rho}r^{-2}).
\]
Adding the shift gives the second line of
\eqref{e:fourth-current}, absorbing $hL/r^3$
in the error. For the time change use the bounds
on $\partial_\tau|U|,\partial_\tau U,\partial_\tau R$
in the proof of \eqref{e:central-current}. In the
last line this gives the term with $h^{4/3}$
as well as a contribution to the middle term.

\smallskip\noindent\emph{Moving the two traces.}
Use the two starting points $\pm b_0$ in
\eqref{e:central-move}, with
\[
       b_0=h^{2/9},\qquad l=b_0^3,\qquad
       \theta=\sqrt h/b_0 .
\]
Thus $b_0^5/h=o(1)$ and $\theta l^{-1/3}=o(1)$.
In the axes of \eqref{e:central-lax} write the
generator as
\[
       \ell J+\big(S(\mathbf p)+zS(\mathbf q)\big)/d(z)
\]
as in the proof of \eqref{e:action-cost}. Take the
signed eigenvalue $A=\sgn(x)|\mathbf p|$ for the
outer integrals $I_R,I_L$ and use
\eqref{e:central-scalar}, matching the phases at
zero as there. Let $\dot\phi$ be the variation of
the two raw phases by $\delta A$ on the fixed
graph, without varying the matching correction.
Thus on either side it is the imaginary part of
the corresponding integral of $\delta A/d(z)$.

The bounds \eqref{e:central-sign} and
\eqref{e:central-small} hold for this split.
In \eqref{e:central-comparison} truncate the
comparison function at $b_0$ as well. The same
proof applies since the density estimates there
hold on this shorter outer interval, including
the $O(h^{1/2-\rho})$ error in $\mathbf p$.
On the imaginary diameter all middle transfers
and inverses are bounded, their off-diagonal terms
are $O(\eta_0)+o(1)$, and \eqref{e:central-middle}
still holds. In fact on $\sqrt h\le |x|\le b_0$
use the rotations of \eqref{e:central-gauss}.
In the diagonal phase one can replace $z$ by
$w$ at integrated cost $O((b_0^3+h)b_0^2/h)=o(1)$.
The signed phases then cancel between the two
sides up to $o(1)$ by \eqref{e:central-lax}.
This cancellation applies also at $0^\pm$
so the matching correction is $O(\eta_0)+o(1)$.

We claim that the sum \eqref{e:central-differential}
for $k=0$ equals
\begin{equation}\label{e:fourth-split}
   \frac4\pi\int_{\RR}(\Re H)'\dot\phi\,\dd w
      +\frac{4\eta b_0}{h(b_0^2+h\eta^2)}
      +\big(O(\eta_0^2)+o(1)\big)L/h .
\end{equation}
We detail the error estimates since the first
two terms contain opposite contributions larger
than the variation in \eqref{e:fourth-action}.

Set $p_*=3/2$, $p_*'=3$. In \eqref{e:central-outer}
the spectral derivative bound becomes
$C h^{-1}l^{-1/6}$ by \eqref{e:central-root-weight}.
For $(b_o)_w$ and the difference between $(K_o)_w$
and its diagonal approximation the bound gains
$\theta$. Here the approximation is the derivative
of $\diag(e^{2i\phi},e^{-2i\phi})$ using the raw
phase. For the corresponding $\delta$ variations
the error is $O(\theta l^{-1/6})$ in $L^3$, with
diagonal variation $2i\dot\phi\,\sigma_3$ after
division by the diagonal jump. Also
\begin{equation}\label{e:fourth-phase-size}
 \|\dot\phi\|_3\le C l^{-1/6},\qquad
 \|\dot\phi\|_1+\|\dot\phi\|_{L^\infty(|w|\le1/2)}
                        \le C\eta_0 L+O_{\eta_0}(1).
\end{equation}

Indeed the outer rotation and its total variation
are $O(\theta)$. In $u$ of the proof of
\eqref{e:central-root-weight}, its first two
derivatives cost $C\theta(u+l)^{-j}$, $j=1,2$.
The terms $\ell,\mathbf q$ cost $C h^{1-\rho}$
before changing variable, with an $x$ derivative
costing $C/r$. Hence in the proof with the moving
root the non-diagonal errors in the generator cost
$O(\theta)$ in integral norm, and their spectral
derivatives at most $\theta$ times the right side
of \eqref{e:central-root-weight}. For the rotation
term, differentiating the change of variable at
the root, including a stopped endpoint, costs
$C\theta/(l+|D'|)$ with $D'$ the signed distance
from the starting cut end. This too satisfies
that bound. In variation of constants the derivative
of a diagonal propagator multiplies an error already
of size $O(\theta)$, giving the stated gain.

For $\delta$, use \eqref{e:fourth-current}. The
rotational part of $\delta\mathbf p$ gives the
commutator in the proof of
\eqref{e:central-rotation-bound}, with angle and
total variation $O(\theta)$. The remainder from
$\delta\mathbf q,\delta\ell$ and their rotations
costs at most $C h^{1/2-3\rho}/r$ in coefficients.
In the diagonal variation use
\[
             |\delta A|\le C\eta_0(1/r+Lr)
                                     +C_{\eta_0} h^{1/2-3\rho}
\]
on the outer interval, by
$2\mathbf p=U\xi_x/t+R\tau_x$ up to constant
rotation. Integrating as in
\eqref{e:central-rotation-bound} gives
\eqref{e:fourth-phase-size}, also with absolute
values inside the integral. This proves the
variation bounds by the same insertion argument.
On the imaginary diameter and circle
$|\delta b_o|\le C\theta(1+L)$ by this proof,
and $|(b_o)_w|\le C\theta/(h(1+|w|)^2)$ as
in \eqref{e:central-outer-side}.

For $Z_0$ of \eqref{e:central-log} these estimates
give
\begin{equation}\label{e:fourth-factor}
        \|(1+|w|)Z_0\|_{p_*}
                             \le (C\eta_0+o(1))/h .
\end{equation}
Indeed the real jump derivative has $L^{p_*}$ norm
$O(1+\theta h^{-1}l^{-1/6})$, by cancellation of
the scalar phase in the diagonal and the factor
$O(\theta)$ in the off-diagonal. The matching
cutoff contributes only a bounded diagonal
derivative. On the imaginary diameter the scalar
conjugation differentiates at cost
$C(\eta_0+o(1))|H_w|$. There
$|H_w|\le C(1+|\log|w||)/h$ near zero by the
local Lipschitz bound and $C/(h(1+|w|)^2)$ away
from zero. A middle transfer costs
$C b_0^2/(h(1+|w|)^2)$ on differentiation.
The large circle costs $O(h^{-2/3})$ in the
weighted norm. Now use the same Cauchy equations
for $Z_0,w Z_0$ and absorption as in
\eqref{e:central-log}. On $1/2\le|w|\le2$ real,
$Z_0$ is the sum of a function bounded by
$(C\eta_0+o(1))/h$ and one of $L^{p_*}$ norm
$O(\theta h^{-1}l^{-1/6})$. For this split take
the Cauchy projection of the jump difference on
the real rays $|w|\ge1/4$ separately. There the
jump differs from the identity by $O(\theta)$.
The rest follows by separation and
\eqref{e:fourth-factor}.

In \eqref{e:central-trace-split} the first term,
moved to the diameter and circle, pairs $\delta b_o$
with $Z$, of $L^1$ norm $O(1/h)$ there by
\eqref{e:fourth-factor} and the multipliers.
The second costs $O(\theta h^{-1}l^{-1/3})$.
In the last term use the two triangular expressions
after \eqref{e:central-trace-split}. The pairing of
$H_w\sigma_3$ with $2i\dot\phi\,\sigma_3$ gives the
integral in \eqref{e:fourth-split}. The terms with
$(b_o)_w$ or the variation errors cost
$O(\theta h^{-1}l^{-1/3})$ by the same cancellation
of the scalar multipliers as there. For the pairing
of $Z_0$ with $\dot\phi$ use
\eqref{e:fourth-phase-size} and the preceding split
near the outer ends. It costs at most
$(C\eta_0^2+o(1))L/h$.

It remains to move from $\pm b_0$ to $x_c$.
By \eqref{e:central-move} the residue terms added
to the outer integrals are twice the integrals of
the residues displayed after \eqref{e:central-movement}
from $x_c$ to $\pm b_0$. Indeed the two indentations
of a pole with the same residue give $2\pi i$
times that residue in the bank difference.
By \eqref{e:fourth-current} their sum is
\[
      -\frac{2\eta}h\int_{-b_0}^{b_0}
            \frac{x^2-h\eta^2}{(x^2+h\eta^2)^2}\,\dd x
         +o(1/h)=\frac{4\eta b_0}{h(b_0^2+h\eta^2)}+o(1/h).
\]
For instance the term with $\kappa_0$ costs
$O(b_0 L/h)$ and that with $U\cdot\delta R$
costs $O(h^{-2\rho}(h^{-1/2} L+h^{-2/3}))$
after integration. In the leading term one
can replace $a_\epsilon$ there by $\mu^2$ with
relative error $O(h^{1-\rho})$.

The two imaginary integrals have opposite
orientations and so combine into an integral over
the full $x$ interval $[-b_0,b_0]$. Throughout it
\[
        \|Z-H_w\sigma_3\|_{L^1(i\RR\ {\rm in\ the\ disk})}
                                  \le (C\eta_0+o(1))/h
\]
by \eqref{e:fourth-factor} and the bounds for the
middle transfers, whose conjugations change
$\sigma_3$ by $O(\eta_0)+o(1)$. Again remove the
rotational part of $\delta\mathbf p$ by a
commutator. Its angle and total variation now
cost $O_{\eta_0}(1)$ and its contribution is
$O_{\eta_0}(1/h)$ by integration by parts, since
\[
      \tr(Z[J,\cA])=\partial_x\tr(ZJ)
\]
by $Z_x=[\cA,Z]-\cA_w$ and symmetry of $\cA_w$.
The remaining variation on this diameter is
\[
       \one_{\{|x|\ge\sqrt h\}}\frac{\eta}{x d(w)}\sigma_3
                 +O_{L^1_x L^\infty_w,\eta_0}(1).
\]
In fact on $|x|\ge\sqrt h$ the error in the
direction of the signed axis is $O(\sqrt h/r+
h^{1-\rho}r)$, the scale term integrates to
$O(b_0^2 L)$, and replacing $z$ by $w$ costs
$O((b_0^3+h)L)$. Use \eqref{e:fourth-current}
directly on $|x|<\sqrt h$. The displayed odd
part pairs to zero with $H_w\sigma_3$ and costs
$(O(\eta_0^2)+o(1))L/h$ against the remainder.
On the circle the $L^1$ norm of $Z$ is
$O(h^{-1/3})$ by the weighted estimate, and
the direct integral of $|\delta\cA|$ in $x$ is
bounded by \eqref{e:fourth-current}. This proves
\eqref{e:fourth-split}.

\smallskip\noindent\emph{An Abel integral at each end.}
Use the even comparison with $u=x^3/3+h\eta^2 x$
on the right and $u_b=u(b_0)$. Write
\[
  f(u)=1/(h\mu),\qquad
  j(u)=\eta(x^2-h\eta^2)/\mu^5,\qquad
  \mathcal P f(w)=
     -\int_{u_b}^{1-|w|}\frac{f(u)\,\dd u}{\sqrt{1-(u+|w|)^2}},
\]
using zero for an empty interval. Put
$\phi_0=\mathcal P f$, $H_0=H_{\phi_0}$.
In the integral in \eqref{e:fourth-split} we may
replace $\phi,\dot\phi$ respectively by
\begin{equation}\label{e:fourth-even}
                \phi_0,\qquad -\kappa_0 h L\phi_0+\mathcal P j
\end{equation}
at cost $o(1/h)$.

Here the two factors in the pairing must be
translated together at each end. On the positive
side set $u=1-t(x)+\xi(x)-s_+$ with $s_+$ chosen
to give $u_b$ at $b_0$. Thus $s_+=O(h)$.
The spectral argument is now $w+s_+$. Reflect
on the other side, obtaining $|w|+s_-$.
Continue each half integral smoothly through
zero before the translation.
By \eqref{e:central-graph} the change from
$x^3/3+h\eta^2x$ in this substitution is $O(h)$
with first two $x$ derivatives. Hence on $x\ge b_0$
the relative change of $x$ and its inverse
Jacobian is $O(h/l)$, also under $u\partial_u$.
With the last square root removed as in
\eqref{e:central-comparison}, the error in the
first density of \eqref{e:fourth-even} is bounded
by $C h^{1/3} f$, also after $u\partial_u$ or
a spectral derivative of the smooth weight.
For the second the error is at most
$C h^{1/3}(1/u+L/\mu)$ by \eqref{e:fourth-current}.
Indeed $u'=t(\xi_x/t+\tau_x)$ on the right, so
the two densities before the smooth factor are
$|U|/2,\delta |U|/2$ up to the errors from
$\tau_x,R$ and $t-1$ in those estimates.
It follows from \eqref{e:central-root-weight} and
\eqref{e:central-rotation-bound} that in the
translated variables the errors in $\phi'$ and
$\dot\phi$ have norms at most
$C h^{1/3} h^{-1}l^{-1/6}$ in $L^{3/2}$ and
$C h^{1/3}l^{-1/6}$ in $L^3$, respectively.
This costs $o(1/h)$ in the pairing. For the
translation itself, the same-side Cauchy kernel is
unchanged. The changes of integration limits at
zero cost $O(L^2)$, since there the two functions
are bounded by $C/h,CL$ with the same bounds
on first derivatives, and the one-sided principal
value costs at most an extra logarithm. For
opposite sides use the kernel $1/(v+w)$ in
positive distances to zero. A change $O(h)$ in
its denominator on $v+w\ge C h$ costs
$O(h/(v+w)^2)$, hence the same integral bound.
On the remaining triangle use integrability of
$1/(v+w)$ before and after translation. These
estimates use also $\|\phi'\|_1\le C/h$ by
\eqref{e:action-sobolev} or the pointwise
root bound. This proves the replacement.

The scale term in \eqref{e:fourth-even} contributes
$(4\kappa_0\mathscr A+o(1))L/h$ by the diagonal
calculation of Theorem~\ref{t:central-action}, since
$h\phi_0\to-F_0$ in $H^{1/2}$ by the same proof.
For the other term we use, for $u_b<u<1/8$,
\begin{equation}\label{e:fourth-abel}
  \int_0^{1-u}\frac{(\Re H_0)'(w)\,\dd w}{\sqrt{1-(w+u)^2}}
                        =\tfrac{\pi}2 f(u)+O(u/h).
\end{equation}
Indeed pair the odd density $\phi_0'$ with the
kernel on the left. For $v>0$, by the Cauchy
integral of the arcsine law on $[-1,1]$, the
resulting kernel is
\[
 \frac{\one_{\{v+u>1\}}}{\sqrt{(v+u)^2-1}}
  +\frac1\pi\left(
   \int_u^1\frac{\dd x}{(v+x-u)\sqrt{1-x^2}}
    -\int_{-1}^u\frac{\dd x}{(v+u-x)\sqrt{1-x^2}}
               \right).
\]
The identity follows also by $x=\cos\theta$
and the half-angle substitution. Principal value
interchange is valid by localization, since the
two inverse square root singularities at $1-u$
and $1-u_b$ are distinct. Near either singularity
the other function is smooth, and the separated
pieces use a bounded kernel. The parentheses are
$O(u(1+|\log v|))$ for $0<v<1$, by keeping
$x-u$ fixed near zero and $x$ fixed near the ends.
This gives $O(u/h)$ after integration.
For the first kernel put $k_\pm(s)=(2s\pm s^2)^{-1/2}$
on $0<s<1/8$. In $s=1-v$ the density
$\phi_0'(v)$ is the derivative of $f*k_-$,
extending $f$ by zero below $u_b$. The convolution
$k_-*k_+$ is smooth from the right at zero, with
value $\pi/2$ and derivative $O(s)$, by rescaling
the interval to $[0,1]$ and using symmetry.
Differentiating $f*(k_-*k_+)$ proves
\eqref{e:fourth-abel}.

For $u\ge1/8$ the pairing with $j$ costs $O(1/h)$
by integrating in $u$ first in absolute value and
using \eqref{e:action-sobolev} with $1<p<6/5$.
Thus the $\mathcal P j$ contribution from the
two sides together is
\[
   -4\int_{u_b}^{1/8} f j\,\dd u+O(1/h)
       =-\frac{4\eta b_0}{h(b_0^2+h\eta^2)}+O(1/h),
\]
since $(x^2-h\eta^2)/\mu^4=-(x/\mu^2)'$.
This cancels the residue in \eqref{e:fourth-split}.
Finally $u_\xi$ tends to zero at the pole, and
at entry $|v u_\xi|\le C h r|U||R|=O(h^{-1/2-\rho})$
at $x_c$. Also $\partial u(0)=O(h^{-1/2}L)$ by
Theorem~\ref{t:angular-transfer}. Undo the translation
and divide the determinant variation by two as in
\eqref{e:central-action}. This proves
\eqref{e:fourth-action}.

\subsection{Height and inclination along the curve}

Two smaller variations have to be controlled. In
the notation of Theorems~\ref{t:central-height} and
\ref{t:axis-slope}, write $\widehat P_\infty$ for
the limiting Ernst height on the curve of poles,
and $b$ for the longitudinal coefficient in
\eqref{e:axis-slope-variation}. We show
\begin{equation}\label{e:fourth-lower-orders}
         D\widehat P_\infty=o(1/h),\qquad
                        Db=O(h^{-49/20}).
\end{equation}

\smallskip\noindent\emph{Height.}
Here move the initial point $x_c$ over the moving
pole, normalizing its area and longitudinal coordinate
to $1,0$. Use the same triangular axes on the graph
and a dot for this variation along $D$. The two
ends of the full jump then stay fixed. The graph
equations and \eqref{e:fourth-motion} give
\[
       |\dot x_c|\le C h L/r(x_c)^2,\qquad
       |\dot \xi|\le C hL,\qquad |\dot t|\le C h^{2-2\rho}L .
\]
At fixed $x$ the entry estimates give
$|\dot{\mathbf p}|\le C h^{-1/2}$ and
$|\dot{\mathbf q}|+|\dot\ell|\le C h^{1/2-2\rho}$.
The contribution from varying the lower endpoint
in a middle transfer near $w=0$ costs $C L/\sqrt h$.

Use the original split at $\pm\sqrt h$ of
\eqref{e:central-small}, freezing $H$. For the
transformed jump $J_0$ we have
\begin{equation}\label{e:fourth-height-bound}
   \big\||w|^{-1/3}\dot J_0\big\|_{3/2}
      +\big\||w|^{-1/3}Y_0^{-1}\dot Y_0\big\|_{3/2}
                                     \le C h^{-1/2} L .
\end{equation}
For the first term, near the outer ends of the
real cuts use $u$ from the proof of
\eqref{e:central-root-weight}. The motion of the
starting cut end costs $C hL$ times that bound,
of $L^{3/2}$ norm $O(h^{-1/4}L)$. The other
coefficient insertions at fixed $u$ have the
bound
\[
        C h^{-1/2}\int_0^{C_0}
             (u+h^{3/2})^{-2/3}|u-D'|^{-1/2}\,\dd u
\]
up to a bounded addition, where $D'$ is again
distance with sign from that end. Indeed
$|\dot u|\le C h L |x|$ at fixed $x$, and more
precisely $|\dot u_x|\le C(h+h L x^2)$ there
by the formula for $\partial g$ above. Thus
the shift at fixed $u$ is $O(h/|x|+h L |x|)$
and its $x$ derivative costs another $C/|x|$.
The displayed bound costs $C h^{-1/2}$ in
$L^{3/2}$ by integration first in $D'$.
Near zero the roots stay simple away from the
middle and the divided transfers cost $C h^{-1/2}L$
under variation, by fixing the roots. On the
diameter and circle the bound for $|w|\ge1$ is
$C(h^{-1/2}L/|w|+h^{1/2-2\rho})$ by direct
integration. These estimates give the first term
as in \eqref{e:central-jump-norms}.

The Cauchy projections are bounded in this
weighted norm. On neighbouring dyadic annuli
use the ordinary bound and on separated annuli
the kernel bounded by the inverse of the larger
radius. The norm between two such annuli gains
the cube root of the radius ratio, which is
summable. Hence the second term follows by
absorption in the equation for $Y_0^{-1}\dot Y_0$.
For the Cauchy formula the full normalized factor
is differentiable by \eqref{e:small-angle-factor}
with fixed ends and zero power along the curve.
Only the auxiliary factors have moving ends,
of at most inverse square root order on differentiation.

Put $l_h=h/L$. On $|w|\le l_h/4$ the area average
of $|Y_0^{-1}\dot Y_0|$ is at most
$C l_h^{-1/3} h^{-1/2} L$. Indeed the averaged
Cauchy kernel costs $C/(l_h+|w|)$ on the contour,
and use \eqref{e:fourth-height-bound}. The factors
and inverse factors relating $Y_0$ to $\Gamma$
are bounded there by the proof of
\eqref{e:height-local}, with derivatives
$O(h^{-1/2}L)$ under the variation. Thus by
\eqref{e:height-local} the same average bound
holds for $\dot\Gamma$. To pass to $B$ of
\eqref{e:small-angle-holder}, remove the local
jump in $w/l_h$ as in that proof. Its variation
after removal of the common value at zero costs
$C h^{-1/2}L$ in $C^{3/4}$ on this scale.
Indeed the jump derivative on each side has
this bound and its first spectral derivative
costs a further $C/h$, by one further insertion
with the cut ends fixed as in \eqref{e:height-local}.
The constant unitary factor can be taken in a
smooth local section of $C\mapsto C^tC$.
Differentiating the small jump factorization
and using the interior mean value bound for
the remaining analytic matrix gives
\[
                 |\dot B|\le C l_h^{-1/3}h^{-1/2} L=o(1/h).
\]
By \eqref{e:small-angle-time} at zero power the
limiting triangular coframe relative to the
entering one has Gram matrix $B^{-t}B^{-1}$.
The initial coframe change from moving $x_c$
costs only $O(h^{1-\rho}|\dot x_c|)$ by the
spatial Ernst generator on the graph.
This proves the height assertion.

\smallskip\noindent\emph{Inclination.}
Return to the fixed initial normalization of
\eqref{e:central-variation}. For the mixed coefficient
with $i=\eta,\zeta$ we need
\begin{equation}\label{e:fourth-mixed}
        |\partial(C_{i,\infty}-C_i(0))|
                                     \le C h^{-49/20}.
\end{equation}
In that proof keep the inner variation
$\delta_i=\partial_i+v_i\partial_\xi$ translated
as in \eqref{e:central-shift}, freezing $v_i$ at
the point of evaluation. Differentiate the weighted
trace $k=1$ once by $\partial$. We specify the
powers in this argument, allowing factors $C L^C$.

The insertion of $\partial$ on the fixed graph
obeys the first ordinary derivative estimates of
\eqref{e:central-higher}, including the cost
$h^{-11/12}$ on spectral derivatives. A single
insertion of $\partial\delta_i$ costs at most
$h^{-13/12}$. Indeed the shift of $x$ for $\partial$
is bounded by $C h^{5/6}L/r$ without translation
and the time displacement by $C h^{2-2\rho}L$.
In labels the shear in $s$ units costs
$C h^{-1/2}L$ after $\partial$ or
$\partial\partial_i$ by \eqref{e:fourth-entry}.
For the area rates the corresponding bounds are
$C h L,C h^{2-2\rho}L$ for $g,b$. Hence as in
\eqref{e:central-current} the bounds for the
variations of $U,R$ with $j=1,2$ are
\[
        h^{-1/2-j/6}r^{-2},\qquad
        h^{-j/6}\big(h^{1/2-2\rho}r^{-2}
                             +h^{1-2\rho}r^{-4}\big).
\]
Here the extra shift costs at most $h^{-1/6}$
as there, using $h^{2-2\rho}/(hr)\le C$.
The second bound is smaller than the first
and has the same derivative weights. This gives
the stated insertions by the integral following
\eqref{e:central-higher} and on the other arcs
by \eqref{e:central-far}, with $2\rho$ in place
of $\rho$ in its last term.

In particular $\partial$ costs at most an extra
$h^{-11/12}$ on the $h^{-1/4}$ bounds for
$\delta_i K_o,\delta_i b_o$ in $L^3$.
For two insertions first remove the commutator
for $\delta_i$ as in \eqref{e:central-rotation-bound},
keeping its angle function fixed under $\partial$.
Differentiating the remainder then uses only the
single mixed insertion and the commutator with
$\partial\cA$, both within $h^{-1/4-11/12}$.
Differentiating a divided propagator costs
$h^{-11/12}$ times the original absolute estimate
after the rotation. The same argument works on
the diameter and circle, using the direct bounds
of \eqref{e:central-far} at large radii.
Consequently the differentiated
\eqref{e:central-trace-split} costs
$h^{-3/2-11/12}$ with weight $w$, using
\eqref{e:central-log}. In moving the trace
the same bound follows from
\eqref{e:central-side} and the estimates after it
with the inner insertion still $\delta_i$.
In fact the differentiated side integral costs
at most $h^{-5/4-11/12-1/6}+h^{-5/4-1/6-2/6}$,
and the residue at most $h^{-3/2-1/3}L$.

To undo the translation use $C=u_\tau$ for
$\partial_\xi$ as at the end of
Section~\ref{s:central-variation}. Its limit has
zero derivative at the pole since $v^2$ does.
The correction at entry, including the coframe
term in \eqref{e:small-angle-mixed}, costs at most
\[
     C h r\big((|U|+|R|)(|\partial U|+|\partial R|)
              +|\partial M||R|+|M|\,|\partial R|\big)
\]
at $x_c$, using $|v_i|\le C h r$. This is within
\eqref{e:fourth-mixed} even with
$|\partial M|\le C h^{-2}$ by the calculation
following \eqref{e:central-log}. Since
$3/2+11/12<49/20$, the logarithms are absorbed.
This proves \eqref{e:fourth-mixed}.

Apply \eqref{e:angular-integral} as in the proof
of \eqref{e:axis-slope-variation}. The term $C_B/d_2$
now has the improved derivative bound, including
the derivatives of the frame which cost
$O(h^{-1/2} L)$ on coefficients of size one.
The terms with $J_B/d_2,f m/d_2$ cost at most
$C h^{-2-\rho}L$ under $\partial$ by
\eqref{e:angular-input} and \eqref{e:central-variation},
using the first derivative estimate on $M$ after
\eqref{e:central-log}. The other terms obey the
same bound by $|d_1/d_2|\le h^{3-2\rho}$ for
$L_A,C_A,g$ and the bounds there for $J_A$.
The longitudinal derivative is already in
\eqref{e:axis-slope-variation}. This gives the
second assertion of \eqref{e:fourth-lower-orders}.

\subsection{Persistence and measurement}

Return to $w=(\xi_\infty,y)$ and the minimum
$w_*$ as in Theorem~\ref{t:rank-three}. In
\eqref{e:axis-slope-variation} use
$Y=b\partial_{\xi_\infty}+Y^y\partial_y$.
Then
\begin{equation}\label{e:fourth-shear}
    |D\log|YP_1||+|D\log|\partial_{\xi_\infty}P_1||
                                             =o(1/h).
\end{equation}
Indeed in \eqref{e:axis-phase} one has
$|D R_\xi|\le C h^{-3/2}L$ and
$|D R_y|\le C h^{-1}L$. In the proof there,
the numerator of \eqref{e:shear-generator}
divided by $h^2$ costs $C h^{-1/2} L$ under
$\partial$, also after one ordinary parameter
derivative, by \eqref{e:fourth-entry}. The
derivative of the weight with the end fixed
costs $C h L$, using \eqref{e:fourth-motion}.
This gives the estimates by differentiating
the transfers. Now $|YR|\asymp |b|/h$,
$|b|\gtrsim h^{-3/2}$,
$|Db|/|b|=O(h^{-19/20})$ by
\eqref{e:fourth-lower-orders}, and
$|D Y^y|\le C h^{-1/2}L$. Use the Hessian
comparison after \eqref{e:axis-phase} and its
derivative along $D$. In this differentiation
$DR=0$ and $DP_1$ is exponentially small by
\eqref{e:return-differential} applied on $D,D$.
Thus the squared norms and their $D$ derivatives
agree up to the same constant factor and
exponentially small errors. This gives
\eqref{e:fourth-shear}.

Choosing $E_2$ of \eqref{e:fourth-renew} as in
the return, its $\zeta$ component has modulus
comparable to one, by \eqref{e:fourth-motion}
and the bounded label changes in
Theorem~\ref{t:axis-slope}. In these coordinates
$E_2=E_2^\zeta D/\gamma$ up to an exponentially
small difference by \eqref{e:return-differential}.
Consequently \eqref{e:angular-output},
\eqref{e:fourth-action} and \eqref{e:fourth-shear}
give
\begin{equation}\label{e:fourth-gain}
   \bar H_*=\frac{E_2^\zeta}{3}
     \big(2\mathscr A+O(\eta_0)+o(1)\big)\frac{H_*}{\sqrt h}.
\end{equation}
The label error is harmless here since the
logarithmic derivatives of $|\bar D_3P_1|$ cost
at most $e^{C\nu\Pi}$ by the return estimates.
By positivity of $\mathscr A$ this proves the
missing lower bound in \eqref{e:fourth-entry},
closing the induction for every choice of the
successive minima.

\begin{proof}[Proof of Theorem~\ref{t:fourth-direction}]
On \eqref{e:rank-three-region} use $P_1(w),\zeta$
as spatial coordinates and put
$E=\partial_\zeta|_{P_1}$. This is possible by
\eqref{e:rank-three-slope} and the label bounds
of the return. The derivatives of this change
and its inverse through the fixed low orders cost
at most $e^{C\nu\Pi}$. At $w_*$ the vector $E$
agrees with $D/\gamma$ up to exponentially small
errors. In the formulas preceding
\eqref{e:rank-three-slope} now use
$a(w)=\partial_{\xi_\infty}P_1(w)$ in $q,z$.

Write $O_*$ for bounds through two derivatives
in $\partial_v,t_a\partial_w$, also with one
additional $E$. Then for some $\ep>0$
\begin{equation}\label{e:fourth-read}
 \begin{gathered}
    q_\#/q=1+O_*(\bar h^\ep),\qquad
    z_\#=z+O_*(\bar h^\ep),\\
    B_\#=\log(N_{\rm area}/t_a)-\log|a(w)|
                                      +O_1'(\bar h^\ep),
 \end{gathered}
\end{equation}
where $O_1'$ retains one derivative in
$\partial_v,t_a\partial_w,E$. We give details
for this refinement. In these errors $\ep$ can
be taken fixed before choosing $\nu$ small. Indeed
\[
  t_a+\bar h/t_a+e^{-2v}/t_a+e^{-\Pi}/t_a
                                        =O(\bar h^{1/10})
\]
by \eqref{e:rank-three-region} and $\tau_*\le\cB/20$.
We allow factors $e^{C\nu\Pi}$ in these bounds.
We keep $t_a$ and $\widehat c/g_*$ in the leading
terms, using $\chi=o(1)$ only in bounded factors
and $\Pi\chi=o(1)$ in integrations.
In the integration of $U$ in
\eqref{e:rank-three-matrix}, $E$ kills the
terminal value $-2\overline{P_1(w)}$.
The other terms are quadratic in $U$ or contain
the decaying spatial current with its optical
derivative, as in the proof of that equation.
Thus the bounds for
$U+2\overline{P_1(w)}$ and
$U_\xi+2\overline{a(w)}$ there hold with the
additional derivatives. More explicitly, from
the time of evaluation to $20\Pi$ the size of
$U$ is at most $C t_a e^{C\nu\Pi}$, using $t_a$
at evaluation. The equation for $EU$ has a
linear coefficient of this size and source
$O((t_a^2+e^{-2v})e^{C\nu\Pi})$, since
$E$ has time independent coefficients and
$R=O(e^{-v+C\nu\Pi})$ through four ordinary
derivatives by the proof of \eqref{e:grazing-currents}.
Integration gives the latter bound for $EU$.
On taking further ordinary label derivatives
one loses at most one small factor $t_a$ per
derivative in the quadratic term. The change
to fixed $\tau$ uses the same bounds since
$\xi-\xi_\infty=O((1+\Pi)^C t_a^2)$ with label
derivatives. This proves the asserted precision
in \eqref{e:rank-three-matrix}, using
\eqref{e:amplitude-weyl} and \eqref{e:return-flat-gap}.
The uniformly invertible complex differential
therefore gives the first two estimates in
\eqref{e:fourth-read}.

For the last estimate use the lapse in
Proposition~\ref{p:grazing-clock}. With $u$ and
$\widehat P$ of the fit in the normalization of
Theorem~\ref{t:angular-transfer},
\begin{equation}\label{e:fourth-lapse}
   \log(N_{\rm area}/t_a)=
        \mathrm{const}+u+\widehat P/2+O_*(\bar h^\ep).
\end{equation}
The constant restores the entering time units.
Indeed \eqref{e:angular-early} and its continuation
to $s_*$ compare the logarithms of the two lapses
with their label derivatives. Integrate the trace
difference in \eqref{e:return-flat-gap} from there.
The formula now follows from the fitted metric
preceding \eqref{e:angular-vectors}.
The $v$ derivative of the right side is
$O_1'(\bar h^\ep)$ by the current bounds just
proved. Thus
\[
     \partial_v\log|q_\#|=\widehat c/g_*+O_1'(\bar h^\ep),
     \qquad t_a\partial_w\log|q_\#|=O_1'(\bar h^\ep).
\]
In $v$ units the optical rows cost at most
$C t_a e^{C\nu\Pi}$ with the same differentiation
by \eqref{e:return-damped} and the area equations.
Since $\widehat d=O(t_a e^{C\nu\Pi})$, the negative
squared norm of this differential is
$N_{\rm area}^{-2}(1+O_1'(\bar h^\ep))$.
This proves \eqref{e:fourth-read}.

Finally at $w_*$ we may replace $u,\widehat P$
in \eqref{e:fourth-lapse} by their limiting
values through the $E$ derivative. Indeed the
spatial displacement from $\xi_\infty$ costs
$O((1+\Pi)^C t_a^2)$ also upon differentiation,
and on the curve of poles the power in
\eqref{e:small-angle-time} is identically zero.
The time errors there cost $e^{C/h}t_a^{2/3}$
through this derivative. The resulting estimate
extends throughout \eqref{e:rank-three-region}
by the unscaled second derivative bounds and
$|w-w_*|=O(t_a)$. We conclude from
\eqref{e:fourth-action}, \eqref{e:fourth-lower-orders}
and \eqref{e:fourth-shear} that
\[
       E B_\#=
         (2\mathscr A+O(\eta_0)+o(1))H_*/\sqrt h,\qquad
       (\partial_v,t_a\partial_w)B_\#=O(\bar h^\ep).
\]
In the other three rows the $E$ derivative costs
at most $e^{C\nu\Pi}$. The first three columns
in the proof of Theorem~\ref{t:rank-three} still
have determinant of magnitude $\asymp hL$ in
these rows. Hence the full differential in
\eqref{e:fourth-coordinates} is nonsingular.
This proves the theorem.
\end{proof}

\subsection{Distinguishing events without an orientation}

The fourth coordinate separates points along the
curve of reversals. A direction of principal
curvature of a spacelike level also detects the
inclination of the next axis. This resolves the
ambiguity of complex conjugation.

\begin{corollary}\label{c:fourth-separation}
In Theorem~\ref{t:fourth-direction} fix any one
central chain. On the union of its sufficiently
late regions \eqref{e:rank-three-region}, the
Weyl tensor and its first two covariant derivatives
distinguish every pair of points, even under
arbitrary linear isometries of their tangent
spaces. Their common stabilizer is trivial.
In particular the only local isometry germs
between points of this union are identity germs.
\end{corollary}

\begin{proof}
Write $Q=\log|q_\#|$, $A_2=\tr\cW^2$ and
$A_3=\det\cW$. A matching of the tensors matches
these last two scalars through two covariant
derivatives, with conjugation for a reversal
of orientation. By \eqref{e:rank-three-lapse}
and the discriminant calculation there,
$\log\mathfrak D=2\cB+T'+O(L)$. Thus different
steps are separated by \eqref{e:axis-action}.

\smallskip\noindent\emph{Matching the branches.}
In one product let primes indicate the other
point, conjugating the primed readings, $q_\#'$
and $z_\#'$ if required. We claim that
\begin{equation}\label{e:fourth-sign}
       q_\#'=\sigma q_\#,\qquad z_\#'=\sigma z_\#,
                     \qquad \sigma\in\{1,-1\},
\end{equation}
including the differentials and Hessians.
Indeed in any sequence of matches the modulus
of $q_\#'/q_\#$ is bounded above and below by
the discriminant. Pass to limits $c,r,r'$ of
the ratio and the two real positions. Then
$c^6>0$ by the same discriminant. If $r^2\ne1$
the quadratic trace makes $c^2$ real. If $r^2=1$
then $(r')^2=1$, and we use the complex bilinear
contraction
\[
       \frac{\g^{-1}(\dd A_2,\dd A_3)}{A_3}
            =\frac{q_\#^2}{N_v^2}\big(20-32r^2+o(1)\big).
\]
Indeed in the $v$ and longitudinal optical
directions the two differentials divided by
$q_\#^2,q_\#^3$ have rows
$(4(2r^2-1),4r)$ and $(4r,1)$ up to $o(1)$ by
\eqref{e:rank-three-matrix} and its proof.
The transverse components tend to zero. Thus
$c^2$ is again real, hence positive in both cases.
The two traces now give
\[
         r=c^3 r',\qquad r^2-1=c^2((r')^2-1),
\]
so $c^2=1$. Uniform local inversion as in
Theorem~\ref{t:rank-three} gives \eqref{e:fourth-sign}
for all sufficiently late matches. In the
oriented case $\sigma=1$, since $q_\#/|q_\#|$
varies by $o(1)$ throughout the product by
\eqref{e:fourth-read} and the bounds on $a(w)$.

\smallskip\noindent\emph{The principal direction.}
On the tangent space to a level of $Q$ take
a unit eigenvector $U_0$ of the restricted
Hessian of $Q$ for its eigenvalue of largest
modulus, using the induced metric. We show
that this line is simple and
\begin{equation}\label{e:fourth-principal}
             (U_0\Re z_\#)(U_0\Im z_\#)
\end{equation}
has one strict sign throughout the product.
By \eqref{e:fourth-sign} this excludes a reversal.

Use the harmonic normal $n$ and moving axes
$A,\xi,B$ of Proposition~\ref{p:return-plane}.
Put $X_i=N_v e_i$ and $s_1=\bar h^{3+\ep}/t_a$,
decreasing $\ep>0$ as needed. We have
\[
   X_\xi Q=o(1),\qquad X_A Q,\ X_B Q=O(s_1)
\]
also with one derivative in $\partial_v,X_i$.
In fact $t_a\partial_w Q=O(\bar h^\ep)$ with
these derivatives by \eqref{e:fourth-read} and
its proof. The two transverse rows and their
derivatives cost $\bar h^3 e^{C\nu\Pi}$ by
\eqref{e:affine-transfer}, \eqref{e:return-damped}
and the row equations.
Also $\partial_v Q=1+o(1)$.

Consequently the spatial block of
$N_v^2\nabla^2 Q$ is $\diag(0,0,1)+o(1)$,
and its mixed entries between $A,B$ and
$n,\xi$ are $O(s_1)$. For the spatial entries use
\[
   X_i X_j Q-A_i X_j Q-\Gamma_{ijk}X_k Q
                                      -k_{ij}\partial_v Q
\]
in the notation of \eqref{e:fields} and \eqref{e:R}.
For $i=A,B$ the entries $k_{i\xi},A_i$ and
$\Gamma_{\xi i\xi}$ vanish in the fit, hence
cost $O(e^{-(1-C\nu)\Pi})$ by \eqref{e:return-flat-gap}.
For the time entries use
$X_i\partial_v Q-A_i\partial_v Q-k_{ij}X_jQ$.
All entries are bounded. Passing to the tangent
basis $e_i-(X_iQ/\partial_v Q)n$ retains these
estimates, and the induced Gram matrix is
$I+o(1)$ with the same mixed bounds. Thus up
to sign $U_0$ is $(1+o(1))e_B+o(1)e_A$ with
components $O(s_1)$ along $n,e_\xi$ by the
eigenvalue equation.

By the row calculation in
\eqref{e:grazing-direction}, now using
$|w-w_*|=O(t_a)$, one has
\[
       X_B=\bar h^3\big(\alpha Z(w_*)+O(\bar h^\ep)\big),
       \qquad X_A=O(\bar h^{3+\ep}),\qquad \alpha\asymp1 .
\]
Indeed the input to the last row costs
$e^{-\Pi-v+C\nu\Pi}$, and we keep its scalar
propagator in $\alpha$. Since
$t_a\partial_w z_\#=\overline{\partial_w P_1(w_*)}/
\overline{a(w_*)}+O(\bar h^\ep)$ by \eqref{e:fourth-read},
we obtain, for some $\alpha_1\asymp1$,
\[
       N_v U_0 z_\#=\frac{\bar h^3}{t_a}
          \left(\alpha_1\,\frac{\bar\omega}{\overline{a(w_*)}}
                                     +O(\bar h^\ep)\right).
\]
Thus in the orientation of \eqref{e:rank-three-matrix}
we read the inclination itself,
\[
     \frac{U_0\Im z_\#}{U_0\Re z_\#}=\beta+O(\bar h^\ep)
\]
with $\beta$ of \eqref{e:grazing-scale}.
Indeed $\bar\omega/\bar a=\bar\omega a/|a|^2$
at $w_*$, and both parts have polynomial lower
bounds in modulus by the axis estimates in
\eqref{e:grazing-inclination}. This proves the
sign claim.

\smallskip\noindent\emph{Separation within the product.}
In the remaining case the four coordinates
\eqref{e:fourth-coordinates} agree. In particular
the difference $\delta v$ is $o(1)$. Indeed
$Q-T'$ is constant up to $o(1)$ throughout the
product by \eqref{e:fourth-read} and
\eqref{e:fourth-lapse}, using the limiting values
at $w_*$ as at the end of the theorem.
Join the points by a line segment in $v,w$.
All the estimates apply on it, since
$|r|\le6/5+o(1)$ and they hold with a slight
enlargement of this bound.

Write $\delta w$ for the displacement between
the points. Set $t_0=e^{-T'}$ at the first point and
\[
       D_0=|\delta v|+|\dd P_1(w_*)\delta w|/t_0 .
\]
Along the segment $t_a/t_0=1+o(1)$, and
\[
 \begin{aligned}
   |\delta w|&\le e^{C\nu\Pi}(|\delta\zeta|+t_0D_0),\\
   |(\dd P_1(w)-\dd P_1(w_*))\delta w|
                             &\le t_0 e^{C\nu\Pi}|\delta w|.
 \end{aligned}
\]
Split $\delta w$ into $E(w)\delta\zeta$ and
the remainder, of norm at most
$t_0 e^{C\nu\Pi}(D_0+|\delta\zeta|)$.
Integrate the differential of $B_\#$ on the
segment. The $E$ coefficient has one sign and
modulus bounded below, whereas the other
terms cost $O(\bar h^\ep)(D_0+|\delta\zeta|)$
by the last estimates of the theorem. Thus
$|\delta\zeta|\lesssim\bar h^\ep D_0$.
The same calculation for $Q$, using
$|EQ|\le e^{C\nu\Pi}$ and $\partial_v Q=1+o(1)$,
gives $|\delta v|\lesssim\bar h^{\ep/2} D_0$.
Finally integrate $\dd z_\#$ using the displayed
spatial differential above on the remainder
and $|Ez_\#|\le e^{C\nu\Pi}$ on the first part.
Since $EP_1=0$ this gives
\[
     \frac{|\dd P_1(w_*)\delta w|}{|a(w_*)|t_0}
                                     \lesssim \bar h^{\ep/3} D_0 .
\]
As $|a(w_*)|\asymp h^{-1}$, we get $D_0=0$
and coincidence. The four independent
differentials are now fixed, proving triviality
of the stabilizer. The exponential map gives
the assertion for germs.
\end{proof}
\section{The past of a singular endpoint}
\label{s:ideal-past}

One can identify the endpoint shared by the
observers without attaching a boundary to the
metric. Its past consists of the events from which
an observer can receive a message. This set
determines the late observation regions through
which the observer must pass. The distance to
the endpoint then has a meaning throughout its past.

Use a path $\omega$ of central observations as
in Section~\ref{s:central-observers}, with a fixed
small amplitude interval. Write $H_i$ for the
closed inner box $\mathcal B$ at the $i$th entry.
We say that a future curve follows $\omega$ if
it visits these boxes in order from some index on.
Let $\gamma$ be a future inextendible timelike
curve following $\omega$, for instance one of the
geodesics constructed above. In the maximal
development put
\begin{equation}\label{e:ideal-past}
       P_\omega=I^-(\gamma),\qquad
       T_\omega(p)=\sup_{q\in P_\omega}d(p,q),
\end{equation}
where $d$ denotes Lorentzian distance, zero outside
the chronological relation. We use the notation of
Theorem~\ref{t:synchronous} in anticipation of the
agreement on the launch ball.

\begin{theorem}\label{t:ideal-past}
The set $P_\omega$ is a terminal indecomposable
past set in the sense of \cite{GKP}. For every
future inextendible causal curve $\nu$ the following
conditions are equivalent.
\begin{enumerate}
\item $\nu$ follows $\omega$.
\item $I^-(\nu)=P_\omega$.
\item $\nu$ lies in $\overline{P_\omega}$.
\end{enumerate}
Consequently $P_\omega$ is minimal among the
chronological pasts of future inextendible causal
curves. Each such curve in $\overline{P_\omega}$
has finite future proper time from any of its
points. Each geodesic among them has finite
future affine length. All have the escape property
of Theorem~\ref{t:continuous-end}, and for the paths
of Theorems~\ref{t:causal-passages}
and~\ref{t:causal-amplitudes} they all undergo
the corresponding curvature transitions.

The function $T_\omega$ is finite and continuous,
with positivity set $P_\omega$. For arbitrary
points $z_i\in H_i$,
\begin{equation}\label{e:ideal-distance}
             d(\cdot,z_i)\longrightarrow T_\omega
                   \qquad\text{locally uniformly}.
\end{equation}
This convergence is uniform over the choices
of the points and over the paths of a fixed
finitely branching tree. In particular $T_\omega$
depends continuously on the path in this topology.

From each $p\in P_\omega$ there is a timelike
geodesic following $\omega$ which realizes
$T_\omega(p)$. Every segment maximizes proper
time. From each $p\in\partial P_\omega$ there
is an achronal future inextendible null geodesic
following $\omega$ in $\partial P_\omega$.
\end{theorem}

\begin{proof}
\emph{Past sets.}
All causal paths back from $H_{i+1}$ cross
$H_i$ with the margins of \eqref{e:continuous-past}
if continued to the initial Cauchy surface.
This holds in the maximal development as
explained in Proposition~\ref{p:launch-unique}.
In particular each such crossing is unique,
since the entire earlier part stays in the
embedded development up to the initial surface.
Use $K_0$ for a compact subset of that surface
containing all these initial points.
For a fixed compact set $K$, all sufficiently
late $H_i$ miss $J^-(K)$, uniformly over the tree.
Otherwise the preceding entry of a path from
$K_0$ would lie in the compact set
$J^+(K_0)\cap J^-(K)$, contradicting the lower bound
on $|\II|$ after \eqref{e:continuous-contraction}.
The scales tend to zero uniformly by
\eqref{e:central-scale}.

Suppose $\nu$ follows $\omega$, and $p\ll\nu$
where $\ll$ denotes the chronological relation.
Take a fixed late $i$ with $p$ strictly to the
timelike past of its crossing. Starting at
$z_m\in H_m$, $m>i$, follow the same spatial
velocities as $\nu$ backwards to $H_i$. The
result differs in the labels of that box from
the crossing of $\nu$ by at most $C2^{i-m}$ by
\eqref{e:continuous-contraction}. Hence
$p\ll z_m$ for all large $m$. Applying this
in both directions to $\nu,\gamma$ gives
$I^-(\nu)=P_\omega$. This implies the third
condition since every point of a curve belongs
to the closure of its chronological past.

Conversely let $\nu$ lie in $\overline{P_\omega}$.
Fix a starting point $p$ on it. For any sufficiently
late $i$ take a later point $q$ outside $J^-(H_i)$.
Such a point exists since a future inextendible
causal curve cannot remain in the compact set
$J^+(p)\cap J^-(H_i)$. We can approximate the
arc $pq$ uniformly by timelike arcs with endpoints
in $P_\omega$. In fact use auxiliary Riemannian
arclength $l$ on this compact arc and displace
it by time $-\delta e^{-C l}$ along a smooth
future timelike field.
For fixed sufficiently large $C$ the added future
component of size $C\delta e^{-Cl}$ dominates
the distortion $O(\delta e^{-Cl})$ of the causal
cones by the flow. The new endpoint belongs to
$I^-(q)\subset P_\omega$.

Continue the displaced arc to $\gamma$ and then
to an arbitrarily late box. Since the new starting
point is outside $J^+(H_i)$ and its endpoint is
still outside $J^-(H_i)$, the arc crosses $H_i$.
Passing to the limit gives this crossing on
$\nu$. Taking any finite number of successive
boxes at once gives the order as well.

The increasing union of pasts along $\gamma$
is indecomposable since any two events in it
have a common timelike future there. It is not
the past of an event by the escape of the boxes
from $J^-(K)$. This proves the terminal assertion.
If $I^-(\nu)\subset P_\omega$ then
$\nu\subset\overline{P_\omega}$, proving minimality.
The assertions on continuous extensions and on
curvature now follow directly from
Theorems~\ref{t:continuous-end},
\ref{t:causal-passages} and~\ref{t:causal-amplitudes}.

\smallskip\noindent\emph{Length estimates without a direction hypothesis.}
For any causal curve from entry to the next
box the length on this step is at most $C N_0$,
with $N_0$ the supremum of the entering lapse
in $t$ units. For a geodesic write $F_t=\dd\lambda/\dd t$
in a fixed affine normalization and $F_i$ for its
entering value at step $i$. We claim
\begin{equation}\label{e:ideal-affine}
       \Delta\lambda_i\asymp F_i,\qquad
          F_{i+1}\le e^{-b/h_i^2}F_i
\end{equation}
for some $b>0$, where $\Delta\lambda_i$ is the
affine length of this step.

In each clock let $u$ be the spatial velocity
in the orthonormal frame, $|u|\le1$. For example
in $t$ units
\[
    \frac{\dd\log N_t}{\dd t}=-\kappa+A\cdot u .
\]
Along a geodesic $u=D\pi/H_t$, $F_t=N_t^2/H_t$.
Since $\dd\log H_t/\dd t=-\kappa-k(u,u)$ by
\eqref{e:transport}, we have
\begin{equation}\label{e:ideal-rate}
    \frac{\dd\log F_t}{\dd t}
            =-\kappa+k(u,u)+2A\cdot u .
\end{equation}
Both rates are at most $-1/2$ up to $\theta h^{-2}$
by \eqref{e:slab-long} and transverse decay, and
bounded below by $-3$.

Use $s=h^2t$ from $\theta$ to $s_*$. In the fit
$k$ has blocks $-\mathsf P-cI/2,c-\kappa$, with
$A=(0,0,\alpha_3)$. Write $z=u_3$. Up to an
exponentially small error the rate of $\log F_s$
is at most
\[
 c+|\mathsf P|(1-z^2)-
       \tfrac12\sum_{\sigma=\pm1}
               (1-\sigma z)^2(\kappa+\sigma\alpha_3).
\]
The two squares in the constraints
\eqref{e:slab-constraints} now absorb the shear.
Indeed
\[
 |\mathsf P|(1-z^2)
     \le\sum_{\sigma=\pm1}
       \left(\frac{(1-\sigma z)^2
                     |\mathsf P-\sigma\mathsf R|^2}{4f_\sigma}
            +\frac{(1+\sigma z)^2 f_\sigma}{4}\right).
\]
Both logarithmic rates therefore have an upper
bound $C(1+c+\sum_\sigma|X\log f_\sigma|)$.
This is at most $C/h$ up to $s_0$ and $C$
thereafter, by the estimates used for
\eqref{e:affine-intermediate}. These comparisons
apply on every path under consideration by the
retreat argument of \eqref{e:continuous-past}.
In particular the errors are exponentially small
by \eqref{e:fixed-area-bound}, \eqref{e:long-decay}
and \eqref{e:long-fit}, using the constraints to
recover $\kappa,\alpha_3$ as in
Section~\ref{s:harmonic-slab}.

The cost in the logarithms is at most
$C/h+C\epsilon h^{-2}$ by \eqref{e:central-time}.
Take $\epsilon$ small compared with $\theta$.
On the remaining interval $0\le v\le20\Pi$
the two rates in $v$ units are again at most
$-1/2$ by \eqref{e:return-flat} and
\eqref{e:return-flat-gap}. Changes of clock
multiply $F$ by the lapse ratio since the
normal is the same on either side. The factor
is $h^{-2}$ on passing to $s$ and bounded at
both subsequent changes by the normalizations
in \eqref{e:affine-transfer}. Thus the contributions
after $\theta h^{-2}$ to either length estimate
are exponentially small relative to the entering
bound. This proves \eqref{e:ideal-affine} and
the asserted bound on proper time since its
density is at most the lapse. All these bounds
are summable, using also \eqref{e:affine-transfer}
for the entering lapses.

In fact, writing $z_i$ temporarily for the entering
component $u_3$, we have uniformly
\begin{equation}\label{e:ideal-factor}
             \Delta\lambda_i
                   =\frac{1+o(1)}{1+|z_i|}\,F_i .
\end{equation}
On bounded $t$ intervals the frame connection
coefficients in lapse units differ by $o(1)$
from those for $k=\diag(0,0,-1)$, $A=B=0$
by \eqref{e:slab-first} and \eqref{e:R}.
The geodesic equation for the ratios of spatial
to temporal frame components is polynomial in
$u$ with these coefficients. Hence uniformly
there $u_3$ differs by $o(1)$ from the solution
of $z'=z(1-z^2)$ with $z(0)=z_i$. Substitution in
\eqref{e:ideal-rate} gives
\[
         \frac{F_t}{F_i}
         =\frac{e^{-2t}}{\sqrt{z_i^2+(1-z_i^2)e^{-2t}}}
                   +o(1).
\]
The main term integrates to $(1+|z_i|)^{-1}$.
The preceding exponential bounds justify passage
from compact intervals to the entire step.

\smallskip\noindent\emph{Distance.}
Return to $z_m\in H_m$ as in \eqref{e:ideal-distance}.
Let $D_i(z_m)$ be the set of crossings of $H_i$
under all backward controls from $z_m$, $i<m$.
For $p$ in a fixed compact set take $i$ so large
that $H_i$ misses the causal past of that set.
Then
\begin{equation}\label{e:ideal-approximation}
 0\le d(p,z_m)-\sup_{z\in D_i(z_m)}d(p,z)
                     \le C\sum_{j=i}^{m-1}N_{0,j}.
\end{equation}
Indeed every causal path from $p$ to $z_m$
has such a crossing, and conversely one can
concatenate at any accessible crossing. For
$n>m$ and $z_n\in H_n$, the sets $D_i(z_m)$
and $D_i(z_n)$ are within $C2^{i-m}$ of one
another in both directions by copying controls
between $i$ and $m$. First choose $i$ large to
make the bound in \eqref{e:ideal-approximation}
small, then use uniform continuity of $d$ on the
fixed compact products at $i$
\cite[Theorem~4.124]{Minguzzi}. Only finitely
many boxes occur at this depth. This gives locally
uniform convergence, independent of terminal
points. Taking the points on $\gamma$ identifies
the limit as \eqref{e:ideal-past}. In particular
the limit is continuous, and depends continuously
on $\omega$ by uniform approximation by functions
of finite initial strings.

\smallskip\noindent\emph{Realization.}
For $p\in\overline{P_\omega}$ take $p_l\in P_\omega$
converging to $p$, and take $m_l\to\infty$ with
$p_l\ll z_{m_l}$ on $\gamma$. Use maximizing causal
geodesics between the two points by
\cite[Theorem~4.123]{Minguzzi}. Normalize their
initial tangents to unit auxiliary norm. For
each sufficiently late fixed $i$ these geodesics
cross $H_i$ for all large $l$. Their segments up
to this crossing stay in a fixed compact causal
diamond, allowing compact sets at its two ends.
There the auxiliary lengths are bounded by strong
causality. Indeed cover the diamond by finitely
many relatively compact causally convex coordinate
neighbourhoods with bounded causal speed in a
local time variable.
The logarithm of the auxiliary speed has bounded
derivative in auxiliary arclength by the geodesic
equation. Thus the tangents stay bounded and
away from zero. Passing to a diagonal subsequence
gives a causal geodesic from $p$ crossing all these
boxes. It is inextendible by the escape of the
boxes and every segment maximizes by continuity
of $d$. It stays in $\overline{P_\omega}$.

By \eqref{e:ideal-distance} the lengths of the
approximating geodesics converge to $T_\omega(p)$.
The bound in \eqref{e:ideal-approximation} on
the tails shows that this is also the length of
the limiting geodesic. For $p\in P_\omega$ it
must therefore be timelike. For $p\in\partial
P_\omega$ it must be null and achronal, and
entering $P_\omega$ would imply $p\in P_\omega$.
\end{proof}

The boundary in this theorem is nonempty.
Indeed $\overline{P_\omega}$ meets the initial
surface only in $K_0$. To see this even for a
point of the closure, take a sequence from
$P_\omega$ approaching it and join the points
to $\gamma$. Continue the paths to the past if
necessary. They cross the initial surface in
$K_0$, and any limit of the crossings is causally
related to the original point by closedness of the
causal relation. Acausality of the surface forces
equality. We can take $K_0$ strictly inside a
coordinate ball.

\subsection{Proper time as a function of the event}

There are two useful consequences of the distance
formula. First, $T_\omega$ decreases strictly on
future causal curves in $P_\omega$, and tends to
zero on every future inextendible one in that
open spacetime. Indeed for $p\le q$ there
\begin{equation}\label{e:ideal-triangle}
          T_\omega(p)\ge d(p,q)+T_\omega(q).
\end{equation}
If $p\ne q$ with $d(p,q)=0$, follow a causal
segment by a maximizing timelike ray from $q$.
Rounding the corner strictly increases the length
on a finite interval, so the decrease is strict
also in this case. At an endpoint in the development
the limit is zero by continuity on $\partial P_\omega$.
Otherwise the curve follows $\omega$. The bound
$C\sum_{j\ge i}N_{0,j}$ applies to $T_\omega$ at
each of its late entries, by following a realizing
ray from the entry to the later boxes.

Second, $T_\omega$ is locally semiconvex in smooth
coordinates on $P_\omega$. It is differentiable
at $p$ exactly when there is just one realizing
ray from $p$, with future unit tangent
$\nabla T_\omega(p)$. In fact the initial unit
tangents on compact subsets of $P_\omega$ form a
compact family. The limiting argument in the proof
of Theorem~\ref{t:ideal-past} applies verbatim
to the rays, first with auxiliary normalization.
The limit is timelike by positivity of the length
and the uniform estimate for the tails, so unit
timelike normalization is also compact. The same
argument applies along converging paths, at points
converging to an interior point of the limiting past.

Take $q$ a small fixed proper time along any
realizing ray from $p$. Then $d(\cdot,q)+T_\omega(q)$
supports $T_\omega$ from below near $p$, with
gradient at contact the initial unit tangent, by
\eqref{e:ideal-triangle} and the first variation.
Use a causally convex normal neighbourhood.
By compactness we have such supports with a
uniform second derivative bound on a common
neighbourhood for all contact points sufficiently
near $p$. Taking their supremum proves local
semiconvexity. Differentiability thus forces
uniqueness. Conversely under uniqueness the
contact gradients at points tending to $p$
converge to the single tangent by compactness.
Comparison with the supports at both points
gives differentiability. In particular on the
interior of each realizing ray the gradient
exists, since two different continuations would
again give a corner.

\begin{theorem}\label{t:observer-tube}
For the paths of Theorem~\ref{t:synchronous},
$T_\omega$ restricts to the function of that
theorem on $\overline B$. From each point of
$\overline B$ there is exactly one future
inextendible causal geodesic with chronological
past $P_\omega$, up to parametrization. It is the
realizing timelike ray $\gamma_w$ with initial
unit tangent \eqref{e:synchronous-launch}.

The map
\begin{equation}\label{e:observer-tube}
    X(w,r)=\gamma_w(T_\omega(w)-r),\qquad
             w\in B,\qquad 0<r<T_\omega(w)
\end{equation}
is a $C^1$ diffeomorphism onto an open tube
on which
\[
       T_\omega(X(w,r))=r,\qquad
       \nabla T_\omega=-X_r,\qquad
       X^*\g=-\dd r^2+g_r
\]
with $g_r$ positive definite.
On this tube the convergence in
\eqref{e:ideal-distance} is in $C^2$ on compact
subsets. In particular the normal congruence
from the open piece of the synchronizing surface
in Theorem~\ref{t:synchronous} has no intersections
or focal points anywhere before its singular end.
\end{theorem}

\begin{proof}
A geodesic with this past must reach every
sufficiently late box by Theorem~\ref{t:ideal-past}.
Apply Proposition~\ref{p:launch-unique} to its
segments up to these boxes. This proves uniqueness
and the agreement of the functions by
\eqref{e:ideal-distance}. Existence and realization
follow from Theorem~\ref{t:ideal-past}. Along each
ray we have equality in \eqref{e:ideal-triangle},
so $T_\omega(X)=r$. Two rays meeting on the
tube would have to continue with the same
tangent, by uniqueness of the realizing ray at
an interior point. They would therefore start
at the same point of the Cauchy surface.

The map is $C^1$ and has full rank close to
launch, as in the proof of
Theorem~\ref{t:synchronous}. In this collar
its $r$ sections are spacelike and orthogonal
to the velocity, with $C^1$ unit normal, hence
$C^2$. Each point of the tube is reached by
the normal from some local section of this
kind strictly before that point. The segment
maximizes even with the start free on this
section and the end moved any finite distance
further along the ray, by \eqref{e:ideal-triangle}.
Thus no focal point to the section intervenes
\cite[Theorem~6.16]{Minguzzi}. This is the full
rank assertion everywhere, since at fixed $r$
we are varying the starting point of these
normals at fixed elapsed proper time. Orthogonality
is preserved, giving the stated metric and
gradient. In particular $T_\omega$ is $C^2$
on the tube.

For $z_m$ as in \eqref{e:ideal-distance} use the
geodesics from $\overline B$ to that fixed point,
writing $T^m$ for their proper times. Define
$X_m$ by \eqref{e:observer-tube} with these
geodesics and times. On compact subsets of the
parameter domain $X_m\to X$ in $C^1$, with the
same convergence for the unit tangents, by
Proposition~\ref{p:launch-unique} and regular
geodesic flow on finite intervals. Local inverses
thus exist on fixed smaller neighbourhoods with
$C^1$ convergence. By maximality
$d(X_m(w,r),z_m)=r$, and the same orthogonality
argument gives its gradient $-(X_m)_r$ there.
This proves $C^2$ convergence.
\end{proof}

With the separated lists of
Theorem~\ref{t:synchronous}, different paths give
different past sets, since their tangents at a
fixed $w$ are different. These pasts are pairwise
incomparable by Theorem~\ref{t:ideal-past}. They
vary continuously also in the following sense.
Each compact subset of $P_\omega$ is contained
in $P_{\omega'}$ for all sufficiently close paths,
and each compact set disjoint from
$\overline{P_\omega}$ misses $\overline{P_{\omega'}}$
for these paths. The first assertion is immediate
from continuity of the distance functions. If
$p_l\in\overline{P_{\omega_l}}$ with $p_l\to p$
and $\omega_l\to\omega$, then for $q\ll p$
we have $T_{\omega_l}(q)\ge d(q,p_l)$ for large
$l$. Hence $I^-(p)\subset P_\omega$ and
$p\in\overline{P_\omega}$, proving the second.
\subsection{Arbitrary velocity fields on any Cauchy surface}
\label{s:launch-field}

The choice of endpoint can precede the choice
of initial surface, speed and direction. In fact
no continuous field of launch velocities can
avoid even one of the terminal pasts constructed
above. The reason is a fixed point property of
the geodesic flow that already holds for an
ordinary event in the spacetime.

For a spacelike Cauchy surface $\Sigma$ let
$\mathcal V(\Sigma)$ be the closed unit ball
bundle for its induced metric. Write
$\gamma_{p,v}$ for the future inextendible
geodesic from $p\in\Sigma$ with initial tangent
$n_\Sigma+v$, where $n_\Sigma$ is the future
unit normal and $v\in\mathcal V_p(\Sigma)$.
Given $P=P_\omega$ as in Theorem~\ref{t:ideal-past},
put
\begin{equation}\label{e:launch-fibre}
    \mathcal L_P(\Sigma)=
       \{(p,v)\in\mathcal V(\Sigma):I^-(\gamma_{p,v})=P\}.
\end{equation}

\begin{theorem}\label{t:launch-field}
On every spacelike Cauchy surface $\Sigma$ of
the development, for every continuous tangent
field $V$ of norm at most one, there is a point
$p$ with
\begin{equation}\label{e:launch-field}
                   (p,V(p))\in\mathcal L_P(\Sigma).
\end{equation}
The launch set \eqref{e:launch-fibre} and its
light part are compact and connected. For a
continuous family of fields $V_a$ with parameter
in a nonempty compact connected metric space
$A$, the solutions $(a,p)$ of \eqref{e:launch-field}
contain a compact connected set projecting
onto all of $A$.
\end{theorem}

For example the change from a field of particles
at rest to a field of light rays in prescribed
directions can be made within one connected
set of solutions. For each fixed positive speed
the same conclusion applies to the family
of all constant directions in any continuous
orthonormal frame.

\begin{proof}
\emph{A regular event.}
Let $q\in I^+(\Sigma)$. Future causal directions
at $q$, modulo positive scale, form a closed
three-ball. For each direction $b$ integrate
the geodesic backwards to $\Sigma$, meeting it
at $p(b)$. Parallel transport
$n_\Sigma+V(p(b))$ back to $q$ along this segment
and take its direction. This defines a continuous
self-map of the ball, since the crossing of the
Cauchy surface exists and is transverse, and
parallel transport preserves the future cone.
At a Brouwer fixed point the geodesic leaves
$\Sigma$ with exactly the prescribed direction.

\smallskip\noindent\emph{Passage to the endpoint.}
For all sufficiently large $j$, $H_j\subset I^+(\Sigma)$.
Indeed take $p_0\in\Sigma\cap P$ by continuing
a timelike observer to the past as necessary,
and apply \eqref{e:ideal-distance} at $p_0$.
Let $K_j$ be the launches on $\Sigma$ whose
geodesics meet $H_j$. The same backward flow
maps the full bundle of future causal directions
over $H_j$ continuously onto $K_j$. Thus $K_j$
and its restriction to light are compact and
connected. The sets are nested by retreat through
successive boxes and their intersection is
$\mathcal L_P(\Sigma)$ by Theorem~\ref{t:ideal-past}.
This gives the connectedness assertions. The
graph of $V$ is closed and meets every $K_j$
by the fixed point argument. Hence it meets
their intersection.

For the family, apply Browder's fixed point
theorem with general parameter space
\cite{SolanSolan} at one event of each $H_j$.
The self-map above is continuous jointly in
$(a,b)$, so its fixed points contain a compact
connected subset projecting onto $A$. Map
this subset to the corresponding pairs $(a,p)$.
All these images are in a common compact set,
by the first $K_j$ used. Take a Hausdorff limit
along a subsequence. The limit is connected
and still projects onto $A$. It consists of
solutions by nestedness and continuity of the
fields.
\end{proof}

The argument works also on an entering box
$H_i$, with $V$ defined just there. Every
earlier crossing needed in the proof is then
provided by \eqref{e:continuous-past}.
More generally the prescribed velocity can be
a continuous function of the trial launch
$(p,v)$, with value in the closed unit ball
at $p$. Use the actual launch of the backward
geodesic in the self-map, and the closed
condition $v=V(p,v)$ when taking the intersection.
It even suffices to prescribe this function on
$\mathcal L_P(\Sigma)$. To extend it to the
first $K_j$, parallel transport the values as
future directions to the crossing of $H_j$ along
the trial geodesic. This identifies the target
balls continuously with one fixed closed ball
by the frame on $H_j$. The crossing is unique
by the retreat argument in Theorem~\ref{t:ideal-past}.
Extend the three components by the Tietze
extension theorem, project to the ball and
transport back. This works with a compact
parameter space as well.

\begin{corollary}\label{c:launch-prescription}
For each datum of Theorem~\ref{t:causal-amplitudes}
and every prescribed sequence $a_j\in J$, there
is a Cantor family of distinct terminal pasts
with the common crossings and amplitude readings
of that theorem, including arbitrarily long
strings of passages. On every spacelike Cauchy
surface, for each continuous field of future
causal directions, a continuum of points gives
geodesics with these properties, each of finite
future affine length. The field can be chosen
after the family of pasts has been fixed.
\end{corollary}

\begin{proof}
Use the two separated choices in
\eqref{e:record-select} with the phase
prescription of Theorem~\ref{t:causal-amplitudes}.
One centre on each curve suffices. At the first
distinct choice the sets of possible entry
points are disjoint by \eqref{e:continuous-past}
since separation in $\eta$ is at least
$c/\sqrt{\log(1/h)}$. Hence no geodesic can
have both pasts, which are therefore distinct
by Theorem~\ref{t:ideal-past}. Their time
functions distinguish them by their positivity
sets and depend continuously on the choices
by \eqref{e:ideal-distance}. This gives the
Cantor family. Apply Theorem~\ref{t:launch-field}
at every endpoint. A fixed field gives only
one future geodesic from each point, so all
these points are distinct.
\end{proof}
\section{Trapped spheres around the observers}
\label{s:trapped}

The successive regions visited by the observers
fit inside shrinking trapped spheres. At any one
late observation there is considerable freedom
in the mass of such a sphere, even if it has to
enclose the whole past of the next observation
on that slice.

Use $H_i$ and $P_\omega$ as in
Theorem~\ref{t:ideal-past}. We normalize the
future null normals by $n\pm\nu$, with $\nu$ the
outer unit spatial normal, and write $\theta_\pm$
for their expansions. In this convention the
Hawking mass of a sphere of area $A_\Sigma$ is
\begin{equation}\label{e:trapped-mass}
     m_H(\Sigma)=\sqrt{\frac{A_\Sigma}{16\pi}}
       \left(1+\frac1{16\pi}\int_\Sigma
                          \theta_+\theta_-\,\dd A\right)
\end{equation}
as follows also from the mean curvature vector
formula in \cite{BrayJauregui}.

\begin{theorem}\label{t:trapped}
On every sufficiently late $H_i$ there is a
nested family of three-balls $U$ with strictly
future trapped boundary in the interior of $H_i$.
For each member,
\begin{equation}\label{e:trapped-domain}
 \overline{P_\omega}\cap H_i\ \subset\
 J^-(H_{i+1})\cap H_i\ \subset\ \mathring U,
 \qquad
     H_m\subset D^+(\mathring U)\quad(m>i).
\end{equation}
The intrinsic diameters and areas of the spheres
tend uniformly to zero. Their Hawking masses
attain every value in
$[h_i^{20},h_i^{-100}]$.

Each point of $J^-(H_{i+1})\cap H_i$
also lies \emph{on} a strictly future trapped
sphere of any mass in this interval, with the
same smallness of diameter and area.
\end{theorem}

In particular one may impose the same positive
mass at all late steps, or alternate between
masses tending to zero and to infinity. The mass
here is quasi-local and refers to the chosen
surfaces inside the contracting region.

\begin{proof}
\emph{Coordinates and the past of the next box.}
Write $h=h_i$, and keep the label $x$ at entry.
Replace $\beta$ by its value $y$ at $x=0$ along
the entering $D_3$. This changes the labels
by $O(h^5)$ through three derivatives. Use the
same change at all times on this step. At entry
put $\mathcal D=(D_a^{y_b})_{1\le a,b\le2}$.
By \eqref{e:return-entry}, \eqref{e:return-rows}
and the proof of \eqref{e:stretch-entry},
\begin{equation}\label{e:trapped-coordinates}
 \begin{aligned}
   D_3&=q\partial_x,\qquad q/h^2=1+O(h^5),&
           D_a&=O(h^{58}),\\
   |\det\mathcal D|&=(1+o(1))|d_1d_2|,&
           \|\mathcal D^{-1}\|&\le h^{-62},\\
   N/N_0&=1+O(\sqrt h),&
              h^{67}&\le N_0\le h^{63-o(1)} .
 \end{aligned}
\end{equation}
The first line holds through two derivatives.
For the lapse scale we used \eqref{e:affine-entry},
whose lapse bounds depend only on the path.

Let $y_*$ be the new transverse coordinates of the
centre $w_*$ of the successor in the old box.
For every point in $J^-(H_{i+1})\cap H_i$,
\begin{equation}\label{e:trapped-past}
    |x|\le3^{1/3}+O(h),\qquad
               |y-y_*|\le h^{57}.
\end{equation}
The $x$ bound was proved in \eqref{e:continuous-past}.
For the other, set $t_1=A_0 L$ with $L=\log(1/h)$
and $A_0$ sufficiently large, at least $1000$.
In the present labels the estimates
\eqref{e:unique-rows} and \eqref{e:unique-front}
hold on every such step. Indeed the tilt starts
at zero. On $[0,t_1]$ the two short rows and the
mixed terms are $O(h^{58}e^{-3t/4})$ and
$O(h^{57}e^{-3t/4})$ respectively, by
\eqref{e:return-plane}, \eqref{e:return-rows}
and the transverse equations used for
\eqref{e:slab-first}. The latter system is
homogeneous in the mixed terms and short rows,
with initial values as indicated and damping
$1-O(h)$ up to the derivative terms with the
short rows. In particular integration of
\[
       (D_3^y/q)'=-2 v_a (D_a^y-(D_3^y/q)D_a^x)/q
\]
in the moving frame costs at most $O(h^{113})$,
also through two derivatives. Here $q=D_3^x$
in the current clock.

Beyond $t_1$ use exactly the decays in the proof
of \eqref{e:unique-rows}, with $N_0\le1$, and
\eqref{e:central-beam-final} after $s_*$. Hence
the transverse travel after $t_1$ is at most
$C h^{100}$, and on $[0,t_1]$ at most $C h^{58}$.
The diameter of the successor box in the old
labels is smaller than any power of $h$ by
\eqref{e:central-curve-inverse} and its proof.
This proves \eqref{e:trapped-past}.

\smallskip\noindent\emph{Construction.}
Choose $3/2<x_0<x_1<7/4$ and let $f=0$ on
$|x|\le x_0$, while for $|x|>x_0$ put
\[
 f(x)=\exp\left(\frac1{x_1-x_0}
                       -\frac1{|x|-x_0}\right).
\]
Use $h^{46}\le R\le h$ and set
\begin{equation}\label{e:trapped-level}
    \Phi=f(x)+\frac{|y-y_*|^2}{R^2},
     \qquad U=\{\Phi\le1+R\},\qquad\Sigma=\partial U .
\end{equation}
These are regular levels. Their profiles give
nested closed balls, strictly inside $H_i$ by
the margins for the centres in
Section~\ref{s:central-observers}. By
\eqref{e:trapped-past} the balls contain the
entire indicated past in their interiors.
The other assertions of \eqref{e:trapped-domain}
follow from the retreat of every past path and
Theorem~\ref{t:ideal-past}. In particular a
geodesic from the closure following the path
must pass through the next box since the earlier
entries along its backwards continuation are
unique.

\smallskip\noindent\emph{Expansions.}
Set $V=|D\Phi|$, $\nu_i=D_i\Phi/V$ and
$s^2=1-\nu_3^2$. We claim
\begin{equation}\label{e:trapped-expansions}
        N\theta_\pm=-h^2 x^2-s^2
                          +O(h)s^2+O(h^{3-\rho_*}).
\end{equation}
Indeed the contribution of the slice,
$\tr k-k(\nu,\nu)$, has precisely this form by
\eqref{e:return-entry}. Here
$|P_0|^2=h^2x^2+O(h^{3-\rho_*})$ since the
$h^{3/2}$ term in the rotated frame is imaginary.
For the spatial divergence of $\nu$ use
\[
 N\Div_\gamma\nu
     =\frac{\delta_{ij}-\nu_i\nu_j}{V}D_iD_j\Phi
                       +b_i\nu_i .
\]
The last term costs $O(h^{3-\rho_*})$ by
\eqref{e:transport} and the form of $B$ in
\eqref{e:return-entry}.

On $\Sigma$ we have
\[
      V\gtrsim h^2|f'|+
           h^{62}|y-y_*|/R^2\gtrsim h^{62}/R .
\]
For the first inequality use $D_3\Phi=q f'$ and
then invert $\mathcal D$ in the short rows.
For the second, $|f'|$ is bounded below when
$f\ge1/2$. Also $|f''|\le C L^2 |f'|+h^{80}$
on the relevant interval, seen by splitting
at $|x|-x_0=1/(100L)$.

By \eqref{e:trapped-coordinates},
\[
 \begin{aligned}
   |D_aD_b\Phi|&\lesssim h^{116}/R^2,&
   |D_aD_3\Phi|&\lesssim h^{60}(|f'|+|f''|),\\
   |D_3D_3\Phi|&\lesssim h^4(|f'|+|f''|).
 \end{aligned}
\]
After division by $V$ the first two bounds
are $O(h^8)$ or smaller. The last term in the
divergence has the additional factor $s^2$, so
costs $O(h^2L^2)s^2$. For the remaining order
of differentiation use \eqref{e:transport},
\[
       [D_3,D_a]=O(h)D_b+O(h^{3-\rho_*})D_3 .
\]
The coefficient in the projection is at most
$s$ in modulus. This proves
\eqref{e:trapped-expansions}. Since $s=1$
for $|x|\le x_0$, both expansions are bounded
above by $-c(h^2+s^2)/N$ everywhere.

\smallskip\noindent\emph{Area and mass.}
Let $\vartheta$ be the polar angle about $y_*$
and write $x_R>0$ for the solution of $f=1+R$.
The area element on $|x|<x_R$ is
\begin{equation}\label{e:trapped-area}
    \dd A=\frac{R^2}{2}\,
         \frac{N^2 V}{q|\det\mathcal D|}\,
                  \dd x\,\dd\vartheta .
\end{equation}
Indeed the coordinate volume element in
$(x,\Phi,\vartheta)$ has density $R^2/2$ and
$|\nabla_\gamma\Phi|=V/N$.

Uniformly on the spheres,
\[
       V-|q f'|+Vs\lesssim h^{58}/R
                      \le h^{12}.
\]
Thus \eqref{e:trapped-expansions} and
\eqref{e:trapped-area} give, with $D_*=|d_1d_2|$,
\begin{equation}\label{e:trapped-asymptotics}
 \begin{aligned}
       A_\Sigma&\sim \frac{2\pi N_0^2 R^2}{D_*},\\
       \int_\Sigma\theta_+\theta_-\,\dd A
          &\sim C_f\frac{h^4 R^2}{D_*},\qquad
          C_f=\pi\int_{-x_1}^{x_1} x^4|f'(x)|\,\dd x,\\
       m_H&\sim \frac{C_f}{16\pi\sqrt8}
                     \frac{N_0 h^4 R^3}{D_*^{3/2}} .
 \end{aligned}
\end{equation}
For the second line the terms containing $s^2$
cost $O(h^{10})$ after multiplication by $V/q$.
The integral diverges even at the smallest
radius by \eqref{e:return-rows}. The area tends
to zero, and the intrinsic diameter is
$O(N_0 h^{-62})=o(1)$ since coordinate meridians
through a pole have bounded Euclidean length.
At $R=h^{46}$ the mass is smaller than $h^{20}$
and at $R=h$ it exceeds $h^{-100}$ by
\eqref{e:trapped-coordinates} and
$h^{120+2\rho_*}\le D_*\le h^{120-2\rho_*}$.
Use continuity in $R$.

Finally, for a prescribed point $(x_p,y_p)$
in \eqref{e:trapped-past}, take
$y_p+R\sqrt{1+R}\,(1,0)$ as the centre in
\eqref{e:trapped-level}. The cylinder then
passes through the point, and the expansion
and mass estimates are unchanged.
\end{proof}
\section{The shape of the past and the time remaining}
\label{s:endpoint-shape}

The boundary of the past of an endpoint cuts
each late entering section in a two-sphere.
In optical units it is an elongated cylinder
with two rounded ends. A single function
describes both the shape of this sphere and
the time left throughout its interior.

Use the coordinates $(x,y)$, the centre $y_*$
and the matrix $\mathcal D$ of
\eqref{e:trapped-coordinates}. For $\sigma=\pm1$
follow the successor centre back to entry with
control $\sigma e_3$ up to $s_*$ and zero
thereafter, in the moving frame and the forward
time convention of \eqref{e:unique-front}.
Let $x_\sigma$ be the resulting label. In particular
\[
            x_\sigma=-\sigma 3^{1/3}+O(h)
\]
by the extreme speed comparison in
\eqref{e:continuous-past}. Put
\begin{equation}\label{e:endpoint-shape}
 \begin{aligned}
   X&=x/h^2,& Y&=\mathcal D(x,y_*)^{-t}(y_*-y),\\
   R_\sigma&=\exp\big(-\sigma(X-x_\sigma/h^2)\big),&
     R&=R_++R_-,\qquad S=R+|Y|^2 .
 \end{aligned}
\end{equation}
Write $\varepsilon_h=h\log^2(1/h)$. Use Euclidean
lengths in $(X,Y)$ for the graph assertion below.

\begin{theorem}\label{t:endpoint-shape}
Let $P=P_\omega$, $T=T_\omega$ from
Theorem~\ref{t:ideal-past}. On $H_i$ for late $i$,
$\partial P\cap H_i$ is a graph over $S=1$ along
the flow of $\nabla S/|\nabla S|^2$. Its height
and Lipschitz constant are $O(\varepsilon_h)$.
The set $P\cap H_i$ is its interior. On all of
$H_i$, with $N$ the local entering lapse,
\begin{equation}\label{e:endpoint-lifetime}
              T^2/N^2=(1-S)_++O(\varepsilon_h).
\end{equation}
Every future inextendible causal geodesic in $\overline P$
through the section has entering spatial velocity
$u=(u_\perp,z)$ satisfying
\begin{equation}\label{e:endpoint-direction}
        (u_\perp,z)=\frac{(2Y,R_+-R_-)}{2-R}
                                          +O(\varepsilon_h).
\end{equation}

In the physical metric,
\begin{equation}\label{e:endpoint-volumes}
 \begin{aligned}
   |\partial P\cap H_i|_2
      &\sim 4\pi\,3^{1/3}N_0^2/h^2,\\
   |P\cap H_i|_3&\sim 2\pi\,3^{1/3}N_0^3/h^2,\\
   |P\cap J^+(H_i)|_4&\sim \tfrac\pi2\,3^{1/3}N_0^4/h^2.
 \end{aligned}
\end{equation}
The subscripts indicate the dimension of the
measure. With these last two volumes normalized
to probability, the fractions with $T>rN_0$
tend respectively to $1-r^2$ and $(1-r^2)^2$
for $0\le r\le1$.
\end{theorem}

In particular on the entering section the
limiting velocity distribution of the maximizing
observers is uniform on the transverse unit
disk, with zero longitudinal component. Indeed
away from the ends $R$ tends to zero, and the
volume computation below gives the uniform area
measure in $Y$. For the Lorentz factor relative
to the entering normal this gives limiting tail
probability $a^{-2}$ at every $a\ge1$.

\begin{proof}
\emph{Geodesics back from the next observation.}
For any causal geodesic from $H_i$ to $H_{i+1}$
write $\ell$ for the proper time on the step.
We first show
\begin{equation}\label{e:endpoint-parameters}
 \begin{aligned}
      Y&=\frac{u_\perp}{1+|z|}+O(\varepsilon_h),&
      R_\sigma&=\frac{2(\sigma z)_+}{1+|z|}
                                +O(\varepsilon_h),\\
      \frac{\ell}{N}
        &=\frac{\sqrt{1-|u|^2}}{1+|z|}\big(1+O(\varepsilon_h)\big).
 \end{aligned}
\end{equation}
For the last formula we can include the whole
remaining geodesic if it follows the path by
\eqref{e:ideal-affine}. By homogeneity take
$H_t(0)=1$, so $\mu N=\sqrt{1-|u|^2}$ at entry.
On $[0,t_1]$ as in the proof of
\eqref{e:trapped-past}, let $p=D\pi$, $w=p/H_t$,
and $\delta=e^{-t}$. In the moving frame
\[
        p_\perp'=-p_\perp+O(h H_t),\quad
        p_3'=O(h H_t),\quad
        (\mu N_t)'=-\mu N_t+O(h\mu N_t).
\]

Indeed the coefficients of the frame equations
in lapse units are within $O(h)$ of those in
the proof of \eqref{e:ideal-factor}, by
\eqref{e:slab-first}. Also
$-1-Ch\le(\log H_t)'\le Ch$ there. Consequently,
with $H^0=\sqrt{z^2+(1-z^2)\delta^2}$,
\begin{equation}\label{e:endpoint-motion}
 \begin{aligned}
      H_t&=H^0+O(hL), & H_t&\gtrsim\delta,\\
      w&=(\delta u_\perp,z)/H^0+
               O\left(\min\left(1,\frac{hL}{H^0}\right)\right),
               & N_t&=\delta N(1+O(hL)).
 \end{aligned}
\end{equation}
Here and below $N$ without subscript denotes
the value at the starting point.
Thus $F_t/F_i$ differs from $\delta^2/H^0$
by $O(hL)$. The part after $t_1$ costs
$O(e^{-t_1/2})$ by the proof of
\eqref{e:ideal-affine}. Integration gives the
proper time assertion in \eqref{e:endpoint-parameters}.

For the transverse displacement the short
rows on this interval satisfy, along the ray,
\begin{equation}\label{e:endpoint-short}
      (D_a^{y_b}(t))_{a,b}
        =\delta\big(I+O(hL)\big)\mathcal D(x,y_*),
\end{equation}
where $x$ denotes the initial label. Indeed at
fixed labels the equation for the short rows
in the moving frame has coefficient $-I+O(h)$
and no longitudinal row by \eqref{e:transverse}.

At entry the bracket in \eqref{e:transport}
gives
\[
           q\partial_x\mathcal D=O(h)\mathcal D
\]
since $D_3^y$ vanishes identically. During
this interval $x$ changes by $O(h^2L)$ and
$|y(t)-y_*|\le h^{57}$. The change in
$\mathcal D$ due to the latter costs only
$O(h^{115})$ before multiplying by
$\mathcal D^{-1}$. This proves \eqref{e:endpoint-short}.
The tilt contribution and the entire travel
after $t_1$ cost $O(h^{100})$ in $y$, by the
proof of \eqref{e:trapped-past}. Thus
\[
       Y=\int_0^{t_1}\delta w_\perp\,\dd t+O(hL)
        =\int_0^{t_1}\frac{\delta^2 u_\perp}{H^0}\,\dd t
               +O(\varepsilon_h)
        =\frac{u_\perp}{1+|z|}+O(\varepsilon_h).
\]

\smallskip\noindent\emph{The two ends.}
Use the trajectories $x_\sigma(t)$ defining
$x_\sigma$. On $[0,t_1]$ we have
$D_3^x/h^2=1+O(h^2L)$ by $c=O(h^2)$ in
\eqref{e:slab-first} and the equation for
$D_3^x$ used in \eqref{e:slab-match}.
Hence
\begin{equation}\label{e:endpoint-front}
  \frac{\sigma(x-x_\sigma)}{h^2}
      =\frac{\sigma(x(t_1)-x_\sigma(t_1))}{h^2}
          +\int_0^{t_1}(1-\sigma w_3)\,\dd t+O(h^2 L^2).
\end{equation}

The first term on the right is at least $-h^{298}$
by \eqref{e:unique-front}. For
$\sigma z\ge\varepsilon_h$ it is $O(h^{298})$.
In fact $p_3(t_1)=z+O(hL)$ and
$|\pi(t_1)|\lesssim h^{-62}$. For the latter
start with \eqref{e:trapped-coordinates} and
integrate the covector equation as in
\eqref{e:all-coarse}, using $\mu N_0\lesssim1$.
Thus $\sigma\pi_x(t_1)\gtrsim h^{-2}|z|$
by the tilt estimate, and the argument after
\eqref{e:unique-delay} gives
$|w-\sigma e_3|\le h^{310}$ up to $s_*$.
Here $\mu\le C h^{-67}$, which is absorbed in
the $h^{400}$ bound of \eqref{e:unique-rows}.

For this sign and size of $z$, integration of
\eqref{e:endpoint-motion} gives
\[
     \frac{\sigma(x-x_\sigma)}{h^2}
          =\log\frac{1+|z|}{2|z|}
                     +O(\varepsilon_h/|z|).
\]
The integral of $1-|z|/H^0$ over $[0,\infty)$
is the logarithm here, and the tail after $t_1$
costs $O(e^{-2t_1}/z^2)$. Exponentiating gives
the stated additive error in $R_\sigma$.
The other end then contributes exponentially
little since $R_+R_-=\exp((x_+-x_-)/h^2)$.

If $|z|<\varepsilon_h$, then up to
$t=\log(1/\varepsilon_h)$ we have
$|w_3|\lesssim\varepsilon_h e^t$ by
\eqref{e:endpoint-motion}. The integral in
\eqref{e:endpoint-front} is therefore at least
$\log(1/\varepsilon_h)-C$ for either sign.
This proves \eqref{e:endpoint-parameters} also
in this case.

\smallskip\noindent\emph{The boundary.}
By Theorem~\ref{t:ideal-past}, at each point
of $\overline P\cap H_i$ we can use a realizing
geodesic, taking a null generator on $\partial P$.
Each reaches the next observation by
\eqref{e:trapped-domain} and its proof.
In particular \eqref{e:endpoint-direction}
follows for every causal geodesic as stated by
solving the first two equations of
\eqref{e:endpoint-parameters} for $u$. Also
\[
    S=1-\frac{1-|u|^2}{(1+|z|)^2}
                   +O(\varepsilon_h)
\]
gives \eqref{e:endpoint-lifetime} on $\overline P$
and $S=1+O(\varepsilon_h)$ on the boundary.

The inner region $S<1-C\varepsilon_h$ for large
fixed $C$ is connected by convexity and meets
$P$. Indeed the maximum of $T$ on the section
is positive and attained away from its edges
by \eqref{e:trapped-domain}. A geodesic realizing
this maximum leaves normally by first variation,
so $S=O(\varepsilon_h)$ there. The whole inner
region is thus in $P$. This proves
\eqref{e:endpoint-lifetime} everywhere.

On $|S-1|\le1/4$, $|\nabla S|\asymp1$ and
$\nabla^2 S$ is bounded uniformly since at most
one of $R_\pm$ is appreciable. The flow of
$W=\nabla S/|\nabla S|^2$ gives coordinates on
this region with $S-1$ as flow time. On $S\le2$,
in the frame order $1,2,3$, we have
\begin{equation}\label{e:endpoint-frame}
      D_a=-\partial_{Y_a}+O(h),\qquad
                  D_3=\partial_X+O(h).
\end{equation}
Indeed this follows as for \eqref{e:endpoint-short}
using $q\partial_x\mathcal D=O(h)\mathcal D$
at entry. In particular at boundary points,
\begin{equation}\label{e:endpoint-normal}
          (D_i S)_{i=1}^3=-(2-R)u+O(\varepsilon_h)
\end{equation}
for the velocity of \emph{every} null generator
there. Thus $\g(n+u_i e_i,W)\le-cN$.

We give the graph argument since an achronal
boundary can have more than one generator through
a point. At a boundary point $p$, a sufficiently
short displacement along $-W$ puts the point
chronologically before a fixed short future
point on a generator from $p$, by first variation
of the signed squared interval in a convex
normal neighbourhood. Hence the displaced point
lies in $P$. A sufficiently short displacement
along $W$ puts the point outside $\overline P$.

In fact if $p'$ so obtained lies in $\overline P$,
use the realizing geodesic or generator from
$p'$ with tangent $U'=n+u_i e_i$ there.
Equation \eqref{e:endpoint-normal} still holds
at $p'$ by \eqref{e:endpoint-direction}, and
$\g(U',W)\le-cN$. The signed squared interval
from $p'$ to $\exp_{p'}(\delta U')$ is nonpositive
for small fixed $\delta>0$. Its derivative in
the first point along $-W$ is
$2\delta\g(U',W)<0$, uniformly for nearby $p'$
at fixed step. This puts $p$ in $P$, a
contradiction. Each flow line therefore meets
the boundary exactly once in the collar, and the
height is continuous and $O(\varepsilon_h)$.

For two nearby boundary points $p,p'$ we can
use a short fixed null segment at $p$ in the
same comparison. Since $p'$ cannot be strictly
before its future endpoint, in the scaled
coordinates
\[
          \g(n+u_i e_i,p'-p)\le C_i |p'-p|^2
\]
at $p$. Combine this with
\eqref{e:endpoint-frame} and \eqref{e:endpoint-normal}
and interchange the points to get
\[
 |S(p')-S(p)|\le C\varepsilon_h|p'-p|
                                      +C_i' |p'-p|^2.
\]
Here the quadratic constants may depend on the
step. Locally absorb the quadratic term into
the linear bound, and then the difference of
heights into the left side using the uniform
flow bounds. This gives the asserted Lipschitz
constant by integration along paths on $S=1$.

The intrinsic and chord distances on the model
surface are uniformly comparable at small
distances by the gradient and Hessian bounds.
For separated points use the height bound itself.

\smallskip\noindent\emph{Volumes.}
Put $B_h=(x_--x_+)/h^2\sim2\cdot3^{1/3}/h^2$.
In the scaled coordinates $\gamma$ has matrix
$N_0^2(I+O(\sqrt h))$ by \eqref{e:endpoint-frame}.
The area of $S=1$ in the Euclidean metric is
\[
    2\pi\int_{R\le1}\sqrt{1-R+(\partial_XR)^2/4}\,\dd X
                              \sim 2\pi B_h .
\]
Indeed $R$ and its derivative tend uniformly
to zero on removing two end intervals of length
$L$, and the integrand stays bounded. The
graph changes this area by a factor
$1+O(\varepsilon_h)$ by the flow and Lipschitz
bounds. Similarly the enclosed Euclidean volume
is asymptotic to $\pi B_h$. On the middle interval,
\eqref{e:endpoint-lifetime} reduces to
$T^2/N_0^2=1-|Y|^2+o(1)$ inside the past.
This proves the two section asymptotics and
the distribution there.

At fixed $t\ge0$, use the part of the time
slice between $H_i$ and $H_{i+1}$ reached from
$H_i$ and lying in $P$. Its section asymptotics
are the same with $N_0$ replaced by $e^{-t}N_0$.

To see this, use the same inner box in the
normal labels at $t$. On every bounded time
interval it lies inside the evolution region
by \eqref{e:slab-first} and the spatial margins.
For a point of the past reached from $H_i$
the whole vertical segment back to entry
has labels in its interior by retreat. Conversely
points of the box are reached vertically.
Repeat the argument starting at $t$, replacing
$x_\sigma$ by $x_\sigma(t)$ and $Y$ by $e^t Y$.
The shifts in $X$ are bounded. In
\eqref{e:endpoint-short} the factor is now
$e^{-(t'-t)}$ relative to $e^{-t}\mathcal D$
at times $t'\ge t$, and in
\eqref{e:endpoint-frame} the residual $D_3^y$
costs $O(h^{100})$ before inverting the short
rows. All estimates through the graph argument
hold with constants uniform on compact intervals
of starting times.

For domination up to the next entry, project
vertically to $P\cap H_i$ as above. By harmonic
time the spacetime density relative to the
entering volume and $\dd t$ is $N_t^2/N$.
This is at most $C N_0 e^{-t}$ up to
$\theta h^{-2}$ by the proof of
\eqref{e:ideal-affine}. Beyond this time its
integral is exponentially small compared with
$N_0$ by the same proof. Contributions from
later steps are negligible by \eqref{e:affine-entry}
and \eqref{e:central-scale}.

These steps exhaust the set in
\eqref{e:endpoint-volumes} since each of its
points can be joined along a causal path from
$H_i$ to an arbitrarily late box. Thus the time
integral for the four-volume contributes the
factor $\int_0^\infty e^{-4t}\,\dd t=1/4$
in units of $N_0|P\cap H_i|_3$. The limiting
fraction for the time remaining is
\[
       4\int_0^\infty e^{-4t}(1-r^2e^{2t})_+\,\dd t
                              =(1-r^2)^2 .
\]
\end{proof}
\subsection{The sky of a fixed endpoint}
\label{s:endpoint-sky}

We can fix the endpoint before prescribing a
velocity. At the two ends of the section the
available fraction of directions tends to one.
Each of the resulting massive observers maximizes
proper time. At light speed we obtain regular pieces of
the boundary and a relation between their two
null expansions and solid angle.

Use the optical frame of the observation itself.
In \eqref{e:endpoint-shape} freeze the two short
rows at the appropriate end and translate $X$,
\begin{equation}\label{e:sky-coordinates}
 \begin{aligned}
     \mathcal D_\sigma&=\mathcal D(x_\sigma,y_*),&
     X'&=X-x_\sigma/h^2,\qquad
       Y'=\mathcal D_\sigma^{-t}(y_*-y),\\
     \mathbf m_\sigma&=\frac{\mathcal D_\sigma^{-t} Z^y}
                   {|\mathcal D_\sigma^{-t} Z^y|}.
 \end{aligned}
\end{equation}
Here $Z$ is the next axis of \eqref{e:axis-direction},
taken at the successor centre, in the straightened
labels of \eqref{e:trapped-coordinates}. The unit
two-vector $\mathbf m_\sigma$ measures its transverse
projection in the frozen coframe. For $0<\delta<1/8$
let
\[
    \mathcal V_\delta=\{u=(u_\perp,z)\in\RR^3:
         |u|\le1,\quad |z|\ge\delta,\quad
        |\mathbf m_{\sgn z}\cdot u_\perp|\ge\delta\}.
\]
These sets omit a fraction $O(\delta)$ of both
the unit velocity ball and the sky $|u|=1$.

\begin{theorem}\label{t:endpoint-sky}
For each fixed $\delta$ and all sufficiently
late observations of the path, every
$u\in\mathcal V_\delta$ gives a unique launch
point in $H_i$ from which the geodesic with
tangent $n+u_a e_a+z e_3$ has terminal past
$P_\omega$. Here $a=1,2$. This is the only
future causal geodesic to the endpoint from
that point, up to parametrization. For $|u|<1$
it realizes $T_\omega$, and for $|u|=1$ it is
an achronal generator of $\partial P_\omega$.
These assertions and the estimates below hold
also on the original Cauchy surface of
Theorem~\ref{t:central-entry} for small initial $h$.

The launch map is a $C^3$ embedding up to and
including light speed. With $\sigma=\sgn z$ it
satisfies
\begin{equation}\label{e:sky-map}
     (X',Y')=\left(
           \sigma\log\frac{1+|z|}{2|z|},
                   \frac{u_\perp}{1+|z|}
                  \right)+o_{C^3}(1).
\end{equation}
In the indicated normalization of the tangent,
\begin{equation}\label{e:sky-length}
                \Delta/N_0=\frac1{1+|z|}+o_{C^2}(1).
\end{equation}
On the image the squared time remaining is
$C^3$ from the interior up to the null boundary,
with
\begin{equation}\label{e:sky-time}
        T_\omega^2/N_0^2
           =1-e^{-\sigma X'}-|Y'|^2+o_{C^3}(1).
\end{equation}

On the light part of this image take $\nu$
outward from the past in the section. With the
normalization of \eqref{e:trapped-mass}, pulling
area back to solid angle $\dd\Omega$,
\begin{equation}\label{e:sky-curvatures}
 \begin{aligned}
      N_0\theta_-&=-2(1+|z|)+o(1),&
      N_0\theta_+&=2|z|(1+|z|)+o(1),\\
       \frac{\dd A}{N_0^2}
           &=\frac{(1+o(1))\,\dd\Omega}{|z|(1+|z|)^2},&
        \theta_+\theta_-\,\dd A&=(-4+o(1))\,\dd\Omega .
 \end{aligned}
\end{equation}
All errors tend uniformly to zero as $h\to0$.
\end{theorem}

The component $z$ drives motion across the
present box. The other restriction ensures
incidence on the next reversal after the change
of axes. It appears to exclude a neighbourhood
of each pole $u=\pm e_3$, where the observers
of Theorem~\ref{t:central-observers} accumulate
at late entries. To include these observers
we locate the zero of the second projection
more accurately.

\begin{theorem}\label{t:thin-caps}
There is a fixed $\alpha>0$ with the following
property. For $|u|\le1$, $\sigma z\ge\delta$
there is a function
\[
      g_\sigma(u)=\mathbf m_\sigma\cdot u_\perp
                                 +o_{C^3}(1)
\]
determined by the first step up to $s_*$ and
the new axis. All the conclusions of
Theorem~\ref{t:endpoint-sky} hold on
\begin{equation}\label{e:sky-strip}
       \sigma z\ge\delta,\qquad
       |g_\sigma(u)|\ge \bar h^\alpha,\qquad |u|\le1 ,
\end{equation}
where $\bar h$ is the scale of the successor.
For each sign the omitted strip has measure
$O_\delta(\bar h^\alpha)$ both in the velocity
ball with $\sigma z\ge\delta$ and on its light sphere.

The resulting rays have asymptotic momentum
$b\notin V_2$ in Theorem~\ref{t:all-rays} below.
Conversely every ray with $b\notin V_2$ lies
in these charts at every sufficiently late entry.
Thus each such ray has a tail maximizing proper
time to the endpoint or generating its null
boundary.
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{t:endpoint-sky}
and~\ref{t:thin-caps}]
All estimates of Section~\ref{s:endpoint-shape}
through \eqref{e:endpoint-parameters} apply also
at the first observation. In fact now
$N/N_0=1+O(h)$ with $N_0=1+O(h)$, by
\eqref{e:central-inclination}. Only the lower
bound $N_0\ge h^{67}$ and a constant upper bound
are needed for the argument on the step. The
same applies to the retreat in the proof of
\eqref{e:trapped-past}.

\smallskip\noindent\emph{A family from the successor.}
Work with the slightly larger domains
$\sigma z\ge\delta/2$, $|u|\le1$.
Rescale the initial tangent by $1/N_0$ and
take
\[
                M=1-|u|^2,\qquad \mu^2=M/N_0^2.
\]
Using squared mass as a parameter will allow
differentiation at light speed. Write $w_\sigma$
for the trajectory defining $x_\sigma$, use $t_1$
of \eqref{e:trapped-past} and let
\[
       l_\sigma=\exp\left(-\int_{h^2t_1}^{s_*}
              \sigma\partial_x q(s,w_\sigma(s))\,\dd s\right)
                                \asymp1
\]
in $s$ units. Choose any point $\bar w$ of
the next box. At its location $w_f$ in the
straightened old labels prescribe
\begin{equation}\label{e:sky-terminal}
        \pi_x^f=h^{-2}l_\sigma c_3,\qquad
               \pi_y^f=\mathcal D_\sigma^{-1}c_\perp ,
\end{equation}
where $c=(c_\perp,c_3)$ ranges over a small
fixed ball about $u$. We first use independent
variables $c,M$, $0\le M\le1$. Put
\[
    \rho=\bar h^\alpha,\quad
    D_\sigma=|\mathcal D_\sigma^{-t} Z^y|,\quad
    g(c)=\pi^f(Z)/D_\sigma
          =\mathbf m_\sigma\cdot c_\perp+
               \frac{l_\sigma Z^x}{h^2 D_\sigma}c_3 .
\]
Take $\alpha$ sufficiently small, in particular
$\alpha<\omega/10$ with $\omega$ as in
\eqref{e:null-sign}, and $q_*\le\rho^{20}$ by
\eqref{e:central-time} and the exponential
bound for $q_*$ in Section~\ref{s:shear-return}.
Consider also a truncated flight which prescribes
the same covector at the centre $w_*$ at $s_*$
and runs back from there. For this flight
we impose no restriction on $g$.

For the full flight suppose first that $|g(c)|\ge\rho/4$.
By \eqref{e:axis-direction},
$|Z^y|\gtrsim h^{5/2+\rho_*}$ since straightening
costs $O(h^5|Z|)$. Thus
\[
     D_\sigma\ge h^{-55},\qquad
           |\pi^f(Z)|\ge \rho h^{-55}/4
\]
by \eqref{e:trapped-coordinates}. The longitudinal term is only
$O(h^{-1})$.

In the new chart
$|\bar\pi_x|\gtrsim\bar h\rho h^{-55}$ and
$|\bar\pi_\beta|\le C\bar h^{3/2}h^{-62}$
by the column estimates in the proof of
\eqref{e:fixed-coordinate-cone} and
\eqref{e:central-curve-columns}. In particular
the incident and mass conditions in
Proposition~\ref{p:fixed-coordinate} hold.

Integrate back to $t_1$ with $w_f$ as above.
We claim, with errors through three derivatives
in $c,M$,
\begin{equation}\label{e:sky-transfer}
 \begin{aligned}
      |w(t_1)-w_\sigma(t_1)|&=O(h^{70}),\\
      h^2\pi_x(t_1)&=c_3+O(h^{25}),&
      \pi_y(t_1)&=\pi_y^f+O(h^{-2}).
 \end{aligned}
\end{equation}
Derivatives involving $w_f$ through the same
total order are bounded by a fixed power of
$1/h$. Positions for the backwards problem
are always in the comparison by retreat.

On $0\le v\le20\Pi$ the flow in the old labels
differs from the identity by $O(\rho^{12})$
with these derivatives. At order zero the estimate
holds even without a bound from below on $|g|$,
by \eqref{e:central-beam-final} in the Hamilton
equations, with polynomial costs for $\mu$ and
$|\pi^f|$. Under the restriction on $g$, as in
the proof of \eqref{e:all-difference}, use both
ends of the interval to get
\[
             H_v\gtrsim q_* e^{-v}+\rho\bar h^3.
\]
At $v=0$ the longitudinal row sees
$\pi_x$ of size comparable to $h^{-2}$, since
the tilt costs $O(h^{100})$ in these labels.

For differentiation let $A$ bound the optical
rows and $N_v/N_0$ through four spatial
derivatives. It satisfies \eqref{e:central-beam-final}
up to polynomial factors in $1/h$. Indeed the
bounds there use the change of labels at $s_*$,
the damped rows, and the integrated trace
equation, all available through these orders
by \eqref{e:return-flat-gap} and the proof of
\eqref{e:axis-slope}. When taking up to three
derivatives of the Hamiltonian vector field
allow a cost $C h^{-C}A(1+A/H_v)^7$. To see
this, derivatives of the squared Hamiltonian
are bounded by $C h^{-C} A^2$, including those
in $M$. Apply the chain rule for its square
root through order four. Raise the two terms
of \eqref{e:central-beam-final} to the eighth
power separately, using the corresponding two
lower bounds for $H_v$ in the denominator.
Since $3\log(1/\bar h)\le\Pi+O(L)$ by
\eqref{e:affine-transfer} and \eqref{e:axis-slope-gain},
the integral is bounded by
\[
      C h^{-C}\big(q_*+\rho^{-7} e^{-(1-C\nu)\Pi}\big)
                                              =o(\rho^{12}).
\]
Differentiating the flow successively proves
the assertion.

From $s_*$ back to $h^2t_1$ put
$S_0=\diag(1,h^{66},h^{66})$, $P=h^2 S_0\pi$ and
$\mathcal H=h^2 H_s$. In the range $|P|\le C$,
$\sigma P_x\ge c_0>0$,
\[
                \mathcal H=q(\sigma P_x+O(h^{33}))
\]
through four derivatives in $P,w,M$.

Indeed use \eqref{e:unique-rows}. The same
estimates apply through four derivatives, since
the fixed interval estimates, the inverse clock
in Section~\ref{s:long-cone}, \eqref{e:long-tilt}
and the decay of transverse errors apply through
these orders. In the lapse bound the factor
$1/N_0\le h^{-67}$ is harmless. In particular
$\int\|q\|_{C^4}\,\dd s\le C$, using the
polynomial bounds on logarithmic derivatives
where $q$ decreases exponentially.
The equations are $w'=S_0\mathcal H_P$ and
$P'=-S_0\mathcal H_w$. Comparison with the
longitudinal equation gives bounded derivatives
through order three, preserves the stated range
with suitably chosen constants, and yields the
second line of \eqref{e:sky-transfer}. For $P_x$
the leading equation is $P_x'=-\sigma q_x P_x$,
giving exactly the factor $l_\sigma$ from the
trajectory $w_\sigma$. For the transverse
momentum use the factor $h^{66}$ on the right.
For the first line note more precisely that
$\mathcal H/q$ is the norm with longitudinal
component $P_x+h^{-66}(D_3^y/q)P_y$ and remaining
squared norm $O(h^{600})$ through four derivatives,
by \eqref{e:unique-rows}. Its $P_x$ derivative
differs from $\sigma$ by $O(h^{600})$ and the
transverse velocity costs $O(h^{100})q$.
This proves \eqref{e:sky-transfer}.

\smallskip\noindent\emph{The initial flight.}
On $[0,t_1]$ use coordinates $(X',Y')$ with
momenta $\xi=h^2\pi_x$, $k=-\mathcal D_\sigma\pi_y$.

Uniformly for $|X'|+|Y'|\le C(1+t_1)$ we have
\[
 \begin{aligned}
      D_3&=\partial_{X'}+O(h^2 L),\\
      D_a&=e^{-t}(-\partial_{Y'_a}+O(hL)),\\
      N_t/N_0&=e^{-t}(1+O(\sqrt h)).
 \end{aligned}
\]
All three estimates hold through four spatial
derivatives in these variables. For the short
rows use \eqref{e:endpoint-short}, now with the
fixed argument $x_\sigma$. In differentiating
at entry, each $X'$ derivative acts by
$h^2\partial_x$ and $q\partial_x\mathcal D=O(h)
\mathcal D$ with the same coefficient bounds
after differentiation by the bracket. A $Y'$
derivative gains $O(h^{58})$ before multiplication
by the inverse. Evolution at fixed labels uses
\eqref{e:slab-first} as before. For the lapse use
also \eqref{e:axis-slope}.

On compact momentum sets with $\sigma\xi$
bounded below by a positive constant, the
Hamiltonian therefore differs by $O(\sqrt h)$
through four derivatives from
\[
         \big(\xi^2+e^{-2t}(|k|^2+M)\big)^{1/2}.
\]
The latter flow has bounded derivatives of
orders one through three on the full interval,
since the velocity differs from
$(\sigma,0,0)$ by $O(e^{-2t})$ with derivatives.
Comparison of the equations including their
first three variations thus costs
$O(\sqrt h(1+t_1)^C)=o(1)$ by integration.
The estimates keep the solution in the indicated
region by continuation, taking its constants
with room.

Since $(X',Y')(t_1)=(\sigma t_1,0)+o_{C^3}(1)$
by \eqref{e:sky-transfer} and the speed used in
\eqref{e:endpoint-front}, integration as
in \eqref{e:endpoint-parameters} yields, at launch,
\begin{equation}\label{e:sky-inverse}
 \begin{aligned}
   (N_0/N)D\pi&=c+o_{C^3}(1),\\
   (X',Y')&=\left(\sigma\log\frac{E+|c_3|}{2|c_3|},
                    \frac{c_\perp}{E+|c_3|}\right)
                                    +o_{C^3}(1),
     \qquad E=(|c|^2+M)^{1/2}.
 \end{aligned}
\end{equation}
Derivatives involving $w_f$ still cost at most
$h^{-C}$, because all scalings in this part of
the proof are polynomial. Formula \eqref{e:sky-inverse}
holds for both flights. At order zero their two
outputs at the same $(c,M)$ differ by $O(\rho^{10})$
without any projection restriction. Indeed at
$s_*$ the difference is $O(\rho^{12})$, including
the change of terminal position from $w_*$ to
$w_f$, and the preceding flow costs at most
$h^{-C}$ by the same estimates. Join the positions
at $s_*$ in the scaled coordinates of
\eqref{e:return-flat-gap}, where the reference
point and the backwards flight both lie in the
inner interval at $v=0$, as in the proof of
\eqref{e:central-beam-final}. All intermediate
positions retreat to entry with the same margins.

Set $M=1-|u|^2$. For the truncated flight solve
the first equation for left side $u$. There is a
unique solution $c^\circ(u)=u+o_{C^3}(1)$ in
the prescribed ball. Put
\begin{equation}\label{e:sky-projection}
       g_\sigma(u)=g(c^\circ(u))
\end{equation}
and write $G^\circ(u)$ for the corresponding
$(X',Y')$. This defines the advertised function.
Its derivative in the direction $\mathbf m_\sigma$
is $1+o(1)$, also in the coordinates $u_\perp$
on the light sphere since $|z|\ge\delta/2$.
This proves the measure bounds.

For $|g_\sigma(u)|\ge \rho/2$, throughout
$|c-c^\circ(u)|\le\rho/8$ we have $|g(c)|\ge\rho/4$.
On this ball the first equation for the full
flight has derivative $I+o(1)$ in $c$ and residual
$O(\rho^{10})$ at the centre. Hence it has a
unique solution there and $c=u+o_{C^3}(1)$.
This accounts for every geodesic to $\bar w$
with the given initial velocity. Indeed any such
geodesic starts within bounded $(X',Y')$ by
\eqref{e:endpoint-parameters}. Its initial
$(\xi,k)$ are $(z,-u_\perp)+o(1)$ with the
normalization by $1/N_0$. The forward comparison
just given retains these momenta to $o(1)$ up to
$t_1$. From there the equations for $P$ with
\eqref{e:unique-front} give
$P_x(s_*)=l_\sigma z+o(1)$ and a change
$O(h^{-2})$ in $\pi_y$.

The remaining absolute momentum change is
exponentially small by \eqref{e:central-beam-final},
independently of its direction. Hence the final
momentum is of the form \eqref{e:sky-terminal}
with $c=u+o(1)$. Comparing at order zero with
the truncated problem and inverting the first
equation there gives
\begin{equation}\label{e:sky-closeness}
       |c-c^\circ(u)|+|(X',Y')-G^\circ(u)|\lesssim\rho^{10}
\end{equation}
even for geodesics in the omitted strip.

\smallskip\noindent\emph{Dependence through infinitely many steps.}
Let $G(u,\bar w)$ denote the resulting launch
position in $(X',Y')$. The estimates just proved
give \eqref{e:sky-map} for $G$ at fixed $\bar w$,
and every derivative through third order involving
at least one $\bar w$ derivative costs at most
$\bar h^{1/2}$. Indeed the derivatives of
$w_f(\bar w)$ of orders one to four cost at
most $\bar h e^{C\nu\Pi}$ by the chart construction.
For the new covector $\bar\pi$ the derivatives
through third order divided by $|\bar\pi|$
are at most $h^{-C}/\rho$, and at most $\bar h^{1/2}$
when a $\bar w$ derivative is present. Here
use $|\bar\pi|\gtrsim\bar h\rho h^{-55}$ and
$\|\partial_{\bar w}^l w_f\|\le\bar h^l e^{C\nu\Pi}$
for $2\le l\le4$. This proves
\eqref{e:fixed-coordinate-graph} as well.

For clarity we give the differentiability
argument for the limiting launch. Starting in
box $i+1$ iterate the graphs and inverse maps
of Proposition~\ref{p:fixed-coordinate} with $u$
as parameter. Write
$w_j=I_j(u,w_{j+1})$ for the inverse at step $j$.
We have
\begin{equation}\label{e:sky-inversions}
 \begin{aligned}
    \|\partial_{w_{j+1}} I_j\|&\le h_{j+1}^{1/2},&
    \|\partial_{u,w_{j+1}}^k I_j\|&\le C^{j-i} h^{-C}\rho^{-k}
                       \qquad (1\le k\le3).
 \end{aligned}
\end{equation}

The first bound is \eqref{e:fixed-coordinate-inverse}.
For the second, the flow before the change of
labels has bounded derivatives of orders one
to three in the positions, momenta divided by
$P_j=|\pi_j|$ and $M$, with $P_j$ frozen at
the point of differentiation. To check this,
$N_{0,j}/(N_0 P_j)\le h_j^{10}$ at all these
steps. Indeed the stronger bound with $10$
replaced by $20$ holds on the first such box,
and persists since
$P_{j+1}\gtrsim h_j h_{j+1}P_j$ and
$N_{0,j+1}/N_{0,j}\le h_{j+1}^{50}$ by
\eqref{e:affine-transfer}. Apply the proof of
\eqref{e:central-beam-cost} to
$(D,N/(N_0 P_j))$ through four derivatives.
Up to $s_0$ these coefficients are bounded in
$s$ units and $H_s/P_j\gtrsim1$. On
$[s_0,s_*]$ they cost $C(1+s)^C q$ and
$H_s/P_j\gtrsim q$. To use four derivatives
in the lapse bound there, absorb four factors
from logarithmic derivatives in the exponential
decay, choosing the small growth rate $\gamma_0$
as in that proof. On both intervals the chain
rule bound used after \eqref{e:sky-transfer},
now in the scaled momenta, is therefore
integrable with a uniform constant. In $v$
units use that same argument with $H_v/P_j
\gtrsim q_*e^{-v}+h_j\bar h_j^3$ from
\eqref{e:affine-switch}, where $\bar h_j=h_{j+1}$.
This proves the derivative bounds for the flow.

For each $1\le k\le3$, let $Q_{k,j}$ bound
all derivatives of order $k$ of $\pi_j(u,w_j)$
relative to $P_j$. Inverting the position map
at fixed $u$ costs a bounded factor by
\eqref{e:fixed-coordinate-diff}. Thus at
order $k$ the derivatives of $I_j$ and the
new $Q_{k,j+1}$ are bounded by
\[
        C Q_{k,j}+C\sum \prod_{1\le\ell<k}(1+Q_{\ell,j})^{a_\ell}
             \qquad \left(\sum_{1\le\ell<k}\ell a_\ell\le k\right).
\]
Indeed the highest derivatives enter linearly.
For the new momentum the transposed chart
differential costs $C h_j h_{j+1}$ also after
three derivatives by the column and higher
derivative bounds above, absorbing the division
by $P_{j+1}/P_j$. Induction on $k$ gives
\eqref{e:sky-inversions}. In the second bound
the exponent $k$ on $1/\rho$ may be replaced
by the number of $u$ derivatives. Indeed give
each such derivative a factor $\rho$ throughout
the induction. The initial bounds then cost
only $h^{-C}$, since derivatives in the position
alone are already bounded at the successor.

Stop in box $m$ at any fixed point and invert
backwards. For every $j>i$ the positions converge
as $m\to\infty$ by the first bound of
\eqref{e:sky-inversions}, independently of the
chosen points. Their derivatives in $u$ through
order three converge as well, with bounds
$C^{j-i}h^{-C}\rho^{-k}$ at order $k$.
Indeed at each order the highest derivative of
the following position has multiplier of norm
at most $h_{j+1}^{1/2}$ and the other terms
are bounded by $C^{j-i}h^{-C}\rho^{-k}$ by induction.
The resulting series after substitution has a
uniformly small tail, and its finite parts
converge by the same induction. Composing at
$j=i+1$ with $G$, all terms differentiating
the position argument thus cost at most
$C h^{-C}\bar h^{1/2}\rho^{-3}=o(1)$.
This proves \eqref{e:sky-map} in $C^3$.

The limiting geodesic follows the path by
compactness at each finite depth. The uniqueness
at the first step and at every subsequent graph
inversion gives uniqueness of the point for
the specified velocity. Conversely the leading
map in \eqref{e:sky-map} has a smooth inverse
with bounded derivatives on the indicated sets,
obtained by recovering $|z|$ from $X'$ and then
$u_\perp$ from $Y'$. Thus $G^\circ$ is uniformly
bi-Lipschitz on the entire truncated velocity
domain by the derivative estimate and convexity.
From a point in the image of \eqref{e:sky-strip}
any geodesic to the same endpoint has initial
velocity agreeing to $o(1)$ with the specified one
by \eqref{e:endpoint-direction}. It therefore
belongs to the truncated domain. Formula
\eqref{e:sky-closeness} gives agreement to
$O(\rho^{10})$. The short chord joining these
velocities stays in $|g_\sigma|\ge\rho/2$, so
\eqref{e:sky-map} in $C^1$ gives exact agreement
by integration. Theorem~\ref{t:ideal-past} now
shows that the timelike geodesics realize the
remaining time and the light rays start at
boundary points and are generators.

The incident conditions at the successor persist,
giving $b\notin V_2$ by Theorem~\ref{t:all-rays}.
Conversely, for each such $b$ at late entries
we have $|z|=1+o(1)$ by the incident conditions
and \eqref{e:return-rows}. In the normalization
of the flight, $|\pi^i|\asymp|\pi_x^i|\asymp h^{-2}$.
Then $|\pi^f(Z)|\gtrsim h^{-1}$ by
\eqref{e:axis-direction}, \eqref{e:all-linear}
and the cone bound. Since $D_\sigma\le h^{-62}$,
\eqref{e:sky-closeness} implies
$|g_\sigma(u)|\ge c h^{61}-O(\rho^{10})>\rho$
at every sufficiently late entry.

\smallskip\noindent\emph{Length at the light sphere.}
Write $w=w(u)$ for the launch point. The affine
length $\Delta$ in the normalization of the
theorem is continuous up to $M=0$ by continuous
dependence on every finite segment and the
uniform tail estimate \eqref{e:ideal-affine}.
In the interior $T_\omega(w)=\sqrt M\,\Delta$ and
\begin{equation}\label{e:sky-variation}
   \sqrt M\,\dd(T_\omega(w))=\gamma(u_i e_i,\dd w).
\end{equation}
For example vary the initial point of a short
piece of the realizing ray with its other end
fixed. Its length plus the remaining time at
that end gives a smooth lower support for $T_\omega$
with the indicated derivative.

The supports can be taken with locally bounded
second derivatives, and their gradients vary
continuously, so interchanging nearby points
proves differentiability.

Use $(M,v)$ as parameters with
$v=(g_\sigma(u),\mathbf m_\sigma^\perp\cdot u_\perp)$
and $\mathbf m_\sigma^\perp$ a perpendicular unit
vector. At fixed $v$ these coordinates extend
down to $M=0$. Indeed decreasing $M$ increases
$|z|$ since the change from the coordinates
$(M,u_\perp)$ is a fixed rotation in the last
pair up to $o_{C^3}(1)$, and the strip restriction
is preserved.
By \eqref{e:sky-variation} and the zero boundary
value,
\[
       \frac{\Delta}{N_0}
           =\int_0^1\frac{B(aM,v)}{\sqrt a}\,\dd a ,
       \qquad
       B(M,v)=\frac{\gamma(u_i e_i,\partial_M w)}{N_0}.
\]
The coframe in units $N_0$, in the coordinates
of \eqref{e:sky-map}, is
$(-\dd Y'_1,-\dd Y'_2,\dd X')+o_{C^2}(1)$
by the initial flight estimates. Inserting the
leading map gives
$B=(1+|z|)^{-1}/2+M\partial_M(1+|z|)^{-1}
+o_{C^2}(1)$ by differentiation. This proves
\eqref{e:sky-length} also at the boundary.
Since $\dd(T_\omega^2)=2\Delta\gamma(u_i e_i,\dd w)$,
the squared time estimate holds through three
derivatives by inversion of \eqref{e:sky-map}.

\smallskip\noindent\emph{The null expansions.}
At $|u|=1$ the outer normal has frame
components $-u$ by \eqref{e:sky-variation} for
the square and the sign of the interior. With
$b=|z|$ the model surface
$e^{-\sigma X'}+|Y'|^2=1$ has principal curvatures
$1+b$ and $b(1+b)$, in the angular and meridian
directions respectively. Indeed divide the
tangential Hessian of the left side by the
gradient norm $2/(1+b)$, using that the squared
$X'$ component of the meridian tangent is $1-b^2$.
The unit normal in the limiting Euclidean frame
is $-u$, so the product of these curvatures
multiplies area to give solid angle. The coframe
comparison and \eqref{e:sky-map} give the same
formulas to $o(1)$ in units of $N_0$. The trace
of the slice second fundamental form on the
surface in these units is $-(1-b^2)+o(1)$ by
\eqref{e:return-entry}. Taking the sum and
difference gives \eqref{e:sky-curvatures}.
\end{proof}
\section{The volume of the last diamond}
\label{s:diamond-density}

A point near the lateral boundary of the past
can have very little time left even in units of
the local lapse. The volume of the diamond from
that point to the singular endpoint measures the
fourth power of this shorter time, with the same
coefficient as in Minkowski space.

\begin{theorem}\label{t:diamond-density}
Let $P=P_\omega$ be as in Theorem~\ref{t:ideal-past}.
For any fixed $a>0$ take $p\in P\cap H_j$ with
$T_\omega(p)\ge h_j^a N_{0,j}$, where $N_{0,j}$
is the supremum of the entering lapse. Uniformly
as $j\to\infty$,
\begin{equation}\label{e:diamond-density}
      |I^+(p)\cap P|_4\sim\frac{\pi}{24}T_\omega(p)^4 .
\end{equation}
This holds also on $P\cap J^+(H_j)$ at any bounded
entering time $t\ge0$, with the same lower bound.

On every timelike geodesic following $\omega$
these conclusions hold at the indicated times
without a separate hypothesis on $T_\omega$.
The proper time left on the geodesic is then
asymptotic to $T_\omega$. This includes both
incident families and the exceptional momenta
in $V_1$ of Theorem~\ref{t:all-rays}.
\end{theorem}

\begin{proof}
Write $h=h_j$, $N_0=N_{0,j}$ and $L=\log(1/h)$.
Use as reference any timelike geodesic following
$\omega$ and let $p$ be its point at $t_b$ with
$0\le t_b\le C$. Write $N_e$ for the lapse on it
at entry. Normalize its Hamiltonian by $H_t(0)=1$
and put
\[
        M=\mu^2N_e^2=1-|u(0)|^2 ,
\]
where $u$ is the spatial velocity in the frame.
We will prove both assertions for $M\ge h^A$
with any fixed $A>0$.

Indeed a geodesic realizing $T_\omega(p)$ can
be extended back to $H_j$ by retreat. Its proper
time from entry is at most $C N_e\sqrt M$
by \eqref{e:ideal-affine}. Thus for the points
in the theorem we can use $A=2a+1$. For a fixed
timelike geodesic, in any one affine normalization
$|\pi_j|$ stays bounded by \eqref{e:all-momentum}
and the chart bounds there. Hence $H_t(0)\lesssim h^2$
in that normalization, by \eqref{e:return-entry}.
Since $N_e\gtrsim h^{67}$ by \eqref{e:affine-entry}
and $\mu>0$, the normalized $M$ is at least
$h^{131}$ at late steps.

\smallskip\noindent\emph{Holding the short coordinates fixed.}
Take $J>A+100$ and $t_1=A_0L$ with $A_0$
sufficiently large depending on $J$. Use the
coordinates of \eqref{e:trapped-coordinates},
now straightening the longitudinal row at $t_1$
and holding the resulting spatial labels $(x,y)$
fixed throughout the step. Denote the reference
position at entry by $(x_e,y_e)$ and the short
block $(D_a^{y_b})_{a,b=1,2}$ there by $\mathcal D_e$.
Take
\[
   W=(X,Y),\qquad X=(x-x_e)/h^2,\qquad
   Y=\mathcal D_e^{-t}(y-y_e).
\]
Order the rows as $3,1,2$. In $W$ coordinates
write $D$ for the optical rows in $t$ units,
$n=N_t/N_e$, $\rho=e^{-t}$ and $\delta_h=h^{1/3}$.
On $[0,t_1]$ we have
\begin{equation}\label{e:diamond-rows}
     D=\begin{pmatrix}
       1+O(\delta_h)&O(\delta_h\rho^{3/2})\\
       O(\delta_h\rho)&\rho(I+O(\delta_h))
     \end{pmatrix},\qquad
     n=\rho(1+O(\delta_h)).
\end{equation}
These bounds hold through four spatial derivatives
on $|W|\le C'(1+t_1)$ for any fixed $C'$, including
time derivatives up to the same total order on
bounded time intervals.

In fact the additional change in $y$ from
\eqref{e:trapped-coordinates} costs $O(h^{113})$
by the tilt equation following \eqref{e:trapped-past}.
In the new labels integrate this equation
\emph{backwards} from zero at $t_1$, using
$O(h^{57}\rho^{3/4})$ and $O(h^{58}\rho^{3/4})$
for the mixed terms and short rows respectively.
This gives $O(h^{113}\rho^{3/2})$ for the tilt,
before inversion of the short block at cost
at most $Ch^{-62}$. These estimates hold with
the extra fixed derivatives by the same damped
equations with the initial bounds
\eqref{e:return-plane}, \eqref{e:return-rows}.
For the short rows themselves use the full
decay $\rho$ up to a bounded factor by
\eqref{e:transverse} with $\iota=3$, since the
generator is $-I+O(h)$ with derivatives. Now
proceed as in Section~\ref{s:endpoint-sky},
freezing the rows at $(x_e,y_e)$ and using the
frame equations for time derivatives.
In particular the reference
and all causal paths from $p$ up to $t_1$ stay
in this region by the speed bounds, taking $C'$
large.

Hereafter compare with any causal path from $p$
to the successor box. This covers the entire
diamond up to that section, since every point of
$P$ can be joined to arbitrarily late boxes.
Use a subscript $r$ for the reference and write
$\delta W=W-W_r$, $\delta u=u-u_r$. With the
reference covector $\pi=(\xi,k)$ conjugate to $W$ put
\[
       H=\big(|D_r\pi|^2+M n_r^2\big)^{1/2},\qquad
       d=\pi\cdot\delta W .
\]
We need the bounds
\begin{equation}\label{e:diamond-ends}
   H(t)\asymp|\xi(t_1)|+\rho,\qquad
        |\delta Y(t_1)|\le h^J,\qquad d(t_1)\ge-o(M).
\end{equation}
For the first, the Hamilton equations and
\eqref{e:diamond-rows} give
\[
     |\dot\pi|\lesssim\delta_h H,\qquad
     H\asymp|\xi|+\rho(|k|+\sqrt M).
\]
Thus $|\pi|\lesssim1$, $\pi(t)=\pi(0)+o(1)$
and backwards integration gives
$\xi(t)=\xi(t_1)(1+O(\delta_h L))+O(\delta_h\rho)$.
Use $|\pi(0)|^2+M=1+o(1)$.

In $s$ units on $[h^2t_1,s_*]$ use
\eqref{e:unique-rows} in $(x,y)$ with both small
bounds replaced by $h^{4J}$. Indeed the short
rows and lapse divided by the speed $q$ are this
small with room on increasing $A_0$, and the tilt
starts at zero so the same holds for it by forward
integration. After $s_*$ use the exponentially small
bounds of \eqref{e:central-beam-final}. Since the
successor diameter in these labels is exponentially
small too, the entire transverse travel estimate
gives the second bound in \eqref{e:diamond-ends}.

If $|\xi(t_1)|\le h^J$ this suffices since
$|\delta X|\lesssim 1+t_1$. Otherwise take
$\sigma=\sgn\xi(t_1)$. In $(x,y)$ the reference
covector at $t_1$ has size $O(h^{-62})$, with
$\sigma\pi_x\ge h^{J-2}$, and $\mu\lesssim h^{-67}$.
The comparison following \eqref{e:unique-delay}
therefore gives $|u_r-\sigma e_3|\le h^{2J}$
from $h^2t_1$ to $s_*$. Indeed the forcing in
the equation for $\pi_x$ has integral $O(h^{4J-67})$
and the scalar multiplier and its inverse are
bounded. By \eqref{e:unique-front} with these powers,
$\sigma\delta X(t_1)\ge-h^J$. Indeed, in the
backward integration the signed speed difference
in forward time is bounded above by
$q-q_r+O(h^{2J})(q+q_r)$.
Use the transverse travel bound and the bounded
integral of $|\partial q|$ in scalar comparison.
This proves \eqref{e:diamond-ends}.

\smallskip\noindent\emph{Support along the geodesic.}
On $[t_b,t_1]$ the following identity keeps the
error small relative to $M$,
\begin{equation}\label{e:diamond-support}
 \begin{aligned}
    2\dot d&=M n_r^2/H-H\big(1-|u|^2+|\delta u|^2\big)+R,\\
    |R|&\lesssim\delta_h\big(
        H(|\delta W|^2+|\delta u|^2)+M\rho^2/H\big).
 \end{aligned}
\end{equation}
Indeed the velocity equations give
\[
    \dot d=H u_r\cdot\delta u+
      u\cdot(D-D_r)\pi+\dot\pi\cdot\delta W .
\]
The linear spatial term with $u_r$ cancels
by the covector equation, up to
$-M n_r\partial_{\delta W}n_r/H$. Use
\eqref{e:diamond-rows} for the remainder,
since the first two spatial derivatives of
$D\pi$ cost $O(\delta_h H)$ at fixed $\pi$.
Finally $|u_r|^2=1-M n_r^2/H^2$.

By Gronwall and \eqref{e:diamond-ends},
\[
 \begin{aligned}
    |\delta W(t)|&\lesssim\int_{t_b}^t|\delta u|\,\dd l,\\
    \int_{t_b}^{t_1}H|\delta W|^2\,\dd t
       &\lesssim(1+t_1)^2\int_{t_b}^{t_1} H|\delta u|^2\,\dd t .
 \end{aligned}
\]
Here $H(t)\lesssim H(l)$ for $l\le t$. Thus
integrating \eqref{e:diamond-support} and absorbing
the last bound, since $\delta_h(1+t_1)^2=o(1)$,
gives
\begin{equation}\label{e:diamond-budget}
  \int_{t_b}^{t_1} H\big(1-|u|^2+|\delta u|^2\big)\,\dd t
      \le M\int_{t_b}^{t_1} n_r^2/H\,\dd t+o(M)=O(M).
\end{equation}
In particular $\int |R|\,\dd t=o(M)$. Hence
\begin{equation}\label{e:diamond-range}
 \begin{gathered}
      -CM\rho-o(M)\le d(t)\le CM,\\
      |\delta W(t)|\lesssim\sqrt{M/\rho},\qquad
      |\delta Y(t)|\lesssim\sqrt{M\rho}+h^J .
 \end{gathered}
\end{equation}
For the lower bound on $d$ integrate backwards
from $t_1$. For the middle bound use
$\int_{t_b}^t H^{-1}\,\dd l\lesssim1/\rho$.
For the last, integrate the short coordinates
backwards using
$|\delta\dot Y|\lesssim\rho(|\delta u|+\delta_h|\delta W|)$
and $\int_t^{t_1}\rho^2/H\,\dd l\lesssim\rho(t)$.

By the proof of \eqref{e:endpoint-volumes} the
whole past above $t_1$ has volume
$O(N_0^4(h^{-2}e^{-t_1}+e^{-c/h^2}))$. Likewise proper
times there cost $O(N_0(e^{-t_1/2}+e^{-c/h^2}))$
by \eqref{e:ideal-affine}. These are $o(N_e^4 M^2)$
and $o(N_e\sqrt M)$ respectively. The volume of
our diamond per unit $t$ up to $t_1$ is bounded by
\begin{equation}\label{e:diamond-tail}
                     C N_e^4 M^2 e^{-t}.
\end{equation}
In fact the volume density in $(t,W)$ is
$N_e^4 n^4/|\det D|\lesssim N_e^4\rho^2$.
If $M\le1/2$, then $|\pi|\gtrsim1$ and
\eqref{e:diamond-range} confines the positions
to a slab of thickness $O(M)$ in a ball of
radius $C\sqrt{M/\rho}$. For $M>1/2$ use the
same range and the bounded transverse radius.

Apply Cauchy--Schwarz to
$\int n\sqrt{1-|u|^2}\,\dd t$ with weight $H$
and use \eqref{e:diamond-budget}. Since
$n/n_r=1+o(1)$ this bounds all proper times from
$p$ to the endpoint by
\[
      N_e\sqrt M\left(\int_{t_b}^{t_1} n_r^2/H\,\dd t+o(1)\right).
\]
The reference attains the main term.

\smallskip\noindent\emph{The two flat limits.}
Pass to a subsequence where $t_b$ converges to
$t_*$, $M\to m$ and $\pi(0)\to(z,v)$, so
$z^2+|v|^2+m=1$. Put
\[
   b=|z|,\qquad E=(b^2+(1-b^2)\rho^2)^{1/2},\qquad
   \lambda=\frac{\rho^2}{E+b}.
\]
Then $E=b+(1-b^2)\lambda$ and $\dot\lambda=-\rho^2/E$.
By \eqref{e:diamond-rows}, $H\to E$ on compact
time intervals. Hence by \eqref{e:diamond-ends}
and the length estimate,
\begin{equation}\label{e:diamond-life}
    \frac{T_\omega(p)}{N_e\sqrt M}\longrightarrow\lambda(t_*),
\end{equation}
with the same limit for the proper time remaining
on the reference.

Use null coordinates $(U,V,R)$ on Minkowski
space with metric $-\dd U\,\dd V+|\dd R|^2$,
$R\in\RR^2$, and $U,V$ decreasing to the future.
For $m>0$ the metrics divided by $N_e^2$ converge
on compact sets in $C^2$ to this metric in
\[
      U=\rho e^{\sigma X},\qquad V=\rho e^{-\sigma X},
            \qquad R=Y ,
\]
where $\sigma=\sgn z$, taking $+1$ at zero.
The limiting reference is the line
\[
 \begin{aligned}
       U&=U_f+(1-b)\lambda,& V&=(1+b)\lambda,&
       R&=R_f-v\lambda,\\
       U_f&=2b/(1+b), &&&
       R_f&=v/(1+b).
 \end{aligned}
\]
Indeed integrate $\dot X=z/E$, $\dot Y=\rho^2 v/E$
with zero initial position.

For $m=0$ use the metric divided by $N_e^2 M$.
Take two orthonormal columns $a_1,a_2$ perpendicular
to $\pi(t)$ in the Euclidean label coordinates,
smooth functions of this covector near its limit.
Choose their limits to be
\[
       (|v|,-z\widehat v),\qquad (0,\widehat v^\perp),
\]
where $\widehat v=v/|v|$ for $v\ne0$, and otherwise
use any unit vector in the plane. Set
\begin{equation}\label{e:diamond-blowup}
      W=W_r+\sqrt M\,Z,\qquad
      Z=a_1 y_1+a_2 y_2+\sqrt M\,\pi\,r/|\pi|^2.
\end{equation}
Thus $r=d/M$. In $(t,r,y_1,y_2)$ on compact sets
the rescaled metrics converge in $C^2$ to
\begin{equation}\label{e:diamond-metric}
        -\dd\lambda^2-2\dd\lambda\,\dd r+
                         E^2\dd y_1^2+\dd y_2^2 .
\end{equation}

To verify this limit write
$D^{-t}\dd W=u_r\dd t+\sqrt M\,\alpha$.
By \eqref{e:diamond-rows} the one-form $\alpha$
differs by $o(1)$ from
$\diag(1,\rho^{-1},\rho^{-1})\sum a_i\,\dd y_i$.
Indeed $\dot\pi=o(1)$ and
$(D-D_r)/\sqrt M=o(1)$. Moreover
\[
 \begin{aligned}
 \frac H{\sqrt M}u_r\cdot\alpha
   &=\dd r-\alpha\cdot\frac{D-D_r}{\sqrt M}\pi\\
   &\quad+\left(\frac{\sqrt M n_r}{H}\partial_Z n_r
      -u_r\cdot\frac{D-D_r-\sqrt M\partial_Z D_r}{M}
                              \pi\right)\dd t
     =\dd r+o(1).
 \end{aligned}
\]
This is again the cancellation by the covector
equation, now differentiating $\pi\cdot Z=\sqrt M r$.
All these errors hold through two derivatives by
Taylor's formula with integral remainder, using
\eqref{e:diamond-rows} through order four and
the Hamilton equations on compact intervals
where $H$ has a positive lower bound. Substitution
in $n^2(-\dd t^2+|D^{-t}\dd W|^2)/M$ proves
\eqref{e:diamond-metric} since
$z^2+\rho^2|v|^2=E^2$.
The Minkowski coordinates here are
\[
        U=\lambda,\qquad
        V=\lambda+2r+(1-b^2)E y_1^2,\qquad
        R=(E y_1,y_2).
\]
They are regular for every finite $t$ even when
$b=0$. The reference is $U=V=\lambda$, $R=0$.

\smallskip\noindent\emph{The limiting domain.}
In either case the diamond converges away from
the limiting boundary on compact time intervals
to the Minkowski diamond from the limiting
reference point at $t_*$ to the end of the line
at $\lambda=0$. Indeed each interior point can
be joined chronologically to a later reference
point at finite $t$ and is strictly to the future
of the starting point. The two straight timelike
segments remain in the coordinate range. Hence
the same relations hold for late steps by metric
convergence.

Conversely consider a convergent sequence of
points of the diamonds at bounded times and
continue paths through them to the successor.
On each fixed interval up to $t=K$ these paths
remain in a compact coordinate range by
\eqref{e:diamond-range}. Thus in the limit their
points are causally ordered in Minkowski space.
Indeed the Euclidean spatial speed in Minkowski
coordinates with time $-(U+V)/2$ is at most
$1+o(1)$ by uniform cone convergence.
One can pass to a subsequence for the positions
at all sufficiently large integer $K$.

For $m>0$ at those times $R\to R_f$ as
$K\to\infty$ by \eqref{e:diamond-range}, and
$\liminf U\ge U_f$. For the latter assertion
when $b>0$ use
$z\delta X+v\cdot\delta Y\ge-Ce^{-K}$ in the
limit. Also $V\ge0$. For $m=0$, at these same
times \eqref{e:diamond-range} gives in the limit
\[
    r\ge-C\rho,\qquad b|y_1|+|y_2|\lesssim\sqrt\rho,
                  \qquad |y_1|\lesssim\rho^{-1/2}.
\]
Thus $R\to0$ since $E-b\le\rho$, while
$U\to0$ and $\liminf V\ge0$. In both cases
$U,V$ are bounded above by their initial values,
so every accumulation point as $K\to\infty$
lies in the closed causal past of the limiting
end. By closedness of Minkowski causality this
proves the claimed upper inclusion.

The limiting boundary has zero four-volume.
Consequently the rescaled volumes converge on
compact time intervals, and then on the whole
diamond by \eqref{e:diamond-tail}. The Minkowski
proper time between the two tips is
$\sqrt m\,\lambda(t_*)$ in the first normalization
and $\lambda(t_*)$ in the second. The volume for
proper time $l$ is
$2\int_0^{l/2}(4\pi/3)r^3\,\dd r=\pi l^4/24$.
With \eqref{e:diamond-life} this gives
\eqref{e:diamond-density} on every such subsequence,
proving uniformity.
\end{proof}
\section{Curvature integrated over the past of the endpoint}
\label{s:past-integrals}

Near one observation there are many disjoint regions
with the geometry of Theorem~\ref{t:wave-geometry}.
Their number depends on the scale of the \emph{next}
observation. This changes the critical power for
spacetime integration, even though the regions have
the same curvature scale.

\begin{theorem}\label{t:past-integrals}
Take any of the past sets of Theorem~\ref{t:ideal-past}.
On $\mathcal P_i=P_\omega\cap J^+(H_i)$ for any
sufficiently late $i$, with spacetime volume measure,
\begin{equation}\label{e:past-integrals}
  \begin{aligned}
      \int_{\mathcal P_i}\mathfrak K^p\,\dd V_{\g}<\infty
          &\quad\Longleftrightarrow\quad p\le5/6,\qquad p>0,\\
      \int_{\mathcal P_i}|\II|^a|\cJ|^d\,\dd V_{\g}<\infty
          &\quad\Longleftrightarrow\quad
                     4a+6d\le10/3,\qquad a,d\ge0 .
  \end{aligned}
\end{equation}
More generally let $P_\nu$ be any finite collection
of nonzero real polynomials in the real and imaginary
parts of $\II,\cJ$, of weighted degrees $d_\nu$ with
weights $2,3$ respectively. For $p_\nu>0$,
\begin{equation}\label{e:past-polynomial}
    \int_{\mathcal P_i}\prod_\nu |P_\nu|^{p_\nu}\,\dd V_{\g}
                   <\infty\quad\Longleftrightarrow\quad
                 \sum_\nu d_\nu p_\nu\le 5/3 .
\end{equation}
In particular the absolute Kretschmann scalar
has the same test as
$\mathfrak K=|\II|+|\cJ|^{2/3}$.

Let $F$ be any of the integrands at its critical
power in fixed length units. Set $L_1=\log(2+F)$ and
$L_{k+1}=\log(2+L_k)$. For fixed $m$ and real
exponents the full logarithmic test is
\begin{equation}\label{e:past-logarithms}
 \int_{\mathcal P_i} F\prod_{k=1}^m L_k^{\beta_k}\,\dd V_{\g}
       <\infty
 \quad\Longleftrightarrow\quad
 (\beta_1,\ldots,\beta_m)\le_{\rm lex}
                      (\beta_1^*,\ldots,\beta_m^*).
\end{equation}
Here the order is lexicographic, with
$\beta_2^*=10/3$ and $\beta_k^*=8/3$ for $k\ne2$.
All these tests also hold on the intrinsic
diamond $I^+(p)\cap P_\omega$ for every
$p\in P_\omega$.
\end{theorem}

\subsection{Algebraic independence on a single light ray}
\label{s:wave-algebra}

It suffices to examine one ray in each possible
limit. The oscillation of $f$ plays a second
role here. It prevents a polynomial in the
curvature from losing its leading term throughout
the wave.

\begin{proposition}\label{p:wave-algebra}
In any limiting metric \eqref{e:wave-metric} with
$f(0)\ne0$, on any open segment of either incident
ray $X=\pm T$, $Y=Z=0$, the five real functions
\begin{equation}\label{e:wave-algebra}
       \lambda,\quad \Re\II,\quad \Im\II,\quad
                             \Re\cJ,\quad \Im\cJ
\end{equation}
are algebraically independent over $\RR$. Here
$\lambda$ is any affine parameter for the ray.
\end{proposition}

\begin{proof}
\emph{The oscillatory solution.}
Write $t=aT$, $u=e^f$, $\ell=tf'$,
$F=\cosh f$, $g=\sinh f$. The equation for $u$
is a third Painlev\'e equation. We give the short
invariant ideal argument for this particular
equation, in the spirit of \cite{UmemuraWatanabe}.
We shall work over $K=\mathbb C(t,e^t)$ with
derivation $\partial_0=t\,\dd/\dd t$.
The two generators of $K$ are algebraically
independent by exponential growth. Also $u$ is
transcendental over $K$. Indeed $u-1$ is nonzero
as a function and has zeros tending to infinity
by the oscillation proof of
Theorem~\ref{t:central-passages}. A nonzero
element of $K$ has only finitely many zeros for
large positive $t$, by its leading exponential.
Apply this to the constant term in a minimal
polynomial of $u-1$.

The derivation on $K[u,u^{-1},\ell]$ is
\begin{equation}\label{e:wave-derivation}
    \partial=\partial_0+\ell u\partial_u
                       -\tfrac14 t^2(u^2-u^{-2})\partial_\ell .
\end{equation}
There is no irreducible nonunit $P$ dividing
$\partial P$ in this Laurent polynomial ring.
For if $A(u)$ is its leading coefficient as a
polynomial in $\ell$, comparison at the next
higher power gives $A\mid u A'$. Thus $A$
is a unit and we may take $P$ monic of degree
$n>0$ in $\ell$. Every root $z$ satisfies
\[
        \partial_0 z+z u\partial_u z
                        =-\tfrac14 t^2(u^2-u^{-2})
\]
by differentiating $P(u,z)=0$ and using separability.
Use Newton--Puiseux expansions at $u=\infty$
with coefficients in an algebraic closure of
$K$. Derivations here act termwise, since
algebraic extensions in characteristic zero
have unique extended derivations.
Balancing degrees gives
\[
              z=\pm it u/2-1+o(1).
\]
Indeed for leading degree $p>0$ the highest
degree on the left is $2p$, and $p\le0$ is
impossible. A second term $b u^r$ with $0<r<1$
would give a nonzero coefficient proportional
to $(1+r)b$ at degree $1+r$. At degree one the
constant term must cancel the derivative of
$\pm it/2$. By the symmetry $(u,z)\mapsto
(1/u,-z)$ the constant term at zero is $1$.
The sum of the roots is a Laurent polynomial
and would have constant terms $-n$ and $n$,
an impossibility.

It follows that $u,\ell$ are algebraically
independent over $K$. Otherwise the primitive
polynomial for $\ell$ over $K(u)$ would divide
its derivative by \eqref{e:profile-translation}
and Gauss's lemma.

\smallskip\noindent\emph{The two length factors.}
Put $K_1=K(u,\ell)$ and $E=e^{2\upsilon}$.
By \eqref{e:wave-potential},
\[
            \partial E=2d E,\qquad
                  4d=\ell^2+t^2 F^2 .
\]
If $E$ were algebraic over $K_1$ its norm $R$
would satisfy $\partial R/R=2n d$ for some
positive integer $n$, by multiplying its conjugates.
But the degree at $\ell=\infty$ of a logarithmic
derivative in $K_1$ is at most one by
\eqref{e:wave-derivation}.

On the ray $\partial\lambda=c t E e^p$ for a
nonzero constant $c$, by the conformal factor of
the base. Here $e^p$ is a nonzero element of
$K(u)$ by the formula for $D$ preceding
\eqref{e:peak-distance}, with reflection if needed.
If $\lambda$ were algebraic over $K_1(E)$ the
average of its conjugates would be an element of
$K_1(E)$ with the same derivative. Taking the
coefficient of $E$ in its Laurent expansion at
zero gives $A\in K_1$ with
\[
                    \partial A+2d A=c t e^p .
\]
There can be no pole of $A$ at a finite
irreducible polynomial of positive degree in
$\ell$ over $K(u)$. Indeed at such a pole
differentiation raises its order by one, by
the absence of invariant factors just proved,
clearing denominators in $u$.
Thus $A$ is a polynomial
in $\ell$, impossible by the degree of $2d A$.
We have proved independence of $u,\ell,E,\lambda$
over $K$.

\smallskip\noindent\emph{The four real components.}
Use \eqref{e:peak-matrix}. Write
$R=(T^2 E e^p)^{-1}$, so the two traces are
\[
                 R^2\tr M^2,\qquad 3R^3\det M .
\]
Their four real components are rational in the
independent variables $R,t,u,\ell,e^t$. In this
rational identity we can let the exponential
variable vary independently of $t$. In the
notation of \eqref{e:peak-matrix}, at one end
of its range we have $w=(1-i g)/F$, up to
an overall minus sign and conjugation together.
Indeed as $x\to+\infty$, with
$B=\cosh x+\beta\sinh x$, we have $B_x/B\to1$
and $\gamma/B\to0$ if $\beta>-1$. For
$\beta=-1$ one has $B_x/B=-1$, $\gamma=0$.
The substitution $w\mapsto-\bar w$ just conjugates
the traces.

For $w=(1-i g)/F$, at $R=1,t=2,g=\ell=0$
the complex differentials of the pair with
the factor three omitted, in order $R,t,g,\ell$,
are
\[
             \begin{pmatrix}
                8&6&-8i&-3i\\
                3&2&-2i&-i
             \end{pmatrix}.
\]
This follows directly by differentiating
\eqref{e:peak-matrix}. Both real blocks are
invertible and $g$ is a regular coordinate at
$u=1$. Hence the rational functions have no
polynomial relation. The additional independent
variable $\lambda$ proves the assertion, with
analyticity allowing any open segment.
\end{proof}

\subsection{The volume contributing at the critical power}

\begin{proof}[Proof of Theorem~\ref{t:past-integrals}]
For a given $p$ every sufficiently late $H_i$
lies in $I^+(p)$ by \eqref{e:ideal-distance}.
Hence the diamond contains $\mathcal P_i$.
Its remaining part lies in the compact set
$J^+(p)\cap J^-(H_i)$ by retreat from later
boxes, so it suffices to use $\mathcal P_i$.

As in Theorem~\ref{t:endpoint-shape}, divide
$\mathcal P_i$ into steps. Write $h,\bar h$ for
the scales at the ends of a step. Use the central
fit and length normalization of
\eqref{e:wave-normalize}. With $h=h_j$ and $S_j$
of \eqref{e:affine-recur},
\begin{equation}\label{e:past-scale}
  \begin{gathered}
      \lambda_h\asymp N_0 l_h e^{u_\infty},\qquad
      \lambda_h/\bar h^3\asymp
                     S_j/\log(1/h)=h^{8+o(1)},\\
      \log(1/\lambda_h)=3\log(1/\bar h)+O(\log(1/h)).
  \end{gathered}
\end{equation}
Indeed $S_j=N_0 h^4 b/|d_2a_2^\circ|$ and we
can use \eqref{e:axis-constant-gain} and
\eqref{e:central-scale}. We will obtain on one step
\begin{equation}\label{e:past-cost}
       \int F\,\dd V_{\g}\asymp\bar h^{-2}\lambda_h^{2/3}.
\end{equation}
For the upper bound it suffices to take
$F=\mathfrak K^{5/6}$. For the lower bound we
will fit at least
$c\bar h^{-2}$ disjoint regions of volume comparable
to $\lambda_h^4$ into the wave.

\smallskip\noindent\emph{The last change of axes.}
Use the optical metric $\gamma/N_v^2$ on each
slice $0\le v\le20\Pi$. Its volume on the part
under consideration satisfies
\begin{equation}\label{e:past-last}
           \int N_v^{-3}\,\dd V_\gamma
                      \lesssim (1+\Pi)^3\bar h^{-2}.
\end{equation}
By \eqref{e:endpoint-shape} and \eqref{e:endpoint-frame}
at the next entry, its terminal set is contained in
a cylinder of bounded transverse radius and length
$O(\bar h^{-2})$ in the scaled coordinates there.
Use a cylinder inside the next box, for example
truncate it in the axial variable at
$|\bar x|\le3/2$. The frame estimate there
uses only bounded transverse coordinates and the
axial box margin, so applies to this whole cylinder.
The two optical metrics at
the change of clock are comparable. Thus the
cylinder can be covered by $O(\bar h^{-2})$ cells
in which points can be joined to a centre with
bounded optical length.

At any earlier $v$ the backward paths from one
cell lie within optical distance $C(1+\Pi)$ of
the normal through its centre. To see this vary
the terminal point and interpolate the controls
$w'=u_jD_j$ linearly from zero. In the Fermi axes
$A,B,\xi$, write $\delta w=z_i D_i$. Differentiating
gives
\[
    z_i'D_i=\delta u_iD_i+z_i\cG(k)_{ij}D_j
                                   +z_i u_j[D_i,D_j].
\]
The middle matrix is $\diag(1,0,1)+O(\chi)$ and
the bracket coefficients are $O(\chi)$ by
\eqref{e:return-flat} and \eqref{e:return-flat-gap}.
Since $\Pi\chi=o(1)$, backward integration bounds
the length of this variation by the indicated
quantity. Throughout, one can use the past of
the whole next box for the margins.

Here are details that allow us to use this distance
bound close to the sides of the strip. At the
chosen $v$ use the three spatial flows from the
centre on the normal, first $D_A,D_B$ in order
and last $D_\xi$. For flow parameters of modulus
at most $C'(1+\Pi)$ the differential of this map
in optical components is $I+o(1)$ wherever the
flows are defined. This follows by transporting
each row along the subsequent flows using the
same small brackets. Lift the variation just
constructed to these parameters starting at zero.
For large fixed $C'$ it cannot reach the parameter
bound.

In the scaled labels $(z,b)$ following
\eqref{e:return-aperture}, the whole variation has
a margin $c\Delta_*$ from the longitudinal sides
and a fixed margin in $b$, by the retreat in
\eqref{e:return-flat-gap}. Indeed up to
$v_0=\delta\Lambda_*$ the bounding characteristic
speeds have integrably bounded first derivatives
and the extra displacements are $o(\Delta_*)$.
After $v_0$ even the integral of the speeds is
$o(\Delta_*)$. All three flows move $b$ by
$O((1+\Pi)e^{-(1-C\nu)\Pi})$, with the same
bound on the first two changes of $z$, since
the only reference row is longitudinal. For
$v\le v_0$ the last flow is monotone in $z$,
as its reference speed is comparable to $e^{-v}$.
For $v\ge v_0$ its entire displacement is
$o(\Delta_*)$. The side slopes in $b$ are bounded.
Thus the intermediate points of the flows also
stay inside, so the lift continues. The volume
of the image is at most $C(1+\Pi)^3$ per cell,
proving \eqref{e:past-last}.

Here $N_v\asymp N_0 e^{u_\infty-\tau_*-v}$ by
\eqref{e:affine-switch} and its proof at fixed
labels, with $N_v=N_s/g_*$. At $v=0$ the lapse
has bounded ratio on
the indicated strip by the fit as in
\eqref{e:return-initial-gap}. Also
$N_v^4\mathfrak K\lesssim1$ by the same flat
comparison with derivatives. In optical volume
the factor in the spacetime integral of
$\mathfrak K^{5/6}$ is
$N_v^{2/3}(N_v^4\mathfrak K)^{5/6}\,\dd v$.
Since $\tau_*\gtrsim\epsilon/h^2$, this contribution
fits in \eqref{e:past-cost}.

\smallskip\noindent\emph{Transverse lengths in area time.}
We turn to $0\le s\le s_*$. Use the straightening
at the current time and the notation of
\eqref{e:angular-relative}. We measure the
transverse labels with a matrix from the central
fit at $y_*$. All its fields below use this
single parameter, including the same value
of $\eta_*$ on both characteristics.
Write $\rho=t_a=e^{-\tau}$,
$f_\pm=c\pm d$, $f=(f_+ f_-)^{1/2}$, using the fitted
area rates $c,d$ and longitudinal speed $G$
in $s$ units. Translate $\xi$
so the centre is zero. For the matrix $L$ of
parameter rows and triangular coframe $E$ of
Section~\ref{s:angular-transfer} put
\begin{equation}\label{e:past-matrix}
  \mathcal M=\rho e^\ell E^{-t}L
     =e^u\begin{pmatrix}\rho e^{\widehat P} L_A\\ L_B-Q L_A\end{pmatrix},
       \qquad U=u-u_\infty,\qquad \ell=u+\widehat P/2 .
\end{equation}
Here $U$ denotes a scalar and $\mathcal M$ is the
transverse optical matrix in $\tau$ units, with
$N_s\asymp N_0 f\rho e^\ell$ on the actual past.
Indeed the base metric in \eqref{e:angular-metric}
pulls back to
$f^2\rho^2 e^{2\ell}(-\dd s^2+G^{-2}\dd x^2)$ by
\eqref{e:fixed-area-coordinates}, in lengths divided
by $N_0$.

The transverse matrix has a useful monotonicity.
Along any causal path of the fitted base
write $\dot\xi=\rho z$
with the dot in $\tau$, $|z|\le1$. By the
equations before \eqref{e:angular-metric},
\[
 \begin{gathered}
  -4\dot u=m^2,\qquad
  \dot{\widehat P}^{\,2}
       +\left(\frac{\dot Q}{\rho e^{\widehat P}}\right)^2
       \le m^2,\\
  m^2=\sum_{\pm}\frac{1\pm z}{2}
       |(\partial_\tau\pm\rho\partial_\xi)\widehat\Phi|^2 .
 \end{gathered}
\]
Thus for any nonzero constant column $l$,
with $a_1$ the first component of $\mathcal M l/|\mathcal M l|$,
\begin{equation}\label{e:past-decrease}
   \frac{\dd}{\dd\tau}\log|\mathcal M l|
          \le -m^2/4-a_1^2+|a_1|m\le0 .
\end{equation}
The same upper bound with $-m^2/4+m$ will
measure how much of the final cylinder was
already visible earlier.

We specify the precision in using this comparison.
For any causal path from the step to the next
box we may use the following estimates up to $s_*$.
Let $\mathcal B$ be the transverse block $T^y$ in
\eqref{e:angular-relative}, $q$ the actual longitudinal
speed in $s$ units and $b$ the parameter drift.
Then
\begin{equation}\label{e:past-rows}
 \begin{gathered}
     q\asymp G,\qquad
     \mathcal B=f\,O_1(I+o(1))\mathcal M,\qquad
         N_s=(1+o(1))N_0 f\rho e^\ell,\\
     |\dd x/\dd s|\le G(1+e(s)),\qquad
     e(s)\le h^{40}\quad(s\le\theta),\qquad
     e(s)\le e^{-c/h^2}\quad(s\ge\theta).
 \end{gathered}
\end{equation}
Here $O_1$ in the matrix identity is an orthogonal
matrix. For the first line one can also take
intermediate $x,y$ between paths at the same
time. In particular \eqref{e:past-decrease}
holds with an integrated additive error $o(1)$
on these projected paths, or any path in the
same intervals satisfying the speed bound. Indeed
$c\pm d\gtrsim h$ and $c\pm d\lesssim1$ for the
fitted area coefficients. The formulas
\eqref{e:fixed-area-coordinates} give increasing
$\tau$ and $|z|\le1+C e(s)/h$. One may clip $z$
to $[-1,1]$ in the rates, since the currents
are $O(h^{-2})$ by the initial estimates and
the maximum principle, and the time intervals
have length $O(h^{-2})$.

For details of \eqref{e:past-rows} use
\eqref{e:angular-early} and its proof. On
$0\le s\le\theta$ the parameter distance to $y_*$
is at most $C h^{50}e^{-t/4}+e^{-c/h^2}$,
$t=s/h^2$, by backward integration of the short
rows and drift as in Proposition~\ref{p:central-transport}.
It is exponentially small thereafter by
\eqref{e:fixed-area-bound}, \eqref{e:causal-wave}
and \eqref{e:return-size}. In the normalization
$N_0=1$ write $W=\mathcal B/N_s$. On the first
interval $W$ with one derivative costs at most
$C h^{57}e^{\gamma' t}$, and its inverse at
$y_*$ at most $C h^{-64}e^{\gamma' t}$ by
\eqref{e:angular-input} and the bounds for $E$.
The derivatives of $\log N_s$ cost $C e^{\gamma't}$
with $\gamma'$ arbitrarily small. After $\theta$
the corresponding bounds are
\[
    \exp\big(C\gamma'\theta h^{-2}+C/h+
                           C(\delta+\sqrt\epsilon)\Lambda_*\big)
\]
as in the proof of \eqref{e:angular-early}.
They apply to the actual divided rows across the
parameter interval by the same transport, with
the common lapse rate removed. These costs are
absorbed in the parameter distance by the choices
there. This proves the relative comparison by
freezing at $y_*$, since $|L^{-1}|\lesssim h^{-62}$.
For the speed bound use also $T^x=\mathcal B a^0$,
the matching of $q$ and \eqref{e:long-fit},
as for \eqref{e:causal-wave}. The same estimates
give, writing $\operatorname{cond}$ for the condition number,
\begin{equation}\label{e:past-drift}
     \operatorname{cond}\mathcal M(s,x)
           \int_s^{s_*}\sup|\partial_y b(r)|\,\dd r
                                                      =o(1).
\end{equation}
Indeed up to $\theta$ use
$C' h^{98}e^{-t/5}$ for the drift derivative
plus an exponentially small term. After $\theta$
the whole left side is exponentially small.

\smallskip\noindent\emph{The cost of a large lapse.}
Put $\mathcal M_*=\mathcal M(s_*,x_*)$ and $T=\rho/l_h$ as in
\eqref{e:profile-scale}. At any point of the
past on $0\le s\le s_*$ we claim
\begin{equation}\label{e:past-compression}
 \begin{aligned}
        \|\mathcal M_* \mathcal M(s,x)^{-1}\|&\lesssim e^{-9U/10},&
        \rho e^\ell&\lesssim l_h e^{u_\infty}e^{11U/10},\\
        U&\ge c\min(T^2,h^{-1})-C',&
        N_s^4\mathfrak K&\lesssim(1+T)^{C'} .
 \end{aligned}
\end{equation}
The last estimate will only require a polynomial
in $h^{-1}$ when $T\ge h^{-1/2}$.

For $T\le1$ we have $|X|\le C'T$ by
\eqref{e:causal-wave} and its proof. At $s_*$
use the centred interval with its margin, then
integrate backwards, absorbing the exponential
speed error by \eqref{e:return-aperture}. Here
$U$ and $\widehat P$ are bounded, and
$Q-Q_\circ=O(\rho T^{3/4})$ for the axial limit
$Q_\circ$. Use the bounds $O(T^{3/4})$ on the
Ernst currents from \eqref{e:milne-currents}
near zero and integrate the equations before
\eqref{e:angular-metric}, first on the axis then
in space. For the rest use convergence on compact
sets. In particular at $s_*$ the matrices $\mathcal M$
and $\mathcal M_*$ differ by a bounded left factor with
bounded inverse, since $\rho\asymp e^{-\tau_*}$
there. This follows directly from
\eqref{e:past-matrix}, by subtracting the two
values of $Q$ before dividing by $\rho$.
Thus the first estimate in \eqref{e:past-compression}
for $T\le1$ follows by \eqref{e:past-decrease}
along the path to $s_*$.

For $1\le T\le h^{-1/2}$, consider first the
exact cone $|\xi|\le\rho$. From any point
follow a null characteristic to the nearer side
at area $\rho'=(\rho+|\xi|)/2$. The function
$u$ is nonincreasing on the way. On that side
the magnitude of its logarithmic time derivative
is $|A_{\rm E}|^2/4$. By \eqref{e:force-current}
it is comparable to $(\rho'/l_h)^2$ for
$\rho'/l_h$ large. Indeed, with $\omega=2\rho'$
as in that estimate,
\[
             \frac{2\rho'}h(1+\log(1/(2\rho')))
                       \asymp \rho'/l_h .
\]
For $T$ large, integrate on the side down to
$\rho=l_h$. The estimate at large $\rho'/l_h$
holds on a fixed logarithmic interval starting
at $\rho'$, and the subsequent decrease is
nonnegative. This gives
$U\ge cT^2-C'$. Outside the cone the excess
in $|X|$ is exponentially small by
\eqref{e:causal-wave}, so the same estimate
holds by the current bounds. At all larger $T$
continue along the projected path to
$T=h^{-1/2}$ and use the approximate monotonicity
of $u$ in \eqref{e:past-rows}.

For $T\ge1$ integrate up to $T=1$ on that
projected path. By Cauchy--Schwarz and
\eqref{e:past-decrease}, the increase of $\log|\mathcal M l|$
is at most
\[
                 -U+2\sqrt{(U+C')\log T}+C',
\]
and $|\widehat P|$ is bounded by the last two
terms alone. Here the integrated error in the
rates is absorbed in $C'$. Since $\log T$ is
at most $\log(1/h)+O(\log\log(1/h))$, the lower
bound on $U$ allows the last two terms to be
bounded by $U/10$ plus a fixed constant. Using
$\rho=l_h T$ proves the first line of
\eqref{e:past-compression}, absorbing also the
factor $T$ in the second estimate.

For the curvature bound, on $T\le1$ use
\eqref{e:amplitude-weyl} with the same small
current estimates and compact convergence. On
$1\le T\le h^{-1/2}$ we explain how to get a
polynomial in $T$ over the entire cone. Use the
two physical currents $A,B$ of
\eqref{e:incident-transport}. On each side the
current tangent to it and its derivative there
are polynomially bounded by \eqref{e:force-current}
and the Ernst transformation. The same holds
for its null tide $\mathfrak F$ or $\mathfrak F_-$.
For each current integrate the equation along
the opposite characteristic backwards from that
side or from $T=1$. Indeed the characteristic
through a point reaches the side tangent to
the current at a smaller $T$, unless it meets
the section first. The two equations
$\nabla_{\bar L}A=(B-A)/2$ and its counterpart
give a constant growth bound in $\log T$ for
the joint supremum. Then \eqref{e:incident-transport}
and its counterpart give polynomial bounds
for both tides by integration. Apply
\eqref{e:trace-product}, whose algebra holds at
every point of the fit.

The extension over the exponentially small
excess in $|X|$ again costs $o(1)$. For example,
on a slightly enlarged cone one has bounds by
powers of $h^{-1}$ through one spatial derivative
by starting at the entering graph. The current
equations have bounded growth rate, and commuting
one covariant derivative in $\rho\partial_\xi$
adds a constant linear term and curvature products
of the currents. For the tides use the same
commutation after bounding the currents and their
first derivatives. The graph values cost powers
by \eqref{e:central-graph} and the estimates at
the foot in the proof of \eqref{e:incident-lower}.
Only $O(\log(1/h))$ units of $\tau$ occur.
Returning to the physical solution, the lapse
ratio is bounded on $T\le h^{-1/2}$ and the
errors in the curvature in $s$ units are
exponentially small by \eqref{e:long-backward},
\eqref{e:long-two} and the comparison on the
parameter strip in \eqref{e:causal-wave}.
For $T\ge h^{-1/2}$ the polynomial bound in
$h^{-1}$ follows from the proof of
\eqref{e:ray-universal}. This completes
\eqref{e:past-compression}.

\smallskip\noindent\emph{The transverse area of the past.}
Fix $s,x$ and use the norm $|\mathcal M(s,x)^{-t}\delta y|$
on this parameter plane. In this norm the area
of its intersection with the past on the step
is at most
\begin{equation}\label{e:past-area}
      C'\big((1+\Pi)^2+
               (1+\Pi)\bar h^{-2}e^{-9U/10}\big).
\end{equation}
We first bound the range of $y$ at $s_*$ in
the norm $|\mathcal M_*^{-t}\delta y|$. In these fixed
labels the $y$ columns of the $v$ optical frame
at $v=0$, multiplied on the right by $\mathcal M_*^{-1}$,
are bounded by \eqref{e:past-rows} and the
comparison at small $T$. They stay bounded
by the row equation at fixed labels, since
$\cG(k)=\diag(1,0,1)+O(\chi)$. Thus the travel
in this norm after $s_*$ is at most $C'(1+\Pi)$.
In particular the terminal cylinder used for
\eqref{e:past-last} projects into a bounded
neighbourhood of a curve of length $O(\bar h^{-2})$
in this norm, by projecting its axis and its
transverse disks.

We compare two paths starting at $s,x$ and
ending in this cylinder. Write $\mathcal M_i=\mathcal M(s,x)$
for this calculation. At each intermediate time
$r$ up to $s_*$ we have
\begin{equation}\label{e:past-range}
     \|\mathcal B(r,x',y') \mathcal M_i^{-1}\|\le C'
\end{equation}
for every $x',y'$ between their positions.
Indeed each $x'$ can be reached from the given
$x$ with the speed bound in \eqref{e:past-rows}.
Interpolate the two scalar controls $(\dd x/\dd r)/G$,
extending $G$ by its value at the nearer end outside
the interval between the two paths, and clip
the resulting trajectory between the original two
if needed. The clipped curves still satisfy the
speed bound and depend continuously on the
interpolation parameter. Now use \eqref{e:past-decrease}
and \eqref{e:past-rows}.

In the equation for $y$ the controlled
transverse terms are therefore bounded in the
$\mathcal M_i$ norm. For the difference of the drift at
the two $x$ positions use
$q\partial_x b=2v^t\mathcal B$ from
\eqref{e:angular-drift}, where $v$ is the mixed
velocity column. Its norm after integration is
bounded by \eqref{e:past-range}, since
$\int\dd x/q\lesssim1$ on the interval and
$v$ is bounded. For this length bound use
$G\asymp1$ up to $s_0$ and thereafter
$q z_x\asymp1$ with $z$ of \eqref{e:long-tube}.
For the difference at the two $y$ positions use
\eqref{e:past-drift}. Thus backward integration
bounds the distance throughout $[s,s_*]$ by
\[
     C'\big(1+\Pi+e^{-9U/10}
               |\mathcal M_*^{-t}(y_1(s_*)-y_2(s_*))|\big)
\]
by \eqref{e:past-compression}. Divide the projected
axis of the terminal cylinder into intervals of
length at most $(1+\Pi)e^{9U/10}$ in the final
norm. Each gives diameter $O(1+\Pi)$ in the
initial norm. Counting the intervals proves
\eqref{e:past-area}.

On the part most relevant for the integral,
\begin{equation}\label{e:past-strip}
      e^{-\tau_*/2}\le T\le h^{-1/2},
\end{equation}
the factor $1+\Pi$ in the second term of
\eqref{e:past-area} can be replaced by
$1+\log_+ T$. In fact at fixed $s,x$ put
\[
 \rho_0=\min(\rho,l_h),\qquad
 \mathcal M_0=e^{u_\infty}
         \begin{pmatrix}\rho_0 L_A\\ L_B-Q_\circ L_A\end{pmatrix}.
\]
At area $\rho_0$ on each projected path this
matrix agrees with $\mathcal M$ up to a bounded
left factor with bounded inverse by the estimates
for $T\le1$. Thus $\|\mathcal M_0\mathcal M_i^{-1}\|
\lesssim e^{-9U/10}$ by the calculation in
\eqref{e:past-compression}. For later area
$\rho'\le\rho_0$, the first column of
$\mathcal M\mathcal M_0^{-1}$ costs at most
$C'\rho'/\rho_0$ and the second is bounded.
Indeed the lower entry in the first is
$e^{u-u_\infty}(Q_\circ-Q)/\rho_0$ at area $\rho'$.

Consider two paths in one of the intervals
just counted. In the coordinates
$\mathcal M_0^{-t}\delta y$ the first component
of their separation at $s_*$ is therefore bounded by
\[
     C'\frac{e^{-\tau_*}}{\rho_0}(1+\Pi)e^{9U/10}
\]
and the second by $C'(1+\Pi)e^{9U/10}$.
The control terms integrated from area $\rho_0$
to $s_*$ cost $O(1)$ and $O(1+\Pi)$ respectively
in these components, using \eqref{e:past-rows} and
$-\dd\log\rho'/\dd s\asymp1$ by \eqref{e:causal-wave}.
On returning to the $\mathcal M_i$ norm the
first components contribute $O(1)$ by
\eqref{e:past-strip}, while the second contribute
$O(1+\Pi)$ in a single fixed direction.
The earlier controls cost $O(\log_+T)$ by
\eqref{e:past-range}. The integrated drift
difference in this norm is $o(1)$ by
\eqref{e:past-drift} and the previous diameter
bound, since also the mixed velocity is
exponentially small here. Thus each piece lies
within $O(1+\log_+T)$ of a segment of length
$O(1+\Pi)$. Counting as before proves the improvement.

\smallskip\noindent\emph{The critical integral.}
In $s$ units the optical volume is
$\dd x\,\dd y/(q|\det\mathcal B|)$, so by
\eqref{e:past-rows} we multiply the bound
\eqref{e:past-area} by $C'\dd x/(Gf^2)$.
There is no drift factor in the spacetime
Jacobian. First consider the term $(1+\Pi)^2$.
Up to $s=\theta$ use $t$ units. Since
$N_t=h^2N_s$, the optical volume gains a
factor $h^{-6}$, and $f\gtrsim h$. Thus the volume from this
term is $O(h^{-12})$ per slice. Here
$N_t^4\mathfrak K\lesssim1$ by the initial
estimates used in \eqref{e:ray-universal} and
$N_t\lesssim N_0e^{-t/2}$ by \eqref{e:ideal-rate}
and its proof. Integrating with factor
$N_t^{2/3}(N_t^4\mathfrak K)^{5/6}$ costs at
most $C'h^{29}$. From $\theta$ to $s_*$ in $s$
units the lapse is exponentially small by
\eqref{e:ideal-affine} and its proof, absorbing
all polynomial factors.

For the term containing $\bar h^{-2}$ use $s$
units throughout. By \eqref{e:past-compression},
\[
    f^{-2} N_s^{2/3}(N_s^4\mathfrak K)^{5/6}
       e^{-9U/10}\lesssim\lambda_h^{2/3}
    \begin{cases}
       T^{2/3} & T\le1,\\
       e^{-cT^2} & 1\le T\le h^{-1/2},\\
       e^{-c/h} & T\ge h^{-1/2}.
    \end{cases}
\]
For the first line use $N_s\lesssim\lambda_h T$.
In the other two the net exponential factor is
$e^{-U/6}$, absorbing the polynomial in $T$ when
$T\le h^{-1/2}$, where $f\asymp1$, and every
fixed power of $h^{-1}$ otherwise. Outside
\eqref{e:past-strip} this absorbs even the
original factor $1+\Pi$ and the duration
$O(1+\Pi)$.

On \eqref{e:past-strip} the first two bounds,
multiplied by $1+\log_+T$, are integrable
uniformly in $\dd s\,\dd x/G$. Indeed on each
slice $T$ is comparable to its value on the
central normal by $G\partial_x\log T=d$ and the
bounded longitudinal length. On this normal
$-\partial_s\log T=c\asymp1$ here. This proves
the upper bound in \eqref{e:past-cost}, including
the earlier term $O(h^{29})$ by \eqref{e:past-scale}.
Summation proves convergence in
\eqref{e:past-integrals} by the finite four-volume
in \eqref{e:endpoint-volumes}.

\smallskip\noindent\emph{Disjoint regions in the wave.}
In the straightened entering coordinates of
the next box take the segment
$|\bar x|\le1,\ \bar y=\bar y_*$. It is inside
$P_\omega$ by \eqref{e:endpoint-lifetime}.
Follow its normals back to $s_r$ of
\eqref{e:wave-chart} and take their straightened
parameter labels $y_r$ there. For the first
parameter component we have
\begin{equation}\label{e:past-separation}
      \left|\frac{\dd y_r^\eta}{\dd\bar x}\right|
          \asymp\bar h^{-2}e^{u_\infty}|d_2|,\qquad
                   \|P_h\|\lesssim e^{u_\infty}|d_2| ,
\end{equation}
where $P_h$ is the chart matrix in that formula.
In fact, in the old terminal labels the tangent
to the segment is $\bar h Z$ up to an error
$O(\bar h^2 e^{C\nu\Pi})$ by the chart estimate
preceding \eqref{e:central-condition}, including
the $O(\bar h^5)$ straightening of the new
longitudinal row. Use
$|Z^\eta|\asymp e^{u_\infty}|d_2|/\bar h^3$
in \eqref{e:second-columns}. The $O(h^4)$ changes
in the old transverse labels do not affect this
comparison by \eqref{e:axis-direction}. From $s_*$
back to $s_r$ the further change of parameters
along normals is exponentially small with its
derivative by \eqref{e:angular-early}. This proves
the first bound. For the second use \eqref{e:past-rows}
at $s_r,x_*$ with $U,\widehat P$ bounded and
$Q=O(h^{-1})$ by \eqref{e:central-Q} and the
small $T$ comparison above. Since
$|d_1/d_2|\le h^{3-2\rho_*}$, the two rows in
\eqref{e:past-matrix} cost at most
$C' e^{u_\infty}|d_2|$ by \eqref{e:angular-input}.
The fitted transverse matrix in the wave chart
has bounded inverse at this point.

Choose a fixed small open box about $(T_0,0,0,0)$
for some $T_0>0$ in the wave coordinates.
It is contained in the chronological past of
the corresponding normal at $T_0/2$ for all
late steps, by the uniform metric and normal
comparison of Theorem~\ref{t:wave-geometry}.
Indeed the limiting vertical segment is timelike
uniformly on the compact family of metrics.
All such boxes therefore belong to the past on
this step, using also the retreat to entry.
By \eqref{e:past-separation} we can choose at
least $c\bar h^{-2}$ of them disjointly, taking
spacing $C'\bar h^2$ in $\bar x$ with a large
fixed constant. The labels $s,x,y$ in
\eqref{e:wave-chart} are common to all the boxes.

Put $D=\sum_\nu d_\nu p_\nu$ and
$F=\prod_\nu |P_\nu|^{p_\nu}$. In the rescaled
metric the function $\lambda_h^{2D}F$ converges
on each extraction to the product formed with
the highest weighted parts in the limiting wave.
This product cannot vanish on an open set.
Indeed analyticity would give a polynomial
relation everywhere, contradicting
Proposition~\ref{p:wave-algebra}. Thus on a
smaller box the product is bounded away from
zero. By compactness and $C^2$ convergence the
constant and the fraction of volume retained
can be taken uniformly, allowing either orientation.
The same argument works for $\mathfrak K^{5/6}$.
Consequently on the step
\[
             \int F\,\dd V_{\g}\gtrsim
                \bar h^{-2}\lambda_h^{4-2D}
                   =\bar h^{\,10-6D+o(1)} .
\]
This proves divergence for $D>5/3$ and the lower
bound in \eqref{e:past-cost} at equality. The
upper bound for $D\le5/3$ follows from
$F\lesssim 1+\mathfrak K^{5/6}$ and the preceding
calculation. The volume term is negligible by
\eqref{e:endpoint-volumes} and \eqref{e:past-scale}
since $N_0\le h^{60}$.

\smallskip\noindent\emph{Logarithmic weights.}
On the smaller boxes at the critical power,
$F\gtrsim\lambda_h^{-10/3}$, so
$L_1\gtrsim h_j^{-2}$. Throughout the step
$L_1\lesssim h_j^{-2}$. Indeed the lapse in
either $s$ or $v$ units is at least $e^{-C'\Pi}$
by \eqref{e:affine-switch}, \eqref{e:past-rows}
and \eqref{e:past-compression}. Here
$U\ge-C'$, $\rho\gtrsim e^{-\tau_*}$, and
$|\widehat P|\le U/10+C'$ as above. Use the
polynomial curvature bounds in these units.
Thus for any fixed nonnegative exponents
the weighted integral on step $j$ is comparable to
\[
     \left(\frac{S_j}{\log(1/h_j)}\right)^{2/3}
                     \prod_{k=1}^m h_{j+1-k}^{-2\beta_k}
\]
by \eqref{e:central-scale}. With $\beta_k=\beta_k^*$
this is comparable to $h_{j-1}^{4/3} S_{j-1}^{2/3}$
for $m=1$, and to $S_{j-m}^{2/3}$ for $m\ge2$,
by \eqref{e:affine-recur}. The extra $2/3$ in the
second exponent comes from the logarithm in
$l_h$. These bounds sum, whereas increasing the
last exponent by any positive amount gives
divergence since $\log(1/h_{j+1-m})\asymp h_{j-m}^{-2}$.
For a first unequal exponent, truncate there and
choose a positive exponent strictly between the
two for comparison as $F\to\infty$. All subsequent
logarithms cost less than any positive power
of this one. This proves \eqref{e:past-logarithms}
for real exponents and completes the proof.
\end{proof}
\section{The shape of the synchronous sections}
\label{s:synchronous-shape}

Compare observers approaching the same endpoint
at equal remaining proper time. In the tube of
Theorem~\ref{t:observer-tube} even the intrinsic
diameter tends to zero. Its rate of decrease
changes repeatedly. At the start of each long
interval of slow contraction one principal rate
changes on a universal time scale.

Write $u=-\log r$ in \eqref{e:observer-tube}.
In a parallel orthonormal frame of the rest
space set
\[
       J=\partial_w X,\qquad g_r=J^tJ,\qquad
       S=rJ_rJ^{-1}=-J_uJ^{-1}.
\]
Thus $S/r$ is the shape operator for the
normal $X_r$, with the convention of differentiating
the normal. Write $\sigma_1\ge\sigma_2\ge\sigma_3$
for the singular values of $J$ in launch coordinates
and $D$ for the diameter of $(B,g_r)$ in its
length metric.

Fix a datum and a tree as in Theorem~\ref{t:synchronous},
with the same small amplitude interval throughout.
Starting at a late step $j_0$, put
\begin{equation}\label{e:section-scales}
 \begin{aligned}
       L_j&=\log(1/h_j),&
       \rho_j&=\prod_{j_0<k\le j}h_k,\\
       U_j&=6L_{j+1}+14\log(1/\rho_j)+\log L_j,&
       d_j&=\rho_j^4 h_{j+1}^3 .
 \end{aligned}
\end{equation}
These times are common to all the observers
on a path. The marks of Theorem~\ref{t:central-clock}
have $u_j=U_j+O(j)$ by the proof of
\eqref{e:record-peak-time}. We write $\lesssim_j$
and $\asymp_j$ to allow factors $e^{Cj}$.

\begin{theorem}\label{t:synchronous-shape}
The following estimates hold uniformly over
the paths and $w\in B$. For $U_j\le u<U_{j+1}$ put
\[
              b(u)=\max\{U_j/2,u-U_{j+1}/2\}.
\]
Then
\begin{equation}\label{e:section-lengths}
 \begin{aligned}
    \log D,\ \log\sigma_1&=-u+b(u)+O(\sqrt u),\\
    \log\sigma_2,\ \log\sigma_3&=-u+O(\sqrt u).
 \end{aligned}
\end{equation}
In particular the accumulation interval of
$\log D/\log r$ is $[1/2,1]$. Across the change
of axis we have the sharper bounds
\begin{equation}\label{e:section-sharp}
       D,\ \sigma_1\asymp_j r/d_j,\qquad
       \sigma_2,\ \sigma_3\asymp_j r
                  \qquad(U_j\le u\le 2U_j).
\end{equation}

For each fixed integer $m\ge1$, with $\log_i$
denoting iterated logarithms, put
\[
    H_m(u)=u^{3/2}(\log u)^2
                     \prod_{i=2}^m(\log_i u)^{3/2}.
\]
For $F=D,\sigma_1$ or $\|SJ\|$, and every $\epsilon>0$,
\begin{equation}\label{e:section-optimal}
      H_m(u)\frac F{\sqrt r}\longrightarrow0,
      \qquad
      \limsup_{u\to\infty}
      (\log_m u)^\epsilon H_m(u)\frac F{\sqrt r}
                                                  =\infty .
\end{equation}
Here $\|SJ\|/r$ is the norm of the covariant
derivative in the launch variables of the
future unit velocity.
\end{theorem}

\begin{proof}
\emph{The Jacobi fields selected by the endpoint.}
Write $Y$ for $J_0$ of the proof of
Theorem~\ref{t:central-collapse}, starting at
entry $j_0$ with fixed spatial covector.
Use $Z,P_0$ for its matrices of position and
covector variations at fixed harmonic time in
the current labels, and $Z_s,P_s$ for those
of the synchronous family. At the same event
\[
                Y^{-1}J=Z^{-1}Z_s
\]
since passage from a spatial variation to
the rest space projects along the velocity.
On step $j$ the graph estimates in that proof give
\[
      |Ze|\asymp |Z_{\rm in}e|,\qquad
      \|P_0 Z^{-1}\|\le Cp_j,\qquad p_j=|\pi_x(0)|.
\]
At a restart $Z_{\rm in}$ for the next step
is $B_f^{-1} Z_f$, where $B_f=\partial w_f/\partial\bar w$
has norm $O(h_j h_{j+1})$. Hence
$\|Z_{\rm in}^{-1}\|\le C^j h_j$.
We also have $\|Z_s\|\le C^j$ at entry.
Indeed, in the proof of Theorem~\ref{t:synchronous}
each inversion $I_i$ has launch derivative
bounded by $C^i$ at fixed initial scale and
position derivative at most $h_{i+1}^{1/2}$.
Summing the chain rule from $i=j$ onwards
gives this Lipschitz bound for the finite
approximations of $w_j$ and hence for their
uniform limit, which is $C^1$ by geodesic flow.

Thus $Y^{-1}J$ tends to zero along the entries.
The integral formula for Jacobi fields in the
proof of Theorem~\ref{t:central-collapse} now gives
\begin{equation}\label{e:section-tail}
   J=YA C_*,\qquad
   A(u)=\int_u^\infty e^{-v}F(v)F(v)^t\,\dd v,\qquad
   F(v)=Y(v)^{-1}
\end{equation}
with $C_*$ constant along the ray. Both $C_*$
and its inverse are uniformly bounded. In fact $-C_*$
is the Wronskian of $Y,J$ in future proper time.
It depends continuously on $w,\omega$ by
Theorem~\ref{t:synchronous} and finite evolution.
The formula extends to $\overline B$ by the same
estimates. A vector in the kernel of $C_*$ would
give an identically zero Jacobi field, impossible
already at launch by spatial projection. Use
compactness of $\overline B$ and of the path space.

\smallskip\noindent\emph{Propagation in logarithmic time.}
Let $\cQ$ be the tidal operator of
Section~\ref{s:affine-tides} multiplied by $r^2$,
so that $P=\|\cQ\|=r^2\mathcal T$. For $W=Y,J$
we have
\begin{equation}\label{e:section-riccati}
  W_{uu}+W_u+\cQ W=0,\qquad
  S_W' = S_W^2-S_W+\cQ,\qquad S_W=-W_uW^{-1}.
\end{equation}
Both $S_W$ are symmetric, by the vanishing
Wronskian for $Y$ and normality for $J$.
They are uniformly bounded at late times.
Indeed $P\le C$ by Theorem~\ref{t:central-force}.
Each ordered eigenvalue satisfies
$|\lambda'-\lambda^2+\lambda|\le P$ almost
everywhere by the variational principle.
Large positive values force blowup within one
unit forwards and large negative ones within
one unit backwards, contrary to invertibility.

We use the following bounds, with $e_j$ the
logarithmic time of entry to step $j$,
\begin{equation}\label{e:section-cost}
    P(u)\lesssim (1+u_j-u)^{-1/2}\quad(e_j\le u\le u_j),
        \qquad \int_{u_j}^{e_{j+1}} P(u)\,\dd u\le C .
\end{equation}
In fact $e_j\asymp L_j$, $U_j\asymp h_j^{-2}$
by \eqref{e:affine-entry}, \eqref{e:affine-early}
and \eqref{e:central-scale}. On the initial part
use $P\lesssim h_j$ by \eqref{e:force-first}.
Next, with $\omega_{\rm a}=2t_a\le1-\delta$ and
$M=\omega_{\rm a}(1+\log(1/\omega_{\rm a}))/h_j$
large, Proposition~\ref{p:screen-bound} and its
proof give
\[
          P\asymp M^{-1},\qquad
          \dd u/\dd\tau=1/\mathcal R_h\asymp M^2 .
\]
Here $-\partial_\tau\log M\asymp1$.
Thus $u_j-u\asymp M^2$ for $M$ large, since
the remaining compact positive intervals of
$T=t_a/l_h$ to the mark have bounded duration
by \eqref{e:force-transfer} and the clock comparison
preceding \eqref{e:record-average}.
After the mark, starting at a fixed small $T$,
\eqref{e:decline-clock} gives
$T\asymp e^{u_j-u}$ down to $T'=3\cB/5$.
Here $P\lesssim T^2+T/L_j+h_{j+1}$ by
\eqref{e:decline-force}, \eqref{e:decline-complex}
and \eqref{e:grazing-profile}. The rest costs
$O(h_{j+1} L_{j+1})$.

Consequently the integral of $P$ on $[u,v]$
is $O(1+\sqrt{v-u})$, summing complete steps
by their rapid growth. Variation of constants
in \eqref{e:section-riccati} yields
\begin{equation}\label{e:section-propagation}
  \|W(v)W(u)^{-1}\|+
       e^{u-v}\|W(u)W(v)^{-1}\|
       \le C\exp\left(C\int_u^v P\right),\qquad u\le v .
\end{equation}
Indeed the free first order propagator is
bounded forwards and costs $O(e^{v-u})$
backwards. The initial derivative is controlled
by the bound on $S_W$.

\smallskip\noindent\emph{Volume of the reference fields.}
Put $V=|\det Y|$, $h=h_j$, $\bar h=h_{j+1}$.
By \eqref{e:central-jacobi} and
\eqref{e:central-compression} on step $j$,
\[
      V\asymp V(e_j) H_t/(h^2 p_j),\qquad
                 V(e_j)\asymp_j \rho_j^4/h .
\]
The Hamiltonian ratio is comparable to one
through $s=\theta$ and then to the fitted area
$t_a$ up to $s_*$. Indeed in $s$ units $H_s\asymp p_j q$
there, with the speed $q$ comparable to area
by the constant ratio in the fit and the
displacement estimate of \eqref{e:force-transfer}.
On the last interval, with $T'=\tau_*+v$ in
the notation of \eqref{e:decline-clock}, the
ratio is comparable to $e^{-T'}+h\bar h^3$ by
\eqref{e:affine-switch}.
Set
\[
       d_j^0=\rho_j^4/L_j,\qquad
       R_j=U_j+\log(d_j^0/d_j).
\]
Thus $R_j=3U_j/2+O(\log U_j)$.
We obtain
\begin{equation}\label{e:section-volume}
       V(u)\asymp_j \max\{d_j^0 e^{U_j-u},d_j\}
                           \qquad(U_j\le u\le e_{j+1}).
\end{equation}
Indeed at the mark $t_a\asymp h/L_j$, and
then use \eqref{e:decline-clock} to $s_*$.
In \eqref{e:affine-switch} as long as $e^{-T'}\ge
h\bar h^3$, the remaining time is comparable to
$N_0^2 b^2 e^{2u_\infty}e^{-T'}/p_j$, giving
the same formula by \eqref{e:record-peak-time}.
Thereafter the volume is comparable to $V(e_{j+1})$.
Shifting the mark by $O(j)$ is allowed by the
bound on $S_Y$.

In particular with $a(u)=\min\{u-U_j,U_j/2\}$
on $[U_j,U_{j+1})$,
\begin{equation}\label{e:section-volume-log}
                \log V(u)=-a(u)+O(\log u).
\end{equation}
On the next step the volume stays comparable
to its entering value until $\theta$. After
that $u\gtrsim h_{j+1}^{-2}$ by lapse decay
up to $\theta/2$, so the extra logarithmic
cost $O(L_{j+1})$ up to the next mark is
$O(\log u)$. This also explains the reset of
$a$ at $U_{j+1}$, since $U_j=O(\log U_{j+1})$.

\smallskip\noindent\emph{The two transverse lengths.}
We keep track of the label scales needed to
estimate the diameter. Put
\[
                M_j=\rho_j^{-3/2}\prod_{j_0\le k<j}L_k .
\]
Uniformly throughout step $j$,
\begin{equation}\label{e:section-labels}
       \|Z\|\lesssim_j M_j,\qquad
       |\det Z|\asymp_j p_j^{-1}\rho_j^{-3/2}M_j .
\end{equation}
In fact the columns of $B_f$ have scales
$h\bar h,\bar h^{3/2}/L_j,\bar h^{3/2}$ and
after this division the matrix and its inverse
are bounded. Use \eqref{e:axis-direction}
and \eqref{e:central-curve-columns}. For the
lower bound $|E_1^\eta|\asymp 1/L_j$, take the
$y$ components in the decomposition
$\partial_\xi=A Z_{\rm ax}+B E_1$ used in the
proof of \eqref{e:central-curve-columns}, writing
$Z_{\rm ax}$ for the axis there. We have
$|A|\asymp h^{-1}$, $|B|\asymp L_j/|b_1|$,
and the first $y$ component of $Z_{\rm ax}$
has magnitude comparable to $h/|b_1|$ by
\eqref{e:axis-slope-variation} and the estimate
of $Y^y$ there. The change from $y$ to $\beta$
costs $O(h^4)$ in the differential. The same
column bounds hold across the new box by
the chart estimates following \eqref{e:return-second}.
Iterate the graph estimates using
$\bar p/p\asymp h\bar h$ to get
\eqref{e:section-labels}.

We use the spatial coframe $\mathrm G$ and
$F_j=N_0/|d_1|$ of \eqref{e:stretch-transfer}.
That estimate and \eqref{e:affine-height} give
$F_j\asymp_j\rho_j^{3/2}$. From $s_*$ to $s_f$,
\begin{equation}\label{e:section-inverse}
      \|Y\|\lesssim_j 1,\qquad
      \|ZF\|\asymp_j M_j/V,\qquad
      \|F\|\asymp_j 1/V .
\end{equation}
For the first bound use
$Y^tY=Z^t(\mathrm G^t\mathrm G+\pi^t\pi)Z$.
By \eqref{e:stretch-component} and the
estimate of $\pi X$ following it,
$\rho_j^{3/2}\|\dd\zeta\, Z\|+\|\pi Z\|\le C$.
These two estimates used only the chart and
variation bounds, so apply without a restriction
on the signed parameters. The error in
\eqref{e:stretch-transfer} is harmless since
$\rho_j^{3/2}M_j=h_j^{-o(1)}$.
For the second bound $(ZF)^{-1}$ has the same
Gram matrix as the matrix formed by stacking
$\mathrm G$ and $\pi$. Its two
largest singular values have product comparable
to $F_j p_j$ by \eqref{e:stretch-transfer},
$|\pi_x|\asymp|\pi|\asymp p_j$ and $F_j=o(p_j)$.
The product of all three is $V/|\det Z|$.
Apply \eqref{e:section-labels}. The last bound
follows by division by $\|Z\|$ and the adjugate
formula.

We also have $\|Y\|\lesssim_j 1$ at the common
harmonic section where $T=1$ on the fitted
characteristic. Indeed the coframe calculation
after \eqref{e:length-height} gives the same
first bound, using only boundedness of the
Ernst height there and $|Q|\lesssim h^{-1}$.
These hold for every path by \eqref{e:wave-normalize},
Theorem~\ref{t:wave-geometry} and \eqref{e:central-Q}.
This section is at $u=U_j+O(j)$ on every ray.
By \eqref{e:section-cost} and
\eqref{e:section-propagation} we therefore have
\begin{equation}\label{e:section-direct}
    \|Y(v)\|+\|Y(v)Y(u)^{-1}\|\lesssim_j 1
                    \qquad(U_j\le u\le v\le 10U_j).
\end{equation}
Here $10U_j<e_{j+1}$ by \eqref{e:affine-logs}.

\smallskip\noindent\emph{The tail integral.}
For any late $u\le v$, the adjugate formula gives
\begin{equation}\label{e:section-adjugate}
       \|Y(u)F(v)\|\le
            \frac{V(u)}{V(v)}\|Y(v)F(u)\|^2 .
\end{equation}
Globally $\|Y(v)\|\le e^{O(\sqrt v)}$ by
\eqref{e:section-propagation}. Thus
$\|F(v)\|\le e^{a(v)+O(\sqrt v)}$, with
$a(v)\le v/3$. For $U_j\le u\le2U_j$
the part of $A$ beyond $10U_j$ is consequently
$O(e^{-3U_j})$. On the intervening interval set
\[
      I(u)=\int_u^{10U_j}e^{-v}V(v)^{-2}\,\dd v
                   \asymp_j e^{-u}/(V(u)d_j)
\]
by \eqref{e:section-volume}, splitting at $R_j$.
From \eqref{e:section-direct} and
\eqref{e:section-adjugate},
\[
      \|A\|\lesssim_j I(u),\qquad
      \|YA\|\lesssim_j V(u) I(u).
\]
Both have matching lower bounds. For the first
integrate the trace on one unit starting at
$\max\{R_j,u\}$, using \eqref{e:section-inverse}.
This interval lies between $s_*$ and $s_f$ by
\eqref{e:affine-logs} and $\tau_*\le\cB/20$.
For the second use $\|F(u)\|\lesssim_j 1/V(u)$.

To estimate the second singular value use
the following identity for any part $A_0$
of the integral \eqref{e:section-tail}.
With $f_i(v)$ the columns of $F(v)$,
\[
   \tr(\wedge^2 A_0)=\sum_{i,k}\iint_{v<z}
       e^{-v-z}|f_i(v)\wedge f_k(z)|^2\,\dd v\,\dd z .
\]
This follows by expanding
$((\tr A_0)^2-\tr(A_0^2))/2$.
For $u\le v\le z\le 10U_j$, by
\eqref{e:section-adjugate},
\begin{equation}\label{e:section-wedge}
 \begin{aligned}
    |f_i(v)\wedge f_k(z)|
       &\le\|\wedge^2 F(v)\|\ \|Y(v)F(z)\|\\
       &\le \frac{\|Y(v)\|\ \|Y(z)F(v)\|^2}{V(z)}
       \lesssim_j V(z)^{-1}.
 \end{aligned}
\end{equation}
Thus the trace for this truncated integral
is at most $e^{-u}I(u)$ up to $e^{Cj}$.
Dividing by its largest eigenvalue and adding
the negligible tail bounds the second eigenvalue
of $A$ by $e^{-u+O(j)}$. Use \eqref{e:section-direct}
to get the same bound for $\sigma_2$. For a lower
bound on $\sigma_3$,
integration over the first unit and boundedness
of $S_Y$ give
\[
      A(u)\ge c e^{-u} F(u)F(u)^t,\qquad
               \|A^{-1}F\|\le C e^u\|Y\|
\]
by inverting $YAY^t$. This proves the singular
value assertions of \eqref{e:section-sharp}.

\smallskip\noindent\emph{Intrinsic diameter.}
The upper bound follows by joining points
by straight lines in the launch ball. To
prove a lower bound we use the momenta as
local coordinates on the section $T=1$ just
used. Write $z,\pi$ for the position and momentum
maps there, with derivatives $Z_s,P_s$.
At this common harmonic time the Wronskian reads
\[
         Z^t P_s-P_0^t Z_s=-C_*,\qquad
                 Z^tP_0=P_0^t Z .
\]
Indeed in differentiating $\pi_i=\g(\dot\gamma,\partial_i)$
the connection terms cancel by symmetry, and
shifting the variations along the velocity
leaves the Wronskian unchanged by unit speed
and the geodesic equation. Since $Z_s=ZA C_*$,
\[
                       P_s=(P_0 A-Z^{-t})C_* .
\]
The bound on $A$ from the first unit gives
$-A'\le C A$, so the estimate of $\|A\|$ at
$U_j$ persists here up to factors $e^{Cj}$. Thus
$\|A\|=e^{-U_j/2+O(\log U_j)}$, whereas
$M_j=e^{O(\log U_j)}$. Hence $P_s$ is invertible,
$\|P_s^{-1}\|\lesssim_j M_j$, and
\begin{equation}\label{e:section-momentum}
         Z_s P_s^{-1}=-Z A Z^t+O(e^{-U_j+O(\log U_j)}).
\end{equation}
Here $\tr(Z A Z^t)\gtrsim_j M_j^2 I(U_j)$,
with $I(U_j)\asymp_j e^{-U_j}/(d_j^0 d_j)$
uniformly on the ball.
Indeed integrate over $[R_j,R_j+1]$, using
$|Z e|\asymp |Z(v)e|$ on this step and
the middle estimate of \eqref{e:section-inverse}.

The momentum map has an inverse branch on a
ball of radius $e^{-Cj}/M_j$ about the momentum
at the centre of $B$. Lift radial segments from
that centre. The inverse derivative bound keeps
the lifts inside a compact subball, giving
continuation and a $C^1$ branch by local inversion.
Apply the divergence theorem to $z$ in these
momentum coordinates on half that ball,
subtracting a constant vector. By
\eqref{e:section-momentum} the Euclidean diameter
of $z(B)$ is at least $e^{-Cj}M_j I(U_j)$.
On the other hand at this section
\[
       |Z_s e|\le\|ZF\|\,|Je|
                \lesssim_j (M_j/d_j^0)|J(U_j)e|
\]
by the adjugate bound and boundedness of $S$.
Integrating along arbitrary joining paths gives
$D(U_j)\gtrsim_j d_j^0 I(U_j)$, as required.
For $U_j\le u\le2U_j$ propagate the lower bound
by \eqref{e:section-propagation} backwards from
$u$ to $U_j$, with integrated cost $O(j)$.

\smallskip\noindent\emph{Between the observations.}
Let $U=U_{j+1}$. For $2U_j\le u<U$,
propagation of $J$ as above from $U_j$
gives the lower bound $e^{-u+U_j/2-O(\sqrt u)}$
for $D$ and $\sigma_1$. For $u\ge U/2$ we also
get $e^{-U/2-O(\sqrt u)}$ from the estimate
at $U$, using forward propagation. These give
the required lower bounds in \eqref{e:section-lengths}.

On $v\ge u$ the maximum of $-v+2a(v)$ equals
\[
                m=\max\{-u+U_j,-U/2\}.
\]
Indeed the next maximum is at $3U/2$, and
subsequent maxima decrease. Since $-v+2a(v)\le
-v/3$ and $m\ge-u$, its exponential times
$e^{O(\sqrt v)}$ has integral at most
$e^{m+O(\sqrt u)}$, splitting at $6u$.
It follows from \eqref{e:section-adjugate}
and \eqref{e:section-volume-log} that
\[
       \|YA\|\le e^{m-a(u)+O(\sqrt u)},\qquad
       \tr(\wedge^2 A)\le e^{-u+m+O(\sqrt u)} .
\]
For the second estimate use \eqref{e:section-wedge}
with $e^{O(\sqrt z)}$ in place of $e^{Cj}$.
Now $m-a(u)=-u+b(u)+O(\log u)$, since
$U_j=O(\log u)$ whenever $u\ge U/2$.
This proves the first upper bound. We also have
$\|A\|\ge e^{m-O(\sqrt u)}$. For $u\ge U/2$
use $\|A\|\ge \sigma_1/(\|Y\|\|C_*\|)$.
For $u<U/2$ use
\[
  \|F(2U_j)\|\le \|F(u)\|\,
                   \|Y(u)F(2U_j)\|
\]
and \eqref{e:section-inverse} at $2U_j$.
The last factor costs $e^{O(\sqrt u)}$ by
\eqref{e:section-propagation}. Thus
$\|F(u)\|\ge e^{U_j/2-O(\sqrt u)}$ and the
first unit in $A$ suffices. Dividing the trace
bound by $\|A\|$ now gives the estimate for the
second eigenvalue as before. This completes
\eqref{e:section-lengths}.

\smallskip\noindent\emph{The sharp logarithmic factors.}
By \eqref{e:section-lengths} and \eqref{e:section-sharp}
it remains to control the approach to $U_j$,
say $u=U_j-d$ with $0\le d\le U_j/5$.
On $[u,U_j]$ the integral of $P$ costs
$O(j+\sqrt d)$. We also have
\[
          d_j^0\lesssim_j V(u)
              \lesssim_j d_j^0 e^{C\sqrt d}.
\]
Indeed before the mark the possible growth
factor is at most $C(1+T)$. For
$\omega_{\rm a}\le1-\delta$ and large $M$
use $M^2\asymp u_j-u$ from \eqref{e:section-cost}
and $T\lesssim 1+M^2$, the latter immediate
by splitting at $\omega_{\rm a}=\sqrt h$.
Earlier, $d\gtrsim h^{-2}$ by the cost in
$u$ of a fixed interior interval of
$\omega_{\rm a}$, and $V(u)/d_j^0\lesssim_j L_j/h$.
The displacement of the mark costs $e^{O(j)}$.
Thus \eqref{e:section-adjugate} applied up
to $U_j$ gives $\|Y(u)\|\lesssim_j e^{C\sqrt d}$.
In \eqref{e:section-tail} the integral up to
$U_j$ contributes at most
$e^{-u+C\sqrt d+O(\log U_j)}$ to $\|J(u)\|$.
For the rest use $Y(u)F(U_j)J(U_j)$.
Consequently
\begin{equation}\label{e:section-envelope}
    \frac{\sigma_1(u)}{\sqrt r}\lesssim_j
       \frac{e^{-U_j/2}}{d_j}\, e^{-d/2+C\sqrt d},
       \qquad
       \frac{e^{-U_j/2}}{d_j}=\frac{\rho_j^3}{\sqrt{L_j}} .
\end{equation}
At $U_j$ the bound is attained up to factors
$e^{Cj}$ also for $D$.
For $\|SJ\|=\|J_u\|$ use that $\|J\|$ falls
by at least a factor two on $[U_j,U_j+C_0 j]$
for sufficiently large fixed $C_0$ by
\eqref{e:section-sharp}. Integration gives
the same lower bound somewhere in this interval.

Since $U_j\asymp h_j^{-2}$ and, for each fixed
$i\ge1$, $\log_i U_j\asymp h_{j-i}^{-2}$ by
\eqref{e:central-scale}, multiplication of
$\rho_j^3/\sqrt{L_j}$ by $H_m(U_j)$ leaves
a factor comparable to $\rho_{j-m-1}^3$.
This absorbs $e^{Cj}$ and its reciprocal
grows more slowly than any positive power
of $\log_m U_j$. Away from these intervals
\eqref{e:section-lengths} gives exponential
decay even after division by $\sqrt r$.
This proves \eqref{e:section-optimal}.
\end{proof}

\subsection{The change in the second fundamental form}

The change in slope in \eqref{e:section-lengths}
has a local profile on a single unit of
logarithmic time. We use parallel transport
to compare rest spaces.

\begin{proposition}\label{p:section-shape}
The matrices $S$ are uniformly bounded at late
times. Write
$U=U_{j+1}$ and fix $0<\alpha<1/2<\beta<1$.
On $[\alpha U,\beta U]$ the two largest
eigenvalues of $S$ are $1+O(U^{-1/2})$.
The least takes the value $1/2$ just once,
at $c=U/2+O(\sqrt U)$, and is
\begin{equation}\label{e:section-logistic}
                 \frac1{1+e^{u-c}}+O(U^{-1/2}) .
\end{equation}
Also $S=I+o(1)$ whenever $u-u_j\to\infty$
and $u\le\alpha U$.

If $\mathcal P$ is the orthogonal projection
onto the $1/2$ eigenspace at $c$, then on
bounded intervals of $t$,
\begin{equation}\label{e:section-local}
  \begin{aligned}
    S(c+t)&=I-\frac{e^t}{1+e^t}\mathcal P+O(U^{-1/2}),\\
    J(c+t)J(c)^{-1}
        &=e^{-t}(I-\mathcal P)+\tfrac12(1+e^{-t})\mathcal P
                                          +O(U^{-1/2}).
  \end{aligned}
\end{equation}
The errors hold in $C^1$ and $C^2$, respectively.
\end{proposition}

\begin{proof}
In a slightly larger interval of the same
form we have $P\le\epsilon=C U^{-1/2}$ by
\eqref{e:section-cost} on step $j+1$.
The ordered eigenvalues satisfy the differential
inequality after \eqref{e:section-riccati}.
Outside end margins of length $O(\log U)$
they belong to $[-2\epsilon,1+2\epsilon]$.
Indeed larger deviations would force escape
from the uniform bound forwards or backwards
within those margins. On $[4\epsilon,1-4\epsilon]$
each eigenvalue decreases with speed at least
$\lambda(1-\lambda)/2$. It traverses this
interval in $O(\log U)$ and cannot return.

On each fixed fractional interval strictly
to the left of $U/2$ in the larger interval,
the average of $\tr S$ is $3+O(U^{-1/2})$.
To the right it is $2+O(U^{-1/2})$.
Indeed integrate $-(\log|\det J|)'$ using
\eqref{e:section-lengths}. Thus the larger
two eigenvalues stay within $4\epsilon$ of
one on $[\alpha U,\beta U]$, since otherwise
the average on a later fractional interval
would be at most $1+o(1)$. The least crosses
$1/2$ exactly once by the same averages.
Integration over $[\alpha U,\beta U]$ now
gives $c=U/2+O(\sqrt U)$.

Starting at $c$, compare the least eigenvalue
with $\ell(t)=(1+e^t)^{-1}$. Their difference
satisfies a linear equation with coefficient
$\lambda+\ell-1$ and error at most $\epsilon$.
After a bounded initial interval this coefficient
is bounded away from zero, negative forwards
and positive backwards. This proves
\eqref{e:section-logistic}. On fixed intervals
\eqref{e:section-riccati} and $J_u=-SJ$ give
\eqref{e:section-local} by continuous dependence
and substitution in the equations.
Finally on $[u,\alpha U]$ when $u-u_j\to\infty$
the supremum of $P$ tends to zero by
Theorem~\ref{t:central-force} and
\eqref{e:section-cost}. Backward comparison
from $\alpha U$ keeps all three eigenvalues
within $o(1)$ of one there.
\end{proof}

\subsection{Local limits of the separation}

There are two ways in which a nontrivial
limiting deformation occurs. In a wave it is
the spreading from a point of the limiting
spacetime. In a flat limit one direction can
retain a finite separation at time zero.

\begin{theorem}\label{t:section-limits}
In the parallel rest frame, as $b\downarrow0$,
the matrices
\[
       K_b(x)=J(-\log(bx))J(-\log b)^{-1}
\]
are precompact in $C^2_{\rm loc}(0,\infty)$.
If $-\log b$ stays within bounded distance
of the marks, then with $Q$ the corresponding
limit of $Q_b$ of Section~\ref{s:plane-waves},
\begin{equation}\label{e:section-vertex}
       K(x)=E(x)E(1)^{-1},\qquad
       E''+QE=0,\qquad E(0)=0,\quad E'(0)=I .
\end{equation}
Here $Q$ is the tidal matrix on the incident
null ray in \eqref{e:wave-metric}, with a zero
row and column appended. The matrix $E$ is
invertible for every $x>0$.

If the distance to the marks tends to infinity,
$Q_b\to0$ locally uniformly. Up to constant
orthogonal changes of frame the limits are
precisely
\begin{equation}\label{e:section-free}
              K(x)=\diag(x,x,1-\lambda+\lambda x),
                               \qquad 0\le\lambda\le1 .
\end{equation}
All occur on each observer.
\end{theorem}

\begin{proof}
On the marked intervals the convergence of
the tidal matrix after extraction follows
as in Theorem~\ref{t:plane-waves}. For clarity,
the argument for an arbitrary placement in
Theorem~\ref{t:central-translation} uses the
affine parameter
\[
        x=C_1\int_0^T e^{2\upsilon+p}\,\dd T
                   \quad\text{on }X=-\sigma T
\]
of \eqref{e:wave-metric}. Here $C_1>0$ puts
$x=1$ at the limiting observation. Indeed the
affine density comparison \eqref{e:force-transfer}
gives this change of parameter with its derivative
on compact positive intervals, using
\eqref{e:decline-clock} at the lower end.
The parallel frame argument of
Section~\ref{s:plane-waves} then applies
by Theorem~\ref{t:wave-geometry}. The matrix
$Q$ extends regularly to zero and is nonzero
somewhere by the threshold at the mark.
Away from the marks use Theorem~\ref{t:central-force}.

Since $K_b''+Q_b K_b=0$ with data $I,S(-\log b)$
at one, this gives the compactness. Every
limit is invertible at positive $x$ by the
bound on $S$, with limiting shape $xK'K^{-1}$.
In a wave this shape tends to $I$ as $x\downarrow0$
by Proposition~\ref{p:section-shape}, using
a diagonal sequence. Since $K$ and $K'$ extend
to zero, $xK'= (xK'K^{-1})K$ gives $K(0)=0$.
This proves \eqref{e:section-vertex}.

To exclude an additional change of shape
before reaching the wave we use
\begin{equation}\label{e:section-spreading}
                  \det E(x)=x^{2+o(1)}
                                \qquad (x\to\infty).
\end{equation}
In the two dimensional screen take the Jacobi
matrix $Z=(Z_1,Z_2)$ of the Killing fields
$\partial_Y,\partial_Z$ as in \eqref{e:plane-pair}.
In suitable axes $Z_1(0)=e_1$, $Z_2(0)=0$,
$Z_2'(0)=\kappa e_2$ with $\kappa>0$, and
$\det Z=T$. These facts follow directly from
\eqref{e:wave-metric} since $A=O(T^2)$ at zero.
Its Wronskian vanishes by the data at zero.
Write $E_\perp$ for the screen block of $E$.
Its second column is $Z_2/\kappa$, and
\[
       (Z^{-1}E_\perp)'=(Z^t Z)^{-1} Z(0)^t
\]
by the Wronskian at zero. The first row of
$Z^{-1}$ stays bounded at zero. Including the
linear third column we obtain
\[
       \det E(x)=\frac{x\det Z(x)}{\kappa}
           \int_0^x \frac{|Z_2(s)|^2}{(\det Z(s))^2}\,\dd s .
\]
The quotient in the integrand is bounded below
by $|Z_1|^{-2}$. Both fields cost at most
$e^{C(1+T)}$ by \eqref{e:wave-potential} and
the bounded target speed in \eqref{e:profile-translation}.
Since $2\upsilon\ge (aT)^2/4$ and $|p|\le C T$,
we have $T=O(\sqrt{\log x})$ at infinity.
This proves \eqref{e:section-spreading}.

Now take $u=-\log b$ between consecutive marks
$u_j,u_{j+1}$ with both distances tending to
infinity. Proposition~\ref{p:section-shape}
gives \eqref{e:section-free} through $\beta U$,
including every value of $\lambda$ by
\eqref{e:section-logistic}. For $u>\beta U$
the least eigenvalue tends to zero by forward
comparison from $\beta U$ using \eqref{e:section-cost}.
All limiting eigenvalues belong to $[0,1]$
by invertibility of the affine matrix for
all $x>0$. If the second eigenvalue stayed
below $1-\delta$ on a subsequence for some
$\delta>0$, at $u_{j+1}-A$ for each large fixed
$A$ it would be $O(A^{-1/2})$. Indeed up to
that time $P\lesssim A^{-1/2}$, so use the
decrease estimate of Proposition~\ref{p:section-shape}
over the intervening interval of diverging length.
Extract a wave limit at $u_{j+1}$. At $x=e^A$
the limiting trace is then at most $1+o(1)$
as $A\to\infty$. Indeed the largest eigenvalue
is at most $1+O(A^{-1/2})$, using the forward
margin up to $u_{j+1}-A/2$.
This contradicts \eqref{e:section-spreading}
upon integrating $\tr(xE'E^{-1})$ in $\log x$.
\end{proof}

In particular the sections contract strictly in
volume at late times. Uniformly for some $\delta>0$,
\[
       1+\delta\le r\,\partial_r\log\sqrt{\det g_r}
                            =\tr S\le 3 .
\]
Indeed all limits in \eqref{e:section-free} give
trace at least two. In \eqref{e:section-vertex}
the formula for $\det E$ gives logarithmic
derivative strictly greater than one since both
$T$ and the integral increase with positive
derivative. Compactness gives the uniform gap.
For the upper bound, vacuum gives
$(\tr S)'=\tr(S^2)-\tr S$ in $u$, so any value
above three would force blowup. The upper
bound is attained in the limit by
\eqref{e:section-free}.
\subsection{The asymptotic momenta at one endpoint}
\label{s:all-rays}

Fix a path $\omega$ as in Theorem~\ref{t:ideal-past}.
The two incident directions account for nearly
all asymptotic momenta at this endpoint. There are
also geodesics which approach rest at every entry.
We describe the exceptional momenta by a plane
and a line in that plane.

Use $C_j,L_j,T_j$ of the proof of
Theorem~\ref{t:central-rays}, starting at any
sufficiently late box numbered zero. Thus
\[
       T_0=I,\qquad T_{j+1}=C_j^t L_j T_j,\qquad
       L_j=\diag(A_j,1,1),
\]
where $A_j$ is the characteristic derivative
in \eqref{e:central-back}. Write $\pi_j$ for the
spatial covector at entry in one affine normalization,
$\mu$ for the mass and $N_{0,j}$ for the supremum
of the entering lapse in $t$ units.

\begin{theorem}\label{t:all-rays}
Every future inextendible causal geodesic following
$\omega$ has an asymptotic momentum
\begin{equation}\label{e:all-momentum}
                       b=\lim_j T_j^{-1}\pi_j .
\end{equation}
Every pair $(b,\mu)\in\RR^3\times[0,\infty)$
other than $(0,0)$ occurs. There are linear
subspaces $V_1\subset V_2\subset\RR^3$ of
dimensions one and two, depending only on the
chain, with the following properties at late entries.
Write $h=h_j$, $\bar h=h_{j+1}$ and $p_j=|\pi_{j,x}|$.
\begin{enumerate}
\item For $b\notin V_2$ the incident conditions
\eqref{e:null-sign} and $\mu N_{0,j}\le h^{10}p_j$
hold. Conversely these conditions at all late
entries imply $b\notin V_2$.
\item For $b\in V_2\setminus V_1$ we have
\begin{equation}\label{e:all-second}
       \frac{p_j}{|\pi_j|}=h^{3/2+o(1)},\qquad
       p_{j+1}\sim\frac{h\bar h^3}{c_\eta}\,p_j .
\end{equation}
The same sign law $\bar\sigma=-\epsilon_2\sigma$
as in \eqref{e:null-next} holds. These geodesics
also have the wave limits of
Theorem~\ref{t:wave-geometry}, the passages and
era endings of Theorems~\ref{t:central-passages}
and~\ref{t:central-eras} and both signs of
unbounded curvature in Corollary~\ref{c:central-both}.
\item For $b\in V_1\setminus\{0\}$ we have
\[
       |\pi_{j,\eta}|\lesssim h^{1-\rho_*}|\pi_{j,\zeta}|,
       \qquad p_j\lesssim h^4|\pi_{j,\zeta}| .
\]
In both cases with $b\in V_2\setminus\{0\}$,
$|\pi_j|=h^{3/2+o(1)}$.
\item For $b=0$ we have $|\pi_j|\le C\mu N_{0,j}$.
The velocity relative to the normal is $O(h^2)$.
\end{enumerate}
For $b\notin V_1$ the pair $(b,\mu)$ determines
the geodesic up to translation of its affine
parameter and restriction to a tail. At entry
its remaining affine length satisfies
\[
             \Delta_j\sim \frac{N_{0,j}^2}{2h_j^2p_j}.
\]
\end{theorem}

\begin{proof}
\emph{Simultaneous transport of all directions.}
Drop the step index and let $\pi^f$ be the covector
just before changing labels. Write $m=\mu N_0$.
Along every segment from entry to the successor,
in either time direction,
\begin{equation}\label{e:all-coarse}
\begin{aligned}
  \sup|\pi|&\le C(|\pi^i|+m),\\
  \sup|\pi_x|+|\pi_\beta^f-\pi_\beta^i|
     &\le C(|\pi_x^i|+h^4|\pi^i|+m)
\end{aligned}
\end{equation}
with $i,f$ interchangeable. Indeed the integral
of $|\partial D|$ is bounded as in
\eqref{e:continuous-contraction} and that of
$|\partial D^\beta|$ is $O(h^4)$ in the entering
labels. For the latter use the $O(h^4)$ tilt
through one derivative before \eqref{e:null-transport}
and the short rows of Proposition~\ref{p:central-transport}
up to $\theta$, then the exponential contraction
of these rows and \eqref{e:central-beam-final}.
In \eqref{e:central-mass} the integral of
$|\partial N_s|$ is at most $C N_0$ since
the initial logarithmic derivative there is
bounded by \eqref{e:axis-slope}. Apply the
covector equation first to the whole vector,
then to its $x$ component with the transverse
terms as forcing, and integrate for $\pi_\beta$.

In particular
\begin{equation}\label{e:all-linear}
        \pi^f=L_j\pi^i+
                 O(h^{3/4}|\pi^i|+h^{-10}m).
\end{equation}
This follows at once if $m\ge h^{10}|\pi^i|$
or $|\pi_x^f|\le h^{3/4}|\pi^f|$.
Otherwise use \eqref{e:central-back}, since
$|\pi^f|\asymp|\pi^i|$ and $m\le h^9|\pi^f|$
as in the proof of Corollary~\ref{c:central-timelike}.
The actual chart differential is
$(I+O(\bar h^{1/2}))C_j$. Hence for
$b_j=T_j^{-1}\pi_j$, by \eqref{e:central-condition},
\begin{equation}\label{e:all-sum}
        |b_{j+1}-b_j|\le
           C h^{7/32}|b_j|+C h^{-12}m .
\end{equation}
Here $\|T_j^{-1}\|\le h_j^{-2}$ by the chart
bounds preceding \eqref{e:central-condition} and
\eqref{e:central-scale}. Also
$\bar N_0\le\bar h^{55} N_0$ by
\eqref{e:affine-transfer}. The two coefficients
are summable, proving \eqref{e:all-momentum}.
For $b=0$ sum backwards to obtain
$|b_j|\le C h_j^{-12}\mu N_{0,j}$. Thus
$|\pi^f|\le C\bar h^{-2}|\pi_{j+1}|=o(m)$
for $\mu>0$, since $\|T_{j+1}\|\le1$.
For $\mu=0$ the covector would vanish.
Now \eqref{e:all-coarse} and the bounded
ratio of entering lapses give the last assertion.

Conversely at the centre of box $n$ take
$\pi_n=T_n b$ and mass $\mu$. Continue backwards
by \eqref{e:continuous-past}. Estimate
\eqref{e:all-sum} bounds all $b_j$ uniformly,
with $|b_j-b|$ bounded by the corresponding
tails of the two sums. For light $b\ne0$ and
the norms $|b_j|$ are bounded below as well.
Compactness on every finite sequence of boxes
as in Theorem~\ref{t:central-rays} gives a
limiting geodesic through all the boxes with
the prescribed limit. It is future inextendible
by Theorem~\ref{t:continuous-end}.

\smallskip\noindent\emph{The first direction.}
Suppose $b\ne0$. Then $|\pi_j|\gtrsim_b h_j^2$
and $m\le h^{50}|\pi_j|$ eventually. Once
\eqref{e:null-sign} holds at a late step it
persists by \eqref{e:null-next}. If this never
happens, failure at the next entry gives, for
some fixed $\delta>0$,
\begin{equation}\label{e:all-plane}
     |\pi^f(Z)|\le\bar h^\delta|\pi^f|,\qquad
     \sup|\pi_x|+|\pi_\beta^f-\pi_\beta^i|
                            \lesssim h^{3/2}|\pi^i| .
\end{equation}
Indeed $|\bar\pi_\beta|\lesssim\bar h^{3/2}|\pi^f|$
by \eqref{e:central-curve-columns}, while
$\bar\pi_x=\bar h(\pi^f(Z)+O(\bar h^{1/2}|\pi^f|))$.
Use \eqref{e:axis-slope-gain} and
\eqref{e:all-coarse} for the second estimate.

For the column $e=(1,0,0)^t$ put $v_j=T_j^t e$.
Then
\[
       v_{j+1}=\bar h A_j Z^x
          \big(v_j+O(h^{3/2}\|T_j\|)\big).
\]
The relative error is summable by
\eqref{e:central-condition} and
$\|T_j\|\asymp|v_j|$ since the other two
rows of $T_{j+1}$ cost $O(\bar h^{3/2}\|T_j\|)$.
Take $V_2$ orthogonal to the limiting line
of $v_j$. Equation \eqref{e:all-plane} forces
$b\in V_2$. With \eqref{e:null-sign} instead,
\eqref{e:all-linear} gives
\[
       \pi_{j+1,x}=\bar h A_j Z^x\pi_{j,x}
                                     (1+O(h^{3/4})).
\]
Thus $|\pi_{j,x}|/|v_j|$ has a positive limit
and $b\notin V_2$.

\smallskip\noindent\emph{The transverse momenta.}
For $b\in V_2\setminus\{0\}$ put $L=\log(1/h)$.
The column $E_1$ of \eqref{e:central-curve-columns}
satisfies
\begin{equation}\label{e:all-column}
    E_1^\eta\sim-(-1)^n\epsilon_2
               \frac{\pi}{|\eta|D_\eta L},\qquad
       |E_1^\zeta|\lesssim h^{1-\rho_*}|E_1^\eta| .
\end{equation}
Indeed \eqref{e:axis-slope-variation} and
\eqref{e:axis-constant} give
$Z^\eta\sim\epsilon_2 h^3/(c_\eta a_2^\circ)$.
Write $\partial_{\xi_\infty}=A Z+B E_1$ as in
the proof of \eqref{e:axis-slope-gain}, where
$|A|\asymp1/h$ and
$A/B\sim\bar a_2/\sqrt{\bar h}$.
Use $(\partial_{\xi_\infty})^\beta=O(h^4)$,
\eqref{e:axis-direction} and
\eqref{e:axis-constant-gain}.

For $k=\eta,\zeta$ write $c_{\eta,j}=E_1^\eta$,
$c_{\zeta,j}=E_2^\zeta$, and set
$r_{k,0}=1$, $r_{k,j+1}=\bar h^{3/2}c_{k,j} r_{k,j}$.
By \eqref{e:all-plane} and the chart bounds,
\[
   \frac{\pi_{j+1,k}}{\bar h^{3/2} c_{k,j}}
        =\pi_{j,k}+O(h^{\alpha_k}|\pi_j|),
      \qquad \alpha_\eta=1-\rho_*,\quad
             \alpha_\zeta=1/2-\rho_* .
\]
Here $|c_{\zeta,j}|=1+o(1)$ and
$|r_{\eta,j}/r_{\zeta,j}|^{\pm1}\le h_j^{-o(1)}$
by \eqref{e:central-scale} and \eqref{e:all-column}.
Thus the pair $\pi_{j,k}/r_{k,j}$ converges to
a nonzero pair. Indeed its relative change is
$O(h^{1/3})$ at each step, in Euclidean norm.
This also gives $|\pi_j|=h^{3/2+o(1)}$.

The limit is a linear isomorphism on $V_2$.
In fact one can replace $\pi_j$ in these two
quotients by $T_j b$, since
$|b_j-b|=O(h_j^{7/32})$ and each transverse
row of $T_j$ costs at most
$C h_j^{3/2}\|T_{j-1}\|$. Every nonzero $b$
in the plane occurs and the limiting pair
never vanishes there. Let $V_1$ be the kernel
on this plane of the first limiting component.
On this line $|\pi_{j,\eta}|\lesssim
h^{1-\rho_*}|\pi_j|$. To see this sum the first
quotient backwards from zero. After multiplying
by $|r_{\eta,j}|$ the first error has the
stated bound and the later ones are smaller
than every power of $h_j$ times $|\pi_j|$.

Consequently $\pi^f(E_1)=O(\bar h^{1-2\rho_*}|\pi^f|)$
there, using the chart error $O(\bar h e^{C\nu\Pi})$
before scaling. By \eqref{e:all-plane} the
contraction with $\partial_{\xi_\infty}$ is
smaller than every power of $h$ times $|\pi^f|$.
Since this vector has transverse components
$O(h^4)$, \eqref{e:all-coarse} gives the stated
bound for $p_j$.

\smallskip\noindent\emph{The second incident family.}
Off this line in $V_2$ we have
$|\pi_{j,\eta}|/|\pi_j|=h^{o(1)}$. Thus
\eqref{e:all-plane} gives
\[
       \pi_x^f\sim g h^2\pi_{j,\eta}/a_2^\circ,
       \qquad |\pi_x^f|/|\pi_j|=h^{3/2+o(1)}
\]
by \eqref{e:axis-constant}, since
$|a_2^\circ|=h^{1/2+o(1)}$ along the chain.
Here \eqref{e:all-coarse} applied from both ends
gives $|\pi_x|\asymp|\pi_x^f|$ throughout the
step. Up to $s_*$ the velocity in the optical
frame is $\sigma e_3+O(h^3)$ with
$\sigma=\sgn\pi_{j,x}$. Indeed the tilt costs
$O(h^4)$, the short rows divided by $q$ cost
$O(h^{40})$ by Proposition~\ref{p:central-transport}
and the later contraction, and the mass
component is negligible by \eqref{e:central-mass}.
Thus the characteristic comparison of
\eqref{e:null-transport} holds for $x,\pi_x$
with integrated errors $O(h^2)$ and
$O(h^2 p_j)$ respectively. For the second use
$h^4|\pi_j|=o(h^2p_j)$ in its proof.
Hence $\pi_x^f\sim (g/3^{2/3})\pi_{j,x}$ by
\eqref{e:axis-constant}. Substitution of
\eqref{e:all-column} and \eqref{e:axis-constant-gain}
at the next entry gives \eqref{e:all-second}
and the sign law.

From $s_0$ to $s_*$ the velocity errors are
exponentially small. Integrating back from the
successor as in \eqref{e:causal-wave} therefore
gives $X=-\sigma T$ to exponential accuracy.
The chart comparison in Theorem~\ref{t:wave-geometry}
applies verbatim. On compact positive intervals
of $T$ or $LT$ one has $H_s\asymp q p_j$.
The local integration in the proofs of
Theorems~\ref{t:central-passages} and~\ref{t:central-eras}
therefore gives the same lower bounds on
$\Delta|\partial_\lambda T|$ or
$\Delta|\partial_\lambda(LT)|$, respectively.
The two profiles and the proof of
Corollary~\ref{c:central-both} now apply.

\smallskip\noindent\emph{Uniqueness for both incident families.}
In each case $b\notin V_1$ the longitudinal
velocity at entry tends to $\sigma$ in the
sense of an $o(1)$ error and $H_t\sim h^2p_j$.
The oscillation of $\log N_t$ on the entering
box is $o(1)$ by the derivative estimate at
the end of the proof of Theorem~\ref{t:axis-slope}.
Thus \eqref{e:ideal-factor} gives the length formula.

Take two geodesics with the same $b\notin V_1$
and $\mu$, writing brackets for differences.
Their signs agree at all late entries by the
nonzero limiting projection on $v_j/|v_j|$
in modulus or the nonzero limit of
$\pi_{j,\eta}/r_{\eta,j}$. Let $P=\|T_j\|$,
$d=|[w]|+|[\pi]|/P$ in the entering labels.
Both geodesics satisfy
$\sup|\pi|\lesssim P$, $|\pi_x|\gtrsim p_j\ge h^4P$.

Use \eqref{e:central-beam-cost} first backwards
on $0\le v\le20\Pi$. In these units
\[
  (\log H_v)'=-1+u_3^2+O(\chi),\qquad
  H_v\gtrsim \max\{q_*p_j e^{-v},\bar h^2p_{j+1}\},
\]
by \eqref{e:transport} in the new axes, integrating
from both ends and using the bounded lapse changes.
The second term is at least $c h\bar h^5p_j$
by \eqref{e:all-second} or the first direction
estimate. Consequently the integral of
$A(1+A/H_+)$ in \eqref{e:central-beam-cost}
is exponentially small, with the Hamiltonians
there divided by $P$. Indeed square the two
terms of \eqref{e:central-beam-final} separately
and use the respective lower bounds, with
$\bar h^5=e^{-(5/3+o(1))\cB}$ and
$\cB\le\Pi+O(\log(1/h))$. Thus up to $s_*$
in this backwards integration both differences
in $d$ change by at most $O(e^{-c/h^2}d^f)$.

On $[0,s_*]$ use the old moving axes. For
$u=(D\pi,\mu N_s)/H_s$ we have
\[
        |u-\sigma e_3|\le h^{30},\qquad
                          |[u]|\le C h^{30} d .
\]
Indeed $H_s/P\gtrsim h^4 q$. Up to $s_0$ the
other three components of the numerator divided
by $P$ cost $O(h^{40})$ through one derivative
in $(w,\pi/P)$, by the short row bounds above
and the lapse estimates in the proof of
\eqref{e:central-beam-cost} with $m/P\le Ch^{50}$.
Two divisions by $H_s/P$ suffice for differences.
On $[s_0,s_*]$ the bounds are exponential even
after these divisions by the same proof.
Recover $u_3$ by the unit norm and common sign.

It follows by subtraction and integration that
\begin{equation}\label{e:all-difference}
\begin{aligned}
       \sup d&\lesssim d^f,\qquad
       \sup|[w]|\lesssim |[w_f]|+h^{30}d^f,\\
       [\pi^f]&=L_j[\pi^i]+
                       O\big(P(|[w_f]|+h^{3/4}d^f)\big).
\end{aligned}
\end{equation}
For the first line use the bounded integrals
of the row derivatives through order two from
Section~\ref{s:central-beam}, then the position
equation alone. The margins there suffice by
continuation, since $|[w_f]|$ is exponentially
small and on the shrinking intervals the
$h^{30}$ term is exponentially small as well.
For the second line the covector difference
obeys the scalar transport
$-\sigma\partial q\,[\pi_x]$ up to an integrated
error $O(P(\sup|[w]|+h^4d^f))$ by the calculation
of \eqref{e:all-coarse}. Here $q$ is the
longitudinal speed on one ray. Its transverse
derivatives have integral $O(h)$ by
\eqref{e:central-curve-speed}. The scalar
multiplier in the $x$ component is $A_j+O(h^{3/4})$
by \eqref{e:central-back} and its characteristic
calculation. Indeed replacing $q$ and the path
by the fitted speed and characteristic costs
$O(h^2)$ in the integral of $\partial_x q$
by \eqref{e:null-flow-cost}.

Now let $D_j=|[w_j]|+|[b_j]|$. We have
$|[w_f]|\le\bar h^{1/2} D_{j+1}$ and
\[
       [\pi^f]=L_j T_j[b_{j+1}]
                          +O(\bar h^{1/3}P D_{j+1}).
\]
Indeed the error in the chart derivative after
right multiplication by $C_j^{-1}$ is
$O(\bar h^{1/3})$ through one derivative by
the chart bounds preceding \eqref{e:central-condition}.
Thus $d^f\lesssim D_{j+1}$. Applying
\eqref{e:central-condition} to \eqref{e:all-difference}
gives
\[
                    D_j\le(1+C h^{7/32})D_{j+1}.
\]
Since $D_j\to0$ by \eqref{e:all-momentum} and
the entry positions in \eqref{e:null-conclusion},
the geodesics agree.
\end{proof}

Thus the geodesics at $H_0$ following $\omega$,
up to affine reparametrization, map continuously
onto the closed hemisphere $|(b,\mu)|=1$, $\mu\ge0$,
with light mapping onto the equator. Over
$b\notin V_1$ the map is a homeomorphism.
Indeed first normalize $|(\pi_0,\mu)|=1$.
The set is compact by the finite interval margins
in \eqref{e:continuous-past}. The convergence
in \eqref{e:all-momentum} is uniform there by
\eqref{e:all-sum}, and the limiting pair never
vanishes. Normalize it by its Euclidean length.

\subsection{The wave seen from rest at the late entries}

\begin{corollary}\label{c:all-wave}
Take $b=0$, $\mu=1$ in Theorem~\ref{t:all-rays}.
In the units and charts of Theorem~\ref{t:wave-geometry}
the geodesic converges, along each subsequence
giving the model \eqref{e:wave-metric}, to
$Y=Z=0$ and the timelike geodesic of
\[
        e^{2\upsilon+p}(-\dd T^2+\dd X^2),\qquad
                         X(0)=X'(0)=0 .
\]
The convergence is in $C^1$ on compact intervals
of $T>0$. The remaining proper time divided by
$\lambda_h$ converges there to the proper time
of this limiting geodesic between zero and $T$.
\end{corollary}

\begin{proof}
We first estimate the rapidity $R=\operatorname{arcosh}(H/N)$
relative to the normal, with $H,N$ in the same
time units. Along the geodesic
\[
        R'=-\frac{k(u,u)+A\cdot u}{|u|}
                 \ge -\max(0,\lambda_{\max}(k))-|A|
\]
where $u\ne0$, by \eqref{e:ideal-rate} and its
proof. We may integrate this inequality backwards
also across zeros. At the successor $R=O(\bar h^2)$,
so $R=O(\Pi\chi+\bar h^2)$ throughout the $v$
interval by \eqref{e:return-flat} and
\eqref{e:return-flat-gap}.

From $s_0$ to $s_*$ we have $|X|\le CT$ in the
fit of \eqref{e:causal-wave}. Indeed this holds
at $s_*$ by the position comparison in the scaled
labels in the proof of \eqref{e:central-beam-final},
since $t_a\asymp q_*$ there. Integrate the bounded
ratio $|\dd X/\dd T|$ backwards. For small $T$
we have, in $s$ units,
\[
    |A|+\max(0,\lambda_{\max}(k))
         +|\kappa-c|\lesssim T^{3/4}+e^{-a/h^2}
\]
for some $a>0$. In fact the fitted Ernst currents
are $O(T^{3/4})$ by \eqref{e:milne-currents}.
The harmonic area coefficients satisfy
$|d|+|q\partial_x(c,d)|\le C(1+s)^C t_a$
by the inverse clock estimates in
Section~\ref{s:long-cone}. This is $O(T^{3/4})$
since $t_a=l_h T$ and $s\lesssim1+|\log t_a|$.
Use the transformation following
\eqref{e:return-weak-current} and
\eqref{e:slab-constraints}, as in
\eqref{e:return-flat}, now with $c$ in place
of the unit rate. The errors in comparing these
fields to the frozen fit are exponentially small
by \eqref{e:long-backward}, \eqref{e:long-two}
and the parameter bound in \eqref{e:causal-wave}.
Here the parameter displacement from $s_*$ back
to $s_0$ costs at most $C e^{-a\Lambda(s)}$ by
\eqref{e:long-decay} and the straightening drift,
in addition to the terminal displacement
$O(e^{-\Pi/4})$. Thus by \eqref{e:causal-wave}
\[
                       R\le C T^{3/4}+o(1).
\]

Centre the charts \eqref{e:wave-chart} on the
geodesic at $s_r$. On compact positive intervals
of $T$ the causal velocity bound in the proof
of Theorem~\ref{t:causal-passages} keeps the
curve in a fixed compact spatial range.
The geodesic equation in parameter $T$ and
\eqref{e:wave-accuracy} give subsequential
$C^1$ convergence. Since the boost $-d/c$ tends
to zero, each limit is timelike with velocity
$O(T^{3/4})$ relative to the area normal near zero.
Both conserved momenta of $\partial_Y,\partial_Z$
therefore vanish, as the two fields have bounded
length. Thus $Y,Z$ stay constant, hence zero
by the centring. Also $X(0)=0$ by $|X|\le CT$
and $X'(T)\to0$. The quotient metric is regular
at zero, giving uniqueness of the limit.

Finally at fixed small $T$ the remaining time
is at most $C N_s$ by the negative upper bound
on the logarithmic lapse rate just obtained,
the $v$ interval estimate and \eqref{e:ideal-affine}.
Since $N_s/\lambda_h\lesssim T$ there in the
limit by \eqref{e:wave-metric} and the bounded
area rates, integration on compact intervals
proves the proper time assertion.
\end{proof}

\subsection{The geodesic of zero asymptotic momentum}

\begin{proposition}\label{p:all-rest}
For the losses in the comparisons sufficiently
small, the unit timelike geodesic of
Corollary~\ref{c:all-wave} is unique up to
translation and restriction to a tail.
\end{proposition}

\begin{proof}
Join the data of two such geodesics on the
successor by a straight segment in the entering
variables $(w,\pi/N_0)$ there. These data are
bounded by Theorem~\ref{t:all-rays}. The backwards
flow exists along the segment by
\eqref{e:continuous-past}. We prove that in
these variables the map back to the preceding
entry has differential of norm at most
$\bar h^{1/4}$. Iteration will prove the assertion.

\smallskip\noindent\emph{Damping from the last section.}
Write $w$ temporarily for the scaled labels
$z,b$ of \eqref{e:return-flat-gap}. With $v$
as time put $r=\pi/N$, $u=Dr/(1+|Dr|^2)^{1/2}$.
Then
\[
   w'=D^t u,\qquad
   r_i'=(\kappa-A\cdot u)r_i
       -u^t(\partial_i D)r
       -\frac{\partial_i\log N}{(1+|Dr|^2)^{1/2}} .
\]
Here $|D|\lesssim e^{-v}+e^{-9\Pi/10}$ and its
first two spatial derivatives cost
$O(\chi e^{-v/2}+e^{-9\Pi/10})$ by
\eqref{e:return-flat} and \eqref{e:return-flat-gap}.
The first two derivatives of $\log N$ cost
$O(\chi)$, decreasing the exponent in $\chi$.
Indeed at $v=0$ use the longitudinal acceleration
and the transverse estimate in the proof of
\eqref{e:return-initial-gap}, also for one
more derivative by \eqref{e:long-two}.
Then integrate the derivatives of $\kappa$.

For a unit input variation at $v_f=20\Pi$,
\[
    |\delta w_f|\lesssim\bar h^{1/2},\qquad
          |r_f|+|\delta r_f|\lesssim\bar h^{-2}.
\]
Use the chart bounds preceding
\eqref{e:central-condition}, with the bounded
ratio of the entering lapse on the successor
to $N_v$ here. The extra factors
$q_*^{-1},r_*^{-1}$ on positions are absorbed by
\eqref{e:return-aperture}. Integrating the
covector equation backwards and dividing by
the lapse gives
\[
     |r|\lesssim \chi+\bar h^{-2}e^{v-v_f},
\]
since $(\log N)'=-1+O(\chi)$ on the ray
and $\int|\partial D|\,\dd v=O(\chi)$.
In particular $|Dr|+|\partial D||r|=O(\chi)$.
Differentiation gives
\[
\begin{aligned}
  |\delta w'|&\lesssim\chi|\delta w|
                    +(e^{-2v}+e^{-9\Pi/5})|\delta r|,\\
  |\delta r'-\delta r|&\lesssim\chi|\delta r|
                       +\chi(1+|r|)|\delta w| .
\end{aligned}
\]
The second inequality bounds $|\delta r|$ by
a constant times
\[
     e^{v-v_f}|\delta r_f|+
   \chi\big(1+20\Pi\bar h^{-2}e^{v-v_f}\big)\sup|\delta w|.
\]
Substitution in the first gives after absorption
$\sup|\delta w|+|\delta r(0)|\lesssim\bar h^{1/2}$.

\smallskip\noindent\emph{The longitudinal variation.}
On the rest of the step use the fixed labels
straightened at $\theta$, writing $w=(x,y)$,
$D_3^x=q$ in the old moving frame. Put
\[
     \sinh\psi=q\pi_x/N,\quad z=\tanh\psi,\quad
     r=\pi_y/N,\quad \lambda=\kappa-c,\quad
     \alpha=A_3 .
\]
Retaining only $q\partial_x$ among the optical
rows and using $q'=-cq$ at fixed labels gives
\begin{equation}\label{e:all-base}
\begin{aligned}
   x'&=qz,\qquad y'=0,\qquad\psi'=\lambda z-\alpha,\\
   r'&=(\kappa-z\alpha)r-\cosh\psi\big(
          (1-z^2)\partial_y\log N+z^2\partial_y\log q\big).
\end{aligned}
\end{equation}

The errors with one derivative in $(w,\psi,r)$
are $O(h^{20}e^{-t/8})$ in $t$ units up to
$\theta h^{-2}$, and $O(e^{-a\Pi})$ for some
$a>0$ in $s$ units on $\theta\le s\le s_*$.
To check this start on the latter interval.
The discarded rows and tilt through two derivatives
are exponentially small by \eqref{e:fixed-area-bound},
\eqref{e:long-decay} and \eqref{e:long-tilt}.
For any sufficiently small fixed $\tau>0$,
\[
       q^{-1},\quad|\pi|/N,\quad
       \|\partial\log N\|_{C^1},\quad\|(W,D)\|_{C^2}
                                  \le e^{\tau\Pi}
\]
on decreasing $\delta,\epsilon$ of
Section~\ref{s:long-cone}. Except for the momentum
use \eqref{e:fixed-area-reference}, \eqref{e:long-two},
the inverse clock bounds and integration of the
lapse equation. For $|\pi|/N$ start at $s_*$
with the preceding estimate in scaled labels,
absorbing $q_*^{-1},r_*^{-1}$. Integrate backwards
as in \eqref{e:all-coarse}. The lapse at any
later point up to $s_*$ divided by the current
one costs at most $\exp(C/h+C\epsilon h^{-2})$
by the proof of \eqref{e:ideal-affine}.

On the first interval the same bounds hold
with $C e^{\gamma t}$ in place of $e^{\tau\Pi}$,
except that $q\asymp h^2$. Use the ordinary
derivative estimates preceding \eqref{e:slab-forced}
and the upper bound $-1/2$ for the logarithmic
lapse rate, taking $\tau$ small enough at the
join for the chosen small $\gamma>0$.
The discarded rows and tilt now cost
$O(h^{50}e^{-t/2})$ by the proof of
Proposition~\ref{p:central-transport}. For
the tilt integrate \eqref{e:long-tilt} back
from zero at the join. In both intervals the
error in $q'/q=-c$ has the same smallness by
that equation. Insert $\pi/N=(q^{-1}\sinh\psi,r)$
in the equations for $\pi/N$ above. The
denominator $(1+|D\pi/N|^2)^{1/2}$ is at least
one and at most four powers of $q^{-1}$ occur
including differentiation. This proves the
error bounds.

Write $W_1=\delta x/q$ and $J=\delta\psi-\lambda W_1$.
In the order $\delta y,(W_1,J),\delta r$ the
linearized system is lower triangular in blocks
up to errors $O(h^{10}e^{-t/10})$ on the first
interval and $O(e^{-a\Pi})$ on the second,
decreasing $a$. Its diagonal blocks are
\[
  0,\qquad
  \begin{pmatrix}c+\lambda(1-z^2)&1-z^2\\
                 -K_1&0\end{pmatrix},\qquad
                      (\kappa-z\alpha)I ,
  \qquad K_1=\partial_t\lambda+q\partial_x\alpha+c\lambda ,
\]
with $\partial_s$ replacing $\partial_t$ in
$s$ units. Indeed in $J'$ the terms containing
$z\partial_x\lambda$ cancel. By \eqref{e:slab-null}
the remaining coefficient is
\[
    K_1=-c\kappa+c^2/2+|\mathsf P|^2-d\alpha+
                                q\partial_x d+d^2
\]
up to the same errors. The off-diagonal blocks
cost at most $C e^{C\gamma t}$ and $e^{C\tau\Pi}$
respectively by \eqref{e:all-base}, using bounded
derivatives of $\log(q/h^2)$ on the first interval.

On the first interval $|K_1|\le C h^2$,
$\lambda,\kappa-z\alpha\ge1/2$ by
\eqref{e:slab-long}. Measure the blocks in the
variables
\[
     h^{-4}e^{C_1\gamma t}\delta y,\qquad
     (W_1,J/h),\qquad h^4 e^{-C_1\gamma t}\delta r ,
\]
with $C_1$ sufficiently large and $\gamma$
sufficiently small. The backwards logarithmic
growth rate is at most $C h$ since the
off-diagonal coefficients are $O(h)$ and
the diagonal entries bounded below by $-C h$.

On the second interval replace the outer two
weights by $e^{C_1\tau\Pi},e^{-C_1\tau\Pi}$
with $2C_1\tau<a$. Use $(W_1,hJ)$ up to
$s_0$ and $(W_1,J/\sqrt K)$ thereafter, with
$K$ of \eqref{e:long-K}. The backwards growth
rates are bounded respectively by $C/h$ and
$C\sqrt K$. In fact $|K_1|$ costs $C/h^2$ and
$C K$ by \eqref{e:fixed-area-reference} and
the proof of \eqref{e:long-two}, while
$\kappa-|\alpha|$ is bounded below by $-C/h$
and $-C$ by \eqref{e:slab-constraints}. Also
$|K'|\le C K$. The integral of $\sqrt K$ is
at most $C\sqrt\epsilon\,\Pi$ by
\eqref{e:long-K} and \eqref{e:central-time}.

Thus the entire cost up to $s_*$, including
the changes of variables at the ends and joins,
is at most
\[
          \exp\big(C/h+C(\gamma+\tau+\sqrt\epsilon)\Pi\big).
\]
Choose the small constants so this is less than
$\bar h^{-1/5}$. With the estimate on the last
section this proves the required contraction.
\end{proof}
\subsection{Maximizing rays in the exceptional plane}
\label{s:second-max}

For the second incident family the projection
in \eqref{e:sky-projection} nearly vanishes.
A small change of velocity can then change the
sign of incidence on the next wave. A comparison
at fixed position has an additional sign. If the
second ray reaches the next box further in the
longitudinal direction, its momentum in that
direction increases. This prevents the change of
sign and allows the comparison to continue.

\begin{theorem}\label{t:second-max}
Let $\gamma$ be any geodesic with terminal past
$P_\omega$ and $b\notin V_1$. At every sufficiently
late entry point of $\gamma$ there is exactly one
future causal geodesic to this endpoint up to
parametrization. Consequently $\gamma$ has a tail
realizing $T_\omega$ in the timelike case and a
tail generating $\partial P_\omega$ in the null
case.
\end{theorem}

\begin{proof}
By Theorem~\ref{t:thin-caps} it suffices to take
$b\in V_2\setminus V_1$. Fix a sufficiently late
entry $i$. Compare with any geodesic to the same
endpoint from the same event. Use the normalization
of \eqref{e:sky-terminal} on both, so that
$H_t(0)=N/N_{0,i}$ at this entry. Thereafter keep
the normalization fixed. Write $M=\mu^2 N_{0,i}^2$
for the squared mass parameter and use brackets
for the second value minus the first. On steps
$j>i$ we shall propagate the relations
\begin{equation}\label{e:second-monotone}
 \begin{aligned}
       [\pi_x]&=B_j[x]+O(h^{1/4}B_j|[w]|),\\
       |[\pi_\beta]|+h^{10}|[M]|&\le h^{1/4} B_j |[w]|,
     \qquad h^{2+1/20}\le B_j\le h^{2-1/20}.
 \end{aligned}
\end{equation}
Here $h=h_j$, the differences refer to entry
in the original labels and the constant in the
first error can be taken to be one.
By Theorem~\ref{t:all-rays}, on the first ray
at these entries,
\[
           p_j=h^{3+o(1)},\qquad |\pi_j|=h^{3/2+o(1)} .
\]
The errors are uniform in $j>i$ as $i\to\infty$,
since the chosen normalization costs only a
power of $1/h_i$. Also $N_{0,j}/N_{0,i}\le h^{55}$
by \eqref{e:affine-transfer}.

\smallskip\noindent\emph{The last part of a step.}
We give two estimates used at every change of
axes, including the first. In $0\le v\le20\Pi$,
the change in $([w],[\pi])$ in old labels is
bounded by
\begin{equation}\label{e:second-end-error}
     C e^{-c/h^2}\big(|[w_f]|+|[\pi^f]|+|[M]|\big).
\end{equation}
Indeed the proof of \eqref{e:all-difference}
needs the Hamiltonian lower bound on just the
first ray. Both covectors cost at most a power
of $1/h$ by \eqref{e:trapped-coordinates} on the
first step and \eqref{e:second-monotone} later,
using \eqref{e:all-coarse} throughout. In the present units
\[
              H_v\gtrsim h^C(q_*e^{-v}+\bar h^5)
\]
there. The same proof works for different $M$.
Write $d_0=N_v/N_{0,i}$. At either position
$d_0\le h^{50} H_v^{(1)}$ by \eqref{e:affine-transfer}
and the lapse bound following \eqref{e:central-beam-final}.
Indeed $d_0$ costs at most
$h^{-C}e^{-(1-C\nu)\Pi-v}$, whereas $q_*$
is at least $e^{-\Pi/10}$. In subtracting the
Hamilton equations use
\[
   H_v=(|D\pi|^2+M d_0^2)^{1/2},\qquad
    |D\pi|/H_v,\ M d_0/H_v\le1 .
\]
Subtract the squares first for the Hamiltonians.
The term with $[M]$ costs at most
$d_0^2|[M]|/H_v^{(1)}$ with the larger $d_0$.
Thus the same coefficient $C h^{-C} A(1+A/H_v^{(1)})$
as in \eqref{e:central-beam-cost} suffices with
$|[M]|$ added to the differences. Its integral
is exponentially small as in \eqref{e:all-difference}.

The second estimate concerns the curvature of
the coordinate line of $Z$. Denote by $\partial_Z Z$
its ordinary acceleration at the successor centre
in the old labels. For the covector of the first
ray,
\begin{equation}\label{e:second-axis-error}
    |\pi^f(\partial_Z Z)|\le
       \begin{cases}
            h^{-10}& j=i,\\
            h^{4+1/3}& j>i .
       \end{cases}
\end{equation}
For $j=i$ use the straightened labels in
\eqref{e:trapped-coordinates}. In these labels
$|\pi^f|=h^{-7/2+o(1)}$ by the entry normalization
and \eqref{e:all-coarse}. For $j>i$ the bounds
on $p_j,|\pi_j|$ hold also at the end of the
step in the entering labels.

To verify \eqref{e:second-axis-error} write
$Z=rY$ in $(\xi_\infty,y)$ coordinates with
$Y$ as in \eqref{e:axis-slope-variation}.
Then $|r|=h^{5/2+o(1)}$ and $|Z\log|r||=O(h)$
at the centre, using the derivative of $u_\infty$
there. The latter factor multiplies $Z$ itself
and $\pi^f(Z)$ is smaller than any power by
\eqref{e:all-plane}. Differentiating $Y$ instead
gives
\[
   |r Z b|\le h^{3/2-o(1)},\qquad
                  |r Z Y^y|\le h^{5-o(1)}
\]
where $b$ in this formula denotes the coefficient
in \eqref{e:axis-slope-variation}.
The change back to old labels has bounded second
derivatives, with two longitudinal derivatives
of the transverse components of order $O(h^4)$.
Indeed the straightening has this last bound
by \eqref{e:long-tilt} and the earlier tilt
estimates. For $\xi_\infty$ differentiate
$\xi_s=-d\rho$ twice as in the proof of
\eqref{e:central-curve-speed}. The coefficients
and forcing after the fixed strip are bounded
by a polynomial in $1+s$ times the exponentially
decreasing area by the inverse clock estimates.
The inverse has the same bounds on its second
derivatives since $\partial_x\xi_\infty\asymp1$.
Thus the additional acceleration has $x$ component
$O(h^2)$ and transverse components $O(h^6)$,
using the $O(h^4)$ straightening through two
derivatives. Since $\partial_{\xi_\infty}$ has
transverse components $O(h^4)$ as well,
contraction gives \eqref{e:second-axis-error}.

In particular for the chart of the successor
the difference formulas are
\begin{equation}\label{e:second-chart}
 \begin{aligned}
      [w_f]&=\bar h Z [\bar x]+O(\bar h^{7/5}|[\bar w]|),\\
      [\bar\pi_x]&=\bar h[\pi^f](Z)
          +\bar h^2\pi^f(\partial_Z Z)[\bar x]
          +O(\bar h^{12/5}|[\bar w]|+
                     \bar h^{19/10}|[\pi^f]|),\\
     |[\bar\pi_\beta]|&\lesssim
                \bar h^{7/5}|[\pi^f]|+\bar h^{12/5}|[\bar w]| .
 \end{aligned}
\end{equation}
The unbracketed covector is that of the first
ray. Use the Taylor expansion of the flow of
$Z$ defining the chart, with $e^{C\nu\Pi}$ costs
on higher derivatives absorbed in the spare powers
of $\bar h$.

\smallskip\noindent\emph{The sign from a common event.}
On the first step both velocities tend to
$\sigma e_3$ up to $o(1)$ by \eqref{e:endpoint-direction}
and the entry estimates on the first ray.
Write $u=(u_\perp,z)$, $c$ as in
\eqref{e:sky-terminal}, so $c=u+o(1)$ for both
geodesics by \eqref{e:sky-closeness}. Use
\[
    v_x=h^{-2}l_\sigma [x_f],\qquad
             v_y=\mathcal D_\sigma^{-t}[y_f],\qquad
       d=|v_x|+|v_y|+|[c]|+|[u]| .
\]
We claim
\begin{equation}\label{e:second-first}
          [c]=[u]+o(d),\qquad
        (v_x,v_y)=\tfrac12([z],[u_\perp])+o(d).
\end{equation}
Here the full flight can come arbitrarily close
to the zero of the projection.

Indeed \eqref{e:second-end-error} gives the same
differences in these scaled variables at $s_*$
up to $o(d)$ since $|[M]|\le2|[u]|$. Apply the
proof of \eqref{e:sky-transfer} from $s_*$ back to
$t_1$. At $t_1$ the differences in $\xi,k$ of the
initial flight are $([c_3],-[c_\perp])+o(d)$,
and those in $X',Y'$ are $(v_x,-v_y)+o(d)$.
To check the latter assertion, in the
longitudinal equation the backward multiplier is
$l_\sigma+o(1)$, by the convergence to the
trajectory $w_\sigma$ and the integrated bound
on second derivatives of $q$. Its dependence on
the two transverse positions costs only $O(h^{58})$
before division by $h^2$. The transverse velocity
costs $O(h^{100})q$ with first variations in
$w,P,M$ of that proof, including changes of the
terminal position. Here $|[P]|+|[w]|+|[M]|\lesssim d$
throughout by the same comparison. The position
variation is in fact $O(h^2 d)$ since its only
leading velocity is $\sigma q$. Thus the change
of the multiplier on $P_x$ costs $O(h^2 d)$,
and that of $\pi_y$ beyond its terminal difference
costs $O(h^{-2}d)$ before multiplication by
$\mathcal D_\sigma$. For the comparison of two
solutions one can interpolate at $s_*$ as after
\eqref{e:sky-inverse}.

On $[0,t_1]$ use the $C^1$ comparison of that
same proof with the position independent
Hamiltonian. The two velocity outputs differ
by $[c]+o(d)$, and the two position outputs by
$(v_x,-v_y)$ plus the difference of the leading
position formula of \eqref{e:sky-inverse}, up to
$o(d)$. Since $M=1-|u|^2$ we now have $[E]=o(d)$
there. The position outputs agree, and the
derivative of the leading formula at
$E=1$, $c=\sigma e_3$ with $E$ fixed gives
\eqref{e:second-first}.

In particular $d\lesssim |v_x|+|v_y|$.
Let $D_\sigma$ be as in the proof of
Theorem~\ref{t:thin-caps}. By \eqref{e:second-chart},
\[
  (v_x,v_y)=\bar h\big(h^{-2}l_\sigma Z^x,
                     \mathcal D_\sigma^{-t}Z^y\big)[\bar x]
                     +O(\bar h^{4/3}|[\bar w]|).
\]
The length of the vector on the right before
scaling is $(1+o(1))D_\sigma\ge c h^{-55}$.
By \eqref{e:sky-terminal} and \eqref{e:second-first},
\[
   \bar h[\pi^f](Z)=
          2\bar h^2 D_\sigma^2\big([\bar x]+o(|[\bar w]|)\big).
\]

More precisely the little oh is bounded by
$o(1)|[\bar x]|+O(\bar h^{3/10}|[\bar w]|)$,
by retaining the two contributions to $d$.
The first error can be absorbed in the positive
coefficient. In \eqref{e:second-chart} the
acceleration term changes that coefficient by
a relative $O(h^{100})$ by \eqref{e:second-axis-error}.
As $|[\pi^f]|+|[M]|\lesssim h^{-C}\bar h|[\bar w]|$,
this proves \eqref{e:second-monotone} for $j=i+1$
with $B_{i+1}\sim 2\bar h^2D_\sigma^2$.
Also $|[u]|\lesssim h^{-C}\bar h|[\bar w]|$
on the initial step.

\smallskip\noindent\emph{Preservation of incidence.}
Assume \eqref{e:second-monotone} at $j>i$,
and put $\sigma=\sgn\pi_{j,x}$ on the first ray.
At this entry we have
\begin{equation}\label{e:second-side}
      \sigma[x]\ge-h^{45},\qquad
        |[\beta]|\le C h^5|[x]|+C h^{57}.
\end{equation}
Indeed use \eqref{e:trapped-past} in the
straightened labels at this entry. In those
labels the first ray follows $\sigma e_3$
up to $s_*$ to within $O(h^{48})$ in velocity
by \eqref{e:return-rows}, the bounds on its
momenta and the decays in the proof of
\eqref{e:trapped-past}. For the short rows in
$s$ units use $O(h^{56}e^{-3t/4})$ up to $t_1$
and \eqref{e:unique-rows} thereafter. The tilt
makes a negligible change to the denominator.
Apply the control comparison of \eqref{e:unique-front}
back to entry, allowing the additional integrated
$O(h^{56})$ for the two short rows. The first
diagonal entry of the propagator stays positive,
since the longitudinal row has transverse
components $O(h^{100})q$ and the same estimate
on their derivatives with an integrable factor.
Thus the first ray is within $O(h^{48})$ of
the extreme position, proving \eqref{e:second-side}.

It follows from \eqref{e:second-monotone} that
the second $\pi_x$ also has sign $\sigma$ and
magnitude at least $p_j/2$. Indeed the possible
negative contribution to $\sigma[\pi_x]$ is
$O(h^{45}B_j)$ by \eqref{e:second-side}. The
second covector still costs at most $h^{3/2-o(1)}$.
Thus on both rays up to $s_*$ the longitudinal
momentum keeps its sign and is bounded below
in modulus by $c p_j$, as in the proof of
\eqref{e:all-second}. One integrates the scalar
equation with errors $O(h^4|\pi_j|)$ in integrated
norm, using also $N_{0,j}/N_{0,i}\le h^{55}$.

\smallskip\noindent\emph{Transfer of the sign.}
Write $D=|[w_j]|$ and $\delta w=[w]$ at variable
time on this step, with $\delta\pi$ defined likewise.
We claim in the old labels that
\begin{equation}\label{e:second-transfer}
 \begin{aligned}
    [x_f]&=\ell_1[x_j]+O(|[\beta_j]|+h^4 D),&
    [\beta_f]&=[\beta_j]+O(h^4 D),\\
    [\pi_x^f]&=\ell_2[\pi_{j,x}]+O(h^{29/10}D),&
    |[\pi^f]|&\lesssim B_j D ,
 \end{aligned}
\end{equation}
where $\ell_1,\ell_2\asymp1$ are positive.

For the comparisons one can join the two
positions throughout the step. We spell out why
the shrinking margin causes no loss. At $s_*$
the positions are exponentially close with a
rate independent of the small $\epsilon$ of
\eqref{e:central-time}. Indeed the change in
either covector in the $v$ interval costs less
than every power of $h$, by \eqref{e:central-beam-final}.
Hence up to $v=\Pi/2$ the longitudinal row sees
the same sign with magnitude at least
$c q_*e^{-v}p_j$ by \eqref{e:return-flat-gap}
and the tilt bound. The other rows cost at most
$e^{-(1-C\nu)\Pi}$ in these axes and the mass
term has the same upper bound. After $\Pi/2$
the total travel is $O(e^{-\Pi/3})$. Comparing
the common signed longitudinal motion backwards
on $[0,\Pi/2]$ gives separation at most
$O(e^{-\Pi/4})$ by the integrable derivative bound
in \eqref{e:central-beam-final}. Use the joining
intervals in that proof. On $[s_0,s_*]$ we have
$|u-\sigma e_3|\le e^{-a/h^2}$ in the old moving
frame by the short row and lapse bounds used for
\eqref{e:all-difference}, with $a>0$ independent
of $\epsilon$. The separation therefore remains
exponentially small going backwards, within the
margin proved in Section~\ref{s:central-beam}.
On the preceding fixed interval the same argument
gives $o(1)$ separation, sufficient there.

In the moving frame on $[0,s_*]$ write
$D_3=q(\partial_x+p_*\partial_\beta)$.
Through two spatial derivatives the bounds
for $q$, $D_3^\beta$ and $(D_\perp,N_s/N_{0,i})$
are respectively $Kq$, $h^4 Kq$ and $h^{40} Kq$
with $\int Kq\,\dd s\le C$, enlarging the polynomial
factor of \eqref{e:central-curve-speed} as needed.
Use the same estimates as for \eqref{e:all-difference},
including $N_{0,j}/N_{0,i}\le h^{55}$.

Put $d_1=|\delta w|+|\delta\pi|+h^{10}|[M]|$.
The Hamilton equations then give
\[
 \begin{aligned}
 (\delta w)'&=\sigma[q] e_x+O(h^4 K q d_1),\\
 (\delta\pi)'&=-\sigma(\partial q)^{(2)}\delta\pi_x
                     +O(h^{29/10}K q d_1).
 \end{aligned}
\]
Here $e_x$ is the coordinate vector and the
superscript in the second line denotes the
second position. Indeed the two spatial velocities
differ by at most $C h^{20} K d_1$ since the
two short components have numerators of size
$O(h^{40}K q)$ and both denominators dominate
$q h^{31/10}$. Use the squared mass as in
\eqref{e:second-end-error} and the unit norm
including mass to compare the longitudinal
components. In the second line the change of
$\partial q$ multiplies the first longitudinal
momentum of size $h^{3+o(1)}$. All other terms
contain the small rows, the tilt or the small
velocity errors.

By \eqref{e:second-monotone}, $d_1(0)\lesssim D$.
Integration thus gives $\sup d_1\lesssim D$.
For $\delta\pi$ integrate again, first for
$\delta\pi_x$ and then for the other two
components. For $\delta w$ first integrate the
transverse equation, then the longitudinal one
using the mean value of $q_x$ between positions.
Both scalar multipliers are exponentials of
bounded real integrals. This gives
\eqref{e:second-transfer} at $s_*$. The remaining
change is absorbed by \eqref{e:second-end-error},
using that estimate also to pass from $s_*$
to $s_f$ in the bounding differences.

Combining \eqref{e:second-transfer} and
\eqref{e:second-chart}, and using
\eqref{e:axis-direction}, gives
\[
 \begin{aligned}
    D&\le C\big(h\bar h |[\bar x]|+
                         \bar h^{7/5}|[\bar w]|\big),\\
    [x_j]&=\ell_1^{-1}\bar h Z^x[\bar x]+
         O(h^{5/2}\bar h|[\bar x]|+\bar h^{7/5}|[\bar w]|).
 \end{aligned}
\]
Substitute these bounds and \eqref{e:second-monotone}
in the momentum equations of those two displays.
The contribution of $Z^\beta$ costs
$O(\bar h h^{5/2}B_j D)$, and the acceleration
term costs $O(\bar h^2 h^{4+1/3}|[\bar x]|)$ by
\eqref{e:second-axis-error}. We obtain
\[
      [\bar\pi_x]=\bar h^2(Z^x)^2
             \frac{\ell_2}{\ell_1} B_j[\bar x]
         +O\big(h^{1/4}\bar h^2 h^2 B_j |[\bar x]|
                        +\bar h^{23/10}|[\bar w]|\big).
\]
Absorb the first error into the coefficient to
get $B_{j+1}\asymp\bar h^2 h^2 B_j>0$.
The second line of \eqref{e:second-monotone}
at $j+1$ follows at once from the bound on
$[\bar\pi_\beta]$ in \eqref{e:second-chart}
and the estimate for $D$. This closes the
induction with the stated powers, since every
fixed power of $h$ dominates every positive
power of $\bar h$.

In particular $|[w_j]|\le\bar h^{1/2}|[w_{j+1}]|$
for all $j>i$. Iteration gives $[w_{i+1}]=0$,
so the two initial velocities agree by the
first step. Apply Theorem~\ref{t:ideal-past}
to conclude.
\end{proof}
\subsection{Three rates at the same singular endpoint}
\label{s:ray-powers}

At one terminal past, the growth exponent of the
quadratic Weyl invariant takes exactly three values.
The distinction between the first two is due to
the time at which the direction of travel changes.
The third occurs when the longitudinal momentum
has to disappear to high accuracy before the next
observation.

\begin{theorem}\label{t:ray-powers}
At every endpoint of Theorem~\ref{t:ideal-past}
and for every future inextendible causal geodesic
with this past, use the asymptotic momentum $b$
of Theorem~\ref{t:all-rays}. For either
$F=|\II|$ or $F=\mathfrak K$ we have
\begin{equation}\label{e:ray-powers}
       \limsup_{\Delta\downarrow0}
        \frac{\log(1+F)}{\log(1/\Delta)}=
        \begin{cases}
              22/9 & b\notin V_2,\\
              30/11 & b\in V_2\setminus V_1,\\
              4 & b\in V_1 .
        \end{cases}
\end{equation}
All three values occur for both light and massive
observers. The reciprocal of each value is the
supremum of $p>0$ for which $F^p$ is integrable
in affine time. At the supremum the integral
is finite in the first two cases, and infinite
for $b=0$.
\end{theorem}

\begin{proof}
Off $V_2$ the claims follow from
Theorems~\ref{t:affine-curvature}, \ref{t:trace-growth}
and Corollary~\ref{c:spectrum-integral}, since the
incident hypotheses hold from some step on.

\smallskip\noindent\emph{The second change of direction.}
Take $b\in V_2\setminus V_1$.
Use $p_j=|\pi_{j,x}|$, $L=\log(1/h)$,
$B=\log(1/\bar h)$, $T'=\tau_*+v$. Then
$-\log p_j=(3+o(1))L$. The comparison
\eqref{e:affine-switch} becomes
\begin{equation}\label{e:second-switch}
       N_v\asymp N_0 e^{u_\infty}b_j e^{-T'},\qquad
       H_v\asymp p_j(e^{-T'}+h\bar h^5),\qquad
       \Delta\asymp N_v^2/H_v ,
\end{equation}
where $b_j=e^{\widehat P(\tau_*,0)/2}$ is the
height factor as in \eqref{e:timing-lapse}.

In fact the lapse estimate there holds for every
causal curve to the successor box. At $v=0$ the
longitudinal row in the old labels has size
comparable to $e^{-\tau_*}$ and tilt $O(h^4)$,
and $|\pi_x|\asymp p_j$ by the proof of
\eqref{e:all-second}. The other rows and the
lapse are exponentially smaller even after
the polynomial costs from the momentum, giving
$H_v(0)\asymp p_j e^{-\tau_*}$. At $v=20\Pi$
the Hamiltonian is comparable to
$\bar h^2 p_{j+1}$ by the entering bounds, giving
the second term by \eqref{e:all-second}.

For the interpolation let $r$ be the squared
velocity component in the contracting direction
of \eqref{e:return-flat}. The frame geodesic
equation as in \eqref{e:ideal-factor} gives
\[
         r'=2r(1-r)+O(\chi),\qquad
             (\log H_v)'=r-1+O(\chi).
\]
Thus for $G=H_v^2$,
$((1-r)G)'+2(1-r)G=O(\chi G)$ and
$(rG)'=O(\chi G)$. Integrate the first forward
and the second backward. Since
$G(l)\lesssim e^{2(v-l)_+}G(v)$, this proves
\begin{equation}\label{e:energy-interpolation}
 G(v)(1+O(\Pi\chi))=
       (1-r(0))G(0)e^{-2v}+r(20\Pi)G(20\Pi).
\end{equation}
The two coefficients $1-r(0)$ and $r(20\Pi)$
are $1+o(1)$ by the endpoint calculations and
the rotations in Proposition~\ref{p:return-plane}.
This gives the middle bound of \eqref{e:second-switch}.
The last follows by integrating \eqref{e:ideal-rate},
which lies between $-3$ and $-1/2$ in this clock,
using \eqref{e:ideal-affine} at the next box.

Consequently, writing $u=-\log\Delta$,
\begin{equation}\label{e:second-logs}
     -\log N_v=3B+T'+O(L),\qquad
     u=6B+2T'-\min(T',5B)+O(L).
\end{equation}
Up to $T'=33B/20$ we have
\begin{equation}\label{e:second-early}
       \log(1+\mathfrak K)\le \tfrac52 u
\end{equation}
for all large $j$. In $v$ units this follows
from \eqref{e:second-logs} and boundedness of
the scaled Weyl matrix, since the largest ratio
up to this time is at most $124/51+o(1)$.
Before $s_*$ use \eqref{e:affine-early}
and \eqref{e:affine-intermediate} with the
present $p_j$. Their proofs apply since
$H_s\gtrsim q p_j$ throughout by the proof of
\eqref{e:all-second}, and the length left at
$s_*$ satisfies the same bound by
\eqref{e:second-switch}. On the early interval
the denominator in the estimate after
\eqref{e:affine-early} becomes
$2Y-(5+o(1))L$ with $Y=-\log N_t\ge60L$.
On the rest $Y\gtrsim\theta h^{-2}$ and one can
take $\epsilon$ small compared with $\theta$.
These upper bounds apply to $\mathfrak K$ since
they use only the size of the Weyl matrix.

For $T'\ge33B/20$ we have
\begin{equation}\label{e:second-late}
      |\II|\asymp\mathfrak K\asymp\bar h^2/N_v^4,
      \qquad W_+\asymp\bar h/N_v^2,\qquad
             W_-\asymp\bar h^2/N_v^2 .
\end{equation}
Indeed the proofs of \eqref{e:affine-late} and
\eqref{e:determinant-tail} there use the position
bound from \eqref{e:central-beam-final} and
$|\bar x|\sim3^{1/3}$ at the next entry.
The first holds for any causal curve to the
same box by integration of the speeds, and the
second follows from the characteristic comparison
in \eqref{e:all-second} applied one step later.
Thus $\log |\II|=10B+4T'+O(L)$. The ratio to
$u$ is largest to leading order at $T'=5B$,
giving $30/11$ on an entire interval of unit
length in $v$, with $\dd v\asymp\dd u$.

For the integral at equality put
$y=e^{-T'}/(h\bar h^5)$, and use $S_j$ of
\eqref{e:affine-recur}. Now $N_v\asymp S_j\bar h^8 y$
and
\[
        \Delta F^{11/30}\asymp
          \frac{S_j^{8/15}}{p_jh}
          \frac{y^{8/15}}{1+y}.
\]
The first factor is $h^{4/15+o(1)}$ by
\eqref{e:affine-recur} and \eqref{e:all-second}.
It is summable, and the second factor integrates
in $|\dd y|/y$. Together with \eqref{e:second-early}
this proves convergence. On $1\le y\le2$
increasing the power by any fixed positive
amount gives exponential growth in $B$, proving
divergence above the critical power.

\smallskip\noindent\emph{An upper bound in all directions.}
In any of the three clocks let $Y=-\log N$
and let $E=H/N$ be the normal energy. We show
\begin{equation}\label{e:ray-universal}
        \log E\ge-o(Y),\qquad
        -\log\Delta\ge Y-o(Y),\qquad
        \log(1+\mathfrak K)\le 4Y+o(Y).
\end{equation}
The first bound requires proof only for light.
There $|\pi|\gtrsim|\pi_j|$ in the entering labels
throughout by \eqref{e:all-coarse} applied backwards.
We have $|\pi_j|\ge h^{3/2+o(1)}$ by
Theorem~\ref{t:all-rays} and \eqref{e:affine-entry}.
At entry
\[
       \|\Omega\|\lesssim N_0/|d_1|=h^{3/2+o(1)}
\]
by \eqref{e:stretch-entry} and iteration of
\eqref{e:stretch-transfer}, which used only the
uniform height bounds up to that formula.
At a later point continue the normal backwards
to entry. This is still part of a causal path
to the successor box. Along the normal the
logarithmic growth of the coframe norm is bounded
above by $\max(0,\lambda_{\max}(k))$ by
\eqref{e:transport}. Its integral is $o(Y)$, as
we now check.

Up to $\theta h^{-2}$ this integrand is $O(h)$,
while $Y\gtrsim L+t$. From then on $Y\gtrsim h^{-2}$
by the lapse bounds in the proof of
\eqref{e:ideal-affine}. Between $\theta$ and $s_0$
the integrand in $s$ units is $O(1/h)$ by
\eqref{e:slab-constraints} and the current bounds
of Section~\ref{s:fixed-area}. Here use $c\lesssim1$,
$f_\pm\gtrsim h$ and $|X f_\pm|\lesssim1$ for
the longitudinal entry. From $s_0$ until the
wave coordinate $T$ is a small fixed constant
we need only $O(L)$ units of $s$ by
\eqref{e:causal-wave}, with the same bound on
the integrand by \eqref{e:long-aperture} and
\eqref{e:long-cost} and their proofs.
For smaller $T$ use the bound
$O(T^{3/4}+e^{-a/h^2})$ in the proof of
Corollary~\ref{c:all-wave}, which holds on
all these causal paths. Its integral is bounded.
In $v$ units the remaining cost is $O(\Pi\chi)$.
This proves the coframe estimate, and
$|\pi|\le\|\Omega\| E$ proves the first bound
of \eqref{e:ray-universal}.

For the second bound, the logarithmic rate of
$\dd\lambda/\dd s$ in \eqref{e:ideal-rate}
is strictly negative with a uniform margin at
small $T$, by the same estimate since
$\kappa=c+o(1)+O(T^{3/4})$ and $c\gtrsim1$.
Thus between $\theta$ and $s_*$ we have total
positive variation $O(1/h+L)$ of this logarithm,
by the upper bounds in the proof of
\eqref{e:ideal-affine}. The remaining length from
any point in this interval is at most
$(N_s/E)\exp(O(1/h+L))$ by integration and the
estimate at the next entry. In $v$ units and
on $t\le\theta h^{-2}/2$ the bound is $C N/E$
by exponential decay. On the intervening half
of the initial interval in $t$ use the same
loss $\exp(O(1/h+L))$. This proves the second
estimate. The third follows from the bounds used
in \eqref{e:second-early} since the Weyl matrix
in lapse units is bounded on the initial and
final intervals and polynomially bounded in
$1/h$ in between.

\smallskip\noindent\emph{Attainment on the exceptional line.}
Suppose $b\in V_1$, allowing $b=0$. Then
$\pi^f(\partial_{\xi_\infty})$ at the centre is
smaller than every power of $h$ by the proof of
Theorem~\ref{t:all-rays}. For $b=0$ this follows
from the bound on the entire terminal covector.
In particular for the longitudinal row $D_3=qW$,
$W^x=1$, at $s_*$,
\[
                    \pi(W)=O(h^n)
                      \qquad\text{for every fixed } n .
\]
Indeed the change in $\pi$ on the last interval
is exponentially small by \eqref{e:central-beam-final},
\eqref{e:all-coarse} and \eqref{e:central-mass}.
The change in position is
$O((1+\Pi)^C q_*+e^{-(1-C\nu)\Pi})$ in the
entering labels. At the centre $W$ is a bounded
multiple of $\partial_{\xi_\infty}$ by the terminal
straightening in \eqref{e:long-fit}, and its tilt
has bounded derivatives as in \eqref{e:long-tilt}.

For any fixed large $A_0$ we claim that
\begin{equation}\label{e:ray-logarithmic}
          H_t\le C_{A_0}h^{-C}e^{-t}
                \quad(A_0 L\le t\le A_0L+1)
\end{equation}
with the power independent of $A_0$.
The reason to follow $W$ is that its variation
in space disappears from the main term in the
equation
\[
 \frac{\dd}{\dd t}\pi(W)
  =-u_3(Wq)\pi(W)+\pi(\partial_t W)
     +\sum_{a=1}^2 u_a\pi([D_a,W])
     -\frac{\mu^2N}{H_t}WN .
\]
Here $\partial_t$ is at fixed labels. The
coefficient of $\pi(W)$ has bounded integral by
\eqref{e:null-flow-cost} and the row comparisons
there. Integrate backwards. From $\theta$ to $s_*$
the other terms have exponentially small integrals
by \eqref{e:fixed-area-bound}, \eqref{e:long-decay},
\eqref{e:long-tilt} and the proof of
\eqref{e:central-mass}. We use the rotating rows
up to $\theta$, Fermi rows from that section to
$s_0$ and the rotation from $s_0$ onwards.
On the fixed strip the equation for the tilt in
Fermi axes has $v_a$ in place of $2v_a$.

Up to $\theta$ use the bounds preceding
\eqref{e:slab-forced} and in the proof of
\eqref{e:central-mass}. In particular from $2A_0 L$
to $\theta h^{-2}$ the integrals of the forcing
are $O(h^{-C}e^{-A_0L})$, by taking $A_0$
larger than the fixed initial logarithmic
constant. On $[0,2A_0L]$ the short rows and
the lapse are $O_{A_0}(h^{-C}e^{-t})$ through
one ordinary derivative. Indeed the short row
matrix equation has coefficient $-I+O(h)$
through one derivative by \eqref{e:slab-first},
and the lapse satisfies the trace equation.
These initial interval estimates apply for any
fixed logarithmic constant at the same orders.
The tilt equation costs at most another fixed
power of $1/h$ from $q^{-1}$. This proves
\eqref{e:ray-logarithmic} using
\eqref{e:all-coarse}.

On the same unit interval
\[
           N_t^4|\II|\gtrsim h^3,\qquad
                    -\log N_t=t+O(L).
\]
Indeed the leading entries at entry in the proof
of \eqref{e:continuous-past} persist to error
$O_{A_0}(h^2L)$. In the Fermi system of
\eqref{e:slab-first} the undamped entries have
derivative $O(h^2)$ by the quadratic remainders
and the $O(h^2)$ optical rows. The damped entries
start within $O(h^2)$ of their flat values by
\eqref{e:return-entry} and have the same forcing
bound. Spatial motion costs $O_{A_0}(h^2L)$ as
well. The lapse estimate uses \eqref{e:affine-entry}
for $N_0$ and the trace equation.
Hence on the first half of the unit interval
\[
             \log F\ge 4A_0 L-O(L),\qquad
                    u\le A_0 L+O(L)
\]
by integrating $N_t^2/H_t$ on the second half
using \eqref{e:ray-logarithmic}. The constants
multiplying $L$ are independent of $A_0$ for
sufficiently late steps. Letting $A_0$ increase
proves the lower bound four. For each $p>1/4$
fix $A_0$ sufficiently large and integrate on
the first half using the same bound on $H_t$.
The contributions tend to infinity. Convergence
for $p<1/4$ follows from \eqref{e:ray-universal}.

For $b=0$ use the timelike limit of
Corollary~\ref{c:all-wave}. On some fixed compact
interval of small positive $T$ the limiting
quadratic trace is bounded away from zero
throughout $|X|\le T$. Indeed for zero displacement
$f(0)=0$ the calculation at the end of
Theorem~\ref{t:wave-geometry} gives a nonzero
trace there for $a^2 T^2/4<1$, uniformly over
the rotations. This persists for small $\eta_0$.
Thus along a subsequence an interval of proper
time comparable to $\lambda_h$ has
$|\II|\gtrsim\lambda_h^{-4}$ at every step.
This gives divergence at $p=1/4$ and completes
the proof.
\end{proof}

\subsection{The cubic trace and the product of the heights}

There is a further difference between the two
families off the line. In the second, the critical
integral for the cubic trace depends on products
of the successive heights. Write
\[
        B_j^*=\prod_{i\le j} b_i,\qquad
            b_i=e^{\widehat P_i(\tau_{*,i},0)/2}
\]
with any fixed first observation.

\begin{corollary}\label{c:second-integral}
For $b\in V_2\setminus V_1$ and
$F=W_+^a W_-^d$, $a,d\ge0$, $a+d>0$, set
\[
         D=\frac{15a+14d}{11},\qquad
                  c=\frac{2a-4d}{15a+14d}.
\]
The integral and upper limit tests of
Corollary~\ref{c:spectrum-integral} hold with
these $D,c$ when $c\ne0$. At $c=0$ we have
$F^{1/D}\asymp|\cJ|^{1/4}$ and
\begin{equation}\label{e:second-critical}
        \int^{\lambda_*}|\cJ|^{1/4}\,\dd\lambda
           <\infty\quad\Longleftrightarrow\quad
                  \sum_j (B_j^*)^{1/2}<\infty .
\end{equation}
In particular the integral diverges for every
path starting as in Theorem~\ref{t:central-entry}.
For all the histories the upper and lower
power tests and the tests with the extra factors
$L_m^{\pm\epsilon}$ remain valid also at $c=0$.
\end{corollary}

\begin{proof}
Up to $T'=33B/20$ we have a strict gap below
the upper exponent by \eqref{e:second-early},
since $5/4<14/11$. On the remainder use
\eqref{e:second-late} to get
\[
    \Delta F^{1/D}\asymp
            R_j(\nu)\frac{y^\nu}{1+y},\qquad
    R_j(\nu)=\frac{S_j^\nu}{p_j h},\qquad
    \nu=2-\frac{2(a+d)}D=\frac{8a+6d}{15a+14d}.
\]
Here $(a+2d)/D+8\nu=5$ and $0<\nu<1$.
By \eqref{e:all-second} and \eqref{e:affine-recur}
the ratio of consecutive $R_j(\nu)$ is comparable
to $\bar h^{8\nu-4}=\bar h^{2c}$.
This gives all the tests as in the proof of
Corollary~\ref{c:spectrum-integral} except at
$\nu=1/2$ without the extra factor.

To retain the coefficient there, use $A\doteq B$
for a ratio $1+e_j$ with $\sum_j|e_j|<\infty$.
Put
\[
       C_j^*=\frac{h^3\bar h^3}
                         {e^{u_\infty}|d_2 a_2^\circ|}.
\]
This is asymptotic to $c_{\eta_j}$ by
\eqref{e:axis-constant-gain}. We claim
\begin{equation}\label{e:second-products}
     S_{j+1}\doteq\bar h^8 S_j b_{j+1}/(C_j^*)^2,\qquad
       p_{j+1}\doteq h\bar h^3 p_j/C_j^* .
\end{equation}

Here are details of the precision needed.
In \eqref{e:axis-slope-variation} the relative
error in replacing the coefficient of
$\partial_{\xi_\infty}$ in $Y$ by $-h^{-2}a_2^\circ$
is $O(\sqrt h/|a_2^\circ|)$, summable by
\eqref{e:axis-slope-gain} at the preceding step.
The centre derivatives and endpoint derivatives
in the proof of Proposition~\ref{p:axis-constant}
give
\[
    \partial_x\xi_\infty\doteq g_*,
     \qquad \partial_{x_*}x_\pm\doteq g_*/3^{2/3}.
\]
Indeed $q_*\doteq e^{-\tau_*}$ by constancy of
the area to speed ratio, whose entering value
differs from one by $O(h)$ by the area equations.
The errors on replacing $\xi$ by its limiting
coordinate at $s_*$ are exponentially small,
and the entering root derivatives have errors
$O(h^{3/4})$ as in \eqref{e:central-back}.
Thus
\begin{equation}\label{e:second-columns}
      Z^x\doteq-\epsilon_2\frac{h}{g_*C_j^*},\qquad
      Z^\eta\doteq\frac{e^{u_\infty}d_2}{\bar h^3}.
\end{equation}
For the first use the bounded parameter
derivatives of the coordinate change, and for
the second $Y^\beta=(1,0)+O(h^{1-\rho_*})$.

For $T=X_2(0)$ in the final axes of
Proposition~\ref{p:return-plane} write
$T=A Z+B' E_1$. Then
\[
    A\doteq -\epsilon_2 e^{-\tau_*} C_j^*/h,
       \qquad A/B'\doteq \bar a_2^\circ/\sqrt{\bar h}.
\]
Indeed $T$ is $e^{-\tau_*}\partial_{\xi_\infty}$
up to a multiplier $\doteq1$, and $A$ is the
real projection of $TP_1$ in the direction
$ZP_1$. In the latter derivative the term
$Z^y\partial_y P_1$ is smaller by $O(h^2)$
by the bounds before \eqref{e:axis-reading}
and in the inclination calculation. The ratio
estimate has exponentially small errors there.
Transport by \eqref{e:return-damped} thus gives
\[
       \bar d_2\bar a_2^\circ
                    \doteq A e^{-20\Pi}/\bar h .
\]
Also $\bar N_0\doteq N_0 b_j e^{u_\infty-\tau_*-20\Pi}$
by the proof of \eqref{e:timing-lapse}, where
the errors are bounded by positive powers of
$h$ or $\Pi\chi$. These give the first formula
in \eqref{e:second-products}.

Taking the $\eta$ component of $T$ as in
\eqref{e:all-column} gives
$E_1^\eta\doteq-(A/B')Z^\eta$. The error
$O(h^4)$ in the direction of $T$ is smaller
than $|Z^\eta/Z^x|=h^{3/2+o(1)}$ by a positive
power. Consequently
\[
 \begin{aligned}
        \pi_{j+1,\eta}
          &\doteq-\bar h\,\bar a_2^\circ Z^\eta\pi_{j,\eta},
        &p_j&\doteq 3^{2/3} h^2
                         |\pi_{j,\eta}/a_2^\circ| .
 \end{aligned}
\]
For the first use the transverse recurrence after
\eqref{e:all-column} with $|\pi_j/\pi_{j,\eta}|=h^{-o(1)}$.
For the second, \eqref{e:all-plane} gives
$\pi_x^f\doteq-(Z^\eta/Z^x)\pi_{j,\eta}$, while
$\pi_x^f\doteq(g_*/3^{2/3})\pi_{j,x}$ by the
same characteristic comparison as for
\eqref{e:all-second}. Substitution gives the
second formula of \eqref{e:second-products}.

We conclude that $R_{j+1}(1/2)/R_j(1/2)
\doteq b_{j+1}^{1/2}$, proving
\eqref{e:second-critical}. For paths starting as
in Theorem~\ref{t:central-entry} the products
are bounded below by \eqref{e:phase-away}.
\end{proof}
\subsection{Wave limits on the exceptional line}
\label{s:one-flag}

There is one component of the momentum which
survives a change of axes essentially unchanged
in physical units, apart from the height factor.
The other component in the same plane can be
much larger. It measures the speed at which the
observer crossed the preceding wave.

\begin{proposition}\label{p:one-flag}
Let $b\in V_1\setminus\{0\}$. At entry write
$\mathcal P=(\mathcal P_1,\mathcal P_2,\mathcal P_3)$
for the spatial momentum in the orthonormal frame,
$\mathcal E=(\mu^2+|\mathcal P|^2)^{1/2}$ and
$x_i$ for the position in $x$. In the notation of
\eqref{e:second-critical} and
Proposition~\ref{p:launch-slope}, with
$a^2=3^{2/3}\mathrm B(5/6,1/2)/\pi$,
\begin{equation}\label{e:one-flag}
 \begin{aligned}
      |\mathcal P_3|&\le Ch\mathcal E,\qquad
            |\mathcal P_{1,j}|/B_{j-1}^*\longrightarrow c_b>0,\\
     h\,\frac{\mathcal P_2}{\mathcal P_1}
        &=(a^2-x_i^2)\sin\varphi
                    +2\eta_*\sqrt h\,(a-x_i\cos\varphi)
                            +o(|\sin\varphi|+\sqrt h).
 \end{aligned}
\end{equation}
Here $\eta_*$ is the chosen transverse parameter
of the step. The constant $c_b$ depends only on
$b$ for a fixed path and choice of the first index.

Take any extraction giving a limiting wave
\eqref{e:wave-metric} and
\[
        \frac{(\mathcal P_{1,j+1},\mathcal P_{2,j+1},\mu)}
                        {\mathcal E_{j+1}}\longrightarrow (v_1,v_2,m).
\]
In the charts of Theorem~\ref{t:wave-geometry}
centred as in Corollary~\ref{c:all-wave} the
geodesic converges locally in $C^1$ for $T>0$
to the geodesic of mass $m$ with
\begin{equation}\label{e:one-wave}
    P_Y=v_1,\qquad P_Z=0,\qquad
                 X(0)=0,\qquad X'(0)=-v_2 ,
\end{equation}
whose energy relative to the area normal at
zero is one. Here $P_Y,P_Z$ are the conserved
momenta and $Y=Z=0$ at $T=1$.
The remaining affine length in units
$\lambda_h/\mathcal E_{j+1}$ converges to that
between $0$ and $T$ in this normalization.
\end{proposition}

\begin{proof}
\emph{Velocity at entry.}
On $[0,A_0 L]$, $L=\log(1/h)$,
the frame equation in the proof of
\eqref{e:ideal-factor} gives, for $z=u_3$,
\[
   z'=z(1-z^2)+O(h),\qquad
      (\log(H_t/N_t))'=z^2+O(h).
\]
Use \eqref{e:slab-first} with any fixed
logarithmic constant. By \eqref{e:ray-logarithmic}
and the lapse bound there the final energy is
at most $C_{A_0}h^{-C}$, the power independent
of $A_0$. The initial energy is at least
$h^{o(1)}$ by \eqref{e:ray-universal}. Thus
$\int z^2\,\dd t\le C' L$ with $C'$ independent
of $A_0$ for late steps. Take $A_0>10C'$.
At some time on the second half $|z|\le1/2$,
so integration backwards gives $z(0)=O(h)$.

By \eqref{e:return-rows} and Theorem~\ref{t:all-rays},
\[
          \mathcal P_1=
            \frac{d_1\pi_{j,\zeta}}{N_0}(1+O(h^{1/2})),
\]
taking the lapse as in \eqref{e:stretch-entry}.
The ratio of successive $|\pi_{j,\zeta}|$ is
$\bar h^{3/2}(1+O(h^{1/3}))$ by the proof of
\eqref{e:all-column} and \eqref{e:central-curve-columns}.
Apply \eqref{e:stretch-transfer} to prove the first
line of \eqref{e:one-flag}. The constant is determined
by the limiting transverse quotient on $V_1$ in
Theorem~\ref{t:all-rays}.

\smallskip\noindent\emph{The transverse direction.}
Use the central fit with parameter $y_*$ and
the normalization of Section~\ref{s:angular-transfer}.
At the entering position denote by $(P_i,Q_i)$
the physical Gowdy coordinates in that fit.
We claim
\begin{equation}\label{e:one-shear}
        \frac{\mathcal P_2}{\mathcal P_1}
               = e^{P_i}(Q_\infty-Q_i)+O(h).
\end{equation}
Here $Q_\infty$ is the limiting value on the
central line. In particular the first optical
row alone need not give the order of the energy.

Use fixed labels $(x,y)$ straightened at $\theta$.
At the last section both
$\pi^f(Z)$ and $\pi^f(\partial_{\xi_\infty})$
are smaller than every power of $h$ times $|\pi_j|$
by \eqref{e:all-plane} and the proof for $V_1$.
Thus $\pi_x^f$ in these labels has the same smallness.
Indeed straightening at $s_*$ changes the labels
exponentially little by \eqref{e:long-tilt}.
Repeating \eqref{e:all-coarse} in the fixed
labels gives
\[
     \sup|\pi_x|+\sup|\pi_y-\pi_y^f|
         \lesssim h^{50}|\pi_j|,\qquad
                 \sup|y-y_*|\lesssim h^{50}.
\]
In fact the integrated transverse columns with
one derivative now cost $O(h^{50})$, by
\eqref{e:angular-early} and the tilt bound
in the proof of \eqref{e:all-base}, followed
by exponential contraction. The terminal
position error is exponentially small.

Consequently at entry, with $L_A,L_B$ at $y_*$,
\[
       (L_B-Q_\infty L_A)\pi_y=O(h^{70}|\pi_j|),
              \qquad |L_A\pi_y|\asymp |d_1\pi_j| .
\]
Use \eqref{e:angular-output} at the centre for
the first assertion, absorbing the term in
$\partial_{\xi_\infty}$ and the change from $y$
derivatives at fixed $\xi_\infty$ to those at
fixed $x$. For the second use \eqref{e:angular-input}
and the changes of labels of size $O(h^4)$.
Now by \eqref{e:angular-early} the physical
transverse momentum, multiplied by $N_0$ and
rotated to triangular axes, is
\[
           E^{-t}L\pi_y+O(h^{90}|\pi_j|)
\]
with $E$ the triangular coframe in
\eqref{e:stretch-metric}. The error includes
$E^{-t}L a^0\pi_x$ and the change of parameter,
using the bounds with derivatives there and in
\eqref{e:angular-early}. The ratio in these axes
is therefore $e^{P_i}(Q_\infty-Q_i)+O(h^2)$,
of size at most $C/h$. The entering rotation
costs $O(h^{4-\rho_*})$ by the angle equation
before \eqref{e:central-lax}, using
\eqref{e:return-plane} and the improved fitting
errors of Proposition~\ref{p:central-transport}.
Undoing it proves \eqref{e:one-shear}.

On the entering graph $P_i=O(h^{1-\rho_*})$ and
\[
      h Q_i=x_i^2\sin\varphi
                 +2\sqrt h\,\eta_* x_i\cos\varphi+o(\sqrt h).
\]
Indeed the upper entry of the triangular coframe
generator in $x$ is $e^P Q_x$, equal to $B_{11}/h^2$
up to $O(h^{1-\rho_*})$ by \eqref{e:return-entry}.
The initial point $x_c=O(h^{1/3})$ has
$P=Q=0$. For $Q_\infty$ use the same computation
as in Proposition~\ref{p:launch-slope}. More
explicitly in the rotated axes of \eqref{e:central-lax}
the coefficient at infinity satisfies
\[
       h M_{11}=a^2/2+o(1),\qquad
         \sqrt h\,(M_{12},M_{21})=(a\eta_*,-a\eta_*)+o(1).
\]
The estimates there apply unchanged with the
present $p_2$ since the new quadratic terms in
the generator at fixed $v=hw\ne0$ cost
$O_v(h^{1-\rho_*})$. In the diameter estimate
the change in $D_1/D_3$ from the leading
$\sqrt h\,\eta_*/x$ costs $O(h^{1-\rho_*})$
including total variation on the outer intervals.
Thus $\|E\|_2^2=O(hL)$ for the jump error in that
proof, giving the diagonal limit from $H$ and
the same upper entry. For the lower entry use
the left half disk. Its divided lower row has
\[
        b_L(v)=-\sqrt h\,\frac{\eta_*}{v}
                          \int_0^2 e^{x^2/v}\,\dd x+o_v(\sqrt h)
\]
by integration towards $-2$. The boundary
integral now has $e^{-2H}b_L$ in place of
$e^{2H}b_R$. The substitution $v\mapsto-v$
gives the opposite sign.
Conjugate back by $R_h^t$ of
\eqref{e:height-gauge}, of angle $(\varphi-\pi)/2$
modulo $\pi$. Since $\tr M=0$ and
$Q_\infty=-2(R_h^t M R_h)_{21}/\rho(x_c)$,
we obtain
\[
       h Q_\infty=a^2\sin\varphi+2\sqrt h\,a\eta_*
                                   +o(|\sin\varphi|+\sqrt h).
\]
This proves \eqref{e:one-flag}.

\smallskip\noindent\emph{From entry to the preceding wave.}
Integrate backwards in the axes $A,\xi,B$ of
Proposition~\ref{p:return-plane}. Divide the
physical frame components of the tangent by
$\mathcal E_{j+1}$ and denote them by
$e,\mathbf p=(p_A,p_\xi,p_B)$. At the last
section $e=1$, $p_B=O(\bar h+\chi)$ and
$(p_A,p_\xi)\to(v_1,v_2)$, since the terminal
plane rotation costs $O(\chi)$ as in the proof
of \eqref{e:return-new-h}.
In $v$ units,
\[
   (\log e)'=(p_B/e)^2+O(\chi),\qquad
       (p_A',p_\xi',p_B')=(0,0,p_B)+O(\chi e).
\]
These are the frame equations as in
\eqref{e:ideal-factor}, using
\eqref{e:return-flat} and \eqref{e:return-flat-gap}.
Thus $e\lesssim1$ backwards, and
$|p_B|\lesssim\bar h e^{v-20\Pi}+\chi$.
Since $\Pi\chi\to0$, at $s_*$ we have
\[
              (e,\mathbf p)=(1,v_1,v_2,0)+o(1).
\]

On going back to small fixed $T>0$, in triangular
axes and $s$ units the same equations hold with
$c$ multiplying the leading rates and
$T^{3/4}+e^{-\gamma/h^2}$ in place of $\chi$,
for some $\gamma>0$. Indeed in the proof of
Corollary~\ref{c:all-wave} the full triangular
velocity differs from $\diag(0,0,-c)$ by this
amount. The connection in the spatial block
has the same bound by the spatial currents,
$|d|=O((1+s)^C t_a)$ and the temporal rotation
of the triangular axes as in \eqref{e:return-weak-current}.
The initial choice of these axes at $s_*$ agrees
with the preceding one. Since $c\asymp1$ and
$-\dd\log T/\dd s\asymp1$, integration gives
at fixed small $T$
\[
           (e,\mathbf p)=(1,v_1,v_2,0)+O(T^{3/4})+o(1).
\]
For the energy one may also use
$e^2=|\mathbf p|^2+(\mu/\mathcal E_{j+1})^2$.
The boost to the area normal tends to zero.

Centre the charts at $s_r$ on the ray as in
Corollary~\ref{c:all-wave}. The rescaled tangent
corresponds to the affine unit
$\lambda_h/\mathcal E_{j+1}$. On compact
intervals of $T>0$ the geodesic equation and
\eqref{e:wave-accuracy} give compactness, since
causal speeds and the logarithmic energy rate
in this parameter are bounded. In every limit
$X(0)=0$ by $|X|\le CT$. In \eqref{e:wave-metric}
the two conserved momenta are
\[
       e^{-p/2}p_A,\qquad A e^{-p/2}p_A+T e^{p/2}p_B ,
\]
so taking $T\downarrow0$ gives \eqref{e:one-wave},
with the minus sign since $T$ decreases to the
future. These data determine the limiting ray
uniquely. Indeed in time $-T$ its Hamiltonian
in $X$ is
\[
    \sqrt{P_X^2+e^{2\upsilon+p}
         \big(m^2+v_1^2(e^p+T^{-2}e^{-p}A^2)\big)} .
\]
It is smooth near $T=X=0$, $P_X=v_2$ since
$A=O(T^2)$ there and $m^2+v_1^2+v_2^2=1$.
The two fibre coordinates are then obtained
by integration. Finally at small fixed $T$,
$\Delta\lesssim N_s/(\mathcal E_{j+1} e)$
by the proof of \eqref{e:ray-universal}.
In the indicated units the upper limit is
$O(T)$ as in Corollary~\ref{c:all-wave}.
This proves the affine assertion and completes
the proof.
\end{proof}

\subsection{A bound on the entering position}

The two roots $x=\pm a$ of the leading term
in \eqref{e:one-flag} lie strictly outside the
range of this family. Both incoming null currents
have to act on the observer before it can travel
at nearly the speed of light along the axis.

\begin{proposition}\label{p:one-position}
For $b\in V_1\setminus\{0\}$ at all sufficiently
late entries
\begin{equation}\label{e:one-position}
                    |x_i|\le a-10^{-3}.
\end{equation}
In particular a successor with
$|\sin\varphi|/\sqrt h$ tending to infinity
or to zero gives a longitudinal light ray
in \eqref{e:one-wave}. The sign of
$\mathcal P_2/\mathcal P_1$ at the successor
is then that of $\sin\varphi$ or $\eta_*$,
respectively.
\end{proposition}

\begin{proof}
We work on a fixed part of the cone in $s$
units and can reflect the base so that $x_i>0$.
Write $b_0=3^{1/3}$ and suppose
$x_i\ge a-10^{-3}$. In the central fit
use the feet $r,l$ of the two characteristics
on the entering graph. They are the initial
$x$ coordinates for the same values of $\xi-t_a$
and $\xi+t_a$, respectively. Put $D=r-l$.
We need only
\[
       r\le b_0+o(1),\qquad l\ge1/5,\qquad
                      0\le D\le 19/20 .
\]
This range contains the trajectory up to
$D=19/20$. Indeed at $s_0$ use
\eqref{e:causal-wave}, taking this fixed time
sufficiently large. The inequalities on
$\xi\pm t_a$ persist backwards up to $o(1)$
by the speed bound $|\dot x|\le q+o(1)$ in
the fit, giving the upper bound for $r$.
Writing $z=u_3$, we have
$\dot r=q r_x(1+z)+o(1)$,
$\dot l=-q l_x(1-z)+o(1)$ and
$q,r_x,l_x\asymp1$ while $l\ge1/5$,
by \eqref{e:fixed-area-coordinates} and
the characteristic derivatives on fixed
intervals. Thus $l\ge x_i-19/20-o(1)>1/5$
up to the indicated crossing.

Here we can use the fixed central parameter and
also compare $\kappa,\alpha_3$ to the fitted
ones up to $o(1)$. Indeed up to $\theta$ the
error in $y$ in the proof of \eqref{e:one-shear}
is $O(h^{50}e^{-t/2})$ plus an exponentially
small term by the same backwards integration.
Use \eqref{e:angular-early} and the derivative
bounds in its proof. From $\theta$ to $s_0$
the parameter error is exponentially small
and the estimates follow by \eqref{e:fixed-area-bound},
\eqref{e:fixed-area-reference} and \eqref{e:long-backward}.

\smallskip\noindent\emph{Bounds for the two currents.}
Put $F=h^2(u(0)-u)$ in this fit and
$f=\sqrt{2F_r}$, $g=\sqrt{-2F_l}$.
Write $R'=(\xi-t_a)'(r)$, $S'=(\xi+t_a)'(l)$
on the entering graph, so $R'=r^2+o(1)$,
$S'=l^2+o(1)$ and
$t_a=1-(r^3-l^3)/6+o(1)$ by \eqref{e:central-graph}.
By the equations before \eqref{e:angular-metric},
\[
       f=\tfrac h2\sqrt{t_a R'}\,|J_-|,\qquad
       g=\tfrac h2\sqrt{t_a S'}\,|J_+|,\qquad
       J_\pm=(\partial_{t_a}\pm\partial_\xi)\widehat\Phi .
\]
Initially $f,g=1+o(1)$ by the proof of
\eqref{e:central-lax}, since the temporal
Ernst current in the original harmonic clock
has modulus $2h|x|+o(h)$ and the spatial
one is $o(h)$. The wave map equation gives
$\nabla_{\mp}(\sqrt{t_a}\,J_\pm)=-J_\mp/(2\sqrt{t_a})$
with derivative along $\partial_{t_a}\mp\partial_\xi$.
Hence
\[
\begin{gathered}
   |\partial_l f|\le C_0 g,\qquad
   |\partial_r g|\le C_0 f,\\
    C_0=\frac{\sqrt{R'S'}}{4t_a}
       \le\frac{b_0 l}{2(1+l^3/3)}+o(1)
       \le c_0+o(1),\qquad c_0=6^{-1/3}.
\end{gathered}
\]
Integration on the two families of lines gives,
with $U=e^{c_0 D}$,
\begin{equation}\label{e:one-currents}
       2-U-o(1)\le f,g\le U+o(1),\qquad
        F\le\frac{U^2-1}{4c_0}+o(1)<0.84 .
\end{equation}
Use the upper bound first and then integrate
again for the lower one. For $F$ integrate
in $r$ from the graph, where $F=o(1)$ by
the lapse formula and the entering estimates.

The fitted lapse formula gives
\begin{equation}\label{e:one-rates}
 \begin{aligned}
       h^2\log N_s&=-F+o(1),\\
       h^2(\kappa-\alpha_3)&=q r_x f^2+o(1),\qquad
       h^2(\kappa+\alpha_3)=q l_x g^2+o(1).
 \end{aligned}
\end{equation}
Indeed $\log N_s-u$ in the fit costs $O(1/h)$
with first derivatives since the two area rates
are bounded above and below here and the currents
cost $O(1/h)$. Apply $\partial_s\pm q\partial_x$
and use \eqref{e:affine-entry} for the
initial normalization.

\smallskip\noindent\emph{The energy before the wave.}
Along this part of the ray we claim
\[
                        h^2\log(H_s/N_s)=o(1).
\]
The lower bound is \eqref{e:ray-universal}.
If this quantity exceeds a fixed $\delta>0$
anywhere, it stays above $\delta/2$ up to small
fixed $T>0$ in the wave. In fact throughout this
longer interval the transverse momentum in
physical units costs at most $\exp(o(h^{-2}))$.
Use \eqref{e:all-coarse} and transport the short
rows divided by $N_s$ along a normal back to
entry. Their temporal equation at fixed normal
labels has coefficient $-H$ of
\eqref{e:angular-relative}, of size $O(1/h)$
up to this time by the estimates for
\eqref{e:ray-universal}. The duration is
$O(\log(1/h))$. Thus while the lower bound holds,
$1-z^2\le e^{-\delta/(2h^2)}$. Now
\[
            (\log H_s)'=-\kappa(1-z^2)+O(1/h)
\]
with $\kappa$ polynomially bounded, whereas
the total positive variation of $\log N_s$ is
$o(h^{-2})$ by the proof of \eqref{e:ideal-affine}
up to this time. This proves persistence and
gives $h^2\log H_s\ge-0.84+o(1)$ at small fixed
$T$ by \eqref{e:one-rates}. But there
$N_s\asymp\lambda_h$ and $H_s/N_s\lesssim
\mathcal E_{j+1}\le\bar h^{-1+o(1)}$ by
Proposition~\ref{p:one-flag}. This gives
$h^2\log H_s\le-2\mathscr A/3+o(1)$, a
contradiction.

Now $|z|$ stays bounded away from one up to
$D_0=\log(5/3)/c_0<19/20$. Indeed
\[
 \begin{aligned}
       \dot z&=(1-z^2)(\kappa z-\alpha_3)+O(1/h),\\
       \frac{\dd}{\dd s}\log(H_s/N_s)
                       &=z(\kappa z-\alpha_3)+O(1/h)
 \end{aligned}
\]
by the frame equation. The skew part of the
transverse connection drops out in the first
line and the shear and symmetric spatial
current cost $O(1/h)$ as above. Both
$h^2(\kappa\pm\alpha_3)$ are bounded above and
below by positive constants by
\eqref{e:one-currents} and \eqref{e:one-rates}.
Consequently once $|z|\ge1-\epsilon$ for
sufficiently small fixed $\epsilon>0$ the
inequality persists to $D=19/20$ and the second
rate is at least $c/h^2$. From $D_0$ this takes
at least a fixed positive time since $\dot D$
is bounded, contradicting the energy estimate.

\smallskip\noindent\emph{Balance of the two currents.}
Put $\psi=\operatorname{arctanh}z$. Up to
$D_0$ we have
\[
       f^2\dot r+g^2\dot l=2h^2\dot\psi+o(1)
                 \le U^2\dot r+(2-U)^2\dot l+o(1)
\]
by \eqref{e:one-rates} and the signs of the
velocities up to $o(1)$. Substitute
$\dot l=\dot r-\dot D$ on the right and divide
by $U^2+(2-U)^2$. The integral of the term
with $\dot\psi$ after division is $O(h^2)$ by
parts since $\psi$ is bounded. We obtain
\[
 \begin{aligned}
   b_0-x_i&\ge \int_0^{D_0}
        \frac{(2-U)^2}{U^2+(2-U)^2}\,\dd D+o(1)\\
     &=\frac1{c_0}\left(
        \log\frac53-\frac14\log\frac{13}9
                         -\frac12\arctan\frac23\right)+o(1)
       >0.2269 .
 \end{aligned}
\]
On the other hand $a^2\mathscr A=2$ by
duplication in \eqref{e:action-constant},
and $1.348<\mathscr A<1.349$. These bounds
follow for instance by expanding $(1-x)^{-2/3}$
in the beta integral on $[0,1/2]$, doubling
by symmetry and keeping eleven terms with
the tail bounded by twice the next term.
Thus $b_0-a<0.225$, contradicting the assumption.
The statements on the two directions now follow
from \eqref{e:one-flag} since $B_{j-1}^*=h^{o(1)}$
by the uniform height bounds and \eqref{e:central-scale}.
\end{proof}

\subsection{Uniqueness on the exceptional line}

The second momentum in \eqref{e:one-flag}
can cross zero as the entering position varies.
A small sine of the shear phase is necessary
for this cancellation. It forces the next sine
away from zero, allowing us to estimate the variation over
two successive returns. The estimate within a
return rests on a curvature bound in two dimensions.

\begin{theorem}\label{t:one-unique}
For sufficiently small losses in the comparisons
and every path of Theorem~\ref{t:ideal-past},
the normalized momentum map following
Theorem~\ref{t:all-rays} is a homeomorphism
onto the closed hemisphere.
\end{theorem}

\begin{proof}
It remains to prove uniqueness for two geodesics
with the same $b\ne0$ in $V_1$ and the same mass.
We first give the two dimensional calculation.

\smallskip\noindent\emph{A variation in the base.}
In time $s$ let $X=q\partial_x$ and take the
metric $M^2(-\dd s^2+q^{-2}\dd x^2)$ with
\[
 c=-\partial_s\log q,\quad
 \kappa_M=-\partial_s\log M,\quad
 \alpha_M=X\log M,\qquad \lambda=\kappa_M-c .
\]
With rapidity $\psi$, $z=\tanh\psi$ and
$\omega=\sech\psi$, the timelike equations and
their variations are
\begin{equation}\label{e:one-system}
 \begin{aligned}
     \dot x&=qz,& \dot\psi&=\lambda z-\alpha_M,\\
     U&=\delta x/(q\omega),&
                J&=\delta\psi-\lambda\omega U,\\
     \dot U&=(\kappa_M-\alpha_M z)U+\omega J,&
               \dot J&=-K\omega U,\\
     K&=\partial_s\lambda+X\alpha_M+c\lambda .
 \end{aligned}
\end{equation}
The last line defines the curvature coefficient.
These formulas follow by differentiation, as
in \eqref{e:all-base}. For a change of oriented
orthogonal coordinates $MU$ and $J$ are invariant.
Indeed $MU$ is the signed normal separation and
$J$ the covariant change in the direction of
the unit tangent. The boost connection in this
frame is $\alpha_M\dd s-\lambda\,\dd x/q$.
Both expressions annihilate a change in the
variation by a tangential displacement along
the geodesic.

For an exact Gowdy metric fix a nonzero pair
of fibre momenta. Its geodesic projects onto a
timelike geodesic of the base metric multiplied
by $\mu^2$ plus the squared fibre norm of this
pair, by the Hamiltonian formula. In area time
$\tau$ we have $q=t_a$ and $c=1$. Choose a
constant oriented orthonormal change of fibre
coordinates to write the pair as $(0,p_*)$.
With $(P,Q)$ the physical map in these coordinates,
\[
      M=t_a e^\ell\sqrt{\mu^2+p_*^2 e^P/t_a}.
\]
For every $z$ we claim the sharp bound
\begin{equation}\label{e:one-jacobi}
            \omega|K+1|\le \kappa_M-\alpha_M z .
\end{equation}
Write $V=(P_\tau,e^P Q_\tau)$,
$R=t_a(P_\xi,e^P Q_\xi)$,
$B=(p_*^2 e^P/t_a)/(\mu^2+p_*^2 e^P/t_a)$,
$D=(1-B)(3+B)$, and $a_\pm=V-B e_1\pm R$.
Then
\[
 \begin{aligned}
     4(\kappa_M\mp\alpha_M)&=D+|a_\pm|^2,\\
     4(K+1)&=D+a_+\cdot a_-
         -2B a_{+,2}a_{-,2}\\
       &\quad-2B(1-B)(a_{+,1}+1+B)(a_{-,1}+1+B).
 \end{aligned}
\]
For the first identity use
$4\ell_\tau=1-|V|^2-|R|^2$ and
$2t_a\ell_\xi=-V\cdot R$ as follows by the
Ernst transformation. For the second apply
$-\partial_\tau^2-\partial_\tau+t_a^2\partial_\xi^2$
to $\log M$ and subtract one to obtain $K$.
The part from $t_a e^\ell$ including this
subtraction is $(|V|^2-|R|^2-1)/4$ by the
current equations. Use
$P_{\tau\tau}-t_a^2P_{\xi\xi}=V_2^2-R_2^2$
for the remaining factor.

The expression for $4(K+1)$ pairs the vectors
$(\sqrt D,a_\pm)$ by a symmetric matrix of
norm one. Its last entry is $1-2B$ and on
the other two coordinates the matrix is $I$
minus the rank one form
$2B(1-B)((1+B)/\sqrt D,1)^{\otimes2}$ whose
trace is $8B/(3+B)\le2$.
For $B=1$ take the limit. Hence
$|K+1|^2\le\kappa_M^2-\alpha_M^2$, which gives
\eqref{e:one-jacobi}. In particular in backwards
area time
\begin{equation}\label{e:one-growth}
       \frac{\dd}{\dd(-\tau)}(|U|+|J|)
                    \le\omega(|U|+|J|).
\end{equation}

\smallskip\noindent\emph{Two rays on a tail.}
Return to the actual geodesics. Put
$R_j=|r_{\zeta,j}|$ in the proof of
Theorem~\ref{t:all-rays} and use $\pi/R_j$
within each step. Put $L=\log(1/h)$.
At entry write
\[
   \Gamma_j=\mathcal P_{2,j}/\mathcal P_{1,j},
           \qquad G_j=(|\sin\varphi_j|+\sqrt{h_j})/h_j .
\]
Use $u$ for the three frame velocities together
with $\mu N/H$.
For brackets denoting differences, let $D_*$ be
the supremum on a sufficiently late tail of
\[
 \begin{split}
 & |[w_j]|+|[u_{3,j}]|+
       |[\Gamma_j]|/G_j+
       |[\pi_{j,\zeta}/R_j]|\\
 &\qquad + h_j^8\sup_{\text{step}}
       \big(|[w]|+|[u]|+|[\pi/R_j]|\big).
 \end{split}
\]
Use the entering labels and moving axes up to
$s_*$ and the entering labels and Fermi axes
of \eqref{e:return-flat-gap} afterwards.
This number is finite. In fact $|\pi|\asymp R_j$
throughout by \eqref{e:all-coarse} and
Theorem~\ref{t:all-rays}, and $|\Gamma_j|\lesssim G_j$
by \eqref{e:one-flag}. The first momentum has
common sign by the limiting transverse quotient.
We shall use two implications. Suppressing the
index and denoting the successor by a bar, we have
\begin{equation}\label{e:one-large}
 \begin{aligned}
    |\sin\varphi|\ge h^{1/3}
          &\ \Longrightarrow\
      |\Gamma|\asymp G\ \text{with common sign},\\
    |\sin\varphi|<h^{1/3}
          &\ \Longrightarrow\
      |\sin\bar\varphi|\gtrsim1.
 \end{aligned}
\end{equation}
Use Proposition~\ref{p:one-position} for the
first and \eqref{e:height-phase-map} for the
second, since $\Re p_2\to0$ by
\eqref{e:axis-slope-gain} and
$|d_h|$ is bounded away from zero by
Proposition~\ref{p:central-angle} for the fixed
amplitude interval.

First we show that at entry
\begin{equation}\label{e:one-canonical}
       |[\pi_{j,\zeta}/R_j]|+
       |[\log|\mathcal P_{1,j}|]|\lesssim h^{1/4} D_* .
\end{equation}
The rows \eqref{e:return-entry} and \eqref{e:return-rows}
give
\[
 \begin{aligned}
   |[\pi_{j,x}]|/R_j&\lesssim h^5 D_*,
     & |[\pi_{j,\eta}]|/R_j&\lesssim h^{3/4} D_*,\\
    [\log|\mathcal P_1|]&=[\log|\pi_{j,\zeta}|]
                                         +O(h^{1/2} D_*).
 \end{aligned}
\]
Indeed solve the first row for $\mathcal P_1$
and substitute $\mathcal P_2=\Gamma\mathcal P_1$,
$\mathcal E^2=(\mu^2+(1+\Gamma^2)\mathcal P_1^2)/(1-u_3^2)$
in the other two rows. There the
factors on the physical momenta divided by
$|\mathcal P_1|$ are respectively
$O(h^{3-2\rho_*})$ and $O(h^{59})$ by the row
bounds. Use $G\lesssim h^{-1}$ and absorb the
small multiples of $|[\pi_j]|/R_j$. The first
derivatives of the entering log lapse are
$O(h^{1/2})$ by the proof of \eqref{e:stretch-entry}.

As in \eqref{e:one-shear} use fixed labels
straightened at $\theta$, writing
$(p_x,r)$ for the components of $\pi/R_j$
in them. By the chart estimates in the proof
of \eqref{e:all-difference}, at the last section
\[
 \begin{aligned}
    |[p_x^f]|&\lesssim e^{-c_1\Pi}D_* ,\\
    |[r^f]|&\lesssim |[\pi_{j+1,\zeta}/R_{j+1}]|
                                    +\bar h^{1/4}D_* .
 \end{aligned}
\]
For the first bound use
$\partial_{\xi_\infty}\in\operatorname{span}(Z,E_1)$
at the centre. Indeed after undoing the powers
of $\bar h$ the first two contractions of the
covector difference cost $O(\bar h^{3/4}D_*)$
apart from the chart error
$O(\bar h^{1/3}D_*)$. Costs polynomial in $1/h$
are harmless. For $p_x^f$ include the change
from straightening at $s_*$ to straightening
at $\theta$, exponentially small by
\eqref{e:long-tilt}, and take some $c_1>0$.

In these fixed labels subtraction gives
\begin{equation}\label{e:one-drift}
        \sup\big(|[p_x]|+|[r]-[r^f]|\big)
                                  \lesssim h^{35}D_*.
\end{equation}
In detail, the short rows, the tilt and the
mass term with two derivatives cost $O(h^{50})$
in integrated norm as in \eqref{e:one-shear},
using $\mu N_0/R_j\le h^{61}$ for positive
mass by \eqref{e:stretch-transfer}. Thus their
contribution costs $O(h^{42}D_*)$. The long
row term is $-u_3\partial q\,p_x$ with
$p_x=O(h^{50})$, and the integral of its
coefficient and first spatial derivatives is
bounded. Apply scalar comparison first for
$[p_x]$. On the last interval use
\eqref{e:central-beam-final} for all rows.
To compare coefficients at distinct positions
one can join them as in Section~\ref{s:central-beam}.
On the shrinking intervals beyond $s_0$ for
separations larger than the margin use instead
the individual exponential bounds, including
$|p_x|\le e^{-c/h^2}$ there from backwards
integration. The margin losses can be made
smaller than this exponent.

Return to the entering labels at both ends.
The two position differences there cost at
most $C D_*$, so this last change in
\eqref{e:one-drift} costs $O(h^4 D_*)$.
Using the $E_2$ column of the chart and
\eqref{e:central-curve-columns}, we find
\[
     [\pi_{j,\zeta}/r_{\zeta,j}]
          =[\pi_{j+1,\zeta}/r_{\zeta,j+1}]+O(h^{1/3}D_*).
\]
Here the other two components of $E_2$ cost
$O(h^{1/2-\rho_*})$. Both quotients have the
same limit on the two rays. Summation proves
\eqref{e:one-canonical}. In particular
$|[r^f]|\lesssim\bar h^{1/4}D_*$.

\smallskip\noindent\emph{Interpolation on the successor.}
Consider a step where one of the following
bounds holds at the next entry,
\begin{equation}\label{e:one-input}
 \begin{aligned}
    \text{(i)}\quad&|\sin\bar\varphi|\ge\bar h^{1/3},\\
    \text{(ii)}\quad&|[\bar\Gamma]|+|[\bar u_3]|
                              \le\bar h^{1/4} D_* .
 \end{aligned}
\end{equation}
We will obtain the second bound by applying
the result for (i) one step later.
Join the data on the successor by a line in
\[
        (w,\log|\mathcal P_1|,\Gamma,u_3)
\]
with the sign of $\mathcal P_1$ and the mass
fixed. These data
continue backwards by \eqref{e:continuous-past}.
Use $\delta$ for the derivative with respect
to the interpolation parameter in $[0,1]$.
At the last section of the old step we still
have
\[
 \begin{gathered}
   |p_x^f|+|\delta p_x^f|/D_*
           +|\delta r^f|/D_*\lesssim e^{-c_1\Pi},
                   \qquad |r^f|\asymp1,\\
   |\delta w_f|\lesssim\bar h^{1/2} D_* ,\qquad
   |\delta(\pi^f/R_j)|\lesssim\bar h^{1/5}D_* .
 \end{gathered}
\]
We can assume $D_*>0$. These bounds follow by
the same row calculation, decreasing $c_1$
if needed, with
$|\delta\log|\mathcal P_1||\lesssim\bar h^{1/4}D_*$
from \eqref{e:one-canonical}. The first
derivative of the chart error is used here.
In particular the individual estimates on
momenta and positions in the proof of
\eqref{e:one-shear} apply up to entry to every
intermediate geodesic.

In the scaled labels of \eqref{e:return-flat-gap}
the position variation at $v_f=20\Pi$ costs
$O(\bar h^{1/3}D_*)$. In (i) we have
$u=\sigma e_\xi+O(\bar h^{2/5})$ there, with
$\sigma$ the sign of the succeeding $\mathcal P_2$,
and $|\delta u|+|\delta\log(H/N)|\lesssim D_*$.
Indeed $|\bar\Gamma|\asymp\bar G$ with common
sign by \eqref{e:one-large}.
In (ii) we have $|u_B|\lesssim\bar h+\chi$ and
$|\delta u|+|\delta\log(H/N)|\lesssim\bar h^{1/4}D_*$
even when $\bar\Gamma$ vanishes. Use the
interpolation variables and the terminal
rotation in Proposition~\ref{p:return-plane}.
The latter fixes $e_\xi$ up to exponentially
small errors of order $e^{-(1-C\nu)\Pi}$, and
its variation costs $O(e^{C\nu\Pi}|\delta w_f|)$.

In either case on the entire interval
\begin{equation}\label{e:one-final}
 \begin{aligned}
     |\delta u|+|\delta\log(H/N)|&\lesssim
            \begin{cases}
                  D_* &\text{in (i)},\\
                  \bar h^{1/4}D_* &\text{in (ii)},
            \end{cases}\\
       |\delta w|+|\delta(\pi/R_j)|&\lesssim\bar h^{1/8}D_* ,
 \end{aligned}
\end{equation}
where the last two variations use the unscaled labels.
Indeed the direction equation in these Fermi
axes differs from
$u'=u_B e_B-u_B^2 u$ by $O(\chi)$ through
one derivative in scaled labels and direction.
Its value at $\sigma e_\xi$ is
$O(e^{-(1-C\nu)\Pi})$ since it vanishes on that
direction in the reference solution. Apply
\eqref{e:return-flat} and \eqref{e:return-flat-gap},
including the mass component by the energy
equation. Backwards $u_B$ is damped and stays
$O(\chi)$, and in (i) integration about
$\sigma e_\xi$ gives $|u-\sigma e_\xi|\lesssim
\bar h^{1/3}$. The differentiated equations
cost at most $O(\chi)$ in the growth rate,
apart from the $O(e^{-v})$ direction coefficient
in the position equation. Use also
$(\log(H/N))'=u_B^2+O(\chi)$. Thus
$|\delta u_\xi|\lesssim\bar h^{1/4}D_*$,
using the unit norm in (i). The scaled position
variation then costs $O(\bar h^{1/4}D_*)$ by
integration as the only reference row is in
direction $\xi$.
In \eqref{e:central-beam-final} too the first
term applies only to this row. Thus in the
covector equation the integral of the term
with $\delta u$ is $O(\bar h^{1/4}D_*)$,
giving \eqref{e:one-final}.

\smallskip\noindent\emph{Reduction of the equations.}
Until entry use the straightening at the current
time in \eqref{e:angular-relative}, now writing
$(p_x,r)$ in those labels. We give the error
bounds for applying \eqref{e:one-system}. Divide
lengths by $N_0$, and use mass $m=\mu N_0/R_j$.
With $W,a^0,b$ from \eqref{e:angular-drift}
(the letter $b$ now denotes the drift), the
Hamiltonian in these units is
\[
     b\cdot r+
      \sqrt{q^2p_x^2+N^2\big(m^2+|W(r+a^0p_x)|^2\big)} .
\]
The following formulas apply in either $s$ or
$t$ units. Complete the square by setting
\[
 \begin{gathered}
      Q^2=q^2+N^2|Wa^0|^2,\qquad
      \beta=(N/Q)^2\langle Wr,Wa^0\rangle,\\
      M^2=N^2(m^2+|Wr|^2)-Q^2\beta^2,\qquad
      p=p_x+\beta=(M/Q)\sinh\psi .
 \end{gathered}
\]
In \eqref{e:one-system} replace $q$ by $Q$,
taking partial derivatives at fixed $y,r$.
Then $\dot x=Qz$ exactly and the error in
$\dot\psi$ is
\begin{equation}\label{e:one-error}
 \frac{Q\omega}{M}
     \big(\partial_t\beta-\partial_x b\cdot r+
                          \partial_{y,r}\beta\cdot(\dot y,\dot r)\big)
       +z\,\partial_{y,r}\log(Q/M)\cdot(\dot y,\dot r)
\end{equation}
with $\partial_s$ in $s$ units. Indeed the two
terms in $\partial_x\beta$ cancel. Also
\[
 \begin{aligned}
      \dot y&=b+\omega\partial_r M+Qz\partial_r\beta ,\\
      \dot r&=-(\partial_y b)^t r-\omega\partial_y M
                          -zp\,\partial_y Q-Qz\partial_y\beta .
 \end{aligned}
\]

Fix a sufficiently small $0<s_+<\theta/4$,
so that the exponential remainders in
\eqref{e:angular-early} and after $\theta$
in the proof of \eqref{e:one-shear} are
$O(e^{-4s_+/h^2})$. We shall switch between
clocks on a section $s_e\in[s_+/2,s_+]$.
On $s_+/2\le s\le s_*$ the error
\eqref{e:one-error} and $(\dot y,\dot r)$ are
$O(e^{-\nu_0\Pi})$ through one derivative in
$(x,y,r,\psi)$ for some fixed $\nu_0>0$.
The factors
\begin{equation}\label{e:one-variation-cost}
         q^{\pm1},\quad W^{\pm1},\quad
        |\partial\log N|,\quad M/N,\quad N/M
\end{equation}
and their derivatives through order two cost
at most $e^{\gamma\Pi}$ for $\gamma$ arbitrarily
small compared with $\nu_0$, on decreasing the losses.
Here $s_+$ and $\nu_0$ can be chosen as small
fixed multiples of $\theta$. The early derivative
cost in the exponent is $C\gamma'\theta h^{-2}$
with $\gamma'$ small before $\theta$, and
the subsequent losses can be taken small after
$\theta$.
Indeed use the proof of \eqref{e:angular-early}
including its bounds on $E,E^{-1}$ and the
polynomial inverse of $L$. Here and below
$|r|\asymp1$. Also $N,|p_x|$ are exponentially
small by the lapse bound and the backwards
integration in \eqref{e:one-shear}. The change
to current labels preserves these bounds by
\eqref{e:angular-drift}. Therefore
$M/(Q\omega)=\sqrt{p^2+(M/Q)^2}$ is exponentially
small, which controls $p$ also after differentiation.
The correction $\beta$ has a factor $N^2$.
In $\partial_x b$ use the first line of
\eqref{e:angular-drift} to cancel the division
by $N$, retaining the exponential bound for the
mixed velocity. These observations give the
stated errors. They hold also with one time
derivative, using the frame equations for the
fields, \eqref{e:angular-relative} for $W$ and
\eqref{e:angular-drift} for $b,a^0$.

Up to $s=2s_+$ use $t$ units. In this range
the corresponding bounds for the error and
$(\dot y,\dot r)$ are
\begin{equation}\label{e:one-variation-early}
                C h^{20}e^{-t/10},\qquad
                C h^{30}e^{-t/10}
\end{equation}
respectively through one derivative.
Here are details of the powers. Allow $C e^{\gamma' t}$
with arbitrarily small $\gamma'$ on each of
a fixed number of factors as in the proof of
\eqref{e:angular-early}. Through two derivatives
$W$ costs $h^{57}$ and its least singular value
is at least $c h^{63}e^{-\gamma't}$ by that
comparison. Thus the first and second derivatives
of $\log(M/N)$ cost $h^{-7}$ and $h^{-14}$.
We have $q\asymp h^2$, $|\partial\log q|\lesssim1$
and $N\lesssim e^{-3t/4}$. Through two derivatives
$\beta$ costs $h^{110}N^2$. The mixed velocity
costs $h^{50}e^{-t/2}$, and the drift
$h^{98}e^{-t/5}$, by \eqref{e:angular-early}
and the proof of Proposition~\ref{p:central-transport}.
Integrating backwards as in \eqref{e:one-shear}
gives $|p_x|\lesssim h^{50}e^{-t/2}$.
Thus $M/(Q\omega)$ has this same bound. Insert
in the displayed equations, again using
$q\partial_x b=2v^t N W$ with $v$ the mixed
velocity. This proves \eqref{e:one-variation-early}.

We now choose $s_e$ on each intermediate curve
so that $c\pm d\gtrsim1$ there in $s$ units.
First up to $s=2s_+$ we have
\[
                1/\omega\lesssim h^{-5}e^{C\gamma't}.
\]
To see this integrate the $p_x$ equation
backwards from $\theta h^{-2}$, where $p_x$
is exponentially small. In this integration
the long row costs $|\partial_x q|\,|p_x|$
with bounded integral of the coefficient.
All other terms cost at most
$Ch^{57}N e^{C\gamma't}$ by
\eqref{e:angular-relative} and the bounds
in the proof of \eqref{e:angular-early}.
In particular $\partial_x b$ has a factor
$N$. Since $(\log N)'\le-1/2$, the resulting
bound on $|p_x|$ is of this same size up to
$2s_+$, absorbing the terminal term by the
choice of $s_+$. Now use $Q\asymp h^2$
and the lower bound on $M/N$.
Thus $|\psi|\le1$ on $[0,s_+]$. Indeed
$\lambda\ge3/4$ and $|\alpha_M|\le1/4$
in $t$ units by \eqref{e:slab-long}, since
the rates of $\log(M/N)$ cost $O(h)$ by
\eqref{e:angular-relative}. The skew part drops
out of the norm. Starting at $2s_+$, backwards
integration of the $\psi$ equation gives the
claim for sufficiently small $\gamma'$.
Consequently the physical longitudinal speed
has modulus at most $4/5$ on $[s_+/2,s_+]$.
The two characteristic feet in the central fit
therefore move monotonically with speeds bounded
below by a positive constant, by the argument
of Proposition~\ref{p:one-position}. Choose
$s_e$ with both feet a fixed distance from zero.
Use \eqref{e:slab-null} and the initial
$c\pm d\asymp x^2+h$ in $s$ units to get
the desired bounds. At this and every later
change of variables we differentiate at fixed
time on each curve. The times at which the
estimates are joined need no differentiation.

\smallskip\noindent\emph{Backwards from the wave.}
We next prove the bound
\begin{equation}\label{e:one-long}
     |U|+|J|\lesssim h^{-1}L D_*
                   \qquad\text{at }s_e ,
\end{equation}
using harmonic variables in \eqref{e:one-system}.
In the argument on $[s_e,s_*]$ take provisionally
$|\delta\psi|+|\delta x|/Q\le e^{\nu_0\Pi/8}D_*$.
Then $|\delta y|+|\delta r|\le e^{-\nu_0\Pi/2}D_*$
by the preceding estimates and \eqref{e:one-final},
decreasing $\nu_0$ first.
Put $D'=D_*$ in (i) and
$D'=e^{-\nu_0\Pi/5}D_*$ in (ii).
At $s_*$,
\[
          |\delta x|/Q\lesssim e^{-\nu_0\Pi/2}D_*,
                 \qquad |\delta\psi|\lesssim D'.
\]
Indeed $1/\omega$ is the physical energy divided
by $R_j M/(N_0 N)$. By \eqref{e:one-variation-cost}
the logarithmic variation of this divisor is
$O(e^{-\nu_0\Pi/3}D_*)$. Alternatively to
differentiate through $\psi=0$, use
\[
       z=(Q/q)u_\xi+ Q\beta\omega/M ,
\]
where $u_\xi$ is the longitudinal velocity
at $s_*$, and use \eqref{e:one-final}.
Differentiate the energy for $|z|\ge1/2$
and this identity for $|z|<1/2$. In (i)
$\omega\le e^{-\nu_0\Pi/2}$ at $s_*$, since
the energy there is comparable to the next
entering one by \eqref{e:one-final} and its
proof, hence at least $\bar h^{-1/2+o(1)}$
by \eqref{e:one-large}.

Choose $0<\epsilon_1\ll\nu_0$ and $\gamma\ll\epsilon_1$.
Go back to the first section with
$\omega\ge e^{-\epsilon_1\Pi}$, possibly $s_*$
itself. Such a section exists by $|\psi(s_e)|\le1$.
Until then $W_1=\delta x/Q$ satisfies
\[
 \begin{aligned}
   W_1'&=(c+O(e^{-\nu_0\Pi/2}))W_1+\omega^2\delta\psi
                              +O(e^{-\nu_0\Pi/3}D_*),\\
   |(\delta\psi)'|&\lesssim
       e^{C\gamma\Pi}(|W_1|+\omega^2|\delta\psi|)
                                        +e^{-\nu_0\Pi/3}D_* .
 \end{aligned}
\]
Here $c$ is the nonnegative fitted area rate,
using \eqref{e:angular-early} and its proof
for the difference. Thus $|\delta\psi|\lesssim D'$
and $|W_1|\le e^{-3\epsilon_1\Pi/2}D'$
by integration and absorption.

At the indicated section
$|U|+|J|\lesssim D'$ by the definitions
in \eqref{e:one-system}. In (i) this section
has $s=O(L)$. Indeed from $s_*$ back to
small fixed $T$ we have $|\dot\psi|\le C$
by the rate and current bounds in
Proposition~\ref{p:one-flag}, using
\eqref{e:angular-relative} again for the
rates of $\log(M/N)$. This part has duration
at most $C\epsilon\Pi$, where we take
$\epsilon$ of Section~\ref{s:long-cone}
small compared with $\epsilon_1$.
Thus in (i) it precedes the crossing in the
backwards integration. In (ii) the crossing
can occur anywhere on this part.

From the indicated section back to $s_e$ we
have $1/\omega\le e^{2\epsilon_1\Pi}$.
Use the same rate bound on the part at small
$T$. On the remaining interval of length
$O(L)$, $\dd|\psi|/\dd s\ge-C/h$ whenever
$\omega\le e^{-\epsilon_1\Pi}$ since
$\lambda-|\alpha_M|\ge-C/h$ by the constraints
in the proof of \eqref{e:ray-universal} and the
$O(1/h)$ physical current bounds.
At this point we may use the central Gowdy fit
with fixed transverse momentum. In the coframe
of \eqref{e:angular-relative} its effective
lapse is
\[
              M_{\rm g}=N_{\rm g}
                 \sqrt{m^2+|E^{-t}L r|^2}
\]
where $L$ in this formula denotes the matrix
of the parameter frame. Freeze $y$ at $y_*$
and $r$ at its terminal value on one of the
rays. Both changes are exponentially small
including their variations, by the equations
for $y,r$ and \eqref{e:one-final}.

Thus the equations for $x,\psi$ and their
variations differ from the frozen equations
by exponentially small errors, with factor
$D_*$ for variations. Use \eqref{e:angular-early}
through two derivatives, \eqref{e:one-error}
and \eqref{e:one-variation-cost}. On changing to area
time this precision persists, taking
$\epsilon_1/\nu_0$ sufficiently small. Indeed the
boost changes the velocity $z$ to
$(cz-d)/(c-dz)$, with $c,d$ of the fit,
and $\dot\tau=c-dz$ up to the errors. The
area Jacobian, the rate and their inverses
cost at most $e^{C\gamma\Pi}$ by the area estimates.
All other factors in differentiating the change
and \eqref{e:one-system} cost at most
$e^{C(\gamma+\epsilon_1)\Pi}$ apart from the
provisional variation bound. One can first
transform the state equations, dividing by $\dot\tau$, and then
differentiate them at fixed $\tau$. The
derivatives of the exponentially small errors
then cost at most the indicated factor, including
the inverse rate and the powers of $1/\omega$
in forming $U$ and $J$.

At the crossing use $M U$ and $J$ as in
\eqref{e:one-system}. The same transformation
holds with exponentially small errors since
only the equations of the state enter this
identity. Thus the area variables are
\[
        U_\tau=\sqrt{c^2-d^2}\,U,\qquad J_\tau=J
\]
up to these errors, by the lapse formula before
\eqref{e:angular-vectors}, since the fibre
factor is the same in both clocks.
The subscripts here indicate the clock.
In (i), $t_a\gtrsim h/L$ at the crossing.
Thus \eqref{e:one-growth} gives
$|U_\tau|+|J_\tau|\lesssim (L/h) D_*$
throughout. In (ii) the bound even stays
exponentially small times $D_*$ since the
area time cost $e^{O(1+\epsilon\Pi)}$ is
absorbed in $D'$ and the errors.
In returning to harmonic time
$\sqrt{c^2-d^2}\gtrsim h$ throughout by
\eqref{e:slab-null} and the lower bounds
beyond $s_0$. At $s_e$ the divisor is bounded
away from zero by construction.
These estimates prove \eqref{e:one-long} and
improve the provisional bound throughout,
justifying it by continuation.

\smallskip\noindent\emph{Damping on the entering interval.}
Use \eqref{e:one-system} in $t$ units, so $U$
acquires a factor $h^{-2}$ and $J$ is unchanged.
Now $\lambda-|\alpha_M|\ge1/2$ and
$|K|\lesssim h^2$. To check the last estimate,
for the original lapse use the calculation
of $K_1$ in \eqref{e:all-base}. The corrections
from $\beta$ in $M$ and from $Q-q$ are negligible
by the bounds for \eqref{e:one-variation-early}. Write
\[
      b_1=\log\sqrt{m^2+|Wr|^2},\qquad n=e^{-b_1}Wr .
\]
At fixed $r$, up to errors bounded as in
\eqref{e:one-variation-early}, $\partial_t b_1=-H(n,n)$,
$X b_1=-\mathsf S(n,n)$, by \eqref{e:angular-relative}.
The covariant derivatives $\partial_t n,\nabla_x n$
cost $O(h)$ by the same equations with
$\nabla_x=X+\mathsf Q_x$ on vectors. The change
in $K$ is therefore
\[
    -\partial_t^2 b_1+X^2 b_1-c\partial_t b_1
           =(\partial_t H-\nabla_x\mathsf S)(n,n)+O(h^2)
           =O(h^2)
\]
by \eqref{e:area-wave}. Here the errors from
the drift and one further differentiation are
absorbed by the same bounds on $W$ and its
inverse. The rate inequality follows from
\eqref{e:slab-long} since the changes in
$\kappa,\alpha_3$ are $O(h)$.

Take provisionally $|U|+|J|\le h^{-4}D_*$.
By \eqref{e:one-variation-early},
$|\delta y|+|\delta r|\lesssim h^{26}e^{-a_1 t}D_*$
for some $a_1>0$, taking it small enough to
include the terminal error at $s_e$. The last
two evolution equations in \eqref{e:one-system}
therefore hold with errors $O(h^5 e^{-a_1t/2}D_*)$.
Indeed the coefficients on $\delta y,\delta r$
involve first derivatives of $\log Q$ divided
by $\omega$, and first derivatives of
$\lambda,\alpha_M$, bounded by
$C h^{-14}e^{C\gamma't}$ in all.
The drift contribution to $\dot Q/Q$ is
controlled by \eqref{e:one-variation-early}. Take $\gamma'$
small compared with $a_1$.
In backwards time the growth rate of
$|J|+C_1 h^2|U|$ is at most $C_1 h^2$
apart from these errors, for $C_1$ sufficiently
large. This follows from $|K|\lesssim h^2$
and the damping of $U$ at rate at least $1/2$.
Hence with $B_*=h^{-1}L D_*$, integrating
again for $U$ yields
\[
       |J|\lesssim B_*,\qquad
       |U|\lesssim B_*\left(1+h^{-2}
                     e^{-(s_e h^{-2}-t)/2}\right).
\]
This improves the provisional bound.

In particular at entry $|\delta x|\lesssim h^2 B_*$.
We also have $|\delta u_3|\lesssim h^2 B_*$
there. Indeed $|\psi|\le1$ on $[0,50L]$
by the estimate used in selecting $s_e$.
Here $|X\lambda|+|X\alpha_M|\lesssim h^2$
by \eqref{e:slab-first} and the formulas for
$b_1,n$ above. Use $\mathsf Q_x=O(h)$ on this
logarithmic interval for the covariant derivatives.
Thus $\delta\psi$ satisfies the equation with
diagonal rate $\lambda\omega^2\ge1/5$ and
forcing of size $O(h^2B_*)$ by varying
$\dot\psi$ directly. Backwards integration
proves the bound, since $u_3$ differs from
$z$ only by the small corrections in the
completion of the square.

\smallskip\noindent\emph{Closing the estimate.}
For clarity the preceding variation bounds
give, on the entire step,
\[
             |\delta w|+|\delta u|
                     +|\delta(\pi/R_j)|\lesssim h^{-6}D_* .
\]
Use \eqref{e:one-final} on the last interval.
Elsewhere the changes of labels have bounded
derivatives and the variations of $p_x$ are
controlled by $M/(Q\omega)$ as above. The
direction in the transverse plane together with
the mass component uses $(Wr,m)$ divided by its
norm, multiplied by $\omega$ up to the small
corrections involving $\beta,a^0p_x$. Its $X$
derivative at fixed $r$ costs $C|\mathsf V|$
by \eqref{e:angular-relative}. This avoids
losses from the inverse transverse frame.
In $t$ units $|\mathsf V|\lesssim1$. From
$s_e$ to the crossing in case (i) the coefficients
$\lambda,\mathsf V$ cost at most $C h^{-2}(1+L)$
by \eqref{e:fixed-area-reference}, \eqref{e:slab-null}
and the bounds used for \eqref{e:ray-universal}.
Here $|U|+|J|\lesssim h^{-2}L D_*$ in harmonic
variables. In (ii) even $e^{C\gamma\Pi}$ on
the coefficients is absorbed by the exponential
bound for the variation. From the crossing to
$s_*$ use the exponentially small $W_1$ and
the bound for $\delta\psi$. The terms with
$\delta y,\delta r$ are absorbed by their
decay on all three intervals.

Finally the argument for \eqref{e:one-shear}
at entry gives
\[
   |[\Gamma]|\lesssim G|[x_i]|+h D_* .
\]
Indeed in the moving labels $|[\,(y,r)\,]|$
is $O(h^{26} D_*)$ there and $|[p_x]|$ at most
$C h^{30} D_*$ by the preceding calculations.
The ratio of the two rows of $L$ on $r$ costs
$O(h^{-4})$ to differentiate in $r$ by
\eqref{e:angular-input}. Thus we may hold
$y,r$ fixed at the first values for this
difference, by \eqref{e:angular-early}. The
remaining dependence on $x$ in triangular
axes has derivative $O(G)$ by the graph
calculation after \eqref{e:one-shear}, which
gives $|Q_i'|\lesssim G$, $|P_i'|\lesssim h^{1-\rho_*}$.
Undoing the rotation preserves this bound
since its derivative costs $O(h^{4-\rho_*})$.

Consequently on every step with either input
in \eqref{e:one-input} the entry satisfies
\[
          |[w_j]|+|[u_{3,j}]|+|[\Gamma_j]|/G_j
                             \lesssim h_j\log(1/h_j) D_* .
\]
If (i) fails at the successor, the second
implication of \eqref{e:one-large} there gives
(i) for the following step. Apply this last
estimate with $j+1$ in place of $j$. Since
$\bar G\lesssim\bar h^{-2/3}$ when (i) fails,
we obtain
\[
     |[\bar\Gamma]|+|[\bar u_3]|
        \lesssim\bar h^{1/3}\log(1/\bar h)D_*
        \le\bar h^{1/4}D_*
\]
on late tails, precisely (ii). Thus every
step is covered. Together with
\eqref{e:one-canonical} and the bounds within
the step, all terms in the defining supremum
for $D_*$ are $o(1)D_*$ uniformly on late tails.
This proves uniqueness. The assertion on the
topology follows by compactness as after
Theorem~\ref{t:all-rays}.
\end{proof}
\subsection{Variation of the transverse direction at entry}

Keep $x_c$ fixed and use the normalization of
Section~\ref{s:angular-transfer} for nearby profiles.
Of the two terms in the shear difference in
\eqref{e:one-shear}, only the one at entry
retains the incident phase in its leading
transverse derivative.

\begin{proposition}\label{p:shear-derivative}
At a selected central minimum let
$F(x,y)=e^{P_i}(Q_\infty-Q_i)$, where $P_i,Q_i$
are read on the entering graph at the label $(x,y)$
and $Q_\infty$ on the centre line $\xi=0$.
Uniformly for $|x|\le 9/5$, with $y=(\eta,\zeta)$
evaluated at $y_*$,
\begin{equation}\label{e:shear-derivative}
 \begin{aligned}
    \sqrt h\,\partial_y Q_\infty&=(2a,0)+o(1),\\
    \sqrt h\,\partial_y F&=(2a-2x\cos\varphi,0)+o(1),\\
    h\partial_x F&=-2x\sin\varphi-2\sqrt h\,\eta_*\cos\varphi
                                      +O(h^{1-\rho_*}).
 \end{aligned}
\end{equation}
Here $a$ is the constant of Proposition~\ref{p:launch-slope}
and $P_i=O(h^{1-\rho_*})$ through one derivative.
\end{proposition}

\begin{proof}
On the entering graph the triangularization in
\eqref{e:central-lax} gives the bound for $P_i$ and
\[
 h(Q_i)_x=2x\sin\varphi+2\sqrt h\,\eta\cos\varphi
                                  +O(h^{1-\rho_*})
\]
through one parameter derivative. Indeed the angle
estimate there holds also after differentiation of
its equation with zero initial value at $x_c$. Use
\eqref{e:return-entry} as in \eqref{e:one-shear}.
Since $x_c=O(h^{1/3})$ and $|Q_i|+|Q_\infty|\le C/h$,
only the first line of \eqref{e:shear-derivative}
remains.

Use $w$ of Section~\ref{s:central-variation},
$v=hw$, and the matrices $M,Y,I+E$ in the proof of
Proposition~\ref{p:launch-slope}, including the
exterior diagonal change. Write $\partial$ for
either parameter derivative, keeping $H$ fixed.
We prove that in $v$ units
\begin{equation}\label{e:shear-jump}
                \|\partial E\|_{5/4}\le C\sqrt h .
\end{equation}

First use the fixed graph of
\eqref{e:central-generator}. On both diameters
within $|w|\le2$, which includes the entire
real jump, the bound in $L^{5/4}(\dd w)$ is
$C h^{-1/4}$.
Indeed for the shifted derivative this follows
from \eqref{e:central-outer}--\eqref{e:central-outer-side}.
The middle transfer on the imaginary diameter
uses just $|x|\le\sqrt h$, with bounded integrated
variation by \eqref{e:central-current}. To remove
the shift, the graph and time derivatives in the
proof of that estimate give
\[
     |U_\xi|\le C/(hr^4),\qquad
     |R_\xi|\le C h^{1-\rho_*}/r^6,\qquad
                      r=|x|+\sqrt h .
\]
The kernel $1/d(z)$ is uniformly bounded in
$L^{5/4}$ on these bounded arcs for each $x$.
Thus the additional insertion in the generator,
integrated in $x$ after taking that norm, costs
at most
\[
 C h^{4/3}\int_{-2}^2
           \big(h^{-1}r^{-2}+h^{1-\rho_*}r^{-4}\big)\dd x
                                      \le C h^{-1/6}.
\]
Use the divided propagators of \eqref{e:central-gauss}
and the triangular jump as in \eqref{e:central-jump-norms}.
In $v$ units these arcs cost $O(h^{11/20})$.

On the imaginary diameter with $s=|\Im w|\ge2$
we claim
\[
  |\partial E|\le C\big(s^{-1/2}
                  +(L+h^{-1/6})/s+h^{5/6-\rho_*}\big),
                  \qquad L=\log(1/h).
\]
To see this, first differentiate the transport at
fixed labels, moving the graph. By compatibility
the correction to return to the fixed graph consists
of the two endpoint generators evaluated on
$(\partial\xi,\partial\tau)$ in labels, acting on
the transport at the respective ends. At
$x=\pm\sqrt h,\pm2$ these generators cost
$C(h^{-1/6}/s+h^{5/6-\rho_*})$ by
\eqref{e:central-generator}, since the displacements
are bounded by $C(h,h^{2-\rho_*})|x-x_c|$
componentwise. At $x_c$ the displacement vanishes.

For the moving graph \eqref{e:central-lax} holds
with its error bound through one label derivative,
using $|\partial z|\le C(h+h^{2-\rho_*}s)$.
Differentiating $1/d(z)$ in the principal term
costs $O(s^{-2}+h^{1-\rho_*}/s)$ after integration.
Up to $|x|=\min(2,\sqrt{hs})$ the remaining
variation of the principal term has integral
$O(s^{-1/2})$ and the generator has bounded
absolute integral. Beyond this point diagonalize
as in \eqref{e:central-gauss}. The angle and its
total variation are $O(s^{-1/2})$, also after
one parameter derivative, by the formula for
$D_1/D_3$. The diagonal variation from
$\partial A$ costs $C L/s$ since
$|\partial A|\le C/|x|$. Variation of constants
after scalar division gives the claim. On the
circle with $s=|w|=R_0/h$ the same endpoint bounds
and direct integration suffice. This proves
\eqref{e:shear-jump}.

Now $\|Y_\pm-I\|_{10}\le C\|E\|_{10}=o(1)$ in
$v$ units by the same Cauchy absorption, taking
$\eta_0$ sufficiently small. The inverses satisfy
the same bound by determinant one. The jump
difference of $(\partial Y)Y^{-1}$ is
$Y_-(\partial E)Y_+^{-1}$, so the Cauchy formula
as justified for \eqref{e:central-log} gives
\[
       h\partial M=-\frac1{2\pi i}\int\partial E\,\dd v
                                                +o(\sqrt h).
\]
For fixed $v\ne0$ the expansion \eqref{e:launch-outer}
and its lower entry counterpart in the proof of
\eqref{e:one-flag} hold through the derivative.
Indeed the generator in labels has leading part
$(x\sigma_3+\sqrt h\,\eta\sigma_1)/v$ with
$O_v(h^{1-\rho_*})$ remainder through that derivative,
and the endpoint correction is $o_v(\sqrt h)$.
Thus in the two boundary integrals for the
off-diagonal entries one replaces $\eta_*$ by
$\partial\eta$, with zero diagonal contribution
at this order. The passage to the limit at $v=0$
follows by uniform integrability from
\eqref{e:shear-jump}. We obtain
\[
  \sqrt h\,\partial M
      =a(\partial\eta)\begin{pmatrix}0&1\\-1&0\end{pmatrix}
                                                    +o(1).
\]
The leading matrix is invariant under the constant
rotation back to physical axes. With area normalized
at $x_c$, \eqref{e:central-Q} takes minus twice the
$21$ entry, proving \eqref{e:shear-derivative}.
\end{proof}
\subsection{Maximization throughout a Gowdy strip}
\label{s:gowdy-max}

The curvature inequality \eqref{e:one-jacobi} has
a global consequence for the limiting waves.
A ray remains maximizing across any number of
their oscillations. We first prove this for
arbitrary vacuum Gowdy metrics, without using
the particular form of the wave.

\begin{theorem}\label{t:gowdy-max}
In an exact vacuum Gowdy metric on an area
strip with the spatial variables unwrapped,
every causal geodesic segment is the unique
maximizing curve between its endpoints up to
parametrization. There are no conjugate points
on these segments. Here the base at each area
is an interval and the fibre coordinates take
values in $\RR^2$.

On all of $T>0$ in \eqref{e:wave-metric} every
causally related pair is consequently joined by
exactly one causal geodesic. The maximization
and absence of conjugate points hold also on fixed
compact rectangles in the charts of
Theorem~\ref{t:wave-geometry} for all sufficiently
late steps, with curves compared in the rectangle.
More precisely, write $\tau=-\log T$,
$w=(X,Y,Z)$ and use the metric in units
$\lambda_h$ for lengths and momenta. Normalize
the geodesic $w_r$ to have unit energy relative
to the normal at its start, and let $\mu$ be
its mass. For every causal curve $w$ with the
same endpoints,
\begin{equation}\label{e:gowdy-max}
      \mu\big(\ell(w_r)-\ell(w)\big)
              \ge c\int |\dot w-\dot w_r|^2\,\dd\tau ,
\end{equation}
where $c>0$ can be chosen uniformly on each
such rectangle. Here $\ell$ applied to a curve
is its proper time.

For any geodesic following $\omega$ as in
Theorem~\ref{t:ideal-past}, on each fixed compact
time interval of $T>0$ about its passage, the
maximization and uniqueness at late steps hold
in the full development.
\end{theorem}

\begin{proof}
\emph{A field of momenta.}
First work in any exact strip. Write the metric
in area coordinates as
\[
   e^{2\ell}(-q^2\dd\tau^2+\dd x^2)+
                   \dd y^t G\,\dd y,\qquad
   q=e^{-\tau},\qquad \det G=q^2 .
\]
Set $N=q e^\ell$. Along the reference geodesic
of mass $\mu$ let $p$ be the constant fibre
covector. Put
\[
      M=N\sqrt{\mu^2+p^t G^{-1}p},\qquad
      H(\tau,x,P,p)=\sqrt{q^2P^2+M^2}.
\]
Suppose first $M>0$. Use the notation of
\eqref{e:one-system}, with $X=q\partial_x$,
$c=1$. The bound \eqref{e:one-jacobi} applies
also when $p=0$ by taking $B=0$ in its proof.

Extend the rapidity of the reference on each
spatial interval by
\begin{equation}\label{e:gowdy-field}
        X\psi=\lambda-\cosh\psi,\qquad
        P=(M/q)\sinh\psi,\qquad
        H_c=H(\tau,x,P,p)=M\cosh\psi .
\end{equation}
In particular $(P,p)$ agrees with the geodesic
momentum along the reference. For
$D_0=\partial_\tau\psi+\alpha_M-\sinh\psi$
one has
\[
 \begin{aligned}
     \partial_\tau P+\partial_x H_c&=(H_c/q)D_0,\\
     (X+\sinh\psi)D_0
        &=K+1-\kappa_M\cosh\psi+\alpha_M\sinh\psi\le0 .
 \end{aligned}
\]
Indeed commute $\partial_\tau$ through $X$
and use \eqref{e:one-jacobi} with $z=\tanh\psi$.
By the geodesic equations $D_0=0$ on the
reference. Thus with the spatial gradient field
$\Pi=(P,p)$,
\begin{equation}\label{e:gowdy-sign}
    F=\partial_\tau\Pi+\partial_w H_c,\qquad
    (w-w_r)\cdot F(\tau,w)\le0,\qquad w=(x,y).
\end{equation}
The derivative of $H_c$ includes that of the
field. The last inequality follows by integrating
the first order inequality on either side of
$x_r$.

The field stays regular on every competing
curve. To see this, solve for
$\vartheta=\arctan\sinh\psi$ by
\[
        X\vartheta=\lambda\cos\vartheta-1 .
\]
This equation continues throughout the spatial
interval. The part $|\vartheta|<\pi/2$ is an
interval containing $x_r$, since at both levels
the spatial derivative is $-1/q$. At its right
end, if interior to the strip, we have
$\vartheta=-\pi/2$ and
\[
    \partial_\tau\vartheta+1
          =\lim D_0\cos\vartheta\le0 .
\]
Thus the end moves to the left at speed at
least $q$. At the left end
$\partial_\tau\vartheta-1\ge0$ and it moves
right at speed at least $q$. As $|\dot x|\le q$,
a causal curve ending on the reference remains
inside when followed backwards. This proves
regularity also between its position and the
reference on each slice.

For $M=0$ we have a longitudinal null geodesic.
Use its constant nonzero $P$, $p=0$ and $H_c=q|P|$,
so \eqref{e:gowdy-sign} holds with $F=0$.

\smallskip\noindent\emph{The length difference.}
For use also on the actual solutions allow a drift
$b$ and write
\[
   \dot w=b+D^t u,\qquad |u|\le1,\qquad
   H=b\cdot\pi+H_0,\qquad
   H_0=\sqrt{|D\pi|^2+\mu^2N^2}.
\]
Here $D$ consists of the optical rows. In the
preceding calculation $b=0$ and
$D=\diag(q,NG^{-1/2})$. Define
\[
   V=(u,\sqrt{1-|u|^2}),\qquad
   V_c=\frac{(D\Pi,\mu N)}{H_0(\tau,w,\Pi)},\qquad
   H_c=H(\tau,w,\Pi).
\]
Completing the square gives
\[
       H_c-\Pi\cdot\dot w-\mu N\sqrt{1-|u|^2}
                     =\tfrac12 H_0(\tau,w,\Pi)|V-V_c|^2 .
\]
On the reference the right side vanishes.
Put $d=w-w_r$ and $w_\theta=w_r+\theta d$.
Integrating the left side first in the variation
$\theta$ for the two terms $H_c-\Pi\cdot\dot w$,
using symmetry of the spatial derivative of
$\Pi$ and integration by parts, gives
\begin{equation}\label{e:gowdy-defect}
 \begin{aligned}
  \mu\big(\ell(w_r)-\ell(w)\big)
     &=\tfrac12\int H_0(\tau,w,\Pi)|V-V_c|^2\,\dd\tau\\
     &\quad-\int\!\int_0^1
                    d\cdot F(\tau,w_\theta)\,\dd\theta\,\dd\tau .
 \end{aligned}
\end{equation}
By \eqref{e:gowdy-sign} the second term too
is nonnegative. Equality forces the same
velocity field on the two curves and hence
agreement by uniqueness. In particular if
$\mu=0$ every competitor must coincide with
the null geodesic.
In \eqref{e:wave-metric} the positive constant
area slices are Cauchy. Indeed $|\dd X/\dd T|\le1$,
and on compact base rectangles the speeds in the
two other coordinates are bounded independently
of their positions. Thus the usual existence
of maximizers \cite[Theorem~4.123]{Minguzzi} gives
the assertion about all causally related pairs.

\smallskip\noindent\emph{Stability on compact sets.}
In \eqref{e:wave-metric} take $q=T$ and $x=X$.
On any compact rectangle of $T>0$ consider a
sequence of the actual rescaled metrics with
$h\to0$, reference segments and competing
curves. Pass to a subsequence with a limiting
wave in $C^2$, convergent end times and convergent
normalized initial data. The geodesic equations
give convergence of positions and momenta in
$C^1$, also on slightly extended time intervals
in a larger rectangle. Indeed $H_0$ is bounded
above and below by positive constants by the
initial normalization and the bounded logarithmic
energy rate. The competitors have bounded speeds
and subconverge uniformly to a causal curve with
the limiting endpoints, by convexity of the
closed velocity balls in each tangent space.
The interval may shrink to one time, in which
case the limit is a point.

Denote limiting objects by a superscript $*$.
The field $\Pi^*$ just constructed is smooth
on a neighbourhood of all the limiting joining
segments $w_\theta^*$. On the approximating
metrics take
\[
   \widetilde w=w-w_r+w_r^*,\qquad
   \Pi(\tau,w)=\Pi^*(\tau,\widetilde w)
                                      +\pi_r-\pi_r^* .
\]
This field is still a spatial gradient and agrees
with the actual momentum on the reference.
By the Hamilton equations $F(\tau,w_r)=0$, with
$F$ as in \eqref{e:gowdy-sign} for the actual
Hamiltonian. Also $F^*(\tau,w_r^*)=0$. Consequently
\[
    |F(\tau,w_\theta)-F^*(\tau,\widetilde w_\theta)|
                                    \le o(1)\,\theta|d|.
\]
Indeed the first spatial derivatives converge
uniformly here by the metric comparison. The
denominators $H_0(\tau,w,\Pi)$ are bounded away
from zero by the same property of the limiting
field on the compact set.
The second term of \eqref{e:gowdy-defect} is
therefore bounded below by $-o(1)\int|d|^2\,\dd\tau$.
The equation for $\dot w$ and Gronwall give
\[
    \int (|d|^2+|\dot d|^2)\,\dd\tau
                     \lesssim\int |V-V_c|^2\,\dd\tau
\]
because the velocity field given by $V_c$ has
bounded spatial derivative and $d$ starts at zero.
This proves \eqref{e:gowdy-max} by absorption,
with a uniform constant by the subsequence
argument.

\smallskip\noindent\emph{Jacobi fields.}
For completeness we exclude conjugate points
directly, including on the light cone. For a
Jacobi field zero at both ends in affine
parametrization the variation of the squared
mass vanishes, since the pairing with the tangent
is affine and zero at both ends. Thus its variations
$(Y,Q)$ of position and covector at fixed $\tau$
satisfy the linearized Hamilton equations at fixed
squared mass, with $Y=0$ at both ends. Set
$S=\partial_w\Pi$ on the reference and $R=Q-SY$.
Then
\[
 \begin{aligned}
    \dot Y&=(H_{\pi w}+H_{\pi\pi}S)Y+H_{\pi\pi}R,\\
    (Y\cdot R)'&=R^t H_{\pi\pi}R-Y^t(\partial_w F)Y .
 \end{aligned}
\]
The second identity follows by differentiating
$F$ in space and using $S=S^t$. In the strip
$\partial_w F\le0$ on the reference by
\eqref{e:gowdy-sign}. In the compact comparison
it is bounded above by $o(1)I$. Since $H_{\pi\pi}$
is positive semidefinite and bounded along the
segment, the first equation gives
\[
        \int |Y|^2\,\dd\tau\lesssim
                      \int R^t H_{\pi\pi}R\,\dd\tau .
\]
Integration of the second gives $H_{\pi\pi}R=0$
in both cases. Thus $Y=0$ and the original
Jacobi field is tangential, hence zero.

Finally for a geodesic following the path,
centre the charts as in Corollary~\ref{c:all-wave}.
The comparison of Theorem~\ref{t:wave-geometry}
applies since the parameter at $s_r$ is
exponentially close to the centre by
\eqref{e:causal-wave}. Every causal competitor
between two points in the stated time interval
continues to the successor along the geodesic.
Thus \eqref{e:causal-wave} applies throughout,
so $T$ is monotone and $X$ is bounded. Both
the geodesic and the competitors stay in a fixed
larger rectangle. Indeed the causal speeds in
$Y,Z$ with respect to $T$ are bounded on these
intervals in the limit independently of $Y,Z$,
and hence on any fixed larger rectangle for
late steps. Take its transverse size larger than
the resulting travel bound, including travel of
the geodesic from $T$ near one. This proves the
last assertion.
\end{proof}
\subsection{Dimension and multiplicity of launches}
\label{s:ray-size}

The asymptotic momentum gives differentiable
coordinates on each of the families just found.
The two incident families can be distinguished
even by the angle at which their geodesics enter
a late observation, measured in its orthonormal
frame.

\begin{theorem}\label{t:ray-size}
Let $\Sigma$ be a smooth spacelike Cauchy surface
and $P$ a terminal past of Theorem~\ref{t:ideal-past}.
With sufficiently small losses in the comparisons,
the map
\[
       (b,\mu)\longmapsto (p,v)\in\mathcal L_P(\Sigma),
                   \qquad |b|^2+\mu^2=1,\quad \mu\ge0
\]
of Theorem~\ref{t:one-unique} is a homeomorphism.
On each of the sets
\[
     b\notin V_2,\qquad b\in V_2\setminus V_1,\qquad
              b\in V_1\setminus\{0\}
\]
taken separately for $\mu>0$ and $\mu=0$, it is
a $C^1$ embedding, locally bi-Lipschitz. The
Hausdorff dimensions in this order are $3,2,1$
for particles of positive mass and $2,1,0$ for
light. In particular the launch set and its
light part are countably rectifiable of dimensions
three and two respectively. Their open dense
parts with $b\notin V_2$ have $C^3$ charts.

Write $u_i$ for the physical velocity components
at the late entries. For $b\notin V_1$ we have
$|u_3|\to1$, $u_1=o(|u_2|)$ and
\begin{equation}\label{e:ray-direction}
   \frac{u_2}{u_3}\sim
       \begin{cases}
           d_2 a_2^\circ/h^2 & b\notin V_2,\\
           d_2 a_2^\circ/(3^{2/3}h^4)&
                                  b\in V_2\setminus V_1 .
       \end{cases}
\end{equation}
All statements about launches hold also with
$\Sigma$ replaced by any entering box $H_i$.
\end{theorem}

\begin{proof}
The passage from a sufficiently late box to
$\Sigma$ is by the finite geodesic flow between
transverse sections, as in Theorem~\ref{t:launch-field}.
On directions modulo positive scale this is a
local diffeomorphism, up to and including light.
It suffices to work on late boxes. We can change
the normalization smoothly to $|b|=1$ for $b\ne0$.
With the mass included we first estimate the
actual covectors in this normalization.

\smallskip\noindent\emph{The incident families.}
On either of the first two sets fix a small
compact parameter neighbourhood within that set.
The signs at each sufficiently late step agree
there. The bounds in the uniqueness proof of
Theorem~\ref{t:all-rays} are uniform on it. In
fact $b_j=T_j^{-1}\pi_j$ converges uniformly by
\eqref{e:all-sum} and compactness. Off the plane
use the nonvanishing limiting projection, and
in the plane the nonvanishing limit of
$\pi_{j,\eta}/r_{\eta,j}$. The convergence to
this last linear functional is uniform by the
replacement with $T_j b$ in that proof.

For two parameters put
\[
       D_j=|[w_j]|+|[b_j]|+|[\mu]| .
\]
We claim
\begin{equation}\label{e:ray-difference}
        |[w_j]|+|[b_j]-[b_{j+1}]|
                         \le C h_j^{7/32}D_{j+1}.
\end{equation}
Indeed \eqref{e:all-difference} holds with
$|[\mu]|$ added to $d,d^f$. The extra input
uses $N/\|T_j\|$ in the fourth component of the
Hamiltonian norm. Up to $s_*$ this satisfies the
same short row estimates by \eqref{e:central-mass}
since $N_0/\|T_j\|\le h^{50}$. On the last interval
it satisfies \eqref{e:central-beam-final} with
the second term alone by the lapse estimate
there. Thus the same bound on $A(1+A/H_+)$
suffices. Use the chart calculation following
\eqref{e:all-difference}, subtracting $[b_{j+1}]$
before applying \eqref{e:central-condition}.
Iterating to infinity, since $[w_j]\to0$,
\begin{equation}\label{e:launch-coordinate}
   |[w_j]|+|[b_j]-[b]|
           \le C h_j^{7/32}\big(|[b]|+|[\mu]|\big).
\end{equation}
At a fixed late section this gives both Lipschitz
estimates, also on projecting to directions.
Indeed one can normalize $(b_j,\mu)$ by $|b_j|$,
which changes the error by at most a constant
factor by \eqref{e:all-sum}.

For the angle, $a_2\sim a_2^\circ$ on the whole
box by the variation bound in the proof of
\eqref{e:axis-slope-gain}. Off the plane,
$\pi_\eta=o(a_2^\circ\pi_x)$. To see this at
the successor use
\[
 \begin{gathered}
     |\bar\pi_\eta|\lesssim\bar h^{3/2}|\pi^f|,\qquad
     |\bar\pi_x|\gtrsim h\bar h|\pi^f|,\\
     |\bar a_2^\circ|/\sqrt{\bar h}=h^{-5/2+o(1)}
 \end{gathered}
\]
from \eqref{e:central-curve-columns},
\eqref{e:axis-constant} and \eqref{e:axis-constant-gain}.
On the plane off the line we have instead
$\pi_x\sim 3^{2/3} h^2\pi_\eta/a_2^\circ$
by the calculation of \eqref{e:all-second}.
Inserting in \eqref{e:return-rows} and
\eqref{e:return-entry} gives \eqref{e:ray-direction}
and $u_1=o(|u_2|)$, using
$|d_1/d_2|\le h^{3-2\rho_*}$.

\smallskip\noindent\emph{Varying the mass on the line.}
Fix one of the two unit vectors $b\in V_1$
and a compact interval of positive masses.
The estimates up to Theorem~\ref{t:one-unique}
are uniform here by the same convergence of the
two transverse quotients, now using the nonzero
second limit. Use $D_*$ of that proof on the
tail from $j_0$ and put
\[
       d_0=|[\log\mu]|,\qquad D^\sharp=D_*+d_0 .
\]
We prove
\begin{equation}\label{e:ray-mass}
                D_*\le C h_{j_0}^{1/4}D^\sharp .
\end{equation}
The additional force in the rapidity equation
requires an estimate of both null currents inside
the cone.

In the central fit write $t_a=e^{-\tau}$ and
centre $\xi$ at zero. Fix a small $T_0>0$. In
the range $T_0 h/L\le t_a\le t_0$ of
\eqref{e:causal-wave}, where $L=\log(1/h)$
and $t_0$ is a sufficiently small fixed
constant, we have
\begin{equation}\label{e:ray-current}
          |\widehat\Phi_\tau|+t_a|\widehat\Phi_\xi|
                               \lesssim t_a L/h .
\end{equation}
Indeed use $J_\pm=(\partial_{t_a}\pm
\partial_\xi)\widehat\Phi$ as in the proof of
Proposition~\ref{p:one-position}. In the direction
of \emph{increasing} $t_a$,
\[
      \nabla_{\mp}J_\pm=-(J_++J_-)/(2t_a).
\]
The maximum of the norms on $|\xi|\le t_a$
is bounded by the maximum at $T=T_0$ and of
the incoming data $J_\pm(t_a,\pm t_a)$. These
are the tangential derivatives on the two sides. The bound $C L/h$ follows from
\eqref{e:force-current} with $\omega=2t_a$,
using Theorem~\ref{t:central-translation}
on compact intervals of $T$. The exponential
enlargement in \eqref{e:causal-wave} does not
change the estimate. Indeed the cost of a spatial
derivative is at most $e^{C L/h}$ here. Start
on a fixed larger segment at $t_a=t_0$ with
\eqref{e:fixed-area-reference}, using the fixed
strip estimate to cover this area section.
Differentiate the two null equations for
$\widehat\Phi_\tau\pm t_a\widehat\Phi_\xi$ in
triangular axes once in $\xi$.
The coefficient is $O(1/h)$ over $O(L)$ units
of $\tau$ by the null norm bound on the larger
cone, as in \eqref{e:long-aperture}.

We give the changes in the proof of
Theorem~\ref{t:one-unique}. First
\eqref{e:one-canonical} holds with $D^\sharp$,
since the extra terms in the covector comparison
again use $\mu N_0/R_j\le h^{61}$. Take the
two inputs in \eqref{e:one-input} with $D^\sharp$
and add $\log\mu$ to the interpolation variables.
The estimates of the initial variations on the
last section hold with $D^\sharp$ by the same
calculation.

\smallskip\noindent\emph{The end of the wave.}
At $s_*$ let $\omega_*=\sech\psi$ in the
completion of the square used for
\eqref{e:one-error}. We claim there, with some
fixed $\nu_1>0$,
\begin{equation}\label{e:ray-last}
  \begin{aligned}
     |\delta y|+|\delta r|&\lesssim e^{-\nu_1\Pi}D^\sharp ,\\
     |\delta x|/Q&\lesssim
                     (\omega_*^2+e^{-\nu_1\Pi})D^\sharp,\qquad
                         |\delta\psi|\lesssim D^\sharp .
  \end{aligned}
\end{equation}
We may decrease $\nu_1$ as in the choice
of $\nu_0$ in \eqref{e:one-variation-cost},
keeping the losses and $\epsilon$ small compared
with $\nu_1$.

For (i) the proof of \eqref{e:one-final} is
unchanged, since the variation of the fourth
velocity component at the successor still costs
at most $C D^\sharp$. For (ii), use $a=|(u_A,u_\mu)|$
at $v_f=20\Pi$ in the Fermi axes of that proof,
where $u_\mu=\mu N/H$. The terminal rotation
mixes $A,B$ by $O(\chi)$ and leaves $\xi$
fixed up to exponentially small errors. Thus
\[
      |u_B(v_f)|\lesssim\chi a+\bar h,\qquad
      |\delta u(v_f)|\lesssim (a+\bar h^{1/4})D^\sharp .
\]
For the last estimate the derivative with respect
to $\log\mu$ costs $O(u_\mu)$ by the formula for
$\mathcal E$. On the whole interval
\[
 \begin{gathered}
    |u_B|\lesssim\chi a+e^{-\nu_1\Pi},\qquad
          |(u_A,u_\mu)|=a+O(\Pi\chi a+e^{-\nu_1\Pi}),\\
    |\delta u|\lesssim (a+e^{-\nu_1\Pi})D^\sharp,\qquad
    |\delta u_\xi|\lesssim (a^2+e^{-\nu_1\Pi})D^\sharp .
 \end{gathered}
\]
Indeed the error in $u'=u_B e_B-u_B^2u$
costs $C\chi|(u_A,u_B,u_\mu)|+e^{-(1-C\nu)\Pi}$
by vanishing of the reference equation at
$\pm e_\xi$. Integrate backwards with damping
on $u_B$, then differentiate as for
\eqref{e:one-final}, using unit length when
$a$ is small. The scaled position variation
costs $O((a^2+e^{-\nu_1\Pi})D^\sharp)$ since the
only reference row uses $u_\xi$. At $v=0$,
$a\lesssim\omega_*+e^{-\nu_1\Pi}$ by the
identity for $z$ following \eqref{e:one-long}.

In the unscaled labels straightened at $s_*$
the reference row has only an $x$ component.
Thus the variation of $y$ is exponentially
small. The reference term in the covector
equation has a factor $p_x$, exponentially small
at $v_f$ with its variation. Consequently both
$p_x$ and the whole covector variation stay
exponentially small, with factor $D^\sharp$ for
variations. Use \eqref{e:central-beam-final}
with the lapse bound there and integrate first
for $p_x$. This proves the first two estimates
in \eqref{e:ray-last}. For the last one use the
energy and velocity formulas following
\eqref{e:one-long} as before, now with
$|Q\partial_x\log(M/N)|\lesssim1$ by
\eqref{e:angular-relative} and the current bounds
at $s_*$. The mass derivative of $\log(M/N)$
in $\log\mu$ is bounded.

\smallskip\noindent\emph{The additional force.}
Let $D=\partial_{\log\mu}\log M=(mN/M)^2$
for the effective lapse $M$. The equations for
$\delta\psi$ and $J$ derived from
\eqref{e:one-system} acquire the term
\begin{equation}\label{e:ray-source}
       -(z\partial_s+Q\partial_x)D\,\delta\log\mu
\end{equation}
in $s$ units. The errors estimated at
\eqref{e:one-variation-cost} and
\eqref{e:one-variation-early} have the same
bounds with one derivative in $\log\mu$, since
this differentiation of $M$ costs a bounded
factor.

Use the provisional bounds of that proof with
$D^\sharp$ and $\nu_0$ decreased if necessary. When
$\omega_*<e^{-\epsilon_1\Pi}$ integrate back to
the first crossing of this threshold as before.
In the equation for $\delta\psi$ one can replace
the source by
\[
        -(zD)'\,\delta\log\mu
\]
with error $O((e^{C\gamma\Pi}\omega^2+
e^{-\nu_0\Pi/2})D^\sharp)$. Indeed the difference
uses $z'=\omega^2\psi'$, the factor $1-z^2$
on the spatial derivative, and the exponentially
small rates of $y,r$. Thus the integral of the
source costs $O(D^\sharp)$, and \eqref{e:ray-last}
gives the required small initial value of
$\delta x/Q$ in that argument. At the crossing
$|U|+|J|\lesssim D^\sharp$. If $\omega_*$ already
exceeds or equals the threshold we have this
bound immediately at $s_*$. From this section
back to $s_e$ use the frozen fit in area time
as in the proof of \eqref{e:one-long}. The
source in that clock is
\[
             -(z_\tau\partial_\tau+t_a\partial_\xi)
                       D\,\delta\log\mu,
\]
where $z_\tau$ denotes the area velocity. In
particular the rule for converting $J$ is
unchanged. The ratio of effective lapses between
the clocks is independent of mass.

We first show that the cost of this backwards
variation while $T\le T_0$ is bounded. Only (ii)
can enter this calculation by the location of
the crossing in (i). We have
$\omega_*\ge e^{-2\epsilon_1\Pi}$ by
$|\dot\psi|\le C$ and the duration of this
part. Thus $|u_B|/\omega_*\lesssim\chi$ at $s_*$
by the bounds above. In the frozen fit this
says that the second component of the transverse
momentum in triangular axes is at most $C\chi$
times the norm of the transverse momentum and
mass together. Indeed the longitudinal momentum
does not enter the transverse rows in the fit,
and the errors, including those in freezing $r$,
are exponentially small even after division by
$\omega_*$. Use \eqref{e:angular-early},
\eqref{e:one-variation-cost} and the smallness
of $p_x$.

In detail let $p_A,p_B$ be the frozen fibre
momenta, writing $Q_{\rm p}$ for the physical
Gowdy coordinate. The two components are
\[
        e^{\widehat P/2}p_A,\qquad
         t_a^{-1}e^{-\widehat P/2}(p_B-Q_{\rm p}p_A).
\]
Use $|X|\le CT$ in wave coordinates as in
Corollary~\ref{c:all-wave}. At $s_*$ we have
$\widehat P=O(1)$ as in the proof of
\eqref{e:stretch-transfer}. By \eqref{e:milne-currents}
and the Ernst formulas this bound persists and
\[
       |\partial^i\widehat P|
        +t_a^{-1}|\partial^i Q_{\rm p}|
                \lesssim T^{3/4},\qquad
       \partial\in\{\partial_\tau,t_a\partial_\xi\},
                   \quad i=1,2 ,
\]
including mixed derivatives.
Integrating gives a change of $Q_{\rm p}$ from
$s_*$ bounded by $C t_a T^{3/4}$. Since
$\chi\lesssim T^\alpha$ for some fixed
$0<\alpha<3/4$ by \eqref{e:return-aperture},
the second component with two scaled derivatives
is $O(T^\alpha)(m+|p_A|)$. Consequently in
area time
\[
   |\kappa_M-1|+|\alpha_M|+|K|
        +|\partial_\tau D|+|t_a\partial_\xi D|
                                            \lesssim T^\alpha .
\]
Use $M=t_a e^\ell$ times the combined norm
and the equations preceding
\eqref{e:angular-metric}. In backwards time
$U$ is damped at rate at least $1/2$ for
small $T_0$, with input bounded by $|J|$
up to exponentially small errors. The rate of
$J$ costs $C T^\alpha(|U|+D^\sharp)$ apart from
the same errors. Integration therefore keeps
$|U|+|J|\lesssim D^\sharp$ on this part.

On the remaining interval \eqref{e:one-growth}
gives, back to $s_e$,
\[
 \begin{aligned}
     |U_\tau|+|J_\tau|
      &\lesssim (L/h)D^\sharp
          +d_0\int e^\tau
             |(z_\tau\partial_\tau+t_a\partial_\xi)D|
                                                \,\dd\tau\\
      &\lesssim (L^2/h)D^\sharp .
 \end{aligned}
\]
Indeed where \eqref{e:ray-current} applies the
derivative costs at most $C(1+t_a L/h)$ since
the physical and Ernst null norms differ by
at most one. On the fixed strip with $t_a$
bounded below, the integrand without $e^\tau$
times $\dd\tau$ costs at most $C\,\dd s/h$.
In fact the boost formula converts the derivative
with this differential to the one in
\eqref{e:ray-source} with $\dd s$, up to the
small errors. Use the $O(1/h)$ harmonic current
bounds from \eqref{e:slab-long} and the proof of
\eqref{e:fixed-area-reference}. This avoids a
loss near a vanishingly small area rate.
We have proved \eqref{e:one-long} with $L^2D^\sharp$
in place of $L D_*$, improving the provisional
bounds.

On the early interval the source in $t$ units
costs $O(h d_0)$ by \eqref{e:angular-relative}
and \eqref{e:slab-long}. Its integral is at most
$C h^{-1}d_0$. Thus the damping argument goes
through with $B_*=h^{-1}L^2D^\sharp$, also in the
last integration for $\delta u_3$, where
$h d_0\le h^2 B_*$. The bounds on variations
within the step still cost at most $C h^{-6}D^\sharp$.
In the area comparison for $T\ge T_0$ use the
polynomial bounds of case (i) for both cases.
At smaller $T$ the physical currents are bounded
and the harmonic and area rates are comparable.
The connection $\mathsf Q_x$ remains $O(h^{-2})$
from $s_0$ to $s_*$ by its damped equation in
\eqref{e:slab-null} and \eqref{e:long-aperture}.
The terms from changing the mass in the normalized
transverse direction cost $O(d_0)$.

We obtain at entry
\[
      |[w_j]|+|[u_{3,j}]|+|[\Gamma_j]|/G_j
                        \lesssim h_j\log^2(1/h_j)D^\sharp .
\]
This still supplies (ii) whenever (i) fails
since $\bar h^{1/3}\log^2(1/\bar h)=o(\bar h^{1/4})$.
Together with \eqref{e:one-canonical} this proves
\eqref{e:ray-mass}. Absorbing gives the Lipschitz
bound. The reverse bound in directions follows
by using $\log(\mu/|\pi_{j,\zeta}|)$ at a fixed
late entry, since the difference of the second
logarithm costs $O(h_j^{1/4}d_0)$.

\smallskip\noindent\emph{First derivatives.}
To see differentiability, take convergent
difference quotients of the launch data with
convergent parameter directions, allowing both
parameters to tend to a fixed one within the
same set. Use the normalization $|b|=1$ before
projecting. Every such limit solves the linearized
geodesic equation on each finite interval.
Any two limits for the same parameter direction
differ by a solution with zero mass variation.
In the incident cases its variations of $w_j,b_j$
tend to zero by \eqref{e:launch-coordinate}.
Then \eqref{e:ray-difference} gives zero, since
its proof estimates also the linearized equation
along one ray by the identical bounds.

On the line the difference has finite supremum
in the norm defining $D_*$ and variation of
$\pi_{j,\zeta}/R_j$ tending to zero by
\eqref{e:ray-mass}. Apply the uniqueness estimate
of Theorem~\ref{t:one-unique} to this linearized
solution. Indeed \eqref{e:one-drift} is obtained
by the same integration for the differential and
the telescoping uses just the zero limit. From
\eqref{e:one-input} on, the estimates are already
for the linearized equation, now on the given ray
without interpolation. Thus this difference too
vanishes.

Compactness of the bounded difference quotients
now gives a unique limit for each direction.
It depends linearly on the direction by the
linear equations and uniqueness with the stated
tail bounds. The same argument allowing moving
parameters gives continuity of the derivative.
The inverse Lipschitz estimates give immersion.
The dimension and rectifiability assertions
follow by countable charts, adding the single
launch for $b=0$. For the $C^3$ charts use
Theorem~\ref{t:thin-caps} and finite geodesic flow.
\end{proof}

\begin{corollary}\label{c:launch-degree}
In any continuous orthonormal frame on a
neighbourhood of the launch positions the map
from the closed hemisphere to the velocity ball
has degree of absolute value one. So does its
restriction to light as a map to the sky.
For a $C^1$ frame an open set of full measure
in the open ball and an open set of full solid
angle on the sky have the following property.
Each velocity gives an odd finite number of
launch positions for $P$, all with $b\notin V_2$.
The positions vary locally in $C^1$ families.
\end{corollary}

\begin{proof}
Approximate at the centre of $H_j$ with data
$(T_j b,\mu)$ as in the existence proof of
Theorem~\ref{t:all-rays}. The launches on
$\Sigma$ converge uniformly on the hemisphere.
Indeed for convergent parameters take any
subsequential limit in the nested compact sets
of Theorem~\ref{t:launch-field}. It has the
prescribed normalized momentum by the uniform
tail estimate \eqref{e:all-sum}. In using this
estimate one can retain the original affine
scale on a fixed late section, since the
momenta there are bounded and together with
the mass bounded away from zero by the same
estimate. Apply Theorem~\ref{t:one-unique}.

For all large $j$ the launch positions lie in
the prescribed frame neighbourhood by this
uniform convergence. At the centre the map from parameters to future
directions is a homeomorphism of balls carrying
boundary to boundary. Going to $\Sigma$ composes
this with a Lorentz transformation depending
continuously on the parameter, by parallel
transport. Contract the argument of this family
of transformations to one point of the hemisphere.
This is a homotopy of maps of pairs, so the
degree has absolute value one for the approximations
and hence for the uniform limit. The boundary
maps have the same degree.

Project the exceptional sets of
Theorem~\ref{t:ray-size} to velocities. Their
images have measure zero in the respective
dimensions. On the remaining sets apply Sard's
theorem in equal dimensions. Every value left
is regular with compact discrete inverse image,
hence has finitely many preimages varying locally
by the inverse function theorem. Compactness
excludes additional preimages nearby. The
degree gives odd multiplicity, and equal launch
velocities at the same point determine the same
geodesic.
\end{proof}

\subsection{The loss of regularity across the plane}

At each late observation a change of the sign of
one linear functional of $b$ can move the launch
from one end of the entering interval to the
other. The corresponding planes approach $V_2$.
The rate at which they do so changes on $V_1$.

\begin{theorem}\label{t:launch-exponent}
Let $F$ be the homeomorphism of
Theorem~\ref{t:ray-size} and $d$ the distance of an
auxiliary Riemannian metric on the launch bundle.
For $a=(b,\mu)$ on the closed hemisphere set
\[
  \alpha(a)=\sup\{\alpha\ge0:
       d(F(a'),F(a))=O_a(|a'-a|^\alpha)
                                \text{ as }a'\to a\}.
\]
Then
\begin{equation}\label{e:launch-exponent}
  \alpha(a)=
    \begin{cases}
       1 & b\notin V_2,\\
       1/2 & b\in V_2\setminus V_1,\\
       0 & b\in V_1 .
    \end{cases}
\end{equation}
On every neighbourhood of a point over $V_2$
the map fails every positive H\"older bound for pairs.
These conclusions hold also on each sphere of
fixed $\mu<1$, in particular for light. The inverse
on the full launch set satisfies, for small
$d=d(F(a),F(a'))$,
\[
           |a-a'|\lesssim(\log(1/d))^{-7/64}.
\]
\end{theorem}

\begin{proof}
\emph{A forward estimate.}
Include $u_4=\sqrt{1-|u|^2}$ in the frame
velocity, with $u$ here denoting the three spatial
components. For differences at entry $j$ we claim
\begin{equation}\label{e:launch-forward}
    |[w_j]|+|[(u,u_4)_j]|\lesssim h_j^{-C}\sqrt d .
\end{equation}
For pairs of light rays or near a fixed timelike
launch one can replace $\sqrt d$ by $d$.

Indeed write a spatial variation at equal time as
$\delta w=\theta_i D_i$ and let $U=(u,u_4)$.
In Fermi axes the equations give
\[
 |\theta'|\lesssim |W||\theta|+|\delta U|,\qquad
 |(\delta U)'|\lesssim |W||\delta U|+|DW||\theta| .
\]
For the first use $w'=u_i D_i$ and
\eqref{e:transport}. For the second differentiate
the direction equation, polynomial in $U$ and
linear in the connection fields $W$ by the
geodesic equation and \eqref{e:fields}. This
includes $u_4=\mu N/H$ by \eqref{e:ideal-rate}.
Up to $s_0$ both field bounds are $O(1)$ in $t$
units by the optical derivative estimates in
the proof of \eqref{e:slab-long},
\eqref{e:fixed-area-reference} and
\eqref{e:fixed-area-bound}. From $s_0$ to $s_*$
use $K|\theta|+|\delta U|$ in $s$ units. Its
upper rate is $C K$ by \eqref{e:long-K} and
\eqref{e:long-two}, since $|K'|\lesssim K$ and
\eqref{e:long-decay} controls the transverse rows.
In $v$ units on the last interval use the bounded
fields and derivatives of \eqref{e:return-flat}
and \eqref{e:return-flat-gap}. Hence each step
costs at most $e^{C\Pi}$. This includes the
changes of time and axes. They multiply the
optical frame by a scalar and a rotation, with
these factors, their inverses and first optical
derivatives bounded by $e^{C\Pi}$ by the chart
construction after \eqref{e:return-new-h}.
At entries the conversion to label variations
costs only a power of $1/h$ by \eqref{e:return-top}.
The product up to entry $j$ is at most $h_j^{-C}$
by \eqref{e:central-scale}.

Apply the estimate to the launches $K_j$ of
the proof of Theorem~\ref{t:launch-field}, using
compactness and transversality up to a fixed late
entry. Join two nearby launches by a path of
length $O(\sqrt d)$ in the bundle with the fourth
component, or $O(d)$ in the stated special cases.
Continue its image up to a possible first exit
from $K_j$. This requires reaching a spatial side
of $H_j$ by transversality. The initial image
point has a fixed margin there by the proof of
\eqref{e:continuous-past}, so in case of exit
the right side already pays for the diameter.
This proves \eqref{e:launch-forward}.

From $(w_j,U_j)$ we recover the direction of
$(b_j,\mu)$ by normalizing
\[
              (T_j^{-1} N D^{-1}u,u_4)
\]
to unit length. This costs a power of $1/h_j$
in differences by \eqref{e:return-top},
\eqref{e:affine-entry} and the bounds at
\eqref{e:all-sum}. Thus
\[
            |[a]|\lesssim h_j^{-C}\sqrt d+h_j^{7/32}
\]
by summation. Take the last $j$ with
$d\le h_j^{2C+2}$. Then $\log(1/d)\lesssim h_j^{-2}$
by \eqref{e:central-scale}, proving the inverse
bound.

\smallskip\noindent\emph{The planes at finite time.}
Put $P_j=\|T_j\|$ and at the central label $w_*$
take $J=\partial_{\xi_\infty}/(\partial_{\xi_\infty}x)$
in entering labels. Thus $J=\partial_x+O(h^4)\partial_\beta$.
Define
\[
                B_j b=(L_j T_j b)(J).
\]
We have $P_j=h_j^{1+o(1)}$ and
$\|T_j^{-1}\|\le h_j^{-3/2+o(1)}$. Indeed the
basis $(Z,E_1,E_2)$ and its inverse cost a power
of $1/h$ before scaling, by
\eqref{e:axis-constant}, \eqref{e:central-curve-columns}
and \eqref{e:all-column}. Use
\eqref{e:central-scale} and the recurrence for
$v_j$ in the proof of Theorem~\ref{t:all-rays}.
The same recurrence shows that $\|B_j\|\asymp P_j$
and $\ker B_j\to V_2$. Uniformly on the hemisphere,
\begin{equation}\label{e:launch-terminal}
        \pi^f=L_j T_j b+O(\bar h^{7/32}P_j)
\end{equation}
by undoing the chart and using \eqref{e:all-sum}
at the successor. Thus for fixed $a$ we have
\[
  |B_j b|/P_j=
  \begin{cases}
      h_j^{2+o(1)} & b\in V_2\setminus V_1,\\
      O(e^{-c/h_j^2}) & b\in V_1
  \end{cases}
\]
for some $c>0$. The first follows from
\eqref{e:all-second} and its proof. For the
second, when $b\ne0$, write $J$ as a combination
of $Z,E_1$ with polynomially bounded coefficients.
Both evaluations of $\pi^f$ are exponentially
small relative to $P_j$ by \eqref{e:all-plane}
and the estimate after \eqref{e:all-column}
on the line.

For $b\in V_2$ project $b$ onto $\ker B_j$
and add $\pm e^{-\epsilon'/h_j^2}$ times its
unit normal in the direction of increasing $B_j$.
For $b\ne0$ restore the original length of $b$,
keeping $\mu$ fixed. At $b=0$ adjust $\mu$.
For sufficiently small fixed $\epsilon'>0$ this
gives pairs $a_j^\pm$ tending to $a$, separated
by $O(e^{-\epsilon'/h_j^2})$ and with
\begin{equation}\label{e:launch-opposite}
          |x_j(a_j^+)-x_j(a_j^-)|\gtrsim1 .
\end{equation}

To see the separation use \eqref{e:launch-terminal}.
In the fixed labels straightened at $s_*$ the
longitudinal momentum there has the respective
sign and modulus $\gtrsim e^{-\epsilon'/h^2}P_j$.
Indeed on the final interval the change in
position from $w_*$ and the momentum change
divided by $P_j$ are $O(e^{-c'/h^2})$ by
\eqref{e:central-beam-final}, \eqref{e:all-coarse}
and the exponential smallness of $q_*$. Here $J$
is the longitudinal coordinate vector in the
straightened labels up to a positive factor
comparable to one at $w_*$.
Here and below take $\epsilon'$ smaller than
these fixed decay exponents. From any sufficiently
small fixed $s_1>0$ to $s_*$ the moving optical
rows in these labels consist of $q\partial_x$
and two zero rows up to errors
of size $O(q e^{-c'/h^2})$ through one derivative,
allowing $c'$ to decrease. The same bound holds
for $N_s/P_j$. Use transverse decay in the proof
of \eqref{e:slab-match}, \eqref{e:fixed-area-bound},
\eqref{e:long-decay}, \eqref{e:long-tilt} and
the lapse estimates of Section~\ref{s:central-beam}.
Thus $\pi_x'=-u_3 q_x\pi_x+O(q e^{-c'/h^2}P_j)$.
By \eqref{e:null-flow-cost} the lower bound
persists, so $u_3=\pm1+o(1)$ there. The two
characteristic comparisons of
\eqref{e:continuous-past} give respectively
$x_j=\mp3^{1/3}+O(s_1)+o(1)$, since the speed
is bounded up to $s_1$. This proves
\eqref{e:launch-opposite}. By \eqref{e:launch-forward}
the launches are separated by at least a power of
$h_j$. This excludes every positive exponent
for pairs in a neighbourhood. On the line the
parameters themselves are exponentially close
to $a$, proving $\alpha(a)=0$.

\smallskip\noindent\emph{The square root exponent.}
Fix $b\in V_2\setminus V_1$ and compare with $a'$
at distance $\delta$. Write $j$ for the first
late index with $\delta\ge h_j^{2+\epsilon''}$
for a fixed $\epsilon''>0$. On the preceding
steps $k<j$ from a sufficiently late fixed index,
\eqref{e:launch-terminal} gives both terminal
$x$ momenta of the same sign with magnitude
$h_k^{2+o(1)}P_k$. They stay comparable to these
values by \eqref{e:all-coarse} in both directions.
Hence the proof of \eqref{e:all-difference} applies
there, including step $j-1$. In fact on the last
interval of that step it suffices to have the
lower bound for the Hamiltonian on the fixed ray
alone, since \eqref{e:central-beam-cost} uses
the maximum. The mass variation is included as
in \eqref{e:ray-difference}.

We retain the small coefficient of the successor
position in that estimate. With $h=h_k$,
$\bar h=h_{k+1}$ and $D_k$ as in
\eqref{e:ray-difference}, one has
\begin{equation}\label{e:launch-refined}
  D_k\le(1+C h^{7/32})(|[b_{k+1}]|+|[\mu]|)
                          +h^{-C}\bar h|[w_{k+1}]| .
\end{equation}
Indeed in the chart differential $(I+E)C_k$
we have $|E|+|\partial_{\bar w}E|\le h^{-C}\bar h$.
The quadratic jet of the flow chart before
scaling costs only a power of $1/h$. It uses
the first derivative of $Z$ at $w_*$, polynomially
bounded by \eqref{e:axis-slope-variation} and
\eqref{e:axis-constant-gain}, since the area
change of labels has bounded second derivatives
by the inverse clock calculation. Higher terms
cost $O(\bar h^2 e^{C\nu\Pi})$ in $E$ by the
construction after \eqref{e:return-new-h}.
Now subtract $[b_{k+1}]$ as for
\eqref{e:ray-difference}, proving
\eqref{e:launch-refined}.

At step $j$ itself, with $h=h_j$, on either ray,
\[
 |\pi^f|/P_j\lesssim\delta+h^{1/2+o(1)},\qquad
 |\pi^f_x|/P_j\lesssim\delta+h^{2+o(1)}
\]
by \eqref{e:launch-terminal} and
Theorem~\ref{t:all-rays}. We use
\[
   |\pi^i-L_j^{-1}\pi^f|\lesssim
            h^{3/4}|\pi^f_x|+h|\pi^f|+\mu N_0 .
\]
When $|\pi^f_x|\le h|\pi^f|$ use \eqref{e:all-coarse}.
Otherwise the proof of \eqref{e:central-back}
applies with threshold $h$ in place of $h^{3/4}$.
Indeed $|\pi^f|\gtrsim h^2$ by
\eqref{e:launch-terminal} since $|b|$ stays
bounded below. The short rows cost $O(h^{40}q)$
by the estimates at \eqref{e:all-difference}.
Hence the integrated error is still $O(h^2|\pi^f|)$,
the transverse derivative of the characteristic
endpoint costs $O(h)$ by \eqref{e:null-end},
and the $O(h^{3/4})$ error in the characteristic
derivative multiplies only the longitudinal
momentum. Applying $T_j^{-1}$ and using
$P_j\|T_j^{-1}\|\le h^{-1/2+o(1)}$ gives
\[
             |[b_j]|\lesssim \delta+h_j^{1+o(1)} .
\]
Using bounded $[w_j]$ in \eqref{e:launch-refined}
and iterating gives the same bound on the launch
distance. This gives every exponent less than
$1/2$ by taking $\epsilon''$ small enough.

Conversely use the pairs in \eqref{e:launch-opposite}.
At least one has entry $x_j$ separated from
the fixed ray by a constant, while its parameter
is at distance $h_j^{2+o(1)}$. At the preceding
terminal section the positions therefore differ
by at least $h_j^{1+o(1)}$. Indeed the longitudinal
shift has size comparable to $h_j h_{j-1}$,
whereas the two other columns and the Taylor
remainder cost $O(h_j^{3/2})$.
This separation costs at least $h_j^{1+o(1)}$
in launch distance as well. Indeed up to entry
$j-1$ use \eqref{e:launch-forward} with $d$,
since mass is fixed, and normalize each entering
$(\pi,\mu)$ there to unit length, at cost
$h_{j-1}^{-C}$. On this last step both longitudinal
momenta at entry still have the same sign and
magnitude at least $h_{j-1}^4$ after normalization.
The difference estimate leading to
\eqref{e:all-difference} bounds the terminal
position difference by a constant times the
entering differences, now with $P=1$ in that
proof and integrating forwards. Indeed the
fixed ray still supplies the lower
bound in \eqref{e:central-beam-cost}, and the
joining margins are the same as in the backwards
estimate. Since $h_{j-1}^{-C}=h_j^{-o(1)}$,
no exponent above $1/2$ is possible.
Off the plane use \eqref{e:launch-coordinate},
which allows variation of the mass from zero,
and the lower bound at fixed mass in
Theorem~\ref{t:ray-size}.
\end{proof}
\subsection{The critical integral on the exceptional line}
\label{s:one-integral}

On this line the normal energy can be large at
both ends of a step. When the sines of two
successive phases stay away from zero the
transverse momenta exchange size well before
the first of the two waves. Their sum of
squares determines the shape of the curvature
integral at the exponent $1/4$.

\begin{theorem}\label{t:one-integral}
Take $b\in V_1\setminus\{0\}$ in
Theorem~\ref{t:ray-powers}. Then
\begin{equation}\label{e:one-integral}
       \sum_j (B_j^*)^{-1}=\infty
       \quad\Longrightarrow\quad
       \int^{\lambda_*}|\II|^{1/4}\,\dd\lambda=\infty .
\end{equation}
In particular this holds whenever the signed phases
of \eqref{e:central-signed} return to a bounded
interval infinitely often. With the extra weight
$L_m^\epsilon$ of Theorem~\ref{t:affine-curvature}
the integral diverges on every path for any fixed
$m\ge1$ and $\epsilon>0$.

More precisely suppose along a subsequence
$\cE_{j+1}=\bar h^{-1+o(1)}$. This holds in
particular when $|\sin\varphi_{j+1}|\gtrsim1$.
Then $\liminf|x_i|>0$ along the subsequence.
If also $|\sin\varphi_j|/\sqrt h\to\infty$, write
\[
  p=h|x_i|,\qquad L=\log(1/h),\qquad w=pt-L/2,\qquad
  C_i=\tfrac12(1-\sgn(x_i)\cos\varphi_j)
\]
using entering harmonic time $t$. Uniformly
on compact intervals of $w$,
\begin{equation}\label{e:one-density}
 B_{j-1}^*|\II|^{1/4}\frac{\dd\lambda}{\dd w}
 =\frac{2^{1/4}+o(1)}{c_b\sqrt{|x_i|}}\,
   \big(C_i e^{2w}+4(a^2-x_i^2)^2(1-C_i)e^{-2w}\big)^{-1/2}.
\end{equation}
Here $a,c_b$ are as in \eqref{e:one-flag}.
The conclusions hold also with $\mathfrak K$
in place of $|\II|$.
\end{theorem}

\begin{proof}
\emph{Separation from the centre.}
The assertion about $|\sin\varphi_{j+1}|$ follows by
\eqref{e:one-flag}, \eqref{e:one-position} and
$B_j^*=\bar h^{o(1)}$. Assume the energy hypothesis
and suppose $x_i\to0$. Keep $r,l,F,f,g,R',S'$ of
Proposition~\ref{p:one-position}. Follow the ray until
$m=\max(r,-l)$ reaches $1.21$. This takes bounded
$s$ by the fixed strip estimates since
\[
       t_a=1-(r^3-l^3)/6+o(1)\ge1-m^3/3+o(1).
\]
The two foot coordinates have spatial derivatives
bounded above and below even over the centre, by
transport in the fixed strip with speed $\pm q$ and
bounded $q_x$. Thus $\dot r,-\dot l\ge-o(1)$ and
$\dot r-\dot l\asymp1$ in $s$ units.

On the entire interval
\begin{equation}\label{e:one-cost}
      h^2\log(H_s/N_s)=o(1),\qquad
                    F\le2\mathscr A/3+o(1)<0.90 .
\end{equation}
Indeed if the scaled logarithm exceeds a fixed
positive number, by the persistence argument of
Proposition~\ref{p:one-position} the velocity is
exponentially close to one longitudinal light
direction from there up to small fixed $T>0$ in
the wave. At that time $|\xi|+t_a=o(1)$ in the
centred fit. Following this direction backwards
as in \eqref{e:causal-wave} would give
$r=3^{1/3}+o(1)$ or $l=-3^{1/3}+o(1)$ already at
the given point, a contradiction. Use
\eqref{e:ray-universal} for the lower bound.
At the same fixed $T$,
$h^2\log H_s=-2\mathscr A/3+o(1)$ by
Proposition~\ref{p:one-flag} and \eqref{e:axis-action}.
Up to this time $(\log H_s)'\le C/h$ by the
frame estimate in Proposition~\ref{p:one-position}
and $\kappa\ge-C/h$, over $O(1+L)$ units of $s$.
This gives the second assertion by \eqref{e:one-rates}.
Those rate formulas hold also over the centre.
Indeed $c\pm d\gtrsim h$ in $s$ units and the
derivatives of $\widehat P$ in these units cost
$O(1/h)$ by the harmonic current bounds.

We need a lower bound on the two currents here.
At entry $f,g=1+o(1)$ uniformly, since $R',S'$
are asymptotic to $x^2+h\eta_*^2$ and the temporal
Ernst current in original time units has modulus
asymptotic to $2h\sqrt{x^2+h\eta_*^2}$ by
\eqref{e:central-lax} and its proof. In the
transport bound for $\partial_l f$ apply
Cauchy--Schwarz with
\[
       \int_l^r g(r,v)^2\,\dd v=2F+o(1),\qquad
       \int_l^r \frac{S'(v)}{t_a(r,v)^2}\,\dd v
                           =2(1/t_a-1)+o(1).
\]
The first identity uses $F=o(1)$ on the graph,
the second $2\partial_l t_a=S'$. Thus
\begin{equation}\label{e:one-lower}
    |f-1|,\ |g-1|\le
        \frac m2\sqrt{\max(F,0)\frac{m^3}{3-m^3}}+o(1),
\end{equation}
using the opposite transport for $g$. Both
currents are bounded away from zero by
\eqref{e:one-cost}. Hence $|z|$ is bounded
away from one until $m=1.20$ by the argument
after \eqref{e:one-rates}.

Take a uniform limit of $r,l,F$ up to this last
crossing, using their bounded derivatives and
passing to a limit of the crossing times. By the
rapidity equation of Proposition~\ref{p:one-position},
the measures $f^2\dd r$ and $-g^2\dd l$ have the
same weak limit, namely $\dd F$, since their
difference has uniformly small primitive and
their half sum is $\dd F$. Consequently in the limit
\[
          \dd F\ge
        \left(1-\frac m2\sqrt{\frac{F m^3}{3-m^3}}\right)^2\dd m .
\]
Indeed the inequality holds with each of
$\dd r,-\dd l$ in place of $\dd m$. Apply each
where the corresponding position realizes the maximum.
Let $G(m)$ be the integral of the coefficient from
zero to $m$, replacing $F$ by $\min(m,0.90)$ in
the integrand. Then $F\ge G(m)$ since $G(m)\le m$
and on $F<G(m)$ we have $\dd F\ge\dd G$. But
$G(1.20)>0.908$. For example bound
$(3-m^3)^{-1/2}$ from above by linear interpolation
in $m^3$ with values $0.578,0.664,0.887$ at
$m=0,0.9,1.2$ respectively. Integrating the
resulting powers gives lower bounds $0.804$
and $0.104$ on the two intervals. This contradicts
\eqref{e:one-cost}.

\smallskip\noindent\emph{The early motion in the target.}
We now have $|x_i|\gtrsim1$. Work up to
$v=pt=L/2+O(1)$. All feet are within $O(hL)$
of $x_i$ for the interval along the ray, also
on the vertical segments at its spatial labels.
In this region
\begin{equation}\label{e:one-early}
            N_t^4|\II|\sim2p^2,\qquad |z|=O(hL)
\end{equation}
with the velocity bound along the ray. Indeed
the two physical null currents have modulus
asymptotic to $2/(h|x_i|)$ by transport over
$o(1)$ area time. Their two tides have modulus
asymptotic to half the cube of this value by
\eqref{e:incident-transport} and its initial
estimate, since the transported lengths there
are $o(1)$ times the initial norms. Use
\eqref{e:trace-product} and
$N_t/N_{\rm area}\sim p^2$ as at the end of
Section~\ref{s:trace-incident}, also giving
$\mathfrak K\sim|\II|$. The comparison
errors there hold on this interval by the same
estimates of \eqref{e:angular-early}. For $z$
integrate the equation in the proof of
Proposition~\ref{p:one-position} backwards from
$v=L$. The velocity stays separated from unit
longitudinal speed up to this time by the same
persistence argument on a small fixed interval
in $s$ with $F<0.84$ and both feet away from zero.
Use $\kappa\ge1/2$ and $|\alpha_3|=O(hL)$ in $t$
units by \eqref{e:slab-long}.

In the fit write $U,R$ for the Ernst currents
in the directions $\partial_v,\mathcal X$,
where $\mathcal X$ is the longitudinal optical
derivative in $v$ units. Make a fixed isometry
of the hyperbolic target taking the initial
value at $x_i$ to the origin and the temporal
velocity there to the negative $P$ direction.
Denote the resulting currents by $\widetilde U,
\widetilde R$. Initially
\[
    \widetilde U=-2+O(hL),\qquad
      |\Im\widetilde U|+|\widetilde R|=O(h^{3/2}L).
\]
In fact $U=-2P_0/p+O(h^{2-\rho_*})$ and
$R=O(h^{2-\rho_*})$ by the calculation of
\eqref{e:central-lax}. The direction of $P_0$
varies at rate $O(\sqrt h)$ in $x$, and the
target connection along the entering graph
costs $O(h^{1-\rho_*})$ per unit $x$ by the
spatial current estimate.

The null currents $J_\pm=\widetilde U\pm\widetilde R$
satisfy, with $c,d$ in $v$ units,
\[
     (\partial_v\mp\mathcal X)J_\pm
        =-i(\Im J_\mp)J_\pm+(d\mp c)\widetilde R
\]
by the wave map equation. Thus, since $c,d=O(h)$,
$|J_\pm|=2+O(hL)$. Integration for the imaginary
parts with growth rate at most $2+O(hL)$ gives
$|\Im J_\pm|\lesssim h^{3/2}L e^{2v}=O(\sqrt h L)$.
Consequently $\Re J_\pm=-2+O(h L^2)$ and
$|R|=O(\sqrt h L)$. In the rotated coordinates
$\widetilde P=-2v+o(1)$ and
$e^{\widetilde P}|\widetilde Q|=o(1)$ by integration
at fixed labels. Its distance to the vertical
geodesic at parameter $2v$ tends to zero.
Undo the rotation and use that $\widehat P$
is Lipschitz in target distance. With
$\gamma_i=\Re U(0,x_i)/|U(0,x_i)|$ this gives
\begin{equation}\label{e:one-geodesic}
       e^{\widehat P}=(1+o(1))
                      (\cosh(2v)+\gamma_i\sinh(2v)),
\end{equation}
by the hyperbolic geodesic formula and
$\widehat P(0,x_i)=o(1)$.

\smallskip\noindent\emph{The two momenta.}
Write $Q$ for the physical coordinate. On this
interval the transverse momentum in triangular
axes, divided by $\mathcal P_{1,j}$, is
\[
  (1+o(1))
    \left(e^{\widehat P/2},
          \frac{Q_\infty-Q}{t_a e^{\widehat P/2}}\right)+o(1).
\]
Indeed repeat the argument of \eqref{e:one-shear}
with the current triangular coframe in
\eqref{e:stretch-metric}. The errors in
$L_A\pi_y,L_B\pi_y$ relative to $|d_1\pi_j|$
are $O(h^8)$ by that argument and \eqref{e:return-rows}.
They suffice since $e^{\pm\widehat P}=O(h^{-1})$
and $Q=O(h^{-1})$. For the latter, the Ernst
relations give $|Q_v|\le t_a e^{\widehat P}|R|$
at fixed labels. Thus
\[
      |Q-Q_i|\lesssim L+\sqrt h L
                  \big(1+(1+\gamma_i)e^{2v}\big),
\]
where the first term allows for the change of
initial label by $O(hL)$. In evaluating the fit
at $y_*$ one uses the displacement
$O(h^{50}e^{-t/2})$ plus an exponentially small
error as in Proposition~\ref{p:one-position},
absorbing the derivatives in the proof of
\eqref{e:angular-early}.

When $|\sin\varphi_j|/\sqrt h\to\infty$,
$(1+\gamma_i)/2\sim C_i$ since the initial direction
error $O(\sqrt h)$ in \eqref{e:return-entry} is
$o(\sqrt{C_i})$ in angle. Hence on compact
$w$ intervals $e^{\widehat P}\sim C_i e^{2w}/h$
and $h(Q-Q_i)=o(\sqrt{C_i})$. Using
\eqref{e:one-shear} and \eqref{e:one-flag} gives
\[
 \frac{h(H_t/N_t)^2}{|\mathcal P_{1,j}|^2}
      = C_i e^{2w}+4(a^2-x_i^2)^2(1-C_i)e^{-2w}+o(1).
\]
Here $\sin^2\varphi_j=4C_i(1-C_i)$, the mass term
is negligible by \eqref{e:phase-away}, and we
used \eqref{e:one-early} for the longitudinal
momentum. The main term stays bounded away
from zero by \eqref{e:one-position}. Since
$\dd\lambda/\dd t=N_t^2/H_t$, this proves
\eqref{e:one-density}.

If $|\sin\varphi_j|=O(\sqrt h)$ instead, on
$0\le v\le1$ the same momentum formula gives
$H_t/N_t\lesssim B_{j-1}^*/\sqrt h$. Thus on
each step with $|\sin\varphi_{j+1}|$ bounded
below the integral is at least $c/B_{j-1}^*$
for some $c>0$, by the two cases and passage
to subsequences. Such a lower bound on the
sine holds at least once in every two consecutive
steps by \eqref{e:central-add}. Consecutive
products have bounded ratio in either direction,
proving \eqref{e:one-integral}. The assertion
about bounded intervals follows by \eqref{e:phase-away}.
Finally $B_{j-1}^*\le e^{Cj}$, while even at
entry $L_1\gtrsim\log(1/h_j)$ by \eqref{e:ray-universal}.
Thus every $L_m^\epsilon$ dominates this product
by \eqref{e:central-scale}, proving weighted divergence.
\end{proof}

\smallskip
For paths escaping every bounded phase interval
the two tails of this integral can be removed.
The test on the intervening interval involves
only the height in a distinguished half plane.
Indeed in the physical target take the isometry
sending $Q_\infty$ to infinity by negative
reciprocal after translation. Its logarithmic
coordinate is
\[
       P^\circ=\log\big(e^{-P}+e^P(Q_\infty-Q)^2\big).
\]
Write
\[
\begin{gathered}
    W^2=e^{P^\circ}/t_a
       =e^{\widehat P}
          +t_a^{-2}e^{-\widehat P}(Q_\infty-Q)^2,\\
    D_h=\big((|r|+\sqrt h)(|l|+\sqrt h)\big)^{1/4}.
\end{gathered}
\]
Evaluate the fit at the longitudinal position
of the ray and parameter $y_*$. Use $v=pt$ as
in the proof above.

\begin{proposition}\label{p:one-reduction}
For $b\in V_1\setminus\{0\}$ suppose
$|y_j|\to\infty$ in \eqref{e:central-signed}
with the auxiliary signs. Write $B=B_{j-1}^*$,
$s_1$ for the time $v=2L/3$, and $s_2$ for the
first $|u_3|=1-\epsilon$, with $\epsilon>0$
sufficiently small and fixed. On all late steps,
$s_1<s_2$, $t_a(s_2)>0.31$ and
$F(s_2)=F_\dagger+O(h)$, where
\[
     F_\dagger=\tfrac23 h^2(u(0)-u_\infty)
                            \longrightarrow2\mathscr A/3.
\]
We have
\begin{align}
 B\int_0^{s_1} |\II|^{1/4}\,\dd\lambda
 &=\frac{\mathrm B(1/4,1/4)}
       {2^{7/4}c_b\sqrt{|x_i|(a^2-x_i^2)}}+o(1),
                         \label{e:one-amount}\\
 B\int_{s_1}^{\rm end}|\II|^{1/4}\,\dd\lambda
 &\asymp h^{-3/2}\int_{s_1}^{s_2}
         \frac{D_h\,\dd s}{\sqrt{W^2+\mu^2/B^2}}.\label{e:one-reduction}
\end{align}
The part beyond $s_2$ is a vanishing fraction
of the integral in \eqref{e:one-reduction}.
The same holds for $\mathfrak K$.

There is a test independent of the mass and
magnitude of $b$. On each step let $\sigma$
be the sign of $\mathcal P_{2,j+1}$ and start
at $F=F_\dagger$ on $\xi=-\sigma t_a$. Trace
the gradient line of $F$ in the two dimensional
base back to the graph, so that
\begin{equation}\label{e:one-gradient}
               \dd F=f^2\dd r=-g^2\dd l .
\end{equation}
Then the critical integral is finite exactly when
\begin{equation}\label{e:one-test}
        \sum_j\frac{1}{B_{j-1}^*h_j^{3/2}}
               \int_{\rm graph}^{F_\dagger}
                  \frac{D_h}{W}\,\dd F<\infty ,
\end{equation}
using these lines. In particular convergence
is common to all rays with the same direction
of $b$ on $V_1$.
\end{proposition}

\begin{proof}
Both sines now tend to one in modulus and $|x_i|\gtrsim1$.
Extend the calculation of \eqref{e:one-geodesic}
to $v\le2L/3$. The imaginary parts in the rotated
frame are $O(h^{1/6}L)$, so the real parts are
$-2+O(h^{1/3}L^2)$ and the target distance error
is still $o(1)$. Thus $e^{\widehat P}\asymp e^{2v}$.
The momentum estimate there applies with
$e^{\widehat P}\lesssim h^{-4/3}$ and $Q=O(h^{-2})$,
by the same integration of $Q_v$. For $w\le0$,
$|Q_\infty-Q|\gtrsim 1/h$. For $w\ge0$ use just
the first momentum. By \eqref{e:one-early}
the density in \eqref{e:one-density} is therefore
$O(e^{-|w|})$. Integrating that formula with
$C_i\to1/2$ gives \eqref{e:one-amount} by putting
$e^{2w}=2(a^2-x_i^2)e^{2u}$.

\smallskip\noindent\emph{The range of the two feet.}
Up to $F=0.90$ we claim
\begin{equation}\label{e:one-compact}
       t_a>0.31,\qquad f,g\asymp1,\qquad
          N_s|\II|^{1/4}\asymp h^{-3/2} D_h.
\end{equation}
Use the fixed strip down to $t_a=0.31$. Here
$r,-l\le3^{1/3}+o(1)$ as in the proof of
Proposition~\ref{p:one-position}. The proof of
\eqref{e:one-lower} gives
\[
       |f-1|\le\tfrac12\sqrt{R'}\sqrt{F_+(1/t_a-1)_+}+o(1)
\]
and likewise for $g$ with $S'$. At $t_a=0.31$
the larger and smaller of $r,-l$ dominate either
$(1.40,1.04)$ or $(1.26,1.10)$, since their
cubes sum to $4.14+o(1)$. If $F\le0.90$, integrate
first on the diagonal from zero to $Y$ as in
\eqref{e:one-lower}, then increase one foot
from $Y$ to $X$ for the corresponding pair $(X,Y)$.
By monotonicity in both coordinates,
\[
 F\ge G(Y)+\tfrac12\int_Y^X
 \left(1-\frac{x}{2}
       \sqrt{\frac{0.90(x^3+Y^3)}{6-x^3-Y^3}}\right)_+^2
                       \dd x+o(1)>0.90 .
\]
For example right sums with $100$ equal subdivisions
in each integral and square roots rounded up to
the next thousandth give respectively lower bounds
$0.868+0.033$ and $0.887+0.015$. This proves
the area bound.

For the current from $r$, the length ratio in
Corollary~\ref{c:incident-dual} is
\[
   \ell=\frac{\sqrt{R'}}4\int_l^r g(v)K(v)\,\dd v+o(1),
         \qquad K(v)=\sqrt{S'(v)}/t_a(r,v).
\]
Indeed change variables along the characteristic
as in \eqref{e:one-lower}. The physical and Ernst
norms differ by at most one before normalization.
Thus $\ell<0.90$ for $t_a\ge0.38$ by Cauchy--Schwarz.
Below this area the integration includes $|v|\le1/2$.
There $t_a(r,v)\ge1/2-1/48+o(1)$, so the same
bound on $g-1$ at $(r,v)$ gives
$g-0.6K\ge1-1.8|v|+o(1)$. Consequently
\[
\begin{gathered}
     \int_l^r(g-0.6K)^2\,\dd v>0.36,\\
     \ell\le\frac{3^{1/3}}{4.8}
      \left(1.80+0.72(1/0.31-1)-0.36\right)+o(1)<0.93 .
\end{gathered}
\]
This also bounds $|f-1|$ up to $o(1)$, and the
other foot has the same estimates. Apply the
length argument of Corollary~\ref{c:incident-dual}
at both feet. Their current norms in area units
are comparable to $1/(h\sqrt{R'})$, $1/(h\sqrt{S'})$
and the tides to their cubes. Since
$N_s/N_{\rm area}\asymp\sqrt{R'S'}$ by transport
of the area rates on the fixed strip,
\eqref{e:trace-product} proves \eqref{e:one-compact}
also with $\mathfrak K$. The comparison errors
are absorbed as in \eqref{e:one-early} and
\eqref{e:one-rates}.

\smallskip\noindent\emph{Energy and cutoff.}
Up to $F=0.90$, uniformly for $s\ge s_1$,
\[
        (1-u_3^2)(H_s/N_s)^2
                 =\mu^2+(c_b^2+o(1))B^2 W^2 .
\]
Here the relative precision follows by retaining
the exponential errors in \eqref{e:one-shear}.
Indeed the transverse part of $e^{-u(\infty)}\bar D_3$
in \eqref{e:angular-rotation} and the formula
following it is $L_B-Q_\infty L_A$ up to
$O(e^{-c\Pi})$, using the actual parameter rows $L$
chosen before \eqref{e:angular-relative}. The terminal
longitudinal momentum in the fixed labels and
the contraction with this final row, divided by
$|\pi_j|$, cost $O(e^{-c\Pi})$ by the proof of
\eqref{e:one-drift} and the terminal chart estimates
there, with \eqref{e:all-plane}.
Integrating backwards as in \eqref{e:one-shear}
from the end to $s$ gives errors
$O(e^{-ct}+e^{-c/h^2})$ for the covector divided
by $|\pi_j|$ and for $y-y_*$. Use the decay in
\eqref{e:angular-early} and the exponential bounds
there beyond $\theta$. The coframe and its inverse
cost at most $e^{C/h}$ on this strip by temporal
integration, while $t\gtrsim L/h$ and
$W\ge e^{-C/h}$. This gives the asserted precision
in both triangular components relative to $BW$.
Here $|L_A\pi_y^f|/N_0\sim c_bB$ by the computation
at entry in \eqref{e:one-shear}.

At $F=0.90$, $H_s/N_s\ge e^{c/h^2}$ by the
argument of \eqref{e:one-cost}, since
$2\mathscr A/3<0.90$. This persists to small
fixed $T$ and then to the end by the proof of
\eqref{e:one-wave}. The integral from $F=0.90$
is therefore exponentially small by the polynomial
curvature bounds in lapse units of \eqref{e:ray-universal}.
In particular $s_2$ exists. From $s_2$ to
$F=0.90$, \eqref{e:one-rates} and
\eqref{e:one-compact} give
\[
   (\log(H_s/N_s))'\gtrsim h^{-2},\qquad
           (1-u_3^2)'\le -c h^{-2}(1-u_3^2)+O(1/h)
\]
by the velocity equation in
Proposition~\ref{p:one-position}. Thus
$\int (1-u_3^2)\,\dd s=O(h)$ there.
From $F=0.90$ to small fixed $T$ the velocity
is exponentially close to longitudinal light.
The change of $h^2\log H_s$ from $s_2$ up to
that time is therefore $O(h)$. Indeed use
$(\log H_s)'=-\kappa-k(u,u)$ as in
\eqref{e:ideal-rate}, with $k_{33}=c-\kappa$
and $c$ bounded up to exponentially small
comparison errors. On the fixed strip
$|\kappa|\lesssim h^{-2}$ by \eqref{e:one-rates}
and elsewhere one only needs polynomial bounds
over $O(L)$ units of $s$. Now at small fixed $T$,
$H_s\asymp\lambda_h B_j^*/\bar h$ by
\eqref{e:one-wave}. Thus $h^2\log H_s=
-F_\dagger+O(h^2L)$ by \eqref{e:wave-normalize}
and \eqref{e:axis-slope-gain}. At $s_2$ the
energy estimate gives $h^2\log H_s=-F(s_2)+O(h)$,
since $\log N_s-u=O(1/h)$ by the proof of
\eqref{e:one-rates}. This gives the formula
for $F(s_2)$. In particular $s_2\gtrsim1$.

It remains to compare the integral up to $F=0.90$
with the one stopped at $s_2$. After $s_2$ it costs
at most $C h^{1/2}N_s(s_2)/H_s(s_2)$ by the first
rate and \eqref{e:one-compact}. The preceding
interval of length $h$ gives at least
$c h^{-1/4}N_s(s_2)/H_s(s_2)$, which also absorbs
the exponentially small tail. Indeed $D_h\gtrsim h^{1/4}$ and
$|(\log W)'|\lesssim1/h$ by the physical current
bounds, since $P^\circ$ is Lipschitz in the
target. Now use $\dd\lambda/\dd s=N_s^2/H_s$
and \eqref{e:one-compact} up to $s_2$.

\smallskip\noindent\emph{The gradient lines.}
The sign $\sigma$ depends eventually only on
the direction of $b$. Indeed use \eqref{e:one-flag}
and $\mathcal P_1\sim d_1\pi_{j,\zeta}/N_0$
with the nonzero limiting transverse quotient
in Theorem~\ref{t:all-rays}.
The starting point in \eqref{e:one-gradient}
exists uniquely by \eqref{e:one-compact}
on the central characteristic. The same
estimates continue the line back to the graph.
Both $s$ and $F$ increase at comparable rates
there and on the actual ray up to $s_2$.
At $s_2$ the ray has $|\xi+\sigma t_a|=O(h)$.
Indeed its longitudinal sign there is $\sigma$
by persistence and \eqref{e:one-wave}. At small
fixed $T$ both coordinates are $O(h/L)$, so
integrate back as in \eqref{e:one-cost}, using
the $O(h)$ integral of $1-u_3^2$ just proved.
The corresponding foot of the characteristic
is away from zero on the graph. Hence at the
later end of their common $F$ interval the two
curves differ by $O(h)$ in $r,l$.

Use a subscript $0$ for the gradient line.
For the ray let $\psi=\operatorname{arctanh}u_3$.
In \eqref{e:one-rates} the errors are $O(h)$
by the bounds on the area rates, their first
derivatives and the currents in the proof of
\eqref{e:one-cost}. The rapidity equation thus gives
\[
          f^2\,\frac{\dd r}{\dd F}
                    =1+h^2\frac{\dd\psi}{\dd F}+O(h).
\]
Here the errors in the velocities of the feet
relative to $q r_x(1+u_3)$, $-q l_x(1-u_3)$
are smaller than $h$ by \eqref{e:angular-early}.
Set
\[
       D=\int_{r_0}^r f(x,\min(l,l_0))^2\,\dd x .
\]
Both the horizontal segment and the corresponding
vertical one through $\max(r,r_0)$ lie in the
future of the entering graph, including at the
lower end of the common interval.
For small separations $|D|\asymp |r-r_0|
\asymp|l-l_0|$ by \eqref{e:one-compact} on
the common level. Since $\partial_l f$ is bounded,
\[
           \frac{\dd}{\dd F}(D-h^2\psi)=O(|D|+h).
\]
The short segments here stay in $F<0.90$ by
the fixed margin at $F_\dagger$. Integrating
backwards gives $|D|\lesssim h$ throughout.
Consequently $W$ and $D_h$ are comparable on
the two curves, using the same derivative bound
for $\log W$ in both foot coordinates. The endpoints
of the two $F$ intervals differ by $O(h)$, since
$F=O(h^2 L)$ on the graph by the lapse formula.
Any excess can be absorbed using an adjacent
interval of length $h$ by the same comparisons.

Here we have compared the entire interval
from the graph to $s_2$, including $0\le s\le s_1$.
Indeed on this early part $W\gtrsim h^{-1/2}$,
using $|Q_\infty-Q|$ for $w\le0$ and
$e^{\widehat P}$ for $w\ge0$ as in the proof
of \eqref{e:one-amount}. The polynomial errors
in the two momentum components there are
therefore negligible relative to $BW$.
Thus the sum of the two integrals on the left of
\eqref{e:one-amount} and \eqref{e:one-reduction}
is comparable to the right hand side of
\eqref{e:one-reduction} integrated over the entire
gradient line in $\dd F$.
If $W\le1$ anywhere on the line, an interval of
length $h$ already gives at least $c h^{-1/4}/B$
in the unscaled integral, and as much in
\eqref{e:one-test}. This tends to infinity.
Otherwise the denominator is comparable to $W$.
This proves \eqref{e:one-test}.
\end{proof}
\section{The full range of curvature at a single endpoint}
\label{s:all-spectra}

There are three different limiting signals from
the region where the speciality index first
becomes large. The two incident directions see
opposite arguments of the same polynomial. The
geodesic of zero asymptotic momentum sees a
rational function instead. We can prescribe the
phases so that all three signals give the full
range of the speciality index.

\begin{theorem}\label{t:all-spectra}
For each datum of Theorem~\ref{t:central-observers}
and each sequence $a_j\in J$ there is a Cantor
family of distinct terminal pasts $P$ with the
following simultaneous properties.
\begin{enumerate}
\item Every future inextendible causal geodesic
with chronological past $P$ has finite future
affine length and the whole Riemann sphere as
the cluster set of $\SI$ at its endpoint. Its
transverse passages and era endings give dense
sets of values on the two cuts $(-\infty,0)$
and $(1,\infty)$ on every tail. The limits and
crossings can all be taken with $|\II|\to\infty$.
\item Every future inextendible causal curve in
$\overline P$ has the arbitrarily long strings,
era endings and both signs of unbounded
Kretschmann scalar in
Theorem~\ref{t:causal-passages}. The step
amplitudes are $\eta_j^2=a_j+o(1)$, numbering
from a common late step.
\end{enumerate}
In particular every point of $P$ admits a
maximizing timelike ray with all these properties,
and every point of $\partial P$ admits such
an achronal light ray. On every spacelike Cauchy
surface an arbitrary continuous field of future
causal directions gives the geodesics of part 1
from a continuum of points.
\end{theorem}

\begin{proof}
\emph{The three readings.}
Use $\sigma_j=-\sgn\cos\varphi_j$ as the auxiliary
sign in \eqref{e:central-signed}, independently
of the geodesic. Let a subsequence have limiting
phases $(y_j,y_{j+1})\to(y,\bar y)$ there, with
$y,\bar y$ finite and $\bar y\ne0$. Pass also
to constant values of $\sigma_j,\iota_j$.
At $T=1/(Lv)$ in \eqref{e:profile-scale}, put
\[
          c_j(v)=-\sigma_j X/T,\qquad
               L=\log(1/h).
\]
On compact subintervals of $0<v<\infty$ we have
the following $C^1$ limits,
\begin{equation}\label{e:all-sides}
  c_j(v)\longrightarrow c=
    \begin{cases}
      \epsilon & b\notin V_1 ,\\
      \epsilon\,\sgn\bar y & b\in V_1\setminus\{0\},\\
      0 & b=0 .
    \end{cases}
\end{equation}
Here $\epsilon=\pm1$ is fixed by the geodesic,
independently of the chosen subsequence.

For the first line use \eqref{e:null-next}
and Theorem~\ref{t:all-rays}. The actual sign
and the auxiliary one both change by the factor
$-\epsilon_2$. For the other lines use the
velocity estimates in the proofs of
Corollary~\ref{c:all-wave} and Proposition~\ref{p:one-flag}.
They give
\[
      -\dd X/\dd T=\mathcal P_{2,j+1}/\mathcal E_{j+1}
                                  +O(T^{3/4})+o(1)
\]
down to $s_*$. Indeed the estimate for the frame
components in the proof of \eqref{e:one-wave}
uses the integral of $T^{3/4}$ in logarithmic
time, and the boost has this same bound up to
$o(1)$. The errors from the transverse velocities
in the coordinate speed are exponentially small
by \eqref{e:causal-wave} and its proof. Integrate
from $s_*$ where $|X|+T$ is exponentially small.
This gives the last line and reduces the middle
one to a sign calculation.

On the exceptional line off zero,
$\mathcal P_{1,j}$ has constant sign at late
entries. In fact the signed version of the
coframe calculation in \eqref{e:stretch-transfer}
gives
\[
       \sgn d_{1,j+1}=\sgn(d_{1,j} E_2^\zeta).
\]
The $A$ component of the coframe divided by $F_j$
at $s_*$ has leading term
$(\sgn d_{1,j})b_j^{-1}\dd\zeta$ by
$d_1 L^{-t}\dd y$ in that proof. It keeps this
sign at $s_f$ and becomes the first component
in the new axes, since the terminal rotation
costs $o(1)$. Evaluate on the new $\zeta$ column.
Now $\pi_{j+1,\zeta}\sim\bar h^{3/2} E_2^\zeta
\pi_{j,\zeta}$ and $\mathcal P_{1,j}\sim
d_{1,j}\pi_{j,\zeta}/N_{0,j}$ by the proof of
\eqref{e:one-flag}. Since $|\sin\varphi_{j+1}|$
stays away from zero, \eqref{e:one-position} gives
\[
      \frac{\sigma_j\mathcal P_{2,j+1}}{\mathcal E_{j+1}}
        =\iota_{j+1}\epsilon_{2,j}\,
                 \sgn(\mathcal P_{1,j+1})\,\sgn\bar y+o(1).
\]
Both $\iota_j$ and $\epsilon_{2,j}$ alternate,
proving \eqref{e:all-sides}.

We claim that with the angle $\theta$ of
\eqref{e:speciality-angle} for $(y,\bar y)$ and
some $r_0>0$, the three limiting indices are
\begin{equation}\label{e:all-indices}
   \begin{aligned}
     \SI&\longrightarrow F_c(w),\qquad
                     w=r_0 e^{i\theta}v ,\\
     F_1(w)&=G(w)^2,\qquad F_{-1}(w)=G(-w)^2,\qquad
     F_0(w)=\frac{(1-w^2/2)^2}{(1-w^2/3)^3}.
   \end{aligned}
\end{equation}
Convergence holds through one derivative on
compact intervals avoiding poles. On these
intervals $\Delta|\partial_\lambda v|$ is bounded
below, where the derivative is in affine parameter.

In fact put $s_h=s$ of \eqref{e:amplitude-axis}
and use $M$ in area lapse units as in
\eqref{e:amplitude-matrix}. At a general position
in the cone, \eqref{e:amplitude-cone} and
\eqref{e:amplitude-weyl} give
\[
 \frac{M}{m_0 T^2}
    =\diag(1,-2,1)+
       \frac{\sigma_j L s_h v}{2m_0}
       \begin{pmatrix}
            c_j&i\sigma_j&0\\ i\sigma_j&0&0\\0&0&-c_j
       \end{pmatrix}
       +o(1).
\]
Indeed only the diagonal correction uses $-Xs_h$,
while the off-diagonal uses $-T s_h$ from $T U_X$.
The estimates apply through one derivative by
\eqref{e:milne-regular} and \eqref{e:all-sides},
including at the sides of the cone. The comparison
with the actual curvature along the curve has
exponentially small error as in
\eqref{e:causal-wave} and \eqref{e:amplitude-matrix},
since $1/T=O(L)$ and the transverse coordinate
speeds are exponentially small in the unscaled
labels.

After conjugation if $\iota_j=-1$, the coefficient
of the matrix tends to $w$ by the calculation
of \eqref{e:speciality-coefficients}. This uses
only the two finite limiting phases. The quadratic
trace and determinant after division as above
therefore tend to
\[
           6-2(1-c^2)w^2,\qquad
             -2+(1+2c^2)w^2-c w^3 .
\]
This proves \eqref{e:all-indices}. Away from poles
$|\II|\to\infty$ by $|m_0|\asymp1$ and the area
lapse estimate $N_{\rm area}\asymp\lambda_h T$
from \eqref{e:wave-metric} and the small current
bounds in \eqref{e:milne-currents}. Indeed
$\widehat P$ is bounded at $s_*$ and the integral
of the current bound in logarithmic time is
bounded. The same applies to the change of $u$
in \eqref{e:angular-metric}. Finally
$\dd v/\dd s\asymp1$ here by \eqref{e:causal-wave},
and the logarithmic rate \eqref{e:ideal-rate}
in $s$ units is bounded for a further fixed
time interval by the same small current bounds.
Integrate over this interval to obtain the claimed
affine estimate.

\smallskip\noindent\emph{Choosing the phases.}
In each of the open intervals $(-\pi/2,0)$ and
$(0,\pi/2)$ choose a sequence of angles dense
on every tail, and interlace them. At selected
steps $j$ with gaps tending to infinity prescribe
for the next angle $\theta^*$ the two targets
\[
   y_j=-\arsinh\big(e^{\pi a_j/2}\tan\theta^*\big),
       \qquad y_{j+1}=y_j+(\sgn y_j)d(a_j) .
\]
This gives $\theta=\theta^*$ in
\eqref{e:speciality-angle}, with
$\sgn y_{j+1}=-\sgn\theta^*$.
Include zero targets halfway through the gaps.
Use the block interpolation in the proof of
Theorem~\ref{t:speciality-range}, on each side
of each zero. Choose the gaps large enough
that the sum of the moduli of the end targets
divided by the block length tends to zero.
The correction to each signed increment is then
$o(1)$ even though the targets can be unbounded.
Theorem~\ref{t:central-rapidity} gives the required
choices, with the two separated alternatives
of \eqref{e:record-select} at every step.

The zero targets give part 2 as in
Theorem~\ref{t:causal-passages}. For each fixed
angle interior to either of the two intervals
we can extract selected steps whose prescribed
angles approach it and on which the amplitudes
converge. These give finite limiting pairs with
$\bar y\ne0$. The first and last lines of
\eqref{e:all-sides} therefore give all radial
directions in the right half plane up to closure
for their respective functions in \eqref{e:all-indices}.
In the middle line we may use just the interval
of angles on which $c=1$.

\smallskip\noindent\emph{Images and real crossings.}
For $G(w)^2$ each of the two open quadrants
on the right suffices. For example every $R$
in the open upper half plane has a solution of
$G(w)=R$ with $x=\Re w>2$, $b'=\Im w>0$.
Indeed no such root can leave this region while
$R$ stays there, since $\Im G(2+i b')=-(b')^3/2$,
and a positive real value perturbed slightly
upwards gives one. Use the square root in that
half plane, and conjugate for the other quadrant.
This gives a dense image. For either cut the
roots with $x>2$ in the proof of
Theorem~\ref{t:speciality-range} can also be
taken with either sign of $b'$, and give
transverse crossings.

For $G(-w)^2$ use $G$ on the left half plane.
Every value $R$ with $\Re R\le0$ has a root
there since $\Re G(i b')=1+3(b')^2/2$ and
negative real values have a negative root.
For the negative cut take $R$ purely imaginary
and nonzero. At the resulting root $x+i b'$
we have $3(b')^2=x^2-2x-2$. By the radial
derivative formula in the same proof, transversality
fails only if $x^2-(b')^2=2$, hence $x=-2$.
For a value $l>1$ take $R=\sqrt l$.
The only real root exceeds three, so the
conjugate pair has negative real part. These
roots give transverse crossings since $x b'\ne0$.

For $F_0$ the squares of the arguments fill
a dense set in the complex plane. The rational
function $f(x)=(1-x/2)^2/(1-x/3)^3$ maps the
sphere onto itself. For $l$ on either cut
$f(x)=l$ has a single real root $r>2$ and a
nonreal pair, by differentiation on the real
axis. At either nonreal root $x$ the logarithmic
derivative is
\[
         x f'(x)/f(x)=-x^2/((2-x)(3-x)).
\]
It is real only if $12\Re x=5|x|^2$. By the
sum and product of the three roots,
\[
           12\Re x-5|x|^2
               =\frac{(r-6)(4r-9)}{(r-2)^2}.
\]
Thus here too only finitely many values need
be omitted for transverse crossings.

Convergence in \eqref{e:all-indices} gives
the asserted crossings by persistence of a
simple zero, and the full cluster set by
closedness. Apply Theorems~\ref{t:ideal-past}
and~\ref{t:launch-field}, using the two alternatives
as in Corollary~\ref{c:launch-prescription}.
\end{proof}
\subsection{Passages in every pair of consecutive steps}
\label{s:every-pair}

In fact no choice of phases is necessary to get
infinitely many passages and endings on all the
light rays at once. The same is true for massive
observers with a single possible exception.

\begin{theorem}\label{t:every-pair}
Fix any central chain as in Theorem~\ref{t:universal-wave}.
There is a set of steps, meeting each sufficiently
late pair of consecutive steps, on which the
following hold for every geodesic of this terminal
past with $b\ne0$. The starting index may depend
on the geodesic.
\begin{enumerate}
\item For each $m$ one sees the $m$ consecutive
passages of Theorem~\ref{t:central-passages}
and a transverse ending as in
Theorem~\ref{t:central-eras}, with the lower
bounds there. At some point with $\II\ne0$
one has $|\SI|\ge e^{c/h^2}$ for a fixed $c>0$.
\item On two intervals each of length bounded
below in $-\log\Delta$, the Kretschmann scalar
has opposite signs, with
\begin{equation}\label{e:every-pair}
   \Delta^\alpha |K|=
      \begin{cases}
         h^{-4+o(1)},& b\notin V_2,\quad\alpha=2,\\
         h^{-8+o(1)},& b\in V_2\setminus V_1,\quad\alpha=2,\\
         h^{-8+o(1)},& b\in V_1\setminus\{0\},\quad\alpha=3 .
      \end{cases}
\end{equation}
\end{enumerate}
In particular all these geodesics satisfy
\eqref{e:affine-signs}. For $b\notin V_1$
one can take every late step.
\end{theorem}

\begin{proof}
Choose the steps with $|\sin\varphi_{j+1}|\ge c_0$
for $c_0>0$ sufficiently small. They meet every
late pair by \eqref{e:central-add}. For $b\notin V_1$
the incident comparison on all steps was proved
in Theorem~\ref{t:all-rays}. On the punctured line,
at the selected steps
\[
       \mathcal E_{j+1}=\bar h^{-1}h^{o(1)},\qquad
         |\mathcal P_{2,j+1}|/\mathcal E_{j+1}
                                 =1+O(\bar h^{3/2})
\]
by \eqref{e:one-flag}, \eqref{e:one-position}
and \eqref{e:phase-away}. Indeed $B_j^*$ and
its inverse are $h^{o(1)}$. Thus on each extraction
as in \eqref{e:one-wave} we have $v_1=m=0$ there
and $v_2=\sigma=\pm1$. The limiting geodesic
is the incident ray $X=-\sigma T$.

On compact intervals of positive $T$ the
remaining affine length and its derivative in
$T$ satisfy
\begin{equation}\label{e:every-time}
    \Delta\asymp |\dd\lambda/\dd T|\asymp
     \begin{cases}
       \lambda_h^2/(l_h p_j),& b\notin V_1,\\
       \lambda_h/\mathcal E_{j+1},&b\in V_1\setminus\{0\}.
     \end{cases}
\end{equation}
For the first estimate use $N_s\asymp\lambda_h$,
$H_s\asymp q p_j\asymp l_h p_j$ and
\eqref{e:causal-wave}.
The tail beyond small fixed
$T$ costs at most a constant times its initial
affine density in $s$, by the negative rate
there in the proof of \eqref{e:ray-universal},
then in $v$, and \eqref{e:ideal-affine}.
On the line use Proposition~\ref{p:one-flag},
including its normalization of the tangent.
In the model on the incident ray there are
fixed intervals of either strict sign of the
Kretschmann scalar, by the proof of
Corollary~\ref{c:central-both}. Hence
\eqref{e:every-pair} follows by \eqref{e:past-scale}
and $p_j=h^{1+o(1)}$ or $h^{3+o(1)}$ in the
first two cases.

On the smaller scale $T=1/(Lv)$, $L=\log(1/h)$,
the proof of \eqref{e:all-sides} gives
$X/T\to-\sigma$ through one derivative on
compact positive $v$ intervals. This only uses
the convergence of the longitudinal velocity,
even if the signed phases are unbounded.
The matrix calculation leading to
\eqref{e:all-indices} thus gives the incident
profile \eqref{e:amplitude-curve} for this side,
including $\Delta|\partial_\lambda v|\gtrsim1$.
The proofs on the two scales in
Sections~\ref{s:central-passages} and~\ref{s:central-eras}
now give the stated crossings. The margins can
be taken uniform by extraction as in those proofs.

For the large values on the line we record the
accuracy near the side. For some $\gamma>0$,
down to $s_*$ in the sense of decreasing $T$,
\[
       \left|\frac{\dd X}{\dd T}+\sigma\right|
                       \lesssim T^{3/4}+e^{-\gamma/h^2} .
\]
Indeed the errors in the comparison of
\eqref{e:one-wave} at $s_*$ are bounded by
$C((1+\Pi)\chi+\bar h^{1/2})$, by the estimates
at the successor above. The integrated errors
to small $T$ cost $O(T^{3/4})$ plus an exponentially
small term. Use also the boost estimate in
Corollary~\ref{c:all-wave} and the two speed
identities following \eqref{e:causal-wave}.
Thus, taking $b_0>0$ small enough,
\[
      X/T=-\sigma+O(T^{3/4}),\qquad
                  e^{-b_0/h^2}\le T\le L^{-3/2},
\]
since the endpoint errors at $s_*$ are exponentially
small. Off the line the exponential accuracy
proved in Theorem~\ref{t:all-rays} suffices.

By \eqref{e:milne-currents} the displacement
from $X=-\sigma T$ costs $O(L^{-1}T^{7/4}+T^3)$
in \eqref{e:amplitude-matrix}. In fact the
leading change is $-s_h(X+\sigma T)$ in $U$
with $|s_h|\lesssim L^{-1}$. The comparison
in that formula applies at the actual point,
using the exponential accuracy on the parameter
strip as in Corollary~\ref{c:all-wave} and
decreasing $b_0$ to absorb powers of $1/T$.
The determinant and quadratic trace argument
following \eqref{e:amplitude-matrix} therefore
gives the asserted lower bound for $|\SI|$.
\end{proof}
\subsection{Independence of the curvature readings in affine time}
\label{s:all-independent}

The large range of $\SI$ is compatible with many
possible relations between the two complex traces.
The individual waves exclude even polynomial
relations involving the time at which each
measurement is made.

\begin{theorem}\label{t:all-independent}
At the endpoints constructed in
Theorem~\ref{t:all-spectra} the following hold.
\begin{enumerate}
\item On every future inextendible causal curve
in $\overline P$, every nonconstant real polynomial
in the four real curvature readings of
\eqref{e:wave-algebra} is unbounded in modulus
on every tail.
\item On every such geodesic the five readings
\eqref{e:wave-algebra} are algebraically independent
on every tail.
\end{enumerate}
Part 2 holds at \emph{every} central endpoint
of Theorem~\ref{t:universal-wave} if $b\ne0$.

In fact fix any such geodesic and any nondegenerate
compact interval $J_0$ in $T>0$. On a sequence
of steps, normalize
the affine parameter to have range $[0,1]$ on
$J_0$ and multiply $\II,\cJ$ by
$\lambda_h^4,\lambda_h^6$, respectively. For
each degree bound $n$, the resulting five readings
$z$ on every sufficiently late step of this sequence
satisfy
\begin{equation}\label{e:all-independent}
        \max_{J_0}|P_n(z)|\ge c(J_0,n)>0
\end{equation}
for every real polynomial of degree at most $n$
whose coefficient vector has norm one.
\end{theorem}

\begin{proof}
For part 1 use the steps with zero phase
targets in the construction. On any extraction
the limiting matrix $M$ in area lapse units
depends only on $t=aT$, up to conjugation,
as in Theorem~\ref{t:causal-passages}.
Let the highest weighted part of the polynomial
have degree $d_0$ as in \eqref{e:past-polynomial}.
By Proposition~\ref{p:wave-algebra} this part
is nonzero on the incident ray at some $t$ of
the interval. Evaluating on $M$ instead of the
physical Weyl tensor only multiplies its value by
the area lapse to power $2d_0$. Thus the lower
bound persists on a smaller interval throughout
the cone. In the actual spacetime, after multiplying
the polynomial by $\lambda_h^{2d_0}$, the lower
weighted parts tend to zero uniformly there.
The comparison across \eqref{e:causal-wave}
proves the assertion.

For $b\ne0$ take the steps of
Theorem~\ref{t:every-pair}. On each extraction
the limiting geodesic is one of the incident
rays. The normalized affine parameters converge
to the corresponding affine parameter of this
ray. Indeed in the parameter $T$ the logarithmic
derivative of $|\dd\lambda/\dd T|$ is given by
the $T$ component of the connection evaluated
twice on the velocity. Use $C^1$ convergence
of the metric and curve. Proposition~\ref{p:wave-algebra}
and compactness of the coefficient sphere now
give \eqref{e:all-independent}. The changes in
the five variables are invertible affine changes,
so a polynomial relation is impossible on any tail.

\smallskip\noindent\emph{The clock of the geodesic at rest.}
For $b=0$ we use the steps in part 1 again.
By Corollary~\ref{c:all-wave}, after a possible
reflection and constant rescaling the limiting
geodesic in the base is that of
\[
        S(-\dd t^2+\dd x^2),\qquad
          S=e^{2\upsilon+x}F/F(0),\qquad x(0)=x'(0)=0,
\]
with $F,g,u,\ell,d$ of Proposition~\ref{p:wave-algebra}.
Use the derivation $\partial=t\,\dd/\dd t$,
now with $K_0=\mathbb C(t,u,\ell)$, a rational
function field. With $v=x'$ and $C=2d+\ell g/F$
the geodesic equation gives
\begin{equation}\label{e:all-rest-clock}
   \partial v=-\tfrac12(1-v^2)(t+C v),\qquad
         \partial S/S=C+t v .
\end{equation}
The proper time from zero in these units is
\[
                 -2v\sqrt{S/(1-v^2)}
\]
by differentiation. We show that $v,S$ are
algebraically independent over $K_0$.

First the only algebraic solutions of the
velocity equation over $K_0$ are $1,-1$.
Otherwise expand all branches of such a solution
at $\ell=\infty$ in Puiseux series over an algebraic
closure of $\mathbb C(t,u)$. Each logarithmic
derivative has degree at most one there by
\eqref{e:wave-derivation}, whereas $C$ has
degree two. From
\[
         \frac{\partial(v\mp1)}{v\mp1}
                          =\tfrac12(v\pm1)(t+C v)
\]
we see that $v$ cannot have positive degree
or a nonzero constant limit. For negative
degree $p$, $\partial v$ has degree at most
$p+1$. Comparing with $t+C v$ gives $p=-2$
and $v\sim-t/C$. Two distinct branches are
impossible since the logarithmic derivative
of their difference would then have leading
term $-C/2$. Hence the solution is rational.

Over $\mathbb C(t,u)$ the polynomial $C$ in
$\ell$ has two simple roots, since
$(g/F)^2-t^2 F^2\ne0$. At a finite pole of
$v$ of order $k$ the left side of its equation
has pole order at most $k+1$. The right side
has order $3k$ away from the roots of $C$, and
$3k-1$ at a root if $k>1$. Hence the denominator
divides $C$. The equivalent at infinity forces
$v=-t/C$. This would be constant along the
derivation, whereas $\partial C=t^2+\ell^2/F^2$
differs from $C$. This proves the first claim.

If $S$ were algebraic over $K_0(v)$, its norm
would give a rational function $R$ with
$\partial R/R=n(C+t v)$, $n>0$. Every zero
or pole at a finite value of $v$ over the algebraic
closure of $K_0$ would have to follow the velocity
equation, by factoring and taking the logarithmic
derivative. Thus $R=A(v-1)^i(v+1)^j$ with
$A\in K_0^\times$. The quadratic coefficient
in $v$ gives $i+j=0$ and then the linear one
gives $i C=nt$, impossible.

Now the four curvature components in this
placement have $w=(1-i g)/F$ up to conjugation
as in Proposition~\ref{p:wave-algebra}. Their
scale factor $R$ there is proportional to
$1/(t^2 S)$. The same differential calculation
proves their independence. The proper time
squared is nonconstant rational in the additional
independent variable $v$, proving independence
with the affine parameter. This completes
\eqref{e:all-independent} also for $b=0$.
\end{proof}
\subsection{Growth in each complex direction}
\label{s:phase-growth}

The three powers in \eqref{e:ray-powers} persist
even if we count only the large positive values
of the Kretschmann scalar, or only its large negative
values. More generally we can prescribe an arbitrarily
narrow sector for a complex curvature measurement.

\begin{theorem}\label{t:phase-growth}
The endpoints in Theorem~\ref{t:all-spectra} can be
chosen so that the following hold simultaneously
for every nonconstant complex polynomial
\[
      A(\II,\cJ)=\sum a_{ik}\II^i\cJ^k
\]
and every nonempty open arc $U$ of the unit circle.
Put $F=|A|\one_{\{\operatorname{ph}(A)\in U\}}$,
with value zero at zeros of $A$.
\begin{enumerate}
\item On every future inextendible causal curve in
$\overline P$, $F$ is unbounded on every tail.
\item On each such geodesic
\begin{equation}\label{e:phase-growth}
   \limsup_{\Delta\downarrow0}
       \frac{\log(1+F)}{\log(1/\Delta)}
      =D=\max_{a_{ik}\ne0}
        \begin{cases}
            (22i+32k)/9 & b\notin V_2,\\
            (30i+44k)/11 & b\in V_2\setminus V_1,\\
             4i+6k & b\in V_1 .
        \end{cases}
\end{equation}
The integral of $F^p$ in affine time is finite for
$0<p<1/D$ and infinite for $p>1/D$.
At $p=1/D$ it is finite off $V_2$, and on
$V_2\setminus V_1$ it is finite exactly when
all terms attaining $D$ have $i>0$. It diverges
for $b=0$.
\item With $d=\max_{a_{ik}\ne0}(2i+3k)$ we have,
on every diamond $I^+(p_0)\cap P$ with $p_0\in P$,
\begin{equation}\label{e:phase-volume}
  \int F^p\,\dd V_{\g}<\infty
         \quad\Longleftrightarrow\quad p\le 5/(3d),
                 \qquad p>0.
\end{equation}
The logarithmic test \eqref{e:past-logarithms}
holds at equality.
\end{enumerate}
All these conclusions hold also for
$F=(\Re(e^{i\theta}A))_+$ for every $\theta$.
\end{theorem}

\begin{proof}
In the choice of phases in Theorem~\ref{t:all-spectra}
reserve an additional subsequence of steps on
which $a_j\to a_*\in J$ and both orientation signs
$\iota_j,\sigma_j$ are fixed. This is possible
by taking a fixed residue class modulo four
and passing to a sufficiently sparse subsequence.
On it prescribe targets for $y_j$ dense in $\RR$
on every tail, with $y_{j+1}=y_j+d(a_j)$ in
the notation of \eqref{e:central-add}. Make
the gaps large enough to accommodate all
targets with the same interpolation argument.
Thus we can obtain every finite limiting pair
$(y,y+\delta)$ with $\delta=d(a_*)>0$, including
the placements in \eqref{e:wave-height}. This
single choice will work in all three assertions.

\smallskip\noindent\emph{The whole cone.}
Write $\alpha(y)=\arctan(\sinh y)$.
We show that for suitable $y$ and some fixed
small interval of positive $t=aT$, throughout
$|x|\le t$ the value of the part $A_d$ of
highest weight on the limiting wave is nonzero
with phase in $U$.
Factor
\[
       A_d=(\II^3-6\cJ^2)^m A_0,\qquad d_0=d-6m,
\]
taking $m$ maximal. Then $A_0(6,-6)\ne0$.
Indeed the kernel of restriction to
$(6z^2,-6z^3)$ is generated by the factor in
parentheses, by division in $\cJ$ and parity.
Use the traces of $M$ in area lapse units,
which gives the same phase. Up to a fixed
conjugation of these traces, the calculation
in \eqref{e:peak-matrix} with general $x$ as in
\eqref{e:universal-angle} gives, with
$m_1=M_{33}$ and $V_\perp$ as in the proof of
Proposition~\ref{p:discriminant-peak},
\begin{equation}\label{e:phase-apex}
 \begin{aligned}
    w&=e^{-i\alpha(y+\delta)}+O(t),&
    m_1&=-\tfrac14 w^2t^2(1+O(\delta+t)),\\
    9m_1^2-V_\perp&=\tfrac1{16} w^2t^6(1+O(\delta+t)),&
    16\operatorname{Disc}M&=V_\perp(9m_1^2-V_\perp)^2 .
 \end{aligned}
\end{equation}
In fact $w$ at the origin is
$(\sech y-i(\sinh\delta+\tanh y\cosh\delta))/
(\cosh\delta+\tanh y\sinh\delta)$.
The discriminant calculation uses only the
form of the matrix and $|w|=1$.
The errors in the two relative estimates have
continuous limits as $t\downarrow0$, independent
of $x$ in the cone, by analyticity after division
by the indicated powers.

Since the two traces divided by $m_1^2,m_1^3$
tend to $6,-6$, and their discriminant factor
is $2\operatorname{Disc}M$, the limiting
phase of $A_d$ has a continuous argument
on $-3\le y\le3$ of the form
\[
       C\pm(8m+2d_0)\alpha(y+\delta)
                                  +O((m+d_0)\delta) .
\]
The error has an absolute constant, since only
the powers of $m_1$ and of the discriminant
contribute to it. Now $8m+2d_0\ge4$. The
change of argument between the two ends has
modulus greater than $2\pi$ for sufficiently
small $\eta_0$, independently of the polynomial.
Choose a phase interior to $U$, and then the
desired positive time interval by continuity.

On the corresponding subsequence, throughout
this interval along all the causal curves,
$F\gtrsim\lambda_h^{-2d}$ by \eqref{e:causal-wave}
and convergence to the wave. The lower weight
terms disappear after multiplication by
$\lambda_h^{2d}$. This proves part 1, and
for $b=0$ gives divergence at the critical power
in part 2 since the interval has proper duration
comparable to $\lambda_h$ by Corollary~\ref{c:all-wave}.
It gives part 3 as well. Indeed take the centre
time of this interval for $T_0$ in the disjoint
boxes after \eqref{e:past-separation}. We recover
the same lower bound for the volume integral
as in that proof on the chosen subsequence.
All the strict divergence tests there have
individual contributions tending to infinity,
and the upper bounds hold on all steps.

\smallskip\noindent\emph{The change of direction off the line.}
All upper power and convergence bounds in part 2
follow term by term from
$|\II|\lesssim W_+^2$, $|\cJ|\lesssim W_+^2 W_-$,
Corollaries~\ref{c:spectrum-integral} and~\ref{c:second-integral},
and \eqref{e:ray-universal} on $V_1$. We prove
the matching lower bounds.

Off $V_1$ put $n=3$ off $V_2$ and $n=5$
otherwise. Take the interval
\[
       1\le e^{-T'}/(h\bar h^n)\le 2
\]
of the proofs of the two corollaries.
In the fixed orientation, with $z=e^{i\alpha(y+\delta)}$,
we have
\begin{equation}\label{e:phase-switch}
       N^4\II=(2+o(1))l^2z^2,\qquad
       N^6\cJ=(-3+o(1))l^4z^4,\qquad
                      l=3^{1/3}\bar h .
\end{equation}
Here $N$ is the area lapse, comparable to
$N_v\asymp S_j\bar h^{n+3}$. Indeed at the next
entry $|\bar x|\sim3^{1/3}$ by
\eqref{e:all-second} and the ordinary incident
comparison. The argument following \eqref{e:phase-entry}
therefore applies, using only the position and
speed bounds of \eqref{e:central-beam-final}
and $T'\ge3\log(1/\bar h)-O(L)$ with
$L=\log(1/h)$. In its matrix
the quadratic trace and three times the determinant
are asymptotic to $U_{\rm E}^2/2,-3U_{\rm E}^4/16$,
respectively, with $U_{\rm E}$ the temporal
Ernst current. Its square has phase $z^2+o(1)$
by the calculation after \eqref{e:phase-away}.

A single monomial dominates. Take among the
maximizers of \eqref{e:phase-growth} the one
of largest $2i+3k$. Indeed the exponent of
$1/\bar h$ in its modulus is $(n+6)D$ and
the remaining factor is comparable to
$S_j^{-2(2i+3k)}$, with $S_j=h^{8+o(1)}$.
The two exponents determine $i,k$. Hence
the phase tends to
\[
     \operatorname{ph}((-1)^k a_{ik})\,
                    e^{i(2i+4k)\alpha(y+\delta)} .
\]
This covers a dense set on the circle as $y$
varies. Choose a limit interior to $U$.
On this interval $-\log\Delta=(n+6)\log(1/\bar h)+O(L)$
and its length in $-\log\Delta$ is bounded below.
This gives the required powers and divergence
above the threshold. In the second family a
maximizer with $i=0$ necessarily wins the tie.
Its contribution at equality is comparable
to $(B_j^*)^{1/2}$ by the proof of
\eqref{e:second-critical}, bounded below even
on the selected subsequence by \eqref{e:phase-away}.

\smallskip\noindent\emph{The punctured line.}
Here use instead a limiting $y$ with $y+\delta\ne0$
and the interval $A_1L\le t\le A_1 L+1$ of
\eqref{e:ray-logarithmic} in entering harmonic time.
Now $|x_i|\gtrsim1$ by Theorem~\ref{t:one-integral}.
Formula \eqref{e:phase-switch} holds here with
$N=N_t$, $l=h|x_i|$ and $z=e^{i\alpha(y)}$.
Indeed use \eqref{e:flat-weyl} down to entry
as in the proof following \eqref{e:phase-entry}.
There only the size of the initial pair is needed,
here $2h|x_i|(1+o(1))$ by \eqref{e:return-entry}.
The two lapses have ratio $1+o(1)$ by the
clock comparison at the end of
Section~\ref{s:harmonic-slab}, and the turn
through this time is $O_{A_1}(hL)$.
The entering sign disappears
on squaring, as in \eqref{e:central-signed}.

For $A_1$ large enough the term of highest
weight $d$ and least $k$ at this weight dominates,
since $-\log N_t=A_1L+O(L)$ with absolute
constant in the error for late steps.
Again its limiting phase fills a dense subset
of the circle, even with one $y$ omitted.
Making the corresponding choice, on the first
half of the interval we obtain
\[
       \log F\ge 2d A_1 L-O(L),\qquad
       \dd\lambda/\dd t\ge\exp(-A_1 L-O(L)),
            \qquad -\log\Delta\le A_1 L+O(L)
\]
by \eqref{e:ray-logarithmic}, with constants
independent of $A_1$. Letting $A_1$ increase
proves the lower power and integral bounds.
Finally each positive part in the theorem is
bounded by the modulus and dominates a fixed
multiple of the modulus in a suitable open sector.
\end{proof}
\subsection{Prescribing a history near a given launch}
\label{s:transverse-launch}

A single transverse intersection with the rays
of one endpoint suffices to prescribe an entire
future history. This allows the initial surface
to be moved after the solution is known. It also
allows us to vary the launch conditions, for
instance keeping the event fixed and varying
the velocity.

On a smooth spacelike Cauchy surface $\Sigma$,
work in the bundle of timelike velocities or the
bundle of light directions. Write $m=3$ or $2$
for the fibre dimension. For a terminal past $P$
of Theorem~\ref{t:ideal-past} let $\mathcal L^0_P$
denote the open part $b\notin V_2$ of its launch
set in the chosen bundle, as in
Theorem~\ref{t:ray-size}. It has dimension $m$.

\begin{theorem}\label{t:transverse-launch}
Let $\mathcal M$ be a $C^1$ submanifold of
dimension $3+k$ in the launch bundle, $0\le k\le m$.
Suppose it meets $\mathcal L^0_P$ transversely at
a launch $l$. In every neighbourhood of $l$
in $\mathcal M$, for \emph{every} prescribed
sequence $a_j\in J$, there are launches with
all the conclusions of Theorem~\ref{t:all-spectra}.
The endpoints can share an arbitrarily long
initial sequence of observations with $P$.

More precisely put $d=1+k$. For each choice of
the gauges \eqref{e:launch-gauges} there is a
compact set $E$ of these launches, of Hausdorff
and upper box dimensions $d$, satisfying
\eqref{e:launch-measures} with a probability on
$E$. It contains a continuum of compact sets
at pairwise positive distance, each of positive
$d$-volume on an embedded $C^1$ disk of dimension $d$.
The conclusions persist under small $C^1$
perturbations of $\mathcal M$. For any finite
number of such intersections, even on different
surfaces, we can use the same family of endpoints
throughout.
\end{theorem}

For example any open patch of launches containing
a point of $\mathcal L_P$ has such sets of dimension
four for particles of positive mass or three
for light, since $\mathcal L^0_P$ is relatively
dense. In general the measure of the set of
launches meeting the prescription is non-$\sigma$-finite
for both gauges, by the same change of thresholds
as after Theorem~\ref{t:launch-size}.

\begin{proof}
\emph{Transversality at a late observation.}
We first show that a small part of $\mathcal M$
eventually gives a family of covector graphs on
a whole entering box. By transversality we can
write it locally as a family of three dimensional
disks with parameter $a\in\RR^k$ near zero.
Take $l$ on the disk at zero and choose that
disk transverse to $\mathcal L^0_P$. We work
first at the crossing on this disk.

On each late section use spatial position $w_j$
and momentum coordinate
\[
   z_j=T_j^{-1}\pi_j\quad(\mu=1),\qquad
   z_j=T_j^{-1}\pi_j/|T_j^{-1}\pi_j|\quad(\mu=0).
\]
Use local coordinates on the sphere in the latter
case. The rays in $\mathcal L^0_P$ near $l$ have
tangent spaces at the corresponding crossings
of the form
\[
                   \delta w_j=S_j\delta z_j,\qquad
                              |S_j|=o(1).
\]
Indeed \eqref{e:launch-coordinate} gives these
estimates and bounded isomorphisms in $z_j$
between the tangent spaces, uniformly over
sufficiently late indices. In the timelike case
one can pass there from $|b|=1$ to $\mu=1$
by smooth rescaling near the given ray, since
$|b|,\mu$ are both positive.

For variations along the given ray put
$\delta r_j=\delta w_j-S_j\delta z_j$.
We claim
\begin{equation}\label{e:transverse-variation}
    |\delta r_j|\le \bar h^{1/3}|\delta r_{j+1}|,
       \qquad
    |\delta z_{j+1}|\lesssim |\delta z_j|+
                          \bar h^{1/4}|\delta r_{j+1}|,
                \qquad \bar h=h_{j+1}.
\end{equation}
It suffices to check this when $\delta z_j=0$,
by subtracting a tangent vector to the launch
set. For that check use fixed $\pi_j$ at entry.
By \eqref{e:fixed-coordinate-inverse} we have
$|\delta w_j|\le\bar h^{1/2}|\delta w_{j+1}|$.
The covector just before changing coordinates
satisfies
\[
               |\delta\pi^f|\lesssim
                         \|T_j\|\,|\delta w_j|
\]
by \eqref{e:central-beam-cost} along the fixed
ray, with momentum divided by $\|T_j\|$. For
light choose $|T_j^{-1}\pi_j|=1$ at this step.
Undoing the new chart as in \eqref{e:all-difference}
and applying $T_j^{-1} L_j^{-1}$ gives
\[
       |\delta z_{j+1}|\lesssim h_j^{-C}
          \big(|\delta w_j|+
                         \bar h^{1/3}|\delta w_{j+1}|\big).
\]
The final normalization for light has bounded
derivative by \eqref{e:all-sum}. This proves
\eqref{e:transverse-variation} since $h_j^{-C}
=\bar h^{-o(1)}$.

By transversality the tangent of the transported
disk at any one late crossing has
$|\delta z_j|\le C_j|\delta r_j|$.
Thus by \eqref{e:transverse-variation} we may take
$C_{j+1}\le C(\bar h^{1/3}C_j+\bar h^{1/4})$,
giving $C_j\to0$. Consequently the disk is
locally a graph over $w_j$, with
$|\delta z_j|=o(1)|\delta w_j|$. Taking the
unit representative of $z_j$ on the sphere
for light, we have
$|\pi_j|\gtrsim\|T_j\|$ by the nonzero limiting
projection in the proof of Theorem~\ref{t:all-rays}.
Hence \eqref{e:fixed-coordinate-graph} holds with
room. So do the incident and mass conditions there
by the proof of that theorem, using incidence
already at the preceding box.

\smallskip\noindent\emph{From a small disk to a box.}
At some such $j$ we therefore have a family of
graphs on a ball of radius $r>0$ about the crossing,
with all these bounds and with parameters on a
small closed disk. Take the ball inside $H_j$.
Continue first along the original path for $P$.
It suffices to do this at parameter zero and
then decrease the parameter disk for this finite
part of the evolution.

In the successor box lift radial segments starting
at the given crossing by the inverse on the graph.
By \eqref{e:fixed-coordinate-diff} the lift is
regular and by \eqref{e:fixed-coordinate-inverse}
it continues over the intersection of the box
with the ball of radius $\bar h^{-1/3}r$.
Indeed the lifted path stays strictly inside
the original ball. A limiting lift still reaches
the indicated box by the compactness and retreat
used in Proposition~\ref{p:fixed-coordinate}.
The radial lifts are $C^1$ in the target by
local inversion along the segment. The graph
bound and incidence hold again there by the
same proposition. Both the graph and its bounds
are local in this argument. Iteration gives a
graph over a whole box after finitely many steps
since the radii increase until they exceed the
box diameter. One can continue one step further
to have strict margins on this compact box.
The same construction works over the entire
box for all sufficiently small parameters by
finite continuation of the local inverses.
The differential bound in \eqref{e:fixed-coordinate-graph}
can be made smaller by a factor $1/50$ by the
propagation estimate after \eqref{e:central-curve-cone}.
This gives \eqref{e:central-curve-graph} on
integrating over segments in the box.
In these coordinates the map $(w,a)$ back to
$\mathcal M$ is $C^1$ with a $C^1$ inverse on its
image by the disk parametrization and the regular
flow. It is bi-Lipschitz on the compact domain.
The original disks can be taken in any given
neighbourhood of $l$.

\smallskip\noindent\emph{A common set of histories.}
Continue to any later box on the given path.
For finitely many intersections take a box
late enough for all of them. Prepare the phases
and make the choices of Theorem~\ref{t:all-spectra}
there. This works for any incident sign on the graphs,
since we use the auxiliary signs in \eqref{e:phase-away}.
The initial phase at this box is finite, so the
preparation in Section~\ref{s:central-pulses}
takes finitely many steps. At every subsequent
choice use the full lists and the $m_j$ curves
in the proof of Theorem~\ref{t:launch-size}. The
parity and the target for $\eta^2$ in that proof
can be chosen at each vertex for the present
prescription. Even for unbounded target phases,
the increments to be taken lie eventually in
a fixed compact subinterval of $d((\eta_0^2,4\eta_0^2))$.
The additional error $O(m_j/L_j)$ still tends
uniformly to zero by \eqref{e:launch-products}
and its proof. Every graph thus gives a launch
for every path, with the same endpoints for
all graphs. The estimates for the position
case in the proof of Theorem~\ref{t:launch-size}
apply uniformly at each fixed parameter. They
use just the incidence and graph estimates on
the first box and the subsequent inverses.

The position $w(a,\omega)$ in the first such
box depends Lipschitz continuously on $a$,
uniformly over the paths $\omega$. Indeed
use the first derivatives in \eqref{e:sky-inversions}
with $a$ as parameter. To see the bound directly
put $B_j=\sup|\partial_a\pi_j|/|\pi_j|$ on a
graph, differentiating at fixed position.
Before the change of chart the derivatives of
the flow are bounded in position and in momentum
divided by the entering $|\pi_j|$, by
\eqref{e:central-beam-cost}. The mass is fixed.
By \eqref{e:fixed-coordinate-diff}, at a fixed
successor position the derivative in $a$ of
the entering position is thus $O(B_j)$, and
so is the derivative of the divided final
momentum with the divisor frozen. The chart
differential costs at most $C h_j h_{j+1}$ and
$|\pi_{j+1}|\gtrsim h_j h_{j+1}|\pi_j|$,
so $B_{j+1}\le C B_j$. In composing the inverses
the resulting geometric growth is summable
against the products of \eqref{e:fixed-coordinate-inverse}.
This proves the Lipschitz bound first for any finite
string ending at a fixed point, then in the limit.

\smallskip\noindent\emph{Size in the launch bundle.}
We may use a closed parameter cube. Take the
product of normalized volume on it with the
path probability of Theorem~\ref{t:launch-size}
for positions. Map it to $(a,w(a,\omega))$.
This map is continuous by the Lipschitz estimate
and \eqref{e:launch-diameters}, and injective by
the separations used in \eqref{e:launch-prefix}.
Write $\mu$ for the resulting probability on
its compact image $E$.

In a ball centred on $E$ of radius $t$, the
mass is bounded above and below by constant
multiples of $t^k$ times the mass in the
central slice of balls of radii $C t$ and
$c t$, respectively. Indeed we can compare
points on the same paths across slices by
the Lipschitz bound, using parameters within
a sufficiently small multiple of $t$ for the
lower estimate. Thus
\[
      g_{1,d}(t)\lesssim\mu(B_t)\lesssim g_{2,d}(t),
      \qquad
      \mu(B_{5t_j})\lesssim g_{1,d}(t_j)
\]
at the radii $t_j$ of that proof, decreasing
their fixed prefactor if necessary. The disjoint
ball argument there gives the upper box dimension
bound and the lower packing comparison.
The upper mass bound gives the lower Hausdorff
comparison.

For the remaining estimates take the image
of a parameter cube of side $l$ times a prefix.
Cover it by descendants at any sufficiently
late generation, dividing the cube for each
descendant into $O((l/R_n)^k)$ pieces of
diameter at most $C R_n$ for the scale $R_n$
of that descendant. On each piece the image
diameter is $O(R_n)$, so the total cost for
that descendant in $g_{2,d}$ is at most
$C l^k R_n/Q_{n-1}$, bounded by a constant
times its mass over this cube. This proves
the upper Hausdorff bound on these rectangles.
For the upper packing bound sum the lower
mass bound over disjoint balls centred in
the rectangle, letting the largest radius
go to zero. Use compactness of the rectangle.
Both bounds pass to relatively open sets by
dyadic subdivision together with refinement
of prefixes, since the parameter faces of
the rectangles have zero mass. Outer regularity
of $\mu$ now gives the bounds on Borel sets.
All comparisons persist in the original launch
coordinates by doubling.

Finally retain two alternatives at each choice
of curve, with every centre on their lists.
Fix an infinite binary sequence choosing between
them. On each slice the resulting set projects
onto a set of positive length in $\zeta$ by
Proposition~\ref{p:central-length} and
\eqref{e:central-curve-cone}. On the product
it is a Lipschitz graph over $(a,\zeta)$, by
first moving along a fixed path to compare two
points in one slice. Its projection has positive
$d$-volume by Fubini's theorem. Extend the graph
function componentwise as a Lipschitz function
and take a compact subset of the projection
of positive measure in the interior of the
parameter cube where it is differentiable, the
derivative is continuous and the first order
remainders are uniformly $o(|\delta(a,\zeta)|)$.
This is possible by Rademacher's, Lusin's and
Egorov's theorems. The $C^1$ Whitney extension
theorem gives the required disk after restriction
to a small ball retaining positive measure.
Distinct sequences give disjoint compact sets.
Persistence follows by continuing the initial
transverse intersection.
\end{proof}

\begin{corollary}\label{c:transverse-launch}
Fix $P$ and $\Sigma$ as in Theorem~\ref{t:ray-size}.
The full prescription and size conclusions of
Theorem~\ref{t:transverse-launch} with $d=1$
hold in each of the following cases.
\begin{enumerate}
\item Fix the event and vary the timelike velocity.
This holds on an open set of full measure in $P$
and on an open set of full measure in $P\cap\Sigma$.
\item Fix the velocity in any $C^1$ frame and
vary position on $\Sigma$. This holds on open
sets of full measure in the open ball and
on the sky.
\item Prescribe a $C^1$ field of timelike
velocities or of light directions and vary
position on $\Sigma$. This holds for an open
dense set of fields of each kind.
\item Launch normally to a spacelike Cauchy
surface. This holds for an open dense set of
surfaces in the $C^2$ topology.
\end{enumerate}
In each case there are only finitely many launches
to $P$ at the indicated choice, at least one,
and the conclusions hold near every such launch.
\end{corollary}

\begin{proof}
Project the compact launch set to $\Sigma$.
The image contains $P\cap\Sigma$ by
Theorem~\ref{t:ideal-past}. Discard the projections
of all light rays and of all timelike rays with
$b\in V_2$. They have measure zero by
Theorem~\ref{t:ray-size}. Apply Sard's theorem
in equal dimensions to the remaining projection.
Each value left has a compact discrete fibre of
transverse launches and the same holds nearby by
compactness and local inversion. This proves the
first assertion on $\Sigma$. Locally one can vary
$\Sigma$ in a foliation by spacelike Cauchy surfaces.
Indeed small graph perturbations supported in a
compact part of a spacelike collar are still
Cauchy, by comparison with the two sides of
a thinner collar containing the graphs. Use
a smooth Cauchy foliation, for instance
\cite[Theorem~2.14]{MinguzziTemporal}. In such a
foliation the launches vary by finite geodesic flow,
so the transverse condition at all launches remains
open by the same compactness argument. Apply
Fubini's theorem to get the assertion in $P$.
Part 2 follows from Corollary~\ref{c:launch-degree}.

For part 3 take finitely many local frames and
bump functions covering the compact projection
of the launch set. Perturb a field by a small
linear combination of their frame vectors with
these cutoffs, normalizing to unit length for
light. At each launch the variation in the
parameters spans the fibre tangent space, also
for all small parameters. On each stratum of
Theorem~\ref{t:ray-size}, including the single
point for $b=0$, equality to the prescribed field
therefore cuts out a $C^1$ submanifold in the
product with parameter space, of codimension $m$.
Projection to parameters removes a null set
from lower dimensional strata and from critical
points on the remaining stratum. For every
parameter left, all intersections are transverse
on $\mathcal L^0_P$ and there is at least one
by Theorem~\ref{t:launch-field}. This is an open
condition by compactness.

For part 4 use a Cauchy temporal function vanishing
on the given surface, as above. Small $C^2$
perturbations of it of fixed compact support
preserve temporality and the Cauchy property.
Vary it in finitely many directions whose first
jets span at every point of the compact launch
projection. Identify launches on the perturbed
zero level with the original launches by geodesic
flow. At any one launch we can arrange zero
variation of the crossing point and arbitrary
first variation of the normal, by taking zero
value and prescribing the tangential differential
of the perturbation there. Thus the equality
of the geodesic direction and the normal has
the same full rank in the parameters as in
part 3. This rank persists for small parameters,
and the same Sard and compactness argument
applies. Theorem~\ref{t:ray-size} and the proof
of Theorem~\ref{t:transverse-launch} require
only $C^1$ changes of launch coordinates, available
on each $C^2$ surface.
\end{proof}
\subsection{The dimension of all the launches to a family of endpoints}
\label{s:tree-size}

So far the large sets of launches were obtained by
selecting one observer for each choice of the path
and of the free parameters at launch. We now include
\emph{every} geodesic to the corresponding endpoints.
There is no increase of Hausdorff dimension, even
from observers whose velocity at a late entry is
far from either of the incident directions.

Use a tree of the central observations in
Section~\ref{s:ideal-past}. At each box of scale
$h$ take at most $h^{-C}$ curves as in
Corollary~\ref{c:central-time} and at most
$\exp(C/h^2)$ centres on each, for a fixed $C$.
This includes the lists in Theorem~\ref{t:launch-size}
by \eqref{e:central-scale} and \eqref{e:central-list}.
Take the union of the sets $\mathcal L_P(\Sigma)$
over the paths of this tree. As before $m=3$ for
timelike velocities and $m=2$ for light directions.
The flag $V_1\subset V_2$ is taken separately on
each path.

\begin{theorem}\label{t:tree-size}
In the launch bundle on any smooth spacelike
Cauchy surface the union has Hausdorff dimension
at most $m+1$. The part with $b\in V_2$ has
Hausdorff dimension at most $m$.

Both bounds are equalities if at every box we
include a full list \eqref{e:central-list} on at
least one of its curves. They are attained
respectively off the plane and in the plane off
the line. In particular for every prescribed
sequence $a_j\in J$ the endpoints with all the
conclusions of Theorems~\ref{t:all-spectra}
and~\ref{t:phase-growth} can be chosen so that
these equalities hold on every Cauchy surface.
\end{theorem}

In particular the two sets of launches in the
last assertion have codimension two and three
in the full bundle of dimension $3+m$. This count
concerns the specified endpoints. Geodesics with
the same curvature records may end elsewhere.

\begin{proof}[Proof of the upper bounds]
\emph{Covers on a late entry.}
Write $\Pi$ for the action parameter of a step
as in \eqref{e:return-stop} and put $L_0=h^{-2}$,
so $\Pi\asymp L_0$. For some fixed small
$a_0>0$ let $r=\exp(-a_0 L_0)$. We will cover
the launches on this entry going to the children
of a given curve by
\begin{equation}\label{e:tree-cover}
        h^{-C'}r^{-d}\quad\text{sets of diameter at most }
                         h^{-C'} r ,
       \qquad d=m+1\ \text{or}\ m
\end{equation}
for the two bounds. We can separate into the
four cases of Theorem~\ref{t:all-rays}, and in
the incident cases fix the sign at this entry.
It suffices to cover rays satisfying estimates
from some index onwards, taking a countable
union over the starting indices and any
constants in these estimates.

To see why \eqref{e:tree-cover} suffices,
the inverse geodesic flow back to the first
box costs at most $h^{-C'}$ in Lipschitz
constant. Include the fourth velocity component
$\mu N/H$ in the unit direction. Indeed the
differential estimate in the proof of
\eqref{e:launch-forward} uses absolute values
and applies also backwards. Interpolate terminal
positions in this box and unit directions on
the hemisphere by paths of length comparable
to the distance. The full backwards flow exists
on them by \eqref{e:continuous-past}. The change
from the first box to $\Sigma$ is locally
Lipschitz by regular geodesic flow.

For any $d'>d$ the total $d'$-cost in each
box is thus at most $\exp(-c L_0)$ for some
$c>0$, including all its curves. Summed at
generation $j$ these bounds tend to zero.
Indeed each box has at most $\exp(C'' L_0)$
children and each child's reciprocal square
scale is at least $\exp(c' L_0)$ for some
$c'>0$. Thus the sum of the corresponding
bounds on its children is at most half its
own bound for late generations.

\smallskip\noindent\emph{The terminal axis.}
Write $w_*(z)$ for the curve of centres. Work
first in the entering labels at the last section
of this step, before changing to the next chart.
We need a direction field $Z_0(z)$ of unit
Euclidean length with
\begin{equation}\label{e:tree-axis}
       |Z_0'|\le h^{-C'},\qquad
       \dist(Z/|Z|,\RR Z_0)\le e^{-c L_0},
\end{equation}
where $Z$ is the long row of the terminal
chart divided by $\bar h^3$ as in
\eqref{e:axis-direction}. Here and below $c$
can be decreased finitely often before choosing
$a_0$. In particular in labels $(x,y)$ straightened
at $\theta$ as in \eqref{e:one-drift},
\[
       |\dd y^1(Z_0)|\gtrsim h^{3/2+\rho_*},
          \qquad |\dd y^2(Z_0)|\lesssim h^{1-\rho_*}
                                      |\dd y^1(Z_0)|
\]
by \eqref{e:axis-direction} and the $O(h^4)$
change of labels.

To avoid any choice of rotations use the
matrix $D$ of the three terminal optical rows
in Fermi axes in $s$ units. With $p=\dd y^1$
put
\[
             A=\frac{D^t D p}{|D p|^2},
                         \qquad Z_0=A/|A| .
\]
This expression for $A$ is unchanged by a
common rotation and change of lapse.
At fixed $s=s_f$ we have
\[
        A=\frac{Y}{p(Y)}+O_{C^1}(e^{-cL_0}),
\]
with $Y$ as in \eqref{e:axis-slope-variation}.
Indeed in the final axes the two short rows
with one derivative cost $e^{-(2-C\nu)\Pi}$
by \eqref{e:return-small-rows}, whereas
$|D p|\ge e^{-(1+C\nu)\Pi}$ by
\eqref{e:return-new-h}. The remaining row
is proportional to $Y$ with $|p(Y)|\asymp1$.
The derivatives of $Y$ in entering labels
are polynomially bounded as in the argument
after \eqref{e:line-match}, using
\eqref{e:axis-slope-variation} and the changes
of labels in \eqref{e:second-axis-error}.

For the time derivative, fix any constant
covector $l$ of unit size. The residual
$D l-(l\cdot A)D p$ has size at most
$e^{-(2-C\nu)\Pi}$ by least squares, since
one can cancel the long component. Therefore
in the original Fermi frame
\[
   |\partial_s(l\cdot A)|=
    \frac{2|\langle\cG(k)D p,D l-(l\cdot A)D p\rangle|}
                         {|D p|^2}\le e^{-(1-C\nu)\Pi}.
\]
This absorbs the cost of $s_f'$ in
Lemma~\ref{l:central-spacing}. Use
\eqref{e:central-tangent} to obtain
\eqref{e:tree-axis}.

\smallskip\noindent\emph{The two incident families.}
At the last section take $|\pi^f|=1$ and use
$m_0=h^{-40}\mu N_0$ with $N_0$ a common reference
lapse at entry. At sufficiently late steps
$m_0\le h^{10}$ by Theorem~\ref{t:all-rays}.
The position satisfies
\[
       |w_f-w_*(z)|\lesssim\bar h e^{C\nu\Pi},
          \qquad
       |\pi^f\cdot Z_0(z)|\le e^{-c L_0}
                 \quad\text{if } b\in V_2
\]
by the chart estimate and \eqref{e:all-plane}.
Divide $z,m_0,\pi^f$ into sets of diameter
$r$, omitting $m_0$ for light. Per interval
in $z$ the unit sphere requires $O(r^{-2})$
sets off $V_2$. On $V_2$ it costs only
$O(h^{-C'}r^{-1})$ since by \eqref{e:tree-axis}
we are within $h^{-C'}r$ of a fixed great circle.

Within any resulting set the diameter back at
entry is at most $h^{-C'}r$. We give the details
for the varying last time. Choose $a_0$ small
compared with the exponents in the chart
diameter and axis estimates and the bounds
on the motion in \eqref{e:central-beam-final}.
The losses in the derivative of $s_f$ in
Lemma~\ref{l:central-spacing} can be made
smaller than $a_0/4$ in units of $L_0$. Thus
the last times differ by $o(1)$, and the longer
ray followed back to the earlier time still has
both the position and momentum bounds to error
$o(r)$ relative to its own terminal data by
\eqref{e:central-beam-final}. From here apply
the proof of \eqref{e:all-difference}. On the
last interval it suffices to use the lower
bound for the Hamiltonian on the first ray
in \eqref{e:central-beam-cost}, in the common
normalization. The other ray lies within the
same comparison margins by continuation, as
in the calculation after \eqref{e:central-curve-inverse}.
Here the initial closeness $O(r)$ absorbs the
cost of passage to the scaled labels and of
the inverse margins, since the exponents in
\eqref{e:return-aperture} and
\eqref{e:return-flat-gap} can be taken small
compared with $a_0$.
The extra difference in $m_0$ uses
$h^{40}N/N_0$ in the velocity estimates.
It has the same smallness as a short row
up to $s_*$ by \eqref{e:central-mass} and
thereafter is covered by the second term
in \eqref{e:central-beam-final}. Up to $s_*$
both rays have the same incident sign. The
proof of \eqref{e:all-difference} now applies
back to entry, allowing a polynomial loss in
the short row estimates. In particular the
fixed strip argument uses $|\pi_x|\ge h^4$
and bounded covectors in the present normalization.
Conversion to the unit velocities at entry
costs only a polynomial factor. This proves
\eqref{e:tree-cover} for both incident families.

\smallskip\noindent\emph{A graph estimate at low longitudinal speed.}
It remains to cover $b\in V_1$. Here we work
with the moving straightening and use the
equations \eqref{e:one-error} on an initial
interval $0\le t\le t_c=s_c/h^2$, where
$s_c>0$ is a small fixed constant less than
$s_+$ of the proof of \eqref{e:one-variation-early}.
This $s_c$ is local to the present proof.
Use spatial variables $(x,y)$, transverse
covector $p$ and rapidity $\psi$ in the
completed square of that proof.

Take lengths in entering units $N_0$.
On the punctured line rescale the covector
and mass together so that $p_2(t_c)=\pm1$,
and write the rescaled mass as $h^{63}M_0$.
For $b=0$ take $M_0=1$. Then at sufficiently late
steps, separately for the two signs,
\begin{equation}\label{e:tree-terminal}
    y(t_c)=Y_0(z)+O(e^{-cL_0}),\qquad
    p(t_c)=P_0(z)+O(e^{-cL_0}),
\end{equation}
where $Y_0,P_0$ have Lipschitz constants
at most $h^{-C'}$, and $|M_0|\le h^{-C'}$.

In fact on the punctured line the normalization
is comparable to division by $R_j$ in
\eqref{e:one-drift}. In the fixed straightening
at $\theta$ the last longitudinal covector
component is exponentially small by the estimates
at the last section in that proof. Its transverse
part barely changes after $t_c$, to precision
$O(e^{-cL_0})$. Indeed on this part the short
rows, tilt and lapse term in the covector
equation are exponentially small with one
derivative as in \eqref{e:one-drift}, and the
coefficient of the longitudinal covector has
bounded integral. The same argument applies
to the transverse speeds and to the change
from straightening at $\theta$ to the moving
one at $t_c$, by \eqref{e:angular-drift}.
Thus $Y_0$ is the transverse label of $w_*(z)$
in that fixed straightening. By \eqref{e:all-plane}
and \eqref{e:tree-axis} one can take
\[
       P_0(z)=\pm\left(-\frac{\dd y^2(Z_0)}{\dd y^1(Z_0)},1\right)
\]
at the same point, with the sign of $p_2$.
Here $|\pi_\zeta|/R_j$ stays bounded above and
away from zero and $\mu N_0/R_j\le h^{61}$
as in \eqref{e:one-canonical}. For $b=0$ the
whole terminal covector is exponentially small
by the proof of \eqref{e:all-sum}. This proves
\eqref{e:tree-terminal} with $P_0=0$ in this case.

Put $\xi=(y,p)$ and use
$Q,\lambda,\alpha=\alpha_M$ of \eqref{e:one-system}
after the completion of the square. These
coefficients depend on $(t,x,\xi,M_0)$, using
time derivatives at fixed $\xi$. The equations
are of the form
\[
   x'=Q\tanh\psi,\qquad
   \psi'=\lambda\tanh\psi-\alpha+E,\qquad
                       \xi'=B .
\]
In both normalizations on $[0,t_c]$ we have
$|\psi|\le1$, $|\xi|\lesssim1$ and
\begin{equation}\label{e:tree-rates}
 \begin{gathered}
     Q\asymp h^2,\quad |Q_x|\lesssim h^2,\quad
          \lambda\ge3/4,\qquad |K|\lesssim h^2,\\
     \|E\|_{C^1}\lesssim h^{20}e^{-t/10},\qquad
                \|B\|_{C^1}\lesssim h^{30}e^{-t/10}.
 \end{gathered}
\end{equation}
Here $K=\partial_t\lambda+Q\partial_x\alpha
-(\partial_t\log Q)\lambda$. We can use
$h^{-15}e^{t/200}$ as a bound on first
derivatives of $Q/h^2,\lambda,\alpha$.

These are the bounds of \eqref{e:one-variation-early},
the rapidity estimate following it and the
damping calculation after \eqref{e:one-long}.
In applying them take $|p_2|\ge1/2$ on the
punctured line, or $M_0=1$ at zero. In either
case the norm of $(Wp,h^{63}M_0)$ is bounded
below by $c h^{63}e^{-\gamma't}$ and the cost
of a derivative in $M_0$ before division is
just $h^{63}$. Thus the same estimates hold
on joining intervals at fixed time with this
extra variable. Take $\gamma'$ sufficiently
small as in that proof. For the first derivative
bound one uses at most two derivatives of the
logarithm of this norm, at cost at most
$C h^{-14}e^{C\gamma't}$.
In the case $b=0$ use also \eqref{e:all-coarse}
after multiplication by the rescaled mass.
The backwards estimate for $\psi$ works with
the lower bound supplied by the mass. All
positions used are away from the sides of
the entering box by \eqref{e:continuous-past}
and the short duration in $s$ units.

The last free coordinate we need is
\begin{equation}\label{e:tree-coordinate}
   J_0=\psi(0)-\int_0^{x(0)}
                \frac{\lambda}{Q}(0,v,\xi(0),M_0)\,\dd v .
\end{equation}
It has size $O(h^{-2})$. For two geodesics
in the same case with the same normalization
and choice of sign, put
$\Delta_0=|[J_0]|+|[M_0]|+|[z]|$. We claim
\begin{equation}\label{e:tree-slow}
        |[x(0)]|+|[\psi(0)]|+|[\xi(0)]|
                  \lesssim h^{-C'}(\Delta_0+e^{-cL_0}).
\end{equation}
The coordinate is chosen so that in one
equation the large expansion cancels, and in
the other we can use it backwards.

In fact take $\xi_1(t),M_{0,1}$ from the first
geodesic and set
\[
         L(t,x)=\int_0^x
            \frac{\lambda}{Q}(t,v,\xi_1(t),M_{0,1})\,\dd v .
\]
Compare $X=[x]/h^2$ and $J=[\psi-L(t,x)]$.
In particular $|[\psi]|\lesssim |X|+|J|$ and
\[
     |J(0)|\lesssim\Delta_0+
               h^{-17}\big(|[\xi(0)]|+|[M_0]|\big) .
\]

With $R=\sup|[\xi]|+|[M_0]|$ we have
\begin{equation}\label{e:tree-graph}
\begin{aligned}
   |X'-a X|&\lesssim |J|+h^{-15}e^{t/200}R ,
                        &&a\ge1/10,\\
   |J'|&\lesssim h^2|X|+h^{10}|J|+
                                    h^{-15}e^{t/200}R .
\end{aligned}
\end{equation}
Indeed replacing $\xi,M_0$ on the second curve
by the first values in the position and
rapidity equations costs the stated $R$ terms,
after division by $h^2$ in the first equation.
The coefficient from the difference in $L$ in
the position equation is at least
$(\inf Q/\sup Q)(3/4)\sech^2(1)$, with the
additional cost $O(h^2)$ from $Q_x$. Here
$Q/h^2$ is uniformly close to one on decreasing
$s_c$ by the entering and area estimates.
For the second bound, in the equations with
common coefficients the principal term in
$(\psi-L)'$ is
\[
         -\alpha(t,0)-\int_0^x K/Q\,\dd v .
\]
The additional coefficient from $\xi_1'$ in
$L_t$ has $x$ derivative of size at most
$C h^{13}e^{-t/20}$ by \eqref{e:tree-rates}.
Together with the difference of $E$ this gives
\eqref{e:tree-graph}.

Put $D_*=\sup e^{-t/40}(|X|+|J|)$ on this
interval. Integrating the $X$ equation backwards
and the $J$ equation forwards gives
\[
     D_*\lesssim h^{-2}e^{-t_c/40}+\Delta_0+
                                      h^{-17}R .
\]
In fact the weighted supremum of $|J|$ costs
$O(h^2 D_*+\Delta_0+h^{-17}R)$, and that of
$|X|$ is controlled by this one and the two
remaining terms, by $a>1/40$. On the other hand
integration backwards using \eqref{e:tree-terminal}
and the estimate on $B$ gives
\[
     R\lesssim h^{-C'}\Delta_0+e^{-cL_0}
                                  +h^{30}(D_*+R).
\]
Absorption proves \eqref{e:tree-slow}.

We may thus cover by intervals of length
$r$ in $z,J_0$ and, for timelike rays on the
punctured line, $M_0$. Take $a_0$ sufficiently
small for this estimate, independently of
the choice made for the incident cases.
All the changes to velocities at entry have
polynomial cost by the lower bound on the
completed square and the entering row bounds.
This gives \eqref{e:tree-cover} with $d=m$ on
the line, completing the upper bounds.
\end{proof}
\begin{proposition}\label{p:secondary-size}
In Theorem~\ref{t:tree-size} assume the full
list hypothesis, allowing also the spacing of
Section~\ref{s:central-curves}. Put $d=m+1$
off $V_2$ and $d=m$ on $V_2\setminus V_1$.
Each of these two sets of launches contains a
compact subset of positive $\mathcal H^d$ measure.
If at each late step two curves with full lists
are available at separation at least $c/\log(1/h)$
in $\eta$, the compact subsets can have
non-$\sigma$-finite $\mathcal H^d$ measure.
For the trees used for positions in
Theorem~\ref{t:launch-size} they can have positive
$\mathcal H^{g_{2,d}}$ measure.
\end{proposition}

\begin{proof}
\emph{Separation in the second family.}
We extend Proposition~\ref{p:central-length} to
the second family on a sufficiently late tail.
Write $p=|\pi_x(0)|$ at each entry. By
Theorem~\ref{t:all-rays} and \eqref{e:second-switch}
we may impose throughout the tail
\[
\begin{gathered}
 h^2|\pi(0)|\le p\le h|\pi(0)|,\qquad
             \mu N_0\le h^{50}|\pi(0)|,\\
 \sigma\pi_x(s)\ge p/K\quad(0\le s\le s_*),\\
 H_v\ge (p/K)(q_*e^{-v}+h\bar h^5)
                     \quad(0\le v\le20\Pi)
\end{gathered}
\]
with some integer $K$. Here $q_*\asymp e^{-\tau_*}$
as in \eqref{e:affine-switch}. We also impose
the sign law following \eqref{e:all-second}. Conversely
these bounds select only the second family by
the alternatives in Theorem~\ref{t:all-rays}.
Allow the starting index to depend on $K$.

Compare two rays of the same mass with these
bounds and the same incident sign. We claim
\eqref{e:central-beam} on the intervals of
Theorem~\ref{t:central-beam}, with its normalization
$P=\max|\pi(0)|$. Indeed \eqref{e:all-coarse}
gives $\sup|\pi|\lesssim P$. Apply the difference
calculation at \eqref{e:all-difference} forwards.
Up to $s_*$, in the old moving axes, we have
\[
       |u-\sigma e_3|\lesssim h^{30},\qquad
                     |[u]|\lesssim h^{30}d(s)
\]
in the notation of Theorem~\ref{t:central-beam}.
For small initial $\Delta$ the entering norms
are comparable. The $O(h^4)$ tilt then gives
$H_s/P\gtrsim h^2 q$ on both rays.
Two divisions by this
lower bound in the short components suffice
as before \eqref{e:all-difference}, and the
third component follows by the common sign.
Integrating the differences of the Hamilton equations gives
$d(s)\lesssim\Delta$, since the rows through
two derivatives have bounded integrals there.
The $\zeta$ column through one derivative has
integral $O(h^2)$, giving the second estimate
in \eqref{e:central-beam}. Up to $s_0$ the individual
bounds suffice for large initial $\Delta$.
From $s_0$ to $s_*$ take $\Delta\le e^{-a_1/h^2}$
as in Theorem~\ref{t:central-beam}. Its joining
margins depend only on the causal speed bounds
and apply also for different successors.

For a common successor the larger entering
covector supplies the lower bound
\[
    \max H_v/P\gtrsim h^2(q_*e^{-v}+h\bar h^5).
\]
Hence the integral in \eqref{e:central-beam-cost}
is exponentially small by \eqref{e:central-beam-final},
as in the proof of \eqref{e:all-difference}.
This gives \eqref{e:central-beam} up to $s_f$.
In passing to \eqref{e:central-same} use
\[
      \max|\bar\pi|\gtrsim
        \bar h^{3/2}e^{-C\nu\Pi}P\gtrsim\bar h^2 P
\]
by \eqref{e:all-coarse} backwards and the inverse
chart bound before \eqref{e:central-condition}.
All the position estimates of
Proposition~\ref{p:central-distance} now apply,
since \eqref{e:continuous-past} supplies
$|\bar\zeta|\le b+C\bar h^2$ with the list
half-length $b$. This proves both
\eqref{e:central-same} and \eqref{e:central-separation}
for these rays.

\smallskip\noindent\emph{Measuring the paths.}
Retain one full list at each step, or one on
each of two separated curves in the second
assertion. For the last assertion keep the
position lists of Theorem~\ref{t:launch-size}.
Use the path probability $\mathbb P$ given by equal
weights on the retained curves and the weights
of \eqref{e:central-list} on the centres.
On a fixed prefix ending at $H_i$ take either
incident family, with a common sign at $H_i$
and its sign law thereafter. From $H_i$ on
require the bounds above for the second family,
or the hypotheses of Theorem~\ref{t:central-beam}
for the first. Normalize by $\mu=1$ for particles
or $|\pi_i|=1$ for light, and impose
$M^{-1}\le|\pi_i|\le M$ for an integer $M$.

For a ball of diameter $t$ in $(w_i,\pi_i)$
let $\Omega_t$ denote the paths having any
such launch in the ball. We have respectively
\[
       \mathbb P^*(\Omega_t)\lesssim t,\qquad
       \mathbb P^*(\Omega_t)=o(t),\qquad
       \mathbb P^*(\Omega_t)\lesssim g_{2,1}(t),
\]
uniformly in the ball for fixed restrictions.
Indeed $d_{h_i}\lesssim_M t$ and the signs agree
up to the first split. For one curve this is
Proposition~\ref{p:central-length} by the preceding
extension. For several curves apply the count
following \eqref{e:launch-split}, writing
$L_j=\log(1/h_j)$ and $R_j=\prod_{k\le j}h_k^{3/2}$
as there. At a first split
in step $j$ the distances $d_{h_j}$ are at most
$C t/R_j$ by \eqref{e:central-same}. Different
curves require $t/R_j\gtrsim h_j^{1/50}/L_j$
by \eqref{e:continuous-past}. Within a list
we have \eqref{e:central-extreme}, with the
larger gap of Section~\ref{s:central-curves}
when using the position lists. Thus the bounds
are $Ct/Q_{j-1}$ for a split between curves
and $Ct/Q_j$ for one within a list, using
the next lists in the two extreme boxes.
Here $Q_j=2^j$ for two curves and otherwise
we use \eqref{e:launch-products}. In the former
case $j\to\infty$ uniformly as $t\to0$ by the
positive gaps at every finite depth. In the
latter $\log(1/t)\lesssim L_j$ or $L_{j+1}$,
respectively, giving the stated gauge bound.
Singletons have probability zero.

\smallskip\noindent\emph{Integration over the paths.}
With the prefix, sign and integer bounds fixed,
the pairs of paths and allowable launches at
$H_i$ form a compact set. Indeed for a finite
prefix the directions reaching its last box
are a compact image under the backwards flow,
as in Theorem~\ref{t:launch-field}. The crossings
are unique and transverse, so the bounds on
each finite part are closed conditions in the
indicated normalization. Intersect over the
finite parts, using finite branching.

On each path the family has positive
$(d-1)$-dimensional Hausdorff measure by
Theorem~\ref{t:ray-size}. Our restrictions
exhaust it as a countable union, allowing the
prefix to end arbitrarily late with $H_i\subset
I^+(\Sigma)$ as in Theorem~\ref{t:launch-field}.
In the first family use also Theorem~\ref{t:all-rays}
for the converse.
Passage between sections is locally bi-Lipschitz.
Consequently for some fixed restrictions the
fibre at $H_i$ has $(d-1)$-dimensional Hausdorff
content at least $c_0>0$ on a set of paths of
positive outer probability. Here zero content
would imply zero measure since $d-1>0$.

Cover the compact projection to launches at
$H_i$ by closed balls of diameters $t_k$.
The path sets $\Omega_{t_k}$ for these balls
are compact. On the indicated paths we have
\[
            \sum_k t_k^{d-1}\one_{\Omega_{t_k}}\ge c_0 .
\]
The integral of the left hand side is therefore
bounded below by a fixed positive constant.
The probability estimates give positive
$\mathcal H^d$ measure in the first case and
positive $\mathcal H^{g_{2,d}}$ measure in the
last. In the second case a countable cover by
sets of finite $\mathcal H^d$ measure would
make the integral arbitrarily small, by covering
each set at a sufficiently small scale using
the uniform $o(t)$ bound. All three conclusions
pass to $\Sigma$ by the finite geodesic flow.
\end{proof}

To finish Theorem~\ref{t:tree-size}, in the
phase choices of Theorems~\ref{t:all-spectra}
and~\ref{t:phase-growth} retain full lists on
both curves of \eqref{e:record-select}. The
correction in \eqref{e:central-add} applies
uniformly along each curve. One can equally
use the position trees above, since the additional
error $O(m_j/L_j)$ in Theorem~\ref{t:launch-size}
tends uniformly to zero. The pasts are distinct.
Indeed at a first split between curves use
\eqref{e:continuous-past}. Within a list take an
incident light ray following one path from that
box as in Section~\ref{s:null-returns}. Equality
of the pasts would make it follow both paths by
Theorem~\ref{t:ideal-past}, contradicting
\eqref{e:central-separation} at zero distance
and \eqref{e:central-list}. This proves the
asserted equalities with the prescribed histories.
\subsection{Launches with zero asymptotic momentum}
\label{s:rest-size}

For the geodesic approaching rest, the longitudinal
coordinate in \eqref{e:tree-coordinate} can also
be eliminated. The small end of the wave determines
both the position and the rapidity at a fixed
positive value of $T$.

\begin{proposition}\label{p:rest-size}
In Theorem~\ref{t:tree-size} the set of launches
with $b=0$ has Hausdorff dimension at most one.
\end{proposition}

\begin{proof}
Use $L_0=h^{-2}$, $L=\log(1/h)$ and let $S$
stand for a factor at most $\exp(C(1+L)h^{-3/2})$,
allowing $C$ to increase. Consider two such
geodesics going to centres on the same curve
with $|[z]|\le r=\exp(-a_0 L_0)$. Here $a_0$
will be sufficiently small, chosen separately
for this family. We prove that the distance
of the launches at entry is at most $S r$.
The count at \eqref{e:tree-cover} then gives
the assertion, since $\log S=o(L_0)$.

\smallskip\noindent\emph{The two fitted waves.}
Use the central fit of each observation in its
own coordinates \eqref{e:profile-scale}. At fixed
small $T_0>0$ the Ernst currents $U,R$ of
\eqref{e:milne-currents} differ by at most $S r$
on $|X|\le2T_0$. Here are details allowing for
the change of the fit. Its entering profile in
the moving axes differs from the common first
fit at the corresponding parameter by
$O(e^{-cL_0})$ through two derivatives by the
extension of \eqref{e:long-backward}. Thus the
two entering profiles differ by $O(Sr)$ by
\eqref{e:central-tangent} and \eqref{e:slab-match}.
The area graphs, with the origins shifted to
$\xi_c$, satisfy the same bound. Indeed integrate
\eqref{e:fixed-area-coordinates} at entry and
use the inverse clock calculation of
Section~\ref{s:long-cone} for $\xi_\infty(x_*)$.
This gives the centre to error $O(q_*)$ by the
segment at $s_*$, sufficient by \eqref{e:return-aperture}
for $a_0$ small compared with $\epsilon$.
Inverting the graph costs a power of $1/h$ by
\eqref{e:central-graph}. These area comparisons
and their inverses also cost at most $S$ up to
the cut $T_0$, where $s=O(1+L)$.

On the graph the triangular frame calculation
of Section~\ref{s:central-gap} costs at most
$e^{C/h}$ also for differences, by integrating
the coframe equation from $x_c$ with coefficients
$O(1/h)$. The initial null currents have size
at most $C h^{-3/2}$. Indeed in the original
time units $c\pm d\asymp h^2(x^2+h)$ and
$|\mathsf P|+|\mathsf R|\lesssim h(|x|+\sqrt h)$
by \eqref{e:return-entry} and \eqref{e:slab-match}.
Divide by $c\mp d$ for the area null derivatives
and use the Ernst transformation. The same size
bound persists by the null maximum principle.
The equations before \eqref{e:milne-regular} thus
cost at most $C h^{-3/2}$ in the growth rate
for differences in $\tau$, using $U\pm R$.
One spatial derivative satisfies the same bound
on its growth rate. Its initial cost is at most
$S$ since the initial graph has slope $o(1)$
in $(t_a,\xi)$. This allows comparison first on
the later of the two graphs and then up to
$T_0$, a time $O(1+L)$, proving the claim.
The characteristic feet are interior as in
Section~\ref{s:central-profile}.

For $0<T\le T_0$, $|X|\le2T$, the same
difference bound holds. In fact the linear
source on $U\pm R$ averages the two currents
at rate $1/2$. The remaining growth rate in
$-\log T$ is $O(T^{3/4})$ by \eqref{e:milne-currents},
and the sides retreat faster than the
characteristics.

\smallskip\noindent\emph{The longitudinal motion.}
Take $T_\#=\exp(-aL_0)$ with $a$ sufficiently
small, then $a_0$ sufficiently small compared
with $a$. Both geodesics cross this cut before
$s_*$ by \eqref{e:return-aperture} and lie in
$|X|\le2T$ back to $T_0$ by \eqref{e:causal-wave}.
On this interval use the longitudinal rapidity
$\psi$ in the area frame. The equations are
\eqref{e:one-system} for $q=T$, in coordinates
$(-\log T,X)$, with errors $O(e^{-cL_0})$.
Indeed freeze the equations \eqref{e:all-base}
at the central fit as in the proof of
Corollary~\ref{c:all-wave}. Use the boost and
change of clock in the proof of \eqref{e:one-long}
with the base lapse alone. The boost is bounded
and $\dd(-\log T)/\dd s\asymp1$. Powers of
$1/T_\#$ in the change of coordinates can be
absorbed by decreasing $a$. At $T_\#$ we have
\[
       |\psi|\lesssim T_\#^{3/4}+e^{-cL_0}.
\]
Indeed the rapidity estimate of
Corollary~\ref{c:all-wave} starts at $s_*$
with $O(\Pi\chi+\bar h^2)$, and the boost there
and at $T_\#$ is exponentially small.

In these area equations $\lambda=-\ell_\tau$
and $\alpha=t_a\ell_\xi$ are polynomials with
zero constant term in $U,R$ and their conjugates
by Section~\ref{s:angular-transfer}. They cost
$O(T^{3/4})$ also with one $T\partial_X$ derivative.
Thus with $D=|[X]|/T$ and $u=\log(T/T_\#)$,
\[
     \frac{\dd D}{\dd u}\le-D+|[\psi]|+S r,\qquad
     \left|\frac{\dd[\psi]}{\dd u}\right|
         \lesssim T^{3/4}(D+|[\psi]|)+S r .
\]
The initial $D$ is bounded. Its decaying term
$O(e^{-u})$ contributes only $O(T_\#^{3/4})$
to the second equation. Integration and Gronwall's
inequality give $D+|[\psi]|\le S r$ at $T_0$.
Return to the harmonic variables of
\eqref{e:all-base}. The positions and the
longitudinal rapidities differ by at most $S r$
also at the earlier of the two harmonic times,
by the area comparisons, \eqref{e:causal-wave}
and the bounds in the proof of
Theorem~\ref{t:wave-geometry}.

\smallskip\noindent\emph{Damping the transverse momentum.}
At this common time interpolate in $w,\psi$
and $\rho=\pi_y/N$, in the fixed labels of
\eqref{e:all-base}. Only $\rho$ may have a large
variation, at most $e^{\tau_1\Pi}$ with $\tau_1$
small by that proof. We detail the weights which
give a total cost $S$ for the other variations.
Use $W_1,J$ as in Proposition~\ref{p:all-rest}.
From the common time back to $\theta$ take
\[
       e^{C_2(1+L)/h}\delta y,\qquad
           (W_1,hJ),\qquad e^{-d_0\theta L_0}\delta\rho .
\]
Choose $d_0>0$ small with $d_0\theta L_0$ much
smaller than the exponent of decay in the errors
of \eqref{e:all-base} and much larger than
$C\tau_1\Pi$, taking the losses sufficiently
small. The backwards growth rate is $O(1/h)$.
Indeed $|K_1|\lesssim h^{-2}$ by the calculation
there using \eqref{e:long-K}, and the coefficients from $\delta y$ to
the middle block involve only derivatives of
$q,\lambda,\alpha$ and powers of $1/q$, costing
at most $e^{C(1+L)/h}$ by the proof of
Theorem~\ref{t:wave-geometry}. Take $C_2$ larger.
The other lower triangular terms cost at most
$e^{C\tau_1\Pi}$ before weighting.

On $0\le t\le\theta L_0$ take
\[
 h^{-4}\exp\big(\min\{C_1\gamma t,C_3/h\}\big)\delta y,
       \qquad (W_1,J/h),\qquad h^4 e^{-d_0 t}\delta\rho .
\]
The backwards rate is $O(h)$ as in the same
proposition. Indeed the coefficients from
$\delta y$ to the middle block before weighting
have both the $C e^{C\gamma t}$ bound there
and the $e^{C/h}$ bound by \eqref{e:fixed-area-reference}
and the constraint comparison used in
\eqref{e:angular-early}. Take $C_1,C_3$ sufficiently
large and $C_1\gamma\ll d_0\ll1/10$. The last
block retains a positive forward diagonal and
the errors $O(h^{10}e^{-t/10})$ absorb the
exponential weights. The estimates hold throughout
the interpolation by continuation. The momentum
bound for \eqref{e:all-base} follows by the same
backwards integration from the interpolated
values, and the position variations stay
exponentially small inside the margins up to
$s=O(1+L)$ in Theorems~\ref{t:central-beam}
and~\ref{t:wave-geometry}. Thus including the
change of weights the entry variation is at
most $S(r+e^{-d_0\theta L_0+\tau_1\Pi})\le S r$
for $a_0$ small, as required.
\end{proof}
\section{Tidal compression in all directions at one endpoint}
\label{s:ideal-strength}

A light ray tangent to a principal null direction
momentarily loses the entire tidal signal.
We show that this cannot persist across a wave,
even in a limit in which the energy of a massive
observer tends to infinity. The result applies
also to the exceptional momenta on the line
$V_1$ of Theorem~\ref{t:all-rays}.

\begin{theorem}\label{t:ideal-strength}
Fix any terminal past of Theorem~\ref{t:ideal-past}.
Every future inextendible causal geodesic with
this past satisfies
\begin{equation}\label{e:ideal-tides}
 \begin{aligned}
   \limsup_{\Delta\downarrow0}
       \frac{\log(1+\mathcal T)}{\log(1/\Delta)}&=2,\\
   \int^{\lambda_*}\mathcal T^p\,\dd\lambda<\infty
           &\quad\Longleftrightarrow\quad p<1/2
                  \qquad(p>0).
 \end{aligned}
\end{equation}
In each sufficiently late step there is an interval
on which $c\le\Delta^2\mathcal T\le C$, of length
at least $c$ in $-\log\Delta$. The constants are
uniform in the direction and the energy.

Every transverse Jacobi volume, with arbitrary
twist, tends to zero. In particular the singularity
is strong in the sense of Tipler \cite{Tipler}.
\end{theorem}

\subsection{A principal null direction cannot follow a geodesic}

We first prove that on the metric \eqref{e:wave-metric}
the tidal operator along any causal geodesic is
nonzero somewhere in every open time interval.
Use $t=aT$, $q=aX$ and the triangular axes of
\eqref{e:amplitude-weyl}. By analyticity it suffices
to exclude vanishing for all large $t$. Indeed
the geodesic in parameter $t$ continues through
every compact positive interval, since $|\dd q/\dd t|
\le1$ and the metric then bounds the other two
coordinate speeds. The tidal matrix is analytic
in parallel rest or screen frames.

Uniformly in $q$, the currents of
\eqref{e:causal-currents} satisfy
\[
  |R|=t\cosh f,\qquad U/R=-i f'/\cosh f,\qquad
  |R_q|\lesssim t,\qquad |U_q|\lesssim\sqrt t .
\]
These formulas include $d_0=0$ by continuity.
In fact the $q$ derivative of the unit multiplier
is bounded since $\sech f$ is bounded below,
and $|f|+|f'|\lesssim t^{-1/2}$ as in the proof of
\eqref{e:passage-oscillation}. Put $D=(|U|^2+|R|^2)/4$.
Thus \eqref{e:amplitude-weyl} gives
\begin{equation}\label{e:ideal-matrix}
 \begin{aligned}
      M_{12}&=-iD R/2+O(t^{3/2}),&
      M_{33}&=-R^2/4+O(t),\\
      M_{11}&=D U/2+O(t^2),&
      M_{11}/M_{12}&=f'+O(t^{-1}).
 \end{aligned}
\end{equation}
Consequently $\tr M^2\sim-D^2R^2/2$ and
$\det M\sim-D^2R^4/16$. Vanishing of the tide in
a timelike frame would make the Weyl matrix purely
imaginary there. This would require the trace of
its square to be negative real and its determinant
purely imaginary. The two equivalents exclude this,
since the first condition would give $R^2/|R|^2\to1$.

For light measure the spatial direction $(n_1,n_2,z)$
relative to the normal pointing towards increasing
$t$. In particular $z=\dd q/\dd t$. If the tide
vanishes then on any orthonormal screen pair $v,w$
in the slice
\begin{equation}\label{e:ideal-principal}
       M(v,v)-M(w,w)=\pm 2i M(v,w).
\end{equation}
Indeed the two independent screen components
are the real and imaginary parts, up to signs
and a common scale, of $M(v\pm iw,v\pm iw)$ by
the electric and magnetic decomposition. For
$|z|=1$ use the first two axes. This immediately
contradicts \eqref{e:ideal-matrix}.

Otherwise let $P_Y,P_Z$ be the two conserved
momenta and put
\[
 \begin{aligned}
     P_1&=e^{p/2}P_Y,&
     P_2&=(P_Z-A P_Y)/(T e^{p/2}),\\
     W&=(P_1^2+P_2^2)^{1/2}>0,&
     F&=\upsilon+p/2-\log a .
 \end{aligned}
\]
Here $(n_1,n_2)$ is proportional to $(P_1,P_2)$.
The Hamiltonian in $t$ is
$(P_q^2+e^{2F}W^2)^{1/2}$. Thus
\[
  \frac{\dd}{\dd t}\operatorname{arctanh}z
       =-(\partial_q+z\partial_t)(F+\log W)
       =O(1)-z\big(t/4+O(1)\big).
\]
For the bounds use \eqref{e:wave-potential} and
\[
   p_t=-\Re U/t,\quad p_q=\Re R/t,\quad
   \frac{A_t}{T e^p}=\Im R/t,\quad
   \frac{A_q}{T e^p}=-\Im U/t .
\]
In particular the derivatives of the momentum
pair cost $O(W)$. Comparison with $\pm C/t$ for
$z$ gives $z=O(t^{-1})$. Indeed outside this
interval the rapidity moves towards it at speed
at least one for large $C,t$.

Take $v$ parallel to $(-n_2,n_1,0)$ and $w$
within $O(t^{-1})$ of the third axis.
By \eqref{e:ideal-matrix} and \eqref{e:ideal-principal},
$M(v,v)=O(t^2)$, hence $n_1 n_2=O(t^{-1/2})$.
By continuity one of the following alternatives
holds for all large $t$, on substituting once more
in the same equation,
\[
      n_1/n_2=f'/2+O(t^{-1})
       \qquad\text{or}\qquad
      n_2/n_1=-f'/2+O(t^{-1}).
\]
In the first case the derivative of $P_1/P_2$
is $O(t^{-1})$, since $\dd p/\dd t=O(t^{-1/2})$
and $P_1/P_2=O(t^{-1/2})$. In the second case
\[
   \frac{\dd}{\dd t}\frac{P_2}{P_1}
       =-\frac{\Im R}t+O(t^{-1})
       =\sinh f+
           \frac{e\sech f}{\cosh(q-q_0)+e\tanh f}
             +O(t^{-1}).
\]
Here $e=\sgn(c_0/d_0)$ and $q_0=\log|c_0/d_0|$
as in Proposition~\ref{p:causal-density}. The
fraction follows by multiplying out
\eqref{e:causal-currents} and is zero when $c_0d_0=0$.

At arbitrarily large $t$ there are intervals of fixed
length on which $|f|\gtrsim t^{-1/2}$ with the
sign of $e$ when the fraction is present, by
the polar coordinates preceding
\eqref{e:passage-currents}. On each of them the
change in $f'$ is $-\int f\,\dd t+O(t^{-3/2})$
by the wave equation. Thus the required change
of either small ratio has modulus
$\frac12|\int f\,\dd t|+O(t^{-1})$. The actual
change is $O(t^{-1})$ in the first case and has
modulus at least $|\int f\,\dd t|-O(t^{-1})$
in the second. This proves the claim.

\subsection{The tidal force through the wave}

\begin{proof}[Proof of Theorem~\ref{t:ideal-strength}]
Consider any geodesic segment between successive
boxes and its crossing of $2\ge T\ge1$. Let $l$
be the affine length of this crossing and
$0\le x\le1$ its increasing affine parameter
divided by $l$, starting at zero. In the charts
of Theorem~\ref{t:wave-geometry} centre $Y,Z$ on
the crossing at $T=1$ as in the proof of
Corollary~\ref{c:all-wave}. By \eqref{e:causal-wave}
and the bounds on coordinate speeds this gives
compactness of the crossings. In detail, $X$
stays bounded and the speed bound for $Y,Z$
in the limiting metric is independent of those
coordinates. Use a fixed larger box to transfer
this bound. The equation for
$\log|\dd T/\dd x|$ has bounded derivative with
respect to $T$ by the geodesic equation. Hence
$|\dd T/\dd x|\asymp1$, and subsequential limits
in $x$ are nonconstant causal geodesics.

In a parallel rest or screen frame write
$\mathcal H$ for the tidal matrix in parameter
$x$, of norm $l^2\mathcal T$. We have
\begin{equation}\label{e:ideal-force}
       \|\mathcal H\|_{C^1([0,1])}\le C,\qquad
               \max_{[1/4,3/4]}\|\mathcal H\|\ge c .
\end{equation}
Indeed in length units $\lambda_h$ the tangent
has bounded normal energy. Use the projection
matrix $S$ following \eqref{e:affine-quiet}.
It gives a continuous norm also in the null
limit. For the derivative use the same projection
on the covariant derivative of curvature along the
tangent, since the frame is parallel and the
added multiples of the tangent drop out. Thus
metric convergence gives the upper bound and,
by the preceding model calculation, the lower
bound by contradiction.

Throughout this crossing $\Delta\asymp l$. Indeed
on any slightly larger fixed interval extending
down to small positive $T$, the affine density
in $T$ remains comparable to $l$ by the same
argument. So does the density in $s$ by
\eqref{e:causal-wave}. For smaller $T$ its
logarithmic rate has a strictly negative upper
bound by the proof of \eqref{e:ray-universal}.
The same applies on the $v$ interval, with
bounded factors on changing clocks, and
\eqref{e:ideal-affine} bounds the remaining tail.
Thus \eqref{e:ideal-force} gives the claimed
interval in $-\log\Delta$, and both
$\int\sqrt{\mathcal T}\,\dd\lambda$ and
$\int\Delta\mathcal T\,\dd\lambda$ diverge.

For the upper exponent write $Y=-\log N$ and
$E=H/N$ as in \eqref{e:ray-universal}. Its proof
gives $\Delta\le (N/E)e^{o(Y)}$ and a bound
$e^{o(Y)}$ for the Weyl matrix in lapse units.
Thus $\Delta^2\mathcal T\le e^{o(Y)}$ by the same
projection, and $Y\le(1+o(1))\log(1/\Delta)$.
This proves \eqref{e:ideal-tides}.

For the assertion on volumes apply the quantitative
bound in Theorem~\ref{t:all-compression} below.
\end{proof}

\subsection{Compression without a restriction on twist}
\label{s:all-compression}

A Jacobi volume may vanish and then increase
again. To control this increase we follow the
volume of the positions and their derivatives
together. On the long interval before a change
of axes a variation becomes close to one with
fixed transverse momenta. During the change of
axes one direction of this family contracts.

\begin{theorem}\label{t:all-compression}
For sufficiently small losses in the comparisons,
let $\gamma$ be any future inextendible causal
geodesic with a terminal past of
Theorem~\ref{t:ideal-past}. Take any transverse
Jacobi matrix $J$, with arbitrary twist, in a
parallel rest or screen frame of dimension $n$.
Write $F_t=\dd\lambda/\dd t$ in the entering
clock, with $\lambda$ an affine parameter, and put
\[
    A_j=\left\|\bigwedge\nolimits^n
          \binom{J}{F_t\,\partial_\lambda J}
                              \right\|_{\text{entry }j}.
\]
There is a constant $\delta>0$ such that on
every sufficiently late step
\begin{equation}\label{e:all-compression}
     V_J\le C A_j,\qquad
                 A_{j+1}\le e^{-\delta\Pi_j}A_j .
\end{equation}
One can equally use $\Delta$ in place of $F_t$
by \eqref{e:ideal-factor}, adjusting the constants.
In particular $V_J\le C_J(\log(1/\Delta))^{-\delta'}$
for some $\delta'>0$, including on the exceptional
line and at zero asymptotic momentum.
\end{theorem}

\begin{proof}
In each of the clocks $t,s,v$ use a prime for
the derivative and write $F=N/E$ for the affine
density, $E$ the normal energy and $a=(\log F)'$.
For each column $Y$ the equation reads
\[
           Y'=P,\qquad P'=aP-\mathcal H Y ,
\]
where $\mathcal H$ is the tidal matrix multiplied
by $F^2$. It has trace zero. A symmetric graph
$P=B Y$ evolves by
\begin{equation}\label{e:compression-riccati}
                  B'=aB-B^2-\mathcal H .
\end{equation}

We use also moving orthonormal frames. For spatial
velocity $u$ put $\rho=\mu/E$ and
$S=I-uu^t/(1+\rho)$. In the boosted frame the
columns of $S$ represent the rest axes modulo the
tangent, as in the proof of \eqref{e:ideal-force}.
For light restrict to $u^\perp$. The connection
and the scaled tide are smooth functions of
$(u,\rho)$ up to light. Indeed if $\Omega$ is
the spatial connection along the curve in the
current clock, the boosted connection is
\[
               S^t(S'+\Omega S)+u(u')^t ,
\]
by differentiating the axes
$S_i+(u_i/\rho)(n_{\rm g}+u)$ with $n_{\rm g}$
the unit normal. For light this connection
preserves $u^\perp$. For $\mathcal H$ use just
$S_i$ and $N(n_{\rm g}+u)$ in the curvature.
The derivatives of $u,\rho$ are polynomial in
these variables and linear in the connection
coefficients in lapse units, by the geodesic
equation. In moving axes the derivative on the
left of \eqref{e:compression-riccati} includes
the commutator with the connection.

\smallskip\noindent\emph{A graph in the Gowdy family.}
Use the exact fitted metric in the harmonic clock
\[
           N^2(-\dd s^2+q^{-2}\dd x^2)+\dd y^t G\,\dd y .
\]
Write $k_\perp$ for the transverse block of $k$
and $\mathsf C$ for $(q/2)\partial_x G$ evaluated on
orthonormal fibre vectors. Put $z=u_3$ and
$\omega=\sqrt{1-z^2}$. We work first with
$\rho>0$. Fix the fibre momenta $p$ and use the
effective lapse $M=N(\mu^2+p^tG^{-1}p)^{1/2}$
of \eqref{e:one-system}.

Let $r$ be the ratio $J/U$ in that equation,
using the scalar variations there. It satisfies
\begin{equation}\label{e:compression-scalar}
    r'=-\omega K-(\kappa_M-\alpha_M z)r-\omega r^2 .
\end{equation}
With $p$ fixed this gives the following solution
of \eqref{e:compression-riccati},
\begin{equation}\label{e:compression-graph}
 \begin{aligned}
   \widetilde B&=S^t
       \begin{pmatrix}
          k_\perp+z \mathsf C &-\mathsf C u_\perp\\
          -u_\perp^t \mathsf C &D+r/\omega
       \end{pmatrix} S,\\
    D&=(k_\perp-z \mathsf C)(u_\perp/\omega,u_\perp/\omega).
 \end{aligned}
\end{equation}
Indeed for the canonical momentum $\pi$ the
only nonzero position derivative prescribed by
this graph is
\[
    \partial_x\pi_x=
       \frac{N E}{q^2}
         \left(\kappa_M-c+\frac r\omega+
                            z(\alpha_M-\partial_x q)\right)
\]
by $\pi_x=M\sinh\psi/q$. Locally along the ray
the graph is realized by the two fibre translations
and a base variation with the given ratio.
Projecting to the rest space, its derivative
form on the slice in orthonormal components is
\[
                 k+(N/E)\nabla^{\rm sp}\pi ,
\]
using the spatial Levi-Civita derivative.
This follows by differentiating the tangent of
the geodesic family on the slice, since changing
synchronization along the geodesics leaves the
covariant variation of the tangent unchanged.
The spatial Christoffel terms give $z\mathsf C,-\mathsf C u_\perp$
in the first row of blocks. The last entry uses
$k_{33}=c-\kappa$ and
$\kappa_M-\kappa+z(\alpha_M-A_3)=D$.
This proves \eqref{e:compression-graph}.

In area time the interval $[-1,1]$ is invariant
for \eqref{e:compression-scalar} by
\eqref{e:one-jacobi}, at every position and
direction. By the invariance of $MU,J$ in
\eqref{e:one-system}, the harmonic ratio is
\[
                  r=\sqrt{c^2-d^2}\,r_{\rm area}.
\]
Consequently for $|r_{\rm area}|\le1$ we have
\begin{equation}\label{e:compression-size}
         |\widetilde B|\lesssim |k_\perp|+|\mathsf C|+c .
\end{equation}
The same estimate holds for a first velocity
derivative on $|(u,\rho)|=1$ with $r_{\rm area}$
fixed. In fact $|Se_3|=\omega$, so even after
one differentiation the last entry contributes
a bounded multiple of the right side. Here
$\omega=|(u_\perp,\rho)|$, whose derivative
costs at most one.

\smallskip\noindent\emph{Following the graph.}
Start the actual equation \eqref{e:compression-riccati}
with $B=0$ at entry. Up to $t=\theta h^{-2}$
we have $a\le-1/2$ by \eqref{e:ideal-rate} and
$|\mathcal H|\le C(h+\theta)+o(1)$ by Gauss and
Codazzi and the optical derivative bounds in
the proof of \eqref{e:slab-long}. Thus $|B|\le1/10$
there, taking $\theta$ sufficiently small.

From $s=\theta/2$ to $s_*$ evaluate
\eqref{e:compression-graph} on the fit at the
actual position and velocity in corresponding
axes. Evolve $r_{\rm area}$ from zero by the
area equation \eqref{e:compression-scalar} with
the local position and direction at each instant.
Use the boost to the area frame and multiply
its right side by $c-dz$, the fitted rate of
area time. In this calculation $p$ in the
coefficients is the instantaneous fibre momentum
for that fit. The interval bound persists.

In a parallel frame along the actual geodesic,
the residual of \eqref{e:compression-riccati} for
$\widetilde B$ in $s$ units is $O(e^{-b/h^2})$
for some $b>0$ independent of the final small
$\epsilon$ in \eqref{e:central-time}. To check
this, compare at each point with the derivative
on the fitted geodesic having exactly the same
frame velocity. The derivative of $r_{\rm area}$
agrees by definition. For the other factors
only first position and velocity derivatives
are needed. The velocity derivatives are covered
by \eqref{e:compression-size}. The velocity rates,
connections and scaled curvatures agree up to
exponentially small errors in the moving axes.
Indeed use \eqref{e:slab-match},
\eqref{e:fixed-area-bound} and \eqref{e:long-backward}
with \eqref{e:long-decay}, recovering the trace
pair by \eqref{e:slab-constraints} as in the proof
of \eqref{e:ideal-rate}. The same comparison
covers one optical derivative. The rotation of
the full moving plane relative to Fermi transport
costs exponentially little. The position derivative
along the geodesic uses the fitted longitudinal
speed up to the same errors and exponentially
small motion in the transverse parameters by
\eqref{e:long-tilt} and the straightening in
\eqref{e:slab-match}. Ordinary derivatives of
the coefficients cost $e^{C/h}$ on the fixed
strip and $e^{C\delta_0\Lambda}$ afterwards
by \eqref{e:fixed-area-reference} and
\eqref{e:long-two}, with $\delta_0$ the small
width exponent there. These costs are absorbed
in the comparisons. For $\sqrt{c^2-d^2}$ use
also the polynomial lower bounds on $c\pm d$.

On $\theta/2\le s\le\theta$ the bound in
\eqref{e:compression-size} in $t$ units is
$O(h)$ by \eqref{e:slab-long}. Subtract the
Riccati equations in those units. The negative
rate $a$ absorbs both quadratic terms in the
difference and gives $|B-\widetilde B|\le e^{-b'/h^2}$
at $\theta$ even after passage to $s$ units.
From there
\begin{equation}\label{e:compression-cost}
       \int_\theta^{s_*}(a_++|\widetilde B|)\,\dd s
                    \le C/h+C\sqrt\epsilon\,\Lambda_* .
\end{equation}
For the positive part use the proof of
\eqref{e:ideal-affine}. For the graph use the
shear bounds of the fixed strip and then
\eqref{e:long-cost}, since $k_\perp,\mathsf C$ are
bounded by a constant times one plus the shear
size there. Thus the difference stays exponentially
small by Gronwall and continuation, using
\eqref{e:central-time} and taking $\epsilon$
small after $b,b'$. In particular the actual
graph exists all the way to $s_*$. These estimates
hold for light by taking timelike limits on
each finite step. The bounds are independent of
$\rho$ and the Jacobi equation restricts to the
screen at $\rho=0$.

\smallskip\noindent\emph{Volume in the graph.}
Write $Y_0'=B Y_0$, with $Y_0=I$ initially.
Since $\mathcal H$ has trace zero,
$(\tr B)'=a\tr B-\tr B^2$ implies $\det Y_0\le1$.
For arbitrary data,
\[
 \begin{aligned}
     P-BY&=(F/F_i)Y_0^{-t}P_i,\\
     Y&=Y_0(Y_i+G_0 P_i),\qquad
       G_0=\int Y_0^{-1}Y_0^{-t}\,\dd\lambda/F_i ,
 \end{aligned}
\]
with $i$ indicating entry and the integral taken
from entry. The first identity follows by
subtraction, including at clock changes where
$P,B,F$ have the same multiplier. Up to $\theta$
we have $\|Y_0^{\pm1}\|\le e^{t/10}$ and
$F_t/F_i\le e^{-t/2}$. By \eqref{e:compression-cost}
both bounds incur at most the additional factor
$h^{-C}\exp(C/h+C\sqrt\epsilon\,\Lambda_*)$
afterwards. Hence $G_0$ is bounded. In particular
the map from $(Y_i,P_i)$ to $Y$ has bounded
$n$th exterior power throughout. At $s_*$,
in $v$ units,
\begin{equation}\label{e:compression-end}
         P_*=B_* Y_*+R_* P_i,\qquad
            \|R_*\|(1+\|Y_0(s_*)\|)^{n-1}\le e^{-b''/h^2}
\end{equation}
for some $b''>0$, since $n\le3$.

\smallskip\noindent\emph{The contracting axis.}
In the axes $A,\xi,B$ of \eqref{e:return-flat},
denote the last unit vector by $e_B$. At $v=0$
we have $|u_B|\le C\chi$, decreasing the
exponent in $\chi=e^{-c_4\epsilon\Lambda_*}$
as needed. For the two incident families use
the exponential short row bounds at $s_*$ in
the proof of \eqref{e:all-difference}. On
$V_1$ use the backwards velocity calculation in
the proof of \eqref{e:one-wave}, starting with
$u_B=O(\bar h+\chi)$ by \eqref{e:one-flag} or
Theorem~\ref{t:all-rays} at zero momentum.

At this section $|B_*|\le C$ and
\[
                      |(I+B_*)e_B|\le C\chi
\]
in rest axes, projecting $e_B$ onto the screen
for light. Indeed in the transverse plane of
\eqref{e:compression-graph} we have
$k_\perp=-e_B e_B^t+O(\chi)$ and $\mathsf C=O(\chi)$
in $v$ units by \eqref{e:return-flat} and
\eqref{e:return-weak-current}. Use
$Se_B=e_B+O(\chi)$, $|Se_3|=\omega$ and
$|(Se_3)_B|\le|u_B|$ in that formula,
where $e_3$ denotes the old longitudinal axis.
For light the projected vector still has length
$1+O(\chi)$.

Finally $\mathcal H=O(\chi)$ and
$a=-1-u_B^2+O(\chi)$ in $v$ units by
\eqref{e:return-flat} and \eqref{e:return-flat-gap}.
On a first interval of length $c'\Pi$, for
small $c'>0$, $u_B$ remains exponentially small
by $u_B'=u_B(1-u_B^2)+O(\chi)$. Thus in parallel
frames the position and derivative at any $v$
are bounded linear functions of $(Y_*,P_*)$,
and at $v=20\Pi$ they are
\[
             \binom{Y_*+P_*}{0}
                      +O(e^{-c''\Pi})(|Y_*|+|P_*|).
\]
Indeed the homogeneous derivative multiplier
$\exp(\int_0^v a)$ has integral $1+O(e^{-c''\Pi})$
and the tide contributes at most
$C\Pi\chi\sup|Y|$ by integration.

For the term with $P_*=B_*Y_*$ the last map
therefore has bounded norm throughout and at
the end its $n$th exterior power costs
$O(e^{-c''\Pi})$ after decreasing $c''$, by
the estimate on $e_B$. Compose with the map to
$Y_*$. In the exterior power every term using
$R_*$ is exponentially small by
\eqref{e:compression-end}. The change to the next
entering clock has bounded ratio. This proves
\eqref{e:all-compression}. Finally
$A_j\lesssim_J h_j^{c_0}$ for some $c_0>0$ by
\eqref{e:central-scale}, and
$\log(1/\Delta)\lesssim h_j^{-2}$ throughout
the step by \eqref{e:ideal-factor} and
\eqref{e:affine-entry} at the successor, since
the entering momenta are bounded. This gives
the stated logarithmic bound.
\end{proof}

\subsection{Two rates of compression and the record of a single volume}

The two families of incident observers see the
same sequence of waves. Their bodies lose different
fractions of their volume on each step. We shall
recover the family and the individual wave amplitudes
just from the times when the volume exceeds a
given function of remaining affine time.

Use $p_j=|\pi_{j,x}|$ at entry, $u=-\log\Delta$,
$L_1=u$, $L_{i+1}=\log L_i$, and write $V_j$
for the value of $V_J$ at entry. Set
\[
       n=\begin{cases}
             3& b\notin V_2,\\
             5& b\in V_2\setminus V_1,
          \end{cases}
       \qquad \rho_3=1,\qquad \rho_5=3^{2/3}.
\]

\begin{theorem}\label{t:second-collapse}
For either family and every transverse Jacobi
matrix, with any fixed first entry $j_0$,
\begin{equation}\label{e:second-volume}
        \frac{V_j}{p_j\prod_{i=j_0+1}^j(3^{2/3}h_i^2)}
                                   \longrightarrow d_J\ge0 .
\end{equation}
The limit is positive for an open dense set of
Jacobi data and whenever the fields vanish at
a common sufficiently late point with independent
derivatives. If $d_J>0$, then
\begin{equation}\label{e:second-compression}
          \frac{V_{j+1}}{V_j}\sim
                  \rho_n\,\frac{h_j h_{j+1}^n}{c_{\eta_j}} .
\end{equation}
The sharp estimates \eqref{e:central-collapse}
and \eqref{e:central-optimal} hold respectively
for all data and for $d_J>0$, using
\[
              Q_m=L_1^{n/2}
                  \prod_{i=2}^m L_i^{(n+1)/2}.
\]

Suppose $d_J>0$. The set of times
\begin{equation}\label{e:volume-clock}
                 u>1,\qquad V_J(u)\ge u^{-4}
\end{equation}
eventually consists of one closed interval per
step with transverse crossings at both ends.
Write $l_j,r_j$ for the endpoints of this interval
and $h'_j=(2\mathscr A/r_j)^{1/2}$. Then
\begin{equation}\label{e:volume-reading}
       \frac{\log l_j}{\log r_j}\longrightarrow\frac n8,
       \qquad
       \rho_n h'_j (h'_{j+1})^n
             \left(\frac{l_{j+1}}{l_j}\right)^4
                       =c_{\eta_j}+o(1).
\end{equation}
Thus these times alone give $\eta_j^2$ up to $o(1)$
by the formula for $c_\eta$ in
Proposition~\ref{p:axis-constant}. The result
holds for any fixed affine normalization.
\end{theorem}

\begin{proof}
\emph{The position variations.}
Work first on a single step with $h=h_j$,
$\bar h=h_{j+1}$ and $P=|\pi_j|$. Normalize the
momentum variable by $P$ and the Hamiltonian by
the same constant. Theorem~\ref{t:all-rays} gives
$p_j/P\ge h^2$ eventually. Up to $s_*$ write
$D_3=q(\partial_x+O(h^4)\partial_\beta)$ in the
moving axes, with $q$ in $s$ units. We use the
following bounds from the proof of
\eqref{e:all-difference}, along the geodesic,
\[
      |u_0-\sigma e_3|+
       |\partial_{w,\pi/P}u_0|\lesssim h^{30},
     \qquad u_0=(D_s\pi,\mu N_s)/H_s .
\]
Indeed the argument there on the normalized
variables uses $H_s/P\gtrsim h^4 q$, which
also holds here since $|\pi_x|\asymp p_j$.
The terms other than the longitudinal component
of the numerator divided by $P$ are $O(h^{40})$
through one derivative before $s_0$, and
exponentially small thereafter even after
the two divisions by $H_s/P$.

The integral of the norm of the linearized
Hamiltonian generator in $(w,\pi/P)$ is bounded,
and its upper right block satisfies
\begin{equation}\label{e:second-hessian}
          \int_{\rm step} P\|H_{\pi\pi}\|\,
                               \dd t\lesssim h^{30}.
\end{equation}
Here and below use each Hamiltonian with its
own time differential. Up to $s_*$ differentiate
the two pairings following
\eqref{e:central-beam-cost}. The derivatives of
$u_0$ cost $O(h^{30})$ and the rows and scaled
lapse through two derivatives have bounded
integral there. Only the first pairing differentiated
in momentum enters \eqref{e:second-hessian}, with
the derivative falling on $u_0$. In $v$ units
the integral for the entire generator is exponentially
small by \eqref{e:central-beam-final} and the
argument before \eqref{e:all-difference}, now using
\[
          H_v/P\gtrsim h^2(q_*e^{-v}+h\bar h^5)
\]
from \eqref{e:affine-switch} or \eqref{e:second-switch}.

Start at any sufficiently late entry with
variations of all three positions and fixed
canonical covector. Let $X$ be their position
matrix at fixed current time, and $X_j$ its
entering value. These variations stay a graph
over position with slope bounded in the scaled
variables. In fact the fundamental matrix and
its inverse have bounded norm and the upper
right block is $O(h^{30})$ by integration. The
upper left block is therefore bounded below by
applying the inverse bound for the transpose to
vectors with second component zero. Thus a graph
of initial slope at most one has $X X_j^{-1}$
and its inverse bounded. In the chart
change $B=\partial w_f/\partial\bar w$ we have
$X_{j+1}=B^{-1}X_f$. The new slope bound is
\[
   C\frac{P}{|\pi_{j+1}|}
                \big(\|B\|^2+\|\partial_{\bar w}B\|\big)
                       \le\bar h^{1/3}.
\]
Indeed $\|B\|\lesssim h\bar h$,
$\|\partial_{\bar w}B\|\le\bar h^2e^{C\nu\Pi}$
as in Theorem~\ref{t:central-collapse}, and $|\pi_{j+1}|/P\ge
\bar h^{3/2+o(1)}$ by Theorem~\ref{t:all-rays}
and \eqref{e:affine-entry}. Take $\nu$ small.

\smallskip\noindent\emph{The inverse rest metric.}
Project these variations to the rest space,
or use their restriction to the initial
$\ker\pi$ on the screen, obtaining $J_0$ as in
the proof of Theorem~\ref{t:central-collapse}.
The mass is held fixed, so the pairing of the
affine variation with the tangent is constant.
Projection in the timelike case subtracts a
constant multiple of the tangent. This preserves
the Wronskian since the affine derivatives are
orthogonal to the tangent. The initial Wronskian
vanishes by closedness of the constant momentum
form on the initial slice. Synchronization
at fixed current time adds only multiples of
the tangent. For light we have exactly
$\pi^t X=\pi_{\rm initial}^t$ on all three
position variations, so the planes correspond
and $J_0$ is invertible in both cases.

In the timelike case the projected metric on
the slice is $\gamma+\pi\pi^t/\mu^2$, with inverse
\[
      N^{-2}D^t(I-vv^t)D,\qquad v=D\pi/H .
\]
The same matrix gives the inverse of the metric
restricted to $\ker\pi$ for light, acting on
covectors modulo $\pi$. Indeed it kills $\pi$
and inverts $\gamma$ on this plane. Multiplying
by $\dd\lambda/\dd t=N^2/H$ gives precisely
$H_{\pi\pi}$. Thus
\[
      \int_{\rm step}\|J_0^{-1}\|^2\,\dd\lambda
             \le C\|X_j^{-1}\|^2 h^{30}/P .
\]
Even $\|X_j^{-1}\|^2/P$ decreases by a factor
at most $\bar h^{1/3}$ per step by the graph
and chart bounds. Hence
\[
      G=\int_{\lambda_0}^\lambda
                  (J_0^t J_0)^{-1}\,\dd\lambda'
\]
has a finite limit. Write $J=J_0(C_0+G C_1)$
for any Jacobi matrix, as in the proof of
Theorem~\ref{t:central-collapse}. The ratio
$V_J/V_{J_0}$ tends to
$|\det(C_0+G_\infty C_1)|$. This is positive
on an open dense set, and for a common late zero
with independent derivatives by starting the
integral at that zero.

\smallskip\noindent\emph{The coefficient of the loss.}
Write $A\doteq B$ for a ratio differing from one
by a summable error over the steps, uniformly
within a step when applicable. For $J_0$ the
volume in either case is a constant times
\begin{equation}\label{e:second-jacobi}
                  \alpha H_t|\det X| ,
\end{equation}
where $\alpha=\sqrt{\det\gamma}/N_t$ in the
original entering clock. Indeed for light the
plane area factor in \eqref{e:central-jacobi}
is $|\det X|\,|\pi|/|\pi_{\rm initial}|$ by
the pairing identity above. The density is
constant at fixed labels and has ratio $\doteq1$
throughout the entering box by $\alpha=N_t^2/
|\det D_t|$, \eqref{e:return-entry},
\eqref{e:return-rows} and the lapse estimate
at \eqref{e:stretch-entry}.

Up to $s_*$, with $X$ still in the entering
labels, we have
\[
 \begin{aligned}
   \partial_s\log|\det X|&=\sigma\partial_x q+e_1,\\
   \partial_s\log|\pi_x|&=-\sigma\partial_x q+e_2,
           \qquad \int(|e_1|+|e_2|)\,\dd s\lesssim h^2 .
 \end{aligned}
\]
For the first equality use the trace of the
position equation on the graph. The derivative
of $u_0$ along it costs $O(h^{30})$, and the
transverse coefficients of $D_3$ cost $O(h^4)$
with one derivative in integral norm by the
proof of \eqref{e:central-beam-cost}. For the
second use the momentum equation with
$P/|\pi_x|\lesssim h^{-2}$. The remaining change
of both logarithms in $v$ units is exponentially
small by the same estimates as for
\eqref{e:second-hessian}. At the endpoint
$|\pi_x^f|/p_j\doteq g_*/3^{2/3}$ by the
characteristic derivative calculation in the
proof of \eqref{e:second-products}, valid also
for the first family by \eqref{e:central-back}.

At the change of chart the density acquires
the factor $|\det B|N_t^f/\bar N_t^i
\doteq|\det B|h^2 g_*$. In fact $N_t^f=h^2g_*N_v^f$
and the trace rates in $v$ and in the new
entering clock both equal one up to summable
errors by \eqref{e:return-flat},
\eqref{e:return-flat-gap} and \eqref{e:return-entry}.
The chart determinant cancels in
\eqref{e:second-jacobi}. As $H_t^i\doteq h^2p_j$,
the entering volumes $W_j$ of $J_0$ satisfy
\[
         \frac{W_{j+1}}{W_j}
                     \doteq 3^{2/3}\bar h^2\frac{p_{j+1}}{p_j}.
\]
This proves \eqref{e:second-volume} by multiplication
and the volume ratio limit. In the second family
use \eqref{e:all-second}. In the first,
$p_{j+1}\sim h\bar h p_j/(3^{2/3}c_{\eta_j})$
by applying the column $\bar h Z$ to $\pi^f$
using \eqref{e:axis-constant} and the chart error
before \eqref{e:central-condition}. This gives
\eqref{e:second-compression}.

The same proof gives within the step
\begin{equation}\label{e:second-inside}
       \frac{V_{J_0}}{W_j}
        \begin{cases}
             \doteq q & 0\le s\le s_* ,\\
             \asymp e^{-\tau_*-v}+h\bar h^n
                                  &0\le v\le20\Pi .
        \end{cases}
\end{equation}
Here $H_s\doteq q|\pi_x|$ in the first case.
In the second use \eqref{e:affine-switch} or
\eqref{e:second-switch} and the bounded change
from $s$ to $v$ units. Thus $V_{J_0}\lesssim W_j$
throughout and $V_{J_0}\asymp W_j$ at $s=\theta/2$.
Also $u\lesssim h^{-2}$ throughout and
$u\asymp h^{-2}$ at that section by
\eqref{e:ideal-factor} at the next entry and
\eqref{e:affine-early} with the present $p_j$,
as in \eqref{e:second-early}. Iterating
\eqref{e:second-compression} gives $W_j=h_j^{n+o(1)}$
and $Q_m V_{J_0}\lesssim h_{j-m}W_{j-m}$ with
two sided comparison at that section, since
$\log(1/h_{j+1})\asymp h_j^{-2}$. There
$\log L_m\asymp h_{j-m}^{-2}$, proving both
sharp bounds.

\smallskip\noindent\emph{Locating the entries from the volume.}
Take $d_J>0$. Then \eqref{e:second-inside} holds
for $V_J/V_j$ with $\sim$ in the first line.
At entry $u\asymp\log(1/h)$ by
\eqref{e:ideal-factor} and \eqref{e:affine-entry}.
Up to $s=\theta/2$ we have $q\asymp1$, with
$q\to1$ for $s\to0$ by \eqref{e:slab-long}
and \eqref{e:return-entry}. In particular
$V_J\sim V_j$ if $u=o(h^{-2})$ on the step,
since $u\gtrsim t-O(\log(1/h))$ up to this
section by \eqref{e:affine-early} and lapse decay.

At $T=1$ and subsequently at $t_a=h^6$ we have
\begin{equation}\label{e:second-wave-time}
                       u\sim 2\mathscr A/h^2 .
\end{equation}
At the first point $N_s\asymp\lambda_h$ by
Theorem~\ref{t:wave-geometry} and the area
coordinate change with $g\pm b\asymp1$ as in
\eqref{e:causal-wave}. Also $H_s\asymp l_h p_j$,
and $\Delta\asymp N_s^2/H_s$ as in the proof
of Theorem~\ref{t:ideal-strength}. To the second
point the logarithmic affine density changes by
$O(\log(1/h))$. Indeed \eqref{e:ideal-rate} is
bounded there in $s$ units by the estimates
for small $T$ in Corollary~\ref{c:all-wave},
and strictly negative with a uniform margin
for sufficiently small $T$. Thus the remaining
length stays comparable to this density.

From $s=\theta/2$ until $T=1$ we have
$q\gtrsim l_h$ since $q\asymp1$ on the fixed
interval and $q\asymp t_a$ on the long tube.
Hence $u^4 V_J\to\infty$ uniformly on this
interval since $n\le5$. From $t_a=h^6$ onwards
$u^4 V_J\to0$ uniformly to the next box by
\eqref{e:second-inside}, since $n\ge3$.
Since $u^4 V_J\to0$ also at entry, equality
in \eqref{e:volume-clock} is attained in both
of the intervening ranges. At any such equality
in the first range we have $u\asymp V_j^{-1/4}
=o(h^{-2})$, hence $u\sim V_j^{-1/4}$. In the
second range $u\sim 2\mathscr A/h^2$ by
\eqref{e:second-wave-time}, and $q=h^{8-n+o(1)}$
by \eqref{e:second-inside}. In particular $T\to0$.

To see the direction of crossing, differentiate
in $s$ at these equalities. The logarithmic
derivatives of $\alpha$, $|\det X|$ and
$V_J/V_{J_0}$ are $O((1+s)^C q)$. For the first
use \eqref{e:axis-slope} and \eqref{e:return-rows}
at entry and the position equation. For the
second use the graph bound and the pointwise
row estimates in the proof of
\eqref{e:central-beam-cost}. For the last,
$C_0+G C_1$ has invertible limit and
\[
       \|\partial_s G\|\lesssim
         \|X_j^{-1}\|^2 h^{30}q/P
\]
by the inverse metric calculation and the
pointwise bound for the momentum derivative of
$u_0$. In the first range $s=o(1)$, while in
the second $s=O(\log(1/h))$ and this common
bound on the logarithmic derivatives is $o(1)$.
Also
\[
       \frac{\dd\log H_s}{\dd s}
                  =-\kappa-k(v,v)=-c+o(1)
\]
by $k_{33}=c-\kappa$ and $v=\sigma e_3+O(h^{30})$
for the spatial velocity. In $s$ units $c=O(1)$
at the first crossing range and $c\asymp1$ in
the second. Here the entries of $k$ are respectively
$O(h^{-2})$ and bounded by \eqref{e:slab-long}
and the estimates for small $T$.

Now $\dd u/\dd s$ is comparable to $h^{-2}$
in the first range by \eqref{e:affine-early} and
to one in the second. Thus
$\dd\log(u^4 V_J)/\dd s$ is positive at every
equality in the first range and negative at
every equality in the second, by
\eqref{e:second-jacobi}. This gives a single
interval, with $l_j\sim V_j^{-1/4}$ and
$r_j\sim 2\mathscr A/h^2$. Substitution
in \eqref{e:second-compression} proves
\eqref{e:volume-reading}.
\end{proof}

\subsection{Reading the two phases from the long directions}

The extra loss in the second family occurs in the
shortest direction. The other lengths give the
phase information needed to tell whether arbitrarily
long strings of passages are forced for \emph{all}
causal curves approaching the same endpoint.
Use the products of heights $B_j^*$ defined before
Corollary~\ref{c:second-integral}.

\begin{corollary}\label{c:second-stretch}
In Theorem~\ref{t:second-collapse} there are fixed
real linear forms $\mathfrak a,\mathfrak b$ as in
Theorem~\ref{t:central-stretch}, with $\mathfrak b=0$
for light, such that at entry to step $j$
\begin{equation}\label{e:second-stretch}
     J^tJ=\mathfrak b^2+
             (B_{j-1}^*)^{-2}\mathfrak a^2+O(h_j^\delta)
                    \qquad(\delta>0).
\end{equation}
Throughout the change of axes from $s_*$ to $s_f$
replace $B_{j-1}^*$ by $B_j^*$. For $d_J>0$
the latter estimate holds also at $r_j$ of
Theorem~\ref{t:second-collapse}. In that case
$\mathfrak a\ne0$ and in the timelike case the
two forms are independent. At entry all but the
smallest singular value of $J$ are then $h_j^{o(1)}$,
and the smallest is $h_j^{n+o(1)}$.

For $d_J>0$ let $S_j$ be the product of all
singular values except the smallest at $r_j$.
With $h=h_j$ and the signed coefficient $d_h$
of \eqref{e:height-phase-map},
\begin{equation}\label{e:second-angle}
     d_h\sin\varphi_j
            =1-e^{-\pi\eta_j^2/2}(S_{j-1}/S_j)^2+o(1).
\end{equation}
Thus the Jacobi matrix alone in affine time
determines $|\sin\varphi_j|$ to $o(1)$ and hence
which subsequences have the property of
Proposition~\ref{p:causal-density}.

Still with $d_J>0$, for paths from Theorem~\ref{t:central-entry}
let $y_j$ be \eqref{e:central-signed} with
the auxiliary signs of \eqref{e:phase-away}.
The singular values recover every pair $(y_j,y_{j+1})$
up to simultaneous reversal and $o(1)$, including
when these parameters are unbounded. They also
recover the sign of $\sigma_j\cos\varphi_j$
with $\sigma_j$ the actual incident sign. In an
oriented parallel frame the same $J$ determines
the signed sequence $y_j$ to $o(1)$, up to one
overall sign for timelike observers.
\end{corollary}

\begin{proof}
\emph{Separations in the transverse plane.}
Use $J_0$ from the preceding proof and write
$\mathcal X$ for its full position matrix. Start
the products $B_j^*$ at the entry $j_0$ where
the variations start. Put $m_j=\prod_{j_0<i\le j}
h_i^{3/2}$. As in \eqref{e:stretch-component},
\[
       m_j\|\mathcal X_j\|\le h_j^{-o(1)},\qquad
       \pm m_j\dd\zeta\,\mathcal X=\ell+O(h_j^{1/8})
\]
throughout the step. Indeed the chart estimate
there is independent of the momentum, and
$\dd\zeta(\mathcal X-\mathcal X_j)=O(h^2\|\mathcal X_j\|)$
by the graph
bound, the $O(h^2)$ integral for the $\zeta$
column before $s_*$ and the exponentially small
integral thereafter. Also, with $F_j$ as in
\eqref{e:stretch-transfer},
\[
           F_j B_{j-1}^*/m_j=F_*(1+O(h_j^{1/4})),
                         \qquad F_*>0
\]
by the second line there. The coframe estimates
\eqref{e:stretch-entry} and \eqref{e:stretch-transfer}
apply on both families, since the latter used
only the position bound from
\eqref{e:central-beam-final}.

For $h^5\le T\le T_1$ with $T_1$ small,
$|X|\le2T$ on the geodesic. Here the first line
of \eqref{e:stretch-transfer} holds with
$e^{-\widehat P}$ in place of $b_j^{-2}$, as at
\eqref{e:length-height}. Indeed
integrating the current bounds $O(T^{3/4})$ of
\eqref{e:milne-currents} on the axis and then
in space gives
\[
       e^{\widehat P/2}=b_j+O(T^{3/4}),\qquad Q=O(h^{-1})
\]
in the central fit, using \eqref{e:central-Q} and
the physical twist equations as in
\eqref{e:wave-normalize}. The value of
$e^{\widehat P/2}$ on the axis at $T=0$ differs
from $b_j$ by an exponentially small amount.
Use \eqref{e:stretch-metric} with
$W^{-t}=E L^{-t}$ up to exponentially small
errors as in \eqref{e:angular-early}. The change
from the central parameter to the ray is
exponentially small by \eqref{e:causal-wave}
and the derivative bounds in that comparison.
As at $s_*$, $N_s/q=O(h^{-2})$ in the normalization
there by \eqref{e:central-mass}, so the last
term of \eqref{e:stretch-metric} is negligible.
At $r_j$ we have $T=h^{7-n+o(1)}$, giving the
original estimate there. Thus the spatial term
in the Gram matrix gives the term in
$\mathfrak a=F_*\ell$. The error is
$O(h_j^{1/8-o(1)})$ since
$(B_j^*)^{\pm1}\le C^j=h_j^{-o(1)}$.

For unit mass the other term is $(\pi^t\mathcal X)^2$.
The variation of $\pi^t\mathcal X$ on a step is
$O(h^8P\|\mathcal X_j\|)$ by the calculation after
\eqref{e:stretch-component}, with $P=|\pi_j|$.
Indeed the mass component in $u_0$ is $O(h^{30})$,
the integral of $|\delta H|$ costs $O(P\|\mathcal X_j\|)$,
and that of $|\delta N|$ costs $O(h^{-2}N_0\|\mathcal X_j\|)$
by \eqref{e:central-mass}. On the last interval
both integrals are exponentially small relative
to $P\|\mathcal X_j\|$. This yields a fixed limiting form
$\mathfrak b$ with error $O(h_j^6)$ and proves
the formula for $J_0$.

At a sufficiently late start, $\ell$ is within
$O(h_{j_0}^{1/8})$ of $\pm\dd\zeta$, and in the
timelike case $\mathfrak b$ is within $O(h_{j_0}^6)$
of the initial momentum. The angle of that
momentum with the $\zeta$ line has sine bounded
below by $h_{j_0}^{o(1)}$, by \eqref{e:null-sign}
or $|\pi_{j,\eta}|/|\pi_j|=h_j^{o(1)}$ in the
proof of \eqref{e:all-second}. This proves the
independence, and nonvanishing on $\ker\pi$ for
light. A constant affine rescaling does not change
the conclusion.

For arbitrary $J$ compose the forms with
$C_0+G_\infty C_1$. The tail estimate for $G$
following \eqref{e:second-hessian} costs only
$O(h_j^{30})$ and this constant matrix is invertible
when $d_J>0$. The singular value assertions now
follow from \eqref{e:second-stretch} and the volume
formula. In particular $S_j\sim C_J/B_j^*$ for
some $C_J>0$, with coefficient $|\mathfrak a|$
for light and $|\mathfrak a\wedge\mathfrak b|$
for unit mass. Hence $(S_{j-1}/S_j)^2\sim b_j^2$
and \eqref{e:height-phase-map} gives
\eqref{e:second-angle}. Use \eqref{e:volume-reading}
and $|d_h|=\sqrt{1-e^{-\pi\eta_j^2}}+o(1)$
bounded away from zero to recover $|\sin\varphi_j|$.

\smallskip\noindent\emph{Resolving a phase near the imaginary axis.}
To recover $y_j$ even for small $|\cos\varphi_j|$
we need the cosine to relative accuracy. We use
the logarithmic term of \eqref{e:amplitude-axis}.
Write $r,s$ for the two complex coefficients
there, $L=\log(1/h)$, and use $E_h,b_h$ as in
Proposition~\ref{p:height-limit}. Then
\begin{equation}\label{e:volume-logarithm}
         Ls=a b_h\,
          \frac{b_h\cos\varphi_j+i(\sin\varphi_j-d_h)}
               {1-d_h\sin\varphi_j}
                        +O(E_h),\qquad a=4\gamma/\pi .
\end{equation}
Indeed use $P^X$ from \eqref{e:profile-shift}.
At the moving division $v=-X$ the jumps on
the right and left are $K_R(-l_h X),K_L(-l_h X)$.
Differentiate their difference in
\eqref{e:small-angle-data} at $X=0$.
Since $P^0=0$, the derivatives of $C^X$ cancel
and $\pi\partial_X P^X=H_- - H_+$ there, with
$H_\pm$ as in \eqref{e:amplitude-slope}. Thus
the formula following \eqref{e:amplitude-jump}
gives $S(s)=O_h(\partial_X P^X)O_h^t$ in the
current matrix notation. Here $\partial_X P^X$
is $l_h\partial_{\xi_\infty}P$ in the proof of
\eqref{e:height-return}, up to the factor
$1+O(h^{2-\rho_*})$ of the area normalization
in \eqref{e:central-graph}. Changing the common
starting point of the two transports also
contributes zero to their jump difference at
the pole. Hence the derivative estimate there
gives, for the angle $\theta_h$ of $O_h$,
\[
      Ls=-a b_h e^{2i\theta_h}(b_h-i d_h)
                       +O(L^{-1/2}).
\]
Apply the final rotation calculation in
\eqref{e:height-phase-map} to obtain
\eqref{e:volume-logarithm}.

For $\beta=1/100,1/50$ write $x_\beta=(h'_j)^\beta$.
Between $l_j$ and $r_j$ take any time with
\[
            V_J(u)/V_J(l_j)=l_{h'_j} x_\beta ,
              \qquad l_{h'_j}=h'_j/\log(1/h'_j).
\]
Such times exist by the endpoint estimates.
They have $T=C_j x_\beta(1+O(h^{1/3}))$ with
the \emph{same} $C_j\to1$ for both choices. Indeed
before $s_*$ we have
$V_J/V_j=q(1+O(h^{1/3}))$ by the proof of
\eqref{e:second-inside}, using the tail bound
for $G$ and the $O(h^{1/2})$ lapse oscillation.
Also $q/t_a=1+O(h)$ by constancy at fixed
labels in the fit and the comparison as in
\eqref{e:second-products}. Thus
$C_j=(l_{h'_j}/l_h)V_J(l_j)/V_j$.

Let $S(u)$ denote the product defining $S_j$
but at the indicated time. The coframe estimate
above gives
\[
     2\log(S(u)/S_j)
              =2\log b_j-\widehat P+O(h^{1/10}).
\]
Indeed the nonzero singular values of the leading
form are bounded below by $h^{o(1)}$. On the
incident characteristic, $X=-\sigma_j T$ up
to exponentially small errors. Integrate
\eqref{e:milne-currents} first on the axis and
then in space to find
\[
    \widehat P=2\log b_j-\sigma_j T\Re(r+s\log T)
                                         +O(T^{7/4})
\]
at these times. Consequently the two readings
\[
      A_\beta=\frac{2}{x_\beta}\log\frac{S(u)}{S_j}
       =\sigma_j C_j\Re\big(r+s\log(C_j x_\beta)\big)
                                                +O(h^{1/200})
\]
eliminate $r$ by subtraction. By
\eqref{e:volume-logarithm} and \eqref{e:phase-away}
we get
\[
   100(A_{1/100}-A_{1/50})
         \sim \sigma_j L\Re s
         \sim \frac{\sigma_j a b_h\cos\varphi_j}{b_j^2} .
\]
Indeed $E_h=O(L^{-1/6})=o(|\cos\varphi_j|)$.
Both $b_j^2$ and $b_h=e^{-\pi\eta_j^2/2}+o(1)$
are known to relative $o(1)$. This determines
the claimed sign and $\cosh y_j=1/|\cos\varphi_j|$
to relative $o(1)$, hence $|y_j|$ to absolute $o(1)$.
Choose the representative of the pair with
$y_{j+1}-y_j>0$. Then \eqref{e:central-add} gives
$d_h\sin\varphi_j=-|d_h|\tanh y_j+o(1)$, so
\eqref{e:second-angle} supplies the sign whenever
$|y_j|$ stays away from zero. Adding
$d(\eta_j^2)+o(1)$ gives the second component.

\smallskip\noindent\emph{The signs in a parallel frame.}
Write $J_r=J(r_j)$ and $J_\beta$ for $J$ at the two
sampling times. Use the orientation convention of
Theorem~\ref{t:oriented-record}. In suitable oriented
parallel axes, identifying the first two coordinates
with $\mathbb C$, we have at all three times
\[
    J=\left(\pm (B_j^*)^{-1} b_j e^{-\widehat P/2}
                   e^{i\theta}\mathfrak a,\ \mathfrak b\right)
                       +O(h^{1/10})
\]
with one sign and $\theta(r_j)=0$, omitting the last
component for light. Indeed the coframe calculation
above gives the first row in the triangular axes.
The boosted component is along $\sigma_j e_3$ up to
exponentially small errors, as in the proof of
\eqref{e:oriented-curve}. The comparison of
\eqref{e:oriented-boost} with the fitted connection
there has exponentially small error in harmonic time
also for the second family by the direction and
displacement bounds following \eqref{e:all-second}.
It applies over this interval of length $O(L)$.
Thus in $T$ the angle change is given, to the
same accuracy, by integrating
\[
       2\,\dd\theta=-\iota_j e^{\widehat P}\dd\widehat Q
        =\iota_j\Im(U+\sigma_j R)\,\dd T/T
\]
along the fitted characteristic, by \eqref{e:force-screen}.
Since $U=-Xs+O(T^{7/4})$ there, the two angles satisfy
\[
        2\theta_\beta
          =\iota_j\sigma_j T\Im(r+s\log T)+O(T^{7/4})
\]
by \eqref{e:milne-currents}. The lower endpoint
$T=h^{7-n+o(1)}$ contributes less than the error.

For coordinate vectors $v,w$ of the coefficient space set
\[
  D_\beta=\frac{2}{x_\beta S_j^2}
    \begin{cases}
       \det(J_r v,J_\beta v) &\text{for light},\\
       \det(J_r v,J_\beta v,J_r w)&\text{for unit mass}.
    \end{cases}
\]
Expanding as for $A_\beta$, with $C_J=\lim S_j B_j^*$,
gives
\[
 \begin{aligned}
    100(D_{1/100}-D_{1/50})
       &=K\,\iota_j\sigma_j L\Im s+o(1)\\
       &=K\,a b_h\sgn(\sigma_j\cos\varphi_j)
                             \tanh y_{j+1}+o(1),\\
    K C_J^2&=
      \begin{cases}
        \mathfrak a(v)^2 &\text{for light},\\
        \mathfrak a(v)(\mathfrak a\wedge\mathfrak b)(v,w)
                                             &\text{for unit mass}.
      \end{cases}
 \end{aligned}
\]
The second equality uses \eqref{e:volume-logarithm}
and \eqref{e:central-add} with the auxiliary sign
$-\sgn\cos\varphi_j$. At least one choice has
$K\ne0$. Such a choice is recognized by a positive
upper limit of the absolute reading, since
$|y_{j+1}-y_j|$ stays bounded below. Fix it once.
The sign of $K$ is positive for light and constant
for unit mass. This determines all signs needed
to recover the sequence to absolute error $o(1)$.
\end{proof}
\subsection{Conjugate points on the exceptional line}
\label{s:line-conjugate}

The maximization in a single wave need not persist
through a change of axes. One displacement is
particularly effective. It is almost longitudinal
in the preceding wave and follows the contracting
axis of the next one. Its cost inside the two
steps is smaller than the contribution of the
curvature of the axis at their junction.

\begin{theorem}\label{t:line-conjugate}
Use the signed phases $y_j$ in
\eqref{e:central-signed} with the auxiliary signs
$\sigma_j=-\sgn\cos\varphi_j$. Suppose infinitely
many $j$ satisfy
\begin{equation}\label{e:line-side}
        y_j y_{j+1}>0,\qquad
        \min(|y_j|,|y_{j+1}|)\ge 1/(j+1).
\end{equation}
For every geodesic with $b\in V_1\setminus\{0\}$,
timelike or null, every point has infinitely many
future conjugate points. In fact for all sufficiently
late such $j$ there is a negative direction of
the index form supported between entries $j-1$
and $j+1$.
\end{theorem}

\begin{proof}
\emph{The side of entry.}
We use one fixed affine normalization. Put
$h=h_j$, $g=h_{j-1}$, $r=h_{j+1}$ and use $i$
for entry on step $j$. A subscript $f$ denotes
the end of a step before changing labels.
By \eqref{e:one-flag}, \eqref{e:one-position}
and the size condition of \eqref{e:line-side},
\[
   \mathcal E_j=h^{-1+o(1)},\qquad
   \mathcal E_{j+1}=r^{-1+o(1)} .
\]
Theorem~\ref{t:one-integral} gives $|x_i|\gtrsim1$.
We need also
\begin{equation}\label{e:line-entry-side}
           \sgn x_i=-\sgn\mathcal P_{2,j+1}.
\end{equation}
Indeed stop at small fixed $T$ in the wave of
step $j$. There the old longitudinal velocity
has sign $\sigma=\sgn\mathcal P_{2,j+1}$ and
modulus at least $1/2$ by the proof of
\eqref{e:one-wave}. Straighten the axis at this
time. Keep the point, transverse momenta and
mass fixed and increase $\sigma\pi_x$ continuously
to one. Follow all these geodesics backwards.

The separation proof of Theorem~\ref{t:one-integral}
applies throughout this variation. To check this,
the spatial covectors remain bounded by
\eqref{e:all-coarse} and the energy in $s$ units
at the stop is bounded below by half the original
energy, by its longitudinal component. Thus
$h^2\log H_s\ge-2\mathscr A/3+o(1)$ there.
If the entering positions approached zero,
up to the crossing of $m=1.21$ in that proof
we would still have
\[
        h^2\log(H_s/N_s)\le o(1),\qquad
                        F\le 2\mathscr A/3+o(1).
\]
In fact the physical transverse momenta up to
the stop cost $\exp(o(h^{-2}))$ by the same row
transport. Exceeding any fixed positive threshold
in the first bound would force one longitudinal
light direction up to the stop and hence one
characteristic foot of modulus $3^{1/3}+o(1)$
already before the crossing. The bound on $F$
uses just the lower bound at the stop and
$(\log H_s)'\le C/h$. These two upper bounds
give \eqref{e:one-lower} and the same contradiction
by balancing the currents. At the last value
$\sigma\pi_x=1$ the longitudinal direction persists
back to entry with velocity $\sigma+o(1)$.
Indeed its covector component stays bounded
away from zero by scalar transport with bounded
integral of $|\partial_x q|$, the short rows and
mass term giving vanishing errors as in
\eqref{e:all-coarse}. The entering position tends
to $-\sigma 3^{1/3}$ by the characteristic feet.
Continuity proves \eqref{e:line-entry-side}.

\smallskip\noindent\emph{The quadratic form.}
Write the optical equations, allowing a drift
$b_0$, as
\[
   \dot w=b_0+D^t u,\qquad
   G=(D\pi,\mu N),\qquad H=|G|,\qquad
   V=G/H=(u,m).
\]
The dot refers to the clock in use. For a
variation $Y$ of position at fixed time take
$U=(U_{\rm sp},U_4)$ perpendicular to $V$ with
\begin{equation}\label{e:line-control}
  \dot Y=\partial_Y b_0+(\partial_Y D)^t u+
                                      D^t U_{\rm sp}.
\end{equation}
For light we take $U_4=0$. Use continuous fields
with piecewise smooth velocities and zero end
values. With the spatial derivatives of $G$ at
fixed covector, the contribution to the index
form in one chart is
\begin{equation}\label{e:line-index}
 \int\!\left(
    H |U|^2-2 U\cdot\partial_Y G
    -V\cdot\partial^2_{Y,Y}G
    -\pi\cdot\partial^2_{Y,Y} b_0
                                      \right)\dd t .
\end{equation}
Here $t$ in the integral denotes the chosen time.
At a change of spatial labels $w_-=\Phi(w_+)$
add
\begin{equation}\label{e:line-junction}
             \pi_-\cdot\partial^2_{Y_+,Y_+}\Phi .
\end{equation}

For timelike curves differentiate minus $\mu$
times proper time twice, using $m=\sqrt{1-|u|^2}$
and $\delta V=U$. The result is the rest index
form on the projection of the variation. For
light, \eqref{e:line-control} gives
$(\pi\cdot Y)'=0$, so the variation represents
a screen field. Differentiate half the affine
energy twice, keeping the affine parameter of
the reference fixed. Its integrand in this clock
is $(\dd t/\dd\lambda)N^2(|u|^2-1)/2$, with
$\dd t/\dd\lambda=H/N^2$ on the reference.
The first variation of $|u|^2$ vanishes. In
both calculations the terms in the second
variation of position integrate to the boundary
pairing with $\pi$ by the Hamilton equations.
This gives \eqref{e:line-index} and the chain
rule gives \eqref{e:line-junction}. Changes of
clock alone have no cost.

\smallskip\noindent\emph{A variation returning along the contracting axis.}
We first prescribe the field backwards on step
$j$. For the entering labels straighten $D_3$
initially, a change of size $O(h^5)$ through
the required derivatives by \eqref{e:return-entry}.
Include this change in the map from these labels
to those of the preceding step. We have
\begin{equation}\label{e:line-small}
  |\pi|\le h^{3/2+o(1)},\qquad
  |\pi_x|+|\pi-\pi_i|\le h^{40}.
\end{equation}
Here and below we may use the straightening at
$s_*$ with the same precision. Indeed by
\eqref{e:angular-drift}, \eqref{e:angular-early}
and their proof, its difference from the entering
labels through two derivatives is $O(h^{90})$.
The drift is the time derivative of the change
at fixed normal labels, starting at the identity.
Now use the fixed label estimate in the proof
of \eqref{e:one-shear}. Also $N_{0,j}\le h^{62}$ by
\eqref{e:affine-transfer} and
\eqref{e:axis-slope-gain}.

Use the vector $Z$ for the return from $j$ to
$j+1$ and put
\[
        W=\frac{r^3 e^{-u_\infty(w_*)}}{d_2} Z .
\]
The coefficient here is constant. At the centre
$|W|\le h^{-2}$ by \eqref{e:axis-slope-variation}.
On the last unit of $v$ time write the last
optical row in the axes $A,\xi,B$ as
\[
       D_B=\alpha(v,w) r^3 Z+
                         O(e^{-(1-C\nu)\Pi-v}),\qquad
                  \alpha\asymp1 .
\]
This holds with two spatial derivatives, allowing
$e^{C\nu\Pi}$ on the derivatives of $\alpha$.
Integrate the row equation backwards using
\eqref{e:return-damped}. The coupling with
$X_2$ is $O(e^{-(1-C\nu)\Pi})$ and that with
$X_1$ bounded. The terminal lapse change is
included in $\alpha$.

Let $l$ decrease smoothly from one to zero on
this unit interval. With $e_B$ the corresponding
unit vector in velocity space take
\[
        U=l'\,\frac{e^{-u_\infty(w_*)}}{d_2\alpha(v,w)(1-u_B^2)}
                                 (e_B-u_B V),\qquad Y_f=0 .
\]
Then for some $\delta>0$,
\[
             Y=l W(w_*)+O(r^\delta).
\]
In fact $|u_B|=o(1)$ there by the proof of
\eqref{e:one-wave} and the entry estimate for
$u_3$ at the successor. The control costs
$r^{-3}h^{-C}$ and the other rows are exponentially
smaller than $r^3$. The labels differ from $w_*$
by $O(r^{1/2})$, and the derivatives of $Z$ cost
$e^{C\nu\Pi}$. In these estimates $\nu$ is
sufficiently small, decreasing $\delta$ if needed.
The cost of the first and third terms of
\eqref{e:line-index} is smaller than every
power of $h$, since $H\le r^{50}$ by
\eqref{e:one-flag} at the next entry and the
bounded energy rate. The second term integrates to
\begin{equation}\label{e:line-bend}
         \pi^f(\partial_W W)(w_*)+O(r^{\delta'})
\end{equation}
for some $\delta'>0$. Indeed the derivative of
$\alpha$ multiplies $\pi^f(Z)$, which costs
$O(r^{50})$ at $w_f$ by the flow chart and
$|\pi_{j+1,x}|\le r^{59}$. The chart truncation
of Proposition~\ref{p:return-plane} is harmless
here. The change in $\pi$ on this interval is
$O(r^2)$ by the row estimates. The remaining
integrand is $-2l'l$ times the displayed pairing,
up to the indicated error.

For the rest of the step back to $t=1$ take
$U=0$. On $[0,1]$ allow a control in direction
$e_3-u_3 V$ to prescribe any $Y_i^x$ with
$|Y_i^x|\le1$. This costs $|U|\le h^{-6}$
since $D_3=h^2(1+o(1))\partial_x$ up to the
negligible tilt and $u_3=O(h)$ there. Indeed
for a constant multiplier the response of the
entering $x$ position is $-h^2(1+o(1))$ by
integration of \eqref{e:line-control}.
Throughout, $|Y|\le h^{-3}$ by the integrated
derivative bounds for the rows. Write $y=(\eta,\zeta)$
for the two parameter labels within the step,
distinguishing them from the signed phases.
The result at entry and the cost on this part are
\begin{equation}\label{e:line-back}
       Y_i^y=\mathcal L/d_2+O(h^{10}),\qquad
                  |\text{cost}|\le h^{20},
       \qquad \mathcal L=L_B-Q_\infty L_A .
\end{equation}
Indeed in fixed labels the transverse columns
have integrated norm at most $h^{50}$ through
two derivatives as in the proof of
\eqref{e:one-shear}. For the length of the
variation use also the bounded integrated
derivatives of the longitudinal column in
\eqref{e:continuous-contraction} and its proof.
These estimates with \eqref{e:line-small} give
the cost by \eqref{e:line-index}. For the lapse
use \eqref{e:central-mass} with two derivatives
as in the proof of \eqref{e:central-beam-cost}.
For the last pair of components of $W$ use
\eqref{e:angular-output}.

\smallskip\noindent\emph{The change of axes.}
Let $\Phi$ take the entering labels of step $j$
to the preceding labels straightened at $s_*$
of step $j-1$. Use a minus subscript in formulas
for that step. At entry on $j$ take the vector field
\begin{equation}\label{e:line-field}
        W_i=\frac{\Lambda}{d_2}(D_2-F D_1),\qquad
        \Lambda=\frac{t_a e^{\widehat P/2}}{N_t/N_0},
        \qquad F=e^{P_i}(Q_\infty-Q_i).
\end{equation}
Here $P_i,Q_i$ are functions on the entering
graph as in Proposition~\ref{p:shear-derivative}.
In $\Lambda$ take $N_0=N_t(x_c,y_*)$ as in
Theorem~\ref{t:angular-transfer}.
For $Q_\infty$ it suffices to use its affine
Taylor polynomial at $y_*$. Choose the free
component $Y_i^x=W_i^x$ evaluated on the geodesic.

At $(x_i,y_*)$ we have
\begin{equation}\label{e:line-fibres}
      W_i^y=\mathcal L/d_2+O(h^{14/5}),\qquad
              W_i^x=(1+o(1))a_2^\circ .
\end{equation}
The first comparison includes one derivative.
Use \eqref{e:angular-early} and
the triangular coframe in \eqref{e:stretch-metric}.
Indeed its two inverse transpose rows acting on
$L$ give
\[
      e^{\widehat P/2} L_A,\qquad
       e^{-\widehat P/2}(L_B-Q_i L_A)/t_a .
\]
The rotation into these axes costs
$O(h^{4-\rho_*})$ with a derivative by
\eqref{e:return-plane} and the angle equation
before \eqref{e:central-lax}. Even with the
factor $F$ the error in \eqref{e:line-fibres}
is sufficient. The estimates apply at the
actual entering position as well, with the
right hand sides read at $y_*$. Indeed the
parameter displacement costs $O(h^{50})$ as
in the proof of \eqref{e:one-shear}. Two
derivatives on the graph cost at most $h^{-10}$
by that same angle equation, the entering
bounds and the affine extension just made.
Also $\Lambda=1+o(1)$ with bounded derivative
by \eqref{e:stretch-entry} and its proof.

To see the second comparison and estimate the
change of labels, put $\rho_*^-=\exp(-\tau_{*,-})$,
$\rho=\rho_*^- e^{-v}$ on the preceding step,
and $\rho_f=\rho(20\Pi_-)$. We shall allow losses
$h^{-\gamma}$ for arbitrarily small fixed
$\gamma>0$ on this step, by taking the small
coefficients of the comparisons sufficiently
small. Any fixed power of $1/g$ is admissible
in such a loss. In the old labels, writing $x_-$
for the first coordinate and $y_-$ for the others,
put $T=\Phi_* D_2$, $A=\Phi_*D_1$.
By \eqref{e:return-damped}, including the constant
final rotation, through two derivatives in these
labels,
\begin{equation}\label{e:line-old-rows}
 \begin{aligned}
      T&=\rho_f\big(k_0\partial_{x_-}+O(h^{6-\gamma})\big),
           & k_0&\asymp1,\\
      A&=O(h^{3-\gamma}\rho_f),&
             \rho_f/|d_2|&\le h^{3/2-\gamma}.
 \end{aligned}
\end{equation}
The derivatives of $k_0$ cost $h^{-\gamma}$.
Indeed use \eqref{e:axis-constant}, the formula
for $b_2$ in \eqref{e:return-damped} and
\eqref{e:return-new-h} on the preceding step.
For the last bound the $\eta$ component of $T$
in the unscaled chart basis has size $\rho_f$
up to these losses by the proof of
Proposition~\ref{p:return-plane}. The scalings
of the chart are $h,h^{3/2},h^{3/2}$. Its
unscaled derivatives and those of its inverse
cost $h^{-\gamma}$, and the degree eighty
truncation there allows \eqref{e:line-old-rows}
also for the actual chart. In particular
\[
      |\partial^2\Phi|\le h^{2-\gamma},\qquad
        |\partial (D_2^x/d_2)|\le h^{3/2-\gamma}
\]
in the entering labels. The second estimate uses
the factor $h^{-1}$ for the $x$ component and
a gain of $h$ on differentiation. Now use
\eqref{e:return-rows} and $|a_2^\circ|\gtrsim\sqrt h$
to finish \eqref{e:line-fibres}. We obtain
\begin{equation}\label{e:line-match}
 \begin{aligned}
    Y_i&=W_i+O(h^{14/5}),\qquad Y_-^f=\dd\Phi\,Y_i,\\
    |Y_-^{f,x}|&\le h^{3/2-\gamma},\qquad
                         |Y_-^{f,y}|\le h^{7/2-\gamma}.
 \end{aligned}
\end{equation}
For the last estimate use $|F|\lesssim h^{-1}$
in \eqref{e:line-old-rows}.

We now combine \eqref{e:line-bend} with
\eqref{e:line-junction}. In the first pairing we
may replace the covector by $\pi_i$ and
$\partial_W W$ by $\partial_{W_i}W_i$, at total
cost $O(h^{21/5})$. To check the latter replacement
use the field $Y$ of \eqref{e:axis-slope-variation}
temporarily in place of $W$. The variable scalar
factor agrees at $w_*$ and its logarithmic
derivative multiplies $\pi^f(W)$, smaller than
any power of $h$. In fixed labels the $y$ part
of the directional derivative is
\[
       \partial_{\mathcal L/d_2}(\mathcal L/d_2)
                                                   +O(h^7)
\]
by \eqref{e:angular-output} and
\eqref{e:axis-slope-variation}, since its
longitudinal component costs at most $h^{-2}$.
The full derivative costs at most $h^{-10}$
by the same bounds and the change of labels
in the proof of \eqref{e:second-axis-error}.
Thus \eqref{e:line-small} and \eqref{e:line-fibres}
give the replacement. In \eqref{e:line-junction}
we may likewise use $W_i$ by \eqref{e:line-match}.

The sum, up to this error, is therefore
\[
  \pi_-^f\big(\partial_{\Phi_* W_i}(\Phi_* W_i)\big)
      =-\frac{\Lambda N_t}{d_2}\mathcal P_{1,j}\,
                  \partial_{W_i} F +O(h^{9/2}).
\]
Indeed the derivative of $\Lambda$ pairs with
$\pi_i W_i=O(h^{5})$ by \eqref{e:one-shear}.
When differentiating $T,A$ in the old labels use
\eqref{e:line-old-rows} and $|\pi_-^f|\lesssim1$,
$|\pi_{-,x}^f|\le h^{2-\gamma}$. The last estimate
follows by contracting $T$ and using
$N_t\asymp N_{0,j-1} e^{u_{\infty,-}}\rho_f$
and \eqref{e:axis-slope-gain}. The resulting
terms cost at most $h^{5-C\gamma}$.

By \eqref{e:axis-slope-gain} we have
$|a_2^\circ|/\sqrt h=g^{-5/2+o(1)}$.
Thus the $x$ derivative in \eqref{e:shear-derivative}
dominates the parameter derivatives, using
\eqref{e:line-side} and $|x_i|\gtrsim1$.
Consequently the index form so far, including
the change of chart, is
\begin{equation}\label{e:line-signed-cost}
      (2+o(1))\frac{N_t\mathcal P_{1,j}}{d_2 h}
                    a_2^\circ x_i\sin\varphi_j ,
        \qquad\text{of modulus }h^{4+o(1)} .
\end{equation}
Here $N_t/|d_2|=h^{9/2+o(1)}$ follows from
\eqref{e:axis-constant} and
\eqref{e:axis-constant-gain} with the lapse
comparison just used. By the sign calculation
in \eqref{e:all-sides}, $\mathcal P_{1,j}$
and $\mathcal P_{1,j+1}$ have the same sign.
Use \eqref{e:line-entry-side} and \eqref{e:one-flag}.
The sign in \eqref{e:line-signed-cost} is
\[
       -\epsilon_{2,j}\sgn(\sin\varphi_j\sin\varphi_{j+1})
             =-\sgn(y_j y_{j+1})
\]
by \eqref{e:central-signed} and the signs there.

\smallskip\noindent\emph{The cost of reaching the displacement.}
It remains to obtain \eqref{e:line-match} from
a zero initial value on step $j-1$. A variation
introduced just before the end of this step
could be expensive because the ray is nearly
longitudinal there. We allow the longitudinal
displacement to grow throughout the preceding
step.

Suppress the minus subscripts on that step.
First solve \eqref{e:line-control} backwards with
$U=0$ on the $v$ interval in the fixed labels.
Throughout this interval
\[
         H\asymp N_v\mathcal E_j=h^{2+o(1)}\rho,
                  \qquad |\pi_x|\le h^{2-\gamma}
\]
by the backwards calculation of \eqref{e:one-wave},
\eqref{e:timing-lapse} and \eqref{e:return-damped}.
In the last formula for the rows, the initial
$X_2$ is purely longitudinal. The transverse
columns cost $h^{3-\gamma}$ with two derivatives.
The longitudinal column has integrably bounded
first derivatives by \eqref{e:central-beam-final}.
Thus \eqref{e:line-match} gives throughout
\[
              |Y^x|\le h^{3/2-2\gamma},\qquad
                       |Y^y|\le h^{7/2-2\gamma}.
\]
Indeed the additional variation in $Y^y$ costs
at most $C\Pi_- h^{3-\gamma}\sup|Y|$.
The second derivatives of $G$ in the integrand
are bounded by $h^{-C\gamma}(h^2\rho+h^3)$ by
the same row and lapse estimates. The cost
is $O(h^{5-C\gamma})$.

Up to $s_*$ use the straightening at the current
time, with $D_3=q\partial_x$ and drift in the
$y$ variables as in \eqref{e:angular-relative}.
The labels agree at $s_*$. Use $t$ units up to
a small fixed $s=s_a>0$ and $s$ units thereafter.
Take $s_a$ as in the proof of
\eqref{e:one-variation-early}, within the interval
on which $|\psi|\le1$ in that proof. Down to $t=1$
put
\begin{equation}\label{e:line-amplify}
    Z_0=\frac Hq Y^x,\qquad
      U=\frac{\kappa-c}{q}\,Y^x(e_3-u_3 V).
\end{equation}
Here $c$ is the transverse area rate, so
$k_{33}=c-\kappa$. We claim
\begin{equation}\label{e:line-old-cost}
       H\ge h^{2+\gamma},\qquad
      |Z_0|+|Y^y|\le h^{7/2-C\gamma},\qquad
         |\text{cost}|\le h^{5-C'\gamma}.
\end{equation}

We give details about the losses since the
first estimate allows a very large normal energy.
Throughout, $H$ has logarithmic derivative
$-\kappa-k(u,u)$ in each clock. Up to small fixed
$T$ the positive part in $s$ units costs at most
$C/g$ over time $O(\log(1/g))$ by the proof of
\eqref{e:one-cost}. From there to $s_*$ it costs
$O(1)$ over time $O(\epsilon\Pi_-)$ by the proof
of \eqref{e:one-wave}. The change of clock costs
a power of $1/g$. This gives the lower bound
by integration back from the $v$ interval, since
$\rho_*^-\ge e^{-C\epsilon\Pi_-}$. Also, for some
fixed $a>0$, the upper bounds for $H$ on the
two intervals are respectively
\[
                C e^{-a t},\qquad e^{-a\Pi_-}.
\]
Indeed $|u_3|\le4/5$ up to $s_a$ by the damping
in the proof of \eqref{e:one-variation-early}.
Use \eqref{e:slab-long} and then the same positive
variation estimate, with $\epsilon$ sufficiently
small after $s_a$.

Write $B$ for a bound of the form
$C g^{-C}e^{\gamma' t}$ on the first interval
and $e^{\gamma'\Pi_-}$ on the second, with
$\gamma'>0$ arbitrarily small. We allow a fixed
number of products of such bounds, taking
$\gamma'$ smaller first. The following quantities
cost at most $B$,
\[
      q^{\pm1},\quad N/H,\quad
       |\partial\log N|,\quad |\partial^2\log N|,
       \quad |\kappa|+|c|,
\]
as do $D_\perp/N$ and $q$ with two spatial
derivatives. Indeed use the bounds in
\eqref{e:one-variation-cost} and the proof of
\eqref{e:angular-early}, absorbing the entering
lapse and its inverse in powers of $1/g$.
For $N/H$ use also that the transverse covector
has size $g^{3/2+o(1)}$ throughout and
$|\pi_x|\le g^{40}$ by \eqref{e:line-small} on
this step. Thus the least singular value bound
for $W$ in \eqref{e:angular-relative} applies
to the transverse covector plus $a^0\pi_x$.
Consequently $|\partial G|+|\partial^2 G|\le B H$,
using $q|\pi_x|\le H$.
For the drift we use $|\partial_x b_0|+
|\partial\partial_x b_0|\le B N$ by
\eqref{e:angular-drift}.

The system for \eqref{e:line-amplify} now gives
\begin{equation}\label{e:line-triangle}
  \begin{aligned}
       |\dot Z_0|&\le K_0|Z_0|+B H |Y^y|,\\
       |\dot Y^y|&\le K_0 |Y^y|+B|Z_0|,\qquad
                      \int K_0\le\gamma\log(1/h) .
  \end{aligned}
\end{equation}
For the cancellation in the first equation
write $z=u_3$. The derivative of $\log q$ is
$-c+z\partial_x q$ up to terms containing a
short row, using the transport of $D_3$.
In $\dot Y^x$ the diagonal coefficient is
$z\partial_x q+(\kappa-c)(1-z^2)$ up to the same
type of errors. Thus the only remaining terms
from the energy rate contain the transverse
block of $k$ or the mixed column. Their integral
is at most $C/g+C\sqrt\epsilon\,\Pi_-$ by
\eqref{e:slab-long}, \eqref{e:fixed-area-reference}
and \eqref{e:long-cost}. The additional
diagonal terms in both equations, from short
rows and drift derivatives, have bounded integral.
Indeed up to $s_a$, $q\asymp g^2$,
$|\partial q|\lesssim g^2$, $|\kappa|+|c|\lesssim1$
and the short rows through one derivative cost
$O(g^{50}e^{-t/2})$ by the proof of
\eqref{e:angular-early}. Thereafter these terms
are exponentially small. For the coefficient
of $Z_0$ in the second equation use the factors
$N$ in the short rows and $\partial_x b_0$ to
cancel the division by $H$. This proves
\eqref{e:line-triangle}.

To integrate backwards put
$\vartheta=\min(t,s_a/g^2)$, held constant on
the second interval, and replace $Y^y$ by
$e^{-\alpha\vartheta}Y^y$. Choose $\alpha>0$
small enough that $\alpha s_a/g^2\le\gamma\log(1/h)$
and $\alpha\vartheta$ uses at most half the
decay exponent in each upper bound for $H$.
Take $\gamma'$ small after $\alpha$. The two
off-diagonal coefficients are now bounded by
$B H e^{\alpha\vartheta}$ and
$B e^{-\alpha\vartheta}$, respectively.
Starting this estimate at $t=A_0\log(1/g)$
with fixed $A_0$ sufficiently large, their
integrals are bounded. The added diagonal
rate costs $\alpha s_a/g^2$. On the earlier
interval we instead use the unweighted variables
$(Y^x,Y^y)$ directly. In \eqref{e:line-control}
the coefficient from the third row of the
control is $(\kappa-c)(1-z^2)$ in the first
equation, bounded and nonnegative, and all
remaining coefficients are integrably bounded
as above. Thus the additional cost there is
at most a power of $1/g$, including the changes
of variables. This proves the second estimate
in \eqref{e:line-old-cost} by Gronwall, using
$H/q\le h^{2-\gamma}$ at $s_*$.

For the last bound in \eqref{e:line-old-cost}
use \eqref{e:line-index}. Apart from factors
$B$ the terms cost at most
\[
              H^{-1}|Z_0|^2+(1+H)|Y^y|^2 .
\]
Indeed every derivative of the drift with an
$x$ index has a factor $N$, and the remaining
terms use $|\partial G|+|\partial^2 G|\le B H$.
The time intervals and $B$ cost at most
$h^{-\gamma}$ upon decreasing $\gamma'$.
This gives the claimed bound.

Finally join to zero on the first unit of $t$.
For timelike curves interpolate linearly and
solve \eqref{e:line-control} for $U_{\rm sp}$,
using $U_4$ for orthogonality. For light extend
the field at $t=1$ back by \eqref{e:line-control}
with zero control and multiply by a smooth cutoff
vanishing at entry. The extra spatial control is
the cutoff derivative times $D^{-t}$ applied to
the extended field, perpendicular to $u$ since
$\pi\cdot Y=0$ from the final endpoint.
All inverses here cost only powers of $1/g$,
including $1/m$ for fixed positive mass.
This costs $O(h^{7-C\gamma})$.

Take the losses sufficiently small. The cost on
the entire preceding step is then $o(h^{9/2})$.
Thus \eqref{e:line-signed-cost} gives a negative
index form. If a fixed point had only finitely
many future conjugate points, the transverse
Jacobi matrix vanishing there with identity
initial derivative would be invertible on a
tail. Its logarithmic derivative is symmetric
by the Wronskian. Completing the square with
this derivative makes the index form nonnegative
on every field supported in that tail, a
contradiction.
\end{proof}

\begin{corollary}\label{c:line-index}
In Theorem~\ref{t:line-conjugate}, for every
real transverse Jacobi matrix with zero Wronskian
the determinant vanishes in each of the indicated
two-step intervals. On a spacelike Cauchy surface
each of the launches on the punctured line is
approached by launches off $V_2$ with arbitrarily
many points conjugate to the launch event, for
particles of the same causal type. These nearby
geodesics each have a maximizing tail and only
finitely many points conjugate to the launch.
\end{corollary}

\begin{proof}
The square completion just used only needs
invertibility on the support of the variation
and vanishing of the Wronskian. Take any finite
number of disjoint such intervals after launch.
The strict inequalities persist by parallel
transport of the initial frames and continuous
dependence of the Jacobi equation on these
finite segments. Use Theorem~\ref{t:ray-size}
to approach the launch from off $V_2$.

By Theorem~\ref{t:second-max} a sufficiently late
tail of each approximant maximizes. To see the
finiteness assertion let $A$ be the Jacobi matrix
vanishing at launch with identity derivative.
On the open tail let $B$ have these data at the
start of the tail. Thus $B$ is invertible there,
since a conjugate point would preclude maximization
past it. Then
\[
       B^{-1}A=C+G D,\qquad
       G' = B^{-1}B^{-t},\qquad C^t D=D^t C ,
\]
with $C,D$ constant and $G$ symmetric. Indeed
$D=B^t A'-(B')^t A$ by the Wronskian, and the
stacked matrix of $C,D$ has full column rank.
The restriction of $C$ maps $\ker D$ onto
$(\operatorname{im}D)^\perp$. Projecting onto
$\operatorname{im}D$, singularity is therefore
equivalent to singularity of the compression
of $G$ plus the constant symmetric map given
by $D v\mapsto\operatorname{proj}_{\operatorname{im}D} C v$.
Its eigenvalues are strictly increasing, so
there are at most the screen or rest dimension
many such points. The same argument with
short overlapping intervals covers any compact
initial segment.
\end{proof}
\subsection{Maximization on the exceptional line}
\label{s:line-max}

When the sign in \eqref{e:line-signed-cost} is
positive, the curvature of the changing axis
prevents the displacement used to produce conjugate
points. We prove that the ray then maximizes even
against curves crossing the waves far from it.

\begin{theorem}\label{t:line-max}
Suppose that with the same conventions as in
Theorem~\ref{t:line-conjugate}, for all sufficiently
large $j$,
\begin{equation}\label{e:line-opposite}
     y_j y_{j+1}<0,\qquad
              \min(|y_j|,|y_{j+1}|)\ge 1/(j+1).
\end{equation}
For sufficiently small losses in the comparisons,
every geodesic with $b\in V_1\setminus\{0\}$
has a tail on which every segment uniquely
maximizes up to parametrization. In particular
the timelike rays realize $T_\omega$ on a tail
and the light rays generate $\partial P_\omega$
on a tail.
\end{theorem}

\begin{proof}
Use the notation of Theorem~\ref{t:line-conjugate},
now with $i$ the running step, $h=h_i$,
$r=h_{i+1}$ and $L=\log(1/h)$. We use the
entering labels straightened initially, moving
the straightening with time as in
\eqref{e:angular-relative} until otherwise specified.
Write $w=(x,y)$, $y=(\eta,\zeta)$ for these
labels. A subscript $R$ denotes the reference
geodesic and $d=\delta w=w-w_R$ the displacement
of a competing causal curve at the same time.
Compare between two late entries and extend
both curves along the reference. By
Theorem~\ref{t:ideal-past} the competitors pass
through the same boxes. In particular at entry
\[
      \delta x=h^2 X_i,\qquad \delta y=l_i,\qquad
                |l_i|\le C h^{57}
\]
by \eqref{e:trapped-past}.

Keep a fixed affine normalization and write
$H=|(D\pi,\mu N)|$ on the reference, with $D$
the optical rows and $\pi$ the spatial covector.
Put $H_i=H_t(0)$ in entering units. We use
\begin{equation}\label{e:line-energy}
     h^{62.1}\le H_i\le h^{61.9},\qquad
       |\pi|\le h^{3/2+o(1)},\qquad
       |\pi_x|\le h^{59}\quad\text{at entry}.
\end{equation}
Indeed $\mathcal E_i=h^{-1+o(1)}$ as in
\eqref{e:line-entry-side}, and $N_t/|d_2|=h^{9/2+o(1)}$
as in \eqref{e:line-signed-cost}. Use
\eqref{e:return-rows}, \eqref{e:line-small}
and the entering third row. We allow a factor
$r^{-\gamma}$ on a step where $\gamma>0$ can be
taken arbitrarily small. As in
\eqref{e:line-old-rows}, finitely many such
losses can be included by starting with smaller
ones.

\smallskip\noindent\emph{Comparison of lengths.}
Use the notation $V=(u,\sqrt{1-|u|^2})$ of
\eqref{e:gowdy-defect}, and denote the spatial
drift by $b_0$. A spatial gradient field $\Pi_c$
equal to $\pi$ on the reference gives
\begin{equation}\label{e:line-defect}
\begin{aligned}
 G_c&=(D\Pi_c,\mu N),\qquad H_c=|G_c|,\qquad V_c=G_c/H_c,\\
 F&=\partial_t\Pi_c+\partial_w(H_c+b_0\cdot\Pi_c),\\
 \mu(\ell_R-\ell)
  &=\left[\int_{w_R}^w\Pi_c\cdot\dd w\right]_{\rm start}^{\rm end}
      +\int\left(\tfrac12 H_c|V-V_c|^2
                         -\int_{w_R}^w F\cdot\dd w\right)\dd t .
\end{aligned}
\end{equation}
Here and below $t$ in an identity denotes the
current clock. Both inner integrals are independent
of path on the slices used. This follows as in
\eqref{e:gowdy-defect}, retaining the end terms.
For the field constant in position, $\Pi_c=\pi$,
we use instead the equivalent formula with
boundary term $[\pi\cdot d]$ and integrand
\begin{equation}\label{e:line-linear}
   \tfrac12 H|\delta V|^2
       -\delta V\cdot\delta G-V_R\cdot\delta_2 G
                              -\pi\cdot\delta_2 b_0 .
\end{equation}
Here $G=(D\pi,\mu N)$, $\delta V=V-V_R$,
and $\delta_2$ subtracts also the linear part
of the difference. This formula follows directly
by the Hamilton equations. At a change of labels
$w_-=\Phi(w_+)$ the corresponding boundary
contribution is $\pi_-\cdot\delta_2\Phi$.

On each step we retain a positive fraction of
a nonnegative integral $K_i$, the sum of
$\int H|\delta V|^2$ where \eqref{e:line-linear}
is used and the integral specified below where
the field varies in space. In estimates within
the step write $k=K_i/H_i$.

\smallskip\noindent\emph{Entry.}
We will stop the comparison at the first entry
where $|X_i|>L^2$. For now take $|X_i|\le L^2$.
Put $t_1=A L$ with $A$ a sufficiently large
fixed number. On $[0,t_1]$ use
\eqref{e:line-linear}. The integral apart from
its first term costs in absolute value at most
\begin{equation}\label{e:line-start-cost}
       o(K_i)+H_i\big(h^{1/20} X_i^2+h^{-25}|l_i|^2\big).
\end{equation}
The same bound holds for
$h^{1/10} H(t_1)|\delta x(t_1)/h^2|^2$.
Moreover
\[
       \sup|\delta y-l_i|\le
               h^{50}\big(\sqrt k+|X_i|+|l_i|\big).
\]

Here are details. Throughout this logarithmic
interval $u_{R,3}=O(h)$ by the backwards
argument of Proposition~\ref{p:one-flag} with
a larger logarithmic constant. Thus
$H\asymp H_i e^{-t}$. In $(x/h^2,y)$ the
longitudinal row is $(1+O(h),0)$ and the
short rows cost at most $C h^{55}e^{-t}$ with
two derivatives. Use \eqref{e:slab-first} and
the short row estimates in the proof of
\eqref{e:diamond-rows}. The drift costs
$O(h^{100} e^{-3t/2})$ by \eqref{e:angular-drift}
and the mixed bounds in the proof of
\eqref{e:trapped-past}. Thus, with $X=\delta x/h^2$,
\[
     |X(t)|\lesssim |X_i|+e^{t/2}\sqrt k+L|l_i|,
\]
by integration and absorption, giving also
the stated estimate for $\delta y$.

On the joining intervals the first two
$x/h^2$ derivatives of $G$ cost $C h H$.
Indeed $q\partial_x W=-\mathsf V^t W$ in
\eqref{e:angular-relative} with $\mathsf V=O(h)$,
and the rate $q\partial_x\log N$ is $O(h)$.
Use $q\asymp h^2$, $q|\pi_x|\le H$ at the
reference and $|X|\le L^2+C A L$ by causality.
The derivatives involving $y$ through order
two cost at most $h^{-8} H$ by the least
singular value estimate after
\eqref{e:one-variation-early}. In using these
bounds the change in $y$ costs $O(h^{50})$,
and the term $a^0\pi_x$ in the short rows is
negligible by the same estimates. These bounds
in \eqref{e:line-linear}, with Cauchy's inequality,
give \eqref{e:line-start-cost}.

\smallskip\noindent\emph{A field on the longitudinal interval.}
Use a varying field from $t_1$ to the section
$s_c$ of \eqref{e:angular-early}, where
$v=v_c=\omega_0\Pi$ in the last clock.
We use $t$ units up to small fixed $s_a$ as in
the proof of \eqref{e:line-old-cost} and then
$s$ units. Join the two positions at each time
first in $x$ at $y_R$, then in $y$. These
intervals lie in the comparisons. Indeed up to
$s_0$ use the fixed strip and thereafter
\eqref{e:long-tube} and the margins in the
proof of \eqref{e:central-beam-final}, as for
\eqref{e:causal-wave}. Both points are in the
same enlarged longitudinal interval and the
whole parameter interval has exponentially
small width after $s_a$. In particular on the
shrinking intervals $|\delta x|\lesssim q$ by
the area coordinates and the travel bounds,
including $\int_v^{20\Pi}|D|\,\dd v'\lesssim
q_*e^{-v}+\Pi e^{-(1-C\nu)\Pi}$ up to $v_c$.
On the earlier intervals $|\delta x|/q$ costs
at most a fixed power of $1/h$.

Write $p=\pi_y(t)$ and complete the square as
before \eqref{e:one-error} at $y_R(t),p(t)$.
Thus for longitudinal momentum $P$ the square
of $H_c$ on this line is $Q^2(P+\beta)^2+M^2$.
Use the notation of \eqref{e:one-system} with
$q$ replaced by $Q$ and write $\alpha=\alpha_M$,
$\kappa=\kappa_M$ temporarily. In these coefficients
$\partial_t$ includes the changes of $y_R,p$.
Put
\[
  P=(M/Q)\sinh\psi-\beta,\qquad
  H_b=M\cosh\psi,\qquad
  \mathcal W=H_b/Q,\qquad
  E=\frac{-\partial_t\beta+\partial_x b_0\cdot p}{\mathcal W}.
\]
Here $H_b$ denotes the restriction of $H_c$ to
the line. Take $\Pi_c=(P(t,x),p(t))$ on the
entire slice. With $X=Q\partial_x$, solve
\begin{equation}\label{e:line-field-ode}
    X\psi=\lambda+a(t,x,\psi),\qquad
    P(t,x_R)=\pi_x(t),\qquad
    z=\tanh\psi,\quad \omega=\sech\psi .
\end{equation}
The function $a$ will be bounded by a power of
$1/h$, ensuring continuation. On the line one
has $F_x=\mathcal W D_0$ with
$D_0=\partial_t\psi+\alpha+za+E$. Commutation gives
\begin{equation}\label{e:line-field-sign}
\begin{aligned}
 (X-a_\psi)D_0
   &=K+a_t+z X a+(\lambda z-\alpha-E)a_\psi\\
   &\qquad +(c+\lambda\omega^2)a+\omega^2a^2+X E .
\end{aligned}
\end{equation}
In $X E$ include the change in $\psi$, and
in $a_t,Xa$ hold $\psi$ fixed. At the reference
$D_0=0$ by the Hamilton equations. Our choice
will make the right hand side nonpositive.
Consequently
\[
         \Gamma=-\int_{x_R}^x F_x(t,u,y_R)\,\dd u\ge0.
\]
Include $\int(H_c|V-V_c|^2+\Gamma)$ on this
interval in $K_i$.

We specify the errors used to choose $a$.
Write $G_0=e^{-a_0 t}$ up to $s_a$ and
$G_0=e^{-a_0\Pi}$ thereafter, for $a_0>0$
sufficiently small. Use $B$ for bounds of the
form $h^{-C}e^{\gamma' t}$ and $e^{\gamma'\Pi}$
on these intervals respectively, as in
\eqref{e:line-old-cost}. We may make $\gamma'$
arbitrarily small compared with $a_0$ for any
fixed number of factors, choosing also $\omega_0$
sufficiently small and then $\nu$ smaller.
In these estimates divide momenta, mass and
Hamiltonians by $H_i$. The following bounds hold,
\begin{equation}\label{e:line-errors}
\begin{gathered}
        H_R,\quad N,\quad |\delta y|,\quad
        |D_\perp|,\quad |b_0|,\quad
                |\dot y_R|+|\dot p|\ \lesssim G_0 ,\\
       Q^{\pm1},\quad |\partial\log N|,\quad
       |D_\perp/N|,\quad M/N,\quad N/M\ \le B .
\end{gathered}
\end{equation}
In this display $H_R=H/H_i$ in the original
units of \eqref{e:line-energy}. The coefficient
bounds hold with two spatial derivatives and
the last two rates on the first line with one
time derivative. We also use
$|\partial_x b_0|\le B N$ with a spatial derivative.
With $f=\sqrt{c_{\rm g}^2-d_{\rm g}^2}$ in the
fitted solution at the instantaneous parameter,
the coefficients $c,\lambda,\alpha,K$ differ
by at most $B G_0$ from those in that solution
with the parameters and $p$ held fixed when
differentiating. The same error applies to
the rates of $f$ and to $E,XE$ for
$|a|\le h^{-C}$.

Indeed the first bounds are those in
\eqref{e:one-variation-cost}, \eqref{e:one-variation-early}
and the proof of \eqref{e:line-old-cost},
integrating the short speeds backwards from
the successor for $|\delta y|$. For the rates
of $y_R,p$ use the equations after
\eqref{e:one-error}. The time derivative follows
also from the bounded velocity equations on
the unit sphere with coefficients costing $B$.
On the additional interval to $s_c$ use
\eqref{e:angular-early} with costs $e^{C\omega_0\Pi}$
and the rate bounds of \eqref{e:return-flat}.
The reference energy there satisfies
$H_v\asymp r^{2+o(1)}e^{-\tau_*-v}$ before
division by $H_i$, by \eqref{e:timing-lapse}
and the backwards estimate in
\eqref{e:one-wave}. For the coefficient
comparison apply \eqref{e:angular-early} and its
proof through two derivatives to $Q,M$, using
relative errors and the equations there for
the time derivatives. The correction $\beta$
costs $B N^2$. For $E$ the other numerator
uses $\partial_x b_0$ with the additional
exponentially decaying mixed velocity from
\eqref{e:angular-drift}. The reciprocal
$1/\mathcal W=Q\omega/M$ introduces no loss
from a large rapidity, also on taking $X$.
These arguments give \eqref{e:line-errors}
with $a_0$ independent of the final small
losses. We can thus make $B G_0^{1/4}$ smaller
than any required fixed power of $h$ on the
whole interval by increasing $A$.

\smallskip\noindent\emph{The choice of slope.}
Take
\[
          a=-\min(D_\sharp,(f+\varepsilon)/\omega)
\]
with $D_\sharp,\varepsilon$ positive functions of time.
Both scale as rates when changing clock, so
the field is unchanged there. On the second
branch put $C_0=f+\varepsilon$. The right side of
\eqref{e:line-field-sign} becomes
\[
 K+C_0^2-\omega^{-1}
   \big((\partial_t+z X) C_0+C_0(\kappa-\alpha z-zE)\big)+XE .
\]
With $C_0=f$ this is nonpositive in the fit
with fixed parameters and $E=0$. In fact
$M=f M_{\rm area}$ and $K=f^2 K_{\rm area}$
by \eqref{e:one-system}, since $K/M^2$ is the
curvature coefficient in proper units. The
area rate $c_{\rm g}-d_{\rm g}z$ times the
area value of $\omega$ equals $f\omega$.
Substitution reduces the sign to
\eqref{e:one-jacobi}. Thus it suffices that
\begin{equation}\label{e:line-margin}
  \varepsilon'+(\kappa-|\alpha|-2f-\varepsilon)
                  \varepsilon\ge B G_0 .
\end{equation}

At $t_1$ take $D_\sharp=1-3h^{1/10}$ and
$\varepsilon=1-2h^{1/10}$. Up to $s_a$ take
\[
       \varepsilon'=-\varepsilon(1-\varepsilon)/8
                                      + e^{-a_0t/2}.
\]
On every fixed logarithmic interval the
coefficient $\kappa-|\alpha|-2f$ is $1+O(h)$
and thereafter at least $1/3$ by the damping
estimate after \eqref{e:one-long}. Hence
\eqref{e:line-margin} holds, since $\varepsilon$
drops below $h^2$ within $C L$ of $t_1$
and then decays exponentially. On the first
branch $a=-D_\sharp$ take $D_\sharp'=C h^2$
up to $s_a$.
Indeed $|K|\lesssim h^2$ by that same estimate.
On the logarithmic interval $D_\sharp<\lambda$,
and afterwards $\omega D_\sharp\le f+\varepsilon=O(h^2)$
on this branch, with $c$ positive. This gives
the sign for large enough $C$.

From $s_a$ to the wave at small fixed $T$ the
duration in $s$ units is $O(L)$, and thereafter
$O((\epsilon+\omega_0)\Pi)$ to $s_c$, where
$\epsilon$ is the small number in
Section~\ref{s:long-cone}. One can use the
crossing at the central label, since $T$ is
comparable throughout each of the shrinking
intervals. In the first part
$\kappa-|\alpha|\ge-C/h$ by the estimate
preceding \eqref{e:one-growth} and the constraints,
as in the proof of \eqref{e:one-long}.
The coefficients $c,f$ are bounded and $K$
costs a fixed power of $1/h$. For the latter
use $K=f^2K_{\rm area}$ in the fit, the current
bounds used for \eqref{e:ray-universal} and
$c_{\rm g}\pm d_{\rm g}\gtrsim h$.
In the second part all these coefficients and
$\alpha,\kappa$ are bounded, with $c$ bounded
below by a positive constant, by the small $T$
bounds in that proof. Thus for
\eqref{e:line-margin} take
$\varepsilon'=C_1\varepsilon+e^{-a_0\Pi/2}$
with $C_1=C/h$ and then $C_1=C$ for large $C$.
It remains exponentially small on decreasing
$\epsilon,\omega_0$. For the first branch take
\[
       D_\sharp'=C_2-c_{\min}D_\sharp,\qquad
       C_2\ge1+\sup_x\big(|K|+(f+\varepsilon)^2+
                           |\lambda|(f+\varepsilon)\big)
\]
with $0\le c_{\min}\le\inf_x c$. Use a polynomial
bound for $C_2$ and $c_{\min}=0$ in the first
part, positive constants in the second.
Since $\omega D_\sharp\le f+\varepsilon$, this gives
the sign and ensures $D_\sharp\lesssim1$ after $C L$
units of the second part.

These computations apply to the Lipschitz
minimum as well. The solution of the spatial
equation depends locally Lipschitz continuously
on time. Differentiate its integral equation
in time. For almost every time this gives an
absolutely continuous time derivative in $x$,
with the derivative of either active branch
on the coincidence set, since the composed
derivatives agree almost everywhere there.
The value on the moving reference follows by
the same integral equation. This proves the
claimed sign on integration in $x$.

At $t_1$, throughout the joining interval,
$\psi=O(h^{1/10}(1+|X(t_1)|))$. Indeed
the first branch is active and
$\lambda-D_\sharp=O(h^{1/10})$, while the initial
rapidity on the reference costs $O(h)$.
Consequently
$|P_x|\lesssim h^{1/10}H(t_1)/h^4$
in the original normalization by
\eqref{e:line-field-ode}. The change from the
constant field at $t_1$ costs at most
\eqref{e:line-start-cost}.

\smallskip\noindent\emph{Control of the transverse error.}
We show that the sign on the line suffices
also for unrestricted competitors. Continue
to use units $H_i=1$ within this estimate.
For a function $\Phi$ specified below set
\[
  J=\int_{x_R}^x\mathcal W(u)
              \left(\int_{x_R}^u e^{\Phi(v)}\,\dd v\right)\dd u .
\]
The weight and its inverse cost at most a
power of $1/h$. We will use
\begin{equation}\label{e:line-J}
       |\delta x|^2\sup H_b\le h^{-C} Q(x) J,\qquad
       \sup_{\rm time} J\le h^{-C}
                   \big(J(s_c)+k+|\delta y(t_1)|^2\big),
\end{equation}
with the first supremum on the joining interval.
Indeed $Q$ is comparable there, and
\[
        X\log\mathcal W=\alpha+z(\lambda+a)-Q_x .
\]
The last expression costs at most a power of
$1/h$ by the bounds just used and the derivative
bounds on $q$ in the proof of
\eqref{e:central-beam-final}. Hence on a
fraction at least $h^C$ of the interval about
its maximum $\mathcal W$ is within a factor
two of that maximum. This proves the first bound.

To prove the second, the velocity of the field
on the line is $Qz$ in $x$, and
\begin{equation}\label{e:line-weight}
\begin{aligned}
 \partial_t\mathcal W+\partial_x(Qz\mathcal W)
        &=\big(\omega^2a+z(D_0-E)\big)\mathcal W,\\
 \partial_x(Qz)&=Q_x z+\omega^2(\lambda+a).
\end{aligned}
\end{equation}
In these identities
\[
     \int \sup_x (|Q_x|+\omega^2|a|)\,\dd t\le C L .
\]
For $Q_x$ use the bounds for the long row in
\eqref{e:continuous-contraction} and
\eqref{e:central-beam-final}. For the other
term use $\omega^2|a|\le f+\varepsilon$, with
$f=O(h^2)$ on the first interval. On the long
part at small $T$ after the first $C L$ units
we have exponentially small $\omega$ everywhere.
Indeed on the reference $H/N$ is at least
$r^{-1/2}$ there in the fixed normalization,
by \eqref{e:one-wave} and the bounded rate of
the logarithm of the energy on this interval
of length $O((\epsilon+\omega_0)\Pi)$.
Now use $M/N\le B$ and
$|X\psi|\lesssim1$ since $D_\sharp$ is bounded.

The same integral estimate holds for the
negative part of $\omega^2\lambda$, except
possibly on the fixed strip $s_a\le s\le s_0$.
Indeed beyond $s_0$ the fitted null rates
have positive lower bounds and bounded first
derivatives, so $\lambda\ge-C$ by the area
inequality used next.
There choose
\[
       \Phi=C_3\big(\arsinh(r_0/\sqrt h)
                      -\arsinh(l_0/\sqrt h)\big)
\]
where $r_0,l_0$ are the right and left feet on
the entering section of the fitted characteristics
at $y_R$. Elsewhere take $\Phi=0$. Indeed in the
fit $\kappa\ge-\partial_s\log f$ by
$\kappa_{\rm area}\ge|\alpha_{\rm area}|$.
The null transports \eqref{e:slab-null} give
\[
    |\partial_s\log f|
        \lesssim 1+(h+l_0^2)^{-1/2}+(h+r_0^2)^{-1/2}.
\]
Each null factor is its entering value,
comparable to $h$ plus the square of its foot,
times a bounded positive multiplier with bounded
first derivatives and inverse. Its entering
derivative is bounded by a constant times
$\sqrt h$ plus the modulus of that foot by
the entering estimates. The speeds of $r_0$
and $-l_0$ along $Qz$ are bounded below by
positive constants times $1+z$ and $1-z$
respectively up to exponentially small errors,
by the characteristic equations and the
bounded derivatives and inverse derivatives
of their maps. Thus for sufficiently large $C_3$,
\[
       (\partial_s+Qz\partial_x)\Phi+
                           \omega^2\lambda\ge-C .
\]
This weight costs only polynomial factors,
also at the two changes of weight.

Differentiate $J$ by transporting both
integrals with $Qz$. The $D_0$ term costs
$h^{-C}\Gamma$ by its sign. The moving upper
endpoint costs at most
\[
  h^{-C}\sqrt{Q J H_b(x)}
                \big(|V-V_c|+ B|\delta y|\big),
\]
using \eqref{e:line-J} and \eqref{e:line-errors}
for the velocity at $x$. Here $H_c$ and $H_b(x)$
are comparable since $B|\delta y|$ is small.
It follows that
\begin{equation}\label{e:line-transport}
        J'\ge-C_4 J-h^{-C}\big(H_c|V-V_c|^2+\Gamma\big)
                                   -h^{N_1}|\delta y|^2,
       \qquad \int C_4\le C L ,
\end{equation}
where $N_1$ may be arbitrarily large by increasing
$A$. In Cauchy's inequality for the velocity
error assign $h^4 J$ to the first term, with
bounded integrated coefficient. For the term
with $B|\delta y|$ split at
$|\delta x|=G_0^{1/4}$. Above this value use
$|\delta y|\lesssim G_0$ and the first bound
in \eqref{e:line-J} to charge a small multiple
of $J$. Below it $\sup H_b\lesssim G_0$ by the
reference bound and $|\partial_x\log H_b|\le B$.
All powers in the polynomial losses here can
be fixed before choosing $A$.

To include the short motion and the integral
in $y$ in \eqref{e:line-defect}, we have
\begin{equation}\label{e:line-transverse}
\begin{aligned}
  |(\delta y)'|&\le B\sqrt{G_0}
       \big(\sqrt{H_c}|V-V_c|+\sqrt J+|\delta y|\big),\\
  \left|\int_{y_R}^y F_y(t,x,u)\cdot\dd u\right|
    &\le B\big(\sup H_b\,|\delta x|\,|\delta y|
                           +(\sup H_b+G_0)|\delta y|^2\big).
\end{aligned}
\end{equation}
For the first estimate the short rows have
size $B N$ with derivatives, and
$N^2\le B G_0 H_b$ on the line. The $x$
derivative of their velocity on the field has
the same bound $B N$ by \eqref{e:line-field-ode}
and the drift bound. Use \eqref{e:line-J}.
For the second estimate $F_y$ vanishes on the
reference, and $p'$ is constant on the slice.
At fixed momentum the derivatives of $H_c$
through order two cost $B H_c$, since
$Q|P|\le B H_b$ and $N\le B H_b$.
For the mixed derivative use also $|P_x|\le B H_b$
by \eqref{e:line-field-ode}. The drift term
with an $x$ derivative costs $B N$ and the
remaining one $B G_0$, giving the second bound.
As above splitting at $G_0^{1/4}$ bounds it
by $h^{N_1}(J+|\delta y|^2)$.

Integrating \eqref{e:line-transport} backwards
and the first inequality of \eqref{e:line-transverse}
forwards and absorbing proves \eqref{e:line-J}.
It also gives, for any required fixed $N_2$,
\[
 \begin{aligned}
  \sup|\delta y-\delta y(t_1)|
      &\le h^{N_2}\big(\sqrt k+\sqrt{J(s_c)}+|\delta y(t_1)|\big),\\
  \int\left|\int_{y_R}^y F_y\cdot\dd y\right|\dd t
      &\le h^{N_2}\big(k+J(s_c)+|\delta y(t_1)|^2\big).
 \end{aligned}
\]
Thus a competitor with a large longitudinal
excursion is covered without an upper bound
on the energy of the field away from the ray.

\smallskip\noindent\emph{Using the remaining longitudinal travel.}
Return to the fixed affine normalization.
After $s_c$ use the labels straightened at
$s_*$ and the moving rows of
\eqref{e:return-damped}. Write
\[
      \rho=e^{-\tau_*-v},\qquad
      \rho_c=\rho(v_c),\qquad \rho(v_0)=r^{5/2},
      \qquad v_f=20\Pi .
\]
Here $v_0$ is a new intermediate section.
We take $\omega_0$ small enough that
$\rho_c\ge r^{1/20}$ and then $\gamma$ small
enough that $\rho_c\le r^{10\gamma}$.
Use subscripts $c,0,f$ on displacements at
these sections. The change of labels at $s_c$
costs $O(r^5)$ through two derivatives by the
proof of \eqref{e:angular-early}, so it adds at
most $C r^5|d_c|^2$ to the cost, leaving $x$
unchanged.

On this last interval use the following row
bounds through two spatial derivatives, allowing
$r^{-\gamma}$ on derivatives of the scalar
coefficients,
\begin{equation}\label{e:line-last}
 \begin{aligned}
   D_\xi&=\rho\big(k_0\partial_x+O(r^{6-\gamma})\big),
       &D_A&=O(r^{3-\gamma}\rho),\\
   D_B&=b_1 r^3 Z+O(r^{3-\gamma}\rho),
       & k_0,b_1&\asymp1 .
 \end{aligned}
\end{equation}
Here $Z$ is the exact terminal row divided by
$r^3$ after the final lapse change. The first
two bounds are \eqref{e:return-damped} as in
\eqref{e:line-old-rows}. For the third use
the same backwards integration as for
\eqref{e:line-bend}, since the coupling with
$D_\xi$ costs $O(e^{-(1-C\nu)\Pi})$ and that
with $D_A$ is bounded. The terminal field is
defined on the whole region used, since
$v_c$ is beyond the retreat in
\eqref{e:return-flat-gap} and the positions
are within $O(\rho+r^{1-\gamma})$ of $w_*$
by backwards integration. In particular
$k_0(v,w)=k_*+o(1)$ with $k_*=k_0(v_c,w_R(v_c))$
throughout, using the rate $1+O(\chi)$ for
the damping in \eqref{e:return-damped}.

With $\sigma=\sgn\mathcal P_{2,i+1}$ we have,
writing $R=|\pi_x(v_c)|$,
\begin{equation}\label{e:line-finals}
    V_R=\sigma e_\xi+o(1),\qquad
    H=(1+o(1))k_* R\rho,\qquad R=r^{2+o(1)} .
\end{equation}
Indeed use the backwards velocity and energy
estimates of \eqref{e:one-final}, with
$\mathcal E_{i+1}=r^{-1+o(1)}$, and
\eqref{e:timing-lapse}. The energy relative
to the normal changes by a factor $1+o(1)$
since $u_{R,B}=O(\chi)$ and $\Pi\chi=o(1)$.
The same holds for the lapse divided by
$\rho$ in $v$ units, by \eqref{e:return-flat}
and \eqref{e:return-flat-gap}. The leading
longitudinal contraction at $v_c$ gives
\eqref{e:line-finals}.

Consequently $J(s_c)$, now multiplied back
by $H_i$, costs at most $C R |d_c^x|^2$.
Indeed $|X\psi|\lesssim1$ there, $|\delta x|\lesssim Q$,
and $\psi$ has sign $\sigma$ with large modulus
on the entire interval. Thus $\mathcal W\asymp R$,
$\sigma P\asymp R$ and $|P_x|\lesssim R/\rho_c$.
The boundary contribution from changing
the field back to the constant one is
\[
     B_c=\int_{x_R}^x (P-\pi_x)\,\dd x\quad\text{at }s_c .
\]
For some uniform $b_*>0$ we have
\begin{equation}\label{e:line-end-field}
   |B_c|\lesssim R |d_c^x|^2/\rho_c,\qquad
     -B_c\le(1-b_*)R\,\sigma d_c^x
                     \quad\text{if }\sigma d_c^x\ge0 .
\end{equation}
The second estimate retains a fixed fraction
of the work of longitudinal travel.

To use it, put $I=\int_{v_c}^{v_0}H|\delta V|^2\dd v$.
The row bounds give, on this interval,
\begin{equation}\label{e:line-return-travel}
 \begin{aligned}
  |d^y-d_0^y| &\le r^{3-\gamma}|d_0|+r^{2/3}\sqrt I,\\
  |d^x|&\lesssim |d_0^x|+r^{-\gamma}\rho |d_0^y|
                  +(\sqrt{\rho/R}+r^{2/3})\sqrt I,\\
 \left|\sigma d_c^x-\frac{I}{2R}\right|
      &\lesssim |d_0^x|+r^{-\gamma}\rho_c |d_0^y|
                                 +o(1)\sqrt{\rho_c I/R}.
 \end{aligned}
\end{equation}
In fact integrate the differences of velocities
backwards. The short rows acting on $\delta V$
cost at most
$r^{3-\gamma}(R\rho(v_0))^{-1/2}\sqrt I$
and the longitudinal one $C\sqrt{\rho I/R}$.
The coefficients acting on $d$ cost
$r^{3-\gamma}$ in $y$ and
$r^{-\gamma}(\rho+r^3)$ in $x$, giving the first
two bounds by absorption. For the third use
\[
    -\sigma\delta u_\xi
            =\tfrac12|\delta V|^2+o(1)|\delta V|
\]
by the unit sphere identity and
\eqref{e:line-finals}. The integrals of the
remaining terms have the stated bounds by the
first two inequalities.

When the left side of the last estimate is at
most $b_*|d_c^x|/2$, use the second inequality in
\eqref{e:line-end-field}. Otherwise use the first.
Thus $-B_c$ is paid by a fraction strictly less
than one of $I/2$, with an additional cost at
most $C r^{7/4}|d_0|^2$. The terms
$C r^5|d_c|^2$ and $h^{N_2} R|d_c^x|^2$ above
satisfy the same bound with $o(I)$ in place of
the fraction.

We verify the errors in \eqref{e:line-linear}.
At $w_*$ the component of $\partial_x Z$ modulo
$\operatorname{span}(Z,\partial_x)$ costs
$O(r^{3-\gamma})$. Indeed take the bracket of
the terminal longitudinal row with $r^3Z$.
Its coefficient on the $A$ row is
$O(r^{3-\gamma})$ by \eqref{e:return-new-fields}
since $|Q_1(w_*)|\le2e^{-6\Pi}$ by
\eqref{e:return-differential}. Divide by $\rho_f r^3$
and use \eqref{e:line-last}, with the bounded
terminal lapse change. The other coefficients
of the bracket are bounded, and replacing the
normalized longitudinal row by $k_0\partial_x$
costs $O(r^{6-\gamma})$ with a derivative.
Hence on the joining interval during this part
\[
        |\pi(\partial_x Z)|\lesssim
                  r^{-\gamma}(r+\rho+H/r^3).
\]
Use $|\pi_x|\le C R$ and $|\pi(Z)|\le C H/r^3$
on the reference by \eqref{e:line-last},
and the distance bound from $w_*$. The inverse
basis costs $r^{-\gamma}$ by \eqref{e:axis-direction}.
Thus
\[
  |\partial_x G|\lesssim r^{-\gamma}(H+r^4),\qquad
  |\partial_y G|+|\partial^2 G|
                    \lesssim r^{-\gamma}(H+r^3).
\]
Cauchy's inequality in \eqref{e:line-linear}
with an arbitrarily small fixed fraction of
$I$ leaves, up to a factor $C r^{-2\gamma}$,
the integral of
\[
  (H+r^3+r^8/H)|d^x|^2+
                       (H+r^3+r^6/H)|d^y|^2 .
\]
By \eqref{e:line-return-travel} this costs
$o(I)+O(r^{5/4}|d_0|^2)$, including that
factor. For example the integral of $r^6/H$
costs $r^{3/2+o(1)}$, and the term $H\rho/R$
in the coefficient of $I$ integrates to
$O(\rho_c^2)$.

\smallskip\noindent\emph{Straightening the final row.}
For $v_0\le v\le v_f$ use coordinates
$(a,U,b')$, $N'=(U,b')$, by the map
\[
        F_0(a,U,b')=\exp(a Z)
                 (w_*+U\partial_x+b'\partial_\zeta).
\]
Here $\exp$ denotes the flow. The inverse costs
$r^{-\gamma}$ with derivatives, by
\eqref{e:axis-direction}. The points used have
size $O(r^{1-\gamma})$ in these coordinates.
Write
\[
       A_i=\delta a_0,\qquad n_0=\delta N'_0,\quad
       n_f=\delta N'_f,\qquad d'_0=(A_i,n_0).
\]
We claim that the integral error in
\eqref{e:line-linear} here costs at most
$o(K_i)+r^{2}|d'_0|^2$, and
\begin{equation}\label{e:line-final-movement}
\begin{aligned}
 |n_f-n_0|
   &\le r^{1/5}\sqrt{K_i}+r^{12/5}|d'_0|,\\
 |\delta b'_f-\delta b'_0|
   &\le r^{3/2}\sqrt{K_i}+r^{17/5}|d'_0|,\\
 |\delta a_f-A_i|
   &\le C r^3\sqrt{K_i/H_{i+1}}+r^{12/5}|d'_0|.
\end{aligned}
\end{equation}

Indeed in these coordinates the leading part
of $D_B$ is $b_1 r^3\partial_a$. In
$\partial_x$ the coefficients on
$\partial_a,\partial_{b'}$ cost respectively
$r^{1-\gamma},r^{2-\gamma}$. The first
derivatives of the latter cost $r^{1-\gamma}$.
To check this, both coefficients vanish at
$a=0$. The $a$ derivative of the second there
at the centre costs $r^{3-\gamma}$ by the
bracket calculation above. Now use Taylor's
formula. In particular the covector in the
new coordinates satisfies
\[
      |\pi_a|\lesssim H/r^3,\qquad
      |\pi_U|\le r^{2-\gamma},\qquad |\pi_{b'}|\le r^{-\gamma},
\]
by \eqref{e:line-last} and $\rho\le r^{5/2}$.
At fixed such covector
\[
       |\partial G|\lesssim r^{1-\gamma}\rho,\qquad
                  |\partial^2G|\lesssim r^{-\gamma}\rho .
\]
The factor $r^3$ on differentiating $b_1$
multiplies $\pi_a$. For the lapse use
\eqref{e:timing-lapse} and the differentiated
bounds after \eqref{e:central-beam-final}.

For the displacement $d'$ in this chart we get
\[
     |d'(v)|\lesssim |d'_0|+
           \big(r^{1/4-\gamma}+r^{3-\gamma}/\sqrt{R\rho}\big)
                                                      \sqrt{K_i}.
\]
In fact the coefficients acting on $d'$ in
the velocity difference cost at most
$r^{-\gamma}(\rho+r^3)$, with small integral,
and the integrated control from the $\rho$
part is bounded by $r^{-\gamma}\sqrt{\rho(v_0)K_i/R}$.
Using $o(K_i)$ in Cauchy's inequality in
\eqref{e:line-linear} leaves a remainder bounded
by $r^{-C\gamma}\int\rho|d'|^2\,\dd v$,
giving the claimed error. For the first two
lines of \eqref{e:line-final-movement} use the
row bounds $r^{-\gamma}\rho,r^{2-\gamma}\rho$
on the two columns in $N'$, with derivative
bounds $r^{-\gamma}\rho,r^{1-\gamma}\rho$.
The column in $a$ costs $C r^3$ and
$\int H^{-1}\,\dd v\lesssim 1/H_{i+1}$ by
\eqref{e:line-finals} and the bounded final
lapse change. For its derivative terms the
integral of $r^{-\gamma}(\rho+r^3)$ times
the last control bound is also absorbed by
$C r^3\sqrt{K_i/H_{i+1}}$. This proves
\eqref{e:line-final-movement}.

\smallskip\noindent\emph{Displacements on successive steps.}
In the remaining estimates a plus subscript
denotes the next step. The change from the
next entering coordinates to the straightened
ones has the form
\begin{equation}\label{e:line-chart}
 F_1(x_+,y_+)=
       (r x_++f_1(y_+),f_2(y_+))+O(r^{70})
\end{equation}
through three derivatives. The maps $f_1,f_2$
have derivatives of order $j=1,2,3$ bounded
by $r^{3j/2-\gamma}$. This follows by flowing
from the two sections defining the coordinates
for $Z$ in the proof of \eqref{e:return-second}
and here. The degree eighty approximation of
Proposition~\ref{p:return-plane} permits the
indicated error, also after straightening at
entry. Since the vector $E_1$ in that proof
lies in $\operatorname{span}(Z,\partial_x)$
at the centre, we have
\begin{equation}\label{e:line-N}
\begin{aligned}
 |n_f|&\lesssim r^{3/2-\gamma}|l_+|+r^{70}|\delta x_+|,\\
 |\delta b'_f|&\lesssim r^{3-\gamma}|\delta\eta_+|
              +r^{3/2-\gamma}|\delta\zeta_+|+r^{70}|\delta x_+|.
\end{aligned}
\end{equation}
An error in the chart of size $O(r^{70})$
always refers to a smooth remainder, so that
its differences carry the indicated displacement.

Put
\[
        B_i=\frac{d_2 e^{u_\infty(w_*)}}{r^3}A_i,\qquad
        e_i=l_i-W_i^y B_i,\qquad
        W_i=\frac{\Lambda}{d_2}(D_2-FD_1)
\]
as in \eqref{e:line-field}, evaluated on the
reference at entry. Thus $A_i Z=B_i W$ at the
centre, in the notation of \eqref{e:line-bend},
and $|A_i|\le h^{-3}|B_i|$ by
\eqref{e:axis-slope-variation} and
\eqref{e:axis-direction}. We have
\begin{equation}\label{e:line-displacements}
\begin{aligned}
 |X_+|&\lesssim r^{-3}|A_i|+r^{-2}|l_+|
                                    +\sqrt{K_i/H_+},\\
 |e_i|&\lesssim h^{14/5}|B_i|+
            h^{40}\big(\sqrt k+|X_i|\big)
                     +r^{9/4}|B_+|+r^{7/5}|e_+|.
\end{aligned}
\end{equation}
For an ending entry one may put $B_+=0$ there
and $e_+=l_+$.

The first line follows by inserting
\eqref{e:line-N} and \eqref{e:line-final-movement}
in the first component of \eqref{e:line-chart}.
For the second, the $y$ displacement at $v_0$
is
\[
     Z^y(w_*) A_i+(0,\delta b'_0)
                              +O(r^{1-\gamma}|d'_0|).
\]
By \eqref{e:angular-output} and \eqref{e:line-fibres}
the first term is $W_i^y B_i+O(h^{14/5}|B_i|)$.
In the estimate of $\delta b'_f$ use
$|W_+^\zeta|\lesssim r^{1-\rho_*}$ and
$|W_+^y|\lesssim1$ by these same formulas.
Thus \eqref{e:line-final-movement} gives
\[
 |\delta b'_0|\lesssim
       r^{9/4}|B_+|+r^{7/5}|e_+|+r^{3/2}\sqrt{K_i}
                  +r^{17/5}|d'_0|+r^{70}|\delta x_+| .
\]
Use the first line of \eqref{e:line-displacements}
in the last term. Finally the change in $\delta y$
up to $v_0$ is bounded by the entry estimate,
\eqref{e:line-transverse} and
\eqref{e:line-return-travel}. In the term
containing $J(s_c)$ use the bound
$C R|d_c^x|^2/H_i$ for its normalized value
and \eqref{e:line-return-travel} again.
This adds at most
\[
   h^{45}\big(\sqrt k+|X_i|+|l_i|\big)
                                 +r^{4/5}|d'_0|.
\]
Together with $|d'_0|\le |A_i|+|n_0|$ and
\eqref{e:line-N}, this proves the second line
after absorption.

\smallskip\noindent\emph{Summing the boundary terms.}
Sum over the steps compared, omitting the
ending entry itself. Put
\[
     S=\sum_i(K_i+h_i^{41/10} B_i^2).
\]
The estimates just proved imply
\begin{equation}\label{e:line-sum}
 \sum_i H_i X_i^2\lesssim S,\qquad
                 \sum_i h_i^{-1}|e_i|^2=o(S),
\end{equation}
allowing an additive $O(r_{\rm end}^{50})$
if the comparison stops at an entry of scale
$r_{\rm end}$ with nonzero displacement.
Indeed multiply the squared first line of
\eqref{e:line-displacements} by $H_+$ and use
$H_+\le r^{61.9}$, $|A_i|\le h^{-3}|B_i|$
and $|l_+|\lesssim |B_+|+|e_+|$. In the second
use $h^{79}/H_i\le h^{16}$ and
$r^{9/2}/h=o(r^{41/10})$. The first entry has
$X_i=l_i=0$, and at the end $|e_+|\le C r^{57}$.
This proves \eqref{e:line-sum} by absorption,
uniformly in the number of steps. In particular
all costs in \eqref{e:line-start-cost} are $o(S)$
with the same convention on an ending error.

We evaluate the two changes of labels at $v_0$
and $v_f$. In this calculation errors are
summable to $o(S)$, with the above convention.
For clarity, \eqref{e:line-N},
\eqref{e:line-final-movement} and
\eqref{e:line-sum} give
\begin{equation}\label{e:line-small-sum}
 \sum_i\big(r^{1/2}|A_i|^2+
     r^{6/5}(|n_0|^2+|n_f|^2)
            +r^{-1/5}|\delta b'_0|^2\big)=o(S) ,
\end{equation}
where $r=h_{i+1}$ in each summand. In the last
term use the estimate for $\delta b'_0$ above,
so the coefficient on $|B_+|^2$ costs
$O(r^{43/10})$. This also covers the remaining
integral errors $C r^{5/4}|d_0|^2$ and
$r^2|d'_0|^2$, since $|d_0|\le r^{-\gamma}|d'_0|$.

Twice the first boundary term
$\pi(v_0)\cdot\delta_2 F_0$ equals, up to
summable errors,
\begin{equation}\label{e:line-bend-pair}
   \pi^f(\partial_W W)(w_*) B_i^2
    +\pi^f\cdot F_{0,N'N'}(w_R^f)[n_f,n_f] .
\end{equation}
Here the second derivative is taken in the
chart at the indicated point. Indeed the $aa$
derivative at the centre is $\partial_Z Z$,
and moving to the centre costs $r^{1-\gamma}$
on the coefficient. The change in the old
covector from $v_0$ to $v_f$ costs at most
$r^{3-\gamma}$ by \eqref{e:line-last} and the
Hamilton equations. The mixed $a,U$ derivative
paired with the covector costs $r^{1-\gamma}$
by the bracket calculation, and the $a,b'$
term costs $r^{-\gamma}$. Both products with
$A_i$ are absorbed by \eqref{e:line-small-sum}
and Cauchy's inequality, using also
$|A_i|\le h^{-3}|B_i|$ for the $a,b'$ product.
The pure $N'$ derivative costs $r^{1-\gamma}$
since $F_0$ is affine at $a=0$. Evaluating at
the final reference point changes this coefficient
by at most $r^{5/2-\gamma}$ by the row bounds.
Replacing $n_0$ by $n_f$ costs a summable
error by \eqref{e:line-final-movement}.
For the Taylor remainder use
$|A_i|\le r^{1-\gamma}$ and
$|n_0|\le r^{3/2-\gamma}$. These follow directly
from \eqref{e:line-chart} and the travel bounds
$C\Pi r^3$ in $a$, $r^{5/2-\gamma}$ in $N'$.
The cubic terms with at least two factors $A_i$
or with none are covered by \eqref{e:line-small-sum}.
For the remaining product $r^{-\gamma}|A_i||n_0|^2$
use the same estimates and Cauchy's inequality.

Add twice the boundary term at $v_f$ to the
second term of \eqref{e:line-bend-pair}. Their
sum is, with $\Phi_+=F_0\circ F_1$,
\begin{equation}\label{e:line-bend-next}
            \pi^f\cdot\partial^2_{W_+,W_+}\Phi_+\,B_+^2
\end{equation}
up to summable errors. To verify this first use
$\dd f_2\,l_+$ in place of $n_f$ and
$\dd^2 F_1$ for the quadratic term of the
second change. The Taylor errors cost at most
\[
     C r^{9/2-\gamma}|l_+|^2+
                       C r^{70}|\delta x_+|^2
\]
by \eqref{e:line-chart}. The two quadratic
forms now depend only on $l_+$ to the same
precision and cost $O(r^{3-\gamma})$ on unit
vectors. Hence we may use $W_+ B_+$ throughout
by \eqref{e:line-sum}. To complete the chain
rule we need the terms with an $a$ component
of $\dd F_1 W_+$. This component costs at most
$r^{5/2-\gamma}$. Indeed by \eqref{e:line-old-rows}
and $|F|\lesssim1/r$ in \eqref{e:line-field}
on the next step,
\[
      \dd\Phi_+ W_+=O(r^{3/2-\gamma})\partial_x
                                      +O(r^{7/2-\gamma}).
\]
Use the bound on the $a$ component of
$\partial_x$ following \eqref{e:line-final-movement}.
Likewise the $b'$ component costs at most
$r^{7/2-\gamma}$. Thus the omitted terms
cost $O(r^{5-\gamma}) B_+^2$ by the same mixed
derivative estimates as above. This gives
\eqref{e:line-bend-next}.

Pair \eqref{e:line-bend-next} from the preceding
step with the first term of \eqref{e:line-bend-pair}
on this step. These are exactly the two terms
computed in \eqref{e:line-signed-cost} times
$B_i^2$. By \eqref{e:line-opposite} their sum
is positive with coefficient $h^{4+o(1)}$.
The calculation of \eqref{e:line-entry-side}
uses only the size assumption there. At the
first entry the missing term is harmless since
$e_i=-W_i^y B_i$ with $|W_i^y|\asymp1$, and
the unpaired coefficient is bounded by
\eqref{e:line-bend} and its evaluation before
\eqref{e:line-signed-cost}. Hence the length
difference multiplied by $\mu$ is at least
$c S$ for a uniform $c>0$, up to the ending
boundary pairing and the possible ending error.

If comparison stops at $|X_+|>(\log(1/r))^2$,
we have $|A_i|\gtrsim r^3(\log(1/r))^2$ by
\eqref{e:line-chart}, since $|l_+|\lesssim r^{57}$
and the total $a$ travel is $O(\Pi r^3)$.
Thus $S\ge r^7$ for all sufficiently late
starting entries. The ending pairing costs
$O(r^{57})$ by \eqref{e:line-energy}, and
all remaining length on either curve costs
$O(r^{60})$ by \eqref{e:ideal-approximation}
and the entering lapse bounds. The comparison
is therefore strict also in this case. Otherwise
the displacements at both ends vanish. Equality
requires $K_i=0$ on every step. Thus the
competitor follows the prescribed velocities
of the reference on the constant field intervals
and the same locally Lipschitz velocity field
on the intervening ones. Uniqueness gives
coincidence. This applies also for $\mu=0$,
when the left side vanishes for every competitor.

Any shorter segment on the tail can be extended
at both ends on the reference to compare between
entries. The assertions about the endpoint
now follow from \eqref{e:ideal-distance} and
Theorem~\ref{t:ideal-past}.
\end{proof}
\subsection{Conjugate points on the geodesic approaching rest}
\label{s:rest-conjugate}

The mechanism at zero asymptotic momentum is
different. A variation inside a single wave
can decrease the index form if one allows it
to end at a displaced point. The next change
of axes allows a return from this point at
negligible cost.

\begin{theorem}\label{t:rest-conjugate}
For sufficiently small $\eta_0$ and sufficiently
small losses in the comparisons there is a
constant $\delta_0>0$ with the following
property. If $|\cos\varphi_{i+1}|<\delta_0$
infinitely often, every point on the geodesic
of zero asymptotic momentum has infinitely
many future conjugate points. For the paths
constructed in Theorem~\ref{t:all-spectra} this
holds for all geodesics with $b\in V_1$.
\end{theorem}

\begin{proof}
Take mass one. In the notation of
\eqref{e:wave-metric} put $F=\upsilon+p/2$.
As $\eta_0$ and the bound on $|\cos\varphi_{i+1}|$
go to zero, the limiting base metric becomes
\begin{equation}\label{e:rest-metric}
       e^{2F}(-\dd T^2+\dd X^2),\qquad
       F=a^2 T^2/8+\tfrac12\log\cosh(a X).
\end{equation}
Indeed by \eqref{e:height-return} the limiting
spatial current divided by $T$ has vanishing
real part at the origin. Use \eqref{e:profile-metric}
or take $f=0$ in \eqref{e:profile-translation}.
The convergence of the models is smooth on
compact sets including $T=0$, by that equation
with regular initial value and the target
isometries fixing the origin. By
Corollary~\ref{c:all-wave} the corresponding
limiting geodesics tend to $X=0$.

The second variation of minus length there
in direction $\delta X=b(T)$ is
\begin{equation}\label{e:rest-negative}
       \int e^{a^2T^2/8}\big((b')^2-a^2 b^2/2\big)\,\dd T .
\end{equation}
For $b=e^{-a^2T^2/8}$ integrated from zero to
infinity this equals
$-(a^2/4)\int_0^\infty e^{-a^2T^2/8}\,\dd T$.
We can therefore choose $t_1$ large and a
smooth function equal to one near zero,
zero on $[t_1,\infty)$, so that the integral
over $[0,t_1]$ stays strictly negative.
Use a smooth cutoff on $[t_1-1,t_1]$ and
flatten the function near zero. We take $t_0>0$
arbitrarily small within the constant interval.

\smallskip\noindent\emph{Matching the displaced end.}
Put $h=h_i$, $r=h_{i+1}$ and allow $r^{-\gamma}$
losses as in Theorem~\ref{t:line-max}.
Use fixed labels $(x,y)$ straightened at $s_*$
on step $i$. We use \eqref{e:line-control}
and \eqref{e:line-index}. First prescribe the
variation backwards on step $i+1$ with zero
final value, exactly as for \eqref{e:line-back}
and \eqref{e:line-match}. Thus on stepping back
through the chart $\Phi$ at entry to $i+1$
we obtain in the fixed labels of step $i$
\begin{equation}\label{e:rest-match}
    r^{3/2+\gamma}\le |Y_f^x|\le r^{3/2-\gamma},
               \qquad |Y_f^y|\le r^{7/2-\gamma}.
\end{equation}
Here $Y_f$ is the value before the change of
axes. In fact the estimates for the positions
need only $u_3=o(1)$ on the first entering
unit and $u_B=o(1)$ on the final unit in $v$,
which follow from Theorem~\ref{t:all-rays}
and Corollary~\ref{c:all-wave} on this next
step. The lower bound in \eqref{e:rest-match}
uses the second row $T$ of
\eqref{e:line-old-rows} in the calculation of
$\dd\Phi W_{i+1}$. Its coefficient divided
by $|d_{2,i+1}|$ is between $r^{3/2+\gamma}$
and $r^{3/2-\gamma}$ up to fixed factors
by \eqref{e:axis-constant}. The first row
has relative size at most $r^{3-\gamma}$
before multiplication by the shear ratio
$O(1/r)$. The error in \eqref{e:line-match}
costs at most $r^{1-\gamma}r^{14/5}$ in these
old labels.

The cost on step $i+1$, including the chart
term at its beginning, is $O(r^{20})$.
Indeed $|\pi|\lesssim N_{0,i+1}$ there by
\eqref{e:all-coarse}, and $|\pi^f|\le r^{61}$
on step $i$ by the inverse chart bounds and
$N_{0,i+1}\le r^{62.9}$ by the lapse
calculation after \eqref{e:line-signed-cost},
since the inverse costs
$r^{-3/2-\gamma}$. In \eqref{e:line-index}
the first entering unit and the part with
zero control thus obey the same estimates as
for \eqref{e:line-back}. On the final unit
the control costs the inverse cube of the
following scale times a power of $1/r$.
The Hamiltonian there costs at most the
sixtieth power of that following scale, and
the covector the same by backwards integration
over this unit as in \eqref{e:all-coarse}.
This gives the stated cost without a leading
term from \eqref{e:line-bend}.

Divide the entire variation by $Y_f^x$. Thus
on step $i$ we require
\[
                 Y_f^x=1,\qquad |Y_f^y|\le r^{2-\gamma}.
\]
The cost already incurred is $o(\lambda_h/l_h^2)$
since $\lambda_h/l_h^2=r^{3+o(1)}$ by
\eqref{e:wave-normalize} and \eqref{e:axis-constant-gain}.

\smallskip\noindent\emph{Estimates down to the last section.}
Use $\Theta=t_a(s,w_*)/l_h$ as a decreasing
time on step $i$, reading the area on the
central normal of the fit. Up to $s_*$ use
the old moving rows in the fixed labels,
then the rows of \eqref{e:line-last} in $v$
units. The control can be assigned separately
on each interval, since the position labels
do not change. For $\Theta\le t_1$,
\begin{equation}\label{e:rest-rows}
 \begin{aligned}
   |\pi|&\le r^{3-\gamma},\\
   D_{\rm long}&=q\partial_x+O(r^{3-\gamma}),\qquad
            D_{\rm short}=O(r^{3-\gamma}),\\
   |\partial q|+|\partial^2 q|&\lesssim (1+s)^C q ,
                   \qquad q\asymp l_h\Theta .
 \end{aligned}
\end{equation}
The long row is the old third, then the
$\xi$ row. Take $q$ to be its measured
longitudinal coefficient up to $s_*$ and
the fitted one from that section onwards,
in the current clock. Row errors include
two ordinary spatial derivatives. Also, along
the ray,
\begin{equation}\label{e:rest-hessian}
\begin{aligned}
     N&\lesssim \lambda_h\Theta,\qquad H\lesssim N,\qquad
         |\partial N|+|\partial^2N|\lesssim r^{-\gamma}N ,\\
     |\partial_x^2 N|&\lesssim
              (\lambda_h/l_h^2)\Theta^{1/2}
                          \qquad(t_0\ge\Theta,\ s\le s_c)
\end{aligned}
\end{equation}
with $s_c$ as in \eqref{e:angular-early}.
Constants here can be taken independent of
$t_0$.

We give details of the ordinary derivatives
in these estimates. Up to $s_*$ apply
\eqref{e:angular-early}, using $N_s\lesssim
\lambda_h\Theta$ from the fitted lapse below
and the bounds for $W$ in that proof.
The difference between the current
straightening and the fixed one costs
$O(r^{3-\gamma})$ here by integration of
\eqref{e:angular-drift}, since $1/q$ costs
$r^{-\gamma}$ on this part. This gives the
row errors and permits the same change of
labels for the lapse. From $s_*$ apply
\eqref{e:return-flat-gap} in unscaled labels
and the rotation bound before
\eqref{e:return-damped}. The fitted row is
purely longitudinal, with the polynomial
bounds for derivatives of $\log q$ used in
\eqref{e:central-beam-final}. They hold also for
the measured coefficient up to $s_*$ by
\eqref{e:long-fit}, since the error is
exponentially small even relative to the speed.
The ratio of $t_a$ to the fitted speed in $s$
units is constant at fixed label, and the
factor for $v$ is bounded.
Throughout, the parameter displacement from
the centre costs $O(r^{1-\gamma})$ by the
chart and the short speeds, and the bounds
$T\asymp\Theta$, $|X|\le C T$ hold through
$s_c$ by the proof of \eqref{e:causal-wave}.
For the extension past $s_*$ use
$|w-w_*|\lesssim q_*e^{-v}+r^{1-\gamma}$
from \eqref{e:line-last} and its proof,
with $r^{1-\gamma}=o(q_*e^{-v_c})$.

Indeed through $s_c$ the lapse in $s$ units
is, up to an exponentially small relative
error with two $x$ derivatives,
\begin{equation}\label{e:rest-lapse}
         \lambda_h\sqrt{c_{\rm g}^2-d_{\rm g}^2}\,
                            T e^{F_h(T,X)},\qquad
         F_h=\upsilon_h+p_h/2 ,
\end{equation}
evaluated at the fixed central parameter.
This follows from \eqref{e:angular-early}
and \eqref{e:wave-normalize}. Moving the
parameter to the centre costs exponentially
little by the parameter bounds in the proof
of \eqref{e:angular-early}. In particular one
uses the derivative bounds for $\log N$,
with at most $e^{C\omega_0\Pi}$ loss up to
$s_c$. For all $v$ the bound $r^{-\gamma}$
on the first two derivatives of $\log N$
follows as in \eqref{e:central-beam-final}
by integrating the trace in the unscaled labels.
The bound on $N$ itself after $s_*$ follows
from \eqref{e:timing-lapse}. For $H/N$ use
Corollary~\ref{c:all-wave} and its proof.
The estimate for $\pi$ in \eqref{e:rest-rows}
now follows from its terminal value by backwards
integration as in \eqref{e:all-coarse}.

For the last inequality of \eqref{e:rest-hessian}
use \eqref{e:milne-currents} and the equations
before \eqref{e:angular-metric}. On $|X|\le CT$
they give
\[
  \begin{gathered}
    |F_h|+|(T\partial_T)^j F_h|\lesssim1,\qquad
    |\partial_X^2F_h|\lesssim T^{-1/4},\\
    |\partial_X F_h|+|T\partial_T\partial_X F_h|
             \lesssim1+|\log T|
  \end{gathered}
\]
for $j=1,2$ and small $T$. In particular
$\partial_X R=O(T^{3/4})$ for the Ernst spatial
current, by differentiating the explicit terms
and the scaled remainder separately. At fixed
harmonic time the first two derivatives in $x$
of $\log T,c_{\rm g},d_{\rm g},\xi$ cost at most
a polynomial in $1+s$, with $|\partial_x\xi|\lesssim1$,
by the inverse clock estimates and the proof
of \eqref{e:axis-constant}. Since
$s\lesssim1+|\log(l_h T)|$, substitution in
\eqref{e:rest-lapse} proves \eqref{e:rest-hessian}.

\smallskip\noindent\emph{The variation.}
Back from the last section to $\Theta=t_0$
solve \eqref{e:line-control} with zero control.
Thus uniformly there
\[
       Y^x=1+o(1),\qquad |Y^y|\le r^{2-\gamma}
\]
by \eqref{e:rest-rows}, since
$\int (1+s)^C q\,\dd s=o(1)$. The absolute cost
divided by $\lambda_h/l_h^2$ is at most
$C\sqrt{t_0}+o(1)$. For the rows, use
$q|\pi_x|\le H+O(r^{6-\gamma})$ and
\eqref{e:rest-rows}. Their contribution costs
at most the integral of
$C(1+s)^C(H+r^{6-\gamma})$, which gives $o(1)$
in these units. For the lapse use
\eqref{e:rest-hessian}, integrating $\Theta^{1/2}$
in logarithmic time. The terms with a $y$
derivative include the small factor $|Y^y|$.
After $s_c$ all lapse terms give $o(1)$ since
$\Theta(s_c)\le r^{10\gamma}$ on taking
$\gamma$ sufficiently small.

On $[t_0,t_1]$ in $\Theta$ prescribe
$Y^x=Y^x(t_0)b(\Theta)$, where $b$ is the test
function of \eqref{e:rest-negative}. Take only
the long component of the spatial control,
determined by the $x$ equation, and determine
$U_4$ by orthogonality. Solve the two equations
in $y$ backwards, keeping the value at $t_0$.
They give $|Y^y|\le r^{2-\gamma}$ by
\eqref{e:rest-rows}, since the divisor in
the control is of order $l_h$ on this fixed
interval. At $\Theta=t_1$ the remaining
displacement therefore costs $O(r^{2-\gamma})$.
Continue back to the first unit of entering
time with zero control. The displacement obeys
the same bound by the integrated first derivatives
of the rows. Join to zero on that first unit
as in the proof of Theorem~\ref{t:line-conjugate}.
This earlier part costs $O(r^{4-\gamma})$,
using the integrated estimates with two derivatives
as for \eqref{e:line-back} and the polynomial
bounds in $1/h$ on the entering inverses.

It remains to compute the cost on $[t_0,t_1]$.
Pass to any wave limit, writing $X_*(T)$ for
the limiting curve, $z=X_*'(T)$ and
$m=\sqrt{1-z^2}$. On this compact interval we have
\[
   T/\Theta\to1,\qquad
   \partial_s\Theta/\Theta\to-g,\qquad
   q/(l_h\Theta)\to1,\qquad \partial_x\xi\to g
\]
by \eqref{e:axis-constant} and its proof.
Indeed $|x-x_*|=O(l_h)$, and the first
derivatives of the clock rates and second
derivatives of $\xi$ cost at most powers of
$1+|\log l_h|$. The estimates on the central
normal persist back to this interval since
$|d_{\rm g}|+|\partial_s c_{\rm g}|$
costs a polynomial in $1+s$ times $t_a$.
Along the ray $u_{\rm long}\to-z$ by the
vanishing boost in Corollary~\ref{c:all-wave}.
Thus \eqref{e:rest-rows} and \eqref{e:rest-lapse}
give uniformly, with $F$ on the limiting curve,
\begin{align*}
    l_h U_{\rm long}&\longrightarrow -g b'(\Theta),
            & l_h U_4&\longrightarrow-g z b'(\Theta)/m,\\
    l_h\partial_x N/N&\longrightarrow g F_X,&
    l_h^2\partial_x^2N/N&\longrightarrow g^2(F_{XX}+F_X^2).
\end{align*}
Also $H/\lambda_h\to g\Theta e^F/m$. The first two
derivatives of $D\pi$ in that direction at
fixed covector cost at most
$C(1+s)^C(H+r^{6-\gamma})$ as above.
Consequently in units $g^2\lambda_h/l_h^2$
formula \eqref{e:line-index} tends on this
interval to
\[
    \int_{t_0}^{t_1} e^F\left(
          \frac{(b')^2}{m^3}+\frac{2z F_X b b'}m
                    -m(F_{XX}+F_X^2)b^2\right)\dd T .
\]

In the model this integral extends continuously
to $t_0=0$. As $\eta_0$ and the bound on
$|\cos\varphi_{i+1}|$ go to zero it then tends
to \eqref{e:rest-negative}, since $z\to0$,
$F_X\to0$ and $F_{XX}\to a^2/2$ by
\eqref{e:rest-metric}. Thus for sufficiently
small $\eta_0,\delta_0$ every limiting integral
from zero is strictly negative. In each such
extraction we may now choose $t_0$ small enough
to retain the sign including the tail cost
$O(\sqrt{t_0})$. This proves negativity on
sufficiently late selected steps by compactness.
The variations are supported between entries
$i$ and $i+2$, so the last argument of
Theorem~\ref{t:line-conjugate} proves the first
assertion. In the construction of
Theorem~\ref{t:all-spectra} take an interior
target angle sufficiently close to $\pi/2$.
The two successive signed phases there can be
taken with finite limits of the same sign and
arbitrarily large modulus. Since
$|\cos\varphi_{i+1}|=\sech y_{i+1}$, both
the present hypothesis and \eqref{e:line-side}
hold infinitely often.
\end{proof}

\subsection{Endpoints at which all geodesics eventually maximize}
\label{s:rest-max}

For the other extreme orientation of the wave
we obtain a positive boundary term at the displaced
end. The two maximization criteria on the exceptional
line can be met simultaneously.

\begin{theorem}\label{t:rest-max}
For each datum of Theorem~\ref{t:central-observers}
and each constant prescribed amplitude $a_*\in J$
there is a Cantor family of terminal pasts
such that every causal geodesic to such an
endpoint maximizes on a tail, realizing
$T_\omega$ or generating $\partial P_\omega$.
One may take the signed phases of
\eqref{e:central-signed} to satisfy
\[
              y_j=(-1)^j d(a_*)/2+o(1)
\]
with $d$ as in \eqref{e:central-rapidity}.

More generally there is a constant $\delta_1>0$
such that if $|\sin\varphi_i|<\delta_1$
at all sufficiently late entries, the geodesic
of zero asymptotic momentum has a tail realizing
$T_\omega$. We take $\eta_0$ and the losses
in the comparisons sufficiently small.
\end{theorem}

\begin{proof}
We prove the assertion at zero momentum.
Take mass one and use the comparison of
Theorem~\ref{t:line-max}. We retain the same
notation, including $X_i=\delta x_i/h^2$ and
$l_i=\delta y_i$, with $h=h_i$, $r=h_{i+1}$.
Again stop if $|X_i|>(\log(1/h))^2$. Use
$\Theta$ and the fitted coordinates $T,X$ as
in Theorem~\ref{t:rest-conjugate}.

\smallskip\noindent\emph{Before the wave.}
Apply the proof through \eqref{e:line-margin}
and the choice of slope there up to $\Theta=T_b$,
a fixed large number. We give the changes in
the estimates for the new reference.
Here
\[
         H_i\asymp N_{0,i},\qquad
         h^{63.1}\le H_i\le h^{62.9},\qquad
         |\pi|\lesssim H_i
\]
throughout the step by \eqref{e:all-coarse}
and the lapse bounds of the preceding proof.
The entering estimate \eqref{e:line-start-cost}
holds with $h^{-1}$ in place of $h^{-25}$.
Indeed we still have $u_{R,3}=O(h)$ on every
fixed logarithmic interval by
\eqref{e:ray-logarithmic} and the backwards
argument of Proposition~\ref{p:one-flag}.
The derivatives of $G$ involving $y$ in the
entry estimate now cost $C H$. Use the bound
on $\pi$ for the short rows and $q|\pi_x|\le H$
for the long row. The logarithmic lapse derivatives
are bounded there by \eqref{e:slab-first} and
the initial bounds used in \eqref{e:stretch-entry}.
The logarithmic duration and the loss in Cauchy's
inequality are absorbed in $h^{-1}$.

In \eqref{e:line-errors} the mass gives the
lower bound on $M/N$ directly. The bounds on
$H/H_i$ follow by the lapse estimates there
and the bounds on $|\pi|/N$ in the proof of
\eqref{e:all-base}. The same comparison with
the frozen fit for $c,\lambda,\alpha,K$ works,
using the norm of $(Wp,\mu)$ in place of a
lower bound on $|Wp|$. Thus \eqref{e:line-field-sign}
has the same sign, and the cost of introducing
the field is as at entry. In the wave itself
we can use just the fitted lapse for $M$
in the fixed normalization. Indeed $|\pi|\le
r^{3-\gamma}$ by \eqref{e:rest-rows}. Thus
the correction to $M/N=1$ is exponentially
small with derivatives by \eqref{e:angular-early}
and \eqref{e:one-error} through $s_c$.
In particular use \eqref{e:rest-lapse} for $M$.
These coefficient errors can be taken smaller
than $\Theta^2$ times an exponentially small
quantity on this part by decreasing $\omega_0$.

\smallskip\noindent\emph{A positive slope at the end of the wave.}
Put
\[
   \tau=\log(T_b/\Theta),\qquad
   \Xi=g(x-x_R)/l_h,\qquad Q_b=gQ/l_h .
\]
Here $\tau$ is a clock with $\tau_s\asymp1$.
On the joining intervals
$|\Xi|\lesssim\Theta$ by the same travel bounds.
When $\eta_0,\delta_1$ decrease to zero the
limiting functions in the base metric become
\[
          F=a^2 T^2/8+\epsilon a X/2,\qquad \epsilon=\pm1
\]
by \eqref{e:height-return} and \eqref{e:profile-metric}.
Thus on each compact positive interval of
$\Theta$, passing first to wave limits,
\begin{equation}\label{e:rest-linear}
    Q_b\to g\Theta,\qquad
    \lambda\to g a^2\Theta^2/4,\qquad
    \alpha\to\epsilon g a\Theta/2
\end{equation}
with one derivative in $\Xi$. Here $\lambda,\alpha$
denote the coefficients of the completed square
as in \eqref{e:line-field-ode}. Use the clock
limits after \eqref{e:rest-lapse}, now throughout
the joining intervals, and
$\partial_s T=-c_{\rm g}T$, $\partial_s X=-d_{\rm g}T$
in the fit. The limiting reference rapidity
solves
\[
        \frac{\dd\psi_R}{\dd T}
           =\epsilon a/2-(a^2T/4)\tanh\psi_R,\qquad
                       \psi_R(0)=0 .
\]
Hence $|\psi_R|\le2$, by the bound
$0\le\epsilon\psi_R\le aT/2$ up to $4/a$
and the inward sign subsequently.

We can take $|\Xi|\le3\Theta$ for all
competitors down to $s_c$. Indeed
$\tau_s=g+o(1)$ and $Q_b/\Theta=g+o(1)$
uniformly here by the same clock estimates.
The relative variations on the shrinking
intervals are $O((1+s)^C l_h\Theta)+o(1)$.
Integrate the two longitudinal speeds
backwards, using \eqref{e:rest-rows} and
the terminal diameter $O(r^{1-\gamma})$.
The clock estimates persist up to $v_f$ at
the central label by \eqref{e:return-weak-current}.

At $\Theta=T_b$ switch to the field given by
\begin{equation}\label{e:rest-slope}
        \psi=\psi_R+d(\tau)\Xi,\qquad
                    d(0)=d_0>0 .
\end{equation}
Here $d$ is a scalar slope. We take $T_b$
large and then $d_0$ so small that $|\psi|\le4$
on the switching interval. This change has
nonnegative boundary contribution to
\eqref{e:line-defect}. In fact where the two
rapidities agree, the old one has derivative
in $\Xi$ at least $c T_b$ by
\eqref{e:line-field-ode} and \eqref{e:rest-linear}.
Its subtracted term in that equation costs
at most $(f+\varepsilon)\cosh4$ with $f\to g$
and $\varepsilon=o(1)$. Thus the old rapidity
is larger to the right of the reference and
smaller to the left, as are the corresponding
momenta.

For the new field use $D_0=F_x/\mathcal W$
on the line, with $F_x$ the component of the
residual in \eqref{e:line-defect}. Subtracting
the value at the reference gives
\begin{equation}\label{e:rest-field}
\begin{aligned}
 D_0={}&\tau_s d' \Xi+
             (\alpha-\alpha_R)-\lambda_R(z-z_R)
                      -z(\lambda-\lambda_R)\\
       &\quad+d(Q_b z-Q_{b,R}z_R)+E-E_R .
\end{aligned}
\end{equation}
Here $z=\tanh\psi$ and $d'=\partial_\tau d$.
We show that one can keep $d$ between $d_0/2$
and $d_0$ with $\Xi D_0\le0$ all the way to
$s_c$.

For this purpose let $e(\tau)$ be the supremum of
\begin{equation}\label{e:rest-slope-error}
   (\lambda_R)_-+
   |\partial_\Xi\alpha|+
      (|z_R|+3\Theta)|\partial_\Xi\lambda|
           +|\partial_\Xi Q_b|+
                 |\partial_\Xi E|+|\partial_\psi E|
\end{equation}
on the joining intervals of all competitors,
taking the partial derivatives of $E$ before
composing with the field, for
$|\psi-\psi_R|\le3\Theta$. One can take the
closed intervals spanned by all points from
which the next box is reachable, at $y_R$
for the coefficient evaluation. The extrema
are measurable by compactness of the causal
arcs on the finite step. This majorant has
arbitrarily small integral in $\tau$ for
$\eta_0,\delta_1$ small and the step sufficiently
late. This follows on compact intervals from
\eqref{e:rest-linear} and the bounds on $E$.
At small $\Theta$ we have
\[
\begin{aligned}
    |\lambda|+|\partial_\Xi\alpha|+
         |\partial_\Xi Q_b|&\lesssim \Theta^{1/2}
                                         +e^{-c\Pi},\\
    |\partial_\Xi\lambda|&\lesssim1,\qquad
        |z_R|\lesssim \Theta^{3/4}+e^{-c\Pi}.
\end{aligned}
\]
In the first two estimates use
$\lambda=-\partial_s(\log f+F_h)$ up to
exponentially small errors and
$\alpha=Q_b\partial_\Xi\log M$.
Indeed the derivatives of $F_h$ used in
\eqref{e:rest-hessian} have
$|\partial_X(T\partial_T F_h)|\lesssim1$
also, by $|\partial_X U|\lesssim1$ and
$\partial_X R=O(T^{3/4})$ in
\eqref{e:milne-currents}. Use
$|d_{\rm g}|+|\partial_s(c_{\rm g},d_{\rm g})|
\lesssim (1+s)^C t_a$ with a spatial derivative
from the null transports. For $z_R$ integrate
as in Corollary~\ref{c:all-wave}, retaining the
exponential bound $O(\Pi\chi+r^2)$ at $s_*$
and on the succeeding $v$ interval.
Thus even a bounded $\partial_\Xi\lambda$
suffices because it is multiplied by $z$.
These estimates justify passage to the model
for an upper bound on the integral of
\eqref{e:rest-slope-error}, first at fixed
amplitude interval, taking the supremum in
the model over $|X-X_R|\le3T$.
In the models themselves the small $\Theta$
bounds are uniform by smoothness down to zero.

For $0\le d\le d_0\le1$ we have
$0\le(z-z_R)/\Xi\le d$ for $\Xi\ne0$. Thus
\[
    D_0/\Xi\le \tau_s d'+
                              2g\Theta d_0^2+6e(\tau)
\]
since $Q_b\le2g\Theta$ and
$|z|\le |z_R|+3\Theta$. We can take
\[
               d'=-C_0(\Theta d_0^2+e(\tau))
\]
with $C_0$ depending only on $g$, using
$\tau_s\ge g/2$. Take
$T_b$ large first, then $d_0$ small enough
that $C_0 T_b d_0<1/4$ and $3T_b d_0<1$.
Finally choose the small parameters and take
late steps so that $C_0\int e<d_0/4$ and the
bounds at the switch hold. This gives the
required sign with $d\ge d_0/2$ uniformly.

\smallskip\noindent\emph{Terminal cost.}
The estimates \eqref{e:line-J}--\eqref{e:line-transverse}
remain valid. In \eqref{e:line-weight} use
$a=Q_b d-\lambda$ for the new field. Its
absolute value has bounded integral after
the switch by the small $\Theta$ bounds above.
The integral $J$ need only be compared at one
additional section, where both fields have
the same $M,Q$. In backwards integration use
the nonnegative switching term
\[
         B_b=\int_{x_R}^x(P_{\rm old}-P_{\rm new})\,\dd x .
\]
Include $B_b$ in $K_i$ in the fixed normalization.
At the switch $\mathcal W_{\rm old}\le
\mathcal W_{\rm new}+|P_{\rm old}-P_{\rm new}|$
by the norm inequality at fixed transverse
momentum. Hence $J_{\rm old}\le J_{\rm new}
+C B_b$ since the integrand in $B_b$ has fixed
sign. This proves the required comparison,
including for a large excursion of the competitor.

Write $R_0=H(v_c)/\rho_c=r^{3+o(1)}$ in
the fixed normalization, with $\rho=e^{-\tau_*-v}$
as in \eqref{e:line-last}. At $s_c$ we have
uniformly in the joining interval
\[
 \mathcal W\asymp R_0,\qquad
    \partial_x P=\mathcal W
       \left(\frac{g d}{l_h}+z\,\partial_x\log(M/Q)\right)
                                              -\partial_x\beta
                      \gtrsim R_0/l_h .
\]
Indeed $z$ is exponentially small on the
whole interval whereas
$\partial_\Xi\log(M/Q)$ costs at most a
polynomial in $1+s$ by \eqref{e:rest-lapse}
and the bounds for $\partial_X F_h$.
The term $\partial_x\beta$ costs $B N^2$
as in \eqref{e:line-errors}. Returning to the
constant field therefore gives
\begin{equation}\label{e:rest-positive}
    B_c\gtrsim R_0|\delta x_c|^2/l_h,\qquad
    J(s_c)\lesssim R_0|\delta x_c|^2
\end{equation}
with $J$ here in the fixed normalization.

Put $S_i=K_i+R_0|\delta x_c|^2/l_h$.
Combining the entry and transverse estimates,
we have at this stage, apart from the linear
end pairings, a lower bound for the length
difference of
\begin{equation}\label{e:rest-step}
        c S_i-C H_i\big(h^{1/20}X_i^2+h^{-1}|l_i|^2\big)
\end{equation}
with $K_i$ here counted up to $s_c$. Also
\begin{equation}\label{e:rest-y}
   |\delta y_c|\lesssim |l_i|+
               h^{40}\big(\sqrt{S_i/H_i}+|X_i|\big)
\end{equation}
by the position estimates following
\eqref{e:line-start-cost} and \eqref{e:line-transverse}.

\smallskip\noindent\emph{The change of axes.}
Use the fixed labels of \eqref{e:line-last}
from $s_c$ and put $D_c=|(\delta x_c,\delta y_c)|$
in the labels just before changing. We can
straighten the terminal field $Z$ on this
entire remaining interval, using the next
entering chart before the two scalings. More
precisely take $(a',b')\in\RR\times\RR^2$
with map to the fixed labels
\[
        \exp(a' Z)(w_*+b'_1 E_1+b'_2 E_2)
\]
as in the proof of \eqref{e:return-second}.
Its derivatives and inverse derivatives cost
$r^{-\gamma}$. Indeed by the inverse basis
and flow bounds there it covers a ball of
radius $r^{C\gamma}$ with such bounds, using
smaller initial losses. This suffices since
all positions are within
$O(\rho_c+r^{1-\gamma})$ of the centre, taking
$\gamma$ sufficiently small after $\omega_0$.
Indeed $\rho_c\le r^{\omega_0}$ by
\eqref{e:return-new-h}. The same
holds for the joining intervals in these labels.
At $v_f$ this chart agrees with
$(r x_+, r^{3/2} y_+)$ through two derivatives
in the next entering labels up to $O(r^{70})$
by the same approximation as in \eqref{e:line-chart}.

On $[v_c,v_f]$ we have
\[
        H\asymp R_0\rho,\qquad H(v_f)\asymp H_+ ,
             \qquad H_+=H_{i+1}.
\]
Use \eqref{e:rest-hessian} and the lapse
comparison \eqref{e:timing-lapse}. In
the new labels the rows cost
$C r^3+r^{-\gamma}\rho$ by \eqref{e:line-last},
since the term $b_1 r^3 Z$ gives exactly
$b_1 r^3\partial_{a'}$. Their first two
derivatives cost $r^{-\gamma}(r^3+\rho)$.
Consequently along the ray and then at fixed
covector for derivatives on the joining intervals,
\[
 \begin{aligned}
       |\pi|&\lesssim r^{-\gamma}H+
                                 r^{-3/2-\gamma}H_+,\\
       |\partial G|+|\partial^2 G|&\lesssim r^{-C\gamma} H .
 \end{aligned}
\]
For the first bound integrate the covector
equation backwards, using the integrated
row derivatives and $|\partial N|\le r^{-\gamma}N$.
The final covector bound follows by undoing
the two scalings. For the second use
$(r^3+\rho)r^{-3/2}H_+\lesssim H$ and the
lapse bounds through two derivatives. These
hold on the joining intervals by the same
trace integration and the small diameter there.
The two chart terms in \eqref{e:line-linear}
at $v_c$ and $v_f$ thus cost respectively at
most
\[
          C r^{-C\gamma} R_0\rho_c D_c^2,\qquad
            C r^{68}H_+ |(\delta x_+,l_+)|^2 .
\]

Include the remaining integral of $H|\delta V|^2$
in $K_i$ and hence in $S_i$. For the displacement
$d'$ in the new labels, integration forwards
gives
\[
   |d'(v)|\lesssim r^{-\gamma}
            \big(D_c+\sqrt{\rho_c K_i/R_0}\big)
                            +r^3\sqrt{K_i/(R_0\rho)} .
\]
Indeed the derivative coefficients have small
integral, and the two control terms use Cauchy's
inequality with the two respective row bounds.
Thus with a small fraction of $K_i$ the
integral errors in \eqref{e:line-linear} cost
at most
\[
 C r^{-C\gamma}\int H|d'|^2\,\dd v
     \lesssim r^{-C\gamma}R_0\rho_c D_c^2+o(K_i).
\]
By \eqref{e:rest-positive}, \eqref{e:rest-y}
and $\rho_c\le r^{\omega_0}$, with
$C\gamma<\omega_0/2$, this
preserves \eqref{e:rest-step} with adjusted
constants. The error at $v_f$ is included by
the following displacement bound,
\[
 H_+\big(X_+^2+r^{-2}|l_+|^2\big)
           \lesssim K_i+r^{-7}H_+D_c^2 .
\]
In fact $r^3|X_+|+r^{3/2}|l_+|\lesssim|d'(v_f)|$.
The coefficient of the last control term
in the estimate for $d'$ has no $r^{-\gamma}$
loss. This gives the claimed bound because
$H_+\le r^{62.9}$.

Sum from the common starting point, using the
last bound and \eqref{e:rest-y}. Since
$r^{-7}H_+=o(R_0)$ and $r^{-7}H_+=o(H_i)$,
absorption gives
\[
      \sum_i H_i(X_i^2+h_i^{-2}|l_i|^2)
                                      \lesssim\sum_i S_i ,
\]
including the ending entry on the left.
Thus the sum of \eqref{e:rest-step} is at
least $c'\sum_i S_i$ for all late starting
entries. If comparison stops early,
$|X_+|>(\log(1/r))^2$ forces this lower bound
to dominate $H_+$ by a factor tending to
infinity. Both the remaining lengths and
the terminal pairing cost $O(H_+)$ by
\eqref{e:ideal-approximation} and the covector
bound at entry. Otherwise equality forces
coincidence as in Theorem~\ref{t:line-max}.
This proves the assertion at zero momentum.

Finally prescribe the alternating sequence
in the statement by Theorem~\ref{t:central-rapidity},
using the two separated choices in
\eqref{e:record-select} at each sufficiently
late step. It satisfies \eqref{e:line-opposite}
and the present small sine condition since
$d(a_*)=O(\eta_0)$. The conclusion now follows
from Theorems~\ref{t:second-max} and
\ref{t:line-max} and the result at zero.
\end{proof}
\subsection{Multiple light rays and multiple proper time maximizers}
\label{s:creases}

A null geodesic to the endpoint need not start
on the boundary of its past. We show how the
presence of even one such geodesic in the interior
forces a failure of differentiability both on
the boundary and at positive time remaining.

Write $P=P_\omega$, $T=T_\omega$. Call a point
of $\partial P$ a crease point if at least two
future null generators start there. In $P$ we
consider points with more than one ray realizing
$T$, precisely the points of nondifferentiability
of $T$ by Section~\ref{s:ideal-past}.

\begin{theorem}\label{t:creases}
At each of the endpoints in the construction
of Theorem~\ref{t:all-spectra}, and more generally
whenever a future inextendible null geodesic of
past $P$ stays in $P$, the following hold.
\begin{enumerate}
\item Every smooth spacelike Cauchy surface
contains a point of nondifferentiability of $T$
in $P$. If it meets $\partial P$, it contains
a crease point as well.
\item Every sufficiently late $H_i$ has both
kinds of points. Each such crease point belongs
to a compact connected set consisting entirely
of crease points and points of nondifferentiability
in $P$. It can be taken in any neighbourhood
of the point. At each event the unit ball contains
two realizing velocities or generator directions
at a uniformly positive distance from each other.
\end{enumerate}
More precisely, in part 2 take a local time $t$
with $H_i$ at $t=0$, increasing towards the
future. The image of this set by $(t,T^2)$ contains
a rectangle
\[
           [t_1,t_2]\times[0,r_0^2],\qquad
                       t_1<t_2<0,\qquad r_0>0 .
\]
In particular the interior singular set of $T$
has positive two dimensional Hausdorff measure
there in any smooth auxiliary metric.
\end{theorem}

\begin{proof}
\emph{A missing part of the sky.}
The dense angles chosen in Theorem~\ref{t:all-spectra}
include a subsequence with $y_j,y_{j+1}$ of the
same sign and bounded away from zero. Both light
rays on $V_1$ therefore stay in $P$. Indeed by
Theorem~\ref{t:line-conjugate} each point on either
ray is strictly to the timelike past of a later
point on it, by the negative index variation.

Use the hemisphere of Theorem~\ref{t:one-unique}
on the surface. If all realizing rays were
unique on $P\cap\Sigma$, their parameters would
give a continuous injection of this open set into
the open hemisphere. Indeed the projection back
to positions is continuous, the full hemisphere
is compact and a limit of realizing rays at an
interior point still realizes the length. For
the last assertion use continuity of proper
length on the whole launch set, by the uniform
tail bound in \eqref{e:ideal-approximation}
and continuity up to any fixed late crossing.
The image is open by invariance of domain and
closed relative to the open hemisphere. In fact
at any convergent sequence with timelike limit
the limiting length is positive, so the limiting
position still belongs to $P$. As $P$ meets every
Cauchy surface the image is the whole open
hemisphere. By taking limits every light ray then
has its launch on $\partial P$, contrary to the
hypothesis.

Suppose now the section of the boundary is
nonempty and has just one generator at each
point. It is compact, being closed in the
projection of the null launch set. In this
case it is a $C^1$ surface. Indeed in local
spacelike slices the boundary is a Lipschitz
time graph, differentiable where its generator
is unique, as we verify below.
Its spatial slope is nonzero and the slopes
of all nearby supports converge to it by
compactness. Thus in some spatial direction
in $\Sigma$ the graph height is strictly
increasing at a rate bounded below. Solving
for that coordinate gives a Lipschitz graph
on $\Sigma$, with continuous derivatives by
implicit differentiation at the points of
the section. The unique generators would now
give a continuous injection of this compact
surface into the equatorial two-sphere. Again
the image must be the entire sphere, which is
impossible. The same arguments work on $H_i$
since all the launches and the closure of the
past on this section are in its interior for
large $i$, by Theorem~\ref{t:endpoint-shape}.
In particular the section of the boundary is
then nonempty.

\smallskip\noindent\emph{Graphs near the null boundary.}
Centre coordinates $(t,x)$ at a boundary point,
using a spacelike slice through it as $t=0$.
We may use an orthonormal frame at the point,
with $\partial_t$ future timelike on the chart.
For any prescribed local time with timelike
gradient this takes only a constant rescaling
of time at the point and a choice of spatial
coordinates. For $r\ge0$ small write $t=f_r(x)$
for the nearby graph of $T=r$ in $P$ if $r>0$,
and of $\partial P$ if $r=0$. These graphs exist
on a common small spatial ball and are jointly
continuous by achronality, continuity of $T$ and
its strict decrease in $P$. They are uniformly
Lipschitz in $x$ by the local cones.

Normalize all initial tangents $k$ by
$-\g(k,\partial_t)=1$. The directions to the
endpoint based in a compact part of the chart
form a compact family. Indeed take the bundle
of directions at a common late box and use
geodesic flow back to the neighbourhood, as
in the proof of Theorem~\ref{t:ideal-past}.
Their remaining affine lengths $\ell$ vary
continuously and are bounded above and away
from zero. For continuity use finite geodesic
flow and \eqref{e:ideal-affine}, which gives
uniform convergence of the sum of the affine
lengths after the common box since the entering
speeds there are bounded and bounded away
from zero. At differentiability points in $P$
the realizing tangent gives
\[
         \dd T^2=2\ell\,\g(k,\cdot),\qquad
                         -\partial_t T^2=2\ell .
\]
Thus $T^2$ is locally Lipschitz across the
boundary, and
\begin{equation}\label{e:crease-level}
        c(r'^2-r^2)\le f_r-f_{r'}\le C(r'^2-r^2)
                       \qquad (0\le r\le r').
\end{equation}
Indeed the bounded differential gives the
Lipschitz estimate on each ball in $P$ by local
semiconvexity of $T$ and integration. The estimate
extends over the zero set by continuity. Integrate
the second identity on almost every vertical
line and pass to limits.

Every $f_r$ has lower supports with a uniform
second derivative bound. At a point $p$ on its
graph take a realizing ray, or a generator if
$r=0$, with tangent $k$. Use a short fixed
affine length $\delta$ to $p'=\exp_p(\delta k)$
on it. As support take the local past level
of squared interval from $p'$ through $p$,
using a convex normal neighbourhood. Its height
is smooth with uniformly bounded second derivatives
by the first variation and compactness, since
the time derivative of the signed squared interval
is nonzero with modulus $2\delta$.
The support inequality follows by concatenating
through $p'$, or by achronality at zero. The slope
is
\[
                 p_k=\big(\g(k,\partial_{x_j})\big)_{j=1}^3 .
\]
Consequently $f_r$ is uniformly semiconvex and
its subdifferential is the convex hull of all
these slopes there. In fact the directional
derivative is the maximum pairing with the
slopes, by comparing with the supports at
the two points and using compactness as
the second point tends to the first.
All limiting directions at $r=0$ are generators,
since a timelike continuation in the closed
past would start in $P$. This proves also the
differentiability assertions used above.

\smallskip\noindent\emph{From a crease into the interior.}
At a crease on a late $H_i$ use the frame normal
to $H_i$ at the origin. All the slopes there
are unit vectors and by \eqref{e:endpoint-direction}
they are within $O(\varepsilon_h)$ of each other.
Let $a$ be the element of least norm in their
convex hull. Thus $0<|a|<1$.

For $0<s\le s_0$, $0\le r\le s$ take $x(s,r)$
minimizing
\[
                  f_r(x)+|x|^2/(2s)
\]
on a fixed small closed ball about zero.
It is interior with $|x(s,r)|\lesssim s$ by
the Lipschitz estimate. For small $s_0$ the
function is strictly convex. The minimizer
therefore depends continuously on both variables,
including at $s=r=0$ where we take it to be zero.
Write $p=-x(s,r)/s$, a subgradient of $f_r$ there.
We claim that uniformly
\[
        p=a+o(1),\qquad
          f_r(x(s,r))=-s|a|^2+o(s)
                           \qquad(s\downarrow0).
\]
Indeed every limit of $p$ belongs to the
convex hull at the origin. Using $a$ at zero
and $p$ at the minimizer gives
\[
   -s a\cdot p-O(s^2)\le f_r(x(s,r))
                   \le-s|p|^2+O(s^2)
\]
by semiconvexity and \eqref{e:crease-level}.
Hence $|p|^2\le a\cdot p+O(s)$, proving the claim.

Since the individual slopes tend uniformly
to the unit sphere and $|a|<1$, each such
minimizer requires two slopes a fixed positive
distance apart, decreasing $s_0$ if needed.
They correspond to the asserted pair of
directions. Take the image of this closed
parameter triangle on the graphs, including
the origin. For each $r\le s_0/2$ varying $s$
from $s_0/2$ to $s_0$ covers a common interval
of negative times by the second estimate.
This gives the rectangle. The measure assertion
follows since the projection to $(t,T^2)$ is
Lipschitz.
\end{proof}

The squared time remaining determines both
the generators and their affine lengths. The
linear approximation at a crease is a maximum
of null linear forms.

\begin{proposition}\label{p:crease-reading}
At any $p\in\partial P$ let $\mathcal N_p$ be
the set of initial generator directions normalized
by $-\g(k,n)=1$ for a fixed future unit timelike
vector $n$, and let $\ell(k)$ be the remaining
affine length for this normalization. Then
locally uniformly for tangent vectors $v$ at $p$,
\begin{equation}\label{e:crease-reading}
  \lim_{\epsilon\downarrow0}
    \frac{T^2(\exp_p(\epsilon v))}{\epsilon}
     = D_p(v):=
         \max_{k\in\mathcal N_p} 2\ell(k)\,\g(k,v)_+ .
\end{equation}
For any future null vector $b$ with $-\g(b,n)=1$,
\[
       \lim_{\delta\downarrow0}
         \frac{D_p(b-\delta n)}{2\delta}
          =
          \begin{cases}
              \ell(b)& b\in\mathcal N_p,\\
              0& b\notin\mathcal N_p .
          \end{cases}
\]
\end{proposition}

\begin{proof}
In the preceding graph coordinates take
$\partial_t=n$ at $p$. At differentiability
points approaching $p$ from $P$, all limits
of $\dd T^2$ have the form $2\ell(k)\g(k,\cdot)$
by compactness and continuity of affine length.
Together with zero these differentials give
the upper bound by integration on segments in
normal coordinates, first on almost every
parallel translate and then by continuity.

For the lower bound fix $k$ with $\g(k,v)>0$
and $l<\ell(k)$ positive. Vary the null segment
from $p$ of affine length $l$ by the variation
field $(1-\lambda/l)v(\lambda)$ with $v(\lambda)$
parallel, using the exponential map.
The negative squared speed is
$2\epsilon\g(k,v)/l+O(\epsilon^2)$ uniformly.
The new curve is future timelike with final
point in $\partial P$, so by continuity of distance
its squared length is a lower bound for $T^2$
at its start. Let $l$ tend to $\ell(k)$.
Local Lipschitz continuity gives uniformity
on compact sets of vectors. Finally
$\g(k,b)\le0$ with equality just for $k=b$.
Use compactness of $\mathcal N_p$ in the maximum
and continuity of $\ell$ to get the last formula.
\end{proof}
\contentspart{Localizing the oscillations}
\section{Oscillations in prescribed regions of a closed universe}
\label{s:central-closed}

The entire future history of each observer above
uses only a small part of the Cauchy surface.
We first construct the data on a closed manifold
of arbitrary topology. The case of the three-sphere
will also allow us to put the oscillations inside
a black hole.

\begin{theorem}\label{t:central-closed}
Let $M$ be a closed connected oriented
three-manifold. Fix finitely many disjoint
coordinate balls in $M$ and a speed $0<r_*<1$.
For all sufficiently large finite $q$ there is
a nonempty relatively open set of vacuum data
in $H^q\times H^{q-1}$ on $M$ with the conclusions
of Theorems~\ref{t:central-observers}
and~\ref{t:central-physics} in each ball.
The observers from different balls are causally
unrelated to one another to the future of launch.
The sequences of Theorem~\ref{t:central-record}
may be prescribed independently in the balls.

No point of $M$ admits a nonzero spacetime
Killing germ. The open set contains analytic
data of mean curvature $-1$.
\end{theorem}

Here the set $V$ of launch positions and the
frame in which to prescribe velocities can be
taken separately in each ball. One may also
restrict to the constant mean curvature data.

\subsection{The domain of dependence}

Fix $h$ small enough for the prescribed speed
interval. Take one of the smooth torus data
of Corollary~\ref{c:central-entry-killing}
with $\delta_0=1$. In a coordinate ball containing
the closed initial box it suffices to reproduce
these data to an arbitrarily small fixed error
in a sufficiently high finite order. Indeed the
estimates at entry are open with the stated
margins. All the variables used for the first
launch, including the frame, can be chosen on
this same ball.

In the argument of Section~\ref{s:central-observers}
a past directed causal curve from an observer
must cross each preceding entry section on its way
back to the initial surface. This holds also
in the maximal development. On any finite
branch a lift back through one step stays
inside the comparison by strict retreat and
hence continues to the preceding step. Its
initial point belongs to a fixed compact set
$K_0$ in the ball. Thus a causal curve from
one observer to another in a different ball
would give an initial point in two disjoint
sets.

This argument applies on a complete noncompact
Cauchy surface as well. The initial collar can
have variable width. For instance take a normal
collar of width at most one, with spatial metric
at least half the complete initial metric and
width function of gradient less than $1/4$.
Such a width below a given positive continuous
bound follows by taking a locally finite sum
of sufficiently small positive multiples of
compactly supported cutoffs. The sides in time
are then spacelike and bounded causal speed
prevents escape to spatial infinity. Over a
prescribed compact part one can use the chosen
initial time coordinate instead, taking its
lapse to be one off a larger compact set and
shrinking the collar. In the proof of
Theorem~\ref{t:continuous-end} it suffices to
use $K_0$ in place of the initial surface.
The chart at the limiting event need only miss
$K_0$, since every lifted past interval from
the observers can first meet the surface only
in $K_0$. The compact regions used there are
then intersections of the future of $K_0$ with
the past of compact sets.

\subsection{Prolonging periodic data}

We give the construction with $h$ now fixed.
Write $g_0$ for the metric of the torus datum
and $S_0=K_{\rm g}+g_0/3$ for its trace free
part. Thus
\[
     \Div_{g_0} S_0=0,\qquad
     \Scal_{g_0}=|S_0|^2-\tfrac23,\qquad
                   \inf |S_0|>0.
\]
The last bound follows from the diagonal tensor
and positive conformal factor in
Section~\ref{s:central-entry}.

Embed a thickened two-torus in each of the
prescribed balls, for instance around the
boundary of a solid torus. Open up the last
angle of the data and use the periodic pair
on $\TT^2\times[-D,D]$ there, with $D$ a large
integer multiple of the period. Continue over
a short collar at either end. Extend the
metric smoothly to $M$ and cut the tensor
off to zero on the collars, keeping it trace
free. These extensions can be fixed on the two
ends independently of $D$.

In each transition choose a connected smooth
domain containing the support of the divergence
there, reaching also a small ball where the
tensor is zero. In this small ball one can
arrange that the metric has no conformal Killing
field by an arbitrarily small smooth perturbation
\cite[Theorem~2.1]{BCS}. Thus the kernel of the adjoint of
divergence on trace free tensors on the transition
domain vanishes, by uniqueness for the conformal
Killing equation. Apply \cite[Theorem~1.3 and
Corollary~1.7]{DelayTT} to cancel the divergence
by a smooth trace free correction supported in
the closure of the domain, chosen inside the
transition. The domains and corrections can again
be kept fixed. Write $g,S$ for the resulting
metric and tensor.

To obtain data of mean curvature $-1$ solve
\begin{equation}\label{e:central-global}
 \begin{split}
  -8\Delta_g\phi+\Scal_g\phi+\tfrac23\phi^5
                               -|S|_g^2\phi^{-7}&=0,\\
    \gamma=\phi^4g,\qquad K_{\rm g}&=\phi^{-2}S-\gamma/3 .
 \end{split}
\end{equation}
A large constant is a supersolution uniformly
in $D$. For a positive subsolution take a small
multiple of the positive solution of
$(-8\Delta_g+A)w=|S|_g^2$, $A>1+\|\Scal_g\|_\infty$.
Indeed at $\phi=\delta w\le1$ the left side is
at most $(\delta-\phi^{-7})|S|_g^2-\phi/3$.
Monotone iteration between the barriers gives
a smooth positive solution, adding a sufficiently
large constant to the linear operator at fixed $D$.

On the entire periodic part $v=\phi-1$ satisfies
\[
     (-8\Delta_g+c)v=0,\qquad
     c=\tfrac23\phi(\phi+1)(\phi^2+1)
                 +|S_0|^2\sum_{l=0}^7\phi^{-l}
                     \ge\inf|S_0|^2.
\]
Let $y$ denote the opened angle. For sufficiently
small $\alpha>0$, independent of $D$, the function
$e^{\alpha(y-D)}+e^{-\alpha(y+D)}$ is a supersolution
of this linear equation, since $|\nabla y|,|\Delta_g y|$
are bounded by periodicity. Thus $|v|$ is at most
a fixed multiple of this function.
Interior elliptic
estimates now give convergence to one in every
fixed finite order on any fixed number of
middle periods. The torus data are reproduced
there with the required accuracy.

\subsection{Excluding symmetry on the whole manifold}

Choose $D$ large enough also to reproduce a
point with nonzero determinant $\mathcal D$
in the proof of Corollary~\ref{c:central-entry-killing}.
We pass to analytic data to propagate the test
for the absence of Killing fields over $M$.

Use an analytic realization of $M$ in Euclidean
space and approximate $g,S$ in any fixed high
order by analytic tensors, as described in
Section~\ref{s:closed-space}. Take the trace free
part for the new metric. Subtract the trace free
part of a Lie derivative of that metric to restore
the divergence equation. This is an invertible
elliptic problem for the vector field, since at
$g$ the kernel consists of conformal Killing fields
and is zero. Equation~\eqref{e:central-global}
also has invertible linearization at the solution.
Indeed writing its variation as $\phi v$ and
dividing the result by $\phi^5$ gives
\[
          -8\Delta_\gamma v+
                 \left(\tfrac83+8\phi^{-12}|S|_g^2\right)v .
\]
Consequently the two corrections preserve approximation
by the implicit function theorem. The corrected data
are analytic. For instance pull both equations
back by compositions of small flows of analytic
vector fields spanning each tangent space, obtained
by projecting constant ambient vectors. The inputs
vary analytically in the flow parameters in any
fixed high Sobolev order. So do the solutions
by the same implicit function theorem and uniqueness.
Evaluation at a point gives analyticity in space.

Use the same scalars $I,J$ as in
Section~\ref{s:central-entry}. To make the test
independent of coordinates consider the map from
second jets of $Y$ to the first jet of
\[
            (nI)\lie_Y\gamma-2(YI)K_{\rm g}
\]
and the second jet of
\[
              |\II|^8\big((nI)YJ-(YI)nJ\big).
\]
Here the factor clears the denominator after
one differentiation of $J$ and the resulting
expression is used everywhere. At a point with
$\mathcal D\ne0$ this map is injective by the
symmetric gradient recursion used there. This
property survives the approximation. Use the
Gram determinant of the map, taking covariant jets
and their metric norms, multiplied by $(nI)^2|\II|^2$.
This gives an analytic function nonzero somewhere.
It cannot vanish to infinite order at any point
of the connected manifold $M$. By compactness
some finite jet of this function is nonzero
at every point, with a common order.
This remains true on an open neighbourhood in
the constraint set for sufficiently large finite
$q$, and excludes all local Killing fields as in
Corollary~\ref{c:central-entry-killing}. This
proves Theorem~\ref{t:central-closed}.
\section{Oscillations behind a Schwarzschild horizon}
\label{s:central-hole}

We can retain a complete Schwarzschild exterior
while varying the geometry which produces the
oscillations. The vacuum initial surface will
have one end. The observer starts on the black
hole side of a bifurcation sphere. For constructions
in which a horizon forms by gravitational collapse
see e.g.\ Kehle and Unger \cite{KU}.

\begin{theorem}\label{t:central-hole}
Fix a mass $m>0$, a positive integer $l$ and
$0<r_*<1$. There are smooth complete vacuum
data on $\RR^3$ which agree, from a sphere on
the inner side of the throat all the way to
infinity, with
\begin{equation}\label{e:central-hole}
       g_m=\left(1+\frac{m}{2\rho}\right)^4 g_{\rm Eucl},
               \qquad K_{\rm g}=0 .
\end{equation}
Here $\rho$ is the isotropic radius and the
throat is at $\rho=m/2$. There are $l$ disjoint
balls inside the sphere in each of which the
observer conclusions of
Theorems~\ref{t:central-observers},
\ref{t:central-physics} and~\ref{t:central-record}
hold. The observers in different balls are
causally unrelated after launch. The initial
boxes admit no local spacetime Killing field.

For sufficiently large finite $q$ these
oscillations persist on a relatively open
neighbourhood among complete asymptotically
flat vacuum data in the local
$H^q\times H^{q-1}$ topology.
For all members of this neighbourhood
which keep \eqref{e:central-hole} fixed on the
indicated region, the end has complete future
null infinity. To the future of the slice its
exterior and event horizon are Schwarzschild
of mass $m$. All the observers just constructed
lie in the black hole.
\end{theorem}

We give the proof for $m=2$. A constant change
of units then suffices. First we construct
a regular interior for the time symmetric
Schwarzschild data. To keep the throat, the
interpolation has to be done on the side
$\rho<1$. We obtain a whole neighbourhood of
this part of the bridge by approaching a zero
of the first eigenvalue of the conformal
Laplacian on the three-sphere.

\subsection{Producing a bridge with one end}

Choose a smooth family of metrics $b$ on $S^3$
for which the first eigenvalue $\lambda$ of
$L_b=-8\Delta_b+\Scal_b$ approaches zero from
above with a smooth limiting metric. We impose
two local conditions, preserved all along the
family. The metric is Euclidean on a ball about
a point $o$ and has no conformal Killing fields
on a second ball.

For this choose the two balls small. Start with
a round metric conformally changed to be flat
near $o$, then perturb on the second ball as
in \cite{BCS}, keeping $\lambda>0$. For the
other end of a path keep both balls fixed
and use a metric of negative scalar curvature
outside their doubles. For instance on $SU(2)$
multiply one of the three standard left invariant
lengths by $b_0=3$. In an orthonormal frame the
three cyclic bracket coefficients are
$2b_0,2/b_0,2/b_0$, giving scalar curvature
$8-2b_0^2$.

Test with a function vanishing on the doubled
balls and equal to one outside the quadrupled
balls. Its Dirichlet integral costs only the
order of the radii and the potential integral
is strictly negative in the limit. Thus
$\lambda<0$ at this end. Use convex interpolation
of the metrics up to the first zero.

For $\lambda>0$ take the positive Green function
$G$ with pole at $o$ normalized by $G=1/r+O(1)$,
where $r=|x|$ in the flat ball. Positivity follows
by dividing by the positive first eigenfunction
and using the maximum principle. On a smaller
ball
\[
         G=1/r+C+E(x),\qquad
      C\longrightarrow+\infty,\qquad E(0)=0,\qquad
                 \|E\|_{C^k}\le C_k C
\]
for every fixed $k$. Indeed subtract $1/r$
with a fixed cutoff. Inverting on the complement
of the first eigenfunction is uniformly bounded
by simplicity of the limiting eigenvalue and
elliptic regularity. The projection of $G$
on the positive $L^2$ unit eigenfunction $\psi$
is $32\pi\psi(o)/\lambda$, with $\psi$ converging
smoothly to a strictly positive function.

For $\mu$ close to 2 put $d=\mu/(2C)$. The complete
scalar flat metric $d^2G^4 b$ on $S^3\setminus\{o\}$
in the inverted coordinates $y=d x/r^2$, $\rho=|y|$,
has the form
\[
       \left(1+\frac{\mu}{2\rho}+r E(x)\right)^4 g_{\rm Eucl}.
\]
On $\Omega=\{1/3<\rho<1/2\}$ it converges to
$g_\mu$ in all fixed smooth norms, uniformly in
$\mu$. Its interior still contains the ball with
no conformal Killing fields.

\subsection{Matching across an inner annulus}

We use the local scalar curvature deformation
of Corvino \cite{Corvino} in the projected form
of Delay \cite[Propositions~2.2, 2.3 and 2.5]{DelayR}.
We give the obstruction calculation on our
fixed annulus.

The kernel of the formal adjoint of
$D\Scal_{g_2}$ there is spanned by
\[
                         N=\frac{\rho-1}{\rho+1}.
\]
In fact the equation is
$\nabla^2 F=F\Ric$ by the trace. Write the metric
as $\dd s^2+R(s)^2\dd\omega^2$ with $s$ increasing
outwards. Then $R'=N$ and $R''=2/R^2$.
The mixed equation gives $F=a(s)+R(s)b(\omega)$
with $b$ of mean zero. Taking the nonconstant
part of the $ss$ equation gives $3R''b=0$, so
$F$ is radial. The sphere equation now gives
$R'F'=R''F$. This proves the assertion, since
$R'$ itself solves the equation.

Take a smooth radial cutoff $\chi$ which is one
at the inner end of $\Omega$ and zero at its
outer end, constant near both ends. Write $g'$
for the inverted metric and put
$g_\chi=\chi g'+(1-\chi)g_2$.
By the projected deformation we can add a smooth
tensor $h'$ extending by zero across both boundaries
so that
\[
             \Scal_{g_\chi+h'}\in\RR\, w^2N ,
\]
where $w$ is the positive interior weight
denoted by $\psi$ in \cite{DelayR}. Indeed both
input scalar curvatures are zero, and the projection
is off the fixed kernel just calculated. In
the notation of that paper take $g=g_2$,
$\overline g=g'$, cutoff $1-\chi$ and
$\Omega_i=\{\rho>\rho_i\}$ for
$(\rho_1,\rho_2,\rho_3)=(1/2,1/3,1/4)$.
The correction is continuous in the inputs,
with
\[
              \|h'\|_{C^2}\le C_0\big(|\mu-2|+C^{-1}\big).
\]
These properties follow from the inverse function
theorem in the cited propositions. The residual
of the interpolation is supported away from the
boundaries where all weights are regular, and
has this bound in any fixed high norm.

Pair the corrected scalar curvature with $N$
in the volume measure of $g_2$. The linear term
from $h'$ vanishes by integration by parts.
As $\partial_\mu g_\mu|_{\mu=2}=(1-N)g_2$,
the linear coefficient of $\mu-2$ is
\[
 \begin{aligned}
 \int_\Omega N D\Scal_{g_2}[\chi(1-N)g_2]\,\dd V_{g_2}
       &=-2\int_\Omega N\Delta_{g_2}(\chi(1-N))\,\dd V_{g_2}\\
       &=2\int_{\rho=1/3}\partial_{\nu}N\,\dd A_{g_2}
        =-16\pi ,
 \end{aligned}
\]
using the outward normal of the annulus. Thus
the pairing is
$-16\pi(\mu-2)+O((\mu-2)^2+C^{-1})$.
For large $C$ it vanishes at some $\mu$ near 2.
Since $\int_\Omega w^2N^2\,\dd V_{g_2}>0$, this
gives a scalar flat metric on $\RR^3$ exactly
equal to $g_2$ on $\rho\ge1/2$.

\subsection{Inserting the oscillating region}

With second fundamental form zero these data
have no nontrivial Killing initial data on the
open ball bounded by $\rho=3/4$. For time symmetric
data the equations separate into the Killing
equation for a vector field and the preceding
static equation for a function \cite{KID,CIP}.
The vector field vanishes since there is no
conformal Killing field on the second small ball.
The static function is constant on each sphere
$1/2<\rho<3/4$ by the same mixed equation as
before. It is harmonic throughout, hence constant
inside each such sphere. The nonzero Ricci tensor
on the annulus forces the constant to be zero.

Take now the analytic data on $S^3$ from
Theorem~\ref{t:central-closed} with $l$ balls,
leaving space for one further small ball.
There are no nontrivial Killing initial data
on this last ball either. Apply the local
vacuum gluing theorem \cite[Theorem~1.1]{CIP}
to these two open balls in the disjoint union.
Outside them the data are preserved exactly.
The connected sum is still $\RR^3$. This gives
the prescribed $l$ regions, retaining
\eqref{e:central-hole} for $\rho\ge3/4$.
The argument of Section~\ref{s:central-closed}
gives the assertion for local Sobolev perturbations
by restriction to the compact initial boxes,
including absence of Killing germs there.

\subsection{The event horizon}

Suppose the given Schwarzschild part is retained.
In Kruskal coordinates $T,X$ put
$U=T-X$, $V=T+X$ with $UV=(1-R/(2m))e^{R/(2m)}$,
where $R$ is the area radius. The original
Schwarzschild piece on $T=0$ contains $X>-a$
for some $a>0$, with $X=0$ at the throat. The
maximal development contains the region
\[
           X-|T|>-a,\qquad UV<1 .
\]
Indeed take also $X+|T|<j$ and attach each such
finite region to the initial collar as in
Section~\ref{s:central-closed}, on both sides.
One can decrease $a$ slightly first for a margin.
Both null coordinates are nondecreasing to
the future, so every causal path going back
from $T\ge0$ to the initial time stays in a
compact part of this region. The bound $UV<1$
is preserved on the way back, since in the
future interior both coordinates are positive.
The same holds for $T\le0$ with time reversed.
This proves the Cauchy property needed for the
embedding. The embeddings agree on overlaps
by uniqueness. In particular the future portion
of the right exterior $U<0<V$ can be reached
from the initial surface only from $X>0$.

Adjoin the usual Schwarzschild future null
infinity to this end. In retarded time $u$
and $z=1/R$ the conformal metric is
\[
        z^2\g=-z^2(1-2mz)\dd u^2+2\dd u\,\dd z+\dd\omega^2 .
\]
Thus $z=0$ has complete generators with affine
parameter $u\in\RR$.

The adjunction is Hausdorff. Indeed for a compact
set $K$ in the development, the intersection
of its causal past with the Cauchy surface is
compact. At points of $K$ in the right exterior
with $T\ge0$ the coordinate $V$ is therefore
bounded, since the past radial null curve with
$V$ fixed reaches $X=V$ on the surface. Approach
to any point of future null infinity requires
$V\to\infty$ and eventually $T>0$.

Every point of the right exterior can signal
to this infinity. Conversely a causal curve
approaching it eventually enters that exterior
and can be followed back to $T=0$ entirely
within it. Hence the causal past of this
infinity on and to the future of the initial
surface is exactly the corresponding right
exterior. Its boundary there is $U=0$, $V\ge0$.
Indeed for a sequence of visible events converging
in the development, $V$ is bounded by the compactness
argument just given and $-V\le U\le0$. All
possible limits are thus in the known Kruskal
region. This identifies the whole future horizon
and places the oscillating observers on its
inner side, proving Theorem~\ref{t:central-hole}.

\readingpart{Generic oscillations at finite regularity}
\contentspart{Ordinary transitions on a large set of positions}
\section{Preparing almost the whole torus}\label{s:seed}

The first transition needs a nonzero commutator. To observe the
statistics of subsequent transitions we will also need a varying
Kasner parameter. There is a useful freedom in arranging both
requirements. We can make the variation small enough to prescribe many
initial eras, yet large compared with the eventual error in the
parameter. The commutator and the derivative of the parameter can
then be used on a set of volume close to that of the entire torus.

\subsection{A family on a regular slice}

Use coordinates $\xi\in(\mathbb R/2\pi\mathbb Z)^3$. Put
$\varphi=(1+\sqrt5)/2$ and let $K^0=K(p_0,\varphi)$ have trace $-1$.
Let $A_i$ be diagonal, with entries $0,1,-1$ starting at position $i$
and proceeding cyclically. Let $J_{12}=J_{21}=1$ be the only nonzero
entries of $J$. For $R$ large and $0<\lambda\ll1$ set
\begin{equation}\label{e:free-seed}
 S=S^0+\lambda\left(\sum_{i=1}^3 A_i\sin\xi_i+J\sin\xi_3\right),
 \qquad S^0=K^0+\tfrac13 I .
\end{equation}
This tensor is trace free and divergence free for the flat metric.
Solve
\begin{equation}\label{e:seed}
 -8R^{-2}\Delta\phi+\tfrac23\phi^5-|S|^2\phi^{-7}=0,\qquad
 \gamma=R^2\phi^4 I,\qquad
 \gamma^{-1}K_{\rm g}=-\tfrac13 I+\phi^{-6} S .
\end{equation}
The conformal curvature and divergence formulas give both vacuum
constraints and mean curvature $-1$. Constant barriers give a positive
solution, unique by monotonicity. In fact for all integers $j\ge0$,
\begin{equation}\label{e:seed-est}
 \|\phi-1\|_{C^j}\le C^{j+1}j!\lambda,\qquad
 \big\|\phi-(3|S|^2/2)^{1/12}\big\|_{C^j}
            \le C^{j+1}j!\lambda R^{-2}.
\end{equation}
For the first estimate translate \eqref{e:free-seed} by a small complex
vector, complexifying $|S|^2$ bilinearly. The linearization at the
constant solution has a strictly positive constant term. Its inverse
on continuous functions is uniformly bounded by the maximum principle.
Solve by contraction in a fixed small ball and use uniqueness for real
translations. The second estimate follows by inserting the algebraic
root in the equation and applying the same inverse to the difference,
absorbing a multiplier of size $O(\lambda)$. Cauchy's inequality on a
smaller polydisc proves both bounds.

Start with unit lapse and the ordered spatial eigenframe near the
coordinate directions. Write $u_{\rm in}$ for the ratio of the third
eigenvalue to the second. For three nonzero real constants $c_i$,
\begin{equation}\label{e:seed-slope}
 \begin{aligned}
 u_{\rm in}
    &=\varphi+\lambda F(\xi)+O(\lambda^2+\lambda R^{-2}),
        & F(\xi)&=\sum_i c_i\sin\xi_i,\\
 R B_{11}
    &=\lambda\,\frac{\cos\xi_3}{S^0_{11}-S^0_{22}}
                 +O(\lambda^2+\lambda R^{-2}).
 \end{aligned}
\end{equation}
The errors hold in every fixed $C^j$. On the two dimensional space of
traceless diagonal matrices the algebraic root in \eqref{e:seed-est}
projects radially onto a circle. None of the $A_i$ is radial at $S^0$,
and $u$ is a coordinate on the circle there. The perturbation by $J$
changes the eigenvectors to first order and has zero first variation
of the eigenvalues. Differentiating the second eigenvector in the third
direction gives the second line of \eqref{e:seed-slope}. Derivatives of
the common conformal factor drop out of this component of the bracket.

\subsection{A finite obstruction to local symmetry}

\begin{proposition}\label{p:seed-killing}
For $R$ sufficiently large and $\lambda>0$ sufficiently small, there
is a neighbourhood of \eqref{e:seed} in the vacuum constraint set with
no spacetime Killing germ at any point of the initial slice. The
Sobolev order needed here can be chosen independently of $R,\lambda$.
\end{proposition}

\begin{proof}
We use only finitely many derivatives of the Killing equations at one
point. Write a putative Killing field as $f n+Y$ on the slice, using
the unit normal $n$ and coordinate components for $Y$. Put
$I_0=\Re\tr\cW^2$ and $J_0=\Re\SI$. In a Kasner
solution the former changes along the normal, whereas the
latter is constant. On our initial slice we have
\[
 \begin{aligned}
 I_0&\ge c,\qquad n I_0=4 I_0+O(R^{-1}),\qquad
                    \partial_\xi I_0=O(\lambda),\\
 J_0&=\mathcal R(\varphi)+
      \lambda\mathcal R'(\varphi)F+O(\lambda^2+\lambda/R),
             \qquad n J_0=O(R^{-1}),
 \end{aligned}
\]
where $\mathcal R(u)=27u^2(1+u)^2/(4(1+u+u^2)^3)$ by
the incoming limit of \eqref{e:ratio}. In particular
$\mathcal R'(\varphi)\ne0$. These estimates hold with
fixed numbers of coordinate derivatives. Indeed the
algebraic root in \eqref{e:seed-est} gives a Kasner
velocity at each point. In Gauss and Codazzi the errors
from brackets and spatial derivatives are $O(\lambda/R)$.
The normal derivative of $N^2\cW$ has at least one
bracket or spatial derivative by \eqref{e:sym}, and
$nN=-1$ initially.

Invariance of the two scalars and the metric gives
\begin{equation}\label{e:seed-kid}
 f=-Y I_0/(n I_0),\qquad Y J_0=-f\,n J_0,\qquad
        \mathcal L_Y(\phi^4 I)=-2f K_{\rm g}/R^2 .
\end{equation}
The first and last equations express the Euclidean symmetric
gradient of $Y$ as a matrix linear in $Y$ with coefficients
$O(\lambda)$. Differentiating and taking the usual two sums
and one difference of the three permutations expresses
$\partial_\xi^2 Y$ in terms of $(Y,\partial_\xi Y)$ with
the same bound on the coefficients.

Normalize $|Y|+|\partial_\xi Y|=1$ at the point. If this is zero
the field and its full first derivative vanish by \eqref{e:seed-kid}
and the Killing equation. The preceding recursion gives
$\partial_\xi^jY=O_j(\lambda)$ for $2\le j\le4$ and
$\partial_\xi^j f=O_j(\lambda)$ through order four at the
point. Hence the four-jet of $YJ_0$ is $O(\lambda/R)$.

If the claimed obstruction failed for arbitrarily large $R$ and
arbitrarily small $\lambda$, pass to a limit of the normalized jets
as $R\to\infty,\ \lambda\to0$, at points tending to $\xi_*$. The
limit of $Y$ through order four is the jet of
$Z=b+\Omega(\xi-\xi_*)$ with $\Omega$ skew. Dividing the
estimate on $YJ_0$ by $\lambda\mathcal R'(\varphi)$ gives
$j^4_{\xi_*}(ZF)=0$. For $i\ne j$, the derivatives
$\partial_i\partial_j^a$, $a=2,3$, give
$\Omega_{ji}c_j\partial_j^a\cos\xi_j=0$. Hence $\Omega=0$.
The first and second pure derivatives now give $b=0$, a contradiction.

These are finite linear tests on $(Y,\partial_\xi Y)$ after the
recursion. Their joint kernel is trivial uniformly over the compact
slice for each chosen pair $(R,\lambda)$. The same tests apply to
general data, with $\gamma/R^2$ in place of $\phi^4 I$.
All coefficients depend continuously on finite jets
of the initial data, with normal derivatives eliminated by the vacuum
equations. This proves the open assertion.
\end{proof}

\subsection{Scales on the torus}\label{s:seed-scales}

In the sequel $\delta=10^{-6}$, $g_0=\varphi^{-1}$, and
$\zeta>0$ is a sufficiently small fixed number. Let
$0<\iota_*<\delta g_0$ be fixed. Choose $Q_0$ large and
set
\begin{equation}\label{e:torus-scales}
 a_0=20Q_0^{1-\zeta},\quad d_*=\delta g_0 a_0,\quad
 R=\lambda e^{a_0+3d_*},\quad \lambda=e^{-\iota_* a_0},\quad
 \sigma=e^{-Q_0^{2\zeta}} .
\end{equation}
On the part where $|\cos\xi_1|,|\cos\xi_3|\ge2\sigma$, take initial
optical balls of radius $e^{a_0}$, normalizing the positive eigenvalue
to one and the frame to the identity at the centre by constant
changes of units and coordinates. In $\xi$ their radii are comparable
to $e^{a_0}/R\ll\sigma$. A maximal separated family covers this set
with bounded overlap, also after enlarging the radii by any fixed
factor. On the enlarged balls we have
\begin{equation}\label{e:torus-entry}
   c\sigma e^{-a_0-3d_*}\le |B_{11}|\le C e^{-a_0-3d_*},
       \qquad |\partial_{\xi_1}u_{\rm in}|\ge c\lambda\sigma .
\end{equation}
The excluded volume fraction is $O(\sigma)$. The use of a single
angle on all these balls will matter. Their number grows exponentially
in $a_0$, whereas the probability of exceptional digit strings need
only decay exponentially in a small power of $a_0$. The freedom in
$\iota_*$ lets us compare angles in a congruence of geodesics
in Section~\ref{s:congruence}.

\subsection{Reserving a region for spatial returns}\label{s:reserve}

There is a second way of finding transitions. On a narrow
region of the same initial surface we shall follow a spatial
curve from the incoming side of a pulse to its outgoing side.
A return along such curves changes by one the number of
transitions still to come. The geometry there may differ by
order one from \eqref{e:seed}. What makes it possible to use
both constructions is that the constraint correction reaching
the sampling balls can be made exponentially small in their
distance from this region.

Here are the precise conventions for combining the results.
Write $d_{\rm f}$ for \eqref{e:seed}. In
Section~\ref{s:strips} we construct a second analytic CMC
datum $d_{\rm c}$, with no Killing germs, on the same torus.
Use the coordinate components of the two tensors, divided
by $R^2$. On $|\cos\xi_1|\ge\sigma/2$ we have, for every
fixed finite order $l$ required in the initial estimates,
\begin{equation}\label{e:reserve}
 \|R^{-2}(d_{\rm c}-d_{\rm f})\|_{C^l}\le e^{-R^{1/2}},
 \qquad
 C^{-1}\le R^{-3}\sqrt{\det\gamma_{\rm c}}\le C
                    \quad\text{on all of }\TT^3 .
\end{equation}
On the indicated part of the torus the normalized tensors
also satisfy
$\|\partial_\xi^j(R^{-2}d_{\rm c})\|_\infty
 \le C^{j+1}(j!)^3$ for all $j$, uniformly in $R$.
All strict finite order estimates persist on a relative
neighbourhood, choosing $q$ sufficiently large. When using
$d_{\rm c}$ we take constraint coordinates about this seed.
The \emph{comparison} data for the first sampling balls,
including the extension of their angle across the torus,
will always be $d_{\rm f}$. Their initial error allowance
$e^{-Q_0}$ is much larger than the first error in
\eqref{e:reserve}. We can use the ordered eigenframe near
the sampling balls and extend it globally. Indeed relative
to orthonormalized coordinate vectors the rotation there
is close to the identity, so one can cut off its logarithm.
This also fixes the convention for prescribed velocities.

The results up to Section~\ref{s:strips} apply with either
choice of seed. We use $d_{\rm c}$ for the joint conclusions.
\section{One long Kasner interval}\label{s:window}

At a given position the leading twist may start a curvature
transition, or it may be too small to do so in the time available.
In either case the optical metric can enlarge the region we control.
The following local assertion measures the enlargement and, separately,
the improvement of a finite order remainder. The distinction matters
near a flat Kasner solution. There the weakest optical contraction
can be too slow for any fixed number of derivatives to compensate
directly for the growth of the twist.

\subsection{Two spatial scales}

Fix a large number $\MM\ge1$. It specifies the gain required for
the finite order remainder. The physical order $m$ can be any
sufficiently large fixed integer depending on $\MM$. A smooth
comparison field will have order $J$, allowed to increase. For an
array $f$ let $|f|_{E,j}$ denote the pointwise sum of norms through
order $j$ in a frame $E$, and $\|f\|_{E,j}$ the corresponding square
sum in $L^2$. An extra subscript $\av$ uses the average, on the
indicated region, in place of the integral. Coordinate derivatives
give the usual $H^j$ norms.

An incoming chart is a ball of radius $20e^a$ carrying physical
vacuum fields $(W,D)$ and auxiliary fields $(w,X)$, with $X$ a
frame. Use the same component names for $w$ as for $W$ when
specifying conditions on the auxiliary fields. Its $k$ is diagonal,
of signs $+,-,-$, with absolute values at least $1/4$. At the centre
$k_1=1$, $u=k_3/k_2>1$, $u\ne2$, and $X=I$. Put
\begin{equation}\label{e:scales}
 \begin{gathered}
 g=1/u,\quad V=V(u),\quad \delta=10^{-6},\quad d=\delta ga,\quad
 n_0=\lfloor Q/(2a)\rfloor,\\
 J\ge 10^3 Q/a+10,\qquad
        Q/a\ge P_*(V),\qquad a\ge P_*(J+V).
 \end{gathered}
\end{equation}
Here and in the estimates leading to the next chart we require
only finitely many fixed polynomial lower bounds $P_*$. They are
chosen after $m,\MM$. A polynomial in an estimate, written $P$,
may increase from line to line. Thus costs $\exp P(J+V)$ can be
absorbed by $\exp(c g^l a)$, and $CVa/n_0$ can be taken less than
$c g^l a$ for any of the fixed $c>0,l,C$ used below. We give the
simultaneous choice of the scales in Section~\ref{s:sampling}.

Denote the off-diagonal part by the subscript $\mathrm o$.
Require $|X-I|\le1/4$, $|w|\le 10 V$ and
\begin{equation}\label{e:entry}
 \begin{aligned}
 \max_i |B_{ii}|&\le 2e^{-a-d},\qquad
                   |B_{\rm o}|+|s|\le 10e^{-a},\\
 \|\partial^j(w,X)\|_{2,\av}
      &\le C_J e^{-\min(ja,Q)}\qquad(1\le j\le J+2),\\
 \|(W-w,DX^{-1}-I)\|_{H^m_{\av}}&\le C_J e^{-Q}.
 \end{aligned}
\end{equation}
One may take $C_J=\exp[(10+J+V)^{10}]$. Fixed changes of the
numerical factors in the size bounds do not matter. We also use
the assertion with half the chart radius. No equations are imposed
on the auxiliary data. In particular these may stay fixed as the
physical data vary.

Let $f=B_{11}(0)$ be the auxiliary twist at the centre and set
$T=\frac12\log(4/|f|)$, with $T=\infty$ for $f=0$. Take either
applicable row in the following table. All times are measured
from the incoming slice in the current normalized time $\tau$.
\begin{equation}\label{e:choice}
 \begin{array}{c|c|c|c|c}
       &\text{condition}&\Xi&\eta&H\\ \hline
 \text{wait}&T\ge a/2+2d&gd&\Xi/1000&d\\
 \text{transition}&T\le a/2+5d/2&ga&50d&T+a/2+4d
 \end{array}
 \qquad L=e^{a-\eta}.
\end{equation}
For a wait require also $\sup_{|x|\le2L}|B_{11}|\le e^{-a-4d}$.
Use $W_*=(K(1,u),0,0)$ and $\Gamma(\tau)=g\tau$ in a wait.
For a transition use \eqref{e:pulse} with the sign of $f$, and
\[
 \Gamma(\tau)=g\min(\tau,T)+g'(\tau-T)_+,\qquad
                 g'=\min(g,(u-1)^2/u).
\]
In either case $\Gamma(H)\ge0.49\Xi$. Write $(\lambda_*,v)$ for
$(1,u)$ or $(1-g,F(u))$, respectively.

\begin{proposition}[Local evolution]\label{p:window}
Under \eqref{e:scales}--\eqref{e:choice}, the vacuum solution exists
through $H$ on the ball $|x|\le 1.85 L$ in the original labels with a
strict causal margin inside the initial $2L$ ball. Throughout,
with $l=\lceil m/2\rceil+2$,
\begin{equation}\label{e:physical-window}
 \begin{gathered}
 |W-W_*|\le e^{-\eta/3},\qquad
 |D^i W|\le e^{-i(a-3\eta+\Gamma/3)}
                \quad(1\le i\le l),\\
 \|D(\tau)\|_{\op}\le C e^{-\Gamma(\tau)} .
 \end{gathered}
\end{equation}
At a fixed label, write $p_x,u_x$ for the actual incoming positive
velocity and ratio of negative eigenvalues. The actual outgoing
pair is
\begin{equation}\label{e:point-law}
 \begin{cases}
 (p_x,u_x)+O(e^{-2a+20\eta})&\text{in a wait},\\
 (p_x(1-1/u_x),F(u_x))+O(e^{-2a+20\eta})
                                      &\text{in a transition}.
 \end{cases}
\end{equation}

For the next chart put
\begin{equation}\label{e:next-scale}
 \theta=\delta/10,\qquad Q_+=Q+\MM\Xi,\qquad
 1<a_+\le a+\theta\Xi,\qquad Ja_+\ge Q_+ .
\end{equation}
Allow a new order $J_+$ with $a\ge P_*(J+J_++V+V(v))$.
Except on a set of coordinate volume at most $Ce^{-c\Xi}L^3$
in $|x|\le L$, one can centre an outgoing optical chart of
radius $20e^{a_+}$ at each point. It satisfies \eqref{e:entry} with
the new scales, with $e^{-c\Xi}$ in place of $C_{J_+}$.
Throughout this chart the variations of $k,X$ from their central
values are $\le e^{-c\Xi}$. The new unit and central ratio are
$(\lambda_*,v)+O(e^{-\eta/4})$. The chart is a local
diffeomorphism into the final slice and its image lies in the
region of existence.
\end{proposition}

The error of order $e^{-2a+20\eta}$ compares velocities at the
\emph{same} label. By itself it is too large for estimating the
derivative of a limiting angle in the original coordinates.
We will also need the auxiliary solution inside the interval,
where it obeys the vacuum equations to much higher accuracy.

\subsection{Strategy of the estimate}

If $k$ is frozen at $K(1,u)$, differentiation in the third optical
direction earns only $g$ in exponential rate. The ratio between
the size of the reaction matrix and this gain can be of order
$u^2$. We use two facts. The part of the reaction that travels at
any one wave speed along the third direction is dissipative in a
suitable inner product. The terms coupling different speeds can be
cancelled with a correction of one lower order. This controls high
frequencies at a fixed derivative order. A change of spatial labels
allows the same argument for the discrepancy of two frames.

The low frequencies are incorporated continuously into the
auxiliary fields. Their differentiated equations can use an order
larger than $u^2$, even though the physical fields cannot. At the
end of the interval a new choice of chart recovers a derivative
of the frame from its bracket. We give the argument in detail as
all three operations will be repeated without an upper bound on
$u$ or on the number of repetitions.
\section{Separating the finite order part}\label{s:split}

\subsection{A second frame and a shift}

Work first on a ball in a closed three-manifold with fixed positive
volume $\mu$. Only the auxiliary data are extended to this manifold.
For a frame $E$ use the conventions
\[
 [E_i,E_j]=\epsilon_{ijl}\cR(E)_{la}E_a,\qquad
       (\curl_E P)_{ia}=\epsilon_{ijk}E_j P_{ka}.
\]
Here $\cR(E)$ denotes the bracket matrix, with its argument
distinguishing it from spatial curvature. Write
\begin{equation}\label{e:split}
 \begin{gathered}
 W=w+H_0,\quad D=M X,\quad M=I+Z,\quad
 Y=2y^a X_a,\quad \cD=\partial_\tau-Y,\\
 U=(H_0,Z,P,y),\qquad C=\cR(X),\qquad L_1=XP,\qquad
 \mathfrak b_i=\Div_\mu X_i .
 \end{gathered}
\end{equation}
Here $P$ is a matrix with three columns and $y$ is a three-vector.
Both are initially zero. In these coordinates the physical equations
are
\begin{equation}\label{e:shift}
 \cD W=\cA_W(D)W+\cQ(W,W),\qquad
 [\cD,D_i]=-\cG(W)_{ij}D_j,\qquad \cR(D)=\cC(W),
\end{equation}
where $\cG(W)$ uses the $k$ component. Pulling back by the flow
of $-Y$ restores the normal labels. In particular the bracket
identity in \eqref{e:shift} holds by vacuum uniqueness.

Let $\cS$ be a spatial averaging operator defined below, with the
same action on each component. Take $\rho=100(1+u)$ and a large
polynomial $\nu=\nu(u)$. On a Kasner interval use
\begin{equation}\label{e:aux-eq}
 \begin{aligned}
 w'&=\cA_W(X)w+\cQ(w,w)+\nu\cS H_0,\\
 X'&=A_0 X,\qquad
 A_0=-\cG(w)-2\curl_X P+\nu\cS Z,\\
 P'&=2(C-\cC(w))-\rho P-\nu\cS P,\\
 \cD y^a&=-2D_i Z_i{}^a-\rho y^a-\nu\cS y^a .
 \end{aligned}
\end{equation}
The first three equations hold on the closed manifold. The last
one and the physical equations are used only in the shrinking
ball. The term in $\curl_X P$ controls the rotational part of
the frame error. The shift supplies its longitudinal equation.
To see the effect, put $\cY_{ia}=2y^b\epsilon_{bil}C_{la}$.
The bracket of $MX$ gives
\begin{equation}\label{e:cof}
 \cC(W)M=(\cof M) C+\curl_D Z .
\end{equation}
In particular $C-\cC(w)$ equals
$\cC(H_0)+\cC(W)Z+(I-\cof M)C-\curl_D Z$.
Subtracting the equations gives
\begin{equation}\label{e:diff}
 \begin{aligned}
 \cD H_0={}&\cA_W(D)H_0+\cQ(W,W)-\cQ(w,w)\\
           &+(Y+\cA_W(ZX))w-\nu\cS H_0,\\
 \cD Z={}&-\cG(W)M+M\cG(w)+2M\curl_X P
                       -\nu M\cS Z+M\cY-2D y,\\
 \cD P={}&-2\curl_D Z+2\cC(H_0)+2\cC(W)Z
            +2(I-\cof M) C\\
         &-Y P-\rho P-\nu\cS P .
 \end{aligned}
\end{equation}
In the $Z$ equation replace $M\curl_X P$ by $\curl_D P$ plus
terms bilinear in $Z,L_1$. This uses an independently controlled
derivative of the auxiliary field.

For $K=K(1,u)$ write $G=\cG(K)$. Near $(K,0,0)$ the resulting
form is
\begin{equation}\label{e:two-speed}
       \cD U=\cA(D)U+\cB U-\nu\cS U+f_0 .
\end{equation}
The first component uses $\cA_W,\cL_K$. The additional blocks,
with cross products acting on columns, are
\begin{equation}\label{e:added}
 \begin{aligned}
 \cA(\xi)U|_{\rm add}
      &=2(\xi\times P-\xi y,-\xi\times Z,-\xi^t Z),\\
 \cB U|_{\rm add}
      &=(ZG-GZ-\cG(H_0),2\cC(H_0)-\rho P,-\rho y).
 \end{aligned}
\end{equation}
The added principal matrices are symmetric. In $f_0$ there are
only products of the following types, with constant contractions
and a possible factor $\nu$,
\begin{equation}\label{e:products}
 (w-K)U,\quad (Xw)U,\quad CU,\quad L_1 U,\quad
            UU,\quad CUU,\quad Z\cS Z .
\end{equation}
We identify $K$ with $(K,0,0)$ here. The different speeds of
the two symmetric systems will keep the large coupling in $\cB$
out of the propagating diagonal blocks.

\subsection{Averages using only the auxiliary frame}\label{s:average}

For a short length $b_0>0$ let
\[
 T_i f(x)=\int\varphi_0(t)f(\exp(tb_0 X_i)x)\,\dd t,\qquad
 S=T_3 T_2 T_1 T_1 T_2 T_3 .
\]
Here $\varphi_0$ is proportional to $\exp[-1/(1-t^2)]$ on
$(-1,1)$, zero outside, of integral one. Write
$B(\tau)=\{|x|<R(\tau)\}$, $R'=-v_0$, and $b=R(\tau)-|x|$.
Take a smooth $\chi$ equal to zero for $b\le3$, one for $b\ge4$,
between zero and one, with bounded first derivative. Use
\begin{equation}\label{e:average}
                    \cS f=S(\chi S f).
\end{equation}
The inner operation is needed only on the support of $\chi$.
Use zero extension after multiplication. We take $R>20$ and
$\|X\|_{\op}\le B_0$ on the ball and a collar of width one,
$b_0 B_0<10^{-3}$. We also require $b_0\|C\|_\infty$ small.
The following facts explain this choice of averaging.

\begin{lemma}\label{l:flows}
Suppose $|C|_{X,m}+|\mathfrak b|\le\ep\le 1/10$ and
$|U|_{X,l}\le\ep$ where it is defined.
In the interior, using a region enlarged by one on the right,
\begin{equation}\label{e:comm-S}
 \begin{aligned}
 \|S U\|_{X,m}&\le C_m\|U\|_{X,m},&
 \|(S-I)U\|_{X,m-1}&\le C_m b_0\|U\|_{X,m},\\
 \|D_I S U-S D_I U\|_2&\le C_m\ep\|U\|_{X,m}
                                     &&(|I|\le m).
 \end{aligned}
\end{equation}
The same commutator bound holds with $S^2$.
The $D$ and $X$ norms of $U$ through $m$ are uniformly equivalent.
On the strip $0<b<6$ the $D$ norm through $m$ of $\cS U$ is at
most $P(b_0^{-1},B_0)$ times that of $U$ on $0<b<7$.
Multiplication by the cutoff in \eqref{e:average} costs only a
first derivative of $\chi$ even in the estimates below at growing
order.
\end{lemma}

\begin{proof}
The coefficients of a vector pushed along an $X_i$ flow, in the
frame at its endpoint, solve the linear equation with coefficients
$-[X_i,X_j]$ in that frame. Thus the velocities from the last
three distinct parameters, divided by $b_0$, form, up to order,
a matrix within $O(b_0\|C\|_\infty)$ of the identity. We can
exchange differentiation of the function at the endpoint for
differentiation in the parameters. This argument is local along
the flow and uses no injectivity radius. Volume changes along any
of the short flows are $1+O(b_0\|\mathfrak b\|_\infty)$.

Commuting an $X$ word of length $j$ through one translation by
integration uses $[X_I,X_i]$, of order at most $j$, with up to
$j-1$ derivatives on $C$. This proves the first two estimates
by the integral formula for a flow difference, and gives a
commutator of size $C_m b_0\ep$ for $X$ words. The same argument
works in supremum norm. Expanding $D=(I+Z)X$, every difference
of words has a factor $Z$ or a derivative of it. The total order
is at most $m$, so at most one factor needs more than $l$
derivatives. Put that factor in $L^2$ and the others in the
supremum norm. This proves the equivalence and the stated
commutator, including when the high derivative falls on $Z$.

Near the cutoff move all derivatives on the outer average to
the flow coefficients and kernel by integration in the parameters.
At order $j$ this uses at most $j$ derivatives of $C$, by
differentiating the linear equation for pushed vectors.
The inner average needs only the change of volume. This proves
the strip estimate, using also the low order supremum version
for products with $Z$. For the growing orders we will keep
one derivative on the input to the outer average, as detailed
in Lemma~\ref{l:high-S}.
\end{proof}
\section{Dissipation at fixed order}\label{s:damping}

We prove the estimate which permits unbounded era lengths.
In this section $\mu$ is fixed and unnormalized. A polynomial
cost can depend on the chosen $m,\MM$.

\begin{proposition}\label{p:damping}
For $m$ sufficiently large there are choices of $\nu,b_0^{-1},v_0$
bounded by polynomials in $u+B_0$, and an inverse polynomial
$\ep>0$, with the following property. On an interval where
\begin{equation}\label{e:damping-small}
 \sup\left(|w-K|_{X,m+1}+|C|_{X,m}+|L_1|_{X,m}
             +|\mathfrak b|+|U|_{X,l}\right)\le\ep
\end{equation}
on the respective domains, we have
\begin{equation}\label{e:damp}
 \|U(\tau)\|_{D,m,B(\tau)}^2
   \le P(u+B_0)e^{-40\MM g(\tau-s)}
                     \|U(s)\|_{D,m,B(s)}^2\qquad(\tau\ge s).
\end{equation}
For the model \eqref{e:pulse}, replacing $K,0$ by $W_*,\cC(W_*)$
in the first two differences, one may use a growth rate
$P(u+B_0)$ in place of the negative rate.
\end{proposition}

\subsection{The speed spaces}

The symmetric symbol $\cA(n)$ for $|n|=1$ has speeds
$0,\pm1,\pm2$. In the added system this follows from
$|n\times Z|^2+|n^t Z|^2=|Z|^2$. In each system the map from the
first block into the other components, divided by the nonzero
speed magnitude, is an isometry $L$. Thus the two moving spaces
are graphs of $\pm L$ and the stationary space is $\ker L^t$
in the second block. The orthogonal projectors $\Pi_r(n)$ are
polynomials of degree at most two in $n$.

Take $n=e_3$. On either speed $r=\pm1$ the projected reaction
$\cB_r=\Pi_r\cB|_{\ran\Pi_r}$, in $k$ coordinates, is
\begin{equation}\label{e:axial-block}
 \begin{aligned}
 k_{ab}&\longmapsto -g k_{ab}/2,\\
 k_{a3}&\longmapsto (-3\sigma_a-K_a+K_3)k_{a3}/2,\\
 k_{33}&\longmapsto -3g k_{33}/2+
                  \sum_{a=1,2}(K_3-K_a+g)k_{aa}
 \end{aligned}
\end{equation}
for $a,b=1,2$. This is $\frac12 L^t\cL_K L$ on the last
components in \eqref{e:reaction}. On the stationary space of the
physical system use the six entries
\[
    B_{11}=B_{22},\quad B_{31},\quad B_{32},\quad B_{33},
              \quad B_{23}=s_1,\quad -B_{13}=s_2
\]
with other entries zero. Projection averages the paired entries.
Substitution gives a lower triangular matrix with diagonal
$-g,-u,-(2+u+g),-2(1+u),-g,-g$. For $r=\pm2$ the block in
$Z$ coordinates is $(ZG-GZ-\rho Z)/2$. The added stationary
space consists of longitudinal $P$ and has block $-\rho I$.
The full stationary block is triangular between the two systems.

In particular every block has spectral abscissa at most $-g/2$.
Since $\|\cB\|\le C_B u$, variation of constants in triangular
form gives $\|\exp(t\cB_r)\|\le P(u)e^{-gt/3}$.
Integrate the squared norms for $\cB_r+gI/4$ over positive time,
and multiply by a common polynomial, to obtain a real symmetric
matrix $T_0$ commuting with $\cA(e_3)$, with
\begin{equation}\label{e:lyap}
 2I\le T_0\le P(u)I,\qquad
 \Pi_r(T_0\cB+\cB^tT_0)\Pi_r\le -\tfrac12 g\Pi_r T_0\Pi_r .
\end{equation}
The lower bound before multiplication follows by restricting
to $0\le t\le c/u$.

\subsection{A differential correction}

In the speed decomposition at $e_3$ take the real skew matrix
$J_0$ with zero diagonal blocks and
\[
 (J_0)_{rs}=-\Pi_r(T_0\cB+\cB^tT_0)\Pi_s/(r-s)\quad (r\ne s).
\]
For $\xi\ne0$, $n=\xi/|\xi|$, $\xi_\perp=(\xi_1,\xi_2)$ set
\begin{equation}\label{e:symbol}
 S_0=|\xi|^{2m}\sum_r\Pi_r(n)T_0\Pi_r(n)
              +B_*|\xi_\perp|^{2m}I,\qquad
 S_1=i J_0\xi_3^{2m-1}.
\end{equation}
The sum for opposite speeds cancels the odd powers of $n$.
In particular $S_0$ is polynomial, commutes with $\cA(\xi)$
and $S_0-|\xi|^{2m}I$ is a sum of real squares of homogeneous
matrix polynomials of degree $m$. Indeed separate the even and
odd parts of $(T_0-I)^{1/2}\Pi_r$ and use
$|\xi|^2=\sum\xi_i^2$ for each remaining factor.

Along $\xi'=-G\xi$ the term of degree $2m+1$ in the energy
derivative for $i\cA(\xi)+\cB$ vanishes. After adding
$100\MM g$ times the energy the part of degree $2m$ is
\begin{equation}\label{e:top}
 -(G\xi)\cdot\partial_\xi S_0+S_0\cB+\cB^t S_0+
       \xi_3^{2m-1}[\cA(\xi),J_0]+100\MM g S_0 .
\end{equation}
On the third axis the commutator cancels all unequal speed
blocks. Taking $m\ge 1000(\MM+C_B+1)$ gives an upper bound
$-mg T_0\xi_3^{2m}$ there by \eqref{e:lyap}. The contribution
of the $B_*$ term everywhere is bounded above by
$-mu B_*|\xi_\perp|^{2m}I$. All other monomials have a
transverse index and coefficients bounded by $P(u)$ independently
of $B_*$. A large polynomial $B_*$ suffices. We justify this
absorption also for noncommuting derivatives.

\subsection{Passage to a local energy}

Use $-iD_i$ for $\xi_i$ in the squares, retaining the squares of
all ordered words in the identity term. Distribute $S_1$ over
$m$ and $m-1$ derivatives and take the real part. Add
$C_*(u)|U|_{D,m-1}^2$ with the norm here understood as the sum
of squares. A sufficiently large polynomial $C_*$ makes the
resulting density $e_m$ comparable to the sum of squares through
$m$, with constants bounded by $P(u)$. In fact the quadratic
form is positive on independent arrays of words, by absorbing
the cross term between the two orders.

Use a weight $\omega(b)$ between $1/2$ and one, nondecreasing,
with derivative bounded below by an absolute positive constant
on $[0,8]$ and constant for $b\ge9$. Write
\[
 \cE=\int_{B(\tau)}\omega e_m\,\dd\mu,\qquad
 \cF=\int_{\partial B(\tau)}e_m\,\dd\mu_{\partial}
                   +\int_{B(\tau)}\omega' e_m\,\dd\mu ,
\]
where $\mu_{\partial}$ uses coordinate area times the density
of $\mu$. For brevity put $N_i=\|U\|_{D,i,B(\tau)}$ in this
proof. The commutators are
\[
 [\cD,D_i]=-(G+F_0)_{ij}D_j,\qquad
 [D_i,D_j]=R_{ij}{}^aD_a .
\]
For each coefficient $f$ of $F_0,R$,
\begin{equation}\label{e:comm-bound}
 \|f\|_\infty\le C\ep,\qquad
 \|(D_I f)D_A U\|_2\le C_m\ep N_m
      \quad (|I|+|A|\le m,\ |I|\le m-1).
\end{equation}
This follows from \eqref{e:shift} by the same product argument
as in Lemma~\ref{l:flows}. Both $\Div_\mu D_i$ and
$\Div_\mu Y$ are $O(\ep)$. The constant part of the time
commutator acts once on each slot, giving exactly the first
term in \eqref{e:top}.

To see the precision of the symbol calculation, arrange products
of total order $2m+1$ with $m+1$ derivatives on one side.
One can reorder that side by \eqref{e:comm-bound}, at cost
$C_m\ep N_m^2$, since no more than $m-1$ derivatives can hit a
bracket. Move one derivative to the other side, now the longer
one, and repeat. These moves permit every exchange of slots.
The integration by parts uses only the undifferentiated divergence,
and leaves at most $m$ derivatives on either boundary factor.
For total order $2m$ the same moves use distributions
$(m,m)$ and $(m-1,m+1)$, with the same bound. Consequently the
symbol identities hold up to
$P(u+B_0)(\ep N_m^2+\cF)$. Terms of total order at most $2m-1$
are bounded by any fixed inverse polynomial times $N_m^2$ plus
a polynomial times $N_{m-1}^2$, with the same boundary allowance.

For clarity let $p_j$ be the weighted $L^2$ norm of the array of
words of length $m$ having exactly $j$ transverse indices.
Exchanging one transverse index on one side with a third index
on the other gives, for $0<j<m$,
\[
 p_j^2\le C_m p_{j-1}p_{j+1}+E,\qquad
 E=P(u+B_0)(\ep N_m^2+\cF).
\]
Thus for any $0<\beta<1$,
\[
 \sum_{j=1}^{m-1}p_j^2\le
 \beta p_0^2+C_m\beta^{-C_m}(p_m^2+E).
\]
For example, maximize $(2C_m)^{j(j-m)}B^j p_j^2$ with
$B=C'_m/\beta$. At an interior maximum the product term pays
at most half of that maximum. This proves the inequality by
comparison with the endpoints. Applying it after Cauchy's
inequality to the mixed terms in \eqref{e:top}, choose $\beta$
an inverse polynomial and then $B_*$ a sufficiently large
polynomial. This proves absorption with room for the lower order
terms. The argument uses the large transverse rate only for the
purely transverse squares.

\subsection{Paying for the low frequencies}

In the energy derivative, leaving out $-\nu\cS U$ momentarily,
we have proved the upper bound
\begin{equation}\label{e:pretransfer}
 -80\MM g\cE+P(u+B_0)(N_{m-1}^2+\ep N_m^2)
       +P(u+B_0,b_0^{-1},\nu)\cF-v_0\cF/2
       +P(u)\|f_0\|_{D,m}N_m .
\end{equation}
The moving side and $\partial_\tau\omega$ supply the negative
flux. In \eqref{e:products} the last product is bounded in the
interior using Lemma~\ref{l:flows}. On the strip its contribution
to the energy is bounded by $P(u+B_0,b_0^{-1},\nu)\cF$,
using the localized strip norm on both factors of the pairing.
The remaining contribution from $f_0$ is at most
$P(u+B_0,\nu)\ep N_m^2$.

On $b\ge5$ the transfer is $S^2$. Insert a further smooth
weight zero at $b\le5$ and one at $b\ge6$. In the corresponding
polarization of the energy commute every word through $S^2$
and move one $S$ to the other side. The reverse sequence of
flows is the same, the kernels are even, and the volume error
is $O(b_0\ep)$. The two weights change by at most $C B_0 b_0$.
The error before multiplication by $\nu$ is therefore bounded by
$P(u+B_0)(\ep+b_0)N_m^2$, with no inverse powers of $b_0$.
The resulting density is the same positive quadratic form on
the arrays $S D_I U$. Through $m-1$ these arrays differ from
$D_I U$ in $L^2$ by at most $C_m(\ep+b_0)N_m$, by the flow
difference estimate. All omitted strip terms are bounded by a
polynomial times $\cF$. We can now choose $\nu$ to pay for
$N_{m-1}^2$ in \eqref{e:pretransfer}, then $b_0,\ep$ small,
and finally $v_0$ large. This proves \eqref{e:damp}.
For the centre of a pulse the ordinary sum of squares of $D$
words suffices. Use symmetry in \eqref{e:two-speed}, the bounded
model brackets and the same strip estimate. The growth rate
is polynomial, proving Proposition~\ref{p:damping}.
\section{High derivatives of the auxiliary solution}\label{s:high}

We next estimate the receiving side of the transfer. On the closed
manifold take
\begin{equation}\label{e:Nr}
 \mathcal N_r^2=\|X^r(w,C,L_1)\|_2^2+\|X^{r+1}w\|_2^2
                         +\int|\mathfrak b|^{2r}\,\dd\mu .
\end{equation}
The divergence is raised to a high power because it costs one
spatial derivative in integration by parts. Keeping it in the
energy will avoid a volume dependent error. Below the averaging
and damping parameters have polynomial size as in
Proposition~\ref{p:damping}, with $B_0$ bounded by a constant.

\begin{proposition}\label{p:high}
There is an absolute $C_0$ such that for the Kasner model,
$r\ge C_0 u^2$, one has
\begin{equation}\label{e:high}
 \mathcal N_r'\le-\tfrac12 rg\mathcal N_r+
                          e^{P(r+u)}\|U\|_{X,1,B(\tau)}
\end{equation}
provided
\begin{equation}\label{e:high-small}
 \epsilon_1:=\sup\big(|w-W_*|+|C-\cC(W_*)|+|Xw|
          +|L_1|+|\mathfrak b|+|U|_{X,1}\big)\le e^{-P_*(r+u)} .
\end{equation}
Use the closed manifold for the auxiliary fields and the shrinking
ball for $U$. For \eqref{e:pulse} one has the same estimate with
$C_0 r(1+u)$ in place of $-rg/2$, for $r\ge4$.
\end{proposition}

\subsection{An interpolation inequality}

For any integer $b\ge2$ and smooth $f$ write
$D_b=\|\mathfrak b\|_{2b}$. The following version will also be
used with a cutoff $\psi$ between zero and one. Put $d_\psi=
D_b+\|X\psi\|_\infty\mu(\supp\psi)^{1/(2b)}$. Then
\begin{equation}\label{e:interp}
 \|\psi^j X^j f\|_{2b/j}\le e^{P(b)}
 \|f\|_\infty^{1-j/b}
 \left(\|\psi^b X^b f\|_2+d_\psi^b\|f\|_\infty\right)^{j/b}
 \qquad (1\le j\le b).
\end{equation}
Use the support of $\psi$ on the right. Indeed denote the norms
on the left by $a_j$, $a_0=\|f\|_\infty$. In the integral with
weight $\psi^{2b}$ integrate one outer derivative in the array
by parts. Differentiating the power of the norm costs at most
$C b$. H\"older's inequality gives
\[
 a_j^2\le C b a_{j-1}(a_{j+1}+d_\psi a_j)\qquad (1\le j<b).
\]
The missing power of $\psi$ in the cutoff term is supplied by
the factor of order $j-1$. With $T=(a_b/a_0+d_\psi^b)^{1/b}$
divide $a_j$ by $a_0 T^j(4Cb)^{j(2b-j)}$. The two neighbouring
weights have product smaller than the squared middle weight
by $(4Cb)^2$, and the weights increase by a factor at least
$4Cb$ after removing $T^j$. A maximum greater than one is
impossible. Degenerate cases follow by a limit. This proves
\eqref{e:interp} without any exchange of derivatives.

For $\psi=1$ apply the inequality with $b=r$ to
$w-W_*,C-\cC(W_*),L_1,Xw$ and also with $b=r+1$ to $w-W_*$.
The expression in parentheses is at most $C\mathcal N_r$, since
$D_{r+1}^{r+1}\le\|\mathfrak b\|_\infty D_r^r$. In each group a
product of two differentiated factors of total order $b$ costs
at most $e^{P(r)}\epsilon_1\mathcal N_r$ in $L^2$. Including
$Xw$ in the first group will avoid asking for $r+1$ derivatives
of $C$.

\subsection{Differentiating the averages}

\begin{lemma}\label{l:high-S}
For $1\le j\le r+1$ we have
\begin{equation}\label{e:high-S}
 \|X^j\cS U\|_2\le e^{P(r+u)}
                  (\|U\|_{X,1,B(\tau)}+\epsilon_1\mathcal N_r).
\end{equation}
The undifferentiated $L^\infty$ and $L^2$ bounds have constant
cost.
\end{lemma}

\begin{proof}
Put $f=\chi S U$. Its first order bounds in $L^2,L^\infty$ are
at most a constant times the corresponding first order bounds
of $U$, by the equation for pushed vectors. Write $\Phi$ for
the endpoint of the six flows in the outer $S$. The matrix
carrying starting vectors to the end in frame components, the
last three parameter velocities divided by $b_0$, and the
inverse of this latter matrix are bounded. A derivative of these
matrices of total order $k$ in starting $X$ fields and parameters
is a sum of bounded coefficients times products, or integrals
of products, of the form
\begin{equation}\label{e:pushed}
        \prod_\alpha(X^{j_\alpha}C)\circ\Phi_\alpha,\qquad
                              \sum j_\alpha\le k ,
\end{equation}
where the $\Phi_\alpha$ are partial flows. To see this, use
a fixed time interval $[0,1]$ and speed $b_0 t_i X_i$ on a
segment. Differentiate the linear equation for the pushforward.
The top unknown is handled by the undifferentiated fundamental
matrix. Every derivative falling on $C$ adds one frame
derivative and a lower order pushforward or parameter velocity.
Differentiating the inverse gives the same count. At each node of
this expansion there are at most $(C(k+1))^{C(k+1)}$ allocations,
the depth is $O(k+1)$ and at most $O(k+1)$ branches at a level
carry positive order. The cost is $\exp P(k+1)$. This also bounds
kernel derivatives by Cauchy's formula on circles of radius a
small multiple of the distance to the endpoint, using the
exponential decay there.

When $l'$ derivatives in $X^j(f\circ\Phi)$ reach $f$, the other
coefficients have total order $j-l'$. Exchange the outermost
derivative on $f$ for a parameter derivative and integrate by
parts, doing this $l'-1$ times. This leaves $X f$ and gives
\eqref{e:pushed} with total order $q\le j-1\le r$. For each fixed
set of parameters every partial flow has bounded change of
volume. Use \eqref{e:interp} on the positive order factors of
$C$, and interpolate $Xf$ between $L^2$ and $L^\infty$. The cost
is bounded by
\[
      e^{P(r+u)}\mathcal N_r^{q/r}
                  \|Xf\|_\infty^{q/r}\|Xf\|_2^{1-q/r}.
\]
For $q=0$ only the last norm is needed. This proves the lemma.
\end{proof}

\subsection{The bracket and divergence equations}

Let $R_{ijb}=\epsilon_{ijl}C_{lb}$. Suppressing a last column
index when convenient, differentiation of the bracket and the
Jacobi identity give
\begin{equation}\label{e:aux-high}
 \begin{aligned}
 C'&=(\tr A_0)C-A_0^t C-C A_0+\curl_X A_0,\\
 \sum_i X_i C_{ia}&=-\sum_{i,b} C_{ib}R_{iba},\\
 (L_1)'_{ik}&=2X_i C_k-2X_i\cC(w)_k+(A_0)_{ij}(L_1)_{jk}
                 -\rho(L_1)_{ik}-\nu X_i\cS P_k,\\
 \mathfrak b_i'&=(A_0)_{ij}\mathfrak b_j+X_j(A_0)_{ij}.
 \end{aligned}
\end{equation}
In the first equation the second derivatives of $P$ are
\begin{equation}\label{e:curlcurl}
 (-2\curl_X\curl_X P)_l=
     2X_i(L_1)_{il}-2X_l(L_1)_{ii}-2R_{ilb}(L_1)_{bi}.
\end{equation}

\begin{proof}[Proof of Proposition~\ref{p:high}]
Differentiate half the energy squared in \eqref{e:Nr}.
In passing the time derivative through $j$ slots,
$-\cG(W_*)$ acts on each slot. This gives at most $-jg$ times
the squared norm at Kasner. In the $L_1$ equation there is one
more such term and $-\rho$. The linear reaction in $w$, the
undifferentiated constant matrix terms of $C'$ and the couplings
$X\cC(w),\curl_X\cG(w)$ cost $C(1+u)\mathcal N_r^2$
independently of $r$. For these couplings we have included
$\|X^{r+1}w\|_2^2$ in the energy.

The principal part on $w$ gives just the divergence error.
The first term on the right of \eqref{e:curlcurl} pairs with
$2X_i C_k$ in $(L_1)'$, again up to the divergence. For the
second term integrate by parts to obtain $\sum_l X_l X_I C_l$,
$|I|=r$. Commute $X_l$ to the right and use the second line of
\eqref{e:aux-high}. This removes the apparent extra derivative
of $C$. Each spatial commutator is a sum of terms
$X^j C\,X^{|I|-j}f$ with $j<|I|$. The time commutators have
$A_0$ in place of $C$. For the order $r+1$ terms with $L_1,C$
or $\cS Z$ use the group of order $r$ with $Xw$.
For the pure $w$ products one can use order $r+1$.
By \eqref{e:interp} and Lemma~\ref{l:high-S} the terms left
after extracting the constant coefficients cost at most
\[
 e^{P(r+u)}\big(\epsilon_1\mathcal N_r^2
                +\mathcal N_r\|U\|_{X,1,B(\tau)}\big).
\]
For the pulse the extra terms from constant brackets cost
$C(r+1)|\cC(W_*)|\mathcal N_r^2$, as each acts on a single
slot.

The divergence term in the energy has the same $-rg$ bound on
its constant part at Kasner. The inhomogeneous term costs
\[
 Cr D_r^{2r-1}\left(\|Xw\|_{2r}+\|X L_1\|_{2r}
                                +\nu\|X\cS Z\|_{2r}\right).
\]
Use \eqref{e:interp} with $j=1$, $D_r^r\le\mathcal N_r$ and
\eqref{e:high-S}. This gives the last error bound with
$\epsilon_1$ replaced by $\epsilon_1^{1-1/r}$. In particular
no lower order average over the closed manifold occurs.
Choosing $C_0$ and the polynomial in \eqref{e:high-small}
sufficiently large gives \eqref{e:high} and its pulse version.
\end{proof}

\subsection{Existence of the coupled evolution}\label{s:split-existence}

We record why the estimates apply at the two different
regularities, including at a moving boundary. Fix a finite
$s_*\ge m+5$ for the auxiliary fields and use fixed coordinates
on a finite time interval. In the equations for $H_0,Z,y$ treat
$w,X,P$ as given, using $M\curl_X P$ as in \eqref{e:diff}.
The gradient and divergence blocks on $Z,y$ are transposes and
the system is symmetric. Conversely these equations recover the
first two equations of \eqref{e:shift}. For $w,X,P$ use the
original \eqref{e:aux-eq}. The principal part on a variation of
the last two fields, in components $(A,B)=(\delta X\,X^{-1},
\delta P)$ at a covector $\xi$, is
\[
         (A,B)\longmapsto 2\big(-(X\xi)\times B,(X\xi)\times A\big).
\]
It too is symmetric. This gives a smooth symmetrizer while $X$
is invertible.

On bounded $H^{s_*}$ sets of such frames with a strict lower
bound on the parameter Jacobian, \eqref{e:average} maps $H^m$
to $H^{s_*}$ in coordinates, locally Lipschitz in both arguments
one order lower. Here constants may depend on the fixed charts.
For details, the endpoint $\Phi$ has mixed parameter and coordinate
derivatives through total order $s_*$ bounded in $L^2_x$ for
fixed parameters and through $s_*-2$ in the supremum norm.
Differentiate each flow equation, using its Jacobian for the top
derivative. The difference of endpoints has the corresponding
one lower order bounds times the $H^{s_*-1}$ difference of frames.
In a derivative of $f(\Phi)$ with $j>2$ derivatives on $f$,
integrate $j-2$ times in the last three parameters. Initially
the highest derivative on a single endpoint factor has order
$s_*-j+1$ or less. After the integrations it has order at most
$s_*-1$, also for the differentiated inverse parameter matrix.
The sum of excesses over first derivatives is at most $s_*-2$,
so at most one factor needs the $L^2$ bound. For $j\le2$ use
the endpoint bounds directly. This proves the mapping assertion.
In differences leave one further derivative available on the
input for a change of endpoint. The inner average is used away
from the boundary and multiplication by $\chi$ permits zero
extension before the outer average.

Freeze coefficients simultaneously for the two systems and
iterate the symmetric energies in $H^m,H^{s_*}$. The preceding
bounds give uniform estimates on a short interval and contraction
of differences in $H^{m-1},H^{s_*-1}$, as in \cite{Kato}.
In solving the linear equations, the first system can be extended
across the side of the ball, since its frozen speeds are below
$v_0$ and incoming values are never used by the averaging. The
energy on the ball is independent of the extension. The physical
solution so obtained agrees after pullback with the vacuum solution
by Section~\ref{s:local}. We can therefore use \eqref{e:cof}
in the estimates. Approximation or difference quotients justify
the differentiated energies, with the strict negative boundary
flux discarded in passing to the limit.

For continuation take $s_*=r+1$. Suppose the low order bounds,
$\mathcal N_r$, the finite order remainder norm and the frame
and inverse frame bounds stay finite, with the prescribed strict
margins. To verify the coordinate continuation criterion, first
control $X^j A_0$ in $L^2$, $j\le r$, by \eqref{e:Nr},
\eqref{e:interp} and \eqref{e:high-S}. Apply ordered words of
length at most $r$ to $X'=A_0 X$ in coordinate components.
Commuting through the time derivative replaces a slot by
$A_0 X$. Interpolation bounds the differentiated products
linearly in the order $r$ norm of these components, since their
supremum is bounded. A finite collection of cutoffs, or fixed
smooth background frames locally, suffices. Expanding
$\partial=X^{-1}X$ and differentiating the inverse now gives
coordinate $H^r$ bounds. Thus $w,P$ are bounded in $H^{r+1}$
using also the undifferentiated $P$ equation, and $W,D,y$ in
$H^m$. The remaining order $r+1$ of $X$ is controlled together
with $P$ by the symmetric principal part above. In the coordinate
flow estimate at this order the dependence on $\|X\|_{H^{r+1}}$
is at most linear when $H^r$ and the low input norms are bounded.
The ordinary top energy thus has at most linear growth in the
energy. This proves continuation, with no uniform coordinate
condition number required from one interval to the next.
\section{A pulse with spatially varying incident data}\label{s:comparison}

\subsection{Extending a small twist}

The auxiliary fields have to live on a region large enough to
give relative derivative bounds for the growing bracket. There
is a risk in an arbitrary cutoff. Its derivative, though small,
can exceed the incident twist and change the time of a transition
by the length of the entire interval. We preserve the first
variation of the relevant exterior derivative.

\begin{lemma}\label{l:extend}
One can extend the auxiliary data from $|x|\le3L$ to a closed
manifold containing $|x|<10L$, with $\mu$ coordinate volume there,
of total volume $M_0$ satisfying $cL^3\le M_0\le C e^{2\eta}L^3$.
On the whole manifold $k$ is diagonal and
\begin{equation}\label{e:initial-ext}
 \begin{gathered}
 |k-K|\le e^{-0.8\eta},\qquad
 |B|+|s|+|C|+|\mathfrak b|\le e^{-a+\eta/10},\\
 |B_{11}-f|+|C_{11}-f|\le e^{-a-0.8\eta}
                             \qquad\text{for a transition}.
 \end{gathered}
\end{equation}
For $n_0\le j\le J$ and $U$ on $|x|<2L$,
\begin{equation}\label{e:initial-high}
 \begin{aligned}
 M_0^{-1/2}\mathcal N_j(0)&\le
 e^{P(J+V)+2\eta}\exp[-\min(j(a-\eta),Q)],\\
 L^{-3/2}\|U(0)\|_{D,m}&\le e^{-Q+2\eta}.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Interior embedding at scale $e^a$ in \eqref{e:entry} gives
$|\partial^j(w,X)|\le e^{-ja+P(J+V)}$ for $1\le j\le m+3$.
On unit balls the discrepancy through order $m-2$ is at most
$e^{-Q+2a}$. In particular
\[
 \|C-\cC(w)\|_{C^1}\le e^{-Q+3a},\qquad
               |\partial B_{ii}|\le e^{-2a+P(J+V)}
\]
by the bracket identity and $\cC(w)_{ii}=B_{ii}$. The scalar
constraint gives $|k(0)-K|\le e^{-a+P(J+V)}$. Indeed with
$k_1=1$, $k_3=u k_2$ the equation for $k_2$ has roots $0$
and $-1-g$ up to the curvature error, and $|k_2|\ge1/4$.
These observations prove the local bounds on $|x|\le 10L$.
The last estimate of \eqref{e:initial-high} follows on changing
averages and expanding $D$ words.

Put $f_*=0$ in a wait and $f_*=f$ in a transition. Take the
background coframe
\[
 \omega_*^1=\dd x^1-f_* x^2\dd x^3,\quad
 \omega_*^2=\dd x^2,\quad \omega_*^3=\dd x^3.
\]
Use period $l_1=100L$ in the first direction. For $f_*=0$
take all periods equal. Otherwise use periods
$l_2=l_3=\sqrt{l_1/|f_*|}$, accompanying the second translation
by $x^1\mapsto x^1+f_* l_2 x^3$. The coframe is invariant and
the last two translations commute up to the first period.
This gives a compact quotient with the required volume and
embedded ball, since
$e^{-a-5d}\le |f|\le 2e^{-a-d}$ in a transition and $\eta=50d$.
Left translations give fixed size background charts everywhere
with bounded background frame and inverse.

Choose a cutoff $\chi_0$ supported in $|x|<6L$ and equal to
one in $|x|\le3L$, with derivatives bounded by $e^{P(j)}L^{-j}$.
Interpolate $w$ to the constant data $K,B_{11}=f_*$ with
remaining components zero. Interpolate the last two rows of the
dual coframe $\omega$ of $X$ to those of $\omega_*$.
For the first row write $\alpha_1=\omega^1-\omega_*^1$ and use
\[
          \omega_*^1+\dd(\chi_0 q)+\chi_0(\alpha_1-\dd q).
\]
In a wait set $q=0$. In a transition $\alpha_1(0)=0$ and
$|(\dd\alpha_1)_{23}(0)|\le e^{-Q+3a}$ by $X(0)=I$.
Choose the second and third rows of the Hessian of the homogeneous
quadratic $q$ to match the first derivatives of the corresponding
components of $\alpha_1$ at zero, averaging the common entry and
setting the first diagonal entry to zero. This gives
\[
 |(\dd\chi_0\wedge(\alpha_1-\dd q))_{23}|
              \le e^{-2a+P(J+V)} L+C e^{-Q+3a}.
\]
The coframe differs from the identity on the cutoff region by
at most $e^{-\eta+P(J+V)}$ and its first derivative is bounded by
$e^{-a+P(J+V)}$. Using $C_{11}=-\dd\omega^1(X_2,X_3)$ proves
\eqref{e:initial-ext}.

Finally rescale the cutoff region to unit size. The coordinate
derivatives of order $i$ of the incoming fields have $L^2$ norms
bounded by $e^{P(J+V)+3\eta/2}\max(1,L^i e^{-Q})$ by the
change of averages. The same bound holds for products and inverse
matrices by \eqref{e:interp} with coordinate derivatives, on
slightly smaller balls. Indeed each positive order factor of
order $l'$ takes only the power $l'/i$ of the top norm. Expand
the cutoff and inverse formulas together so that the volume factor
is used once. The coefficients of the linear background and
of $\dd q$ in rescaled variables are bounded. Restore the original
units and use $i=j,j+1$ for $X^j(w,C),X^{j+1}w$.
For $|\mathfrak b|^j$ the first derivative bound suffices.
Outside the cutoff all these terms vanish. This proves
\eqref{e:initial-high}.
\end{proof}

\subsection{From average to relative estimates}

Start the equations of Section~\ref{s:split} with $R(0)=2L$
and the extension of Lemma~\ref{l:extend}. Bootstrap on their
interval of existence
\begin{equation}\label{e:bootstrap}
 \begin{aligned}
 |w-W_*|_{X,m+1}+|C-\cC(W_*)|_{X,m}
               +|L_1|_{X,m}+|\mathfrak b|&\le e^{-\eta/10},\\
                              |U|_{X,l}&\le e^{-Q/3}
 \end{aligned}
\end{equation}
on the respective domains. The initial bounds are strict by the
construction. The row propagator for $X'=A_0 X$ from $s$ to
$\tau$ has norm at most $C e^{-\Gamma(\tau)+\Gamma(s)}$.
Indeed the smallest eigenvalue of $\cG(W_*)$ is bounded below
by $\Gamma'$ on the two wings up to $C e^{-4|\tau-T|}$, and
the other coefficients are small by \eqref{e:bootstrap} and
averaging. The inverse propagator costs at most $e^{CVa}$.
Thus $B_0$ can be an absolute constant on the coordinate region
in use, and polynomial retreat leaves $R\ge1.9L$.

Apply Propositions~\ref{p:damping} and \ref{p:high} on the two
wings outside $|\tau-T|\le P_1(J+V)$. Choose $P_1$ large enough
for the Kasner smallness conditions, using the exponential tails
of \eqref{e:pulse}, before enlarging $P_*$ in \eqref{e:scales}.
On the second wing multiply time by $\lambda_*=1-g$, divide
$W,w,D,X,H_0$ by $\lambda_*$ and reorder axes by a constant
rotation. The variables $Z,P,y$ are dimensionless. Choose the
averaging length and damping and retreat parameters in the new
units. In the old units the optical decay rate there is
$\lambda_*/F(u)=g'$ and the coefficient of $-P$ is still
at least one. In the central portion use the growth estimates.
Their cost, the changes of norm and the omitted decay have product
at most $\exp P(J+V)$. For a wait use the Kasner estimates
throughout. Since $n_0\ge100\MM$, integration of \eqref{e:high}
against the decaying input gives
\begin{equation}\label{e:averages}
 \begin{aligned}
 L^{-3/2}\|U(\tau)\|_{D,m,B(\tau)}
      &\le e^{3\eta-Q-10\MM\Gamma(\tau)},\\
 M_0^{-1/2}\mathcal N_j(\tau)
      &\le e^{4\eta}\left(e^{-j(a-\eta+\Gamma(\tau)/2)}
                              +e^{-Q-10\MM\Gamma(\tau)}\right)
                      \qquad(n_0\le j\le J).
 \end{aligned}
\end{equation}
Here $M_0\gtrsim L^3$ and the time convolution of the two
exponentials is at most $\tau e^{-10\MM\Gamma(\tau)}$ after
dropping the stronger decay. This is the only transfer between
the two volumes in this estimate.

For any component $f_0$ of $w,C,L_1$, possibly minus a spatial
constant of polynomial size, put $B_f=\sup|f_0|+e^{-3a}$.
With $n=n_0$ we have $n(a-\eta+\Gamma/2)<Q$.
Using \eqref{e:interp} and \eqref{e:averages} gives
\[
 \|X^i f_0\|_{2n/i,\av}
 \le e^{P(J+V)+4\eta i/n}B_f^{1-i/n}
                     e^{-i(a-\eta+\Gamma/2)}\qquad(1\le i\le n).
\]
The powers of the total volume cancel. In each fixed background
chart take a ball of radius $r_0=e^{-C V a}$ so small that
$r_0|\partial f|\le |X f|$ for scalars. This uses only the
algebraic inverse. Apply scaled $W^{1,2n/(i+1)}$ embedding to
$X^i f_0$. The volume cost is at most
$(C M_0/r_0^3)^{(i+1)/(2n)}$ up to a bounded factor.
By \eqref{e:scales} and $|\log B_f|\le3a+O(\log V)$ we get
\begin{equation}\label{e:relative}
 \sup|X^i f_0|\le B_f\,\sigma(\tau)^i,\qquad
 \sigma(\tau)=e^{-a+2\eta-\Gamma(\tau)/3},\qquad 1\le i\le m+2 .
\end{equation}
For $U$ apply $W^{1,2}\subset L^6$ and $W^{1,6}\subset L^\infty$
on the same small balls, with uniform interior cones at the side.
Since $m\ge l+2$, the first line of \eqref{e:averages} gives
$|U|_{X,l}\le e^{-2Q/3}$ even with a loss $e^{CVa}$.
All transfer terms through the fixed low orders can now be
included in $O(e^{-Q/2})$ by parameter integration.

\subsection{Why two powers of the inverse radius occur}

Here write $\beta_i=B_{ii}$, $\chi_i=C_{ii}$ for the auxiliary
diagonal entries, without summing, and $b_\Sigma=\sum_i|\beta_i|$.
The equations for
$L_1,\mathfrak b$ in \eqref{e:aux-high}, the row propagator
estimate and \eqref{e:relative} give
\begin{equation}\label{e:div-small}
 |L_1|+|\mathfrak b|\le e^{-a+3\eta-\Gamma(\tau)/3}.
\end{equation}
Indeed the inputs are spatial derivatives of $C-\cC(w)$ and
$A_0$, respectively, and the $L_1$ equation also has damping.

Put $D_0=|B_{\rm o}|+|s|$ and $K_0=|k_{\rm o}|$. The quadratic
part of $k'$ uses only $B,s$, and diagonal $B$ with $s=0$
gives diagonal output. Thus
\begin{equation}\label{e:off-k}
 |k_{\rm o}'|
 \le C\big((b_\Sigma+D_0)D_0
          +\sigma(\sup(b_\Sigma+D_0)+e^{-3a})\big)+O(e^{-Q/2}).
\end{equation}
The $B_{ij}$ equation for $i\ne j$ has coefficient $k_i+k_j$
and other algebraic input $O(K_0(b_\Sigma+|B_{\rm o}|))$.
The $s$ equation has coefficient $-3\cG(k)$ and other algebraic
input $O(V|B_{\rm o}|+K_0 b_\Sigma)$. Their spatial inputs are
$O(V\sigma)$. The diagonal rates on the two wings are bounded
above by $-\Gamma'$ up to $O(e^{-4|\tau-T|}+e^{-\eta/10})$,
with the pulse term omitted in a wait. For the resulting
triangular system the propagator costs at most
$P(V)e^{-(\Gamma(\tau)-\Gamma(s))/2}$, by integrating the
single coupling $O(V)$ against the rates. Equivalently, weight
$s$ by $c/V^4$ to absorb this coupling in the two decay rates.
In \eqref{e:off-k} the coefficient multiplying $D_0$ has bounded
time integral since $b_\Sigma\le |c_*|+C e^{-\eta/10}$ in a
transition, and is small in a wait. Gronwall's inequality costs
at most $\exp P(V)$ for the coupled pair with $K_0$. Finally
$C_{\rm o}$ has the same diagonal rates as $B_{\rm o}$, with
additional input bounded by
\[
 C\big((K_0+|L_1|)|C|+|Xw|+|X L_1|\big)+O(e^{-Q/2})
\]
by \eqref{e:aux-high}. With \eqref{e:initial-ext} this gives
\begin{equation}\label{e:off-coarse}
                  K_0+D_0+|C_{\rm o}|\le e^{-a+3\eta}.
\end{equation}

Apply \eqref{e:relative} again, this time to the individual
small components in \eqref{e:div-small} and \eqref{e:off-coarse}.
Their first derivatives cost at most $e^{-2a+5\eta}$. This is
the gain needed for the twist. In the diagonal of $k'$ only
$B_{\rm o},s$ are differentiated. In the diagonal of $B'$ or
of $\curl_X\cG(w)$ only $k_{\rm o}$ is differentiated. A single
off-diagonal factor or a single vector factor times a diagonal
matrix cannot contribute algebraically to a diagonal component
of $k'$ or $B'$, by rotations reversing two axes. Thus, writing
$E=e^{-2a+7\eta}$, for $\{i,j,l'\}=\{1,2,3\}$ we have
\begin{equation}\label{e:diag}
 \begin{aligned}
 k_i'&=\tfrac12\big((\beta_j-\beta_{l'})^2-(\beta_i)^2\big)+O(E),\\
 (\beta_i)'&=2k_i \beta_i+O(E),\\
 (\chi_i)'&=(2k_i+O(|L_1|+e^{-Q/2}))\chi_i+O(E).
 \end{aligned}
\end{equation}
Here $k_i=k_{ii}$. The first equation also follows by inserting
a diagonal bracket in \eqref{e:R}.

\subsection{Locating the centre and the exit}

Under \eqref{e:bootstrap}, the multipliers in the last two
equations of \eqref{e:diag} agree with those from the model up
to relative $O(ae^{-\eta/10})$. In a wait all the diagonal
brackets are at most $e^{-a+2d+\eta}$. For a transition the
logarithms of the three model multipliers from zero are,
up to bounded errors,
\begin{equation}\label{e:prop}
 2\tau-4(\tau-T)_+,\qquad
 -2(1+g)\tau+4(\tau-T)_+,\qquad
 -2(1+u)\tau+4(\tau-T)_+ .
\end{equation}
The second and third entries of both arrays are at most
$e^{-a+2\eta}$ throughout and $e^{-a-\Xi/2}$ at exit.
For the second the homogeneous exponent at exit is at most
$-2ga+8d+O(1)$, and the forced contribution has log size at
most $-2a+7\eta+(1-g)(a+8d)+O(\log a)$. The third velocity is
nonpositive in the model and gives stronger incoming decay.

For the first entry the relative initial error from \eqref{e:initial-ext}
is at most $C e^{-0.8\eta+5d}$. The homogeneous evolution of $|f|$
is everywhere at least $c e^{-a-8d}$ by \eqref{e:prop}. Hence
the relative error from the source is at most $C a E e^{a+8d}$.
In particular $\beta_1$ keeps its sign and
$\chi_1/\beta_1=1+O(e^{-0.6\eta})$. Use the two variables
\[
 R_1=(k_1^2+(\beta_1)^2/4)^{1/2},\qquad
            Z_1=\arsinh(-2k_1/|\beta_1|).
\]
The first two lines of \eqref{e:diag} give $R_1'=O(E)$ and
$Z_1'=2R_1+O(E/|\beta_1|)$. With the choice of $T$ this proves
$|R_1-1|+|Z_1-z|\le e^{-0.6\eta}$. For the other two velocities
use $(k_i+k_1)'=O(e^{-a+3\eta})$. In a wait one integrates
\eqref{e:diag} directly. This improves \eqref{e:bootstrap} to
a model error $\le e^{-\eta/2}$ in values, with the derivative
bounds already obtained. The continuation argument of
Section~\ref{s:split-existence} therefore reaches $H$.

In the physical ball we have
$C-\cC(w)=O(e^{-Q/2})$ by \eqref{e:cof}. At exit, using the
extra incoming condition for a wait, we get
\begin{equation}\label{e:exit-b}
 \max_i\big(|B_{ii}|+|C_{ii}|\big)\le
 \begin{cases}
 e^{-a-1.8d}&\text{in a wait},\\
 e^{-a-7d}&\text{in a transition}.
 \end{cases}
\end{equation}
Indeed in a wait the first entry stays at most $Ce^{-a-2d}$
there and the others decay by $e^{-2d+O(1)}$. In a transition
the first entry is $O(e^{-a-8d})$ at $H$.

We need a further gain in the other entries. Up to $T/2$ in a
transition, \eqref{e:prop} gives $b_\Sigma+\sum|\chi_i|\le
e^{-0.48a}$, since the first entry there is $O(e^{-T})$.
This bound holds throughout a wait. From $k_{\rm o}(0)=0$,
\eqref{e:off-k} gives $K_0\le e^{-1.4a}$ on this part. The
triangular propagator above now gives
$D_0+|C_{\rm o}|\le e^{-a+4\eta-\Gamma(\tau)/3}$ there,
using \eqref{e:relative} and \eqref{e:div-small}. If there is a
remaining part, repeat the coupled estimate from $T/2$.
Initial terms and inputs all contain the gain $e^{-gT/6}$.
Since $\eta=50\delta ga$ in a transition, at exit on the closed
manifold
\begin{equation}\label{e:exit-o}
 K_0+D_0+|C_{\rm o}|+|\mathfrak b|+|L_1|\le e^{-a-\Xi/20}.
\end{equation}

\subsection{The change in velocity at a fixed label}

In the incoming ball the scalar constraint and
\eqref{e:relative} give $k=K(p_x,u_x)+O(e^{-2a+5\eta})$
in the incoming axes. Indeed the derivative in the scalar
constraint falls on the contracted bracket, hence on
$B_{\rm o}$, which already has the first power of $e^{-a}$.
In a wait all diagonal brackets in this ball are $O(e^{-a})$
throughout and \eqref{e:point-law} follows. In a transition we
can sharpen the estimate of $(k_i+k_1)'$ because
\[
               |\beta_1 \beta_i|\le C e^{-2a+8\eta}\qquad(i=2,3).
\]
In fact from any $s$ to $\tau$ the product of the first and
$i$th homogeneous multipliers is bounded, by \eqref{e:prop}
or by $k_1+k_i\le O(e^{-\eta/10})$. In the variation of
constants formula for $\beta_i$ use the relative estimate on
$\beta_1$ to move this factor back to $s$. The source term is
therefore bounded by $C E\int|\beta_1(s)|\,\dd s$.
The changes of $k_i+k_1$ and $R_1$ are at most
$e^{-2a+9\eta}$ and the endpoint squares of $\beta_1$ are within
the same bound. Thus \eqref{e:reflection} holds to this accuracy.
The change of the simple eigenvalues from off-diagonal terms at
either endpoint is quadratic, with a polynomial cost in the
inverse gaps. Reordering and division by the new unit cost only
another polynomial.

Finally $Y$ and $\Div_\mu Y$ in the ball are $O(e^{-Q/2})$,
and $Y$ applied to $w$ has the same bound up to a fixed factor.
The flow $\phi_\tau$ of $-Y$ has coordinate displacement and
volume error at most $e^{-Q/3}$. The comparison at fixed auxiliary
coordinates thus gives \eqref{e:point-law} at a fixed normal
label as well. After pullback, the equation for $D$ gives the
same row contraction as for $X$. A causal curve travels at most
$C H$ in these coordinates over the interval. Since the moving
boundary stays beyond $1.9L$ and $CH=o(L)$, this proves
\eqref{e:physical-window} through radius $1.85L$ with a strict
causal margin.

\subsection{Recovering the spatial equations to high order}

We record a consequence used in comparing incident angles. The
normal labels and the auxiliary coordinates here differ by
$\phi_\tau$. The following estimates on auxiliary fields use the
latter coordinates.

\begin{lemma}\label{l:jets}
On $|x|\le1.4L$ throughout the interval,
\begin{equation}\label{e:high-jets}
 \begin{aligned}
 |X^j(w,C,L_1)|&\le e^{-\min(ja/2,Q/2)}
                                      &&(1\le j\le J-4),\\
 |X^j(k_{\rm o},B_{\rm o},s,B_{22},B_{33})|
              &\le e^{-\min((j+1)a/3,Q/3)}
                                      &&(0\le j\le J-4).
 \end{aligned}
\end{equation}
In a wait include $B_{11}$ on the second line. Through
$\lfloor J/10\rfloor$ derivatives by $X$, the quantities
\begin{equation}\label{e:jet-resid}
   C-\cC(w),\quad L_1,\quad \nu\cS H_0,\quad \nu\cS Z
\end{equation}
are bounded by $e^{-Q/5}$. So are the residuals of the two
constraints \eqref{e:constraints} and
$X_i A_j-X_j A_i=\epsilon_{ijl}C_{lb} A_b$.
Consequently the spatial vacuum equations \eqref{e:R}, the
frame equation and the bracket identities hold for $w,X$ with
errors $\le e^{-Q/6}$ through $\lfloor J/10\rfloor-2$ such
derivatives.
\end{lemma}

\begin{proof}
For $j\le n_0/2$ use the proof of \eqref{e:relative}, allowing
the volume cost $e^{CVa(j+1)/n_0}$. From $n_0/2$ to $n_0$
use the mean square consequence of the same interpolation,
and above $n_0$ use \eqref{e:averages}. Two local embeddings
as before cost at most $e^{CVa}$, absorbed since $n_0\gg V$.
This proves the first line of \eqref{e:high-jets} and also the
second for $j\ge3$. At lower orders use \eqref{e:relative},
\eqref{e:off-coarse} and the diagonal estimates.

At low order use \eqref{e:cof}, the smallness of $U$ including
$P$, and the physical constraints to bound all the residuals by
$e^{-0.45Q}$. For $\cS$ the parameter integrations in the
proof of Lemma~\ref{l:high-S} apply pointwise through $J/2$
using \eqref{e:high-jets}, with $\chi=1$ nearby. At order
$r=\lfloor J/2\rfloor$ the other residuals are at most
$e^{-0.4Q}$ as well. Each product has bounded degree and one
factor with at least $r/4$ derivatives, and $Ja\ge10^3 Q$.

For intermediate orders follow successive flows for any word of
length $j$, using their parameters in $[0,1/r]^j$.
Taylor expand to total degree $r-1$, beginning with the last
flow, leaving the preceding flows as translations on each
remainder. Only words of total length $r$ are required for
the remainders. The resulting polynomial has size at most
$e^{P(J+V)-0.4Q}$ on this box by the value estimate and the
remainder bound. Interpolate at $r$ equally spaced points per
variable and read the coefficient of the product of the $j$
parameters. It is the prescribed ordered derivative and the
cost is $\exp P(J)$. The estimates have been made inside a
slightly larger ball, so all flows used here are available.
Finally undo the substitutions from \eqref{e:R} to
\eqref{e:sym}, using the bracket, constraint and gradient
identities just proved and \eqref{e:aux-eq}.
\end{proof}
\section{Recovering a large spatial chart}\label{s:restart}

At the outgoing slice we control the derivatives of the bracket.
In coordinates formed by successive flows, a direct estimate of
the derivatives of the frame itself would lose a factor equal
to the diameter of the chart. We use the flow parameters for
averaging and a harmonic change of coordinates for differentiation.

\subsection{A derivative from the bracket}

Let $R>1$ and on a slice write
\begin{equation}\label{e:Psi}
 \Psi_z(t)=\exp(t_3X_3)\exp(t_2X_2)\exp(t_1X_1)z,\qquad |t|<100R.
\end{equation}
We assume these flows are defined and
\begin{equation}\label{e:chart-small}
 R |C|+R^2|XC|\le\ep,\qquad R|\mathfrak b|\le 10^{-3}
\end{equation}
along them. The pulled back coframe differs from the identity
by at most $C'\ep$ with first derivative bounded by $C'\ep/R$.
Indeed the columns are pushed vectors as in Section~\ref{s:average}.
Differentiate their equations once in $t/R$, using the two
bounds on $C,XC$. This proves local invertibility. We work
on the parameter ball, allowing multiple sheets. For fixed
$t$ the change of volume in $z$ is bounded above and below
by constants, so that for any $f\ge0$ and set of centres $E$
\begin{equation}\label{e:average-change}
 \frac{1}{|B_{100R}|}\int_E \int_{|t|<100R} f(\Psi_z(t))\,\dd t\,\dd\mu(z)
                       \le C'\int f\,\dd\mu .
\end{equation}
This estimate uses injectivity for fixed $t$, which follows
from uniqueness for flows. Neither the size of $\det X$ in the
old coordinates nor multiplicity in $t$ enters the estimate.

\begin{lemma}\label{l:chart}
Let $Q'>0$, $J\ge4$, $\ep\le e^{-P_*(J)}$ and
$M_j=\max(1,R^j e^{-Q'})$. In addition to
\eqref{e:chart-small} suppose, on the parameter ball,
\begin{equation}\label{e:mean-chart}
 \|X^{j-1} C\|_{2,\av}+\|X^j f\|_{2,\av}
        \le\ep R^{-j} M_j\quad(1\le j\le J),\qquad
             |f-f_0|\le\ep ,
\end{equation}
where $f$ is an array of scalars, $f_0$ constant.
There are coordinates $y$ centred at zero with
$|\partial_t y-I|\le C'\ep$, covering $|y|<50R$,
in which the coefficient matrix $V_X$ of the frame satisfies
\begin{equation}\label{e:good-chart}
 |V_X-I|\le C'\ep,\qquad
 \|\partial_y^j(V_X,f)\|_{2,\av}
        \le e^{P(J)}\ep R^{-j} M_j\qquad(1\le j\le J).
\end{equation}
\end{lemma}

\begin{proof}
Divide coordinates by $R$ and set $E=R X$, $c=R C$. Let
$\omega$ be the dual coframe of $E$ and $g_X$ its metric.
In the rescaled ball this metric differs from the Euclidean
one by $O(\ep)$ in Lipschitz norm. Choose harmonic coordinates
close to the identity. For precision, cut off
$\sqrt{\det g_X}\,g_X^{-1}-I$ to a compactly supported $A$
equal to it on the ball of radius $90$. The $C^{0,1/2}$ norm is
$O(\ep)$. Solve
$\Delta v_i=-\Div(A(e_i+\nabla v_i))$ by contraction for the
gradient in $C^{0,1/2}$, using the second derivative estimate
for the Newton potential of a compactly supported H\"older
function. This estimate follows by subtracting the value at the
centre of each spherical shell, then for points distance $d$
apart splitting at $2d$ and using the kernel difference
$O(d |x|^{-4})$ on the outside. Add $v_i$ to the corresponding
coordinate and translate the origin back. The uniform gradient
bound gives the asserted coverage and injectivity in the
parameter ball.

In harmonic coordinates the contracted Christoffel symbols vanish.
Since $\dd\omega^i(E_j,E_k)=-\epsilon_{jkl}c_{li}$ and
$\Div_{g_X}E_i$ is a contraction of $c$, in ordinary derivatives
we have row by row
\begin{equation}\label{e:divcurl}
 \curl\omega=B_1(\omega)c,\qquad
 \Div\omega=B_2 c+(I-g_X^{-1}):\partial\omega .
\end{equation}
Here $B_1$ is quadratic and $B_2$ constant. In the second equation
we used $\Div_{g_X}E_i=g_X^{ab}\partial_a\omega_b^i$.
Choose a cutoff $\psi$ supported in radius $80$, one at radius
$60$. Apply \eqref{e:interp} either to $\partial$ with Euclidean
measure or to $E$ with $g_X$ volume. The measures are comparable
and the cutoff derivative and divergence bounds are uniform.

Fix $k\le J$, $B=\|\psi^k\partial^k\omega\|_2$. Apply
$\|\partial v\|_2^2=\|\curl v\|_2^2+\|\Div v\|_2^2$ to
$v=\psi^k\partial^{k-1}(\omega-I)$. Cutoff terms cost at most
$B/4+e^{P(k)}\ep$ in the norm by \eqref{e:interp} and Young's
inequality. Differentiating the last term of \eqref{e:divcurl}
costs at most $e^{P(k)}\ep(B+\ep)$, since either the
undifferentiated coefficient is small or there are two positive
order factors. In terms containing $c$, write $\partial=\omega E$.
For $k\ge2$ each product has $E^l c$ and a total of $k-1-l$
derivatives on coframe factors. Use interpolation at order $k-1$
on the former with \eqref{e:mean-chart}, and at order $k$ on
the latter. The sum of fractions
$l/(k-1)+(k-1-l)/k$ is at most one, so the bound is
$e^{P(k)}\ep(M_k+B)$. At $k=1$ use $c$ directly. The expansion
costs here and for the inverse matrix are bounded by $\exp P(k)$
by the product rule and ordered partitions. Absorption yields
$B\le e^{P(k)}\ep M_k$.
The inverse frame satisfies the same estimate. For $\partial^k f$
use the order $k$ interpolation group for both $f-f_0$ and the
coframe. Restoring units proves \eqref{e:good-chart}.
\end{proof}

\subsection{Increasing the auxiliary order}

Suppose $R^J\ge e^{Q'}$, $Q'\ge(m+6)\log R$. On the ball of
radius $40R$ convolve $V_X,f$ at unit length with a compactly
supported smooth kernel of integral one with positive moments
through order $J-1$ zero. For example combine dilations by
$l/J$, $1\le l\le J$, of a fixed bump, with the Lagrange
weights for evaluation at zero. With the bump of
Section~\ref{s:average} in each variable the $W^{J',1}$ cost
is at most $\exp P(J')$ for any $J'\ge J$. A tilde denotes the
convolution. We have
\begin{equation}\label{e:convolve}
 \begin{aligned}
 \|(\widetilde V_X-V_X,\widetilde f-f)\|_{H^m_{\av}}
       &\le e^{P(J')}\ep e^{-Q'},\\
 \|\partial^j(\widetilde V_X,\widetilde f)\|_{2,\av}
       &\le e^{P(J')}\ep e^{-\min(j\log R,Q')}
                                    \qquad(1\le j\le J').
 \end{aligned}
\end{equation}
For the first inequality Taylor expand each derivative of
order $i\le m$ with integral remainder of order $J-i$.
For the second put derivatives beyond $J$ on the kernel.
Unit ball embedding costs $O(R^{3/2})$ in the first estimate.
Through order $m+2$ the frame and its inverse have bounded
supremum norms of derivatives needed for changing between
$X$ words and coordinate derivatives, by \eqref{e:good-chart}
and embedding on scale $R$.

Take $f=w$. If the discrepancy in $H_0,Z$ through $m$ in the
$X$ norm has average size at most $\ep e^{-Q'}$, it still
satisfies the first bound in \eqref{e:convolve} with the new
auxiliary fields. Rotate both frames using the ordered eigenframe
of the smoothed $k$. Where the inverse gaps and sizes are
bounded by $B'$, the derivatives of the spectral projections
through $J'$ cost $\exp P(J'+B')$, by the resolvent on circles
around the simple roots. In the rescaled variables each order
$k$ product has at most the factor $M_k$ by \eqref{e:interp}.
For $B,s$ one includes the derivatives of the rotation, computed
with the respective frames. Their difference contains $Z$,
and $M_{k+1}/R\le M_k$. Thus we retain the same estimates with
the new polynomial, through $J'-1$. This is why we can increase
the auxiliary order after each interval.

\subsection{Averages at exit}

\begin{proof}[Completion of the proof of Proposition~\ref{p:window}]
Use the shifted coordinates on the last slice and write
$\Gamma=\Gamma(H)\ge0.49\Xi$. In the physical ball,
\eqref{e:averages} with $M_0\le Ce^{2\eta}L^3$ gives
\[
 \|X^j(w,C)\|_{2,\av}\le
  e^{6\eta}\left(e^{-j(a-\eta+\Gamma/2)}
                                  +e^{-Q-10\MM\Gamma}\right)
                   \qquad(n_0\le j\le J),
\]
where we use $L^3$ as volume denominator. Include also
$\|\mathfrak b\|_{2n_0,\av}^{n_0}$ when $j=n_0$.
In this ball, by \eqref{e:exit-b} and \eqref{e:exit-o},
\[
 |C|\le e^{-a-6\theta\Xi},\qquad |w-W_*(H)|\le e^{-\eta/3}.
\]
This use of the physical ball matters for a wait, since the
extended first twist could have grown further outside it.

Take a cutoff supported in radius $1.8L$, equal to one in
radius $1.6L$, with $|X\psi|\le C'e^{-a+\eta-\Gamma}$.
Apply \eqref{e:interp} at $n=n_0$ to $C,w-W_*(H)$.
In the normalized version the last term inside parentheses
uses $(\|\mathfrak b\|_{2n,\av}+C'e^{-a+\eta-\Gamma})^n$.
Since $a/n\ll\theta\Xi$ this yields for $0\le j\le n$
\begin{equation}\label{e:small-exit}
 \begin{aligned}
 \|X^j C\|_{2n/j,\av}
      &\le e^{-a-5\theta\Xi}e^{-j(a+0.2\Xi)},\\
 \|X^j(w-W_*(H))\|_{2n/j,\av}
      &\le e^{-5\theta\Xi}e^{-j(a+0.2\Xi)} .
 \end{aligned}
\end{equation}
For $j=0$ use the supremum. The small ball embedding used for
\eqref{e:relative} gives $|XC|\le e^{-2a-0.1\Xi}$ inside
$1.5L$. Together with \eqref{e:exit-o} this verifies
\eqref{e:chart-small} with room for the new radius.

For $n+1\le j\le J$, use
\[
 (j-1)(a-\eta+\Gamma/2)-6\eta
                  \ge j(a+\theta\Xi)+0.1\Xi
\]
and $Q+10\MM\Gamma-6\eta\ge Q+4\MM\Xi$. Consequently
\begin{equation}\label{e:exit-mean}
 \|X^{j-1} C\|_{2,\av}+\|X^j w\|_{2,\av}
        \le e^{-3\theta\Xi}e^{-\min(ja_+,Q_+)}
                              \qquad (1\le j\le J).
\end{equation}
The finite order discrepancy has average norm at most
$e^{-Q-4\MM\Xi}$.

Set $R=e^{a_+}/\lambda_*$. All flows in \eqref{e:Psi}
displace the centre by at most $C' R e^{-\Gamma}\ll L$,
also from any point in radius $1.1L$. Apply
\eqref{e:average-change} to the squares just estimated and
to the discrepancy. By Chebyshev's inequality we can use
these estimates on the parameter ball with costs
$e^{\theta\Xi/2}$ in the norms, excluding a set of centres of
volume at most $C'e^{-c\Xi}L^3$. The change from $e^{a_+}$
to $R$ and its powers costs at most $\exp P(J+V)$.
Use Lemma~\ref{l:chart} with $Q'=Q_+$, followed by
\eqref{e:convolve} with $J'=J+J_++2m+20$. All these polynomial
costs in the exponent are less than $\theta\Xi/4$ on enlarging
the prescribed scale separation.

Apart from a constant permutation and signs the diagonalizing
rotation differs from the identity by at most $e^{-a-\Xi/25}$
by \eqref{e:exit-o}. Its first derivative is at most
$e^{-2a+10\eta}$. Indeed \eqref{e:relative} for $k_{\rm o}$
bounds its first derivative before convolution by $e^{-2a+6\eta}$,
and for the diagonal entries we have $e^{-a+4\eta}$.
One may differentiate before convolution. The rotation is constant
on diagonal matrices in this neighbourhood. These bounds give
the claim by the gap estimate. The convolution error at fixed
low orders is at most $e^{-Q_++2a}$ by unit ball embedding.
Thus the rotation, including its derivative in the bracket,
preserves the required off-diagonal gain. For the diagonal twist
in a transition use $1/F(u)\le2g$ and
$7d>\theta\Xi+\delta a_+/F(u)+c\Xi$ with $c$ small.
In a wait use $1.8d$ and $g_+=g+O(e^{-\eta/4})$.

Normalize by the new central positive velocity and multiply
spatial coordinates by that same velocity. Its ratio to
$\lambda_*$ is $1+O(P(V)e^{-\eta/3})$. A constant orthogonal
map and a linear correction of size $O(e^{-c\Xi})$ restore
$X(0)=I$, with the required radius still available. The
supremum variations follow by embedding at that radius or
directly from the preceding estimates. The inverse of
$\phi_H$ returns to normal labels with volume error at most
$e^{-Q/3}$. This proves all the assertions.
\end{proof}

The maps just constructed have a useful additional property.
Write $\phi=\phi_H$. In incoming units the projection from
a new chart centred at the normal label $x$ is
\begin{equation}\label{e:projection}
 \pi_x(y)=\phi^{-1}\Psi_{\phi(x)}(t_x(y)),\qquad t_x(0)=0 .
\end{equation}
Here $t_x$ is injective, and the singular values of its
derivative are $\lambda_*^{-1}(1+O(e^{-c\Xi}))$. It is a
composition of the inverse harmonic coordinate map and constant
changes of units and linear frame. In particular
\begin{equation}\label{e:projection-size}
 \|\partial_y\pi_x\|_{\op}\le C' \lambda_*^{-1}e^{-\Gamma}.
\end{equation}
To see this without estimating the full derivative of the
shift in the old coordinates, use the bounded coefficients of
$\partial_t\Psi$ in the $X$ frame and $D=(I+Z)X$. The
differential of $\phi^{-1}$ applied to $D$ is the physical
frame in normal labels, bounded by \eqref{e:physical-window}.
\addtocontents{toc}{\protect\newpage}
\contentspart{From local solutions to a population of observers}
\section{Selecting positions through infinitely many changes of scale}
\label{s:sampling}

A new optical chart need not fill a large fraction of its parent
when measured in the old coordinates. We select a new centre and
then a position in its chart. The essential estimate concerns the
distribution of the resulting position back in the parent.
The argument will also allow further local exclusions.

\subsection{The scales and the two reasons for stopping}

Choose a large integer $k$ and then a large number $B_*$, followed
by small positive $\zeta,\gamma_0$ with $k\gamma_0<\zeta/4$.
They can be made smaller for the finite set of polynomial
estimates below. Put $\omega=\gamma_0/\zeta$ and, for $x$
large, define
\begin{equation}\label{e:slow-scale}
 \mathfrak r(x)=\min\big\{x^\zeta,
           (e^{2Q_0^{5\zeta}}(\log x)^3)^{1/\omega}\big\},
                  \qquad \Lambda_i(x)=x/\mathfrak r(x)^i .
\end{equation}
The power suffices for local existence. The logarithmic bound
will give a stronger modulus of continuity for observations
made arbitrarily far into the future. We will see in
Section~\ref{s:volume} why it costs so little volume.
For $x\ge Q_0/\MM$ the logarithmic slope of $\mathfrak r$ is
positive and at most $\zeta$ on either branch. All $\Lambda_i$
used below, $1\le i\le6$, are increasing with logarithmic
slope at least $1/2$. We require
\begin{equation}\label{e:range}
 J=\lceil Q^{10\zeta}\rceil,\quad
 20\Lambda_1(Q)\le a\le Q/(B_* V(u)^k),\quad
                V(u)\le2\mathfrak r(Q)^\omega\le2Q^{\gamma_0}.
\end{equation}
We take $\rho_0=\zeta+2\gamma_0<1/10$. The constants in
\eqref{e:scales} are met by taking $k,B_*$ large, then
$\zeta$ small, and finally $Q_0$ large. Use the ball of radius
$e^a$ inside each chart. Throughout the chart assume that the
variations of $k,X$ from their central values are at most
$e^{-\Lambda_3(Q)}$. This holds initially by \eqref{e:seed-est}
and \eqref{e:torus-scales}. At a block centre we normalize
again, using the auxiliary positive velocity and frame. The
time and spatial changes are within $O(e^{-\Lambda_3(Q)})$ of the
identity. We allow fixed slack in \eqref{e:range} for this
recentring, or impose the bounds at all block centres.

A block with incoming ratio $u$ stops before evolution if
\begin{equation}\label{e:divisor-test}
  |u-l'/m'|\le e^{-Q^{5\zeta}}
 \quad\text{for some integers } |l'|,m'\le Q^{5\zeta},\quad m'\ge1 .
\end{equation}
This is needed when recovering the incident angle from the
fields. Otherwise use \eqref{e:choice} and put
$Q_+=Q+\MM\Xi$. Stop at the outgoing slice if
\begin{equation}\label{e:angle-stop}
                      V(v)>\mathfrak r(Q_+)^\omega ,
\end{equation}
using infinity at a pole. A stop retains the position with its
finite record. If neither happens, use
\begin{equation}\label{e:restart-scale}
 a_+=\min\{a+\theta\Xi,\ Q_+/(B_*(2V(v))^k)\},\qquad
                         J_+=\lceil Q_+^{10\zeta}\rceil .
\end{equation}
By Proposition~\ref{p:window} the next ratios differ from $v$
by at most $O(e^{-c\Xi})$. In particular $V(u_+)\le2V(v)$.
The second term in the minimum is at least $40\Lambda_1(Q_+)$
since $k\omega<1/4$. The increase of $20\Lambda_1(Q)$ is at
most $20\MM\Xi/\mathfrak r(Q)<\theta\Xi$. Thus the bounds propagate,
including $Ja_+\ge Q_+$ and the required separation for $J_+$.
Both choices of step give
$\Xi\ge c Q/\mathfrak r(Q)^{1+2\omega}$. In particular
\begin{equation}\label{e:increments}
 \Xi\ge c Q^{1-\rho_0},\qquad
 Q+1\le Q_+\le1.001 Q,\qquad
                  \#\{\text{steps through scale } Q\}\le C Q^{\rho_0}.
\end{equation}
For the count use the mean value theorem on $Q^{\rho_0}$.
A wait does not trigger \eqref{e:angle-stop} after an accepted
step, since the increase of the threshold is at least inverse
polynomial, whereas recentering errors in the ratio are
exponentially small.

In the first charts of Section~\ref{s:seed-scales} take the
analytic comparison data $d_{\rm f}$ for $w,X$. Its derivatives in the optical
coordinates satisfy \eqref{e:entry} since the coordinate length
scale is comparable to $R$ in \eqref{e:torus-scales}. Choose
the true initial frame by the same ordered spectral rule for
all nearby data. For each fixed $Q_0$ the discrepancy bound
holds on a relative $H^q\times H^{q-1}$ neighbourhood for any
$q\ge m+10$, by Sobolev multiplication and the spectral gaps.
Only this discrepancy uses the physical regularity. Intersect
with the neighbourhood free of Killing germs from
Section~\ref{s:seed}, using \eqref{e:reserve} for the second
seed.
We can also intersect with the constraint set of mean curvature
$-1$. The lower bound $|\varphi-l'/m'|\ge c/(m')^2$ for
rationals near $\varphi$ follows from $|(l')^2-l'm'-(m')^2|
\ge1$. Thus \eqref{e:divisor-test} cannot stop the first step.
By \eqref{e:torus-entry} all accepted first blocks make a
transition.

\subsection{Spatial losses in a chart}

In the ball of radius $e^a$ use cubes of side $L_w/10$, where
$L_w=\exp(a-gd/1000)$, and discard incomplete boundary cubes.
If $\sup |B_{11}|\le e^{-a-4.5d}$ within $4L_w$ of the centre,
use a wait on the entire cube. Otherwise subdivide into cubes
of side $L_p/10$, $L_p=\exp(a-50d)$, again discarding incomplete
cubes. On each small cube whose centre has
$|B_{11}|\ge e^{-a-4.9d}$ use a transition. Here $g,d$ in the
grid are from the chart centre. Changes in the logarithms of
the thresholds after recentering are $o(1)$, so the chosen
row of \eqref{e:choice} always applies. The larger chart
contains all the balls required by Lemma~\ref{l:extend}.
The two boundary losses in proportion are at most
$C(e^{-gd/1000}+e^{-49d})$.

We bound the small cubes left undecided. Approximate $B_{11}$
by its degree $n_0$ Taylor polynomial in the $4L_w$ ball.
Embedding at scale $e^a$, through $n_0+3$ derivatives, gives
remainder at most
\[
         \exp\big(P(J+V)-(n_0+1)gd/1000\big)\le e^{-3a}.
\]
Also $|\partial B_{11}|\le e^{-2a+P(J+V)}$ by the bracket
identity as in Lemma~\ref{l:extend}. The variation on a small
cube is at most $e^{-a-50d+P(J+V)}$. Thus the undecided
cubes lie where the polynomial has absolute value at most
$e^{-d/4}$ times its supremum on the ball. This set has
proportion at most $C(n_0+1)^2 e^{-d/(4n_0)}$. Indeed take
rays from a maximum point. If the small set occupies fraction
$\alpha$ of a segment in length, choose $n_0+1$ points in it
separated by at least $\alpha/(2n_0+2)$ times that length,
by successive removal of intervals. Lagrange interpolation at
the maximum gives
\[
       1\le (n_0+1)((2n_0+2)/\alpha)^{n_0} e^{-d/4}.
\]
Radial volume weights cost at most a factor three. Returning
from the ball to the cube costs only a constant.
Since $d/n_0\gtrsim Q/\mathfrak r(Q)^{2+\omega}$, the total
spatial loss so far is at most $Ce^{-c\Lambda_3(Q)}$.

\subsection{Returning the measure to the previous coordinates}

Solve only one problem on each accepted block $B_1$.
For a continuing block discard the exceptional centres of
Proposition~\ref{p:window}. Also discard a boundary strip of
relative width $e^{-0.1\Xi}$. By \eqref{e:projection-size},
all the new charts at the remaining points lie in the old
block, even allowing a fixed enlargement of the sampling ball.
Write $D_x$ for the new ball of radius $e^{a_+}$ and $E$
for these centres. The key inequality for $f\ge0$ is
\begin{equation}\label{e:return-volume}
 \int_E \frac{1}{|D_x|}\int_{D_x} f(\pi_x(y))\,\dd y\,\dd x
               \le (1+C e^{-c\Xi})\int_{B_1} f(x)\,\dd x .
\end{equation}
In the inner integral change to $t=t_x(y)$ from
\eqref{e:projection}. Its Jacobian gives the constant dilation
up to relative $O(e^{-c\Xi})$, and the image is contained in
the ball of radius $(1+C e^{-c\Xi})e^{a_+}/\lambda_*$.
Now exchange the integrals. For fixed $t$ the map
$x\mapsto\phi^{-1}\Psi_{\phi(x)}(t)$ is injective. Its Jacobian
is $1+O(e^{-c\Xi})$ by \eqref{e:exit-o}, since each of the
three flows costs in log volume at most
$C e^{a_+-a-\Xi/20}/\lambda_*$ and $\phi$ has volume error
$O(e^{-Q/3})$. This proves \eqref{e:return-volume}. On a stopped
block keep $x$ directly.

Start with normalized coordinate volume in an initial ball.
At each continuing stage retain the allowed centre and choose
a fresh point with normalized volume in its new ball.
A discarded position is removed from the measure. The same
procedure allows additional sets of proportion $Ce^{-c\Lambda_3(Q)}$
to be discarded at each stage. All choices can be made Borel
measurably. One can fix the grid order, use finitely many
spectral sections, and use the local iterations and the integral
tests above. Flows and solutions on strict interiors are limits
of continuous operations there. Equivalently take a sequence of
independent points of the unit ball, rescale at each step and
keep a stopped position fixed thereafter.

The mass lost is at most $Ce^{-c\Lambda_3(Q_0)}$ by
\eqref{e:increments}. Applying \eqref{e:return-volume} successively
from the last choice to the first shows that at every finite
stage the distribution projected to the initial ball is
bounded by normalized volume times $1+Ce^{-c\Lambda_3(Q_0)}$.
Here we multiply the worst bounds at each level. There is no
assumption of a uniform conditional distribution in a parent
after projection. In units of the two radii the Lipschitz cost
of projection is at most
$C\lambda_*^{-1}\exp(a_+-a-\Gamma(H))$ by
\eqref{e:projection-size}. Hence every surviving path has a
limiting position inside the chosen blocks, which stays in their
strict evolution regions. We call the path with this position a
\emph{record}. An infinite record follows the solution to
arbitrarily late times. It may consist entirely of waits after
one last passage. Applying the bound to continuous nonnegative
functions and passing to the limit gives the following result.

\begin{proposition}\label{p:sampling}
In each initial sampling ball there is a measure on stopped and
infinite records of mass at least $1-Ce^{-c\Lambda_3(Q_0)}$ whose
position projection is bounded by $1+Ce^{-c\Lambda_3(Q_0)}$ times
normalized volume. The assertion holds with any fixed number of
the additional exclusions just described.
\end{proposition}

In particular we may obtain compact sets of positions with
arbitrarily small further loss. Use regularity on the product
space and restrict to compact sets of continuity of the position
map before taking its image. Later we estimate all the stopped
positions together on the torus.
\section{The development along a record}\label{s:geometry}

\subsection{Returning to a single spacetime}

All times can be expressed in the original harmonic time and
all fields can be pulled back to normal labels. We first check
that the developments constructed on parameter balls agree
in those labels. At entry the pullback of the optical metric
in the current units is comparable in length to the parameter
metric, with factors between $1/2$ and $2$. During the interval
the causal speeds in that initial optical metric are bounded
by a constant $B\ge1$ by \eqref{e:physical-window}.

Let $\pi$ be the local diffeomorphism to the original labels,
possibly a composition of several projections. Suppose
$\pi(y_1)=\pi(y_2)$ with both points more than $100 B H$ from
the edge of the parameter domain. For $|s|<10 B H$ lift
$\pi(y_1+\lambda s)$, $0\le\lambda\le1$, starting at $y_2$.
The lift has length at most $4|s|$, so local inverses continue
it to the end. Its endpoint $F_0(s)$ gives a local
diffeomorphism with $\pi(F_0(s))=\pi(y_1+s)$. Pull the two
solutions to this common ball by the two maps. Their initial
geometric data coincide. Any rotation between frames is
transported with its full bracket correction. In the common
coordinates both speeds are at most $2B$. Local vacuum uniqueness
gives agreement near the centre throughout the interval.

Use shrinking domains with a strict extra margin for this
comparison. The images in the old labels are nested. A causal
curve going backwards lifts from any preimage and cannot leave
through the retreating side. At each change of chart it reaches
the preceding region by \eqref{e:projection-size}. With a short
regular collar of the original torus these open domains give a
development with the original slice Cauchy. It embeds in the
maximal development by \cite{CBG,Sbierski}. On overlaps the time
functions agree, by uniqueness for the scalar wave equation in
the past domains, and the normal labels then agree by transport.
This argument applies also to different records with different
subdivisions of time. In particular there is a single physical
solution wherever we compare them.

\subsection{Injectivity on growing optical balls}

The portion of a chart which is known to be embedded can be
made much larger than any fixed power of $Q$. Put
$A_Q=\exp(\Lambda_3(Q))$. At a fixed time in an interval and a
point $o$ of its accepted block, use the true frame in the
current units and write
\begin{equation}\label{e:radial}
          I_\tau(z)=\exp(z^i D_i(\tau))o .
\end{equation}
This is one flow for parameter time one.

\begin{lemma}\label{l:embedded}
The map of an incoming chart to the original labels is
injective on any subset of diameter $\le A_Q^2$ in its
$10e^a$ interior. The map \eqref{e:radial} is embedded in the
original slice for $|z|\le A_Q$, uniformly also for centres
within $L/10$ of the block.
\end{lemma}

\begin{proof}
Work in the incoming chart in normal labels. Optical length of
a fixed tangent vector is nondecreasing during the interval.
Indeed by \eqref{e:pulse} the minimum eigenvalue of $\cG(k_*)$
is at least $\min(g,(u-1)^2/u)$ and the error is much smaller.
Write $[\, ,\,]_*$ for the bracket on $\RR^3$ with
$[e_2,e_3]_*=c_* e_1$ and other independent entries zero,
using $c_*=0$ in a wait. In the terminal frame of the flow
\eqref{e:radial}, the differential and its inverse are
\begin{equation}\label{e:radial-J}
 J_\tau(z)=I-\tfrac12\operatorname{ad}^*_z+O(e^{-\eta/5}),
 \qquad J_\tau(z)^{-1}=I+\tfrac12\operatorname{ad}^*_z+O(e^{-\eta/5}).
\end{equation}
Here $\operatorname{ad}^*_z v=[z,v]_*$.
In fact the variation $v$ in frame components satisfies
\[
 \dot v=\delta z-[z,v]_*+O(e^{-\eta/3}|z|)|v|,\qquad v(0)=0
\]
in the sense of a linear perturbation. The constant propagator
is $I-s\operatorname{ad}^*_z$, since $(\operatorname{ad}^*_z)^2=0$.
Variation of constants gives \eqref{e:radial-J} even on
$|z|\le A_Q^{10}$, since any fixed power of $A_Q$ is
$e^{o(\eta)}$ by \eqref{e:increments}. All flows there remain
inside $1.3L$. The estimates hold through any fixed, reserved
number of derivatives by differentiating the variation equation
and using \eqref{e:physical-window}.

Consider a loop in the incoming chart based at $o$ of optical
length $A\le A_Q^4$ at time $\tau$. At each $s\in[0,\tau]$
lift this same label loop from zero by $I_s$. Its length in
the earlier optical metric is at most $A$. By
\eqref{e:radial-J}, along a lift
\[
 |z_2|+|z_3|\le C A,\qquad |z_1|\le C(A+A^2)
\]
since the growing terms use only the last two components and
enter the first. Starting with twice these bounds gives
continuation of the lift. Its endpoint depends continuously on
$s$. At $s=0$ the frame is uniformly close to the identity, so
a nonzero constant combination of its rows cannot flow back
to its starting point. The endpoint is therefore zero at $s=0$.
By local invertibility the set of $s$ with endpoint zero is
both open and closed. This proves the same assertion at $\tau$.
Applying it to the loop made by two radial paths with the same
endpoint proves injectivity of $I_\tau$ in the incoming chart.

The initial charts are embedded. Assuming the first assertion
at a given entry, the radial images for $|z|\le A_Q$ have
diameter at most $C A_Q$ there, and so remain embedded in the
original labels. To pass to the next entry take the straight
segment between two parameters distance at most $A_{Q_+}^2$
apart with equal original image. Its projected diameter in the
preceding chart is $\ll1$ by \eqref{e:projection-size}. It is
therefore a loop there, of optical length at most
$C A_{Q_+}^2/\lambda_*\le A_Q^4$. Lift the loop at exit as
above. At this time \eqref{e:exit-b} makes $J_H=I+o(1)$
throughout the lift. The straight segment with velocity $v$
projects in the old exit frame to
$\lambda_*^{-1}(O_0+o(1))v$ with one constant orthogonal $O_0$
along the segment. This follows from the flow differential in
\eqref{e:Psi}, Lemma~\ref{l:chart}, the constant normalizations
and $DX^{-1}=I+o(1)$, pulling back both the vector and its
frame by the same shift. If $v\ne0$ the lifted velocity has
strictly positive projection on $O_0v$. This contradicts
closure of the lift and completes the induction.
\end{proof}

\subsection{Compact slices through the observed regions}\label{s:graphs}

We need a version of the Cauchy surface extension problem
\cite{BS} with room for many disjoint regions at different
optical scales. For each finite history we can put the final optical
ball on a compact spacelike Cauchy surface on which the original
harmonic time is constant near that ball. To see this, at each
step centre a cutoff at the retained position in the incoming
chart, one on radius $Q^2$ and zero outside $2Q^2$. Multiply
the elapsed time of this step by the cutoff, adding the result
to the preceding graph on its horizontal region. The slope in
the optical metric is at most $C/Q$, since the duration is at
most $C Q$ and the speed is bounded. The next cutoff projects
strictly inside the plateau by \eqref{e:projection-size}.
Increase the power in the radii to cover any specified polynomial
ball. All charts used for the cutoffs are embedded by
Lemma~\ref{l:embedded}. The first graph joins a small positive
regular collar outside the working region.

For finitely many positions at a common final time take the
maximum of the graphs and smooth in the original labels. Below
the maximum the normal domains agree by the preceding uniqueness
argument. There is a strict extension past this finite graph.
Local convolution on a sufficiently small scale preserves the
strict spacelike inequality, by convexity of the allowed slopes
at each point and continuity of the metric. It leaves the
horizontal regions unchanged after a slight shrinkage. The
same construction, multiplying the added heights by fractions
of the elapsed times while keeping the preceding plateaux,
sweeps a compact regular region from the initial surface.
The resulting surfaces are Cauchy in a common development.
There is a common patch in the regular collar on which to
test local Killing data in Section~\ref{s:joint}. Indeed the
starting balls stay outside $|\cos\xi_1|<\sigma$ by
\eqref{e:torus-entry}, and even the first cutoffs of polynomial
radius have coordinate size $o(\sigma)$ by \eqref{e:torus-scales}.

\subsection{Elapsed depth}

At each normal label set
\begin{equation}\label{e:depth}
   \cx=\cx_0+\int_0^t h\,\dd t,\qquad \cx_0=Q_0/\MM .
\end{equation}
The integral is invariant under the constant changes of time
unit. Let $h_K=1+u+1/u$ and $\mathcal T=h_K H$ in the current
step. We use the following bounds, also on a step ending in
\eqref{e:angle-stop},
\begin{equation}\label{e:time-compare}
 \begin{gathered}
 c\Xi\le\mathcal T\le C u^2\Xi,\qquad
      \mathcal T+a\le C u a\le C Q/B_*,\\
 \frac{Q}{C\MM}\le\cx\le C Q\mathfrak r(Q)^{2\omega}\le C Q^{1+2\gamma_0}.
 \end{gathered}
\end{equation}
Indeed $1/4\le h/h_K\le2$ in the step, so the first line from
\eqref{e:choice} gives the second by summation of
$Q_+-Q=\MM\Xi$.

\subsection{Free fall at a given limiting position}\label{s:geodesic}

In an infinite record the original harmonic time tends to
infinity. In fact the successive positive units have ratios
between $1/P(V)$ and $1+O(e^{-c\Xi})$. They are bounded above,
and each normalized duration is at least $d$. On any finite
prefix take the last event at the retained normal label $o$.
Trace all causal geodesics from there backwards with three-velocity
in the closed unit ball in the normal frame. They reach the
initial slice in the interior of the available domains. The
map from final velocity to initial velocity is a continuous
map of the closed ball preserving its boundary. In a continuous
orthonormal frame along the past domains, the flow to intermediate
times provides a homotopy of pairs to the identity. Its relative
degree is one, and the boundary map also has degree one. Thus
any prescribed initial three-velocity in the initial frame,
including a null direction, is achieved. One may even prescribe
a continuous field $v_0(x)$ in the closed ball, to be evaluated
at the point of launch. First take values strictly inside.
Subtract the prescribed value at the launch point from the
initial velocity map. Multiplying the term subtracted by
a factor from zero to one preserves nonvanishing on the
boundary and hence degree one at zero. Approximate a general
prescription by $(1-1/j)v_0$ and use compactness. Throughout
we divide spatial momentum by normal energy, so the maps
extend continuously to the sphere.

Pass to a convergent subsequence of initial events and use
continuous dependence on every finite prefix. The strict margins
are uniform for a fixed prefix. More explicitly, a causal
curve traced back through step $i$ travels at most $C H_i$
there, and each subsequent such displacement is multiplied by
the intervening factors in \eqref{e:projection-size}. Since
$H_i\le C Q_i$, $Q_{i+1}\le1.001 Q_i$ and each factor is
at most $e^{-0.4\Xi_i}$, the whole tail stays within $C'Q_i$
of $o$ in the current chart. Its projected diameter in initial
coordinates tends to zero. We obtain a geodesic traversing
the record with limiting spatial label $o$. The same comparison
applies to any causal path through these regions with this limit
and the indicated margins.

Let $E$ be normal energy for affine parametrization and $v$ the
three-velocity. The normal component of the geodesic equation
gives, along the path in current time,
\begin{equation}\label{e:affine}
 \frac{\dd}{\dd\tau}\log E=-k(v,v)-A\cdot v,\qquad
 \frac{\dd}{\dd\tau}\log(N/E)=-h+k(v,v)+2 A\cdot v .
\end{equation}
At both Kasner ends $k_{\max}\le h/3$, hence throughout the
model by linear interpolation. The model $h$ is at least one
in incoming units. The errors in \eqref{e:physical-window}
are small, and $N$ and $N/E$ decrease by at least a factor
$e^{-cH}$ across a step. A change of units costs at most
$P(V)$. Therefore the sum of the affine lengths
$\int (N/E)\,\dd\tau$ is finite. This includes proper time
for a unit timelike tangent.

By Lemma~\ref{l:read} each transition yields exactly one
passage and, for $u<2$, an ending, with exponentially small
errors in \eqref{e:readings}. Waits yield neither. Moreover
$|\II|\to\infty$ all along the path, since the lapse in
successive units goes to zero faster than any inverse power
of $Q$ by \eqref{e:increments} and \eqref{e:affine}.
In particular these paths have no regular continuation past
their finite affine endpoints.

On a time level measure lengths in the optical metric in
units of the central $h$, namely
$h(t,\xi)^2 N(t,\cdot)^{-2}\gamma(t,\cdot)$ for centre
$\xi$. There is a fixed $C$ such that all geodesics obtained
by the limiting construction of Section~\ref{s:geodesic}
satisfy
\begin{equation}\label{e:arrival}
       \dist_{t,\xi}(x(t),\xi)\le C(1+\cx(t,\xi))^2
                         \qquad(0\le t<\infty).
\end{equation}
Indeed on a finite prefix put the remaining spatial trace
of the curve on the slice at $t$ and use its length.
At an earlier time in the same step the optical norm of a
fixed tangent can only decrease, by positivity of $\cG(k)$.
Across a whole intervening step it gains $C'e^{-.49\Xi}$
by \eqref{e:physical-window} and the entry bounds.
Use $h_K$ times the incoming unit on each step. The changes
of these units cost only a bounded factor across each seam.
Thus the remaining trace costs at most $C' Q$ at time $t$,
summing $\mathcal T$ with the intervening gains as in
Section~\ref{s:geodesic}. The estimate survives the limit.

The distance here is intrinsic to the developed label slice.
A path of length up to twice the right side of
\eqref{e:arrival} starting at $\xi$ lifts into the embedded
interior of the current chart. In fact \eqref{e:radial-J}
bounds its lifted radius by a polynomial in $Q$ as in the
loop argument of Lemma~\ref{l:embedded}. This is much less
than $A_Q$. At a seam use either chart. Thus the distance
test uses only regular interior regions. Conversely any
geodesic satisfying the test throughout has limiting position
$\xi$ by the contraction of the projections. It sees the
same cuts and satisfies the same model estimates, since any
of these polynomial enlargements lies inside the controlled
domains. Include all such geodesics as associated observers.

\subsection{The spacetime seen at a transition}\label{s:models}

We give a single normalization even for unbounded $u$.
Set $\kappa=u+1/u$, $\beta=2/\kappa$ and $v=\kappa(\tau-T)$.
At the event on the geodesic at time $T$, write $N_*$ for the
lapse in incoming units. Take length unit $N_*/\kappa$ and
on this slice use $I_T(z/\kappa)$ centred at the event,
reversing an axis if needed for the positive bracket. Transport
these spatial coordinates by the normal flow. Put
\[
  \omega_1=\dd z^1-\tfrac{\beta}{2}
                   (z^2\dd z^3-z^3\dd z^2),\qquad
                              C_v=\cosh(\beta v).
\]
In these units the model is
\begin{equation}\label{e:normalized-model}
 \g_u=-e^{-2v}C_v\,\dd v^2+C_v^{-1}\omega_1^2
      +C_v\big(e^{-2gv/\kappa}(\dd z^2)^2+
                             e^{-2uv/\kappa}(\dd z^3)^2\big).
\end{equation}

\begin{proposition}\label{p:models}
At successive transitions put $L'=\Lambda_5(Q)$. For every fixed
reserved order $j$ the rescaled metric differs from
\eqref{e:normalized-model} in $C^j$ by at most $e^{-c_j\eta}$
on the embedded boxes
\[
                   |v|\le L',\qquad |z|\le e^{20L'} .
\]
The geodesic stays in this box over the displayed times.
The length units tend to zero. The models have limits on
compact sets also at $u=1$ and $u=\infty$, the latter being
flat.
\end{proposition}

\begin{proof}
The time range is inside the two long wings.
Lemma~\ref{l:embedded} and \eqref{e:radial-J} give the coframe
at $v=0$ with the asserted accuracy after accounting for
$D_i\log N=A_i$. Indeed the radial matrix is exactly the
Heisenberg coframe in the model. The variation of $N/N_*$
on this slice is exponentially small by integration along the
radial lines. All fixed order differentiated bounds follow from
the same variation equations. Integrating
$\Omega'=k\Omega$, $\ell'=-h$ gives \eqref{e:normalized-model}
since $k_*=(-x,x-g,x-u)$ and $x=\tanh(\beta v)$.
In the comparison the coefficients divided by $\kappa$ are
bounded. The frame and inverse in the new coordinates cost at
most $e^{C L'}$, first at the central slice and then by transport.
Convert spatial variations to frame derivatives and differentiate
the transport equations by induction. At each fixed order the
additional factor is at most $e^{C_j L'}$, absorbed since
$L'=o(\eta)$. Time derivatives use \eqref{e:sym}. One may
reserve $j$ by taking $l>2j+10$ in Proposition~\ref{p:window}.

For the curve, the model causal inequality bounds
$|\dot z^2|+|\dot z^3|$ by $2e^{2L'}$ and
$|\omega_1(\dot z)|$ by $e^{3L'}$ in $v$ time. The same bounds
with a fixed extra factor hold for the true cones by the
inverse frame estimate. Integrate the last two coordinates
first, then the first. Starting at zero one stays strictly
inside the box. The length assertion follows from
\eqref{e:affine}. At $u=\infty$ the limit is
$e^{-2v}(-\dd v^2+(\dd z^3)^2)+(\dd z^1)^2+(\dd z^2)^2$,
and $u=1$ is regular in the formula.
\end{proof}
\section{The incident angle in the original spatial coordinates}
\label{s:angle}

The inverse branches of \eqref{e:map} are nonexpanding. Therefore
\eqref{e:point-law} already gives a shadowing angle for every
infinite record, by pulling back the last observed ratio and
taking a limit. The distribution of this angle in physical space
is more delicate. In one step its error can be much larger than
the separation in original coordinates of positions that can
still be compared. We will improve the readout of the incident
velocities until the error is smaller than this separation.

\subsection{Depth and a local comparison principle}

Fix a desired H\"older exponent $0<\alpha_*<1$ for the first
derivative of a spatial change of coordinates. Choose
$\varpi=(1-\alpha_*)/10^4$ and $r_*=\lceil 1/\varpi\rceil$.
All physical derivative orders can depend on these constants.
Recall the depth $\cx$ and step duration $\mathcal T$ from
\eqref{e:depth}--\eqref{e:time-compare}. By choosing $B_*$ last among the large constants,
$\mathcal T/\cx$ can be made less than $\varpi^2/10$. On the entire interior in use we
can take one value $\mathsf h$ representing the depth, with
$\mathsf h/\cx\in[1-\varpi^2,1+\varpi^2]$. Use the depth at the block
centre on entry. The relative variations of earlier depth
increments are summably small by \eqref{e:physical-window} and
nesting.

Put
\begin{equation}\label{e:jet-scales}
 n=\lceil\mathfrak r(\mathsf h)^3\rceil,\qquad
 b=10^4\mathsf h/n,\qquad E=e^{-b},\qquad L_0=10^4 n .
\end{equation}
Then $b=o(a)$, $L_0=o(J)$, and
$P(L_0+Q^{6\zeta})=o(b)$ for all the fixed polynomials required
below. Indeed $\mathfrak r(\mathsf h)\ge c\mathfrak r(Q)$,
so $b/a\le C\mathfrak r(Q)^{-2+2\omega}$. Also
$\mathfrak r(\mathsf h)\le C Q^{\zeta(1+2\gamma_0)}$
and $b\ge c\Lambda_3(Q)$ by \eqref{e:time-compare}.
The polynomial bounds follow on choosing $\zeta,\gamma_0$
small, with $\gamma_0\ll\zeta$. We record for later use
\begin{equation}\label{e:late-accuracy}
  \mathfrak l\ge j\quad\Longrightarrow\quad
  Q\ge c j/\mathfrak r(j)^{2\omega},\qquad
                  \Lambda_5(Q)\ge c\Lambda_6(j).
\end{equation}
Use $\mathfrak l\le1.35\cx$ proved below and consider
$Q\le j$ and $Q>j$ separately.
Call a time a \emph{wing time} if the step is a wait or if
$|c_*|\le e^{-100b}$ in \eqref{e:pulse}. Both endpoints are
wing times. On the wings the actual velocities have simple
spectrum, with inverse gaps bounded by a polynomial in $V$.

A second depth measures the cost of a derivative back in the
original coordinates. Set
\begin{equation}\label{e:stretch}
 \mathfrak l=\cx_0+\int_0^t (h+\max(0,k_{\max}))\,\dd t,\qquad
              \cx\le\mathfrak l\le1.35\cx .
\end{equation}
Here $k_{\max}$ is the largest eigenvalue. The upper bound follows
from the same convexity as in \eqref{e:affine}. When a large
part of the elapsed depth was spent close to the flat Kasner
points this bound improves almost to equality on the left.

Here is the local assertion proved in
Sections~\ref{s:axis}--\ref{s:wing-proof}. Stating it first
will explain the required precision. The axes of a step use
the incident ordering, with any permutation accompanied by
signs preserving orientation.

\begin{proposition}[Corrected velocities]\label{p:wing}
After the additional spatial exclusions allowed in
Proposition~\ref{p:sampling}, each evolved block carries on its
wings in $|x|\le1.2L$ velocities $\bar v$ with the following
properties. For the actual spectrum $\nu$ in the indicated order,
\begin{equation}\label{e:wing}
 \begin{aligned}
 |\bar v-\nu|&\le E,\qquad
 |\bar v^t\mathsf G\bar v|\le e^{-(2-30\varpi)\mathfrak l},\\
 |\bar v(\tau_2)-\mathsf S_{21}\bar v(\tau_1)|
            &\le e^{-(2-30\varpi)\mathfrak l(\tau_1)},\qquad
 |\bar v|_{D,r_*}\le e^{o(\cx)} .
 \end{aligned}
\end{equation}
Here $\mathsf S_{21}$ is \eqref{e:reflection} if the times
straddle a transition, the identity otherwise. The comparison is
at fixed normal label. At a common wing event two computations
in the same spectral order and units agree to
$e^{-(2-30\varpi)\mathfrak l}$ if they overlap on a neighbourhood
containing an optical ball of sufficiently large polynomial
radius in the two values of $V$. Here the units are normalized
by the common $h$ and the radius is taken large enough to
contain the segments of Section~\ref{s:segment} with a margin
of one.
If both computations use a distinguished slow axis, this axis
must agree.
\end{proposition}

The initial readout $Z_0$ can be taken from $d_{\rm f}$
in initial time units by a single formula on the entire torus.
As established in Section~\ref{s:wing-proof},
\begin{equation}\label{e:initial-Z}
      \|Z_0-\nu_{\rm seed}\|_{C^{r_*}_\xi}\le e^{o(a_0)} R^{-2},
             \qquad y_0=(Z_0)_3/(Z_0)_2 .
\end{equation}

\subsection{Undoing a finite record}

Let $A_*$ be the product of reflections and permutations already
passed and $\lambda'$ the positive time scale in original units,
so $\dd\tau=\lambda'\dd t$. On a wing undo the previous operations
by putting
\begin{equation}\label{e:undo}
                        Z=A_*^{-1}\lambda'\bar v .
\end{equation}
Each of $(\lambda')^{\pm1},|A_*^{\pm1}|$ is bounded by
$e^{o(\cx)}$, since the log cost is $O(\log Q)$ per step by
\eqref{e:increments}, \eqref{e:time-compare}. At a seam the
two sides are common wings. If both use a distinguished axis
it agrees by the time fraction criterion below. At the initial
surface we have the common formula \eqref{e:initial-Z}.
Consequently changes of $Z$ within each step and at each seam
are bounded by $e^{-(2-35\varpi)\mathfrak l}$ using the lesser
stretch depth. Stop with the last value or take the limit, denoted
by $Z_f$. Summation gives
\begin{equation}\label{e:limit-Z}
 |Z_f-Z|\le e^{-(2-40\varpi)\mathfrak l},\qquad
 |Z_f^t\mathsf G Z_f|\le e^{-(2-40\varpi)\mathfrak l_{\rm end}},
\end{equation}
where the second estimate uses the isometries of $\mathsf G$.
These bounds also apply to any allowed finite prefix and to
the points in its strict interior. We use infinity for the
final depth of an infinite record.

Put $y=(Z_f)_3/(Z_f)_2$. Keeping these two components fixed,
project to the null cone by changing the first component at cost
$O(e^{-(2-40\varpi)\mathfrak l_{\rm end}})$, since the initial
pair of negative velocities stays away from zero. Multiplication
of this null vector by $A_*/\lambda'$ at any wing recovers
$\bar v$ to $e^{-1.6\cx}$. Since $b\gg\Lambda_4(\cx)$, the
inverse polynomial margins in the ordering and at $u=2$
verify the actual branch at every step. Even the last outgoing
ratio exceeds one by at least an inverse polynomial in the
last incoming $V$. The exact iterates of $y$ under
\eqref{e:map}, with identity in waits, thus follow the observed
branches and are within $e^{-\Lambda_4(\cx)}$ of the true
spectral ratio at every entry and exit.

\subsection{Compatibility of independent histories}\label{s:compatibility}

Suppose a point lies inside the evolution regions of two
records, with all the preceding comparisons valid there.
Compare the first exit at a time $t$ also covered by the
second history. This time is on a wing of the second history.
Indeed the physical bracket in the initial Fermi frame at
the first exit is at most $e^{-a/4}$ in its units by
\eqref{e:exit-b}, \eqref{e:exit-o} and the rotation bound
\eqref{e:initial-frame} below. In the other step the bound
becomes
\[
       P(V+V')\big(e^{-a/4}+e^{-a'/3}\big).
\]
The unit ratio is controlled by the common $h$. Both $a,a'$
dominate both values of $b$ at this depth by
\eqref{e:time-compare}. Comparison with \eqref{e:pulse}
therefore puts the second time on a wing. The required common
neighbourhood is available on strict interiors by nondecrease
of optical length and the large margins, lifting locally as
in Section~\ref{s:geometry}.

There is an intrinsic way to verify that the two products
$A_*$ agree. Follow the normal at the point to $t$.
On every completed pulse Lemma~\ref{l:read} gives exactly one
passage and records the choice of branch by the presence of
an ending. All these events are strictly between the wings.
An unfinished pulse at $t$ has contributed its full prescribed
list or the empty list. The ordered lists on the same physical
curve thus determine the same product. If both readouts use
a distinguished axis, it accounts for more than $0.88$ of the
elapsed depth for each computation. During this portion $k/h$
in the original frame is close to minus the projection onto
that initial axis by Section~\ref{s:axis}. Two different such
axes cannot have these overlapping time fractions.
The common wing assertion therefore compares the two values
of \eqref{e:undo} at $t$. In particular two finite prefixes
ending at different times on that normal yield values differing
by at most $e^{-(2-45\varpi)\mathfrak l(t)}$, taking $t$ to
be the earlier end. This follows by summing from $t$ in the
longer prefix. The same argument applies when the earlier end
is the initial slice.

\subsection{An extension through all the gaps}

The following argument gains a derivative of the limiting
angle and almost one more. It uses high derivatives of each
readout separately and only values for the comparison of
two readouts.

\begin{proposition}\label{p:angle}
There are functions $\mathcal Z$ and $Y=\mathcal Z_3/\mathcal Z_2$
on the torus, with
\begin{equation}\label{e:extension}
 \begin{aligned}
 \|\mathcal Z-Z_0\|_{C^{1,\alpha_*}_\xi}
         +\|Y-y_0\|_{C^{1,\alpha_*}_\xi}&\le e^{-c_{\alpha_*}\cx_0},\\
 |\mathcal Z(\xi)-Z_f|+|Y(\xi)-y|&\le e^{-1.7\cx_{\rm end}}
 \end{aligned}
\end{equation}
at the label $\xi$ of every record. Also $|y-y_0|\le
e^{-1.6\cx_0}$. In particular $Y=y$ on infinite records. On \emph{every}
record, including one which stops, the exact iterates starting
at $Y(\xi)$ follow all the observed branches and differ from
the true spectral ratios at entry and exit by at most
$2e^{-\Lambda_4(\cx)}$.
\end{proposition}

\begin{proof}
For each integer $j\ge j_0=\lfloor\cx_0\rfloor$ take the set
$K_j$ of positions admitting a record through stretch depth
$j$. At such a point choose a witnessing record and cut it
at the last exit of stretch depth at most $j$, or at the initial
slice if there is none. In a ball of coordinate radius
$10r_j$, $r_j=e^{-(1+\varpi)j}$, use the same prefix and the
same exit time to form a local function $Z_{j,\xi}$ by
\eqref{e:undo}, using $Z_0$ on the initial slice.

Here are the domain and derivative estimates for this operation.
In the initial Fermi frame in original units put $F_D=D^{-1}$,
so $\partial_{\xi^a}=(F_D)_{ai}D_i$. The row equation
$F_D'=F_D\cG(k)$ gives a propagator of norm at most
$\exp(\mathfrak l(t)-\mathfrak l(s))$. The cost at the initial
surface is $O(R)=e^{o(\cx_0)}$. At every step the relative
variation of the integrand defining $\mathfrak l$ on the
evolution ball is $O(e^{-\eta/3})$, up to a polynomial in $V$.
Thus the straight segments in the chosen ball lift inside all
the previous charts. Indeed while a lift exists, its incoming
optical length at every stage is at most
\[
          C r_j\,\exp((1+O(\varpi^2))j+o(j))\ll 1
\]
by the propagator bound, including unit changes.
At entry this is comparable to parameter length and the
chosen point is in the strict interior of the evolution ball.
Continuation by local inverses proves the assertion. This works
across the edges of the sampling cubes, also for the first
charts on the torus. On the lifted ball the stretch depth of
the cut is between $(1-4\varpi^2)j$ and $(1+4\varpi^2)j$
by the small relative increment and the uniform model bounds.

For $1\le i\le r_*$,
\begin{equation}\label{e:old-derivatives}
    |\partial_\xi^i Z_{j,\xi}|\le e^{i(1+\varpi)j}
\end{equation}
on this ball. To check this, the fixed optical derivatives of
$k$ in the initial frame are bounded by $h e^{o(\cx)}$ in
original units by \eqref{e:physical-window},
\eqref{e:initial-frame} and the unit bounds. Inductively
$|\partial_\xi^i F_D|\le e^{(i+1)\mathfrak l+o(\mathfrak l)}$.
In fact in the differentiated equation the term with all
derivatives on $F_D$ uses the same row propagator. Each other
term is $\partial_\xi^l F_D\,\partial_\xi^{i-l}\cG(k)$ with
$l<i$. Expanding the second factor using $\partial_\xi=F_D D$
requires only lower derivatives of $F_D$ and gives a bound
$h e^{(i-l)\mathfrak l+o(\mathfrak l)}$. Integration gives the
claim since $\int h\,\dd t\le\mathfrak l$. The same expansion
on $\bar v$ at exit, using its separate bound in \eqref{e:wing},
proves \eqref{e:old-derivatives}.

Choose a maximal $r_j$-separated subset of $K_j$, using one of
these local functions at each centre. On the $r_j$ neighbourhood
of $K_j$ average the functions by a smooth partition of unity
subordinate to the balls of radius $4r_j$. Scaled fixed bumps
equal to one on radius $2r_j$ and division by their sum give
bounded overlap and derivative costs $C_i r_j^{-i}$. Call
the result $F_j$, taking $F_{j_0}=Z_0$. For neighbouring levels
the local maps whose domains meet are comparable at every
point of the overlap by Section~\ref{s:compatibility}.
Indeed both prefixes there are valid in the interiors used
for \eqref{e:wing}, whether the point itself was retained
or not. Their earlier stretch depth is at least
$(1-4\varpi^2)j$. The same comparison with a witnessing record
at the point shows that on $K_j$ the averaged value differs
from its $Z_f$ by at most $e^{-(2-55\varpi)j}$.

Cut off $F_{j+1}-F_j$ by a smooth function equal to one within
$r_{j+1}/8$ of $K_{j+1}$ and supported within $r_{j+1}/2$,
with derivative
bounds $C_i r_{j+1}^{-i}$. One may convolve the indicator of
a smaller neighbourhood with a scaled bump. Both averages
are defined there by nesting. Extend the product $G_j$ by
zero, using zero also if $K_{j+1}$ is empty. We have
\[
 \|G_j\|_\infty\le e^{-(2-60\varpi)j},\qquad
 \|G_j\|_{C^{r_*}}\le e^{r_*(1+2\varpi)j}.
\]
Interpolation at order $1+\alpha_*$ gives a summable bound
$e^{-c_{\alpha_*}j}$ since
\[
 (2-60\varpi)\big(1-(1+\alpha_*)/r_*\big)>
                            (1+\alpha_*)(1+2\varpi).
\]
Thus $\mathcal Z=Z_0+\sum_{j\ge j_0}G_j$ has the claimed regularity.
Its partial sums telescope at every position through the last
level present there. For a given finite record cut the sum at
$\lfloor\mathfrak l_{\rm end}\rfloor$ and bound the remaining
tail in supremum norm. For an infinite record take the limit.
The ratio of the third component to the second gives $Y$,
with \eqref{e:extension}. The estimate on $y-y_0$ follows from \eqref{e:limit-Z}
and the bounded initial denominator.

Finally project $\mathcal Z$ to the null cone by changing only
its first component, just as for $Z_f$. At a finite end the
two projections differ by at most $C e^{-1.7\cx_{\rm end}}$.
At each earlier wing $A_*/\lambda'$ costs only $e^{o(\cx)}$.
The projected vector therefore recovers the same branch there,
with the stated accuracy. This permits a single spatial function
to be used even when the stopping times are different.
\end{proof}
\section{From arithmetic to volume on the torus}\label{s:volume}

We now use Proposition~\ref{p:angle} simultaneously on all the
initial charts. This will also give a common spatial coordinate
for comparing the records of different developments.

\subsection{A single interval for the initial angles}

Write $m_d$ for normalized initial volume at the datum $d$
and $B$ for the union of the initial sampling balls. On the torus
Proposition~\ref{p:angle} and \eqref{e:seed-slope} give
\begin{equation}\label{e:linear-angle}
              Y=\varphi+\lambda F+O_{C^{1,\alpha_*}}(\lambda^2).
\end{equation}
Choose an all-ones continued fraction cylinder $I$ containing
$[\varphi-C\lambda,\varphi+C\lambda]$ in its interior, with
$C$ large and $|I|$ comparable to $\lambda$. Its rank $r$ is
comparable to $a_0$. Indeed the denominators are consecutive
Fibonacci numbers and the tail of $\varphi$ is fixed in the
interior. Consecutive lengths have ratio bounded away from zero.

For any Borel set $E$ we have
\begin{equation}\label{e:volume-angle}
             m_d(B\cap Y^{-1}E)\le C |E\cap I|/\lambda .
\end{equation}
To see this, split $\max_i|\cos\xi_i|\ge\sigma$ into dyadic
ranges $[s,2s]$, $s\ge\sigma/2$. If $|\cos\xi_j|\ge s$,
the derivative of $Y$ in this direction has absolute value
at least $c\lambda s$ on a bounded number of monotone strips.
Each of the other two coordinates has range of length $O(s)$.
Integration gives $C s |E\cap I|/\lambda$. Sum over $j$ and
$s$, using the uniform bound for the metric density. The use
of all three nonzero coefficients in $F$ removes any loss at
the extrema as $\sigma\to0$.

We will find a Borel set $\mathcal A\subset I$ of irrationals,
independent of the datum, such that
\begin{equation}\label{e:safe-angle}
 |I\setminus\mathcal A|\le C\lambda e^{-cQ_0^{5\zeta}},\qquad
     Y(\xi)\in\mathcal A\ \Longrightarrow\
                 \text{no record at $\xi$ stops}.
\end{equation}
Here the extension through the gaps is particularly useful.
By Proposition~\ref{p:angle} even a finite history can be
tested on the exact iterates of $Y(\xi)$.

\subsection{Large digits and small gaps}

Write $Y(\xi)=[a_1,a_2,\ldots]$ and
$Y_j=[a_j,a_{j+1},\ldots]$ for irrational $Y(\xi)$.
In this subsection only, a subscript on $a$ starting at one
denotes a digit. Fix a sufficiently large $C_0$. We claim
that a stop \eqref{e:angle-stop} in era $j$ requires failure
of the prefix condition
\begin{equation}\label{e:prefix}
  \sum_{i=1}^n \log^2(2+a_i)\le C_0 n,\qquad
                  a_n\le e^{Q_0^{5\zeta}}(1+n)^2
\end{equation}
at some $n\le j+3$.

To prove the claim put $D_j=10+\sum_{i=j}^{j+3}a_i$. At every
transition of era $j$ and just after it the exact iterates have
$V\le C D_j$. Indeed they are integers plus $x=1/Y_{j+1}$
or the next complete quotient. To control $(1-x)^{-1}$ when
$a_{j+1}=1$ use the following digit. This accounts also for
the two sides of the pole at two. The same bounds with a
constant factor apply to the accepted model ratios by the
exponential errors in Proposition~\ref{p:angle}. At the last
step a stop implies $V$ of the outgoing exact iterate is at
least $\mathfrak r(Q_+)^\omega/2$, using distances to the poles if
necessary.

Let $b'=Q/a$ in the spatial notation and $s=\Xi/a\le1$.
At an accepted step,
\[
 b'_+\le\max\{b'e^{-\theta s/4},B_*(C D_j)^k\},\qquad
               \log(Q_+/Q)\ge s/(2b').
\]
This follows from \eqref{e:restart-scale} since
$B_*\gg\MM/\theta$. At least one $s$ in each completed era
is $\ge1/2$, at the last transition. Thus if
$l_j=\log(b'/B_*)$ on entry to the era and
$H_j=k\log(C D_j)$, then
\[
 l_{j+1}\le\max(l_j-\theta/8,H_j).
\]
Within the era $b'\le B_* e^{\max(l_j,H_j)}$. Under
\eqref{e:prefix} through $N+3$ we have
$\sum_{j\le N} H_j^2\le C_1(N+3)$. For any large fixed $M$,
indices with $l_j>M$ lie either in the first
$1+8(l_1)_+/\theta$ positions or within $1+8H_i/\theta$
steps after an $H_i>M$. Taking $M$ large, at least
$N/2-C(1+\log Q_0)$ completed eras have both $l_j,H_j\le M$.
Each increases $\log Q$ by at least $1/(4 B_*e^M)$. It follows
that in era $j$
\begin{equation}\label{e:era-growth}
          Q\ge Q_0\exp\big(c(j-C'(1+\log Q_0))_+\big).
\end{equation}
The first bound of \eqref{e:prefix} gives
$\log D_j\le C\sqrt{j+3}$, so $C D_j<Q^{\gamma_0}/2$
once $Q_0$ is large. Also $1+j\le C\log Q$ by
\eqref{e:era-growth}. Hence the second bound gives
$C D_j< e^{2Q_0^{5\zeta}}(\log Q)^3/2$. Together these
give $C D_j<\mathfrak r(Q)^\omega/2$. This proves the claim
without any upper bound on the waiting time.

For uniform measure on a cylinder the next fractional tail
has density between $1/4$ and $4$, since an inverse branch
has absolute derivative $(q+q'x)^{-2}$, $0\le q'\le q$.
In particular $X=\log^2(2+a_{\rm next})$ has conditional tail
at most $C e^{-\sqrt t}$ at $t$. For $s=1/(2\sqrt n)$,
\[
  \mathbb E(e^{sX}\one_{\{X\le n\}}\mid\text{prefix})\le1+C s
\]
by $e^{sX}-1\le s X e^{\sqrt X/2}$ on that event.
Iterate the bound and use the exponential Markov inequality,
adding the probability of any $X>n$. Thus for normalized length
on $I$, the probability that the first inequality in
\eqref{e:prefix} fails at $n$ is at most $Ce^{-c\sqrt n}$.
It cannot fail before $r$, and the deterministic ones are
absorbed in $C_0 n$. For the second inequality the conditional
tail bound gives $C e^{-Q_0^{5\zeta}}(1+n)^{-2}$. Summing
over $n$, the angles which fail at any rank cost at most
$C\lambda(e^{-c\sqrt{a_0}}+e^{-Q_0^{5\zeta}})$ in length.

\subsection{Approaches to rational parameters}

Group stops \eqref{e:divisor-test} by $Q\in[L,2L)$,
$L=2^j Q_0$. With $s=5\zeta$, the exact iterate at the
last entry satisfies
\begin{equation}\label{e:rational-last}
  |Y_h-k'-l'/m'|\le2e^{-L^s},\qquad
    |l'|,m'\le(2L)^s,\quad m'\ge1 ,
\end{equation}
where $h, k'\le1+C L^{\rho_0}$, $k'\ge0$. This uses
Proposition~\ref{p:angle} and the small variation of the
incoming spectrum in the block.

Under normalized length on $I$ and for $h>r$ the conditional
density of $1/Y_h$ given the earlier digits is at most four.
For $h\le r$ set $a'=r-h+1$. If $a'>C_2\log L$, the quotient
$Y_h$ is within $C e^{-c a'}$ of $\varphi$ and $k'=0$.
The quadratic integer inequality for $\varphi$ then excludes
\eqref{e:rational-last} for large $C_2$. Otherwise the extra
conditioning on $a'$ ones costs at most $C e^{C a'}\le C L^C$
in density, by the Fibonacci formula and bounded distortion.
Summation over $h,k',l',m'$ gives angle length at most
$C\lambda L^C e^{-L^s}$. Exclude all these intervals for
each dyadic $L$. The sum is at most $C\lambda e^{-cQ_0^{5\zeta}}$.
Take $\mathcal A$ to be the remaining irrationals in $I$
satisfying \eqref{e:prefix} at every rank. This proves
\eqref{e:safe-angle}.

We can also keep the iterates a small distance from any
fixed finite set $P\subset(1,\infty)$, a freedom used below
for geodesics. In era $j$ require
\begin{equation}\label{e:avoid-K}
       \dist(m+1/Y_{j+1},P)\ge\lambda^2/(1+j)^2
                           \qquad (m=1,2,\ldots).
\end{equation}
Only a bounded number of integers matter. For ordinary
length on $1<Y<2$ the density of $1/Y_{j+1}$ is at most
four by the cylinder estimate. The total extra length
excluded even on this larger interval is $O_P(\lambda^2)$,
absorbed in \eqref{e:safe-angle}. Use this restriction in
the definition of $\mathcal A$.

\subsection{A dichotomy for every datum}\label{s:dichotomy}

To retain information about the volume after a perturbation,
let $\mu$ be the sum of the projections in
Proposition~\ref{p:sampling}, including stopped records,
weighted by the coordinate volumes of the initial balls.
Write $\dd\xi$ for normalized coordinate volume. On each ball
the corresponding summand has density at most
$1+C e^{-c\Lambda_3(Q_0)}$ and average density at least
$1-C e^{-c\Lambda_3(Q_0)}$. Thus $\dd\mu/\dd\xi\ge1/2$ on $B$
except on a set of volume at most $C e^{-c\Lambda_3(Q_0)}$, by
bounded overlap. Remove the labels with $Y\notin\mathcal A$
using \eqref{e:volume-angle}. The largest loss is now the
$O(\sigma)$ of Section~\ref{s:seed-scales}. Take a compact
set $G$ of the remaining labels reached by records, with
arbitrarily small further loss, using compact restriction
in the sampling space. In particular
\begin{equation}\label{e:dominate-reference}
           Y(G)\subset\mathcal A,\qquad
           \one_G\dd\xi\le 2\dd\mu .
\end{equation}

\begin{theorem}\label{t:alternative}
For every datum of the relative open neighbourhood constructed
above there is a compact set $G$ of normal labels of normalized
initial volume at least
\begin{equation}\label{e:torus-loss}
                        1-C e^{-c Q_0^{2\zeta}} .
\end{equation}
Every label has an infinite record containing at least one
transition. Either it has infinitely many transitions or after
finitely many transitions it remains in a nonflat Kasner regime.
The angle $y$ is Lipschitz on $G$ and its pushforward of volume
has density bounded by $C/\lambda$. These assertions
hold also for the restriction of volume to any measurable
subset, without renormalizing.
\end{theorem}

\begin{proof}
Only the description of the two possibilities remains. In the
first case every subtraction reduces the exact angle by one
until the next inversion, so the record has infinitely many eras
and the angle is irrational. In the second case the positive
units and the ratios converge by summability of
\eqref{e:point-law}. The limits are positive and the limiting
ratio lies in $(1,\infty)\setminus\{2\}$, since all future
changes from any late entry are smaller than its inverse
polynomial margins. The rotations at the seams converge as well
by \eqref{e:exit-o}. Section~\ref{s:terminal-tube} gives the
spatial form of the Kasner limit. The density bound follows
from \eqref{e:volume-angle} since $y=Y$ on $G$.
\end{proof}
\subsection{How many launch points are needed?}\label{s:launch-size}

The separation of geodesics can be much more rapid in one
direction than in the other two. Paying the fastest rate
in every direction would give a lower bound of $3/2$ for
the dimension of the launch set. We track the two largest
rates separately, including changes of velocity.

Represent velocity by the closed hemisphere
$w=(v,\sqrt{1-|v|^2})\in S^3$, with the equator describing
light. Put
\begin{equation}\label{e:launch-d}
   d_0=\frac{1+\sqrt5}2,\qquad
   d_1=\sqrt{2-d_1}+\sqrt{3-d_1},\qquad
                 1.694<d_1<1.695 .
\end{equation}
The second equation has just one root between one and two.

\begin{theorem}\label{t:launch}
In a ball of radius $r$ in initial position and $w$, consider
all associated geodesics launched from that ball. The outer
initial volume of labels in $G$ that they reach is at most
\begin{equation}\label{e:launch-mass}
              C r^d \exp\left(-\frac{c|\log r|}
                                      {(\log|\log r|)^4}\right)
             \qquad\text{for sufficiently small } r ,
\end{equation}
with $d=d_0$. For $w_4$ at launch bounded below by a positive
constant one can use $d=d_1$.

Prescribe a Lipschitz field of $w$ at launch. Take just one
geodesic satisfying the prescription per label in any subset
of $G$ of positive outer volume. The set of launch points
has infinite $d_0$-dimensional Hausdorff measure, and infinite
$d_1$-dimensional measure if the chosen geodesics are timelike.
Taking all velocities, the set of initial positions and
directions for light has infinite Hausdorff measure in
dimension $d_0+2$. For particles the set of initial positions
and velocities has infinite measure in dimension $d_1+3$.
\end{theorem}

\begin{proof}
Use $k_+\ge k_2\ge k_-$ for the ordered eigenvalues of $k$
at the event on a geodesic, and put
\begin{equation}\label{e:launch-rates}
    b=k(v,v),\qquad
    A_1=h+k_+,\qquad A_2=\max\{h+k_2,b-k_-\}.
\end{equation}
In this proof all rate integrals use harmonic time, so that
changing units leaves them invariant. We have
$c h\le A_2\le A_1\le C h$. Indeed the model has
$k_2\le0$ and $k_-\ge-h$, with inverse polynomial margins
in $V$ for the latter inequality and for $k_2<0$.
Also $h+k_2\ge(h-k_+)/2\ge h/3$ in the model.
Use \eqref{e:physical-window} for the errors.

\medskip\noindent\emph{Infinitesimal separation.}
In current units and frame the geodesic equation is
\[
 x'=v^i D_i,\qquad
 w'=-K_4 w+b w+\mathcal D(w),\qquad K_4=\diag(k,0).
\]
The spatial components of $\mathcal D$ are
$-A_j-\Gamma_{abj}v^a v^b+(A\cdot v)v_j$ and its last
component is $(A\cdot v)w_4$ by \eqref{e:affine}. In a
step, $\mathcal D$ and its velocity derivatives cost at
most $C(|c_*|+e^{-\eta/3})$, with $c_*=0$ in a wait.

Measure displacements at fixed time in the product of a
spatial optical ball in the units of the central $h$ and
the round velocity hemisphere in the initial Fermi frame.
On a step one may equivalently use the local frame, with
$h_K$ times the incoming unit for the spatial norm, by
\eqref{e:initial-frame}. For a variation $(X^i D_i,U)$ with
$U=\delta w\perp w$, the horizontal equation has linear
part $\cG(k)X$, a bracket term from $X,v$ and the first
three components of $U$. This follows by commuting the
variation and the time derivative in \eqref{e:transport}.
In the pairing of the vertical equation with $U$, the
variation of the coefficient of $w$ drops out. Its
symmetric part on the tangent space is bounded above by
$b-k_-$ up to the error from $\mathcal D$. The forcing
from $X$ costs at most $Ce^{-a/2}|X|$ by
\eqref{e:physical-window}. These equations give the coarse
differential bound
\begin{equation}\label{e:launch-stretch}
                       \|\dd\mathcal F\|\le e^{C(S+1)}
\end{equation}
for the geodesic flow from launch to depth $S$ of the
reference label. Use $h_K|X|+|U|$ and pay a bounded factor
at a seam. This holds also on nearby trajectories until
they leave the enlarged interiors in \eqref{e:arrival}.

Consider now a time interval with $\int A_2=L$, $L\gg1$,
meeting at most two steps with $a\gg L$. In the norm of
$(h_K X,L U)$ the off-diagonal blocks of the variational
equations cost at most $C h/L$. Apart from these terms and
$O(|c_*|+e^{-\eta/3})$ the symmetric part has largest eigenvalue
at most $A_1$ and all others at most $A_2$. Integrating the
rate of a $j$-dimensional volume, $1\le j\le6$, gives
\begin{equation}\label{e:launch-wedge}
   \log\|\textstyle\bigwedge^j\dd\mathcal F\|
       \le\int(A_1-A_2)+j L+C\log L .
\end{equation}
Indeed the rate is the trace on the moving $j$-plane,
and $\int|c_*|$ is bounded. Norm changes at the endpoints
and at a seam cost at most a power of $L$. The same estimates
hold on the equator by extending to the full sphere.

\medskip\noindent\emph{The two rates on the Kasner circle.}
Let $\kappa_0=0$ and $\kappa_1=2(\sqrt{3-d_1}-1)$. For
$(d,\kappa)=(d_i,\kappa_i)$ consider
\[
           B_d=2h-A_1-(d-1)A_2+\kappa b .
\]
On an exact Kasner interval in its positive unit we have
\[
       B_d=u+1/u-(d-1)\big(u+(1+b)_+\big)+\kappa b,
                         \qquad -1-u\le b\le1 .
\]
For $d_0$ the minimum occurs at $b=1$ and equals
$((d_0-1)u-1)^2/u$. For $d_1$ use concavity in $b$.
The endpoint values at $1$ and $-1-u$ respectively are
\[
       \frac{(\sqrt{2-d_1}\,u-1)^2}{u},\qquad
       \frac{((\sqrt{3-d_1}-1)u-1)^2}{u}.
\]
These squares explain both exponents in \eqref{e:launch-d}.
Take for $P$ in \eqref{e:avoid-K} their three zeros,
including the one for $d_0$. By \eqref{e:era-growth} the
era index is $O(\log Q)$, even if a wait never ends.
By Proposition~\ref{p:angle}, on either Kasner side at
large $Q$ the ordered ratio stays at least $c/(\log Q)^2$
from the zeros, allowing for the errors in the model
parameters. Thus $B_d/h\ge c/(\log Q)^4$ on the constant
models there, uniformly also for large $u$.

The integral error in using the two constant ends instead
of a pulse, switching at its centre, is $O(1)$ per step
by \eqref{e:pulse} and \eqref{e:physical-window}. Use the
same $v$ when evaluating the two expressions. Also
$\int h=S+O(1)$ through depth $S$ by \eqref{e:arrival}
and \eqref{e:physical-window}. When $\kappa>0$,
$\int b\le-\log w_4(0)+O(1)$ by \eqref{e:affine} since
the energy is at least the rest mass. As the number of
steps is $O(S^{\rho_0})$, we have proved
\begin{equation}\label{e:launch-budget}
          \int(A_1-A_2)+d\int A_2
                     \le 2S-\frac{c S}{(\log S)^4}
\end{equation}
for sufficiently large $S$.

\medskip\noindent\emph{From separation to a volume bound.}
Set $R=|\log r|$, $L=R^{1/4}$. First carry the given ball
until a representative label reaches depth $\sqrt R$.
By \eqref{e:launch-stretch} all trajectories stay in the
required interiors and fit in a ball of radius
$\rho=e^{-R+C_0\sqrt R}$ in the product norm at that cut,
with fixed large $C_0$. This follows by continuation along
paths from the representative, using the strict margins of
\eqref{e:arrival}.

Starting with this ball repeat the following operation while
$\rho<e^{-\sqrt R}$. In each occupied ball pick one of
the geodesics being counted and advance to the first time
with $\int A_2=L$ on it, integrating from the current cut.
Cover the image by balls of radius $e^L\rho$, retaining only
occupied balls, and use this radius as the next $\rho$.
The number of children needed at this operation is at most
\begin{equation}\label{e:launch-children}
                    \exp\left(\int(A_1-A_2)+C\log R\right).
\end{equation}

Here are details giving uniformity under the successive
choices of representatives. In any one ball all geodesics
have depths at the cut within $O(1)$ of the representative
and comparable $h$. Indeed between a label and its associated
geodesic, $\log N$ varies by $O(1)$ and $h$ by a bounded
factor on the polynomial balls of \eqref{e:arrival}.
The same comparisons hold between the geodesics in a
single ball. Use $\log N=\cx_0-\cx$ on the normals.
Once the depth is at least $\sqrt R-O(1)$, each complete
step has $\int h\gg L$ and $a\gg L$ by \eqref{e:increments}
and \eqref{e:time-compare}. Thus each operation meets at
most two steps of the representative.

The flow over this interval has first and second derivatives
bounded by $e^{CL}$ in fixed size local coordinates at its
ends, on a ball of radius $3\rho$ at the start centred at
the representative. To see this, use radial coordinates
\eqref{e:radial} on small balls in units of $h_K$, and
sphere coordinates. The frame coefficients and their first
two derivatives are bounded in these units by the variation
equation in \eqref{e:radial-J} and \eqref{e:physical-window}.
On time intervals of sufficiently small fixed length in
the same units keep the initial spatial coordinates, using
\eqref{e:transport} to maintain these bounds. The resulting
geodesic equations have bounded coefficients through two
derivatives. Coordinate changes at a new centre compare the
two frames and their first derivatives, with bounded cost
also across a seam by \eqref{e:initial-frame}. Composition
over $O(L)$ intervals gives the claimed bound. The trajectories
stay in these small coordinate regions by continuation, as
$\rho e^{CL}\ll1$. The integrals in \eqref{e:launch-children}
and of $A_2$ change by $o(1)$ between such trajectories,
since ordered eigenvalues are Lipschitz.

It follows that the nonlinear remainder in the image of
the ball is $O(e^{CL}\rho^2)=o(\rho)$. For a linear image
with singular values $\sigma_1\ge\cdots\ge\sigma_6$ the
number of balls needed is bounded by a fixed multiple of
\[
       \prod_i\max(1,e^{-L}\sigma_i)
         =\max_{0\le j\le6} e^{-jL}
                       \|\textstyle\bigwedge^j\dd\mathcal F\| .
\]
Use a rectangular grid along the principal axes. Fixed
changes of radii and recentering at occupied points cost
only a constant. Now \eqref{e:launch-wedge} proves
\eqref{e:launch-children}.

Assign weight one to the first ball and divide each weight
equally among its children. For each final ball of weight
$\omega'$ trace one of its geodesics back through the
construction. Along it, at the final depth $S$,
\[
 S\asymp R,\qquad
 \int A_2=R+O(R^{3/4}),\qquad
 \log(1/\omega')\le\int(A_1-A_2)+O(R^{3/4}\log R).
\]
These follow by summing over $O(R^{3/4})$ operations,
including the initial depth cost $O(\sqrt R)$.
All labels in that ball lie in a single polynomial optical
ball at the final cut, by \eqref{e:arrival} and the depth
comparison above. The connecting paths lift into the
representative's chart by \eqref{e:radial-J}. The optical
volume element in original units is $N^{-2}$ times the
initial one by \eqref{e:transport}, and the unit and its
inverse cost at most $\exp(C S^{\rho_0}\log S)$ over the
history. Thus the initial volume of this polynomial ball
is at most $\exp(-2S+C S^{\rho_0}\log S)$.
By \eqref{e:launch-budget} this is at most
$\omega'\exp(-dR-c'R/(\log R)^4)$. Summation proves
\eqref{e:launch-mass}.

On a Lipschitz graph a cover of the launch points gives
one in the product with radii enlarged by a fixed factor.
Sum \eqref{e:launch-mass} and let the largest radius tend to
zero. In the timelike case a positive outer volume of labels
still occurs for some lower bound on $w_4(0)$ by countable
subadditivity.

For the final assertion, the image under recording
the limiting label and initial velocity contains $G$ times
the corresponding velocity range by Section~\ref{s:geodesic}.
A ball in the product has image of outer product volume
bounded by \eqref{e:launch-mass} times $C r^2$ or $C r^3$.
For particles use a compact ball of velocities in the interior.
\end{proof}
\contentspart{Spatial regularity of the incident angle}
\section{Time spent near each flat Kasner point}\label{s:axis}

We turn to the proof of Proposition~\ref{p:wing}. If $Q$ is
large compared with depth, the auxiliary fields are accurate
enough to compute a long expansion for the velocities. The
opposite situation has a special geometry. In most of the
elapsed depth one optical direction has been contracting much
more slowly than the other two. That direction can change.
We will keep the decay earned by a transverse derivative even
after its reference direction has ceased to be slow.

\subsection{A common frame for the three axes}

Use normal labels. Number the axes by the original Fermi
frame and carry the numbers through all the permutations.
For the moment use time $s=h_K\tau$ on a step, so its length
is $\mathcal T$. Divide the optical fields by $h_K$ in these
units. Choose a large fixed $U_0$. When $u\ge U_0$ let
$\iota$ be the original number of the incident third axis.
Otherwise set $\iota=0$. Keep the four accumulated times
\[
                T_i=\int\one_{\{\iota=i\}}\,\dd s,
                                  \qquad i=0,1,2,3 .
\]
They are defined also at intermediate times. When $\iota\ne0$,
$h/h_K$ in incoming units differs from one by at most $C/U_0$,
and $k_{\max}/h\le C/U_0$. By \eqref{e:time-compare},
$T_0\le C U_0^2 Q/\MM$. Thus for $Q\le 10^{15}\cx$,
choosing $U_0$ large and then $\MM$ large gives
\begin{equation}\label{e:times}
 \left|\sum_{i=1}^3 T_i-\cx\right|\le\varpi^2\cx,\qquad
              \mathfrak l\le(1+\varpi^2)\cx .
\end{equation}

In this section $D,W$ refer to the initial physical Fermi
frame, in the indicated time unit. We first justify comparisons
to this frame on a whole block. Let $L_f$ be the rotation to
the local Fermi frame after restoring original numbering and
continuous signs. For any fixed number $m_0$ of derivatives,
choosing $m>4m_0+100$ in the local proposition, we have
\begin{equation}\label{e:initial-frame}
       |L_f-I|=o(1),\qquad |D^j L_f|\le e^{-a/2}
                              \quad (1\le j\le m_0+5).
\end{equation}
In fact the rotation added at a seam is within $e^{-a-\Xi/25}$
of the identity, at cost at most a polynomial for unit changes.
Its fixed positive order derivatives are bounded by $e^{-0.8a_+}$
in the next chart, by \eqref{e:good-chart},
\eqref{e:convolve} and scaled embedding. For a function fixed
in the labels, time differentiation of a word gives
$-\cG(k)$ on each slot and products of positive derivatives of
$k$ with shorter positive order words. Use the local Fermi
frame first. The latter coefficients are $O(e^{-0.8a})$ by
\eqref{e:physical-window}, and the row propagator contracts by
$C e^{-\Gamma}$ in incoming units. Thus the positive order
derivatives together gain $e^{-0.4\Xi}$ by exit. This proves
the induction with $e^{-0.6a}$ at entry and \eqref{e:initial-frame}
inside, using $a_+\le a+\theta\Xi$ and the product rule to
change frame. The values are controlled by summing the rotations.
In particular on returning to the initial frame we include the
first derivative of $L_f$ in the brackets. In the value of $k$
the conjugation by $L_f$ must be retained.

Now rotate by \eqref{e:common-rotation}, with $O(0)=I$,
in the original numbering. The physical rows $X$ in
that formula are distinct from the auxiliary field of
Section~\ref{s:split}. We use primes in $s$ time.

We have, uniformly on the interior,
\begin{equation}\label{e:common-frame}
       |O-I|=o(1),\qquad |D^j O|\le e^{-a/4}
                              \quad(1\le j\le m_0+3).
\end{equation}
For a proof set $A_f=O L_f^t$. If $\iota=0$ it is constant
in time. Otherwise the local velocity is diagonal up to
$O(e^{-0.8a})$, with entry $-1+O(1/U_0)$ on $\iota$ and
other entries $O(1/U_0)$. For
$w_f=((A_f)_{i\iota})_{i\ne\iota}$ and $A_f$ close to $I$,
\[
 (|w_f|)'\le-\tfrac12|w_f|+C e^{-0.8a},\qquad
 (\tr A_f)'=\sum_{i\ne\iota} K_{i\iota}
       ((A_f)_{\iota i}-(A_f)_{i\iota})
                         \ge c|w_f|^2-Ce^{-0.8a}.
\]
Indeed $K_{i\iota}=-(w_f)_i+
O((U_0^{-1}+|A_f-I|)|w_f|+e^{-0.8a})$.
As $|A_f-I|^2=6-2\tr A_f$, the increases in a step and at
a seam have arbitrarily small sum. Also $\int|\Omega|\,\dd s$
on a step is bounded.

For the differentiated equation take a left variation
$\omega=(\delta A_f)A_f^t$. Its evolution, in addition to the
derivative slots, is $[\Omega,\omega]+\delta\Omega$, with
$\delta K=[\omega,K]+A_f(\delta k^{\rm loc})A_f^t$.
The $\perp\iota$ block has self coefficient
$K_{\iota\iota}I-K_{\perp\perp}$, negative definite. The
other couplings cost $C|\Omega||\omega|$ apart from the input
$C|\delta k^{\rm loc}|$. Thus the homogeneous propagation
beyond slot contraction costs only $\exp(C\int|\Omega|\,\dd s)$.
For higher orders differentiate $(D_i A_f)A_f^t$ further.
The remaining terms have two positive order factors or a
positive derivative of the local $k$. A bootstrap at $e^{-a/4}$
absorbs the former as small coefficients over time $\mathcal T$.
At exit we gain $e^{-0.4\Xi}$ and have an additive input at
most $e^{-0.7a}$. This propagates $e^{-a/3}$ at entry, proving
\eqref{e:common-frame} after the change of $L_f$.

\subsection{An energy including zero frequency}\label{s:all-frequencies}

We need a version of Section~\ref{s:damping} for the unsplit
physical equations near $K_0=\diag(0,0,-1)$. Write
$G_0=\diag(1,1,0)$, $\cB_0=\cL_{K_0}$. For any fixed
$b\ge2$, $\epsilon>0$ there is an energy $\cE$ equivalent
to $\|U\|_{D,b}$ such that
\begin{equation}\label{e:flat-energy}
  U'=\cA_W(D)U+(\cB_0-\beta I)U+f
 \quad\Longrightarrow\quad
       \cE'\le(\epsilon-\beta)\cE+C\|f\|_{D,b}.
\end{equation}
Here $\beta$ is constant. We require
$[\partial_s,D_i]=-(G_0+F)_{ij}D_j$,
$[D_i,D_j]=R_{ij}{}^kD_k$ with $F,R$ small through $b-1$
optical derivatives, and $\Div_\mu D$ small. On a moving region
with outward unit conormal $n$ the inward speed must exceed
$C(\sum_i |n(D_i)|^2)^{1/2}$ in the reference metric.

To prove it, first find a positive matrix $T$ commuting with
$\cA_W(e_3)$ and satisfying
$T\cB_0+\cB_0^tT\le\epsilon' T$ for arbitrarily small
$\epsilon'>0$. In \eqref{e:reaction} the components $k,c_{3ab}$
for $a,b=1,2$ have zero reaction, $s_3$ receives
$2\sum_a c_{3aa}$ and $c_{123}$ has rate $-2$. For each
$a$ take the other transverse index $b'$ and put
\[
 r=c_{b'ab'},\qquad l=(s_a-c_{3a3})/\sqrt2,\qquad
 z=(s_a+c_{3a3})/\sqrt2 .
\]
Their reactions are $-r,-4l+z+\sqrt2 r,-3l+\sqrt2 r$.
The third principal matrix just exchanges $\sqrt2 k_{a3},l$,
$k_{33},s_3$ and the transverse symmetric $k$ and
$-\Sym(c_{3ab})$. Use a common small weight on $k_{33},s_3$
and use $2k_{a3}^2+l^2+z^2/3+M r^2$ on each remaining block.
The $lz$ terms cancel and large $M$ controls the $r$ couplings.
This proves the assertion. In the original inner product
$\langle U,\cB_0 U\rangle\le\sqrt2 |U|^2$ since the symmetric
part on $(c_{3a3},r,s_a)$ has largest eigenvalue $-2+\sqrt6$,
and the transverse trace coupling gives $\sqrt2$.

Take the order $b$ squares of \eqref{e:symbol} for the physical
system with $T$ in place of $T_0$, omitting $S_1$, and add
$\langle U,T U\rangle$ and a small positive multiple of all
squares of orders one through $b$. Use the same exchanges of
derivatives as in the proof of Proposition~\ref{p:damping}.
At the top order the pure third direction costs at most
$\epsilon' T\xi_3^{2b}$, and mixed terms cost any small multiple
of the pure third squares plus a constant times the pure transverse
ones. The transverse term with weight $B_*$ gives rate at most
$-2(b-\sqrt2) B_*$ on the latter squares. At order zero only
the transverse principal matrices need an estimate, of size
$C_T\|U\|_2\|(D_1,D_2)U\|_2$ in ordinary $L^2$. Directional
integration by parts bounds $\|D_i U\|_2^2$ by
$\epsilon''\|U\|_2^2+C_{\epsilon'',b}\|D_i^b U\|_2^2$ for
$i=1,2$, up to the same divergence and boundary errors.
Indeed the intermediate squared norms are bounded by products
of the adjacent norms, so the weighted maximum argument of
Section~\ref{s:damping} applies. The same interpolation controls
the added small squares by the zero and top orders.
Choose $\epsilon'$ small, then the weight of the added squares
small, $B_*$ large and finally the coefficient errors small.
All boundary products have both factors of order at most $b$
and involve one normal speed $n(D_i)$, so the retreat pays
for them. This proves \eqref{e:flat-energy} including the
exact contribution of $-\beta I$.

\subsection{Transverse derivatives through a change of slow direction}

We estimate relative to \emph{any} of the three axes,
permuting it to position three and permuting $\iota$
with it. Use the equations \eqref{e:transverse}--\eqref{e:plane-mom}
and the transverse orders $\mathcal L_j$ of
\eqref{e:layers}. Fix a large integer $p$, set
$m_0=6p+10$ and $m_j=m_0-4j$.

\begin{lemma}\label{l:transverse}
Given $\epsilon>0$, there are square energies pointwise
equivalent in density to $|\mathcal L_j|_{D,m_j}^2$ whose
integral square roots satisfy, on a sufficiently rapidly
retreating region,
\begin{equation}\label{e:layer-energy}
 \begin{aligned}
 \cE_j'&\le b_j\cE_j+C\|\mathcal P_j\|_{L^2},\\
 b_j&=
 \begin{cases}
       -j\one_{\{\iota=3\}}+\epsilon &\iota\ne0,\\
       C &\iota=0 ,
 \end{cases}\\
 \mathcal P_j&=\sum_{\substack{q\ge2,\ r_1+\cdots+r_q=j\\r_i\ge1}}
                      \prod_{i=1}^q|\mathcal L_{r_i}|_{D,m_{r_i}-2}.
 \end{aligned}
\end{equation}
For $\iota\ne0$ we require
$|W-(-e_\iota e_\iota^t,0,0)|_{D,m_0+3}+|O-I|_{D,m_0+3}$
and the frame divergence to be sufficiently small.
For $\iota=0$ uniform boundedness suffices. The same energies
apply on a closed slice without the boundary condition.
\end{lemma}

\begin{proof}
Consider first order one. In the equation for $X_a W$ use
the original symmetric principal matrices. The additional
time terms are $-P_{ab}X_b W-R_a X W$, and the spatial
commutator uses
\begin{equation}\label{e:comm-plane}
 [X_a,D_i]=(X_a O_{bi})X_b+(X_a O_{3i})X+
                       O_{bi}[X_a,X_b]+O_{3i}[X_a,X] .
\end{equation}
The transverse coefficients are small near the stated constant
point, and the third component uses $X_\perp O,Z,\zeta$.
Thus apart from the principal part, the constant reaction and
the action of $-P$ on the transverse slot, all inputs to this
row are small multiples of $\mathcal L_1$.

In the $v$ equation we must check that no free longitudinal
derivative occurs in $(O k' O^t)_{\perp3}$. In the Ricci term
$\cR_{i a3 i}$ only transverse $i$ contribute, so its derivative
terms use $X_i$ and $X_a$ on the original connection. The
Hessian uses $X_a$ as well. For the other terms rotate
the original coefficients tensorially at the point. The
products, up to signs, are
\[
 \alpha_b\Gamma_{a3b},\quad\alpha_a\Gamma_{b3b},\quad
 \Gamma_{a3i}\Gamma_{bib},\quad\Gamma_{b3i}\Gamma_{aib},
 \quad c_{bai}\Gamma_{i3b},\quad\Gamma_{a3i}\alpha_i .
\]
For the two products of connections $i=3$ gives zero.
All-transverse connections and the rotated $c_{bai}$ are
linear combinations of $r,Z,\alpha_\perp,X_\perp O$ by the
bracket of $X_1,X_2$. Thus every product has a first order
factor, with a small coefficient in the near-flat case.
The remaining derivative terms are bounded multiples of
$X_\perp W$.

For $O$ one may keep all matrix components. At the constant
point the linearization of its equation in $\delta O$ sends
the $a\iota$ entry, $a\ne\iota$, to $-\delta O_{a\iota}$
and the $\iota a$ entry to $\delta O_{a\iota}$, with other
entries zero. Use $\delta O_{a\iota}$ and
$\delta O_{a\iota}+\delta O_{\iota a}$ as coordinates.
The rates are nonpositive with bounded input from $W$.
Taking a transverse derivative adds the contribution of its
slot, and $-R_a X O$ is small.

Now apply further transverse words. On the $W$ row each slot
contributes $-P$ at constant order. In the principal
commutator the transverse part in \eqref{e:comm-plane}
preserves a transverse derivative and the third part replaces
it by a first order factor multiplying one full derivative.
The additional $-R_a X$ works the same way. In the transport
rows \eqref{e:plane-eq}, \eqref{e:plane-mom} retain first
the terms with every derivative on the first order factor.
They give the same first order linear system and the extra
slot rates. In $X_a R_b$ the terms of order $j$ use
$X_\perp^j(W,O)$. For the extra row $X_\perp^{j-2}Z$ they use
$X_\perp^{j-1}v$ instead, the products $rR,R_a\zeta_b$
have order two, and $2l$ gives two units of decay when
$\iota=3$.

More explicitly the coefficients not listed as first order
factors are smooth functions of $W,O,D(W,O)$. Taking $h'$
transverse derivatives of a coefficient gives products of
total transverse order $h'$, allowing one additional full
derivative on a factor. For $D(W,O)$ this follows by passing
the derivatives through $D$ using \eqref{e:comm-plane}.
If the argument was already of order $r$, replace the total by
$h'+r$. No further full derivative arises in commuting the same
slot. Thus in a product of two or more positive orders, after
the $m_j$ external derivatives each lower order $r<j$ uses at
most $m_j+1\le m_r-2$ full derivatives. This proves the error
bound $\mathcal P_j$.

At the constant point $P$ is nonnegative diagonal and is
the identity for $\iota=3$. In the order
$W,O,(v,\alpha_\perp,r),Z,\zeta$ and then the extra $Z$,
the constant linear inputs are triangular. For $r$ its own
matrix is $P-(\tr P)I$, and for $\zeta$ use
\eqref{e:plane-mom}. All transport rates, including the
slots, are at most $-j\one_{\{\iota=3\}}$. The full derivative
slots have nonpositive extra rates. Use \eqref{e:flat-energy}
on each $W$ word, with $\beta$ the sum of its slot decay
rates, and ordinary squares on the transport rows.
Successively small positive weights on later rows absorb
the triangular terms in the allowed $\epsilon$, after which
we impose the smallness of the coefficient errors. For
$\iota=0$ the ordinary symmetric energy and the same order
count apply. This proves \eqref{e:layer-energy}.
\end{proof}

\subsection{Accumulation of the estimates}\label{s:accumulation}

Restore the index $i$ of the reference direction as a superscript
on $\mathcal L_j$. We use the same $O$ for all three choices.

\begin{proposition}\label{p:axis}
For any prescribed $p$ we can impose, with the additional
spatial exclusions of Proposition~\ref{p:sampling}, throughout
the $1.3L$ interiors where $Q\le10^{15}\cx$,
\begin{equation}\label{e:axis-times}
    |\mathcal L_j^{(i)}|_{D,m_j-2}
           \le \exp(-j T_i+\varpi^2 j\cx),
                         \qquad 1\le j\le p,\quad i=1,2,3 .
\end{equation}
This includes a last evolved step leading to a stop.
If two distinct axes have $T_i,T_k\ge b'\cx$ for $b'>\varpi^2$,
then
\begin{equation}\label{e:mixed}
 |D^j(W,O)|\le C_p e^{-(b'-\varpi^2)j\cx/2}
                                  \qquad (1\le j\le p).
\end{equation}
\end{proposition}

\begin{proof}
Use coordinate volume of the current chart in normal labels.
The divergence of $D$ is small at entry by \eqref{e:entry},
\eqref{e:initial-frame} and scaled embedding. Its evolution is
$\beta_i'=-\cG(k)_{ij}\beta_j-D_j\cG(k)_{ij}$, so it stays
small. By \eqref{e:initial-frame}, \eqref{e:common-frame}
and the choice of $U_0$, the hypotheses of
Lemma~\ref{l:transverse} hold. Use a ball decreasing from
$1.8L$ to at least $1.6L$ with the prescribed retreat speed.
On this ball the supremum two orders lower costs at most
\begin{equation}\label{e:layer-sup}
          \exp(C(\mathcal T+a))
\end{equation}
times the root mean square through the given order.
Indeed the initial frame and inverse have polynomial bounds
and the inverse grows by at most $e^{C\mathcal T}$. Use the
two local embeddings in the proof of \eqref{e:relative}.
The same estimate holds at the side with a uniform interior
cone. We must avoid multiplying \eqref{e:layer-sup} over
all previous intervals.

Put $T=T_1+T_2+T_3$ and
$\Lambda=\max_{\text{steps so far}}(\mathcal T+a)$.
For a small fixed $\epsilon_0>0$ use the log bounds
\begin{equation}\label{e:layer-ledger}
      E_j=-j T_i+j(\epsilon_0 T+C'_0 T_0)+(j-1)C_1\Lambda .
\end{equation}
We propagate $e^{E_j}$ as a root mean square bound at entry,
over the whole chart. This holds initially since all arrays
are small in the ordered initial eigenframe. Take
$\epsilon\le\epsilon_0/20$ in Lemma~\ref{l:transverse}.
In passing from the chart to the shrinking ball the root
mean square loses at most $C e^{3\eta/2}$, where $\eta$ is
the radius loss in \eqref{e:choice}. When $\iota\ne0$,
$\eta/\mathcal T\le C/U_0^2$. Norm equivalences, unit changes,
and a factor $2+\mathcal T$ cost $\exp P(J+V)$, whose log
can be taken below $\epsilon_0\Xi/100$. For the next chart
add the finitely many squared array norms to the averages
tested in \eqref{e:average-change}. Their full derivatives
are intrinsic frame derivatives of components pulled back
from the original Fermi frame and $O$, without resetting
either one. The shift has negligible volume cost. Allowing
$e^{c'\Xi}$ in the norms discards at most $C e^{-c\Xi}$
of the block for any fixed $c'>0$, by Chebyshev's inequality.
Thus the total fixed log costs, including the final change
of averages, are covered by
$F\le\epsilon_0\mathcal T/2$ for $\iota\ne0$, or by
$F\le C'_0\mathcal T/2$ otherwise. Choose $U_0$ large,
$c'$ small and $C'_0$ large in these comparisons.

For completeness, inside the step at elapsed time $s$, use
the log estimate
\[
 E_j(\text{entry, with updated }\Lambda)+j F+
 \begin{cases}
    (-j\one_{\{\iota=i\}}+j\epsilon_0/2)s&\iota\ne0,\\
     j C'_0 s/2&\iota=0 ,
 \end{cases}
\]
reserving the final change of averages until exit. Order
one follows directly by integration. For the induction in $j$,
put one factor of a $q$-factor product in $\mathcal P_j$ in
mean square and the rest in the supremum norm. All terms in
this log estimate add exactly except the $\Lambda$ terms,
which leave $(q-1) C_1\Lambda$ unused. Taking $C_1$ large
pays for \eqref{e:layer-sup} on the other $q-1$ factors and
all product and integration constants. The exponential
kernel from \eqref{e:layer-energy} has no larger rate than
the one displayed. This proves the estimate up to the exit
and then \eqref{e:layer-ledger} at the new entry.

Finally use \eqref{e:layer-sup} once. When $Q\le10^{15}\cx$,
$\Lambda\le C Q/B_*$ and $T_0\le C U_0^2 Q/\MM$.
Choose $\epsilon_0\ll\varpi^2$, fix the constants of the
transverse estimates and $U_0$, then choose $\MM$ large,
followed by $m,k,B_*$ large. These choices absorb all positive
log costs in $\varpi^2 j\cx$, giving \eqref{e:axis-times}.
In particular the constants of the transverse estimate are
fixed before $\MM$.

For each reference axis a word in $X_1,X_2,X_3$ with $b''$
transverse letters acting on $(W,O)$ gains
$\exp(-(b'-\varpi^2)b''\cx)$. Indeed move the longitudinal
letters to the outside, using
$[X_a,X_3]=M_{ab}X_b+\zeta_a X_3$. The first term keeps the
transverse letter and $\zeta_a$ in the second carries one
order. Derivatives falling on coefficients are counted by
\eqref{e:comm-plane} as in the proof of the lemma. For words
through length $p$ the remaining exterior derivatives are
covered by $m_p-2$. For two axes the two transverse counts
sum to at least the length of the word. Use the larger count
and then expand $D=O^t X$. The lengths of differentiated
factors still sum to the original length, proving
\eqref{e:mixed}.
\end{proof}

\subsection{Which velocity estimate to use}\label{s:which}

Choose once and for all $p>10^{15}/\varpi+100r_*$.
The following choices are made for the entire block, using
$\mathsf h$ of Section~\ref{s:angle}.
\begin{enumerate}
 \item If $Q\ge10^{13}\mathsf h$, use the high order auxiliary
       fields of Lemma~\ref{l:jets}.
 \item Otherwise, if some $T_i\ge(1-2\varpi)\mathsf h$ at entry,
       use the distinguished axis $i$. Throughout this step
       $T_i\ge(1-3\varpi)\mathsf h$.
 \item In the remaining case \eqref{e:times} gives two distinct
       axes with $T_i,T_k\ge\varpi\mathsf h/3$. By \eqref{e:mixed}
       the actual positive order words of length $j\le p$
       are bounded by $\exp(-\varpi j\mathsf h/10)$ in incoming
       units, also after the polynomial cost of changing units.
\end{enumerate}
A distinguished axis accounts for more than $0.88$ of the
elapsed depth in the stated direction, since on its steps
$h/h_K=1+O(1/U_0)$ and $\cx_0\ll\cx$ in this case.
This verifies the time fraction assertion used in
Section~\ref{s:compatibility}. The first and last choices
will use the same formal invariant. For the middle choice
we will need a spatial integral on the line of the distinguished
direction.
\section{A change of variables through a large twist}\label{s:pulse-chart}

A spatial expansion of the velocities is useful on both sides
of a transition. At its centre there are two problems. One
bracket is of order one and the first velocity may cross the
other two. We keep the corresponding spatial line, diagonalize
only in its orthogonal plane, and sum the powers of that bracket
before expanding. The resulting Hamiltonian has a finite range
of spatial orders at each transverse order.

\subsection{Partial diagonalization}

In this section $\theta_i$ denotes the physical orthonormal
coframe. Put $N=\det\theta/\alpha$ and use the measure
$\mu=\alpha\,\dd x$ on a coordinate domain. All variations
are compactly supported. Fix a line field annihilated by
$\theta_2,\theta_3$ and take $k_{23}=0$. Write
\[
 \nu_i=k_{ii},\qquad m_b=2\epsilon_{1ab}k_{1a},\qquad
 x_b=2c_{1b1},\qquad (a,b)=(2,3),(3,2)
\]
without summation. In this section $a,b$ are paired in this
way unless specified. We need only $\nu_2\ne\nu_3$. For
$E=\delta\theta\,\theta^{-1}$ we have $E_{a1}=0$, and the other
seven entries are independent. These are local coordinates
on the full phase space together with $\nu,m$. Indeed take a
unit vector in the line and diagonalize the restriction of the
velocity to the orthogonal plane.

In units of $\mu$ the canonical one-form and Hamiltonian
densities are
\begin{equation}\label{e:partial-H}
 \begin{aligned}
 \Theta&=2\sum_i(\mathsf G\nu)_i E_{ii}
                    +\sum_b\epsilon_{1ab}m_b E_{1a},\\
 \mathcal H&=\nu^t\mathsf G\nu+\tfrac12\sum_b m_b^2+
       |B|^2-\tfrac12(\tr B)^2+|b|^2+
                        2 D_i b_i-2 A_i b_i .
 \end{aligned}
\end{equation}
The vector $b$ here is the contracted bracket of \eqref{e:fields}.
For the first formula pair the metric momentum
$\sqrt{\det\gamma}(K_{\rm g}^{ij}-
\gamma^{ij}\tr_\gamma K_{\rm g})$ with $\delta\gamma_{ij}$.
The kinetic density in the action is
$|k|^2-(\tr k)^2$, and the curvature density changes sign in
the Legendre transformation, giving the second formula by
\eqref{e:constraints} and $|B-\Sym B|^2=|b|^2/2$.
Holding $\alpha$ fixed gives
$\delta N/N=\tr(\gamma^{-1}\delta\gamma)/2$. Thus variation of
the spatial metric sets the spatial Einstein tensor equal to
$\gamma_{ij}$ times its normal-normal component. Taking the
trace gives $\Ric^{(4)}_{ij}=0$, exactly \eqref{e:R}, also
away from the constraint surface. This freedom to vary the
velocities independently is useful below.

The constant rescalings
$\theta_i\mapsto e^{l_i}\theta_i$,
$m_b\mapsto e^{l_a-l_1}m_b$ preserve $\Theta$ with $\nu$
fixed. Let $\varepsilon_i(l)=l_i$ and use the weights
\begin{equation}\label{e:roots}
      Z=2\varepsilon_1,\qquad Y_a=\varepsilon_a-\varepsilon_1 .
\end{equation}
A quantity of weight $\gamma$ is multiplied by $e^{\gamma(l)}$.
The weights are
\begin{equation}\label{e:weight-table}
\begin{array}{c|c}
 m_b&Y_a\\
 D_b,A_b,b_b,x_b&Z+Y_a\\
 D_1,A_1,b_1&Z+Y_2+Y_3\\
 B_{ij}&\varepsilon_i+\varepsilon_j .
\end{array}
\end{equation}
Write $z,y_2,y_3$ for the coefficients of $Z,Y_2,Y_3$ and
$d=y_2+y_3$. Thus $z$ is spatial order, counting $D,B,A$
once each. Every derivative contributes to $d$, but the twist
$f=B_{11}$ has $d=0$. These local degrees will be used only
for the velocity expansions.

\subsection{Two inverses of one map}

Write $U=f/(4\nu_1)$ and $r=(-1,1,1)^t$. At $\nu_1\ne0$
use the following formulas with $H=1+U^2$ for a map $\Psi$,
and with $H=U^2$ for a map $S$ where $U\ne0$,
\begin{equation}\label{e:Psi-wall}
 \begin{gathered}
  J=U/H,\qquad \widehat\theta_1=H^{-1/2}\theta_1,\qquad
  \widehat\theta_a=H^{1/2}\theta_a,\\
  \widehat\nu=\nu+r fJ/2,\qquad
  \widehat m_b=H\{m_b+(D_b+x_b)J\}.
 \end{gathered}
\end{equation}
The flow map \eqref{e:Psi} of the preceding geometric
construction always carries a subscript.

\begin{lemma}\label{l:wall}
Both maps preserve the symplectic form. We have $S^2=1$,
$\Psi S=\Psi$, and $S$ acts on $\nu$ by $\mathsf S_1$.
Moreover
\begin{equation}\label{e:finite-H}
        \mathcal H\circ\Psi=\nu^t\mathsf G\nu+\mathcal H_*,
             \qquad \mathcal H_*\circ S=\mathcal H_* ,
\end{equation}
where $\mathcal H_*$ is a differential polynomial in
$B,A,\nu,m$ with optical derivatives, allowing powers of
$\nu_1^{-1}$. Every term satisfies
\begin{equation}\label{e:wall-cone}
              y_2,y_3\ge0,\qquad d\ge2,\qquad 0\le z\le2d .
\end{equation}
\end{lemma}

\begin{proof}
From $f\,\dd\mu=-\theta_1\wedge\dd\theta_1$ we obtain
\[
 \delta f=2E_{11} f+\sum_b
             \big((B_{a1}+B_{1a})E_{1a}+\epsilon_{1ab}D_b E_{1a}\big).
\]
Using $B_{a1}+B_{1a}=\epsilon_{1ab}(b_b-x_b)$ and
$D_b^*=-D_b-b_b$, integrate by parts in the change of
\eqref{e:partial-H}. With $\mathsf G r=(-2,0,0)^t$ the
change of the integrated one-form is
\[
  \int(-J\delta f-2\widehat\nu_1\delta\log H)\,\dd\mu
                         =-\delta\int fJ\,\dd\mu ,
\]
since $f\delta J=2\widehat\nu_1\delta\log H$ for both choices.
Further,
$\widehat f=f/H$, $\widehat D_b=D_b$,
$\widehat x_b=x_b-D_b\log H$. Under composition the factors
$H$ multiply and the shifts combine as $J_1+J_2/H_1$.
For $S$ the new $U$ is $-1/U$. This proves the map identities.

For $\Psi$ the equality
$\widehat\nu^t\mathsf G\widehat\nu+\widehat f^2/2
=\nu^t\mathsf G\nu$ cancels the large twist. Put
$h_b=D_b\log H$. In the transverse directions $b_b$ is unchanged,
$A_b$ gains $h_b/2$, and $c_{1b1},c_{aba}$ change by
$-h_b/2,h_b/2$, respectively. Their part of the spatial
potential changes by $((x_b-h_b)^2-x_b^2)/2$. Combine with
the corresponding momentum term by the identity
\begin{equation}\label{e:cancel-H}
 \begin{aligned}
 &(x_b-h_b)^2+H^2\{m_b+(D_b+x_b)J\}^2\\
 &\hspace{12mm}=(x_b+2U m_b)^2+
                  \{(1-U^2)m_b+D_b U-x_b U\}^2 .
 \end{aligned}
\end{equation}
This is polynomial and satisfies \eqref{e:wall-cone}.
The terms $B_{aa}$ acquire the factor $H$, cancelling the
denominator in the cross term with $\widehat f$.
Also $\widehat D_1=H D_1$ and
$\widehat A_1=H A_1+D_1 H/2$,
$\widehat c_{a1a}=H c_{a1a}+D_1 H/2$.
These quantities have $d=2$ and $z=1$ or $3$. Their squares
and the divergence term obey the same cone bound. This proves
\eqref{e:finite-H} including the invariance, since the kinetic
term is invariant under $\mathsf S_1$.
\end{proof}

Inverting on the two sides gives
\begin{equation}\label{e:wall-inverse}
 \nu_1=\pm\sqrt{\widehat\nu_1^2+\widehat f^2/4},\qquad
 U=\frac{\widehat f}{2(\nu_1+\widehat\nu_1)},\qquad
 \nu_a=\widehat\nu_a+\widehat\nu_1-\nu_1 .
\end{equation}
On the corresponding half of the model $|U|\le1$ and the
denominator is separated from zero. Both choices are regular
near the centre. The frame and momenta are then recovered by
\eqref{e:Psi-wall}, using just one more derivative.
The reflected weights under composition with $\mathsf S_1$
send $Z$ to $-Z$ and $Y_a$ to $Y_a+2Z$. Thus
$z\mapsto2d-z$ with $y_a$ fixed, explaining the upper
bound in \eqref{e:wall-cone}.

\subsection{Hamiltonian differentiation of local fields}

For use with each summand in \eqref{e:finite-H}, observe that
the Hamiltonian derivative associated with any integrated
differential polynomial of the stated kind preserves this
class, allowing also $(\nu_2-\nu_3)^{-1}$. For a single weight
it adds that weight to the argument. In fact
\[
 \delta D=((\tr E)I-E^t)D,\qquad
 \delta A_i=(\tr E)A_i-E_{ji}A_j+D_i\tr E ,
\]
and variation of $B$ uses just $E B$ and $D E$ terms.
Integrating by parts with $D_i^*=-D_i-b_i$ gives coefficients
in the same class. In the symplectic equation the variations
of $\nu,m$ determine the diagonal motions and those of type
$E_{1a}$. The two remaining $23,32$ entries pair with
coefficient $\pm2(\nu_2-\nu_3)$ by
$\delta E=E\wedge E$ as a matrix-valued one-form.
Solving these two equations and then those for the momenta
proves the denominator assertion. The weight assertion follows
from the symplectic rescalings. In the full eigenframe the
coframe is free, there is no $m$ variable and the same proof
uses just the three velocity gaps.
\section{A corrected velocity and its possible resonances}\label{s:series}

\subsection{The two expansions}

On a slice with simple velocity spectrum choose the full
eigenframe, in any prescribed order. On a slice with a
distinguished line use instead the partial coordinates of
Section~\ref{s:pulse-chart}. Let $\mathcal D_{\rm sp}$ denote
conversion of the latter physical coordinates to the former,
including derivatives of the change of frame. Near $m=0$
use the branch reducing to the identity there. The following
identities are identities of formal expansions on ordinary
spatial jets. Only finite truncations will be evaluated.

\begin{proposition}\label{p:series}
In the full eigenframe there is a unique formally constant
velocity with prescribed leading term,
\begin{equation}\label{e:series}
  \mathfrak V=\nu+
       \sum_{\gamma\in 2\NN_0^3\setminus\{0\}}V_\gamma,\qquad
                        \mathfrak V'=0 .
\end{equation}
Here $\NN_0$ includes zero, $V_\gamma$ has coframe weight
$\gamma$ and spatial order $z=|\gamma|_1/2$. For the transformed
Hamiltonian \eqref{e:finite-H} there is a unique such expansion
\begin{equation}\label{e:series-p}
 \mathfrak P=\nu+
 \sum_{d\ge1}\ \sum_{\substack{y_2+y_3=d\\0\le z\le2d}}
        P_{z,y_2,y_3},\qquad \mathfrak P'_* =0 .
\end{equation}
Its degrees are those of \eqref{e:weight-table}. Both have
coefficients rational in the diagonal velocities, polynomial
in the remaining fields and their optical words. They satisfy
\begin{equation}\label{e:consistent}
       \mathfrak V\circ\mathcal D_{\rm sp}\circ\Psi=\mathfrak P,
                         \qquad \mathfrak P\circ S=\mathsf S_1\mathfrak P .
\end{equation}
The second equality holds separately at each $d$.
The full spectral velocity is independent of constant sign
choices and equivariant under reordering. Both expansions
have degree one in a common change of time units.
\end{proposition}

\begin{proof}
For both problems the leading Hamiltonian is
$\nu^t\mathsf G\nu$. Its equations are
\[
       \theta_i'=\nu_i\theta_i,\quad \nu'=0,\quad
                   m_b'=(\nu_a-\nu_1)m_b
\]
with the last equation only in partial coordinates.
Indeed the pointwise rescaling with parameters $l_i(x)$
preserves the canonical form. Pairing it with the generating
field gives $2l^t\mathsf G\nu$. In its differential set
$l=\nu$ after differentiation. Thus on weight $\gamma$ the
leading time derivative is
\[
                   L_0=\gamma(\nu)+\mathcal N ,
\]
where $\mathcal N$ is nilpotent at each fixed order.
To check this, $D_i'=(\tr\nu-\nu_i)D_i$,
$B_{ij}'=(\nu_i+\nu_j)B_{ij}$ plus terms in $D\nu$,
$f'=2\nu_1 f$, and $A_i'$ has an extra $D_i\tr\nu$.
Give $D^j B,D^j A$ auxiliary degree $j+1$, $D^j m$ degree
$j$ and $D^j\nu$ degree $\max(j-1,0)$. After removing the
constant scaling every term lowers this degree, which is at
most the spatial order. One can also allow $f^{-1}$ with
the bound using the numerator order, because $\mathcal N f=0$.
For a nonzero weight the inverse as a rational operation is
therefore the finite sum
\begin{equation}\label{e:homological}
       L_0^{-1}=\sum_{a\ge0}\frac{(-\mathcal N)^a}{\gamma(\nu)^{a+1}} .
\end{equation}

The full spectral potential in \eqref{e:partial-H} with $m$
removed has only the weights $4\varepsilon_i$ and
$2(\varepsilon_i+\varepsilon_j)$. At each positive weight,
take the negative of the known error from lower orders and
apply \eqref{e:homological}. This proves existence and
uniqueness of \eqref{e:series}, including the symmetries by
uniqueness. For \eqref{e:series-p} use the cone
\eqref{e:wall-cone} and the same procedure in increasing $d$.
There is also uniqueness among expansions with all three
degrees nonnegative by ordering by their sum. Each identity
here may be tested on independent jets of the coframe,
velocities and density. The separate scaling actions distinguish
the weights even in the presence of bracket identities.

The left side of the first equation in \eqref{e:consistent}
is formally preserved by \eqref{e:finite-H}, by the symplectic
identity and change of coordinates. To justify the expansion,
expand powers of $H$ in $U$ near zero and the spectral rotation
in $\widehat m$ near zero. All three degrees are nonnegative.
In particular rotations of the directions replace a derivative
by linear combinations of derivatives and add one derivative
of the rotation to the bracket. They do not lower spatial
order. Each factor of $m$ has positive $d$, so only finitely
many terms can enter any one triple of degrees. The constant
term is $\nu$. Uniqueness gives the first identity. For the
second, $S$ is symplectic and preserves the Hamiltonian.
It replaces $z$ by $2d-z$, and the leading term by
$\mathsf S_1\nu$. Apply uniqueness allowing powers of $f^{-1}$.
Unit covariance follows from the homogeneity of the equations
and the same uniqueness.
\end{proof}

\subsection{Why only rational parameters have to be tested}

Before cancellation, \eqref{e:homological} seems to require
avoiding many quadratic irrationals. In particular this would
present a problem at the initial parameter $\varphi$. The
reflection identity removes these extra conditions.

\begin{lemma}\label{l:divisors}
After cancellation on genuine spatial jets, every velocity
factor in a denominator of \eqref{e:series} or
\eqref{e:series-p} is a linear form $\beta$ with one of the
following properties. Either $\beta\mathsf G^{-1}\beta^t\le0$,
or a sequence of permutations and reflections
\eqref{e:reflection} takes it to a multiple of a coordinate
or a difference of two coordinates. Through $z\le n$ in
\eqref{e:series} and $d\le 2n+6$ in \eqref{e:series-p},
primitive integer representatives have height at most $C(n+1)$.
On the Kasner cone they have only rational real zeros in $u$.
\end{lemma}

\begin{proof}
The initial factors are gaps or $\nu_1$. The only new ones
in \eqref{e:homological} are the current weights, which gives
the height bound even before cancellation. Suppose a factor
outside the stated classes occurs in the full expansion and
choose the first spatial order $z$ where any such pole occurs.
At its first weight $\gamma$ it comes from $\gamma(\nu)$
itself. Since $\gamma\ge0$ and
$\mathsf G^{-1}=I-\one\one^t/2$, positivity of its square
implies that one coefficient exceeds the sum of the other
two. Indeed if the maximum were at most half the sum, the
sum of squares would be at most half the squared sum.
Put that coefficient first. In the coordinates of
\eqref{e:roots} we have $\gamma=(2z-d,y_2,y_3)$, so $z>d$.

Set $m$ and its derivatives to zero on the free side of
\eqref{e:Psi-wall}. This still permits arbitrary spectral
coframe jets, since we may choose the given line as the common
kernel of the last two rows of the coframe. In the first
identity of \eqref{e:consistent}, every nonidentity change
on this restriction raises the spatial order. In particular
the new mixed momentum from $(D_b+x_b)J$ has positive spatial
order. Changes of coordinates introduce only coordinate and gap
denominators at the expansion point. Thus the pole at this
weight must occur also in $\mathfrak P$ at the same triple.
If $z>2d$ this is already impossible.

Otherwise the second identity of \eqref{e:consistent} forces a
reflected pole at order $2d-z<z$ in $\mathfrak P$. For this
step use general partial jets with $f\ne0$. The map $S$ is
invertible there and its extra denominators are units at the
generic point of the proposed velocity hyperplane. A pole seen
on $m=0$ is a pole before restriction, so one need not preserve
$m=0$ under $S$. The two classes in the statement are invariant
under this reflection. By the first identity the lower spatial
order pole can only come from $\mathfrak V$ at that or a lower
order, a contradiction. The first identity now gives the
classification also for all partial coefficients.

Finally the discriminant of
$\beta(u,-1-u,-u(1+u))^t$ is
$2\beta\mathsf G^{-1}\beta^t$. It is invariant under the integral
reflections and permutations. For primitive coordinate and
difference forms its values are $1,4$ respectively. A nonpositive
discriminant gives no real root or a rational double root,
and a linear equation gives a rational root as well.
\end{proof}

At a step passing \eqref{e:divisor-test}, up to the orders in
the lemma the inverses of the genuine factors are bounded by
$e^{Q^{6\zeta}/2}$ on the model velocities, also after reflection
and permutation. Indeed rational roots have height at most
$C(n+1)$ by the integer coefficients and the rational root test.
For a negative discriminant use its absolute value at least one
and the leading coefficient to bound the minimum modulus.
Here $n$ is given by \eqref{e:jet-scales}, so $C(n+1)<Q^{5\zeta}$.
The same estimate with room holds for velocity changes
$O(e^{-Q^{1/4}})$. At a pulse centre it is the free velocity
in \eqref{e:wall-inverse} to which this test applies.
\section{Finite jets and the vacuum cone}\label{s:jets}

An identity of rational functions on coframe jets need not
hold on arbitrary arrays of numbers indexed by words. We give
a way of using the cancellations of Section~\ref{s:series} even
when the available arrays satisfy the geometric identities
only to high accuracy. In this section and the next, bounds of
the form
\begin{equation}\label{e:cost}
                    C_*=\exp P_*(l+\log K)
\end{equation}
allow a fixed polynomial to increase from line to line. Here
$l$ is the largest order in use and $K\ge2$ bounds inputs and
specified inverses. In our applications $\log C_*=o(b)$.

\subsection{From words to coframes}\label{s:radial}

Write $[D_i,D_j]=C^a_{ij}D_a$. On arrays of ordered words
$D_I F$, $F=(k,C,A)$, use formal differentiation by adding
a letter and applying the product rule. The compatibility
conditions, including all their available derivatives, are
\begin{equation}\label{e:compat}
 \begin{gathered}
 (D_iD_j-D_jD_i)D_I F=C^a_{ij}D_a D_I F,\qquad
 D_i A_j-D_j A_i=C^a_{ij}A_a,\\
 \sum_{\mathrm{cyc}(i,j,h)}(D_i C^a_{jh}+C^m_{jh}C^a_{im})=0 .
 \end{gathered}
\end{equation}

\begin{lemma}\label{l:radial}
There is a polynomial projection of arrays through length $l$
to arrays realized by a coframe, a lapse and a symmetric velocity.
It commutes with constant rotations, and its components of length
$j$ use inputs only through $j$. On inputs of size at most $K$
satisfying \eqref{e:compat} within $\epsilon$ the change is at
most $C_*\epsilon$. This holds for the variation as well if
the differentiated hypotheses hold.
\end{lemma}

\begin{proof}
In variables $z$ put $\mathcal E=z^i\partial_i$ and form
$F(z)=\sum_{j\le l}(z^iD_i)^j F(0)/j!$, keeping the $z$'s
constant in the words. Solve through order $l+1$
\begin{equation}\label{e:radial-jets}
 (\mathcal E+1)P^a_h=\delta^a_h-C^a_{ij}(z)z^iP^j_h,\qquad
            \mathcal E\ell=z^i A_i(z),\qquad \ell(0)=0 .
\end{equation}
Then $Pz=z$ by antisymmetry. Thus the frame dual to
$\omega=P\,\dd z$ differentiates along every ray by the ordinary
radial derivative, with the corresponding constant combination
of frame indices. Its symmetrized words on $F(z)$ at zero give
the prescribed symmetrized words exactly.

Set
\[
   T^a=\dd\omega^a+\tfrac12 C^a_{ij}\omega^i\wedge\omega^j,
           \qquad U=\dd\ell-A_i\omega^i .
\]
Contraction with $\mathcal E$ gives zero by \eqref{e:radial-jets},
so the constant terms vanish. Suppose $T,U$ are within
$C_*\epsilon$ of zero through order $q-1$. Words on $F(z)$
then have the required accuracy through order $q$. To recover
their order from the symmetrization, exchange adjacent letters.
The corrections use shorter words and the actual bracket
through order at most $q-2$, so use the first identity of
\eqref{e:compat} inductively. Now
$\lie_{\mathcal E} T=\iota_{\mathcal E}\dd T$, and likewise
for $U$. The differentials on the right involve only the other
two defects in \eqref{e:compat} and terms in $C T,A T$.
They are controlled through $q-1$. On a form of degree $a$
and coefficient degree $q$ the Lie derivative multiplies by
$q+a$, giving the induction step for $T,U$. Take
$\theta=e^\ell\omega$, $N=e^\ell$, $\alpha=e^{2\ell}\det P$
and $k(z)$, and return their actual optical words.

For the size estimate expand the inverse of $P$ at the identity
and products by ordered partitions. In a coefficient of $P$
of order $q$ there are at most $q$ factors from $C$ and its
derivatives. In a word of length $q$ on $F$ there are at most
$q+1$ field factors. The number of distributions at any one
stage is at most $(C(l+2))^{C(l+2)}$. Recovering the ordered
words uses at most $(l+1)^2$ transpositions per permutation,
with coefficient one on the exchanged word. Thus each stage
multiplies the preceding error by at most \eqref{e:cost},
and the number of stages is polynomial in $l$. The same
argument over the dual numbers proves the variation estimate.
\end{proof}

\subsection{Bounds after cancellation}\label{s:cancelled}

\begin{lemma}\label{l:coef}
Through $z\le n+2$ in \eqref{e:series} and $d\le2n+6$ in
\eqref{e:series-p}, the sums of the absolute values of the
coefficients evaluated on jets, and any fixed number of their
jet derivatives, are bounded by \eqref{e:cost} with $l=C(n+1)$.
Use genuine jets and assume the inverse bound $K$ only for
the factors left after cancellation, including the gaps and
coordinate inverses used in the changes of variables. One may
first apply Lemma~\ref{l:radial} and then differentiate in the
input arrays.

If each input word of positive degree $j$ is bounded by
$K E^j$, the term of degree $q$ is bounded by $C_* E^q$.
Here one may use spatial order in the full eigenframe, or in
partial coordinates the additive degrees $d$ given by
\begin{equation}\label{e:d-table}
\begin{array}{c|l}
0 & \nu,\ f\\
1 & D_b,A_b,m_b,B_{1b},B_{b1}\\
2 & D_1,A_1,B_{ab}
\end{array}
\qquad (a,b\in\{2,3\}).
\end{equation}
\end{lemma}

\begin{proof}
First bound all inverses before cancellation. Each Hamiltonian
derivative in the recursion replaces one generator or one
derivative slot, or differentiates one rational factor.
The table of replacements is fixed by \eqref{e:finite-H}
and the symplectic equations. A monomial has at most $z+d$
positive factors and at most $z$ derivative slots. Thus one
replacement with distribution of the exterior derivatives
adds at most $C(n+1)$ undifferentiated velocities and linear
denominator factors. In \eqref{e:homological} at most $z$
nilpotent differentiations and $z+1$ divisions are needed.
There are at most $C(n+1)$ positive steps, hence a polynomial
bound on the length of a monomial and on the total number of
operations along a path. The logarithm of the branching at any
operation, including the product rule, is polynomial as well.
This gives \eqref{e:cost}, also with fixed extra differentiations.
The actual spatial order never exceeds $4n+12$ by
\eqref{e:wall-cone}.

Hold the other ordinary jets fixed and vary the zero order
velocities along the complex line $\nu+t(1,M,M^2)$ with $M$
an integer ten times larger than all the heights. Each nonzero
integer form has slope of modulus at least one. In a disk
of radius $2r$, $r=1/(CK(n+1)^C)$, all genuine factors remain
of modulus at least $1/(2K)$. There are at most $C(n+1)^3$
forms before cancellation. Omitting intervals of radius
$r/(C'(n+1)^4)$ about the moduli of their zeros leaves a
circle of radius in $[r,2r]$ on which all inverses are bounded
by $C K(n+1)^C$. Apply the maximum principle to the cancelled
functions. Since the cancellation holds identically on
independent coframe jets it also holds after differentiation
in those jets. The changes between ordinary and optical jets
cost \eqref{e:cost} by \eqref{e:radial-jets}. Spectral projections
and the square roots on regular inverse branches have the same
bound by expansion on complex balls of radius $K^{-C}/C$
and the product rule.

For the last assertion, spatial scaling multiplies $D,B,A$
by the same number with velocities fixed. Scaling the last
two coframe rows and the two $m$'s by the same number gives
exactly \eqref{e:d-table}. Both preserve realizability of
the jets. Scale out $E$ and use the corresponding homogeneity.
\end{proof}

\subsection{The corrected constraint}

For a full eigenframe put
\[
 \mathfrak h=|k|^2-(\tr k)^2-N^2\Scal_\gamma,\qquad
       \mathfrak m_j=D_i\cG(k)_{ij}-M_j .
\]
Off the constraint surface, under \eqref{e:R} the Bianchi
identity gives
\begin{equation}\label{e:constraint-prop}
  \mathfrak h'=-2(D_i+b_i)\mathfrak m_i,\qquad
  \mathfrak m_i'=(\tr\nu-\nu_i)\mathfrak m_i
       -\tfrac12 D_i\mathfrak h+\Omega_{ij}\mathfrak m_j ,
\end{equation}
where $\Omega$ is the angular velocity of the eigenframe
relative to Fermi transport. Indeed the Einstein tensor in
the normal and spatial orthonormal directions has components
$N^{-2}(-\mathfrak h/2,\mathfrak m_i,-\mathfrak h\delta_{ij}/2)$.
Taking the divergence with volume density $\alpha N^2$ gives
the first equation and, for the coordinate covector $M^x$
defined by $\mathfrak m=D M^x$, $(M^x)'=-\dd\mathfrak h/2$.
Differentiate $D$ to obtain the second equation.

Regard \eqref{e:constraint-prop} as a linear system for two
additional fields of spatial orders zero and one. There is a
formal first integral $\mathfrak H$ linear in these fields
and their derivatives, with leading term $\mathfrak h$.
Indeed give $\mathfrak m_i$ the weight of $D_i$ and
$\mathfrak h$ weight zero. The term $D_i\mathfrak h$ is
then part of the leading operator. In the nilpotent count
assign auxiliary degrees $j+1$ to $D^j\mathfrak m$ and
$\max(j-1,0)$ to $D^j\mathfrak h$. The first equation and
the $\Omega$ term increase spatial order by two. The rotation
is obtained from \eqref{e:R} by dividing off-diagonal entries
by gaps, so all resulting weights are nonnegative in the
$\varepsilon_i$. Thus \eqref{e:homological} applies at every
positive spatial order. Substitution of the physical constraint
expressions gives a first integral with leading term
$\nu^t\mathsf G\nu$. By uniqueness at positive orders,
\begin{equation}\label{e:formal-null}
       \mathfrak V^t\mathsf G\mathfrak V
                    =\mathfrak H(\mathfrak h,\mathfrak m).
\end{equation}
It is essential here to avoid testing extra divisors from the
right side on the Kasner cone.

\begin{lemma}\label{l:null}
In a frame diagonal at the point, assume through length $n+5$
\[
 |D^j k|\le K E^j,\qquad |D^j(B,A)|\le K E^{j+1}.
\]
Assume the gaps, $k_{11}+k_{22}$ and the genuine divisors of
$\mathfrak V$ through $n+2$ have inverse moduli bounded by $K$.
If the vacuum constraints with words through $n+2$ hold
within $\epsilon$, then
\begin{equation}\label{e:finite-null}
   |(\mathfrak V_{\le n})^t\mathsf G\mathfrak V_{\le n}|
                       \le C_*(E^{n+1}+\epsilon)
\end{equation}
provided $C_*(E+\epsilon)$ is sufficiently small. The subscript
here cuts at spatial order $n$.
\end{lemma}

\begin{proof}
Use a frame fixed in space independently of diagonalization,
with $D_i(0)=\partial_i$. To parametrize finite constraint jets
multiply each spatial derivative, $B$ and $A$ by $t$, dividing
the momentum equation by $t$. In \eqref{e:constraints} this
just multiplies the scalar curvature term by $t^2$. With all
geometric jets fixed take as free ordinary jets
\[
   k_{11}-k_{22},\ k_{12}\quad\text{in all directions},\qquad
   k_{11}+k_{22},\ k_{13},\ k_{23}\quad\text{on }z^3=0 .
\]
Solve the scalar equation for $k_{33}$ with coefficient
$-2(k_{11}+k_{22})$. The normal principal parts of the momentum
equations at zero are $\partial_3 k_{13},\partial_3 k_{23}$,
$-\partial_3(k_{11}+k_{22})$. In increasing total order and
then increasing number of normal indices solve first these
three equations and then the scalar equation for that jet of
$k_{33}$. In the momentum equations any principal derivative
of $k_{33}$ that survives is tangential, and derivatives of
the frame consume at least one order. Thus the recursion works
to any finite order, using two more geometric orders.

It gives polynomials in $t^2$ with only the indicated zero
order division. Inputs bounded by $K$ give the bound $C_*$
for $|t|\le1$, also for the cost of correcting constraint
errors with the free data fixed at $t=1$. Indeed same-order
entries enter linearly, products of positive lower orders
have total order at most the current order, and the zero
order solve is explicit. The expanded recursion has at most
$l+1$ positive branches at each level and depth $O((l+1)^2)$.
This proves the bounds by the product count of
Lemma~\ref{l:radial}.

On this family, take the Taylor series at zero after putting
$tD,tB,tA$ into \eqref{e:formal-null}. Each coefficient on the
left through degree $n$ vanishes. For generic free zero order
velocity this follows from linearity on the right and the solved
constraints. The claim extends to every point with the required
inverses on the left by continuity. Indeed at $t=0$ the free
zero order variables parametrize an open piece of the matrix
null cone. At simple spectrum the eigenvalues range over an
open piece of the velocity cone. No nonzero linear form
vanishes on such a piece.

Finally use \eqref{e:radial-jets} to pass to ordinary jets.
Divide the \emph{free} jets and the geometry of order $j$ by
$E^j$, with cost at most $C_*$ by the assumed bounds and
homogeneity. Solve the scaled equations as above. At $t=E$,
restoring the factors $E^j$ gives precisely the solution with
the original free variables and constraints corrected in the
original units. This follows by uniqueness of the triangular
solve. Thus the original constraint error costs $C_*\epsilon$
without any inverse power of $E$. The zero order velocities at
$0,E$ differ by at most $C_* E^2$. In a complex disk of radius
$1/C_*$, reducing it if necessary, the simple spectral sections
and all the required inverses on the left are regular.
Lemma~\ref{l:coef} bounds the truncated square by $C_*$
there. Its Taylor coefficients through $n$ vanish, so Cauchy's
estimate and the cost of the initial correction give
\eqref{e:finite-null}.
\end{proof}
\section{Reading a transition from finite derivatives}
\label{s:passage}

We use the first and third alternatives in
Section~\ref{s:which}. The formal identities of the last
three sections will give the same readout in both cases.
The two sources of jets have quite different regularity.

\subsection{A moving line}

At a transition choose the first Fermi direction of the
incident frame and keep diagonalizing the orthogonal plane.
This choice moves relative to a fixed line in space. Denote
the physical fields in these partial coordinates by hats as in
\eqref{e:Psi-wall}. Use either regular branch of
\eqref{e:wall-inverse} and put
\[
       \mathfrak U_l=\mathfrak P_{d\le l}\circ\Psi^{-1}.
\]
On the overlap of the two branches these expressions differ
exactly by $\mathsf S_1$.

\begin{lemma}\label{l:moving}
Consider an infinitesimal change of frame
$\delta\widehat\theta=\omega\widehat\theta$,
$\delta\widehat k=[\omega,\widehat k]$, $\omega^t=-\omega$,
preserving $\widehat k_{23}=0$. Give $\omega_{1a}$ degree
one and count its derivatives by \eqref{e:d-table}. All terms
of $\delta\mathfrak U_l$ of degree at most $l$ vanish.
\end{lemma}

\begin{proof}
Under \eqref{e:Psi-wall} the degree $d$ is preserved, including
on the inverse since $U,H,J$ have degree zero. The $23$ angle
has degree two, being a combination of $\omega_{1a}\widehat m_b$
divided by the transverse gap. The variation preserves or
increases degree. Indeed it acts on $D,A$ as on vectors,
on $B$ by index rotations and a term of the form
$\epsilon_{iab}D_a\omega_{jb}$ up to sign. In a transverse
entry of $B$ this term has a $D_1$ or a transverse derivative
on an angle of degree at least one. The velocity variation
satisfies the same count by the commutator formula.

At simple physical spectrum near $\widehat m=0,\widehat f=0$
expand also in spatial order. By \eqref{e:consistent} the
full series $\mathfrak P\circ\Psi^{-1}$ is the spectral series
$\mathfrak V\circ\mathcal D_{\rm sp}$. The latter is unchanged
by the variation, since the spectral frame only uses the metric
and the velocity. Terms through degree $l$ in the variation
involve only the finite expression $\mathfrak U_l$. Thus
at each of these degrees all spatial Taylor coefficients vanish.
The finite expression is analytic in spatial scaling near zero.
More explicitly, parametrize the jets again by $\Psi$. After
clearing the finitely many denominators the coefficients are
polynomials in free jets with powers of $(1+U^2)^{1/2}$, analytic
for real $U$. The identities continue to every regular point
of the branch, including a physical spectral crossing. Use
the same proof on the other branch.
\end{proof}

Suppose the smallness by degree in Lemma~\ref{l:coef} holds,
including for the rotation above. The derivative of the full
spectral truncation under \eqref{e:R}, or of the partial
truncation with the first direction transported as specified,
satisfies, in their respective domains,
\begin{equation}\label{e:finite-time}
  |(\mathfrak V_{\le n})'|\le C_* E^{n+1},\qquad
  |(\mathfrak U_{2n})'|\le C_* E^{2n+1}.
\end{equation}
For a fixed first line use the conjugacy in Lemma~\ref{l:wall}.
In both cases the recursion leaves only terms above the
truncation. The extra rotation for the moving line has
$\omega_{1a}=-\widehat k_{1a}$ since a fixed line requires
$(\widehat k+\Omega)_{a1}=0$ for the frame angular velocity.
Apply Lemma~\ref{l:moving} and the coefficient bounds.
On a wing with the full spatial bounds and with
$\widehat m$ also of spatial order one,
\begin{equation}\label{e:finite-match}
 |\mathfrak U_{2n}-\mathfrak V_{\le n}\circ\mathcal D_{\rm sp}|
                                          \le C_* E^{n+1}.
\end{equation}
Indeed in simultaneous scaling of $D,B,A,\widehat m$, every
term through order $n$ has $d\le2n$ and spatial order at most
$n$. The Taylor coefficients agree by \eqref{e:consistent}.
After scaling out the smallness use the analytic estimates of
Lemma~\ref{l:coef} on a disk of radius $1/C_*$ about zero,
on the branch regular at $\widehat f=0$.

\subsection{Two sources of jets}

Set $\epsilon_0=e^{-10^9\mathsf h}$, with the orders and
small factors in \eqref{e:jet-scales}. In a Fermi frame assign
to each point a list $W_I$ for $|I|\le L_0$. We use the
following properties on $|x|\le1.3L$.
\begin{enumerate}
 \item $W_\emptyset$ agrees with the physical components through
 two derivatives to $\epsilon_0$, and
 $D_i W_I=W_{iI}+O(\epsilon_0)$ whenever defined.
 \item The identities \eqref{e:compat}, the vacuum constraints
 and the Fermi evolution \eqref{e:transport}, \eqref{e:R},
 \eqref{e:bracket}, with all available word derivatives,
 have errors at most $e^{-10^8\mathsf h}$. Time derivatives
 are along the normal labels, with
 $[\partial_\tau,D_i]=-\cG(k)_{ij}D_j$ inserted at each slot.
 \item Positive length words have size at most $e^{-20b|I|}$.
 At each point a rotation constant along its normal makes all
 off-diagonal velocities, $A$ and all brackets except $B_{11}$
 at most $e^{-20b}$ in size. On a wing this includes $B_{11}$.
\end{enumerate}
For the first choice in Section~\ref{s:which} use $X_I w$.
These assertions follow from Lemma~\ref{l:jets}, the low order
estimates on $U$, and $D=(I+Z)X$. Indeed $20 bL_0=2\cdot
10^9\mathsf h\ll Q/6$ and $L_0+10<J/10$. Passing from moving
coordinates to the time derivative at fixed normal label
only adds $-Y$ on the assigned field, with
$|y|_{X,2}\le e^{-Q/2}$. Errors in the time derivative of the
frame used at an interior slot have the high order bounds of
\eqref{e:jet-resid}.

For the third choice take the actual words in the original
Fermi frame, in current units, through
$r=\lfloor p/2\rfloor$, setting all higher entries to zero.
The positive length bound follows from \eqref{e:mixed} since
$20 b=o(\mathsf h)$. In an identity affected by truncation
each remaining product has total positive derivative count
at least $r-3$. Commuting two letters loses at most one, the
undifferentiated quadratic terms of the evolution preserve
the count, and the constraints are first order in $W$.
The same estimate applies to the last retained word if one
actual derivative is needed. Thus
$\varpi(r-3)/10>10^9$ suffices. At a point use the constant
rotation having there the value of the rotation to the
current Fermi frame. This gives exactly the current $k$.
Its bracket differs from the current one by at most $e^{-a/3}$
by \eqref{e:initial-frame}. This constant rotation acts on
all indices, including word slots. No derivative of the chosen
rotation enters the arrays.

Apply Lemma~\ref{l:radial} in either construction. Through
length $L_0-10$ the changes and the errors in the spatial
word rule and time evolution are bounded by
$e^{-10^7\mathsf h}$. For clarity, at the projected jet take
the exact infinitesimal spatial displacement or ADM evolution.
It is tangent to the space of genuine jets, on which the
projection is the identity. The assigned derivative differs
from this tangent vector by at most $C_*e^{-10^8\mathsf h}$,
by the previous properties, the projection estimate, and
the first order formulas for the evolution of words.
Applying the derivative of the projection proves the assertion.
This reasoning uses no top derivative of an infinite jet.

\subsection{Evaluation and comparison}

On the wings define
\begin{equation}\label{e:spec-reading}
                     \bar v=\mathfrak V_{\le n}
\end{equation}
on the projected jet in its full eigenframe. The velocity
divisors are controlled by Lemma~\ref{l:divisors}, with
$K=e^{Q^{6\zeta}}$. Indeed the velocities are within
$e^{-Q^{1/4}}$ of the corresponding Kasner values by
\eqref{e:physical-window} and the definition of the wings.
Also $|\nu_1+\nu_2|^{-1}$ in Lemma~\ref{l:null} is polynomial
in $V$ after ordering. The eigenframe fields have bounds
\begin{equation}\label{e:spec-small}
    |D^j\nu|\le K e^{-8bj},\qquad
    |D^j(B,A)|\le K e^{-8b(j+1)}\qquad(0\le j\le 20n).
\end{equation}
For $j\ge1$ use $20j\ge10(j+1)$ and distribute the derivatives
through the spectral rotation. The extra derivative of this
rotation in the bracket costs one more velocity derivative.
The margin absorbs $\exp P_*(L_0+Q^{6\zeta})=e^{o(b)}$.
By Lemma~\ref{l:null} the Lorentz square is at most
$e^{-100\mathsf h}$ in modulus. Corrections to the spectrum
are at most $E$ since the first terms have spatial order two.
Separately $|\bar v|_{D,r_*}\le e^{o(\cx)}$ by the chain
rule and Lemma~\ref{l:coef}. In the first case use the extra
$r_*+2$ auxiliary words and low derivatives of $Z$, and in
the third the actual words through $r+r_*+2<p$. In this last
bound work directly in the original Fermi frame, without any
point-dependent choice of the constant rotation.

In a wait use the first estimate in \eqref{e:finite-time}.
For a transition diagonalize the transverse plane in the
indicated Fermi frame. Its model gap is $u-1/u$. The inverse
branches in \eqref{e:wall-inverse} on the two halves give the
free velocities within $e^{-Q^{1/4}}$ of the two model ends,
by substitution of \eqref{e:pulse}. This verifies the inverse
bounds even at the centre. For \eqref{e:d-table} every
derivative costs at most two degrees, and each zero order
field of positive degree is small to at least $e^{-20b}$
before diagonalizing the plane. The product rule with the
margin used in \eqref{e:spec-small} gives the bounds with $E$
on the partial jets. Thus use the second estimate in
\eqref{e:finite-time}, switching branches exactly at the
model centre. At the wings use \eqref{e:finite-match}.
The time evolution errors of the projected arrays cost at
most $C_* e^{-10^7\mathsf h}$, and $E^n=e^{-10^4\mathsf h}$.
Integration gives the comparison in \eqref{e:wing} with
error $e^{-100\mathsf h}$.

For the first chart take $Z_0$ to be \eqref{e:spec-reading}
of $d_{\rm f}$ everywhere, $n=\lceil\mathfrak r(\cx_0)^3\rceil$,
in original time units. At entry the auxiliary fields are
exactly these seed data in chart units. Unit covariance and
the projection on genuine jets give equality after undoing
the unit change. The seed estimate \eqref{e:seed-est} gives
a factor $R^{-1}$ per spatial order, also after any fixed
number of $\xi$ derivatives. Lemma~\ref{l:coef} and the
absence of order one give \eqref{e:initial-Z}.

\begin{lemma}\label{l:common-high}
Two evaluations of \eqref{e:spec-reading} on a common wing
as in Proposition~\ref{p:wing} differ by at most
$e^{-100\min\mathsf h}$ in common units and order.
\end{lemma}

\begin{proof}
Normalize $h$ at the point to one, a polynomial change.
On a common neighbourhood use the actual spectral frame with
continuous signs. For either calculation let $f_I$ denote
the spectral words of $\nu,B,A$ on the projected jets.
Through length $10 n$ the preceding word estimates give
\begin{equation}\label{e:approx-word}
 |D_i^{\rm sp} f_I-f_{iI}|\le e^{-10^6\mathsf h},\qquad
                  |f_I|\le K' e^{-7b|I|}.
\end{equation}
The zero order values agree with the actual ones to the first
accuracy, including the derivative of the spectral rotation
in the bracket. Here $K'$ absorbs unit changes. Since the
representative depths are within $1+O(\varpi^2)$, the two
orders $n$ are comparable with ratio tending to this same
range.

Put $n'=\max n$. For any word through length $2n'+4$, follow
successive flows of the indicated actual spectral directions,
each for its own parameter in $[0,\rho/(10n')]$, where
$0<\rho\le1$ is a common radius with inverse polynomial cost.
Expand the final value to total order $4n'-1$ by repeated
integration of \eqref{e:approx-word}, starting on the last
segment. Earlier translations never differentiate a remainder.
The error is at most $\exp P_*(n'+\log K'+|\log\rho|)$ times
the sum of the first error and the top word bound in
\eqref{e:approx-word}. The coefficient of the product of
the distinct parameters is the prescribed ordered word.
Recover it by equidistant polynomial interpolation in each
parameter, with the same type of cost. The two zero order
values along these paths agree to the first accuracy, so
the words at the common point differ by at most
$e^{-1000\min\mathsf h}$. Apply Lemma~\ref{l:coef} through
the lesser $n$ and \eqref{e:spec-small} to the remaining terms.
This proves the lemma.
\end{proof}
\section{Agreement of the two velocity formulas}\label{s:wing-proof}

\subsection{Accuracy on a distinguished step}

If one axis remains slow for most of the elapsed
time, no fixed number of derivatives along it
need give the accuracy required in \eqref{e:wing}.
Use the full segment of Section~\ref{s:segment},
permuting the distinguished axis of Section~\ref{s:which}
to position three. We use $V=V(u)$ again, so any
polynomial in $V$ may serve as the bound in the
local estimate.

For our distinguished direction
\begin{equation}\label{e:segment-hyp}
 c-|d|\ge\sigma>0,\qquad 1/\sigma\le P(V),\qquad
                                  |d|\le e^{-a/6}
\end{equation}
after a choice of $\sigma$. In fact $c$ is the third diagonal
entry of the rotated $\cG(k)$, so use positivity at the two
ends and the convex combination in between. In the local
Fermi frame the divergence uses only off-diagonal brackets,
and the rotations add terms controlled by
\eqref{e:initial-frame}, \eqref{e:common-frame}. These estimates
give polynomial bounds for all fixed derivatives in use.
On $|x|\le1.2L$ we can follow the flow of $X$ over
optical length $4/\sigma$ inside $1.3L$ by the bound on
coordinate speeds. By \eqref{e:axis-times}, in these units
the order one and two arrays satisfy
\begin{equation}\label{e:single-small}
    |\mathcal L_j|_{D,m_j-2}\le e^{-j(1-4\varpi)\mathsf h},
                                              \qquad j=1,2 .
\end{equation}
In particular if there is a transition the active direction
cannot be the distinguished one. Otherwise at the centre
$|[X_1,X_2]^3|=2+o(1)$ by \eqref{e:common-frame} and the
model, contradicting the bound for $Z$.

Apply Proposition~\ref{p:segment} with
\eqref{e:single-small} and $\exp P(V)=e^{o(b)}$.
On the distinguished step, along each fixed label,
\begin{equation}\label{e:wing-segment}
 |(\mathcal C,\mathcal J)'|\le e^{-(2-9\varpi)\mathsf h},\qquad
                |(\mathcal C,\mathcal J)|_{D,r_*}\le e^{o(b)} .
\end{equation}

\subsection{Choosing the branch}

For a constant Kasner velocity in the temporary order with the
distinguished direction third, \eqref{e:centred} gives
\begin{equation}\label{e:area-function}
 \mathcal A(v)=\left(-v_1-v_2,\
                    -\cos\frac{2\pi v_1}{-v_1-v_2}\right).
\end{equation}
Indeed $\theta_*=\pi/2$, $B_s=i\mathsf P/c$, and the two
eigenvalues of $\mathsf P$ are $\pm(v_1-v_2)/2$.
This expression is invariant under exchange of the first
two velocities and under reflection in either of them. If
the distinguished direction has the largest negative velocity
in magnitude, the second component is $-\cos(2\pi u)$.

On a wing repeat the spatial construction of
Section~\ref{s:segment} in the true spectral frame, using
third the eigenline close to $X$. Write the result as
$(\mathcal C^s,\mathcal J^s)$. The change satisfies
\begin{equation}\label{e:axis-change}
  |(\mathcal C^s,\mathcal J^s)-(\mathcal C,\mathcal J)|
                           \le e^{-(2-10\varpi)\mathsf h}.
\end{equation}
Here and below we use only fixed low physical derivatives
in passing to this eigenline. To see the quadratic gain, write
its two transverse components as $w$. By
\eqref{e:initial-frame}, \eqref{e:common-frame} the indicated
eigenvector has projection at least $9/10$ on $X$. Thus the
third diagonal entry of $K$ is within $2|v|$ of that eigenvalue,
and the other block is separated by an inverse polynomial in
$V$. The eigenvector equation expresses $w$ as a smooth matrix
times $v$, with polynomial derivative costs. Hence $w$ has
first transverse order and $X_a w$ has second transverse order
by \eqref{e:layers}. Use the rotation
\[
 \widetilde X=X+w_a X_a+O(|w|^2)X,\qquad
 \widetilde X_a=X_a-w_a X+O(|w|^2)X_\perp .
\]
The change of $H$ has order two. In the transverse part of
$[\widetilde X_a,\widetilde X]$ the linear terms involve
$X_a w_b,w_b r$ or $w_b\zeta$. In particular $X w_a$ is
longitudinal before the new projection, so it too acquires a
second factor. The change of $\alpha_3$ uses $w_a\alpha_a$
or two factors of $w$. This proves order two for the change
of $\mathsf V$. In the interval equations the extra vector
$w_a X_a$ acting on the old solutions gives the same gain
by the transverse propagation estimate in the proof of
Proposition~\ref{p:segment}. Equivalently one may vary the
direction in the flow, integrating the transported perturbation
at each point. The spatial coefficients are controlled to
second order after evaluation on the displaced curve.
Use the lower bound for $\partial_\theta I$ and invariance
under the remaining transverse rotation. This proves
\eqref{e:axis-change}.

Define the wing velocity on this step by the local inverse
near the actual spectrum $\nu$,
\begin{equation}\label{e:dist-read}
     \mathcal A(\bar v)=(\mathcal C^s,\mathcal J^s),\qquad
                            \bar v^t\mathsf G\bar v=0 .
\end{equation}
For a model endpoint $v_1/(-v_1-v_2)$ is one of
$u,1/u,-1/(1+u)$ up to $r\mapsto-1-r$ and, after reflection,
$r\mapsto-r$. Its distance from the half-integers is at least
$e^{-C Q^{6\zeta}}$. Indeed only half-integers of size $O(V)$
can be relevant, so clear denominators and use
\eqref{e:divisor-test}. On a wing the bracket and positive
velocity derivatives in the true spectral frame are
$O(e^{-20b})$ through any required fixed order, by the
local estimates and $|c_*|\le e^{-100 b}$. Comparison along
the segment to constant coefficients and the scalar constraint
give
\[
  |(\mathcal C^s,\mathcal J^s)-\mathcal A(\nu)|+
                   |\nu^t\mathsf G\nu|\le e^{-15b}.
\]
Thus the nearby inverse cosine branch is unique, with fixed
derivative costs $e^{o(b)}$. Take $\bar v_3=\bar v_1\bar v_2/
\mathcal C^s$. This proves the required closeness and the
separate derivative bound of \eqref{e:wing}. If a pulse
intervenes, the reflected first pair belongs to the branch
at the other end by the same model comparison and separation.
By \eqref{e:wing-segment} and \eqref{e:axis-change}, integration
at the fixed label now gives a velocity error at most
$e^{-(2-12\varpi)\mathsf h}$ between two wing times.
Two uses of \eqref{e:dist-read} on a common wing with the same
distinguished axis agree exactly, by the spectral prescription
and the covariance of the observables.

\subsection{A formal identity on a line}

It remains to compare \eqref{e:dist-read} with
\eqref{e:spec-reading}. In the spectral frame count the
coefficient of $\varepsilon_3$ in a weight as a second
degree, denoted $\beta$. Its table is
\begin{equation}\label{e:beta}
\begin{array}{c|l}
0&D_3,A_3,B_{ab},\nu\\
1&D_a,A_a,B_{a3},B_{3a}\\
2&B_{33}
\end{array}
\qquad(a,b=1,2).
\end{equation}
Expand the segment formula in spatial order, replacing the
frame derivative $X$ by $t X$ and $\mathsf V$ by $t\mathsf V$
while holding $H$ fixed. At order zero the centre is regular
for $c>0$.

\begin{lemma}\label{l:line-series}
As formal spatial expansions on the spectral jets,
\begin{equation}\label{e:line-series}
 \operatorname{Taylor}(\mathcal C^s,\mathcal J^s)
                    =\left.\mathcal A(\mathfrak V)\right|_{\beta=0}.
\end{equation}
Every term omitted on the right has $\beta\ge2$.
\end{lemma}

\begin{proof}
Both sides use only $\nu,\mathsf V,A_3$ and their $X$ words.
Their arbitrary finite jets occur on coframes of the form
\[
 \theta_a=L_{ab}(x^3)\dd x^b,\qquad
 \theta_3=G_3(x^3)\dd x^3,\qquad
 \alpha=\det L,\qquad N=G_3 .
\]
Indeed $X=\partial_3$ and the equations for these data are
$\partial_3 L=\mathsf V L$, $\partial_3\log G_3=A_3$, with
the diagonal velocities arbitrary functions of $x^3$. All
positive $\beta$ fields and words vanish. The spatial Einstein
evolution preserves this block form, allowing rotation to
the transverse eigenframe. In this assertion the density is
fixed in time, with its given initial value. The calculation
in Section~\ref{s:segment} uses only the spatial evolution,
so it gives exact conservation on these jets without either
vacuum constraint. One can take just the first time variation
of the data, and then its spatial Taylor coefficients.
The scaling of derivatives is precisely that of the spectral
recursion, with spatial potential of order two.

Both sides are thus formally constant and have leading
term $\mathcal A(\nu)$. At a first positive order of
disagreement apply \eqref{e:homological} on the independent
line jets. The same nilpotent count works, and the coefficient
functions of $\nu$ may be smooth since the leading velocity
flow is zero. Each weight has invertible leading derivative
at generic velocities. This proves equality, extending by
continuity wherever the coefficients are defined. Omitted
terms have even positive $\beta$ by \eqref{e:series}.
\end{proof}

\subsection{Comparison on an actual slice}

Suppose now that both formulas are used at a common point.
Use $n,b$ from the spectral series calculation, $\mathsf h$
from the distinguished step. The depths are within a factor
$1+O(\varpi^2)$, and we may normalize the common $h$ to one.
The following argument is needed because $n$ can exceed the
number of derivatives available on the actual slice.

Write $f_I$ for the projected spectral words of
\eqref{e:approx-word}. In degrees $j=1,2$, a field of
\eqref{e:beta} with just enough innermost transverse letters
to reach degree $j$ has size at most
\begin{equation}\label{e:inner}
                       e^{-j(1-5\varpi)\mathsf h}.
\end{equation}
For actual words this follows from the rotation proving
\eqref{e:axis-change}. In detail the longitudinal component of
$[\widetilde X_1,\widetilde X_2]$ uses $Z$, transverse
derivatives of $w$ and products of first order quantities.
The mixed brackets and transverse lapse derivatives have
order one and their transverse derivatives order two. For the
zero degree variables, one or two transverse derivatives give
those orders by \eqref{e:layers}, commuting past $X$ as in
Lemma~\ref{l:currents}. The transverse spectral rotation is
a smooth function of the new $H$ with polynomial inverse
costs and has the same derivative bounds. This proves the
assertion. The projected words agree to $e^{-10^6\min\mathsf h}$
at these low orders by the constructions in Section~\ref{s:passage}.

The same bounds up to $e^{o(b)}$ factors persist with any
additional exterior word through length $n+3$. Use the
flow interpolation of Lemma~\ref{l:common-high} with the
low order field in \eqref{e:inner} as zero order input,
expanding to total order $4n-1$. The top word and derivative
errors contribute less than $e^{-1000\mathsf h}$. For transverse
letters in arbitrary slots use
\[
        [D_a^{\rm sp},D_3^{\rm sp}]
           =M^s_{ab}D_b^{\rm sp}+\zeta_a^s D_3^{\rm sp}.
\]
In the projected jets these exchanges are exact. The
coefficient $M^s$ has degree zero and $\zeta_a^s$ has degree
one. Moving transverse letters inwards, every commutator
reduces the word length while preserving total degree. Induct
on length, using the lesser of the degree and two in each
bound. This gives at least two factors of first order in
every term with $\beta\ge2$, with cost $\exp P_*(n+\log K)$.
For rational coefficients one may first extract the factors
on the circle in the proof of Lemma~\ref{l:coef}, since the
positive velocity words and the geometric jets can be fixed
there. The conclusion for the positive degree part of the
truncated composition is the bound
$e^{-(2-12\varpi)\mathsf h}$.

To control the degree zero part, expand the actual $H,\mathsf V$
along the true spectral line in its flow parameter $l$ through
order $2n-1$, with coefficients from $f_{3^j}$. The errors
over the whole segment are at most $e^{-1000\mathsf h}$
by integration of \eqref{e:approx-word} and
\eqref{e:spec-small}. In these two polynomials replace $l$
by $t l$ and multiply the second polynomial also by $t$.
For $|t|\le e^{2b}$ the first is within $e^{-2b}$ of a
constant and the second within $e^{-2b}$ of zero, on the
required polynomial range of $l$ with a complex neighbourhood
of fixed width. In these variables the equation for $l$ is
$l_s=-\sin s/(c-d\cos s)$. Its solution remains in this
neighbourhood by comparison with the constant solution.
For the centre use the analytic implicit equation near
$I=-\cos\theta/c=0$ and for the matrix use the linear
equation \eqref{e:segment-ode}. All solutions depend
analytically on $t$ with bounds $\exp P_*(V+n+\log K)$.
Only the polynomials are continued to complex arguments.
By Cauchy's estimate at $t=1$ the remainder above order $n$
is at most $e^{-1000\mathsf h}$. Returning to the true
coefficients costs at most $e^{-500\mathsf h}$ by ordinary
continuous dependence and \eqref{e:anchor}.

The coefficients just computed are those of
\eqref{e:line-series} on the projected jet. In
$\mathcal A(\mathfrak V_{\le n})$ the terms above spatial
order $n$ satisfy the same remainder bound by
\eqref{e:spec-small} and Lemma~\ref{l:coef}. Thus the two
values of $\mathcal A$ agree to $e^{-(2-14\varpi)\mathsf h}$.
Use the small Lorentz square in Section~\ref{s:passage}
and the same local inverse as in \eqref{e:dist-read}. The
velocity discrepancy is at most $e^{-(2-16\varpi)\mathsf h}$.
By \eqref{e:times} and the depth comparison this implies
\eqref{e:wing}. This completes the proof of
Proposition~\ref{p:wing} and hence of the spatial extension
and volume estimates.
\contentspart{The conditions for a last passage}
\section{What would a last passage require?}\label{s:terminal-tube}

A long wait looks much like a final approach to a Kasner
singularity. To distinguish the two we consider the spatial
derivatives of the growing bracket that are visible within
one light travel distance. A last passage forces constraints
on several of them at once. Four independent conditions
already suffice, since moving the centre supplies only
three parameters.

\subsection{An exponentially convergent region}

Use a constant time unit on the whole final region, resetting
time to zero on a sufficiently late horizontal patch and
writing $t$ for this normalized time. Use a single Fermi
frame, up to a constant rotation. With $o$ the centre, put
\begin{equation}\label{e:tube}
 \begin{gathered}
 I_t(z)=\exp(z^iD_i(t))o,\qquad
 \sup_{|z|\le100R}|W-\mathcal K|_{D,M}(t,I_t(z))
                          \le d_0 e^{-\gamma t},\qquad t\ge0,\\
 \mathcal K=(K,0,0),\qquad
 K\simeq K(p,u),\quad p>0,\quad 1\le u<\infty,\qquad
 h_\infty=-\tr K,\qquad g=p/u .
 \end{gathered}
\end{equation}
In this section $K\simeq K(p,u)$ means orthogonal equivalence.
We take $h_\infty$ close to one and $\gamma>0$.
The maps $I_t$ are embedded. We call this a Kasner tube.
The radius $R$ is taken large depending on $K$, in particular
$gR$ large, and then $d_0$ small depending also on $R,\gamma$.
The required order $M$ will be fixed independently of $K$.
We include the case of repeated negative velocities in this
local analysis.

An infinite record with finitely many passages gives
\eqref{e:tube} with any prescribed fixed $R$, any sufficiently
late base time, and $d_0$ tending to zero. Indeed by the
proof of Theorem~\ref{t:alternative} the unit tends to a
positive limit and $V$ stays bounded. On the final waits
$\Xi\asymp a$. Equation~\eqref{e:restart-scale} preserves a
lower bound $a\ge c Q$ once $c$ is smaller than the starting
ratio, $\theta/\MM$ and the lower bound of the second ratio
in that minimum. In original harmonic time $a,Q$ are therefore
comparable to elapsed time on this tail. The rotations at
the seams converge exponentially at the centre, with
\eqref{e:initial-frame} on their derivatives. In the original
frame the estimates on a wait give \eqref{e:tube} at the
centre and then on the whole fixed ball by radial integration.
The maps are embedded by Lemma~\ref{l:embedded} and the
change of frame, whose derivative along the fixed ball is
exponentially small. The original coordinate diameter of
the ball tends to zero by \eqref{e:projection-size}. In fact
the limiting $u$ here is irrational. From any late entry
all remaining changes in $u$ together are $O(e^{-cQ})$, so
a rational limit would trigger \eqref{e:divisor-test}.

In the moving coordinates $z$, write
$D_i=P_i^a\partial_{z^a}$ and $Y=(\dd_z I_t)^{-1}\partial_t I_t$.
The derivative at fixed label is $\partial_t-Y\cdot\partial_z$.
For variations of time and of the parameter the spatial
displacement in frame components along $I_t(sz)$ satisfies
\begin{equation}\label{e:radial-time}
 \frac{\dd v^b}{\dd s}=\delta z^b-\delta t\,z^i\cG(k)_{ib}
                          +v^a z^i C^b_{ai},\qquad v(0)=0 ,
\end{equation}
with $[D_a,D_i]=C^b_{ai}D_b$. Consequently
\begin{equation}\label{e:cone-frame}
 P=I+O_R(d_0e^{-\gamma t}),\qquad
 Y=-\cG(K)z+O_R(d_0 e^{-\gamma t})
\end{equation}
through any reserved order. In particular the side is strictly
inward for backward causal propagation. At any smaller fixed
radius comparable with $R$, it pays the boundary terms of
the energies below if $gR$ is sufficiently large.

We will use differences of \emph{components} evaluated at
the same $z$ in two such charts, allowing different limiting
matrices, centres and solutions. For $3\le m\le M-2$,
\begin{equation}\label{e:cone-difference}
 \|\Delta(P,Y)\|_{H^m(B_{4R})}\le C_R\|\Delta(W\circ I_t)\|_{H^m(B_{4R})},
 \qquad \|\Delta(P,Y)\|_\infty\le C_R\|\Delta(W\circ I_t)\|_\infty .
\end{equation}
The second bound follows directly from \eqref{e:radial-time},
since $C$ is a linear function of $W$. At derivative order
$j\ge1$ each top difference on the right of the variation
equation has the factor $s^j$ from evaluation at $sz$.
The $L^2$ change of variables costs $s^{-3/2}$, integrable
with this factor. For undifferentiated differences use
embedding. Variation of constants, inversion and induction on
the order prove the first bound. The same proof gives the
bounds for linearized fields.

The initial horizontal graph of Section~\ref{s:graphs} can
be extended within such a tube to be horizontal at any later
time $S$ on a ball of radius $20R$. Choose a smooth decreasing
cutoff $b$ equal to $S$ through $30R$, zero beyond $60R$,
and solve $t=b(|z(t,x)|)$ along fixed labels. In the intervening
annulus $\partial_t|z|\ge g |z|/2$ at fixed $x$. Hence the
root is unique and the graph has optical slope at most
$C/(gR)<1/2$ by implicit differentiation. This can be done
in disjoint tubes simultaneously. In using \eqref{e:tube}
outside the construction of Theorem~\ref{t:alternative} we
require a common regular compact graph at the base, with a
patch in the initial regular collar away from these balls.

\subsection{Suppressed variations}

Fix an integer $r\ge 8$ and a sufficiently large $U>2r$.
For $1\le u<2U$ choose $k$ so large that
\begin{equation}\label{e:cut-order}
         k>4U+4,\qquad
 k\lambda_{\min}(\cG(K))>\|\cL_K\|+h_\infty+4
\end{equation}
uniformly in this range. For $u>U$ we will also have an
estimate with $k=r$. Use either estimate in the overlap.
Define the finite vector of centre values
\[
            H(t)=\big((D_I W)(t,o)\big)_{|I|<k}.
\]
Write $\iota A$ for the vector with only the constant
velocity component $A$ at length zero. For two tubes put
$b=\|\Delta(W\circ I_0)\|_{H^l(B_{4R})}$ and use the same
letter for the corresponding linearized norm. We choose $l$
below. All constants in the next proposition may depend on a
small neighbourhood of the limiting parameters. The orders
$k,l,M$ have upper bounds depending only on $r$.

\begin{proposition}\label{p:secants}
Use sufficiently small neighbourhoods of a fixed limiting
matrix $K_*$, with common bounds in \eqref{e:tube}.
\begin{enumerate}
 \item For $1\le u<2U$ there is a $\beta>0$ such that
 \begin{equation}\label{e:bounded-secant}
    |\Delta K|+\sup_{t\ge0} e^{\beta t}
                |\Delta H(t)-\iota\Delta K|\le C b .
 \end{equation}
 For a linearization the same bound holds with $A$ in place
 of $\Delta K$ whenever the indicated supremum is finite for
 some constant symmetric $A$.
 \item For $u>U$ write $p_*,g_*$ for the central limiting
 parameters. With $\omega=2p_*-(r-3/4)g_*>0$,
 \begin{equation}\label{e:large-secant}
                    \sup_{t\ge0}e^{-\omega t}|\Delta H(t)|\le C b .
 \end{equation}
 This holds also for linearizations with finite left side.
\end{enumerate}
We may take the constants uniform when the base is moved to
any later time in one tube and time is reset there.
\end{proposition}

We call the linear variations with finite left side
\emph{slow} at the indicated cut. This is a closed linear
condition on variations on any regular slice controlling the
base data and all fixed finite time readings continuously.
Indeed for the first case \eqref{e:bounded-secant} applied
to differences also gives convergence of the constants $A$.
The subtraction there will retain even a neutral bracket
derivative as an obstruction to a last passage.

\subsection{The two time directions of integration}

Here is the elementary estimate used in both cases.
Let $E\ge0$ be a high order energy norm, $Z$ a vector
satisfying
\begin{equation}\label{e:both-ends}
 \begin{aligned}
 E'&\le\omega_- E+C\epsilon(E+|Z|)+F,\\
 |Z'-L_* Z|&\le C(E+\epsilon |Z|)+F,\qquad
              E(0)+|\Pi_- Z(0)|\le C b ,
 \end{aligned}
\end{equation}
where $\omega_-<\omega$, $L_*$ has no spectrum on
$\Re z=\omega$, and $\Pi_-$ projects onto the lower spectrum.
If $z_*=\sup e^{-\omega t}|Z|$ is finite, then for sufficiently
small $\epsilon$,
\begin{equation}\label{e:two-bound}
       z_*+\sup e^{-\omega t} E\le
                           C'(b+\sup e^{-\omega t}F).
\end{equation}
Integrate the first inequality forward. The weighted supremum
of $E$ is bounded by $C'(b+\epsilon z_*+\sup e^{-\omega t}F)$.
Integrate the lower part of the vector equation forward
and the upper part backward from infinity. The boundary
term vanishes by finiteness of $z_*$ and the strict spectral
gap. The two convolution kernels in these directions are
integrable even with polynomial factors from Jordan blocks.
Substitution of the estimate of $E$ gives \eqref{e:two-bound}.

\subsection{Bounded Kasner parameter}

Take $l=k+7$ and the square root $E$ of the sum of squared
$L^2(\dd z)$ norms on $B_{4R}$ of the differences of the
pulled back optical words of lengths $k$ through $k+4$.
Use $Z=\Delta H-\iota A$ with $A=\Delta K$, or the assumed
limiting constant in the linearized case. At the centre the
constant matrix on the words below $k$ is
\begin{equation}\label{e:low-words}
 (L_* Z)_I=\big(\cL_{K_*}-\sum_{\text{slots of }I}\cG(K_*)\big)Z_I
                  +\cA_W^a Z_{aI},\qquad Z_{|I|=k}=0 .
\end{equation}
The sum acts on each word index separately and $\cA_W^a$
are the principal matrices. This triangular matrix annihilates
$\iota A$ for every $A$. Choose $\omega=-\beta$ with
$0<2\beta<\gamma$ so close to zero that the strictly
negative spectrum is below $-2\beta$.

We verify \eqref{e:both-ends} with $\omega_-=-1$ and
$F=C\epsilon e^{-\gamma t}|A|$. For a word of length $i>0$
the commuted equation has reaction
$\cL_K-\sum\cG(K)$ at the constant state, by
\eqref{e:transport} and \eqref{e:reaction}. Its other terms
are products of deviations from that state with total
derivative count $i$. For the differences keep the first
principal part and the first chart transport. The coefficient
differences in the principal terms multiply positive words of
the second solution. Through $k+2$ the word differences on the
ball after subtracting the constant have suprema bounded by
\[
                 C_R (E+|Z|)+C_R d_0 e^{-\gamma t}|A|.
\]
Indeed at the high orders use two Sobolev embeddings, writing
the derivatives of a word difference by the first $D$ and
subtracting the frame difference on the second word.
Equation~\eqref{e:cone-difference} bounds this last error
by $C_R d_0e^{-\gamma t}\|\Delta(W\circ I_t)\|_\infty$.
For the lower orders integrate radially, using
$\partial_s(W_I\circ I_t)(sz)=z^a(W_{aI}\circ I_t)(sz)$
with the notation $W_I=D_I W$. Absorb the small multiple
of the supremum. The high order energy thus has all difference
errors allowed in \eqref{e:both-ends}. A zeroth order
velocity difference multiplying the reaction always has a
factor decaying as $d_0 e^{-\gamma t}$, since all constant
velocities with zero bracket and lapse gradient are equilibria.
In integration the volume term costs
$-\Div_z Y/2=h_\infty+O_R(d_0 e^{-\gamma t})$ in the norm.
Use \eqref{e:cut-order} and the strict boundary speed.
At the centre use \eqref{e:low-words}, with the trace of
the length $k$ terms paid by $E$ and the small errors above.
The size of the neighbourhood and $d_0$ allow arbitrary
$\epsilon$ after the other constants have been fixed.
The initial bound follows from \eqref{e:cone-difference} and
$\Pi_-\iota A=0$.

For differences the weighted supremum of $Z$ is finite by
\eqref{e:tube}. Apply \eqref{e:two-bound} and
$|A|\le|\Delta H(0)|+|Z(0)|\le C b+z_*$ to absorb the extra
term. This proves \eqref{e:bounded-secant}. The same calculation
is linear at a single background and proves the asserted
linearized bound without constructing a family of terminal
solutions.

We also record a scalar consequence for changes of harmonic
time. For a wave $f$, write $P_0=\partial_t f$ and $Q_i=D_i f$.
Then
\begin{equation}\label{e:clock-wave}
      P_0'=D_i Q_i+b_i Q_i,\qquad Q'=-\cG(k)Q+D P_0 .
\end{equation}
In the bounded range, for a constant $P_\infty$,
\begin{equation}\label{e:clock-est}
 |f(t,o)|\le C(1+t),\qquad
    |(P_0-P_\infty,Q)|_{D,k}(t,o)\le C e^{-2\beta t}
\end{equation}
after reducing $\beta$ if needed. For this use the words of
orders $k+1$ to $k+5$ in the high energy. The limiting
reaction is $\diag(0,-\cG(K))$, so the low word matrix
has just one simple zero and all other rates strictly
negative. The high energy satisfies the first line of
\eqref{e:both-ends} with error $C e^{-\gamma t}(E+|Z|)$
and the low equations have error
$C(E+e^{-\gamma t}|Z|)$. First integrate the high inequality
and insert it in the low equation with the bounded limiting
semigroup. The integral Gronwall inequality gives boundedness.
The high energy now decays exponentially, so the stable part
decays and the zero component has an exponentially accurate
limit. This proves \eqref{e:clock-est} and, by the equations,
the corresponding mixed time derivatives at the available
orders.
\section{Uniform derivative order at the flat end}\label{s:axial}

The order in \eqref{e:cut-order} would tend to infinity as
$u\to\infty$. In this section we prove the second part of
Proposition~\ref{p:secants} at fixed order. The loss from
integrating on a moving three-dimensional ball is almost
one full unit of exponential growth. On its central line the
loss is only $g/2$. To pass between them we will use the two
transverse orders of Section~\ref{s:axis} twice, first on the
solution and then on differences.

Set $m=r+20$, $l=m+2$, and take $M\ge100(m+10)$ in
\eqref{e:tube}. Rotate by a constant so the limiting matrix is
close to $\diag(0,0,-1)$, with most negative direction close
to $e_3$. Start \eqref{e:common-rotation} with $O(0)=I$,
$\iota=3$, in the time of the tube. Use
$\mathcal L_0=(W,O)$ and \eqref{e:layers}. Fix all energy
orders and small rate tolerances first, take $U$ large and
$h_\infty$ close to one, then $R$ large and the initial tilt
and $d_0$ sufficiently small. Constants can depend on the
limiting neighbourhood. We can decrease $\gamma$ in
exponential bounds.

\subsection{Recovering transverse decay on one ball}

We claim that on $B_{4R}$ in the radial chart
\begin{equation}\label{e:recover}
 |\mathcal L_1|_{D,m+6}\le C e^{-.85t},\qquad
 |\mathcal L_2|_{D,m+6}\le C e^{-1.65t}.
\end{equation}
The third row $n^t$ of $O$ satisfies
$n'=-(I-nn^t)k n$. The linearization at the most negative
direction has rates below $-.9$. Hence $n$ approaches it
exponentially and $v$ decays. Also $O$ stays close to $I$
and has limit $O_\infty$ at the centre. Positive words on
$O$ decay exponentially through order $M-10$. Indeed in the
left variation equation of Section~\ref{s:axis}, the mixed
rotation block has coefficient $l_{\rm ax}I-H$, where
$l_{\rm ax}=K_{33}$ in the moving frame. The other couplings
cost $O(|v|)$, every slot contributes $-\cG(k)$ and all
positive words on $k$ decay. Integrate successively from zero
along fixed labels, which stay in the ball backwards. Radial
integration then gives $O-O_\infty=O_R(e^{-\gamma t})$
throughout. The smallness here and for the positive words
can be made arbitrarily strong by decreasing the tilt and
$d_0$ after fixing the radius.

Consider the ordered coordinates and their axis
\begin{equation}\label{e:ordered-box}
 F_t(z)=\exp(z_1 X_1)\exp(z_2 X_2)\exp(z_3 X_3)o,
        \qquad |z_i|\le10R,\qquad \ell_t(s)=F_t(0,0,s).
\end{equation}
The map $I_t^{-1}F_t$ is exponentially close to $O_\infty^t z$
through order $M-20$ by \eqref{e:cone-frame} and the flow
equations. It is injective and contains $B_{4R}$ in its image.
The coordinate velocity is
\[
       (\dd_z F_t)^{-1}\partial_t F_t
          =-O_\infty\cG(K)O_\infty^t z+O_R(e^{-\gamma t})
\]
by differentiating the flows with \eqref{e:transverse}.
The transverse block of the limiting contraction is close
to the identity, the third diagonal entry is $g$ and the
mixed entries vanish. Thus each face has boundary speed
sufficient for the energy inequalities. On the axis write
$\partial_t\ell_t=w^i X_i$. The flow variation gives
\begin{equation}\label{e:line-speed}
 \begin{gathered}
   \partial_s w^a=-2v_a+w^b M_{ba},\qquad
   \partial_s w^3=-c+w^b\zeta_b,\qquad w(0)=0,\\
 \partial_t(f\circ\ell_t)=f'+w^3\partial_s f+w^a X_a f,\qquad
             D_i f=O_{3i}\partial_s f+O_{ai} X_a f .
 \end{gathered}
\end{equation}
Fields on the second line are evaluated on the axis.
In particular $w^3=-gs+O_R(e^{-\gamma t})$.

Write $N_j=\sup_{F_t}|\mathcal L_j|$. Let $E_j$ denote
the order six energy norm of Lemma~\ref{l:transverse} on the
box with measure $\dd z$, and $e_j$ an equivalent $H^1(\dd s)$
energy norm on the axis. For $j=1,2$ we have
\begin{equation}\label{e:recover-energy}
 \begin{aligned}
 N_j&\le C(e_j+E_{j+1}),\\
 E_{j+1}'&\le(-j+.02)E_{j+1}+C\mathcal P_{j+1}^*,\\
 e_j'&\le(-j+.02)e_j+C E_{j+1}+C\mathcal P_j^* .
 \end{aligned}
\end{equation}
Here $\mathcal P_i^*$ consists of the products in
\eqref{e:layer-energy} with supremum norms through twelve
full derivatives, and $\mathcal P_1^*=0$. The first inequality
integrates along $X_2$ and then $X_1$, since $X_a\mathcal L_j$
is in the next array. For the second use the proof of
Lemma~\ref{l:transverse} with six full derivatives on the
indicated array. Each lower factor needs at most seven.
The divergence of $D$ in these coordinates is small.
The additional volume contribution is
$h_\infty+o(1)$ as in the proof of \eqref{e:bounded-secant},
accounting for one order.

On the axis the wave principal matrix, apart from $w^3 I$,
is $\cA_W(n)$. Rotate the positive matrix commuting with
$\cA_W(e_3)$ in Section~\ref{s:all-frequencies} to commute
with this matrix, using equivariance of the principal part.
Its time and space derivatives are small. The other rows
use transport with the triangular weights of
Lemma~\ref{l:transverse}. Each longitudinal derivative adds
$-g+o(1)$ from $w^3$, with a volume cost $g/2+o(1)$.
The transverse inputs to $H^1$ on the axis cost $C E_{j+1}$
by embedding. This proves the last inequality, choosing the
fixed tolerances sufficiently small throughout.

By one-sided interpolation on the box,
\[
            \sup_{F_t}|\mathcal L_i|_{D,m+6}\le C N_i^{.96}
                                  \qquad(i=1,2).
\]
Indeed coordinate derivatives through order $M-60$ are
bounded and $1-(m+6)/(M-60)>.96$. Use inward differences
and convert back to frame derivatives. Thus
$\mathcal P_2^*\le C N_1^{1.92}$. For $e_1+A E_2$ take $A$
large to absorb the linear $C E_2$, then use initial
smallness and the uniform smallness of $N_1$ to absorb
the superlinear term. This gives
$e_1+E_2+N_1\le C e^{-.94t}$, and $N_2\le C E_2$ initially
gives the same rate. Now $\mathcal P_3^*$ is bounded by
$C(N_1^{.96}N_2^{.96}+N_1^{2.88})$ and this and
$\mathcal P_2^*$ are $O(e^{-1.80t})$. Integrate first the
$E_3$ and then the $e_2$ inequality to obtain
$N_2\le C e^{-1.80t}$. Interpolation proves \eqref{e:recover}.

\subsection{Differences on the ball and on the line}

For two tubes use their respective maps $I_t$ to the same
$z$ ball of radius $4R$. Let $H_j$ be the energy norm of the
difference of the components of $\mathcal L_j$ through order
$m-4j$, $0\le j\le2$, computed with the first frame and
equivalent to the corresponding ordinary Sobolev norm. Then
\begin{equation}\label{e:radial-levels}
 \begin{aligned}
 H_0'&\le 1.02 H_0,\\
 H_1'&\le .02 H_1+C e^{-.85t} H_0,\\
 H_2'&\le -.98 H_2+C e^{-1.65t}H_0+C e^{-.85t}H_1 .
 \end{aligned}
\end{equation}
To verify these bounds, subtract the equations on the two
charts before commuting. Retain the transport, principal
matrices and same order coefficients of the first. Their
estimates are those of \eqref{e:recover-energy}, with the
same one unit volume loss. For the zeroth array apply
\eqref{e:flat-energy} and the triangular estimate on the
rotation. In the principal and transport differences use
\eqref{e:cone-difference} on the coefficients and one space
derivative on the second background. At order zero the latter
is as small as desired. At positive orders use
\eqref{e:recover}. The other coefficient differences use
$W,O,D(W,O)$ through at most $m-4j$ derivatives multiplying
the $j$th background array. In products at order two the
first order difference needs at most $m-7$ derivatives, and
its other factor has rate $-.85$. If the difference falls
on a coefficient both factors retain this rate. The four
orders between successive norms pay for the derivative and
embeddings, also when a frame is differenced. This proves
\eqref{e:radial-levels}. The initial norms are at most $C b$
by \eqref{e:cone-difference} and $O(0)=I$. Consequently
\begin{equation}\label{e:radial-growth}
 H_0\le C b e^{1.02t},\qquad H_1\le C b e^{.20t},\qquad
                                     H_2\le C b e^{-.60t}.
\end{equation}

Now compare on the two axes $\ell_t$ over $|s|\le R$ at
matching $s$. In the respective radial charts the curves
differ in $C^{r+5}$ by at most $C H_0$ by their flow
equations. The cost of changing point on the second
background is thus at most $C e^{-.85t}H_0$ and
$C e^{-1.65t}H_0$ on the two positive orders. By embedding,
\begin{equation}\label{e:line-input}
 \|\Delta\mathcal L_1\|_{C^{r+5}}\le C b e^{.20t},\qquad
 \|\Delta\mathcal L_2\|_{C^{r+5}}\le C b e^{-.60t}.
\end{equation}
Put $U_0=\Delta(\mathcal L_0\circ\ell_t)$. The first line
of \eqref{e:line-speed} gives, for $1\le j\le r+3$,
\begin{equation}\label{e:diff-speed}
 \|\Delta w\|_{H^j}\le C\big(\|U_0\|_{H^j}
                       +\|\Delta\mathcal L_1\|_{H^{j-1}}\big),
\end{equation}
since $D O$ on the line uses just $\partial_s O,X_a O$.
We can therefore improve \eqref{e:line-input} to
\begin{equation}\label{e:line-improve}
       \|U_0\|_{H^{r+3}}\le C b e^{.25t},\qquad
       \|\Delta\mathcal L_1\|_{H^{r+2}}\le C b e^{-.55t}.
\end{equation}
First use the line energy of \eqref{e:recover-energy} on
the zeroth array through $r+3$ derivatives. The same order
rate is at most $.05$. The transverse inputs have the first
bound of \eqref{e:line-input}. Differences of speeds and
other principal coefficients multiply exponentially small
background derivatives, so by \eqref{e:diff-speed} they add
at most $C e^{-\gamma t}\|U_0\|_{H^{r+3}}$ and a constant
times the transverse input. Integration gives the first
improvement. Now take the first array through $r+2$
derivatives. Its same order rate is at most $-.95$.
The input from the second array has rate $-.60$ and
the coefficient differences use the zeroth array through
$r+3$ multiplied by $C e^{-.85t}$. This proves the second
improvement. All these bounds also follow on differentiating
the equations at a single background.

\subsection{Separating the last retained derivative}

We need a more precise longitudinal energy to distinguish two
rates separated by only $g$. In a diagonal limiting frame
there is a positive matrix $T_K$ with
\begin{equation}\label{e:sharp-line}
 [T_K,\cA_W(e_3)]=0,\qquad T_K\cL_K+\cL_K^t T_K\le4p T_K .
\end{equation}
Denote the three block variables of
Section~\ref{s:all-frequencies} by $\tilde r,\tilde l,\tilde z$.
Put $D=\cG(K)_{aa}$,
$D_b=\cG(K)_{bb}$ for the other transverse index $b$.
Their reactions from \eqref{e:reaction} are
\[
 -D \tilde r,\qquad -(4D-g)\tilde l+(D-g)\tilde z+\sqrt2(2D-D_b)\tilde r,\qquad
       -(3D-g)\tilde l-g \tilde z+\sqrt2(2D-D_b)\tilde r.
\]
Take the block square
\[
       2 k_{a3}^2+(\tilde l)^2+\frac{D-g}{3D-g}(\tilde z)^2+M'(\tilde r)^2 .
\]
The mixed $\tilde l\,\tilde z$ terms cancel, $D>g$, and a large $M'$ pays
for the inputs from $\tilde r$. Use the original weights on
$k_{ab},c_{3ab},c_{123}$, and the same small weight on
$k_{33},s_3$. Indeed $s_3$ has negative diagonal and receives
only $c_{a3a}$ with strictly negative rates. The longitudinal
principal part exchanges equal weights as before. The maximal
reaction is attained by $B_{11}$, proving \eqref{e:sharp-line}.

On the first axis take $T_K$ at its limiting matrix,
rotating it smoothly to commute with $\cA_W(n)$ pointwise.
The rotation tends exponentially to a constant with
exponentially small derivatives. Use ordinary squares for
$O$. Now set
\[
       Z=(\partial_s^j U_0(t,0))_{0\le j<r},\qquad
             E\simeq\|\partial_s^r U_0\|_{H^1(\dd s)} .
\]
The full $H^{r+1}$ norm is at most $C(E+|Z|)$ by integration.
We claim \eqref{e:both-ends} with
\[
          \omega_-=2p_*-(r-1/2)g_*<\omega,\qquad
                              F=C b e^{-.55t}.
\]
In the two highest derivatives each slot gives $-g$ from
the first $w^3$ and the volume cost is $g/2$. Use
\eqref{e:sharp-line} on the velocity system and use $v$
in the first transverse array as input to $O'$. Differences
of coefficients multiply background derivatives controlled
by \eqref{e:diff-speed}, \eqref{e:line-improve}. The
derivatives of the symmetrizer and the deviations from the
constant coefficients can be made arbitrarily small after
the limiting point and $R$ have been chosen. In particular
the rate error can be taken smaller than $g_*/8$. The centre
equations at order $j<r$ have constant part
\[
  (\cL_{K_*}-jg_*)Z^W_j+\cA_W(e_3)Z^W_{j+1},
                \qquad -jg_* Z^O_j
\]
in diagonal axes, truncating the last row. The omitted trace
at $r$ costs $C E$ by the one-dimensional trace inequality,
and the remaining terms are those in \eqref{e:both-ends}.
This finite matrix has no rate $\omega$ by
\eqref{e:reaction}. The initial values cost $C b$.

For a difference of tubes $Z$ is bounded. For a linearization
satisfying the hypothesis in \eqref{e:large-secant}, $Z$ is
$O(e^{\omega t})$ before applying \eqref{e:two-bound}. Indeed
differentiate the rotation at the centre, using the mixed
negative block, integrable remaining couplings and nonpositive
slot rates as at the start of this section. The forcing at
each word order involves the corresponding velocity variation
or lower rotation variations with decaying coefficients.
Integration uses $\omega>0$. This controls the variation
of $O$ through $r-1$ and hence the axial derivatives.
Thus \eqref{e:two-bound} gives $|Z|+E\le C b e^{\omega t}$.

To recover the desired words in the original frame expand
$D=O^t X$. Order the $X$ words with all longitudinal letters
on the left, by $[X_a,X_3]=M_{ab}X_b+\zeta_a X_3$.
Commutator coefficients need only $W,O,D O$ and their
derivatives of order at most the word length minus two,
so their differences use shorter words. At the centre
pure axial words are in $Z$. Words ending in one transverse
letter use \eqref{e:line-improve}. Those ending in two or
more use the second array in the three-dimensional estimate
\eqref{e:radial-growth}, with arbitrary exterior derivatives
through the required order. Differencing those exterior
frames adds at most $C e^{-1.65t}H_0$ by
\eqref{e:cone-difference}. Induction on the length proves
\eqref{e:large-secant}. All smallness conditions used here
hold uniformly when restarting at a later base, with the
same limiting matrix and a smaller tube error.

\subsection{Scalar waves in the same region}

For \eqref{e:clock-wave} apply the three-dimensional estimates
to $F=(P_0,Q)$ and to $X_\perp F,X_\perp^2 F$. They satisfy
\eqref{e:radial-levels} with a constant times the initial norm
in place of $b$ in \eqref{e:radial-growth}. Indeed $X_a'$
preserves the transverse slots. The transverse part of
$[X_a,D_i]$ is small and its longitudinal part is a bounded
multiple of first order quantities by \eqref{e:comm-plane}.
Differentiating once more gives either another transverse
slot, a second order factor, or two first order factors.
The same count applies to the reaction coefficients of
\eqref{e:clock-wave}. Use \eqref{e:recover}, with the ordinary
symmetric energy since the limiting reaction is nonpositive.
The proof of \eqref{e:line-improve} thus applies to $F$ and
$X_\perp F$. Finally on the line take
$E=\|\partial_s F\|_{H^r}$, $Z=F(t,0)$. Each positive slot
gives $-g$, with the volume cost $g/2$. Hence
\[
 \begin{aligned}
 E'&\le-g E/2+C e^{-\gamma t}(E+|Z|)+C e^{-.55t},\\
 Z'&=(0,-\cG(K)Q(t,o))+O(E+e^{-\gamma t}|Z|+e^{-.55t}).
 \end{aligned}
\]
Integration as for \eqref{e:clock-est} gives boundedness,
then convergence with an exponential rate depending on $K$.
The same ordering of slots recovers all centre words through
$r$. This proves \eqref{e:clock-est} also here for some
positive exponent.
\section{Independent vacuum variations at several positions}\label{s:joint}

The optical estimates give restrictions on jets at a late
time. To get restrictions on data on a regular slice there
are two more questions. Can the perturbations be made
independently subject to the constraints? How do the
restrictions change when the perturbation also changes
the foliation?

\subsection{The rank statement}

Let $\mathcal H$ be the Hilbert coordinate space of a
neighbourhood of the seed in the vacuum constraints at
$H^q\times H^{q-1}$, with or without the fixed trace $-1$.
We give the coordinates below. A candidate consists of the
data and a spatial position with \eqref{e:tube} in the frame
of the initial slice. At several distinct positions require
a common compact base graph as in Section~\ref{s:terminal-tube}
with disjoint base balls. The finite region up to the graph
and a little past it is regular. The estimates apply in
particular to every finite collection of last passages from
Theorem~\ref{t:alternative}.

Fix any countable set $D_0\subset[1,\infty)$ containing
the half-integers, for instance all rationals. Set
\begin{equation}\label{e:rank-number}
 \begin{aligned}
 n(u)&=\#\{(a,b)\in\NN_0^2: a u+b/u\le2\},\\
 s_r(u)&=\min\{r,n(u)+\one_{\{u\in D_0\}}+\one_{\{u=1\}}\} .
 \end{aligned}
\end{equation}
For $u>1$ this count $n(u)$ equals
$\lfloor 2u\rfloor+1+\one_{\{u\le2\}}$ and $n(1)=6$.
In particular $s_r(u)\ge4$. For limits in $D_0$ compare
candidates with that same limiting ratio. In this case in
\eqref{e:bounded-secant} also require the linear limiting
constant $A$ to be tangent at $K$ to the orbit of scaling
and orthogonal conjugation,
\begin{equation}\label{e:orbit}
           A=a K+[R,K],\qquad R^t=-R .
\end{equation}
This remains a closed condition. In the range of
\eqref{e:large-secant} no such condition is needed.

The number $n(u)$ has a direct interpretation in the linear
theory of Petersen \cite{Petersen}. Order the proper time
exponents as
$(p_1,p_2,p_3)=(1+u,1+1/u,-1)/(1+u+1/u)$. The two families
of nondecaying twist solutions on exact Kasner have positive
integer indices up to
\[
 \frac{p_2-p_3}{1-p_1}=1+2u,\qquad
 \frac{p_1-p_3}{1-p_2}=1+2/u .
\]
The two first modes agree up to sign and gauge. At $u=1$
there is one more mixed mode, corresponding to $a=b=1$.
This gives exactly $n(u)$. We will need a lower bound on
rank for differences of solutions with the same kind of
asymptotics, even with no uniform bound on $u$.

\begin{theorem}\label{t:joint}
For any fixed $r\ge8$ a single finite $q$ suffices for the
following statement, independently of the number of positions
and of all limiting velocities. At $m$ distinct candidate
positions the slow variations at every centre form a closed
linear subspace $\mathcal N\subset\mathcal H\oplus\RR^{3m}$
with
\begin{equation}\label{e:joint-rank}
           \operatorname{codim}\mathcal N\ge
                      \sum_{i=1}^m s_r(u_i)\ge4m .
\end{equation}
For two sequences of candidates tending to this candidate,
with common tube bounds and spectral cuts, every weak limit
of their normalized differences in data and positions belongs
to $\mathcal N$.
\end{theorem}

To see the assertion on differences, the initial quantity
$b$ in Proposition~\ref{p:secants} is bounded by a fixed
multiple of the distance in data and positions. This is
finite time differentiability in Section~\ref{s:local}
followed by differentiation of the spatial flows. Divide
the estimates by that distance and pass to the limit at each
fixed time. Weak convergence suffices since every finite
collection of linearized centre readings is finite dimensional
and the finite time maps are continuously differentiable. In \eqref{e:bounded-secant} the normalized
limiting-matrix differences are bounded and we pass to a
converging subsequence. For a fixed $u$ their limit belongs
to \eqref{e:orbit}, since the orbit is a smooth embedded
submanifold locally, including at $u=1$. The bounds have
one constant for all finite times and so give the slow
condition. Closedness follows from Proposition~\ref{p:secants}.
We prove the rank in the next three subsections.

\subsection{One shift compensates a change of clock}

Consider any variation of the observation coordinates and
frame in a fixed spacetime, including one induced by moving
the initial slice. The new harmonic time at the same event
has variation a scalar wave $f$. Use \eqref{e:clock-wave}
and \eqref{e:clock-est} at the centre. At a fixed event the
variations of normal, frame and log lapse are
\[
      -Q_i e_i,\qquad R_{ij}e_j-Q_i n,\qquad -P_0,
                 \qquad R^t=-R .
\]
Differentiation of the spatial Fermi condition gives
\begin{equation}\label{e:rotate-gauge}
        R_{ij}'=Q_i A_j-Q_j A_i+Q_a\Gamma_{aij}.
\end{equation}
Indeed the variation of the time vector is
$-P_0\partial_t-Q_a D_a$, and the two boosts pair with
$\nabla_{\partial_t} n$ in the spatial components. Hence $R$
has a constant limit $R_\infty$ with exponential accuracy,
and its positive words through order $k$ decay exponentially.
To see the latter, commute the slots in \eqref{e:rotate-gauge}.
Each supplies $-\cG(k)$, with strictly negative rates at the
limit, and differentiated coefficients carry exponential decay.
Induct on the length, decreasing the rate if necessary.

The variation of a frame derivative is
$-P_0 D_i+R_{ij}D_j-Q_i\partial_t$. The variations of
$k,B,A$ at the event use only these coefficients, their first
derivatives and the scaled connection. For example the
variation of $n$ in $k$ contributes
$-D_i Q_j-Q_a\Gamma_{iaj}$, while the bracket uses the
difference of two covariant derivatives. By the wave estimates
all terms with $Q$ or a positive derivative of $P_0,R$
decay exponentially. Thus the only limiting term for the
centre words is the velocity
\[
                      -P_\infty K+[R_\infty,K].
\]
This is of the form \eqref{e:orbit}. The assertion compares
the entire word as a frame component at the given event.

For comparison at the same clock reading and label we have
also the time shift $-f$ and spatial shift $\xi(t)$ in the
original coordinates. The latter satisfies
$\xi'=-D(t,o)^t Q(t,o)$ by the perturbed normal velocity.
Write $D(s,o)=U(s,t)D(t,o)$. Then
$\|U(s,t)\|\le C e^{-g(s-t)/2}$ for $s\ge t$ by
\eqref{e:transport}. Thus $\xi$ has a limit, and
\[
  \xi(t)-\xi_\infty
     =D(t,o)^t\int_t^\infty U(s,t)^t Q(s,o)\,\dd s
\]
has bounded optical components. Add the single label
variation $-\xi_\infty$. The remaining changes of evaluation
point cost one derivative of the background times at most
$C(1+t)$, exponentially small by \eqref{e:tube} and the
equations. This works for all the words simultaneously.
Choose $\beta$ in \eqref{e:bounded-secant} below these
rates, uniformly on a sufficiently small limiting
neighbourhood. Consequently such gauge variations are slow
after one compensating displacement at each position.

\subsection{A local calculation and its persistence}

In the constant Kasner limit fix the metric, lapse and frame
on the base and vary the velocity by a symmetric tensor $T$.
Its trace, divergence and contraction with $K$ vanish for
each of the following choices, the only nonzero components
being the indicated pair and its transpose,
\begin{equation}\label{e:poly-T}
 \begin{aligned}
   T_{12}&=z_3^{j+1}/(j+1)! &&(0\le j\le 2u),\\
   T_{13}&=z_2^2/2 &&(u\le2).
 \end{aligned}
\end{equation}
For $u=1$ add $T_{13}=z_2^3/6$ as a separate tensor, and
one tensor with
\[
            T_{12}=\partial_3\phi,\qquad
            T_{13}=-\partial_2\phi,\qquad
                           \phi=z_2 z_3^3/6 .
\]
These are linearized vacuum data. The two extra tensors
represent the quadratic monomials $z_2^2$ and $z_2 z_3$ in
the growing bracket. For the large parameter estimate retain
only $0\le j<r$ from the first line of \eqref{e:poly-T}.

In the linearized equations the polynomial degree cannot
increase. The highest homogeneous velocity term stays constant by
\eqref{e:reaction}, and for input of degree $j+1$ the bracket
has degree at most $j$. Its growing
component satisfies
\[
 (\delta B_{11})'=2p\,\delta B_{11}
                     +D_3\,\delta k_{12}-D_2\,\delta k_{13}.
\]
Here $D_i=e^{-G_i t}\partial_i$ with $G_i=\cG(K)_{ii}$.
Take a nonzero combination and use terms of highest degree
$j+1$. On the corresponding length $j$ central optical word
the response is
\begin{equation}\label{e:poly-response}
    c'\,e^{(2p-jG_a)t}
                       \frac{1-e^{-(2p+G_a)t}}{2p+G_a},
                             \qquad c'\ne0 ,
\end{equation}
where $a=3$ or $2$ according to the variable. The mixed word
at $u=1$ uses $G_2=G_3$ and
$\partial_3^2\phi+\partial_2^2\phi=z_2z_3$.
Different top monomials are separated by different words.
Variations of the frame derivatives on the constant background
contribute zero. Every rate in \eqref{e:poly-response} is
nonnegative in the bounded case and strictly above $\omega$
in the large case. Thus no nonzero combination is slow,
also when the rate is zero.

For a prescribed simple ratio in $D_0$ add the constant
velocity variation $\partial_u K(p,u)$ at fixed $p$. It solves
the linearized constraints by differentiation of the null
cone. It is independent of \eqref{e:orbit}, since it changes
the ratio. At $u=1$ use instead the two constant trace free
variations within the repeated plane, diagonal difference
and symmetric off-diagonal. They are orthogonal to
\eqref{e:orbit} and satisfy the linearized constraints. These
constant variations have zero bracket response. This proves
the lower bound \eqref{e:rank-number} on the model, truncating
the list if necessary.

To pass to actual tubes, extend the graph to late times $S$
as in Section~\ref{s:terminal-tube}. On each disjoint horizontal
ball use the central lapse as length unit. The radial data
$(\gamma,K_{\rm g})$ tend to $(I,K)$ through the required orders
by \eqref{e:cone-frame}, \eqref{e:tube} and integration of
$D\log N=A$. On a ball slightly larger than $B_{4R}$ we can
correct all the displayed directions to actual local solutions
of the linearized constraints, with corrections tending to
zero. Here are details. Write $\vartheta=\tr_\gamma K_{\rm g}$
and $\Sigma=K_{\rm g}-\vartheta\gamma/3$. Use zero boundary
values for $f,Z$ in
\[
 \delta\gamma=4f\gamma,\qquad
 \delta K_{\rm g}=(4\vartheta\gamma/3-2\Sigma)f+\mathbb L Z,\qquad
    \mathbb L Z=\lie_Z\gamma-\tfrac23(\Div_\gamma Z)\gamma .
\]
Use scalar constraint $\Scal_\gamma+\vartheta^2-|K_{\rm g}|^2$
and momentum $\Div_\gamma K_{\rm g}-\dd\vartheta$.
At the limit this operator is
\begin{equation}\label{e:local-right}
 \big((-8\Delta+8|K|^2)f-2\langle K,\mathbb L Z\rangle,\
                                      \Div\mathbb L Z\big).
\end{equation}
Indeed $12|\Sigma|^2=8|K|^2$ there, and the conformal
divergence of the trace free part cancels the $df$ terms.
The scalar Dirichlet operator is invertible and the negative
of the vector operator has quadratic form
$\|\nabla Z\|_2^2+\|\Div Z\|_2^2/3$. Elliptic estimates and
convergence of coefficients give a bounded inverse on the
fixed ball for large $S$. Correct the residuals of the model
directions, using convergence through $H^{l+2}$ and interior
regularity for the higher orders at fixed $S$. Choose lapse
and orthonormal frame variations approaching those of the
model. Varying the radial map adds a displacement on the
background, whose derivatives tend to zero.

These local directions remain independent modulo slow
variations for all sufficiently large $S$. Otherwise take a
sequence with a slow unit combination and pass to a limit of
the coefficients. On every fixed time interval after resetting
the base, the linearized readings converge to those for the
corresponding constant solution by local energy estimates on
the strict domains. The bound of Proposition~\ref{p:secants}
is uniform under the resetting and the constants $A$ in
\eqref{e:bounded-secant} are bounded. The limiting combination
would be slow on the model, contradicting \eqref{e:poly-response}
or the constant directions. Slow growth and the condition
\eqref{e:orbit} are unaffected by shifting the origin of time.
Independent choices on the disjoint balls give the sum of
the ranks.

\subsection{Localized solutions of the linearized constraints}
\label{s:localization}

For background on localized solutions of the constraints and
gluing see \cite{CD,CIP}. Here we need control as a region
approaches one with local symmetries. Use the full constraint
differential $P$ in the variables $(\gamma,K_{\rm g})$, with
twice the momentum constraint.

On a spacelike graph prescribe local solutions on disjoint balls
with room to enlarge each. Cut them off in the enlargements.
Cover the support of the resulting constraint error $F$ by
interiors of coordinate balls avoiding the smaller closed balls.
Add such balls to make a connected chain, allowing branches.
The graph may have widely different scales. On each ball choose
a constant length unit $L$, using $\gamma/L^2,K_{\rm g}/L$.

Use unit coordinate balls with the scaled coefficients and
inverse metric bounded through order $a+6$, $a\ge4$. Require
bounded changes of coordinates through that order and comparable
units across the chosen overlaps, each containing a ball of
fixed positive radius in both charts. Write $F$ as a sum of
pieces supported in the indicated interiors. Use the Hilbert
sum norm of those pieces in their respective units. Likewise
the bound on the solution below is on its supported summands,
so it requires no control of overlaps outside the chosen chain.

\begin{lemma}\label{l:ten}
On a chain of $n$ balls one can solve $Pv=F$ by a sum of
variations supported in their closures, with
\[
       \|v\|_{H^a\times H^{a-1}}\le C^n\|F\|_{H^{a-2}},
\]
provided the first ball admits no nonzero Killing initial data.
Here $C$ depends on the indicated bounds and margins and on
the first ball. The latter dependence is locally uniform.
Without any hypothesis on Killing data the same assertion holds
on a subspace of codimension at most ten in the space of errors,
with only the bounds and margins entering $C$. Both constructions
are linear.
\end{lemma}

\begin{proof}
For a smooth test pair $(\phi,X)$ put
$E=P^*(\phi,X)$ in the metric pairing. On a covering ball put
\[
 Z=(\phi,X,\nabla\phi,\operatorname{skew}\nabla X),\qquad
 B=\|E_1\|_{H^{-a}}+\|E_2\|_{H^{1-a}},
\]
where $H^{-i}$ is dual to $H^i_0$. There are ten components
of $Z$. Express the test in each chart by duality so that
the pairing is preserved. Indeed the scalar and covariant
momentum constraints acquire factors $L^2$ and $L$ in these
units. With the volume element multiplied by $L^{-3}$, the
local tests are $L\phi$ and $L^2 X$ for a contravariant $X$.
These changes cost bounded factors between adjacent balls.
In local units we have
\[
 \begin{split}
 E_1&=\nabla^2\phi-\gamma\Delta\phi+A(\phi,X,\nabla X),\\
 E_2&=-2(\Sym\nabla X-\gamma\Div X)
                +2\phi(\gamma\tr K_{\rm g}-K_{\rm g}).
 \end{split}
\]
Here $A$ is linear, with coefficients involving at most two
derivatives of the metric and one of $K_{\rm g}$, by variation
of scalar curvature and integration by parts in the momentum
equation. Solve for $\Sym\nabla X$ and $\nabla^2\phi$ by taking
traces. The identity expressing $\nabla_i\nabla_jX_k$ by the
three permutations of $\nabla_i(\Sym\nabla X)_{jk}$ and curvature
times $X$ gives
\begin{equation}\label{e:prolong}
       \partial Z=A_0 Z+A_1 E_1+A_2 E_2+A_3\partial E_2 .
\end{equation}
All coefficients have bounded derivatives through order $a+1$.

On each ball and for a fixed interior ball $B'$ we have
\begin{equation}\label{e:neg-kid}
 \begin{aligned}
 \|Z\|_{H^{1-a}}&\le C\big(B+\|Z\|_{H^{1-a}(B')}\big),\\
 \|(\phi,X)\|_{H^{2-a}}&\le C\big(B+\|Z\|_{H^{1-a}}\big).
 \end{aligned}
\end{equation}
On the first ball the interior term may be replaced by
$|\mathcal J(\phi,X)|$, the norm of the average of $Z$ with
a smooth nonnegative weight of integral one supported sufficiently
near the centre. For details, on a ball one has
$\|v\|_{H^{s+1}}\le C_s(\|\partial v\|_{H^s}+\|v\|_{H^s})$
also at negative integers. Apply the regularized Poincar\'e
operator to $\dd v$, recovering $v$ up to a smooth weighted
mean \cite[Corollary 3.4 and (3.14)]{CM}. This proves the
second line by the expression for $\Sym\nabla X$. For the
first line normalize the left side to one in a contradicting
sequence. Pass to converging coefficients and a strong limit
of $Z$ in $H^{-a}$ by compactness. Equation~\eqref{e:prolong}
gives strong convergence of its derivatives there, hence strong
convergence in $H^{1-a}$. The limit solves $\partial Z=A_0 Z$.
The same estimate bootstraps it to a classical solution, which
vanishes if it vanishes on $B'$. On a first ball without
Killing initial data the interior term may simply be omitted.
Indeed the limit also satisfies $P^*(\phi,X)=0$ and so is
zero by the Killing initial data equations \cite{KID,BCS}.
This argument works for coefficients approaching those of
that ball. For the mean condition integrate
on radii to bound $|Z(x)-Z(0)|$ by $|Z(0)|/2$ on the support
of the weight. A zero mean again forces vanishing.

Propagate \eqref{e:neg-kid} from the first ball, taking $B'$
inside the preceding overlap. The change of units is constant
and the coordinate changes act boundedly also in the negative
norms by duality. With $B_i$ the individual errors we obtain
\[
 |\langle(\phi,X),F\rangle|
 \le C^n\|F\|_{H^{a-2}}\left(\sum_i B_i^2+
                                 |\mathcal J(\phi,X)|^2\right)^{1/2}.
\]
Use $\mathcal J=0$ in the first case. The square root
is equivalent to the norm of the functional on the Hilbert sum
of $H^a_0\times H^{a-1}_0$ on the balls and $\RR^{10}$,
given by the restrictions of $E$ and $\mathcal J$. The left
pairing is therefore a bounded functional on the image of
the tests in the dual of this sum. Extend by continuity and by
zero on its orthogonal complement. By duality this gives, linearly
in $F$, variations $v_i$ and a vector $c\in\RR^{10}$ satisfying
\[
              P\sum_i v_i+\mathcal J^* c=F
\]
on the whole graph, with the $v_i$ extended by zero. Restrict
to the kernel of the map to $c$ to get the assertion.
\end{proof}

\subsection{Return to the initial slice}\label{s:lift}

Fix the late graph just obtained. The complement of the
disjoint closed balls is connected. It contains a patch without
Killing germs on the regular collar by the local test of
Proposition~\ref{p:seed-killing}, which also applies there
by \eqref{e:reserve}. We can therefore join the cutoff annuli to
this patch and use the first part of Lemma~\ref{l:ten}.
Subtracting its correction realizes all the prescribed local
directions exactly. At this stage the chain is finite and no
uniform bound on its length is needed.

To describe the Hilbert coordinates, use ADM momentum as
second variable and the density pairing on a regular graph.
The adjoint kernel is zero globally by the same patch and
prolongation of the Killing equation.
Use a fixed smooth positive pairing, and in torus coordinates
put
\begin{equation}\label{e:right-inverse}
     \mathcal D=\diag(1,1-\Delta_{\rm flat}),\qquad
      \mathcal R=\mathcal D P^*(P\mathcal D P^*)^{-1}.
\end{equation}
The middle operator is strongly elliptic of order four. Its
leading quadratic form is the sum of the squared scalar
curvature adjoint symbol and $|\xi|^2$ times the squared
momentum divergence adjoint symbol. These are injective for
$\xi\ne0$, since the curvature symbol on symmetric tensors
and the divergence symbol on momenta are surjective.
The operator has zero kernel by positivity. Thus $\mathcal R$
is bounded from $H^{a-2}$ to $H^a\times H^{a-1}$ at any
reserved lower order $a$ with sufficiently many additional
coefficient derivatives. The change to and from momentum
uses no derivatives.

On the horizontal balls choose the accompanying
lapse and frame variations, extended over the graph. Indeed
the harmonic time is prescribed on the graph by its height,
with a freely varying normal derivative. On the balls this
prescribes precisely the lapse. Label the normal curves by
their intersections with the graph and choose a spatial
orthonormal frame for the time levels by projection and
orthonormalization, allowing arbitrary rotations. Propagate
back to the initial slice. This is linear evolution through
a compact regular region. Equivalently one can integrate
the global tangents into vacuum families by the implicit
function theorem with \eqref{e:right-inverse} and differentiate
on the finite region. Restoring the original clock, labels
and frame only adds gauge variations, which we have compensated
by the position variables. For fixed initial mean curvature
subtract also the normal graph variation with the required
trace change. Its operator up to sign is
$-\Delta_\gamma+|K_{\rm g}|^2$, with potential at least
$1/3$. This variation in the fixed spacetime can again be
compensated at every centre.

For clarity about derivative loss, first fix a lower order
$b_*$ larger by at least twenty than all tube and response
orders. Use $a=b_*+30$ on the late graph and take
$q>4a+100$, also large enough for the finite orders of
Sections~\ref{s:seed}--\ref{s:axis}. The graph coefficients
then have at least $2a+10$ continuous derivatives, enough
also for the negative order elliptic argument above.
The lower order evolution, waves, transport and traces of
Section~\ref{s:local} leave at least
$H^{b_*}\times H^{b_*-1}$ tangents on the initial slice.
The normal graph correction gains two derivatives on the
trace input before using at most two. Finite time restrictions
to the tube base, differentiating the centre maps and taking
the linearized readings are continuous at this lower order
with the fixed smoothness reserve on the background.

Finally at the smooth initial seed take a single right inverse
$\mathcal R_*$ in \eqref{e:right-inverse} at orders $q,b_*$
simultaneously. For a prescribed trace add the trace row
with target $H^{j-1}$ at order $j$, correcting that row last
by the normal graph inverse on the seed. On a small relative
neighbourhood the current differential $P_d$ then has kernel
projection
\begin{equation}\label{e:kernel}
              1-\mathcal R_*(P_d\mathcal R_*)^{-1}P_d
\end{equation}
at both orders, by the Neumann series. These operators also
give the Hilbert coordinates used above. Add a parameter in
the seed kernel and a correction in the range of
$\mathcal R_*$, solving for the latter by the implicit
function theorem. Approximate the returned lower order
directions by smooth tensors and project by \eqref{e:kernel}.
The resulting $q$-order tangents converge in the lower norm.
Keep the compensating positions. Independence still holds
for a sufficiently close approximation. This proves
Theorem~\ref{t:joint}.
\section{Excluding a final passage}\label{s:generic}

Call a position \emph{terminal} if it has an infinite record
with a last passage. This refers to any allowed choice of the
charts and centres. We shall also include the positions
from the beam construction in Section~\ref{s:congruence}
once the same tube estimates are verified there. For $m,d\ge1$ let $\mathcal E_{m,d}$ be
the set of data admitting $m$ distinct such positions with
limiting ratios satisfying
\begin{equation}\label{e:codim}
                  \sum_{i=1}^m(s_r(u_i)-3)\ge d .
\end{equation}
All the conclusions below for this set hold also for the
larger set of candidates of Theorem~\ref{t:joint}, whenever
the tube estimates hold with arbitrarily small initial error
on arbitrarily late bases with the indicated common graphs.
The countable set $D_0$ in \eqref{e:rank-number} is fixed
before applying these conclusions.

\begin{theorem}\label{t:generic}
In the relative open neighbourhood of
Theorem~\ref{t:alternative}, a dense $G_\delta$ has no
terminal position. The same holds almost surely for every
full support Gaussian measure in Hilbert coordinates and
all its translates, restricting the assertion to the
neighbourhood. It also holds on a dense $G_\delta$ of the
smooth data with their smooth topology.

More precisely, in Hilbert coordinates $\mathcal E_{m,d}$
is contained in a countable union of closed sets $F$.
For each such $F$ there is a subspace $V$ of dimension
$a\le mr$ such that, for all $w\in V^\perp$,
\begin{equation}\label{e:thin}
 \Vol_a\{v\in V:\dist(w+v,F)<\delta\}
                 \le C_F\delta^{\max(m,d)},\qquad 0<\delta<1 .
\end{equation}
In every ball of radius $\rho\le1$ there is a subball
of radius at least $c_F\rho^4$ avoiding $F$.
Data with a positive outer volume of terminal positions
can, for each $m$ and each $\epsilon>0$, be covered by
countably many closed Lipschitz graphs of codimension $m$
and Lipschitz constant at most $\epsilon$.
\end{theorem}

\begin{proof}
Specify the tubes by countably many choices. Take a common
late integer time in original units, rational constant changes
of units, integer radii, rational bounds in
\eqref{e:tube}, and small limiting neighbourhoods with common
cuts for Proposition~\ref{p:secants}. The constant rotations
may be taken in a countable dense set. Stratify further by
the integers $s_r(u_i)$ and the prescribed ratios in $D_0$
or its complement. Strict slack and separability allow these
choices to cover all the candidates. The limiting matrices
may be included in the topology of the candidate space.
They are not counted as additional position variables in the
distance used for taking differences.

Work at one tuple in a fixed class, using local position
coordinates in $\RR^{3m}$. In the quotient by $\mathcal N$
of Theorem~\ref{t:joint} let the image of the position
directions have dimension $k_o$. Choose a $k_o$-dimensional
subspace $Y$ of positions mapping isomorphically onto it.
By \eqref{e:joint-rank} choose an $a$-dimensional data
subspace $V$, with $a=\sum_i s_r(u_i)-k_o$, such that
$(V\oplus Y)\cap\mathcal N=0$. Write the data as $w+v$
and the positions as $z+y$ in the orthogonal decompositions
$V^\perp\oplus V$ and $Y^\perp\oplus Y$. For any two tuples
of the class in a sufficiently small neighbourhood we have
\begin{equation}\label{e:position-loss}
          |\Delta v|+|\Delta y|
                       \le C(\|\Delta w\|+|\Delta z|).
\end{equation}
Otherwise normalized differences of pairs approaching the
base tuple would have a subsequence converging to a unit
vector of $V\oplus Y$ in $\mathcal N$.

Thus $v$ is a Lipschitz function of $(w,z)$ on a subset.
Extend it by the real Lipschitz extension formula in each
coordinate to $V^\perp\times B$, where $B$ is a bounded
closed ball in $Y^\perp$ containing all the local $z$'s. The
projection to data is contained in the closed set
\begin{equation}\label{e:param-graph}
              F=\{w+\Phi(w,z): w\in V^\perp,\ z\in B\}.
\end{equation}
Closedness uses compactness of $B$. Take countable subcovers
of the candidate classes. Write $b=\dim Y^\perp=3m-k_o$.
If $w+v$ is within $\delta$ of $F$, then $v$ is within
$(1+\Lip\Phi)\delta$ of $\Phi(w,B)$. A cover of $B$ by
$O_F(\delta^{-b})$ balls gives the stronger exponent
\[
               a-b=\sum_i(s_r(u_i)-3)\ge\max(m,d)
\]
in \eqref{e:thin}. On the slice through any ball centre
choose $\delta=c_F\rho^{a/(a-b)}$ so the estimate leaves a
point of the ball of radius $\rho/2$ at distance at least
$\delta$ from $F$. Since $a/(a-b)\le4$, this proves the
subball assertion.

The same covering estimate holds with a slightly tilted $V$,
with a different constant. Indeed for two representations
in \eqref{e:param-graph} the inequality
$|\Delta v|\le C(\|\Delta w\|+|\Delta z|)$ persists under
small changes of the orthogonal projections by absorption.
For a full support Gaussian law we may therefore take the
tilted subspace inside a finite span of positive covariance
eigenvectors. Conditional on its orthogonal complement the
density there is a nondegenerate finite-dimensional Gaussian
with a bound independent of the conditional mean. This follows
by splitting off the independent tail and conditioning inside
the finite span. Consequently the measure of the $\delta$
neighbourhood of $F$ is at most a constant times
$\delta^{a-b}$, uniformly over translations. In particular
$F$ is null. For category use closedness and empty interior.
Take $m=d=1$.

For the smooth topology the seed kernel has dense smooth
directions by the smooth kernel projection. The chart and
its inverse restrict to continuous maps on the smooth data.
For a direct verification conjugate the chart construction
and the operators \eqref{e:right-inverse}, \eqref{e:kernel}
by translations of the torus, first for real translations.
The translated seed, coefficients and elliptic inverses
are smooth in translation in the fixed Sobolev operator
norms, by the inverse formula. The implicit function theorem
therefore gives all translation derivatives of the solution
for smooth inputs, continuously in the corresponding higher
norms. This proves the assertion, also with the trace row.
Approximate the subspace $V$ by smooth directions. Any smooth
neighbourhood contains a small disk parallel to this tilted
space. By \eqref{e:thin} it cannot be contained in $F$.
The preimages are closed and nowhere dense, as required.
In any other $C^1$ Hilbert chart the same argument starts
with the image of the slow subspace under the derivative
of the coordinate change.

Finally fix $m$ and a tuple class as above. The projection
to data of $\mathcal N$ is closed, since the position space is
finite dimensional, and has codimension at least $m$.
Take an $m$-dimensional $V$ orthogonal to this projection.
For every $\eta>0$ a sufficiently small neighbourhood gives
\begin{equation}\label{e:weak-slope}
         |\Delta v|\le \eta(\|\Delta w\|+|\Delta o|)
\end{equation}
for all pairs, with $\Delta o$ the full position difference.
Indeed if it failed, take a weak limit of the normalized
differences. Its $V$ projection is nonzero by finite
dimensionality, contradicting the weak limit assertion in
Theorem~\ref{t:joint}. Again take countable subcovers.

If a datum has positive outer volume of terminal positions,
their distinct $m$-tuples have positive outer volume too,
by successive application of Fubini to measurable covers.
Thus in at least one of the neighbourhoods just chosen
the closure of its position projection at this datum has
positive volume. Record also a rational ball on which this
closure occupies more than half the volume, using a density
point. For two data with this same choice the closures meet.
Letting $\Delta o$ tend to zero in \eqref{e:weak-slope} gives
$|\Delta v|\le\eta\|\Delta w\|$. Extend by coordinates as
before with $\eta=\epsilon/\sqrt m$. This gives the final
assertion.
\end{proof}

\subsection{Simultaneous variation of a family}

The dimension loss is quantitative even for a continuum of
data. Suppose $A$ is a compact metric space of Hausdorff
dimension $j<\infty$ and $f:A\to\mathcal H$ is Lipschitz.
For a dense $G_\delta$ of translations $h$ and for almost
every translation under any full support Gaussian law,
\begin{equation}\label{e:families}
 \dim_H\{x\in A:h+f(x)\in\mathcal E_{m,d}\}
                       \le j-\max(m,d) ,
\end{equation}
where a negative bound means the set is empty. In particular
in an entire translated family of $j$ parameters, $j$ an
integer, every member in the neighbourhood has at most $j$
terminal positions. This holds simultaneously for countably
many given families.

Indeed for any $F$ as above, the probability that the
translated image of a ball of radius $\delta$ meets $F$
is at most $C_F'\delta^{\max(m,d)}$, by the Gaussian
neighbourhood bound at the centre. For $s>j-\max(m,d)$,
$s\ge0$, take finite open covers of $A$ at arbitrarily
small scales for which the sum of radii to the power
$s+\max(m,d)$ tends to zero. The expected $s$-cost of
the retained balls tends to zero. Fatou's lemma gives zero
$s$-measure, using $s=0$ for emptiness. For category the
condition that the compact preimage of $F$ admit a finite
open cover with strict upper bounds on diameters and cost
is open in $h$ by compactness. It is dense by the almost
sure result and full support. Intersect countably many such
conditions and then take the countable union of the exceptional
pieces in data. This proves \eqref{e:families}.

For the data of Theorem~\ref{t:generic} all infinite records
oscillate. More generally, whenever the terminal positions
have zero volume, removing them from Theorem~\ref{t:alternative}
and taking inner compact subsets preserves
\eqref{e:torus-loss} with a change of constant. The agreement
in Theorem~\ref{t:align} then holds for infinite lists.
The estimates for $F$ are local in the finite history and
in the limiting parameters. They do not supply a uniform
ball avoiding their union.
\contentspart{Free fall from the initial surface}
\section{Free fall with a range of momenta}\label{s:liouville}

Until now the volume of observers has been measured at their
limiting positions. Suppose instead that an experiment launches
particles, or light rays, from the initial surface with momenta
in a given range. The natural volume in this experiment is
Liouville volume. We will recover it, including its normalization,
at the singular end.

Use covariant spatial momentum $\pi$ in the original harmonic
coordinates and write $p=\pi/R$, where $R$ is the initial
length scale of Section~\ref{s:seed}. For mass $m=0,1$ the
Hamiltonian in $(x,p)$, in original time, is
\begin{equation}\label{e:ham-original}
    L(t,x,p)=\big(|D(t,x)p|^2+m^2(N(t,x)/R)^2\big)^{1/2}.
\end{equation}
Indeed the Hamiltonian in $(x,\pi)$ is $N E=R L$ by the
mass shell equation. Phase volume in the two conventions
differs by the constant $R^3$. For light we omit the zero
section and retain the affine normalization.

\begin{theorem}\label{t:liouville}
In Theorem~\ref{t:alternative}, increasing the finite initial
order if necessary, we can retain a compact $G_*\subset G$
with the same volume estimate \eqref{e:torus-loss}.
The following assertions hold for every datum in the
neighbourhood.
\begin{enumerate}
\item Every associated geodesic with limiting position in $G_*$
has a limiting covector $p_\infty$. The map from the
associated phase points at launch to $(\xi,p_\infty)$
is a homeomorphism onto the full cotangent bundle over
$G_*$, omitting the zero section for light.
\item The terminal map from the initial phase points of these
geodesics takes $\dd x\,\dd p$ exactly to $\dd\xi\,\dd p_\infty$
over $G_*$. In particular, given
$0<r_-<r_+<\infty$, the proportion of the initial annulus
\[
                r_-<|\pi|_{\gamma(0)}<r_+
\]
occupied by these launches exceeds $1-\epsilon$ for sufficiently
large initial scale. For light the same holds for normalized
initial volume times solid angle.
\item Let $P_3(t,\xi)$ be minus the logarithm of the least
length in $\gamma(t,\xi)$ of a vector of unit initial length.
At almost every such launch, with $S=a_0+\int_0^t h(s,\xi)\,\dd s$,
\begin{equation}\label{e:liouville-energy}
 \begin{aligned}
 \log E&=P_3(t,\xi)+O(\log\log S),\\
 \log(1/\ell)&=S+P_3(t,\xi)+\log h(t,\xi)+O(\log\log S).
 \end{aligned}
\end{equation}
At each $\xi$ these estimates hold for all nonzero
$p_\infty$ outside a set of directions of Hausdorff
dimension at most one. In particular $\liminf\log(1/\ell)/S\ge4/3$.
\end{enumerate}
\end{theorem}

We keep the original Fermi frame in estimating the derivatives
of $L$. Write
\[
                         f(t,\xi)=|D(t,\xi)|
\]
in the Euclidean matrix norm. Fix a finite order $j\ge2$
and $0<\beta<1/10$. We will prove that on neighbourhoods
containing the geodesics in \eqref{e:arrival} we have
\begin{equation}\label{e:speed-jets}
 \begin{gathered}
    |D(t,x)|=(1+O(e^{-S^{4/5}})) f(t,\xi),\qquad
                 e^{-2S}\le f(t,\xi)\le e^{-S^{9/10}},\\
    |\partial_x^i D(t,x)|+
           |\partial_x^i(N(t,x)/R)|\le f(t,\xi)^{1-\beta},
                         \qquad 1\le i\le j .
 \end{gathered}
\end{equation}
In particular the force in \eqref{e:ham-original} is integrable
even in a direction in which the momentum has a very small
projection onto the fastest contracting axis.

There are two difficulties in passing from optical to ordinary
derivatives. The surviving positions can have gaps on arbitrarily
small scales. Also, one row of the optical frame can remain
large compared with the others for a very long time. We first
vary the centre of a radial chart, comparing solutions on
different balls without using the region between them. We
then use the area equations of Section~\ref{s:segment} to
estimate the long row.

\subsection{Varying the centre of a spatial observation}
\label{s:centres}

Use the initial Fermi axes in \eqref{e:radial}. On a short
interval take a constant unit $\nu$ comparable with the initial
value of $h$ there and write
\[
 w=\nu(t-t_*),\qquad I(\xi,z)=\exp(z^iD_i(t)/\nu)\xi,\qquad
 U(\xi,z)=\nu^{-1}W(t,I(\xi,z)).
\]
Time arguments are suppressed. Derivatives in $\xi$ always
keep $w,z$ and the unit fixed. They exist on open sets about
each observation for any finite time, by regularity on
strict interiors. Write $P,Y$ for the radial coefficients
of \eqref{e:radial-time} in this unit. Thus
\begin{equation}\label{e:centre-system}
 \begin{aligned}
 U_w&=Y\cdot\partial_z U+\cA_W(P\partial_z)U+\cQ(U,U),\\
 I_w&=Y\cdot\partial_z I,\qquad
       D_i(t,I)/\nu=(\dd_z I)P_i .
 \end{aligned}
\end{equation}
Both $P$ and $Y$ are determined by $U$ alone.

We use the same bounds for derivatives and finite differences.
More precisely a bound $B$ through order $k$ on a set of
centres will include the following inequalities for any two
of its points $\xi,\xi'$ in one cell. For $0\le i<k$ the
error in the Taylor polynomial for $\partial_\xi^i$ of
degree $k-1-i$ at $\xi$, evaluated at $\xi'$, is bounded by
$B|\xi-\xi'|^{k-i}$. These are ordinary derivatives of the
local functions at the centres. A lift of $I$ is taken
near the identity.

\begin{lemma}\label{l:centres}
Given any fixed $k$ and $\eta>0$, choose a sufficiently large
finite initial order. After removing initial volume at most
$C e^{-c\sqrt{a_0}}$ from $G$ the following holds.
There are nested dyadic cubes of the original labels, with
common times and units on each branch, giving successive
intervals of lengths between $l_n$ and $2l_n$ in their units,
where
\begin{equation}\label{e:centre-grid}
    S_n=(a_0^{1/3}+n)^3,\qquad l_n=S_n^{2/3},
           \qquad n=0,1,\ldots .
\end{equation}
Throughout interval $n$, $S\asymp S_n$, $h\asymp\nu$, and
the side of the cube is at least $e^{-\eta S_n}$.
On the same cube, on $|z|\le S_n^{10}$,
$U,I$ and the pullbacks of $D,\log N$ have bounds
$e^{\eta S_n}$ through order $k$ in the centres, including
$k$ derivatives in $z$. The same holds for pullbacks of
ordinary spatial derivatives through any additional fixed
order, increasing the required initial order. The bounds
apply on common larger boxes with strictly outgoing causal
velocities on the faces, nested in normal labels as time
increases.
\end{lemma}

\begin{proof}
We give quantitative details of the choice of the cubes.
The largest derivative order in this argument is fixed
before the initial scale is chosen.

\medskip\noindent\emph{The time intervals.}
By \eqref{e:time-compare}, \eqref{e:range} and
\eqref{e:increments}, decreasing $\zeta,\gamma_0$ if necessary,
\[
 S^{.99}\le Q\le S^{1.01},\qquad
 |\log h|+\log(2+t)\le S^{1/10},\qquad
              \cG(k)\ge h S^{-.001}I_3 .
\]
Here $k$ in $\cG(k)$ denotes the velocity. The middle
estimate uses the polynomial costs per change of units and
the last one follows from the two ends of \eqref{e:pulse}.
Each full step in Section~\ref{s:sampling} has depth length
at least $S^{.95}$, as do both halves of a transition.
Thus a time interval of length $\le 3S^{2/3}$ in the unit
of the starting $h$ meets at most one pulse, with the same
assertion for any fixed multiple of this length. Throughout,
$h$ stays within fixed factors of its starting value.

On all polynomial radial balls the approximation by a
single rotated pulse or a constant Kasner solution has
error $\le e^{-S^{.9}}$, including any reserved number of
positive $z$ derivatives. This follows from
\eqref{e:physical-window}, \eqref{e:initial-frame} and
\eqref{e:radial-J}. At a seam of the sampling construction
the two approximations are both in exponentially small
tails and one may use either constant end there. In the
initial Fermi frame use the rotation at the centre, including
its spatial derivative in estimating the bracket. At an
interval boundary we require $|B|/\nu\le e^{-S^{.6}}$ and
simple velocity spectrum with normalized gaps and absolute
eigenvalues $\ge S^{-.001}$, allowing fixed factors. These
conditions hold initially. At such a boundary, in the
spectral basis at the centre, at most one diagonal bracket
can exceed $e^{-S^{.85}}$, and the off-diagonal brackets
and $s$ are smaller than this bound.

Use one unit $\nu$ given by $h$ at a representative of
the incoming cell. We will keep the values of $h/\nu$
close to one at entry, beginning with the seed. Once the
cell has been subdivided we choose the next cut for each
child at $l_n$ or $2l_n$, taking the one farther from the
pulse centre of a representative, if a pulse is present.
The entry requirements then hold with room at that point.
The comparison below shows that they hold throughout the
child. It also gives the closeness for the next choice
of unit. Since the depth gain is between fixed multiples
of $l_n$, summation gives $S\asymp S_n$. All estimates in
powers of $S$ with slack will also be used with $S_n$.

\medskip\noindent\emph{A Taylor estimate on a measurable set.}
Write $l=l_n$. Let $C_0$ be a sufficiently large absolute
constant, $K\gg C_0$ a second absolute constant, and
$M\gg K$ a fixed integer to be chosen last. Start with
dyadic side comparable to $e^{-K a_0/M}$. At each subdivision
multiply the side by
\[
                         e^{-K l/M}
\]
up to a factor two by rounding down to the dyadic grid.
Consequently the reciprocal sides are at most
$e^{C K S_n/M}$. For now take derivatives in coordinates
of the current parent scaled to side one. On the surviving
set $A$ in this parent assume at entry that the positive
Taylor coefficients of $U$ through degree $M-1$ have
$H^5_z$ norm at most one and
\begin{equation}\label{e:centre-remainder}
 \|U(\xi',\cdot)-T_\xi^{M-1}U(\xi',\cdot)\|_{H^5_z}
                      \le e^{C_0 l}|\xi'-\xi|^M .
\end{equation}
Use the ball $|z|\le S_n^{20}$ at entry, and write $T^i$
for Taylor expansion in the scaled centres. Initially these
bounds follow by ordinary differentiation of the radial
flow on the initial slice and \eqref{e:seed-est}, taking
the neighbourhood small at sufficiently high finite order.

Discard points of $A$ for which, at any $0<a\le1$,
\begin{equation}\label{e:centre-density}
        |A\cap B_a(\xi)|< e^{-\delta_M l}a^3 .
\end{equation}
The cost is at most $C e^{-\delta_M l}$ per unit parent
volume by the bounded overlap ball covering theorem in
three dimensions. Use a sufficiently small $\delta_M>0$.
Indeed both the balls and the set are measured in scaled
coordinates, and the balls lie in a fixed enlargement.
The estimates at retained points can still use the full
set $A$. On the unit ball the supremum norm of a polynomial
of degree $\le M$ is controlled by its supremum on a
set of measure $b>0$ with factor $C_M b^{-C_M}$ by the
ray interpolation of Section~\ref{s:sampling}. This works
for normed space coefficients by taking linear functionals.
It also gives interpolation by values at finitely many
points of the set with the same bound. Choose nodes for
which the absolute evaluation determinant in a monomial
basis is at least half its supremum. Each cardinal
polynomial is bounded by two on the set by replacement
of one row.

Here is a useful consequence for mixed derivatives.
All the coefficients through $M-1$ of $\partial_z U$ at
a retained point have norm at most $e^{-S_n^{.8}}$ in
$H^{2M+20}_z$. To see this, interpolate $\partial_z U$
at nodes as above on each radius $a=2^{-b}$ about the
point. The error of coefficient $i$ relative to its
actual Taylor value in $H^4_z$ is at most
$C_M e^{(C_0+C_M\delta_M)l}a^{M-i}$ by
\eqref{e:centre-remainder}. On the other hand the
interpolated coefficient in $H^{N}_z$ is bounded by
$C_M e^{C_M\delta_M l-S_n^{.86}}a^{-i}$ by the separate
optical bounds, taking $N$ sufficiently large compared
with $M^2$. Interpolate the differences of consecutive
polynomials between these norms, using a fraction
$\le1/(2M)$ of the high norm. The resulting geometric
series converges even for $i=M-1$, and its sum, including
the first polynomial, has the asserted bound. The limit
in the lower norm identifies the coefficient. Fixed order
Sobolev interpolation on the ball costs at most a polynomial
in its radius by scaling. This argument recovers the mixed
derivatives anew at every entry.

\medskip\noindent\emph{A relative estimate for the growing bracket.}
At $z=0$ take each of the three functions
$b_i=\tr(\Pi_i B)/\nu$, where $\Pi_i$ is a spectral
projection of $k$. Use an $a$-net in the parent with
\[
                        a=e^{-K l/(2M)} .
\]
On each enlarged net ball the Taylor polynomial about a
point of $A$ approximates $b_i$ on $A$ with error at most
$e^{-K l/3}$. Indeed the spectral functions are analytic
on matrix balls of inverse polynomial radius in $S_n$,
and \eqref{e:centre-remainder} and the coefficient bounds
allow this composition. For a retained point in the ball,
compare its Taylor polynomial with the net polynomial on
$A$ within distance $a$ of that point. By
\eqref{e:centre-density} and the polynomial estimate, their
coefficients in units of $a$ differ by at most $e^{-K l/4}$.
Here and below take $\delta_M$ small after $M$.
Use fixed enlargements so that each child assigned to a
net ball lies in its interior.

If the supremum of the net polynomial on the enlarged
ball is $\le e^{-K l/8}$, all coefficients in child units
are $\le e^{-K l/9}$. Otherwise exclude the points where
its modulus is less than $2e^{-K l/(10M)}$ times the
supremum. The cost over the net is $C_M e^{-c_M l}$ by
the same polynomial estimate and bounded overlap.
The derivative bound for the polynomial in units of $a$
now shows that every positive coefficient in child units
is $\le e^{-K l/(4M)}$ times the modulus of the value.
The relative oscillation on the retained part of the
child has the same bound, since its side is $O(a^2)$.
At most one of the three components can be in this
second case on a nonempty child. For the off-diagonal
components in the spectral frame and for $s/\nu$, the
absolute estimate follows directly by interpolation on
$A$ from their small values. The spectral rotations and
velocities have exponentially small positive coefficients
and oscillations in child units by rescaling. Eigenvectors
can be chosen near the numbered initial axes by
\eqref{e:initial-frame}.

\medskip\noindent\emph{Propagation on a child.}
In the rest of the interval use child units in the
centres. First ignore spatial derivatives in the first
equation of \eqref{e:centre-system}. At each point use
its incoming velocities at $z=0$, and keep just the one
possible large diagonal bracket. This gives a spatially
constant solution $U^0$ of the quadratic equation.
If that bracket has index $i$, then $k_i^2+b_i^2/4=\rho^2$
and $k_i+k_j$ for $j\ne i$ are constant in the current
units. The phase of the pulse is
\[
                  2\rho w-\arsinh(2k_i(0)/|b_i(0)|)
\]
with $k_i=-\rho\tanh(\text{phase})$, by
\eqref{e:pulse}. In the absence of such a bracket use
the constant velocities. Derivatives of this formula up
to order $M$ in the initial velocities, rotations and
$\log|b_i|$ cost only a polynomial in $S_n$ since the
initial absolute velocities have inverse polynomial bounds.
Thus all positive coefficients through order $M-1$ of
$U^0$ and its oscillation on the child are at most
$e^{-c l/M}$ through time $2l$, for an absolute $c>0$.
The actual values at $z=0$ differ from this approximation
by at most $e^{-K l/12}$. Indeed the ordinary differential
equation there has spatial error $\le e^{-S_n^{.85}}$ and
the discarded initial entries cost at most $C e^{-K l/9}$.
Ordinary Gronwall costs $e^{C l}$ with $C$ absolute.
This proves the asserted agreement at the next cut and
the uniform comparison to the representative's model.

For the energy estimates use boxes in the fixed axes of
that model. By \eqref{e:radial-time} the model has
$Y=-\cG(k_*)z$ and $P$ equal to the inverse radial
matrix in \eqref{e:radial-J} without its error, in current
units. In fact setting $\delta z=\cG(k_*)z$ and
$\delta w=1$ in \eqref{e:radial-time} gives zero variation.
Thus velocities point outwards on all faces of the box
with half widths $S_n^{16}$ along the bracket and $S_n^{12}$
in the two other directions. In those directions the
deviation from the normal speed is bounded, and along the
bracket it is $O(1+S_n^{12})$. The errors in these statements
are exponentially small in a power of $S_n$ on all the
polynomial balls in use. On the final $S_n^{1/2}$ units
increase all half widths to $S_n^{21}$ by interpolating
their logarithms. The bracket there is exponentially small
and the logarithmic rates are $o(S_n^{-.001})$. This
preserves the strict inequalities. The next entry ball,
after the constant change of unit, fits inside the final
box. All boxes are star shaped in $z$.

We record two bounds for the coefficient maps in
\eqref{e:centre-system}. Their derivatives as functions
of $U$ in $H^b_z$, $b\ge5$ fixed, cost at most a polynomial
in $S_n$ near any of the above fields. To verify this
differentiate \eqref{e:radial-time}. The homogeneous
propagator for the constant model along the radius is
linear in $z$ by two-step nilpotence. Perturbations
smaller than a sufficiently large inverse power of the
radius preserve the polynomial bound by variation of
constants. In the differentiated integrals a top order
factor evaluated at $sz$ carries $s^b$, paying the
$s^{-3/2}$ in $L^2$ as in \eqref{e:cone-difference}.
Equivalently the map $u\mapsto u(s\,\cdot)$ has uniformly
polynomial $H^b$ norm for $0<s\le1$, by embedding for
the first two orders and scaling for the rest.
The product estimate, differentiation of the propagator
and matrix inversion give the assertion at every fixed
order. Also, the spatial derivatives of positive order
of the actual $Y,P$ are bounded by absolute constants
through order six, by comparison with the model. Hence
the $H^5_z$ energy for the symmetric principal part has
growth coefficient bounded independently of $M$ and
of the size of the box. The outgoing faces give the
favourable boundary sign.

Compare the Taylor coefficients of $U$ at a retained
point to those of $U^0$, first just after applying
$\partial_z$. They stay exponentially small. Here are
details to track the order of differentiation. At order
$i$ in the centres estimate $\partial_z\partial_\xi^i U$
in $H_z^{2M+18-i}$ for $0\le i<M$. The case $i=0$ is
known from the optical bounds. In the differentiated
system the term containing the full order $i$ variation
of $P,Y$ multiplies a positive $z$ derivative of $U$.
Its norm is bounded by a polynomial times
$e^{-S_n^{.85}}$ times the norm at order $i$, including
the spatial constant $\partial_\xi^i U(\xi,0)$. The other
terms at this order are the symmetric principal part,
a bounded linear reaction and the spatial commutator with
the undifferentiated coefficients. Their energy cost is
$C_M$. Terms involving lower centre orders use at most
one extra $z$ derivative there and contain a positive $z$
derivative of a lower order field. In the equation at
$z=0$ the same positive derivatives are bounded by
embedding. Inducting on $i$, the mixed derivatives remain
$\le e^{-S_n^{.75}}$ since $e^{C_M l}$ and all fixed
polynomials can be absorbed at each of these finitely
many orders. In this induction one may assume the positive
pure centre coefficients bounded by one. The equation
at $z=0$ improves this assumption by comparison with $U^0$.
Indeed only the linearization of the quadratic reaction
acts on a highest coefficient, with absolute bound.
The triangular equations for the differences of the
coefficients cost at most $C_M(1+l)^M e^{C l}$ by
successive integration with the same exponential
rate. This absorbs the initial error $C_M e^{-K l/9}$.
In particular all positive coefficients in the centres
remain $\le e^{-c' l/M}$ in $H^{M+10}_z$.

To propagate \eqref{e:centre-remainder} without losing
an order, substitute $T=T_\xi^{M-1}U(\xi',\cdot)$ in
the equation. Its residual in $H^5_z$ is at most
$|\xi'-\xi|^M$. Indeed all coefficients below degree $M$
vanish. The order $M$ Taylor remainder of the right hand
side on the segment of the polynomial in the parameter
uses the polynomial coefficient bounds just proved for
the radial maps, with at least one exponentially small
positive coefficient of $T$. This uses no intermediate
centre of the true solution. In the difference equation
use the principal part of $U(\xi',\cdot)$, so the
coefficient difference multiplies $\partial_z T$, which
is exponentially small. The reaction cost is absolute.
The incoming remainder in child units costs
$e^{(C_0-K)l}$ times $|\xi'-\xi|^M$. The energy bound
therefore gives at most $e^{C l}|\xi'-\xi|^M$ in the
whole interval, with $C$ independent of $M$. Take $C_0$
larger than this constant, allowing for the unit change
at exit, and then $K$ as specified. Together with the
coefficient bounds this closes the induction.

\medskip\noindent\emph{Returning to the original labels.}
Apply the density test also in the child with its surviving
set at this interval. At two retained points distance $a$
apart in child units compare their two Taylor polynomials
on the surviving set within distance $a$ of one of them.
The argument following \eqref{e:centre-density} bounds the
differences of order $i$ at the second point by
$e^{C_M l}a^{M-i}$ in $H^5_z$, with a constant change
for $a>1$. Interpolation with the separate $H^{M+10}_z$
bounds gives all the asserted Taylor bounds for $U$
at any prescribed fixed lower orders in both variables,
taking $M$ large. When rescaling back, a bound through
order $k'$ uses only the power $k'$ of the inverse side,
by truncating to that order first. Thus its logarithm is
at most $C k' K S_n/M+C_M l$.

The second equation of \eqref{e:centre-system} gives the
bounds for $I$ by transport. For clarity, on differentiating
in $z$ the extra slots have matrix
$\partial_zY=-\cG(k_*)+o(S_n^{-1})$, with all higher
derivatives exponentially small, relative to the representative.
Along backward characteristics the domain remains inside
the boxes. Hence the homogeneous estimate for each fixed
number of $z$ derivatives costs at most a fixed factor per
interval, including dilation. There are $O(S_n^{1/3})$
intervals. A centre derivative of positive order on $Y$
multiplies one more $z$ derivative of a lower centre order
of $I$. Integrating in increasing centre order gives the
stated bounds, starting with extra $z$ derivatives.
The same argument on pairs gives the Taylor estimates.
Indeed the Taylor polynomial in the centre solves the
transport equation with coefficient $Y(\xi')$ up to
the Taylor error of the product, using one more $z$
derivative of $I$ on the known coefficients. Use the
same equation for a differentiated field, with the
already estimated lower order source terms. All costs
are a fixed power of the bounds for $U$ at fixed lower
orders times $e^{O_k(S_n^{1/3})}$ and polynomial factors.
They fit $e^{\eta S_n}$ by choosing $M$ large.

The matrix $M_0=\partial_\xi I$ has determinant bounded
above and away from zero. Indeed the divergence in
initial volume of the radial vector field is
$z^i b_i/\nu$, exponentially small even through a pulse
by \eqref{e:initial-frame} and \eqref{e:physical-window}.
The initial density divided by $R^3$ is bounded in both
directions. This proves the determinant assertion by
integration of the Jacobian. Thus we can use $M_0^{-1}$
to express ordinary derivatives of the fields at $I$
by centre derivatives at fixed $z$. For $D$ use the last
identity of \eqref{e:centre-system}, and for $\log N$
use integration of $-h$ at the centre and of $z^i A_i/\nu$
along the radius. Inversion and products cost at most
fixed powers of the same estimates. Taking $\eta$ smaller
in the intermediate bounds proves all the assertions.
The losses of volume sum to at most $C e^{-c\sqrt{a_0}}$
by \eqref{e:centre-grid}. All tests can be made on Borel
sets, using countable radii for the density inequalities.
\end{proof}
\subsection{Ordinary derivatives of the optical speeds}
\label{s:speed-derivatives}

We prove \eqref{e:speed-jets}. All time derivatives in this
subsection use the original unit. Boxes refer to those in
Lemma~\ref{l:centres}. They contain the polynomial balls
of \eqref{e:arrival} with room to spare, by the lifting
estimate \eqref{e:radial-J}. Points in a box lie in the
controlled interiors of the chosen record at all earlier
times.

Integration of \eqref{e:transport} gives throughout the boxes
\begin{equation}\label{e:f-bounds}
   e^{-2S}\le |D(t,x)|\le e^{-2S^{9/10}},\qquad
   N(t,x)/N(t,\xi)=1+O(e^{-S^{.85}}).
\end{equation}
Indeed $\cG(k)\ge \tfrac12 h(t,\xi)S^{-.001}I_3$ there,
$R^{-1}\le e^{-a_0}$, and for the lapse ratio integrate
the optical acceleration along the radius. Use
$\alpha\det D=N^2$ for the lower bound.
We first have the rough comparison, for arbitrarily small
$\eta>0$,
\begin{equation}\label{e:f-rough}
             e^{-\eta S}f(t,\xi)\le |D(t,I)|\le e^{\eta S}f(t,\xi).
\end{equation}
In fact varying the starting point of the radial flow gives
\[
       (\partial_\xi I)D(t,\xi)^t=D(t,I)^t U_1 .
\]
Here $U_1$ is the homogeneous propagator of
\eqref{e:radial-time} along the radius. It and its inverse
cost a polynomial in $S$ as in Lemma~\ref{l:centres}.
Use the bounds for $\partial_\xi I$ and its inverse there.

Choose a small fixed $\lambda_0>0$ after $\MM$, with
$\MM\lambda_0\ll1$. Call an interval of
\eqref{e:centre-grid} slow if at its start
$f>e^{-\lambda_0 S}$. On it, $f\ge e^{-2\lambda_0 S}$
since the depth length is $O(S^{2/3})$. On every other
interval $f\le e^{-\lambda_0 S/2}$. These alternatives
concern the size of the frame in the original labels.

\medskip\noindent\emph{Identifying the long row.}
A slow interval must be preceded by a long time near a
single flat Kasner point. To see this, first, while
$S\le 10 Q_0$ the number of steps is much smaller than
the length of the prescribed prefix of ones in
Section~\ref{s:volume}. The ratio is close to $\varphi$
by Proposition~\ref{p:angle}, so $\cG(k)\ge c h I_3$.
There is no slow interval here. Further, the contraction
across a complete step is at least $.4\Xi$ in logarithm
by \eqref{e:pulse} and \eqref{e:physical-window}. Thus
$Q\le Q_0+C\MM\lambda_0 S$ on a slow interval, allowing
a factor two for the current step. In particular
$Q\le 10\cx$ and $S\asymp\cx$.

Use the numbered axes of Section~\ref{s:axis}. If
$T_i\ge .02\cx$ at a time of this interval, follow the
two rows of $OD$ transverse to $i$ from the first time
$T_i=.01\cx$, using the final $\cx$ on the right.
Throughout this last part $Q\le10^{15}\cx'$ for the
then current depth $\cx'$, by monotonicity of $Q$ and
the contribution to depth already made by $T_i$.
Thus the tilt $v$ in \eqref{e:transverse} is bounded by
$e^{-.008\cx}$ in local units by \eqref{e:axis-times}.
The symmetric part of $P$ there is nonnegative, and
at least $.9I_2$ during the remaining $.01\cx$ units
counted by $T_i$. Integration of the row equation in
the original frame size gives
\[
                       |(OD)_\perp|\le e^{-.005\cx}.
\]
This works at every point in the boxes by the estimates
on the preceding interiors. Two different such axes would
make the whole matrix this small at the centre. It follows
from \eqref{e:times} that one axis accounts for more than
$.95\cx$. It stays the same on consecutive slow intervals.
It can also be identified by the largest row of $D$ at
the centre since $O$ is close to the identity.

Take the unit eigenvector $n(x)$ of $k$ in that direction
at the start of the interval, with positive component on
the numbered axis. Keep it fixed in the initial Fermi
components along the normals on the interval. Put
\begin{equation}\label{e:long-row}
 X=n^t D,\qquad c=n^t\cG(k)n,\qquad d=\Div_\alpha X .
\end{equation}
We use $X$ also for differentiation along this single row.
With a fixed $c_0>0$ independent of $\lambda_0$ we have
\begin{equation}\label{e:long-system}
 \begin{aligned}
 |(I_3-nn^t)D|+|\cG(k)n-cn|&\le e^{-c_0 S},\quad
       |d|\le e^{-S^{.8}},\quad c>|d|,\\
 X'&=-c X+\mathcal E,\\
 (\partial_t\pm X)(c\pm d)&=\mp d(c\pm d)+\mathcal E .
 \end{aligned}
\end{equation}
Here $\mathcal E$ denotes terms bounded by $e^{-c_0 S}$,
also the jumps of $n,X,c,d$ across cuts between consecutive
slow intervals. We take $\lambda_0\ll c_0$.

Indeed the numbered row of $O$ agrees with $n$ to this
accuracy, including the first few optical derivatives.
At entry use the eigenvector equation as in
\eqref{e:axis-change}, the inverse polynomial gap and the
bound on $v$ with its derivatives. The time derivative
of that row of $O$ uses only the tilt in
\eqref{e:common-rotation}. Integrating over $O(S^{2/3})$
local time preserves an exponential bound, even allowing
$e^{C S^{2/3}}$ for derivative slots. This proves the
seam assertion. The first two equations of
\eqref{e:area-wave} now give \eqref{e:long-system} by
\eqref{e:axis-times}. For $d$ itself use \eqref{e:segment-hyp}.
In particular these estimates require only fixed low
optical orders of the transverse arrays.

\medskip\noindent\emph{Passing smallness to derivatives.}
Fix $\epsilon_1>0$ arbitrarily small compared with
$\beta\lambda_0/(1+j)^2$. We can impose
\begin{equation}\label{e:rough-relative}
           |\partial_x^i D(t,x)|\le e^{\epsilon_1 S}f(t,\xi)
                                   \qquad(1\le i\le j)
\end{equation}
on all intervals. On slow intervals impose also the
bounds of \eqref{e:long-system} on the transverse rows,
the eigenvector error, the evolution errors and the jumps
through $j$ ordinary derivatives with
$c_0/2$ in place of $c_0$. This last assertion concerns
the exponentially small quantities, including the
errors in the two equations. We give the selection
argument since differentiating a small remainder on a
single optical ball would be too costly.

In each cell of interval $n$ group centres by the
integer part of $-\log f$ at entry and by the slow
interval and axis choices here and at the preceding
interval. There are $O(1+S_n)$ groups. At radius
$a=e^{-\theta S_n}$ in the original coordinates require
volume at least $a^3 e^{-\theta' S_n}$ of the same group
in the cell. Choose $\theta$ small compared with
$\epsilon_1/(j+1)$, and $\theta'$ sufficiently small
after fixing an integer $k'$ with $k'\theta$ large.
Then use Lemma~\ref{l:centres} with $\eta$ sufficiently
small, in particular $a$ is smaller than the cell side.
The loss summed over the cells is
$O((1+S_n)e^{-\theta' S_n})$ by covering, as in
\eqref{e:centre-density}.

At a fixed time and $z$ the values of $D(t,I)$ on the
group are bounded by $f(t,\xi)e^{C\eta S_n+O(l_n)}$
by \eqref{e:f-rough} and the row equation. All the
expressions just listed, pulled back by $I$, have Taylor
bounds through $k'$ with cost $e^{C_{k'}\eta S_n+O_{k'}(l_n)}$.
For $n(x)$ in \eqref{e:long-row} transport the initial
spectral projection at fixed labels. In the radial
variables this is the second equation of
\eqref{e:centre-system} with the projection as unknown.
At a seam one may have to do this over the preceding
interval as well. Ordinary differentiation, or the
Taylor estimate for transport in Lemma~\ref{l:centres},
gives the indicated cost. Time derivatives can be
eliminated by \eqref{e:sym} and \eqref{e:transport}.
These arguments use orders fixed before applying the lemma.

For a quantity of size $b$ on this group its Taylor
coefficients of degree $i\le j$ in the original centres
are bounded by
\[
 C_{k'}a^{-i}e^{C_{k'}\theta' S_n}
       \big(b+a^{k'}e^{C_{k'}\eta S_n+O_{k'}(l_n)}\big)
\]
by the polynomial estimate. Convert to spatial derivatives
using $(\partial_\xi I)^{-1}$ at fixed $z$. The extra
factor is at most $e^{C_{k'}\eta S_n}$. This proves both
assertions by \eqref{e:f-bounds}, choosing $k'\theta$
sufficiently large, then $\theta'$ and $\eta$ small.
All losses are
summable within $C e^{-c\sqrt{a_0}}$.

\medskip\noindent\emph{Differentiating the area equations.}
On intervals which are not slow, \eqref{e:rough-relative}
already suffices. Consider a maximal run of consecutive
slow intervals starting at $S=S_*$, and write
$u_\pm=c\pm d$. On the boxes of this run
\begin{equation}\label{e:long-size}
   e^{-3\lambda_0 S}\le |X|\le
       \min\{e^{-2S^{9/10}}, e^{-\lambda_0 S_*/3}\}.
\end{equation}
For the lower bound use \eqref{e:f-rough} and
\eqref{e:long-system}. For the second upper bound start
with the preceding interval which was not slow, and
use contraction along fixed labels. Its starting depth
was $S_*-O(S_*^{2/3})$.

Take suprema on the current box and put
\[
  C_i=\max_\pm\|\partial_x^i u_\pm\|_\infty,\qquad
  B_i=\sup_x|\partial_x^i X|/|X|,\quad B_0=1 .
\]
The logarithmic growth rate in maximum norm of the
linearized reaction on $u_\pm$ is at most $|d|$.
Indeed its diagonal entries are $\mp d-u_\pm/2$
and the other entries are $u_\pm/2\ge0$.
Thus along the two families of characteristics and
the normals we have the integral inequalities expressed
in differential form by
\begin{equation}\label{e:long-inequalities}
 \begin{aligned}
 C_i'&\le \|d\|_\infty C_i+\mathfrak C_j
 \left(\sum_{a=1}^i\|X\|_\infty B_a C_{i+1-a}
                  +\sum_{a=1}^{i-1} C_a C_{i-a}\right)+e^{-c_1 S},\\
 B_i'&\le \mathfrak C_j\sum_{a=1}^i C_a B_{i-a}
                            +e^{-c_1 S}(1+B_i).
 \end{aligned}
\end{equation}
Here $\mathfrak C_j$ on the right denotes a fixed constant.
The commutator with the transport gives the first sum.
For the last line division by $|X|$ cancels the
undifferentiated $c$. The errors allow a fixed $c_1>0$
by \eqref{e:long-size}. At seams add the same exponential
errors, including the factor $1+B_i$ in the second
line. Both characteristics are causal, so the boxes
supply all initial values needed in these inequalities.

For detail put $b=\epsilon_1 S_*+S^{1/3}$, $a_i=10i^2$.
Then throughout the run
\[
                  C_i\le e^{a_i b},\qquad B_i\le e^{(a_i+2)b},
                                      \qquad 1\le i\le j .
\]
At the start use Lemma~\ref{l:centres},
\eqref{e:rough-relative} and \eqref{e:f-rough}.
Under the proposed bounds all terms with the factor
$\|X\|_\infty$ have arbitrarily small integrals by
\eqref{e:long-size}. The same is true of the terms
with $d$ multiplying $C_i$ in the sense of a Gronwall
factor, since $\int\|d\|_\infty\,\dd t=o(1)$ as
$S_*\to\infty$. For the other products use
$a_r+a_{i-r}\le a_i-4$ if $0<r<i$, and
$\dd t\le e^{S^{1/10}}\dd S$. Integration of $e^{a b}$
costs at most $e^{(a+1)b}$ for fixed $a\ge0$. First
improve the $C_i$ bounds and then the $B_i$ bounds
in \eqref{e:long-inequalities}. This proves the estimates
by continuation, also for an unbounded run.

It follows that $|\partial_x^i X|\le |X|^{1-\beta/3}$
by \eqref{e:long-size}, for sufficiently small $\epsilon_1$.
For $n$ the derivatives at the first cut cost at most
$e^{2\epsilon_1 S_*}$ by the spectral gap and
Lemma~\ref{l:centres}. At fixed labels we need only add the
summable jumps. Thus
\begin{equation}\label{e:slow-derivatives}
 |\partial_x^i(n,c)|\le
    \exp\!\big(C_j(\epsilon_1 S_*+S^{1/3})\big),\qquad 1\le i\le j .
\end{equation}
In $D=nX+(I_3-nn^t)D$ this cost is absorbed by
\eqref{e:long-size}. The first derivatives of $D$ are
therefore exponentially small in $S^{9/10}$ on the whole
box, also on the other intervals by \eqref{e:rough-relative}.
Along a radial path the change of $\log |D|$ is bounded
by these first derivatives times $|z|/\nu$, since the
speed of the path is bounded by $|D|\,|z|/\nu$.
This gives the relative comparison in \eqref{e:speed-jets}.
Finally $N/R\le C f N^{1/3}$ by the determinant, and
$\partial_x^i\log N$ costs $e^{\epsilon_1 S}$ by
Lemma~\ref{l:centres}. On slow intervals $S>10Q_0$,
while on the others $f\le e^{-\lambda_0 S/2}$.
This proves \eqref{e:speed-jets} in full.

\subsection{Differentiation in an earlier optical frame}
\label{s:reset-optical}

An angular variation of momentum at time $b$ displaces
a particle in the directions $D_i(b)$. These directions
can grow very long in optical units. The next estimate
charges only the depth since the variation. In the words
$D(b)^i$ the frame at time $b$ is kept as a spatial field
on the labels.

\begin{lemma}\label{l:earlier-optical}
Fix $K>1$, $\eta>0$ and a finite order $k$. Increasing the
finite regularity and discarding at most $C e^{-c\sqrt{a_0}}$
in initial volume, we have for $b\le r$, $Y=S(b,\xi)$,
$d=S(r,\xi)-Y$ and $0\le d\le(K-1)Y$
\begin{equation}\label{e:earlier-optical}
 \left|D(b)^i(W,\log N)(r,x)\right|
 \le
 \begin{cases}
     e^{-Y^{.82}},& d\le Y^{4/5},\\
     e^{\eta d}, & d>Y^{4/5},
 \end{cases}
 \qquad 1\le i\le k .
\end{equation}
This holds on the balls in \eqref{e:arrival}, with any
fixed enlargement, and on their earlier verticals.
\end{lemma}

\begin{proof}
For short intervals put $D(b)=P(r)D(r)$. Then
$P'=P\cG(k)$, $P(b)=I$. Commuting with words in $D(r)$
and using \eqref{e:transport} gives cost $C_k e^{C_k d}$
through the required orders. Use the positive optical
derivatives of $W$ and $D\log N=A$ from
\eqref{e:physical-window}, \eqref{e:initial-frame} and
the bounds following \eqref{e:centre-grid}. This gives the
first line of \eqref{e:earlier-optical}, with room for a
fixed multiplier on the short length.

Restart Lemma~\ref{l:centres} in spatial coordinates adapted
to an earlier slice. At each nonnegative integer time $b'$
group the centres with $S(b',\xi)\in[Z,2Z)$, $Z=2^j a_0$,
$j\ge0$. Keep those at which the entry conditions
following \eqref{e:centre-grid} hold with room to spare.
For each $b$ such a $b'\le b$ can be found with
$S(b,\xi)-S(b',\xi)\le C Y^{2/3}$. Indeed among earlier
depths at distances $2Y^{2/3}$ and $4Y^{2/3}$ one stays
at least $Y^{2/3}/2$ from the one possible pulse, also
after rounding time down since $h$ is bounded. There the
tails are $O(e^{-Y^{.63}})$ by \eqref{e:pulse} and
\eqref{e:range}. Use time zero near the initial slice.

At $b'$ cover the group by radial charts in the unit
of the central $h$. Use fixed radii with a fixed larger
margin. The sum of their initial volumes can be kept
bounded by a constant. Indeed the metric
$h^2 N^{-2}\gamma$ with the local $h$ is uniformly
comparable to the Euclidean metric in these charts.
Moreover in radial coordinates the measure $\alpha\,\dd x$
has density comparable to $N(b',\xi)^2/h(b',\xi)^3$,
by \eqref{e:transport} and \eqref{e:radial-J}. Take
disjoint small metric balls and cover by fixed enlargements.
The charts are embedded by Lemma~\ref{l:embedded}. On
each chart the same coordinates are available on polynomial
enlargements, with all necessary fixed derivatives of the
frame in these units polynomially bounded. This follows
by differentiating \eqref{e:radial-J}, since the bracket
at entry is exponentially small.

Keep these coordinates as labels. With $Z$ in place of
$a_0$ use the proof of Lemma~\ref{l:centres} up to depth
$4KZ$. Start on cubes of side comparable to $Z^{-C_M}$
for a sufficiently large constant. The initial coefficient
bounds and \eqref{e:centre-remainder} follow from the
polynomial bounds just proved and the radial equations.
In the final inversion of $\partial_\xi I$ use the density
comparison on the enlarged chart, whose common factor
cancels. The new boxes contain the indicated balls and
their preceding verticals by the same causal margins.

For clarity the logarithm of the inverse side used up to
$r$ is now at most
\[
 C_M\log Z + C Z^{1/3}
              +\frac{C K_1}{M}(d+Z^{2/3}),
\]
where $K_1$ denotes the subdivision constant called $K$
in that proof. Indeed the sum of the lengths in the step
units is $O(d+Z^{2/3})$, including the two partial
intervals. The further costs in returning to the labels
are $e^{C_{M,K} Z^{2/3}}$ and fixed powers of the inverse
side independent of $M$. Hence the derivatives in these
labels through any prescribed fixed order cost at most
$\exp(\eta d/2+C_{M,K}Z^{2/3})$, by choosing $M$ large.
The coefficients of $D(b)$ and their derivatives cost
at most $\exp(C_{M,K}Z^{2/3})$ by the same estimate at $b$.
This proves the second line of \eqref{e:earlier-optical}.

On each chart the relative cost of all the selections is
$O(e^{-c Z^{2/3}})$ by the step estimates. For the group
at $Z$ there are at most $\exp((2Z)^{1/10})$ integer
times by the bounds after \eqref{e:centre-grid}. Summation
over times and $Z$ proves the volume assertion.
\end{proof}
\subsection{The terminal map and its inverse}\label{s:terminal-map}

\begin{proof}[Proof of Theorem~\ref{t:liouville}]
Take $j\ge3$ in \eqref{e:speed-jets} and keep a compact
subset $G_*$ after the exclusions. We use $p$ either for
the momentum along the orbit or for a prescribed terminal
value when specifying data at a finite cut. The gradient
of a Euclidean norm costs at most the norm of the derivative
of its argument. Thus on the boxes
\[
              |\dot x|\le 2 f,\qquad
              |\dot p|\le C f^{1-\beta}(1+|p|) .
\]
For light omit the one. These estimates have uniformly
small integrals. More precisely $f$ decreases, and for
every fixed $a>0$,
\begin{equation}\label{e:f-integral}
       \int_t^\infty f(s,\xi)^a\,\dd s
                  \le f(t,\xi)^a e^{S^{1/4}}.
\end{equation}
Indeed $-\dd\log f/\dd S\ge S^{-.001}$ and
$\dd t/\dd S\le e^{S^{1/10}}$. In particular at bounded
terminal momentum, the coordinate errors at time $t$
are $O(f(t,\xi)^{1-2\beta})$ by Gronwall, also when
integrating backwards from a finite time $T$ with data
$(\xi,p)$ there. For light the momentum error is relative
to $|p|$. Every such finite trajectory lies inside the
boxes by the backward causal margins.

The phase points at launch of the finite trajectories
stay in a compact set when the terminal data range over
a compact set $C$ over $G_*$. For light this set stays
away from zero. As $T\to\infty$, every limit point is
an associated launch with terminal data in $C$. Indeed
the argument of Section~\ref{s:geodesic} gives
\eqref{e:arrival} on finite trajectories. At any fixed
earlier time the distance tests for nearby centres
lift inside a common regular interior, by
Lemma~\ref{l:embedded} with its strict margin. Continuous
dependence on finite intervals and then the uniform tail
bound give the assertion. The same proof gives compactness
of the full inverse image $C^-$ among associated launches.
Taking $C$ to be a singleton proves existence.

The time $T$ image of $C^-$ lies in a shrinking neighbourhood
of $C$, so $|C^-|\le |C|$ by preservation of phase volume.
Conversely the image of $C$ by the finite backwards map
lies in a shrinking neighbourhood of $C^-$ by the compactness
argument. Thus $|C^-|\ge |C|$. Here the canonical maps are
used on their open domains of definition, in the same
development by Section~\ref{s:geometry}. The terminal map
is continuous on the compact inverse images by the tail
bound, and they exhaust the associated set. This proves
the asserted equality of Borel measures.

On $|\cos x_1|\ge\sigma/2$ the initial metric divided by
$R^2$ differs from the identity by $O(\lambda)$. All
launches under consideration lie there by
\eqref{e:torus-entry} and \eqref{e:f-integral}, and the
complement has relative volume $O(\sigma)$ by
\eqref{e:reserve}. Take a closed Euclidean
annulus in the $p_\infty$ variables just inside
$(r_-,r_+)$. Its product with $G_*$ maps back inside
the initial experiment by \eqref{e:f-integral}, with
arbitrarily small loss of relative volume. In an initial
orthonormal coframe the momentum volume element contributes
the factor $\sqrt{\det\gamma(0)}$ in coordinate volume.
For light the property of reaching $G_*$ is independent
of the initial energy. Radial integration therefore gives
the assertion about solid angle.

\medskip\noindent\emph{The directions that measure the largest contraction.}
We need only a bounded number of directions per step,
however long the step lasts. To see this write the frame
equation in a fixed orthogonal basis in the form
\[
  D'=-\diag(\sigma_i)D+B_0D,\qquad \int|B_0|\le\delta .
\]
A common scalar factor in $D$ has no effect. In the case
of \eqref{e:pulse} the order of the three rates is fixed
on at most three successive pieces. By \eqref{e:physical-window}
we can take $\delta\le e^{-S^{.8}}$ in the step containing
depth $S$.

On one piece take the first and last times a particular
row $i$ has maximal length, allowing ties. Between these
times multiply all rows by the same factor
$\exp(\int\sigma_i)$, starting at the first time,
and call the resulting matrix $U$. If $M=\sup |U|$ then
the change of $U_i$ is at most $\delta M$. Estimate a
row of larger rate forwards from the first endpoint and
a row of smaller rate backwards from the last. Each is
bounded by the corresponding endpoint norm of $U_i$
plus $\delta M$. Thus $M\le C|U_i|$ at the first
endpoint for small $\delta$. Whenever row $i$ is maximal
on the piece its unit direction lies within $C\delta$
of a single unit vector. This argument uses no lower
bound on the differences of rates.

Number the steps by $n\ge1$. At fixed $Q_0$,
$n\le C(1+\log S)^C$ by \eqref{e:slow-scale},
\eqref{e:time-compare} and the lower bound
$\Xi\ge c Q/\mathfrak r(Q)^{1+2\omega}$. Indeed
$\log Q$ increases by at least an inverse power of
$1+\log Q$ per step. For a fixed label and $A>1$, outside
at most nine bands of width $C n^{-A}$ about great circles
we have throughout the $n$th step, for large $n$,
\begin{equation}\label{e:momentum-sector}
                  |D(t,\xi)\omega|\ge n^{-A} f(t,\xi),
                    \qquad \omega\in S^2 .
\end{equation}
Use a maximal row at each time. A band of width $b$ is
covered by $C/b$ balls of radius $C b$. Consequently
the directions failing this test infinitely often have
Hausdorff dimension at most $1+1/A$. Letting $A$ run
through the positive integers above one gives the
eventual estimate with some $A$ outside a set of
dimension at most one. Almost every direction works
with every $A>1$.

For $p_\infty\ne0$ in these directions, the same lower
bound multiplied by $|p_\infty|/2$ holds on the associated
geodesic. Indeed the momentum error is $O(f^{1-2\beta})$,
and \eqref{e:speed-jets} integrated on a radial segment
bounds the change of $D$ by $O(f^{2-2\beta})$.
For any fixed $b$ we also obtain there
\begin{equation}\label{e:sector-hamiltonian}
           |\partial_{x,p}^i L|\le f^{3/4},\qquad 0\le i\le b ,
\end{equation}
using $j\ge b$ and sufficiently small $\beta$ in
\eqref{e:speed-jets}. Each derivative of the argument
of the norm costs at most $C f^{1-\beta}$ and the
$i$th derivative of the norm costs $C_i L^{1-i}$.

The mass term is negligible since $N/R\le C f N^{1/3}$.
Thus
\[
         \log E=\log(R f(t,\xi)/N(t,\xi))+O(\log\log S).
\]
The definition of $P_3$ gives $e^{P_3}\asymp R f/N$ by
taking the largest singular value of the inverse coframe.
Also $P_3\ge (S-a_0)/3$ by the relative volume $N$.
Finally $|\log h|=O(\log S)$ on $G$ at late times.
Indeed the cost in one era is $O(\log(2+a_i))$ plus
summable errors, by the model ratio $1-2/h_K$ across
a transition and the successive subtractions. Use
\eqref{e:prefix} and \eqref{e:era-growth}, including
any unfinished era. The comparison
$\ell\asymp N/(h E)$ proved in \eqref{e:affine-depth}
now gives \eqref{e:liouville-energy}.

It remains to prove uniqueness for \emph{all} terminal
covectors and continuity of the inverse. We give the
proof in Section~\ref{s:fullterminal}, together with
the corresponding assertion for individual regular ends.
\end{proof}

Every almost sure statement at limiting positions with
respect to initial volume consequently applies also to
these launches with respect to phase volume. In particular
for the data of Theorem~\ref{t:generic} the oscillations
are infinite on a set of relative phase volume arbitrarily
close to one. Almost every launch there has the Gauss word
frequencies. A prescribed velocity, even a constant one,
selects a graph of phase volume zero. We turn to that
question next.
\section{From a field of velocities to the volume of launches}
\label{s:congruence}

The set of limiting positions measures a population by the
normal flow. How large is a beam that can be prepared at the
initial surface itself? We now follow a field of geodesic
velocities through the transitions. With a finite number of
derivatives we first take a beam with bounded era lengths.
Allowing the order of the estimates to increase will give
a volume result for the same initial value problem.

\begin{theorem}\label{t:congruence}
In Theorem~\ref{t:main}, given $\epsilon>0$, we may arrange
also the following, by increasing the finite order and choosing
the neighbourhood accordingly. There are an integer $A$ and
$s>3-\epsilon$ such that for every datum and every prescribed
constant initial velocity, including a light direction, there
is a compact set of launch points of positive Hausdorff
$s$-measure with these properties.
\begin{enumerate}
 \item The geodesics reach distinct limiting positions. The
 map to these positions differs from the identity in Lipschitz
 norm by less than $\epsilon$.
 \item The alternatives in part 2 of Theorem~\ref{t:main}
 hold along the geodesics and at their limiting positions,
 with at most $A$ passages per era, including an unfinished
 era. For the generic data of part 3 all these records
 are infinite sequences of complete eras.
\end{enumerate}
The result holds simultaneously for all initial fields of
$w$ in the velocity hemisphere of Section~\ref{s:launch-size}
with a given bound on sufficiently many derivatives. One may
require the same set of limiting positions for any given
finite number of these fields, fixing the number before
choosing the neighbourhood. For any prescribed finite $k\ge2$
we can arrange that the map from launches to limiting positions
is the restriction of a $C^k$ diffeomorphism arbitrarily
close to the identity in that norm.
\end{theorem}

In particular for the generic data the dimensions in position
and velocity can exceed $5-\epsilon$ for light and $6-\epsilon$
for particles. Indeed the lower bound for Hausdorff content
in the proof is uniform for constant velocities. Integrate
the sum of the $s$th powers of the diameters in any ball
cover over its velocity slices. We shall also obtain many
complete histories with a two dimensional family of launches
for each history.

The point of using a bound $A$ is that \emph{all} three
optical speeds now decay at uniform exponential rates in
successive local time units. On fixed coordinate balls of
slowly decreasing radius we can afford to propagate a
velocity field along with the gravitational field. The
velocity itself can change rapidly. We estimate its spatial
oscillation by discarding small portions of the balls, even
when the velocity is almost orthogonal to the fastest
contracting metric direction.

The following two improvements concern the regularity of
the datum \emph{within the same neighbourhood}. Write
$\partial^j$ for coordinate derivatives in $\xi$. To describe
the second improvement put
\begin{equation}\label{e:beam-weight}
 \nu=1/100,\qquad M_j(C)=\exp\!\big(\exp(C(1+j)^\nu)\big).
\end{equation}
Say that an array $f$ satisfies the derivative bound if for
some $C$ one has $\|\partial^j f\|_\infty\le M_j(C)$ for
all $j\ge0$. This allows, for example, bounds of the form
$\exp(C'(1+j)^p)$ for any finite $p$, including every
Gevrey order.

\begin{theorem}\label{t:smooth-beam}
Consider a smooth datum and a smooth velocity field as in
Theorem~\ref{t:congruence}.
\begin{enumerate}
 \item The set of launches with the stated alternatives
 and bounded era lengths has Hausdorff dimension three,
 allowing the bound on the era lengths to vary.
 \item If the data and velocity satisfy the derivative bound,
 there is a compact set of launches of positive volume with
 the stated alternatives, now allowing unbounded era lengths.
 On it the map to limiting positions is bi-Lipschitz and
 differs from the identity by less than $\epsilon$ in
 Lipschitz norm. It extends to a smooth diffeomorphism.
 At almost every oscillating launch all finite words of
 era lengths have the Gauss frequencies.
 \item Given $C$ in advance in \eqref{e:beam-weight}, the
 neighbourhood in Theorem~\ref{t:main} can be chosen so that
 in part 2 the fraction of initial Riemannian volume exceeds
 $1-\epsilon$, using this $C$ for the velocity and
 $(R^{-2}\gamma,R^{-2}K_{\rm g})$. Here it suffices to
 impose the given constant on $|\cos\xi_1|\ge\sigma/2$.
\end{enumerate}
In each case all the chosen geodesics oscillate for data
in the generic sets of Theorem~\ref{t:generic}. The
probability assertion includes Gaussian laws supported on
data satisfying the derivative bound in the chart, as we
shall see in Section~\ref{s:smooth-shifts}.
\end{theorem}

\subsection{Measures for choosing the beam}

Let $E_A$ be the set of real numbers greater than one with
all digits at most $A$. It is invariant under \eqref{e:map}.
For $A$ large it carries a probability with mass comparable
to $r^{s-2}$ on each ball of radius $0<r<1$ centred on the
set, with $3-\epsilon<s<3$. We recall a proof. Work with
reciprocals and write $l_w$ for the length of the interval
of a word $w$ in the maps $x\mapsto1/(a+x)$, $1\le a\le A$,
acting on $[0,1]$. The derivative of a composition varies
by a factor at most four by the denominator formula.
Thus $l_{vw}\asymp l_v l_w$ with absolute constants.
The logarithms of $\sum_{|w|=n} l_w^z$ are $nP(z)+O(1)$
for $0\le z\le1$, by applying subadditivity and superadditivity
after adding and subtracting $\log4$. The function $P$ is
continuous and strictly decreasing by the exponential upper
and lower bounds on lengths. It has $P(1)<0$ since a fixed
fraction is omitted at each generation. At $z<1$ the sum
for the full alphabet grows exponentially, since the maximum
length decays exponentially and the lengths sum to one.
First fix $n$ giving a sum greater than eight and then take
$A$ large. This gives $P(z)>0$. At its zero $z=s-2$ take
a weak limit of the measures assigning mass proportional to
$l_w^z$ on level $n$, supported on the Cantor set. Each
fixed cylinder has mass comparable to its length to the
power $z$. Stop at the first length below $r$. The lengths
are comparable to $r$, giving the two ball bounds. Taking
reciprocals preserves them.

In a small fixed box about $\xi=0$ use initial parameters
\begin{equation}\label{e:beam-parameter}
 z=((y-\varphi)/\lambda,\xi_2,\xi_3),\qquad
                        y=u_{\rm in}(\xi).
\end{equation}
By \eqref{e:seed-slope} the inverse $X_0$ exists on a fixed
box about zero with uniform bounds in both directions,
after shrinking the data neighbourhood. Restrict $y$ to
a copy of $E_A$ with a prefix of ones, in a cylinder of
length comparable to a sufficiently small fixed multiple
of $\lambda$ about $\varphi$. Take a product with a small
closed square in the other two coordinates. In $z$ space
the resulting set $P$ has a probability $\mu$ with
$\mu(B_r)\asymp r^s$ as above, uniformly in the size of
the torus.

For the assertion about volume we use ordinary Lebesgue
measure in a parameter box, with $s=3$. We will specify
the allowed digits in this case in Section~\ref{s:more-beams}.

Here is the small value estimate used in selecting positions.
Allow a uniform bi-Lipschitz change of coordinates $X$ on
a neighbourhood of a parameter ball of radius $h$, centred
on $P$. For a polynomial $f$ of fixed bounded degree, let
$M_f>0$ be its supremum in modulus on a ball of radius
$C h$ containing the image, with fixed $C$. Then
\begin{equation}\label{e:beam-polynomial}
 \mu\{z\text{ in the ball}:|f(X(z))|\le t M_f\}
                       \le C' h^s t^{c},\qquad 0<t<1 .
\end{equation}
In any smaller ball of radius $l$ centred on the support
the supremum there on the support controls the supremum on
the corresponding real ball up to a constant. Otherwise
rescale to radius one, normalize the polynomials and pass to
a weak limit of the image measures divided by $l^s$.
A nonzero measure with the upper ball bound would be
supported on a polynomial zero set of dimension at most
two. For the dimension bound cover the zero set by regular
level surfaces of the polynomial and its derivatives.
By Taylor expansion the smaller supremum is at least
$c'(l/h)^{\deg f} M_f$. The polynomial derivative bound on
that scale gives a support ball of radius $c'' l$ avoiding
the small values while $l/h$ exceeds a constant times
$t^{1/\deg f}$. Use disjoint balls of radius $l/5$ at a
maximal $l/2$-separated family of small value points.
The holes just found, halved in radius, remove a fixed
proportion of the mass of the $l$-neighbourhood of these
points on passing to a sufficiently small fixed multiple
of $l$. Iteration proves \eqref{e:beam-polynomial}, the
constant case being immediate. We use the estimate with
room to enlarge the parameter ball by fixed factors.

For Lebesgue measure and degree $m$ allowed to increase
we use instead
\begin{equation}\label{e:beam-poly-leb}
                  C h^3 (m+1)^2 t^{1/m} .
\end{equation}
Enlarge to the real ball in slice coordinates and integrate
along rays from a maximum, as in Section~\ref{s:sampling}.

\subsection{The scales in a congruence}

We give the estimates for both theorems together. The
main local difference from Section~\ref{s:window} is that
balls will shrink in the \emph{original} coordinates.
In each step $L$ measures the available decay and $H_L$ is
a bound for $V(u)$ in \eqref{e:V}. Use one of the two choices
\[
     H_L=H_0\quad\text{or}\quad H_L=(\log L)^3 .
\]
For the first choose $H_0$ large compared with $\max_{E_A} V$.
In both cases $H_L$ will exceed a sufficiently large fixed
constant. Write $V=V(u)$ at the representative used for a
step. Fix the desired number $k\ge2$ of derivatives for the
launch map. Choose a small constant $d$, then a much smaller
constant $\kappa$. Put $a_*=\kappa/(2\cdot10^5(k+2))$.
For constant $H_L$ use $a(L)=a_*$. For increasing $H_L$
starting at $L_*$ use $a(L)=a_*\log L_*/\log L$. Write
$a=a(L)$ and use the local notation
\begin{equation}\label{e:beam-scales}
 \begin{gathered}
 b=\kappa/20,\quad L_+=(1+\kappa/V^2)L,\qquad
                 r=e^{-aL},\quad r_+=e^{-a(L_+) L_+},\\
 \theta=1/(16 V),\qquad \beta=H_L^{-12},\qquad
 \mu_* =a\kappa H_L^{-6}/100,\qquad M=\lceil H_L^{10}\rceil .
 \end{gathered}
\end{equation}
Thus $a(L)L$ increases with logarithmic derivative at
least $1/2$. In the increasing case $a(L)$ tends to zero.
This will allow extensions in every fixed derivative order
on the same beam. Take $H_L$ sufficiently large after fixing
$d,\kappa,k$.
All order dependent constants below can be taken at most
$e^{P(M)}$ for a fixed polynomial $P$, except for the
weights \eqref{e:beam-weight}, which satisfy
\begin{equation}\label{e:beam-weight-slack}
       \log M_{2M}(C)=L^{o(1)}
              \quad\text{for each fixed } C .
\end{equation}
Thus these costs are small compared with an exponential
gain even in $\beta L$.

Use the Fermi frame and set the positive velocity at the
representative equal to one by a constant time change.
Read $p,u$ and the components of $B$ in an ordered eigenbasis
of $k$ by pointwise tensor rotation, keeping the rotation
fixed along normals during this step. This convention takes
components of the Fermi equations, so no derivative of the
rotation enters this reading of $B$. Write $b_i=B_{ii}$,
$\psi=b_1$, and $s_{\rm fr}$ for the vector $s$ in
\eqref{e:fields}. We require at entry
\begin{equation}\label{e:beam-entry}
 |D|\le C_0 e^{-4dL},\qquad
 |b_i|\le C_0 e^{-bL},\qquad
 |B_{\rm o}|+|s_{\rm fr}|\le C_0 e^{-dL}.
\end{equation}
All $D$ components are in the original coordinates.
On scaling a coordinate cube of radius comparable to $r$
to unit size, without changing components, the array
\[
                       (W,e^{2dL}D,w)
\]
has $H^M$ norm at most $\exp(L^{1/10})$.
In fact on entry after the first step the positive
seminorms through the current order can be taken small.
For a growing $M$ we will keep a bound also on the
higher derivatives. The incoming $p$ stays bounded above
and away from zero on the region of use. Recentring and
normalizing at the next step may cost a polynomial in
$H_L$. The bounds in \eqref{e:beam-entry} will improve
strictly enough to allow this.

First shrink in space as described below. There are two
tests for $\psi$,
\[
   \sup|\psi|\le e^{-5\kappa L}
 \quad\text{or}\quad
 |\psi(0)|\ge e^{-6\kappa L},\qquad
          \sup|\psi/\psi(0)-1|\le e^{-\mu_* L/2} ,
\]
using $0$ for the representative. In the first case
wait for time $\kappa L$. In the second put
$T=\tfrac12\log(4/|\psi(0)|)$ and wait for $\kappa L$
if $T>2\kappa L$. Otherwise evolve to $(2+\theta)T$,
counting a passage. The elapsed time lies between $bL$
and $5\kappa L$.

Divide this interval into at most $H_L^3$ pieces. In a
passage isolate $|\tau-T|\le\beta L$. For each remaining
piece of length $l$ and distance $h'$ from $T$ require
\begin{equation}\label{e:beam-wings}
 C_2 l\le\min(bL/8,h'/2),\qquad C_2=C_* H_L .
\end{equation}
In a wait impose just $C_2 l\le bL/8$. Here $C_*$ is
a sufficiently large absolute constant, in particular
large compared with the constants in the growth estimates
below. Subdividing dyadic distance ranges uses only
$O(H_L(1+\log H_L))$ pieces. On the central one
$100 C_2\beta<\mu_*$.

\subsection{Choosing smaller cubes}

Before the test for the twist and again before each piece
pass from the current radius $r_0$ to $r_1=r_0 e^{-3\mu_* L}$.
At the end shrink to $r_+$, a further reduction by at least
$e^{\mu_* L}$ in view of \eqref{e:beam-scales}. Take
nested dyadic cubes in parameter space at sides within
a factor two of these radii. Choose representatives on $P$,
or in the parameter box when $s=3$. The map $X$ to the
current slice is bi-Lipschitz on fixed enlargements of
the parent cube. It is unchanged throughout the step and
will be specified in Section~\ref{s:beam-fixed}. Use slice
cubes about the images of the representatives, of radius
a sufficiently large fixed multiple of the side. Fixed
margins cost only constant factors since the reductions
are exponential.

At each subdivision take a net at radius $h=r_0 e^{-\mu_*L}$
in the parent on the support of the measure. Assign each
child to a net point within $h$ of its representative.
The function to be tested in the first subdivision is
$\psi$. Before each noncentral piece test the four incoming
components of $w$ in the pointwise rotations fixed at the
beginning of the step. These functions have scaled $H^M$
norms at most $\exp(L^{1/5})$. For the rotations use the
spectral gaps of the incoming $k$, bounded below by inverse
powers of $H_L$ after the first shrink. For the test of
$\psi$ itself one may first restrict to an intermediate
cube of radius $r_0 e^{-\mu_*L/4}$ at the net point.
Indeed the incoming values at the representative and this
net point differ by $O(e^{-\mu_*L/2})$ using the first
derivative bound. The spectral functions on these cubes
are analytic on matrix balls of inverse polynomial radius,
so the chain rule and the stated Sobolev bound suffice.

Approximate by a Taylor polynomial $f$ of degree $M-3$
on an enlarged $h$ ball in the slice. The error is at most
\[
 \exp\big(L^{1/4}-(M-2)\mu_*L/2\big)\le e^{-C_3 L},
                    \qquad C_3=100(1+C_2).
\]
Here $M\mu_*$ dominates $C_3$ by \eqref{e:beam-scales}.
If its supremum $M_f$ is at most $e^{-11\kappa L/2}$
for the twist, or $e^{-C_3L/2}$ for a velocity component,
keep the small absolute bound. Otherwise discard children
where its modulus at the representative is at most
$2e^{-\mu_*L}M_f$. On an enlarged child its variation
is $O(e^{P(M)-2\mu_*L}M_f)$ by the polynomial derivative
bound. Thus in this case the function is nonzero with
relative oscillation at most $e^{-\mu_*L/2}$. This proves
the two tests for $\psi$. The velocity test allows a
component to vanish identically.

The total number of net points in all parents of the
same scale in a single grid is $O(h^{-s})$ by the ball
bounds. With $t=3e^{-\mu_*L}$, \eqref{e:beam-polynomial}
or \eqref{e:beam-poly-leb} bounds the discarded mass by
$O(e^{-c\mu_*L/M})$, where $c$ for a constant $M$ may
depend on that order. Also exclude strips of relative
width $e^{-\mu_*L}$ at all faces, including the first
and last grids. By covering each face by balls at the
strip width their total cost is $O(e^{-(s-2)\mu_* L})$.
The exclusions can be counted on the original parameter
set at the end. In these estimates the step scales can
vary with the parent. To sum the costs for $D\le L<2D$,
group by the dyadic sides of the parent, net and child,
rounding $h$ to the nearest dyadic scale. Only polynomially
many triples occur. Cubes of the same side from different
branches have disjoint interiors, since the subdivisions
are nested and each shrink reduces the side. Consequently
the total loss in this range, or even for $L\ge D$, is
at most
\begin{equation}\label{e:beam-tail-cost}
 C e^{-cD}\quad(H_L=H_0),\qquad
 C\exp\big(-cD/(1+\log D)^{49}\big)\quad(H_L=(\log L)^3)
\end{equation}
for $D$ sufficiently large. Indeed $\mu_*/M\ge
c(1+\log L)^{-49}$ in the second case. Sum on dyadic ranges. On starting in a smaller
parameter box one uses the bounds divided by its mass,
with the net counts restricted to that box.

\subsection{Following the vacuum and geodesic equations}

We prove the estimates used for the selections. On each
piece bootstrap closeness in value of $W$ to the central
model, in the original Fermi frame, within $e^{-L^{1/2}}$.
Use \eqref{e:pulse} in a passage and the incoming Kasner
end in a wait. Thus $\cG(k)\ge g_* I$, $g_*=c/V^2$, by
checking the two ends. The incoming values of $p,u,k$
and the ordered rotations have oscillation at most
$e^{-\mu_*L}$ on the first smaller cube. During a piece,
on a cube retreating by less than a tenth of its radius
we have in the units of that cube
\begin{equation}\label{e:beam-energy}
          \|(W,e^{2dL}D,w)\|_{H^M}\le e^{dL/10}.
\end{equation}
We give the argument first without the velocity field.
With the central model subtracted from $W$, one plus
the norm, denoted by $E$, satisfies
\begin{equation}\label{e:beam-tame}
 E'\le\left(C H_L+
 e^{P(M)}\left(e^{-L^{1/2}}+e^{-2dL} E/r_1\right)\right)E .
\end{equation}
In \eqref{e:sym} and \eqref{e:transport} the constant
linearization costs $C H_L$ at every order. For the
quadratic remainders use the Sobolev product bound with
one factor in supremum norm. Commuting derivatives past
the principal part costs the second term with $1/r_1$,
by Sobolev multiplication on the two first derivatives.
Use retreat speed $e^{-2dL}$ in scaled coordinates.
The same estimates for the local vacuum solution and its
continuation apply as in Section~\ref{s:local}.

For clarity on the order dependence, on cubes the constant in
the tame product bound may be taken to be $e^{P(M)}$.
Extend in one variable at a time across an endpoint by
a linear combination of reflections with speeds
$1,\ldots,M+1$ matching derivatives through order $M-1$.
Lagrange interpolation gives coefficients bounded by
$e^{P(M)}$. Cut off within width $1/(2M+2)$ using a
rescaled primitive of $t^M(1-t)^M$ on $[0,1]$. This
costs $e^{P(M)}$ in both the $H^M$ and supremum bounds.
On the whole space interpolate derivatives of order
$i$ in $L^{2M/i}$ between the two endpoint norms.
Indeed integrating one derivative by parts and applying
H\"older gives the square of the intermediate norm bounded
by $e^{P(M)}$ times the two adjacent norms. Iterating the
logarithmic inequalities costs at most another $e^{P(M)}$.
This proves the product bound by Leibniz' rule. We can use
the same argument on any cube with normalized side
bounded above and below.

Since $C H_L l\le bL/8$ by the choice of $C_*$, also on
the central piece, \eqref{e:beam-tame} gives
\eqref{e:beam-energy}. The spatial terms in the pointwise
gravitational equations are $O(e^{-3dL})$, since $|D|$
decreases and $r_1\gtrsim r_+$. This bound holds also with
any fixed reserved number of optical derivatives. On the
next spatial shrink all positive seminorms become small.
For order $M$ the gain in the homogeneous norm on the
unit cube is at least the reduction of radius to the
power $M-3/2$. More explicitly at each order $1\le j\le M$
the cost of restriction and rescaling by $e^{-\mu_*L}$
or smaller is at most
\begin{equation}\label{e:beam-rescale}
 \exp\big(P(M)+O(\log H_L)-j\mu_*L+
                         (j+2)dL/(5M)\big)\qquad (j\le M-2)
\end{equation}
by the preceding interpolation through order $j+2$ and
embedding, using $\|W\|_\infty=O(H_L)$.
For $j=M-1,M$ use
$\exp(P(M)-(j-3/2)\mu_*L+dL/5)$ directly. For the
weighted $D$ this includes the final change to $e^{2dL_+}$,
since the supremum remains small and the extra cost in the
top norm is at most $e^{2d\kappa L}$. Both bounds tend
to zero exponentially in $\mu_* L$. These estimates reset
the norm after each piece.

\medskip\noindent\emph{The comparison in value.}
For each surviving position the normal through it has
the preceding estimates throughout the step, up to the
current time of the bootstrap. In the pointwise rotations
the scalar constraint gives $k=K(p,u)+O(e^{-3bL/2})$
at entry. In the algebraic part of the equations the
diagonal subspace with $s_{\rm fr}=0$ is invariant and
\begin{equation}\label{e:beam-diagonal}
 k_i'=\tfrac12((b_j-b_l)^2-b_i^2),\qquad b_i'=2k_i b_i,
                      \qquad \{i,j,l\}=\{1,2,3\}.
\end{equation}
To see the precision available in these equations let
$Z=|k_{\rm o}|+|B_{\rm o}|+|s_{\rm fr}|$. Its three arrays
have the following linear terms at diagonal $k$ and zero
brackets,
\[
 k_{\rm o}'=0,\qquad (B_{\rm o})_{ij}'=(k_i+k_j)(B_{\rm o})_{ij},
 \qquad s_{\rm fr}'=-3\cG(k_{\rm diag})s_{\rm fr}+
                        \mathcal C_0(k_{\rm diag}) B_{\rm o},
\]
where $|\mathcal C_0|\le C H_L$. The remainder is bounded
by $C((|B_{\rm diag}|+Z)Z+e^{-3dL})$. The triangular
propagator costs a polynomial in $H_L$, with decay
$e^{-c t/V^2}$ in the last two arrays for elapsed time $t$.
Since $\int |B_{\rm diag}|\le C$ by the bootstrap, Gronwall
under $Z\le e^{-dL/2}$ gives $Z\le e^{-dL+P(H_L)}$.

Use \eqref{e:beam-diagonal} with errors $O(e^{-dL/2})$,
temporarily assuming $|b_j|\le2(C_0+1)e^{-bL}$ for
$j=2,3$. Then $\rho=(k_1^2+b_1^2/4)^{1/2}$ satisfies
$\rho=p+O(e^{-3bL/2})$. In the small twist case this
keeps $|b_1|\le e^{-2\kappa L}$. In the other case
$|b_1|\ge e^{-dL/4}$ by the scalar equation and the
lower bound at entry, since $k_1$ stays bounded. Hence
\[
 (-\arsinh(2k_1/|b_1|))'=2\rho+O(e^{-2bL}+e^{-dL/4}).
\]
The initial phase is $\log(|\psi|/(4p))+O(e^{-2bL})$.
Since $(k_1+k_j)'=O(e^{-bL})$ for $j=2,3$, we get the
pointwise pulse with $z=2p\tau+\log(|\psi|/(4p))$
and amplitude scaled by $p$, or the incoming Kasner state
in a wait, with error $O(e^{-bL/2})$. The phase oscillation
in a passage is at most $e^{-\mu_*L/3}$ by the relative
test. This improves the bootstrap.

Indeed for both $j=2,3$ the model has
$\int_0^t k_j\le-c t/V$ on every prefix. For the second
entry, which increases, its integral through the exit
in a passage is at most
\[
                  pT[-2/u+\theta(1-1/u)]+O(1).
\]
This explains the choice of exit. It gives the strict
improvement for $b_j$ by the scalar equation. The final
$|b_1|$ in a passage is $O(e^{-2(1+\theta)T})$, with
$2T\ge bL-O(1)$. All three entries therefore gain at
least $e^{-c bL/V}$ over $e^{-bL}$. On the last $bL/10$
units of time $|B_{\rm diag}|\le C e^{-bL/2}$. Using
the triangular estimate once more gives
$|B_{\rm o}|+|s_{\rm fr}|\le e^{-dL-c bL/V^2}$ at exit.
The new eigenbasis differs from an ordered permutation
with signs by $O(e^{-dL+P(H_L)})$. Together with
$|D(t)|\le e^{-g_* t}|D(0)|$ this proves the improvement
in \eqref{e:beam-entry}, taking $d$ sufficiently small
and then $\kappa$ small. At each point,
\begin{equation}\label{e:beam-ratio}
 u^+=u+O(e^{-bL/3})\ \text{in a wait},\qquad
 u^+=F(u)+O(e^{-bL/3})\ \text{in a passage}.
\end{equation}
The positive unit changes by the corresponding factor of
\eqref{e:point-law} to the same accuracy.

\medskip\noindent\emph{The velocity field.}
The equation for $w$ has left side $(\partial_\tau+v^iD_i)w$
and right side the sphere equation in Theorem~\ref{t:launch}.
Outside the central interval compare along a characteristic
with the projective evolution
\begin{equation}\label{e:beam-projective}
       \frac{\exp(-t\,\diag(K_{\rm end},0)) w_{\rm in}}
            {|\exp(-t\,\diag(K_{\rm end},0)) w_{\rm in}|},
                      \qquad 0\le t\le l,
\end{equation}
using the rotation at its starting point. Take the
corresponding Kasner end there, in incoming axis order.
The error of the vector field is
$O(e^{-bL/2}+e^{-2h'})$, omitting the second term for a
wait. Indeed the position changes by $O(L e^{-4dL})$,
negligible even with the coordinate derivative cost in
\eqref{e:beam-energy}. The off-diagonal terms and the
connection satisfy the same estimate by the pointwise
comparison. Thus \eqref{e:beam-wings} gives an error
less than $e^{-2 L^{1/2}}$ for the velocity, since
$h'\ge\beta L$. In \eqref{e:beam-projective} the components
kept by the relative test change by a relative amount at
most $e^{-\mu_*L/3}$ across the ball, including the
oscillation in the rates. The remaining components are
negligible even with the maximum ratio of exponentials.
On the central interval the initial oscillation of $w$
is below $e^{-2\mu_* L}$ by the shrink, and that of
$W$ stays below $e^{-\mu_*L/4}$ by the pointwise comparison.
Apply Gronwall over $2\beta L$. In both cases the
oscillation of $w$ stays below $e^{-L^{1/2}}$.

These arguments apply up to the continuation time of
the velocity field. Subtract the velocity on a central
characteristic as a spatial constant. The reaction is
polynomial and the coefficient of the spatial transport
has the small factor $e^{-2dL}/r_1$. The combined energy
thus satisfies \eqref{e:beam-tame}, increasing $C$ there
if necessary. The field stays on the hemisphere by its
equation, and \eqref{e:beam-energy} supplies the derivative
bound for continuation. Estimate \eqref{e:beam-rescale}
applies to $w$ as well. Throughout the step the characteristic
speed $v^iD_i$ and its first coordinate derivatives have
sum of norms at most $e^{-dL}$. The position flow and
its inverse differ from the identity by $O(e^{-dL/2})$
in $C^1$ on the final interior.

\subsection{Increasing the order}\label{s:beam-order}

This part is only needed for smooth data. We show two facts.
On an evolution with $H_L=H_0$ the incoming norms at
\emph{any} fixed higher order become bounded on late cubes.
Under \eqref{e:beam-weight} we can let $H_L$ grow, with
the same estimates as above, starting at any sufficiently
large scale. The lower bound on this scale may depend on
$C$.

Write $A_j=M_j(C)$, taking $C$ sufficiently large. For the
first fact alone take arbitrarily large weights majorizing
the initial norms. In both cases arrange that $\log A_j$
is increasing and convex and
\[
 \log A_j-\log A_{j-1}\ge j^2+5\log A_8
                                       \qquad(j\ge M-2).
\]
This holds in \eqref{e:beam-weight} by differentiation,
or can be imposed recursively in the smooth case. At
entry require that the largest homogeneous order $j$ norm
$E_j$ in $L^2$ of $(W,e^{2dL}D,w)$ in the current cube
is bounded by $A_j$ for $j\ge M$. Use single multi-indices
and the Euclidean norm of all the components for each.
Such bounds on the initial arrays follow from the
corresponding bounds on the geometric data. Indeed fixed
derivative losses and products preserve \eqref{e:beam-weight}
on increasing $C$. For an analytic function on a neighbourhood
of the range use the chain rule. The product of weights
of positive orders totalling $j$ is bounded by
$A_j A_0^j$ by convexity. The additional coefficients
cost at most $C_1^{j+1}(j!)^2$ by the analytic derivative
bound. This applies to the metric inverse and the initial
choice of frame.

On any one time piece, in the units used for
\eqref{e:beam-energy}, set
\[
       B(t)=\mu_* L(1+t/l)/8,\qquad 0\le t\le l .
\]
We claim
\begin{equation}\label{e:beam-high}
                   E_j(t)\le A_j e^{(j-4)B(t)},\qquad j\ge M .
\end{equation}
The same bound holds for $M/4\le j<M$ by
\eqref{e:beam-energy}. For $1\le i\le M/2$ the interpolation
in \eqref{e:beam-rescale}, before rescaling, bounds the
supremum of order $i$ by $e^{i B(t)/4}$.
Both inequalities use $M\mu_*\gg1$.

For the induction in $j$, commute one order $j$ derivative
through the symmetric system. The growth coefficient from
terms with an order $j$ factor is at most
$C H_L+C(j+1)e^{-dL}$. Indeed in a transport commutator
a single derivative on a coefficient has at most $j$
choices, and the spatial terms have the small factor
$e^{-2dL}/r_1$. At a possible first contact take all
other products with the largest derivative in $L^2$
and the rest in supremum norm. There are at most four
factors and the sum of the orders is at most $j+1$.
The largest order is at least $M/4$ and at most $j-1$.
Charge each other positive order $i\le M/2$ the factor
$e^{iB/4}$, and each $i>M/2$ the factor
$C A_{i+2}e^{(i-2)B}$ by embedding. Thus the exponent
of $B$ is at most $j-4$, even with one extra spatial
derivative. The indices of the weights are at most $j-1$
and sum to at most $j+7$. Their product is bounded by
$A_{j-1} A_8^3\le A_j e^{-j^2}$ by convexity. This absorbs
all the Leibniz coefficients and polynomial factors in
$H_L$. Consequently the logarithmic growth at contact
is less than $(j-4)B'(t)$, since $l\le5\kappa L$ and
$M\mu_*\gg H_L$. This proves \eqref{e:beam-high} at
each finite order.

After the next shrink the homogeneous norm is bounded by
$A_j e^{-j\mu_*L/2}$, including fixed changes of radii,
the unit change and the weight of $D$. This both resets
the high estimates and proves the first fact, for each
fixed $j$ on a late cube of the bounded construction.
For growing $H_L$, the additional orders now requested
in the next cube satisfy the required entry bound by
\eqref{e:beam-weight-slack}, since $M_+\le2M$. No uniform
analytic existence time is used in this argument.

\subsection{Fixing the angle and the launch point}\label{s:beam-fixed}

Take $L_0=a_0/(5d)$ and update $L$ by \eqref{e:beam-scales}
on each branch. The number of steps up to $L$ is
$O((1+\log L)^7)$ by the lower bound on $L_+/L$. Choose
$\iota_*$ in \eqref{e:torus-scales} so small that
$|\log\lambda|\le a L_0/10$. All initial estimates
\eqref{e:beam-entry} hold by Section~\ref{s:seed} with
a sufficiently small relative neighbourhood and
$q\ge\lceil H_0^{10}\rceil+10$ for the constant choice.
With \eqref{e:beam-weight} and $H_L$ increasing, use also
\eqref{e:beam-weight-slack}. We specify the position maps used in the
selection. At the beginning of a step let $P_j$ be the
composition undoing the $j$ passages made on this branch,
using $v\mapsto v+1$ or $v\mapsto1+1/v$ in the appropriate
order. Invert the map
\[
      \xi\longmapsto
           ((P_j(u(\xi))-\varphi)/\lambda,\xi_2,\xi_3)
\]
on an enlargement of the current cube. At the first step
this is the coordinate change of \eqref{e:beam-parameter}.
Denote the inverse at step $n$ by $X_n$.
Use $X_n$ unchanged throughout the subdivisions. At the
representative taken for the gravitational step the exact
$u$ is $F^j(y)$. This follows successively from the range
of each inverse branch and the digits of $y$. The choices
of $y$ ensure $V(F^j(y))\le H_L$ here and on the retained
parameters, as checked below for the increasing case.
Normalize the time at this point by its positive eigenvalue.

At exit replace $P_j$ by $P_{j+1}$ in the passage case.
By \eqref{e:beam-ratio} the change of the first coordinate
as a function of $\xi$ is $O(\lambda^{-1}e^{-bL/3})$ on
an enlarged final ball. Each inverse branch has derivative
of modulus at most one and bounded higher derivatives on
its range. At every fixed order, a composition has at most
polynomial cost in the number of passages, by induction
with the chain rule. By the incoming and rescaled norm
bounds, derivatives of the change at order $i$ cost at
most $e^{L^{1/4}}\lambda^{-1}r_+^{-i}$ through order
$2k+6$. On rescaling and interpolating, the $C^{k+2}$
change is $O(e^{-bL/8})$ in the original coordinates,
since
\[
   \lambda^{-1} r_+^{-k-2} e^{-bL/6+L^{1/4}}
                                      \le e^{-bL/8}.
\]
In the increasing case this applies also with any larger
fixed $k$ from sufficiently late steps on, since $M$ tends
to infinity and $a(L)$ to zero. Earlier steps then have
finite bounds at the higher order by \eqref{e:beam-high}. Inverting in $\xi_1$ gives the next map
on the required enlargement of every retained final
cube, since the shift is much smaller than $r_+$ and
the derivative in that variable stays away from zero.
The strict improvements in the entry estimates absorb
the polynomial cost of changing units. This completes
the construction on the nested cubes.

All the spatial losses together cost $O(e^{-c\sqrt{L_0}})$.
On a compact subset of arbitrarily close mass every
parameter gives a limiting position $X_\infty(z)$.
Let $J_n(z)$ be $X_n(z)$ followed by the inverse spatial
characteristics back to launch, with $J_0=X_0$.

\medskip\noindent\emph{Extensions in the initial parameters.}
On each final child the changes of both maps obey
\begin{equation}\label{e:beam-map-step}
 \|X_{n+1}-X_n\|_{C^{k+1}}+
 \|J_{n+1}-J_n\|_{C^{k+1}}\le C e^{-bL/8}.
\end{equation}
Indeed the direct coordinate maps have bounded derivatives
through $k+2$ by the summable changes just proved, and
the first coordinate derivative in $\xi_1$ is bounded
away from zero. Inverting on a common smaller interior
costs one derivative in comparing the inverses. Moreover
the characteristic speed has derivatives through order
$k+2$ bounded by $e^{-dL}$ by \eqref{e:beam-energy}.
The factor $D$ there has weight $e^{2dL}$ and the cost
of the inverse radii is at most $C r_+^{-k-2}$. Integrate
the differentiated position equation on each step to get
a $C^{k+2}$ change of the inverse characteristic from the
identity bounded by $C e^{-dL/2}$. Composing these inverses
gives uniform $C^{k+2}$ bounds by induction on the order,
and proves \eqref{e:beam-map-step}.

Multiply each change by a smooth cutoff inside its final
dyadic child, equal to one off the deleted face strips.
Each derivative costs at most $C_i e^{\mu_*L}/r_+$.
The resulting $C^{k+1}$ norm is $O(e^{-bL/10})$.
Extend by zero and sum the changes, starting with $X_0$
on a fixed enlargement of the original parameter box.
The sum converges there, since at each point the cubes are
nested and the number of steps through $L$ is polynomial
in $\log L$. On the retained set it telescopes. We have
obtained extensions of $X_\infty,J_\infty$ at distance
$O(e^{-c L_0})$ from $X_0$ in $C^{k+1}$. In the increasing
case these same extensions are $C^\infty$, since the
estimates at each fixed higher order hold from some step
on. All finite order bounds are uniform at fixed initial
scales and weights.

Both maps are bi-Lipschitz on the enlarged box, by the
uniform lower bound for $X_0$. In the initial torus their
composition $X_\infty\circ J_\infty^{-1}$ extends by
cutting off its displacement in the enlargement, giving
the asserted diffeomorphism. In the case of several
separated boxes use disjoint enlargements. On a restart
inside a fixed smaller box one can keep the preceding
extensions and add the new changes there. In particular
the launch points carry a positive Hausdorff $s$-measure
with a uniform content bound, by the ball estimates for
$\mu$. For a fixed finite list of velocity fields use
all their tests on the same subdivisions, adding the
discarded masses.

All characteristics belong to the same spacetime by the
strict margins and uniqueness in Section~\ref{s:geometry}.
They have the stated limiting positions by summing their
displacements and taking the limit on each earlier step.
The logarithms of the units are $O((1+\log L)^8)$
and the units are bounded above by summing the errors
in the positive eigenvalue rule. Thus harmonic time diverges.
The argument of \eqref{e:affine} gives finite affine length.
The geodesics also satisfy \eqref{e:arrival}, enlarging its
constant. Indeed in the units of $h$ the length contributed
by a step to that estimate is $O(H_L L)$, while going back
through a complete step reduces lengths by
$C e^{-c bL/V^2}$. These bounds hold along the remaining
trace in each earlier interior by the displacement bounds.
Since $\cx\ge c L$ by the increments of depth, summation
gives \eqref{e:arrival}. Thus wherever the two constructions
select the same limiting position, the new geodesics are
also associated observers of Section~\ref{s:geometry}.
The optical derivative bounds and Lemma~\ref{l:read} give
exactly the asserted readings on the geodesic and normal,
with $|\II|\to\infty$. At each limiting position the initial
data admit the first transition of \eqref{e:choice} by
\eqref{e:torus-entry}. Its normal development agrees with
this one, so there is at least one passage. All subsequent
branches agree with the successive iterates of $y$.

For the spacetime comparison in Proposition~\ref{p:models}
use $L'=\sqrt L$ and error $e^{-L^{3/4}}$ here. On a passage
the phase oscillation is exponentially small by the relative
test for $\psi$. The radial differential \eqref{e:radial-J}
thus holds through radii $e^{100\sqrt L}$ with exponential
accuracy, since the coordinate displacement is much smaller
than $r_+$. There is a direct check of injectivity. For a
constant nonzero combination $z^iD_i$ in this range the
coordinate Lipschitz constant is $o(1)$ by
\eqref{e:beam-energy}. Its velocity changes by $o(1)$
times its initial modulus in unit flow time, so it cannot
return to its starting point. If two shorter radial paths
end together, lift the first followed by the reverse of the
second as in Lemma~\ref{l:embedded}. The lift stays in the
larger ball and must end at zero by the preceding observation.
Uniqueness of the reverse lift makes the two parameters
equal. The coframe comparison now applies unchanged.

If the passages cease, the remaining steps give
\eqref{e:tube} by their exponential convergence, since
the elapsed time in a fixed final unit is comparable
with $L$ on the tail. Fixed optical balls there have
coordinate diameter $O(e^{-4dL})$ and are embedded by
the same radial argument. To obtain the graphs of
Section~\ref{s:graphs} use nested cutoffs of radius a
small multiple of $r_+$ about the position. Their slopes
are $O(L e^{-4dL}/r_+)$ in optical units and the earlier
patches have the required margins.
Theorem~\ref{t:generic} thus excludes any such end on
the same generic sets, independently of the chosen
velocity field. This proves Theorem~\ref{t:congruence}.

For these generic data the full history determines $y$
and is determined by it. By Fubini there is a set of such
$y$ of positive $(s-2)$-dimensional Hausdorff measure for
which the retained transverse square has positive area.
The bi-Lipschitz maps just constructed give positive
two dimensional Hausdorff measure of the corresponding
launches for each of these histories. The same conclusion
holds at the limiting positions.

\subsection{Recovering large beams at higher regularity}\label{s:more-beams}

We prove Theorem~\ref{t:smooth-beam}. First run the bounded
construction on one surviving branch. At the beginning of
an arbitrarily late step take a parameter box of radius
comparable to $r$ about its representative, within the
available enlargement. The inverse position map and all
the previous characteristic inverses are available there,
even at parameters not originally selected. In the $y$
coordinate take a cylinder about the bounded digit parameter
of length comparable to a small fixed multiple of $\lambda r$,
inside the box. Consecutive lengths are comparable because
the digits are bounded. This cylinder fixes every previous
branch and at least two more digits. Indeed the number of
previous passages is at most $O((1+\log L)^7)$, whereas
the rank of this cylinder is comparable with $L$, by the
two exponential bounds on lengths. The incoming ratio at
the new representatives is therefore given by the same
iterate of the new $y$.

Take an arbitrary larger digit bound and the corresponding
fixed $H_0$ and $M$. Use the new digit set after this
prefix, with its probability, and normalize the measure on
the transverse square. The ball estimates in the parameter
box have the same constants up to rescaling by its size,
by bounded distortion. The local construction starts with
the box as one cell. In the mass bounds the factor
$r^{-s}$ from normalization cancels the factor $r^s$
in the number of net points at finer scales. The estimate
for face strips has the same cancellation. All constants
for this new bound are fixed before taking the starting
step sufficiently late. Section~\ref{s:beam-order} supplies
the new order there. The estimates on the direct coordinate
maps and the velocity flow continue on the smaller box,
so the resulting set of launches has dimension at least
$2+\dim_H E_A$ for each such $A$. This proves part 1.

For part 2 use Lebesgue measure on the restart box with
the same prefix, and write $L_*$ for its starting scale.
Use $H_L=(\log L)^3$ from now on. The incoming norm at
the new order is available by \eqref{e:beam-high} on
the old construction and \eqref{e:beam-weight-slack}.
We give the arithmetic check, also applicable at the
initial surface. On the unfixed tail of a cylinder,
Lebesgue probability in the cylinder gives a density
bounded by an absolute constant relative to Gauss
probability, by bounded distortion. Write $a_i$ for
the digits of this tail. Outside a set of arbitrarily
small probability we have
\begin{equation}\label{e:beam-typical}
    a_i\le(\log L_*)^{1/2}(1+i)^2,\quad
    \#\{i\le n:\max_{0\le l\le3}a_{i+l}\le B_0\}
                                     \ge n/2-n_0 .
\end{equation}
Use the $O(1/k)$ tail probability above $k$ and sum
over $i$ for the first assertion. For the second use
ergodicity with a large constant $B_0$, then choose
$n_0$ large. These choices precede taking $L_*$ large.

Throughout era $i$ the exact $V$ is bounded by
$C(2+\sum_{l=0}^3 a_{i+l})$ as in Section~\ref{s:volume}.
For the last three eras before the tail include the
first tail digits in this bound. During each completed
era counted on the left in \eqref{e:beam-typical} the
last passage alone increases $\log L$ by a fixed positive
amount by \eqref{e:beam-scales}. Thus on reaching era $i$
of the tail we have
\[
       \log L\ge \log L_*+c(i/2-n_0-2).
\]
It follows that $V\le(\log L)^3/2$ throughout, for $L_*$
large. This argument uses only the eras completed so far,
so it applies also to positions at which the passages
cease. At each subdivision use representatives satisfying
\eqref{e:beam-typical}. The discarded mass estimate uses
the enclosing Lebesgue measure and requires no lower bound
on the proportion of such points in an individual cube.
The construction gives positive volume in both position
coordinates. In the oscillating part the era lengths are
the digits of $y$. Their frequencies follow from ergodicity
since the sampling in $y$ is absolutely continuous.
Bi-Lipschitz changes of coordinates preserve the null sets.

Finally for part 3 choose finitely many disjoint parameter
boxes at the initial surface covering all but a sufficiently
small fraction of its volume. More precisely, keep
$|\cos\xi_1|,|\cos\xi_3|$ above a small positive constant.
For the limiting map $(F(\xi),\xi_2,\xi_3)$ of
\eqref{e:seed-slope} on these strips take closed inner
boxes in its local images, with separated preimages.
By \eqref{e:seed-slope} the same boxes work in
\eqref{e:beam-parameter}, with uniform bounds on the
maps and arbitrarily small extra volume loss. The metric
density after normalization is uniformly close to the
constant density there, and the omitted strip costs
$O(\sigma)$ by \eqref{e:reserve}. These choices can precede taking $Q_0$
large. All these boxes, including their margins, lie
in $|\cos\xi_1|\ge\sigma/2$. The initial frame and its derivatives have the
bounds \eqref{e:beam-weight} with a uniform constant
using the normalized tensors in the statement and the
uniform eigenvalue gaps. In particular we can start at
$L_0$ without a preliminary bounded construction.

In each box use \eqref{e:beam-typical} with $L_*=L_0$
and the enclosing cylinder of ones of
Section~\ref{s:volume}. The ratio of the cylinder length
to the $y$ width of a box is bounded. Thus both the
arithmetic and spatial losses can be made arbitrarily
small. The launch and limiting position maps are
arbitrarily close in Lipschitz norm to the inverse
of \eqref{e:beam-parameter}. This gives the claimed
volume since the inverse of a map at Lipschitz distance
$\eta<1$ from the identity has Lipschitz constant at
most $(1-\eta)^{-1}$ on its image. This proves
Theorem~\ref{t:smooth-beam}.
\contentspart{Simultaneous perturbations and the duration of a wait}
\section{Stability under simultaneous infinite-dimensional perturbations}
\label{s:subspaces}

A null exceptional set can contain a whole affine subspace.
Thus a conclusion about almost every datum alone says little
about how many perturbations of one given datum can be
allowed simultaneously. The estimates above admit such a
conclusion, with a choice of directions in the constraint
coordinates. It uses compactness at two different places, in
the spacetime description of a terminal position and in the
change of data order.

Use the preceding results at an integer order $s$ sufficiently
large, and take any integer $q>s$. In this section write
$H=\mathcal H_q$, $H_-=\mathcal H_s$ for the seed kernels
at the two orders. Their inclusion $J:H\to H_-$ is compact
with dense image. Use the same constraint chart at both orders
by Section~\ref{s:lift}, shrinking the ball in $H$ as needed.
Let $\mathcal T(d)$ be the set of terminal positions of a datum
in the neighbourhood, using any allowed histories.

\begin{theorem}\label{t:subspaces}
Take any centre $d$ in the coordinate ball and any
orthogonal splitting
\[
                  H=\bigoplus_{i=1}^\infty V_i
\]
into closed infinite-dimensional subspaces. Let $K\subset H$
be any countable union of compact sets. For a dense
$G_\delta$ of orthogonal transformations $U$ in the strong
operator topology, the following holds simultaneously for
all $i$ and all indicated perturbations staying in the ball,
\begin{equation}\label{e:all-directions}
  0\ne h\in V_i^\perp+K
      \quad\Longrightarrow\quad
                \dim_H\mathcal T(d+U h)\le0 .
\end{equation}
One choice of $U$ works for any prescribed countable collection
of centres and even for a countable union of compact sets of
centres of finite Hausdorff dimension. With the same choices
the assertion including $h=0$ holds for a residual set of
centres. Given a full support Gaussian law on $H$, one may
also require it for almost every centre for that law and
for each translate of the law.
\end{theorem}

In particular take $K=\{0\}$. Once the splitting has been
chosen, the perturbation can occupy all but one of the
summands, with no extra regularity in any of them. Grouping
the summands in two gives complementary closed spaces, each
allowing a whole relative ball of perturbations of a good
centre. Each space contains arbitrarily small elements
belonging to no higher Sobolev order. Indeed each higher
order ball has compact closure in $H$, hence empty relative
interior in an infinite-dimensional closed space. Use a
countable sequence of orders decreasing to $q$ and the
Baire theorem. The inverse chart is the seed kernel projection
of the data difference, bounded also at intermediate orders
by interpolation. One can also take
$K=\bigcup_{\delta>0}\mathcal H_{q+\delta}$, which is a
countable union of compact subsets of $H$ by weak compactness
of the higher order balls and compact inclusion. In this
form the extra summand is rotated by the same $U$.
The conclusion concerns all the permitted displacements
together, with the negligible set of spatial positions allowed
to vary.

\subsection{Closed sets with arbitrarily many conditions}

\begin{lemma}\label{l:closed-many}
Within the high order ball the images under $J$ of data
with $\dim_H\mathcal T(d)>0$ are contained in countably many
compact sets $F\subset H_-$. For every integer $m$ each
\emph{same} $F$ admits a countable cover by the closed
sets of \eqref{e:param-graph} in $H_-$ with $a-b\ge m$.
\end{lemma}

\begin{proof}
We give details of closedness. The exponential bound in
\eqref{e:tube} gives a uniform continuation criterion on
each fixed finite part of the tube. Use the countable
specifications in the proof of Theorem~\ref{t:generic}, now
requiring the bound on radius $200R$ through $M+10$, with
strict slack for the radius and smallness ultimately used.
Take $s$ large enough for this reserve. Around each possible
base choose a closed product neighbourhood in data, centre
and limiting matrix on which a fixed compact horizontal
graph at the initial time of the tube is available with
strict margins and a regular past collar. This is possible by
finite time stability, restricting the horizontal plateau
slightly. Use a countable collection covering the bases,
by separability. In each class take the closure of its
tuples in this product, restricting data to the image of a
closed high order ball lying inside the coordinate domain.
Such images are compact and countably many suffice. Every
terminal position occurs in these classes by
Section~\ref{s:terminal-tube}.

Every limit tuple still gives \eqref{e:tube} on radius
$100R$. To check this on $0\le t\le S$ with $S$ arbitrary,
work in the normal labels of the base graph. Fixed labels
in the moving ball stay inside it backwards by
\eqref{e:cone-frame}. Along them the frame equation and the
lapse equation bound $D,D^{-1},N,N^{-1}$ by constants
depending on $S$. Differentiating, using
$\partial_x=D^{-1}D$ in row notation, bounds the corresponding
ordinary derivatives successively, since the optical words
of $W$ are bounded. The initial bounds are uniform along a
convergent sequence by the regular base. Equation
\eqref{e:radial-time} gives ordinary derivative bounds on
the maps as well, with Jacobians bounded away from zero.
Time derivatives use \eqref{e:sym}. Compactness on slightly
smaller balls gives converging maps and fields, retaining
at least the $M$ prescribed derivatives. The limiting maps
are still injective in the interior. Two distinct preimages
would have disjoint small neighbourhoods whose images both
contain a common ball, also for the approximants by local
inversion. This contradicts their injectivity. The limiting
fields solve the equations, agree on the regular base and
have a strict backward domain within the larger radius.
Vacuum uniqueness therefore identifies them with the given
development. Equivalently the limit supplies the regular
extension to this finite time, with labels fixed by transport.
Take increasing integer $S$. This proves the claim including
the base graph condition.

Project each compact set of tuples to data and position,
obtaining a compact set $C$. For distinct points of a single
fibre $C_w$ the tubes have a common graph at the base by
construction. Their radii in the original coordinates shrink
to zero since $\cG(k)\ge gI/2$ after decreasing $d_0$.
Indeed transport of $D$ along each label in the ball gives
the factor $e^{-gt/2}$ in its coordinate components.
Thus any finite list of distinct positions admits disjoint
later balls and a common graph, by taking the maximum and
smoothing as in Section~\ref{s:graphs}. We can restart all
estimates on those later balls.

For positive rational $\delta,\eta$ keep the data whose
compact fibre has $\eta$-dimensional Hausdorff content at
least $\delta$, using open ball covers. This is closed since
any finite open cover of a compact fibre covers all nearby
fibres. These compact sets cover the data in the assertion
by countable stability of Hausdorff dimension. Every such
fibre has arbitrarily many distinct points. For each $m$
apply Theorem~\ref{t:generic} to $m$ of them, in the candidate
version and at the lower order. This proves the lemma.
\end{proof}

\subsection{From finitely many to infinitely many directions}

\begin{proof}[Proof of Theorem~\ref{t:subspaces}]
First fix a compact $F$ of Lemma~\ref{l:closed-many}, a
compact set $A\subset H$ of centres of finite Hausdorff
dimension, and an integer $n$. Arbitrarily close to any
$n$ independent vectors in $H$ we can choose $n$ vectors
whose span $P$ satisfies
\begin{equation}\label{e:planes}
          (JA+J(P\setminus\{0\}))\cap F=\varnothing .
\end{equation}
Indeed choose the vectors independently with one full support
Gaussian law in $H$. For coefficients $c$ with
$1/L\le|c|\le L$, their linear combination has the law
of $|c|$ times a centred Gaussian plus a translation.
Its image in $H_-$ has full support. For any one closed
piece covering $F$ with $a-b>\dim_H A+n$, the
$\delta$-neighbourhood probability is at most
$C_L\delta^{a-b}$, uniformly in these coefficients and the
centre, by the conditional density proof of \eqref{e:thin}.
Restrict the vectors to norms at most $L$ for the Lipschitz
bound on evaluation. Cover $A$ by balls of radii $\delta_i$
and for each use $O_L(\delta_i^{-n})$ balls of that radius
on the coefficient annulus. The probability of a hit is
bounded by $C_L'\sum_i\delta_i^{a-b-n}$, arbitrarily small.
Take countably many pieces and $L$'s. This proves
\eqref{e:planes} by full support.

Fix $i$, a compact piece $K_0$ of $K$ and an integer $L$.
Set
\[
            B=\{w\in V_i^\perp:\|w\|\le L\}+K_0 .
\]
This is weakly compact. The set $J U B$ is compact, varying
continuously in the Hausdorff metric for strong convergence
of orthogonal transformations. In fact strong convergence
to an orthogonal transformation implies the same for the
inverses and hence norm convergence of $J U$ by compactness
of $J$. For $\delta>0$ the condition
\begin{equation}\label{e:avoid}
       Jd+J U h\notin F\quad(d\in A,\ h\in B,\
                                         \|J U h\|\ge\delta)
\end{equation}
is open. The lower cutoff is in the weaker norm so this
follows by compactness.

We verify density. Start with any $U_0$ and a strong
neighbourhood. Choose a finite-dimensional space $P_0$
containing the finitely many test vectors and invariant under
projection to $V_i$. By \eqref{e:planes} and orthonormalizing,
choose $U$ on $P_0$ as close to $U_0$ there as needed,
with image $P$ satisfying \eqref{e:planes}. The set of
$Jd+J U\Pi_{P_0}h$ with $d\in A,h\in B$ and projected
displacement of $H_-$ norm at least $\delta/2$ is compact
and separated from $F$. Call a positive separation $\rho$,
using any $\rho>0$ if this set is empty.

Extend $U$ so that
\begin{equation}\label{e:tail-extension}
       \sup_{h\in B}\|J U(1-\Pi_{P_0})h\|<\min(\rho,\delta)/2 .
\end{equation}
Indeed approximate $K_0$ in $H$ within arbitrarily small
error by a finite-dimensional space. The remaining part
of $V_i^\perp$ together with the projection of this finite
space in $P_0^\perp$ still has infinite codimension there.
Map that sum isometrically into a subspace of $P^\perp$ on
which $J$ has arbitrarily small norm, leaving an infinite
orthogonal complement. This is possible by compactness of
$J$ and infinite dimension of $V_i$. Complete by orthonormal
bases. The approximation error costs at most $\|J\|$ times
its size. This proves \eqref{e:tail-extension} and hence
\eqref{e:avoid}. The orthogonal group is a Baire space, using
the complete metric of strong convergence on a countable
dense set for operators and inverses. Intersect the open
dense conditions for the countably many choices and
$\delta\downarrow0$. Since $J$ is injective this proves
\eqref{e:all-directions} for the prescribed centres.

For the residual assertion on centres the condition
$(Jd+J U B)\cap F=\varnothing$ is open in $(d,U)$.
It is dense by the same construction, taking the finite
plane first and perturbing $d$ to avoid $F$ along its
whole bounded disk, including zero. This finite-dimensional
avoidance follows from \eqref{e:families}, with the Gaussian
pushed forward by $J$. For a countable base of open sets of
centres the projection of each such open dense condition
restricted to a base open set is open dense in the group.
Their intersection gives a residual set of $U$ for which
the condition holds on a residual set of centres.

Finally let $\mu$ be the given Gaussian law on $H$, and
$\nu=J_*\mu$ its image. For a fixed bounded closed disk $D$
in any finite-dimensional plane, $F-JD$ is compact and
$\nu$-null under every translation by the preceding finite
family estimate. The probabilities of its $\rho$-neighbourhoods
therefore tend to zero \emph{uniformly} in translation.
Otherwise restrict to a fixed compact set carrying all but
half of a putative positive lower bound of mass. A sequence
of translations witnessing that bound has a converging
subsequence, by compactness of both sets and $\rho\to0$.
The limit contradicts nullity under that translation.
For each $\epsilon>0$ require that some neighbourhood of
$F-J U B$ have probability less than $\epsilon$ uniformly
under translations. This is open by norm continuity of
$J U$, and dense by \eqref{e:tail-extension}, using a disk
containing $U\Pi_{P_0} B$ and the uniform bound just proved.
Intersecting also these requirements as $\epsilon\to0$
proves the Gaussian assertion.
\end{proof}
\section{Testing a wait before its end}\label{s:retiming}

A set of data of probability zero may have large neighbourhoods.
The distinction matters for a finite observation. Even if
the observer is certain to see another passage, how long can
the intervening Kasner regime last? We will estimate the
probability of a long delay by testing the solution near the
\emph{beginning} of the wait. The resulting bound will apply
even if the data, the position and the entire preceding history
are allowed to change.

Measure elapsed depth by \eqref{e:depth}. In a record consider
any run of consecutive wait steps starting at depth in $[s,2s]$,
with first ratio $u$. It can be a suffix of a longer run. Put
\begin{equation}\label{e:rho-delay}
                \varrho(u)=\min\{u-1,1/u\} .
\end{equation}
Let $\mathcal E_s(B)$ consist of the data in the neighbourhood
for which some such run has total depth at least $B s/\varrho(u)$.
We allow an infinite run. Work in the kernel coordinates of Section~\ref{s:lift}.
We now specify a probability law in these coordinates.

Use real Fourier coordinates orthonormal in the ambient Sobolev
space of order $q$, including both tensors. Apply the seed kernel
projection to the Gaussian series with independent standard real
coefficients and weights
\begin{equation}\label{e:law-weight}
           \langle n\rangle^{-3/2}/\log(2+|n|),
               \qquad \langle n\rangle=(1+|n|^2)^{1/2},
               \qquad n\in\ZZ^3 .
\end{equation}
Denote the result by $G$. The squared weights are summable and
the projected finite sums are dense. The norm has a Gaussian
tail, as follows by multiplying the moment generating functions
for a small multiple of the squared norm before projection.

\begin{theorem}\label{t:delay}
For sufficiently large finite order $q$ there are fixed
$A,B<\infty$ such that for all sufficiently large $s$,
\begin{equation}\label{e:delay-bound}
 \sup_{w\in\mathcal H_b}
  \Pr\big\{\dist_b(w+G,\mathcal E_s(B))<e^{-As}\big\}\le e^{-s}.
\end{equation}
Here $b<q$ is a fixed lower order, which may be increased
before choosing $q$. No bound on the era lengths is imposed.
\end{theorem}

The two factors in \eqref{e:rho-delay} have different origins.
Near a repeated Kasner exponent a second derivative of the
bracket grows very slowly. Near a flat Kasner point even the
undifferentiated bracket grows slowly in units of depth.

\subsection{Finite separation on a Kasner region}

We detail the uniformities needed in the proof. All fixed
orders and polynomial powers in this section can be chosen
before decreasing $\gamma_0$ in \eqref{e:range}. Work first
with a diagonal $K_*=K(p_*,u_*)$, $|h_*-1|<.002$,
$h_*=-\tr K_*$, with
\[
              1+s^{-2\gamma_0}\le u_*\le s^{2\gamma_0}.
\]
Allow also a fixed rotation and put $\mathcal K_*=(K_*,0,0)$.
Use the order $l$ of Proposition~\ref{p:secants} and a
radius $R$ specified below.
For a tube based at $t=0$ write
\[
             \mathcal B=(W\circ I_0)|_{B_{4R}} .
\]
In diagonal axes let $\mathcal P:\RR^4\to H^l(B_{4R})$
insert four of the velocities \eqref{e:poly-T}, with zero
bracket and lapse gradient. Use $j=0,1,2$ and, for $u_*<7/4$,
the second line of that formula. For $u_*\ge7/4$ use $j=3$
as the fourth choice. Transform both the components and the
coordinates back by the fixed rotation.

All four rates in \eqref{e:poly-response} are at least $c\varrho(u_*)$.
Indeed the rates in units $p_*$ are $2,2-1/u_*,2-2/u_*$
and either $2-u_*$ or $2-3/u_*$.

\begin{lemma}\label{l:finite-separate}
Let $T=L s/\varrho(u_*)$ for a fixed $L\ge1$. In place of
\eqref{e:tube} require the embedded charts and the bound
\begin{equation}\label{e:finite-tube}
  |W-\mathcal K_*|_{D,M}\le e^{-s^{1/2}},\qquad
                   |z|\le 100R,\quad 0\le t\le T .
\end{equation}
The radius $R$ may be taken polynomial in $1/\varrho(u_*)$,
and the orders are fixed. For any two such regions
\begin{equation}\label{e:finite-gap}
 e^{-s^{1/3}} |c|
      \le \|\Delta\mathcal B-\mathcal P c\|_{H^l(B_{4R})}
                                      +e^{-c_0\varrho(u_*)T}
                   \qquad(c\in\RR^4)
\end{equation}
with $c_0>0$ independent of $L$.
\end{lemma}

\begin{proof}
Use the vector $H$ of Section~\ref{s:terminal-tube} and
$b_0=\|\Delta\mathcal B\|_{H^l}$. We first establish
\begin{equation}\label{e:truncated-growth}
 \sup_{0\le t\le T}e^{-\omega t}|\Delta H(t)|
                    \le P(s)(b_0+e^{-\omega T}),\qquad
                     \omega\ge c_1\varrho(u_*).
\end{equation}
Here and below $P$ denotes a fixed polynomial, with constants
allowed to depend on $L$. On a finite interval
\eqref{e:two-bound} has the additional term
$C'e^{-\omega T}|Z(T)|$ on its right, by the very same
backward integration. In our application $Z(T)$ is bounded.

For $u_*\le U$ take $A=0$ in the bounded parameter argument.
Choose $\omega$ in $[c_1\varrho,2c_1\varrho]$, below half
the least of the four rates and at distance at least
$c_2\varrho$ from the spectrum in \eqref{e:low-words}.
This is possible by the fixed dimension. For $u_*>U$
use the positive cut of Proposition~\ref{p:secants} with
$r=8$. Its distance from the spectrum of the full
\eqref{e:low-words} with $k=r$ is at least $g_*/4$,
$g_*=p_*/u_*$. Indeed the only positive rates are
$2p_*-i g_*$ with $0\le i<r$. The same gap holds on the
line, and the high energy has a gap $g_*/4$ before the
small errors in its rate. The four rates are above this cut.
All finite matrix projections and integrated kernels at
these cuts have polynomial bounds in $1/\varrho$.
For example use the adjugate formula on a rectangle about
each spectral half, moving the dividing side half the gap
towards the spectrum for the exponential estimate.

Here are more details on using the energy estimates over
this finite interval. One can take $R=C/g_*$ with $C$ large
for the boundary speeds. The constants from integration on
radii, traces and \eqref{e:cone-difference} are polynomial in
$R$, since the bracket times $R$ tends to zero. Terms estimated
using convergence of the background can now use uniform
smallness $P(s)e^{-s^{1/2}}$. In the bounded case this gives
\eqref{e:both-ends} directly. In the large case start
\eqref{e:common-rotation} at the identity in diagonal axes.
Through the required orders $O-I$ is bounded by
$P(s)e^{-s^{1/2}}$. The mixed block has negative rate,
the other couplings are small and integration of each
successive word costs at most a polynomial in $T,R$.
Thus the ordered box and line estimates apply with constant
reference axes. The decays in \eqref{e:recover} follow
as before from \eqref{e:recover-energy}, since the two
positive orders start small, the products are superlinear
and the rate margins there are absolute. In particular one
retains their exponential factors in \eqref{e:radial-levels}
and \eqref{e:line-improve}. The powers of $R$ in these
bounds only multiply initial norms or forcing terms, or
multiply the small background errors. In the latter case
they are absorbed before integration. The matrix in
\eqref{e:sharp-line} and its inverse can also be bounded
polynomially, by choosing the weight on $s_3,k_{33}$ small
and $M'$ large by fixed powers of $1/g_*$. This gives
\eqref{e:both-ends} on the line with the same decaying
input as in Section~\ref{s:axial}, up to polynomial
factors. The trace at the upper endpoint uses the bounded
axial words of $(W,O)$. Recovering the other words as
there proves \eqref{e:truncated-growth}.

To see the separation quantitatively take
$t_0=s^{1/8}$, with $\gamma_0$ small enough that
$s^{1/8}\varrho^2\gg\log s$. On the constant model the
jets for $\mathcal P c$ evolve exactly by
\eqref{e:low-words}, since their degree is at most four.
Their projection on the spectrum above the cut has norm
at time zero at least $|c|/P(s)$. To check this, read the
growing exponential coefficients in the four bracket words
in descending order of degree. By \eqref{e:poly-response}
the matrix is triangular, with diagonal entries of modulus
$1/(2p_*+G_a)$, separating equal degrees by their different
variables. Equivalently read these words at zero on the
upper spectral projection. For an input of its own degree
the decaying term of \eqref{e:poly-response} has been removed
and lower degrees give zero. The other entries are bounded
by the projection norm. Hence at $t_0$ the model jet has norm
at least
\[
              P(s)^{-1}e^{(\omega+c_3\varrho^2)t_0}|c|.
\]
This follows by applying the backward exponential on that
spectral half.

Put $d=\|\Delta\mathcal B-\mathcal P c\|_{H^l}$.
The actual jet at $t_0$ differs from the model jet by at most
\[
         P(s)e^{C t_0}(d+e^{-s^{1/2}}|c|).
\]
Indeed subtract the linearized constant equation on the
radial ball from the difference equation. The terms with
coefficient differences multiply derivatives of the second
background and are small by \eqref{e:cone-difference}.
The perturbation of the operator on the model polynomial
costs $P(s)e^{Ct_0-s^{1/2}}|c|$ in $H^{l-1}$.
The ordinary symmetric energy has bounded growth rate there,
since the derivative of the radial transport is bounded and
the side term has good sign. This proves the stated error by
embedding. Combine with \eqref{e:truncated-growth} and
$b_0\le d+P(s)|c|$. The gain $e^{c_3\varrho^2t_0}$ absorbs
every polynomial, and $e^{Ct_0}$ costs less than
$e^{s^{1/3}/2}$. This gives \eqref{e:finite-gap}, reducing
$c_0$ if necessary.
\end{proof}

\subsection{Changing the harmonic time}

The displacement needed to compensate for a change of
time in Section~\ref{s:joint} used the entire future.
For \eqref{e:finite-gap} both the change of time and the
choice of a new centre can be made within a finite region.
Use a higher fixed order and a polynomially enlarged radius
in the next lemma. The choices of powers precede that
of $\gamma_0$.

\begin{lemma}\label{l:retime}
Assume \eqref{e:finite-tube} with error $e^{-s^{2/3}}$
through $3T$ on this enlargement. Change harmonic time
to $\bar t=t+f$ by a scalar wave. On $\bar t=0$ boost
the old spatial frame to the new normal and apply a
position dependent rotation, then transport by the Fermi
law. If the wave data at zero and the change of rotation
have size $\epsilon\le e^{-s}$ in sufficiently high fixed
Sobolev norms in the radial coordinates, a centre on the
new slice gives \eqref{e:finite-tube} through $T$ with the
same $K_*$. Its displacement measured on the original
slice is at most $P(s)\epsilon$.
\end{lemma}

\begin{proof}
Use the notation of \eqref{e:clock-wave} in the old frame.
For every prescribed fixed $j$ we have, on a smaller ball,
\[
                  |f|+|(P_0,Q)|_{D,j}\le P(s)\epsilon .
\]
Here $Q$ denotes the spatial wave variables. We give details
about the dependence of this estimate on the length of
the interval. Use the proof of \eqref{e:clock-est}, with
$r$ increased beyond $j+2$ and the bounded parameter range
correspondingly enlarged. In the high energy the gap is
at least $c g_*$ and the low semigroup has at most polynomial
growth up to $3T$. Feedback to the high energy costs
$P(s)e^{-s^{2/3}}$. At large $u_*$ the transverse inputs to
the line estimate are bounded by $P(s)e^{-.55t}\epsilon$
as in Section~\ref{s:axial}. The polynomial bounds for the
energies and radii follow as in Lemma~\ref{l:finite-separate}.
Integration and absorption give the estimate at the centre.

For a point of the smaller ball at time $t_1$, take the
fixed label of that point as centre back to time zero.
In the old radial chart its distance from the origin
decreases backwards by \eqref{e:radial-time} and positivity
of $\cG(K_*)$. The additional charts for the wave estimate
remain in the original enlargement. Indeed the rows are
exponentially close to constant in the radial coordinates,
and over polynomial lengths their flows are close to
translations also in first derivative. This proves the
same estimate throughout, including time derivatives by
the equations. A short extension to negative time where
required follows from local evolution, using smaller balls.

Write $a=1+P_0$ and $b=(a^2-|Q|^2)^{1/2}$. The new normal
and lapse are $(a n-Q_i e_i)/b$ and $N/b$. In the old radial
coordinates a new normal curve parametrized by the old time
satisfies
\[
             \dot z=-Y-P^t Q/a .
\]
Integrate backwards from $z(2T)=0$. Since
$-z\cdot Y\ge g_* |z|^2/2$, the wave bound gives
$|z(t)|\le P(s)\epsilon$. Intersect the resulting curve
with $\bar t=0$ to obtain the stated centre.

Write the new frame as a rotation $O$ of the boosted one.
Along $\partial_t-(Q_i/a)D_i$ its rotation equation has
skew coefficient of size $P(s)\epsilon$ with its derivatives.
In fact the old frame has zero spatial rotation along
$\partial_t$, the boost differs from the identity by
$O(Q)$, and every other term is a derivative of the boost
or contains $Q$ times a scaled connection coefficient.
For the positive words on $O$ each slot gives $-\cG(k)$
and all other commutators have exponentially small coefficients
by \eqref{e:transport}. Integrate in order of increasing
length, starting at $\bar t=0$ where the old spatial derivatives
are obtained from the tangential ones and the transport
equation. The characteristics stay in the larger ball
backwards by the same radial inequality. This bounds
$O-I$ with its derivatives by $P(s)\epsilon$.

On a new time level the new optical frame in the old $z$
coordinates differs from the old one by $P(s)\epsilon$ in
$C^1$. The time component of the boost costs $O(Q)$ and
its effect through $Y$ is at most $P(s)|Q|$. The new radial
flows and their first variations are again close to translations,
so the maps are embedded through radius $100R$. Transform
the connection by the frame change and its first derivatives
with the lapse factor $1/b$. Taking $j>M+10$ gives
\eqref{e:finite-tube} since the additional error through
order $M$ is $P(s)\epsilon$.
\end{proof}

In using the lemma the trial centre on the changed slice is a
free variable. In particular it is unnecessary to differentiate
the limiting centre in this argument. At the level of first
variations the values of $f,\partial_t f$ specify the graph
height and the lapse independently. At a fixed old label
their contributions to height and log lapse at $\bar t=0$
are $-f$ and $h f-\partial_t f$. A tangential change of the
coordinates only changes the centre in a radial reading.
\section{Changing a finite observation at several positions}
\label{s:groups}

We will use the same four variations for two questions.
For the chance of even one long wait we must retain all
four directions at one position. This requires access to
a region where there are no Killing initial data. For a
bound on the size of the set of long waits it suffices
to treat groups of sixteen nearby positions. In each
group we can afford the loss of ten directions in
Lemma~\ref{l:ten}. We get $54$ directions for $48$
position coordinates, with the changes supported inside
the group on the observation slice.

\subsection{The observation times}

Use the waits of Theorem~\ref{t:delay}. Fix $R_0\ge20$ and
put $l_0=\lceil 10R_0\rceil$. The interval to be tested
after an observation will have length $L s/\varrho(u_*)$,
where $L$ will be chosen after $R_0$. Take $B$ sufficiently
large depending on both. Round the start of the wait down
to an integer $t_0$ in original harmonic time. Choose a
constant time unit $\nu_0$ from the geometric grid of
ratio $1.001$ so that $h/\nu_0$ is within $.001$ of one
at entry. Use elapsed time $\nu_0(t-t_0)$ and lengths
measured by the optical metric $(\nu_0/N)^2\gamma$.
Consider the slices
\begin{equation}\label{e:observation-grid}
        t_i=t_0+i l_0/\nu_0,\qquad
             0\le i\le n_s=\lfloor R_0s/l_0\rfloor .
\end{equation}
There are $e^{o(s)}$ possible choices of $(t_0,\nu_0,i)$.
In fact by \eqref{e:increments} and \eqref{e:time-compare}
there are $O(s^{\rho_0})$ steps up to entry, with changes
of units and inverses at most polynomial in $s$ per step.
Thus $|\log \nu_0|+\log(2+t_0)=O(s^{\rho_0}\log s)$.

The first model on this run, in the new units and rotated
back to the initial Fermi axes at the position, determines
a Kasner matrix. Replace it by a representative $K_*$
on a net of mesh $e^{-s^{3/4}}$ in the parameters including
the rotation. There are $e^{o(s)}$ choices at each position.
We have $V(u)\le C s^{\gamma_0}$, so the assumptions on
$u_*$ hold. At each indicated slice the hypotheses of
Lemma~\ref{l:retime} hold about the position. Indeed
$Q\ge c s^{1/(1+2\gamma_0)}$ throughout these waits, and
the errors in \eqref{e:physical-window} and
\eqref{e:initial-frame}, with any fixed polynomial costs,
sum to less than $e^{-s^{4/5}}$ by \eqref{e:increments}.
The velocities at the centre in a single frame stay within
this error of the first model by the wait estimates,
also on the bounded portion of the preceding wing.
Radial integration gives the same conclusion with polynomial
losses on every required ball. These balls are embedded and
depth increments are between half and twice the increments
in the chosen unit. This gives room through $3T$ after
every observation and the net error still allows
$e^{-s^{2/3}}$. The radius required by Lemma~\ref{l:retime}
is less than $s^{1/40}$, taking $\gamma_0$ sufficiently small.

On a slice of \eqref{e:observation-grid} take
\begin{equation}\label{e:group-radii}
             d=s^{1/32},\qquad D=100 e^{2l_0}d .
\end{equation}
In this definition $d,D$ denote radii. A group consists
of sixteen positions with the same
$t_0,\nu_0$ and disjoint balls of radius $d$, lying
within $D$ of its first position. Require the $10D$ balls
about the first positions of different groups to be
disjoint. Here one can use intrinsic optical distances
on the developed slice. The balls and all fixed enlargements
lie in embedded radial charts, Euclidean to exponentially
small error with their frame derivatives by the preceding
estimates. In the single position test use $i=0$.

\subsection{A short path on a spacelike graph}\label{s:short-path}

For the single observation we have to reach a regular region where there are no Killing initial
data. The cost in Lemma~\ref{l:ten} depends on how many
balls we use to get there. We show that a path of length
$O(s)$ in local units suffices, independently of how close
the previous transitions came to a flat Kasner point.

\begin{lemma}\label{l:short-path}
At an entry of depth in $[s,2s]$, or up to one original
harmonic time unit earlier, a compact spacelike graph can
be taken horizontal on a final optical ball of radius
$s^{1/11}$ in units of the central $h$. From a fixed regular
patch in the initial collar to a cutoff annulus of radius
$R'$ on that ball, $1\ll R'\le s^{1/30}$, there is a chain
as in Lemma~\ref{l:ten} of at most $Cs$ balls avoiding the
protected interior. All the bounds and margins there can
be fixed independently of $s$.
\end{lemma}

\begin{proof}
Write $o$ for the retained label. In original time use
$\nu(t)=h(t,o)$ and the metric
\[
                    \bar\g=(\nu/N)^2\g .
\]
Its time is elapsed depth and its unit lapse gives the
Riemannian length for our count by reversing the time sign.
A point of a history has a spacetime chart of fixed small
radius with uniform coefficient bounds in these units.
Indeed take a small radial chart on its slice by
\eqref{e:radial-J} and transport the labels for a short
time. The equations and \eqref{e:physical-window} bound
the frame and inverse with all reserved derivatives.
Positive derivatives of $\log(N/\nu)$ are bounded by the
same equations. This remains true at seams by comparison
with $h$ and the initial frame. In constructing the graph
we may use on each step the constant unit $h_K$ times the
incoming time unit, comparable to $\nu$. Denote this time
by $w$ and the radial coordinates in these units by $z$.

We give the side of the graph as the boundary of shrinking
regions of labels, using boxes in $z$. At fixed labels,
by \eqref{e:radial-time} and the two step bracket in
\eqref{e:radial-J}, along any causal curve
\begin{equation}\label{e:box-speed}
 \begin{aligned}
  |\dot z_i-G_i z_i|&\le 2\quad(i=2,3),\\
  |\dot z_1-G_1 z_1|&\le C(1+|z_2|+|z_3|).
 \end{aligned}
\end{equation}
Here $G_i=\cG(k_*)_{ii}/h_K$ and the dot is in $w$ time.
In fact in the model the normal gives exactly $\dot z=Gz$.
In \eqref{e:radial-time} choose $\delta t=1,\delta z=Gz$.
The inhomogeneous term cancels and the displacement vanishes.
An additional unit velocity costs at most a linear expression
in $|z_2|,|z_3|$ in the first component by \eqref{e:radial-J}.
The same calculation for a fixed larger speed, say ten,
only changes the constants. On every polynomial radius in
$Q$ the errors in these formulae are exponentially small
by \eqref{e:physical-window}. We use the estimates with
this larger speed.

For most of the step take constant half widths
\[
  r_i=C_*/G_i\quad(i=2,3),\qquad
  r_1=C_*(1+r_2+r_3)/\min_w G_1 .
\]
The last two rates are constant and $\min_w G_1$ is at
least an inverse polynomial in $V$, by \eqref{e:pulse}.
With $C_*$ fixed sufficiently large the velocities point
strictly out on every face, even at the larger speed.
These radii are less than $Q^{1/40}$ after the choice of
$\gamma_0$. On the last $Q^{1/5}$ units of the step the
bracket is exponentially small in a power of $Q$ and
each $G_i\gg Q^{-1/10}$. Increase each half width to
$Q^{1/10}$, interpolating the logarithm with derivative
at most $G_i/4$. This preserves the strict inequality.
There is room by \eqref{e:increments}, \eqref{e:time-compare}
and the length of the outgoing wing. A cut up to one
original time unit early only shortens this wing by a
bounded amount, since the original velocities are bounded.

The next box at entry lies strictly inside the last one at
exit. Both use the same centre, the radial maps are close to
Euclidean in their optical frames there, and the units have
bounded ratio. Join them by a horizontal annulus. At the end
use a horizontal disk and at the start join to a short regular
collar. All boxes have a large margin in the embedded regions
of Lemma~\ref{l:embedded}. Along any fixed label the side
can be crossed only outwards, so this is a continuous
spacelike graph over the initial labels. Its slope in
optical units is at most $1/10$ wherever differentiable by
the enlarged speed inequality. As in Section~\ref{s:graphs}
the region below it is regular with the initial torus Cauchy.

For the path on each side follow $z=(0,0,r_3)$.
The speed relative to the normal is bounded on the
constant part since $G_3 r_3=C_*$ and the third radial ray
has unit optical speed in its own parameter. On the
final part the speed is $O(Q^{1/10})$. On the horizontal
annulus connect the endpoints at cost $O(Q^{1/10})$.
For example extend the third ray of the smaller box to a
sphere enclosing it and use an arc and the third ray of
the larger box. The coordinate change there is close to a
similarity through first derivatives. Thus the path costs
$C(\mathcal T+Q^{3/10})$ per step. At the ends we add a
fixed initial cost and $O(Q^{1/10})$ on the last disk.
The cutoff annulus itself takes $O((1+R')^3)$ balls to
cover, using a fixed fractional margin. The total is
$O(s)$ by \eqref{e:time-compare} and \eqref{e:increments}.

We spell out the regularity at the edges of this graph.
In the small transported charts above, its depth as a
function of the labels is Lipschitz with slope below $1/5$
after a fixed linear normalization. Take a cover along the
graph by smaller such charts with bounded overlap, using
a maximal separated set in its induced positive length
metric. The local Lipschitz bounds compare balls in this
metric to Euclidean balls on both sides, giving bounded
overlap. On each chart convolve the height on a much smaller
fixed radius and use a smooth partition in the base labels
to average the results. All charts use the same depth and
the change of labels is time independent. Its derivatives
are bounded on overlaps by the two frame matrices and their
derivatives. The slopes from the convolution lie inside
the spacelike cone with a common margin by convexity and
the uniform coefficient bounds. Terms from differentiating
the partition are small since each height changes by at most
a constant times the convolution radius. The smoothed graph
therefore has bounded derivatives in these charts and is
unchanged inside the horizontal patches away from their edges.
The path lifts to it with at most a constant factor in
length. Take overlapping balls of fixed small radius along
the lifted path. With $N/\nu$ at each centre as its constant
length unit, the induced data have the bounds of
Lemma~\ref{l:ten}, by the positive derivative bounds for
$\log(N/\nu)$. This proves the lemma.
\end{proof}

In the case of a group we can extend the graph to the
chosen $t_i$ without the path requirement. Continue the
last box at constant half widths in radial coordinates
using the common unit $\nu_0$ through the waits. One may
start with a slightly smaller box of widths $s^{1/12}$
inside the final disk at $t_0$ and join horizontally.
Its sides satisfy the same strict inequality since the
bracket is exponentially small and all rates exceed
$s^{-1/20}$ for sufficiently large $s$. Smooth as above.
The resulting graph is horizontal on the $20D$ ball and
lies at or below $t_i$ everywhere. In particular the
terminal plateau contains the group.

\subsection{A finite comparison through the preceding transitions}
\label{s:finite-comparison}

Use the initial Fermi frames, the normal labels common at
$t=0$, and the time unit of the first calculation on each
step. For a prefix ending at stretch depth at most $j+1$, a change of
data of size $\delta\le e^{-C_0 j}$ in the lower norm gives a solution throughout the
inner regions of that prefix. In units $h_K$ times the
incoming unit, the differences
\begin{equation}\label{e:prefix-compare}
    \widetilde W-W,\qquad \widetilde D D^{-1}-I,\qquad
                            \log(\widetilde N/N)
\end{equation}
are bounded through any fixed reserved low order of frame
derivatives by $e^{C_1 j}\delta$, with $C_1$ independent of
$C_0$. It suffices to include the $1.1L$ interiors and
polynomial optical neighbourhoods of all the positions used
in the prefix. The estimate also applies up to a cut at a
fixed time reached before depth $j+1$.

Here are details of this estimate. In the indicated units the
background and its fixed frame derivatives are uniformly
bounded by \eqref{e:physical-window} and \eqref{e:initial-frame}.
Use short time intervals of length bounded by a small constant.
At the start of each use radial charts of a fixed small optical
radius. These have uniform bounds with their inverses in the
frame by \eqref{e:radial-J}, including the differentiated
bounds, also after changing the frame by $L_f$. Transport
the coordinates on this short interval. The row equation and
the commutator identities preserve the uniform bounds. The
three differences in \eqref{e:prefix-compare} satisfy a symmetric
system by \eqref{e:transport} and \eqref{e:sym}. In the first
equation the changed row matrix multiplies the principal part,
and its difference multiplies $D W$. The last two equations
are ordinary differential equations at fixed labels with
bounded smooth coefficients while the differences are small.

On a radial ball retreating faster than both sets of speeds,
the $H^b$ energy norm $E$, $b\ge5$, satisfies
$E'\le C_b(E+E^2)$ while small. In the top commutator a top
derivative of the row change multiplies only a first derivative
of the difference. This gives the bound by multiplication and
embedding on balls of uniformly positive radius. Thus the
supremum of the local norms on a smaller radius grows by at
most a fixed factor per short interval. To iterate, cover the
starting balls by boundedly many preceding smaller balls. The
coordinate changes there have bounded derivatives since both
sets of coordinates have uniformly bounded frame matrices and
inverses with their derivatives. At a seam the new units and
the preceding ones have bounded ratio by their comparison
with the common $h$. At each short interval allow a fixed
extra optical margin on entry. The total margin needed in
the incoming chart is $O(1+\mathcal T)$ by row contraction
and the next chart lies strictly inside it after projection
as in Section~\ref{s:geodesic}. These operations can all be
made on the parameter balls before projection. Uniqueness
identifies the resulting solution on overlaps.

There are at most $Cj$ short intervals by
\eqref{e:time-compare} and \eqref{e:stretch}. At the initial
surface the norms are bounded by $C\delta$ by multiplication
and the spectral rule. Taking $C_0$ sufficiently large closes
the smallness assumption and proves the asserted comparison.
The first and second
variations satisfy bounds of the same exponential form
with a fixed reserve of derivatives, choosing the input
order $b$ sufficiently high. This comparison also
applies with the original $q$ norm for the change of the
geometric data.

\subsection{Returning the variations to the initial slice}

Work either with one position or with $m\le e^s$ groups
at the same $(t_0,\nu_0,i)$. The representatives $K_*$
can differ at every position. On the observation slice
fix the reference radial coordinates in normal labels
about each position. The map
\[
                  \mathfrak B(v,z,x)=(\mathcal B_j)_j
\]
takes the kernel coordinate $v$, changes $z_j$ of the
observation and trial positions $x_j$ near zero to the
radial readings of Section~\ref{s:retiming}. Each $z_j$
consists of the two wave data and rotation there and a
translation of the trial position. Measure positions in
the fixed coordinates, projecting the changed slice along
the old normals. Use high fixed Sobolev norms for the wave
data and rotations, and square sums over positions for
all the norms. These readings require evolution only a
short distance beyond the observation.

\begin{proposition}\label{p:groups}
Write $v_*$ for the reference datum. The following estimates
hold for all sufficiently large $s$. The exponents $C$
may depend on $R_0$, independently of $L,B$.
\begin{enumerate}
\item In the ball of radius $e^{-Cs}$ about $(v_*,0,0)$,
using $\mathcal H_b$ for the data, $\mathfrak B$ has first
and second derivatives bounded by $e^{Cs}$ with readings
in $H^l$.
\item On a subspace $P_m$ of the direct sum of the
coefficient spaces $\RR^4$ there are linear maps $L_1$
into $\mathcal H_{b+1}$ and $Z$ into the changes $z$,
of norms at most $e^{Cs}$, such that, for
$\delta_*=e^{-s^{1/3}}$,
\begin{equation}\label{e:late-columns}
 \left\|\dd\mathfrak B_{(v_*,0,0)}(L_1 c,Zc,0)
                         -(\mathcal P_j c_j)_j\right\|
                                    \le\delta_* |c|/8 .
\end{equation}
The dimension is four at a single position and $54m$ in
the case of groups.
\end{enumerate}
\end{proposition}

\begin{proof}
For the forward estimates
use \eqref{e:prefix-compare}, including the short interval
for taking nearby readings. On the last slice normal
coordinates of labels and the inverse changes of coordinates
through any fixed reserved order cost at most $e^{Cs}$.
For example the frame and inverse satisfy this bound by
\eqref{e:transport} in original labels. Differentiate that
equation successively, converting each spatial derivative
of $k$ from frame derivatives by the inverse matrix and
the already bounded lower derivatives. Integration over the
normalized times gives the same form of bound at each
fixed order. On the final polynomial ball variations of
radial flows add at most $\exp(CR)$ for flows of length
$R$, by ordinary differential equations in radial coordinates
with bounded frame derivatives. The depth before the
observation is at most $C_{R_0}s$. These estimates give the first part of the
proposition, including variation of the trial position. Summing the
local derivative estimates costs at most a further
$4e^{s/2}$. The tilt and rotation at the new cut use only
the scaled metric and relative lapse with their derivatives
on these domains.

For the return take the four polynomials in the reference
axes and correct by \eqref{e:local-right} on a ball containing
the enlarged readings. The constant inverse there costs at
most a polynomial in the radius. This follows by scaling the
vector Dirichlet problem to unit radius and using coercivity
and successively the Dirichlet estimates for the scalar
problem, whose potential in unit coordinates is positive
of order the radius squared. The coefficients are within
$P(s)e^{-s^{2/3}}$ of the model in all required norms, so
inversion by a Neumann series and the radial reading leave
an error less than $\delta_*/8$. Use a larger annulus for
cutoff. For a single position Lemmas~\ref{l:short-path}
and \ref{l:ten} realize all four variations inside the
cutoff with cost $e^{Cs}$, using the initial patch without
Killing data. For a group use the graph of its first
position. All protected balls and annuli can be taken
inside the respective $d/4$ balls. Connect the annuli
in the complement of the protected balls inside the $4D$
ball. This requires $O_{R_0}(d^3)$ balls of fixed small
radius with uniform margins. For instance cover each
annulus and join by line segments detouring around the
finitely many separated smaller balls on concentric
spheres. All lengths and derivatives are uniformly
controlled in local units, and the lapses agree up to
a bounded factor by $D\log N=A$. Lemma~\ref{l:ten}
therefore realizes at least $64-10$ dimensions at cost
$e^{Cs}$, with support in the $5D$ ball. The errors in
the protected readings are block diagonal before restriction
and remain within the stated norm bound after restriction
and summation.

Solve the linearized vacuum equations backwards from
each of these compact graphs. Use de Donder gauge for the
metric variation \cite{FH}. The normal components of the
variation may be set to zero on the graph. The geometric
variations determine the tangential components and their
normal derivatives. Zero divergence of the trace reversal
determines the remaining normal derivatives. Solve the
tensor wave equation with curvature term. The divergence
satisfies a homogeneous wave equation by the Bianchi
identity, with zero normal derivative by the linearized
constraints. This gives a linearized vacuum solution.

For groups these solutions can simply be added, even
though their graphs differ. On the side of each graph
towards increasing time extend the solution by zero up
to the common observation time. The two solutions agree
locally across every part of that graph strictly below
the observation by vanishing of the Cauchy data there.
At the observation its contribution is supported on the
horizontal patch and vanishes in the other groups. This
construction is valid also on the past regions of the
other graphs by Cauchy uniqueness, or by restricting the
waves to the common development of Section~\ref{s:graphs}.

In $\bar\g$ of Lemma~\ref{l:short-path} divide the variation
by $(N/\nu)^2$, with $\nu$ taken along the reference label
of the particular graph. The wave equation has bounded
lower order coefficients with their required derivatives
in the transported charts. In fact the change of scale
uses only positive derivatives of $\log(N/\nu)$, besides
the scaled connection and curvature. Depth along the
reference label has unit lapse. For the backwards energy
$E(v)$ on the part of depth level $v$ below the graph,
\[
          E(v)\le C E_{\rm graph}
                   + C\int_v^{v_{\max}} E(w)\,\dd w ,
                    \qquad v_{\max}\le C_{R_0} s .
\]
Use a positive tensor norm by reversing the time sign in
the normalized frame, include the undifferentiated field
and integrate the wave identity against the time derivative.
Commuting covariant derivatives costs only bounded connection
and curvature coefficients with their derivatives. The
uniform spacelike margin bounds the graph flux by the
energy of its Cauchy data. This energy is controlled by
the sum of the localized norms with a polynomial cost in
the number of balls by the triangle inequality. We obtain
the bound $e^{Cs}$ on the initial slice, also after summing
the waves since there are at most $e^s$ groups.

Pass to the constraint coordinates there, including the
trace correction of Section~\ref{s:lift} if needed.
Restoring the prescribed time and frame changes the
readings by a change of observation. The clock variation
satisfies $\Box_\g\dot t=-(\dot\Box_\g)t$. In the preceding
units the source after multiplication by $(N/\nu)^2$
uses one derivative of the rescaled metric variation,
bounded coefficients and a factor at most $e^{Cs}$
from $\nu^{\pm1}$. Use the forward wave estimate for the
metric variation and then the clock on the past of each
observation, now in its own units. The local energy
argument on short intervals in
Section~\ref{s:finite-comparison} applies to both waves
with bounded coefficients after scaling. Integrate also
the linearized normal transport and Fermi equations.
The homogeneous coefficients are bounded and the sources
involve at most two derivatives of the clock and one of
the metric variation, allowing the same factors. This
bounds the changes at the observations by $e^{Cs}$.

Undo the changes of graph, lapse and rotation at first
order by the parameters of Lemma~\ref{l:retime}.
Reparametrizing the slice has no effect on a radial reading
apart from a change of the starting point, undone by the
translation in $z_j$. This gives $Z$, and the returned
data give $L_1$. Uniqueness for the linearized evolution
with prescribed gauge proves \eqref{e:late-columns}.

All orders here can be fixed in succession. First reserve
the derivatives required for Lemma~\ref{l:retime} and for two
differentiations of the readings. Choose $b$ above the forward
order, including the fixed losses on the regular region.
Take the order $a$ for localization larger than $b+30$ and
the orders of the auxiliary parameters by at least thirty,
allowing for wave and transport derivatives and traces.
Require the enlarged finite region through more than $2a+20$
derivatives and take the initial order large enough for all
these bounds and the constraint chart at $b,b+1$ and the
initial order. Neither the number of groups nor the limiting
matrix enters this choice.
\end{proof}

\subsection{Testing the gaps along a beam}\label{s:beam-gaps}

The positions obtained by prescribing a field of velocities
in Section~\ref{s:congruence} need not occur in the sampling
of Section~\ref{s:sampling}. We include them in the test on
groups. This will give an estimate for \emph{launches} even
when the chosen beam has zero volume, or has first been
selected after a long finite history.

Use any of the constructions of Section~\ref{s:congruence}.
In a restart with a new constant bound $H_0'$ take
$H_0'\le(\log L_*)^3$, as we may by restarting sufficiently
late. Write $S$ for depth $\cx$ and $L'$ for the variable
$L$ of \eqref{e:beam-scales}. At any time in this step
\begin{equation}\label{e:beam-delay-power}
            c L'\le S\le C L'(1+\log L')^{10}.
\end{equation}
Indeed each step adds at least $c bL'$ in depth and costs
at most $C L'(1+\log L')^3$. The number of steps is
$O((1+\log L')^7)$. Increasing $H_0$ and the initial
regularity if needed, reserve the fixed orders of
Proposition~\ref{p:groups} in \eqref{e:beam-energy}.

On the normal at the limiting position remove a depth interval
of radius $S_*^{9/10}$ at each model centre of depth $S_*$.
For sufficiently large $S_*$ it lies strictly inside the
step by \eqref{e:beam-scales}, \eqref{e:beam-delay-power}
and the length of the wings. Call the complementary intervals
\emph{gaps}. They contain the waits and the long parts of
the wings. Test any part of a gap starting at depth in
$[s,2s]$, with $u$ the ordered Kasner parameter on this
side of the transition. Require depth length at least
$B s/\varrho(u)$, allowing an infinite gap. Round time
and choose the units as for \eqref{e:observation-grid}.

We verify the estimates for groups of these additional
positions. At depth $S$ the logarithms of the time units
and of one plus the original time have size at most
$C(1+\log S)^9$ by the positive velocity rule and the
number of steps. Along a gap, allowing for rounding the
start down by one, the model bracket from the wings is
at most $\exp(-S^{.85})$ for large $S$. To see this,
the normalized phase distance from a centre of depth
$S_*$ is at least $c S_*^{.9}/(1+\log S_*)^3$, and
$S$ and $S_*$ differ by at most a logarithmic factor
within the step. The same bound with a reduced exponent
holds on each wait for the deviation from its Kasner end,
by the comparison in value in Section~\ref{s:congruence}.
All these comparisons hold on the enlarged final cube,
including the oscillation of the phase. Positive optical
derivatives are exponentially small in $L'$ by
\eqref{e:beam-entry} and \eqref{e:beam-energy}. Summing
the errors along the gap, the constant matrices on
successive pieces in the original frame and common unit
agree to within $e^{-s^{.8}}$. This follows by comparing
both at the seam, first in relative units of $h$ and then
using the summable relative changes to compare $h$.
The ratio satisfies $V(u)\le C(1+\log s)^3$. We have
all the hypotheses for the net and the finite comparison
of Section~\ref{s:retiming}.

The required polynomial balls are embedded by the radial
argument of Section~\ref{s:beam-fixed}. They and their
backward margins fit inside the preceding cubes since
a polynomial optical length costs only a polynomial times
$e^{-4dL'}$ in the original coordinates. For a horizontal
patch at the observation, take the nested cutoff graphs
of that section ending at the specified time. Choose the
cutoffs on successively smaller cubes inside the available
enlargements about the fixed label. The transition region
of each cutoff has width comparable to the final radius
$r_+$ of its step. Its optical slope and its positive
derivatives in the local units are small by the same
margin and the radial bounds. There is a uniform spacelike
margin, including for the last, possibly partial step.
The graph is at or below the observation time. On its
past the shorter radial charts and estimates in
Section~\ref{s:finite-comparison} apply, with $O(S)$ short
intervals by the comparison with $h$. The same holds for
the rescaled metric in the backward energy estimate.
The group construction needs no path to the regular collar.
This proves Proposition~\ref{p:groups} for groups from
either construction, even with different constructions
at the separate positions.
\section{How many positions can have a long wait?}\label{s:delays}

We prove Theorem~\ref{t:delay} together with an estimate
that can be used for many different data at once. For
fixed $R_0$ and $B$ let $F_{s,m}$ be the set of data in
the neighbourhood admitting $m$ groups as in
Section~\ref{s:groups} on one of the common slices
\eqref{e:observation-grid}. Every position used is required
to have a run as in $\mathcal E_s(B)$ or a gap as in
Section~\ref{s:beam-gaps} of the required length.
For $A,B$ sufficiently large, depending on $R_0$, we have
for $1\le m\le e^s$ and all sufficiently large $s$,
\begin{equation}\label{e:prob-groups}
 \sup_{w\in\mathcal H_b}
 \Pr\big\{\dist_b(w+G,F_{s,m})<2e^{-As}\big\}\le e^{-sm}.
\end{equation}
The orders $b,q$ do not depend on $R_0$.

\subsection{A common set of variations for nearby data}
\label{s:group-probability}

Use the same argument for the single position test and
set $m=1$ in that case. Write $a$ for the number of
parameters in \eqref{e:late-columns} and $b'$ for the
number of position coordinates, so
\[
        (a,b')=(4,3)\quad\text{or}\quad(54m,48m).
\]
Write $G$ in law as $\sqrt{1-\rho^2}\,G_1+\rho G_2$ for
independent copies, with $\rho=e^{-B_1s}$. Choose $B_1$
large compared with the exponents in Proposition~\ref{p:groups}.
Condition on $G_1$ and restrict $\|G_2\|_q\le e^s$, losing
at most $C\exp(-c e^{2s})$. Fix the time and unit indices
of \eqref{e:observation-grid} and the indices of the matrices
$K_*$, and assign each position to a cube of side $\rho$
in the torus. There are at most $e^{C_{B_1}s m}$ assignments.

For one assignment let $E$ be the event for $G_2$ with
the norm restriction and distance less than $2\delta$,
$\delta=e^{-As}$, to the data with this assignment.
Such neighbourhoods are measurable even without a measurability
assumption on the candidate sets. Take $A>B_1+1$. If
$E$ is nonempty, use any one witnessing datum and its
positions as reference for Proposition~\ref{p:groups}.
All witnesses are within $C\rho e^s$ in the $b$ norm,
and their positions in the fixed observation coordinates
are within $e^{Cs}\rho$ of the reference positions by the
last slice estimate. On the required balls the frames and
relative lapses are close in these coordinates, with common
margins in the enlarged regions.

Truncate $L_1$ in \eqref{e:late-columns} at frequency
$e^{C_1s}$ in the ambient space and project back to the kernel.
The error in $\mathcal H_b$ is at most $C e^{Cs-C_1s}$
by the extra derivative. Take $C_1$ so large that with
this $\widetilde L_1$ the right side of \eqref{e:late-columns}
need only increase to $\delta_*|c|/4$.
The map $\rho^{-1}\widetilde L_1$ is the image under the
series for $G_2$ of a map $\Lambda$ to finitely many standard
Gaussian coordinates, with $\|\Lambda\|\le e^{C_2s}$. Indeed
the change to order $q$ and the reciprocal weights of
\eqref{e:law-weight} cost only fixed powers of the cutoff.
Take $c$ uniformly in the ball of radius $e^{-B_2s}$ in
$P_m$, with $B_2>C_2+B_1+1$ sufficiently large. These
choices precede the final choice of $A$ and then of $L,B$.

Fix the standard Gaussian coordinates for the moment.
Test membership in $E$ after translating them by $\Lambda c$.
For each hit take a witnessing datum $v_c$ and use at its
positions the changes $Zc$ of the clock, frame and origin.
They have size below $e^{-s}$. Lemma~\ref{l:retime} gives
trial positions $x_c$ producing readings satisfying
\eqref{e:finite-gap}. Subtract the translation included in
$Zc$ from the trial position to represent the centre given
by that lemma. We have
\[
 \begin{aligned}
 |x_c|&\le e^{Cs}(\rho+e^{-B_2s}),\\
 \|v_c-v_{c'}-\widetilde L_1(c-c')\|_b&\le4\delta
                           \qquad\text{for two hits}.
 \end{aligned}
\]
The costs of the square sums and the polynomial displacement
bound have been included. By the second derivative estimate
and the column norms, the derivative in \eqref{e:late-columns}
with the truncated data map stays within $\delta_*/2$ of
the insertion on the segment between hits. Here the bound
on $\widetilde L_1$ uses order $b$ and is independent of
the cutoff. Thus
\[
 \|\mathfrak B(v_c,Zc,x_c)-\mathfrak B(v_{c'},Zc',x_{c'})
          -(\mathcal P_j(c_j-c'_j))_j\|
       \le \tfrac12\delta_*|c-c'|+e^{Cs}(|x_c-x_{c'}|+\delta).
\]
Apply \eqref{e:finite-gap} and sum squares to conclude that
\[
       |c-c'|\le e^{Cs}(|x_c-x_{c'}|+\delta+e^{-c_0Ls}).
\]
Take $A$ sufficiently large and then $c_0L>A$. Cover the
unit ball of trial positions by at most $(3/\delta)^{b'}$
balls of radius $\delta$. Over each such ball the hits
have diameter at most $e^{Cs}\delta$. Their total fraction
of the parameter ball is at most
$e^{C_3 sm}\delta^{a-b'}$. Only existence of the positions
was needed.

For each translation the Gaussian probability of a hit is
at least $e^{-1}\Pr(E)^2$. Indeed the square integral of
the density of the original law relative to the translated
law is $\exp(|\Lambda c|^2)\le e$ by the finite dimensional
Gaussian formula. Use Cauchy--Schwarz and integrate in $c$.
The exponents in the resulting bound
$e^{C_4sm}\delta^{(a-b')/2}$ apart from $A$ were fixed
independently of $A,L,B$. Since $a-b'\ge m$, summing over
assignments and restoring the Gaussian tail proves both
\eqref{e:prob-groups} and \eqref{e:delay-bound}.

\subsection{Counting on a finite sequence of slices}
\label{s:count-positions}

Let $\mathcal W_s$ consist of the positions witnessing membership
in $\mathcal E_s(B)$ together with the positions passing the
gap test of Section~\ref{s:beam-gaps}. Include all choices of
records, in particular all the initial velocity fields at once.
Write $\mathcal W_{s,U}$ for the positions with a witnessing
ratio $u\le U$ at the start of the run.

\begin{proposition}\label{p:finite-count}
Take $m_s=\lfloor e^s\rfloor$. For any datum outside
$F_{s,m_s}$ we have the outer volume bound
\begin{equation}\label{e:wait-volume}
                     m_d^*(\mathcal W_s)\le e^{-s}.
\end{equation}
For any $U\ge20$ and $\epsilon>0$, taking $R_0$ sufficiently
large in terms of $U,\epsilon$, the sets
$\mathcal W_{s,U},\mathcal W_s$ admit ball covers in
initial coordinates with
\begin{equation}\label{e:wait-covers}
          \sum r_j^\epsilon\le e^{-s},\qquad
          \sum r_j^{1+\epsilon}\le e^{-s}
\end{equation}
respectively, for all sufficiently large $s$. Each cover
can use a single radius $e^{-c s}$ with fixed $c>0$.
\end{proposition}

\begin{proof}
Work with one choice of $t_0,\nu_0$ and all positions
with this choice. On slice $i$ of \eqref{e:observation-grid}
take a maximal disjoint collection of $d$ balls about them
and denote its size by $P_i$. On the first slice
$P_0\le e^{5s}$ since each ball has initial volume at
least $e^{-4s-o(s)}$. Indeed the depth is at most $2s+O(1)$,
$\log N=\cx_0-\cx$, and the normalized optical volume
form is $\nu_0^3/N^2$ times the initial volume form.
Here and below the variation of $\log N$ over the
polynomial balls is small. The same argument with a larger
depth bound gives finiteness on every slice.

The $3d$ balls cover the positions. Assign each chosen
centre at $i+1$ to one such parent at $i$. The children
of a given parent lie within $D$ of any one of them at
$i+1$. In fact the paths of labels to the parent, held
fixed for $l_0$ units, grow in length by at most $e^{2l_0}$
since $\|\cG(k)\|<2$. They stay in the enlarged regions
by continuation. The number of children is bounded by
a constant depending on $l_0$ by volume comparison.
Choose sixteen from each parent with at least that many.
A fixed positive fraction of these groups can be retained
with disjoint $10D$ balls, by the same comparison on
a fixed enlargement, since their representative $d$ balls
are disjoint. Consequently
\[
       P_{i+1}\le16P_i+C_{l_0}m_s,\qquad
                    P_{n_s}\le e^{6s}
\]
for large $s$, by the choice of $l_0$. This counts a set
of positions on \emph{one} wait interval. We do not need
a uniform time after which a terminal approximation holds.

On the last slice the depth at each position is at least
$s+.9R_0 s$ for large $s$, since $h/\nu_0$ stays within
$.01$ of one. Thus each covering ball has initial volume
at most $e^{-1.7 R_0s}$. Summing also over the $e^{o(s)}$
choices of $t_0,\nu_0$ gives \eqref{e:wait-volume}.

For $u\le U$ repeat the argument with just these witnesses.
Along the labels in the last balls we have
$\cG(k)\ge 2 c_U I$ in the common unit with $c_U>0$.
They stay in the enlarged regions backwards by optical
contraction. At $t_0$ the frame in initial coordinates
has norm at most $e^{o(s)}$, by \eqref{e:transport},
positivity of $\cG(k)$ through the preceding history
and the change to $\nu_0$. Thus the original diameter of
each last ball is at most $e^{-c_U R_0 s}$ by
\eqref{e:transport}, absorbing the polynomial radius.

For $u>U$ use two fast directions on this same interval.
In the reference axes of each last ball solve
\eqref{e:common-rotation} with $\iota=3$ from the identity
at $t_0$. As in the proof of Lemma~\ref{l:finite-separate}
the rotation stays exponentially close to the identity
with its first optical derivatives. In \eqref{e:transverse}
we have $R_a=0$ and the symmetric part of $P$ is at least
$.8 I$. Thus the first two rotated rows at the final time
have norm at most $e^{-.75 R_0 s}$ in original coordinates,
and the third at most $e^{o(s)}$. Use the ordered box
\eqref{e:ordered-box} with radius $10d$, covering the
$3d$ ball since the flows in the radial chart are close
to translations. First flowing along $X_3$ gives a curve
of length $e^{o(s)}$. The last two flows stay within
$e^{-.7 R_0 s}$ of it. Hence $e^{.6 R_0 s+o(s)}$ ordinary
balls of radius $e^{-.6R_0s}$ suffice for each covering
ball in this case. With $R_0$ sufficiently large we obtain
\eqref{e:wait-covers}, using the larger of the two radii
and covering the curve at that radius for the unrestricted
estimate.
\end{proof}
\section{All perturbations of higher order}\label{s:translations}

We now leave the directions of the perturbation entirely free.
The centre will be typical in one Sobolev space, and the
displacement can be any element of a higher Sobolev space.
Here $\mathcal H_j$ always denotes the kernel of the constraint
differential at the seed, at order $H^j\times H^{j-1}$, with
the same choice concerning mean curvature throughout. We write
$\mathcal T_U(v)$ for the terminal positions with limiting
ratio $u\le U$. We include both constructions of positions,
as in Section~\ref{s:count-positions}. Let $\dim_P$ denote packing dimension.

\begin{theorem}\label{t:translations}
Take $q$ sufficiently large and finite. Given $0<\epsilon<1$
and $U<\infty$, there is a finite $q'>q$ with the following
property. There is a dense $G_\delta$ of centres $v$ in
$\mathcal H_q$ such that, simultaneously for every
$h\in\mathcal H_{q'}$ with $v+h$ in the coordinate ball,
\begin{equation}\label{e:all-higher}
          \dim_H\mathcal T(v+h)\le 1+\epsilon,\qquad
          \dim_H\mathcal T_U(v+h)\le\epsilon .
\end{equation}
For every smooth $h$ the first bound improves to zero.
There is a full support Gaussian law on $\mathcal H_q$
for which all these conclusions hold with packing dimension
almost surely, also after any translation of the law.
The same centres may be used for all $\epsilon,U$, with
$q'$ allowed to vary.
\end{theorem}

In particular these affine spaces are dense and the result
includes every size of displacement which keeps the new datum
in the ball. The statements apply also when the difference of
the two pairs of geometric tensors itself belongs to
$H^{q'}\times H^{q'-1}$, since the inverse chart is a fixed
bounded projection of the difference, at every such order.
For the Gaussian law used here a typical centre has no
additional positive Sobolev order.

\subsection{Uniform bounds on delays}

The dimension estimates come with a bound on waiting
times before the possible last passage. Fix $R_0$ for
Proposition~\ref{p:finite-count}, using $2U+20$ there
in place of $U$. Choose $A,B$ by \eqref{e:prob-groups}.
Use positive integer $s$ and abbreviate $F_{s,m_s}$ to $F_s$.
For a bounded set $K$ of shifts, let $N_b(K,r)$ be
its covering number at radius $r$ in the lower norm.
Suppose
\begin{equation}\label{e:shift-entropy}
             \log N_b(K,e^{-As}/4)=o(s e^s).
\end{equation}
Then for $G$ of \eqref{e:law-weight}, almost surely
for each fixed translate $w$, we have
\begin{equation}\label{e:all-shifts}
             \dist_b(w+G+K,F_s)>e^{-As}
                         \qquad\text{for all large integers }s .
\end{equation}
Indeed use \eqref{e:prob-groups} at the net points and
sum over $s$. The estimate holds also with any fixed
multiple of the radius if $A$ is taken with slack.
It applies to a bounded ball of order $q'$ as soon as
\begin{equation}\label{e:order-cost}
                              3A/(q'-b)<1 .
\end{equation}
Truncate at frequency $C_K e^{As/(q'-b)}$, use the ordinary
volume bound for a finite dimensional ball and take
representatives in the original set. The logarithmic cost
is at most $C_K(1+s)\exp(3As/(q'-b))$. One may add any compact
set of finite upper box dimension to the shifts.

In particular for each such ball of shifts, uniformly
over the shifted data, the volume of positions with a
wait as in Theorem~\ref{t:delay} at any dyadic scale
$s\ge s_0$ is at most $2e^{-s_0}$ for all sufficiently
large dyadic $s_0$. The positions with such waits at
infinitely many scales have Hausdorff dimension at most
$1+\epsilon$, and at most $\epsilon$ if one requires
$u\le2U+20$ on the tested waits. These assertions follow
by summing \eqref{e:wait-volume} and \eqref{e:wait-covers}.
The positions discarded can vary with the shift.

\begin{proof}[Proof of Theorem~\ref{t:translations}]
At a terminal position a run of waits starts in every
sufficiently late band $[s,2s]$. Indeed each step increases
depth by less than a tenth of its starting value by
\eqref{e:time-compare}, and a run may be any suffix.
A terminal position of a beam has a gap containing all
sufficiently large depths and passes the same test.
The ratios converge. Thus the terminal positions of a
shifted datum are a countable union of sets covered for
\emph{every} sufficiently large integer $s$ by the second
cover in \eqref{e:wait-covers}. For $\mathcal T_U$ use the
first cover. As the radii decrease by a fixed factor each
time, the sets have upper box dimensions at most the
indicated exponents. By countable stability of packing
dimension this proves the probability assertion.

For category, for each $K$ the conditions
$\dist_b(v+K,F_s)>e^{-As}$ are open in $v$. Their union
over dyadic $s$ beyond any given scale is dense by
\eqref{e:all-shifts} and full support. On the resulting
residual set the covers at infinitely many scales already
give the desired Hausdorff dimension bounds. Take countably
many integer balls and a sequence $\epsilon\downarrow0$,
$U\uparrow\infty$ in both assertions. Smooth displacements
belong to all the higher orders and every terminal ratio
is finite.
\end{proof}

For completeness the projection in \eqref{e:law-weight} retains
the stated exact regularity. Let $P_*$ here denote the seed
kernel projection and let $\Pi_N$ retain frequencies
$N/2\le |n|\le 3N$. Then
\[
                  \|\Pi_N P_*\Pi_N\|_{\rm HS}^2\ge c N^3
\]
in the order $q$ norm. Indeed take infinitesimal spatial
diffeomorphisms of the seed with generator $Y$ supported in
frequency on $N\le|n|\le2N$. The corresponding pair
$(\lie_Y\gamma,\lie_Y K_{\rm g})$ is in the kernel, including
for the constant trace. Its norm is comparable to
$\|Y\|_{H^{q+1}}$ for large $N$. The symmetric gradient has
injective symbol, giving the lower bound by the elliptic
estimate with lower order term absorbed on this band.
The part outside $\Pi_N$ costs $O(N^{-1})$ times that norm
by smoothness of the seed and Fourier convolution. Thus on
the projected space of dimension at least $cN^3$ the displayed
operator is within $O(N^{-1})$ of the identity. It follows
that the covariance trace on this band is at least
$c/\log^2 N$. At any positive additional order the traces
of the finite projections are unbounded. For a Gaussian
vector with covariance $C$ the expectation of the exponential
of minus its squared norm is at most
$\det(I+2C)^{-1/2}\le(1+2\tr C)^{-1/2}$, also with a shift.
Apply this to increasing cutoffs and then take a countable
sequence of additional orders. This verifies the regularity
claim.

\subsection{Combining the two kinds of perturbation}

The same perturbation may have a component of the original
order in the spaces of Theorem~\ref{t:subspaces} and an
arbitrary component of higher order in the original coordinates.
In detail, for the same splitting and $K$ as there, a residual
set of orthogonal $U_0$ works simultaneously for
\begin{equation}\label{e:combined}
             v+U_0 z+h,\qquad z\in V_i^\perp+K,\quad
                      h\in\mathcal H_{q'} .
\end{equation}
The bounds \eqref{e:all-higher} hold for the terminal positions
of these data, with dimension zero for smooth $h$. For
$z\ne0$ one may prescribe countably many centres $v$ or
countably many compact sets of centres of finite upper box
dimension. Including $z=0$, the assertions hold for a residual
set of centres and almost surely for the law
\eqref{e:law-weight} and each translate.

Here is a direct proof. Fix a higher order ball $K'$ as
above. Use the weakly compact set $B$ of the proof of
Theorem~\ref{t:subspaces}, and write $J$ also for the
inclusion to order $b$. For a compact set $A_0$ of centres
of finite upper box dimension and $\delta_0>0$ require
\begin{equation}\label{e:uniform-combined}
 \dist_b(v+U_0z+K', F_s)>e^{-As}\quad
    (v\in A_0,\ z\in B,\ \|J U_0 z\|\ge\delta_0).
\end{equation}
This is open in $U_0$ by weak compactness and norm
continuity of $J U_0$. We show density of the union for
$s$ beyond any scale.

Choose the finite dimensional $P_0$ of the proof of
Theorem~\ref{t:subspaces}. One can prescribe $U_0$ there
arbitrarily close to the given map so that
\eqref{e:uniform-combined} holds with twice the separation
for all sufficiently large $s$, on replacing $z$ by its
projection to $P_0$ and $\delta_0$ by $\delta_0/2$.
Indeed take independent copies $G_j$ of $G$ as the
images of a basis before orthonormalizing. On a coefficient
annulus $1/M\le|c|\le M$ the probability estimate
\eqref{e:prob-groups} applies to $\sum c_j G_j$ uniformly,
since it has law $|c|G$ and the fixed factors are absorbed
in the proof with slack. Restrict the norms of the copies
to be bounded by $M$ for taking nets. The annulus and
$A_0$ add only $O_M(s)$ to the logarithmic cost of
\eqref{e:shift-entropy}. Sum in $s$, let $M$ run through
the integers and use full support. The projected vectors
with the stated lower cutoff have coefficients in such
an annulus also after orthonormalizing. Now fix one
sufficiently large $s$ and use \eqref{e:tail-extension}
with error below $\min(\delta_0/2,e^{-As}/2)$ to complete
$U_0$. This proves the density.

To include $z=0$ for a residual set of centres require
\eqref{e:uniform-combined} for a single variable centre,
without the lower cutoff. This is open on the product
of the two spaces. For density fix a finite restriction
of the orthogonal map, choose the centre using
\eqref{e:all-shifts} with the image of a finite disk added
to $K'$, then extend on the tail as above. The residual
condition on the product gives residual sections in the
centre for a residual set of maps. Indeed for each open
dense requirement intersect with each basic open set of
centres and project to the maps, giving countably many
open dense conditions.

Finally for each $j$ require that at some dyadic $s\ge j$
the probability of
\[
       \dist_b(w+G+U_0 B+K',F_s)< 2e^{-As}
\]
be below $2^{-j}$ uniformly in $w$, with some slack in
the radius. This requirement is open by norm continuity
of $J U_0$. It is dense by the same finite disk and
tail argument since the probability bound proving
\eqref{e:all-shifts} is uniform in translation. Summability
in $j$ gives almost sure avoidance at arbitrarily large
scales for each translate. Use countably many choices as
in Theorem~\ref{t:subspaces} and apply the Hausdorff covers
of Proposition~\ref{p:finite-count} on the resulting
subsequences. This proves \eqref{e:combined}.

\subsection{Perturbations with gaps in the spectrum}

There is a different way to permit perturbations of exactly
the original order. It imposes a condition only along a
subsequence of scales, which may be chosen after seeing the
centre. We state it for ordinary Fourier series in the fixed
torus coordinates.

Write $\pi_I$ for the projection to any finite set $I$ of
real Fourier modes of the two tensors, $P_*$ for the seed
kernel projection, and $b$ for the lower order used in
\eqref{e:prob-groups}. Put
\[
        e_m(f)=\inf_{\# I\le m}\|f-\pi_I f\|_{H^b\times H^{b-1}} .
\]
Consider the following condition on $f$ of order $q$,
\begin{equation}\label{e:sparse}
     \text{for every }p>0,\qquad
                      \liminf_{m\to\infty}m^p e_m(f)=0 .
\end{equation}

\begin{theorem}\label{t:gaps}
For almost every centre $v$ under \eqref{e:law-weight} and
each translate of that law, simultaneously for \emph{all}
$f$ satisfying \eqref{e:sparse},
\[
                 \dim_H\mathcal T(v+P_*f)\le0
\]
whenever the datum lies in the coordinate ball. In particular
this permits every displacement in $\mathcal H_q$ satisfying
\eqref{e:sparse} itself, a dense $G_\delta$ there.
\end{theorem}

For instance a displacement may have arbitrary coefficients
of finite order $q$ outside annuli $N_i<|n|<N_i^{p_i}$ on
which they vanish, with $N_i,p_i\to\infty$. Truncation at
$N_i$ uses $O(N_i^3)$ modes and costs $O(N_i^{-(q-b)p_i})$.
One may add any smooth displacement, since its truncation
error decreases faster than any power. To see the category
assertion in the kernel, each $e_m$ is continuous, and the
countable open conditions obtained by requiring $m^p e_m<1/j$
for some $m>j$ contain all smooth members. These are dense
by the kernel projection. By compact inclusion even the
members of no higher Sobolev order form a residual subset.

\begin{proof}
Fix a norm bound for $f$ and $R_0,A,B$ as before. At
dyadic $s$ allow all $f$ for which
\begin{equation}\label{e:one-gap}
                 e_{\lfloor e^{s/2}\rfloor}(f)<e^{-2As}.
\end{equation}
The shifts $P_*f$ at this scale admit a net in order $b$
of mesh $e^{-As}/4$ with logarithmic cardinality at most
$C s e^{s/2}$. Indeed first take a sparse approximation
and discard frequencies above $e^{3As/(q-b)}$ by the norm
bound. Each retained mode costs $O(s)$ bits to specify
its index and coefficient, taking mesh $e^{-2As}$ in
order $q$ coordinates and $A$ large. Use boundedness of
$P_*$ at order $b$. The summable probability estimate of
\eqref{e:all-shifts} therefore holds also for these
scale dependent shifts.

For any $f$ satisfying \eqref{e:sparse}, take $p>8A$
there. Choosing the first dyadic $s$ above $2\log(m+1)$
gives arbitrarily large scales satisfying \eqref{e:one-gap}.
Thus the same terminal positions of the perturbed datum
have the covers of \eqref{e:wait-covers} along a subsequence,
once we restrict to positions with a last passage below a
fixed depth. Intersect the probability one sets for integer
norm bounds, $\epsilon\downarrow0$ and $U\uparrow\infty$,
then take the countable union in the depth bound and in
the bound for the limiting ratio. This proves the assertion.
\end{proof}
\section{The number of eras in an observation}\label{s:clocks}

The occurrence of a last passage and the time to the next
one are different tests on the data. Theorem~\ref{t:delay}
gives a time estimate for the particular full support law
\eqref{e:law-weight}. We first relate depth to two quantities
that can be measured on the geodesic, the remaining affine
length and the size of the Weyl tensor.

\subsection{Affine length}

Use the original time and lapse. On a geodesic of
Section~\ref{s:geodesic} write $\ell(t)$ for the remaining
affine length and use the depth $\cx(t)$ at its limiting
label. Choose fixed units for taking logarithms. For every
record, including one with a last passage, we have
\begin{equation}\label{e:affine-depth}
 \begin{gathered}
       \ell(t)\asymp\frac{N}{h E}(t,x(t)),\qquad
       \log|\II(t,x(t))|=4\cx(t)+o(\cx(t)),\\
  \frac23\le\liminf_{t\to\infty}
     \frac{\log(1/\ell(t))}{\cx(t)}
       \le\limsup_{t\to\infty}
     \frac{\log(1/\ell(t))}{\cx(t)}\le2 .
 \end{gathered}
\end{equation}
For timelike geodesics the lower bound can be replaced by one.
For normals the same conclusions hold with $E=1$ and
$\ell$ the remaining proper time.

Indeed, set $\dd v=h(t,x(t))\,\dd t$. Its integral from
the initial slice differs from $\cx-\cx_0$ by a bounded
amount by summation of \eqref{e:physical-window}. The same
summability applies to $A\cdot v_{\rm geo}$ in
\eqref{e:affine}, where $v_{\rm geo}$ is the three-velocity.
Thus $\log N=-\cx+O(1)$. The limiting inequalities for
$-\dd\log(N/E)/\dd v$ are $2/3$ and $2$ up to integrable
errors, by $-h\le k_{\min}\le k_{\max}\le h/3$ on the model.
A timelike tangent has energy bounded below. Across any
part of a step the ratio of the two values of $h$ lies between
$1/4$ and four by \eqref{e:pulse}. Each full step takes
many units of $v$. Consequently for $v'\ge v$ at late times,
\[
        h(v)/h(v')\le C e^{(v'-v)/4},\qquad
                         |\log h|=o(\cx)
\]
by \eqref{e:increments}. The reverse ratio obeys the same
bound. Integrating $(N/(hE))\,\dd v$ to infinity for the
upper estimate and over one unit for the lower gives the
comparison in \eqref{e:affine-depth}. Finally the current
time unit is comparable with $h/h_K$ and
$\log V=O(\log\cx)$. Lemma~\ref{l:read} gives the asserted
curvature estimate after changing back to the original lapse.

\subsection{Counting complete eras}

Let $n$ count the endings already observed and let $J$
count all passages up to the event in question. We use
the same letters on normal paths.

\begin{theorem}\label{t:clock}
For almost every datum under \eqref{e:law-weight} and each
translate, restricted to the neighbourhood, the following
holds for almost every label in $G$ and every associated
geodesic. For $\beta>0$ put
$L_\beta(Z)=\log Z\,(\log\log Z)^{1+\beta}$. For all sufficiently
late times, with $Z=\log\cx$,
\begin{equation}\label{e:clock-count}
 \frac{Z}{C_\beta L_\beta(Z)\log Z}\le n\le C_\beta Z,
 \qquad
 \frac{(1-o(1))Z}{\log Z}\le J\le C_\beta Z L_\beta(Z).
\end{equation}
The same estimates hold with $Z=\log|\log\ell|$,
$\log\log|\II|$ or $\log t$. In particular
\begin{equation}\label{e:double-log}
    \lim_{\ell\to0}\frac{\log n}{\log\log|\log\ell|}
   =\lim_{\ell\to0}\frac{\log J}{\log\log|\log\ell|}=1 .
\end{equation}
At \emph{every} selected label with bounded digits the two
counts are comparable with $Z$, allowing dependence on the
digit bound. On the normal paths use $\cx,\II,t$.
\end{theorem}

\begin{proof}
By summing \eqref{e:delay-bound} over dyadic $s$, almost
surely there is a dyadic $s_0\ge 2\cx_0$ such that
\begin{equation}\label{e:guard}
       \dist_b(w+G,\mathcal E_s(B))\ge e^{-As}
            \qquad(s\ge s_0,\ s\ \text{dyadic}).
\end{equation}
This excludes any infinite run of waits. Each step has
depth increment less than a tenth of its starting depth by
\eqref{e:time-compare}, so such a run would enter one of
the tested bands. In particular all selected labels oscillate.

Suppose more generally that the data avoid $\mathcal E_s(B)$
for dyadic $s_0\le s\le Y$, where $Y\ge s_0$ can be
infinite. From the beginning of one run of waits up to the
end of the following transition, the factor of increase of
$\cx+s_0$ is at most
\begin{equation}\label{e:wait-factor}
                 C(1+1/\varrho(u)) .
\end{equation}
Use the estimate up to depth $Y$, truncating the last
interval. For a run starting at or above $s_0$ take the
dyadic band containing its start. For an earlier start
take the first wait entry at or above $s_0$, if there is
one before the cut. This entry is below $2s_0$, and all
ratios throughout the waits differ by exponentially small
amounts compared with the inverse polynomial margins.
The transition itself costs a bounded factor, also when
there were no intervening waits. This proves
\eqref{e:wait-factor} with no assumption on what happens
after the cut.

Write $y=[a_1,a_2,\ldots]$ for the angle, including the
unused digits in case of a last passage. The limiting
angle is irrational also in that case by the argument
following \eqref{e:tube}. In era $i$ the reciprocal in
\eqref{e:wait-factor} is at most $C(2+a_i+a_{i+1})$.
Indeed the exact incident ratio is an integer from one
to $a_i$ plus the reciprocal of the next complete quotient.
Apply Proposition~\ref{p:angle} for the errors. Each completed era uses
$a_i$ such intervals. An unfinished era uses at most its
number of passages so far plus one, and at most $a_i$.
In particular, for $\cx\le Y$,
\begin{equation}\label{e:clock-sum}
 \begin{aligned}
       \log(\cx/s_0)&\le\sum_{i=1}^{n+2}a_i(\log a_i+C),\\
       \log(\cx/s_0)&\le(J+1)
                  \log\!\left(C\max_{i\le n+2}a_i\right).
 \end{aligned}
\end{equation}
We used $a\log(1+b/a)\le b$. A cut after the last passage of
an era but before its ending uses just the interval for that
last passage. This accounts for the leading coefficient one in
the first estimate.

We give two consequences of the tail of the digit distribution.
Under the stationary measure $\gauss$ of
Section~\ref{s:resolution} we have
\begin{equation}\label{e:typical-digits}
             \sum_{i\le m}a_i=O_\beta(mL_\beta(m))
                            \quad\text{almost surely}.
\end{equation}
For a single large $m$ we have the more precise estimates
\begin{equation}\label{e:single-cut}
 \begin{aligned}
       \sum_{i\le m}a_i
          &=\frac{m}{\log2}\big(\log m+O_{\mathbb P}(1)\big),\\
       \sum_{i\le m}a_i(\log a_i+C)
          &=\frac{m}{2\log2}
                  \big((\log m)^2+O_{\mathbb P}(\log m)\big).
 \end{aligned}
\end{equation}
Here $O_{\mathbb P}(1)$ denotes boundedness in probability.
In fact the mass at $k$ is $(k^{-2}+O(k^{-3}))/\log2$ by
\eqref{e:large-digit}. For a function $f$ of one digit the
variance of its sum over $m$ digits is at most $C'm\int f^2$
by \eqref{e:rel-mix}. Truncate the digits at $K m$ for fixed
$K\ge1$, replacing larger digits by zero. The probability of
any change is $O(1/K)$. The means of the truncated sums have
the displayed leading terms with errors $O_K(m)$ and
$O_K(m\log m)$, and the variances are $O_K(m^2)$ and
$O_K(m^2\log^2 m)$. This proves \eqref{e:single-cut}.
For \eqref{e:typical-digits} use $K=L_\beta(m)$ and dyadic
$m$. The first mean is $O(m\log m)$ and the variance is
$O(Km^2)$. The bound $O(1/K)$ on the probability of exceeding
$C'mK$ is summable on these scales. Use monotonicity between
them. All these conclusions pass to any fixed absolutely
continuous law, hence to volume by Theorem~\ref{t:alternative}.

By the ergodic theorem $\sum_{i\le m}\log^2(2+a_i)=O(m)$
almost surely. This suffices for the argument of
\eqref{e:era-growth}, allowing the constant to depend on
the position. Thus $n=O(Z)$ by \eqref{e:time-compare}.
Take $Y=\infty$ in \eqref{e:clock-sum}. The largest digit
up to $n+2$ has logarithm at most $(1+o(1))\log Z$
by \eqref{e:typical-digits}. Both lower bounds now follow
from \eqref{e:clock-sum}, and $J\le\sum_{i\le n+1}a_i$
gives the last upper bound. Countably many $\beta$
decreasing to zero suffice. For bounded digits use
\eqref{e:clock-sum} and \eqref{e:era-growth} directly.

The first two changes of clock follow from
\eqref{e:affine-depth}. To relate to $t$, across the
transition of ratio $u$ the change of $\log h$ has
absolute value at most $C/u$ up to summable errors,
since the model ratio of outgoing to incoming $h$ is
$1-2/h_K$. The corresponding sum in an era is bounded by
$C\log(2+a_i)$ by the successive subtractions. Thus
$|\log h|\le C(1+n)$ from the logarithmic digit bound,
and $h$ is bounded above since its model changes are
nonpositive. Integrating $\dd\cx=h\,\dd t$ gives
$\log t=Z+O(1+n)$ at late times. For the lower bound
on $J$ either $n\le Z/\sqrt{\log Z}$ and $\log t\sim Z$,
or $J\ge n$ already suffices.
\end{proof}

\subsection{A guarantee with fixed launches}

We now allow errors in the data and in specifying where and
how an observer begins to fall. The same reference observations
work for the whole ball of errors.
For velocity errors use distance on the hemisphere of
Theorem~\ref{t:launch}. Use fixed units on the initial slice.

\begin{theorem}\label{t:protected}
For the same almost sure set of centres and every sufficiently
small $\delta$, put
\[
        Z=\log|\log\delta|,\qquad
        D= \log Z-2\log\log Z+C_\epsilon .
\]
There is a compact set of reference labels of initial volume
greater than $1-\epsilon$ such that every associated geodesic
and every reference normal there has the following property.
Change the data by at most $\delta$ in the original Sobolev
norm in $\mathcal U$ and the launch position and velocity by
at most $\delta$. Compare normals with normals and geodesics
with geodesics. At least
\begin{equation}\label{e:protected-count}
    m=\left\lfloor\frac{2\log2\, Z}{D^2}\right\rfloor
       \quad\text{complete eras, containing at least}\quad
    \left\lfloor\frac{2Z}{D+C_\epsilon'}\right\rfloor
       \quad\text{passages}
\end{equation}
are seen with identical counts in every such observation.
The corresponding harmonic times of the cuts in these eras
differ by at most $\delta^c$ for some fixed $c>0$.

One may keep a single set of reference labels for all
sufficiently small $\delta$ if the lower bounds are taken
from \eqref{e:clock-count} with fixed $\beta>0$ and suitably
chosen constants.
\end{theorem}

\begin{proof}
First consider any reference record and let
$Y=c_*|\log\delta|$ for a sufficiently small fixed $c_*$.
Follow it through the first step ending at depth at least $Y$.
Its entire stretch is less than $2Y$ by
\eqref{e:stretch} and \eqref{e:time-compare}. The perturbed
solution exists in the required interiors and satisfies
\eqref{e:prefix-compare} with error $e^{C Y}\delta$.
Here it suffices to use the comparison on the reference
charts. There is no need to choose an infinite record in the
perturbed solution.

For the geodesics the same estimate holds for the optical
displacement and the change of $w$ in the respective frames.
Indeed interpolate in the Hilbert chart and the initial
product. The variation equations of Theorem~\ref{t:launch}
now include the variation of the rows at fixed labels in
the first equation and of the connection and velocities in
the second. Both forcing terms are bounded by $e^{CY}\delta$
by the first variation estimate in
Section~\ref{s:finite-comparison}.
One may use the initial Fermi frames throughout by
\eqref{e:initial-frame}. Integrating with bounded coefficients
in units of $h_K$ times the incoming unit, over total duration
$O(Y)$, proves the bound with a larger $C$. Unit changes cost
a bounded factor per step in these units. Continuation inside
the enlarged interiors follows as in \eqref{e:launch-stretch}.
For normals only the initial position change is needed.

Consequently the normalized Weyl readings are $C^1$ close
in local time with the same form of bound by Gauss and
Codazzi. By Lemma~\ref{l:read} there is a matching of all cuts
through the end of the step. Their times differ by at most
$e^{C'Y}\delta$, using the inverse polynomial slopes at the
cuts from \eqref{e:ties} and the unit conversions. Reducing
$c_*$ gives the assertion about time.

It remains to count the reference cuts by depth $Y$.
Apply \eqref{e:single-cut} with $m+1$ in the second estimate
and $m$ in the first. Off a set of arbitrarily small fixed
volume we have
\[
 \sum_{i\le m+1}a_i(\log a_i+C)
          \le\frac{m+1}{2\log2}(\log(m+1)+K)^2,\qquad
 \sum_{i\le m}a_i\ge\frac{m}{\log2}(\log m-K)
\]
for a fixed $K$. Since
$\log m=\log Z-2\log\log Z+\log(2\log2)+o(1)$,
choosing $C_\epsilon$ sufficiently large makes the first
bound strictly less than $\log(Y/s_0)=Z+O(1)$.
By \eqref{e:clock-sum} there must be at least $m$ endings.
The second bound gives the passage count upon choosing
$C_\epsilon'$ sufficiently large. Restrict to a compact
subset, allowing the original volume loss to be small
compared with $\epsilon$. To fix the population once for all,
instead make \eqref{e:typical-digits} uniform off a set of
small volume and use \eqref{e:clock-sum} as in the proof of
Theorem~\ref{t:clock}.
\end{proof}

One can also follow the perturbed normals all the way to
the singularity if their labels are allowed to move as in
Theorem~\ref{t:fixed-population}. In this case use
$Y=|\log\delta|/(2A)$ and \eqref{e:guard}. By boundedness of
the kernel projection both solutions avoid the tested long
waits through this depth. They have the same angle on the
matched population, so the very same digit estimates prove
\eqref{e:protected-count} there. A last passage is allowed
after the protected prefix.

\subsection{The count after a simultaneous perturbation}

The estimate on groups gives a uniform version of the
count for the perturbations of Section~\ref{s:translations}.
It also permits displacements of the original order on
frequencies chosen after the centre is known. Write
\[
       \mathcal D_p(f)=\|f\|_{H^q\times H^{q-1}}
                           +\sup_{m\ge1}m^p e_m(f)
\]
with the real Fourier approximation error used in
\eqref{e:sparse}.

\begin{corollary}\label{t:shifted-clocks}
For a sufficiently large finite $p$, almost every centre
under \eqref{e:law-weight} and any given translate admits
the following simultaneous conclusions for every datum
$v+P_* f$ in the neighbourhood, where $v$ is the centre
and $\mathcal D_p(f)<\infty$.
\begin{enumerate}
\item The count \eqref{e:clock-count} holds at almost every
selected position. At bounded digits the comparison with
$Z$ holds outside a set of Hausdorff dimension at most
$1+\epsilon$.
\item Theorem~\ref{t:protected} holds about this new datum
for further arbitrary perturbations in the original norm.
The accuracy threshold and constants in \eqref{e:protected-count}
can be taken uniform on each bounded range of $\mathcal D_p$.
\end{enumerate}
This includes every displacement of a sufficiently high
fixed Sobolev order. For a residual set of centres the
conclusion \eqref{e:protected-count} holds along a sequence
of accuracies tending to zero, common to each such bounded
range.
\end{corollary}

\begin{proof}
Take $p>8A$ as in the proof of Theorem~\ref{t:gaps} for
one fixed choice of $\epsilon,U$. For bounded $\mathcal D_p$
the test \eqref{e:one-gap} holds at all sufficiently large
scales, uniformly. This gives \eqref{e:all-shifts} for
these shifts. Thus in each solution the set of positions
with long waits at infinitely many dyadic scales has
dimension at most $1+\epsilon$ by
\eqref{e:wait-covers}. Outside it the proof of
Theorem~\ref{t:clock} applies with a position dependent
$s_0$. To use Theorem~\ref{t:protected} discard the positions
with any tested wait at $s\ge s_0$, of volume at most
$2e^{-s_0}$ for a common sufficiently large dyadic $s_0$.
All the digit estimates used to select the population
are uniform by \eqref{e:volume-angle} on our fixed
neighbourhood. Truncation at frequency of order $m^{1/3}$
shows that $q'>b+3p$ suffices for the inclusion of higher
order displacements.

For category use the open conditions in the proof of
Theorem~\ref{t:translations} simultaneously for all dyadic
$s$ in $(\log S)^2\le s\le S$, with $S$ dyadic. The union
for $S$ beyond any bound is dense by the same probability
estimate and full support. At any such large $S$ take the
depth cutoff $Y=S$ in the proof of Theorem~\ref{t:protected},
so $\delta=e^{-S/c_*}$. Start at the first dyadic $s_0$
in this range. The volume loss is again at most $2e^{-s_0}$,
and $\log(Y/s_0)=Z-O(\log Z)$. This change is absorbed by
the margin of order $Z/\log Z$ in the choice of $C_\epsilon$.
Intersect over integer bounds on $\mathcal D_p$.
\end{proof}

\subsection{Longer predictions for bounded era lengths}

The estimate in Theorem~\ref{t:protected} pays for occasional
large digits in a population of nearly full volume. On
somewhat smaller sets one can keep a larger common count.
Here the observations start at actual launch points.

\begin{corollary}\label{t:beam-clock}
For the same law and displacements as in
Corollary~\ref{t:shifted-clocks}, prescribe any initial field
as in Theorem~\ref{t:congruence}. There is a fixed compact
set of launches of positive Hausdorff measure in dimension
$s'>3-\epsilon$ on which all records oscillate and
\[
                  n,\ J\ \asymp\ \log|\log\ell| .
\]
Uniformly on this set, at least $c\log|\log\delta|$ complete
eras have the same lengths and errors at most $\delta^{c'}$
in the harmonic times of their cuts for \emph{every} further
perturbation at distance at most $\delta$, including changes
of launch point and velocity. Here $c,c'>0$. For a smooth
datum and field one can obtain dimension three by taking a countable
union of such sets and allowing the constants to vary.
\end{corollary}

\begin{proof}
In the construction of Theorem~\ref{t:congruence} the
retained measure on limiting positions has mass bounded
below and an upper ball bound $C r^{s'}$, $s'>2$.
Use \eqref{e:wait-covers} with $1+\epsilon<s'$, taking
a smaller $\epsilon$ there if needed. The mass of all
positions with a tested gap at a dyadic scale $s\ge s_0$
is $O(e^{-s_0})$. The estimates are simultaneous in the
prescription of the field since we count positions from
\emph{all} the beams. In particular we may take $s_0$
large and restrict to a compact subset of positive mass
free of all these gaps. The same holds on each restart
in part 1 of Theorem~\ref{t:smooth-beam} with its own
constants. Bi-Lipschitz continuity transfers the measure
bound to launches.

More generally, outside the tested gaps the factor of
increase of $S+s_0$ with $S=\cx$ between two successive
passages satisfies \eqref{e:wait-factor} with the parameter
of the intervening Kasner state. Apply the test at the
larger of $s_0$ and the start of the gap. The two omitted
parts about the model centres cost bounded factors since
their widths are sublinear in depth. A passage and its
possible ending lie in the same omitted part by
Lemma~\ref{l:read}. Consequently \eqref{e:clock-sum}
holds with a change of $C$, assigning to each passage the
gap preceding it. The proof of \eqref{e:affine-depth}
applies by \eqref{e:beam-delay-power} and the accuracy
of the comparison on the cubes.

For bounded digits this gives the lower bound for the
counts. The upper bound follows from the fixed increase
of $\log L'$ per step in \eqref{e:beam-scales}, with
$L'$ as in Section~\ref{s:beam-gaps}. Use
Section~\ref{s:finite-comparison} and the geodesic
estimate of Theorem~\ref{t:protected} to depth
$Y=c_*|\log\delta|$. One can take the cut in a gap
between depths $Y/2$ and $Y$, since the removed intervals
are separated by at least $c S/(1+\log S)^{10}$.
The same count through $Y/2$ then gives the uniform
prediction, proving the corollary.
\end{proof}
\section{A smooth centre and a large volume of launches}
\label{s:smooth-shifts}

We now combine the two volume arguments. The first measures
the population that can avoid a succession of very long
Kasner intervals. The second moves this population to the
launch surface. For the combination we give up the exact
finite regularity of the random centre. We still allow
arbitrary errors of finite order when predicting a finite
prefix.

Use the same kernel projection and Fourier coordinates
as in \eqref{e:law-weight}. Let $p=1/\nu=100$ and let
$G_{\rm s}$ be the Gaussian obtained with weights
\begin{equation}\label{e:smooth-law}
    \exp[-g(\log(e^e+|n|))],\qquad
                    g(s)=s(\log s)^p .
\end{equation}
We consider \emph{all} displacements $f$ in the kernel
satisfying
\begin{equation}\label{e:smooth-shift}
 \|\partial^j f\|_\infty
        \le\exp\!\big(\exp(C(1+j)^\sigma)\big)
 \quad(j\ge0),\qquad C<\infty,\quad 0<\sigma<\nu ,
\end{equation}
where the constants are free. In particular one may use
any Gevrey order. The same criterion can be applied to
the difference of the geometric data, since the inverse
chart takes a fixed linear projection.

\begin{theorem}\label{t:smooth-shifts}
The law \eqref{e:smooth-law} has full support in $\mathcal H_q$
and gives smooth centres almost surely. For almost every
centre and each fixed translate the following conclusions
hold for every displacement \eqref{e:smooth-shift} keeping
the perturbed datum in the neighbourhood.
\begin{enumerate}
 \item The terminal positions, including those of all the
 beams of Section~\ref{s:congruence}, have packing dimension
 at most zero. At almost every label in $G$ both counts
 satisfy \eqref{e:double-log}. The common prefix assertion of
 Theorem~\ref{t:protected} holds with respective lower bounds
 \begin{equation}\label{e:smooth-prefix}
 \left(\frac{2\log2}{1+2p}-o(1)\right)\frac{Z}{(\log Z)^2},
 \qquad
 \left(\frac{2}{1+2p}-o(1)\right)\frac{Z}{\log Z}.
 \end{equation}
 \item For data and fields as in part 2 of
 Theorem~\ref{t:smooth-beam} there is a set of \emph{launch
 points} of positive volume with infinite oscillations,
 Gauss word frequencies and the counts \eqref{e:double-log}.
 This applies to all the indicated shifts of almost every
 untranslated centre. In part 3 of that theorem the volume
 exceeds $1-\epsilon$. In both cases
 \eqref{e:smooth-prefix} holds on a population of launches
 of the respective size for all further perturbations
 in the original Sobolev norm.
 \item For bounded era lengths the sets of launches of
 Corollary~\ref{t:beam-clock} satisfy the conclusions there
 with lower bounds $c Z/\log Z$ for the two counts and for
 the number of protected eras. Here $Z=\log|\log\ell|$
 for observations and $Z=\log|\log\delta|$ for predictions.
\end{enumerate}
There are such centres in the neighbourhood for which
part 2 applies simultaneously to a ball of displacements
at any prescribed weight \eqref{e:smooth-shift}. The
velocity may in particular be any constant, including zero
and all light directions.
\end{theorem}

\begin{proof}
Density of the projected finite sums gives full support.
We first show that the cost of making the centre smooth
can be included in the duration of a wait.

\medskip\noindent\emph{Longer waits.}
Change the test of Section~\ref{s:delays} by requiring
duration $B g(s)/\varrho(u)$ in depth and taking
$T=L g(s)/\varrho(u_*)$ in Lemmas~\ref{l:finite-separate}
and \ref{l:retime}. Keep the observation grid, the sizes
of the groups and all the geometry before the observation
unchanged. Both lemmas apply as stated with the new $T$.
Indeed the proofs only use a polynomial upper bound on $T$
and $T\ge Ls/\varrho$, retaining the factor
$e^{-c_0\varrho T}$. The required spatial radius is
unchanged. The wait estimates supplying the hypotheses
sum over the whole tail by \eqref{e:increments}, and the
gap estimates do so by \eqref{e:beam-delay-power}.

For the resulting sets $F'_{s,m}$ we have
\begin{equation}\label{e:smooth-prob}
 \sup_w\Pr\{\dist_b(w+G_{\rm s},F'_{s,m})<2e^{-Ag(s)}\}
                    \le e^{-sm},\qquad 1\le m\le e^s .
\end{equation}
In the proof of \eqref{e:prob-groups} keep $\rho=e^{-B_1s}$
and truncate at $e^{C_1s}$ as before. The inverse weights
on this space cost at most $e^{C_2 g(s)}$. Thus the ball
of translations of the Gaussian coordinates can be obtained
from a parameter ball of radius $e^{-B_2g(s)}$. Take
$\delta=e^{-A g(s)}$. The fraction of hits after accounting
for the trial positions is at most
\[
                    e^{C_3 m g(s)}\delta^{a-b'}
\]
in the notation of that proof. Here $C_3$ precedes the
choice of $A$ and then of $L,B$. The number of assignments
still costs $e^{Csm}$ and $a-b'\ge m$. This proves
\eqref{e:smooth-prob} by the same change of measure.

For fixed $C,\sigma$ truncate the displacements at
$N=e^{s/5}$. Use $j=\lfloor c(\log s)^{1/\sigma}\rfloor$
with $c$ sufficiently small in \eqref{e:smooth-shift}.
By the Fourier tail estimate in order $b$ the log error
is bounded above by
\[
         -(j-b)s/5+O(j)+\exp(C(1+j)^\sigma)<-2A g(s).
\]
The last inequality holds since $1/\sigma>p$. A net in
the retained modes thus has log cardinality
$O(g(s)e^{3s/5})$ at the required accuracy. Take
$m=\lfloor e^s\rfloor$ and sum \eqref{e:smooth-prob}.
Proposition~\ref{p:finite-count} uses only the initial
$R_0 s$ of the waits for its covers, so it applies to
this longer test. The argument of Theorem~\ref{t:translations}
now gives the packing dimension assertion by taking the
union over bounded limiting ratios. Use integer $C$ and
a sequence $\sigma\uparrow\nu$ to include all displacements.

\medskip\noindent\emph{Counting and moving to launch.}
Off a volume tending to zero with $s_0$ we may again
exclude all the tested waits at dyadic $s\ge s_0$.
In \eqref{e:wait-factor} the extra factor up to depth $Y$
is at most $C(\log Y)^p$. Thus in \eqref{e:clock-sum}
one adds $p\log Z$ to the log cost per passage, with
$Z=\log Y$. By \eqref{e:typical-digits} this preserves
the exponents in \eqref{e:double-log}. For the common
prefix choose $Y=c_*|\log\delta|$. For $m$ comparable
to $Z/(\log Z)^2$, \eqref{e:single-cut} gives the total
upper cost for $m$ eras, including one extra digit, as
\[
  \left(\frac{1+2p}{2\log2}+o_{\mathbb P}(1)\right)m(\log Z)^2 .
\]
Here replacing $\log Y$ by $\log|\log\delta|$ changes
$Z$ by a bounded amount. Taking $m$ just below the first
quantity in \eqref{e:smooth-prefix} and using the digit
sum again proves both bounds, with the same estimates
on the cuts.

For the beam construction apply this proof directly to
gaps as in Corollary~\ref{t:beam-clock}. At bounded digits
the factor in depth up to $Y$ is now $O((\log Y)^p)$
per passage. This proves part 3. With the volume version
of the construction, the parameter has an absolutely
continuous law and $n=O(\log\cx)$ by
\eqref{e:beam-typical} and \eqref{e:beam-delay-power}.
The positions with a tested gap at any dyadic scale
$s\ge s_0$ have volume at most $2e^{-s_0}$ as before.
The same bound up to a constant holds for the corresponding
launches by the bi-Lipschitz maps. Hence we can make
this loss arbitrarily small even relative to a positive
volume obtained on a late restart. The digit estimates
and the common prefix proof apply on this set. For a
fixed accuracy one may take a compact subset, making
arbitrarily small further losses. This proves part 2.

\medskip\noindent\emph{Centres in the stated class.}
Write
\[
    \|v\|_{\nu,C}=\sup_{j\ge0}
       \frac{\|\partial^j v\|_{H^q\times H^{q-1}}}{M_j(C)} .
\]
Before applying the projection, the Gaussian in
\eqref{e:smooth-law} converges almost surely in
$\|\cdot\|_{\nu,C}$ for a fixed sufficiently large $C$.
Indeed for $t\ge e$
\[
 (j+5)t-g(t)/2\le (j+5)\exp\big((2j+10)^\nu\big),
\]
by separating $t$ at the displayed exponential. Thus
the expected sum of the weighted norms of individual
modes is finite. Every ball about zero for this norm
has positive probability, by independence of a finite
sum and its small tail.

The kernel projection, and the nonlinear constraint chart
on a sufficiently small ball, preserve these derivative
bounds with an increase of $C$. To see this, conjugate
by real translations as in Section~\ref{s:generic}.
Both seeds of Section~\ref{s:seed} are real analytic.
The operators in \eqref{e:right-inverse} at the seed,
including the trace correction, depend analytically on
translation by the inverse formula. The translated
implicit solution is analytic jointly in the translation
and the Sobolev parameter by the analytic implicit function
theorem. Apply the chain rule to the translated parameter
and use the weight product estimate of
Section~\ref{s:beam-order}. Thus almost surely the centre,
when in the chart, and all the shifted data in the chart
have \eqref{e:beam-weight} with possibly different constants.
Here the ambient centre need only be in the weighted class
before projection, even if the first point in the chart
is reached after shifting. This reasoning works also for
each $\sigma>0$ in \eqref{e:smooth-shift}. It proves the
assertion about geometric differences.

More explicitly, on increasing $C$ by a fixed amount the
map from the ambient parameter through projection and
solution to the normalized tensors is continuous at zero
in these norms. The extra factors of the form
$C_1^{j+1}(j!)^2$ divided by the ratio of the new weight
to the old one tend to zero, and the finitely many low
norms are continuous. Thus the increase of $C$ can be
chosen before the size of the torus, even if the radius
of continuity depends on that size. Choose the constant
in part 3 of Theorem~\ref{t:smooth-beam} in advance large
enough for these increases and the seed on
$|\cos\xi_1|\ge\sigma/2$, where the normalized bounds are
uniform by Section~\ref{s:reserve}. We apply continuity
to differences from the seed. Its global analytic constants
at fixed $R$ need only be finite. With positive probability the centre
then lies strictly inside the required bounds. Every fixed
weight in \eqref{e:smooth-shift} embeds continuously into
the centre norm, including the fixed extra $q$ derivatives.
Hence all sufficiently small displacements in that weight
are admitted, simultaneously, as claimed.
\end{proof}

\readingpart{Comparing observers and finding spatial returns}
\contentspart{Comparison and prediction}
\section{Matching observations in different developments}
\label{s:alignment}

The extension obtained in Proposition~\ref{p:angle} gives a
change of spatial labels on the whole torus. We first use it
without making any genericity assumption. Let $G_d$ be the set
of Theorem~\ref{t:alternative} for datum $d$, and let $m_d$
denote normalized initial metric volume.

\begin{theorem}\label{t:align}
There are $C^{1,\alpha_*}$ diffeomorphisms $T_d$ of $\TT^3$,
changing only the first coordinate, with
\begin{equation}\label{e:align}
      \|T_d-\id\|_{C^{1,\alpha_*}}\le e^{-c_{\alpha_*}\cx_0},
                 \qquad y_d=y_0\circ T_d\quad\text{on }G_d .
\end{equation}
For any finite collection $d_1,\ldots,d_m$, the set
$G_*=\bigcap_i T_{d_i}(G_{d_i})$ has inverse image of
$m_{d_i}$-measure at least $1-C m e^{-cQ_0^{2\zeta}}$ for
each $i$. Positions corresponding under these maps have
identical lists of passages and endings up to the shorter
list. If the records all oscillate, the entire sequences
of era lengths agree.
\end{theorem}

\begin{proof}
On $|\cos\xi_1|>\sigma/2$ the derivative of $y_0$ in
$\xi_1$ has modulus at least $c\lambda\sigma$. Choose a
smooth cutoff $\chi$ supported there, one on
$|\cos\xi_1|\ge\sigma$, with derivative bounds
$C_j\sigma^{-j}$. Solve for a small displacement $v$
by
\[
 y_0(\xi+v e_1)=y_0(\xi)+\chi(\xi)(Y_d-y_0)(\xi)
\]
on the support and extend by zero. The derivative bound
holds with slack in a slightly wider strip. The inverse
on each coordinate line and its first three derivatives
cost at most $C(\lambda\sigma)^{-C}$ by
\eqref{e:seed-slope}, \eqref{e:initial-Z}. This is $e^{o(\cx_0)}$.
Subtracting the zero-displacement equation and using
\eqref{e:extension} gives \eqref{e:align} for $T_d(\xi)=
\xi+v e_1$, decreasing $c_{\alpha_*}$ if needed.
This map is a diffeomorphism by monotonicity on every
coordinate circle. All the normalized volume densities and
all these Jacobians are uniformly comparable to one.
The union bound gives the measure assertion. The exact angle
determines the branches of \eqref{e:map} at every transition,
and Lemma~\ref{l:read} identifies the physical list.
\end{proof}

There is a continuous version of the comparison. Remove
the orientation choice by writing
$\mathcal S=(\Re\SI,|\Im\SI|)$. Use any of the geodesics of
Section~\ref{s:geodesic} for each position. For two matched
infinite oscillatory observations there is an increasing
homeomorphism of their time intervals matching the passages
and endings individually such that
\begin{equation}\label{e:signal}
          |\mathcal S_1(t)-\mathcal S_2(\vartheta(t))|
                \le C\exp(-c\Lambda_5(Q_0+j))
\end{equation}
between passages $j$ and $j+1$, counting from zero at the
initial slice. Time can be harmonic, proper for timelike
curves, or affine. The map extends to the finite affine
endpoints.

Indeed, at the $j$th transition of either record denote the
lesser entry scale by $Q_j'$ and set $R_j=\Lambda_5(Q_j')$.
On $|z|\le R_j$ in the phase of \eqref{e:pulse} identify the
two phases, correcting linearly between the endpoints and
the actual cuts to match the latter exactly. Both model
parameters agree with the same exact iterate to within
$e^{-c\Lambda_4(Q_j')}$, by \eqref{e:range} and
Section~\ref{s:angle}. For both the parameter $V$ is bounded
by a power of the lesser scale by this agreement. The
separations and derivative bounds in Lemma~\ref{l:read} show
that the correction and the error of the index on this
part are at most $e^{-c\Lambda_4(Q_j')}$. Between consecutive
such intervals, including all the intervening waits, the
index is within $C e^{-cR_j}$ of the Kasner value for the
common intermediate iterate. Use the exponentially small
tails of \eqref{e:pulse} and the same angle estimate at each
wait. The initial part is handled by the first incoming
iterate. Any increasing linear interpolation on the gaps
in harmonic time now suffices, since $Q_j'\ge Q_0+j-1$.

The metrics near matched passages admit a related comparison.
In the two normalizations of Proposition~\ref{p:models} their
difference tends to zero in each reserved $C^k$ norm on the
common boxes of radius parameters $R_j$. To see this,
differentiate \eqref{e:normalized-model} in $u$ on those
boxes, at cost at most $\exp(C_k R_j)$. This is absorbed by
the parameter accuracy above. The comparison makes no bound
on the ratio of the two waiting times.
\section{Stability under a small change of data}\label{s:continuity}

The smallness in \eqref{e:align} is set by the initial Kasner
scale. We now keep that scale fixed and let the perturbation
tend to zero. The spatial change identifying the two records
can be made to tend to the identity at a power rate. This
requires some care because the locations discarded in making
the two observations can be quite different.

Use $d,\tilde d$ for two sets of initial data,
$\delta=\|d-\tilde d\|_{H^q\times H^{q-1}}$ in the original
coordinates, and tildes for the objects constructed with the
second datum. Constants in this section may depend on the
fixed neighbourhood. The choices of records and extensions
for each datum can be made separately.

\begin{theorem}\label{t:near}
For $0<\alpha<\alpha_*$ there are $c,C>0$ such that for
sufficiently small $\delta$ there is a diffeomorphism $\Phi$
of the torus changing only the first coordinate, with
\begin{equation}\label{e:near}
 \|\Phi-\id\|_{C^{1,\alpha}}\le C\delta^c,\qquad
 y(\xi)=\tilde y(\Phi(\xi))\quad
               (\xi\in G_d\cap\Phi^{-1}(G_{\tilde d})).
\end{equation}
The common set has volume at least $1-C'e^{-c'Q_0^{2\zeta}}$
in both populations, using the image for the second.
For two oscillatory records so matched, on their \emph{normal}
paths there is an increasing time homeomorphism matching each
passage and ending with
\begin{equation}\label{e:uniform-near}
 \sup_t\left(
     |\mathcal S(t)-\widetilde{\mathcal S}(\vartheta(t))|
     +\left|\log\frac{h(t)}{\tilde h(\vartheta(t))}\right|
                 \right)\le C\exp(-c\Lambda_6(|\log\delta|)) .
\end{equation}
Here $\mathcal S=(\Re\SI,|\Im\SI|)$ as in
\eqref{e:signal}.
\end{theorem}

In a fixed neighbourhood, for large $s$, we have
$\Lambda_6(s)\ge c s/(\log s)^{18/\omega}$ by
\eqref{e:slow-scale}. Thus a single choice of the data order
gives a bound smaller than $\exp(-|\log\delta|^\beta)$ for
\emph{every} fixed $0<\beta<1$.

We use the finite comparison of
Section~\ref{s:finite-comparison}, with $C_0$ the exponent in
the hypothesis on $\delta$ and $C_1$ the growth exponent in
the estimate of \eqref{e:prefix-compare}.

\subsection{Comparing the extensions}

Take $j$ large and integral and set $r_j=e^{-(1+\varpi)j}$ as
in Proposition~\ref{p:angle}. We claim that for
$\delta\le e^{-C_0 j}$,
\begin{equation}\label{e:joint}
 |\mathcal Z-\widetilde{\mathcal Z}|+|Y-\widetilde Y|
                              \le e^{-(2-100\varpi)j}
\end{equation}
within $r_j/10$ of \emph{both} $G_d$ and $G_{\tilde d}$.
By the choice of cutoffs in the extension proof the sums
telescope there through level $j$, with tails bounded by
$C e^{-(2-60\varpi)j}$. Compare any two local calculations
in these averages at the point. The lifts, common interior
margins and cut depth bounds are exactly those used in
\eqref{e:old-derivatives}. Take the earlier cut in original
harmonic time. Apply the finite comparison up to this time
on the earlier prefix, allowing $2j$ for the depth on the
lifted region. In particular the two stretch depths agree to
$O(j e^{2C_1 j}\delta)$ there.

We give the precision needed to use Section~\ref{s:compatibility}
across different data. By taking $C_0$ large, the differences
in \eqref{e:prefix-compare} through six derivatives are less
than $e^{-10^8 j}$. At the earlier cut this adds less than
$e^{-10^7 j}$ to the physical bracket estimate in that
section. Hence the time belongs to both wings. The entire
ordered lists up to this time agree by Lemma~\ref{l:read}
applied to both solutions on the earlier prefix. The same
time fraction test identifies the distinguished axes when
both are used.

Normalize by the same value of $h$ at the cut. The actual
spectral fields and frames on the common region now agree
to $e^{-10^7 j}$ through two optical derivatives, including
the relative frame matrix. Only polynomial inverse gaps
and unit changes are needed. In the proof of
Lemma~\ref{l:common-high} one can therefore use the first set
of actual spectral directions for \emph{both} arrays in
\eqref{e:approx-word}. This adds at most $e^{-10^6 j}$ to
each error since the first derivatives of the entries are
bounded by the next entries and the existing error. The zero
order comparison and the interpolation conclusion still hold.
In the mixed case in Section~\ref{s:wing-proof} the same
argument transfers \eqref{e:inner} and the differential
relations along the line. They use at most two transverse
letters at the low orders, so one can use the actual
spectral frame of the distinguished calculation throughout.
For two line readings the flow and matrix equations on their
polynomial intervals change by at most $e^{-10^6 j}$
by continuous dependence, including the centre and inverse
branch costs $\exp(o(j))$. Thus the velocity comparison of
Proposition~\ref{p:wing} still holds with the slack in
Section~\ref{s:compatibility}. Undo the common product and
sum to the later cut. The lesser cut depth is at least
$(1-5\varpi^2)j$. This proves \eqref{e:joint}.

\subsection{A small displacement on the whole torus}

Set $j=\lfloor|\log\delta|/C_0\rfloor$. The case $\delta=0$
uses the identity. Multiply $Y-\widetilde Y$ by a smooth
cutoff equal to one within $r_j/40$ of both sets and supported
within $r_j/12$ of both, with derivative costs $C_i r_j^{-i}$.
Denote the result by $F$. Then
\begin{equation}\label{e:patch-small}
 \|F\|_\infty\le e^{-(2-100\varpi)j},\qquad
 \|F\|_{C^1}\le C e^{-c j},\qquad
 \|F\|_{C^{1,\alpha_*}}\le C .
\end{equation}
Indeed \eqref{e:joint} is $o(r_j^{1+\alpha_*})$ by the choice
of $\varpi$. Rescale balls of radius $r_j/100$ on the support
to unit size and divide the difference by $r_j^{1+\alpha_*}$.
Its values and the $\alpha_*$ seminorm of its derivative are
bounded, hence also the derivative by first differences. The
cutoffs have bounded norms in these variables. Rescaling
back proves the estimates, using the $C^1$ bound for pairs
farther apart.

Solve on the support and extend by zero as in
Theorem~\ref{t:align},
\[
            \widetilde Y(\xi+w e_1)=\widetilde Y(\xi)+F(\xi).
\]
Here $|\partial_1\widetilde Y|\ge c\lambda\sigma$ on a fixed
neighbourhood. We have $\|w\|_\infty\le C\|F\|_\infty$ and
$\|w\|_{C^1}\le C(\|F\|_{C^1}+\|w\|_\infty^{\alpha_*})$
by differentiation. The same equation gives a bounded
$C^{1,\alpha_*}$ norm. Interpolation proves the first bound
of \eqref{e:near} for $\Phi=\id+w e_1$. Since
$\|w\|_\infty=o(r_j)$, on $G_d\cap\Phi^{-1}(G_{\tilde d})$
the cutoff is one. This proves the matching and the union
bound gives the volume estimate.

\subsection{The complete normal signals}

For a matched pair take the last exit through stretch depth
$j$ of the first record. Up to this time the preceding
finite comparison applies. Moving the second position by $w$
costs at most
\[
      e^{(1+2\varpi)j}\|w\|_\infty\le e^{-c j}
\]
in optical distance at every preceding time by the proof of
\eqref{e:old-derivatives}. All intermediate points lift inside
the comparison regions. Thus the indices and $\log h$ agree
to $C e^{-c'j}$, including the cut displacements in step time,
using the polynomial bounds of Lemma~\ref{l:read}. Match the
cuts by a piecewise linear correction supported in disjoint
intervals of inverse polynomial size around them. The final
time, left fixed, lies on a wing in both calculations as
above.

After this time apply the phase matching of
\eqref{e:signal}, using half widths $\Lambda_5(Q)$ with the lesser
entry scale at each pair of transitions. Each subsequent
half width is at least $c\Lambda_6(j)$ by
\eqref{e:late-accuracy}. The first such intervals begin after
the common cut time since $b\gg \Lambda_5(Q)$ on its wings.
The profile and tail estimates therefore give the error
in \eqref{e:uniform-near}. For $\log h$, the two limiting
vectors have the same ratio $y$ and differ by $O(e^{-c j})$
by \eqref{e:joint}, \eqref{e:extension} and the displacement
bound. They are positive multiples of one another with
ratio $1+O(e^{-c j})$ since both are null. This ratio persists
under every common reflection. As in Proposition~\ref{p:rate}
below, at each entry the true unit agrees with the corresponding
positive entry to relative error $O(e^{-c \Lambda_4(Q)})$. Use
$h_*$ on the pulse and its limiting values on the gaps,
including all waits. This proves the asserted bound on
$\log h$ and completes the proof.
\section{Retaining a fixed population of observers}\label{s:persistence}

A volume bound on the intersection of two large sets allows a
fixed loss even for arbitrarily close data. We now choose the
reference population before the perturbation and show that the
extra loss tends to zero. The reason is that we can stop the
spatial sampling halfway through a calculation, change the
data, and resume with the same distribution of positions
in the last charts.

\begin{theorem}\label{t:fixed-population}
The compact population $G_d$ of Theorem~\ref{t:alternative}
can be fixed for each datum so that for every sufficiently close
$\tilde d$ the map $\Phi$ in \eqref{e:near} has the following
property. There is a compact $A\subset G_d$ with
\begin{equation}\label{e:retained}
          m_d(G_d\setminus A)\le C e^{-c\Lambda_6(|\log\delta|)}
\end{equation}
such that $\Phi(A)$ consists of labels with infinite records
for $\tilde d$ and $y=\tilde y\circ\Phi$ on $A$. The list of
passages and endings agrees up to the shorter list.
If terminal labels have zero volume in both solutions we
can take oscillatory records throughout the two populations.
In this case the laws of the \emph{entire} digit sequence
under normalized volume on $G_d$ and on $\Phi(A)$ differ
in total variation by at most the right side of
\eqref{e:retained}. The normal signal estimate
\eqref{e:uniform-near} holds on the matched set.
\end{theorem}

The second population here may depend on the first. All
constants can be taken uniform on the data neighbourhood.
We give the proof including the treatment of the arithmetic
stops. Their global probability, although small, would be a
fixed loss in \eqref{e:retained}.

Fix $G_d$ as in \eqref{e:dominate-reference}, with $\mu$ the
weighted projection there. If the terminal labels have zero
volume, exclude them in this choice. By \eqref{e:safe-angle}
the value of $Y$ at every point of $G_d$ excludes a stop in
\emph{any} solution at a label with that same extended angle.

\subsection{Reusing the earlier charts}

Write $j=\lfloor|\log\delta|/C_0\rfloor$ as in
Section~\ref{s:continuity}, increasing $C_0$ as needed.
In the reference sampling cut a continuing history at the
first chart entry where the stretch $\mathfrak l$ at its
centre is at least $1.15j$, \emph{before} the point in the
new ball is sampled. The initial depth is fixed and $j$
is sufficiently large. By \eqref{e:time-compare},
\eqref{e:stretch} and the small relative variations on
each block the entire new ball has stretch between $1.1j$
and $1.25j$. Its $Q$ satisfies
\begin{equation}\label{e:common-scale}
                c j/\mathfrak r(j)^{2\omega}\le Q\le C j,\qquad
                      \Lambda_5(Q)\ge c\Lambda_6(j).
\end{equation}
Discard paths stopped before making this cut.
Write $\nu$ for the mixture of normalized coordinate volumes
of these last balls projected to the initial torus, with
the weights of the retained paths. In particular $\nu$
does not condition on any subsequent success.

We justify using this same family of charts at $\tilde d$.
We may always use any restart satisfying the entry estimates,
the nesting and frame bounds, and the incoming mean square
bounds of Section~\ref{s:accumulation}. The construction of a
restart in Section~\ref{s:restart} was used to obtain these
properties and the measure comparison. From a restart onward
the local equations require only the incoming estimates.
The comparisons of Section~\ref{s:compatibility} work between
any such choices. We include these admissible histories when
forming the extensions of Proposition~\ref{p:angle} for each
datum and when testing for terminal positions. The tests of
Sections~\ref{s:terminal-tube}--\ref{s:generic} use just the
resulting geometric estimates.

For clarity, reserve two fixed physical orders $m<m'$ in
Proposition~\ref{p:window}. Choose $m$ sufficient for the
preceding results, $m'>10m+200$, and the constants and
initial regularity sufficient for both. Use $m'$ in forming
the reference measure. Keep the maps to normal labels, the
changes of time unit, the rotations relative to the initial
Fermi frame as functions of the labels, and the auxiliary
\emph{entry} data fixed up to the cut. Evolve the physical
data of $\tilde d$ on these charts. At order $m$ the
entry estimates still hold. In detail, by
\eqref{e:prefix-compare} the changes through $m+2$ frame
derivatives on the earlier domains cost at most $e^{Cj}\delta$.
The reserve $m'$ gives the required background bounds by
\eqref{e:physical-window} and \eqref{e:initial-frame}.
Converting to a fixed local frame includes the derivative
of the rotation in its bracket. Its derivatives through
$m+1$ in the reference optical frame are bounded by
\eqref{e:initial-frame}. At an entry we can change to
parameter derivatives by the reference frame inverse,
bounded there with $m$ derivatives by \eqref{e:entry}
and embedding. In particular the change in the last norm
of \eqref{e:entry} is at most $e^{Cj}\delta$ even on the
full ball by use of the average. The initial balls have
strict slack by shrinking the neighbourhood. At later
entries the reference estimates have the extra small factor
of Proposition~\ref{p:window}, and every $Q$ up to the
cut is $\le Cj$. This proves the claim by choosing $C_0$
large. Auxiliary \emph{evolutions} inside the steps may be
computed afresh. The choices of the row in \eqref{e:choice}
only use the fixed auxiliary entry data.

For the transverse estimates the axis choices and the
$\mathcal T$'s remain fixed. The rotation of
\eqref{e:common-rotation}, computed anew from the initial
slice, differs through all the fixed orders used in
\eqref{e:layer-ledger} by at most $e^{Cj}\delta$.
This follows by the transport equations, comparing words
in the reference frame and integrating in increasing order,
over total normalized time $O(j)$. The same bound holds
for the arrays and their mean square norms. In forming the
reference sampling use half the allowance in the positive
logarithmic costs $F$ in Section~\ref{s:accumulation}, which
is possible by fixing the small tolerances there with slack.
This leaves a factor of at least two in the incoming bounds
after the first step, with the same strictly positive decay
margins. Their right sides are at least $e^{-Cj}$ through
the cut. Thus the incoming bounds also hold in the second
solution. Projection of the fixed finite family of steps
uses precisely the same maps as before. The local uniqueness
argument in Section~\ref{s:geometry} identifies the solutions
on overlaps. This proves the required resumption property.

\subsection{The comparison of volumes}

Put $a_j'=e^{-c \Lambda_6(j)}$ with $c$ small. From each cut
ball resume the sampling for $\tilde d$ and retain both
infinite paths and subsequent stops. Write $\tilde\mu$
for the resulting projection. By \eqref{e:common-scale},
\eqref{e:return-volume} and the spatial loss estimate, applied
conditionally to the last balls, we have
\begin{equation}\label{e:resumed}
 \mu|_{G_d}\le(1+C a_j')\nu,\qquad
 \tilde\mu\le(1+C a_j')\nu,\qquad
           \|\tilde\mu-\nu\|_{\rm TV}\le C a_j' .
\end{equation}
The first inequality uses the exclusion of all stopped
paths on $G_d$. For the last, the mass discarded after
the cut is at most $C a_j'$, and the second inequality
bounds the positive part of the difference. There is no
loss from summing over the cut histories since their total
weight is bounded.

Use the proof of Theorem~\ref{t:near} with the sets $K_j$
and $\widetilde K_j$ of Proposition~\ref{p:angle} in the
cutoffs in place of the two compact populations. The proof
of \eqref{e:joint} only required the two prefixes through
stretch $j$, and the derivative lower bound still holds in
the indicated neighbourhood of the two sets. Thus
\[
    Y=\widetilde Y\circ\Phi
            \quad\text{on }K_j\cap\Phi^{-1}(\widetilde K_j).
\]
All paths contributing to $\tilde\mu$ reach stretch $j$,
including those stopped upon resumption. By
\eqref{e:dominate-reference} and the definition of
$\mathcal A$, none of these stopped paths can project to
$\Phi(G_d)$.

We claim that
\begin{equation}\label{e:move-volume}
              \|\Phi_*\nu-\nu\|_{\rm TV}\le C e^{-c'j}.
\end{equation}
The very small displacement in \eqref{e:patch-small} is
useful here. In one cut ball with projection $\pi$ lift the
straight motion from $\xi$ to $\Phi(\xi)$ starting at every
preimage, as in the proof of \eqref{e:old-derivatives}.
The coordinate length is at most
$e^{1.4j}\|\Phi-\id\|_\infty\le e^{-c'j}$ by the stretch
bound and \eqref{e:joint}. There is room in the enlarged
chart. The resulting map on the ball is one-to-one, since
$\Phi$ is one-to-one and the reverse lift from a given point
is unique.

Its Jacobian is $1+O(e^{-c'j})$. Indeed the Jacobian of
$\pi$ is, up to a constant, the quotient of the absolute
determinants of the original and the chart frame at this
entry. The chart log determinant has bounded first derivatives
by \eqref{e:entry}. In the original coordinates the first
derivative of the log determinant costs at most $e^{1.4j}$.
Integrate
$\partial_t\log|\det D|=-2h$ and use the first derivative
estimate for $k$ in the proof of \eqref{e:old-derivatives}
on the lifted segments. The assertion follows from the
chain rule and \eqref{e:near}. The image differs from the
parameter ball by relative volume at most $C e^{-c'j}$,
by the displacement and Jacobian bounds. Changing variables
before projecting proves \eqref{e:move-volume}, even when
$\pi$ has several sheets.

Combining \eqref{e:dominate-reference}, \eqref{e:resumed}
and \eqref{e:move-volume}, for any measurable $E$ we obtain
\[
       m_d(G_d\cap\Phi^{-1}E)\le C\tilde\mu(E)+C a_j'.
\]
Take a compact part of the resumed infinite paths over
$\Phi(G_d)$ whose image misses at most $a_j'$ of the
measure there. Pull back the image by $\Phi$ to obtain $A$.
This proves \eqref{e:retained}. When terminal positions have
zero volume, a further compact restriction removes them.
The lists agree by the equality of angles. Finally the two
normalized metric densities on the torus are $C^0$ close
with error $O(\delta)$ and $\Phi$ is $C^1$ close at a power
rate. Restriction, normalization and pushforward by the common
list give the total variation assertion. The complete signal
estimate uses the same earlier cut as in
Section~\ref{s:continuity}.
\qed
\section{Comparing freely falling observers}\label{s:free-comparison}

For each limiting position we can prescribe the velocity
at launch. There need not be a preferred launch point among
those with the prescribed velocity. This freedom is useful
for comparing the actual observations. We will keep the
velocity fixed and allow both launch points to be chosen.

Normalize initial energy to one and write $r$ for elapsed
affine time, zero on the initial surface. For timelike
observers the conversion to proper time is the constant
factor $\sqrt{1-|v_0|^2}$ at initial three-velocity $v_0$.
For normals use elapsed proper time. Consider the two
curves
\begin{equation}\label{e:two-curves}
 \begin{aligned}
  F_i&=(r,\Pi_i(\SI)),\qquad i=0,1,\\
  \Pi_0(z)&=(\Re z,|\Im z|),\qquad
  \Pi_1(z)=\frac{(\Re z,|\Im z|,(|z|^2-1)/2)}{1+|z|^2}.
 \end{aligned}
\end{equation}
The second projection uses a sphere of radius $1/2$. Both
are insensitive to orientation and the second keeps even
very large peaks in a bounded region. Denote the arclength
of $F_i$ from the initial surface by $\sigma_i$. Thus
\[
             \dd\sigma_i^2=\dd r^2+
                       (1+|\SI|^2)^{-2i}|\dd\SI|^2
\]
almost everywhere. These are strictly increasing clocks.
On oscillatory records both range over $[0,\infty)$.
Indeed every era contains a last transition with $1<u<2$.
The negative crossing there is uniformly separated from
the incoming Kasner value in both projections by
\eqref{e:readings}, including as $u\downarrow1$.

\begin{theorem}\label{t:free}
Fix $d$ and let $\tilde d\to d$ with zero volume of terminal
positions for all these data, including $d$. Use the
matching of Theorem~\ref{t:fixed-population}. Prescribe any continuous
field $v_0$ in the closed unit ball at launch. After a further loss of
volume $o(1)$ in $G_d$ one can choose associated geodesics
at each matched pair of labels with the following properties.
\begin{enumerate}
\item The launch points are at distance $o(1)$ in the initial
coordinates, with velocity $v_0$ at each.
Their affine lifetimes differ by $o(1)$.
\item There is an increasing homeomorphism $\vartheta$ of
the harmonic time intervals matching all the passages and
endings such that for $i=0,1$
\begin{equation}\label{e:var-compare}
 \|F_i-\tilde F_i\circ\vartheta\|_\infty+
          \operatorname{Var}(F_i-\tilde F_i\circ\vartheta)=o(1).
\end{equation}
In particular, with each curve parametrized by its own
arclength,
\begin{equation}\label{e:intrinsic}
             \sup_{\sigma\ge0}|F_i(\sigma)-\tilde F_i(\sigma)|=o(1).
\end{equation}
\end{enumerate}
All convergences are uniform on the retained set. The same
holds for normals with no further loss and with error
$C\exp(-c\Lambda_6(|\log\delta|))$ in the curve estimates.
\end{theorem}

\subsection{A compact set of possible launch points}

Use the distance test \eqref{e:arrival} for associated geodesics.
Write $C_d(\xi,v_0)$ for the set of launch points giving
the prescribed velocity and limiting label $\xi$. These are
nonempty compact sets, with the following closedness even
across different data. If $d_l\to d$ and $\xi_l\to\xi$ are
labels having records for the respective data, every limit of
points in $C_{d_l}(\xi_l,v_0)$ belongs to $C_d(\xi,v_0)$.
To verify this, fix a finite time $T$ on the reference
record. The spatial ball for the distance test at $T$, with
a strict margin, and its causal past are in a regular part
of the development by the preceding lift and
Section~\ref{s:geometry}. The same is true for nearby data
in the fixed coordinates, by finite time stability. The
depth and $h$ at $(T,\xi_l)$ converge to their reference
values by uniqueness on this neighbourhood of the normal.
Lift the testing paths for $d_l$ there starting at $\xi_l$.
They stay in the interior since the larger ball has a
strict length margin also in the nearby metrics. Hence
the geodesic endpoints at $T$ and the preceding geodesics
lie in a common compact comparison region. Their velocities
divided by energy lie in the closed unit ball. Continuous
dependence on the initial position now identifies the limit
geodesic through $T$ and preserves the distance bound,
by convergence of the spatial metrics on this ball. Taking
arbitrary $T$ proves the assertion.

For fixed $d$ this compact valued function is Borel in
the Hausdorff metric on $G_d$. Meeting any closed set is
a closed condition and meeting an open set is a countable
union of such conditions. By Lusin's theorem take a compact
subset of arbitrarily large relative volume on which the
function is continuous. Uniformly there,
\begin{equation}\label{e:launch-near}
 \sup_{\tilde x\in C_{\tilde d}(\Phi(\xi),v_0)}
          \dist(\tilde x,C_d(\xi,v_0))\longrightarrow0
\end{equation}
on the matched labels. Otherwise take convergent subsequences
of the reference positions and the new launch points and use
closedness followed by Hausdorff continuity. Let the volume
loss tend to zero sufficiently slowly. This proves the
position assertion. The same argument works for any fixed
probability on velocities by applying Lusin's theorem on
the product for constant velocity prescriptions and removing
$o(1)$ of product measure.
It also works simultaneously at every retained position
for any prescribed finite collection of velocities.

\subsection{Variation through the matched passages}

We give some details of the derivative estimates because
the total variations of the separate signals are infinite.
For a real $C^2$ function $f$ on an interval $I'$,
\begin{equation}\label{e:folding}
 \int_{|f|\le\eta}|f'|
     \le |I'|^{1/2}
          \big(\eta(2\|f'\|_\infty+\|f''\|_1)\big)^{1/2}.
\end{equation}
Integrate the product of $f''$ with $f$ clipped to
$[-\eta,\eta]$ by parts, then use Cauchy--Schwarz. If
$\|f-\tilde f\|_\infty\le\eta$, the $L^1$ difference
of the derivatives of the absolute values costs at most
$\|f'-\tilde f'\|_1$ plus twice the displayed bound.
Thus folding the imaginary part preserves exponential
accuracy on intervals of polynomial length with polynomial
$C^2$ bounds. Such bounds in the local time of a step follow
from the equations and Lemma~\ref{l:read}. For a geodesic
one also differentiates its velocity divided by energy.
In this equation the connection coefficients are multiplied
by the lapse and are bounded by $C|W|$, since the tangent
divided by energy has frame components $(1,v)$ with $|v|\le1$.

First compare normals, with the cut through stretch $j$
of Section~\ref{s:continuity}. Up to that cut the finite
comparison there applies also to a first time derivative in
the local units, by \eqref{e:sym} and the estimate for the
shift of the label. The sum of interval lengths in these
units and the number of pieces are $O(j)$. The small
linear corrections of time used to match crossings cost
a polynomial times $e^{-cj}$ also in first derivative on
each piece by the inverse polynomial widths. Apply
\eqref{e:folding} on these pieces. The proper time component
obeys the same variation estimate by integration of the
lapse equation, using the small difference of $h$ and the
bounded initial lapse. This gives an error $C e^{-c'j}$
up to the cut.

For geodesics first take $j$ fixed and use
\eqref{e:launch-near}. Up to the reference cut we have
convergence in the same norms, uniformly as $\delta\to0$.
Indeed the original times up to this stretch are bounded
in terms of $j$ by the unit comparisons. The compactness
argument for \eqref{e:arrival} applies to any converging
subsequence of initial labels and launch points, taking a
regular region up to a fixed time beyond this bound. Thus
the actual curvature signals and the affine integrands
$N/E$ converge there. All crossings in the two records up
to this cut correspond, with uniform transversality and
separation for fixed $j$ by Lemma~\ref{l:read}. The cut is
on a wing of both records as in \eqref{e:joint}. Small
piecewise linear corrections align the crossings.
Equation~\eqref{e:folding} gives \eqref{e:var-compare}
on this initial part with an error tending to zero for each
fixed $j$. In using a fixed earlier cut the matching map is
still the one for $\delta$ in \eqref{e:near}.

On the rest of either pair of records use the phase matching
of Section~\ref{s:continuity}. On a matched central interval
with lesser scale $Q'$ the complex signals up to conjugation
agree in piecewise $C^1$ in the phase to $C e^{-c\Lambda_4(Q')}$.
This follows from \eqref{e:ratio}, the accuracy of the common
iterate, and the two optical derivatives in
Lemma~\ref{l:read}. The linear adjustments matching the cuts
satisfy this bound after decreasing $c$. Use
\eqref{e:folding} for $\Pi_0$, then the smooth spherical
map for $\Pi_1$. The remaining model wings have variation at
most $P(V)e^{-\Lambda_5(Q')}$ by direct integration of
\eqref{e:ratio}. The errors of the true derivatives on those
wings and throughout all waits are integrated on each step
separately. They cost at most $P(Q)e^{-c \Lambda_4(Q)}$ per step
by \eqref{e:physical-window}. Here the projection to either
curve is Lipschitz, so on the gaps we can simply add the two
variations. All these bounds are summable from scale
$c j/\mathfrak r(j)^{2\omega}$ onwards, by the logarithmic
slope bound of \eqref{e:slow-scale}. This includes the
lesser scales since each belongs to at least one of the two
step sequences. The remaining time components cost at most
$C e^{-cj}$ by \eqref{e:affine-depth} and its proof,
uniformly for initial energy one. The same bound holds for
the remaining proper time along normals.

The resulting variation error on the tail is at most
$C e^{-c \Lambda_6(j)}$. Together with the initial value comparison
this proves \eqref{e:var-compare}, taking $j$ to infinity
sufficiently slowly for the geodesics. The time components
give the lifetime conclusion. Finally on every finite
initial interval the difference of the two arclengths is
bounded by the variation of the difference. A curve at unit
speed is one-Lipschitz in its arclength, so the additional
error of comparing at equal lengths is bounded by precisely
this variation. This proves \eqref{e:intrinsic}.
\qed

\subsection{Keeping the launch prescription under finite order errors}
\label{s:beam-match}

On a beam of Theorem~\ref{t:smooth-beam} there is a rate of
convergence, even when the second datum has only the original
Sobolev regularity. We also allow a last passage. In this
case the signal has finite arclength by summation on the
remaining waits, and we include its endpoint by continuity.

\begin{theorem}\label{t:beam-match}
Take the reference datum and a prescribed field $w_0$
as in part 3 of Theorem~\ref{t:smooth-beam}. Let $\tilde d$
be any datum at distance at most $\delta$ in the ordinary
Sobolev neighbourhood. At launch prescribe the same field,
or any continuous field at uniform distance at most $\delta$
on the velocity hemisphere. Write
\[
     R_\delta=|\log\delta|,\qquad
     \eta_\delta=C\exp\big(-c R_\delta/(\log R_\delta)^M\big)
\]
for suitably chosen positive constants. There is a fixed
compact set of reference launches of volume greater than
$1-\epsilon$ such that, outside a loss of volume at most
$\eta_\delta$, the limiting positions can be matched by
$\Phi$ of Theorem~\ref{t:fixed-population}. For each matched
position take \emph{any} associated geodesic of the second
solution with the prescribed field. The launch points and
the affine lifetimes differ by at most $\eta_\delta$. The
two curves \eqref{e:two-curves} differ by at most $\eta_\delta$
at all arclengths in their common range.
\end{theorem}

\begin{proof}
Intersect the limiting positions of the reference beam
with $G_d$, taking smaller volume errors in the two
constructions. Transfer \eqref{e:retained} to launch
by the bi-Lipschitz map. We prove the estimate at every
remaining label $\xi$, with $\tilde\xi=\Phi(\xi)$.

\medskip\noindent\emph{Reversing the position flow.}
Cut the beam at time $T$ when $\cx(T,\xi)=Y=c_*R_\delta$
with $c_*$ sufficiently small. For the current scale $L$ of
the beam we have $Y/(C(1+\log Y)^{10})\le L\le C Y$ by
\eqref{e:beam-delay-power}.

On the interior of this finite beam the comparison
\eqref{e:prefix-compare} holds with bound $e^{C Y}\delta$.
To apply its proof, the scaled frame and its fixed derivatives
in small radial charts are bounded by \eqref{e:beam-energy},
the bracket formula and the radial variation equation.
In the time unit of the central $h$ all coefficients of the
symmetric system are bounded. The extra optical margins of
that comparison fit in the cubes since in a step of scale
$L'$ even a polynomial number of optical units costs
$e^{-4dL'}$ times a polynomial in the original coordinates.
Here and in these margins $d$ in the exponent is the small
constant of \eqref{e:beam-entry}. The later steps require
only the sum of these widths, dominated by $e^{-3dL'}$.
The fixed number of derivatives required in this argument
can be reserved in choosing $H_0$.

The movement $|\tilde\xi-\xi|\le C\delta^{c_1}$ in
\eqref{e:near} is much smaller than the available margins.
At $T$ the depth on the perturbed normal differs by $o(1)$
and its $h$ is comparable to the old one. In fact the
inverse optical frame and changes of units cost at most
$e^{C Y}$ by \eqref{e:transport}, so the movement is
small even in those units. Use \eqref{e:arrival} at this
time on the perturbed geodesic. Its testing path lies
in the common interior by continuation from $\tilde\xi$,
since the upper speed bound in \eqref{e:beam-entry}
holds up to a bounded factor there. Thus, in the original
coordinates,
\[
          |\tilde x(T)-x(T)|\le C(\delta^{c_1}+e^{-3dL}) .
\]
Both curves remain in the earlier interiors by the same
margins and the speed bound, now going backwards. In
particular the perturbed geodesic crosses the region
on which the reference velocity field $w(t,x)$ is defined.

Along the perturbed path compare $\tilde w(t)$ with
$w(t,\tilde x(t))$. Their initial difference is at most
$\delta$ regardless of the unknown launch position.
The sphere equation and the transport equation for the
field give, in units of $h$, a difference inequality
with bounded linear coefficient and forcing at most
$e^{CY}\delta$. The additional term from transport is
the difference of the spatial speeds applied to $w$,
controlled by $D w$ and the relative frame comparison.
Hence the velocity error along this path is at most
$e^{C'Y}\delta$. The perturbed position therefore follows
the reference \emph{position} flow with integrated error
at most $e^{C''Y}\delta$. Its inverse has bounded Lipschitz
constant by the summable errors after \eqref{e:beam-projective}.
We conclude
\[
 |\tilde x(0)-x(0)|\le C(\delta^{c_1}+e^{-3dL}+e^{C''Y}\delta)
     \le C\exp\big(-cR_\delta/(\log R_\delta)^{10}\big).
\]
The small derivative of the velocity field is essential
in reversing this flow without further exponential loss.

\medskip\noindent\emph{The common part of the observation.}
The initial velocities have the same estimate since $w_0$
is Lipschitz. Take the cut in the proof of
Theorem~\ref{t:free} with $j$ a sufficiently small multiple
of $R_\delta/(\log R_\delta)^{10}$. The initial comparison
there now costs $C e^{-c j}$ by the finite time estimate
of Theorem~\ref{t:protected}, including \eqref{e:folding}
and the matching of crossings. The movement \eqref{e:near}
still uses the original larger cut. By \eqref{e:affine-depth}
both remaining affine lengths cost $C e^{-cj}$.
For the late curves the same summation as for
\eqref{e:var-compare} costs $C e^{-c\Lambda_6(j)}$
through all common transitions.

If the lists differ in length, compare the final gap in
the shorter record with the gap preceding the first
unmatched central interval of the longer one. End the
latter gap at the left endpoint of that interval. Both
remaining variations on these gaps satisfy the same tail
estimate, and the starting values have already been
matched. The arclengths of the two compared pieces, each
starting at launch, thus differ by at most the total error.
If the common arclength range continues past one of the
two pieces, the excess has length at most that error.
The unit speed bound proves the assertion on the whole
common range, increasing $M$ in $\eta_\delta$ if necessary.

\end{proof}
\subsection{Matching a fixed set on the launch surface}\label{s:beam-stability}

If both data admit the construction with a velocity field,
one can retain a fixed population of \emph{launches}. The
spatial change can have arbitrarily many derivatives. On a
set of bounded era lengths the losses and the error in the
entire signal are powers of the initial error.

\begin{theorem}\label{t:beam-coupling}
Consider either of the following settings, with the same
bounds in the two solutions.
\begin{enumerate}
\item Use Theorem~\ref{t:congruence} with the prescribed
finite $k\ge2$. Measure the launches by Hausdorff measure
of dimension $s>3-\epsilon$ there. Put $\eta=C\delta^c$.
\item Use part 3 of Theorem~\ref{t:smooth-beam} and
normalized initial volume. Put
$\eta=C\exp(-cR_\delta/(1+\log R_\delta)^{70})$.
\end{enumerate}
Suppose the data have distance at most $\delta$ in the
original Sobolev norm and the prescribed initial fields
have uniform distance at most $\delta$ on the velocity
hemisphere. Fix a compact set of reference launches as in
the corresponding theorem. In case 1 its measure is
positive and finite. In case 2 it exceeds $1-\epsilon$.

For sufficiently small $\delta$, outside a loss of
measure at most $\eta$ in this set, a diffeomorphism of
the initial torus at distance at most $\eta$ from the
identity matches launches with the same era lengths up to
the shorter record. Use the $C^k$ distance in case 1.
In case 2 the map is smooth and the estimate holds in
every fixed $C^k$ distance, allowing the constants to
depend on $k$. The same conclusions hold for the limiting
positions. The errors in affine lifetime and in both
curves \eqref{e:two-curves} over the whole common
arclength range are at most $\eta$.

If terminal positions have zero measure in both populations,
one can match infinite records throughout. The laws of the
whole lists under the normalized measures of the original
set and the new matched launches differ in total variation
by at most $\eta$.
\end{theorem}

\begin{proof}
Retain the initial parameters of Section~\ref{s:beam-fixed}.
One can take any compact part of its retained beam of
the stated size. For case 1, finiteness of the Hausdorff
measure follows by covering the parameter set with
$r$-balls at a maximal $r$-separated set, using the lower
ball bound there. In fact Hausdorff measure on that set
is bounded above and below by constant multiples of $\mu$.
For the upper bound restrict to a compact subset of an
open set and use the same argument with the disjoint
$r/3$-balls inside that open set, then regularity. For the
lower bound use the upper ball bound. In case 2 ordinary
parameter volume and launch volume are comparable on the
retained set.

\medskip\noindent\emph{Resuming at a prescribed scale.}
Stop each branch at the first entry with $L\ge D$, where
\[
 D=c_0R_\delta\quad\text{in case 1},\qquad
 D=c_0R_\delta/(1+\log R_\delta)^{10}\quad\text{in case 2}.
\]
Then $L\le2D$. Throughout the preceding steps depth is
at most $C c_0 R_\delta$ by \eqref{e:beam-delay-power},
using $S\le C L$ for constant $H_L$ by geometric growth
of the scales. Choose $c_0$ small. Keep the time intervals,
units, parameter cubes and slice cubes of this prefix.
Use fixed extra margins in the reference construction
to allow slight reductions of all enlarged slice cubes.
By \eqref{e:prefix-compare} on the beam, the second
solution is available and the physical arrays agree to
within $\delta^{3/4}$ in the step units on them.

The field of velocities of the second solution can also
be used here. Up to its time of existence the comparison
along its characteristics in Theorem~\ref{t:beam-match}
gives uniform error at most $\delta^{1/2}$ relative to
the first field at the same point. This is much smaller
than the oscillation allowances in the proof of
\eqref{e:beam-tame}. Thus the latter estimate and its
high order version \eqref{e:beam-high} apply anew on
the same pieces. Indeed the value bounds in that proof
follow from the reference ones and the comparison.
The energy estimates themselves only use these bounds
and the incoming norms. They give the same strict
rescaling gains and allow continuation to the end of
each piece. In particular at the cut we have all the
norms for restarting, including in case 2 the orders
which have grown during the prefix. We have used
smallness of the change of the field only in value.

At the cut invert the coordinate map in
Section~\ref{s:beam-fixed} with the \emph{new} ratio
and the old inverse word $P_j$. The earlier words are
still valid by the finite comparison and the margins in
the ordering. At this and each earlier entry the change
in the direct map is at most $C\lambda^{-1}\delta^{1/2}$
in value by the inverse branch bounds and spectral gaps.
It is small also in first derivative, by interpolation
on the current cube using the rescaled norm bounds.
Indeed every inverse radius costs at most $e^{C D}$.
The new inverse therefore exists on a common enlargement,
with displacement $O(\delta^{1/3})$, well inside the
slice margins. Normalize the next units as usual.
The small changes preserve \eqref{e:beam-entry} by
the strict improvements at exit, and the prescribed
parameter gives the exact incoming iterate at the
representative. We can now run the original selection
independently after the cut. The arithmetic restrictions
were on the fixed parameters and are already satisfied.

Over all the cut cubes together the loss is at most the
bound \eqref{e:beam-tail-cost} starting at $D$. The net
count at a given triple of dyadic scales uses disjoint
interiors throughout the original box. In particular
there is no factor for the number of cut cubes.
Restricting to a compact subset and changing back to
launch measure proves the required loss estimate.

\medskip\noindent\emph{Small diffeomorphisms.}
Use the extensions following \eqref{e:beam-map-step},
with the same cutoffs on both sides before the cut.
For those steps compute the new position and launch maps
on the same enlargements by the construction just used
at the cut. At each entry the inverse position flows
back to launch change by at most $C\delta^{1/3}$ in value,
using the uniform comparison of the fields and the
summable bounds on the first derivatives of the speeds.
The step estimates for the extensions still hold, by
the value comparison with the reference for
\eqref{e:beam-ratio} and the separate derivative estimates.
Thus up to the cut the extensions differ uniformly in
value by $O(\delta^{1/4})$, summing at most polynomially
many terms in $\log D$ at any point. After the cut either
tail costs $C e^{-cD}$ even in the indicated derivative
norms. The extensions have uniform bounds one order
higher. Interpolation gives a $C^k$ difference bounded by
$C_k e^{-c_k D}$. Compose with the inverse of the
reference extension and cut off the displacement within
the fixed enlargements of the initial parameter boxes.
This gives the two asserted diffeomorphisms, separately
for launch and limiting position.

\medskip\noindent\emph{The readings.}
The two constructions use the same $y$ and therefore
give identical lists up to the shorter one. For the
early comparison of curves use depth between $c_1 D$
and $2c_1 D$ on the common prefix, with $c_1$ small.
Choose a point away from the model centres as in the
proof of Corollary~\ref{t:beam-clock}. The position
and velocity changes at launch are $O(e^{-cD})$ by
the value estimates. Hence the early comparison in
Theorem~\ref{t:beam-match} costs $C e^{-c'D}$. This also
bounds both remaining affine lengths.

For the later comparison, on a step of scale $L$ the
model ratio differs from the iterate at the retained
parameter by $O(e^{-c a(L)L})$. Indeed representatives
differ in $y$ by at most $C\lambda r$ and the derivative
cost of the common word is at most
$\exp(C(1+\log L)^9)$ by the number of steps and the
digit bounds. The same bounds apply to any intermediate
ratio on the common branches by monotonicity. In the
phase of \eqref{e:pulse} the actual readings and their
first derivatives have error $O(e^{-c\mu_* L})$ from
the model, by the pointwise comparison,
\eqref{e:beam-energy} and Lemma~\ref{l:read}. The constants
here allow the use of the cube representative for the
phase. Its variation on the cube costs $e^{-\mu_*L/3}$.
The same bound with the constant model holds in waits.

For the phase matching of Section~\ref{s:alignment}
use a small fixed multiple of the lesser $\mu_* L$ as
half width at each pair, reducing the width at the first
pair if the early comparison ends inside an incoming
wing. To avoid a loss here one can take the early cut
a distance at least $cD/(1+\log D)^{10}$ in depth from
each centre in case 2 and at least $cD$ in case 1,
by the minimum step duration. The retained half widths
then still exceed $cD/(1+\log D)^{30}$ in case 2 and
$cD$ in case 1. Indeed $\mu_* L\ge cL/(1+\log L)^{19}$
in the increasing case and we have \eqref{e:beam-delay-power}.
Integrate the errors, including \eqref{e:folding}, as
for \eqref{e:var-compare}. Polynomial costs are absorbed,
and the sums over later scales have the same bounds with
a smaller constant in the exponent, by the step count.
This gives the error $\eta$ at common arclength, including
a last gap as in Theorem~\ref{t:beam-match}.

Finally a diffeomorphism with the stated bounds and an
$O(\delta)$ change of the initial metric change Hausdorff
measure on all measurable subsets by factors $1+O(\eta)$,
using the Lipschitz bounds in both directions. The same
holds for normalized volume. After removal of the losses
and normalization, push forward by the common list to
obtain the total variation bound.
\end{proof}
\subsection{Phase volume, momentum and the rate of blueshift}
\label{s:phase}

In the experiment of Theorem~\ref{t:liouville} the terminal
coordinates preserve phase volume. For the beams of
Theorem~\ref{t:beam-coupling} we can also preserve the
canonical two-form when matching two experiments.
Use the notation $x,\pi,m,P_3$ and a fixed momentum annulus
as in Section~\ref{s:liouville}. A finite number of annuli
can be specified before choosing the neighbourhood.

\begin{theorem}\label{t:canonical}
The alternatives of Theorem~\ref{t:main} and the conclusions
of Theorem~\ref{t:beam-coupling} hold also on a compact set of
initial phase points in the annulus, with the following changes.
In case 1 use Hausdorff measure in dimension $s+3$ and in
case 2 use Liouville volume relative to the annulus. The map
matching launches can be taken symplectic. Use any fixed
finite $C^k$ norm on compact momentum ranges, choosing the
order in case 1 accordingly. On the retained sets the map
from $(x,\pi)$ to limiting position and limiting spatial
covector is itself the restriction of a symplectic
diffeomorphism.

For almost every such launch, with $S=\cx(t,\xi)$, the
energy relative to the normal and the remaining affine
length satisfy
\begin{equation}\label{e:phase-energy}
 \begin{aligned}
   \log E&=P_3(t,\xi)+O(\log\log S),\\
   \log(1/\ell)&=S+P_3(t,\xi)+\log h(t,\xi)+O(\log\log S).
 \end{aligned}
\end{equation}
In particular the lower limit in \eqref{e:affine-depth}
is at least $4/3$ for these launches. For the simultaneous
perturbations in Corollary~\ref{t:beam-clock} and
Theorem~\ref{t:smooth-shifts} one has the corresponding
oscillations and prediction estimates in the two cases.
\end{theorem}

\begin{proof}
Use just the gravitational part of the construction in
Section~\ref{s:congruence}. In the normalized coordinates
$p=\pi/R$, with $R$ the initial length scale, the
Hamiltonian in a step with $\dd\tau=\lambda'\dd t$ is
\begin{equation}\label{e:phase-ham}
 \mathfrak H=\sqrt{|D p|^2+m^2\alpha_0 R\lambda'\det D},
               \qquad \alpha_0=\alpha/R^3 .
\end{equation}
Here $D$ is in the step units and the label coordinates
are unchanged. Indeed in original units the Hamiltonian
before dividing by $R$ is $N E$ and $\alpha\det D=N^2$
in those units. On the sampling region $\alpha_0$ has
uniform bounds in the required orders by \eqref{e:reserve}. Also
$R\lambda'\|D\|\le C$ by row contraction beginning at
the initial surface. Write $d_f=(\tr DD^t)^{1/2}$ for the
frame size in this proof.

\medskip\noindent\emph{Controlling the derivatives relative to the frame.}
We can impose on every surviving final child of a step,
on a fixed enlargement and throughout that step,
\begin{equation}\label{e:phase-D}
             |\partial_\xi^j D|\le d_f e^{4j a L},
                           \qquad j\ge1 ,
\end{equation}
through any prescribed fixed order, and in case 2 through
each fixed order for sufficiently large $L$. This costs
at most \eqref{e:beam-tail-cost} on the tail. The use of
a \emph{relative} bound here is necessary since the energy
depends on the direction of a covector in a highly
anisotropic metric.

Indeed depth throughout this step is at most $C H_L^3 L$,
by summing $C H_L L'$ over earlier scales $L'$ using
$L'_+\ge(1+\kappa/H_L^2)L'$. In particular
$d_f\ge e^{-C H_L^3 L}$ by \eqref{e:transport} and the
unit bounds. Use a grid of $O(1+H_L L)$ times at spacing
at most $1/H_L$. Size changes by at most a fixed factor
between successive times at each label.

Before the final shrink from radius $r_0$ to $r_+$,
apply the polynomial test of Section~\ref{s:congruence}
on balls of radius $r_0 e^{-\mu_* L}$ at every grid time.
There is room since $r_+\le r_0 e^{-3\mu_*L}$. The scaled
$H^M$ bound on the parent at that time costs at most
$e^{d L/5}$ by \eqref{e:beam-energy} and restriction
from the corresponding piece. Thus the Taylor errors
are at most $e^{-c M\mu_* L}$, smaller than $d_f e^{-L}$
since $M\mu_*/H_L^3$ can be taken arbitrarily large.
Test the component polynomial with largest supremum on
the enlarged ball and discard small values as before.
On a retained child the supremum on the child is then
at most $C e^{\mu_* L}$ times the size at every point,
also at intermediate times. The polynomial number of
tests is absorbed in \eqref{e:beam-tail-cost}.
Interpolate on this enlarged child as in
\eqref{e:beam-rescale}, dividing by the value of $d_f$
at the point. The top norm in the rescaled variables
costs at most $e^{C H_L^3 L}$. Each derivative therefore
costs at most
\[
 r_+^{-1}\exp\big(P(M)+C\mu_* L+C H_L^3 L/M\big)
                                                        \le e^{4aL}
\]
by taking $H_L$ large. This proves \eqref{e:phase-D}.

\medskip\noindent\emph{An integrable Hamiltonian on the fixed torus.}
Take a closed Euclidean momentum annulus strictly inside
the given annulus in the normalized variables, with
arbitrarily small loss of relative volume. This is possible
by the uniform closeness of the normalized initial metric
to the identity on the enlarged sampling region. The strip
reserved in Section~\ref{s:reserve} costs $O(\sigma)$ in
relative volume. At a retained limiting label require
\begin{equation}\label{e:phase-sector}
               |D p|\ge 10 e^{-a L}d_f
\end{equation}
throughout every step, for the \emph{terminal} $p$.
The loss of momentum volume in a step is at most
$C(1+H_L L)e^{-aL}$. At a grid time exclude a slab about
the plane perpendicular to a largest right singular
vector. Use a sufficiently large factor in the width,
since $|Dp|$ also varies by a bounded factor between grid
times by its row equation at fixed label. These losses
are summable with the bound \eqref{e:beam-tail-cost}.

On the enlarged momentum range insert in \eqref{e:phase-ham}
a smooth cutoff which vanishes for $\mathfrak H/d_f\le e^{-aL}$
and equals one above $2e^{-aL}$. Cut off also outside a
fixed larger momentum annulus, leaving a margin about
the chosen one. In space use the cutoff on each child
after \eqref{e:beam-map-step}, as a function of the inverse
of the extended $X_\infty$. Make it one already at half
the width of the excluded face strips from the boundary.
The support lies in the controlled slice cube throughout
the step by \eqref{e:beam-map-step} and the enlargements.
At a fixed generation the supports are disjoint.

In these variables $\mathfrak H^2/d_f^2$ has derivatives
through order $j$ bounded by $C_j e^{10j a L}$ by
\eqref{e:phase-D} and $R\lambda' d_f\le C$. Hence the
cutoff Hamiltonian through order $j$ costs at most
$C_j d_f e^{20(j+1)aL}$. For $j\le k+3$ this is less
than $e^{-3d L}$, choosing the finite order for the maps
in \eqref{e:beam-map-step} at least $k+4$. In case 2 the
estimate holds eventually for every $j$. The finitely many
earlier steps have uniform bounds at every fixed order.

Run this Hamiltonian backwards on each step, using a
unit time interval with the Hamiltonian multiplied by
the duration of the step. Add the Hamiltonians at the
same generation. The maps and their inverses differ
from the identity in $C^{k+1}$ by at most $C_k e^{-2dL}$
on the corresponding supports, by differentiating the
flow equations. The sum of these norms over generations
is finite, with a tail $O(e^{-cD})$ for steps with
$L\ge D$. Indeed the minimum scale by generation grows
at least as $\exp(c n^{1/7})$ for generation $n$ by the
step count. Compose the maps in reverse time order, with
later steps applied first. The compositions and their
inverses converge in $C^k$ by the chain rule and the
summable bounds one order higher. Thus the limiting map
$\mathcal P$ from terminal to initial phase coordinates
is a symplectic diffeomorphism, smooth in case 2.

At a chosen terminal point the displacement back through
a step of scale $L$ and all later steps is at most
$C e^{-3dL/2}$. This follows by summation on its own
branch, first in a finite composition. The displacement
is much smaller than the spatial margins and preserves
the momentum cutoff by \eqref{e:phase-D} and
\eqref{e:phase-sector}. The curve is therefore an actual
geodesic with the asserted terminal coordinates. All
measure estimates transfer by this map. In case 1 the
product of the parameter measure and momentum volume
has the two ball bounds in dimension $s+3$ on the
original product, so the comparison with Hausdorff
measure is as in Theorem~\ref{t:beam-coupling}. In case 2
we preserve phase volume exactly. The measure assertion
in each case follows by taking compact subsets. The gap
estimates of Section~\ref{s:beam-gaps} apply without
change to these same positions, so the predictions follow
from the proofs for beams, integrating also in momentum.

\medskip\noindent\emph{Symplectic matching.}
Use the common prefix of Theorem~\ref{t:beam-coupling}
through the cut at scale $D$ there. Let $F$ be the
matching map on limiting positions. Before the cut use
the reference spatial cutoffs in both Hamiltonians,
retaining the same additional spatial tests. This is
possible since the images move by $O(e^{-bD/10})$ in
value, by the step estimates and the finite comparison,
whereas the inverse widths of the strips are $\le e^{3a_*D}$.
On these cubes the relative comparison
\eqref{e:prefix-compare} gives the same size ratios for
the two frames at the same point. Thus the interpolation
giving \eqref{e:phase-D} works for the second solution
there. The terminal covectors are paired by the cotangent
lift
\[
              \widehat F(\xi,p)=(F(\xi),(\dd F_\xi)^{-t}p).
\]
Its displacement on the annulus is $O(e^{-bD/20})$ by
\eqref{e:beam-map-step} and the common prefix estimates.
Consequently \eqref{e:phase-sector} holds with factor
five in place of ten in the second calculation through
the cut, by \eqref{e:phase-D}. After the cut use both
sets of tests. The loss from testing the second covector
has the same bound by the bounded Jacobian in momentum.
As usual one can leave a fixed margin around the annulus
for the cutoffs and use an inner annulus at the start.

The resulting $\mathcal P,\widetilde{\mathcal P}$ are
$O(e^{-c_k D})$ apart in $C^k$. Indeed on the common
prefix the cutoff Hamiltonians differ in value by
$O(\delta^{1/3})$ using the relative frame comparison
and the lapse estimate. The cutoff costs at most
$C e^{2a_* D}$. Interpolate with the separate derivative
bounds, reserving twice the required fixed order in
case 1. Sum over the prefix and use the tail bound
for all later steps. This proves the claim, using
the same composition estimates on the flows. The map
\[
            \widetilde{\mathcal P}\circ\widehat F\circ\mathcal P^{-1}
\]
therefore has the asserted properties. The estimates
of the readings use the same proof as for
Theorem~\ref{t:beam-coupling}, with the initial energy
normalized to one for comparison, and the same initial
velocity accuracy. For the original affine normalization
the two initial energies are close as well.

\medskip\noindent\emph{The blueshift.}
The row argument of \eqref{e:momentum-sector} applies in
every gravitational step by the model comparison in
Section~\ref{s:congruence}. Here $L$ is the scale of a step,
and the step number is $O((1+\log L)^7)$ by
\eqref{e:beam-scales}. Hence at almost every retained
terminal point $|D p|\ge(\log L)^{-16}d_f$ for all late
steps, by taking $A=2$ in \eqref{e:momentum-sector}.
The bound also holds with factor
$1/2$ on the moving geodesic, by the displacement estimate
and \eqref{e:phase-D}. The mass term is negligible
compared with this bound since
$R\lambda' d_f/N\ge c N^{-1/3}$ by the determinant
identity, with $N$ in original units. As
$R\lambda' d_f/N\asymp e^{P_3(t,\xi)}$, this proves
the first estimate of \eqref{e:phase-energy}. The lapse
at the moving point is comparable to the central one by
\eqref{e:arrival}. At almost every parameter the sum
of $\log(2+a_i)$ through era $n+1$ is $O(n+1)$, by the
digit bound in case 1 and ergodicity in case 2.
Thus $|\log h|=O(\log S)$ by the argument of
Theorem~\ref{t:clock}. Use \eqref{e:affine-depth} to
finish the proof.
\end{proof}
\section{The spatial cost of one era}\label{s:resolution}

The time between two transitions can be very long. There is
nevertheless a rate at an ending that can be computed from the
era lengths alone, up to a single calibration at each position.
It is the rate at which a small volume carried by the normals
contracts. We compare it with the separation of positions at
which the observed eras first differ. Keeping just one bit per
era makes a difference visible on this scale.

For the limiting laws one can use \emph{any} measurable subset
$G'$ of positive initial volume in the oscillatory part of
$G$ in Theorem~\ref{t:alternative}. Use normalized initial
volume on $G'$. At $\xi\in G'$ put
\[
 \begin{aligned}
 x_0&=1/y,\qquad T x=\{1/x\},\qquad
     x_j=T^j x_0,\quad a_j=\lfloor 1/x_{j-1}\rfloor,\\
 D_n&=\prod_{j=0}^{n-1}x_j^2,\qquad
 r_0=0,\quad r_j=1/(a_j+r_{j-1}),\qquad
 C_\xi=y(Z_f)_1 .
 \end{aligned}
\]
Here $D_0=1$, $Z_f$ is from \eqref{e:limit-Z} and $a_j$ counts
the passages in era $j$. Use $x_0=1/Y$ locally when taking a
spatial derivative. Its differential is nonzero by
\eqref{e:extension} and the slope bound on the initial strips.
Write $b_\xi=|\dd x_0|_{\gamma(0)}$. Both $C_\xi$ and $b_\xi$
are bounded above and away from zero for the fixed neighbourhood.

\subsection{A measurement at the ending}

In the original time units let $h_n$ be $h$ at the $n$th ending
on the normal with label $\xi$. For $\mathcal V$ the volume of
a normal volume element relative to its initial volume and
$\tau_{\rm pr}$ normal proper time,
\[
          \mathcal V=N,\qquad
          -\frac{\dd\mathcal V}{\dd\tau_{\rm pr}}
                              =-N\tr K_{\rm g}=h .
\]
This uses the foliation specified by the initial surface.
Set
\begin{equation}\label{e:end-H}
       H(x)=\frac{3u^4+u^2+2}{4u^2+2},\qquad u=1+x .
\end{equation}

\begin{proposition}\label{p:rate}
At every oscillatory position,
\begin{equation}\label{e:rate}
       h_n=C_\xi D_n H(x_n)(1+O(e^{-c\Lambda_4(Q_0+n)})).
\end{equation}
The same estimate holds for $h$ evaluated at the endings of
any of the associated geodesics.
\end{proposition}

\begin{proof}
The null vector in \eqref{e:limit-Z} starts at $K((Z_f)_1,y)$.
Through a whole era the factors $1-1/u$ on its positive entry
telescope to $x_j x_{j-1}$. Thus just after era $n$ the positive
entry is $C_\xi x_n D_n$ and just before its last reflection it
is $C_\xi(1+x_n)D_n$. The incident unit at this reflection agrees
with the latter to relative error $O(e^{-c\Lambda_4(Q)})$. Indeed
apply \eqref{e:undo} at entry and use the unit normalization,
\eqref{e:physical-window} and \eqref{e:wing}. The same estimates
identify the incident ratio with $u=1+x_n$ to this accuracy.

By \eqref{e:ratio} at the model ending
\[
           \tanh z=\frac{u(u^2+5)}{2(2u^2+1)}.
\]
Multiplying $h_*$ in \eqref{e:pulse} by $u$ gives $H(x_n)$.
Lemma~\ref{l:read} allows a polynomial loss, absorbed by the
error in \eqref{e:rate} since $Q\ge Q_0+n-1$. The estimates
are on a whole block traversed by the paths in question.
\end{proof}

In particular $C_\xi$ can itself be recovered by taking a
limit in \eqref{e:rate}. No estimate of the waiting times
enters this calibration.

\subsection{Counting without observing every transition}
\label{s:two-clocks}

There is a way to estimate the era number from the current
curvature and the value of the harmonic time function. It
does not require resolving individual crossings. If one
knows the remaining affine length instead, one can use the
instantaneous rate of the same time function. With $r$
elapsed affine time as in \eqref{e:two-curves}, put
\begin{equation}\label{e:two-clocks}
        \Theta(t)=\frac{4t}{\log(e+|\II|)},\qquad
        \Theta_{\rm aff}(t)=\ell(t)\frac{\dd t}{\dd r}.
\end{equation}
Use fixed units and set $\ell$ equal to the remaining proper
time on normals. The second reading is invariant under affine
renormalization. Both use the solution of the scalar wave
equation fixed on the regular initial surface.

\begin{theorem}\label{t:two-clocks}
At every selected position with infinitely many eras, on the
normal or any associated geodesic, if $n$ endings have been
seen by time $t$ then as $t\to\infty$,
\begin{equation}\label{e:continuous-era}
     \log\Theta(t),\quad \log\Theta_{\rm aff}(t)
                  \quad\text{both equal}\quad
                         -\log D_n+O(\log(2+n)).
\end{equation}
Both readings tend to infinity. At almost every oscillatory
position each logarithm divided by $n$ tends to $\hg$.

At a terminal position write $K_\infty$ for the limiting
velocity matrix in the original units and $h_\infty=-\tr K_\infty$.
Then for some eigenvalue $\lambda$ of $\diag(K_\infty,0)$,
\begin{equation}\label{e:terminal-clocks}
      \Theta(t)\longrightarrow\frac1{h_\infty},\qquad
      \Theta_{\rm aff}(t)\longrightarrow\frac1{h_\infty-\lambda},
      \qquad
      \frac{\log(1/\ell(t))}{\cx(t)}
                      \longrightarrow 1-\frac{\lambda}{h_\infty}.
\end{equation}
On normals $\lambda=0$.
\end{theorem}

\begin{proof}
In the original units $h$ is nonincreasing up to bounded
factors. More precisely $h(t')\le C h(t)$ whenever $t'\ge t$.
This follows by monotonicity of the model across each step,
since the relative errors in \eqref{e:physical-window} are
summable. The value at the label and that on the geodesic
are comparable throughout. Thus between the $n$th and
$(n+1)$st endings, by \eqref{e:rate},
\[
         cD_{n+1}\le h(t)\le C D_n,\qquad
                   D_n/D_{n+1}\le(1+a_{n+1})^2 .
\]
By \eqref{e:affine-depth}, $\Theta_{\rm aff}\asymp1/h(t)$
since $\dd t/\dd r=E/N$. This proves the second estimate
by \eqref{e:prefix}.

For the first estimate $\Theta(t)\asymp t/\cx(t)$, so its
upper bound follows at once by integration. For a lower
bound we need some time at a rate comparable to the current
one. Let $M=10+\max_{i\le n+5}a_i$. Throughout the history
so far $V\le CM$ by Section~\ref{s:volume}. Hence
\[
               \cx(t)\le C M^2 Q,\qquad Q/a\le C M^k
\]
by summation in \eqref{e:time-compare} and the recurrence
for $Q/a$ preceding \eqref{e:era-growth}, allowing dependence
on the initial scale. The last fully completed step alone
contributed at least $c Q/M^{k+2}$ in depth, by
\eqref{e:choice} and \eqref{e:increments}. Its values of $h$
are comparable to $h(t)$ by comparison across two steps.
Consequently
\[
        c M^{-k-4}\le \frac{t h(t)}{\cx(t)}\le C .
\]
Use $M\le C(1+n)^2$ by \eqref{e:prefix}. Denominator growth
gives $-\log D_n\ge cn-O(1)$, and the ergodic limit is
proved in \eqref{e:log-rates} below.

At a terminal position $\cx(t)/t\to h_\infty$.
In the initial Fermi frame the equation for $w$ in
Theorem~\ref{t:launch} has $K_4$ tending exponentially to
$K_4^\infty=\diag(K_\infty,0)$ and $\mathcal D$ decaying
exponentially, by \eqref{e:tube} and the wait estimates
on the polynomial balls of \eqref{e:arrival}. Put
$b=\langle K_4^\infty w,w\rangle$. Then
\[
       b'=-2|(K_4^\infty-b)w|^2+O(e^{-ct}).
\]
Thus $b$ has a limit and the squared norm tends to zero
by integrability and uniform continuity. The limit is an
eigenvalue $\lambda$. The logarithmic derivative of $N/E$
tends to $-h_\infty+\lambda<0$ by \eqref{e:affine}.
Integration of the tail of $N/E$ gives \eqref{e:terminal-clocks}.
The argument on a normal uses $N$ alone.
\end{proof}

\subsection{The affine reading at an ending}

Only a short part of the time still to come contributes
appreciably to $\Theta_{\rm aff}$. At an ending we can
compute its leading factor, including the dependence on
the direction of the observer.

For $0\le x\le1$ set $u=1+x$ and use the model
\eqref{e:pulse} in incoming units with time $s=0$ at the
ending and the positive sign of the bracket. Its starting
value of $\tanh z$ is
$b=u(u^2+5)/(2(2u^2+1))$. At $b=1$ use the outgoing constant
state. With initial velocity $w$, solve the model velocity
equation in Theorem~\ref{t:launch}, and set
\begin{equation}\label{e:affine-factor}
  \Psi(x,w)=\frac1u\int_0^\infty
     \exp\left(\int_0^s(-h_*+k_*(v,v))\,\dd s'\right)\dd s .
\end{equation}
This is positive and continuous on the compact parameter
space by the uniform integrable bound $e^{-2s/3}$.
For a normal take $w=(0,0,0,1)$. The integrand is then
\[
               e^{-(u+1/u)s}\sqrt{\cosh(2s)+b\sinh(2s)} .
\]

Writing $w_n$ for the actual velocity at the ending in
the corresponding axes, reversing one axis for negative
bracket, we have
\begin{equation}\label{e:affine-rate}
  C_\xi D_n\Theta_{\rm aff}(t_n)
       =\Psi(x_n,w_n)+O(e^{-c\Lambda_5(Q_0+n)}) .
\end{equation}
Indeed in incoming units $\ell E/N$ at the cut is the integral
of the future $N/E$ divided by its value at the cut.
The change to original time divides this integral by the
incoming positive velocity, $u C_\xi D_n$ up to the relative
error in the proof of \eqref{e:rate}. Compare first on
$0\le s\le\Lambda_5(Q)$, contained in the outgoing part
of the step. In the velocity equation and \eqref{e:affine}
the coefficient errors are $O(e^{-c\Lambda_4(Q)})$ by
\eqref{e:physical-window}, Lemma~\ref{l:read} and
Proposition~\ref{p:angle}. The phase of the ending costs
only a polynomial in $V$. The bounded velocity derivatives
of the right hand sides cost at most $e^{C\Lambda_5(Q)}$
in the comparison. The remaining model integral has an
exponential bound, and the same is true for the actual
remainder by \eqref{e:affine-depth} at the new cut, where
$h$ is still comparable to one in these units. This proves
\eqref{e:affine-rate}.

\subsection{Distance to a different history}

Let $d_n$ be the distance in the initial metric to the nearest
disagreement in the first $n$ era lengths, taking an infimum
over $G'$. Define $d_n^{(1)}$ in the same way with the lengths
replaced by $\one_{\{a_j=1\}}$. Use the initial diameter for
an empty comparison set. For $0<v<1$, $a=\lfloor1/v\rfloor$,
write
\[
 I(v)=(1/(a+1),1/a),\qquad
 I^{(1)}(v)=
 \begin{cases}
 (1/2,1)&a=1,\\
 (0,1/2)&a\ge2 .
 \end{cases}
\]
For $J=(l,w)$ containing $v$ put
\begin{equation}\label{e:two-margins}
 M_J(v,r)=(1+rv)\min\left\{\frac{v-l}{1+rl},
                                      \frac{w-v}{1+rw}\right\}.
\end{equation}

\begin{proposition}\label{p:margins}
At almost every $\xi\in G'$, with $v=x_{n-1}$ and $r=r_{n-1}$,
\begin{equation}\label{e:margin-law}
 \begin{aligned}
       b_\xi d_n&=(1+o(1))D_{n-1}M_{I(v)}(v,r),\\
       b_\xi d_n^{(1)}&=(1+o(1))D_{n-1}M_{I^{(1)}(v)}(v,r).
 \end{aligned}
\end{equation}
The errors are relative even along approaches to an endpoint
of the comparison interval.
\end{proposition}

\begin{proof}
Let $m$ be the inverse branch with digits $a_1,\ldots,a_{n-1}$,
so $m(v)=x_0$. Composing $t\mapsto1/(a_i+t)$ gives
\[
    |m'(v)|=D_{n-1}=(q+q't)^{-2}\big|_{t=v},\qquad q'/q=r ,
\]
where $q,q'$ are successive denominators. The minimum distance
to the two endpoints of $m(J)$ is exactly $D_{n-1}M_J(v,r)$,
denoted by $\Delta$. All irrational angles in this interval
agree in the observations in question.

Just beyond either endpoint there is an interval of length
at least $c\Delta$ on which the observations differ. For the
full digits and an interior endpoint take the neighbouring
digit, of comparable interval length. For the bits the
interior endpoint is $1/2$. For an outer endpoint use $m(t)$
also for $1<t<1+1/8$ or $-1/8<t<0$. At $1+$ the preceding
digit increases by one and the next digit is at least two,
whereas on the inside it was one. At $0-$, needed only for
the nonunit bit, a preceding digit at least two decreases by
one and is followed by a unit. If the preceding digit was
one, then $1/(1+t)$ lies just above one, increasing the
digit before it by one and making the formerly unit digit
nonunit. These assertions apply for $n\ge3$. Distortion of $m$
on $[-1/8,1+1/8]$ is uniformly bounded, proving the claim.

Now take a density point of $G'$ and normal coordinates of
the initial metric there. The displacement needed to change
$x_0$ by $\Delta$ is at least $(1-o(1))\Delta/b_\xi$ by
differentiability. For any sufficiently small fixed $\delta>0$
move by $(1+2\delta)\Delta/b_\xi$ along the signed gradient
unit vector towards the nearer endpoint. A ball there of radius
$\delta\Delta/(2b_\xi)$ maps into the interval of disagreement
for all sufficiently large $n$. Here $\Delta$ tends to zero
by denominator growth. Density forces this ball to meet $G'$.
Letting $\delta$ decrease proves both assertions.
\end{proof}

\subsection{A joint distribution}

Define the measured ratios
\begin{equation}\label{e:observed-margins}
       R_n=\frac{b_\xi C_\xi d_n}{h_n},\qquad
       R_n^{(1)}=\frac{b_\xi C_\xi d_n^{(1)}}{h_n}.
\end{equation}
Let $(v,r)$ have probability measure
\begin{equation}\label{e:two-sided}
 \dd\widehat\mu(v,r)=\frac{\dd v\,\dd r}{(\log 2)(1+vr)^2},
                       \qquad 0<v,r<1 .
\end{equation}
Its first marginal is $\dd\gauss(v)=\dd v/((1+v)\log 2)$.
This extension of the Gauss measure also appears in the
statistics of cosmological billiards \cite{DL}.

\begin{theorem}\label{t:resolution}
The joint distribution of $(a_n,x_n,R_n,R_n^{(1)})$ tends to
the distribution of
\begin{equation}\label{e:limits-law}
 \left(\lfloor1/v\rfloor,Tv,
       \frac{M_{I(v)}(v,r)}{v^2 H(Tv)},
       \frac{M_{I^{(1)}(v)}(v,r)}{v^2 H(Tv)}\right).
\end{equation}
Almost surely the empirical distributions have the same limit.
In particular almost every record has all the Gauss word
frequencies and unbounded era lengths. Moreover, almost surely,
\begin{equation}\label{e:log-rates}
 \begin{gathered}
      -\log d_n,\quad -\log d_n^{(1)},\quad -\log h_n
                  \quad\text{each equal}\quad
       -\log D_n+O(\log(2+n)),\\
          -\frac1n\log D_n\ \longrightarrow\
                \hg=\frac{\pi^2}{6\log2}.
 \end{gathered}
\end{equation}
\end{theorem}

\begin{proof}
We include the mixing argument to specify the populations
for which these statements hold. The transfer operator of $T$
relative to $\gauss$ is
\[
 P f(v)=\sum_{k\ge1}\frac{1+v}{(k+v)(k+1+v)}f(1/(k+v)).
\]
The weights sum to one. Their tails $(1+v)/(k+v)$ increase
with $v$. Coupling the choices of $k$ by the same quantile
orders the inverse values oppositely to the arguments, so
$\Lip(Pf)\le\Lip(f)\Lip(P\id)$. As in \cite{Spatial},
\[
 P\id(v)=(1+v)\sum_{k\ge1}(k+v)^{-2}-1,\qquad
 -(P\id)'(v)=\sum_{k\ge1}\frac{2+v-k}{(k+v)^3}.
\]
This derivative in absolute value is strictly below one.
For $v>0$ the first two terms sum to at most
$(1+v)^{-2}+v/8<1$, and at zero the third term is negative.
By compactness the contraction factor $\rho$ is less than one.
Thus $P^j$ sends any probability density to one in $L^1$ by
approximation. In particular the Gauss map is mixing.

We will also use the following consequence. Under $\gauss$,
for integrable functions $U,V$ of separated blocks of digits
with $l$ unused digits between them,
\begin{equation}\label{e:rel-mix}
 |\mathbb E(UV)-\mathbb EU\,\mathbb EV|
              \le C\rho^l\mathbb E|U|\,\mathbb E|V| .
\end{equation}
Given a full prefix, the conditional density of the tail
relative to $\gauss$ has uniformly bounded logarithmic
derivative by the formula for $m'$. Its Lipschitz norm is
therefore uniformly bounded. Apply $P^l$ and integrate over
prefixes, also when $l=0$.

The transformation $(v,r)\mapsto(Tv,1/(\lfloor1/v\rfloor+r))$
preserves \eqref{e:two-sided} by substitution. It is mixing by
\eqref{e:rel-mix} on finite blocks of past and future digits.
Changing the initial $r$ anywhere in $[0,1]$ changes its $j$th
iterate by at most $C2^{-j}$ by denominator growth. Thus for
$x_0$ of any absolutely continuous distribution and $r_0=0$,
the pair $(x_{n-1},r_{n-1})$ has limiting law
$\widehat\mu$, also empirically almost surely. Indeed first
sample $r_0$ from the corresponding conditional distribution
in \eqref{e:two-sided} and use mixing and the ergodic theorem.
Theorem~\ref{t:alternative} gives precisely the required absolute
continuity. Apply \eqref{e:rate} and \eqref{e:margin-law}.
The maps in \eqref{e:limits-law} are continuous off a null
set. Relative errors can first be removed on compact ranges,
then by tightness. This proves the two distributional statements.
Words are read on ordinary intervals with null boundaries.

Finally $-\log D_n$ is the sum of $-2\log v$ over the first
$n$ iterates, with mean per term $\hg$ by expansion of
$(1+v)^{-1}$. The full digit margin divided by $v^2$ is
comparable to $\min(Tv,1-Tv)$ by the inverse branch formula.
The bit margin is no smaller and divided by $v^2$ is
$O(1/v)$. The probabilities of $v<n^{-2}$ or
$\min(Tv,1-Tv)<n^{-2}$ are summable in the stationary law.
This proves \eqref{e:log-rates} by absolute continuity.
\end{proof}

\subsection{Predicting the future after a chosen era}

An observer may decide when to start a new count from what has
already happened, for instance after the first era of length
at least a thousand. How long does the new count remember that
choice? We give an estimate for the entire sequence remaining
after a gap. It also measures how much of the initial position
one can retain in this experiment.

Write $\mathbf a$ for the digit sequence and $\mathbf a^{\rm G}$
for an independent sequence with the stationary Gauss law.
Let $N$ be any almost surely finite stopping time for the digits,
allowing also knowledge of $\xi_2,\xi_3$ from the start,
with $N\ge r$, where $r$ is the prescribed run of ones in
Section~\ref{s:volume}. Put $W=(a_1,\ldots,a_N)$ and
$V_l=(a_{N+l+1},a_{N+l+2},\ldots)$.

\begin{theorem}\label{t:stopped-mix}
On a population $G'$ as above, the total variation distance
between the laws of
\[
   (\xi_2,\xi_3,W,V_l)\quad\text{and}\quad
   (\xi_2,\xi_3,W,\mathbf a^{\rm G})
\]
tends to zero as $l\to\infty$, uniformly in $N$. One can
also include the event that $\xi_1$ belongs to an interval
chosen measurably from the other four entries. The error in
probability is bounded by
\begin{equation}\label{e:stopped-mix}
             C\big(1-m_d(G')+e^{-cQ_0^{2\zeta}}+e^{-cl}\big)
\end{equation}
with constants independent of the datum and of the population.
Thus on the populations of Theorem~\ref{t:alternative} with
null terminal set the bound is $C(e^{-cQ_0^{2\zeta}}+e^{-cl})$.
\end{theorem}

\begin{proof}
At fixed $\xi_2,\xi_3$ represent the stopping rule after
the $r$ ones by disjoint
continued fraction cylinders $C_w$ in the variable $x_r$.
They need only cover the sampled law almost surely. In estimates
on a larger set use zero outside their union.
First integrate the two tests against
initial volume on $|\cos\xi_1|\ge t$, $\sigma\le t\le1$,
reading digits from $Y$. On each of a bounded number of
intervals the change to $x_r$ is monotone. The inverse branch
from $x_r$ to $Y$ has derivative comparable in absolute value
to $\lambda$ and second derivative $O(\lambda)$, by bounded
distortion. Hence by \eqref{e:linear-angle} the resulting
density relative to $\gauss$ is bounded by $C/t$ with
H\"older seminorm at most $C/t^3$ of order $\alpha_*$ on
its interval. Indeed the change back to $\xi_1$ costs $C/t$
in Lipschitz norm, and inversion of the normalized slope
costs $C/t^2$. The initial volume density has bounded $C^1$
norm. The same estimates apply with any fixed smooth weight,
allowing its norm in the constant.

For a fixed possible future $z\in(0,1)$, read its digits and
perform the test with this future on $C_w$. The resulting
function $f_{w,z}$ of $x_r$ is the preceding density restricted
to at most a bounded number of intervals, by monotonicity.
Write $p_w$ for the length of $w$ after the prescribed ones.
The difference of the two integrals is the integral over
$\dd\gauss(z)$ of
\[
  \sum_w \left[
      P^{p_w+l}(\one_{C_w} f_{w,z})(z)
           -\int_{C_w} f_{w,z}\,\dd\gauss\right].
\]
This formula follows directly by change of variables on inverse
branches, including when the test depends on $z$.

Take $j=\lfloor l/2\rfloor$. Subdivide $C_w$ by the next $j$
digits and replace the function by a constant on each subinterval.
These intervals have length at most $C2^{-j}|C_w|$.
Each contributes to the transfer after $p_w+j$ steps with a
weight bounded in Lipschitz norm by a constant times its length,
as in \eqref{e:rel-mix}. Thus the error at that time in supremum
norm is bounded by $C t^{-3}|C_w|2^{-\alpha_*j}$, counting
separately the bounded number of intervals meeting a cutoff.
The replacement has transferred Lipschitz norm at most
$C |C_w|/t$. Apply the contraction for the remaining $l-j$
steps and sum using $\sum_w|C_w|\le1$. We obtain a bound
$C t^{-3}e^{-c'l}$ independent of the stopping rule.

Take $t=\max(\sigma,e^{-c'l/4})$. The omitted strips cost
$O(t)$. Restricting to $G'$ and normalizing changes either
integral by $O(1-m_d(G'))$, proving \eqref{e:stopped-mix}.
For convergence on a fixed $G'$ approximate its normalized
indicator in $L^1(m_d)$ by smooth weights supported on
$|\cos\xi_1|>\sigma/2$, where the same proof with fixed
$t=\sigma/2$ applies. The approximation costs its $L^1$ error
for both bounded tests, uniformly in $N,l$.
\end{proof}

\subsection{Measuring resolution on the launch surface}
\label{s:launch-resolution}

One can do the same experiment by moving the launch point,
or by varying position and momentum together. Use the
positive volume sets in part 3 of Theorem~\ref{t:smooth-beam}
or case 2 of Theorem~\ref{t:canonical}. Measure distances
in the initial metric on positions or in any fixed smooth
Riemannian metric on phase space, respectively.

\begin{corollary}\label{t:launch-resolution}
The launches in these theorems can be chosen so that, on
any measurable subset of positive volume with oscillating
records, \eqref{e:margin-law}, Theorem~\ref{t:resolution}
and the fluctuation and arclength laws of
Sections~\ref{s:fluctuations} and \ref{s:lengths} hold
for the launch distances. Here $b_\xi$ in the calibration
is the norm of the differential of $x_0$ in the chosen
launch metric. Use $h_n$ at the actual ending. Both
readings in \eqref{e:two-clocks} have the same law of
large numbers as on the corresponding normals.
\end{corollary}

\begin{proof}
In choosing the sets intersect the limiting positions
with $G$ of Theorem~\ref{t:alternative}. The extra volume
loss can be made arbitrarily small by the bi-Lipschitz
map on positions or the canonical change of variables
and bounded range of terminal momenta. The geodesics
satisfy \eqref{e:arrival}, so the readings and calibration
apply on them. In the launch variables $x_0$ is the
composition of $1/Y$ with the map to limiting position.
It has a $C^1$ extension with nonzero differential
by Sections~\ref{s:beam-fixed} and \ref{s:phase}.
The proof of \eqref{e:margin-law} at density points works
in either dimension with this differential. Volume induces
an absolutely continuous law of $x_0$, which together
with the estimates along the geodesics is all that the
following distributional proofs require.
\end{proof}
\section{Fluctuations and very long eras}\label{s:fluctuations}

There is a distinction between the clocks in
\eqref{e:log-rates} that a common exponential rate does not
resolve. In units of the contraction rate, the distance for
the full record stays bounded at almost every position.
The distance for a single bit has extremes of order the
\emph{number} of eras. The following joint law gives their
heights and the reading at each extreme. We continue to use
any of the populations $G'$ of Section~\ref{s:resolution}.

\begin{theorem}\label{t:extremes}
For each of $L_j=-\log h_j,-\log d_j,-\log d_j^{(1)}$, form the
continuous path with values $(L_j-j\hg)/\sqrt n$ at $j/n$,
$1\le j\le n$, starting at zero and interpolating linearly.
All three paths converge jointly in law in $C[0,1]$ to the
same $\sigma_{\rm G}$ times standard Brownian motion, where
$\sigma_{\rm G}>0$ is given by \eqref{e:variance}.

Independently of this limiting path let $\mathcal P$ be a
Poisson process of points $(s,z,x)$ with intensity
\begin{equation}\label{e:intensity}
       \frac{\dd s\,\dd z\,\dd x}{(\log 2)z^2},\qquad
                    0<s,x<1,\quad z>0 .
\end{equation}
Jointly with the paths we have the following convergence of
point measures away from zero in the second coordinate,
\begin{equation}\label{e:marks}
 \sum_{j=1}^n \delta_{(j/n,a_j/n,x_j,R_j,R_j^{(1)}/n)}
 \ \Longrightarrow\
 \sum_{(s,z,x)\in\mathcal P}
        \delta_{(s,z,x,\,\min(x,1-x)/H(x),\,z/H(x))}.
\end{equation}
In particular for $w>0$,
\begin{equation}\label{e:max}
 \lim_{n\to\infty}\mathbb P\!\left(\max_{j\le n}R_j^{(1)}\le n w\right)
       =\exp\left(-\frac1{w\log 2}\int_0^1\frac{\dd x}{H(x)}\right).
\end{equation}
The number of passages up to the $n$th ending satisfies jointly
\begin{equation}\label{e:stable}
 \begin{aligned}
 \frac1n\sum_{j=1}^n a_j - \int a_1\one_{\{a_1\le n\}}\,\dd\gauss
 &\ \Longrightarrow\
 \lim_{\delta\downarrow0}
   \left(\sum_{\mathcal P,\,z>\delta}z-
                              \frac{\log(1/\delta)}{\log2}\right).
 \end{aligned}
\end{equation}
\end{theorem}

For the stable law of the digit sum see Hensley \cite{Hensley},
and for extreme digits see Ghosh, S{\o}lund Kirsebom and Roy
\cite{GKR}. We give the joint argument to retain the spatial
and curvature measurements at each large digit and to prove
their asymptotic independence from the path fluctuations.

\begin{proof}
Start with $x_0$ distributed by $\gauss$. For
$f(v)=-2\log v-\hg$, $Pf$ is Lipschitz by differentiation of
the branch series. The sum $b=\sum_{i\ge1}P^i f$ converges in
Lipschitz norm. Thus $g=f+b-b\circ T$ satisfies $Pg=0$. Put
\begin{equation}\label{e:variance}
       \sigma_{\rm G}^2=\int g^2\,\dd\gauss
         =\int f^2\,\dd\gauss+2\sum_{i\ge1}\int f P^i f\,\dd\gauss .
\end{equation}
Indeed the sums of $f$ and $g$ differ by a bounded term,
the correlations on the right are summable and successive
$g$'s are orthogonal. Zero variance would make $f$ bounded.

Write $S_m$ for the sum of $m$ successive $f$'s. We have
$\mathbb E S_m^4\le C m^2$. For small real $t$,
$P e^{tg}\le1+C t^2$ by the uniform bound on
$P(g^2e^{|g|/4})$, using $\sum k^{-3/2}\log^2(2+k)<\infty$.
Successive conditioning on the future gives
$\mathbb E e^{t S_m}\le\exp(C|t|+C m t^2)$. Use both signs
of $t=c/\sqrt m$. The fourth moment bound implies tightness
of the interpolated paths, since the fourth moment of an
increment is at most $C|s-s'|^2$, also by linearity inside
one mesh interval.

For the large digits the exact joint law of $a_j=k$ and
$x_j\in\dd x$ is
\begin{equation}\label{e:large-digit}
                  \frac{\dd x}{(\log2)(k+x)(k+1+x)} .
\end{equation}
For any $\delta>0$, two events $a_i,a_j>\delta n$ at different
indices have joint probability $O_\delta(n^{-2})$ by
\eqref{e:rel-mix}. We prove joint convergence for the paths
of sums of $f$ and the first three coordinates of
\eqref{e:marks}. Test finitely many path increments by
characteristic functions and the points by a nonnegative
continuous Laplace test $\psi$, supported in $\delta\le z\le A$.

Divide the indices into blocks of length $m=\lfloor n^{1/3}\rfloor$
separated by $3l$ indices, $l=\lceil C_0\log n\rceil$.
Discard the gaps, the last incomplete block and the blocks
straddling a tested time. These $o(n)$ terms are negligible
by \eqref{e:large-digit} and the variance bound $C$ times
the number of discarded terms, by absolute summability of
correlations. Replace each $f$ and $x_j$ by a function of
the digit at that index and the next $l$ digits, with
uniform error $O(2^{-l})$. For $f$ use $2\log(a_j+x_j)-\hg$.
The total error tends to zero, by uniform continuity of $\psi$
and the bounded expected number of points in its support.
By \eqref{e:rel-mix} the expectation of the product of the
block tests now differs from the product of the expectations
by $O((n/m)\rho^l)=o(1)$ for large $C_0$. Undo the finite
approximations inside the expectations with the same error
bounds.

Within one block the path factor with fixed coefficient $t$
has expectation
\[
        1-\frac{t^2 m}{2n}(\sigma_{\rm G}^2+o(1))
                               +O((m/n)^{3/2})
\]
by the second and fourth moments. The point factor has
expectation
\[
  1+\sum_{j\ {\rm in\ block}}\mathbb E
         \left(e^{-\psi(j/n,a_j/n,x_j)}-1\right)+O_\delta((m/n)^2)
\]
by the two-event bound. Applying H\"older's inequality to the
two deviations from one bounds their expected product by
$O_\delta((m/n)^{5/4})$. Use the fourth moment for the path
and the probability of any large digit for the point factor.
The total error over the blocks tends to zero. Multiplying and using
\eqref{e:large-digit} as a Riemann sum gives the independent
Gaussian increments and Poisson law \eqref{e:intensity}.
The probability of a digit above $An$ is $O(1/A)$.

These two limits hold for any absolutely continuous initial
law. For a fixed initial density discard the first $k$ terms,
whose contribution tends to zero for fixed $k$. The remaining
density is arbitrarily close in $L^1$ to one when $k$ is
large. The time shift $k/n$ is harmless by tightness. Apply
this to $G'$, then use \eqref{e:log-rates} for the three
paths. For the marks, as $a=\lfloor 1/v\rfloor\to\infty$,
uniformly in $r$,
\[
 \frac{M_{I(v)}}{v^2}=\min(Tv,1-Tv)+O(1/a),\qquad
 \frac{M_{I^{(1)}(v)}}{v^2}=a+O(1).
\]
By \eqref{e:margin-law} and \eqref{e:rate} this proves
\eqref{e:marks}. Since $R_j^{(1)}\le C a_j$ eventually almost
surely, the void probability for $z>w H(x)$ gives
\eqref{e:max}.

Finally restrict the sum in \eqref{e:stable} to $a_j>\delta n$,
centring only the terms with $\delta n<a_j\le n$. The point
limit gives the right side at cutoff $\delta$ by
\eqref{e:large-digit}. The omitted centred sum divided by $n$
has variance under $\gauss$ at most
$C(\delta+\log^2(2+n)/n)$ by \eqref{e:rel-mix} and
\eqref{e:large-digit}. This also gives negligibility in
probability for each absolutely continuous initial law.
The compensated Poisson integral below one converges in
$L^2$ by \eqref{e:intensity}. This proves \eqref{e:stable}.
\end{proof}

\subsection{Reading the era number from a clock}

For either reading in \eqref{e:two-clocks}, let $M_j$ be
the number of completed eras when the reading first reaches
or exceeds $\exp(j\hg)$. Take the normals or a measurable
choice of associated geodesics as in Section~\ref{s:lengths}.
The readings need not be monotone.

\begin{corollary}\label{t:inverse-clock}
Almost surely $M_j/j\to1$ for both clocks. Interpolate the
values $(M_j-j)/\sqrt n$ as in Theorem~\ref{t:extremes}.
Jointly with all the limits there, the paths for the two
counts converge to $-\sigma_{\rm G}/\hg$ times the
\emph{same} Brownian motion. The limit in \eqref{e:stable}
is unchanged if the sum counts all passages up to either
of the two first hitting times for $j=n$.
\end{corollary}

\begin{proof}
Write $L_k=-\log D_k$. By continuity at a first hit and
\eqref{e:continuous-era},
\[
          L_{M_j}=j\hg+O(\log(2+M_j)).
\]
Since $M_j\to\infty$, the ergodic limit gives $M_j/j\to1$.
In particular $\max_{j\le n}|M_j-j|/n\to0$. The centred
paths for $L_k$ in the proof above are tight also on
$[0,2]$, by using $2n$ terms. Their uniform modulus in
probability shows that
\[
   \max_{j\le n}
      \frac{|\hg(M_j-j)+(L_j-j\hg)|}{\sqrt n}
                                   \longrightarrow0
                                  \quad\text{in probability}.
\]
The number of terms changed in the passage sum, counting
also a possible incomplete era, is therefore at most
$K\sqrt n+1$ with arbitrarily high probability for large
$K$. Under $\gauss$ the probability of a digit bigger
than $n$ within that window around $n$ is $O_K(n^{-1/2})$
and the expected truncated sum is $O_K(\sqrt n\log n)$.
Divide by $n$ and use absolute continuity.
\end{proof}
\section{What a long era leaves in the Weyl curve}\label{s:lengths}

A very long era has many weak transitions. Its most prominent
feature in the speciality index occurs just \emph{before}
these transitions, at the end of the preceding era. We relate
the two consecutive lengths of the observed curve to the
same large digit that appears in the spatial resolution
experiment.

Use again any population $G'$ of Section~\ref{s:resolution}.
We can take the normals or any measurable choice of associated
geodesics with initial energy one. For fixed initial velocity
such choices exist by the compact graph in
Section~\ref{s:free-comparison}, for example by successively
taking the first intersecting closed box in nested subdivisions
of the launch coordinates. All asymptotic errors below are
uniform over the geodesics at each label.

\subsection{Sampling by passages}

Let $u_l$ be the incident ratio at passage $l$, and
$J_n=\sum_{j\le n}a_j$. One may use the model ratio or
recover it by inverting the first value of \eqref{e:readings}.
The latter is strictly increasing from $-\infty$ to zero,
with inverse derivative bounded by a polynomial in $V$
at the model value. For almost every label and every
continuous compactly supported $f$ on $[1,\infty)$,
\begin{equation}\label{e:passages-density}
   \frac1n\sum_{l=1}^{J_n} f(u_l)\longrightarrow
            \frac1{\log2}\int_1^\infty f(u)\frac{\dd u}{u}.
\end{equation}
In fact era $j$ contributes the values $f(k+x_j)$ for
$1\le k\le a_j$, up to vanishing errors by
Proposition~\ref{p:angle} and Lemma~\ref{l:read}. Only
boundedly many terms per era can meet a fixed compact set.
Apply the ergodic theorem, summing \eqref{e:large-digit}
over $a_j\ge k$ to get the density
$1/((k+x_j)\log2)$. A countable dense family of tests on
compact intervals suffices.

Thus every open interval of ratios recurs, but the fraction
of passages in any fixed bounded interval tends to zero.
Indeed $J_n/n\to\infty$ by taking larger compact sets in
\eqref{e:passages-density}. An incomplete era adds a bounded
number of visits to each bounded interval. In the spacetime
normalization of Proposition~\ref{p:models} every member of
the family, including both endpoints, therefore occurs as
a subsequential limit. A fraction tending to one of the
passages lies in any given neighbourhood of the flat limit
on compact sets.

\subsection{Two different length scales}

Write $\sigma_i(n)$ for the arclength in \eqref{e:two-curves}
at the $n$th ending, setting $\sigma_i(0)=0$. Put
\[
   D_j^{\rm arc}=\sigma_0(j)-\sigma_0(j-1),\qquad
   M_j^{\rm end}=\SI\ \text{at ending }j,\qquad
   C_*=\frac{9\sqrt3\,\pi}{8},\qquad
   \chi=\frac23+\frac{\sqrt3}{4\pi}.
\]
For the rational function $\mathcal R(r)$ in \eqref{e:ratio}
define
\begin{equation}\label{e:model-arc}
   A_i(u)=\int_0^\pi
      \frac{u|\mathcal R'(-u e^{i\theta})|}
                 {(1+|\mathcal R(-u e^{i\theta})|^2)^i}\,\dd\theta,
    \qquad
   \mu_*=\frac1{\log2}\int_1^\infty A_1(u)\frac{\dd u}{u}.
\end{equation}

\begin{theorem}\label{t:arcs}
Almost surely $\sigma_1(n)/n\to\mu_*\in(0,\infty)$.
The vector of centred paths for $-\log d_j$ and $\sigma_1(j)$,
with respective rates $\hg,\mu_*$ and scaling as in
Theorem~\ref{t:extremes}, tends to a two dimensional Brownian
motion with positive definite covariance. The same first
coordinate works for the other two logarithms there.

Jointly, the point limit in \eqref{e:marks} holds with
the following additional marks, omitting $j=1$,
\begin{equation}\label{e:arcs-marks}
 \left(\frac{M_{j-1}^{\rm end}}{n^3},
       \frac{D_{j-1}^{\rm arc}}{n^3},\frac{D_j^{\rm arc}}{n^3}\right)
 \quad\longmapsto\quad
     z^3\left(\frac{27}{32},\,\chi C_*,\,(1-\chi) C_*\right).
\end{equation}
The Poisson process is independent of the Brownian motion.
The total length has the joint limit
\begin{equation}\label{e:stable-arc}
 \frac{\sigma_0(n)}{n^3}\ \Longrightarrow\
 Y_* = C_*\sum_{(s,z,x)\in\mathcal P}z^3,\qquad
 \mathbb E e^{-\lambda Y_*}
   =\exp\left(-\frac{\Gamma(2/3)}{\log2}
                                (C_*\lambda)^{1/3}\right).
\end{equation}
In particular the stable variables in \eqref{e:stable}
and \eqref{e:stable-arc} use the same points.
\end{theorem}

\begin{proof}
The eigenvalue ratio in \eqref{e:ratio} runs from
$\theta=\pi$ to zero around a semicircle. Consequently
\eqref{e:model-arc} gives the full model variation.
The difference between true variation and model variation
is summable over the record. Indeed include the entire
pulse, using the exponential tails beyond the two wings,
and integrate the $C^1$ errors of Lemma~\ref{l:read} over
the polynomial duration in local units. The waits also
give a summable contribution as in the proof of
\eqref{e:var-compare}. Replacing the incident ratio by its
exact iterate costs only polynomial factors in $V$ times
the error in Section~\ref{s:angle}. The argument applies
separately on each side of an ending since the phase of
the cut has this accuracy as well. Adding the elapsed time
coordinate to the curve costs at most the whole lifetime,
uniformly bounded by the proof of \eqref{e:affine-depth}.

For large $u$ both $A_i$ are $O(u^{-2})$ with derivatives
$O(u^{-3})$ by the rational formula. The integrand for
$A_1$ is Lipschitz on compact intervals even at $u=1$,
by using $1/\mathcal R$ near a pole. Put
\[
 B(x)=\sum_{k\ge1}A_1(k+x),\qquad
                 G_*(x)=B(x)-B(1/x).
\]
Then $B'(x)=O(x^{-2})$ almost everywhere at infinity, so
$G_*$ extends to a Lipschitz function on $[0,1]$ with
$G_*(0)=B(0)>0$ and $G_*(1)=0$. A whole era contributes
$B(x_j)-B(1/x_{j-1})$ in the model. At the final cut the
missing part is bounded. Thus
\begin{equation}\label{e:spherical-sum}
    \sigma_1(n)=\sum_{j=0}^{n-1}G_*(x_j)+O(1),
                  \qquad \int G_*\,\dd\gauss=\mu_* .
\end{equation}
The integral is obtained by the same summation as in
\eqref{e:passages-density}. This proves the almost sure
limit.

Use the proof of Theorem~\ref{t:extremes} with every real
linear combination of $f$ there and $G_*-\mu_*$, allowing
a different combination for each tested path increment.
The second observable is bounded and Lipschitz, so the
same moment bounds, digit approximations and block proof
apply. The covariance is the matrix version of
\eqref{e:variance}. If a combination had zero variance
it would be $b\circ T-b$ with $b$ Lipschitz, identically
on each open branch by continuity. Unboundedness of $f$
forces its coefficient to vanish. A remaining nonzero
combination would make the average of $G_*$ on every
periodic orbit equal to $\mu_*$. Let $k\to\infty$ first
for the repeated digit $k$, then for the repeated pair
$k,1$. These averages tend to $G_*(0)$ and
$(G_*(0)+G_*(1))/2$, which differ.

For the planar variation there is a pole at
$r_*=-e^{i\pi/3}$. Put $u=1+x$ and $y'=\theta-\pi/3$.
The leading coefficient of $\mathcal R$ as a cubic pole
in $r/r_*-1$ has modulus $3\sqrt3/4$. Since
$r/r_*-1=x+i y'+O(x|y'|+|y'|^2)$, the planar integrand
near this point is
\[
 \frac{9\sqrt3}{4}(x^2+(y')^2)^{-2}
                        +O\big((x^2+(y')^2)^{-3/2}\big).
\]
The full integral is $C_*x^{-3}+O(x^{-2})$. At the ending
$\cos\theta=u/2$, so $y'=-x/\sqrt3+O(x^2)$. The fraction
of the leading integral already traversed is
\[
    \frac2\pi\int_{-1/\sqrt3}^{\infty}
                        \frac{\dd v}{(1+v^2)^2}=\chi .
\]
This is the reason for the two marks in neighbouring eras.
All the transitions with $u\ge2$ in any one era contribute
only a bounded length. Since $1/x_{j-1}=a_j+x_j$, we obtain,
for $j\ge2$,
\begin{equation}\label{e:arc-pair}
 \begin{aligned}
   M_{j-1}^{\rm end}
       &=\tfrac{27}{32}a_j^3+O(1+a_j^2),\\
   D_j^{\rm arc}
       &=C_*\big((1-\chi)a_j^3+\chi a_{j+1}^3\big)
                          +O(1+a_j^2+a_{j+1}^2).
 \end{aligned}
\end{equation}
The first line uses \eqref{e:readings}. The second uses
the portion after the previous ending and the portion
before the present one.

For each $\delta>0$ the probability of adjacent digits
both larger than $\delta n$ among the first $n+1$ tends
to zero by \eqref{e:rel-mix}. Equivalently the neighbours
of digits larger than any fixed multiple of $n$, divided
by $n$, tend to zero in probability, by the same bound
with two thresholds. This proves \eqref{e:arcs-marks}
from \eqref{e:marks}. For the sum, the first and last
boundary terms divided by $n^3$ tend to zero in probability.
The quadratic errors divided by $n^3$ have expectation
$O(K/n)$ under $\gauss$ with digits truncated at $Kn$,
with probability $O(1/K)$ of exceeding that cutoff.
The cubic terms at digits below $\delta n$ have normalized
expectation $O(\delta^2)$. The estimates of negligibility
transfer by absolute continuity. Thus the same point limit
gives \eqref{e:stable-arc}. The Laplace transform follows
by integrating $1-e^{-\lambda C_* z^3}$ against
\eqref{e:intensity}.
\end{proof}

If an observer can record a prescribed length $S$ of curve,
let $N_i(S)$ count the completed eras. The spatial resolution
needed at that length satisfies
\[
 \frac{-\log d_{N_1(S)}}{S}\longrightarrow \frac{\hg}{\mu_*}
       \quad\text{almost surely},\qquad
 \frac{-\log d_{N_0(S)}}{S^{1/3}}
                 \ \Longrightarrow\ \hg\,Y_*^{-1/3}.
\]
Indeed $\{N_i(S)\ge n\}=\{\sigma_i(n)\le S\}$. For $i=0$
take $n=\lceil t S^{1/3}\rceil$ at continuity points of
the limiting law. In both cases use \eqref{e:log-rates}
along the resulting indices, which tend to infinity almost
surely. The two statements hold also with the one-bit
distance.
\contentspart{Spatial returns on the same initial surface}
\section{Following a transition in space}\label{s:strips}

For a typical datum the four conditions of
Section~\ref{s:terminal-tube} exclude a last passage.
We now look for passages for \emph{every} datum in the
neighbourhood. The starting observation is that an observer
can change the origin of a count by moving in space.
Imagine a family of Kasner regions connected by strips,
with one Bianchi II transition spread across each strip.
At one end we can start the evolution before the transition,
at the other end after it. If a path returns to the same
region after crossing several strips, how can a finite count
be consistent all along the path?

We first construct the strips. The consistency question will
require following the evolution even at positions where
the growing bracket vanishes.

\subsection{A finite family of connections}

Use a compact set $I\Subset(1,2)\cup(2,\infty)$ and the
subtraction $F$ of \eqref{e:map}. On a strip let $x$ run
from $-2$ to $2$. Choose a smooth $\theta$ from $0$ to
$\pi$, constant outside $(-1,1)$, increasing in that
interval, with $\theta=e^{-1/(1+x)}$ near $-1$ on the
inside and $\pi-\theta=e^{-1/(1-x)}$ near $1$.
In \eqref{e:pulse} normalize the trace at each position to
$-1$. This gives
\begin{equation}\label{e:strip}
 \begin{aligned}
 w&=u\cos\theta(x),\qquad H=1+u^2+w,\\
 k&=H^{-1}\diag(w,-1-w,-u^2-w),\qquad
                  B_{11}=\pm 2u\sin\theta(x)/H .
 \end{aligned}
\end{equation}
The remaining components of $B,s$ vanish. On the two
constant parts the ordered parameters are $u$ and $F(u)$.

\begin{proposition}\label{p:strips}
There is a $\delta_I>0$ with the following property.
Take a finite directed bipartite graph of total degree at
most four at each vertex, allowing parallel edges.
To each edge $e$ assign an
angle $u_e\in I$ and either sign. At a vertex require all
incident end angles, $u_e$ at a source and $F(u_e)$
at a target, to be within $\delta_I$ of a common $v$.
For sufficiently large $R$ as in \eqref{e:torus-scales},
put $P=R^{1/8}$. There exist analytic vacuum data as in
Section~\ref{s:reserve} with the following additional
properties inside $|\cos\xi_1|<\sigma/4$.
\begin{enumerate}
 \item Each edge has a strip with coordinates $(x,Z,Y)$,
 $Y$ periodic, on which $W$ agrees with \eqref{e:strip}
 to $O(P^{-1})$, with $u=u_e+Z-Z_e$. The range of $Z$
 includes the inverse images of the $4\delta_I$
 neighbourhoods of both end angles under the respective
 parameter functions.
 \item At each vertex there is a box in which the limiting
 Kasner parameter is a submersion. For $|u-v|\le2\delta_I$
 its level disk connects to the corresponding levels at
 all incident ends by a finite chain of submersion charts
 with open overlaps on the disks. Along the connections
 $W$ differs by $O(P^{-1})$ from a smooth Kasner field
 in a suitable frame, with $B=s=0$ in the limit.
 \item In the indicated coordinates $D=O(P^{-1})$.
 The estimates hold in any prescribed fixed finite
 differentiability, with margins for perturbation in
 the vacuum constraints. The inverse matrices and
 coordinate changes cost at most fixed powers of $P$.
\end{enumerate}
\end{proposition}

\begin{proof}
We give the construction in physical coordinates
\[
     y=R\xi_3,\qquad z=R(\xi_1-\pi/2),\qquad r=R\xi_2,
       \qquad Z=z/P^2,\quad t'=r/P^2,\quad Y=y/P^3 .
\]
Before the final analytic approximation, all changes to the
flat background metric lie
in $|Z|<C$ for a constant depending on the finite graph.
The supports of the different strips are separated in $Z$.
For an edge directed from left to right put $x=r/P$ and
for one from right to left put $x=-r/P$.

\medskip\noindent\emph{Solving the momentum constraint.}
Consider a metric $g$ and a trace free tensor $S$ in its
displayed orthonormal coframe,
\begin{equation}\label{e:strip-g}
 g=(\dd y+\mathcal A\,\dd z)^2+m^2\dd z^2+\dd r^2,\qquad
 S=\begin{pmatrix}-a-b&0&0\\0&a&d\\0&d&b\end{pmatrix}.
\end{equation}
For now the coefficients depend only on $r,z$. With
$n=\mathcal A_r/m$, the sole bracket is
$[e_2,e_3]=n e_1+(m_r/m)e_2$. The connection formula
in \eqref{e:R} yields
\begin{equation}\label{e:strip-tt}
 \Scal_g=-n^2/2-2m_{rr}/m,\qquad
 \Div_g S=0\ \Longleftrightarrow\
 \begin{cases}
     (m^2d)_r=-m a_z,\\
     (mb)_r=m_r a-d_z .
 \end{cases}
\end{equation}
The variation of $m$ lets $b$ pass through zero. Set
\begin{equation}\label{e:strip-input}
 \begin{aligned}
 a_0&=(u^2-2-2w)/3,& b_0&=(1-2u^2-2w)/3,\\
 m&=\exp\!\left(-\frac{2w}{3(u^2-1)}\right),&
 n&=H^{1/3}B_{11}.
 \end{aligned}
\end{equation}
Then $a_0-b_0=u^2-1$ and $(m b_0)_r=m_r a_0$.
The diagonal tensor with these entries is $H(k+I_3/3)$.
Since $1-\tr k^2=B_{11}^2/2$, $\Phi=H^{1/6}$ satisfies
\begin{equation}\label{e:strip-root}
      -n^2\Phi/2+2\Phi^5/3-|H(k+I_3/3)|^2\Phi^{-7}=0.
\end{equation}

Extend $u$ over the gaps in $Z$ in a compact subinterval
of $(1,\infty)$, cutting $w$ and $n$ to zero there, with
$|w|\le u$. Only $|r|<P$ is used for variation in $r$,
and $n=0$ outside it. Reserve also a straight interval
with $u$ constant and $w=n=0$ for connecting the ends.
Where $w=n=0$ beyond all strips, $m=1$ and $b_0<0$.
Interpolate $(a_0,b_0)$ there, in $Z$ alone, to
\[
           (a_*,b_*)=(S^0_{11},S^0_{22})
\]
of \eqref{e:free-seed}. We have $a_*>0,\ b_*<0$.
In the cyclic order of \eqref{e:strip-g} this gives
exactly the original constant tensor. Place a reflected
copy in $Z$ so all four functions are even.
Throughout, where $|b_0|$ is small, $a_0$ is uniformly
positive. All fixed derivatives in $(r/P,Z)$ are bounded.

Here is a compact correction which allows the two tensor
fields to agree exactly outside a narrow band. Start at
$r=0$ with $b=b_0$, $d=\mathcal A=0$. For small fixed
$t_0>0$ take $\tilde a=a_0$ for $|t'|\le t_0$, interpolating
to $a_*$ by $|t'|=2t_0$ with a convex cutoff in $t'$.
Write $m_\pm$ for the end values of $m$.
On each side add $\chi_\pm(t')g_\pm(Z)$ to $\tilde a$,
where $\chi_\pm$ has signed integral one from $0$ to
$\pm\infty$, support in $3t_0<\pm t'<K t_0$ and
supremum at most $C/(K t_0)$, $K$ large. Use
\begin{equation}\label{e:strip-compact}
 g_\pm'(Z)=-m_\pm(Z)^{-1}\int_0^{\pm\infty}
          m(P^2 v,P^2 Z)\,\partial_Z\tilde a(P^2 v,P^2 Z)\,\dd v .
\end{equation}
The right side is odd and compactly supported, so we
can take compactly supported primitives. Replacing the
inner interval $|r|<P$ by the corresponding end values
changes the integral by $O(P^{-1})$,
also with any fixed number of $Z$ derivatives. Thus
$g_\pm$ is a fixed $O(t_0)$ multiple of $a_{0,\pm}-a_*$
up to $O_{\rm graph}(P^{-1})$. Choose $K$ so large that
the correction has absolute value below $a_*/2$.
By \eqref{e:strip-tt}, $d$ vanishes for $|t'|\ge Kt_0$.
There $b,\mathcal A$ are independent of $r$.
Integrate $\mathcal A_r=mn$ and the two equations
\eqref{e:strip-tt}, then reflect evenly at $r=\pm\pi R/2$,
oddly for $d$. This gives smooth periodic tensors, with
the desired constant values outside $|Z|<C$.

On the strip integration gives, in $(x,Z,Y)$,
\begin{equation}\label{e:strip-accuracy}
                  d=O(P^{-1}),\qquad b-b_0=O(P^{-2}).
\end{equation}
Indeed subtract $(m b_0)_r=m_r a_0$ in the second equation.
Each integral over length $O(P)$ with one $z$ derivative
costs $O(P^{-1})$. Globally the analogous bounds are
$O(Kt_0)$ and $O(K^2t_0^2)$, since $m_r(a-a_0)=0$.
All hold with fixed $Z$ derivatives. Take $t_0$ small
after $K$. If $|b|$ is small, positivity of $a$ now
follows from the lower bound for $a_0$, the interpolation
and the bound on the correction. Thus $|S|$ is bounded
above and away from zero.

\medskip\noindent\emph{Connecting the ends.}
For $\pm r>P$ on the original half of the period, the
coordinates
\[
         (Y_f,Z_f,t')=P^{-2}
         \left(y+\int^z\mathcal A\,\dd z,\ \int^z m\,\dd z,\ r\right)
\]
make the metric $P^4$ times Euclidean. The integrals
are local in $z$. In these coordinates $S$ has a smooth
limiting profile up to $t'=0$ from each side, with error
$O(P^{-1})$ in every fixed order. For this statement
replace the inner interval by the corresponding end in
\eqref{e:strip-compact} and in the integrals for $d,b-b_0$.
The error in their lower integration limits is $O(P^{-1})$,
and $t'$ derivatives on the flat part follow directly from
the equations. In the limit the normalized shape operator is
\[
             -I_3/3+\sqrt{2/3}\ S/|S| .
\]
Its ordered parameter $U(S)$ has nonzero differential at
simple nonflat spectra. At $t'=0$ the $Z$ derivative of
the parameter is $1$ or $F'(u)$, so level paths at fixed
$Y_f$ continue into a short collar. At the overlap
$1<|x|<2$ the change of variables satisfies
$\partial_Z Y|_{Y_f}=-\mathcal A/P=O(1)$.
The whole $Y$ circle is available.

On the flat part we can prescribe $S$ along arcs and the
normal gradient of its angle, preserving both linear
constraints. Use the constant coefficient differential
operator of order four with symbol
\begin{equation}\label{e:strip-symbol}
 P_\eta=|\eta|^2I_3-\eta\eta^t,\qquad
 L_\eta H_1=P_\eta H_1P_\eta-\tfrac12\tr(P_\eta H_1)P_\eta .
\end{equation}
Its outputs are trace free and transverse to $\eta$.
With $T$ the unit tangent to a smooth arc, use normal
coordinates $v$ along it. The potential
$H_1(\eta\cdot v)^4/4!$ with $\eta$ a unit normal gives
$L_\eta H_1$ on the arc. As $\eta$ varies, these outputs
span all five dimensions. Indeed if $l$ completes
$T,\eta$ to an orthonormal triple, the images are
spanned by $TT^t-ll^t$ and $Tl^t+lT^t$, giving three
and two dimensions. Fifth powers give zero value with
derivative $\eta\otimes L_\eta H_1$. The set of normal
directions for which $\dd U$ is nonzero on the image
is open and nonempty. Hence we can prescribe both normal
derivatives of $U$. The coefficients may be chosen
smoothly along the arc by local right inverses and a
partition of unity. Cut off the potentials in a tube.

First take equal end angles at a vertex. Give the vertex
a box in the reserved flat region $|t'|>Kt_0$ with a
constant diagonal tensor modified by a linear term
$(Z_f-Z_f^0)\diag(1,0,-1)$. The constant tensor here
can be chosen to give the desired parameter with nonzero
second entry, so the derivative in $Z_f$ is nonzero.
Realize both changes with fourth and fifth powers as
above. Join the ends to distinct points of the same
level disk by disjoint arcs, following existing levels
on short pieces at both ends. At constant angle the
possible tensors form a connected set, parametrized by
a positive length and a rotation. Interpolate in this
set along the arcs, and extend the nonzero normal
gradients, using connectedness of a punctured normal
plane. The potential construction realizes these
prescriptions. The implicit function theorem now gives
connections on an interval of angles and for all
sufficiently close end parameters.

For uniformity in the number of edges, space the strips
a fixed large distance apart in $Z$. On either side
use a different $Y_f$ layer for each vertex and up to
four separate lanes within it. After the collars take
the lanes at distinct heights $|t'|>Kt_0$, running along
$Z_f$ to the vertex box. They can be offset in $Y_f$
at the bends, so all tubes have a fixed positive radius.
The available $Y_f$ period tends to infinity. Only
straight parts increase in length. On them use constant
target matrices and gradients, with rotations confined
to short pieces. The bounds for the old profile along
such parts are uniform by \eqref{e:strip-compact}.
The finite types of ends and bends and the compact ranges
of the angles therefore give a common positive interval
by the implicit function theorem. Taking $\delta_I$ smaller
gives the stated margins also when the end angles differ.
The construction uses a fixed bounded $Z$ range once
the graph is chosen.

The altered tensor is nonzero on smaller connecting
tubes. On the remaining compact region of possible zeros
add finitely many cutoff fourth powers spanning all five
values at each point. The joint zero set has dimension
two less than that of the parameter space, so its projection
has measure zero. An arbitrarily small change in the
limiting profile thus gives a positive lower bound,
which persists for large $P$.

\medskip\noindent\emph{The rest of the torus.}
Outside the band the constant part is already $S^0$.
Restore the trigonometric terms of \eqref{e:free-seed}
using \eqref{e:strip-symbol} in $\xi$ coordinates.
Each Fourier coefficient is fixed by $L_\eta$ at its
unit frequency $\eta$. Multiply the corresponding
potential by a cutoff vanishing for $|z|<R\sigma/8$
and equal to one for $|z|>R\sigma/4$. The tensor change
is $O(\lambda\sigma^{-4})=o(1)$, supported in the flat
region. Thus the momentum constraint holds everywhere.
All choices so far can be made in Gevrey order two.
For example the functions $e^{-1/v}$ for $v>0$, extended
by zero, give the required partitions. The interpolations,
tubular coordinates and right inverses use only composition,
integration and inversion of nonsingular matrices or
local diffeomorphisms, which preserve this order by the
iterated chain rule.

Solve for the positive conformal factor as in \eqref{e:seed},
now with $\gamma=\phi^4 g$ and
\begin{equation}\label{e:joint-elliptic}
       -8\Delta_g\phi+f(\phi)=0,\qquad
 f(v)=\Scal_g v+2v^5/3-|S|^2 v^{-7}.
\end{equation}
Small and large constants are barriers. The ratio test at
a maximum gives uniqueness since $f(v)/v$ is strictly
increasing. The algebraic root $\phi_0$ of $f$ lies in
a fixed positive compact interval with $f'(\phi_0)\ge c$.
On the strips it is $\Phi+O(P^{-1})$ by
\eqref{e:strip-root} and \eqref{e:strip-accuracy}.
In the indicated charts $\phi-\phi_0=O(P^{-2})$ through
any fixed order. Indeed on functions independent of $y$
the Laplacian is
\[
    m^{-1}\partial_r(m\partial_r)
                  +m^{-1}\partial_z(m^{-1}\partial_z).
\]
On the scaled profiles it gains $P^{-2}$, on the flat
connections $P^{-4}$, and the derivatives of the outer
cutoff cost $O((R\sigma)^{-1})$ in physical coordinates.
Iteration of $v\mapsto v-(-8\Delta_g v+f(v))/f'(v)$
gives residual $O(P^{-N})$ for any fixed $N$.
Adding and subtracting a large multiple of $P^{-N}$
gives barriers. On unit physical boxes the metric and
inverse have uniform bounds with derivatives, using
$y+\int^z\mathcal A(r_0,z')\,\dd z'$ at the centre $r_0$.
Interior elliptic estimates for the difference give the
same error through fixed orders there. The scaled changes
of variables cost fixed powers of $P$, absorbed by choosing
$N$ large. In the frame $\phi^{-2} e_i$ the leading
bracket is $\phi^{-2} n$ and all additional terms are
$O(P^{-1})$. This proves the profile estimates. The
density bound follows from $m\phi^6\asymp1$.

On $|z|>R\sigma/4$ the difference from the conformal
factor of $d_{\rm f}$ solves a linear equation with
zeroth order coefficient bounded below by a positive
constant. Exponential barriers in the distance from
either edge of this periodic slab bound the difference
by $C e^{-cR\sigma}$ on $|\cos\xi_1|\ge\sigma/2$,
including unit physical neighbourhoods. There we have
\begin{equation}\label{e:shield}
 \|\partial_\xi^j(\phi-\phi_{\rm f})\|_\infty
           \le C^{j+1}j! R^j e^{-c R\sigma} .
\end{equation}
For detail, on a unit ball translate the argument by a
small vector times a smooth cutoff equal to one on the
half ball. The pulled back Dirichlet equation for the
difference is analytic in this vector and the unknown
in $C^{2,\beta}$, $0<\beta<1$. The outer coefficients
are uniformly analytic in physical coordinates by
\eqref{e:seed-est}. The boundary data are fixed under
the translation and $O(e^{-c R\sigma})$ in $C^{2,\beta}$
by interior estimates on a larger ball. The Dirichlet
linearization has uniformly bounded inverse by positivity
and the Schauder estimate. Contraction about zero on
a fixed small complex parameter ball gives solutions
bounded by $C e^{-c R\sigma}$. Evaluate at the centre
and use Cauchy's inequality. Since $R\sigma\ge R^{3/4}$,
the bound in \eqref{e:shield} gives uniform derivative
bounds $C^{j+1}(j!)^{7/3}$. In fact on
$|\cos\xi_1|\ge c_1>0$ it gives order two.

\medskip\noindent\emph{Analytic data and the symmetry test.}
We give the last approximation argument to keep the
claims about analytic data and about launches on the
same neighbourhood. At fixed $R$ the constructed data
are Gevrey of order two. Indeed translate
\eqref{e:joint-elliptic} on the torus. Its differential
in $\phi$ is invertible, since applied to $\phi$ it gives
$8\phi^5/3+8|S|^2\phi^{-7}>0$. The implicit solution is
analytic in the coefficients in fixed sufficiently high
Sobolev spaces, so its composition with the translated
coefficients has the asserted derivative bounds.

At one point in the sampled region the finite test of
Proposition~\ref{p:seed-killing} still excludes Killing
data by \eqref{e:shield}. It excludes global Killing data
by uniqueness of transport. Thus the constraints including
the CMC row have a bounded right inverse at this datum
by the elliptic construction of Section~\ref{s:lift}.
Only one regular slice is needed here. For the
approximation we use a vacuum constraint correction
$\Pi$ which also preserves a large domain of local
analyticity at a vertex.

In \eqref{e:strip-g} the only conformal Killing field
up to multiples is $X=\partial_y$ when the graph has
an edge. Arrange that $n$ reaches the outer edges of
the band of variation of $w$, using a common cutoff.
Indeed on the flat slab beyond the band a conformal
Killing field is a translation. Its Euclidean expression
has degree at most two, by differentiating the equation
twice, and periodicity in $y,r$ removes all nonconstant
terms. Hence it commutes with $X$ everywhere by
uniqueness of transport. For $\lie_Vg=2\psi g$ one
transports $V,\nabla V,\psi,\dd\psi$ using the
differentiated equation and
$\nabla^2\psi=-\lie_V(\Ric-\Scal\,g/4)$.
Since $g(X,X)=1$, we have $\psi=0$. The field
therefore preserves $g(X,\cdot)$ and its curl, hence
$n$. At the maximum $z$ of the support of $n$ its
$z$ component is zero. Likewise at $r=P$, a local
maximum of $r$ on that support, its $r$ component
is zero. Both components are read by continuation
from the slab, the second in the connected flat
region beyond $r=P$ where $r$ is a Cartesian coordinate.
This proves the assertion.

Write $(g',K')$ for an input pair near the constructed
one, $\tau=\tr_{g'}K'$ and $S'=K'-\tau g'/3$.
Let $L_{g'}$ be the trace free part of the metric Lie
derivative. Choose a trigonometric polynomial $b_1$
with $\int Xb_1\,\dd V_\gamma\ne0$. Such a polynomial
exists since $X\phi\not\equiv0$ by \eqref{e:joint-elliptic}
and the outer terms of \eqref{e:free-seed}.
Put $B=S'+L_{g'}V$, $\tau_1=\tau+s b_1$ and solve
\begin{equation}\label{e:vertex-projection}
 \begin{aligned}
  \Div_{g'}B&=\tfrac23 v^6\dd\tau_1,\\
  -8\Delta_{g'}v+\Scal_{g'}v+\tfrac23\tau_1^2 v^5
                                     -|B|_{g'}^2 v^{-7}&=0 .
 \end{aligned}
\end{equation}
Then $\Pi$ gives metric $v^4g'$, trace $\tau_1$
and trace free covariant part $v^{-2}B$.
Take $V^y$ of zero coordinate mean. At $v=1,V=0,s=0$
on the constructed pair the linearization is triangular.
The vector equation is independent of the scalar
variation of $v$. Its elliptic self-adjoint operator
$\Div_\gamma L_\gamma$ has kernel spanned by $X$
by integration by parts and conformal invariance.
The extra column $\dd b_1$ fills the missing direction.
In the scalar equation the zeroth order coefficient
is $8/3+8|S'|_\gamma^2$. Thus $\Pi$ is analytic in
$H^q\times H^{q-1}$ for fixed sufficiently large $q$
and fixes every nearby vacuum pair. Its translation
conjugates are jointly analytic since only $b_1$ needs
translation. For a graph without edges one can insert
a separate strip away from all the specified boxes.

Use the vertex boxes in the reserved straight region
where $g$ is Euclidean and $S$ is affine in coordinates
scaled by $P^2$. On inner boxes $\phi$ is holomorphic
and bounded to physical radius $cP^2$. In fact use
the cutoff translation in the proof of \eqref{e:shield}
with displacement $P^2 a$ on a ball of radius comparable
to $P^2$, fixed at the boundary. The Dirichlet
linearization of \eqref{e:joint-elliptic} has a uniform
inverse in the suprema of unit ball Schauder norms by
positivity, the maximum principle and the interior and
boundary estimates. The operator change costs $O(|a|)$
in these norms. This proves the assertion for $a$ in
a fixed small complex ball.

The correction \eqref{e:vertex-projection} is analytic
also with the input norm augmented by the holomorphic
supremum on such a box, giving a holomorphic output
on a smaller box with a fixed fraction of its radii.
Indeed fix the boundary values of the global solution
and $s$ during the local translation. At the reference
pair the scalar argument just given applies to $v$.
For the vector part rescale the ball to size one.
The Dirichlet operator multiplied by the radius
squared is a small perturbation of the constant
coefficient system on taking a sufficiently small
fixed fraction of the analytic width. The constant
system is invertible by strong ellipticity and
integration by parts. Thus the two diagonal inverses
persist for all the small complex translations.
The off-diagonal norm may depend on $P$. Apply the
analytic implicit function theorem around the solution
$(1,0)$, shrinking the input neighbourhood at fixed
$P$. At real translations uniqueness recovers the
translated solution. This proves the claimed analyticity
and allows a further reduction to any smaller fixed
fraction of the original scale.

Apply the heat operator for a time tending to zero on
the coordinate torus to $g,\phi,S$, using covariant
components for $S$. Form the corresponding input pairs
with trace $-1$ after removing the trace of the smoothed
tensor. They converge also in the local holomorphic
norm on smaller vertex boxes. Indeed in the heat
integral shift the contour on the local analytic box
by the imaginary displacement. The sides and the
integral outside the box are exponentially small by
the Gaussian when the displacement is smaller than
half the real margin. Applying $\Pi$ gives analytic
vacuum data with trace $-1$. In fact $X$ remains
conformal Killing for the input metric, so pairing
the first equation with $X$ gives $s=0$.
The convergence holds in every finite order, also
in a norm of the form
\[
        \sup_j\|\partial_\xi^j\,\cdot\,\|_\infty/
                                   (C_R^{j+1}(j!)^2).
\]
Indeed the heat operators preserve the common
Gevrey bounds in a fixed high Sobolev norm by Fourier
orthogonality.
The same follows for the outputs by differentiating
the translated map. In an ordered partition of an order
$j$ into $j_1+\cdots+j_l$ the factorial cost after
the chain rule is at most $j!\prod j_i!\le(j!)^2$,
with at most $2^j$ ordered partitions. Increasing $C_R$
then makes the tails uniformly small.
This also gives convergence in a weight
$C^{j+1}(j!)^3$ for any fixed $C>0$. Choose the approximation
so close that \eqref{e:reserve} and the profiles hold
with slack, and retain the order three bound on the
sampled region with a constant independent of $R$.

Finally local Killing data for analytic data propagate
along any path by analytic continuation. To see the finite
test involved, transport the field and its skew derivative
by the Killing equation and the curvature identity for
its second derivative. In an analytic development the
curvature of this connection and all its covariant
derivatives annihilate the transported vector along an
analytic arc if they do so at the start, by the Taylor
series there. Conversely this condition at a point gives
a local parallel field by radial transport and variation
of radial segments. Analyticity near the initial surface
follows also by the vacuum equations in Gaussian
coordinates and analytic Cauchy existence. A nonzero
germ anywhere would therefore contradict the test at
our chosen point. At each point a finite collection
of these linear tests suffices since the fibre has
dimension ten. Compactness gives a finite order for
the whole initial slice. The equations evaluate these
tests from spatial jets, so absence of germs persists
in a sufficiently high finite order neighbourhood.
\end{proof}

\subsection{Local variations with prescribed trace}

We record two features of the approximation needed
to vary the successive return times. Write
$\mathfrak d_0$ for the analytic datum just chosen,
taking a sufficiently close approximation.

\begin{lemma}\label{l:vertex-cmc}
There is an analytic projection onto the vacuum
data of trace $-1$ near $\mathfrak d_0$, also with
the holomorphic norms and vertex radii of
\eqref{e:vertex-projection}. The differential $L$
of the vacuum constraints with the trace row at
$\mathfrak d_0$ has locally a right inverse which
is a differential operator with analytic coefficients.
\end{lemma}

\begin{proof}
For the projection we can use a fixed linear
space of corrections. Take the differential of
the change of the pair in
\eqref{e:vertex-projection} with respect to
$(v,V,s)$ at $\mathfrak d_0$, $(1,0,0)$. Include
also the normal graph differential there applied
to a height $\zeta$. Write $\mathcal B$ for the
resulting linear map. Add its output to the
input pair and impose the vacuum equations with
trace $-1$. The height belongs to $H^{q+1}$ and
enters the metric at order zero and the second
form at order two. Since the graph variation is
tangent to the vacuum constraints, $L\mathcal B$
is triangular. The first two diagonal inverses are
those in the preceding proof. In the trace equation
the height gives, up to sign, the positive operator
$-\Delta+|K_{\rm g}|^2$. The implicit function
theorem applies also on the translated Dirichlet
balls as before, with $\zeta$ in $C^{3,\beta}$
and the extra target in $C^{1,\beta}$. The base
coefficients in $\mathcal B$ are translated with
the equations. This proves the projection assertion,
including analyticity on analytic data by translation
on the torus.

Writing $\Pi$ for this projection, the chart
$\Phi(h)=\Pi(\mathfrak d_0+h)$ for $h\in\ker L$
satisfies
\begin{equation}\label{e:linear-kernel}
 \Pi(\mathfrak d_0+w)=\Phi(\mathcal K w),\qquad
    \mathcal K=I-\mathcal B(L\mathcal B)^{-1}L ,
\end{equation}
by uniqueness. The projection and chart assertion
hold also for the unrestricted vacuum data by
omitting the trace equation and height.

For the local assertion we check the adjoint.
Use the pairings in the proof of \eqref{e:prolong},
with test $(f,Y,4\psi)$, and write $K=K_{\rm g}$,
$\tau=\tr K=-1$, $g=\gamma$. At a homogeneous
right hand side $L^*(f,Y,4\psi)=0$,
\begin{equation}\label{e:trace-kid}
 \begin{aligned}
 \Sym\nabla Y&=-fK-\psi g,\\
 \nabla^2 f&=-\lie_Y K+
        f(\Ric-2K^2+\tau K)+\psi(K-\tau g),\\
 \Delta f&=|K|^2 f,\qquad \Delta\psi=|K|^2\psi .
 \end{aligned}
\end{equation}
Indeed the metric component from momentum, by
varying $-\int\langle K-\tau g,\lie_Yg\rangle\dd V_g$,
is $\lie_Y K-K\Div Y-g\langle K,\Sym\nabla Y\rangle$.
Use the second form equation and take the trace
of the metric equation. The final identity for
$\psi$ follows by testing on normal graphs.

This is again a system of transport for
$Z=(f,Y,\dd f,\operatorname{skew}\nabla Y,\psi,\dd\psi)$.
For the additional Hessian differentiate
$\Ric-\Scal\,g/4$ along $Y$. The metric variation
$-2\psi g$ contributes $\nabla^2\psi$, and the
variation $-2fK$ uses only the derivatives already
determined. In the presence of a source
$E=L^*(f,Y,4\psi)$ this gives a system
$\partial Z=A Z+B(j^a E)$ of fixed finite order,
with any remaining equations algebraic in $Z$
and a finite jet of $E$.

At flat constant Kasner data with distinct nonzero
eigenvalues $\kappa_i$ the homogeneous solutions
are precisely the translations. Indeed their space
is finite dimensional and closed under the commuting
coordinate derivatives. A nonzero joint frequency
$\eta\in\mathbb C^3$ would give a simultaneous
exponential solution. On its amplitudes the diagonal
equations read
\[
    \eta_i Y_i=-\kappa_i f-\psi,\qquad
    \eta_i^2 f=\tau\kappa_i f+(3\kappa_i-\tau)\psi .
\]
If $f=0$ these and the first equation of
\eqref{e:trace-kid} give zero. Otherwise the rank
of $\Sym(\eta\otimes Y)$ forces
$\psi=-\kappa_i f$ for some $i$. The other two
diagonal products are nonzero, so $\eta_i=Y_i=0$
by the off-diagonal equations. This requires
$\kappa_i(2\tau-3\kappa_i)=0$, impossible for the
simple Kasner spectrum. Hence all derivatives
act nilpotently and the solutions are polynomials.
The scalar equations give $f=\psi=0$, and the
Killing fields preserving $K$ are translations.

Consequently finitely many differentiated curvature
identities for the transport, together with the
remaining equations and their derivatives, recover
all components except $Y$ given $Y$ at the constant
solution. Indeed for analytic coefficients membership
in all their kernels gives a solution by radial
transport as in the preceding proof. Only finitely
many rows are needed by finite dimension.

Use these rows on the sampled region of
\eqref{e:shield} in the physical coordinates
$R\xi$, near $\xi_i=\pi/4$. Relative to a constant
frame the metric and shape operator are a constant
Kasner pair plus $O(\lambda)$, with each physical
derivative gaining $1/R$ by \eqref{e:seed-est}.
They differ from their pointwise projection to
the constant Kasner pairs by $O(\lambda/R^2)$ in
fixed $\xi$ norms. Use the algebraic root in
\eqref{e:seed-est}. All these finite estimates
persist for the approximation.
Thus for a homogeneous solution the other
components of $Z$ equal $B_0 Y$, where
$B_0=O(\lambda/R)$ in any required fixed $\xi$
order. Indeed the coefficient of $Y$ in the
chosen rows vanishes at each constant pair.
In particular the physical components of $Y$
have $\xi$ derivatives bounded by $C\lambda |Y|$.
The scalar equations now give
\[
       |f|+|\psi|\le C\lambda R^{-3}|Y|
\]
also for a further $\xi$ derivative. Read the
diagonal second equation in the eigenframe,
where $ (\lie_Y K)_{ii}=Y\kappa_i+
2\kappa_i(\Sym\nabla Y)_{ii}$. It follows that
$Y\kappa_i$ has the same bound. By
\eqref{e:seed-slope} this gives
\[
     \partial_\xi F\cdot Y=O(\lambda+R^{-1})|Y|
\]
with one $\xi$ derivative, using physical
components throughout. The Hessian of $F$ there
is invertible. Hence $Y=0$, excluding every
nonzero germ.

By analyticity the homogeneous kernel is thus
trivial at every point, using transport along
arcs as above. The finite rows now recover all
of $Z$ from a fixed jet of $E$ by a left inverse
matrix, locally with analytic coefficients.
Taking the formal adjoint gives the desired
differential right inverse of $L$.
\end{proof}

\subsection{Two starting times on a strip}\label{s:strip-times}

The data on a strip represent different phases of a
transition. We exhibit a region where one can start counting
on either side of that transition at the very same point of
the original torus. Write $P=e^{ML}$ with $M$ a sufficiently
large fixed number. In the original harmonic time and the
initial strip frame, put $\lambda_1=u/H$ and
\[
  z_*=2\lambda_1 t+\log\tan(\theta/2),\quad
  w(t)=-u\tanh z_*,\quad
  B^0_{11}(t)=\pm2\lambda_1\sech z_* .
\]
Keep $H$ at its initial value in \eqref{e:strip}. This
defines $W^0$ through the endpoints by continuity. Let
$D^0$ start at the actual frame and evolve by
\eqref{e:transport} with $k^0$. Choose
$t_*=C_*L$ with $2 C_*\inf\lambda_1>4$.

\begin{lemma}\label{l:strip-times}
For any fixed $j$, on interior strips up to $t_*+1$ we have
\begin{equation}\label{e:strip-time}
          \|W-W^0\|_{C^j}+\|P(D-D^0)\|_{C^j}
                                           \le e^{-ML/2}.
\end{equation}
The choice of $M$ can precede that of $j$. In the flat
connections the same estimate holds with the stationary
Kasner profile. In particular the following overlapping
regions give Kasner initial slices to accuracy $e^{-L/2}$
in these norms for $W$.
\[
\begin{array}{c|c|c}
       \text{region}&\text{time}&\text{parameter}\\ \hline
       \tan(\theta/2)<2e^{-L}&0&u\\
       \tan(\theta/2)>e^{-L}&t_*& F(u)\\
       \text{flat connections}&0&U(S)
\end{array}
\]
At either entry the radial coordinates given by
constant combinations of the frame are embedded on a ball
of radius $e^{cL}$ for some $c>0$. In these coordinates
each optical derivative of the initial profiles gains a
factor $e^{-cL}$, up to any prescribed fixed order.
\end{lemma}

\begin{proof}
The derivatives of $W^0$ cost only polynomials in $L$.
At distance $l$ inside an endpoint, derivatives of the
logarithm in $z_*$ cost powers of $1/l$. When $1/l$ is
larger than a sufficiently large multiple of $L$, the
nonconstant part of the hyperbolic functions supplies
$O(e^{-1/(2l)})$. All eigenvalues of $\cG(k^0)$ have a
positive lower bound. Thus $PD^0$ has the same polynomial
estimates, with a uniform bound at order zero.

In the system for $(W,PD)$ every spatial term carries
$P^{-1}$. On a fixed label ball shrinking at speed $C/P$
the approximate solution has residual $O(P^{-1})$ times
a polynomial in $L$. With $E_i$ the $H^i$ norm of the
difference, the symmetric energy gives
\[
 E_i'\le C E_i+C_j(1+L)^{C_j}(E_{i-1}+P^{-1}),\qquad E_{-1}=0,
\]
through order $j+3$, while the top norm is below $P^{-1/3}$.
Indeed the only undifferentiated coefficient on the top
derivative without the small factor $P^{-1}$ is the
linearization of the quadratic terms at the values of
the fields. Differentiated coefficients of the principal
part are absorbed using the factor $P^{-1}$ and the
product estimate. The constant $C$ is independent of $j$.
Integrating in ascending order gives a polynomial times
$e^{Ct}/P$. This closes the estimate with $M>4C(C_*+1)$.
The solution is in the vacuum development by
Section~\ref{s:local}. The first two regions in the table
now follow from the exponential tails, also after
differentiation as above. At a connection we use a frame
diagonalizing the limiting shape operator.

Here are more details of the regions in physical units.
At the centre of a strip translate the origin, absorb the
constant shear in $y$, and multiply $z$ by the central $m$.
In a fixed physical box freeze the solution at the central
values $n_0,\Phi_0,k^0(t)$, keeping the linear shear. The
three fields are
\[
 d_1\partial_y,\qquad d_2(\partial_z-n_0 r\partial_y),
 \qquad d_3\partial_r,\qquad
 d_i=\Phi_0^{-2}\exp\left(-\int_0^t\cG(k^0)_{ii}\,\dd t'\right).
\]
In $(y/d_1,z/d_2,r/d_3)$ their only shear coefficient
$n_0d_2d_3/d_1$ is exactly $B^0_{11}(t)$. On fixed boxes
the true fields in these coordinates are exponentially
close in every prescribed order. Indeed the initial
Taylor error in the shear on a physical box of radius $B$
is $O((1+B)^2/P)$ since $\mathcal A_z=O(P^{-1})$.
The variation of $m,\Phi$ is $O((1+B)/P)$. Integrate
the frame equation using \eqref{e:strip-time} and
positivity of $\cG(k^0)$, then pay the single component
factor $\max d_i^{-1}\le e^{C L}$, increasing $M$ if
necessary. Spatial derivatives in moving coordinates use
only bounded factors. The same reasoning works on
$B=e^{cL}$ for small $c$. In these coordinates the
labels move with velocity $\cG(k^0)$ times the coordinate
vector. Fixed boxes with sufficiently large second and
third half widths and then sufficiently large first half
width have strictly outgoing causal speeds on their faces.

At either entry the shear coefficient itself is
$O(e^{-L/2})$. The constant combination flows on the
enlarged box, scaled down to unit size, are $C^1$ close
to straight segments with unit derivative in their
initial velocity. This proves the embedding. In the
original strip coordinates $D=O(P^{-1}(1+L)^{C_j})$ in
$C^j$, so each word of length $i$ applied to $W$ gains
$e^{-ciL}$. The same holds for the lapse divided by
its central value by integrating $\ell'=-h$.
The radial variation equation \eqref{e:radial-time}
then gives uniform bounds on the rescaled ball for the
frame matrix, its inverse and the density divided by its
central value, with all the stated derivatives. Equivalently each derivative in radial
coordinates on the unscaled ball costs $O(e^{-cL})$,
decreasing $c$ once to absorb the radius in that equation.
On flat connections the argument uses zero shear.
\end{proof}

On the first overlap one can, for example, use
$5/4<e^L\tan(\theta/2)<7/4$. Its width in $x$ is
comparable to $L^{-2}$. There the two initial Kasner
parameters differ to leading order by precisely one
subtraction. To close a spatial path one needs an exact
identity for the parameters of the whole future, even
at positions which never see another ordinary passage.
\section{Leaving Kasner at a zero of the twist}\label{s:exits}

A path joining two observations can pass through positions
discarded by the measure argument in Section~\ref{s:sampling}.
A spatial derivative of the twist can grow to order one
inside the causal horizon while the twist at the centre
remains zero. We call the departure from a small Kasner
neighbourhood an \emph{exit}. An ordinary exit consists of
one Bianchi II transition with the subtraction
\eqref{e:map}. We first describe the other possibilities.

It is convenient to include the scale in the parameter.
For $P>Q>0$ put
\begin{equation}\label{e:pair}
 z=(P,Q)^t,\qquad k(z)=(PQ,-Q(P+Q),-P(P+Q)),\qquad
             h(z)=P^2+PQ+Q^2 .
\end{equation}
Thus $p=PQ$, $u=P/Q$. The letter $P$ here is unrelated to
the size of a strip. Write $Tz$ for $(P-Q,Q)^t$ in descending
order. The linear action on the three quadratic monomials
defines $R_A k(z)=k(Az)$ for a two by two matrix $A$.

\begin{proposition}\label{p:exit}
Use a compact set of irrational parameters in $(1,\infty)$,
or a sufficiently small neighbourhood of that set. In units
$p=1$ suppose the data on a sufficiently large fixed embedded
radial ball are within $e^{-L}$ of $\mathcal K$ in the norm
below, with $L$ large. There are two possibilities.
\begin{enumerate}
 \item The fields approach a constant nonflat Kasner state
 with error $O(e^{-L-ct})$ in that norm.
 \item After a wait of length $H\ge cL$ the solution leaves
 the neighbourhood. At some time between $H+cH$ and $H+CH$
 it again satisfies the initial hypothesis in new Kasner units,
 with $L$ replaced by $cH$. The order and radius are unchanged.
 From the end of the wait to this new slice it differs by
 $O(e^{-cH})$ from one exact vacuum solution of
 Section~\ref{s:exit-models} on domains with strict causal margins.
\end{enumerate}
In the second case the new reference pair in the original
units is obtained by changing the old pair by $O(e^{-L})$
and applying a bounded positive number of the following
operations, reordering after each. With $r=P\bmod Q$ one can
\begin{enumerate}
 \item keep $Q$ and replace $P$ by a smaller positive
 number congruent to $\pm r$ modulo $Q$,
 \item take $(r,Q-r)$,
 \item take $(P,r)$ if $P<2Q$.
\end{enumerate}
In particular $h$ decreases by a factor bounded away from
one and zero. Any sufficiently large finite order can be
used. The constants in the time and exponential rates may
be fixed before the highest order, with the neighbourhood
size and minimum $L$ then depending on that order.
\end{proposition}

\subsection{The possible parameters}

Here is a useful consequence of the list. Starting from
a pair $X_0,X_1$ with irrational ratio, put
$X_{i-1}=a_i X_i+X_{i+1}$, $0<X_{i+1}<X_i$. All reachable
pairs satisfy the following table, with $P\equiv\pm U\bmod Q$.
\begin{equation}\label{e:remainders}
\begin{array}{c|c|c}
 Q&U&\text{range}\\ \hline
 X_i,\quad i\ge1&X_{i+1}& Q<P\le X_{i-1}+2Q\\
 kX_i+X_{i+1},\quad 1\le k<a_i&X_i&Q<P\le 2Q+X_i .
\end{array}
\end{equation}
Indeed each operation preserves a basis of the same rank
two additive group, so the congruence is automatic once
$Q$ is known. If the smaller member changes, the new one
is $U$ or $Q-U$, and the new larger member is at most their
old $Q$ plus the new smaller member. In the first row
$Q-U=(a_{i+1}-1)X_{i+1}+X_{i+2}$, in the second it is
$(k-1)X_i+X_{i+1}$. These give precisely the stated bounds.

Hence there are $O(1+a_i)$ possibilities at digit $i$.
The strict height loss prevents repetitions. If $a_i\le A$,
all ratios belong to a compact set $\mathcal K_A$ of
irrationals in $(1,A+3)$. Indeed the fractional parts are
continued fraction tails or their complements, allowing
one new bounded digit. On this set all allowed comparisons
in the finite list are separated from their rational
boundaries. From any entry to a later pair, the integral
matrix and its inverse have norm at most
$C_A Q_{\rm in}/Q_{\rm out}$. To see this restart the
table at the entry. The nonnegative coefficients expressing
the entry in $X_i,X_{i+1}$ are at most $C_A Q_{\rm in}/X_i$.
Use unimodularity and $X_i\asymp_A Q_{\rm out}$.
The absolute angular derivative is
$(Q_{\rm in}/Q_{\rm out})^2$.

\subsection{Matching all growing directions}

Use the ball $|x|\le R_0$ of \eqref{e:radial-time} with
$R_0$ fixed large. Denote the centre vector in
\eqref{e:low-words} by $\mathcal J$, subtracting the
constant background. Use
\[
 E^2=\sum_{k_0\le |I|\le M}\|D_I(W-\mathcal K)\|_{L^2(\dd x)}^2,
 \qquad \mathcal N=|\mathcal J|+E,\qquad M\ge k_0+4 ,
\]
where $\mathcal J$ contains the words of length $<k_0$.
Take $k_0$ as in \eqref{e:cut-order} for the compact range,
with the chosen time units. In the matrix $L_*$ of
\eqref{e:low-words} the only positive rates are
\begin{equation}\label{e:exit-rates}
     2-jg\quad(0\le j\le n=\lfloor2u\rfloor),\qquad
     2-u\quad(u<2),\qquad g=1/u .
\end{equation}
Indeed a word with two letters $2$ or a letter $1$ has
negative rate, as does one containing both $2$ and $3$.
The indicated highest entries are $D_3^jB_{11}$ and
$D_2 B_{11}$. There are six neutral entries in the
undifferentiated $k$ and one scalar constraint on them.
The five remaining directions are changes of scale,
angle and constant rotation. Equal positive rates need
not be separated.

We explain the estimate for a smooth family $\Phi(v)$ of
exact models whose small parameters evolve by $v'=f(v)$.
At zero require the tangent readings to span these five
and all the positive directions, with no words of length
$\ge k_0$ at first order. The parameters consist of the
five constants and a vector $m$ of growing parameters
with strictly positive linear rates. Such families are
constructed below. All word comparisons are in the two
separate radial charts.

Let $\Pi$ project onto the nonnegative spectrum and
let $Q_*$ read its components except for a constant
velocity direction transverse to the scalar constraint.
Match $Q_*\mathcal J$ at each time by the inverse function
theorem. Denote the differences by $j,E_\Delta$, put
$D_*=|j|+E_\Delta$ and $\eta=v'-f(v)$. While both states
are within $\rho_0$ of the background, subtraction of
\eqref{e:constraints} and the proof of
\eqref{e:bounded-secant} give
\begin{equation}\label{e:attract}
 \begin{aligned}
 |\Pi j|&\le C(|(1-\Pi)j|+\rho_0D_*),\\
 j'&=L_* j-\dd\mathcal J_\Phi(v)\eta+O(E_\Delta+\rho_0D_*),\\
 E_\Delta'&\le-E_\Delta+C\rho_0(D_*+|\eta|).
 \end{aligned}
\end{equation}
The last term uses the vanishing high words of the tangent
models. The centre and energy calculation is the one for
\eqref{e:both-ends}, with smallness in place of exponential
decay. In particular the top coefficient differences
multiply only derivatives of the smooth model.
Since $Q_*j=0$, $|\eta|\le C D_*$. Differentiating the
model identity at zero gives
$L_*\dd\mathcal J_\Phi=\dd\mathcal J_\Phi\,\dd f$ there,
so the negative projection of $\dd\mathcal J_\Phi(v)$
is $O(\rho_0)$. Integrate the energy first and the
negative spectrum second in a norm with weight $e^{ct}$.
For $\rho_0$ small this gives
\[
                D_*+|\eta|\le C e^{-ct}D_*(0).
\]
The rate uses only $k_0$ and the spectral gap. On any
finite interval ending at $H$ one may use a single exact
orbit with value $v(H)$ at $H$. Indeed its backward
differential grows at most as $C e^{ct/2}$, by the
spectrum at zero and smallness. Integration against
$\eta$ gives the same error with that orbit throughout.
This also proves uniqueness of the model for any
solution staying small on a whole past half line, by
letting the starting time go to $-\infty$.

Choose a quadratic norm on $m$ in which the linear
growth is strictly positive, for example by integrating
the squared norm of the backward linear flow. Stop at
its first small fixed radius $\rho$. The five constants
have varied by $O(e^{-L})$ and $|m|' \le C|m|+C e^{-L-ct}$,
so $H\ge c'L$. Until then the distance to a constant
Kasner solution is at most
\begin{equation}\label{e:wait-two}
                  C(e^{-L-ct}+\rho e^{-c(H-t)}) .
\end{equation}
This follows by backward integration of the growing
parameters. If there is no such time, take the limit
on finite intervals with $H\to\infty$. The chart remains
embedded by \eqref{e:cone-frame}: in reverse time both
fixed labels and causal curves stay strictly inside its
moving boundary. The transport equations and
Section~\ref{s:local} give continuation at every finite
time while this estimate holds. We prove the remaining
assertions of Proposition~\ref{p:exit} after constructing
the models.
\section{The local models at an exit}\label{s:exit-models}

The transformations producing Gowdy spikes
\cite{RW,Lim} generate all the directions along the
third axis in \eqref{e:exit-rates}. In the range
$1<u<2$ one needs a second spatial variable as well.
We use the hyperbolic plane action for a spacelike
Killing field \cite{BM}, related to the transformation
used by Lim \cite{Lim2}, twice. The symmetries here
belong to the local models. The data matched to them
are unrestricted vacuum data.

\subsection{One spatial variable}

Let $\tau=gt$, $n=\lfloor2u\rfloor$, $\delta=2u-n$.
Use the Gowdy metric of Section~\ref{s:reductions}.
Start at $P_{-1}=\delta\tau$, $Q_{-1}$ constant.
At steps $i=0,\ldots,n$ perform the inversion and
Ernst transformation of \eqref{e:gowdy}.
Use the second line for each input, keeping the $n+1$
constants $f_{i-1}(0,0)$ free. At the origin of parameter
space $V_i=1+i+\delta$ and the other three readings
vanish. The system at the centre is triangular with
positive diagonal $\delta,\ldots,\delta+n$.
The optical fields in the triangular frame are
given in Section~\ref{s:reductions}.
Differentiate with respect to the $j$th input constant,
numbering from zero. Starting with variation
$e^{(\delta+j)\tau}$ in $f_{j-1}$, the linear recurrence
is
\[
 \dot W_i=\dot Y_{i-1},\qquad
 \dot Y_i=\dot W_{i-1}+2(\delta+i)\dot f_{i-1},\qquad
                        \partial_r\dot f_i=\dot Y_i ,
\]
where dots denote variations. Hence the final $\dot Y_n$
has degree $n-j$ in $r$ and its derivative of that order
is $e^{(\delta+j)\tau}\prod_{i=j}^n2(\delta+i)$.
The rotation has lower spatial degree. Thus the
$D_3^{n-j}B_{11}$ entries have nonzero diagonal and
all higher words vanish at first order.

At a stationary end the successive $V_i$ satisfy
$v_{-1}=\delta$, $v_i=1\pm v_{i-1}$, the minus sign
when $|f_{i-1}|\to\infty$. For the future limit this
can happen only for $v_{i-1}>0$, by the scalar linear
equation in \eqref{e:gowdy}. If any input is nonzero,
the first such input grows exponentially, so
$|v_n|<1+2u$. The final diagonal is
$g(q,-1-q,-q(1+q))$, $q=(v_n-1)/2$. It has
$q\equiv\pm u\bmod1$, and interchanging the first two
axes replaces $q$ by $-1-q$. Take $q\ge-1/2$.
For $q>0$ the new pair is $Q(q,1)$, using the smaller
member $Q$ of \eqref{e:pair}. For $q<0$ it is
$Q(-q,1+q)$. These are the first two operations of
Proposition~\ref{p:exit}.

\subsection{Two spatial variables}

For $1<u<2$ put
\[
       d_0=g-1,\qquad r_0=1-2g,\qquad k_0=3-u-2g .
\]
In this subsection $k_0$ denotes a velocity. Start with
a Kasner solution in an upper triangular coframe in
order $z,y,x$ of diagonal lengths $L,B,A$.
Its symmetric velocity in that frame and the evolution
of its entries are
\begin{equation}\label{e:toda}
 K_0=\begin{pmatrix}d&a&0\\a&r&b\\0&b&k\end{pmatrix},\qquad
 \begin{aligned}
 d'&=2a^2,& r'&=2(b^2-a^2),& k'&=-2b^2,\\
 a'&=(r-d)a,& b'&=(k-r)b .
 \end{aligned}
\end{equation}
Indeed the upper part of the antisymmetric angular
velocity is the upper part of $K_0$, and $K_0'$ is
its commutator with $K_0$. Keep the eigenvalues
$d_0,r_0,k_0$, which are distinct. The diagonals near
this ordering are smooth functions of $a,b$ by the
characteristic polynomial. Put $a=0$ for $u<3/2$.

Apply the inversion for a single spacelike symmetry
in Section~\ref{s:reductions}, using the orientation
$y,z,x$ and zero time component of the connection.

Use first the fibre $z$ and then $y$. Write the
second initial coframe row as $B(\dd y+R\dd x)$,
so $R'=2b A/B$. The zero in \eqref{e:toda} gives
$\omega_y=\omega_t=0$, $\omega_x=-2a L/B$ for the
first twist. Set
\[
 C=\omega/L^2,\quad D=1+C^2,\quad \Lambda=L^{-2}/D .
\]
The first transformed fibre form is $\dd z+P\dd y+Q\dd x$.
Equation \eqref{e:twist-invert} gives
$P_x=-4d L^2 C$, $P_t=-2aL^3 B(1-C^2)$, $Q_t=R P_t$.
The next squared length and twist are $L_1,\omega_1$.
Use
\[
 M=\Lambda P/(LB),\qquad L_1=(LB)^2(1+M^2)/\Lambda,
                   \qquad E=\omega_1/L_1 .
\]
The centre values of $C,M,E$ supply three independent
constants. With $\mu=c_C$, $\nu=s_C$, differentiation gives
\begin{equation}\label{e:angles}
 \begin{aligned}
 C'&=-2d C,\qquad M'=m M+2a\mu,\qquad m=2d\mu-d-r,\\
 \ell&=\tfrac12(\log L_1)'=d+r-d\mu+m(1+c_M)/2+a\mu s_M,\\
 E'&=-2\ell E+2\nu(d c_M+a s_M).
 \end{aligned}
\end{equation}
For the last identity use
$\omega_{1,t}=((LB)^2-\Lambda^2 P^2)P_x+
2(LB)^2(\Lambda_x/\Lambda)P$.
At $a=b=C=M=E=0$ the final ordering $y,z,x$ has
velocity $K(1,u)$. The successive rates for $a,b,C,M,E$
are $2-3g,2-u,2-2g,2-g,2$ in triangular order.

We record the spatial formulas since the parameters
can approach infinity at very different times. Put
\[
 W_1=Q-RP,\quad J=L^4 A B D\sqrt{1+M^2},\qquad
 X=x/(LB),\quad Z=\left(z+\int_0^x W_1\,\dd x'\right)/J_o ,
\]
using $o$ for a central value. The last metric has
spatial part
\[
 L_2(\dd y+\alpha_2)^2+(LB)^2 L_2^{-1}(\dd z+W_1\dd x)^2
       +N_2^2(LB)^{-2}\dd x^2,
\]
where $N_2=J LB/\sqrt{L_2}$ and $L_2=L_1^{-1}/(1+E^2)$.
On fields independent of $y$ the two horizontal optical
derivatives are $j\partial_Z,\partial_X$ with $j=J/J_o$.
Direct integration and \eqref{e:twist-invert} give
\begin{equation}\label{e:double-chart}
 \begin{aligned}
 C&=C_o-2aX,\quad DM=D_oM_o-4dC_oX+4daX^2,\\
 j&=\frac{\sqrt{D^2+(DM)^2}}{D_o\sqrt{1+M_o^2}},
        \qquad l=L_1/(L_1)_o=j^2D_o/D,\\
 l^{-1}\partial_X(lE)&=m s_M-2a\mu c_M,\qquad
                j\partial_Z E=-2b/\sqrt{1+M^2}.
 \end{aligned}
\end{equation}
For example the second connection before inversion has
$\alpha_z=MLB/L_1$, $\alpha_x=R+\alpha_z W_1$.
Its two time derivatives give the last line.
For the last twist $\omega_2$, in all directions,
\[
 \binom{\dd\log L_2}{\dd\omega_2/L_2}
  =\begin{pmatrix}c_E&-s_E\\s_E&c_E\end{pmatrix}
                         \binom{\dd\log L_1}{\dd\omega_1/L_1}.
\]

Linearize at the indicated diagonal with $C_o,M_o,E_o$
denoted by $c,l_0,e$ to first order. Then
\[
 C=c-2aX,\quad M=l_0-4d_0 c X+4d_0a X^2,\quad
 E=e-2b Z+\int_0^X (2(2-g)M-2a)\,\dd X' .
\]
Since $B_{11}=\omega_{2,t}/L_2$ in the triangular frame,
its linear part is $4d_0 C-4E$. The highest derivatives
of its columns are
\begin{equation}\label{e:columns}
\begin{array}{c|ccccc}
 \text{parameter}&e&l_0&c&a&b\\ \hline
 \text{word}&\varnothing&3&33&333&2\\
 \text{value}&-4&-8(2-g)&32d_0(2-g)&-64d_0(2-g)&8 .
\end{array}
\end{equation}
Indeed the lengths have zero first variation and the
fibre shears use a spatial derivative of the twist.
The horizontal shear is proportional to $bM$.
Thus the angular velocity has lower degree. Rotation
to a Fermi frame preserves the displayed coefficients,
and the two single variable columns in $X$ and $Z$
are independent even at a repeated growth rate.
Together with the constant Kasner parameters this proves
the tangent assertion used in \eqref{e:attract}.

\subsection{The outgoing pair}

At a diagonal limit of \eqref{e:toda} the first
inversion reflects the $d$ velocity if $C=0$, keeping
it if $|C|=\infty$. The next choice $M=0$ or
$|M|=\infty$ keeps or interchanges the first two axes.
The last inversion reflects the resulting $y$ velocity
$\ell$ if $E=0$. These claims follow from
\eqref{e:angles} and the length formulas. All operations
preserve the integral quadratic parametrization, up to
permutation. In particular none of the successive
coefficients $d,m,\ell$ at the corresponding stationary
choices vanish for irrational $u$.

When $b=0$, $d+r=-g$ throughout. The final $y$
velocity divided by $g$ is
$q=\pm(r+(1-\mu)d)/g$ or $\pm d/g$ at the limiting
permutation. Thus $q\equiv\pm u\bmod1$ and $|q|\le u$.
Indeed the possible magnitudes are $u,u-1,2-u$ and,
when the first two eigenvalues interchange, $3-u$ with
$u>3/2$. Equality $q=u$ requires no interchange and
$C=M=E=0$ throughout. The outgoing diagonal therefore
has exactly the arithmetic of \eqref{e:gowdy}.
In fact this entire solution belongs to the first family.
Here $W_{1,t}=-R'P=0$, so a fixed change of $z$ removes
$W_1$. Then $E_Z=0$ and \eqref{e:twist-invert} gives a
time independent $\dd x$ component of $\alpha_2$, which
can be removed by a change of $y$. The orbit planes are
orthogonal to the $x$ direction and have area density
$LB\propto e^{-gt}$. In Fermi axes adapted to these planes
all words containing $D_1,D_2$ vanish and $k_{13}=k_{23}=0$.
On this invariant subsystem the only positive readings
in \eqref{e:attract} are the $D_3^jB_{11}$, and the three
free neutral directions are scale, angle and rotation
in the plane. The first family realizes exactly these
directions. Uniqueness on a past half line, justified
in Section~\ref{s:residence}, gives the assertion.

When $b\ne0$ put $X_*=-\lim(\log(LB))'$,
$Z_*=-\lim(\log J)'$. The final diagonal is
$(\rho,-X_*-\rho,-Z_*-\rho)$ with $\rho^2=X_*Z_*$.
The table gives successive cases, testing the initial
centre values in order and taking the first applicable row.
\begin{equation}\label{e:double-end}
\begin{array}{c|cc|c}
 &\sqrt{u X_*}&\sqrt{u Z_*}&\operatorname{sign}\rho\\ \hline
 a\ne0&2-u&2u-3&-\\
 C_o\ne0&u-1&2-u&-\\
 M_o\ne0&u-1&1&-\\
 E_o\ne0&u-1&u&-\\
 \text{otherwise}&u-1&u&+
\end{array}
\end{equation}
For verification, if $ab\ne0$ the final diagonal of
\eqref{e:toda} must be decreasing, by the two equations
for the off-diagonal entries. Thus it is $(k_0,r_0,d_0)$.
Here $C\to0$, $m\to3u+8g-10<0$, $M\to0$ and
$\ell\to(2-u)(2u-3)/u>0$. Hence $E\to0$. If $a=0$
it is $(d_0,k_0,r_0)$. With $C_o\ne0$ we have
$|C|\to\infty$, $M\to0$, $\ell\to k_0>0$.
With $C_o=0$ the equation for $M$ is homogeneous and
its limiting rate is $u-g>0$. The limit of $\ell$ is
then $-d_0$ for $M_o\ne0$ and $1-u$ otherwise. In the
last case the equation for $E$ is homogeneous as well.
Substitution in $J'/J=d+k-d\mu+\ell$ gives the table.
Existence of all these limits follows below.
The first four rows give, respectively, four, three,
two and one ordinary subtractions after ordering.
The last gives $(P,P-Q)$, the third operation of
Proposition~\ref{p:exit}. Its loss of height in these
units is $4-2u$.
\section{Uniform comparison through successive exits}\label{s:residence}

The times separating two of the changes in
\eqref{e:double-end} can be arbitrarily long. We will use
a uniform bound on the number of such intervals.

\subsection{Compact parameters and moving boxes}

Compactify each scalar variable $v=f_i,C,M,E$ by
$\arctan v\in[-\pi/2,\pi/2]$. Each equation $v'=hv+f$
has $h,f$ depending only on earlier variables. The
angle equation has right side
$(h s_v+f(1-c_v))/2$. At an equilibrium of the preceding
variables $f=0$ and $h\ne0$, by the irrationality and
the stationary velocity formulas. Include the compact
isospectral set of \eqref{e:toda} in the second model.
Write $Z$ for the full state and $\mathcal V$ for the
finite set of equilibria at a fixed choice of the spectrum.
Uniformly over complete trajectories,
\begin{equation}\label{e:residence}
             \int_{\RR}\dist(Z(t),\mathcal V)^2\,\dd t\le C .
\end{equation}
For \eqref{e:toda} integrate $(d-k)'=2(a^2+b^2)$ and
use simplicity to solve for the diagonal near each
permutation. Before adjoining an angle, divide time into
intervals spent near the preceding equilibria and the
rest. Enter through small inner balls and leave through
concentric outer balls. The remaining time and the number
of traversals are bounded by the induction hypothesis
and bounded speed. On each such interval $h$ has fixed
sign and modulus bounded below. Integrating
$c_v'=h s_v^2+f s_v(1-c_v)$ controls $\int s_v^2$ by
a constant plus $C\int f^2$. This proves
\eqref{e:residence} by induction. There are only finitely
many changes, uniformly. At each stationary point
the linearization on the isospectral set and the successive
angles is hyperbolic. On an interval $(a,b)$ spent there
we have
\begin{equation}\label{e:residence-tail}
           |Z(t)-Z_*|\le C(e^{-\kappa(t-a)}+e^{-\kappa(b-t)}) .
\end{equation}
Integrate stable and unstable parts from opposite ends,
absorbing quadratic terms with this weight in small
outer balls. Infinite endpoints follow by taking limits.

We justify the uniformity in actual spatial coordinates.
In \eqref{e:gowdy} recover the angles on a fixed
$r$ interval by the second equation, also smooth at
the compactified endpoints. Write the first two optical
vectors as $U\partial_y,V_0(\partial_z-Q\partial_y)$
with $U=N e^{(\tau-P)/2}$, $V_0=N e^{(\tau+P)/2}$.
Use coordinates
\[
   X_1=(y+Q_o z)/U_o,\qquad X_2=z/(V_0)_o,\qquad X_3=r/g .
\]
The speed matrix and its inverse are uniformly smooth
on fixed boxes by the spatial equations for $P,L,Q$,
since $(V_0)_o/U_o=e^{P_o}$.
At fixed labels the velocities are
$-(\log U_o)'X_1+g W_o X_2$,
$-(\log(V_0)_o)'X_2$ and $gX_3$.

In \eqref{e:double-chart} take $X_3=X,\ X_2=Z$.
The ratios $D/D_o,j,l$ are smooth and bounded away
from zero on compact boxes. The two components
giving $j$ are
$(D/D_o)\cos(\arctan M_o)$ and
$DM/(D_o\sqrt{1+M_o^2})$. At a zero of the first,
the second is $\pm1$. The direction of this vector
gives the angle of $M$. Integrating the last line of
\eqref{e:double-chart} writes $lE$ as $E_o$ plus a
smooth bounded term. The same argument therefore works
for the last angle. The horizontal velocities at fixed
labels are
\[
 X_3'=-(d+r)X_3,\qquad X_2'=-(\log J_o)'X_2
       -2b\int_0^{X_3}j(v)\frac{M(v)}{\sqrt{1+M(v)^2}}\,\dd v ,
\]
using $W_{1,t}=-R'P$. Use $(N_2/\sqrt{L_2})_o$ as
longitudinal unit, in radial gauge for the fibre form on
each slice. Its spatial curl in these units is smooth by
\eqref{e:twist-invert} and the formula for the last twist.
Integration along rays recovers the form. Its time change
at fixed labels is given by the other two entries of
\eqref{e:twist-invert}. Subtract the time derivative of
the radial primitive, including the two horizontal
velocities. The difference is exact on the box, and its
primitive vanishing at the centre gives the longitudinal
coordinate shift. Thus the longitudinal velocity is affine
in $X_1$, with smooth coefficients on every horizontal
box. The metric and the field equations in these units
extend by continuity to every boundary state.

In both cases, in descending order of $i$, the equations
at fixed labels have the form
\[
 X_i'=g_i(t)X_i+H_i(t,X_{i+1},\ldots,X_3),\qquad
        \int_s^t g_i\ge c(t-s)-C .
\]
The inequality follows from \eqref{e:residence-tail},
since at equilibrium the coefficients are the three
positive optical contraction rates. The speed in the
$i$th coordinate is bounded in terms of the later
coordinates alone. For a prescribed final box integrate
$r_i'=g_i r_i-C_i$ backwards, choosing $C_i$ larger
than the bound on $|H_i|$ plus this speed by at least one.
The half widths stay between positive constants, giving
strictly outgoing boundaries. The backward map of fixed
labels contracts by $C e^{-c'(t-s)}$, also in every
fixed positive derivative. This follows by triangular
integration, using $H_i(t,0)=0$ and reducing $c'$ once.

The triangular frame rotation rate and its spatial
derivatives vanish at equilibrium, so they have bounded
time integrals. Rotate to the Fermi frame by integration
from $-\infty$. The centre rotation has an exponentially
accurate constant value on the interior of each long
interval, by \eqref{e:residence-tail}. In positive spatial
derivatives the contribution of earlier intervals is
exponentially small by contraction of the backward label
map. This proves \eqref{e:residence-tail} also for the
physical fields in Fermi axes, with a fixed rotation
allowed on each interval. Near the original incoming state
all active parameters decay exponentially backwards, also
after differentiation in their initial values, since
the linearization has positive spectrum. Parameter
derivatives of the fixed spectrum cost only polynomial
time factors in this decay. Differentiating the rotation
integral proves the smooth dependence used in
\eqref{e:attract}. At linear order the integral preserves
the spatial degree bound on the rotation rate.

\subsection{Recognizing an intermediate Kasner interval}

A complete orbit of either compact system has Kasner
limits in both directions. Its past limit may differ
from the one used to construct the system. Rotate and
rescale at the past limit and apply \eqref{e:attract}
from arbitrarily early times. It agrees locally with
one of the incoming families at this new parameter.
All the possible stationary parameters are irrational
when the initial ratio is irrational, by the integral
formulas above. We can use a common finite order for
the finitely many new families over a compact range.
The equality persists along the central line by local
uniqueness. Indeed the backward domains for a fixed
finite reading enter a fixed large ball on sufficiently
early slices, by the box estimate and the strict optical
contraction on the past tail. Consequently the endpoint
classification holds for the entire compact system,
including the boundary angles. A constant Kasner
solution contributes no operation.

After the first departure $|m|=\rho$ any sufficiently
close approach to an equilibrium gives a pair obtainable
by a bounded positive number of the listed operations.
Otherwise take a sequence approaching a specified
equilibrium, with initial parameters converging to the
compact irrational set and departure at time zero.
The first limiting orbit is nonconstant by the full rank
of the growing readings. If its forward limit differs
from the specified equilibrium, shift the sequence to
its first departure from a small ball about that forward
limit after approaching it arbitrarily closely. A diagonal
choice of approach times is possible by convergence on
finite intervals. The shifted limit has this point as
its past limit by \eqref{e:residence-tail}. Repeat until
the specified equilibrium is reached. Each departure
uses a fixed amount of \eqref{e:residence}, so the number
of repetitions is bounded. The limiting integral matrices
agree exactly, since their actions agree on an irrational
pair. The rational boundaries of this finite computation
are separated, hence the same operations work on the
sequence, a contradiction.

\subsection{Return at the original order}

We complete the proof of Proposition~\ref{p:exit}.
At the departure the error relative to the matched
model is $O(e^{-cH})$. Its moving boxes up to a fixed
multiple of $H$ fit within the domain of dependence of
the comparison. In fact the required final ball in
new units is bounded in the old units by the lower bound
on the new positive velocity. The box argument gives a
fixed bound for its backward extent. For a large fixed
time $B$ just after departure keep the model close to
the incoming Kasner solution on this larger ball by
taking $\rho$ small. Fit the box at $B$ into a sphere
of radius $r(B)$ and continue back with
$r'=(\min g_i)r/2-2$. Then $r(0)\le4/\min g_i+
e^{-B\min g_i/2}r(B)<R_0$ with these choices.

Identify the radial charts at departure and evolve in
the moving coordinates of the model. At order $M$ the
initial word error bounds the ordinary $H^M$ error of
the fields and frame by \eqref{e:radial-time} and
\eqref{e:cone-difference}. At the top two orders one
first recovers the derivatives of $W$ from the words
and one fewer derivative of the frame, then the frame
from the radial integral with factor $s^{j-3/2}$ in
order $j$. If the label velocity is $Y$ and the speed
matrix $P$, the equations are
\[
  (\partial_t+Y\cdot\partial)W=\cA_W(P\partial)W+\cQ(W,W),
 \qquad
  (\partial_t+Y\cdot\partial)P=-\cG(k)P+P\partial Y .
\]
Here $Y$ uses the sign of the label velocity, opposite
to that in \eqref{e:cone-frame}. At fixed low order the
difference energy grows by at most $C e^{Cs}$ in elapsed
time $s$. Thus a fixed $\eta>0$ gives exponential
accuracy for $0\le s\le\eta H$.

To keep $\eta$ independent of higher orders, group all
words of the same length $j$. The linear terms acting
on their top order have forward norm at most
\begin{equation}\label{e:slot-gain}
               C_j e^{(C_0-c_0j)(s_2-s_1)} .
\end{equation}
Each slot contributes $-\cG(k)$ by time commutation
and at most $C|\cC(W)|$ by spatial commutation. Near
a stationary state this gives uniform damping per slot.
The complementary intervals have bounded total length
by \eqref{e:residence}. Volume and reaction terms cost
a fixed constant independent of $j$. This proves
\eqref{e:slot-gain} by integration on the moving boxes.
Choose the low order above $(C_0+1)/c_0+6$.
For higher orders the principal coefficient difference
multiplies one more derivative of the model. All other
products of positive words have total length $j$ with
each shorter, so one factor can be put in supremum norm
using two more lower layers. Induction with
\eqref{e:slot-gain} preserves the low order error
exponent. For $D^jP$ use the transport equation, in
which $D^j(\partial Y)$ uses at most $j-1$ derivatives
of $P$. This also proves the estimate for a first
variation with initial bound $e^{bH}$, allowing
$e^{(b+\sigma)H}$ on the interval for any fixed
$\sigma>0$ by reducing $\eta$ before choosing $M$.
For this estimate leave one additional order on the
unvaried solution.

There is a single stationary interval of length at least
$c_\eta H$ inside $[\eta H/2,\eta H]$ by
\eqref{e:residence}. At its midpoint change units and
rotate to the limiting axes. The frame is close in $C^1$
to a constant orthogonal frame in those units. The
radial map is embedded and the word bounds at order
$M$ return with no loss, by bounded Jacobians.
The preceding identification of the stationary pair
proves Proposition~\ref{p:exit}.

\subsection{An estimate in the middle of a wait}\label{s:word-gain}

On $[H/4,3H/4]$ the error in \eqref{e:wait-two} is
exponentially small at all the reserved orders. At the
midpoint and on fixed fractions of this interior we have
\begin{equation}\label{e:linear-orders}
 |D_I k|\le C_I e^{-\gamma |I|H},\qquad
 |D_I(B,A)|\le C_I e^{-\gamma(|I|+1)H}.
\end{equation}
The same bounds hold for a first variation after division
by $e^{(b+C)H}$ if its initial size was $e^{bH}$.
The constants $\gamma,C$ precede the maximum order.
To verify this, use \eqref{e:slot-gain} with weight
$e^{\beta js}$ from the start of the interior interval.
For bounded $j$ take $\beta$ small enough for the
exponential smallness already obtained. At high orders
the two shorter weights multiply to the full weight.
Integrate the damped inequality, then use two extra
orders for embedding and decrease $\gamma$ to cover
the additional unit of degree on $B,A$. For a variation
use $e^{\beta js-bH-C_1s}$ with $C_1$ above the low
order growth rate, starting the low order comparison
at the beginning of the wait. The frame variation in
the principal part multiplies a higher unvaried word,
so the same induction applies. On a permanent wait
one may use any sufficiently large $H$.

In the radial coordinates of the middle slice set
the central lapse to one by a constant metric scaling.
The same estimates give
\[
 \left|\partial^j(\gamma,\gamma^{-1},N,N^{-1},
                               \gamma^{-1}NK_{\rm g})\right|
               \le C_j e^{-\gamma_1 jH},\qquad j\ge0 ,
\]
with the analogous variation estimate. In fact in
\eqref{e:radial-time} a derivative hitting $z$ is paid
by the extra degree of the bracket. Then use
$D\log N=A$, $\Omega=NP^{-t}$ and $\alpha=N^2/\det P$.
Replacing the first coordinate by
$\int_0^{x_1}\alpha(v,x_2,x_3)\dd v$ gives density one
with the same bounds. We carry this coordinate along
the original labels when starting a comparison at this
slice.
\section{Exponential polynomials for the spatial geometry}\label{s:polynomials}

A long wait has consequences far beyond the first departure
from it. To see this we need absolute errors for the metric,
also at times when its incoming approximation has ceased to
be comparable to it. We work at density one and write
$g=\gamma$, $Z=\det g$, $\mathcal V=g^{-1}NK_{\rm g}$.
Here $Z$ denotes the squared volume. The four quantities to
expand and their initial weights are
\begin{equation}\label{e:four}
\begin{array}{c|cccc}
 &X=\cof g&Y=Zg&Z&M=Z^2\mathcal V\\ \hline
 L&(1,1,0)&(2,1,1)&(1,1,1)&(2,2,2).
\end{array}
\end{equation}
Throughout the rest of the paper $\mu^2$ for a weight denotes
$\mu\mathsf G^{-1}\mu^t$.

\begin{lemma}\label{l:tables}
At the middle slice of Section~\ref{s:word-gain} put $s=0$,
$E=e^{-\gamma_1 H}$. For any fixed $n$ the jets of the data
determine four finite sums of the form
\begin{equation}\label{e:abs-table}
 \sum_{j=0}^n\ \sum_\mu e^{2\mu(\nu)s} P_\mu(s),\qquad
 \mu\in\NN_0^3,\quad |\mu|_1=|L|_1+2j,\quad \mu^2\le L^2 .
\end{equation}
Here $\nu$ is \eqref{e:series} through spatial order $2n$.
The degrees are at most $2j$ and, for any reserved finite
number of derivatives,
\[
 |\partial^a \nu|\le C_n E^a,\qquad
 |\partial^a [s^i]P_\mu|\le C_n E^{2j+a}.
\]
These estimates also hold for one variation divided by
$e^{BH}$ as in Section~\ref{s:word-gain}. On the given compact
set all the frequencies $2\mu(\nu)$ are negative and those
of $Y,Z,M$ are at most $-c/(1+n)$. The neighbourhood of the
compact set can depend on $n$. The error on the initial slice
is $O_n(E^{2n+1})$.
\end{lemma}

\subsection{The support of the expansion}

We give the algebra including the coefficients that will
detect a final Kasner state. Use roots
$a=\ell_3-\ell_2$, $b=\ell_2-\ell_1$, $c=2\ell_1$
as linear forms on the logarithmic lengths, and let
$Q_+$ be their nonnegative integral span. Write
$S_r^0=I-r^\sharp r$, $r^\sharp=\mathsf G^{-1}r^t$.
In coordinates $(y,z,x)$ take the upper unit triangular
coframe $C$ with entries $q,\chi,w$ in positions $12,13,23$,
scaled on the left by $\diag(e^{\ell_i})$. Put
\[
 B_2=\partial_z-q\partial_y,\quad D=\partial_x-\chi\partial_y,
 \quad k_a=p_w,\quad k_b=p_q+wp_\chi,\quad k_c=Dq-B_2\chi .
\]
The canonical one-form and the lower half of the mixed matrix
in this coframe are
\[
 2\nu^t\mathsf G\delta\ell+p_q\delta q+p_\chi\delta\chi+p_w\delta w,
 \qquad
 \begin{pmatrix}\nu_1&*&*\\ k_b/2&\nu_2&*\\
                     p_\chi/2&k_a/2&\nu_3\end{pmatrix}.
\]
The stars in $C\mathcal V C^{-1}$ are obtained by symmetry
with the squared length ratios $e^{2b},e^{2(a+b)},e^{2a}$.
These formulas follow by inserting $\delta C\,C^{-1}$ into
$\tr((\mathcal V-I\tr\mathcal V)g^{-1}\delta g)$.

For $r=a,b,c$ write $U=k_r/(2r(\nu))$, $T=e^{2r(\ell)}$,
$F=1+TU^2$, $J=TU/F$. The single root substitution $\Psi_r$
adds $-r^\sharp(\log F,k_rJ)/2$ to $(\ell,\nu)$ and makes
the following further changes:
\begin{equation}\label{e:three-pulses}
\begin{array}{c|l}
 a&\Delta w=J\\
 b&(\Delta q,\Delta\chi,\Delta p_w)=(1,w,-p_\chi)J\\
 c&(\Delta p_q,\Delta p_\chi)=((D-2\chi_y)J,-(B_2-2q_y)J).
\end{array}
\end{equation}
Replacing $F$ by $TU^2$ defines the completed reflection
$S_r$ with velocity $S_r^0\nu$. The change of the diagonal
one-form is $-k_r\delta J$. The other terms give
$k_r\delta J$ at a swap and $-J\delta k_r$ under the integral
at $c$. Thus both maps are canonical, and direct composition
gives $\Psi_r S_r=\Psi_r$.

We detail why only finite polynomials enter at one root.
After $\Psi_r$ the kinetic term and the active square
$T k_r^2/2$ combine to give the free diagonal kinetic energy
and the remaining kinetic squares. At a swap $i,i+1$ the
two metric terms become
\[
 e^{2\ell_i}C_i^{\otimes2}+
 e^{2\ell_{i+1}}(C_{i+1}+U C_i)^{\otimes2}.
\]
The curvature weights in $Z\Scal_g$ in any such coframe of
unit determinant are $2\ell_i,\ell_i+\ell_j$ in the convention
$e^{2\mu(\ell)}$, by \eqref{e:partial-H}.
Twice the remaining kinetic energy at $a,b$ respectively is
\[
 e^{2b}\{k_b^2+e^{2a}(p_\chi+Uk_b)^2\},\qquad
 e^{2a}\{k_a^2+e^{2b}(p_\chi-Uk_a)^2\}.
\]
At $c$ the cancellation is \eqref{e:cancel-H} in triangular
variables. More explicitly, for $(D',\delta,G')$ equal to
$(D-wB_2,2(\chi_y-wq_y),k_b)$ or $(B_2,2q_y,-p_\chi)$,
put $x'=D'c-\delta$, $h'=D'\log F$. The pair of diagonal
brackets contributes the change
$((x'-h')^2-(x')^2)/2$ after removing the squared optical
length. This follows by shifting their two coefficients by
$-h'/2,h'/2$ and $\log\sqrt Z$ by $\log F/2$. The identity
\[
 (x'-h')^2+T^{-1}F^2(G'+(D'-\delta)J)^2
 =(x'+2UG')^2+T^{-1}\{G'+T(D'U+\delta U-U^2G')\}^2
\]
removes the denominators. The remaining direction gains $F$,
absorbing each logarithmic derivative. The cross term with
the active twist has cancelling factors $F,F^{-1}$.
Consequently every correction to the free Hamiltonian is
supported in $Q_+\cap Q_+ S_r^0$ away from zero.

Likewise each expression in \eqref{e:four} after $\Psi_r$
is a finite sum in $L+Q_+$. For the mixed matrix at a swap,
the lower part with the active upper entry gives the original
lower matrix in coordinates. Conjugating the two remaining
upper entries back gives, in twice the $13$ entry,
$e^{2(a+b)}(p_\chi+Uk_b)$ or $e^{2(a+b)}(p_\chi-Uk_a)$.
At $c$ the factors of the squared lengths are $F^{-1},F,F$,
the factor of $Z$ is $F$ and the momentum increments have
denominator at most $F^2$. The two upper entries involving
the first row gain $F^2$. This explains the volume powers
chosen in \eqref{e:four}.

Construct a substitution $\mathcal N$ from the free flow
$\ell'=\nu$, $(\nu,C,p)'=0$ to the spatial evolution by
removing the positive Hamiltonian weights in increasing
root height. At a weight $\beta$ the generating functional
is the remaining Hamiltonian term acted on by the inverse of
\[
  2\beta(\nu)+\sum_{|\alpha|>0}\partial^\alpha\nu\cdot
                      \partial_{\partial^\alpha\ell}.
\]
This is the finite inverse \eqref{e:homological}, commuting
with spatial differentiation. The bracket with the free
Hamiltonian cancels the term and all other brackets add
weights. Uniqueness follows even among substitutions tangent
to the identity by taking the first difference, solving for
$C,p,\nu$ and then for $\ell$. Applying the same construction
after $\Psi_r$ gives
\[
 \mathcal N=\Psi_r\mathcal N_r,\qquad
 S_r\mathcal N_r=\mathcal N_r S_r .
\]
Indeed the support cone just proved is reflection invariant,
and at fixed coefficients of the other two roots the allowed
$r$ coefficient has a finite upper bound. Conjugation by
$S_r$ preserves this class since the constant logarithmic
shifts cancel. Uniqueness proves the identity.

For any entry of \eqref{e:four} on $\mathcal N$, write
$A_\mu$ for the coefficient of $e^{2\mu(\ell)}$.
The finite calculation at each transverse degree now gives
\begin{equation}\label{e:extreme}
 e^{2(\mu W)(\ell)}A_{\mu W}
           = e^{2\mu(S_W\ell)} A_\mu(S_W f)
 \qquad(f=(\ell,C,\nu,p))
\end{equation}
for every product $W$ of the three reflections with the same
product $S_W$ of completed maps. In particular the support
stays in $L+Q_+$ under every reflection. The same argument
as in Lemma~\ref{l:divisors} applies to the full substitution.
At the first inadmissible pole its weight $\beta$ has positive
square. Choose $r$ with $\beta r^\sharp>0$. The pole survives
removal of $\Psi_r$, which divides only by $r(\nu)$ in its
series. Commuting $S_r$ past $\mathcal N_r$ gives a forbidden
pole at lower height, since $k_r$ is a unit at a generic point
of the velocity hyperplane. This proves cancellation also
for the inverse substitution.

Repeatedly reflect a weight where $\mu r^\sharp>0$.
At each step its height above $L$ decreases. At the end it is
a nonnegative integral combination of the first three weights
in \eqref{e:four}, since these pair with $r^\sharp$ as minus
the coordinate rows. They are future causal. For the final
weight $\eta$,
$(\eta-L)\mathsf G^{-1}(\eta+L)^t\le0$. This proves the square
bound and causality, hence nonnegativity of the three entries.
For timelike $L$ equality requires $\eta=L$ since $\eta-L$
would be null and orthogonal to $L$. For the cofactor also
multiples of $(1,1,0)$ can be null. We will use the orbit of
the primitive weight. On the three initial orbits the
coefficients in \eqref{e:extreme} are squares, with the
affine time exponential removed. They are the squares of
the corresponding exterior product of two free rows,
the signed determinant times one row, and the signed
determinant, respectively. Indeed the three initial
coefficients in triangular variables are the tensor squares
of $(qw-\chi,-w,1)$, $(1,q,\chi)$ and $1$. The shifts in
$S_W$ use no undifferentiated lengths beyond the reflected
linear term and no derivatives of lengths. Thus these
coefficients are constant in time.

\subsection{Computing with all three principal axes}

Here are details connecting the algebra with the actual jets.
Let $\theta$ denote a free coframe with $\theta_i'=\nu_i\theta_i$,
$d_0=\det\theta$, $n_0=\diag\nu$, and write
\[
 g=\theta^t H_0\theta,\qquad
 \mathcal V=\theta^{-1}K_0\theta,\qquad
 H_0'=2H_0K_0-n_0H_0-H_0n_0,\quad
 K_0'=[n_0,K_0]+\mathcal R(H_0).
\]
The last term is the mixed spatial right side of \eqref{e:R}
in this frame. Start with $I,n_0$. Each occurrence of
$\mathcal R$ adds two spatial factors, each of weight
$\one-\varepsilon_i$ or $\varepsilon_i+\varepsilon_j$, from
$d_0(\theta^{-1})^a{}_i\partial_a$ or
$-\theta_i\cdot\curl\theta_j$. This follows by the Koszul
formula since a derivative of the common factor introduces
just a derivative of $\log|d_0|$. At positive spatial degree
$2j$ the added row weight $\rho$ has sum $4j$.
Solve first for $(K_0)_{ab}$ and then $(H_0)_{ab}$ by
\eqref{e:homological} with scalar parts
$\rho(\nu)\mp(\nu_a-\nu_b)$. Symmetry follows by applying the
same uniqueness first to $H_0K_0-K_0^tH_0$, then to $H_0-H_0^t$.

In the four entries of \eqref{e:four} the total row weight
$2\mu$ is $\rho$ plus respectively
\[
 2\one-\varepsilon_a-\varepsilon_b,\quad
 2\one+\varepsilon_a+\varepsilon_b,\quad
 2\one,\quad 4\one-\varepsilon_a+\varepsilon_b .
\]
Row signs make these even. Direct substitution gives
$\mu-L\in Q_+$ with coefficient $j$ on $c$.
These are precisely the preceding coefficients. Indeed in
triangular variables write the free rows as
$\diag(e^{\ell_i})L_0 C$, with $L_0$ lower unit triangular
diagonalizing the free lower matrix,
$L_0^{-1}n_0 L_0=C\mathcal V_0 C^{-1}$.
The resulting series recovers the triangular variables by
taking the three principal minors, the ratios in their
rows and the lower entries of $C\mathcal V C^{-1}$. Its
leading substitution is the identity, so uniqueness applies.
Conversely this factorization is available for arbitrary free
rows after a constant coordinate change and uses only pivots
and velocity gaps. This proves the denominator and extreme
coefficient assertions in a principal coframe as well.

Invert on the given slice in increasing spatial degree.
The leading inverse is the ordinary simple spectral
decomposition, used at every order. Its velocity is
\eqref{e:series} by uniqueness. Insert these finite free
fields into the forward expansion through degree $2n$,
keeping their velocities in the exponentials. Each time
power uses at least one spatial differentiation of an
exponential. The estimates of Lemma~\ref{l:tables} now
follow by degree counting and Taylor's formula, including
the variation. Finally, if $m=|\mu|_1$ then
$|\mu_\perp|^2=m^2/6+\mu^2$ perpendicular to $\one$.
At a Kasner velocity of negative trace $-h$ this gives
\[
 \mu(\nu)\le-hm/3+h\sqrt{2/3}\sqrt{m^2/6+\mu^2}.
\]
For the last three entries $\mu^2\le-3/2$.
Equality with zero for the first would require a rational
null direction. This finishes the proof of the lemma.

\subsection{The degree at a bounded frequency}

At any $U$ with bounded digits the time polynomials satisfy
the sharper estimate
\begin{equation}\label{e:degree-frequency}
      \deg P_\mu\le C\sqrt{|\mu|_1\,Q_\mu(U,1)},\qquad
 Q_\mu(x,y)=\mu_3 x^2+(\mu_2+\mu_3-\mu_1)xy+\mu_2 y^2 .
\end{equation}
Here $Q_\mu(P,Q)=-\mu k(P,Q)$ and $C$ depends only on
the digit bound. Thus the time degree at order at most
$n$ and bounded frequency is $O(\sqrt n)$.

Indeed $Q_\mu$ is positive semidefinite by its
discriminant $2\mu^2$. Put $q=Q_\mu(U,1)>0$ and
$s=\max(1,(|\mu|_1/q)^{1/4})$. Take as columns of $A$
two consecutive convergents $(p_i,q_i)^t$ to $U$ with
$q_i\asymp s$. Both satisfy
\[
 Q_\mu(p_i,q_i)\le C(qs^2+|\mu|_1/s^2)
                         \le C'\sqrt{|\mu|_1 q}.
\]
By positivity this bounds all coefficients after the
change by $A$, hence the size of $\mu R_A$ with
$k(Az)=R_A k(z)$. The convergent matrix is a product
of inverse subtraction steps, so $R_A$ is a product of
the reflections in \eqref{e:extreme}. These commute
with free translation in the sense that
$S_W F_t^0=F_t^0 S_W$ for $F_t^0\colon\ell\mapsto\ell+t\nu$.
Thus after removing the common time exponential,
\eqref{e:extreme} transfers the degree bound at
$\mu R_A$ to $\mu$. It suffices to do this for
generic free jets, since the bound is a polynomial
identity after clearing denominators.
\section{Growth of the time between exits}\label{s:doubling}

Follow the same normal label throughout. Use $H_i$ for the
wait in Proposition~\ref{p:exit}, in units of its own positive
velocity $p_i$, and $H_i=\infty$ in the permanent case.

\begin{proposition}\label{p:doubling}
For the compact range of Proposition~\ref{p:exit} there is
a fixed finite order and an integer $N_0$ such that one of
the next $N_0$ waits exceeds $2H_i$ whenever they are all
defined in this range. Starting sufficiently close to Kasner
one can continue as long as the angles stay in range.
On every finite prefix of finite waits
\begin{equation}\label{e:doubling}
 \sum_{k\le j}H_k\le C H_j,\qquad
 H_j\ge c\,2^{\lfloor(j-1)/N_0\rfloor}H_1 .
\end{equation}
For any $0<\tau<1$ a sufficiently high fixed order gives
the stronger bound in terms of the positive velocities
in the original time unit,
\begin{equation}\label{e:wait-power}
              H_j\ge c_\tau (p_i/p_j)^{1-\tau} H_i
                              \qquad(i\le j).
\end{equation}
\end{proposition}

\subsection{Comparison over several changes of scale}

Starting at the middle slice of a wait of length $H$ set
its velocity unit to one. On the subsequent balls and boxes
let $\mathcal L=\sum_i(1+p_i\Delta s_i)$, counting each
change of coordinates. For $D_0,M_0,J\ge1$ and
\begin{equation}\label{e:absolute-length}
   \mathcal L\le D_0H,\qquad 0\le s\le JH,\qquad
                     n\ge C_{\gamma_1}(M_0+D_0)
\end{equation}
the four sums of Lemma~\ref{l:tables} approximate the
corresponding tensors in the original labels with error
$\le e^{-M_0 H}$. This holds with fixed low derivatives
and one weighted variation. The coefficient in the lower
bound on $n$ is independent of $J,B$ and the number of
changes. The required lower bound on $H$ may depend on
all of them.

Indeed the normalized fields and coordinate velocities have
bounded low derivatives in each chart. The label changes and
their inverses cost $e^{C\mathcal L}$ at any fixed low order
by their transport equations. The cost is the same for
$p_i^{\pm1}$, and hence for $g^{\pm1}, Z^{\pm1},\mathcal V$
by \eqref{e:transport}. Hold the charts fixed in the labels
for variations. The linearized symmetric energy in each chart
gives the same bound for weighted variations using one more
derivative of the background.

Denote the sums by $X_*,Y_*,Z_*,M_*$, put
$\tilde g=Y_*/Z_*$ and $\tilde V=M_*/Z_*^2$. Clear the
denominators in
\[
 \det\tilde g=Z_*,\quad \cof\tilde g=X_*,\quad
 \tilde g'=2\tilde g\tilde V,\qquad
 \tilde V'=\tilde g^{-1}
     (-\tilde N^2\Ric_{\tilde g}+\tilde N\nabla^2_{\tilde g}\tilde N),
 \quad \tilde N^2=\det\tilde g .
\]
Only fixed powers of $\det Y_*,Z_*$ are needed. The residuals
are bounded by $C_{n,J}(1+H)^{C_n}E^{2n+1}$ since the
identities cancel through degree $2n$, including the two
spatial differentiations in the last equation. All exponentials
are bounded by one. This argument would lose the decay if the
error were first divided by a leading exponential.

While the approximate metric is positive and its inverse and
$Z_*^{-1}$ satisfy twice the preceding bounds, the residual
is thus at most $e^{C\mathcal L+\gamma_1 nH/4}E^{2n+1}$,
also after replacing $\tilde V$ by
$\tilde g^{-1}\tilde g'/2$. Orthonormalize the initial frame
and transport it by the Fermi equation. For the approximate
metric include the additional fields
$(\mathfrak h,2\mathfrak m)$ of \eqref{e:constraint-prop}.
They have symmetric principal part with speeds at most one
and add $-2\mathfrak m$ to the last row of \eqref{e:sym}.
The residual in the additional equations uses at most one
derivative of the spatial residual by the Bianchi identity.
Divide the additional fields by $p_i^2$ at changes of units.

Bootstrap a small fixed $H^6$ difference of the normalized
fields and speed matrices, and a small weighted $H^5$
variation difference. Thus the frame factors converting
the residuals cost at most $e^{C\mathcal L}$ and the
approximate characteristic cones respect the strict margins.
The difference energy with the approximate principal part
costs $e^{C\mathcal L}$ since a coefficient difference hits
one more derivative of the true solution. The variation
equation has in addition the product of the unvaried error
through order six and the weighted true variation. Integration
and changes of chart give the bound
$e^{C'\mathcal L+\gamma_1 nH/3}E^{2n+1}$ for both errors,
using the initial estimate also for the constraints.
Returning to labels costs another $e^{C\mathcal L}$. Under
\eqref{e:absolute-length} with sufficiently large constant
this improves all the bootstrap bounds, including the least
eigenvalue bound. The algebraic residuals give the claimed
comparison. Larger fixed output orders use the same argument
with both energy orders raised together.

\subsection{The slowest rate in a finite expansion}

Fix $D\ge2$ and suppose $\sum_{k=i}^j H_k\le D H_i$.
Set $H=H_i$
and use the comparison starting at its midpoint. By the
strict height loss and compactness,
\[
 p_i=1,\quad p_k\le C\vartheta^{k-i},\quad
 C^{-1}\le p_{k+1}/p_k\le C,\quad
 |(\log Z)'|\le C p_k,\qquad 0<\vartheta<1 .
\]
Thus $\mathcal L\le C_1 DH$ and $Z\ge e^{-C_2 DH}$.
Take $M_0=(C_2+2)D$ and $n=\lceil C_3D\rceil$. Since
the order bound in \eqref{e:absolute-length} is independent
of $J$, we may still increase the time interval of comparison.

We claim that in these units
\begin{equation}\label{e:rate-floor}
                  p_k\ge c_*/D\qquad(i\le k\le j),
\end{equation}
where $c_*$ is independent of $D$. The order and the
lower bound on $H$ may depend on $D$. Let $\lambda$
run over the decay rates of $Z_*$ with
multiplicity one plus the polynomial degree, and put
\[
 m=(4+2n)^3(1+2n),\quad \lambda_0=c/(1+n),\quad
 b=2\lambda_0^{-1}\log(10m),\quad
 \mathcal T_b F(s)=F(s-b).
\]
There are at most $m$ factors in the annihilator
$\mathcal P=\prod_\lambda(I-e^{-\lambda b}\mathcal T_b)$
and $\lambda\ge\lambda_0$. Suppose $k$ is the first
index with $Cp_k\le\lambda_0/2$, where $C\ge1$ bounds
$|(\log Z)'|/p_k$ and $c\le1$. Then $k-i=O(\log(2+D))$
by the geometric upper bound on $p_k$. Up to this wait
the elapsed time is at most $C' DH/\lambda_0$, by the
lower bound on the preceding velocities. Also
$H_{l+1}\ge c_0 H_l$ by reentry. Thus for large $H$ we
may compare on the first interval $[s-mb,s]$ of the wait
with $J=1+C'D/\lambda_0$. On it
$Z(s-lb)/Z(s)\le e^{l b\lambda_0/2}$. Hence
\[
   \frac{|(\mathcal P-I)Z(s)|}{Z(s)}
      \le (1+e^{-b\lambda_0/2})^m-1<1/4.
\]
But $\mathcal P Z_*=0$ and the absolute comparison gives
$|\mathcal P Z(s)|\le 2e^{-M_0H}\ll Z(s)$. This proves
\eqref{e:rate-floor}, and so $j-i\le C_5\log(2+D)$.

All constants up to this point use the low order bounds
of Proposition~\ref{p:exit} and the rate of
\eqref{e:linear-orders} fixed before choosing the truncation.
Choose $N_0>C_5\log(3+2N_0)$ and use $D=1+2N_0$ once.
This proves doubling at a fixed finite order. Also
$H_{k+1}\ge c_0 H_k$ by reentry. Start sufficiently high to
allow $N_0$ successive such losses and restart at each first
doubling. Summing the resulting geometric bound proves
\eqref{e:doubling}.

Now use \eqref{e:rate-floor} once more at a large fixed
$D$. In the original units stop a block at the first
$k>i$ with $p_i/p_k> D/c_*$. The one step ratios are
bounded, so $p_i/p_k\le C'D$. By contraposition and
\eqref{e:doubling},
\[
             C H_k\ge\sum_{l=i}^k H_l>D H_i .
\]
Here $C$ comes from the first, fixed doubling estimate.
Choose $D$ so large that $D/C\ge(C'D)^{1-\tau}$.
Multiply over complete blocks, starting each at the
preceding endpoint. On the final incomplete block
$p_i/p_j\le D/c_*$ and $H_i\le CH_j$. This proves
\eqref{e:wait-power}.
\section{Matching at a quadratic irrational}\label{s:frequencies}

Fix a finite list of unimodular operations between two
ordered spectra. Use the same labels and time unit to compare
the tensors. At each of two slices $0,s_1$ assume the bounds
of Section~\ref{s:word-gain} with exponent $\gamma H$ and
comparable velocity units. Suppose $s_1+\mathcal L\le C H$
in the first units and that the comparison can continue for
any prescribed fixed additional time. Assume a bounded
number of exits between the slices. We use interior slices
in the long waits, allowing the initial slice if it has the
same derivative estimates. Let the reference velocities be
$k(z),R_A k(z)$, in the compact irrational ranges above.
Require the ordered velocities at the two slices to be in
sufficiently small neighbourhoods of these respective
values. As in Lemma~\ref{l:tables}, the neighbourhoods and
the lower bound on $H$ may be fixed after the truncation.

\begin{lemma}\label{l:frequencies}
For every $D>0$ a sufficiently high fixed truncation gives
\begin{equation}\label{e:compare-frequency}
 |\nu^+-R_A\nu^-|\le e^{-DH},\qquad
 |a_\mu^+-e^{2\mu R_A\nu^-s_1}a_{\mu R_A}^-|\le e^{-DH}.
\end{equation}
The superscripts refer to the later and earlier slices.
Here $a$ denotes a coefficient on any fixed finite part
of the initial orbits of $X,Y,Z$ in \eqref{e:extreme}.
The estimates hold in $C^r$ of the original labels for
any fixed $r$ if the total previous normalized length and
logarithmic coordinate costs are $O(H)$. Times, matrices
and units are held fixed in these derivatives.
\end{lemma}

\begin{proof}
Set $v=R_A\nu^-$, $w=\nu^+$. Both have null defect at most
$e^{-MH}$ for any prescribed $M$ by \eqref{e:finite-null}
and the linear decay in the order of the words. At integer
times measured from the second slice, the two expansions
agree to this accuracy by \eqref{e:absolute-length}, increasing
the precision to absorb $e^{CH}$ for tensor changes. The
number of times may be chosen after truncation. Write the
earlier weights in the later basis by multiplying by $R_A^{-1}$.

At a nonquadratic irrational distinct integer rows have
distinct reference frequencies. At a quadratic irrational
with later reference $v_*$, let $\rho$ be the primitive
integer relation $\rho v_*=0$. All rows with the frequency
of $\mu$ are $\mu+j\rho$. Since $d=2\rho^2$ is a positive
nonsquare discriminant congruent to zero or one modulo four,
$d\ge5$. The square bound of \eqref{e:abs-table} leaves only
finitely many $j$ even before truncation. In each of the two
bases the row determines the degree bound. Hence the sum of
multiplicities (degree plus one) for a given reference
frequency is bounded by $m$ fixed before truncation.

Take $A_1/2$ above the desired precision including
coordinate costs. In the later coordinates use the
three leading rows of $Z,X,X$
\[
              (1,1,1),\qquad (0,1,1),\qquad (1,0,1).
\]
Their coefficients have norms bounded below. For each row
consider the multipliers $\exp(2\mu v),\exp(2\mu w)$ in
its reference group. Join multipliers within $e^{-A_1H}$.
Projection onto the component containing the later leading
term costs at most $C_n e^{C(m)A_1 H}$. Indeed let $P$
be the monic polynomial of all multipliers with multiplicity
and $\mathcal T$ the unit forward shift. Use the polynomial
in $\mathcal T$
\[
 \frac1{2\pi i}\int_\Gamma
       \frac{P(z)-P(\mathcal T)}{(z-\mathcal T)P(z)}\,\dd z
\]
on the boundary of the union of disks of radius
$e^{-A_1H}/3$ about this component. Residues give the
projection also on generalized eigenspaces. Only $m$
denominator factors need the small separation, since after
truncation all other reference groups have fixed separation
in a sufficiently small neighbourhood.

For $M>C(m)A_1+2$ the component must contain an earlier
term. Otherwise at time zero the leading coefficient cannot
be cancelled by the $O_n(e^{-2\gamma H})$ higher spatial
terms. The three rows form an integral basis. Thus
\[
            w=Bv+O_n(e^{-A_1H}),\qquad B=I+b\rho
\]
with $b$ in a fixed finite list of integral columns.
In the nonquadratic case this directly gives $B=I$.
In the quadratic case the two null defects give
\[
 |(\rho v)(\eta_b v)|\le C_n e^{-A_1H},\qquad
 \eta_b=2b^t\mathsf G+(b^t\mathsf G b)\rho .
\]
For $b\ne0$ this integer row cannot vanish. Otherwise
$b=-2(2I-\one\one^t)\rho^t/d$, impossible since
$\mathsf G(2I-\one\one^t)=2I$, $\rho$ is primitive and
$d\ge5$. Hence $\eta_b$ is either proportional to $\rho$
or nonzero on $v_*$. In either case $|\eta_b v|\ge c|\rho v|$
near $v_*$. We obtain
$|w-v|\le C_n e^{-A_1H/2}$ even at exact coincidence.

To read a particular coefficient, assume for the moment
$|\rho v|\ge e^{-A_0H}$ in the quadratic case and take
$A_1>2A_0+10$, increasing $M$ accordingly. Projecting
just onto the two target multipliers costs at most
$C_ne^{C(m)A_0H}$, because all others in the group
are separated by $c e^{-A_0H}$. The
two coefficients are constant in time by \eqref{e:extreme},
so evaluation at zero gives the second comparison.

\smallskip
\noindent\textit{Changing the angle in the vacuum constraints.}
To remove the lower bound on $|\rho v|$, change the first
slice locally with $g$ fixed. Write
$S=K_{\rm g}-(\tr_g K_{\rm g})g$ and
$\mathcal A(S)=|S|_g^2-(\tr_g S)^2/2$. We solve
\[
       \mathcal A(S+U)=\mathcal A(S),\qquad \Div_g U=0.
\]
With $E=e^{-\gamma H}$ use variables $y=\sqrt E\,x$ keeping
the component basis fixed. Extend $g,S$ to a fixed flat torus
within $O_m(\sqrt E)$ in $H^m$ of their central constants,
for any reserved $m\ge5$. Cut off the nonconstant Taylor
polynomial of order $m$ in $y$ and the remainder in $x$.
The latter costs $O_m(E^{m+1}E^{-m/2})$ by the derivative
bounds. Project the divergence equation to mean zero by
subtracting its average times a smooth function of integral
one supported away from the ball.

In orthonormal coordinates at the centre the constant
linearization has a bounded right inverse $\mathcal R$
into $H^m$ from $H^m\oplus H^{m-1}_0$. At each nonzero
frequency the normalized symbol is
$(2K_{\rm g}(0):U,U\widehat\zeta)$. It is onto since
$K_{\rm g}(0)$ is invertible while
$\Sym(a\otimes\widehat\zeta)$ has rank at most two.
At zero use the scalar row alone. Take a constant kernel
direction $T$ varying the angle $\nu_3/\nu_2$ at speed one,
by differentiating the Kasner family, reversing the trace
and projecting onto $K_{\rm g}(0)^\perp$ in a small
neighbourhood. For $U=\sigma T+\mathcal R F$ the derivative
in $F$ is $I+O_m(\sqrt E)$. The implicit function theorem
gives $\|F\|\le C_m(\sqrt E+|\sigma|)|\sigma|$. Returning
to the ball yields
$|\partial^j U|\le C_j|\sigma|E^{j/2}$, reserving extra
orders for embedding. The positive order velocity corrections
change by $O_n(E|\sigma|)$, so the angle changes by at least
$|\sigma|/2$.

Keep the original comparison charts. For
$|\sigma|\le e^{-C_1H}$ with $C_1$ large, the perturbed
solution reaches the second slice, with word differences
through each reserved order $j$ bounded by
$C_j e^{CH}|\sigma|$ with $C$ independent of $j$.
Indeed the low order energy gives this bound, and
\eqref{e:slot-gain} gives it at the higher orders by
induction, since there are boundedly many departures
between the two marks used here. The last interior Kasner
interval gives \eqref{e:linear-orders} with a reduced rate.
If the first slice lies inside that interval, propagate the
already available bounds instead with constant weights
$e^{\beta jH}$, $\beta<\gamma/2$ small at the finitely many
low orders. Higher orders use the same damped inequality.
In the separate radial coordinates the inverse expansions
therefore change by at most $C_n e^{CH}|\sigma|$.
Returning a fixed tensor to common labels costs another
$e^{CH}$ independent of the truncation.

Choose $C_1$ first to absorb this cost and the desired error,
then $A_0>C_1+2$. At least one of $\sigma=0,e^{-C_1H}$
satisfies the separation since the reference root is simple.
Apply the comparison there and return to the original data.
All these arguments hold on a common label ball of radius
$e^{-C H}$ by the strict interior margins. The fields to be
compared have $C^{r+1}$ bounds $C_n e^{C_rH}$ there by first
differentiating in the separate slice coordinates. Use
differences of step $e^{-C'H}$ with $C'>C+C_r+D+2$,
first adding $r C'+2$ to the value precision. Finally take
a finite cover of the compact parameter set. One can use
the largest of the local truncations, as changing a smaller
one alters its inverse by $O_{n_{\max}}(E^{2n})$ before
the fixed coordinate costs. This proves the lemma.
\end{proof}
\section{Prescribing the incident angle on a whole disk}\label{s:disks}

Use the set $E_A$ with digits
bounded by $A\ge2$ and write $d_A=\dim_H E_A$. The measure
construction following Theorem~\ref{t:congruence} gives
$d_A\to1$. The two inverse branches
$a(v)=1+1/v$, $b(v)=1+v$ code $E_A$ by infinite words
with no run of $A$ consecutive letters $b$. Indeed a run
of $k$ letters $b$ followed by $a$ gives the digit $k+1$.
Every cylinder has the same dimension $d_A$.

\begin{theorem}\label{t:disk}
Fix $A$, a finite $r$ and a desired accuracy exponent $D$.
The open set can be chosen with two boxes for each sufficiently
long cylinder of a common length. In each there are $C^r$
coordinates $(u,y_1,y_2)$ whose image contains the cylinder
times a fixed open disk. There is a positive $C^r$ function
$p$. For every label in this product the normal solution
continues to infinite harmonic time. Starting with
\[
                  z=(\sqrt{pu},\sqrt{p/u})^t ,
\]
every choice in Proposition~\ref{p:exit} applies exactly
to $z$ by the indicated integer operations. At the times
specified below, if $A_a$ is the product so far, then
\begin{equation}\label{e:lift}
       |\nu(t_a)-k(A_a z)|/p_i\le e^{-D d(t_a)} .
\end{equation}
A permanent wait has limiting velocity exactly $k(A_a z)$.
Otherwise there are infinitely many curvature excursions on
an incomplete causal geodesic.

For every $u\in E_A$ the disk in either copy connects by
a finite chain of level disks to the disk of $F(u)$ in
the opposite copy. Successive disks have relatively open
overlap in initial labels. On the overlap the two incident
pairs are equal except at one change, where the second
pair is $Tz$ in the original time unit. In particular
the golden ratio returns to its disk in two steps.
\end{theorem}

\subsection{Comparisons on overlapping histories}

Measure depth from each entry by
\[
 d(t)=L+\int_{t_{\rm in}}^t |k|\,\dd t,\qquad d_j=2^j L .
\]
Here $L$ may be decreased by a fixed factor in the entry
estimates. Mark the initial slice. In the first wait mark
elapsed normalized time $\delta L$, and in each subsequent
wait $\delta H_{i-1}$, with $\delta$ fixed small. Double
the elapsed times up to the midpoint, shortening the last
step when necessary. In a permanent wait keep doubling.
Write $a_j$ for the first mark of depth at least $d_j$,
allowing repetitions. We initially retain only prefixes
for which the reference angles stay in the neighbourhood
of $\mathcal K_A$.

By \eqref{e:doubling}, depth at a positive mark is comparable
to the elapsed normalized time in that wait. Each fixed
ratio band of depths contains boundedly many marks and
changes of units. In particular
\begin{equation}\label{e:mark-size}
 \begin{gathered}
 d_j\le d(t_{a_j})\le C d_j,\qquad
 \mathcal L(t_{\rm in},t_{a_j})\le C d_j,\qquad
 p_i^{\pm1}+\|A_a^{\pm1}\|\le C(1+d(t_a))^C,\\
 p_i(t-t_{\rm in})\asymp d(t)
               \quad (t-t_{\rm in}\ge c'L).
 \end{gathered}
\end{equation}
For the last assertion use the incoming units through an
exit. The previous complete wait and the current elapsed
time give the lower bound, and the upper bound uses the
uniform upper bound on the ratio of a later unit to any
earlier one. At marks \eqref{e:linear-orders} holds with
$H$ replaced by $d(t_a)$ and a reduced rate. One can
reserve any fixed radius there. Expand the ball in a
fixed final interval by the radius equation in the proof
of Proposition~\ref{p:exit}. Continuous dependence preserves
exponential smallness on this larger ball. Doing this over
the interior portion before the mark allows the same
weighted word estimate on the larger ball.

Use fixed original labels to define the local readings
$V_a=R_{A_a}^{-1}\nu(t_a)$. Put $b_j=e^{-C_0d_j}$ with
$C_0$ large depending on low order geometry and $r$.
The readings at $a_j$ are defined on the $20b_j$ ball
with $C^{r+1}$ bound $C_n e^{C_r d_j}$. This follows from
the label estimates in Section~\ref{s:doubling}, since in
their own slice coordinates the finite expansions have
bounded derivatives. The label lifts in the ball stay in
the interior of all the charts and the depths differ by
$O(e^{-c d_j})$, by integrating the norm difference.
Lemma~\ref{l:frequencies} at adjacent marks of the same
history now gives, for arbitrarily prescribed $M$,
\begin{equation}\label{e:overlap}
 \begin{aligned}
 \|V_{a_{j+1}}-V_{a_j}\|_{C^r(B(x,4b_{j+1}))}&\le e^{-M d_j},\\
 \|V_{a_j}-V_{a'_j}\|_{C^r(B(x,4b_j)\cap B(x',4b_j))}
                                      &\le e^{-M d_j}.
 \end{aligned}
\end{equation}
The second assertion concerns \emph{different} histories,
even with different reentry choices. We prove it next.

For a finite prefix project the last $V_a$ to the null
cone in the initial chamber, obtaining $k(z')$.
The null estimate and the adjacent comparisons give
$|R_{A_b}k(z')-\nu(t_b)|\le e^{-M d(t_b)}$ at all earlier
marks after increasing the internal precision. All the
operations on $z'$ give positive ordered pairs by induction
using their strict rational margins. Write
$|z|_h^2=h(z)$. In orthonormal bases for this norm with
first vectors the successive pair directions, each
operation has matrix
\[
       \begin{pmatrix}\alpha&\beta\\0&\pm\alpha^{-1}\end{pmatrix},
       \qquad 0<c\le\alpha\le\vartheta<1,\quad |\beta|\le C .
\]
Multiplying each matrix by $\alpha$ bounds the whole product
by the geometric series with ratio $\vartheta^2$. Thus
$\|A\|\le C|z'|_h/|Az'|_h$. For two products $A,B$ on
exponentially close initial pairs, with comparable final
norms $s$, the first columns in a common input basis are
$O(s)$ and the second $O(1/s)$ by \eqref{e:mark-size}.
Unimodularity gives
\begin{equation}\label{e:relative-matrix}
                         \|BA^{-1}\|\le C .
\end{equation}

Induct on $j$ for the second inequality of
\eqref{e:overlap}. At zero the readings coincide. The
previous level and the first inequality give the preliminary
error $3e^{-M d_{j-1}}$ on the common interior. The projected
pairs at the centres are therefore exponentially close
by the derivative bound. At the earlier of the two marks
the two depths are comparable by label lifting and local
uniqueness. Hence so are the units by \eqref{e:mark-size},
and only boundedly many changes remain to the later mark.
By \eqref{e:relative-matrix} the relative matrix is in a
fixed finite set. The preliminary error places the two
spectra within the required neighbourhood for that matrix.
Use the later history's charts from the earlier mark.
Its initial box is covered by a fixed enlargement of the
earlier ball, since each point can be reached by a path
of bounded optical length from the common centre. Lifting
these paths gives the same fields by uniqueness. The frame
matrices give bounded chart changes, also after successive
differentiation. Lemma~\ref{l:frequencies} now gives the
full precision on the overlap. Thus the finite order and
neighbourhood are independent of $j$.

\subsection{A single velocity field}

On the set of centres reaching level $j$ take a maximal
$b_j$ separated net. At each net point choose one reading.
Use smooth cutoffs equal to one on the $3b_j/2$ balls and
supported on the $2b_j$ balls. Divide by their sum $s$
and multiply by a smooth function equal to one for $s\ge1$
and zero for $s\le1/4$, extending by zero. Call the
resulting weights $\psi_i$. Starting with $V^{(0)}=V_0$ put
\[
 V^{(j)}=V^{(j-1)}+
           \sum_i\psi_i(V_{a_j(i)}-V^{(j-1)}).
\]
On the $b_j/4$ ball of each eligible centre the difference
from its own reading in $C^r$ is at most
$C b_j^{-r}e^{-M d_j}$. For the next update, compare each
new reading to its own prefix on the preceding level using
\eqref{e:overlap}. Bounded multiplicity gives a $C^r$
increment at most $C b_{j+1}^{-r}b_j^{-r}e^{-M d_j}$.
Taking $M$ large proves convergence to a field $V$ with
\[
           |V-V_a|_{C^r(x)}+|V^t\mathsf G V|(x)
                        \le e^{-D' d(t_a)}
\]
at every eligible mark, with $D'$ prescribed. Here the
norm at a point denotes the finite jet norm. The estimate
uses no regularity of the set of eligible centres.

Set $p=V_1$, $u=V_3/V_2$. Then $|V-k(z)|\le C|V^t\mathsf G V|$
in the initial chamber. For $u\in E_A$ this proves
\eqref{e:lift} at each mark already reached. At the midpoint
the incident velocity of the matched model differs from
the corrected one by $O(e^{-c H_i})$ in its units, by
\eqref{e:attract} and \eqref{e:wait-two}. Its finite choices
therefore apply to $A_a z$ by the rational margins in
\eqref{e:remainders}. The new exact angle belongs to
$\mathcal K_A$ and reentry is eligible. This proves continuation
and $V=k(z)$ by taking the limit, also in a permanent wait.

\subsection{The change of origin}

Take two copies of the cylinders of length $m$ as vertices
and the cylinders of length $m+1$ as edges from the prefix
to the suffix, changing copies. Each vertex has at most
two incoming and two outgoing edges. The diameters decrease
exponentially, since runs of $b$ are bounded and $a$ is
strictly contracting on the compact parameter range.
Use Proposition~\ref{p:strips} with $m$ large and centres
in the respective cylinders. Subdivide in the charts as
necessary to stay in the angular neighbourhoods just used.
Lemma~\ref{l:strip-times} and the positive spatial order
of all corrections show that $u$ is $C^1$ close to the
specified submersion in each chart. The same holds in
$C^r$ with enough orders reserved. This gives the disks.

On the first overlap of the strip, where
$1<e^L\tan(\theta/2)<2$, apply Lemma~\ref{l:frequencies}
from zero to $t_*$ with the matrix of $T$ on this branch.
At the stationary end use the identity matrix. Include
the histories starting at $t_*$ in the earlier family by
prepending this comparison as a single step. Its length
and terminal depth are $O(L)$ with the latter at least $L$.
All estimates in \eqref{e:mark-size} persist, allowing a
repeated first mark. The matrix estimate gains at most a
bounded initial factor. For an earlier mark in this extra
interval the moving boxes of Lemma~\ref{l:strip-times}
provide the required common domains. Thus the proof of
\eqref{e:overlap} applies to the enlarged family. For a
prescribed initial angle the midpoint argument continues
the later history at every step. Taking the limit of its
readings in both families gives the exact equality
$z_*=Tz$, or $z_*=z$ at the stationary end. This argument
is needed even when $u$ is periodic.

On the first overlap one can restrict the scaled tangent to
$(5/4,7/4)$, an interval in $x$ of width comparable to
$L^{-2}$. The uniform submersion in the transverse variable
gives a relatively open disk overlap. At the far end use
the flat collar coordinates of Section~\ref{s:strips};
the transverse derivative at fixed final fibre coordinate
has the same nonzero limit. The level connections of
Proposition~\ref{p:strips} complete each chain. Only finite
time strict inequalities have been imposed on the initial
data. All subsequent estimates apply throughout the resulting
Sobolev neighbourhood.

For analytic or Gevrey data take the entry frames
in the same class. One can approximate the prescribed
local frames in the required finite orders by analytic
ones and orthonormalize for the given metric, using
the strict margins above. Use affine initial labels
in the small charts, with the density change by
integration when required.

\subsection{A curvature test at a zero of the central twist}

For $I=\Re\II>0$ with timelike gradient use the unit normal
$n_I$ of its levels, $G_I=\g+2n_I^\flat\otimes n_I^\flat$
and the spacetime covariant derivative. Put
\begin{equation}\label{e:curvature-test}
 \mathcal B_j=\sum_{l=0}^j I^{-l/2}
                         |\nabla^l\Im\SI|_{G_I}^2 ,
 \qquad j\ge\max_{\mathcal K_A}\lfloor2u\rfloor .
\end{equation}
This is independent of orientation and length unit.
In the Kasner neighbourhood $IN^4$ is bounded above and
below in normalized units and the timelike inequality
is strict, since $I'=4h I$ on Kasner. At entry and
reentry $\mathcal B_j$ is exponentially small. On a fixed
interval ending at the first small exit radius $\rho$ it
is at least $c\rho^2$ throughout the region reached by
backward causal curves from the next interior ball.

Indeed the linearized growing columns in
Section~\ref{s:exit-models} are polynomials of degree at
most $j$. Their independent highest terms in $B_{11}$ are
powers of the third variable and possibly the first power
of the second. At highest degree the response of $\Im\SI$
is that of the incoming wing of \eqref{e:ratio}, nonzero
since the derivative of the real rational function there
is nonzero at $u>1$ and the ratio acquires a nonzero
imaginary derivative in the twist. Terms with spatial
derivatives have lower degree. The jet of a polynomial
through its degree at any point of the compact ball
determines the polynomial with bounded inverse. Thus
$\sum_{|J|\le j}|D_J\Im\SI|\ge c\rho$ by the model
comparison. Each optical derivative introduces one lapse
in passing to spacetime derivatives, with lower terms
controlled by bounded normalized connection words, so this
sum is at most $C\sqrt{\mathcal B_j}$. One more derivative
gives the interval assertion.

Use the backward endpoint degree argument of
Section~\ref{s:geodesic} at successive reentries and take
a convergent subsequence of initial launches. All the
excursions are read on one geodesic with prescribed initial
physical velocity, including the null boundary. Strict
interior margins follow from the next ball. With relative
energy $E_{\rm geo}$ and physical velocity $v$,
\[
 (\log(N/E_{\rm geo}))'=-h+k(v,v)+2A\cdot v .
\]
This and $(\log N)'$ have a fixed negative upper bound in
the current units except for bounded total time per exit
by \eqref{e:residence}. The loss there and the changes
of units are absorbed by the long waits. Integration gives
finite affine length and $I\to\infty$ along reentries.
This proves the remaining assertion of Theorem~\ref{t:disk}.
Even for a single initial ball within $e^{-L}$ of a bounded
digit Kasner state, one obtains permanence or at least
$\lfloor c_A\log L\rfloor$ such excursions. Indeed the
entry exponents remain above $\sqrt L$ for this many
steps and the angular errors grow at most by a fixed factor
per step plus $C e^{-\sqrt L}$.
\addtocontents{toc}{\protect\newpage}
\contentspart{The spectrum and geometry of a last transition}
\section{The free data at a last exit}\label{s:terminalrows}

Fix one disk chart of Theorem~\ref{t:disk}. Write $\Lambda$
for its prescribed labels. The reference time in this chart
is zero, after a constant translation if necessary. The
following constructions also apply to any one of the entry
regions of that theorem. All changes to density one are made
in the original labels. Put $h_\infty=h(F)$ for a final pair
$F$, and $h_\infty=0$ for infinitely many exits. These cases
are intrinsic to the label. Indeed one can integrate
$\mathcal B_j$ against $NI^{1/4}\dd t$ along its normal,
restricting to the open set where $I>0$ and $\dd I$ is
timelike and truncating $\mathcal B_j$ at one. This
nonnegative integral is lower semicontinuous in the label. On a permanent tail
the integral is finite by exponential convergence, and
each exit contributes a fixed positive amount. Equivalently
the limiting negative trace is positive or zero, respectively.

\subsection{Signed rows and their continuation}

Consider the ordered positive bases of the additive group
generated by $P,Q$. Each has three neighbours
\begin{equation}\label{e:tree}
                T(P,Q),\quad(P+Q,Q),\quad(P+Q,P).
\end{equation}
They correspond to reflecting axes $1,2,3$ respectively
and reordering. The first edge decreases $h$ and the
others increase it. This is a tree. A maximum of $h$ on
a simple cycle would have two decreasing neighbours.
For connectedness decompose an integral change of basis
by the Euclidean algorithm into row swaps, signs and row
additions. Taking absolute values and ordering at every
step uses at most two edges per generator, since
$(P,P-Q)$ and $(P,Q)$ descend to the same pair when
the appropriate entries are sorted. Descending paths
from any two vertices thus meet. Let $B(F)$ count
descending minus ascending edges from the entry $O=z$
to $F$. In particular $B(T^n O)=n$.

For a free row matrix $\theta$ write
\[
 D=\det\theta,\qquad S_i=D\theta_i,\qquad
 X_i=\theta_j\times\theta_k\quad ((i,j,k)\text{ cyclic}),
 \qquad W(\beta)=-\beta\cdot\curl\beta .
\]
Here $D$ without an index is a signed determinant and $X_i$
is a vector in density one coordinates. The reflection in
row $i$ is, before ordering,
\begin{equation}\label{e:row-reflection}
 \begin{gathered}
 \lambda=4\nu_i/W(\theta_i),\qquad
 v=\lambda\curl\theta_i+\tfrac12\nabla\lambda\times\theta_i,\\
 \theta_i'=\lambda\theta_i,\qquad
 \theta_j'=\lambda^{-1}
       \left(\theta_j+\frac{\theta_j(v)}{\nu_j+3\nu_i}\theta_i\right)
                 \quad(j\ne i),\qquad D'=D/\lambda .
 \end{gathered}
\end{equation}
Indeed putting $i$ first in \eqref{e:three-pulses}, the
mixed free matrix gains $2\nu_i I+v\otimes\theta_i$.
The derivative of the first row length cancels in $v$ times
that row. The displayed rows are its new eigenvectors since
$\theta_i(v)=-4\nu_i$. On descending exchange the first two
rows by $(a,b)\mapsto(b,-a)$ and, if required, do the same
to the last two. On ascending use the literal inverse,
since a second reflection of the same axis alone negates
all three rows.

For every finite path the seven quantities $D,S_i,X_i$
extend through all intermediate zeros with denominators
only in the initial determinant and the velocity factors.
Indeed they are rational by \eqref{e:row-reflection}, and
their component squares are coefficients in
\eqref{e:extreme}, polynomial in jets after localization
at just these denominators. Unique factorization gives
the assertion. Composition at any invertible intermediate
or final vertex holds by clearing denominators and cancelling
backtracks. In particular with $S=S_1$ and $X=X_3$ on
a descending edge we have
\begin{equation}\label{e:signed-adjacent}
 W(S)=4pDD',\qquad S\times S'=(D')^2 X,\qquad
 X'=X\ \text{or}\ X\times X'=S'.
\end{equation}
These follow by exterior multiplication before taking limits.

\subsection{Taking the limit at one label}

At a mark $a$ use the free rows from the inverse expansion
in the original units. On the row $L$ of \eqref{e:four}
or its permutation, read a target $F$ relative to the
current spectrum by
\begin{equation}\label{e:translate-coefficient}
           C_{a,F,L}=e^{-2\mu\nu(a)t_a}a_\mu(a),
                        \qquad \mu=L R_F .
\end{equation}
This is the appropriate square on the free data translated
to time zero, $\Theta_i(a)=e^{-t_a\nu_i(a)}\theta_i(a)$.
For a fixed finite list of relative targets, successive
readings of the same target differ through $r$ label
derivatives by at most $e^{-M d(t_a)}$ with $M$ prescribed.
Indeed if the step is $A$, the next target is $FA^{-1}$.
Use Lemma~\ref{l:frequencies} and absorb $e^{C_r d(t_a)}$
for the translation by \eqref{e:mark-size}. The determinant
square at its own mark has lower bound $e^{-C d(t_a)}$
by invertibility in slice coordinates.

It follows that at \emph{every} permanent label there is an
invertible free jet $(\Theta,\nu_\infty)$ to any reserved
finite order. In fact take the limit of the four leading
squares for $Z,Y$ and the corrected velocities on the
permanent segment. Their increments are summable and the
first limit is strictly positive by the last lower bound
at a sufficiently late mark. Divide the other squares by
the first and take square roots using nonzero components
to fix signs. The result is independent of marks, since
any two sufficiently late times with ratio in $[1,4]$
admit the same comparison. For any fixed number $l$ of
preceding waits their determinant squares read on this
final jet are positive too. Follow each target from its
own midpoint. There are only finitely many relative
matrices over $l$ exits and the sum of all comparison
errors is smaller than half its own lower bound.

These jets are restrictions of $C^r$ fields on countably
many pieces. Group labels by dyadic $p_*\le PQ<2p_*$
at the end and by the first integer from which the
preceding comparisons hold at times $2^j/p_*$. On balls
of radius $4e^{-C2^j}$ the readings have $C^{r+1}$ bound
$e^{C2^j}$ and the next differences on the smaller balls
have $C^r$ bound $e^{-M2^j}$. Cut off these differences
between distances $e^{-C2^{j+1}}$ and $2e^{-C2^{j+1}}$
from the piece and sum with $M>2rC+1$. Local square roots
give the claimed extensions.

The jets satisfy the free scalar and momentum constraints,
including their reserved derivatives. Explicitly these are
the leading constraints for $\Theta_i(t)=e^{t\nu_i}\Theta_i$,
$\mathcal V_0=\Theta^{-1}\diag(\nu)\Theta$. To check the
momentum equation as well, weight each spatial derivative
by $\epsilon$ and remove one $\epsilon$ from coordinate
momentum $M_i^x$. The coordinate form of
\eqref{e:constraint-prop} reads
\[
 \mathfrak h'=-2\epsilon^2\partial_j(X^{ij}M_i^x),\qquad
                       (M_i^x)'=-\partial_i\mathfrak h/2 .
\]
Modulo the differential ideal of the two free constraints
each positive degree vanishes. Indeed at degree $2k$ the
row weights have sum $4k$, so for general velocities the
time derivative on each exponential times a polynomial is
invertible. Apply the first equation and then the second.
Thus the pulled back constraints are the identity plus a
positive degree differential operator on the free constraints.
Invert by degree. At special velocities use the constraint
jet coordinates of Lemma~\ref{l:null} to vary the leading
null velocity before taking the limit. The inverse expansion
itself has only the genuine denominators of
Lemma~\ref{l:divisors}. The Taylor coefficients therefore
still vanish. The remaining error is $O_n(e^{-2n\gamma d})$
in slice coordinates. Translation adds only $t_a$ times
half the scalar gradient to momentum. The fixed change
of labels costs $e^{C_r d}$, proving the assertion.
The constraints persist under completed reflections at
invertible targets. At a swap the free mixed matrix and
canonical one-form are unchanged. At the curvature root
the momentum generator is that of coordinate changes,
and the free kinetic and twist densities both have weight
two under such changes. Thus the momentum derivatives
agree on the free and single root flows with equal energy
density. Their difference vanishes on the incoming
asymptote of \eqref{e:three-pulses}, hence also on the
outgoing one. Reversal and rational continuation give the
claim for either sign and any composition.

At the terminal pair $(P,Q)$ the jet satisfies
\begin{equation}\label{e:terminal-zero}
 X_{i_1}\cdots X_{i_b} f=0\quad\text{if}\quad
   \sum_{\ell=1}^b w_{i_\ell}\le2PQ,\qquad
 f=W(\Theta_1),\qquad w=((P+Q)^2,P^2,Q^2).
\end{equation}
This includes $b=0$. On a late slice use
\[
 f(a)=e^{-2t_a\nu_1}W(\theta_1(a)),\qquad
 X_i(a)=e^{-t_a(\nu_j+\nu_k)}\theta_j(a)\times\theta_k(a).
\]
After combining the exponentials each term is a polynomial
in $t_a$ with an exponentially small twist or one of its
word derivatives. These factors are bounded in slice
coordinates without conversion losses, since the common
metric scaling cancels the volume change in the curl and
cross product. The net exponential is bounded under the
stated inequality by convergence of the corrected velocity.
This proves \eqref{e:terminal-zero}.

\begin{corollary}\label{c:terminal-tree}
Outside countably many $C^r$ surfaces a permanent pair is
an ordinary descendant of \emph{every} wait of its history.
\end{corollary}

\begin{proof}
The tree distance across one exit is bounded by $J$.
Indeed write $P=aQ+R$, $H=Q-R$. Complementary remainders
$jQ+H$ meet the original path at the ordered $(R,H)$
after $j+1,a+1$ steps respectively, and the third operation
in Proposition~\ref{p:exit} meets it after one. If $U$
is the last wait violating the assertion, the final pair
lies on the path between $U$ and the next wait and the
path back to $U$ starts by descending. The number of actual
exits from $U$ to the end is bounded by the strict height
loss and the bounded length of this path. Its reverse
determinant on the terminal jet is therefore nonzero.

For a simple path of length $m\le J$ starting by descending,
$j^{2m} f=0$ would force its determinant to vanish. In
volume coordinates straighten a field in $\ker\Theta_1$,
then its intersection with a transverse slice, so
$\Theta_1=a_1(\dd y+q\,\dd z)$, $q|_{x=0}=0$,
$f=a_1^2 q_x$. Reparametrize the straight lines to normalize
volume. Pull back by $y=tY$ and divide the first row by $t$.
The jets through order $2m$ stay bounded and the determinant
stays invertible. Relative row powers of $t$ start at
$w=(1,0,0)$ and by \eqref{e:row-reflection} change to
$w_i'=1-w_i$, $w_j'=w_j+2w_i-1$ for $j\ne i$.
After the first step $2w-\one$ has one negative entry
on the reflected axis, with both positive entries at
least its absolute value. This persists without immediate
reversal and $\sum w_i$ strictly increases. The original
output determinant is the bounded new one times
$t^{\sum w_i-1}$, hence zero. Consequently $f=0$ but
$j^{2J}f\ne0$. Apply the implicit function theorem to a
derivative of one order below the first nonzero one on
the countable extensions, reserving $2J+r+1$ orders.
\end{proof}
\section{A finite test for the last spectrum}\label{s:lasttest}

\begin{theorem}\label{t:finite-list}
For any fixed $0<\eta<1$ there is a finite list of matrices
$\mathcal A$ including the identity and a $C^r$ incident
coframe $\Theta^0$ such that on $\Lambda$
\begin{equation}\label{e:finite-list}
 \max\{\eta h(z),h_\infty\}
  =\max\{\eta h(z),\min_{A\in\mathcal A:\ D_A\ne0}h(Az)\}.
\end{equation}
Use \eqref{e:row-reflection} on $(\Theta^0,k(z))$ to compute
$D_A$. Above the cutoff the minimizing ordered spectrum is
unique and its rows give the actual terminal jet up to signs.
The required finite regularity may depend on $\eta,r$.
\end{theorem}

\begin{proof}
Stop after $m$ exits with $\vartheta^m<\eta/2$, where
$\vartheta$ bounds the height ratio per exit, or continue
forever on a permanent segment. Include all products
through this many exits and any further fixed finite
targets desired. At each mark use \eqref{e:translate-coefficient}
to read back the original chamber. Its four leading
squares are within $e^{-M L}$ of the initial ones with
all reserved derivatives by summation. Take square roots
with signs close to the initial ones, obtaining invertible
rows $U_a$. On the balls of \eqref{e:overlap} the same
comparisons hold for these rows, since the target in both
charts is the initial chamber. Increasing $C_0$ first
preserves the lower bounds for division on the balls.
Apply the net construction to the stopped histories to
obtain $\Theta^0$ within $e^{-M' d(t_a)}$ of each $U_a$
in jet norm at its centre. Thus this incident coframe
uses the development. It can be made arbitrarily close
in exponential order to the initial inverse expansion.
The velocity jet there is that of $k(z)$ since equality
on a perfect angle set times a disk implies equality of
all available derivatives by successive differences.

For any listed target $A$ its square on $U_a$ is precisely
\eqref{e:translate-coefficient} at $AA_a^{-1}$ by composition.
Substitution of $\Theta^0$ costs at most a fixed exponential
factor and the error exponent can be prescribed. At a
finite stop the current determinant is nonzero and already
below the height cutoff. On a permanent tail the current
spectrum gives the true nonzero limit. Any different
ordered target has positive relative spatial degree $2k$
in the volume expansion. Indeed the integer stabilizer
of $P^2+PQ+Q^2$ permutes the six shortest lattice vectors
and their adjacencies, leaving only the same ordered
positive pair. In common labels the relative coefficient
satisfies
\[
            |a_\mu(a)|\le C_n e^{-2\gamma k d(t_a)} Z(t_a).
\]
There is no loss of coordinates in a volume ratio.
Since $\log Z(t)=-2h_\infty t+o(t)$, every other target
of height at most $h_\infty$ has zero translated limit.
This includes distinct targets of equal height at a
quadratic irrational. The same composition with the
three row squares recovers the terminal jet. This proves
\eqref{e:finite-list}.
\end{proof}

\subsection{Passing across a vanishing leading determinant}

An equivalent test at an invertible pair $(P,Q)$ above the
cutoff uses just
\begin{equation}\label{e:twist-list}
 X_3^j f\quad(0\le j<2P/Q),\qquad
 X_2 f\quad(P<2Q),\qquad f=W(\theta_1).
\end{equation}
If all vanish this is the final pair. Otherwise take the
first nonzero order $j$ in either available direction,
using $(\alpha,\beta)=(P,Q)$ for $X_3$ and $(Q,P)$
for $X_2$, interchanging the negative axes in the latter
case. Do $m=j+1$ repetitions of the curvature reflection
followed by the first swap, with no intervening sorting.
Evaluate the continued rows at the end and then sort.
The pair before sorting is $(\alpha-m\beta,\beta)$ in
the parametrization of \eqref{e:pair}. We have
\begin{equation}\label{e:hankel-step}
 \left|\frac{D_{\rm out}}{D_{\rm in}}\right|
   =\left|\frac{X^j f}{\prod_{i=0}^j(4\alpha\beta-2i\beta^2)}
     \right|^{j+1},\qquad
 h_{\rm in}-h_{\rm out}=m(2\alpha\beta-j\beta^2)>0 .
\end{equation}
Here $X$ is the chosen direction up to sign. In particular
$j=0$ gives one ordinary step.

We give the determinant calculation. Straighten the line
of $X$ in volume coordinates, normalizing the last
coordinate by integration along this line. Use transverse
columns $a,b$ for the two rows, so $X=[a,b]\partial_x$.
Set $J=[a,b]$ for their two dimensional determinant,
$A=a_1\ne0$, $f_0=a_2/A$, $\kappa=A b_1/J$,
$\rho=1+2\alpha/\beta$, and
$\partial_r=X/(2\beta^2 J)$. The coefficients of the
projective series $F(w)=\sum f_i w^i$ satisfy
\[
 (\rho-i)f_i=\partial_r f_{i-1}
                      +\rho\kappa\sum_{l=1}^{i-1} f_l f_{i-l}.
\]
Then
\begin{equation}\label{e:hankel}
 D_m/D_0=A^{2m}J^{m(m-1)}
        \det(f_{i+j+1})_{0\le i,j<m}
\end{equation}
with the sign convention of the first swap. For verification
put $\mathbb J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
and $R_i=\lambda_i a^{(i)}(a^{(i)})^t\mathbb J$ at step $i$.
On the invertible set the series for consecutive pairs obey
\[
 F^{(i)}=f_0^{(i)}+
       \frac{w}{g_i+w/(F^{(i+1)}-f_0^{(i)})},
 \qquad g_i=\lambda_i(a^{(i)}_1)^2 .
\]
Indeed at each step write $c=f_0^+-f_0$, $g=\lambda A^2$.
The two row formulas \eqref{e:row-reflection} give
\[
  J^+=J,\quad \kappa^+=-1/c,\quad
  g\partial_r f_0=\rho-1,\qquad
  \partial_r g=(\rho-2)/c+\rho\kappa .
\]
Thus substituting $(F-f_0)^{-1}=g/w+(F^+-f_0)^{-1}$
in $w(\partial_r+\partial_w)F=\rho(F-f_0)(1-\kappa(F-f_0))$
gives the same equation with $\rho$ replaced by $\rho-2$
and the new row data.
Equivalently $wI+R_i$ sends the next projective column to
the preceding one. Write
$(T_i,Q_i)^t=\prod_{l<i}(wI+R_l)(1,f_0^{(i)})^t$ in
increasing order. Then $T_i$ is monic,
$T_i(0)=J^i A/a^{(i)}_1$, and taking exterior products
using $\det(wI+R_l)=w^2$ gives
$FT_i-Q_i=w^{2i+1}/(g_i T_i(0))+O(w^{2i+2})$.
The coefficient columns of $T_i$ in descending powers,
padded with zeros, therefore diagonalize the Hankel
matrix by congruence to $\diag(1/g_i)$. Their diagonal
entries are $T_i(0)$. Taking determinants proves
\eqref{e:hankel} first at regular jets and then by
continuation. The identities are rational in the velocity,
so the calculation made with a positive first parameter
also applies before the final sorting.

If $X^l f=0$ for $l<j$, the first $j$ entries of the first
row of this matrix vanish. At the point choose diagonal
initial rows of lengths $h_1,h_2,h_3$ by a volume preserving
linear choice of basis. Up to sign the next entry is
\[
 f_{j+1}=\frac{X^j f}{h_1^{j+2}h_2^j
                              \prod_{i=0}^j(4\alpha\beta-2i\beta^2)}
\]
by the recursion. The antidiagonal determinant cancels the
two length factors in \eqref{e:hankel}. This proves
\eqref{e:hankel-step}. It also locates the exceptional
surfaces of Corollary~\ref{c:terminal-tree} for an
alternating reverse path of length $m$. Some
$2\alpha/\beta<i\le m-1$ must have $X^i f\ne0$ by
\eqref{e:terminal-zero} and the first Hankel row. The
surface $\{X^{i-1}f=0\}$ is then transverse to $X$.

If \eqref{e:twist-list} vanishes, straighten $X_3$ as
in the proof of that corollary. The second row has no
$\dd x$ component. Use the three weights $w_i$ of
\eqref{e:terminal-zero} on $y,z,x$. All terms of $q_x$
of weight below $2PQ$ vanish. Pure $x$ terms are covered
by the first test, and the only other possibility is
linear in $z$ since $P^2+Q^2>2PQ$. The second test
covers it. Pull back by weights $t^{w_i}$, divide row
$i$ by $t^{w_i}$ and use $2PQ+w_2+w_3=w_1$ to bound
all reserved jets. With $S=\sum w_i=2h_{\rm in}$ the
relative powers $2w_i-S$ transform as twice the velocity
under \eqref{e:row-reflection}. Thus an output determinant
has factor $t^{h_{\rm in}-h_{\rm out}}$ times a bounded
quantity. Every lower one vanishes. Conversely sorting
the outputs of \eqref{e:hankel-step} gives exactly
operations allowed in Proposition~\ref{p:exit}, with a
uniform strict height decrease. Include all such finite
paths down to the cutoff in Theorem~\ref{t:finite-list}.
Composition there proves the test, independently of choices.

\subsection{The lengths left by earlier waits}

For the decreasing singular values $\sigma_i$ of the physical
coframe $\Omega$ and $v(u)=k(\sqrt u,1/\sqrt u)$ put
\[
 \mu(w)=(2+w+1/w,w,1/w),\qquad
 L_w=\sum_i\mu_i(w)\log\sigma_i .
\]
The logarithmic growth of each exterior power is bounded by
the sum of the corresponding largest eigenvalues of $k$.
Taking positive differences of the $\mu_i$ yields
\[
 L_w(t)-L_w(s)\le\int_s^t\mu(w)\cdot\lambda^\downarrow(k)\,\dd t,
 \qquad \mu(w)\cdot p v(u)=-p(u-w)^2/(uw).
\]
At a permanent label with final parameters $p_f,w$ the three
intercepts $l_i=\lim(\log\sigma_i-p_f v_i(w)t)$ exist.
Indeed after division by the top exponential in each exterior
power the generator is constant nonpositive with a simple
zero and an integrable exponentially small perturbation.
Starting sufficiently late gives a limit within a small
norm of the top projection, hence a nonzero limit after
multiplication by the invertible starting frame.

For at most $m$ exits, if all previous waiting angles are
separated from $w$, we obtain
\[
 L_f=\mu(w)\cdot l\le L_w(0)+C_m-c_m\sum H_i,\qquad
 |l|\le C_m(1+|\log\sigma(0)|+\sum H_i).
\]
Indeed \eqref{e:wait-two} and \eqref{e:residence} give
bounded integrated errors per exit. On intervening Kasner
pieces use just nonpositivity. Bound the coframe and its
inverse up to final entry by integrating $|k|$.
Separation holds near a nonquadratic irrational with fixed
$m$, since a nonscalar integral fractional transformation
cannot fix it. At a late entry near such a permanent label
a common bound on the curvature integral gives a common
$m$. The possible final matrices then give finitely many
classes, ordered by strictly decreasing height at the centre.
Restarting arbitrarily late at any member shows that nearby
classes are reached from it by further operations, by the
finite separation of the spectra. In the same class the
terminal fields extend locally by the permanent graph.
Approaching from another class forces the first new wait
to diverge, hence $L_f\to-\infty$. The class interiors
are dense by taking the last class present in each ball.
On a connected ball a lower bound on $L_f$ forces a single
class.

Even at the fixed order of Proposition~\ref{p:exit} the
incident pair recovered by undoing these finite operations
is locally H\"older. For two labels at distance $\delta$
take $T$ a small multiple of $\log(1/\delta)$. In $[T,2T]$
both have a common time at distance $\ge c_m T$ from all
endpoints of the bounded number of Kasner pieces. Their
pairs there differ by $O_m(e^{-c_mT}+e^{C_mT}\delta)$ by
frame transport and \eqref{e:residence}. Restart both
comparisons there. The relative operations back to entry
coincide by finite separation, giving the asserted modulus.
\section{All the ordinary thresholds at one finite order}\label{s:levels}

Write $A_n z=T^n z$, $h_n=h(A_nz)$ and $p_n=(A_nz)_1(A_nz)_2$.
As $n$ grows, a direct evaluation of \eqref{e:finite-list}
would use unboundedly many derivatives at the initial
surface. Instead we read a fixed number of nearby spectra
at a late slice. Use the first mark of the first wait of
height $\le s$ to define its arrival depth $d(s)$, with
value $+\infty$ if absent. Write $d_n^*=d(h_n)$.
We use a common cut slightly above the ordinary height to
allow coincidences between different spectra.

\begin{theorem}\label{t:levels}
Fix $r,K\ge1$. One can choose $\sigma>1$ arbitrarily close
to one with $\widehat h_n=\sigma h_n<h_{n-1}$ for $n\ge1$.
There are nonnegative $C^r$ functions $P_n$ on a common
label domain, each a sum of boundedly many squared
determinants, including $Z_n=D_{A_n}^2$. For $n\ge1$
and all $x\in\Lambda$, with $\widehat d_n=d(\widehat h_n)$,
\begin{equation}\label{e:threshold}
 \begin{aligned}
 P_n>0&\ \Longleftrightarrow\ h_\infty\le\widehat h_n,\qquad
      e^{-C\widehat d_n}\le P_n\le e^{-c\widehat d_n},\\
 \|P_n\|_{C^r}&\le e^{-c\lambda^n L},\qquad
 |j^rP_{n+b}|\le P_n^K,\qquad \lambda>1,\\
 P_n>0&\ \Longrightarrow\ |j^m Z_n|\ge e^{-C\widehat d_n}.
 \end{aligned}
\end{equation}
Here $m,b$ are fixed, with the differentiability enlarged
as needed. Off countably many $C^r$ surfaces,
$P_n>0$, $Z_n>0$ and $h_\infty\le h_n$ are equivalent
simultaneously for all $n$. Everywhere $Z_n>0$ implies
$h_\infty\le h_n$, and at equality the actual final pair
must be $A_n z$.

For any fixed number of neighbouring indices one may
retain the seven signed fields of Section~\ref{s:terminalrows}
and any fixed finite list of relative targets, with uniform
$C^r$ bounds and the same type of decay for large $n$.
At each label either all these jets vanish or a single
invertible free jet gives them by the signed reflections,
up to $P_{n+b'}^{K}$ for any prescribed fixed $b',K$.
If $h_\infty\ge h_{n+b'}$ the identities are exact, using
the final jet whenever a relative term is retained there.
\end{theorem}

\begin{proof}
Take $[c_0,\vartheta]\Subset(0,1)$ containing all one exit
and ordinary height ratios. For any possible actual product
$B$ with $h(Bz)/h_n\in[c_0/2,3]$ the relative matrix
$BA_n^{-1}$ belongs to a fixed finite list by
\eqref{e:relative-matrix}. For each matrix $F$ in the list
the image of $E_A$ under $h(F(u,1)^t)/h(u,1)$ is compact
with empty interior, by splitting into monotone intervals.
Choose $\sigma<\min(1/\vartheta,3/2)$ outside their union.
Thus $h(Bz)>\widehat h_n$ implies
$h(Bz)-\widehat h_n\ge c h(Bz)$. Use the targets $FA_n$
of height at most $\widehat h_n$ in the sum, retaining
one representative per ordered pair. Include the identity
relative target. Heights are comparable to $h_n$ and
the choices are unchanged within distance $c e^{-Cn}$
in $\Lambda$ by the uniform margins and the bounded
one step matrices. Take the reentry interval after
departure in Section~\ref{s:word-gain} shorter than
$\delta H_i$ for $\delta$ sufficiently small compared
with the gap just fixed.

\smallskip
\noindent\textit{Relative degree.}
Take readings up to and including the first mark of the
first wait with height $\le\delta_0 h_n$, where $\delta_0$
is sufficiently small. On an earlier permanent tail keep
taking marks forever. For $L_0$ any initial weight of
$X,Y,Z$ and its permutations, take the signed component
corresponding to \eqref{e:translate-coefficient} with
$\mu=L_0 R_{F A_n A_a^{-1}}$. Set it to zero if
$k_\mu=(|\mu|_1-|L_0|_1)/2>k_0$. For any temporary finite
list of relative weights, before setting to zero the
$C^{r+1}$ bound on the mark balls is
\begin{equation}\label{e:cut-weight}
         C_{\rm list}\exp\{C_r d_j-\gamma k_\mu d_j\}.
\end{equation}
Indeed the signed polynomial is homogeneous of spatial
degree $k_\mu$ by squaring. The translation costs
$e^{C d_j}$ since $h_n t_a\le C d_j$ by the stopping
rule and \eqref{e:mark-size}. Its derivatives and the
fixed tensor transformations give the other fixed costs.
The exponent $C_r$ precedes the choice of list.

If one term is retained, the frequency of that bounded
weight is bounded away from zero in current units, even
for $X$ by irrationality. Thus the current height is
comparable to $h_n$ and the relative matrix belongs
to a finite list by \eqref{e:relative-matrix}. Also
\begin{equation}\label{e:level-count}
                   n\le C\log(d_j/L)+C_{\rm list}
\end{equation}
since only logarithmically many exits have occurred.
Hence on overlapping balls the same target is used.
In a comparison with a neighbouring mark one need only
temporarily enlarge the list by bounded relative products.
Lemma~\ref{l:frequencies} compares the squares there.
Taking $k_0$ large after the desired precision makes
any deletion harmless by \eqref{e:cut-weight}.

\smallskip
\noindent\textit{Signs.}
At each mark its own translated rows and their inverses
are bounded by $e^{Cd_j}$. Across an edge of the comparisons
in \eqref{e:overlap} predict the rows at the other end by
\eqref{e:row-reflection}. Comparing the four leading squares
at that end distinguishes exactly one of its eight choices
of signs to exponential accuracy. Only the determinants
at the two ends need to be bounded below, by $e^{-Cd_j}$.
The choices are continuous on common balls. To check
consistency around the quadrilateral of two histories
at consecutive levels, make all four predictions from
one corner at a common point. They agree with successive
predictions to arbitrarily high exponential precision
by composition and the endpoint bounds, with only four
finite paths to allow for in the jet order. Around the
circuit the exact composition is the identity. The error
is less than the spacing between choices, so the sign
returns exactly. This also works for a reversed edge.
Propagation from the initial signs is therefore consistent
on all horizontal overlaps. The same argument compares
any target polynomial even where its determinant vanishes.

Now apply the nets of Section~\ref{s:disks} to these
signed readings with the stated stopping rule, restricting
centres to $\Lambda$. The error at any retained mark is
at most $e^{-M d(t_a)}$ in jet norm with $M$ prescribed.
The initial finite list can be cut off in fixed charts.
For all large $n$ the readings are zero until depth
$c\lambda^n L$ by \eqref{e:level-count}. The summable
increment bound gives the global decay, also for the
squares. We use entry coordinates normalized as in
Section~\ref{s:word-gain}. At a later strip entry
the initial volume and its inverse have fixed bounds
in these coordinates.

\smallskip
\noindent\textit{Arrival.}
At first arrival the exact pair is listed and its own
determinant has modulus at least $e^{-C\widehat d_n}$.
If there is no arrival all listed targets have zero
terminal determinant by the argument of
Theorem~\ref{t:finite-list}. For the upper bound take
the preceding midpoint $a'$, of depth comparable to
$\widehat d_n$. Up to this time each wait contributes
at most $-cH_i+C$ to the integral of $\tr k+\widehat h_n$,
using half the length for the last one. This follows
from the gap and \eqref{e:wait-two}. Each intervening
exit costs at most $C\delta H_i$. Hence
\[
         Z(t_{a'})e^{2\widehat h_n t_{a'}}
                    \le C Z(0)e^{-c\widehat d_n}.
\]
The ratios of fixed volume coefficients to current volume
are bounded in slice coordinates and unchanged in the
original labels. This proves the upper bound. At the same
mark all relative degrees for $n+b$ exceed $k_0$ for
fixed sufficiently large $b$. The jet error there gives
$P_n^K$ by first choosing $M$ large. Without arrival let
the mark tend to infinity. The assertion about positive
$Z_n$ follows from terminal vanishing also at equal height.

For a fixed list of neighbours use a common first mark
below $\delta_* h_n<h_{n+b'}/2$, with $\delta_0$ still
smaller so it is retained for all of them. All relative
paths there are in a fixed finite list. Use the translated
free rows at that mark with the common lifted velocity.
Their errors, also after any prescribed finite jet
operations, are bounded by $P_{n+b'}^K$ by the arrival
lower bound. If this mark does not exist take the permanent
limit. Either every term was deleted, or a retained
frequency bounds the relative matrix and the actual
terminal jet gives all the answers. Deleted terms have
zero limiting jets by \eqref{e:cut-weight}. This proves
the simultaneous assertion, including the exact case.

\smallskip
\noindent\textit{An intermediate determinant.}
At first arrival the simple path from the initial pair
passes through $A_n z$ because the descending paths merge
below $h_{n-1}$. Thus some actual exit up to that time
has a path containing $A_nz$, of length $k\le J$.
On the preceding midpoint of depth $s$ use one translated
free jet. The endpoint determinants have modulus at least
$e^{-Cs}$ by comparison to the next mark. For the successive
determinants $D_i$ along this short path one has, where
$D_i\ne0$,
\[
 |D_k|\le C Q^N(1+|D_i|^{-1})^N
                  \max_{l\le2J}|\partial^lD_{i+1}| .
\]
Here $Q$ bounds the input jets, inverse and velocity
divisors. Indeed recover the rows at $i$ by division by
$D_i$, straighten the next row as in
Corollary~\ref{c:terminal-tree} and set the jet of $q$
through order $2J$ to zero. The output vanishes by the
same dilation argument. The changed entries are controlled
by the twist jet since $q|_{x=0}=0$, and the twist is
$\pm4\nu_{\rm axis}D_{i+1}/D_i$. Differentiating the
two straightening flows at the point and then the volume
normalization uses only powers of the nonzero pivots.
This proves the estimate by polynomial subtraction.

Take $a_0=1$, $a_{i+1}=Na_i+2J+6$, $m>2a_J+5$.
The local $C^m$ costs are $\le e^{C_m s}$. Put
$\rho=e^{-C_*s}$, $C_*$ sufficiently large, and
$L_i=\max(\rho^m,\max_{l<m}\rho^l|\partial^lD_i(0)|)$.
At some point of the $\rho$ ball simultaneously
$|D_i|\ge cL_i$ whenever $L_i\ge\rho^{m-1}$.
Indeed the normalized Taylor polynomials form a compact
family bounded away from the zero polynomial and their
product is nonzero. The normalized remainders tend to zero.
There $|\partial^lD_i|\le C e^{C_m s}\rho^{-l} L_i$
for $l\le2J$, and the last determinant retains half its
lower bound. Induction in the displayed estimate gives
$L_i\ge\rho^{a_i}$. Taylor expansion of $D_i^2$ back at
the centre now proves $|j^m D_i^2|\ge e^{-C's}$. Apply the
mark comparison with larger precision and $s\le\widehat d_n$.
The implicit function theorem on the first nonvanishing
derivatives gives the surface exception in
\eqref{e:threshold}, together with Corollary~\ref{c:terminal-tree}.
\end{proof}

\subsection{Local reconstruction and the smallest remainder}

Whenever $D_F^2\ge c P_n^a>0$ for a listed target $F$ and
fixed $a>1$, its rows $S_{F,i}/D_F$ and inverse are bounded
in the reserved jet orders by $C P_n^{-C}$. This follows
by applying the common jet assertion with higher precision
to $\det(S_{F,i})=D_F^4$. A largest term always suffices.
Starting from these rows, \eqref{e:finite-list} holds
with cutoff $\eta h_n$ using a bounded list relative to
$F$. Indeed if there is an arrival below a small fixed
fraction of $\eta h_n$, the current determinant there
remains nonzero after composition, by the same lower bound
and the freely chosen comparison precision. Otherwise
the terminal computation is exact. In particular
\eqref{e:twist-list} recognizes a last spectrum locally
even when the ordinary determinant is too small to divide by.

There is also a test using values of the exterior rows
alone. Start with $Y_0=X_{0,3}$, $\ell_0=Q_0$.
At each ordinary subtraction retain the newly introduced
exterior row $Y_n$ of length parameter $\ell_n=P-Q$
(the square decays at rate $2\ell_n^2$). Let $q$ be the
smaller member at actual waits and $q_\infty$ its limit.
For $r<Q_0$ in the list of lengths write $d_r'$ for
the first arrival depth with $q\le r$. For fixed $b_0>0$
small,
\begin{equation}\label{e:remnant}
 -\log\max_{b_0 r\le\ell_n\le r}|Y_n|\asymp d_r',
 \qquad q_\infty=\inf_{Y_n\ne0}\ell_n .
\end{equation}
In fact the list consists of $X_i$ and $kX_i+X_{i+1}$
in the remainder notation of \eqref{e:remainders},
excluding the initial larger member. Every actual $q$
is listed and is nonincreasing. Comparable lengths use
only boundedly many distinct integer rows on one
remainder basis, hence are uniformly separated in ratio.
At first arrival $q\ge b_0r$ and the corresponding exterior
row agrees up to sign with the ordinary one. The primitive
integer row for this length is unique up to sign, and
changing its integral complement by a multiple or a sign
preserves this exterior row by \eqref{e:row-reflection}.
The current lower bound proves one inequality. Before
arrival $q^2-r^2\ge c h_{\rm wait}$. The largest area
stretch of $\Omega$ has logarithmic rate at most the sum
of the two largest eigenvalues, equal to $-q^2$ on Kasner.
Repeat the preceding midpoint integration for area with
rate $r^2$. Each retained cofactor square on that slice
is bounded in positive semidefinite order by $C\cof g$
in its coordinates, hence also in original labels. This
proves the other inequality, taking an arbitrarily late
mark without arrival. The infimum follows. In particular
infinitely many nonzero exterior rows characterize infinitely
many exits even on the exceptional surfaces.
\section{Positive sums for the metric at every time}\label{s:sums}

List once each ordered pair $Az$ accessible by the operations
of Proposition~\ref{p:exit}, including the entry. Use the
fields of Theorem~\ref{t:levels} with the ordinary index
$n$ for which $h_{n+1}<h_A\le h_n$, $h_A=h(Az)$.
This requires only a fixed list per index by
\eqref{e:relative-matrix}. With $\nu_A=k(Az)$ write
$a_{Ai}=h_A+\nu_{A,i}$ and $b_{Ai}=h_A-\nu_{A,i}$.
The following sums converge uniformly:
\begin{equation}\label{e:positive-sums}
 \begin{aligned}
 Z_*&=\sum_A D_A^2 e^{-2h_A t},\\
 Y_*&=\sum_{A,i} S_{A,i}^{\otimes2} e^{-2b_{Ai}t},\qquad
 X_*=\sum_{A,i} X_{A,i}^{\otimes2} e^{-2a_{Ai}t}.
 \end{aligned}
\end{equation}

\begin{proposition}\label{p:sums}
For every prescribed label and all $t\ge0$,
\[
       Z\asymp Z_*,\qquad Y\asymp Y_*,\qquad X\asymp X_* .
\]
The latter comparisons are in quadratic form order. Each
sum on a given direction can be replaced by its largest term.
At a mark $a$ in a wait of pair $Bz$,
\begin{equation}\label{e:dominance}
 \left|1-\frac{D_B^2e^{-2h_Bt_a}}{Z(t_a)}\right|
        +\sum_{A\ne B}\frac{D_A^2e^{-2h_At_a}}{Z(t_a)}
                                       \le C e^{-c d(t_a)} .
\end{equation}
\end{proposition}

\begin{proof}
Denote any of the three actual readings, on a unit direction
when required, by $H(t)$. At the most recent mark take
$d=d(t_a)$ and unit $p=p_a$. Then $p(t-t_a)\le C d$,
$e^{-C d}\le H(t)\le e^{C d}$, and $|(\log H)'|\le Cp$
on this segment. This follows from coframe transport and
its exterior powers, with the normalized coordinates of
the entry. Only boundedly many indices with
$b\le h_A/p\le B_0$ need to be retained. Indeed the
larger ones give $O(e^{-c d})H(t)$ by $pt\ge c d$ and
summability, or are absent at the first mark. For the
smaller ones choose $b$ so small that their relative
weights exceed the cutoff in \eqref{e:cut-weight}, using
the lower frequency bound on every fixed list. Their
coefficients are at most $e^{-M d}$ by the comparison
precision. Take the geometric mean with the global
summable bound to sum them. In these estimates choose
$B_0$ first, the sampling stop sufficiently low, and
the precision and degree cutoff before choosing $b$.
If the list is enlarged afterwards, \eqref{e:cut-weight}
still gives the required smallness on those terms.
Include all possible intervening stationary spectra.

Here is a comparison which also works when several
frequencies coincide. Suppose a slice $b'$ within $C R$
of $t$ in current units has a Kasner interval of length
$cR$ on both sides, with exponential accuracy in $R$,
$1\ll R\le d$. Write $H_{A\mid b'}(t)$ for its local
extreme coefficient evaluated at $t$ by the exponential
of its corrected velocity, in the relevant direction.
For each retained summand $H_A(t)$ we have
\begin{equation}\label{e:intermediate}
       |H_A(t)-H_{A\mid b'}(t)|\le e^{-M R} H(t)
\end{equation}
with $M$ prescribed. To prove this use normalized time.
If $t-t_a\ge4R$, halve the distances $r$ starting with
$(t-t_a)/2$ down to $R\le r<2R$. In each $[t-2r,t-r]$
take the midpoint of a Kasner subinterval of length
$c'r$. Such intervals exist by \eqref{e:residence} and
\eqref{e:wait-two}, since there are boundedly many pieces
and bounded total time outside them. Their velocities
are given to exponential accuracy by the fixed relative
operations of Section~\ref{s:exits}. Adjoin $a$ at the
beginning and $b'$ at the end. For smaller initial
distances use these two directly.

For successive slices compare in the earlier slice's own
coordinates by Lemma~\ref{l:frequencies} at scale $r$,
reversing the comparison if necessary. The cost of
evaluating at $t$ and dividing by $H(t)$ in those same
coordinates is only $e^{C r}$ by coframe transport.
The ratio is unchanged on transforming the direction
and the tensors back to the entry. Thus the relative
error is at most $e^{-M'r}$ per comparison. At $a$ the
initial sampling error is at most $e^{-M'd}$ in the same
ratio by the bound on $H(t)$ and \eqref{e:lift}.
Summing the geometric scales proves \eqref{e:intermediate}.

Stop this procedure at a large fixed $R_0$. On the last
slice, at distance at most $4R_0$, every retained term
is bounded in the slice coordinates. Its own volume term
is bounded below and its three terms in each tensor sum
are uniformly positive definite together by invertibility
of the free rows. Thus at $t$ the upper and lower factors
are $e^{\pm C R_0}$. Choose $M>C+2$ before increasing
$R_0$. This proves both comparisons, also with the maximum.
At a mark the only zero degree volume weight gives the
current spectrum. All others are exponentially small by
positive spatial degree, proving \eqref{e:dominance}.
The same proof gives that estimate with $R$ at any
interior slice of \eqref{e:intermediate}.
\end{proof}

\subsection{A monotone measure of the number of exits}

Set $\pi_A=D_A^2 e^{-2h_A t}/Z_*$ and
$H_*=-\tfrac12(\log Z_*)'$. Then
\begin{equation}\label{e:height-variance}
 H_*=\sum h_A\pi_A\asymp p(t),\qquad
 -H_*'=2\sum\pi_A(h_A-H_*)^2,\qquad H_*(\infty)=h_\infty ,
\end{equation}
where $p(t)$ is the latest mark's unit. Indeed the discarded
tails are exponentially small compared with any power of
$p(t)$ by \eqref{e:mark-size}. Differentiate the convergent
sums and use \eqref{e:dominance}. The integral of
$-\tr k-H_*$ over \emph{any} interval is bounded by a
constant, or by $Ce^{-c d(s)}$ between two marks starting at $s$,
since it is half the increment of $\log(Z_*/Z)$.
Thus $1+\log(H_*(0)/H_*(t))$ is comparable to one plus
the number of exits. Also
\[
        \big|-\log N(t)-\inf_{D_A\ne0}
                            (h_A t-\log|D_A|)\big|\le C .
\]

For any vector $v$ and covector $\zeta$ of fixed nonzero
components in the initial labels,
\[
 \lim_{t\to\infty}\frac{\log|v|_g}{t}
     =h_\infty-\inf_{S_{A,i}(v)\ne0} b_{Ai},\qquad
 \lim_{t\to\infty}\frac{\log|\zeta|_{g^{-1}}}{t}
     =h_\infty-\inf_{\zeta(X_{A,i})\ne0}a_{Ai}.
\]
Each follows by taking one term for the lower bound and
the infimum of rates for the upper bound. Both limits
vanish for infinitely many exits since each actual wait
supplies bases with rates tending to zero. Pairings and
minors at arbitrarily distant spectra are controlled too.
With the rows multiplied by their respective exponentials
$e^{-b_{Ai}t},e^{-a_{Ai}t}$ the largest absolute pairing
$S(X)$, largest three row minor of $X$ and largest three
row minor of $S$ are comparable respectively to
$Z_*,Z_*,Z_*^2$. Expand $\tr(Y_*X_*)$, $\det X_*$ and
$\det Y_*$ in squares and use the bounded list of effective
terms for the reverse inequalities. In particular a pairing
vanishes if the sum of its two rates is below $2h_\infty$.
\section{When all later transitions are ordinary}\label{s:ordinarytail}

In the return problem an ordinary transition
means the comparison with \eqref{e:pulse} through a
whole exit, with errors exponentially small in the length
of the wait in its incoming units. It includes the Weyl
crossings of Lemma~\ref{l:read}.

\begin{theorem}\label{t:ordinarytail}
Given $\epsilon>0$ one fixed finite regularity suffices
for the following assertion for every datum. Off a set of
dimension at most $2+\epsilon$ in $\Lambda$, every label
either has a permanent wait or has an uninterrupted tail
of ordinary transitions with exact incident pairs $T^n z$.
The peak times $t_{*,n}$ in common harmonic time satisfy
\begin{equation}\label{e:peak-time}
         4p_n t_{*,n}=\log(Z_n/Z_{n+1})+O(e^{-cH})
\end{equation}
for the corresponding waits of length $H$. For any measure
with $\mu(B_r)\le C_\mu r^{2+\epsilon}$ the same ordinary
comparison holds from the first wait up to possible
permanence after removing mass at most $C_\mu' e^{-c'L}$.
\end{theorem}

\begin{proof}
We first give the criterion at an individual exit.
In incoming units read the inverse coframe at time
$t_a=t_e-\eta H$ before departure $t_e$, and put
$f=W(\theta_1)/(4\nu_1)$. Choose
$m\ge\max\lfloor2u\rfloor$ over the compact set.
For any fixed $\alpha>0$, if $\eta$ is sufficiently
small then
\begin{equation}\label{e:ordinary-condition}
              \max_{1\le j\le2m}|\partial^j(f^2)|
                                      \le e^{-\alpha H}
\end{equation}
in slice coordinates implies the ordinary comparison.
Indeed on the ball of radius $r=e^{-\alpha H/(2m+1)}$
the Taylor polynomial $P$ of $f$ through degree $2m$
satisfies $|P^2-f(0)^2|\le C e^{-\alpha H}$.
Connectedness gives $|P-f(0)|\le C'e^{-\alpha H/2}$
whether or not $P$ changes sign. Polynomial norm equivalence
gives $|\partial^j f|\le C e^{-\alpha H/(4m+2)}$ for
$1\le j\le m$.

On the matched model the values $f,\partial_3^j f$
for $1\le j<2u$ and $\partial_2 f$ if $u<2$ give smooth
coordinates for the growing parameters. In the linearization
the highest polynomial terms are precisely the independent
terms of $B_{11}/(4p)$ used in \eqref{e:curvature-test}.
The spectral rotation contributes a derivative of $k$,
and any row correction must also be differentiated since
the background bracket vanishes. The terms of positive
derivative order in this coordinate list vanish identically
on the homogeneous family, which exhausts that axis by
local invertibility. Set them to zero at $t_a$. This
changes the parameters by $O(e^{-c_1H})$ by
\eqref{e:attract} and the preceding bound, with $c_1$
independent of small $\eta$. The parameter flow costs
$C e^{C_0\eta H}$. Choose $(C_0+10)\eta<c_1/4$.
At $t_e$ the homogeneous solution is on a short incoming
wing, at bounded distance from its peak since the exit
radius is fixed. The comparison of Section~\ref{s:word-gain}
extends across a sufficiently small fixed reentry fraction.
On the earlier slice $f=B_{11}/(4p_*)+O(B_{11}^2)$ for
the homogeneous member of scale $p_*$. By the choice of
$\eta$ even the relative error is exponentially small,
so $\log(f^2)=4p_*(t_a-t_*)+O(e^{-cH})$ and
$|\nu_1-p_*|\le e^{-cH}$ in these units.

Here is the spatial estimate leading to
\eqref{e:ordinary-condition}. Every original label coordinate
$\xi$ in a chart satisfies, on the second half of the wait,
\begin{equation}\label{e:label-cost}
            |D_I\xi|\le e^{-\gamma d},\qquad
            1\le |I|\le 2m,\qquad d=d(t_a)\asymp H .
\end{equation}
Indeed time commutation gives $-\cG(k)$ in every slot
and positive derivatives of $k$ multiplying strictly
shorter positive words. Waiting contracts the finite
array by $C_m e^{-gH/2}$ for a common lower bound $g>0$
on $\cG(k)$. The following interval costs at most
$C_m e^{C_m\delta H}$. Choose $\delta$ small and absorb
all changes of units by the waits. The entry words are
exponentially small by Lemma~\ref{l:strip-times}.
The same estimate holds in the interior slice coordinates
with a reduced exponent.

For the current pair $Az$ and its ordinary successor $A'z$
let $C_A,C_{A'}$ be the translated volume readings
\eqref{e:translate-coefficient} at $a$. Both are in a
fixed list relative to the largest $n$ with $h_A\le h_n$.
By comparing the midpoint with $a$ we can replace the
readings by the corresponding squared fields with error
$e^{-D d}$ in prescribed label jets. Also $C_A\ge e^{-C d}$
and with original times and units
\begin{equation}\label{e:free-ratio}
               f^2=e^{4\nu_1 t_a} C_{A'}/C_A .
\end{equation}
This is \eqref{e:row-reflection} and the trace change
$2\nu_1$. The positive derivatives of $\nu_1 t_a$ in
slice coordinates are exponentially small by the same
comparison to the lifted field, \eqref{e:label-cost} and
the polynomial bounds of \eqref{e:mark-size}.

For $s=\lfloor d\rfloor$ consider all the squared fields
$F$ in these lists for $n\le C\log(2+s)$, sufficient
by \eqref{e:level-count}. Exclude failures of
\begin{equation}\label{e:relative-jet}
      |\partial_\xi^j F|\le e^{\delta' j s}
                  (|F|+e^{-Ks}),\qquad 1\le j\le2m ,
\end{equation}
where $2m\delta'<\gamma/8$ and $K$ exceeds the fixed costs
of $e^{4\nu_1 t_a}$ and $C_A^{-1}$ with room. Then
\eqref{e:label-cost} and the chain rule give
$|\partial^j C_B|\le e^{-\gamma d/2}(C_B+e^{-Ks})$
for $B=A,A'$ in slice coordinates. Differentiate the
denominator logarithmically in \eqref{e:free-ratio};
for the numerator use the bound directly. Its first
term only costs $e^{-\gamma d/2} f^2$, the rest is
smaller by choice of $K$. Thus \eqref{e:ordinary-condition}
holds for a fixed $\alpha>0$. The rate in
\eqref{e:label-cost} uses only the finite word array
and can be fixed for all sufficiently small reentry
fractions before choosing $\eta$. One then fixes the
fraction, the comparison costs and finally the orders.

For completeness we give the covering estimate in dimension
$k$. For a uniformly $C^M$ bounded function in a slightly
larger box, the failures of \eqref{e:relative-jet} with
$2m<M$ are covered by
\begin{equation}\label{e:jet-cover}
       C_M e^{((k-1)\delta'+K/M)s}
               \quad\text{balls of radius }3e^{-\delta's}
\end{equation}
provided $M\delta'>K$. Indeed for $\tau=e^{-Ks}$,
$\int|\nabla F|/(\tau+|F|)\le C_M\tau^{-1/M}$.
Along a coordinate line split into intervals of size
$b^{1/M}$ and Taylor expand to degree $M-1$.
On $|F|\le b$ the integral of $|F'|$ per interval is
$O_M(b)$ by monotonicity pieces of the polynomial and
the differentiated remainder. Double $b$ starting at
$\tau$ and sum. At a failing centre rescale the ball of
radius $r=e^{-\delta's}$ to unit size, dividing by
$\max_{1\le j<M}r^j|\partial^jF|$. The Taylor polynomial
has a positive order derivative of modulus one and bounded
coefficients, and the $C^1$ remainder is $O(r^M/\tau)$.
Compactness gives a lower contribution $c_M r^{k-1}$
to the integral. Disjoint balls prove \eqref{e:jet-cover}.

Take $k=3$ and $K/M<\delta'\epsilon$. Summation gives the
claimed mass bound and dimension of the limsup. Outside
it all sufficiently late finite waits are ordinary.
The resulting descending path joins the original one in
the tree. In \eqref{e:free-ratio} both terms then have
exponential lower bounds by the homogeneous wing estimate.
Replace them by $Z_n,Z_{n+1}$ and the velocity by $p_n$
with higher comparison precision to get \eqref{e:peak-time}.
The causal curve of Theorem~\ref{t:disk} reads all the
passages and endings on this tail.
\end{proof}
\section{Signed reflection counts and a symmetric matrix}\label{s:inertia}

The tree distance treats every intermediate step separately.
A spatial exit can pass several vertices at which the
determinant vanishes. We now give a way to read the net
count without dividing at those vertices.

\subsection{A matrix for a path}

Number the edges of a simple path from zero and let $\alpha_i$
be the row to be reflected, viewed as a column of components,
$p_i$ its signed velocity, $\epsilon_i=1$ on descending and
$-1$ on ascending edges. In this section put
\[
 z_i=2p_i,\quad d_i=W(\alpha_i)/(2z_i),\quad
 D_{i+1}=\epsilon_i d_iD_i,\quad C=\curl,\quad
 T_i(t)=I+\frac{\alpha_i\alpha_i^t}{d_i(z_i-t)} C .
\]
The $z_i$ strictly decrease since the descending portion
comes first and the ascending portion reverses a descending
path. Work first at regular jets. For $i<j$ put
\[
 m_{jj}=\alpha_j,\qquad
 R_{ij}=\frac{\alpha_i^t C m_{i+1,j}}{d_i(z_i-z_j)},\qquad
 m_{ij}=m_{i+1,j}+R_{ij}\alpha_i .
\]
Complete $R$ to an upper unit triangular matrix and let
$K_{ij}=\alpha_i\times\alpha_j$ for $i<j$, zero otherwise.
With $\alpha$ the row columns and $d,Z$ diagonal of entries
$d_i,z_i$, set
\begin{equation}\label{e:path-matrix}
 M=\alpha R,\qquad H=R^t dR,\qquad X=R^{-1}d^{-1}KR,\qquad
                   \mathcal L=Z+X\cdot\nabla .
\end{equation}

\begin{lemma}\label{l:path}
All three matrices are regular at intermediate and final
zeros, using just the initial inverse and velocity divisors.
For the leading block of length $k$ and for compact tests,
\begin{equation}\label{e:helicity}
 \det H_k=\left(\prod_{i<k}\epsilon_i\right)D_k/D_0,\qquad
              H\mathcal L+\mathcal L^* H=-M^t C M .
\end{equation}
For invertible endpoints the signature $I$ of $H$ is
the continuous extension of
$\sum_i\epsilon_i\operatorname{sgn}(D_iD_{i+1})$.
It adds at invertible vertices and reverses with orientation.
\end{lemma}

\begin{proof}
We include the local cancellation since a zero may lie
in the interior of a long path. At a generic prime divisor
where a twist $f=W(\alpha)$ vanishes, the next active row
comes from a different row $\beta$. Put $B=\alpha\times\beta$,
$p=p_i$, $p'=p_{i+1}$, $E=p+p'$, $n=-\beta^t C\alpha$.
The derivative $Bf$ is a unit there by the independent
second derivatives. Up to sign the new active row is
\[
 \alpha'=d_i\beta+\tau\alpha,\qquad
 \tau=(-n-\tfrac12 B\log|d_i|)/E .
\]
Its direction is $\alpha+q\beta$ with
$q=-2E f^2/(4p Bf)+O(f^3)$. Hence
$W(\alpha+q\beta)=-p'f/p+O(f^2)$ and
$d_i d_{i+1}=-(d_i\tau)^2+O(d_i)$ is a unit.
The two successive maps give a regular invertible jet
change at this divisor. Indeed the continued rows are
regular by division by the nonzero final determinant.
On reversal the first twist is $4p'/d_{i+1}$, a unit
times $f$. The two active axes still span the same pair
of rows with exterior product $\pm B$, since each
reflection preserves that product before sorting.
Thus the transverse derivative of the reverse twist is
again a unit. The same two steps give a regular inverse.
Thus tracking any prime from the start requires only
regular steps, paired steps and possibly one last zero.

For $P=\alpha\alpha^t/d_i$ and its successor $P'$ the
sum is regular. Its mixed coefficient of
$\alpha\beta^t+\beta\alpha^t$ is $2Ef/(Bf)+O(f^2)$ and
its pure $\beta$ coefficient is $O(f^3)$. Consequently
$PCP'=2(p-p')P$ modulo regular operators. Indeed contraction
of $C(P+P')$ with $\alpha$ leaves $-2E\alpha^t$ modulo
$f$ and $PCP=-4pP$. The same holds by transposition in
reverse order. The possible pole in $T_i(t)T_{i+1}(t)$
therefore cancels by
\[
 (2p-t)^{-1}-(2p'-t)^{-1}
          +2(p-p')/((2p-t)(2p'-t))=0 .
\]
This also holds for a variable $t$ since the first order
coefficient of $PCP'$ is regular. Moreover
$T_i(z_{i+1})\alpha'=d_i\beta+
(n-\Div B)\alpha/(z_i-z_{i+1})$ by substitution.
These identities prove regularity of the columns of $M$.

For each disjoint pair use $V=I-\tau e_{i,i+1}$ with
$e_{ij}$ a matrix unit, taking the product over pairs.
Then $\alpha V,V^{-1}R,V^tdV,V^tKV$ are regular.
Indeed the second row of each pair in $R$ is regular
since $\alpha'/d_{i+1}$ is. Adding $\tau$ times it to
the first gives a regular row by the preceding column
calculation. The new diagonal block has entries
$d_i,-d_i\tau,d_{i+1}+d_i\tau^2$ and is invertible.
In the skew products the extra diagonal term is
$-\tau d_i B$. A possible last unpaired zero multiplies
a zero last row of $K$ in the inverse. Substitution in
\eqref{e:path-matrix} proves regularity at every prime.

For the differential identity define
$(\mathcal L_0 a)_i=z_i a_i-d_i^{-1}\sum_{j>i}
\alpha_i^t C(\alpha_j a_j)$. Then
$\mathcal L_0 R=R\mathcal L$ by the recurrence and
$d\mathcal L_0+\mathcal L_0^*d=-\alpha^t C\alpha$ by
integration by parts. The determinant and signature
identities follow by congruence and continuity. Backtracks
cancel on regular jets, hence additivity extends as well.
\end{proof}

In particular $|I|$ is at most the path length, with equality
only if every intermediate determinant is nonzero, since
a definite matrix has definite principal blocks. Also
\[
 (HX)_{ij}-(HX)_{ji}=m_i\times m_j,\qquad
 (z_i+z_j)H_{ij}=-m_i^t C m_j+\Div(HX)_{ji},
\]
where $m_i$ denotes column $i$ of $M$. For a descending
path integration of \eqref{e:helicity} on
$u'=-\mathcal L u$, $u(0)=a$ compactly supported, gives
\[
      \int a^t H a=-\int_0^\infty\!\int (Mu)^t C(Mu)\,\dd x\,\dd s .
\]
The triangular system decays with derivatives by solving
from the last row. Triangular elimination also gives
$\prod_i T_i(t)=I+M(\mathcal L-t)^{-1}H^{-1}M^t C$
in increasing order when the endpoint is invertible.
The inverse means substitution from the last row.
Each factor has inverse $T_i(-t)$ by $PCP=-4pP$ and
is self-adjoint for $\int a^t C b$. Thus the opposite
parameters preserve the paired helicity.

\subsection{Changing the starting vertex}

Suppose the paths from $O$ to $A,B$ are $ab,ac$ and the
path from $A$ to $B$ is $\bar b c$. Only $O,A$ need be
invertible. For $l=|b|$ and $J_l$ a sum of $l$ hyperbolic
planes,
\begin{equation}\label{e:change-start}
 H_{ac}\oplus J_l\sim H_{ab}\oplus H_{\bar b c},\qquad
           M_{ac}\ker H_{ac}=M_{\bar b c}\ker H_{\bar b c}.
\end{equation}
The congruence and its inverse require no inverse at the
branch point. Here are the elimination details. On reversal
of $ab$, indexed in the original order, take
$\tilde\alpha=\alpha d^{-1}$, $\tilde d=-d^{-1}$,
$\tilde Z=-Z$. Then $\tilde{\mathcal L}_0=-\mathcal L_0^*$
and $F=R^t\tilde R$ is lower unit triangular with
\[
 (z_i-z_j)F_{ij}=\sum_{k<i}\Div(X_{ki}F_{kj}),\qquad
 \tilde H=-F^tH^{-1}F,\qquad \tilde M=MH^{-1}F .
\]
These follow from $\mathcal L^* F+F\tilde{\mathcal L}=0$
and \eqref{e:path-matrix}. Let $E$ be the last $l$
columns of $F$, $P=H_{ab}$, $V$ the $cc$ block of $H_{ac}$.
In the block triangular matrices $R_{ac},R_{\bar b c}$
write $U_c,U$ for the respective upper right blocks,
indexing $\bar b$ in original order. Use
$Q=R_{ab}^t\binom{d_a U_c}{-U}$. Its top block
is $(H_{ac})_{ac}$. Its bottom block is regular since
for $i\in b$ and $n_j$ the new columns of $M_{ac}$,
\[
 (z_i+z_j)Q_{ij}=-m_i^t C n_j+
             \sum_{k<i}\Div((X_{ab})_{ki}Q_{kj}).
\]
This is obtained by applying the two triangular equations
to the new columns, using $-{\mathcal L}_{0,b}^*$ on
reversal. The divisors are nonzero by simplicity of
$\bar b c$. Now eliminate $P$ in
\[
             \begin{pmatrix}P&E&Q\\E^t&0&0\\Q^t&0&V\end{pmatrix}.
\]
The remaining blocks are $H_{\bar b c}$ with the first
$l$ coordinates negated, by multiplication of the triangular
matrices. Eliminating instead the $b$ coordinates and
their $l$ auxiliary partners gives $H_{ac}$ since the
lower block of $E$ is invertible. For a kernel vector
$(x,y,v)$ one has $x_b=0$, $x=-P^{-1}(Ey+Qv)$ and
$M_{ac}(x_a,v)=M_{\bar b c}(-y,v)$ by the reversal formulas.
This proves \eqref{e:change-start}.

\subsection{The frame along a closed path}

The signed rows carry one more topological datum. With hats
denoting unit vectors, use the frame
$(\widehat S,\widehat X\times\widehat S,\widehat X)$.
The rotation between two endpoints has a continuous lift
to unit quaternions depending on the initial jet, whenever
the initial rows are invertible and the final $S,X$ are
nonzero. For one descending edge use \eqref{e:signed-adjacent}
to rotate about $\widehat X$ by the angle in $[0,\pi]$
taking $\widehat S$ to $\widehat S'$, then if needed about
$\widehat S'$ taking $\widehat X$ to $\widehat X'$.
Take the half angles and on reverse edges take inverses.

To extend through intermediate zeros, in a small jet ball
remove the loci where an intermediate $S$ or $X$ vanishes.
They have codimension at least two. Indeed at a generic
prime the paired calculation in Lemma~\ref{l:path} leaves
only the possible unpaired last step. There the reflected
$S_i$ is unchanged up to sign and the other two are
multiples of it by nonzero generic transverse derivatives
of the twist. The two exterior rows containing that axis
persist, and the third has nonzero cross product with
one of them. Thus no component list has a common prime.
The complement is locally connected by polygonal paths.
In a local chart of the double cover the product must
therefore select the same branch. This extends the lift
and proves composition by density. In the sign comparison
of Theorem~\ref{t:levels} transport this lift and follow
it by the short rotation correcting the predicted frame.
The quadrilateral argument applies verbatim since the
endpoint rotations stay close throughout the short jet
segment joining predictions. On any fixed terminal class
$|D_F|$ is locally bounded below. The integral estimate
for the last arrival bounds its depth there. At all later
marks the corrections are summable and the horizontal
comparisons give relative continuity of the limiting lift.
Thus along any closed curve in this class the terminal
frame is null homotopic in $SO(3)$, since its lift closes
in the simply connected unit sphere of quaternions.
\contentspart{Orientation, multiplicity and the depth of an exit}
\section{What is visible at a transition}\label{s:visible}

The exponentials in \eqref{e:positive-sums} have a second
use. They distinguish a homogeneous transition even at
a point with no transversality in the spatial variables.
For this purpose it matters that a spectrum is indexed by
a quadratic form, not just by the value of its height.

\subsection{A determinant for one spatial variable}

Normalize the incoming $p$ to one and let $Z_{\rm in}$ be
the incoming exponential with $Z/Z_{\rm in}\to1$ in the
past. In the first model of Section~\ref{s:exit-models}
put $N=1+\lfloor 2u\rfloor$, $\lambda_i=2u-i$,
$a_i=\beta_i e^{\lambda_i\tau}$, $0\le i<N$.
With the rising factorial $(x)_j$, define at the centre
\begin{equation}\label{e:gowdy-polynomial}
 b_i=\sum_{i+2j<N}\frac{(-1)^j(\lambda_{i+2j})_j}{j!}a_{i+2j},
 \qquad \mathsf H(b)_{ij}=b_{i+j},\qquad
 \frac{Z}{Z_{\rm in}}=\det(I+\mathsf H(b)^2).
\end{equation}
The sum starts at zero and missing entries are zero.
Here the real constants $\beta_i$ range freely.

To verify the formula use the shift $(Jb)_i=b_{i+1}$,
$\Lambda_0=\diag(\lambda_i)$. The spatial extension solves
\[
 b_\tau=(I+J^2)(I-J^2)^{-1}\Lambda_0 b,\qquad
 \partial b=2J(I-J^2)^{-1}\Lambda_0 b .
\]
The commutator of the matrices equals the second by
$[\Lambda_0,J]=J$. Subtracting centre equations two
rows apart gives the rising factorials in
\eqref{e:gowdy-polynomial}. For each suffix of length $n$
let $H$ be its Hankel matrix, $\lambda=\delta+n-1$,
and solve
\[
       (I+iH)g=z e_0,\qquad g_0=1,\qquad f=\Im z/\Re z .
\]
The real part of the inverse is positive definite and
$\Re z=|g|^2$. With tildes denoting the shorter suffix,
zero padding and $S=J^t$, substitution gives
\[
 \Re g=\Re\tilde g+\tilde f\Im\tilde g,\qquad
 \Im g=S(\Im\tilde g-\tilde f\Re\tilde g).
\]
Indeed $g=e_0-iS\tilde H g$ and
$S\tilde H S=(I-e_0e_0^t)\tilde H$.
Thus $\Re z=(1+\tilde f^2)\Re\tilde z$ and $f$ depends
affinely with positive slope on the newly added moment.

For $\epsilon=\pm1$ put $e_j=\epsilon^j$,
$d_j=(\lambda/2-j)\epsilon^j$ in the vectors $e,d$.
Differentiating along $D_\epsilon=\partial_\tau+\epsilon\partial$
gives $D_\epsilon H=LH+HL^t$ with upper triangular $L$,
$L_{jj}=\lambda/2-j$, $L_{jk}=(\lambda-j-k)\epsilon^{k-j}$
for $k>j$. Thus $L+L^t=de^t+ed^t$ and
\[
 D_\epsilon z=\lambda z-2(d^tg)(e^tg),\qquad
 \mathcal V_\epsilon=2(d^tg)(e^tg)/\Re z .
\]
The two recursions for $g$ give $|e^tg|^2=\Re z$ and
$\mathcal V_\epsilon=1-(c_{\tilde f}+i\epsilon s_{\tilde f})
(\Re\tilde{\mathcal V}_\epsilon+i\epsilon\Im\tilde{\mathcal V}_\epsilon)$.
Starting with $\delta$, this is
$(V+\epsilon X)-i(W+\epsilon Y)$ before inversion by
\eqref{e:gowdy}, and $D_\epsilon f=f\Re\mathcal V_\epsilon
-\Im\mathcal V_\epsilon$. Hence these are precisely the
inversion parameters. By cofactors,
$\Delta_n=\det(I+H^2)=\Delta_{n-2}|z_n|^2$, starting
with $\Delta_{-1}=\Delta_0=1$. It follows that
$\Delta_n/\Delta_{n-1}=\prod_{j\le n}(1+f_j^2)$, numbering
suffixes from one. The same ratio multiplies the volume
square after normalization in the past, since
$P^+=P+\tau-\log(1+f^2)$ and $L^+=L+\tau-2P^++\mathrm{const}$
for the metric exponent by its constraint. This proves
\eqref{e:gowdy-polynomial}.

\subsection{Ten terms for two spatial variables}

We give the constants of the second model in a basis
diagonalizing time translation. Use $(e,\gamma,d,a,b)$
of rates $(2,2-g,2-2g,2-3g,2-u)$, $g=1/u$, with $a=0$
for $u<3/2$. Here $a,b$ are tilts in the initial Kasner
metric. Put $v=u-1$, $l=(2v-1)/(v(2-v))$ and evaluate
at the time of observation:
\[
\begin{aligned}
 L&=1+a^2+l^2a^2 b^2,& W&=a+lab^2,& V&=1+b^2,\\
 S&=LV-W^2,&
 U&=1+\frac{b^2}{v^2}+\frac{(1+v)^2 a^2 b^2}{v^2(2-v)^2},&
 G&=\gamma+(2v-1)aU .
\end{aligned}
\]
In particular $L$ here is a squared length. Then
\begin{equation}\label{e:complex-volume}
 \begin{aligned}
 Z/Z_{\rm in}&=C_1^2+C_2^2,\\
 C_1&=L^2 S+G^2+d^2(S+2vU)-de,\\
 C_2&=Le+d\{d^2 V+L(S-2vU)+2WG\}.
 \end{aligned}
\end{equation}
Indeed with the observation time as zero take seed spatial
metric
\[
 e^{2r_0t}(\dd y+a\,\dd z)^2+e^{2d_0t}\dd z^2+
       e^{2k_0t}(\dd x+b\,\dd y+lab\,\dd z)^2 .
\]
Its Gram orthogonalization has the zero of \eqref{e:toda}
since $l=(r_0-d_0)/(k_0-d_0)$. Use first twist
$d-2(r_0-d_0)ax$. At the centre with $D=L^2+d^2$,
$R=G-LW$, $E=e-d(2vU-W^2)$, the first connection and
the second length and potential are
\[
 P=R+DW/L,\quad L_1=DV+2RW+LR^2/D,\quad \omega_1=E-dR^2/D .
\]
For verification, writing $A,B,C$ for the three seed
exponentials, the primitive of
$AB+b^2BC+(l-1)^2a^2b^2AC$ vanishing at positive infinity
has value $-uU/2$ at zero. In \eqref{e:twist-invert}
this gives $G$ after multiplication by $-2(r_0-d_0)a$
and addition of $\gamma$. Differentiating the displayed
expressions with the five rates, restoring factors
$e^{-(2-g)t}$ on $P$ and $e^{-2t}$ on $L_1,\omega_1$,
gives the centre equations there. The constants give
all the incoming directions by \eqref{e:columns} with
the two tilt columns multiplied by $r_0-d_0,k_0-r_0$.
The lapse changes give
$D(L_1^2+\omega_1^2)=|(L+i d)(DV+2RW+i E)+R^2|^2$,
which expands to \eqref{e:complex-volume}.

\subsection{Limits at arbitrary times}

Consider $s=H_*(t)(\tau-t)$ as $t\to\infty$, allowing
varying data and labels if $d(t),tH_*(t)\to\infty$.
Take a subsequence with the relative matrices fixed in
the finite range of Proposition~\ref{p:sums} and all
normalized pairs converging. A spectrum is visible if
$r_A=D_A^2 e^{-2h_A t}/Z(t)$ has positive limit.
We use a further constant rescaling for incoming $p=1$
in writing the model formulas.

\begin{proposition}\label{p:visible}
On bounded intervals the optical fields converge along
a subsequence to Kasner or a complete model of
Section~\ref{s:exit-models}. The highest and lowest visible
spectra are unique and are the two ends of the model.
The limiting ratios $\pi_A/\pi_{\rm in}$ for the first
model are the squares of
\[
        \det(a_{i+j})_{0\le i,j<m},\qquad
        (P-mQ,Q),\qquad 0\le m\le N ,
\]
where each pair is put in the positive chamber by sorting
the three velocities. For the second model put
$F(x)=x^2 e+2xd\gamma+d^3$. The ratios are the squares
of the following entries. Omit zeros.
\begin{equation}\label{e:ten}
\begin{array}{c|l}
\text{representative}&\text{amplitude}\\ \hline
 (P-jQ,Q),\ j=0,\ldots,4&1,\ e,\ \gamma^2-de,\ F(a),\ a^4\\
 (P,P-Q)&b^2\\
 (2P-3Q,2Q-P)& b^2 F(la)\\
 (3Q-P,2Q-P)& (1-l)^2 a^6 b^2\\
 (P-Q,2P-3Q)&l^4 a^4 b^6\\
 (2Q-P,3P-5Q)&l^4(1-l)^2 a^6 b^6
\end{array}
\end{equation}
Both lists give two-sided bounds on $Z/Z_{\rm in}$ by
the sum of the squares, uniformly in the parameters.
\end{proposition}

\begin{proof}
The distance to the next exit in a wait tends to infinity
or stays bounded on a subsequence. In the former case
backwards decay in \eqref{e:wait-two} gives the constant
limit, including windows meeting a reentry. In the latter
case or between exit and reentry, use the single model
comparison of Proposition~\ref{p:exit} and compactness in
\eqref{e:residence}. The limiting trajectory has two
stationary ends. On its past wing the incoming classification
applies, and continuation gives the stated complete model.
Its ends are among the finitely many relative operations
there. All comparisons hold on strict interior boxes with
any prescribed fixed number of low derivatives.

Write $\mathcal Z(s)$ for the limit of the ratio to the
central $Z(t)$, after the constant rescaling. On the model
at $-S$ use the inverse expansion to obtain the volume
coefficient $a_A(-S)$ for the indicated relative target.
Then in these units
\begin{equation}\label{e:separate}
       \lim r_A(t)=\lim_{S\to\infty}
         \mathcal Z(-S)e^{-2\bar h_A S}\frac{a_A(-S)}{Z(-S)},
\end{equation}
where $\bar h_A$ denotes the normalized limit. Indeed apply
\eqref{e:intermediate} at $-S$ on the original sequence,
first fixing $S$ with a Kasner interval of length $cS$
on both sides in the model. Take the limit in the inverse
expansion at this fixed time. The error in the right hand
expression is $O(e^{-M S}\mathcal Z(-S)e^{-2\bar h_A S})$,
where $M$ can exceed all height costs. At both ends the
analogue of \eqref{e:dominance} shows that the corresponding
$r$ tends to one and all other terms tend to zero. Since
each limiting $r$ evolves as $r(0)e^{-2\bar h_A s}/\mathcal Z(s)$,
the extreme heights are unique.

The right hand side of \eqref{e:separate} is continuous in
model parameters and incoming velocity locally, including
at equal heights. Compare $-S$ with $-S-\theta$ for
$0\le\theta\le1$ by Lemma~\ref{l:frequencies} on the past
wing. Summation first gives velocity error $O(e^{-M S})$
relative to the incoming constant, then summable errors
of any fixed exponential order for the translated
coefficient. These estimates hold in a neighbourhood
avoiding the finitely many divisors. Thus one may compute
first at a nonquadratic irrational. There distinct integral
quadratic forms have distinct values. Applying translation
differences on a fixed window from $-S$ to the model and
its expansion identifies each coefficient by
\eqref{e:extreme}. This step needs no uniform gap.

In \eqref{e:gowdy-polynomial} expand by squares of minors.
In a minor of size $m$ the sum $J$ of indices of the chosen
$a_i$ is at least $m(m-1)$, with equality just for the
leading principal minor and the first summands of $b_i$.
The quadratic form of the height has determinant
$1+J-(1-2m)^2/4$, equal to $3/4$ just at this minimum.
For \eqref{e:complex-volume}, a monomial of total degree
$n$, degree $B$ in $b$ and weighted degree $J$ in
$(a,d,\gamma)$ with weights $(3,2,1)$ has height
$(1+B)u+1-2n+(1+J)/u$ after including $\sqrt{Z_{\rm in}}$.
Its determinant less $3/4$ is $(1+B)(1+J)-n^2+n-1$.
Expanding $L,W,S,U,G$, the nonzero values at $B=0,2,4,6$
belong respectively to $\{2,4\},\{2,6,8\},\{2,4,8\},\varnothing$.
The zero terms grouped by $(B,n,J)$ give \eqref{e:ten}
up to sign. Averaging two such positive forms retains
determinant $3/4$ only for identical forms of that determinant,
by the arithmetic and geometric means of the relative
eigenvalues. Every integral basis change has determinant
$3/4$ for the height form. The representatives are obtained
by the two alternating paths, with the eighth term using
the second axis at $(3Q-P,Q)$ and the ninth the third
axis at $(Q,P-Q)$. Thus all belong to the allowed list.

Continuity in \eqref{e:separate} now separates the terms
even when their numerical rates agree. For example at
$u=(\sqrt{13}-1)/2$, $a=0$ and $bd\ne0$ the terms
$d^6,b^4$ have equal rate. For the uniform two-sided
bounds apply the successive comparisons in the proof of
Proposition~\ref{p:sums} directly from $-S$ in the model,
stopping at fixed $R_0$ and including all possible stationary
spectra. One has an initial Kasner interval of length
$S/4$ for sufficiently large $S$ depending on the model.
The normalized maximum is bounded above and below independently
of that choice. Let $S\to\infty$ in \eqref{e:separate}.
\end{proof}

\subsection{Spatial derivatives at positive weight}

There is a quantitative way to recognize an isolated
peak. It also gives a spatial test for the presence of
three different spectra. At $Az=(P,Q)^t$ write $p=PQ$,
$u=P/Q$, $\mu_i=h_A+\nu_{A,i}$. Where $D_A\ne0$ put
\[
 \theta_i=S_{A,i}/D_A,\qquad
 V_i=p^{-1}e^{-\mu_i t}(\theta_j\times\theta_k),\qquad
 [V_i,V_j]=c^l_{ij}V_l .
\]
Indices in a cross product are cyclic. Freeze the
multipliers of the cross products at the base point in
all words. In particular
$c^1_{23}=e^{2pt}W(\theta_1)/p$. Use $d=d(t)$,
$t\ge c_0 L$.

\begin{lemma}\label{l:weighted-frame}
At sufficiently high fixed order, if
$\pi_A(t)\ge e^{-w}$, $1\le w\le\delta d$, then
$|D_A|\ge e^{-Cd}$ and for any prescribed fixed word list
\begin{equation}\label{e:weighted-jets}
 \begin{aligned}
 |V_I c^l_{ij}|+|V_I V_j\log|\det\theta||&\le e^{Cw},\\
 |V_I\xi|+|V_I(\nu_A/p)|&\le e^{-g d}\qquad (|I|\ge1)
 \end{aligned}
\end{equation}
for the original labels $\xi$ and some $g>0$.
For $h_F/h_A$ in any fixed compact positive interval,
the signed ratio
\[
                R_F(t)=e^{(h_A-h_F)t}D_F/D_A
\]
is given to error $e^{-K d}$ by the determinant ratio
along the path from $A$ to $F$ on the rows
$e^{\nu_{A,i}t}\theta_i$, freezing these exponentials
too. This holds also in fixed words with both sets of
exponentials frozen, with $K$ prescribed. In particular
$|V_I R_F(t)|\le e^{Cw}$ even without freezing the
exponential in $R_F$.
\end{lemma}

\begin{proof}
Use the last chart at bounded distance in the proof
of \eqref{e:intermediate}. In its coordinates and units
the translated squared terms of $Z,Y$ have bounded jets.
Indeed on each step of scale $r$ apply
Lemma~\ref{l:frequencies} with derivatives in that
step's initial coordinates. Transport the velocity errors
first and then use the lifted velocities in each translation.
From that step to the last chart the entire conversion
through order $j$ costs only $e^{C_j r}$, including
derivatives of the exponentials over times $O(r)$.
Thus the $e^{-Mr}$ errors still sum. At the initial
mark use Theorem~\ref{t:levels} with the same precision
at scale $d$. The argument gives error $e^{-MR}$ with
any prescribed $M$ if stopped instead at a Kasner interior
slice of scale $R$ in \eqref{e:intermediate}.

The $A$ volume term is at least $ce^{-w}$ in the last
chart, at least $e^{-Cd}$ in the initial one. Divide
the three tensor squares by it. The determinant squared
of the resulting rows agrees with this volume term up
to any prescribed $e^{-Kd}$ by the common signed jet
at the initial mark, since all divisions and conversions
cost at most $e^{C_jd}$. Thus each row and the inverse
are bounded by $e^{Cw}$. Recover derivatives from the
squares using a largest component of each row. Freezing
the exponentials preserves these bounds since the positive
derivatives of $\xi$ in the last chart are $O(e^{-g'd})$
by \eqref{e:label-cost}, and the velocity costs are
polynomial by \eqref{e:mark-size}. This proves
\eqref{e:weighted-jets}, decreasing $\delta$.
On the common jet compose the two paths through $A$.
The frozen rescalings give exactly the stated exponential
by \eqref{e:row-reflection}. Replacement by the signed
fields again costs at most $e^{C_jd}$ on errors of
arbitrary fixed exponential order.

To see the unit factors explicitly, write $\omega^i$ for
the coframe dual to $V_i$ and $b$ for $\det\theta$
divided by its central value. In units $p=1$ the translated
rows, volume form and velocity for the ratio calculation
are
\begin{equation}\label{e:frozen-rows}
      b\omega^i,\qquad b^2\omega^1\wedge\omega^2\wedge
         \omega^3,\qquad \nu_A/p .
\end{equation}
Indeed this multiplies all translated rows by the same
constant $a=p/(e^{-h_A t}\det\theta)(0)$ and the original
volume by $pa^2$. These factors cancel in every ratio.
The bounded word assertion follows by the radial equations
\eqref{e:radial-jets} for the coframe and $\log b$.
\end{proof}

Suppose also that $\pi_A(t-r/p)\ge c_1>0$ with
$1\le r\le c_2 d$, $c_2$ small. Between these two times
$V_I c^l_{ij}$ acquires the exact factor
\[
          \exp[-(\mu_I+\mu_i+\mu_j-\mu_l)r/p],
                  \qquad \mu_I=\sum_{\alpha\in I}\mu_\alpha .
\]
Up to antisymmetry the only entries whose factors do
not decay exponentially occur in the polynomial
\begin{equation}\label{e:twist-polynomial}
\begin{aligned}
 U_j&=\tfrac14 V_3^j c^1_{23}\quad(0\le j<2u),&
 U_*&=\tfrac14 V_2 c^1_{23}\quad(u<2),\\
 \mathcal P(x,z)&=\sum_j U_j x^j/j!+U_*z .
\end{aligned}
\end{equation}
Set $U_*=0$ otherwise. Indeed $\mu=((P+Q)^2,P^2,Q^2)$.
All positive words on $\log b$ decay as well.
Consequently to error $e^{Cw}(e^{-cr}+e^{-gd})$ all the
ratios above can be computed at constant velocity on
the volume coordinates $(y,z,x)$ with rows
\begin{equation}\label{e:polynomial-rows}
        \dd y+4\int_0^x\mathcal P(v,z)\,\dd v\,\dd z,
                   \qquad\dd z,\qquad\dd x .
\end{equation}
In fact these rows have exactly the retained bracket
words and all other independent words zero. In radial
coordinates \eqref{e:radial-jets} recovers the jets of
\eqref{e:frozen-rows} polynomially from these readings.
The denominator factors in \eqref{e:row-reflection}
after continuation are bounded away from zero.

\begin{proposition}\label{p:isolated}
If $\pi_A=\pi_{TA}$ and $1-2\pi_A\le e^{-R}$,
$1\ll R\le d$, the optical fields agree to $O(e^{-cR})$
with the homogeneous transition from $Az$ centred at
$t$, of sign $\operatorname{sgn}(D_AD_{TA})$, for
$|p(t'-t)|\le cR$. This includes any fixed number of low
derivatives on strict interior boxes.
\end{proposition}

\begin{proof}
Take $w=2$ above. At normalized times $-s$ from the
observation, $1\le s\le r=c_2R$, the other mass apart
from $A,TA$ remains $O(e^{-cR})$ by concentration and
bounded rates, and $\pi_{TA}/\pi_A=e^{-4s}$.
Apply \eqref{e:hankel} to \eqref{e:polynomial-rows}
with $J=A_{\rm row}=1$, $\kappa=0$. For the direction
$x$ its moments, starting with $f_1$, are
\[
             f_{j+1}=U_j\Big/\prod_{i=1}^j(4-2i/u).
\]
In the other direction interchange $z,x$ and use $u$
in place of $1/u$, with a possible reversal of sign.
Indeed one may move the integral to the other coordinate
by adding a primitive to $y$. The first moment has modulus
$1+O(e^{-cr})$. All determinants of orders $2$ through
$1+\lfloor2u\rfloor$ in the first direction and order
two in the second when $u<2$ are $O(e^{-cr})$, since
they give distinct additional targets of
Proposition~\ref{p:exit}. Starting at the last order,
the antidiagonal term then bounds each positive order
coefficient of $\mathcal P$ by $O(e^{-c'R})$. The
remaining terms each contain a higher coefficient.

For clarity we pass from these jets to the actual solution.
On $[-r,-aR/2]$ with $a>0$ small and fixed the fields
are uniformly close to Kasner for large $R$ by
Proposition~\ref{p:visible}, since $\pi_A\to1$ throughout.
Thus \eqref{e:attract} gives one matched model at $-aR$
to error $O(e^{-cR})$ with $c$ independent of small $a$.
One may start at the first slice and continue this
comparison since the drift of the five constants is
bounded by the initial error and the growing parameters
stay small by the same compactness. By \eqref{e:wait-two}
the slice at $-aR$ is interior at scale $aR$.

Take $M$ large and then $a$ small. Transport the positive
twist words back to this slice, at cost $e^{C aR}$.
They are $O(e^{-MaR})$ through the fixed orders needed
in \eqref{e:ordinary-condition}. The value of the twist
divided by $4p$ is
$\operatorname{sgn}(D_AD_{TA})e^{-2aR}+O(e^{-MaR})$.
These estimates hold on the inverse expansion there by
the stopped comparison in Lemma~\ref{l:weighted-frame},
using the largest components to recover its invertible
rows and \eqref{e:row-reflection} for the sign. The
velocity and its derivatives agree with the frozen ones
to the same precision. As in the proof of
Theorem~\ref{t:ordinarytail}, setting the nonconstant
coordinates of the matched model to zero now costs
$O(e^{-MaR})$. This covers propagation for $2aR$
in normalized time. The homogeneous incoming wing formula
there places the peak at zero to $O(e^{-caR})$ and fixes
its sign. This proves the assertion.
\end{proof}

\subsection{A criterion in terms of straight lines}

Call two different spectra neighbours if one is the
ordinary successor of the other. Put $J=\sum\pi_A\pi_B$,
summing over distinct non-neighbours. If $J\le e^{-R}$
with $1\ll R\le d$, the same accuracy and window as
in Proposition~\ref{p:isolated} hold for either Kasner
or a homogeneous transition at some phase. Indeed let
$\alpha>0$ be small. If one mass exceeds $1-e^{-\alpha R}$
it stays exponentially close to one for normalized times
$c\alpha R$ on both sides by concentration and bounded
rates. Use compactness and \eqref{e:wait-two} on this
whole interval as above, then \eqref{e:intermediate} to
identify the velocity. Otherwise the two largest terms
have mass at least $c e^{-\alpha R}$ by concentration.
They are neighbours and the remaining mass is
$O(e^{-(1-\alpha)R})$ since there are no triangles.
Their tie is within $O(\alpha R)$ normalized time so
Proposition~\ref{p:isolated} applies there with $R/2$,
decreasing $\alpha$ if necessary.

Write $D_n=D_{A_n}$,
$\ell_A=h_A t-\log|D_A|$, with value $+\infty$ for a zero.
At every prescribed label the following are equivalent.
\begin{enumerate}
\item $H_*\to0$ and $J\to0$.
\item Eventually $D_nD_{n+1}\ne0$ and at
$t_n=\log|D_n/D_{n+1}|/(2p_n)\ge0$ the least gap
$\ell_A(t_n)-\ell_{A_n}(t_n)$ over all other lines
besides $A_n,A_{n+1}$ tends to infinity.
\item There are infinitely many exits and every translate
limit is Kasner or homogeneous Bianchi II.
\end{enumerate}
Indeed a highest nonzero moment of index $j>0$ gives a
nonzero minor of order $j+1$, of modulus $|a_j|^{j+1}$.
The corresponding test in \eqref{e:ten} uses $b^2$ or
the first five entries. Thus just one visible spectrum or
two neighbouring ones characterize exactly these limits.
Use \eqref{e:height-variance} for nontermination.

By Proposition~\ref{p:sums} the largest proportion is at
least $c>0$, and on bounded intervals only finitely many
lines can minimize. Under the first condition the lower
envelope changes slope infinitely often. Eventually every
minimum tie consists of just two neighbours, since three
vertices contain two non-neighbours and equal heights
cannot be adjacent. The path therefore follows $T$ and
joins the original descending path. The other mass at a
tie is bounded by the sum in the first condition divided
by $c$. This gives the second condition. Conversely the
gaps and concentration give vanishing other mass at $t_n$,
$p_n(t_{n+1}-t_n)\to\infty$, and $H_*(t_n)\to0$.
Between consecutive ties bound the ratios to $A_{n+1}$
by the sum of their endpoint values. The only additional
terms needed are $e^{-4p_n(t-t_n)}$ and
$e^{-4p_{n+1}(t_{n+1}-t)}$, whose product tends uniformly
to zero. This proves the equivalence. On every fixed
$p_n$ window at $t_n$ one sees the homogeneous peak
centred there, and far from both windows the intervening
Kasner state. The same geodesic of Theorem~\ref{t:disk}
therefore reads the ordinary tail, even for arbitrarily
slow convergence of the gaps.

\subsection{Counting spatial variables from the contraction rates}

The three rates of optical contraction are the squares
of the elements of $\mathcal L_A=\{P+Q,P,Q\}$. Put
\[
          J_\perp=\sum_{\mathcal L_A\cap\mathcal L_B=\varnothing}
                                 \pi_A\pi_B .
\]
Thus $J_\perp\le J$. Distinct spectra sharing a rate
have distinct heights. Indeed if the common number is
$l$, the height is $l^2-PQ$ when $l=P+Q$, and
$l^2+lq+q^2$ with the other member $q$ otherwise.
In either case the height recovers the pair.

\begin{proposition}\label{p:common-rates}
At any prescribed label $J_\perp\to0$ if and only if
every translate limit admits two independent commuting
local Killing fields tangent to the time slices.
\end{proposition}

\begin{proof}
The intersections of the triples persist under the
limits in Proposition~\ref{p:visible} since equality of
two integral linear forms on an irrational pair is an
identity. The sorted spectra $F_j$ of $(P-jQ,Q)$
all share $Q$. In \eqref{e:ten} with $b\ne0$ put
$G=(P,P-Q)$. If $a=d=0$ only $F_0,F_1,F_2,G$ can
occur, and their triples intersect pairwise. Otherwise
$G$ occurs together with $F_4$ or $F_3$, whose triples
are disjoint from its own.

The first family, including $b=0$, has the two fields.
With $b\ne0$, $a=d=0$ the metric before the last inversion has
spatial part
\[
 e^{-2t}\dd y^2+e^{2(1-u)t}(\dd x+b\dd y)^2+
              e^{2(1-g)t}(\dd z+\gamma\dd y)^2 .
\]
By \eqref{e:twist-invert} the twist is $e+w$ with
$w=2(2-g)\gamma x-2(2-u)b z$. The final connection
can depend on $t,w$ alone. Choose a primitive in $w$
for its spatial curl on the initial slice, then integrate
its time derivative. This supplies the two fields.

In the remaining case the simple spectrum on the past
wing gives an intrinsic ordered orthonormal eigenframe
up to signs. Use its optical derivatives $D_i$ and
bracket $B_{11}$. Set $(j,\beta)=(3,a)$ if $a\ne0$
and $(2,d)$ otherwise, evaluating all diagonal parameters
at the running time. As $t\to-\infty$,
\[
\begin{pmatrix}
 D_2 B_{11}&D_3 B_{11}\\
 D_2D_3^{j-1} B_{11}&D_3^j B_{11}
\end{pmatrix}
=\begin{pmatrix}
 c b+o(b)&O(\beta)\\ o(b)&c'\beta+o(\beta)
\end{pmatrix},\qquad cc'\ne0 .
\]
Indeed the linear terms of highest spatial degree are
\eqref{e:columns}, unchanged by diagonalization since
the rotation contributes a differentiated shear.
The first column vanishes at $b=0$. The second vanishes
at $a=d=\gamma=0$ by the preceding metric, since then
the third axis is tangent to the $(x,y)$ orbits. Taylor
expansion gives the estimates since $\beta$ decays
slowest among the remaining $a,d,\gamma$.
Both scalars $B_{11},D_3^{j-1}B_{11}$ are preserved
by any local flow preserving the slices and time.
Thus values of tangent Killing fields lie on a line.
A field vanishing at the point has zero differential
as well, since the stabilizer of the simple second
fundamental form in the orthogonal group is discrete.
This test on the past wing suffices locally anywhere
on the model. A Killing field extends along any fixed
path by transporting its value and skew derivative
with the curvature equation for its second derivative.
In analytic coordinate balls the radial extension
still satisfies the Killing and tangency equations by
the identity theorem. This proves the equivalence.
\end{proof}

We will use the same two lists for
\eqref{e:polynomial-rows}. For zero twist only $F_0$
occurs. If $U_*=0$ with $\mathcal P\ne0$, the third row
remains a multiple of $\dd x$ throughout the alternating
path in \eqref{e:hankel}. The only possible nonzero
determinants are therefore on this path, through order
$1+\deg\mathcal P$. If $\mathcal P=e+b x+c z$ and
$u<2$, only $F_0,F_1,F_2,G$ occur. Indeed set
$B=b/(4-2g)$, $C=c/(4-2u)$ and call the positive row
$\alpha$. After the first reflection the other rows are
\[
        \mathcal P\dd z-B\alpha/\mathcal P,\qquad
        \mathcal P\dd x+C\alpha/\mathcal P .
\]
Reflecting the first of these makes the other
$-B^2\dd x-BC\dd z$ by \eqref{e:row-reflection}.
Interchanging the choices gives the same conclusion.
Further alternation gives zero by \eqref{e:hankel}.
In both arguments an identically zero twist kills
the whole branch by the dilation in
Corollary~\ref{c:terminal-tree}. One may calculate at
regular intermediate jets and extend by continuity.
\section{Two monotone counts}\label{s:oriented}

Fix the orientation of space. Say that $A$ dominates if
$\pi_A(t)>1-\eta$ at some time, with $\eta>0$ small and
fixed. This definition sees short intervening Kasner
intervals even if no reentry was made there.

\begin{theorem}\label{t:oriented}
There are two nonnegative integers $N_\pm(A)$ at every
dominant spectrum, independent of the choices of reentry.
Both start at zero and are nondecreasing in temporal order,
and
\begin{equation}\label{e:two-counts}
 N_++N_-=B(A),\qquad N_+-N_-=I_A,\qquad
       (-1)^{N_-}=\operatorname{sgn}(D_A/D_O).
\end{equation}
Here $I_A$ is the sum of the signatures of
Lemma~\ref{l:path} along the comparisons from the entry.
Reversing orientation exchanges the counts. They are
locally constant wherever the given spectrum dominates.
For consecutive neighbours exactly one increases, according
to $\operatorname{sgn}(D_A D_{TA})$. All waits dominate.
At a wait $1+B$ is comparable to one plus the number of
preceding exits. Thus the sum stays bounded exactly at
permanent labels.
\end{theorem}

\subsection{Signatures of the models}

We first show for each complete model from $C$ to $E$ that
on a sufficiently early slice
\begin{equation}\label{e:model-signature}
             |I(C,E)|\le B(E)-B(C).
\end{equation}
For either model the signed ratios on the past wing
\[
       e^{(h_C-h_F)S}\frac{D_F(-S)}{D_C(-S)}
\]
converge locally uniformly in the incoming parameters
to polynomials for all the targets of
Proposition~\ref{p:visible}. Indeed their squares have
the stated limits by \eqref{e:separate}. The unscaled
ratios in central units are smooth functions of the
parameters multiplied by $e^{-\lambda S}$ with their
respective positive rates $\lambda$. Taylor expand until
the remainder order times the smallest rate exceeds
$h_C-h_F$. Every growing coefficient vanishes identically
by boundedness of the squares. It remains to fix one
sign per nonzero polynomial.

For one spatial variable put $H=\mathsf H(\beta)$ and
let $m$ maximize $d_j=j(2u-j+1)$ among the nonzero
leading principal minors, including order zero. This
maximum is unique and determines $E$ by
Proposition~\ref{p:visible}. Then
\[
 I(C,E)=\operatorname{sig} H^{(m)},\qquad
 B(E)-B(C)=m-2(m-\lfloor u\rfloor-1)_+ .
\]
Indeed use the unsorted swaps of \eqref{e:hankel}, so
the signed ratios include the product of the edge signs
$\epsilon_i$ in \eqref{e:helicity}. For the determinant
of order $j+1$ set $\beta_j=1$ and all other parameters
to zero. Write $t=e^{-(2-j/u)S}$. In unit central rows
every projective moment of positive index is $O(t)$,
those of index above $j+1$ are $O(t^2)$ and
$f_{j+1}=t+O(t^2)$. In fact \eqref{e:gowdy} gives
the top derivative of $B_{11}$ in this column as
$g^{j+1}\prod_{i=0}^j2(2u-i)=\prod_{i=0}^j(4-2i/u)$.
Rotation and positive order corrections to the rows
have lower spatial degree in the twist. The recurrence
for $f_{j+1}$ divides by this very product. Thus the
leading determinant has the antidiagonal sign
$(-1)^{j(j+1)/2}$, fixing the polynomial as
$\det H^{(j+1)}$. Where all leading minors through $m$
are nonzero their successive ratios now give the same
inertia by \eqref{e:helicity}. Such parameters are dense,
and near the given one the endpoint determinant stays
nonzero for all large $S$ by local uniform convergence.
Continuity proves the signature formula. The velocities
on the path have signs $\operatorname{sgn}(u-i)$,
giving the stated $B$.

For consecutive nonzero leading minors of orders $p<q$
orthogonalize the monic polynomial $P$ of degree $p$
against lower degrees for the pairing
$\langle x^i,x^j\rangle=\beta_{i+j}$. If its first
nonzero pairing thereafter is with $x^{p+k-1}$,
$P,\ldots,x^{k-1}P$ are orthogonal to lower degrees
and have a constant nonzero antidiagonal with zeros
before it. Thus $q=p+k$. For the last block ending at
$m$ the inequality $d_m>d_p$ gives
$m-p>2m-2u-1$, so at least $(m-\lfloor u\rfloor-1)_+$
eigenvalues of each sign occur. This proves
\eqref{e:model-signature}.

There is an optical interpretation in this model. Along
the two null rays $x=-\epsilon e^{-\tau}$, $y,z$ fixed,
parallel transport polarization in the screen dual to
$e^{(P-\tau)/2}(\dd y+Q\,\dd z),e^{-(P+\tau)/2}\dd z$.
The continuously lifted angles from the past obey
\[
       \psi_--\psi_+\longrightarrow \pi I(C,E).
\]
Indeed the skew part of the differentiated coframe
times its inverse gives $\psi_\epsilon'=-(W+\epsilon Y)/2$.
For the suffixes in \eqref{e:gowdy-polynomial} put
$\Theta_n=\tr\arctan\mathsf H(b_{\rm suffix})$,
$\Theta_{-1}=\Theta_0=0$. Cofactors give
$\Theta_n-\Theta_{n-2}=\arctan f_n$ by continuation.
Differentiating with \eqref{e:gowdy} gives
$2(\partial_\tau\Theta_n-\partial\Theta_{n-1})=Y$
and $2(\partial\Theta_n-\partial_\tau\Theta_{n-1})=W$
after step $n$. Thus $\psi_\epsilon=-\epsilon\Theta_N+
\Theta_{N-1}$ on that ray. The end limits agree with
the centre since $\partial\Theta_n\to0$ on bounded
$e^\tau x$ by the transformation and stationary limits.
At the centre $\mathsf H(b)$ is congruent to
$\mathsf H(a)$ by a fixed triangular matrix. To see this,
let $w$ solve $w=x(1+w^2)$ with $w(0)=0$. Then
\[
 [x^{i+2k}]\,w^i(1+w^2)^{-2u}\frac{xw'}{w}
       = [w^{2k}](1+w^2)^{i+2k-2u}
       =(-1)^k(\lambda_{i+2k})_k/k! .
\]
The substitution in this identity follows by residues.
Use $w^i$ times the square root of the common factor as
row $i$ in the monomial basis. In the orthogonal blocks
above, scaling by $\diag(e^{(u-i)\tau})$ conjugates the
lower triangular orthogonalization by a bounded matrix
with bounded inverse. Each block divided by
$e^{(2u-p-q+1)\tau}$ tends to a nonzero multiple of
the reversing matrix. The exponents decrease and are
positive precisely through order $m$. By the min--max
principle $\Theta_N\to\pi I/2$, and the shorter suffix
also has a limit. This proves the angle formula.

For \eqref{e:complex-volume} with $b\ne0$ the five rows
of \eqref{e:double-end}, in order, give
\begin{equation}\label{e:mixed-index}
 \Delta B=(4,3,2,1,0),\qquad
 \Delta I=(0,-\operatorname{sgn}d,0,-\operatorname{sgn}e,0).
\end{equation}
Here the parameters use the diagonal time rates. The
first four ordinary targets have signed limits
\[
       -e,\quad de-\gamma^2,\quad b^2 F(la),\quad
       l^4(1-l)^2a^6b^6
\]
with the fourth used for $u>3/2$. The first sign is
given by \eqref{e:columns}. At a transverse sign
change of a middle determinant the neighbouring ones on
a descending path have opposite signs if nonzero, by
the two by two block of Lemma~\ref{l:path}. Apply this
at $e=d=0,\gamma\ne0$ for the second, at
$a=0,e=d=\gamma=1$ varying $\gamma$ for the third,
and at $d=e=0,\gamma=1,ab\ne0$ varying $e$ for the fourth.
The actual zeros approach these zeros by uniform convergence.
By continuity with invertible endpoints we may thus take
$d=e=0,\gamma=1$ in the first row of the table, and
$e=0,\gamma=1$ in the second. The two-step cancellations
give \eqref{e:mixed-index}, including the final descending
and ascending pair by varying $e$ through zero. Equivalently
$\Delta I=-2\lim\arg(C_1+i C_2)/\pi$, since the phase
is the sum of the two principal arctangents of the twist
to squared length ratios. Their limits follow from
\eqref{e:angles}. This proves \eqref{e:model-signature}
in all cases.

\subsection{Transport to the actual solution}

\begin{proof}[Proof of Theorem~\ref{t:oriented}]
On each comparison edge calculate the signature from
the row jet at the first endpoint, to the finite order
required by the path.
In the quadrilateral argument of Theorem~\ref{t:levels}
the endpoint determinants remain invertible on the short
segments between predictions. Additivity therefore gives
zero around the quadrilateral. For a target with
$\pi_A(t)>1/2$ append the path from the latest mark at
or before $t$. The target is in the fixed range there
and $|D_A|\ge e^{-C d}$ by Proposition~\ref{p:sums}.
The same comparison across a bounded number of levels
proves independence of the marks and local constancy
for fixed time. The interval of dominance is connected
by concavity of $\log\pi_A$. This defines $I_A$.
Taking determinants in \eqref{e:helicity} gives the parity
and sign assertions of \eqref{e:two-counts}.

In any nonconstant limit of Proposition~\ref{p:visible}
the signature between the visible endpoints is eventually
that of the model. In fact repeat \eqref{e:intermediate}
from the mark to the slice $-S$ in \eqref{e:separate}.
The two limiting proportions at the centre are positive.
On each intervening comparison of scale $r\ge cS$ their
determinants in local units are consequently bounded
below by $e^{-Cr}$ for large $S$, and the inverse
costs are $e^{Cr}$. One can replace either evaluation
by the other along a segment preserving invertibility
by choosing precision $e^{-Mr}$ first. At fixed $-S$
pass to the limit and use \eqref{e:model-signature}.

If the asserted monotonicity failed for arbitrarily
small $\eta$ and large $L$, take two ordered dominant
times in one mark interval with endpoint masses tending
to one and $|\Delta I|>\Delta B$. One interval suffices
by insertion of the intervening marks using
\eqref{e:dominance}. At the first fall of the initial
mass to $1/2$ both endpoint distances in current units
go to infinity by concentration and bounded logarithmic
rates of comparable terms. The limit is nonconstant.
Its past end is the initial spectrum since ratios of
all other terms of at least that height to it only
decrease. From the centre go forward by a slowly diverging
amount to get mass tending to one for its future end.
Repeat if necessary. Heights decrease strictly and the
list is finite. Summing \eqref{e:model-signature} now
contradicts the choice of interval. This proves
monotonicity of $(B\pm I)/2$. Finally
$B(A)=n+O(1)$ when $h_{n+1}<h_A\le h_n$ by
\eqref{e:relative-matrix} and the finite tree paths.
The two-sided bounds on the height loss per exit give
the last assertion.
\end{proof}

The same argument transports the integers to a whole
small ball of a late slice. At a mark $a$ of depth $d$,
or at the interior slice in \eqref{e:free-ratio}, use
local coordinates $|w|\le e^{-\zeta d}$ with fixed
$\zeta>0$. Each earlier mark $b$ of the centre still
has $\pi_{A_b}(t_b)=1+O(e^{-c d_b})$ with unchanged
counts at every prescribed label there. In addition,
writing $D^F,D^0$ for the local determinants to $FA,A$
computed at $a$ with zero time there, one has
\begin{equation}\label{e:local-index}
       \frac{D_{FA}}{D_A}e^{(h_A-h_{FA})t_a}
                     =\frac{D^F}{D^0}+O(e^{-M d})
\end{equation}
for any fixed list and prescribed $M$.
Indeed the word estimate \eqref{e:label-cost} from
any earlier chart gives bounded pullback length of the
radial segments, since each good interval contracts and
bounded exceptions per wait cost a fixed factor. Depths
change by $O(d_b|w|)$, and inverse label derivatives
cost $e^{Cd}$. The centre's comparisons therefore hold
along the whole segment with invertible endpoints.
At its prescribed endpoint interleave its own marks.
Successive depths and units are comparable by
\eqref{e:mark-size}, and only boundedly many new marks
intervene per step. The common optical boxes give the
same comparisons as in \eqref{e:overlap}. Additivity
on each inserted interval proves the assertion, and
translating the determinants gives \eqref{e:local-index}.
\section{Reading a count without following the exits}\label{s:counts}

Let $W_i$ be the successive waits, $W_0=O$, with first
mark depths $s_i$, $s_0=L$. Define
\[
 b_i=B(W_i),\quad b=b_\infty=\sup b_i,\quad
 n_\pm=\sup N_\pm,\quad
 d_n=\min_{b_i\ge n}s_i,\quad d_0=L,\quad\min\varnothing=\infty .
\]
Here the subscript on $d_n$ refers to a count. With
$\mathcal V_j$ the list of all accessible pairs of count
$j$, $S_F=S_{F,1}$ and $J$ at least the largest possible
increment at an exit, set
\[
 R_n=\sum_{j=n}^{n+J}\sum_{F\in\mathcal V_j}D_F^2,\qquad
 U_n=\sum_{\mathcal V_n} D_F,\qquad
 G_n=\sum_{\mathcal V_n} S_F^{\otimes2}.
\]
The list sizes are bounded since $B$ and the index of
height differ by a bounded amount. Membership is constant
within $ce^{-Cn}$ in $\Lambda$ by the ordering margins of
\eqref{e:remainders}. All fields below admit uniform
$C^r$ bounds in the original labels for any fixed $r$.

\begin{theorem}\label{t:counts}
Uniformly for $n\ge1$ and every prescribed label,
\begin{equation}\label{e:counts}
 e^{-C d_n}\le R_n\le e^{-c d_n},\qquad
       |D_F|+|S_F|\le e^{-c d_n}\quad(F\in\mathcal V_n).
\end{equation}
For any fixed $r,K$ and sufficiently large fixed $l$,
$|j^r(R_{n+l},U_{n+l},G_{n+l})|\le R_n^K$.
At $b=n$, $G_n$ has rank one with image the actual final
positive row line. On that level $S_F=0$ exactly for
$D_F=0$, and all nonzero determinants have sign
$(-1)^{n_-}\operatorname{sgn}D_O$. Thus
$\sqrt{R_n}\le |U_n|\le C\sqrt{R_n}$ there. At all labels
and for $F,H\in\mathcal V_n$ one has for some $\delta>0$
\begin{equation}\label{e:next-count}
       (-D_F D_H)_++|S_F\times S_H|\le C R_{n+1}^{\delta}.
\end{equation}
In particular opposite signs of two determinants of
modulus at least $t$ force a further count by depth
$C(1+\log^+(1/t))$.
\end{theorem}

\subsection{The matrix of a wait}

Compute on the translated rows of $W_i$ in
Section~\ref{s:levels}. For every fixed $k$,
\begin{equation}\label{e:small-path}
    \|H_{W_i,T^k W_i}\|\le e^{-c_k s_{i+1}}
\end{equation}
with right side zero on a permanent wait. To see why
spatially varying row lengths cause no loss, multiply
the initial rows by positive functions. At each step
invert the multiplier $a_j$ on the active row and multiply
the others by $a_j^2$, by \eqref{e:row-reflection}.
Write $A=\diag(a_j)$, using pre-reflection multipliers.
With primes for the new problem
$\mathcal L_0'=A^{-1}\mathcal L_0 A$ and $G=R'^{-1}A^{-1}R$
satisfies
\[
 H=G^tH'G,\quad M=M'G,\quad G_{ii}=a_i^{-1},\qquad
 (z_i-z_j)G_{ij}=-\sum_{r>i}X'_{ir}\cdot\nabla G_{rj}
                       \quad(i<j).
\]
The recurrence follows by applying $\mathcal L'G=G\mathcal L$
to constants. It remains regular through intermediate zeros.

Use the interior slice before exit in \eqref{e:free-ratio}
or arbitrarily late marks on a permanent wait. Its time
$t$ in current units is comparable to its depth $s$, with
$s\asymp s_{i+1}$ in the finite case. The multipliers to
this slice are $e^{t\nu_j}$, so each successive active
multiplier on the descending path is $e^{t p_j}$ with
$p_j\ge c_k$ in these units. The new problem has bounded
jets and inverse by the common comparison, with arbitrary
exponential precision before the fixed conversions. In
particular the required derivatives of $e^{-t p_j}$ are
exponentially small. The matrix $H$ is unchanged by the
unit conversion $t'=at,\theta'=b\theta$ after pullback
of Jacobian $ab^2$, since the twist and velocity both
scale by $1/a$. The triangular recurrence gives
\eqref{e:small-path}. Moreover all targets at bounded
relative distance can be computed from $W_i$ with error
$e^{-M s_{i+1}}$ for prescribed $M$, by reading them
together at the next first mark with $|D_{W_i}|\ge e^{-Cs_i}$.
Take limits in the permanent case.

\begin{proof}[Proof of Theorem~\ref{t:counts}]
On the simple path from $W_i$ to $F$ take $a$ descending
and $c$ ascending edges, $a\ge c$. Write its matrix and
columns as
\[
 P=\begin{pmatrix}A&E\\E^t&V\end{pmatrix},\qquad M=(M_a,M_c).
\]
In bounded path length all costs are at most $e^{Cs_i}$.
The block $A$ is small by \eqref{e:small-path}. Up to
errors $O(\exp(Cs_i-c' s_{i+1}))$, if $a>c$ both $D_F,S_F$
vanish, and if $a=c$ then
\begin{equation}\label{e:equal-index}
 D_F=D_{W_i}(\det E)^2,\qquad \theta_{W_i,1}\times S_F=0 .
\end{equation}
Indeed set $A=0$ in $(-1)^c D_{W_i}\det P$. For $c>0$
reversal gives $S_F=\pm D_{W_i} M\operatorname{adj}(P)e_{a+c}$
using the last unit column. At $A=0$ this cofactor column
vanishes for $a>c$, and for $a=c>0$ its only possible
nonzero block is the first, equal up to sign to
$(\det E)\operatorname{adj}(E)^t e_c$. Its image lies
along the first row by the cross product identity after
Lemma~\ref{l:path}. For $a>c=0$ append one descending
step with new column $m$ and off-diagonal block $v$.
Then $S_F=\pm D_{W_i}((\det A)m-M_a\operatorname{adj}(A)v)$
by triangular factorization, and $v$ is small too.

At the first wait attaining $n$ or more the determinant
lower bound proves the lower estimate. For the upper
estimate start at $d^*_{(n-k)_+}$ with $k$ large and
fixed so the count is still below $n$. Before this
arrival, \eqref{e:cut-weight} at the preceding midpoint
gives $|D_F|+|S_F|\le e^{-c d^*_{(n-k)_+}}$ for the level
$n$, since the frequency is small in earlier units.
At index zero use the initial small derivatives. Indeed
both entries of the ordered pair are nonincreasing under
the allowed operations and at least one decreases. Thus
$P_F^2+Q_F^2$ is smaller than any initial row frequency,
so the positive row also requires positive spatial degree.
Only boundedly many waits remain before the count is
attained or permanence occurs, by the height ratios.
If successive depths have bounded ratio this suffices.
Otherwise take the last ratio $s_{i+1}/s_i$ above a
sufficiently large constant, counting permanence as infinite.
Then $s_{i+1}\ge c d_n$ and $a>c$ for every target at
level $n$. The preceding block estimate proves
\eqref{e:counts}. Apply it also to the next $J$ levels.
The jet assertion follows by the same degree cutoff at
$d^*_{n+k}\ge d_n$, taking the target sufficiently far
below and the precision sufficiently high.

At the last count apply \eqref{e:equal-index} exactly
with the permanent rows. The cofactor column vanishes
also when $\det E=0$, and the permanent spectrum itself
gives a nonzero term. This proves the sign and line
statements by \eqref{e:two-counts}. For \eqref{e:next-count},
bounded $d_{n+1}/d_n$ suffices by \eqref{e:counts}.
Otherwise use the last large depth ratio at count $n$.
The two determinants are a common number times squares
up to exponentially small error in $d_{n+1}$, and both
rows are parallel up to such an error since the reference
row has norm at least $e^{-Cs_i}$. This gives the result.
\end{proof}

\subsection{Arrival depths from eigenvalues}

Start again at any wait $W$, resetting both counts there
to zero and keeping the actual depths. Given $l\ge1$
choose $k>l$ sufficiently large and use
$H=H_{W,T^kW}$ from the translated jet of $W$. In
decreasing order of singular value,
\begin{equation}\label{e:depth-eigenvalues}
          e^{-C d_j}\le\sigma_j(H)\le e^{-c d_j},\qquad 1\le j\le l .
\end{equation}
If fewer than $l$ further counts occur, the rank equals
their total, the two inertia indices equal the two count
increments, and $M\ker H$ is the final positive row line.
One may also use eigenvalues of either sign in decreasing
modulus and the arrival depths for that sign, up to the
first attainment of total $l$, or throughout if it is
never attained.

Indeed stop at that attainment or permanence. The number
of waits and their relative paths are bounded, so
$V=T^kW$ can be taken strictly downstream of all their
merging points. On the jet at $W$ recompute $W_i$ to
precision $e^{-M s_i}$ by simultaneous comparison there.
For $P_i=H_{W,W_i}$, $K_i=H_{W_i,V}$ and $c_i$ ascending
edges in the first path, \eqref{e:change-start} gives
\[
 H\oplus J_{c_i}\sim P_i\oplus K_i,\qquad
 \operatorname{ind}_\pm P_i=N_\pm(W_i)+c_i .
\]
Both changes of basis and $P_i^{\pm1}$ cost $e^{Cs_i}$.
The bound $\|K_i\|\le e^{-c s_{i+1}}$ holds by redoing
the comparison at the next first mark before applying
\eqref{e:small-path}. When $d_j=s_i$ the large subspace
of $P_i$ gives the lower estimate after subtracting the
$2c_i$ auxiliary dimensions. Before attainment use the
last large ratio as above and the small block $K_a$ to
give the upper bound $e^{Cs_a-c s_{a+1}}$. If no ratio
is large use \eqref{e:small-path} at $W$. Min--max on
each sign gives the signed assertion. At permanence
$K_i=0$, so the kernel image statement follows from
\eqref{e:change-start} and the common line of the columns
when the descending matrix vanishes.
\section{Choosing ordinary tails on disks and lines}\label{s:selection}

For any accessible $F$ let $T^{c(F)} F=A_{\pi(F)}$ be the
first meeting of its descending path with the original one.
We have $\pi(F)=B(F)+c(F)$ and $c(F)\le A+3$ for digit
bound $A$. In the first row of \eqref{e:remainders}
write $q=X_i$, $X_{i-1}=a q+R$, $0<R<q$.
By \eqref{e:remainders} an accessible larger number is
at most $(a+2)q+R$ and is congruent to $R$ or $-R$ modulo
$q$. The first case costs at most two extra subtractions,
the other reaches $(q,q-R)$ and then the ordered pair of
$R,q-R$ in at most $a+3$ steps altogether.
In the second row put $q=kX_i+X_{i+1}$, $R=X_i$.
The original path contains $(q,R)$. The same congruence
and the bound $2q+R$ now give a meeting within three
steps, at $(q,R)$ or its successor.

\begin{lemma}\label{l:prefix}
There is a fixed $m$ such that
\begin{equation}\label{e:prefix-jet}
 |D_F|\ge t>0\quad\Longrightarrow\quad
 \min_{0\le j\le\pi(F)}|j^m D_j|\ge e^{-Cs},\qquad
                 s=L+\log^+(1/t).
\end{equation}
In particular off countably many $C^r$ surfaces the entire
prefix is nonzero whenever $D_F\ne0$.
\end{lemma}

\begin{proof}
Stop at the earlier of the first mark of depth at least $s$
and first arrival below $\delta h_{\pi(F)}$, with $\delta$
small. Depth is at most $Cs$. In the height case the
current pair has count greater than $\pi(F)$. Hence the
successive paths of the actual exits together contain
the required prefix. In the depth case the height is
comparable to $h_{\pi(F)}$, since a much higher current
height would delete the target to error less than $t$
by \eqref{e:cut-weight}. Append the bounded path from the
current pair to $F$. Its endpoint determinants have the
same exponential lower bounds as on an actual step.
Now apply the intermediate determinant argument of
Theorem~\ref{t:levels} separately to the short path
containing each vertex, using uniform upper jet bounds
to pass from squares to determinants. The first nonzero
derivative gives the exceptional surfaces.
\end{proof}

Say that a compact set $X$ is diffuse in its coordinates
if each sufficiently small ball of radius $r$ centred on it
contains a point of the set at distance at least $\rho r$
from any given affine hyperplane, for some fixed $\rho>0$.
Use $B_X$ for relative balls. We use either three label
coordinates, or coordinates $(u,z,x)$ of Theorem~\ref{t:disk}
with $u$ fixed, or with both $u,z$ fixed.

\begin{theorem}\label{t:select}
Let $\epsilon>0$. The following conclusions hold in
$\Lambda$ and also on each specified disk except for angles
of dimension at most $\epsilon$, and within each retained
disk on each line except for offsets of dimension at most
$\epsilon$. One may prescribe countably many directions.
The exceptional sets may depend on the data.

For each nonempty diffuse compact subset $X$ and every
large $s$, every $B_X$ of radius $e^{-a s}$ contains
labels with the following simultaneous properties:
\begin{enumerate}
\item Whenever $D_F\ne0$, putting $v=s+\log^+(1/|D_F|)$,
\begin{equation}\label{e:prefix-value}
       d_{\pi(F)}\le Cv,\qquad
                  \min_{j\le\pi(F)} |D_j|\ge e^{-Cv}.
\end{equation}
\item A mark at depth in $[s,Cs]$ has pair $A_j$ with
$j\ge\max\{\pi(F):|D_F|\ge e^{-s}\}$. Thereafter every
finite exit is ordinary up to possible permanence.
\end{enumerate}
Their dimension in the ball is at least $d$ if every small
$R$ ball of $X$ has $c(R/r)^d$ points separated by $r$
for $0<r<R$. The labels satisfying the two properties
for some $s$, together with the complement of the prescribed
set, are hyperplane absolute winning in the respective
coordinates. On a retained line the two properties at $s$
hold off intervals with sum of $\epsilon$ powers of lengths
at most $Ce^{-cs}$.
\end{theorem}

\begin{proof}
Use the fields $D_j$ and the squared fields in
\eqref{e:relative-jet} for $j\le C_0\log(2+t)$ at each
$t\ge s$. Require \eqref{e:relative-jet} with $s$ there
replaced by $t$, including all orders up to a fixed $m_0$
covering both that test and \eqref{e:prefix-jet}. At $t=v$
the relevant prefix is included by global jet decay.
Choosing $K$ large proves \eqref{e:prefix-value} by
\eqref{e:prefix-jet} and \eqref{e:counts}. Since
$|D_{W_i}|\ge e^{-Cs_i}$, every wait off the original
path has $s_{i+1}\le C(s+s_i)$ by $\pi(W_i)>b_i$.
All finite departures of depth at least $C_1s$ are ordinary
by \eqref{e:ordinary-condition}. Take the first mark past
a sufficiently large multiple of $s$ and proceed at most
$A+3$ further steps to the original path. These inequalities
prove the assertions about the record.

\smallskip
\noindent\textit{Restriction to a section.}
Here is the estimate that keeps control of normal
derivatives on an entire section. On a box of dimension
$k$ in coordinates $(y,x)$ with scalar $y$, take
$R=e^{-\alpha l}$, $r=e^{-\beta l}$, $\beta>\alpha>0$.
If $\|f\|_{C^M}\le1$ and $(M-m)\sigma>K_1+\beta+1$,
then except for $Ce^{k\sigma l}$ intervals of $y$ of
length $Cr/R$ one has everywhere on the section
\begin{equation}\label{e:section}
 \max_{i+|I|\le m}r^iR^{|I|}|\partial_y^i\partial_x^I f|
   \le\max\left\{e^{-K_1l},\max_{|I|\le m}
                  R^{|I|}|\partial_x^I f|\right\}.
\end{equation}
Indeed at a violating maximum remove one normal derivative
to obtain $g$ with $|g_y|>e^{-K_1l}$, $|g|\le r|g_y|$
and $|g_{x_j}|\le(r/R)|g_y|$. In each box of side
$e^{-\sigma l}$ replace $g$ by its Taylor polynomial $P$
of degree $M-m$ with $C^1$ error $O(e^{-(M-m)\sigma l})$.
Use the three weak inequalities with bounds relaxed by a
factor two and $|P|\le2$. In each nonempty closed fibre
choose the lexicographically least $x(y)$. The projection
splits into boundedly many points and intervals with
$x_j(y)$ and $p(y)=P(y,x(y))$ differentiable and monotone
or constant. Indeed this is a fixed semialgebraic family
with coefficients, boxes and thresholds as parameters.
Use definable choice, uniform finiteness and one-variable
piecewise smoothness \cite[Theorems 2.1, 3.12 and
Chapter 6]{Coste}. On each interval
\[
 1\le 2(r/R)\sum |x_j'|+2\min(e^{K_1 l},r/|p|)|p'|.
\]
Integrating gives $C(r/R)e^{-\sigma l}+C(1+l)r\le Cr/R$.
This proves \eqref{e:section}. It also preserves orders
of vanishing through any fixed $m$ for countably many
functions off a parameter set of arbitrarily small
dimension. Indeed if the first nonzero derivative uses a
normal variable, and all tangential ones through that
order vanish, remove one normal derivative from a nonzero
component with the fewest normal factors. Then
$g=\nabla_xg=0$, $g_y\ne0$ and the same covering applies
for all sufficiently large $l$.

Choose $4a<\delta'/2$, $K_1>2K+2$, $m\ge m_0$ with
$am>K_1+1$, then $\sigma<a\epsilon/10$ and $M$ large.
For integer $l$ use the lists through $2l$ and apply
\eqref{e:section} with $(\beta,\alpha)=(4a,2a),(2a,a)$
successively, first to the angle and then to the offset.
The limsup exceptional dimensions are at most $\epsilon$
since the lists have logarithmic size. Thus throughout
each retained section $S$ for large $l$,
\[
 \max_{i\le m_0}e^{-4ali}|\partial^i f|
 \le C\left(\max_{i\le m}e^{-ali}|\partial_S^i f|+e^{-K_1l}\right).
\]
In three dimensions this inequality is immediate.

\smallskip
\noindent\textit{Selection on all scales.}
On a ball of radius $R=e^{-al}$ use the degree $m$ Taylor
polynomial of each restriction, rescaled to the unit ball.
A polynomial of coefficient norm one is bounded below
in modulus by $c>0$ on a relative subball of fixed radius.
Otherwise take a compact limit of the polynomials and
rescaled sets in the half ball. The nonzero limit would
vanish on a diffuse set. At a point of least order there
a derivative vanishing on the set has nonzero gradient,
contradicting diffuseness on small balls. On rescaling
any subball of radius $h$ the coefficient norm decreases
by at most a factor $C h^{-m}$ by the inverse change.
Thus handling all $O(\log(2+l))$ polynomials successively
costs only a power of $2+l$ in lower bound and radius.

The same choice works in the hyperplane absolute game.
After each closed ball one deletes the closed neighbourhood
of a hyperplane of width parameter $\beta$ times the
radius, $0<\beta<1/3$, and the next ball in the remainder
must have radius at least $\beta$ times the old one.
Failure to shrink counts as a win for the deleting player.
For the polynomial assertion induct on degree. Unless the
constant term dominates, some partial derivative has norm
bounded below. First secure that derivative by induction,
then at the first sufficiently small fixed scale delete
the band around the zero plane of the linearization at
the centre. Its linear lower bound dominates the quadratic
error. The radius lost is bounded by a fixed factor.

On the resulting subball of radius at least $R(2+l)^{-C}$
the scaled derivatives through $m$ are bounded by
$(2+l)^C(|f|+e^{-K_1l})$ since the Taylor error is
$O(R^{m+1})$. This gives the ambient test for $l\le t\le2l$.
Iterate with $l$ increasing by $\lceil\sqrt l\rceil$,
starting at $\lfloor s\rfloor$, allowing fixed radius
factors. Each round finishes before the next scale.
For the dimension bound take separated children at each
next radius $R'$ in the good ball. At least
$c(R/R')^d(2+l)^{-C}$ are available. Dividing mass equally
loses $O(\sum\log(2+l))=o(l_{\rm last})$ in the accumulated
logarithm. Consecutive log radii have ratio tending to one,
so the mass bound gives dimension at least $d$.

Finally on a retained line Taylor expand on intervals of
length $e^{-\tau l}$, $\tau<a\epsilon/4$, to degree
greater than $m+K_1/\tau+1$. Remove $e^{-al/2}$
neighbourhoods of the real parts of all complex roots
of each nonzero polynomial. Factorization gives
$e^{-alj}|P^{(j)}|\le C e^{-alj/2}|P|$ elsewhere.
The $C^m$ remainder is $O(e^{-K_1l})$. Summing over
$l\ge\lfloor s\rfloor$ proves the interval estimate.
\end{proof}

\begin{corollary}\label{c:maximal}
On any relatively open part $V$ of these diffuse sets,
including the full prescribed domain locally,
\[
 \sup_V b=\sup_{y\in V,\ D_F(y)\ne0}\pi(F)
                    =\sup_{y\in V,\ D_j(y)\ne0}j .
\]
If $b\le n$ there, $R_n=D_n^2,\ U_n=D_n$ and
$G_n=S_{A_n}^{\otimes2}$. Precisely the points with
$D_n\ne0$ attain $n$ and they end at $A_n$. The two
counts are locally constant there, and one can find
an open subpatch with the whole prefix nonzero.
\end{corollary}

\begin{proof}
Apply \eqref{e:prefix-value} in an arbitrarily small ball
preserving a nonzero determinant. The other inequalities
use $R_j\ge D_j^2$ and the nonzero determinant at every
actual wait. Every side vertex at level $n$ has
$\pi(F)>n$, hence its two fields vanish there by
Theorem~\ref{t:counts}. The counts are lower semicontinuous
by \eqref{e:local-index} and have constant sum near a
maximum. The last assertion follows by the same selection.
\end{proof}

\subsection{Moving in the normal direction}

We will also need a linear version of section selection.
On a fixed box of dimension $k$ allow $e^{o(n)}$ functions
$G_i$ with $C^M$ bounds $e^{o(n)}$. For any fixed
$K',\zeta,\epsilon>0$ take $M$ sufficiently large.
For each coordinate $y$ there is a field $W$ satisfying
\begin{equation}\label{e:log-lift}
 \dd y(W)=1,\qquad |W|+
       \max_i\frac{|\dd G_i(W)|}{|G_i|+e^{-K'n}}\le e^{\zeta n}
\end{equation}
throughout the sections except over $e^{\sigma' n}$
intervals of length $e^{-\zeta n/2}$. Here $\sigma'>0$
can be arbitrarily small. This includes an $e^{-2\zeta n}$
neighbourhood of each retained section, and the limsup
of the exceptions has dimension at most $\epsilon$.

Indeed for each subfamily of at most $k$ functions,
failure at bound $e^{3\zeta n/4}$ implies for all $v$
\[
 |\dd y(v)|\le e^{-3\zeta n/4}
 \left(|v|+\sum_i|\dd G_i(v)|/(|G_i|+e^{-K'n})\right).
\]
On boxes of side $e^{-\sigma n}$ replace these functions
by Taylor polynomials with $C^1$ error $o(e^{-K'n})$,
enlarging the right side by a factor three.
Select along the projection as for \eqref{e:section}.
The coordinates and polynomial values are monotone
on boundedly many pieces, giving total variation
$O(1+n)$ for each truncated logarithm. Thus each
projected interval has length $O((1+n)e^{-3\zeta n/4})$.
Thicken these intervals, taking $k\sigma<\sigma'$
and $2\sigma'<\epsilon\zeta$. At each remaining point
select a maximal absolute determinant among the coordinate
rows and normalized rows. All others are combinations
with coefficients of modulus at most one. The vector
for this subfamily therefore suffices. Minimizing the sum
of squared terms with denominators $G_i^2+e^{-2K'n}$
and the squared length under $\dd y(W)=1$ gives a
$C^{M-1}$ choice at the asserted bound.

Here is the resulting estimate for two independent
large derivatives. In dimension at most three take
a fixed number of rows in each of $e^{o(n)}$ matrices
\[
            L=\left(\frac{\dd G_i}{|G_i|+e^{-Jn}}\right)_i
\]
with the same smooth bounds. For small $\omega>0$ take
$M$ large and retain the sections $\Pi$ as above,
of dimension $m$, allowing the full box. For
$e^{\omega n}\le T\le e^{(J+1)n}$ the projection to
$\Pi$ of $\sigma_k(L)\ge T$ within $C/T$ of $\Pi$
requires at most
\begin{equation}\label{e:rank-cover}
                    e^{\omega n}T^{m-k}
                \quad\text{balls of radius }1/T,\qquad k=1,2 ,
\end{equation}
and is empty if $k>m$. Here $\sigma_k$ is the $k$th
largest singular value.

Apply \eqref{e:log-lift} with $\zeta<\omega/1000$
to the entries $G_i$, their first derivatives and
the unscaled two-row minors with $K'=5(J+1)$.
Flow to the fixed angle and then to the fixed line
coordinate when needed. The displacement is at most
$Ce^{2\zeta n}/T$. The entries and two-row minors
of $L$ change by relative $o(1)$ plus additive $o(1)$
by integration. Hence $\sigma_k\gtrsim T$ there, using
the first two exterior powers. Subtracting the two
lifts of fixed coordinates gives
$\sigma_k(L|_{T\Pi})\gtrsim e^{-2\zeta n}T$ by min--max,
or a contradiction for $k>m$.

In boxes of side $e^{-\zeta n}$ replace the $G_i$
by Taylor polynomials $P_i$ with $C^1$ error
$o(e^{-K'n})$. Choose a largest $k$-minor of the
normalized polynomial matrix with input coordinates
$v$ and remaining coordinates $w$. Cramer's rule gives
\[
 |\dd v|\le C|\dd w|+Ce^{2\zeta n}T^{-1}
                           \sum_i|\dd P_i|/(|P_i|+e^{-Jn})
\]
since the minor controls the product of the first $k$
singular values. Restrict $w$ to a cell of side
$h=e^{4\zeta n}/T$ and project on each $v_j$ in turn.
The same monotone selection covers each projection by
boundedly many intervals of length $Ch$. This costs
$O((1+e^{-\zeta n}/h)^{m-k})$ balls per box.
Refining to $1/T$ proves \eqref{e:rank-cover}.
\section{The cost in depth of passing an era}\label{s:allgrowth}

Even when a history skips ordinary spectra, the decrease
of velocity still controls the depth of the next passage.
For each $0<\tau<1$, a sufficiently high fixed finite
order gives, at every prescribed label,
\begin{equation}\label{e:depth-growth}
 d_n^*\ge c_\tau d_a^*(p_a/p_n)^{1-\tau},\qquad
 d_n\ge c_\tau d_a(p_a/p_n)^{1-\tau}\qquad(0\le a\le n).
\end{equation}
In particular the depth of arrival at the beginning of
era $j+1$ is at least $c_\tau L q_j^{2(1-\tau)}$, where
$q_j$ is the continued fraction denominator of the first
$j$ digits. Indeed the two remainders are comparable
there and of order $1/q_j$ in entry pair units.

To see both bounds at once, let $s_i$ be the first
mark depth of the $i$th actual wait $W_i$, starting at
$i=0$. By \eqref{e:mark-size}, $s_i\asymp H_{i-1}$
for $i>0$. Its height $h(W_i)$ is comparable to the
positive velocity of either of these two waits in the
original units. Thus \eqref{e:wait-power} gives
\[
       s_j\ge c_\tau s_i
            \big(h(W_i)/h(W_j)\big)^{1-\tau},\qquad j\ge i ,
\]
including the first mark of a permanent wait. For $i=0$
use $s_0=L$ and $H_0\ge cL$ when the first exit occurs.
At either arrival $s_i=d_n^*$ or $s_i=d_n$ we have
$h(W_i)\asymp h_n\asymp p_n$. For the first this uses
the lower bound on a single height ratio. For the
second, the count overshoots $n$ by a bounded amount
and differs by a bounded amount from the ordinary
index of that height, as in Section~\ref{s:counts}.
This proves \eqref{e:depth-growth}, with absent arrivals
assigned infinite depth.

For any fixed $r$ and sufficiently large fixed $l$ one
also has for each signed field or term in $P_n$,
including fixed relative targets,
\[
 |j^r F_n|\le \exp[-c_{r,\tau} d_a^*(p_a/p_n)^{1-\tau}],
                  \qquad n\ge a+l .
\]
Indeed delete its relative weight at the midpoint before
arrival at $h_{n-l+1}$ as in \eqref{e:cut-weight}, taking
arbitrarily late marks if this arrival never occurs.
\contentspart{Repeated spatial transitions}
\section{What a spatial return forces}\label{s:forced}

At a late stage a label may have passed through several
spatial transitions. To restart the choice of ordinary
exits one needs to retain only a lower bound for an
ordinary determinant, even when that spectrum was skipped.

\begin{proposition}\label{p:branch}
Take $X$ as in Theorem~\ref{t:select}. Given $\eta,\epsilon>0$,
for all large $s_0$ each $X$ ball of radius $e^{-as_0}$
with suitably small fixed $a$ contains one of the following:
\begin{enumerate}
\item A nonempty perfect set of labels with infinite
ordinary tails, of packing dimension at least
$(1-\epsilon)d$ under the separation hypothesis there.
\item A closed relative ball $V$ with final pair $A_n$ and
count $n$. Put $D_*=\max(s_0,\inf_V d_n)$,
\[
 \operatorname{rad} V\ge e^{-\eta D_*},\qquad
 \sup_V d_n\le CD_*,\qquad
 \inf_V\min_{i\le n}|D_i|\ge e^{-CD_*}.
\]
\end{enumerate}
All finite departures of depth at least $s_0$ on the
selected set are ordinary. If $b$ is unbounded in every
relatively open part, the infinite ordinary labels have
packing dimension at least $d$ in every such part.
\end{proposition}

\begin{proof}
In a ball $U$ of radius $R_s=e^{-as}$ put
$J(U,s)=\max\pi(W)$ over waits first marked by $C_0s$
somewhere in $U$. Choose $C_0$ to include the wait just
after any departure of depth in $[s,2s]$. Before that
departure there is a mark of depth at least $c_0s$.
We have $J\le C\log(2+s)$. At a maximizing point,
\eqref{e:prefix-jet} gives a lower bound $e^{-C_1s}$
for the fixed jets of the prefix. The selection in
Theorem~\ref{t:select} on this one scale gives a subball
of radius $R_s(2+s)^{-C}$ on which
\[
             \min_{i\le J}|D_i|\ge e^{-C_2s}
\]
and every departure in $[s,2s]$ is ordinary. Indeed the
scaled polynomial norms are at least
$c e^{-(C_1+4am)s}$ even on sections by \eqref{e:section}.
Take $4am<1$, $C_2=C_1+3$ and apply the relative derivative
test over the fixed larger range of depths needed before
departure. All three constants precede the final choice
of $a$.

Retain the largest $j$ found so far and the scale $v$
at its last increase, initially $0,s_0$. The retained
prefix lower bound is $e^{-C_2v}$. Every mark of depth
at least $C_3 v$ must have spectrum $A_j$ or height
less than $(1-\delta_0)h_j$ for a fixed small $\delta_0$.
Indeed otherwise the ratio of the retained term to the
current one contradicts \eqref{e:dominance}, using
$h_W t\le Cd(t)$ and the bounded upper determinant.
The next departure then leads to a wait with $\pi(W')>j$.

Increase $s$ by $\lceil\sqrt s\rceil$ each round.
If $J>j$ update $j,v$ and take the selected subball.
Also use selection whenever $s<Bv$ with $B>\max(4,2/\epsilon)$
and $c_0 B>C_3$. In either case take separated children
at the next radius $R'$ as in Theorem~\ref{t:select},
at least two, and at least
$c(R_s/R')^d(2+s)^{-C}$ under the separation bound.
If $s\ge Bv$ and $J\le j$, no departure in $[s,2s]$
is possible by the preceding paragraph. On first entering
this case put two separated balls of radius $\kappa R_s$
in the inner half, using diffuseness. If either ends
throughout at $A_j$, stop there. Otherwise choose in
each a centre not ending at $A_j$, then keep that centre
until $j$ increases. This must happen by the same retained
term estimate. At a stop, $s\le2(B+1)v$ and $D_*\ge c v$
since at the scale just before the last increase no wait
of count $j$ had yet been included. The converse bound
on $d_j$ follows from \eqref{e:counts}. Take $a$ small
after $B$ to obtain the radius. No later departure is
possible there by the bound at $C_3 v$.

Without a stop every branch increases $j$ infinitely
often and branches repeatedly. The intervals cover all
depths from $s_0$ onwards. In each node take arbitrarily
late increases at scale $v$. From the next child to
$s=Bv+O_B(\sqrt v)$ the logarithm of the separation
number is at least $da(s-v)-o(v)$, since all intervening
rounds permit the full choice of children. The upper
box dimension in every node is at least $(1-1/B)d$.
In a countable cover of the compact limit, the relative
closures have the same upper box bounds as the covering
sets and one contains a whole node by Baire's theorem.
This gives the packing bound. When stopping is excluded
one can increase $B$ arbitrarily with all selection
parameters fixed.
\end{proof}

\subsection{Endpoints on lines of fixed angle}

On a retained line take an open interval $I$ and fix a
positive integer $J$. Use the ambient jet and set
\[
          k(x)=\sup\big(\{0\}\cup\{i\ge1:j^J R_i(x)\ne0\}\big).
\]
This is lower semicontinuous, $b\le k\le b+C_J$ by
Theorem~\ref{t:counts}, and $b=k$ off a countable set.
Indeed preserve the orders of the $R_i,D_i$ by
\eqref{e:section} up to a sufficiently large fixed order.
A point with $b<i$ but $j^J R_i\ne0$ is isolated in
$\{b<i\}$. On a constant interval $k=N<\infty$, $R_N=D_N^2$
by Corollary~\ref{c:maximal} for $N>0$. Away from locally
finitely many points the final pair is $A_N$ with the
whole prefix nonzero. In fact near any $o$ of that
interval $|D_N(x)|\ge c_o|x-o|^{J/2}$ off $o$. By
\eqref{e:prefix-jet} all earlier orders are bounded by
$m+\lceil CJ\rceil$, so choose the preserved order above
this number. On compact subintervals the length where
$d_N>s$ decays exponentially by \eqref{e:counts}.

Assume there is no infinite ordinary tail in $I$. Either
$k$ is a finite constant, or some open interval of constant
$k=N$ has an endpoint $o$ in $I$ with $m=k(o)<N$, or
the points of locally unbounded count form a nonempty
relatively closed nowhere dense perfect set $Y$. In the
second case
\begin{equation}\label{e:flat-end}
\begin{aligned}
 j^J R_i(o)&=0\quad(i>m),\qquad
 j^{\lfloor J/2\rfloor}D_F(o)=0\quad(B(F)>m),\\
 \liminf_{y\to o}\frac{d_{m+1}(y)}{\log(1/|y-o|)}
      &\ge c(J+1),\qquad
 \limsup_{x\to o}\frac{d_m(x)}{\log(1/|x-o|)}\le CJ .
\end{aligned}
\end{equation}
The first limit is ambient in $\Lambda$, the second
along the line. Indeed leading real squares cannot
cancel. Apply \eqref{e:counts} to the Taylor upper
bound for $R_{m+1}$ and the lower bound for $R_m$,
using $d_0=L$ for $m=0$.

For the classification, absent such an endpoint $k$
is constant on every locally bounded interval. Otherwise
on the relatively closed set left by deleting the locally
constant points take a relative patch of maximum $m$
in a bounded neighbourhood. Shrink so $k\ge m$ nearby.
A higher complementary interval must have an endpoint
at this lower value. Now $Y$ has empty interior by
Proposition~\ref{p:branch}, and each complementary
interval keeps its value at its interior endpoints.
This rules out isolated points of $Y$. On each relative
patch of $Y$ the count is unbounded, since otherwise
the adjacent intervals would be bounded as well.
Consequently a dense $G_\delta$ in $Y$ has infinitely
many real exits, with curvature excursions, and dimension
at most $\epsilon$ by Theorem~\ref{t:select}. No relative
patch of $Y$ has positive uniform lower separation
exponent. Such an exponent gives diffuseness on a line,
and one could truncate at points outside $Y$ and apply
Proposition~\ref{p:branch}.

\subsection{A difference of terminal levels}

\begin{theorem}\label{t:forced}
For every datum one of the following conclusions holds
in the charts of Theorem~\ref{t:disk}.
\begin{enumerate}
\item In some nonempty relatively open set, the labels
with infinite ordinary tails have packing dimension
$2+d_A$ in every nonempty relatively open subset.
\item In a single chart there is a cylinder $C$ and two
open disks $V_-,V_+$ with
\[
             b|_{C\times V_-}=l<h=b|_{C\times V_+}.
\]
All these labels end at the corresponding ordinary pair
$A_l,A_h$ with the whole respective prefix nonzero.
\end{enumerate}
In the absence of infinite ordinary tails, either labels
with infinitely many exits or endpoints satisfying
\eqref{e:flat-end} have Hausdorff dimension at least
$1+d_A$. If every label ends, one pair of integers $m,N$
suffices for the latter bound.
\end{theorem}

\begin{proof}
On overlaps the remaining count agrees for the same
entry pair and drops by one when the origin advances
by $T$. For finite counts this follows by reading the
common final pair in \eqref{e:tree}, and for infinite
counts by the intrinsic curvature criterion. Every
cylinder is Ahlfors regular of dimension $d_A$ by the
continued fraction construction of Section~\ref{s:congruence}.
Thus its product with an interior disk is diffuse and
has separation exponent $2+d_A$.

Take the union in each chart of the open sets of finite
constant count with the indicated nonzero prefix. If
it fails to be dense, Corollary~\ref{c:maximal} gives
an open set with count unbounded in every subpatch.
Proposition~\ref{p:branch} proves the first alternative.
Otherwise suppose the second fails. At any one angle all
the open pieces meeting its disk then have the same count,
by shrinking to a common cylinder. Project their intersections
with a countable disk basis to the angle cylinder. Each
projection is open dense. We may satisfy these conditions
simultaneously along all forward changes of origin, since
the shift on each permitted branch maps cylinders
homeomorphically onto relatively open sets. At such an
angle the disk pieces are dense open. In each overlap
they meet the corresponding pieces of the next disk.
The common finite count must therefore decrease by one
on every edge forever. This is impossible.

Finally shrink the two disks and use parallel lines
meeting both in their interiors. If necessary work along
a chain of overlapping convex subdisks, choosing intermediate
constant patches by density. Use a direction in a fixed
countable dense family. Apply the interval result with
$\epsilon<\min(d_A,1)$ on the retained lines. The two
intervals have the two stated $k$ values, since the
higher sums vanish throughout and the line preserves
orders. Thus each line gives an endpoint or an infinite
record. Their union projects onto almost all of the
product of the cylinder measure and a transverse interval.
A ball of radius $r$ in the projection has mass at most
$Cr^{1+d_A}$. The dimension assertions follow, using
countable subadditivity of Hausdorff outer measure for
the possible integer pairs.
\end{proof}
\section{An infinite sequence of spatial transitions}
\label{s:repeated-spikes}

A zero of the incoming twist can give a transition driven
by a spatial derivative. Can this happen at the same
position infinitely often? We give an example in which the
driving derivative alternates between orders two and three.
Each transition turns the direction needed for the next
one. The construction uses three parameters of the vacuum
data in addition to the choice of position. It works at
one fixed finite differentiability, even under continuous
changes of the entire family.

Write
\begin{equation}\label{e:spike-angles}
 u_0=1+1/\sqrt3,\qquad u_1=(3+\sqrt3)/2,\qquad
 \lambda=2+\sqrt3 .
\end{equation}
Repeat $u_i$ and $m_i=2,3$ with period two. For a pair
$z_0=(P_0,Q_0)^t$ of ratio $u_0$ put
\begin{equation}\label{e:spike-pairs}
 z_{i+1}=G_i z_i,\qquad
 G_i=\begin{pmatrix}0&1\\-1&m_i\end{pmatrix},
 \qquad z_i=(P_i,Q_i)^t,\quad p_i=P_iQ_i .
\end{equation}
Indeed $m_i-u_i=1/u_{i+1}$ and $p_{i+1}=p_i/\lambda$.
We use the pointed limits of Proposition~\ref{p:visible}
at a spatial label, with incoming time unit $p_i$.

\begin{theorem}\label{t:repeated-spikes}
For sufficiently high fixed Sobolev order there is a
continuous three-parameter family of analytic vacuum data
of trace $-1$ on $\TT^3$, parametrized by a closed ball,
with the following property. Every sufficiently small
continuous perturbation in the vacuum constraints has a
member with a label of incident angle $u_0$ and times
\[
               t_i=(c+o(1))\lambda^{2i},\qquad c>0 ,
\]
in the original harmonic time, at which the following
assertions hold.
\begin{enumerate}
\item The visible spectra are $z_i,z_{i+1}$ with limiting
weights $\pi=1/2$. The transition has one spatial variable.
Its only nonzero incoming moment in
\eqref{e:gowdy-polynomial} is the one of index $m_i$.
The only other translate limits at large times are translates
of these transitions and their Kasner ends.
\item There are infinitely many curvature excursions
\eqref{e:curvature-test} on an incomplete geodesic with
this limiting label. One may prescribe the initial physical
velocity, including a light direction.
\end{enumerate}
The perturbations may change the trace. One may require
absence of local spacetime Killing fields at every initial
point throughout the neighbourhood of the family.
\end{theorem}

Here and below the statement about a limit allows
subsequences, constant rotations and either sign of a
moment. In particular the sequence has no homogeneous
Bianchi II tail. The family can be included in the
construction of Theorem~\ref{t:disk}.

\subsection{The two orders of the twist}

Use volume coordinates and the free rows of
Section~\ref{s:terminalrows}. Write $m=m_i$, $\kappa=m_{i+1}$,
so $m\kappa=6$. Both angles have continued fraction digits at
most two, by expanding \eqref{e:spike-angles}.
At ratio $u_i$ follow the two alternating
axes for $m+1$ steps as in \eqref{e:hankel-step}.
The pair before sorting is $(P-(m+1)Q,Q)$, whose
velocities in decreasing order give precisely
\eqref{e:spike-pairs}. The path descends $m$ steps and
ascends one. In particular, with $T$ the ordinary step,
\begin{equation}\label{e:spike-axis}
 T^m z_i=T z_{i+1},\qquad
 B(z_i)=n_i:=\lfloor 3i/2\rfloor .
\end{equation}
These pairs are in the accessible list, using $Q$ and the
complement of the ordinary remainder.

Use the vector fields $X_j$ and the functions
$c_{jl}^a$ defined by $[X_j,X_l]=\sum_a c_{jl}^a X_a$.
In particular $f=c_{23}^1=W(\theta_1)$.
Give the three fields weights
\[
                         (w_1,w_2,w_3)=(11,m,\kappa).
\]
Keep $D$, the velocities, the $c_{jl}^a$ and derivatives
of these quantities in the fields. Give $D$ and the
velocities weight zero, $c_{jl}^a$ weight $w_j+w_l-w_a$,
and each derivative the weight of its field. Order the
derivatives by commuting them. Interchanging two
derivatives preserves total weight in each correction.
The only negative entries, apart from antisymmetry, are
the five numbers
\begin{equation}\label{e:spike-five}
     e=(X_2^a X_3^b f)_{ma+\kappa b<6},\qquad a,b\ge0 .
\end{equation}
The only further bracket entries of weight zero are
$X_3^m f,X_2^\kappa f$.

For the calculation normalize $p=1$ at the centre.
The operation through $m+1$ steps is rational in the
listed variables, with the output weights given by
$(11,\kappa,m)$. Each expression has precisely its indicated
weight. One can use denominators only in the velocity
divisors and the initial and final determinants.
To see the rationality, expand the rows in the coframe
dual to $X_j$, in which $\theta_j$ is $D$ times the
$j$th covector and the volume on the three fields is
$D^2$. Exterior differentiation uses just the listed
variables. The polynomial continuation of
Section~\ref{s:terminalrows} can equally be evaluated in
this basis. For instance, in radial coordinates of $X_j$
the frame jets are polynomials in bracket words by
\eqref{e:radial-jets}, and the volume density follows
from $D^2$. Changing one coordinate by integration
makes the density one, dividing only by its central value.
For the weights, pull back by the dilation of $(y,z,x)$
with the indicated weights and divide each row by
the corresponding power of the dilation parameter.
The $X_j$ acquire just their assigned powers in addition
to pullback. Indeed for a dilation parameter $s$ the
Jacobian is $s^{16}$ and a common row factor $s^{-8}$
compensates for it in the reflection. The remaining
exponents in the divisors transform as velocities. Starting at
$(3,m-8,\kappa-8)$ they end at $(3,\kappa-8,m-8)$ after sorting.
This also proves homogeneity by retaining just the
required degree after clearing denominators.

Suppose $e=0$ and both derivatives of weight zero are
nonzero. The output again has this property. In fact
\eqref{e:hankel-step} gives an invertible endpoint.
Negative weights must vanish. To compute the entries
of weight zero it suffices to use, for $D=1$,
\begin{equation}\label{e:spike-monomials}
 \theta_1=\dd y+\left(\frac{a x^{m+1}}{m+1}+b x z^{\kappa}\right)\dd z,
 \quad\theta_2=\dd z,\quad\theta_3=\dd x,\qquad ab\ne0 .
\end{equation}
Here the two derivatives are $m!a,\kappa!b$ and the velocities
are constant. A row sign and a constant spatial change
with the compensating common row multiplier
$|\det J|^{-1/2}$ allow the other determinant values.
In the model the output rows have the indicated weighted
degrees even as functions. Indeed the last determinant
is constant by \eqref{e:hankel}, since the moment of
index $m$ is constant and higher ones vanish. The
two negative rows are therefore constant multiples of
$\dd x,\dd z$ respectively, since neither of $2,3$
is a multiple of the other.

The twist of the new positive row is proportional to
the preceding determinant $D_m$, by reversing the last
reflection. Up to nonzero constant factors the moments
for $D_m$ are
\[
 \frac{\partial_x^j(a x^m+b z^{\kappa})}
                 {r(r-1)\cdots(r-j+1)},\qquad r=2u_i-1 ,
\]
where a geometric factor in $j$ has been removed.
The term $b z^{\kappa}$ enters linearly with nonzero cofactor,
by the constant antidiagonal of the remaining minor.
Relative to its multiplier, that of $a x^m$ is
$(2-r)/r$ for $m=2$ and
$(r-3)(r-4)/(r(r-1))$ for $m=3$, by expanding the
two determinants. Both are nonzero. Since the
horizontal axes have interchanged, the assertion follows.

\subsection{Controlling the five lower derivatives}

We give the finite order argument in detail. Iterating
the alternating paths directly on the original data
would cost an unbounded number of derivatives.

Use a vertex box at spatial scale $S_*=P^2$ of
Section~\ref{s:strips}, taking $P=e^{ML}$ there. Here
$P$ without a subscript denotes only the strip scale.
Set
\[
     s_i=\lambda^i\log S_*,\qquad C_i=G_{i-1}\cdots G_0,
                  \qquad C_0=I_2 .
\]
We work at fixed incident angle $u_0$. The readings can
be taken continuous in position and in a compact
continuous family of data. We explain the choice since
the time of the next exit need not be continuous.

In Section~\ref{s:disks} use also open sets in the
parameter. Allow slack in the eligibility margins,
strictly decreasing with the level, within the range of
the comparison estimates. Thus a prefix of a history at
the next level has room in all the current inequalities.
A mark through a fixed depth and its earlier
comparisons are available, with slightly relaxed strict
margins, on a parameter neighbourhood by finite time
stability. At a given parameter cover the eligible
centres, allowing closed intermediate margins, by the
inner balls of a separated net with readings as in
\eqref{e:overlap}. These balls cover the centres with
the required margins also at nearby parameters. Indeed
up to the given depth there are boundedly many intervals
of bounded length, with a finite set of operations.
Limits of such histories are eligible with the
intermediate margins by local stability and the interior
bounds on the balls. One can include limiting marks on
either side of a depth threshold, since the comparisons
allow bounded depth ratios. Extend the readings from the
net with the wider margins. At each nearby parameter
the overlap estimate applies to these readings for that
same datum. Take convex combinations of the local
updates by a partition in the parameter alone. This
costs no spatial derivative and gives the same summable
bounds. In particular the chosen level graph is
continuous by the submersion bound. Use the same
procedure for the signed readings of
Theorem~\ref{t:levels}, transporting signs from the entry.

Use volume coordinates at physical scale and write them
as $S_*$ times new coordinates. Multiply the pulled back
free coframe by $S_*^{-3/2}$, keeping the velocity unchanged.
This preserves the reflection formula, since the two
row factors in the twist compensate the Jacobian.
All determinants then have the same extra factor
$S_*^{-3/2}$, which we undo when using the counts or the
sums. At $z_i$ recover the rows by division of their
signed readings by the determinant. Divide these rows
by $\sqrt{p_i}$ and the velocity by $p_i$, with both
divisors frozen at the point. Further divide row $l$
by $\exp\ell_{il}$ to normalize
\begin{equation}\label{e:spike-normalize}
            |D|=|X_3^m f|=|X_2^\kappa f|=1 .
\end{equation}
These are three independent scalings, with exponent
rows $(1,1,1),(m+2,m,0),(\kappa+2,0,\kappa)$. Denote by $e_i$
the five entries \eqref{e:spike-five} on these normalized
jets. We start with
\[
              \ell_0=-\tfrac12(\log S_*)\one+O(1)
\]
and bounded normalized jets through any required fixed
order. Here $\one=(1,1,1)^t$. The initial construction
below gives strict margins for the normalizations
after removal of the common scale.

We claim that for sufficiently large fixed $A$, whenever
\begin{equation}\label{e:spike-small}
             |e_j|\le e^{-A s_j}\qquad (0\le j\le i),
\end{equation}
the next normalized reading exists and
\begin{equation}\label{e:spike-iteration}
 \begin{gathered}
       e_{i+1}=L_i e_i+\varepsilon_i,\qquad
       \|L_i^{\pm1}\|\le e^{C s_i},\qquad
       |\varepsilon_i|\le e^{-2A s_{i+1}},\\
       \ell_{i+1}=R_{G_i}\ell_i+O(1),\qquad
       e^{-C s_i}\le R_{n_i}\le e^{-c s_i}\quad(i>0).
 \end{gathered}
\end{equation}
Here $R_{n_i}$ is the scalar of \eqref{e:counts},
$R_{G_i}$ the velocity matrix, $L_i$ is continuous,
and the constants $c,C$ can be fixed before $A$.
All estimates use just a fixed number of neighbouring
spectra and a fixed number of derivatives at each of them.

\smallskip\noindent\emph{Size of the row multipliers.}
Assume the assertion through the reading at $i$, reserving
the count bounds at $i$ for the present step.
For $i\ge j$ one has
$\|C_i C_j^{-1}\|\asymp\lambda^{(i-j)/2}$.
Indeed the directions $(u_0,1)^t,(v_0,1)^t$, with
$v_j=m_j-u_j$, are carried to the directions
$(u_j,1)^t,(v_j,1)^t$ at step $j$.
The multipliers have respective sizes
$\lambda^{-j/2},\lambda^{j/2}$, since $u_j/v_j=\lambda$.
Hence
\[
       \ell_i=-\tfrac12(\log S_*)R_{C_i}\one+O(\lambda^i).
\]
For any fixed finite list of relative matrices $H$,
\begin{equation}\label{e:spike-logs}
 |\ell_i|\le C s_i,\qquad \one^tR_H\ell_i\le-c s_i .
\end{equation}
In fact $\one^t R_B\one\asymp\|B\|^2$ for every $B$.
In the linear identification of $k(P,Q)$ with the
outer product of $(P,Q)^t$ the vector $-\one$ gives
diagonal entries two and off-diagonal entries $-1$,
and minus the sum of the components is the positive
definite form $h$.

Include in the induction hypothesis the lower bound
$e^{-C s_i}$ for the modulus of the determinant reading
at $z_i$, with relative error at most $1/2$ in comparison
with the determinant of the recovered rows. At the entry
this follows directly from the initial estimates.
The size allowed for $C$ follows from
\eqref{e:spike-logs} and \eqref{e:spike-normalize}.
In particular all raw and normalized jet operations
of fixed order, including conversion in both directions,
cost at most $e^{C_r s_i}$ by Theorem~\ref{t:levels}.

\smallskip\noindent\emph{Accuracy from the preceding step.}
For any fixed list relative to $z_i$ and fixed order
we may compute on the recovered coframe with error
$\le e^{-K s_i}$, with $K$ as large as prescribed.
For $i=0,1$ use the entry depth and $s_0=2ML$.
For $i\ge2$ use the upper bound on $R_{n_{i-1}}$
in \eqref{e:spike-iteration}, which gives
$d_{n_{i-1}}\ge c s_{i-1}$ by \eqref{e:counts}.
In the common jet assertion of Theorem~\ref{t:levels}
use a height cutoff far enough below the listed heights
that its arrival requires at least this count, by the
bounded difference of count and ordinary height index.
The error there can be made smaller than any fixed
exponential at scale $s_i=\lambda s_{i-1}$. Without
arrival the assertion is exact. Divide the polynomial
identities at $z_i$ using its determinant lower bound
and take sufficiently high precision before the divisions.
This proves the stated accuracy. In particular it need
not be propagated through $i$ changes of coframe.

\smallskip\noindent\emph{Propagation in the normalized coframes.}
In these coframes the exact operation is the alternating
path above, followed by division by the new speed unit
and the normalization \eqref{e:spike-normalize}.
On the negative entries it vanishes at $e=0$.
The determinant ratio and the two entries of weight
zero before normalization have absolute values bounded
above and bounded away from zero there, by the calculation
on \eqref{e:spike-monomials}. The same holds under
\eqref{e:spike-small}. Indeed after ordering derivatives
every term involving an entry of negative weight is
bounded by $e^{C s_i}|e_i|$, using the crude jet bounds.
In a denominator apply this first to the final determinant.
Consequently the next raw determinant has modulus
at least $e^{-C s_{i+1}}$, by the transformation of
constant row multipliers in \eqref{e:row-reflection}
and \eqref{e:spike-logs}. The preceding accuracy
also gives this lower bound for the actual reading,
the required relative comparison after division and
$\ell_{i+1}=R_{G_i}\ell_i+O(1)$. All bounded corrections
to the logarithms here can be fixed using just the
weight zero calculation, with a constant margin.

In the exact operation factor out one of the five
entries from each negative weight monomial in the
numerators. This writes its five outputs as $L_i e_i$,
including the normalization factors. The reverse
operation has the same weight property. In reversing
undo the scalar row multipliers at their computed
values. This gives $e_i=\widetilde L_i L_i e_i$.
Both matrices and their first variations in the requisite
jet entries cost at most $e^{C s_i}$. To see that $L_i$
has a controlled inverse, differentiate this identity
with respect to the five inputs. They can be varied
independently before the step, at cost $e^{C s_i}$.
Indeed, fixing the values of the rows, vary the first
row in the direction dual to $X_2$, in successive orders
one through three. The principal differential of
$W(\theta_1)$ is a nonzero multiple of differentiation
in $X_3$, so the required Taylor coefficients are
independent, with triangular substitutions at the
lower orders. Here one can use unnormalized nearby
input jets, since the reversion identity holds with
the output multipliers undone. We obtain
\[
            \|\widetilde L_i L_i-I\|\le e^{C s_i}|e_i| .
\]
This gives both matrix bounds. Applying the accuracy
estimate to the next reading proves the first line
of \eqref{e:spike-iteration}.

There is a better bound for entries of positive
weight. Through any fixed weight used below they
cost at most $C e^{C i}$ in the normalized coframes.
To prove this, discard terms containing a negative
factor, with error at most one by the crude estimates.
For weight $l>0$ the remaining expression is linear
in the entries of weight $l$, with bounded coefficients,
plus a bounded degree polynomial in entries of smaller
positive weight with bounded coefficients. This is
also true after normalization. Induct on $l$ and sum
the resulting linear recurrence. Only the initial
finite list of weights needs this improved estimate.
All additional derivatives multiplying a negative
factor use the crude bound.

Finally compute every term of $R_{n_i}$ relative to
$z_i$, a fixed finite list by \eqref{e:relative-matrix}
and \eqref{e:spike-axis}. The determinant on normalized
jets costs at most $C e^{Ci}$ by the improved bound.
Restoring row multipliers gives the factor
$\exp(\one^tR_H\ell_i)$ in \eqref{e:spike-logs},
apart from the common $S_*^{3/2}p_i^{3/2}$ for the
original units. This proves the upper count bound for
all sufficiently large $i$, absorbing the accuracy error.
For bounded positive $i$ use \eqref{e:counts} and
$d_{n_i}\ge L$. The lower bound follows by including
$z_i$ itself. This closes the induction. First fix
the relative lists, including the concentration list
in the proof of Proposition~\ref{p:sums} at its original
precision. This list need not grow on increasing the jet
precision. Indeed any newly retained weights beyond the
original cutoff satisfy \eqref{e:cut-weight} at the most
recent mark, with the original decay rate or better.
Fix the finite weights needed for the lists and the jet
orders in the step and inverse computations.
Choose $A$ larger than the fixed crude cost exponents,
then choose the accuracy, the Sobolev order and finally
$S_*$ large.

\subsection{A degree in data and position}

We arrange that $e_0$ has nonzero degree at zero
in five variables. Two of them are positions on the
angle disk. Take an extra vertex of the construction
in Section~\ref{s:strips}, using the affine diagonal
tensor there, with its positive Kasner direction along
the coordinate of variation $y$. The other coordinates
are $z,x$ in the order of the negative axes, all three
at scale $S_*$. Choose the central tensor so the ratio
is $u_0$ and its derivative in $y$ is nonzero.
In the flat vertex box add to the trace free tensor
the symmetric entries
\begin{equation}\label{e:spike-tt}
                 \delta S_{12}=\partial_x g,\qquad
                 \delta S_{13}=-\partial_z g ,
\end{equation}
for a polynomial $g(x,z)$. These changes are divergence
free. For compact support take a polynomial with
horizontal bi-Laplacian $g$, form \eqref{e:spike-tt}
with that polynomial, cut off and apply the operator of
\eqref{e:strip-symbol}. In the inner box this recovers
the prescribed tensor. Small fixed coefficients retain
the initial margins in the entire construction.

In the limiting profile the conformal factor is the
algebraic root of \eqref{e:joint-elliptic}, using
$\Scal_g=0$ there. The eigenvectors are those of the
trace free tensor. At the diagonal field the first
variation of the twist of the first eigenform, up to
a nonzero scalar factor, is
\begin{equation}\label{e:spike-laplace}
             \frac{g_{xx}}{s_1-s_2}
                   +\frac{g_{zz}}{s_1-s_3}
\end{equation}
where $s_j$ are its diagonal entries, in decreasing
order. Indeed the two horizontal coefficients of
the first eigenform vary by the off-diagonal entries
divided by the respective gaps. Derivatives of an
overall length cancel in the twist. In particular,
using the gaps at the centre, we can prescribe any
homogeneous polynomial in \eqref{e:spike-laplace}
by a polynomial of degree two higher.

Use small nonzero multiples of $x^2,z^3$ for the
central choice and three independent parameters for
$1,z,xz$. At the parameter origin the off-diagonal
entries in \eqref{e:spike-tt} start in degree
three in $x,z$, so the change of eigenvalues starts
in degree six. The level $u_0$ thus has $y-y(0)$ of
order at least six. On it the twist through degree
three is a nonzero constant times the chosen sum of
$x^2,z^3$. Indeed the terms nonlinear in the off-diagonal
entries have order at least five after differentiation.
Thus the five entries vanish at the centre, the two
weight zero derivatives do not vanish, and the five
differentials in the parameters and $x,z$ are
independent. Explicitly the two position differentials
supply the $x$ and $z^2$ coefficients. For the three
others \eqref{e:spike-laplace} gives the missing
coefficients in increasing degree. The horizontal
fields at the centre are nonzero multiples of the
coordinate fields, with no horizontal variation
through first order at the central choice. Derivatives
of the normalizing factors multiply vanishing entries.
Equivalently one can compute before the change to
volume coordinates, using the volume density in the
curl and cross products. It is constant through these
horizontal orders at the centre.

Take small closed balls in the three parameters and
in the two positions. The limiting map on the product
has degree $\pm1$ with a fixed boundary margin. The
actual first reading is uniformly close in these
normalized variables for large $S_*$. Indeed on the
vertex scale the initial fields converge through all
required fixed orders to the algebraic profile by the
proof of Proposition~\ref{p:strips}. Every positive
spatial order of the finite inverse expansion in
physical coordinates gains an inverse power of $S_*$,
also after a fixed number of scaled derivatives.
The remaining error of the entry reading can be
taken $e^{-K L}$ with $K$ exceeding all the fixed
conversion costs, by \eqref{e:overlap} and
Theorem~\ref{t:levels}. Here the common factor
$S_*^{-1/2}$ in the rescaled rows accounts for the
initial $\ell_0$. The submersion gives the same
convergence for the positions at the prescribed angle.
Choose the analytic approximations of
Section~\ref{s:strips} continuously over the parameter
ball, by a common small heat time and the constraint
projection there. The point testing Killing data
outside these changes retains its strict bounds.
Analytic continuation and compactness on the product
of the initial surface and parameter ball give absence
of Killing germs at some fixed finite order as at
the end of the approximation argument. After $S_*$ and
this family are fixed, take a small continuous
perturbation. The entry estimates with their margins
still give the nonzero degree.

For $r_i=e^{-A s_i}$ take the successive open sets
where $|e_j|<r_j$ through $i$. On their closures the
next reading exists by \eqref{e:spike-iteration}.
On the boundary one has $|e_i|=r_i$, since equality
at any earlier step gives $|e_{j+1}|>r_{j+1}$.
The maps
\[
        e_0,\quad L_0^{-1}e_1,\quad
        L_0^{-1}L_1^{-1}e_2,\quad\ldots
\]
retain the same degree at zero. Indeed at step $i$
the straight homotopy replaces $e_i$ by
$e_i+L_i^{-1}\varepsilon_i$ before multiplication
by the earlier inverses. It avoids zero on the boundary.
All zeros of the new map are inside the next open set,
so excision applies. The nested compact closures have a
common point. At this member and position the count
is infinite by \eqref{e:spike-iteration}, proving the
geodesic assertion of Theorem~\ref{t:repeated-spikes}
by Theorem~\ref{t:disk}.

\subsection{Identifying all the transitions}

It remains to check that the nonzero readings just
constructed do appear in the true evolution. Here both
quadratic conjugates enter. Put
$z_i^\dagger=C_i(v_0,1)^t=(v_i,1)^t Q_i^\dagger$,
$h_i^\dagger=h(z_i^\dagger)$ and here write $h_i=h(z_i)$.
Denote the determinant in the original units at $z_i$
by $\mathscr D_i$. We have for a single $a\asymp\log S_*$
\begin{equation}\label{e:spike-asymptote}
       \ell_i=a\,k(z_i^\dagger)+O(i+\log S_*),\qquad
       -\log|\mathscr D_i|=a h_i^\dagger+O(i+\log S_*).
\end{equation}
Indeed resolve the iterated second line of
\eqref{e:spike-iteration} in the basis of quadratic
products of the two directions. In the growing
direction the coefficients of the bounded increments
in the pulled back basis are $O(\lambda^{-j})$ at
step $j$. Summing to infinity costs $O(1)$ on return
to step $i$ for the omitted tail. The initial coefficient
in this direction is positive of size $\asymp\log S_*$
by positive definiteness in \eqref{e:spike-logs}.
The other two products give a bounded and a decaying
multiplier for each increment. Taking the sum of the
three components and restoring the common factors
gives the second formula.

At a late time choose $i$ by
$n_i\le B(W)<n_{i+1}$ at the most recent mark of pair
$W$. Then $d(t)\asymp s_i$ by \eqref{e:spike-iteration}
and \eqref{e:counts}, and $p_i t\asymp s_i$ by
\eqref{e:mark-size}. Only a fixed finite list relative
to $z_i$ can have positive limiting weight, by the
concentration in Proposition~\ref{p:sums} and
\eqref{e:relative-matrix}. Include this list in the
choice of fixed orders above. We show that among these
vertices only the $z_j$, $|j-i|\le C$, can occur.

Extend \eqref{e:spike-pairs} in both directions for
this tree argument. By \eqref{e:spike-axis} the
vertices $T^l z_j$, $1\le l\le m_j-1$, concatenate
to a doubly infinite simple path. On this path the
determinants vanish on the normalized jets with
$e=0$, by the first row of \eqref{e:hankel}. Consider
the third edge at each vertex, pointing away from
the path. At $T z_j$ it leads to $z_j$. The only
other case is $m_j=3$ at $T^2 z_j$, where it leads to
\[
                       (P_j-Q_j,P_j-2Q_j).
\]
Both entries of the corresponding pair on the dagger
direction are negative, and they stay negative in
the entire branch, since the remaining steps are
additions.

All determinants in this latter branch vanish on the
jets with $e=0$ as well. Indeed for a relative matrix
$H$ at $z_j$ the determinant has weight
\[
   \kappa\,h\big(H(u_j,1)^t,H(v_j,1)^t\big)-8 ,
\]
where $\kappa=m_{j+1}$ and the two-argument $h$ is its
symmetric polarization. This follows from the same
row dilation, since $(3,m-8,\kappa-8)$ is $\kappa$ times the
polarization of the velocity on these two vectors.
A positive first vector and a negative second one
give strictly negative weight. Thus on the actual
normalized jets all terms in this branch and on the
path are $O(e^{C s_j}|e_j|)$ by the negative weight
argument. With the comparison error they are negligible
even relative to the $z_i$ term at the time considered,
by increasing $A$. The relevant $j$ differ from $i$
by a bounded amount since the relative list has bounded
tree distance.

In the branch starting at $z_j$ every further addition
strictly increases both $h_j$ and $h_j^\dagger$.
For each of the finitely many relative additions $H$
the determinant divided by $\mathscr D_j$ is bounded by
\[
    C e^{Cj}\exp\!\left(\one^t(R_H-I)\ell_j\right)
                           + O(e^{-s_j}) .
\]
This uses the improved positive weight estimate and
the common jet comparison. By \eqref{e:spike-asymptote}
the exponent is at most $-c s_j$ for large $j$.
Thus even before the time decay these vertices are
negligible. This proves the assertion about the list.

The two consecutive terms for $z_i,z_{i+1}$ are equal at
\[
 t_i=\frac{\log|\mathscr D_i/\mathscr D_{i+1}|}{h_i-h_{i+1}}
     =(a+o(1))(Q_i^\dagger/Q_i)^2 .
\]
In fact $h_i-h_{i+1}=(m_i+1)(2u_i-m_i)Q_i^2$, and
$h_{i+1}^\dagger-h_i^\dagger$ has the same coefficient
since $m_i-2v_i=2u_i-m_i$. Also
$Q_i^\dagger/Q_i=\lambda^i/Q_0$. Thus these times
eventually increase and the consecutive separations
in incoming units tend to infinity. The lower envelope
of $h_i t-\log|\mathscr D_i|$ therefore visits every
sufficiently late index in order. At the ties all other
terms have vanishing relative weight. Between ties
only the minimizing term persists away from bounded
windows in the corresponding normalized times.
Indeed comparison with the adjacent lines gives this
directly for the finite list, and the discarded mass
tends to zero. At a tie the index chosen by the most
recent mark is within bounded distance of its index
by $t\asymp s_i/p_i$ for that choice.

Apply Proposition~\ref{p:visible} at a tie. In the first
model the last nonzero moment has index $m_i$, by
the nonzero antidiagonal determinant one order larger.
All lower moments vanish in succession by the vanishing
of the intervening leading minors. In the second model,
possible at $u_0$, only terms zero and three can occur.
In \eqref{e:ten} this requires $e=\gamma=a=b=0$,
$d\ne0$, the same quadratic profile. This proves
Theorem~\ref{t:repeated-spikes}.
\section{A polynomial family at the repeated spatial transition}
\label{s:spike-polynomials}

The two orders in Theorem~\ref{t:repeated-spikes} leave a
finite dimensional family invariant. The five lower
derivatives can now be arbitrary. Four contract on each
return and one expands. We compute the separating graph
and use the family to study what happens to the ordinary
transitions near a line of repeated spatial transitions.

Use $u_i,m=m_i,\kappa=m_{i+1}$ of
\eqref{e:spike-angles} and normalize $p=1$. In volume
coordinates $(y,z,x)$ put
\begin{equation}\label{e:spike-family}
 \begin{gathered}
    \theta=(\dd y+q\,\dd z,\dd z,\dd x),\qquad q=q(x,z),\\
    q_x=f=\frac{a x^m}{m!}+\frac{b z^\kappa}{\kappa!}
          +\sum_{\kappa i+m j<6} c_{ij}
                       \frac{x^i z^j}{i!j!},\qquad |a|=|b|=1 .
 \end{gathered}
\end{equation}
The additive function of $z$ in $q$ can be removed by
translation of $y$. Denote $c_{ij}$ by $d,c,e,l,h$
in order of increasing $6-\kappa i-mj=1,2,3,4,6$.
For instance at $m=2$ the lower terms are
\[
                   d xz+c z^2/2+e x+l z+h .
\]
One step takes the $m+1$ alternating reflections of
Section~\ref{s:repeated-spikes}, sorts and normalizes
by \eqref{e:spike-normalize}, with the origin fixed.

\begin{proposition}\label{p:spike-family}
Each step preserves the family, interchanging $m,\kappa$.
The map on the five coefficients is a triangular polynomial
automorphism. On two steps its diagonal entries have
absolute values
\begin{equation}\label{e:spike-diagonal}
 \left(\frac{13+4\sqrt3}{11}\lambda^{-15/8},
       \lambda^{-3/4},\lambda^{-5/8},\lambda^{-1/2},
       \lambda^{3/4}\right).
\end{equation}
The initial values with bounded forward orbit form a
polynomial graph $h=H(d,c,e,l)$. After $n$ returns
the first four coordinates are $O(\lambda^{-n/2})$.
The last is $O(\lambda^{-n})$ on the graph, and
asymptotic in modulus to $\lambda^{3n/4}|h-H|$ off it.
\end{proposition}

\begin{proof}
Use the sign convention of \eqref{e:hankel} and write
$u=u_i$. The successive determinants before sorting are
\begin{equation}\label{e:spike-hankel}
 D_j=\det(d_{r+s}\partial_x^{r+s}f)_{0\le r,s<j},
 \qquad d_0=\tfrac14,\qquad
 d_r=\frac{u d_{r-1}}{2(2u-r)} .
\end{equation}
Indeed the quadratic term of the projective recursion
vanishes. In particular
$D_{m+1}=(-1)^{m(m+1)/2}(a d_m)^{m+1}$ is constant.
With alternating rows $\alpha_j,\beta_j$ and remaining
row $\gamma_j$, the positive row after sorting is
$\beta_{m+1}$ up to sign. Thus
\begin{equation}\label{e:spike-output}
 W(\beta_{m+1})=4(1-m/u)D_m/D_{m+1},\qquad
            |\beta_{m+1}(\partial_y)|=1/d_m .
\end{equation}
The first identity reverses the last step, using the
velocity before that step. For the second, the constant
term of the monic polynomial $T_m$ in the proof of
\eqref{e:hankel} is $1/\alpha_m(\partial_y)$.
By the linear equations for its coefficients this is,
up to sign, the shifted determinant divided by $D_m$.
The shifted determinant has antidiagonal $a d_m$ and
zeros beyond it. Now use $\beta_{m+1}=-\alpha_m D_m/D_{m+1}$.

Give the coefficients the indicated positive degrees
$1,2,3,4,6$ and give $y,z,x$ degrees $11,m,\kappa$.
The sorted rows are polynomials by the constant last
determinant and the continuation in
Section~\ref{s:terminalrows}. They have degrees
$11,\kappa,m$ by the dilation in
Section~\ref{s:repeated-spikes}. The new third row is
a constant multiple of $\dd z$, since the alternating
rows stay in the span of $\dd y,\dd z$. The new second
row is a constant multiple of $\dd x$ with a possible
term proportional to $d\,\dd z$ for $m=2$.
After constant row normalizations take these last two
rows as coordinate differentials. The Jacobian in
the horizontal plane is independent of the lower
coefficients. Translation of the new $y$ by a polynomial
in the two new coordinates restores the form
\eqref{e:spike-family}. We can fix row signs to give
determinant one. All the sign choices below depend
only on $m,a,b$.

We calculate the two top coefficients and the diagonal.
Set
\[
 M_i=\left(\frac{d_{r+s}}{(i-r-s)!}\right)_{0\le r,s<m},
 \quad B=\det M_m,\qquad
 C_i=i! B\tr(M_m^{-1}M_i),
\]
with negative factorial entries zero. At zero lower
coefficients $D_m=a^m B x^m+a^{m-1}b C_0 z^\kappa/\kappa!$.
Its derivative in $c_{ij}$ is
$a^{m-1}C_i x^i z^j/(i!j!)$. These formulas follow by
pulling powers of $x$ from the rows and columns.
The $z^\kappa$ term occurs only in the first entry
and its cofactor is constant. Expansion gives
\[
 |C_0|=d_0 d_m^{m-1},\qquad
 \begin{array}{c|cccc}
 m&d_m&m! B/C_0&C_1/C_0&C_2/C_0\\ \hline
 2&1/16&-\lambda^{-2}&-\lambda^{-2}& \\
 3&3/128&-\lambda^{-3}&\lambda^{-2}&-\lambda^{-3}
 \end{array}
\]
In particular both top derivatives are nonzero.
Let $\mu_x,\mu_z$ be the absolute horizontal components
along old $x,z$ of the normalized new $X_2,X_3$,
respectively. The positive row has new $y$ coefficient
of modulus $\mu_x\mu_z$ in the old coordinates by the
determinant normalization. Thus \eqref{e:spike-output}
and $1-m/u=-1/\lambda$ give
\[
 \mu_x^{m+2}\mu_z^2=\lambda^{m+1},\qquad
 \mu_x^2\mu_z^{\kappa+2}=\lambda,\qquad
 (\mu_x,\mu_z)=
 \begin{cases}
   (\lambda^{13/16},\lambda^{-2/16})&m=2,\\
   (\lambda^{14/16},\lambda^{-3/16})&m=3 .
 \end{cases}
\]
These constants are independent of the lower coefficients
by homogeneity. The diagonal factor in degree
$6-\kappa i-m j$ has modulus
\begin{equation}\label{e:spike-factor}
           \lambda^{-1}\mu_x^{i+2}\mu_z^{j+2}|C_i/C_0|,
\end{equation}
apart from the shear for $m=2$, $i=j=1$.

To compute this shear complete the square with
$\xi=x+(d/a)z$. The incoming third row becomes
$\dd\xi-(d/a)\dd z$. By the degree one of the shear we
need only its linear term, so use the two pure powers
in $(\xi,z)$ for the twist. On $z=0$ write
\[
 \gamma_j=D_j\dd\xi+(d/a)(U_j\alpha_j+V_j\beta_j),
 \qquad U_0=0,\qquad V_0=-1 .
\]
Indeed all first $z$ derivatives of the two alternating
rows vanish there. Put $g=1/u$, $p_j'=1-jg$,
$w_j'=-p_j'(1+p_j'/g)$, and write
$\alpha_{j+1}=t_j\alpha_j+F_j\beta_j$,
$F_j=D_{j+1}/D_j$. Equation~\eqref{e:row-reflection}
gives
\[
 U_{j+1}=V_j,\qquad
 V_{j+1}=\frac{-F_j^2(w_j'-p_j')U_j
                  +F_j t_j(w_j'+p_j'+g)V_j}{w_j'+3p_j'} .
\]
For $a=1$ the two steps give
$D_2\alpha_2(\partial_y)=-1/256$ and
$V_2=-(13+4\sqrt3)/2816$. The ratio is unchanged
for $a=-1$, by changing the signs of $y$ and the
first row. Since $\beta_3\times\gamma_3=-\alpha_2\times\gamma_2$,
the new $X_3$ has horizontal direction
\begin{equation}\label{e:spike-shear}
         \partial_z-\sigma (d/a)\partial_\xi,\qquad
                    \sigma=(13+4\sqrt3)/11
\end{equation}
in the new variables $(\xi,z)$. Thus the mixed term
comes from the pure square in $\xi$ with the extra
factor $\sigma$ in modulus in \eqref{e:spike-factor}.

The degree of each output coefficient is the degree
of its input counterpart. The five degrees are distinct,
so this proves triangularity. Combining the two factors
in each degree gives \eqref{e:spike-diagonal}, proving
also polynomial invertibility. On iteration the nonlinear
terms in each coordinate involve only earlier coordinates
and are at least quadratic. Induction gives the first
four decay bounds, uniformly on compact sets. In the last
coordinate divide by the product of its successive signed
diagonal factors. The nonlinear increments now sum
absolutely. Their sum is a polynomial, since every
partial sum has weighted degree six and the space of
such polynomials is finite dimensional. Its negative
is $H$. Estimating the tail gives both assertions about
the last coordinate.
\end{proof}

At a general normalized jet with the five entries
\eqref{e:spike-five} zero the same diagonal acts on the
successive weight spaces of their linearization. Indeed
a term linear in an entry of the same weight can use
only the weight zero data. Positive weights can couple
a more negative input to a less negative output.
Consequently the decay estimates for the polynomial
family cannot replace \eqref{e:spike-small}
in the finite regularity argument. There the costs for
higher derivatives are exponential in $s_i$, itself
geometric in $i$.

\subsection{A test using seven consecutive ordinary vertices}

Write $A_j=T^j z_0$. We use the polynomial at $m=2$ and
allow any spatial centre. A change of centre amounts to
translating $x,z$ and adjusting $y$ as above.

\begin{proposition}\label{p:spike-seven}
For any $n\ge0$, the seven determinants at
$A_{3n+1},\ldots,A_{3n+7}$ vanish together at a point
if and only if the initial twist there is the sum of the
two pure powers in centred coordinates. In that case all
the ordinary determinants after entry vanish there.
The same test holds after arbitrary smooth positive
multiplication of the three rows separately, using the
twist before multiplication.
\end{proposition}

\begin{proof}
At $z_{2n}$ the first two zeros give $h=e=0$ by
\eqref{e:spike-hankel}. By \eqref{e:spike-axis} the
second zero is also the first at $z_{2n+1}$.
There the first three determinants vanish precisely
when the twist and its first two derivatives in the
new $X_3$ vanish. With $h=e=0$, the twist in
\eqref{e:spike-output} is proportional to
\[
    -\lambda^{-2}a\xi^2/2+b z^3/6
                    +(c-d^2/a)z^2/2+l z .
\]
Using \eqref{e:spike-shear}, the two further zeros
therefore give
\begin{equation}\label{e:spike-seven}
       l=0,\qquad c=(1+\lambda^{-2}\sigma^2)d^2/a .
\end{equation}

On the new $x$ axis this twist is a pure cubic.
Hence the next $D_3$ restricts to a pure cubic on that
axis by \eqref{e:spike-hankel}. The step with $m=3$
has no shear, so the quadratic coefficient $c$ at
$z_{2n+2}$ is zero. The four zeros starting at
$A_{3n+4}$ give \eqref{e:spike-seven} again. Thus the
mixed coefficient has vanished too, and all five
entries there are zero. Polynomial invertibility
returns this conclusion to entry. Conversely the pure
powers persist under every step, which gives all the
asserted zeros.

Under row multipliers $r_i$, reflection in row $i$
changes the multipliers to $1/r_i$ and $r_i^2r_j$
for $j\ne i$. The derivatives of $r_i$ cancel in
\eqref{e:row-reflection}. Continuation gives the
determinant identity also at intermediate zeros.
\end{proof}
\contentspart{Curvature on a common time slice}
\section{Ordinary peaks at a common time}\label{s:peaks}

We can now pose the return question on a single time
slice. Here $T$ denotes absolute harmonic time, and
$A_j$ always denotes $j$ ordinary subtractions from the
entry of the chart in use. Let $\Gamma$ be the image
of a directed circuit of level disks of periodic angle,
returning to the same point and copy after a positive
number of edges. The two golden ratio edges suffice.
One may instead take all the angles of the finite graph,
with compact inner disks containing the overlap points
and paths joining them. In either case keep a margin in
the charts and use the original positions. Put
\begin{equation}\label{e:range-depth}
 D_T(x)=L+\int_0^T |k(t,x)|\,\dd t,\qquad
     m(T)=\min_\Gamma D_T,\quad M(T)=\max_\Gamma D_T .
\end{equation}
Here $D_T$ with a time argument denotes depth, as distinct
from a determinant indexed by a vertex. Fix $0<\zeta<1/2$.
At sufficiently high fixed order, uniformly at prescribed
labels for $T_2\ge T_1\ge C_0 L$,
\begin{equation}\label{e:time-depth}
 c(T_2/T_1)^\zeta\le D_{T_2}/D_{T_1}\le C T_2/T_1,
 \qquad c L^{1-\zeta}T_2^\zeta\le m(T_2)\le M(T_2)\le CT_2 .
\end{equation}
Indeed write $\beta=\zeta/(1-\zeta)$ and use
\eqref{e:wait-power} with $1-\tau=\beta$. For times in
waits $i<j$ we have $D_{T_1}\le C H_i$ and
$D_{T_2}\ge c H_{j-1}$, including entry into a permanent
wait. Thus $D_{T_2}/D_{T_1}\ge c(p_i/p_j)^\beta$ since
adjacent units are comparable. For $i=j$ use monotonicity.
Now $D_T\asymp p(T)T$ by \eqref{e:mark-size} and
$p_j\le C p_i$, giving both inequalities.

\begin{theorem}\label{t:range}
Given $\eta>0$, one finite order suffices for the following
conclusion for every datum in the open set. There are
$B>1,\delta,c>0$ such that for every sufficiently late
$T$ and every
\[
                     m(T)\le s\le M(T),\qquad |\tau|\le\delta s,
\]
there is a prescribed label $y$ within $e^{-cs}$ of
$\Gamma$ and a single ordinary step $A_j\to A_{j+1}$
in one chart such that on $B_\Lambda(y,e^{-\eta s})$
the actual transition satisfies
\begin{equation}\label{e:range-peak}
 \begin{gathered}
 B^{-1}s\le D_T,\ p_j T,\ d_{j+1}\le Bs,\\
 |p_j(T-T_{\rm in}-t_{*,j})-\tau|\le e^{-cs}.
 \end{gathered}
\end{equation}
The homogeneous comparison has exponential accuracy
on at least $cs$ normalized time on either side of the
peak, including the curvature readings on a causal
geodesic. The time $T$ lies in this window.
\end{theorem}

Thus at phase zero there are at least
$c(1+\log(M(T)/m(T)))$ mutually separated depth ranges
with such balls, using scales in a geometric progression
of ratio greater than $B^2$. If $m(T)/T\to0$ one can
choose ordinary indices tending to infinity. The centres
may move with time.

\subsection{A local average}

Use a smooth auxiliary metric induced on the disks by
the same initial metric. Clamp $-\tr k(T)$ to the
interval $[c_0 D_T/T,C_0D_T/T]$, with endpoints chosen
wide enough to leave unchanged the Kasner and ordinary
comparison intervals used below. Call this continuous
function $H_T$. Denote its area average in the disk ball
$V_r(x)$ by $\bar H_{T,r}(x)$ and put
\[
             h_j[\tau]=h_j-p_j(1+\tanh(2\tau)).
\]
On overlaps the disk and average are the same, and
$h_{j+1}<h_j[\tau]<h_j$.

\begin{lemma}\label{l:average}
Fix $K>1$ and $\epsilon,\eta>0$. For arbitrarily small
fixed $a>0$ let $r=e^{-as}$. If
\begin{equation}\label{e:average-phase}
       s/K\le T h_j(x)\le K_+s,\quad
       |\tau|\le\delta s,\qquad
              \bar H_{T,r}(x)=h_j[\tau](x),
\end{equation}
then \eqref{e:range-peak} holds at a centre in $V_r(x)$,
apart from exceptional angles. Uniformly for $l\le s\le l+1$
the exceptions are covered by at most $e^{\epsilon b l}$
intervals of length $e^{-bl}$, $b=c_K a^\theta$ with
$\theta=1-\zeta$. The upper multiplier $K_+$ can be chosen
after $a,b$, before the final regularity and accuracy.
\end{lemma}

\begin{proof}
For two points at distance at most $Ce^{-R}$, writing
$D=D_T(x)$ and $R_0\le R\le cD$, one has
\begin{equation}\label{e:near-depth}
       c_1 R^\theta D^{1-\theta}\le D_T(x')
                              \le C_1 R(D/R)^{1/\zeta}.
\end{equation}
Indeed, take a mark of $x$ at depth comparable to a
sufficiently small multiple of $R$. At its time $T_0$
both depths are comparable to $R$ by the label bounds
following \eqref{e:mark-size}. With $R_0$ a large multiple
of $L$, \eqref{e:time-depth} at $x$ gives
$cD/R\le T/T_0\le C(D/R)^{1/\zeta}$. Apply the same
estimate at $x'$.
Use $cD$ instead for larger $R$. The average supplies
points of depths at least $c_Ks$ and at most $C_{K_+}s$.
Consequently throughout a fixed enlargement of the ball
\begin{equation}\label{e:depth-band}
            s_-=c'_K a^\theta s\le D_T\le C_{K_+,a}s=s_+ .
\end{equation}
In particular $T$ is at most polynomial in $s$ and
$j=O(\log s)$.

Except on relative area $O(e^{-c_a s})$ one may perform
the selection tests of Theorem~\ref{t:select} from
$\kappa s_-$ to $Cs_+$ with $\kappa$ small and $C$ large,
also on the three dimensional relative ball of radius
$e^{-\eta s}$ about each retained point. There one has
for the relevant determinants
\begin{equation}\label{e:ball-values}
 |D_i(z)-D_i(y)|\le e^{-\eta s/2}(|D_i(y)|+e^{-K's})
\end{equation}
for arbitrarily prescribed fixed $K'$. Here and below
one may first reduce $\eta$. For details require at
the centre, for the $O(\log s)$ fields of the tests,
\[
       |\partial^i f|\le e^{\gamma is}(|f|+e^{-K''s}),
                              \qquad 1\le i\le M_0 ,
\]
where $\gamma=\gamma_K a^\theta$, $10a<\gamma<\eta/10$.
Choose $\gamma_K$ using just the lower depth and the
ordinary criterion. Choose $K''$ larger than the upper
depth costs and $K'$, and $M_0$ larger than the required
order by $2(K''+1)/\eta+2$. Taylor expansion proves the
assertions on the ball. To obtain the centre test use
\eqref{e:section} with exponents $\gamma/8,\gamma/4$,
error exponent greater than $K''+1$, and sufficiently
many tangential derivatives. This gives the indicated
angle cost by choosing $\sigma$ small, reducing $b$ by
a fixed factor to absorb constants. On the disk rescaled
by $r$ use Taylor polynomials to fixed degree giving
errors below $e^{-(K''+2)s}$ in all these derivatives.
Exclude where each nonzero polynomial has modulus below
$e^{-\gamma s/4}$ times its supremum. The excluded area
is exponentially small. Along a ray from a maximum,
a sublevel set of length $l'$ supplies degree plus one
points separated by $c l'$, so interpolation gives
$1\le C(l')^{-\deg P}e^{-\gamma s/4}$. Integrate over
rays. Since the tangential test radius is smaller than
$r$, the retained points satisfy the centre test.

At these points one is already on the ordinary path by
depth $s_-/2$. The finite range of tests suffices by the
proof of \eqref{e:prefix-value}, since each side wait
costs only a fixed factor before joining. Write $t=T-T_{\rm in}$
and $R_i=D_i e^{-h_i t}$ locally in this proof. At $T$
either a single ordinary term carries all but exponentially
small mass and $TH_T=Th_i+O(e^{-cs})$, or only two
successive terms are needed and
\begin{equation}\label{e:local-phase}
 TH_T=T h_i[v]+O(e^{-cs}),\qquad
 2v=\log|R_{i+1}/R_i|+O(e^{-cs}),\qquad v=p_i(t-t_{*,i}).
\end{equation}
Indeed take a small fixed fraction of the wait length
on each side of every ordinary departure. There use
\eqref{e:peak-time} and \eqref{e:pulse}. In
\eqref{e:intermediate} start on the incoming wing, where
the nonempty spatial words are exponentially small by
the ordinary comparison. The homogeneous model has just
the two terms by Proposition~\ref{p:visible}, and the
cost of moving to the window is absorbed by reducing
its fraction. Outside these windows use \eqref{e:wait-two}
and the fact that each ratio to the intervening term
is exponential, hence bounded by its endpoint maximum.
A longer wait extending beyond the test range uses only
its interior estimate. For a pair in its window the
lengths and $d_{i+1}$ are comparable to $s$.

There are boundedly many ordinary candidates with $Th_i$
in the fixed enlarged band from \eqref{e:depth-band}.
Their $Th_i$ vary by $O(e^{-as/2})$ in the disk by the
polynomial matrix bounds. Divide all $R_i$ by their
common supremum $M_*\ge e^{-Cs}$ there, using
Proposition~\ref{p:sums}. In rescaled normal coordinates
approximate these ratios by polynomials $P_i$ to $e^{-2s}$
by Taylor expansion, increasing the fixed degree.
Again discard exponentially small relative area so that
every term of normalized supremum above $e^{-\xi s}$
retains at least $e^{-\xi s/4}$ times its supremum,
$\xi$ small compared to the preceding comparison rate.
All these terms must then be one or two neighbours,
by the single and double alternatives. All others are
exponentially small relative to the largest at each
retained point. Unless the pair is exactly $j,j+1$,
the resulting interval of heights stays on one side of
$h_j[\tau]$ by at least $c(s/T)e^{-4\delta s}$.
The removed area contributes an exponentially small
error by the clamp. Choose $\delta$ sufficiently small.
This proves that the pair is $j,j+1$ throughout the
remaining set, with \eqref{e:local-phase} there.

For $q=|R_{j+1}/R_j|$ the average over this set now gives
\[
          \operatorname{av}\frac{q^2}{1+q^2}
               =\frac{e^{4\tau}}{1+e^{4\tau}}+O(e^{-cs}).
\]
If no retained point has $|\log q-2\tau|\le e^{-\lambda s}$,
with $\lambda$ small and $\delta<\lambda/16$, both
strict inequalities occur with relative areas at least
$e^{-3\lambda s}$, since the discrepancies are at least
$e^{-2\lambda s}$. By the same interpolation estimate
take a point on each side where both polynomials have
modulus at least $e^{-C\lambda s}$ times their respective
suprema. Thus for $P=P_{j+1}$ and $Q=e^{2\tau}P_j$,
normalized by their common largest norm, $P^2-Q^2$
takes values above $z=e^{-C'\lambda s}$ and below $-z$.

We record the polynomial argument also for later use.
On a unit ball under this sign condition there is a ball
of radius at least $z^B$ with
\begin{equation}\label{e:tune}
     \min(|P|,|Q|)\ge z^B,\qquad
       \big||P|-|Q|\big|\le z\min(|P|,|Q|).
\end{equation}
Restrict to the segment between the points, take a sign
changing root and cancel the common root power. The
remaining moduli there are equal and nonzero. This gives
strict inequalities on some interior ball with positive
radius and lower bound. For fixed $z$ use coefficient
compactness. The supremum of the uniform lower bounds
is semialgebraic by projection \cite{Coste}. Its graph
lies in a nonzero polynomial zero set, by taking the
product of the defining polynomials. Divide out factors
of the dependent variable. The constant term bounds a
power of $z$ from below and all other terms cost at most
a constant times the dependent variable. This gives
the fixed power after enlargement. The same argument
works for two polynomials each of supremum one without
a sign margin, since in the ordered case equality holds
at a maximum of the smaller.

Choose $\lambda$ so small that the new ball has larger
area than all the discarded sets together. A retained
point there gives the requisite phase to exponential
accuracy. Both terms have exponential lower bounds and
all candidates are covered by \eqref{e:ball-values}.
Taking $K'$ above their costs preserves the pair and
its logarithmic ratio on the whole relative ball, since
$Th_i$ changes exponentially little there. This proves
the lemma.
\end{proof}

\subsection{Transporting the average round the circuit}

\begin{proof}[Proof of Theorem~\ref{t:range}]
Along an oriented path take $U=T\bar H_{T,r}$, with fixed
radius $r$ on the local level disks. It is continuous.
In each chart put
\[
           J=\#\{j\ge0:T h_j[\tau]>U\}.
\]
This is $O(\log(2+T))$ and locally constant in the absence
of equality. On changing origin through a subtraction
the entire list shifts one place by Theorem~\ref{t:disk}.
Thus $J'=\max(J-1,0)$ and other changes preserve $J$.

If $U_1>K_0 U_2$ along a directed path there must be
equality somewhere, with $K_0$ independent of its length.
Indeed without equality $T h_J\asymp U$, also at $J=0$
by the clamp and entry bounds. Start with the standard
pair $(u,1)$. After removing each first letter, normalizing
the smaller number back to one can only enlarge that pair.
The remaining $J$ subtractions therefore give an end
height at least the original comparison height in these
units, until $J$ is exhausted. Afterwards the end height
uses the entry lower bound. Only the two endpoint
conversions to physical pairs are needed.

We choose paths consisting entirely of retained angles
for Lemma~\ref{l:average}. For a $d_A$ dimensional
regular probability $\mu$ on $E_A$,
$\mu(F^{-i}I)\le C|I|^{d_A}$ for all $i$ by bounded
distortion on each cylinder and summing its diameter
to power $d_A$. In $C(s+\log(2+T))$ steps the mass
lost is at most
\[
      C(s+\log(2+T))\exp(-c_K a^\theta s)
\]
using $\epsilon<d_A/2$. For a periodic path prescribe
$O_\Gamma(\log(2+T))$ circuits and $O(1+as)$ more
letters so the angles stay within $e^{-2as}$ throughout.
For the full graph one may instead prescribe the two end
words of length $O(1+as)$ joined by boundedly many letters
$a(v)=1+1/v$, adjusting parity. Either cylinder has mass
at least $\exp(-C_1as-O_\Gamma(\log(2+T)))$, by the
uniform derivative bounds and bounded runs. The loss is
smaller for small $a$ since $\theta<1$. Transverse
coordinates can be held fixed on the prescribed parts
up to $O_\Gamma(e^{-2as})$, joining in the interior
overlaps afresh at each step.

First suppose $m\le s\le M/G$ for a sufficiently large
fixed $G$. Go from near a maximum to near a minimum of
depth. On the starting averaging ball the depth is at
least $c(as)^\theta M^{1-\theta}$ by \eqref{e:near-depth},
and on the last it is at most $C_a m$. Thus for $R$
large and then $G$ large the path crosses from above
$2K_0Rs$ to below $Rs$. On the portion between the last
upper and first lower values there is equality in
\eqref{e:average-phase} with $s\le T h_j\le C K_0 R s$.
Apply Lemma~\ref{l:average}. If $M\ge Gm$ this handles
the whole range by replacing $s$ by $\min(s,M/G)$ and
reducing $\delta$.

If $M<Gm$ use $s_0=m$ and the periodic circuit, taking
the golden circuit in the full graph. Now
$ca^\theta s_0\le D_T\le C_{a,G}s_0$ on all enlarged
averaging balls. Start the lemma at \eqref{e:depth-band},
so the same exceptional angle cost applies. At any
equality $Th_j\asymp s_0$ by the clamp. Just before each
change by subtraction the next spectrum $A_1$ already
dominates at the fixed slice $t_*$ of the strip, with
$|D_1|$ bounded below on a smaller overlap. Thus at late
$T$ the ratio of the initial weighted volume to that
term is $O(e^{-cT})$. At the retained points
\eqref{e:local-phase} or the single term estimate gives
$H_T\le h_1+O(e^{-c s_0}/T)$, hence the same for the
average after reducing $c$. But $h_0[\tau]-h_1\ge
c e^{-4|\tau|}$. For small $\delta$ we therefore have
$J\ge1$ before each such change. Without equality $J$
would decrease strictly on every edge for more steps
than its initial bound. This gives the desired equality
and proves \eqref{e:range-peak} after the bounded scale
conversion. The curvature assertion follows from
Lemma~\ref{l:read} and the geodesic construction of
Theorem~\ref{t:disk}.
\end{proof}
\section{Exact crossings on a common slice}\label{s:slices}

For a prescribed phase it is useful to measure from
the exact time of equality of the two volume weights,
\[
      t_j^0=\frac{1}{2p_j}\log|D_j/D_{j+1}|.
\]
By \eqref{e:peak-time} this changes the centre of an
ordinary comparison by exponentially little in normalized
time. The event at a specified time in the next theorem
is measured on the normal line of the initial label.

\begin{theorem}\label{t:slices}
Given $0<\epsilon<1$ and $0<\zeta<1/2$, take the directed
circuit or the family of central arcs described below as
$\Gamma$. One may also prescribe finitely many Lipschitz
functions $\tau:E_A\to\mathbb R$.
At sufficiently high fixed finite order, for each datum
there is a set of times $E$ with
\begin{equation}\label{e:time-content}
       \mathcal H^\epsilon_\infty(E\cap[T_0,\infty))
                             \le e^{-cT_0^\zeta}
\end{equation}
for large $T_0$. For every sufficiently late $\lambda$
outside $E$ and every $m(\lambda)\le s\le M(\lambda)$
there is a compact set $Y$ of labels in one chart for
one ordinary step $A_j\to A_{j+1}$ with
\begin{equation}\label{e:slice-crossing}
 \begin{gathered}
 \sup_{y\in Y}\dist(y,\Gamma)\le e^{-cs},\qquad
 \mathcal H^{1+d_A}_\infty(Y)\ge e^{-Cs},\qquad
                   \dim_H Y=1+d_A,\\
 D_\lambda\asymp p_j\lambda\asymp d_{j+1}\asymp s,\qquad
                       \SI(\lambda)\in(-\infty,0),\\
 |\partial_t\Im\SI(\lambda)|\ge c p_j,\qquad
              |\partial_x\Im\SI(\lambda)|\ge e^{-Cs}.
 \end{gathered}
\end{equation}
Here $x$ is a coordinate in the level disk. The comparison
holds to exponential accuracy for at least $cs$ normalized
time on both sides. All subsequent finite exits are
ordinary, with the curvature record on a single geodesic.
For the same times one may choose a separate $Y$ for
equality of the weights and for each prescribed phase
$p_j(\lambda-T_{\rm in}-t_j^0)=\tau(F^j u)$,
with spatial transversality of the corresponding level.
\end{theorem}

In particular for any sequence $\lambda_i\ge i$ these
conclusions hold eventually at $\lambda_i+\alpha$ except
for a set of shifts $\alpha\in[0,1]$ of dimension at
most $\epsilon$. Translate the covers in \eqref{e:time-content}
and sum. The distinction between a single label and a
single time is essential here. A fixed label may already
have reached its last Kasner state.

\subsection{Specifying the step on a line}

We first give the version for a fixed compact interior
segment of a retained line of Theorem~\ref{t:select}.
Take $p=p_{n-1}$, $p^0$ its value at a reference point
and $q=p/p^0$. On the line this ratio is independent of
$n$, with $0<q_-\le q\le q_+$. There are constants
$B,a,\alpha,\delta,c>0$ such that for large $S$ the test
\begin{equation}\label{e:line-test}
       \sup_I|D_n|\ge e^{-\alpha S},\qquad
       \sup_{I_0}|D_n|\le e^{-BS},\qquad
       I_0\subset I,\quad |I_0|\ge2e^{-aS}
\end{equation}
on a closed subinterval $I$ has the following consequence.
Prescribe one phase $|\tau|\le\delta S$ per index $n$.
Outside a common subset of $[S,2S]$ of $\epsilon$ content
at most $e^{-cS}$, for every such $n$ and $I$ the time
$t=r/p^0$ after entry is realized transversely in $I$
by each of the following events on an ordinary transition
to $A_n$, possibly at different labels.
\begin{itemize}
\item equality of the two weights and the prescribed phase,
\item the negative real crossing of $\SI$, and also its
crossing of $(1,\infty)$ if $1<u_{n-1}<2$.
\end{itemize}
The depth, comparison lengths and subsequent ordinary
history are as in Theorem~\ref{t:slices}. A zero with
all derivatives through order $J$ vanishing supplies
the small interval if $a(J+1)>B$ with a one-sided margin.
In Theorem~\ref{t:forced} this applies to \emph{every}
$l<n\le h$ between the two patches, with total exceptional
$\epsilon$ content after absolute time $T_0$ at most
$Ce^{-c'T_0}$ on the fixed line, by summing the finitely
many rescaled dyadic estimates.

\begin{proof}
We detail the estimates that also allow $n$ to vary with
the time. On points passing the derivative tests for
$\kappa S\le v\le D S$ with $\kappa$ small and $D$ large,
in the band
\begin{equation}\label{e:cross-band}
             e^{-(B+2)S}\le |D_n|\le e^{-\alpha S/2}
\end{equation}
we have
\begin{equation}\label{e:cross-depth}
 c_1\log(1/|D_n|)-C_1\kappa S\le d_n
       \le C_1\log(1/|D_n|),\qquad p^0t_{n-1}^0\asymp d_n .
\end{equation}
The upper bound follows from $R_n\ge D_n^2$.
A term of $R_n$ has modulus at least $e^{-C d_n}$.
Its meeting index is at least $n$ so the proof of
\eqref{e:prefix-value} gives the lower bound. All needed
indices are $O(\log S)$ by the large value in
\eqref{e:line-test}. The first ordinary mark on the
original path occurs by $C\kappa S$, before this step,
and the tests give ordinary comparisons through departure
depth $c_2DS$. This proves the last estimate by
\eqref{e:peak-time}. The constants in \eqref{e:cross-depth}
precede $B,D$.

By \eqref{e:ratio} the unique nearby actual crossing
satisfies
\begin{equation}\label{e:cross-phase}
 \begin{aligned}
 p^0 t_{\rm W}&=p^0 t_{n-1}^0+\tau/q+O(e^{-cS}),\\
 2\tau&=\log\frac{u+1}{u-1}+
 \begin{cases}
  \operatorname{arctanh}(1/(2u))&\SI<0,\\
  \operatorname{arctanh}(u/2)&\SI>1,\quad 1<u<2 ,
 \end{cases}
 \end{aligned}
\end{equation}
where $u=u_{n-1}$. The two time slopes of the imaginary
part have opposite signs and are bounded below in
modulus in normalized units by Lemma~\ref{l:read}.
On each retained interval in the band take the continuous
function $f=p^0t_{n-1}^0+\tau/q$ for a phase, or
$f=p^0 t_{\rm W}$ for a crossing. For every fixed required
$k$ one has
\begin{equation}\label{e:time-jet}
                           \|f\|_{C^k}\le e^{C_k S}.
\end{equation}
For the phase use the determinant lower bounds. For the
actual crossing use the label derivative costs through
accumulated normalized length $O_B(S)$ and implicit
differentiation. The normalized Weyl denominator is
bounded away from zero and $1/p\le S^C$ up to a constant.
The exponent can be taken independent of $D$.

The line proof of Theorem~\ref{t:select} up to $DS$
excludes at most $e^{\gamma S}$ intervals of length at
most $e^{-\lambda_0 S}$ for any small fixed $\gamma>0$,
$\lambda_0$ fixed first. Indeed take the subdivision
exponent in that proof below $\gamma/(3D)$. Beyond
$DS$ the failures have a cover of total $\epsilon$
powers at most $Ce^{-b_2 DS}$ with $b_2$ fixed before
$D$. Subdivide the full segment at length
$e^{-\gamma S}$, approximate $D_n$ to $e^{-(B+4)S}$
by fixed degree Taylor polynomials and, on the finite
test remainder, cut their moduli
to $[e^{-(B+3/2)S},e^{-3\alpha S/4}]$. This leaves at
most $e^{2\gamma S}$ closed intervals satisfying
\eqref{e:cross-band}, including every retained point of
$e^{-(B+1)S}\le|D_n|\le e^{-\alpha S}$.

Only $O(e^{2\gamma S})$ choices of $I$ need be tested.
Indeed on the full segment take the closed polynomial
pieces where the modulus is at least
$\tfrac34 e^{-\alpha S}$ or at most $2e^{-BS}$, merging
touching pieces of each kind. There are $O(e^{\gamma S})$
of each. Every admissible $I$ contains a facing endpoint
of a large piece and the nearest $2e^{-aS}$ of a small
piece containing $I_0$. Use their closed span. The fixed
factors lost in \eqref{e:line-test} are harmless below.

To reach any $r\in[S,2S]$ approximately, slide an interval
of length $2e^{-aS}$ in $I$. Put
\[
 P=D_n e^{2qr-2\tau},\quad Q=D_{n-1},\quad
             M=\sup |P|,\qquad M'=\sup |Q|
\]
on that interval. Choose $\alpha<q_-/8$, $\delta<q_-/4$.
At the large value $M>M'$, while on $I_0$ one has
$M<e^{-BS/2}$ for $B$ sufficiently large. At the first
$M=e^{-BS/2}$ one already has $M<M'$. Indeed approximate
$P/M$ after rescaling by a fixed degree polynomial to
$e^{-2S}$, using degree greater than $(B+10(1+q_+))/a$.
On a fixed fraction of the interval $|P|\ge M/2$.
Take a retained point there, with $a<\lambda_0/8$ and
$\gamma$ small. By \eqref{e:cross-depth} the equality
time in reference units exceeds $3S$ for large $B$,
hence $|Q/P|>2$.

Thus $M=M'\ge e^{-BS/2}$ somewhere earlier. Approximate
both normalized functions by polynomials and apply
\eqref{e:tune} with $z=e^{-\rho S}$, $\rho$ small.
On an interval of length at least $e^{-(a+2B'\rho)S}$
both moduli exceed $M e^{-2B'\rho S}$ and
$|\log|Q/P||\le Ce^{-\rho S}$, where $B'$ is the
polynomial exponent. Take $2B'\rho<\min(1,\lambda_0/4)$.
This interval is within the narrower band and has a
retained point. By \eqref{e:cross-phase} the union of
the time images is $e^{-\mu S}$ dense with $\mu>0$
chosen before $\gamma$.

There are at most $1+e^{2\gamma S}$ gaps per span, each
of length at most $2e^{-\mu S}$. Take $4\gamma<\epsilon\mu/2$.
The image of the later failures costs at most
$Ce^{(\epsilon C_1'-b_2D+2\gamma)S}$ by \eqref{e:time-jet}
with first derivative exponent $C_1'$. Take $D$ large.

We also remove the images of points of small spatial
derivative. In \eqref{e:time-jet} take $k>1/\epsilon$
and $h=e^{-HS}$ with $(k\epsilon-1)H>\epsilon C_k+3$.
On each segment of length at most $h$ take the Taylor
polynomial $P$ of degree $k-1$. Where
$|f'|<e^{C_k S}h^{k-1}$ one has $|P'|\le Ce^{C_k S}h^{k-1}$
on a union of boundedly many intervals, each with image
length at most $C'e^{C_k S}h^k$ by Taylor's theorem.
There are $O(e^{HS}+e^{2\gamma S})$ segments.
The additional content is exponentially small and
$|f'|\ge e^{-CS}$ at the remaining preimages.
Summing over the events and $O(\log S)$ indices gives
the asserted common exceptional set.
\end{proof}

There is also a version without any exceptional time for
a peak to exponential precision. Suppose $D_n$ vanishes
on an interval at one end and is nonzero at the other.
For each sufficiently large $t$ and any $\eta>0$ the
peak of this step satisfies
$p(z)|t_{*,n-1}(z)-t|\le e^{-c p(y)t}$ throughout
$B_\Lambda(y,e^{-\eta p(y)t})$ for some $y$ on the segment,
with $d_n\asymp p(y)t$. Here one may fix the finite order
before $n$. To see the uniform choice of scale, slide
the interval of radius $e^{-\theta S}$ and take the maxima
$M_i$ of $|D_i|e^{-h_i t}$ there for $0\le i\le n$.
Orient the segment from a point inside the zero interval
to one with $D_n\ne0$. Then $\max_{i<n}M_i-M_n$ is positive
at the first centre and negative at the last, since $h_n$
is the smallest height. Also $S+\log\max M_i$ is negative
at $S=c_n t$ and positive at $S=C_n t$ for sufficiently
small and large constants, using $|D_0|\asymp1$. Add the first
function to the centre and subtract the second from $S$,
projecting back to the rectangle. A Brouwer fixed point
gives $\max_{i<n}M_i=M_n=e^{-S}$.

Now $S\ge h_{n-1}t-O(1)$, so $|D_n|\le e^{-cS}$,
and $|D_n|\ge e^{-2S}$ when its normalized weighted term
is at least $e^{-S}$. The finite test and \eqref{e:ball-values}
can be secured at some centre in every interval of length
$e^{-\sigma S}$ for sufficiently small $\sigma$ by the
one-scale polynomial selection. Use $\theta<\sigma/4$.
Taylor approximate the normalized terms to $e^{-2S}$
on the sliding interval using degree above $4/\theta$.
If an earlier maximum were attained by $j<n-1$, both it
and the last term would be bounded below on a common
fixed fraction by polynomial compactness. At a selected
point there \eqref{e:peak-time} places $t$ after the
preceding midpoint, since the peak is at most a bounded
normalized time ahead. But \eqref{e:dominance} at that
midpoint makes the $j$ term exponentially small relative
to $n-1$ ever after. Thus $n-1$ attains the maximum.
Use \eqref{e:tune} with sufficiently small exponential
rate, choose a centre in the resulting interval and
transfer the log ratio by \eqref{e:ball-values}. Since
$p(y)t\asymp S$ by \eqref{e:cross-depth}, choosing the
ball exponent small first gives the assertion.

\subsection{Keeping two transverse parameters}

\begin{proof}[Proof of Theorem~\ref{t:slices}]
Use a short transverse arc $x=0$ in a rectangle at each
vertex. Join the centres across each edge by a regular
path in the level disks, starting and ending with straight
positive $x$ segments. Smooth the corners in the open
overlaps. Self intersections are harmless. Extend into
a narrow strip on each side with coordinate $z$, using
$(x,z)$ in the first collar and $(x-1,\pm z)$ in the
last. Choose the sign for the same transverse side along
the arc and interpolate the transverse tangent in the
collar, shrinking width for regularity. The local angle
coordinates give this construction on a small cylinder.
Subdivide finitely and use common width. Thus at fixed
offset one follows any directed word with only sign
changes of $z$. Each piece uses coordinates
$(F^i u,\pm z,x')$ with $x'$ a translate of the path
coordinate. All finite order costs use the fixed local
charts. Use the union of the central arcs or a periodic
path as $\Gamma$.

Work on $[T,2T]$. Since $D_\lambda\asymp D_T$ there,
use dyadic scales $s$ in $[m(T),M(T)]$ including both
ends. Use $S=\min(s,M(T)/G)$ in the wide case of
Theorem~\ref{t:range} and $S=m(T)$ in the narrow case.
With $r=e^{-a S}$ choose the same paths, keeping a
closed initial cylinder $U$ and offsets $|z|\le r^2$.
Their central parts stay within $O(r^2)$ of $\Gamma$
and the needed endpoints have this accuracy. Their
parameter probability is the conditional measure of
$\mu\,\dd z$ on this product, where
$\mu(U)\ge\exp(-C_1aS-O(\log(2+T)))$ as before.

Take averages of $H_\lambda$ on the same parameter
intervals of radius $r$ in every overlap. Use the bounded
phase $\tau_j$ from \eqref{e:cross-phase} for the negative
crossing at angle $F^j u_{\rm box}$, or evaluate a
prescribed phase at that angle. It is constant along
the line. The thresholds shift by one exactly.
The argument with $J$ in Theorem~\ref{t:range} applies
provided the line tests hold except on exponentially
small relative lengths. At each required equality
the full interval satisfies
\[
           c_0 a^\theta S\le D_\lambda\le C_{a,G}S
\]
by \eqref{e:near-depth}, and this holds throughout the
path in the narrow case.

To obtain the tests start at $l_0=\lfloor\kappa a^\theta S\rfloor$.
For each $l\ge l_0$ equation \eqref{e:section} excludes
in angle and then in offset at most $e^{\gamma_0 l}$
intervals of length $e^{-b_0 l}$ for fixed $b_0$ before
$\gamma_0$. Take $\gamma_0<b_0\min(d_A,\epsilon)/4$.
Pull back by the cylinder estimate in Theorem~\ref{t:range}
and sum. Unnormalized loss is $CS^C e^{-b a^\theta S}$,
hence relatively exponentially small for small $a$.
On each retained path the two interval exclusions in
the preceding proof have bounds $e^{\gamma S}$ intervals
of length $e^{-b_1 a^\theta S}$ through $DS$ and total
$\epsilon$ powers $Ce^{-b_2 DS}$ thereafter. Take
$10a<b_1a^\theta$, $\gamma<a$. This proves the required
small relative length on every averaging interval.
In the narrow case it gives the same strict drop before
each entry change. Thus every time admits an equality.

Apply the polynomial comparison in Lemma~\ref{l:average}
on the interval instead of the disk. Its interpolation
and sign argument work in one dimension and give
\[
 |\log |R_{j+1}/R_j|-2\tau_j|\le e^{-cS},\qquad
 e^{-BS}\le |D_{j+1}|\le e^{-\alpha S}
\]
at some retained point, with $\alpha$ a small fixed
multiple of $a^\theta$. The upper bound uses
$p_j(\lambda-T_{\rm in})\ge c a^\theta S$ and the lower
bound the normalized maximum. Choose $\kappa$ small
relative to this lower depth factor. Apply the cutting
argument in \eqref{e:cross-band} and \eqref{e:cross-depth}
to these points. The images now use the absolute time
functions $f=T_{\rm in}+t_j^0+\tau_j/p_j$ or
$T_{\rm in}+t_{\rm W}$. The change costs only a polynomial
in $S$. Hence the gap and later failure estimates hold
with exponentially small $\epsilon$ content for these
times, choosing $D$ large after $B$.

The same removal of small derivative images gives
$|f'|\ge e^{-CS}$ at the selected points. Implicit
differentiation gives the spatial bound in
\eqref{e:slice-crossing}.

It remains to use one time for many paths. Success is a
closed condition on parameters and time after projection
from compact chart pieces: require all closed derivative
tests from $l_0$ onwards, the enlarged closed band for
$|D_{j+1}|$, $f=\lambda$ and $|f'|\ge e^{-CS}$. For
a crossing use the unique root in a fixed small closed
phase neighbourhood. All these conditions vary continuously
there. Take the finite union over pieces and indices.
Times at which the failure probability exceeds one half
form a relatively open set $V$.

For clarity, cover $V$ by dyadic intervals in $[T,2T]$.
Down to generation $n$ mark the intervals with closure
inside $V$. Compute the least ancestor cover cost upwards,
charging $|I|^\epsilon$ at a marked node and otherwise
the smaller of that cost and the sum of the two child
costs, with zero at unmarked leaves. Distribute the root
cost down the tree up to the respective child capacities,
stopping and distributing uniformly at marked nodes.
This gives a measure $\omega_n$ on $V$ of that mass
with $\omega_n(I)\le C|I|^\epsilon$ on arbitrary intervals.
By the path estimates and Fubini,
$\omega_n(V)/2\le Ce^{-cS}+o(1)\omega_n(V)$.
Let $n\to\infty$ in the increasing costs and stop wherever
the limiting cost equals the node's own charge. These
nodes cover $V$ and cost at most the limiting root cost.
This proves the content estimate.

At every remaining time at least half the parameter
probability succeeds, and one piece and index serve at
least $S^{-C}$. A label ball of radius $\varrho$ serves
unnormalized parameter mass at most $C\varrho^{1+d_A}$
by the inverse coordinate bounds and the pullback estimate.
The successful mass on the piece is at least
$S^{-C}2r^2\mu(U)$. Project the compact success set
to labels. This gives the content lower bound, and
spatial transversality gives the reverse dimension bound
by local Lipschitz graphs over angle and offset.
Sum over the finite events, scales and dyadic $T$,
using $S\ge c T^\zeta$ from \eqref{e:time-depth} to get
\eqref{e:time-content}.
\end{proof}

\subsection{Spatial and temporal windows}

A path across a disk may encounter a spatial transition.
We will need to avoid such encounters by moving the
observation time a little. Both the positions and times
can be localized. Use $J,J_\perp$ of
Section~\ref{s:visible}. As before $t$ denotes time
from entry and $\lambda$ absolute time.

\begin{lemma}\label{l:line-windows}
Fix $B>1$ and a small $a>0$. Use the retained lines
and disks of Theorem~\ref{t:select}, with the same
exceptional dimension bounds. Put $J_1=J$ on a line
and $J_2=J_\perp$ on a disk. At sufficiently high finite
order, in any box of side $e^{-as}$ on the section of
dimension $m$, all events
\[
        s\le D_\lambda\le Bs,\qquad J_m(t)\ge e^{-w},
                   \qquad w_0\le w\le\delta s
\]
lie for large $s$ in boundedly many windows
\begin{equation}\label{e:root-times}
       |x-x_i|\le e^{-g s},\qquad
       |\log(\lambda/\lambda_i)|\le C w/s .
\end{equation}
The centres are independent of $w$ and $g>0$ precedes
$a$. At each integer scale the discarded line offsets
have exponentially small total length.
\end{lemma}

\begin{proof}
We find the centres by translating the polynomial
\eqref{e:twist-polynomial} until one or two of its
coefficients vanish. At an event set $p_0=H_*(t)$.
For large fixed $M$ compare largest terms at times
$t-r/p_0$ for $r=w,Mw,\ldots,M^{2N}w$. There are at
most $N$ candidates by Proposition~\ref{p:sums} and
\eqref{e:time-depth}, choosing $\delta$ small last.
Each can maximize only on an interval, so some $A$
maximizes at successive $r,Mr,M^2r$. Then
$\pi_A(t)\ge e^{-Cr}$ by the bounded rates, with $C$
independent of $M$. Thus \eqref{e:polynomial-rows}
applies to error $e^{-Kr}$ for any required fixed $K$.
Only boundedly many $A$ occur in the whole box. Indeed
at the time of any event all depths there are comparable
to $s$ by \eqref{e:near-depth}. Hence all event times,
and therefore heights, are comparable. Use
\eqref{e:relative-matrix} at the fixed angle.

Write $U_j=e^{\lambda_j t}q_j$ with
$\lambda_j=p(2-j/u)$ and similarly
$\lambda_*=p(2-u)$. On a line some nonconstant coefficient
of $\mathcal P$ has modulus at least $e^{-Hr}$.
On a disk both $|U_*|$ and some $|U_j|$, $j\ge2$,
are at least $e^{-Hr}$. Indeed a constant polynomial
leaves only two neighbours. Dropping either $U_*$ or
all the $U_j$ with $j\ge2$ leaves a list with pairwise
intersecting triples by the calculation following
Proposition~\ref{p:common-rates}.
The lower bounds follow from concentration and polynomial
dependence on entries bounded by $e^{Cr}$. Here $H$
precedes $M$.

Take the direction $3$ and the largest eligible $k$
with $|U_k|\ge e^{-H_k r}$, starting with $H_1\ge H$
and taking each subsequent $H_j$ sufficiently large
after the preceding ones. On the line if only $U_*$
is large use direction $2$, $k=1$, with $U_1$ now
denoting $U_*$. Project the chosen vector $V_i$ onto
the section, as justified below. Flow by this vector
for time $v$. On the disk flow next by the projected
$V_2$ for time $z$. Up to exponentially small errors
the resulting values are
\begin{equation}\label{e:translated-roots}
\begin{aligned}
 U_{k-1}(v,z)&=U_{k-1}+v U_k ,\\
 U_0(v,z)&=\mathcal P(v,0)+z U_* \qquad(m=2).
\end{aligned}
\end{equation}
Here $U_k$ and, on the disk, $U_*$ stay constant to
the same precision. In fact $V_3 U_j=U_{j+1}$,
$V_2 U_0=U_*$ up to errors, with all further or mixed
derivatives exponentially small by the decay preceding
\eqref{e:twist-polynomial}. Derivatives of the frozen
factors upon changing base point have exponentially
small effect by \eqref{e:weighted-jets}.
Take $|v|\le e^{C_k r}$ so the first expression has
opposite signs with margin one on opposite faces,
then similarly $|z|\le e^{C_k' r}$ for the second.
These costs precede $H_{k+1}$, so the neglected higher
terms and their derivatives can be made smaller than
$e^{-10(H_k+C+C_k+C_k')r}$, taking $C_k'=C_k$ on the
line. Take $M$ after all these constants.

For the projection use \eqref{e:log-lift} at scale
$\lfloor s\rfloor$ in angle and then, on the line,
in offset. Include
\[
             G=(D_A,p,(N_j)_j),\qquad N_j=(pD_A)^l q_j
\]
where a fixed $l$ clears all denominators by
\eqref{e:twist-polynomial}. Take these lists for all
spectra through index $C\log s$. Their fixed smooth
bounds are polynomial in $s$.
Subtract the lifts successively to cancel the normal
components. By \eqref{e:weighted-jets} the multipliers
are $O(e^{-g_0s/2})$ for small lift loss and some $g_0>0$.
With $K'$ large in \eqref{e:log-lift} this changes the
derivatives of the moments and ratios by $O(e^{-g's})$.
Indeed $|D_A|\ge e^{-Cs}$ and the additive floor
absorbs the denominators and exponentials. Logarithmic
differentiation of the remaining terms costs just the
lift loss times their size.

For continuation require the masses of $A$ at the two
earlier times $t'=t-Mr/p_0,t-M^2r/p_0$ to retain half
their initial lower bound. At either time all relevant
ratios have bounded $V_i(t')$ derivative by
Lemma~\ref{l:weighted-frame}, hence $O(e^{-cMr})$
derivative along $V_i(t)$ by the factor
$e^{-\mu_i(t-t')}$. The projected derivative is still
exponentially small. By \eqref{e:near-depth} one fixed
band suffices throughout displacements $O(e^{-g s})$
with $g$ small. Summing the squares thus improves the
required bounds strictly for large $w_0$. At $t$ this
gives bounds $e^{CMr}$ on all needed quantities, while
the decaying words cost $e^{CMr-cM^2r}$ by the earlier
of the two times. Thus the stated flow lengths are
allowed and the displacement stays below $e^{-g s}$,
taking $\delta$ small. Integrating the triangular
derivative relations costs only powers of the lengths,
proving \eqref{e:translated-roots}.

On a doubled box replace $N_{k-1}$ and, on the disk,
$N_0$ by Taylor polynomials to error $e^{-K''s}$ in
$C^1$ for sufficiently large $K''$, using fixed degree
above $2+K''/a$. After multiplication by
$e^{\lambda_j t}/(pD_A)^l$ the sign margins persist.
Thus there is a simultaneous zero in the flow rectangle
by the intermediate value theorem or the rectangle
form of Brouwer's theorem. The gradients on the section
are independent there. Indeed on the projected vectors
the derivative matrix in the disk case has rows
$(U_1,U_*)$, $(U_k,0)$ up to the indicated errors.
Consequently these are isolated polynomial zeros.
Their number is bounded by fixed degree, independent
of the event and $w$. At the resulting point $x_i$
we have $|\log|q_k(x_i)|+\lambda_k(x_i)t|\le Cw$.
Since $\lambda_k t\asymp s$, the time from entry
$-\log|q_k(x_i)|/\lambda_k(x_i)$ gives
\eqref{e:root-times}.
\end{proof}

The centres of the windows cannot accumulate too
quickly at a fixed permanent point. In this question
the exponent in the spatial radius can be arbitrarily
small.

\begin{corollary}\label{c:window-exclusion}
Given $\alpha,\epsilon>0$, take sufficiently high fixed
order and retain the sections of Lemma~\ref{l:line-windows}.
At any permanent point $o$ in such a section, with final
spectrum $F$, the following holds for $s=D_T(x)$
sufficiently large depending on $o$.
\begin{equation}\label{e:window-exclusion}
 |x-o|\le e^{-\alpha s}\quad\Longrightarrow\quad
                       J_m(T-T_{\rm in},x)\le e^{-cs}.
\end{equation}
On a retained line write $F_i$ for the $i$th ordinary
successor of $F$, starting with $F_0=F$.
For some $0\le i\le C_\alpha$
the mass outside $F_i,F_{i+1}$ is at most $e^{-c's}$
throughout $|\log(T'/T)|\le\delta'$ in absolute time.
Thus if one thickens the positions with $J_m\ge e^{-cs/2}$
by $e^{-\alpha s}$ in the section, every label in the
limsup as $s\to\infty$ undergoes infinitely many exits.
\end{corollary}

\begin{proof}
By \eqref{e:near-depth} we have $D_T(o)\asymp_\alpha s$,
hence $h_F T\asymp_\alpha s$. There are only finitely
many possible $A$ in the proof of
Lemma~\ref{l:line-windows} by \eqref{e:relative-matrix}.
Use a box centred at $o$ with $a<\alpha$ and take the
Taylor polynomials there. For these fixed indices the
polynomials are now independent of $s$. Their isolated
zeros form a finite set. Yet a failure with $w=\delta s$
would require at one of these zeros
\[
              0<|q_k(x_i)|\le e^{-c_1s},
\]
impossible for large $s$. This proves
\eqref{e:window-exclusion}.

On a line read $F$ at a mark of $o$ of depth comparable
to a small multiple of $s$, with time before $T/2$.
It still dominates at $x$ by \eqref{e:local-index}.
Up to $2T$ all depths are comparable to $s$. Reducing
$\alpha$ in the preceding argument thus gives
exponentially small $J$ on this interval. The lower
envelope of Section~\ref{s:visible} changes only
between neighbours, always by descent, and has bounded
length by the height ratios. At $T$ the mass outside
one or two neighbours is exponentially small as in
that section. If a second mass exceeds $e^{-\eta s}$
for sufficiently small $\eta$, its tie is within
$C\eta T$ since the slopes differ by at least $cs/T$.
At that tie the pair still dominates by concentration
and the bounded rates of the retained terms. Thus the
pair lies on this descending path. The same bounds
preserve exponential smallness of the other mass on
the claimed interval, completing the proof.
\end{proof}

\begin{theorem}\label{t:one-direction}
Given $\epsilon>0$, at sufficiently high finite order
every datum satisfies $J_\perp\le e^{-c d(t)}$ eventually
off a set of labels of dimension at most $1+\epsilon$.
On \emph{each} prescribed disk this conclusion holds
on a hyperplane absolute winning set. Off angles of
dimension at most $\epsilon$, the exceptional set on
the disk has dimension at most $\epsilon$ and the
winning property holds even with deletion of point
neighbourhoods. Thus every translate limit there has
the two symmetries of Proposition~\ref{p:common-rates}.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{l:line-windows} at dyadic depths
$[s,2s]$ with $2a<g\epsilon$. This gives the asserted
dimension on retained disks. In the absolute game on
such a disk start at radius $e^{-as}$, up to fixed
factors. Delete the bounded list of centres in the
current ball and its neighbours successively. For
large $s$ the permitted deletion radii still exceed
$e^{-gs}$ and the round ends before the next depth
scale. This proves the stronger game assertion.

For the full domain use just the derivatives at the
original event before projecting. The two rows
$\dd U_0,\dd U_{k-1}$ on $V_3,V_2$ have least singular
value $\ge e^{-C r}$ as above. They are combinations
of the rows
\[
                   \frac{\dd G_j}{|G_j|+e^{-K's}}
\]
with coefficients of size at most $e^{Cr}$, freezing
the time exponentials. Since the vectors have size
$O(e^{-g_0s})$, the displayed matrix has second singular
value $\ge T=e^{g_0s/2}$. Its restriction to any disk
has norm at least $T$. Thus the tangential polynomial
game in Theorem~\ref{t:select} suffices on every disk,
using just the relative first derivative test.

For the dimension bound apply \eqref{e:rank-cover}
in three dimensions with $\omega<\epsilon g_0/4$.
There are at most $e^{\omega s}T$ balls of radius
$1/T$ per dyadic depth. Summation proves the claim.
\end{proof}

\subsection{Opposite twists at the same step}

For each of the small cylinders in Theorem~\ref{t:disk}
include two more strips between a new pair of boxes,
one of each sign. Traverse the positive strip forwards
and the negative one backwards. The angle returns to
its original value. The two counts of
Theorem~\ref{t:oriented} change their origins in opposite
directions.

As in the strip construction in this section this gives
immersed annuli of prescribed labels
\[
       \iota_u:\RR/\mathbb Z\times[-2,2]\longrightarrow\Sigma,
                        \qquad u\in E_A .
\]
The transverse coordinate closes up because $F$ and
$F^{-1}$ together preserve the normal orientation.
Use the positive pair
$z$ on the $u$ side and recover it on the other side
by undoing the first subtraction. The pairs agree on
overlaps. Thus there is one tree \eqref{e:tree} on the
annulus indexed by matrices acting on $z$, whose scale
can vary with position.

\begin{theorem}\label{t:opposite-twists}
Given $\epsilon,\eta>0$, at sufficiently high finite
order the following holds for every datum and all angles
apart from a set of dimension at most $\epsilon$.
For every sufficiently late $T$, put $m=\min D_T$
on the annulus and take either
\[
 W=w,\quad w_0\le w\le\delta m,\qquad\text{or}\qquad
 W=\rho D_T,\quad w_0/m\le\rho\le\delta .
\]
Within $e^{-cm}$ of any closed curve of nonzero winding
in $|z_{\rm tr}|\le1$ there are two peaks on the annulus
on the same tree edge with opposite signs of twist.
Here $z_{\rm tr}$ denotes the transverse coordinate.
One spacelike graph of observation times over the
immersed annulus works for all these curves, with
$J_\perp\le e^{-W}$ everywhere on it. In particular
for fixed $\rho$ every translate limit from these
graphs, even at varying positions, has two commuting
spatial Killing fields.
At each peak in its own chart the local edge $A\to TA$
and absolute time $\lambda$ satisfy
\begin{equation}\label{e:opposite-twists}
\begin{gathered}
    \pi_A(t)=\pi_{TA}(t),\qquad 1-2\pi_A(t)\le e^{-cW},
     \qquad \operatorname{sgn}(D_A D_{TA})=\pm1 ,\\
    p_A T\asymp D_T,\qquad
           0\le (\lambda-T)/T\le CW/D_T\le\eta .
\end{gathered}
\end{equation}
One may instead shift both times to the past.
The depths at the two positions are comparable.
The homogeneous comparisons have error $O(e^{-cW})$
for normalized times $cW$ on both sides, including the
curvature readings on causal geodesics.

For either sign, the $e^{-cm}$ neighbourhood of its
peak positions in \eqref{e:opposite-twists}, allowing
the edge to vary, contains a curve joining the two
inner boundaries $z_{\rm tr}=\pm1$. On each circle of
fixed $z_{\rm tr}$ except for offsets of dimension at
most $\epsilon$, both peaks on a common edge can be
found on the circle itself for all sufficiently late $T$,
allowing the graph to depend on the circle. At fixed
late $T$ one edge suffices for a set of offsets of
length at least $c/(1+\log T)$.
\end{theorem}

\begin{proof}
Write $N=(N_+,N_-)$. At any common dominant spectrum
the change of entry across the strip of sign $\sigma$,
going from $u$ to $F(u)$, gives
\[
                       N'=N-e_\sigma .
\]
Indeed insert the initial comparison as in the proof
of Theorem~\ref{t:disk}. Its signature is $\sigma$
by \eqref{e:strip-time} and the incoming formula
$f=B_{11}/(4p)+O(e^{-2L})$ on the overlap. Subsequent
signatures agree by the quadrilateral comparison in
Theorem~\ref{t:oriented}, using the same later history.
The identity insertions have zero signature.

Take a rectangular grid of mesh $h\asymp e^{-bm}$
in $|z_{\rm tr}|\le3/2$, periodic in the first coordinate,
with $b$ sufficiently small. We may arrange that all
rows and columns in the finitely many overlapping charts
pass the section tests of Theorem~\ref{t:select} and
Lemma~\ref{l:line-windows} from scale $\kappa m$
onwards, and that all vertices pass the ordinary tests
there. Here $\kappa$ is small. Indeed discard the limsup
of the exceptional angle intervals, pulling back by $F$
where necessary. The bad offsets and then the bad points
on each retained line have total length $O(e^{-c_\kappa m})$.
Shift each row and column independently and uniformly
by up to $h/10$. The conditional density of a crossing
given one line is $O(1/h)$. Summing over $O(h^{-2})$
conditions gives the assertion.

We construct a graph $\lambda=T(1+f)$, $0\le f\le CW/D_T$.
In $[T/2,2T]$ exclude $J_\perp\ge e^{-W}$ everywhere
and $J\ge e^{-W}$ on the grid, using each incident
chart. At each grid vertex also exclude times without
a single strongly dominant ordinary term in each
incident chart. By \eqref{e:local-phase} only one or
two successive ordinary terms are needed there to
exponential accuracy in $D_T$. Thus each vertex excludes
boundedly many intervals of length $O(1/D_T)$ in $f$,
by the slope $4p_j$ of the logarithmic ratio and the
bounded candidate list. The charts then read the same
tree vertex since the ordinary heights have fixed relative
separation and approximate the same negative trace to
arbitrarily small relative error for strong dominance.

Group positions by $s\le D_T\le2s$ at dyadic $s$.
Use Lemma~\ref{l:line-windows} in squares of side
$e^{-as}$ and on the grid lines there, since
$D_\lambda\asymp D_T$ by \eqref{e:time-depth}. Take
the largest required $W$ per group. Choosing one point
$x_i$ in each nonempty window and writing
$d_i=D_T(x_i)$, $l_i=W(x_i)/d_i$, all exclusions are
covered by
\[
           |x-x_i|\le e^{-g d_i},\qquad f\in I_i,
                              \qquad |I_i|\le C l_i ,
\]
with reduced $g>0$ independent of small $a$.
This includes the vertex exclusions. For $b<a/2$
there are boundedly many windows per square.

Take a small $\chi>0$ before $a$ and put a smooth
bump of radius $r_i=e^{-\chi d_i}$ and central value
one at each $x_i$. The intersection graph of their
supports has bounded degree. Indeed for intersecting
supports \eqref{e:near-depth} gives comparable depths
with factor $C_\chi$, so only boundedly many depth
groups meet one support. In each such group all the
neighbouring centres lie within $2e^{-\chi s/C_\chi}$
of $x_i$. Take $a<\chi/(2C_\chi)$.

Colour with $N$ colours and proceed in order. At
colour $j$ add to $f$, initially zero, either zero or
$K^{N+1-j}l_i$ times the bump at $x_i$, choosing the
larger distance from $I_i$ there. For $K$ large this
distance is at least $K^{N+1-j}l_i/3$. All later
contributions together cost less than half this margin
since neighbouring $l_i$ are comparable. The bound
$f\le CW/D_T$ follows by \eqref{e:near-depth} on each
support. Take $\delta$ small last. The same choices
with negative shifts give the past version.

On a support $D_T\ge c\chi^\theta d_i$ by
\eqref{e:near-depth}. Thus $|\partial f|\le e^{\tau D_T}$
for any small prescribed $\tau>0$ by taking $\chi$ small
since $\theta<1$. This gives a spacelike graph by the
optical label bound \eqref{e:label-cost}, since $T$ is
polynomial in depth. In each excluded window the depth
is at most $C_g d_i$ by the same estimate. Taking
$\tau C_g<g/2$, the variation of $f$ there is less than
$e^{-g d_i/2}$, preserving the margin.

Along each grid edge in its own chart normalize the
positive parts of
$\pi_A-1/3$ to sum to one. They give a continuous path
on the graph with vertices $(A,N(A))$ and edges to
$(TA,N(A)+e_\sigma)$. In fact at most two terms survive
and they are neighbours. By concentration the largest
term has a fixed lower bound. If it fails to dominate,
there is a second of fixed positive mass and the remaining
mass is $O(J)$ since the tree has no triangles. Either
surviving term can therefore be made dominant by moving
a bounded normalized time, by the exponential ratios.
The counts are locally constant and the edge sign is
$\operatorname{sgn}(D_AD_{TA})$ by \eqref{e:two-counts}.
Take a finite walk joining the endpoints in this image.
Every traversed midpoint gives \eqref{e:opposite-twists}
and an actual peak by Proposition~\ref{p:isolated}.

Assign to each oriented grid edge the difference of
its end counts in its own chart. Around any grid loop
of winding $l$ the sum is $(l,-l)$ by the two changes
of entry. The walks on the common tree close up, so
each tree edge is traversed equally often in the two
directions. If $l\ne0$, some edge with nonzero net
positive count must also have the opposite net negative
count. The two depths are comparable since the same
pair changes only by a bounded scale factor. Any inner
loop admits a grid approximation within $O(h)$ preserving
winding.

For a specified retained circle include it as a fixed
row. Its intersections still pass the tests for a set
of column shifts of positive probability. The other rows
are unnecessary in this argument. At fixed $T$ it works
off a set of offsets of length $O(e^{-cm})$. Since the
ordinary index is $O(\log T)$ and the list per index
is bounded, the length assertion follows.

Finally for one sign transfer its integer on each grid
edge to the crossing dual edge by a quarter turn. The
sum about every face is zero. Thus at each interior dual
vertex inflow equals outflow. Joining the exterior ends
on each boundary to a single vertex gives net flows
$1,-1$ up to sign. The two vertices belong to the same
component of the nonzero edges by summing over components.
Consecutive edges along a connecting path carry peaks
at distance $O(h)$ from one another. Joining these points
and restricting to the inner annulus proves the claim.
\end{proof}

\readingpart{Analyticity and the geometry of a last passage}
\contentspart{Analytic data and the return of slow frequencies}
\section{Higher derivatives at late Kasner times}\label{s:deep}

From now on keep the finite order open set, entry depth,
labels and reentries fixed. Extra derivatives of a datum
need not be small. They allow us to increase the order
of the observations by waiting sufficiently long.

\begin{proposition}\label{p:deep}
Given any finite $r,M$ and finite relative list, sufficiently
many additional Sobolev derivatives give the comparisons
of Sections~\ref{s:disks} and \ref{s:levels} to order $r$
and error $e^{-Md}$ at sufficiently deep marks, using the
smaller depth $d$. The incident pair has a $C^r$ extension
and the terminal jets exist through order $r$. For smooth
data all these jets are compatible.
\end{proposition}

\begin{proof}
Measure cumulative time $\ell$ in the consecutive incoming
units. Let $E_j$ be the combined $L^2$ norm of the optical
words of length $j$ in $W$, using chart volume. On intervals
where $\cG(k)$ is uniformly positive and the brackets small,
the highest order estimate has rate $C_0-c_0 j$ by the
damping in each slot. The remainder has rate at most
$C_0(1+j)$ and bounded total length per departure by
\eqref{e:residence}. Charts need only change boundedly
many times per departure, since the doubling marks are
readings inside the same wait. A change costs $C_*^{j+1}$
by the Jacobian, constant rotation and units. Given $R$,
the number of changes in time $l$ is $O(1+C_R+l/R)$,
since only boundedly many complete waits have length
less than $R$. Hence for $j\ge m$ sufficiently large
the homogeneous propagator is bounded by
$C_j e^{-c_0 j l/4}$. No increase of the original entry
depth is needed.

The sources are products of two strictly shorter words
of total length $j$. For the shorter take two more
derivatives for the supremum bound using the bounded
optical matrix and inverse, and use $L^2$ on the longer.
The initial low order bounds include $2m+6$ derivatives.
Integration gives uniform bounds successively, and late
bounds depending only on the order and the low estimates
by waiting for the initial terms to decay. In radial
charts integrate the radial equations for the matrix
and chart velocity. In a moving model chart of velocity
$Y$, the optical matrix $P$ obeys
$T_0P=-\cG(k)P+P\,\partial Y$ along labels. The differentiated
equation has the same large order damping, since
$D^j\partial Y$ needs at most $D^{j-1}P$ and the model
derivatives are bounded. This also bounds fixed order
changes between charts.

On a waiting interval of length $c d$ preceding a mark,
use the linear word estimates of \eqref{e:linear-orders}
starting with these high order bounds. The original low
orders are exponentially small relative to a constant
Kasner field there. The factor $e^{\gamma j l}$ at elapsed
time $l$ splits between the two shorter words, so the
same $\gamma$ works at every fixed order. We can thus use
arbitrarily high fixed truncations in Lemma~\ref{l:frequencies}.
The reference velocities remain those of the original
lift. The new finite divisors have a margin by compact
irrationality at sufficient depth. Conversion of the
final tensors to original labels through order $r+1$
costs $C_{\rm list} e^{C_r d}$ with exponent independent
of truncation. Take value precision before differencing.
The earlier signs remain the only ones compatible with
the predictions, by the first omitted order of the old
expansion. Interleaving applies as in \eqref{e:local-index}.
The same nets starting at a sufficiently late dyadic
level give the extensions. Higher truncations give the
same jets because their differences tend to zero even
after conversion. On a permanent tail sum the consecutive
differences with identity relative operation. This proves
the proposition.
\end{proof}

For smooth data this gives a local version of the
square root bound. For each fixed $B>1$, at sufficiently
late $T_1$, uniformly for $T_1\le T_2\le B T_1$,
\begin{equation}\label{e:compact-time-depth}
       D_{T_2}\ge c\sqrt{T_2/T_1}\,D_{T_1}
\end{equation}
with $c$ independent of $B$. Indeed, for waits $i\le j$
with $p_i/p_j\le M$ and $H_i$ sufficiently large,
use \eqref{e:rate-floor} for the finite set of dyadic
$D$ from $2$ to $4M/c_*$. The required derivative
bounds hold at the midpoint of wait $i$ by the same
word estimates as in Proposition~\ref{p:deep}.
The first $D$ covering $\sum_{k=i}^j H_k/H_i$
gives $H_j\ge c(p_i/p_j)H_i$ by \eqref{e:doubling}.
If none covers the sum the same conclusion follows
immediately. For the waits containing $T_1,T_2$ the
unit ratio is at most $CB$ by monotonicity of depth
and \eqref{e:mark-size}. Apply the last bound up to
the wait preceding the second time, as in
\eqref{e:time-depth}.

\subsection{Exceptional positions for smooth data}

For smooth data in the same finite order neighbourhood,
the labels having infinitely many exits but no ordinary
tail have Hausdorff dimension at most two. Moreover,
outside a set of angles of Hausdorff dimension zero,
these labels have dimension at most one in each prescribed
disk, and their complement is hyperplane absolute winning
in that disk.

Indeed fix any $\epsilon>0$. For the squared fields in
\eqref{e:relative-jet} one may use arbitrarily high
fixed $C^M$ bounds, discarding a finite initial set of
indices. Start the construction of Section~\ref{s:levels}
at the depth supplied by Proposition~\ref{p:deep}.
By \eqref{e:level-count} all readings for sufficiently
large indices are still zero there, so the same estimates
and extensions apply. The criterion for an ordinary exit
uses just the comparison at the current wait. Along
every infinite history the relevant indices tend to
infinity. Applying \eqref{e:jet-cover} in three dimensions
gives the bound $2+\epsilon$.

On the disks use \eqref{e:section} in the angle variable
with $\beta=\delta'/2$, $\alpha=\delta'/4$, $K_1>2K$
and $\sigma$ small compared to $\epsilon\delta'$.
Increase $M$ accordingly. Outside an angle set of
dimension at most $\epsilon$ this holds at all large
integer scales for the logarithmic lists. Every failure
of \eqref{e:relative-jet} then forces a tangential
failure with exponent $\alpha$, since the left side
of \eqref{e:section} already exceeds $|F|+e^{-Ks}$.
Apply \eqref{e:jet-cover} in two dimensions to get
$1+\epsilon$. The disk strategy of Theorem~\ref{t:select}
for these same late fields also gives the winning
assertion, adding its angle exceptions. Finally take
$\epsilon=1/j$. Off the \emph{liminf} of the exceptional
angle sets, which has dimension at most zero, arbitrarily
large $j$ apply.

The same argument in Theorem~\ref{t:one-direction} gives
dimension at most one for positions with a translate
limit lacking the two spatial symmetries. Except for
angles of dimension zero the bound on a disk is zero.
Indeed the required static numerators use just a fixed
number of derivatives of the late signed fields, to
which Proposition~\ref{p:deep} applies. Permanent labels
give only Kasner limits.

\subsection{Analytic data of arbitrary initial radius}

\begin{proposition}\label{p:deep-analytic}
For real analytic data, at a sufficiently deep mark of
depth $D_0$, in its ordinary coordinates and units with
central velocity $K$ diagonal, $g(0)=I,N(0)=1,\alpha=1$,
the spatial germ extends to $|x|_\infty\le e^{\gamma D_0}$,
where
\begin{equation}\label{e:large-disk}
 |W-(K,0,0)|+|P-I|+|g-I|+|N-1|\le e^{-\gamma D_0}.
\end{equation}
The real solution need only be given on the original
boxes. With time zero at the mark and any fixed $a>0$,
the central germs on $|\tau|\le D_0^a$ satisfy
\begin{equation}\label{e:imaginary}
 Z(i\tau)=e^{2i\tau\tr K}+O(e^{-cD_0}),\qquad
 Y_{jj}(i\tau)=e^{2i\tau(\tr K+K_{jj})}+O(e^{-cD_0}).
\end{equation}
One may replace $D_0^a$ by $e^{\sigma D_0}$ for sufficiently
small fixed $\sigma>0$. The exponents depend only on the
low order setting.
\end{proposition}

\begin{proof}
The ordered words give, with the preceding homogeneous
rates $\lambda_j$,
\[
 E_j'\le\lambda_j E_j+C(1+j)\sum_{1\le i\le j/2}
                  \binom ji\left(\sum_{h=0}^2 E_{i+h}\right)E_{j-i}.
\]
Indeed one first picks a commutator slot, then distributes
the outer letters. The contractions are of bounded norm
for the combined Euclidean norms, and the two embeddings
are independent of the number of components. Maintain
\begin{equation}\label{e:radius-propagation}
 E_j\le K_0\,j!(1+j)^{-5}\rho^{-(j-m)_+},\qquad
                         0<\rho\le\rho_0 .
\end{equation}
Take $K_0$ from the low order bound, then $\rho_0$ small,
starting with a smaller radius from analyticity. For
$j>2m$ the source divided by the right hand side is at
most $C(1+j)K_0\sum_{i\ge1}(1+i)^{-3}\rho^{\min(i,m-2)}
\le C'jK_0\rho_0$. Increase $\log\rho$ at rate $c_0/8$
on the good intervals up to its ceiling, decrease it
at fixed sufficiently large rate on the rest, and subtract
a fixed constant at changes of chart. Induction works
since $i+2<j$. Total losses in a subinterval of length
$l$ are at most $C_R+Cl/R$. Thus the radius stays positive
and eventually has a lower bound independent of its
initial value.

In the waiting interior of length $T\ge cD_0$ use
$e^{\beta j l}E_j$ as above. The two extra derivatives
only improve the estimate. At the mark
$|D_I W|\le C^{j+1}j!e^{-\beta j T}$ for $j=|I|>0$.
In radial parameters the homogeneous terms are
$(x^i D_i)^j W(o)/j!$, also controlling the real Taylor
remainders. Integrate the radial variation and lapse
equations on an exponentially large polydisk, reducing
the exponent to pay one radius. The density change
$x_1\mapsto\int_0^{x_1}\alpha(v,x_2,x_3)\,\dd v$ with
$\alpha=N^2/\det P$ has derivative exponentially close
to identity, so is invertible on the half disk by
contraction. This proves \eqref{e:large-disk}. At every
finite intermediate time the positive radius likewise
gives a spatial germ, and analytic Cauchy evolution
identifies the consecutive time germs by uniqueness.

Scale the spatial disk to unit size, so derivatives carry
$\delta=2e^{-\gamma D_0}$. Write $W_*=(K,0,0)$ and $L$
for the derivative-free linearization there. Its triangular
blocks $B\mapsto KB+BK,-3\cG(K),0$ give a polynomial
bound for $e^{\pm i\tau L}$. In the variables
\[
     e^{-i\tau L}(W-W_*)=\delta^{1/2}u,\qquad
     e^{i\tau\cG(K)}P-I=\delta^{1/4}v
\]
and rescaled time $\tau/D_0^a$, the nonlinearities and
derivative coefficients on the unit ball are at most
$\epsilon=C(1+D_0^a)^C\delta^{1/4}$. After subtracting
the small initial data use the coefficient majorant
$w_s=\epsilon(1-\sum x_i-Cw)^{-1}(1+C\sum\partial_i w)$
on a smaller disk. Its characteristic solution stays
bounded to time one in both directions. Integrating
$\Omega'=k\Omega$ and $(\log N)'=\tr k$ at the centre
after removing the constant phases gives \eqref{e:imaginary}.
The estimates before and after integration cost only fixed
powers of the time range, giving also the exponential range.
\end{proof}

\subsection{Allowing the order to increase with depth}

For later use suppose the smooth initial data $\mathfrak d$
in fixed coordinates satisfy, for some $\chi>0$,
\begin{equation}\label{e:jet-growth}
     \log(2+\|\mathfrak d\|_{C^j})\le C e^{\chi j}.
\end{equation}
At depth $d$ the constants $C_I$ in \eqref{e:linear-orders}
then have logarithms at most $C_\chi e^{C_*\chi j}$,
$j=|I|$. The same holds in the ordinary coordinates of
that mark for the constants in the spatial derivative
bounds following \eqref{e:linear-orders}. The logarithmic
cost of passing between those coordinates and the
original labels through order $j$ is at most
\begin{equation}\label{e:jet-labels}
        C(j+1)d+C_\chi e^{C_*\chi j}.
\end{equation}
Here $C,C_*$ are independent of the majorant, and the
cost includes changes of units and the lapse and its
inverse.

Indeed multiply the right side of \eqref{e:radius-propagation}
by $\exp F(j)$, $F(j)=C' j^4 e^{\chi j}$. For
$1\le i\le j/2$, $h\le2$ and large $j$,
$F(i+h)+F(j-i)\le F(j)$, already by the fourth powers.
The induction and the exponential weights in a waiting
interior are unchanged. Any bounded initial time can
use the decreasing radius. For ordinary coordinates
use \eqref{e:radial-jets} and the density change.
The product expansions and inversions cost at most
\eqref{e:cost} on scaling out the spatial degree.

To check the dependence on $d$ in \eqref{e:jet-labels},
write $P$ for the Fermi optical matrix in fixed labels,
so $P'=-\cG(k)P$. Estimate $P$ and $P^{-1}$ together
by their two transport equations. In a term of order
$j$ with a positive derivative on $k$, expand by
$\partial=P^{-1}D$. An optical word of length $a\ge1$
on $k$ has exactly $a$ accompanying inverse matrices.
The $a+1$ matrix factors including the transported one
have total ordinary derivative order $j-a$. Induct
with logarithmic bound
\[
      (C_0+C_1j)d+F_1(j),\qquad F_1(j)=C' j^6 e^{C_*\chi j}.
\]
Take $C_0$ from order zero. The source uses
$(C_0(a+1)+C_1(j-a))d$, leaving enough for homogeneous
propagation and integration of cost $Cd$ if $C_1$
is large. Its other matrix costs add to at most
$F_1(j-a)$. The difference from $F_1(j)$ pays for
the optical word and the $O(j\log(j+2))$ logarithmic
cost of the product rule, increasing $C_*,C'$.
Use also $(\log N)'=\tr k$ and the radial coefficients
$(x^i D_i)^j\mathrm{id}/j!$ of the label map.
In composition and inversion the number of matrix
factors and the sum of derivative orders per monomial
are $O(j+1)$ by the chain rule. This proves
\eqref{e:jet-labels}.
\section{Continuation of the four geometric quantities}\label{s:complex}

There is a difficulty with using a long Kasner interval to
decide if oscillations continue. Even knowing every fixed
order of the spatial expansion leaves open whether a very
slow exponential has zero coefficient. In the analytic
problem we can follow individual coefficients around a
spatial return. We first construct them on independent
Cauchy data. This freedom will let us resolve even exact
coincidences of frequencies.

Use Section~\ref{s:polynomials} with complex data
$f=(\ell,C,\nu,p)$ at density one. Write $F_t^0$ for
translation of the lengths by $t\nu$, $F_t$ for the
Hamiltonian evolution and $\cA_L$ for a row of
\eqref{e:four}. Let $\mathcal I=\mathcal N^{-1}$.
Subscript $[m]$ denotes truncation through root height
$m$, the sum of the three root coefficients. We write
\begin{equation}\label{e:analytic-table}
 \cT_{[m]}(t;f)=\sum_{\substack{\mu-L\in Q_+\\
                    {\rm ht}(\mu-L)\le m}}
       e^{2\mu(\ell+t\nu)} A_\mu(F_t^0 f).
\end{equation}
In this section and the next several, $\cT$ denotes this
finite sum. Write $\mathcal B=\exp P(\log R)$ where $P$ is
a fixed positive polynomial which may increase between
estimates. At a large scale $R$ take a real future null
velocity $v_*$ of norm at most one. Require that the
nonzero primitive divisors of Lemma~\ref{l:divisors}
through height $R^8$ have modulus at least $R^{-30}$
there. On a complex spatial polydisk of radius at least
$\mathcal B^{-1}$ assume
\begin{equation}\label{e:deep-section}
 \Re \rho(\ell)\le-cR\quad(\rho=a,b,c),\qquad
 |\ell|\le R^{3/2},\quad |C|+|p|\le\mathcal B,\quad
                         |\nu-v_*|\le R^{-2000}.
\end{equation}

\begin{lemma}\label{l:complex}
On interior disks, for $1\le m\le2R^5$ and $\Re t\ge0$,
$|t|\le R^{600}$, the initial germs continue with
\begin{equation}\label{e:complex-error}
\begin{split}
 \cA_L(F_t f)&=\cT_{[m]}(t;\mathcal I_{[m]}f)
                             +O(e^{-c'R(m+1)}),\\
 \cA_L(F_t\mathcal N_{[m]}f)&=\cT_{[m]}(t;f)
                             +O(e^{-c'R(m+1)}).
\end{split}
\end{equation}
Both substitutions differ from identity by $O(e^{-c'R})$,
and either composition by $O(e^{-c'R(m+1)})$.
The estimates allow a fixed left margin in time. They
also hold for $0\le\Re t\le R^{550}$, $|\Im t|\le H$,
where $H\ge R^{600}$ is at most a fixed power of $R$,
if $|\Im\nu|\le H^{-5}$.
\end{lemma}

\begin{proof}
We record the growth in height. At height $n$ the
number of factors, the total differentiation order
and the sum of denominator powers in a monomial are
$O(n+1)$. The sum of absolute numerical coefficients
is at most $(C(n+1))^{C(n+1)}$, with velocity forms
kept as linear factors. Indeed in the recursive
substitution each nonlinear node spends positive
height, introduces at most two spatial derivatives
and uses the homological inverse at most twice.
Every nilpotent differentiation in that inverse
consumes a positive length derivative supplied by
the equation or by a spatial differentiation.
Thus their total number is $O(n)$ as well. Expanding
an exponential spends positive height for each child.
At each operation there are polynomially many choices
of factors, weights and multiplicities. In formal
inversion the heights of the inserted nonlinear terms
sum to $n$. Their differentiations of the child terms
are counted once at the parent, and each further child
in an inverse power adds one to the denominator power.
This gives the same bounds for $\mathcal I$.

Through $R^7$ the coefficient cost is therefore at most
$\mathcal B^{n+1}$ by Cauchy's inequality, including
the time polynomials. To use the estimate before
algebraic cancellation, vary just the velocity value
by $zd$. Choose a real unit vector $d$ on which all
nonzero integral forms up to height $R^8$ have modulus
at least $R^{-40}$ by deleting $O(R^{24})$ thin bands.
In $[R^{-60},2R^{-60}]$ take a radius at distance at
least $R^{-100}$ from the moduli of all their zeros.
On this circle the raw divisors are at least $R^{-140}$.
The actual poles are outside by \eqref{e:extreme} and
the divisor argument there. Apply the maximum principle
to the coefficients before restoring the exponentials.
For the latter, causality gives growth at most
$\exp(C(n+1)|t|R^{-2000})$ in the first range. In the
second use the separate real and imaginary bounds.
Each root factor on the initial slice gains $e^{-2cR}$.

We justify a bound on the true Cauchy series at
\emph{all} heights. At the observation point replace
the three initial root exponentials by independent
variables $z_\rho$, keeping their spatial ratios fixed.
First divide out $e^{2L(\ell)}$. The coefficient
$B_\gamma$ of multi-degree $\gamma$ is entire in time
by successive integration of the free triangular system.
For generic real central $\nu$, formal conjugacy writes
it as an exponential polynomial with frequencies
$2\mu(\nu)$, $L\le\mu\le L+\gamma$ in root order and
$\mu$ future causal. Indeed substitution of the inverse
only adds initial degrees. Let $d_\gamma$ be the maximum
over these allowed frequencies.

Let $K$ bound the initial norms and inverse radius.
For $T=1+|\tau|$, at $t=i\tau s$, $0\le s\le1$, use
spatial scale $\sigma=c/(K^2 T)$ about the centre.
The exponentials along the free motion divided by
$z_\rho$ are bounded there, since the central velocity
is real. Subtract the free motion, measure the velocity
correction in units $\epsilon/T$, and adjoin the first
scaled derivatives of the position corrections.
The system is first order, affine in spatial derivatives,
since the curvature is linear in second derivatives
and the position equations are algebraic. On fixed
disks its coefficients are $O(\epsilon)$ if
$|z_\rho|\le(C_\epsilon KT)^{-C}$. The free part only
contributes the scaled velocity and its derivative,
and every remaining term contains a root exponential.
The scalar majorant in Proposition~\ref{p:deep-analytic}
and Cauchy's inequality give, for $n={\rm ht}(\gamma)$,
\[
                 |B_\gamma(i\tau)|\le(CKT)^{C(n+1)}.
\]
Divide by $(1+t)^{C'(n+1)}\exp(d_\gamma t+
\delta\sqrt{1+t})$ in the right half-plane. On the
outer semicircle the finite exponential polynomial
gives decay as its radius tends to infinity for each
$\delta>0$. Let $\delta$ decrease to zero. Continuity
gives the resulting polynomial bound times
$e^{d_\gamma\Re t}$ for every real central velocity.
A bounded left margin follows by the same argument
on the left with the minimum frequency.

For real central velocities within $2R^{-610}$ of $v_*$
this costs $\mathcal B^{n+1}$ in the first range.
In a complex ball of radius $1/2$ reduce the three
$z$ radii by $e^{-CR^{600}}$ in the majorant, integrating
on a straight time segment. The logarithmic bound is
then $C(n+1)R^{601}$. In the complex direction of the
imaginary part take a half disk of radius $R^{-610}$
about the real part. The harmonic measure of the arc
is $O(R^{610}|\Im\nu|)$ at the desired point. The
two constants theorem preserves the first estimate.
For the second range take radius $H^{-1}$, crude
logarithmic bound $C(n+1)H^2$ and arc measure $O(H^{-4})$.
These arguments apply pointwise on interior spatial
disks and hence give joint continuation by normal
convergence.

Finally multiply all three initial exponentials by a
common $z$. After removing the leading factor, both
sides in each comparison are bounded by $\mathcal B$
on $|z|\le e^{cR/2}$. Substituted length changes enter
the leading exponential as ordinary analytic corrections,
and $|t|$ times the velocity correction is exponentially
small. The Taylor coefficients through degree $m$ agree
by formal conjugacy. The remainder at one gives
\eqref{e:complex-error} and the assertion on compositions.
\end{proof}

On slightly smaller domains these estimates have
Lipschitz cost at most $\mathcal B$ by Cauchy's
inequality. To recover triangular data at the initial
time from the four rows, use $X_{33},Y_{11},Z$, then
the ratios in the first two of those rows, and finally
the diagonal and lower part of $CM C^{-1}/Z^2$.
The three principal scalars are $e^{2L(\ell)}$ times
$1+O(e^{-cR})$ on the free expansion. Recovery thus
costs at most $e^{C R^{3/2}}$ for errors below
$e^{-R^2}$, choosing logarithms near the free values.
\section{Reaching a later Kasner section in complex data}\label{s:flags}

Write $f(U)=(U,-1-U,-U(1+U))^t$, with all digits of
$U$ bounded. In the remainder of the analytic construction
$f$ without an argument also denotes a free field.
For $r$ large put
\begin{equation}\label{e:line-start}
 \begin{gathered}
 v_0=f(U)/r,\quad d=r/(U(U+1)),\qquad e=Ud,\\
 A=(0,-d,-e)^t-de\,v_0,\qquad
 \ell_*=(0,-d,-e)^t-\delta_*rd\,v_0 .
 \end{gathered}
\end{equation}
Here $\delta_*>0$ is sufficiently small. The three roots
at $\ell_*$ are below $-cr$. Both $A,v_0$ are null with
$\langle A,v_0\rangle=-1$, for the form $\mathsf G$.
We first locate cuts through the line $A+s v_0$ reflected
without translations.

At a hit of the curvature plane, name the last two axes
by their velocities. The same formulas hold with
$U,r$ replaced by $u,R$, $d=R/(u(u+\xi))$,
$e=u\xi d$, starting with $\xi=1$. The three positions
at $s=de+Rh$ after the hit are
\[
              -uh,\qquad -d+(u-1)h,\qquad -e-u(u-1)h.
\]
At $h=d/(u-1)$ the other depths are $ud/(u-1),e+ud$.
Subtract one from $u$ and add one to $\xi$ if $u>2$.
Otherwise invert both new parameters and multiply $R$
by the square of the new $u$. This proves the rule by
substitution. At era $j$ write $R=rD_j$, so
$D_j=\prod_{i=2}^j u_i^2$ for the era entries $u_i$.
At each era entry choose $h\in[\delta d,2\delta d]$
so that the positions are below $-cR$ and their gaps
exceed $cR$. The slopes are uniformly separated,
so only three short intervals need be deleted.
Permute at a hit for the next incident velocity and
sort at the cut. Let $W$ be the resulting word in
velocity matrices. We have
\begin{equation}\label{e:radial-word}
 |W|+|W^{-1}|\le C D_j,\quad |Wv_0|\asymp R^{-1},
 \quad |WA|\asymp R,\qquad s_*\asymp R^2
\end{equation}
at the chosen cut $s_*$. Indeed the two linear forms
giving the Euclidean remainders have coefficients
$O(\sqrt{D_j})$ by the determinant identity, opposite
slopes and remainder sizes $\asymp1/\sqrt{D_j}$.
Use their quadratic products for $W$ and invariance of
$\mathsf G$ for the inverse. The same bound from era $i$
to $j$ is $C D_j/D_i$, including bounded partial eras.
The velocity divisors in Lemma~\ref{l:complex} are
admissible for every prefix. For an integral row
$\beta$, its evaluation on $f(U)$ is an integral
quadratic of discriminant $2\beta^2$. A negative
discriminant gives a lower bound $c/(1+|\beta|)$
by completing the square. A zero discriminant or a
reflected coordinate or gap gives the same bound by
the bounded digit estimate for the rational factors
(use the product of their heights). Transforming the
row back costs at most $CR$, and division by $r$
still leaves the required margin. No condition on
other coincidences of frequencies has been imposed.

\subsection{Polynomial control of the translations}

For each prefix of the completed word put
$b_\rho=2\rho(\nu)$ just before the corresponding letter.
Start $T_a,T_b,T_c$ at one, changing only the entry of
the active root by
\begin{equation}\label{e:flags}
 T_a^+= k_a T_b/T_a,\qquad
 T_b^+= k_b T_a T_c^2/T_b,\qquad
 T_c^+= k_c T_b^2/T_c .
\end{equation}
Then $T_c,T_b(1,q,\chi),T_a(qw-\chi,-w,1)$ have
polynomial components in the original jets. To see
this, start with zero lengths and first divide each
right side by $b_\rho$. The resulting entries are the
signed determinant, its product with the first row
and the cross product of the first two rows as in
\eqref{e:signed-adjacent}, taking the indicated
components. This follows from the length shifts and
triangular factorization. Hence only velocity factors
can occur as denominators, also after restoring the
$b_\rho$. At the general point of each such hyperplane
the successive $k_\rho$ are units. Indeed the single
specialization
\begin{equation}\label{e:flag-test}
 q=x,\quad \chi=w=p_\chi=0,\qquad p_q=p_w=1,
              \qquad \nu\ \text{constant}
\end{equation}
gives $k_a=k_b=k_c=1$ throughout, for all velocities.
The original recurrence thus removes all remaining
denominators. With weights $1,2,3$ on
$\partial_y,\partial_z,\partial_x$, $1,1,2$ on $q,w,\chi$,
$4$ on $\nu$ and $3,3,2$ on $p_q,p_w,p_\chi$, each
entry is homogeneous. If $\mathsf R$ has rows $a,b,c$,
$H=\mathsf G^{-1}\mathsf R^t$ and $\mathsf R v=(3,3,4)^t$,
the vector of weights of the three $T$'s satisfies
$H\,{\rm wt}(T)=(I-W)v$ by \eqref{e:flags}.
In particular degrees are $O(D_j)$ and no derivative
higher than twice the word length occurs.

Here are estimates relating small polynomial values to
the individual translations. We include the calculation
since the translations themselves need not be defined
at a given real input. Denote the canonical form in
Section~\ref{s:polynomials} by $\Theta$ and put
\[
 \mathcal H=\tr(\mathcal V^2)-(\tr\mathcal V)^2-Z\Scal_g,\qquad
 \mathcal M_i=\partial_j(\mathcal V-I\tr\mathcal V)^j{}_i
                                  -\Theta(\partial_i f)/2 .
\]
The free constraints $\mathcal H_0,\mathcal M_0$ use
$\langle\nu,\nu\rangle$ and the mixed matrix with
only the lower triangle in $C$. They are invariant
under completed reflections. At a swap the coordinate
mixed matrix and $\Theta$ are unchanged. At $c$ use
the relabelling action with derivative $P$ and positive
determinant $m$,
\[
 CP=L\widetilde C,\qquad
 \widetilde\ell_i=\ell_i+\log|L_{ii}|,\qquad
 \widetilde{\mathcal V}_0=mP^{-1}\mathcal V_0P ,
\]
where $L$ is lower triangular and velocities here are
densities. Expanding $\delta(CP)(CP)^{-1}$ shows that
$-2\int\mathcal M_0(Y)$ generates this action, by
integration by parts in $\partial Y$. The free energy
and the energy with $e^{2c}k_c^2/2$ added are densities
of weight two, since $\widetilde k_c=m k_c/L_{11}^2$.
Thus the derivative of this generator along either
flow is determined by the same Lie derivative of
the scalar density on corresponding solutions of
\eqref{e:three-pulses}. Their momentum difference is
constant and vanishes at the incoming end, also on
taking fixed spatial derivatives on compact supports.
Comparison at the outgoing end gives invariance under
$S_c$, first at positive incoming speed and then
rationally. Canonicity gives commutation with the
infinitesimal changes of label.

Suppose $B\ge2$ bounds the original jets up to one
extra derivative, all speeds in use and inverse gaps
and active speeds, $1/|k_c|$ initially, and the first
logarithmic derivatives in independent jets of the
three $T$'s and of
\[
     T_b(1+\epsilon q),\quad T_b(1+\epsilon\chi),
                                \quad T_a(1+\epsilon w)
\]
for every prefix, with a small fixed $\epsilon$.
Include the immediately adjacent prefixes required
by \eqref{e:flags}. All coframe entries, momenta,
active factors and their inverses (for the active
factors) are bounded by $B^{P(j)}$.
Indeed infinitesimal lower changes at $21,31,32$
change $q,\chi,w$, respectively, by their negative
squares. Thus the logarithmic estimates control, for
example, $|\epsilon q^2/(1+\epsilon q)|$. Spatial
differentiation uses the extra jet and gives the
same bounds for coframe derivatives and logarithmic
derivatives of active factors. Swaps now bound the
reciprocals of $k_a,k_b$ from their displacements.

Write $B_3=D-wB_2$, $D_\nu=\diag\nu-I\sum\nu_i$.
The divergence of the strictly lower part gives
\begin{equation}\label{e:flag-momentum}
 k_b k_c/2=B_3^i\partial_l(C^{-1}D_\nu C)^l{}_i
                   -\langle\nu,B_3\ell\rangle-\mathcal M_0(B_3).
\end{equation}
Indeed twice that part is
$(k_b B_2+p_\chi B_3)\otimes C_1+p_wB_3\otimes C_2$,
and contraction after divergence and subtraction of
the coframe variation leaves $-k_b k_c$. Use zero
initial intercept. Each shift contributes just
$(b_\rho/2)\dd\log(b_\rho/k_\rho)$ to
$-\langle\nu,\dd\ell\rangle$. This bounds the product
even without the constraints. Write triple swaps in
order $aba$, so that between successive curvature
hits there is one $b$. Let $F_i$ be $k_c$ at hit $i$,
$M_i$ be $k_b$ at its following swap $b$. Then
\begin{equation}\label{e:flag-chain}
 \left|\frac{\partial F_{h+1}}
          {\partial(\partial_x^{2h-1}p_q)}\right|=
 \frac{|F_1|^2\prod_{i=1}^h|b_{b,i}|
                     \prod_{i=2}^h|b_{c,i}|}
             {\prod_{i=1}^h|F_iM_i|^2}.
\end{equation}
A variation $(x-x_*)^{2h-1}/(2h-1)!$ in $p_q$ first
enters $q$ with multiplier $-b_{b,1}/M_1^2$.
Only $D$ differentiates the leading power in $k_c$.
At each subsequent $c$ the $D$ derivative of
$b_{c,i}/F_i$ gives the next multiplier
$-b_{c,i}/F_i^2$ and at $b$ it is $-b_{b,i}/M_i^2$.
The $a$ swaps preserve $q,\chi$ and the leading
variation. This proves \eqref{e:flag-chain}.
At the swap $b$ the twist is still $F_i$, since neither
$c$ nor $a$ changes it. The right side therefore has
a lower bound by \eqref{e:flag-momentum},
and division on the left by $|F_{h+1}|$ gives a bounded
logarithmic derivative. This controls $1/|F_{h+1}|$.
Sum the increments of the mixed matrix in
\eqref{e:row-reflection}, or the momentum increments
in \eqref{e:three-pulses}, to bound all momenta.
This proves the asserted estimate.

We will also need a one-sided bound independent of the
small factors. Suppose the original coframe, momentum
and velocity jets of order $l$ are bounded by $M_l$
with $\log(2+M_l)\le C_\delta e^{\delta l}$ for a
fixed majorant and sufficiently small $\delta>0$.
Then
\begin{equation}\label{e:flag-height}
                           \log |T_c|\le C D_j .
\end{equation}
Add independent uniform unit circle variables to
the original jet coordinates. For any nonzero
polynomial $P_0$, conditioning on all but one variable
gives $\Pr(|\partial P_0/P_0|>t)\le C(\deg P_0)^2/t$
by avoiding its roots. Velocity forms have a nonzero
integral coefficient and the initial twist has unit
coefficient on $q_x$. Thus the preceding $B$ through
era $i$ can be chosen with $\mathbb E\log B\le
C_\delta e^{C_1\delta i}$ by integration of the union
bound. There are only polynomially many jet coordinates
and prefixes in $i$, the degrees grow at most
exponentially and at most $Ci$ derivatives occur.
Hence $\mathbb E|\log|k_\rho||\le C_\delta e^{C_2\delta i}$
with $C_2$ independent of $\delta$.
Equation \eqref{e:flags} transports $H\log|T|$ by
the velocity matrix and adds $\rho^\sharp\log|k_\rho|$.
The mean absolute value at era $j$ is bounded by
$CD_j\sum_i e^{C_2\delta i}/D_i\le C'D_j$ by
\eqref{e:radial-word}, since $D_i\ge c e^{ci}$.
Successive circle means of the logarithm dominate its
central value. This proves \eqref{e:flag-height}.

\subsection{The height of an arbitrary later term}

The same bound applies when spatial structure has
changed the sequence of exits. Take two accessible
pairs $Bz,Fz$ from a common entry with $h(Fz)\le h(Bz)$.
Use the ordered ratio of $Bz$ as $U$ in \eqref{e:line-start}.
For any of the three initial weights $L=L_X,L_Y,L_Z$
in \eqref{e:four} and any final permutation $\Pi$, set
\[
 W=\Pi R_F R_B^{-1},\qquad
 k=\mathrm{ht}(L W-L),\qquad D_*=h(Bz)/h(Fz).
\]
For jets as in \eqref{e:flag-height} with central
velocity $v_0=f(U)/r$ we have
\begin{equation}\label{e:accessible-height}
  1+k\asymp D_*,\qquad
  \log^+ |A^L_{L W}|\le C D_*(1+\log r).
\end{equation}
Indeed the simple path between the two pairs descends
by ordinary subtractions, then ascends a bounded number
of edges. Both pairs reach the original path within
boundedly many steps by Section~\ref{s:selection}, and
$\pi(B)-\pi(F)$ is bounded above by the height assumption.
In chronological order a descending step uses $cb$ or
$cba$ and an ascent the reversed letters. At a turn the
two branches differ, so between the adjacent $c$'s the
swaps read $bab$, which we write $aba$. Thus there is
still just one $b$ between successive $c$'s.

At step $i$ let $D_i$ be the ratio of the initial
height to the height there. Then $D_i\ge c e^{ci}$ and
the remaining velocity product has norm at most
$CD_*/D_i$ by \eqref{e:remainders}, including the
bounded final ascent. This gives $1+k\le CD_*$. Conversely
$|(LW)f(U)|\asymp D_*^{-1}$. For $Y,Z$ use the timelike
frequency bound at the end of Section~\ref{s:polynomials}.
For $X$ the integral quadratic is a multiple of a
rational square, so the bounded digit estimate again
gives a lower bound $c/(1+k)$.

The circle average proving \eqref{e:flag-height}
bounds the logarithm of every polynomial component
after \eqref{e:flags} by $CD_*$, summing
$CD_*e^{C_2\delta i}/D_i$. Indeed the three $T$'s are
controlled together since $H$ is invertible. The
terminal coframe costs at most another $C_\delta e^{C_2\delta i}$
in the mean logarithm, also after the final swaps.
Restoring the $b_\rho$ in
the length shifts costs at most
$CD_*\sum_i(1+\log r+i)/D_i$, since their moduli at
step $i$ are comparable to $1/(rD_i)$. By
\eqref{e:extreme} the coefficients are the tensor
squares of the three corrected expressions, also at
zeros by polynomial continuation. This proves
\eqref{e:accessible-height}.

\subsection{A common circle of regular parameters}

We give the parameter argument in the form needed below.
Take a ball $\|g\|<b_*$, $1/2<b_*\le2$, and a tube
$|v-v_c(g)|<w_*$ with $w_*^{-1}\le\mathcal B$ and
holomorphic bounded centre of norm at most $\mathcal B$.
For a holomorphic family of free fields at a spatial
point, assume jet bounds as above, the length bound
$|\ell-\ell_*|\le 2\epsilon_0 r$ and
$|\nu-v_0|\le R^{-3000}$. We take all derivatives
through $m+1$, with $m=C(1+\log R)^3$. At $g=0$ and
central $v$ assume the specialization \eqref{e:flag-test}
up to constant changes keeping active factors between
$1/2$ and $2$ in modulus and coframe entries bounded.
Suppose $d_*$ constant input directions of norm at most
$\mathcal B$ give a square derivative onto the independent
$m$-jet with determinant of modulus at least
$\mathcal B^{-1}$. Here $d_*$ is the jet dimension.

At any point $(g_0,v_*)$ of half the velocity width
with ball margin $\delta$, $\delta^{-1}\le P(\log R)$,
there is an analytic disk through the point on whose
entire boundary all prefix operations to scale $R$ and
their inverses have bounds $\mathcal B$, including the
active reciprocals. The bounds persist on a spatial
disk of radius at least $\mathcal B^{-1}$ if the original
holomorphic norm and reciprocal spatial radius have
this bound.

To prove this, start with
$g=(1-\xi)g_0$, $v=v_c(g)+(1-\xi)(v_*-v_c(g_0))$
and add $\lambda\xi(1-\xi)\sum u_i e_i$ in the given
directions. For $|1-\xi|<1+c\delta$, $|u_i|<2$ one can
take $\lambda^{-1}\le\mathcal B$ with interior margins
by Cauchy's inequality. Include the determinant and
initial twist with the polynomials used in the preceding
logarithmic bounds. For each resulting function $P_0$
we have $\log|P_0|\le M$, $\log|P_0(1,u)|\ge-M$ with
$M\le\mathcal B$, and $M\le P(\log R)$ for the determinant.
Indeed \eqref{e:flag-height} and its proof bound the
polynomial values, the test bounds give the lower bounds
by the recurrence, and the determinant uses only
polynomially many derivatives in $\log R$.

Put $a_*=c\delta/10$, $N=2d_*+2$, $C_N=(CN)^{CN}$.
For $|u_i|\le1$, $a_*<s<2a_*$, the fraction of
$(u,s)$ for which $|\xi|=s$ comes within $\eta$ of
a zero is at most $C_N M a_*^{-C}\eta$.
Indeed the circle mean at one gives integral bound
$C_N M$ for $|\log|P_0||$ on the smaller domain.
An interior cutoff gives total mass at most
$C_N M/a_*^2$ for $\Delta\log|P_0|$ near the test
circles. Each radius $\eta$ ball about a zero has
mass at least $C_N^{-1}\eta^{N-2}$ by Jensen's formula
on complex lines averaged in direction. A maximal
disjoint collection of these balls, enlarged by a
fixed factor, covers the bad neighbourhood. Project
to $(u,|\xi|)$ to obtain the estimate.

Choose $\eta^{-1}\le\mathcal B$ large enough for a
common good circle. On its $\eta/4$ neighbourhood
the harmonic gradient bound for $M-\log|P_0|$ gives
logarithmic derivatives at most
$C_N M a_*^{-C}\eta^{-N-1}\le\mathcal B$.
For the determinant, factor out the zeros on a
slightly smaller $\xi$ disk about one. Jensen bounds
their number by $CM/\delta$, and Harnack on the
remaining factor gives a negative logarithm at most
$CM\delta^{-C}(1+\log(1/\eta))$. Thus its reciprocal
is at most $\mathcal B$. The adjugate now transfers
the logarithmic estimates to independent jets,
including the test for the initial twist using $q_x$.
The map from $u$ to jets has inverse derivative and
second derivative bounded by $\mathcal B$, so contraction
puts an independent jet ball of radius $\mathcal B^{-1}$
in its image. Moving the spatial point within a
smaller such ball preserves the estimates. The
preceding calculation proves the assertion.

Finally take the new era at $Q^{21/20}\le R\le Q^{11/10}$
after an old scale $Q\ge r$. The first era reaching
the lower limit suffices. On the circle choose bounded
arguments for the logarithms. Use a real unit spacelike
$\eta_0$ orthogonal to $A,v_0$. In the transported basis
\[
 \Re(S_W f)_\ell=F WA+B W\eta_0+c_* Wv_0,\qquad
 |F|\le P(\log R),\qquad |B|+|c_*|/R\le C(r+P(\log R)).
\]
Indeed $W\eta_0$ is bounded by the null pairing in
\eqref{e:radial-word}. Each shift contributes at most
$P(\log R)$ and $RP(\log R)$ in the last two components,
and the initial components are $O(r),O(r^2)$.
The imaginary part has the same upper bounds. For
the volume weight $L_Z$, \eqref{e:flag-height} gives
\[
 L_Z\Re\big((S_W f)_\ell-W\ell\big)\le C D_j(1+\log r).
\]
Here restoring the divisors $b_\rho$ costs at most
$C\sum_{i\le j}(D_j/D_i)(1+\log r+i)$ by the velocity
bounds. As $L_Z WA\le-cR$ and the original coefficient
of $A$ is $1+O(\epsilon_0)$, we have $F\ge1/2$.
At real time $T=Fs_*$ the lengths have real part
$FW(A+s_*v_0)+O(r+P(\log R))$, so
\begin{equation}\label{e:deep-time}
 cR^2\le T\le R^2P(\log R),\qquad
                 F_T^0 S_W f\ \text{satisfies \eqref{e:deep-section}} .
\end{equation}
The time can be kept constant on each small arc and
in its spatial neighbourhood. All losses in following
the word in either direction are at most $\mathcal B$,
by halving spatial disks for the at most two derivatives
per letter. There are only $O(\log R)$ letters.
\section{A convergent expansion at constant velocity}\label{s:convergent}

The series of Section~\ref{s:polynomials} also gives a direct
construction of spacetimes. Here the input consists of functions
on space and one Kasner direction. In particular, one can specify
the twists on the free side, with their full dependence on the
three labels. The difficulty in summing the series is that some
of the terms of very high order have arbitrarily small frequency.
We use the equations on the fast terms and evaluate the slow terms
in a chamber a fixed number of eras ahead.

Use density one, a spatially constant velocity $\nu=f(U)$
as in Section~\ref{s:flags}, and the root notation $a,b,c$
of Section~\ref{s:polynomials}. Take real analytic free data
$(l,C,\nu,p)$ on a coordinate ball, where $p$ denotes the three
off-diagonal momenta. Translate $l$ by a constant vector $l_*$,
and put $\ell=l+l_*$. We use interior balls throughout.

\begin{theorem}\label{t:convergent}
Suppose the digits of $U$ are bounded by $A$. For a sufficiently
large $L$, if $a,b,c$ all take values at most $-L$ on $l_*$,
the substitution $\mathcal N$ converges absolutely at these
data. Its difference from the identity is $O(e^{-L})$ on a fixed
complex neighbourhood. For free vacuum data the result is vacuum
Cauchy data. All four quantities in \eqref{e:four} have convergent
expansions
\begin{equation}\label{e:convergent}
             \sum_{\mu\in L_0+Q_+}
                 e^{2\mu(\ell+t\nu)} A_\mu(l,C,\nu,p),
\end{equation}
where $L_0$ denotes their respective leading weights. They agree
with the Cauchy evolution as germs at time zero and extend
holomorphically to a neighbourhood of the closed right half-plane.
After removal of $e^{2L_0 l_*}$ the tail beyond height $n$ is
$O(e^{-L(n+1)})$ there. The threshold for $L$ is uniform on
bounded analytic balls of fixed radius and at fixed $A$.
\end{theorem}

The same result holds with $\nu$ multiplied by a positive constant
in a compact interval. Permutations of the axes are allowed with
the ordering in the hypotheses taken in the corresponding variables.

\subsection{Estimates independent of the height}

Use the cuts of \eqref{e:radial-word} with $r=1$, taking every
$J$th era. Write $D_i,W_i,t_i$ for the scale, velocity product and
time at these cuts, starting with $D_0=1,W_0=I,t_0=0$. In this
proof $D_i$ denotes a scale. Put
\[
               v_i=W_i\nu,\qquad d_i=W_i(d_0+t_i\nu),
\]
where $d_0$ is the vector $\ell_*$ of \eqref{e:line-start} at
$r=1$ and the origin for the cuts has been adjusted accordingly.
For $i\ge1$ use the permutations sorting the lengths at the cuts.
Thus for $n=\mathrm{ht}(\beta)$, $\beta\in Q_+$,
\begin{equation}\label{e:cut-cost}
 \begin{gathered}
  -\beta d_i\asymp n D_i,\quad -L_0d_i\asymp D_i,\quad
  |v_i|\asymp D_i^{-1},\quad
  0<t_{i+1}-t_i\le C D_{i+1}^2,\\
       e^{cJ}\le D_{i+1}/D_i\le e^{CJ}.
 \end{gathered}
\end{equation}
The constants are independent of large $J$. Each passage from
one cut to the next is a word of bounded length once $J$ is
fixed. Every velocity divisor used in these words has modulus
at least $c_J/D_i$.

Increase $J$ so $-L_0d_{i+1}>-L_0d_i$ for each leading weight.
Set
\[
             b_i=1+\sum_{j\ge i}(j+1)^{-2},
          \qquad w_i(\beta)=-b_i\beta d_i .
\]
Call a weight slow for this estimate if
\[
   n>N(i+1)^2,\qquad
   |\beta v_i|<\epsilon n/((i+1)^2D_i).
\]
Whenever $\mu=L_0+\beta$ occurs at such a weight, put
$\mu'=\mu W_iW_{i+1}^{-1}=L_0+\beta'$. By
\eqref{e:extreme}, $\beta'\in Q_+$. We have
\begin{equation}\label{e:cut-drop}
  n'=\mathrm{ht}(\beta')\le n/2,\qquad
  w_i(\beta)-w_{i+1}(\beta')\ge c n D_i/(i+1)^2 .
\end{equation}
Indeed
\[
  -\mu'd_{i+1}=-\mu d_i-(t_{i+1}-t_i)\mu v_i
       \le -\mu d_i+C_J(\epsilon+1/N)nD_i/(i+1)^2 .
\]
Subtract the leading costs and use \eqref{e:cut-cost}. First take
$J$ sufficiently large, then $\epsilon$ sufficiently small and
$N$ sufficiently large. The decrease in $b_i$ absorbs the last
term. It will also pay for evaluating the coefficients on changed
free data.

We give the analytic norms and the cost of one change. At cut $i$
take the supremum $\|\cdot\|$ over independent complex spatial
jets of $l,C,p$ with entries of order $k$ bounded by $k!$,
keeping the diagonal of $C$ fixed and using constant velocity
$v_i$. Factor the exponentials at the free lengths out of each
coefficient. Write $U_\beta=(P_\beta,H_\beta)$ for the resulting
coefficient of $\mathcal N-\mathrm{id}$, with $P$ the positions
and $H$ the momenta including the diagonal ones. Write $G_\beta$
for the four geometric coefficients with the appropriate $L_0$
understood. At height $n$ these are polynomials of weighted degree
at most $C(n+1)$ in the indicated jets, assigning weight $k+1$
at order $k$. In fact in the recursive equations each positive
root contribution uses bounded polynomial degree and at most
two spatial derivatives. Taylor expansion of any exponential
uses one positive height for each factor of the correction.
Equivalently this is the order and factor count in the proof of
Lemma~\ref{l:complex}. The coefficients are independent of the
undifferentiated free lengths.

Changing the jet bounds to $B^{k+1} k!$, $B\ge1$, costs at most
$B^{C(n+1)}$ in these norms. Scale the jets by $z^{k+1}$ and
use the polynomial bound outside the unit circle. A spatial
derivative of order $a\le2$ costs at most $C(n+1)^a$, including
differentiation of the exponential before factoring it out.
Indeed the jets on a polydisk of radius $\delta/(n+1)$ satisfy
the enlarged bounds with $B=1+C\delta/(n+1)$ by Taylor expansion.
The change in the exponential is bounded there as well, and
Cauchy's inequality applies.

At a slow weight the individual geometric coefficient at cut
$i$ satisfies
\begin{equation}\label{e:cut-circle}
      \|A_\mu\|_i\le
         \exp\{C_J(i+1)(n+1)\}\,\|A_{\mu'}\|_{i+1}.
\end{equation}
For this purpose deform the input jets on the complex line
joining them at zero to \eqref{e:flag-test} at one, with zero
test lengths and unchanged velocity. On this line all divisors
and numerators needed to form the successive active factors
are ratios of polynomials of bounded degree. They have
coefficients at most $e^{C_J(i+1)}$ and can be taken of modulus
at least $e^{-C_J(i+1)}$ at one. Indeed all active factors are
one there, spatial derivatives of their displacements are zero
and the velocity divisions have the bounds in
\eqref{e:cut-cost}. This argument uses just a fixed number of
derivatives. Select a circle about zero of radius in $[1,2]$
at distance at least $c_J$ from all their zeros. Factoring
each polynomial relative to its value at one bounds its
reciprocal by $e^{C_J(i+1)}$ on the circle.

On the circle the same bounds persist with larger constants
on spatial disks of radius $e^{-C_J'(i+1)}$, by the initial
Taylor bounds. Thus the transformed coframe and momenta have
jet bounds $B^{k+1}k!$ with $B=e^{C_J''(i+1)}$. This holds also
for the lengths, taking local logarithms of the finitely many
factors. The shift in the lengths from their linear transforms
is $O_J(i+1)$ at the centre. Apply \eqref{e:extreme} and the
enlarged jet bound, then the maximum principle on the original
polynomial coefficient. This proves \eqref{e:cut-circle}
even at vanishing twists. Only a fixed word has been used,
irrespective of $n$.

\subsection{Summing the fast and slow parts}

For $n\ge1$ set $a_n=(1+n)^{-6}$. We claim, simultaneously at
every cut, that
\begin{equation}\label{e:cut-induction}
    (1+n)\|P_\beta\|+\|H_\beta\|
                  \le a_n \exp\{K w_i(\beta)-M(i+1)\}.
\end{equation}
The constants are taken in the order $M$ large, then $K$ large.
For $1\le n\le N(i+1)^2$ the left side is at most
$\exp(C n(1+i+\log(1+n)))$. Indeed the true velocity divisors
through this height are bounded below by
$c D_i^{-1}/(n+1)$ by Section~\ref{s:flags} in the current
permutation. One can avoid the other divisors on a small
velocity circle as in Lemma~\ref{l:complex}, with inverse
radius and all inverse divisors bounded by a fixed power of
$D_i(n+1)$. The same factor count and the jet bounds give the
estimate. Since $D_i$ grows exponentially this suffices for
\eqref{e:cut-induction}.

Induct on $n$, assuming the assertion at all smaller heights
at every cut. We give details of the majorization. Convolution
on $Q_+\simeq\NN_0^3$ of the sequence $a_{\mathrm{ht}(\beta)}$
with itself costs a constant factor, by keeping the larger
height and summing the other. The same is true with one
additional inverse power. The exponential weights multiply
exactly at a fixed cut. In an analytic expression in the
corrections with uniformly bounded Taylor coefficients
$C^{k+1}$ in degree $k$, terms of degree at least two thus
gain $O(e^{-2M(i+1)})$ after removal of $a_ne^{K w_i(\beta)}$.
An explicit root factor at any of a fixed finite set of positive
heights gains $O(e^{-cK D_i})$ by \eqref{e:cut-cost}, with a
bounded change of the polynomial weight. In particular this
gain applies also to degree zero in the corrections. These
statements hold for the positions with the extra inverse
power when the expression involves positions alone.

In the evolution equations the free linear part is
$\dot\ell=\nu$, with other derivatives zero. All remaining
terms have explicit positive root factors. The position
equations have no spatial derivatives, and in the momentum
equations spatial derivatives occur only on positions with
total order at most two, as follows from \eqref{e:ham} and
\eqref{e:position}. For a derivative of a position correction
the extra inverse power pays for the first derivative.
Consequently the right sides beyond the free part are
bounded at height $\beta$ by
\[
        C e^{-cK D_i}a_n e^{K w_i(\beta)}
                   \begin{cases}1&\text{for positions},\\
                             n+1&\text{for momenta}.\end{cases}
\]
A second derivative on one factor costs at most $C(n+1)$
and one derivative on each of two factors costs a constant.
At constant velocity the time derivative after substitution
acts by $2\beta v_i$ on each correction. Outside the slow
set, for the remaining $n>N(i+1)^2$, inversion costs at most
$e^{C(i+1)}/n$. Solve first for the momenta, then for the
positions including the linear term. This gives
\eqref{e:cut-induction} with room to spare.

At a slow weight use the algebraic map to the geometric
coefficients. After leading factors are removed, its
height-zero map has a uniformly bounded left inverse
differential. Indeed the principal components of $Z,Y,X$
recover the three length changes and the entries of $C$
by logarithms and ratios near their leading values. The
lower mixed entries and diagonal then give the momenta
using $M$ and $Z$. Only positions occur in $Z,Y,X$.
For a positive height the linear term in the current
correction is precisely that differential. All other
terms involve lower corrections and gain
\[
        C(e^{-2M(i+1)}+e^{-cKD_i})
\]
in the preceding estimates. It remains to bound the
geometric coefficient itself.

At cut $i+1$ its counterpart has norm at most
$C e^{K w_{i+1}(\beta')}$ by the same algebraic map and
induction, including the case $\beta'=0$. By
\eqref{e:cut-drop} and \eqref{e:cut-circle} the ratio of
the required norm to $e^{K w_i(\beta)}$ is at most
\[
           C\exp\{C_J(i+1)(n+1)-c K nD_i/(i+1)^2\}.
\]
This is smaller than $e^{-2M(i+1)} a_n/(n+1)$ with the
chosen order of constants. Applying the left inverse,
first on the position components, completes the induction.

\begin{proof}[Proof of Theorem~\ref{t:convergent}]
At cut zero the coefficients of both series have bounds
$e^{C(n+1)}$. Enlarging the jet bounds by a fixed $B$ gives
the same form on interior complex disks. There are
$O((n+1)^2)$ terms at height $n$. Each gains $e^{-2Ln}$
from the translation after the indicated leading factor
is removed. As the velocity is constant, no powers of time
occur, and $\mu\nu\le0$ by causality. This proves convergence
and the tail estimate, allowing also any fixed number of
derivatives by a decrease in the margins.

Near time zero the differentiated series solve the evolution
equations by absolute convergence and formal conjugacy.
To check the vacuum condition use the constraint equations
at the end of Section~\ref{s:scattering},
\[
     \dot{\mathcal H}=-2\partial_j(X^{ij}\mathcal M_i),
                     \qquad \dot{\mathcal M}=-\dd\mathcal H/2 .
\]
Here $L_X=b+c$ has positive height. At height zero the
constraints are the free ones under free translation.
Each higher coefficient is obtained from lower ones
by first solving for $\mathcal H$, then for $\mathcal M$,
with divisor $2\beta\nu$. For generic constant velocities
this expresses all constraint coefficients in the differential
ideal generated by the free constraints. The only possible
extra divisions in this argument, beyond the substitution,
are by sums of weights of $X$, since only these sums can
occur in the iteration. Such a sum is strictly negative on
our velocity, by irrationality and causality. Hence these
identities specialize also at coincidences of frequencies.
Absolute convergence gives the asserted vacuum data.
\end{proof}

\subsection{Prescribing the same incident angle at every label}

Take an oriented analytic coframe $\theta$ on $\TT^3$ in the
standard volume, satisfying free momentum with $\nu=f(U)$.
In this formulation we can move \emph{all three} lengths
by $-L$, without any separation of lengths. Denote by
$D_F$ the exact signed determinant evaluated on $\theta$
at any vertex $F$ of \eqref{e:tree}, including through
all intermediate zeros. Write $h_F=-L_Z R_F\nu$.

\begin{theorem}\label{t:fixed-direction}
Let $U>1$ be irrational with bounded digits. For every
sufficiently large $L$ there
are analytic vacuum data with
\[
     e^{2L}g(0)=\theta^t\theta+O(e^{-4L}),\qquad
     \mathcal V(0)=\theta^{-1}\diag(\nu)\theta+O(e^{-4L})
\]
and incident pair $(U,1)^t$ at every label. The solution
continues to infinite harmonic time. Pointwise, with $c_r$
the sum of the coefficients of $e^{-2rt}$ in the convergent
volume series for $Z$ after scaling,
\begin{equation}\label{e:fixed-last}
         \lim_{t\to\infty}\frac{-\log Z(t)}{2t}
                         =\inf_{c_r\ne0}r .
\end{equation}
For nonquadratic $U$ the infimum also equals
$\inf_{D_F\ne0}h_F$. For every $U$ in the theorem, the
coefficients at all sufficiently late ordinary vertices
$F=T^n O$ are
\begin{equation}\label{e:ordinary-coefficient}
        c_{h_F}=e^{-2L|L_Z R_F|_1}D_F^2 .
\end{equation}
Zero in \eqref{e:fixed-last} gives infinitely many curvature
excursions on an incomplete causal geodesic at the label.
In particular if arbitrarily late ordinary determinants are
nonzero functions, almost every label has an infinite
ordinary tail.
\end{theorem}

The angle can in particular be periodic. In that case
different weights can give exactly the same frequency.
For some nonperiodic angles they can come arbitrarily close
compared with any power of their heights. The four central
readings together resolve the velocity in both cases.

\begin{proof}
Work locally with triangular factorizations of the free
rows after constant volume preserving coordinate changes.
By Section~\ref{s:polynomials}, at spatial order $2j$ the
four sums use $|\mu|_1=|L_0|_1+2j$, with nonnegative entries.
Thus the heights are $O(j+1)$. The coefficient bound just
proved gives normal convergence after multiplication of
the three free rows by $e^{-L}$. In fact, relative to
$e^{-2L|L_0|_1}$ the entire group of order $2j$ costs at
most $e^{-4Lj+C(j+1)}$ on the right half-plane.
These are intrinsic tensors in the fixed volume by the
principal coframe construction, hence agree on overlaps.

The same argument allows three independent small constant
multipliers. Clear the metric and volume denominators in
the equations and constraints. They hold on the open set
of multipliers covered by Theorem~\ref{t:convergent}, hence
throughout by analyticity. At equal multipliers order zero
gives the stated estimates, so the metric is positive and
ordinary analytic evolution identifies the time germs.

We next identify the angle, since an exponentially accurate
initial value alone gives no infinite record. Use the marks
of Section~\ref{s:disks} at each label for as long as the
history is eligible. Initially the ordinary spatial units
in the label coordinates are $O(e^{-2L})$, since the lapse
has size $e^{-3L}$. Thus the entry estimates hold with
depth a small fixed multiple of $L$. In particular the
initial spatial germs have exponentially large radius
with exponentially small variation. Proposition~\ref{p:deep-analytic}
then applies from the first positive mark, uniformly in
$L$. Indeed \eqref{e:radius-propagation} starts with its
fixed radius and \eqref{e:linear-orders} holds on the
waiting interiors used for the positive marks.

At such a mark write $d$ for the depth. In original time
units the four central scalar readings in \eqref{e:imaginary}
have the form
\begin{equation}\label{e:sum-mark}
   e^{i\omega\tau}+O(e^{-c d})=
      \sum_{\mu} a_\mu e^{2i\mu\nu\tau},\qquad
                         |\tau|\le e^{\sigma d}
\end{equation}
for some fixed $\sigma>0$. Here the frequencies on the left are
twice the trace and twice its sums with the three actual
velocities. On the right use the convergent sums with
the constant frame and volume normalizations of the mark.
The identity of germs continues up to that mark by
analytic uniqueness. Changing units costs a polynomial
in $d$ in the range of imaginary times by \eqref{e:mark-size}.

For any large fixed $C_1$ the absolute sum is at most
$e^{C_0d}$ and its part with $|\mu|>C_1d$ is at most
$e^{-c C_1d}$. This follows from the spatial order bound,
since all oscillatory factors have modulus one, the real
time factors decrease, and the normalizations cost
$e^{C_0d}$ by integration of the velocity.

Suppose the velocities at the preceding mark agree to
$e^{-\eta d_{\rm old}}$ with the pair predicted from
$(U,1)^t$, with $\eta>0$ small and fixed. This holds
initially. At the new mark the corresponding prediction
$\omega_*=2\mu_*\nu$ satisfies
\[
             |\omega-\omega_*|\le C e^{-c_\eta d},
                         \qquad |\mu_*|\le C d^C .
\]
Indeed adjacent depths are comparable, and the velocity
comparison \eqref{e:overlap} on the given history applies
between consecutive marks. The inverse corrections to
the actual velocities are exponentially small by
\eqref{e:linear-orders}. At a departure the midpoint
comparison \eqref{e:attract}, \eqref{e:wait-two} gives
the same finite choice on the predicted pair by the
margins of \eqref{e:remainders}. The exponent $c_\eta$
here can be smaller than $\eta$.

To restore the exponent, test each reading against
$e^{-i\omega\tau}$ times the normalized centred Gaussian of
standard deviation $e^{\sigma d/2}$. The omitted tails are
negligible even after multiplication by $e^{C_0d}$. Thus
at least one frequency of height $O(d)$ on the right is
within $e^{-\sigma d/4}$ of $\omega$. Subtract the volume
reading from each of the other three and divide by two.
If $v=R_F\nu$ is the predicted velocity and $v'$ the
actual one in original units, then
\[
   v'=v+K\nu+O(e^{-\sigma d/4}),\qquad
   K\in\ZZ^{3\times3},\quad |K|\le C d^C,\quad
   |K\nu|\le C e^{-c_\eta' d}.
\]
The constraint gives $|(v')^t\mathsf G v'|\le e^{-c d}$
by \eqref{e:linear-orders}. We claim this forces
$|K\nu|\le e^{-c' d}$ with $c'>0$ independent of $\eta$.

Indeed any two independent integral rows of polynomial
size cannot both have exponentially small values on $\nu$.
Their cross product would give a rational approximation
to its direction of polynomial height with exponentially
small error, contrary to the bounded digits of $U$ since
$\nu_3/\nu_2=U$. Thus if $K\ne0$, write $K=k\beta$ with
$\beta$ a primitive integral row and $k$ an integral column.
Put $\delta=\beta\nu$. We may suppose $|\delta|\ge e^{-\xi d}$
for a sufficiently small fixed $\xi>0$, the other case
already giving the claim. With $c_1>0$ independent of $\eta$
we get
\[
     2 k^t\mathsf G v+\delta k^t\mathsf G k
                           =O(e^{-(c_1-\xi)d}) .
\]
Hence $k^t\mathsf G R_F=l\beta$ for a nonzero integer $l$
by the same independence argument. Taking $2\xi<c_1$
gives $2l+k^t\mathsf G k=0$ by integrality. As $R_F$
is an integral isometry with integral inverse, this means
\[
      R_F^{-1}k=l\beta^\sharp,\qquad
      l\beta^2=-2 .
\]
But $2\beta^2$ is the discriminant of the integral quadratic
$\beta f(U)$ in $U$. It cannot be negative or a square,
by the polynomial lower bound in Section~\ref{s:flags}.
The smallest remaining possibility is five, contradicting
$|l|\ge1$. This proves the claim. Choosing $\eta$ below
the restored rate completes the induction, so all labels
continue and have the prescribed incident pair.

For completeness we extract the slowest rate even in
the presence of cancellations. The negative trace tends
to $h=h_F$ on a permanent wait of pair $F$, and to zero
on an infinite record. Thus $Z(n)^{1/n}\to e^{-2h}$.
The finite signed measure with masses $c_r$ at $e^{-2r}$
has moments $Z(n)$ for $n\ge0$. Its Cauchy transform agrees
on the upper half-plane outside $|z|\le e^{-2h}$ with
\[
                         \sum_{n\ge0} Z(n)z^{-n-1}
\]
by continuation from $|z|>1$. There are no atoms above
$e^{-2h}$, as is seen by multiplying by $i\epsilon$ at
$z=x+i\epsilon$ and taking $\epsilon\downarrow0$.
Conversely a strictly smaller upper bound for the support
would contradict the root limit. This proves
\eqref{e:fixed-last}. On a permanent wait $e^{2ht}Z(t)$
has a positive limit by exponential convergence of the
velocity. Hence $c_h\ne0$ by dominated convergence.

For nonquadratic $U$ all frequencies are distinct. At every
vertex $F$ the coefficient at $h_F$ is therefore the square
in \eqref{e:ordinary-coefficient} by \eqref{e:extreme}.
This proves the formula using $D_F$ on a permanent wait.
On an infinite record take marks of depths tending to
infinity. To infer the same infimum we need vertices of
arbitrarily small rate with nonzero determinants.

There are arbitrarily large heights $H$ at which every
nonzero integral row of size at most $H$ has value at least
$H^{-C}$ in modulus on $\nu$. Indeed take $H$ immediately
before each strict improvement in the minimum for integer
heights in maximum norm. Improvements continue by irrationality.
The old and new minimizing rows are independent, so the same
cross product argument as above bounds the old minimum below
by an inverse power. Take a mark of depth comparable to
$H^\epsilon$, with $\epsilon>0$ fixed small enough that
$|\mu_*|+C_1d<H$. Now test the volume reading against
$e^{-i\omega_*\tau}$ times the Gaussian of standard deviation
$d^P$ with $P$ sufficiently large. The left side gives
$1+o(1)$ and all terms on the right other than $\mu_*$
give $o(1)$ by separation and the absolute bounds.
Thus the determinant at the mark is nonzero. These rates
tend to zero, proving the assertion.

For quadratic $U$ consider the angle $u$ at a sufficiently
late ordinary vertex. Its conjugate is negative. In fact
if the conjugate remainders always had the same sign as
each other, the initial conjugate would belong to the same
nested continued fraction intervals as $U$. Once the signs
differ they continue to differ. Write the primitive equation
of $u$ as $c u^2-mu-a=0$ with $a,c$ positive integers.
In this frame all coincidences with $L_Z$ differ from it
by a multiple of $\beta=(a-c-m,a,-c)$. But
\[
     \beta^2=m^2/2+2ac>|2(a-c)-m|
                    =2|L_Z\mathsf G^{-1}\beta^t|.
\]
Every nonzero multiple added to $L_Z$ thus violates the
square bound of Section~\ref{s:polynomials}. This proves
\eqref{e:ordinary-coefficient} also in the periodic case.

The curvature and geodesic conclusions now follow as in
Theorem~\ref{t:disk}. Nonzero analytic determinants vanish
only on null sets. The full three-dimensional estimate of
Theorem~\ref{t:ordinarytail} applies here, since it uses
the mark comparisons on the label domain without any
restriction to a section. This proves the last assertion.
\end{proof}
\section{Oscillations at every position}\label{s:all-positions}

The test for a last spectrum has at least four independent
entries, even with the three velocities fixed. In the
convergent construction this removes permanent waits
simultaneously at \emph{all} positions. A spatially
structured transition can still occur at a zero of a lower
order test.

\begin{theorem}\label{t:all-positions}
For any $U$ as in Theorem~\ref{t:fixed-direction} there
are analytic vacuum data on the three-torus, without local
spacetime Killing fields near the initial surface, for which
every future inextendible causal curve from that surface
undergoes infinitely many curvature excursions in the sense
of \eqref{e:curvature-test}. All future causal geodesics
have finite affine length. Every label has incident pair
$(U,1)^t$, and almost every label has an infinite ordinary
Bianchi II tail.

In a nonempty open chart of analytic free coframes satisfying
momentum at this velocity, the construction works for a dense
$G_\delta$ of coframes, with no symmetry condition in the chart.
If $A$ bounds the digits of $U$, at every point at least one
ordinary determinant in every block of $A+3$ successive
vertices is nonzero.
\end{theorem}

\subsection{Free variations at constant velocity}

Set $\mu_i=\nu_i-\sum_j\nu_j$, and denote by $e_i$ the dual
frame to $\theta_i$. Write the momentum equation as
\begin{equation}\label{e:free-frame}
       \mathcal P_j=\sum_i\mu_i
          \big(\partial_k(e_i^k\theta_{ij})
                         -e_i^k\partial_j\theta_{ik}\big)=0 .
\end{equation}
Indeed the contraction of $\mathcal P$ with a test field $Y$
integrates to $-\int\sum_i\mu_i(\lie_Y\theta_i)(e_i)$.
For a variation $\delta\theta=H\theta$ the matrix
$B_{ij}=(\lie_Y\theta_i)(e_j)$ varies by $YH+[H,B]$.
Thus the kernel of the adjoint of $P=\dd\mathcal P$ is given by
\begin{equation}\label{e:adjoint-frame}
                \Div Y=0,\qquad \lie_Y\theta_i=a_i\theta_i .
\end{equation}
Here all $\mu_i$ are nonzero and distinct. The symbol is
injective, since a diagonal trace-free matrix of rank at most
one vanishes. The first prolongation of the symbol is zero.
In a frame diagonal at the point, symmetry in the two derivative
slots leaves only components with all three indices equal, and
the trace condition removes these too. Consequently \eqref{e:adjoint-frame}
and its first derivatives express every second derivative of $Y$
as a smooth linear combination of its first jet.

We give the details that allow arbitrary finite jet orders on
a single analytic chart. Use $H^s$ norms with Fourier multiplier
$e^{r|k|}$, $s>5$ fixed and $r>0$ small. At a reference analytic
solution assume \eqref{e:adjoint-frame} has zero kernel.
The same argument will first be used with even coframe
coefficients and odd momentum sources and tests, with zero
kernel required only among the odd tests. In that case the
point at which we vary the jet is distinct from its negative.

There is a bounded right inverse from order $s-1$ to $s$,
at width $r$ and at width zero, given by
$R=P^*(PP^*)^{-1}$ at the reference. Indeed at width zero
this follows by ellipticity on the compact torus. Conjugation
by $e^{r|k|}$ changes each coefficient multiplier by $o(1)$
in operator norm on the fixed Sobolev spaces, by convolution
with its Fourier coefficients weighted additionally by
$e^{r|k|}-1$. Use first a smaller width than the reference
radius and then decrease $r$ to get the inverse by perturbation.
The implicit function theorem gives a chart of solutions of
\eqref{e:free-frame}. On a sufficiently small chart the
linearization $\widetilde P$ has right inverse
$R(\widetilde P R)^{-1}$ on both spaces. At width zero this
inverse preserves smoothness with the derivative gain, by
ellipticity of $\widetilde P P^*$.

At every chart member the differential onto any finite jet
at the point is surjective onto the jets satisfying the
linearized momentum. Indeed the kernel at positive width is
dense in the smooth kernel in each fixed finite order. Apply
the projection $I-R(\widetilde P R)^{-1}\widetilde P$ to
Fourier truncations. A functional on jets of order $m$
annihilating this kernel is therefore $\widetilde P^*Y$
for a distribution $Y$, by the smooth right inverse.
In the parity case symmetrize the functional at the two points.
Off the support, $Y$ is smooth by ellipticity and its first jet
is parallel for the linear system just obtained. It extends
smoothly across a deleted point. Indeed radial transport bounds
the jet, and paths of length $O(\delta)$ on a sphere of radius
$\delta$ give a unique limiting jet. The differential equations
then give the smooth extension. This global solution vanishes
by surjectivity. Hence the distribution $Y$ is supported
on the points and has order at most $m-1$ there by injectivity
of the principal symbol on the top derivatives of point masses.
Thus the functional comes from the momentum equations through
order $m-1$, as claimed.

The constrained jets form a smooth manifold and extend to
arbitrarily high order. Fix a coordinate direction and solve
for one derivative in it of three coefficients chosen by
symbol surjectivity. Solve the prolonged equations in increasing
total order and then increasing number of indices in that
direction. In particular the jet map from the chart is a
submersion onto this manifold.

To find an unrestricted reference, start with the identity
coframe and even variations. At the identity all periodic
solutions of \eqref{e:adjoint-frame} are constant by the
second derivative calculation. Thus the odd kernel vanishes.
At a point $o\ne-o$ take local centred coordinates and
prescribe the two-jet
\begin{equation}\label{e:twist-gradient}
    \theta_i=\dd x_i+\delta x_{i+1}^2\,\dd x_{i+2}
                                  \quad (i\bmod 3)
\end{equation}
with small $\delta\ne0$. This satisfies momentum through
order one. The first derivatives vanish, the variations
are off diagonal and row $i$ is independent of $x_i$ to
this order. The submersion therefore gives an analytic
solution with that jet.

Put $w_i=W(\theta_i)$. Equation \eqref{e:adjoint-frame}
gives $Yw_i=2a_iw_i$ by taking the Lie derivative of
$\theta_i\wedge\dd\theta_i$. At $o$ all $w_i$ vanish
and their gradients are nonzero multiples of
$\dd x_{i+1}$. Thus $Y(o)=0$, and differentiation gives
$a_{i+1}(o)=2a_i(o)$. The first jet is zero and so is
the entire solution by the linear system. We now have the
required reference with zero kernel for unrestricted tests.
Fix a small unrestricted chart about it, decreasing the
analytic width once.

\subsection{A finite test along the ordinary path}

We need to pass over a string of vanishing determinants on
the ordinary path itself. The length needed in one case is
governed by the \emph{next} era.

\begin{proposition}\label{p:ordinary-restart}
At any fixed irrational $u>1$ of digits bounded by $A$,
the condition at an invertible vertex $O$ that
\[
                  D_{T^i O}=0\quad(1\le i\le A+3)
\]
is covered by countably many smooth submanifolds of
codimension at least four in the momentum jets at fixed
velocity. The order of the jets need only be sufficiently
large in terms of $A$.
\end{proposition}

\begin{proof}
Write $X=X_3$, $Y=X_2$, $f=W(\theta_1)$. The horizontal
derivatives $Y^i X^j f$ are independent jet coordinates.
Indeed take linear coordinates in which the coframe at
the point consists of the coordinate rows. At each order
$i+j+1$ add $z^i x^{j+1}\dd z$ to the first row, where
$(y,z,x)$ are the coordinates in row order. This satisfies
principal momentum since the change is off diagonal and
independent of $y$. It varies the indicated entry with
nonzero multiplier and no other at that order, by the
curl formula. Extend at higher orders by the jet recursion.
A constant volume factor has no effect on the assertion.

By \eqref{e:hankel-step} the first two zeros require
$f=Xf=0$. We use three possibilities up to codimension
four:
\[
\begin{array}{ll}
 (i)& X^2 f\ne0,\quad Y f\ne0,\\
 (ii)& X^2 f=0,\quad X^3 f\ne0,\quad Y f\ne0,\\
 (iii)& Y f=0,\quad X^2 f\ne0 .
\end{array}
\]
We first give the elementary rule that transports the
derivatives in these cases.

Use horizontal orders $(m,k)$ in the directions $(X,Y)$,
respectively, with $mk\le4$. Suppose that
\[
       Y^i X^j f=0\quad (mi+kj<mk),\qquad
                       X^m f\,Y^k f\ne0 .
\]
For $(2,2)$ we assume also $YXf=0$ during this calculation.
The rule applies with the order of the negative axes
arbitrary, writing $r=\alpha/\beta$ for the corresponding
ratio in \eqref{e:hankel-step}. Follow $m+1$ alternating
reflections in that formula with $m-1<r<m$. The endpoint is
invertible. After sorting its pair is
$(\beta,m\beta-\alpha)$ and the same hypotheses hold with
orders $(k,m)$.

To prove this, put $w=(mk+m+k,m,k)$, $S=\sum w_i$ and
use the bracket weights of Section~\ref{s:repeated-spikes}.
The only negative entries are the indicated lower twist
derivatives. Through the $m+1$ steps the powers $2w_i-S$
change before sorting from
\[
   (mk,-mk-2k,-mk-2m)\quad\hbox{to}\quad
                   (-mk-2k,mk,-mk-2m).
\]
Indeed each subtraction diminishes the first power by
$2k$, keeping the sum of the first two fixed.
The final determinant has weight zero, and the order of
the axes after sorting is $2,3,1$. Thus all lower entries
vanish again and the two horizontal weights are exchanged.
The shared field $X$ is now the second field up to sign.
Its derivative of order $m$ is nonzero, since otherwise
the first row in \eqref{e:hankel} for the reverse path
would vanish.

In the equal case the mixed derivative still vanishes.
It is of weight zero, so we can compute on the model
\eqref{e:spike-monomials} with $m=\kappa=2$.
The volume preserving change $(y,z,x)\mapsto(-y,z,-x)$
acts on the rows with signs $-,+,-$. Reflection carries
row signs with the rows, so the final two horizontal
fields have opposite signs under this change while the
twist is unchanged. This proves the vanishing.

If the other pure derivative, of order $k$, vanished
at the output, lower the weight of its field from $m$
to $m-\delta$, keeping $k$ and the twist cost $mk$
fixed. Thus the first weight becomes $mk+m+k-\delta$.
For sufficiently small $\delta>0$ the only additional
negative entries are that pure derivative and, in the
equal case, the mixed one. The inverse alternating path
still just exchanges the two weights back. Indeed the
calculation of the powers uses only the twist cost and
the weight $k$ of the shared field. The inverse endpoint
is regular, so negative entries vanish there. This
contradicts $Y^k f\ne0$ at the start and proves the rule.

In case (i) take $m=2$, in case (ii) take $m=3$.
If $u>m$ all $m+1$ alternating steps already descend
and the determinant is nonzero. For $m-1<u<m$ use the
rule with $k=1$. The path descends $m$ steps and ascends
one. From its endpoint the first two descending steps
give a nonzero determinant by the first derivative in
the new third direction. This vertex is $T^{m+1}O$.
It remains in case (ii) to consider $1<u<2$.
Interchange the negative axes at the start and apply the
rule with $(m,k)=(1,3)$ and $r=1/u$. The endpoint has
pair $(P,P-Q)$ and ratio $u/(u-1)>2$. Its first
descending neighbour is $TO$. At the endpoint the orders
are $(3,1)$, so the case just proved gives
$D_{T^4 O}\ne0$.

In case (iii) it is enough to show that a selected
determinant does not vanish identically on the three
equations $f=Xf=Yf=0$. For $u>2$ use three steps.
For $1<u<2$ use a jet with diagonal nonsingular
horizontal Hessian. Put $d=P-Q$, $q_i=Q-id$,
$b=\lfloor Q/d\rfloor\le A$. Starting at
$(q_i+d,q_i)$ for $0\le i<b$, the rule for $(2,2)$
gives an invertible endpoint $(q_{i+1}+d,q_{i+1})$
with the same diagonal property. Its first descending
neighbour is $T^{i+2}O$. At $i=b$ the ratio exceeds
two, so the next three descending steps reach
$T^{b+3}O$ with nonzero determinant. All intermediate
backtracks cancel by the endpoint composition rule.

The selected determinant after clearing denominators
is polynomial in the remaining jet coordinates at
fixed central frame, by the momentum recursion.
The diagonal example works in each such fibre.
Its zero set adds at least one condition. For instance,
at a zero take a fibre derivative one order below a
first nonzero one and apply the implicit function
theorem. This finishes the codimension assertion.
\end{proof}

\subsection{Excluding every last pair}

For each $F=T^n O$ the chart maps submersively to the
required momentum jets at $F$ on $D_F\ne0$. Indeed extend the jets
at $F$ and their variations to a sufficiently large finite
order and use the reverse path. Its denominator at the
starting end is nonzero, and the returned coframe is
invertible by composition. The identities of
Section~\ref{s:terminalrows} preserve momentum and give the
identity on composing back to $F$, including at intermediate
zeros. For target order $j$, order $j+4n$ suffices for
the two compositions, since a step uses at most two extra
derivatives. The unrestricted chart realizes the needed
initial variations by the submersion.

For each such $F$ and positive integer $q$, the absence
of a common zero of its next $A+3$ determinants on
$|D_F|\ge1/q$ is open and dense.
For density at any chart member cover the compact set
$|D_F|\ge1/(2q)$ by finitely many neighbourhoods where
finitely many chart directions suffice for the rank.
Vary along their span in chart coordinates. By
Proposition~\ref{p:ordinary-restart} the zero set in
parameters and labels is covered by countably many
submanifolds of codimension at least four, so its
projection onto the parameters has measure zero. Small
variations keep all potential zeros of interest in
the cover. Intersect these open dense sets over $F,q$.

\begin{proof}[Proof of Theorem~\ref{t:all-positions}]
For each coframe in the intersection, start with $D_O\ne0$
and apply the block assertion successively. This gives
ordinary determinants of arbitrarily small rate at every
point. Equations \eqref{e:fixed-last} and
\eqref{e:ordinary-coefficient} give nontermination at
every label. Theorem~\ref{t:ordinarytail} gives the
ordinary assertion.

We detail the passage from labels to arbitrary observers.
At any large finite time $T$ take the record of the label
of the observer's event at $T$. In reverse time the observer
remains inside the comparison domains of this record. In
a wait this is the outgoing boundary of
Section~\ref{s:exits}. In a transition use the boxes in
Section~\ref{s:residence}, which contain the central line
throughout and have strictly outgoing faces also for the
perturbed metric. This works from an intermediate time in
the last unfinished comparison. Every earlier completed
passage therefore gives the small and large readings of
\eqref{e:curvature-test} on the observer, with the strict
bounds of Section~\ref{s:disks}.

The number of completed passages by $T$ tends uniformly
to infinity. Indeed take the integral of the truncated
curvature test on each normal as in the opening of
Section~\ref{s:terminalrows}. It is lower semicontinuous
and increases to infinity at every label, hence uniformly
by compactness. The contribution of a wait and its exit,
even truncated at $T$, is bounded by a fixed constant.
In a wait use \eqref{e:wait-two}. In the boxes use
\eqref{e:residence-tail} on the long intervals near an
equilibrium, where the test vanishes at equilibrium and
$NI^{1/4}$ is bounded in local time units. The rest has
bounded total duration by \eqref{e:residence}. This proves
the uniform assertion. Future inextendible curves reach
arbitrarily large $T$ by regularity and compactness on each
finite slab. For geodesics the affine length bound in
Section~\ref{s:disks} applies to the same backward comparisons
uniformly in $T$. In particular the fixed costs per transition
in the estimate for $N/E_{\rm geo}$ are absorbed by
\eqref{e:doubling}, including the last partial comparison.

Finally use the levels of $I=\Re\II$ on a connected
neighbourhood of the initial surface. At bounded time,
with $h=-\sum_i\nu_i$ and $D=\det\theta$, we have
\[
 \log I=12L+\log I_0(U)-4\log D+4ht+o(1),
       \qquad I_0(U)>0 .
\]
On each level take the ordered orthonormal eigenforms
$\omega_i$ of its second fundamental form and the scalars
$w_i^*$ defined by
$-\omega_i\wedge\dd_I\omega_i=w_i^*\mathrm{vol}_I$,
using the induced volume and differential. In label
coordinates on the level,
\[
  \omega_i=\pm e^{-L}\big(e^{\nu_i t}\theta_i+o(1)\big),
  \qquad e^{-L}w_i^*=
          \frac{e^{(2\nu_i+h)t}}{D}\,w_i+o(1).
\]
These estimates allow fixed derivatives. In fact the
convergent expansion gives the leading Kasner metric
with relative error $O(e^{-4L})$ on bounded intervals.
The lapse is $e^{-3L}(D e^{-ht}+o(1))$. In the orthonormal
frame each normalized spatial derivative carries $O(e^{-2L})$,
giving the stated Kasner value of $I$ and timelike gradient.
The levels have bounded graph derivatives, so their normal
differs from the slice normal by $O(e^{-2L})$ in this frame.
The mixed second form multiplied by the lapse still tends
to the diagonal velocity in the principal axes. Its gaps
give the eigenform estimate, and exterior multiplication
removes the length derivatives.

At the reference \eqref{e:twist-gradient} the three limiting
level differentials are independent at $o$ since the $w_i$
vanish there and have independent differentials. Shrink the
chart once to preserve this strict inequality. For large $L$
the four intrinsic scalars have full rank somewhere and
therefore on a dense open set by analyticity. The signs of
the eigenforms drop out of the scalars. Any local Killing
field must vanish on that set and hence throughout its
domain near the initial surface.
\end{proof}
\section{A line of repeated spatial transitions}
\label{s:spike-volume}

The polynomial family determines a profile at any point
with the same five vanishing derivatives. This holds
in the convergent construction with arbitrary higher
jets, even though at the quadratic angle distinct terms
can have the same frequency. We use it to prescribe
whole circles of repeated transitions on the torus.

\begin{theorem}\label{t:spike-line}
In Theorem~\ref{t:fixed-direction} take $U=u_0$ of
\eqref{e:spike-angles}. At any label where the free
coframe satisfies
\begin{equation}\label{e:spike-line-jet}
       e=0\text{ in }\eqref{e:spike-five},\qquad
                     (X_3^2 f)(X_2^3 f)\ne0 ,
\end{equation}
the spectra, times and pointed limits are those of
Theorem~\ref{t:repeated-spikes}.

For any finite union of parallel coordinate circles
on $\TT^3$ there are analytic vacuum data with this
behaviour at every label on the circles. Off the
circles there is at least one nonzero ordinary
determinant in every five consecutive ordinary
vertices. Every future inextendible causal curve has
infinitely many curvature excursions, all future causal
geodesics have finite affine length, and almost every
label has an ordinary Bianchi II tail. The data admit
no local spacetime Killing fields near the initial
surface.
\end{theorem}

\begin{proof}
\emph{The leading coframe.}
Normalize the determinant and the two nonzero derivatives
in \eqref{e:spike-line-jet} by constant row factors,
as in \eqref{e:spike-normalize}, retaining these factors
separately. In volume coordinates centred at the label
take the coframe to be the coordinate rows at the
centre. Choose the surface $x=0$ tangent there to the
first two fields. Take $y,z$ constant along $X_3$,
choosing $y$ so the first row on the surface is a
multiple of $\dd y$. Complete to volume coordinates by
integration. Preserving the first jets of the coordinates
at the centre, we have thus arranged
\[
 \theta_1=A(\dd y+q\,\dd z),\qquad
 q|_{x=0}=0,\qquad f=A^2 q_x,\qquad
 \theta_2=B\,\dd y+C\,\dd z .
\]
In particular $X_3$ is a multiple of $\partial_x$,
and $X_2 y=-q X_2 z$. Thus \eqref{e:spike-line-jet}
gives $f=f_x=f_z=f_{xz}=f_{zz}=0$ and
$f_{xx}=X_3^2 f$, $f_{zzz}=X_2^3 f$ at the centre.
Indeed $q=\dd q=0$ there and $q_{zz}=0$.

Let $\delta_s$ dilate $(y,z,x)$ with degrees
$w=(11,2,3)$. As $s\downarrow0$ the jets of
$\theta_{s,j}=s^{-w_j}\delta_s^*\theta_j$ tend to
those of \eqref{e:spike-family} with the two pure
powers alone. This follows by integrating $q_x$.
In the third row the coefficient of $\dd z$ vanishes
at the centre, so it disappears in the limit.

\smallskip\noindent\emph{Volume coefficients.}
Write the volume series as
\[
           Z(t)=\sum_\mu A_\mu e^{-2L|\mu|_1-2r_\mu t},
                         \qquad r_\mu=-\mu\nu ,
\]
including the free lengths before the translation in
$A_\mu$. Put $v=(3,-6,-5)^t$. We have
\begin{equation}\label{e:spike-halfspace}
 A_\mu\ne0\ \Longrightarrow\ \mu v\le-8,\qquad
 A_\mu(\theta)=A_\mu(\theta_0)\quad\text{if }\mu v=-8 ,
\end{equation}
where $\theta_0$ denotes the limiting coframe, with
the same constant row factors restored. Indeed $\delta_s$
has Jacobian $s^{16}$. Pull back and multiply all lengths
by $s^{-8}$, so harmonic time and the velocity are
unchanged. This scales the squared volume at the
centre by $s^{-16}$. On the free side this gives
the rows $s^{v_j}\theta_{s,j}$. Thus
\[
 s^{2\mu v} A_\mu(\theta_s)=s^{-16} A_\mu(\theta).
\]
One can separate the weights here by arbitrary constant
row factors. The coefficients on the left before the
power of $s$ converge by the jet limit, proving
\eqref{e:spike-halfspace}.

Write $R_i=R_{G_{i-1}\cdots G_0}$, $R_0=I$,
$\mu_i=L_Z R_i$, and $v_i=R_i v=(3,m_i-8,m_{i+1}-8)^t$.
Then $\mu_i v=-8$ and $A_{\mu_i}>0$ by
\eqref{e:extreme} and \eqref{e:spike-hankel}. In fact
the frequencies $h_i=r_{\mu_i}$ have no other
contributions. The primitive integral annihilator of
$\nu$ is $w=(11,2,3)=v^t\mathsf G$, with $w^2=6$.
For a coincidence $\mu=\mu_i+jw$, $j\in\ZZ$, the
square bound gives $6j^2-16j\le0$, while
\eqref{e:spike-halfspace} gives $j\le0$.
Since $h_i\to0$, this proves nontermination by
\eqref{e:fixed-last}.

\smallskip\noindent\emph{The terms at a transition.}
Put
\[
 B_i=e^{-L|\mu_i|_1}\sqrt{A_{\mu_i}},\qquad
 E_i(t)=B_i^2e^{-2h_i t},\qquad
 t_i=\frac{\log(B_i/B_{i+1})}{h_i-h_{i+1}} .
\]
Let $\bar u_i=m_i-u_i$. Use the conjugate pairs
$z_i^\dagger=Q_i^\dagger(\bar u_i,1)^t$ as in
\eqref{e:spike-asymptote}, so $Q_i^\dagger/Q_i=\lambda^i$.
For some $a=L A+O(1)$ we have
\begin{equation}\label{e:spike-line-times}
 -\log B_i=a h(z_i^\dagger)+O(i+L),\qquad
 t_i=(a+o(1))\lambda^{2i},\qquad A=5+3\sqrt3/2 .
\end{equation}
Indeed by \eqref{e:spike-halfspace} we can use
$\theta_0$. The normalizations of the pure powers give
$\ell_{i+1}=R_{G_i}\ell_i+O(1)$ exactly as in
\eqref{e:spike-asymptote}, now starting at
$\ell_0=-L\one+O(1)$. The coefficient of the growing
direction follows from
\[
       \one=-A k(\bar u_0,1)-(10-A)k(u_0,1)+8v/3 .
\]
This proves the first estimate. The height differences
for the original and conjugate pairs then give the second.

At $t_i$ express any weight in the frame
$\eta=\mu R_i^{-1}$. It is integral and future timelike,
with $\eta^2\le L_Z^2$, by Section~\ref{s:polynomials}.
In particular $\eta_3\ge1$. By the same decomposition
of $\one$,
\[
 L|\mu|_1+r_\mu t_i
    =(Q_i^\dagger)^2\big(L A K_i(\eta)+O(|\eta|)\big),
 \qquad
 K_i(\eta)=-\eta\big(k(u_i,1)+k(\bar u_i,1)\big)
\]
for $i$ sufficiently large after fixing $L$. The error
constant is independent of $L$. The two linear forms
are
\[
 K_i(\eta)=
 \begin{cases}
      -2\eta v_i/3+4\eta_3/3 &m_i=2,\\
      -\eta v_i+3\eta_3 &m_i=3 .
 \end{cases}
\]
As $\eta v_i\le-8$, the minimum requires
$\eta v_i=-8$ and $\eta_3=1$. Imposing the square
bound and the odd sum of the components leaves
\begin{equation}\label{e:spike-segment}
     \eta=L_Z+j\,b_i,\quad 0\le j\le m_i+1,\qquad
     b_i=\begin{cases}
           (4,2,0)&m_i=2,\\
           (5,3,0)&m_i=3 .
         \end{cases}
\end{equation}
The endpoints in the original frame are $\mu_i,\mu_{i+1}$.
Off this segment the gap in $K_i$ is at least
$c(1+|\eta|)$ by discreteness and strict positivity on
the unit future cone. The coefficient bound
$|A_\mu|\le e^{C|\mu|_1}$ and
$|\mu|_1\le C\lambda^i|\eta|$ therefore make the
absolute sum off the segment at most
$E_i(t_i)e^{-c L\lambda^i}$ for $L$ large. Here
$(Q_i^\dagger)^2\asymp\lambda^i$ and
$|\log A_{\mu_i}|\le C\lambda^i$ by the same
normalizations without translation.

On the segment each term at time $t$ has modulus
at most
\[
                 C E_i(t)^{1-\xi} E_{i+1}(t)^\xi ,
                     \qquad \xi=j/(m_i+1).
\]
To see this, use $\theta_0$ again. By
\eqref{e:extreme} the translated coefficient at
$\eta R_i$ is $p_i^3 e^{2\eta\ell_i}$ times the
coefficient at $\eta$ on the normalized pure powers.
Indeed taking out $\sqrt{p_i}$ from the rows and
$p_i$ from the velocity scales the squared volume by
$p_i^{-3}$ after changing time to $p_i t$.
There are only finitely many normalized coefficients
and the endpoint coefficients are bounded below.
The claimed bound follows by affine interpolation of
the exponents.

Between $t_{i-1}$ and $t_i$, divide by $E_i(t)$ and
interpolate the off-segment bounds at both ends for
each term outside the two adjacent segments. Their
sum stays exponentially small by H\"older's inequality.
The segment bounds now give $Z/E_i\to1$ away from
bounded windows at the ends, with times measured in
units of $1/Q_i^2$. At $t_i+s/Q_i^2$, along a
subsequence of fixed parity, we have locally uniformly
in $s$
\begin{equation}\label{e:spike-line-profile}
 \frac{Z(t_i+s/Q_i^2)}{E_i(t_i+s/Q_i^2)}
      \longrightarrow \sum_{j=0}^{m+1} b_j' e^{2j(2u-m)s},
         \qquad b_0'=b_{m+1}'=1 ,
\end{equation}
where $m=m_i$, $u=u_i$. This uses $b_i k(u,1)=2u-m$.

\smallskip\noindent\emph{Recovery of the spatial profile.}
The sums of Proposition~\ref{p:sums} give
$Z\asymp Z_*$ with $\log Z_*$ convex. Hence throughout
$[t_{i-1},t_i]$ we have $Z\asymp E_i$ and
$H_*\asymp Q_i^2$. For the lower bound near an endpoint
extrapolate the chord of $\log Z_*$ from two points
well inside the interval at fixed large distances
in scaled time from that endpoint. The upper bound
was proved above. For the derivative of $\log Z_*$
use chords from the middle of the preceding and
following intervals, where the slopes of the three
exponentials are comparable in modulus.

We may therefore apply Proposition~\ref{p:visible}.
In \eqref{e:spike-line-profile} the two extreme rates
identify the two ends uniquely. Indeed there are only
finitely many relative matrices by
\eqref{e:relative-matrix}, and the coincidence calculation
at $\mu_i$ gives uniqueness even among all weights of
square $L_Z^2$. Thus the ends are $z_i,z_{i+1}$.
Away from the windows the sole exponential gives Kasner.

Put $X=e^{(2u-m)s}$ and $Y=e^{s/3}$. These exponentials
are algebraically independent since $u$ is irrational.
In \eqref{e:gowdy-polynomial} the last nonzero moment
has index $m$ by the outgoing height, and the moments
are constant multiples of $X Y^{3(m-j)}$. The
coefficient of $X^2$ is the sum of the squares of
the entries of $\mathsf H(b)/X$. Independence of $Y$
forces each entry to be constant in $Y$, so all
moments below $m$ vanish. For the second model,
available at $m=2$, the five parameters in
\eqref{e:complex-volume} are multiples of
\[
                   XY^6,\quad XY^3,\quad X,\quad
                   XY^{-3},\quad Y^2
\]
in the order $(e,\gamma,d,a,b)$, since
$2u-u^2=2/3$. The constant term in $X$ is $(1+b^2)^2$,
so $b=0$. A nonzero $a$ would give degree eight in
$X$ instead of six. With $a=b=0$, the powers $Y^{12}$
and $Y^6$ in the coefficient of $X^2$ force first $e$
and then $\gamma$ to vanish. This leaves the same
quadratic profile. Thus \eqref{e:ten} and the first
model give only the two visible spectra, with equal
weights at $t_i$ by the two unit coefficients.

\smallskip\noindent\emph{Prescription on circles.}
Let $\Gamma$ be the prescribed union of circles in
the $y$ direction. Translate the origin so that
$\Gamma\cap(-\Gamma)=\varnothing$. In the analytic
coframe chart of Section~\ref{s:all-positions} we
need to fix the seven functions
\[
     \mathcal J_{ij}=(X_2^i X_3^j f)|_\Gamma,\qquad
                            2i+3j\le6 .
\]
Use order $s\ge9$ and the Fourier weight
$e^{r|k|_\infty}$, writing $H_r^s$ for this space.
Take target orders $s-1$ for momentum and $s-i-j-2$
on each circle for $\mathcal J_{ij}$, with the same
width $r$. The maps are smooth near the identity.
Indeed the trace loses one derivative by Cauchy--Schwarz
in the two transverse frequencies, and the weight
dominates $e^{r|k_y|}$.

Write $P_0,J_0$ for the differentials of
$(\mathcal P,\mathcal J)$ at the identity.
We construct a bounded right inverse of $J_0$ on
$\ker P_0$. With $\mu_i$ now as in \eqref{e:free-frame}
take the coframe variation
\begin{equation}\label{e:spike-trace}
  H_{12}=\partial_x G,\qquad
  H_{32}=-\frac{\mu_1-\mu_2}{\mu_3-\mu_2}\partial_y G
\end{equation}
and all other entries zero. Indeed
\[
 \begin{aligned}
 (P_0 H)_j&=\sum_i(\mu_i-\mu_j)\partial_i H_{ij}
                         -\sum_i\mu_i\partial_j H_{ii},\\
 (J_0 H)_{ij}&=(\partial_z^i\partial_x^{j+2}G)|_\Gamma
 \end{aligned}
\]
with the last identity for \eqref{e:spike-trace}.
For each frequency $n$ in $y$ put $N=6+|n|$. At
one transverse point prescribe one derivative of
order $l=i+j+2$ in this list to be one and the others
zero. This can be done with frequencies in $[-N,N]^2$
and coefficient $\ell^2$ norm at most $C N^{-l-1}$.
Indeed after centring take the Gram matrix of the
listed Fourier monomials on the grid $k/N$, with
normalized counting measure. It tends to a positive
definite integral matrix and is nonsingular for every
$N\ge6$ by polynomial interpolation. Taking the
dual polynomial times the normalized point masses
and $N^{-l}$ gives the claim.

Multiply by a fixed trigonometric polynomial with
jet one through order five at the chosen point and
jet zero at the others and their negatives, including
the negative of the chosen point. Such polynomials
exist by interpolation, for instance by Fourier
approximation of smooth functions and finite
dimensionality of the jet range. This enlarges the
frequency box by a fixed constant. Taking one derivative
in \eqref{e:spike-trace} costs $O(N)$ and the
exponential weight costs $O(e^{r|n|})$. Thus for
unit target coefficient the norm is bounded by
$C e^{r|n|}N^{s-l}$, as required. Summing gives a
right inverse $E$ at positive width and at width zero.
It commutes with translations in $y$ and takes smooth
functions to smooth fields. The same construction
followed by adding the reflected variation gives
even fields for arbitrary traces on $\Gamma$.

On mean zero sources let
$R_P=P_0^*(P_0P_0^*)^{-1}$. A simultaneous inverse is
\[
        R(g,h)=R_Pg+E(h-J_0R_P g).
\]
First use even coframe coefficients with odd momentum,
as in Section~\ref{s:all-positions}. By the implicit
function theorem prescribe the five zero traces and
both top traces equal to a small constant $\delta>0$
in a path of solutions through the identity. We can
also arrange that the tangent at zero has the two-jet
of the variation in \eqref{e:twist-gradient} at a
point $o$ off the circles and their negatives, with
$o\ne-o$. In fact the trace variation above may be
made zero to this order at $o,-o$ by the same
interpolation, choosing their transverse coordinates
away from the selected points. Add cyclic versions
of \eqref{e:spike-trace}, with first entry
$H_{i,i+2}=\partial_{i+1}G_i$ and compensating entry
in row $i+1$, column $i+2$. Take the cubic jet of
$G_i$ at $o$ to be $x_{i+1}^3/3$ in centred coordinates,
zero jets at $-o$ and vanishing through order five
on all the circles and their negatives. Symmetrize
as before. These variations lie in the simultaneous
kernel.

For small $\delta$ the three twists have a common
zero near $o$, with independent gradients and
$\dd w_i(e_{i+1})\ne0$ there. This follows by dividing
the twists by $\delta$ and applying the implicit
function theorem. Thus the adjoint equation
\eqref{e:adjoint-frame} forces $Y=0$ there and
$a_{i+1}=2a_i$ by differentiation. The first jet
of $Y$ vanishes and the same criterion persists on
a neighbourhood of the coframe.

\smallskip\noindent\emph{Variations off the circles.}
We show that after passing to unrestricted coframes
with these fixed traces, every momentum jet off
$\Gamma$ can still be varied. Write $(P,J)$ for
the differential at the reference just constructed.
At width zero $(P,J)$ has closed range of codimension
at most three. Indeed project momentum to mean zero
along the three components of a fixed scalar bump
of integral one supported away from $\Gamma$.
The projected operator composed with $R$ is close
to the identity. For an annihilator $(Y,\Lambda)$,
$P^*Y=0$ off $\Gamma$ since the other term is supported
on $\Gamma$. Ellipticity, the zero near $o$ and the
first jet equations in Section~\ref{s:all-positions}
force $Y=0$ on the connected complement. It therefore
annihilates the three bumps used in projecting. The
projected surjectivity now gives $Y=\Lambda=0$.

Use the ordinary mean projection and supplement $R$
by three fixed trigonometric polynomial columns to
make its composition with $(P,J)$ invertible. This
is possible by the surjectivity just proved and
density at width zero. It also gives a bounded right
inverse at positive width. Indeed the projected block
is invertible by the same small perturbation of the
identity there and the remaining three by three
matrix is identical at both widths. Use this inverse
in the implicit function theorem for a chart with
the prescribed traces, retaining the same construction
of the linear inverse at nearby members.

For the jet argument we check smoothness of the inverse
at width zero. For smooth sources the inputs $(g,h)$
to $R$ in the supplemented inverse have all $y$
derivatives at their original orders. This follows
by conjugating the invertible composition by $y$
translation, which is smooth in operator norm since
$R$ commutes with translation and the coefficients
and extra columns are smooth. Thus $h-J_0R_Pg$ is
smooth on the circles. The resulting variation is
$R_Pg$ plus a smooth field. Now $P R_Pg$ is smooth
and $P P_0^*$ is elliptic by smallness, so $g$ is
smooth as well. These estimates give continuity in
smooth norms.

Consequently Fourier truncation followed by projection
approximates the smooth simultaneous kernel at any
finite order by its analytic kernel in the chart.
A functional on jets at a point off $\Gamma$ killing
these variations is $P^*Y+J^*\Lambda$ for distributions
$Y,\Lambda$, by the smooth right inverse. Away from
the point and $\Gamma$, the smooth solution of the
adjoint equation extends across the point by the
first jet argument in Section~\ref{s:all-positions}.
It then vanishes off $\Gamma$. Thus near the point
only the distribution supported there remains. The
symbol argument of that section again gives precisely
the linearized momentum restrictions on the jet.

Apply Proposition~\ref{p:ordinary-restart} and the
argument of Theorem~\ref{t:all-positions} on the
compact sets of distance at least $1/q$ from $\Gamma$,
for positive integers $q$. Since the digits are at
most two, a residual set in the chart has the claimed
five vertex property throughout the complement. On
$\Gamma$ the first part of the proof applies. This
gives nontermination everywhere, and the arguments
for arbitrary observers, geodesic lengths and absence
of Killing fields in Theorem~\ref{t:all-positions}
apply unchanged. The last uses the independent
gradients at the common zero near $o$.
\end{proof}
\section{Analytic scattering at repeated frequencies}\label{s:scattering}

For the data in \eqref{e:line-start} take independent
bounded holomorphic initial fields $u_{\rm in}$ on a
fixed spatial polydisk, writing
$r\nu(h)=v+\nu_{\rm var}(h)$, $\nu_{\rm var}(0)=0$.
Centre all variables other than $v$ at
\eqref{e:flag-test}, $\ell=\ell_*$, $\nu_{\rm var}=0$.
Denote their variation by $g$ in a unit ball allowing
$\epsilon_0 r$ in length and arbitrary fixed bounds
on the other variations. Allow fixed extra room about
the ball. Choose $\epsilon_0$ small, then $r$ large.
We use the scales of Section~\ref{s:flags}, starting
at $R_0=r$, $W_0=I$. Write $R=R_n$, $W=W_n$ and
\[
 w_R=R^{-100000},\qquad m_R=\lceil R^4\rceil,\qquad
 S_R=R^{41/20}.
\]
Denote by $\cE_{W,m}(t;f)$ the sum \eqref{e:analytic-table}
over $\mu\in L+Q_+$ with $\mu W^{-1}\in L+Q_+$ and
$\mathrm{ht}(\mu W^{-1}-L)\le m$, replacing the original
height cutoff. All coefficients are still evaluated
in the initial variables. By \eqref{e:extreme} this is
$\cT_{[m]}(t-T;F_T^0S_W f)$ wherever the word is
defined. Its original heights are at most $CR^5$ for
$m=m_R$.

\begin{theorem}\label{t:scattering}
There are holomorphic centres $v_n(g)$ and free data
$f_n(g,v;h)$ for $|v-v_n|,|h|<w_R$, real on real
inputs, with $r(f_n)_\nu(g,v_n;0)=f(U)$ and
$f_0=\mathcal I_{[m_r]}u_{\rm in}$. The continued
Cauchy quantities satisfy
\begin{equation}\label{e:scattering}
 \cA_L(F_t u_{\rm in})=\cE_{W,m_R}(t;f_n)+O(e^{-R^{4.9}}),
 \quad S_R\le\Re t\le R^{500},\quad |\Im t|\le R^{500}.
\end{equation}
The first range starts at zero. On real inputs in
the half domains, the imaginary time range extends
to any preassigned power of $R$ with error
$O(e^{-R^{4.3}})$ through fixed spatial and time
orders. For vacuum data the free constraints
of $f_n$ and their fixed spatial derivatives at the
centre are $O(e^{-R^{0.8}})$.
On $|v-v_n|,|h|\le R^{-104000}$,
\begin{equation}\label{e:scattering-change}
        |f_{n+1}-f_n|+|v_{n+1}-v_n|\le e^{-R^{4.8}} .
\end{equation}
At $v=v_\infty(g)=\lim v_n(g)$ the free jets converge
order by order to holomorphic jets $f_\infty$ with
$\nu_\infty(0)=v_0$. For a fixed finite Gevrey order $s$,
\begin{equation}\label{e:scattering-jets}
 |v_\infty-f(U)|\le e^{-cr},\qquad
 |\partial^k(f_\infty-u_{\rm in})(0)|
       \le e^{-cr} C^{k+1}(k!)^s .
\end{equation}
Through any fixed spatial and time order at the centre,
for $S_R\le\Re t\le2S_{R_{n+1}}$, $|\Im t|\le R^{500}$,
\begin{equation}\label{e:scattering-limit}
 \cA_L(F_t u_{\rm in})=\cT_{[\lfloor R^3\rfloor]}(t;f_\infty)
                                     +O(e^{-R^{5/2}}).
\end{equation}
\end{theorem}

\subsection{Moving the Cauchy section}

Use nested input balls of radii decreasing from $3/2$
by $c_0/(n+1)^2$ to a number greater than one. Reserve
parts of this margin successively within a step.
Initially Lemma~\ref{l:complex} applies even with
fourfold widths and $f_0-u_{\rm in}=O(e^{-cr})$.
In scaled coordinates $(\ell/r,C,r\nu,p)$ the central
velocity derivative in $v$ is $I+O(e^{-cr})$, so the
centre exists by inversion. The same bounds at later
steps follow inductively from \eqref{e:scattering-change}.
Indeed each increment at scale $Q$ costs at most
$k!(C Q^{104000})^k$ for $k$ derivatives on its inner
domain. Maximizing $Q^{104000k}\exp(-Q^{4.8}/2)$
gives \eqref{e:scattering-jets} by summation with
$s=1+104000/4.8$. Fixed $g$
derivatives are allowed by taking Cauchy estimates
with $v-v_n(g)$ fixed, or on input balls of radius
$c w_Q^2/(n+1)^2$. These estimates give the jet bounds
of Section~\ref{s:flags}.

For clarity we verify the determinant required there.
At the test input work in the fixed coframe
$(\dd y+x\dd z,\dd z,\dd x)$. Spatial constants remain
constant and the linearization on polynomials uses the
derivatives $\partial_y,\partial_z-x\partial_y,\partial_x$
with coefficients constant in space. Each derivative
strictly lowers the order by total degree and then
$y$ degree. This holds for the original Hamiltonian
equations, hence for their analytic continuation,
and for the homological recursion and its inverse.
Thus the derivative on normalized Taylor monomials
of order through $m$ centred at the point is triangular,
each diagonal block the constant variation in twelve
variables. In scaled coordinates this block differs
from identity by less than $1/4$. The determinant and
inverse determinant are therefore bounded by
$\mathcal B$, including the fixed changes of scale.
The test solution has $k_c=1$, momenta initially
exponentially close to their test values and $p_\chi$
exponentially small. Curvature reflections of this
homogeneous field leave the momenta fixed, and the
swap shifts sum to $O(1/r)$ by \eqref{e:radial-word}.
We check below that the recovery preserves this test.

Write $Q=R_n$, $R=R_{n+1}$ for one step. In the old
quarter widths apply the circle construction to $f_n$.
The new time $T$ of \eqref{e:deep-time} lies in the old
time domain. On the circle select the old deep section
as well, with time zero at the first step. With
$g_*=F_T^0S_W f_n$ for the new word, we have
\[
 \cA_L(F_Tu_{\rm in})=\cT_{[m_R]}(0;g_*)+O(e^{-Q^{4.88}}).
\]
Common terms agree exactly. Terms only in the old
sum have new height between $m_R+1$ and $CRQ^5<R^7$,
so are bounded in sum by $e^{-cR^5}$ at the new
section. Those only in the new sum have old height
above $m_Q$ and at most $CQR^5<Q^7$. From the old
deep section forward causality gives the bound
$e^{-cQ^5}$. Use the coefficient estimate in
Lemma~\ref{l:complex} in each case.

Recover the true triangular data $u_*$ at $T$.
The algebraic relations and equations after clearing
the three principal denominators continue from the
initial germ, so this recovery gives the same Cauchy
germ. Logarithms can be chosen locally. Apply
Lemma~\ref{l:complex} first at time zero and then
at positive times to obtain on each arc
\begin{equation}\label{e:local-scattering}
 \begin{split}
 f'&=S_W^{-1}F_{-T}^0\mathcal I_{[m_R]}u_*
                              =f_n+O(e^{-Q^{4.85}}),\\
 \cA_L(F_tu_{\rm in})&=\cE_{W,m_R}(t;f')+O(e^{-cR^5}).
 \end{split}
\end{equation}
The inverse word and principal recovery cost at most
$\mathcal B e^{CR^{3/2}}$ on interior disks. The second
line gains new precision by starting with $u_*$ itself.
The true rows continue throughout the parameter disk
by integrating their boundary values against
$\dd\xi/(2\pi i\xi)$ at its centre. Indeed one can
translate the whole disk slightly with the observation
point. On the open time overlap this formula recovers
the old rows by Cauchy's formula. Uniqueness identifies
all the resulting local continuations. On replacing
$f'$ by $f_n$ the error in the second line is at most
$e^{-Q^{4.84}}$ throughout the disk by the maximum
principle, using the word on its boundary only.

\subsection{Recovering the incident rows}

We explain why an exact resonance does not force a
choice between coincident rows. For $|h_0|\le100Q^{-104000}$
and $|\zeta-v_0|\le Q^{-100100}$ solve
\begin{equation}\label{e:node}
       (f_n)_\nu(g,V(g,h_0;\zeta);h_0)=\zeta .
\end{equation}
The inverse derivative estimate places $V$ within
$w_Q/4$ of the old centre. For real $\zeta$ use this
function as circle centre with tube width $H^{-12}$
for $H\ge R^{600}$ a fixed power of $Q$. Shrink the
spatial disk accordingly. On the whole disk the
imaginary part of $W(f_n)_\nu$ is at most $H^{-9}$.
The recovered data at the deep time differ from their
free comparison by $O(e^{-cR})$, so the second form
of Lemma~\ref{l:complex} applies on the circle up to
imaginary time $H$. The interior continuation works
as above, allowing complex $g,h_0$ for fixed real
$\zeta$.

Take $N=\lceil R^6\rceil$, $D=Q^{-101000}$ and
a tensor product of $N$ Chebyshev zeros per coordinate
in $v_0+[-D,D]^3$. Translate the grid by at most
$DQ^{-20}$ so that every node satisfies
\[
          |\beta\zeta_i|\ge D Q^{-200}
            \qquad (0<|\beta|\le R^7,\ \beta\in\ZZ^3).
\]
Each forbidden slab takes at most $CQ^{-180}$ of
the translation volume and there are $O(N^3 R^{21})$.
At the inputs \eqref{e:node} read the rows on
$S_R+i[-H,H]$, $H=Q^{103000}$. Multiply by
$e^{-2(S_R+i\tau)L\zeta_i}$ and integrate against
$K(\tau-i S_R)$ where
\begin{equation}\label{e:flat-kernel}
 K(\tau)=\frac{\sin(\Delta\tau)}{\pi\tau}
       \left(\frac{\sin(\Delta\tau/(4k))}
                        {\Delta\tau/(4k)}\right)^k,\qquad
       \Delta=Q^{-102000},\quad k=2N .
\end{equation}
The Fourier transform of $K$, by convolution, is one on
$[-3\Delta/4,3\Delta/4]$ and zero beyond $5\Delta/4$
in modulus. For $t=T+i\tau$, $0\le T\Delta\le1$, this gives
\begin{equation}\label{e:time-zero-projection}
 \int_\RR K(\tau-iT)e^{\omega t}P(t)\,\dd\tau
     =\begin{cases}
       P(0),&|\omega|\le 3\Delta/4,\\
       0,&|\omega|\ge 5\Delta/4
       \end{cases}
 \qquad (\omega\in\RR,\ \deg P<k).
\end{equation}
Indeed translate the contour in $\tau-iT$ to the real
axis and differentiate the constant Fourier values.
The integral norm of the kernel on the segment is
$O(1+\log(H\Delta))$ and the tail is bounded by
$C|\tau|^{-1}(4k/(\Delta|\tau|))^k$ throughout this strip.

On the narrow circle only the incident weight survives.
Indeed the original rows have size $O(R^5)$ and
$|\nu'-\zeta_i|\le H^{-8}$. Expand the small exponential
of this difference through order $\lfloor k/2\rfloor$.
All time degrees before expansion are $O(R^5)$.
The Taylor error and omitted tails cost at most
$e^{-cR^6\log R}$ times $\mathcal B^{CR^5}$ since
$H\Delta=Q^{1000}$. The real compensation costs
$e^{CR^{2.1}}$. Thus \eqref{e:time-zero-projection} gives the integral $P_i$
to within $O(e^{-c'R^5})$ as
\begin{equation}\label{e:incident-integral}
                         e^{2L(\ell')}A_L(f').
\end{equation}
Replace $f'$ by $f_n$ on the
circle and apply the maximum principle. At the
specified input $P_i=e^{2L(\ell_n)}A_L(f_n)+O(e^{-Q^{4.83}})$.

Interpolate the integrals at $\zeta=(f_n)_\nu(g,v;h_0)$
for $|v-v_n|,|h_0|\le50Q^{-104000}$. The scaled target
is within $2Q^{-20}$ of zero. The product interpolation
norm is at most $CN^3$, since discrete cosine coefficients
are bounded by twice the largest sample in one dimension
and the Chebyshev polynomials at this complex target
are bounded by the cosine formula. Taylor truncation
in each variable below $N$ for the comparison on
$|\zeta-v_0|\le Q^{-100100}$ costs at most
$e^{-cN\log Q}$ times its supremum. This recovers
the incident expression for $f_n$ to $e^{-Q^{4.82}}$.
Divide by the three principal scalars of modulus at
least $e^{-Cr}$ and extract $C$ from the two rank one
rows and $\nu,p$ from the lower mixed matrix.
This defines $f_{n+1}$ and proves
\eqref{e:scattering-change} by inversion for $v_{n+1}$.
Conjugation symmetry gives reality.

At the test input the nodes and interpolation coefficients
are spatial constants. For a polynomial variation the
change of a node input is a constant adjustment determined
by the value at $h_0$ of the triangular variation in
\eqref{e:node}. As $h_0$ varies, this contributes the
same constant block on every monomial, as does the
variation of the target in the interpolation coefficients.
The scalar integrations commute with conversion to the
fixed coframe, where recovery only removes the $x$ in
$q$. Thus the triangular test used at the start of
the induction is preserved.

\subsection{Precision on the full ball}

For $\|g\|\le\exp(-P_1(\log R))$, with $P_1$ sufficiently
large, one deep time and one choice of branches work
over the entire $\zeta$ disk in \eqref{e:node}.
Indeed at the test input the active factors are bounded
away from zero, the velocity changes have relative size
$O(R^C Q^{-100100})$, and at swaps the changes in
momenta have amplification bounded by
$\prod(1+C|\nu_i|)$ with $\sum|\nu_i|\le C/r$.
The finite word estimate then gives the claimed
neighbourhood. Here $f'$ in \eqref{e:local-scattering}
is holomorphic in $\zeta$. Interpolate
\eqref{e:incident-integral} itself, bounded by $e^{CR^3}$
on the larger disk. Thus $|f_{n+1}-f'|\le e^{-cR^5}$
there at the target, also on an interior spatial disk.
This gives the same precision for the new row error.

Elsewhere use a new circle with centre $v_n$ and
width $40Q^{-104000}$ inside the domain of the increment.
On $|v-v_n|,|h|\le10Q^{-104000}$ the row error is bounded
by one by \eqref{e:local-scattering}, the increment
and the maximum principle. At fixed $v-v_n,h,t$ apply
the three circles theorem on each radial complex line
in $g$. The margin to the next working ball is at
least $1/P(\log R)$, so the negative logarithm on
that ball is at least $cR^5/P_2(\log R)>R^{4.9}$.
Since $w_R\le Q^{-105000}$ this proves
\eqref{e:scattering}. For real input and spatial point
use the narrow circle about \eqref{e:node} once more,
replacing $f'$ by $f_{n+1}$ by the increment there.
This gives the larger imaginary range, since
$Q^{4.8}\ge R^{4.8/1.1}$. The same circle works on
a spatial disk of radius $H^{-20}$ about the real
point, preserving the bound $H^{-9}$ on the imaginary
velocities by \eqref{e:scattering-change} and the word
bound. Cauchy estimates there and with a fixed time
margin give the derivative assertion.

To pass to \eqref{e:scattering-limit}, original heights
above $R^3$ have current height at least $cR^2$.
Their sum is $O(e^{-cR^3})$ from the current section
forward on the circle, hence also inside. Missing
terms of original height at most $R^3$ have current
height between $m_R+1$ and $CR^4$ and can be added
with error $O(e^{-cR^5})$. Through original height
$R^3$ the cost of replacing the jets by their limits
is at most $e^{CR^{7/2}}$ times the increment bound,
by the total order estimate, \eqref{e:scattering-jets}
and the divisor circle in
Lemma~\ref{l:complex}. Fixed spatial and temporal
derivatives use the reserved margins.

\subsection{Constraints at the sections}

For completeness the constraint conclusion holds
in the following quantitative form at $v=v_\infty$.
Let $\mathcal J=\mathcal M+(t/2)\dd\mathcal H$. Then
\begin{equation}\label{e:constraint-limit}
 \begin{gathered}
 \lim_{t\to\infty}(\mathcal H,\mathcal J)
                  =(\mathcal H_0,\mathcal M_0)(f_\infty),\\
 |(\mathcal H_0,\mathcal M_0)(f_\infty)
        -(\mathcal H,\mathcal M)(0)|_{h=0}
 \le e^{-cr}\sup_{\rm initial}|(\mathcal H,\mathcal M)|.
 \end{gathered}
\end{equation}
The limit holds in each fixed spatial jet. Indeed
the contracted Bianchi identities at density one are
\[
 \dot{\mathcal H}=-2\partial_j(X^{ij}\mathcal M_i),
                     \qquad \dot{\mathcal M}=-\dd\mathcal H/2.
\]
On $[S_Q,S_R]$ we have $|X|\le e^{-c_1 Q}$ on an
interior polydisk of radius $c w_Q$ by the negative
root margin for the leading cofactor weight and
causality, first on the old circle and then inside.
Include the initial segment for $Q=r$. Scale space
and time to unit size and use
$(\mathcal H,e^{-c_1Q/3}\mathcal M)$ as unknowns.
All coefficients are $O(e^{-c_1Q/4})$ on smaller
disks. In the $k$-fold time integral split the
radius loss into $k$ equal parts. The cost $(Ck)^k$
is offset by $1/k!$ and the small coefficients.
Hence the scaled norm grows by at most a factor
$1+e^{-c_1Q/5}$, summable in the product, and at
the next step the momentum scale decreases. Using
$\dot{\mathcal J}=(t/2)\dd\dot{\mathcal H}$ bounds
the increments of both unscaled $\mathcal H,\mathcal J$
and fixed derivatives by $C_k e^{-c_2Q}$ times the
initial supremum.

At the new deep time on the circle, clearing the
principal denominators identifies these continued
constraints with those of $u_*$. Their difference
from the free expressions is $O(e^{-cR})$ by negative
root margins. The word preserves the free constraints
and free translation subtracts $(T/2)\dd\mathcal H_0$
from the momentum. Replacing $f'$ by $f_{n+1}$ and
moving to $S_R$ costs $O(e^{-cQ})$ in total. Both
expressions there are holomorphic throughout the disk.
The maximum principle and Cauchy estimates prove the
finite vacuum assertion, then \eqref{e:constraint-limit}
by passage to the limit. In particular if an initially
vacuum input near $f(U)$ in scaled velocity is adjusted
to the limiting centre by adding $s(1,0,0)^t/r$ to
$\nu$, then $s=0$. The scalar initial change is exactly
$-2s(\nu_2+\nu_3)/r$ since $\mathsf G_{11}=0$,
and the full initial constraint norm is $O(r^C|s|)$.
The limiting scalar vanishes at the centre, so
\eqref{e:constraint-limit} forces the assertion.
\section{Matching the scattering velocity to a physical label}\label{s:calibration}

On any of the prescribed cylinders put $z=q(u,1)^t$,
$V=q^2 f(u)$, so $k(Az)=R_A V$. Here $q$ denotes the
positive second member of the pair. Take analytic data
in the finite order neighbourhood of Theorem~\ref{t:disk}.
Consider a mark $a$ of depth $D$ on the record at $o$,
with cumulative operation $A$. Take
\begin{equation}\label{e:analytic-units}
 r=\eta D,\qquad q_a=(Az(o))_2,\qquad U=(Az(o))_1/q_a,
                 \qquad T=r q_a^2(t-t_a),
\end{equation}
where $\eta$ is small and fixed. If $p_*$ multiplies
original time differences to give the units of
\eqref{e:large-disk}, put $\lambda=p_*/q_a^2$.
Then $\lambda$ lies in a fixed positive compact interval.
Scale spacetime lengths by $c_0=(r/\lambda)e^{\sum\ell_{*,i}}$
and use spatial coordinates $h$ given by
$x=c_0^{-1}\diag(e^{\ell_{*,i}})h$ in the ordinary
coordinates $x$ of that mark. The density is one and
the central lengths are $\ell_*$, with $C=I,p=0$.
On a fixed disk all changes cost at most $e^{Cr}$,
so by \eqref{e:large-disk} the spatial variation of the
input is at most $e^{-cD}$. The actual ordered central
velocity $\kappa$ in ordinary units gives $v=\lambda\kappa$.

\begin{theorem}\label{t:calibration}
At every sufficiently deep mark, including remeasurement
of the slice about nearby prescribed labels with their
own \eqref{e:analytic-units}, the actual input satisfies
\[
                   v=v_\infty(g),\qquad \nu_\infty(0)=f(U)/r.
\]
Each level disk and the restriction of $q$ to it are
locally real analytic in ordinary coordinates. The
analytic radii and bounds are uniform on compact inner
pieces in a finite covering, including periodic angles.
\end{theorem}

\begin{proof}
Fix the coordinates at $o$ and put
$V_{a,n}(y)=R_A^{-1}r q_a^2(f_n)_\nu(g,v;h(y))$.
Given any fixed $P$, at all sufficiently late marks
\begin{equation}\label{e:first-velocity}
       |V_{a,0}(y)-V(y)|\le e^{-PD}
       \quad(y\in\Lambda,\ |y-o|\le e^{-C_0D}),
\end{equation}
where $C_0$ is independent of $P$.
Indeed on the ordinary disk expand the principal
coframe inverse of Section~\ref{s:polynomials}
through fixed spatial order $2K$. Rescale the spatial
radius by $e^{\gamma D/2}$, keeping components in the
original basis, so every old derivative gains
$e^{-\gamma D/2}$. The true finite divisors have a
margin. The inverse and forward compositions agree
through order $2K$ and have remainder
$O_K(e^{-c(K+1)D})$ by Taylor's formula on the
enlarged parameter disk. Transform these free rows
and their mixed matrix to the scattering coordinates
and factor as in Section~\ref{s:polynomials}. The
cost is $e^{Cr}$ and the pivots retain a margin.
Spatial order $2j$ has $c$ root degree $j$ and
height at most $C(j+1)$, hence all the terms through
$K$ occur in the first height truncation. The extra
terms are $O_K(e^{-c'(K+1)r})$ by the three negative
root margins and Lemma~\ref{l:complex}. The finite
spatial recursion commutes with the constant changes
of coordinates and units by uniqueness. Apply
$\mathcal I_{[m_r]}$ and use the composition estimate,
paying $e^{Cr}$ for principal division. Taking $K$
large, \eqref{e:lift} and Proposition~\ref{p:deep}
give \eqref{e:first-velocity}. This comparison also
works after recentring at each point.

Use the curve $y(s)$ with fixed transverse coordinates
and angle $u(o)+s$. On inner domains containing the
centre, with primes denoting this derivative,
\begin{equation}\label{e:angular-jet}
 |V_{a,n}'(0)-V'(0)|\le e^{-cD},\qquad |V_{a,n}''|\le e^{C_0D}.
\end{equation}
For the second bound use \eqref{e:mark-size}, the
chart estimates and the fixed derivatives of the
increments. For the first take another prescribed
angle with $|s|\asymp e^{-3C_0D}$ by regularity and
difference \eqref{e:first-velocity} with $P>6C_0$.
The increments cost $O(e^{C_0D-r^{4.7}})$ after
differentiation. The same proof permits recentring
and orthogonalizing pointwise at fixed $U,r,\lambda$.

Take a large $Q$ and a fixed finite number of marks
$a$ with $D\le\log Q$, each read at a scale
$Q\le R_a\le Q^{1.1}$ for which the actual input lies
in the central quarter width. Write $V_a^Q$ for these
readings, using a common $V$ on overlaps after the
fixed integral change. As comparison take the first
mark $b$ at depth at least $2\log Q$, thus at most
$C_b\log Q$. Starting there, \eqref{e:first-velocity}
and \eqref{e:scattering-change} put the actual input
in each successive quarter width up to the first
scale reaching $Q$. Indeed inversion in $v$ costs
only a power of the depth and the reading error is
at most $e^{-PD_b}+C D_b^C e^{-r_b^{4.7}}$.

Let $d>0$ be the dimension of the regular angle
measure and choose $J>\max(200,30/d)$. Take
$M>\max(10J,200000)$ so large that $|s|\le Q^{-M}$
lies within all the preceding spatial half widths
and the second derivative error in slopes is at
most $Q^{-1000}$. Then take $P>10M+10C_0$. On this
interval at prescribed angles
\begin{equation}\label{e:later-reading}
                      |V_b^Q(y(s))-V(y(s))|\le Q^{-3M}.
\end{equation}
Observe all the rows at the common original times
$t=Q^3+i\tau$, $|\tau|\le Q^{M+4J+1000}$. The time
multipliers, their inverses and the starting times
are bounded by powers of $\log Q$, and $1.1(41/20)<3$.
Real uniqueness up to the last initial slice followed
by analytic continuation identifies the germs, also
at the nearby labels. The changes of components cost
at most $e^{CD_j}$ at each mark $j$. Thus the rows
agree to $e^{-Q^{4.2}}$ by \eqref{e:scattering}.
Frequencies are $2\mu R_{A_j}V_j^Q$ with integral
rows of size at most $Q^7$, time degrees at most
$Q^8$ and absolute coefficient sums at most $e^{Q^{12}}$
in the scaled imaginary variable, by the height and
jet bounds. The three incident terms of $X,Y,Z$
have constant polynomial and amplitude norm at least
$e^{-Q^{3.5}}$ at this real part by their principal
scalars.

For every nonzero integral row $|\beta|\le Q^8$,
\[
       |\beta V(0)|\le Q^{-100}\quad\Longrightarrow\quad
                                 |(\beta V)'(0)|\ge c.
\]
Indeed for the integral quadratic $P_\beta=\beta f$
a double root is excluded by the bounded digit
estimate. Otherwise $(P_\beta')^2-4aP_\beta$ is a
nonzero integer for leading quadratic coefficient $a$.
Use this test on
\begin{equation}\label{e:frequency-bands}
 \beta V,\qquad \beta V_a^Q,\qquad
          \beta V+L R_A(V_a^Q-V),\quad L=L_X,L_Y,L_Z.
\end{equation}
If any modulus falls below $Q^{-M-J}$ the derivative
is bounded away from zero throughout the interval.
Indeed at zero $V_a^Q-V=O(Q^{-99990})$ by the velocity
tube. In the third expression use \eqref{e:angular-jet}
and $|R_A|\le CD^C$. For the second, the scalar free
constraint and its first derivative are $O(e^{-Q^{0.7}})$.
Hence at zero, projecting on the null tangent plane,
\[
 (V_a^Q)'=a_1 V+a_2 V'+O(Q^{-99980}),\qquad
                    |a_1|+|a_2-1|\le Ce^{-cD}.
\]
This avoids multiplying the transverse derivative
error by a large row. Equation \eqref{e:angular-jet}
bounds the change of the slopes over the interval.

At most $CQ^{24}$ excluded intervals of length
$CQ^{-M-J}$ cannot cover the prescribed angles in
the ball of radius $Q^{-M}$. Choose one surviving
point $s_Q$. By \eqref{e:later-reading} the incident
frequencies of each $a$ are now separated by at
least $Q^{-M-J}$ from all other rows of the same
expansion and from different integral rows at $b$.
Apply \eqref{e:flat-kernel} centred at each incident
frequency with $\Delta=Q^{-M-2J}$, $k=2\lceil Q^{20}\rceil$,
without real compensation. If there were no frequency
at $b$ within $2\Delta$, the integrals would give the
incident amplitude and zero to errors $e^{-Q^4}$,
an impossibility. Indeed the product of $\Delta$ and
the imaginary length exceeds $Q^{1000}$, paying for
the degrees and coefficient sums. Thus all three
independent rows have a match with the same integral
index. It follows that
\begin{equation}\label{e:matched-angle}
 |V_a^Q(y(s_Q))-V(y(s_Q))|\le Q^{-M-2J+1},\qquad
                  |V_a^Q(o)-V(o)|\le Q^{-M+1}.
\end{equation}
First advance $a$ to the first scale above $e^D$ by
\eqref{e:first-velocity} as for $b$. Then take every
current scale as $Q$ in \eqref{e:matched-angle}.
The next centre differs from the input by at most
$CD^C Q^{-M+1}+O(e^{-Q^{4.8}})$, within the next
quarter width. This proves the limiting identity.
All estimates apply uniformly on rereading an inner
piece of the slice, choosing $b$ from the new point's
own record.

Finally hold $U,r$ fixed and vary the centre $y$
and $\lambda$ in ordinary coordinates. The last two
components of
\[
            \lambda\kappa(y)-v_\infty(g(y,\lambda))=0
\]
hold on the prescribed disk. Their $\lambda$ column
is $\kappa+O(e^{-cr})$, and their angular column at
$o$ is the projection of
$(I+O(e^{-cr}))(\lambda/p_*)R_A V'(0)+O(e^{-cD})$.
For this differentiate the finite centre equation
using the recentred version of \eqref{e:angular-jet},
then pass to the limit by the increment estimates.
The determinant has modulus at least $cD^{-C}$,
since $|\dd U/\dd u|=|(A(u,1)^t)_2|^{-2}$.
The analytic implicit function theorem solves for
$\lambda$ and a transverse coordinate. The existing
level graph coincides locally with this graph, and
$q$ follows from $\lambda$. A finite cover at bounded
sufficiently large depth gives the uniformity.
\end{proof}
\section{Infinite exits on every analytic disk}\label{s:returns}

With $d_n$ the first depth of count at least $n$ in
Section~\ref{s:counts}, we can now quantify the effect
of the spatial connections. All statements concern
the very same data on the connected boxes.

\begin{theorem}\label{t:returns}
For each analytic datum in the neighbourhood of
Theorem~\ref{t:disk}, on compact inner pieces of
\emph{every} prescribed level disk,
\begin{equation}\label{e:return-tail}
 \left|\left\{y:\sup_{n\ge1}e^{-Cn} d_n(y)>T\right\}\right|
                  \le Ce^{-cT}\qquad(T\ge1).
\end{equation}
Area is in the two transverse coordinates. The constants
may depend on the datum and are uniform over the cylinder.
At every prescribed label \eqref{e:depth-growth} holds
with $\tau=0$ and \eqref{e:time-depth} holds with
$\zeta=1/2$. In particular $m(T)\ge c\sqrt{T}$.
The same endpoint is available in \eqref{e:time-content}
at the regularity of Theorem~\ref{t:slices}.

Almost every position on each disk undergoes infinitely
many exits. Permanent positions lie on countably many
$C^1$ curves in that disk. Outside a set of angles of
Hausdorff dimension zero, the positions having an
infinite ordinary Bianchi II tail are hyperplane
absolute winning in the disk, with complement of
Hausdorff dimension at most one.
\end{theorem}

\subsection{Identifying the same coefficient at different times}

Use $Z(t)=N^2$ at a common point, allowing multiplication
by a fixed positive function of the labels. Write
$\mathcal O$ for the integral reflection orbit of
$L_Z$. At a deep mark $a$ as in \eqref{e:analytic-units}
and $\mu\in\mathcal O$, put $\lambda=\mu R_A^{-1}$ and
\begin{equation}\label{e:infinite-volume}
 c_\mu^a=\frac{Z(t_a)}{Z_{\rm in}^a}
 e^{2\lambda\ell^a-2\mu Vt_a} A^Z_\lambda(f_\infty^a).
\end{equation}
The denominator is the initial squared volume in
scattering coordinates and $\ell^a$ the limiting
intercept. This term is nonnegative with constant
time polynomial by \eqref{e:extreme}. It is independent
of $a$. When the lifted velocity changes to $R_B V$
the same coefficient has index $\mu R_B^{-1}$.

We use the analogous tensor coefficients for $X,Y$ on
the orbits of $L_X,L_Y$, replacing $Z(t_a)/Z_{\rm in}^a$
by the change from the scattering components to the
original labels and units. In fact all three families
agree at different marks through every fixed order
of spatial derivatives. These are the jets obtained
from the free data at each mark with coordinates,
units and time origins fixed in taking the derivatives.

To verify this even at a repeated frequency, compare
any finite set of starting slices as in
\eqref{e:matched-angle}. At their first scales reaching
$Q$ take the common point $y(s_Q)$, tending to the
given point. The fixed target is present in each
truncation for large $Q$ since its current height is
$O_\mu(R)$ at scale $R$. Use \eqref{e:time-zero-projection}
at $T=Q^3$ with centre $2\mu V(y(s_Q))$ and width
$Q^{-M-3J/2}$, keeping the kernel order and imaginary
range of Section~\ref{s:calibration}. By
\eqref{e:frequency-bands} and \eqref{e:matched-angle}
each integral selects precisely that row. Apply it
after fixed label derivatives, also allowing one time
derivative. The extra polynomial degree is bounded,
and the real compensation costs at most $e^{C_\mu Q^3}$.
The errors still tend to zero, including the tails,
by the same estimates and \eqref{e:scattering}.
At time zero the recovered polynomial is exactly the
jet of the coefficient, or of its product with
$2\lambda\nu$ in common time units. These jets at
the moving points converge to those at the given centre
by \eqref{e:scattering-change}, since the displacements
are $O_a(Q^{-M})$. This proves agreement. On overlaps
one uses the common subcylinder of prescribed angles.
We drop the superscript.

In particular the full scattering jets in principal
rows, translated to the common origin, are related by
the completed row maps up to signs. Read the four
leading squares for $Z,Y$ at the second mark from the
first using \eqref{e:extreme}. They give the determinant
and the rows by division and local square roots since
the second coframe is invertible. The additional time
derivative determines the velocity jets by the same
division, as the four forms span the velocity dual.

At any sufficiently deep mark $b$ with operation $B$
and depth $D_b$, let $k=\mathrm{ht}(\mu R_B^{-1}-L_Z)$.
For $k\le \exp(\delta D_b)$ with $\delta>0$ fixed small,
\begin{equation}\label{e:slow-term}
 \frac{c_\mu e^{2\mu Vt_b}}{Z(t_b)}
  \begin{cases}
   =1+O(e^{-cD_b}),& k=0,\\
   \le e^{-cD_b k},& k\ge1 .
  \end{cases}
\end{equation}
Indeed $\ell^b-\ell_*$ is exponentially small and the
three root margins are $cD_b$. The logarithmic cost
after the leading factor is at most
$C(k+1)\log(2+k+D_b)$ by
\eqref{e:scattering-jets} and the total order estimate.
For an individual higher coefficient take the divisor
circle with inverse powers of $2+k+r_b$, using the
true divisor bound $c/(r_b(1+k))$ in these coordinates.
On a fixed inner level disk all
$c_\mu/Z(t_a)$ continue to the same complex neighbourhood,
with
\begin{equation}\label{e:common-disk}
       \log^+|c_\mu/Z(t_a)|\le C(1+|\mu|)\log(2+|\mu|).
\end{equation}
This follows by recentring \eqref{e:infinite-volume}
using Theorem~\ref{t:calibration}, keeping $r,U$ fixed.
The real normalizations on
overlaps have uniformly bounded ratios and inverses.

\subsection{The square root bound}

For $\mu=L_ZR_F$ with $Fz$ accessible and
$h(Fz)\le h(Bz)$ the estimate \eqref{e:slow-term}
holds at $b$ for \emph{every} $k$. Indeed the limiting
jets of $C,p,\nu$ satisfy the hypotheses of
\eqref{e:accessible-height} uniformly by
\eqref{e:scattering-jets}. The cost $C(1+k)(1+\log r_b)$
in the logarithm is absorbed by the initial root gain
$2cr_b k$ for $k\ge1$, since $r_b=\eta D_b$.
The same argument bounds the modulus on the common
complex disk when the slice is recentred, keeping the
angle and $r_b$ fixed.

Take any later mark $a$ of pair $Fz$ and depth $D_a$.
Its principal coefficient has the same index $\mu$.
Thus
\[
 \frac{c_\mu e^{2\mu Vt_b}}{Z(t_b)}
    \ge \frac{Z(t_a)}{2 Z(t_b)}e^{2h(Fz)(t_a-t_b)}
    \ge e^{-C D_a}
\]
by \eqref{e:slow-term} at $a$ and the integral of the
trace. Comparing at $b$ gives $D_a\ge cD_b k$.
Together with monotonicity and \eqref{e:accessible-height}
this proves
\begin{equation}\label{e:analytic-depth}
                D_a\ge cD_b\,h(Bz)/h(Fz).
\end{equation}
The bounded initial range is included by starting at
the first sufficiently deep mark and adjusting $c$.
Taking the marks of first arrival gives the endpoint
in \eqref{e:depth-growth}. Bracketing times by consecutive
marks in \eqref{e:mark-size} gives the endpoint in
\eqref{e:time-depth}, since depths and units change by
bounded factors. In the final summation of
Theorem~\ref{t:slices} we may now use $S\ge c\sqrt T$.

In particular there is a spectral expression for the
terminal negative trace,
\begin{equation}\label{e:slowest}
 \lim_{t\to\infty}\frac{-\log Z(t)}{2t}
                 =\inf_{\mu\in\mathcal O,\ c_\mu>0}(-\mu V).
\end{equation}
For infinitely many exits the actual velocities tend
to zero and the nonzero principal terms at the marks
have rates tending to zero. On a permanent tail the
principal rate is constant. Each fixed $\mu$ has
height at most polynomial in depth by \eqref{e:mark-size},
so \eqref{e:slow-term} excludes every smaller rate.

\subsection{An upper bound on waiting depth}

Suppose $0<-\mu V\le\delta_0 p_n$ and either
$\mu=L_ZR_F$ for an accessible pair or
$|\mu|\le C_1e^{C_1n}$. For $\delta_0$ sufficiently
small, on a fixed initial piece we have
\begin{equation}\label{e:deadline}
          c_\mu>0\quad\Longrightarrow\quad
             d_n\le C(1+\log^+(Z(t_a)/c_\mu)).
\end{equation}
Indeed before count $n$ the current unit $p_b$ is at
least $cp_n$ by the bounded distance to the ordinary
path. Moreover $p_b t_b\le CD_b$ and
$Z(t_b)/Z(t_a)\le Ce^{-cD_b}$ by \eqref{e:mark-size}
and integration of $2\tr k$. The total normalized
length outside the long contracting intervals is
$O(1+\log D_b)$. If $d_n$ is finite take the last
preceding mark, of depth comparable to $d_n$, otherwise
take arbitrarily late marks. By \eqref{e:depth-growth}
we have $d_n\ge ce^{cn}$, so in the second case the
target height at the chosen mark is at most a fixed
power of $D_b$. In the first case there is no cutoff.
Equation \eqref{e:slow-term} gives
$c_\mu/Z(t_a)\le Ce^{-c'D_b}$, proving \eqref{e:deadline}.

We give a real interpolation estimate that will also
keep track of vanishing orders. Suppose $F$ is holomorphic
on the complex ball of radius $R\ge10r$,
$\log|F|\le H$ and $\log|F(x)|\ge-h$ somewhere on the
concentric real two-dimensional ball $B_r$, $H,h\ge0$.
For a set $E$ of area fraction $\tau>0$ in $B_s$,
$0<s\le r$, we have
\begin{equation}\label{e:analytic-interpolation}
 \sup_E|F|\ge \tfrac12 e^{-h}(c\tau s/r)^m,\qquad
 m=\left\lfloor\frac{h+H+\log4}{\log(R/(4r))}\right\rfloor .
\end{equation}
Indeed some ray from $x$ meets $E$ in length at least
$c\tau s$. In polar integration the available angles
have measure $O(s/(s+|x|))$ and the radial Jacobian is
at most $s+|x|$. On that ray take $m+1$ points separated
by $c\tau s/(m+1)$. Lagrange interpolation at $x$ costs
at most $(Cr/(\tau s))^m$, retaining the factorials
$j!(m-j)!$ in the denominators. Cauchy's remainder on
the complex line, on the circle about $x$ of radius
$R-2r$, is bounded by $e^H(4r/R)^{m+1}\le e^{-h}/4$.
This proves \eqref{e:analytic-interpolation}, including
$m=0$. In particular with $s=r$ and $H,h\ge1$ we obtain
\begin{equation}\label{e:analytic-measure}
 |\{y\in B_r:\log|F(y)|<-T(H+h)\}|\le C e^{-cT}|B_r|,
                       \qquad T\ge1.
\end{equation}

We record also a version for measures on smaller
sets. It will let us transfer a sharp coefficient
bound between analytic data.

\begin{lemma}\label{l:fine-interpolation}
Suppose the same hypotheses hold in $k$ real variables
with $R\ge20r$, $H,h\ge1$. For each probability
$\mu$ on $B_r$ satisfying $\mu(B_\rho)\le C_\mu
(\rho/r)^{k-1+\epsilon}$, $\epsilon>0$,
\begin{equation}\label{e:fine-interpolation}
      \mu\{\log |F|<-T(H+h)\}\le C e^{-cT},
                              \qquad T\ge1 ,
\end{equation}
with constants depending only on $k,\epsilon,C_\mu$.
\end{lemma}

\begin{proof}
Rescale to $r=1$. On a fixed volume fraction of
$B_1$ one has $|F|\ge e^{-C(H+h)}$, by the same
ray argument as in \eqref{e:analytic-interpolation}.
Let $d>0$ be the mass on the left of
\eqref{e:fine-interpolation}. Restrict to that set
and normalize. After sufficiently small smoothing
the probability density $f$ is supported in $B_2$
where $|F|<e^{-T(H+h)/2}$, and has energy
\[
 \iint\frac{f(y)f(z)}{|y-z|^{k-1+\alpha}}\,\dd y\,\dd z
                   \le C/d^2,\qquad 0<\alpha<\min(1,\epsilon).
\]
Indeed the original energy is finite by geometric
summation and averaging the kernel on a ball increases
it by at most a constant factor.

For $x\in B_1$ and unit $v$ put
$\lambda_{x,v}(\dd s)=f(x+sv)\,\dd s$. The integral
of its $\alpha$ energy over $x,v$ is at most $C/d^2$.
Write $x$ in coordinates parallel and perpendicular
to $v$, integrate its parallel coordinate over the
bounded interval, then use polar coordinates for
the difference of the two points on the line.
Thus for some $x$ in the above fixed fraction the
average energy over $v$ is at most $C/d^2$. The
average mass is bounded below by polar integration
at $x$. Hence on some line the normalized probability
has energy at most $C/d^2$ and assigns any interval
of length $l$ mass at most $Cl^{\alpha/2}/d$.

Take $m+1$ equally spaced quantiles in its support,
$m=\lceil C_0(H+h)\rceil$. The distance between nodes
$j,j'$ is at least $c(d|j-j'|/m)^{2/\alpha}$. Lagrange
interpolation on the line at $x$, retaining factorials
as in \eqref{e:analytic-interpolation}, gives
\[
 e^{-C(H+h)}
  \le e^{-T(H+h)/2}(C/d)^{C m}+Ce^H2^{-m}.
\]
Take $C_0$ large to obtain \eqref{e:fine-interpolation}.
\end{proof}

Follow the connections of Theorem~\ref{t:disk} for
$m=n+j_0$ ordinary subtractions. In the last disk pick
an interior point and its first mark beyond a fixed
sufficient depth. Its operation $B$ belongs to a
fixed finite list. Pull its principal volume index
back, obtaining $\mu=L_Z R_B R_{A_m}$ on the first
disk, where $A_m$ acts here as the $m$ ordinary
subtractions. The coefficient at the chosen point
has a uniform positive lower bound in local units
by \eqref{e:slow-term}. On the first disk $-\mu V\le Cp_m$,
so a fixed $j_0$ suffices in \eqref{e:deadline} since
successive ordinary units decrease by a factor
bounded away from one. All intermediate indices
are of size at most $Ce^{Cn}$.

There are at most $C(n+1)$ overlapping balls of
the type in \eqref{e:analytic-measure} joining the
point back to any required initial ball. Indeed each
connection uses finitely many charts and open overlaps.
Shrink to inner balls, join consecutive overlaps in
connected compact inner regions, and use uniform
analytic margins and real bi-Lipschitz bounds.
The same choices with a positive lower overlap fraction
work on a small cylinder by continuity, hence uniformly
by compactness. Use $H=e^{C_2(n+1)}$ in
\eqref{e:common-disk}. At each overlap a fixed large
$T$ in \eqref{e:analytic-measure} propagates the lower
bound $e^{-h}$ to $e^{-C(H+h)}$, including the change
of normalization. Thus $h\le e^{C_3(n+1)}$ on reaching
the initial ball. A final application with variable
$T$ and \eqref{e:deadline} gives
$|\{d_n>e^{C_4(n+1)}T\}|\le Ce^{-cT}$. Increasing
the exponential rate and summing proves
\eqref{e:return-tail}, also in outer measure.

For each $n$ the function used on each initial ball
is nontrivial. The points never reaching that count
lie on its zero set, covered by countably many $C^1$
curves by taking the first nonzero derivatives and
the implicit function theorem. Section~\ref{s:deep}
now gives the dimension bound for the complement of
the infinite ordinary tails. Interleave its disk
strategy with avoidance of each curve, deleting its
tangent strip at a small
enough scale on compact patches. This proves
Theorem~\ref{t:returns}. In particular the infinite
ordinary labels have dimension $2+d_A$ on the
family of disks by the regular angle measure and
the area assertion.

\subsection{The square root bound from real derivatives}

Analyticity entered the return argument twice, to
identify a coefficient at different times and to
propagate its nonvanishing in space. For the first
purpose it suffices to compare a growing number of
real derivatives. This gives the endpoint exponent
even for smooth data with faster derivative growth
than any finite Gevrey order.

\begin{theorem}\label{t:real-depth}
For sufficiently small fixed $\chi>0$, \eqref{e:jet-growth} implies
\eqref{e:analytic-depth} at every prescribed label.
Thus \eqref{e:depth-growth} holds with $\tau=0$ and
\eqref{e:time-depth} with $\zeta=1/2$, also in
\eqref{e:time-content} under the hypotheses of
Theorem~\ref{t:slices}. There are nonnegative volume coefficients
$\widehat c_\mu$ on $\mathcal O$ satisfying
\eqref{e:slowest}, and for accessible $Fz$,
\begin{equation}\label{e:real-volume}
                  \widehat c_{L_ZR_F}\le C e^{-c/h(Fz)} .
\end{equation}
\end{theorem}

\begin{proof}
At the dyadic marks of Section~\ref{s:disks} write
$H_l=2^l L$, $t_l$ for the time and $B_l$ for the
operation. Consecutive marks have depths comparable
to $H_l$, and their relative path belongs to a fixed
finite list. In the original labels of density one
read the free rows and velocities
\[
             f_l=(\Theta_l,\nu_l),\qquad
             \Theta_{l,i}=e^{-t_l\nu_{l,i}}\theta_{l,i}
\]
by the inverse at spatial order $2N_l$. Use
\[
          J_l=R(l+1),\qquad N_l=B J_l
\]
with $R,B$ sufficiently large fixed integers, then
take $\chi$ small in \eqref{e:jet-growth}. The two
orders are linear in the number of scales. This will
use the degree reduction in \eqref{e:degree-frequency}.

\smallskip
\noindent\textit{Sizes.}
Here and below the estimates hold on label balls of
radius $e^{-C_0 H_l}$, increasing $C_0$ at fixed low
order. For all $C\le n\le 2N_l$ the
error in the four sums of \eqref{e:absolute-length}
and the null defect in \eqref{e:finite-null} are at
most $e^{-cnH_l}$ through the next mark and any
$O(n^4)$ further units of time. This extra interval
fits inside the wait since $n^4=o(H_l)$. Changing from $n$
to a higher truncation up to $2N_l$ changes the
free data and any fixed list of relative squares
through $j\le N_l$ original derivatives by at most
\begin{equation}\label{e:increasing-order}
             \exp\big((C(j+1)-cn)H_l\big).
\end{equation}
Their sizes satisfy the same bound omitting $-cn$.
The constant $C$ is independent of $R,B,\chi$. The same
holds for a fixed number of rational row operations
with endpoint reciprocals bounded by $e^{C_0 H_l}$.

Indeed in the coordinates of each slice, after
removing the spatial decay factors, all costs through
order $C N_l$ have logarithms bounded by $O(H_l^{1/2})$
for sufficiently small $\chi$. For the input jets this
follows from Section~\ref{s:deep}. The true divisor reciprocals
are polynomial in $N_l$ by the bounded digit estimate
in Section~\ref{s:flags} and the exponential accuracy
of the original lift. At these orders \eqref{e:cost}
still gives the asserted logarithmic bound. This
applies also to the principal coframe sums. In their
recursion in Section~\ref{s:polynomials} each positive
spatial step uses two derivatives, the split degrees
sum to the input degree and each homological inverse
costs $O(N_l)$ divisions. Thus monomial lengths and
logarithms of counts are polynomial in $N_l$, also
in the inverse recurrence. Use the circle argument
of Lemma~\ref{l:coef} before cancellation. Time powers
up to $O(N_l)$ cost $H_l^{O(N_l)}$ and positive growth
from the displacement of the null velocity is
exponentially small. In the residual proof of
\eqref{e:absolute-length} only fixed low energy orders
and the cost $e^{CH_l}$ remain. This proves the value
estimates. Differentiating the finite fields first in
slice coordinates, then using \eqref{e:jet-labels}
and $|t_l\nu_l|\le CH_l$, gives \eqref{e:increasing-order}.
Indeed the polynomial number of jet factors in the
slice estimates still costs $o(H_l)$ in the logarithm.
Only $O(j+1)$ factors of total order $O(j+1)$ occur
in each monomial of the label and row changes.

\smallskip
\noindent\textit{Separation at increasing order.}
Let $\mathcal S_l$ denote the completed row map
from $B_l$ to $B_{l+1}$. We claim, in compatible
signs, for arbitrarily large fixed $M$ chosen before $B$,
\begin{equation}\label{e:real-step}
 \big|j^{J_l}(\mathcal S_l^{-1} f_{l+1}-f_l)\big|
                        \le \exp(-M J_l H_l).
\end{equation}
Write $B=B_0 B_1$, $n_0=B_0 J_l$, $n_1=B_1 n_0$.
Use the notation $v,w,v_*$ of Lemma~\ref{l:frequencies}
in common units. Work on a label ball of radius
$r_0=e^{-K H_l}$ for a sufficiently large fixed $K$.
For either truncation $n=n_0,n_1$, $v,w$ are
exponentially close to $v_*$ there and
$|v-w|\le r_0^3$. Indeed apply the lemma first at
a sufficiently high fixed order, then
\eqref{e:increasing-order}. The ball needs only the
low order interior margins and the bound for two
derivatives in original labels.

Among integer rows $\beta$ of norm $\le C_2 n_1$
with $|\beta v_*|\le n_1^{-100}$ all nonzero rows
are proportional. Otherwise their cross product gives
a rational direction of height $O(n_1^2)$ within
$O(n_1^{-99})$ of the direction of $v_*$, impossible
for bounded digits. For the primitive row $\rho$, if
present, the rational factor and definite form bounds
of Section~\ref{s:flags} exclude a square or negative
discriminant, so $2\rho^2\ge5$. Write $h=|\rho|$.
For a fixed target
$\mu$ the rows in either expansion within $n_1^{-100}$
of its reference frequency, omitting the factor two,
are $\mu+j\rho$, with
\[
           |j|\le C\min(h,n/h).
\]
Use $(\mu+j\rho)^2\le L^2$ and the size bound on the
rows in the common basis, taking $C_2$ large. By
\eqref{e:degree-frequency} in each basis the total
multiplicity near the target is at most
\[
                 m=C\sqrt n\, (1+\min(h,n/h)).
\]
Choose $n=n_1$ if $h\le B_1^{1/4}\sqrt{n_0}$, otherwise
$n=n_0$. Then $m/n\le C B_1^{-1/4}+O(n^{-1/2})$.
Without a relation use $n=n_0$ and bounded multiplicity.

On a fixed fraction of the label ball we have
$|\rho v|\ge c r_0$ when the relation is present. Put
$P_0(u)=\rho R_{B_{l+1}} f(u)$ and denote the common
time unit multiplier by $p_*$. At the centre,
$|P_0(u)|\le C p_* n_1^{-100}$ and its coefficients
are $O(n_1/p_*)$ by the matrix estimate preceding
\eqref{e:relative-matrix}. The discriminant identity
gives $|P_0'(u)|\ge1$. The angular derivative of
$\rho v$ thus has a fixed lower bound. Here use the
first jet of the original lift, which agrees with
$q^2 f(u)$ on the perfect set of prescribed angles,
and \eqref{e:increasing-order} starting with a sufficiently
high fixed order from Proposition~\ref{p:deep}.
The bound persists on the whole ball by the second
derivative estimate. Slicing along this direction
gives the asserted fraction.

There project onto the two target multipliers as in
Lemma~\ref{l:frequencies}. They are separated from
the remaining ones by $c r_0$ within the group,
and by $c n_1^{-100}$ outside. Thus the cost is
$\exp(P(l)+CKmH_l)$ with a fixed polynomial $P$,
since there are $O(n^4)$ factors. Choose $B_1$ large
so this is absorbed by $e^{-cnH_l}$. The projected
terms have constant coefficients. Evaluate at zero
and one, using the leading $Z,Y$ rows, whose
amplitudes are at least $e^{-CH_l}$ and whose weights
span the velocity dual. This gives both estimates
in \eqref{e:compare-frequency} with error $e^{-c'nH_l}$.

Switch to $N_l,N_{l+1}$ by \eqref{e:increasing-order}.
Recover derivatives at the centre by Taylor expansion
to order $b J_l$, with $b$ large after $M,K$ and
$B_0$ sufficiently large after $b$. On scaling the
ball to unit size the remainder is at most
$e^{-K b J_l H_l/2}$ by \eqref{e:increasing-order},
choosing $K$ above twice the derivative cost. The
polynomial coefficients are bounded by the supremum
on the good fraction times $e^{O(l\log(l+2))}$.
Indeed interpolate on a line from a maximum meeting
that fraction in length bounded below, then use a
grid in an inner cube. Restoring derivatives through
$J_l$ and the fixed extra orders for the relative path
costs $e^{(K+O(1))(J_l+O(1))H_l}$. The same form
of bound covers translation, division and local square
roots with compatible signs by Section~\ref{s:levels}.
This proves \eqref{e:real-step}.

\smallskip
\noindent\textit{Exact jets along a history.}
Pull $f_m$ back by the completed maps from $m$ to $l$.
Each step loses at most a fixed $q_0$ derivatives.
Take $R>2q_0+10$, so $J_{i+1}\ge J_i+q_0$. The resulting
jet through $J_l$ differs from $f_l$ by at most
$\exp(-M J_l H_l/2)$. Indeed at step $i$ the
logarithmic Lipschitz cost is $C(J_i+1)H_i$
by the preceding rational estimates. The bound
follows by decreasing induction from \eqref{e:real-step}
and $H_{i+1}=2H_i$, preserving all endpoint inverses.
The same costs sum from $l$ to $m$ to at most
$C(J_m+1)H_m$. Comparing consecutive starting
jets thus gives a Cauchy sequence. Its limit $f_l^*$
has velocity $R_{B_l}V$ at the centre by the original
lift, since the composite velocity change costs only
a power of $H_m$ by \eqref{e:mark-size}.

These are compatible full jets. For $k>J_l$ use the
limit at $m=\lceil 2(k+1)/R\rceil+2$ and pull it
back, since $J_m\ge k+q_0(m-l)$. Any later choice
gives the same answer by composition. To estimate the
cost let
\[
   \mathfrak b_i=\max_{0\le j\le k+q_0(i-l)}
              \frac{\log(2+|\partial^j f_i^*|)}{j+1}.
\]
We have $\mathfrak b_m\le C H_m$ and
$\mathfrak b_i\le C(\mathfrak b_{i+1}+H_m+\log(k+2))$.
Indeed the fixed
rational formulas through order $j$ use $O(j+1)$
factors of total derivative order $O(j+1)$ per
monomial, with endpoint reciprocals $\le e^{CH_m}$.
The logarithm of the product rule cost is
$O((j+1)\log(j+2))$. Thus for any sufficiently
small fixed $\delta>0$ we have, taking $R$ large
and then $\chi$ small,
\begin{equation}\label{e:real-jets}
      \log(2+|j^k f_l^*|)\le
               C_\delta e^{\delta k}\qquad(k>J_l).
\end{equation}

Read $\widehat c_\mu$ on $f_l^*$ by
\eqref{e:translate-coefficient}, with relative weight
$\mu R_{B_l}^{-1}$. The time is already zero.
The result is independent of $l$ by composition
and \eqref{e:extreme}. It is also independent of
the reentries. Indeed at the same label two histories
at depth $H_m$ have bounded relative paths as in
\eqref{e:overlap}. The proof of \eqref{e:real-step}
applies across this additional edge. Pulling back
to a fixed $l$ costs the same summed bound, so these
predictions agree in the limit through every fixed
order, up to row signs.

Finally translate $f_l^*$ to $t_l$ and use
\eqref{e:analytic-units} with $r=\eta d(t_l)$.
For $j\le J_l$ the error from $f_l$ stays exponentially
small even after \eqref{e:jet-labels}. In ordinary
coordinates the finite free data at $t_l$ have
positive derivatives of order $j$ bounded by
$e^{-\gamma' jH_l}$ by the spatial degree estimate
above. Their central values differ exponentially
little from the diagonal data. Thus $|\ell-\ell_*|$
is exponentially small and the jets of $C,p,\nu$
through $J_l$ are bounded. The changes of coordinates
and triangular factorization cost at most $e^{C(j+1)r}$
on these small derivatives, so one small $\eta$
suffices. For higher orders \eqref{e:real-jets}
persists by \eqref{e:jet-labels}, since then
$H_l\le C 2^{j/R}$, using a smaller exponent first.
These transformations
preserve the row comparisons. In \eqref{e:row-reflection}
the gradient of the time translation factor cancels
between the two terms of $v$, and the constant changes
of units preserve density one. Thus in the normalized
free data $\widetilde f_l$ just obtained,
\[
 \frac{\widehat c_\mu e^{2\mu Vt_l}}{Z(t_l)}
     =\frac{e^{2\lambda\ell}A^Z_\lambda(\widetilde f_l)}
                 {Z_{\rm in}^l},\qquad
             \lambda=\mu R_{B_l}^{-1}.
\]

Now \eqref{e:accessible-height} gives
\eqref{e:slow-term} at these marks for the principal
weight and every slower accessible weight, with no
height cutoff. For any other fixed relative weight
the estimate follows directly from the three root
margins. This proves \eqref{e:analytic-depth} between
dyadic marks by the same comparison of the later
principal term, hence between all marks by
\eqref{e:mark-size}. At the first sufficiently deep
dyadic mark the unit and its inverse are bounded.
Applying \eqref{e:accessible-height} there gives
\eqref{e:real-volume}, as the faster accessible weights
then form a fixed finite list. On a permanent tail any fixed
weight is eventually a fixed relative weight, giving
\eqref{e:slowest} as above.
\end{proof}

\subsection{A depth bound with less regularity}

The square root estimate needs less control of the
initial derivatives than agreement of the full jets.
The reason is that a single scalar quantity measuring
the decrease of the three exterior rows propagates
through overlapping finite sets of levels.

\begin{theorem}\label{t:slower-jets}
For all sufficiently large integers $m$ set
\[
 H_*(m)=e^{Cm}+\log^4(2+\|\mathfrak d\|_{C^m}).
\]
With fixed $C$ large and $c$ small every prescribed
position satisfies
\begin{equation}\label{e:finite-order-root}
 \left.
 \begin{gathered}
 D_{T_1}\ge H_*(m),\\
 0\le\log(T_2/T_1)\le e^{cm}
 \end{gathered}
 \right\}
 \quad\Longrightarrow\quad
      D_{T_2}\ge c\sqrt{T_2/T_1}\,D_{T_1}.
\end{equation}
Consequently beyond this depth one can use
$\zeta=1/2-e^{-c' m}$ in \eqref{e:time-depth}
with no restriction on $T_2/T_1\ge1$.

There is a fixed $\chi>0$ such that
\begin{equation}\label{e:slower-jets}
      \log(2+\|\mathfrak d\|_{C^j})\le C\exp(\exp(\chi j))
\end{equation}
implies \eqref{e:analytic-depth} at every prescribed
label. In particular \eqref{e:depth-growth} holds with
$\tau=0$ and \eqref{e:time-depth} with $\zeta=1/2$,
including the latter exponent in \eqref{e:time-content}
under the hypotheses of Theorem~\ref{t:slices}.
For arbitrary $\chi>0$ in \eqref{e:slower-jets}
one still has, with $\sigma=c/(1+\chi)$ and
constants depending on the majorant,
\begin{equation}\label{e:slower-band}
 \frac{D_{T_2}}{\sqrt{T_2}}\ge
 c_\chi\frac{D_{T_1}}{\sqrt{T_1}}\,
 \exp\!\left[-C_\chi\big((\log T_2)^{1-\sigma}
                              -(\log T_1)^{1-\sigma}\big)\right]
\end{equation}
for $T_2\ge T_1\ge2$.
\end{theorem}

\begin{proof}
We use \eqref{e:real-step} over finite ranges.
At a starting depth $H\ge c_0 H_*(m)$ we can use
$J_l=J=\lfloor m/C_1\rfloor$ at all subsequent
marks, with $C_1$ large enough for the finite
truncations and embeddings. Indeed in the proof of
\eqref{e:jet-labels} replace both exponential
majorants in $F,F_1$ by the constant
$C_2\log(2+\|\mathfrak d\|_{C^m})$, keeping the
fourth and sixth powers. The initial bounds follow
by the product rule, using orthonormalization of
fixed analytic frames at entry. All remaining logarithmic
costs in the size and separation estimates are
polynomial in $J$ and $\log H_l$, apart from this
input and the displayed multiples of $H_l$.
Thus the allowed $O(H_l^{1/2})$ for the logarithms
of the constants still suffices. Here we use that
the proof through \eqref{e:real-step} compares only
two marks at a time. In its interpolation bounds
one uses $J$ in place of a fixed multiple of $l+1$.

For the endpoint under \eqref{e:slower-jets} use
instead $J_l=\lceil R\log(l+2)\rceil$. In the proof of
\eqref{e:jet-labels} replace $e^{\chi j}$ and
$e^{C_*\chi j}$ by their exponentials, leaving the
fourth and sixth powers in $F,F_1$. The same inequalities
hold since these factors are increasing. Then for
$j\le C_1 J_l$ the new contribution to the logarithmic
cost is $O(H_l^{1/2})$ by taking $\chi$ sufficiently
small after the other constants. The separation proof
is unchanged. Only a bounded multiple of $\log(l+2)$
consecutive comparisons will be used at a time.

\smallskip
\noindent\textit{The interval to compare.}
Write $A_i z=(P_i,Q_i)^t$, $p_i=P_iQ_i$ and
$\cA_i=p_i d_i$ for the depths of Section~\ref{s:counts}.
Take $\epsilon>0$ small and fixed. If $\cA_i$ ever falls
below $\epsilon$ times its running maximum, take the
first such index $n$ and an index $a$ attaining that
maximum. Thus
\begin{equation}\label{e:fall-band}
  c\epsilon \cA_a\le \cA_i\le \cA_a \quad(a\le i\le n),\qquad
                            \cA_n<\epsilon \cA_a ,
\end{equation}
since $d_i$ is nondecreasing and $p_i/p_{i-1}$ has a
fixed positive lower bound. In the finite order
case start the running maximum at any index $a_0$
with $d_{a_0}\ge c_0H_*(m)$ and only consider
$n-a_0\le e^{c_1 m}$ for $c_1>0$ small enough.
For the endpoint start at any sufficiently large
index and allow arbitrary $n$. We will prove
$\cA_n\ge c_* \cA_a$ with $c_*>0$ independent of $\epsilon$.
All constants below can be fixed before $\epsilon$,
allowing sufficiently late indices and large interval
lengths depending on it. For bounded interval lengths
the same bound follows from \eqref{e:compact-time-depth}
at the two arrival marks since $D_T\asymp p_i T$ there
and their time ratio is bounded by \eqref{e:fall-band}.
For finite $m$ the proof of
\eqref{e:compact-time-depth} needs only a fixed
order for such a time ratio. Choose $m$ sufficiently
large for that order after fixing $\epsilon$.
The finite majorant above gives the required
word bounds at these depths.

\smallskip
\noindent\textit{Small variations at an earlier mark.}
Start at $b\in[a,n]$. Use $K=K_b=\lfloor J/C_3\rfloor$
at finite order with $C_3$ large, or
$K_b=\lceil A_*\log(b+2)\rceil$ for the endpoint
with $A_*$ a sufficiently large fixed constant. Read
indices $b\le i\le\min(b+6K,n)$. Set
$l(b)=\min\{l:H_l\ge d_b\}$, $H=H_{l(b)}$.
The dyadic mark there has count between $b$ and
$b+C$, height comparable to $p_b$, and its descending
path meets the ordinary one by index $b+C$.
These follow from \eqref{e:mark-size}, bounded count
increments and Section~\ref{s:selection}. Moreover
$l(i)-l(b)\le C K$ by \eqref{e:fall-band}, and $l(b)\ge cb$
at large $b$ by doubling.

Take the polydisk of independent complex jets about
$f_{l(b)}$ in the original labels and units, through
order $C_0 K$, of radius $\exp(-B' K H)$.
Here $C_0$ covers all the paths between these marks
and to the ordinary targets, including fixed extra
derivatives. Take $B'$ large after $C_0$, then
$M$ in \eqref{e:real-step} and $C_3$ or $R/A_*$
sufficiently large. Thus $J_l$ covers all these
orders and the losses in the following pullbacks.
Use $\|\cdot\|_b$ for the supremum norm on this
polydisk. Compute $D_i$ and the exterior rows $X_{i,j}$
at $A_i$ by the signed continuation of
\eqref{e:row-reflection} from this jet. For
$b'=b+K_b$ and any common index $i$,
\begin{equation}\label{e:nested-volume}
                  \|D_i\|_{b'}\le\|D_i\|_b .
\end{equation}
Indeed pull the varied jet at $l(b')$ back to $l(b)$.
At each step the cost is $e^{C K H_l}$ in the required
orders, losing at most $q_0$ derivatives. The endpoint
inverses persist by \eqref{e:real-step}. Summing the
logarithmic costs from $l(b)$ to $j$ costs at most
$C' K H_j$. The error terms in \eqref{e:real-step}
are therefore within half the earlier radius in sum.
The final variation is within the other half since
$H_{l(b')}/H\ge c\epsilon e^{cK}$. Choose $C_0$ to
cover the pullback and evaluation at the common target
together, filling unused jets at $b$ with their central
values. Composition gives \eqref{e:nested-volume}.
Likewise, the jet at any intervening dyadic mark
itself can be used in the earlier polydisk after
pullback, through all orders needed for its own target.

\smallskip
\noindent\textit{Sizes in the polydisk.}
Put $L_b=C_2 K H$ with $C_2$ sufficiently large.
For $m_i=-\log\|D_i\|_b$ and
$x_i,y_i,z_i$ the negative logarithms for
$X_{i,2},X_{i,3},X_{i,1}$, respectively, we claim
\begin{equation}\label{e:block-sizes}
\begin{aligned}
 m_i&\ge c H p_b/p_i-C H,\\
 |m_i|+|x_i|+|y_i|+|z_i|&\le C(d_i+L_b).
\end{aligned}
\end{equation}

We give the details of the norm estimates. All signed
entries on these paths are polynomials divided by
powers of the starting determinant and velocity forms.
The total degrees and logarithms of coefficient bounds
are at most $e^{CK}=o(H)$, also for a fixed number of
derivatives. Indeed before cancellation a step uses
a bounded number of arithmetic operations and two
differentiations, at most multiplying both bounds by
a fixed constant after allowing the product rule.
One can take integral numerator and denominator.
After cancellation the same bounds with larger $C$
follow by clearing the remaining allowed denominator
factors. Indeed the uncancelled denominator has
norm at least one on the unit polydisk and we have
the following product estimate there. For polynomials
of degree $D$ in $q$
variables the norm of a product bounds the product
of norms from below up to $2^{O(qD)}$ for a fixed
number of factors. In one variable factor into linear
terms and use the circle mean of the logarithm,
losing at most $D\log 2$. Iterate in the variables.
This also applies on our polydisk by affine
change. The allowed denominators vary by a factor
less than two there since their central bases have
modulus at least $e^{-CH}$. Since $q=O(K^3)$,
multiplication of
the signed entries loses $o(H)$ in the logarithm of
the norm. Each fixed order of label derivatives costs
at most $e^{C K H}$ relative to the undifferentiated
norm. Use Cauchy estimates on the half polydisk,
the input jets through the extra orders bounded by
$e^{C K H}$, then restore the radius by polynomial
degree, at logarithmic cost $o(H)$.

For absolute upper bounds translate the jet to the
mark and its local coordinates. This costs
$e^{C K H}$ on the variation by \eqref{e:jet-labels}.
The positive derivatives of order $j$ are therefore
still $O(e^{-\gamma j H})$ with some $\gamma>0$
by the size estimates preceding \eqref{e:real-step}.
The initial coframe and inverse are bounded in these
units, and all velocity divisors cost at most $e^{CK}$
by the bounded digits and the exponential precision
in the velocity. By \eqref{e:extreme} the signed
expression has spatial degree $(|LW|_1-|L|_1)/2$
in the notation of \eqref{e:accessible-height}.
For a target of height comparable to $p_i$ this degree
is at least $c p_b/p_i-C$ since the root height is
at most $C(1+|LW|_1)$. Each monomial thus gains
the corresponding spatial decay. Translating the
value back costs at most $e^{C H}$ since the target
height times the mark time is $O(H)$. This proves
the first inequality of \eqref{e:block-sizes},
and the same bound for the exterior rows and the
rows times determinant, including intermediate
accessible targets. At $i=b$ the relative path has
bounded length. Its determinant norm is at least
$e^{-C L_b}$ by polynomial interpolation to a
regular test jet. Take the components of $\bar q\,\dd q$
on the unit quaternions in volume coordinates with
constant velocities equal to the central ones.
Each curl is parallel to the corresponding dual field
and each reflection only rescales and permutes the rows.
The output determinant has modulus at least $e^{-CH}$.
The jet lies within distance $e^{CH}$ in the finitely
many coordinates needed and the degree is bounded.

For the last inequality use the consecutive dyadic
paths from $l(b)$ through $l(i)$. If $i>b+C$ some
such path contains $A_i$. Both endpoint determinants
on this bounded path have norms at least $e^{-C d_i}$
by the pullback above. At one real point of the polydisk
all determinants on this path are within a factor
$e^{o(H)}$ of their norms by the product estimate.
Indeed restricting the product to the real cube costs
at most $\exp(O(qD\log(2+D)))$ by interpolation on a grid.
The argument for an intermediate determinant in
Theorem~\ref{t:levels} now gives
$\|D_i\|_b\ge e^{-C(d_i+L_b)}$. In fact recover the
starting rows of the short path by division, with
jet costs $e^{C(d_i+L_b)}$. In the one step inequality
there each derivative of the next determinant is
bounded by its norm times $e^{C L_b}$. Induct from
the first endpoint, keeping the other endpoint as
the output. The bounded initial list uses the test
jet as at $b$. Finally $\det X_i=D_i^2$ and the upper
bounds give the remaining estimates.

\smallskip
\noindent\textit{A monotone quantity.}
Put $t_i=x_i+y_i-z_i$, $n_i=m_{i+1}-m_i$. Before
sorting the next three exterior logarithms are
$(w_i,y_i,x_i)$ and
\[
   a_i=n_i-t_i+L_b\ge0,\qquad
   e_i-a_i=w_i-x_i-y_i-n_i+L_b\ge0 .
\]
Indeed apply \eqref{e:bracket-depth} at both ends
of the edge, clearing the determinant in the bracket
identity. In either direction the norm of the product
of the opposite determinant and the reflected
exterior row is at most the product of the other
two row norms and the current determinant norm
times $e^{C K H}$. This uses the relative derivative
estimates, the velocity divisors and invariance of
the free momentum, bounded at the starting jet by
$e^{C H}$. Apply the product lower bound on the left
and enlarge $C_2$. Keep the signs of the central velocities
in the absolute values in \eqref{e:bracket-depth}.
These identities apply throughout the polydisk by
clearing denominators.

Thus $U_i=(x_i-L_b,y_i-L_b,t_i-L_b)^t$ obeys
\begin{equation}\label{e:block-transfer}
 U_{i+1}=
 \begin{pmatrix}1&1&1\\0&1&0\\0&2&1\end{pmatrix} U_i
       +e_i(1,0,1)^t,\qquad m_{i+1}=m_i+U_{i,3}+a_i ,
\end{equation}
followed by the usual interchange of the first
two components. Consequently
\[
 I_i^b=(Q_i^2,P_i^2,p_i) U_i,\qquad
                    I_{i+1}^b-I_i^b=p_i e_i\ge0 .
\]
To compare this quantity between polydisks, start
$(l_i,k_i)$ at $(1,1)$ at the original entry, updating
by $(l+k,k)$ and the same interchange. Then
\[
 C_z=(Q_i l_i+P_i k_i)^2,\qquad
 E_i=l_i^2+k_i^2-l_i k_i\asymp C_z/p_i,\qquad
 E_{i+1}-E_i=2l_i k_i ,
\]
where $C_z$ is constant. Indeed $l_i/k_i$ stays in
a fixed compact positive interval by bounded runs.
Set $M_i^b=C_z m_i/E_i$. On the common part of two
blocks $M_i^{b'}\ge M_i^b$ by \eqref{e:nested-volume}.

For detail, normalize the three components of $U_i$
by multiplying by $C_z$ and dividing respectively
by $l_i^2,k_i^2,2l_i k_i$. In these variables $I_i^b$
is a convex average. The homogeneous update is
stochastic. A fixed number of consecutive updates
has entries bounded below by a positive constant.
Indeed \eqref{e:block-transfer} acts on two squared
lengths and twice the inner product by addition of
the two vectors and sorting. After two interchanges
and a further addition both new vectors have strictly
positive coefficients on both original vectors.
The normalization ratios over bounded lengths are
uniform. Thus the range of the three components
contracts geometrically, allowing additive errors
$C p_i e_i$ per step. Also $M_{i+1}^b$ averages
$M_i^b$ and the third normalized component with
first weight $E_i/E_{i+1}$ bounded away from one,
up to $O(p_i e_i)$.

It follows that for fixed $0<\vartheta<1$ sufficiently
close to one and $b\le j\le i$ in the block,
\begin{equation}\label{e:block-average}
 \begin{aligned}
  M_i^b&\ge I_j^b-C K \cA_a\,\vartheta^{i-j},\\
  |M_i^b-I_i^b|&\le C W_i,\qquad
   W_b=K \cA_a,\quad W_{i+1}=\vartheta W_i+I_{i+1}^b-I_i^b .
 \end{aligned}
\end{equation}
For the first bound drop the nonnegative sources from
$j$ on and use \eqref{e:block-sizes} at $j$. For the
second sum the geometric estimates from $b$, increasing
$\vartheta$ to absorb their convolution. Throughout,
\[
         W_i\le C K \cA_a,\qquad
         |I_i^b|\le C \cA_i+C K \cA_a e^{-c(i-b)}
\]
by \eqref{e:block-sizes} and monotonicity. In particular
a lower bound $M_i^b\ge m$ over $k$ successive indices,
$|m|\le C K \cA_a$, implies
$I^b\ge m-C K \cA_a e^{-ck}$ at the last one.
Indeed while $\delta_i=m-I_i^b$ stays positive,
$\delta_i\le C W_i$, so $\delta_i+W_i$ decreases geometrically
as its decrement is $(1-\vartheta)W_i$.

\smallskip
\noindent\textit{Joining the estimates.}
Start with $b=a$ and read $I^b$ at $r_b=b+2K_b$.
On the preceding $K_b$ indices \eqref{e:block-sizes}
gives $M_i^b\ge c \cA_a$, so $I_{r_b}^b\ge c' \cA_a$.
Move to $b'=b+K_b$ as long as $r_{b'}\le n$.
On $r_b+K_b/3\le i\le r_b+2K_b/3$ use
\[
        M_i^{b'}\ge M_i^b\ge I_{r_b}^b-C K_b \cA_a e^{-c K_b}
\]
by \eqref{e:block-average}. Hence
$I_{r_{b'}}^{b'}\ge I_{r_b}^b-C' K_b \cA_a e^{-c'K_b}$.
At finite order the loss divided by $\cA_a$ over
the entire interval is at most
$C e^{c_1m} K e^{-c'K}$, arbitrarily small for
large $m$ if $c_1$ was taken small enough. For
the endpoint choose $A_*$ so the losses divided
by $\cA_a$ are summable with arbitrarily small
tail. At the last block use
$I_n^b\ge I_{r_b}^b$ and the upper bound above.
This proves $\cA_n\ge c_* \cA_a$. If $n<a+2K_a$ use
a single block with $K=\lfloor(n-a)/2\rfloor$,
handling bounded differences by the initial observation.
This excludes \eqref{e:fall-band} for small $\epsilon$.

Thus $p_i d_i$ never drops by more than a fixed
factor on the stated ranges. For two times with
counts $i<j$ the depths are at most $d_{i+1}$ and
at least $d_j$, respectively, using the count of
the last mark and \eqref{e:two-counts}. The units
are comparable to $p_i,p_j$.
Thus $D_{T_2}^2/T_2\ge cD_{T_1}^2/T_1$ by
\eqref{e:mark-size} and the estimate from $i+1$
to $j$, using monotonicity of depth at equal counts.
For \eqref{e:finite-order-root} this interval of
counts is short enough since
\[
           j-i\le C(1+\log(T_2/T_1))
\]
by $p_i/p_j\le CT_2/T_1$. Iterating in steps of
$e^{cm}$ in $\log t$ gives the claimed exponent.
For the endpoint include the earlier indices by
monotonicity of depth and fixed unit ratios over
the initial list. This proves \eqref{e:analytic-depth}
and the stated consequences.

Finally for \eqref{e:slower-band} at large $T_1$
use $m=\lfloor c_2\log\log T_1/(1+\chi)\rfloor$
in \eqref{e:finite-order-root}. Indeed $H_*(m)$
is smaller than every fixed positive power of $T_1$
for $c_2$ small, and a fixed positive power bounds
$D_{T_1}$ below. Thus in $x=\log t$ we can step
from $x$ to $x+x^\sigma$, losing at most a fixed
factor in $D_t/\sqrt t$. Each full step increases
$x^{1-\sigma}$ by at least a positive constant.
This proves the last assertion.
\end{proof}

\subsection{Positive sums independent of the truncation}

Under the hypotheses of Theorem~\ref{t:real-depth},
use the same jets $f_l^*$ to read the tensor squares
for $X,Y$. Denote any of the three resulting families
by $\widehat C_\mu$, in particular $\widehat c_\mu$
for $Z$. For analytic data these coincide with the
scattering coefficients, including all their jets.

Indeed the latter obey the same completed row relations
by \eqref{e:time-zero-projection}. At the $l$th mark
their free data in original labels differ from $f_l$
through $J_l$ derivatives by at most $e^{-c N_l H_l}$.
To see this use the comparison of \eqref{e:first-velocity}
with $K=N_l$. The ordinary inverse bounds in
\eqref{e:increasing-order} hold on the smaller complex
disk by \eqref{e:large-disk} and Cauchy estimates.
After factoring the free rows in scattering coordinates
the forward sums through spatial order $2N_l$ thus
recover the four inputs to $e^{-cN_l H_l}$. Their
heights are $O(N_l+1)$ and the extra terms up to $m_r$
have the same error bound by the root margins.
Apply \eqref{e:complex-error} and the inverse as in
\eqref{e:first-velocity}. Here $|\ell|\le Cr$ so
recovery costs $e^{Cr}$, and passing from $f_0$ of
Theorem~\ref{t:scattering} to $f_\infty$ through $J_l$
orders costs an additive $O(e^{-r^{4.7}})$ by
\eqref{e:scattering-change}. The loss
$\exp(C(J_l+1)H_l)$ on returning to the initial
labels is absorbed. Pulling back to any fixed mark
and letting $l\to\infty$ now gives the claimed equality.

Replace the squares in \eqref{e:positive-sums} by
$\widehat C_\mu$ with the corresponding weights
$\mu=L\Pi R_F$, retaining the same multiplicities.
For any of $H=Z,Y,X$ the resulting sum $\widehat H_*$
is entire in time and satisfies on the real half line
\begin{equation}\label{e:canonical-sums}
  \widehat H_*(t)\asymp H(t),\qquad
  |\widehat H_*(t)-H_*(t)|\le C e^{-c d(t)}H(t)
\end{equation}
on each direction. For analytic data the sums are
holomorphic also on a common complex neighbourhood
of each inner disk. On smaller disks all their fixed
derivatives in time and disk coordinates are
$O(e^{-c\sqrt{|t|}})$ for $\Re t\ge |t|/2$.

In fact \eqref{e:real-volume} holds for all three
families by \eqref{e:accessible-height}. In the analytic
case take the first deep slice on each piece and recenter
as in \eqref{e:common-disk}, keeping $U,r$ fixed. The
same bound holds on the complex neighbourhood since
the velocity at the centre is fixed in these units.
Each decay rate is $q^2$ times a positive constant
at fixed angle and $F$, comparable on real labels to
$h(Fz)$ uniformly in $F$.
Thus on a sufficiently small neighbourhood each term
in the indicated time sector is bounded by
\[
               C\exp(-c/h(Fz)-c h(Fz)|t|)
\]
with heights at the real centre. Summation over the
bounded lists at geometric scales and Cauchy estimates
give the assertions on convergence and derivatives.

For the real comparison use the preceding deep dyadic
mark $b$ with pair $Bz$. As in Proposition~\ref{p:sums}
keep only $h(Fz)/h(Bz)$ between two fixed bounds.
The higher rates are negligible by the global estimate.
For the lower ones \eqref{e:accessible-height} in
the normalized units at $b$ gives
\[
 \big|\widehat C_\mu e^{2\mu V t_b}\big|
        \le \exp(C d_b-c d_b h(Bz)/h(Fz))
\]
in the original labels, $d_b=d(t_b)$. This uses just
the tensor change of size $e^{C d_b}$ after the root
gain. Taking the lower cutoff small makes the sum
exponentially small relative to $H(t)\ge e^{-C d_b}$.
Each retained term agrees with the corresponding one
of \eqref{e:positive-sums} to this accuracy. Indeed
at the mark the exact jets differ from the finite
inverse by \eqref{e:real-step} and its summed error,
and the change to fixed order costs the tail in
\eqref{e:increasing-order}. Use \eqref{e:cut-weight}
for deleted terms and the comparison with the most
recent mark as in \eqref{e:intermediate}. This proves
\eqref{e:canonical-sums} at late times. On the bounded
initial interval the first deep mark supplies an
invertible coframe with a uniform inverse bound,
giving the remaining lower bound.

\subsection{One smooth coframe for the exact coefficients}

In a neighbourhood of each prescribed label one
smooth free coframe and velocity suffice to compute
\emph{all} the coefficients $\widehat C_\mu$ on
$\Lambda$. Use the ordered pair $B_{l_0} z$ at a fixed
sufficiently deep mark of the centre as the starting
pair. The fields $f$ can be chosen to satisfy
\begin{equation}\label{e:coframe-growth}
       \log(2+\|f\|_{C^k})\le C_\delta e^{\delta k}.
\end{equation}
They satisfy the free constraints to every order on
$\Lambda$. For every fixed $k$ the accessible squares
there satisfy
\begin{equation}\label{e:coefficient-jets}
           |j^k \widehat C_{L\Pi R_F}|
                          \le C_k e^{-c/h(Fz)} .
\end{equation}
Thus the decay of the sums through all fixed orders
in disk coordinates holds for the real data too.

Here are the details of extending the jets.
For $m\ge l_0$ use the net and weights
of Section~\ref{s:disks} at mesh $b_m=e^{-C_0H_m}$.
On each ball pull $f_m$ back along its history, then
to the reference pair by one extra comparison at
level $l_0$, restricting the original neighbourhood
to radius $b_{l_0}$. All endpoint determinants keep
their lower bounds by \eqref{e:real-step}, also on
overlaps. Choose signs close to the reference rows.
Across an overlap at equal or consecutive levels
the same estimate applies horizontally, with the
velocity of either centre as reference. Indeed
\eqref{e:overlap} gives the bounded relative path
and the two angular jets used for separation are
still exponentially close there. Hence one may pull
back both readings along the same path after this
one extra comparison, by rational composition.

Through order $k$, put $l'=\max(l_0,\lceil 2(k+1)/R\rceil
+2)$, increasing $q_0$ to include the extra edge.
For $m\ge l'$ use the estimates through $J_i$ down
to $l'$, then the fixed path estimate of
\eqref{e:real-jets} to the reference. The logarithmic
cost of the latter steps, including their Lipschitz
cost, is at most
$C_\chi P(k+1)e^{C(k+1)/R}$ for a polynomial $P$,
with $C$ independent of $R,B$. Indeed the logarithmic
Lipschitz costs add and each is at most
$C(k+1)(\mathfrak b_{i+1}+H_{l'}+\log(k+2))$ with the notation
of \eqref{e:real-jets}. The same size bound applies
when $m<l'$. Indeed through order $k+q_0(m+1)$ the
finite inverse at $m$ costs at most
\[
        P(k+N_m)H_m+C_\chi\exp(C_*\chi(k+N_m))
\]
in the logarithm by the product count in
\eqref{e:increasing-order} and \eqref{e:jet-labels}.
Only the divisors through the truncation occur even
after differentiating. Here $N_m\le C B(k+1)+O_{l_0,R,B}(1)$,
so take $\chi$ sufficiently small after $B,R$ and
apply the same recurrence for the remaining steps.

Take the weighted means on a $b_m/4$ neighbourhood
of $\Lambda$. Add their successive differences with
cutoffs equal to one within $b_{m+1}/16$ and supported
within $b_{m+1}/4$. The weights and cutoffs through
order $k$ cost at most $e^{C k H_{m+1}} C^{k+1}(k!)^2$
using scaled Gevrey cutoffs and bounded overlap.
When $m\ge C_1((k+1)/R+\log(k+2))$ with $C_1$ large,
the comparison error through these orders is at most
$e^{-M J_m H_m/4}$ at sufficiently late levels even
after these costs, since the logarithmic cost below
$l'$ is then $o(H_m)$. For the earlier terms the
individual bounds just proved suffice. Taking $R$
large after $C_1$ gives \eqref{e:coframe-growth}
and the jets agree with the limits by comparison
at each prescribed centre. The free constraints
on the late jets tend to zero through every fixed
order by the constraint calculation in
Section~\ref{s:terminalrows} and \eqref{e:increasing-order}.
They are unchanged by the completed maps, proving
the assertion at the reference pair. Put
$V=R_{B_{l_0}}^{-1}\nu$, $u=V_3/V_2$ and $q^2=V_1/u$.
The angle agrees with the original submersion on
$\Lambda$ and through first order there by perfectness.
Replacing $V$ by $q^2 f(u)$ in this neighbourhood
preserves all jets on $\Lambda$ by the scalar constraint.
The chain rule preserves \eqref{e:coframe-growth}.

To verify \eqref{e:coefficient-jets} use the first
sufficiently deep dyadic mark of each label in
\eqref{e:accessible-height}. For $D_*=h(Bz)/h(Fz)\ge1$
the proof of that bound still works on a polydisk
of radius $c/(r D_*^2)$ in the independent jets.
Indeed each velocity form has norm $O(D_*)$ and
modulus at least $c/(rD_*)$ at the centre. The
polynomial estimates before restoring those forms
hold on the whole disk, and the root margins persist.
Thus Cauchy estimates for the fixed derivatives of
the squares cost only powers of $D_*$ before inserting
the label derivatives. The word uses $O(1+\log D_*)$
orders. By \eqref{e:real-jets} the latter derivatives
therefore cost $\exp(o(D_*))$ for sufficiently small
$\delta$, absorbed by the root gain. Bounded changes
at the first mark and the finite
remaining list give \eqref{e:coefficient-jets}.

\subsection{A summability condition on the high derivatives}

For the metric between successive peaks we will
use the mild restriction
\begin{equation}\label{e:summed-orders}
      \sum_{n\ge0}2^{-n}
        \log\log\big(3+\|\mathfrak d\|_{C^{2^n}}\big)<\infty .
\end{equation}
This includes
$\log\log(3+\|\mathfrak d\|_{C^j})
 =O(j/\log^{1+\epsilon}(2+j))$ for any
$\epsilon>0$ and implies \eqref{e:jet-growth}
for every fixed $\chi>0$.

\begin{proposition}\label{p:summed-orders}
Under \eqref{e:summed-orders} the coframe of
\eqref{e:coframe-growth}, the angle coordinates
and the accessible squares of
\eqref{e:coefficient-jets} have smooth extensions
obeying \eqref{e:summed-orders}, uniformly over
the accessible pairs.
\end{proposition}

\begin{proof}
Write $b(k)=\log\log(3+\|\mathfrak d\|_{C^k})$
using increasing norms. For integer $k\ge1$ let
\[
            a(k)=\sqrt{k}+\sum_{j\ge0}4^{-j}b(2^j k).
\]
Then $a$ is increasing, $a(2k)\le4a(k)$ and
$\sum_n2^{-n}a(2^n)<\infty$ by geometric
summation. In particular $a(k)=o(k)$.
We will obtain throughout
\begin{equation}\label{e:common-orders}
        \log(2+\|\cdot\|_{C^k})\le\exp(C a(k+1)).
\end{equation}
Fixed multiples of the derivative order cost a
change of $C$. This bound is preserved by smooth
coordinate changes of the same class and their
inverses with bounded first inverse derivative.
Indeed a chain rule term uses $O(k+1)$ factors of
orders at most $k$ with logarithmic combinatorial
cost $O((k+1)\log(k+2))$.

In the proof of \eqref{e:jet-labels} take
$F(j)=C(j+1)^4\exp(a(j+1))$, using
$F_1(j)=C'(j+1)^6\exp(C_* a(j+1))$ for the
label changes. The fourth power and monotonicity
still give the product bounds, so the cost there
is at most $C(j+1)d+\exp(C a(j+1))$.
In \eqref{e:real-step} now use
\[
   J_l=R(l+1)+\max\big(\{0\}\cup\{k:a(k)\le\eta l\}\big),
             \qquad N_l=B J_l .
\]
Take $R,B$ as before and then $\eta$ small.
The extra order is $O(l^2)$ and
$a(C_1 N_{l+1})\le C_2\eta l+o(l)$ for fixed
$C_1$ by doubling. Thus all the increasing order
estimates apply. In fact the logarithms of the
jet costs after spatial decay is removed are
still $O(H_l^{1/2})$, and the projection and
interpolation costs polynomial in $l$ in the
logarithm remain so. Only $J_{l+1}\ge J_l+q_0$
is needed in the backwards comparison. The
resulting exact jets are unchanged by
\eqref{e:increasing-order} and the same pullback
estimate.

In estimating order $k$ in the extension proof
of \eqref{e:coframe-growth} take $l'$ the first
level from $l_0$ with $J_{l'}\ge2(k+1)$.
Thus $l'\le C a(k+1)$ and $H_{l'}\le\exp(Ca(k+1))$.
Pullback through $l'$ steps using the recurrence
for $\mathfrak b_i$ costs at most
$\exp(Ca(k+1))$ in the logarithm. At levels
$m<l'$ we have $N_m\le 2B(k+1)$, so the individual
finite readings satisfy the same bound. At
$m\ge C_3 a(k+1)$ with $C_3$ large, the gain
$e^{-M J_m H_m/4}$ for the increments persists
after the cutoffs, since $H_m$ absorbs the
preceding logarithmic cost and $J_m\ge2(k+1)$.
All earlier cutoffs fit \eqref{e:common-orders}.
This proves the coframe and coordinate assertions.

For the squares use the Cauchy estimate of
\eqref{e:coefficient-jets} on the same small
charts as in Proposition~\ref{p:gevrey-angle}
below. Take radii $c M_l/(r D_*^2)$ with
$\log M_l=\exp(\delta l)$ for large $l$, $\delta$
as in \eqref{e:flag-height}, and the same fixed
bounds as there through the lower orders.
Each jet of order $l$ divided by $M_l$ satisfies
\eqref{e:common-orders} uniformly in $l$. Indeed
for $l\le k$ use doubling, and for $l>k$ use
$a(2l+1)=o(l)$. Thus the chain rule applied to
the independent variables costs at most
\[
          \exp(\exp(C a(k+1)))\, D_*^{C k}
\]
against $e^{-cD_*}$ for $D_*\ge1$. Here the
number of variables is polynomial in
$1+\log D_*$. The power of $D_*$ and the angular
cutoffs used below are absorbed by increasing
$C$ in \eqref{e:common-orders}. This proves
the proposition.
\end{proof}

\subsection{Gevrey regularity in the incident angle}

\begin{proposition}\label{p:gevrey-angle}
For analytic data the coframe above and the coordinates
$(u,y)$ with two linear transverse coordinates can be
chosen of finite Gevrey order. On the same neighbourhoods
the accessible coefficients of \eqref{e:coefficient-jets}
at height comparable to $h_n$ admit extensions satisfying
\begin{equation}\label{e:gevrey-accessible}
           |\partial^k \widehat C_\mu|
                   \le C^{k+1}(k!)^s e^{-c/h_n}
\end{equation}
in these coordinates for a fixed $s$. For each $n$
one may group them by a bounded list of relative
matrices $FA_n^{-1}$.
\end{proposition}

\begin{proof}
Fix a sufficiently deep slice with operation $B$
and recenter it at each prescribed $x$ nearby. At
the first scale reaching $Q$ in Section~\ref{s:scattering},
let $J_{Q,x}$ be the four principal squares of $Z,Y$
and their products with the respective frequencies,
in common labels at time zero. Use the finite free
data at this scale. These fields are uniformly bounded
and holomorphic on $B(x,Q^{-200000})$ by
\eqref{e:scattering-change}. Their jets of any fixed
order at $x$ agree to $e^{-Q^4}$ with the exact jets
just obtained, including the velocity read by division.
We claim, for $Q\le Q'\le2Q$ and $|x-x'|\le10Q^{-M}$,
\begin{equation}\label{e:analytic-centres}
          |J_{Q,x}-J_{Q',x'}|\le e^{-Q^3}
                  \quad\text{on } B(x,10Q^{-M})
\end{equation}
in complex labels. Use $J,M$ as in
Section~\ref{s:calibration}, increasing $M$ above
$500000$.

On the real ball both velocities pulled back to
the original pair differ from the smooth extension
of $V$ by $O(Q^{400000-2M})$, by the first jet
agreement and Cauchy's inequality. Take any real
unit direction in a fixed cone transverse to the
disks. On the line through $x$, within distance
$Q^{-M}$, retain prescribed labels at which
$|\beta V|\ge Q^{-M-J}$ for all nonzero integral
rows of size at most $Q^8$. As for
\eqref{e:frequency-bands}, the excluded intervals
have relative length $O(Q^{-J})$ each and hence
leave a fixed fraction of the regular measure in
the angle. On the retained set
\eqref{e:time-zero-projection} gives agreement to
$e^{-Q^4}$ as for \eqref{e:infinite-volume}. Indeed
the rows have size $O(Q^7)$ and the velocity error
fits inside the plateau of width $Q^{-M-3J/2}$ for
both readings.

Interpolate on that line at $\lceil Q^3\rceil$
retained points separated by $Q^{-M-4/d}$, possible
by regularity in dimension $d>0$. On a complex
disk of any fixed multiple of $Q^{-M}$ this
costs $e^{O(Q^3\log Q)}$, with remainder at most
$(C Q^{200000-M})^{Q^3}$ by Cauchy's formula.
To pass from the cone to the ball, use the Taylor
series at $x$. Each homogeneous term of degree $k$
loses at most $C_0^{k+1}$ from the real unit cone
to the complex unit ball by product interpolation
in a fixed real cube in the cone. Use a multiple
greater than $20C_0$ on the lines and sum. This
proves \eqref{e:analytic-centres}.

Take dyadic $Q$ and the weighted means and cutoffs
above with mesh $Q^{-M}$. By \eqref{e:analytic-centres}
the increments in order $k$ cost at most
$e^{-Q^3} C^{k+1}(k!)^2 Q^{Mk}$. Summing gives
Gevrey order $2+M/3$. The four nonzero principal
squares recover the coframe and velocities locally
by taking roots and dividing, with the exact jets
on $\Lambda$. The coordinate changes and the null
projection preserve this order by the chain rule.

To see the uniformity in $n$, put $D_*=h(Bz)/h(Fz)$
as above. On a small chart the bounds used in
\eqref{e:accessible-height} hold with a common
majorant $M_l$ for the normalized jets of order $l$.
Indeed for large $l$ take $\log M_l=\exp(l^{3/4})$,
and up to a fixed order depending on the chart
double the bounds at its centre by shrinking. For
the ordinary targets use the entire intervals spanned
by close angles with a common prefix of length $n$.
All intermediate angles stay between those of the
two endpoints, and the endpoint heights are comparable
since the second entry of $A_n(u,1)^t$ is
$1/(aF^n(u)+b)$ with $(a,b)$ the nonnegative last
row of the inverse branch. The bounded path joining
the reference pair to the ordinary path persists
locally. For the other targets the extra bounded
relative path has the same margins on $ce^{-Cn}$
neighbourhoods of its prescribed pieces, by
\eqref{e:relative-matrix} and \eqref{e:remainders}.

In the Cauchy estimate proving \eqref{e:coefficient-jets}
take radii $c M_l/(rD_*^2)$, with $M_0$ replaced
by one. Each jet divided by $M_l$ has uniform Gevrey
bounds in the labels by $(k+l)!\le 2^{k+l} k!l!$.
There are $O((1+\log D_*)^3)$ variables. Thus the
chain rule costs at most
$C^{k+1}(k!)^{2+M/3}D_*^{C k}$ against $e^{-cD_*}$
for $D_*\ge1$. The powers of $D_*$ are absorbed by
increasing the Gevrey order. Cutoffs at scale $ce^{-Cn}$
cost the same since $D_*\ge c e^{cn}$. Use disjoint
angular pieces for different words at fixed relative
matrix, then take a finite chart cover. This proves
\eqref{e:gevrey-accessible}.
\end{proof}

\subsection{The size of the exceptional angles}

Put $g_{j,N}(r)=r^j/\log^N(e/r)$ for $0<r\le1$,
and use these gauges in Hausdorff measure. For analytic
data one finite $N$ suffices in the following statements.
The prescribed positions without an infinite ordinary
tail have zero $g_{2,N}$ measure. Except for angles
of zero $g_{0,N}$ measure, they have zero $g_{1,N}$
measure on each disk. There, except for offsets of
zero $g_{0,N}$ measure, they have zero $g_{0,N}$
measure on each line in a fixed direction. The ordinary
tails are hyperplane absolute winning on the retained
disks and lines.
The positions admitting a translate limit without two
commuting spatial Killing fields have zero $g_{1,N}$
measure in the full domain and zero $g_{0,N}$ measure
on each retained disk.

Indeed at sufficiently late departures one may use
the exact squares in \eqref{e:relative-jet}. At the
nearest dyadic mark they agree with the finite readings
to arbitrary exponential precision in depth, through
any fixed order, by \eqref{e:real-step} and
\eqref{e:increasing-order}. There are bounded relative
paths to the midpoint and then to the slice of
\eqref{e:free-ratio}, so Proposition~\ref{p:deep}
gives the same precision there. By
\eqref{e:gevrey-accessible} all $O(\log(2+l))$ fields
needed at integer scale $l$ have common Gevrey bounds.
On boxes of side $l^{-B}$ for fixed large $B$,
Taylor polynomials of degree $l$ therefore give
error $e^{-c l\log l}$ through fixed orders.

In \eqref{e:section} this leaves at most $(1+l)^C$
exceptional intervals of length $Ce^{-(\beta-\alpha)l}$.
Use those polynomials on the smaller boxes in the
proof there. The number of monotonicity intervals
costs only a power of the degree. For detail, in
eliminating a variable include the coefficients
of the polynomials and the ranks of the Sylvester
matrices of pairs, including derivatives and all
truncations. Each rank is tested by sums of squares
of minors of each size. The resulting lists have
polynomial size and degree after any fixed number
of eliminations. On connected cells with fixed signs,
degrees and degrees of common factors are constant.
Thus distinct real roots are continuous ordered
graphs with fixed multiplicities and coincidences,
by local separation of the complex roots. They are
smooth over smooth cells by differentiating up to
one below the multiplicity. Lifting the cells by
these graphs and the intervening intervals therefore
costs polynomially many pieces and preserves truth
under projection. This applies to the least point
selection and to signs of the one-variable derivatives,
which use only fixed numbers of quantifiers.

Similarly the integral in the proof of
\eqref{e:jet-cover} is at most $(1+l)^C$. On each
coordinate line use the monotonicity intervals of
the polynomial, paying $O(l)$ per interval by
integrating the logarithm. The fixed order lower
estimate at a failure is unchanged. Apply
\eqref{e:section} twice as in Theorem~\ref{t:select}.
On the retained sections any ambient failure forces
a tangential failure since $4a<\delta'/2$. In each
dimension $k=3,2,1$ we thus need at most
$(1+l)^C r^{1-k}$ balls of radius $r=e^{-c l}$
at the corresponding scale. Summing gives the
measure assertions for infinitely many failures,
and the fixed order game in Theorem~\ref{t:select}
avoids them.

For the symmetry assertion use the second singular
value test in Theorem~\ref{t:one-direction}. The
signed entries themselves obey \eqref{e:gevrey-accessible}
locally. Indeed they are regular on the same independent
jet circles as their squares by \eqref{e:row-reflection},
and taking the square root of the supremum bound there
suffices for the Cauchy estimate. At the tested spectrum
the determinant has modulus at least $e^{-Cl}$, so the
same comparison transfers the first derivatives up to
signs. The static numerators thus admit the polynomial
substitution above, including the polynomial matrix costs
of the velocities. In \eqref{e:rank-cover} use cubes
of side $l^{-B}$ with $T=e^{cl}$, $c>0$ small. In the
full box no lift is needed. Cells of size $l^2/T$
in the remaining coordinate and polynomially many
monotonicity pieces give at most $(1+l)^C T$ balls
of radius $l^2/T$. On a disk keep a small fixed lift
loss $\zeta<c/10$. The excluded angles again have
polynomial covers by exponentially short intervals.
There is now no remaining coordinate, so before the
final refinement one has just $(1+l)^C$ balls of radius
$e^{4\zeta l}/T$. Summing the respective gauge costs
proves both assertions.

Permanent points lie on countably many regular
surfaces by taking first nonzero disk derivatives
of the nontrivial coefficients in \eqref{e:deadline}.
On each disk these points lie on countably many
real analytic curves, hence on each parallel line
in at most countably many points apart from countably
many offsets. Interleaving avoidance of these sets
as in Theorem~\ref{t:returns} proves the claims.

\subsection{A resonance required for two spatial variables}

There is a sharper restriction when the observation
still has a fixed positive velocity scale.

\begin{proposition}\label{p:two-rate-resonance}
For analytic data fix a prescribed level disk and
$\eta>0$. On compact inner pieces at all sufficiently
late times
\[
 D_T\ge\eta T\quad\Longrightarrow\quad
                      J_\perp(T-T_{\rm in})\le e^{-cD_T}
\]
for some $c>0$, unless an accessible pair has ratio
$1<v<2$ satisfying
\begin{equation}\label{e:two-rate-resonance}
              \frac{2-k/v}{2-v}\in\mathbb Q,\qquad
                        k=2,3,\quad k<2v .
\end{equation}
In particular the implication holds on every disk
of nonquadratic angle. On such a compact piece, if
translates at moving positions converge to a limit
lacking the two symmetries of
Proposition~\ref{p:common-rates}, then $D_T/T\to0$.

For each $\alpha>0$, at sufficiently high fixed
finite order, \eqref{e:window-exclusion} with $m=2$
holds at every permanent point of every disk without
\eqref{e:two-rate-resonance}. Here the exponent $c$
may depend on the point.
\end{proposition}

\begin{proof}
We use a two dimensional observation. Suppose $f,g$
and a finite list of $h$ are nonzero quotients of
real analytic germs at a point of a plane. Along a
sequence tending there suppose $f,g$ are defined and
nonzero, their moduli tend to zero and the ratio of
their logarithms tends to an irrational number. After
passing to a subsequence each $h$ is defined and nonzero,
and for every tangent vector $V$ there
\begin{equation}\label{e:two-log-derivatives}
   |Vh/h|\le C\big(|Vf/f|+|Vg/g|\big).
\end{equation}

Indeed take generic linear coordinates $X,Y$ with
$X>0$, $|Y|\le C X$ on a subsequence. After $X=s^l$
every numerator and denominator is a unit times a
finite product of $Y-\phi(s)$ with convergent complex
branches. To see this choose the $Y$ axis avoiding
all leading zeros. On a small circle in complex $Y$
the argument principle gives holomorphic power sums
of the enclosed roots, hence a monic polynomial.
Its square free part over the meromorphic germs in
$X$ has nonzero discriminant on a punctured disk.
A finite covering removes the permutations of roots,
which extend across the puncture by boundedness.

Choose a nearest branch $\phi$ along a subsequence,
putting $z=Y-\phi(s)$. If $z=0$ along it, or
$|z|\asymp s^a$ where $a$ is the order of any
nonzero branch difference from $\phi$, every nonzero
factor has modulus comparable to an integral power
of $s$. This uses
$|Y-\psi|\asymp\max(|z|,|\phi-\psi|)$ by proximity.
It contradicts the irrational limit. Thus after
subselection $z\ne0$ and each such difference is
of strictly smaller or larger magnitude, with ratio
tending to zero or infinity. Consequently each germ
has the form $c s^b z^d(1+o(1))$, with integral
$b,d$, and logarithmic differential
\[
          (b+o(1))\,\dd s/s+(d+o(1))\,\dd z/z .
\]
This follows factor by factor since a branch difference
of order $a$ has logarithmic derivative $(a+o(1))/s$.
The two rows for $f,g$ are independent by irrationality.
Inverting proves \eqref{e:two-log-derivatives}.

Now suppose $J_\perp\ge e^{-w}$ on a sequence with
$s=D_T\to\infty$, $w=o(s)$, increasing $w$ so that
$w\to\infty$. Use the argument of
Lemma~\ref{l:line-windows} up to the choice of $k$,
before projection. Only finitely many spectra occur
since $D_T/T\ge\eta$. Pass to a limiting position
and fixed $A,k$, writing $v$ for the ratio at $A$.
Use the exact signed fields at this spectrum. Their
jets agree to arbitrary fixed exponential precision
with the late readings at the preceding dyadic mark
by \eqref{e:real-step} and Proposition~\ref{p:deep},
so the estimates of Lemma~\ref{l:weighted-frame}
still hold. All the $q_j$ on the disk are quotients
of real analytic functions. Indeed in
\eqref{e:common-disk} the recentred scattering jets
of every fixed order are analytic at fixed $U,r$,
and give all the ambient derivatives by
\eqref{e:infinite-volume}. Apply the signed
continuation in Section~\ref{s:terminalrows}.

Take a combination $V$ of $V_3,V_2$ tangent to the
disk with coefficient vector of length one. Before
projection the same triangular derivative estimates
as in \eqref{e:translated-roots} give
\begin{align*}
 |V U_0|+|V U_{k-1}|&\ge e^{-C_k r},\\
 |Vq_k/q_k|+|Vq_*/q_*|&\le e^{-H' r}.
\end{align*}
Here $r\asymp w$ and $H'$ can be prescribed after
$C_k$. Indeed the first matrix on $V_3,V_2$ has rows
$(U_1,U_*)$ and $(U_k,0)$ up to the exponentially
small mixed derivatives. For the second estimate
choose $H_{k+1}$ and then $M$ large to suppress the
next coefficient and all decaying words. Derivatives
of $\lambda_j t$ cost $O(e^{-c s})$ by
\eqref{e:weighted-jets}.

Since $|\log|U_k||+|\log|U_*||\le C_k' r$, the ratio
of logarithms for $q_k,q_*$ tends to
$(2-k/v)/(2-v)$. If irrational, apply
\eqref{e:two-log-derivatives} with these two functions
to $q_0,q_{k-1}$, ignoring identically zero terms.
Multiplying back by the time factors costs only
$|U_j|\le e^{Cr}$ in the derivative bound.
For sufficiently large $H'$ this contradicts the
first inequality. Thus \eqref{e:two-rate-resonance}
is necessary. It makes $v$, and therefore the incident
angle, quadratic by the integral change of basis.

In the finite order statement $D_T/T$ stays bounded
below by \eqref{e:near-depth}. Use the signed readings
of Theorem~\ref{t:levels}. In the restricted $q_j$
replace the numerators $N_j$ of
Lemma~\ref{l:line-windows} and their common denominator
by Taylor polynomials at the permanent point to
$C^1$ error $e^{-K s}$, $K$ large. A fixed order
above $2+K/\alpha$ suffices. The denominator is at
least $e^{-Cs}$ in modulus at the test points and
$\lambda_j t=O(s)$, so the two derivative estimates
and logarithmic limit persist. Apply
\eqref{e:two-log-derivatives} to these rational
functions to conclude.
\end{proof}

On lines one can remove the resonance test at the
cost of a countable choice of exceptions. Use the
two transverse coordinates of a disk, taking the
lines parallel in any of countably many prescribed
directions.

\begin{corollary}\label{c:line-positive}
For analytic data, except at countably many angles
and, in each remaining disk, countably many offsets,
one has on compact inner line segments for each
$\eta>0$ at all sufficiently late times
\begin{equation}\label{e:line-positive}
       D_T\ge\eta T\quad\Longrightarrow\quad
                          J(T-T_{\rm in})\le e^{-cD_T}.
\end{equation}
The lines preserve the orders of all exact signed
determinants at every point.
\end{corollary}

\begin{proof}
Consider a smooth vector $G(a,y)$, analytic in $y$
for each prescribed scalar parameter $a$. At most
countably many of these parameters occur at a zero
with $\partial_a G\notin\operatorname{im}\partial_y G$.
Indeed use induction on $\dim y$, starting with
isolated zeros for dimension zero. At positive rank
solve for as many variables as the rank and apply
induction to the remaining equations. This preserves
analyticity in the remaining variables at fixed $a$.
At rank zero take a component $g$ with $g_a\ne0$.
If $g$ vanishes identically on the fibre near this
point, its zeros there have just one parameter by
implicit uniqueness. Otherwise adjoin a $y$ derivative
of $g$ which vanishes with nonzero gradient in $y$.
The augmented system has positive rank and retains
the obstruction. All the covers used here can be
taken countable.

In coordinates $(u,z,x)$ with $x$ along the line use
the observation first for $u$, then for $z$ at fixed
$u$. Apply it simultaneously to all finite lists of
derivatives of the local analytic readings in the
preceding proof, including the signed determinants
and the numerators and denominators of the $q_j$.
At fixed angle the ambient derivatives of every
order are analytic on the disk by the same recentring.
Thus at a point where a list vanishes its differentials
are all multiples of one covector with $x$ component
one. Indeed each of the other two columns is a
multiple of the $x$ column. Iteration with successive
derivatives shows preservation of vanishing orders.

Take $x=0$ at a limiting point. For any finite list
of the readings $f$ of positive order $l_f$ on the line,
apply this to their $x$ derivatives of orders below
$l_f$. Along the punctured line we obtain
\[
       \dd f/f=l_f\,\alpha/x+O(1)
\]
with the same ambient covector $\alpha$, by Taylor
expansion. For a reading identically zero on the
line the full differential vanishes there. The
formula holds also for quotients of nonzero readings
with orders subtracted.

If \eqref{e:line-positive} fails, take a sequence
as in the preceding proof with $J$ in place of
$J_\perp$. Use the one direction $V$ selected in
Lemma~\ref{l:line-windows}, allowing $k=1$ and the
second axis. Then $|V U_{k-1}|\ge e^{-C_k r}$
and $|Vq_k/q_k|\le e^{-H'r}$ as before.
Since $q_k$ tends to zero through nonzero values,
it has positive order. The formula gives
$|\alpha(V)/x|\le C(e^{-H'r}+|V|)$.
Applying it to $q_{k-1}$ contradicts the lower
bound, since $|V|\le e^{-cs}$ in label coordinates.
\end{proof}

\subsection{Zeros shared by a whole disk}

In analytic data the ordinary volume coefficients
have only finitely many sources of vanishing on
whole disks. Write $\omega=(u,\iota)$ for an angle
in one of the two copies, $G\omega=(F(u),-\iota)$,
and $C_n(\omega,y)=c_{L_ZR_{A_n}}$, $n\ge0$. Use
linear transverse coordinates $y$ on each chart.

\begin{theorem}\label{t:ordinary-zeros}
There is a finite set $E\subset E_A\times\{+,-\}$
and a positive even integer $m_v$ at each $v\in E$
such that, putting
\begin{equation}\label{e:angular-factor}
 P(u,\iota)=\prod_{v=(w,\iota)\in E}(u-w)^{m_v},
 \qquad C_n(\omega,y)=P(G^n\omega)\,b_n(\omega,y),
\end{equation}
the $b_n$ are continuous, nonnegative and nontrivial
on every disk. On compact inner pieces they extend
at fixed $\omega$ to a common complex neighbourhood
in $y$, with
\begin{equation}\label{e:divided-tail}
 \begin{aligned}
 |b_n|&\le C e^{-c/h_n},\\
 \left|\left\{y:\sup_{n\ge0} e^{-Cn}
                         |\log b_n(\omega,y)|>T\right\}\right|
               &\le C e^{-cT}\qquad(T\ge1).
 \end{aligned}
\end{equation}
Here $h_n$ is evaluated at the real centre.
Consequently off countably many real analytic curves
on each disk, $C_n=0$ exactly when $G^n\omega\in E$.
For a nonpreperiodic angle at most $|E|$ ordinary
weights are missing there. In fact $m_v\le4$ and
at most $A+2$ consecutive weights can be missing,
as proved in Corollary~\ref{c:zero-block}.
\end{theorem}

\begin{proof}
At each fixed angle, all ambient derivatives of these
coefficients are analytic along the disk. Indeed
recenter the first sufficiently deep slice as for
\eqref{e:common-disk}. At fixed $U,r$ the scattering
jets at the centre depend analytically on the remeasured
inputs, and give the common ambient jets by
\eqref{e:infinite-volume}. This applies to the velocity
as well, hence to the derivatives in $(u,y)$ by inversion
of the submersion. In particular we can speak of the
least order of a $u$ derivative which is nontrivial
on the disk. On the connections of Theorem~\ref{t:disk}
this order is preserved when $C_n$ is read as $C_{n-1}$
on the next disk for $n\ge1$. The change of angle has
nonzero derivative and changes of normalization have
nonvanishing multipliers. Analytic continuation carries
each vanishing identity through the open overlaps.

The order for $C_0$ is finite at every $\omega$.
Prepend $m$ letters $a$ of Section~\ref{s:disks},
choosing the initial copy accordingly. Take $m$ larger
than the meeting indices $\pi(B)$ of all first
sufficiently deep marks, a bounded list by
\eqref{e:mark-size}. On the resulting disk choose
a position with infinitely many exits. From its first
such mark $B$ to a later one with count greater than
$m$ the simple path passes through $A_m$. Both endpoint
determinants are nonzero on the same free jet by
\eqref{e:slow-term}. Hence the determinant at $A_m$
has nonzero Taylor series. Indeed over the fraction
field of formal series a first identically zero
determinant forces all further ones on a simple path
to vanish by the dilation of
Corollary~\ref{c:terminal-tree}, applied with the
reflected axis first. One can differentiate in this
field by expanding the jets at a formal variable plus
an increment and straightening in the increment.
So $C_m$ has a nonzero ambient derivative, proving
the assertion on returning to $\omega$.

Take $E$ to consist of the disks where $C_0$ vanishes
identically and $m_v$ to be the order just found.
At a point where this angular derivative is nonzero
the order is even by the smooth signed determinant
formula. Taylor expansion there isolates $v$ in $E$.
Since $E$ is closed, it is finite. At a zero of
$P(G^n\omega)$ divide the first nontrivial angular
derivatives in \eqref{e:angular-factor}. This gives
the continuous quotients with the asserted signs and
nontriviality.

We check the uniform analytic bound after division.
For each fixed $j$ the estimate
\begin{equation}\label{e:angular-estimate}
               |\partial_u^j C_n|\le C_j e^{-c/h_n}
\end{equation}
holds on a common complex neighbourhood in $y$.
Use \eqref{e:coefficient-jets} in the recentred
coordinates. The independent jet circles there
have the same margins since the central velocity
is fixed, and the differentiated changes of coordinates
are bounded at the first deep marks. On real labels
the estimate holds also between two sufficiently
close angles with the same first $n$ letters by
Proposition~\ref{p:gevrey-angle}.

Suppose $G^n\omega$ is near $v=(w,\iota')\in E$.
Replace $F^n(u)$ by $w$ retaining the prefix, obtaining
$u_0$ with $|u-u_0|\le|F^n(u)-w|$. This is admissible
uniformly in $n$, since the condition at the join
uses at most $A$ symbols. Put $m=m_v$. Subtract
\[
          (u-u_0)^m\partial_u^m C_n((u_0,\iota),y)/m!
\]
from $C_n(\omega,y)$. By \eqref{e:angular-estimate}
the remainder is bounded by $C e^{-c/h_n}$ on the
complex neighbourhood and by this times
$|u-u_0|^{m+1}$ on its real part. On a smaller
neighbourhood the last exponent can be replaced
by $m$ throughout. Apply the two constants theorem
on complex lines through real points with real
direction, taking half disks where the harmonic
measure of the circular arc at the evaluation point
is at most $1/(m+1)$. This proves the first bound in
\eqref{e:divided-tail}, including the limiting quotient.

On overlapping disks the divided functions have the
same bounded changes of normalization as the original
ones, also at the exceptional angles by continuity.
On each final disk $b_0$ has a uniform positive lower
bound somewhere on a fixed inner piece by compactness.
Propagate this bound back as for \eqref{e:return-tail},
now using a constant $H$ in \eqref{e:analytic-measure}.
The last application and summation give
\eqref{e:divided-tail}. Taking first nonzero derivatives
at the zeros of each $b_n$ gives the stated curves.
\end{proof}
\contentspart{Returns under approximation in a Sobolev norm}
\section{Changing the initial data during a spatial return}\label{s:radius}

The analytic neighbourhood used to measure a slow
coefficient can be small. We now keep track of its
size. Use sufficiently large fixed orders $j<q$, with
$X_j=H^j\times H^{j-1}$ and the neighbourhood taken
in $X_q$. Fix flat original labels and unit initial
lapse. Write $x_d(u,\xi)$ for a label of datum $d$
with lifted angle $u$ and two fixed transverse label
coordinates $\xi$. Work on compact inner squares,
with room to enlarge them in each chart.

\begin{theorem}\label{t:radius}
Suppose analytic vacuum data $a$ in this neighbourhood
satisfy
\begin{equation}\label{e:strip-bound}
 \sup_{|\eta|_\infty<\rho}\|a(\cdot+i\eta)\|_{X_j}\le C_0,
 \qquad 0<\rho\le1/2,\qquad \|d-a\|_{X_j}\le e^{-Y}.
\end{equation}
There are fixed $C,K$ such that, with
$B_n(\rho)=\exp(C\rho^{-K}(n+1))$, on every disk
\begin{equation}\label{e:radius-tail}
 \big|\{\xi:d_n[d](u,\xi)>S\}\big|
       \le C\exp(-S/B_n(\rho)),\qquad 1\le S\le cY .
\end{equation}
One exceptional set suffices simultaneously for all
such $d$ and all their choices of reentry.
\end{theorem}

\subsection{Comparing at a fixed angle}

The following estimates do not require analyticity.
For two data at distance at most $e^{-Y}$ we have
for some $\kappa>0$ and fixed $l$
\begin{equation}\label{e:fixed-angle}
 \begin{split}
 |x_a(u,\xi)-x_d(u,\xi)|&\le Ce^{-\kappa Y},\\
 d_{n+l}[a]\le\kappa Y&\quad\Longrightarrow\quad
                          d_n[d]\le C d_{n+l}[a].
 \end{split}
\end{equation}
To see the first, call the distance $h$. Follow
the history of the first point to its mark at dyadic
depth $D$ and read the corrected velocity at the
second point in both solutions. For $h+e^{-Y}\le e^{-C_0'D}$
we obtain
\[
                 h\le C(e^{C_0'D-Y}+e^{-PD}).
\]
Indeed the transverse slope of the extended angle
has a lower bound. The first reading agrees with
this extension to $e^{-PD}$ by the net construction
of Section~\ref{s:disks}. The second agrees with the
lift for $d$ to this accuracy by interleaving the
two sets of marks in that solution. Here the old
times and matrices can be used since the comparison
\eqref{e:overlap} requires only interior margins and
closeness to the corresponding spectra. These persist
by the finite time difference estimate in the common
labels, of cost $e^{CD}$ through total normalized
length $CD$. Its exponent may be taken before $P$.
Indeed in the differentiated difference system
the homogeneous estimate of order $k$ is
$C_k^{1+N}\exp((C-ck)s)$ with $N\le C+Cs/L$
bad pieces in length $s$ after allowing their bounded
lengths. Take the entry depth large after the fixed
orders. The lower difference times one extra background
derivative is integrated successively as in
Proposition~\ref{p:deep}. The finite inverse at the
mark has bounded divisors, and the matrix pullback
costs a power of depth. This gives the displayed
inequality, including a fixed initial time change.
The entry comparison first gives $h\le C(e^{-Y}+e^{-P_0L})$.
If $h>e^{-Y/2}$ take the largest dyadic $D$ with
$2C_0'D\le\log(1/h)$. For $P>8C_0'$ the right side
is $O(h^{3/2}+h^2)$, impossible.

At the mark realizing $d_{n+l}[a]$ the depths in
the two solutions are comparable by integration of
$|k|$ and the same finite comparison. The unit of
$d$ there times elapsed time is at most $C d_{n+l}[a]$,
and at the next mark it has increased by at most a
fixed factor. The unit at count $i$ is comparable to
the ordinary $p_i$ for either solution. Uniform
contraction over a fixed number of ordinary steps
proves the second assertion of \eqref{e:fixed-angle}.

\subsection{Continuity of the exact coefficients}

On sets with a common bound \eqref{e:jet-growth}
as in Theorem~\ref{t:real-depth}, comparison at
fixed angle gives a H\"older estimate in the original
low norm. If $\|a-d\|_{X_j}\le e^{-Y}$ then, through
any fixed number $k$ of derivatives, uniformly over
the accessible weights of all three rows,
\begin{equation}\label{e:coefficient-continuity}
 |j^k(V[a]-V[d])|+
 |j^k(\widehat C_\mu[a]-\widehat C_\mu[d])|
                                  \le C_k e^{-cY}.
\end{equation}
Take the jets at $x_a(u,\xi),x_d(u,\xi)$ respectively,
in the original labels or in $(u,\xi)$. The same
estimate holds for any additional fixed finite list
in these orbits.

Choose the dyadic level $l$ with
\[
              \epsilon Y\le J_l H_l\le 4\epsilon Y
\]
for a sufficiently small fixed $\epsilon$. Choose
$M>10/\epsilon$ in \eqref{e:real-step} and take
$\chi$ small enough for these choices.
Use the mark of $d$ also in $a$. Through fixed low
orders on its interior charts the fields differ by
$O(e^{-cY})$ by \eqref{e:fixed-angle} and its proof,
including the shift of centre. At this mark take
ordinary radial coordinates for each solution,
with aligned frames. Their input fields, as well
as the two maps to labels, agree to the same accuracy
at low order by the radial ODE on a fixed ball.

For a sufficiently large fixed $C_1$ the input fields still agree
to $O(e^{-c'Y})$ through $C_1N_l$ derivatives.
Indeed in each solution the bounds for optical
words up to twice this order have logarithm at most
$C_\chi\exp(C_*\chi C_1N_l)=o(Y)$, also in the radial
coordinates by Section~\ref{s:deep}. For the extra
mark in $a$ use its own word bounds at the start
of the preceding quiet interval of length $cH_l$.
Units there are comparable by \eqref{e:mark-size},
and the low order estimates throughout that interval
hold with the above comparison error. Thus the same
word proof gives also the spatial decay through
these orders at its end. For the label maps and
their inverses the logarithmic bound $O(\epsilon Y)+o(Y)$ holds
through $C_1 J_l$ by \eqref{e:jet-labels}. In each
case interpolate on the smaller ball. For order $m$
take the Taylor polynomial through $2m-1$ on lines
of radius $\exp(-cY/(2m))$, with $c$ from the low
order comparison. The remainder is at most $e^{-3cY/4}$
and recovering the jets through $m$ costs at most
$e^{cY/2+O(m\log(m+2))}$ by polynomial interpolation.

The finite inverse at the mark in ordinary coordinates
has logarithmic Lipschitz cost $o(Y)$ through $J_l$
orders by the product count of \eqref{e:increasing-order}.
The distinction between the two orders $N_l$ and
$J_l$ matters here. Only $O(J_l)$ derivatives are
changed back to the original labels, at logarithmic
cost $O(\epsilon Y)+o(Y)$. On the side of $a$
insert the additional comparison to its own dyadic
mark as in \eqref{e:overlap} and \eqref{e:real-step}.
The imported mark has the same angular separation
estimate by the first derivative comparison and the
same interior margins. Its error and those of the
exact jets from this level on are $O(e^{-Y})$.

Pull both readings back by the history of $d$ to a
fixed sufficiently deep mark. The same products can
be used on the side of $a$ by composition, since
the summed logarithmic cost through level $l$ is
$O(\epsilon Y)$, preserving the endpoint
inverses. This proves agreement to $O(e^{-c'Y})$
even through $m=\lceil C_2\log Y\rceil$ orders. Indeed
choose $\delta C_2<1/2$, then take $R$ large.
Use the orders $J_i$ down to $\lceil 2(m+1)/R\rceil+2$
as in \eqref{e:coframe-growth}. The remaining steps
add at most $C_\delta e^{\delta m}=o(Y)$ in the
logarithm. The constants multiplying $\epsilon Y$
above are independent of $M,B,R,\chi$ by
\eqref{e:increasing-order} and \eqref{e:jet-labels}.

For $1/h(Fz)\le Y$ a sufficiently large $C_2$
therefore covers the entire word in
\eqref{e:coefficient-jets}. Use the same independent
jet circles for the two readings and the segment
between them. For the remaining weights both estimates
in \eqref{e:coefficient-jets} are already exponentially
small. This proves \eqref{e:coefficient-continuity},
including the change of variables by the submersion.

\subsection{Radius and area}

For input $a$ in \eqref{e:strip-bound}, take
\begin{equation}\label{e:initial-radius}
 D_*=C_1(1+\log(1/\rho)),\qquad R_0=c e^{-C_2D_*}.
\end{equation}
The analytic comparisons of Sections~\ref{s:calibration}
and \ref{s:returns} apply from depth $D_*$.
Indeed the starting radius in \eqref{e:radius-propagation}
can be $c\rho^{C_3}$. On an inner strip orthogonalization
and inversion are bounded by real margins and the
given norm. Splitting strip width equally for $m$
ordered derivatives costs $C^{m+1}m!\rho^{-m-C}$,
absorbed above the low orders by this radius.
The bounded initial interval loses a constant factor.
Positive growth of log radius before the ceiling
leaves the last long quiet portion of the mark for
\eqref{e:large-disk} once $C_1$ is large.

The maps to original labels and back at depth $O(D_*)$
also have analytic radius at least $e^{-CD_*}$ and
norm at most $e^{CD_*}$. Indeed along each label sum
the norms of its ordered derivatives of length $j$
with weights $z^j/j!$. Calling the sum $U$, commutation
in consecutive units gives $\partial_t U\le C z\partial_z U$
at a small fraction of the current radius. Each term
chooses a surviving slot and distributes the previous
derivatives between $\cG(k)$ and the label. The word
series of $\cG(k)$ is bounded there by
\eqref{e:radius-propagation}. Decrease $\log z$ at
constant rate, paying a fixed loss also at changes
of units. The resulting radius suffices in the radial
Taylor series. The first inverse derivative costs
$e^{CD_*}$, so contraction gives the inverse radius.

At the first such mark $b_0$ on each local piece
there are analytic disk coordinates with both real
first derivative bounds at most two and second derivative
bounds $R_0^{-1}$ after affine alignment. Let
$\mathcal A_0$ consist of $L_ZR_F$ with $Fz$ accessible
and $h(Fz)\le C_3 h(B_0z)$, where $B_0z$ is the pair
at $b_0$ and $C_3$ is fixed. On the $100R_0$ complex disk
\begin{equation}\label{e:analytic-local}
 \log^+|c_\mu/Z(t_{b_0})|
 \le \begin{cases}
 CD_* & \mu\in\mathcal A_0,\\
 e^{CD_*}(1+|\mu|)\log(2+|\mu|) &\text{in general}.
 \end{cases}
\end{equation}
Indeed the first two chart costs, the analytic norms
and the reciprocal transverse determinant in the
implicit equation are at most $e^{CD_*}$. Cauchy
estimates and contraction with the inverse linear
part give radius $e^{-CD_*}$. Shrink it to align
the real differential at the centre. Equation
\eqref{e:infinite-volume} gives the general bound.
For the first one use \eqref{e:accessible-height} as in
Section~\ref{s:returns}. Removing the time exponential
costs only $e^{CD_*}$ since $h(B_0z)t_{b_0}\le CD_*$
and the complex pair stays a bounded scalar multiple
of the central one. For comparable heights the relative
list is finite and the same estimate follows directly
from \eqref{e:scattering-jets}. Changing normalization
costs at most $e^{CD_*}$ on overlaps.

This also transfers the square root bound to a finite
range for the original datum $d$. For $T_2\ge T_1$,
\begin{equation}\label{e:finite-root}
 CD_*\le D_{T_1}[d]\le D_{T_2}[d]\le cY
 \quad\Longrightarrow\quad
 D_{T_2}[d]\ge c D_{T_1}[d]\sqrt{T_2/T_1}.
\end{equation}
Indeed \eqref{e:analytic-depth} has uniform constants
from depth $D_*$ in the approximant. Apply the fixed
angle comparison through the later time. The two
depths at either endpoint differ by $O(e^{-cY})$,
by integration of the finite time error. Suppose
approximants exist for all large $Y$ with
$\log(1/\rho(Y))=O(Y/(\log Y)^a)$, $a>0$. From depth
$D$ take $Y=C'D$ and step back to $D/(\log D)^{a/2}$.
At most $O(\log T/\log\log T)$ steps reach bounded
depth, since $\log D$ decreases by $(a/2)\log\log D$.
Thus \eqref{e:finite-root} gives
$m(T)\ge c\sqrt T\exp(-C\log T/\log\log T)$.

We obtain the exact endpoint $m(T)\ge c\sqrt T$
whenever
\begin{equation}\label{e:radius-root}
        1+\log(1/\rho(Y))\le c_0 Y/\log Y
\end{equation}
for sufficiently small $c_0>0$, in particular for
every $a>1$ above. At Fourier frequency of modulus
$e^s$ choose $Y=c_1s\log s$, $c_1>1/\chi$, and take
$c_0$ so small that $1+\log(1/\rho(Y))\le s/2$.
The strip gives a coefficient bound $C\exp(-c e^{s/2})$
for the approximant, and the error is at most $e^{-Y}$.
Summing for the $j$th derivative gives a logarithmic
bound $C e^{j/c_1}$ by maximizing $(j+5)s-c_1s\log s$.
Apply Theorem~\ref{t:real-depth}.

For $n+l$ use the return proof with the last principal
index now read at depth comparable to $D_*$. All indices
have size at most $C D_*^C e^{C(n+l)}$ and
\eqref{e:deadline} has an extra $CD_*$ on the right
by the initial volume ratio. Each connection uses
at most $C R_0^{-2}$ balls. Thus the iteration
$h\mapsto C(h+H)$ with $H=e^{C(D_*+n+1)}$ gives a
function $F=c_\mu/Z(t_{b_0})$ in each ball with
\[
        \sup_{100R_0}\log^+|F|\le B_n^{1/2},\qquad
        \sup_{\rm real}|F|\ge e^{-B_n^{1/2}},
\]
increasing $K,C$ if necessary. Use
\eqref{e:analytic-measure}, \eqref{e:fixed-angle}
and a bounded overlap covering. The functions used
are all from $a$, proving the simultaneous assertion
in Theorem~\ref{t:radius}.

\subsection{Keeping the same negative trace threshold}

To change the approximation many times, we need to
avoid a loss of $l$ at each change. Along a connection
write $z_i=T^i(u,1)^t$, $p_i=(z_i)_1(z_i)_2$ in
these reference units. Write the local lift as
$a z_i$ with scalar $a>0$ depending on the label,
constant across an overlap for that label. The
negative trace at a mark $b$ with pair $a B z_i$
is $a^2 r_b$, $r_b=h(Bz_i)$. For each $n$ choose
\begin{equation}\label{e:trace-gap}
 c_0 p_n\le\lambda\le2c_0p_n,\qquad
        r_b\notin((1-\delta)\lambda,(1+\delta)\lambda)
\end{equation}
for every accessible spectrum in the boxes from $i=0$
to $n+j_0$, including those between marks.
Passing, meaning $r_b\le\lambda$, ensures count at
least $n$ in the first box and holds from the start
in the last. Indeed all the relevant heights are
on one finite relative list about $z_n$, by
\eqref{e:remainders} after prepending $i$ subtractions.
Take $c_0$ small, $j_0$ large, then exclude small
relative intervals about the finitely many values.

If one record passes by depth $S$, all records for
the other data at distance $e^{-Y}$ pass by $CS$
provided $C\le S\le cY$. The same holds on changing
boxes at a common label without the upper restriction.
For at the first mark $b$ beyond $S$ in the first
record,
\[
 H_*(t_b)=a^2 r_b(1+O(e^{-c d_b})),\qquad
                         a^2r_b t_b\asymp d_b\asymp S
\]
by \eqref{e:height-variance}, where $d_b$ here denotes
mark depth. Through $2t_b$ depth is at most $CS$.
On $[t_b,2t_b]$ the log volume increments for the two
solutions differ by $O(1)$ by the preceding comparison,
and the two $a$'s have ratio $1+o(1)$ by reading the
lift at a small multiple of depth $Y$. At a common
label the volume ratios agree. At the first subsequent
mark $b'$ in the other solution, its clock is at most
the preceding interval average, hence at most the first
clock at $t_b$ plus $O(1/t_b)$. The gap in
\eqref{e:trace-gap} proves passage.

Now take a ball of radius $R\le c\rho^K$ in any
such disk and
\begin{equation}\label{e:local-range}
                C_1'D_*\le S\le c_1Y .
\end{equation}
If at one point $d$ passes by $S$, there is a real
analytic function $F$ in the approximant's local
coordinates with
\begin{equation}\label{e:local-transfer}
 \begin{gathered}
 \sup_{100R}\log^+|F|\le S,\qquad \sup_{\rm real}|F|\ge e^{-CS},\\
 |F|\ge e^{-T},\quad S\le T\le cY
         \quad\Longrightarrow\quad
                 \text{every record of $d$ passes by $C'T$}.
 \end{gathered}
\end{equation}
Indeed if the approximant's initial mark $b_0$ for
this ball passes, take $b=b_0$. Otherwise choose
its first passing mark $b$ at depth at least $D_*$
at the given point. This depth is at most $CS$ by
the preceding comparison. In either case $r_b\le r_{b_0}$
and the rate of $\mu=L_ZR_B$ throughout the disk is
$a^2r_b$ in the approximant's units. Use
$F=c_\mu/Z(t_{b_0})$.
Equations \eqref{e:analytic-local} and \eqref{e:slow-term}
give the two bounds. At a point with $|F|\ge e^{-T}$
use the first mark $b'$ beyond $MT$ for large fixed
$M$. If it has not passed then $r_{b'}>\lambda\ge r_b$,
so the unrestricted version of \eqref{e:slow-term}
applies at $b'$. Thus
\[
 \tfrac12\log(Z(0)/Z(t_{b'}))\le a^2r_b t_{b'}+T/2+CD_*.
\]
Monotonicity of $H_*$ bounds
$a^2r_{b'}t_{b'}(1-O(e^{-c d_{b'}}))$ by this right
side plus $O(1)$. The left side is comparable to
$MT$, so the gap gives passage. Transfer back to
$d$ by the previous comparison. In particular every
subball of radius $R/20$ contains a point passing by
$C''S$, using \eqref{e:analytic-measure} with a fixed
large multiplier.

\subsection{Free coframes for Gevrey data}

Proposition~\ref{p:gevrey-angle} holds for data of
\emph{any finite Gevrey order}. In particular the
logarithmic gauge estimates following it hold for
the positions with infinitely many exits but no
ordinary tail, and their complement has the same
winning property.

To prove this, approximate by analytic vacuum data
$a_Y$ satisfying \eqref{e:strip-bound} with
$\rho\ge Y^{-C}$ for all large dyadic $Y$, with
a common Gevrey bound. Indeed Fourier truncation
at $Y^b$ for $b$ above the given order gives error
$o(e^{-Y})$ in every fixed norm and a bounded
extension to width $Y^{-b}$. Apply the analytic
correction of Section~\ref{s:strips} for the vacuum
constraints alone, using the right inverse of
Section~\ref{s:lift} in the common neighbourhood. Its
translation conjugates are analytic, so the same
bounds hold after reducing the width by a constant
factor. The translated pairs stay in the chart by
the bound on one more derivative.

Take the four weights giving a coframe at a fixed
sufficiently deep mark of the given datum. For $a_Y$
use its first calibrated mark beyond $D_*=O(\log Y)$
and $Q=Y^{b'}$ with $b'$ sufficiently large. At each
prescribed centre take the four corresponding
coefficients and their frequency products in
the finite expansion at scale $Q$ as in
\eqref{e:analytic-centres}. The same estimate holds
for these weights. Indeed their heights at the
calibrated mark are polynomial in $\log Y$ by
\eqref{e:mark-size}, so they all occur. On the
$Q^{-200000}$ ball the logarithmic costs for the
coefficients are polynomial in $\log Y$ by the
product count of Lemma~\ref{l:complex} and the label
radius just proved. The velocity fields themselves
use only fixed jets. Thus the same separation and
line interpolation apply, with these extra costs
absorbed by $e^{-Q^4}$ in the comparison and by
$(C Q^{200000-M})^{Q^3}$ in the Taylor remainder.

At each nearby prescribed label comparison with
its own centre therefore gives the exact values
for $a_Y$ to $O(e^{-Q^3})$. By \eqref{e:fixed-angle}
and \eqref{e:coefficient-continuity} the resulting
holomorphic fields approximate the desired values on
$\Lambda$ to $O(e^{-cY})$ within radius $Y^{-B}$
for some fixed $B$. The shift of labels costs at
most $\exp(P(\log Y))$ times their distance.
Compare these fields at equal or consecutive dyadic
levels on balls of radius $Y^{-B-2}$. Interpolating
on transverse lines as in \eqref{e:analytic-centres}
at $\lceil\sqrt Y\rceil$ prescribed points costs
$e^{O(\sqrt Y\log Y)}$ and leaves remainder at most
$\exp(P(\log Y))(C Y^{-2})^{\sqrt Y}$. Thus the
differences are $O(e^{-\sqrt Y})$ on the complex
balls. The same summation with cutoffs gives finite
Gevrey order. Agreement of values on the product
of a perfect set and a disk gives agreement of all
jets. The rest of the proof of
Proposition~\ref{p:gevrey-angle} applies unchanged.

\subsection{The radius in parameters of the data}

We will also need a radius when the observation
is fixed by its angle and the Cauchy data vary.

\begin{lemma}\label{l:parameter-radius}
Suppose the analytic data in \eqref{e:strip-bound}
vary holomorphically on a parameter disk with
the same strip bound, with the real inputs in
the given vacuum neighbourhood. At a fixed
prescribed angle and transverse coordinates, the
position and the lifted pair, and the jets through
order $m$ of the exact squares of any fixed finite
list in the three orbits of
\eqref{e:infinite-volume}, are holomorphic in the
parameter near its real centre. In the original
labels a radius $c\rho^K$ suffices, with norms
at most $\exp P(m+1+\log(1/\rho))$. Here $P$ is
a polynomial, $K$ is fixed by the neighbourhood,
and the parameter disk has been scaled to unit
size.
\end{lemma}

\begin{proof}
Follow the centre to a mark of depth comparable
to $D_*$ in \eqref{e:initial-radius}. Through
this finite comparison a parameter radius
$e^{-C D_*}$ suffices together with a spatial
radius of this size. We give the estimate since
the parameter derivative can enter the principal
part. Use the real solution at each base parameter
and hold its charts fixed. Write $w=W_\theta-W$
for a variation and $I+Q=P_\theta P^{-1}$ for
the relative optical matrix. In the optical
derivatives $D$ of the base solution the principal
terms for $w$ are
\[
       \cA_W(D)w+\cA_W(QD)(W+w)
\]
by \eqref{e:sym}. The other terms are quadratic
in the fields, including
$Q'=-\cG(k_\theta)(I+Q)+(I+Q)\cG(k)$.
The coordinate velocity terms cancel from the
relative matrix equation.

Use mixed derivatives of total order $j$ at
the base parameter, with $D$ fixed and each
parameter derivative weighted by
$e^{-C_0\mathcal L}$, where $\mathcal L$ is the
accumulated length in \eqref{e:absolute-length}.
The low mixed orders are bounded with this weight
for $C_0$ large by the finite variation argument
there. Indeed induct on parameter order, reserving
one spatial derivative per variation. At top order
the undifferentiated $Q$ vanishes. Thus apart
from the symmetric part a differentiated product
involving $QD$ uses two positive orders of sum
$j+1$. With the shorter order $i$ its multiplicity
is bounded by $C\binom ji$, counting also the case
with the principal derivative on this shorter
factor. The other products and the commutators
use the bounds of \eqref{e:radius-propagation}.
Consequently the same factorial induction works
with log radius decreasing at a constant rate,
paying also a constant at changes of chart.
In fact for $i\le(j+1)/2$ use orders $i+h$,
$0\le h\le2$, for the supremum and $j+1-i$ for
the other factor. Against the bound there the
factorial ratio including the binomial costs
$O(j(1+i)^{h})$, the short weight gives
$O((1+i)^{-5})$ and the radius powers cost at
most one. This adds just $O(j)$ to the rate.
The low reserve absorbs the bounded orders not
covered by this induction. Since
$\mathcal L\le C D_*$, removing the weight
gives the asserted radii. The estimates hold
on a real parameter interval of length $e^{-C D_*}$
by the low order comparison, with the same interior
margins. The radial equations and label changes
preserve such radii by \eqref{e:initial-radius}
and its proof.

At the mark one needs the large spatial polydisk
of \eqref{e:large-disk}. Use the radial chart of
each varied solution centred at a nearby original
label, in a frame chosen by simple eigenvalues.
For real parameters and nearby centres the quiet
interval and the enlarged disk estimate persist
after reducing their exponents by a fixed factor.
Indeed the fixed low orders agree exponentially
well by the finite comparison, and the radius
argument of \eqref{e:initial-radius} applies on
the same interval. On the small spatial disk
the recentered fields depend analytically on
these parameters and centres by the preceding
estimate and the radial equations.
To keep this dependence on a large disk use
Chebyshev expansion on a real interval of length
$e^{-C D_*}$, in any unit direction of the
parameters and centre. For order $j$ the
coefficients are bounded by $C e^{C D_*}2^{-j}$
on the small disk by contour displacement,
shrinking the interval first. On the large
spatial disk they are bounded by the real
supremum times two. The three circles inequality
on spatial lines thus gives geometric decay on
the disk of radius $e^{\gamma D_*/2}$ with a
fixed rate, writing $e^{\gamma D_*}$ for the
available large radius. This gives holomorphy
there with parameter radius $e^{-C'D_*}$.
For joint bounds use polarization of the Taylor
coefficients, costing at most $j^j/j!$ before
complexification.

Now solve the centre equations as for
\eqref{e:analytic-local}, with the same ratio
at the mark. The position stays within this
comparison by \eqref{e:fixed-angle}, and the
inverse linear cost is $e^{O(D_*)}$, so another
fixed power of the radius suffices. The relative
weights for the finite list have size polynomial
in $1+D_*$ by \eqref{e:mark-size}. Use the
product bound of Lemma~\ref{l:complex} on the
scattering jets \eqref{e:scattering-jets},
including the $m$ differentiations in labels.
The central velocity in scattering units is
fixed and only polynomially many factors and
derivatives in $m+D_*$ occur in each term.
This gives the stated bound, also after restoring
the units and origin of time.
\end{proof}
\section{An integral condition on analyticity widths}\label{s:width}

For a fixed vacuum datum $d$ write $\rho(Y)$ for the
supremal width in \eqref{e:strip-bound} among analytic
vacuum approximants in the same neighbourhood. Take
zero for an empty set. This decreasing function
measures the spatial distance available for a single
application of \eqref{e:local-transfer}.

\begin{theorem}\label{t:width}
Suppose that for fixed $C_0$ and the exponent of
Section~\ref{s:radius},
\begin{equation}\label{e:width}
           W(Y)=\int_1^Y \rho(t)^K\,\frac{\dd t}t\longrightarrow\infty .
\end{equation}
On every prescribed disk, off a set of dimension at
most one, eventually for all $Y$,
\begin{equation}\label{e:width-count}
                      d_{\lfloor cW(Y)\rfloor}\le Y^{3/4}.
\end{equation}
The set satisfying this conclusion is hyperplane
absolute winning. For smooth data the infinite ordinary
tail conclusions of Theorem~\ref{t:returns} follow. At sufficiently high
fixed finite order, given $\epsilon>0$, the corresponding
angle and position exceptions have dimensions at most
$\epsilon$ and $1+\epsilon$, respectively.

If only a sequence of approximations with
$\rho_Y^K\log Y\to\infty$ is specified, on a subsequence
one also has these conclusions for the count
$\lfloor c\rho_Y^K\log Y\rfloor$ at those scales.
In particular if $\rho(Y)\ge c_0(\log Y)^{-a}$,
$0<a<1/K$, we have $d_n\le\exp(C n^{1/(1-aK)})$
eventually in the same sense.
\end{theorem}

\begin{proof}
Take $Y_l=B^l$, $r_l=c_2\rho(Y_l)^K$ and
$S_l=Y_l^{1/30}$. Use half the available width.
Choose $B\ge16$ large enough that $B^{1/30}$ pays
the depth factor of a local transfer and a change
of boxes. Keep only $r_l\ge l^{-2}$. Their sum up to
$m$ is comparable to $W(Y_m)$ up to a bounded error.
Let $m_b$ be the first index with retained sum at
least $2^b$. In $m_b<l\le m_{b+1}$ use the single
threshold for $n_b=\lfloor c_3 2^b\rfloor$, with
$c_3$ small. Then $l\ge C_3(n_b+1)$ for any needed
fixed $C_3$ and $D_*=O(\log l)$, so
\eqref{e:local-range} holds.

Starting in the last box of \eqref{e:trace-gap},
return to any chosen point in the first along a
polygonal path of at most $C(n_b+1)$ segments with
uniform interior margins and bounded lengths.
At each retained $l$ centre a ball of radius $r_l$
at the current passing point. If the next vertex is
farther than $r_l/3$, move $r_l/4$ towards it and
choose a new passing point in the $r_l/20$ ball
there by \eqref{e:local-transfer}. Distance decreases
by at least $r_l/5$. When closer, turn or change
boxes in an inner overlap. Subdivide segments shorter
than a tenth of the available margin, so all moves
stay inside. Total needed radius is at most
$C(n_b+1)$, less than $2^b-O(1)$. Thus at some retained
$l$ a point passing by $S_l$ lies within $r_l/3$ of
the desired endpoint, even if the radii drop abruptly.

At each retained scale cover by a net of mesh
$r_l/20$. Keep the radius $r_l$ balls whose concentric
half ball contains a point passing by $S_l$. The
concentric eighth balls cover the inner piece over
the block, choosing the net point nearest the desired
endpoint. There are $O(l^4)$ balls at each scale.
By \eqref{e:local-transfer}, writing $Y=Y_l$, on
each there is a function in analytic coordinates with
\begin{equation}\label{e:width-small}
 \begin{gathered}
 \sup_{100r_l}\log^+|F|\le Y^{1/20},\qquad
 \sup_{\rm real}|F|\ge e^{-Y^{1/20}},\\
 d_{n_b}>Y^{3/4}\quad\Longrightarrow\quad
                              |F|\le e^{-c Y^{3/4}} .
 \end{gathered}
\end{equation}
For the subsequence assertion take $Y_{i+1}\ge16Y_i$
and use the proof of Theorem~\ref{t:radius} at the
indicated count, since $B_n\le Y^{1/20}$ after reducing
$c$. There the balls have inverse radii at most a power
of $\log Y$.

We give the covering and game arguments for either
family. By \eqref{e:analytic-measure} the relative
area below the small threshold, even with $c$ halved,
is at most $C e^{-c' Y^{7/10}}$. On a slightly larger
real ball replace $F$ by a real Taylor polynomial of
degree $O(Y)$ with error at most $e^{-Y}$. Choose
regular levels $\pm b$ with $b$ between twice and
three times the small threshold. Use squares of side
$r=e^{-\sqrt Y}$. Interior squares are bounded in
number by area divided by $r^2$. Boundary squares
meeting a grid edge cost $O((1+\deg P)/r)$ by
univariate restriction after a generic grid shift.
Every remaining boundary square contains a compact
component and hence a critical point of a generic
linear projection. Removing repeated factors and
using the planar B\'ezout bound gives $O((\deg P)^2)$
such points. A constant polynomial has empty small
set. Returning to real label coordinates, the total
cost is $C Y^C/r$ balls of radius $Cr$. This is
summable in any dimension above one.

For the hyperplane absolute game with parameter
$0<\beta<1/3$ start when the playing radius first
falls below $e^{-Y^{1/4}}$, using any retained ball
whose concentric quarter contains the playing ball.
Skip the scale if there is none. Write $\zeta$ for
the analytic coordinates, $z$ for the current centre
in those coordinates, $s$ for the playing radius
and $k=\lceil Y^{1/10}\rceil$. While
$e^{-2Y^{1/4}}\le s\le e^{-Y^{1/4}}$ put
\[
             M_A=\max_{|\alpha|\le k}
                     (As)^{|\alpha|}|\partial^\alpha F(z)|.
\]
For a large fixed $A$, this is at least $e^{-Y^{2/5}}$.
Indeed evaluating Taylor's formula at the known large
value within $6r_l$ gives the lower bound
$e^{-2Y^{1/20}}(s/(6r_l))^k$, since the tail past $k$
is $O(e^{-c k})$. At distance $2s$ the scaled derivatives
through $k+1$ are bounded by $CM_A$. The Taylor part
costs the exponential series in $2/A$ and the remaining
scaled tail at most
$\exp(Y^{1/20}+Ck\log Y)(As)^{k+1}=o(M_A)$
by the stronger lower bound. The maximizing derivative
of order $i$ varies in scaled units by at most $CM_A/A$.
If $i=0$ the whole ball is good. Otherwise delete
one differentiation to form
$G=s^{i-1}(\partial^\alpha F)\circ\zeta$, $|\alpha|=i-1$.
Then in real labels
\[
 |\nabla G|\ge c A^{-i}M_A/s,\qquad
 |\nabla^2G|\le C A^{-i}M_A/s^2
\]
by the real coordinate bounds and $s/r_l=o(1)$.
At the first radius below $\eta s$ delete the allowed
strip about the zero line of the linear Taylor polynomial
there. The linear gain is $c\beta^2\eta A^{-i}M_A$
and the remainder at most $C\eta^2 A^{-i}M_A$.
Choose $\eta$ small. Upon reaching relative radius
$b'\in[\beta\theta,\theta]$ for fixed sufficiently
small $\theta$, the scaled derivative of order $i-1$
is at least $c_\beta A^{-1}(b')^{i-1}M_A$ and those
of order at least $i$ are at most $C(b')^i M_A$.
Thus the maximizing order drops strictly. The total
log radius loss is at most $C_\beta k$, within the
available interval. The final ball has
$|F|\ge e^{-Y^{2/5}}/2$. Disjoint intervals of playing
radii suffice for the successive scales. If the limit
point lies in an eighth ball, the play at that scale
was performed.

For $Y_{m_{b+1}}\le Y<Y_{m_{b+2}}$ use the block just
completed. Since $W(Y)\le C2^b$, the result follows
after decreasing $c$. Intersect with the disk strategies
of Section~\ref{s:deep}, using just one $\epsilon$ in
its proof at finite regularity. The explicit full
sequence bound follows by integration.
\end{proof}

\subsection{Examples in constraint coordinates}

Let the seed be analytic and use the kernel chart
$\Phi$ of Section~\ref{s:lift} without prescribing
the trace, with the flat Sobolev pairing. Write
$\Lambda_0=1+|k|_\infty$ as a Fourier multiplier on
the torus of periods $2\pi$. If the kernel coordinate
$w$ is small in $X_q$ and
\begin{equation}\label{e:width-weight}
 \left\|\exp\left(\frac{b\Lambda_0}
 {(\log(3+\Lambda_0)\log\log(10+\Lambda_0))^{1/K}}\right)
                       w\right\|_{X_q}<\infty,\qquad b>0 ,
\end{equation}
then \eqref{e:width} holds. Indeed extend the chart to
arbitrary inputs by projection $\Pi=I-\mathcal R_*P_*$.
Conjugating first by real translations gives holomorphic
operator families near zero in translation parameter.
Only analytic coefficients are translated in the
differential and adjoint, and the elliptic inverse
uses a Neumann series. The implicit equation thus
gives the translated chart uniformly at $j,q$.
For an input with small translated $X_j$ norm this
gives the complex translation of its output by uniqueness
on real translations. Truncate $w$ at frequency
$CY(\log Y\log\log Y)^{1/K}$. The $X_j$ error in the
image is at most $e^{-Y}$ for large $C$ and imaginary
translations of the truncated input converge to $w$
in $X_j$ up to width $c/(\log Y\log\log Y)^{1/K}$
for small $c$, by dominated convergence. Thus
$W(Y)\ge c\log\log\log Y-C$. Removing the iterated
logarithm in \eqref{e:width-weight} gives
$W(Y)\ge c\log\log Y-C$.

There is also an orthogonal splitting of the kernel
$\mathcal H_q=\bigoplus_{i\ge1}V_i$ into closed
infinite-dimensional subspaces such that the disk
conclusions of Theorem~\ref{t:width} on infinite exits
hold for every $w=w_0+v$ in the same ball whenever
$v$ omits any one component and
$\|e^{b\Lambda_0/(\log(2+\Lambda_0))^a}w_0\|_{X_q}<\infty$
for some $b>0$, $0<a<1/K$. This includes $w_0=0$.
Unlike the category argument of Theorem~\ref{t:subspaces},
the following construction specifies frequency intervals.

Let $Q=\Pi(\Pi+\Pi^\dagger-I)^{-1}$ be the orthogonal
projection in $X_q$. The formula follows in the range
and its orthogonal complement by writing the first row
of $\Pi$ as $(I,J)$. Its translated family is analytic
as well, taking the adjoint at the conjugate parameter.
Hence $|Q_{kl}|\le Ce^{-c|k-l|_\infty}$ in the normalized
Fourier basis. Define
\[
 T=Q\Lambda_0 Q+(I-Q)\Lambda_0(I-Q)
    =\Lambda_0+[Q,\Lambda_0](2Q-I)=\Lambda_0+B .
\]
Here $B$ has the same exponential off-diagonal bound.
Thus $T\ge1$ is self-adjoint on $X_{q+1}$, has compact
resolvent and commutes with $Q$ and the real structure.
For $0\le s\le s_0$ small one has
$\|e^{sT}w\|_{X_q}\asymp\|e^{s\Lambda_0}w\|_{X_q}$.
Indeed $e^{s\Lambda_0} B e^{-s\Lambda_0}$ is uniformly
bounded by row and column sums. Solve $U'$ equal to
minus this operator times $U$ from identity. Both
$U$ and its inverse are bounded and
$e^{-s\Lambda_0}U=e^{-sT}$ by the evolution equation.
In particular
\[
 \|e^{s\Lambda_0}\one_{T\le L}\|\le Ce^{sL},\qquad
 \|\one_{\Lambda_0\le H/2}\one_{T\ge H}\|\le Ce^{-s_0H/2}
\]
by duality for the latter. The $T$ tail above $H$
therefore costs $CH^{j-q}$ in $X_j$.

The kernel has at least $(8-o(1))(2L+1)^3$ eigenvectors
below $L+C$. In the twelve components through Fourier
radius $L$ impose vanishing of the four constraint
variations through $L+\lceil\sqrt L\rceil$. By the
analytic coefficient tails, $\Pi-I$ on this space
has norm at most $Ce^{-c\sqrt L}$ from $X_q$ to
$X_{q+1}$. Projection preserves dimension and gives
Rayleigh quotient at most $L+C$. Now choose
$0<a_*<1/K$, $Y_m=\exp(L_m^{1/a_*})$, $H_m=e^{2Y_m}$
and $L_{m+1}>2H_m$. Assign each entire $T$ interval
$(L_m,H_m]$ to one $V_i$, visiting each infinitely
often, and distribute remaining eigenspaces arbitrarily.
If $v$ omits $V_i$, along that subsequence use
\[
 w^{(m)}=\one_{T\le L_m}v+
       \Pi\one_{\Lambda_0\le\lceil C_bY_m(\log Y_m)^a\rceil}w_0 .
\]
These converge in $X_q$ with $X_j$ error $O(e^{-2Y_m})$.
At width $c_b(\log Y_m)^{-\max(a,a_*)}$ the translated
first term is bounded in $X_q$ and converges in $X_j$
by the spectral estimates. The second converges under
these imaginary translations by the exponential weight
and translated projection. Thus the chart gives the
subsequence hypothesis. Each $V_i$ allows arbitrarily
small perturbations in no higher order, by the compact
inclusion argument following \eqref{e:all-directions}.
\section{Uniform bounds for the order of vanishing}\label{s:orders}

The scale of the smallest ball in which a prescribed
wait can be found carries further information. On
the first disk of \eqref{e:trace-gap} set
\[
 E_n=E_\lambda=\sup_{t\ge0}
    \left(\tfrac12\log\frac{Z(0)}{Z(t)}-a^2\lambda t\right).
\]
We use a tangent of the monotone clock to compare this
quantity up to additive errors.

\begin{lemma}\label{l:tangent}
The first depth passing \eqref{e:trace-gap} is comparable
to $1+E_n$, including infinity. For two data and transverse
coordinates differing by at most $e^{-Y}$ at the same
angle, there are uniform $\epsilon,c>0$ such that
\begin{equation}\label{e:capped}
             |\min(E_n,\epsilon Y)-\min(E_n',\epsilon Y)|
                   \le C e^{-cY}.
\end{equation}
In particular the functions $e^{-E_n}$ are uniformly
H\"older continuous in the data and transverse position.
For analytic data as in \eqref{e:strip-bound} on each
local disk of radius $c\rho^K$, take
$F_A=c_{L_Z R_A}/Z(t_{b_0})$ for the accessible pairs
in the finite list $c\lambda\le r_A\le C\lambda$,
$r_A=h(A(u,1)^t)$. For $E_n\ge CD_*$,
\begin{equation}\label{e:tangent}
 \left|\log\max_{r_A>\lambda>r_B}
       F_A^{\theta_{AB}}F_B^{1-\theta_{AB}}+2E_n\right|
                  \le C D_*,\qquad
   \theta_{AB}=\frac{\lambda-r_B}{r_A-r_B},
\end{equation}
with $C$ independent of $n$. At infinity the maximum is zero.
\end{lemma}

\begin{proof}
Replace the log term by the integral of $H_*$, losing a
bounded amount. Until the last nonpassing mark the
integrand after subtraction is at least a fixed fraction
of $H_*$ and from the first passing mark it is negative,
by \eqref{e:height-variance} and the gap. The tangent
$H_*(t_*)=a^2\lambda$ lies between these two comparable
depths. This proves the comparison, including the
divergent case.

At the first passing mark $b$ the clock is below
$(1-\delta/2)a^2\lambda$. Hence the true supremum is
attained by $t_b+C/(a^2\lambda)$, since the bounded
error cannot offset the subsequent decrease of the
integral. Depth up to this time is at most $C'd_b$ by
\eqref{e:mark-size} and the unit bound. Stop both
solutions at the same time when the first reaches depth
$\eta Y$, for small fixed $\eta$. The second has comparable
depth and their true expressions differ by $Ce^{-cY}$
throughout this interval, by the finite comparison of
Section~\ref{s:radius} and \eqref{e:fixed-angle}. Indeed
the cost is $e^{C\eta Y}$, the change in $a$ is exponentially
small and time is polynomial in $Y$. If either restricted
supremum misses its full value, the first passing depth
there exceeds $c_0\eta Y$ or is infinite. A nonpassing
mark of depth comparable to $\eta Y$ then occurs before
the stop, by bounded successive depth ratios. The
restricted supremum already exceeds $\epsilon Y$ there
for small $\epsilon$ and large $Y$. This proves
\eqref{e:capped} uniformly in $n$.

At the mark $b$ preceding the tangent the retained list
relative to its spectrum has uniformly bounded length.
Use the entry normalization and time origin of
\eqref{e:positive-sums} for both $c_\mu$ and $Z$. By
\eqref{e:intermediate} and the inverse comparison of
\eqref{e:first-velocity},
\[
 \frac{c_{L_Z R_A} e^{-2h_A t_*}}{Z(t_*)}
   =\frac{D_A^2 e^{-2h_A t_*}}{Z(t_*)}+O(e^{-c d(t_*)}).
\]
Indeed the latter inverse comparison holds for all
the needed fixed jets before extracting the velocity.
The fixed relative terms, unit changes and transport
to $t_*$ cost $e^{C d_b}$, absorbed by taking the
original spatial truncation high. At the tangent
the weighted mean is $a^2\lambda$ and the omitted
mass is exponentially small. The gap gives two
terms of uniformly positive mass on opposite sides.
The error is uniformly small relative to $\lambda$
since $1/\lambda\le C d_b^C$ by \eqref{e:mark-size}
and $h(Bz)\asymp a^2\lambda$ at the preceding mark.
Take geometric means
with the stated weights. Their time factor is
$e^{-2a^2\lambda t_*}$, giving \eqref{e:tangent}
by the initial normalization. For infinite $E_n$
use \eqref{e:slowest}.
\end{proof}

\subsection{The logarithmic delay at one position}

Suppose the data are smooth and $E_n(o)=\infty$.
Then $o$ is permanent. For the finite list in
\eqref{e:tangent} let $m_A$ be the order of the
signed determinant at $A$, read from the terminal
jet at $o$ by \eqref{e:row-reflection} and restricted
as a Taylor series to this disk. Use $+\infty$ for
a zero series. Write
\begin{equation}\label{e:delay-order}
 \gamma_n(o)=\min_{r_A>\lambda>r_B}
              \{\theta_{AB}m_A+(1-\theta_{AB})m_B\},
 \qquad h(T)=\inf_{|x-o|\le e^{-T}} E_n(x).
\end{equation}
If the minimum is finite, $h(T)=\gamma_n(o)T+O(1)$.
On closed sets of directions avoiding finitely many
rays we have, for $T=\log(1/|x-o|)$,
\begin{equation}\label{e:delay-slope}
 E_n(x)=\gamma_n(o)T+O(1),\qquad
 t_{\max}(x)=\frac{m_B-m_A}{a(o)^2(r_A-r_B)}T+O(1).
\end{equation}
Here $t_{\max}$ is any time realizing the supremum
in $E_n(x)$ and \emph{any} minimizing pair gives the
same slope. For infinite minimum $h(T)/T\to\infty$.

To see this, denote by $D_A[x]$ a signed determinant
read at the mark preceding the tangent for $x$,
translated to the initial time, or on the terminal
jet in case of nonpassage. The proof of
\eqref{e:tangent} gives
\begin{equation}\label{e:real-tangent}
 e^{-E_n(x)}\asymp
        \max_{r_A>\lambda>r_B}
        |D_A[x]|^{\theta_{AB}} |D_B[x]|^{1-\theta_{AB}} .
\end{equation}
Indeed the finite readings suffice in that proof
by \eqref{e:intermediate}. In the infinite case every
slower determinant vanishes by the terminal argument
of Theorem~\ref{t:finite-list}.

These readings for $|x-o|\le e^{-T}$ can use any
sufficiently high fixed order. They have, up to signs,
the stated Taylor expansions to any prescribed order
$J$ with remainder $O_J(e^{-(J+1)T})$. First
$E_n(x)\ge cT$ by \eqref{e:capped}. Read on the
permanent segment of $o$ at depth comparable to
$\epsilon_J T$, taking $\epsilon_J$ small. Taylor
expand through $J+1$ with $C^{J+2}$ cost at most
$e^{C_J\epsilon_J T}$ and use Proposition~\ref{p:deep}
with precision $e^{-(J+2)T}$. Up to the required mark
of $x$ all spectra stay on a finite list depending
on $n$ by the height gap. Propagate just these targets
by summing the same comparisons over doubling bands,
taking the terminal limit if necessary. The jets of
the disk graph exist to every order by the higher
order lift with the two transverse coordinates fixed.

Now take $J$ arbitrarily large in \eqref{e:real-tangent}.
The upper estimates for the determinants hold throughout
the ball, and the matching lower estimates away from
zeros of the nonzero leading forms give the assertion
on $E_n$ and $h$. For any minimizing pair the two terms
$D_A[x]^2 e^{-2a(x)^2 r_A t_*}$ and
$D_B[x]^2 e^{-2a(x)^2 r_B t_*}$ are each comparable
to $Z(t_*)$. Indeed each is bounded above by a constant
times this value and their weighted geometric mean
has the matching lower bound. Dividing gives the
time formula for $t_*$, with positive slope since
$E_n(x)\ge cT$. Moving in either direction from $t_*$
the corresponding term, after multiplying by
$e^{2a(x)^2\lambda t}$, grows at a fixed exponential
rate. Use the same terms of $Z_*$, comparable at
$t_*$ by \eqref{e:intermediate}. Thus any maximizing
time differs by $O(1)$, proving \eqref{e:delay-slope}.

\subsection{Propagation of the order along a return}

Put $G(Y)=1+\log(1/\rho(Y))$ and assume $G(Y)=o(Y)$.
To control all subsequent Taylor scales use
\begin{equation}\label{e:order-width}
 \Phi(Y)=\inf_{s\ge Y}\log\frac{s}{G(s)},\qquad
 W_\Phi(Y)=\int_2^Y\rho(t)^K\,\dd\Phi(t).
\end{equation}
Then $\Phi$ increases to infinity and is $1$-Lipschitz
in $\log Y$, since $G$ is nondecreasing. The data are
smooth. At Fourier radius $m$, taking $Y=N\log m$
bounds the coefficient by $C e^{-c\sqrt m}+m^{-N}$
for each fixed $N$ and sufficiently large $m$.

\begin{theorem}\label{t:orders}
Suppose $W_\Phi(Y)\to\infty$. Given any $0<\sigma<1/100$
take $M_n=\inf\{Y\ge2:W_\Phi(Y)\ge C(n+1)\}$ with $C$
sufficiently large. Uniformly on inner disks,
\begin{equation}\label{e:orders}
 \begin{gathered}
 \inf_{|x-o|\le e^{-T}} E_n(x)
       \le C' e^{\sigma\Phi(M_n)} T\qquad(T\ge M_n^{1/2}),\\
 \left|\left\{x:\sup_{n\ge1} d_n(x)/M_n>t\right\}\right|
                          \le C'e^{-ct}\qquad(t\ge1).
 \end{gathered}
\end{equation}
In particular the orders in \eqref{e:delay-order}
are finite at every nonpassing position.
\end{theorem}

If $G(Y)\le CY^\alpha$, $0<\alpha<1$, one may simply
use $W$ of \eqref{e:width} in defining $M_n$.
Indeed $\Phi(Y)\ge(1-\alpha)\log Y-O(1)$ and integration
against the decreasing weight gives $W_\Phi\ge cW-C$.
Even for $G(Y)\le CY/(\log Y)^a$ with any $a>0$ one
can use $\int_2^Y \rho(t)^K\,\dd\log\log t$ by the
same argument.

\begin{proof}
Take the first $Y_l$ with $\Phi(Y_l)=b l$,
$b$ fixed large, so $Y_{l+1}\ge e^b Y_l$. Use
$S_l=e^{\sigma b l}$ and $r_l=c_2\rho(Y_l)^K$
in the proof of Theorem~\ref{t:width}, retaining
$r_l\ge l^{-2}$. Their sum up to $m$ is comparable
to $W_\Phi(Y_m)$ up to a bounded error by monotonicity.
We still have $D_*=O(\log l)$ at retained scales and
$S_{l+1}/S_l$ pays for each transfer. Use a block of
total radius between $C_1(n+1)$ and $2C_1(n+1)$
ending by $M_n$. At some retained $l$ a passing
point is within $r_l/3$ of $o$. Write
\[
       S=S_l,\qquad T_0=Y_l^{1/2}\le M_n^{1/2}.
\]
Use \eqref{e:analytic-measure} and \eqref{e:local-transfer}
with multiplier $C T_0$, making the exceptional area
smaller than the area of the radius $e^{-T_0}$ ball.
As $S T_0=o(Y_l)$, this gives $h(T_0)\le C_2 S T_0$.

The integer in \eqref{e:analytic-interpolation} allows
this linear bound to persist without summing the losses
in radius. Choose $\Gamma\in[2C_2 S,4C_2 S]$ at distance
at least $c/S$ from all numbers
\[
   \tfrac12(\theta_{AB}i+(1-\theta_{AB})j),
      \qquad r_A>\lambda>r_B,\qquad i,j\in\NN_0 .
\]
Here the two subscripts range over the finite list in
\eqref{e:tangent}. There are only $O(S^2)$ such values
near the interval since each weight is bounded below.
The list is independent of the approximant at fixed angle.

Suppose $h(T)\le \Gamma T$, $T\ge T_0$. If $h(T)\le c_0 T$
for small fixed $c_0$, \eqref{e:capped} with only
a transverse displacement gives $h(2T)\le 2\Gamma T$.
Otherwise take an approximant at $Y=C_3 S T$, with
$C_3$ large to keep the cap above $10\Gamma T$. We have
\[
       G(Y)\le C\log(l+1)+Y e^{-b l}.
\]
Indeed use the retained width if $Y\le Y_l$ and
$\Phi(Y)\ge b l$ otherwise. The approximant therefore
has $D_*\ll T S^{-6}$ while $E_n'\ge c_0 T-O(1)$
throughout the ball. Its initial deep mark has not
passed. Thus \eqref{e:analytic-local} applies in
its first case to all candidates of \eqref{e:tangent}.
On the complex disk of radius $R$ about $o$,
\[
 \log^+|F_A|+\log(1/R)\le H=C_4 D_*\le T S^{-6}.
\]
The initial retained index can always be taken large.

At a point $z$ with $E_n(z)\le h(T)+1$ select a maximizing
pair for the approximant. Write $\theta_i$ for its
weights, $L_i=\log^+(1/|F_i(z)|)$, $i=1,2$.
Then $\sum\theta_i L_i\le2h(T)+CH$.
In aligned coordinates $|z-o|\le2r$, $r=e^{-T}$.
Apply \eqref{e:analytic-interpolation} on the balls
of radii $2r$ and $r^2/4$. On three quarters of
the smaller ball each function satisfies
\[
 |F_i|\ge \tfrac12 e^{-L_i}(cr)^{m_i},\qquad
 m_i=\left\lfloor\frac{L_i+H+\log4}{T-\log(8/R)}\right\rfloor.
\]
Hence $\kappa=\frac12\sum\theta_i m_i
\le (h(T)+CH)/(T-CH)\le \Gamma+O(S^{-5})$.
By the choice of $\Gamma$, $\kappa\le \Gamma-c/S$.
On the intersection the weighted negative logarithms
are at most $2h(T)+2\kappa T+C(H+S)$. The smaller ball
lies inside the original ball of radius $e^{-2T}$.
Returning by \eqref{e:tangent} and \eqref{e:capped},
\begin{equation}\label{e:order-step}
      h(2T)\le h(T)+\kappa T+C(H+S)\le 2\Gamma T .
\end{equation}
Iteration and monotonicity give $h(T)\le2\Gamma T$ for all
$T\ge T_0$, proving the first assertion.

Finally write $M=M_n$, $\Gamma_0=C_5 e^{\sigma\Phi(M)}$
for a common upper bound on $2\Gamma$. For $s\ge M$ put
$T=s/(100 \Gamma_0)$ and take $Y=C_6 s$ so that the cap
exceeds $2s$. Then $h(T)\le s/100$ and
$D_*\le CY e^{-\Phi(M)}\ll T \Gamma_0^{-6}$.
In a radius $e^{-T}$ ball containing a point with
$E_n>s$, \eqref{e:capped} gives $E_n\ge cT$
throughout. The same analytic comparison applies.
Choose the pair at a point with $E_n\le s/10$.
At every bad point at least one factor has decreased
by a factor $e^{-cs}$ by \eqref{e:tangent}. Apply
\eqref{e:analytic-interpolation} with both real radii
$2e^{-T}$ and degree at most $Cs/T$. Since $H=o(s)$,
the bad area fraction is at most $Ce^{-cT}$.
Bounded overlap gives $|\{E_n>s\}|\le Ce^{-cs/\Gamma_0}$.
Now $d_n\le C(1+E_n)$ and $\Gamma_0\le C M_n^\sigma$,
$M_n\ge e^{c(n+1)}$. Sum over $n$ to obtain the
area assertion.
\end{proof}

\begin{corollary}\label{c:finite-length}
Under Theorem~\ref{t:orders}, on every prescribed disk
the permanent positions lie on countably many smooth
curves. On compact inner pieces the $r$-neighbourhood
of $\{b\le N\}$ has area $O_N(r)$, uniformly in the
angle for each fixed $N$. In the whole family of disks
the permanent positions have $\sigma$-finite Hausdorff
measure in dimension $1+d_A$.
\end{corollary}

\begin{proof}
On the closed set $K_N=\{b\le N\}$ we have
$E_{N+1}=\infty$. At each of its points choose a
minimizing pair of \eqref{e:delay-order} for this
threshold. The squared determinant of the slower
member vanishes throughout $K_N$ in a small cylinder.
Indeed it stays below all possible terminal rates
there by \eqref{e:trace-gap} and the finite list of
spectra of count at most $N$. Its Taylor jets on
$K_N$ have a smooth extension. The Taylor comparison
above applied to each derivative in the original labels
is precisely the Whitney estimate, uniformly on this
closed piece since the relative paths are bounded.
The higher order lift similarly gives smooth angle
coordinates near the prescribed set.

Some derivative along the disk of order $2m_B$ of
this extension is nonzero at the chosen point.
Taking one order below the first nonzero transverse
derivative covers $K_N$ by countably many smooth
graphs over the angle and one disk coordinate.
On compact patches they are Lipschitz. The parameter
sets are contained in $E_A$ times an interval,
giving the Hausdorff assertion by regularity of $E_A$.

For the area bound use a finite cover on which an
order $k$ directional derivative of the chosen function
does not vanish in two independent disk directions.
In a grid of mesh $r$ in these directions only
$O(1/r)$ cells meet zeros on their boundary, by
Rolle's theorem on each grid line. Each remaining
cell containing a zero contains a zero of the first
directional derivative, by maximizing the other
coordinate on the compact zero set in the cell.
Induction on $k$ gives $O(1/r)$ such cells too,
using nearby independent directions for the derivative
and ending at $k=1$. Use inner subboxes so all the
cells lie within the chosen charts. This proves the
uniform area bound.
\end{proof}

\subsection{Continuation of the individual weights}

The continuation along a return can hold for each
coefficient even when the data are nonanalytic. We
may take the fixed exponent $K$ in the width tests
sufficiently large for the following result.

\begin{theorem}\label{t:width-zeros}
Suppose \eqref{e:width} and \eqref{e:radius-root} hold.
Then the exact ordinary coefficients admit
\eqref{e:angular-factor} with a finite $E$ and the
multiplicity and block bounds of Corollary~\ref{c:zero-block}.
The quotients $b_n$ are nontrivial on every disk.
The union of their zero sets in a disk has dimension
at most one and its complement is hyperplane absolute
winning.

If also $W_\Phi(Y)\to\infty$, the zero sets lie on
countably many smooth curves and, with the constants
in $M_n$ enlarged if necessary,
\begin{equation}\label{e:width-divided}
 \left|\left\{\xi:\sup_{n\ge0}
       |\log b_n(\omega,\xi)|/M_{n+1}>t\right\}\right|
                   \le C e^{-ct}\qquad(t\ge1).
\end{equation}
In particular \eqref{e:width} suffices for all these
conclusions if $G(Y)\le C Y^\alpha$, $\alpha<1$.
\end{theorem}

\begin{proof}
Use analytic approximants $a_Y$ with half the available
width. They share the derivative bound of
Theorem~\ref{t:real-depth} with the original datum.
At frequency $e^s$ use their strip bound if
$Y<c_1s\log s$, and otherwise the corresponding
Fourier estimate of Section~\ref{s:radius} for the
datum plus $e^{-Y}$. Thus \eqref{e:coefficient-continuity}
applies.

For each fixed $j$ the angular jets $\partial_u^j C_n$
of the ordinary coefficients, at any prescribed
angle, have local approximations $f_Y$ satisfying
\begin{equation}\label{e:jet-approximation}
     |f_Y-\partial_u^j C_n|\le C_j e^{-cY},\qquad
     \sup_{\rm complex}|f_Y|\le C_j
        \quad\text{on balls of radius }c\rho(Y)^K .
\end{equation}
The error is on the real disks in the fixed transverse
coordinates. Take the corresponding jets of $a_Y$.
We detail why the radius exponent is uniform in
$j,n$. In \eqref{e:analytic-local}, before decreasing
the radius, the logarithmic cost for these derivatives
is at most $C_j e^{C D_*}$. Indeed for a target slower
than the first deep mark use the independent jet
circles of \eqref{e:coefficient-jets} at the recentred
input. Their costs in the height ratio are absorbed
by the root gain. The fixed changes of coordinates
and units through order $j$ cost at most $C_j e^{C_j D_*}$
in norm. Faster ordinary targets have index size
at most $C D_*^C$ by \eqref{e:mark-size} and
\eqref{e:remainders}, so the product estimate of
Lemma~\ref{l:complex} and \eqref{e:scattering-jets}
give the claimed logarithmic bound. For angular
coordinates one inverts just the first differential
and differentiates, keeping it invertible by shrinking
once using the first two jets. On the real disks
\eqref{e:coefficient-jets} gives a uniform bound.
The two constants theorem on complex lines thus gives
\eqref{e:jet-approximation} by a further factor
$e^{-C'D_*}$ in radius, since the harmonic measure
of the arc is at most a constant times that factor.

Every such jet which is nonzero somewhere propagates
its nonvanishing to every open patch of the disk.
Indeed in the proof of Theorem~\ref{t:width} start at
that point and use $|f|\ge e^{-S_l}$ as the condition
to transfer, with $f=\partial_u^j C_n$. On a ball
of radius $r_l$ use \eqref{e:analytic-measure} for
$f_{Y_l}$, reducing $r_l$ by a fixed factor first.
Every next small ball in that proof contains a point
with $|f|\ge e^{-C S_l}$ by \eqref{e:jet-approximation}.
This proves the assertion by divergence of the sum
of the retained radii. Moreover the zero set satisfies
the small value condition of \eqref{e:width-small}
on the covering balls. The covering and game arguments
therefore apply to it as well.

In the proof of Theorem~\ref{t:ordinary-zeros} this
continuation suffices for every vanishing identity.
Indeed the same coefficients agree across overlaps
by \eqref{e:coefficient-continuity} and the analytic
identities at matched labels, or by the history
comparison in \eqref{e:real-step}. The infinite
record on the disk with extra initial letters comes
from Theorem~\ref{t:width}. Hence every disk has
finite angular order, and isolation and the exterior
order argument of Corollary~\ref{c:zero-block} give
the stated bounds. Each $b_n$ at fixed angle is a
nonzero constant multiple of one of the preceding
jets, giving the zero set conclusions by countable
intersection of the winning sets.

For the uniform estimate, $b_n$ itself admits
\eqref{e:jet-approximation}, with constants independent
of $n,\omega$. Only the neighbourhood of a zero
of $P$ needs explanation. Use $u_0,m$ as in
Theorem~\ref{t:ordinary-zeros}. From the approximating
coefficient subtract its angular Taylor polynomial
of order $m-1$ at $u_0$, then divide by $P(G^n\omega)$.
The bound on the smaller complex disk follows as
in \eqref{e:angular-estimate}, subtracting also the
term of degree $m$ before interpolation. For the
real Taylor estimate between angles use the common
smooth majorant \eqref{e:coframe-growth} in the
independent jet circles, just as for
\eqref{e:gevrey-accessible} through fixed order.
If $|u-u_0|\ge e^{-\epsilon Y}$ the error including
the subtracted terms is still exponential for
$4\epsilon<c$. For smaller distances use just the
degree $m$ term divided by the same factor, with
its limiting value at equality of the angles.
The real remainder after division is $O(|u-u_0|)$.

Finally use the proof of \eqref{e:orders} with
$f=b_n$ and $h(T)=-\log\sup_{B_{\exp(-T)}}|f|$,
dividing by a fixed upper bound initially. Start on
the last disk with $b_0$, which has a uniform lower
bound somewhere by compactness. On every overlap
the quotients differ by bounded positive factors.
Hence the same block of total radius $C_1(n+1)$
gives $h(T_0)\le C_2 S T_0$. For the doubling step
choose $\Gamma$ a half integer in the same interval.
Use \eqref{e:jet-approximation} with $Y=C_3 S T$.
The single integer degree in \eqref{e:analytic-interpolation}
is at most $\Gamma-1/2$ since $G(Y)\ll T S^{-6}$.
Thus \eqref{e:order-step} holds, proving finite
order at every zero. The implicit function theorem
gives the curves. In the last area estimate take
$Y=C_6 s$ and apply the same interpolation directly
to $f_Y$ on each small ball. The error is smaller
than $e^{-2s}$, so the fraction below $e^{-s}$ is
at most $Ce^{-cs/\Gamma_0}$. Summation proves
\eqref{e:width-divided}.
\end{proof}

\subsection{A missing weight and the shape of a transition}

\begin{corollary}\label{c:missing-angle}
Under Theorem~\ref{t:width-zeros}, including the analytic
case, suppose $E\ne\varnothing$. On a dense $G_\delta$
of angles in both copies, of Hausdorff dimension zero
and packing dimension $d_A$, a hyperplane absolute
winning set of positions on each disk has a spatially
inhomogeneous translate limit in
Proposition~\ref{p:visible}. Its complement in the
disk has dimension at most one.

If a periodic orbit of $G$ meets $E$, on the disks of
that orbit \emph{every} position with infinitely many
exits has bounded runs of ordinary transitions. Each
signed count takes a positive share of the total.
For period $q$ the waits obey
\[
    \liminf_{i\to\infty}
       \frac{\min(N_+(W_i),N_-(W_i))}{B(W_i)}
            \ge \frac{2}{(A+2)q} .
\]
In this case the dense $G_\delta$ and winning sets
above can be chosen so that the proportion of
nonordinary exits has positive limsup, with the same
bound for the limsup of the displayed ratio.
\end{corollary}

\begin{proof}
For fixed small $\epsilon>0$, visibility of an ordinary
term in the sense $\pi_{A_n}(t)\ge\epsilon$ at some
time implies, for large $n$ and a fixed $J$,
\[
                   C_n\ge e^{-C d_{n+J}} .
\]
Indeed at the first mark attaining count $n+J$ or
more the height is below $h_n/2$ by
Theorem~\ref{t:oriented} for $J$ large enough. From
that time the ratio to the term of this mark only
decreases, starting exponentially small by
\eqref{e:dominance}. Before it use the termwise
comparison in the proof of \eqref{e:canonical-sums}
and $Z(t)\ge e^{-C d(t)}$. The estimate is automatic
if this count is never attained.

Choose $Y_n$ by $cW(Y_n)=n+J$ with $c$ from
\eqref{e:width-count}. Take the angles satisfying
\[
            \dist(G^n\omega,E)<e^{-Y_n}
                        \quad\text{for infinitely many }n .
\]
Each tail union is open dense since any prefix can
be joined to a point of $E$ by enough letters $a$,
choosing their parity. The inverse branches are
nonexpanding and $Y_n\ge e^{c'n}$, so covering by
$O(2^n)$ intervals per index gives dimension zero.
The packing dimension follows by Baire's theorem
since each cylinder has dimension $d_A$.

On the winning set of Theorem~\ref{t:width} one
has $d_{n+J}\le Y_n^{3/4}$ eventually. At the selected
indices \eqref{e:angular-factor} gives $C_n\le C e^{-2Y_n}$
by the uniform bound for $b_n$ in
\eqref{e:jet-approximation}. Thus infinitely many
ordinary terms never reach the indicated proportion.
All these positions have infinitely many exits. If
all their translate limits were Kasner or homogeneous
Bianchi II, the straight line criterion of
Section~\ref{s:visible} would give
$\pi_{A_n}(t_n)\to1/2$, a contradiction.

For the last assertion, on the periodic orbit one
ordinary term per period vanishes identically. Each
sufficiently late wait on the original path gives
a positive exact coefficient by \eqref{e:slow-term}
and its real version. A run of ordinary steps joins
that path within $A+3$ steps by \eqref{e:remainders},
so it can continue for less than a further period.
The bound for the signs follows from
Proposition~\ref{p:ordinary-signs}.
Now in the dense $G_\delta$ construction aim at this
periodic point, replacing $Y_n$ by $2Y_{n^2}$.
Since $G$ is Lipschitz, every period from $n$ to
$n^2$ contains an index with the preceding small
distance bound. Hence runs of ordinary exits in
that range of counts have uniformly bounded length.
There are at least $c n^2$ exits there by the bounded
count increments, and at most $C n^2$ from the start
by Theorem~\ref{t:oriented}.

At the first mark reaching count $n^2$ the depth is
at most $Y_{n^2}^{3/4}$ eventually. Replace the tail
after $n$ letters by the periodic point, keeping the
transverse coordinates. This moves the label by
$O(e^{-2Y_{n^2}})$ so \eqref{e:local-index} preserves
the dominant spectrum and both counts at that mark.
The new angle visits $E$ at least $(n^2-n)/q-1$ times
before count $n^2$. Apply \eqref{e:ordinary-signs}
there to obtain the limsup assertion.
\end{proof}

\subsection{Varying the data at a prescribed angle}

\begin{proposition}\label{p:regular-weights}
One can choose the analytic datum of
Proposition~\ref{p:strips} so that $E$ is empty.
Take any family in the neighbourhood of
Theorem~\ref{t:disk}, real analytic jointly in space
and in $k\ge1$ parameters on a connected open set,
containing this datum. Outside a set of parameters
of packing dimension at most $k-1+d_A$, $E$ is empty
and \eqref{e:divided-tail} holds for $C_n$ itself.
This applies in particular along every line through
the origin of the kernel chart in a direction given
by analytic tensors.

For each such parameter, off a set of transverse
coordinates of dimension at most $1+d_A$, all ordinary
weights are strictly positive simultaneously at every
angle of the cylinder. In particular every position
on these transverse lines has infinitely many exits.
\end{proposition}

\begin{proof}
Use the analytic approximation in
Proposition~\ref{p:strips} on an inner vertex box
meeting all angles of the cylinder. In physical
coordinates it has size $cP^2$ and the initial
fields have bounded holomorphic extensions to
radius $c'P^2$ by \eqref{e:vertex-projection}.

Consequently \eqref{e:large-disk} holds already at
the entry mark $D=L$, using the initial frame and
the density change there. Indeed the variation on a
ball of radius $e^{\gamma L}$ costs $O(e^{\gamma L}/P^2)$.
The analytic argument for subsequent marks is local
on the comparison boxes by \eqref{e:radius-propagation}.
Their initial domains lie inside this vertex region
by the interior construction of the history.
One may therefore include the entry in
Theorem~\ref{t:calibration}. For \eqref{e:first-velocity}
there, reserve the required fixed precision in
Theorem~\ref{t:disk} before the choice of $L$.
The changes between physical and scaled coordinates
cost $e^{CL}$ with fixed $C$ by Lemma~\ref{l:strip-times}.
Hence \eqref{e:matched-angle} applies from this mark
as well. Its principal term in \eqref{e:infinite-volume}
is strictly positive. Take one interior transverse
coordinate $\xi_0$ per cylinder, common to the angles.
The lower bound for $C_0$ at $\xi_0$ is uniform by
compactness. This also holds under small perturbations
in the augmented norm following \eqref{e:vertex-projection},
using the same initial calibration.

Write $s$ for the parameters. At fixed $\omega$,
$F(s,\omega)=C_0(s,\omega,\xi_0)$ is real analytic
in $s$, with locally uniform radii and bounds.
Indeed use Lemma~\ref{l:parameter-radius} on
affine lines through the real parameters, with
a common local strip bound, and polarize. In
kernel coordinates the joint analyticity of
a family along an analytic direction follows
also by conjugating by translations as in
\eqref{e:width-weight}.

On compact subfamilies $F$ is uniformly Lipschitz in
the angle by \eqref{e:coframe-growth}. Every fixed
parameter derivative is thus H\"older in the angle
of each exponent $\alpha<1$, by finite differences
of sufficiently high accuracy. At each zero a
parameter derivative is nonzero by connectedness
and the preceding choice of datum. Taking one order
less covers the zeros by countably many graphs of one
parameter over the others and $\omega$, locally
Lipschitz in the remaining parameters and H\"older
of exponent $\alpha$ in $\omega$. Indeed the derivative
in the solved parameter is bounded away from zero
in a small box. The regular cylinder measure gives
packing dimension at most $k-1+d_A/\alpha$ for the
projection. Let $\alpha$ increase to one and use
$d_A<1$ from Section~\ref{s:congruence}.

For the remaining parameters use the same graph
argument on $C_n$ in the two disk coordinates.
Each restriction is nontrivial and analytic by
Theorem~\ref{t:ordinary-zeros}, and the graphs are
smooth by \eqref{e:coframe-growth}. Project and take
the countable union over $n$. Finally the positive
terms have rates $h_n\to0$, giving the last assertion
by \eqref{e:slowest}.
\end{proof}

\subsection{Analytic data with the sharp return rate}

The lower rate in \eqref{e:depth-growth} can be
attained on every disk simultaneously. Denote by
$\lambda_A$ the regular angle measure on the two
copies and use the product with transverse area,
writing $\dd\lambda=\dd\lambda_A\,\dd y$. Use $l_i,k_i$
as in \eqref{e:block-average}, so that
$E_i=l_i^2+k_i^2-l_i k_i\asymp1/p_i$.

There is one more use of the strict inequality
$d_A<1$. It allows a single choice of transverse
coordinates for \emph{all} the prescribed angles.
We need the following elementary projection estimate.

\begin{lemma}\label{l:angle-roots}
Let $P(u,t)$ be a real polynomial of degree at most
$D\ge2$. In an interval of length two, the set of
real $t$ within $0<\rho<1/2$ of a complex root of
some $P(u,\cdot)\not\equiv0$, $u\in E_A$, has
length at most
\[
          C D^C(1+|\log\rho|)\rho^{1-d_A}.
\]
The constants depend only on the angle set.
\end{lemma}

\begin{proof}
We cover the real parts $s$ of the roots and
translate the interval to $[-1,1]$. Assume $P$ has
positive degree in $t$, as the other case is empty.
The real parts lie on
a plane algebraic curve of degree $D^{O(1)}$ by
eliminating $z$ from $P(u,z),P(u,2s-z)$ using
the resultant. Indeed the possible sums of pairs
of roots are finite for generic $u$. Ignore any
exceptional vertical lines separately, at cost
$D^{O(1)}\rho$ since each relevant fibre is finite.
Take square-free factors and remove horizontal
lines at the same cost. In $|s|\le2$ the remaining
curve splits, apart from $D^{O(1)}$ points, into
$D^{O(1)}$ monotone arcs $u=h(s)$ with nonzero
finite derivative. For instance for each irreducible
factor $Q$ cut at the zeros of the leading coefficient
in $u$ and the resultants with its two partial
derivatives. On each open interval the simple real
roots give these arcs.

The number of relevant slope ranges has a bound
independent of the coefficients. Indeed
$v=h'(s)$ satisfies a nonzero polynomial equation
$\sum_j a_j(s)v^j=0$ of degree $D^{O(1)}$, by
eliminating $u$ from $Q,Q_s+v Q_u$. Delete intervals
of radius $\rho$ about the real parts of roots of
the nonzero $a_j$. Elsewhere on $[-2,2]$ each of
these coefficients has modulus between its supremum
norm there and that norm times
$(c\rho)^{D^{O(1)}}$, by factoring. Two terms in
the equation are comparable within $D^{O(1)}$
by the triangle inequality. Thus the possible
$\log|v|$ lie in $D^{O(1)}$ intervals of length
$D^{O(1)}(1+|\log\rho|)$ about fixed numbers.
Each dyadic range $b\le |v|\le2b$ splits into
$D^{O(1)}$ intervals, by the same resultant for
the boundary slopes, treating constant slopes
directly.

On each such interval the image of $h$ has
length at most $8b$. By regularity, the part in
$E_A$ is covered by $C\rho^{-d_A}$ intervals
of length $b\rho$. Their inverse images have
length at most $\rho$. Summing after enlargement
by $\rho$ proves the assertion.
\end{proof}

\begin{theorem}\label{t:sharp-returns}
Fix any probability $\varpi$ on the products
of cylinders and disks. Let $\sigma$ be its
transverse marginal plus area. In the vacuum
neighbourhood of Theorem~\ref{t:disk}
there is an analytic datum $\mathfrak d_*$ of
mean curvature $-1$ with $E$ empty such that
\begin{equation}\label{e:sharp-returns}
  \int \exp\left(c\sup_{u,i}
                \frac{|\log C_i(u,y)|}{E_i}\right)\,\dd\sigma(y)
       +\int\exp\left(c\sup_{u,i}p_i d_i(u,y)\right)\,\dd\sigma(y)
                                                     <\infty .
\end{equation}
The suprema are taken separately in each vertex
box over all its prescribed angles $u$ and $i\ge0$.
The datum can be taken arbitrarily close
to that of Proposition~\ref{p:regular-weights}
in any fixed finite order.

Consider a family of vacuum data in the neighbourhood,
analytic jointly in space and $k\ge1$ parameters
on a connected open parameter set, which passes
through $\mathfrak d_*$. The mean curvature may
vary in this family. Fix also any angular probability
$\alpha$. Outside a set of parameters of Hausdorff
dimension at most $k-1$, putting
$S=\sup_i p_i d_i+\liminf_i|\log C_i|/E_i$, one has
\begin{equation}\label{e:sharp-family}
 \int e^{c S}\,\dd\alpha(u)\,\dd y
               +\int e^{c\sqrt S}\,\dd\varpi<\infty
\end{equation}
for some $c>0$ depending on the parameter. These
estimates hold on compact inner pieces of the
vertex boxes, allowing upper integrals for the depths.
\end{theorem}

\begin{proof}
We estimate derivatives of the active factors of
Section~\ref{s:flags} in a system of independent
vacuum jets. The order $m$ needed up to step $i$
is only linear in $i$. Thus any loss of the form
$\exp(P(m))$ in testing logarithmic derivatives gives
only polynomial errors in the individual shifts.
Here $P(\cdot)$ denotes a polynomial which can
increase at each occurrence.

\smallskip
\noindent\textit{The observation.}
Let $\mathfrak d_0$ be the analytic datum in the
preceding proof. Use the projection $\Pi$ of
Lemma~\ref{l:vertex-cmc} and small variations
$\Pi(\mathfrak d_0+w)$ in the norm of
\eqref{e:vertex-projection}, augmented on a box
around the individual observation. Take nested
boxes of physical radius
comparable to $P^2$ of Section~\ref{s:strips},
reserving a margin for the local Cauchy problem
below. Use a finite covering with margins on the
products in Theorem~\ref{t:disk}. At fixed $u,y$ solve the
last two centre equations of
Theorem~\ref{t:calibration} at time zero. This gives
the observation point and time scale analytically in
$w$, on a ball independent of $m$. As in
\eqref{e:constraint-limit} the remaining equation
follows from the vacuum constraints. Take volume one
coordinates by integrating the initial density in
one coordinate. Start in coordinates already giving
this density for $\mathfrak d_0$, so the change is
the identity for any variation preserving it. At
the centre take these starting coordinates to be
orthonormal and aligned with the principal axes
of $\mathfrak d_0$.

Read the free triangular jet in these coordinates
with time and length units restored. Thus the initial
pivots stay nonzero in fixed axes. The jet
is analytic in $w$ with norm through order $m$ at
most $\exp(P(m))$ by \eqref{e:scattering-jets},
including conversion to these coordinates. Indeed
the recentering, scaling, and triangular decomposition
have analytic margins and the derivative orders in
each product add.

Before reading the jet we allow an auxiliary
relabelling of the free field, with velocities as
densities as in Section~\ref{s:flags}. Its Jacobian
provides the one function missing when the trace
is prescribed. On centred coordinates $h$ use
\begin{equation}\label{e:radial-relabel}
 h\longmapsto h\left(1+\int_0^1 t^2\beta(th)\,\dd t\right)
\end{equation}
with an independent small holomorphic $\beta$.
At zero the variation of the Jacobian determinant
is $\delta\beta$. The free constraints are preserved.
Indeed both transform as densities under the action
there, of weights two and one respectively. Every
determinant along the path acquires the same initial
Jacobian factor at the centre by \eqref{e:row-reflection}.
Now make $\sum\ell_i$ spatially constant by a free
time translation depending on position, zero at
the centre. This preserves
the free equations since $\langle\nu,\nu\rangle=0$
and $\langle\nu,\dd\nu\rangle=0$. It preserves
every determinant value at the centre by cancellation
of the length derivative in \eqref{e:row-reflection}.

Use local coordinates $y',z',x$. With $J^m$ denoting
ordinary jets, $U=\nu_3/\nu_2$ and $\sigma=\nu_1$
at the original free section,
the independent entries are
\begin{equation}\label{e:vertex-jets}
  \left(J^m(q,\chi,w',\ell_2,\sigma,U,p_q),
               J_{y',z'}^m(\ell_1,p_\chi,p_w)\right).
\end{equation}
Here $w'$ denotes the triangular entry called $w$
in \eqref{e:three-pulses}. Use $e^{2\ell_j}$ for
the two zeroth order length entries. Only derivatives
of the lengths enter the constraints, so the central
volume may be kept separately. Omit $U(0)=u$ and denote
the resulting map on the inputs by $Y_m(w,\beta)$, with
$d_m'$ components. To check independence, use the
scalar equation to recover $\nu$ and take the
momentum on $B_3$ as in \eqref{e:flag-momentum}.
It solves for $\partial_x\ell_1$ since
$\nu_1-\nu_3\ne0$. The components on $B_1,B_2$
contain, in twice the divergence, the derivatives
$B_2(k_b)+B_3p_\chi$ and $B_3p_w$, respectively.
Here $B_2 x=0$, $B_3x=1$. Solve for the missing
jets in increasing number of $x$ derivatives.
The recovery is rational even at zero initial twist.

\smallskip
\noindent\textit{A determinant on local vacuum data.}
Near the observation point join the datum to constant
Kasner data of ratio $u$ through local analytic vacuum
data with initial determinant one and trace $-1$.
We describe the path and sufficiently many variations.
Keep the metric as five independent entries and
write $K$ for the covariant second form,
$M=g^{-1}K-I\tr_g K$. Prescribe also $K_{12}$.
Given the row $M^3{}_j$ the remaining entries
are determined algebraically by the trace and scalar
constraints. Indeed at the identity metric this row
gives $K_{31},K_{32},-K_{11}-K_{22}$, the trace
determines $K_{33}$ and $K_{11}\ne K_{22}$ near
the diagonal Kasner data. The momentum equations
give $\partial_x M^3{}_j$ in terms
of tangential derivatives and known fields. Give
this row on $x=0$.

Use a ball of radius a small fixed fraction of the
physical analytic width and rescale to size one.
The scalar curvature then has the inverse square
scale factor and the first order equations have
bounded analytic coefficients. The prescribed fields
of $\mathfrak d_0$ are close on this ball to those
of the constant solution by the initial calibration
and the vertex estimates. Thus linear interpolation
of the prescribed entries, with parameter $z$ from
zero at $\mathfrak d_0$ to one at the constant
solution, gives analytic local solutions for $|z|<2$
on a fixed smaller ball by analytic Cauchy existence.
The same holds on an open ball in the holomorphic
norm of the prescribed entries, using a further
fixed margin for metric derivatives. These balls
still admit the initial scaling \eqref{e:analytic-units}.
Keep the observation point fixed in this construction.
Use the constant variation of $M^3{}_3$ on $x=0$
to solve for the prescribed angle,
together with the time scale as before. The two
columns are independent at the constant solution,
where $M^3{}_3=1/(1+u+u^2)$,
and uniformly nearby by \eqref{e:scattering-jets}.

Vary the prescribed fields and $\beta$ by polynomials
of degree at most $m$, the row on $x=0$ by tangential
polynomials. There are $d_m'+1$ variables since
both sides have seven full and three tangential jets.
Use the extra direction as one of the constant
variables and keep $d_m'$ coordinates $s$ after
solving for it. At $z=1$ the differential from $s$
to \eqref{e:vertex-jets} with $U(0)$ omitted is
invertible with inverse norm $\le\exp(P(m))$.
Indeed linearization of the Cauchy recovery at the
constant solution preserves polynomials of degree
at most $m$. The momentum system is then homogeneous
in first derivatives of the input variations and
the varied row, with the additional derivatives of
the varied scalar curvature. Polynomial integration
in increasing $x$ degree gives the claim, with
$\exp(P(m))$ bounds in either direction on the
independent entries.

At this input the scattering differential too
preserves polynomials and is triangular in total
degree. Indeed at every node of Section~\ref{s:scattering}
the base solution is constant in space. The linearized
Cauchy flow and the homological operations have
constant coefficients, so the term preserving
degree on any monomial is given by the same matrix.
The adjustment of a node and the change of the
interpolation coefficients at the evaluation point
also have this property by \eqref{e:node}. The final
variation of the central parameter $v_\infty$ adds
only a spatial constant. Thus in all positive degrees
the limiting diagonal matrix can be read on the
linear monomials. In the scaled variables of
Section~\ref{s:scattering} it is $I+O(e^{-cr})$
by the first jet estimate of \eqref{e:scattering-jets}
and Cauchy estimates in the input. This argument
uses independent variations before imposing the
constraints.

For the constant solution with central axes used
in \eqref{e:analytic-units}, $C=I$ and the momenta
are zero, also at the nodes. Comparing the resulting
length exponentials in \eqref{e:scattering-limit}
recovers the original lengths and velocities exactly,
since the error decays faster than all fixed
exponentials on $t=S_R$. Thus on constant Kasner
variations in restored coordinates we pass to the
eigenframe and velocities. The trace of the latter
is fixed before the relabelling, so it recovers
the extra constant variation of $\beta$ from the
final jet.

For the highest positive degree use ordinary monomial
coefficients in the scaled coordinates. Before
scattering the triangular change of variables
is invertible and
$\sum\delta\ell_j=\sum\delta\nu_j=0$ by the two
prescriptions. Central changes of axes and units
affect only the constant term. The free time
normalization projects the final length variation
along $\nu$ to the plane of zero sum. Indeed the
constant diagonal change of units adds fixed
offsets to the lengths, whose restored sum at the
base point is zero. This projection is bounded
in the scaled variables.

The linear action of \eqref{e:radial-relabel} also
has bounded norm uniformly in the degree. It commutes
with linear changes of scale and on degree $a$
the variation of the coordinate map is
$h\,\delta\beta(h)/(a+3)$. Thus its derivative
matrix has bounded coefficients in the maximum
norm on the monomials. At $C=I,p=0$ triangular
factorization and conjugation of the mixed matrix
in Section~\ref{s:flags} cost bounded factors in
the scaled variables. In $\sum r\nu_j$ the added
term is $(\sum f_j(u))\delta\beta$, with multiplier
bounded away from zero. Consequently if the highest
output degree vanishes, this trace bounds
$\delta\beta$ by $Ce^{-cr}$ times the scaled
Cauchy variation in that degree. The projected
near-identity block then forces both to vanish.
Here the independent output entries determine
the full polynomial of that degree by the linearized
first order equations, homogeneous in derivatives
at the constant solution.

This proves injectivity on the polynomial
variations and hence the rank by equality of
dimensions. Inverting degree by degree costs
$\exp(P(m))$ by the jet bounds and the polynomial
dimension. The changes of scale on degree $a$
cost at most $\exp(C(a+1))$ at fixed $r$.

It follows that the determinant of the $s$ derivative
at $s=0$, as a function of $z$, has modulus at least
$\exp(-P(m))$ at one and at most $\exp(P(m))$ on
$|z|\le3/2$. Some Taylor coefficient at zero through
order $P(m)$ therefore has modulus at least
$\exp(-P(m))$.

\smallskip
\noindent\textit{From a local family to global perturbations.}
Only Taylor coefficients through polynomial order
have to be extended from the local family at $z=s=0$.
Use a differential right inverse $D$ of the
constraint differential $L$ including the trace
row, by Lemma~\ref{l:vertex-cmc}. On the box take
a sum of local inverses applied to a partition
of the source in Gevrey order two.

For each positive degree, let $h$ be the desired
local coefficient and $b$ the source determined
by lower degrees in the vacuum equations. Extend by
\[
                     \chi h+D(b-L(\chi h))
\]
using a Gevrey cutoff $\chi$ equal to one on an
inner box. The source of $D$ vanishes there, so
all coefficients agree on this same box and have
support inside the original one. The resulting
finite perturbation is fixed by $\Pi$ through
the required order by Lemma~\ref{l:vertex-cmc}
and uniqueness. The centre remains fixed through
this order since it was fixed on the local family.
Thus the indicated Taylor coefficient of the
determinant is obtained from $Y_m$ on these inputs.

Through the required orders the extended
coefficients have bounds
$\exp(P(m))C^{j+1}(j!)^{s_0}$ at spatial order
$j$ for some fixed $s_0$. Indeed clear metric
denominators in the constraints. In the recursive
substitution every nonlinear vertex uses at least
two lower positive degrees. At degree $n$ there
are $O(n)$ factors and at most $O(n)$ spatial
differentiations apart from the $j$ requested ones.
The cutoff and inverse coefficients have fixed
Gevrey bounds, and the local analytic coefficients
through degree $n$ cost $\exp(P(m+n))$ by Cauchy
estimates. The number of expansions and product
rule choices is at most $(C(m+n))^{C(n+j)}$.
Since $n\le P(m)$ these costs give the stated
bound, increasing $s_0$ by a fixed amount.

Approximate these coefficients to $\exp(-P_1(m))$
in the augmented norm for an arbitrarily large
polynomial $P_1$, at frequencies polynomial in
$m$. For detail apply to each coefficient $f$ the
operator
\[
      e^{t\Delta}\sum_{a=0}^N\frac{(-t\Delta)^a}{a!},
  \qquad t=N^{-b},\quad b>2s_0+2
\]
on the coordinate torus. The difference is, up to sign,
$\int_0^t \tau^N e^{\tau\Delta}\Delta^{N+1}f\,
\dd\tau/N!$. Its norm on the real torus through
fixed orders and on a smaller complex box is bounded
by $\exp(P(m)-N)$, using for the latter the same
contour shift as in Section~\ref{s:strips}. The
coefficients agree with the local analytic ones
on a larger box. Truncating above $N^{b+2}$ costs
less by the Gaussian multiplier. Take $N$ polynomial
in $m$ sufficiently large. The losses in the
coefficient of the composed determinant are only
$\exp(P(m))$ before choosing $P_1$, by the analytic
bounds for $Y_m$, the product rule and the bounds
on the extended coefficients. Thus its lower bound
persists, with a larger polynomial.

\smallskip
\noindent\textit{Sampling the vacuum jets.}
Take independently in all components and real
Fourier modes, and for the monomial coefficients
of the auxiliary input on a unit polydisk,
\[
                 a_j=\epsilon e^{-B(1+|j|)} t_j,
                  \qquad -1\le t_j\le1
\]
with uniform probability, using $|j|$ also for
total degree in the second case. Take $B$ large and
$\epsilon>0$ small so the product of complex disks
$|t_j|<100$ stays in the analytic domain above
at all the vertices, with an exponential margin
for the high frequencies. Some $d_m'$ column minor
of the derivative of $Y_m$ in modes through $P(m)$
has a Taylor coefficient of order at most $P(m)$
at zero with modulus at least $\exp(-P(m))$.
Indeed express the approximating perturbation
polynomials in the $t_j$ coordinates. Their
coefficients cost only $\exp(P(m))$. Expand the
composed determinant by minors and take the
coefficient already found. There are at most
$\exp(P(m))$ summands since the perturbation at
$z=s=0$ is zero.

The minor is bounded by $\exp(P(m))$ throughout
the half disks by Cauchy estimates. Its supremum
on the real cube of these modes is at least
$\exp(-P(m))$, with the others zero. Use real
finite differences for the indicated derivative
with step $\exp(-P_2(m))$, where $P_2$ is sufficiently
large to absorb the next derivative bound. This
lower estimate persists on a larger cube of modes
through $P_3(m)$, conditioned on arbitrary higher
modes, by the exponential margin. Here $P_3$ can
be fixed after the preceding bounds.

We work at fixed transverse coordinates $y$,
keeping also the dependence on $y$. We prove the
following simultaneous estimate. Use a list of at
most $\exp(P(m))$ polynomials $Q(u,Y)$ of degrees
at most $\exp(P(m))$ in the independent entries
\eqref{e:vertex-jets}, including $U(0)=u$. For a
sufficiently large polynomial $P_4$, except with
probability $Ce^{-cTm}$,
\begin{equation}\label{e:sample-polynomial}
  Q(u,Y_m)\ne0,\qquad
    |\partial_Y Q(u,Y_m)|\le e^{TP_4(m)} |Q(u,Y_m)|
\end{equation}
\emph{for every prescribed angle} and every listed
$Q$ nonzero as a polynomial of $Y$ at that angle.
Here $m,T\ge1$. Condition on arbitrary modes
above $P_3(m)$, and write $t$ for the remaining
variables, of dimension $l$ polynomial in $m$.

We give the polynomial approximations used in the
proof. For each real $t$ the map $(u,y)\mapsto Y_m$
on the prescribed products has local extensions with
derivative bounds
\[
           e^{P(m)} C^{j+1}(j!)^s\qquad(j\ge0)
\]
for a fixed $s$. Indeed apply
Proposition~\ref{p:gevrey-angle} at the entry and
use the coordinate changes in the observation.
They are Gevrey jointly in the central and spatial
coordinates by composition, taking the initial
axes from $\mathfrak d_0$. Taking $m$ derivatives
costs $e^{P(m)}$ since $(j+m)!\le2^{j+m}j!m!$.
The bounds are uniform by the common analytic
margins on the real input family.

Thus on $N^C$ boxes in $(u,y)$, for $N$ larger
than a fixed polynomial in $m$, $Y_m$ can be
approximated by real polynomials in $(u,y,t)$ of
degree at most $N^C$ with error $e^{-N}$, also
on complex $t$ within $N^{-3}$ of the real cube.
Indeed use tensor interpolation in $t$ at $N$
Chebyshev zeros per variable, with the other
variables held on the real grids. In the indicated
complex neighbourhood its norm is at most
$(CN)^l$ by the cosine formula. Taylor truncation
at order $N-1$ per variable on the disks of
radius $50$ has error $e^{P(m)}(C/50)^N$, with
$C\le4$ by summing the geometric series. This
proves the claim after interpolating the remainder
and replacing the coefficient values at the grid
points by degree $N$ Taylor polynomials in $(u,y)$
on boxes of side $N^{-s-2}$.
Only the original real angle set is used for the
error. In particular we can approximate each minor
above with the same precision, increasing $N$ by
a fixed factor, by differentiation and Cauchy's
estimate.

Here is a useful consequence of
Lemma~\ref{l:angle-roots}. For a polynomial of
degree $D$ in $(u,t)$ and a fixed unit direction
$v$ in $t$, the probability that for some angle
and some $j\ge1$,
\begin{equation}\label{e:sample-ray}
   |(\partial_v^j P_0)(u,t)|/j!>
                                  e^{jH}|P_0(u,t)|
\end{equation}
is at most $C l^C D^C(1+H)e^{-(1-d_A)H}$, $H\ge1$. Indeed
on a parallel line factor the polynomial into
linear factors. The test requires a complex root
within $D e^{-H}$ by the product rule. Cover a
chord of the cube by $O(1+\sqrt l)$ intervals of
length two and use the lemma. The area of the
projection of the cube is at most $2^l l$ by
projecting its faces.

To test all directions through order $d$ it
suffices to use $(d+1)^l$ directions with a loss
of at most $C l d\log(2+d+l)$ in the
logarithm of a derivative. Interpolate its
homogeneous polynomial in $v$ on an equidistant
product grid in the unit cube and normalize the
nonzero grid vectors. The same test detects a
Taylor coefficient in $t$ through order $d$.

First, with probability at least $1-Ce^{-cTm}$,
at every angle some minor has modulus
$\ge e^{-TP_5(m)}$, with $P_5$ sufficiently large.
At each angle a minor has real supremum at least
$e^{-P(m)}$ as proved above. Its Taylor series
about any point of the cube along the line to
that value has a coefficient through order
$d\le P(m)$ of size at least $e^{-P(m)}$ by
the bound on the half disks. Thus if the minor
is too small at the point, one of these positive
orders gives \eqref{e:sample-ray} on its polynomial
approximation with $H\ge TP_5(m)/(2d)$.
Here and below choose the polynomials in the
thresholds after the grid loss. Take $N$ a large
multiple of $T P_5(m)$, absorbing also the cost
$N^{3d}$ of differentiated errors. The union over
minors, grid directions and angular intervals costs
at most $e^{P(m)} N^C$ with the first polynomial
independent of $P_5$. This proves the assertion.

Finally let $D\ge2$ bound the degrees of the $Q$,
with $\log D\le P(m)$. At a point with this minor
bound, the map to $Y_m$ in the corresponding
variables has a holomorphic inverse on a ball
of radius $e^{-T P_6(m)}$ about the value, by
the adjugate, the second derivative bound and
contraction. Normalize $Q(u,\cdot)$ for this angle
to have largest coefficient of modulus one.
Then $Q(u,Y_m(t))$ has a Taylor coefficient at
the point through order $D$ of modulus at least
$e^{-T D P_7(m)}$. Indeed composition with the
inverse through order $D$ and translation back
to zero recover all the coefficients at logarithmic
cost $O(T D P_7(m))$ by Cauchy's estimate, increasing
$P_7$ if necessary.

If the normalized value is below $e^{-T D P_8(m)}$
for $P_8$ sufficiently large after $P_7$, use this
positive order coefficient. Otherwise a failure
of \eqref{e:sample-polynomial} gives a first
$t$ derivative of modulus at least $e^{TP_4(m)/2}$
times the value by the inverse matrix bound.
Substitute the polynomial approximations to $Y_m$,
with $N$ a large multiple of
$TD(P_8(m)+P_4(m))$. Errors through order $D$ in
Taylor coefficients are at most $e^{-N/2}$,
since the additional costs are
$e^{DP(m)} N^{3D}$. Thus in either case we get
\eqref{e:sample-ray} with $H$ at least
$T\min(P_8(m),P_4(m))/4$, using the grid with
$d=D$. The normalization does not affect this
test, so the polynomials used here are the original
$Q$ composed with the approximations. Their degrees
are at most $N^C$. The grid size is at most
$\exp(P(m))$ and the derivative loss at worst
$\exp(DP(m))$. Take $P_8,P_4$ sufficiently large
to absorb these losses, the angular intervals and
the length of the list. This proves
\eqref{e:sample-polynomial}.

\smallskip
\noindent\textit{Logarithmic derivatives.}
Take the first $i+1$ ordinary subtractions and use
$m=C_0(i+1)$ with $C_0$ sufficiently large. Use all
the triangular entries, momenta, speeds, active factors
and shifts $b_\rho/k_\rho$ on these prefixes, and
also the entries for a final swap $a$ at any prefix.
Include the normalized flags $T$ in \eqref{e:flags},
the two derivatives $B_2 U,B_3 U$ and any fixed
number of partial derivatives of the list as
functions of the jet entries, including $U(0)$.
These are rational in \eqref{e:vertex-jets}.
Every step uses fixed rational formulas and at
most two extra derivatives. Derivatives of order
$m$ use at most the $(m+1)$st power of the
denominator. Using this also in the triangular
recovery, the number and degrees of the polynomials
are at most $\exp(P(m))$ including all the words.
By \eqref{e:sample-polynomial}, except with
probability $C e^{-cT(i+1)}$, at all prescribed
angles every listed rational function $H$ satisfies
\begin{equation}\label{e:sample-rational}
             |\partial_Y H|\le e^{T P_9(i+1)} |H|
                  \qquad(T\ge1)
\end{equation}
for a sufficiently large polynomial. For a numerator
identically zero at fixed angle the estimate holds
automatically.

The active factors are nontrivial at every $u$.
Take $q=x$, $\chi=w'=0$, $p_q=p_w=1$, $p_\chi=0$,
constant velocities and
$-\langle\nu,\dd\ell\rangle=\dd x/2$ with
$\sum\ell_i=0$. These solve the free equations
and all swaps add constants to the triangular
entries, with momenta and twist unchanged. One
may add arbitrary constants to $q,\chi,w'$ initially.
Small variations of $\dd U$ in the independent
jets give nontriviality also for $B_2 U,B_3 U$
and $\partial_{y'}U$.

Sum the exceptional probabilities over $i$, with
total cost $Ce^{-cT}$. Write $L_i=T P(i+1)$,
increasing the polynomial when needed. Infinitesimal
linear changes of determinant one cost $e^{L_i}$
on the input jets, fix the central ratio and
preserve the length normalization. Thus the three
lower shears of Section~\ref{s:flags} give
\[
                   |q|+|\chi|+|w'|\le e^{L_i}
\]
at all the indicated prefixes, since the logarithmic
derivative of each entry under its shear is its
negative. In particular the reciprocals of the swap
factors cost $e^{L_i}$ by their displacements.
The first twist reciprocal has the same bound by
differentiating logarithmically in $q_x$.

\smallskip
\noindent\textit{The highest derivatives and a decreasing quantity.}
We explain how the preceding information suffices
without any test in the angle. Just before the $i$th
curvature hit, numbering from zero, write
\[
  (\mathsf A_i,\mathsf B_i,\mathsf D_i)
  =(e^{\ell_1+\ell_2},e^{\ell_1+\sum\ell_j},
                                    e^{\sum\ell_j}),
 \qquad (a_i,b_i,m_i)=-\log(\mathsf A_i,\mathsf B_i,\mathsf D_i),
 \qquad g_i=2\sum_{j<i} a_j .
\]
Use $F_i=k_c$, $O_i=p_w$, and just after this hit
$M_i=k_b$, $H_i=p_\chi$. Write $H_{-1}$ for the
initial $p_\chi$. Then
\begin{equation}\label{e:sample-flags}
 \begin{aligned}
 \mathsf D_{i+1}&=|F_i/b_{c,i}|\,\mathsf B_i^2/\mathsf D_i,&
 \mathsf B_{i+1}&=|M_i/b_{b,i}|\,\mathsf A_i\mathsf D_{i+1}^2/\mathsf B_i,\\
 O_{i+1}&=O_i-H_i b_{b,i}/M_i,&
 \mathsf A_{i+1}&=|O_{i+1}/b_{a,i}|\,\mathsf B_{i+1}/\mathsf A_i
                  \quad\text{at a swap }a .
 \end{aligned}
\end{equation}
Otherwise $\mathsf A_{i+1}=\mathsf A_i$.
The three positive entries are the absolute
flags on restoring the initial lengths and speed
factors. In particular their logarithmic partials
in \eqref{e:sample-rational} still cost $e^{L_i}$,
by the linear reflection bound \eqref{e:radial-word}.
Each of $a_i,b_i,m_i$ is at least $c E_i$ for large
$i$. Indeed the three entries occur as components
of the third exterior row, the first row times
determinant and the determinant. Use
\eqref{e:real-volume} for the corresponding squares,
as in \eqref{e:canonical-sums}. The relabelling
and free time shift cost bounded factors.

Write $\partial_{[d]}$ for variation of the entry
$\partial_x^d p_q$. For $i\ge1$,
\begin{equation}\label{e:dominant-derivatives}
 \begin{aligned}
 |\partial_{[2i-1]}\mathsf D_{i+1}|&=
                   e^{O(L_i)}\mathsf D_i e^{-g_i},\\
 |\partial_{[2i]}\mathsf B_{i+1}|&=
                   e^{O(L_i)}\mathsf A_i\mathsf B_i e^{-g_i},\\
 |\partial_{[2i]}\mathsf A_{i+1}|&=
                   e^{O(L_i)}|O_i|\mathsf B_i e^{-g_i}
                                   \quad\text{at a swap }a .
 \end{aligned}
\end{equation}
In fact \eqref{e:flag-chain} holds on the free
constraint surface. The changes of $p_\chi,p_w$
induced by $\partial_{[d]}$ vanish through order
$d$, since $B_2 x=0$ and the change in $\ell_1$
starts at order $d+1$. Telescoping the products
$F_j M_j$ with \eqref{e:sample-flags} gives
\begin{equation}\label{e:sample-twist-partial}
    |\partial_{[2i-1]}F_i|=
           e^{O(L_i)}\mathsf D_i^2 e^{-g_i}/\mathsf B_i^2 .
\end{equation}
This gives the first line. For one further
$x$ derivative the leading change in $F_i$
is the same multiplier times $x$. Thus $M_i$
changes by the multiplier times $-b_{c,i}/F_i^2$,
with $H_i$ unchanged. Use \eqref{e:sample-flags},
writing $O_{i+1}M_i=O_iM_i-H_i b_{b,i}$, to get
the other two lines.

Dividing by the flags yields
\begin{equation}\label{e:sample-transfer}
\begin{aligned}
 m_{i+1}&\le m_i+g_i+L_i,&
 2m_{i+1}&\ge b_{i+1}+b_i-a_i-L_i,\\
 b_{i+1}&=b_i+a_i+g_i-e_i,& e_i&\ge -L_i,\\
 a_{i+1}&=b_i+g_i-f_i,& f_i&\ge\log |O_i|-L_i
                                      \quad\text{at a swap }a .
\end{aligned}
\end{equation}
The second bound uses $1/|M_i|\le e^{L_i}$.
Set $f_i=0$ without the swap. In particular
$f_i\ge-L_i$ after increasing $L_i$ since
$1/|O_i|\le e^{L_i}$. The initial finite list
is bounded in the same logarithmic scale by
the first twist estimate, the swap bounds and
\eqref{e:three-pulses}.

Apply the homogeneous transfer of
\eqref{e:block-transfer} to $(b_i-a_i,a_i,g_i)$,
with the indicated errors. Thus
\[
 I_i=Q_i^2 b_i+(P_i^2-Q_i^2)a_i+p_i g_i,\qquad
 I_{i+1}-I_i=-Q_{i+1}^2 e_i-
                       (P_{i+1}^2-Q_{i+1}^2) f_i .
\]
The two coefficients are comparable to $p_i$.
Hence $c\le I_i\le CT$ at late indices and
$\sum_i p_i(|e_i|+|f_i|)\le CT$ by summability of
$p_i L_i$. The upper bound in the first line of
\eqref{e:sample-transfer} now gives $m_i\le CT E_i$.
Thus $|\log C_i|\le CT E_i$ simultaneously at all
indices, since $\mathsf D_i^2$ differs from $C_i$
by bounded factors.

We retain a more precise consequence. Put
$R_i=I_i/C_z$. With errors $r_i$ in the sense
$\sum p_i|r_i|<\infty$, one has
\begin{equation}\label{e:sample-radial}
      (a_i,b_i,g_i,m_i)=R_i(k_i^2,l_i^2+k_i^2,
                                      2l_i k_i,E_i)+r_i .
\end{equation}
For the first three entries this follows from the
stochastic contraction in \eqref{e:block-average}.
Divide by $l_i^2,k_i^2,2l_i k_i$ in the triple
above and use the summable absolute errors.
For $m_i$ the lower estimate follows by the second
bound of \eqref{e:sample-transfer}. For the upper
estimate sum the first bound, using
$E_{i+1}-E_i=2l_i k_i$. Replacing $R_j$ by $R_i$
in that sum costs an admissible error since $R_j$
has bounded variation and $E_j/E_i\le Ce^{-c(i-j)}$
for $j\le i$. In particular $\lim R_i=R\in(0,\infty)$,
and all active factors have logarithms of their
moduli of the size $r_i$ by \eqref{e:sample-flags}.

Taking one sample by Fubini gives the first bound
of \eqref{e:sharp-returns} for $\sigma$, also for
a countable exhaustion. By
construction $C_0$ stays positive at the selected
points of Proposition~\ref{p:regular-weights}
on every disk.

\smallskip
\noindent\textit{Passage to analytic families.}
By \eqref{e:deadline} and \eqref{e:depth-growth}
with $\tau=0$,
\begin{equation}\label{e:sharp-growth-test}
        \sup_n p_n d_n\le C\liminf_i
                                 \frac{|\log C_i|+1}{E_i}.
\end{equation}
Indeed use $C_{n+j_0}$ in \eqref{e:deadline}
with a fixed sufficiently large $j_0$, then use
the depth estimate from $n$ to every later arrival.
This proves the remaining bound in \eqref{e:sharp-returns}.

In terms of the lapse, at every label
\begin{equation}\label{e:sharp-time-test}
   1+\sup_i p_i d_i\asymp
   1+\sup_{T\ge C L}\frac{D_T^2}{T}
   \asymp 1+\sup_{T\ge C L}\frac{(\log N(T))^2}{T}.
\end{equation}
In fact $D_T\asymp-\log N(T)$ by integration of
the trace, and $D_T\asymp p(T)T$ by
\eqref{e:mark-size}. At each arrival the units
are comparable to $p_i$. Conversely, at count $b$
the largest earlier count is at most $b+O(1)$ by
the height comparison in Section~\ref{s:counts}.
Thus the first arrival at $b+J$ for a sufficiently
large fixed $J$ has depth at least $D_T$ and
$p_{b+J}\asymp p(T)$. If there is a permanent wait,
both suprema in time are infinite.

On compact parameter pieces the $C_i$ at fixed
$u,y$ have a common bounded holomorphic extension
locally in the parameters. Use the analytic
dependence in Proposition~\ref{p:regular-weights}
and the proof of \eqref{e:canonical-sums} on the
first deep section. The angular ratio there is
fixed and the velocity scale varies with bounded
changes, so the coefficient bounds persist.
Join to the selected sample by a finite chain of
overlapping parameter balls as for
\eqref{e:return-tail}. A starting lower bound
$C_i\ge e^{-T E_i}$ gives a lower bound
$e^{-C T E_i}$ somewhere in every final ball.
Apply Lemma~\ref{l:fine-interpolation} in the
parameters with any probability $\mu$ on the
compact piece satisfying
$\mu(B_\rho)\le C_\mu\rho^{k-1+\epsilon}$.
At any fixed position the bound at the starting
parameter holds with $T$ larger than
$M=1+\liminf_i |\log C_i|/E_i$ on a subsequence.
Use $T=2M$ in this argument. Taking the liminf
in the interpolation bound gives
\[
       \mu\Big\{\liminf_i|\log C_i|/E_i>C M H\Big\}
                                \le C e^{-cH}\qquad(H\ge1).
\]
By \eqref{e:sharp-returns} the set $M>H$ has
$\varpi$ measure $O(e^{-cH})$. Thus
\eqref{e:sharp-growth-test} gives the second
integral in \eqref{e:sharp-family} for $\mu$
almost every parameter.

For the first integral choose one transverse point
per cylinder with the common bound
$C_i\ge e^{-CE_i}$ for every angle at the starting
parameter. Use the same argument in the parameters
and transverse coordinates jointly, with this
starting point and $\dd\mu\,\dd y$. Indeed the
common holomorphic bounds hold in these variables
jointly, and the measure has ball exponent at
least $k+1+\epsilon$ in dimension $k+2$.
This gives an exponential tail at every angle
with uniform constants. Integrate against $\alpha$.
The exceptional dimension follows
by Frostman's lemma applied to failure of exponential
integrability at the respective powers of the Borel
function on the right of \eqref{e:sharp-growth-test}.
\end{proof}

\subsection{Ordinary passages at all the angles}

We also estimate the metric before the onset of
the ordinary tail. Let $\mathcal L(t)$ be the
increasing triple of negative logarithms of the
principal lengths relative to a fixed smooth
background. Set
\[
        \mathcal J(t)=\frac{1}{t}
               \sum_{j<k}\mathcal L_j(t)\mathcal L_k(t),
       \qquad C_z=(P_0+Q_0)^2 .
\]
For $\lambda>0$ define the following prediction
from the initial pair and one scalar,
\begin{equation}\label{e:radial-prediction}
 \begin{aligned}
      i&\in\arg\min_{j\ge0}(\lambda E_j+h_j t),\\
   \mathcal T(\lambda,t)
        &=\operatorname{sort}_{\uparrow}
          \big(\lambda(l_i k_i,k_i^2-l_i k_i,l_i^2-l_i k_i)
                                                      -\nu_i t\big),
 \end{aligned}
\end{equation}
where $\nu_i=k(A_i z)$. Consecutive lines meet
at $\lambda l_i k_i/p_i$, which increase by
factors bounded away from one by the update of
$(l_i,k_i)$ and $(P_i,Q_i)$. The adjacent triples
agree after sorting there, with least entry zero,
by substitution. In particular $\mathcal T$ is
nonnegative. Its pair products sum to $C_z\lambda t$.
The bound $|\mathcal T|\le C(\lambda+\sqrt{\lambda t})$
follows by minimizing the sum of the entries,
since $E_i\asymp1/p_i$. Thus $\mathcal T(0,t)=0$
gives continuity also at zero.

Use $\mathcal T_t=\mathcal T(\mathcal J(t)_+/C_z,t)$.
On $\mathcal I_m=[2^m,2^{m+1}]$, $m\ge0$, put
\begin{equation}\label{e:metric-oscillation}
   V_m=\operatorname{osc}_{\mathcal I_m}\mathcal J
       +\sup_{\mathcal I_m}
       \frac{(|\mathcal L|+|\mathcal T_t|)
                        |\mathcal L-\mathcal T_t|}{t}.
\end{equation}
Both terms can be read on a finite time interval.
The prediction uses the observed scalar at the
time in question, without knowing a limiting scale.

\begin{corollary}\label{c:sample-ordinary}
For the choice in Theorem~\ref{t:sharp-returns},
at $\sigma$ almost every transverse coordinate
\emph{every} prescribed angle has an uninterrupted
ordinary tail, with \eqref{e:peak-rates} and
\eqref{e:peak-rigid} for a finite positive $R$.
In particular one may prescribe countably many
transverse lines for this conclusion.
The exceptional transverse coordinates have Hausdorff
dimension at most $1+d_A$. On every prescribed disk
the conclusion holds on a hyperplane absolute
winning set with complement of dimension at most
one.

Write $B_{\rm exc}$ for the number of exits
failing the ordinary comparison of
Section~\ref{s:ordinarytail}, with fixed constants
in its exponential error. Then
\begin{equation}\label{e:sample-variation}
        \int\exp\left(c\sup_u\left(B_{\rm exc}
                          +\sum_{m\ge0} V_m\right)\right)
                                       \dd\sigma(y)<\infty .
\end{equation}
The same supremum is finite outside the stated
exceptional set of transverse coordinates.
As in Theorem~\ref{t:sharp-returns} we allow
upper integrals.
\end{corollary}

\begin{proof}
\smallskip
\noindent\textit{Exceptional transverse coordinates.}
Use all the tests \eqref{e:sample-rational} through
each fixed derivative order in the Fubini argument.
We first record the size of the discarded sets.
Write $n$ for the order of a test, including all
prefixes of length at most $n$. In
\eqref{e:sample-polynomial} one can also test the
smaller jet orders at the same time, by applying
the estimate at each order up to $C(n+1)$.
Take $T=n^B$ with $B$ a sufficiently large fixed
integer, ignoring finitely many initial $n$.
Both uses of \eqref{e:sample-ray} can be made
with $H=T$, decreasing the thresholds in the
ray tests only. The union of failures of these
ray tests, restricted to $u\in E_A$, is of the form
\[
              \mathcal E_n=\{(u,y):u\in E_A,\ (u,y)\in S_n\}.
\]
Here $S_n$ is semialgebraic with number and degrees
of the defining polynomials bounded by
$D_n=\exp(P(n))(1+T)^C$. Indeed after selecting
the modes only the inequalities in $(u,y)$ for
the polynomial approximations remain, on their
respective boxes. The polynomial $P$ is independent
of $B$. Write $B_n$ for the projection onto $y$.
At each $y$ the probability of $y\in B_n$ is at most
$D_n^C e^{-(1-d_A)T}$ by \eqref{e:sample-ray}.

For a planar set $B$ write $B(\rho)$ for its
$\rho$ neighbourhood in maximum norm. Then
\begin{equation}\label{e:sample-thickening}
       |B_n(\rho)|\le |B_n|+
                   D_n^C(1+|\log\rho|)\rho^{1-d_A}.
\end{equation}
Indeed thicken first in one coordinate. On each
parallel line the additional set is within $\rho$
of an endpoint of an interval or a point of a
fibre at some angle. These endpoints are roots
of the defining polynomials not identically zero
on that line at that angle. Use
Lemma~\ref{l:angle-roots} and integrate. The new
set still has the same form with $D_n$ raised to
a fixed power, since thickening at fixed $u$
eliminates only one real variable. Use the polynomial
elimination in Section~\ref{s:returns}. Repeat
for the second coordinate. At a fixed angle the
same estimate for $S_n(u)$ holds with error
$D_n^C\rho$, just counting the real roots.

Choose $B$ so large that $\log D_n=o(n^{B-1})$.
With probability one
\[
                  |B_n(e^{-T})|
                  \le e^{-(1-d_A)T+o(T)}
\]
eventually, by \eqref{e:sample-thickening} and
Markov's inequality with a factor $e^{\sqrt T}$.
Thus the limsup has dimension at most $1+d_A$
by covering with squares of side $e^{-T}$.
Simultaneously on every angle fibre, enlarging
instead by $\rho=e^{-(1-d_A)T}$ gives area at
most $e^{-(1-d_A)T+o(T)}$ by the fixed angle
estimate and $|S_n(u)|\le |B_n|$. Hence the
fibrewise limsup has dimension at most one.

It can also be avoided in the absolute game on
each disk. For game parameter $0<\beta<1/3$ the
boundary of $S_n(u)$ splits into $C_\beta D_n^C$
points and arcs each of which is a graph with
Lipschitz constant below $\beta/20$ after a rotation.
Use the same plane curve decomposition as in
Lemma~\ref{l:angle-roots}, cutting additionally
at a finite mesh of tangent slopes. The whole set
lies within $e^{-(1-d_A)T/3}$ of its boundary by
the area bound. At ball radius between
$e^{-(1-d_A)T/4}$ and $e^{-(1-d_A)T/5}$ each arc's
relevant neighbourhood therefore lies in a strip
of width $\beta/3$ times the radius. Group strips
by a finite mesh of directions and relative
offsets so that a single legal deletion covers
each group. Delete the largest group and repeat
with the remaining arcs. This takes at most
$C_\beta(1+\log D_n)$ turns. Start when the radius
first drops below the larger bound. There are
enough turns before reaching the smaller bound
or starting at the next $n$, since
$(n+1)^B-n^B\asymp n^{B-1}$. Countably many such
games may be played on disjoint arithmetic
progressions of turns, using $\beta$ to the power
of the respective gap as parameter in each.

Thus at every retained label all the indicated
tests hold with bounds $e^{P(i+1)}$ eventually
at each fixed derivative order. At every fixed
prefix nontrivial denominators and factors stay
nonzero, by inclusion in the lists at all later
$n$. We can use the preceding probability-one
conditions simultaneously in the choice by
Fubini.

\smallskip
\noindent\textit{Recovering the normal direction.}
Keep the original ratio field $U$ throughout and
write $u=U(0)$, using subscripts $u$ for partial
derivatives holding the other independent jets
fixed.
Since $p_i$ decreases geometrically up to fixed
factors, bounds $e^{s_i}$ with $s_i\ge0$,
$\sum p_i s_i<\infty$, are closed under fixed
products, bounded shifts of the index, and
accumulation of the exponents from the start.
We use $s_i$ for such exponents, increasing them
as needed. We track also a uniform estimate.
On the event \eqref{e:sample-rational} at threshold
$T$ for all prefixes, through the requisite fixed
derivative order, all these operations preserve
$\sum p_i s_i\le CT$. This bound holds for the
absolute errors in \eqref{e:sample-radial} and for
the logarithms of the active factors by the same
geometric summation there. On any fixed initial
list one can bound all log costs by $CT$ directly.
Use the first twist and swap reciprocals, then
\eqref{e:sample-twist-partial} and
\eqref{e:sample-rational} inductively for the
subsequent twist reciprocals, differentiating
the rational formulas for fixed orders.

Suppress the prime on $w'$ and write
\[
 B_1=\partial_{y'},\qquad
             \eta_i=B_{2,i}U,\qquad \alpha_i=B_{3,i}U .
\]
We first prove
\begin{equation}\label{e:sample-normal}
                      1/|\alpha_i|\le e^{s_i}.
\end{equation}
Consider a step $i\ge1$ with a swap $a$.
By \eqref{e:sample-twist-partial} and
\eqref{e:sample-radial}, the leading multiplier
for $F_i$ and its reciprocal are bounded by
$e^{s_i}$. Thus variation in $\partial_x^{2i}p_q$
moves $M_i$ and hence $q_{i+1}$ with derivative
of modulus at least $e^{-s_i}$. It moves $\eta_{i+1}$
by $-U_{y'}$ times this change. The reciprocal of
$U_{y'}$ costs $e^{L_i}$ by testing this independent
entry in \eqref{e:sample-rational}.
Equation \eqref{e:sample-rational} gives
$1/|\eta_{i+1}|\le e^{s_i}$.

There is a second variation keeping $M_i$ fixed
and moving $H_i$ by at least $e^{-s_i}$ in modulus.
Indeed start with
$z'x^{2i-1}/(2i-1)!$ in $p_q$. To order $2i$ the
momentum equations add $-x^{2i}/(2i)!$ in $p_\chi$
and zero in $p_w$. In the chain of highest derivatives
of \eqref{e:flag-chain} the differentiations up to
$F_i$ use $\partial_x-w_j\partial_{z'}$ on these
monomials. In fact at $b$ the two leading changes
of $q,\chi$ are in ratio $1:w_j$, and at $c$
the change of $k_b$ uses $B_3$. Hence the linear
term in the variation of $F_i$ is the same leading
multiplier times $z'+\lambda x$, with
$|\lambda|\le e^{s_i}$. Here the initial change
of $p_\chi$ adds only an $x$ term. By the first
variation we can set $\lambda=w_i$. The linear
form is now killed by $B_{3,i}$ and has derivative
one under $B_{2,i}$. This proves the claim by
the $c$ formula in \eqref{e:three-pulses}.

This variation fixes $q_{i+1},\chi_{i+1}$ and
changes $O_{i+1}$, hence $w_{i+1}$, with coefficients
bounded below by $e^{-s_i}$ by the active factor
bounds. Since $B_3$ is unchanged through $b$,
\[
       \alpha_{i+1}=\alpha_i-
                             (w_{i+1}-w_i)\eta_{i+1}.
\]
The second variation changes the left side by
at least $e^{-s_i}$. Thus \eqref{e:sample-rational}
gives \eqref{e:sample-normal} after the swap.
Between swaps $\alpha$ is unchanged, covering
all sufficiently late indices by bounded runs.

\smallskip
\noindent\textit{The remaining momenta.}
Put $\bar M_i=k_b$ before $c$ and
$J_i=b_{c,i}/F_i$. In formulas for the $i$th step
suppress indices on the frame and write $y'$ as $y$.
For a rational entry $H$ let
\[
       \dd_\perp H=\dd H-H_u\,\dd U
\]
in the spatial variables. Use a superscript $\perp$
for the part of a directional derivative using
$\dd_\perp$, and $F_i^\perp=D^\perp q-B_2^\perp\chi$.
For the triangular entries and $J_i$ such derivatives
cost $e^{s_i}$ by \eqref{e:sample-rational} and the
extra input jet. Now
\begin{equation}\label{e:sample-eliminate}
 \begin{aligned}
 F_i-F_i^\perp&=\alpha_i q_u-\eta_i(\chi_u-wq_u),\\
 M_i-\bar M_i&=B_3 J_i-2(\chi_y-wq_y)J_i,\\
 H_i-H_{i-1}&=-B_2 J_i+2 q_y J_i .
 \end{aligned}
\end{equation}
Multiply the second and third lines by $\eta_i$
and $\alpha_i$ respectively and add. The $J_{i,u}$
terms cancel. The coefficient of $2J_i$ becomes
\[
     \alpha_i q_y^\perp-\eta_i(\chi_y^\perp-wq_y^\perp)
                         + U_y(F_i-F_i^\perp).
\]
Thus $H_i-H_{i-1}$ is bounded by $e^{s_i}$
if $\bar M_i$ is so bounded.

At a swap $a$, $|O_i|\le e^{s_i}$ by the last
inequality of \eqref{e:sample-transfer}, and
$O_{i+1}$ is the active factor. Thus $H_i$ is
bounded by \eqref{e:sample-flags} at that step,
as is $\bar M_{i+1}=M_i+(w_{i+1}-w_i)H_i$.
Without a swap $\bar M_{i+1}=M_i$. Use
\eqref{e:sample-eliminate} and \eqref{e:sample-flags}
over the bounded runs to conclude that all
momenta cost $e^{s_i}$.

\smallskip
\noindent\textit{Higher derivatives.}
The same estimates hold for every fixed number
of spatial derivatives of the triangular data.
Here are details since the derivative normal to
a prescribed disk can enter the next curvature hit.
It suffices to bound partials in $u$.
Indeed \eqref{e:sample-rational} applied also to
the partials bounds any fixed further derivatives
in $Y$ by $e^{s_i}$ times the same estimates.
Differentiating the input jets spatially costs
$e^{L_i}$, also after fixed partials in $u$. Use
the extra independent jets and the first order
normal form for the remaining derivatives of
the tangential jets. Its coefficients have only
the original speed denominators.

Induct on the order $d\ge1$ in $u$, retaining
the maximum $B_i\ge1$ of the order $d$ derivatives
of the entries $q,\chi,w,p$ before hit $i$.
We show $B_{i+1}\le e^{s_i}B_i$, with $s_i$ using
only orders below $d$ and the preceding estimates.
In the second line of \eqref{e:sample-eliminate}
the coefficient of $J_{i,u}$ is $\alpha_i$.
Differentiate $d-1$ times to obtain the required
bound on $\partial_u^d J_i$, hence on
$\partial_u^d F_i$. For $J=b_{b,i}/M_i$ use
\[
 F_{i+1}-F_{i+1}^\perp=
    \alpha_i(q_u+J_u)
       -\eta_{i+1}(\chi_u+w_u J-wq_u)
\]
from the $b$ displacement. This gives the bound on
$\partial_u^d J$ and $\partial_u^d M_i$. In each
case the left and right sides apart from the
unknown use orders at most $d-1$ or one top
derivative of an incoming entry.

Now differentiate the sum with cancellation above
$d$ times. The mixed derivatives of $J_i$ in
$\dd_\perp J_i$ are controlled by the bound just
proved and \eqref{e:sample-rational} at order $d$.
Each product has at most one top derivative. Hence
$\partial_u^d H_i$ has the same estimate, and
\eqref{e:three-pulses} completes the step, including
the swap if present. This proves the induction by
accumulating $s_i$. The length derivatives obey the
same bounds by their linear recursion with logarithmic
shifts. The estimates hold also on undoing the
auxiliary relabelling and time shift. Indeed the
central derivative matrix of \eqref{e:radial-relabel}
is scalar, so triangular factorization keeps its
pivots at every step.

\smallskip
\noindent\textit{Comparing a whole band of heights.}
Restore the original labels and units. Write
$m_i=-\tfrac12\log C_i$ and
$\lambda_i=\max(c_0,R_i)$ with $R_i$ of
\eqref{e:sample-radial}. Choose $c_0>0$ small.
The lower bound for the three logarithms preceding
\eqref{e:dominant-derivatives} is uniform at late
indices, so only a bounded initial list is affected.
With $s_i\ge1$ as above we have
\begin{equation}\label{e:local-scale-errors}
 \begin{aligned}
 \ell_i &=
 \lambda_i(-l_i k_i,l_i k_i-k_i^2,l_i k_i-l_i^2)+O(s_i),\\
   |m_i-\lambda_i E_i|
       +E_i|\lambda_{i+1}-\lambda_i|&\le s_i,\qquad
                         \sum_i p_i s_i\le C T .
 \end{aligned}
\end{equation}
Here $\ell_i$ is the triple of intercepts, and
the first line follows by subtracting
the three logarithms in \eqref{e:sample-radial}.
The estimate uses the bounded variation of $I_i$
and allows any fixed number of shifts on the errors.
No time translation was made at the centre, and
the scalar change of labels costs bounded factors
in the lengths. The ratio $I_i/C_z$ uses the same
density factor above and below.

Let $F$ be any accessible pair with
$h_{i+1}<h_F\le h_i$. Write $Z_F(t)$ for its term
in the exact positive sum of \eqref{e:canonical-sums}.
For $F\ne A_i z$ we claim
\begin{equation}\label{e:other-height}
 Z_F(t)\le e^{-c\lambda_i E_i+C s_i}
             \max_{j=i,i+1} C_j e^{-2h_jt}
                                      \qquad (t\ge0).
\end{equation}
Indeed the relative row $\mu$ of the volume weight
is on a fixed finite list since $h_F\asymp h_i$.
Relative to the $i$th term the bound from
\eqref{e:extreme} is
\[
       \exp\{2(\mu-\mathbf1)(\ell_i+\nu_i t)+C s_i\}.
\]
Here only fixed orders of the estimates just proved
are needed. The entries of $\mu$ are positive
integers by the support and timelike norm. If
only the first exceeds one it must be three,
giving the ordinary successor. The two rows
$\mathbf1,(3,1,1)$ specify the two ordered pairs
uniquely, since the integral symmetries of
$P^2+PQ+Q^2$ permute $|P|,|Q|,|P+Q|$, as seen
from the six shortest dual vectors.
At $t=\lambda_i l_i k_i/p_i$ the first length
exponent is $O(s_i)$, while the other two are
\[
          -\lambda_i(k_i^2+l_i k_i/u_i),\qquad
          -\lambda_i(l_i^2+u_i l_i k_i)
\]
up to $O(s_i)$. The two adjacent terms agree
there within factors $e^{O(s_i)}$ by
\eqref{e:local-scale-errors}. This proves
\eqref{e:other-height} at this one time, hence
everywhere by the ordering of rates.

By \eqref{e:slow-term} an actual late mark is on
the ordinary path unless $p_i s_i\ge c$. If its
pair is $A_i z$ the adjacent squared determinants
have relative derivatives through the required
fixed orders bounded by $e^{s_i}$ by the length
estimates. Its depth is at least $c/p_i$ by
\eqref{e:depth-growth}. Thus if $p_i s_i$ is
small enough, the proof of
\eqref{e:ordinary-condition} applies to
\eqref{e:free-ratio} with the exact squares, using
\eqref{e:real-step} for their comparison at the
interior slice. Each band is visited by only
boundedly many waits, so $B_{\rm exc}\le CT$.
There is no permanence by \eqref{e:sharp-growth-test}.
The exterior rows have the same relative jet
bounds since the triangular changes to the
mixed eigenframe and their inverses cost
$e^{s_i}$ by the gap and momentum bounds.
This gives \eqref{e:peak-log-jet}, so the proof
of Theorem~\ref{t:peak-shape} gives
\eqref{e:peak-rates} and \eqref{e:peak-rigid}.

\smallskip
\noindent\textit{Summing the metric errors.}
At each sufficiently late time choose a largest
volume term $Z_F(t)$ and take $i=i(t)$ as in
\eqref{e:other-height}. This index is nondecreasing
by comparison of exponential rates. We have
\[
       -\log N(t)\asymp D_t\asymp p_i t,\qquad
                        |\mathcal L(t)|\le C p_i t.
\]
Indeed the proof of \eqref{e:canonical-sums}
retains just a fixed band about the most recent
mark, with the maximum comparable to $Z(t)$,
and we use \eqref{e:mark-size} and coframe
transport. Choose $j=i$ or $i+1$ giving the
larger adjacent term. Then
\begin{equation}\label{e:active-near}
 \begin{aligned}
     -\log N(t)&=m_j+h_j t+O(s_i),\\
        \lambda_i E_i&\le C(p_i t+s_i),\qquad
                   p_i t\le C(\lambda_i E_i+s_i).
 \end{aligned}
\end{equation}
The first line follows from \eqref{e:other-height},
giving also the first inequality. For the last
compare the maximum to the term at $i+2$,
using $h_F-h_{i+2}\ge c p_i$ and the global
upper bound on the volume coefficient at $F$.

First take $s_i\le\delta\lambda_i E_i$ for
a small fixed $\delta$. Then $t\asymp\lambda_i E_i^2$.
We show
\[
         |\mathcal L(t)-\mathcal T(\lambda_i,t)|
                                             \le C s_i .
\]
As in the proof of \eqref{e:peak-rigid}, the
cofactor tensor dominates the three exterior
terms at $j$ up to a constant. Their determinant
is comparable to the full determinant up to
$e^{O(s_i)}$ by \eqref{e:active-near}. Thus in
either direction comparison costs at most this
factor. The unit triangular changes to the
eigenframe and back also cost $e^{O(s_i)}$.
Consequently the logarithmic lengths agree to
$O(s_i)$ with the sorted triple at $j$ in
\eqref{e:radial-prediction}, using
\eqref{e:local-scale-errors}. Comparing the
$j$th volume term with its neighbours shows
that $t$ is within $C s_i/p_i$ of the closed
interval where $j$ minimizes the ideal lines.
Indeed each difference of slopes is comparable
to $p_i$. Since consecutive meeting times are
separated by a fixed fraction of their sizes,
the change to the minimizing triple costs only
$O(s_i)$ by continuity and the slopes there.

Taking pair products gives
$|\mathcal J(t)-C_z\lambda_i|\le C p_i s_i$.
We may replace $\lambda_i$ by $\mathcal J(t)_+/C_z$
in the prediction at the same error $O(s_i)$
in the lengths. On this range the slopes in
$\lambda$ are $O(E_i)$ since the minimizing
indices are within bounded distance of $i$.
Thus the second quantity in
\eqref{e:metric-oscillation} costs $C p_i s_i$
on this band. The times concerned meet only
boundedly many dyadic intervals.

On the remaining bands $\lambda_i\le C p_i s_i$
and $p_i t\le C s_i$. Both $|\mathcal J(t)|$
and the metric error in \eqref{e:metric-oscillation}
are at most $C p_i^2 t$ by the size bound on
$\mathcal T$. Their suprema on dyadic intervals,
restricted to the band, sum to at most $C p_i s_i$.
To estimate the oscillations on all intervals
subtract from $\mathcal J$ the step function
$C_z\lambda_{i(t)}$ with value replaced by zero
on these remaining bands. Its variation is at
most $CT$ by \eqref{e:local-scale-errors},
including the replacements. The suprema of
the remaining errors sum to at most $CT$ by
the band estimates. The bounded initial time
interval costs a constant. This proves
$\sum V_m\le CT$.

All these bounds require only one fixed derivative
order in the tests. At each transverse coordinate
they hold simultaneously in $u$ except with
probability $Ce^{-cT}$. Integrating the resulting
exponential moment of the least admissible integer
$T$ in the Fubini choice proves
\eqref{e:sample-variation}. Outside the exceptional
sets constructed above a common $T$ for these
orders exists by increasing the polynomial in
\eqref{e:sample-rational} to include the factor $n^B$.
\end{proof}

\subsection{Analytic perturbations in the vacuum neighbourhood}

The initial vertex construction gave a large
complex coordinate ball for one reference datum.
To move through a neighbourhood one can continue
a determinant of the observation map from this
datum. This gives one distribution of perturbations
for analytic data of arbitrary width and even for
some data with no analytic extension.

\begin{theorem}\label{t:analytic-density}
Use either kernel chart \eqref{e:linear-kernel},
with or without prescribing the trace, on a small
neighbourhood of zero. There is a probability
on a compact set of analytic kernel directions
$\xi$, as small in any prescribed finite order
as desired, with the following property.
At every $h$ in a smaller neighbourhood satisfying
\begin{equation}\label{e:probe-background}
     |\widehat h(j)|\le C
       \exp\!\left(-\frac{c|j|}{\log^\alpha(2+|j|)}\right)
\end{equation}
for some $c,C>0$ and a sufficiently small fixed
$\alpha>0$,
almost surely $\Phi(h+\xi)$ has $E$ empty and
satisfies \eqref{e:sharp-returns} and
Corollary~\ref{c:sample-ordinary} for the given
$\varpi$, using the exact squares. For analytic
$h$ the estimate \eqref{e:sharp-family} holds
for families through the resulting datum as in
Theorem~\ref{t:sharp-returns}.
In particular such analytic data
are dense in the corresponding smooth neighbourhood.
\end{theorem}

\begin{proof}
Use $\Pi(\mathfrak d_0+h+w)$ for the Fourier
variations in the proof of
Theorem~\ref{t:sharp-returns}. Take $\epsilon$
small there and for the prescribed finite order.
Then $\xi=\mathcal K w$ gives the required
distribution by \eqref{e:linear-kernel}. Its
support is compact with a common analytic width
by the exponential mode bounds and translation
of the linear projection.
We verify the polynomial test
\eqref{e:sample-polynomial}. The changes needed
concern only the input of that test, since the
recursions following it are on free jets.

\smallskip
\noindent\textit{Clearing the initial denominators.}
Take the exact squares for the original pair
in volume one labels at the observation. Denote
them by $Z_0=D^2$, $Y_j=S_j^{\otimes2}$, $1\le j\le3$,
where $D,S_j$ are the principal determinant and
rows times determinant. Even where the frame
cannot be recovered these squares are defined by
\eqref{e:coefficient-jets}, agreeing with
\eqref{e:infinite-volume} for analytic inputs.
Use the initial axes
of the observation and put
\[
       b=Z_0 (Y_1)_{11}\big[
       (Y_1)_{11}(Y_2)_{22}+(Y_1)_{22}(Y_2)_{11}
                                  -2(Y_1)_{12}(Y_2)_{12}\big].
\]
At the reference datum $b$ is bounded below on the
vertex pieces. At $b\ne0$ the jet entries $Y_m$
of \eqref{e:vertex-jets} can be recovered as before.
More precisely, using $\mathcal Y_m$ for that jet
map here to distinguish it from the three squares,
the products
\begin{equation}\label{e:cleared-observation}
          \mathcal G_m=b^{C_1(m+1)}\mathcal Y_m
\end{equation}
extend without principal denominators for a fixed
integer $C_1$.

Indeed when $Z_0>0$ the three row squares are
$Y_j/Z_0$ by division, with determinant square
$Z_0$ by polynomial continuation. The triangular
entries are ratios from the first one and two
rows, with respective denominators the first
entry and the leading two by two minor. Multiply
by those denominators above and below to use
the squares, and use the squares of the pivots
for the lengths. The mixed matrix is obtained by
conjugating the diagonal velocity, using the
inverse frame by cofactors. Multiplying both
numerator and denominator by its determinant
again gives expressions in row squares. These
formulas recover the momenta as well. The radial
relabelling has a central derivative that is a
scalar near one. For the length derivatives the
time translation uses just
$\log |D(x)/D(0)|$ divided by the velocity trace,
up to sign. Hence only logarithmic derivatives
are needed. Differentiating costs at most a
linear increase in denominator powers. This
proves \eqref{e:cleared-observation}. At $b\ne0$
the recovered jet satisfies the free constraints
and gives all returned coefficients by composition
of the signed formulas.

\smallskip
\noindent\textit{Analytic approximation of the observation.}
Take $\alpha$ so small that $\alpha K<1$ for the
exponents of Lemma~\ref{l:parameter-radius} and
Theorem~\ref{t:width-zeros}. For large dyadic $Y$
truncate $h$ at frequency
$\lceil Y\log^\alpha Y\rceil$ to obtain $h_Y$,
and write
\[
     d_Y=\Pi(\mathfrak d_0+h_Y+w),\qquad
                      d=\Pi(\mathfrak d_0+h+w).
\]
They have distance $O(e^{-cY})$ in the low norm.
All real data have common Gevrey bounds of order
two, and $d_Y$ satisfies \eqref{e:strip-bound}
with width $c(\log Y)^{-\alpha}$. Indeed the
truncated inputs have these bounds by summing
the coefficients, and the projection preserves
them by translation as in Section~\ref{s:strips}.
On this strip the complex shifts of the inputs
differ from the unshifted ones by $o(1)$ in the
fixed low norm by dominated convergence. Thus
the strip norm bound can be taken independent
of $h$ for $Y$ sufficiently large depending on
$h$. This supplies \eqref{e:width} and
\eqref{e:radius-root}, so the coefficients for
$d$ have the meaning of Theorem~\ref{t:width-zeros}.

We record estimates on $b,\mathcal G_m$ which
apply also to the affine segments below. For
the approximating input the functions are
holomorphic in the sampling variables $t$ near
the real cube on polydisks of radius
\begin{equation}\label{e:probe-radius}
      r_Y=c(\log Y)^{-\alpha K},\qquad
      \log^+\|(b,\mathcal G_m)\|
                         \le P(m+1+\log\log Y).
\end{equation}
Here and below the polynomials can depend on
the fixed background. For each real line of
unit direction in maximum norm the initial
strip bound holds jointly on a parameter disk
of fixed radius by the choice of amplitudes.
Use Lemma~\ref{l:parameter-radius}. Each term
of \eqref{e:cleared-observation} costs at most
$C(m+1)$ factors and derivatives with logarithmic
combinatorial cost polynomial in $m$.
The radii pass to polydisks by polarization as
in the lemma, independently of the number of modes.
On real inputs the Gevrey bounds in $(u,y)$
of the polynomial approximation argument following
\eqref{e:sample-polynomial} hold uniformly in $Y$
by Section~\ref{s:radius}.

For $Y$ larger than a fixed polynomial in $m$,
on the real cube one has
\begin{equation}\label{e:probe-approximation}
       |(b,\mathcal G_m)[d_Y]-(b,\mathcal G_m)[d]|
                                               \le e^{-cY}.
\end{equation}
Indeed at order zero use \eqref{e:fixed-angle}
and \eqref{e:coefficient-continuity} for the
positions, velocities and exact squares. To
compare through order $m$ take Taylor polynomials
in the angle and transverse coordinates on boxes
of side $r=e^{-c_1Y/(4m+4)}$, with $c_1$ below
the preceding error exponent. At degree $4m+4$
their remainders are at most $e^{-c_1Y/2}$ by
the common Gevrey bounds. Interpolate in each
coordinate on the product with the prescribed
angle set, at $4m+5$ points separated after
rescaling by at least $c(m+1)^{-C}$, using the
regular angle measure. This recovers the first
$m$ derivatives at cost $e^{O((m+1)\log(m+2))}r^{-m}$.
The changes back to ambient label derivatives
and the cleared formulas cost another $e^{P(m)}$.
This proves \eqref{e:probe-approximation}.
The same estimates compare two analytic inputs
here whose low norm distance is $O(e^{-cY})$.

\smallskip
\noindent\textit{Continuing the rank bound.}
For each minor take
\[
          \Delta=b^{1+(C_1(m+1)+1)d_m'}\,
                         \det\partial_{t'}\mathcal Y_m ,
\]
where $t'$ denotes its $d_m'$ variables.
This is analytic also at $b=0$, with a factor
$b$ remaining. At zero background a minor in
the initial list has real supremum at least
$e^{-P(m)}$ as proved above. This proof applies
to either projection since both fix the formal
variations of prescribed trace. The same lower
bound holds for its $\Delta$, also conditioned
on arbitrary higher modes, since $b$ stays away
from zero there.

We claim that at any real $t$, for $Y$ larger
than a fixed polynomial in $m$, some
such $\Delta$ for $d_Y$ has a Taylor coefficient
through order $P(m)$ of modulus at least $e^{-P(m)}$.
The same polynomial number of variables suffices
for all these $Y$.

To see this start at a dyadic $Z$ comparable
to a sufficiently large polynomial in $m$.
Choose $t^*$ giving the preceding lower bound at
zero background, changing only the initial list
of modes. For $Y\ge Z$ read $\Delta$ at
\begin{equation}\label{e:probe-segment}
           h_Y-s h_Z,\qquad t+s(t^*-t),
                                \qquad 0\le s\le1.
\end{equation}
The first entry is the background before adding
the Fourier perturbation. The real inputs stay
in the chart since the truncations converge in
the low norm. The common strip and Gevrey bounds
above apply also with this extra parameter,
using a fixed complex width in $s$ for the
initial data. Thus \eqref{e:probe-radius} applies
to $\Delta$ on this segment too by Cauchy estimates.

At $Y=Z$ the value for $s=1$ has the lower bound.
Propagate it to a real interval of radius
$r_Z/100$ at zero by \eqref{e:analytic-interpolation}
on $O(1/r_Z)$ overlapping intervals. Taylor
truncation there gives a coefficient at zero with
both its order and the negative logarithm of its
modulus bounded above by
\[
          e^{C/r_Z} P(m+1+\log\log Z)\le Z^{1/4}.
\]
The last inequality holds by $\alpha K<1$,
taking $Z$ a sufficiently large polynomial.
This same coefficient retains half its lower
bound for every dyadic $Y\ge Z$. Indeed on
doubling $Y$ along \eqref{e:probe-segment}
the cleared functions differ by $O(e^{-cY})$
on the reals by \eqref{e:probe-approximation}.
This persists for their first sampling derivatives
with a smaller exponent by finite differences
and the second derivative bound in
\eqref{e:probe-radius}. Thus it holds for the
determinants $\Delta$ too. The two constants
theorem on half disks about zero gives the same
comparison with a reduced exponent on
$|s|\le c r_Y$, allowing the real segment to
extend slightly past zero. Cauchy estimates cost
at most $(C/r_Y)^{Z^{1/4}}$, proving the claim
by summation.

The direction in \eqref{e:probe-segment} uses
only the modes through $P(m)$, including those
of $h_Z$. Expressing it in the $t$ coordinates
costs at most $e^{P(m)}$ because $Z$ is polynomial
in $m$. Expanding the directional derivative
therefore gives the asserted Taylor coefficient
in sampling variables. This proof places no
restriction on the remaining modes.

\smallskip
\noindent\textit{Testing the approximations.}
Use $N$ a sufficiently large multiple of $TD$
times a sufficiently large polynomial in $m$,
where $D\ge2$ bounds the degrees in the second
test of \eqref{e:sample-polynomial}. Use dyadic
$N^2\le Y<2N^2$, so $Y\ge Z$. The polynomial
approximations in that proof apply to the cleared
functions and $\Delta$ of $d_Y$ at error $e^{-N}$.
Indeed subdivide the sampling cube into boxes
of side $r_Y/100$ for the Chebyshev interpolation.
In $l$ variables this uses at most
$(C/r_Y)^l\le e^{P(m)}N$ boxes, since $l$ is
polynomial in $m$. The interpolation error
estimate still applies within $N^{-4}$ of the
real boxes. The extra logarithmic costs in
\eqref{e:probe-radius} are absorbed by enlarging
the polynomials in the thresholds, since
$\log D\le P(m)$.

In the first ray test use the Taylor coefficient
of $\Delta$ just obtained at each point.
This gives $|\Delta|\ge e^{-TP(m)}$ for some
minor outside the discarded set. The remaining
factor $b$ in $\Delta$ forces $|b|\ge e^{-TP(m)}$
and the minor has a lower bound of the same
form. Thus on a complex ball of radius
$e^{-TP(m)}$ the jet map and its first two
derivatives cost at most $e^{TP(m)}$ and the
local inverse estimate still applies.
In the second test use
\[
        b^{C_1(m+1)D} Q(u,\mathcal G_m/b^{C_1(m+1)}).
\]
The added factor and its inverse cost at most
$e^{T D P(m)}$ on the small ball. This preserves
the Taylor coefficient lower bound with a larger
polynomial by the same Cauchy estimate, and the
logarithmic derivative of the factor costs at
most $e^{TP(m)}$. The expression is polynomial
in the cleared inputs. Hence the same ray tests
give \eqref{e:sample-polynomial} at $d_Y$,
including a lower bound $e^{-TD P(m)}$ for the
normalized nonzero polynomials. By
\eqref{e:probe-approximation} the jet values
differ at $d$ by at most $e^{-cY/2}$, since the
principal denominators now cost $e^{TP(m)}$.
Evaluating a normalized polynomial or its first
partials on the jets costs at most $e^{TD P(m)}$
also in Lipschitz norm. Thus the estimates hold
at $d$, enlarging the thresholds, with the same
semialgebraic tests for the discarded sets.

The bound on $b$ at the first order bounds the
initial lengths by $CT$ outside the discarded
event, including the central volume factor.
The input jets cost $e^{TP(m)}$ at each order.
Thus all the subsequent estimates
of Theorem~\ref{t:sharp-returns} and
Corollary~\ref{c:sample-ordinary} apply. In
particular the nonzero weights on common
transverse lines give $E$ empty.

The auxiliary variables in the jet test can
be integrated out since the assertions concern
only the physical data.

Finally the projection preserves smooth convergence
by translation and differentiation of the implicit
equations. Analytic inputs are dense among smooth
ones by Fourier truncation. Projecting and using
arbitrarily small perturbations proves the last
assertion.
\end{proof}

\subsection{Translating a family of initial data}

A single perturbation can also be used along a
family of backgrounds. In this assertion the
family is fixed before taking the perturbation.

\begin{corollary}\label{c:translated-family}
Let $h(s)$ take values in the smaller neighbourhood
of Theorem~\ref{t:analytic-density} for $s$ in
an open subset of $\mathbb R^k$, $k\ge1$.
Assume that the Fourier coefficients are locally
holomorphic in $s$ with \eqref{e:probe-background}
on common complex neighbourhoods. For almost
every $\xi$ of that theorem its conclusions
hold at $\Phi(h(s)+\xi)$ for all $s$ outside
a set of Hausdorff dimension at most $k-1+d_A$.

On each of any prescribed countable set of
angle disks the ordinary tail conclusion and
the estimates \eqref{e:sharp-returns} and
\eqref{e:sample-variation} at that angle hold
outside a parameter set of dimension at most
$k-1$, allowing constants depending on the disk.
In the joint coordinates $(s,y)$ the positions
where the ordinary tail with finite positive $R$
fails for at least one angle have dimension at
most $k+1+d_A$. At every fixed angle the
corresponding joint bound is $k+1$.
\end{corollary}

\begin{proof}
Use compact parameter boxes with margins.
The constants in the preceding proof are
uniform there. Include $s$ in the Chebyshev
interpolation with the same radii
\eqref{e:probe-radius}. Indeed the initial
strip bound still holds jointly in these
variables and the perturbations. All polynomial
tests \eqref{e:sample-ray} thus use polynomials
also in $s$. Only the sampling variables are
randomized.

As in the proof of Corollary~\ref{c:sample-ordinary}
take the lists through order $n$, using the
fixed jet orders needed for the conclusions.
Use threshold $H=T(n+1)^B$ in the ray tests
for positive integers $n,T$, with $B$ sufficiently
large. The further losses in the logarithmic
derivative bounds are polynomial in $n$, so the
summed estimates still cost $CT$ whenever all
tests pass at $T$. Put $\eta=1-d_A$ for the
simultaneous test and $\eta=1$ for a test at
one prescribed angle. For a given sample let
$D_{n,T}$ be the set of $(s,y)$ discarded at
some tested angle. Then
\[
   \Pr((s,y)\in D_{n,T})\le e^{-\eta H+o(H)}.
\]
In fact in \eqref{e:sample-ray} the losses are
polynomial in the number and degrees of the
polynomials and $1+H$. For one angle simply count
roots. The logarithms of these costs are
$O(P(n)+\log(1+H))=o(H)$, with $P$ independent
of $B$.

Thickening $D_{n,T}$ in the parameter coordinates
by $r$ adds volume at most
$e^{o(H)}(1+|\log r|)r^\eta$ on each fixed
$y$ section by the coordinate argument of
\eqref{e:sample-thickening}. Write $D^s_{n,T}(r)$
for this enlargement. Integrate first over $s$
and then against the transverse marginal plus
area $\sigma$. Markov's inequality with loss
$e^{\sqrt H}$ gives almost surely for all large
$H$
\[
     \int {\bf1}_{D^s_{n,T}(e^{-H})}\,
                   \dd s\,\dd\sigma(y)\le e^{-\eta H+o(H)}.
\]
Indeed the probabilities are summable over the
two integers. If the discarded set in $y$ at a
parameter has $\sigma$ measure greater than
$e^{-\epsilon H}$, so does the enlarged set
at all parameters within $e^{-H}$. Thus the
former parameters are covered by
$e^{(k-\eta+\epsilon)H+o(H)}$ balls of that
radius. Taking the limsup and then intersecting
over $\epsilon=1/j$, we see that outside dimension
$k-\eta$ there is an $\epsilon>0$ for which
the discarded measures are at most
$e^{-\epsilon H}$ for all large $H$.

Sum over $n$ to obtain the exponential moments.
At $T=1$ thicken in $y$ by $e^{-\epsilon H/\eta}$
to obtain dimension at most $2-\eta$ for the
transverse exceptions. For a fixed angle the
area bound still holds, and now the thickening
cost is linear in the radius up to $e^{o(H)}$,
giving dimension one. The same arc strategy
applies since $\log D_n=o(n^{B-1})$ in the
notation of \eqref{e:sample-thickening}.
This proves the parameter assertions, using
countable intersection for the prescribed disks.

Finally at $T=1$ thicken in $(s,y)$ together
in the simultaneous test. The same calculation
gives almost surely joint volume at most
$e^{-(1-d_A)H+o(H)}$ at radius $e^{-H}$,
proving the first joint bound. This volume bound
without enlargement holds on each angle fibre.
Enlarging there by $e^{-(1-d_A)H}$ costs only
the same order by counting endpoints. This gives
the second joint bound at all angles with the
same sample.
\end{proof}

\subsection{Long intervals for smooth data}

The metric estimate has a consequence for typical
smooth data. One can prescribe both the length
of an interval as a function of its starting time
and an arbitrarily slow loss in the accumulated
error. Use the finite observations
\[
                  V^{(n)}=\sum_{0\le m<n} V_m
\]
of \eqref{e:metric-oscillation}.

\begin{theorem}\label{t:metric-intervals}
Work on compact inner products as in
Theorem~\ref{t:sharp-returns}.
Fix $\Psi(n)\to\infty$, integers $\mathcal H(n)\ge n$
and a probability on transverse coordinates.
In either neighbourhood
of Theorem~\ref{t:analytic-density}, for a residual
set of smooth data in the smooth topology there
are integers $n_j\to\infty$ such that
\begin{equation}\label{e:metric-intervals}
             \sup_u V^{(\mathcal H(n_j))}(u,y)
                                      =o(\Psi(n_j)).
\end{equation}
This holds for almost every $y$ for the prescribed
probability and off a set of dimension at most
$1+d_A$. At each fixed angle the estimate without
the supremum holds on a hyperplane absolute winning
set with complement of dimension at most one.
The same sequence works throughout and may be
taken in any prescribed unbounded set of integers.
One can also require, for each $c>0$,
\[
    \int\exp\left(c\sup_u V^{(\mathcal H(n_j))}(u,y)/
                    \Psi(n_j)\right)\,\dd\sigma_0(y)\longrightarrow1
\]
for the prescribed probability $\sigma_0$.
These statements hold also for a residual set in
any sufficiently high fixed Sobolev topology.

For the smooth data, at the stated transverse
coordinates the lapse satisfies
\begin{equation}\label{e:metric-lapse}
       \frac{\log(-\log N(t))}{\log t}\longrightarrow\frac12
           \qquad (2^{n_j}\le t\le2^{\mathcal H(n_j)},
                                    \quad j\to\infty)
\end{equation}
uniformly in the angle. In particular all these
positions have infinitely many exits.
\end{theorem}

\begin{proof}
For fixed $n$, $V^{(n)}$ is continuous in the
data and $(u,y)$ on the prescribed compact
products. Indeed \eqref{e:fixed-angle} and its
proof give continuity of the position and lifted
pair, and finite time continuous dependence
applies in the interior charts. The branches
in \eqref{e:radial-prediction} through any
fixed length are locally fixed, and the bound
at $\lambda=0$ is uniform.

Take a datum from the dense family of
Theorem~\ref{t:analytic-density} for this probability.
In the proof of Corollary~\ref{c:sample-ordinary}
use just the fixed orders needed in
\eqref{e:sample-variation}. Outside
$\bigcup_{l\ge l_0}\mathcal E_l$ the bound for
$\sum V_m$ is uniform for each sufficiently large
$l_0$. Indeed the tests at $l_0$ include all
earlier orders and the later ones have only
the extra polynomial factor $l^B$. For a given
$j\ge2$, choose $l_0$ so large that the projection
of this union onto the transverse disk has a cover
of cost less than $2^{-j}$ in dimension
$1+d_A+1/j$, and each fibre a cover of the same
cost in dimension $1+1/j$. These are the summable
covers from \eqref{e:sample-thickening}. We will
also increase $l_0$ for the disk games below.

Choose $n\ge j$ in the specified set so large that
$V^{(\mathcal H(n))}<\Psi(n)/j$ uniformly off this
union, with a strict margin. Also require the
displayed integral at this $n$ and $c=j$ to be
less than $1+2^{-j}$. This follows by dominated
convergence from \eqref{e:sample-variation}.
Both strict bounds persist in an open neighbourhood
with the same excluded sets, by uniform continuity
at this finite observation. Such neighbourhoods
give an open dense set for each $j$. In the
Sobolev topology use also the density of smooth
data by projection in \eqref{e:linear-kernel}.

Take the intersection and one choice of the
neighbourhood for each $j$. The integral estimate
and summability give the assertions for the
probability. Outside the limsup of the projected
covers we obtain \eqref{e:metric-intervals}, and
the fixed angle covers give the sharper dimension
there. One can pass to a strictly increasing
subsequence.

For completeness the choices of $l_0$ can
ensure the winning assertion on every disk.
Reserve the turns $2^{j-1}(2a+1)$, $a\ge0$, for
the $j$th union at fixed angle. With game
parameter $\beta$ use the arc strategy following
\eqref{e:sample-thickening} on these turns with
parameter $\beta^{2^j}$. Each move is legal and
the ball radius decreases by at most the reciprocal
factor between reserved turns. For the $j$th
choice take $l_0$ large enough for this strategy
at every $l\ge l_0$ for $\beta\ge1/j$, using
the smaller parameter $j^{-2^j}$, and such that
the first starting radius is below
$j^{-2^{j+1}}$. This is possible by
$\log D_l=o(l^{B-1})$ for that choice.
For any fixed initial radius and $\beta$, all
sufficiently late $j$ thus start in time and
avoid their entire unions. This excludes the
fibrewise limsup.

Finally take $\min(\Psi(n),\log(n+2))$ in the
construction. From \eqref{e:metric-oscillation}
we obtain on $1\le t\le2^n$
\[
         |\mathcal L(t)|^2/t\le C(1+V^{(n)}) .
\]
Indeed $|\mathcal J(t)|\le C+V^{(n)}$ and also
$|\mathcal J(t)|\le Ct$ by bounded velocities,
so the size bound on $\mathcal T_t$ suffices.
This gives the upper rate in \eqref{e:metric-lapse}
since $-\log N=\sum\mathcal L_i+O(1)$. For the
lower rate apply \eqref{e:time-depth} with every
$\zeta<1/2$. Indeed for smooth data iterate
\eqref{e:compact-time-depth} with $B$ large enough
that $c\sqrt B>B^\zeta$ and use the integrated
trace bound $-\log N(t)\asymp D_t$.
\end{proof}

\subsection{A last spectrum at a prescribed position}

How large a departure from the square root law
can occur at one position? With only finitely
many derivatives controlled, even the spectrum
at which the oscillations stop can be prescribed
arbitrarily far down the ordinary sequence.

\begin{theorem}\label{t:prescribed-termination}
In either neighbourhood of Theorem~\ref{t:analytic-density}
fix an interior transverse coordinate $y$ of a vertex
box and any prescribed angle $u$ in its cylinder.
In every nonempty smooth open set and for each sufficiently
large $i$ there are smooth data with final ordered
spectrum $k(A_i z)$ at that position. Here $z$ uses
the incident speed of the new datum.
Consequently on a residual set in the smooth topology,
\begin{equation}\label{e:rough-upper}
             \limsup_{t\to\infty}
                        \frac{-\log N(t)}{\sqrt t}=\infty
\end{equation}
at this position. The same residual set can be used
for any countable list of prescribed positions,
and then also for a residual set of positions
in each product of a cylinder and disk.
\end{theorem}

We first describe the perturbations. The derivatives
that enter a distant determinant for the first time
can be changed at very small cost on a late slice.
We need the cost on returning to the initial slice as
well. Allow a variable initial lapse near one
and keep the density $\alpha$ fixed.
The estimates of Sections~\ref{s:exits}--\ref{s:deep}
and \eqref{e:fixed-angle} apply with this convention.
Indeed the initial changes to $W,D$ and their words
are smooth in the data and lapse, and all the subsequent
equations use \eqref{e:transport}.

At a mark of depth $H$ translate the free coframe and
velocities back to zero in fixed original labels of
density one. At an ordinary index $b$ within bounded
distance of the current count use the signed
continuation to $A_b$ as in Section~\ref{s:levels}.
Whenever its determinant is nonzero this gives
a free jet there, called the reading at $b$.
In upper triangular coordinates $(y',z',x)$ use
\eqref{e:vertex-jets} with the function $\sum\ell$
also prescribed. At any fixed order the estimates
below allow errors $e^{-MH}$ for any fixed $M$.
We specify the finite orders before taking $H$ large.
Thus the inverse expansion can always be taken further
so that the reading satisfies the free constraints in
these jets. Indeed by Section~\ref{s:terminalrows}
the defects are arbitrarily small in this exponential
scale. Project the velocity to the null cone and use
the three momentum pivots of \eqref{e:vertex-jets}.

\begin{lemma}\label{l:late-change}
Fix a high finite order $r$, bounds on the distance
above and an integer $m\ge0$. Suppose the determinant
and both triangular pivots at $b$ have modulus at
least $e^{-C_*H}$ for a fixed $C_*$.
For a sufficiently large fixed integer $K$ one can
vary the $p_q$ entries of the reading at $b$
in orders
\begin{equation}\label{e:late-change}
        2K-1\le\beta_x\le|\beta|\le 2K+m,\qquad
              |\Delta\partial^\beta p_q|\le e^{c K H}
\end{equation}
independently, with the other prescribed jets fixed
through these orders. The changes are achieved to
error $e^{-MH}$, for any $M$ chosen after $K$.
The position $(u,y)$ is held fixed. The changes
in the original data and initial lapse cost at most
$e^{-c K H}$ in $C^r$, with $c>0$ independent of
$K,M$. They can be made continuously in all the
indicated variations.

The assertion holds at sufficiently late marks
of a fixed smooth datum. It holds successively
for the same $K,M$ at marks increasing in depth by
at least a sufficiently large fixed factor depending
only on the low order geometry. In this
case start with the uniform margins for the low
orders, and with a fixed smooth datum before the
first change. One may compare any fixed lists at
consecutive marks of bounded depth ratio, from
just after one change to just before the next,
to error $e^{-MH}$ at any fixed order, for $H$
the earlier depth.
\end{lemma}

\begin{proof}
\textit{The scale of a change.}
Use the ordinary coordinates and units of the
mark in Section~\ref{s:word-gain}. We will use
there, for the original labels $x_0$,
\begin{equation}\label{e:late-labels}
         |\partial^j x_0|\le e^{-\gamma j H},\qquad j\ge1 ,
\end{equation}
through any specified finite order, with $\gamma>0$
fixed before that order. Indeed each slot of an
optical word on $x_0$ gives $-\cG(k)$ by time
commutation. All other terms have a positive word
on $k$ and a shorter positive word on $x_0$.
Thus the words stay bounded successively by the
same waiting contraction and bounded transition
cost as in Proposition~\ref{p:deep}. For fixed
orders the contractions absorb the unit changes.
On the long waiting interior before the mark,
insert the weights of \eqref{e:linear-orders}.
They split exactly between the two factors of
every source, giving the stated rate after radial
integration and the density change.

Translate the varied free jet from $b$ back to
the mark, using its actual reading as the unvaried
jet. Use a fixed number of extra orders on either
side, covering the losses in both directions. The
other independent jets can be kept fixed also in
these extra orders. In fixed labels the change
starts at order $2K-O(1)$ and, through $2K+O(1)$,
has size at most
\[
                      \exp((cK+C)H)
\]
with $C$ independent of $K$, taking $H$ large
after $K$. To see this, the first order momentum
equations recover the unknown jets by integrations
in $x$. Since $p_q$ enters differentiated only
in the $B_2$ direction, the changes in the dependent
entries are divisible by $x^{2K-1}$ in the centred
Taylor series. Thus only boundedly many integrations
are used through the stated range. In every varied
monomial of the ensuing signed row and coordinate
changes, at most a bounded number of derivatives
remain for the background factors. These factors
and the endpoint inverses cost $e^{CH}$.
Indeed use the pivot bounds and
\eqref{e:late-labels} with the inverse of the
first derivative bounded by $e^{CH}$, by
\eqref{e:transport} and the total length.
Here the paths and the coefficients of the
time translation in local units have bounded length
and size $O(H)$ respectively. Binomial factors
depending on $K$ are absorbed by taking $H$ large.

In passing to the ordinary coordinates of the
mark each derivative on the varied jet requires
at least one derivative of the label map. The
constant changes of units and the matrices acting
on the tensor indices cost $e^{CH}$ in the
bounded extra orders. Hence by
\eqref{e:late-labels} the changes in the marked
free data through the required range satisfy
\[
          |\Delta\partial^j f|\le e^{-\gamma' jH},
         \qquad \Delta\partial^j f=0\quad(j<2K-C)
\]
for some $\gamma'>0$, taking $c$ small. Here
$f$ is expressed at the mark time.
Extend these jets to any higher finite order
in the ordinary coordinates using the same
free constraint equations, now with bounded
pivots, keeping the remaining higher independent
entries fixed. The decay holds for the free data
with a smaller exponent since the total differential
order in momentum is one and in the scalar
constraint zero.
The extended jet agrees with the prescribed
one at $b$ in the required orders by composition.

\smallskip
\noindent\textit{An exact vacuum change.}
Take Taylor polynomials to sufficiently high
order on a fixed large cube at the mark. Use
the forward expansion of Section~\ref{s:polynomials}
on the varied free data. The inverse at the
centre recovers the prescribed jet and the
constraint error throughout the cube is as small
as $e^{-M' H}$ in any fixed order, for $M'$ as
large as required. Indeed the Taylor errors in
the free constraints contain arbitrarily high
total spatial degree, and the same is true in
the composition and the constraint identity of
Section~\ref{s:terminalrows} after the prescribed
low orders have cancelled. All divisors used are
bounded at sufficiently late marks for the
chosen orders. The unvaried construction recovers
the actual data on the cube to the same accuracy
by \eqref{e:linear-orders} and Taylor's formula.
Every varied term in the difference has degree
at least $2K-C$ including the derivatives in
the output norm. Thus its size is $O(e^{-c_1 K H})$
in any fixed order, with $c_1>0$ independent of
$K$ and the final truncations.

For the interior correction use
\eqref{e:cubeinverse} and \eqref{e:cubecontract}
of Proposition~\ref{p:cube} with the
representatives of the moments supported in an
outer collar. Normalize the trace of the reference
Kasner pair there by a constant scaling and use
the sign of that proposition. The marked data
meet its smallness tests by the word bounds.
Take zero waves and cut off the negative residual
to the cube, equal to the required source on a
slightly smaller cube. The projected equation
corrects the full residual on this smaller cube
at linear cost, hence to negligible change in all
required jets. Smoothness up to the support
boundary follows as in that proposition.

Interpolate to the old data on a shell inside
this cube, well outside the smaller region used
for observations. Cancel the new residual by
Proposition~\ref{p:cube} using a partition into
a fixed number of cubes in a slightly larger
shell. Apply the proposition successively to
each source, reserving three orders per application.
The square root losses still give a change
$O(e^{-c_2 K H})$ with fixed $c_2>0$.
One can use common wave directions over the
parameter family. In each application fix the
linear kernels for the old background in the
proof of that proposition. Take $t$ a sufficiently
large constant times the square root of a uniform
bound on the sources and background changes in
this application. The remaining linear error
after division by $t^2$ is $O(t)$ since the
kernel was fixed before changing the background.
Thus the same contraction gives continuous
choices including at zero source. Restore the
fixed lapse density on the modified slice.

\smallskip
\noindent\textit{Cost of returning the change.}
The backward influence of the support stays
strictly inside the previous boxes. Indeed the
moving faces in Section~\ref{s:residence} have
a strict margin, and on the long waiting interiors
a fixed enlargement at the final time fits inside
the original radial domain, as in
\eqref{e:mark-size}. This also holds for sufficiently
small changes of the frame in these charts.
We can therefore evolve back to the initial
slice, using the old solution outside the
affected region.

Here are the energy bounds justifying this
step also when it is repeated. Use old optical
words in the consecutive units, and write
$U=\widetilde D D^{-1}-I$. Then
\[
 U'=-\cG(\widetilde k)(I+U)+(I+U)\cG(k).
\]
In the equations for $\widetilde W$ the spatial
operator uses $(I+U)D$. The difference equations
have a symmetric principal part, with the extra
product of $U$ and $D W$. In any high fixed order
$q$ a difference of size $\delta$ thus costs at
most $e^{C_q H}\delta$ if the old fields through
$q+1$ have norm at most $e^{C'_q H}$ and sufficiently
many low orders are uniformly bounded.
Indeed the commutators at top order use bounded
low coefficients by \eqref{e:transport}, and
each high coefficient multiplies a strictly lower
difference. Start in the uniform orders, then
integrate successively. The total length is $O(H)$,
the changes of chart and unit cost bounded factors
per exit and the difference vanishes near all sides.
For the lapse use
$\widetilde N/N=\sqrt{\det(I+U)}$. Use the old spatial
frame to orthonormalize the new one at the mark,
so these bounds include the initial coframe. A
bootstrap in the low orders closes since
$\delta\le e^{-c_2 K H}$ with arbitrarily large
$K$. Take $q$ to cover $r$ and the fixed low orders
of \eqref{e:fixed-angle}. This proves the claimed
return estimate, by continuation and uniqueness
as in Section~\ref{s:residence}.

No extra order is lost at each repetition.
To bound the returning solution itself through
$q+1$, subtract the integrated squared energies
of $W$ from those of $\widetilde W$ at this
order and add the energy of $U$. Integrate by
parts separately in the two principal terms.
The boundary fluxes cancel and only the old
orders through $q+1$ occur, by the equation
for $U$ and commutation with old words.
The derivative in absolute value is bounded
by a constant times the sum of the three energies
plus products of lower orders. Indeed in commuting
the principal term with a word of length $j$ the
top derivative of $U$ multiplies just one derivative
of $\widetilde W$, and the same holds for the old
commutator coefficients. Use the common low bounds.
At each order the new energy thus costs
$e^{C_q H}$ times the largest old energy plus
terms involving only lower orders. The forward
estimates of Proposition~\ref{p:deep} have the
same form. By induction the lower terms cost
$e^{C'_q H}$ and the logarithmic costs at the top
order sum to $O_q(H)$ over geometrically increasing
depths. The fixed initial interval can use
ordinary finite time energy estimates. This
justifies the constants in the difference estimate
independently of the number of changes.

\smallskip
\noindent\textit{Calibration.}
By \eqref{e:fixed-angle} the prescribed position
on the new solution is within $e^{-c_3 K H}$ in
the original labels. The old mark is still an
interior reading for it, with the same matrix.
Indeed the old domains and spectra up to this mark
are within their low order margins by the backward
comparison and the label estimates. Interleave
with the new marks as in \eqref{e:overlap}. From
here the interior data in ordinary coordinates
satisfy the high order bounds with a fixed reduced
spatial rate. For the next comparison take a mark in the
new history at a sufficiently large fixed multiple
of the depth, so it also has a long waiting
interior after the change. The fixed enlargement
needed for the future lies inside the corrected
region by the strict outgoing faces. Start the
estimates of Proposition~\ref{p:deep} at the change,
so we can use arbitrary fixed precision in
Lemma~\ref{l:frequencies}. The local angle reading,
transformed to the incident chamber, therefore
agrees with $u$ to any prescribed exponential
accuracy at the new position. At the old centre
it has the same accuracy by construction since
the change in \eqref{e:late-change} preserves the
central velocity. Its derivative in the direction
fixing $y$ is bounded away from zero throughout
the intervening segment. Use the first derivative
of the old reading, unchanged at the centre up
to arbitrarily small errors, and the second
derivative bound $e^{CH}$ in original labels.
The first, coarser displacement bound keeps
this derivative within its margin since $K$
is large. Thus the displacement is smaller than
$e^{-M'H}$ with $M'$ chosen to cover all the finite
conversions. This proves the assertion at the
prescribed position.

For successive changes take the depth ratio large
enough so that a long waiting interior of length
at least a fixed fraction of the new depth
precedes the next mark \emph{after} the change.
The bounds of Proposition~\ref{p:deep} and
\eqref{e:late-labels} apply afresh there with
their original rates. Indeed at the preceding
change the high words needed as input, including
those on the original labels, were bounded on a
fixed enlargement by the construction. The fixed
order high energy estimates give bounded words
up to the waiting interior. Their weighted versions
then give the rates. This uses no high orders from
the joining shell. For comparisons across these
marks of bounded depth ratio use
Lemma~\ref{l:frequencies} with the finite relative
list, and the signs and endpoint inversions of
Section~\ref{s:levels}. Every precision here uses
only a fixed order on the interior, which can be
reserved in the construction independently of
the low order return estimate.
\end{proof}

\smallskip
\noindent\textit{Restoring the initial clock.}
We explain why the auxiliary lapse can be removed.
After a small change of initial lapse or initial
spacelike graph, a nearby normal can be found with
the same incident angle and, for a constant $a>0$
close to one, with
\begin{equation}\label{e:disk-clock}
       \bar t=a t+O(\epsilon),\qquad
       \log\bar N(\bar t)=\log N(t)-\log a+O(\epsilon e^{-c d(t)}),
       \qquad \bar z=z/\sqrt a .
\end{equation}
The comparison is along the two normals, with
the event on the new normal taken at the old time
$t$. Here $\epsilon$ is the size of the change in
sufficiently high fixed orders and $a=1+O(\epsilon)$.
At a final wait on the old normal the new one has
the same final operation on the incident pair.

Indeed for $\bar t=t+f$ use \eqref{e:clock-wave}
in the old charts. Time rescaling by $p$ also
multiplies $f$ by $p$, so the wave variables
are unchanged. We claim
\[
     |P_0-(a-1)|+|Q|\le C\epsilon e^{-c d(t)}
\]
with the same bound in the required positive
words in current units. Here and below one may
enlarge $C$ on the fixed initial interval.
To check the estimate, take the positive words
of $P_0$ and all words of $Q$. They form a closed
system since constant $P_0$, $Q=0$ is an exact
solution. On a Kasner interval the centre system
of low words in \eqref{e:clock-est} on this list
has strictly negative spectrum, uniformly on the
compact range. Use sufficiently many high layers
as in that estimate. The high energy has strictly
negative rate by \eqref{e:slot-gain}, with coupling
from below as small as desired when the background
is close to constant. Conversely the high energy
bounds the last source of the centre equations.
Thus both decay exponentially by variation of
constants on such intervals. Outside them the
cost is bounded per exit by \eqref{e:residence},
also for the changes of chart and unit. These
costs are absorbed by the waits. Integrating the
first equation for $P_0$ gives the constant, since
time and the unit reciprocals cost only powers
of depth. On the long interiors preceding marks,
the positive words have the linear decay in their
order as in \eqref{e:linear-orders}, by using
the same weights in the higher layers. One can
allow one extra unit of decay on $Q$ as for $A$
there, using the equation with source $D P_0$.

Follow a new normal backwards from the old centre
at an arbitrarily late time. Its velocity relative
to the old normals is $-Q/(1+P_0)$. Thus the
displacement in the old charts is
$O(\epsilon e^{-c'd(t)})$ by the backward
contraction of Section~\ref{s:residence} and
\eqref{e:cone-frame}, summing the exponentially
small inhomogeneous terms. Take a convergent
subsequence at the initial surface. The boost
and rotation calculation of Lemma~\ref{l:retime}
gives the same derivative bounds for the changes
of frame, allowing a limiting constant rotation.
Indeed the rotation rate is bounded by decaying
wave terms times bounded coefficients. The
positive words of the rotation have the same slot
damping in the long intervals and the same
bounded losses on the remaining pieces. At marks
the weighted estimates apply to these words too.
Thus the old marks are interior readings in the
new solution, with the original matrices and
reference velocities divided by $a$. In taking
a new time level through such a point, the change
of the old time across a fixed optical ball costs
just the exponentially small tilt in the current
units. In transforming each new spatial derivative
the extra time derivative has a factor $O(Q)$,
which supplies the same spatial decay.
The first two formulas of \eqref{e:disk-clock}
follow by integration and the lapse formula
$N/((1+P_0)^2-|Q|^2)^{1/2}$.

For precision about the angle, include these
readings as one more history in the construction
of \eqref{e:overlap}. Lemma~\ref{l:frequencies}
applies between consecutive readings. We have
the required spatial rates, the same strict
interior margins after a small restriction, and
the ordered velocities tend exponentially to
the indicated reference spectra in current units.
On the fixed initial list one uses finite time
stability, starting the weighted estimates
sufficiently deep. Only a fixed number of orders
is needed for this construction and can be
reserved in $r$. The interleaving proof of
\eqref{e:overlap} uses precisely these hypotheses
and \eqref{e:mark-size}, also valid for the added
history. Its readings in the incident chamber
therefore give $k(z)/a$ in the limit. This
prescribes the angle in the enlarged construction.
Hence the actual exits at this position are
eligible by Theorem~\ref{t:disk}, so their readings
give the same value also in the original construction.
On a permanent wait the limiting velocity divided
by $a$ is nonzero, which excludes infinitely many
exits in the changed clock by strict height loss.
This proves \eqref{e:disk-clock}, including the
assertion on final spectra.

In particular after returning a perturbation to
the initial slice one may, when required, take
a nearby graph of trace $-1$ by invertibility of
$-\Delta+|K_{\rm g}|^2$ at the original constant
trace datum. Use unit initial lapse on the desired
surface. A small translation of the initial labels
restores the two transverse coordinates $y$ exactly.
The incident pair is unchanged under this translation
since the same readings in the vertex box give it
by \eqref{e:overlap}.
All these operations require only a fixed reserve
of derivatives for a prescribed neighbourhood.

\begin{proof}[Proof of Theorem~\ref{t:prescribed-termination}]
Start inside the given open set with an analytic
sample of Theorem~\ref{t:analytic-density}, taking
the transverse measure to have an atom at $y$.
Use a late mark in the ordinary wait at $b=i-K$,
of depth $H\asymp E_b$ by
\eqref{e:sharp-returns} and \eqref{e:analytic-depth}.
Such waits occur for every sufficiently large $b$
by Corollary~\ref{c:sample-ordinary} and the tree
property. Use the triangular chart of that sample.
For fixed $K$ all the triangular entries from $b$
to $i$, apart from the undifferentiated $\ell_j$,
cost $e^{o(H)}$ through each fixed number of
derivatives, as do the reciprocals of all active
factors. The $\ell_j$ themselves cost $O_K(H)$,
and only $O(H)$ at $b$ with constant independent
of $K$.
These are the estimates leading to
\eqref{e:local-scale-errors}. They hold on the
finite reading at $b$ by the jet identification
of Section~\ref{s:returns}, using sufficiently
high fixed accuracy.

Choose an integer $m>2(A+3)$ and apply
Lemma~\ref{l:late-change} with large fixed $K$.
Before installation the variations there can
prescribe the jet $j^m F_i$ exactly throughout
its closed unit ball. They preserve the central
determinant and both triangular pivots at $i$.
Indeed put $d=2K-1$ and vary the homogeneous part
of $p_q$ of degree $d+r$ by $x^d$ times a form
of degree $r$, $0\le r\le m$. It first enters
$F_i$ at degree $r$. The map there is triangular
in the degree in $y',z'$, with diagonal given
by $\partial_x^d$ times the nonzero multiplier
of \eqref{e:flag-chain}. To verify this, in
\eqref{e:vertex-jets} a leading induced change
in the momenta uses at least one transverse
derivative and an integration in $x$.
Each subsequent leading differentiation in
\eqref{e:flag-chain} either lowers the transverse
degree or gives the pure $x$ term computed there.
In particular at each swap of type $b$
the two leading displacements are in ratio $1:w$.
All coefficients and inverse diagonal factors cost $e^{o(H)}$,
so successive solution for $r=0,\ldots,m$ costs
only $e^{o(H)}$. This gives a continuous family.
The undifferentiated flags entering the hit
at $i$ use at most $d-1$ derivatives of $p_q$.

Install the family and follow the normal at the
prescribed position. Until the first mark of
height strictly below $h_i$, inclusive, every
matrix relative to $b$ ranges over a fixed finite
list depending on $K$. Start this comparison at
the changed mark. Indeed at a next mark of
comparable depth the count differs from $b$ by
$O(1)$ by \eqref{e:mark-size}, then each exit
decreases height by a fixed factor. At all these
marks one can read the same jet at $i$, with
determinant and pivots bounded below by $e^{-C_K H}$.
Use Section~\ref{s:levels} on the finite list,
summing the errors to any prescribed precision
$e^{-M H}$. If the indicated mark is never reached,
the wait eventually becomes permanent and the
limiting jet still gives a nonzero determinant
at $i$. By the terminal vanishing in
Theorem~\ref{t:finite-list}, this forces exactly
the ordered spectrum at $i$.

Suppose then that the indicated mark always
exists. Each parameter has a neighbourhood with
a continuous reading there of $j^m F_i$, using
the same times and matrices up to this mark.
The finite comparisons with their interior
margins persist on a sufficiently small
neighbourhood by continuous dependence, including
\eqref{e:fixed-angle}. Take a finite cover and
average these jets using a partition of unity.
They are uniformly within $o(1)$ of the prescribed
parameter. Moreover readings ending at depths
$S,S'$ on an overlap differ by at most
\[
                      e^{-M\min(S,S')}
\]
for arbitrarily large $M$ fixed in advance.
Indeed compare at the earlier endpoint to the
other history at comparable depth by
\eqref{e:overlap}, then sum the remaining errors
on that history. Both histories start at the
common changed slice, and only the stated finite
relative list is needed for
Lemma~\ref{l:frequencies}. Divisions and
conversions cost $e^{C_K S}$ at depth $S$
and the triangular entries are independent of
row signs.

Brouwer's theorem gives a zero of the average.
At the earliest active endpoint, of depth $S$,
we thus have $|j^m F_i|\le e^{-M S}$. We can
set it exactly to zero by changing only the
higher jet of $q$ there at $i$, at cost
$e^{(C_K-M)S}$. Solve
$\partial_x q=\chi\partial_{y'}q+B_2\chi$
by increasing $x$ order. The test
\eqref{e:twist-list} now vanishes, so every
determinant of strictly lower height is zero by
the dilation in Section~\ref{s:lasttest}.
This algebraic argument uses the weights of the
prescribed pair and works also with the approximate
velocities in the divisors, since the row scalings
are independent of these velocities. In particular
the determinant of this endpoint must have been
at most $e^{(C'_K-M)S}$, by composition of the
signed rows. Its actual modulus is at least
$e^{-CS}$, a contradiction.

Restore the initial clock as in \eqref{e:disk-clock}.
On a final wait $-\log N(t)/t$ tends to a positive
constant. For each integer $n$ the strict bound
$-\log N(t)>n\sqrt t$ at some $t>n$ is open by
finite time continuity at fixed angle. The density
just proved and countable intersection give
\eqref{e:rough-upper}. Include a dense countable
set in each product and use openness of the same
strict bounds in position.
\end{proof}

\subsection{How far the lapse can fall below the square root rate}

At the same prescribed position one may also
produce a sustained decrease of $D_t^2/t$.
The relevant derivatives now enter in pairs.
One of them can change a transverse row
independently of the determinant and the first
row, even when the momentum of a swap is small.

\begin{theorem}\label{t:rough-returns}
Use either neighbourhood of
Theorem~\ref{t:prescribed-termination} and fix
$(u,y)$ there. For each sufficiently high finite
order $r$ there is a $\delta_r>0$ such that data
with
\begin{equation}\label{e:rough-power}
                  -\log N(t)=O(t^{1/2-\delta_r})
\end{equation}
at this position are dense in $H^r\times H^{r-1}$.
One may take $\delta_r=e^{-Cr}$.
For any prescribed $L(t)\ge1$ with $\log L(t)=o(\log t)$,
smooth data with
\begin{equation}\label{e:rough-lower}
                L(t)\,\frac{-\log N(t)}{\sqrt t}\longrightarrow0
\end{equation}
are dense in the smooth topology.
For each sufficiently large $\chi$ there is also
a dense set of smooth data satisfying
\eqref{e:slower-jets} and
\begin{equation}\label{e:rough-band}
        -\log N(t)=O\!\left(\sqrt t\,
                      \exp[-(\log t)^{1-C/\chi}]\right)
\end{equation}
at the prescribed position, with $C$ independent
of $\chi$.

For a residual set of smooth data both extremes
occur on arbitrarily long intervals. More precisely,
fix also $G(t)\to\infty$ and any finite
$\mathcal H(n)\ge n$. There are sequences
$n\to\infty$ along which, respectively,
\begin{equation}\label{e:rough-intervals}
  \sup_{n\le t\le\mathcal H(n)}L(t)\frac{-\log N(t)}{\sqrt t}\to0,
 \qquad
  \inf_{n\le t\le\mathcal H(n)}G(t)\frac{-\log N(t)}{t}\to\infty .
\end{equation}
One may restrict $n$ to any prescribed unbounded
set of integers. This holds on any prescribed
countable list and on a residual set of positions
in each product, with the sequences allowed to
depend on position. In particular the limit points
of $\log(-\log N(t))/\log t$
are precisely $[1/2,1]$ there.
The two interval assertions hold also for a
residual set in the given Sobolev topology, even
with $L(t)=t^{\delta_r/2}$ in the first one.
\end{theorem}

Thus the loss from $1/2$ in the best guaranteed
exponent at order $r$ lies between $e^{-Cr}$ and
$e^{-cr}$ by \eqref{e:finite-order-root} and
Sobolev embedding. For large $\chi$ the supremum of
the guaranteed $\sigma$ in \eqref{e:slower-band}
is comparable to $1/\chi$.

\begin{proof}
Work first at a high fixed order, reserving the
derivatives for \eqref{e:disk-clock}. We will change
the datum repeatedly as in Lemma~\ref{l:late-change}.
Use $P_j,Q_j,p_j$ for the ordinary sequence
normalized by $p_0=1$, so it is the same throughout.
The incident speed is restored by a common factor
in a fixed compact subinterval of $(0,\infty)$.

At a late mark of depth $H$ with count within a
fixed distance of $b$ put, for $j\ge b$,
\[
 \mathcal A_j=|X_{j,3}|,\quad \mathcal B_j=|S_{j,1}|,\quad
                        \mathcal D_j=|D_j|,
\]
using Euclidean norms in the original volume
labels and signed readings with target $A_j$.
We use temporary volume labels
at this mark given by the affine Taylor polynomial
of $x_0$ of order one in the ordinary coordinates
of the mark. This is a volume preserving change
from $x_0$ since the two densities are constant
and the first derivatives agree at the centre.
All the central values above are unchanged by
\eqref{e:row-reflection}. Indeed the curl there
uses exterior differentiation and contraction
with the volume form. Thus we need only the first
derivative bound of \eqref{e:late-labels}. At a
displaced centre the conversion back of values
uses in addition the second derivative, with cost
$e^{CH}$.

\smallskip
\noindent\textit{Preparing the initial flags.}
Choose a sufficiently large fixed $J$, specified
below, then $K$ large after $J$. Put $i=b+K$.
We first make a very small change of the free jet
so that throughout $b\le j\le i$ the three norms
above are at least $e^{-C_K H}$ and at least a fixed
fraction $c_K$ of their former values. For $b,b+1$
the exponent can be fixed before $K$.

Use as a test the components of $\bar q\,\dd q$
on the unit quaternions as in the proof of
\eqref{e:block-sizes}. In volume coordinates take
a common constant length change and a linear change
of determinant one to give the exact central
coframe of the mark in its ordinary units.
Use the constant central velocity. This test
satisfies the free constraints. The three dual
vectors have zero divergence and each bracket is
along the remaining vector, giving zero momentum
for every constant diagonal mixed tensor.
Each reflection only rescales and permutes the
rows, since the curl of each row is a constant
nonzero multiple of its dual vector. Thus all
the indicated norms on this test are at least
$e^{-C_K H}$ after translation and conversion,
with $C_K$ bounded independently of $K$ at $b,b+1$
by bounded relative path length.

Use the independent free jets of
\eqref{e:vertex-jets} at the mark with the volume
also prescribed and axes chosen with bounded pivots.
For each derivative order $l\ge1$ add to these
entries $\lambda^l$ times the difference between
test and original entries. At $\lambda=1$ this
gives the test, since all central data agree.
Each signed component under consideration is a
polynomial $P(\lambda)$ of degree bounded in terms
of the relative path alone. Indeed the denominators
in the jet recovery and in the signed formulas
are constant in $\lambda$, as are the central
exponentials for the time translation. Choose
$\lambda\in[\rho,2\rho]$, $\rho=e^{-L_*H}$ for a
large fixed $L_*$ chosen before $K$, such that
simultaneously
\[
   |P(\lambda)|\ge c_K\max\{|P(0)|,\rho^{\deg P}|P(1)|\}
\]
for all nonzero polynomials in the list. Normalize
$P(\rho\,\cdot)$ by its coefficient norm. A bounded
number of such normalized polynomials have product
with supremum bounded below on $[1,2]$ by compactness.
This proves the claim.

This preparation and the following changes will
be made together on one slice. The preparation
preserves the exponential bounds linear in the
derivative order, by the powers $\lambda^l$ and
the homogeneity in derivatives of the free
constraints. Its total cost in any fixed number
of orders at the mark is $O(e^{-L_* H})$.
Thus the proof of Lemma~\ref{l:late-change} applies,
with return cost $O(e^{-c L_* H})$ by the shell
and backward estimates. The central velocity is
unchanged, and the change in its first derivative
in the original labels costs at most $e^{(C-L_*)H}$
with $C$ fixed before $L_*$. The calibration in the
lemma therefore still gives any desired exponential
accuracy in position.

In the following use of \eqref{e:late-change}
one can also turn the coordinate axes at $b$
between successive prescriptions, always with
the stated pivot bounds. Indeed the changes
from the prepared jet through order $2K+2J+O(1)$
still start at
$2K-1$ in the free jet at $b$. On a rotation
the varied factor leaves only boundedly many
derivatives for all the other factors, so each
turn costs $e^{CH}$ independently of $K$.
There are at most $J$ turns. This gives the same
estimates on changing back to the mark.
All these choices are made in finite jets before
the exact vacuum correction.

\smallskip
\noindent\textit{Independent changes at the two swaps.}
For $j=i,\ldots,i+J-1$ in turn choose axes such that
\[
 \mathsf A_l=|X_{l,3}^x|\ge c\,\mathcal A_l/K,\qquad
 \mathsf B_l=|S_{l,1}^{y'}|\ge c\,\mathcal B_l/K
                        \qquad(b\le l\le j).
\]
This is possible since each excluded set of
rotations has measure $O(c/K)$. In particular
$|w_l|\le CK$. The pivots at $b$ and their
inverses cost $e^{CH}$ with $C$ independent of
$K$, by the preparation and \eqref{e:cut-weight}
on the bounded path to $b$.

Write $d=2(j-b)-1$, $G_j=\prod_{l=b}^{j-1}\mathsf A_l^2$
and take $\partial_{[d]}$ as in
\eqref{e:dominant-derivatives} at $b$.
For the signed components we have
\begin{equation}\label{e:two-swap-derivatives}
 \begin{aligned}
  |\partial_{[d]} D_{j+1}|
                &=e^{O(H)}\mathcal D_j G_j ,\\
  |\partial_{[d+1]} S_{j+1,1}^{y'}|
                &=e^{O(H)}\mathsf A_j\mathsf B_j G_j ,\\
  |\partial_v X_{j+1,3}^{x}|
                &=e^{O(H)}\mathsf B_j G_j
                           \qquad\text{at a swap }a ,
 \end{aligned}
\end{equation}
where $v$ changes $p_q$ by
\[
             z'\frac{x^d}{d!}+
       \left(w_j+2\sum_{l=b}^{j-1}w_l\right)
                                \frac{x^{d+1}}{(d+1)!} .
\]
It fixes the component in the second line.
Here and below the constants in $O(H)$ precede
$K$ and $H$ is large after $K$.

For verification the multiplier in
\eqref{e:flag-chain} for $F_j$ has modulus
\[
      e^{o(H)}\frac{\mathcal D_{b+1}^2}{\mathsf B_b^2}
                  \frac{\mathcal D_j^2}{\mathsf B_j^2}G_j
\]
by telescoping \eqref{e:sample-flags}. The first
ratio is $e^{O(H)}$ by the preparation, and speed
factors and their reciprocals cost only powers of
$H$ for fixed $K$. This gives the first two lines
as in \eqref{e:dominant-derivatives}. For the third
line use the transverse variation in the proof of
\eqref{e:sample-normal}. Its first monomial adds
$-x^{d+1}/(d+1)!$ to $p_\chi$ in leading order.
Thus the linear part of the induced variation of
$F_j$ from this monomial equals the same multiplier
times
\[
                        z'-2x\sum_{l=b}^{j-1} w_l .
\]
Indeed $w_b$ enters once from $p_\chi$ in $k_b$
and once from the two displacements in ratio $1:w_b$.
Each subsequent $w_l$ enters once from the
$B_{3,l}$ differentiation at $c$ and once from
this same ratio at the next swap of type $b$.
The added pure power therefore gives $z'+w_j x$
in place of this last display. Its derivatives
under $B_{3,j},B_{2,j}$ are zero and one.
Thus $M_j$ is fixed and $H_j$ changes by the
multiplier times $b_{c,j}/F_j^2$. Using
$O_{j+1} M_j=O_j M_j-b_{b,j}H_j$ gives the last
line, independently of the size of $O_j$.

The successive components are affine in these
variations taken in the displayed order. This
holds also at a zero of the component being
changed by clearing the corresponding factor
in \eqref{e:sample-flags}. Choose the sign of
each change of size $e^{c K H/2}$ to obtain at
least this size times the absolute derivative.
The coefficients in $v$ cost $O(K^2)$, so all
changes are allowed. Later variations preserve
the preceding values by their orders. Without a
swap $a$ we have $X_{j+1,3}=X_{j,3}$. This proves
inductively that the three new norms stay nonzero
and are at least $e^{-C_K H}$ through the $J$ steps.
They are also at most $e^{-c' H}$ for $j\ge i$
on this list, by the spatial degree estimate in
\eqref{e:block-sizes}. Indeed the prepared and
varied jet has the required derivative decay
at the mark and the relative spatial degree
is at least $c p_b/p_j-C$.

\smallskip
\noindent\textit{Passage to the next mark.}
Install the changes by Lemma~\ref{l:late-change}
with precision $e^{-MH}$, where $M$ is fixed
after $C_K$ and the finite list. Use enough extra
precision to cover the conversions and the losses
in the lemma. The next mark we use has count at
least $b+J$, with bounded overshoot. Indeed in
the changed history at a sufficiently large fixed
multiple of depth $H$ a mark has count $b+O(1)$.
Use \eqref{e:mark-size} at the changed time
and at this next mark. In this fixed ratio of
depths only boundedly many exits are possible.
Use the first subsequent arrival at count $b+J$
and take $J$ sufficiently large that the new
depth $H'$ must be at least $R_* H$ for the
required large fixed factor $R_*$. This choice
uses only the low order geometry.

To prove arrival, up to and including this mark
the counts lie between $b-O(1)$ and $b+J+O(1)$
by the height loss and bounded increments.
Compare the target $i+J$ at all the intervening
marks, a fixed relative list. The comparisons
start on the changed interior and have summable
errors at any prescribed exponential precision,
as in Lemma~\ref{l:late-change}. Thus the reading
of $\mathcal D_{i+J}$ remains at least
$\tfrac12 e^{-C_K H}$, whereas at depth $S$
it is at most $e^{-cS}$ by \eqref{e:cut-weight}
since $K$ is large. This proves arrival and
$H'\le C'_K H$. We can therefore repeat with
$b$ increased by $J$. For $R_*$ sufficiently
large, the corresponding times increase by
factors between $2$ and a fixed $C_K$, by
\eqref{e:mark-size}.

\smallskip
\noindent\textit{A strict decrease.}
Number the chosen marks by $s\ge0$, with
$b_s=b_0+sJ$ and depths and times $H_s,t_s$.
Start with a smooth datum at a sufficiently late
mark, for instance in the ordinary tail of an
analytic sample. Record
\[
 (\alpha_j,\beta_j)=(-\log\mathcal A_j,-\log\mathcal B_j),
                  \qquad g_j=2\sum_{l=b_0}^{j-1}\alpha_l ,
\]
using positive parts on the initial list
$b_0\le j\le b_0+K$ just after preparation.
Subsequently record each new pair when first
obtained. An old logarithm when used again is
at most its recorded value plus $O_K(1)$.
Indeed it is used in only $O(K)$ successive
lists, the preparation loses at most a factor
$c_K$ and the comparisons preserve the values
to much smaller errors than $e^{-C_K H}$ at
the earlier depth. For this comparison the three
norms can be read directly from their squares.
The subsequent variations use strictly higher
orders than those in the old values.

For $i=b_s+K$ and $i\le j<i+J$ we obtain
\begin{equation}\label{e:rough-transfer}
 \begin{aligned}
 \beta_{j+1}&\le\beta_j+\alpha_j+g_j-cK H_s,\\
 \alpha_{j+1}&\le
   \begin{cases}
     \beta_j+g_j-cK H_s&\text{at a swap }a,\\
     \alpha_j+O_K(1)&\text{otherwise}.
   \end{cases}
 \end{aligned}
\end{equation}
Indeed use \eqref{e:two-swap-derivatives} and
$G_j\ge e^{-g_j-O_K(1)}$, discarding the
nonnegative terms before $b_s$. Take $K$ large
after the constants in $O(H_s)$ and $H_0$ large
after $K$. As in \eqref{e:sample-transfer} put
\[
        I_j=Q_j^2\beta_j+(P_j^2-Q_j^2)\alpha_j+p_jg_j .
\]
Both weights of the errors at the next step are
comparable to $p_j$. The same substitution gives
\[
         0\le I_{j+1}\le I_j-cK H_s p_j,\qquad
                        I_j\le C_K H_s p_j .
\]
For the second bound use $\alpha_l,\beta_l\le C_K H_s$
for the new entries, summing earlier bounds
by geometric growth of the depths. Thus $I_j$
decreases by a fixed factor and
\[
             H_s p_{b_s}\le C_K \vartheta_K^s H_0 p_{b_0},
                      \qquad 0<\vartheta_K<1 .
\]

Each change affects the depths at the prescribed
position through the time of that change by at
most $e^{-c H_s}$. This follows from the backward
estimate and the displacement in the calibration,
integrating through normalized length $O(H_s)$.
Consequently at the end of any finite succession
of these changes, throughout its time interval
from $t_0$ to the next arrival,
\begin{equation}\label{e:rough-phase}
        \frac{D_t^2}{t}\le C_K\frac{D_{t_0}^2}{t_0}
                              (t/t_0)^{-\delta_K}
                         \qquad(\delta_K>0).
\end{equation}
Indeed $D_{t_s}^2/t_s\asymp H_s p_{b_s}$.
Use monotonicity of depth and the bounded ratios
of successive times. The bound passes to a limit
under convergence in the reserved orders, since
each finite observation is continuous.

\smallskip
\noindent\textit{Control of higher derivatives.}
We give the dependence on $K$. This also allows
the order to increase without a gap between the
time intervals in \eqref{e:rough-phase}. Use the
analytic starting data and choose the local cutoffs,
bumps and waves in the vacuum correction of
Gevrey order two. We will obtain
\begin{equation}\label{e:phase-constants}
 \begin{gathered}
   C_K+\delta_K^{-1}\le e^{C K},\qquad
   H_{s+1}/H_s+t_{s+1}/t_s\le e^{C K},\\
   \|\Delta\mathfrak d\|_{C^j}
        \le e^{-a K H_s}\quad (0\le j\le aK),\qquad
   \|\mathfrak d_{\rm new}\|_{C^j}
        \le e^{C(j+1) H_s}(j!)^2\quad (j\ge0)
 \end{gathered}
\end{equation}
for fixed $a>0,C<\infty$. Here the first line
uses the constants of \eqref{e:rough-phase}.
The second line is for the data on the original
surface, including the lapse and frame, and
also holds for the data on the nearby graph
of trace $-1$ when that trace is required.
The graph is used only to describe the resulting
data. Continue the construction in the fixed
density. Take
\begin{equation}\label{e:phase-order}
                   H_s\ge\exp(\exp(C_* K))
\end{equation}
with $C_*$ sufficiently large. We may increase
the starting depth further to absorb the finite
norms and inverse radius of the original datum.

We record how the radius estimates work in the
two time directions. Use the convention that a
radius $r_0$ bounds derivatives of order $j$ by
$A r_0^{-j}(j!)^2$ in the indicated norm.
In products, composition and implicit inversion
at bounded low norms one loses at most fixed powers
of the radius. Indeed after division by $(j!)^2$
ordinary power series majorize the recursions,
since $k!\prod j_i!\le j!$ when $\sum_{i=1}^k j_i=j$
with $j_i>0$. For implicit inversion with bounded
linear inverse one can use the positive series
defined by
\[
                Y=B z+B^2(z+Y)^2/(1-B(z+Y)),
\]
taking $B$ a large enough power of $2+A+r_0^{-1}$.
Its radius is at least $c B^{-4}$ by contraction.

For forward transport use \eqref{e:radius-propagation}
with an extra $j!$ on the right. The proof is
unchanged since $(i+2)!(j-i)!/j!$ is bounded for
$i\le j/2$. A radius $r_0$ on the initial data
gives starting radius at least $c r_0^C$ for the
optical words, taking $r_0\le1$ and the low norms
bounded. This follows by the product rule in the
successive first order differentiations. Thus the
radius has reached a fixed positive size before
the long waiting interior as soon as
$H\ge C(1+|\log r_0|)$, by the argument of
\eqref{e:initial-radius}. At the mark we obtain
\[
             |D^j W|\le C^{j+1}(j!)^2 e^{-\gamma j H}
\]
with one extra power of $e^{-\gamma H}$ for the
brackets and lapse gradient, reducing $\gamma$.

These bounds hold also in the ordinary coordinates
of the mark. To see this for the radial flows,
write $A$ for the inverse optical matrix in radial
coordinates. A coordinate derivative of $D^lW$
uses $A D^{l+1}W$. Induct with bound
$C B^j C_0^l ((j+l)!)^2 e^{-\gamma(j+l)H}$
for $j$ coordinate derivatives, $B$ large after
$C_0$. In \eqref{e:radial-time} the order $j$
estimate for $A$ uses the order $j$ derivatives of
the brackets, the lower orders of $A$ and a small
multiple of the desired bound itself. The extra
bracket power pays a derivative of the radius vector.
The product sums after division by the factorial
weights are bounded by
$\sum_{i=0}^j\binom ji^{-1}\le3$. This proves the
induction. Use the lapse equation and the change
of density as in Section~\ref{s:word-gain}.

Suppose that the changed data on this cube,
including the joining shell and frame, have a
uniform positive radius and satisfy the low order
smallness used in Lemma~\ref{l:late-change}.
For backward transport denote the two optical
energies in norm by $E_j,\widetilde E_j$, each
using its own words on the same moving domains.
Take the difference of their squares. The boundary
fluxes cancel. The absolute derivative of this
difference is bounded by the sum for the two
fields of
\[
 C(j+1)E_j\left(E_j+\sum_{1\le i\le j/2}\binom ji
                    \sum_{h=0}^2 E_{i+h} E_{j-i}\right),
\]
by the same commutator calculation.
Write $B_j$ for the right side of
\eqref{e:radius-propagation} with the extra factorial.
Take its radius a small fraction of the least
old radius, decreasing its logarithm at a large
constant rate backwards. Thus $E_j\le B_j/4$
for the high orders. The inequality
$\widetilde E_j^2-E_j^2\le B_j^2/2$ persists.
Indeed at first contact the displayed derivative
bound is $C(j+1)B_j^2$ by the same product sum,
absorbed by the growth of $B_j^2/2$. Use the low
order return bound for $j\le2m$ in the notation
of \eqref{e:radius-propagation}. At chart changes
shrink the radius by a fixed factor. The difference
is supported inside both domains and the cost is
at most exponential in $j$.
This gives radius at least $c r_0^C e^{-CH}$ on
returning to the initial time.

The same lower bound, increasing $C$, holds in
the initial coordinates. Use the proof following
\eqref{e:initial-radius} on the label functions,
with word weights $z^j/(j!)^2$, first forwards
and then back. The commutator estimate works in
both directions. At the mark the passage between
the frames is in the ordinary coordinates just
estimated. The first words on the labels give
the frame components, and the first inverse is
bounded at the initial time. Hence the product
rule for conversion between the two derivative
systems gives the asserted radius. More explicitly,
if the coefficients of a first order frame have
derivative bounds $A B^j(j!)^2$, then its $j$
successive applications to a function with the
same bounds cost at most $A(CAB)^j(j!)^2$
for $A,B\ge1$. Keep $l$ extra derivatives on the
result, replacing the bound by
$A(CAB)^j B^l((j+l)!)^2$ and use the inverse
binomial sum. This also works from the optical
words to coordinate derivatives.

Take the fixed depth factor $R_*$ sufficiently
large. The resulting bound for the logarithm of
the inverse radius at each return is at most
$C H_s$ uniformly, by summing the recurrence
$u_s\le C_0(H_s+u_{s-1})$ with $R_*>2 C_0$.
The same choice, enlarged once, ensures the
required forward recovery before every next
mark. These constants use only the low order
bounds and can be fixed before choosing $J$.

\smallskip
\noindent\textit{Orders and costs on the modified slice.}
Set $L_*=\lambda_* K$ for a small constant
$\lambda_*>0$. We check that the estimates of
the construction remain uniform with this choice.
In the polynomial preparation the degrees and
the logarithms of coefficient bounds for the
signed formulas are at most $e^{C K}$ by the
proof of \eqref{e:block-sizes}. For the degree
in the interpolation parameter use also the first
order momentum recovery, whose jets of order $l$
have degree at most $l$ since the degrees add
under differentiation of the equations with
central coefficients fixed. One can take
$|\log c_K|\le e^{C K}$ by the same product bound
on the rescaled interval. Thus all the prepared
logarithms are bounded above by $e^{C K}H$.
For the two starting indices the bound is
$C(1+L_*)H$ with $C$ independent of $K,L_*$.

The latter bound consequently replaces $CH$ in
the logarithmic costs of the rotations and the
multipliers of \eqref{e:two-swap-derivatives}.
Indeed the number of low jet factors and powers
of the starting pivots in the rotation estimates
is bounded in terms of $J$, and the other costs
there are binomial factors. The speed factors
and their inverses in the multipliers cost at
most $e^{C K}(1+H)^C$ each. Take $\lambda_*$
small enough to absorb all these losses both in
\eqref{e:late-change} and in the decrease
\eqref{e:rough-transfer}. It follows that the
new logarithms also cost at most $e^{C K}H$,
by \eqref{e:two-swap-derivatives} over the fixed
number of steps. Thus the arrival proof gives
the second bound of \eqref{e:phase-constants}.
In the estimate of $I_j$ we have
$I_j\le e^{C K}H_s p_j$ and hence a decrease
by a fraction at least $e^{-C' K}$. This gives
the first bound there, since the time ratio
has logarithm $O(K)$ per stage.

We justify the orders used for this calculation.
The comparisons require accuracy $e^{-M H}$ with
$M\le e^{C K}$. Indeed the endpoint comparisons
use the signed quantities in modulus, and the
paths of length $O(K)$ from a mark use only
$O(K)$ derivatives. Their logarithmic Lipschitz
costs are bounded by $e^{C K}H$ by the polynomial
and divisor bounds in \eqref{e:block-sizes}.
Only the starting determinant and velocity forms
occur in the denominators. The shift of position
and the fixed jet conversions require at most
the same increase of precision.

To obtain this accuracy compare adjacent marks
by the proof of \eqref{e:real-step}, with its
order $J_l$ replaced by $\lceil e^{C_1 K}\rceil$
and the corresponding truncations, taking $C_1$
large enough. Here the relative paths between
adjacent marks have bounded length. We can use
the same proof from the modified slice to the
first comparison at a fixed depth ratio. Its
preliminary low order comparisons are those
in the calibration of Lemma~\ref{l:late-change}.
The spatial estimates needed on the modified
interior through the indicated orders are verified
below. At subsequent marks they follow from forward
recovery. Conversion to original labels through
order $j$ costs $e^{C(j+1)H}$ in this range, by
the radius estimate on the label functions with
the first inverse of size at most $e^{CH}$.
All logarithms of the remaining size constants in
\eqref{e:increasing-order} are bounded by a polynomial
in the order and $\log H$ and hence are $o(H^{1/2})$
by \eqref{e:phase-order}. The derivative test in
the incident angle used in the separation is at
fixed low order. This proves the comparisons with
at most $N=\lceil e^{C_2 K}\rceil$ orders for
sufficiently large $C_2$.

In the construction at the mark take large fixed
multiples of $N$ in the extension, Taylor expansion
and forward substitution, making the interior
constraint and composition errors at most
$e^{-C_3 N H}$ for any required fixed $C_3$.
The estimates by spatial degree apply on a fixed
complex enlargement of the cube. Indeed the
positive Taylor coefficients of order $j$ retain
$e^{-\gamma' j H}$ after reducing $\gamma'$.
Before the extension these are the estimates of
Lemma~\ref{l:late-change} with the pivot losses
just discussed. The extension has bounded pivots,
and uses only first order equations homogeneous
in derivatives. Even counting the differentiated
products at each successive order separately, the
logarithmic costs through these orders are at
most $\exp(P(N))$ for a fixed polynomial $P$.
At each Taylor degree and number of $x$ derivatives
there are at most $\exp(P(N))$ summands of at most
$P(N)$ factors, over $O(N^2)$ layers. The same
bound suffices by \eqref{e:increasing-order} for
the forward and inverse substitutions. Choose
$C_*$ in \eqref{e:phase-order} after these constants.
The true velocity divisors, with polynomially
bounded inverses in $N$ at the central reference
velocity in local units, retain their bounds
throughout the enlargement.

Use the projected correction of
Lemma~\ref{l:late-change} at a fixed Sobolev order.
It has uniform Gevrey radius, with size
$O(e^{-C_3 N H})$ on decreasing $C_3$ slightly.
Indeed the translation conjugates in
\eqref{e:cubeinverse} have derivatives of order
$j$ bounded by $C^{j+1}(j!)^2$ in these fixed
operator norms. In the proof of
\eqref{e:regularity-bog} only a fixed number of
further derivatives of the translated bump are
needed. Take the same Gevrey cutoffs in extending
the operators to full spaces. Apply the implicit
series estimate above
to \eqref{e:cubecontract} after scaling out the
size of the source. Thus the correction is
negligible through $N$ orders, giving the required
interior estimates. On the shell use the same
fixed order argument without scaling, treating
the chosen finite wave combinations as given
functions of uniformly bounded Gevrey norm.
All the cubes and the finite losses of radius
can be fixed in advance over the compact
normalized Kasner range. This proves the uniform
radius hypothesis on the modified slice.

The return cost at low order is $O(e^{-c K H})$
by the fixed shell estimates and backward energy.
The higher norms now satisfy the last bound of
\eqref{e:phase-constants} by the radius estimate.
For the change in order $j$ interpolate between
$L^2$ and $H^{2j+4}$ and use Sobolev embedding.
This gives the smallness through order $aK$ with
$a$ sufficiently small.

For the trace condition take the nearby graph
at each finite stage. Its data have the same
low order difference bound by the elliptic
implicit function theorem as in
Lemma~\ref{l:vertex-cmc}. On a fixed initial
spacetime collar the metric has Gevrey radius
at least $e^{-CH}$. For spatial derivatives
this is the same finite time estimate. For mixed
derivatives use \eqref{e:transport} and
\eqref{e:sym}, replacing each time derivative by
at most one spatial derivative and allowing a
fixed factor per time derivative. The induction
uses again the bounded inverse binomial sum.
Translate the spatial variables in the trace
equation for the graph, in fixed high Sobolev
norms with two derivatives gained in the graph
height. Derivatives of order $j$ in the translation
and the unknown height cost at most
$e^{C(j+1)H}(j!)^2$. Indeed evaluation of the
metric and its derivatives on the graph takes
at most $j$ additional time or spatial derivatives,
with a fixed reserve for the Sobolev norm. The
linear inverse is uniformly bounded at this
order. Implicit inversion thus gives the same
bounds with a larger $C$ on the translates of
the graph and of its data. Interpolation gives
the difference estimate as before. This proves
\eqref{e:phase-constants}.

We may now take $K$ a sufficiently large constant
multiple of $r$ in the construction at finite
regularity. The sum of the changes converges in
the prescribed norm, giving vacuum data in the
original neighbourhood. Use
\eqref{e:disk-clock} on the limit with unit
initial lapse on the desired surface. The final
translation of the transverse coordinates costs
no loss of derivatives. We obtain
\eqref{e:rough-power} with $\delta_r=e^{-Cr}$,
increasing $C$ to allow for taking the square
root.

\smallskip
\noindent\textit{Increasing the order.}
For smooth limits take $K=K_0,K_0+1,\ldots$
on consecutive finite intervals of
\eqref{e:rough-phase}, starting the new interval
at the arrival following the last change.
At each restart initialize the logarithms afresh
on the new list, using the recovered radius.
Take $K_0$ large after the order specifying the
neighbourhood. Equation~\eqref{e:phase-constants}
gives convergence in every order. All depth
estimates pass to the limit by the summable
bounds through the times of the changes.

For a quantitative choice use $\lceil e^{B K}\rceil$
changes at each $K$, with $B$ sufficiently large.
Condition~\eqref{e:phase-order} persists from one
interval to the next since depths increase by at
least a fixed factor. Eventually throughout interval
$K$ we have
\[
             c e^{B(K-1)}\le\log t\le e^{(B+1)K}
\]
by the time ratios in \eqref{e:phase-constants}.
Each complete interval multiplies $D_t^2/t$ from
start to end by at most $\exp[-e^{(B-C')K}]$
by \eqref{e:rough-phase}, while the factor on
any initial part is at most $e^{CK}$. The constants
$C,C'$ are independent of $B$. The preceding
complete interval thus gives, throughout the next,
\[
         -\log N(t)\le C\sqrt t\,
                  \exp[-(\log t)^{1-C_4/B}]
\]
for a sufficiently large fixed $C_4$, including
the final change of clock. For a derivative of
order $j$ all changes with $K\ge j/a$ are summable
with a uniform bound. Up to that point
$\log H_s\le\log H_0+C e^{(B+1)K}$.
The last bound in \eqref{e:phase-constants} therefore
gives \eqref{e:slower-jets} with $\chi=C_5 B$
for a fixed $C_5$. Taking $B=\chi/C_5$ proves the
claim for large $\chi$.

For arbitrary $L$ in \eqref{e:rough-lower} enlarge
it to a continuous increasing majorant on a tail,
still of subpower growth. One can lengthen each
interval, starting interval $K$ at $T_K$ with
\[
        D_{T_K}^2/T_K\le T_K^{-2\delta_K},\qquad
           C_K L(2t)^2\le 2^{-K} t^{\delta_K}
                                            \quad(t\ge T_K)
\]
from $K_0+1$ on. Indeed we can take
$4\delta_{K+1}<\delta_K$ by using $\delta_K=e^{-CK}$
with $C$ sufficiently large. Thus the previous
interval gives the first inequality for every
sufficiently late end time. The second holds by
the growth condition. Equation~\eqref{e:rough-phase}
and the final change of clock prove
\eqref{e:rough-lower}.

For \eqref{e:rough-intervals} use continuous
bounds, increasing $L$ and decreasing $G$ if
necessary, with $G(t)\le\log t$ on a tail
and still tending to infinity.
For each integer $m$ the first strict bound
$<1/m$ for some $n>m$ in the given set is open
by finite time continuity and dense by
\eqref{e:rough-lower}, or by \eqref{e:rough-power}
in the Sobolev topology. The second bound $>m$
is open and dense by
Theorem~\ref{t:prescribed-termination}. Intersect
as for \eqref{e:rough-upper}. For smooth data
the assertion on limit points follows by
continuity since depth
grows at most linearly and
\eqref{e:compact-time-depth} gives every lower
exponent less than $1/2$.
\end{proof}

\subsection{Simultaneous readings of the lapse}

At two positions, however close, the two extremes
in \eqref{e:rough-intervals} can occur on exactly
the same intervals. In fact one can prescribe
intermediate values at given times. Write
$F_x(t)=-\log N(t,x)$ at $x=(u,y)$.

\begin{theorem}\label{t:joint-lapse}
Fix distinct positions $x_l$ in one vertex
product and positive functions $f_l$ with
\begin{equation}\label{e:joint-target}
         f_l(t)=o(t),\qquad
         \liminf_{t\to\infty}\frac{\log f_l(t)}{\log t}
                      \ge\frac12 .
\end{equation}
For a finite list, in each nonempty smooth open
set of either neighbourhood and for all sufficiently
late $t_l$ there is a single datum satisfying
\[
                         F_{x_l}(t_l)=f_l(t_l)
                              \qquad\text{for every }l .
\]
Likewise one may prescribe the final spectra of
Theorem~\ref{t:prescribed-termination} on any
sublist, with independently chosen sufficiently
large indices, and \eqref{e:rough-lower} on
the rest.

For a countable list, given any unbounded set of
times $\mathcal T$, a residual set of smooth data
admits a common sequence $t_j\in\mathcal T$
tending to infinity with
\begin{equation}\label{e:joint-lapse}
             F_{x_l}(t_j)/f_l(t_j)\longrightarrow1
                                  \qquad\text{for every }l .
\end{equation}
In particular on a residual set the limit points
along $\mathcal T$ of the two lists
\[
       \left(\frac{F_{x_l}(t)}{\sqrt t}\right)_l,\qquad
       \left(\frac{\log F_{x_l}(t)}{\log t}\right)_l
\]
fill $[0,\infty]^{\mathbb N}$ and $[1/2,1]^{\mathbb N}$
respectively in the product topology.
In \eqref{e:rough-intervals} either extreme can
be assigned separately at each position, with a
common sequence for the whole countable list.
\end{theorem}

\begin{proof}
We first fit finitely many late solutions into
one development. Choose a smooth reference datum
$d_0$ in the open set. Given $\epsilon>0$ we
can choose a neighbourhood of $d_0$ and $T_*$
as follows. For data $d_l$ chosen independently
in this neighbourhood we can find $d$ in the open
set with
\begin{equation}\label{e:glued-clock}
                \left|\log\frac{F_{x_l}[d](t)}
                                    {F_{x_l}[d_l](t)}\right|
                          <\epsilon\qquad(t\ge T_*).
\end{equation}
We can do this continuously in the required
fixed orders over compact smooth families.

In the original labels of $d_0$ the late comparison
regions about these positions are disjoint.
Indeed the optical frame components in those labels
are exponentially small in depth, as in
\eqref{e:label-cost}. For the first derivatives use
\eqref{e:transport} also between waits, where
$\cG(k)$ is uniformly positive except for bounded
total time per exit in local units by
\eqref{e:residence}. Thus the diameters in the
original labels tend to zero, including any required
fixed enlargements. Fix a common time $T_0$ after
which they are disjoint.

At each position take a sufficiently late mark
after $T_0$. Copy the data of $d_l$ at that time
into the central part of the corresponding box.
Identify original label charts of density one
by translation, matching the positions $x_l$
in the two solutions. This matches the densities
$\alpha$, so also the lapse on copying the metric.
By \eqref{e:fixed-angle} and finite time stability
the copied data are as close to the reference as
desired in the required orders. Reserve a fixed
large interior containing the backward domains
for future readings in $d_l$. Indeed the moving
boxes in Section~\ref{s:residence} bound these
domains. At the chosen time the box for $d_l$
has bounded optical diameter in the same units
by \eqref{e:mark-size}, so fits in the fixed
enlargement by lifting paths as in \eqref{e:overlap}.

Interpolate on an outer shell and correct there
by Proposition~\ref{p:cube}, with the continuous
choices of Lemma~\ref{l:late-change}. The smallness
tests at the required fixed orders hold by taking
the marks late for $d_0$ and then the neighbourhood
small. Return each change to time zero keeping
the density of $d_0$. One can do this successively.
The support on the way back to $T_0$ stays inside
the respective boxes with strict margins. Thus at
$T_0$ all previous interiors and the regions for
the remaining positions are unaffected. Before
$T_0$ use finite time stability in the original
comparison regions, taking the changes sufficiently
small to preserve the margins for each subsequent
return.

The resulting solution agrees with $d_l$ on
the retained future domains by uniqueness. One
may match the Fermi frames there too, extending
the small rotations across the shells and
transporting back.
Its incident angle at the matched label is
exactly $u_l$. Indeed use the history of $d_l$
there, with the same matrices. Its initial
portion has the required comparison margins
by closeness on a fixed time interval, and the
later readings agree identically. Interleaving
as in \eqref{e:overlap} gives the same limit.
Restore the desired initial surface and clock by
\eqref{e:disk-clock}. The matched new normal
there depends continuously on the parameters.
Indeed the backward maps in the old boxes still
contract exponentially. Their variational
equations have just an exponentially decaying
perturbation in local units, from the velocity
$-Q/(1+P_0)$ and its first derivatives. Use
variation of constants with the contraction
in Section~\ref{s:residence}, absorbing the
bounded losses per exit by the waits. Thus the
finite time choices of the initial point converge
uniformly. Make the small final translations of
transverse coordinates with cutoffs in disjoint
neighbourhoods of the original labels. To compare
at exactly the same time in \eqref{e:disk-clock}
use $|t F'_x(t)|\le C D_t\le C' F_x(t)$ at late
times, by \eqref{e:transport} and \eqref{e:mark-size}.
This proves \eqref{e:glued-clock}. Since the
final operation at a permanent wait also survives
the change of clock, the assertion on final
spectra and \eqref{e:rough-lower} now follows
by choosing those data independently.

For each position join two data in the small
neighbourhood by a path with parameter $\lambda_l$
from zero to one. At zero use
Theorem~\ref{t:rough-returns} with
$L=\max(1,\sqrt t/f_l(t))$, at one use
Theorem~\ref{t:prescribed-termination}. Take
both in the image of a small convex set in the
kernel chart \eqref{e:linear-kernel}.
Apply \eqref{e:glued-clock} to this product of
paths. For all sufficiently late $t_l$, the
continuous function
$g_l=\log(F_{x_l}[d](t_l)/f_l(t_l))$
is negative and positive respectively on the
two corresponding faces. A fixed point of the
map $\lambda\mapsto\lambda-g$ clipped to the
unit cube is therefore an interior zero of $g$.

For each $m$ the strict relative errors $<1/m$
on the first $m$ positions at some common
$t\in\mathcal T$ above $m$ thus give an open
dense set. Intersection proves \eqref{e:joint-lapse}.
Take a countable dense list of target vectors
using positive finite multiples of $\sqrt t$ or
powers $t^\beta$ with $1/2\le\beta<1$.
The sets of limit points are closed and the
exponent bounds follow from \eqref{e:compact-time-depth}
and bounded velocities.
For the interval assertion take directly the data
with the two asymptotic bounds for each finite
assignment in \eqref{e:glued-clock}. Intersect
the open dense sets as for \eqref{e:rough-intervals}
for all finite assignments and precisions, and
take successively longer prefixes.
\end{proof}
\section{The spatial transitions at a centre of inversion}
\label{s:inversions}

At an isolated centre of spatial inversion every twist
vanishes. Its gradient can point in any direction, including
along the slow axis after each change of era. We show that
these gradients can drive the entire evolution at the centre.
A reflection fixing a surface leaves only one normal
direction available.

\begin{theorem}\label{t:inversion}
Fix an integer $A\ge2$. There is an analytic family of
even free coframes on $\TT^3$, depending on $U$, for which
the conclusions about observers and local Killing fields of
Theorem~\ref{t:all-positions} hold for every $U$ with digits
in $\{2,\ldots,A\}$. Use Theorem~\ref{t:fixed-direction}
with $L$ sufficiently large.

The eight fixed timelike geodesics of spatial inversion
have the following additional property. Put
\[
 z_i=(P_i,Q_i)^t=T^i(U,1)^t,\qquad
 p_i=P_iQ_i,\qquad h_i=h(z_i),\qquad u_i=P_i/Q_i .
\]
There are times $t_i\asymp L/p_i^2$, $i$ even, at which
the visible spectra as $i\to\infty$ are $z_i,z_{i+2}$
with limiting weights $1/2$.
The pointed limits have one spatial variable and just
the moment $a_1$ in \eqref{e:gowdy-polynomial}, with
$|a_1|=1$ at the centre of the transition. All other
late limits are translates of these transitions or their
Kasner ends. In particular for $U=1+\sqrt2$ the same
incident angle recurs and
\[
              t_{2j}=(c+o(1))(1+\sqrt2)^{4j},
                    \qquad c>0 .
\]
\end{theorem}

\subsection{Even jets and the two successive reflections}

Use the analytic chart about the identity in
Section~\ref{s:all-positions} with even coframe coefficients.
The adjoint kernel in the odd tests vanishes uniformly for
$2\le U\le A+1$. The chart can be taken analytic jointly in
$U$ and in the input. Indeed the Fourier right inverse at
the identity and the corresponding kernel projection
depend analytically on the three distinct speeds, with
uniform symbol bounds on this interval. Project arbitrary
even inputs onto the kernel of the linearized momentum and
use the implicit function theorem in the complementary space.
At a fixed point of inversion the same argument with
distributions as in Section~\ref{s:all-positions} gives
the submersion onto the \emph{even} momentum jets. Here the
symmetrized functional is supported at just one point,
and the recursion for the momentum uses only even orders
of the rows and odd orders of the equations.

Write $D_i,S_{j,i},X_{j,i}$ for the signed fields of
Section~\ref{s:terminalrows} at $z_i$, before the common
scaling by $e^{-L}$. At an invertible even vertex with even
coefficients let $f=W(\theta_1)$. Then $f$ is odd. At the
centre $D_{i+1}=0$ and
\begin{equation}\label{e:even-step}
 S_{1,i+1}=-\frac{X_3 f}{4p_i(4p_i-2Q_i^2)}S_{1,i},
 \qquad
 \left|\frac{D_{i+2}}{D_i}\right|=
                 \left|\frac{S_{1,i+1}}{S_{1,i}}\right|^2 .
\end{equation}
The first formula follows by multiplying
\eqref{e:row-reflection} by the new determinant, the
second by \eqref{e:hankel-step}. The ratio of parallel
rows denotes their scalar multiplier. The second reflection
uses the same active row whether or not the negative axes
were exchanged. The new coefficients at $i+2$ are even
where regular. Indeed a reflection reverses all three
parities before permutation, and the composition extends
through the intermediate zeros.

The condition $X_3 f\ne0$ at every even step holds on
the complement of a countable list of polynomial zeros in
the independent momentum jets for fixed $U$, with rational
denominators cleared. At each finite stage the end jet is
free by reversing the path as in Theorem~\ref{t:all-positions},
now within the even jets. In coordinates diagonalizing the
rows, adding $x^2\dd z$ to the first varies the indicated
second derivative. Thus none of the tests vanishes
identically. In particular both $X_{2,i},X_{3,i}$ are
nonzero and independent even at the singular odd vertices,
since their cross product is $S_{1,i}$ up to sign.

We need a quantitative version. At all eight centres
we can arrange
\begin{equation}\label{e:even-bound}
 D_{2i+1}=0,\qquad
                 |\log|D_{2i}||\le C/p_{2i}
\end{equation}
simultaneously at the indicated angles.

\smallskip\noindent\emph{Sampling in the even chart.}
Use the Fourier sampling of Section~\ref{s:orders}, with
only cosines, and the logarithmic derivative estimate
\eqref{e:sample-rational}. We verify the minor hypothesis
of its proof. Independent jet coordinates $Y_m$ through
order $m$ are obtained by the momentum recursion in
one fixed direction near the identity. At the identity
write the variation as $H$. The linearized equation says
that the columns of $T$ have zero divergence, where
\[
 T_{ij}=(\mu_i-\mu_j)H_{ij}\quad(i\ne j),\qquad
 T_{jj}=-\sum_i\mu_i H_{ii}.
\]
Use the off-diagonal entries, the common diagonal and two
unused diagonal coordinates as linear coordinates, choosing
the independent jets in this basis. The linear changes and
their inverses are uniformly bounded. In these variables
the symbol $P(k)$ has integer linear entries. At frequency
$k\ne0$ use the kernel columns of
\[
        \det(PP^t)I-P^t\operatorname{adj}(PP^t)P .
\]
These span the kernel and cost $O((1+|k|)^6)$. Include
also the constants. Frequencies $|k|_\infty\le m+6$
suffice for full rank. Indeed a functional on the jets
annihilating them gives, after removal of the cosine
sign at the centre, polynomials in $k$ of degree at
most $m+6$ vanishing on this grid. Hence it annihilates
all the frequencies, and the submersion applies.
In unscaled derivative coordinates the resulting matrix
is integral. A nonzero maximal minor therefore has modulus
at least one. Expressing the columns in the sampled modes
costs $\exp(P_0(m))$ for a fixed polynomial $P_0$, even
on taking minors.

Thus at zero input the needed minor lower bound holds
already in order zero of the parameter expansion. The
upper bounds on complex disks and the high mode tail
follow from the common analytic width and the exponential
sampling weights. The proof of \eqref{e:sample-polynomial}
now applies with no transverse variables. In particular
with probability one all the preceding nonzero tests
pass, and for any of the rational functions below through
step $i$ we have
\begin{equation}\label{e:even-sampling}
                 |\partial_Y H|\le e^{L_i}|H|,
                  \qquad L_i=C(1+i)^C
\end{equation}
with a sample dependent constant. We may include every
word of that length. The degrees after the jet recursion
are at most exponential in a polynomial in $i$ by
\eqref{e:row-reflection}, using order $O(i+1)$.

\smallskip\noindent\emph{Exterior rows at a zero.}
In the coordinates $(y,z,x)$ use the absolute flags of
\eqref{e:sample-flags},
\[
 \mathsf A_i=|X_{3,i}^x|,\qquad
 \mathsf B_i=|(S_{1,i})_y|,\qquad
 \mathsf D_i=|D_i|.
\]
Put
\[
 (a_i,b_i)=-\log(\mathsf A_i,\mathsf B_i),\qquad
 g_i=2\sum_{j<i}a_j .
\]
The selected components and $X_{2,i}^x$ are nontrivial
by constant linear changes of determinant one, so we take
them nonzero at all the centres. The same changes preserve
parity and cost $e^{L_i}$ on the input jets, increasing
the polynomial as necessary. Thus by \eqref{e:even-sampling}
each vector $X_{j,i}$, $j=2,3$, has norm at most $e^{L_i}$
times its last component in modulus. In particular
\[
     |O_i|=2|\nu_{3,i}-\nu_{2,i}|
               \mathsf A_i |X_{2,i}^x|/\mathsf B_i\ge e^{-L_i}.
\]
Here $O_i=p_w$ in the triangular variables, as follows by
the lower triangular factorization, and we used
$|X_{2,i}\times X_{3,i}|\ge\mathsf B_i$. This expression
for $O_i$ continues at the odd vertices.

Use now the highest derivative in $q$ itself. Write
$\partial_{[d]}$ here for variation of $\partial_x^d q$
at the initial vertex. With $c_i=b_{c,i}$, $d_i=b_{b,i}$
in \eqref{e:sample-flags}, at regular jets
\[
 \frac{\partial q_i}{\partial(\partial_x^{2i}q)}
 =\prod_{j<i}\frac{c_jd_j}{(F_j M_j)^2}
 =\frac{\mathsf D_i^2\mathsf B_0^2}
         {\mathsf B_i^2\mathsf D_0^2}
                       \prod_{j<i}\frac{\mathsf A_j^2}{c_jd_j}.
\]
Indeed the top pure $x$ derivative in $F_i$ comes from
$Dq_i$ and that in $M_i$ from $D(c_i/F_i)$ in
\eqref{e:three-pulses}. The change of $q_i$ is $d_i/M_i$.
Telescoping gives the second expression. Hence
\begin{equation}\label{e:even-derivatives}
\begin{aligned}
 |\partial_{[2i+2]}\mathsf B_{i+1}|
 &=\frac{\mathsf B_0^2}{\mathsf D_0^2}
       \frac{\mathsf A_i\mathsf B_i e^{-g_i}}
                         {\prod_{j\le i}|c_jd_j|},\\
 |\partial_{[2i+2]}\mathsf A_{i+1}|
 &=\frac{|O_i|}{|b_{a,i}|\mathsf A_i}
              |\partial_{[2i+2]}\mathsf B_{i+1}|
                       \quad\text{at an exchange}.
\end{aligned}
\end{equation}
For the second equality differentiate
$O_{i+1}M_i=O_iM_i-d_i H_i$ using the notation
of \eqref{e:sample-flags}. The top pure derivative
in $H_i$ vanishes since $B_2x=0$.
Both identities extend by continuity, with no odd
determinant left in the denominators. The indicated
variation can be completed within the even momentum jets
using other pure derivatives of the same order. This
follows from symbol surjectivity with $q$ fixed, checked
at the identity by the column equations above. Those
other derivatives do not enter either calculation, since
the initial twist has pure $x$ symbol only on $q$.

Taking logarithms in \eqref{e:even-derivatives} and
applying \eqref{e:even-sampling} gives
\[
 b_{i+1}=b_i+a_i+g_i-e_i,\qquad
 a_{i+1}=b_i+g_i-f_i\quad\text{at an exchange},
                    \qquad e_i,f_i\ge-L_i .
\]
Otherwise $a_{i+1}=a_i$ and set $f_i=0$. As in
\eqref{e:sample-transfer} the quantity
\[
 I_i=Q_i^2 b_i+(P_i^2-Q_i^2)a_i+p_i g_i
\]
has increment $-Q_{i+1}^2e_i-(P_{i+1}^2-Q_{i+1}^2)f_i$.
It is bounded below since $a_i,b_i\ge-C/p_i$ by the
analytic coefficient bounds of Theorem~\ref{t:fixed-direction}
applied to the squares in \eqref{e:extreme}, whose weights
have size $O(1/p_i)$. Thus $\sum p_i(|e_i|+|f_i|)<\infty$
and $I_i$ has a finite limit.

Use $l_i,k_i,E_i$ of \eqref{e:block-average} and put
$R=\lim I_i/C_z$. The contraction there for
$(b_i-a_i,a_i,g_i)$ gives
\[
 (a_i,b_i,g_i)=R(k_i^2,l_i^2+k_i^2,2l_i k_i)+o(1/p_i).
\]
At even $i$, $m_i=-\log\mathsf D_i$ satisfies exactly
\[
 m_{i+2}-m_i=2(b_{i+1}-b_i)=g_i+g_{i+1}-2e_i
\]
by \eqref{e:even-step}. Since $E_{j+1}-E_j=2l_j k_j$,
summation gives $m_i=R E_i+o(1/p_i)$ along these indices,
proving \eqref{e:even-bound}.

\subsection{The volume between two even vertices}

We determine which terms of the convergent series for $Z$
can contribute near a transition. For a weight $\mu$ write
$Q_\mu(P,Q)=-\mu k(P,Q)$, identifying this quadratic
form with its symmetric matrix. Put
\[
 M=\begin{pmatrix}2&-1\\-1&2\end{pmatrix},\qquad
 M_i=A_i M A_i^t,\qquad z_i=A_i z_0,\qquad
 N_i=|L_Z R_{A_i}|_1 .
\]
Here $A_i$ is the ordinary product. Then
$|\mu|_1=\tr(Q_\mu M)$ for the nonnegative weights in
the sum. In the basis at $i$, write
\[
 Q_\mu(A_i^{-1}(P,Q)^t)=cP^2+rPQ+bQ^2,\qquad
       C=\begin{pmatrix}c&r/2\\r/2&b\end{pmatrix}.
\]
The coefficients are integral, $r$ is odd and
$4bc-r^2\ge3$, by the spatial degrees and the square
bound in Section~\ref{s:polynomials}. In particular
$b,c\ge1$. The exponential in $Z$ after scaling is
\[
                  \exp\{-2\tr(C(LM_i+t z_i z_i^t))\}.
\]
The two endpoint forms for an even $i$ are $h(P,Q)$
and $h(P-2Q,Q)$. Their exponentials agree at
\[
                s_i=L\frac{N_{i+2}-N_i}{h_i-h_{i+2}} .
\]
Indeed with $H=M_i+(s_i/L)z_i z_i^t$ the equality
is $H_{22}=2H_{12}$. The off-diagonal of $M_i$ stays
negative under subtraction and sorting. Both diagonal
entries are comparable to $1/p_i$ by bounded runs of
subtractions, or by applying their updates to the two
squared lengths as in \eqref{e:block-average}. Thus
$s_i\asymp L/p_i^2$.

We have uniformly $\rho=H_{11}/H_{22}>1$. In fact
\[
 \rho=\frac{u_i}{2}+
             \frac{(M_i)_{11}-u_i(M_i)_{12}}{H_{22}},
 \qquad
 H_{22}=\frac{2u_i(M_i)_{22}-2(M_i)_{12}}{2u_i-1}.
\]
If $u_i<2$ the preceding subtraction did not exchange
axes since every digit is at least two. Thus
$(M_i)_{11},-(M_i)_{12}\ge(M_i)_{22}$, giving
$\rho\ge(3u_i-1)/2$. The angle bounds give the margin.

At the tie the cost divided by $L H_{22}$ is
$c\rho+r/2+b$. For $c=1$ it is at least
$\rho+1/2+(r+1)^2/4$. The only term below the common
cost $\rho+3/2$ is the intermediate ordinary weight
$(c,r,b)=(1,-1,1)$, whose coefficient vanishes by
\eqref{e:even-bound}. At equality there are just the
two endpoints and their arithmetic mean, $(1,-1,2)$.
For $c=2$, integrality gives $b+r/2\ge1/2$. For $c\ge3$
use
\[
            c\rho+r/2+b\ge c(\rho-1/4)+3/(4c)>\rho+3/2 .
\]
The excess outside the indicated list is at least a
fixed positive multiple of $b+c$, by coercivity and
the strict margins on bounded lists.

Move now to the actual tie of the two extreme terms
by taking
\begin{equation}\label{e:inversion-times}
 t_i=\frac{L(N_{i+2}-N_i)+m_{i+2}-m_i}{h_i-h_{i+2}},
 \qquad
 V_i(t)=\exp(-2LN_i-2m_i-2h_i t).
\end{equation}
This changes the normalized costs by $O((b+c)/L)$.
All terms outside the list sum absolutely to at most
$e^{-\delta L/p_i}V_i(t_i)$ for some $\delta>0$,
since their coefficients before scaling are bounded
by $\exp(C|\mu|_1)$ and $|\mu|_1\le C(b+c)/p_i$.
This holds also on bounded windows in $p_i(t-t_i)$,
decreasing $\delta$. The next even endpoint at $i+4$
has this strict gap at $t_i$, so $t_{i+2}-t_i\gtrsim L/p_i^2$.

The coefficient at the mean weight gives precisely
$2\sqrt{V_i V_{i+2}}$ including its exponential. To see
this fix $i$ and let $L\to\infty$. At the tie
Proposition~\ref{p:sums} retains a fixed finite list since
$t_i\asymp_i L$ and $d(t_i)\asymp_i L$. On this list
the squares in \eqref{e:positive-sums} equal the scaled
free squares to $O(e^{-K L})$ for any prescribed $K$,
by retaining these finite targets at the initial mark
of Theorem~\ref{t:levels} and inverting the convergent
expansion there to sufficiently high order. Enlarge the
list to include both endpoints. The mean weight has
discriminant $-7$ and is absent from the list of spectra.
Thus just the two endpoints are visible with equal
proportions. Proposition~\ref{p:visible} gives only
$a_1$ in the first model, since the highest moment of
index $j$ gives a nonzero minor of size $j+1$ and
the first minor vanishes. In \eqref{e:ten} just
$\gamma$ remains by the same two spectra. This is the
one-variable case with $\gamma=a_1$ and first twist
$2(2-g)\gamma x$ before the last inversion, as in
Proposition~\ref{p:common-rates}. The normalized volume
in both cases is therefore
\[
 \frac{Z(t)}{Z(t_i)}\ \longrightarrow\
     \frac14\left(e^{-h_i(t-t_i)}+
                         e^{-h_{i+2}(t-t_i)}\right)^2
\]
on these windows, with the right side evaluated at the
fixed time difference. The mean term divided by
$\sqrt{V_i V_{i+2}}$ is independent of $L$ by its
weight. Comparing the three exponentials gives the
asserted factor two. Indeed $Z(t_i)/V_i(t_i)$ stays
bounded above and below by Proposition~\ref{p:sums}.

\subsection{Visibility at arbitrarily late times}

The preceding three-term formula holds with relative
error $O(e^{-\delta L/p_i})$ on the bounded windows.
Between adjacent windows use $V_{i+2}$ as reference.
The logarithm of each ratio of exponential terms is
affine, so the bounds at the two ties suffice for the
terms outside both lists, by H\"older's inequality.
The other terms besides $V_{i+2}$ decrease exponentially
in the normalized distance to their tie. Throughout
$[t_i,t_{i+2}]$ we have
\[
  -\log Z(t)\asymp L/p_i,\qquad d(t)\asymp L/p_i,
                          \qquad H_*(t)\asymp p_i .
\]
Indeed $d(t)$ is comparable to $L+\int_0^t H_*$ by
the coframe estimates and \eqref{e:height-variance},
and then \eqref{e:mark-size} applies.

We identify the velocity as well, allowing coincidences
between numerical frequencies. In the interiors
\[
              p_i\min(t-t_i,t_{i+2}-t)\longrightarrow\infty
\]
the volume tends on normalized windows to a single
exponential. By Proposition~\ref{p:visible} every
translate limit there is Kasner, since the two ends
of a nonconstant limit have distinct heights. Thus
the ordered velocities divided by $p_i$ approach one
of the vectors $k(F z_i)/p_i$ on a fixed finite list,
by \eqref{e:relative-matrix}. Distinct vectors there
have a uniform separation by compactness and irrationality.
For each fixed $i$ at the midpoint of this interval
and $L\to\infty$ the vector belongs to $z_{i+2}$, by
the same finite comparison with \eqref{e:positive-sums}.
This identifies $z_{i+2}$ throughout the interiors.
Indeed first go to the midpoint and then increase $L$
continuously there. The normalized distance to the
two ties stays large throughout, by the lower bound on
their separation. Finite time continuity therefore
keeps the velocities in the same disjoint neighbourhood.

At the ties this identifies the incoming and outgoing
spectra by following the two wings to slowly diverging
distances in a subsequence. The squared profile then
determines all the parameters. In \eqref{e:gowdy-polynomial}
a highest index $j>1$ would add at least $a_j^2$ to
one on the past wing, decaying more slowly than the
profile. In \eqref{e:complex-volume} we have
$S\ge1+b^2$ and
\[
                    C_1\ge1+2a^2+b^2+d^2-|de|.
\]
Each of $a,b,d$ when allowed has smaller positive
rate than $\gamma$, and $e$ has larger rate. Hence
$a=b=d=0$. In either case the remaining expression
is $(1+a_1^2)^2+a_0^2$ with $(a_1,a_0)=(\gamma,e)$
in the second notation. Comparison gives $|a_1|=1$
at the tie and $a_0=0$. The leading minors or
\eqref{e:ten} now give the stated visible proportions.
For $U=1+\sqrt2$ the two-step map has eigenvalues
$1/U,-U$. Thus $N_{2j}$ and $E_{2j}$ divided by
$U^{2j}$ have positive limits, by the updates for
$M_i$ and $(l_i,k_i)$. Equation~\eqref{e:inversion-times}
gives the specified times.

\begin{proof}[Completion of the proof of Theorem~\ref{t:inversion}]
At the fixed labels \eqref{e:even-bound} and
\eqref{e:ordinary-coefficient} give nontermination.
The symmetry is an isometry by uniqueness of the
principal series. Its fixed timelike lines are geodesics.
Off these labels the submersion of Section~\ref{s:all-positions}
holds on unrestricted jets. Thus the conclusion there
excluding every last pair holds with probability one
also in the present sampling. Indeed locally finitely
many Fourier directions suffice for the submersion.
With the other coordinates held fixed the exceptional
parameters for Proposition~\ref{p:ordinary-restart}
are null, even allowing the null set of angles as in
Theorem~\ref{t:closed-space}. Use Fubini and a countable
cover. The observer conclusions follow as in
Theorem~\ref{t:all-positions}.

Finally the nonzero determinant of the three twist
gradients in \eqref{e:twist-gradient} holds with
positive probability at the origin uniformly in angle.
Indeed an input variation $(1-\cos x_{i+1})\dd x_{i+2}$
in row $i$, cyclically, lies in the linearized kernel
throughout. For small equal amplitudes the correction
is quadratic, so the strict condition holds on an
open set of inputs of positive probability. The
intrinsic level test of Theorem~\ref{t:all-positions}
excludes local Killing fields there.
\end{proof}

\subsection{A reflection fixing a surface}

\begin{proposition}\label{p:fixed-surface}
In Theorem~\ref{t:fixed-direction} suppose an involution
preserving the volume density, free metric and mixed
velocity fixes a surface pointwise and reverses its
normal. Every label of that surface has a last Kasner
spectrum.
\end{proposition}

\begin{proof}
The three rows transform locally by constant signs,
with exactly one negative sign, on the normal row.
At a regular vertex with this property $f=W(\theta_1)$
is odd. A tangent field in the row frame stays tangent
on the surface, so all its pure derivatives of $f$
vanish there. Every nonzero first available derivative
in \eqref{e:twist-list} is of odd order $j$ in the
normal direction. Use \eqref{e:hankel-step} with
$m=j+1$. Each reflection negates all three signs
before permutation, so after the even number of steps
the signs have only been permuted.

If the normal is the positive axis the test vanishes
already. If it is the second, only $u<2$ and $j=1$
can give a step. The new ratio is $u/(u-1)>2$ with
normal still second, so this is the last step. If it
is the third, use $(P-mQ,Q)$ before sorting. Whenever
the normal remains third after sorting, the smaller
member is still $Q$. Indeed writing $v=u-m$, this
occurs only for $v>1$ or $v<-2$, giving respectively
ratios $v$ and $-v-1$. These operations strictly
decrease the height and keep the larger member in
$\{\pm P+kQ:k\in\ZZ\}$. Thus after finitely many
operations the test vanishes.

We verify that this finite calculation also suffices
at a quadratic incident angle. At the final regular
vertex write $h$ for its height. Use the straightening
and row dilation after \eqref{e:hankel} with
$w=((P+Q)^2,P^2,Q^2)$. The rescaled rows converge to
constant invertible rows in each finite jet. Indeed
the nonconstant terms potentially of nonpositive weight
are removed by \eqref{e:twist-list}, and none of the
horizontal orders has exactly the twist weight $2PQ$
by irrationality. The straightening uses volume
coordinates and $q|_{x=0}=0$ in the first row.

For any weight $\mu$ of the volume series in this
frame the coefficient under the dilation with parameter
$s$ acquires the factor $s^{2(Q_\mu(P,Q)-h)}$.
Indeed the determinant is unchanged and the factors
listed in the principal coframe calculation of
Section~\ref{s:polynomials} use $w_i-h=\nu_i$.
Consequently every coefficient below $h$ vanishes,
and at equality only the initial determinant square
survives, by evaluation on the constant limit.
Transfer back by \eqref{e:extreme}, which extends
through the intermediate zeros by regularity of the
two endpoints. The common scaling by $e^{-L}$ can be
included before this calculation, since constant row
multipliers transform by the velocity reflections.
Thus \eqref{e:fixed-last} gives precisely $h>0$.
\end{proof}
\contentspart{Terminal levels and their spatial extent}
\section{Formal termination and nearby physical exits}\label{s:formal}

With extra regularity, a single terminal jet determines
how many further steps are visible nearby on the scale
of the logarithm of the distance. We first describe
the degeneracy of the matrix used in this test.

\begin{proposition}\label{p:nullity}
For an invertible free jet with irrational ratio let
$\mathcal R$ be the vertices of the tree \eqref{e:tree}
at which the signed determinant is nonzero. Then
\[
          \dim\ker H_{OA}=\dist(A,\mathcal R)
                                      \quad (O\in\mathcal R).
\]
On each connected component of the other vertices,
$M_{OA}\ker H_{OA}$ is one nonzero cotangent line,
the incident row line from every invertible neighbour.
In particular the order of vanishing of the determinant
is at least this distance. For each target a finite
jet suffices.
\end{proposition}

\begin{proof}
Change the starting point by \eqref{e:change-start}
to a nearest invertible vertex at distance $m>0$,
maximizing the initial run of alternating axes, of
length $k$. Keep the original axis names $1,2,3$
with the run starting at $1$. For $\alpha=\theta_1$,
$B=\alpha\times\theta_2$, $C=\alpha\times\theta_3$
and $f=W(\alpha)$ one has
\[
       B^j f=0\quad(0\le j\le2k-2),\qquad
                              Cf=0\quad(k=2<m).
\]
The first $2k-1$ alternating vertices are closer to
the target, so use \eqref{e:hankel-step} for the first
nonzero derivative. Its determinant formula holds
also for signed parameters by rational continuation.
If $k=2<m$ and $Cf\ne0$, the steps $1,3$ lead to a
nearest invertible point with initial run $3,2,3$,
contradicting maximality.

Use volume coordinates with $B$ along $x$,
$\alpha=h(\dd y+q\,\dd z)$, $q|_{x=0}=0$ and
$\theta_2$ without $\dd x$ component. Set
\[
 p_*=k-\tfrac12,\quad w_3=1,\quad
 w_2=\begin{cases}2&k=2<m,\\2k-1&\text{otherwise},\end{cases}
 \quad w_1=2p_*+w_2+w_3,\quad h_*=\tfrac12\sum w_i.
\]
All terms of weight below $2p_*$ in $q_x=f/h^2$
vanish by the directional tests. Only for $w_2=2$
is a $z$ derivative required, and then $C$ has
nonzero $z$ component. Pull back by the diagonal
powers $t^{w_i}$, dividing the three rows by their
respective powers. The resulting jets stay bounded
and the initial determinant is unchanged.
Writing the current exponents as $h_*+v_i$, we
start with $v=(p_*,-p_*-1,-p_*-w_2)$. Each active
$v_i$ changes sign and the others gain $2v_i$.
The successive active values $b_j$ start with
$p_*,p_*-1,\ldots,1/2$. If the run ends before
the target, the first two entries are $-1/2$ and
the third $k^2-p_*-w_2\ge1/2$. Thereafter the two
positive entries dominate the magnitude of the
one negative entry. Thus every $b_j$ is positive.
At the origin \eqref{e:path-matrix} gives
\[
 H_{ij}=t^{b_i+b_j} H_{ij}^{\rm new},\qquad
 (m_j)_l=t^{h_*+b_j-w_l}(m_j^{\rm new})_l .
\]
Indeed $d_j$ gains $t^{2b_j}$ and $R_{ij}$ gains
$t^{b_j-b_i}$, first away from zeros and then by
regularity. Hence $H=0$ and each column has at most
a $\dd y$ component, the first being nonzero.
For neighbouring singular vertices the matrices
differ by one bordering row and column. By splitting
off the nonsingular block, one of their kernels
embeds in the other by appending zero or removing
the last zero. Their nonzero column images therefore
agree. The determinant assertion follows by expansion
about a matrix of the stated nullity.
\end{proof}

\begin{proposition}\label{p:exterior-line}
Fix an exterior field at a vertex $A$ and let
$\ell$ be the doubly infinite path through $A$
alternating the two reflections that preserve
this field up to sign. For the jets of
Proposition~\ref{p:nullity},
\[
                 X\ne0\quad\Longleftrightarrow\quad
                         \ell\cap\mathcal R\ne\varnothing .
\]
For the forward implication it suffices to test the
part of $\ell$ at distance at most $4(d+1)^2$ from $A$,
where $d$ is the distance from $A$ to the initial
regular vertex. The assertion uses only finite jets
for this test.
\end{proposition}

\begin{proof}
A regular vertex gives the nonzero field at once.
Conversely, start at a regular vertex $U$ at distance
$m>0$ from $\ell$. Denote the length of the initial
alternating run towards $\ell$ by $k$, with the same
axis names as above. Test the first $2k-1$
alternating vertices. Each has distance less than
$m$ from the line. If $k=m$ test also the vertex
at $2m$, still at distance less than $m$ since the
step at $m+1$ runs along $\ell$. If a test succeeds
restart at that regular vertex.

Suppose all these determinants vanish. When $k=2<m$
we can assume $Cf=0$ as before, since otherwise
the regular vertex $13$ gives a run of at least
three at the same distance. If $k=m=1$ test also
$13$ on the line, giving $Cf=0$ in case of failure.
Thus testing and restarting costs at most $2m+2$
edges at each distance, including the possible
change at distance $m$. Summing from $d$ downwards
and including the distance to the initial vertex
gives the stated bound.

It remains to check that failure forces $X=0$.
Use the dilation in the preceding proof. If $i$
is the last axis reflected on reaching $\ell$,
then $X$ is the exterior product of the other two
rows. Its component in coordinate $l$ at the centre
carries the factor
\[
                        t^{v_j+v_r+w_l},\qquad
                            \{i,j,r\}=\{1,2,3\},
\]
where the $v$'s are taken after the last reflection.
Indeed the two row powers sum to $2h_*+v_j+v_r$
and the removed coordinate powers to $2h_*-w_l$.
For $k<m$ the two remaining entries are positive by
the calculation above.

For $k=m\ge2$ take instead $p_*=m$ and $w_2=2m$.
The additional test gives $B^{2m-1}f=0$, so this
dilation still has bounded input. The active values
are $m,m-1,\ldots,1$, leaving the two other entries
$0,m^2-2m$. For $k=m=1$ take $p_*=1$ and $w_2=1$,
using $Bf=Cf=0$. Both other entries then end at zero.
In all cases $w_l\ge1$, proving vanishing by signed
continuation in the dilated jets.
\end{proof}

\subsection{A Taylor polynomial at one permanent point}

At a permanent point $o$ write $F$ for the final pair,
$b_0=b(o)$, $n_\pm^0=n_\pm(o)$ and $F_i=T^iF$.
Compute $\mathcal D_i$ from the true terminal jet by
the signed determinant at $F_i$. In smooth data put
\begin{equation}\label{e:formal-rank}
 r=\inf\{i\ge0:\mathcal D_{i+1}\equiv0
            \text{ as an ambient Taylor series}\},\qquad k_*=b_0+r .
\end{equation}
Take $k_*=\infty$ also at infinite records.
For $y\in\Lambda$ near $o$ let $\lambda=|y-o|$,
$T_*=\log(1/\lambda)$ and write $\delta_j=d_{b_0+j}(y)$,
$\delta_j^\pm$ for the corresponding first depths
at signed counts $n_\pm^0+j$.

\begin{theorem}\label{t:terminal-rank}
Given $l$, take $k$ sufficiently large depending only
on $l$ and the fixed low order setting. Let $P_J$ be
the Taylor polynomial through order $J$ at $o$ of
$H_{F,F_k}$ on the terminal jet. Then for $1\le j\le l$,
\begin{equation}\label{e:single-matrix}
 e^{-C\delta_j}-E\le\sigma_j(P_J(y-o))\le e^{-c\delta_j}+E,
                         \qquad E=C_{o,J}\lambda^{J+1}.
\end{equation}
For the $j$th positive eigenvalue of $\pm P_J$,
zero if absent, use $\min(\delta_j^\pm,\delta_l)$
above and $\delta_j^\pm$ below when $\delta_j^\pm\le\delta_l$.
The exponents are independent of $J$ and $o$. Each
such test requires only a fixed finite order of data.

For smooth data $k_*$ is lower semicontinuous. It is
the supremum of counts attainable along sequences of
prescribed labels tending to the point at depth
$O(T_*)$. If $r<\infty$, then
\begin{equation}\label{e:formal-end}
                F_r=A_{k_*},\qquad \delta_{r+1}/T_*\to\infty .
\end{equation}
For $1\le j\le r$ the bound $\delta_j=O_{o,j}(T_*)$
holds in all closed sets of directions avoiding the
zeros of the leading form of $\mathcal D_j$. It holds
on a proportional relative subball of every small ball
about $o$, also on any diffuse compact set containing
$o$. Under the hypotheses of Theorem~\ref{t:orders},
in particular for analytic data, every permanent point
on the return disks has $r=\infty$.
\end{theorem}

\begin{proof}
Read $F$ on the permanent segment at depth $s\asymp aT_*$
for small fixed $a$. It dominates also at $y$ with
the original signed counts by \eqref{e:local-index}.
From the next mark of $y$ follow the first marks
$s_i$ of the subsequent waits $W_i$ until the desired
total or permanence. There are boundedly many by
strict height contraction and the comparison of count
with height. Choose $F_k$ strictly downstream of their
merging points. At every intervening mark $b$ read
back to $F$ in the original time origin and recompute
the path matrix $H[b]$. Then
\[
 |D_F[b]|\ge |D_F(o)|/2,\qquad
                  \|H[b]-P_J(y-o)\|\le C_{o,J}\lambda^{J+1}.
\]
Indeed at the first slice choose $a$ with
$e^{C_J s}\lambda^{J+2}\le\lambda^{J+1}$ and then take
precision $e^{-Ms}\le\lambda^{J+2}$ in
Proposition~\ref{p:deep}. Taylor expand one order
further. Propagate just the determinant, the rows
times determinant and velocity jets of $F$ using
the fixed list, summing the errors over doubling
bands. Division is only by the determinant at $F$.
Signatures add along these comparisons by the common
invertible endpoint, with accuracy fixed before
varying $J$ for the endpoint signs.

Apply \eqref{e:change-start} through $W_i$ as for
\eqref{e:depth-eigenvalues}. With $c_i$ ascending
edges the first block has inertia
$N_\pm(W_i)-n_\pm^0+c_i$ and the second is
$H_{W_i,F_k}$. The changes of basis, inverses and
inverse first block cost $e^{Cs_i}$. This remains
true on late slices of the same wait by summability
of the errors in its own rows from $s_i$ onward.
There the second block has norm at most $e^{-c s_{i+1}}$
by the rescaling in \eqref{e:small-path}, or arbitrarily
small at permanence. Min--max at first attainment gives
the lower bound, subtracting the auxiliary hyperbolic
planes. For the upper bound use the last large depth
ratio before attainment or cutoff, and otherwise the
first slice at $s$. This proves \eqref{e:single-matrix}
by the eigenvalue perturbation bound.

Over the fraction field of formal series the rank
of $H_{F,F_k}$ is $\min(k,r)$. Indeed the leading
minors are $\mathcal D_i/\mathcal D_0$. At finite
$r$ pass to the invertible vertex $F_r$. Its first
twist is identically zero. On every simple path
starting there by descent the entire matrix vanishes
by the dilation in Proposition~\ref{p:nullity}
with all twist derivatives zero. The argument works
over this field by substituting $h+\xi$ for the
formal variable $h$, straightening in $\xi$ by
formal ODEs and taking the constant coefficient
in the dilation parameter after clearing half powers.
Every other vertex of count at least $b_0+r$ is
reached by such a path, so all corresponding determinants
vanish formally. The rank assertion follows by
\eqref{e:change-start}.

A nonzero leading form of degree $m$ gives a leading
minor bounded below by $c\lambda^m$ away from its
zero directions. Since the matrices are bounded,
\eqref{e:single-matrix} gives the required logarithmic
depth. The polynomial avoidance argument of
Theorem~\ref{t:select} supplies proportional subballs.
For finite $r$ truncate first through $(J+1)(r+1)$.
Every minor of order $r+1$ vanishes through this
degree, hence the product of the top $r+1$ singular
values is $O_{o,J}(\lambda^{(J+1)(r+1)})$. Taking
the root and returning to order $J$ gives
$\sigma_{r+1}(P_J)=O_{o,J}(\lambda^{J+1})$.
Use the lower bound with arbitrary $J$. These two
arguments also give the finite order tests for any
specified multiple of $T_*$. Counts up to $b_0$ are
locally attainable at bounded depth by \eqref{e:counts}.
Since $D_F(o)\ne0$, \eqref{e:prefix-jet} and polynomial
avoidance give attainment of $\pi(F)$ on a sequence
at logarithmic depth. Thus $\pi(F)\le k_*$, proving
the first identity of \eqref{e:formal-end}. Under
\eqref{e:orders} each fixed count is attained at
depth $O_n(T_*)$ in the radius $\lambda$ disk ball
by Lemma~\ref{l:tangent}, proving the infinite formal
order assertion.

If $\delta_r=O(T_*)$ (no condition for $r=0$), the
long wait reached has spectrum exactly $F_r$. Indeed
at a mark after the first reading with depth at most
$C'T_*$ and count $b_0+r$, its own determinant has
modulus at least $e^{-C_1 C'T_*}$. Propagating this
target as above gives its Taylor polynomial at $o$
to error $O_{o,J}(\lambda^{J+1})$ for $J>C_1C'+1$.
Every other such target vanishes formally. The first
arrival cannot skip the count by \eqref{e:formal-end},
and no second wait at comparable depth can be the
same spectrum. Thus the next first depth divided by
$T_*$ tends to infinity.

For lower semicontinuity consider the closed set
$K_N=\{b\le N\}$. For each locally fixed target the
squared determinant and tensor squares of its rows
times determinant, read from each true terminal jet,
have compatible extensions of every finite order on
$K_N$. Indeed only a fixed finite list of waits is
possible there. Use the net construction of
Section~\ref{s:disks} from late levels $s=2^jL$ with
mesh $e^{-C_l s}$ at order $l$. On intersections,
differences cost $e^{-Ms}$ with $M$ arbitrary by
Proposition~\ref{p:deep}. Products of adjacent
partitions and a cutoff to the $ce^{-2C_l s}$
neighbourhood cost at most $e^{4l C_l s}$, summable
against this precision. The limiting jets agree with
the individual terminal readings. If $b_0<j\le k_*(o)$
and $k_*(y)<j$ along a sequence, all points belong
to $K_{j-1}$. The target $F_{j-b_0}$ has a nonzero
finite jet at $o$ and zero series along the sequence,
a contradiction. For $j\le b_0$ use lower semicontinuity
of $b$.
\end{proof}

\subsection{One free jet across a change of level}

Preserve orders of all the preceding extensions on
the lines of Theorem~\ref{t:select}. This costs only
another zero-dimensional set at each of the two
section choices, since for each fixed order the
available differentiability can be increased arbitrarily.
The higher order lift coordinates define the same lines
by retaining the two original transverse coordinates.
Theorem~\ref{t:terminal-rank} then gives
$d_j(x)=O_{o,j}(\log(1/|x-o|))$ throughout a punctured
interval for every $j\le k_*(o)$. In particular $k_*>b$
only at countably many points, each isolated in some
$\{b<j\}$. The locally bounded regions of $k_*$ and
$b$ coincide. The three interval alternatives of
Section~\ref{s:forced} therefore apply to $k_*$ too.
On a perfect part, a bound on $b$ gives the same
bound on $k_*$ by taking other points of that part
arbitrarily close.

In fact the first $r$ further steps can be read
one by one. Retain also the lines of
Corollary~\ref{c:window-exclusion} for all positive
rational $\alpha$, using Proposition~\ref{p:deep}
at each order and the limiting choice of sections
in Section~\ref{s:deep}. At a permanent point use
signed distance $x=\pm\lambda$ along the line and
write $a_i x^{m_i}$ for the leading term of
$\mathcal D_i$ there, $0\le i\le r$. Put
$p_i=(F_i)_1(F_i)_2$ in the original units at $o$,
$n_i=m_{i+1}-m_i$. For every fixed finite prefix,
at all sufficiently close points on either side
the steps from $F$ are consecutive ordinary peaks.
In the time origin of the terminal jet their centres
and signs are
\begin{equation}\label{e:terminal-peak-times}
\begin{aligned}
 t_{*,i}(x)
   &=\frac{n_i T_*+\log |a_i/a_{i+1}|}{2p_i}
                                           +O(e^{-cT_*}),\\
 \sigma_i(x)&=\operatorname{sgn}(a_i a_{i+1}x^{n_i}).
\end{aligned}
\end{equation}
The slopes $n_i/(2p_i)$ are positive and strictly
increasing. Moreover
\[
                n_j\ge c_0 (p_i/p_j)n_i
                         \qquad(0\le i\le j<r)
\]
with $c_0$ independent of the point and prefix.

Indeed the prefix is attained by depth $C T_*$
by Theorem~\ref{t:terminal-rank}. Start where $F$
still dominates at depth comparable to $aT_*$
with $a$ sufficiently small. Throughout the intervening
range $J$ is exponentially small in $T_*$ by
\eqref{e:window-exclusion}. For this use the late
readings in Proposition~\ref{p:deep} from the first
sufficiently deep level, retaining the fixed list
around the final pair. The centre has a permanent
segment so these readings exist to every finite
order on a neighbourhood. At a nearby mark the
retained terms agree with the original ones to
exponential accuracy relative to $Z$ by
\eqref{e:intermediate}. The lower envelope must
therefore pass through each $F_i$ in order to reach
the stated count. At each tie apply
Proposition~\ref{p:isolated}, with comparison lengths
at least $cT_*$ in incoming units. As in the proof of
\eqref{e:single-matrix} the signed determinants of
the prefix agree up to common sign with their terminal
Taylor polynomials through any fixed order $J'$ to
$O(\lambda^{J'+1})$. Taking $J'>\max m_i$ in this
prefix gives \eqref{e:terminal-peak-times} from the
tie formula, since the velocities vary by $O_o(\lambda)$.
The comparison lengths give strict separation of
successive slopes. Finally the depth at each peak
is comparable to $n_i T_*$ by \eqref{e:mark-size}.
Use \eqref{e:compact-time-depth} for two peaks, with
$B$ fixed after the two slopes, and let $x\to0$.
This gives the last bound.

\begin{corollary}\label{c:terminal-front}
For each of these steps, let $z_0$ be the phase of its
passage or of its ending when present. In a neighbourhood
of $o$, for every sufficiently late harmonic time $t$
there is exactly one such crossing of this step on
each side. With
\[
        R=\frac{2p_i t-\log|a_i/a_{i+1}|-z_0}{n_i},
\]
their positions satisfy
\begin{equation}\label{e:terminal-front}
     x_\pm(t)=\pm e^{-R}(1+O(e^{-ct})),\qquad
     \frac{\dot x_\pm}{x_\pm}=-\frac{2p_i}{n_i}+O(e^{-ct}).
\end{equation}
Each crossing is spatially transverse on the line and
lies on a spacelike hypersurface $\Im\SI=0$.
\end{corollary}

\begin{proof}
In the variable $\xi=e^R x$, on compact intervals
avoiding zero, \eqref{e:terminal-peak-times} and
Proposition~\ref{p:isolated} give the profile
\eqref{e:ratio} at
$z=z_0+n_i\log|\xi|$, with the indicated orientation
on each side. The error is exponentially small, also
for the time derivative at fixed $x$, where one uses
$2p_i\partial_z$. We show that this precision holds
through any fixed number of $\xi$ derivatives as well.

In density one coordinates, $\SI$ is a rational
expression in the four fields \eqref{e:four} and their
first two spatial derivatives. Indeed in $Z\cW$ the
magnetic part uses $Z^{1/2}$ times the curl in volume
coordinates of $g\mathcal V/Z^{1/2}$, with covariant
differentiation. The electric part uses $Z$ times
the mixed Ricci tensor and the quadratic terms in
$\mathcal V$. The only denominator factors are $Z$
and $\tr((Z\cW)^2)$. On the scaled interval
\[
      Z\asymp e^{-(2m_i+h(F_i)n_i/p_i)R},\qquad
                        |\tr((Z\cW)^2)|\asymp p_i^4
\]
by the two volume terms and Lemma~\ref{l:read}.

Both numerator and denominator can be replaced by
polynomials of fixed degree in $\xi$ to error
$e^{-M R}$ in any fixed $C^l$, for prescribed $M$.
Indeed use \eqref{e:absolute-length} from a mark of $o$
of depth comparable to $aR$, $a$ small. The starting
word bounds hold by Proposition~\ref{p:deep}, and
$\mathcal L=O(R)$ up to the observation, so one fixed
truncation suffices. In the resulting expressions
at fixed time the $j$th derivatives in the original
labels cost at most $C_{j,n}(1+R)^{C_n}e^{C_j a R}$.
Here the exponents of the exponentials in
\eqref{e:abs-table} are nonpositive, and the chart
changes and their derivatives cost $e^{C_j a R}$
independently of truncation. Thus take Taylor degree
above $M+l+2$, then $a$ small, then the truncation
large. A time derivative only changes the fixed
polynomials and the required order.

Normalize both polynomials by the common size of
the denominator. Their values are bounded and the
denominator is separated from zero. The model itself
is rational in $\xi$ on each side since $n_i$ is an
integer. Clear both denominators and use equivalence
of norms on polynomials of bounded degree to pass
from the value estimate to $C^l$. By transversality
at $\xi=\pm1$ this proves \eqref{e:terminal-front}
by implicit differentiation. Every crossing of this
step sufficiently near $o$ is in these intervals
by \eqref{e:terminal-peak-times}. The optical spatial
derivatives are exponentially small in incoming units
there by Proposition~\ref{p:isolated}, while the time
derivative of $\Im\SI$ is bounded away from zero in
the same units. This proves the spacelike assertion.
\end{proof}

Under Theorem~\ref{t:orders} these pairs exhaust
all late passages and endings at positive velocity
scale on each retained line. In analytic data it
suffices to discard just the countable exceptions
of Corollary~\ref{c:line-positive}. Indeed order
preservation there gives the same leading terms
and \eqref{e:line-positive} supplies the required
exponential accuracy throughout each fixed prefix.

More precisely, on a compact inner segment with
infinite records at the endpoints let
$K_N=\{o:b(o)\le N\}$. These sets are finite since
they are closed and $k_*=\infty$ makes each point
isolated. For fixed $N$ the list
\[
         o\in K_N,\qquad 0\le i\le N-b(o)
\]
therefore gives exactly $2\sum_{o\in K_N}(N+1-b(o))$
distinct passages at each sufficiently late time and
two endings for each listed ratio below two. Each
has $D_T\asymp T$. Conversely, given $\eta>0$, all
sufficiently late passages and endings with
$D_T\ge\eta T$ belong to such a finite list.

To see exhaustiveness take a sequence of these
crossings tending in position to $o$. The current
height is bounded below by $c\eta$ by
\eqref{e:mark-size}, hence the current count is
bounded. The point $o$ must be permanent since any
fixed mark of $o$ can be read at the nearby labels
by \eqref{e:local-index}. Take a fixed further
prefix long enough that its last height, even up
to the bounded unit changes, would be below $c\eta$.
Thus $T\le C T_*$ by the last peak time in
\eqref{e:terminal-peak-times}. If $T/T_*\to0$,
the permanent comparison at $o$ transfers throughout
the observation by the label bounds, giving only
Kasner there. Otherwise pass to comparable times.
Now \eqref{e:window-exclusion} applies. At a crossing
one cannot have a single mass tending to one by
Proposition~\ref{p:visible} and Lemma~\ref{l:read}.
The two neighbouring terms therefore give a tie
within bounded normalized time. This is a step of
the stated prefix and Corollary~\ref{c:terminal-front}
applies. Both $b(o)$ and its index increment are
bounded in terms of $\eta$ by the height comparison,
as required.

At an endpoint $o$ of a constant open interval
$k_*=N$ with $m=k_*(o)<N$, put $r=m-b_0$, $n=N-b_0$.
Read $F$ on $K_N$ near $o$. Its determinant and rows
are recovered by local square roots with fixed signs
and division by the nonzero determinant. This gives
one ambient jet of free vacuum data smooth along the
closed one-sided interval, with all differentiated
constraints by composition. On this jet
\[
 \begin{array}{c|l}
  0\le i\le r & \mathcal D_i\text{ has finite order at }o,\\
  r<i\le n & \mathcal D_i\text{ is flat at }o,\\
  i=n+1 & \mathcal D_i\text{ is flat throughout the interval}.
 \end{array}
\]
Indeed $F_n=A_N$, and at every interior point the
formal end from its own terminal pair is $A_N$.
Earlier formal vanishing on the common path would
force vanishing there too. Thus for $i\le n$ the
interior zeros are locally finite and of finite order.
The actual wait $A_m$ on the higher side begins at
most at logarithmic depth and its successor at more
than every logarithmic multiple. Changing to $A_m$
costs at most powers of inverse distance at every
fixed order, and its positive twist is flat at the
endpoint since it equals $4p_m\mathcal D_{r+1}/\mathcal D_r$.
\section{The determinants on an orbit of a common exterior field}
\label{s:orbit-rank}

The first and last regular vertices on a path of alternating
reflections can be located on a single orbit. A vertex
between them may disappear at particular points. At either
end even an isolated loss of regularity is excluded by the
nonintegral ratio of the velocities.

Use the path $\ell$ in Proposition~\ref{p:exterior-line},
numbered by the integers. Write $D_i$ for the determinant
at $i$ and $S_i$ for the product of $D_i$ and the row
to be reflected towards $i+1$. The latter can also be
read at $i+1$ using the reverse step, up to sign.
Use smooth free rows with irrational ratio, and let
$I$ be a nontrivial connected orbit arc of $X\ne0$.
We allow either endpoint to be included.

\begin{theorem}\label{t:orbit-rank}
The indices $i$ with $D_i$ not identically zero on $I$
form a nonempty interval in $\ZZ$. At each finite end
of this interval the determinant is nowhere zero on $I$.

At a point of $I$ let $a,b=a+l+1$ be consecutive
indices with nonzero determinants. Then with order
taken along $X$,
\begin{equation}\label{e:orbit-orders}
 \operatorname{ord} D_{a+j}=j(l+1-j),\qquad
 \operatorname{ord} S_{a+j}=j(l-j)
                      \qquad(0\le j\le l).
\end{equation}
At every intermediate vertex $i$, after removal of their
respective orders the rows $S_{i-1},S_i$ have exterior
product of order $l+1$. Outside the smallest interval
containing the indices regular at that point, all
determinants are flat there, as are the rows $S_i$ on
edges with both vertices outside.

There is a finite order version for either direction
from a vertex regular throughout $I$. Number that vertex
zero and the chosen direction positive. If $D_{m+1}=0$
on $I$, for some $0\le k\le m$ we have
\[
    D_k\ne0,\qquad D_{k+1}=\cdots=D_{m+1}=0
                      \qquad\text{throughout }I .
\]
It suffices to use the moments in \eqref{e:hankel}
through index $2m+1$, with $f_0,\rho,\kappa$ of class
$C^d$ in the flow coordinate, $d\ge 2m+1$ and $d>\rho-1$.
Here $\rho=1+2\mu/q$, where $\mu,\nu$ are the two
initial velocities in the chosen order and $q=-(\mu+\nu)$.
\end{theorem}

\subsection{Transport of a rational function}

We prove the finite order assertion first. We only need
to exclude an endpoint of a component of $D_k\ne0$,
where $k$ is largest among $0,\ldots,m$ with this set
nonempty. Take $k>0$ and work in a short flow box about
such an endpoint. Use the coordinates of \eqref{e:hankel}
with $\beta^2=q$ and put
\[
   g_i=f_{i+1},\qquad G=\sum_{i=0}^{2k}g_i w^i,\qquad
   \mathcal D=\partial_r+\partial_w,\qquad
                c=\rho\kappa,\quad h=\rho-1 .
\]
Computing through degree $2k-1$ so that no derivative
of $g_{2k}$ is needed, we have
\[
           \mathcal D G=h(G-g_0)/w-cG^2+O(w^{2k}).
\]
There is a polynomial pair $T,P$, unique up to scale,
with
\begin{equation}\label{e:rank-orbit-pade}
 \deg T\le k,\qquad\deg P\le k-1,\qquad
                   TG-P=O(w^{2k+1}) .
\end{equation}
Indeed the coefficients at powers $k,\ldots,2k-1$
give a linear system for the nonconstant coefficients
of $T$ with determinant $\pm\det(g_{i+j})_{0\le i,j<k}$.
This is nonzero. The condition at degree $2k$ follows
from the vanishing of the next determinant. Thus $T(0)$
is nonzero, where here evaluation is in $w$.
Uniqueness already holds with the error $O(w^{2k})$.

We may choose the scale to give the linear transport
\begin{equation}\label{e:orbit-transport}
        \mathcal D T=cP,\qquad
           w\mathcal D P=h(P-g_0T).
\end{equation}
In fact begin with $T(0)=1$. The differences in
these equations, dividing the second by $w$, form
another polynomial pair with the same degree bounds.
Applying $\mathcal D$ in \eqref{e:rank-orbit-pade} shows
that this pair satisfies the approximation to
$O(w^{2k})$. It is a scalar multiple of $T,P$, which
can be removed by a common integrating factor.

Writing $T_i,P_i$ for the coefficients of $w^i$,
we have
\[
 T_i'=cP_i-(i+1)T_{i+1},\qquad
 P_i'=(h-i-1)P_{i+1}-hg_0T_{i+1}.
\]
This system extends the coefficients in $C^d$ to the
endpoint $r_*$, since $g_0=f_0'/h$. The pair
$(T_k,P_{k-1}+f_0T_k)$ is constant and nonzero.
Indeed otherwise multiplication by $w$ would contradict
uniqueness. Also $T,P$ have no common root, since
division by a common factor nonzero at zero would
contradict the same uniqueness. A common root at
$r_*$ with $w\ne0$ is equally impossible, by uniqueness
for \eqref{e:orbit-transport} along a short characteristic
through that point.

Consider the characteristic $w=r-r_*$ and put
$U=P(r,w)$, $V=T(r,w)$ on it. If $T_0(r_*)=0$ then
both values start at zero and
\[
               wU'=h(U-g_0V),\qquad V'=cU .
\]
Any first nonzero Taylor term of $U$ through degree $d$
would have degree $h(r_*)$, by the extra order in $V$.
This is impossible by irrationality. Choose
$\max(0,h(r_*))<\eta<d$ and set
$M=\sup_{0<|w|\le\delta}|w|^{-\eta}|U|$ on the given
side. Then $|V|\lesssim M|w|^{1+\eta}$.
Multiplying the first equation after division by $w$
by an integrating factor comparable to $|w|^{-h(r_*)}$
and integrating from zero gives $M\le C\delta M$.
This would give common roots away from zero.

Thus $T_0$ remains nonzero. At the endpoint the
approximation still holds and gives a unique pair even
with error $O(w^{2k})$. Indeed cross multiplication
gives a polynomial of degree below $2k$ vanishing to
that order, and the pair is coprime with at least one
degree maximal. Singularity of the linear system above
would give a second solution with zero constant term
in the denominator. This proves $D_k(r_*)\ne0$,
as required.

\subsection{Reading both sides of a zero}

By Proposition~\ref{p:exterior-line} there is a regular
vertex at every point of the arc. If $D_i$ vanishes
throughout $I$, near each point restart at a regular
vertex on one side of $i$ and apply the finite order
assertion towards $i$. At the last regular vertex so
obtained the next determinant vanishes along the arc in
this neighbourhood. Hence every moment $g_j$ computed
from that vertex vanishes there by the recursion, giving
vanishing on the whole ray. Thus locally the set of regular
indices has a fixed extreme vertex towards $i$, regular
throughout that neighbourhood. This extreme and the
choice of side agree on overlaps. Connectedness proves
the interval assertion, including regularity at its
finite ends.

At one point restart at $a$. The order of $g_0$ there
is $l$ by \eqref{e:hankel-step} and the first row of
\eqref{e:hankel}. If $g_0$ is flat, the moment recursion
makes all $g_i$ flat. This also proves the determinant
assertion on an infinite ray of zeros, since a finite
order would give another regular vertex.

The first transverse component of $S_{a+j}$ is, up to
sign,
\begin{equation}\label{e:orbit-shift}
           D_a A^{2j+1} J^{j^2}
                     \det(g_{r+s+1})_{0\le r,s<j} .
\end{equation}
Indeed at regular intermediate steps use the monic
polynomial $T_j(w)$ in the proof of \eqref{e:hankel}.
The constant term is $J^j A/a_1^{(j)}$, and by Cramer's
rule in the approximation through degree $2j-1$ it is
the ratio of the ordinary to the shifted moment determinant
up to sign. Multiplying by the formula for $D_{a+j}$
gives \eqref{e:orbit-shift} by continuation. Two independent
choices of first transverse vector with $A\ne0$ suffice
to give the order of the row.

For finite $l$ put $\delta=\rho-2$ at the point.
Write $(L)_i=L(L-1)\cdots(L-i+1)$. In the variable
$r$ centred there, $g_i$ to order $l-i$ has coefficient
\[
                  c_0(l)_i/(\delta)_i,\qquad c_0\ne0,
\]
using zero when $i>l$. Indeed the nonlinear terms in
the recursion have higher order. Both leading determinants
are nonzero after factoring the respective powers of
$r$ from their rows and columns. For the ordinary one
the matrix is proportional to
$((l)_{i+h}/(\delta)_{i+h})_{0\le i,h<j}$.
After row scaling its columns evaluate the polynomials
\[
              (l-x)_h(\delta-x-h)_{j-1-h}
\]
at $x=0,\ldots,j-1$. They form a basis in degree
below $j$ by triangular evaluation at
$l,l-1,\ldots,l-j+1$, since $\delta$ is nonintegral.
For the shifted one replace $l,\delta$ by
$l-1,\delta-1$. This proves \eqref{e:orbit-orders}.
Finally $S_{i-1}\wedge S_i=\pm D_i^2\iota_X\mathrm{vol}$,
giving the order of the exterior product after division
and completing the proof.
\section{Velocity transport around a closed orbit}
\label{s:orbit-monodromy}

There is a test for an end of an alternating path that
uses just one derivative of the initial coframe. Follow
the common exterior field around a closed orbit. Its
linear return acts on the normal plane. A second linear
return on this plane uses the two transverse velocities.
At a last regular vertex the spectra of these two
returns satisfy an integer relation.

Use volume coordinates and the ordered pair of rows
$\alpha,\beta$ to be reflected alternately, with
$X=\alpha\times\beta$. Write their velocities as
$p,-p-q$, where $q>0$, and put $u=p/q$. The velocities
may vary in space. Keep the first swap without further
sorting, so at vertex $k$ we have $p_k=p-kq$ in place
of $p$. Suppose $2u\notin\ZZ$ along the orbit. Use
single valued rows there.

Let $x(s)$ be a closed orbit of $X$ of period $T$.
Write $F_s$ for the derivative of the flow on the
quotient by $X$, from the initial plane to the plane
at $x(s)$. Take the determinant $J(s)$ in the area form
$\alpha\wedge\beta$ on these planes. Thus $J(0)=1$.
The mixed free velocity acts on the quotient, since
$X$ is an eigenvector. Write $V(s)$ for that action
pulled back by $F_s$. Set
\[
 H=F_T,\qquad \delta=\det H,\qquad
                  l(s)=2\int_0^s q J\,\dd s .
\]
For $w\notin[-l(T),0]$ define the return on covectors
\begin{equation}\label{e:orbit-matrix}
 \begin{aligned}
  \dot B&=-\frac{2J}{w+l(s)}
                   (V^t+\tfrac12 q I)B,\qquad B(0,w)=I ,\\
  \mathcal M(w)&=H^{-t}B(T,w).
 \end{aligned}
\end{equation}

\begin{theorem}\label{t:orbit-monodromy}
Suppose $D_{m+1}$ vanishes throughout the orbit, with
sufficiently high finite regularity for this fixed
$m\ge0$. Let $k\le m$ be the last index before it with
$D_k$ nonzero somewhere on the orbit. The return $H$
has a positive eigenvalue $\rho$.

If $\delta\ne1$, put $w_*=l(T)/(\delta-1)$. Then
$\mathcal M(w_*)$ has eigenvalue
\begin{equation}\label{e:orbit-resonance}
        \frac{\delta^k}{\rho}
            \exp\left(-\int_0^T\frac{(2p+q)J}{w_*+l(s)}\,\dd s\right).
\end{equation}
If $\delta=1$, put
\[
        A=\frac{\int_0^T J V\,\dd s}{\int_0^T J q\,\dd s},
        \qquad
        \bar u=\frac{\int_0^T J p\,\dd s}{\int_0^T J q\,\dd s} .
\]
For $H=I$ the eigenvalues of $A$ are
$\bar u-k,-1-\bar u+k$. For $H$ with distinct
eigenvalues the diagonal entries of $A$ in an
eigenbasis of $H$ are this pair, in some order.
For nontrivial unipotent $H$, $A$ preserves its
eigenline.
\end{theorem}

The formulas use only the transverse velocity in the
original frame. In particular the measured orbit need
neither generate a circle action nor admit a second
commuting flow.

\begin{proof}
By Theorem~\ref{t:orbit-rank}, $D_k$ is nowhere zero
on the orbit. Its finite order proof uses just
$2u\notin\ZZ$ in avoiding the integral exponents.
We compare \eqref{e:orbit-matrix} at vertices zero
and $k$.

Use a basis of unit area at $s=0$. Put
$a_j=F_s^*\alpha_j$, $b_j=F_s^*\beta_j$, written
as columns, so $[a_j,b_j]=J$. First consider regular
steps. With
\[
  d_j=\frac{W(\alpha_j)}{4p_j},\qquad
  R_j=d_j^{-1}a_j a_j^t
         \begin{pmatrix}0&1\\-1&0\end{pmatrix},
  \qquad G_j(s,w)=I+R_j/w ,
\]
write $V_j$ for the pulled back velocity at step $j$.
The change of velocities obeys
\begin{equation}\label{e:orbit-gauge}
    \dot R_j=2J(V_{j+1}^t-V_j^t),\qquad
                   V_j^tR_j-R_j V_{j+1}^t=qR_j .
\end{equation}
Indeed suppress $j$ and put $N=\beta\cdot\curl\alpha$.
The Lie derivative gives
$\dot a=N a+4p d b$, and the two new columns are
$\tau a+d b,-a/d$, with
$(2p-q)\tau=N-\tfrac12 X\log|d|$.
In the basis $a,b$ the matrix $R$ takes $b$ to
$(J/d)a$ and kills $a$. Its derivative in the
fixed initial basis, expressed in $a,b$, is
\[
            2J\begin{pmatrix}
                -2p &(2p-q)\tau/d\\
                 0  &2p
               \end{pmatrix}.
\]
This proves both formulas by the velocities of the
two new columns.

By \eqref{e:orbit-gauge}, $G_j(s,w+l(s))$ takes
solutions at vertex $j+1$ to solutions at $j$. The
product $G=G_0\cdots G_{k-1}$ extends through all
intermediate zeros. To see this, use the projective
series $F$ in \eqref{e:hankel} in the transported
coordinates, choosing the first component of $a_0$
nonzero. The matrix $w^k G$ is monic of degree $k$
and each column $(P,Q)^t$ satisfies
\[
                        F P-Q=O(w^{2k}).
\]
In fact each $wI+R_j$ carries the next projective
series to the previous one. Taking an exterior
product with that projective column gives a factor
$w^2$ at each step, since the scale of the image is
nonzero at zero for regular consecutive rows in a
generic basis. The coefficients of powers
$k,\ldots,2k-1$ determine the lower coefficients
of $P$ by the Hankel matrix of size $k$. Its
determinant is nonzero by $D_k\ne0$. The remaining
equations determine $Q$. Thus the product and its
transport identity extend by rational continuation.
Its determinant is one.

At $T$ the columns have been acted on by $H^t$.
Consequently
$G(T,w)=H^tG(0,w/\delta)H^{-t}$, and
\begin{equation}\label{e:orbit-intertwine}
    \mathcal M_0(w)G(0,w)
        =G\big(0,(w+l(T))/\delta\big)\mathcal M_k(w).
\end{equation}
The determinant $D_{k+1}$ vanishes, so $W(\alpha_k)=0$
along the orbit. Thus $\dot a_k=N_k a_k$, giving
a constant line and a positive eigenvalue $\rho$
of $H^t$ on that line. Along it $V_k^t$ has eigenvalue
$p-kq$. For $\delta\ne1$, $w_*$ is a fixed point of
the affine change in \eqref{e:orbit-intertwine},
outside the excluded interval. The two returns are
conjugate. Integrating the equation on the constant
line and using
$\int_0^T 2qJ/(w_*+l(s))\,\dd s=\log\delta$
gives \eqref{e:orbit-resonance}.

For $\delta=1$ compare at infinity. As
$G(0,w+l(T))=G(0,w)+O(w^{-2})$ and $G(0,\infty)=I$,
the coefficients of $1/w$ in the two returns differ
by a commutator with $H^{-t}$. These coefficients
are $-l(T)H^{-t}(A_j^t+I/2)$ at the two vertices.
The matrix $A_k^t$ preserves the constant line, with
eigenvalue $\bar u-k$ there and trace $-1$. For
$H=I$ the two matrices $A_j$ agree. For distinct
eigenvalues their diagonal entries agree in the
eigenbasis. For a single Jordan block in upper
triangular form for $H^t$, the lower left entry of
the commutator vanishes, so $A_0^t$ also preserves
the eigenline of $H^t$. This gives all three assertions.
\end{proof}

\subsection{An obstruction stable at first order}

The two returns can both have distinct positive
eigenvalues and still violate \eqref{e:orbit-resonance}
for every $k$. This gives an open condition using only
first derivatives, independent of the length of the
alternating path.

\begin{corollary}\label{c:orbit-monodromy}
There is a nonempty relative $C^1$ open set of smooth
free vacuum data on a solid torus with a hyperbolic
closed orbit of $X$ on which every $D_m$, $m\ge0$,
is nonzero somewhere. On a nonempty perfect subset
of the orbit every point has arbitrarily large indices
with nonzero determinants.
\end{corollary}

Here the path keeps alternating the same two axes.
Only its initial part follows the ordinary descent.

\begin{proof}
Use $z=(z_1,z_2)^t$ in a disk and $s$ of period one.
At constant velocities $k(u,1)$ of \eqref{e:pair},
$u>1$, $2u\notin\ZZ$, take the coframe
\[
 \binom{\alpha}{\beta}=\dd z-L z\,\dd s,\qquad
 \gamma=\dd s,\qquad L=\begin{pmatrix}-a&b\\-b&1+a\end{pmatrix},
 \qquad a=\frac{u^2-1}{2u+1}.
\]
Indeed momentum reduces to
$a(2u+1)-u^2+1=0$. The exterior field is
$\partial_s+(Lz)\cdot\partial_z$. On its central
orbit $H=e^L$, $J=e^s$ and $w_*=2$.
In \eqref{e:orbit-matrix} multiply $B$ on the left
by $e^{-sL^t}$ to obtain
\[
 \mathcal M(w_*)=
   \exp\big(-L^t-\diag(u+1/2,-u-1/2)\big).
\]
For small positive $b$ the orbit is hyperbolic and
both matrices have distinct positive eigenvalues.
Equation~\eqref{e:orbit-resonance} would require
\[
       \pm\sqrt{(u-a)^2-b^2}
        \ \pm\sqrt{(a+1/2)^2-b^2}=k-u-1/2 .
\]
As $u-a>a+1/2$, all four functions of $b$ are
nonconstant. Avoiding equality is open since only
finitely many integers can enter the bounded range.
The closed orbit persists under small $C^1$ changes,
and the returns vary continuously there. Since
$\delta$ stays separated from one, the list of
possible $k$ remains bounded. This proves the first
assertion by Theorem~\ref{t:orbit-monodromy}.

On the orbit set $b(x)=\sup\{j:D_j(x)\ne0\}$.
Where it is locally bounded, it is locally constant
by Theorem~\ref{t:orbit-rank}. Each complementary
interval of the closed set of local unboundedness
keeps its value at either endpoint, by applying the
same theorem to a closed subarc reaching the endpoint.
Thus the closed set is nonempty by compactness, has
no isolated points and $b$ is unbounded on each
of its relatively open parts. Otherwise the adjacent
intervals would also be bounded in a smaller part.
As $b$ is lower semicontinuous, $b=\infty$ on a
dense $G_\delta$ there. Successive disjoint closed
subballs give the asserted perfect subset.
\end{proof}
\section{A winding test after a change of direction}
\label{s:homogeneous-winding}

The two covectors on the transverse plane retain their
winding through an alternating path. The closed curve
on which we compute it can cut across the orbits.
We use this freedom to test a sequence starting in
one direction and continuing in another, on a plane
with a dilation symmetry.

\subsection{A polynomial homotopy}

Use $\alpha,\beta,X$ as in
Section~\ref{s:orbit-monodromy}. Keep the swap
convention in its proof so that
$\alpha_i\wedge\beta_i=\iota_X m$ with $m$ the volume
form. Signs at ascents can be chosen this way. The
velocities may vary. Assume the requisite finite
jet orders and nonzero velocity divisors.

\begin{proposition}\label{p:orbit-line-winding}
On any family of jets with invertible first and
last vertices of an alternating path there is a
homotopy from the initial to the last active row
through nonzero forms annihilating $X$. In particular
for any field $Y$ nowhere parallel to $X$ the winding
of $(\alpha(Y),\beta(Y))$ on a closed curve is unchanged.
\end{proposition}

One can also identify the ends of the curve by a
diffeomorphism $\Psi$ of constant positive Jacobian $J_0$
with
\begin{equation}\label{e:orbit-line-deck}
     \Psi^*(\alpha,\beta,Y)=(A_0\alpha,B_0\beta,c_0Y)
\end{equation}
for positive constants, keeping the velocities.
In this case close the two components of the pair
by positive rescalings.

\begin{proof}
In the plane of covectors annihilating $X$ write
$[a,b]$ for the determinant in the area convention
$[\alpha,\beta]=1$. On a regular path use
\[
 R_i a=\alpha_i[\alpha_i,a]/d_i,\qquad
 d_i=W(\alpha_i)/(4p_i),\qquad
 P(w)=\prod_{i=0}^{n-1}(wI+R_i),
\]
in increasing order, where $p_i$ is the active
velocity. Then
\[
     \det P(w)=w^{2n},\qquad P(0)\alpha_n=\alpha .
\]
Indeed $R_i\alpha_{i+1}=\alpha_i$. The polynomial
extends to all jets with $D_n\ne0$ by the Hankel
argument after \eqref{e:orbit-gauge}, applied at a
single point. In these units the transverse determinant
at that point is one. Both identities continue.
Thus $(1+w)^{-n}P(w)\alpha_n$, for $0\le w\le\infty$,
gives the homotopy.

Under \eqref{e:orbit-line-deck} put $l=A_0 B_0/J_0$.
By reflection the multipliers at vertex $i$ are
$A_0 l^i,B_0 l^{-i}$. Each $R_i$ gains $l^{-1}$,
so that $P(w)\alpha_n$ pulls back to
$A_0 P(lw)\alpha_n$. Use a positive continuous factor
on $w$ ending at $1/l$ times its starting value.
This gives the homotopy of directions on the identified
curve. To see the winding assertion, complete the
nonzero rows continuously to oriented pairs, using a
metric on the identified plane bundle. The choices of
second row form a convex set after fixing the first.
One can therefore use the prescribed pairs at both
ends of the homotopy, after positive rescalings to
respect the identification. Evaluation on $Y$ gives
the result.
\end{proof}

\subsection{A homogeneous connection on the plane}

Take the angular cover of the punctured $(x,y)$ plane
with a translation variable $\chi$ and volume
$\dd\chi\wedge\dd x\wedge\dd y$. Use the free coframe
and velocities
\begin{equation}\label{e:homogeneous-winding}
 \begin{gathered}
 (\alpha,\beta,\gamma)=(\dd\chi+\zeta,\dd x,\dd y),
 \qquad \dd\zeta=-F\,\dd x\wedge\dd y,\\
     (\nu_\alpha,\nu_\beta,\nu_\gamma)=(-sV,s,-V),
                         \qquad s>1,\quad V=s+1 .
 \end{gathered}
\end{equation}
Here $\zeta$ is on the plane and $s$ is irrational.
The free momentum vanishes. Suppose $F$ is nowhere
zero and
\[
     TF=-k F,\qquad T=A x\partial_x+B y\partial_y,
                   \qquad A,B,k>0 .
\]
Allow $F$ to be multiplied by any positive constant
under a positive diagonal map on $(x,y)$ lifted by
a positive whole number of turns. This includes
a single valued $F$ on a finite cover.

First ascend by reflecting in $\alpha$. At the
resulting vertex, now indexed zero, use the pair
coming from $\beta,\gamma$ in either order and
continue alternately. Write $D_j$ for the determinant
after $j$ steps of this alternation. Its common exterior
field is $X$, with sign chosen for the order $\beta,\gamma$.
Set
\begin{equation}\label{e:homogeneous-field}
 \bar X=a F_y\partial_x-b F_x\partial_y,\qquad
 a=\frac{1}{8\nu_\alpha(\nu_\beta+3\nu_\alpha)},\qquad
 b=\frac{1}{8\nu_\alpha(\nu_\gamma+3\nu_\alpha)} .
\end{equation}
Indeed this is the projection of $X$ by
\eqref{e:row-reflection}. Both constants are positive.

\begin{theorem}\label{t:homogeneous-winding}
For any fixed $n\ge0$ take sufficiently high finite
order. If $\bar X$ is everywhere transverse to $T$,
the determinant $D_{n+1}$ is nonzero somewhere.

More generally let $0<k<2(A+B)$ and $n\ge2$.
If $D_{n+1}$ vanishes identically there must be
a ray on which $\bar X$ is parallel to $T$ and
$D_n=0$.
\end{theorem}

For example the transversality holds whenever
$x F_x/F$ and $y F_y/F$ are both nonpositive.
One can take $F=(x^{2l}+y^{2h})^{-c}$ with positive
integers $l,h$, $A l=B h$ and $c>0$.

\begin{proof}
For any diagonal map $(x,y)\mapsto(d_1 x,d_2 y)$
as above multiplying $F$ by $d_*$, lift to the
$\chi$ coordinate with multiplier $d_0=d_1d_2d_*$
and a translation depending on $x,y$. This gives
multipliers $d_0,d_1,d_2$ on the initial three forms
since the difference of the two connections after
scaling is closed. We work on the angular cover where
it is exact. The same applies to the flow of $T$.
Thus the zero sets descend to the space of directions.
It is a circle, since one can use a unit circle
arc over the given number of turns, identifying its
ends by the diagonal map followed by a dilation.

The two rows at vertex zero evaluated on
$Y=\partial_\chi$ give
\[
 \left(-\frac{\partial_y\log|F|}{2(\nu_\beta+3\nu_\alpha)},
        \frac{\partial_x\log|F|}{2(\nu_\gamma+3\nu_\alpha)}\right).
\]
This pair winds once per turn, up to sign, since
$\dd\log|F|$ evaluates to $-k$ on $T$. Indeed on
the unit circle $\dd\log|F|$ can be joined to
$-x\,\dd x-y\,\dd y$ by linear interpolation.
Start on the positive $x$ axis and use the
same positive rescalings at the ends, multiplying
the latter form by a suitable positive function.

If $\bar X$ is transverse, any orbit covers the
circle of directions. Indeed use a smooth positive
time change removing the radial power of the field.
A finite angular arc then takes bounded time in a
fixed parameter interval and the logarithmic radius
changes by a bounded amount. If $D_{n+1}$ vanishes,
Theorem~\ref{t:orbit-rank} gives a common last regular
vertex through $n$ on this orbit, hence on all the
rays. Its active row $\delta$ has zero twist. Since
$[X,Y]=0$ and $\lie_X\delta$ is proportional to
$\delta$, its value on $Y$ vanishes everywhere or
nowhere. The winding must be zero, contrary to
Proposition~\ref{p:orbit-line-winding}.

\smallskip\noindent\emph{Radial directions.}
Assume now $D_n\ne0$ on every ray of tangency and
$D_{n+1}=0$ everywhere. We compute the derivative
of the angular field there. Use local coordinates
$(t,\theta)$ with $T=\partial_t$. At a tangency
write $\bar X=q(\partial_t+v(\theta)\partial_\theta)$
with $q\ne0$ and put $\lambda=v'(\theta)$ at the zero.
The field is nowhere zero by $TF=-kF$.

Put $K=A+B,\ C=K-k,\ L=K+C$. Initially assign
$w=(C,A,B)$ to the three exterior fields. The
corresponding row weights under dilation are
$r_i=w_i+\delta$, where
$\delta=(L-\sum w_i)/2$ is the degree of the
determinant. Under reflection update
\[
             w_i\longmapsto 2(w_j+w_l)-w_i ,
\]
leaving the other two unchanged. These rules follow
by inserting the row powers in \eqref{e:row-reflection}
with volume of degree $L$. In particular the weights
of $X_i$ and $S_i(Y)$ are $-w_i$ and $K-w_j-w_l$.
The number
\[
        I=\sum_i\nu_i w_i=-s^2 A-V^2 B+sV k
\]
is invariant by the velocity reflection.

At vertex $n$ let $l$ index $X$ and take $i$ to
be the active index if $S_i(Y)\ne0$ there, the
other member of the pair otherwise. In both cases
$S_i(Y)\ne0$ since $\bar X\ne0$. Write $j$ for
the remaining index. The momentum equation gives
\[
 (\nu_i-\nu_j)X\log|S_i(Y)|
  =2\nu_i X\log|D_n|-(\nu_j-\nu_l)\Div X .
\]
Indeed this is the first identity of
\eqref{e:two-momenta} for cyclic rows at constant
velocities. The twist term vanishes on evaluation
at $Y$ since either the twist of row $i$ is zero
or row $j$ kills $Y$. Divide by $q$ and use the
degrees, with $(\Div X)/q=K-w_l+\lambda$. Thus
\begin{equation}\label{e:radial-rate}
      \lambda=-\frac{I-\nu_i C-\nu_l K}{\nu_j-\nu_l}.
\end{equation}

Write $b_0=s+V$ and $a_0=s$ or $V$ according to
the initial choice of the pair. The three velocities
in active, other and retained order at $n$ are
\[
      -a_n b_0,\quad (a_n-b_0)b_0,\quad
                 -(a_n-b_0)a_n,\qquad a_n=a_0+n b_0 .
\]
Consequently \eqref{e:radial-rate} is
\[
     \lambda=-\frac{K r^2-k r b_0+I}{r^2-b_0^2},
                 \qquad r=a_n\ \text{or}\ b_0-a_n .
\]
Both choices give $\lambda<0$. Indeed $a_n>2b_0$,
and at $k=2K$ the numerator for $r=a_n$ is bounded
below by $(2sV-s^2)A+(2sV-V^2)B>0$. For
$r=b_0-a_n<-b_0$ use the lower bound at $k=0$.

Finally on the coordinate axes the sign of
$(\dd x\wedge\dd y)(T,\bar X)$ is the sign of $F$.
At any tangency in an open quadrant the sign of $q$
is fixed in that quadrant. In fact
\[
        A x F_x+B y F_y=-k F,\qquad
        b A x F_x+a B y F_y=0
\]
fix the two products as multiples of $F$, since
$a\ne b$. Each zero of the angular component is
simple and all have the same crossing sign within
a quadrant by $\lambda<0$. The equal signs on
the axes therefore exclude all zeros. The first
assertion now gives a contradiction.
\end{proof}

\subsection{Passage across the radial directions}

Near the degree $k=K=A+B$ the moment equations
control a loss of rank on a radial direction. The
case of equal degrees has a special feature. A
closed form on a sector then gives a primitive of
the angular area density. We describe the restriction
at this degree as well.

Keep \eqref{e:homogeneous-winding} and the numbering
after the first reflection. Put
\begin{equation}\label{e:radial-parameters}
 b_0=s+V,\qquad t=a_0/b_0,\qquad
 J=I/b_0^2,\qquad
 \lambda_*=\frac{Kt^2+kt+J}{1-t^2}.
\end{equation}
Thus $1/3<t<2/3$ in either order of the pair.

\begin{theorem}\label{t:radial-connection}
Suppose $J>0$, $s$ satisfies no nonzero rational
polynomial of degree at most three,
\[
          8/9\le k/K\le4/3
\]
and at least one of $K/\lambda_*, k/\lambda_*$
is irrational. If some $D_{n+1}$ vanishes identically,
then $k=K$ and $D_2=0$ everywhere.
At this degree the multiplier $d_1d_2d_*$ from
the proof of Theorem~\ref{t:homogeneous-winding}
must differ from one.

The result uses finite order for each fixed $n$.
This order can be uniform for $s$ in compact
subintervals of $(1,\infty)$, with the stipulated
irrationalities.
\end{theorem}

The condition on the two ratios is automatic
if $2K-k$ is positive rational and $J$ is a
rational quadratic polynomial in $t$ with nonnegative
quadratic coefficient. Indeed rationality of both
ratios would give rational $K,k,\lambda_*$. Then
$(K+\lambda_*)t^2+kt+J-\lambda_*=0$ is impossible.
In the notation of \eqref{e:tangent-exponents}
with $s>1$, the quadratic coefficient is
$q(H)=v+z-(R-N)$.

\begin{proof}
By Theorem~\ref{t:homogeneous-winding} there is
a radial direction. At each such direction take
the last $m\le n$ with $D_m\ne0$ there. At this
vertex the active row has zero twist on the ray.
Use $\alpha_m,\beta_m$ for the ordered pair,
with $\alpha_m$ active. The calculation
of \eqref{e:radial-rate} applies with
\begin{equation}\label{e:radial-options}
   \lambda=-\frac{K r^2-k r+J}{r^2-1},
 \qquad r=\begin{cases}
       t+m&\alpha_m(Y)\ne0,\\
       1-t-m&\alpha_m(Y)=0 .
           \end{cases}
\end{equation}
At $m=0$ both entries on $Y$ are nonzero. In that case
\[
  C+\lambda=\frac{C-(s^2 A+V^2 B)/b_0^2}{1-t^2}<0 .
\]
Also $\lambda<0$, since the numerator $Kt^2-kt+J$
equals $-t^2 k-(1-2t)B$ for $a_0=s$ and
$-t^2 k+(2t-1)A$ for $a_0=V$.
For $m\ge1$ and $|r|>1$ we again have
$\lambda<0$ and $C+\lambda<0$ by
\[
      C+\lambda=-\frac{k r(r-1)+C+J}{r^2-1}.
\]
In fact $r>4/3$ or $r<-4/3$. The remaining
case is
\begin{equation}\label{e:radial-source}
        m=1,\qquad \alpha_1(Y)=0,\qquad
        \lambda=\lambda_*> |C| .
\end{equation}
All the inequalities in sign are uniform on the
stated compact intervals after dividing by $K$.
In particular all radial directions are simple
and some have positive $\lambda$, by the crossing
argument at the end of Theorem~\ref{t:homogeneous-winding}.

\smallskip\noindent\emph{Orders at a ray.}
On each interval between successive radial directions
take the largest $l\le n$ with $D_l$ nonzero somewhere.
It is nonzero on the interval by
Theorem~\ref{t:orbit-rank}. We show that $D_l$ has
bounded vanishing order at each end. The same holds
for $S_l(Y)=D_l\alpha_l(Y)$ if it is nonzero on
the interval.

Use a coordinate $z$ on the space of directions
centred at an end, and $\tau$ with $T=\partial_\tau$.
Locally lift the dilation with generator
$T+C\chi\partial_\chi$ by using a connection $\zeta$
of degree $C$. This is possible also for $C=0$
by taking $\zeta$ proportional to $\dd\tau$ with
an angular coefficient. Write
\[
          \bar X=Q(\partial_\tau+v(z)\partial_z),
          \qquad v(0)=0,\qquad v'(0)=\lambda .
\]
Choose the sign of $X$ according to the ordered pair.
On this interval multiply the last active row by
$f=f(z)$ so $\lie_X(f\alpha_l)=0$. This is a scalar
equation since $W(\alpha_l)=0$. Its coefficients after
division by $Q$ depend just on $z$.

Use the polynomial of
Proposition~\ref{p:orbit-line-winding} from $m$ to $l$,
put $N=l-m$ and write
\[
     \sum_{i=0}^N w^i A_i=P(w) f\alpha_l,\qquad
        A_0=f\alpha_m,\qquad A_N=f\alpha_l .
\]
The velocity on the initial transverse plane of
this path is $V_m$, with active value $p_m$.
Then
\begin{equation}\label{e:radial-transport}
 \lie_X A_i+(N-i)(\Div X)A_i
  =2\big((p_m-(i+1)b_0^2)I_2-V_m^t\big) A_{i+1},
                    \qquad A_{N+1}=0 .
\end{equation}
Indeed in \eqref{e:orbit-gauge} the transported
nilpotent is the pullback of $R_i$ multiplied by
the area Jacobian. Thus the derivative of the
intrinsic polynomial uses
$\lie_X+(2b_0^2-w\Div X)\partial_w$.
Multiplying out and using $p_l=p_m-N b_0^2$ gives
\eqref{e:radial-transport}.

Each $A_i$ has a fixed degree, the degree of $A_N$
plus $(N-i)w_X$, with $-w_X$ the degree of $X$.
At $\tau=0$ use the components on $Y,\partial_z$.
Equation~\eqref{e:radial-transport} becomes a linear
system with derivative $v(z)\partial_z$ and bounded
coefficients. Its solutions grow at most as a fixed
power of $|z|^{-1}$. The exponent can be taken
uniform. Indeed after division by $Q$ the diagonal
blocks at zero are triangular. Their diagonal entries
use only the degrees, $\lambda$ and
$(\Div X)/Q=K-w_X+\lambda$. Rescale the components
by constants to make all strictly triangular entries
at zero smaller than $K$. Integration in $\log|z|$ now gives
the bound, using $|\lambda|/K$ bounded below.
In particular $|f|$ has this upper bound.

For $l\ge1$ put $u=t+l$. The momentum at the
last vertex gives
\begin{equation}\label{e:radial-volume}
    X\log|D_l|=(1-2u)X\log|f|-(u^2-1)\Div X ,
\end{equation}
by the first equation of \eqref{e:two-momenta}.
Integrating and using homogeneity gives a lower
bound by a power of $|z|$ for $|D_l|$ since $1-2u<0$.
For $l=0$ the bound is immediate. Also $A_N(Y)$
is constant along $X$ and so has a power lower
bound at $\tau=0$ if nonzero. This gives the bound
for $|S_l(Y)|$. These estimates show by Taylor's
theorem that $l$ agrees on all intervals, as does
the choice of $S_l(Y)$ identically zero or nonzero
on their interiors.

\smallskip\noindent\emph{A positive radial rate.}
Fix a ray of \eqref{e:radial-source}, so $l\ge1$.
Suppose first $l>1$. At vertex one put $d=W(\alpha_1)/(4p_1)$
and write $e\ge1$ for its angular order. This order is
finite with a uniform bound. Indeed by \eqref{e:hankel}
a sufficiently high order of $d$ would give $D_l$
of higher order than just proved, as $X$ is tangent.

We record the leading moment calculation here.
In the transported coordinates of \eqref{e:hankel}
write $a$ for the first component of $\alpha_1$,
chosen nonzero locally, $J_0$ for the area Jacobian
and $M_i=a^2 J_0^i f_{i+1}$. Thus $M_0=d$.
Let $R$ be the row degree of $\alpha_1$ and use
$\lie_X\alpha_1=\mathcal N\alpha_1+4p_1d\beta_1$.
For $i\ge1$ the recurrence gives
\[
 -2b_0^2(2t+2+i) M_i
    =(X-2\mathcal N-(i-1)\Div X)M_{i-1}+O(z^{2e}).
\]
Indeed $Xa/a=\mathcal N+O(z^e)$ and
$X\log|J_0|=\Div X$. The leading terms are independent
of the transported basis, of degree $2R-L-iw_X$,
where $L=2K-k$. On the ray
$\mathcal N/Q=R+\lambda_*$ since $\alpha_1$ kills
$Y$ and is proportional to $\dd z$ there.
Thus after removal of the common factor $z^e$
the moments at zero, up to a nonzero common factor
and a geometric progression, are
\[
 \frac{(a_*)_i}{(b_*)_i},\qquad
 a_*=\frac{L+(2-e)\lambda_*}{K+\lambda_*},
 \qquad b_*=1+2(t+1),
\]
using rising factorials. The size $l$ Hankel
determinant vanishes by $D_{l+1}=0$. Hence
$a_*$ or $b_*-a_*$ belongs to $\{0,-1,\ldots,2-l\}$.
Indeed, if the row factors $(a_*)_i$ do not vanish,
clearing denominators leaves the polynomials
$(a_*+x)_j(b_*+x+j)_{l-1-j}$ at $x=0,\dots,l-1$.
Evaluate also at $x=-a_*-i$ to test the basis
by triangularity. Since $a_*<2<b_*$ we get
\begin{equation}\label{e:radial-resonance}
      k=(j+2)(K+\lambda_*)-e\lambda_*,
                 \qquad 0\le j\le l-2.
\end{equation}
In particular $K/\lambda_*$ is irrational. This
already excludes $k=K$ when $l>1$.

We claim $S_l(Y)$ is nonzero on the open intervals.
Otherwise use the same polynomial from $m=1$ to $l$
with last row now
$A_N=\iota_{\bar X}(\dd x\wedge\dd y)$,
which is proportional to $\alpha_l$. This form
has Lie derivative $(\Div X) A_N$. Thus
\eqref{e:radial-transport} holds with $N-i-1$
in place of $N-i$ on its left. The coefficients
have at most finite order poles in $z$. Indeed
the polynomial uses rational expressions with
denominators powers of $D_l$ and units by
Proposition~\ref{p:orbit-line-winding}, so finite
Taylor expansions suffice using the bound above.

The two diagonal entries on the left at zero after
division by $Q$, apart from $v(z)\partial_z$, are
\[
       k+(N-i-1)(K+\lambda_*),\qquad
                    (N-i)(K+\lambda_*) .
\]
To see this use degree $K+(N-i-1)w_X$ for $A_i$,
subtract $C$ on the $Y$ component and add
$\lambda_*$ on the $\partial_z$ component.
For $i<N$ neither entry is an integer multiple of
$\lambda_*$, by \eqref{e:radial-resonance}.
Starting at $N$ and working backwards, a leading
pole is therefore impossible. Moreover all limiting
forms are nonzero multiples of $\dd z$. Indeed
$V_1^t$ acts on this line by $p_1$, so the right
side acts there by $-2b_0^2(i+1)$.
In particular $A_0=f\alpha_1$ has a nonzero limit
and $\alpha_l=A_N/f$ is regular and nonzero at the
ray. With $M$ the order of $D_l$ we now get
\[
       K r^2-k r+J+(r^2-1+M)\lambda_*=0,\qquad
                              r=1-t-l .
\]
This is the momentum calculation of
\eqref{e:radial-options} using $\alpha_l$ horizontal.
Explicitly, if $R_l$ is its degree then
$\lie_X\alpha_l/Q$ tends to $(R_l+\lambda_*)\alpha_l$
and $X\log|D_l|/Q$ to its degree plus $M\lambda_*$.
All terms on the displayed left are positive, a
contradiction.

For $l=1$ we also have $S_1(Y)$ nonzero on the
open intervals. Otherwise the transported potential
$U_1$ with initial value zero before the first
reflection satisfies $X U_1=0$, by
$\dd U_1=2\iota_{\overline{V_1Y}}(\dd x\wedge\dd y)$.
On the two intervals adjoining a positive radial
rate this implies $U_1=0$. Indeed $U_1$ has degree
$k$ and is regular at the ray, approached along
an orbit with $\tau\to-\infty$. But $D_1U_1$ is
a nonzero constant times $F_{yy}$ or $F_{xx}$
according to the order. To check this, $D_1$
is a linear combination of $F F_{yy}$ and $F_y^2$
with nonzero first coefficient by \eqref{e:hankel}
along the initial $y$ direction, or likewise with
$x$. Changing $F$ by $4\nu_\alpha c$ adds
$cD_1U_1$ to this determinant by
Theorem~\ref{t:fraction-free}. Take the adjoining
interval within the quadrant on which
$yF_y/F$ exceeds its value at tangency. At both
ends the two logarithmic derivatives have the same
values by the two tangency equations. An affine
function of $y$ cannot have the same nonzero value
of $yF_y/F$ there unless this ratio is constant,
and likewise for $x$. This proves the claim.

For $l=1$, the finite positive order $e'$ of
$\alpha_1(Y)$ at the ray must satisfy
$C=(e'-1)\lambda_*$. Indeed
$\lie_X\alpha_1=\mathcal N\alpha_1$ gives the same
rate on $Y$ and on the angular component. Thus
$C=0$ by \eqref{e:radial-source}.

\smallskip\noindent\emph{The angular primitive.}
On the open intervals put
\[
   \delta=\alpha_l/\alpha_l(Y)-\alpha,\qquad
   Z=\delta(T),\qquad \sigma=\dd x\wedge\dd y .
\]
This is a horizontal form of degree $C$.
By integrability and translation invariance,
$\dd\delta=F\sigma$. Also
$\delta(\bar X)=-D_0^2$ for the sign of
\eqref{e:homogeneous-field}. Hence
\begin{equation}\label{e:radial-primitive}
     \bar X Z=-C D_0^2-F\sigma(T,\bar X).
\end{equation}
The quotient defining $Z$ has at most a finite
order pole at each ray by the bounds on $S_l(Y)$.
Such a pole of order $i\ge1$ would require
$C=i\lambda$ by \eqref{e:radial-primitive}.

If $C=0$, the function $Z$ therefore extends and
$\dd Z=-F\iota_T\sigma$. It is strictly monotone
on the angular cover. Its multiplier is $d_1d_2d_*$
by covariance, which proves the assertion at this
degree.

Suppose $C\ne0$. Hence $l>1$ and
\eqref{e:radial-resonance} holds. A pole of $Z$
can only occur for $C<0$ and $\lambda<0$ by
\eqref{e:radial-source}. Also $|\lambda|\le K/3$,
so \eqref{e:radial-options} requires $m=0$ or
$m=1$ and $\alpha_m(Y)\ne0$. Indeed for $m\ge2$
we have $r>2$ or $r<-1$, both excluded.
Apply the same leading moment calculation at this
$m$. Now $\mathcal N/Q$ is the row degree minus $C$
on the ray, by evaluation on $Y$. With $e_0$ the
finite angular order of the twist at $m$, the two
parameters become
\[
              \frac{k-e_0\lambda}{K+\lambda},
                         \qquad 1+2r .
\]
The first is positive, hence it must equal
$B_*=1+2r+j_0$ for a nonnegative integer $j_0$.
Put $z_0=\lambda/K$. Using $C=i\lambda$ gives
\[
 z_0=-\frac{B_*-1}{i+e_0+B_*},\qquad
 \frac{k}{K}=1-i z_0,\qquad
 \frac{\lambda_*}{K}=\frac{j+1+i z_0}{e-j-2}
\]
by \eqref{e:radial-resonance}. On eliminating $J$
between \eqref{e:radial-parameters} and
\eqref{e:radial-options},
\[
 (1-t^2)\frac{\lambda_*}{K}
   =(1-r^2)z_0+t^2-r^2+(1-i z_0)(t+r).
\]
After the substitutions and clearing the denominator
this is a rational polynomial equation in $t$ of
degree at most three. It fails at $t=1$.
There $z_0<0$ and the right side is $2(1-i z_0)$
or $-3(1+i)z_0$ according as $m=0$ or $1$.
This excludes all poles.

The form $\delta$ need only be used on the open
intervals. Its contraction $Z$ now extends with one
derivative, and at each radial direction
\[
       Z=-D_0^2/Q=\Theta Fxy,\qquad
       \Theta=-\frac{A}{16\nu_\alpha^2 a h_*},
       \qquad h_*=\frac{b k}{(a-b)B}.
\]
Here $a,b$ and the sign of $Q$ use
\eqref{e:homogeneous-field}. Put
$h=yF_y/F$ and $g=xF_x/F=(-k-Bh)/A$. The radial
directions are exactly $h=h_*$. By
\eqref{e:radial-primitive},
\[
 \bar X (Z-\Theta Fxy)=-F^2
 \left[\frac C{16\nu_\alpha^2}+b k-(a-b)B h
         +\Theta\big((a-b)gh+a h-b g\big)\right].
\]
The bracket is a quadratic in $h$ with nonzero
leading coefficient and one root $h_*$. Both
signs of $h-h_*$ occur since the crossings are
simple. Choose an interval on the side free of
the other root. Along an orbit across this interval
$Z-\Theta Fxy$ is strictly monotone. Yet it tends
to zero at both ends. In fact it has degree $C$ and
vanishes to at least first order at $\tau=0$, while
along the orbit $\tau=\lambda^{-1}\log|z|+O(1)$
near either end and $1+C/\lambda>0$.
This contradiction proves the theorem.
\end{proof}

\subsection{Zeros away from the axes}

Allow the twist in \eqref{e:homogeneous-winding}
to change sign. At a multiple zero inside a quadrant
one can compute all the leading powers directly.

\begin{proposition}\label{p:interior-twist-zero}
At an angular zero of finite
order $e\ge2$ away from the coordinate axes,
in either order of the pair,
\[
 \operatorname{ord} D_j=e+j^2(e-2),\qquad
 \operatorname{ord} S_j(Y)=e-1+j(j+1)(e-2).
\]
Here order means a power times a unit and $S_j$
uses the row to be reflected next.
For each fixed upper bound on $j$, it suffices that
$F=z^e f$ in an angular coordinate $z$ centred at
the zero, with $f$ nonvanishing and of sufficiently
high finite regularity depending on this bound.
\end{proposition}

\begin{proof}
As above take $U$ initially zero before reflecting
in $\alpha$, so $U_0=4\nu_\alpha/F$. At any regular
step use $h_j=\alpha_j(Y)$, $g_j=\beta_j(Y)$,
$d_j=W(\alpha_j)/(4p_j)$ and $t_j=t+j$.
We use the sign of $X$ for the ordered pair.
Then
\[
 XU_j=2b_0^2(2t_j-1)h_jg_j,\qquad
 U_{j+1}=U_j+h_j^2/d_j,\qquad g_{j+1}=-h_j/d_j .
\]
The first identity follows by evaluating the potential
equation on $X$. Since $z_x,z_y$ are both nonzero,
\[
         Xz=Q z^{e-1}+O(z^e),\qquad
         \Div X=(e-1)Q z^{e-2}+O(z^{e-1}),
\]
with $Q=\pm(a-b)e f z_xz_y\ne0$ by \eqref{e:homogeneous-field}.

Inductively the orders of $U_j,h_j,g_j$ are
$-e,-1+j(e-2),-1-j(e-2)$, and that of $D_j$
is as stated. This holds at $j=0$ by the first
reflection. The momentum equation
\eqref{e:two-momenta} reads
\[
  4p_j(1-2t_j)d_jg_j/h_j=
      (1-2t_j)X\log|D_jh_j|
      +2t_j X\log|D_j|+(t_j^2-1)\Div X.
\]
The leading coefficient on the right, in units of
$Qz^{e-2}$, is
\[
    L_j=(e-1)t^2+2(j+1)t+j^2+je>0.
\]
Thus $d_j$ has order $(2j+1)(e-2)$, and
$U_jd_j/h_j^2$ tends to $-L_j/(2t_j e)$ by
the equation for $XU_j$. Here $L_j-2t_j e$ is
decreasing in $e$, positive at $e=j$ for $j\ge1$
and negative at $e=j+1$ for $j\ge1$. At $j=0$
it is $(e-1)t(t-2)<0$. Thus the potential keeps
its order at the next step. The formulas for
$g_{j+1},XU_{j+1}$ and $D_{j+1}=d_jD_j$ complete
the induction. All leading coefficients are units
after extracting the indicated powers on the two
sides, losing only a fixed number of derivatives
per step.
\end{proof}

\subsection{When two successive projections are constrained}

For $j\ge1$ let $L_j$ denote the exterior field
created on arrival at $j$, of velocity
$(t+j-1)b_0^2$. Thus $\alpha_j$ kills both
$L_j$ and $X$. The first radial projection and
the next zero projection in
Proposition~\ref{p:tangent-plane} have a consequence
even when $F$ has zeros.

\begin{proposition}\label{p:radial-projection}
On an angular interval where $F\ne0$ and $\bar X$
is transverse to $T$, suppose
\[
          \bar L_j\parallel T,\qquad \bar L_{j+1}=0,
           \qquad J>0,\qquad K+J\ne (t+j)k .
\]
Then $\bar L_j=0$. Either $D_j$ vanishes throughout
the interval or it is nowhere zero and the potential
$U_j$ vanishes throughout. The latter case also
gives a zero determinant at $j$ after inversion of
the potential at vertex zero.
\end{proposition}

\begin{proof}
Where $D_j\ne0$ and $\bar L_j\ne0$ we have
$\alpha_j(Y)\ne0$. If $D_{j+1}=0$ there, use
\eqref{e:radial-rate} with $L_j$ in place of $X$.
With $u=t+j$, the active and radial velocities are
$-u b_0^2,(u-1)b_0^2$. The rate is zero, giving
$J+K-u k=0$. If $D_{j+1}\ne0$ then $Y$ lies along
the positive axis at $j+1$. Use this axis as $i$
in \eqref{e:radial-rate} and again the radial
field $L_j$. The other row kills $Y$, as needed
for the formula. The velocities are now
$u b_0^2,-(u+1)b_0^2$, giving $J+K+u k=0$,
also impossible. On any open set where $D_j=0$,
the moment recursion from the last regular vertex
gives $S_j(Y)=D_{j+1}=0$ by \eqref{e:orbit-shift}
and \eqref{e:hankel}. Since
$S_j(Y)=\pm(\dd x\wedge\dd y)(\bar L_j,\bar X)$,
continuity proves $\bar L_j=0$.

Consequently where $D_j\ne0$ the active row kills
$Y$ and is integrable. Thus $D_{j+1}=0$ everywhere.
Theorem~\ref{t:orbit-rank} gives the two alternatives
for $D_j$. In the regular case $\dd U_j=0$ since
$Y$ is an eigenvector, hence $U_j=0$ by its positive
degree. The last assertion follows from
Theorem~\ref{t:fraction-free}.
\end{proof}

We can give a finite order statement also at a
flat zero in the first case of interest, $j=2$.
For example this case occurs with $q(H)=0$,
$q(L_1)=0$ and $q(L_j)=1-j$ in
Proposition~\ref{p:tangent-plane}.

\begin{theorem}\label{t:radial-zero}
Suppose the conditions of
Proposition~\ref{p:radial-projection} with $j=2$
hold wherever $F\ne0$ and $\bar X$ is transverse.
At sufficiently high finite regularity every end
of a component of $F\ne0$ that lies strictly
inside a quadrant is a simple zero.
\end{theorem}

\begin{proof}
Rotate $(x,y)$ by a right angle if necessary so
the first member used in the alternation comes
from $\dd x$. Use $A,B,a,b$ for the corresponding
constants in this order. In particular $a-b$ can
now have either sign. Inversion means replacing
$U_0=4\nu_\alpha/F$ by $-1/U_0$.
At vertex zero the inverted coframe in the order
of the pair and the retained row can be taken as
\[
       (\dd x-aF_y\dd\chi,\ \dd y+bF_x\dd\chi,\ \dd\chi).
\]
Indeed its last row is closed by
\eqref{e:fraction-free}, using $w=1/D_0$ and
$\eta=-w^2\zeta$. We use a tilde for this choice.

Put $\delta=(2-t)/t$ and $\gamma=1+1/\delta$.
The determinants $D_1,\widetilde D_1$ are nonzero
constant multiples of
\[
        F F_{yy}-\gamma F_y^2,\qquad F_{yy}
\]
respectively, by the same moment calculation as
above. The multiples have ratio $4\nu_\alpha$
in the order $\widetilde D_1,D_1$, by addition
of a constant to $F$. In particular,
\begin{equation}\label{e:radial-ratios}
 \frac{U_1}{U_0}=
        \frac{F F_{yy}}{F F_{yy}-\gamma F_y^2},\qquad
 \frac{\widetilde U_1}{\widetilde U_0}=
        \frac{F F_{yy}-\gamma F_y^2}{F F_{yy}},
\end{equation}
where the respective denominators are nonzero.

On $x=\pm1$ take $z=\log|y|$ and
$h=yF_y/F$. Consider a finite endpoint $z_0$
at which $F=0$. Put $r=1/h$ where defined.
We first check that
\begin{equation}\label{e:radial-small}
           r\longrightarrow0,\qquad
                 r(z)(z-z_0)>0
\end{equation}
on a final interval. There is a sequence with
these properties by applying the mean value
theorem to $\log|F|$. On any component where $r$
has this sign and is sufficiently small, $\bar X$
is transverse. In fact
\[
        H=bk-(a-b)B h,\qquad
               (\dd x\wedge\dd y)(T,\bar X)=F H .
\]
Either $D_2=0$ or $\widetilde D_2=0$ identically
there. For the chosen version the first determinant
is identically zero or nowhere zero by
Theorem~\ref{t:orbit-rank}. Since
\[
 \frac{F F_{yy}}{F_y^2}=1-r-\partial_z r ,
\]
one of $1-r-\partial_z r$ and
$-1/\delta-r-\partial_z r$ keeps a weak sign.
In particular $\partial_z r$ is bounded on one
side by a fixed constant. In the coordinate
$|z-z_0|$ this is the same bound on the derivative
of $|r|$. Each excursion from a small fixed value
to half the value and back therefore takes a
fixed positive length. This proves
\eqref{e:radial-small}.

Use this final interval, and put $\ell=\log|F|$,
so $\partial_\ell=r\partial_z$ and
$\ell\to-\infty$ at the end. A bound
$\partial_z r\ge c>1/2$ near the end suffices.
Indeed $|r|\ge c|z-z_0|$, giving a lower bound
for $|F|$ by a positive multiple of $|z-z_0|^{1/c}$.
A bound $\partial_z r\le -c<0$ is impossible.
We will use both tests below.

If the chosen first determinant is identically
zero, one of the tests already applies. In the
regular case the active row after one step is
integrable. Its evaluation on $Y$ vanishes throughout
or nowhere. In the former case its potential is
constant along $\bar X$. Since
$\dd\tau/\dd z=a h/H$ on an orbit, with
\[
       \tau=A^{-1}\log|x|,\qquad
       z=\log|y|-B\tau
\]
off the section, the potential on $x=\pm1$ has
a finite nonzero limit or is identically zero.
For the original coframe $U_1/U_0$ then tends to
zero, giving $\partial_z r\to1$ by
\eqref{e:radial-ratios}. For the inverted coframe
the ratio tends to infinity in modulus or is zero,
giving $\partial_z r\to1$ or $-1/\delta$.

It remains to treat a nonzero evaluation. In each
version let $Z_i$ be the contraction with $T$ of
the active row divided by its evaluation on $Y$,
subtracting $\zeta(T)$ in the original version.
The common identity is
\begin{equation}\label{e:radial-derivative}
       (Z_1-Z_0)\bar X U_1=-2b_0^2(1+2t) F H ,
\end{equation}
with tildes understood for the inverted version.
Indeed for $h_i=\alpha_i(Y)$,
$Z_1-Z_0=d_0 F H/(h_0 h_1)$ by exterior multiplication
and $\beta_1(Y)=-h_0/d_0$. Use the equation for
$XU_1$ in Proposition~\ref{p:interior-twist-zero}.
In particular the difference on the left never
vanishes. We have
\[
       \bar X Z_1=-C D_0^2-F^2 H,\qquad
       \bar X\widetilde Z_1=-(K+k).
\]
The first is \eqref{e:radial-primitive}. In the
inverted version the normalized row is closed,
has degree $K+k$ under dilation with this weight
on $\chi$, and kills $\partial_\chi+\bar X$.

\smallskip\noindent\emph{Original coframe.}
Write
\[
 d_*=\frac{2-t}{2(1-t)},\quad
 c_*=\frac{1+2t}{2t(1-t)},\quad
 q=-U_1/U_0,\qquad v=-Z_1/(Axy F r).
\]
Here $q>-1$, since $F F_{yy}/F_y^2>\gamma$
would give $\partial_z r<-1/\delta-r$.
Using $Z_0=-d_* Axy F r$ and dots for
$\partial_\ell$, the equations become
\begin{equation}\label{e:radial-original}
 \begin{aligned}
 \partial_z r&=1-r-\gamma q/(1+q),\\
 \dot v&=1+\frac C{16\nu_\alpha^2 H}
        -\left(2-\frac{\gamma q}{1+q}+\frac{a C}{H}\right)v,\\
 \dot q&=(1-a k/H)q-\frac{c_*}{d_*-v}.
 \end{aligned}
\end{equation}
For the substitution use
$\bar X=(F/(Axy))(a h\partial_\tau+H\partial_z)$.
The terms involving $1/H$ tend to zero.

If $v>d_*$, backward integration of the last
equation gives $\limsup q\le0$, so the positive
derivative test applies. For $v<d_*$ we have instead
$\liminf q\ge0$. The middle equation crosses zero
only upwards near the end. If $v$ stays negative
then $v\to-\infty$, since $2-\gamma>0$. Hence
$q\to0$ by the last equation. Otherwise $v$ is
positive near the end. Then $\liminf v\ge 1/2$
by the middle equation, using $\liminf q\ge0$.
It follows that
\[
        \liminf q\ge c_* /(d_*-1/2)>\delta
\]
since $t>1/3$. This gives a strictly negative upper
bound for $\partial_z r$, a contradiction.
All these comparisons use just integrating factors
on a half line ending at $\ell=-\infty$.

\smallskip\noindent\emph{Inverted coframe.}
Here use
\[
       Q=1-\widetilde U_1/\widetilde U_0,\qquad
       W=1+\frac{aF\widetilde Z_1}{Axy r}.
\]
We may take $Q>0$ since otherwise the ratio
$F F_{yy}/F_y^2$ is negative. With
$\widetilde Z_0=-Axy r/(aF)$ the same substitution
in \eqref{e:radial-derivative} gives
\[
 \begin{aligned}
       \partial_z r &=1-r-\gamma/Q,\\
       \dot Q&=(1-a k/H)(1-Q)+c_* /(d_* W),\\
       \dot W&=-a(K+k)W/H+\gamma(W-1)/Q.
 \end{aligned}
\]
If $W<0$ then $Q\le1$ near the end would give
the negative derivative test. If $Q$ ever exceeds
one sufficiently near the end it grows at least
exponentially backwards, so $\partial_z r\to1$.

Finally let $W>0$. We have $1/H=O(r)$ integrable
in $\ell$ by \eqref{e:radial-small}. If
$\limsup W>1$, the last equation gives $W\ge1+c$
for some $c>0$ on a final interval. Indeed on
$W>1$ the product with the integrating factor for
the first term is increasing, and that factor can
be taken arbitrarily close to one there. Integrating
again gives $\int_{-\infty}^{\ell_0}\dd\ell/Q<\infty$
for sufficiently negative $\ell_0$. Since
$\partial_\ell\log|r/F|=-r-\gamma/Q$, the derivative
of $F$ has a nonzero limit. Otherwise $\limsup W\le1$.
Integrating the equation for $Q$ from the past
using $Q>0$ yields $\liminf Q\ge1+c_*/d_*>2\gamma$.
This gives the positive derivative test and completes
the proof.
\end{proof}

\subsection{Two projections on the first side of the tree}

The projections in Proposition~\ref{p:tangent-plane}
control a twist that may change sign arbitrarily
many times. The two axes play different roles. We first take $a_0=s$, so that
$L_j$ corresponds to the length $s+j(s+V)$.
For example when $v=2$, $z=1$ and $R-N=3$,
the quadratic in \eqref{e:tangent-interval} takes
the value $1-j$ on this sequence.

\begin{theorem}\label{t:two-homogeneous-projections}
Take $s>1$ irrational, $t=s/(s+V)$, $J>0$,
$0<k<2K$ and suppose
\begin{equation}\label{e:two-projection-range}
       C+\lambda_*>0,\qquad C\ne\lambda_* .
\end{equation}
If $C=0$, suppose also that $s$ satisfies no nonzero
rational polynomial of degree at most three, $K$ is
rational and $J$ is a rational polynomial in $t$ of
degree at most two with positive constant term.

At sufficiently high finite regularity, the two
conditions
\[
               \bar L_2\parallel T,\qquad \bar L_3=0
\]
imply $F=0$. Here $F$ may be given on the whole
angular cover without any return hypothesis.
The order can be taken uniform for $s$ in a compact
subinterval of $(1,\infty)$, with $B/K$ bounded
below by a prescribed positive constant in the
case $C=0$.
\end{theorem}

For $s\ge2$, \eqref{e:two-projection-range} is
automatic. Indeed $J>0$ implies
$k/K>t/(1-t)$. Hence, for $C>0$,
\[
       \frac C{\lambda_*}<
       \frac{(1-2t)(1-t^2)}{t^2(2-t)}.
\]
This upper bound is below two for $1/3<t<1/2$
and below one for $t\ge2/5$. Also
$(1-t^2)(C+\lambda_*)=K-(1-t-t^2)k+J>0$
for $t\ge2/5$. In the full range $1/3<t<1/2$
one has $K+J<(t+2)k$, using
$J<t(1-t)k$ and $k>K/2$.
Thus Proposition~\ref{p:radial-projection} and
Theorem~\ref{t:radial-zero} apply.

\begin{proof}
Follow a lift of $x=1$ or $x=-1$, omitting $y=0$
if $F$ vanishes there. On each resulting line or
half line the interior ends of the set $F\ne0$
are simple zeros away from the axes. The argument
also rules out an accumulation of such zeros at
an interior point of a quadrant, as we detail
below. At either infinite end $F$ and $F_y$ tend
to zero by homogeneity and regularity at $x=0$.

We use the variables of \eqref{e:radial-original}.
In this order $a>b$ and
\[
 h_*=\frac{b k}{(a-b)B}>1,\qquad
       H=bk-(a-b)B h .
\]
Indeed $b/(a-b)=t(2-t)/(1-2t)$ and
$k/B>(1-t)/t$ by $J>0$. A radial direction
with $F\ne0$ is given by $h=h_*$. There
\begin{equation}\label{e:radial-crossing}
 \lambda=\frac{\partial_\ell H}{a}
         =-\frac{(a-b)B}{a h_*}\partial_z h .
\end{equation}
At an endpoint of an interval with $F H\ne0$,
where $F\ne0$ but $H=0$, the possible rates are
as follows. If $D_2=0$, use
\eqref{e:radial-options} with $m=0,1$. This gives
\begin{equation}\label{e:three-rates}
 \lambda_0=-\frac{t^2 k+(1-2t)B}{1-t^2}<0,\qquad
 \lambda_+ = \lambda_*,\qquad
 \lambda_-=-\frac{K(1+t)^2-k(1+t)+J}{t(t+2)} .
\end{equation}
The rate $\lambda_0$ occurs at $D_1=0$.
The rate $\lambda_+$ occurs for $D_1\ne0$ and
$\alpha_1(Y)=0$, and $\lambda_-$ for $D_1\ne0$
and $\alpha_1(Y)\ne0$.

For $\widetilde D_2=0$ use the same formulas with
$-k$ in place of $k$ before simplifying. The
weights of the exterior fields at zero and hence
$I$ are unchanged. This follows also from the
explicit inverted coframe, with weight $K+k$ on
$\chi$. The rates are now $\lambda_+, \lambda_0$
and $-(K(1+t)^2+k(1+t)+J)/(t(t+2))$, respectively.
In particular a nonnegative rate in this case is
$\lambda_+$ and $\widetilde D_1=0$ there. It forces
$F_{yy}=0$ throughout the adjoining interval on
this branch. Otherwise $\widetilde D_1$ is regular
inside the interval. Its order $e$ at the end is
finite by \eqref{e:radial-transport} and
\eqref{e:radial-volume}, using $l=1$ and $m=0$.
In the size two moment test of
\eqref{e:radial-resonance}, the first component
on $Y$ at zero is nonzero, giving parameters
\[
              (-k-e\lambda_+)/(K+\lambda_+),
                          \qquad 1+2t .
\]
The negative first parameter cannot be zero or
equal the second, a contradiction. This uses
uniform finite order since $\lambda_+/K$ has a
positive lower bound.

\smallskip\noindent\emph{Unequal degrees.}
Suppose $C\ne0$. Then $h<h_*$ everywhere in an
open quadrant where $F\ne0$. To prove this, if
$h$ reaches or exceeds $h_*$, increase $z=\log|y|$
until the first $h=0$. This occurs since $|F|$
must tend to zero at the right end of the component.
Use the interval $0<h<h_*$ extending back to the
last $h=h_*$. Its initial rate is nonnegative
by \eqref{e:radial-crossing}. The inverted case
just considered would give an affine function
of $y$ on the interval, impossible at $h=0$.

Thus $D_2=0$ on the interval. It extends through
the point $h=0$ along the same regular orbit of
$X$. Indeed $\bar L_2=0$ throughout a neighbourhood,
so $D_3=0$ and the rank on the orbit is constant.
Also $D_1\ne0$, since $D_1=0$ throughout would
give $\partial_z h=h+h^2/\delta>0$. At $h=0$
the active entry $\alpha_1(Y)$ is nonzero. In fact
$\alpha_0(Y)=0$ and $\beta_0(Y)\ne0$ there.
Consequently $\alpha_1(Y)$ is nonzero on the open
interval by integrability.

At the starting ray $\lambda_+$ is impossible.
It would require $C=(e-1)\lambda_+$ for the positive
order $e$ of $\alpha_1(Y)$ as in
Theorem~\ref{t:radial-connection}, but $C\ne0$,
$C\ne\lambda_+$ and $C<2\lambda_+$.
Thus the rate is $\lambda_-$.
Put $Q=1+q$, $w=d_*-v$ in
\eqref{e:radial-original}. We have $Q>0$ by
\eqref{e:radial-ratios} since $F F_{yy}-\gamma F_y^2$
is negative at the maximum of $|F|$.
Also $w>0$ since $v=0$ at $h=0$ and
$Z_1-Z_0=Axy Fw/h$ elsewhere in the interval.
At the starting ray $w/H$ has a positive finite
limit $\omega$ by \eqref{e:radial-derivative}.
But
\begin{equation}\label{e:radial-w}
       \dot w=\frac{d_*\gamma}Q-
                \left(\frac1{d_*}+\frac\gamma Q+
                                   \frac{a C}H\right)w
\end{equation}
therefore gives $a(\lambda_-+C)\omega=d_*\gamma/Q>0$.
This contradicts
$t(t+2)(\lambda_-+C)=-(1-t^2)(\lambda_++C)<0$.

By Theorem~\ref{t:radial-zero} there can now be
no interior end of a component in a quadrant.
Beyond any simple zero in the direction of increasing
$|y|$, $h$ becomes arbitrarily large and positive.
So on each nontrivial line or half line $F$ is
nowhere zero. It tends to zero at the two ends
and there is a point with $F_{yy}=0$ and $F_y\ne0$,
by taking a nonzero extremum of $F_y$ between
a maximum of $|F|$ and an infinite end. Since
$\bar X$ is transverse, $\widetilde D_2=0$ would
give $F_{yy}=0$ on the whole interval by
Theorem~\ref{t:orbit-rank}. Thus $D_2=0$,
$D_1\ne0$ and $\alpha_1(Y)\ne0$ throughout,
again using the maximum. In particular $Q>0$
where $F_y\ne0$, and $w>0$, using
$v=-Z_1 F_y/(A x F^2)$ also at $y=0$.

\smallskip\noindent\emph{Equal degrees.}
Now let $C=0$. Work on a connected component on
which $F$ and $F_y$ do not vanish together, again
omitting $y=0$ if $F$ vanishes there. At both ends
$F$ tends to zero and at least at one end $F_y$
does too. In particular $F_y$ has a nonzero extremum
at an interior point, so $F_{yy}=0$ there.

We claim that throughout this component
\begin{equation}\label{e:radial-strict}
       D_2=0,\qquad F F_{yy}-\gamma F_y^2<0 .
\end{equation}
Start at the extremum just chosen. If $\bar X$
is transverse there, this follows locally from
$\widetilde D_1=0$ at the point and
Theorem~\ref{t:orbit-rank}. Indeed if the inverted
second determinant is zero on an adjacent interval,
$\widetilde D_1$ must vanish there too. In this
case $F$ is affine in $y$ and $U_1=0$, so $Y$
is an eigenvector at one. Since $\beta_1(Y)\ne0$
in the affine case it follows that the active
row kills $Y$ and $D_2=0$. This applies also from
either side of a simple zero of $F$. If $\bar X$
is radial at the extremum then $h=h_*$ and
$\partial_z h=h-h^2<0$, giving the simple rate
$\lambda_+$ by \eqref{e:radial-crossing}. The same
argument works on both sides by the inverted moment
test above.

Continue \eqref{e:radial-strict} in either direction.
Through any transverse point it persists by
Theorem~\ref{t:orbit-rank}. At a simple zero of $F$
restart the path at one, where $D_1$ is regular.
Indeed $\bar L_2=0$ by continuity and $D_3=0$
as before. At a radial point the rate $\lambda_-$
is excluded since
\[
            \lambda_-< -K/2,\qquad \lambda_0>-K/3 .
\]
The first inequality follows from
$(1+t)/(2+t)>1/2$, the second from
$|\lambda_0|<Kt/(1+t)$ by $J>0$.
By \eqref{e:radial-crossing}, $\lambda_-$
would therefore give $\partial_z h>h+h^2/\delta$
and a positive sign in \eqref{e:radial-strict}.

The rate $\lambda_0$ is excluded as well. As in
the calculation of \eqref{e:radial-resonance},
the size two moment test from zero with $D_1$ of
finite positive angular order $e$ gives
\[
            (K-e\lambda_0)/(K+\lambda_0)=1+2t .
\]
Again this uses a uniform number of derivatives
since $|\lambda_0|/K$ is bounded below. On substitution
this would give
\[
    2tK(1-t^2)+(1+2t+e)(J-t(1-t)K)=0 .
\]
It is a rational polynomial of degree at most three
in $t$, nonzero at zero, which is impossible by the
arithmetic hypothesis. The only remaining rate is
$\lambda_+$, where $F_{yy}=0$ and $F_y\ne0$.
Continuation there was proved at the starting point.
This proves \eqref{e:radial-strict}.

The entry $\alpha_1(Y)$ is now nonzero except at
radial directions, where it has simple zeros.
Indeed it is nonzero at a maximum of $|F|$.
The equation $\lie_X\alpha_1=\mathcal N\alpha_1$
propagates this property on the transverse intervals.
At a radial direction with $\alpha_1(Y)=0$ the
angular equation for this entry in a coordinate
$\xi$ centred there has the form
\[
        \xi\partial_\xi\alpha_1(Y)
                     =(1+O(\xi))\alpha_1(Y),
\]
by $\mathcal N/Q_{\rm rad}=R+\lambda_+$ as in
the moment test, where $Q_{\rm rad}$ is the
coefficient of $\partial_\tau$ in $\bar X$ and
$R$ the row degree. Hence a nonzero solution on
one side has a simple zero and continues to a
nonzero solution on the other side.

For $F F_y\ne0$ we have
\begin{equation}\label{e:radial-sign}
   F^2 w =
     -\frac{8\nu_\alpha(\nu_\beta+3\nu_\alpha)D_1^2}
             {A x}\,\frac{F H}{S_1(Y)} .
\end{equation}
This follows from $Z_1-Z_0=d_0 F H/(h_0 h_1)$.
The right hand side extends without zeros across
the simple radial directions, and also across zeros
of $F$ since $F H\ne0$ there. As $w=d_*$ at a
nonzero maximum of $|F|$, it follows that
$F^2 w>0$ throughout.

We next exclude infinitely many zeros along a tail.
Consider successive zeros, in order of increasing
$|y|$, using $r_1<r_2$ for their absolute values.
Since $|F|^{-1/\delta}$ is strictly convex between
them by \eqref{e:radial-strict}, $|F|$ has one
maximum. The ratio $h$ goes from $+\infty$ to
$-\infty$, crossing $h_*$ exactly once since all
crossings are downwards. Denote this intermediate
radius by $r_*$. The derivative of $|F|$ in
$|y|$ is increasing up to $r_*$, and decreasing
from there to $r_2$ provided a further zero follows.

To verify this last assertion use
$q=F F_{yy}/(\gamma F_y^2-F F_{yy})$, whose sign
away from the maximum is that of the second derivative
of $|F|$. At $r_*$ we have $q=0$ since $F_{yy}=0$.
Using $\partial_\ell H=a\lambda_+$ in
\eqref{e:radial-original} gives there
\[
       (1+k/\lambda_+)\dot q=-c_*/w<0 .
\]
At every other zero before the maximum $\dot q<0$
as well, and $\ell$ is increasing. Thus $q>0$
before $r_*$ and $q<0$ afterwards up to the
maximum. From the maximum to $r_2$ only an upward
crossing is possible as $\ell$ decreases. But $q$
must be negative just before $r_2$ since it is
positive just after. Indeed $q/F$ has a finite
limit at the simple zero. Were that limit zero,
the last equation of \eqref{e:radial-original}
would give
\[
    \frac{\dd}{\dd F}(q/F)
      =-\frac{a k}{F H}\frac qF-\frac{c_*}{F^2 w}<0
\]
near the zero, by \eqref{e:radial-sign}. This
would make $q<0$ on both sides.

Write $M$ for the slope of $|F|$ at $r_*$.
By the slope bounds and the definition of $h_*$,
\[
  \frac{r_*}{h_*}M=|F(r_*)|
       \le M(r_*-r_1),\qquad
  |F(r_*)|\le (r_2-r_*)|F_y(r_2)| ,
\]
where the notation follows the chosen half line.
In particular
\[
          r_2\ge \frac{h_*}{h_*-1}r_1,\qquad
          r_2|F_y(r_2)|\ge h_*^{-1} r_1|F_y(r_1)|.
\]
The separation excludes accumulation at a finite
positive radius. Thus the components under
consideration can only end on the axes or at
infinity, using Theorem~\ref{t:radial-zero}
when no further zeros intervene. An infinite
sequence tending to infinity would give a power
lower bound for $|y F_y|$ along this sequence.
But then the zeros approach $x=0$ on the section
$|y|=1$, forcing vanishing there through any
reserved finite order $m$ by Rolle's theorem.
Consequently $|y F_y|=O(|y|^{-(k+m A)/B})$
on the original line, by Taylor expansion with
one extra derivative and homogeneity. This is
impossible for fixed $m$ sufficiently large.
Here $B<tK$ by $J>0$ at $C=0$, so the order
can be uniform under the indicated bound on $B/K$.

\smallskip\noindent\emph{Approach to the other axis.}
In both cases take a nontrivial tail
$|y|\to\infty$ on one of the lines. Such a tail
exists if $F$ is nontrivial. We have
\eqref{e:radial-strict} and $w>0$. The function
$|F|^{-1/\delta}$ is strictly convex and tends
to infinity. Hence $u=-h>0$ eventually and
$H>0$ there. We prove $F\ne0$ on the corresponding
lift of the $x=0$ axis.

Use $z=\log|y|$, $P=k/B$, $p=Qw$ and set
\[
  \nu=(a-b)/a=\frac{1-2t}{1-t^2}\in(0,3/8),
  \qquad
  D(u)=1-\frac{ak}H=\frac{\nu(u-P)}{P+\nu(u-P)}.
\]
By \eqref{e:radial-original} and \eqref{e:radial-w},
using $\partial_z=-u\partial_\ell$, we have
\begin{equation}\label{e:radial-tail}
 \begin{aligned}
 \partial_z u &=u(1-u/\delta+\gamma u/Q),\\
 \partial_z Q &=-u D(u)(Q-1)+c_* uQ/p,\\
 \partial_z\log(p/u)&=\frac{u}{2t(1-t)p}
                         +\frac{a K u}H-1+\frac{uD(u)}Q .
 \end{aligned}
\end{equation}
The first equation gives $\liminf u\ge\delta$.
In the last one subtract $\partial_z\Phi(u)$,
where $\Phi'(u)=D(u)/(\gamma u)$. The last three
terms then give
\[
          \frac{a K u}H-1+\frac{D(u)(u-\delta)}{\delta+1}.
\]
This is bounded below by a positive constant for
$u\ge\delta$. For $u\ge P$ use $aKu/H\ge K/B$.
For $u<P$ use $aKu/H>u/2$, $D(u)>-3/5$ and
$\delta>3$. By continuity the bound persists
for $u$ just below $\delta$. Since $\Phi$ is
bounded below on this range, $p/u$ grows at
least exponentially in $z$.

We also have $q=Q-1$ bounded below by a positive
constant for all sufficiently large $z$. Indeed
for $q\le\delta/2$ the first equation in
\eqref{e:radial-tail} gives $\partial_z u\ge c u^2$
with $c>0$, so this range can persist only for
a bounded length. For $0\le q\le\delta/2$ the
second gives $\partial_z q\le C_0 q+C_0 e^{-c_0 z}$
with $c_0>0$, since $-uD(u)$ is bounded above.
Starting with $q$ arbitrarily small or negative
at arbitrarily large $z$ would therefore keep
$q\le\delta/2$ for longer than the bound.

Finally $uD(u)\ge\nu(u-P)$, so
\[
       \partial_z\log q\le-\nu(u-P)+O(e^{-c_0 z}).
\]
Thus the integral of $u-P$ from a fixed point
is bounded above, giving a positive lower bound
for $|y|^P |F|$. By homogeneity this is precisely
$|F(\pm |y|^{-A/B},\pm1)|$ on the chosen lift.
This proves nonvanishing at $x=0$.

The tail on the other side of this axis is
therefore also nontrivial and has the same
properties. Near the axis $\bar X$ is transverse,
so $D_1$ and $\alpha_1(Y)$ are nonzero through
it by \eqref{e:radial-strict} and
Theorem~\ref{t:orbit-rank}. Since $Z_0=0$
on the axis, \eqref{e:radial-derivative} gives
$Z_1\ne0$ there. But
\[
                 v=-Z_1 F_y/(A x F^2)
\]
has degree zero and tends to infinities of
opposite signs on the two sides, since $h=-k/B$
on the axis. This contradicts $w=d_*-v>0$ on
both tails.
\end{proof}

\subsection{The opposite order}

In the other order the approach to the last axis
can involve high powers of the transverse coordinate.
We state the order dependence explicitly.

\begin{theorem}\label{t:opposite-projections}
Take $a_0=V$, so $L_j$ corresponds to $V+j(s+V)$,
and suppose $s\ge2$, $J>0$, $0<k<2K$. Suppose
$s$ satisfies no nonzero rational polynomial of
degree at most two. At $C=0$ require this through
degree four and use the hypotheses on $K,J$ in
Theorem~\ref{t:two-homogeneous-projections}.
Again $\bar L_2\parallel T$, $\bar L_3=0$ imply
$F=0$. The required finite order can be taken
uniform on compact intervals of $s$ with a prescribed
positive lower bound on $A/K$ after the rotation
in Theorem~\ref{t:radial-zero}.
\end{theorem}

\begin{proof}
Use the rotated coordinates throughout, keeping the
notation of \eqref{e:radial-original},
\eqref{e:radial-w} and \eqref{e:radial-tail}.
Here $P=k/B$ and
\[
 \tfrac12<t\le\tfrac35,\qquad
 \nu=(a-b)/a<0,\qquad
 u_*=-h_*=\frac{t(2-t)P}{2t-1}>\delta .
\]
Indeed $k/K>(1-t)/t$ by $J>0$, so
$P>(2t-1)/t^2$ with a uniform gap. In particular
$\lambda_0<0$ in \eqref{e:three-rates}, which
now uses the rotated $B$, and $\lambda_+>|C|$.
The inequality $K+J<(t+2)k$ follows as before.

For $C\ne0$, take a point where $h=h_*$, changing
the signs of both coordinates to put it on $y>0$.
Take the first such point on the positive half of
its component of $F\ne0$. Such a first point exists
since near a finite simple zero $h$ tends to
$+\infty$ from the right, and at $y=0$ a nonzero
value of $F$ gives $h=0$. If $F$ vanishes at the
origin of this half line, start at any earlier point
with $h>0$ and take the first crossing after it.
The slope of $|F|$ is negative at the chosen point.
Going back to the last maximum of $|F|$ on the
component, the intervening interval has $H>0$.
Here we take the nearest preceding critical point,
which exists by decay or vanishing at the left end.
If one crosses $y=0$, $h$ is positive on the
negative side of this interval.

Now the argument at \eqref{e:radial-w} applies,
using $H>0$ on the interval reaching the crossing
and $w=d_*$ at the critical point. The affine
alternative cannot reach that critical point.
A vanishing first determinant throughout would
give $|F|^{-1/\delta}$ affine and likewise cannot
reach it. At the crossing a vanishing active entry
would give $C=(e-1)\lambda_+$, impossible. A
nonzero entry gives the same contradiction
$a(\lambda_-+C)\omega>0$. Hence there is no
such crossing and $h>h_*$ throughout. In particular
there are no simple zeros away from the axes,
as $h$ would tend to $-\infty$ from the left.
The equalities and sign conclusions for nontrivial
lines or half lines in the unequal degree case
of the preceding proof follow without change.

When $C=0$, the proof of \eqref{e:radial-strict}
and \eqref{e:radial-sign} on the components where
$F,F_y$ do not vanish together still works.
Here $\lambda_-<-K/2<\lambda_0$, using
$|\lambda_0|<Kt/(1+t)$, and the arithmetic
exclusion at $\lambda_0$ uses the same polynomial.
At a radial direction $\partial_z h<0$ again.
We need the slope estimate now on the decreasing
part of a lobe between zeros.

\smallskip\noindent\emph{Decay from an inflection point.}
Write $r=|y|$, $f=|F|$ and
$G=\operatorname{sgn}(yF) Z_1/(A x)$ between zeros.
Then
\[
         G'=-f,\qquad w=d_*+G f'/f^2
\]
using $C=0$ and primes in $r$. For successive
simple zeros $r_1<r_2$ on a half line there is one
maximum by strict convexity of $f^{-1/\delta}$
and one point $r_*$ with $h=h_*$. It lies after
the maximum and $f''(r_*)=0$. From $r_*$ to $r_2$
we have $q>0$. Indeed $\dot q<0$ at $r_*$ as in
the preceding proof and at any other zero of $q$,
while $\ell$ decreases. This argument also applies
after a crossing on an infinite tail.

Use $\eta=\log(f(r_*)/f)$ from the crossing
onwards, going to $+\infty$ at the end. Put
$p=Qw$, $u=-h>u_*$. Now
$D(u)=(u-P)/(u-u_*)$. Equations
\eqref{e:radial-tail} give
\[
 \begin{aligned}
 \partial_\eta u &=1-u/\delta+\gamma u/Q,\qquad
 \partial_\eta q=c_*Q/p-D(u)q,\\
 \partial_\eta\log(p/u)
    &=\frac1{2t(1-t)p}+1-\frac1u-D(u)\frac qQ .
 \end{aligned}
\]
There is a uniform lower bound $p/u\ge c>0$.
First,
\[
 \partial_\eta\frac{d_*-w}{u}
  =\frac{d_*(1/\delta-1/u)-(1-1/u)w}{u}
\]
by \eqref{e:radial-w}. If $(d_*-w)/u$ reached
$(d_*-\epsilon)/u_*$ for small fixed $\epsilon>0$,
then while above this threshold $w\le\epsilon$
and $u$ would be bounded, so the derivative would
have a positive lower bound. This is impossible on
the whole half line. Thus $w$ is bounded below
near $u_*$. Elsewhere $D(u)\le 1+C_0/u$ and
the last equation gives
\[
     \partial_\eta(p/u)\ge
        \big(1/(2t(1-t))-(1+C_0)p/u\big)/u .
\]
This proves the lower bound.

The quantity $E=f^2 w/|f'|$ satisfies
\[
       \partial_\eta\log E=-d_*\gamma/p,\qquad
                        \partial_\eta\log r=1/u ,
\]
by differentiation. Hence $E(r_2)\ge
E(r_*)(r_2/r_*)^{-C_1}$ with fixed $C_1$,
using the limit at $r_2$. Here $E(r_2)=-G(r_2)>0$
and $E(r_*)\ge c_1 r_* f(r_*)$.
On the other side $G(r_1)>0$ and
\[
 G(r_1)\le d_* r_* f(r_*)/u_*+
                   (1+u_*)r_* f(r_*).
\]
Indeed $G(r_*)\le d_* r_* f(r_*)/u_*$ by $w>0$,
and $f$ is concave from the maximum to $r_*$ since
$q<0$ there by the same crossing test. Thus
$\max f\le f(r_*)+r_*|f'(r_*)|$.
Convexity after $r_*$ gives
$r_2\ge(1+1/u_*)r_*$. At consecutive zeros the
absolute value of $G$ agrees from both sides.

This excludes accumulation at a finite positive
radius. An infinite sequence going to infinity
would give a power lower bound on the absolute
values of $G$ there. This is impossible by
$G'=-f$, the opposite signs at the ends and the
arbitrarily high prescribed power decay of $f$
forced by the accumulating zeros on $|y|=1$.
The constants here are uniform since $u_*$ is
bounded above and separated from $\delta$.
Indeed $B>tK$ at this degree by $J>0$.

\smallskip\noindent\emph{The possible order on the axis.}
As in Theorem~\ref{t:two-homogeneous-projections},
take a nontrivial tail and again use $u=-h>0$.
If $h>h_*$ eventually we have $u<u_*$.
The other case, $h<h_*$, can occur only for $C=0$
and is on a tail after a crossing. Then $u$ is
again uniformly bounded. In fact the estimate
$p/u\ge c$ gives
$\partial_\eta q\le C_2 Q/u-q$.
An upward crossing of a sufficiently high level
by $u$ is impossible. Above that level, at
$\partial_\eta u=0$ we have $q>\delta$ and
$\partial_\eta q<0$, so there can be no maximum.
But then $q$ drops to $\delta/2$ or below since
$\partial_\eta q\le-q/2$ for $q\ge\delta/2$.
This would give exponential growth of $u$ and
a finite limit of $\log r$.

Thus if $F$ vanishes on $x=0$ it has finite
order $m\ge1$ there, with a uniform bound by
homogeneity. Indeed $u$ is bounded by a constant
times $K/B$, whereas an order above $m$ forces
decay at least as fast as $|y|^{-(k+m A)/B}$
on the line. The leading monomial is a constant
times $|x|^m |y|^n$, with $n=-(k+m A)/B$.
By \eqref{e:radial-strict}, $n\le-\delta$.

If $n<-\delta$, then $q$ tends to a finite
positive limit. This is impossible for $H>0$ since
$u\to -n>P$, giving $D(u)$ negative and bounded
away from zero. Indeed
$\dot q=D(u)q-c_*/w$ would be bounded above by
a strictly negative constant. For $H<0$ we have
$C=0$. At leading order $D_1,U_1,\alpha_1(Y)$
have powers
\[
            (2m,2n-2),\qquad (-m,-n),\qquad(m-1,n-2)
\]
in $|x|,|y|$. For the last one use
\eqref{e:radial-derivative} or the formula for
$XU_1$, whose leading term is nonzero since
$a\ne b$. The momentum at vertex one with
$W(\alpha_1)=0$ now gives
\[
          (1+t^2)(1-2t)mn+(1+2t)(1-t^2)n
                                   -4t^2(2-t)m=0 .
\]
Indeed $X\log|x|$, $X\log|y|$ and $\Div X$ have
leading coefficients $an,-bm,(a-b)mn$ in units
of $F/(xy)$. Use these in the equation of
Proposition~\ref{p:interior-twist-zero}. Substitute
\[
       n=-\frac{(2t-1)(1+(1-t)m)K-mJ}{(2t-1)t K+J},
\]
using $J=(2t-1)((1-t)K-A)$. After multiplying by
$-((2t-1)tK+J)$ and dividing by $2t-1$
we get a rational polynomial in $t$ of degree at
most four, with constant term
$K(m+1)^2+J(0)m(m+1)>0$. This is impossible.

It remains to exclude $n=-\delta$. In this case
$Q\to+\infty$ and
\[
 H\longrightarrow H_\infty=a\delta B-bmA>0,\qquad
         H_\infty/a=k-(b/a-1)m A<k .
\]
Use $\ell$ again. The middle equation of
\eqref{e:radial-tail} and \eqref{e:radial-w}
give
\[
  \dot p=-\frac{1}{2t(1-t)}+
     \left(\frac1\delta-\frac{aK}H-
                 \frac{1+\gamma-a k/H}{Q}\right)p .
\]
The coefficient has a strictly negative limit
since $k<2K<\delta K$. Thus $p\to+\infty$
backwards. It follows that
\[
    \partial_\ell\log Q\longrightarrow 1-a k/H_\infty,
    \qquad
    \partial_\ell\log w\longrightarrow-1/d_*-a C/H_\infty .
\]
Both functions have degree zero. On the section
$|y|=1$ their logarithms divided by $\log(1/|x|)$
therefore have limits
\[
       j_1=\frac{(b-a)m\delta B}{H_\infty},\qquad
       j_2=\frac{(a\delta+bm) B}{H_\infty}-j_1 ,
\]
using $k+m A=\delta B$. They must be integers.
Indeed the numerator in $Q=\gamma F_y^2/
(\gamma F_y^2-F F_{yy})$ has order $2m$.
The first limit then fixes the order of the
denominator. Now \eqref{e:radial-sign}, valid by
exterior multiplication also for $C\ne0$,
does the same for $S_1(Y)$ using the second
limit. These are bounded orders since
$H_\infty/K$ is bounded below by the gap in
$P>(2t-1)/t^2$, using $k/K> (1-t)/t$.
Finite Taylor expansions thus suffice.
But
\[
       \frac{j_1+j_2}{j_1}
             =\frac{1-t^2+t^2 m}{(2t-1)m}
\]
is irrational by hypothesis. This excludes the
last case. Nonvanishing on the axis gives the
same contradiction from the two signs of $v$
as in Theorem~\ref{t:two-homogeneous-projections}.
\end{proof}

\subsection{Loss of uniformity at a small dilation weight}

In Theorem~\ref{t:opposite-projections} the order
really can tend to infinity with $s$ fixed. The
phenomenon occurs for the integer weights of
\eqref{e:tangent-interval}.

\begin{proposition}\label{p:small-dilation}
Fix an even $N\ge2$, $v=1$, $z=2$, $R=N+3$ and
a sufficiently large transcendental $s$. For every
finite differentiability order and finite list of
paths there are positive $A=A_2$, $B=A_1$ as in
\eqref{e:tangent-exponents}, with $A/K$ arbitrarily
small, and a single valued nonzero twist on the
punctured plane of the prescribed regularity
satisfying all the projection conditions of
Proposition~\ref{p:tangent-plane} on the list.
\end{proposition}

\begin{proof}
Use the rotated coordinates and $t=V/(s+V)$.
In these parameters $J=1+t$ and
\[
 K=\frac{J+t(1-t)(N+1)+(2t-1)A}{(1-t)(3t-1)},
 \qquad k=2K-N-1,\qquad \beta=1-K .
\]
As $t\downarrow1/2$, $A\downarrow0$ we have
$K\to N+7$, $k\to N+13$, $C\to-6$ and
$1<P=k/B<2$. Seek a twist
\[
    F=|x|^{-k/A} f(y|x|^{-B/A}),\qquad f(0)=1
\]
for $x\ne0$, with $f$ even and positive. We arrange
that the active row at one is integrable.

On $x=1$, $y>0$ take $\rho=-\log f$, $u=-h$,
primes in $\rho$. Solve \eqref{e:radial-w} and
\eqref{e:radial-tail} in the form
\[
 \begin{aligned}
 u' &=1-u/\delta+\gamma u/Q,\qquad
 Q'=c_*/w-D(u)(Q-1),\\
 w' &=w(1/d_*+a C/H)+\gamma(w-d_*)/Q,\qquad
 (\log y)'=1/u ,
 \end{aligned}
\]
where $H/(ak)=(u_*-u)/(u_*-P)$ and
$D(u)=(u-P)/(u-u_*)$. Start at $\rho=0$
with $u=Q=0$ and $w=d_*$. There is an analytic
branch for the first three variables. Indeed
$Q'(0)=2\gamma$ and with $Y_0=(u,w-d_*)$,
\[
 Q\partial_Q Y_0=\tfrac12 Y_0+O(Q+|Y_0|^2).
\]
The inverse of $Q\partial_Q-1/2$ on analytic
functions vanishing at zero is
$g\mapsto\int_0^1 r^{-3/2} g(rQ)\,\dd r$.
It gives a contraction on a fixed large ball in
the norm $\sup|Y_0/Q|$ on a small complex disk,
uniformly up to the limiting parameters.
Here $u'(0)=2$, $w'(0)=2(1+a d_* C/(bk))>0$.
Thus $\log y-\tfrac12\log\rho$ is analytic and
$f$ is even analytic near zero with $f''(0)<0$.

We check global continuation. At the limiting
parameters $D=0$, $H=ak$, and dividing the
$w$ equation by $Q'$ gives
\[
           1/w=2/3-\tfrac12(K/k-1/3)Q .
\]
In particular $Q$ reaches $2$ in finite time.
Also $u'>1-u/3$, so at some finite time $Q>1.98$,
$u>P$, $w>d_*$, with $w>d_*$ throughout the
preceding open interval. These conclusions persist
near the limit. Subsequently $u>P$ persists since
$P<\delta$, and $Q$ increases. As long as
$H/(ak)\ge4/5$, $w$ increases as well, since
$C/k>-1/2$ and $1/d_*\to2/3$.

To retain this last bound choose a large fixed
$U$ exceeding $u$ on the initial segment.
For $u\ge U$, writing $q=Q-1$, we have
\[
 (1-P/U)\frac{u'}{u_*-u}
    \le (1+1/U-\gamma q/(1+q))_+\,q'/q .
\]
Indeed $q'/q\ge(u-P)/(u_*-u)$. Integration from
the last crossing of $U$ bounds
$(u_*-u)/(u_*-U)$ below by
\[
 \exp\left(-\frac1{1-P/U}\int_{0.98}^\infty
       (1+1/U-\gamma q/(1+q))_+\,\frac{\dd q}q\right).
\]
As $U\to\infty$, $t\downarrow1/2$ this tends to
$(0.98/3)(4/1.98)^{4/3}>4/5$. First taking $U$
large and then using $u_*\to\infty$ proves
$H/(ak)>4/5$ throughout. There is no finite
blowup. We have $\liminf u\ge\delta>P$, so
$Q,w$ grow at least exponentially and $u\to\delta$.
Hence $y\to\infty$ and $f(y)=y^{-\delta+o(1)}$.
All fixed logarithmic derivatives
$(y\partial_y)^i f$ are $O(f)$ by the smooth
system for $u,1/Q,1/w$ on the tail. Thus near
$x=0$, $y\ne0$,
\[
       \partial_x^i\partial_y^j F
         =O(|x|^{(\delta B-k)/A-i-\epsilon})
\]
for every $\epsilon>0$. Taking $A$ small extends
$F$ by zero to any prescribed finite order.

We verify the equations for the rows, using
$\zeta=-F\iota_T(\dd x\wedge\dd y)/C$.
Off the axes the $u$ equation gives
$F F_{yy}-\gamma F_y^2=-\gamma F_y^2/Q$,
so $D_1\ne0$ and $Q=1-U_1/U_0$.
Setting $Z_1=(w-d_*)Axy F/h$, the $Q$ equation
gives \eqref{e:radial-derivative}. In particular
$XU_1\ne0$, whence $\alpha_1(Y)\ne0$ by the
potential equation. Thus $Z_1$ is the actual
contraction of $\alpha_1/\alpha_1(Y)-\alpha$
with $T$. The $w$ equation gives
\eqref{e:radial-primitive}. Since $F H\ne0$
and the difference of forms has degree $C$, this
implies $\dd(\alpha_1/\alpha_1(Y))=0$.

Translate $\chi$ locally so the normalized row
is $\dd\chi$. Pull back by $\chi\mapsto\epsilon\chi$
and multiply $\alpha_1$ by $\epsilon^{-1}$.
The resulting coframe has bounded jets and unchanged
determinant. Its projected exterior fields at
$s+V,L_1,V$ gain powers $0,0,1$ of $\epsilon$.
By \eqref{e:surface-weights} those at
$l(s+V)+mL_1$ therefore gain the power $-lm$,
exactly the quadratic of \eqref{e:tangent-interval}.
All fields with negative power have zero projection
by boundedness under signed continuation. This
extends to both axes by continuity, reserving
the required orders for the finite list.
\end{proof}

\subsection{A bound on the angular order from the original rows}

The loss in Proposition~\ref{p:small-dilation}
can be recovered for the turning circle. One needs
the regular vertex $O$ only at the point of the
circle corresponding to the axis.

\begin{proposition}\label{p:tangent-jet}
In Proposition~\ref{p:tangent-plane} take the twist
on the angular cover before taking a coefficient
under return. Assume $e=0$ in the second dilation,
as holds if $n+\beta\ne0$ for $1\le n<N$. Suppose that
at one of the three vectors $lB+mV$ of $O$,
\[
                  q(lB+mV)+lm>0 .
\]
Then on every ray the twist $F$ has a nonzero
angular jet of order bounded in terms of the
path from $G$ to $O$.
\end{proposition}

\begin{proof}
Return to the graph in Section~\ref{s:tangent-circle}.
In the angular coordinate $y$ the twist
is a unit times
\[
                 (N+\beta)b_0-\partial_y a_0 .
\]
Suppose its jet through order $M$ vanishes at
$y_0$, where $M$ suffices for signed continuation
to $O$. Add $t^N s_N$ to the graph, with
\[
 s_N=-a_0/(N+\beta)\quad(N+\beta\ne0),\qquad
 s_N=-\tau a_0-\int_{y_0}^y b_0\,\dd y
                         \quad(N+\beta=0).
\]
In both cases the order $N$ residual restricted to
the graph has zero jet through $M$ on $y=y_0$
for every $\tau$.

Choose $0<\sigma<1$ with $q(lB+mV)+\sigma lm>0$.
In the second dilation now use
\[
       t=\epsilon r,\qquad
       x=S(t,y)+\epsilon^{N+\sigma} X
\]
with the enlarged graph. At $r=1$, $y=y_0$, $X=0$
the rows after division by their new powers have
bounded jets through $M$, with determinant bounded
away from zero. Indeed the graph residual after
division is $O(\epsilon^{1-\sigma})$ up to powers
of the logarithm in these jets, and the coefficient
of $\dd X$ remains a unit. The other two rows
still restrict to the same coframe on the cylinder.
Thus the scaled exterior field at $lB+mV$ is bounded
at the point. In the original coordinates it gains
the factor $\epsilon^{q(lB+mV)+\sigma lm}$, by
\eqref{e:surface-weights}. The coordinate map has
bounded derivative, so this field vanishes in the
limit, contradicting regularity at $O$.
\end{proof}

\subsection{The zero weight at the first reflection}

Suppose $v,z>0$ and $q(H)=0$ in
Proposition~\ref{p:tangent-plane}, with $s>1$.
We use the notation $t,x,y$ of
Section~\ref{s:tangent-circle} for the original
coordinates and $\xi,\eta$ for the limiting plane.

\begin{proposition}\label{p:tangent-transverse}
Wherever the projection of $X_H$ on the limiting
plane is nonzero it is transverse to $\mathcal T$.
\end{proposition}

\begin{proof}
First $e=0$ in the second dilation. Indeed the
$y$ component of the original field is bounded,
while the factor on $X_H$ is $|\log\epsilon|^e$.
For $e>0$ its projection would therefore be radial
everywhere, impossible by the first reflection
argument of Section~\ref{s:tangent-circle}.

Write $X_H=U\partial_t+V_0\partial_x+G_0\partial_y$
in the original coordinates. Use the graph $S$ of
that dilation and evaluate at $t=\epsilon$, $x=S(t,y)$.
Then
\[
 U/t\to a,\qquad G_0\to g,\qquad
 V_0-S_t U-S_y G_0=O(t^N),\qquad
 \partial_x(V_0-S_t U-S_y G_0)\to-\beta a .
\]
Here $a,g$ are the limiting coefficients on
$r\partial_r,\partial_y$ at $r=1$. Indeed the
limiting field in $\chi,\xi,\eta$ is independent
of $\chi$, including the factor from the initial
row lengths, which depend only on $r,y$. Thus in
$X=r^{-\beta}\chi$ its coefficient has derivative
$-\beta a$ in $X$. The first limit is independent
of $X$ as well, so $t^{N-1}U_x\to0$.

Suppose $g=0$ and $a\ne0$ at a point. On $\Gamma$
the original field equals $g\partial_y$, so at
this zero its differential has eigenvalues
\[
                        a,\quad -\beta a,\quad g' .
\]
To see the first two, if $N>1$ and $S_t\to c$ is
finite, the normal block maps $(1,c)$ to $a(1,c)$,
and $\dd x-c\,\dd t$ has eigenvalue $-\beta a$.
Here $S/t\to c$ and $S_yG_0=o(t)$ at the point.
For $N=1$ the graph is zero and $U_x=0$ at the
point. If $S_t$ diverges then $S/t$ has the same
logarithmic divergence. Boundedness of $U/t$
forces $U_x=0$ at the point and hence
$S_t U_x\to0$ on the graph. In either case the
normal block is triangular with the stated entries.

By Proposition~\ref{p:exterior-index}, $g'=0$.
Thus there are exactly two nonzero eigenvalues
of the same sign, since $\beta<0$ by
\eqref{e:tangent-exponents}. As in the proof of
Proposition~\ref{p:surface-nilpotent}, some neighbour
of the line preserving $X_H$ must be regular at the
point. Indeed the dilations there for distance
at least three give only zero eigenvalues and
the dilation for distance two gives at most one
nonzero eigenvalue, counted with multiplicity.

The two retained lengths of such a neighbour
must be $P,Q=P+H$ with $P>H$. In fact the successive
pairs are $B,V$ in the middle and
$P,P+H$ on either side with $P=B+iH$ or $V+iH$,
$i\ge0$. Both $X_B,X_V$ vanish on $\Gamma$ by
their positive weights. At a regular neighbour
write $E,F_0$ for the fields of $P,Q$ and $f$
for the twist of the axis reflected towards the
line. Then $f=Ef=F_0 f=0$ at the point. On the
plane of $E,F_0$ the differential has matrix
\[
     \begin{pmatrix}
       c_1 EF_0 f & c_1 F_0^2 f\\
       c_2 E^2 f & c_2 F_0 E f
     \end{pmatrix},\qquad
        \frac{c_1}{c_2}=-\frac{P(2Q-P)}{Q(2P-Q)}<0 .
\]
Indeed the velocities are $PQ,-Q(P+Q),-P(P+Q)$
in reflected and retained order. Use
\eqref{e:row-reflection} as in
Proposition~\ref{p:surface-nilpotent}. The two
mixed derivatives agree by the bracket identity
and the image of the differential lies in this
plane. Neither pure derivative can vanish, since
a triangular matrix here cannot have two nonzero
eigenvalues of the same sign. Thus the neighbours
in both directions are again regular by
\eqref{e:hankel-step} with three reflections.
Iterating towards the middle contradicts the
vanishing of $X_B,X_V$.
\end{proof}

\begin{theorem}\label{t:one-two-tangent}
In Theorem~\ref{t:tangent-circle} suppose $s>1$
and $v,z>0$. At sufficiently high finite regularity
a turning circle requires
\begin{equation}\label{e:tangent-gap}
               (v-z)^2+1>2\min(v,z).
\end{equation}
In particular consecutive weights are excluded.
\end{theorem}

\begin{proof}
Suppose the opposite inequality holds. Then
$(v+z-1)^2<4vz$, so $R-N=v+z$ by
\eqref{e:tangent-interval}. We have $q(H)=0$
and $e=0$. The twist on the angular cover has the
return property even in the case of a translation
at a resonance. Indeed in this case $x$ returns
unchanged, so the leaf forms and the row lengths
at $x=0$ also return unchanged. The function $g$
in the preceding proof is the same on each turn,
being the original $y$ component on $\Gamma$.
Thus if the twist depends polynomially on the
turn number, its highest coefficient at a positive
power gives zero angular component in
\eqref{e:homogeneous-field}. This would give a
nonzero twist with radial projection everywhere,
again impossible.

\smallskip\noindent\emph{Orders at the two axes.}
There can be no zero of order at least two on
either axis. To prove this suppose such a zero
corresponds to $y=y_0$ on $\Gamma$. Enlarge the
graph $S$ as follows. At order $N$ remove the
$\dd y$ coefficient by a primitive of $-b_0$.
Choose its constant to cancel the $\dd\tau$
coefficient at $y_0$, using $-\tau a_0(y_0)$
in case $N+\beta=0$. The remaining coefficient
has derivative $\partial_y a_0-(N+\beta)b_0$,
hence is $O((y-y_0)^3)$. At order $N+1$ cancel
the $\dd\tau$ coefficient by solving the scalar
polynomial equation in $\tau$ as in the original
construction. Take
\[
      t=\epsilon r,\qquad y=y_0+\epsilon^\sigma u,
       \qquad x=S(t,y)+\epsilon^{N+3\sigma}X,
                      \qquad 0<\sigma<1/2 .
\]
The first row now has the extra weight $3\sigma$
compared to the second dilation. Indeed the order
$N+1$ term in $\dd y$ has exponent $N+1+\sigma$
up to logarithms. The other extra row weight is
$\sigma$ on the row whose leaf coordinate vanishes
on the chosen axis. Its leading form there is a
unit times the differential of $r^{A_i}u$, since
the leaf coordinate has a simple angular zero.
The remaining row restricts to a nonzero multiple
of $\dd r$ in the limit. All errors of order $t$
up to logarithms in the latter two rows vanish
after these scalings. Thus the scaled rows have
bounded jets and a regular limit.

By exterior multiplication and
\eqref{e:surface-weights}, the new powers at
$lB+mV$ are
\[
         q(lB+mV)+\sigma m(2l-m)
        \quad\text{or}\quad
         q(lB+mV)+\sigma l(2m-l)
\]
according as $\xi$ or $\eta$ vanishes. At
$\sigma=1/2$ their discriminants are
$(v-z)^2+1-2v$ and $(v-z)^2+1-2z$ respectively.
Both forms are positive semidefinite and nonzero.
Thus some vector of $O$ already has positive
power for $\sigma<1/2$ close enough to $1/2$,
contradicting regularity as in
Proposition~\ref{p:tangent-jet}. A simple zero
on an axis would give a nonzero radial projection,
excluded by Proposition~\ref{p:tangent-transverse}.

\smallskip\noindent\emph{Between the axes.}
The form $q(lB+mV)+lm$ is positive definite.
Thus all zeros have bounded order by
Proposition~\ref{p:tangent-jet}. Choose the side
of the alternating sequence retaining $H$ for
which $q(L_j)$ tends to $-\infty$. Such a side
exists since $v\ne z$. For a fixed sufficiently
large $j$ we have $\bar L_j=\bar L_{j+1}=0$,
so $D_{j+1}=0$ everywhere. Hence there are no
multiple zeros in the open quadrants by
Proposition~\ref{p:interior-twist-zero}.

Consequently the projected field never vanishes,
and is everywhere transverse by
Proposition~\ref{p:tangent-transverse}. The sign
of its determinant with $\mathcal T$ is constant.
At a simple zero between the axes this determinant
is a fixed nonzero multiple of $\eta F_\eta$ by
\eqref{e:homogeneous-field} and homogeneity. Thus
all zeros on each quadrant arc would cross in the
same direction. But at the two ends the determinant
has the sign of $F$ with the convention of
\eqref{e:homogeneous-field}. Hence no such zero
occurs. Theorem~\ref{t:homogeneous-winding} now
contradicts $D_{j+1}=0$.
\end{proof}
\section{The order at the end of a quadrant}
\label{s:axis-powers}

There is a further restriction on the two weights
at a turning circle. If the weight at the first
reflection is zero, an axis of the limiting plane
must carry a zero of the twist. A Taylor expansion
at this axis starts with a product of powers. We
compare the reflection of this product with the
first variation given by the next Taylor coefficient.

\begin{theorem}\label{t:axis-powers}
In Theorem~\ref{t:tangent-circle} suppose $s\ge2$
is transcendental and $v,z>0$. At sufficiently
high finite regularity,
\[
                   (v-z)^2+1>2(v+z).
\]
More precisely, if $q(H)=0$, then
$q(lB+mV)+lm\le0$ on all three vectors of $O$.
In this case for any fixed $M$, on reserving
enough derivatives, the twist $F$ in
Proposition~\ref{p:tangent-plane} vanishes through
angular order $M$ on some coordinate ray.
\end{theorem}

We will assume $q(H)=0$ and prove that a zero
of prescribed finite order on an axis is impossible.
This suffices. Indeed if $F$ were nonzero on the axes,
it would be nonzero throughout. To see this use
the original order $x=\xi$, $y=\eta$ on the plane,
with $a>b$ in \eqref{e:homogeneous-field}. On a
lift of $x=\pm1$ consider the component of $F\ne0$
going to $|y|=\infty$ on either half line. The function
\[
           |y|^{-h_*}F,\qquad
           h_*=\frac{bk}{(a-b)A_2}>0
\]
tends to zero there and has nonzero derivative by
Proposition~\ref{p:tangent-transverse}. Thus its other
end cannot be a zero at a positive finite radius.
Now Theorem~\ref{t:homogeneous-winding} applies, with
the return property proved in
Theorem~\ref{t:one-two-tangent}. This is impossible
since on one of the two alternating paths retaining
$H$ all sufficiently late determinants vanish by
the zero projections.

Consequently some axis has the indicated vanishing
through order $M$. Proposition~\ref{p:tangent-jet}
then gives the assertion at $O$. The form with $lm$
added must have positive discriminant. This gives
the strict inequality in the theorem. If $q(H)>0$
the same inequality follows already from
$2\sqrt{vz}<R-N\le v+z-1$.

\subsection{A power at the first singular step}

Use the order $x,y$ of the side for which the
weights decrease, rotating as in
Theorem~\ref{t:radial-zero}. Denote the two dilation
weights by $A,B_1$ in this order. Put
\[
 z_0=\min(v,z),\quad \omega=|v-z|,\quad d=N+1,
 \qquad J=z_0+\omega t,\qquad 2K-k=d .
\]
Thus $q(L_i)=z_0-i\omega$, $2/5\le t\le3/5$ in
\eqref{e:radial-parameters}, and $t$ is transcendental.
On one quadrant use $x,y>0$ by choosing signs.
A simple zero on an axis has already been excluded
by Proposition~\ref{p:tangent-transverse}.
At a zero of order $\mu\ge2$ we can write
\begin{equation}\label{e:axis-model}
 \begin{gathered}
       F=x^m y^n f(Z),\qquad Z=x^{g_0} y^{h_0},
                   \qquad f(0)=1,\\
 (m,g_0,h_0)=(\mu,1,-A/B_1)
      \quad\text{or}\quad (n,g_0,h_0)=(\mu,-B_1/A,1),
          \qquad A m+B_1 n=-k .
 \end{gathered}
\end{equation}
We have made a constant normalization and reserved
derivatives for division by the finite power.
The product $x^m y^n$ satisfies the same projection
constraints by a further dilation. For example at
$x=0$ take $x\mapsto\epsilon x$,
$\chi\mapsto\epsilon^{m+1}\chi$, with the corresponding
constant changes of row lengths and volume. The
limiting connection can be taken by integrating
the limiting twist. In particular both the product
and the full function give $D_l=0$ for all sufficiently
large prescribed $l$.

For clarity we give the equations on which the
comparison rests. In this section use the following common
normalization
\[
 a=1-t^2,\qquad b=t(2-t),\qquad \Delta=a-b=1-2t
\]
of the two coefficients of \eqref{e:homogeneous-field}.
With the constant $c$ restoring their size, put
\[
 G=xF_x/F,\quad H_0=yF_y/F,\quad \Phi=cF/(xy),
 \qquad \mathcal D=\bar X/\Phi
       =a H_0 x\partial_x-bG y\partial_y .
\]
Write
\[
 T_0=\Div X/\Phi=\Delta(GH_0+x\partial_x H_0),
 \qquad W_0=T_0-\mathcal D\log|\Phi| .
\]
Use the original potential $U_i$ starting at
$U_0=4\nu_\alpha/F$. Let $h_i^*=\alpha_i(Y)$,
$u=t+i$, and set
\[
 \begin{aligned}
 P_i&=\mathcal D\log|U_i|,\\
 K_i^-&=\mathcal D\log|D_i|+(1-2u)\mathcal D\log|h_i^*|
                                      +(u^2-1)T_0,\\
 K_i^+&=K_i^-+2uP_i .
 \end{aligned}
\]
The upper sign gives the same momentum expression
after inversion, since the determinant gains $U_i$
and the entry $h_i^*$ gains $1/U_i$ up to signs.
The equations in Proposition~\ref{p:interior-twist-zero}
give
\begin{equation}\label{e:axis-recursion}
 \begin{aligned}
  D_{i+1}/D_i&=(h_i^*)^2 K_i^-/(2uP_i U_i),&
              U_{i+1}/U_i&=K_i^+/K_i^-,\\
  \frac{h_{i+1}^*}{h_i^*}
     &=-\frac{\Phi K_i^+ P_{i+1}}{4 b_0^2 u(2u+1)P_i}.
 \end{aligned}
\end{equation}
Here $b_0=s+V$. We use the ratios only through
the steps at which their denominators are nonzero.

For the product, $P_i=-\Delta mn$, $W_0=a n-b m$,
and the two tests reduce to constants
\begin{equation}\label{e:axis-edge}
 \begin{aligned}
 K_i^-&=\Delta(i+t^2)mn+a_i n-b_i m,\\
 K_i^+&=-\Delta(i+b)mn+a_i n-b_i m,\qquad
   a_i=a i(i+2t),\quad b_i=b(i+1)(i+2t-1).
 \end{aligned}
\end{equation}
Indeed $h_0^*$ is proportional to $F_y/F$ and at
each regular step the determinant and entry gain
the powers given by \eqref{e:axis-recursion}.
There must be a first $j$ at which one of
\eqref{e:axis-edge} vanishes, since otherwise all
the tested determinants would be nonzero.
The two quantities cannot vanish together. Use the original
coframe for $K_j^-=0$ and the inverted coframe for
$K_j^+=0$, so the chosen product has a regular
vertex at $j$ with nonzero active entry on $Y$
and zero twist of its active row.

At $j=0$ the only possibility is $n=1-2/t<0$.
For $j\ge1$ one has
\begin{equation}\label{e:axis-limits}
 \mu>3j\quad(K_j^-=0),\qquad
 \mu>4j,\quad j\omega\le z_0\quad(K_j^+=0).
\end{equation}
For example if $m=\mu$ the two alternatives require
respectively $\Delta<0$, $m>a_j/(|\Delta|(j+t^2))$,
or $\Delta>0$, $m>a_j/(\Delta(j+b))$.
For $n=\mu$ replace $a_j$ by $b_j$ and reverse the
signs of $\Delta$. The bounds follow on the indicated
interval of $t$. For the last assertion, when
$K_j^+=0$, vertex $j+1$ is regular in the original
product with $U_{j+1}=0$. Thus $Y$ is along $L_{j+1}$
since the other member of the pair is nonzero on
$Y$. Also $\bar L_j\ne0$ since $h_j^*\ne0$.
A negative weight on $L_j$ would make it radial,
giving $J+K+(t+j)k=0$ by the calculation of
Proposition~\ref{p:radial-projection}.

In either case the other exponent and the ratio
$A/B_1$ are fixed rational functions of $t$.
Indeed \eqref{e:axis-edge} is linear in the other
exponent, and
\begin{equation}\label{e:axis-ratio}
 \begin{aligned}
      A/B_1&=-L_y/L_x,\\
      L_x&=(m+2)J+d\,t(t+(1-t)m),\\
      L_y&=(n+2)J+d(1-t)(1-t+t n)
 \end{aligned}
\end{equation}
by \eqref{e:radial-parameters} and homogeneity.
The denominator corresponding to the positive
exponent is positive. Thus any further rational
equality must hold identically. We will use
\[
     W=a n-b m,\qquad E_0=a n g_0-b m h_0,
          \qquad \lim_{t\to\infty}\frac{E_0}W
                              =-\frac1{\mu-1}.
\]
In fact as formal rational functions at infinity
\[
       n\to\frac{(j+1)m}{j+m}\quad(m=\mu),
       \qquad m\to\frac{j n}{j+1-n}\quad(n=\mu).
\]
Substitution in \eqref{e:axis-ratio} gives the
limit. In particular $E_0\ne0$.

\subsection{The rank at a power}

We claim that the full function in \eqref{e:axis-model}
has the same zero $K_j^\pm=0$ throughout an interval
ending at $Z=0$. Work in the chosen coframe. The
projection of $X$ is transverse to the dilation there,
since $\mathcal D\log Z$ tends to $E_0\ne0$.
The determinants vanish at sufficiently large indices
also in the inverted coframe. Indeed $S_i(Y)$ is
unchanged up to sign by inversion, and it vanishes
for all large prescribed $i$ by $\bar L_i=0$.
Two successive such zeros exclude a regular vertex
between them since $\bar X\ne0$.

By Theorem~\ref{t:orbit-rank} and homogeneity there
is a last regular vertex $l\ge j$ on the interval.
Suppose $l>j$. We explain the order bound at zero
in the argument of \eqref{e:radial-transport} in
these coordinates. Use the basis
\[
        \dd\log x,\qquad\dd\log y,\qquad
               (x^{m+1}y^{n+1})^{-1}\dd\chi
\]
in the original version. For the inverted version
replace $(m,n)$ in this basis by $(-m,-n)$.
For the original connection we may integrate the
twist so its two coefficients in the log basis
have the factor $x^{m+1}y^{n+1}$ with bounded
remaining derivatives in $Z$. For instance at
$x=0$ integrate in $x$. In the inverted version
use the explicit coframe in Theorem~\ref{t:radial-zero}.
After division by their product powers the rows
at $j$ give a regular limiting matrix. Here the
product powers are the factors in each row for
$f=1$. This follows from the preceding regular
steps, using constant coefficients in this basis
for the product after the divisions.

In \eqref{e:radial-transport} starting at $j$,
divide $A_i$ by the power of the initial active
row times $(x^{m-1}y^{n-1})^i$. The resulting
equations in $\log Z$ have bounded coefficients.
Indeed the components of $X$ in the dual basis
have the common factor $x^{m-1}y^{n-1}$, as does
$\Div X$. This is immediate from
\eqref{e:homogeneous-field} and
$\alpha(X)=D_0^2$ in the original version and
$X=\partial_\chi+\bar X$ in the inverted one.
The basis has constant structure coefficients,
the initial mixed velocity has bounded entries
and the coefficient of the log derivative after
division is a unit. Thus all the transported
coefficients have power upper bounds. In particular
so does the scalar multiplier of the initial row.
By \eqref{e:radial-volume} the last determinant,
after division by its product power, has a power
lower bound, since $1-2(t+l)<0$. The exponents
in these bounds can be fixed from the limiting
coefficients, now determined by the power, the
angle and the finite path.

Consequently $K_j^\pm$ has finite positive order
$p$ in $Z$, with a fixed upper bound. Otherwise
the determinant at $l$ would have arbitrarily high
reserved order by the moment formula starting at
$j$. More explicitly the moments there, divided
by the initial determinant ratio and successive
powers of $\Phi$, have leading coefficients up to
a geometric factor
\[
             \frac{(\alpha_*)_i}{(1+2(t+j))_i},
       \qquad
       \alpha_*=\frac{P-p E_0}{W}
\]
where $P=-\Delta mn$ in the original version and
$P=\Delta mn$ after inversion. To verify this, use
the recurrence for $M_i$ preceding
\eqref{e:radial-resonance}. The first moment is
the determinant ratio. Its log derivative under
$\mathcal D$ minus twice that of the active entry
on $Y$ tends to $p E_0-P$ by
\eqref{e:axis-recursion}. Each further factor
$\Phi$ contributes $-W$ after the divergence term.
The quadratic errors are of higher order since
the normalized first moment vanishes. This argument
without division by the first moment also preserves
a lower bound on its order in every moment, as
used above.

The vanishing Hankel determinant at $l+1$ requires
$\alpha_*$ or $1+2(t+j)-\alpha_*$ to be a nonpositive
integer, by the calculation at
\eqref{e:radial-resonance}. This is impossible as a
rational identity, since $\alpha_*$ tends to
$p/(\mu-1)>0$ at infinity. Thus $l=j$, proving
the claim.

For $j=0$ we now have $|F|^{-t/(2-t)}$ affine
in $y$ on $x=1$. This relation continues throughout
the component of $F\ne0$ on that line by
Proposition~\ref{p:tangent-transverse} and
Theorem~\ref{t:orbit-rank}. The function $F$
cannot vanish or diverge at a finite end, and
a constant is impossible by decay at infinity.
Hence $j\ge1$.

\subsection{Variation of the twist at a power}

The product itself cannot continue to the opposite
axis, where its other exponent is negative. We
test the first variation $1+Z^p$ of $f$, $p\ge1$,
writing
\[
          g=p g_0,\qquad h=p h_0,\qquad E=p E_0 .
\]
Let $\delta$ take the coefficient of $Z^p$ at
the product, and for this calculation use the
original variables $P_i$. Put
\[
     U_i^*=\delta K_i^- - K_i^-\frac{\delta P_i}{P_i},
       \qquad
     V_i^*=\delta W_0-(W+E)\frac{\delta P_i}{P_i}.
\]
The same $U_i^*$ results from $K_i^+$. The required
equation at $j$ is $U_j^*=0$. We have
\begin{equation}\label{e:axis-variation}
 \begin{aligned}
  U_0^*&=-\Delta b m h(h+1)/n,\\
  V_0^*&=-a n g(g+1)/m+b m h(h+1)/n,\\
  V_{i+1}^*&=V_i^*+
       \frac{2(t+i)E(E+W)}{K_i^-K_i^+}\,U_i^*,\\
  U_{i+1}^*&=U_i^*+(2(t+i)+1)V_{i+1}^* .
 \end{aligned}
\end{equation}
Indeed $\delta G=g$, $\delta H_0=h$ and
$\delta P_0/P_0=g/m+h/n$. For the last two
identities use \eqref{e:axis-recursion}, which gives
\[
 \begin{aligned}
 P_{i+1}&=P_i+\mathcal D\log|K_i^+/K_i^-|,\\
 K_{i+1}^-&=K_i^+ +(2u+1)(W_0-P_{i+1})
             -2u\mathcal D\log|K_i^-/P_i|\\
       &\hspace{38mm}-(2u+1)\mathcal D\log|P_{i+1}| .
 \end{aligned}
\]
Take the variation, using $\mathcal D Z^p=E Z^p$
at the product.

It suffices to exclude a positive integer $p$
in \eqref{e:axis-variation}. Indeed $K_j^\pm=0$
is an ordinary differential equation in $\log Z$
of order at most $2j+2$ with smooth coefficients
near the constant solution $f=1$ by the preceding
recursions. The coefficient of the highest derivative
at this solution is nonzero. It is the coefficient
of $p^{2j+2}$ in $U_j^*$, nonzero by
\eqref{e:axis-variation} since $E_0 h_0\ne0$.
If all variations vanish through sufficiently high
finite order, the difference from the constant
solution decays faster than the power lower bound
for a nonzero solution difference given by a local
Lipschitz constant in $\log Z$. This gives equality
on an interval. The same equation then continues
the product throughout the quadrant. At every point
of the product the earlier steps remain regular
and the projection remains transverse, so the
rank and the differential equation continue by
Theorem~\ref{t:orbit-rank}. This is impossible.

\subsection{Three evaluations of the variation}

We use $U_j^*=0$ as a rational identity in $t$.
Put $k_0=\mu-1$, $\theta=p/k_0$. At infinity
$K_i^\pm/t^3$ both tend to $-2(j-i)\lim(m-n)$,
and $E/W$ tends to $-\theta$. Thus the limits
$F_{j-i}=\lim U_i^*/t^3$, using also
$U_{-1}^*=U_0^*-(2t-1)V_0^*$, satisfy
\[
 F_0=0,\qquad F_{r+1}+F_{r-1}
    =\left(2-\frac{\theta(1-\theta)}{r^2}\right)F_r
                  \qquad(1\le r\le j).
\]
Here $F_j\ne0$. The initial values in
\eqref{e:axis-variation} give
\[
 \frac{F_{j+1}}{F_j}=
 \begin{cases}
 \displaystyle\frac{(j+1)^2(p+1)}{j((p+1)j+\mu)}
                                                   &m=\mu,\\[4pt]
 \displaystyle\frac{(j+1)((p+1)(j+1)-\mu)}{(p+1)j^2}
                                                   &n=\mu .
 \end{cases}
\]
For $\theta\ne1$ the successive ratios
$F_{r+1}/F_r$ exceed $1+\theta/r$. At $r=1$
the difference is $(1-\theta)^2$ and the recurrence
preserves strict inequality since
\[
  1+\theta/r+\frac{r-1}{r-1+\theta}
      <2-\theta(1-\theta)/r^2 .
\]
For $0<\theta<1$ the ratios are at most $1+1/r$,
so the difference at $r$ is at least
$(1-\theta)^2/r^2$ by induction.

It follows that $p\ge k_0$. Indeed for $p<k_0$
the second displayed ratio is at most $1+\theta/j$,
as is the first for $p\le k_0-2$. For $p=k_0-1$
the excess in the first is
$1/(jk_0((j+1)k_0+1))$, too small.
For $n=\mu$ we have also
\begin{equation}\label{e:axis-order}
                 p< k_0+k_0/j-1
\end{equation}
by the same comparison and $k_0>j$.

For the remaining evaluations we use the elementary
difference equation on $1\le r<L$,
\[
  \frac{w_{r+1}-w_r}{2r+1}
     -\frac{w_r-w_{r-1}}{2r-1}
       =\frac{2\lambda w_r}{r(r^2-L^2)},\qquad
                     w_0=w_L=0 .
\]
For a nonzero solution $\lambda=i(i+1)$ for
$1\le i<L$. Indeed represent the values by even
polynomials vanishing at $0,L$ of degree at most
$2L$. The left side multiplied by $r(r^2-L^2)/2$
preserves this space. On degree $2i+2$ its leading
multiplier is $i(i+1)$ by expansion.

If $m=\mu$ and $K_j^+=0$, set $t=1$.
Then $n=j+1$ and
\[
        h=\frac{(j+3)p}{\mu+2+d/(z_0+\omega)}>0 .
\]
Here $U_0^*=V_0^*\ne0$. Equation
\eqref{e:axis-variation} becomes the difference
equation with $w_r=U_{r-1}^*$, $L=j+1$,
$\lambda=h(h+1)$. Hence $h\le j$ and
\begin{equation}\label{e:axis-x-lower}
            \frac{d}{z_0+\omega}\ge\frac{3(k_0-j)}j .
\end{equation}

If $n=\mu$, set $t=0$. Then
$m=-j$ for $K_j^-=0$ and $m=j$ for $K_j^+=0$,
and $g=(m+2)p/(\mu+2+d/z_0)$. Taking the limit in
the first step gives
\[
   U_0^*=0,\qquad U_1^*=V_1^*
      =-\frac{\mu g(g+1)}{m}\big(1-p(p+1)/k_0\big).
\]
Indeed $K_0^-/t\to2m$, $K_0^+/t\to2m(1-\mu)$.
The remaining recurrence has $w_r=U_r^*$, $L=j$,
$\lambda=g(g+1)$. In particular $j=1$ is impossible
for either sign, since then $g>0$. For $K_j^+=0$
we must have $0<g\le j-1$, giving
\begin{equation}\label{e:axis-y-lower}
         \frac d{z_0}\ge\frac{3(k_0-j+1)}{j-1}>
                                        \frac{9j}{j-1}.
\end{equation}

\subsection{A pole in the transverse exponent}

We finish by evaluating \eqref{e:axis-variation}
near a zero of the denominator in the varying
exponent $g$ or $h$. In each case this denominator
is a quadratic with one root above one and one
below zero by \eqref{e:axis-ratio}.

\smallskip\noindent\emph{The case $m=\mu$.}
Let $t_+>1$ be the zero of $L_x$. We show $h$ has
a pole there. Write $n=P/Q$ with
\[
  P=b_j m,\qquad
  Q=a_j+\Delta(j+t^2)m\quad\text{or}\quad
  a_j-\Delta(j+b)m
\]
for $K_j^-=0$ or $K_j^+=0$ respectively.
By substituting $L_x=0$ into $Q L_y$, the required
nonvanishing is
\[
     t(2-3t)P+\big((1-t)(1-3t)m+2\Delta\big)Q\ne0 .
\]
For the first sign the expression divided by $\Delta$
has nonnegative coefficients in $t-1$, with positive
leading coefficient. This follows by expansion using
$m>3j$. For instance the constant is $m(j^2-1)$ and
the linear coefficient is
$2(j^2(m-2)+j(m^2+m-4)+m(m-2))$.

For the second sign write $t_+=1+x$. Equations
\eqref{e:axis-limits} and \eqref{e:axis-x-lower}
give
\[
   k_0 x-1\le
    \frac{j(k_0+3)}{3(k_0-j)}\,\frac{1+x/(j+1)}{1+x}
                  \le\frac{j+1+x}{2(1+x)} .
\]
In particular $x\le1/2$ since $k_0\ge4j$.
Here $Q>0$ and
$n\ge(j+1+2x)(1-x^2)/(1+2x)$ by its formula.
Consequently
\[
      k_0 x-1<
       \frac{1+3x}{2+3x}\big((1+x)n-x\big) ,
\]
giving the required nonvanishing. For the strict
comparison substitute the lower bound on $n$,
clear the denominators and divide by $x$. The
constant and linear coefficients in $j-1$ are
\[
 \begin{aligned}
    &6+13x-12x^2-48x^3-40x^4-12x^5,\\
    &3+6x-4x^2-14x^3-6x^4 .
 \end{aligned}
\]
Both are concave and positive at $0,1/2$.

Thus $h=pL_y/L_x$ has a pole. The values of $Q$
are nonzero, including in the first case where
$Q<0$. If $t_+\ne2$, $U_0^*$ has a double pole
and $V_0^*$ at most a double pole. The multiplier
of $U_i^*$ in the equation for $V_{i+1}^*$ has
a pole at every step since $E$ has a pole. At
$t_+=2$, $b,n$ have simple zeros and $E$ instead
has a finite nonzero limit, but both $K_i^\pm$
vanish. The same pole comparison holds. Thus
the pole order of $U_i^*$ strictly increases and
$U_j^*$ cannot vanish identically.

\smallskip\noindent\emph{The case $n=\mu$.}
Here $j\ge2$. Write $m=P/Q$ with
\[
 P=a_j n,\qquad
 Q=b_j-\Delta(j+t^2)n\quad\text{or}\quad
 b_j+\Delta(j+b)n .
\]
At a zero of $L_y$ the condition for $Q g$ to have
a pole is now
\[
     B_*=(1-t)(1-3t)P+\big(t(2-3t)n+2\Delta\big)Q\ne0 .
\]
For the first sign it holds at both roots. In
fact $B_*/(2t-1)$ has strictly negative coefficients
in $t-1$ by expansion. For $t<0$ write this same
polynomial as
\[
 \begin{aligned}
  -3n(n-1)t^4
     &+\big(2n(n-6)+4-4j(n-1)\big)t^3-c_2 t^2\\
     &+c_1 t-j(j-2)n ,
 \end{aligned}
\]
where $c_1>0$ and $c_2>2j^2(n-1)$ by $n>3j$.
The fourth and second powers therefore dominate
any positive contribution of the third.

For the second sign the positive root belongs to
$(1,8/7)$ since
\[
   \frac{L_y(8/7)}{z_0}
     \le (1+8/(7j))(n+2)-\frac{d}{z_0}\frac{8n-1}{49}<0
\]
by \eqref{e:axis-limits} and \eqref{e:axis-y-lower}.
Here $B_*>0$. Indeed on this interval
$-Q\ge jn-(j+1)(j+9/7)>j^2$ since $n>4j$,
and $|(1-t)(1-3t)P|<j^2 n$.

For the pole comparison multiply $U_i^*,V_i^*$,
$E,W,K_i^\pm$ by $Q$, which preserves the recurrence.
All the multiplied $K_i^\pm$ are finite. In $Q V_1^*$
the coefficient of $(Q g)^2$ is
\[
      -\frac{a n}P\left(
       1+\frac{2a p(p+1)}{\Delta(t k_0+2)(1-n)}\right).
\]
At the positive root this gives a pole and every
subsequent step strictly increases the pole order,
unless
\begin{equation}\label{e:axis-cancellation}
    2(t^2-1)p(p+1)-(2t-1)(t k_0+2)k_0=0 .
\end{equation}
Indeed $Q U_0^*$ is regular and $Q E$ has a simple
pole. A zero of $b$ at $t=2$ cancels in the first
step between $U_0^*$ and $K_0^+$.

The left side of \eqref{e:axis-cancellation} is
a convex quadratic, negative at $1$ and nonnegative
at $2$ since $p\ge k_0$. For the second sign
it is still negative at $8/7$ by \eqref{e:axis-order},
since $p(p+1)<9k_0^2/4$. This excludes that sign.
For the first sign the positive root of $L_y$
must therefore be at most two. By the sum of
the roots its negative root exceeds $-1-1/k_0$.
On $[-1-1/k_0,0]$ the same quadratic is strictly
negative by checking the ends, using $k_0\ge6$
and $p(p+1)<9k_0^2/4$.

Thus the pole argument applies at the negative
root. We detail the possible exceptional factors
there. If $t k_0+2=0$, the first step gains an
extra pole. At $t=-1/2$ the pole order in $Q U_1^*$
is one less than that in $Q V_1^*$, but the multiplier
in the next step has at least a double pole. At
$t=-1$ the factor $a$ has a simple zero and $P$
vanishes. The first term $-a n(Q g)^2/P$ gives
pole order $1+\operatorname{ord}P$ in $Q V_1^*$.
Now $Q E$ has a nonzero limit and $Q W$ vanishes.
Both $Q K_i^\pm$ vanish, so every following step
increases the order even with the factor $t+1$ at
$i=1$. These are all exceptions on the indicated
interval. This again contradicts $U_j^*=0$ and
completes the proof of Theorem~\ref{t:axis-powers}.
\section{Length loss even when the angle returns}\label{s:loss}

The sign of the integrated singular value estimate in
Section~\ref{s:lasttest} degenerates for a return of
the angle. The expanding line and the most slowly
shrinking plane remove this degeneracy.

\begin{proposition}\label{p:loss}
For $w$ in any fixed compact subinterval of $(1,\infty)$,
a wait of normalized length $H$ from $a$ through reentry
at $b$ satisfies
\begin{equation}\label{e:full-loss}
 L_w(\Omega(b)\Omega(a)^{-1})\le-cH,\qquad
             L_w(\Omega(t))\le L_w(\Omega(0))+C-c\sum H_i ,
\end{equation}
where the sum includes the completed waits before $t$.
This holds throughout the prescribed charts and in
the compact range of Proposition~\ref{p:exit}.
\end{proposition}

\begin{proof}
Write $U(t,s)=\Omega(t)\Omega(s)^{-1}$. The functional
$L_w$ is the sum of log norms of the first three exterior
powers with coefficients $2+1/w,w-1/w,1/w$, hence
subadditive. First take a complete model normalized
at its first departure at time zero. On every interval
$\int\mu(w)\cdot\lambda^\downarrow(k)\le C$ by
\eqref{e:residence}. If $L_w(U(R,-R))/R\to0$ along
a sequence with $R\to\infty$, both exterior norm
deficits from the ordered integral bounds are $o(R)$
on every subinterval. Pass to limits of angles and
of the finitely many interval endpoints divided by $R$.
The incoming wing forces $u,w$ to have the same limit
$u_*$. The first positive time Kasner segment of positive
limiting length starts at $o(R)$ and has limiting velocity
$p'v(u_*)$ with $0<p'<1$, by strict loss of height.

Use the upper triangular coframe in order $y,z,x$.
In the first two exterior powers project onto the
first coordinate line and the first coordinate area
by $\Pi_1,\Pi_2$. At $s=\epsilon R$ for any sufficiently
small fixed $\epsilon$, the quotient equations on
the incoming wing give
\[
 \|(I-\Pi_i)\wedge^i U(0,-s)\|\le C e^{(\lambda_i^*-\kappa)s},
             \qquad (\lambda_1^*,\lambda_2^*)=(1,-1/u)
\]
for some $\kappa>0$. Indeed the upper triangular
system on the quotient has the uniform incoming gap
with integrable errors. Without the projections the
bounds use $\kappa=0$. Splitting the product at zero,
the $o(R)$ deficits therefore require
\begin{equation}\label{e:two-lengths}
 \log\|U(s,0)\Pi_1\|=p's+o(R),\qquad
 \log\|(\wedge^2 U(s,0))\Pi_2\|=-p's/u_*+o(R).
\end{equation}
For one spatial variable the orbit area multiplier
is $e^{-s/u}$, a contradiction.

For the mixed model the two rates are those of
$\sqrt{L_2}$ and $LB$. Read them at the limiting
equilibrium of the first segment by \eqref{e:residence-tail}.
They are $-\ell$ or $\ell$ according as $E=0$ or
$|E|=\infty$, and $d+r$ for the area. For any of
$C,M,E$ a negative limiting coefficient in its linear
equation forces value zero on this segment. Indeed the
variables are bounded at departure, so at the start
of the segment they cost $e^{o(R)}$. On the interior
the forcing tends to zero and exponential damping
removes the initial value. In particular $\ell>0$
forces $E=0$ and violates the first rate.

Pass to limits of $R^{-1}\log|a(0)|,R^{-1}\log|b(0)|$
in \eqref{e:toda}, allowing $-\infty$. A negative
limit keeps that shear exponentially small up to $s$
for sufficiently small fixed $\epsilon$. For $b$ this
would keep $k=k_0+o(1)$ and $d+r=-1/u+o(1)$, again
impossible. Hence $k<r$ at the equilibrium, since a
positive $k-r$ would make the bounded $b$ grow from
$e^{-o(R)}$ to exponential size.

If $a$ too starts at $e^{-o(R)}$, then $r<d$ and
$u_*>3/2$. Thus $(d,r,k)=(k_0,r_0,d_0)$ at $u_*$.
Since $d>0$, first $C=0$, then $M=0$ by
$m=3u_*+8/u_*-10<0$ in \eqref{e:angles}. This gives
$\ell=2k_0+r_0=(2-u_*)(2u_*-3)/u_*>0$.
Otherwise $d=d_0$ and $(r,k)=(k_0,r_0)$. If
$|C|=\infty$, then $m=d-r<0$, so $M=0$ and $\ell=r>0$.
If $C=0$ and $|M|=\infty$, then $\ell=-d>0$.
The remaining case $C=M=0$ gives $\ell=1-u_*$.
The only positive first rate is now $u_*-1$, whereas
$d+r=-(u_*-1)^2/u_*$. Equation \eqref{e:two-lengths}
would require $u_*-1=(u_*-1)^2$, impossible.

Thus the model loses at least $cR$. On the matched
segment of length $\delta H$ on either side of
departure, the real velocities differ by $O(e^{-\beta H})$
after a constant rotation, by the forward comparison
and the backward growth equations of
Section~\ref{s:residence}. The fundamental matrices
differ by $Ce^{C\delta H-\beta H}$ and their inverses
cost $e^{C\delta H}$. Take $\delta$ small. The remaining
intervals cost at most a constant in $L_w$ by the
ordered integral estimate. Summing gives
\eqref{e:full-loss}.
\end{proof}

\subsection{Recognizing a common long interval}

In the following write
\[
 D=D_A,\quad S=S_{A,1},\quad B=X_{A,3},\quad C=X_{A,2},
 \qquad Q_A^-=\sup_{c_0h_A\le h_F<(1-\delta)h_A}|D_F|
\]
with supremum zero for an empty list. Take $c_0$ less
than half the minimum one-exit height ratio and
$\delta>0$ sufficiently small. If
\begin{equation}\label{e:plateau}
                  |D|\ge s,\qquad Q_A^-\le s^M
\end{equation}
for small $s$ and sufficiently large fixed $M$, every
mark of depth in $[b_1,b_2]|\log s|$ lies in the same
wait $A$. Here $b_1$ is sufficiently large, $b_2/b_1$
may then be arbitrarily large and $M$ is chosen last.
Indeed at a mark of depth $d$ in $F\ne A$,
\[
       |D_A|^2\le C e^{-cd}|D_F|^2 e^{2(h_A-h_F)t}
\]
by \eqref{e:dominance}. Since $h_F t\le C d$, the
only alternative for $d\ge b_1|\log s|$ is
$h_F<(1-\delta)h_A$. At the first such arrival the
height is at least $c_0h_A$ and its determinant at
least $ce^{-C d}$, excluded by \eqref{e:plateau}.
This also separates two distinct nearly equal
heights with nonzero determinants. Below both a
strictly smaller height must be reached by depth
$O(1+\log^+(1/\min(|D_A|,|D_F|)))$.

On a common dyadic layer inside that interval the
signed fields and the free rows there agree to $s^K$
in any prescribed finite jets, with the same error
in the free constraints, by Theorem~\ref{t:levels}
with sufficiently high fixed order. The values in
\eqref{e:twist-list} are $O(s^K)$ since the next
depth is at least $cM|\log s|$, by
\eqref{e:terminal-zero} or the word bounds at a late
interior mark translated back. Division by $D$ in
fixed jets costs fixed powers of $s^{-1}$.
The frame lift of Section~\ref{s:inertia} applies
throughout this set by short rotations from the
common layer on intersecting comparison balls.
Finally with $w=P/Q$ at $A$ one has
\begin{equation}\label{e:terminal-loss}
   |B|\,|S|^{(2w+1)/(w^2-1)} |D|^{-2w/(w^2-1)}
                                     \le C |D|^{\eta_0},\quad \eta_0>0.
\end{equation}
Indeed at a mark $t$ in this wait,
$|D|\asymp e^{h_A t}\det\Omega$ in positive orientation,
$|S/D|\le C e^{-pt}\sigma_1$ and
$|B|\le C e^{Q^2t}\sigma_1\sigma_2$ by the positive
sums. The log of the left side times $w-1/w$
is at most $L_w(\Omega(t))+C$ since translation
cancels. Use \eqref{e:full-loss} and
$|D|\ge ce^{-CH'}$ from the first mark after the
preceding wait of length $H'$. At the entry $D$
already has a positive lower bound.
\section{The expanding row at the edge of a terminal region}\label{s:division}

The determinant of the free rows can tend to zero on
approaching a different final state. Of the three rows
one is singled out by a division property at this edge.
We use fixed coordinates of volume one and put
$R=S_2$, $\mu=Q^2$, $\Delta=P^2-Q^2$, $a=2p+\mu$,
$E=2p-\mu$, $H=B\mu-\mathcal M(B)$. A superscript
$+$ denotes descent. The momentum identities are
\begin{equation}\label{e:two-momenta}
\begin{aligned}
 4pa R D^+ &=\Delta D S\Div B+
       a D\lie_B S-2p S B D-D S H,\\
 4pE D S^+ &=-\Delta S D^+\Div B+
       E D^+\lie_B S-2p S B D^++ S D^+ H .
\end{aligned}
\end{equation}
Indeed $S(B)=0$ and with $V=D\,\dd\theta_1(e_3,e_1)$
the momentum equation reads $H=\mu B\log|D|+aV+\Delta\Div B$.
Use $\lie_B S=(B\log|D|+V)S+4p(D^+/D)R$
and substitute \eqref{e:row-reflection} for $S^+$.
The first equation also holds with the last rows
$(\theta_3,-\theta_2)$ and $P,Q$ exchanged, thus with
field $-C$. On multiplying out, these are identities
at intermediate singular vertices too.

We shall also need the bracket of two exterior rows.
On an invertible free jet let $\mu_i=h+\nu_i$,
$d_k=\Div X_k$ and let $D_{(i)}$ be the signed
determinant across axis $i$. For cyclic $i,j,k$,
\begin{equation}\label{e:bracket-depth}
\begin{aligned}
 [X_j,X_k]&=4|\nu_i|\frac{D_{(i)}}D X_i+
                   L_{ij;k} X_j-L_{ik;j} X_k,\\
 L_{ij;k}&=\frac{(\mu_i-\mu_k)d_k-2\nu_i X_k\log|D|
                     -X_k\mu_k+\mathcal M(X_k)}{\mu_i-\mu_j}.
\end{aligned}
\end{equation}
Indeed, with $e_i$ dual to $\theta_i$, put
$\omega_i(V)=\dd\theta_i(V,e_i)-\theta_i(V)\Div e_i$.
Expanding the free momentum in Section~\ref{s:flags} gives
\[
 \omega_k(X_k)=X_k\log|D|-d_k,\quad
 \sum_i\omega_i=\dd\log|D|,\quad
 \sum_i\mu_i\omega_i=\sum_i(e_i\mu_i)\theta_i-\mathcal M .
\]
The second identity uses $\Div\sum_i e_i\otimes\theta_i=0$.
Solve for $\omega_j(X_k)-X_k\log|D|$, the coefficient
along $X_j$ in the bracket. The coefficient along $X_i$
is $W(\theta_i)$ by exterior differentiation, giving
the displayed sign by \eqref{e:row-reflection} and its
inverse.

\begin{theorem}\label{t:positive-row}
Given $r$ and $\epsilon>0$ there are finite $N,K$ such
that at a sufficiently high finite order, if $d=|D|$
is small and positive and
\[
                  Q_A^-+|j^N W(S)|\le d^K ,
\]
then in all three spatial variables
\begin{equation}\label{e:positive-row}
 |j^r(S/D)|+|j^r(B\log|D|)|+
                         |j^r(C\log|D|)|\le d^{-\epsilon}.
\end{equation}
In particular this holds at the final pair of every
permanent point off countably many regular surfaces.
\end{theorem}

\subsection{Division in the formal ring}

Begin at an invertible free series with irrational
ratio and stop at the first formally terminal vertex
$A$ as in \eqref{e:formal-rank}. We prove
\begin{equation}\label{e:formal-division}
             D\mid S,\qquad D\mid BD,\qquad D\mid CD .
\end{equation}
Take a prime factor $g$ of $D$ and write $v$ for
its order. One may work at its generic smooth point.
Indeed substitute $x+\xi$ and reduce the Taylor
coefficients modulo $g$ in the fraction field of the
quotient. This preserves $v$ as total order since
some partial derivative of $g$ is nonzero modulo $g$.

Every vertex invertible modulo $g$ descends to $A$
by the formal argument in Theorem~\ref{t:terminal-rank}.
Choose a nearest one $U$, breaking ties by least height,
and use indices $0,\ldots,l$ from $U$ to $A$. Write
$u=P_0/Q_0$, $a_0=\lfloor u\rfloor$,
$m=v(D_1)=v(W(\theta_{0,1}))\ge1$.
Both tests in \eqref{e:twist-list} vanish modulo $g$.
Otherwise \eqref{e:hankel-step} gives another invertible
vertex of lower height at most as far from $A$. Indeed
the alternating path has $a_0+1$ descending steps
before ascending in the slow direction, one in the fast
direction, and length at most twice this number.
If $B_0$ is transverse to $g$, the first nonzero
derivative is of order $m>2u$. The vertex after $m+1$
alternating steps is invertible modulo $g$. Its descending
path joins ours at $a_0+1$, whence $l\ge a_0+1$.

We record why both directions cannot be transverse.
Straighten as in Proposition~\ref{p:nullity} and use
weights $(m+2,1,1)$. In the limit the rows are
$\dd y+\xi_0,\dd z,\dd x$, with $\xi_0$ horizontal,
independent of $y$, and twist a nonzero multiple of
$(l_1z+l_2x)^m$ with $l_1l_2\ne0$. By a horizontal
change of determinant one write the twist as $cx^m$.
Both horizontal rows have nonzero $\dd z$ components.
Normalize the positive row by its value on $\partial_y$
and reduce the other rows modulo it. At step $i$ write
$b_i cx^m$ for the normalized twist, and
$\tfrac12(\partial_x,-\partial_z)(t_i/(cx^m))$
for the horizontal part of the mixed velocity on
$\partial_y$. Then $b_0=1,t_0=0$ and
\[
 t_{i+1}=t_i+4p_i/b_i,\qquad
 b_{i+1}=b_i-2(p_i+p_{i+1})(1+1/m)/t_{i+1}.
\]
Indeed the first formula is the horizontal increment
in \eqref{e:row-reflection}. For the second, if $\eta$
is the reduced second row and $T$ the new horizontal
velocity, the normalized positive row gains
$(p_i+p_{i+1})\eta/\eta(T)$. The other reduced row's
$\dd z$ component gains the factor
$1-(2p_i-Q_i^2)/(2p_i-P_i^2)$ up to rescaling.
The reduced directions remain constant. Put
$J_i=P_i^2+Q_i^2$, so $J_i-J_{i+1}=p_i+p_{i+1}$
regardless of sorting. Multiplication gives
\[
 t_i b_i=2(p_0-p_i)-\frac2m(J_0-J_i)>0\qquad(i>0).
\]
Indeed $(J_0-J_i)/(p_0-p_i)=2u-i$ through the first
swap. Thereafter $p_i<Q_0^2$, so $J_i\ge2p_i$ bounds
the ratio by
$2+(P_0-Q_0)^2/(p_0-p_i)<u+1<2u<m$.
Thus $b_i t_{i+1}=b_i t_i+4p_i$ never vanishes,
justifying each division in turn.
Every finite prefix of the dilated limit therefore
has nonzero determinant as a series, inconsistent with
termination of the original series.

For a vector field put $\chi(X)=\min(v(X),v(Xg)-1)$.
Write $x_i,y_i,z_i$ for the three orders $\chi$ in
the order $X_2,X_3,X_1$, $n_i=v(D_{i+1})-v(D_i)$
and $s_i=v(S_{i,1})-v(D_i)$. The bracket calculation
\eqref{e:bracket-depth}, now with weight one in the
normal direction and zero in tangent directions, gives
before sorting
\begin{equation}\label{e:normal-orders}
 n_i\ge x_i+y_i-z_i,\quad
 (x_{i+1},y_{i+1},z_{i+1})=(w_i,y_i,x_i),\quad
 w_i\ge x_i+y_i+n_i .
\end{equation}
Indeed the bracket has order at least $x_i+y_i$
and the coefficients of $X_2,X_3$ have orders at
least $y_i,x_i$. Apply this also after reflection,
which preserves those two fields and reverses the
order of the determinant ratio. Moreover
$s_{i+1}\ge s_i+y_i$ by the second equation of
\eqref{e:two-momenta}. In its Lie derivative one may
factor $g^b$ out of $B=g^bY$ since $S(Y)=0$.
Let $-\alpha=x_0,-\beta=y_0$, so $\alpha,\beta$
are zero or one and $\alpha+\beta\le1$. If $L_i$ is
the ordinary subtraction and sorting matrix through $i$,
put
\[
 \begin{pmatrix}A_i&H_i\\H_i&E_i\end{pmatrix}
   =L_i\begin{pmatrix}2\alpha&m\\m&2\beta\end{pmatrix}L_i^t .
\]
Induction from $n_0=m$ gives $x_i\ge-A_i/2$,
$y_i\ge-E_i/2$, $n_i\ge H_i$, since the new lower
bound for $x+y-z$ is $n_i+2y_i$. Thus
$s_l\ge(H_l-m)/2$. Through $a_0$ one has
$H_i=m-2i\beta$, with $\beta=0$ if $l\le a_0$.
At $a_0+1$ the bound is
$a_0m-\alpha-a_0(a_0+1)\beta>0$ and both diagonal
entries are negative. Here $\alpha=1,a_0=1$ requires
$m\ge2$ by the fast test. Subsequently $H_i$ increases.
This proves $D\mid S$ by unique factorization.

Finally let $v(D)=j$, $v(S)=s\ge j$ and $v(X)=b$
for $X=B,C$. Since $S=C\times B$, $b\le s$.
If $g^{-b}X$ were transverse, the coefficient of
order $j+s+b-1$ in the first identity of
\eqref{e:two-momenta} at termination would require
\[
 (2p+Q^2)s-2pj+\Delta b=0\quad\text{or}\quad
 (2p+P^2)s-2pj-\Delta b=0 .
\]
Both coefficients have strictly positive central value.
Thus the primitive fields are tangent, proving
\eqref{e:formal-division} for each factor.

\subsection{Uniformity at finite order}

On a simple path of at most $J$ edges from $F$ to
$A$, suppose for a small parameter $\gamma>0$ that
$|D_F|\ge d^\gamma$, $P_F,Q_F\ge d^\gamma$ and
the jets through $N$ of the initial pair and of all
$D^2,S_i^{\otimes2},X_i^{\otimes2}$ along the path
are bounded by $d^{-\gamma}$. Suppose $|j^N W(S)|\le d^N$.
For sufficiently large fixed $N$, small $d$ and
initial ratio near the prescribed compact set of
irrationals, the path is descending and the left side of
\eqref{e:positive-row} is at most $d^{-100(r+J+1)\gamma}$.

Indeed take a failing sequence with $N\to\infty$,
$d\to0$, fixed path instructions and limiting irrational
ratio. Use a nonprincipal ultrafilter and the valuation
$v(c)=\lim_{\mathcal U}\log|c|/\log d$ on complex
sequences of order bounded below, modulo order $+\infty$.
The field is algebraically closed by taking roots
componentwise and using the monic root bound. It is
complete. For successive differences of orders $>2j$
choose decreasing large sets on which the first $j$
differences are bounded by $d^i$, $1\le i\le j$,
$d<1/2$ and the sequence index is at least $j$.
Use representative $j$ on the difference of consecutive
sets. The resulting diagonal limit differs from
representative $i$ by at most $2d^i$ on set $i$.

Put $\tau=32\gamma$, $x=o+d^\tau Y$. The bounded
quantities have Taylor coefficients of order at least
$l\tau-\gamma$ in degree $l$. Work with series whose
coefficient orders tend to infinity, using their minimum
$v_G$, additive on products by reduction to nonzero
residue polynomials. At $F$ each $S_i$ has some component
of order at most $6\gamma$ since $\det(S_i)=D_F^4$.
Its square and $D_F^2$ have strictly dominant constant
terms. Recover them by binomial series, then the other
components by mixed products. The rows and duals have
order at least $-2\gamma$. The speed divisors are units
on the disk by irrationality. Polynomial continuation
therefore gives signed fields throughout, of order at
least $-\gamma$ by their squares. Now $W(S)=0$
identically and $D$ is nonzero since $v(D(0))=1$.

Translate to any centre of nonnegative coordinate orders
and expand formally in original coordinate increments.
Translation preserves the ring by polynomial approximation.
Since $F$ remains invertible, formal termination at $A$
forces the path to descend, with no earlier identically
zero determinant. Apply \eqref{e:formal-division} at
each centre. All nonvanishing tests used there are
rational expressions nonzero at the limiting real ratio,
hence nonzero after translation and reduction at a
formal prime. The choices of order and of sorting are
made at that real ratio.

For such divisibility $g\mid f$ at all centres with
$g(0)\ne0$, the Taylor coefficients of $f/g$ at zero
have orders at least $v_G(f)-v_G(g)$. Restrict first
to $Y=l z$ for a generic real vector $l$. Divide the
denominator by its last coefficient of minimal order
to obtain $p+h$ with $p$ monic integral of degree $n$
and $v_G(h)>0$. Division by $p$ preserves integrality
and extends by continuity. Iterating it on $-h$ times
the last quotient divides by $p+h$. Starting at $z^n$
gives $z^n=(p+h)q+R$, $\deg R<n$, $v_G(q-1)>0$.
All roots of $z^n-R$ lie in the disk. Formal divisibility
at each root with multiplicity kills the remainder
of the numerator. This proves the coefficient bound
on a line. For any fixed homogeneous degree choose $l$
preserving its least order in the quotient and that
of the denominator by avoiding two residue polynomials.

Each original derivative costs $\tau$. The momentum
at $F$ has order at least $-\tau-10\gamma$ by
\eqref{e:bracket-depth} and is preserved. Thus the
second identity of \eqref{e:two-momenta} bounds
$v_G(S)-v_G(D)$ from below by
$-2\gamma-J(\tau+20\gamma)$, and
$v_G(XD)-v_G(D)\ge-\tau-\gamma$.
Subtracting $r\tau$ in the coefficient bound contradicts
the failing sequence.

\begin{proof}[Proof of Theorem~\ref{t:positive-row}]
Use the first mark at depth at least
$\kappa\gamma\log(1/d)$ for $F$ with $\kappa$ small.
Its determinant has modulus at least $d^{\gamma/2}$.
By \eqref{e:plateau} and doubling, the path to $A$
has length $J\le C(1+\log(1/\gamma))$.
Choose $\gamma$ with $100(r+J+1)\gamma<\epsilon/3$,
then $N$, then $K$. Theorem~\ref{t:levels} compares
all these squares to the readings from $F$ with error
smaller than any prescribed power of $d$, since the
relative list is fixed. Speeds, derivatives and inverse
speed factors cost powers of $\log(1/d)$. Apply finite
division there and transfer back, losing only fixed
powers in the errors. At a permanent point $W(S)=0$.
A first nonzero derivative through order $N$ puts
the point on a regular surface by the implicit function
theorem applied one order earlier.
\end{proof}

\subsection{Consecutive zeros of the ordinary weights}

\begin{corollary}\label{c:zero-block}
For the exceptional angles of Theorem~\ref{t:ordinary-zeros}
the multiplicities are two or four. Along any forward
orbit of $G$ quadratic zeros are isolated and blocks
of quartic zeros have length at most $A+2$. On every
disk the logarithmic tail in \eqref{e:divided-tail}
therefore holds also for $\max_{0\le j\le A+2} C_{n+j}$
in place of $b_n$.
\end{corollary}

\begin{proof}
Write $\delta(\omega)=m_\omega/2$ on $E$ and zero
elsewhere. Use the smooth free coframe of
Section~\ref{s:returns} on the disk of $\omega$.
The order of $D_i$ at the $i$th ordinary vertex
in the normal variable $g=u-u(\omega)$ is
$d_i=\delta(G^i\omega)$. Indeed one can choose
a point avoiding the zero curves of all $b_i$
and take formal series there with coefficients
in the fraction field of the two tangential series.
In particular these orders are finite and bounded.

Restart indices at a regular vertex ($d_0=0$) whose
descending path joins this one. The intervening orders
are finite by the simple path argument in the proof
of Theorem~\ref{t:ordinary-zeros}. With
$(P_i,Q_i)$ the pairs on that path and $n_i=d_{i+1}-d_i$,
the quantity
\begin{equation}\label{e:order-monotone}
     Q_i^2 x_i+P_i^2 y_i+P_i Q_i n_i
\end{equation}
is nondecreasing. Indeed \eqref{e:normal-orders}
gives $n_{i+1}\ge n_i+2y_i$, and sorting interchanges
the first two summands. It tends to zero since the
exterior orders are bounded by $\det(X_1,X_2,X_3)=D_i^2$.
Hence if $m=d_1>0$ and $w=P_0/Q_0$,
\[
                   y_0=-1,\qquad m\le w+1/w ,
\]
since $x_0,y_0\ge-1$. In particular $X_3$ is transverse
to the disk.

Follow the alternating axes of \eqref{e:hankel}
from this regular vertex. The twist has order $m$
so the vertex after $m+1$ alternating steps is regular
by \eqref{e:hankel-step}. These steps descend through
step $\lfloor w\rfloor+1$. The second determinant
has order $2m-2$. Indeed $f_1$ has order $m$ and in
$f_1 f_3-f_2^2$ the coefficient of $g^{2m-2}$ is
a unit times
\[
 \frac{m(m-1)}{(\rho-2)(\rho-3)}
                  -\frac{m^2}{(\rho-2)^2}\ne0,
                   \qquad \rho=1+2w .
\]
This follows from the moment recursion since
$\partial_r g$ is a unit.

Start now with $1<w<2$. Either $m=1$, giving a
single zero, or $m=2$. In the latter case the
first two orders are both two. The third alternating
step ascends to a regular vertex of pair
$(Q_0,(2-w)Q_0)$ whose first descent returns to
the second vertex. Thus the same test restarts with
ratio $1/(2-w)$ and $m=2$. Write $w=1+1/v$.
Successive restarting ratios are $1+1/(v-j)$
until $j=\lfloor v\rfloor$. At that stage the ratio
exceeds two and all three alternating steps descend.
Counting the shared vertices gives precisely
$\lfloor v\rfloor+2$ successive orders two followed
by zero.

For any angle other than the golden ratio, prepend
the letter $a$ until first outside $E$. This is
possible by finiteness, and gives the preceding
start with $v\in E_A$. It works also at the golden
ratio unless both copies belong to $E$. In that case
prepending $b$ must give a regular disk in each
copy, since otherwise the same argument there
would bound the infinite block. Now $w=1+(1+\sqrt5)/2$
gives $m\le3$. The infinite block requires $m=3$
in both copies, whereas the second order is four.
This excludes the last case.

Finally $\max_{0\le j\le A+2} P(G^j\omega)$ has
positive minimum by compactness. Apply
\eqref{e:angular-factor} and \eqref{e:divided-tail}.
\end{proof}

In fact if any quartic zero occurs, the maximum length
$A+2$ is attained. Write $r(\omega)$ for the remaining
length, including the current zero, and let the inverse
branches $a,b$ also change copies. At a quartic zero of
angle $v$ we have
\[
 r\in\{1,2,\lfloor v\rfloor+2\},\qquad
 a\omega\notin E\ \Longleftrightarrow\ r\ge3,\qquad
 b\omega\notin E\ \Longleftrightarrow\ r=2
\]
where the last test is made only if $b\omega$ is
admissible. Indeed if prepending $a$ takes more than
one step to leave $E$, the resulting block starts at
an angle below two, so has length three. A regular
$b$ predecessor gives length two by three descending
alternations. A quartic $b$ predecessor has remaining
length $r+1$, which cannot be three by its angle.
Thus prepend $a$ until length three is reached if
necessary, then $b$ until the first digit is $A$.

\subsection{Reading the two signs on the ordinary path}

\begin{proposition}\label{p:ordinary-signs}
Under Theorem~\ref{t:ordinary-zeros} or
Theorem~\ref{t:width-zeros}, at every position one
sequence $\sigma_j\in\{+,-\}$ satisfies, for all
dominant spectra $F$ at the position and with uniform
errors on compact inner pieces,
\begin{equation}\label{e:ordinary-signs}
\begin{aligned}
 N_\pm(F)&=\#\{0\le j<B(F):\sigma_j=\pm\}+O(1),\\
 \min(N_+(F),N_-(F))&\ge
 \frac{2}{A+2}\#\{0\le j<B(F):G^j\omega\in E\}-C .
\end{aligned}
\end{equation}
Here $\widehat D_j$ denotes the signed determinant
computed at the ordinary vertex $A_j$ from the exact
coframe in Section~\ref{s:returns}. Off the zeros of the
quotients $b_j$, take $\sigma_j$ to be the sign of
$\widehat D_j\widehat D_{j+1}$ using the first nonzero
Taylor terms on one side of the disk. At other positions
take any limiting sequence from this dense set.
\end{proposition}

\begin{proof}
At sufficiently deep dyadic marks the exact coframe gives
the actual signature between successive ones. Indeed on
the bounded relative path the endpoint determinants
have lower bounds $e^{-Cd}$ in common units and the
comparison to the exact starting jet has arbitrary
fixed exponential precision by \eqref{e:real-step}
and \eqref{e:increasing-order}. Thus both endpoints
stay invertible during the replacement. Add signatures
from the first such mark to the last. The resulting
path differs after cancellation from the ordinary path
to index $B(F)$ by bounded initial and final pieces,
by \eqref{e:remainders}. This comparison is valid also
through singular vertices. First move slightly in the
positive normal coordinate, preserving the invertible
endpoints, then perturb the finite jet to make every
intermediate vertex regular. The ordinary signs have
already stabilized by their finite orders. Now cancel
backtracks and use Lemma~\ref{l:path}. The same proof
works for a limit of sign sequences by moving first
within the disk. For an arbitrary dominant $F$ use
the preceding dyadic mark, since both counts change
by bounded amounts by \eqref{e:mark-size} and
Theorem~\ref{t:oriented}. The first sufficient depth is
uniform on each compact piece. This proves the first
formula.

For a complete block of $r$ missing weights between two
regular ones the intervening $r+1$ signs have the form
\[
 \begin{array}{c|l}
 \text{quadratic} &(s,-s)\\
 \text{quartic},\ r=2 &(s,-s,s)\\
 \text{quartic},\ r=l+2,\ l\ge1
                   &(\underbrace{s,\ldots,s}_{l},-s,s,-s).
 \end{array}
\]
In fact the second determinant calculation above gives
opposite signs for the quadratic zero. For order two
of the signed determinant the first sign is $s$ and
the second is $s\,\operatorname{sgn}(3-2w)$. The
third alternating Hankel determinant has sign $-s$
by its antidiagonal. If $w>2$ this proves the second
row. If $w<2$ the third step ascends, so the first
sign on restarting from the regular vertex equals
the second sign just computed, by the factor
$\epsilon_i$ in \eqref{e:helicity}. With $w=1+1/v$
it agrees with $s$ until $1<v<2$, when it reverses.
This proves the last row by the successive restarts.
The signs are read where all leading coefficients are
nonzero. In particular the transverse derivatives used
in restarting are nonzero there by the computed leading
term of the second determinant.

Each row contributes at least $2r/(A+2)$ of either
sign. Different complete blocks use disjoint edges,
and the two incomplete end blocks have bounded length.
This proves the second formula.
\end{proof}

\subsection{Peak spacing and the three principal lengths}

At the lower growth rate in \eqref{e:depth-growth}
there is a precise prediction for the metric between
successive curvature peaks. The two parameters of the
prediction are the continued fraction to come and
the part already traversed. Use
\[
 u_i=P_i/Q_i,\qquad \xi_i=l_i/k_i,\qquad
 \omega_i=\frac{u_i(1+\xi_i)}{(u_i-1)\xi_i}
\]
on the ordinary path from the entry. As in
\eqref{e:block-average}, start $(l,k)$ at $(1,1)$
and update by $(l+k,k)$ with the same sorting as
$(P-Q,Q)$. Put $E_i=l_i^2+k_i^2-l_i k_i$ and
$C_z=(Q_i l_i+P_i k_i)^2$.

Consider an infinite ordinary tail. Use the exact
signed fields of Section~\ref{s:returns} and put
\[
        m_i=-\log|\widehat D_i|,\qquad
        n_i=m_{i+1}-m_i=2p_i T_i .
\]
Thus $T_i$ is the time of equal adjacent volume terms.
It gives the peak time \eqref{e:peak-time} with
exponentially small error in the incoming units.
Let $\sigma_1\ge\sigma_2\ge\sigma_3$ be the principal
lengths, the square roots of the eigenvalues of $g$
relative to any fixed smooth background, and
$\mathcal L=(-\log\sigma_j)_{j=1}^3$. Define
\begin{equation}\label{e:peak-curve}
 \mathcal P_i(r)=\operatorname{sort}_{\uparrow}
 \left(1-r,\ \xi_i^{-1}-1+(1+u_i^{-1})r,\
                    \xi_i-1+(1+u_i)r\right).
\end{equation}

\begin{theorem}\label{t:peak-shape}
For smooth data satisfying \eqref{e:summed-orders},
outside a set of dimension at most two, every
position with infinitely many exits has an ordinary
tail and a number $R\in(0,\infty]$ such that
\begin{equation}\label{e:peak-rates}
           \lim_i\frac{m_i}{E_i}
           =\lim_i\frac{p_i T_i}{l_i k_i}=R .
\end{equation}
Outside a set of angles of dimension zero the
exceptions on each disk have dimension at most
one. There, outside a set of offsets of dimension
zero, the exceptions on each parallel line have
dimension zero. The complements are hyperplane
absolute winning on the retained disks and lines.
For finite Gevrey order all these dimension bounds
$j$ sharpen to zero $g_{j,N}$ measure for some $N$
in the notation following
Proposition~\ref{p:gevrey-angle}.

Finiteness of $R$ is equivalent to each of
\begin{equation}\label{e:peak-tests}
 \begin{gathered}
 \liminf_{t\to\infty}\frac{-\log N(t)}{\sqrt t}<\infty ,
 \qquad
 \sum_i\left|\log\frac{T_{i+1}}{\omega_i T_i}\right|<\infty ,
 \\[2pt]
 \sum_i p_i\log^+\sigma_1(T_i)<\infty ,
 \qquad \sum_{m\ge0} V_m<\infty ,
 \end{gathered}
\end{equation}
where the last test uses only the metric and
initial pair by \eqref{e:metric-oscillation}.
In this case
\begin{equation}\label{e:peak-rigid}
 \sum_i\sup_{T_{i-1}\le t\le T_i}
 \left|\frac{\mathcal L(t)}{p_i T_i}
                         -\mathcal P_i(t/T_i)\right|<\infty ,
 \qquad
 \lim_{t\to\infty}\frac{\sum_{j<k}\mathcal L_j(t)
                             \mathcal L_k(t)}{t}= C_z R .
\end{equation}
All sums start sufficiently far along the tail.
\end{theorem}

\begin{proof}
First, on any such tail at late indices,
\begin{equation}\label{e:peak-depth}
 m_i\asymp d_i,\qquad n_i\asymp d_{i+1},\qquad
 -\log N(t)=m_i+h_i t+O(1)\quad(T_{i-1}\le t\le T_i).
\end{equation}
Indeed the two coefficients in \eqref{e:free-ratio}
agree with the exact squares to arbitrary exponential
precision in the depth there, by \eqref{e:real-step}
and \eqref{e:increasing-order} as in
Section~\ref{s:returns}. Both have exponential lower
bounds. This proves the stated accuracy of $T_i$,
giving $n_i\asymp d_{i+1}$ by \eqref{e:mark-size}.
At the first mark of this wait \eqref{e:dominance}
and \eqref{e:canonical-sums} give $m_i\le C d_i$.
For the lower bound use $m_{i-1}\ge-C$ and add
$n_{i-1}$. Here arrival has count exactly $i$ on the
tail. At $T_i$ the formula for $N$ follows by
integrating from the slice of \eqref{e:free-ratio}.
The incoming half of the pulse has bounded integrated
trace error from $-h_i$, and at the slice itself
use dominance as in \eqref{e:intermediate}.
Equality of adjacent terms gives the formula also
at $T_{i-1}$. Between them divide the canonical sum
for $Z$ by the $i$th term. The ratio is convex,
bounded at both ends and at least one.

By \eqref{e:depth-growth} with $\tau=0$, either
$p_i m_i\to\infty$ or $p_i m_i\asymp1$. In the
former case both limits in \eqref{e:peak-rates}
are infinite, since $E_i\asymp l_i k_i\asymp1/p_i$.
Moreover $m_i+h_i t\ge2\sqrt{h_i m_i t}$.
In the latter case the first test in \eqref{e:peak-tests}
holds already at the peaks. The second implies
$p_i m_i\asymp1$ by telescoping since
\[
       \omega_i=\frac{l_{i+1}k_{i+1}/p_{i+1}}{l_i k_i/p_i}.
\]

\smallskip
\noindent\textit{The expanding length.}
For the third test suppress hats and write
$w_i^*=-\log|S_{i,1}|$, $y_i=-\log|X_{i,3}|$.
The positive quantity
\[
 \mathcal C_i=(2p_i+Q_i^2)w_i^*
                +(P_i^2-Q_i^2)y_i-2p_i m_i
                      \ \ge\ c p_i m_i
\]
uses the length loss of Proposition~\ref{p:loss}.
Indeed the proof of \eqref{e:terminal-loss} at the
first mark gives this bound directly with the exact
fields by \eqref{e:canonical-sums} and
\eqref{e:peak-depth}. Across the step,
\[
 S_{i,1}\times S_{i+1,1}=\pm D_{i+1}^2 X_{i,3}.
\]
At a swap $X_{i,3}\times X_{i+1,3}=\pm S_{i+1,1}$,
and otherwise $y_{i+1}=y_i$. These follow by taking
products of the two preserved exterior rows. Insert
$y_{i+1}\le w_{i+1}^*-y_i$ at a swap, then
$w_{i+1}^*\le2m_{i+1}+y_i-w_i^*$ in both cases. Thus
\[
 \mathcal C_{i+1}-\mathcal C_i
 \le4p_i(m_i+p_i T_i-w_i^*)
 \le4p_i\log^+\sigma_1(T_i)+O(p_i),
\]
by the term for $S_{i,1}$ in the positive sum for $Y$.
So the third test too implies bounded $p_i m_i$.

\smallskip
\noindent\textit{Relative derivatives.}
Suppose henceforth $p_i m_i\asymp1$. We claim that
outside the stated exceptions, for every late $i$,
\begin{equation}\label{e:peak-log-jet}
 |\partial F_i|\le e^{K_i}|F_i|,\qquad
 F_i=D_i,X_{i,1},X_{i,2},X_{i,3},\qquad
                     \sum_i p_i K_i<\infty .
\end{equation}
All four norms are at least $\exp(-C m_i)$ since
the exterior rows are bounded and their determinant
is $D_i^2$. Group $2^l\le E_i<2^{l+1}$, so there
are boundedly many indices per group on a given
path and they are $O(l+1)$. For each component
$f$ of the squares exclude
\begin{equation}\label{e:peak-exclude}
         |\nabla f|> e^{s_l}(|f|+e^{-L_l}),
                       \qquad L_l=B2^l .
\end{equation}
Use every fixed positive integer $B$. Taking it
sufficiently large on each tail, and differentiating
the tensor squares, we get
\eqref{e:peak-log-jet} with $K_i=2s_l$ provided
$\sum_l 2^{-l}s_l<\infty$.

We choose $s=s_l$ growing by factors at least
$4/3$ and give polynomial approximations on boxes
with $C^1$ error at most $e^{-3L_l}$. The number
of boxes, fields and degrees will cost $e^{o(s)}$
altogether, and only $s^{O(1)}$ in the finite
Gevrey case. In that case use $s_l=2^{l/2}$,
Taylor degree $L_l$ and side $L_l^{-C}$ for a
sufficiently large fixed $C$, by
\eqref{e:gevrey-accessible} and Section~\ref{s:radius}.

In general take $a$ and $C$ from
\eqref{e:common-orders}. Let $j_l$ be the largest
integer with $C a(j_l+1)\le l(\log2)/2$ for large
$l$, so $j_l=O(l^2)$. Then $\sum 1/j_l<\infty$,
since the number of $l$ with $2^n\le j_l<2^{n+1}$
is at most $O(a(2^{n+1}+1))$. We may reduce the
$j_l$ so that $j_{l+1}/j_l\le3/2$ while retaining
summability. Indeed replace $j_l$ by the integer
part of $\min_{k\le l}(4/3)^{l-k}j_k$ starting
at a fixed large index and sum the reciprocal
geometric bounds. Take an increasing sequence
$b_l\to\infty$ so slowly that $\sum b_l/j_l<\infty$,
and put
\[
             s_l=b_l 2^l/j_l .
\]
Taylor degree $j_l$ on boxes of side
$\exp(-8L_l/j_l)$ now suffices by
\eqref{e:common-orders}. This gives the claimed
costs, including the $e^{O(l)}$ possible words.

Apply \eqref{e:section} with scale $s$, exponents
$(4a_0,2a_0),(2a_0,a_0)$ in turn, $4a_0<1/2$,
using first derivatives and threshold $e^{-2L_l}$.
The integral term there costs $O((L_l+s)r)$,
still bounded by $Cr/R$ in the notation of that
proof. The count of intervals of length
$O(e^{-a_0s})$ has the stated polynomial costs
by the elimination in Section~\ref{s:returns}.
On the retained sections a failure of
\eqref{e:peak-exclude} therefore forces a tangential
failure with $e^{s/2}$ in place of $e^s$.

In dimension $k=3,2,1$ these failures lie in
the polynomial tests with threshold $e^{s/2}/2$.
Their volume is $e^{-s/2+o(s)}$. Indeed integrate
each logarithmic derivative with floor $e^{-L_l}$
on coordinate lines, paying $O(L_l+1)$ per
monotonicity interval. Thickening by
$\rho=e^{-s/6}$ adds volume at most
$\rho\,e^{o(s)}$ by counting interval endpoints
on lines one coordinate at a time, with the same
polynomial elimination as in
\eqref{e:sample-thickening}. Thus the number of
covering balls is at most $\rho^{1-k} e^{o(s)}$,
with $\rho^{1-k}s^{O(1)}$ in the Gevrey case.
Summing also the exceptional angle and offset
intervals proves the dimension and gauge assertions.

On a retained disk each polynomial test lies
within $e^{-s/4+o(s)}$ of its boundary by the area
bound. The arc strategy following
\eqref{e:sample-thickening} therefore avoids all
late failures, using ball radii from $e^{-s/6}$
down to $e^{-s/5}$. There are $e^{o(s)}$ arcs
and hence $o(s)$ turns suffice before the next
range. On a line use the endpoints. Include
all $B$ by countable intersection. Finally include
the earlier exceptions for the ordinary tail from
Section~\ref{s:deep} and the Gevrey refinement
in Section~\ref{s:radius}. For lines apply the
same limiting argument as for disks in
Section~\ref{s:deep} to the offsets in
Theorem~\ref{t:select}.

\smallskip
\noindent\textit{A common limit.}
Put $(x_i,y_i,z_i)=-\log(|X_{i,2}|,|X_{i,3}|,|X_{i,1}|)$
componentwise, $t_i=x_i+y_i-z_i$. Before sorting the
new triple is $(w_i,y_i,x_i)$. Define
\[
       a_i=n_i-t_i,\qquad b_i=w_i-x_i-y_i-n_i .
\]
Equation \eqref{e:bracket-depth} at both ends and
\eqref{e:peak-log-jet} give
$a_i,b_i\ge-C(K_i+K_{i+1}+i+1)$. Indeed velocity
derivatives and reciprocal gaps cost $e^{O(i+1)}$
and the free momentum is fixed. Now
$U_i=(x_i,y_i,t_i)^t$ satisfies
\eqref{e:block-transfer} with $e_i=a_i+b_i$. Thus
\[
 I_i=(Q_i^2,P_i^2,p_i)U_i,\qquad
                 I_{i+1}-I_i=p_i(a_i+b_i).
\]
Since $|U_i|\le C m_i$, $I_i$ stays bounded.
Its negative increments are summable, so
$\sum p_i(|a_i|+|b_i|)<\infty$.

Divide $(x_i,y_i,t_i,m_i)$ componentwise by
$(l_i^2,k_i^2,2l_i k_i,E_i)$ and put $R_i=I_i/C_z$.
The distance of this normalized vector from
$R_i\mathbf1$ is summable. Indeed the stochastic
contraction in \eqref{e:block-average} now has
summable absolute errors. The first three components
contract in range and the last averages its old
value with the third, with weight on the old value
bounded away from one. Since $R_i$ is a convex
average of the first three, geometric summation
proves the assertion. Hence also
\[
       \sum_i\left|\frac{p_i T_i}{l_i k_i}-R_i\right|<\infty
\]
by $2p_i T_i=t_i+a_i$. We obtain \eqref{e:peak-rates}
with $R=\lim R_i>0$ by \eqref{e:peak-depth}, and
the spacing test by summable variation of $R_i$.

\smallskip
\noindent\textit{Lengths throughout the interval.}
On $[T_{i-1},T_i]$,
\[
       \cof g(t)\asymp
       \sum_j X_{i,j}^{\otimes2} e^{-2(h_i+\nu_{i,j})t}.
\]
Indeed one inequality follows from the positive
sum and determinants are comparable by
$\det(X_{i,j})=D_i^2$ and \eqref{e:peak-depth}.
The matrix of exterior columns divided by their
norms has inverse of norm at most
$C\exp(2m_i-x_i-y_i-z_i)$ by minors. In the exact
proportions $R_i$ above, $(z_i,x_i,y_i)$ equals
$R_i((l_i-k_i)^2,l_i^2,k_i^2)$, whose sum is
$2R_i E_i$.
Thus the logarithmic cost of this inverse divided
by $p_i T_i$ is summable. Since
$\cof g=N^2 g^{-1}$ in volume one labels,
the three logarithmic lengths agree, up to this
cost and $O(1)$ before division, with the increasing
rearrangement of
\[
           m_i+\log|X_{i,j}|-\nu_{i,j}t .
\]
Substitution of the proportions gives precisely
\eqref{e:peak-curve} after division, proving the
summable estimate. At $r=1$ the least component
is zero, giving the third test in \eqref{e:peak-tests}
since $p_i^2 T_i$ is bounded. Finally the sum of
pair products in \eqref{e:peak-curve} is
$r C_z/(p_i l_i k_i)$. The consecutive peak time
ratios are bounded, so the last limit in
\eqref{e:peak-rigid} follows uniformly between peaks.

For the last test put $\lambda_i=p_i T_i/(l_i k_i)$.
These scales lie in a positive compact interval with
summable variation. On $[T_{i-1},T_i]$ the prediction
$\mathcal T(\lambda_i,t)$ agrees with the triple
$p_i T_i\mathcal P_i(t/T_i)$ up to
$O(\sqrt t\,|\lambda_i-\lambda_{i-1}|)$. Indeed
only the left end of the minimizing interval
changes, in the ratio $\lambda_i/\lambda_{i-1}$,
and the two triples agree at their meeting time.
By \eqref{e:peak-rigid} the suprema of
$|\mathcal L-\mathcal T(\lambda_i,t)|/\sqrt t$
and hence of $|\mathcal J-C_z\lambda_i|$ are
summable. Replacing $\lambda_i$ by $\mathcal J_+/C_z$
preserves summability since the slopes of
$\mathcal T/\sqrt t$ are bounded on this scale
range. Each interval meets boundedly many dyadic
intervals, giving $\sum V_m<\infty$. Conversely
that sum bounds $\mathcal J$, then
$|\mathcal T_t|/\sqrt t$ and $|\mathcal L|/\sqrt t$,
implying the first test.
\end{proof}

For finite $R$ all limit points of the normalized
logarithm $-\log N(t)/\sqrt{C_z R t}$ belong to
\begin{equation}\label{e:lapse-interval}
       \left[\sqrt3,\ \sqrt{Q_*}+1/\sqrt{Q_*}\right],
                   \qquad Q_*=A+\lfloor A^2/4\rfloor .
\end{equation}
They fill this interval whenever every finite digit
word recurs, as holds almost everywhere for the
regular angle measure by bounded distortion.

Indeed the lower bound follows by summing the three
logarithmic lengths in \eqref{e:peak-rigid} and using
$(\sum v_j)^2\ge3\sum_{j<k}v_j v_k$. By
\eqref{e:peak-depth} the maximum up to $o(1)$ on
each interval occurs at an end, by convexity in
$\log t$. At $T_i$ the ratio is
\[
                \sqrt{u_i\xi_i}+1/\sqrt{u_i\xi_i}+o(1).
\]
At step $k$ of digit $d$, counting from zero,
$u_i=d-k+x$ and $\xi_i=k+y$. Here $x$ is the
continued fraction in $(0,1)$ of future digits
and $y$ that of reversed past digits with initial
tail one, by the update $y\mapsto1/(d+y)$ across
an era. In the limit both range between $\alpha$
and $\beta$, with $\alpha=1/(A+\beta)$ and
$\beta=1/(1+\alpha)$. Thus the limiting products
lie between $\alpha(1+\alpha)=1/A$ and
$\beta(A+\beta)+\lfloor A^2/4\rfloor=Q_*$.
Recurrence realizes the maximum by taking $d=A$,
$k=\lfloor A/2\rfloor$ and both tails tending to
$\beta$. It also gives era entries tending to
$(u_i,\xi_i)=(1+\sqrt3,\sqrt3-1)$ from alternating
digits two and one. Then $T_{i-1}/T_i\to(2-\sqrt3)^2$
and the three components in \eqref{e:peak-curve}
coincide in the limit at $r=2-\sqrt3$. This gives
the lower endpoint, and continuity gives every
intermediate value.

\subsection{The metric sampled in logarithmic time}

For the regular angle measure the metric has a
universal distribution between peaks. Although
the two continued fractions are supported on
Cantor sets, the three lengths after normalization
have a square integrable density on a surface.

Write $X_A=\{1/u:u\in E_A\}$ and use the shift
on two sided strings $\mathbf a$ of digits from
$1$ to $A$. Denote by $\mu$ the invariant probability
whose future marginal is equivalent to the regular
angle measure in these digits. Put
\[
 d=a_0,\qquad x=[0;a_1,a_2,\ldots],\qquad
                      y=[0;a_{-1},a_{-2},\ldots].
\]
For $0\le k<d$ take $u=d-k+x$, $\xi=k+y$, and
write $\mathcal P_{u,\xi}$ for the function in
\eqref{e:peak-curve} at these parameters. Use
\begin{equation}\label{e:peak-measure}
 \begin{aligned}
 \ell(u,\xi)&=
 \begin{cases}
   \log((u+1)/(1-\xi)), &k=0,\\
   \log((u+1)\xi/(u(\xi-1))),&k>0,
 \end{cases}\\
 \Psi(u,\xi,s)&=\frac{\sqrt{u\xi}}{u+\xi}
                      e^{-s/2}\mathcal P_{u,\xi}(e^s),\\
 F_f(\mathbf a)&=\sum_{k=0}^{d-1}\int_{-\ell(u,\xi)}^0
                                    f(\Psi(u,\xi,s))\,\dd s .
 \end{aligned}
\end{equation}

\begin{theorem}\label{t:peak-measure}
For almost every prescribed angle in the regular
measure the following holds at every position
satisfying the finite scale conclusions of
Theorem~\ref{t:peak-shape}. Put
\[
       \mathcal U(t)=\mathcal L(t)/
          \sqrt{\textstyle\sum_{i<j}\mathcal L_i(t)\mathcal L_j(t)} .
\]
For $t_0$ sufficiently large and every continuous
$f$ on the normalized surface,
\begin{equation}\label{e:peak-ergodic}
     \lim_{T\to\infty}\frac{1}{\log T}
                 \int_{t_0}^T f(\mathcal U(t))\,\frac{\dd t}t
       =\int f\,\dd\pi_A^{\rm len}
       =\frac{\int F_f\,\dd\mu}{\int F_1\,\dd\mu}.
\end{equation}
The density of $\pi_A^{\rm len}$ for surface area
on the sorted part of $\sum_{i<j}v_i v_j=1$
belongs to $H^\sigma$ for $0\le\sigma<d_A-1/2$,
hence to $L^p$ for $1\le p<4/(3-2d_A)$.
One may replace $\mathcal U(t)$ in the limit by
$\mathcal L(t)/\sqrt{C_z R t}$ for continuous
tests on the ambient space. The number of ordinary
peaks up to $T$ divided by $\log T$ tends to
\[
          \frac{\int d\,\dd\mu}{4\int\log(d+x)\,\dd\mu}.
\]
\end{theorem}

\begin{proof}
The inverse branches on $X_A$ are
$\phi_j(x)=1/(j+x)$. A word $w$ has cylinder
length comparable to $q_w^{-2}$, where $q_w$
is the continuant of its digits, and cylinder
mass comparable to $q_w^{-2d_A}$. This follows
from the fractional linear derivative, the fixed
first generation gaps and regularity. Since
$q_{vw}\asymp q_v q_w$, shifting the regular
measure any number of places gives a measure
comparable to the original one. A limit of Ces\`aro
averages is therefore invariant and equivalent.
It is ergodic, since every continuation has
conditional measure bounded below by a fixed
multiple of its original measure on every
cylinder. Apply this to an invariant set and
use differentiation by cylinders. This also gives
uniqueness. The stationary two sided extension
is obtained by assigning every translated block
the same probability. Conditional on $d$, the
joint law of $(x,y)$ is comparable to the product
of the regular measures on $X_A$, since reversal
preserves continuants.

On an interval ending at $T_i$ put $s=\log(t/T_i)$.
Its length in this variable is $\ell(u_i,\xi_i)$
up to summable errors by \eqref{e:peak-tests},
since $\ell(u_i,\xi_i)=\log\omega_{i-1}$.
By \eqref{e:peak-rigid} the suprema of
$|\mathcal U(t)-\Psi(u_i,\xi_i,s)|$ on these intervals
are summable. Here the pair products of
$\mathcal P_i(e^s)$ sum to
$e^s(u_i+\xi_i)^2/(u_i\xi_i)$.
Changing the initial past to any infinite
continuation changes $\xi_i$ by a summable
amount by the continuant bound. Thus for
Lipschitz $f$ the integral through complete
eras differs from the sum of $F_f$ over the
corresponding shifts by $O_f(1)$. The same
bound includes the two incomplete end eras.
The ergodic theorem gives \eqref{e:peak-ergodic},
using a countable dense list on the common
compact range at late times.

For the mean duration one may sum the outgoing
$\log\omega_i$ instead of the incoming values.
The sum over an era telescopes to
$\log((d+x)(d+y)/(xy))$. The expectations of
$\log(d+x)$ and $\log(d+y)$ agree since the
products over any string are comparable to its
continuant in either direction. By stationarity
these expectations equal those of $-\log x$ and
$-\log y$ respectively. This gives the stated
peak count. The change to a fixed normalization
follows from \eqref{e:peak-rigid}.

To see the regularity of the law, first note
that $d_A\ge d_2>1/2$. Indeed for
$g(x)=1/(3/2+x)$ one has
\[
        \sum_{j=1}^2 |\phi_j'(x)|^{1/2}
                           g(\phi_j(x))>g(x)\qquad(x\in X_2)
\]
by substitution. Iteration gives exponential
growth of the sums of $q_w^{-1}$ over words
of a given length, impossible for $d_2\le1/2$
by the cylinder mass estimate.

Before sorting, project to the plane of coordinate
sum one by radial projection. The curves become
straight segments joining interior points of
chords with endpoints the projections of
\[
           (1,\xi^{-1}-1,\xi-1),\qquad
                          (-1,1+1/u,1+u).
\]
Indeed these two vectors are null for the pair
product sum, and their positive combination
uses coefficients $1,e^s$. Thus the endpoints
are on a circle, in two separated compact arcs,
and the segment speeds have fixed positive
upper and lower bounds. The line depends locally
bi-Lipschitzly on $(u,\xi)$, since the circle
intersections are simple and recover the two
parameters with bounded derivatives. The measure
on lines in each term of \eqref{e:peak-measure}
therefore has ball masses $O(r^{2d_A})$.

Use finitely many small parameter pieces and planar
coordinates $X,Y$ in each, so the lines
$L=(a,b)$ have equation $Y=aX+b$ with bounded
slope. Their measure $\lambda$ on a piece satisfies
\[
 \lambda(B_r)\le Cr^{2d_A},\qquad
 \lambda(B_r\cap\{|aX_0+b-Y_0|\le\tau\})\le C r^{d_A}\tau^{d_A}
                                       \qquad (0<\tau\le r)
\]
for bounded $X_0$. Indeed some derivative of
$aX_0+b$ in $x,y$ is bounded away from zero,
so the second estimate follows by conditioning
in the product measure. The projected measure
on each segment is $f_L(X)\,\dd X$ with uniformly
bounded Lipschitz density on an interval $I_L$,
extended by zero.

Averaging the projected measure over disks of
radius $\delta$, each segment contributes at most
$C/\delta$ on its $\delta$ neighbourhood. For two
lines at distance $D$ the overlap in the bounded
region has area $O(\delta^2/D)$. Indeed this is
immediate for $D=O(\delta)$, and for larger $D$
intersection requires an angle at least $cD$.
Thus the projected density $h$ exists in $L^2$ by
weak compactness, with
\[
           \|h\|_2^2\le C\iint D^{-1}\,\dd\lambda\,\dd\lambda'
                                                 <\infty .
\]

We claim $\|h(\cdot+(0,\tau))-h\|_2^2\le
C\tau^{2d_A-1}$. In the difference of the
correlation integrals at zero and at $\tau$,
pairs with $D\lesssim\tau$ cost at most this much.
Indeed split into squares of side $\tau$ in line
space and take all pairs of squares within
$C_0\tau$, for large fixed $C_0$. Use Cauchy--Schwarz
and the preceding estimate on each square, summing
the integral of $D^{-1}$ for $D\lesssim\tau$.
For remaining pairs a contribution requires
$|a-a'|\ge cD$. The correlation at shift $t=0,\tau$
has integrand
\[
     \frac{f_L(X_t) f_{L'}(X_t)}{|a-a'|},
             \qquad X_t=\frac{b'-b-t}{a-a'} .
\]
This follows by smoothing in $Y$ and changing
variables in $X$. Endpoint coincidences have
product measure zero by the strip estimate.
The integrands differ by $O(\tau/D^2)$ unless
the $X_t$ straddle an endpoint of $I_L$ or
$I_{L'}$. At such an endpoint the two lines
differ in height by at most $\tau$, so on
$D\asymp r$ the product measure of these pairs
is $O(r^{d_A}\tau^{d_A})$, by fixing the line
that supplies the endpoint. This gives a total
bound on the shell of
\[
          C(\tau r^{2d_A-2}+\tau^{d_A}r^{d_A-1}).
\]
Geometric summation proves the claim. A second
transverse direction gives the same estimate,
so integration against the fractional Sobolev
kernel gives $H^\sigma$ in the stated range.
Inverse radial projection is smooth on the
compact range. On the sorted region one adds
the densities from the finitely many permutations.
The $L^p$ conclusion follows by Sobolev embedding.
\end{proof}

\subsection{The two ends of the lapse distribution}

Let $\pi_A^{\rm tr}$ be the distribution of the sum of
the three coordinates of $\pi_A^{\rm len}$. It is the
limiting law in logarithmic time of
$-\log N(t)/\sqrt{C_zRt}$. Put
\[
 \zeta(u)=\frac{u+2}{2u+1},\qquad
 s_A=\dim_H\{u\in E_A:\zeta(u)\in X_A\},\qquad
                 L_*=\sqrt{Q_*}+1/\sqrt{Q_*}.
\]

\begin{corollary}\label{c:lapse-edges}
The support of $\pi_A^{\rm tr}$ is $[\sqrt3,L_*]$.
It has a density bounded by
$C(L-\sqrt3)^{(d_A-1)/2}$ in this interval.
As $\epsilon\downarrow0$,
\begin{equation}\label{e:lapse-edges}
 \begin{aligned}
   \pi_A^{\rm tr}([L_*-\epsilon,L_*])&\asymp
                                           \epsilon^{1+2d_A},\\
   \pi_A^{\rm tr}([\sqrt3,\sqrt3+\epsilon])
                  &=\epsilon^{(1+2d_A-s_A)/2+o(1)} .
 \end{aligned}
\end{equation}
We have $s_2=0$ and the second estimate for
$A=2$ is comparable to $\epsilon^{1/2+d_2}$.
For $A\ge3$, $0<s_A<d_A$, and $s_A\to1$ as
$A\to\infty$.
\end{corollary}

\begin{proof}
The support follows from \eqref{e:lapse-interval}
and the full support on digit strings in
\eqref{e:peak-measure}. As a function of $s$
the sum of the coordinates there equals
\begin{equation}\label{e:cosh-trace}
    \sqrt{3+g^2}\cosh((s-s_0)/2),\qquad
 g=\frac{2u\xi-u+\xi-2}{u+\xi},\qquad
 e^{s_0}=\frac{\xi^{-1}+\xi-1}{u+1+1/u}.
\end{equation}
Thus the contribution to the density at $L$ is
bounded by $4/\sqrt{L^2-3-g^2}$ where $|g|<\sqrt{L^2-3}$
and is zero beyond. Conditional on $d,x$, the
$g$ distribution has interval masses $O(r^{d_A})$
at length $r$ by the product comparison and
$\partial_\xi g\ge c$. Sum in dyadic layers of
distance to the two endpoints
$\pm\sqrt{L^2-3}$. This gives the density bound
since $d_A>1/2$.

At the upper end the maximum is at a peak,
with $u\xi=Q_*$ by the calculation following
\eqref{e:lapse-interval}. Its deficit is
$O(\epsilon)$ precisely up to constant factors
when $d=A$, $k(A-k)=\lfloor A^2/4\rfloor$ and
both tails are within $O(\epsilon)$ of $\beta$.
The derivatives in both tails at the maximum are
strictly positive. The phase length near this
maximum is $O(\epsilon)$, and comparable to
$\epsilon$ if the peak is within $\epsilon/2$
of it. Indeed on either incident interval the
one sided derivative there is bounded away from
zero by strict convexity and the uniform lower
length bound. Use stationarity for a peak read
at the preceding end of an era. This proves
the first estimate by the regular product measure.

For the lower end, $g=0$ requires $k=0$ and
$y=\zeta(u)$. The minimizing phase lies strictly
inside its interval, since there
\[
      e^{-\ell}=\frac{u-1}{(2u+1)(u+1)}
               <e^{s_0}=\frac{3u}{(2u+1)(u+2)}<1 .
\]
By compactness and \eqref{e:cosh-trace}, with
$r=\sqrt\epsilon$ the mass in question is bounded
above and below by constant multiples of $r$
times the product mass where
$|y-\zeta(d+x)|\le C r$, using a small fixed
constant in the lower estimate. If $A=2$ equality
$y=\zeta(d+x)$ is possible only for $d=2$ and
$x=y=\beta$, since $\zeta(2+\beta)=\beta$.
The deficit there is comparable to
$(\beta-x)+(\beta-y)$, proving the assertion
in that case.

\smallskip
\noindent\textit{Counting simultaneous approximations.}
We show that the indicated product mass is
$r^{2d_A-s_A+o(1)}$. The lower bound on mass
follows by taking separated points on the graph
above a set of dimension $s_A$ and using
regularity. Indeed for any $s'<s_A$ at least
$r^{-s'}$ such points at mutual distance $r$
are needed at all sufficiently small radii.

For the upper bound put $J=[\alpha,\beta]$ with
$\alpha,\beta$ of \eqref{e:lapse-interval},
$I_v=\phi_v(J)$ and let $M_d$ be the matrix of
$x\mapsto\zeta(d+x)$, of determinant $-3$.
For cylinders $I_v,I_w$ of comparable length
$h$ with $\operatorname{dist}(M_d I_v,I_w)\le C h$
there are just finitely many possibilities for
\[
                    R=\phi_w^{-1}M_d\phi_v ,
\]
using the integral matrices for the branches.
Indeed the two columns of $M_d\phi_v$ have
size $O(h^{-1/2})$ and are within $O(h^{1/2})$
of bounded multiples of the second column of
$\phi_w$. This follows from the continuant bound
and the two endpoint convergents, whose distance
to the cylinder is $O(h)$. Multiplication by
$\phi_w^{-1}$ thus has bounded output. For any
given $v$ there are boundedly many such $w$ if
they are taken on first reaching length $\le h$,
by disjointness and the bounded contraction ratios.

For each occurring $R$ let
$K_R=\{x'\in X_A:R(x')\in X_A\}$. It has dimension
at most $s_A$ by applying $\phi_v$ to it.
Fix $s'>s_A$. Each $K_R$ has a finite cylinder
cover with sum of $s'$ powers of lengths as
small as desired. Indeed any interval can be
replaced on $X_A$ by boundedly many cylinders
of comparable size. If $h=|I_v|$ and $r/h$ is
sufficiently small, every approximate match in
$I_v$ comes from one of these covers. In fact
writing $x=\phi_v(x')$, $y=\phi_w(y')$ gives
\[
                |(1,-y')R(x',1)^t|\le C r/h
\]
by the determinant identity. Use compactness
and the finite list. Choosing the covers small
enough, their images inside $I_v$ have total
$s'$ cost at most $h^{s'}/2$ by bounded distortion.
They have lengths at least a fixed positive
fraction of $h$. Iterate to length comparable to
$r$ starting with $J$. This leaves $O(r^{-s'})$
cylinders, each costing $O(r^{2d_A})$ in the
product measure. Letting $s'$ decrease to $s_A$
proves \eqref{e:lapse-edges}.

\smallskip
\noindent\textit{The dimension loss.}
For a fixed $d,v$ the matrices $R$ just used
have the same kernel modulo three, a line.
There is a common subcylinder in the $x'$ variable
which all of them miss for exact matches.
To see this use
\[
       x'=\phi_1^n(\phi_A(t)),\qquad
                    p/q=\phi_1^n(0),\qquad t\in X_A .
\]
Choose $n$ large with $(p,q)$ on that kernel
line modulo three. The branch $\phi_1$ cycles
the four projective residues. Now
$q^2|x'-p/q|<1/A$. The image $R(p/q)$ has
reduced denominator $q'$ at most one third of
the denominator before reduction. Since $p/q$
tends to an irrational limit, the fractional
linear difference formula gives
\[
      (q')^2 |R(x')-R(p/q)|\le (1+o(1))/(3A)
                                     <1/(A+2).
\]
This excludes $R(x')\in X_A$. Indeed for $z\in X_A$
one has $q^2|z-p/q|>1/(A+2)$ by the convergent
formula, with nonconvergents bounded below by
$1/2$. The exclusion is
uniform over the finite list. Thus every cylinder
loses a fixed relative mass of descendants after
a bounded number of digits. Iteration gives
$s_A<d_A$, since the surviving $d_A$ cost decays
geometrically while all lengths have exponential
lower bounds in the word length.

For positivity let $G(u)=1+3/(u-1)$ and
$g_j(u)=j+1/u$, using subscripts that are words
for compositions. Direct multiplication gives
\[
          G g_{21}=g_{21}G,\qquad
          G g_{231}=g_{321}G .
\]
All infinite concatenations of $21$ and $231$
therefore give $u,G(u)\in E_A$ for $A\ge3$,
and $\zeta(u)=G(u)/(1+G(u))\in X_A$.
This set has positive dimension by separation
and bounded contraction, for instance by giving
the two words equal probabilities at each choice.
Finally for any fixed digit bound $a$, the
numbers $\zeta(u)$ with $u\in E_a$ have uniformly
bounded digits. Apply the rational approximation
bound to the inverse fractional linear map on
the compact image, where nearby rationals of
denominator $q$ pull back to rationals of
denominator at most $C_a q$. Thus $s_A\ge d_a$
for all sufficiently large $A$, proving the limit.
\end{proof}

\subsection{Removing the digit bound from the distribution}

The preceding laws are obtained by taking the
time limit at each fixed $A$. Their limit as
$A$ increases is geometric. Give the sheet
$\sum_{i<j}v_i v_j=1$, $\sum v_i>0$, the hyperbolic
metric $-\sum_{i<j}\dd v_i\,\dd v_j$. Write $L=\sum v_i$.

\begin{theorem}\label{t:length-triangle}
Let $\Pi$ be normalized hyperbolic area on the
part $0\le v_1\le v_2\le v_3$ of the sheet.
As $A\to\infty$,
\begin{equation}\label{e:triangle-variation}
 \sup_B|\pi_A^{\rm len}(B)-\Pi(B)|
     =\frac{12}{\pi^2 A}\big(\log A-\log\log A+O(1)\big).
\end{equation}
The limiting density of $L$ on $L>\sqrt3$ is
\begin{equation}\label{e:trace-density}
 \frac{2}{\sqrt3}\left(1-\frac3\pi
    \arccos\min\left\{1,\frac{L}{2\sqrt{L^2-3}}\right\}\right).
\end{equation}
The peak count per unit logarithmic time in
Theorem~\ref{t:peak-measure} equals
$(3/\pi^2)(\log A-1)+o(1)$. Uniformly as $H,A\to\infty$,
with $w=t(1-t)$,
\begin{equation}\label{e:trace-cutoff}
 H\pi_A^{\rm tr}\{L>H\}
   =\frac3{\pi^2}\int_0^1\frac{(\sqrt w-H/A)_+}{w}\,\dd t+o(1).
\end{equation}
In particular
\[
 \int L\,\dd\pi_A^{\rm tr}\sim\frac3\pi\log A,\qquad
 \lim_{A\to\infty}A^{1-q}\int L^q\,\dd\pi_A^{\rm tr}
       =\frac{3}{\pi^2(q-1)}\int_0^1 w^{q/2-1}\,\dd t
                    \qquad(q>1).
\]
\end{theorem}

\begin{proof}
\textit{The measure on digits.}
Let $\eta_A$ be normalized Hausdorff measure on
$X_A$ in dimension $\delta=d_A$. Its change
under $\phi_j$ is multiplication by
$|\phi_j'|^\delta$, by subdivision. Thus the law of
$(d,x,y)$ used in \eqref{e:peak-measure} is
proportional to
\begin{equation}\label{e:era-density}
    (d+x+y)^{-2\delta}\,\dd\eta_A(x)\,\dd\eta_A(y)
                      \qquad(1\le d\le A)
\end{equation}
with counting measure on $d$. Indeed the change
$x=\phi_e(x')$, $y'=\phi_d(y)$ gives precisely the
same formula for $(e,x',y')$, and the future law
is equivalent to the regular one. The mass after
integrating over phase and summing the steps is
\[
 W_A=4\sum_{d\le A}\int\log(d+x)(d+x+y)^{-2\delta}
                                        \,\dd\eta_A(x)\,\dd\eta_A(y)
\]
by the mean duration calculation.

We record the uniform estimates behind this
limit. For $g(x)=1/(1+x)$, conformality gives
\[
  \int\frac{\dd\eta_A(x)}{A+1+x}
   =\sum_{j\le A}\int
       \big((j+x)^{-2\delta}-(j+x)^{-2}\big)
                          g(\phi_j(x))\,\dd\eta_A(x),
\]
since the sum at exponent two telescopes.
The second branch alone gives $1-\delta=O(1/A)$.
We will use
\begin{equation}\label{e:conformal-approx}
   \left|\int f\,\dd\eta_A-\int_0^1 f\,\dd x\right|
                                   \le C A^{-1}\operatorname{Lip}f .
\end{equation}
Multiply the two probabilities by $g$ and renormalize.
The resulting Lebesgue law with weight $g$ is stationary
for
\[
    U f(x)=\sum_{j\ge1}p_j(x)f(\phi_j x),\qquad
             p_j(x)=\frac{1+x}{(j+x)(j+1+x)} .
\]
The other law has invariance error at most
$C\|f\|_\infty/A$ by conformality and the same
telescoping estimate. The Lipschitz seminorm
contracts strictly under $U$. Indeed
$\sum p_j|\phi_j'|\le 2/3$, while varying the
probabilities costs at most
$\sum_{j\ge2}j^{-3}\operatorname{Lip}f$ per unit
distance. For the latter bound sum by parts using
$\sum_{i\ge j}p_i=(1+x)/(j+x)$. Iterate and subtract
constants at each step to sum the errors geometrically.
Removing the weight gives \eqref{e:conformal-approx}.

Consequently
\begin{equation}\label{e:unnormalized-area}
 W_A=W_\infty-\frac{4\log A}{A}+O(A^{-1}),\qquad
 W_\infty=4\int_1^\infty\frac{\log u}{u(u+1)}\,\dd u=\frac{\pi^2}3 .
\end{equation}
Indeed replacing the exponent by two and the two
measures by Lebesgue costs $O(1/A)$, and the
omitted digits give the displayed correction.
In the peak count numerator the replacements
cost $O(A^{-1}\log^2 A)$, leaving
\[
 \sum_{d\le A}d\log\frac{(d+1)^2}{d(d+2)}
      =(A+1)\log(A+1)-A\log(A+2)=\log A-1+o(1).
\]
Uniformly for large $A$, an interval of length
$r$ has $\eta_A$ mass $O(r^{2\delta-1})$.
Indeed this holds at zero by summing the branch
masses and at one by the first branch. Strip
off the longest common prefix of the interval's
points in $X_A$. This preserves the estimate by
distortion since $\delta\ge2\delta-1$. For the
remaining interval the full first generation
intervals $\phi_j([0,1])$ inside it have total
mass bounded by a constant times its integral
of $x^{2\delta-2}$. At each of the at most two
partial intervals use the endpoint estimate
after taking out that digit. Also $X_A$ is at
distance at least $c/A$ from both endpoints,
so their interval masses are $O(r)$.

\smallskip
\noindent\textit{Area on the sheet.}
For the full alphabet with Lebesgue tails and
exponent two the rectangles $(u,\xi)=(d-k+x,k+y)$
tile $u>1,\xi>0$ and the phase measure before
normalization becomes
\[
              \frac{\dd u\,\dd\xi\,\dd s}{(u+\xi)^2},
                         \qquad -\ell<s<0 .
\]
This is area times angle for the unit tangent bundle
of the positive triangle, with one representative
per permutation orbit. To see this, write $D,E$
for the two null vectors in the chord calculation
in their displayed order. Before sorting,
\[
 v=aD+bE,\qquad V=2\partial_s v=-aD+bE,\qquad
 (a,b)=\frac{\sqrt{u\xi}}{u+\xi}(e^{-s/2},e^{s/2}).
\]
Thus $V$ is a unit tangent vector. For almost every
unit tangent in the triangle, $v+V$ has one negative
entry. Place it first and order the two positive
entries increasingly. This gives $E$ up to scale
with $u>1$, and $v-V$ gives $D$ with $\xi>0$.
Their coefficients recover $s$, whose stated
interval is exactly positivity of $v$.

For the Jacobian take an orthogonal unit tangent
$n$ to $V$ at $v$. The $n$ components of
$\dd D,\dd E$ have respective absolute values
$|\dd\xi|/\xi,|\dd u|/u$, by nullity and direct
differentiation. In the $n$ components of
$\dd v,\dd V$ they enter with coefficients
$(a,-a)$ and $(b,b)$. The $V$ component of
$\partial_s v$ is $1/2$, giving the absolute
Jacobian $ab/(u\xi)=1/(u+\xi)^2$. These three
components give area times angle since the
$n$ component of $\dd V$ at fixed position is
angular displacement. Sorting therefore gives
$W_\infty\Pi$.

Consequently the full positive triangle has
area $6(\pi^2/3)/(2\pi)=\pi$. In polar coordinates
about the equal triple,
\[
 v_j=L/3+\tfrac23\sqrt{L^2-3}\cos(\theta-2\pi j/3),
                \qquad \dd{\rm area}=\dd L\,\dd\theta/\sqrt3 .
\]
The three forbidden angular intervals where
one coordinate is negative are disjoint.
Removing their lengths gives \eqref{e:trace-density}.

\smallskip
\noindent\textit{Which part of the area is lost.}
Use the full alphabet measure before sorting.
Let $\Xi_A$ be its restriction to the geodesics
with
\begin{equation}\label{e:removed-rays}
        u>A,\qquad \xi>A,\qquad \xi<1/A,\qquad
                                     |\xi-1|<1/A
\end{equation}
where any one condition suffices, projected onto
the triangle. With $\Xi_A^\uparrow$ its sorted image,
we claim in total variation
\begin{equation}\label{e:one-tail-replacement}
          W_A\pi_A^{\rm len}=W_\infty\Pi-\Xi_A^\uparrow
                                             +O(1/A).
\end{equation}

First replace $\eta_A$ by the probability $\eta_{A,n}$
with the same masses on cylinders of $n$ digits
and uniform density on each $\phi_w([0,1])$,
$n=\lceil C_0\log A\rceil$. For $C_0$ large this
changes the projected measure by $O(1/A)$ in
total variation. Here are details of this use of
the smoothing in Theorem~\ref{t:peak-measure}.
The mass on a word with continuant $q$ differs
from its interval length by at most
$C(1+\log q)/A$ times that length, by
\eqref{e:conformal-approx} applied to the branch
derivative normalized by its maximum, since
$\log q\le n\log(A+1)$. This gives bounded
density and
\[
     \|\eta_{A,n}-\dd x\|_{\rm TV}=O(n/A).
\]
Indeed under Lebesgue measure each successive
digit has conditional masses $O(j^{-2})$ by
distortion, so the integral of $\log q$ is $O(n)$.

Both projected laws before sorting have $L^1$
translation modulus $\le C A^C \tau^{1/4}$ at
distance $\tau$ on the plane of coordinate sum one.
Use the proof of Theorem~\ref{t:peak-measure}
with the interval exponent $3/4$, available
for both measures. All constants cost at most
powers of $A$. In fact the tails lie between
$c/A$ and $1-c/A$, the chords have length
$\ge c/A$ and the speeds and derivatives used
there, including those of the inverse change to
line coordinates, are bounded by powers of $A$
by the two null vectors and $e^{-\ell}\ge c/A^2$.
One can subdivide into boxes of side $A^{-C}$ to
use the same coordinate bounds on each.
Couple the tails in the same cylinders, of
length at most $C e^{-cn}$. After convolution
with a smooth probability at scale $\tau$, the
$L^1$ difference is $\le C A^C e^{-cn}/\tau$
by the segment formulas including the endpoints.
First take $\tau$ a sufficiently small inverse
power of $A$, then choose $C_0$. Moving back to
the sheet and sorting preserves the estimate.

Change the exponent to two, at cost $O(1/A)$,
using
$\sum_k\ell\le C(1+\log d+|\log(y(1-y))|)$.
Let $K(x,y)$ denote the measure before sorting
with the sum over $d\le A,k<d$ and the phase
integral, including the factor $(d+x+y)^{-2}$.
Expand the two tail measures about Lebesgue
measure. The term quadratic in the differences
costs $O(n^2\log A/A^2)$ by the same length bound,
since the densities are bounded and the differences
have $L^1$ norms $O(n/A)$. To estimate the linear
terms put
\[
 F(x)=\int_0^1 K(x,y)\,\dd y,\qquad
 G(y)=\int_0^1 K(x,y)\,\dd x .
\]
In total variation,
\begin{equation}\label{e:marginal-variation}
 \operatorname{Lip}F\le C,\qquad
 \|G(y)\|\le C(1+|\log(y(1-y))|),\qquad
 \operatorname{Lip}_{\rm loc}G(y)\le\frac C{y(1-y)} ,
\end{equation}
where the last bound is pointwise.

To verify the Lipschitz bounds write
\[
           v=Y^{-1}(-X,1+X,X+X^2+Y^2).
\]
The metric is $(\dd X^2+\dd Y^2)/Y^2$ and the
triangle is $-1<X<0,\ Y^2>-X(1+X)$.
Put $a=-\xi,b=u$. On a ray
\[
      Y^2=(X-a)(b-X),\qquad q=\frac{X-a}{b-X}
                            = e^s\xi/u .
\]
At a fixed endpoint $t=a$ or $b$, the projected
kernel for the other endpoint and phase is
\[
            \frac{2Y}{(X-t)^2+Y^2}\,\dd{\rm area}
\]
restricted by the range of the other endpoint.
This is just the angular derivative at fixed
position. Its logarithmic derivative in $t$
has modulus $2/(b-a)$. It remains to account
for the moving boundary. At fixed position
$\partial_b a=q,\ \partial_a b=1/q$. Thus a
boundary in $a$ costs
$\int q\,\dd s/(b-a)^2$ per unit change in $b$,
and conversely with $1/q$. These bounds follow
also by differentiating smooth interval cutoffs
and using $\dd s=\dd\log q$.

In $F$, for $b=j+x$ the interval in $a$ is
$(-M,0)$, $M=A+1-j$. The only boundary cost is
$\le M/(b(b+M)^2)$ since $q\le M/b$.
In $G$, for $a=-k-y$ the interval in $b$ is
$(1,A+1-k)$. At either end and $k=0$,
$q\ge y(1-y)/(b(b+1))$ by positivity. For
$k\ge1$, $q\ge(k+y-1)/(b+1)$. Summing these
bounds on the costs gives \eqref{e:marginal-variation}.

We can thus go back to $\eta_A$ in each linear
term with error $O(A e^{-cn})$, since both tail
laws stay at distance $\ge c/A$ from the endpoints.
For $F$ use \eqref{e:conformal-approx} directly.
For $G$ subdivide the past $y$ using
\[
        y=\phi_j(z),\quad 2\le j\le A,\qquad
        y=\phi_1\phi_j(z),\quad 1\le j\le A .
\]
These branches carry all of $\eta_A$. By
\eqref{e:marginal-variation} the pulled back
kernel has norm $O(1+\log j)$ and Lipschitz
constant $O(1/j)$. Thus on each branch the
replacement by Lebesgue measure on its interval
costs $O((1+\log j)^2/(A j^2))$, by conformality
and \eqref{e:conformal-approx}. This leaves the
full alphabet law with $d>A$ and the two gaps
$y<1/(A+1),\ 1-y<1/(A+2)$ omitted.

Up to $O(1/A)$ this omission is exactly
\eqref{e:removed-rays}. For the gaps only $k=0$
and $k=1$ near $\xi=1$ or $0$ matter, by the
length formula. Changing their widths to $1/A$
costs $O(A^{-2}\log A)$. For the digit constraint
write $j=\lfloor u\rfloor$. The difference at
$j=A,k=0$ has the same bound, and on
$j,k<A,\ j+k>A$ sum $C A^{-2}(1/j+1/k)$.
This proves \eqref{e:one-tail-replacement}.

\smallskip
\noindent\textit{Overlap after normalization.}
By \eqref{e:unnormalized-area}, the omitted mass
is $m=(4\log A+O(1))/A$. For $B=c\log A$ with
fixed small $c$,
\begin{equation}\label{e:trace-overlap}
   \Xi_A^\uparrow\le m\Pi\quad(L\le B),\qquad
   \Xi_A\{L\le B\}=(4\log B+O(1))/A .
\end{equation}
Indeed $L=Y+(1+X+X^2)/Y$ implies
$c'/B\le Y\le B$. There is no $\xi>A$ contribution
since $b>1$. The angular length of the remaining
omissions is $O((Y+1/Y)/A)$ by the angular
derivative, giving the first assertion after
sorting.

The angular length for $u>A$ is
$(2Y/A)(1+O(B^2/A))$. Its integral is
$(2\log B+O(1))/A$, since the horizontal width
of the triangle is one for $Y\ge1$ and $O(Y^2)$
for small $Y$. The part $\xi<1/A$ requires
$-1/A<X<0$, so costs $O(B^2/A^2)$. For
$|\xi-1|<1/A$ take $1<b\le A$, to avoid counting
twice. Only small $Y$ can give more than $O(1/A)$.
The condition on $b$ becomes
\[
            \frac{Y^2}{A-X}\le X+\xi<\frac{Y^2}{1-X}.
\]
For $2/B<Y<c_1$ with $c_1$ small this leaves,
near $X=-1$, width $Y^2/2+O(Y^4+1/A)$ in the
triangle. The angular derivative is
$(2/Y)(1+O(Y^2))$. Integrating this over that
width, over the $\xi$ interval of length $2/A$
and against $\dd Y/Y^2$ gives another
$(2\log B+O(1))/A$. Smaller $Y$ in the allowed
range costs $O(1/A)$, proving \eqref{e:trace-overlap}.

Outside $L\le B$ the overlap of $\Xi_A^\uparrow$
and $m\Pi$ is at most $m\Pi\{L>B\}=O(1/A)$
by \eqref{e:trace-density}. Subtracting the
overlap from $m$ and dividing by $W_A$ gives
\eqref{e:triangle-variation} by
\eqref{e:one-tail-replacement}.

\smallskip
\noindent\textit{Long digits.}
The first two steps of each era contribute
$O(H^{-2})$ to the probability of $L>H$.
Indeed by \eqref{e:cosh-trace} the time above
$H$ on a step is at most the sum of
$2\log^+(2P/H)$ over its endpoint heights $P$.
For these steps
\[
         P\le C\big(\sqrt d+y^{-1/2}+(1-y)^{-1/2}\big)
\]
by the peak formula, including the incoming peak
with product $(1+1/u)(1/y-1)$ at $k=0$.
The right side has tail $O(H^{-2})$ under
\eqref{e:era-density} by the uniform endpoint
bounds, proving the estimate by integration.

For $2\le k<d$ put $t=k/d$. The peak heights
are $O(d\sqrt w)$ and $\ell\le C/(dw)$.
Thus an era contributes only if $d\ge cH$,
and for such $d$ its time above $H$ on these
steps is $O(1+\log^+(d/H))$, by summing over
$w\ge c(H/d)^2$. Digits $d>BH$ therefore cost
$O((1+\log B)/B)$ in \eqref{e:trace-cutoff}.
For $cH\le d\le BH$ only $t$ bounded away from
zero and one for fixed $B$ need be considered.
There $\ell\sim1/(dw)$ and $L/d\to\sqrt w$
uniformly throughout a step. With $r=d/H$
the sum for \eqref{e:trace-cutoff} is therefore
a Riemann sum for
\[
       \frac3{\pi^2}\int_0^{A/H}\frac{\dd r}{r^2}
           \int_0^1 {\bf1}_{r\sqrt w>1}\,\frac{\dd t}w .
\]
Convergence on the truncation is uniform in the
upper endpoint since the boundary has area zero.
Letting $B$ increase and integrating in $r$
gives \eqref{e:trace-cutoff}. For the moments,
integrate the tail up to $L_*=A/2+O(1)$ and
use $\int_0^1\dd t/\sqrt w=\pi$ for the first
moment.
\end{proof}

\subsection{The corresponding limit for a terminal jet}

At a permanent point $o$ of smooth data start the pairs
and the integers $l_i,k_i$ anew at the final spectrum
$F$. The limits of \eqref{e:peak-rates} have counterparts
for the slopes in \eqref{e:terminal-peak-times}, independent
of the choice of a generic line.

\begin{corollary}\label{c:terminal-scale}
Suppose $r=\infty$ in \eqref{e:formal-rank} and put
$m_i=\operatorname{ord}_o\mathcal D_i$ in the ambient
formal ring. Then
\begin{equation}\label{e:terminal-scale}
             \lim_i\frac{m_i}{E_i}
              =\lim_i\frac{m_{i+1}-m_i}{2l_i k_i}
              =R_o\in(0,\infty].
\end{equation}
The limit is finite if the initial free rows and
velocities of this formal calculation are algebraic
power series.
\end{corollary}

\begin{proof}
Use the last recurrence of Theorem~\ref{t:peak-shape}
with $x_i,y_i,z_i$ now the orders of the same exterior
rows less one. Take minima over vector components.
Both $a_i,b_i$ are nonnegative by
\eqref{e:bracket-depth}, since a derivative costs one
order and the velocity divisors are units. Thus $I_i$
is nondecreasing. If bounded it gives the common limit
by the same summation. Otherwise the normalized first
three components all tend to infinity. Their minimum
is nondecreasing, their maximum tends to infinity
and each fixed sufficiently long stochastic product
has positive lower bounds throughout. This also gives
both limits in \eqref{e:terminal-scale} by
$n_i=t_i+a_i$ and $E_{i+1}-E_i=2l_i k_i$.

To see positivity at every terminal label straighten
as in Proposition~\ref{p:nullity}. Write $u=P_0/Q_0$
and dilate $(y,z,x)$ by powers of a small number with
weights
\[
        (w_1,w_2,w_3)=((1+u)^2+\delta,u^2,1),
           \qquad h_*=\tfrac12\sum w_i .
\]
For $\delta>0$ small the pulled back rows divided by
these powers have bounded jets. Indeed in $q_x$ the
pure $x$ terms through weight $2u$ and the linear
$z$ term if $u<2$ vanish by \eqref{e:twist-list}.
The mixed weight $1+u^2$ exceeds $2u$.
Let $L_i$ be the signed subtraction and sorting
matrix through $i$ and put
\[
  M_i=L_i
       \begin{pmatrix}u^2&u+\delta/2\\u+\delta/2&1\end{pmatrix}
        L_i^t .
\]
By the same dilation rule the three current row
weights are $h_*$ plus
$(M_{12},-M_{12}-M_{22},-M_{12}-M_{11})$ for
$M=M_i$. Subtraction implements reflection of this
triple and the subsequent sorting. Hence the
determinant has weighted order at least
\[
 h_*-\tr M_i-(M_i)_{12}
             =\frac{\delta u}{(1+u)^2} E_i+O(1).
\]
Indeed subtract the original coordinate weight $2h_*$
from the sum of the row weights. The transformed
determinants stay bounded to every fixed order by
polynomial continuation. For the equality use
$L_i(u,1)^t=(P_i,Q_i)^t/Q_0$. The two rows of $L_i$
have opposite sign patterns and are, up to these
signs, $l_i(1,-u)/(1+u)$ and $k_i(1,-u)/(1+u)$
with errors $O(1/l_i)$ and $O(1/k_i)$.
Dividing by the largest weight proves positivity.

For algebraic series use triangular coordinates after
a constant change making the principal minors units.
Up to length and velocity units the determinant is
$T_c$ in \eqref{e:flags}. In each monomial the sum
of one plus the differentiation order over all factors
is $O(E_i)$ by the positive weights there and the
quadratic action of $L_i$. In a fixed finite algebraic
extension of the rational function field choose a
basis. Take a common polynomial denominator for the
input coefficients in it, derivatives of the basis
and multiplication table. Differentiation or a product
adds at most a constant to the total denominator
power and numerator degree. Thus the matrix of
multiplication by $T_c$ has a common denominator and
numerators of degrees $O(E_i)$. Its characteristic
polynomial after clearing denominators has a nonzero
constant coefficient of this same degree bound.
Its order is at least $m_i$ since $T_c$ is regular
and satisfies the equation. This proves finiteness.
\end{proof}

\subsection{An alternative on analytic disks}

On the analytic disks the distinction between the
two growth rates propagates through a spatial
connection. Write $C_i=\widehat D_i^2$ as in
\eqref{e:angular-factor} and put
\[
      M_i=-\frac{\log C_i}{2E_i},\qquad
      M=\liminf_i M_i,\qquad -\log 0=+\infty .
\]

\begin{corollary}\label{c:disk-scale}
For analytic data exactly one of the following holds
on a disk of angle $\omega$.
\begin{enumerate}
\item $M_i\to\infty$ locally uniformly.
\item $M$ is finite off a set of dimension at most one.
On each compact inner piece and for every probability
measure $\mu$ there with $\mu(B_\rho)\le C_\mu\rho^{1+\epsilon}$,
$\epsilon>0$,
\[
                   \mu\{M>T\}\le C e^{-cT}.
\]
At every permanent point the limit in
\eqref{e:terminal-scale} is finite.
\end{enumerate}
The alternative is the same at $\omega$ and $G\omega$,
hence constant almost everywhere for the regular
angle measure. Except for angles of dimension zero
we have $M=R$ off a set of dimension at most one
on each disk. In the second case $M_i\to R$ also
in every finite $L^p(\mu)$, $1\le p<\infty$, on
these retained disks.
\end{corollary}

\begin{proof}
Failure of the first alternative provides a subsequence
with $\sup C_i\ge e^{-C E_i}$ on a fixed inner ball.
By \eqref{e:analytic-measure} and the common complex
bounds following \eqref{e:canonical-sums} the same
holds on every inner ball, with constants depending
on the ball. On the overlaps $C_i$ becomes $C_{i-1}$
at the single change of incident pair, up to bounded
positive factors, and the respective $E_i,E_{i-1}$
are comparable. This propagates the criterion in
either direction along a connection.

Apply Lemma~\ref{l:fine-interpolation} on these
balls along the subsequence with $h=O(E_i)$.
A finite cover and passage to the liminf give the
tail estimate. Frostman's lemma gives the dimension
bound since the sets are Borel.

At a permanent point the paths from the entry and
the terminal pair merge after finitely many steps.
The exact jet there is the terminal jet in the
corresponding rows, by the comparison at arbitrarily
late marks of the permanent wait. Thus $C_{i+b(o)}$
on the disk has order at least $2m_i$ of
\eqref{e:terminal-scale} for all late $i$. Its
lower bound on a sufficiently small ball on the
subsequence, together with Cauchy's estimate, gives
$m_i\le C E_i$ there, proving finiteness of the limit.

The angle criterion is Borel by taking suprema on
compact inner balls. A set invariant under $G^{-1}$
of positive regular measure has cylinders of relative
measure tending to one. Appending the letter $a$
of Section~\ref{s:disks} retains a fixed fraction
and gives every continuation. Bounded distortion
therefore gives full measure on one copy and then
on both. Finally on the retained disks use
Theorems~\ref{t:returns} and~\ref{t:peak-shape}.
In the second alternative a single position with
finite $R$ gives the lower bound on an inner ball
for all large $i$. Thus the same exponential tail
holds for every late $M_i$, proving $L^p$ convergence.
\end{proof}

In particular the datum of Theorem~\ref{t:sharp-returns}
has the second alternative on every disk. The same
holds at almost every angle for the chosen $\alpha$
for each retained parameter, hence simultaneously
on any prescribed countable set of disks by including
atoms, for example at all eventually periodic angles.
On every disk with the second alternative,
\[
             -\log N(T)\asymp\sqrt T
\]
at all late times outside a set of positions
of dimension at most one. On compact inner
pieces every $\mu$ as in the corollary gives an
exponential tail for $\sup_{T\ge CL}(\log N(T))^2/T$
by \eqref{e:sharp-growth-test} and \eqref{e:sharp-time-test}.
For the lower bound use \eqref{e:time-depth}
with $\zeta=1/2$.

Take $\alpha$ to include the regular angle measure.
On almost every disk for the latter, off a set
of dimension at most one the full range
\eqref{e:lapse-interval} is attained.
On compact inner pieces $\exp(cR)$ is integrable
in the product measure by \eqref{e:peak-depth}.

\subsection{Concentration of the scale near a permanent position}

The logarithmic growth in distance seen at a single
terminal jet has a counterpart in the late metric.
Work on a disk in the second case of
Corollary~\ref{c:disk-scale}. Write $B_r(o)$ for
real balls in its two transverse coordinates and
$M_B=\inf_B M$.

\begin{theorem}\label{t:local-peak-scale}
On compact inner pieces, uniformly on small balls
$B=B_r(o)$, one has
\begin{equation}\label{e:mean-peak-scale}
       \mu\{M>M_B+T\}\le C e^{-cT},\qquad
       \lim_{r\downarrow0}\frac{M_{B_r(o)}}{\log(1/r)}
                                               =\gamma(o).
\end{equation}
Here $\mu$ is any probability on $B$ with
$\mu(B_s)\le C_\mu(s/r)^{1+\epsilon}$,
$\epsilon>0$, with constants allowed to depend
on $C_\mu,\epsilon$. In particular the average
of $e^{c'M}$ over each ball is at most a constant
times its infimum for $c'>0$ small.

The function $\gamma$ is bounded, nonnegative and
upper semicontinuous. For every $\delta>0$ the
$s$ neighbourhood of $\{\gamma\ge\delta\}$ has
area $O_\delta(rs)$ in $B_r$ for $s\le r$.
At permanent positions with final pair $F$ put
$\kappa_F=(P_F+Q_F)^2/(P_0+Q_0)^2$, reading both
pairs in the same units. Then
\begin{equation}\label{e:weighted-terminal-length}
        \gamma(o)\ge\kappa_F R_o>0,\qquad
        \int_{B_r\cap\{b<\infty\}}\gamma(o)\,
                            \dd\mathcal H^1\le C r ,
\end{equation}
with $R_o$ of \eqref{e:terminal-scale}. This single
length bound includes all final counts. The integral
bound holds also with any countable union of smooth
curves in place of $\{b<\infty\}$.

On the disks with $M=R$ almost everywhere as in
Corollary~\ref{c:disk-scale}, for $1<p<\infty$,
$|h|\le r$,
\begin{equation}\label{e:scale-translation}
        \int_{B_r}|R(y+h)-R(y)|^p\,\dd y
                                            \le C_p r |h| .
\end{equation}
Thus \eqref{e:mean-peak-scale} gives the leading
coefficient of the mean of the limit in
\eqref{e:peak-rigid} divided by $C_z$ on shrinking
balls.
\end{theorem}

\begin{proof}
For $r=r_0 e^{-t}$, with $r_0$ below the common
analytic radius, put
\[
 a_i(o,t)=-\frac{\log\sup_{|z-o|\le r}|C_i(z)|}{2E_i},
 \qquad       a(o,t)=\liminf_i a_i(o,t),
\]
using complex balls. Ignore identically zero terms
in these lower limits. Each finite $a_i$ is
increasing in the weak sense and concave in $t$
by the three circles inequality on complex lines.
The same holds for $a$, since the infimum of
concave functions is concave and we can take
increasing limits. All are bounded below, and
on a common subsequence $a_i(o,1)$ are uniformly
bounded above by the propagation in
Corollary~\ref{c:disk-scale}. Hence
$a(o,t)\le C(1+t)$.

Take $t\ge10$. Whenever $a_i(o,t)\le C_0(1+t)$
with a sufficiently large fixed $C_0$, concavity
bounds
\[
      a_i(o,t+\log2)-a_i(o,t-\log20)\le C.
\]
Normalize $C_i$ by its complex supremum at radius
$20r$. On the real ball $B$ the normalized function
attains modulus at least $e^{-C E_i}$. Indeed it
does so on the complex ball of radius $r/2$.
For such a point $x+\mathrm i v$ interpolate on
$x+s v$, $-1\le s\le1$, at $\mathrm i$, with
$\lceil C_1 E_i\rceil$ equally spaced nodes.
The interpolation costs $e^{O(C_1 E_i)}$ and the
remainder on $|s|=10$ is at most
$C(2/9)^{C_1 E_i}$, so take $C_1$ large.
Lemma~\ref{l:fine-interpolation} therefore gives
\begin{equation}\label{e:scale-fluctuation}
 M_i\ge a_i(o,t)\ \text{on } B,\qquad
        \mu\{M_i>a_i(o,t)+T\}\le C e^{-cT}.
\end{equation}
Use a subsequence realizing the lower limit
at $o,t$ and Fatou's lemma. This gives the same
estimates for $M,a$, hence
$0\le M_B-a(o,t)\le C$ and
\eqref{e:mean-peak-scale} with $\gamma$ the slope
at infinity of $a$. Inclusion of balls with nearby
centres and the bounded slopes for $t\ge10$ give
continuity in $o$ for fixed $t>10$. Thus $\gamma$
is upper semicontinuous by taking the infimum of
secant slopes from $t=11$.

At a permanent point
$\operatorname{ord}_o C_i\ge 2m_{i-b(o)}$ for all
large $i$, as in Corollary~\ref{c:disk-scale}.
Moreover
\[
         \frac{E_{i-b(o)}(F)}{E_i}\longrightarrow\kappa_F.
\]
Indeed on the common tail the two columns $(l,k)^t$
divided by their respective initial sums $P+Q$
differ by a multiple of $(P_i,-Q_i)^t$.
The multiplier is constant up to sign by the
common unimodular updates. Thus the difference
tends to zero. Applying the Schwarz lemma on
complex lines to $C_i$ at radius $r_0$ proves
the lower bound in \eqref{e:weighted-terminal-length}.

For the remaining estimates use the common
subsequence bounded at $t=1$. Then
\eqref{e:scale-fluctuation} holds at all centres
and $t\ge10$ with uniform constants. We prove
\eqref{e:scale-translation} for these $M_i$ and
estimate zeros at the same time. Scale a ball
to radius one and again normalize $C_i$ on the
complex ball of radius twenty. On real parallel
lines in the direction of $h$ take the complex
line disks of radius eight centred at their
nearest points to the ball centre. On each,
apart from a null set of lines, the negative
logarithm of the modulus is the sum of the
Green functions for the zeros within radius
six and a nonnegative remainder harmonic on
that smaller disk. Indeed divide by the disk
Blaschke factors and use the maximum principle.
The number of these zeros with multiplicity and
the first derivative norm of the remainder on
radius two are bounded by $C$ times the mean of
the negative logarithm on the central real
interval of radius two, by the positive lower
bound for the Green functions there and Harnack's
inequality. After division by $2E_i$ this mean
has bounded $p$th moment over the parallel lines
meeting the unit ball, by Jensen's inequality
and \eqref{e:scale-fluctuation} at radius three
with the same normalization up to a bounded
additive constant.

Each Green function has, up to a smooth term
with bounded first derivative, the form
$-\log|s-z|$. Uniformly in complex $z$,
\[
       \int_{\mathbb R}
       |\log|s+d-z|-\log|s-z||^p\,\dd s\le C_p |d|
                          \qquad (p>1).
\]
Indeed the integrand increases on replacing
$z$ by its real part, and scaling proves the
bound. Use the triangle inequality in $L^p$
along the line, then integrate over the lines.
Restoring the radius gives
\eqref{e:scale-translation} for $M_i$, and passage
in $L^p$ gives it for $R$ on the stated disks.

Return to a line in the scaled ball. Write $H_i$
for the negative logarithm after normalization
divided by $2E_i$, and $h_i$ for its mean on
the central real interval of radius two. Take
finitely many distinct points $o_j$ of the line
in the unit ball. Then
\[
                          \sum_j\gamma(o_j)\le C\liminf_i h_i .
\]
Indeed the lower limit of the mean of $H_i$ on
the complex circle of radius $s$ about $o_j$ is
at least $\gamma(o_j)\log(1/s)-O_r(1)$, by the
definition of $a$ on complex balls and concavity.
In the sum of means each Green function contributes
at most $\log(1/s)+C_{\{o_j\}}$ before division
by $2E_i$. This follows by circular averaging
of the logarithm, since a zero can approach at
most one of the points. The remaining harmonic
contribution costs at most $C_{\{o_j\}} h_i$.
Use the zero count, take the lower limit in $i$,
divide by $\log(1/s)$ and let $s$ decrease to zero.

Integrate over parallel lines for two orthogonal
directions and use Fatou's lemma for $h_i$.
The two projection lengths of a unit tangent
sum to at least one. Thus the area formula on
disjoint curve pieces gives the asserted integral
estimate, in particular for the permanent set
by Theorem~\ref{t:returns}.

Finally pass to a further subsequence with
$a_i\to A$ locally uniformly in $o,t$ for $t>10$,
using the same inclusion of balls and uniform slope
bounds. Since $A\ge a$, its slope at infinity is
at least $\gamma$. Fix $K>4$ with
$\delta\log((K-1)/2)$ sufficiently large. At
distance at most $s$ from a point with
$\gamma\ge\delta$, the mean of $M_i$ at radius
$s$ exceeds that at radius $Ks$ by at least one
for all sufficiently large $i$ at this scale,
provided $Ks\le r$. Indeed compare with $A$
at radii $2s,(K-1)s$ about the point using
inclusion and \eqref{e:scale-fluctuation}.
The integral over $B_r$ of the squared difference
of the two means is $O(rKs)$ by Jensen's inequality
and \eqref{e:scale-translation} for $M_i$, comparing
each mean to $M_i$ itself. This proves the area
estimate, which is immediate for $Ks>r$.
\end{proof}

\subsection{Polynomial errors in the individual lengths}

For the choice $\mathfrak d_*$ one has more precision.
At almost every position for the product measure,
with $P(\cdot)$ a fixed polynomial and position
dependent constants, one has
\begin{equation}\label{e:peak-absolute}
 \begin{aligned}
 |m_i-R E_i|+|p_i T_i-Rl_i k_i|+
    \sup_{T_{i-1}\le t\le T_i}
    |\mathcal L(t)-p_i T_i\mathcal P_i(t/T_i)|&=O(P(i)),\\
       \sum_{j<k}\mathcal L_j(t)\mathcal L_k(t)
                       &= C_z R t+O(\sqrt t\,P(\log t)).
 \end{aligned}
\end{equation}
Moreover $\exp(cR)$ is integrable there.

Indeed in the Fubini choice in Theorem~\ref{t:sharp-returns}
require \eqref{e:sample-rational} also for $u$ derivatives
almost everywhere for $\lambda$. At fixed angle,
on the set with the minor bound in that proof, the
induced measure of $Y_m$ has density bounded by
$e^{T P(m)}$. Indeed for each minor condition on
all the other modes. On cubes of side $e^{-TP(m)}$
for a sufficiently large polynomial, the map in
the selected variables is injective if the minor
meets the bound somewhere on the cube, by the second
derivative estimate. Change variables and sum over
cubes and minors. Integrate this bound also in angle
against $\lambda_A$, avoiding roots of the polynomials
at fixed $Y_m$ with cost $C\rho^{d_A}$ per interval
of radius $\rho=e^{-T P_1(m)}$. Take $P_1$ large
after the density bound and the count of the words.
This proves the additional tests. Thus logarithmic spatial
derivatives of the active factors and the first
spatial derivatives of the triangular entries cost
$e^{O(P(i))}$. Apply \eqref{e:flag-momentum} as in
Section~\ref{s:flags}. Each shift contributes just
a logarithmic derivative times half the speed to the
length derivative paired with $\nu$, giving
$|F_i M_i|\le e^{O(P(i))}$. Now \eqref{e:flag-chain},
divided by the last twist, gives the reciprocal
twist bound as well, since this variation on the
constraint surface was verified in
\eqref{e:sample-twist-partial}. The momentum increments
and the swap reciprocals then give absolute
logarithmic shifts $O(P(i))$ and momenta bounded
by $e^{O(P(i))}$. For the
translated length vector $\ell$ at each step set
\[
 M_i=\begin{pmatrix}
        -\ell_1-\ell_3&-\ell_1\\
        -\ell_1&-\ell_1-\ell_2
     \end{pmatrix},
 \qquad v_i=(l_i,k_i)^t,\qquad b_i=(Q_i,P_i).
\]
By the curvature reflection and sorting in
\eqref{e:three-pulses}, $M_{i+1}=A M_i A^t+O(P(i))$,
where $A$ is addition and sorting taking $v_i$ to
$v_{i+1}$. For its product $A_{ij}$ from step $j$
to $i\ge j$,
\[
         A_{ij}=\frac{v_i b_j}{P_0+Q_0}
                              +O(\sqrt{p_i/p_j}).
\]
Indeed $b_i A_{ij}=b_j$ and the product takes the
right angle rotation of $b_j^t$ to that of $b_i^t$
up to sign, by its determinant. Hence $A_{ij}M A_{ij}^t$
equals $v_i v_i^t(b_j M b_j^t)/C_z+O(|M|)$.
The errors inserted at $j$ thus contribute
$O(p_j P(j))$ to the scalar coefficient of $v_i v_i^t$.
Summing and extending this scalar sum to infinity
gives $M_i=R'v_i v_i^t+O(P_1(i))$ for a polynomial
$P_1$. Indeed the omitted tail times $|v_i|^2$
also has polynomial cost by geometric decay of $p_j$.

The relabelling and free time translation change
the logarithms of the determinants and exterior
norms by bounded amounts. Since
$m_i=\tr M_i-(M_i)_{12}+O(1)$, $R'=R$ and the time
estimate follows by subtraction. In the exterior
columns $-\log|X_{i,j}|=m_i+\ell_j+O(P_1(i))$.
To see this, the lower triangular mixed matrix
has distinct diagonal entries with inverse gaps
$e^{O(i)}$. Thus the unit triangular changes to
its eigenframe and their inverses, including the
original triangular entries, cost $e^{O(P_1(i))}$.
The length comparison in Theorem~\ref{t:peak-shape}
now gives the first line of \eqref{e:peak-absolute}
after increasing the polynomial. The second follows
by taking pair products since $i=O(\log t)$ and
$p_i T_i\asymp\sqrt t$ on these intervals. The
moment bound follows from \eqref{e:sharp-returns}.
\section{Logarithmic variation in the contracting plane}\label{s:logarithms}

We give two applications of division. One concerns a
three-dimensional open class on which the last pair is
fixed as an integral transform of the incident pair.
The other applies at a large finite wait, and can be
restricted to fixed angles.

\subsection{Across classes in an open box}

Take a permanent centre of nonquadratic irrational angle
with bounded digits and a common local upper bound on the
curvature integral of Section~\ref{s:terminalrows}. In a
small box use the class $G$ of least final height present,
as in Section~\ref{s:lasttest}. Then
\begin{equation}\label{e:class-squares}
 z,\quad U=D^2,\quad S_i^{\otimes2},\quad X_i^{\otimes2}
     \quad\text{extend in } C^r,\qquad G=\{U>0\}.
\end{equation}
Here the rows in $G$ are its actual final rows. The
regularity required depends on $r$ and the digit bound,
and is independent of the integral bound. The box size
and constants may depend on both the solution and that bound.

To see this start at a common late entry. The possible
number $m$ of exits is bounded. Shrink the box for the
finite separations of Section~\ref{s:lasttest} and all
single step frequency comparisons. At every permanent
point take the limiting corrected velocity jets after
undoing its final matrix. On a ball of radius $e^{-C_r s}$
about that point, compare with the single reading at
elapsed normalized time $s$ on its permanent tail.
Every point of the ball remains in that wait until at
least $2s$, by the label bounds, and undoing its subsequent
operations leads to the same entry matrix. The single
reading has $C^{r+1}$ norm $\le C_x e^{C_r s}$ and
the limiting jets differ from its derivatives by
$C_x e^{-Ms}$ for arbitrary fixed $M$, summing
\eqref{e:compare-frequency} over marks. Constants
depending on the finite matrix list multiply these
bounds, while $C_r$ precedes the list. Taking
$s=\log(1/|x-y|)/(3C_r)$ and $M>6C_r$ proves successive
differentiability by Taylor's formula.

For the squares repeat with target weights $\mu$ in
\eqref{e:translate-coefficient} satisfying
$0<-\mu k(z)\le C_0 h_G$ throughout the box, where
$h_G$ is the height predicted for the last class.
At every earlier mark $h_G t\le C d(t)+C_{\rm in}$.
Thus \eqref{e:cut-weight} permits a relative degree
cutoff independent of $m$, taking the exponent before
the finite list. The same Taylor argument applies.
On $G$ the leading terms are the true squares by
Section~\ref{s:terminalrows}. Elsewhere the volume
target has strictly smaller height than the final one,
so its limit is zero. The orientation and lift in
Section~\ref{s:inertia} apply by transport from the
common entry along finitely many exits.

In $G$ we also have \eqref{e:positive-row} everywhere
for sufficiently small $d$. Indeed integration of
$\tr k+h_G$ gives $c\sum H_i\le\log(1/d)+C_{{\rm in},m}$
by strict loss of height on each exit and bounded
integrated errors. Thus in the proof of
Theorem~\ref{t:positive-row} the same two marks can be
used. Their intervening relative table is fixed, covered
by \eqref{e:class-squares} with enlarged $C_0$.
Take its readings backwards from the final jet,
where $W(S)$ vanishes throughout $G$ by
\eqref{e:terminal-zero}.

\subsection{Two large derivatives}

Write $H=1-\tfrac12\log U$,
$\mathcal M_1(f)=\max_{X=B,C}|Xf|/|X|$ and
\[
 L=\left(\frac{\dd G_i}{|G_i|+s^J}\right)_i,\quad
                     N_1=\sigma_1(L),\quad \Lambda_2=\sigma_2(L).
\]
A constant may be added to $H$ to make it positive.
Use either \eqref{e:class-squares} or the signed fields
of Theorem~\ref{t:levels} on prescribed labels.
For each $b\in(0,1)$ there are $\rho>0$, finite $J,K$
and a fixed list such that for $e^{-3}s\le |D|\le e^3s$
and, in the signed case, $Q_A^-\le s^K$,
\begin{equation}\label{e:second-gradient}
 \mathcal M_1(H)>s^{-b}(1+\Lambda_2)
            \quad\Longrightarrow\quad |\dd\log U|<s^\rho N_1 .
\end{equation}
For each choice of last coordinate $x$, with the other
two denoted by $y_i$, take all components of
\[
 U,\quad\dd U,\quad X^{\otimes2},\quad S^{\otimes2},
          \quad (XU)^2,\quad Z^{\otimes2},\qquad
 Z_i=U'S_i-U_i S_x,\quad X=B,C .
\]
Here primes denote $\partial_x$, $S_i$ in this calculation
are components of $S$. Include their $x$ derivatives
through $m_0>500/b$. In the signed case add $W(S)$
and its partial derivatives through a sufficiently high
fixed order $N$.

Suppose the implication fails along a sequence $s\to0$.
Maximize $|U'(o)|$ over the coordinate choices and put
\[
 r=U(o)/|U'(o)|,\quad n=\dd U(o)/U'(o),\quad
 Y_j=\partial_j-n_j\partial_x,\quad A_0=s^{-\rho}(1+\Lambda_2(o)).
\]
On $o+rt\partial_x$, $0\le t\le1$, denote suprema by
$\|\cdot\|$. We have $cs^2\le r\le Cs^b/(1+\Lambda_2)$
and $N_1(o)\le Cs^{-\rho}/r$. The wedge of each row
with the $U$ row gives
$|Y_jG_i(o)|\le C A_0(|G_i(o)|+s^J)$.
Take $\rho<b/(100m_0)$ and $J>300$.
Taylor substitution through $m_0$ has $C^1_t$ error
$\le s^{200}$ for the original components and their
$Y_j$ derivatives. Each scaled coefficient is bounded
by the sup norm of the polynomial times a fixed constant.
Applying the wedge bound to these coefficients gives
\[
 \|Y_jG_i\|_{C^1_t}\le C A_0(\|G_i\|+s^{150}),
 \qquad \|X\|\le s^{-m_0\rho}|X(o)|.
\]
For the second bound iterate the $N_1$ estimate on
successive derivatives of $X^{\otimes2}$, using
$|X(o)|\gtrsim s^2$, $|S(o)|\gtrsim s^4$ by the
determinants. In the signed case $N_1(o)\le s^{-3}$
likewise gives $|j^N W(S)|\le C s^{J-3N}$ since
\eqref{e:plateau} gives $|W(S)(o)|\le s^J$.
Choose $N$ for Theorem~\ref{t:positive-row} through
$m_0$ and the following identities, then $J$, then $K$.

On subintervals with $U\gtrsim s^2$ we have
\begin{equation}\label{e:plane-transport}
 S=C\times B,\qquad
 \lie_X S=\left(\tfrac m2 X\log U-k\Div X+
                               (1-m)X\log\mu\right) S
\end{equation}
up to $O(s^{100})$, exactly on $G$. Here
$m=2p/(2p+\mu)$, $k=\Delta/(2p+\mu)$,
with $P,Q$ exchanged for $C$. For the signed case
clear the denominators of \eqref{e:two-momenta} at
$o$, use the free approximation through order $m_0$
with error $s^{200}$, Taylor expand, and divide back.
The speeds and their inverse factors and derivatives
cost at most powers of $|\log s|$ by \eqref{e:mark-size}.
Pass to constant limiting ratios on this segment.

Every indicated square with sup norm at least $s^{50}$
has, after normalization and passage to a subsequence,
a nonzero polynomial limit in $C^1_t$. Put $U_*=\lim U/\|U\|$,
nonconstant since $\partial_t U(0)=\pm U(0)$.
For any bounded constant vector $V$ the normalized
limit of $S(V)^2$ is divisible by $U_*$. Indeed
multiply $U$ by the Taylor polynomial of $(S(V)/D)^2$
at $o$ through $m_0$. Its coefficients are bounded by
$s^{-1}$ by \eqref{e:positive-row} and the product
differs from $S(V)^2$ by at most $s^{200}$. Control
the rescaled polynomial on an interval where $U_*>0$
and take its coefficient limit.

We claim for $X=B,C$ respectively
\[
 \lambda=\|n(X)\|/\|X\|\le r(1+\Lambda_2)s^{-\eta},
                     \qquad \eta=b/2,\ 2b/3 .
\]
Otherwise $\|n(X)\|\gtrsim s^4$ and
$h=\max_i\|S(Y_i)\|\gtrsim\lambda\|S\|\gtrsim s^6$.
For the latter, if $\|S_x\|$ is comparable to $\|S\|$,
use $S(X)=0$ to the stated accuracy where both normalized
squares of $n(X)$ and $S_x$ are bounded below.
Otherwise use $S_i=S(Y_i)+n_i S_x$. Let $f_*,H_i$
be limits of $n(X)^2/\|n(X)\|^2$ and $S(Y_i)^2/h^2$,
choosing $H_i\ne0$. Work on a closed subinterval
where these, $U_*$, $U_*'$ and the normalized length
square of $X$ are bounded away from zero in modulus.
In coordinates $(y,U)$ write
$E_j=\partial_j-(U_j/U')\partial_x$, $F_0=XU$,
$T_i=S(E_i)$. Since $E_j-Y_j=O(r A_0)\partial_x$
and $r A_0/\lambda=o(1)$, the normalized squares of
$F_0/U'$ and $T_i$ have the same limits in $C^1_t$.
Indeed expand $F_0=U'n(X)+\sum X^jY_j U$ and
$Z_i=U'S(Y_i)-S_xY_iU$ and use polynomial convergence.
The wedge bounds on the squares give
\[
 |E_j X|\lesssim A_0\|X\|,\quad
 |E_j\log|U'||+|E_j\log|F_0||\lesssim A_0,\quad
                              |E_jT_l|\lesssim A_0h .
\]
Thus $(\lie_X S)(E_i)=F_0\partial_U T_i+O(A_0\|X\|h)$
using $F_0 S_x/U'=-\sum X^j T_j+O(s^{100})$,
and $\Div X=F_0\partial_U\log|F_0/U'|+O(A_0\|X\|)$.
Multiply \eqref{e:plane-transport} by $2rU'/(F_0T_i)$.
The limiting identity and its leading degree are
\[
 (\log H_i)'=m(\log U_*)'-k(\log f_*)',
 \qquad \deg H_i+k\deg f_*=m\deg U_* .
\]
For $B$ this contradicts $U_*\mid H_i$ since $k>0$,
$m<1$. For $C$, the estimate just proved for $B$
gives $\|n(B)\|\|C\|=o(\|n(C)\|\|B\|)$. In the
$Y_1,Y_2,\partial_x$ basis the horizontal components
of $S$ are a quarter turn up to sign of
$n(C)B^\perp-n(B)C^\perp$ with $B^\perp=(B^1,B^2)$.
The first term has norm comparable to $\|n(C)\|\|B\|$
by its nonzero normalized polynomial limit. Thus
$f_*\mid H_i$ too, contradicting $-1<k<0$, $1+k>m$.
At $o$ the claimed bounds give
$\mathcal M_1(H)\le s^{-2b/3-m_0\rho}(1+\Lambda_2)$,
proving \eqref{e:second-gradient}.

\subsection{Traces and a small correction to the logarithm}

\begin{theorem}\label{t:accurate-log}
For $\epsilon>0$ and sufficiently high finite regularity,
on a compact inner box take $\mathcal P$ to be the part
of $G$ with $H$ sufficiently large, or in the signed
case the prescribed labels with $H$ sufficiently large,
$D\ne0$, $Q_A^-\le e^{-L H}$ for large fixed $L$.
In the latter case one may also integrate on the retained
disks or lines of Theorem~\ref{t:select}, excluding sets
of dimension at most $\epsilon$ at each choice, and sum
over targets. Write $m$ for the dimension of integration.
There are $\xi>0$ and a locally $C^1$ function $F$ on
$U>0$, independent of the section, such that
\begin{equation}\label{e:accurate-log}
\begin{aligned}
 &\int_{\mathcal P\cap\{\mathcal M_1(H)>e^{\epsilon H}\}}
                       e^{\xi H}|\dd H|^{1+\xi}<\infty,\qquad
 |F-H|\le C e^{-\xi H},\\
 &\int_{\mathcal P} e^{-\epsilon H}
   \left((|\dd H|+|\dd F|)(1+\mathcal M_1(F))
                       +\mathcal M_1(F)^2\right)<\infty .
\end{aligned}
\end{equation}
For $m\ge2$ the integrals of $e^{-\epsilon H}\mathcal M_1(F)$
are uniformly bounded for all measures with
$\mu(B_r)\le r^{m-1}$. On lines the integrand is bounded.
The correction extended by zero belongs to
$C^\xi\cap W^{1,1+\xi}$ also on the sections.
\end{theorem}

\begin{proof}
Set $s=e^{-n}$, $b=\epsilon/100$, and choose
$0<d<\min(\rho,b)/20$, $0<\omega<d/100$,
$\zeta<\omega/1000$. Work on $|H-n|\le1$.
By \eqref{e:level-count} there are $e^{o(n)}$ relevant
lists including the angle prefixes. Their fixed smooth
norms are $e^{o(n)}$. Thus \eqref{e:rank-cover}
applies near each retained section $\Pi$, allowing
the full box.

Along coordinate lines the same polynomial substitution
and monotonicity, with \eqref{e:log-lift} for missing
directions, give
\begin{equation}\label{e:local-log}
 \int_\Pi N_1\le e^{\omega n},\qquad
 \int_{\Pi\cap B_r\cap\{|H-n|\le1\}}|\dd H|
               \le C e^{3\zeta n} r^{m-1}\qquad (r\le e^{-\zeta n}).
\end{equation}
For the second integral use just the $U$ row on the
given band. By \eqref{e:second-gradient} the first
domain in \eqref{e:accurate-log} requires either
$\Lambda_2\ge e^{\epsilon n/2}$ or
$|\dd H|\le e^{-\rho n}N_1$. Equations
\eqref{e:rank-cover} and \eqref{e:local-log} bound
the integral of $|\dd H|$ there by $e^{-5dn}$.
Use $|\dd H|\le Ce^{3n}$ and sum.

Put $R(o)=\inf_z(|z-o|+(1+\Lambda_2(z))^{-1})$
on a slightly larger compact box. Cover by balls
of radii $e^{-dn}R(o)$ with bounded overlap of fivefold
enlargements, using a maximal disjoint family of
one-fifth balls and Lipschitz continuity of $R$.
Use a subordinate partition $\chi_o$ with derivative
$O(1/r)$ for $r=e^{-dn}R$, grouping $R(o)\in[R,2R)$
dyadically. On a fivefold ball $\Lambda_2\le2/R$.
Where $\mathcal M_1(H)>4e^{bn}/R$ in the band and
in $\mathcal P$, resolving along the top right singular
vector in \eqref{e:second-gradient} gives
\[
             |\dd H(v)|\le e^{-\rho n}|Lv|+4|v|/R .
\]
These values of $H$ lie in boundedly many intervals
of length $Ce^{-dn}$. Indeed impose twice this bound
for all $v$ on the polynomial replacements in a slightly
enlarged $U$ band, with $C^1$ error $<e^{-4(J+1)n}$.
Select along the polynomial $U$ value. On every monotone
piece the variation of its logarithm is bounded by
$C((1+n)e^{-\rho n}+r/R)$.

Write $f_n(t)=\int_{-\infty}^t\psi(u-n)\dd u$ with
a smooth partition by translates supported in $(-1,1)$.
Flatten $f_n$ on the indicated intervals, merging
nearby ones and interpolating within $Ce^{-dn}$,
with bounded derivative, to obtain $f_{n,o}$ unchanged
outside the band. Put
\[
 \Delta_n=\sum_o\chi_o(f_{n,o}(H)-f_n(H)),\qquad
                              F=H+\sum_{n\ge n_0}\Delta_n .
\]
On each ball $|\Delta_n|\le Ce^{-dn}$ and
$|\dd(f_n(H)+\Delta_n)|\le C(|\dd H|+1/R)$,
while $\mathcal M_1(f_n(H)+\Delta_n)\le Ce^{bn}/R$
on $\mathcal P$. For $m\ge2$ the number of balls per
group meeting $\Pi$ is $O(e^{(3\omega+md)n}R^{2-m})$,
by \eqref{e:rank-cover} at $1/(4R)$ or volume for
larger $R$. For $m=1$ one has $1/R\le4e^{\omega n}$.
By \eqref{e:local-log} the unweighted second integral
in \eqref{e:accurate-log} costs at most
$Ce^{(2b+3\zeta)n}r^{m-2}$ per ball, the measure
version at most $Ce^{bn} r^{m-2}$. Mixed terms between
the two active layers use the sum of their squares
for the $1/R$ factors. This proves the weighted estimates.

Only balls meeting $N_1\gtrsim e^{bn}/R>1/r$ need
modification, at most $Ce^{\omega n}r^{1-m}$ per
group. Their individual contributions to
$\int_\Pi|\dd\Delta_n|$ are $O(e^{(3\zeta-d)n}r^{m-1})$
by the line variation on just the modified value bands.
The partition derivative obeys the same bound.
Hence this integral is at most $e^{-dn/2}$. Interpolate
with $\|\dd\Delta_n\|_\infty\le Ce^{(J+2)n}$ and
the sup bound to obtain both norm assertions for small
$\xi>0$, including summation over lists.
\end{proof}

In particular on a retained section if
\eqref{e:positive-row} fails at $d=|D(o)|$, then
within $d^b$ of $o$ for any fixed $b>1$ a lower target
in $Q_A^-$ has modulus at least $d^M$ on a relative
ball of radius $d^M$, for sufficiently large fixed $M$.
Either side is allowed on a line. Otherwise the uniform
first derivative bound makes $Q_A^-$ arbitrarily small
in powers of $d$ on the half ball by increasing $M$.
There $|D|\asymp d$, so \eqref{e:plateau} bounds
$W(S)$ by an arbitrarily high power. Include its derivatives
in \eqref{e:log-lift}. From a bound $d^\lambda$
on one derivative, a tangential difference of step
$d^{\lambda/2}$ and the lifts give a full derivative
bound $C d^{\lambda/2-4}$ on a slightly smaller ball.
Iterate through the order of Theorem~\ref{t:positive-row},
using inward differences at an endpoint.
\addtocontents{toc}{\protect\newpage}

\contentspart{Interfaces between final states}
\section{Flux at a change of final state}\label{s:flux}

We work first in $G$ of \eqref{e:class-squares} and
use $D>0$ locally. Its boundary inside the box may
have holes of any size. On $G$ the two vector fields
$B,C$ are tangent to the leaves of the integrable
plane $\ker S$. Their flows in the original parametrization
cannot reach the boundary in finite time. Indeed each
component of either field has bounded derivative even
near the boundary, by $|\nabla f|\le C\sqrt f$ for
a nonnegative $C^2$ function applied to its square.
A nonzero square tensor gives a regular local extension
by division of a column by the corresponding diagonal
square root. Put $w=P/Q$ and
\[
 L_f=(2+1/w)\log|S|-2\log D+(w-1/w)\log|B|,
       \qquad J_f=(2+w)\log|S|-2\log D .
\]
The first expression is the length intercept of
Section~\ref{s:lasttest}. Both are $\le C-cH$ by
\eqref{e:terminal-loss} and \eqref{e:positive-row},
and bounded below by $-C(1+H)$ by the determinants.
Equation \eqref{e:plane-transport} gives
$|B L_f|+|C J_f|\le C(1+H)$. Integrate along each
flow to prove the assertion. Any nonzero extension
therefore preserves the boundary. If an earlier
neighbouring class has the same second remainder as
$G$, the $B$ square there is nonzero, since its frequency
$-Q^2$ is leading in both classes. The same holds for
$C$ if the final first remainder agrees with either
earlier remainder. This includes an interface separated
by one ordinary subtraction.

\subsection{A modulus of continuity for spectral projections}

In any interior ball tangent to the relative boundary
the three projections $P_i=e_i\otimes\theta_i$ cannot
all have modulus $O(\sqrt{r\log\log(e^e/r)})$.
More generally, suppose the projections and the
positive speed $\Pi=p$ are H\"older with moduli
$\omega,\omega_0$ respectively. Then
\begin{equation}\label{e:projection-modulus}
 \int_1^\infty\frac{\dd t}{\Psi(t)}<\infty,\qquad
 \Psi(t)=1+t+\sum_{0\le n\le t}2^n\omega(2^{-n})
                             (\omega+\omega_0)(2^{-n}).
\end{equation}
For the indicated modulus and smooth $\Pi$ one would
have $\Psi(t)\le Ct\log(e+t)$.

With $e_i$ the dual vectors put $\beta_i=\theta_i/|\theta_i|$,
$E_i=|\theta_i|e_i$, $t_i=\log|\theta_i|$,
$\mu=(2+w+1/w,w,1/w)$, $A=\sum\mu_iP_i$ and
$h=\sum\mu_i t_i$. The functions $\beta_i,E_i$ inherit
the modulus $C\omega$ after fixing
signs near contact. Their duality bounds the absolute
unit determinant below. Thus $h=L_f+O(1)\to-\infty$,
$\sum|t_i|\le C(1+|h|)$, and first derivatives cost
at most $Ce^{C|h|}$ by \eqref{e:class-squares}.
The free momentum in volume coordinates gives
\[
 \partial_j h=\partial_k A^k_j+
 \sum_i\mu_i\left(P_i{}^k_j\partial_k\log\Pi-
                    E_i^k\partial_j\beta_{ik}\right)
                      +\sum_i\mu_i'(w)t_i\partial_j w .
\]
Indeed expand $\partial_k(\Pi A^k_j)
=\Pi\sum_i\mu_i e_i^k\partial_j\theta_{ik}$.

For $P_i\partial\log\Pi$ and $E_i\partial\beta_i$
write $f\partial g$ componentwise. The dyadic
mollifications of the functions extended by nearest
point projection give
\[
 f_{n+1}\partial g_{n+1}-f_n\partial g_n
 =\partial(f_n\delta_n g)+\delta_n f\,\partial g_{n+1}
                                      -(\partial f_n)\delta_n g .
\]
The primitives $f_n\delta_n g$ sum to a H\"older function
by interpolation between exponential decay and a derivative
bound $C2^n$. The two other terms cost the summand in
\eqref{e:projection-modulus} up to a constant. Beyond
$C_1(1+|h(x)|)$ use $C2^{-n}e^{C|h(x)|}$ instead.
Indeed $U$ stays comparable to $U(x)$ within this radius
$2^{-n}$ by its Lipschitz bound and $H\lesssim1+|h|$.
Multiplying back by $\mu_i$ therefore gives
\[
 \partial_jh=\partial_k T^k_j+F_j,\qquad
 T\in C^\alpha,\quad
 |F|\le C\Psi(C(1+|h|))+C(1+|h|)|\nabla w|
\]
for some $\alpha>0$. This permits H\"older $w$ with
$\nabla w\in L^p$, $p>3$.

Let $r_j$ be the first concentric radius at which
$|h|$ reaches $2^j$ and put $d=r_{j+1}-r_j$.
Compare the value at a maximizing point $x$ of radius
$r_{j+1}$ with an average centred at $y$ on the same
ray at radius $r_j-d$. Integrate the derivative in
$s$ of $\int\chi(z)h((1-s)x+s(y+dz))\dd z$, $0<s\le1$,
for a smooth probability kernel in the half unit ball.
Integration by parts after subtracting $T((1-s)x+sy)$
costs $Cd^\alpha s^{\alpha-1}$. The last term in $F$
costs $C2^j d^{1-3/p}s^{-3/p}\|\nabla w\|_p$ by
H\"older's inequality. Since the average has modulus
at most $2^j$ and $d\to0$, this gives
$2^j\le Cd\Psi(C2^j)$ for large $j$.
Summing the radii increments proves \eqref{e:projection-modulus}.

\subsection{The plane cut out by a disk}

On a transverse affine plane the line $\ker S$ cuts
out has even winding on any closed path where $B$ is
transverse. Rotate its unit direction to the plane
normal in the corresponding hemisphere and use the frame
lift of Section~\ref{s:inertia}. The same holds for $C$
by the homotopy through independent directions in the
leaf. Conversely, projecting $B$ onto a plane along
a direction on which $S$ is nonzero gives even winding
by rotating the normal covector instead.

A planar vector field with this parity has no periodic
orbit and crosses a simple transverse arc at most once.
Consecutive intersections would close a simple curve
with a subarc of the transversal. The relative angle
of its tangent to the field lifts continuously through
the two short corner turns, being zero on the orbit
and in one open half circle on the transverse part.
The field would have the tangent's winding $\pm1$.
For any compactly supported smooth nonnegative multiple
$V$ of this field and such an arc $\Sigma$,
\begin{equation}\label{e:one-flux}
          2\int_\Sigma |V\cdot n|\le\int|\Div V| .
\end{equation}
Indeed the flow from the part where $V\ne0$ is injective
for all real times. Its absolute Jacobian starts at
$|V\cdot n|$ and has derivative $J\Div V$. Its integral
is finite by area, as is the integral of its absolute
derivative. It tends to zero at both ends on almost
every flow line, proving the factor two.

On any prescribed disk $y=\mathrm{const}$ suppose
$h_\infty\ge h_A$ in an open rectangle. In volume
coordinates $(y,z_1,z_2)$ let $s=S(\partial_y)$,
$\beta=S_\parallel/s$ and write $p_0$ for the incident
positive speed, $\kappa=p/p_0$. On $\Omega=\{Ds\ne0\}$
put
\[
 \alpha=\frac{2w+1}{w^2-1},\quad
 \lambda=\frac{2w}{w^2-1},\quad c=\frac1{w^2-1},\quad
 g=|s|^\alpha |D|^{-\lambda}p_0^{-c},\quad V=gB^\parallel .
\]
Extend $V$ by zero. It is continuous and $W^{1,1}$,
with distributional divergence on the disk equal to
the zero extension of
\begin{align*}
 R={}&-\partial_y(g B^y)+\alpha g(\partial_y\beta)\cdot B^\parallel\\
 &+g B^y[c(\log(\kappa/w))'
          +\alpha'\log|s|-\lambda'\log|D|-c'\log p_0] .
\end{align*}
Primes refer to the ambient jets in $y$. Indeed the
pair on $\Omega$ is final, $\kappa,w$ are constant
along the disk, and \eqref{e:plane-transport} with
$B^y=-\beta\cdot B^\parallel$ gives the formula.
By interpolation of \eqref{e:terminal-loss} with the
definition, $|V_i|\le C|s D B^i|^\eta$ for small
$\eta>0$. Along coordinate lines
$\int_{0<|f|\le t}|\partial f|\le C_M t^{1-1/M}$
for $f=s,D,B^i$, by Taylor subdivision at scale
$t^{1/M}$ and piecewise monotonicity. Thus dyadic
summation controls all logarithmic derivatives against
$|V_i|$. Cutting off $|s|,|D|$ at $t$ costs
$O(t^{\eta-1/M})$ in derivative norm. This proves
the extension assertion and \eqref{e:one-flux} for
$\chi V$, $0\le\chi\le1$ compactly supported.
In particular
\[
       \|\chi V\|_1^{1+\epsilon}
                  \le C_\epsilon\int_\Omega|\chi R+V\cdot\nabla\chi| .
\]
Indeed on lines normal to axis $i$ discard where one of
$|s|,|D|,|B^i|$ is below $t$, costing $Ct^\eta$.
The remainder is covered by $O(t^{-1/M})$ transverse
intervals by the same Taylor argument with polynomial
threshold $t/2$. Apply \eqref{e:one-flux} to each,
balance the terms and take $1/(\eta M)<\epsilon$.

\subsection{Variation on every transverse leaf arc}

For a regular arc $\gamma$ in $G$ tangent to $\ker S$
and nowhere parallel to $X=B$ or, respectively, $C$,
\begin{equation}\label{e:leaf-variation}
 \int_\gamma e^{-\epsilon H}|X|\,|\dd H|
                    \le C_\epsilon(1+\operatorname{length}\gamma).
\end{equation}
On $n\le H\le n+1$, $u\le|X|\le2u$ there are
$O(n+1)$ dyadic $u$ since $|X|\gtrsim D^2$. Divide
the whole arc into pieces of length at most
$h=u e^{-\delta n}$, $0<\delta<\epsilon/4$.
At a point of the band project that piece by the $X$
flow to the perpendicular plane there. On a fixed
multiple of the $h$ ball the field is regular of size
comparable to $u$ with bounded derivative by its square.
Projection time and its differential are $O(h/u)$
and $O(1/u)$, the projection differential is bounded.
The flow preserves $G$ and $\ker S$, so the projected
arc lies on one plane integral curve. The change in
$H$ at band points is less than one, and the differential
of the change is $O((1+1/u)e^{\delta n/4})$ by
integrating $XH$ using \eqref{e:positive-row}.

On the plane approximate $U$ and $(S|_\Pi)^{\otimes2}$
by Taylor polynomials $P,Q$ to $C^1$ error $e^{-80n}$.
Use $-\dd\log P/2$ for $\dd H$. Where the tangential
derivative of $P$ is below $e^{-8n}$ the contribution
is negligible. Every other crossing lies on
\[
 P=v,\quad e^{-4n}<v<e^{-n/2},\qquad
        (R\nabla P)^t Q(R\nabla P)>e^{-40n}
\]
for the quarter turn $R$, since $|S|_\Pi\gtrsim D^4$.
Conversely these sets consist of regular transverse
pieces in $G$. There are boundedly many simple arcs
and points for each $v$ by semialgebraic decomposition.
Each is encountered at most once. Thus the variation
per piece is at most $C\int_{e^{-4n}}^{e^{-n/2}}\dd v/v+O(1)$.
Multiply by $2u$ and sum over the pieces and bands
to obtain \eqref{e:leaf-variation}.
\section{How the contracting curves meet an interface}\label{s:arcs}

The conclusions for the two contracting directions are
different when the curves are parametrized by distance.
All the time variables in this section are spatial
parameters in the box of \eqref{e:class-squares}.

\begin{theorem}\label{t:fast}
On a small regular section transverse to $Y=C/|C|$
use coordinates $u(a,\xi)$ on a compact rectangle
with $a$ along the intersections with $\ker S$.
Follow $Y$ up to arclength $d$ or first contact with
$\partial G$, with $d$ small and the curves inside the
box. For almost every $\xi$, on any interval of $a$
all of whose curves make contact, the contact position
is constant. Consequently, for almost every $\xi$
whose initial arc fits in no ball of radius $d$,
some curve survives through $d$.

In coordinates $(t,z)$ suppose $C=b(\partial_t+v)$,
$b\ge c|C|$, $|v|\le K$, on the reached set, and start
at $t=0$. For almost every $\xi$ the survival times,
truncated at $t=d$, agree on the entire arc.

Suppose the endpoints on each initial arc are separated
by at least $2Kd+r$, $r>0$. On almost every arc all
curves survive for $t<d$ and some through $d$.
For the horizontal flow $\phi_t$ there are $m_0,\kappa>0$
such that
\[
 \int \mathcal B(\xi)^\kappa\,\dd\xi<\infty,\qquad
 \mathcal B(\xi)=\sup_{a,\,0\le t<d}(d-t)^{m_0}
       (e^H+\|\dd_u\phi_t\|+\|(\dd_u\phi_t)^{-1}\|),
\]
with $\mathcal B=\infty$ upon earlier contact. In
particular the endpoints at $d$ are H\"older in $a$
on almost every arc. For any $d'<d$ and sufficiently
large fixed $N$, the parameters with a contact by $d'$
or with a contact at $d$ of order at least $N$ as a zero
of $D^2$ have upper box dimension strictly less than one.
\end{theorem}

\begin{proof}
Write $z_s=Y$, $\nu=S/|S|$ and choose the unit
$\eta\in\ker\nu$ perpendicular to $Y$ so that
\[
 z_a=pY+l\eta,\quad l>0,\quad J=|\det(Y,z_a,z_\xi)|,
                \quad q=l/J,\quad \dd\xi=q\nu
\]
on each local branch with the appropriate orientation.
Multiplicity is bounded by a compact transverse flow
box at the starting section, since successive backward
visits are separated in time. The surface area at fixed
$\xi$ is $l\dd s\dd a$. For a cutoff $m$ its gradient
times the area density is
$\sqrt{(lm_s)^2+(m_a-pm_s)^2}$. The same expression
is $|m_a z_s-m_s z_a|$. Also
$|\eta\log q|+|Y\log q|\le C|\dd\nu|$ by closedness.
Put
\[
 \sigma=\frac{w^2-1}{w^2+2w},\qquad
 A=|B\times Y|,\quad f=|S|D^{-2/(w+2)}|C|^{-\sigma}.
\]
Since $|S|=A|C|$ and $1-\sigma>2/(w+2)$,
\eqref{e:positive-row} gives $f\le Ce^{-cH}A^\sigma$
and $|\log f|\le C(1+H)$. By \eqref{e:plane-transport}
and $(\log J)_s=\Div Y$,
\begin{equation}\label{e:fast-Z}
 Z=\log q-\log f+\sigma\log J,\qquad
                    |Z_s|\le C_0(1+H+|\log J|).
\end{equation}
The variable exponents contribute derivatives of the
speeds times logarithms of the factors.

We specify the integration bounds used below. On
$H\le n+4$, for any small fixed $\delta>0$ the spatial
integral of $1+|\dd Y|+|\dd\nu|+|\dd H|$ is at most
$Ce^{\delta n}$. On $|YH|\le3$ the same bound holds
for the first derivatives of $YH$ and the absolute
wedges of $\dd(YH)$ or $\dd Y_i$ with $\dd H$.
Indeed on layer $j\le H<j+1$ use Taylor polynomials
for the square tensors on cubes of side $e^{-\delta j/8}$,
retaining $C^2$ accuracy $e^{-Cj}$ with $C$ larger
than all fixed denominator losses. Recover unit vectors
from a largest diagonal component. On lines or coordinate
two-planes integrate the absolute derivatives or minors
by the area formula with bounded regular multiplicity,
since the bounded functions after substitution are
semialgebraic of fixed complexity. For the logarithm
use $e^{2j}U$ on the layer. This costs a constant
per section per cube. The same proof applies in a
fixed cone to horizontal unit rows and slopes. On
a horizontal disk of radius $r\le1$ it gives
\begin{equation}\label{e:slice-BV}
 \int_{G\cap B_r}e^{-\delta H}
   (1+|\dd_z H|+|\dd_z\widehat X|+|\dd_z\beta|)\,\dd z\le C r ,
\end{equation}
where $X=B$ or $C$ is transverse in a fixed cone and
$\beta$ is the unit horizontal restriction of $S$.
Restrict the integral to the cone. On each coordinate
line there are $O(1+r e^{\delta j/8})$ pieces in the
Taylor subdivision, then integrate in the other coordinate.

Stop provisionally at $H=n+4$ or $|\log q|=K_0 n+2$.
By \eqref{e:fast-Z}, for $K_0$ large and then $d$ small,
$|\log J|\le C(1+K_0)n$ and
\[
                   l\le e^{\delta n-cH}A^\sigma J^{1-\sigma}
\]
for large $n$. Let $\psi$ decrease smoothly from one to
zero on $[0,1]$, constant elsewhere. For some constant
vector $|\lambda|\le1$, writing $F_\lambda=H+\lambda\cdot z$
in a unit box, the cutoff
\[
 m=\psi(\max_{[0,s]} F_\lambda-n)
                  \psi(\max_{[0,s]}|\log q|-K_0 n)
\]
extended by zero satisfies
\begin{equation}\label{e:ribbon}
       \int(l|m_s|+|m_a-pm_s|)\,\dd s\,\dd a\,\dd\xi\le e^{-c_1 n}.
\end{equation}
Here and below a past maximum is differentiated at an
attaining time by two-sided comparison at differentiability
points. At the current time the combination in
\eqref{e:ribbon} uses only $l$ times the $Y,\eta$
derivatives. At an interior past time the longitudinal
derivative vanishes and again only $l$ times the transverse
derivative enters, now at that past point.

For $\log q\ge K_0 n$ the identity
$\sigma\log l=\log f+Z-(1-\sigma)\log q$ absorbs
the entire static derivative cost $e^{Cn}$.
For $\log q\le-K_0 n$ use $l\le e^{-K_0 n}J$ and
$\int\sup_s J\,\dd a\,\dd\xi\le Ce^{\delta n}$
up to provisional stopping, by integrating $|J_s|$
and changing variables. For a current maximum of
$F_\lambda$, $H=n+O(1)$ and the cost is bounded by
$Ce^{\delta n-cn}(J+A)(1+|YH|+|\eta H|)$.
Use the spatial bounds for $J$. For $A$ use
$A|\eta H|\le |BH|+|B|\,|YH|$,
\eqref{e:positive-row} and \eqref{e:leaf-variation}
along each curve.

At a past maximum $YH=-\lambda\cdot Y$ so the $A$
term is bounded pointwise after the same exponential
gain. For the $J$ term sum over all stationary candidates
and average over $\lambda$. Where $|Y_i|\ge1/\sqrt3$,
solve for $\lambda_i$ at stationarity holding the other
components fixed. The one-dimensional area formula in
$s$ costs $|Y(YF_\lambda)|/|Y_i|$. Changing variables
by $J$, the integral needed on $|YH|\le1$ is bounded
by the spatial integral of
\[
        C\left(|Y(YH)|+\sum_i|Y(Y_i)|\right)(1+|\dd H|).
\]
Use $|Yg||\dd H|\le|\dd g\wedge\dd H|+|\dd g|$ there.
This proves \eqref{e:ribbon} by choosing $\delta$ small.
The cutoff is locally Lipschitz since it vanishes before
each provisional stop.

By Fubini and coarea, for almost every $\xi$ and every
large $n$ some level between $1/4$ and $3/4$ bounds a
region containing the base and eventually every compact
surviving subset. Its interior boundary has total length
$\le e^{-c_1 n/3}$ counted in the parameter surface,
and its closure has $H<n+3$. On an interval all of
whose curves stop, differentiate
$u+\int_0^d m z_s\dd s$ in $a$ and integrate by parts.
The terminal term vanishes and the remaining integral
is that of $m_a z_s-m_s z_a$. By \eqref{e:ribbon}
the variation tends to zero. The pointwise limit is
the contact position.

\smallskip
\noindent\textit{A fixed direction of projection.}
Now use $t$ as parameter, $J=\det\dd_u\phi_t$,
$l=|\dd_u\phi_t e|$ for the initial unit leaf tangent
$e$, $\dd_z\xi=q\beta$ with $q=q_0 l/J$.
The same equations hold with horizontal $S$, $b$ in
place of $|C|$, and fixed initial factors. In particular
$\partial_a\phi_t$ is horizontal of length comparable
to $l$. Use the following cutoff to retain a bound on
the full differential. Put $M=(\log q-K_1 H)^+$ and
\begin{gather*}
 \chi_n=\exp\left(-D_0\int_0^t((H-n)^++(M-n)^+)\dd s\right),
 \\ m_n=\chi_n\psi(\max_{s\le t}(H+\lambda_n s)-n).
\end{gather*}
For $K_1$ large then $D_0$ large, some $\lambda_n\in[1,2]$
gives
\begin{equation}\label{e:strip-cut}
         \int(l|\dot m_n|+|\partial_a m_n|)\,\dd t\,\dd u
                                                     \le Ce^{-c_2 n}.
\end{equation}
Here are the changes in the estimate. Put
$\sigma_*=\inf\sigma$,
$\mathcal J=\exp(C_2\int_0^d\log^+J\,\dd t)$,
$\mathcal A=1+\sup e^{-\delta H}J$, counting surviving
times only. Then
$\int(\mathcal J^{1/\sigma_*}+\mathcal A)\dd u\le C$
by Jensen for small $d$, and differentiation of
$Je^{-\delta H}$ followed by spatial integration.
Where $Z\ge0$, \eqref{e:fast-Z} bounds $\dot Z$ above by
$C(1+H+M+\log^+J)$ by solving for the negative part
of $\log J$. Hence for sufficiently large $C_2$
\[
 \chi_n l\le Ce^{C_3nd}\mathcal J e^{-cH}A^\sigma J^{1-\sigma},
 \quad
 \one_{\{M>n\}}\chi_n l(1+M+e^{C_0H})
                  \le Ce^{-c_3n}\mathcal J^{1/\sigma_*}.
\]
For the second bound solve for $\log l$ in terms of
$Z,\log q$ as above and take $K_1$ to absorb $C_0$,
where $|\partial_a M|\le Cl e^{C_0H}$ by closedness of
$q\beta$. The first bound on $H>n-2$ splits by Young's
inequality into the $J$ term and the $A\mathcal J^{1/\sigma_*}$
term, with the exponential gain. Apply the preceding
current and past maximum estimates, now using
$XH=-\lambda_n$ at past stationary points for
$X=\partial_t+v$, and \eqref{e:leaf-variation} for the
term integrated on individual curves. For the accumulated
derivative use $\chi_n(t)\le\chi_n(s)$ for $s\le t$.
This proves \eqref{e:strip-cut}.

Thus $\int_0^d\operatorname{Var}_a m_n(t)\dd t\to0$
on almost every arc. The pointwise limit is the survival
indicator, so all truncated times agree. Integration
by parts for $u+\int_0^t m_n^2\dot\phi_s\dd s$, whose
displacement is at most $Kd$, gives under the separation
assumption
\[
 r\le C\int m_n(t)^2l(t)\dd a+B_n(\xi),\qquad
                           \int B_n\dd\xi\le Ce^{-c_2 n}.
\]
This proves survival through $d$ somewhere. For small
$\zeta>0$ take $C_3d<\zeta/10$. Off a set of $\xi$
of length $\le Ce^{-c_4n}$ we have $B_n<r/2$,
$\int_0^d\operatorname{Var}_a m_n\le e^{-2\zeta n}$
and $\int(\mathcal J^{1/\sigma_*}+\mathcal A)\dd a\le e^{\zeta n/10}$.
Put $d_n=d-e^{-\zeta n}$. At some $d_n<t<d$ the
variation is at most $e^{-\zeta n}$. Young's inequality gives
$\int m_n l\,\dd a\le Ce^{\zeta n/5}$.
The square in the lower bound forces
$\max m_n\gtrsim r e^{-\zeta n/5}$. Thus
$m_n\ge e^{-\zeta n}$ and $H<n+1$ on the entire arc
up to $d_n$, by monotonicity.

On $M>n$ the variation in $a$ of $M$ at each such time
is $o(1)$ by the second bound for $\chi_n l$. If $M>n+1$
anywhere then the whole arc has $M>n$ and length $o(1)$,
contradicting separation. Thus $q\le e^{Cn}$.
Since $\int J\dd a\le e^{Cn}$, $\int l\dd a\gtrsim r$
and $|\partial_a(1/q)|\le Ce^{Cn}J$ by closedness,
also $q^{-1}\le e^{Cn}$. Equation \eqref{e:fast-Z}
gives $|\log J|+|\log l|\le Cn$. In the moving horizontal
frame along the unit leaf tangent the differential is
upper triangular with diagonal $l,J/l$ and upper entry
$p$, where $|(p/l)^{\cdot}|\le2|\partial_z v|J/l^2$
by the variational equation. Hence both matrix norms
are bounded by $e^{Cn}$ up to $d_n$. Off a set of
length $O(e^{-c_4n})$ these bounds hold at every
index $j\ge n$. Taking $m_0>C/\zeta$ and using the
bound at $j$ on $[d_{j-1},d_j]$ gives
$\mathcal B\le Ce^{Cn}$, proving the integral estimate.
The endpoint modulus follows by stopping a time
$|a-a'|^{1/(m_0+1)}$ before $d$ and using bounded speed.

The curves through $d_n$ survive perturbations of the
initial coordinates of size $e^{-C'n}$ for $C'$ large,
with $H<n+2$. Indeed the propagators cost $e^{2Cn}$ and
second derivatives of the slope on tubes of radius
$e^{-C''n}$ cost $e^{C''n}$ by the square bounds.
Variation of constants absorbs the quadratic remainder.
For large $n$ this excludes contact by $d'<d_n$.
It also excludes contact at $d$ of order at least $N$
if $N\zeta>3$, since then $D^2(d_n)\le Ce^{-N\zeta n}$
by Taylor's formula and bounded speed. Thus the
$e^{-C'n}$ neighbourhood of the stated set has
length $O(e^{-c_4n})$.
\end{proof}
\section{First contact in the slow direction}\label{s:slowarcs}

Write $B=bX$, $X=\partial_t+v$, $b\ge c_0|B|$,
$|v|\le K$ up to first contact on a small interval
$0\le t\le d$. Use the same initial parametrization
$u(a,\xi)$ and horizontal flow $\phi_t$ as above.
Let $T$ be the first time of contact, capped at $d$.
Transport $\xi$, with $\dd_z\xi=q\beta$ and $\eta$
the horizontal unit leaf tangent. Write $J=\det\dd_u\phi_t$
and $l=|\partial_a\phi_t|\asymp qJ$.
The slow version of \eqref{e:fast-Z} is
\begin{equation}\label{e:slow-Z}
 \begin{gathered}
 k=(w^2-1)/(2w+1),\quad f=|S_{\rm hor}|D^{-2w/(2w+1)}b^k,\qquad
                  -C(1+H)\le\log f\le C-cH,\\
 \log q=\log f+k\log J+Z,\qquad
                       |\dot Z|\le C_0(1+H+|\log J|).
 \end{gathered}
\end{equation}
Here one uses \eqref{e:terminal-loss}. Choose small
$\sigma,\delta>0$ with $8\sigma<c$ and
$(1+k_+)\delta<\sigma$ for $k_+=\sup k$. Put
\[
 P=\log q+2\sigma H,\quad R=-\log q-\sigma H,\quad
                    A(t)=1+\sup_{s\le t}Je^{-\delta H}.
\]
A star denotes a supremum before contact.
As in Theorem~\ref{t:fast}, $A^*$ is integrable over
the initial section. For any $\tau>0$, taking $d$
small, \eqref{e:slow-Z} gives while $R\le m+1$
through time $t$
\begin{equation}\label{e:slow-high}
       P(t)\le C_{{\rm in},m}+(k_++\tau)\log A(t)-cH(t)/2 .
\end{equation}
Indeed $\log^+J\le\log A+\delta H$ gives
$H+|\log J|\le C(1+m+|Z|+\log A(t))$ up to $t$.
Gronwall gives $|Z(t)|\le C_{{\rm in},m}+\tau\log A(t)$.

\begin{proposition}\label{p:slow-contact}
For almost every $\xi$ the set $P^*<\infty$ is open on
the arc. The contact time and position are constant on
each interval with $R^*=\infty$. Write $E_j$ for the
contacts with $R^*\le j$ and $k_*$ for the value of
$k$ at contact. For every $k_0>0$,
\[
 \dim_P\bigcup_j(E_j\cap\{k_*\le k_0\})
                           \le\frac{k_0}{1+k_0},
 \qquad \sup_{s\le t} Je^{-\delta H}\ge c_j e^{c' H(t)}
                                                 \quad\text{on }E_j .
\]
On an interval consisting of contacts, every component
of the complement of $E_j$ has initial diameter at most
$2Kd+C_\xi e^{-j/2}$. Thus such an interval of diameter
greater than $2Kd$ must include curves with the displayed
area expansion.
\end{proposition}

\begin{proof}
Put $\omega=\beta\cdot(\dd z-v\dd t)$. Then
$\dd\log q\wedge\omega=-\dd\omega$ and
$X\log q=-\beta^t(\partial_z v)\beta$. For $W=P,R$
write $\Lambda_W=XW$. On a layer $n\le H<n+1$ the
integrals of
\[
 1+|\dd v|+|\dd H|+|\dd\beta|,\quad
 |(\dd P\wedge\dd R)(X,\eta)|,\quad
              \one_{\{|\Lambda_W|\le2\}}|X\Lambda_W|\,|\eta W|
\]
over the surviving image are $O(e^{\alpha n})$ for any
small fixed $\alpha>0$. Use the static area estimates
in Theorem~\ref{t:fast}. Indeed wedging any one-form
against $\dd\log q$ on $(X,\eta)$ is, up to sign,
wedging it against $-\dd\omega$ on $(X,\eta,\beta^\sharp)$.
For the last integrand use
$|(\dd\Lambda_W\wedge\dd W)(X,\eta)|+2|\dd\Lambda_W|$.

Take $\lambda,\mu\in[1,2]$ and the cutoff $\psi$ of
Theorem~\ref{t:fast}. For large integer thresholds define
\[
 p_L=\psi(\max_{s\le t}(P(s)+\lambda s)-L),\quad
 r_m=\psi(\max_{s\le t}(R(s)+\mu s)-m),\quad
 g=1+\int_0^T r_m\dot p_L\,\dd t .
\]
Since $P+R=\sigma H\to\infty$ at contact, at least one
cutoff vanishes locally before then. Thus $g$ is locally
Lipschitz by monotonicity and integration by parts, with
\[
 \partial_a g=\int_0^T(\partial_a r_m\dot p_L-
 \partial_a p_L\dot r_m)\dd t+
       \one_{\{\text{survival through }d\}}r_m(d)\partial_a p_L(d).
\]
A stationary past maximum for $W$ contributes at most the sum of
$C l|\eta W|$ at stationary candidates in its band.
The integrals of these sums in initial area and the
corresponding perturbation parameter are $O(e^L)$
and $O(e^{-m})$ respectively. Apply the one-dimensional
area formula to $\Lambda_W$, use $l\asymp qJ$ with
$q\le Ce^{L-2\sigma H}$ or $Ce^{-m-\sigma H}$, and
sum the preceding layer bounds. The time variation of
the other cutoff costs at most one. When both maxima
are current the two terms combine to a wedge, with
integral $O(e^{-m})$ by the same bounds. In the
endpoint term the current maximum costs at most
$Ce^L J e^{-2\sigma H}(|\dd_z\beta|+|\dd_z H|)$
by closedness. Its integral is $O(e^L)$ by
\eqref{e:slice-BV}. Thus the derivative of $g$ is
dominated by an integrable bound independent of $m$
plus terms summable in $m$.
For fixed $L$ the limit as $m\to\infty$ is the cutoff
of the supremum of $P+\lambda t$. It is absolutely
continuous on almost every arc, giving openness by
taking all $L$.

Where $R^*>m+1$, the map
$(0,u)+\int_0^T r_m(1,v)\dd t$ has $a$ derivative
bounded by $\int(l|\dot r_m|+C|\partial_a r_m|)\dd t$.
The same current and past estimates bound its integral
averaged over $\mu$ by $Ce^{-m}$. Thus on almost every
arc for a suitable $\mu$ the variation summed over
these intervals is $\le C_\xi e^{-m/2}$. Displacement
and passage to the limit prove both contact assertions.

On $E_j$ we have $P\ge\sigma H-j$, giving the area
bound by \eqref{e:slow-high}. For fixed $m>j+2$,
$g=0$ on $E_j$, and $g<1$ requires $P\ge L-1$
before $R$ has exceeded $m+1$. By \eqref{e:slow-high}
and integrability its area is $O_m(e^{-L/(k_++\tau)})$.
Intervals of $\{g<1/2\}$ meeting $E_j$ number at most
$1+2\int|\partial_a g|\dd a$ on each arc. Put
$r_L=\exp[-L(1+1/(k_++\tau))]$. Covering these
intervals at scale $r_L$ costs their number plus
their total length divided by $r_L$, with integral
$O_m(e^L)$ over $\xi,\lambda,\mu$. Thus almost surely
the cost is at most $L^2e^L$ for all large $L$. The
upper box dimension of $E_j$ on a short interval is
at most $(k_++\tau)/(1+k_++\tau)$.

Apply this estimate also from rational intermediate
times up to rational end times or $d$, on compact
rectangles of initial parameters surviving to the new
start. The original $\xi$ is still a leaf coordinate
there, so $q$ is unchanged, and resetting $J$ costs a
bounded factor. Each contact with $k_*\le k_0$ is
covered by such a choice with $k_+\le k_0+\tau$ on
the remaining short segment throughout the rectangle,
by continuity of $k$ and bounded speed. The interval
can be as short as required in \eqref{e:slow-high}.
Countably many choices suffice. Use countable stability
of packing dimension, take rational $\tau\downarrow0$
and then approximate $k_0$ from above.
\end{proof}

\subsection{Across the initial arcs}

Let $E_N$ now denote contacts with $j^{N-1}U=0$, and
$E_\Gamma$ contacts on a given Lipschitz curve
$z=\Gamma(t)$. There is $\lambda>0$ independent of
$N$ such that, with $M_N=\lambda N/2$ and
$M_\Gamma=1+\lambda/2$, on almost every line of fixed
$a$ and at almost every $\xi$ in either set
\[
        T(\xi)-\inf_{|\xi'-\xi|\le r}T(\xi')\ge r^\alpha
                  \quad(\alpha>1/M_E,\ r\text{ sufficiently small}).
\]
Thus finite $p$-variation with $1\le p<M_E$ on the
line implies a null set of such contacts.

Indeed for an interval $I$ surviving to $t$, the image
of $I$ is a simple transverse arc. Apply
\eqref{e:one-flux} to $e^{-\sigma H}\eta$ with cutoffs
on the doubled horizontal disk, a wider transverse
cone and $H\le n+1$. By \eqref{e:slice-BV} and passage
to the limit,
$\int_{I\cap\{\phi_t\in B_r\}}e^R\dd\xi\le Cr$.
On $A^*\le L$, \eqref{e:slow-Z} gives
$(2c/3)H+k\log^-J\le C_L+R+|Z|$ and
$|Z(t)|\le C_L+C_1\int_0^t R^+\dd s$.
Choose $\theta>0$ small, $\lambda=(1-\theta)2c/3$
with $\theta<\lambda/2$, and $(1-\theta)C_1d\le\theta$.
Jensen and H\"older give
\[
 \int_{I\cap\{\phi_t\in B_r,A^*\le L\}} e^{\lambda H}\dd\xi
 \le C_L r^{1-\theta}
\]
by bounding the integrand by
$C_L e^{(1-\theta)R}(1+d^{-1}\int_0^t e^{R^+}\dd s)^\theta$.
Take $t=\inf_I T-h$. At contacts with $T<\inf_I T+h$
one has $U(t)\le Ch^N$ in the first case. In the
second the current points lie in a disk of radius $Ch$
and $D(t)\le Ch$ by nonnegativity of $U$.
Hence the length in either set with $A^*\le L$ is
at most $C_L h^{M_E}$. Apply this on all dyadic
intervals of length $2^{-j}$ with $h=2^{-j\alpha'}$
for $1/M_E<\alpha'<\alpha$ and sum. A positive measure
set with a common starting scale would give $c/r$
disjoint intervals of variation at least $r^{\alpha p}$
in power $p$. Choose $\alpha p<1$ to conclude.
\section{The extent of a terminal leaf}\label{s:leaves}

\begin{theorem}\label{t:terminal-leaf}
In volume coordinates $(t,x,y)$ suppose throughout $G$
\begin{equation}\label{e:separate-cones}
 X=B/B^t=(1,v,v_1),\qquad Y=C/C^x=(h,1,h_1),\qquad
                   |v|,|v_1|,|h|,|h_1|\le1/100 .
\end{equation}
There is a fixed $R>0$ on a compact inner box such that
on every vertical line, translated to $(t,x)=(0,0)$,
almost every point $(0,0,\xi)\in G$ lies on a graph
$y=u(t,x,\xi)$ in $G$ tangent to $\ker S$ on the
entire square $|t|,|x|\le R$. The parameters giving
closed graphs form an open set there and $u_\xi>0$.
Write $\mathcal U(\xi)=\sup_{|t|,|x|\le R}
(e^H+u_\xi+u_\xi^{-1})$, infinite if there is no such
graph. For every $\epsilon>0$ there is $\kappa>0$
with a uniform bound
\begin{equation}\label{e:graph-height}
 \int_{\{\xi:(0,0,\xi)\in G\}} e^{-\epsilon H(0,0,\xi)}
                     \mathcal U(\xi)^\kappa\,\dd\xi\le C_\epsilon .
\end{equation}
The exceptional set on any compact subinterval in $G$
has upper box dimension strictly less than one.
Every point of $\overline G$ lies on a Lipschitz graph
of this size in $\overline G$, tangent wherever it
enters $G$. Continuous distinct limiting directions
give $C^1$ graphs.
\end{theorem}

We prove this together with the result for finite waits
in Section~\ref{s:finitesheets}. The proof constructs
the graph by sweeping one slow arc with fast curves.
The transverse derivative $u_\xi$ then controls how
much of the initial line can approach the boundary.

\subsection{A condition at a single contact}

Let a leaf $\Sigma$ be a bounded slope graph on an
open disk, meeting the relative boundary at a point
$z$ of the rim. If the contracting lines have distinct
limits there, then with $\beta=S/|S|$, $n=\beta^\sharp$,
\begin{equation}\label{e:normal-failure}
 \lim_{\rho\downarrow0}
      \|\iota_n\dd\beta\|_{L^{2,\infty}(\Sigma\cap B_\rho(z))}>0 .
\end{equation}
Here $\|f\|_{L^{2,\infty}}=\sup_{\lambda>0}
\lambda|\{|f|>\lambda\}|^{1/2}$ uses leaf area.
In particular $\iota_n\dd\beta$ fails to be square
integrable near contact.
Under continuity and separation on the closure and
local square integrability up to the rim on each graph,
every leaf extends to a uniform size and the boundary
itself is covered by such graphs.

Here is a proof including the estimate at an isolated
contact. Translate the rows by their null velocity
to make their determinant $p=PQ$. This preserves
momentum by the free scalar constraint and leaves $L_f$
unchanged. Write $\theta_1=h\beta$, $\Delta=w-1/w$,
$a=(w+2)/\Delta$, $\dd\log c_3=\dd w/\Delta$,
$\dd\log c_2=-\dd(1/w)/\Delta$, and
\[
        U_1=p c_3 h^{-a}e_2,\qquad V_1=p c_2 h^{a-1}e_3 .
\]
By \eqref{e:plane-transport} and subtraction of the
normal derivative from the divergence,
\begin{align*}
 \Div_{\rm leaf} U_1&=(a-1)\dd\beta(U_1,n)-(\log h) U_1a,\\
 \Div_{\rm leaf} V_1&=-a\dd\beta(V_1,n)+(\log h)V_1a .
\end{align*}
Also $|U_1\times V_1|=p c_2c_3$,
$\log|V_1|=L_f/\Delta+O(1)$,
$|\log h|\le C(1+L_f^-)$. By \eqref{e:terminal-loss}
and the Lipschitz bound for the original determinant
we have $|U_1|\ge c|x-z|^{-\lambda}$ near contact
$z$ for a fixed $\lambda>0$. Project the two fields
to the base disk multiplying by the graph area density.
After a fixed linear change and constant rescaling,
on a small tangent disk they are $u(1,a_1),v(b_1,1)$,
where $u\ge1,v>0$ and
$|a_1|+|b_1|+|uv-1|\le\epsilon^2$ for arbitrarily
small $\epsilon$. The derivative of $w$ is bounded
by \eqref{e:class-squares}. Thus the relative
divergences are bounded by $g+C\log u$ with
$g=C(1+|\iota_n\dd\beta|)$. If \eqref{e:normal-failure}
fails we may make $\|g\|_{L^{2,\infty}}$ arbitrarily
small by shrinking the disk.

We show that these bounds require $\lambda\le C\epsilon^2$.
Work in a smaller concentric disk $\Omega$ of radius
$R$ and put $D_0=1+\log(1+\int_\Omega u)$. For squares
of half side $r$ with $64Q\subset\Omega$ and
$D_0 r\le\delta$ for small $\delta$, we claim
$\bar u_Q\bar v_Q\le1+40\epsilon^2$.
Indeed on any square where this holds also on dyadic
descendants, for $\rho=u,v$,
$\av_Q|\rho/\bar\rho_Q-1|\le C\epsilon$ by
Cauchy--Schwarz and $uv\ge1-\epsilon^2$.
Also $\av_Q\rho^3\le C\bar\rho_Q^3$ by iterating
on maximal dyadic subboxes of mean greater than twice
the parent mean. Their area fraction is $O(\epsilon)$
and means increase at most eightfold per generation.
By integrating distribution functions,
$(\av_Q g^{3/2})^{2/3}\le C r^{-1}\|g\|_{L^{2,\infty}}$
and $\av_Q(\log^+(u/\bar u_Q))^{3/2}\le C$.

For a failing square of radius less than $3/2$ times
the infimum of failing radii, cover $4Q$ by overlapping
half-size squares. This infimum is positive by
compactness in the original disk. The smaller squares
and their descendants satisfy the estimate, and the
means on the cover are comparable by overlap.
H\"older's inequality gives
\[
 r\int_{4Q}(g+C\log u)\rho
 \le C'(\|g\|_{L^{2,\infty}}+\delta+r\log(1/r))
                    \int_Q\rho\le\epsilon^2\int_Q\rho ,
\]
using $\log\bar u\le D_0+C+2\log(1/r)$, first choosing
$\delta$ and then the initial disk small. Take two
transverse coordinate segments in $Q$ of flux at
least $2r\bar u_Q,2r\bar v_Q$. Transport each flux
along its curves subtracting the integrated absolute
divergence times the transverse Jacobian, retaining
the positive part. The loss is at most the integral
over $4Q$. Each pair crosses once in $(1+3\epsilon^2)Q$
by the slope bounds. Changing from initial parameters
to the intersection point bounds the product of
retained masses by $\int_{(1+3\epsilon^2)Q}uv(1-a_1b_1)$,
since the determinant of the two directions is
$1-a_1 b_1$. Thus
$(1-2\epsilon^2)^2\bar u_Q\bar v_Q\le
(1+3\epsilon^2)^2(1+\epsilon^2)(1+\epsilon^4)$,
a contradiction.

On a unit rescaling the sum of the two normalized
fields' principal components differs from two in
$L^1$ by $O(\epsilon^2)$ by the arithmetic mean bound
and its exact average. The divergence equations now
bound testing $u/\bar u_Q$ against either coordinate
derivative of a compactly supported function by
$C\epsilon^2$ times its $C^1$ norm. This holds for
any mean-zero test by taking a primitive in the first
variable after subtracting its first marginal times
a fixed smooth probability kernel, then integrating
the marginal in the other variable.

Let $s(x)=\min(d(x)/128,\delta/D_0)$ with
$d(x)=R-|x|$. Smooth averages $m(x)$ of $u$
at this scale with a fixed positive central kernel
supported in the quarter disk have log difference
$\le C\epsilon^2$ within $s(x)/4$ by the test just
proved. Taking radial steps of length $s/4$ yields
\[
 \log m(x)\le\log m(0)+C\epsilon^2(1+\log(R/d(x)))
                   +C\epsilon^2 D_0 R/\delta .
\]
The last term is at most $D_0/2$ on sufficiently
small disks. Since $\int u\le C\int m$ by Fubini
on $|x-y|<s(y)/16$, exponentiation and integration
give $D_0\le C+D_0/2$ uniformly up to the original
radius. Take $d(x)=|x-z|/2$ on the radius to contact
to obtain $\lambda\le C\epsilon^2$. This proves
\eqref{e:normal-failure}. For the last assertion extend
a graph on a maximal concentric disk. Every boundary
contact is excluded and a compact interior rim admits
continuation by uniqueness. A limiting graph through
a boundary point cannot enter $G$, by applying the same
contact argument on an interior tangent disk.
\contentspart{The spatial extent of a finite Kasner interval}
\section{A two-dimensional region from a single finite wait}\label{s:finitesheets}

For a long but finite wait, the plane of the contracting
fields need only be approximately integrable. The next
estimate uses both components of the momentum constraint
to propagate an entire surface with a lower bound on
the volume coefficient. The surface initially belongs
to the extended fields of Theorem~\ref{t:levels}.
We return to actual records in Section~\ref{s:components}.

\begin{theorem}\label{t:finite-sheet}
Let $0<\alpha<\beta$, $s^\beta\le d\le s^\alpha$.
Use volume coordinates centred at a prescribed label
$o$, allowing bounded linear changes with bounded
inverses. For any sufficiently large $p$ there is
$P_*>1$ such that, given $l>0$, at a sufficiently high
fixed order the conditions
\[
 |D(o)|\ge s,\qquad Q_A^-(o)+|j^J W(S)(o)|\le s^M
\]
with $J,M$ large suffice for the following conclusion.
Assume \eqref{e:separate-cones} on the component
containing $o$ of $|D|>s^{2P_*}$ in the box of half
width $20d$. There is a graph
\[
 y=u(t,x),\qquad |t|,|x|\le d/2,\qquad
 |u_t|,|u_x|\le1/40,\qquad |D(t,x,u)|\ge s^{P_*},
\]
through a point of $t=0$ within $s^p$ of $o$.
Its tangent planes differ from $\operatorname{span}(B,C)$
by at most $s^l$. In fact such graphs pass through all
but a fraction $O(s^p)$ of the initial square
$t=0$, $|x|,|y|\le s^{2p}$.
\end{theorem}

\begin{proof}
Normalize $|D|\le1$ by a fixed constant in the definition
of $H$. Use $n=2\log(1/s)$, $M_1=L n$, $N=K M_1$,
$P_*=3KL$ with $L,K$ sufficiently large in that order.
Work on the component of $H<2N$ through $o$. We will
obtain the graph through all but area $e^{-j_0 n}$
of $|a|,|\xi|\le e^{-pn}$ on $t=0$, for any fixed
$j_0>2p$ chosen before $L$. Take $j_0=3p$ for the
stated fraction. For fixed $a$ the graphs are disjoint.

\smallskip
\noindent\textit{The static estimates.}
Write $\mathcal S=C\times B$, $R=|\mathcal S_y|$,
$\omega=\mathcal S/\mathcal S_y=\dd y-P\dd t-Q\dd x$,
$X=B/B^t$, $Y=C/C^x$. For $V=X,Y$ respectively take
$b_V=|B^t|,|C^x|$ and the corresponding $m_V,k_V,\mu_V$
of \eqref{e:plane-transport}. With $g_V=(\lie_V\omega)(\partial_y)$
and $f_V=R|D|^{-m_V} b_V^{k_V}$ we have
\begin{equation}\label{e:finite-Lie}
\begin{aligned}
 \|\lie_V\omega-g_V\omega\|_{C^1}&\le e^{-EN},\\
 g_V+V\log R&=m_V V\log|D|-k_V(V\log b_V+\Div V)+e_V,\\
 |e_V|+|\dd m_V|+|\dd k_V|&\le e^{\alpha n/4},\\
 |\log b_V|+|\log R|&\le C(1+H),\\
 f_X&\le Ce^{-cH},\qquad f_Y\le Ce^{-cH}|B|^\sigma,
                  \quad \sigma=-k_Y\in[c,1-c].
\end{aligned}
\end{equation}
Here $E$ can be taken large after $K,L$, and $c>0$
precedes them. Indeed at $o$ the determinant identities,
$\mathcal S=S$, $W(S)=0$ and the cleared equations
\eqref{e:plane-transport} hold in any fixed finite jets
to arbitrarily high powers of $s$ by \eqref{e:plateau}
and \eqref{e:two-momenta}. Taylor expansion through
order $q>r+(R_1+2)/\alpha$ gives accuracy $s^{R_1}$
in $C^r$ throughout the box. The extended pair $Az$
and speed denominators cost only powers of $n$.
Thus $|\mathcal S|\gtrsim D^4$, $|B|,|C|\gtrsim D^2$
by the determinant identities. Division gives the first
three lines, with $e_V=(1-m_V)V\log\mu_V+O(e^{-N})$.

For any fixed $r$ and small $\delta>0$,
\[
        |j^r(\mathcal S/D)|+|j^r(BH)|+|j^r(CH)|\le e^{\delta n/20}.
\]
Indeed for each quotient $f/D$ take a Taylor polynomial
$T$ of sufficiently high order at $o$. By
\eqref{e:positive-row} its coefficients cost an arbitrarily
small power of $1/|D(o)|$. Taylor expand $f-DT$ to the
same order and divide back, absorbing $|D|^{-r-1}$ by
the choice of degree. This works also when the segment
between the points passes through zeros. In particular
$|\mathcal S|\le C |D|^{1-\delta'}$ for any fixed small
$\delta'>0$. Use the coefficient bound when
$|D|\le2|D(o)|$, otherwise $|D|\le Cs^\alpha$ by the
first derivative bound. Since $m_X<1$ and $m_Y<1-\sigma$,
the last line of \eqref{e:finite-Lie} follows.

On $H\le N+4$ the spatial variation estimates of
Theorem~\ref{t:fast} cost $e^{\delta n}$, with planar
variation $\le \rho e^{\delta n}$ on any affine disk
of radius $\rho$ using in-plane derivatives. Use boxes
of side $e^{-\delta n/10}$ with Taylor errors $e^{-C N}$
through two derivatives. Moreover there is $F$ with
\begin{equation}\label{e:finite-measure}
 |F-H|\le1,\qquad \int_{H\le N+4}|XF|\dd\mu\le e^n
                  \quad\text{if }\mu(B_\rho)\le\rho^2
\end{equation}
in the inner box of half width $10d$, restricted to our
component. To apply the proof of Theorem~\ref{t:accurate-log}
there, only the slow direction is needed. At a point
with $|XH|>e^{n/4}$ we have $e^{-2N}\le D'=|D|\le e^{-n/5}$.
Use $b<n/(20N)$ in \eqref{e:second-gradient} with $D'$
as scale. Its proof uses the momentum and row estimates
only at the point, available above to accuracy $(D')^{400}$
and with the quotient square jet bounded by $(D')^{-1}$.
The Taylor segment may leave this small box since the
static extensions are defined on a fixed larger box.
The list without the twist rows therefore gives, after
lowering its truncation to $e^{-J_0 n}$ with $J_0$ fixed
large, the implication
\[
 |XH|>e^{n/4}(1+\sigma_2(\mathcal L))
 \ \Longrightarrow\
 |\dd H(v)|\le e^{-\rho_0 n}|\mathcal L v|+
                                      2\sigma_2(\mathcal L)|v|
\]
for this normalized list $\mathcal L$ and $\rho_0>0$.
Decreasing the truncation only increases both norms.
Use the same construction on balls of radius
$e^{-\delta' n}R$ as in \eqref{e:accurate-log} with
$\delta'\ll\rho_0$, flattening the exceptional values
throughout the range $1\le H\le N+4$. The variation
on each selected polynomial path is
$O((1+N)e^{-\rho_0 n}+e^{-\delta'n})$. There are
$O(e^{(3\omega+3\delta')n}/R)$ balls per group by
\eqref{e:rank-cover}. On each $|XF|\le Ce^{n/4}/R$.
Multiplying by the squared radii and summing $O(N)$
groups proves \eqref{e:finite-measure}.

\smallskip
\noindent\textit{Variation of the flows.}
On a flow segment with $H\le L_0$,
$|\log J_V|\le C_0 L_0$, $n\le L_0\le N+4$, write
$J_V$ for the sectional Jacobian from its start $i$.
Integrating \eqref{e:finite-Lie} by parts gives
\begin{equation}\label{e:finite-flow}
 G_V=\int_i^\tau g_V=
 \log(f_V(i)/f_V(\tau))-k_V(\tau)\log J_V(\tau)+O(e^{-\alpha n/6}).
\end{equation}
In the moving dual basis $\dd x,\omega_{\rm sec}$
or $\dd t,\omega_{\rm sec}$ the second variational
row has coefficient $g_V$ up to $O(e^{-EN})$ and the
trace is $\Div V$. Dropping that error and keeping the
trace gives a triangular system with diagonal propagators
and inverses bounded by $e^{C L_0}$ by \eqref{e:finite-flow}.
One integration controls the remaining entry. Restoring
the error in this solution frame gives the same bounds
for both directions of propagation, also for two
derivatives by the inhomogeneous variational equation.
In particular
\[
            \Phi^*\omega_{\rm sec}=e^{G_V}\omega_{{\rm sec},i}
                                  +O_{C^1}(e^{-EN+C L_0}).
\]
This holds at moving starts since subtracting the
initial clock variation times $V$ preserves $\omega$.
The estimates persist for perturbations $e^{-C'L_0}$
of the endpoints and initial position by variation
of constants with a quadratic remainder as in
Theorem~\ref{t:fast}.

Along every fast arc in $H\le N+4$ one also has
\begin{equation}\label{e:finite-turn}
        \int |B|(|YH|+|\eta H|)|\dd x|\le e^{\delta n}
\end{equation}
for $\eta$ the unit line cut by $\ker\omega$ on the
$x$ section. Since $B-B^xY$ is in this direction it
suffices to control the first term. Repeat the proof
of \eqref{e:leaf-variation} on each $|B|\asymp u$
band with piece length $d u e^{-\delta n/5}$.
The $BH$ bound controls the change in $H$ along the
short projection onto a $t$ plane. Its image has
increasing $x$ and slope $Q+O(e^{-EN+CN})$ by
\eqref{e:finite-Lie}. Indeed along $B$ the integrated
coefficient is bounded by $CN$ using endpoints of
$\log R$, $\Div B$ and $BH$. Replace $D$ by a Taylor
polynomial $U_0$ and $Q$ by its rational approximation
$Q_0$ with errors $e^{-C N}$. Where
$|(U_0)_x+Q_0(U_0)_y|\le e^{-4N}$ the logarithmic
variation costs at most one. Else cut each level
curve into boundedly many graph arcs, vertical segments
and points where this expression and $(U_0)_y$ have
fixed signs. On each graph the slope difference at
all crossings has the same strict sign. Thus there
is at most one crossing per piece. Integrating over
levels gives $O(N)$ variation per short arc. Sum
as before, using total length $O(d)$.

\smallskip
\noindent\textit{Expansion from a moving arc.}
Start from $(0,a,\xi)$ along $X$ and stop at $t=d$
or the first $H=M_1$ or $|\log J_X|=M_1$.
Write $\gamma(b)=(b,x_0(b),y_0(b))$, $0\le b\le T$.
We have $T\ge e^{-C_0 n}$ by the initial bounds with
$C_0$ independent of $K,L$. Take $p>C_0+\beta+3$.
Fix $a$ and group the arcs dyadically by $r\le T\le2r$,
keeping $T=d$ separately with $r=d$.
From each point follow $Y$ in both directions,
$\tau=\pm x$ from $\tau_0=\pm x_0(b)$ to $3r$.
Write $z=(t,y)$, $l_0=|z_b|$, $J_1=\det(z_b,z_\xi)$,
$q=l_0/J_1$, differentiating at fixed clock. Initially
$z_b$ is the sectional part of $X-vY$ and
\[
 J_{\rm in}=(1-vh)\omega(\gamma_\xi)
       =(1-vh)(e^{G_X}+O(e^{-EN+CM_1})).
\]
Stop provisionally at $H=N+3$, $|\log q|=A N+2$
or $|\log J_1|=A'N$ with $A'\gg A\gg1$.
Up to there the flow estimates give
$\omega_{\rm sec}(z_b)=O_{C^1}(e^{-EN+CN})$,
$l_0\ge e^{-CN}$, hence $t_b>0$ and $l_0\asymp t_b$.
In graph coordinates we obtain
\begin{equation}\label{e:finite-graph}
 \begin{gathered}
 u_\xi=J_1/t_b>0,\quad \|u\|_{C^2}+u_\xi^{-1}\le e^{CN},\\
 u_t-P=\omega_{\rm sec}(z_b)/t_b=O_{C^1}(e^{-EN+CN}),
                   \qquad u_x-Q=h(P-u_t).
 \end{gathered}
\end{equation}
Also $u_\xi=e^{G_Y}\omega(\gamma_\xi)+O(e^{-EN+CN})$.
Thus $|\log q-\log f_Y+\sigma\log J_1|\le CM_1$,
so the third stop cannot occur first and
$l_0\le e^{CM_1-cH}|B|^\sigma J_1^{1-\sigma}$.
Here $C$ is independent of $A,A'$.
The local inverse satisfies $|\dd_z\xi|=q$ with unit
direction equal to the normalized sectional row up to
exponentially small $C^1$ error. Closedness gives
$|\partial_b\log q|\le l_0 e^{C_1N}$,
$|\partial_\tau\log q|\le e^{C_1N}$ with $C_1$
independent of the stops.

At fixed $\tau$ the multiplicity of the map to $z$
is $\le e^{CM_1}$. Each preimage is an encounter
of the same fast curve with the slow family. Locally
follow $X$ back to $t=0$ and read its initial coordinate
$\mathfrak a$. This has $C^2$ cost $e^{CM_1}$
in radius $e^{-CM_1}$, and
$|Y\mathfrak a|=J_{\rm in}/J_X\ge e^{-CM_1}$
at encounter by replacing the initial $a$ column by
$Y$. Thus encounters with $\mathfrak a=a$ are separated
by $e^{-C'M_1}$. Integrating the Jacobian derivative
and changing variables gives $\int\sup_\tau J_1\dd b\dd\xi
\le e^{CM_1}$.

Use
\[
 m=\psi(\max_{[\tau_0,\tau]}(H+\nu\tau)-N)
             \psi(\max_{[\tau_0,\tau]}|\log q|-AN).
\]
For some $\nu\in[1,2]$,
$\int(l_0|m_\tau|+|m_b|)\dd\tau\,\dd b\,\dd\xi
\le e^{-c_1 N}$. Indeed the $\log q$ band uses
$l_0\le e^{-AN}J_1$ or
$\sigma\log l_0\le CM_1+\log f_Y-(1-\sigma)AN$,
absorbing $e^{C_1N}$. The current $H$ band costs
$Ce^{CM_1-cN}(J_1+|B|)$ times the two directional
derivatives and one. Use multiplicity and the spatial
variation bounds for $J_1$, \eqref{e:finite-turn} for
$|B|$. At a past maximum $|YH|\le2$, so $|B||\eta H|$
is controlled by $BH$ and $|B|$. Averaging the other
part over $\nu$ uses the integral of
$|Y(YH)||\nabla H|$ on $|YH|\le2$ as in
\eqref{e:ribbon}. Choose $K$ large compared to the
constant multiplying $M_1$.

Except for $\xi$ of length $e^{-c_1 N/2}$ the last
integral at fixed $\xi$ is $\le e^{-3\zeta N}$ on
both sides for small $\zeta$. Choose $2r<\tau<3r$
with variation in $b$ at most $e^{-3\zeta N}/r$.
The function $b+\int_{\tau_0}^\tau m^2 t_\tau\dd\tau$
differs from $b$ by at most $r/20$. Integration by
parts cancels the initial endpoint terms since
$t_b+t_\tau\partial_b\tau_0=1$ there. Integrating
again in $b$ gives
\[
 9r/10\le\int_0^T m^2 t_b\dd b+Ce^{-3\zeta N}
      \le 6r((\max m)^2+\operatorname{Var}_b m)+Ce^{-3\zeta N}.
\]
Hence $\min m\ge1/5$ and all fast curves survive to
$|x|\le r$ with $H\le N+2$. The graph is bounded
by $t_\pm(x)$ of slopes at most $1/100$,
$|t_-|+|t_+-T|\le r/20$.

Graphs in one group are disjoint. From an intersection
return through $t=r/2$ and $x=a$ to $(0,a)$ in at most
three straight pieces in their common base. The scalar
linear propagator for $\dd y=P\dd t+Q\dd x$ along
the first graph costs $e^{CN}$ by the ratios of $u_\xi$
in \eqref{e:finite-graph}. Variation of constants thus
gives $|\xi_1-\xi_2|\le e^{-EN+C'N}$. The smaller
of the two starting clocks $b$ is available on both
arcs, so at the intersection's $x$ their values of
$t$ from that clock differ by $\le e^{CN}|\xi_1-\xi_2|$.
Since $t_b\ge e^{-CN}$ the clocks are in the same
local inverse chart of radius $e^{-C''N}$, even at
endpoints by continuation of the unrestricted flows.
Strict positivity of $u_\xi$ forces equality.

\smallskip
\noindent\textit{Excluding the slow stop.}
On the slow arc let $W=u_\xi(b,x_0(b),\xi)$.
The pushforward of $W\dd b\,\dd\xi$ for fixed $a$
and one group has mass $\le e^{2n}\rho^2$ on every
ball of radius $\rho$. Indeed slice by $\pi=t+x/4$,
strictly increasing along the arc. At fixed $\pi$
each selected point has a side of length $r/2$
available on its graph since $|x_0|<r/10$ and the
end functions $t_\pm+x/4$ have slopes in $[.24,.26]$
and separation at least $.9r$. Bound $W$ by the
average and total variation of $u_\xi$ times a cutoff
on the doubled ball. The derivative along the graph
costs $Cu_\xi(1+|\partial_y(P,Q)|)$ by
\eqref{e:finite-graph}. Integrate in $\xi$ by
disjointness and $u_\xi\dd x\,\dd\xi=\dd x\,\dd y$.
The planar variation bound and area $O(\min(r,\rho)^2)$
give $Ce^{\delta n}\rho$ per slice. Integrating in
$\pi$ proves the claim.

Thus $I=1+\int_0^T W(1+|XF|)\dd b$ has integral in
$\xi$ at most $e^{4n}$ by \eqref{e:finite-measure}
and the $O(n)$ groups. Also $\int\sup J_X\dd a\,\dd\xi
\le e^{2n}$ by the spatial divergence bound. Except
on area $e^{-(j_0+1)n}$ all the preceding conclusions
hold and $I+\sup J_X\le e^{(j_0+10)n}$.
By \eqref{e:finite-flow},
\[
 W\asymp f_X(0,a,\xi)J_X^{-k_X}/f_X(\gamma(b))
                         \ge e^{cH-C_{j_0}n}.
\]
Thus the variation of $e^{cF}$ bounds $\sup H$ by
$C'_{j_0}n$. Since $|g_X|\le e^{C''_{j_0}n}$ now,
$W$ stays comparable to its final value on a last
interval of length $e^{-C''_{j_0}n}$. Use $\int W\le I$
or the initial value on shorter intervals. This gives
$|\log J_X|\le C'''_{j_0}n$ as $k_X\ge c$.
These constants precede $L$, so taking $L$ large
excludes both slow stops. Repeat in the reverse
direction and join along the common initial fast
curve. Equation \eqref{e:finite-graph} gives the
required accuracy by choosing $E$ last.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:terminal-leaf}]
Now $d=2R$ can be fixed independently of $n$. Use the
preceding construction at any centre of $G$ with
$H\le n$. The initial square lies in $H\le n+1$ by
the first derivative bound for $U$ and the choice
of $p$. All the plane equations are exact, up to the
bounded speed derivative term $e_V$ in
\eqref{e:finite-Lie}. The static variation bounds
follow from Theorem~\ref{t:fast},
\eqref{e:finite-measure} from Theorem~\ref{t:accurate-log}
and \eqref{e:finite-turn} from \eqref{e:leaf-variation},
taking their exponential weights sufficiently small
compared to $1/(KL)$. In the last estimate use
$B-B^xY$ to recover the $\eta$ derivative.

The only change in the flow estimates is the error in
\eqref{e:finite-flow}. Integration by parts bounds it
by $Cd(1+C_0)(N+4)$ since the speeds extend smoothly.
Take $d$ small after fixing the stopping constants so
that this is at most $n$. This costs at most $n$ in
the bound $CM_1$ for $|\log q-\log f_Y+\sigma\log J_1|$
and in
\[
 \log W=\log(f_X(0,a,\xi)/f_X(\gamma(b)))
                         -k_X\log J_X+O(n)\ge cH-C_{j_0}n .
\]
Thus the same choices of sufficiently large $L,K$ work.
The graphs are integral surfaces with $H\le N+2$ and
the derivative bounds of \eqref{e:finite-graph}.

On the vertical line cover $H\le n$ by $O(e^{pn})$
intervals of radius $e^{-pn}/4$ centred there. In
each initial square choose $|a|\le e^{-pn}$ for which
the exceptional length is at most $e^{-(j_0-p)n}$.
The flow of $\dd y=Q\,\dd x$ at $t=0$ carries the
interval into this section with Jacobian between
$1/2$ and $2$, since $|Q|\le1/50$ and
$|\partial_y Q|\le e^{Cn}$ with $C<p$ on this square.
Each successful graph passes through the corresponding
original point by uniqueness. Graphs on a closed
square persist on an open parameter set by Frobenius
and compactness. Their transverse derivative is positive.
We obtain, uniformly on the line,
\[
    |\{\xi:H(0,0,\xi)\le n,\ \mathcal U(\xi)>e^{C n}\}|
                         \le C e^{-(j_0-2p)n}.
\]
On the complementary initial levels $H>n$ the weight
in \eqref{e:graph-height} is at most $e^{-\epsilon n}$,
which proves the integral bound by summation.

At $\mathcal U\le e^{Cn}$ perturbations of the initial
height by $e^{-C'n}$ preserve the graph for large $C'$.
Indeed on each coordinate segment the scalar propagator
is a ratio of two values of $u_\xi$, bounded by $e^{2Cn}$.
The second derivatives of the slopes cost $e^{C''n}$
on tubes of radius $e^{-C''n}$ by \eqref{e:class-squares}.
Apply variation of constants first along $x$ and then
along $t$, using Frobenius for the other derivative.
On a compact subinterval in $G$ this bounds the length
of the $e^{-C'n}$ neighbourhood of the exceptional set
by $Ce^{-(j_0-2p)n}$, proving the dimension assertion.
Take limits of the uniformly Lipschitz graphs at points
of $\overline G$ to finish.
\end{proof}
\section{The shape of a long wait on an angle disk}\label{s:components}

For a fixed bounded digit set take volume coordinates
$(\theta,z_1,z_2)$ with $\theta$ the incident angle.
In this section we can exclude angles of dimension at
most any given $\epsilon>0$ by taking sufficiently high
finite regularity. A further choice of parallel lines
on a retained disk has the same exceptional dimension
bound for the offsets.

\subsection{Moving a whole section}

One can require in \eqref{e:log-lift} also
$\|\partial_z W\|\le e^{\zeta n}$. Here is the argument
for a section of dimension $m$. On configurations
$(\theta,z_1,\ldots,z_j)$ of $j\le2^m$ points at the
same angle, include all list functions evaluated at each
point and all coordinate differences between pairs.
Use loss $2\zeta/3$ and a cutoff exponent $K'>2K+4$
for the desired exponent $K$. The preceding projection
proof applies in each of these fixed dimensions.
Put $d=e^{-(2K+2)n}$. Group points connected by edges
shorter than $d/(4\cdot2^m)$ and apply the construction
to one representative per component. Give the other
points the same lift. Since the normalized rows have
Lipschitz constant at most $e^{2Kn+o(n)}$, and the
distances of representatives are bounded by a constant
times the original distances between groups, the
tangential velocities $v_i$ satisfy
\[
 |v_i|,\ |L_j(\theta,z_i)(1,v_i)|\le e^{3\zeta n/4},
 \qquad |v_i-v_k|\le e^{3\zeta n/4}|z_i-z_k|.
\]
Apply the Lipschitz selection theorem of Fefferman
and Shvartsman \cite{FS} to the compact convex sets
defined by the first inequalities in $\RR^m$. Their
finiteness number is $2^m$. This gives a selection on
the full section with a fixed dimensional factor.
Convolve in $z$ on a sufficiently small scale and
patch by a partition in $\theta$ only. Convexity and
uniform continuity on the slightly larger compact
boxes preserve the bounds, with the reserved loss.
Thus the projection $\pi$ along this lifted field to a
retained angle changes a listed $G$ by at most
$C|h|e^{\zeta n}(|G|+e^{-Kn})$ across angle difference
$h$, $|h|\le e^{-2\zeta n}$. It also changes distances
within a common source section by a relative
$O(|h|e^{\zeta n})$ by the tangential variational equation.

\begin{theorem}\label{t:disk-component}
Fix $0<a<1$, $b>1$, $\sigma>0$. For some $P_*>1$
and any $J>0$ take $M$ sufficiently large.
On a retained disk $\Pi$ let $|D(o)|\ge s$ and
$Q_A^-\le s^M$ on $B_\Pi(o,s^b)$, or just on a
one-sided segment of this length on a retained line.
On the component of $\{|D|>s^{2P_*}\}$ through $o$
inside $B_\Pi(o,s^{a/2})$ assume
\eqref{e:separate-cones} with $1/200$ in place of
$1/100$ in some bounded volume basis.
Then a path from $o$ reaches distance $s^a$ within
\begin{equation}\label{e:disk-wait}
                    |D|\ge s^{P_*},\qquad Q_A^-\le s^J .
\end{equation}
If both unit directions have $\theta$ component of
modulus at most $s^\sigma$ on the component, the
whole disk of radius $s^a$ satisfies \eqref{e:disk-wait}.
If instead $V=\dd\theta(B)C-\dd\theta(C)B$ satisfies
$|V|\ge s^\sigma |B||C|$ and $|\ell(V)|\ge\gamma|V|$
for a fixed unit linear form on the disk and $\gamma>0$,
one can reach both $\ell(z-o)=\pm s^a$. After an initial
straight segment of length less than $s^b$ the paths
have speed at most $2/\gamma$ in this coordinate.
\end{theorem}

\begin{proof}
By the final difference argument of Section~\ref{s:logarithms},
applied to each lower determinant and $W(S)$, their
jets at $o$ are small to arbitrary prescribed order and
power. Indeed $|D|\ge s/2$ on the initial short set.
Taylor expansion thus gives $Q_A^-\le s^J$ on the
larger disk. Take $d=s^{3a/4}$ in
Theorem~\ref{t:finite-sheet} with $p>b+\sigma+5$,
$l>\sigma+3$ and resulting exponent $P_1$. Take
$P_*>2P_1+2$. Project the box component of
$|D|>s^{2P_1}$ along the lift just constructed with
$n=\lceil\log(1/s)\rceil$, $\zeta<\min(a/20,\sigma/4)$,
including all components of $D,B,C,V$ and the two
angle derivatives. The image stays in the disk
component by continuity and the $D$ estimate.
Since $|B|,|C|\gtrsim D^2$ there before using the cone
bounds, the cone conditions transfer with denominator
$100$. The graph of Theorem~\ref{t:finite-sheet}
is connected to $o$ by a short straight segment and
its projection has $|D|\ge s^{P_*}$.

On the base circle of radius $d/3$ a pair of antipodal
points has equal graph angle by continuity. Their
distance after projection is still at least $cd$.
This proves the path assertion. In the nearly tangent
case the angle differential on the graph is
$O(s^\sigma)$, hence projection moves the graph by
$O(s^{-\zeta}(s^p+d s^\sigma))=o(d)$. The projected
boundary has winding one over the base disk of radius
$d/4$, giving the full disk conclusion since the two
planes are close. In the transverse case the angle
gradient on the graph has length $\ge c s^\sigma$.
Follow it for distance $O(s^{p-\sigma})$ to the desired
angle. The intersection curve has unit tangent within
$O(s^{l-\sigma})$ of $\pm V/|V|$. It continues by
the implicit function theorem to the required two
levels before it can reach the graph boundary.
\end{proof}

\subsection{Small components force the directions together}

\begin{theorem}\label{t:small-component}
Fix $0<\eta<a<1$. For large fixed $M$ on every
retained disk, each ball $K$ of radius $r\le s^a$
has a single vector $W_0$ with $\dd\theta(W_0)=1$,
$|W_0|\le s^{-\eta}$, valid for all targets. Suppose
$U\subset K$ is open and, writing $\|\cdot\|$ for the
sup norm on $K$,
\[
 d=\|D\|\ge s,\qquad \sup_U |D|\ge c_0 d,\qquad
        \sup_{\partial U}|D|\le s^2,\qquad \sup_U Q_A^-\le s^M .
\]
Then
\begin{equation}\label{e:small-component}
       \|X-X^\theta W_0\|\le r s^{-\eta}\|X\|,
                                           \qquad X=B,C .
\end{equation}
The second hypothesis may be replaced by
$|U|\ge c_0|K|$. On a fixed positive fraction of $K$
inside $U$, all three lengths are bounded below by
fixed fractions of their respective maxima.
\end{theorem}

\begin{proof}
Choose the lift $W$ for all components with loss
$s^{-\delta}$, $\delta\ll\eta$, and take its value
at the centre for $W_0$. Then $|W-W_0|\le Crs^{-\delta}$.
We have $s\le d\le Cr$. In rescaled disk coordinates
the fields $D,S,B,C$ after division by their norms
have subsequential nonzero polynomial limits in $C^1$
on twice the unit disk. Indeed Taylor errors can be
taken smaller than any fixed power of $s$, and near
a large value of $D$ the determinant bounds give
$|S|\gtrsim d^4$, $|B|,|C|\gtrsim d^2$.
The nonzero limit $D_*$ of $D/d$ alone gives the
alternative area hypothesis by compactness and the
zero measure of polynomial zeros. The component
$\Omega$ of $D_*\ne0$ containing a limiting large
point in $U$ stays in the closed unit disk. Every
compact path from that point within the component
eventually avoids $\partial U$ by the boundary bound.
Thus compact subsets of $\Omega$ eventually lie in
the rescaled $U$, proving also the assertion on
simultaneous large values.

If the estimate fails first for $B$, put $X=B$,
$\lambda=\|X-X^\theta W_0\|/\|X\|>rs^{-\eta}$.
In the basis $(W_0/\lambda,e_1,e_2)$ with $e_i$
the planar axes, normalize $X$ by $\lambda\|X\|$
and the dual components of $S$ by their own sup norm.
Their polynomial limits are $(b,x)$ and $(\sigma,s_*)$
with $x\not\equiv0$ and the second pair nontrivial.
Both $\sigma=D_* f$ and $s_*=D_* u$ have polynomial
quotients. Indeed at the large point there is a
disk of radius $cd$ in $U$. Recover the twist jets
by differences as above. The Taylor quotient argument
in Theorem~\ref{t:finite-sheet} approximates $S/D$
by one fixed-degree polynomial to arbitrary power
accuracy on compact subsets of $\Omega$. After the
basis change and normalization the polynomials are
bounded on a fixed subdisk, so take coefficient limits.

Write $m,k$ for the limiting transport exponents. On
$\Omega$, \eqref{e:plane-transport} gives
\[
 \begin{gathered}
 s_*(x)+b\sigma=0,\qquad G_0=m x\log|D_*|-k\Div x,\\
             x\sigma=G_0\sigma,\qquad
                 \lie_x s_*+\sigma\dd b=G_0 s_* .
 \end{gathered}
\]
Indeed $\partial_{W_0}$ on an original field is bounded
by $Cs^{-\delta}$ times its norm by the lift and
rescaled polynomial derivative bounds. In the rescaled
equation this derivative has factor $r/\lambda$.
Writing $\lie_X S=\iota_X\dd S+\dd(S(X))$, the second
term is negligible and the normal derivative in the
first acts only on planar components. In the divergence
it acts only on $X^\theta$. Thus the relative error
is $O((r/\lambda)s^{-C\delta})=o(1)$, including
the speed derivatives. All normalizations cost only
fixed powers. Along any closed path where the two
limiting vectors are nonzero their orthogonal frame
has a closed spin lift by \eqref{e:plateau}, using
dual basis changes joined continuously to the identity.

If $\sigma\not\equiv0$, then
$F=|D_*|^{-m/k}|\sigma|^{1/k}x$ is divergence free
where the factors are nonzero. Its magnitude is
$|D_*|^{(1-m)/k}|f|^{1/k}|x|$. If $\sigma=0$,
write $x=h J s_*^\sharp$ for a planar quarter turn
$J$. Then $\lie_x s_*=(\Div x-x\log|h|)s_*$, so
$F=|D_*|^{-m/(1+k)}|h|^{-1/(1+k)}x$ is divergence free,
of magnitude $|D_*|^{(1-m)/(1+k)}|u|^{1/(1+k)}
|x|^{k/(1+k)}$. Both have even winding, by projection
in the first case and deforming $b$ to zero in the
second. Since $k>0$, $m<1$, all displayed powers are
positive. Cut off each polynomial factor below $\tau$
with transition up to $2\tau$. The absolute divergence
integral tends to zero since each cutoff has bounded
total gradient integral by line monotonicity, and
$|F|$ tends uniformly to zero on its transition.
This contradicts \eqref{e:one-flux} on a fixed short
transverse segment.

For $C$ use the slow estimate already proved with
$\eta/2$ on the same lift. In the new basis the slow
field divided by $\lambda\|B^\theta\|$ tends to
$(p_0,0)$ for a nonzero polynomial $p_0$, since
$\|B^\theta\|\gtrsim s^\delta\|B\|$. Taking the
cross product forces $\sigma=0$, $s_*=p(Jx)^\flat$
for a nonzero constant multiple $p$ of $p_0$.
The second divergence-free field now has magnitude
$|D_*|^{1-m/(1+k)}|u||p|^{-k/(1+k)}$ with positive
powers because $-1<k<0$ and $m<1+k$. Its winding
is even by rotation from $B$ to $C$ in the plane.
The same cutoff contradiction proves the result.
\end{proof}
\section{Closed surfaces at a final Kasner state}
\label{s:closed-surfaces}

A small region on an angle disk might be part of a long
region in three dimensions. We consider here a surface
closing up in all three dimensions. The obstruction will
use the winding of the frame, including when the two
contracting directions become parallel at the surface.

Use the transport equations \eqref{e:plane-transport} in
an oriented coordinate ball with a smooth volume form.
Thus $S=\iota_B\iota_C\mathrm{vol}$ and
\begin{equation}\label{e:surface-fields}
 \lie_X S=
 \big(m_X X\log|D|-k_X\Div X+(1-m_X)X\log\mu_X\big)S ,
 \qquad X=B,C ,
\end{equation}
where $\mu_B,\mu_C>0$ and
\[
 (m_B,k_B)=\left(\frac{2u}{2u+1},\frac{u^2-1}{2u+1}\right),
 \qquad
 (m_C,k_C)=\left(\frac{2}{u+2},\frac{1-u^2}{u^2+2u}\right).
\]
We use the frame of Section~\ref{s:inertia} formed by
$S,B$. It suffices that it have a closed spin lift on
each loop under consideration.

\begin{theorem}\label{t:closed-surface}
Let $\Sigma$ be a smooth connected closed embedded
surface in the ball, with defining coordinate $t$.
On a collar $0<t<\delta$ suppose
\eqref{e:surface-fields} holds, $u>1$, and
\begin{equation}\label{e:surface-orders}
 D=t^j d,\quad S=t^s\omega,\quad
 B=t^b V,\quad C=t^c Z,\qquad j>0,\quad s\ge j .
\end{equation}
The orders are nonnegative integers. The factors
$d,\omega,V,Z$ extend without zeros up to the surface.
Use $C^3$ regularity up to the surface for the factors,
$u$ and the positive $\mu_X$. Put $n=s-b-c\ge0$.
Suppose $u$ is constant on $\Sigma$, with value $u_*$.
For $n\ge2$ assume also $u-u_*=o(t^{n-1})$ uniformly
along the surface.

Then $\Sigma$ is a torus and the frame on the collar
has \emph{no} closed spin lift along a parallel copy
of any essential simple circle cut out on $\Sigma$ by
a transverse plane. Such a circle always exists.
In particular a surface as above cannot bound a
terminal region with the lift of Section~\ref{s:inertia}.

The conclusion also holds for a regular compact leaf
of $\ker S$ with $D$ nowhere zero, using just
\eqref{e:surface-fields} and $j^1 W(S)=0$ on the
leaf and constant $u$ there.
\end{theorem}

The order $n$ measures the loss of independence of
the two directions after their individual vanishing
factors have been removed. For a constant angle the
theorem allows arbitrary such loss. For example it
applies to polynomial limits at constant speeds in
which $D$ divides $S$ and $C\times B=S\not\equiv0$.
On a closed regular component of the zero set of $D$
the four orders cannot all be constant if the frame
lifts on the adjacent component. The divisibility
used here is the one in Section~\ref{s:division}.

\subsection{A frame on the surface}

We first record a fact about a torus embedded in the
ball. Suppose one axis of a frame is tangent, say $V$,
and some other axis is normal, up to a homotopy of the
frame. Suppose $V$ preserves a positive area density
after multiplication by a positive function. Then
the conclusion on the spin lift holds.

Indeed contraction into the area form gives a nonsingular
closed one-form. Perturb its periods to rational ones
by adding small closed forms, keeping the kernel homotopic.
A constant multiple is now the differential of a
circle-valued submersion. In suitable torus coordinates
the kernel is a constant line. To see this, follow a
field projecting to unit speed on the circle. Its return
permutes the fibre circles transitively and the first
return on one of them is isotopic to the identity,
as is seen by interpolating increasing lifts. This
gives the asserted coordinates. Along any essential
embedded circle the tangent has winding zero in these
coordinates. For a lifted parametrization $c$ with
$c(r+1)=c(r)+v$, $v\ne0$, deform the tangent to $v$
by $(c(r+h)-c(r))/h$, $0<h\le1$.

There is a transverse plane cutting out such a circle.
Use regular levels of a Morse height with distinct
critical values. If all level circles separated, cutting
at regular levels between successive critical values
would give disks, cylinders and pairs of pants attached
along a tree, hence a sphere. On a planar section we
can therefore replace $V$ by the tangent of the
essential circle through a homotopy of nonzero tangent
fields along it. Project the surface normal into the
plane, where it stays nonzero and perpendicular to
this tangent. The resulting frame makes one full
turn up to sign and has no closed lift.

In \eqref{e:surface-orders}, $s\ge b+c$ follows by
taking the exterior product. Both $V$ and $Z$ are
tangent on $\Sigma$. For $V$, divide the equation by
$t^{s+b}$, using $\omega(V)=0$. The coefficient of
$Vt/t$ on moving that term to the left is
$s-jm_B+b k_B>0$. For $Z$ it is
$s-jm_C+c k_C>0$ since $m_C<1+k_C$. Tangency follows
by boundedness of the remaining terms. Thus $\Sigma$
is a torus by orientability and the nonvanishing
tangent field. Use $\mathrm{vol}=\dd t\wedge\sigma_t$
and write $\sigma=\sigma_0$. Below, $m_X,k_X$ on
the surface are constants. Set
\[
 x=s-jm_B+(b+1)k_B,\qquad y=s-jm_C+(c+1)k_C,\qquad
 E_X=m_X\log|d|+(1-m_X)\log\mu_X .
\]
In particular $x+1,y+1>0$.

If $n=0$, the two tangent fields are independent and
$\omega=a\,\dd t$ on the surface. The numbers
$q_V=(Vt/t)|_\Sigma$, $q_Z=(Zt/t)|_\Sigma$ define a
closed one-form $q$ there by evaluation on $V,Z$.
In fact $\omega$ is integrable by \eqref{e:surface-fields}.
Write it as a multiple of $\dd t-tq(t)$ with $q(t)$
tangential. The coefficient at order one in the
Frobenius equation gives $\dd_\Sigma q(0)=0$.
For the regular leaf in the theorem take all four
orders zero, $d=D$, $\omega=S$. The same calculation
uses just the asserted first jet. The normal components
of \eqref{e:surface-fields} give
\begin{equation}\label{e:surface-normal}
 \begin{split}
 k_B\Div_\sigma V+(x+1)q_V&=V(E_B-\log|a|),\\
 k_C\Div_\sigma Z+(y+1)q_Z&=Z(E_C-\log|a|).
 \end{split}
\end{equation}
For instance the ambient divergence of $V$ is its
surface divergence plus $q_V$, and the Lie derivative
on $\dd t$ contributes $q_V$.

On the universal cover let $\dd H=q$. Multiplying
$\iota_V\sigma,\iota_Z\sigma$ by
\[
 e^{(x+1)H/k_B-(E_B-\log|a|)/k_B},\qquad
 e^{(y+1)H/k_C-(E_C-\log|a|)/k_C}
\]
respectively gives closed independent forms. Their
primitives are local coordinates $U_1,U_2$ on which
each deck transformation acts by affine maps with
slopes $e^{a_1 l}, e^{a_2 l}$, where $l$ is the
period of $q$ and $a_1>0>a_2$ are the coefficients
of $H$. A nonzero period gives a unique common
fixed point by commutativity. Translating it to zero
would give a single-valued $|U_1|^{-a_2}|U_2|^{a_1}$
with a positive maximum, impossible in local coordinates.
Thus $q$ is exact. The first closed form now supplies
the positive density needed above. This proves the
regular assertion and the case $n=0$.

\subsection{A common tangent direction}

Let $n\ge1$. In the collar write
\[
                  Z=l V+t^n W,\qquad
                \iota_V\iota_W\mathrm{vol}=\omega .
\]
Here $l$ is obtained by orthogonal projection and
$W$ perpendicular to $V$ is recovered smoothly from
the second equation. On $\Sigma$, $l$ has fixed
nonzero sign. Write
\[
 \omega|_{T\Sigma}=h\,\iota_V\sigma,\qquad
 q=(Vt/t)|_\Sigma,\qquad (Zt/(tl))|_\Sigma=q+e .
\]
Thus $Wt=h$ on the surface, $e=h/l$ for $n=1$
and $e=0$ otherwise. Put $w=\Div_\sigma V$,
$F=E_B$ and $G=E_C-k_C\log|l|$. The tangential
parts of the two equations give, where $h\ne0$,
\begin{equation}\label{e:surface-tangential}
 \begin{split}
 V\log|h|+(1+k_B)w+xq&=VF,\\
 V\log|h|+(1+k_C)w+y(q+e)&=VG .
 \end{split}
\end{equation}
Indeed $\lie_V(\iota_V\sigma)=w\iota_V\sigma$ and
the derivative of $l$ in the second Lie derivative
drops out by annihilation. The equations multiplied
by $h$ hold everywhere, so $\{h=0\}$ is invariant.
On it \eqref{e:surface-normal} holds with $Z$ replaced
by $V$, $q_Z=q_V=q$, $E_C$ replaced by $G$ and
$a=\omega(\partial_t)$. This follows by evaluation on
$\partial_t$, since $e=0$ there. Opposite signs of
$k_B,k_C$ show that on this set both $w$ and $q$
are $V$ derivatives of fixed smooth functions defined
near the set. In particular if $h$ vanishes identically
we have a positive invariant density, and the
frame assertion follows.

Eliminating $q$ gives
\begin{equation}\label{e:surface-h}
 A V\log|h|= H w+V(xG-yF)-xy e ,
 \qquad A=x-y,\quad H=(1+k_B)y-(1+k_C)x .
\end{equation}
After division of both $A,H$ by the same positive
factor $(u_*^2-1)/(u_*(u_*+2)(2u_*+1))$ their values
are, with $u=u_*$ and $L=u^2+4u+1$,
\[
    A'=b u^2+c+2u(b+c-j)+L,\qquad H'=A'+(n-2)L .
\]
For $n=1$, $A'\ge(u+1)^2$ and $1+H/A>0$.
Also $x,y>0$ since $s\ge c+1$. Suppose first that
$h$ is nowhere zero. For $n=1$ and $H=0$ a function
then has derivative of strict sign along $V$. For
$n=1$ and $H\ne0$ the divergence of a smooth
positive multiple of $V$ has strict sign. Both
are impossible on the torus. For $n\ge2$ we have
$H>0$, $A/H\le1$, since
$H'\ge b u^2+c+n(u+1)^2-L>0$.
The equation gives a positive invariant density.
The frame can be deformed to one with a normal
axis by deleting the normal component of $\omega^\sharp$,
so the first argument applies again.

\subsection{Flux around a periodic orbit}

Suppose $h$ has both zeros and nonzeros. For $n\ge2$
there can be no periodic orbit in $\{h\ne0\}$.
Indeed, the invariant density given there by
\eqref{e:surface-h} makes the orbit part of an
annulus of periodic orbits. One can use as transverse
coordinate $z$ a primitive of the corresponding
closed form, whose period on the orbit is zero.
Take a coordinate $r$ of period one along the circles.
Since $Wt=h\ne0$, extend $r,z$ by the flow of $W/(Wt)$.
It preserves $\ker\omega$ by integrability. In these
coordinates $\omega=a\,\dd z$ with $a\ne0$ and
the volume has density $J>0$. In the following
calculation $m_i,k_i$ use $u_*$, including in $E_i$,
and we work at fixed $z$.

For $Y=V,Z$ respectively take $i=B,C$ and
$L_i=x/k_B-1,y/k_C-1$. Put
\[
 \rho_i=J\exp((\log|a|-E_i)/k_i).
\]
Then
\begin{equation}\label{e:collar-flux}
   \partial_t(t^{L_i}\rho_i Y^t)+
       \partial_r(t^{L_i}\rho_i Y^r)=o(t^{L_i+n-1}).
\end{equation}
This is \eqref{e:surface-fields} on the normal
covector $\dd z$. Freezing $u$ in the coefficients
costs $o(t^{n-1})$ before multiplication by
$t^{L_i}$, since $Yt/t$ is bounded. The functions
$\mu_i$ in $E_i$ retain their actual values.

Choose $V^r>0$ and use a new coordinate $\tau$
defined by
\[
  \tau^{1+L_B}=\int_0^t v^{L_B}\rho_B(v,r)V^r(v,r)\,\dd v .
\]
Here $L_B>0$ and $\tau/t$ is positive and regular up
to zero by scaling out $t$. Integrating
\eqref{e:collar-flux} for $V$ yields
$V\tau=o(t^n)$. Hence $Z\tau/\tau^n$ tends to
a nowhere zero function of fixed sign. In the
new coordinates the weighted flux density
$t^{L_C}\rho_C$ becomes $\tau^{L_C}\widetilde\rho_C$
for a positive regular factor. Its $\tau$ flux
integrated over $r$ is therefore
\[
            (c_0+o(1))\tau^{L_C+n},\qquad c_0\ne0 .
\]
But its derivative is $o(\tau^{L_C+n-1})$ by the
second equation. This is impossible by integration
on $[\tau,2\tau]$, since
\[
     L_C+n=c+n+(s-jm_C)/k_C<0
\]
by $s\ge c+n$, $s\ge j$ and $m_C<1+k_C$.

For $n=1$ the integral of \eqref{e:surface-h} on
a periodic orbit in $\{h\ne0\}$ requires $H\ne0$
and $H\int w=\int xy h/l$, in flow time. Thus any
such orbit is hyperbolic. On each component all
these orbits have the same stability, since $\int w$
is the logarithm of the transverse multiplier.

Consequently there is a nonperiodic orbit in
$\{h\ne0\}$ approaching a periodic orbit of zeros in
one time direction. In fact the zero set contains
a periodic orbit by the Denjoy--Schwartz theorem
\cite{Schwartz}, being proper, compact and invariant
for a nonsingular $C^2$ flow. Cut along such an orbit,
essential by the turning number on a disk. In the
resulting annulus a nonperiodic orbit has periodic
limits in both directions by the Poincar\'e--Bendixson
theorem. We may take a nonperiodic orbit in any
component of $\{h\ne0\}$ by the preceding arguments.
Its two limits cannot both be in that component.

\subsection{Return near a zero of the tangential form}

On the transverse interval of approach use the
return map $P$, reversing time if necessary. Then
$P(0)=0$ and $0<P(z)<z$ for sufficiently small $z>0$.
In fact $h$ has no zero on that open interval. On
the zero set $w$ is a derivative along the flow of
a bounded function, so at any such zero $(P^j)'$
is bounded below independently of $j$. This follows
from the area Jacobian and the nonzero transverse
speed. But on $[P(z),z]$ the distortion of $P^j$
is bounded by summing the Lipschitz bound on
$\log P'$ over the disjoint images of the interval.
Its image length tends to zero, a contradiction.

Use a first integral of the line cut out by $\omega$
on an ambient transversal to the periodic orbit.
Restricted to the surface interval it gives $T$ with
\[
 T(0)=0,\qquad T'(z)=g(z) h(z),\quad g>0,\qquad
                     T(Pz)=R(T(z)).
\]
Indeed the return in the collar preserves the kernel
of $\omega$. On the transversal with coordinates $z,t$
the first integral has nonzero $t$ derivative, and is
defined by a regular scalar ODE, extending the line
slightly if necessary. In coordinates consisting of
$z$ and that first integral, the region $z,t\ge0$
has connected sections at constant first integral
near the origin since $T$ is monotone. The first
integral after return therefore depends only on
its incoming value. This gives $R$ with bounded
second derivative up to zero by differentiation in
the $t$ direction. The multiplier of $\omega$ around
the orbit is one. Its logarithm is the integral of
$V\log|a|+q$ there up to sign, zero by
\eqref{e:surface-normal}. Thus $R'(0)=1$.

For $n\ge2$, \eqref{e:surface-h} gives an invariant
transverse measure on the open interval of density
$\rho |h|^{-A/H}$ with $\rho$ positive smooth up to
zero. Consequently
\[
               \int_{Pz}^z\rho |h|^{-A/H}\,\dd z'
\]
is a positive constant. Take arbitrarily small
$z$ maximizing $|h|$ on $[0,z]$. With $a_z=|h(z)|$,
\[
        \int_{Pz}^z |h|\,\dd z'
           \le C |R(T(z))-T(z)|\le C z^2 a_z^2 .
\]
The Lipschitz bound on $h$ implies $z-Pz=o(a_z)$.
Thus $|h|\sim a_z$ throughout the integral, contradicting
constancy since $A/H\le1$.

For $n=1$ put $\gamma=H/A$. Integrating
\eqref{e:surface-h} for one return gives
\[
 \log |h(Pz)/h(z)|=\gamma\log P'(z)+J(Pz)-J(z)+M(z)h(z)
\]
for smooth $J$ and continuous $M$ with $M(0)\ne0$.
The transverse speed ratio is included in $J$.
For the last term, $h$ at intermediate times divided
by its initial value extends continuously and positively
by the transport equation for $h$, and $xy/(Al)$
has fixed strict sign. This argument allows either
orientation of time. Differentiating $T(Pz)=R(T(z))$
and changing the transverse coordinate by a derivative
$\exp((J+\log g)/(1+\gamma))$ gives, in the new
coordinate,
\[
                (1+\gamma)\log P'(z)
                      =\log R'(T(z))-M(z)h(z).
\]
Here $T'$ is still a positive smooth multiple of $h$.
On integration, $|z-Pz|\asymp |T(z)|$, because $h$
has fixed sign and $\int_0^z |T|\le z |T(z)|$.
At the same running maxima we obtain $z-Pz=o(a_z)$
as before. Hence $|R(T(z))-T(z)|\gtrsim a_z |T(z)|$,
inconsistent with $O(T(z)^2)$ since $|T(z)|\le Cza_z$.
This proves Theorem~\ref{t:closed-surface}.

\subsection{A test at the preceding Kasner state}

There is a way to avoid all order assumptions when
a contracting row has twist of one sign. It uses
the state on the other side of the transition, where
the coframe is still regular.

\begin{theorem}\label{t:closed-characteristic}
Let $\Sigma$ be a connected smooth closed embedded
surface in a coordinate ball. Take a regular $C^3$
coframe $\alpha,\beta,\gamma$ with the free momentum
constraint on $\Sigma$, positive pair $P>Q$ and
$B=\alpha\times\beta$. Assume on $\Sigma$
\[
   W(\alpha)=0,\qquad B\in T\Sigma,\qquad
                             B(P/Q)=0 .
\]
If $W(\beta)$ has one weak sign, then
\begin{equation}\label{e:closed-characteristic}
                 W(\beta)\,\alpha|_{T\Sigma}=0 .
\end{equation}
If its nonzero set is dense and $W(\alpha)$ has
one weak sign on one side of the surface, the frame
of $\alpha,B$ cannot have a closed spin lift along
every loop in $\Sigma$.
\end{theorem}

In particular, consider a compact smooth boundary
at constant incident angle between a region with
no further passage and one with just one further
ordinary passage. Suppose the incident readings are
regular on a neighbourhood, with the signed reflection
and the terminal identity exact there, and $2u<r$
for the available twist regularity $C^r$. Then
$B$ is tangent to the boundary, as shown below.
A closed lift therefore requires a zero of the
inverse determinant across the second row. This
includes a boundary where the outgoing twist vanishes
to every available order. No bound on the delay
enters the test.

\begin{proof}
Let $\sigma$ be a positive area form on $\Sigma$.
Since $B$ is nonzero and tangent we may write
\[
 \alpha|_{T\Sigma}=h\,\iota_B\sigma,\qquad
 \beta|_{T\Sigma}=l\,\iota_B\sigma .
\]
Put $w=\Div_\sigma B$, $N=\beta\cdot\curl\alpha$,
$g=W(\beta)$, $u=P/Q$, $\mu=Q^2$, and
\[
       \eta=\frac{2u+1}{u^2-1},\qquad
       R=\frac{\log|\mu/D|}{u^2-1}.
\]
The Lie derivatives along $B$ on the surface and
the free momentum give
\[
   Bh=(N-w)h,\qquad
   Bl=(\Div B-N-w)l-gh,\qquad
              \Div B=BR-\eta N .
\]
Indeed the two Lie derivatives in space are
$N\alpha+W(\alpha)\beta$ and
$-g\alpha+(\Div B-N)\beta$. The last identity is
the momentum used in \eqref{e:two-momenta}.
The coefficients $\eta,u$ are constant along $B$.
Consequently $J=e^{-R}|h|^\eta h l$ satisfies
\[
           BJ+(2+\eta)w J=-e^{-R}|h|^{2+\eta}g .
\]
Put $p=1/(2+\eta)$ and integrate the divergence of
$J(J^2+\delta^2)^{(p-1)/2} B$ on $\Sigma$.
The coefficient of $w$ left after substitution
is bounded by $C\delta^{\min p}$. The other term
is $-e^{-R}|h|^{2+\eta}g$ times
\[
                (\delta^2+pJ^2)(J^2+\delta^2)^{(p-3)/2},
\]
positive and bounded below uniformly for
$0<\delta<1$. This proves \eqref{e:closed-characteristic}.

Under the last hypotheses $h=0$ everywhere. In a
defining coordinate $t$ write $\alpha=a(\dd t-tq(t))$
with $q(t)$ tangential. The normal derivative of
$\alpha\wedge\dd\alpha$ at zero is
$-a^2\dd t\wedge\dd_\Sigma q(0)$. By the sign
assumption $\dd_\Sigma q(0)$ has one sign, so it
vanishes by Stokes' theorem. Thus $j^1 W(\alpha)=0$.
For constant $u$ apply the regular case of
Theorem~\ref{t:closed-surface}, using $S=D\alpha$.

For nonconstant $u$ write $q=q(0)$. Then
$N=B\log|a|+q(B)$ and $\Div B=w+q(B)$, so
\[
        w=B(R-\eta\log|a|)-(1+\eta)q(B).
\]
A regular level of $u$ gives a circle of the $B$
flow in an annulus of such circles. The circle is
essential by the turning number and $\int w$ in
flow time is zero by the identity return. Thus $q$
has zero period there. Cut the torus along this
circle. On the resulting closed annulus $q$ has a
primitive $H$, so $w$ is the $B$ derivative of
$R-\eta\log|a|-(1+\eta)H$. This gives an invariant
positive density on the annulus. Contracting it with
$B$ gives a nonsingular closed form with zero period
on the boundary, hence exact. Its primitive is
constant on each boundary circle. All orbits are
therefore circles, with identity local returns also
across the cut. The orbit circles give a circle
fibration of the torus. In fact each has a product
neighbourhood and the quotient is Hausdorff by the
arbitrarily small saturated annuli. The frame
argument at the beginning of the section applies.
\end{proof}

To verify the tangency assertion, set
$d=W(\alpha)/(4p)$, $p=PQ$, $E=2p-Q^2$.
On the side with a further passage take $d\ne0$.
The reflected positive row and its integrability
equation are
\[
 \alpha'=d\beta+\tau\alpha,\qquad
  \tau=(N-\tfrac12 B\log|d|)/E,\qquad
     B\tau=d g+\tau\Div B+2Q^2\tau^2 .
\]
These follow by \eqref{e:row-reflection} and expansion
of $W(\alpha')$. If $B$ crosses the boundary, parametrize
one of its orbits by time $v$ with crossing at zero.
Since $d\to0$, $\tau$ is unbounded. The equation for
$1/\tau$ is regular at zero with derivative $-2Q^2$.
Uniqueness, or integration where $|\tau|$ is large,
therefore gives $\tau=-1/(2Q^2(0)v)+O(1)$.
It follows that
\[
                   |d|\asymp |v|^{2u(0)-1},
\]
contrary to vanishing to order $r$ from the other
side. Thus $B$ is tangent.

\subsection{The linear return on the boundary}

The test above uses a sign of the inverse twist $g$.
Without a sign condition there is still a restriction
on the entire return matrix of a periodic orbit.
We keep $B,d,E,N,g,\tau$ of the preceding proof.

\begin{theorem}\label{t:neutral-boundary}
Suppose $B$ is tangent to a connected smooth closed
surface $\Sigma$ in the ball, $Bu=0$ and the free
momentum vanishes on $\Sigma$. Use a regular $C^4$
coframe and $C^3$ speeds with $P>Q>0$. In a one-sided
collar with defining coordinate $t$ suppose
\[
 d\ne0,\qquad d=O(t^{2+\epsilon}),\qquad W(\alpha')=0
                    \qquad(\epsilon>0).
\]
Assume the frame of $\alpha,B$ has a closed spin lift
along each loop of $\Sigma$.

Then the $B$ flow on $\Sigma$ has a periodic orbit on
which the derivative of the return on a two dimensional
transversal in space is the identity. On this orbit
$g$ changes sign or vanishes identically. Both multipliers
are one on \emph{every} periodic orbit. Throughout the collar
\begin{equation}\label{e:neutral-tau}
                 B\log|d|=2N+o(1)\qquad(t\to0).
\end{equation}
\end{theorem}

\begin{proof}
Write $w,h,l,R,\eta$ as in the proof of
Theorem~\ref{t:closed-characteristic}. The surface is
a torus. Also $h$ cannot vanish identically, by the
argument there for a form normal to the surface.

There is a periodic orbit. Indeed in its absence the
flow would be minimal by the Denjoy--Schwartz theorem
\cite{Schwartz}. Then $h$ would be nowhere zero, by
$Bh=(N-w)h$. The field $B$ would be homotopic through
nonvanishing fields to a constant direction in torus
coordinates.
For this last fact take a small transverse arc
and an orbit segment from its interior back to its
interior with no intermediate intersection. Displace
the segment slightly so as to be transverse, and join
its ends along the arc, choosing the displacement so
that the crossings have one orientation. Rounding
gives an embedded transverse circle. By minimality
this is a global section. Its return is isotopic to
the identity, so a field transverse to the fibres of
the resulting circle fibration is homotopic to a constant
in product coordinates. As $h$ is nowhere zero one
can deform the $\alpha$ axis to the tangent direction
orthogonal to $B$. The planar section argument for the
frame now contradicts the closed lift.

\smallskip\noindent\emph{The two multipliers.}
On a periodic orbit use bars for time means. Its two
logarithmic rates in a transverse section are
$\omega=\bar w$ within the surface and
$q=\overline{\Div B}-\bar w$ normal to it.
By the equations on $\Sigma$,
\[
 \overline{\Div B}=-\eta\bar N,\qquad
 \begin{cases}
  \bar N=\omega,\quad q=-(1+\eta)\omega& (h\ne0),\\
  \bar N=q=-\omega/(1+\eta)&(h=0).
 \end{cases}
\]
In the second line $l$ is nowhere zero on the orbit.
If $\omega\ne0$, use time in the direction $sB$,
$s=\sgn\omega$. The return is a saddle. On the collar
side it has an orbit tending exponentially to the
periodic one with
\[
            \lim_{v\to\infty}v^{-1}\log t(v)=s q<0
\]
in the new flow time $v$. Indeed in eigenvector
coordinates write the return as $(a x,b z)+F(x,z)$
with $0<a<1<b$ and $F$ vanishing to second order.
For small $x_0>0$ on the collar side, prescribe $x_0$,
solve the first recurrence forward and the second
backward from infinity with $F$ evaluated on the
previous sequence. This is a contraction on a small
ball in $\sup_n\delta^{-n}|(x_n,z_n)|$, $a<\delta<1$,
by the two geometric sums. Since the surface is invariant
we may take $x=t$ up to a constant. Successive normal
distances then have ratio tending to $a$.

Along this approaching orbit put $y=sE\tau$.
The equation for $\tau$ gives
\[
 \dot y=a y+c y^2+E d g,\qquad
 a=s\Div B+\frac{\dot E}E,\qquad
 c=2/(2u-1),\qquad
                  \frac{\dot d}d=2sN-2y .
\]
Here $a$ approaches a periodic coefficient $a_0$ of
mean $A=-s\eta\bar N$, and $c$ approaches the constant
$c_0=2/(2u_*-1)$ for the angle $u_*$ on the orbit.
The phase can be fixed since the errors in the return
times are summable. We have
\[
 \limsup_{V\to\infty}\frac1V\int_0^V y\,\dd v
                           \le\max(0,-A/c_0).
\]
For $A>0$ divide by the positive periodic factor
$\exp\int_0^v(a_0(r)-A)\,\dd r$. A value of the quotient above
any fixed positive threshold sufficiently late forces
blowup in finite time, by comparison with a positive
quadratic. For $A<0$ divide instead by the positive
periodic solution
\[
 y_0(v)=\left(\int_v^\infty c_0
               \exp\Big(\int_v^z a_0(r)\,\dd r\Big)\dd z\right)^{-1}
\]
of the limiting equation. The same comparison applies
above any threshold greater than one, since the limiting
quotient equation is $\dot x=c_0 y_0 x(x-1)$.
The mean of $y_0$ is $-A/c_0$ by logarithmic
differentiation.

We conclude
\[
 \liminf_{v\to\infty}v^{-1}\log|d(v)|\ge
 \begin{cases}
     s q(2u_*^2+1)/(u_*^2+2u_*)&(h\ne0),\\
     2s q &(h=0).
 \end{cases}
\]
Either bound contradicts $d=O(t^{2+\epsilon})$.
Thus both multipliers are one.

\smallskip\noindent\emph{The shear.}
Return to positive $B$ time. At a periodic orbit
take coordinates $(z,t)$ on the transverse section,
writing the return and its normal derivative on
$t=0$ as
\[
              (P(z),0),\qquad (C(z),T(z)).
\]
Use $z=0$ on the orbit. The derivative there is
$\left(\begin{smallmatrix}1&C(0)\\0&1\end{smallmatrix}\right)$.
At a point with $h\ne0$ the restriction of $\alpha$
to the section has a nonzero $\dd z$ component.
It is invariant under this matrix, by
$\lie_B\alpha=N\alpha+4p d\beta$ and $\bar N=0$.
Thus $C(0)=0$. We claim more generally that at a
periodic orbit with $C(0)\ne0$ a neighbourhood in
$\Sigma$ consists of periodic orbits with $h=0$.

To prove this, suppose $h=0$ on the orbit. Write the
restriction of $\alpha$ to the section near it as
$H(\dd t-a\,\dd z)$ with $H\ne0$. Denote $a(z,0)$
again by $a(z)$, and put $b(z)=\partial_t a(z,0)$.
The pullback of $\dd t-a\,\dd z$ by the return is a
multiple of itself up to $O(t^2)$, by the same Lie
derivative. The variable time contributes nothing
since $\alpha(B)=0$.
Writing $M$ for the multiple
on the surface gives
\[
 M=T-a(P)C,\qquad a(P)P'=Ma,\qquad
               (\log M)'=b(P)P'-b+O(|a|).
\]
Indeed the normal derivative of the $\dd z$ coefficient
on the left is $M'-b(P)TP'$. The other side gives
$-Mb+O(|a|)$, and $T/M=1+Ca/P'$.

Write $J$ for the positive density of the flux of $B$
on the section at $t=0$. The Jacobian formula for
the flow and the free momentum give
\[
 \log(P'T)+[\log J]=[R]-\eta(\log M+[\log|H|]),
                   \qquad [F]=F(P(z))-F(z) .
\]
Here the last parenthesis is the integral of $N$,
and $\eta$ is constant on each orbit. With $\Pi=P-z$,
integration from any fixed point $z_*$ nearby gives
\begin{equation}\label{e:neutral-shear}
 \begin{split}
 |\log M(z)|&\le c\left(|\Pi(z)|+
                \left|\int_{z_*}^z |a(r)|\,\dd r\right|\right),\\
 \Pi'&=-C a+O(|\Pi|+|\log M|).
 \end{split}
\end{equation}
Indeed $M(z_*)=1$ and $P'T=M(P'+Ca)$.

Every nonperiodic orbit on the torus tends in each
time direction to a periodic orbit. In fact a minimal
set in either limit set is periodic by \cite{Schwartz},
and an increasing local return at a fixed point allows
approach from either side only by convergence. Indeed
on a side from which the return moves away, the
backward iterates stay there, preventing repeated
entries from outside. Intervening fixed points are
barriers.
In particular $h$ cannot vanish on a nonperiodic orbit.
Otherwise consider a limiting periodic orbit, choosing
the return direction towards it. The same equations
apply to the inverse return by reversing time.
On an arbitrarily short interval from zero to a point of
the approaching orbit, $a$ vanishes on all its iterates.
Hence $\sup|a|\le c\sup|\Pi|$ there, by the gaps
between consecutive iterates. Now
\eqref{e:neutral-shear} gives $\sup|\Pi'|\le c\sup|\Pi|$,
impossible on this interval.

If $C(0)\ne0$, keep $C$ away from zero. Suppose there
are points arbitrarily close to zero with $\Pi\ne0$.
On the interval from such a point to the nearest
fixed point towards zero, $a$ has one strict sign
in the interior by the result just proved. Write
$z_*$ for this fixed point, using the inverse if
needed so iterates converge to $z_*$. On the interval,
\[
 |\Pi(z)|\asymp\left|\int_{z_*}^z |a(r)|\,\dd r\right|,
                    \qquad |\log M(z)|\le c|\Pi(z)|.
\]
Indeed integrate the second estimate of
\eqref{e:neutral-shear}. The error is bounded by a
constant times the interval length times the sum of
the supremum of $|\Pi|$ up to $z$ and the integral
on the right. First bound the supremum and then use
the strict sign of $Ca$ for the lower bound. Thus the
product of the $M$ along the orbit has positive limit,
since the gaps sum to a finite length. Yet the product
to step $n$ is $a(P^nz)(P^n)'(z)/a(z)$, which tends
to zero. Indeed $(P^n)'$ at $z$ is comparable to the
ratio of the $n$-th gap to the first, by summing the
distortion of $\log P'$ on disjoint gaps. This proves
the claim about the neighbourhood, since at its fixed
points the nonzero shear requires $h=0$.

Start anywhere with $h\ne0$. The orbit itself if
periodic, and otherwise its limiting periodic orbit,
must have identity return derivative. The two Lie
derivatives of $\alpha,\beta$ on the orbit are
triangular, with off-diagonal coefficient $-g$.
Both diagonal integrals vanish. Thus identity of
the return requires a zero integral of $g$ against
a strictly positive weight, as asserted.

\smallskip\noindent\emph{The limit of the logarithmic derivative.}
Let
$J(v)=\exp\int_0^v\Div B\,\dd r$ along any orbit on
$\Sigma$. The integral of $J$ diverges on both
half-lines. On a periodic orbit this follows from
the multipliers. On any other orbit $h\ne0$ and
\[
 J(v)=e^{R(v)-R(0)}
 \left(\frac{|h(v)|}{|h(0)|}\exp\int_0^v w\,\dd r\right)^{-\eta}.
\]
The surface Jacobian in parentheses after the ratio
tends to zero in both time directions by the gap
estimate above, since the times between successive
returns stay bounded and the transverse densities
stay regular.

At points of the collar approaching $\Sigma$ the
orbits stay in the collar for times tending to infinity
in both directions. On the part at least one time
unit from the ends, $\tau$ is uniformly bounded by
its Riccati equation, since a large value forces
blowup in one time direction. Any subsequential
limit on compact time intervals solves
\[
             B\tau=\tau\Div B+2Q^2\tau^2
\]
on a complete orbit in $\Sigma$. A nonzero solution
would satisfy $(J/\tau)'=-2Q^2 J$, impossible by
the two divergences. This proves \eqref{e:neutral-tau}.
\end{proof}

When the incident angle itself is a coordinate on
the ball, there is a shorter obstruction. On any
smooth surface tangent to $B$ with $W(\alpha)=0$,
a periodic $B$ orbit in a coordinate plane precludes
a closed spin lift along it if the two surfaces are
transverse there. Indeed $h$ is either nowhere zero
or identically zero on this orbit. Thus the $\alpha$
axis can be deformed to the surface normal within
the normal plane of the orbit. Project this normal
to the coordinate plane to obtain the single turn
as before. In particular $Bu=0$ is impossible on
a closed such surface in the angle chart with a
closed lift. A regular level of the restricted angle
would give the forbidden orbit, and no closed surface
lies in a coordinate plane.

\subsection{The first nonzero normal derivative}

If the incident twist has a fixed finite order, the
linear return can be replaced by the first term that
detects this twist. We need only one regular incident
coframe. The orders of the outgoing rows may vary along
the surface.

\begin{theorem}\label{t:finite-boundary}
On a one-sided collar of a connected smooth closed
surface $\Sigma$ take a regular coframe and speeds
$P>Q>0$, of class $C^{m+3}$ up to the surface, with
zero free momentum. Use the notation of
Theorem~\ref{t:neutral-boundary}. Suppose $B$ is
tangent to $\Sigma$ and for a defining coordinate
$t$ and an integer $m\ge1$,
\[
     d=t^m e,\qquad e|_\Sigma\ne0,\qquad
     Bu=O(t^m),\qquad W(\alpha')=0\quad(t>0).
\]
Here $e$ is continuous up to the surface.
Then $\alpha|_{T\Sigma}$ either vanishes identically
or is nowhere zero. If $\Sigma$ lies in a coordinate
ball the frame of $\alpha,B$ has no closed spin lift
along some loop in $\Sigma$.

At constant irrational angle the tangency hypothesis
is automatic.
\end{theorem}

\begin{proof}
At a crossing of $B$ the calculation before
Theorem~\ref{t:neutral-boundary} would give
$m=2u-1$, proving the last assertion.
Use volume $\dd t\wedge\sigma_t$, $\sigma=\sigma_0$
and $q=(Bt/t)|_\Sigma$. Then $\Div B=w+q$ on
$\Sigma$. By tangency $\tau$ extends regularly there,
with
\[
     m q=2N-B\log|e|-2E\tau .
\]
Keep $h,R,\eta$ of Theorem~\ref{t:closed-characteristic}
and put
\[
 \lambda=\eta+2/m,\qquad \delta=\eta/(1+\lambda),\qquad
 F=R+\tfrac1m\log|e|,\qquad G=R-\delta F .
\]
On the invariant set $U=\{h\ne0\}$, elimination of
$q$ and $w$ gives
\[
\begin{aligned}
 (1+\lambda)N &= B\log|h|+BF+2E\tau/m,\\
 B(\tau |h|^\delta e^{-G}) &=
       (2Q^2-2\delta E/m)\tau^2 |h|^\delta e^{-G}.
\end{aligned}
\]
The second equality follows from the limiting
Riccati equation and $\Div B=BR-\eta N$. Its
coefficient can vanish only for
$m=(2u^2+1)/(u^2+2u)$, strictly between one and two.
It is bounded away from zero and has fixed sign.
Since $|h|^\delta e^{-G}$ is bounded above, a nonzero
solution would blow up in finite time in one direction
on the complete orbit. Hence $\tau=0$ on $U$, and
\begin{equation}\label{e:finite-boundary-density}
        w=B\left(\frac{F-\lambda\log|h|}{1+\lambda}\right).
\end{equation}

Suppose $U$ is nonempty and proper. Each orbit there
is periodic. Indeed the surface Jacobian has a
positive lower bound along the orbit by
\eqref{e:finite-boundary-density}. A nonperiodic
orbit would approach a periodic one as in the proof
of Theorem~\ref{t:neutral-boundary}, since the torus
is not minimal. Its Jacobian would tend to zero by
the gap estimate in that proof. Every point of
$\overline U$ is periodic as well. Near a periodic
orbit each periodic point of the flow on a small
transversal must be fixed by the local return, since
otherwise one direction of iteration converges to
a fixed point. Hence the same holds for points of
$\overline U$ on the transversal, excluding approach
by a nonperiodic orbit in this closed set.

Take a periodic orbit in $\partial U$ with transverse
section $(z,t)$, the orbit at $(0,0)$. Denote the
return by $\mathcal R$ and use $\alpha,\beta$ also
for their restrictions to this section. Write
$A=\exp\int N$ up to the return in positive flow time.
Then
\begin{equation}\label{e:finite-boundary-return}
 \mathcal R^*\alpha=A\alpha+
                      t^m(c_1\alpha+c_2\beta),\qquad
                               c_2(0,0)\ne0
\end{equation}
with continuous coefficients. In fact apply variation
of constants to $\lie_B\alpha=N\alpha+4p d\beta$.
The ratio of the evolving normal coordinate to its
initial value stays positive up to the surface. There
the $\beta$ coefficient of the transported $\beta$ is
positive by triangularity, and $e$ has fixed strict
sign. The variable time adds no term since $\alpha(B)=0$.
Let $J$ be the Jacobian of $\mathcal R$ for the flux
area of $B$ on this section. Since
$\Div B=BR-\eta N+O(t^m)$ by the free momentum and
$Bu=O(t^m)$, integration gives
\[
       \log J=R\circ\mathcal R-R-\eta\log A+O(t^m).
\]

On the open set of $z$ with $(z,0)\in U$ we claim
$\mathcal R=\mathrm{id}+O(t^{m+1})$. The return is
the identity at $t=0$. Suppose we have reached
$\mathcal R=\mathrm{id}+t^j Y(z)+O(t^{j+1})$ with
$1\le j\le m$. On the $\partial_z$ component of
\eqref{e:finite-boundary-return}, $\alpha_z\ne0$
at the surface gives $A=1+O(t^j)$.
Thus $J=1+O(t^j)$, whereas its direct expansion gives
$1+jt^{j-1}Y^t+O(t^j)$. Hence $Y^t=0$. The
$\partial_t$ component gives $\alpha(Y)=0$ and so
$Y=0$, proving the claim.

Now $A=1+O(t^m)$ there with a bounded coefficient
of $t^m$ up to $z=0$ by smoothness. In the
$\partial_z$ component the term of order $m$ in
$\mathcal R^*\alpha-\alpha$ is zero. Passing to
$z=0$ in its value from \eqref{e:finite-boundary-return}
gives $c_2(0,0)\beta_z(0,0)=0$, impossible since
$\alpha_z(0,0)=0$ and the two forms are independent.

If $U=\Sigma$, \eqref{e:finite-boundary-density}
gives a regular invariant density. The $\alpha$ axis
can be deformed to the surface normal through a
tangent axis perpendicular to $B$. The torus frame
argument at the beginning of the section applies.
If $U$ is empty use the normal form argument following
\eqref{e:closed-characteristic}, since $Bu=0$ on
$\Sigma$ and $W(\alpha)$ has one sign on the collar.
\end{proof}
\section{The first era at a closed interface}\label{s:transverse-orbits}

With a second passage available, either contracting
field could cross the interface. Following the other
one gives a problem on an interval. At its two ends
the same twist must tend to infinity, or to zero,
according to the field chosen.

\begin{theorem}\label{t:two-boundary}
Let a regular free coframe on a collar of a connected
smooth closed surface $\Sigma$ satisfy the vacuum
momentum with constant irrational angle $u>1$.
At this vertex $F$ assume the terminal tests
\eqref{e:twist-list} on $\Sigma$ and, with the
notation of Theorem~\ref{t:finite-boundary},
\[
       d=t^m e,\qquad e|_\Sigma\ne0,\qquad
          D_{T^3F}=0\quad(0<t<\epsilon)
\]
for a positive integer $m$ and a continuous factor $e$.
Use sufficiently high
finite regularity depending on $u,m$.
Then the incident positive row is either normal to
$\Sigma$ everywhere or nowhere normal. In the latter
case exactly one of the two contracting fields is
everywhere tangent. If $\Sigma$ lies in a coordinate
ball the incident frame has no closed spin lift along
some loop in $\Sigma$.
\end{theorem}

The determinant hypothesis holds if the ordinary
sequence starting at $F$ terminates after at most
two passages throughout the collar. It allows zeros
of $D_{T^2 F}$.

\subsection{Dilation along an orbit}

Write $\alpha,\beta,\gamma$ for the rows and
$B=\alpha\times\beta$, $-C=\alpha\times\gamma$.
Absorb $p=PQ$ into the volume and divide the
velocities by $p$, which preserves momentum and the
reflections. Thus we can take $p=1$. The two fields
cannot both cross at a point. Indeed crossing by
$B$ requires $m>2u$ by the slow test. Now the
dilation with two transverse directions in
Section~\ref{s:division} gives a nonzero third
determinant.

Take $\chi=\beta$ or $\gamma$, $v=u$ or $1/u$
respectively, and $X=\alpha\times\chi$. Let $U$ be
the open set in $\Sigma$ where $X$ is tangent and
the other field crosses. These two open sets partition
the points where $\alpha|_{T\Sigma}\ne0$. As in
Theorem~\ref{t:closed-characteristic} use
\[
 \alpha|_{T\Sigma}=h\,\iota_X\sigma,\qquad
 \eta=\frac{2v+1}{v^2-1},\qquad N=\chi\cdot\curl\alpha .
\]
The equation $Xh=(N-\Div_\sigma X)h$ keeps every
orbit in $U$ there for all flow times. For questions
of surface dynamics extend $X$ by tangential projection
elsewhere. It is nonsingular on $\overline U$.

Suppose an orbit in $U$ tends to periodic orbits in
both directions without itself being periodic. Write
$s$ for flow time, and
\[
 A=\exp\int_0^s N,\qquad H=\exp\int_0^s \Div X,\qquad
                       J=\exp\int_0^s \Div_\sigma X .
\]
Then $J\to0$ at both ends by the gap estimate in
Theorem~\ref{t:neutral-boundary}, and
\begin{equation}\label{e:transverse-flow}
           A\lesssim J,\qquad H\asymp A^{-\eta} .
\end{equation}
Indeed $A=Jh(s)/h(0)$, and the second estimate is
the free momentum in the same form as for $B$.

On an initial section choose $z=t$ and a coordinate
$y$ making the restriction of $\alpha$ proportional
to $\dd y$. Transport $y,z$ along the flow. Take $x$
along the flow with volume $\dd y\wedge\dd z\wedge\dd x$,
normalizing the initial section so that on the orbit
$y=z=0$ we have $\dd x/\dd s=H$. These coordinates
can be used on any finite segment by pullback. Write
\[
        \alpha=a(\dd y+q\,\dd z),\qquad
        \chi=b\,\dd y+c\,\dd z .
\]
On the orbit $a=a(0)A$ by the Lie derivative of
$\alpha$, and the limiting ratio $t/z$ is $H/J$
by the two Jacobians, taking volume
$\dd t\wedge\sigma_t$ with $\sigma_0=\sigma$.
Since $a^2\partial_x q=4pd$ and the initial $q$
vanishes, $q=z^m q_*$ with a regular factor.

Dilate $(y,z)$ by $(\epsilon^{m+1},\epsilon)$ and
remove the leading row factors. The limiting rows
are, in order $\alpha,\chi,$ remaining row,
\begin{equation}\label{e:transverse-limit}
 \dd y+z^m a_*(x)\dd z,\qquad \dd z,\qquad \dd x,
 \qquad f=a_*',\qquad
                 |f|\asymp (H/J)^m A^{-2}.
\end{equation}
Here $a_*(x)=q_*(x,0,0)$. The third determinant still
vanishes for $z>0$. Indeed the powers can first be
removed at positive $\epsilon$, by the row scaling
law in Section~\ref{s:counts}. A constant rescaling of
volume only changes the reflected rows by constant
factors. Then pass to the limit in the signed polynomial.

If $\chi=\beta$, the interval of $x$ is the whole line,
and $|f|\to\infty$ at both ends. In fact
\begin{equation}\label{e:transverse-growth}
     H\to\infty,\qquad |f|\lesssim H^{m+(m+2)/\eta}.
\end{equation}
If $\chi=\gamma$, we have $m>2u$ and
$-\eta=1+(2u+1)/(u^2-1)>1$. Thus
$|f|\lesssim A^{m(-\eta-1)-2}\to0$ at both ends.
We next rule out each possibility.

\subsection{Three alternating reflections}

Let $u>2$, put $\delta=2u-1$, and write
$(a)_j=a(a-1)\cdots(a-j+1)$ with $(a)_0=1$.
The three axes are $1,2,1$ before sorting.
For $\chi=\gamma$, the determinant in
\eqref{e:hankel} uses the derivatives in $z$ of
$z^m f(x)$ in \eqref{e:transverse-limit}.
After removal of nonzero factors its value is
\[
 \det\left(\frac{(m)_{i+j}}{(\delta)_{i+j}}\right)_{0\le i,j\le2}
   =\frac{2m^2(m-1)(m-\delta)^2(m-\delta+1)}
     {\delta^3(\delta-1)^3(\delta-2)^2(\delta-3)}\ne0 .
\]
For $\chi=\beta$ it instead gives
\[
       \det(g_{i+j})_{0\le i,j\le2}=0,\qquad
                    g_j=f^{(j)}/(\delta)_j .
\]
Indeed the second alternating row has zero first
component, so that the recursion for the moments in
\eqref{e:hankel} is linear.

On an interval where $K=g_0g_2-g_1^2\ne0$, write
$g_{j+2}=b g_{j+1}-c g_j$ for $j=0,1,2$.
Differentiating the first two identities gives
$b'=2c-b^2$, $c'=-bc$, and $K'=(\delta-2)b K$.
Thus for $Q'/Q=b$ we have $Q''=2cQ$, $Q'''=0$
and $K$ is a nonzero constant times $Q^{\delta-2}$,
taking $Q>0$. A finite endpoint would give a root
of $Q$ and an irrational order of $K$, excluded by
regularity above $2\delta$. If $Q$ is constant,
$f$ is affine. Otherwise $Q$ has conjugate nonreal
roots $a,\bar a$, and $f$ is a real linear combination
of the real and imaginary parts of $(x-a)^\delta$.
Indeed these give independent solutions of the first
recurrence. Every nonzero combination changes sign
since the argument varies by $\delta\pi$. Finally
if $K$ is identically zero, $|f|^{1/\delta}$ is
affine. All alternatives contradict the behaviour
of $f$ on the line.

\subsection{Three different axes}

For $1<u<2$ put
\[
\begin{gathered}
 E=2p-Q^2,\qquad G=2p-P^2,\qquad L=P^2+Q^2,\qquad
 p_1=p-Q^2,\\
 E_1=(3-u)p_1,\qquad s_1=(P-Q)^2,\qquad
                     d=\frac{z^m f}{4p}.
\end{gathered}
\]
Use the rows of \eqref{e:transverse-limit}. The first
two rows after one step, up to signs, are
\[
    \alpha_1=d\beta+\tau\alpha,\qquad
    \beta_1=d\gamma+\psi\alpha .
\]
Thus $d_1=W(\alpha_1)/(4p_1)$, $B_1=\alpha_1\times\beta_1$
and the next positive row is
\[
 \alpha_2=d_1\beta_1+
    \frac{\beta_1\cdot\curl\alpha_1-\tfrac12 B_1\log|d_1|}
         {E_1}\alpha_1 .
\]
Where $d_1\ne0$ we have $W(\alpha_2)=0$.

Take first $\chi=\beta$. Then
\[
 \tau=-\frac{f'}{2E f},\qquad \psi=\frac{m}{2Gz},\qquad
        r=\frac{d_1}{d}=\frac{2Q^2\tau^2-\tau'}{4p_1}.
\]
On $r\ne0$ put $w=(r'/(2r)-L\tau)/E_1$.
Since $\beta_1\cdot\curl\alpha_1=-2Q^2 d\psi\tau$
and $B_1$ projects to $-d(\psi\partial_x+\tau\partial_z)$,
\[
       \alpha_2=d\psi\big((r+w\tau)\alpha+
                           d w\,\dd z+(d r/\psi)\,\dd x\big).
\]
The twist equation reduces to
\begin{equation}\label{e:transverse-riccati}
   w'=\frac{2G}{m}\tau w-2s_1 w^2-2(P^2-G/m)r .
\end{equation}
Indeed writing $R=r+w\tau$ the equation after removing
common factors is
\[
  4pR^2+(w'-2E\tau w)R-wR'-2G(1+1/m)rR=0 .
\]
Substitute $r',\tau'$ and divide by $r$.

At a finite endpoint $x_*$ of a component of $r\ne0$,
$w$ must be unbounded by the equation for $r'$.
Then $w=1/(2s_1(x-x_*))+O(1)$ by
\eqref{e:transverse-riccati}, using the regular
equation for $1/w$ near zero. Hence $|r|$ has order
$E_1/s_1=(3-u)/(u-1)$, again impossible at sufficiently
high regularity. Thus $r$ is either identically zero
or nowhere zero. In the former case $|f|^{1/(2u-1)}$
is affine. If $r<0$, then $\tau'>2Q^2\tau^2$ is
impossible on the line.

For $r>0$ take $a=|f|^{G/(mE)}$ and $\dd\xi=\dd x/a$.
This new interval is still the whole line. Indeed
by \eqref{e:transverse-growth} we have $a\lesssim H$,
since
\[
            \frac GE(1+3/\eta)<1 .
\]
But \eqref{e:transverse-riccati} gives
$\partial_\xi(aw)<-2s_1(aw)^2$, the same obstruction.

For $\chi=\gamma$ instead put
\[
 \tau=b/z,\quad b=\frac m{2E},\qquad
 \psi=-\frac{f'}{2G f},\qquad
 \frac{d_1}d=\frac c{z^2},\qquad
                  c=\frac{b(2Q^2 b-1)}{4p_1}>0 .
\]
The last inequality uses $m>2u$. The projected
$B_1$ is $d(\tau\partial_x+\psi\partial_z)$ and
the curl contraction is again $-2Q^2 d\psi\tau$.
Thus with $K=(1/b-L)/E_1$,
\[
 \begin{aligned}
  \alpha_2&=\frac d{z^2}
        \big(c d\,\dd z+b K z\psi d\,\dd x+R\psi\alpha\big),\\
  R&=c+b^2 K=\frac{b(u+1)(1-m)}{4E_1}\ne0 .
 \end{aligned}
\]
Expanding its twist gives
\[
        c\psi'=(4pR-2Gc-(m+1)bK)\psi^2 .
\]
Since $|f|$ tends to zero at both ends, it has an
interior maximum. There $\psi=0$, so $\psi$ vanishes
identically, a contradiction.

\begin{proof}[Conclusion of the proof of Theorem~\ref{t:two-boundary}]
If either open set $U$ is nonempty and proper, every
orbit there is periodic. Indeed a nonperiodic orbit
would approach periodic orbits in both directions by
the Denjoy--Schwartz theorem and the local return
argument in Theorem~\ref{t:neutral-boundary}. Its
limit sets lie in $\overline U$, where $X$ is nonzero,
and the whole surface cannot be minimal. We have just
excluded such an orbit. Now the return calculation
\eqref{e:finite-boundary-return} excludes a boundary
point of $U$. It applies on $\overline U$ since $X$
is tangent and nonzero there and every point of the
closure is periodic by the same transversal argument.
The calculation uses only $d=t^m e$, the free
momentum and the Lie derivative along $X$, with
$\eta$ of either sign.

Consequently either $\alpha$ is everywhere normal
or one of the two fields is everywhere tangent with
$h\ne0$. In the normal case use the last step of
Theorem~\ref{t:finite-boundary}. Otherwise the field
is either minimal or has only periodic orbits.
In the first case it has a global transverse circle
as in Theorem~\ref{t:neutral-boundary}. In the second
it gives a circle fibration as in the proof of
Theorem~\ref{t:closed-characteristic}. In either
case it is homotopic to a constant in torus coordinates.
We may use either $B$ or $-C$ in the frame since
they are homotopic through nonzero fields in
$\ker\alpha$. Deform the $\alpha$ axis to the normal
as before and apply the torus frame argument in a ball.
\end{proof}

\subsection{A whole alternating sequence}

The orbit argument extends through any number of
passages retaining the same exterior field. We use the
orders of the first and last determinants. The last
one can vanish to higher order than the sum predicted
by the leading twists. The denominator of a rational
approximation will retain its order in this case too.

\begin{theorem}\label{t:alternating-boundary}
In Theorem~\ref{t:two-boundary} take $2\le n<u$ and
replace the third determinant condition by
\[
      D_{T^n F}=t^j e_*,\qquad e_*|_\Sigma\ne0,\qquad
                    D_{T^{n+1}F}=0\quad(0<t<\epsilon)
\]
with $j$ a positive integer and $e_*$ continuous.
The same conclusions hold at sufficiently high finite
order depending on $m,j,u$. In this case $B$ is
everywhere tangent.
\end{theorem}

\begin{proof}
The $n+1$ axes alternate between $1,2$. At a crossing
by $B$ we would have $m>2u$. In coordinates straightening
$B$, the leading determinant in \eqref{e:hankel} at the
crossing is a nonzero factor times
\[
       \det\left(\frac{(m)_{i+k}}{(\delta)_{i+k}}
                                      \right)_{0\le i,k\le n},
                         \qquad \delta=2u-1 .
\]
Indeed the twist has order $m$ in the flow coordinate
and the quadratic terms of the moment recursion have
strictly higher orders. After row rescalings the columns
are the values at $0,\ldots,n$ of the polynomials
$(m-X)_k(\delta-X-k)_{n-k}$. They are independent
by evaluation at $m,m-1,\ldots,m-n$. This proves
tangency.

As in Theorem~\ref{t:two-boundary} it suffices to
exclude a nonperiodic orbit on $h\ne0$ approaching
periodic orbits at both ends. Use its flow coordinates
above with $\chi=\beta$. In the following calculation
use $x$ multiplied by $2Q^2$ so the moment derivative
$\partial_r$ of \eqref{e:hankel} is $\partial_x$.
This changes only fixed factors in
\eqref{e:transverse-limit} and \eqref{e:transverse-growth}.

\smallskip\noindent\emph{Keeping the last determinant.}
In the original coframe on $y=0$, before passing to
the dilated limit, use $f_i,\rho,\kappa$ of the moment
recursion in \eqref{e:hankel}. Put
\[
     g_i=f_{i+1},\qquad
     K=\det(g_{i+k})_{0\le i,k<n},\qquad
     \sigma_*=\delta-2n+2>1 .
\]
Since each $g_i$ is divisible by $z^m$, we have
$j\ge mn$. Write $K=z^j K_*$ with $K_*(x,0)\ne0$.
By \eqref{e:hankel} and \eqref{e:transverse-flow},
\begin{equation}\label{e:orbit-denominator}
\begin{aligned}
 |K_*(x,0)|&\asymp A^{-2n}H^{-n(n-1)}(H/J)^j\\
            &\asymp H^{j-n(n-1)+2n/\eta} J^{-j}.
\end{aligned}
\end{equation}
Here the transverse determinant of the two incident
rows is $H$ along the orbit since it is the coefficient
of $B$ before the constant change of $x$. The constants
in the comparison are uniform by the two nonvanishing
determinant factors on the compact surface.

On $z>0$ the next Hankel determinant vanishes. Thus
there are unique coefficients $T_l$, $T_0=1$, with
\[
            \sum_{l=0}^n T_l g_{n+i-l}=0,\qquad
                                         0\le i\le n .
\]
The first $n$ equations have determinant $\pm K$.
Put $T=\sum_{l=0}^n T_l w^l$ and take $P$ of degree
at most $n$ such that
\[
           P/T=\sum_{i\ge1} f_i w^i+O(w^{2n+2}).
\]
Only coefficients through $2n+1$ are used here.
These polynomials are relatively prime with maximum
degree $n$, since a lower degree would give a relation
among the columns of $K$. Hence, with
$\partial=\partial_x+\partial_w$,
\begin{equation}\label{e:orbit-pade}
         \partial T=\rho\kappa P/w+
                         (T_1-\rho\kappa f_1)T .
\end{equation}
In fact $R=P/T$ satisfies
$w\partial R=\rho R(1-\kappa R)-w\partial_x f_0$
exactly. After clearing $T^2$ the residual has degree
at most $2n+1$ and vanishes to order $2n+2$ by the
recursion. Thus $\partial T-\rho\kappa P/w$ and
$\partial P-\rho P/w+T\partial_x f_0$ are the same
polynomial multiple of $T,P$ respectively, necessarily
constant in $w$. Evaluate at zero.

The coefficient $T_1$ has the special formula
\[
                   \partial_x\log|K|=-\sigma_* T_1.
\]
Indeed
$\partial_x g_i=(\delta-i)g_{i+1}
  -\rho\kappa\sum_{a+b=i-1}g_ag_b$.
The sums give strictly lower triangular row and
column additions in differentiating the determinant,
by splitting at $a$ equal to the row index. Split
the linear coefficient at entry $(i,k)$ as
$(\delta/2-i)+(\delta/2-k)$. Only shifting the last
row and column contributes.

It follows that $T_1$ is regular up to $z=0$ by
division of $K$ by $z^j$. Equation \eqref{e:orbit-pade}
then determines $T_{l+1}$ regularly from $T_0,\ldots,T_l$
and their first derivatives, since the coefficient
of $w^{l+1}$ in $P$ uses only these entries.
At $z=0$ we have $P=0$. With
$Q_*(x)=|K_*(x,0)|^{1/\sigma_*}$ this gives
\[
  \partial(Q_* T)|_{z=0}=0,\qquad
              Q_*(x)T(x,0,w)=Q_*(x-w).
\]
In particular $Q_*$ is a strictly positive polynomial
of degree $d_*\le n$ on the line. The degree is
positive by \eqref{e:orbit-denominator}, since
$2/\eta>u-1>n-1$.

\smallskip\noindent\emph{Two ends of the line.}
Divide the recurrence at $i=0$ by $z^m$ and pass to
the limit. The function $f$ in \eqref{e:transverse-limit}
satisfies
\[
      \sum_{l=0}^n
        \frac{(-1)^l Q_*^{(l)}(x)}{l!}
                       \frac{f^{(n-l)}(x)}{(\delta)_{n-l}}=0 .
\]
Moreover
\begin{equation}\label{e:orbit-f-growth}
                |f(x)|\lesssim(1+|x|)^{\delta-n+1}.
\end{equation}
Indeed \eqref{e:orbit-denominator} gives
$Q_*^{\sigma_*}\asymp
 |f|^n H^{-n(n-1)}(H/J)^{j-mn}$, and
$H\lesssim 1+|x|$ since $\partial_x H$ is bounded.

These two facts force $f$ to be a polynomial.
The equation admits the polynomials of degree below
$n-d_*$ and, for each root $a$ of $Q_*$ of multiplicity
$b$, the solutions
\[
           \partial_a^l(x-a)^\delta,\qquad 0\le l<b.
\]
Indeed substitution without differentiation gives
$(x-a)^{\delta-n}Q_*(a)$. Choose the branches asymptotic
to $x^\delta$ at positive infinity. The listed
solutions are independent. For a combination of the
powers write $\mathcal L$ for the corresponding
combination of derivative evaluations at the roots.
The coefficients at infinity of the first $d_*$
powers $x^{\delta-i}$ are nonzero factors times
$\mathcal L(a^i)$. Their vanishing implies
$\mathcal L=0$ by polynomial interpolation with
multiplicities. Thus the list spans.

By \eqref{e:orbit-f-growth} the first $n-1$ coefficients
must vanish at both infinities. At negative infinity
the evaluations from the two half planes acquire the
distinct factors $e^{\pm i\pi\delta}$, up to a common
sign in each degree. Hence the evaluations in each
half plane separately annihilate the powers of degrees
$0,\ldots,n-2$. Since the total multiplicity there is
$d_*/2\le n-1$, both sets of evaluations vanish.

\smallskip\noindent\emph{Return orders.}
Write $k$ for the degree of $f$. At positive infinity,
\eqref{e:transverse-limit} and \eqref{e:orbit-denominator}
give $H\asymp x^\lambda$, $J\asymp x^{-\gamma}$, where
\[
\begin{aligned}
      (m+2/\eta)\lambda +m\gamma &=k,\\
  (j-n(n-1)+2n/\eta)\lambda+j\gamma &=d_*\sigma_* .
\end{aligned}
\]
The determinant is $2(j-mn)/\eta+mn(n-1)>0$.
On a transverse interval to the limiting periodic orbit
in $\Sigma$ let $r_i>0$ be the successive return
coordinates decreasing to zero and $x_i$ their flow
coordinates. Then
\[
   r_i-r_{i+1}\asymp J(x_i),\qquad
       x_{i+1}-x_i\asymp H(x_i),\qquad x_{i+1}\asymp x_i
\]
by bounded return times and the gap estimate. Summing
gives $r_i\asymp\int_{x_i}^\infty x^{-\gamma-\lambda}\dd x$.
Thus $\tau_*=\lambda+\gamma-1>0$. The return displacement
and $h$ on this transversal have respective orders
\[
        q=\gamma/\tau_*,\qquad
           l=(\lambda/\eta-\gamma)/\tau_* ,
\]
since $|h|\asymp A/J$. Both are nonnegative integers
by Taylor expansion, with $q>0$. Only finite regularity
is needed since $k,d_*$ have finitely many possible
values before this test.

The first equation for the exponents now reads
\[
        k=m+\frac{m+2(q+l)}{(1+\eta)q+\eta l-1}.
\]
Thus $\eta$ is rational and so are $\lambda,\gamma$.
The second equation then makes
$\sigma_*=2u-2n+1$ rational. This contradiction rules
out the orbit, completing the proof by the return and
frame argument of Theorem~\ref{t:two-boundary}.
\end{proof}
\section{The order of the twist on a closed leaf}
\label{s:holonomy}

Consider a closed leaf of the incident contracting plane.
We allow the angle to vary along each characteristic.
The order at which the incident twist appears can then
be read from two returns. One follows a characteristic
of the leaf. The other transports the normal coordinate
around a fundamental polygon. Its displacement measures
the twist integrated over the whole leaf.

\begin{theorem}\label{t:holonomy}
Let $\Sigma$ be a smooth connected closed surface
embedded in a coordinate ball. Suppose $\alpha$ is
normal to $\Sigma$ and the frame of $\alpha,B$ has
a closed spin lift along every loop of $\Sigma$.
Use the incident coframe, speeds $P>Q>0$ and reflection
of Section~\ref{s:closed-surfaces}. On a one-sided
collar suppose
\[
          d=\frac{W(\alpha)}{4PQ}=t^j f,\qquad
          f\ne0,\qquad W(\alpha')=0 ,
\]
with defining coordinate $t$ and integer $j\ge3$.
Use $C^{j+3}$ regularity up to the leaf for the
coframe, speeds and $f$.

There are periodic orbits of $B$ on $\Sigma$ approached
by nonperiodic ones. If the linear return in space on
any such orbit $\Gamma$ differs from the identity, then
$j=2k$ is even. Transport in $\ker\alpha$ around
$\Gamma$ displaces the normal coordinate at order
exactly $k$. Transport around every loop on the leaf
has derivative one.

In particular, for odd $j$ the twist $W(\beta)$ changes
sign or vanishes identically on each of these limiting
orbits.
\end{theorem}

\begin{proof}
We use the notation $p=PQ$, $E=2p-Q^2$,
$N=\beta\cdot\curl\alpha$ and $g=W(\beta)$. Recall
\begin{equation}\label{e:holonomy-transport}
\begin{aligned}
 \lie_B\alpha&=N\alpha+4p d\beta,&
 \lie_B\beta&=-g\alpha+(\Div B-N)\beta,\\
 E\tau&=N-\tfrac12 B\log|d|,&
 B\tau&=d g+\tau\Div B+2Q^2\tau^2 .
\end{aligned}
\end{equation}
Here the last equation expresses the integrability of
$\alpha'=d\beta+\tau\alpha$.

\smallskip\noindent\emph{The normal multiplier.}
Write $\alpha=a(\dd t-tq(t))$ in a product collar,
with $q(t)$ tangential. Put $q=q(0)$, a closed form
since $W(\alpha)=O(t^2)$. The field $B$ is tangent
to $\Sigma$ and nonzero, so $\Sigma$ is a torus.
As in the proof of Theorem~\ref{t:neutral-boundary},
there must be a periodic orbit. Otherwise the direction
of $B$ would be homotopic to a constant in product
coordinates, contrary to the spin assumption with
$\alpha$ normal. The same argument excludes a torus
filled by periodic orbits. Each nonperiodic orbit
tends to a periodic one in each time direction.

The function $\tau$ extends regularly to $\Sigma$,
since $Bt=tq(t)(B)$. On the leaf
\begin{equation}\label{e:holonomy-leaf}
     E\tau=BL-(j/2-1)q(B),\qquad
     L=\log\frac{|a|}{\sqrt{|f|}} ,
\end{equation}
by $N=B\log|a|+q(B)$. The period of $q$ on a periodic
orbit is the logarithm of the normal multiplier.
All the orbit circles are essential by the turning
number and therefore parallel up to orientation.
If one such period is nonzero, all are nonzero.
By \eqref{e:holonomy-transport} the zero set of $\tau$
on $\Sigma$ is invariant. By \eqref{e:holonomy-leaf}
it misses every periodic orbit, hence is empty.
But then the closed form $\dd L-(j/2-1)q$ is strictly
of one sign on $B$. Rotating the field into its
kernel gives the same contradiction to the spin lift
as at the beginning of Section~\ref{s:closed-surfaces}.
Thus every orbit circle has normal multiplier one,
and $\tau$ vanishes there.

\smallskip\noindent\emph{A return near the orbit.}
On a section through $\Gamma$ take coordinates $(z,t)$
with $\Gamma$ at the origin and $\alpha=A\dd t$ on
the section. This just changes the defining coordinate
by a unit. Write the return as $(U(z,t),V(z,t))$.
We have $V(z,0)=0$, $V_t(0,0)=1$ and
\begin{equation}\label{e:holonomy-section}
       V_z=O(|t|^j),\qquad V_{zt}=O(|t|^{j-1})
\end{equation}
by the first Lie derivative in
\eqref{e:holonomy-transport}. The variable return
time does not contribute since $\alpha(B)=0$.
For convenience extend the coframe, speeds and $f$
smoothly to the available order across $t=0$ and
use $d=t^j f$ and the same definition of $\tau$
there. Taylor's theorem gives the transport equations
up to errors $O(|t|^j)$ also for negative $t$,
which suffices for \eqref{e:holonomy-section} and
the estimates below.

We can approach the origin through points with
\begin{equation}\label{e:holonomy-points}
     U(z,t)=z,\quad t\ne0,\qquad
              |U_z(z,t)-1|/|t|\longrightarrow\infty .
\end{equation}
If $U_z(0,0)\ne1$ this follows by implicit solution
for $z$. Otherwise $U_t(0,0)\ne0$ by hypothesis.
Write $\pi(z)=U(z,0)-z$. It is nonzero arbitrarily
near zero because $\Gamma$ is approached by a
nonperiodic orbit. At some sequence of such points
$|\pi'|/|\pi|\to\infty$, since a uniform bound
would force $\pi=0$ by integration. Solve for $t$
there, obtaining $|t|\asymp|\pi(z)|$ and
\eqref{e:holonomy-points}.

Suppose $V(0,t)-t$ has first nonzero term $c t^m$
with $m\le j$, so $m\ge2$. At the points of
\eqref{e:holonomy-points} we have
\[
   V=t+(c+o(1))t^m,\qquad
   V_t=1+(mc+o(1))t^{m-1}
\]
by \eqref{e:holonomy-section}. Transport
$\alpha/\sqrt{|d|}$ over this return and evaluate
on $\partial_t$. With $v$ the flow time and $T$
the return time we find
\begin{align*}
 \int_0^T E\tau\,\dd v
 &=\log V_t-\tfrac j2\log(V/t)
   +\left[\log\frac{|A|}{\sqrt{|f|}}\right]+O(|t|^j)\\
 &=(m-j/2)c t^{m-1}+o(|t|^{m-1}) .
\end{align*}
The brackets denote the change from $(z,t)$ to
$(z,V)$. The off-diagonal term in the first transport
equation contributes a relative error $O(|t|^j)$,
since the time is bounded and the normal distance
stays comparable to $|t|$.

Let $J(v)=\exp\int_0^v\Div B\,\dd v'$ and
$\tau_0=\tau(z,t)$. As $\tau_0\to0$ the last
transport equation gives
\[
    \tau(v)=J(v)\tau_0+O(\tau_0^2+|t|^j).
\]
If $m\ne j/2$, positivity of $EJ$ now implies
$|\tau_0|\asymp |t|^{m-1}$. The flux of $B$ on
the section has smooth nonzero density, changing by
$O(|t|^m)$ at these points. Thus
\[
       J(T)=(U_z V_t-U_t V_z)(1+O(|t|^m))
            =U_z+O(|t|^{m-1}).
\]
Since $\tau(T)-\tau_0=O(|t|^m)$, this gives
$|U_z-1|=O(|t|)$, contradicting
\eqref{e:holonomy-points}. Hence $m=j/2$ whenever
the displacement is detected through order $j$.

\smallskip\noindent\emph{The commutator.}
Use the product projection of the collar, taking
the section above to project on a transverse arc
and its $t$ lines to be fibres. Transport a small
initial height $t>0$ in $\ker\alpha$ along the two
generators of the torus, the first being $\Gamma$.
Call the resulting maps $H_1,H_2$. Then
\begin{equation}\label{e:holonomy-commutator}
 \begin{aligned}
    H_1(t)&=V(0,t)+O(t^{j+1}),\\
    |H_1(H_2(t))-H_2(H_1(t))|&\asymp t^j .
 \end{aligned}
\end{equation}
Indeed use a fundamental square with coordinates
$(x,y)$ and horizontal lifts
$\partial_x+b\partial_t,\partial_y+c\partial_t$.
Their vertical bracket has coefficient
$K=c_x+b c_t-b_y-c b_t$, a nonvanishing multiple
of $t^j$ by the twist hypothesis. Lift first along
the left edge and then along each horizontal line.
The resulting height $h(x,y)$ satisfies
\[
    \partial_x(h_y-c)=b_t(h_y-c)-K,\qquad
                       (h_y-c)|_{x=0}=0 ,
\]
with coefficients at height $h$. Throughout the
square $h\asymp t$. Thus on the right edge $h_y-c$
has one sign and size comparable to $t^j$. Comparison
with transport up the right edge proves the second
line. The same calculation on a homotopy of based
loops bounds the change of final height by $O(t^j)$
times the swept area counted with multiplicity, for
paths of bounded length. The orbit from $(0,t)$ to
its return, closed along the section at constant
height $V(0,t)$, is horizontal. Its projection
differs from $\Gamma$ by $O(t)$ in $C^1$ on the
orbit segment and a closing arc of length $O(t)$.
A homotopy in a tubular neighbourhood therefore
gives the first line.

If $H_1$ agreed with the identity through degree $j$,
the commutator estimate would fail. Thus the first
displacement has order $k=j/2$. Since $k>1$ and
$k<j$, comparison of the two compositions at degree
$k$ gives $H_2'(0)^k=H_2'(0)$, hence $H_2'(0)=1$.
The closed form $q$ has zero periods on both
generators.

Finally, if the linear return is the identity, the
two Lie derivatives in \eqref{e:holonomy-transport}
on the orbit form a triangular system with identity
monodromy. Its off-diagonal entry is the integral
of $-g$ against a strictly positive weight. This
proves the assertion for odd $j$.
\end{proof}
\section{Zeros of the contracting fields on a closed surface}
\label{s:surface-zeros}

At a simple zero of the determinant the two contracting
fields can have different orders. After removal of these
orders the leading fields can still vanish at individual
points, or become parallel on part of the surface.
The normal momentum gives a restriction on the topology
in this case. It applies even without a spin lift.

\begin{theorem}\label{t:surface-zeros}
Let $\Sigma$ be a connected oriented closed surface with
a collar $0<t<\delta$ carrying a regular free coframe,
positive speeds $P>Q$, zero free momentum and
$S\wedge\dd S=0$. Use a smooth volume form up to $\Sigma$.
Suppose
\begin{equation}\label{e:surface-zeros-orders}
 D=t^j d,\quad B=t^b V,\quad C=t^c Z,\quad X_1=t^z U,
 \qquad b+c+z=2j-1,\quad b+c\ge j\ge1 ,
\end{equation}
with nonnegative integer orders. Assume $d,V,Z,U,P,Q$
extend in $C^3$ up to $\Sigma$, with $d\ne0$, $P>Q>0$
and $P/Q$ constant there. Suppose $V,Z$ are independent
at some point of $\Sigma$.

Then $V,Z$ are tangent on $\Sigma$. Their area determinant
vanishes on a nonempty finite union of disjoint regular
circles. Each component cut out by the circles has negative
Euler characteristic. In particular the genus is at least
two. On at least one boundary circle of each component,
both $V$ and $Z$ have saddle zeros, alternating along the
circle. The regions of each sign of the area determinant
have the same total Euler characteristic.
\end{theorem}

For $j=1$ the order condition just asks for one factor of
$t$ between the two fields. In general it says that in
the basis with normal vector $T=t\partial_t$, the order
of the determinant of $U,Z,V$ is zero. This will retain
the full momentum at the surface.

\subsection{The normal momentum}

Absorb $p=PQ$ in the volume form and divide $\mu_i$ by $p$.
This divides $D,X_i,S$ by $p$ and preserves the equations
and orders. Thus take $p=1$. With $e_i$ dual to $\theta_i$
and $M=\sum_i\mu_i e_i\otimes\theta_i$, the momentum is
\begin{equation}\label{e:normal-test-momentum}
        \Div(MT)=\sum_i\mu_i(\lie_T\theta_i)(e_i)
\end{equation}
for every test field $T$, by expansion in volume coordinates.
Use the constants on $\Sigma$
\[
 h=2+P^2,\qquad k=2+Q^2,\qquad \Delta=h-k,\qquad
                    L=hb+kc-2j>0 .
\]
Write the volume as $\dd t\wedge\sigma_t$ and $\sigma=\sigma_0$.
Let $Y,W$ be the projections of $V,Z$ on $\Sigma$, and
$a=\sigma(W,Y)$. Wherever $V,Z$ are independent, the
tangency calculation of Section~\ref{s:closed-surfaces}
applies with $\omega=\iota_V\iota_Z\mathrm{vol}$ and
$s=b+c\ge j$. Thus $\{a\ne0\}$ is nonempty and on it
$V,Z$ are tangent. Also $U$ is tangent there since
$\omega(U)=t d^2$.

In the basis with normal vector $T=t\partial_t$, write
the limiting fields as
\[
             V=Y+vT,\qquad Z=W+wT .
\]
Here $v,w$ are the boundary values of $\partial_t(Vt)$,
$\partial_t(Zt)$, defined on all of $\Sigma$.
Use the same convention for $U$. On the closure of
$\{a\ne0\}$ the three limiting fields $U,Z,V$ have
determinant $d^2$ with respect to $(\dd t/t)\wedge\sigma$.
Indeed this holds before taking the limit by
\eqref{e:surface-zeros-orders}. In particular
\[
       \lambda=w\iota_Y\sigma-v\iota_W\sigma,\qquad
       \iota_R\sigma=\lambda
\]
give $R\ne0$ wherever $a=0$ on this closure.
The limiting form of $t^{-b-c-1}S$ in the dual basis is
$a\,\dd t/t+\lambda$. By integrability,
\begin{equation}\label{e:surface-zeros-q}
 q=-\lambda/a,\qquad \dd q=0,\qquad q(Y)=v,\quad q(W)=w
                         \quad (a\ne0).
\end{equation}
In particular $Ra=a\Div_\sigma R$ everywhere.

On $\{a\ne0\}$, equations \eqref{e:surface-normal} read
\begin{equation}\label{e:surface-zeros-tangent}
 \begin{split}
 \Delta\Div_\sigma Y+(L+h)v&=Y(2\log|d|-k\log|a|),\\
 -\Delta\Div_\sigma W+(L+k)w&=W(2\log|d|-h\log|a|).
 \end{split}
\end{equation}
For the remaining equation expand $T$ in $U,Z,V$
with coefficients $\xi,\zeta,\upsilon$. Define
$F=k\zeta W+h\upsilon Y$ using the limiting coefficients.
This field extends regularly to the closure by the
determinant identity. We claim
\begin{equation}\label{e:surface-zeros-flux}
              \Div_\sigma F+q(F)=-L .
\end{equation}
Indeed $MT=\mu_1T-k\zeta Z-h\upsilon V$ at the limit,
and the ambient divergence of $fT$ tends to $f$ there.
The coframe in the dual basis has row powers $j-z,j-c,j-b$,
with regular invertible remaining matrix. The right side
of \eqref{e:normal-test-momentum} thus tends to
$(j-z)\mu_1+(j-c)\mu_2+(j-b)\mu_3=\mu_1+L$.
This proves \eqref{e:surface-zeros-flux}.

\subsection{The zeros of the area determinant}

Consider the boundary of $\{a\ne0\}$. Near it take
$\sigma(R,N)=1$ and write
\[
       Y=fR-avN,\qquad W=gR-awN,\qquad fw-gv=1 .
\]
The last identity follows from the definition of $R$.
On the boundary put $\kappa=Na$, so $\dd a=\kappa\lambda$.
This number is constant along each orbit of $R$ there,
by $Ra=a\Div_\sigma R$ and $\lie_R\lambda=(\Div_\sigma R)\lambda$.
Taking the limit in \eqref{e:surface-zeros-tangent} gives
\begin{equation}\label{e:surface-zeros-circle}
\begin{aligned}
 \Delta Rf+H v&=f(2R\log|d|-h\Div_\sigma R),&
 H&=L+h-h\kappa,\\
 -\Delta Rg+K w&=g(2R\log|d|-k\Div_\sigma R),&
 K&=L+k-k\kappa .
\end{aligned}
\end{equation}
For example $Y\log|a|=f\Div_\sigma R-vNa$ and
$\Div_\sigma Y$ differs from this by $Rf-a\Div_\sigma(vN)$.

On a periodic orbit, if $HK>0$ then $f,g$ have no
zeros. Indeed at a zero of $f$ we have
$\Delta Rf=H/g$, and at a zero of $g$ we have
$\Delta Rg=K/f$. These would give opposite degrees
for the same map $(f,g)/|(f,g)|$ around the circle,
by counting crossings of the two axes. In this case
\begin{equation}\label{e:surface-zeros-period}
                     \int\Div_\sigma R\ne0
\end{equation}
in flow time. Otherwise division by $f,g$ and integration
in \eqref{e:surface-zeros-circle} would give zero integrals
for both $v/f$ and $w/g$, whose difference has strict sign.

There is no boundary point with $\kappa=0$. Otherwise
the compact invariant set of such points contains a
periodic orbit by the Denjoy--Schwartz theorem
\cite{Schwartz}, since $R$ is nonsingular on this proper
set. By \eqref{e:surface-zeros-period} the orbit is
hyperbolic. Choose time so the transverse return $P_0$
is contracting, with fixed point zero. A transverse
coordinate $x$ gives $\lambda=l(x)\,\dd x$, $l\ne0$,
on the transversal. Invariance of $\lambda/a$ gives
\[
       A(P_0x)=P_0'(x)A(x),\qquad A=a/l .
\]
This holds also at zeros by invariance of $\{a=0\}$.
Since $A(0)=A'(0)=0$, iteration gives $A=0$ near zero.
Indeed $|P_0^n x|/(P_0^n)'(x)\le C|x|$ by summing
the distortion of $\log P_0'$ on the contracting intervals.
This contradicts approach from $a\ne0$.

All boundary zeros are therefore regular. The closure
of $\{a\ne0\}$ is open and hence is the whole surface.
Tangency follows everywhere and the zero set consists
of finitely many regular circles. We allow for the moment
the possibility of an empty zero set.

\subsection{Winding and flux on the components}

Let $\Omega$ be a component of $\{a\ne0\}$. Near any
boundary circle put $r=1/\kappa$. Then
\begin{equation}\label{e:surface-zeros-residue}
                  q+r\,\dd\log|a|
\end{equation}
extends as a regular closed form since $\dd a=\kappa\lambda$
on the circle. Its evaluation on $R$ there is
$r\Div_\sigma R$.

First $q$ cannot be exact on $\Omega$. Otherwise on every
boundary circle the integral in \eqref{e:surface-zeros-period}
vanishes. Thus $HK\le0$, so $1+L/h\le\kappa\le1+L/k$
and $0<r<1$. Write $q=\dd J$. By
\eqref{e:surface-zeros-residue}, $e^J=O(|a|^{-r})$.
As $Fa=O(|a|)$, the flux of $e^JF$ through $|a|=\epsilon$
tends to zero. Its divergence is $-L e^J$ by
\eqref{e:surface-zeros-flux}, a contradiction also when
there is no boundary.

The winding of $Y$ relative to the boundary tangent on
each circle $|a|=\epsilon$ is nonnegative, with boundary
orientation for $|a|\ge\epsilon$. To see this use the
positive basis $R,N$. If $f$ has no zeros on the limiting
circle the winding is zero. If $H=0$, $f$ is either
nowhere zero or identically zero by
\eqref{e:surface-zeros-circle}. In the latter case $v$
has fixed strict sign and the second component $-av$
gives winding zero as well. The same alternatives for
$g$ when $K=0$ exclude simple zeros of $f$ in that case.
It remains to consider simple zeros of $f$, which require
$H<0<K$ and $\kappa>1$. Along $R$ each crossing of
$f=0$ by $(f,-av)$ turns with sign
$-\sgn(aH)$, by $\Delta Rf=H/g$ and $v=-1/g$ in the
limit. The boundary runs along $R$ on the positive side
and against it on the negative side, up to a small change
of direction. Thus the winding is the same positive number
on both sides.
The crossing formulas also show that zeros of $f,g$
alternate. The determinants of the linearizations at
the corresponding zeros of $Y,W$ are respectively
$\kappa H/(\Delta g^2)$ and $-\kappa K/(\Delta f^2)$,
both negative. Since $Y$ is nonzero on the truncated surface,
the total winding relative to the boundary tangent is
$-\chi(\Omega)$ by the index theorem. Summing on either
side gives the equality of Euler characteristics.

It remains to exclude equality $\chi(\Omega)=0$, hence
an annulus or a torus. As in Section~\ref{s:closed-surfaces}
use $\dd J=q$ on the universal cover. By
\eqref{e:surface-zeros-tangent} local coordinates are given by
\[
 \begin{split}
 \dd U_1&=e^{(L+h)J/\Delta}|a|^{k/\Delta}
                         |d|^{-2/\Delta}\iota_Y\sigma,\\
 \dd U_2&=e^{-(L+k)J/\Delta}|a|^{-h/\Delta}
                         |d|^{2/\Delta}\iota_W\sigma .
 \end{split}
\]
The affine deck actions commute and some period of $q$
is nonzero. Translating the common fixed point to zero
gives a single-valued function
\[
                        |U_1|^{L+k}|U_2|^{L+h}.
\]
On an annulus it tends to zero at both ends. Indeed
the transverse derivatives of the two primitives are
$O(|a|^{\alpha_i-1})$ and their derivatives along
$a=\mathrm{const}$ are $O(|a|^{\alpha_i})$, where
\[
      \alpha_1=\frac{h-r(L+h)}{\Delta},\qquad
      \alpha_2=\frac{r(L+k)-k}{\Delta}.
\]
These bounds follow from \eqref{e:surface-zeros-residue}
on one lifted turn. For $\alpha_i>0$ the limiting constant
must be zero because the multiplier around the end is
different from one. Thus $U_i=O(|a|^{\alpha_i})$ for
$\alpha_i\ne0$, with at most logarithmic growth at zero
exponent. Now $(L+k)\alpha_1+(L+h)\alpha_2=L>0$.
On either surface the function has a positive maximum,
impossible in the local coordinates. This proves
Theorem~\ref{t:surface-zeros}.

\subsection{An index obstruction from the preceding states}

The saddles above have a further consequence when the data
come from signed reflections. We give a property of the
exterior rows which holds on arbitrary paths in the tree.
No momentum equation is needed for this property.

\begin{proposition}\label{p:exterior-index}
Take an invertible free jet with irrational speed ratio.
At the end of any fixed finite path, a zero of an exterior
row $X_i$ has differential of rank at most two. Moreover
on any small sphere enclosing an isolated zero of that
row the map $X_i/|X_i|$ has degree zero. Both assertions
apply also to a $C^1$ three-parameter family of jets, with
the differential and sphere taken in the parameters.
\end{proposition}

\begin{proof}
Keep the axis names before sorting and ignore overall
signs. Through the endpoint take the doubly infinite
path using the two axes different from $i$. The exterior
row $X_i$ is the same along this path. At a zero, every
determinant on it vanishes. Suppose some vertex $U$ at
distance one from the path is regular. Across the edge
from $U$ the covector $S_i$ is unchanged, and
\[
                         S_i(X_i)=D^2
\]
at the adjacent vertex on the path. Thus a nonzero
covector annihilates the differential at the zero.
Also the index of an isolated zero here is zero, since
in a local frame with $S_i$ as first covector the
direction stays in a closed hemisphere. In the regular
jet at $U$ the zero is given by three independent
conditions. For $f=W(\theta_i)$ they are $f=0$ and
vanishing of its two derivatives in the other exterior
directions, by \eqref{e:row-reflection}.

We show that outside a set of codimension at least four
in jet space one always finds such a regular neighbour.
Start from a regular vertex $U$ at distance $m\ge2$
from the path. Number the first two reflections towards
it $1,2$, using $3$ for the remaining axis. We test
only vertices strictly closer than $U$. If any test
has nonzero determinant, restart there. First test the
words
\[
                           1,\quad 12,\quad 121 .
\]
For $m=2$ the third vertex lies on the path. For
$m>2$ even a turn away from the path at $12$ leaves
distance at most $m-1$. If the three tests vanish then
in the jet at $U$,
\begin{equation}\label{e:exterior-three}
          f=X_3f=X_3^2f=0,\qquad f=W(\theta_1),
\end{equation}
by \eqref{e:hankel-step}. The alternating determinant
formula is algebraic and so applies in any order of the
three velocities with the divisors nonzero.

For $m=2$, or if the third edge towards the path is
$1$, test $1212$. Vanishing now requires $X_3^3 f=0$.
Otherwise test $1231$, again at distance less than $m$.
Its determinant is not identically zero under
\eqref{e:exterior-three}. Here is a short verification.
Use coordinates $(y,z,x)$ and
\[
 \theta_1=\dd y+(zx+x^4/4)\dd z,\qquad
 \theta_2=\dd z,\quad\theta_3=\dd x,\qquad
                      \nu=(10,-14,-35).
\]
The three conditions hold at the origin. With coordinate
weights $(7,3,1)$ the successive row weights are
\[
 (7,3,1),\quad (4,6,4),\quad(5,5,5),\quad
                       (4,4,6),\quad(7,1,3) .
\]
Thus the last determinant has weight zero and is constant
by polynomial continuation. To evaluate it put $x=1$
and $r=z/x^3$. After each of the first three reflections
multiply the rows by constants making each $\dd y$
coefficient asymptotic to $1/r$ at infinity. Such changes
only rescale subsequent rows by constants. The four
successive twists of the rows about to be reflected are
\[
 r+1,\qquad \frac{8r-1}{15(r+1)},\qquad
 \frac{4(32r+5)}{15(8r-1)},\qquad
                  \frac{64}{5(32r+5)} .
\]
These follow by \eqref{e:row-reflection}, with successive
reflecting velocities $10,6,-3,-4$ and
$\partial_x a=l a-3r\partial_r a$ at $x=1$ for a
coefficient of weight $l$. Their product is nonzero.
The rational velocity in this calculation merely tests
a polynomial identity, and the divisors used are nonzero.

For clarity, the codimension count uses the full free jet
space with varying velocity on the null cone. In coordinates
adapted to the coframe at the centre, the three equations
\eqref{e:exterior-three} solve successively for the
first three $x$ derivatives of the $\dd z$ coefficient
of $\theta_1$. The other jets are free. These substitutions
are rational, as is the change to the adapted basis.
Thus the fourth equation cuts out a further proper
algebraic subset after clearing denominators, in either
test. Such a set is covered by smooth submanifolds of
the stated codimension, using a derivative of the
polynomial with nonzero differential at each zero.

The reductions use at most four edges per decrease
of distance, so only a finite jet order is needed.
Unused initial coefficients may be filled in arbitrarily.
The jet at a regular restart vertex through any required
order is a submersion of sufficiently high initial jets.
Indeed extend the given initial jet to formal series,
vary the resulting series at the restart vertex and
reflect back. Composition at regular endpoints gives a
local right inverse at every fixed order, even through
singular intermediate vertices. Consequently the same
codimension bounds hold in the initial jet space. We may
work in an open set excluding just the finite list of
velocity divisors involved.

If a zero had rank three, the local zero set would be
smooth of codimension three with rank three throughout,
contradicting the regular neighbour assertion. For the
index, perturb the map of the three-ball into jet space
to miss the exceptional set and meet the codimension
three submanifolds transversely. One can use small
translations in a jet chart and Sard's theorem. The
boundary stays free of zeros. The perturbed zeros are
isolated and each has index zero by the hemisphere
argument. This proves the proposition.
\end{proof}

\begin{corollary}\label{c:surface-simple}
In Theorem~\ref{t:surface-zeros} suppose the first jet
of the exterior rows at each surface point comes by
signed reflection from an invertible free jet at
irrational ratio. Then $b,c$ are both positive. In
particular a simple zero of $D$ is impossible.
\end{corollary}

\begin{proof}
At a saddle of $Y$ on a boundary circle, $v=-1/g\ne0$.
Since $Vt=0$ along the surface, the full differential
of $V$ has determinant $v$ times the nonzero surface
determinant. If $b=0$ this contradicts
Proposition~\ref{p:exterior-index} for $B$. At a saddle
of $W$ use $w=1/f$ and apply the same argument to $C$.
\end{proof}

\subsection{The two inverse twists}

The saddles force each contracting form to have a twist
at its first possible order. This is a restriction on
each of the two possible preceding Kasner states.

\begin{proposition}\label{p:surface-twists}
In Theorem~\ref{t:surface-zeros} put $(b_1,b_2,b_3)=(z,c,b)$.
For each $i=2,3$ there is a continuous function $g_i$ on
$\Sigma$, nonzero somewhere, such that
\begin{equation}\label{e:surface-twists}
            W(\theta_i)=t^{2(j-b_i)-1}(g_i+o(1)).
\end{equation}
In particular if both inverse determinants are bounded
then $2b,2c\le3j-1$. This last assumption holds for
signed reflections from a regular coframe when the
comparisons through the two preceding vertices are exact.
\end{proposition}

\begin{proof}
Use again $p=1$. In the basis with normal vector
$T=t\partial_t$ the three fields $t^{-b_i}X_i$ extend
as a basis. Keep their limiting coefficients independent
of $t$ and write $A_i=Y_i+v_iT$ for the resulting basis
on the product, with dual forms $\ell_i$. Thus
$Y_3=Y$, $Y_2=W$. The leading coframe is
$t^{j-b_i}d\ell_i$, where $d$ denotes the leading
determinant factor. It satisfies the free momentum
with volume $\dd t\wedge\sigma$ and constant speeds.
Indeed evaluate \eqref{e:normal-test-momentum} on
fields with coefficients independent of $t$ in this
basis and pass to the limit. Derivatives in $T$ of
regular coefficients disappear and all row powers cancel.
The twist has the displayed expansion since
$\dd t/t$ contributes $t^{-1}$. Vanishing of $g_i$
everywhere means precisely that $\ell_i$ is integrable.

Suppose this holds for a contracting row $i$. Use the
other contracting field as $V'$ and the expanding field
as $Z'$, writing $r$ for the index of $V'$. The
calculation of \eqref{e:surface-zeros-circle} applies
to this permutation with
\[
 h'=\mu_i-\mu_r,\qquad k'=\mu_i-\mu_1,\qquad
 \Delta'=h'-k',\qquad L'=L+\mu_1-\mu_i .
\]
Indeed the sum $\sum_m(j-b_m)\mu_m=\mu_1+L$ is
unchanged. The two tangential equations result from
\eqref{e:normal-test-momentum} on $V',Z'$ with these
substitutions and $2\log|d|$ replaced throughout by
$(2\mu_i-\sum_m\mu_m)\log|d|$. To see the latter
coefficient, the diagonal terms of the Lie derivative
of the $\ell_m$ along $V'$ sum to
$\Div_\sigma Y_r-2Y_r\log|d|$. The $r$ term is zero
and the $i$ term is $Y_r\log|a'/d^2|$ by integrability.
The change does not affect the equations at a zero of
either projected field. No sign condition on $h',k'$
was used in deriving the circle equations.

Take a circle of the original area determinant on
which $H<0<K$ and $Y,W$ have alternating saddles.
For $i=3$ work at a zero of $W$, and for $i=2$ at
a zero of $Y$. Thus $Y_r=0$, $v_r\ne0$. The new
area determinant is zero here. We compute its
$\kappa'$ using the linearization of $Y_r$. In fact
\[
             \lie_{A_r}\ell_i=\gamma_i\ell_i
\]
by integrability and annihilation. Since $\ell_i(T)=0$
at the zero, the tangential restriction of $\ell_i$
is a left eigenvector with eigenvalue $\gamma_i$.
Also $-v_r\dd_\Sigma(\ell_i(T))=\gamma_i\ell_i|_{T\Sigma}$
there by Cartan's formula. As $\ell_i$ is a nonzero
multiple of the primed form $a'\dd t/t+\lambda'$,
this gives $\kappa'=-\gamma_i/v_r$.

The tangent $R$ of the original circle has
$\ell_i(R)\ne0$, since $R=wY-vW$ and $A_r$ is
vertical here. Thus $\gamma_i$ is the eigenvalue
along $R$, namely $Rg$ for $i=3$ and $Rf$ for $i=2$.
By \eqref{e:surface-zeros-circle},
\[
\begin{array}{c|ccc}
 i&\kappa'&H'&K'\\ \hline
 3&-K/\Delta & k\kappa & L-hK/\Delta\\
 2&H/\Delta  & h\kappa & L+kH/\Delta .
\end{array}
\]
Both entries in either of the last two columns are
positive since $1+L/h<\kappa<1+L/k$.
The primed zero lies on a regular circle. Indeed
$\kappa'$ stays constant on its orbit and is nonzero,
and $\lambda'$ never vanishes on $\{a'=0\}$ by
independence in the basis with $T$. Thus the closure
of the orbit is in the regular one dimensional part
and the orbit is periodic. But $H'K'>0$ excludes a
zero of the projection of $V'$ there, as shown after
\eqref{e:surface-zeros-circle}. This contradiction
proves the twist assertion. The inverse determinants
are nonzero smooth factors times $D W(\theta_i)$,
which gives the stated bounds.
\end{proof}

\begin{corollary}\label{c:surface-orders}
Suppose the fields in Theorem~\ref{t:surface-zeros}
are obtained throughout the collar by a fixed finite
path of signed reflections from a regular coframe
on a neighbourhood of $\Sigma$. Assume irrational ratios
on the surface and sufficiently many derivatives for
the path and its inverse. Then
\[
     b,c,z\ge1,\qquad j\ge5,\qquad
     \big(\sqrt b-\sqrt c\big)^2>z .
\]
\end{corollary}

\begin{proof}
We have $b,c\ge1$ by Corollary~\ref{c:surface-simple}.
Suppose $z=0$. Consider one component $\Omega$ of
$a\ne0$. The projection $Y_1$ of $U$ on $\Sigma$ is
transverse to every boundary circle. Indeed there
$V,Z$ span $T,R$ in the limiting basis. Cut the
component slightly short at a regular level of $|a|$.
The total index of $Y_1$ on the resulting surface is
$\chi(\Omega)<0$ by transversality, irrespective of
the choice of inward or outward on each circle.

At any zero of $Y_1$, the normal coefficient $v_1$ in
the limiting basis equals $d^2/a$ and so has fixed
strict sign on the zero set. Thus on a small two-sided
product about the truncated component, the total index
of $X_1$ is $\sgn(a)\chi(\Omega)$. Indeed its normal
component is $t(v_1+o(1))$. Near the zeros one may
deform to the product field $(Y_1,t v_1)$ and perturb
$Y_1$ to have simple zeros. The continuation of $X_1$
to the other side is given by the same signed
polynomial. But the proof of
Proposition~\ref{p:exterior-index} gives zero total
index also on this product. Perturb the initial jets
on a finite cover by charts to obtain isolated zeros
of index zero, preserving nonvanishing on the boundary.
This proves $z\ge1$.

For the remaining assertions make the substitution
$t=\epsilon r$ on $1<r<2$, divide the pulled back
volume and velocity densities by $\epsilon$ and the
three rows by $\epsilon^{s_i}$ with $s_i=j-b_i$.
The rescaled rows and their inverse have bounded jets
and converge to the leading coframe of
Proposition~\ref{p:surface-twists}. Here and below we
reserve enough derivatives also for the initial
divisions by the fixed powers of $t$. Inverting along
the given path gives bounded signed quantities in
these units by Section~\ref{s:terminalrows}. At a
reflection in $i$ the row weights change by
\[
        s_i\longmapsto 1-s_i,\qquad
        s_l\longmapsto s_l+2s_i-1\quad(l\ne i)
\]
before permutation, by \eqref{e:row-reflection}.
The weights $b_i=s_l+s_m-1$ of the exterior fields
in the basis with $T$ therefore obey
\begin{equation}\label{e:surface-weights}
   b_i\longmapsto 2b_l+2b_m-b_i,\qquad
   b_l,b_m\ \text{unchanged},\qquad \{i,l,m\}=\{1,2,3\}.
\end{equation}

These are the values of a fixed binary quadratic
form on three vectors with sum zero, any two a basis.
Start with the values $c,b,z$ on $(1,0),(0,1),(-1,-1)$.
The change in \eqref{e:surface-weights} replaces the
sum by a difference up to signs. At the original
regular coframe all three resulting weights must be
nonpositive, since a strictly positive one would give
a vanishing exterior field. Consequently
$bc-(b+c-z)^2/4<0$. Indeed it cannot vanish by parity
and a positive determinant would give a positive
definite form. Since $b+c>z$ this is the claimed
strict inequality.

In fact $b_i\le2(b_l+b_m)$ for $i=2,3$. Otherwise
the reflected weight is negative. The corresponding
rescaled coframe is regular on a nonempty open set
by Proposition~\ref{p:surface-twists}. The unscaled
exterior field there is bounded by polynomial
continuation from the original coframe. Hence the
reflected weight must be $-1$ and the limiting
field in the basis with $T$ must be vertical. Denote
the reflected quantities by primes. Testing the
limiting momentum on $T$ as in
\eqref{e:surface-zeros-flux} gives
\[
                   \mu'_i=\sum_m s'_m\mu'_m ,
\]
since $M'T=\mu'_i T$. But
$\sum_m s'_m\mu'_m-h'_{\rm K}=-\sum_m b'_m\nu'_m$,
where $h'_{\rm K}$ is the reflected Kasner height
and $\mu'_m=h'_{\rm K}+\nu'_m$. The right side is
strictly larger than $\nu'_i$ since the other two
weights are positive and the other two velocities
are negative. This is a contradiction.

Finally if $2j-1\le7$, then
$(\sqrt b-\sqrt c)^2>z\ge1$ with $b,c\ge1$ requires
$\{b,c\}=\{5,1\}$ and $z=1$, excluded by the bound
just proved.
\end{proof}

\subsection{The final vertex on the surface itself}

For a common final vertex on the interface we can
dispense with the order test \eqref{e:surface-weights}.

\begin{proposition}\label{p:surface-final}
Let $F$ be regular near a connected oriented closed
surface $\Sigma$ and satisfy the terminal tests
\eqref{e:twist-list} everywhere on it. Use irrational
speed ratio and the exact signed reflections for a
fixed number of steps. Suppose a later ordinary vertex
$A=T^l F$, $l\ge1$, satisfies
\[
                 D_A=t^j d,\qquad d|_\Sigma\ne0,\qquad
         W(\theta_{A,1})=0 \quad (0<t<\delta)
\]
for a defining coordinate $t$ and a positive integer $j$.
At sufficiently high finite regularity $\Sigma$ must
be a torus. In particular this is impossible in the
case of Theorem~\ref{t:surface-zeros}.
\end{proposition}

\begin{proof}
There is no point where both contracting fields at
$F$ are transverse. Otherwise work on an open patch
of simultaneous transversality. The twist of the
first row at $F$ must have a nonzero jet of bounded
order there. Indeed if it vanished through high
enough order, straightening as in
Proposition~\ref{p:nullity} we could replace
$\dd y+q\,\dd z$ by $\dd y$ in computing
$\partial_t^j D_A$.
An integrable first row gives identically zero
determinant at every positive step by the row
dilation in Section~\ref{s:fronts} below.

Take the least order $m$ of a nonzero normal
derivative on the patch and shrink about a point
attaining it. The twist is $t^m$ times a unit, and
$m>2u$ by the slow test. The two transverse
directions now give exactly the dilation in
Section~\ref{s:division}, with both horizontal
coefficients nonzero. Its signed determinant at
$T^{l+1}F$ has a nonzero term, contradicting vanishing
on the collar. All these computations require only
bounded jet order, first for $\partial_t^j D_A$ and then
for the dilation with $m$ bounded by that order.

In the regular frame at $F$ the vector of coefficients
of $\dd t$ has a zero second or third entry at every
point of $\Sigma$. Its cross product with $(1,1,1)$
therefore gives the coefficients of a nowhere zero
tangent field. This proves the assertion.
\end{proof}
\section{An obstruction along both sequences of preceding states}
\label{s:surface-rays}

A circle of saddles as in Theorem~\ref{t:surface-zeros}
forces nonvanishing arbitrarily far back in each of
the two sequences
\[
                        (P+nQ,Q),\qquad (Q+nP,P).
\]
The reason is that a separatrix issuing from a saddle
would have two ends at finite values of an affine
coordinate if a preceding determinant vanished identically.
This would give a function of that coordinate with only
finitely many possible singularities. Smoothness on the
surface forces a rotational symmetry at each end.

\begin{theorem}\label{t:surface-rays}
In Theorem~\ref{t:surface-zeros} assume $b,c\ge1$.
Use the leading coframe $t^{j-b_i}d\ell_i$ of
Proposition~\ref{p:surface-twists}, with its constant
irrational angle. For any fixed $n\ge1$, at sufficiently
high finite regularity, the signed determinant at step
$n$ of either sequence is nonzero somewhere over
\emph{each} component of $\{a\ne0\}$.
\end{theorem}

\subsection{Affine coordinates on a component}

Write $Y$ for the projected field kept fixed in the
sequence, thus $Y$ as before for the first sequence.
For the second interchange $Y,W$ and the corresponding
speeds, orders and coefficients, including $h,k$.
Use also the interchanged definition of $a$.
The equations \eqref{e:surface-zeros-tangent}
and \eqref{e:surface-zeros-flux} hold in this notation,
allowing either sign of $\Delta=h-k$. Put
\[
       A_1=(L+h)/\Delta,\qquad A_2=(L+k)/\Delta .
\]
Then $0<A_2/A_1<2$, with ratio different from one.
Indeed $A_1-A_2=1$ and
$L\ge(h-2)b+(k-2)c>|\Delta|$.

On the universal cover of the component take the
coordinates $X=U_1$, $Z=\pm U_2$ of the proof of
Theorem~\ref{t:surface-zeros}, choosing $YZ>0$.
We have
\begin{equation}\label{e:ray-coordinate}
   \dd X\wedge\dd Z=\pm e^J\sigma,\qquad
   YZ=e^{-A_2J}|a|^{-k/\Delta}|d|^{2/\Delta},
   \qquad \dd J=q .
\end{equation}
For the field $F$ of \eqref{e:surface-zeros-flux} put
\[
       U=FX=k\zeta\,WX,\qquad V=FZ=h\upsilon\,YZ,
       \qquad P_0=\partial_X U .
\]
The equation and its expression in the original
coordinates give
\begin{equation}\label{e:ray-scalar}
 \partial_Z V=-L-P_0
       =h\big(Y\upsilon+(\Div_\sigma Y+v)\upsilon\big).
\end{equation}
In particular $P_0$ is single valued and regular on
the closed component. At a zero of $Y$ it is determined
by $\upsilon=1/v$. On any circle with saddles put
\[
       \alpha_1=-H/(\kappa\Delta),\qquad
       \alpha_2= K/(\kappa\Delta)
\]
as in the proof of Theorem~\ref{t:surface-zeros}.
Both are positive and $\alpha_1+\alpha_2=1-1/\kappa<1$.
At a saddle of $Y$, by \eqref{e:surface-zeros-circle},
\begin{equation}\label{e:ray-saddle}
        \Div_\sigma Y+v=-\kappa\alpha_2 v,\qquad
                       -L-P_0=-h\kappa\alpha_2<0 .
\end{equation}

\subsection{Finite rank along a separatrix}

Suppose the determinant at step $n$ vanishes throughout
the component. We use the moment formula
\eqref{e:inverse-moments} below. In the coordinates
$s=\log t-J,X,Z$ on the product the volume is
$\pm e^s\dd s\wedge\dd X\wedge\dd Z$. The expanding
row is proportional to $\dd s$ and the contracting
row reflected first is proportional to
\[
                         \dd X+(U/k)\dd s .
\]
Indeed the latter row kills the lift of $Y$ and
its dual form $\ell_i$ takes the values $\zeta,1$
on $T$ and the lift of $W$. Thus along each $Y$
trajectory the variable $r$ of
\eqref{e:inverse-moments} is affine in $Z$. In fact
the exterior field is a multiple $l\partial_Z$ and
its volume Jacobian is $l/l_{\rm initial}$.
In the two fixed transverse coordinates the projective
coefficient in that formula is affine in $U$ with
nonzero slope. Holding $s$ fixed, the moments of
$\partial_Z U$ in $Z$ therefore have rank at most
$n-1$. More explicitly, let $B_0$ be three plus twice
the ratio of the initial entries in the order of the
chosen sequence, as in Section~\ref{s:inverse}. Use
the normalized derivatives
\[
             m_i(f)=\partial_Z^i f/(B_0)_i,\qquad
             (B_0)_i=\prod_{l=0}^{i-1}(B_0+l).
\]
The matrices with entries $m_{i+j}(\partial_Z U)$
have rank at most $n-1$ by
\eqref{e:finite-rank-moments}.

Difference quotients in $X$ and passage to the limit
give rank at most $2(n-1)$ for $\partial_Z P_0$.
This argument needs only the matrix of size $2n-1$.
The same finite rank formula now gives
\begin{equation}\label{e:ray-P}
 P_0(Z)=P_*(Z)+\sum_{\lambda,i}
                   c_{\lambda i}(1-\lambda Z)^{1-B_0-i}
\end{equation}
along a lifted trajectory, with $P_*$ polynomial.
The origin is first placed in the interior of the arc.
Here $\lambda\ne0$, $i\ge0$ and the number of moments
in the representation of $\partial_Z P_0$ is at most
$2(n-1)$. We may translate the origin to either finite
endpoint. Indeed $P_0$ is bounded, so there can be no
singularity there by the highest power at each root.
There is a limit even at an infinite endpoint since
the polynomial is then constant.

Take a saddle of $Y$ with $v<0$ on one of the circles
of the component, using the alternating crossings in
\eqref{e:surface-zeros-circle}. Follow the separatrix
entering the component in forward time. Near the saddle
it is transverse to the circle, since the transverse
eigenvalue is $-\kappa v>0$ and the tangential one
is negative. In $\rho=|a|$ along this curve,
\eqref{e:surface-zeros-residue} and \eqref{e:ray-coordinate}
give, after a translation,
\begin{equation}\label{e:ray-end}
                Z=\rho^{\alpha_2} l(\rho),\qquad l(0)>0 ,
\end{equation}
with $l$ regular. Indeed $YZ$ has this form,
$Y\rho/\rho$ tends to $-\kappa v$ and one integrates
in $\rho$. In particular $V\to0$ there.

\subsection{The other end of the trajectory}

We claim that the other endpoint $Z_+$ is finite,
$V\to0$ and, at least on a sequence approaching
that end, there is a regular parameter $\rho$ with
\begin{equation}\label{e:ray-end-plus}
        Z_+-Z=\rho^\delta l(\rho),\qquad l(0)>0,
        \qquad 0<\delta<2,\qquad \delta\ne1 ,
\end{equation}
in which $P_0$ extends regularly. Here and in
\eqref{e:ray-end} regularity through $8n+4$
derivatives suffices.

Consider the forward limit set on the surface.
The scalar $P_0$ is constant on it by \eqref{e:ray-P}.
If the limit set meets any saddle of $Y$, the limiting
derivative $\partial_Z V$ is strictly negative by
\eqref{e:ray-saddle}. Thus $V$ has fixed strict sign
eventually, and all such saddles have the same sign of
$v$, since $\upsilon=1/v$ there. The trajectory must
then converge to one saddle. Indeed if it approached
and left a saddle repeatedly, the limit set would
contain both an incoming and an outgoing separatrix.
To see this take the entry and exit points for visits
to a small saddle box of unbounded duration. One of
the limiting branches runs on the boundary circle
to the adjacent saddle, where $v$ has the other sign.
Convergence from inside requires $v>0$, and
\eqref{e:ray-end-plus} follows exactly as at the
initial end, with $\delta=\alpha_2$ of the new circle.

The remaining zeros of $Y$ lie on circles where $f=0$
identically, hence $H=0$. There $v$ has fixed strict
sign and the normal rate is $-\kappa v$. A circle in
the forward limit set must be attracting. Dividing
the tangential component, which is $O(\rho)$, by
$Y\rho$ gives a regular equation in $\rho$. Thus the
trajectory converges to a point of the circle and the
same integration gives \eqref{e:ray-end-plus} with
$\delta=K/(\kappa\Delta)=L/(L+h)$. Again $YZ\to0$.

If there are no zeros, the limit set contains a
periodic orbit by the Denjoy--Schwartz theorem
\cite{Schwartz}. It is a proper limit set since
the trajectory stays in one component. We check
the return on a small transversal. In the interior
$\dd X$ is a regular transverse differential and its
multiplier on going around the orbit is
$\exp(A_1\oint q)$. Thus a neutral orbit has identity
return and cannot occur. Otherwise the return derivative
is $\exp(-A_1\oint q)$.

On a boundary orbit, integration of the first equation
in \eqref{e:surface-zeros-circle} divided by $f$ gives
\[
  \oint \Div_\sigma R\,\dd s_R
       =-(H/h)\oint v\,\dd s_Y,\qquad
  \oint\Div_\sigma Y\,\dd s_Y
       =-\frac{L+h}{h}\oint v\,\dd s_Y ,
\]
with flow times in the two fields and both integrals
oriented along the trajectory of $Y$.
The second integral is the logarithm of the return
derivative. In the neutral case both integrals vanish.
Then $HK\le0$ by \eqref{e:surface-zeros-period} and
$\alpha_1\ge0$. The period of $q$ in the collar is
zero by \eqref{e:surface-zeros-residue}. The return
preserves $\dd X$, whose restriction to the transversal
is $\rho^{\alpha_1-1}$ times a regular nonvanishing
differential. Such a return tangent to the identity
is the identity. Indeed the integral between a point
and its image is constant and tends to zero, also
for $\alpha_1=0$. This excludes neutrality here too.

Consequently the periodic orbit is attracting and
the trajectory converges to it. Write $\lambda\in(0,1)$
for the return derivative and $\rho$ for a positive
coordinate on the approaching side of the transversal.
At successive returns the values of $YZ$ have ratio
tending to $\lambda^\delta$, where
\[
  \delta=A_2/A_1\quad\text{in the interior},\qquad
  \delta=L/(L+h)\quad\text{on the boundary}.
\]
Indeed $Y\log(YZ)=\Div_\sigma Y+v$ by
\eqref{e:ray-coordinate}, giving these multipliers by
the two return formulas. In both cases $0<\delta<2$,
$\delta\ne1$. The ratio is a regular function of
$\rho$ including zero. Hence $YZ\to0$ and $Z$ has
a finite limit.

For the precise expansion let $P$ now denote the
return map. The ratio of $YZ/\rho^\delta$ on
successive visits is a regular positive function
equal to one at zero. Its product over all forward
iterates of $P$ is regular and nonzero, since the
iterates decay exponentially in every fixed available
positive derivative as well as in value. This follows
by differentiating the contracting iteration successively.
Thus along the visits $YZ/\rho^\delta$ is a nonzero
constant divided by this product. The gain in $Z$
on each turn is $YZ$ times a positive regular function
of the starting point, by integrating the logarithmic
derivative just used. Summing these gains gives
\eqref{e:ray-end-plus}. Indeed after division by
$\rho^\delta$ the terms have a factor
$(P^i(\rho)/\rho)^\delta$, equal to $\lambda^{i\delta}$
times uniformly regular factors by the same product
argument. This proves the claim in all cases.

\subsection{The two rotations}

At either endpoint $Z_e$ let $\delta$ denote the
exponent of \eqref{e:ray-end} or \eqref{e:ray-end-plus}.
The germ of \eqref{e:ray-P} there has the symmetry
\[
                  Z-Z_e\longmapsto e^{2\pi i\delta}(Z-Z_e).
\]
Indeed through degree $4n$ a term of degree $m$
can occur only for $m\delta$ integral. Otherwise
the first offending power of $\rho$ in the
composition could not agree with a regular function,
even on the return sequence. The lower degree powers
give regular terms. This proves agreement of the
two germs through degree $4n$.

The derivative of their difference has the form
\eqref{e:finite-rank-moments} with at most $4(n-1)$
moments in its representation. Its first $4n$
normalized derivatives vanish, so it is zero.
This follows also by evaluating the functional in
\eqref{e:variable-moments} on the powers spanning
the polynomial quotient, over $\mathbb C$.

The finite set of singular points in \eqref{e:ray-P}
is therefore preserved by both rotations. Indeed
the highest power at each point has nonzero coefficient
on every continuation. The commutator of two
nonidentity rotations about distinct centres is a
nonzero translation, so the set is empty. The resulting
polynomial is itself invariant by this translation
and hence constant. By \eqref{e:ray-saddle} and
\eqref{e:ray-scalar}, $V$ now has constant strictly
negative derivative in $Z$, whereas it vanishes at
both ends. This proves Theorem~\ref{t:surface-rays}.

\subsection{The orders of the preceding states}

\begin{corollary}\label{c:surface-rays}
Under the hypotheses of Corollary~\ref{c:surface-orders},
reserving sufficiently many derivatives for the given
orders, one has
\begin{equation}\label{e:surface-rays}
        bn^2-(b+c-z)n+c\ge0,\qquad
        cn^2-(b+c-z)n+b\ge0\quad(n=0,1,2,\ldots).
\end{equation}
In particular
\[
      0<(b+c-z)^2-4bc\le\min(b,c)^2 .
\]
\end{corollary}

\begin{proof}
Denote the first quadratic by $q_n$. Along the first
sequence, the exterior weights in
\eqref{e:surface-weights} are $q_{n+1},q_n,b$ at
step $n$, since $q_0=c$, $q_1=z$ and
$q_{n+2}=2q_{n+1}+2b-q_n$. At the first negative
$q_{n+1}$ the rescaling of
Corollary~\ref{c:surface-orders} gives a regular limit
on an open set by Theorem~\ref{t:surface-rays}. The
expanding field would have weight $-1$ and would be
vertical in the limit. The same normal momentum
contradiction applies, since $q_n\ge0$ and $b>0$.
The second sequence gives the other inequality.
It suffices to test the integers closest to the
minima, so only finite regularity is used. Completing
the squares and using Corollary~\ref{c:surface-orders}
proves the last assertion.
\end{proof}
\section{Normal orders measured by the Kasner velocities}
\label{s:normal-energy}

The two sequences in Theorem~\ref{t:surface-rays}
measure orders in the limiting geometry of the later
state. We now start on the surface itself. On passage
from an earlier state the change of a single weighted
sum of orders is a sum of nonnegative terms. A second
test compares the regular vertices seen from the two
ends of the path. It excludes the smallest possible
discriminant even at a multiple zero of the twist.

Use the hypotheses of Corollary~\ref{c:surface-orders},
with initial vertex $O$ and terminal vertex $A=(P,Q)$
on the collar. Identify the additive group of speeds
generated by $P,Q$ with $\ZZ^2$ by taking this ordered
basis. Write
\begin{equation}\label{e:surface-energy}
 \begin{aligned}
 \mathcal Q(l,n)&=cl^2-(b+c-z)ln+bn^2,\\
 \mathcal E&=c Q^2+(b+c-z)PQ+b P^2,\qquad
 \mathfrak d=(b+c-z)^2-4bc .
 \end{aligned}
\end{equation}
We use the speeds on the surface. Their common scale
can be fixed throughout by a choice of volume.

\begin{theorem}\label{t:surface-energy}
At sufficiently high finite regularity the following
hold.
\begin{enumerate}
\item At any vertex regular on all of $\Sigma$, the
three values of $\mathcal Q$ on its two entries and
their sum are strictly negative.
\item In every open part of $\Sigma$ there is a smaller
open part on which the final vertex $F=(P_F,Q_F)$
on the surface is fixed and
\[
                \mathcal E>(P_F-Q_F)Q_F .
\]
Here the final vertex is the one of least height
among the regular vertices, and satisfies
\eqref{e:twist-list}.
\item One has $\mathfrak d\ge9$ and $j\ge8$. For
$j=8$ necessarily $\{b,c\}=\{4,10\}$ and $z=1$.
On each patch in
the second assertion let $m$ be the order of the
first twist at $F$, after shrinking the patch. If
$X_{3,F}$ is tangent put $\alpha=1$ or $0$ according
as $X_{2,F}$ is transverse or tangent. Then
\[
              \mathfrak d\ge(2m-1+2\alpha)^2 .
\]
If $X_{3,F}$ is transverse and $a=\lfloor P_F/Q_F\rfloor$,
then
\[
       \mathfrak d\ge1+4(m+1)(m-a-1)\ge17 .
\]
\end{enumerate}
\end{theorem}

All references to regular vertices can be restricted
to fixed finite lists. In the first assertion we
include the path to the specified vertex in the
regularity requirement. In the second it suffices to
consider predecessors of $A$ of height at most $h(O)$,
together with the finitely many tests from these
vertices. Indeed the proof of Theorem~\ref{t:terminal-rank}
shows that every regular vertex must descend to $A$.
A path starting at $A$ by descent gives zero determinant
on the collar since the first row is integrable.
The predecessors have entries given by nonnegative
integral combinations of $P,Q$.

\subsection{Change across one reflection}

In the log basis with $T=t\partial_t$ write
$\chi_i$ for the order of $X_i$, using tangential
coordinates and $T$ for its components. This is the
order $\chi$ of Section~\ref{s:division}. Let
$\nu_i$ denote the three signed Kasner velocities
of the current pair. Put
\[
       I=-\sum_i \nu_i\chi_i,\qquad
       \delta=2\op{ord}_t D-1-\sum_i\chi_i\ge0.
\]
The second number is the excess order of the
determinant of the exterior fields in this basis.
Use $x,y,z_0$ for $\chi_2,\chi_3,\chi_1$ at one
descending step and $w$ for the order replacing $z_0$.
With $n$ the change of determinant order let
\[
              e=n+z_0-x-y,\qquad
              e'=w-x-y-n .
\]
Both are nonnegative by \eqref{e:normal-orders}.
Writing $p$ for the incident positive speed, the
reflection gives exactly
\begin{equation}\label{e:reflection-energy}
             I'-I=p(e+e'),\qquad
             \delta'-\delta=e-e'.
\end{equation}
Indeed the first speed becomes $-p$ and the others
increase by $2p$ before sorting. At $A$ we have
$I=\mathcal E$ and $\delta=0$.

We explain the choice of patches for these computations.
On any open part first choose the least height of
a vertex regular somewhere there, shrinking to a patch
of regularity. There are finitely many candidates by
the height bound. Its descending path is unique.
The tests at this vertex must vanish by
\eqref{e:hankel-step}, which otherwise gives a regular
vertex of strictly smaller height. We can shrink so
that the orders of all determinants up to $A$ are
constant and bounded in terms of $j$ and the paths.

For the last assertion start at a determinant of
bounded order $a$ with nonzero leading coefficient.
At $t>0$ the coframe there and its inverse, with any
fixed number of derivatives required for the remaining
path, cost at most $C t^{-K}$ for $K$ depending on
$a$ and that number. Work locally on a smaller patch.
If the next determinant vanishes through order $N$
on the patch, the active twist with those derivatives
is $O(t^{N-K'})$, increasing $K'$ by a fixed amount.
At each point straighten the active row as in
Proposition~\ref{p:nullity}, with the coefficient of
$\dd z$ zero at the local $x=0$. The change on finite
jets costs a fixed power of $1/t$, since the initial
linear basis and its inverse have such bounds and the
flow jets use only finite differentiation. Dropping the
coefficient of $\dd z$ therefore costs $O(t^{N-K''})$
in the resulting determinant at $A$. Indeed the
$x$ derivative of the coefficient after normalization
is the twist times a factor with the same power bounds,
and the continued determinant uses only the initial
inverse and velocity divisors. The new determinant is
zero by integrability. Taking $N>K''+j$ contradicts
the prescribed order at $A$. This proves the assertion
by induction and taking the least order attained at
each step. The exterior orders are now bounded by the
identity for their determinant, since each is at least
$-1$. All levels of this argument use finite orders,
chosen before shrinking the patches.

\subsection{The first strict inequality}

At $F$ put $x=-\alpha$, $y=-\beta$, where
$\alpha,\beta\in\{0,1\}$ record transversality.
Write $m$ for the first determinant increment.
It is at least one, and if $\beta=1$ it exceeds
$2u_F$ for $u_F=P_F/Q_F$, by the slow test applied
to the twist of order $m$. By \eqref{e:reflection-energy}
\begin{align*}
 \mathcal E &\ge I_F+p_F e_F\\
 &= p_F\left(m-\alpha/u_F-\beta u_F\right)
                      \ge p_F-Q_F^2 .
\end{align*}
Equality in the last inequality requires
$\alpha=1,\beta=0,m=1$. In that case
$\delta_F+e_F=m-1+2(\alpha+\beta)=2$.
Thus some $e'$ on the path is positive since
$\delta_A=0$. The first inequality is then strict.
This proves the second assertion.

For the first, the rescaling in
Corollary~\ref{c:surface-orders} gives the exterior
weights $\mathcal Q$ on the sum and the two entries
at every predecessor. A positive weight forces
vanishing of the corresponding exterior field on
$\Sigma$. Weight zero forces tangency, since the
component in $T$ stays bounded. At a vertex regular
on the whole surface the latter would give a nowhere
zero tangent field, impossible by
Theorem~\ref{t:surface-zeros}. At any vertex regular
only on a patch all three weights are still nonpositive.

\subsection{The discriminant along the path}

Shrink the regular patch at $F$ as before. The local
argument of Proposition~\ref{p:surface-final} excludes
simultaneous transversality since the path from $F$
ends at the integrable row at $A$. Thus $\alpha\beta=0$.
Write $x_i,y_i,z_i$ for the orders at step $i$ starting
at $F$, with $z_0=-\gamma$. Put
\[
       H_i=x_i+y_i-z_i,\qquad g_i=e_i+e'_i,
       \qquad \mathfrak d_i=H_i^2-4x_i y_i .
\]
The outgoing orders before sorting are
$x_i+y_i+H_i+g_i,y_i,x_i$. Therefore
\[
 H_{i+1}=H_i+g_i+2y_i,\qquad
 \mathfrak d_{i+1}-\mathfrak d_i=(H_i+g_i)^2-H_i^2 .
\]
Since $H_0+g_0=m+e'_0$ and
$\sum_i g_i=2\sum_i e_i+\delta_F$, we obtain
\begin{equation}\label{e:discriminant-sum}
 \begin{aligned}
 M&=H_0+\sum_i g_i=2m-1+2(\alpha+\beta)+2\sum_{i>0}e_i,\\
 \mathfrak d&=M^2+4\sum_r y_r\sum_{i>r}g_i .
 \end{aligned}
\end{equation}
For $\beta=0$ both contracting orders are nonnegative
after one step and $H_i\ge m$ for $i\ge1$. This gives
the first bound. If $M=1$ then $\alpha=0$, $m=1$
and $\gamma=1$ by regularity at $F$, so $\delta_F=0$
and all the $g_i$ vanish. This leaves only
$\mathfrak d=1$.

For $\beta=1$, $m>2u_F$ gives $m\ge2a+1$.
Through step $a$ the field of order $-1$ stays
in third position and the other contracting order
at step $i$ is at least $i(m-i)$.
At step $a+1$, if reached, the contracting orders
are $-1$ and at least $(a+1)(m-a-1)\ge2$, and
$H_{a+1}\ge-1$. The next step makes both orders
nonnegative with $H_{a+2}>0$ and this persists.
Hence
\[
   \mathfrak d\ge M^2-4(a+1)(M-m)
       \ge (2m+1)^2-4(a+1)(m+1) .
\]
This proves the second bound and leaves just the
exceptional value one to be excluded.

\subsection{Two sets of regular vertices}

We give the comparison locally. At a point of $\Sigma$
use product coordinates with volume $\dd t\wedge\sigma$.
Write $\mathcal R$ for the regular vertices computed
from $O$ at the point. For a second set
$\widehat{\mathcal R}$ substitute $t=\epsilon r$
as in Corollary~\ref{c:surface-orders} and use the
rescaled jet from $A$ at $r=1$, $\epsilon=0$.
For any vertex $G$ write
\[
        j_G=\tfrac12\left(1+\sum_{l\in G}\mathcal Q(l)\right)
\]
where a vertex stands for its triple of unoriented
primitive lattice vectors. By \eqref{e:surface-weights}
we have, at $r=1$,
\begin{equation}\label{e:two-regular}
 D_G(\epsilon)=\epsilon^{j_G}\widehat D_G(\epsilon),
 \qquad
 X_l(\epsilon)=\epsilon^{\mathcal Q(l)}
      (\widehat Y_l(\epsilon)+
             \epsilon\widehat v_l(\epsilon)\partial_t).
\end{equation}
Here $\widehat X_l=\widehat Y_l+\widehat v_l\partial_r$
in the new coordinates, with $\widehat Y_l$ horizontal.
Both computations have regular inputs all the way
to $\epsilon=0$. The identities for $\epsilon>0$
use composition at the invertible vertex $A$.
We retain the same finite number of derivatives
on either side by increasing the initial regularity.

In particular, by Proposition~\ref{p:nullity},
\begin{equation}\label{e:two-distances}
 \begin{aligned}
 G\in\widehat{\mathcal R}&\ \Longrightarrow\
                j_G\ge\dist(G,\mathcal R),\\
 G\in\mathcal R&\ \Longrightarrow\
              -j_G\ge\dist(G,\widehat{\mathcal R}).
 \end{aligned}
\end{equation}
Indeed a matrix of nullity $m$ acquires a determinant
of order at least $m$ under either deformation of its
input jet. All distance tests here and below are
finite. For each target it suffices to use the ball
whose radius is its distance to the known regular
vertex on the relevant side. When testing an exterior
field we first use the finite bound of
Proposition~\ref{p:exterior-line}.

Suppose now that $\mathfrak d=1$. The form factors
over $\ZZ$ into two primitive integral linear forms
with coefficient determinant of absolute value one,
by clearing denominators in the rational factorization.
Both null rays lie in the open first quadrant since
$b+c>z$. In the basis $v,w$ of primitive null vectors
with positive speeds,
\[
                    \mathcal Q(lv+nw)=-ln .
\]
The central edge has ends
\[
       C=(v,w,v+w),\qquad C'=(v,w,v-w)
\]
with $j_C=0$, $j_{C'}=1$. On the $C$ side every
other vertex has $j_G<0$, on the $C'$ side $j_G>0$.
Indeed the two half trees are obtained by starting
with $v,w$ and $v,-w$ respectively and successively
adding one member of a pair to the other.

We claim $C$ is regular everywhere. Otherwise fix
a point of failure. By \eqref{e:two-distances} the
two regular sets lie strictly on opposite sides,
with $C$ in neither set. On the line preserving $v$
put $w_i=w-iv$, $C_i=(v,w_i,w_{i-1})$.
Then $C_0=C$ and $j_{C_i}=i$. The distance from
$C_i$ to $\mathcal R$ for $i\ge0$ is at least $i+1$,
and that to $\widehat{\mathcal R}$ for $i\le0$
at least $1-i$. Thus neither set meets this line.
The same holds with $v,w$ interchanged. In particular
\[
          \widehat X_v=\widehat X_w=0
                    \qquad(\epsilon=0)
\]
by Proposition~\ref{p:exterior-line}.

\subsection{A convexity test along a null direction}

For $i<0<h$ we cannot have both
\begin{equation}\label{e:null-support}
          X_{w_i}(0)\ne0,\qquad
                         \widehat X_{w_h}(0)\ne0 .
\end{equation}
Take $h$ least and use Taylor order in the two surface
coordinates and $\epsilon$, leaving $r$ as a variable.
At $\epsilon=0$ vanishing at $r=1$ implies vanishing
for all $r$ by the powers in \eqref{e:two-regular}
applied with parameter $\epsilon r$.
For the rescaled fields put
\[
       x_l=\op{ord}\widehat X_{w_l}-1,\qquad
       y=\op{ord}\widehat X_v-1 .
\]
Subtract one for every component, including the
$\partial_r$ component. A spatial differentiation
costs at most one. Thus the argument for
\eqref{e:normal-orders}, using \eqref{e:bracket-depth}
in both directions and eliminating the determinant
increment, gives
\[
                x_{l+1}+x_{l-1}\ge2x_l+2y .
\]
Here $y\ge0$, $x_h=-1$, $x_{h-1}\ge0$.
This requires $x_i\ge h-i-1$. Yet the first condition
in \eqref{e:null-support} gives $x_i\le-i-1$ by
\eqref{e:two-regular}, a contradiction.

For precision one can extend the required finite
jets at $A$ in the rescaled variables by polynomials
in the surface coordinates and $\epsilon$, retaining
their power dependence on $r$. Include a generic
analytic perturbation with one auxiliary parameter
of weight one, never differentiated. This leaves
the three bounds on $y,x_h,x_{h-1}$ and the upper
bound on $x_i$ unchanged. Every determinant tested
can be made nonzero as a series since at nonzero
parameter the finite jets can be prescribed freely
and each regular reflection is reversible. The
order calculation takes place over the field of
meromorphic germs at $r=1$. The momentum error
in \eqref{e:bracket-depth} is regular since the
initial error is regular and preserved. This
justifies the calculation also for paths passing
through identically singular vertices.

\subsection{The dilations from opposite ends}

Choose $U\in\mathcal R$ nearest $C$ and
$H\in\widehat{\mathcal R}$ nearest $C'$.
In each choice maximize the length of the initial
alternating run towards the opposite side. We spell
out why one of the two tests \eqref{e:null-support},
allowing also the interchange of $v,w$, must succeed.

Use coordinates in $v,w$ for $U$ and in $v,-w$ for
$H$. For either vertex the generating pair has rows
$(a,b_0),(c_0,d)$ of positive integers with determinant
$\pm1$, the first row at least the second entrywise.
Indeed a zero coordinate would put the vertex on
one of the two excluded lines. Define
\[
 \begin{aligned}
 M&=a^2+ac_0+c_0^2,\qquad N=b_0^2+b_0d+d^2,\\
 J&=\tfrac12\big(ab_0+c_0d+(a+c_0)(b_0+d)-1\big).
 \end{aligned}
\]
Then $j_U=-J_U$, $j_H=J_H+1$ and
$MN=(J+1/2)^2+3/4$.

The initial run has length $k\ge2$ given by
\[
     (a,b_0)=(k-1)(c_0,d)+(e,f),\qquad
                   0\le(e,f)\le(c_0,d).
\]
Indeed subtract the second row as often as possible.
The remainder is smaller entrywise by unimodularity.
One more reflection still preserves the second row,
and then that row is replaced. This turn precedes
arrival at the other chosen vertex. In each direction
we therefore have the case $k<m$ in the proof of
Proposition~\ref{p:nullity}, with $m=\dist(U,H)$.
The maximizing property applies since all paths
between the two regular sets cross the central edge.

Put $s=2k-1$ and $L=2$ for $k=2$, $L=s$ otherwise.
Use the dilation in that proof, with coordinate weights
\[
            s+L+1,\quad L,\quad 1
\]
for the sum, first row and second row respectively.
It still gives bounded input jets if the initial jet
varies by $O(\tau^s)$ while the dilation parameter
is $\tau$. Indeed in the straightening at each
parameter the coefficients of weight below $s$
in $q_x$ are now $O(\tau^s)$, which suffices since
$q$ vanishes at $x=0$.

In these units the exterior weights on the three
vectors are the negatives of the coordinate weights,
with the vector components expressed in the dilated
coordinate basis. Thus their form in the generating
pair is $-L l^2-sln-n^2$. To express it on the
opposite side put
\[
 \begin{aligned}
       Q_0(x,y)&=sxy-Lx^2-y^2,\qquad
                X=Q_0(d,b_0),\qquad Y=Q_0(c_0,a),\\
       Z&=Q_0(c_0+d,a+b_0)-X-Y .
 \end{aligned}
\]
In the opposite coordinates the form is
$Xl^2+Zln+Yn^2$, since the inverse change gives
$(dl+c_0n,-b_0 l-an)$ up to overall sign.
The determinant exponent is half the sum of the
three exterior weights plus half the coordinate
weight sum $s+2L+2$. This follows by the same
count as in \eqref{e:surface-weights}, with the
volume factor now $\tau^{s+2L+2}$.

Apply the first dilation at $U$ with
$\epsilon=\tau^{s_U}$ in \eqref{e:two-regular},
then the second at $H$ with $\epsilon=\tau^{s_H}$.
The orders at the target vertices are exactly
$s_U(J_H+1)$ and $s_H J_U$. Each must be at least
its dilation exponent by boundedness of the signed
determinants. Consequently, writing
$R=k+L+(Z+1)/2$,
\begin{equation}\label{e:two-dilations}
 \begin{aligned}
 X_U M_H+Y_U N_H+Z_U J_H+R_U&\le s_U(J_H+1),\\
 X_H M_U+Y_H N_U+Z_H J_U+R_H&\le s_H J_U .
 \end{aligned}
\end{equation}

For $B_0=k(k-1)-L$ we have
\[
 X=B_0d^2+f(d-f),\quad Y=B_0 c_0^2+e(c_0-e),
 \quad Z=2B_0c_0d+e(d-f)+f(c_0-e).
\]
The last two terms in $Z$ differ by one in absolute
value. Thus $X,Y\ge0$, $Z\ge1$ and $R>s$.
By $MN>J^2$ each of \eqref{e:two-dilations} requires
\[
                         Z+2\sqrt{XY}<s.
\]
For $k\ge3$ its left hand side is at least
$4B_0+1\ge2k-1$. Hence $k=2$ at both ends and
$Z=1$, $XY=0$. If $Y=0$ then $c_0=1$ by
unimodularity and $X=d-1$. Likewise $X=0$
gives $d=1$, $Y=c_0-1$.

If both vertices have $d=1$, their second rows give
\eqref{e:null-support}. The same holds for $c_0=1$
at both after interchanging $v,w$. It remains only
to consider $c_{0,U}=d_H=1$, $d_U,c_{0,H}\ge2$,
again up to that interchange. Then $Y_H\ge1$ and
the second inequality gives $N_U+5\le2J_U$.
But the first row at $U$ is $(1,d+1)$ or $(2,2d-1)$
with $d=d_U$, giving respectively
\[
            N_U+5-2J_U=3d^2-3d+4
                 \quad\text{or}\quad (7d-12)(d-1),
\]
both positive. This proves regularity at $C$.

The two fields of weight zero would now be a tangent
frame on $\Sigma$, contradicting the first assertion
of the theorem. Thus $\mathfrak d\ge9$.
To see the order bound suppose $b\le c$. Then
$b\ge3$ by Corollary~\ref{c:surface-rays} and
$(c-b-z)^2=\mathfrak d+4bz$, with $c-b-z>0$.
If $b=3$ we must have $\mathfrak d=9$ and $z\ge2$,
since $21$ is not a square. This gives $b+c+z>15$.
If $b\ge4$, then $c-b-z\ge5$, giving $b+c+z\ge15$
with equality only as stated.
\qed

\subsection{The first possible order}

At order eight the location of the last state on the
surface is particularly rigid. The following result
also detects a determinant that cannot be flat at
\emph{any} surface point, even if the terminal state
changes there.

\begin{theorem}\label{t:order-eight}
In Theorem~\ref{t:surface-energy} suppose $j=8$.
Use lattice coordinates $E_1,E_2$ with weights
$10,4$ respectively, irrespective of the order of
their speeds. Put
\[
   B=E_1+E_2,\qquad V=E_1+2E_2,\qquad B_i=B+iV,\qquad
                       G_i=(V,B_i,B_{i+1}).
\]
These triples are read up to signs. Thus $G_{-1}$
is the neighbour of $A$ retaining $B,E_2$.
At sufficiently high finite order, on a dense open
part of $\Sigma$ the last vertex is $G_1$ or $G_2$.
The first twist has a simple zero on either part.
With $d_i=\op{ord}_t D_{G_i}$ and $\chi$ the exterior
order in the log basis, the possibilities are
\[
 \begin{array}{c|ccc|rrrr}
  &d_1&d_0&d_{-1}&
   \chi(X_{B_2})&\chi(X_{B_1})&\chi(X_V)&\chi(X_B)\\ \hline
 G_1&0&1&3&-1&0&0&1\\
 G_2&1&2&3&-1&0&0&1
 \end{array}
\]
On $\Sigma$ put
\[
             c_*=\left.t^{-3}D_{G_{-1}}\right|_\Sigma,\qquad
             b_*=\left.t^{-1}D_{G_0}\right|_\Sigma .
\]
The surface orders of $c_*$ are bounded everywhere,
as are those of the pair $(D_{G_1},D_{G_2})$.
Moreover on the open set $c_* b_*\ne0$ the two
forms
\[
             \frac{\iota_Z\iota_Y(\dd\log t\wedge\sigma)}
                           {\sqrt{|c_* b_*|}},\qquad
             \frac{\sigma(\bar Y,\bar Z)}{\sqrt{|c_* b_*|}}
\]
of degrees one and zero on the product are closed.
Here $Y,Z$ are the leading fields of $X_V,t^{-1}X_B$
in the log basis, with bars for their projections to
$\Sigma$, and $\dd t\wedge\sigma$ is the volume in
a product chart.
\end{theorem}

\begin{proof}
Here $\mathfrak d=9$. In \eqref{e:discriminant-sum}
we must have $\beta=0$ and $M=3$. On the path
from $F=(U_0,V_0)$ all changes with $g_i>0$ therefore
retain the initial slower entry $V_0$. Indeed as
soon as $y_r>0$ all later $g_i$ vanish. At the first
interchange of the contracting axes the new slow
order is positive. This follows from
$x_i\ge im-\alpha$ before that interchange, counting
also the new order just before sorting at the interchange.
If $\alpha=m=1$ the interchange takes at least two
steps by the fast test.

Let $l$ be the last index with $g_l>0$, using zero
if none occurs after the first reflection. Thus
$U'=U_0-lV_0$ has positive speed. The quadratic
form at this step, with the last change included,
satisfies
\[
  \mathcal Q(V_0)=0,\qquad
  \mathcal Q(U')=l m-\alpha+l e'_0+
                  \sum_{0<i<l}(l-i)g_i,\qquad
  \mathcal Q(U'+V_0)-\mathcal Q(U')=-3 .
\]
Indeed until then $y_i=0$, $H_{i+1}=H_i+g_i$,
and the other order gains $H_{i+1}$ at each
subtraction. Thereafter the three orders transform
by \eqref{e:surface-weights}. The same formulas
hold for $l=0$ by reversing the first reflection.

The form $10x^2-13xy+4y^2$ has primitive null
vectors $V$ and $3B+V$. On any neighbour of either
its value is one modulo three, as is seen by
taking $B$ as a complementary vector.
Consequently $l>0$ and $q'=\mathcal Q(U')>0$.
The other null vector must be $3U'+q' V_0$, so
$V_0=V$ by the ordering of speeds. Moreover
$q'<(3B+V)/V<4$, giving $q'=1$ and $U'=B$.

If $\alpha=0$ this forces $m=l=1$, $e'_0=0$,
$e_1=e'_1=1$. If $\alpha=1$, $M=3$ requires
$m=1$, and $l+B/V>2$ requires $l\ge2$.
Hence $l=2$, $e'_0=g_1=0$ and $e_2=0$, $e'_2=2$.
Substitution gives the table. In particular in the
second case $X_{B_2}$ is the transverse contracting
field at $F$. In the first case it is the expanding
field and transversality follows by regularity.

The identical argument applies to the formal series
at a surface point, using order in $t$ over the
fraction field of the two surface variables. Choose
the least height regular modulo $t$. All determinants
from there up to $A$ are nonzero as series, since
an identically integrable incident row would give
zero determinant at $A$. The exclusion of simultaneous
transversality in Section~\ref{s:division} is already
a formal calculation. Thus $c_*$ and at least one
of the two surface determinants have nonzero Taylor
series.

Here is a finite order justification of the last
statement. If the asserted bounds failed at arbitrarily
high regularity, take Taylor jets to increasing orders
at points where one of the two assertions fails to
an increasing order. Use a common speed scale on the
surface and fix the path and speed ratio. In the ring
of real sequences take a maximal ideal containing
the sequences of finite support. The quotient is a
field extending $\RR$, and every eventually nonzero
sequence has nonzero class by termwise inversion on
a tail. The coefficients of the jets therefore give
formal series over this field, ignoring missing
coefficients in any finite initial part. All identities
used above hold coefficient by coefficient. The input
is regular and the coefficient at order eight is
nonzero. The formal argument uses only the ordering
of the fixed real speeds and integer orders, and
gives the contradiction just proved.

Finally put $S=X_V\times X_B$, with signs fixed
on the edge $G_0,G_{-1}$. On $b_*c_*\ne0$ the
two errors on this edge are $e=e'=1$ by the first
line of the table and continuity of the order bounds.
For either shared field $X$, \eqref{e:two-momenta}
gives, to leading order,
\[
 \begin{aligned}
 a_0\lie_X S&=(2p X\log |D_{G_0}|-\Delta\Div X)S ,\\
 E_0\lie_X S&=(2p X\log |D_{G_{-1}}|+\Delta\Div X)S .
 \end{aligned}
\]
Here $a_0,E_0,\Delta$ are the constants of that
formula with the contracting rows interchanged for
the other choice of $X$, so $a_0+E_0=4p$.
Indeed the terms containing the other signed rows
are one order higher by $e,e'$, and the velocity
derivative in $H$ has an extra order in the log
basis since the surface speeds are constant.
Adding gives invariance of the leading form of
$S/\sqrt{|D_{G_0}D_{G_{-1}}|}$ under $Y$ and $Z$.
The factor $t$ on $Z$ can be dropped since the
form annihilates $Z$. The leading form is exactly
the indicated one-form. Its differential annihilates
two independent fields and hence vanishes. Taking
the contraction with $T$ gives the last assertion.
\end{proof}
\section{The index of the field of weight zero}
\label{s:eight}

The first possible order in Theorem~\ref{t:surface-energy}
has a primitive null vector $V$ for the quadratic form
of the exterior orders. Its field gives a topological
test even at points where both terminal determinants in
Theorem~\ref{t:order-eight} vanish. The distinction between
a vertical field and a zero field in the limiting basis
will be essential.

\begin{theorem}\label{t:exclude-eight}
Under the hypotheses of Theorem~\ref{t:surface-energy},
at sufficiently high finite order one has $j\ge11$.
For equality $(\min(b,c),\max(b,c),z)$ must be
$(5,14,2)$ or $(6,14,1)$.
\end{theorem}

Indeed for $9\le j\le11$ the only possibilities are
the two stated ones, both at eleven. To check this
take $3\le b\le j-1$, $1\le z\le 2j-1-2b$ and retain
\[
      9\le (2j-1-2z)^2-4b(2j-1-z-b)\le b^2
\]
by Corollary~\ref{c:surface-rays}. It remains to
exclude $j=8$. Assume this value and use the notation of
Theorem~\ref{t:order-eight}. Put $D_i=D_{G_i}$,
$H=X_{B_1}$ and $N=X_{B_2}$. We write
\[
 X_V=Y_t,\qquad X_B=t Z_t,\qquad X_{E_2}=t^4 P_t,\qquad
 X_{E_1}=t^{10} Q_t,\qquad D_{-1}=t^3 c .
\]
The subscript on a field denotes dependence on $t$ in
the basis with $T=t\partial_t$. Write $Y,Z,P,Q$ for
the limits and $\bar Y,\bar Z,\bar P,\bar Q$ for their
projections to the surface. Thus $c|_\Sigma=c_*$.
The three fields $Z,P,Q$ form a basis. The field $H$
is tangent to $\Sigma$ and $D_0=0$ there, by the table
in Theorem~\ref{t:order-eight} and continuity.

The inverse reflection at $A$ gives
\begin{equation}\label{e:eight-zero}
 Y_t=a c^2 Q_t+
      (a_1 P_t c+a_2 c) Z_t+
      (a_3 Z_t c+a_4 c) P_t ,
\end{equation}
with regular coefficients and $a,a_1,a_3$ units.
Indeed in \eqref{e:row-reflection} the new exterior
field is $\lambda^{-2}$ times the old one plus
multiples of the retained fields. The derivative of
$\lambda$ contributes to each coefficient a unit times
the derivative of $\lambda^{-1}$ in the other direction.
Apply this in the rescaled basis of \eqref{e:two-regular},
absorbing derivatives of the powers into $a_2,a_4$.
In particular on
\[
                           K=\{Y=0\}
\]
we have $c_*=\bar P c_*=\bar Z c_*=0$.

We recall a consequence of the two-step determinant
formula. With first and second determinants $f,g$ from
a regular start, and retained field $J$, it reads
\begin{equation}\label{e:eight-ode}
        g=A\big(f J^2 f-\tfrac{\rho-3}{\rho-2}(Jf)^2
                          +B f J f+C f^2\big)
\end{equation}
with regular coefficients, $A$ a unit, and $\rho$
as in Theorem~\ref{t:orbit-rank}. This follows by
expanding the two by two determinant in \eqref{e:hankel}.
The substitution of a unit times $f$ or of a unit
times $J$ preserves the form of the equation.
On an orbit where $g=0$ and $\rho$ is constant,
$f$ is identically zero or never zero. Indeed on a
nonzero interval $|f|^{1/(\rho-2)}$ satisfies a regular
linear second order equation. It cannot diverge at an
endpoint and a zero there would be simple, impossible
by nonintegrality and the available differentiability.
The same argument applies to a transverse Taylor
coefficient when the lower coefficients vanish on
the orbit, using transverse coordinates constant
along $J$.

\subsection{Where the projected expanding field is nonzero}

In the leading coframe at $A$ the second determinant
on the path to $G_0$ vanishes identically, by
\eqref{e:two-regular} with $j_{G_0}=0$. The first
is a power of the product coordinate times $c_*$.
Thus near a point of $K$ with $\bar Z\ne0$, $c_*$
vanishes along the projected orbit through the point.
In a surface flow box with transverse coordinate $x$
zero there,
\[
                              c_*=x^m l
\]
with $l$ a unit. Indeed take the least nonvanishing
transverse coefficient anywhere on the arc, which
exists by Theorem~\ref{t:order-eight}. The coefficient
is nowhere zero by \eqref{e:eight-ode} on the product,
using the same $x$ and a second transverse coordinate
along the product fibres on a section.

We claim $\bar P$ is transverse to this arc. Otherwise
it stays tangent throughout, since on $c_*=0$ the
bracket $[Z,P]$ is in their span by
\eqref{e:bracket-depth} for the leading coframe.
Give $x,t$ weight one and the orbit coordinate weight
zero. For a field let its order be the least component
order after subtracting the corresponding coordinate
weight.
Denote the field order for $X_l$ by $r_l$.
For any replacement of $l$ by $l'$ retaining $i,j$,
the determinant increment $n$ satisfies
\begin{equation}\label{e:eight-order}
   r_i+r_j-r_l\le n\le r_{l'}-r_i-r_j,\qquad
             r_l+r_{l'}\ge 2(r_i+r_j).
\end{equation}
This is \eqref{e:normal-orders} with the indicated
weights, since brackets add orders as a lower bound
and divergence preserves them as a lower bound.

Under the assumed tangency,
$r_B=1$, $r_{E_2}=4$, $r_V\ge1$, the last by
\eqref{e:eight-zero} since $c$ has order at least one.
Thus $r_{B_1}\ge 2r_V-2\ge0$.
At $G_0$ the two possible next replacements of $B$
or $V$ give orders at least the larger retained order.
This continues throughout both branches by
\eqref{e:eight-order}. Neither can contain a regular
vertex since all fields there are tangent to the arc
or zero. Yet the original vertex $O$ lies in one of
these branches. Indeed only the cone between the
slopes $5/4$ and $2$ in $E_1,E_2$ has negative
quadratic form. Its interior is reached from $A$
through $G_{-1}$ and $G_0$, and all three weights
at $O$ are strictly negative.

These order tests require no regularity of intervening
vertices. For example one may take Taylor series at
the point including the weight zero variable, with a
generic extra parameter of sufficiently large weight
as after \eqref{e:null-support}.
To justify the weight zero calculation at high finite
order use the sequence field in the proof of
Theorem~\ref{t:order-eight} if there are counterexamples
at arbitrarily high orders. All tangencies along the
arc then hold as formal identities, in flow coordinates
at the chosen points. The order inequalities are over
the fraction field in the orbit variable and involve
only the original finite path.

This proves transversality. Consequently $m\ge2$ and
by \eqref{e:eight-zero}, $\bar Y/x^{m-1}$ extends to a
nonzero multiple of $\bar Z$ on the arc. Locally the
entire zero set of $\bar Y$ is this smooth arc in $K$.

\subsection{The point where both fields vanish}

Fix a point $o$ of $K$ with $\bar Z=0$.
We show that the vertex
\[
                           U=(B_1,B_2,B_1+B_2)
\]
is regular there, $D_1$ has a simple zero in three
dimensions, and $H$ is parallel to $\bar P$ at $o$.
The argument uses two choices of weights in
\eqref{e:eight-order}. All scalar orders below are
Taylor orders at $o$. Write $d_i$ for the scalar
order of $D_i$ in the current weights.

First take ordinary order, subtracting one for every
field component. Then
\[
        r_B=1,\quad r_{E_2}=3,\quad r_{E_1}=9,\qquad
                  y_0=r_V\ge0,\quad r_{B_1}\ge2y_0-1 .
\]
Here $Z$ is vertical and $P,Q$ have independent
projections. If $y_0\ge1$ or $r_{B_1}\ge1$,
all orders stay nonnegative in the two branches
beyond $G_0$, again impossible.
Thus $y_0=0$ and $r_{B_1}$ is zero or $-1$.
On the edge from $G_{-1}$ to $A$,
$8-d_{-1}\ge4$, hence $d_{-1}=4$ since $c_*(o)=0$.
If $H(o)=0$, we must have $r_{B_2}=-1$, since
otherwise both branches again keep all orders
nonnegative. In that case $d_0\ge3$ by
Proposition~\ref{p:nullity}. Indeed all three fields
at $G_0$ vanish, and within two edges at least
one is retained.

Choose coordinates $t,x,y$ with $\partial_y=\bar P$
at $o$ and give them weights $2,2,1$. The differential
of $\bar Z$ at $o$ preserves the line of $\bar P$ by
the bracket identity used above. Hence
\[
       r_B=2,\qquad r_{E_2}=7,\qquad r_{E_1}=18,\qquad
                       y_0=r_V\ge1 .
\]
For the last inequality use \eqref{e:eight-zero}. Here $c$
has order at least two since $\bar P c_*=0$,
and the coefficient of $Z_t$ has order at least one.
Now $r_{B_1}\ge 2y_0-3$, so $y_0=1$ by the same
nonnegative order test. In fact $r_{B_1}=-1$.
This is immediate if $H(o)\ne0$. Otherwise $N(o)\ne0$
by the ordinary order test, while
$r_{B_2}\ge 2r_{B_1}$.
The two successive edges to $A$ give
\[
                d_{-1}=8,\qquad d_0=4 ,
\]
since $16-d_{-1}\ge8$, $c$ has order at least two
and $4\le d_{-1}-d_0\le4$.

Suppose $H(o)=0$. Denote weighted leading terms by a
superscript $\circ$. From the two tests and tangency,
\[
 H^\circ=l y\partial_x,\qquad
 D_0^\circ=m t y^2,\qquad
 D_{-1}^\circ=t^3(a x+b t+c_0 y^2)
\]
with $lm\ne0$ and $(a,b)\ne(0,0)$.
Multiply \eqref{e:bracket-depth} for $[X_B,X_V]$
at $G_0$ by $D_0$ and take weight seven.
Modulo $y^2$ the bracket and the terms with undifferentiated
$D_0$ vanish. Also $X_B^\circ D_0^\circ$ is divisible by
$y^2$ since the $y$ component of $X_B^\circ$ is a
multiple of $t y$. Thus after dividing by $y$ and
setting $y=0$, the nonzero multiple of
\[
                      l t^3 (a x+b t)\partial_x
\]
from $D_{-1}^\circ H^\circ$ would have to be a
multiple of $X_B^\circ|_{y=0}$. The latter has a
nonzero $\partial_t$ component proportional to $t^2$.
This is impossible.

We conclude that $H(o)\ne0$ and is parallel to
$\bar P$ by its weighted order. Returning to ordinary
orders gives $d_0\le2$ from $G_0$ to $G_{-1}$.
Some vertex within two edges of $G_0$ is regular.
It must lose both $B$ and $V$, whose fields vanish.
If $V$ is lost first, the new field has order at
least $2(1-1)-0=0$ and is retained in the second
step. Thus the path goes through $G_1$ to $U$.

Write $f=D_1$. With $M=X_{B_1+B_2}$ and regular
coefficients the reflection at $U$ gives
\begin{equation}\label{e:eight-field}
 X_V=a f^2 M+R H+S N,\qquad
 R=a_1 N f+a_2 f,\qquad S=a_3 H f+a_4 f ,
\end{equation}
again with $a,a_1,a_3$ units. We have $f=H f=N f=0$
at $o$. In weights $2,2,1$ the order of $N$ is $-2$
by independence. Thus $4-d_1=2$ on the edge from
$G_1$ to $G_0$. If $f$ had zero differential,
its leading term would be a nonzero multiple of $y^2$.
The linear $y$ term of $S$ would then give $X_V$
order $-1$ since $N(o)$ is independent of $H(o)$.
This proves simplicity.

\subsection{The two retained directions}

Straighten $H$ near $o$, still using $t$ as defining
coordinate up to a regular unit, so $H=\partial_y$.
Take $x=y=t=0$ at $o$. On the arc $x=t=0$ we have
$f=0$ by \eqref{e:eight-ode} since $D_0=0$ on
the surface. In the transverse coordinates $(x,t)$
put
\[
           n=(f_x,f_t),\qquad L_0=(Nx,Nt)
\]
on this arc, with $f_t$ here denoting a partial
derivative. Both are nonzero and $L_0$ has constant
direction by \eqref{e:bracket-depth} for $[H,N]$
at $U$. Also $n L_0^t=0$ at $o$.

Put $s=(S_x,S_t)$ along the arc, so $s=a_3 n'+a_4 n$
where prime denotes differentiation in $y$. We will use
\begin{equation}\label{e:eight-linear}
                  s(o)=0\quad\Longrightarrow\quad s'(o)\ne0 .
\end{equation}
Indeed $D_0$ has ordinary order exactly two since
the two vanishing fields at $G_0$ exclude regularity
within one edge. Taking the $N$ component of
\eqref{e:bracket-depth} for $[H,X_V]$ at $G_1$
in the regular basis at $U$ gives
\[
          D_0=b_1 f H S+(b_2 H f+b_3 f) S+b_4 f^3
\]
with regular coefficients. Here $[H,N]$ and $[H,M]$
are regular. Since $S$ is zero along the arc, simultaneous
vanishing of $s,s'$ at $o$ would give order at least
three.

If $Nt\ne0$ on the arc, then $f_x\ne0$ near $o$.
Tangency of $X_V$ on $\Sigma$ implies $S_x=0$
along the arc by \eqref{e:eight-field}. At $o$ also
$S_t=0$ because $Y=0$, so $S_t$ has a simple zero
by \eqref{e:eight-linear}. It follows that $n L_0^t$
has a double zero there. Indeed
$a_3 (n L_0^t)'=s L_0^t+b n L_0^t$ for some regular
$b$, since $L_0$ has constant direction.
Along the arc $X_V=a_1(n L_0^t)H$ and off it on
the surface
\[
                 \sigma(\bar Y,H)=\pm f^2/(Nt)
\]
in product volume coordinates, by the exterior
determinant at $G_1$.
Thus $o$ is an isolated zero of $\bar Y$ of index zero
by the closed half-plane condition.

Suppose instead $Nt=0$ throughout the arc. Then
$f_x(o)=0$. In fact $f_x=0$ along the arc by applying
\eqref{e:eight-ode} to the coefficient of $x$ in
$f|_\Sigma$. Hence the entire arc lies in $K$ by
\eqref{e:eight-field}, including vanishing of the
normal derivative of $X_V t$. The field $\bar Z$
is tangent to it. Otherwise invariance of the zeros
of $c_*$ by \eqref{e:eight-ode} at $A$ gives an open
set of zeros. We have $S_x=0$ along the arc and
$S_t(o)=0$ since $\partial_t(X_V x)=0$ at $o$ by
\eqref{e:eight-zero} and $\bar P x(o)=\bar Z x(o)=0$.
Thus $S_t$ has a simple zero. Equating the two
expressions for $\partial_t(X_V x)$ along the arc
gives
\[
                       S_t Nx=b\,\bar P x
\]
for a regular $b$, by \eqref{e:eight-zero}. The
coefficient of each of $P_t,Z_t$ vanishes on the arc.
We conclude that the direction $\bar P$ has simple
tangency to this arc at $o$.

\subsection{A resonance at a tangency}

We exclude this last configuration using the constant
speeds of the leading coframe. The calculation is local
on $\Sigma$ near $o$. Since $\bar P,\bar Q$ are
independent, we can use the affine coordinates of
\eqref{e:ray-coordinate}. Write them as $\xi,\eta$
with $\bar P$ parallel to $\partial_\eta$ and set
$s=\log t-J$.
Normalize the two speeds assigned to $E_1,E_2$ to
have product one and write $u$ for their ratio in
this order, allowing $u<1$. Then
\[
 k=2+1/u,\qquad h=2+u,\qquad L=4h+10k-16 .
\]
The volume is $\pm e^s\dd s\wedge\dd\xi\wedge\dd\eta$
and the row directions at $A$ are
\[
         \dd s,\qquad \dd\xi+l\,\dd s,\qquad
                                     \dd\eta+r\,\dd s .
\]
Here $l,r$ depend only on the surface coordinates,
and $k l_\xi+h r_\eta=-L$ by \eqref{e:ray-scalar}.
In particular $\bar Z$ is a unit times
$W=l\partial_\xi+r\partial_\eta$ and $q=l_\eta$
is a unit times $c_*$. Thus $W(o)=0$. Taking $o$
as origin, the arc just obtained is a graph
$\xi=g(\eta)$, with $g'(0)=0$, $g''(0)\ne0$.
Since $W$ is tangent and $q=0$ on the graph,
differentiating $l=g'r$ there twice gives
\begin{equation}\label{e:eight-rates}
       l_\xi(o)=2\gamma,\qquad r_\eta(o)=\gamma,
       \qquad \gamma=-L/(2k+h)<-1 .
\end{equation}

On $q\ne0$ the row reflected on the edge to $G_0$
has direction
\[
  \dd\eta+r\,\dd s+\psi(\dd\xi+l\,\dd s),\qquad
  d=\psi q=-\frac2{u+3}(1-2l_\xi+W\log|q|).
\]
Indeed in \eqref{e:row-reflection} the length of the
incident row cancels out of the change in direction.
For the row $\dd\xi+l\,\dd s$ the twist is
$\mp e^{-s}q$ and the component of its curl tested
against $\dd\eta+r\,\dd s$ is $\mp e^{-s}l_\xi$,
giving the formula. This new row is integrable
since the leading determinant at $G_0$ vanishes.
Taking the bracket of $\partial_s-W$ and
$\partial_\xi-\psi\partial_\eta$ gives
\[
       W\psi=\psi(r_\eta-l_\xi)+\psi^2 q-r_\xi,
       \qquad
       Wd=d(l_\xi+r_\eta-1)-\frac{u+1}{2}d^2-q r_\xi .
\]

Take the first nonzero homogeneous term of $q$ at
$o$, which exists by Theorem~\ref{t:order-eight}.
The linear part of $W$ is diagonalizable with
eigenvalues $2\gamma,\gamma$. Choose linear
eigen-coordinates and in this homogeneous term select
the monomial with largest exponent in the first
coordinate. Its eigenvalue is $\lambda=n\gamma$
for some positive integer $n$. In the equation for
$Wd$ multiply by $q^2$ and compare the coefficient
of the square of this monomial. The left hand side
is zero there, since $qd$ and $q$ have proportional
coefficients on the selected monomial, both multiplied
by $\lambda$ under the linear field. Thus
\[
   d_0=-\frac2{u+3}(1-4\gamma+\lambda),\qquad
   d_0(3\gamma-1)-\frac{u+1}{2}d_0^2=0 .
\]
The first root gives $n=4-1/\gamma$ strictly between
four and five. The second gives
$n=(u-5+2/\gamma)/(u+1)<1$. Both are impossible.

\subsection{The total index}

Near each point of $K$ the zero set of $\bar Y$
is therefore either an isolated zero of index zero
or a regular arc in $K$ on which $\bar Z$ is nonzero
and tangent. In the latter case division by a power
of a defining coordinate gives a nonzero multiple
of $\bar Z$ there. By compactness $K$ consists of
finitely many such points and circles. Each circle
has total index zero in a small annulus since the
directions on each of its two sides are homotopic
to one of the tangent directions in a product
trivialization.

The remaining zeros of $\bar Y$ form a compact set
on which the coefficient of $T$ in $Y$ never vanishes.
Separate the two signs by disjoint surface domains
with boundaries free of zeros. On a short two-sided
product about either domain the index of $X_V$ is
the surface index multiplied by that sign, since
$X_V t$ is $t$ times a function with the prescribed
sign near the zeros. The product index is zero by
Proposition~\ref{p:exterior-index}, using the
perturbation argument of
Corollary~\ref{c:surface-orders}. Thus the entire
surface index is zero, contradicting
Theorem~\ref{t:surface-zeros}. This proves
Theorem~\ref{t:exclude-eight}.
\qed
\section{Two normal scales at a zero of the expanding field}
\label{s:double-order}

At order eleven the two possibilities in
Theorem~\ref{t:exclude-eight} have different discriminants.
For discriminant nine a common zero of the projected
expanding field and the field of weight zero would
force the earlier frame to degenerate.
The order detecting this is twice as large in the normal
direction as along one of the contracting directions.

\begin{theorem}\label{t:double-order}
Under the hypotheses of Theorem~\ref{t:surface-energy},
at sufficiently high finite order, $j=11$ requires
\[
         (\min(b,c),\max(b,c),z)=(6,14,1).
\]
\end{theorem}

\begin{proof}
Take the other possibility $(5,14,2)$. Use the notation
of Theorem~\ref{t:order-eight} with $E_1,E_2$ of weights
$14,5$ respectively. Thus
\[
 \begin{gathered}
 B=E_1+E_2,\quad V=E_1+2E_2,\quad B_i=B+iV,\quad
 G_i=(V,B_i,B_{i+1}),\\
 \mathcal Q(V)=0,\quad \mathcal Q(B_i)=2-3i .
 \end{gathered}
\]
The two roots in the slope of $E_2$ relative to $E_1$
are $7/5$ and $2$. The three weights at the original
vertex $O$ are strictly negative. Hence the path from
$A$ to $O$ passes through $G_{-1}$ and $G_0$, then
replaces either $B$ or $V$.

Write in the basis with $T=t\partial_t$
\[
 X_B=t^2 Z_t,\quad X_{E_2}=t^5 P_t,\quad X_{E_1}=t^{14}Q_t,
 \qquad X_V=Y_t,\qquad D_{G_{-1}}=t^4 c .
\]
These powers follow by the rescaling of
Corollary~\ref{c:surface-orders}. Use the letters
$Z,P,Q,Y,c_*$ for the limits, and bars for surface
projections. The inverse reflection has exactly the
form \eqref{e:eight-zero}, by the same calculation in
the rescaled rows. In particular on $K=\{Y=0\}$
\begin{equation}\label{e:double-order-zero}
                   c_*=\bar Z c_*=\bar P c_*=0 .
\end{equation}
The determinant at $G_0$ in the leading coframe
vanishes identically. Indeed $B_1$ has weight $-1$,
so its leading field has zero projection by boundedness
of the original field. At a regular point this would
make $T$ the expanding direction at $G_0$. Testing
the momentum on $T$ as in Corollary~\ref{c:surface-orders}
would give
\[
          -\sum_i\mathcal Q(i)\nu_i=\nu_{B_1},
                         \qquad i\in\{B_1,B,V\},
\]
impossible since $\nu_B<0$ and $\mathcal Q(B)=2$.

For the orders $r$ of fields in \eqref{e:eight-order}
put $R=r_B$, $v=r_V$, $h=r_{B_1}$. We will use
\begin{equation}\label{e:double-order-test}
        h\ge2(R+v)-r_{E_2},\qquad r_{B_2}\ge2(v+h)-R .
\end{equation}
Once a replacement has order at least the maximum
of the two retained nonnegative orders, the same holds
at each subsequent replacement on a simple path.
This follows directly from \eqref{e:eight-order}.
Such a path cannot reach $O$, since its fields vanish
or are tangent to the set defined by the coordinates
of positive weight. We use the finite order interpretation
of that inequality given in Section~\ref{s:eight}.

Suppose first that $\bar Z=0$ at a point of $K$.
Use coordinates $(t,x,y)$ centred there with
$\partial_y=\bar P$ at the point. The differential of
$\bar Z$ preserves the line of $\bar P$, since the
bracket of $Z,P$ is in their span at $c_*=0$ in the
leading coframe by \eqref{e:bracket-depth}.
With weights $(2,2,1)$ this gives
\[
                  R=4,\qquad r_{E_2}=9,\qquad v\ge1 .
\]
Indeed $Z_t$ has order zero with nonzero vertical
coefficient, $P_t$ has order $-1$ and $c$ has order
at least two by \eqref{e:double-order-zero}. Substitute
in \eqref{e:eight-zero} for the last bound.
Thus $h\ge2v-1\ge1$. Replacing $V$ at $G_0$ gives
order at least $2(4+h)-v$, which suffices to exclude
this path. Replacing $B$ gives order at least
$2(v+h)-4$, which also suffices unless $v=h=1$.
In the exceptional case $r_{B_2}\ge0$. If equality
holds the next replacement in the triple of orders
$(1,1,0)$ has order at least one. This too excludes
a regular $O$.

At every remaining point of $K$ the surface order of
$c_*$ is less than ten. Otherwise give $t$ weight ten
and the two surface coordinates weight one. Then
$R=19$, $r_{E_2}\le50$, $v\ge9$ by
\eqref{e:eight-zero}, so $h\ge 2v-12\ge6$.
Both $2(19+h)-v$ and $2(v+h)-19$ are at least the
larger retained order on their respective branches.

Near such a point use a surface flow box for $\bar Z$.
The first determinant in the leading coframe is a
power of the product coordinate times $c_*$ and the
second vanishes. Hence \eqref{e:eight-ode} gives
$c_*=x^m l$ with $l$ a unit, $x=0$ the orbit through
the point and $m\ge1$. Indeed the zero propagates on
the orbit and so does nonvanishing of the first
nonzero transverse coefficient.
If $\bar P$ is tangent to this arc anywhere it is
tangent throughout by the same bracket identity.
Give $t,x$ weight one and the orbit coordinate weight
zero. We get $R=2$, $r_{E_2}=5$ and $v\ge1$ since
$P_t,Z_t$ preserve order and $c$ has order at least
one. Now $h\ge2v-1$ and \eqref{e:double-order-test}
again excludes both branches.

Consequently $\bar P$ is transverse and $m\ge2$
by \eqref{e:double-order-zero}. Equation
\eqref{e:eight-zero} gives a nonzero multiple of
$\bar Z$ for the limit of $\bar Y/x^{m-1}$. Thus $K$
consists of regular circles with total index zero
and there are no other zeros of $\bar Y$ near them.
At the remaining zeros $Y$ is vertical and nonzero.
The product index argument at the end of
Section~\ref{s:eight} gives total index zero there
as well. This contradicts $\chi(\Sigma)<0$.
\end{proof}
\section{The parity of the index on a zero surface}
\label{s:surface-parity}

The comparison of ordinary and rescaled fields works at
every order for which the discriminant is a square. Each
null direction of the quadratic form then gives a field
with the same tangential part in the two descriptions.
The normal components differ by the defining function of
the surface. Its change of sign gives an index formula.

\begin{theorem}\label{t:surface-parity}
Under the hypotheses of Theorem~\ref{t:surface-energy},
let $V$ be any primitive null vector of $\mathcal Q$.
At sufficiently high finite regularity write in a collar
\[
             X_V=Y_t+t v_t\partial_t,\qquad Y=Y_0,
             \qquad v=v_0,
\]
where $Y_t$ is tangent to the slices. For every compact
surface domain $U\subset\Sigma$ with $Y\ne0$ on its
boundary, the index of $Y$ in $U$ is even. It is zero
if $v$ has one strict sign on the zeros there.

There is a zero of $Y$ at which its differential vanishes.
An isolated zero of nonzero index satisfies
\[
                 v=0,\qquad \dd Y=0 .
\]
At such a point every tested vertex at distance one
from the line preserving $X_V$ is singular in the
original jets.
In the rescaled jets, at any regular vertex at distance
one in the test the row reflected towards the line
annihilates $T=t\partial_t$. The test can include any
fixed finite list chosen before the regularity order.
\end{theorem}

\begin{proof}
Extend the signed fields from the original regular data
on both sides of $\Sigma$. All divisions by powers of $t$
used at $A$ extend to negative $t$ as well, by Taylor's
formula. At weight zero we obtain the asserted expression
for $X_V$ by Corollary~\ref{c:surface-orders}.

Consider the jets on the slices $t=s$ as a family in
the two surface coordinates and $s$. We have two regular
starting jets for computing the field by signed reflections.
The first is the original jet. For the second, pull back
by $t=sr$ and use the rescaling at $A$ in the proof of
Corollary~\ref{c:surface-orders}, evaluating at $r=1$.
This gives regular jets through $s=0$. Indeed in the
basis with $r\partial_r$ the coefficients of the three
rescaled exterior fields are regular and their determinant
is a unit. All powers removed are integers. For either
sign of $s$ the pulled back volume is divided by $s$.
The scaling rule for $X_V$ has exponent zero, hence in
the respective product frames the two fields are
\begin{equation}\label{e:surface-parity-pair}
                       (Y_s,s v_s),\qquad (Y_s,v_s).
\end{equation}
The equalities follow first for $s\ne0$ and then by
continuity. The pair uses just the finite paths from
the two regular vertices.

Take small end slices $s=\pm\epsilon$. We can arrange
that the fields are nowhere zero on these two copies
of $U$. For this purpose perturb the original free
jets slightly near the end slices, keeping the jets
near $s=0$ fixed. The zero condition has codimension
at least three in free jet space by the proof of
Proposition~\ref{p:exterior-index}. We can use a finite
cover by charts and transversality there. On the support
of the perturbation $A$ remains regular, so recomputing
the second family gives exactly \eqref{e:surface-parity-pair}
with the perturbed coefficients. No momentum condition
is needed for this index calculation.

On each end slice let $I_+,I_-$ be the indices of the
horizontal field about the zeros with respectively
positive and negative $v_s$. These sets of zeros are
compact and disjoint. Their sum on either slice is
$\operatorname{ind}_U Y$. For each field in
\eqref{e:surface-parity-pair} the total three dimensional
index on the intervening product is zero by
Proposition~\ref{p:exterior-index}, using the perturbation
argument of Corollary~\ref{c:surface-orders}.
Equivalently the horizontal index at the zeros with
positive last component is the same at the two ends.
Indeed after a transverse perturbation the horizontal
zeros are oriented curves. Restrict them to the part
with positive last component and count their ends.
The interior ends count precisely the total index up
to an overall sign. The horizontal component stays
nonzero on the lateral boundary throughout.
Thus the second field equates $I_+$ at the two ends
whereas the first equates $I_+$ at one end to $I_-$
at the other. All four indices equal
$\tfrac12\operatorname{ind}_U Y$. This proves the
parity and the assertion about a strict sign.

We record the effect of a regular neighbour. In the
original data let $S$ be the row times determinant
on the edge from this neighbour to the line. With
the corresponding choice of sign,
\[
                         S(X_V)=D_{\rm edge}^2 ,
\]
where the determinant is taken on the line. Choose
$N=\partial_t+A_0$, with $A_0$ tangential, such that
$S(N)\ne0$ near the point. In the index comparison
one can use the common horizontal part
$Y_s-s v_s A_0$ by triangular changes of frame, with
last vectors $N$ and $\partial_r+s A_0$ respectively.
On a small domain about an isolated zero this preserves
all lateral conditions. At every horizontal zero on
either perturbed end slice, $s v_s$ has the strict
sign of $S(N)$. Thus one of the two indices vanishes,
proving the assertion about the original jets. For a
regular neighbour in the second family the same argument
uses $A_0=0$ whenever its corresponding row is nonzero
on $\partial_r$.

Finally the index of an isolated zero where the
differential is nonzero has absolute value at most
one, by eliminating one component with the implicit
function theorem. The same argument gives a global
conclusion even for a continuum of zeros. Suppose
the differential is nonzero at all zeros. It has rank
one there by parity. Choose a metric and a connection
on the surface and near the zero set project $Y$ on
the first left singular line of its covariant derivative.
This line is smooth to the required order by the gap
between the singular values. The projected section
vanishes transversally near the zero set of $Y$.
Thus all the zeros lie on a regular curve, covered
near them by finitely many disjoint compact arcs with
endpoints free of zeros and by circles.

On each arc the index in a thin rectangle has absolute
value at most one, by eliminating the transverse
component and using the degree of the remaining scalar
on the interval. It is therefore zero. On a circle
the singular line is isomorphic to the normal line
of the curve by the transverse derivative, so both
it and its complement are trivial. The scalar degree
on the circle is zero. This gives total index zero,
contrary to Theorem~\ref{t:surface-zeros}.
\end{proof}

\subsection{Linearization at a zero}

The rank one case also has a restriction at zeros
belonging to a continuum.

\begin{proposition}\label{p:surface-nilpotent}
In Theorem~\ref{t:surface-parity}, wherever $Y=v=0$
the differential of $Y$ is nilpotent.
\end{proposition}

\begin{proof}
If the conclusion fails, the two dimensional
differential has rank one and nonzero trace, by parity.
The ambient linearization $L$ of $X_V$ in the original
jet then has exactly one nonzero eigenvalue with
multiplicity one. We show that every exterior field
encountered along the line preserving $X_V$ must be
nonzero at the point. This is impossible. The other
two directions at successive vertices are
$B+iV,B+(i+1)V$ for a complementary lattice vector $B$.
The weights $\mathcal Q(B+iV)$ form an arithmetic
progression of nonzero difference by the discriminant.
A positive weight forces the original field to vanish.
Only a finite interval up to such a weight is needed.

First suppose a neighbour of the line is regular.
Name its fields $N,E,F$ with the first axis reflected
towards the line, and write $f$ for the determinant
ratio up to sign. At the point $f=Ef=Ff=0$.
The image of $L$ lies in the plane of $E,F$ by
\eqref{e:row-reflection}. There its matrix has the form
\[
        \begin{pmatrix}
             a EFf & a F^2 f\\ b E^2 f & b FEf
        \end{pmatrix},
                        \qquad ab\ne0 .
\]
Here $EFf=FEf$ by the bracket identity at $f=0$.
Neither $E$ nor $F$ can be an eigenvector, since the
two diagonal entries are both nonzero and $L$ has
only one nonzero eigenvalue. Thus both second pure
derivatives are nonzero. Across each of the next
two edges on the line, the corresponding neighbour
is again regular. Indeed from the original neighbour
this is a path of three alternating reflections,
whose determinant is a unit times the cube of the
second derivative in the retained direction by
\eqref{e:hankel-step}. Iteration proves the assertion.

For the general case use a nearest regular vertex at
distance $m$ from the line and the dilations of
Proposition~\ref{p:exterior-line}. Take the initial
alternating run as long as possible. If $m\ge3$ the
exterior field $X_V$ has strictly positive weight,
namely the sum of the two remaining entries in that
proof. Its rescaled linearization is bounded, and is
similar to $L$ multiplied by the inverse of this
positive power of the dilation parameter. This is
impossible for a nonzero eigenvalue.

At $m=2$ use the weights $(9,4,1)$ of that proof,
in coordinates $(y,z,x)$. The limiting rows, after
constant normalizations, are
\[
       \dd y+q\,\dd z,\qquad\dd z,\qquad\dd x,\qquad
              q=a z x+b x^5 .
\]
Indeed the first twist and its first three $x$
derivatives vanish at the centre. The two reflections
are in axes one and two. The three entries used in
the dilation go from $(2,-3,-6)$ to $(-2,1,-2)$
and then $(0,-1,0)$. Thus $X_V$ has weight zero
and the limiting linearization has the same spectrum
as $L$. In the homogeneous limit the $x$ component
of $X_V$ is a constant times $x$. All further
reflections along the line use an entry zero, so the
other exterior fields have weight $-1$. Their $x$
components are constants equal to the corresponding
components at the original point.

If $a=0$, the third row stays proportional to $\dd x$
through the two reflections as all coefficients
depend only on $x$. Hence $X_V$ has zero $x$ component.
Its other components depend only on $x$, giving zero
eigenvalues. This also holds when $b=0$ by continuity.
If $a\ne0$, the first reflected vertex is regular
at $x=0$, $z\ne0$. Its second row is a multiple of
$\dd z$ plus $O(x^3)$ times the initial first row
since $\partial_x^2 q=O(x^3)$. Thus its twist vanishes
to order at least two in $x$, so $X_V=0$ throughout
this part of the plane. The only possible nonzero
eigenvalue is the constant coefficient in its $x$
component, the same as at the origin. The plane is
the kernel of the linearization. We can now apply
the regular neighbour argument at these points.
Every other exterior field on the line has nonzero
$x$ component there, since it cannot be an eigenvector.
The same is therefore true at the original point.
This completes the contradiction.
\end{proof}
\contentspart{Orders of vanishing at a final transition}
\section{Propagation of high order zeros at discriminant twenty-five}
\label{s:leading-twist}

Consider the remaining case of Theorem~\ref{t:double-order}.
The normal orders now admit a path on which the first
twist in the limiting geometry vanishes identically.
We show that the boundary of such a region would carry
a closed orbit of a contracting direction. Its return
rate also gives a bound at zeros of finite order.

\begin{theorem}\label{t:leading-twist}
In Theorem~\ref{t:surface-energy} let $j=11$, with
$E_1,E_2$ of weights $14,6$ respectively. Put
\[
 \begin{gathered}
 B=E_1+E_2,\qquad V=B+E_2,\qquad
 B_i=B+iV,\qquad G_i=(V,B_i,B_{i+1}),\\
       D_i=D_{G_i},\qquad c_*=\left.t^{-4}D_{-1}\right|_\Sigma.
 \end{gathered}
\]
At sufficiently high finite regularity the surface
orders of $c_*$ are bounded everywhere. On a dense
open set the possibilities for the last regular
vertex $F$ on the surface, the order $m$ of its first
twist and the normal orders $d_i$ of $D_i$ are
\[
\begin{array}{c|c|ccc|rr}
 F&m&d_1&d_0&d_{-1}&\chi(X_{B_1})&\chi(X_{B_2})\\ \hline
 G_1&1&0&1&4&0&-1\\
 G_1&2&0&2&4&-1&\le0\\
 G_2&1&1&2&4&0&-1
\end{array}
\]
\end{theorem}

Write as in Section~\ref{s:eight}
\[
 X_B=t Z_t,\quad X_{E_2}=t^6 P_t,\quad X_{E_1}=t^{14}Q_t,
 \quad D_{-1}=t^4 c,\quad X_V=Y_t .
\]
We use the log basis, dropping subscripts in the limit
and writing bars for surface projections. In particular
$\mathcal Q(V)=0$, $\mathcal Q(B_1)=-4$, $j_{G_0}=-1$,
so the second determinant vanishes identically in the
rescaled geometry from $A$. Formula \eqref{e:eight-zero}
applies and $c_*$ is a unit times the first twist there.

\subsection{The two paths through a vanishing determinant}

Abbreviate $H=B_1$, $M=H+B$, $N=M+H$ and put
\[
              C=(H,B,M),\quad U=(M,H,N),\quad
                         R=(N,H,N+H).
\]
We compute first on a patch of constant normal orders
as in Section~\ref{s:normal-energy}, or in the formal
series at a surface point over the fraction field of
the two surface variables. Take the least height regular
vertex $F$ as there. The path to $A$ goes through
$G_0,G_{-1}$ in succession, since all three weights
at $F$ are nonpositive and the two bounding slopes
are $7/6$ and $2$.

Use the notation of \eqref{e:discriminant-sum}
with $l$ the last step, from $G_{-1}$ to $A$.
Denote the integer $M$ of that formula by $M_0$.
Put $r=\chi(X_V)$, $s=\chi(X_H)$. At the last two
steps we have
\[
 \begin{aligned}
 (x_l,y_l,z_l)&=(1,6,r),&
                        14&=14-r+g_l,\\
 (x_{l-1},y_{l-1},z_{l-1})&=(r,1,s),&
                        6&=2(r+1)-s+g_{l-1}.
 \end{aligned}
\]
Thus $r=g_l$, $s=2r+g_{l-1}-4$. Since $\delta_A=0$,
$e'_l\ge e_l$, and $e'_l=d_{-1}-4$.
Consequently $r=0$ precisely when $c_*$ is nonzero
in the calculation.

If $\beta=1$, Theorem~\ref{t:surface-energy} requires
$a=1,m=3$ and $M_0^2-8(M_0-3)\le25$ gives $M_0=7$.
Then $y_0=y_1=-1$, $y_2\ge2$ and all later $y_i$
are nonnegative, with $l-1\ge3$. The sum of the
$g_i$ after the first step is at most four.
Thus $\sum_i g_i\sum_{k<i}y_k$ is at least $-8+3$
if $r\ge1$, and at least $-8+6$ if $r=0$ since
then $g_{l-1}\ge3$. Both contradict the required $-6$.

Hence $\beta=0$, all $y_i\ge0$ and $M_0=3$ or $5$.
The sum of the $g_i$ after the first step is at most
$M_0-m$ since $H_0+g_0=m+e'_0$.
If $r=0$ we must have $M_0=5$ since $g_{l-1}\ge3$.
Thus $y_i=0$ for $i<l-1$ and all these steps retain
$V$. In particular
\[
           s=x_{l-2}\ge (l-2)m-\alpha .
\]
If $s=-1$ we start at $G_1$ and $m\ge2$ by the fast
test since $H/V<2$. Hence $m=2$.
If $s=0$ we have $g_{l-1}=4$, so $m=1$ and the start
is at $G_1$ or $G_2$. Substitution gives the table.
In all three cases $D_C$ has order at least two,
since its increment from $G_0$ is at least $1+s$.

Now suppose $r>0$. Then $M_0=3$ since $y_{l-1}=1$.
Both contracting orders at $G_0$ are positive, so
$l-1\ge2$ and $s=x_{l-2}\ge0$. Thus
\[
       r=2,\qquad s=0,\qquad g_i=0\quad(0<i<l),
                    \qquad \sum_{i<l}y_i=2 .
\]
The preceding step must retain $B$ of order one,
since retaining $V$ would give a sum of at least
three. This gives $C$ with orders $(0,1,0)$.
The step before it retains $H$ of order zero and
gives $U$ with orders $(0,0,-1)$. If $F=U$ then
$D_C$ has order one. Otherwise the transverse field
at $U$ requires that it be reached in one step
from $F$, with $\alpha=m=1$. The slow field retained
must be $H$ by the fast test, since $N/M<2$.
Thus $F=R$ and the determinant orders from $R$ to
$G_{-1}$ are $0,1,2,3,6$.

In this last case
\begin{equation}\label{e:leading-parallel}
                           \sigma(\bar P,\bar Z)=0 .
\end{equation}
Indeed at $R$ the two retained fields have orders
$-1,0$ and their leading projections lie in a single
line, the first projection being zero. This property
passes to each new field up to $G_{-1}$. Apply
\eqref{e:bracket-depth} on the outgoing side of
each reflection. The new field is a unit times the
determinant ratio times the bracket of the retained
fields plus the corresponding terms along them.
At order $x_i+y_i$ the projected bracket stays in
the same line, including the terms from derivatives
of the powers of $t$. This suffices since $e'_i=0$
throughout these steps.

\subsection{The boundary of the set of high order zeros}

For a large integer $J$ let
\[
                K_J=\{j^J c_*=0\},\qquad F_J=\partial K_J .
\]
At every point of $F_J$ the left hand side of
\eqref{e:leading-parallel} vanishes with its first
derivatives, for $J$ and the available regularity
sufficiently large. Indeed $D_C/t$ vanishes on the
surface wherever $c_*\ne0$ by the first calculation
and continuity. Hence all available surface derivatives
of this coefficient vanish on $F_J$, approached from
$c_*\ne0$. If the assertion failed for increasing
orders, use the sequence field of
Theorem~\ref{t:order-eight} at the offending points.
In the formal calculation $c_*$ is zero and $D_C$
has order at least two. Thus $F=R$ there and
\eqref{e:leading-parallel} holds as a formal identity,
giving the contradiction.

Both $K_J$ and $F_J$ are invariant under $\bar Z$.
In fact \eqref{e:eight-ode} applies in the rescaled
geometry, first to $c_*$ and then to its transverse
Taylor coefficients on any nonstationary orbit, as in
Section~\ref{s:eight}. We next show that $F_J$ is
also invariant along the direction of $\bar P$,
including at stationary points of $\bar Z$.

On a component of $a=\sigma(\bar Q,\bar P)\ne0$
use the affine coordinates $(\xi,\eta)$ of
\eqref{e:ray-coordinate} as in the resonance calculation
in Section~\ref{s:eight}. Thus $\bar P$ is parallel
to $\partial_\eta$ and the speed ratio $u$ is taken
in the order $E_1,E_2$. Put
\[
       k=2+1/u,\qquad h=2+u,\qquad L=6h+14k-22 .
\]
Then $\bar Z$ is a unit times $W=l\partial_\xi+r\partial_\eta$,
$q=l_\eta$ is a unit times $c_*$ and $k l_\xi+h r_\eta=-L$.
Where $q\ne0$ the same computation gives
\begin{equation}\label{e:leading-riccati}
 \begin{aligned}
 d&=-\frac2{u+3}(1-2l_\xi+W\log|q|),\\
 Wd&=d(l_\xi+r_\eta-1)-\tfrac{u+1}2d^2-q r_\xi .
 \end{aligned}
\end{equation}
On $F_J$ we have
\[
                l=0,\qquad \dd l=0,\qquad r_\eta=b_0=-L/h<-1
\]
by \eqref{e:leading-parallel} with its first derivatives.
Thus away from $r=0$ the set $F_J$ consists locally
of vertical segments.

At any point of $F_J$ with $r=0$ the linearization
of $W$ has eigenvalues $0,b_0$. Take the local strong
stable curve tangent to the vertical. In coordinates
$(x,y)$ with this curve $x=0$ and the point at the
origin write $W x=A x$, $A(0)=0$, $W y=b_0y+O(y^2)$
on the curve. We claim the curve lies in $K_J$.
Suppose the first transverse coefficient $Q(y)$ of
$q$ not identically zero on one half has order
$m\le J$ in $x$. It is nowhere zero there by
\eqref{e:eight-ode}. In \eqref{e:leading-riccati}
replace $W\log|q|$ by $m A+W\log|Q|$ on the curve,
taking limits from $x\ne0$ if $m>0$.

In forward time the resulting $d$ stays bounded
on a tail. Indeed at large absolute value its derivative
is bounded above by a negative multiple of $d^2$,
and the solution exists for all future time. Its
limit is either zero or $2(b_0-1)/(u+1)$, since away
from the roots of the limiting quadratic the derivative
has fixed strict sign on every small interval eventually.
Thus $W\log|Q|$ tends either to $-1$ or to
$-1+(u+3)(1-b_0)/(u+1)>0$. Both contradict
$Q(y)=O(y)$ since $W\log|y|\to b_0<-1$.
This proves the claim. On the curve $W l=l l_\xi$
since $q=0$. The coefficient $l_\xi=O(y)$ is
integrable in forward time, so $l$ tends to zero
only if it is identically zero. The curve is vertical.

Near the stationary point the graph $r=0$ divides
a small rectangle into two parts. On either side
every vertical segment meeting $F_J$ lies in $F_J$
up to the graph, by invariance and closedness.
Consequently membership in $K_J$ too is constant
along each such half segment, since a change would
meet its boundary. Each graph point in $K_J$ has
both half segments in $K_J$, by the stable curve
argument on $F_J$ and by openness in the interior.
Conversely either half segment in $K_J$ gives its
graph point by closedness. Hence $K_J$ and its
boundary are vertically saturated here as well.

\subsection{The return on the boundary}

On a circle $a=0$ the field $\bar Z$ is transverse,
whereas $\bar P$ is tangent. A point of $F_J$ there
must have $\bar P=0$. A saddle is excluded by the
first derivatives in \eqref{e:leading-parallel}, since
the linearization of $\bar P$ would be invertible.
The only remaining zeros are entire circles, where
$\bar P/a$ extends as a regular transverse field by
\eqref{e:surface-zeros-circle}. At points of $F_J$
on these circles the extended line agrees with
that of $\bar Z$, by continuity along its crossing
orbit. Thus $F_J$ is invariant under a nonsingular
line field near it.

If nonempty, $F_J$ contains a periodic orbit by the
Denjoy--Schwartz theorem \cite{Schwartz}. One may
orient the field on a double cover of a compact
neighbourhood, cut it off near the boundary and
double the surface. If the orbit crosses $a=0$,
take the arc between two successive crossings.
On its lift $\xi$ is constant and $\eta$ strictly
monotone. We have $r_\eta=b_0$ throughout, yet
$r\to0$ at both ends. Indeed $r=\upsilon\bar P\eta$
in \eqref{e:ray-scalar}, and $\bar P\eta$ tends to
zero with exponent $L/(L+h)$ at these circles as in
Section~\ref{s:surface-rays}. This is impossible.

On a periodic orbit contained in $a\ne0$ we have
$r\ne0$ since an affine function of nonzero slope
in $\eta$ cannot vanish twice on the lift. Thus
$W$ has a period $T_0>0$ there. Write $p_0$ for
the increment of the primitive in
\eqref{e:ray-coordinate} in one turn. With
$A_1=(L+h)/(h-k)$, $A_2=(L+k)/(h-k)$ the deck
multipliers in $\xi,\eta$ are $e^{A_1 p_0},e^{-A_2 p_0}$.
Since $W r=b_0 r$ on the orbit, $-A_2 p_0=b_0 T_0$.
The transverse return derivative is $e^{-A_1p_0}$
because $l_\xi=0$. Thus the orbit attracts at rate
$\lambda=-b_0 A_1/A_2>0$ per unit time.

Take a nearby point with $q\ne0$, possible since
the orbit is in $F_J$. Along its forward orbit $q$
stays nonzero. On the lift $|W\log|q||$ is eventually
bounded by a constant depending only on $u$.
Indeed in a sufficiently small neighbourhood
$|l_\xi|,|q r_\xi|\le1$, and $r_\eta$ is then
bounded in terms of $u$. These bounds are unchanged
under deck transformations. Equation
\eqref{e:leading-riccati} bounds $|d|$ at the centre
of every interval of length two, since a larger value
would give a pole in one time direction.
On the other hand at successive returns the distance
to the fixed point decays at rate $\lambda$ and the
deck factor for $q$ per turn is $e^{(A_1+A_2)p_0}$.
As $q$ vanishes through order $J$ at the fixed point,
the upper exponential rate of $|q|$ on these returns
per unit time is at most
\[
                       -J\lambda+(A_1+A_2)p_0/T_0 .
\]
Both $\lambda$ and $p_0/T_0$ depend only on $u$.
Choosing $J$ sufficiently large gives a contradiction.

We conclude that $F_J$ is empty. By
Theorem~\ref{t:surface-rays} the first twist is
nonzero somewhere, so $K_J$ is empty by connectedness.
The calculation for $r=0$ now gives the dense open
set asserted in Theorem~\ref{t:leading-twist}.
\qed
\section{The last state where the twist is nonzero}
\label{s:null-component}

The three possibilities in Theorem~\ref{t:leading-twist}
can be distinguished by the plane spanned by $Y,Z$
in the log basis. Its position relative to the product
direction $T$ gives a test even where the two projected
fields are parallel. Keep the notation of that theorem
and put
\[
    b_*=\left.t^{-1}D_0\right|_\Sigma,\qquad
    \omega=\iota_Z\iota_Y(\dd\log t\wedge\sigma),\qquad
                         w=\omega(T).
\]

\begin{theorem}\label{t:null-component}
At sufficiently high finite regularity the surface
orders of $b_*$ are bounded. On the whole set
$\{c_*\ne0\}$ the vertex $G_1$ is regular with
simple first twist, and $b_*$ is nowhere zero.
The one-form
\begin{equation}\label{e:null-exact}
              \frac{t^{-1/2}\omega}{\sqrt{|b_* c_*|}}
\end{equation}
on the product over this set is exact and $w$ has
only regular zeros there.
\end{theorem}

\subsection{A homogeneous closed form}

On the component $Y,Z$ are independent by
\eqref{e:eight-zero}. The form $\omega$ is integrable
since it gives the row to be reflected towards $G_0$
in the leading coframe at $G_{-1}$, where the next
determinant is zero. Write $K=X_H$, $H=B_1$, and
$N_2=X_{B_2}$. On the surface the exterior determinant
at $G_0$ gives
\begin{equation}\label{e:null-tangent}
                          w\,Kt=0 .
\end{equation}
Indeed $\det(X_V,X_B,K)=\pm D_0^2$ has vanishing
coefficient at order one. Where $Kt=0$ throughout
a patch, let $K_0$ be the limit of $K$ in the log
basis. Then the coefficient at order two gives
\begin{equation}\label{e:null-transverse}
                         \omega(K_0)=\pm b_*^2 .
\end{equation}

On the first and third lines of the table,
$d_0=1,2$ respectively and both errors $e,e'$ on
the edge from $G_0$ to $G_{-1}$ are positive.
Indeed the increment there is $4-d_0$, the retained
orders are $0,1$ and the other two orders are $0,6$.
Hence the calculation at the end of
Theorem~\ref{t:order-eight} gives a closed form
\[
               \frac{t^{-d_0/2}\omega}
                    {\sqrt{|c_* D_0^*|}},\qquad
                D_0^*=\left.t^{-d_0}D_0\right|_\Sigma .
\]
The power comes from the two factors of $t$ in the
numerator before normalization. The form equals
$-2/d_0$ times the differential of its contraction
with $T$, by homogeneity. In particular $w$ cannot
vanish identically here.

On the third line $D_1$ has order one at the regular
start $G_2$. By \eqref{e:row-reflection}, $\bar K_0$
is proportional to $\bar Y$, since $X_V$ is tangent
to the surface. Where $w\ne0$ this implies $K_0$
is proportional to $Y$ by \eqref{e:null-transverse}.
But on the step from $G_1$ to $G_0$ the increment
is one and $e'=0$. In \eqref{e:bracket-depth} at
$G_0$ the leading bracket of $Y,K_0$ and the terms
along them would therefore give $Z$ proportional
to $Y$. This excludes the third line.

This argument also works in the formal series at
a point, over the fraction field of the surface
variables. By Theorem~\ref{t:leading-twist} the series
of $c_*$ is nonzero. Hence $Kt$ and $b_*$ cannot
both vanish through sufficiently high surface order
at any point. Otherwise the calculation over the
sequence field gives the third line, just excluded.
On the other hand $b_* Kt=0$ everywhere by the
dense open classification. Their supports are thus
disjoint closed sets covering $\Sigma$, so one is
empty.

If $b_*=0$ identically, \eqref{e:null-tangent}
gives $w=0$ throughout. Otherwise $Kt$ vanishes
on the whole surface and $b_*$ has bounded surface
order everywhere. Wherever $b_*\ne0$, the original
vertex $G_1$ is regular by Proposition~\ref{p:nullity},
since the two other neighbours of $G_0$ retain
$X_B=0$ on the surface. Formula \eqref{e:null-exact}
is closed there on $c_*\ne0$. In particular $w\ne0$
on a dense open set.

\subsection{A regular curve of parallel projections}

We prove that no regular zero arc of $w$ in the
component can have $b_*=0$ throughout the arc.
Along such an arc $\Gamma$, both projected fields
are tangent to it. Indeed integrability gives
$\dd_\Sigma w$ proportional to the nonzero tangential
part of $\omega$ at $w=0$. Also $Kt=0$ on a
neighbourhood in the surface and $K$ is tangent to
the arc by \eqref{e:null-transverse}.

Give $t$ and a transverse surface coordinate weight
one and the orbit coordinate weight zero, and use
the orders $r_i$ of $X_{B_i}$ in
\eqref{e:eight-order}. We have $r_0=1$, $r_V=0$,
since in the log basis $Z,Y$ are nonzero and their
projections tangent. Thus $r_i$ is convex along
the line. As in Section~\ref{s:eight} we can work
over the fraction field in the orbit coordinate
with the finite order interpretation there.

We will obtain
\begin{equation}\label{e:null-equality}
             r_2=-1,\qquad r_1=0,\qquad
                 \op{ord} D_0-\op{ord}D_1=1 .
\end{equation}
In particular the outgoing bracket formula on the
step from $G_1$ to $G_0$ gives the term of order one
of $X_B$ from the terms of order zero of $X_V,K$.
The scalar multipliers in the bracket other than
the determinant ratio have order at least zero.

First take a subarc where $\bar Y\ne0$. There is
a regular $G_i$ on a smaller subarc by
Proposition~\ref{p:exterior-line}. Necessarily $i\ge1$
by the positive weights. In fact $G_1$ is singular.
Otherwise reflect there with ratio $f=D_0/D_1$.
We have $f/t=0$ on the arc, and $X_V,K$ in the log
basis project to tangent fields there. Thus
\eqref{e:row-reflection} gives $Z=0$ by taking the
limit of $X_B/t$, a contradiction. Take the least
$i\ge2$ attained on a subarc. Then $r_i=r_{i+1}=-1$
by regularity. Since the first determinant increment
towards $G_0$ is positive, $r_{i-1}\ge0$.
Convexity and $r_0=1$ force $i=2$, $r_1=0$.
The increment in \eqref{e:null-equality} follows
from \eqref{e:eight-order}.

We claim that $K_0$ is proportional to $Y$ along
this subarc. At $G_2$ the reflection gives
\[
      K=a f^2 X_{B_3}+L_1 X_V+L_2 N_2,\qquad
      f=D_1/D_2,\qquad L_2=a_1 X_V f+a_2 f
\]
with regular coefficients. Here $f=L_2=0$ on the
arc. Where $N_2t=0$, the claim follows by dividing
the normal component by $t$. Where $N_2t\ne0$ use
\[
                  \sigma(\bar Y,\bar K_0) N_2t
                               =\pm D_1^2
\]
on the surface. Thus $\bar K_0$ differs from a
multiple of $\bar Y$ by a term vanishing to second
order across the arc. By \eqref{e:null-transverse}
and the simple zero of $w$, the remaining coefficient
of $T$ after the same subtraction vanishes on the
arc as well.

Now apply the bracket formula in
\eqref{e:null-equality}. In the dilation the terms
of order zero of $X_V,K$ project to $Y,K_0$ on
forgetting the transverse surface coordinate.
Indeed their normal components are multiples of $t$
and their orbit components depend only on the orbit
coordinate. Thus the projected bracket stays in
their common line. The term of order one of $X_B$
projects to $tZ$, contradicting independence of $Y,Z$.

It remains to consider $\bar Y=0$ throughout
$\Gamma$. Its differential has kernel tangent to
the arc and image transverse to it, since $w$ has
a simple zero and $\bar Z$ is tangent. The ambient
linearization of $X_V$ has two nonzero eigenvalues,
the other coming from the nonzero coefficient of
$T$ in $Y$. Hence a neighbour of the line is regular.
Indeed the dilation for distance at least three in
the proof of Proposition~\ref{p:surface-nilpotent}
excludes any nonzero eigenvalue, and at distance
two the limiting linearization there has at most one.
Take such a neighbour adjacent to $G_i$ on a subarc.
The two retained fields span the image of the
linearization by \eqref{e:row-reflection}. Thus
$r_i=r_{i+1}=-1$ and $i\ge2$ since $K$ is tangent.
By convexity the nondecreasing integer increments
from $r_i$ to $r_0$ sum to two. Since $r_1\ge0$
the last two are both one. This proves
\eqref{e:null-equality} again.

In this case $K$ vanishes on the arc. Indeed the
differential of $\det(X_V,K,N_2)=\pm D_1^2$ is
zero there. If $K$ were nonzero, its direction
would be tangent to the arc and $N_2$ is transverse
on a subarc by $r_2=-1$. The image of the
linearization of $X_V$ would lie in their plane,
contrary to its transversality to the arc.
Thus both order zero fields have zero orbit component
in the dilation. The bracket formula in
\eqref{e:null-equality} would give zero orbit component
for $Z$, impossible since $\bar Z$ is nonzero and
tangent. This finishes the proof about regular arcs.

\subsection{Continuation across a zero of the scalar}

On $w\ne0$ we have $b_*\ne0$. Indeed with
$\ell=\omega-w\,\dd\log t$ the primitive in
\eqref{e:null-exact} gives
\[
   \dd_\Sigma b_*=b_*\big(2\dd_\Sigma\log|w|
                            -\dd_\Sigma\log|c_*|+\ell/w\big).
\]
This holds by continuity from the dense open set
of the first line, so a zero would propagate to
a neighbourhood.

At a boundary point of $w\ne0$ take coordinates
$x,y$ with
\[
         \omega=\kappa(\dd y+\psi\,\dd x+J\,\dd\log t),
             \qquad \kappa\ne0,\qquad J=w/\kappa .
\]
Put $L=\partial_x-\psi\partial_y$. We have
$LJ=-J\psi_y$ by integrability and
\[
  L b_*=2 b_*\left(L\log\frac{|\kappa|}{\sqrt{|c_*|}}
                                    -\psi_y\right)
\]
by the spatial part of closedness of
\eqref{e:null-exact}. The latter equation holds
also on $b_*=0$ by continuity, including the
interior. Hence $b_*$ has finite order $n$ in $y$
at the boundary point by the surface order bound
above. On that transversal away from the point,
\[
 J_y+J\left(\partial_y\log\frac{|\kappa|}{\sqrt{|c_*|}}
                      -\tfrac12\partial_y\log|b_*|\right)
                                   =-\tfrac12 .
\]
Taking the limit gives $(1-n/2)J_y=-1/2$.
This makes the zero regular. If $n>0$ the entire
local orbit of $L$ there would be a regular zero
arc with $b_*=0$, just excluded. Thus $n=0$.

\subsection{A separatrix from a saddle}

It remains to exclude $w=0$ identically. We use
the affine coordinates and constants of
\eqref{e:leading-riccati}. Write
\[
       a=l_\xi,\qquad b=r_\eta,\qquad
       W=l\partial_\xi+r\partial_\eta,\qquad
                      ka+hb=-L .
\]
On $q=l_\eta\ne0$ the form $\omega$ is proportional
to the row
\[
       \dd\eta+r\,\dd s+(d/q)(\dd\xi+l\,\dd s)
\]
of Section~\ref{s:eight}. Hence
\begin{equation}\label{e:null-parallel}
                             l d+r q=0 .
\end{equation}

Take a separatrix of $\bar P$ from a saddle into
a component of $\sigma(\bar Q,\bar P)\ne0$ as in
\eqref{e:ray-end}. At the saddle $\bar P=0$ while
$\bar Q$ is tangent to the boundary and $\bar Z$
is transverse. Thus $c_*=0$ there by
\eqref{e:eight-zero} and $w=0$. The zero propagates
along the crossing orbit of $\bar Z$. On it
$[Z,P]$ lies in the span of $Z,P$ by
\eqref{e:bracket-depth} in the rescaled geometry,
so $\bar P$ stays parallel to $\bar Z$. Hence this
orbit inside the component is the separatrix.

On its lift $\xi$ is constant and $l=q=0$.
Take $\eta$ increasing from zero. At the initial
end $r\to0$ and $a,b$ tend respectively to
$-\kappa\alpha_1,-\kappa\alpha_2$, both negative,
by \eqref{e:ray-saddle} and $ka+hb=-L$.
Follow the separatrix as long as $r<0$. Along this
arc $q$ has constant transverse order by
\eqref{e:eight-ode} and Theorem~\ref{t:leading-twist}.
Thus $a_\eta=q_\xi$ either never vanishes or is
identically zero. The scalar $a$ is bounded since
$ka=P_0$ of \eqref{e:ray-scalar}. Moreover $a<0$
throughout. Indeed $W\log|q|$ extends across the
arc by the constant order and tangency of $W$, so
$d$ extends and \eqref{e:null-parallel} gives
\begin{equation}\label{e:null-along}
                         W a=r a_\eta=-a d .
\end{equation}

The other end occurs at a finite $\eta$ with
$r\to0$. This holds directly if we reach $r=0$
in the interior. Otherwise use the other end
argument of Section~\ref{s:surface-rays}. Its
hypothesis that $P_0$ has a limit holds by the
monotonicity just obtained. Thus the separatrix
ends at a zero of $\bar P$ or approaches an
attracting periodic orbit. A periodic orbit on the
boundary is impossible by transversality of $\bar Z$.
At a zero of $\bar P$ the limiting $b$ is negative
by \eqref{e:ray-saddle} or equals $-L/h$ on an
entire circle of zeros. Yet the final limit $b_+$
must be nonnegative since $r$ approaches zero
from below. Thus $a_+\le-L/k$ is strictly less
than the initial value and $a_\eta<0$ throughout.

By \eqref{e:null-along} we have $d>0$. The first
equation of \eqref{e:leading-riccati} now gives
\[
                  W\log|a_\eta|=a-1-\tfrac{u+3}2 d<-1 ,
\]
by taking the first transverse coefficient of $q$.
The final end is reached in infinite backward time
of $W$, since $r_\eta$ is bounded. Consequently it
cannot be an interior stationary point, where
$a_\eta$ is bounded.

Consider the remaining possibility of a periodic
limit orbit in the interior. On it $l=q=0$ and
$a=a_+$, $b=b_+$. The function $r$ is affine in
$\eta$, hence either nowhere zero or identically
zero there. In the latter case $b_+=0$ and
$a_+=-L/k<-1$. Take a subarc of constant transverse
order $m\ge2$ of $q$, possible by the order bound
and $q_\xi=0$ on the orbit. Then $d\to0$ by
\eqref{e:null-parallel} since $l$ has a simple
zero. Equation \eqref{e:leading-riccati} would give
$1+(m-2)a_+=0$, impossible.

Thus $W$ is periodic there and the transverse order
$m\ge2$ is constant around the orbit. Again $d$
extends as zero. Write $p_0$ for the increment of
the affine primitive over one period $T_0$ of $W$.
As in Section~\ref{s:leading-twist},
$-A_2p_0=b_+T_0$. The leading coefficient of $q$
in the transverse affine coordinate is multiplied
by $\exp(((1-m)A_1+A_2)p_0)$ on each turn.
Integrating the first equation of
\eqref{e:leading-riccati} therefore gives
\[
    1+(m-2)a_++\left((m-1)\frac{L+h}{L+k}-1\right)b_+=0 .
\]
Substituting $ka_++hb_+=-L$ factors this as
\[
  \frac{(m-2)L-k}{k}
              \left(\frac{(k-h)b_+}{L+k}-1\right)=0 .
\]
Since $L>k$, it follows that $k>h$ and
$a_++b_+-1=0$. On the approaching separatrix
$a>a_+$, so $a+b-1<0$. The second equation of
\eqref{e:leading-riccati} gives $Wd<0$ there.
Thus $d$ increases in backward time, whereas
\eqref{e:null-along} requires its integral to be
finite. This contradiction proves
Theorem~\ref{t:null-component}.
\qed
\section{Two contracting rates at a stationary point}
\label{s:radial-orders}

We return to the affine coordinates of
\eqref{e:leading-riccati}. The transport equation
there allows different powers of the two coordinates
to have the same rate at a stationary point.
The original regular frame distinguishes these powers.
The argument uses first the momentum at $G_1$, then
the brackets at the earlier vertices.

\begin{proposition}\label{p:radial-orders}
In Theorem~\ref{t:null-component} take the origin of
$x=\xi$, $y=\eta$ at a stationary point of
$W=l\partial_x+r\partial_y$. For fixed positive
rational weights $a\ge4$, $b\le1$, put
\[
             R=a x\partial_x+b y\partial_y,\qquad p=2a+1 .
\]
Suppose $W$ has leading part $-R$ in these weights
and $q=l_y$ has order $p$. At sufficiently high
finite regularity the part of $q$ of weight $p$
consists of a single monomial.
\end{proposition}

\subsection{Divisors of the earlier determinant}

We work in formal series as in the proof of
Theorem~\ref{t:order-eight}. For the finite assertion
one takes the sequence field there if counterexamples
occur at increasing orders, fixing the weights, the
speed ratio and two monomials of weight $p$ with
nonzero coefficients. Orders in the surface variables
will be denoted by $\deg$ and leading parts by a
superscript $\circ$. We have $ka+hb=L$. Write
$K=X_H$, $N=X_{B_2}$ as in Section~\ref{s:null-component},
using $N$ here for $N_2$. On the surface $Kt=0$.

In the formal surface ring every prime factor of
$D_1|_\Sigma$ divides $q$. To see this, take a
prime factor which does not and work at its generic
smooth point as in Section~\ref{s:division}. Here
$c_*$ is a unit, and $b_*$ vanishes by
Proposition~\ref{p:nullity} at $G_0$. The identity
from \eqref{e:null-exact} with
$\ell=\omega-w\,\dd\log t$ is
\[
    2b_*c_*\,\dd_\Sigma w-w\,\dd_\Sigma(b_*c_*)
                                        =-b_*c_*\,\ell .
\]
The series $b_*$ is nonzero by Theorem~\ref{t:null-component}.
Taking orders in the prime shows first that $w$
vanishes, and then that its order is one, since
$\ell$ is nonzero at $w=0$. This contradicts the
regular arc calculation of Section~\ref{s:null-component}.
Indeed after reduction at the generic point the arc
is the formal coordinate plane $t=w=0$. That
calculation uses only the two normal orders,
linearizations and the finite dilations of the
signed fields, valid also over the residue field.
This proves the assertion. In particular the leading
polynomial of $D_1|_\Sigma$ divides a power of $q^\circ$.

\subsection{The degrees fixed by the momentum}

Put $M=a+b+1$, $e=p-b$, $T=\partial_s$ where
$s=\log t-J$ in the affine coordinates. In the log
basis the leading surface fields $Z,Y$ are, up to
separate regular units,
\begin{equation}\label{e:radial-fields}
    T-W,\qquad q^2\partial_x-dq\partial_y+
                   \frac{2(u+1)}{2u+3}\,q_y(T-W).
\end{equation}
Indeed the third row in the reflection in
Section~\ref{s:eight} gains $d/q$ times the reflected
direction. The first row $\dd s$ gains
$-2(u+1)q_y/((2u+3)q^2)$ times that direction by
\eqref{e:row-reflection}, giving the second field.
Here and below one can use $t e^{-J}$ as normal
coordinate, which changes the determinant coefficients
by units.

By \eqref{e:leading-riccati} the fraction $d$ has
positive order since $1+2a-p=0$. In fact $\deg d\ge M$.
Otherwise the second equation at its first order
would give $R d^\circ=M d^\circ$, since $p>M$.
The order of $Y$ is $e$ and
\[
          Y^\circ=v(T+R),\qquad
                    v=\text{a nonzero constant times } q_y^\circ .
\]
Every monomial of $q^\circ$ contains $y$, since
$p/a$ is strictly between two and three.
In particular $\Div X_V$ on the surface has leading
term $(M+e)v$.

The scalar $w$ is a unit times $q(rq+ld)$.
Its series is nonzero by the differential identity
above. As
\[
    W\log(rq+ld)=r_y+d+W\log q
\]
by \eqref{e:leading-riccati}, one has $\deg w=2p+b$.
Logarithmic derivatives here mean quotients in the
fraction field. Give $\dd x,\dd y,\dd s$ weights
$a,b,0$. All terms of $\omega$ have order at least
$2p+b$ by \eqref{e:radial-fields}. The primitive of
\eqref{e:null-exact} is annihilated by $T-W$, so its
surface factor has order $1/2$ by taking the logarithmic
derivative. Thus
\begin{equation}\label{e:radial-b}
               \deg b_*=3p+2b-1=:n .
\end{equation}

Let $D=\deg(D_1|_\Sigma)$,
$s_0=\deg \sigma(\bar Y,\bar K_0)$ and use the
speed ratio at $G_1$,
\[
      z=H/V=(2u+3)/(u+2),\quad
          h_1=2+z,\quad k_1=2+1/z,\quad \Delta_1=h_1-k_1 .
\]
The two tangent fields at $G_1$ give
\begin{equation}\label{e:radial-momentum}
               s_0=M+e-1-\frac{h_1(M+e)-2D}{k_1}.
\end{equation}
Indeed take the logarithmic derivative of their area
along $\bar Y$. It is $\Div_\sigma\bar Y-L_{12;3}$
by \eqref{e:bracket-depth}. Comparing the leading
terms and dividing by $v$ gives the formula.

On reflecting at $G_1$, put $F=b_*/D_1$ on the
surface, so the determinant ratio is $t F$ to first
order in $t$. The coefficient of $\bar K_0$ in
$\bar Z$ in the basis $\bar K_0,\bar Y$ is, up to
a nonzero constant factor,
\[
 F\left(\frac{Y\log(t F)}2+
        \frac{z^{-1}\bar Y\log D_1+\Delta_1\Div X_V}{k_1}\right).
\]
This follows directly from \eqref{e:row-reflection}
using the momentum expression for
$D_1\,\dd\theta_1(e_3,e_1)$ in
Section~\ref{s:division}. If the leading coefficient
in parentheses is nonzero, taking the area with
$\bar Y$ yields
\[
                   2p+b=n-D+e+s_0 .
\]
But $ka+hb=L$ gives
\[
       (3a+2)z^2-(10a+2b+2)z+8a+3b+2=0 .
\]
Substitution into the preceding equation gives
$D=15a+3b+4-2Mz$, impossible since $D$ is rational
and $z$ irrational. Hence
\[
   \frac{1+n-D}2+\frac{z^{-1}D+\Delta_1(M+e)}{k_1}=0 .
\]
Solving with the same quadratic relation and using
$D_1^2=\pm\sigma(\bar Y,\bar K_0)Nt$ now gives
\begin{equation}\label{e:radial-table}
  D=16a+4b+5,\qquad s_0=11a+3b+3,\qquad
                           \deg(Nt|_\Sigma)=21a+5b+7 .
\end{equation}

\subsection{A common leading direction}

Suppose $q^\circ$ has two or more monomials.
Then $q_y^\circ$ has a factor which does not divide
$q^\circ$. In fact, viewed as a polynomial in $y$
over the algebraic closure of the fraction field
in $x$, $q^\circ$ has the root zero and at least
one other root. The derivative has more roots
counted with multiplicity than those inherited
from this list.

Let $j_0$ be the order of $K_0$ in the log basis,
subtracting $a,b$ on the two horizontal components.
We have
\[
                         j_0<s_0-(M+e-1).
\]
Indeed the weak inequality follows by taking the
area with $\bar Y$. Equality would give $q_y^\circ$
as a factor of the leading area and hence of the
leading part of $D_1^2$, contrary to the divisor
calculation. Consequently the leading horizontal
component of $K_0$ is proportional to $R$.
The full leading field is proportional to $T+R$.
To see this use \eqref{e:null-transverse} and
\[
                   2n=2p+b+s_0-(M+e-1) .
\]
At weight $2p+b+j_0$ the leading form of $\omega$
annihilates the field, and this form kills $T+R$
but is nonzero on $T$.

Write $K_0^\circ=f(T+R)$. Take the leading terms
of the bracket $[K,X_V]$ at $G_1$ on the surface
in the log basis. The term $4|\nu_1|F(Nt)T$ has
order greater than $e+j_0$ by \eqref{e:radial-table}.
Dividing by $fv$ the remaining terms give
\[
     e-j_0=
       \frac{h_1(M+e)-2D}{k_1}
        -\frac{k_1(M+j_0)-2D}{h_1}.
\]
Thus $j_0=7a+2b+1$.

\subsection{Earlier vertices}

Use the three coordinate weights $a,b,D$ on $x,y,t$,
with the normal coordinate as in \eqref{e:radial-fields}.
The leading parts of $X_V,K$ just calculated are
unchanged, since $D-a>j_0>e$ and both fields are
tangent to the surface. The order of $D_1$ is $D$.
Its leading part can have a term linear in $t$ in
addition to its nonzero surface part.

We record a consequence of \eqref{e:bracket-depth}.
At a vertex let $F_1,F_2$ be the faster and slower
contracting fields with orders $i,j\ge0$, and let
$X$ be the expanding field with order $k_0$.
Suppose the two contracting fields have leading parts
proportional to $T+R$, with coefficients independent
of $t$. Let $d_0$ be the order of the determinant and
assume it has nonzero surface part at this order.
If $X^\circ$ is independent of $t$ in the log basis
and is not proportional to $T+R$, then
\begin{equation}\label{e:radial-expand}
        k_0=\frac{(z'-1/z')(M+j)+2(1+1/z')d_0}{2+1/z'}
                                     >d_0
\end{equation}
for the speed ratio $z'>1$ there. Indeed take
$[F_2,X]$ at weight $j+k_0$ modulo the direction
$T+R$. The bracket contributes $k_0$ times the
leading coefficient of $F_2$ times $X^\circ$.
On the right only $-L_{21;3}X$ contributes, by
\eqref{e:eight-order}. In the logarithmic derivative
of the leading determinant set $t=0$ after taking
the quotient, giving $d_0$. This proves the formula.

All weights of $\mathcal Q$ at the original vertex
$O$ are negative. Thus if the path from $G_1$ to
$O$ goes through $G_0$ it next takes the edge to
$(H,B,H+B)$ by the two bounding slopes $7/6,2$.
This step
replaces $V$ with orders $j_0,D$ retained, so by
\eqref{e:eight-order} its new order is at least
$2(j_0+D)-e>D$. From then on all field orders stay
nonnegative. This is impossible at $O$.
Thus the path does ascend from $G_1$.

On this path whenever an expanding field has order
at least the larger of the two nonnegative retained
orders, all subsequent field orders are nonnegative
by \eqref{e:eight-order}. We show that every new
expanding field of smaller order has leading part
proportional to $T+R$, with coefficient independent
of $t$. This too gives nonnegative order, since
the two horizontal components are polynomials and
$x,y$ are relatively prime.

At $G_1$ let $m$ be the order of $N$. A term
independent of $t$ in the ordinary normal component
has field order
\[
             \deg(Nt|_\Sigma)-D=5a+b+2=:m_* .
\]
If $m<m_*$ its leading part is independent of $t$
in the log basis, since $D-a>j_0>m_*$.
Thus \eqref{e:radial-expand} gives the asserted
proportionality, in particular $m\ge0$.
Replacing $V$ gives order at least $2(j_0+m)-e$,
larger than both retained orders. Replacing $H$
gives order at least $2(e+m)-j_0$. To keep it
below the larger retained order we must have
\[
              m<j_0-2e=3a+4b-1<m_* .
\]
Here $4e>j_0$. Thus on the only remaining path
the retained fields at $G_2$ have the required
leading parts.

For a field $U$ write $\rho(U)=\deg(Ut|_\Sigma)$,
allowing infinity. We use the following bound at
each new vertex with retained orders $i,j$ and
new order $k_0<\max(i,j)$,
\begin{equation}\label{e:radial-normal}
                   \rho(U)\ge D+i+j
\end{equation}
for all three fields. The determinant order strictly
decreases since its increment $\delta$ is at most
$k_0-i-j$. Thus its leading part is on the surface,
and its order stays at least $i+j$. Indeed the
previous determinant order is at least the order
of the removed field, and $\delta$ is at least
$i+j$ minus that order. At $G_1$ the determinant
order dominates all three on the path under
consideration.

For the new field the bracket formula on the
outgoing side gives
\begin{equation}\label{e:radial-rho}
          \rho(X)\ge\delta+
                   \min\{\rho(F_1)+j,\rho(F_2)+i\}.
\end{equation}
Here the retained fields already have
\eqref{e:radial-normal}. Indeed evaluate the normal
component on the surface. Each tangential derivative
along a retained field gains at least its order,
as do its divergence and logarithmic derivative
of the new determinant. For the latter the possible
normal derivative costs at most the new determinant
order, less than $D$. The same bound follows directly
for the normal component of the bracket.

At $G_2$ the retained fields $N,X_V$ satisfy
\eqref{e:radial-normal} since $m_* \ge m+e$ and
$X_V$ is tangent. The new field has normal order
at least
\[
              D+m_*+e+(m+e-j_0)\ge D+m+e ,
\]
using $m_*+e\ge j_0$. Subsequently if the removed
field has order $k'$, we must have $k'>\max(i,j)$
since $2(i+j)-k'\le k_0$. At the preceding vertex
one of the two retained fields was expanding. Write
$r$ for the order of the other. The preceding bound
is $D+k'+r$, so both retain \eqref{e:radial-normal}.
Equation \eqref{e:radial-rho} gives at least
$D+k'+r+i+j-k'$ for the new field. This proves
the bound by induction.

Consequently $X^\circ$ is independent of $t$ in
the log basis, since $k_0<\max(i,j)\le j_0<D-a$.
By \eqref{e:radial-expand} it is proportional to
$T+R$, completing the induction. No field at the
regular vertex $O$ could then have a nonzero value
at the origin. This proves
Proposition~\ref{p:radial-orders}.
\qed
\section{The direction of the field along a zero arc}
\label{s:vertical-arcs}

We continue with the orders of Theorem~\ref{t:null-component}.
The field $\bar Y$ is nonzero where $c_*\ne0$, by
regularity at $G_1$. At a zero of $c_*$ the
independent directions in the original and the
rescaled frame may both be lost. We show that a
tangent direction still extends along the zero arc.

\begin{proposition}\label{p:vertical-arcs}
At a zero of $c_*$ where $\bar Z\ne0$ the local
zero set of $c_*$ is the orbit through the point,
with some finite multiplicity $m$. Let $x$ be a
defining coordinate of the arc.
\begin{enumerate}
\item If $\bar P$ is transverse, $\bar Y/x^{m-1}$
extends without zeros near the arc.
\item If $\bar P$ is tangent, $\bar Y/x^m$ extends
without zeros there. In this case $m=1$ unless
the orbit is periodic and contained in
$\{\sigma(\bar Q,\bar P)\ne0\}$. For $m=1$ in
the affine coordinates of \eqref{e:leading-riccati}
one has $W l_\xi>0$ along the arc.
\end{enumerate}
\end{proposition}

\begin{proof}
The local assertion about $c_*$ follows from
\eqref{e:eight-ode} and Theorem~\ref{t:leading-twist}.
By \eqref{e:bracket-depth}, $\bar P$ stays tangent
if it is tangent anywhere. The transverse case now
follows from \eqref{e:eight-zero}.

Consider a tangent arc in the affine coordinates.
Here $x=\xi$ after translation, $l=0$,
$q=l_\eta=x^m c_0$ with $c_0$ a unit, and $r\ne0$.
Write
\[
  a=l_\xi,\qquad b=r_\eta,\qquad
  A=a+b-1,\qquad C=\frac{u+1}2,\qquad
  D=\frac{u+3}2,\qquad \tau=\frac{2(u+1)}{2u+3}.
\]
Then $ka+hb=-L$ and $d$ extends across the arc
since $W$ is tangent. By \eqref{e:radial-fields}
the assertion about $\bar Y$ amounts to
\begin{equation}\label{e:vertical-nonzero}
                    d+\tau W\log|c_0|\ne0 .
\end{equation}
On the arc \eqref{e:leading-riccati} reads
\begin{equation}\label{e:vertical-ode}
     W d=d(A-Cd),\qquad
             W\log|c_0|=-1-(m-2)a-Dd .
\end{equation}

Extend the arc on the $\bar P$ orbit while $r\ne0$.
The function $a$ is bounded, and either constant
for $m\ge2$, or strictly monotone in $\eta$ since
$a_\eta=c_0$ for $m=1$. Unless the arc is itself
periodic, both ends are at finite values of $\eta$
with $r\to0$. Indeed this holds directly at a
stationary point of $W$. At an infinite end in
flow time of $\bar P$ use the other end calculation
of Section~\ref{s:surface-rays}, in either time
direction. Its hypothesis on $P_0=ka$ follows
from monotonicity. A periodic limit on an area
boundary circle is excluded since $\bar Z$ is
transverse there. At an end on such a circle
$b$ tends to a strictly negative value by
\eqref{e:ray-saddle} or the formula for an entire
circle of zeros of $\bar P$.

In particular if $m\ge2$ the orbit is periodic,
since $r$ is affine in $\eta$. We also need the
rates on a periodic limit orbit of an arc with
$m=1$. On either periodic orbit $l=q=0$ and $a,b$
are constant. The affine function $r$ cannot vanish
twice unless identically zero. If it vanishes
identically then $b=0$, $a=-L/k<-1$. On a subarc
take the first nonzero transverse coefficient of
$q$, of order $m'\ge2$ since $a$ is constant.
Equation \eqref{e:vertical-ode} gives
$1+(m'-2)a+Dd=0$ with $d=0$ or $(a-1)/C$.
Neither is possible since $D>C$ and $a<-1$.

Hence $r$ never vanishes on the periodic orbit.
With its constant transverse order $m'\ge2$,
the scalar $d$ is periodic and solves the autonomous
first equation of \eqref{e:vertical-ode}. Thus it is
zero or $A/C$. The period computation at the end of
Section~\ref{s:null-component}, now including $Dd$,
gives
\[
    0=1+(m'-2)a+
      \left((m'-1)\frac{L+h}{L+k}-1\right)b+Dd
      =\frac{(m'-2)L-k}{L+k} A+Dd .
\]
Since $L>k$ and $D>C$, this forces $A=d=0$.
In particular $b=(L+k)/(k-h)\ne0$. The second
equation of \eqref{e:vertical-ode} yields
$W\log|c_0|=-1-(m'-2)a\ne0$. Indeed $a=1-b$
is either positive or less than $-1$.
This proves \eqref{e:vertical-nonzero} for $m\ge2$.

Now let $m=1$. Reverse the affine coordinate
$\eta$ if needed to have $a_\eta>0$. The function
$r$ is strictly concave since $r_\eta=b$ decreases
strictly. Thus $r>0$ between its two ends, with
limiting slopes $b_->0>b_+$. In particular
\[
                   p=W a=r a_\eta>0,\qquad
                       W\log p=A-Dd .
\]
The ends occur in infinite time of $W$ since $b$
is bounded. The scalar $d$ is bounded by the
quadratic equation in \eqref{e:vertical-ode} and
has limits which are roots of the respective
limiting quadratics.

Neither end can be a periodic limit orbit.
Otherwise $A,d\to0$ at this end by the preceding
calculation of $A$ on that orbit and the limiting
equation for $d$. Hence $W\log p\to0$. But the
difference between $a$ and its limiting value
decays exponentially in absolute flow time, at
least on the successive returns. Indeed
\eqref{e:ray-end-plus} gives
$|\eta-\eta_e|\asymp\rho^\delta$ there in a
regular transverse coordinate $\rho$, while
$W\log|\eta-\eta_e|\to b_e\ne0$. The difference
is $O(\rho)$ since $a$ is constant on the limit
orbit. This contradicts the integral of $p$ over
the tail, already by integrating over a single
unit of time after each return towards the end.

Thus the initial end is a stationary point in the
interior since $b_->0$. There $a_-<-L/k$ and
$c_0=a_\eta$ stays bounded. By
\eqref{e:vertical-ode}, $d_-<0$, since otherwise
$W\log|c_0|$ has strictly negative limit in
backward time. Hence $d<0$ throughout and
\[
           W(p/d)=-p,\qquad p=d(a_--a)
\]
using $p\to0$ at the initial end. At the final end
$p$ has limit zero by this formula and integrability,
so $d_+=0$. We have $a_+\le1$. At a stationary point
this follows again by boundedness of $c_0$, and at
an area boundary the limit of $a$ is nonpositive
by the circle formulas.

Put $D_0'=2(u+1)/(u(u+2))$. We claim
$d-D_0'(a-1)>0$ in the interior. Indeed as a
function of $z=a-a_-$ this difference is a constant
plus a constant times $z^C$, by
\[
      z\frac{\dd d}{\dd z}=Cd-A,\qquad
                (C-1)D_0'=1-k/h .
\]
Its initial value is
$(b_-+(1-a_-)/(u(u+2)))/C>0$ and its final value
is nonnegative. This proves the claim, equivalent
to \eqref{e:vertical-nonzero} by \eqref{e:vertical-ode}.

Finally suppose the arc crosses an area boundary.
At the crossing $\bar P=0$ and $m=1$ by the
interior result. The quotient $\bar Y/c_*$ is
regular by \eqref{e:eight-zero}, since $\bar P$
and $\bar Z$ are tangent along the arc. To evaluate
it let $v_P$ be the coefficient of $T$ in $P$,
$\gamma$ the tangential eigenvalue of $\bar P$
along the boundary and $-\kappa v_P$ its normal
eigenvalue. Here $v_P\ne0$ and
\[
          \gamma/v_P\ge0,\qquad
          h(\gamma-\kappa v_P)=k\gamma-(L+h)v_P
\]
by \eqref{e:surface-zeros-circle}. In the rescaled
reflection at $A$ the coefficient of $\bar Z$ in
$\bar Y/c_*$ at this point is a nonzero multiple of
\[
 -\tfrac12(\gamma-7v_P)
       +\frac{11v_P/u+h(\gamma-\kappa v_P+7v_P)}k
                      =\tfrac12(\gamma+v_P) .
\]
Indeed the determinant ratio has power $-7$ with
surface factor a unit times $c_*$. Its logarithmic
derivative in $P$ gives the first term, since
the simple zero arc crosses the boundary transversally.
The other term comes from the curl in
\eqref{e:row-reflection}, using
$kD_A\,\dd\theta_2(e_3,e_2)=u^{-1}X_{E_2}\log|D_A|
                          +h\Div X_{E_2}$
for the constant speeds and the row order
$B,E_1,E_2$. This is the same momentum calculation
as in Section~\ref{s:division}. The coefficient is
nonzero, as required.
\end{proof}
\section{The total index at order eleven}
\label{s:eleven}

We now determine the sign of every contribution to
the index of the projected field of weight zero.
Away from stationary points of the expanding direction,
Proposition~\ref{p:vertical-arcs} gives a continuous
line even on a curve of zeros. At a stationary point
there can be two curves through the same point.
Removing both orders leaves a line of positive index.

\begin{theorem}\label{t:exclude-eleven}
Under the hypotheses of Theorem~\ref{t:surface-energy}
at sufficiently high finite regularity, $j\ge12$.
At equality the only possibility is
\[
         (\min(b,c),\max(b,c),z)=(7,15,1),\qquad
                                \mathfrak d=21 .
\]
\end{theorem}

The last assertion follows by the integer test in
Section~\ref{s:eight}. Suppose $j=11$ and use
Theorem~\ref{t:double-order}. By Theorem~\ref{t:null-component}
and Proposition~\ref{p:vertical-arcs}, it remains
to study points where $c_*=0$ and $\bar Z=0$.
These are interior points of the affine charts.
At such a point take the origin of the chart and put
\[
   A=l_\xi(0),\qquad B=r_\eta(0),\qquad
   C=\frac{u+1}2,\qquad D=\frac{u+3}2,\qquad
                       \tau=\frac{2(u+1)}{2u+3}.
\]
Since $q=l_\eta=0$ there, the eigenvalues of $W$
are $A,B$, with vertical eigenvector for $B$.
We have $k A+h B=-L$ and $L>4(h+k)$.

\subsection{Two possible rates}

The rates for a nonzero leading coefficient of $q$
are
\begin{equation}\label{e:eleven-rates}
   \lambda_0=2A-1,\qquad
   \lambda_1=2A-1-\frac DC(A+B-1)
             =\frac{(u-1)A+2-(u+3)B}{u+1}.
\end{equation}
We use two versions of this observation.

First, take any positive coordinate weights in which
the leading vector field is linear of order zero,
say $W_0$. The first polynomial $Q$ of $q$ is an
eigenvector of $W_0$ with one of the two eigenvalues
in \eqref{e:eleven-rates}. Indeed in
\eqref{e:leading-riccati} the terms of weight zero
give
\[
     d_0=-D^{-1}(1-2A+W_0 Q/Q),\qquad
     W_0 d_0=(A+B-1)d_0-Cd_0^2 .
\]
If a prime factor $f$ of $Q$ of multiplicity $n$
does not divide $W_0 f$, the coefficients of
$(W_0 f/f)^2$ at this pole would give
$n/D=-Cn^2/D^2$. Thus $Q$ divides $W_0 Q$ and
the quotient is constant by linearity.

Second, take a regular invariant axis of $W$
through the point with nonzero axial eigenvalue
$P$ and transverse eigenvalue $S$. Suppose all
transverse coefficients of $q$ below order $m$
vanish along the axis. On either half the coefficient
$Q_m$ of order $m$ is identically zero or nowhere
zero by \eqref{e:eight-ode}. In the latter case
for an axial coordinate $z$,
\begin{equation}\label{e:eleven-axis}
         \lim_{z\to0}\frac{\log|Q_m|}{\log|z|}
               =\frac{\lambda_i-m S}{P}\qquad(i=0\text{ or }1).
\end{equation}
Indeed in a transverse coordinate $x$ write
$W x=x S_1$, with $S_1(0)=S$. Take limits onto
the axis in \eqref{e:leading-riccati}, replacing
$W\log|q|$ by $m S_1+W\log|Q_m|$. The scalar $d$
stays bounded on a tail in the direction of the
point, since a quadratic of fixed strict sign for
large absolute values would otherwise give a pole
in finite time. Its limit is a root of the limiting
quadratic as in Section~\ref{s:leading-twist}.
Integration gives \eqref{e:eleven-axis}. In
particular the quotient must be at least $n$ if
$Q_m=O(z^n)$.

By Theorem~\ref{t:leading-twist} the ordinary order
of $q$ is bounded by a fixed $J$. The ordinary
leading polynomial already excludes $A=0$, since
$B<-4$ and neither $-1$ nor $\lambda_1>0$ is
a nonnegative integer multiple of $B$. It also
excludes $A=B$, since then $A<-4$,
$2<\lambda_0/A<3$ and $\lambda_1>0$.
After a shear $x=\xi$, $y=\eta-\gamma\xi$ the
linear field is therefore diagonal. The first
ordinary term is a single monomial.

\subsection{A saddle}

Suppose $A B<0$. On the invariant axis tangent
to the vertical, if $q$ vanishes along a half axis
then this half is vertical. Indeed $W l=l_\xi l$
there, and a nonzero solution would grow without
bound towards the point since $A,B$ have opposite
signs. By Proposition~\ref{p:vertical-arcs} the
transverse order on such a half is one.

If $A>0>B$ then $\lambda_0-A=A-1>B$ and
$\lambda_1>A$, using $(u+3)k/h>2$ in
\eqref{e:eleven-rates}. By \eqref{e:eleven-axis}
with $m=0$, $q$ must vanish along both halves of
the vertical axis. For $m=1$ the same inequalities
show that the first transverse coefficient cannot
vanish at the point. But $W l_\xi=r q_\xi>0$ on
both halves by Proposition~\ref{p:vertical-arcs},
while $r$ changes sign. This is impossible.

Now let $A<0<B$. We have $\lambda_1\ge A$. In
fact on a half of the axis tangent to the vertical
use \eqref{e:eleven-axis} with $m=0$ or $1$ and
the boundedness of the coefficient, recalling
$\lambda_0<A$. Hence
\begin{equation}\label{e:eleven-ratio}
                  B\le\frac{2(1-A)}{u+3}<|A| .
\end{equation}
Straighten the stable and unstable axes in coordinates
$x,y$, with the former $y=0$. In these coordinates
$W$ preserves both coordinate ideals.
Write $x^i y^j$ for the first monomial up to a
constant. Every Taylor term through any prescribed
finite order is divisible by this monomial, given
sufficient regularity. Indeed if the first monomial
changed as the ratio of two positive weights varied,
at a tie two distinct monomials would have equal
rate for $A x\partial_x+B y\partial_y$ by the first
test. This is impossible since the two exponents
change in opposite directions.

For precision, here and in the contracting case
below, the assertion about a prescribed Taylor
order follows by the sequence field argument of
Theorem~\ref{t:order-eight}. If it failed, fix
the first and the offending monomials on a sequence
with increasing regularity. In the resulting formal
series a tie occurs at positive rational weights,
since on any compact interval of ratios only
finitely many monomials can be first. All comparisons
used in the two rate tests for polynomials are
algebraic. Inequalities of the real coefficients
pass to the ordered sequence field, ordering a
nonzero class by the sign on the member of the
associated ultrafilter. In particular the two
nonzero eigenvalues here still have opposite signs.

We pass from Taylor coefficients to actual factors.
Use the divisibility just proved through some order
\[
                         N>10(J+1)(1+L/k).
\]
Along $y=0$ use \eqref{e:eleven-axis} successively
for transverse orders $m<j$. The quotient on the
right is at most $3+J$ by \eqref{e:eleven-ratio},
whereas the coefficients vanish through order
$N-m$. Thus $y^j$ divides $q$. If $i\ge2$, the
relation $iA+jB=\lambda_0$ or $\lambda_1\ge A$
gives $jB\ge |A|-1$. Hence on $x=0$ the quotients
for $m=0,1$ are at most $4J$, using
\eqref{e:eleven-rates}. This forces a vertical
zero arc of multiplicity at least two, impossible.
If $i=1$ then $A+jB=\lambda_1$, so the quotient
for $m=0$ on $x=0$ is at most $j$. This gives the
factor $x$. We have proved
\begin{equation}\label{e:eleven-factors}
             q=x^i y^j c,\qquad i\in\{0,1\},\quad
                   j\ge0,\quad i+j\ge1,\quad c(0)\ne0 .
\end{equation}
Whenever $i=1$ the vertical axis is straight in
the original chart. Thus in all cases we may take
$x=\xi$, $y=\eta-g(\xi)$, using the stable axis
for the graph.

\subsection{Two contracting axes}

Let $A=-a$, $B=-b$ with $a,b>0$. Then
$\lambda_1>A$. First take $a>b$, so $a>4$.
Straighten the strong stable axis by
$x=\xi$, $y=\eta-g(\xi)$. The second component
of $W$ is divisible by $y$, and $\partial_y l=q$.
As before we claim every Taylor term through the
prescribed order is divisible by the first monomial
$x^i y^j$.

Indeed, at a tie of first monomials at positive
weights the leading field is still
$-a x\partial_x-b y\partial_y$. To check the
first component, if $q(0,y)$ has order $m$ then
the weight of $x$ is at most $m$ times that of
$y$, since some tied monomial involves $x$.
But $l(0,y)$ has order $m+1$. If $q(0,y)$ is zero
as a series then so is $l(0,y)$.
The common eigenvalue must be $\lambda_0$ since
$\lambda_1>A$. Thus the two distinct exponent
pairs lie on
\[
                  i'a+j'b=2a+1 .
\]
They have $i'\le2$ and $j'\ge1$. This gives
rational $a,b$ with $1/b$ a positive integer.
Indeed either an exponent $i'$ is two or the two
are zero and one. The tie is at weights $a,b$
and contradicts Proposition~\ref{p:radial-orders}.
The shear used here does not change the leading
terms since $a>b$. In the sequence field argument
the two exponent pairs fix the same rational
weights, so the formal proof of that proposition
applies directly.

On $y=0$ the quotient in \eqref{e:eleven-axis}
is at most $2+1/a$ for all transverse orders.
This gives the factor $y^j$ as above. If $i>0$,
the first rate must be $\lambda_0$, giving
$jb=(2-i)a+1\ge1$. In particular $b\ge1/J$.
The axis $x=0$ is invariant to order $N$, since
$q(0,y)$ vanishes through that order. On either
side of the point there is a trajectory
$x=O(|y|^N)$ tending to it. To see this write, for
$y>0$,
\[
      y\frac{\dd x}{\dd y}=\frac ab x+F(x,y),\qquad
         F(0,y)=O(y^{N+1}),\qquad F_x=O(|x|+|y|).
\]
Integrating $s^{-1-a/b}F(x(s),s)$ from zero to
$y$ and multiplying by $y^{a/b}$ gives a contraction
on a small interval in the unit ball for the norm
$\sup |x|/y^N$, since $N>a/b$. The other side
is identical.

On this trajectory $q=O(|y|^N)$. A nonzero $q$
would have logarithmic exponent at most $(2a+1)/b$
by the same limiting equation as in
\eqref{e:eleven-axis} with $m=0$. Thus $q=0$.
It follows that $W l=l_\xi l$ along the trajectory,
so $l=0$ by the same order bound since otherwise
its exponent would be $a/b$. The trajectory is
vertical. The first transverse coefficient cannot
vanish through order $N-1$ by
\eqref{e:eleven-axis} and Proposition~\ref{p:vertical-arcs}.
This forces $i=1$ and gives \eqref{e:eleven-factors}.

Now take $a<b$, so $b>4$. Only rate $\lambda_0$
is possible. If $j=0$ then $a\le1$ and
$(2a+1)/b<1$. Hence $q$ vanishes along the strong
stable axis by \eqref{e:eleven-axis}. This axis
is vertical by $W l=l_\xi l$, since $a/b<1$.
Its first transverse coefficient would have to
vanish too, by $i\ge3$ and \eqref{e:eleven-axis},
which is impossible.

For $j\ge1$ the only possibilities are
\[
            (i,j)=(0,1),\quad(0,2),\quad(1,1).
\]
In the first case use the graph $q=0$ directly.
In the other two $b=a+1/2$ or $a+1$, so $b<2a$.
There are regular invariant axes tangent to both
eigenvectors. For example, in linear eigen-coordinates
with time $t'$ for $W$, multiply the two components
of its flow by $e^{a t'}$, $e^{b t'}$ respectively
and take the forward limits. These are regular
coordinates since the nonlinear terms in the flow
equations are quadratic. Indeed the flow and its
derivatives of each fixed positive order are
$O(e^{-a't'})$ for $b/2<a'<a$ in a small
neighbourhood, by successive differentiation and
variation of constants. The integrated remainders
thus converge with these derivatives and the
limiting differential at the origin is the identity.

On the horizontal axis the restriction of $q$
vanishes to at least third order and
$(2a+1)/a<3$, so it is identically zero by
\eqref{e:eleven-axis}. For $(0,2)$ the first
transverse coefficient there also vanishes since
$(2a+1-b)/a<2$. For $(1,1)$ use the vertical
axis as well, where $(2a+1)/b<3$. It is again
vertical in the original chart by $a/b<1$.
This proves \eqref{e:eleven-factors}.

Finally, if $B=0$ then $A<-4$ and
$2<\lambda_0/A<3$ whereas $\lambda_1>A$.
The only possible ordinary leading term is a pure
$y$ power of rate $\lambda_1=0$.
Along the strong stable axis every lower transverse
coefficient must vanish since the quotients in
\eqref{e:eleven-axis} are zero or strictly between
two and three. A coefficient vanishing at the
origin cannot have either exponent, by Taylor's
formula through order three. This completes the
factorization in all cases.

\subsection{The extended line}

In \eqref{e:eleven-factors} we use $x=\xi$ and
$y=\eta-g(\xi)$, choosing the shear tangent to the
first eigenvector even when $j=0$. The scalar
$d$ is regular by \eqref{e:leading-riccati} since
each factor present is invariant. Its value $d_0$
is zero or $(A+B-1)/C$. If $j=0$, then $i=1$
and $d_0=(A-1)/D\ne0$. Hence $\bar Y/x$ is
nonzero at the origin by \eqref{e:radial-fields}.

For $j\ge1$, divide $\bar Y$ by $x^i y^{j-1}$.
By \eqref{e:radial-fields} the differential of
the result at zero is a nonzero scalar times
\[
                 \begin{pmatrix}
                     \tau j A&0\\
                     0&\tau j B+d_0
                 \end{pmatrix}.
\]
Both entries are negative for $B\le0$, including
$B=0$ since then $d_0\ne0$. For $B>0$ the rate
$iA+jB$ is $\lambda_1$ and
$jB\le\lambda_1-A<2(1-A)/(u+1)$.
Since $2(\tau D-1)<u+1$,
\[
           D(\tau jB+d_0)=(\tau D-1)jB-1+(2-i)A<0 .
\]
Thus the result has an isolated zero of index one.

Together with Proposition~\ref{p:vertical-arcs}
this extends the line of $\bar Y$ over $\Sigma$
except at finitely many isolated points of index
one. The local extensions agree by density of
$c_*\ne0$. Take the orientation double cover of
the line on the punctured surface. It extends over
each puncture since the local field after division
orients the line there on a punctured disk.
The lifted field, using these local representatives
near the punctures, gives $2\chi(\Sigma)\ge0$ by
the index theorem. This contradicts
Theorem~\ref{t:surface-zeros} and proves
Theorem~\ref{t:exclude-eleven}.
\qed
\section{A change of the regular state along a curve}
\label{s:degree-zero}

The next two discriminants give positive weight to the
field $X_V$ used in the index calculation. Its first
coefficient still gives a direction on the surface.
A new difficulty is that the closed form of
Section~\ref{s:null-component} now has degree zero.
Its contraction with the product direction can vanish
on a whole region. We determine the limiting line at
the boundary of such a region from the orbit of a
third field.

\begin{theorem}\label{t:exclude-thirteen}
Under the hypotheses of Theorem~\ref{t:surface-energy},
at sufficiently high finite regularity, $j\ge14$.
\end{theorem}

\subsection{Normal orders and the two possible starts}

After Theorem~\ref{t:exclude-eleven}, the integer test
of Section~\ref{s:eight} and $\mathcal Q(1,2)\ge0$
leave
\[
  (j,b,c,z,\mathfrak d)=(12,7,15,1,21)
                 \quad\text{or}\quad (13,8,16,1,17)
\]
with $c\ge b$. Use the notation of
Theorem~\ref{t:leading-twist}, including the triples
\[
 \begin{gathered}
 B=E_1+E_2,\quad V=B+E_2,\quad H=V+B,\quad M=H+B,
                    \quad N=M+H,\\
 G_{-1}=(B,E_2,V),\quad G_0=(V,B,H),\quad C=(H,B,M),\\
             \quad U=(M,H,N),\quad R=(N,H,N+H).
 \end{gathered}
\]
The entries $E_1,E_2$ have weights $c,b$ in this order.
We have $\mathcal Q(V)=v=1,2$ respectively, and
$\mathcal Q(H)=v-4$. The negative cone lies strictly
between $B,V$, so both paths from $A$ to the original
and to the last regular vertex pass through
$G_{-1},G_0$.

In the calculation of \eqref{e:discriminant-sum} put
$r=\chi(X_V)\ge v$, $s=\chi(X_H)$, writing $M_0$ for
the integer denoted there by $M$. With $l$ the last
step, the two final changes give
\[
        g_l=r-v,\qquad s=2r+2-b+g_{l-1}.
\]
We work on patches of constant orders, and also in
formal series at a surface point over the fraction
field in the two surface variables, as in
Section~\ref{s:leading-twist}.

If $\beta=1$, the only possible first order and
integer part are $m=3$, $a=1$, and
$M_0^2-8(M_0-3)\le21$ gives $M_0=7$.
Here $y_0=y_1=-1$, $y_2\ge2$ and all later $y_i$
are nonnegative. Both contracting orders at $G_0$
are positive, so $l-1\ge3$. At least one of the
last two $g_i$ is positive since $s\ge-1$.
Hence $\sum_i g_i\sum_{k<i}y_k\ge-6$ by
$\sum_{i>0}g_i\le M_0-m=4$. This is impossible.

Thus $\beta=0$, $M_0=3$ and $\sum_{i>0}g_i\le2$.
Now $l-1\ge2$ and $s=x_{l-2}\ge0$.
At order twelve take a patch where the first twist
in the leading coframe is nonzero, available by
Theorem~\ref{t:surface-rays}. Then $r=v=1$ by
the inverse reflection, giving $g_{l-1}\ge3$.

At order thirteen let $S=\sum_{i<l-1}y_i\ge1$
since the preceding step retains one of the two
contracting fields at $G_0$. The weighted sum in
\eqref{e:discriminant-sum} is now two. If $r=2$
then $g_{l-1}=2$, $s=0$, $S=1$. If $r>2$ then
$g_l=1$, $S=1$ and $g_{l-1}=s=0$.
In both cases we come from $C$, retaining $B$,
and the order of $X_M$ is $2-r+g_{l-2}$. The step
before this retains $H$, of order zero. A negative
order for $X_M$ would give a start at $U$ with
$\alpha=m=1$, impossible by the fast test since
$M/H<2$. Thus $\chi(X_M)=0$ and $g_{l-2}=r-2$.

We now have $U$ with orders $(0,0,-1)$. Indeed
if $U$ is regular the third field is transverse,
and otherwise $g_{l-3}=0$ gives this order. Thus
either $F=U$ or there is just one earlier step
with $\alpha=m=1$, necessarily from $R$ by the
fast test since $N/M<2$. At $U$ a regular start
has $m=1$ since $\sum_{i>0}g_i=2$. Write
\[
 X_B=tZ_t,\qquad X_V=t^2 Y_t,\qquad X_{E_2}=t^8 P_t,
       \qquad X_{E_1}=t^{16}Q_t,\qquad D_{-1}=t^6 c .
\]
Use the log basis and the same convention for
limits as before. In particular $c_*=c|_\Sigma$,
and \eqref{e:eight-zero} holds. The full list of
normal determinant orders is
\[
\begin{array}{cc|rrrr}
 F&r& U&C&G_0&G_{-1}\\ \hline
 U&2&0&1&2&6\\
 R&2&1&2&3&6\\
 U&3&0&1&3&7\\
 R&3&1&2&3&7
\end{array}
\]
Here $r=2$ precisely when $c_*$ is nonzero in
the calculation. In particular $K=X_H$ and
$I=X_M$ are tangent on the entire surface.

\subsection{A moment of the first normal derivative}

We show that $c_*$ has bounded surface order everywhere.
As before $K_J=\{j^J c_*=0\}$ is invariant under
$\bar Z$ by \eqref{e:eight-ode}, since the limiting
determinant at $G_0$ is zero. Indeed $\mathcal Q(H)=-2$.
We use $u=E_1/E_2$ for the ratio of speeds, and
\[
 k=2+1/u,\qquad h=2+u,\qquad L=8h+16k-26 .
\]
The affine formulas \eqref{e:leading-riccati},
\eqref{e:radial-fields} hold with this $L$ since the
change of the row directions is independent of
their lengths.

There is a constraint on the next normal coefficient
\[
         c_1=\partial_t c|_\Sigma
\]
along any orbit in $K_J$, for $J$ sufficiently large.
On the product use the rescaled rows at $A$ with
parameter $\epsilon$ as in \eqref{e:two-regular},
the product coordinate again denoted by $t$. Take
the three successive steps retaining $B$, through
$G_{-1},G_0,C$. In \eqref{e:hankel} the parameters are
$\alpha=-E_2$, $\beta=B$, so that
\[
       \rho=1-2E_2/B,\qquad \delta_0=2-\rho
                          =\frac{u+3}{u+1} .
\]
Along the lifted orbit of $Z$ continue the flow
coordinate of that formula, here denoted by $\tau$.
Take the first transverse vector by flow
transport modulo $Z$ so that the component $A_0$
of the active row on it is nonzero. This is possible
since the plane spanned by $Z,P$ is invariant along
the orbit by \eqref{e:bracket-depth}.

The moments $f_i$, $i\ge1$, vanish there at
$\epsilon=0$ with their first spatial derivatives
through the required list. The first variations
$F_i$ therefore satisfy
\begin{equation}\label{e:degree-zero-moments}
   F=F_1=\frac{\mathrm{const}\ t^{-6}c_1}
                         {d A_0^2},\qquad
            (\rho-i) F_i=\partial_\tau F_{i-1}\quad(i\ge2),
      \qquad \det(F_{i+j+2})_{0\le i,j<3}=0 ,
\end{equation}
where $d=(t^{-13}D_A)|_\Sigma$ in the original
coordinates and the constant is nonzero. Indeed the
first formula is the variation of the first determinant
ratio divided by $A_0^2$. Variations of the flow
coordinates contribute zero. For the last formula
use \eqref{e:orbit-shift}. The row there is, up to
sign, the cross product of the exterior fields of
$B,M$ at $C$. Their weights are $1,-4$, whereas
the original orders are at least $1,0$. Thus this
row in the rescaled geometry vanishes to order at
least four in $\epsilon$. Its cubic coefficient gives
the stated determinant. We will also use
\begin{equation}\label{e:degree-zero-second}
 F_1F_3-F_2^2=0\quad\Longrightarrow\quad
                       [t^3]D_0=0
\end{equation}
on the orbit by \eqref{e:hankel}, since $j_{G_0}=1$.
The coefficient $[t^2]D_0$ already vanishes with its
first derivatives there for large $J$ by the same formula.
Here $[t^i]$ refers to the original normal coordinate.

We record the implication of \eqref{e:degree-zero-moments}
under an affine return. Suppose the return is
$\tau\mapsto D\tau+\tau_0$ with $D>0$ and $F$ is multiplied
by a positive constant. For a nontrivial translation
$F$ must be constant. For $D\ne1$, centre $\tau$ at the
fixed point. Either $F=0$ or it is a multiple of
$|\tau|^\gamma$, with
\begin{equation}\label{e:degree-zero-powers}
          \gamma\in\{0,1,2,-\delta_0,-\delta_0-1\}.
\end{equation}
In fact the shifted moments starting at $F_2$ have
the recursion of Theorem~\ref{t:orbit-rank} with
parameter $\rho-1$ and $\kappa=0$. If $F_2$ is
nonzero somewhere, the finite assertion gives constant
last rank $m=1$ or $2$. The denominator $T$ in
\eqref{e:orbit-transport} satisfies
$(\partial_\tau+\partial_w)T=0$, so it is a polynomial
in $w-\tau$. Uniqueness gives the same polynomial up
to constant scale after the return with $w\mapsto Dw$.
Hence it is constant for a translation, and for a
dilation it is proportional to $(w-\tau)^l$, $0\le l\le m$.
The coefficient of $w^m$ in \eqref{e:rank-orbit-pade}
then gives
\[
             \sum_{i=0}^l(-1)^i\binom li \tau^i
                                   F_{m-l+i+2}=0 .
\]
For $l=0$ this makes $F$ a polynomial of degree at
most $m$. Otherwise the Euler equation has distinct
powers $0,\ldots,m-l$ and
$-\delta_0,\ldots,-\delta_0-l+1$ by substitution.
The return allows just one power for a dilation and
only a constant for a translation.

\subsection{Excluding a periodic orbit}

Suppose an orbit of $\bar Z$ in $K_J$ is periodic.
Write $\lambda$ for the increment of $\log t$ on
the lift and $\delta$ for the logarithm of the
transverse return derivative. The multiplier of
$\dd\tau$ is $e^{\lambda+\delta}$. Indeed its density
in flow time of $Z$ is a fixed multiple of the volume
on $Z$ and the two transported transverse vectors by
the definition of $\partial_r$ in \eqref{e:hankel}.
After undoing the translation in $\log t$, the map
on the quotient by $Z$ preserves the $T$ direction
with multiplier one and has determinant $e^\delta$.
Here $T=t\partial_t$. Thus the multiplier of $A_0$
is $e^{-3\lambda+\delta_1}$, where $\delta_1=0$
if $\bar P$ is transverse to the orbit, and
$\delta_1=\delta$ otherwise. Indeed the row has
power $13-16=-3$, and kills the invariant direction
of $P$ in the quotient. By
\eqref{e:degree-zero-moments} the multiplier of
$F$ is $e^{-2\delta_1}$.

In the transverse case $F$ is therefore constant.
In the tangent case the orbit is contained in a
single affine component. Otherwise on an arc between
crossings of the area boundary we would have
$l=q=0$ and $l_\xi$ constant since $q_\xi=0$.
Thus $r_\eta$ in the affine coordinates is constant,
yet the affine component $r$ of $W$ tends to zero
at both ends by the endpoint calculation of
Proposition~\ref{p:vertical-arcs}.

For the tangent orbit in the interior put
$a=l_\xi$, $b=r_\eta$, both constant, and use
time of $W$ for a turn of length $T_0$. Write
$p_0$ for the increment of $J$ in
\eqref{e:ray-coordinate} and $A_1,A_2$ for the
exponents there. The lift has
$\dd(\log t-J)/\dd t'=-1$ in this time $t'$.
Consequently
\[
      -A_2p_0=bT_0,\qquad \lambda=p_0-T_0,\qquad
      \delta=aT_0-A_1p_0=(L/k)\lambda
\]
using $ka+hb=-L$. Reversing the turn negates both
increments. Thus $F$ is constant or its power is
$-2L/(L+k)\in(-2,-1)$. The latter must be
$-\delta_0$ by \eqref{e:degree-zero-powers}.
In all cases $F_1F_3-F_2^2=0$.

Give $t$ and a transverse coordinate weight one
and the orbit coordinate weight zero, with orders
as in \eqref{e:eight-order}. Put $v'=r_V$, $h'=r_H$.
We have $r_B=1$, and
\[
 h'\ge2(v'+1)-r_{E_2},\qquad r_M\ge 2(h'+1)-v' .
\]
In the transverse case $r_{E_2}=7$ and $v'\ge3$.
Indeed the component of $Y_t$ across the arc has
no linear term in $t$ since $F$ is constant. To
check this use \eqref{e:orbit-shift} at step one.
Its first variation is a multiple of $F_2=0$ for
the row $X_B\times X_V$ in the rescaled geometry.
The other transverse component vanishes as well,
by choosing another first transverse vector, which
multiplies $F$ by a constant along the orbit.
Thus the variation of the field lies along $Z$.
All lower surface jets needed here vanish by
\eqref{e:eight-zero}.

In the tangent case $r_{E_2}=8$ and $v'\ge3$ by
\eqref{e:eight-zero}. If $F=0$ then $v'\ge4$ since
$c$ has order at least two and $P_t,Z_t$ preserve
order. If $F\ne0$, the determinants at $G_{-1},G_0$
have orders seven and at least four respectively
by \eqref{e:degree-zero-second}. Thus $h'\ge v'-2$
by the first inequality in \eqref{e:eight-order}.
In every case $h'\ge1$ and $r_M\ge\max(h',1)$.
The other replacement at $G_0$ has order at least
$2(v'+h')-1$. Neither branch can reach the regular
vertex $O$, as in Section~\ref{s:double-order}.

\subsection{Excluding a stationary point of high order}

At a stationary point in $K_J$ take the origin of
the affine coordinates and put
$A=l_\xi(0)$, $B'=r_\eta(0)$. Thus $kA+hB'=-L$.
Here $c_1\ne0$. Indeed otherwise taking all three
weights one gives $r_B=1$, $r_{E_2}=7$, $r_V\ge3$
by \eqref{e:eight-zero}, just excluded.
For a unit of time of $T-W$ the increments are
\[
          \lambda=1,\qquad \delta=-A-B',\qquad
                                 \delta_1=-A .
\]
The last equality follows since the linearized
flow preserves the vertical direction in the
affine chart, with transverse rate $-A$.
If $1-A-B'=0$, the return is a translation in
the moment coordinate so $A=0$, impossible. Otherwise
\begin{equation}\label{e:degree-zero-rate}
                  2A=\gamma(1-A-B')
\end{equation}
for one of the five powers in \eqref{e:degree-zero-powers}.
This gives a finite list of possible $B'$. Indeed
substitution for $B'$ makes the right hand side
$\gamma(1+L/h+(k/h-1)A)$.

If $B'\ne0$, choose a large integer $n$ with
$n>|A/B'|+2$. By the invariant curve construction
in Section~\ref{s:eleven}, for $J$ sufficiently large
there is an orbit $\xi=O(\eta^n)$ on the side
$\eta>0$ ending at this point. In fact after writing
$\eta\,\dd\xi/\dd\eta=(A/B')\xi+G(\xi,\eta)$ one
uses $G(0,\eta)=O(\eta^{J+1})$ from $q=l_\eta$.
On $|\xi|\le\eta^n$ we have $G_\xi=O(\eta)$ and
the integral from zero is contractive as there.
Increase $n$ beforehand so that all the quotients
in \eqref{e:eleven-axis}, for axial rate $B'$,
transverse rate $A$ and $m=0,1$, are less than $n-2$.
Thus $q$ vanishes along the orbit since it is
$O(\eta^n)$ there. The equation $Wl=l_\xi l$
gives $l=0$ by the same order comparison.
The orbit is vertical and the test with $m=1$
gives $q_\xi=0$ along it as well.

Both vanishings continue along the whole regular
arc by \eqref{e:eight-ode}. Hence $r$ is affine in
$\eta$ with nonzero slope and one end at zero.
The other end calculation of
Proposition~\ref{p:vertical-arcs} applies since
$l_\xi$ is constant. It gives a second zero at
finite $\eta$, impossible.

It remains to rule out $B'=0$ for arbitrarily high
orders. Use the formal series over the sequence
field as in Section~\ref{s:normal-energy}. Here
$q=0$ as a series, so $l$ depends only on $\xi$,
and $r$ is affine in $\eta$ by $k l_\xi+h r_\eta=-L$.
Thus the entire formal axis $\xi=0$
consists of stationary points with the same rates
$A=-L/k$, $B'=0$. The exponent in
\eqref{e:degree-zero-rate} is in $(-2,-1)$ and
therefore equals $-\delta_0$. Hence $[t^3]D_0$
vanishes on this axis by \eqref{e:degree-zero-second}.
This last computation is algebraic there. The
generator $T-W$ is vertical along the axis, and
in its time the logarithmic rates of $\dd r$ in
the moment coordinate and of $F$ are $1-A$ and
$2A$ respectively. Substitution in the recursion
gives $F_1F_3=F_2^2$.
Give $t,\xi$ weight one and $\eta$ weight zero.
As on a tangent periodic orbit with $F\ne0$,
$r_B=1$, $r_{E_2}=8$, $r_V\ge3$ and the determinant
orders are seven and at least four. This again
excludes $O$.

The compact set $K_J$ for a sufficiently large
fixed $J$ thus contains neither a stationary point
nor a periodic orbit. It is empty by the
Denjoy--Schwartz theorem \cite{Schwartz}.

\subsection{A line over the nonzero twist}

Hereafter work first on $c_*\ne0$. Write
\[
  b_*=[t^2]D_0,\qquad d_C=[t]D_C,\qquad
  d_U=D_U|_\Sigma,\qquad
  \omega=\iota_Z\iota_Y(\dd\log t\wedge\sigma),
          \qquad w=\sigma(\bar Y,\bar Z).
\]
Use $K,I$ also for the restrictions of $X_H,X_M$
in the log basis. The fields $Y,Z$ are independent.
The form $\omega$ is integrable as in
Section~\ref{s:null-component} and
$\omega(K)=\pm b_*^2$. The first two lines of the
table apply on a dense open set. On the second line
$w=0$, since the projections of the two retained
fields at $R$ are collinear and this persists up to
$G_0$ by $e'=0$ on these steps, as in the proof
of \eqref{e:leading-parallel}. On the first line
$e=e'=1$ on the edge from $G_0$ to $G_{-1}$.
The form $\omega/\sqrt{|b_*c_*|}$ is closed by the
calculation at the end of Theorem~\ref{t:order-eight}.
Indeed the two powers in this denominator before
restriction are two and six, and the numerator
has power four.

Consequently on each connected component of $w\ne0$
in the current open set one has
\begin{equation}\label{e:degree-zero-ratio}
                         w^2=\kappa b_* c_*
\end{equation}
for a nonzero constant $\kappa$. To see this first
differentiate $b_*c_*/w^2$, using closedness of the
contraction with $T$ on the dense open part.
We prove that $\bar Y\ne0$ at every boundary point
of the component in $c_*\ne0$.

Near such a point the boundary is locally an orbit
arc $\Gamma$ tangent to both projections. Indeed
$\omega$ is nonzero and integrable and its coefficients
are independent of $\log t$. Thus $w$ satisfies a
homogeneous linear equation along a nonzero projection,
as in Section~\ref{s:null-component}. We use the arc
through the point, approached from the given component.
On it $b_*=0$, $\dd b_*=0$ by \eqref{e:degree-zero-ratio},
and $\bar K$ is tangent to it by the determinant.

Give $t$ and a defining coordinate of the arc weight
one as above. Then $r_B=1$, $r_V=2$ and $r_H\ge0$.
On a dense open part of the arc we must have
\begin{equation}\label{e:degree-zero-arc}
     r_H=r_M=0,\qquad r_N=-1,\qquad
        \op{ord} D_0=3,\quad\op{ord} D_C=2,\quad
                                      \op{ord} D_U=1 .
\end{equation}
In fact $r_M\ge2r_H$. A positive order for either
would leave only nonnegative orders on both branches
from $G_0$. At $C$ the other branch replaces $H$
and also has this property. Thus $r_N<0$.
The increment inequalities \eqref{e:eight-order}
between $U,C,G_0,G_{-1}$ now give the determinant
orders, using $\op{ord} D_{-1}=6$ and
$\op{ord}D_0\ge3$. In particular $\bar I$ is tangent
along the arc by continuity. The vanishing of
$d_C,d_U$ on it is at least quadratic. Indeed give
the defining coordinate weight $1/3$ instead of one.
The orders of $K,I$ stay nonnegative, the orders of
$X_B,X_V$ are unchanged, and $\op{ord}D_0\ge2+2/3$.
The two increments towards $G_0$ are each at most
one. These order comparisons use the finite
interpretation of Section~\ref{s:eight}, on every
subarc.

We claim that $R$ is regular on a dense open part of
$\Gamma$. By \eqref{e:degree-zero-arc},
$\partial_tD_U\ne0$ on a dense open part. Thus some
neighbour of $U$ is regular by
Proposition~\ref{p:nullity}. The remaining choice is
$(N,M,N+M)$. If $X_Nt\ne0$ there, the two steps through
$U$ retaining $N$ give regularity of $R$ by
\eqref{e:hankel-step}. If $X_Nt=0$ throughout a
subarc, the reflection there gives $K=0$ on this
subarc in the log basis. Indeed in the notation of
\eqref{e:row-reflection}, with $f$ the determinant
ratio, $X_H$ is a sum of a multiple of $f^2 X_{N+M}$
and multiples of $X_N,X_M$ with coefficients vanishing
there since $X_N f=X_M f=0$. Its normal component
divided by $t$ also vanishes since $X_Mt=0$ throughout
the surface.

This is impossible. In fact $K,Z$ must be independent
on a dense open part of the arc. Use the bracket
formula on the outgoing side at $G_0$ to recover
the term of order two of $X_V$ from $X_H,X_B$ and
the ratio $D_0/D_C$ in \eqref{e:degree-zero-arc}.
After projection forgetting the defining coordinate
of the arc, the leading fields of $X_H,X_B,X_V$
are $K,tZ,t^2 Y$ in the log basis. Their orbit and
log components are independent of the omitted coordinate
since the three normal components are divisible by
$t,t^2,t^3$ respectively. If $K$ is proportional to
$Z$ on a subarc, the projected bracket and both
terms along the retained fields stay in that common
line, contradicting independence of $Y,Z$. This
proves the claim.

\subsection{Approach along the third field}

On the arc we next prove
\begin{equation}\label{e:degree-zero-limit}
                       \dd w=0,\qquad K\in\RR Y .
\end{equation}
It suffices to do so where $R$ is regular and $K,Z$
are independent. Here $\bar K$ is nonzero. Take a
small flow box for $\bar K$, with $\Gamma$ at
transverse coordinate $x=0$. The path $R,U,C,G_0$
retains $H$. From \eqref{e:eight-ode} at $R$,
$d_U$ satisfies that equation with second determinant
zero on the surface. On the chosen component close
to the arc it cannot vanish. Indeed a zero would
give vanishing along the $\bar K$ orbit, and then
all the positive moments $f_i$ in \eqref{e:hankel}
would vanish on the surface along that orbit.
This gives $b_*=0$ since the determinant at $G_0$
is of size three. Thus the nearby parallel flow
segments through points of the component stay in
it on the box, since $d_U=0$ on its boundary.

Take a sequence of such segments tending to the arc
and put $\epsilon=|d_U|$ at the middle of each.
On shorter fixed segments
\[
  |d_U|\asymp\epsilon,\qquad
                   d_C,b_*=O(\epsilon)
\]
with bounds of order $\epsilon$ also for the required
flow derivatives. Indeed $|d_U|^{1/(\rho-2)}$ up
to a regular factor solves a regular second order
linear equation and has constant sign. Its logarithmic
derivative is bounded on the shorter segments,
since otherwise normalization of the two initial
values would give a limit solution with a simple
interior zero. This gives the derivative bounds
for $d_U$ and hence for all positive moments at
$t=0$ by the recursion. In the determinants of
sizes two and three, taking respectively one and
two normal derivatives leaves at least one such
factor in every term.

For clarity, the outgoing bracket formula on the
steps $U,C,G_0$ gives, modulo $K$,
\begin{equation}\label{e:degree-zero-projection}
     d_{\rm in} L_2
       =a_0 d_{\rm out}[K,L_1]+
             (a_1 d_{\rm out}+a_2\bar K d_{\rm out})L_1 .
\end{equation}
Use $(L_1,L_2)=(I,Z),(Z,Y)$ respectively, and
$(d_{\rm in},d_{\rm out})=(d_U,d_C),(d_C,b_*)$.
The coefficients are regular. This is
\eqref{e:bracket-depth} after clearing the outgoing
determinant and removing the indicated powers of
$t$, with the derivatives of the powers absorbed
in $a_1$. Likewise on the step from $R$ the
ordinary projection of $I$ modulo $\bar K$ is
$O(\epsilon)$, since its coefficients involve
$d_U,\bar K d_U$ and the starting fields are regular.
This bound holds also for the flow derivatives.
Consequently the first step of
\eqref{e:degree-zero-projection} gives
$\bar Z=O(\epsilon)$ modulo $\bar K$, with its
flow derivatives.

Pass to a subsequence with $d_C/\epsilon,b_*/\epsilon$
converging in $C^1$ along the segments. The first
limit cannot vanish on a subinterval by
\eqref{e:degree-zero-projection} in the log basis
and independence of $K,Z$. Wherever it is nonzero
we obtain $\bar Y=O(\epsilon)$ modulo $\bar K$
from the second step. Thus $w=O(\epsilon)$.
This gives $\dd w=0$ in the limit since
$\epsilon=O(x^2)$. Also $b_*/\epsilon\to0$ by
\eqref{e:degree-zero-ratio}, so its flow derivative
tends to zero on this same open set. Now the log
version of the second step gives $Y$ proportional
to $K$. Density and continuity give
\eqref{e:degree-zero-limit} on the arc.

\subsection{The two speeds of a possible zero}

Suppose $\bar Y=0$ at a point of the arc. Then
$Y=vT$ with $v\ne0$ there and $\bar Z$ is nonzero
and tangent. The image of the differential of
$\bar Y$ is tangent by \eqref{e:degree-zero-limit}.
Write $\gamma$ for its tangential eigenvalue, thus
also for its trace.

Apply \eqref{e:bracket-depth} to $[X_V,X_B]$ at
$G_{-1}$ and take the leading projection along
$\bar Z$. With $s=B/E_2=u+1$ this gives
\[
       (v-\gamma)(1/s-s)
              =(2+s)(\gamma+3v)-12(1+s)v ,
           \qquad \gamma=(4u+5)v .
\]
Indeed the velocities in order $V,B,E_2$ are
proportional to $1,-1-1/s,-1-s$. The divergence
of $t^2Y$ has coefficient $\gamma+3v$, the
logarithmic derivative of $D_{-1}$ gives $6v$,
and the term along $X_{E_2}$ is of higher order.

At $G_0$ put $z'=V/B=(u+2)/(u+1)$,
$h'=2+z'$, $k'=2+1/z'$ and $b_3=[t^3]D_0$.
The same bracket, now taken modulo $Y$ in the
log basis, gives on the arc near the point
\[
           \bar Y b_3=\psi b_3,\qquad
  2\psi(o)=h'(v-\gamma)+k'(\gamma+3v)-6v=-2v .
\]
Indeed the term along $K$ drops out by
\eqref{e:degree-zero-limit}. Clear $D_0$ first
and use $b_*=\dd b_*=0$ on the arc. At the point
the coefficient of $Z$ modulo $Y$ agrees with the
projected coefficient, giving the displayed value.
Thus $\psi$ is regular and
$\psi(o)/\gamma=-1/(4u+5)<0$. A nonzero solution
would be unbounded on approach to the point on
either side. This contradicts \eqref{e:degree-zero-arc}.

We have proved $\bar Y\ne0$ on the boundary of
every component. The same proof applies on the
boundary of the union. In fact the former boundaries
are dense there by taking short segments to the
complement. The identities
\eqref{e:degree-zero-limit}, $b_*=\dd b_*=0$ pass
to that boundary, which is saturated by the same
orbits. The order argument giving
\eqref{e:degree-zero-arc} and the last two bracket
identities therefore apply again.

On $c_*\ne0$ take the line of $\bar Y$ over $w\ne0$
and the common projected line of $Y,Z$ over $w=0$.
The result is continuous, since $Y,Z$ are independent
in the log basis and $\bar Y$ is nonzero at the
boundary. It agrees with the line of $\bar Y$
wherever the latter is defined.

\subsection{The radial test at a stationary point}

We verify the analogue of Proposition~\ref{p:radial-orders}
for the present weights. Take the same notation
\[
 R_0=a x\partial_x+b y\partial_y,\quad
      p=2a+1,\quad e=p-b,\quad M_0=a+b+1 ,
\]
with $a\ge4$, $0<b\le1$ rational, $W$ of leading
part $-R_0$ and $\deg q=p$. Here degrees refer to
the two weights $a,b$. We can use the affine
coordinates after a shear of higher weight in $y$
as in Section~\ref{s:eleven}. Suppose the first
polynomial of $q$ contains two monomials.

First $w$ is nonzero in the formal calculation.
Indeed if $w=0$ the equation $rq+ld=0$ from
\eqref{e:radial-fields}, after clearing $q$ in
\eqref{e:leading-riccati}, gives $l\mid q$ since
$l,r$ have independent linear parts. As $q=l_y$,
this gives $l=x$ times a unit. Hence the first
polynomial contains terms with $x$ powers one and
two, the only positive possibilities. Along $x=0$
we would have
\[
                 r q_x+l_x d=0 .
\]
This contradicts the vertical arc computation of
Proposition~\ref{p:vertical-arcs}. In detail, that
proposition applies here off the stationary points
by the bounded order of $c_*$ and $L>4(h+k)$.
Its final coefficient at an area boundary is now
\[
  -\tfrac12(\gamma-7v_P)+
      \frac{13v_P/u+h(\gamma-\kappa v_P+9v_P)}{k}
                              =\tfrac12(\gamma+v_P)
\]
by the same circle relation. For a formal identity
over the sequence field, $q(0,y)$ vanishes to
arbitrarily high prescribed order, so the invariant
curve and exponent argument of Section~\ref{s:eleven}
gives an actual vertical arc on one side. Its
transverse order is one by the term just found
in $q_x$. Along this arc $r q_x=W l_x>0$ and
$d<0$ by the proof of Proposition~\ref{p:vertical-arcs},
while $l_x<0$ near the point. The sum has a nonzero
coefficient no later than the first order of
$r q_x$, which is fixed by the two monomials.
This excludes formal vanishing.

Thus the first line of the table applies over the
fraction field, since the second gives $w=0$.
In particular $b_*,d_C,d_U$ are nonzero series.
By the calculation at the start of
Section~\ref{s:radial-orders},
\[
      \deg w=2p+b,\qquad
       Y^\circ=v_0(T+R_0),\qquad \deg v_0=e .
\]
Here $v_0$ is a nonzero constant times the first
polynomial of $q_y$, and $Z^\circ$ is a constant
multiple of $T+R_0$. Use $t e^{-J}$ as normal
coordinate in these formulas. The closed form now
has degree zero, so
\[
                    n=\deg b_*=3p+2b .
\]
Indeed the differential identity for
$w^2/(b_* c_*)$ holds over the fraction field and
its nonzero constant value gives this degree.

Let $i,j'$ be the degrees of $K,I$ in the log
basis, subtracting the two horizontal weights on
the respective components. We have $i\le e+a$.
Otherwise give the normal coordinate weight
$D=i+a$. Then $r_H=i$, $r_B=D$ and $r_V=2D+e$,
since the higher terms in the regular fields cost
at most $a$ in horizontal differentiation.
Replacing $V$ or $B$ at $G_0$ gives respectively
orders at least $2i-e>D$ and $3D+2e+2i$.
Neither branch can reach $O$.

At $G_0$ take the leading bracket of $X_B,K$ modulo
$T+R_0$. If $K^\circ$ is not proportional to this
field, the calculation of \eqref{e:radial-expand}
gives, with $z'=V/B$ as above,
\[
   i=\frac{(z'-1/z')(M_0+1)+2(1+1/z')(2+n)}
                                       {2+1/z'}>n .
\]
Here the extra one and two are the powers of $t$
in $X_B,D_0$. The term of the bracket along $X_V$
has degree at least $i$ after removal of the
factor $t$ by \eqref{e:eight-order}, and its
possible leading part is radial. This contradiction
shows $K^\circ$ is proportional to $T+R_0$, in
particular $i\ge0$.

For the remaining comparisons write $z=z'$.
The relation $ka+hb=L$ reads
\begin{equation}\label{e:degree-zero-angle}
        (a+b+2)z^2+(-4a-2b+2)z+3a+4=0 .
\end{equation}
We give the bracket algebra explicitly. If two
fields have leading direction $T+R_0$ with rates
$l,m$ including the powers of $t$, the coefficient
left over after removing the two terms along them
in \eqref{e:bracket-depth} is, after division by
the leading scalar factors,
\[
 m-l-\frac{(\nu_1-\nu_3)(M_0+m)-2\nu_1 D}{\nu_1-\nu_2}
       +\frac{(\nu_1-\nu_2)(M_0+l)-2\nu_1 D}{\nu_1-\nu_3}.
\]
Use the velocities in order of the omitted field
and the two bracketed fields, and the determinant
rate $D$ including its power of $t$. The following
expressions omit nonzero factors depending on $z$.

At $G_0$ the bracket of $X_B,K$ with rates $1,i$
and determinant rate $2+n$ gives
$7a+2b+3-i$ by \eqref{e:degree-zero-angle}.
This is positive. Hence the term along $X_V$ must
match degrees, giving
\[
                    d'=\deg d_C=n-e+i .
\]
At $C$ the same bracket has determinant rate $1+d'$
and speed ratio $z+1$. It gives
$(2a+2b+2)z-5a-1+i$, nonzero by irrationality.
Thus the term along $I$ must match, giving
$j'=2i-e$ and the same radial direction for
$I^\circ$. At $C$ take next the bracket of $K,I$.
It gives
\[
 (8a+3b+5-i)z^2+(26a+8b+16-4i)z+19a+6b+12-2i ,
\]
positive since $i\le e+a$. Thus the term along
$X_B$ matches and $\deg d_U=d'+i+j'$.
Finally at $U$ take the horizontal part of this
last bracket on the surface. The term along
$X_N$ has zero horizontal part there because its
multiplier has a factor $t$. With speed ratio
$(z+2)/(z+1)$ the remaining expression is
\[
 (4a-b-1-i)z^2+(10a-2b-4-2i)z+5a-2b-4-2i .
\]
This is at least $(a-2)z^2+(4a-6)z-a-6>0$,
since $a\ge4$ and $z>1$. This proves the radial
test.

The proof in Section~\ref{s:eleven} at the stationary
points of $W$ with $q=0$ now applies. Its
inputs are the bounded order of $q$, the two affine
equations, $L>4(h+k)$, the vertical arc calculation
and the radial test. Thus the line constructed on
$c_*\ne0$ extends across the remaining arcs, with
only isolated singularities of index one. Taking
the orientation cover gives the same contradiction
to $\chi(\Sigma)<0$. This proves
Theorem~\ref{t:exclude-thirteen}.
\qed
\section{A second dilation along a circle of tangencies}
\label{s:tangent-circle}

The first dilation at a closed surface retains two
spatial variables. If a pair of directions turns along
a circle, we can dilate again, keeping the whole circle
in view. The resulting rows have a common translation
symmetry. The twist that survives is a homogeneous
function of two variables, regular across both axes.
This construction uses only the orders and the momentum
of the original rows.

Use Theorem~\ref{t:surface-energy} and the leading
coframe of Corollary~\ref{c:surface-orders}. Take a
vertex $G$ with entries $B,W$ and sum $V=B+W$.
Write $H=B+V$ and suppose
\begin{equation}\label{e:tangent-weights}
 \begin{gathered}
 \mathcal Q(lB+mV)=zl^2-Rlm+vm^2,\qquad
             z,v\ge0,\qquad \mathcal Q(H)<0,\\
 b=\mathcal Q(W)=z+v+R,\qquad
 s=B/W,\qquad d=s+1 .
 \end{gathered}
\end{equation}
Here $b,v,z$ refer to this vertex. For example one
may take $G=G_{-1}$ of Section~\ref{s:degree-zero},
with $W=E_2$. In the basis with $T=t\partial_t$
write $P,Y,Z$ for the limiting exterior fields
after division by $t^b,t^v,t^z$, in the order $W,V,B$.
Where these are independent write $h$ for the
coefficient of $P$ in $T$.

\begin{theorem}\label{t:tangent-circle}
Suppose $P,Y,Z$ are independent near a regular circle
$\Gamma$ of $h=0$. Suppose the coefficients of $T$
in $Y,Z$ on $\Gamma$ have nonzero winding.
At sufficiently high finite regularity there is an
integer $N\ge1$ with
\begin{equation}\label{e:tangent-interval}
  2\sqrt{vz}<R-N\le v+z,\qquad
  q(lB+mV)=zl^2-(R-N)lm+vm^2
\end{equation}
such that $q$ is nonpositive on all three vectors at
$O$, strictly negative on at least two. In particular
$v\ne z$.

If $s$ satisfies no nonzero rational polynomial of
degree at most three, then
\begin{equation}\label{e:tangent-discriminant}
   (R-N)^2-4vz\le \max\{z^2+4z,v^2+4v\}.
\end{equation}
\end{theorem}

We give the limiting rows explicitly. Let
$\beta=Ph$ on $\Gamma$, and put
\begin{equation}\label{e:tangent-exponents}
 \begin{aligned}
 E&=vs^2+Rsd+zd^2,\qquad C=N+\beta,\qquad p=N-1+2\beta,\\
 A_1&=\frac{E+d+(s^2-1)\beta}{2s+1},\qquad
 A_2=\frac{s-E-s(s+2)\beta}{2s+1},\\
 \mathcal T&=A_1\xi\partial_\xi+A_2\eta\partial_\eta .
 \end{aligned}
\end{equation}

\begin{proposition}\label{p:tangent-plane}
The number $\beta$ is constant and $A_1A_2>0$,
$p/A_2<0$. On the universal cover of the punctured
plane there is a function $F\not\equiv0$ with
$\mathcal T F=pF$. Use the rows and velocities
at $G$ in the order $W,V,B$
\begin{equation}\label{e:tangent-plane}
 \big(\dd\chi+\zeta,\dd\xi,\dd\eta\big),\qquad
 -\dd\zeta=F\,\dd\xi\wedge\dd\eta,\qquad
                  (-sd,s,-d)
\end{equation}
in volume coordinates $\chi,\xi,\eta$, with $\zeta$
on the plane. For each vector $L$ with $q(L)<0$,
the projection of the continued exterior field $X_L$
on the plane is parallel to $\mathcal T$. It is zero
if $q(L)\le-2$. One can take $F$ to transform by a
positive constant under a lift of a positive diagonal
map advancing a nonzero number of turns.

These assertions hold for any prescribed finite list
of paths and any prescribed finite differentiability
of $F$, on reserving sufficiently many derivatives.
In \eqref{e:tangent-discriminant} the maximum can be
replaced by $z^2+4z$ if $A_1/A_2$ has a prescribed
positive lower bound, and by $v^2+4v$ with the
corresponding bound on $A_2/A_1$.
\end{proposition}

\subsection{Coordinates on the cylinder}

Choose the volume so $W=1$ on the surface. In the
leading coframe at $G$ the velocities are constant.
Its determinant $D$ has degree $j=(1+b+v+z)/2$
in $t$. The row $\alpha$ of $W$ is integrable.
Indeed in the leading geometry the projection of
$X_H$ is zero by its negative weight and boundedness
in the original coordinates. Regularity after the
reflection would therefore require $\mathcal Q(H)=-1$
and $T$ along $X_H$. Testing the momentum on $T$ as
in Corollary~\ref{c:surface-orders} would give
$-\sum\mathcal Q(i)\nu_i=\nu_H$ at that vertex,
impossible if either of the other weights is positive
since both other velocities are negative. If both
weights vanish then $\mathcal Q(H)=-R\le-3$ by
Theorem~\ref{t:surface-energy}.

Write $\tau=\log t$. The form
$\alpha/\alpha(P)=h\,\dd\tau+\lambda$ has coefficients
on the surface, with $\dd(\lambda/h)=0$ off $\Gamma$.
Hence $\dd h=\beta\lambda$ along $\Gamma$, with
$\beta=Ph$ nonzero. In coordinates $h,y$ with $y$
along the circle, the coefficient of $\dd h/h$ in
$\lambda/h$ is constant on the circle by closedness.
Thus $\beta$ is constant and locally
\[
        \lambda/h=\beta^{-1}\dd\log|h|+\dd J
\]
with $J$ regular. On the universal cover of the collar
take $x=h e^{\beta J}$. We have $\alpha=a\,\dd(t^\beta x)$.
After a turn $x$ changes by a positive constant factor.

On the leaf $x=0$ the other two rows give closed forms
after a change of lengths. With $i=W$ take $j',k'$
in either order from $V,B$ and put
\[
 \gamma_{j'}=\phi_{j'}\theta_{j'}/D,\qquad
 \phi_{j'}=
 |Da|^{(\nu_i-\nu_{k'})/(\nu_{j'}-\nu_{k'})}
 |D|^{-2\nu_i/(\nu_{j'}-\nu_{k'})}.
\]
Indeed the momentum on $X_{k'}$ gives
\[
 (\nu_{j'}-\nu_{k'})\Div X_{k'}
   =2\nu_i X_{k'}\log|D|-(\nu_i-\nu_{j'})X_{k'}\log|Da|
\]
by the calculation of \eqref{e:two-momenta}.
In \eqref{e:bracket-depth} the coefficient along
$X_{j'}$ is therefore $-X_{k'}\log\phi_{j'}$.
This proves leafwise closedness. Also
$\phi_V\phi_B=|Da|$, so
$\dd(t^\beta x)\wedge\gamma_V\wedge\gamma_B$ gives
the volume up to sign.

The degrees of $\gamma_V,\gamma_B$ are $A_1,A_2$
in \eqref{e:tangent-exponents}, by using degree
$j-b-\beta$ for $a$. If either degree is zero the
contraction of the corresponding closed form with $T$
is constant, excluding winding. Otherwise set
\[
           \xi=\gamma_V(T)/A_1,\qquad
           \eta=\gamma_B(T)/A_2 .
\]
Then $\dd\xi=\gamma_V$, $\dd\eta=\gamma_B$ on the
cylinder, and $T$ maps to $\mathcal T$.
After a turn the coordinates change by positive
constant factors. At $\eta=0$ the sign of the angular
derivative in $y$ is the sign of
$(\dd\xi\wedge\dd\eta)(T,\partial_y)/A_1$.
At $\xi=0$ it is given by $A_2$ in place of $A_1$.
The two counts must agree and are nonzero, so
$A_1,A_2$ have the same sign. The map from the
unwrapped cylinder to the unwrapped punctured plane
is a diffeomorphism. Indeed each $\mathcal T$ orbit
meets the unit circle once. The lifted angular
coordinate there has nonzero derivative in $y$ and
crosses the axes arbitrarily many times in both
directions.

\subsection{The first transverse twist}

Return to the actual rows at $G$. Their powers of $t$
in the log basis are $j-b,j-v,j-z$ with regular
invertible remaining matrix near $\Gamma$. This follows
from the first dilation, using the nonzero leading
determinant. Divide the first row by its $\dd x$
coefficient. The resulting form is
\[
     \dd x+\beta x\,\dd\tau+O(t)\,\dd\tau+O(t)\,\dd y .
\]
We translate $x$ by a graph
$S=\sum_{n\ge1}t^n s_n(\tau,y)$ with coefficients
polynomial in $\tau$, through at most
$N_0=\lceil R-2\sqrt{vz}\rceil$.
At order $n$ its restriction to the graph changes by
\[
       t^n\big((\partial_\tau+n+\beta)s_n\,\dd\tau+
                                       \partial_y s_n\,\dd y\big).
\]
For a highest remaining power $\tau^e$ at this order
write its coefficient as $a_0\,\dd\tau+b_0\,\dd y$.
It can be removed if
\begin{equation}\label{e:tangent-twist}
                    (n+\beta)b_0-\partial_y a_0=0 .
\end{equation}
For $n+\beta\ne0$ take coefficient $-a_0/(n+\beta)$
in $s_n$. At resonance $a_0$ is constant, so use
$-a_0\tau^{e+1}/(e+1)$ and a primitive of $-b_0$
times $\tau^e$ on the cover. Continue in decreasing
powers. Stop at the first $n=N$ and power $e$ for
which \eqref{e:tangent-twist} fails somewhere.
If none occurs take $N=N_0$, $e=0$, $a_0=b_0=0$.

Substitute
\[
       t=\epsilon r,\qquad x=S(t,y)+
                    \epsilon^N|\log\epsilon|^e X .
\]
After division by the last factor the normalized row
tends to
\[
    \dd X+\beta X\,\dd\log r+
           (-1)^e r^N(a_0\,\dd\log r+b_0\,\dd y) .
\]
The expansions hold on compact sets with the reserved
derivatives, by Taylor expansion one order further.
With $\chi=r^\beta X$, multiplication by $r^\beta$
gives $\dd\chi+\zeta$, with $\zeta$ of degree $C$.
The other two rows limit up to lengths to the leafwise
forms $\dd\xi,\dd\eta$, evaluated at $r,y$. The volume
after division by $\epsilon^{1+N}|\log\epsilon|^e$
is $\dd\chi\wedge\dd\xi\wedge\dd\eta$, choosing signs.
Since $A_1+A_2=1-\beta$, the resulting $F$ has degree
$p=C-A_1-A_2$. Failure of \eqref{e:tangent-twist}
gives $F\not\equiv0$.

To see why such a failure must occur, the three row
powers of $\epsilon$ are now $j-b+N,j-v,j-z$, the
first row also carrying the logarithmic factor.
The exterior powers are $b-N,v,z$. Thus
\eqref{e:surface-weights} gives at $lB+mV$ the factor
\[
                 \epsilon^{q(lB+mV)}|\log\epsilon|^{elm}.
\]
The remaining exterior fields converge in the new
coordinates by signed continuation. A positive power
of $\epsilon$ would give zero in the original coordinates
at $\Gamma$, and power zero gives tangency to $\Gamma$,
since the derivatives of $S$ in $y,\tau$ tend to zero
at least as fast as $\epsilon$ times a power of its
logarithm. This proves the assertion at $O$. All three
vectors there are in the positive $B,V$ quadrant up
to signs by $\mathcal Q<0$. Thus $R-N>2\sqrt{vz}$,
excluding $N=N_0$. If $A_2>0$ then
\[
       -\beta>\frac{E-s}{s(s+2)}>\frac{R-1}{2},
\]
giving $p<0$. Otherwise $\beta>1$ and $p>0$.

For negative $q$ boundedness of the original fields
forces the limiting $y$ component to vanish. For
$q\le-2$ the $r$ component too vanishes, proving the
projection assertions. Changing the lengths of the
initial rows multiplies each continued exterior field
by a unit by \eqref{e:row-reflection}, also at intermediate
zeros by continuation. Changes of $\zeta$ by a differential
just translate $\chi$ over the plane.

For the return assertion the graph coefficients transform
like $x$ up to the first resonance, by uniqueness.
At a resonance below $N$ the ambiguity is one additive
constant. If the multiplier of $x$ differs from one,
choose this constant to preserve the same return.
Otherwise the returns of the resonant coefficient differ
by a translation. All subsequent coefficients and the
resulting twist after $k$ turns then depend polynomially
on $k$ in the original $r,y$ coordinates, by the Taylor
construction. Take the highest nonzero coefficient of
the returned twist. It is invariant in these coordinates
and retains the projection assertions, by dividing by
the corresponding power of $k$ and passing to the limit.
Indeed multiplying the twist by a nonzero constant amounts
to a constant change of $\chi$ and row lengths, with a
constant change of volume. This gives the stated rule
for $F$ since the area in $\xi,\eta$ changes by a
positive constant factor.

\subsection{The first reflection and the two axes}

The projection of $X_H$ in \eqref{e:tangent-plane}
is a nonzero constant times
$(a_1 F_\eta,-a_2 F_\xi)$ for positive constants
$a_1,a_2$, by \eqref{e:row-reflection}. If $q(H)<0$,
parallelism would give
\[
            a_2 A_1\xi F_\xi+a_1 A_2\eta F_\eta=0 .
\]
Together with homogeneity this forces zero or a single
power product on each quadrant. A nonzero product has
a negative exponent since $p/A_2<0$, contradicting
regularity at an axis. This proves the upper bound in
\eqref{e:tangent-interval}.

Suppose $a=A_1/A_2$ has a prescribed positive lower
bound. We show $q(nB+V)\ge-1$ for every positive integer
$n$ under the arithmetic hypothesis of the theorem.
For $z>0$ only $n\le R$ need be considered. For $z=0$
take $n=v+2$. On a lift of a line
$\xi=\pm1$ where $F$ is nontrivial, choose
$\zeta=\Phi\,\dd\xi$, $\Phi_\eta=F$. Use the sequence
retaining $B$ with coordinate $\eta$ and put
$\delta=1+2d/s$. The moments of \eqref{e:hankel} are
up to constant factors geometric in $i$
\[
           g_i=\frac{\partial_\eta^i F}
                    {\delta(\delta+1)\cdots(\delta+i-1)} .
\]
Indeed $\kappa=0$ and $\rho=1-2d/s$. If $q(nB+V)\le-2$,
the row given by the exterior product of $X_B,X_{nB+V}$
vanishes on $\partial_\chi$. By \eqref{e:orbit-shift}
the size $n$ determinant starting at $g_1$ is zero
on the line. The finite assertion of
Theorem~\ref{t:orbit-rank} applies to these shifted
moments with $\rho$ decreased by one. Thus the rank is
at most $n-1$ throughout the line.

Integrating \eqref{e:finite-rank-moments} with parameter
$\delta+1$ gives $F$ as a polynomial plus a sum of
terms $(\eta-\lambda)^{-\delta-j}$ with $0\le j<m_\lambda$
and $\sum m_\lambda\le n-1$. There are no real poles
since the line is regular. The polynomial is zero since
for $\eta>0$
\[
          F(\pm1,\eta)=\eta^{p/A_2}F(\pm\eta^{-a},1).
\]
The expansion at positive infinity has at least two
nonzero coefficients of $\eta^{-\delta-i}$ among
$0\le i<2n$. Indeed after division by
$\delta\cdots(\delta+i-1)/i!$ they form a sum of
$\lambda^i$ times polynomials in $i$ of degrees below
$m_\lambda$. The recurrence of order at most $n-1$ is
invertible since $\lambda\ne0$. Comparing with the
Taylor expansion at $(0,1)$ gives
$a,\delta+p/A_2\in\mathbb Q$. Only finitely many
derivatives are needed by the lower bound on $a$
and $p/A_2<0$.

But
\[
       A_2=\frac{E+sd}{s^2-1+a s(s+2)},\qquad
       p/A_2=(N+1)/A_2-2(1+a).
\]
As a rational function of $s$, $\delta+p/A_2$ has
residue at zero equal to $2$ if $z>0$ and
$2-(N+1)/(R+1)$ if $z=0$. Either gives a nontrivial
rational polynomial of degree at most three vanishing
at $s$, a contradiction. This excludes $z=0$.
Taking the nearest integer
to $(R-N)/(2z)$ now gives $(R-N)^2-4vz\le z^2+4z$.
Interchanging the axes uses $\delta=1+2s/d$ with the
opposite residues at $s=-1$, according as $v>0$
or $v=0$. This gives the
corresponding bound with $v$ when $1/a$ is bounded
below. At least one of $a,1/a$ is at least one.
This proves both statements.
\section{A circle forced by the zeros of the expanding direction}
\label{s:forced-circle}

At the first preceding state there is a way of finding
the circle in Theorem~\ref{t:tangent-circle}. The only
zeros of the first twist that enter the hypothesis
are those at stationary points of the projected
expanding field. Elsewhere even a zero of infinite
order is allowed.

Use the setting of Theorem~\ref{t:surface-energy}.
As in Section~\ref{s:degree-zero} take the weights of
$E_1,E_2$ at $A$ to be $c,b$ with $c\ge b$ and put
\[
  B=E_1+E_2,\quad W=E_2,\quad V=B+W,\quad
  H=V+B,\quad G=(B,W,V).
\]
Use $P,Y,Z,h,v,z,s,E$ as in
Section~\ref{s:tangent-circle}, so $s>1$,
$v=2(b+z)-c\ge0$ and $z\ge1$.
Denote by $Q$ the limiting field of $E_1$ after
division by $t^c$. Write
\[
     d_0=[t^j]D_A,\qquad f=[t^{(1+b+v+z)/2}]D_G .
\]
Thus $P,Q,Z$ are independent everywhere and
$f$ is the first twist up to a unit. Bars denote
surface projections.

\begin{theorem}\label{t:forced-circle}
Suppose $\mathcal Q(H)<0$ and $f$ is nonzero at every
zero of $\bar Z$. At sufficiently high finite regularity
there is a regular circle of $h=0$ in $\{f\ne0\}$
with the nonzero winding of Theorem~\ref{t:tangent-circle}.
If $v=z$, the first twist must vanish at some
stationary point of $\bar Z$.
\end{theorem}

Indeed for $v=z$ the discriminant is $b(b-4z)>0$,
so $\mathcal Q(H)=4z-b<0$, while
Theorem~\ref{t:tangent-circle} excludes such a circle.

The delicate case in an index argument is an arc of
tangencies accumulating on a periodic orbit where the
preceding determinant vanishes. We first compare this
determinant with the distance between successive turns.
The comparison uses the momentum at both vertices.

\subsection{The two transport equations}

Work with $W=1$ in volume $\dd t\wedge\sigma$ in the
leading geometry. On $U=\{f\ne0\}$ let $\alpha$ be
dual to $P$ in the basis $P,Y,Z$, so that
$\alpha(T)=h$ and $f^2 h$ extends regularly to the
surface. Indeed the latter is a signed area of
$\bar Y,\bar Z$. By the proof of
Proposition~\ref{p:tangent-plane}, $\alpha$ is integrable.
It is invariant under $T$, and $\ker\alpha$ is preserved
by both $Y$ and $Z$. In particular $\{h=0\}$ and
its relative boundary $\mathcal C$ in $U$ are invariant
under both projections.

Write $\alpha_0$ for the covector dual to $P$ in
$P,Q,Z$, and put
\[
 \begin{gathered}
   g=\sigma(\bar Z,\bar P),\qquad
   \delta=\Div_\sigma\bar Z,\qquad \lambda=Z\log t,\qquad
   K=\alpha_0([P,Z]),\\
   m=s(s-2),\quad n=s(s+2),\quad J=E+1-s=(s-1)L,\\
   L=(s+1)b+(2+1/(s-1))c-2j .
 \end{gathered}
\]
Here $L>\max\{s+1,(2s-1)/(s-1)\}$ since
$b>2(v+z)$, $c=2(b+z)-v$. At $A$,
\eqref{e:bracket-depth} gives for a regular function $B_0$
\begin{equation}\label{e:circle-bracket}
 \begin{aligned}
     m K&=(1-2s)\delta+J\lambda+2s\bar Z\log|d_0|,\\
  \bar Zg&=(\delta-K)g+B_0 f .
 \end{aligned}
\end{equation}
Indeed the velocities of $E_1,W,B$ are $-s,-s(s-1),s-1$.
The divergence of $X_B$ contributes $\delta+(z+1)\lambda$
after division by $t^z$, and removing the power of
$X_W$ adds $b\lambda$ to the bracket coefficient.
The term along $Q$ has coefficient a multiple of $f$.
This gives the second equation by differentiating the
area. We may reverse $Z$ throughout, changing the
corresponding signs in the calculation.

At $G$ the same bracket reads
\[
 n\alpha([P,Z])=(2s+1)\delta+(J+2s)\lambda-
                                        2s\bar Z\log|f|.
\]
On $h=0$ with $\bar Z\ne0$ we have $g\ne0$ and
$\alpha=\iota_{\bar Z}\sigma/g$, so
\begin{equation}\label{e:circle-f}
 2s\bar Z\log|f|=-(s^2-1)\delta+(J+2s)\lambda+
                                          n\bar Z\log|g|.
\end{equation}
Eliminate $\lambda$ by \eqref{e:circle-bracket}. With
\[
 a_1=\frac{s^2-1}{J},\qquad a_2=2-\frac mJ,\qquad
 U_0=\frac{|g|^{a_2}}{f |d_0|^{1+2s/J}},
\]
this gives
\begin{equation}\label{e:circle-inverse}
                |\bar Z U_0+a_1\delta U_0|\le C .
\end{equation}
In fact the right side before taking absolute values
is a constant times $B_0 U_0 f/g$.
Here $0<a_1<1$, $a_2>1$ and $a_1+a_2<3$.

\subsection{The spacing of turns about a periodic orbit}

Suppose an orbit of $\bar Z$ in $\mathcal C$ spirals
towards a periodic orbit. Use a smooth transversal
with return $x\mapsto\Phi(x)$, taking successive
points $x_i\downarrow0$, $\Delta_i=x_i-x_{i+1}$.
Write $t_i'$ for their flow times, starting at zero.
Then
\[
      \exp\int_0^{t_i'}\delta\,\dd t'\asymp \Delta_i .
\]
Indeed the Jacobian differs from the transverse derivative
by bounded factors. The derivative of the iterated return
on the first interval is comparable to $\Delta_i$ since
the distortion of its logarithm is bounded by
$C\sum\Delta_i$. We claim that along an infinite sequence
of these intervals
\begin{equation}\label{e:circle-spacing}
         \min_{[x_{i+1},x_i]}|f|\gtrsim\Delta_i^4 .
\end{equation}

Since $x_i\asymp x_{i+1}$, it suffices to consider $f$
vanishing through order three on the transversal at
zero. If $g$ or its first
derivative there is nonzero, use indices $i$ at which
$\Delta_i$ is smallest so far. By \eqref{e:circle-inverse}
and the bounded duration of one turn,
\[
 |U_0(x_i)|\lesssim \Delta_i^{-a_1}
             \left(1+\sum_{l<i}\Delta_l^{a_1}\right)
                      \lesssim\Delta_i^{-1}.
\]
Thus $|f(x_i)|\gtrsim x_i^{a_2}\Delta_i$.
The variation across this interval is
$O(x_i^3\Delta_i)$, giving the claim.

Consider the remaining case $g(0)=g'(0)=0$.
Both $f$ and its first derivatives vanish around the
periodic orbit by \eqref{e:eight-ode} with second
determinant zero, applied also to the first transverse
coefficient. Thus $g$ and its differential vanish
there by \eqref{e:circle-bracket}. Write $P=rT+pZ$
on the orbit with $r\ne0$. Then $K=-\bar Z\log|r|$.
For integrals around the periodic orbit denoted by
a star we get
\begin{equation}\label{e:forced-circle-period}
                    J\lambda_*=(2s-1)\delta_* .
\end{equation}

We check that $\delta_*<0$. Let $\gamma$ be the
covector dual to $Q$ at $A$ in the limiting fields.
Since $g$ and its differential vanish, the equation
$P=rT+pZ$ holds through first derivatives for suitable
extensions of $p,r$. Hence
\[
 \gamma([Q,P])=p\gamma([Q,Z])
             =p\big(\delta-\bar Z\log|\sigma(\bar Z,\bar Q)|\big).
\]
The bracket at $A$ also gives
\[
 (2s-1)\gamma([Q,P])=(s^2-1)\Div_\sigma\bar P
  -2(s-1)\bar P\log|d_0|+(E+s(s-1))(r+p\lambda).
\]
Use $\Div_\sigma\bar P=\bar Zp+p\delta$.
If $\delta_*=0$, the linear equation for $p$ has
a periodic positive integrating factor by
\eqref{e:forced-circle-period}, while its inhomogeneous term
has strict sign. This excludes neutrality. A repelling
orbit is excluded by approach from the transversal.

On the approaching arc let $w=f/g$. Equations
\eqref{e:circle-bracket} and \eqref{e:circle-f} give
\[
 \bar Z(1/w)=-F_0/w-s B_0/2,\qquad
      2s F_0=\delta+(J+2s)\lambda-s^2 K .
\]
By \eqref{e:forced-circle-period} the integral of $F_0$ on
the periodic orbit is $\delta_*+\lambda_*<0$.
As the integrals on successive turns converge to this
value, the linear equation gives
\[
       \liminf_i i^{-1}\log|w(x_i)|\ge\delta_*+\lambda_* .
\]
Substitute $g=f/w$ in \eqref{e:circle-f}. We obtain
\[
 \begin{aligned}
 \liminf_i i^{-1}\log|f(x_i)|
 &\ge \frac{s+2}{s}(\delta_*+\lambda_*)+
         \frac{s^2-1}{s^2}\delta_*-\frac{J+2s}{s^2}\lambda_*\\
 &=\left(2+\frac{2s-1}{J}\right)\delta_* .
 \end{aligned}
\]
The last coefficient is below three, whereas
$f(x_i)=O(x_i^4)$ and $i^{-1}\log x_i\to\delta_*$.
This contradiction proves \eqref{e:circle-spacing}.

Now $f^2 h$ has zeros at all the returns, so on
each of the indicated intervals it is $O(\Delta_i^{12})$
by interpolation at twelve successive points.
The lengths of any fixed number of successive
intervals are comparable. Thus $h=O(\Delta_i^4)$.
Write the restriction of $\alpha$ to the lifted
transversal as $h\,\dd\log t+l\,\dd x$.
There $|l|$ is bounded below on these intervals by
$\alpha(P)=1$ and $\alpha(Z)=0$.

The return of the lift has the form
$(\log t,x)\mapsto(\log t+B_1(x),\Phi x)$.
Nonvanishing of $f$ persists on the orbit arcs by
\eqref{e:eight-ode}. The form $\alpha/h$ wherever
defined is invariant since its kernel is preserved
and it is one on $T$. Thus for $A_0=l/h$ we have
\[
                 A_0=B_1'+\Phi' A_0\circ\Phi .
\]
Some point inside the first interval has $h\ne0$
after starting at one of the intervals in
\eqref{e:circle-spacing}. Otherwise invariance would
give vanishing also in the next interval, contradicting
membership of their common endpoint in $\mathcal C$.
At successive returns of that point the last equation
gives $|A_0|\lesssim1/\Delta_i$, using bounded distortion
and $\sum\Delta_i<\infty$. This contradicts
$|A_0|\gtrsim\Delta_i^{-4}$ on the selected intervals.
We have excluded spiralling in $\mathcal C$.

\subsection{Closing the curve}

On $\mathcal C$ use the common projected line of $Y,Z$.
The line is regular there since at least one projection
is nonzero, and its orbits stay in $\mathcal C$.
On each orbit write
\[
              T=u_1Y+u_2Z,\qquad \beta=Ph .
\]
The number $\beta$ is constant and $\dd h=\beta\alpha$
on the lifted orbit, also at a critical zero. Indeed
write $\alpha=a\,\dd x$ locally by integrability.
Then $Tx$ depends only on $x$ by invariance, vanishes
on the leaf and has derivative $\beta$ there.
In particular $T\log|a|=-\beta$ there.

The closed forms $\gamma_V,\gamma_B$ in
Section~\ref{s:tangent-circle} consequently still
have degrees $A_1,A_2$ on this leaf. Orient a lifted
arc by a parameter $y$ and write
$\partial_y=a_1' Y+a_2' Z$ in the log basis,
with $D'=u_1a_2'-u_2a_1'\ne0$.
At a zero of either coefficient $u_i$, closedness
and homogeneity give
\[
      u_2\partial_y u_1=-A_1D'\quad(u_1=0),\qquad
      u_1\partial_y u_2= A_2D'\quad(u_2=0).
\]
Indeed $\partial_y(\gamma_V(T))=A_1\gamma_V(\partial_y)$
and likewise for the second form. For $A_i=0$
the corresponding coefficient vanishes everywhere
on the orbit or nowhere.

Consider an orbit meeting a zero of $\bar Z$, hence
of $u_1$. If $\beta=0$ then $A_1>0>A_2$ and
$u_1u_2$ crosses zero always with the same sign of
derivative. Thus such an orbit cannot be periodic
and has just one zero of $\bar Z$. If $\beta\ne0$
the orbit is locally the whole regular curve of
$h=0$. All zeros of $\bar Z$ lie in a compact
subset of $U$ by hypothesis. Consequently a
nonperiodic orbit has only finitely many such zeros.
Indeed any accumulation point lies on a regular
arc with the same $\beta$. There the zeros are
simple, or the entire arc consists of zeros.
In the latter case the orbit is itself compact.

On a nonperiodic orbit continue beyond the last zero.
We now follow $\bar Z$ in one of the two directions.
Its limit set contains no stationary point. Otherwise
in a line flow box about such a point the zero of
$u_1$ would be simple along the line, persisting on
all nearby arcs in $\mathcal C$, or the regular arc
would consist entirely of zeros. In the simple case
one can continue through the zero along the line.
Thus neither repeated visits to the box nor an end
there is possible. By the Denjoy--Schwartz theorem
\cite{Schwartz}, this proper limit set contains a
periodic orbit. Approach to it gives a spiral by
the monotone return on a transversal, already excluded.

Hence every orbit in $\mathcal C$ meeting a zero of
$\bar Z$ is a regular circle. A simple zero gives
nonzero winding by the crossing formulas. In the
remaining case $\bar Z$ vanishes on the entire circle.
Its line extends across by dividing by $h$, since
\[
                \alpha(\bar Z)=-(Z\log t)h
\]
and $Z\log t$ is nonzero there.

If there is no circle of nonzero winding, we can
therefore extend the line of $\bar Z$ throughout
$\Sigma$. Over the interior of $h=0$ in $U$ use the
common projected line. On the boundary of that
interior $\bar Z$ is nonzero, since a regular circle
has no such interior on either side. At all other
zeros use the division just proved. This continuous
tangent line field contradicts $\chi(\Sigma)<0$ by
passing to its orientation cover. This proves
Theorem~\ref{t:forced-circle}.
\qed
\section{Simple zeros of the first twist}
\label{s:simple-twist}

A simple zero of the twist at a stationary point
of $\bar Z$ lies on an invariant arc. At the two
ends of this arc the direction of the flow constrains
the sign of a quantity transported by the momentum.
We use this observation to locate the first possible
failure of the circle argument.

\begin{theorem}\label{t:simple-twist}
Use the notation of Section~\ref{s:forced-circle}
and suppose $\mathcal Q(H)<0$. At sufficiently high
finite regularity at least one of the following holds.
\begin{enumerate}
\item There is a regular circle in $U$ as in
Theorem~\ref{t:tangent-circle}, with nonzero winding.
\item At some point of $\Sigma$,
\[
              \bar Z=0,\qquad f=0,\qquad \dd f=0 .
\]
\end{enumerate}
In particular the second conclusion holds for $v=z$.
\end{theorem}

\subsection{Transport along a zero arc}

The simple zeros of $f$ are carried to simple zeros
by $\bar Z$, by \eqref{e:eight-ode} applied also to
the first transverse derivative. The same argument
applies on a nonstationary orbit with any given
finite transverse order $m_0\ge1$, reserving the
derivatives for that order. Locally $f$ is a unit
times the $m_0$th power of a defining coordinate.
Near such a zero
write $F=\bar Z f/f$, extending regularly by division.
Recall $K=\alpha_0([P,Z])$ and set on $U$
\[
          \mathcal D=\alpha([P,Z])-K,\qquad
          C=s/2,\qquad D=C+1 .
\]
The bracket at $G$ gives
\begin{equation}\label{e:simple-F}
       2sF=(2s+1)\delta+(J+2s)\lambda-n(K+\mathcal D).
\end{equation}
Thus $\mathcal D$ extends regularly near the arc.
On $U$ and across any such arc it satisfies
\begin{equation}\label{e:simple-D}
           \bar Z\mathcal D=\mathcal D(\delta+\lambda-C\mathcal D)
                        -\gamma([P,Z])\alpha_0([Q,Z]),
\end{equation}
where $\gamma$ is dual to $Q$ in $P,Q,Z$.
Write $\alpha=\alpha_0-w\gamma$ on $U$. Then
$\mathcal D=-w\gamma([P,Z])$, with $\gamma([P,Z])$ a
nonzero constant times $f/d_0$ by \eqref{e:bracket-depth}.
The equality $\lie_Z\alpha=(K+\mathcal D)\alpha$ on $Q$ gives
\[
      \bar Z w=\alpha_0([Q,Z])+
               \big(K+\mathcal D-\gamma([Q,Z])\big)w .
\]
Use $K+\gamma([Q,Z])=\delta-2\bar Z\log|d_0|$
from the determinant of the basis. On differentiating
$\mathcal D$ its coefficient
is therefore
\[
        F+2K+\mathcal D-\delta+\bar Z\log|d_0|
                        =\delta+\lambda-C\mathcal D
\]
by \eqref{e:circle-bracket} and \eqref{e:simple-F}.

Since orbits in $U$ stay there by \eqref{e:eight-ode},
both $\mathcal D$ and $F$ are uniformly bounded on $U$.
Indeed the coefficients and the inhomogeneous term
in \eqref{e:simple-D} are bounded on the compact
surface. A sufficiently large value in absolute
value gives a pole in one time direction.

\begin{proposition}\label{p:twist-spiral}
No orbit of $\bar Z$ on $\partial U$ spirals onto
a periodic orbit.
\end{proposition}

\begin{proof}
Use the transversal $x_i\downarrow0$ and gaps
$\Delta_i$ of Section~\ref{s:forced-circle}, reversing
$Z$ if necessary. On $[x_{i+1},x_i]$ we have
$f=O(\Delta_i^4)$ by interpolation at four returns.
Some interior point of a gap belongs to $U$ since the
endpoints are on $\partial U$. Follow that point,
with successive returns $y_i$ inside the gaps.
We retain the same bound on $f$ throughout each turn
by boundedness of $F$ and of the turn times. Denote
integrals up to return $i$ by a subscript $i$. By
bounded distortion and transport we have
\begin{equation}\label{e:simple-return}
  \delta_i=\log\Delta_i+O(1),\qquad
  \log|f(y_i)|=F_i+O(1).
\end{equation}
If $E=\exp\int_0^t(\delta+\lambda)\,\dd t'$ and
$|f|/E$ are both integrable in flow time, the
integrals $(\mathcal D)_i$ are bounded above.
Indeed \eqref{e:simple-D} bounds the derivative of
$\mathcal D/E$ from above by a constant times $|f|/E$.

If $g$ or its first derivative on the transversal is
nonzero at zero then $|g(y_i)|\gtrsim\Delta_i$.
The same lower bound holds during the turn by
\eqref{e:circle-bracket} since $f=O(\Delta_i^4)$.
Thus $\bar Z\log|g|=\delta-K+O(\Delta_i^3)$ and
\eqref{e:circle-bracket} and \eqref{e:simple-F}
give
\[
 \begin{aligned}
    \delta_i+\lambda_i
       &=(1+a_1)\delta_i-(m/J)\log|g(y_i)|+O(1),\\
    F_i&=a_1\delta_i+a_2\log|g(y_i)|-D(\mathcal D)_i+O(1).
 \end{aligned}
\]
Here $a_1=(s^2-1)/J$, $a_2=2-m/J$ as before.
Put $a_3=a_1-m/J=(2s-1)/J\in(0,1)$.
Then $\Delta_i^2\lesssim E\lesssim \Delta_i$ on
each turn, giving both integrabilities. Hence
\eqref{e:simple-return} gives
$|f(y_i)|\gtrsim\Delta_i^{2+a_3}$, a contradiction.

If $g$ and its first derivative vanish, the
period calculation of \eqref{e:forced-circle-period}
applies since $f$ vanishes to high order by the
returns. Thus $\delta_*<0$, $K_*=0$ and
$\lambda_*=a_3\delta_*$. Since
$\delta_i/i\to\delta_*$ and
$(\delta_i+\lambda_i)/i\to(1+a_3)\delta_*$,
again $E$ and $|f|/E$ are integrable.
By \eqref{e:simple-F} and \eqref{e:simple-return},
\[
    \liminf_i i^{-1}\log|f(y_i)|\ge(2+a_3)\delta_* .
\]
This contradicts $|f(y_i)|=O(\Delta_i^4)$.
\end{proof}

\subsection{The direction of the zero arc}

Call a zero of $f$ stationary if $\bar Z$ vanishes
there. Suppose that every stationary zero is simple.
At any such point
the area $\sigma(\bar Q,\bar P)$ is nonzero.
Use the affine coordinates of \eqref{e:leading-riccati},
writing $x=\xi$, $y=\eta$, $W_0=l\partial_x+r\partial_y$,
$q=l_y$ and
\[
     a=l_x,\qquad b_0=r_y,\qquad
     k=(2s-1)/(s-1),\qquad h_0=s+1 .
\]
Thus $ka+h_0 b_0=-L$, and $q$ is a unit times $f$.
In the log basis, $Z=\zeta(T-W_0)$ and $P$ is a unit
times $\partial_y$, with $\zeta\ne0$. We have
\begin{equation}\label{e:simple-d}
 \begin{aligned}
     Dd&=-1+2a-W_0\log|q|,\\
     W_0d&=d(a+b_0-1-Cd)-q r_x .
 \end{aligned}
\end{equation}
These are \eqref{e:leading-riccati} with $u=s-1$,
and $d$ is regular by division. From the fields
in \eqref{e:radial-fields} we have
\begin{equation}\label{e:simple-h}
              \mathcal D=-\zeta d,\qquad
                 h=\text{a unit times }(r+ld/q).
\end{equation}
Indeed in the affine log coordinate the coefficients
of $\alpha$ along $\dd x,\dd y$ are proportional
to $d/q,1$.

At the stationary point, $W_0\log|q|$ equals the
normal eigenvalue along the zero arc. Thus it is
$a$ if $q_y=0$ and $b_0$ otherwise, by differentiating
$W_0q$. Also $d$ is zero or $(a+b_0-1)/C$.
If $q_y=0$ we obtain
\[
 \begin{array}{ll}
 d=0:&a=1,\quad b_0<0,\\
 d\ne0:& d=-b_0,\quad a=1-Db_0<0,\quad
                            b_0=(L+k)/(kD-h_0)>0 .
 \end{array}
\]
If $q_y\ne0$ the corresponding equations are
\begin{equation}\label{e:simple-station}
 \begin{array}{ll}
 d=0:&b_0=2a-1,\qquad a=(h_0-L)/(k+2h_0)<0,\\
 d\ne0:&d=a-2b_0,\qquad
                 a=-2(s-1)(L+1)/(s(s+1))<0 .
 \end{array}
\end{equation}
In each case the tangential eigenvalue on the
arc is nonzero. Hence there are only finitely
many such stationary points.

Each half arc issuing from one of them ends at
another stationary point, allowing a return to the
same point. Indeed the orbit stays in the simple
zeros. If it accumulates at a stationary point,
the local zero curve and the nonzero tangential
eigenvalue give convergence. Otherwise its proper
limit set contains a periodic orbit by the
Denjoy--Schwartz theorem \cite{Schwartz},
giving the spiralling just excluded.

We first rule out $q_y=0$ at a stationary point.
In that case the zero curve $x=X(y)$ is vertical
near the point. In fact on the curve $l=X'r$ gives
\[
                  r X''=(a-b_0-r_x X')X' .
\]
Here $X'(0)=0$ and $a/b_0-1<0$ at the point, so a
nonzero solution for $X'$ would be unbounded there.
Consequently $g=0$ on the entire orbit by
\eqref{e:circle-bracket}. Cut this orbit at the
finitely many crossings of the area boundary,
where $\bar Z$ is transverse. In the affine
coordinates on any resulting interval take $x=0$
on the orbit. Here $\bar P$ is tangent and
$a_y=q_x\ne0$. Choose $y$ increasing with $a$.
As in Section~\ref{s:vertical-arcs}, both ends are
at finite values of $y$ with $r\to0$. Indeed this
is immediate at the stationary points. At an area
boundary $\bar P$ vanishes since it is tangent
to the boundary, and the endpoint formulas
\eqref{e:ray-end}--\eqref{e:ray-end-plus} give
the assertion and $b_0<0$ in the limit.

Now $r$ is strictly concave with derivative $b_0$.
Thus $r>0$ and the endpoint values of $b_0$ satisfy
$b_->0>b_+$. In particular the initial end is a
stationary point with $d_-=-b_-$. Put $p=W_0a$.
On the interval \eqref{e:simple-d} gives
\[
       W_0\log p=a+b_0-1-Dd,\qquad
                 W_0(p/d)=-p .
\]
Here $d$ stays negative. Since $p\to0$ at the
initial end we have $p=-d(a-a_-)$. In the variable
$w=a-a_-$ the equation for $d$ becomes
\[
              w\,\frac{\dd d}{\dd w}=Cd-(a+b_0-1).
\]
Thus $d=-b_-+D_0 w+c_0 w^C$ where
$D_0=2s/(s^2-1)$, by $(C-1)D_0=1-k/h_0$.
The simple zero at the initial end has $q_x\ne0$
there, so $w$ is a regular coordinate there.
Since $C$ is irrational, regularity through
$\lceil C\rceil$ forces $c_0=0$. At the final
end $p=-dw$ now has a limit. This limit is zero
by integrability over the infinite flow time of $W_0$.
Thus $d_+=0$ and
\[
          b_+=b_-\big(1-k/(h_0D_0)\big)=b_-/(2s)>0 ,
\]
a contradiction.

\subsection{The two ends of a transverse arc}

We have $q_y\ne0$ at every remaining stationary
zero of $f$. First take $d=0$ there.
In \eqref{e:simple-station} we have $a<-2$.
Indeed $b\ge5$ by $b>2(v+z)$ and
Theorem~\ref{t:exclude-thirteen}. Using $c=2(b+z)-v$
gives
\[
   -(a+2)=\frac{(b-5)s^2+(b-5+z-v)s+z+8}{2s^2+2s-3}>0 .
\]
Thus $2<b_0/a<5/2$ at the stationary point.

Consider $M=rq+ld$. By \eqref{e:simple-d},
\[
           W_0 M=(W_0\log|q|+b_0+d)M .
\]
On $q=0$ the coefficient tends to $2b_0$, while
$W_0\log|x|$ tends to $a$ along the curve. A
nonzero solution there would have order $2b_0/a$
strictly between four and five, impossible for
a $C^5$ function. Indeed its logarithm divided
by $\log|x|$ tends to that ratio by integration.
Thus $M/q$ is regular and satisfies the same
transport with coefficient $b_0+d$. Its restriction
to $q=0$ vanishes by the same argument with
$b_0/a$. Hence $M/q^2$ extends regularly and is
nonzero at the point, with value $b_0/q_y$ by
restriction to $x=0$. We conclude that $h\ne0$
on $U$ near this point and that $d=0$ along
the zero arc near it.

At a stationary zero with $d\ne0$ we have
$d<0$ since \eqref{e:simple-station} gives
$(s+1)d=3a-2$. By \eqref{e:simple-D}
the adjacent orbit in the zero curve has $\mathcal D$
of fixed strict sign. Its other end cannot have
$d=0$ by the preceding calculation. Yet at both
ends the tangential eigenvalue of $\bar Z$ is
$-\zeta a$, with the sign of $\mathcal D=-\zeta d$.
This is impossible for the two simple endpoints
of a single orbit.

It follows that all stationary zeros of $f$ are
isolated zeros of $\bar Z$ of index $+1$, separated
from $h=0$ in $U$. Thus the remaining zeros of
$\bar Z$ lie in a compact subset of $U$. The closing
argument of Section~\ref{s:forced-circle} now applies
to them. In the absence of a circle of nonzero winding
it extends the line of $\bar Z$ outside the finitely
many stationary zeros of $f$. The orientation cover
of this line extends over the missing points since
there the line is oriented by $\bar Z$ on punctured
disks. The sum of the indices upstairs is nonnegative,
contrary to $\chi(\Sigma)<0$. This proves
Theorem~\ref{t:simple-twist}.
\qed
\contentspart{Stationary points and the transport of twist}
\section{The order of a stationary zero}
\label{s:stationary-order}

The preceding argument extends to arbitrarily high
prescribed orders outside an explicit set of angles.
There are two possible complications at a multiple
zero. Several arcs of the twist could meet, and the
coefficient $h$ could vanish on other arcs ending at
the same point. Both questions reduce to the ratio
of the two eigenvalues of the surface flow.

\begin{theorem}\label{t:stationary-order}
In Theorem~\ref{t:simple-twist} fix $M\ge2$ and
suppose
\begin{equation}\label{e:stationary-exception}
       2(\ell L-h_0)/k\notin\mathbb Z
                 \qquad(1\le\ell\le M-2,\quad\ell\in\mathbb Z),
\end{equation}
where $h_0=s+1$, $k=(2s-1)/(s-1)$.
At sufficiently high finite regularity, if the circle
of nonzero winding is absent, there is a zero of
$\bar Z$ at which all derivatives of $f$ through order
$M$ vanish.
\end{theorem}

There is no restriction on the angle for $M=2$.
For all $M$, \eqref{e:stationary-exception} holds
if $s$ is not quadratic over the rationals.
Indeed $L=sb+sc/(s-1)-z-1$ and equality to a
positive integer in \eqref{e:stationary-exception}
gives a quadratic equation with positive constant term.

We assume that at all stationary zeros the surface
order is at most $M$. Use the notation of
\eqref{e:simple-d}, with $x=y=0$ at such a point.
In calculations at the point we write $a,b_0$ for
the values there.

\subsection{A restriction on the first polynomial}

Take any positive rational weights on $x,y$ for which
$W_0$ has order at least zero as a derivation. Denote
its part of order zero by $W_*$ and the first weighted
polynomial of $q$ by $Q_*$. We use only prescribed
finite orders of this comparison. Clear the
denominators in \eqref{e:simple-d} and take the terms
at the first possible weight. In the field of
fractions they give
\[
       Dd_*=-1+2a-W_*\log Q_*,\qquad
       W_*d_*=d_*(a+b_0-1-C d_*).
\]
Every irreducible factor $R$ of $Q_*$ divides $W_* R$.
Otherwise at a factor of multiplicity $l$ the double
pole in the second equation would require
$l/D=-Cl^2/D^2$. Hence $d_*$ is constant and
$Q_*$ is an eigenfunction of $W_*$. In particular
these conclusions hold for ordinary degree, where
$W_*$ is triangular. For a monomial $x^i y^j$ giving
the eigenvalue $ia+jb_0$, the alternatives are
\begin{equation}\label{e:stationary-rates}
 \begin{aligned}
   (2-i)a-jb_0&=1                       &&(d_*=0),\\
   (C-1-Ci)a-(D+Cj)b_0&=-1              &&(C d_*=a+b_0-1).
 \end{aligned}
\end{equation}
Here $i,j$ are local exponents. The alternatives
together with $ka+h_0 b_0=-L$ give only finitely
many possible pairs $a,b_0$ for $i+j\le M$.
Indeed proportional left sides cannot be consistent
since $L>\max(k,h_0)$. Neither equation allows $a=0$.
For $b_0=0$ they require $i=0$ in the second equation.

We also have, in a sufficiently small neighbourhood,
\begin{equation}\label{e:stationary-bound}
                        |W_0q|\le C_1|q|
\end{equation}
with $C_1$ depending only on the orders and speeds.
In fact the trajectories starting near the stationary
point stay in the coordinate chart for a unit of time
in each direction. We can bound $|l_x|,|r_y|$ there
by the bounds at the point plus one and $|q r_x|$ by
one. On $q\ne0$ the quadratic equation for $d$ bounds
it at the centre of the interval, as in
Section~\ref{s:leading-twist}. This gives the estimate
by continuity.

\subsection{Excluding the vertical direction}

We claim that the line $x=0$ cannot carry a half
orbit of $W_0$ in $q=0$ issuing from the stationary
point. Such an orbit would have some finite transverse
order at most $M$ by the nonzero jet at the point.
Along its continuation by $\bar Z$ the order persists
and $g=0$. On each interval before a crossing of the
area boundary, the orbit is vertical in affine
coordinates. As in Section~\ref{s:vertical-arcs},
$a$ is constant for order at least two, strictly
monotone in $y$ for order one. Both ends have finite
$y$ with $r\to0$.

To justify this last assertion under the present
hypothesis, follow $\bar P$ as long as $\bar Z\ne0$.
At an infinite end in its flow time the endpoint
argument of Section~\ref{s:surface-rays} applies
by monotonicity of $ka$. An interior periodic limit
of $\bar P$ has $l=q=0$ and constant $a,b_0$. The
function $r$ is affine on the lift and is either
nowhere zero or identically zero by periodicity.
The former gives spiralling onto a periodic orbit of
$\bar Z$, excluded in Section~\ref{s:simple-twist}.
The latter gives $b_0=0$, impossible by
\eqref{e:stationary-rates} at a point of least
transverse order on the limit orbit, where $i\ge1$.
The area boundary gives precisely the finite endpoint
already used in Section~\ref{s:simple-twist}.

Thus the order is one since otherwise $r$ would be
affine between its two zeros. With $y$ increasing with
$a$ we again have $b_->0>b_+$. In particular the
initial end is a stationary point. Here $q_x$ on
$x=0$ can tend to zero. Nevertheless $d$ is bounded
on the interval by the quadratic equation
\eqref{e:vertical-ode} and has limiting values at
the ends as there. The initial limit is
$d_-=(a_-+b_--1)/C<0$ since
\[
              W_0\log|q_x|=a-1-Dd
\]
and $a_-<-L/k$. Indeed a strictly negative limit
of the logarithmic derivative would contradict
boundedness of $q_x$ in backward time. In particular
$d<0$ throughout.
There can be no crossing of the area boundary.
Indeed the interval on the other side would have
the same strict sign of $d$, whereas $\zeta$ changes
sign since its reciprocal is the coefficient of $Z$
in $T$ in the original limiting basis. This contradicts
the fixed strict sign of $\mathcal D=-\zeta d$ by
\eqref{e:simple-D}.

Both ends are therefore stationary. At either end
$q_x$ has a finite integer order $n_\pm\ge0$, with
\begin{equation}\label{e:stationary-qx}
                 n_\pm=(a_\pm-1-Dd_\pm)/b_\pm .
\end{equation}
Indeed integration gives this limit for the ratio
of logarithms of $|q_x|$ and the distance in $y$
to the end. There are only finitely many possible
ratios by \eqref{e:stationary-rates} and the two
possible roots for $d_\pm$. Reserve more derivatives
than all the nonnegative ratios.
In particular $d$ is regular up to the initial end
by division in the equation for $q_x$. As before,
for $w=a-a_-$,
\[
 W_0a=-dw,\qquad d=d_-+D_0w+c_0w^C,\qquad
            D_0=2s/(s^2-1),\qquad d_+=0 .
\]
Now $w$ has order $n_-+1$ in $y$, so $c_0=0$ by
irrationality of $(n_-+1)C$, reserving the
corresponding derivatives after division. With
$n=n_-$ we get $d_-=-(n+1)b_-$ and
\[
 b_+=\big(1-(n+1)(1-1/(2s))\big)b_-,\qquad
 a_+=1-\big(1+(n+1)/(2s)\big)b_- .
\]
Thus $n\ge1$ and \eqref{e:stationary-qx} gives
$n_+=(2s+n+1)/(2sn-n-1)$, irrational.
This proves the claim.

\subsection{The possible resonances}

We record an arithmetic consequence of
\eqref{e:stationary-exception}. Suppose $a=-A<0$,
$b_0=-B<0$, $kA+h_0 B=L$, and $nB=2A+1$ for a
positive integer $n$. Thus
\[
                  A=\frac{nL-h_0}{2h_0+nk}>2
\]
by the bound for $n=1$ in Section~\ref{s:simple-twist}.
If $2A/B$ is integral then
\[
            \ell=1/B=n-2A/B\in\mathbb Z,\qquad
                   2A/B=2(\ell L-h_0)/k .
\]
Consequently $\ell>M-2$. In particular for $n\le M$
none of
\begin{equation}\label{e:stationary-nonresonance}
                        iB/A,\qquad 1\le i\le n+1
\end{equation}
is an integer. For $n=1,2$ this follows directly from
$B/A=(2+1/A)/n$. For $n\ge3$ we have $A>4$ since
$L>3h_0+4k$ by $b\ge5$, $c=2(b+z)-v$ and $b>2(v+z)$.
Thus $(n+1)B/A<3$. An integer in
\eqref{e:stationary-nonresonance} would give integral
$2A/B$ and then $\ell=n-2A\ell<M-2$.

Let $j$ be the ordinary order of $q$ at the point.
We show that its first polynomial contains $y^j$.
Suppose otherwise. In the triangular derivation
the eigenvalue then comes from some $i\ge1$, so
$b_0\ne0$. If the first pure power of $y$ has
exponent $n>j$, increase the weight of $x$ from
one until this term first has minimal weight.
The new weight $w$ satisfies $1<w\le n$.
Since $l(0,y)=O(y^{n+1})$, the leading derivation is
$a x\partial_x+b_0 y\partial_y$. The eigenfunction
property at this weight, comparing $y^n$ to a
monomial containing $x$, gives $a=w b_0$. Thus both
eigenvalues are negative. There was no earlier change
of leading term at a weight strictly between $1$ and
$w$, since the same comparison would give that weight
equal to $a/b_0$. Hence the term tied with $y^n$ can
be taken of ordinary degree $j$, say $x^i y^{j-i}$.
The second equation in \eqref{e:stationary-rates}
is impossible for this term since $i\ge1$. With
$A=-a$, $B=-b_0$ we therefore have
\[
                 nB=iA+(j-i)B=2A+1 .
\]
It follows that $i\le2$ and $2A/B$ is integral since
$iw=n-j+i$. But $\ell=n-2w=j-i-(2-i)w\le M-2$,
a contradiction.

It suffices to test pure powers up to a fixed large
order $N$. Otherwise on $x=0$ set $p(y)=q(0,y)$,
so $p=O(y^N)$ and $l(0,y)=\int_0^y p$. By
\eqref{e:stationary-bound} and $r(0,y)\sim b_0y$,
\[
 |p'(y)|\le C_2|p(y)/y|+
                C_3\sup_{|v|\le|y|}|p(v)| ,
\]
where $C_2$ can be fixed using the finite list of
nonzero $b_0$. For $N>C_2$ integrate this inequality
on $|y|\le\rho$. The supremum of $|p(y)/y^N|$
is bounded by itself times $C_2/N+C_3\rho$, so
$p$ vanishes near zero. This gives the excluded
vertical orbit.

We may therefore use $i=0$ in
\eqref{e:stationary-rates}, obtaining
\begin{equation}\label{e:stationary-pure}
\begin{array}{lll}
 \mathrm{I}&
     a=(h_0-jL)/(2h_0+jk),& j b_0=2a-1,\\[2pt]
 \mathrm{II}&
     a=-\dfrac{(D+Cj)L+h_0}{(C-1)h_0+(D+Cj)k},
            & C d_*=a+b_0-1 .
\end{array}
\end{equation}
In both cases $a<0$.
In I, $b_0<0$ and \eqref{e:stationary-nonresonance}
applies with $n=j$. In II the denominator
is positive since $s>1$, and $b_0/a<1$ directly
from \eqref{e:stationary-rates}.

\subsection{The invariant curve through the stationary point}

Take an invariant graph $y=\psi(x)$ tangent to the
eigendirection for $a$. Since $b_0/a$ is not a
positive integer, in $l\psi'=r$ the
successive Taylor coefficients are determined with
divisors $na-b_0$. After a polynomial through degree
$N>b_0/a$ put the remaining term equal to $x^N u$.
The equation becomes
\[
      x u'=-\delta_0 u+x G(x,u),\qquad
                        \delta_0=N-b_0/a>0 .
\]
Here $G$ is regular for bounded $u$ after reserving
the derivatives for division. The integral equation
$u(x)=x\int_0^1 t^{\delta_0}G(tx,u(tx))\,\dd t$
is a contraction on a small interval, and its
iterates converge in each reserved derivative by
successive differentiation. This gives the graph
to any prescribed finite regularity.

In $x,\eta=y-\psi(x)$ we claim
\begin{equation}\label{e:stationary-factor}
                   q=\eta^j e,\qquad e(0,0)\ne0 .
\end{equation}
Indeed the ordinary leading derivation is now
diagonal, so the first polynomial is a multiple of
$\eta^j$. Give $\eta$ increasing weight $w>1$ and
keep $x$ of weight one. The leading derivation stays
diagonal since $W_0\eta$ is divisible by $\eta$.
If a term with lower $\eta$ exponent first ties
$\eta^j$, comparison of eigenvalues gives
$b_0/a=w$. This is impossible in II and in I the
tying term would have an integer power
$(j-m)b_0/a$ of $x$ for some $m<j$, also excluded.
Again it suffices to test any fixed large Taylor
order. For $m<j$, suppose the coefficients below
$\eta^m$ have vanished identically. Write $p_m(x)$
for its coefficient. Dividing \eqref{e:stationary-bound}
by $|\eta|^m$ and taking the limit gives
$|x p_m'|\le C_4 |p_m|$, with $C_4$ bounded in terms
of the orders and speeds. Vanishing through a larger
Taylor order forces $p_m=0$. This proves
\eqref{e:stationary-factor} by induction.

\subsection{Transport between the stationary points}

It follows that $d$ is regular and $d(0)=d_*$.
The stationary zeros are isolated on the zero set of
$f$ since $a<0$. Thus they are finite, and the
argument of Section~\ref{s:simple-twist} gives two
stationary endpoints for each incident orbit, using
the exclusion of spiralling at finite order.

In case I put $M_0=rq+ld$. Its transport is
\[
           W_0 M_0=(W_0\log|q|+r_y+d) M_0 .
\]
It is divisible by $\eta^{j+1}$. Indeed if the
lower coefficients vanish, its coefficient of
$\eta^m$, $0\le m\le j$, satisfies along the graph
a linear transport with coefficient tending to
$(j+1-m)b_0$. A nonzero solution on either side
would have order $(j+1-m)b_0/a$ in $x$, impossible
by \eqref{e:stationary-nonresonance}.
The quotient at the point equals
$b_0 e(0,0)$ by taking $x=0$, since $l(0,y)=O(y^{j+1})$.
Thus $h\ne0$ in $U$ near the point, and $d=0$ along
the arc near it.

In case II, $d_*<0$ since the equations give
$(D+Cj)d_*=(j+2)a-(j+1)$.
Consequently $\mathcal D=-\zeta d$ has fixed strict sign
on each incident orbit by \eqref{e:simple-D}. Its other
end must also be of type II, but again the tangential
eigenvalue $-\zeta a$ would have the sign of $\mathcal D$
at both ends. Thus only I occurs. All stationary
zeros are isolated zeros of $\bar Z$ of index $+1$
with $h=0$ excluded nearby in $U$. The same index
argument as in Theorem~\ref{t:simple-twist} now
forces the circle. This proves
Theorem~\ref{t:stationary-order}.
\qed
\section{A stationary curve and its neighbourhood}
\label{s:stationary-curve}

At high order the obstruction in
Theorem~\ref{t:stationary-order} occurs on a much
smaller part of the stationary set. The linearization
has to approach a zero eigenvalue. At the exact
degeneracy the stationary point belongs to a curve
on which the projected direction extends by division.

Use the setting of Section~\ref{s:forced-circle}.
At a stationary zero of $f$ take $a=l_x$, $b_0=r_y$
in the affine chart of \eqref{e:simple-d}. These are
well defined since chart changes act separately and
affinely in $x,y$. They are the eigenvalues of the
surface flow normalized to $W_0$, as $q=l_y=0$.

\begin{theorem}\label{t:stationary-curve}
Suppose $\mathcal Q(H)<0$ and $s$ satisfies no nonzero
rational polynomial of degree at most three.
\begin{enumerate}
\item Given $\varepsilon>0$ and $M\ge1$, at sufficiently
high finite regularity either there is a regular circle
in $U$ with nonzero winding as in
Theorem~\ref{t:tangent-circle}, or there is a stationary
zero of $f$ where
\[
              0<|b_0|<\varepsilon,\qquad j^M f=0 .
\]
\item For $C^\infty$ data the circle exists.
In particular $v\ne z$ and the arithmetic restrictions
\eqref{e:tangent-interval}--\eqref{e:tangent-discriminant}
hold.
\end{enumerate}
\end{theorem}

\subsection{Away from the zero eigenvalue}

First consider $|b_0|\ge\varepsilon$. The order of
$q$ at a stationary zero is bounded in terms of
$\varepsilon$, the speeds and the orders at $A$.
To see this without assuming bounds on the
linearization, put $\Lambda=1+|a|+|b_0|$ at the
point. We have $\Lambda/|b_0|$ bounded by the
relation $ka+h_0 b_0=-L$. Locally,
\begin{equation}\label{e:stationary-scale-bound}
                       |W_0 q|\le C_5\Lambda |q| .
\end{equation}
Indeed the proof of \eqref{e:stationary-bound} works
on dividing $W_0$ and $d$ by $\Lambda$, using
$|q r_x|\le1$ near the point. The constant $C_5$
depends only on $s$.

If $q$ vanishes through sufficiently high order,
apply the integral estimate on $x=0$ in
Section~\ref{s:stationary-order}. By
\eqref{e:stationary-scale-bound} we can take
$C_2=2C_5\Lambda/|b_0|$ there. It follows that
$q=l=0$ all along $x=0$ near the point.
Divide \eqref{e:stationary-scale-bound} by $|x|$
and pass to the line. For $p=q_x(0,y)$ we get
\[
           |r p'+l_x p|\le C_5\Lambda |p|.
\]
The same estimate thus gives $p=0$ there.

This is impossible. On the resulting vertical
half orbit of $W_0$ the identities $g=f=0$ and
$\dd f=0$ persist by \eqref{e:circle-bracket}
and \eqref{e:eight-ode}. Hence $l_x$ and $r_y$ stay
constant along the orbit in the affine component.
The affine function $r$ starts at zero with nonzero
slope. It cannot end at another stationary point.
Along an infinite end in the flow time of $\bar P$,
the endpoint calculation of Section~\ref{s:surface-rays}
applies with $P_0=ka$ constant. It gives a finite end
in $y$ with $r\to0$, again impossible. This proves
the bound on the order.

\subsection{At the zero eigenvalue}

Suppose $b_0=0$, so $a=-L/k<-2$. We show that $q$
vanishes on a full neighbourhood. The angle condition
gives
\begin{equation}\label{e:stationary-degeneracy}
                        (C-1)L\ne k
\end{equation}
since equality gives a cubic equation on multiplication
by $s-1$. Thus \eqref{e:stationary-rates} has no
solution in nonnegative integers at this point.
In particular the second jet of $q$ vanishes.

On $x=0$ put
\[
  E_0(y)=\max\big\{|q(0,y)|^{1/2},|\dd q(0,y)|\big\}.
\]
If $E_0$ does not vanish on any interval about zero,
take $y_i\to0$ at which
$\rho_i=E_0(y_i)>0$ is maximal between $0$ and $y_i$.
Then
\[
       |l(0,y_i)|\le |y_i|\rho_i^2,\qquad
       |r(0,y_i)|\lesssim |y_i|^2\rho_i .
\]
For the second inequality use $r_y(0,0)=0$ and
$r_{yy}=-(k/h_0)q_x$.
Set $x=\rho_i X$, $y=y_i+\rho_i Y$. In the new
coordinates the fields $W_0$ converge on compact
sets to
\[
                 W_*=aX\partial_X+r_x(0,0)X\partial_Y .
\]
Since $\nabla^2 q(0,0)=0$, a subsequence of $q/\rho_i^2$
converges with two derivatives to a nonzero affine
polynomial $Q_*$. Pass to \eqref{e:simple-d} off its
zeros. As in Section~\ref{s:stationary-order},
$W_*\log Q_*$ is constant by comparison at a double
pole. Its only possible values are zero and $a$.
These would give \eqref{e:stationary-rates} with
$i=0$ or $1$, a contradiction.

Hence $q=q_x=0$ along an interval in $x=0$.
There $l=r=0$ and $l_x=a$, $r_y=0$. The second jet
of $q$ vanishes at every point of this interval by the
same order calculation. In particular $q=O(x^3)$.
Every nearby forward trajectory converges to a point
of the interval, since $W_0\log|x|=a+O(x)$ and
$r=O(x)$. If $q$ were nonzero on one of them, $d$
would be bounded and converge to $0$ or $(a-1)/C$
by \eqref{e:simple-d}. Accordingly $W_0\log|q|$
would tend to one of
\[
                 2a-1,\qquad 2a-1-D(a-1)/C .
\]
Both are greater than $3a$, contradicting the
bound $O(x^3)$. This proves the local vanishing.

\subsection{Extending the line}

The set of stationary zeros with $b_0=0$ is compact.
Locally it is exactly the curve $x=0$ just obtained.
The field $\bar Z/x$ is regular and nonzero across the
curve since $a<0$, so the line extends there. By the
local vanishing these curves have neighbourhoods
disjoint from $U$.

If the first assertion failed, all remaining stationary
zeros would have bounded order, at most the larger
of $M$ and the bound for $|b_0|\ge\varepsilon$.
Apply the proof of Theorem~\ref{t:stationary-order}
with this larger bound. No arc of finite transverse
order or of $h=0$ in $U$ can approach the stationary
curves, since $f$ vanishes on their neighbourhoods.
The proof therefore applies unchanged to the remaining
stationary zeros. It gives the index contradiction
on using the extended line across the curves.

For smooth data, absence of the circle would now give
stationary zeros with nonzero $b_0$ tending to zero.
A limit point is on one of the stationary curves,
where every nearby stationary point has $b_0=0$.
This proves Theorem~\ref{t:stationary-curve}.
\qed
\section{A second dilation at a stationary point}
\label{s:stationary-dilation}

The small eigenvalue in Theorem~\ref{t:stationary-curve}
permits a second dilation at a point, with a different
change of orders from the dilation along a circle.
The coefficient lost by the first twist is recovered
as a single real power along one of the two original
directions. This gives an arithmetic alternative at
finite regularity.

\begin{theorem}\label{t:stationary-dilation}
Use the hypotheses of Theorem~\ref{t:stationary-curve}.
At sufficiently high finite regularity, if there is
no regular circle in $U$ with nonzero winding, there
is an integer $1\le n<b$ for which
\begin{equation}\label{e:stationary-strip}
  \begin{aligned}
    q_n(lB+mW)&=zl^2-(b+z-v-n)lm+bm^2 ,\\
    q_n(W+lB)&\ge0\quad(l\in\mathbb Z),\\
    0&<(b+z-v-n)^2-4bz\le z^2 .
  \end{aligned}
\end{equation}
At $O$ the form $q_n$ is nonpositive on all three
vectors and strictly negative on at least two.
\end{theorem}

For example let $v=z$. The circle is excluded by
Theorem~\ref{t:tangent-circle}. Thus
\begin{equation}\label{e:stationary-equal}
                        z\ge2,\qquad b>4z+1+4\sqrt z .
\end{equation}
Indeed $d=b-4z$ is positive and odd, and
$q_n(W+2B)\ge0$ gives $2n\ge d+1$. The discriminant
is decreasing in $n<b$ and at $(d+1)/2$ equals
$(d-1)^2/4-4z$. For $z=1$ the discriminant would
be one and $b$ a product of consecutive integers,
contrary to parity.

\subsection{A graph in the first contracting direction}

Suppose the assertion fails for increasing regularity,
keeping the speeds, orders and paths fixed. By
Theorem~\ref{t:stationary-curve} we may take points
where $b_0\to0$ and the vanishing order of $f$ tends
to infinity. Work with the Taylor series at these
points over the ordered field of sequences as in
Section~\ref{s:eleven}. In particular a sequence
with nonzero real limit represents a nonzero element.
We use powers of a variable $r$ near one by their
Taylor series there.

Take the affine coordinates of
\eqref{e:leading-riccati}, centred at the points,
and use the normal coordinate $t e^{-J}$ of
\eqref{e:ray-coordinate}, again denoted by $t$.
The volume is $\dd t\wedge\dd x\wedge\dd y$ up to
orientation. Remove the three powers
$t^{j-c},t^{j-b},t^{j-z}$ from the actual rows at $A$
in the order $E_1,W,B$. The remaining rows are regular
and at $t=0$, in the log basis and up to units, are
\[
 \dd x+l\,\dd\log t,\qquad
 \dd y+r_0\,\dd\log t,\qquad \dd\log t .
\]
Here $r_0$ denotes the second component of $W_0$.
We have $l_y=0$ as a formal identity, and
\[
         l(0,y)=0,\qquad l_x(0,y)=a,\qquad
                     r_0(0,y)=b_0y ,
\]
by $ka+h_0 b_0=-L$. In particular $a\to-L/k$.
We have $L/k>b$ by substitution of $c=2(b+z)-v$.

Divide the first remaining row by its $\dd x$
coefficient. On a graph $x=S(t,y)$ write its
restriction as $A_0\,\dd\log t+B_0\,\dd y$.
Starting with the zero graph, add $t^i S_i(y)$
successively through $i=b$. At order $i$ this adds
\[
                  (i+a)S_i\,\dd\log t+S_i'\,\dd y .
\]
Choose $S_i$ to remove the first coefficient.
Stop at the first $i=n$ for which the second coefficient
$B_n(y)$ at that order is nonzero. If no such order
occurs take $n=b$ with $B_n=0$.

Make the substitution
\[
         t=\epsilon r,\qquad x=S(t,y)+\epsilon^n X .
\]
The limiting rows after division by the powers
$\epsilon^{j-c+n},\epsilon^{j-b},\epsilon^{j-z}$
are up to units
\begin{equation}\label{e:stationary-rows}
 \dd X+aX\,\dd\log r+r^n B_n(y)\,\dd y,\qquad
 \dd y+b_0y\,\dd\log r,\qquad \dd\log r .
\end{equation}
The volume has power $1+n$. Thus the exterior orders
for the dilation are $c-n,b,z$ at $A$. By
\eqref{e:surface-weights} the resulting powers are
$q_n$ on the whole tree. Here and below the remaining
fields are regular by signed continuation from the
invertible limiting rows.

At $O$ a positive power would give zero in the original
coordinates and a zero power gives a vector along
$\partial_y$ at the point. This proves the stated
signs. As in Section~\ref{s:tangent-circle}, all three
vectors at $O$ lie up to signs in the positive $B,W$
quadrant by negativity of $\mathcal Q$. Hence
\[
                         b+z-v-n>2\sqrt{bz}.
\]
In particular $n<b$ and $B_n\ne0$.

\subsection{One sequence of moments}

Set
\[
      X'=r^a X,\qquad Y=r^{b_0}y,\qquad
              R=r^\kappa,\qquad \kappa=1-a-b_0 .
\]
The volume has constant density in these coordinates.
Multiply the first form of \eqref{e:stationary-rows}
by $r^a$. It is $\dd X'$ plus a form on the $Y,R$
plane. Its differential is
\[
       (n+a)r^{a+n-b_0} B_n(r^{-b_0}Y)
                             \,\dd\log r\wedge\dd Y .
\]
By a translation of $X'$ and changes of row lengths
we can therefore use the rows
\begin{equation}\label{e:stationary-power}
                 \dd\chi+\Phi\,\dd Y,\qquad \dd Y,\qquad
                 \dd R .
\end{equation}
Write $j_0$ for the order of $B_n$ in its variable.
The first term of $\Phi_R$ in $Y$ is a nonzero
constant times
\[
       Y^{j_0} R^p,\qquad
              p=\frac{a+n-(j_0+1)b_0}{1-a-b_0}-1 .
\]
The changes of lengths multiply the continued exterior
fields by units, by \eqref{e:row-reflection}.

Suppose $q_n(W+lB)<0$ for some $l\ge1$. Only
$l\le b+z$ need be considered. In the limiting rows
the field $X_{W+lB}$ must annihilate $y$, since its
original $y$ component is bounded and $y$ did not
change in the dilation. This is an identity of
series. Thus for the rows \eqref{e:stationary-power}
it annihilates $Y R^{-b_0/\kappa}$. We may use just
the first term of $\Phi_R$ in this identity. Indeed
put $Y=\eta \widehat Y$ and
$\chi=\eta^{j_0+1}\widehat\chi$, then remove the row
and volume powers of $\eta$ and set $\eta=0$ by signed
continuation. Here the integration constant in $\Phi$
can be chosen zero at $R=1$. A further constant
rescaling of $\widehat\chi$ normalizes the coefficient
to one. We use volume of density one after constant
changes of density, which leave the directions
unchanged at fixed speeds.

Drop hats and pass to real limits of the numerical
parameters. This step uses only fixed finite coefficients
after normalization, which depend regularly on
$a,b_0$ near their limits. We obtain
\[
    \Phi_R=Y^{j_0}R^{p_0},\qquad
     p_0=-2+\frac{n+1}{1+L/k}\in(-2,-1),\qquad
                    X_{W+lB}Y=0 .
\]

Apply \eqref{e:hankel} along the sequence retaining
$B$, with $\rho=1-2/s$, $\delta_0=2-\rho=1+2/s$.
Since the retained field is along $\partial_R$, the
row in \eqref{e:orbit-shift} vanishes on $\partial_\chi$
by $X_{W+lB}Y=0$. Its determinant has size $l$ with
entries, up to geometric factors,
\[
        \frac{\partial_R^{i+j+1}\Phi_R}{(\delta_0)_{i+j+1}}
                 \qquad (0\le i,j<l).
\]
It cannot vanish. In fact, writing $A_0=-p_0$ and
$B_*= \delta_0$, the numerical determinant reduces
after row and column scalings to
\[
                \det\left(
                  \frac{(A_0+1)_{i+j}}{(B_*+1)_{i+j}}
                                      \right)_{0\le i,j<l}.
\]
Here $(a)_m=a(a+1)\cdots(a+m-1)$. Multiply row $i$
by $(B_*+1)_{i+l-1}/(A_0+1)_i$. The columns are
the values at $x=i$ of the polynomials
\[
          (x+A_0+1)_j(x+B_*+1+j)_{l-1-j}.
\]
Evaluation at $x=-A_0-1-i$ gives a triangular matrix
with diagonal $(-1)^i i!\,(B_*-A_0)_{l-1-i}$.
This is nonzero since
\[
     B_*-A_0=-1+2/s+(n+1)/(1+L/k)>-1 .
\]
Equality to zero would require
$(s-2)L=(sn+2)k$, excluded by the angle hypothesis.
Thus the polynomials form a basis and the original
evaluation matrix is invertible.

This proves $q_n(W+lB)\ge0$. It holds automatically
for $l\le0$, and testing the nearest integer to
$(b+z-v-n)/(2z)$ gives the upper bound on the
discriminant in \eqref{e:stationary-strip}.
This proves Theorem~\ref{t:stationary-dilation}.
\qed
\section{The first coefficient in the stationary dilation}
\label{s:stationary-power}

The power in the proof of
Theorem~\ref{t:stationary-dilation} arose by taking
the first term in $Y$ of a function of two variables.
We show that its $Y$ exponent must be zero. This
requires following a path with arbitrary changes of
retained direction. On a single product of powers
the computation can be made in a constant frame.

\begin{proposition}\label{p:stationary-unit}
In the sequence calculation of
Section~\ref{s:stationary-dilation}, $B_n(0)\ne0$.
Consequently, given $N\ge0$, for some $\varepsilon>0$ and
integer $M$, at sufficiently high finite regularity,
every stationary zero with $|b_0|<\varepsilon$ and
$j^M f=0$ admits an $n$ as in
Theorem~\ref{t:stationary-dilation} such that
\[
     B_n(0)\ne0,\qquad
         \partial_y^l B_i(0)=0\quad(1\le i<n,\ 0\le l\le N)
\]
in the graph construction.
\end{proposition}

The dilation in Section~\ref{s:stationary-dilation}
only needs points with $b_0\to0$ and vanishing order
tending to infinity. Each indicated derivative of
$B_i$ uses only a finite number of derivatives of the
actual rows at $A$. We can continue the recursion for $S_i$
even when a $B_i$ is nonzero, since $S_i$ is chosen
using only the coefficient of $\dd\log t$. A failure
for $\varepsilon$ tending to zero and $M$ and the
regularity tending to infinity would therefore give
a failure in the sequence calculation.

\subsection{Two constant covectors}

Consider the model \eqref{e:stationary-power} with
\[
       \Phi_R=R^p Y^j,\qquad -2<p<-1,\quad j>0,
                    \qquad 1+2/s+p\ne0 .
\]
We calculate on $R,Y>0$, taking
$\Phi=R^{p+1}Y^j/(p+1)$. Write $U_1=\log R$,
$U_2=\log Y$, $M_0=R^{p+1}Y^{j+1}$, and use the
basis of forms
\[
             e^0=\dd\chi/M_0,\qquad
             e^1=\dd\log M_0,\qquad e^2=\dd\log(RY).
\]
Write $e_i$ for its dual vectors. At every regular
step we can take the three rows constant in this
basis. Indeed $\dd e^0=e^0\wedge e^1$, the other
two forms are closed and the volume has density a
constant times $M_0 RY$ in this basis.

For the active row
$\theta_i=a_i e^0+b_i e^1+c_i e^2$
the twist is nonzero exactly when $a_i c_i\ne0$.
In \eqref{e:row-reflection}, $\dd\log|\lambda|=e^1+e^2$.
Thus the components of $v$ are constant and
\begin{equation}\label{e:stationary-constant}
                       e^1(v)=e^2(v)=-2\nu_i/c_i .
\end{equation}
For example wedge
$\dd\theta_i+\frac12(e^1+e^2)\wedge\theta_i$
with $e^1$ and divide by $-\theta_i\wedge\dd\theta_i$,
then multiply by $4\nu_i$.

Let $S=\sum\nu_i$ and let $K$ be the operator whose
left eigenvectors are the three rows with eigenvalues
$\nu_i-S$, the squares of the corresponding speeds.
Under reflection,
\[
                  K'=K+v\otimes\theta_i,\qquad
                           S'=S+2\nu_i .
\]
Consequently $\omega=e^2-e^1$ and $\omega K$ are both fixed.
In the initial rows
\[
          \omega=-p\,\dd U_1-j\,\dd U_2,\qquad
          \omega K=-ps^2\,\dd U_1-j\,\dd U_2
                     =\Theta \omega +\ell e^1 ,
\]
where
\[
   \Theta=\frac{j(p+1)-p(j+1)s^2}{j-p},\qquad
   \ell=\frac{pj(1-s^2)}{j-p}\ne0 .
\]

Use $(e^0,\omega,\ell e^1)$ as a basis and write the
last two rows of $K$ as
\[
                 (0,\Theta,1),\qquad (D_0,E_0,F_0).
\]
Initially $D_0=0$ since the first vector is along
$\partial_\chi$, and
$E_0=-(s^2-\Theta)(1-\Theta)$ by the other two
eigenvalues. The second vector in the new dual basis
is $e_2$. Hence by
\eqref{e:stationary-constant}
\[
         D_0'=D_0-2\nu_i\ell\,a_i/c_i,\qquad
         E_0'=E_0-2\nu_i\ell .
\]
In particular $E_0+S\ell$ is conserved and after the
first reflection $D_0\ne0$.

\subsection{The test on a single edge}

If $D_0\ne0$, a right eigenvector at speed $x$
has nonzero second entry. On normalizing this
entry to one, the third and first entries are
\[
         t_x=x^2-\Theta,\qquad
         r_x=\frac{t_x^2+(\Theta-F_0)t_x-E_0}{D_0}.
\]
In particular any two exterior fields project
independently to $Y,R$. If the two retained speeds
are $x,y$, the active row kills both vectors.
It follows that $a_i\ne0$ and
\[
                     c_i/a_i=(t_x t_y+E_0)/D_0 .
\]
Indeed the line joining $(t_x,r_x)$ and $(t_y,r_y)$
has intercept $-(t_x t_y+E_0)/D_0$. The condition
for the next step to be regular is now $t_x t_y+E_0\ne0$.
When it holds,
\[
                 D_0'=D_0\frac{t_x t_y+E_0'}{t_x t_y+E_0}.
\]

Consider the edge replacing $|x-y|$ by $x+y$.
On its two sides $S=-x^2\pm xy-y^2$, respectively.
The two expressions in the denominator and numerator
of this ratio, multiplied by $j-p$, are therefore
\begin{equation}\label{e:stationary-edge-test}
 \begin{aligned}
      C_\pm(x,y)={}&j(x^2-1)(y^2-1)
                 -p(x^2-s^2)(y^2-s^2)\\
           &{}+pj(s^2-1)(\pm xy-s).
 \end{aligned}
\end{equation}
This uses $E_0+S\ell$ evaluated at the initial
pair with $S=-s^2+s-1$.

All these tests are nonzero on the branch through
$(B,V)$ after the first reflection. Indeed while
retaining $B$ take $x=s$, $y=1+m s$ with $m\ge1$.
Then $C_->0$ and
\[
          C_+=j(s^2-1)(y-1)(y+1+ps)
\]
is nonzero by $p>-2$ and $1+2/s+p\ne0$.
After leaving this sequence the speeds are both at
least $s+1$ and the larger is at least $2s+1$.
Again $C_->0$, and $C_+>0$ since
\[
                (x^2-1)(y^2-1)>2(s^2-1)(xy-s).
\]
Indeed the ratio of the left side to $xy-s$
increases in both variables in this range and the
inequality holds at $s+1,2s+1$. Thus every vertex
on this branch is regular and every pair of exterior
fields there projects independently.

\subsection{Application at the stationary point}

Suppose $j_0>0$ in Section~\ref{s:stationary-dilation}.
Use the same dilation in $Y,\chi$ and passage to
real limits there, with $j=j_0$ and $p=p_0$.
At least two exterior fields at $O$ have strictly
negative $q_n$. Consequently both of the corresponding
fields in this model annihilate $Y$, exactly as
for the single field in the moment calculation.
But the two roots of $q_n(lB+W)$ in $l$ are
strictly greater than one. Indeed the minimum is
at $l>\sqrt{b/z}>1$ and the value at one is $v+n$.
Thus $O$ lies on the branch through $(B,V)$.
This contradicts independence of the two projections
and proves Proposition~\ref{p:stationary-unit}.
\qed
\section{Transport of the moments near a stationary point}
\label{s:stationary-transport}

At the centre of the stationary dilation the twist is
a single power in the orbit coordinate. Its moments
have full rank at every prescribed finite size.
Nearby, the first moment may already be nonzero at the
surface. We show that this saves a whole normal order
$n$ in the bound on each successive exterior field.

\begin{theorem}\label{t:stationary-transport}
In Theorem~\ref{t:stationary-dilation} the integer
$n$ can be taken to satisfy
\begin{equation}\label{e:stationary-depth}
       \mathcal Q(W+mB)+(m-1)n\ge0
                               \qquad(m\in\mathbb Z).
\end{equation}
Consequently in the absence of the circle,
\begin{equation}\label{e:stationary-gap}
 \begin{gathered}
     d_*=b-2(v+z)\le n<z/4,\qquad (v-z)^2>4zd_*,\\
     0<(b+z-v-n)^2-4bz\le z^2-4zn .
 \end{gathered}
\end{equation}
\end{theorem}

Indeed take $m=2$ and the nearest integer to
$(b+z-v-n)/(2z)$. The expression in
\eqref{e:stationary-depth} equals $q_n(W+mB)-n$.
Also $0<b+z-v-n\le v+3z$, giving the gap between
$v$ and $z$. In particular $v=z$ is excluded at
finite regularity by Theorem~\ref{t:tangent-circle},
and $z\le4$ forces the circle.

\subsection{An order bound for a moment determinant}

Consider \eqref{e:hankel} in straightened volume
coordinates with a parameter $\epsilon$. Denote its
projective series by $F$ and its orbit derivative
by a prime. Use $g_i=f_{i+1}$ and the shifted moments
$h_i=g_{i+1}$. Their recurrence reads
\begin{equation}\label{e:shifted-moment-evolution}
 h_i'=(a_*-i)h_{i+1}+b_* h_i+
                  c_*\sum_{l+j=i-1}h_l h_j ,
\end{equation}
where $a_*=\rho-3$, $c_*=-\rho\kappa$ and
$b_*=2c_*g_0$, with $\kappa$ as in
Section~\ref{s:lasttest}. Assume $a_*<0$. In the next
proposition all orders are in $\epsilon$, with the
orbit variable varying in an open interval.

\begin{proposition}\label{p:moment-order}
Let $m,n\ge1$ and $d=(n+1)m$. Suppose the Hankel
determinant of size $d+1$ of the sequence
$[\epsilon^n]h_i$ is nonzero throughout the interval
in one transverse basis. In another transverse basis
of the same area suppose $h_0$ has order zero throughout.
Then in this second basis on some open subinterval
\[
       \operatorname{ord}_\epsilon
        \det(h_{i+j})_{0\le i,j<m}\le(m-1)n .
\]
The bases use constant transverse changes along each
orbit, regular in $\epsilon$, with $A\ne0$ in both
at $\epsilon=0$. Sufficiently high finite regularity
depending on $m,n$ suffices.
\end{proposition}

\begin{proof}
Use the second basis. Put $\ell(x^i)=h_i$,
$\langle P,Q\rangle=\ell(PQ)$ and
\[
 \nabla P=P'-x^2\partial_x P+
              c_*\ell_y\!\left(\frac{P(x)-P(y)}{x-y}\right)
\]
on polynomials with variable coefficients. Then
\[
 \langle P,Q\rangle'=\langle\nabla P,Q\rangle+
      \langle P,\nabla Q\rangle+
                 \langle(a_* x+b_*)P,Q\rangle
\]
by \eqref{e:shifted-moment-evolution}.
Suppose $P_k$ is monic of degree $k$, regular in
$\epsilon$ and orthogonal to all lower powers.
If $N_k=\langle P_k,P_k\rangle$ has order at least
$p$ on an interval, so does every $\ell(P_k x^j)$
through any prescribed finite range. Indeed,
\[
 \langle x^jP_k,P_k\rangle'
       =(a_*-2k-j)\langle x^{j+1}P_k,P_k\rangle
                          +\ell(P_k R),\qquad \deg R\le k+j .
\]
After removing the leading powers in $\nabla$ all
remaining terms have this degree bound. Induct from
$j=0$, using monicity and $a_*-2k-j\ne0$.

Construct the monic orthogonal polynomials in increasing
degree, starting with $P_0=1$. At each step up to $m-1$
shrink to a subinterval where $N_k$ has constant order
at most $n$ with nonvanishing leading coefficient, unless
it vanishes through order $n$ on the interval.
All divisions $\ell(P_k x^j)/N_k$ needed for the next
steps are regular by the preceding calculation.
The product of the norms gives the required determinant
bound if the construction reaches $m-1$ with all these
orders at most $n$, since $N_0$ has order zero.

Otherwise for some $k<m$ the moments annihilate $P_k$
through order $n$. With $T=w^kP_k(1/w)$ and
$H=\sum h_iw^i$ this gives
\[
        TH=P \pmod{(\epsilon^{n+1},w^{2d+1})},
                                              \qquad \deg P<k .
\]
Thus $F=f_0+w f_1+w^2 H$ has numerator and denominator
of degree at most $k+1$ to these orders, with two extra
powers of $w$ in the accuracy for $F$. Changing back to
the first basis acts on $F$ by a fractional linear map.
Indeed \eqref{e:hankel} uses the projective coordinate
of the first row, and the substitution in
\[
    w(\partial_r+\partial_w)F
                  =\rho(F-f_0)(1-\kappa(F-f_0))
\]
preserves this equation with the transformed row
coefficients. The determinant $J$ is unchanged.
In the first basis the denominator is still a unit
at $w=\epsilon=0$ by $A\ne0$. Subtract the new
$f_0+w f_1$ and divide by $w^2$. The resulting $H$
has numerator of degree at most $k$ and denominator
of degree at most $k+1$. Taking $[\epsilon^n]$
gives a numerator of degree at most $d-1$ and
denominator of degree at most $d$ through degree $2d$
in $w$. This forces the Hankel determinant of size
$d+1$ to vanish, a contradiction.

All recursions here use only finite Taylor orders.
For instance it suffices to propagate the bounds for
$\ell(P_k x^j)$ up to $j=2d+m$, reserving derivatives
at each stage also for division by at most $n$ powers
of $\epsilon$.
\end{proof}

\subsection{The moments through the stationary point}

Suppose the winding circle is absent. Choose a
stationary zero as in Theorem~\ref{t:stationary-curve}
with $0<|b_0|$ sufficiently small and vanishing jet
of $f$ of sufficiently high prescribed order. Take
$n$ from Proposition~\ref{p:stationary-unit}.
We use the coordinates of
Section~\ref{s:stationary-dilation} with origin at
this point. Put $X_B=t^z Z_t$ in the log basis and
write
\[
    L_0=Z_t/(Z_t\log t)=T+A\partial_x+B_0\partial_y,
           \qquad L_0|_{t=0}=T-W_0 .
\]
There is a polynomial curve $x=x(t)$, $y=y(t)$
from the point following $L_0$ to degree $n$ in $t$.
Indeed the equations $Tx=A$, $Ty=B_0$ at
degree $i$ have a triangular matrix with diagonal
$i+a,i+b_0$, both nonzero for $1\le i\le n<b$ as
$a$ is close to $-L/k<-b$.

The first normalized row, with its power of $t$
removed and coefficient of $\dd x$ made one, has
twist of order $n$ along this curve, measured in
$\dd\log t\wedge\dd x\wedge\dd y$. To see this, put
$w=x-S(t,y)$ with the graph of
Proposition~\ref{p:stationary-unit} and write the row
as $\dd w+\widetilde A\,\dd\log t+\widetilde B\,\dd y$.
On $w=0$, $\widetilde A$ vanishes through degree $n$
in $t$ to any required finite jet in $y$, and
$\widetilde B$ has coefficients $B_i(y)$.
Since the row annihilates $L_0$, the curve satisfies
$w=O(t^n)$ by the same triangular recursion using
the vanishing jets for $i<n$. The twist up to sign is
\[
       T\widetilde B-\partial_y\widetilde A+
       \widetilde B\partial_w\widetilde A-
       \widetilde A\partial_w\widetilde B ,
\]
with $T$ taken at fixed $w,y$. At $w=0$, $y=y(t)$
the coefficient at degree $n$ is $(n+a)B_n(0)\ne0$
and all lower ones vanish. The displacement $O(t^n)$
in $w$ leaves this unchanged because the surface
twist has vanishing first jet.

Set $t=\epsilon r$ near $r=1$, dividing the volume
and velocity densities by $\epsilon$ and the rows by
their powers of $\epsilon$ as in
Corollary~\ref{c:surface-orders}. Straighten the
retained field of $B$ in volume coordinates, using
the transverse labels $x-x(\epsilon),y-y(\epsilon)$
at $r=1$. On the orbit with both labels zero the
curve just constructed agrees with the orbit through
order $n$ in $\epsilon$. In the leading flow at the
centre the transverse area scales by $r^{-a-b_0}$,
by the linearization of $W_0$. Thus the volume
coordinate along the orbit is affine in $r^\kappa$,
$\kappa=1-a-b_0$. The orbit derivative of
\eqref{e:hankel} at $\epsilon=0$ is a constant
multiple of differentiation in $R=r^\kappa$ since
the speed of $B$ is constant.

The first normalized row on the first transported
transverse vector is $r^{-a}$ at $\epsilon=0$ by
triangularity. The derivative of its projective
coordinate along the volume coordinate is up to
sign the twist in volume coordinates divided by
the square of this component. Its first term in
$\epsilon$ is therefore a nonzero constant times
\[
          \epsilon^n r^{n+2a-1}=\epsilon^n R^p,
                      \qquad p=(n+2a-1)/\kappa .
\]
The factor $r^{-1}$ comes from $\dd\log r$ in the
twist. Consequently all moments $g_i$ vanish through
order $n-1$ in $\epsilon$ on this orbit. Here
$\rho=1-2/s$, so $a_*<0$. The nonlinear
terms do not enter at order $n$, so at $r=1$ the
shifted moments $[\epsilon^n] h_i$ are, up to common
and geometric factors,
\[
                \frac{(-p)_{i+1}}{(1+2/s)_{i+1}} .
\]
Their Hankel determinants are nonzero through every
required finite size by the calculation of
Section~\ref{s:stationary-dilation}, since $p$ is
close to $-2+(n+1)/(1+L/k)$. This nonvanishing
persists on nearby orbits near $r=1$.

\subsection{A transverse vector on a nearby orbit}

We need points arbitrarily near the centre with
$f\ne0$, $h\ne0$ and $l\ne0$, using
\eqref{e:simple-h}. Consider the curve $l=0$,
regular since $a<0$. Off the centre on this curve
the second component of $W_0$ is nonzero since
$b_0\ne0$. Where $q=l_y\ne0$ we therefore have
$h\ne0$ and can move slightly to make $l\ne0$.

If $q=0$ throughout the curve near the centre, it
is vertical and carries two half orbits. On either
one $q_x\ne0$ away from the centre. Otherwise
the first jet of $f$ vanishes along the orbit by
\eqref{e:eight-ode}, giving the impossible affine
function with nonzero slope in the first subsection
of Section~\ref{s:stationary-curve}.
Denote the second component of $W_0$ by $r_0$.
As in Section~\ref{s:stationary-order}, along the
vertical orbit in the affine component we have
\[
                  r_0 q_x=d(a_--l_x),\qquad d<0
\]
for a constant $a_-<0$, with $d$ extended by division.
Indeed orient the vertical coordinate so $q_x>0$.
Both ends are finite with $r_0\to0$. The possibility
of an interior periodic limit with $r_0$ nowhere zero
is excluded by Proposition~\ref{p:twist-spiral}.
If $r_0$ vanishes identically on a periodic limit,
that orbit has $b_0=0$ and so a neighbourhood disjoint
from $U$ by Section~\ref{s:stationary-curve}.
Strict concavity of $r_0$ now gives a stationary
initial end with positive slope, $l_x\to a_-<-L/k$.
Thus $d_-<0$ by $W_0\log|q_x|=l_x-1-Dd$ and
boundedness of $q_x$ there. The identity follows
by integrating $W_0((W_0 l_x)/d)=-W_0 l_x$.
In particular on the vertical orbit
\[
          \partial_x(r_0q+ld)=r_0 q_x+l_x d=a_- d\ne0 .
\]
This again gives the required nearby points.

Take the orbit with transverse labels given by
such a point at $\epsilon=0$. For the second basis
in Proposition~\ref{p:moment-order} take the first
vector along $T$ modulo the retained field at
$\epsilon=0$, completing to a basis of the same area.
This is a constant transverse choice along the leading
orbit since $[T,X_B]=z X_B$ in the leading geometry.
Here $A\ne0$ in \eqref{e:hankel} since the first row
on $T$ is a unit times $l$. The first shifted moment
is nonzero by \eqref{e:orbit-shift} at size one.
Indeed $S_1(T)$ is a unit times $f^2 h$.
Both properties persist along a short interval.

For $m\ge1$ put $a_m=-\mathcal Q(W+mB)$ and suppose
$a_m>0$. In the dilated coordinates the exterior
field of $W+mB$ has surface components $O(\epsilon^{a_m})$
and normal component $O(\epsilon^{a_m-1})$, by
boundedness in the original coordinates. The row
$S_m$ is its cross product with the retained field
up to sign. Thus its first transverse component in
the second basis is $O(\epsilon^{a_m})$. In fact
the test vector is $T$ modulo the retained field
up to $O(\epsilon)$, and $T$ is normal.
By \eqref{e:orbit-shift} and
Proposition~\ref{p:moment-order} this gives
$a_m\le(m-1)n$. Only $1\le m\le b+z$ need testing,
since \eqref{e:stationary-depth} is automatic outside
this range. This proves
Theorem~\ref{t:stationary-transport}.
\qed
\section{High order zeros near the strong direction}
\label{s:strong-direction}

At finite regularity the first twist may be too small
for any prescribed Taylor coefficient to detect it at
a stationary point. There is still a polynomial
description on either side of one distinguished orbit.
Its degree is bounded independently of the ratio of
the two eigenvalues, even as that ratio tends to infinity.

\begin{theorem}\label{t:strong-direction}
Use the hypotheses of Theorem~\ref{t:stationary-curve}.
Given $\varepsilon>0$, there is a finite $M$ such
that at sufficiently high finite regularity every
stationary zero with $b_0\ne0$ and $j^M f=0$ has
\[
            a=-A<-b,\qquad b_0=-B,\quad 0<B<\varepsilon .
\]
Thus it is a sink for $W_0$. There are local coordinates
$\xi,u$ with $\dd\xi=\dd x$ at the point and
$\partial_y u=1$ there in which
\[
                  W_0=-A\xi\partial_\xi-Bu\partial_u .
\]
On each side $\sigma=\sgn u$ put
\[
    \tau=-\frac{\log|u|}B,\quad X=e^{A\tau}\xi,\qquad
          \lambda=2A+1,\quad \kappa=A+B+1 .
\]
For suitable polynomials $P\not\equiv0$ and $D_1$
of degrees at most two and one respectively on that
side, the functions in \eqref{e:simple-d} satisfy
\begin{equation}\label{e:strong-limits}
 \begin{aligned}
  e^{\lambda\tau} q &\longrightarrow P(X),\\
  e^{\kappa\tau} d &\longrightarrow D_1(X) &&(P(X)\ne0)
 \end{aligned}
\end{equation}
as $\tau\to\infty$ at fixed $X$.
Here $q=0$ exactly on $P(X)=0$ and, where
$P(X)\ne0$, $h=0$ exactly on
\begin{equation}\label{e:strong-zeros}
                    B\sigma P(X)+A X D_1(X)=0 .
\end{equation}
This last polynomial is nonzero.
\end{theorem}

In the absence of the winding circle,
Theorem~\ref{t:stationary-curve} therefore forces such sinks.
On either side of their strong direction there are
at most two orbits with $h=0$ in $U$. We shall need
the behaviour of $d$ also when $X$ is unbounded.

\subsection{Coordinates and limits at a sink}

By Section~\ref{s:stationary-curve} we can require
$0<|b_0|$ as small as desired and $-a=A>b$.
We first treat $b_0=-B<0$. We can use $A>5$ since
$b\ge5$ as in Section~\ref{s:simple-twist}. All
regularities in the construction of coordinates
below can be fixed before choosing the smallness
of $B$.

Let $\Phi_t$ be the local forward flow of $W_0$.
Take a linear function $u_0$ for the eigenvalue $-B$
with $\partial_y u_0=1$. Then
$u=\lim_{t\to\infty} e^{Bt}u_0\circ\Phi_t$ exists
through every reserved derivative and has the same
differential at the point. Indeed the trajectories
and each of their positive order derivatives in the
initial position are $O(e^{-3Bt/4})$ locally. Use
the diagonal linearization in $x,u_0$, taking the
neighbourhood small, and differentiate successively,
with products of two or more lower derivatives in
the inhomogeneous term. The derivative in time of
the expression for $u$ now decays integrably since
$W_0u_0+Bu_0$ vanishes to second order.

In $x,u$ there is an invariant graph $x=\psi(u)$
through the point with vanishing jet of any required
fixed order $N$. Indeed $W_0x$ at $x=0$ is
$O(|u|^{N+2})$ by the prescribed jet of $q=l_y$.
Use a narrow forward invariant cone $|x|<\rho |u|$.
Along an orbit there the coefficient of $x$ in
$u\,\dd x/\dd u=-l/B$ is larger than $N+2$ by taking
$A/B>N+3$ and the neighbourhood small. Integration
gives $x=O(|u|^{N+1})$, with corresponding derivative
bounds through $N$ by the equation. Join such graphs
from the two sides. With $w=x-\psi(u)$ write
$W_0w=(-A+g)w$, $g(0)=0$. The coordinate
\[
             \xi=w\exp\int_0^\infty g\circ\Phi_t\,\dd t
\]
gives the required linear form of $W_0$, by the
same flow estimates.

Use a small box in these coordinates. The strong
direction is the orbit pair $u=0$. On either side
the other orbits are labelled by $X$ and $W_0$ is
differentiation in $\tau$. At least one such orbit
on each side belongs to $U$. Indeed otherwise
$l=q=0$ on the vertical half line $x=0$ on that
side, and $r$ is affine there with nonzero slope
$-B$, impossible by Section~\ref{s:stationary-curve}.
Here $r$ denotes the second component of $W_0$.

Where $q\ne0$ the bounded function $d$ has limit
$0$ or $-\kappa/C$ by \eqref{e:simple-d}. On
each closed interval avoiding both roots the
derivative eventually has fixed strict sign bounded
away from zero. In the second case
\[
      W_0\log|q|\longrightarrow
                  -\lambda+(1+2/s)\kappa>-A .
\]
If this occurs on one orbit it occurs on every
orbit on the same side, since $q$ on any two fixed
orbits differs by $O(e^{-A\tau})$. In particular
there are then no zeros on that side.

\subsection{Two polynomials on a side}

Suppose instead $d\to0$ on every orbit of $U$
on this side. We have limits
\[
       e^{\lambda\tau}q\longrightarrow P(X)\ne0,\qquad
       e^{\kappa\tau}d\longrightarrow D_1(X)
\]
on each of them. Indeed $W_0\log|q|\to-\lambda$
and the coefficient multiplying $d$ in its equation
tends to $-\kappa$. Since $\lambda>\kappa$ the
equation first gives exponential decay of $d$.
The errors in the logarithmic derivative of $q$
are now integrable, and an integrating factor gives
the second limit. Put $P(X)=0$ for the other orbits.

The functions $q d^j$ for $0\le j\le4$ are regular
on the box when extended by zero on $q=0$. In fact
$W_0(qd^j)$ equals
\[
   \big(2l_x-1+j(l_x+r_y-1)\big) qd^j
             -(D+jC)q d^{j+1}-j q^2 r_x d^{j-1},
\]
omitting the last term for $j=0$. This gives
regularity by induction and boundedness of $d$.
Consequently
\[
          \lim_{\tau\to\infty} e^{(\lambda+j\kappa)\tau}q d^j
\]
is a polynomial $P_j(X)$ of degree at most
$\lfloor(\lambda+j\kappa)/A\rfloor$. Indeed the next
derivative in $X$ tends uniformly to zero on compact
intervals by the factor $e^{-A\tau}$ per derivative.
Interpolate at fixed distinct points and use Taylor's
formula for the remainder. This gives convergence
also in derivatives through the indicated degree.

Thus $P=P_0$ has degree at most two, $D_1=P_1/P$
off its zeros and $P D_1^4=P_4$ has degree below eight
for $B$ small. It follows that $D_1$ is a polynomial
of degree at most one. A pole would require a zero
of $P$ of order at least four. Any zero of $q$ on
this side has transverse order at most two by the
convergence for $j=0$ and persistence of the order.

These limits imply
\begin{equation}\label{e:strong-uniform}
             d\longrightarrow0\qquad(u\to0,\ q\ne0)
\end{equation}
uniformly for $\xi$ in the box. To check this, start
at $(\tau,X)$ with $q\ne0$. At elapsed time $t$
write $Q(t)=e^{\lambda t}q$ and $J(t)=e^{\kappa t}d$.
Their limiting values have sum of moduli at most
\[
    \epsilon_\tau=C_0\left(e^{-(\lambda-2A)\tau}
                              +e^{-(\kappa-A)\tau}\right)
\]
by the polynomial degrees and $|X|\lesssim e^{A\tau}$.
The coefficients $l_x+A$ and $r_y+B$ are uniformly
integrable in $t$ by contraction. For
$K(t)=\sup_{s\ge t}(|Q(s)|+|J(s)|)$, integration
of \eqref{e:simple-d} from infinity gives
\[
 \begin{aligned}
   \sup_{s\ge t}|Q(s)|&\lesssim \epsilon_\tau e^{C_1 K(t)},\\
   \sup_{s\ge t}|J(s)|&\lesssim
      \epsilon_\tau+K(t)^2+\sup_{s\ge t}|Q(s)|.
 \end{aligned}
\]
The second estimate uses integrability of
$e^{-\kappa t}$ and $e^{-(\lambda-\kappa)t}$.
For $\tau$ large, $K$ therefore stays below an
arbitrarily small fixed constant, starting at infinity.
This proves \eqref{e:strong-uniform}.

Finally $W_0 l=l_x l+q r$ gives a finite limit for
$e^{A\tau}l$ at fixed $X$. Its $X$ derivative tends
to $-A$ by the choice of linear coordinates at the
point. Thus after translating $X$ we can take the
limit to be $-A X$. This changes $\xi$ by a constant
times $|u|^{A/B}$ on this side, preserving all
reserved regularity. Also $e^{B\tau}r\to-B\sigma$.
Consequently on $P(X)\ne0$,
\[
       e^{B\tau}(r+ld/q)\longrightarrow
                         -B\sigma-A X D_1(X)/P(X).
\]
The limit vanishes exactly on $h=0$ since
$W_0(r+ld/q)=(r_y+d)(r+ld/q)$ and $r_y+B,d$
are integrable. If $P(0)\ne0$ this already proves
nontriviality in \eqref{e:strong-zeros}. Otherwise
the orbit $X=0$ has $q=0$, and $l=0$ there since
$W_0 l=l_x l$ and $e^{A\tau}l\to0$. The vertical
orbit calculation in Section~\ref{s:stationary-transport}
gives $h\ne0$ at neighbouring points, proving
nontriviality also in this case.

\subsection{The two ends of a strong orbit}

Consider also $b_0>0$. Here $W_0$ has a saddle.
Use the invariant graphs of
Section~\ref{s:stationary-order} for the two
eigenvalues. In coordinates $\xi,u$ vanishing
respectively on the unstable and stable graphs
we have
\[
            W_0\xi=(-A+o(1))\xi,\qquad
                         W_0u=(b_0+o(1))u .
\]
On either unstable arm $q$ is nowhere zero or
vanishes identically. In the latter case $W_0l=l_xl$
there implies $l=0$ by boundedness in backward time.
This is a vertical arm with $q_x\ne0$ off the
centre, by Section~\ref{s:stationary-transport}.

Take a small box with exits through $u=\pm\delta$.
All points off the axes exit in forward time at
$\xi\ne0$. By the preceding description of the
unstable arms the exits are in $U$ for a sufficiently
small width in $\xi$. Thus all points off the axes
belong to $U$. In particular both at a saddle and
at a sink all points with vanishing second jet of
$f$ nearby must be on the strong graph $u=0$.

Choose $J_0\ge2$ so that the preceding local results
apply at every stationary point in $\partial U$ with
$j^{J_0}f=0$. This uses the order bound away from
$b_0=0$ and the neighbourhood result at $b_0=0$
in Section~\ref{s:stationary-curve}.
Take $M$ sufficiently large compared with $J_0$.
At a point as in Theorem~\ref{t:strong-direction}
the strong graph then has $j^{J_0} f=0$ throughout.
Indeed if the transverse coefficients of $q$ below
degree $m$ in $u$ vanish there, $0\le m\le J_0$,
divide \eqref{e:stationary-scale-bound} by $|u|^m$
and pass to the graph. The next coefficient $p_m$
satisfies $|\xi p_m'|\le C_2 |p_m|$ with $C_2$
bounded in terms of $J_0$, the orders and the speeds,
since $A>b$ and $|b_0|$ is small. Vanishing through
a larger order at the centre forces $p_m=0$.
For this argument one can use the invariant graph
of Section~\ref{s:stationary-order} for $-A$ also
in the sink case. Its construction at any fixed
order uses only $|b_0|/A<1$. It agrees with $u=0$
by contraction at the faster rate, since a point
off $u=0$ approaches the centre at rate $B$.

Continue one strong half orbit by $\bar Z$.
It lies in $\partial U\cap\{j^{J_0} f=0\}$
by the bound on $\bar Z f/f$ and the description
in the boxes. Its other end is also a stationary
zero approached in the strong direction. Indeed near
any stationary accumulation point the high order
zeros lie on that graph alone, giving convergence.
In the absence of a stationary accumulation point
the proper limit set contains a periodic orbit by
the Denjoy--Schwartz theorem \cite{Schwartz}, giving a spiral
contrary to Proposition~\ref{p:twist-spiral}.

Take a limit of $\mathcal D$ from $U$ at an interior
point of this orbit. The uniform bound and continuous
dependence in \eqref{e:simple-D} give a solution along
the whole orbit by the same limiting process on each
compact interval. As $f=0$ there it satisfies
\[
            \bar Z\mathcal D=
                   \mathcal D(\delta+Z\log t-C\mathcal D)
\]
in the volume coordinate of Section~\ref{s:forced-circle}.
It is therefore zero or has fixed strict sign.
In local affine coordinates at an end the corresponding
$d=-\mathcal D/\zeta$ tends to zero or
$(-A+b_0-1)/C<0$ by \eqref{e:simple-d}.

At a saddle the zero limit is impossible. Otherwise
take a point on the strong arm close enough to the
saddle for the limiting $d$ to be small. Approaching
points of $U$ have small $d$ and stay in a fixed
small interval about zero until exit, by the inward
signs in \eqref{e:simple-d} on taking the box small
first. Then $W_0\log|q|$ is strictly negative and
bounded away from zero. As exit times tend to infinity
this contradicts a nonzero $q$ on the unstable arm
on the side of approach. If that arm is vertical,
the quotient by the coordinate $\xi$ vanishing on
the unstable graph has logarithmic derivative
\[
          W_0\log|q/\xi|=-1+2l_x-Dd+A+o(1)<0
\]
throughout the box. At the selected exit on a
vertical arm $q/\xi$ has a nonzero limit, again
impossible.

At a sink approach from a side with the second,
nonzero limit of $d$ on weak orbits likewise
excludes the zero limit on the strong arm. Indeed
nearby points of $U$ with small $d$ would keep it
small in all forward time. On a side with the
polynomial limits the solution on the strong
arm is identically zero by \eqref{e:strong-uniform}.

If the starting point were a saddle or a sink with
a side of nonzero limit, we could take the sequence
on that side and obtain a nonzero solution. At both
ends $\mathcal D$ would have the sign of $\zeta$,
hence the sign of the tangential eigenvalue
$\zeta A$ of $\bar Z$. These eigenvalues have opposite
signs on a connecting orbit. This contradiction
proves Theorem~\ref{t:strong-direction}.
\qed

\begin{corollary}\label{c:strong-form}
Write $M_0=B\sigma P+A X D_1$. In the local affine
volume coordinates the integrable row at $G$ satisfies
\[
        \frac{\alpha}{h}=\dd\log t+\dd\tau
                        -\frac{D_1(X)}{M_0(X)}\,\dd X
                     \qquad(P(X)M_0(X)\ne0).
\]
On a zero orbit with $M_0(X)=0$, $P(X)\ne0$ we have
\[
              \beta=Ph=-M_0'(X)/D_1(X)
\]
in the notation of Section~\ref{s:tangent-circle},
where $Ph$ uses the exterior field.
\end{corollary}

\begin{proof}
By \eqref{e:simple-h} the surface part of the
normalized row is
\[
        \omega=\frac{(d/q)\,\dd x+\dd y}{r+ld/q}.
\]
It is closed and $\omega(W_0)=1$, so in $\tau,X$
its second coefficient depends only on $X$.
Evaluate this coefficient by taking $\tau\to\infty$.
Indeed $e^{A\tau}\partial_X x\to1$,
$\partial_X y=O(e^{-A\tau})$ and
$\lambda-\kappa-A=-B$, giving the formula.
At a zero as stated, $D_1(X)\ne0$. The coefficient
of $\dd X$ in $\alpha$ is nonzero there since the
row annihilates $T,W_0$. Hence $h$ has the multiplicity
of $M_0$ and $\dd h=\beta\alpha$ on the orbit gives
the last assertion, also for a double root.
\end{proof}
\section{Balancing the surface twist and the normal twist}
\label{s:mixed-twist}

At a stationary zero the first twist has two different
leading terms. One is seen by following a surface orbit.
The other is seen by leaving the surface through the zero.
We compare them at the scale where they have the same
size. At the first possible value of the normal order,
the comparison gives a family of two dimensional twists
with a regular continuation all the way to the original
vertex.

\begin{theorem}\label{t:mixed-twist}
In Theorem~\ref{t:stationary-transport} assume that $s$
satisfies no nonzero rational polynomial of degree at
most four. Then in the absence of the circle the integer
$n$ can be taken with
\[
                   b-2(v+z)<n<z/4 .
\]
In particular $z\ge9$ and
$(v+3z-1)^2>4bz$.
\end{theorem}

We first give the calculation responsible for strictness.
Use the rows at $A$ in the order $E_1,W,B$ and volume
coordinates $\chi,Y,R$ near $R=1$. With $n$ from
Theorem~\ref{t:stationary-transport} and $s$ as in
Theorem~\ref{t:mixed-twist}, put
\[
       p_*=-2+\frac{n+1}{1+L/k},\qquad d=s+1 .
\]

\begin{proposition}\label{p:mixed-power}
Fix a finite path from $A$ to a vertex on the branch
through $(B,V)$, ascending at every step.
Suppose $p$ is sufficiently close to $p_*$ and let
\begin{equation}\label{e:mixed-power}
   \alpha=\dd\chi+\Phi\,\dd Y,\quad \dd Y,\quad\dd R,
           \qquad F=\Phi_R=H(Y)+\delta R^p ,
\end{equation}
where $\Phi$ depends on $Y,R$ and $H H'\ne0$ at
$Y=1$. Use the constant velocities at $A$ with $W=1$.
At sufficiently high finite regularity every vertex
on the path is regular at $R=Y=1$ for sufficiently
small nonzero $\delta$ of either sign.
\end{proposition}

\begin{proof}
At $G$ the three rows, up to lengths, are
\[
   \alpha,\qquad
   \dd Y-\frac2{s+2}\frac{F_R}{F^2}\alpha,\qquad
   \dd R+\frac{2s}{2s+1}\frac{F_Y}{F^2}\alpha
\]
by \eqref{e:row-reflection}. Set $Y=1+\delta U$.
Remove the factor $\delta$ from the middle row and
normalize the volume. The limiting rows at $G$
in the order $W,V,B$ are
\[
       \dd U+c R^h\dd\chi,\quad \dd\chi,\quad
                \dd R+c'\dd\chi,\qquad h=p-1,\quad cc'\ne0 .
\]
Here a primitive for $\Phi$ vanishing at $R=1$ can
be used by translating $\chi$. Constant changes
of volume and changes of row lengths leave the
continued directions unchanged at fixed velocities.
It will suffice to follow this limit.

Use the basis
\[
    e^0=R^{-h-1}\dd U,\qquad e^1=\dd\log R,\qquad
                                 e^2=\dd\chi/R .
\]
The rows stay constant in this basis up to lengths.
For a constant active row $\theta_i=a e^0+b e^1+c_2e^2$
the twist is nonzero exactly when $a c_2\ne0$.
Indeed the volume density is a constant times $R^{h+3}$
and $\dd\theta_i=(h+1)a e^0\wedge e^1+c_2e^2\wedge e^1$.
Using $\dd\log|\lambda|=(h+3)e^1$ in
\eqref{e:row-reflection} gives
\[
            e^1(v)=0,\qquad c_2 e^2(v)=-2\nu_i(h-1)/h .
\]
Use the operator $K$ and sum of velocities $S$ of
Section~\ref{s:stationary-power}. Thus $e^1 K$
is fixed. Initially $e^1 K=\Theta e^1+\ell e^2$
with $\ell\ne0$, since $c'\ne0$ and the two speeds
are distinct. Change to the basis $(e^0,e^1,\ell e^2)$
and write the last two rows of $K$ as
\[
                       (0,\Theta,1),\qquad (D_0,E_0,F_0).
\]
Initially $D_0=0$, $\Theta+F_0=s^2+d^2$.
Under a reflection the last coefficient gains
$-2\nu_i(h-1)/h$ so $F_0+(h-1)S/h$ is fixed.
After the first step from $G$, $D_0\ne0$.

As long as $D_0\ne0$, the right eigenvectors have
the form of Section~\ref{s:stationary-power}.
For retained speeds $x,y$, the active row in the
new basis has nonzero first entry and the ratio of
its third to its first entry is
$-(x^2+y^2-\Theta-F_0)/D_0$ by subtracting the
two eigenvector equations. Thus the reflection is
regular if the numerator is nonzero, and then
\[
          D_0'=D_0\frac{x^2+y^2-\Theta-F_0'}
                             {x^2+y^2-\Theta-F_0}.
\]
Using $S=-x^2\pm xy-y^2$ on the two sides of
the edge, the two tests up to a common factor are
\begin{equation}\label{e:mixed-edges}
               x^2+y^2-s^2-d^2+(h-1)(\pm xy-sd) .
\end{equation}
Here $x,y$ are sums of nonnegative integer multiples
of $s,d$ and the coefficient vectors form a basis.
The pair differs from $s,d$ up to exchange.
Consequently the test with the minus sign is positive.

For the plus sign take $p=p_*$, so
\[
          h-1=-4+\frac{(n+1)(2s-1)}{E+s}
\]
with $E=bs(s+1)-vs+z(s+1)$. A zero would give
a polynomial identity in $s$ of degree at most four
after multiplication by $E+s$. Write $x=i s+l$,
$y=j s+m$, with $1\le i\le j$, $0\le l\le i$,
$0\le m\le j$, $|im-jl|=1$. At infinity the identity
requires $i^2+j^2-4ij+2=0$. At $s=1/2$ it requires
\[
                x^2+y^2-4xy=s^2+d^2-4sd .
\]
Both requirements are preserved by replacing the
pair by $4x-y,x$. If $i>1$, the other root $4i-j$
lies strictly between zero and $i$ by evaluation
of the quadratic at these two values. Also
$0\le4l-m\le4i-j$ by integrality and
$|i(4l-m)-(4i-j)l|=1$. Thus we reduce to
$i=1,j=3$, as $i=j=1$ only occurs for the initial
pair. For $i=1,j=3$ we have $(l,m)=(0,1)$ or
$(1,2)$. The difference of the two sides of the
last display is then $4s$ or $-4(s+1)$, impossible
at $1/2$. This proves nonvanishing at $p_*$ and
hence for all $p$ sufficiently close on a fixed
finite path.
\end{proof}

\subsection{Following the expanding direction}

Suppose the circle is absent. Take the stationary
point of Theorem~\ref{t:strong-direction}, with
$B$ there sufficiently small, reserving throughout
any fixed finite number of derivatives determined
by the path and the orders. Write $B_0=-b_0>0$
for this small number, keeping $B$ for the lattice
vector. As in Theorem~\ref{t:strong-direction}, use
$A=-a$ for the strong rate, $\kappa=1+A+B_0$ and
$\lambda=1+2A$.
Take $n$ from the proof of
Theorem~\ref{t:stationary-transport}. We suppose
$n=d_*=b-2(v+z)$ and derive a contradiction.

In the affine chart use the scaled fields and
determinants
\[
 \begin{aligned}
 X_B&=t^z Z_t,& X_W&=t^b P_t,& X_{E_1}&=t^c Q_t,\\
 X_V&=t^v Y_t,& X_H&=t^{-n}K_t,\\
 D_G&=t^{j_G}F,& D_{(B,V,H)}&=t^{j_H}G_0 ,
 \end{aligned}
\]
where $2j_G=1+b+z+v$, $2j_H=1+z+v-n$. All scaled
quantities are regular in the log basis by the
dilation from $A$. The surface value of $F$ is
$f$ up to a unit. Set $\zeta=Z_t\log t$, nonzero
near the point, and $L_0=Z_t/\zeta$. Extend
$\alpha,\alpha_0,\gamma$ of Section~\ref{s:simple-twist}
to the scaled bases at $t>0$. Where $f\ne0$ set
\[
      D_0=(\alpha-\alpha_0)([P_t,Z_t])/\zeta,\qquad
                                   R_0=G_0/F^2 .
\]
Then $D_0|_{t=0}=-d$ with $d$ as in \eqref{e:simple-d}.

On $U\cap\{h\ne0\}$ we have, modulo $t^n$,
\begin{equation}\label{e:mixed-system}
 \begin{aligned}
  L_0 F&=(U_1-U_2 D_0)F ,\\
  L_0 D_0&=(U_3+(1-U_2)D_0)D_0+U_4 F+U_5 R_0 ,\\
  L_0 R_0&=(U_6+U_7 D_0)R_0 .
 \end{aligned}
\end{equation}
The $U_i$ extend regularly across $f=0$, with
\[
        U_1=\lambda,\qquad U_2=1+s/2,\qquad
             U_3=\kappa,\qquad U_6=2\kappa
\]
at the stationary point. For the first equation
use \eqref{e:bracket-depth} with the powers removed.
The coefficient of $P_t$ in $[P_t,Z_t]$ at $G$
is $K+\zeta D_0$ where $K=\alpha_0([P_t,Z_t])$.
Solve for $L_0\log|F|$ as in \eqref{e:simple-F},
using $K/\zeta=B_0$ and
$\Div_\sigma\bar Z/\zeta=A+B_0$ at the point in
the notation of that equation.

For the second equation, write $\alpha=\alpha_0-w\gamma$.
The bracket identities give, up to units,
\[
    \gamma(Y_t)\sim F^2,\qquad
    \gamma([P_t,Z_t])\sim F,\qquad
    \alpha([Y_t,Z_t])\sim G_0/F .
\]
The symbol $\sim$ allows a regular nonzero factor.
To differentiate $D_0=-w\gamma([P_t,Z_t])/\zeta$ we use
\[
 \lie_{Z_t}\alpha=(K+\zeta D_0)\alpha+
                 \alpha([Y_t,Z_t])\gamma/\gamma(Y_t) .
\]
The last term gives a regular multiple of $R_0$.
All remaining terms are as in the calculation of
\eqref{e:simple-D}. In particular the quadratic
coefficient $1-U_2$ comes from the $w$ equation and
the logarithmic derivative of $F$. At the stationary
point $L_0\zeta=0$, giving $U_3=\kappa$.

By boundedness in the original coordinates,
$K_t=O(t^{n-1})$ with surface components $O(t^{n})$.
Since $\alpha(K_t)\sim G_0^2/F^2$, we have
$G_0^2=O(t^{n-1})$ over $U$. Equality of orders
would give a regular leading basis at $(B,V,H)$
with exterior orders $z,v,-1$ and the last field
along $T$. Indeed the determinant of the three scaled
fields is $G_0^2$ up to a unit. As in the proof of
Proposition~\ref{p:tangent-plane}, the momentum on
$T$ would give $-z\nu_B-v\nu_V+\nu_H=\nu_H$,
impossible since $z>0$ and $\nu_B,\nu_V<0$.
Thus $G_0^2=O(t^{n})$ and wherever $h\ne0$,
\[
                        K_t=O(t^{n})
\]
since $\alpha(T)=h$ at the surface.

Now compare $[Y_t,Z_t]$ at $G$ and $(B,V,H)$,
taking the component along $Y_t$ in the basis
$P_t,Y_t,Z_t$. Multiply by $G_0$ first, so all
identities apply even at zeros of this determinant.
The difference of the two scaled $L$ coefficients
in \eqref{e:bracket-depth} after this multiplication
is a regular multiple over $U$ of the same component
of $K_t$, hence zero modulo $t^{n}$. This gives
the last equation of \eqref{e:mixed-system}
on dividing by $F^2$. In detail, the velocities in
the order of the changing vector, $V,B$, are
\[
      \big(-s(s+1),s,-(s+1)\big),\qquad
     \big(s(s+1),-s(2s+1),-(s+1)(2s+1)\big)
\]
at the surface. The velocity derivatives along $Z_t$
vanish there and $\Div X_B/(t^z\zeta)$ tends to
$\kappa+z$ at the stationary point. Substitution
therefore gives
\[
 U_6=\frac{s-2}{s+2}\lambda
 +\frac{2(2s+1)}{s(s+2)}(\kappa+z)
 +\frac{3s+2}{s+2}j_G-j_H=2\kappa
\]
by $kA+h_0B_0=L$.

\subsection{Decay of the lower normal coefficients}

Extend the coordinates $\xi,u$ of
Theorem~\ref{t:strong-direction} by polynomials in
$t$ so that
\begin{equation}\label{e:mixed-coordinates}
       L_0=T+A\xi\partial_\xi+B_0u\partial_u
                                         \pmod{t^{n+1}} .
\end{equation}
Indeed at degree $1\le i\le n$ the equations are
$(W_0+\mu-i)v=H$ with $\mu=A$ or $B_0$ and known
right sides. When $\mu=B_0$ use
\[
      v=-\int_0^\infty e^{(\mu-i)s}
                  H(e^{-As}\xi,e^{-B_0 s}u)\,\dd s .
\]
For $\mu=A$ the same formula applies to
$H-H(0,u)$, with differentiated estimates by the
gain $e^{-As}$. For $H(0,u)$ take out its Taylor
polynomial in $u$ to the required order $N$.
The remaining equation $-B_0 u v'+(A-i)v=O(u^{N+1})$
has solutions of order $N+1$ by integration from
a fixed point on each side, since
$(A-i)/B_0>N+1$ with our choice of smallness.
The derivative bounds follow by the equation.

Use $u>0$ and $X,\tau$ from
Theorem~\ref{t:strong-direction}. Choose a compact
interval of $X$ with nonempty interior, disjoint
from the roots in
\eqref{e:strong-zeros} and the zeros of $P$.
On this interval $F_0=F|_{t=0}$ and $D_0|_{t=0}$
are $O(e^{-\lambda\tau})$ and $O(e^{-\kappa\tau})$,
respectively, with any required finite number of
derivatives in $X,\tau$. Indeed in the polynomial
limit argument higher derivatives in $X$ tend
to zero by the same scaling, and $\tau$ derivatives
are given by \eqref{e:simple-d}. Also $R_0|_{t=0}=0$.

Writing $F_i=[t^i]F$ we claim
\begin{equation}\label{e:mixed-decay}
          F_i=O(e^{-(\lambda-i)\tau})\qquad(0\le i<n)
\end{equation}
in these same norms. Inductively the coefficients
of $R_0,D_0$ of degree $i<n$ stay bounded. In fact
by \eqref{e:mixed-system} their equations for
$\partial_\tau$ at $i>0$ have coefficients
$i-2\kappa+o(1)$ and $i-\kappa+o(1)$, respectively,
since $L_0=T-\partial_\tau$ to the required order.
Both are strictly negative in the limit. The forcing
in the first uses only lower coefficients, and in the
second also the current coefficient of $R_0$ and the
regular $F_i$. Thus integration gives boundedness,
also after successive differentiation. In the first
equation of \eqref{e:mixed-system} the coefficient
for $\partial_\tau F_i$ is $i-\lambda$ up to an
exponentially decaying term. The forcing is a bounded
linear combination of $F_j$ for $j<i$. Integration
now gives \eqref{e:mixed-decay}, also with derivatives
since the error in the coefficient decays exponentially
in the same norms.

\subsection{The two scales together}

Divide the first row at the terminal vertex by
its power of $t$ and normalize its $\dd\xi$ coefficient.
By \eqref{e:mixed-coordinates} it is
\[
  \dd\xi-A\xi\,\dd\log t+
  \mathcal B(\dd u-B_0u\,\dd\log t)
                         +O(t^{n+1})\,\dd\log t .
\]
Its twist in the log basis is, up to sign and
modulo $t^{n+1}$,
\[
     \widetilde F=(T-W_0+B_0-A)\mathcal B ,
\]
a unit times $F$ to these orders. Hence
\eqref{e:mixed-decay} holds also for $\widetilde F$.
Moreover
\[
   [t^n]\widetilde F(0,0)=c_0\ne0,\qquad
      e^{\lambda\tau}\widetilde F|_{t=0}
                         \longrightarrow c_1 P(X),\quad c_1\ne0 .
\]
The first assertion is the characteristic calculation
of Section~\ref{s:stationary-transport}, since
$\xi=u=0$ follows the same orbit through degree $n$.
The second follows from \eqref{e:strong-limits}.

For $\mathcal B_i=[t^i]\mathcal B$ we obtain
\[
      \mathcal B_i=O(e^{-(A-B_0-i)\tau})\quad (i<n),
              \qquad \mathcal B_0=o(e^{-(A-B_0)\tau})
\]
with derivatives as above. Indeed the scaled
coefficients converge by integrating the equation
for $\widetilde F$. To identify the first limit
use $\mathcal B_0=x_u/x_\xi$ and
$l=-A\xi x_\xi-B_0u x_u$. The translation chosen in
Section~\ref{s:strong-direction} gives $e^{A\tau}l\to-A X$.

Put $a_1=nA/\lambda$ and $b_1=n B_0/\lambda$, so
$0<b_1<1$, $b_1<a_1<n$. Take a constant $\gamma>0$
and use the dilation
\begin{equation}\label{e:mixed-dilation}
 \begin{aligned}
     t&=\gamma\epsilon r,\qquad u=\epsilon^{b_1}r^{B_0}Y,\\
     \xi&=\epsilon^{a_1}r^A
              \big(\psi_\epsilon(Y)+\epsilon^{n+b_1-a_1}\chi\big)
 \end{aligned}
\end{equation}
near $r=Y=1$. Choose $X_*$ in the interior of the
interval above. Solve
\[
 \psi_\epsilon'=-\epsilon^{b_1-a_1}
  \mathcal B(\gamma\epsilon,\epsilon^{a_1}\psi_\epsilon,
                                      \epsilon^{b_1}Y),
                 \qquad \psi_\epsilon(1)=X_* .
\]
The right side tends to zero with derivatives, by
the bounds for $\mathcal B_i$ since $\lambda>n$.
Thus $\psi_\epsilon\to X_*$ on a fixed interval.
Indeed in \eqref{e:mixed-dilation} the arguments of
the coefficient estimates are
\[
   X=(\psi_\epsilon+\epsilon^{n+b_1-a_1}\chi)Y^{-A/B_0},
   \qquad
   \tau=-\frac{n}{\lambda}\log\epsilon-\log r
                                  -\frac1{B_0}\log Y ,
\]
which stay in the required range on a sufficiently
small fixed neighbourhood.

Divide the normalized row by $\epsilon^{n+b_1} r^A$.
The result up to a term tending to zero is
$\dd\chi+\Phi_\epsilon\,\dd Y$, where
\[
     \Phi_\epsilon=\epsilon^{a_1-n-b_1}\psi_\epsilon'
                  +\epsilon^{-n}r^{B_0-A}\mathcal B .
\]
At $r=1$ this tends to zero by the equation for
$\psi_\epsilon$ and the bounded $\xi$ derivative of
$\mathcal B$. Also
\[
          \partial_r\Phi_\epsilon
              =\epsilon^{-n} r^{B_0-A-1}\widetilde F .
\]
By \eqref{e:mixed-decay} the terms of orders
$0<i<n$ here tend to zero, each gaining
$\epsilon^{i(1-n/\lambda)}$. Thus in $R=r^\kappa$
the limit satisfies
\[
      \Phi_R=\frac{c_1}\kappa Y^{\lambda/B_0}
                       P(X_*Y^{-A/B_0})
                 +\frac{c_0\gamma^n}\kappa R^p,\qquad
                         p=(n-\lambda)/\kappa .
\]
These convergences hold with the required derivatives
by the same estimates and Taylor expansion one order
further. We can choose $X_*$ so the first term and
its derivative are nonzero at $Y=1$, since
$\lambda P-A X P'$ is not identically zero.

The other two rows after removal of their powers
of $t$ and an additional $\epsilon^{b_1}$ for the
second row tend up to lengths to $\dd Y,\dd R$.
Indeed at $t=0$ those rows are multiples of
$\dd y+r_0\,\dd\log t$ and $\dd\log t$,
where $r_0=W_0 y$. The volume divided by
$\epsilon^{1+n+2b_1}$ tends to a constant times
$\dd\chi\wedge\dd Y\wedge\dd R$.
This is the model \eqref{e:mixed-power}, and $p$
is arbitrarily close to $p_*$ for $B_0$ small.
As in Section~\ref{s:stationary-power}, $O$ lies
on the branch through $(B,V)$. Fix $\gamma$ small
so the continuation to $O$ is regular by
Proposition~\ref{p:mixed-power}.

The exterior powers at the initial vertex of this
calculation are $c-n-b_1,b-b_1,z$. Consequently
at $lB+mW$ the power is
\[
                     q_n(lB+mW)-b_1 m^2 .
\]
At least two of the three vectors at $O$ have
$q_n<0$, hence power strictly below $-1$. The
corresponding limiting fields must annihilate both
$R$ and $Y$. Indeed the differentials of these
coordinates in the original chart cost at most
$O(\epsilon^{-1})$ by \eqref{e:mixed-dilation},
and the original fields stay bounded. This
contradicts regularity and proves
Theorem~\ref{t:mixed-twist}.
\qed
\section{The time to cross an angle disk}\label{s:closedflux}

Suppose that two contracting directions are almost
tangent to a disk of constant incident angle. Near a
change of final state the slow field, with the weight
in Section~\ref{s:flux}, can take a very long time to
cross the disk. The other momentum equation gives a
one-form measuring this time. We use it to exclude a
compact set of zeros inside the disk, without any
regularity assumption on the set or a lower bound on
the angle between the contracting directions.

Use volume coordinates $(\theta,z_1,z_2)$, where
$\theta$ is the incident angle, and write $\Pi$ for
an open disk in a section $\theta=\mathrm{const}$.
For a fixed target $F$ use $D,S,B,C,Q_F^-$ of
\eqref{e:plateau}, put $d=|D|$ and write
$S_\parallel=S|_{T\Pi}$.

\begin{theorem}\label{t:closed-flux}
Fix the digit bound and $\epsilon,\kappa>0$. For
sufficiently large $M$ and sufficiently high finite
order one can exclude a set of angles of Hausdorff
dimension at most $\epsilon$ so that the following
holds on every remaining disk. No component of
$\{D=0\}$ compactly contained in $\Pi$ has a
neighbourhood on whose regular part $d>0$ one has
\begin{equation}\label{e:closed-flux}
       Q_F^-\le d^M,\qquad |S_\parallel|\le d^\kappa |S|.
\end{equation}
The conclusion holds on every prescribed disk under
the stronger hypothesis
\[
 Q_F^-+|S_\parallel|+|\partial_\theta S_\parallel|
                                  +|j^J W(S)|\le d^M
\]
for sufficiently large fixed $J$.
\end{theorem}

If the two unit directions have $\theta$ components
of size $O(d^{2\kappa})$ and stay separated in the
projective plane, their cross product gives the
second bound in \eqref{e:closed-flux} for small $d$.
As an application take $b\le n$ on the disk and
$F=A_n$.
By Corollary~\ref{c:maximal}, on $D\ne0$ the target
is final and $Q_F^-=0$. Thus if the contracting plane
there is tangent to the disk, all components of the
drop in count reach the edge of a retained disk.
One can also use the assertion for every disk on a
perfect family of angles with these properties on a
common open set. Indeed at each regular point the
nonvanishing persists for nearby angles in the family.
The restrictions of $W(S)$ and $S_\parallel$ vanish
there, so repeated differentiation along the perfect
set gives the additional jet conditions.

\begin{proof}
Suppose such a component exists. We work near it where
$d$ is small, using the displayed bounds only for $d>0$.
In the estimates below $N$ can be fixed as large as
needed before choosing $M$. By \eqref{e:plateau} we
may use $S=C\times B$ and \eqref{e:plane-transport}
up to errors $O(d^N)$, with first derivatives as needed.
We replace $S$ by $C\times B$ in the proof. We have
\[
             |S|\gtrsim d^4,\qquad |S/D|\lesssim d^{-\delta}
\]
for any fixed small $\delta>0$, by the determinant
identities and Theorem~\ref{t:positive-row}.

For the retained disks the jet bounds needed in
that theorem follow as at the end of
Section~\ref{s:logarithms}. On the disk ball of
radius $d^2$ the determinant modulus is comparable
to $d$, so that \eqref{e:plateau} bounds $W(S)$ by
any prescribed power. Tangential differences and
\eqref{e:log-lift} give the required derivatives
on a smaller ball.

\medskip\noindent\emph{Projecting the two momenta.}
Take $0<\kappa\le1$ by weakening the hypothesis and
$0<\rho<\kappa/100$. On the regular part of a
retained disk choose $E=\partial_\theta+V$ as follows.
At each dyadic scale $a$ use the lift of
Section~\ref{s:components}, smooth in the disk, with
\[
 |V_a|+|\nabla_\Pi V_a|\lesssim a^{-\rho},\qquad
 |(\partial_\theta+V_a)H|\lesssim a^{-\rho}(|H|+a^{20})
\]
for all components $H$ of $D,S,B,C$.
Use a smooth partition $\chi_a(d)$ on $d\asymp a$
with bounded overlap and derivative $O(1/a)$.
Then $V=\sum\chi_a V_a$ satisfies
\begin{align*}
   |V|+|\Div_\Pi V|&\lesssim d^{-\rho},\qquad
   |EH|\lesssim d^{-\rho}(|H|+d^{20}),\\
   |U V|&\lesssim d^{-\rho}(|U|+|U\log d|)
                                \quad(U\in T\Pi).
\end{align*}
In the divergence the differentiated weights give
$\sum\chi_a'(\partial_\theta+V_a)d$ since
$\sum\chi_a'=0$. Write $\sigma=\dd z_1\wedge\dd z_2$
for the area form.

For $X=B,C$ put $\bar X=X-X^\theta E$, $s=S(E)$.
By $S(X)=0$,
\[
  |X^\theta|\lesssim d^\kappa |X|,\qquad
  |\bar X|\asymp|X|,\qquad |s|\asymp |S| .
\]
We have
\begin{equation}\label{e:disk-projection}
\begin{aligned}
 |\Div X-\Div_\Pi\bar X|+
       |(X-\bar X)\log d|&\lesssim d^{\kappa/2}|\bar X|,\\
 |\bar Xs-(\lie_X S)(E)|&\lesssim
              |s|d^{\kappa/2}(|\bar X|+|\bar X\log d|).
\end{aligned}
\end{equation}
Indeed the divergence difference is
$EX^\theta+X^\theta\Div_\Pi V$. The second difference
is, with derivatives acting on components,
\[
  -X^\theta(ES)\cdot E-S\cdot(EX)+S_\parallel\cdot(\bar X V).
\]
Use $|EX^\theta|\lesssim d^{\kappa-\rho}|X|$
since $|X|\gtrsim d^4$.
For the assertion on prescribed disks take
$E=\partial_\theta$. The stronger hypothesis and
$S(X)=0$ give $|X^\theta|+|\partial_\theta X^\theta|
=O(d^{N-8})$, so the same estimates follow directly.

Let $u,p$ be the ratio and positive speed at $F$,
$g=1/u$, $\Delta=u-g$. These speeds are smooth to
the required orders and $u$ is constant on the disk.
Define
\[
 \begin{aligned}
 G_B&=|s/D|^{(2+g)/\Delta}(d/p)^{g/\Delta},\\
 G_C&=|s/D|^{-(2+u)/\Delta}(d/p)^{-u/\Delta}.
 \end{aligned}
\]
For either $X$ the weight is
$|s|^{1/k}d^{-m/k}p^{(m-1)/k}$ with the coefficients
of \eqref{e:plane-transport}. Evaluating there on $E$
and using \eqref{e:disk-projection}, with
$X\log\mu=\bar X\log p+O(d^{\kappa/2}|\bar X|)$,
gives
\begin{equation}\label{e:dual-flux}
 \frac{|\Div_\Pi(G_X\bar X)|}{G_X}\lesssim
 d^{\kappa/2}(|\bar X|+|\bar X\log d|),\qquad
                       G_B G_C|s|=p .
\end{equation}

\medskip\noindent\emph{Variation on trajectories.}
By \eqref{e:plateau} the frame of $S,B$ has a closed
spin lift on each loop of the regular part. One may
use overlapping dyadic bands of $d$, since on their
overlaps the lifts come from the same comparisons
in Section~\ref{s:inertia}. Projecting along
$\partial_\theta$ gives even winding for both fields
as in Section~\ref{s:flux}. The projection along $E$
is homotopic to this one since
$|X^\theta V|\lesssim d^{\kappa-\rho}|X|$. Thus no
trajectory of $\bar X$ is periodic or crosses a simple
transverse arc twice.

Shrink the neighbourhood so that its closure is
compact in the original one. On every trajectory
segment of $\bar X$ inside, in its flow time $t$,
\begin{equation}\label{e:dual-variation}
 \int_{a\le d\le 2a} (|\bar X|+|\bar X\log d|)\,\dd t
                                             \lesssim a^{-2\rho}.
\end{equation}
For small $a$ cover by $O(a^{-2\rho})$ squares
of side $a^\rho$ inside the original neighbourhood.
On each, replace $D,X,XD$ by Taylor polynomials
$P,R,H$ with $C^1$ error at most $a^{20}$, using
high finite order. All polynomial tests below include
$a/2<|P|<3a$ and $|R|^2>a^{10}$. The two sets
$R_i^2>|R|^2/16$ for the planar components cover
the band. On either set $|\bar X z_i|\gtrsim|\bar X|$.
Each line $z_i=\mathrm{const}$ there consists of
boundedly many intervals, each crossed at most once.
Integration in $z_i$ bounds the length by $O(1)$.

This suffices also for the logarithmic variation
where $|\bar X D|\le a|\bar X|$. The rest is in
$H^2>a^2|R|^2/16$. Throughout this last set
$|\bar X P|\asymp|\bar X D|>0$, since
$\bar X D-XD=O(a^{1+\kappa/2}|\bar X|)$ by
\eqref{e:disk-projection}. Each level of $P$ here
has boundedly many simple pieces by semialgebraic
decomposition. They are transverse, so integration
over the level value bounds the variation of $P$
on these visits by $O(a)$. This proves
\eqref{e:dual-variation}. On any remaining bands a
finite cover by regular flow boxes suffices, each
traversed at most once by the same argument.

\medskip\noindent\emph{A bounded change of density.}
Consequently for $Z_X=G_X\bar X$ the integral of
$|\Div_\Pi Z_X|$ in its own flow time on every such
segment is uniformly bounded by
\eqref{e:dual-flux} and dyadic summation.
Put
\[
  Y=f\bar B,\qquad f=G_B/p,\qquad
                   \zeta=\sgn(s)\iota_{Z_C}\sigma .
\]
Since $\sigma(\bar C,\bar B)=s$, we have $\zeta(Y)=1$.
On trajectories of $Y$ the integral of
$|p^{-1}\Div_\Pi(pY)|$ is uniformly bounded. Thus
area distortion for $p\sigma$ is bounded in both
directions. Also
\begin{equation}\label{e:dual-speed}
  f\lesssim d^c,\qquad
             |\log f(t)-\log f(0)|\lesssim 1+|t|
\end{equation}
for some $c>0$, now in the time of $Y$. For the first
bound take $\delta<g/(2+g)$. For the second use
\[
 Y\log f=p^{-1}\Div_\Pi(pY)-f p^{-1}\Div_\Pi(p\bar B)
\]
and the bounded divergence of $\bar B$.
In particular no trajectory reaches $d=0$ in finite
time.

For $Z_C$ denote by $\Phi_t$ the flow on the regular
part of the smaller neighbourhood and by $t_+(x)$
its maximal forward time there. Define
\[
 A(x)=\exp\left(\int_0^{t_+(x)}
                     \Div_\Pi Z_C(\Phi_t x)\,\dd t\right).
\]
This is measurable by lower semicontinuity of the
maximal time, and $A,A^{-1}$ are bounded by the
integral estimate. Locally
$A(\Phi_t x)\det(\dd\Phi_t(x))=A(x)$.
Testing against compactly supported functions and
differentiating at zero gives $\dd(A\zeta)=0$ in
distributions.

\medskip\noindent\emph{A bound on crossing time.}
Surround the component by a compact planar region
$K$ in this neighbourhood, with boundary made of
finitely many transverse segments in $d>0$.
For clarity first intersect the zero set with a
closed neighbourhood of the component, inside the
given open one. In this compact set take the points
joined to the component by chains of steps less
than $1/j$. These are relatively open and closed
and decrease to the component. Indeed the intersection
is connected, since a separation into two compact
parts with positive distance would preclude the chains
for large $j$. Thus one can surround the component
by a region with boundary avoiding the zeros.
Cover this boundary by interiors of small closed
rectangles in the regular part, with all sides
transverse and in general position. Removing their
union and taking the closure gives the required
region around the component.

Almost every regular point in $K$ consequently
reaches the boundary in finite time in either
direction. Indeed from a short transverse segment
the flow is injective up to the first boundary hit.
Its area Jacobian in the segment parameter and time
is bounded below on each compact transverse subarc
by the distortion estimate. A set of positive length
remaining inside forever would give infinite area.
Local flow coordinates give the assertion for almost
every point.

On each incoming open edge consider the points whose
first boundary hit is interior to an outgoing edge.
This is an open set of full length. The preceding
area argument applies at the incoming edge, and
only finitely many first hits can be vertices, by
uniqueness backwards. On each interval of this open
set the first hit and its time $T$ vary in $C^1$.
For two points of the interval the trajectory arcs
and the corresponding subarcs of the edges bound
an embedded strip in the regular part, by uniqueness
and transversality. Mollify $A\zeta$
on a neighbourhood of this compact strip. For
sufficiently small radius, depending on the strip,
the resulting closed form evaluated on $Y$ lies
between fixed positive constants, since
$\zeta(Y)=1$ and $A,A^{-1}$ are bounded. Its norm
on the edges is uniformly bounded since $\zeta$ is
continuous in a fixed collar of $\partial K$.
Stokes' theorem therefore gives $T_2\le C(1+T_1)$
with $C$ independent of the strip. Thus the times
are bounded on each interval. At any interior endpoint
of such an interval the trajectory must still hit
the boundary in bounded time by continuous dependence.
Indeed \eqref{e:dual-speed} keeps the limiting arcs
away from the zeros. The first hit must be a vertex,
since a transverse hit persists. There are therefore only
finitely many intervals and a uniform time bound.

Almost every regular point lies on one of these
arcs. The positive minimum of $f$ on the boundary
and \eqref{e:dual-speed} now give a uniform positive
lower bound for $f$ on the regular part by continuity.
This contradicts \eqref{e:dual-speed} since $K$ contains
both a zero and regular points in the same connected
component.
\end{proof}

\subsection{Following the slow field through two passages}

When a transition preserves the slow direction, that
direction alone gives a test for termination after the
next passage. We first give the test on a complete orbit.
The twist driving the last passage may tend to zero at
either end.

As in \eqref{e:surface-momentum}, normalize the incident
rows $\alpha,\beta,\gamma$ to determinant $p$ by free
time translation and use their volume $m$, so the new
speed unit is one. Write
\[
 \begin{gathered}
 X=\alpha\times\beta,\qquad d_X=\Div_m X,\qquad
 f=W(\alpha)/4,\quad b=W(\beta)/4,\quad
 N=\beta\cdot\curl\alpha,\\
 g=1/u,\quad E=2-g,\quad k=(2+g)/(u-g),\quad
 \chi=(2-u)/E,\\
 \alpha'=f\beta+\tau\alpha,\qquad
             E\tau=N-\tfrac12 X\log|f| .
 \end{gathered}
\]
The last line is used where $f\ne0$. All exterior
operations here use $m$. If the preceding step kept the
slow direction, $b$ is the inverse twist towards that
preceding state.

\begin{proposition}\label{p:angular-orbit}
Take a regular coframe and angle $u>1$, $u\ne2$,
both of class $C^3$. Let a complete orbit of $X$ have compact
closure in a region where $\dd u\ne0$. Suppose on
the orbit
\[
   Xu=0,\qquad \dd(Xu)=0,\qquad f\ne0,\qquad
             W(\alpha')=0
\]
and the free momentum vanishes. Then $b$ changes sign
or $b=\tau=0$ throughout the orbit.
\end{proposition}

On a compact level in a perfect family of levels tangent
to $X$ the two conditions on $Xu$ hold automatically.
Suppose the momentum and terminal twist vanish where
$f\ne0$ on this level. For irrational $u$ and regularity
above $2u+1$ every orbit there remains in $f\ne0$,
as shown below.

\begin{proof}
The two Lie derivatives in \eqref{e:holonomy-transport}
and the momentum give
\begin{equation}\label{e:angular-riccati}
 \begin{aligned}
 \lie_X\alpha&=N\alpha+4f\beta,&
 \lie_X\beta&=-4b\alpha+(d_X-N)\beta,\\
 kN&=-d_X,& X\tau&=4fb+\tau d_X+2g\tau^2 .
 \end{aligned}
\end{equation}
Indeed the momentum gives $(2+g)N+(u-g)d_X=Xg$.
The last equation follows by expanding $W(\alpha')$,
which adds $-W(\alpha')/f$ to its right side in
general. On the transverse planes we use the two forms
\begin{equation}\label{e:angular-forms}
 \begin{aligned}
 \omega&=|f|^{2/E}(\beta+\tau\alpha/f),&
        \lie_X\omega&=\chi d_X\omega,\\
 \xi&=|f|^{-2/E}\alpha,&
        \lie_X\xi&=(1-\chi)d_X\xi+4f|f|^{-4/E}\omega .
 \end{aligned}
\end{equation}
These follow by substitution, using $1-\chi=(u-g)/E$.

Use flow time $t$ and set
\[
 J=\exp\int_0^t d_X\,\dd t',\qquad
 s=\int_0^t J\,\dd t',\qquad
 H=\big(J^{1/k}|f|^{1/2}\big)^{2g/E}.
\]
Then
\begin{equation}\label{e:angular-orbit}
        \partial_s\log H=-2g\tau/J,\qquad
        \partial_s^2H=-8g Hfb/J^2 .
\end{equation}
At a finite endpoint of flow time with $f\to0$,
$J$ has a positive limit. The second equation forces
a simple zero of $H$, so $|f|$ has order $E/g=2u-1$.
This proves the completeness assertion.

At a finite endpoint of $s$ corresponding to infinite
flow time, $J\to0$ since its logarithmic derivative in
$t$ is bounded. Thus $H\to0$. If $fb\le0$, the positive
convex function $H$ must be constant. Indeed any
nonzero slope gives linear growth in one direction
on an infinite interval, whereas
\[
        \frac{\dd s}{\dd t}\ge c H^{kE/(2g)},\qquad
           \frac{kE}{2g}=\frac{4-g^2}{2(1-g^2)}>1 .
\]
If $fb\ge0$, concavity gives the same conclusion as
soon as both endpoints of $s$ are infinite.

To exclude a finite endpoint in the latter case, note
that $\lie_X\dd u=0$ on the orbit. If $\omega$ and
$\dd u$ are independent, the coefficient of
$\omega\wedge\dd u$ in $\iota_Xm$ is a nonzero constant
times $J^{\chi-1}$. It is bounded, since $\tau$ stays
bounded by the Riccati equation on a complete orbit.
Indeed sufficiently large values in absolute value
force blowup in one time direction. If the forms are
dependent, $\omega$ is a nonzero constant times
$J^\chi\dd u$. Thus $J\to0$ requires $\chi>0$, or
$1<u<2$, and also $f\to0$ by the $\beta$ coefficient.

Project $X$ onto the angle surface along a smooth field
of unit $u$ derivative. On the orbit the projected field
has the same first jet, so its surface Jacobian for the
area determined by $m$ and $u$ is $J$. The limit set
is proper since $f$ vanishes on it, and the field is
nonzero there. It contains a periodic orbit by the
Denjoy--Schwartz theorem \cite{Schwartz}, extending the
field off a compact neighbourhood on the surface if
necessary. The trajectory converges to this orbit by
the increasing local return, as in the proof of
Theorem~\ref{t:neutral-boundary}.

Take a transverse interval, with coordinate $z>0$
decreasing to zero under successive returns in the
direction of approach. Write $P$ for the return in
this direction. At the successive intersections
\[
        J\asymp z-Pz,\qquad |s-s_*|\asymp z ,
\]
where $s_*$ is the finite endpoint. Indeed the derivative
of each iterate is comparable to the ratio of its last
gap to its first, by summing the distortion on disjoint
gaps. The transverse speeds are bounded away from zero,
and summing the integrals of $J$ between intersections
gives the second estimate.

Concavity gives $H\gtrsim z$. Since $f=O(z)$ and the
gap is $O(z)$, neither can be $O(z^2)$, by
\[
       2+2/k>2u-1,\qquad 1+4/k>2u-1 .
\]
Hence both have simple zeros. At the intersections
$H\asymp z^c$, $c=(1+2/k)/(2u-1)<1$. Between them
$J\asymp z$ and $f=O(z)$ by smooth dependence,
so $|\partial_s^2H|\lesssim z^{c-1}$ by
\eqref{e:angular-orbit}. This is integrable at $s_*$,
contrary to the growth from zero. Thus $H$ is constant
in both sign cases, proving the proposition.
\end{proof}

\subsection{A bound for the length of an arc}

There is a finite version which allows the slow field
to cross angle levels. Let $Y$ be a field tangent to
the levels, $Yu=0$ on a neighbourhood. On an arc of
$Y$ use the same notation as above and assume that
$u$ belongs to a fixed compact subset of
$(1,2)\cup(2,\infty)$. Let $K\ge2$ bound the $C^3$
norms of the coframe and $u$, the inverse coframe,
$1/|\dd u|$, $1/|f|$ and $1/|b|$ on the arc.
For sufficiently large fixed $M$, suppose
\begin{equation}\label{e:angular-arc}
 |j^1(Y-X)|+|kN+d_X|+|W(\alpha')|\le K^{-M}.
\end{equation}
In flow time for $Y$ one has
\begin{equation}\label{e:angular-length}
                  \int\sqrt{|fb|}\,\dd t\le C\log K .
\end{equation}

Indeed \eqref{e:angular-riccati} and
\eqref{e:angular-forms} hold with derivatives along
$Y$ up to $O(K^{-M+C})$, including the formula
$Y\log|f|=2N-2E\tau$ to this accuracy. We can project
both forms to the annihilator of $Y$ along $\gamma$,
with the same type of error since they annihilate $X$.
All fixed powers in the errors are independent of $M$.

Where $|\tau|\le K^{-L}$ for a sufficiently large fixed
$L$, the derivative $Y\tau$ has the sign of $fb$ and
modulus at least $2|fb|$. This gives at most one such
interval and its contribution is bounded. On either
remaining arc $|\tau|$ and its reciprocal cost fixed
powers of $K$. If $fb<0$ integrate
\[
 Y\log\big(|\tau|\,|f|^{k/2}\big)
   =4fb/\tau-(kE-2g)\tau+O(K^{-M+C}),
\]
using $kE-2g>0$.

For $fb>0$ orient by $\sgn(\tau)Y$ and put
$q=2g|\tau|+4fb/|\tau|$. Use the projected forms
\[
    |\tau|^{-\chi}\omega,\qquad
    K^{-L'}|\tau|^{\chi-1}\xi
\]
as a basis. By the equation for $\log|\tau|$ their
Lie derivative matrix is
$-q\diag(\chi,1-\chi)$ up to an arbitrarily small
multiple of $q$ in norm. Indeed take $L'$ large after
$L$ to reduce the off-diagonal coefficient in
\eqref{e:angular-forms}, then take $M$ large after both.
The coefficients $a_1,a_2$ of the invariant form $\dd u$
have norm between $K^{-C}$ and $K^C$. Consequently
$Z=\chi a_1^2+(1-\chi)a_2^2$ has derivative at least
$c q(a_1^2+a_2^2)$ since both diagonal constants stay
away from zero. Integrating $\dd Z/(|Z|+K^{-2C})$
gives $\int q\,\dd t\lesssim\log K$, proving
\eqref{e:angular-length}.

\begin{theorem}\label{t:angular-arc}
Fix the digit bound, $a>0$ and $\epsilon>0$.
For sufficiently large $M$ and sufficiently high
finite order the following holds on the angle disks
outside a set of angles of Hausdorff dimension at most
$\epsilon$. Write $D_i=D_{A_i}$, $B_i=X_{A_i,3}$
and suppose the step from $A_{n-1}$ to $A_n$ keeps
the slow direction. Let $\Gamma$ be any arc of the
projection of $B_n$ along $\partial_\theta$ onto the
disk. Suppose for small $s>0$ that on $\Gamma$
\[
   \min_{i=n-1,n,n+1}|D_i|\ge s,\qquad
                         Q_{A_{n+1}}^-\le s^M ,
\]
and on its disk neighbourhood of radius $s^a$ that
$|\dd\theta(B_n)|\le s^M$. Then in disk arclength,
counting repetitions,
\begin{equation}\label{e:angular-arc-target}
 \int_\Gamma
   \frac{p_n\sqrt{|D_{n-1}D_{n+1}|}}{|D_n|\,|B_n|}
          \,\dd\ell\le C |\log s| .
\end{equation}
On every prescribed disk one can instead impose
$|j^1(\dd\theta(B_n))|\le s^M$ just on the arc.
\end{theorem}

Thus there can be no complete orbit in this part of
the disk. Even a crossing of a strip of width $s^c$
requires the integrand to fall below
$C s^{-c}|\log s|$ somewhere.

\begin{proof}
Use \eqref{e:plateau} at $A_{n+1}$. Along the arc
the free equations, reflection identities and terminal
twist at this vertex hold to any required power of $s$.
We can return to the rows at $A_n$ by
Theorem~\ref{t:levels}, using the three determinant
bounds. All divisions and the normalization at $A_n$
cost fixed powers of $s^{-1}$ in the required jets.
Indeed the angle changes and inverse speed factors
cost at most $e^{Cn}$, and $n\le C\log(2+|\log s|)$
by \eqref{e:threshold}. The angle $u$ at $A_n$ is a
function of $\theta$ with absolute derivative at least
one in the incident parameter.

For each fixed $J$ we have
$|j^1(\dd\theta(B_n))|\le s^J$ on the arc for large
enough $M$. For the tangential derivatives use
differences of step $s^{J+a+2}$ and the uniform
second derivative bound. For the normal derivative
use \eqref{e:log-lift} on this component of the signed
fields, taking the tangential accuracy and the cutoff
exponent sufficiently large.

Put $h=1+u+1/u$ and $l=|D_n|/p_n$.
Up to row signs and errors smaller than any required
power of $s$, normalization gives
\[
 |f|=l^{2/h}\left|\frac{D_{n+1}}{D_n}\right|,\quad
 |b|=(1+g)l^{-2(1+g)/h}\left|\frac{D_{n-1}}{D_n}\right|,
 \quad X=l^{-g/h} B_n/p_n .
\]
Indeed the second row is the one reflected on returning
to $A_{n-1}$. For $Y$ use the last expression with
$B_n$ replaced by its disk projection and the same
choice of sign. This gives \eqref{e:angular-arc} with
$K=s^{-C}$ for fixed $C$ since $X$ also agrees in
first derivatives. The powers of $l$ cancel in
$\sqrt{|fb|}/|Y|$ and the projection changes the
length by a factor tending to one. Now
\eqref{e:angular-length} proves \eqref{e:angular-arc-target}.
\end{proof}
\section{The momentum on a regular reflection}
\label{s:contact-edge}

At a nonzero twist we specify a contact form for the
contracting plane and both contracting directions.
At a given angle the remaining unknowns in the
momentum are two scalar functions.
One measures the strength of the twist, the other the
relative scale of the two directions. They enter a
single linear equation. Its two derivatives are along
the Reeb field and along the characteristic lines of
the angle surfaces. Varying the angle allows us to
solve this equation by differentiation alone.

\subsection{The two directions in the contact plane}

Use the normalization of \eqref{e:surface-momentum},
with rows $\alpha,\beta,\gamma$ of volume $m$ and
speeds $1,-1-g,-1-u$ in these units, $u>1$, $g=1/u$.
At $f=W_m(\alpha)/4\ne0$ put
\begin{equation}\label{e:edge-weights}
 \begin{gathered}
 s=\sgn f,\quad \lambda=\tfrac12\log|f|,\quad
 \Delta=u-g,\quad \rho=\tfrac12\log\Delta,\quad
 a=(2+g)/\Delta,\quad M=\Delta m,\\
 \eta=e^{\rho-\lambda}\alpha,\qquad
 b^-=e^{\rho/2+(a+1)\lambda}u^{-3/4}\beta,\qquad
 c^-=e^{\rho/2-a\lambda}u^{3/4}\gamma .
 \end{gathered}
\end{equation}
The three new forms have volume $M$ and
$-\eta\wedge\dd\eta=4s M$. Use $M$ for all subsequent
exterior operations. Write $R$ for the Reeb field of
$\eta$ and put
\[
 B=\eta\times b^-,\qquad C=\eta\times c^-,\qquad
 d=\Div B,\qquad e=\Div C .
\]
Let $b,c$ agree with $b^-,c^-$ on $\ker\eta$ and
annihilate $R$. Equivalently $b,c$ are dual to
$-C,B$ on the contact plane. Define
\begin{equation}\label{e:edge-fields}
 \begin{aligned}
 V&=(Ca)B-(Ba)C,\qquad \iota_V M=\dd a\wedge\eta,\\
 L&=4s\,\dd b(R,C)+\Div(d C+e B).
 \end{aligned}
\end{equation}
Thus $\Div V=4s Ra$. On a regular angle surface
$V$ spans the intersection of its tangent plane with
$\ker\eta$ wherever they are distinct.

\begin{theorem}\label{t:contact-edge}
The free momentum equations are equivalent to
\begin{equation}\label{e:edge-scalar}
            V\lambda+2(\Div V)\lambda=-L
\end{equation}
and the minus case of the following formulas,
\begin{equation}\label{e:edge-shifts}
 \begin{gathered}
 a_-=a,\qquad a_+=a-4/\Delta,\qquad
 \omega_\pm=\lambda\,\dd a-\tfrac12\dd a_\pm,\\
 b^\pm=b+\frac{s}{4a_\pm}\big(d-\omega_\pm(B)\big)\eta,\qquad
 c^\pm=c-\frac{s}{4(a_\pm+1)}\big(e+\omega_\pm(C)\big)\eta .
 \end{gathered}
\end{equation}
For $u\ne2$ the plus case gives the two other rows
after reflection in $\alpha$, before sorting. More
precisely, inverting \eqref{e:edge-weights} with
$b^+,c^+$ in place of $b^-,c^-$ gives those rows
divided by $f$. In particular $W(b^+)=0$ is the
vanishing of the next ordinary twist.

Replacing $B,C$ by $e^\phi B,e^{-\phi}C$ preserves $V$
and changes $L$ to $L-8s R\phi$.
\end{theorem}

The one-form $\lambda\,\dd a$ can also be read directly
from the determinants $D,D'$ on the two sides, before
normalization. For initial positive velocity density $p$
in the same coordinates,
\begin{equation}\label{e:edge-determinants}
  2\lambda\,\dd a=
       \log|D'/p|\,\dd a_-+\log|D/p|\,\dd a_+ .
\end{equation}
Indeed $f=|D/p|^{2/h}D'/D$ for $h=1+u+g$, and
$\dd a_+=-(h-2)\dd a/h$. Thus the angle term is
symmetric in the two ends of the reflection. On a
regular angle surface the equation at a tangency is
$8s(Ra)\lambda=-L$, with $Ra\ne0$. Along any other
characteristic let $J$ start at one and solve
$\dot J=(\Div V)J$ in flow time. Then
\[
                \frac{\dd}{\dd t}(J^2\lambda)=-J^2L .
\]
For example a closed characteristic with $J=1$ on
return requires the integral of $J^2L$ to vanish.

\begin{proof}
Write $b^-=b+r\eta$, $c^-=c+t\eta$. The dual frame
for $\eta,b^-,c^-$ is $U,-C,B$ with
$U=R+r C-t B$. In \eqref{e:surface-momentum} use
$\mu=(2+u+g,u,g)$ and write the original forms as
$e^{\sigma_i}\theta_i$ for
$\theta=(\eta,b^-,c^-)$. The three one-forms
\[
    \Delta^{-1}\left(\dd\mu_i+
           \sum_{j\ne i}(\mu_i-\mu_j)\dd\sigma_j\right)
\]
are $\omega+\dd a,\omega,\omega$ respectively, with
$\omega=\omega_-$. This follows from
\eqref{e:edge-weights} and
$\dd a=-2(1+u+g)\Delta^{-2}\dd\log u$.
The differences $(\mu_1-\mu_2)/\Delta$,
$(\mu_2-\mu_3)/\Delta$ are $a,1$.

We have $\dd\eta(B,C)=-4s$,
$\dd b(B,C)=-d$, $\dd c(B,C)=-e$, and
$\dd b(R,C)=\dd c(R,B)$ since $R$ preserves $M$.
Thus the equations on $B,-C$ give
\[
     4s a r=d-\omega(B),\qquad
     -4s(a+1)t=e+\omega(C).
\]
The equation on $U$ is
\[
 0=\dd b(R,C)+(\omega+\dd a)(U)
        +a Cr-(a+1)Bt-a td+(a+1)re+4s rt .
\]
Substitution and multiplication by $4s$ give
\[
 0=4s\big(\dd b(R,C)+(\omega+\dd a)(R)\big)
      +\Div\big((d-\omega(B))C+(e+\omega(C))B\big).
\]
Since $[B,C]=4sR+e B-d C$, the divergence of
$\omega(C)B-\omega(B)C$ is
$\dd\omega(B,C)+4s\omega(R)$. This proves
\eqref{e:edge-scalar}. The same bracket gives
\[
       \Div\big((B\phi)C-(C\phi)B\big)=-4s R\phi .
\]
The other term $4s\,\dd b(R,C)$ also loses $4s R\phi$
under the change of scale.

Finally the vector $v$ of \eqref{e:row-reflection} is
\[
        v=\frac{\Delta e^{\lambda-\rho}}{f}
                       \big(-4s R-\nabla\rho\times\eta\big).
\]
Here the factor $\Delta$ converts exterior operations
from $m$ to $M$. Hence $r$ changes to
$r-(4r+s B\rho)/(2-g)$ and $t$ to
$t-(4t+s C\rho)/(2-u)$ in the rows divided by $f$.
These are precisely \eqref{e:edge-shifts}, using
$\omega_+-\omega_-=-4\dd\rho/\Delta$.
\end{proof}

\subsection{Prescribing the two lines globally}

Locally any $\lambda$ can be used. It suffices to solve
for $\phi$ by integration along $R$. For a global
construction we use both functions.

Take a contact form $\eta$ on a compact oriented
three-manifold without boundary, choosing $s$ so that
$M=-s\eta\wedge\dd\eta/4$ is positive. Prescribe
two transverse oriented line fields in $\ker\eta$.
Choose generators $B,C$ with $\iota_C\iota_B M=\eta$,
ordering the lines accordingly.

\begin{theorem}\label{t:edge-right}
Suppose $u>1$ satisfies
\begin{equation}\label{e:edge-rank}
            \operatorname{rank}
             \big(\dd(R^j a)\big)_{0\le j\le5}=3
                  \qquad\text{everywhere}.
\end{equation}
There are free vacuum data with this angle, contact
form $\eta$ in \eqref{e:edge-weights} and the prescribed
two lines. The construction is differential of finite
order. It applies to smooth or analytic data and can
preserve any given solution on open sets where the
initial choices already solve the equation.

For fixed $\eta$ the condition is open and dense in
the smooth angles. On the torus with analytic $\eta$
the perturbation can be an arbitrarily small
trigonometric polynomial added to $a$.
\end{theorem}

\begin{proof}
By Theorem~\ref{t:contact-edge} it suffices to solve
\[
     P(\phi,\lambda)=8s R\phi-V\lambda-2(\Div V)\lambda=L
\]
for the change of scale and the twist. The formal
adjoint for $M$ has entries $-8s R$ and $E_a$, where
\[
   E_q\psi=\big((Cq)B-(Bq)C\big)\psi-4s(Rq)\psi .
\]
As $R$ preserves both $M$ and $\eta$, we have
$[R,E_q]=E_{Rq}$. Thus each $E_{R^j a}\psi$ is a
linear differential expression in $P^*\psi$.
The entries of these six expressions are the products
of the rows in \eqref{e:edge-rank} with the vector
\[
              (B\psi)C-(C\psi)B-4s\psi R .
\]
The Gram matrix on the three columns in the frame
$R,B,C$ is invertible. Recovering the last displayed
vector and applying $\eta$ gives a differential
operator $H$ with $HP^*\psi=\psi$. Consequently
$H^*$ is a right inverse of $P$. Apply it to the
error in any initial choice of $\phi,\lambda$, then
use \eqref{e:edge-shifts} and \eqref{e:edge-weights}
in reverse. The correction vanishes wherever the
error vanishes on a neighbourhood.

In coordinates straightening $R$ the eighteen entries
in \eqref{e:edge-rank} are independent jet coordinates
of $a$. Rank at most two costs at least four conditions.
Vary $a$ in a finite space spanning the jets through
order six at each point. The bad strata over the
three-manifold project to sets of measure zero in
the parameter space. On the torus trigonometric
polynomials suffice, and $a$ is a regular coordinate
on $u>1$.
\end{proof}
\section{Transport of the contracting plane}\label{s:contact-transport}

The twist of the positive row measures the failure of the
contracting plane to be tangent to surfaces. We consider
two ways of continuing this plane. Through a closed leaf,
a twist of one sign is subject to a restriction from
both tangential momenta. Through a reflection, two
nonvanishing twists of the same sign can preserve the
isotopy class of the plane as a contact structure.

Use regular free vacuum data, writing the coframe
$(\alpha,\beta,\gamma)$ in the normalization of
\eqref{e:surface-momentum}. Its volume is $m$, the
positive speed in these units is one, and $g=1/u$,
$u>1$. Thus $W(\alpha)m=-\alpha\wedge\dd\alpha$.

\subsection{A collar of a closed leaf}

\begin{theorem}\label{t:contact-collar}
Let $\Sigma$ be a connected closed embedded surface
with $\alpha|_{T\Sigma}=0$, $j^1 W(\alpha)=0$ on
$\Sigma$ and $u$ constant there. Use $C^6$ data.
If $u$ stays constant and $W(\alpha)$ has one weak
sign on a one-sided collar, that collar, after
shrinking, is foliated by tori tangent to $\ker\alpha$.

More generally, there are product coordinates
$(x,t)\in\TT^2\times[0,\epsilon)$ with $\Sigma=\{t=0\}$
in which
\[
 \alpha=h(\dd t-q),\qquad
 K=\dd_x q+q\wedge\dot q,\qquad
 L(t)=\min\left\{\int_{\TT^2} K_+,\int_{\TT^2} K_-\right\}.
\]
Here $q$ is tangential, the dot denotes $\partial_t$,
and $K_\pm$ are the positive and negative parts in
either orientation. With norms on a fixed flat torus,
\begin{equation}\label{e:contact-collar}
\begin{aligned}
 \|q(t)\|_1&\le C\left(L(t)+
           \int_0^t(L(s)+\osc_x u(s))\,\dd s\right),\\
 \|K(t)\|_1&\le 2L(t)+Ct\|q(t)\|_1 .
\end{aligned}
\end{equation}
\end{theorem}

In particular no assumption on the order of vanishing
is needed on the side of fixed sign. If the angle varies
by $O(t^l)$ from its value on the surface, $l\ge1$ an
integer, the twist on such a side satisfies
$\|K(t)\|_1=O(t^{2l+2})$ for $C^{l+6}$ data. Indeed
\eqref{e:contact-collar} gives $q=O(t^{l+1})$ in the
Taylor expansion. Its leading term wedges to zero with
its derivative. Use $\|K\|_1=|\int q\wedge\dot q|$.

\begin{proof}
The tangent coframe gives a torus. Start with any
product coordinates as above, so $q(0)=0$ and
$W(\alpha)m=h^2\dd t\wedge K$. Put
\[
 \Delta=u-g,\qquad a=(2+u)/\Delta,\qquad
 (s_2,s_3)=(-a,a-1),\qquad
 (l_2,l_3)=(g'(u),-1)/\Delta .
\]
With $\theta_2=\beta,\theta_3=\gamma$ and $e_1$ dual
to $\alpha$ let $\eta(V)=\dd\alpha(V,e_1)$. The last
two equations of \eqref{e:surface-momentum} say
\[
 \dd\theta_i=(s_i\eta+l_i\,\dd u)\wedge\theta_i
                 \quad\text{on }\ker\alpha,\qquad i=2,3 .
\]
Lift a tangential vector $V$ by $V^*=V+q(V)\partial_t$
and set $R_i(V)=|h|^{-s_i}\theta_i(V^*)$. Then
\begin{equation}\label{e:collar-pair}
\begin{aligned}
 \dd_xR_i+q\wedge\dot R_i={}&s_i\dot q\wedge R_i\\
 &+(l_i-s_i'\log|h|)(\dd_xu+\dot u q)\wedge R_i+O(|K|).
\end{aligned}
\end{equation}
Indeed $\eta(V^*)=V^*\log|h|+\dot q(V)+O(|K||V|)$
by replacing $e_1$ by $h^{-1}\partial_t$. The vertical
bracket of lifted coordinate fields also contributes
only $O(|K|)$.

First we can arrange $\dot q(0)=0$. In fact
$\dd_x\dot q(0)=0$ by the twist jet. On the covering
plane write $\dot q(0)=\dd H$. By \eqref{e:collar-pair}
the two forms $e^{-s_iH}R_i(0)$ are closed. As in
Section~\ref{s:closed-surfaces}, their primitives
transform by commuting affine maps. A nonzero period of
$\dot q(0)$ would give a common fixed point, since both
slopes differ from one. With origin there and primitives
$U,V$ in row order, $|U|^{s_3}|V|^{-s_2}$ would descend
and have a positive maximum, impossible in local
coordinates. Thus $H$ descends. Substituting $e^Ht$
for the old height gives the desired normalization.

Next replace the height by graphs $t+\phi(x,t)$, where
$\phi$ has mean zero and
\[
          \Div_x\big(q(x,t+\phi)-\dd_x\phi\big)=0 .
\]
Use the flat metric here. The linearization in $\phi$
at zero is the negative Laplacian on functions of mean
zero. The implicit function theorem from $C^{2,1/2}$
to $C^{0,1/2}$ gives the graphs with
$\phi(0)=\dot\phi(0)=0$. One may extend the coefficients
across the surface to apply the theorem.
In the new coordinates, again denoting the slope by $q$,
we have $q(0)=\dot q(0)=0$ and $(1+\dot\phi)q$ is
divergence free. The construction preserves the
derivatives in $t$ required above by differentiation
of the graph equation.

Stokes' theorem gives the second bound in
\eqref{e:contact-collar} since $\dot q=O(t)$.
For a divergence free one-form on a flat torus the
$L^1$ norm after removing its mean is bounded by a
constant times the $L^1$ norm of its exterior derivative.
Indeed the gradient of the Laplace Green function is
integrable. Applying this to $(1+\dot\phi)q$ gives
\[
       \|q-\bar q\|_1\le C L(t)+Ct\|q\|_1
\]
where the bar denotes the mean. The two forms $R_i(0)$
are now closed and their period matrix is invertible
by integration of their wedge. Thus the two integrals
$A_i(t)=\int q\wedge R_i$ determine the mean up to the
error just estimated. Absorbing $Ct\|q\|_1$ gives
$\|q\|_1\le C(|A|+L)$.

Finally divide \eqref{e:collar-pair} by $s_i$ and
integrate to obtain
\[
 |\dot A|\le C\big(\|q\|_1+\|K\|_1+\osc_x u\big).
\]
For the first term on the left of \eqref{e:collar-pair}
integrate by parts, differentiating $1/s_i$. All terms
with $\dd_xu$ can then be integrated by parts against
$u-\bar u$, with bounded first derivatives on their
coefficients. Since $A(0)=0$, Gronwall's inequality
proves the first bound. For constant angle and one sign
we have $q=0$, proving the assertion.
\end{proof}

\begin{corollary}\label{c:contact-bundle}
On a connected closed three-manifold at constant angle
suppose $W(\alpha)$ has one weak sign. If the contracting
plane has even one closed embedded integral surface,
the manifold is a torus bundle over a circle with that
plane tangent to the fibres.
\end{corollary}

\begin{proof}
Every such surface has a product neighbourhood by
Theorem~\ref{t:contact-collar}, since the twist jet
vanishes there by the sign. We recall the closed leaf
argument, applied only on the closure $K$ of the union
of these surfaces. The flows of the two dual tangent
fields preserve $K$, and along $K$ they preserve the
plane since $W(\alpha)=0$ there. Locally, successive
short flows from a transverse interval therefore give
product charts whose plaques starting in $K$ are
integral. In particular $K$ is a union of leaves.

Choose finitely many compact leaves spanning the classes
of all compact leaves in real second homology. If a leaf
in $K$ is noncompact, it meets some transverse interval
infinitely often. Join two intersections by a path in
the leaf, choosing the intervening interval disjoint
from the finite list. This loop can be made positively
transverse, still meeting the leaf and missing the list.
Indeed give the return path a small positive transverse
slope in successive charts, shortening the initial
interval at both ends to accommodate the displacement.
Equivalently, in a strip along the path with transverse
coordinate starting at zero, use a slope strictly
greater than the one prescribed by the plane, starting
just below the path and ending just above it.
Nearby compact leaves now have strictly positive
intersection with the loop, a contradiction.
Thus $K$ consists of compact leaves and is open, so it
is the whole manifold. The product neighbourhoods give
a circle as the space of leaves.
\end{proof}

\subsection{Opposite twists and exponential growth}

Order the rows by decreasing velocity. On the three-torus
two adjacent rows cannot have everywhere nonzero twists of
opposite signs at constant angle. The momentum is essential
here. It makes the two transverse rates have opposite signs
after averaging in suitable cones.

\begin{theorem}\label{t:opposite-pair}
Use $C^4$ data on a closed connected oriented three-manifold $M$
whose fundamental group has subexponential growth.
Choose two rows $\theta_i,\theta_j$ of adjacent
velocities and let $X$ be the remaining dual field up
to sign. Suppose $W_i=W(\theta_i)$ and $W_j=W(\theta_j)$
are of opposite weak signs. If $Xu=0$, at least one
of the two twists vanishes along a complete orbit
of $X$.

More generally, with $D=\Div_m X$ order the two rows
so that
\[
         R=\frac{\mu_k-\mu_j}{\mu_i-\mu_j}<0,
                              \qquad k\notin\{i,j\}.
\]
For each constant $r<0$ there is an invariant
probability $\pi$ for $X$ such that
\begin{equation}\label{e:opposite-angle}
  2\sqrt{-r(1-r)}\int\sqrt{-W_iW_j}\,\dd\pi
            \le\left|\int (R-r)D\,\dd\pi\right|.
\end{equation}
\end{theorem}

\begin{proof}
Orient $X$ so that the components $(a,b)$ of a
transported tangent vector in the two forms satisfy
\[
     \dot a=(RD+XL)a+|W_i|b,\qquad
     \dot b=|W_j|a+((1-R)D-XL)b ,
\]
where $L=L(u)$ has derivative $\mu_k'/(\mu_i-\mu_j)$.
Indeed the diagonal coefficients sum to $D$ and
\eqref{e:surface-momentum} gives the first. The
off-diagonal terms follow by exterior differentiation.
This is the derivative on the quotient by $X$.

Suppose first that $Xu=0$ and neither zero set contains
a complete orbit. By compactness there is a fixed time
$T$ in which the integral of each absolute twist is
uniformly positive on every segment. Otherwise centre
arbitrarily long segments at a convergent sequence of
points. The positive quadrant is invariant and after
time $T$ its image is uniformly inside, by variation
of constants. With $r=R$ constant on the orbit use
the increasing quantity in this quadrant given by
\begin{equation}\label{e:opposite-product}
   \frac{\dd}{\dd t}\log(a^{1-r}b^{-r})
       =(1-r)|W_i|b/a-r|W_j|a/b+(R-r)D+XL .
\end{equation}
Its logarithm grows at least linearly up to a uniform
constant since the two ratios stay bounded above and
below after time $T$. In reverse time use $(a,-b)$,
which gives the same growth in the other quadrant.

If \eqref{e:opposite-angle} fails for all invariant
probabilities, the same argument works with fixed $r$.
In fact the sums
$2\sqrt{-r(1-r)}\sqrt{-W_iW_j}\pm(R-r)D$ have positive
time averages uniformly over sufficiently long
intervals. Otherwise a limit of the interval measures
would contradict the hypothesis. In particular the
two absolute twists meet the condition on time $T$.
Use the geometric mean in \eqref{e:opposite-product}
in both directions. The integrated contribution of
$XL$ is bounded.

In either case we have an Anosov flow. To recall the
argument, the time $T$ matrices have all entries strictly
positive with uniform bounds above and below. On the
logarithm of the slope such matrices contract by a
uniform factor less than one, by differentiating the
fractional linear action. Intersecting successive images
gives a continuous invariant line, uniformly expanded
since the product above has positive degree $1-2r$,
uniformly bounded above and below.
Reverse time gives the contracted line. These lines lift
to invariant lines of the derivative. Indeed for a lift
of a contracted vector its images in the quotient decay
exponentially, so the successive changes of its component
along $X$ in a fixed splitting are summable. Subtract
the limiting component from the lift and argue in
reverse time for the other line. The exponential bounds
persist between iterates by compactness. The theorem of
Plante and Thurston \cite{PT} excludes this flow on $M$.
\end{proof}

\subsection{A transversal from a singular sequence}

There is a consequence even when intermediate determinants
vanish. During a sequence of subtractions the same slow
field is kept. The total number of zeros of all intermediate
determinants on its orbits is stable under perturbation,
provided a multiple zero is counted by resolving it.
In particular these zeros cannot be confined to isolated
orbits.

\begin{theorem}\label{t:singular-era}
On a connected $M$ as in Theorem~\ref{t:opposite-pair}
take $n\ge2$ successive ordinary steps, $u>n$ at the
initial vertex. Assume $Xu=0$ for the common field
$X=\alpha\times\beta$, and let both endpoint coframes
be regular on $M$. Use sufficiently high fixed finite
order depending on $n$. Then one of the following holds.
\begin{enumerate}
\item All intermediate coframes are regular and all $n$
incident twists have the same strict sign throughout $M$.
\item Some intermediate determinant vanishes and there
is a nonempty closed embedded surface transverse to $X$.
It can be taken in any neighbourhood of the union of
the intermediate zero sets. On the compact invariant
set of orbits missing all these zeros the transverse
derivative of the flow is uniformly hyperbolic.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $D_i$ for the successive determinants as in
Section~\ref{s:inertia}. If none vanishes and two
consecutive incident twists have opposite signs,
consider the vertex of the second of them. Its first
two rows are these incident rows up to nonzero factors,
since there has been no exchange of contracting axes.
Their common direction still annihilates the angle.
This contradicts Theorem~\ref{t:opposite-pair}.

\smallskip\noindent\emph{Counting zeros on a segment.}
Write $Z=\bigcup_{0<i<n}\{D_i=0\}$. Consider a point
of $Z$ and a block of vanishing determinants
$D_{a+1},\ldots,D_{a+l}$ with the two neighbours
nonzero. Use the alternating moment formula
\eqref{e:hankel} from vertex $a$, with
$\delta=2(u-a)-1$. The moment $f_1$ there has order
$l$ along the common field by \eqref{e:hankel-step}.
In the flow coordinate $x$ the determinant at step
$i$ of this block has order $i(l-i+1)$. Indeed the
leading coefficient, up to nonzero factors, is
\[
           \det\left(\frac{(l)_{j+k}}{(\delta)_{j+k}}
                                     \right)_{0\le j,k<i}.
\]
Use descending products as in
Theorem~\ref{t:alternating-boundary}. The argument
there by polynomial evaluation applies since
$i\le l$ and $\delta>2l$. Terms above the degree
of the monomial have zero leading coefficient.
Thus on any compact flow segment the zeros are isolated
and finite.

With the two ends of a segment outside $Z$ count
the zeros after a small generic perturbation of the
row functions in the flow coordinate, keeping $D_n$
nonzero. We may work in a single flow tube by pullback.
Only the two rows on a transverse section and their
derivatives along the tube enter the determinant ratios,
since the common direction is fixed. The angle can be
kept fixed along each trajectory. No momentum constraint
is used in the perturbation.

We check independence of the count. A block of at
least $l$ zeros at a regular restart requires $l$
independent jet conditions, given by the vanishing of
$f_1$ through order $l-1$. These are independent since
the first moment uses the first derivative of the
projective coordinate of the row. Passage to a regular
restart is submersive in these jets by reflecting back
as in Proposition~\ref{p:exterior-index}. This works
already for the two transverse rows depending on one
variable, since each change of pair and its inverse
use just those functions. Hence generic perturbations
on a segment have only simple zeros. On a homotopy
between two such perturbations we can avoid blocks
of length three and be transverse to blocks of length
two. For these assertions one may add small polynomials
in the flow coordinate times cutoffs and use Sard's
theorem, reserving the ends of the homotopy. The
polynomials span every required jet at any given point.

At a double block use flow coordinate $x$ centred
at the collision and parameter $y$ of the homotopy.
The first moment has leading terms $A x^2+B y$,
$AB\ne0$, giving $y$ weight two. In the next determinant
the leading terms up to a nonzero factor are
\[
       f_1\partial_x^2 f_1-\frac{\delta-1}{\delta}
                              (\partial_x f_1)^2
            \ \sim\ 2AB y-2A^2\frac{\delta-2}{\delta}x^2 .
\]
Indeed the nonlinear terms in the moment recursion
have higher weight. Two simple real zeros are exchanged
between the two determinants as $y$ changes sign.
There is no change of the total count. Simultaneous
collisions in disjoint blocks add separately. This
proves independence and also local constancy for
segments with ends off $Z$, including variation of
the trajectory. Every isolated intersection with
$Z$ counts positively. Perturb the first moment of
one block to have a simple zero there and then make
the other tests generic, retaining this zero nearby.

\smallskip\noindent\emph{A circle coordinate.}
For the flow $\phi_t$ and $x\in M$, count the times
of intersection with $Z$ with the above positive
integer multiplicities. Choose smooth nondecreasing
$\psi$ equal to zero below $-\epsilon$, one above
$\epsilon$, and with positive derivative in between.
Put
\[
    a(x)=\sum_{\phi_t(x)\in Z,\ |t|<\epsilon}\psi(-t)
                                      \pmod{1}.
\]
The function and its flow derivative are continuous,
by local constancy of the count on small intervals
about each intersection. The derivative is the
corresponding sum of $\psi'(-t)$, positive wherever
$a\ne0$ and on $Z$. If $Z\ne\varnothing$, choose a
nonzero value attained with positive derivative.
It is still attained after close smooth approximation
of the function and its flow derivative, and the level
remains transverse by compactness. Such approximation
follows by convolution in flow boxes using local lifts
and patching the small differences by a partition of
unity. This gives the closed surface, localized as
claimed by choosing $\epsilon$ small.

Finally the saturation of $Z$ is open by the same
local constancy. On the complementary compact invariant
set all the $D_i$ are bounded away from zero. The
matrix $H$ of Lemma~\ref{l:path} is invertible
throughout $M$ and indefinite when $Z\ne\varnothing$
since a definite matrix has definite leading blocks.
Thus on each of the finitely many invariant pieces of
fixed determinant signs there is a pair of consecutive
opposite twists. The cone proof of
Theorem~\ref{t:opposite-pair} gives uniform hyperbolicity
there. Changing speed by a positive bounded factor with
bounded inverse preserves the estimates on the quotient
by the flow. This proves the theorem.
\end{proof}

For example take $\alpha=\dd y+\sin x\,\dd z$,
$\beta=\dd z$, $\gamma=\dd x$ on a flat coordinate
torus at constant $u>2$. Momentum vanishes directly.
The first determinant has two zero tori while the
second has constant strict sign by \eqref{e:hankel}.
The common field crosses both tori.

\subsection{The multiplicity and the orientation of the positive space}

The circle coordinate above also records an invariant
of the matrix $H$ before any zeros are resolved.

\begin{proposition}\label{p:era-orientation}
In Theorem~\ref{t:singular-era} a block of $l$
consecutive zero determinants between two nonzero
ones contributes
\[
                     \left\lfloor(l+1)^2/4\right\rfloor
\]
to the count on an orbit. The class of $a$ in
$H^1(M;\ZZ)$ is even. The reduction of half this class
modulo two is the first Stiefel--Whitney class of the
positive eigenspaces of $H$.
\end{proposition}

\begin{proof}
In the local calculation of a block change the first
moment from $x^l$ to $x^{l-1}(x-\epsilon)$ at leading
order. More precisely use the projective coefficient
of the regular starting pair to perturb its first
moment by $-c\epsilon x^{l-1}$ near zero, where
$c x^l$ is the original leading term. This change can
be reflected back since the initial and restart vertices
are regular. It leaves a block of length $l-1$.
Scale $x=\epsilon y$. After removal of the factor
$y^{i(l-i)}$ at zero, the leading polynomial of the
$i$th determinant, $1\le i\le l$, is proportional to
\[
     \det\left[
       \frac{(l)_k}{(\delta)_k}
                 \left(y-\frac{l-k}{l}\right)
               \right]_{k=r+s,\ 0\le r,s<i}.
\]
Indeed only derivatives of $y^{l-1}(y-1)$ enter the
leading moments. The convergence after division holds
in $C^1$ on compact intervals by taking sufficiently
many derivatives before division. In the range
$\epsilon=o(|x|)$ the original nonzero monomial is
still leading by the same Taylor expansion.

Put $\nu_k=(l)_k/(\delta+1)_k$, $b=(\delta+1-l)/l$.
The entries are proportional to
$y\nu_k-(y+b)\nu_{k+1}$, so the polynomial is a
nonzero multiple of
$(y+b)^i p_i(y/(y+b))$ for the monic orthogonal
polynomial of degree $i$ with moments $\nu_k$. In
fact this follows by column subtraction in the
moment determinant with last row $1,t,\ldots,t^i$.
The leading minor is nonzero by the same polynomial
evaluation as above. For $0<t<1$, $p_i$ is proportional
to
\[
 t^{l+1}(1-t)^{\delta+2-l}
      \partial_t^i\big(t^{i-l-1}(1-t)^{i+l-\delta-2}\big).
\]
This is the Rodrigues formula. For the weight
$t^{A-1}(1-t)^{B-1}$ with $A,B>0$ it follows by
integration by parts. The normalized moments are
$(-A)_k/(-A-B)_k$, so the polynomial identities
continue rationally to $A=-l$, $B=l-\delta-1$.

The two powers inside the derivative are strictly
negative. Every even derivative is positive since
the product is a positive mixture of exponentials,
using the gamma integral on each factor. Each odd
derivative therefore increases from negative to
positive infinity. Outside $(0,1)$ the polynomial
has no zeros by the product rule, as the terms have
one sign. Thus for every odd $i$ there is one
additional simple zero and for every even $i$ none.
There is no root at $y=-b$ since $p_i$ is monic.
The count increases from that of the shorter block
by $\lceil l/2\rceil$, proving the formula.

Now evaluate the circle class on a loop. We may use
a small perturbation so that only single zeros occur
on it, transverse both to the loop and to $X$, and
no two occur together. Indeed shearing the first row
by a multiple of the second preserves $X$ and allows
all the first moment jets in the flow direction.
At simple zeros the derivatives of $D_i$ with respect
to the moments of index $2i-1$ are nonzero by
\eqref{e:hankel}, since the preceding minor is nonzero.
Together with the block argument above this gives the
required transversality. Neither class changes, by
continuity of the circle coordinate and invertibility
of $H$.

Use the pivots $d_i$ of Section~\ref{s:inertia}, starting
at zero. At a crossing $d_i=0$ put
$e=\sgn(\partial_{\rm loop}d_i)$, $s=\sgn(Xd_i)$.
The contribution to the degree is $es$ by the definition
of $a$, using a sufficiently short interval.
The two pivots $d_i,d_{i+1}$ have opposite signs
and exchange them. Hence $\sum e=0$ by following the
sum of the indices of positive pivots around the loop.
Thus the degree is even, and half the degree modulo
two counts the crossings with $s=-1$.

Orient the positive space between crossings by projecting
onto it the columns of $R^{-1}$ belonging to positive
pivots, in increasing order. At the crossing
$R^{-1}=U(I+\tau e_{i,i+1})$ for a regular invertible
$U$ by Lemma~\ref{l:path}. Here
$\tau=-(Xd_i)/(2(p_i+p_{i+1})d_i)+O(1)$ with the
successive signs chosen by the first swap in
\eqref{e:hankel}. On the side $d_i<0$, the column
$i+1$ therefore tends in direction to $s$ times the
direction of column $i$ on the other side. The projection
remains invertible on the limiting span since $H$ is
nonnegative there. Thus precisely the crossings with
$s=-1$ reverse orientation.
\end{proof}

The count also applies to a sequence read backwards
from a regular final coframe. In this application the
last determinant itself can have zeros.

\begin{corollary}\label{c:era-local}
On an open set $U$ take $n\ge2$ alternating reflections
in two rows of a regular coframe, with first velocities
$\mu,\nu$, $q=-(\mu+\nu)>0$. Assume
$\mu>(n-1)q$ or $\mu<0$. With the regularity of
Theorem~\ref{t:singular-era}, suppose $D_{n-1},D_n$
have no common zero. Then
$Z=\bigcup_{0<i<n}\{D_i=0\}$ has an even integral
intersection class on $U$. Paths off $Z$ contribute
zero and forward segments of $X$ with ends off $Z$
count every intersection positively, with the
multiplicities of Proposition~\ref{p:era-orientation}.
Here $X$ is the cross product of the first two rows.
\end{corollary}

\begin{proof}
Every block is still bounded by nonzero neighbours.
For $\mu>(n-1)q$ the parameter of a block of length
$l$ after $a$ reflections is
$\delta=2(\mu/q-a)-1>2l-1$. This suffices in both
proofs. The moments through index $2l+1$ have nonzero
divisors, and the two powers in the Rodrigues formula
remain negative. For $\mu<0$ start at the right neighbour
of the block and exchange the rows. The first velocity
there is $(a+l)q-\mu$, giving the same bound. This
reversal changes neither the multiplicity nor isolation
on the common line. Constancy of the angle along $X$
is unnecessary since derivatives of the coefficients
give lower derivatives of the first moment in the
leading term calculation.

For clarity, in a small flow box with end sections
off $Z$, assign to each point off $Z$ the count from
the lower section to that point. On overlaps two such
counts differ by a locally constant integer extending
across $Z$, by the segment argument. Sum differences
of counts along a path subdivided with vertices off
$Z$ to get the intersection number. This is invariant
under homotopies relative to the ends by subdivision
and density of the complement. Finally on a generic
loop use the sum of $i-(n-1)$ over positive pivots
$d_i$, $0\le i<n$. The last pivot has weight zero,
so changes at $D_n=0$ alone do not affect the sum.
Its other jumps are $-e$ in the notation above.
They sum to zero, proving evenness.
\end{proof}

\subsection{Two twists of the same sign}

Suppose now the coframe is defined on a closed oriented
three-manifold. In the notation of
Section~\ref{s:closedflux} put
\[
 \begin{gathered}
 X=\alpha\times\beta,\quad f=W(\alpha)/4,\quad
 E=2-g,\quad N=\beta\cdot\curl\alpha,\\
 \alpha'=f\beta+\tau\alpha,\qquad
 E\tau=N-\tfrac12 X\log|f| .
 \end{gathered}
\]
The contracting planes before and after reflection
are $\ker\alpha$ and $\ker\alpha'$. When the two twists
are nonzero these are contact structures. A path through
contact structures is a more restrictive comparison than
a homotopy through planes.

\begin{theorem}\label{t:contact-reflection}
Let the data be $C^6$. If $W(\alpha)W(\alpha')>0$
everywhere and the angle $1<u<2$ is constant, the two
cooriented planes are isotopic through contact structures.

For variable angle put
\[
 D=\Div_{fm}X,\qquad R=(u-g)/E,\qquad V=2/E-R .
\]
The same conclusion holds if for some constant $0<r<1$
\begin{equation}\label{e:contact-margin}
       q=(R-r)D-(XV)\log|f|
                  <4\sqrt{r(1-r)W(\alpha')/f}
\end{equation}
everywhere.
\end{theorem}

Thus along a sequence of ordinary passages of one sign
the isotopy class is unchanged as long as the indicated
bound holds at each reflection. In the constant angle
case this applies to words consisting entirely of
single-passage eras.

\begin{proof}
We compare the two planes by following their common line.
The only obstruction to reaching one plane from the other
by this flow will be a finite set of repelling circles.
We give the extension over these circles explicitly.

\smallskip\noindent\emph{The transverse equations.}
With $\Omega=fm$ we have
$\iota_X\Omega=\alpha\wedge\alpha'$. By
\eqref{e:angular-riccati} the coefficient of $\alpha$
in $\lie_X\alpha$ in this pair is
\[
 N-4\tau=R D+V X\log|f|-(Xg)/E .
\]
Put $H=V\log|f|+\log E$ and
$(\lambda,\mu)=(e^{-H}\alpha,e^H\alpha')$. Then
\begin{equation}\label{e:contact-pair}
\begin{aligned}
 \lie_X\lambda&=(rD+q)\lambda+b\mu,& b&=4e^{-2H},\\
 \lie_X\mu&=-c\lambda+((1-r)D-q)\mu,&
 c&=e^{2H}W(\alpha')/f .
\end{aligned}
\end{equation}
Indeed the trace is $D$ and the off-diagonal entries
are determined by the twists. Both $b,c$ are positive
and $q<2\sqrt{r(1-r)bc}$. For constant $1<u<2$
take $r=R$. Interchanging $\lambda,\mu$ and reversing
$X$ replaces $r$ by $1-r$ with $q$ unchanged. Thus
assume $r\ge1/2$. We use the orientation of $\Omega$.

Along the flow $\phi_t$ of $X$, write the covectors
$\phi_t^*(\lambda,\mu)$ in the initial pair as the rows
of $P(t)$, $P(0)=I$. Thus $P'$ is the matrix in
\eqref{e:contact-pair} times $P$. Both row angles
increase strictly, their rates being $b\det P$ and
$c\det P$ divided by the respective squared lengths.
Let $S$ be the set on which the first angle never reaches
$\pi/2$ in positive time. It is closed by strict increase.
It is forward invariant since once the second row has
turned, its first entry is negative as long as the first
angle is below $\pi/2$. Reaching the second row of a
later starting point would therefore force a crossing.

On $S$ write
\[
   P=\begin{pmatrix}1&0\\-w&1\end{pmatrix}
      \begin{pmatrix}A&B\\0&C\end{pmatrix},
       \qquad A,C>0 .
\]
We have
\[
 w'=c-((2r-1)D+2q)w+bw^2,\qquad w(0)=0 .
\]
For $t\ge1$ the function $w$ is bounded above and
away from zero uniformly. Indeed its derivative is
positive near zero and large values would cause
finite time blowup. For $r=1/2$ the derivative is
bounded below by a positive constant on this range,
so $S$ is empty. Otherwise
\begin{align*}
 (2r-1)(\log A)'&=r c/w+(1-r)bw-q-r(\log w)',\\
 (2r-1)(\log C)'&=(1-r)c/w+r bw-q-(1-r)(\log w)' .
\end{align*}
The terms before the logarithmic derivatives have a
common positive lower bound. Hence $A(t)/A(s)$ and
$C(t)/C(s)$ grow at least as $c_0e^{c_0(t-s)}$
for $t\ge s\ge0$. Since $(B/A)'=bC/A$, this gives
\[
 \frac{|B(t)|}{A(t)C(t)}
    \le\int_0^t \frac{b(s)}{A(s)}
                  \frac{C(s)}{C(t)}\,\dd s
    \le C_0 t e^{-c_0t}.
\]
Thus $P(t)^{-1}$ decays uniformly exponentially on
$S$. Equivalently the flow expands uniformly transverse
to $X$ there.

\smallskip\noindent\emph{The exceptional orbits.}
Fix $L$ so large that the inverse transverse derivative
over time $L$ on $S$ has norm below $1/4$ in a fixed
metric. On small normal disks of uniform radius centred
at $x_n=\phi_{nL}(x)$, $x\in S$, the backward maps to
the previous disks, projected along the flow, are
contractions of ratio at most $1/2$. This follows by
compactness and the derivative bound at the centres.
Take a convergent subsequence of the $x_n$. Between
two sufficiently close terms far apart in time the
composite backward map, closed by the short projection
to the later disk, contracts a disk of half the radius
into its interior. Its fixed point gives a repelling
periodic orbit. The whole smaller disk tends uniformly
to that orbit in backward time by iteration, since the
return times are bounded above and away from zero.
Infinitely many later terms project into this disk.
Following them back shows that $x$ lies on the orbit.
Such orbits are isolated in $S$ by the same backward
attraction, hence finite in number.

On the complement of $S$ let $\tau_*(x)>0$ be the first
time the first row reaches angle $\pi/2$. It is smooth
to the available order. For $F(x)=\phi_{\tau_*(x)}(x)$,
$F^*\lambda$ is a positive multiple of $\mu$, since
$\lambda(X)=0$. Contact volumes give $1+X\tau_*>0$.
Consequently $F_s(x)=\phi_{s\tau_*(x)}(x)$, $0\le s\le1$,
are embeddings, by strict increase on each orbit and
degree one on periodic orbits. The pullbacks of $\lambda$
give the isotopy if $S$ is empty.

\smallskip\noindent\emph{Filling the tubes.}
Use coordinates $(z,v)\in S^1\times\RR^2$ near a
repelling orbit, oriented by $\Omega$, in which
\[
 X^z=1+O(|v|),\qquad X^v=M(z)v+O(|v|^2),\qquad
                         M+M^t>0 .
\]
For the last condition use the transverse metric
obtained by integrating the squared length under
the linearized backward flow from time zero to infinity.
Its derivative under forward transport is the original
squared length. Take an oriented orthonormal trivialization
for this metric. Put $v=l e$, $e=(\cos\rho,\sin\rho)$,
and let $J$ be rotation by $\pi/2$.

Write $\omega_s=(1-s)\lambda+s\mu$ and denote by
$a_s(z)$ its transverse row at $v=0$. An inner path
of contact forms on a small tube is
\[
       \omega_s+k_s a_s Jv\,\dd z,\qquad k_s=K s(1-s).
\]
Indeed at the core its negative contact volume in
these coordinates is
$\det(a_s,a_s'+a_sM)+k_s|a_s|^2$, with the prime
denoting the $z$ derivative. This is positive for
all $s$ with $K$ large since it is positive at the
ends and $a_s\ne0$. On a torus of small radius the
tangential components in $(\dd\rho,\dd z)$, divided
by $l$, are
\begin{equation}\label{e:contact-meridian}
       (a_s Je,-a_s M e+k_s a_s Je)+O(l)
\end{equation}
also in the first $\rho$ derivative. The displayed
linear map of $e$ has negative determinant by positivity
of $M+M^t$. This holds also with any fraction of $k_s$.
Thus the angle of the tangential components decreases
strictly with $\rho$.

Fix one such torus $T$ in each tube. We adjust $F_s$
so the exterior pullback on $T$ is proportional to
$\omega_s$. The region swept from $T$ up to $F(T)$
has coordinates
$(x,y)\mapsto\phi_{y\tau_*(x)}(x)$ for $x\in T$,
$0\le y\le1$. Indeed $X$ points strictly out of all
tubes and no orbit can reenter. These charts extend
slightly past both ends. For each $x$ there is a unique
$y_s(x)$ in the interval where the transported first
row has the direction of $\omega_s$. Postcompose $F_s$
by a diffeomorphism along the $y$ intervals sending
$s$ to $y_s(x)$, equal to the identity for $s=0,1$
and supported in the extended charts. For example
move the point along the straight segment at constant
speed with a smooth cutoff centred on the moving point.
The resulting pullback is proportional to $\omega_s$
on $T$ as a full covector. Normalize the exterior forms
by positive factors near $T$ to agree there and at
$s=0,1$ throughout a collar. One can divide by their
coefficient along $\omega_s$ in orthogonal projection.

Across a thin collar just inside $T$ interpolate the
inner and exterior forms by a cutoff in $l$. By
\eqref{e:contact-meridian} all convex combinations
on $T$ have tangential angle $\theta$ with
$\theta_\rho<0$. Thus this holds throughout the
collar. After positive normalization there the form is
\[
         \cos\theta\,\dd\rho+\sin\theta\,\dd z+P\,\dd l .
\]
Adding $A(s,l)\cos\theta\,\dd l$ changes its contact
volume by
$A(s,l)\theta_\rho\,\dd l\wedge\dd\rho\wedge\dd z$,
as follows by differentiation. The desired sign is
negative. It already holds near both ends of the
collar and of the parameter interval. Thus a
nonnegative cutoff $A$ supported in the interior
and sufficiently large on the remaining compact set
completes the isotopy.
\end{proof}

\subsection{The contact structure at a last reflection}

At a last reflection the outgoing plane is integrable.
There is then a second way of using the diagonal terms
of \eqref{e:contact-pair}. They give a common transverse
flow preserving volume. This puts a restriction on the
incident contact structure even if one has no information
on the derivatives of the flow at long times.

\begin{theorem}\label{t:contact-terminal}
Suppose $W(\alpha)$ is nowhere zero and $W(\alpha')=0$
on a closed connected oriented three-manifold other than
$S^1\times S^2$. Let the angle $u\ne2$ be constant
and the data $C^8$. On $\TT^3$ the incident contact
structure is universally tight. The conclusion on other
manifolds holds if $u\ge(1+\sqrt3)/2$ or if
$\ker\alpha'$ has a compact leaf.
\end{theorem}

Universal tightness excludes an overtwisted disk even
on the universal cover. For example, starting from an
overtwisted positive row at the golden ratio, a regular
sequence of ordinary reflections of one sign cannot end
in an integrable positive row. Indeed all the intermediate
contact structures are isotopic by
Theorem~\ref{t:contact-reflection}.

\begin{proof}
With $r=R$ the pair \eqref{e:contact-pair} now has
$q=c=0$. First there is a smooth closed two-form
positive on $\ker\mu$, with orientation induced by
$\mu$ and $\Omega$. Indeed the reflected data satisfy
the free momentum and have constant angle. Thus either
the leaves are the fibres of a torus bundle by
Corollary~\ref{c:contact-bundle}, or every leaf is
noncompact. In either case each point belongs to a
closed positive transversal. In the bundle join the
ends of a section over a cut circle using a path in
the fibre. For a noncompact leaf take the return path
of the preceding proof through the given point, making
its transverse displacement zero there. On a thin
tube around an embedded transversal use a positive
area form on its normal disk cut off near the edge
and pulled back along the circle. A finite sum gives
the asserted form.

We seek a smooth closed two-form $\Xi$ positive
on both planes. If none exists, separate the subspace
of pairs
\[
      (\lambda\wedge\Xi/\Omega,\ \mu\wedge\Xi/\Omega)
\]
in the continuous functions from the open cone of
strictly positive pairs. This gives finite positive
measures $A,B$ annihilating the subspace, with
$A\ne0$ by the preceding paragraph. Test with
$\dd(k\mu)$ and $\dd(k\lambda)$, using smooth
approximation for $C^1$ forms. We get
\[
 \int (Xk+(1-r)Dk)\,\dd A=0,\qquad
 \int (Xk+rDk)\,\dd B=\int bk\,\dd A .
\]
Let $J_t=\exp\int_0^t D\circ\phi_s\,\dd s$. Since
$\partial_t J_t^z=(X+zD)J_t^z$ for any constant $z$,
\begin{equation}\label{e:contact-jensen}
 \int J_t^{1-r}\,\dd A=A(M),\qquad
 \frac{\dd}{\dd t}\int J_t^r\,\dd B=\int bJ_t^r\,\dd A ,
\end{equation}
where $M$ denotes the manifold.

For $u\ge(1+\sqrt3)/2$ we have $r\ge1/2$, $r\ne1$.
The power $r/(1-r)$ is at least one or negative.
Jensen's inequality gives $\int J_t^r\,\dd A\ge A(M)$.
If the leaves are compact, $\mu$ is a nonzero multiple
of a closed form pulled back from the circle, so
$J_t^{1-r}$ is bounded above and away from zero by
$\phi_t^*\mu=J_t^{1-r}\mu$. Again the rightmost
integral in \eqref{e:contact-jensen} has a positive
lower bound. Both cases contradict positivity on
integrating back to arbitrarily negative time.

\smallskip\noindent\emph{The remaining angles on the
three-torus.}
For $0<r<1/2$ and no compact leaf we use the fact that
the foliation has a nonatomic invariant transverse
measure of full support. We recall the argument.
There is a closed positive transversal meeting every
leaf. Indeed mutual reachability by positive transverse
paths gives open equivalence classes since each point
lies on a positive loop. Thus one can join a finite
collection of loops whose saturations cover, smoothing
the joins while retaining the covering.

By Novikov's closed leaf theorem \cite{Novikov} no
positive transversal is null homotopic. Hence in the
universal cover every lifted leaf is properly embedded
and separating. In fact it meets any transverse interval
at most once, by closing a second crossing along the leaf
with a small positive slope. Consider all lifts of the
chosen loop, continued for all time. If two meet the
same leaf, they meet all its translates under the deck
transformation of the loop, the same transformation for
both by commutativity. Between consecutive translates
they meet the same leaves by separation. Thus their
saturations coincide. These open saturations cover,
so a single lift parametrizes the leaf space.

The deck transformations on that line commute with
the unit translation and give commuting $C^2$ circle
diffeomorphisms. There is no finite orbit, since it
would give a leaf meeting the chosen transversal
finitely often and hence compact. For the last assertion
use a finite cover by smaller foliation boxes where
plaques are transported to intervals on the loop.
Some generator therefore has irrational rotation number.
Otherwise powers of all the generators have fixed points
and these powers have a common fixed point, by taking
limits of iterates successively in the preceding fixed
sets. By Denjoy's theorem the irrational generator is
conjugate to a rotation, so all act by rotations in that
coordinate. Circle length gives the required measure.

Now \eqref{e:contact-jensen}, integrated backwards,
gives $\int_{-\infty}^0 J_t^r\,\dd t<\infty$ for
$A$-almost every starting point. At such a point
$\sum_{n\ge0}J_{-n}^{1-r}<\infty$ since $1-r>r$
and the logarithmic derivative is bounded. These are
the transverse derivatives of transport in the
foliation, in units of $\mu$. Consequently a fixed
small transverse interval is carried to intervals
of lengths tending to zero. Indeed the successive unit
transports in uniform transverse charts have uniformly
Lipschitz log derivatives. Starting with length $l$,
the transported lengths are bounded by
$2lJ_{-n}^{1-r}$ by induction, taking
$2Cl\sum J_{-n}^{1-r}<\log 2$ for a Lipschitz bound
$C$ and $l$ small enough for the charts. This contradicts
invariance, since on a finite family of compact
transversals the masses of shrinking intervals tend
uniformly to zero.

\smallskip\noindent\emph{The filling.}
The field obtained by contracting a smooth volume form
to $\Xi$ preserves volume and is transverse to both
planes. Approximate the foliation by a contact structure
of sign opposite to the incident one, keeping this
transversality. The contact approximation and filling
theorems of Eliashberg and Thurston
\cite[Theorems 2.4.1 and 3.2.4, Propositions 3.2.2
and 3.5.5]{ET} give universal tightness, taking the
orientation in which the incident contact structure is
positive. One may first smooth the latter in $C^1$
through contact structures transverse to the field.
\end{proof}

\subsection{The Hopf invariant through intermediate zeros}

We now allow both signs and also intermediate vertices
where none of the individual rows can be read by division.
Use the Cartesian trivialization on $\TT^3$. As in
Section~\ref{s:inertia} the signs are those of the
continued rows. The extension of the spin lift there
compares frames on curves. To compare them in dimension
three we displace the zeros into complex jets. The
resulting circles contribute winding numbers which
cancel between consecutive edges.

\begin{theorem}\label{t:hopf-path}
Take a continuous family over $\TT^3$ of invertible
real free jets and a fixed finite path in the reflection
tree. Use the requisite jet orders and nonzero velocity
divisors, including the reflection in a specified final
axis $i$. Suppose the signed row $S_i$ there is nowhere
zero. Its direction has the same Hopf invariant as
the initial positive direction. No determinant along
the path, including the last one, is required to stay
nonzero.
\end{theorem}

The jets here need not be derivatives of a single field.
All the topological comparisons use only continuous
dependence on the point of the torus.

\begin{proof}
Keep the axis names before sorting and number the
vertices $0,\ldots,n$. We may ignore fixed signs and
use \eqref{e:row-reflection} in either direction.
Write $a_k$ for the axis reflected at vertex $k$, with
velocity $p_k$, using the specified endpoint axis as
$a_n$. Consecutive axes differ. Indeed backtracks
cancel and if $a_n=a_{n-1}$ the signed row is unchanged
up to sign so we may omit the last edge. Append one
reflection on $a_n$, choosing any $a_{n+1}\ne a_n$.
Increase the jet order by freely filling unused
coefficients as necessary. In this proof write
\[
 S_k=D_k\theta^{(k)}_{a_k},\qquad
 X_k=\theta^{(k)}_{a_k}\times\theta^{(k)}_{a_{k+1}} .
\]
Thus for $0\le k<n$,
\begin{equation}\label{e:hopf-adjacent}
 S_k\times S_{k+1}=D_{k+1}^2 X_k,\qquad
 X_{k+1}=-X_k\quad\text{or}\quad
 X_k\times X_{k+1}=\pm S_{k+1}.
\end{equation}
These identities hold also for complex jets, using
bilinear cross products.

\smallskip\noindent\emph{Adjacent determinants.}
For every $k\le n$, simultaneous zeros of $D_k,D_{k+1}$
force $S_k=0$. To see this use the leading block $H_k$
of \eqref{e:path-matrix}, with $\delta=\det H_k$.
Write $H_{k+1}$ in blocks as
$\left(\begin{smallmatrix}H_k&v\\v^t&h\end{smallmatrix}\right)$
and the corresponding columns of $M$ as $(M_k,m_*)$.
Then
\[
 \delta\theta^{(k)}_{a_k}
     =\delta m_*-M_k\adj(H_k)v,\qquad
 \det H_{k+1}=\delta h-v^t\adj(H_k)v .
\]
The first identity eliminates the upper part of the
last column of $R$ using $H=R^tdR$. Its left side is
a fixed sign times $S_k/D_0$. Both identities extend
by Lemma~\ref{l:path}. When both determinants vanish,
the symmetric adjugate has rank at most one and its
quadratic form vanishes on $v$. Thus it kills $v$.
In particular $D_n,D_{n+1}$ have no common zero on
the given family.

We may make an arbitrarily small smooth perturbation
in complex jet space so that each $D_k$ is transverse
to zero and no consecutive two vanish together. Here
are the details. At $D_{k-1}\ne0$ use the jet at
vertex $k-1$, putting $\alpha,\beta$ for the rows on
$a_{k-1},a_k$ and $d=W(\alpha)/(4p_{k-1})$. Then
$D_k=dD_{k-1}$ and, at $d=0$,
\begin{equation}\label{e:hopf-ratio}
 S_k=z S_{k-1},\qquad
 z=-\frac{X_{k-1}d}{2(p_{k-1}+p_k)},\qquad
 D_{k+1}=-z^2D_{k-1}.
\end{equation}
Indeed $S_k/D_{k-1}=d^2\beta+z\alpha$ with the
extension $z=(d\beta\cdot\curl\alpha-X_{k-1}d/2)/
(p_{k-1}+p_k)$. Its twist is
$4p_{k-1}\,d\,z^2+2d\,z(X_{k-1}d)+O(d^2)$, giving the last
identity. The two conditions $d=X_{k-1}d=0$ are
independent complex jet coordinates. Passage to this
regular vertex is a submersion in the required orders,
by varying the resulting jets and reflecting back as
in Proposition~\ref{p:exterior-index}. Inductively the
simultaneous zeros of adjacent determinants therefore
have complex codimension at least two. Off them each
vanishing determinant has nonzero differential.
This proves the perturbation assertion by transversality
in three real dimensions. The conditions use only
algebraic identities of the jets, so complexification
requires no analytic assumption on the family.

Put $C_k=\{D_k=0\}$, oriented by the complex normal
coordinate $D_k$. The lists $S_k,X_k$ are nonzero
on the perturbed family by \eqref{e:hopf-ratio} and
\eqref{e:hopf-adjacent}, including at the last vertex.
For the original endpoint, $X_n$ is also nonzero since
the appended reflection preserves this exterior product
and either $D_n$ or $D_{n+1}$ is nonzero.

\smallskip\noindent\emph{The rotation contributed by a circle.}
Normalize in the Hermitian norm. For a pair $S,X$
with $S\cdot X=0$ form the matrix in $SU(3)$ with rows
\[
     F(S,X)=
       (\widehat S,\ \widehat X\times\overline{\widehat S},
                         \ \overline{\widehat X}) .
\]
For a smooth matrix map $F$ use
$\mathcal I(F)=\int_{\TT^3}\tr((\dd F\,F^{-1})^3)$,
with exterior products. This integral is homotopy
invariant and additive on products. Indeed its form is
closed, and the mixed terms for $FG$ equal
$-3\dd\tr(F^{-1}\dd F\wedge\dd G\,G^{-1})$. Thus the
invariant applies also by smoothing to continuous maps.
For a real frame it is a fixed nonzero multiple of
the Hopf invariant of the first row. In fact with
$\omega=\dd F\,F^{-1}$ the pullback of normalized
sphere area is
$\omega_{12}\wedge\omega_{13}/(4\pi)=-\dd\omega_{23}/(4\pi)$,
and $\tr(\omega^3)=6\omega_{12}\wedge\omega_{13}
\wedge\omega_{23}$.

Changing $X_{k-1}$ to $X_k$ with $S_k$ fixed contributes
nothing by \eqref{e:hopf-adjacent}. Interpolate between
independent vectors or rotate the sign by a complex
phase. For the change from $S_{k-1}$ to $S_k$ with
$X_{k-1}$ fixed the relative matrix lies in the upper
$SU(2)$. There the integral is a fixed nonzero multiple
of the degree of the first row $(a,b)$ in the unit
three-sphere, since the trace form is an invariant
volume form. Now
\[
   b=\frac{|X_{k-1}|D_k^2}{|S_{k-1}||S_k|},
           \qquad a|_{C_k}=z/|z|.
\]
Consequently the degree, up to a common orientation
sign, is twice the winding of $z$ on $C_k$. Indeed use
a regular phase of $a$ on the circles and take a nearby
target with $b$ small and positive. The two roots in
the normal disk contribute the same sign.

By \eqref{e:hopf-ratio} this doubled winding is
\[
   \mathrm{wind}_{C_k}D_{k+1}
              -\mathrm{wind}_{C_k}D_{k-1}.
\]
The neighbouring terms cancel in the sum over
$1\le k\le n$. Indeed applying Stokes' theorem to
$\dd\arg D_k\wedge\dd\arg D_{k+1}$ off small tubes
gives $\mathrm{wind}_{C_k}D_{k+1}
=\mathrm{wind}_{C_{k+1}}D_k$. The initial term is
zero since $D_0$ never vanishes. The last term is
zero too, since on $C_n$ the real part of $D_{n+1}$
stays away from zero for all sufficiently small
perturbations, by the original endpoint condition.
Thus the two endpoint integrals agree. Their frames
are homotopic to the original real frames by closeness.
Any two rows of the initial coframe have homotopic
directions by independence. This proves the theorem.
\end{proof}

\subsection{The angle required by a nonzero Hopf invariant}

\begin{corollary}\label{c:hopf-angle}
Suppose a path of Theorem~\ref{t:hopf-path} ends in
regular $C^3$ free vacuum data on $\TT^3$ with integrable
positive row. At constant angle the initial positive
direction has Hopf invariant zero.

For variable angle a nonzero initial Hopf invariant
requires a Reeb component in the final contracting
plane. On every boundary torus $T$ of such a component
the angle varies. In the normalization of
\eqref{e:collar-pair}, put $a=(2+u)/(u-1/u)$ and
$\eta=\dd\alpha(\cdot,e_1)|_T$ for the final data.
If $\dd a\wedge\eta=0$ on $T$, then in real cohomology
\begin{equation}\label{e:hopf-period}
       [\eta]\ne0,\qquad [a\eta]=\kappa[\eta],
                         \qquad 0<\kappa<1 .
\end{equation}
There is also a quantitative bound
\eqref{e:hopf-oscillation} without the closedness
assumption.
\end{corollary}

\begin{proof}
If the foliation is Reebless, by contact approximation
and Bowden's theorem \cite{ET,Bowden} its normal is
homotopic to the normal of a positive tight contact
structure. By Kanda's classification \cite{Kanda}
this structure is diffeomorphic to the kernel of
$\cos(2\pi n z)\,\dd x+\sin(2\pi n z)\,\dd y$
for a nonzero integer $n$. Its image under any
diffeomorphism has normal homotopic to a constant.
Indeed the model has constant tangent $v=\partial_z$.
For a lifted diffeomorphism $G$, its image tangent
$\dd G_x(v)$ is homotopic through nonzero vectors to
a constant by the secants
$(G(x+tv)-G(x))/t$, $0<t\le1$. These descend in the
source variable and at $t=1$ equal a deck translation
vector. The normal is homotopic to that tangent.
Thus Theorem~\ref{t:hopf-path} gives the required Reeb
component for a nonzero initial invariant.

Use unit period coordinates on the boundary of the
solid torus from its product description. There the
two restricted contracting rows, rescaled by positive
functions of $u$ with logarithmic derivatives $-l_i$,
give a coframe $\rho_2,\rho_3$ satisfying
\begin{equation}\label{e:hopf-leaf}
 \dd\rho_2=-a\eta\wedge\rho_2,\qquad
 \dd\rho_3=-(1-a)\eta\wedge\rho_3 .
\end{equation}
Here $\eta$ is closed since locally
$\alpha=h\,\dd Y$ and $\eta=\dd_T\log|h|$.
Each row has odd winding on a meridian. In fact
the frame of the solid torus extends over a meridional
disk, whereas the frame of its normal and coordinate
tangents on the boundary makes one turn in the product
trivialization. A tangent rotation through $j$ turns
changes the class in $\pi_1(SO(3))$ by $j$ modulo two.
This gives the assertion by orthonormalization, also
for the dual rows. In particular neither row can be
deformed through nonvanishing forms on $T$ to a closed
one, by the circle argument in
Section~\ref{s:closed-surfaces}.

If $a\eta$ is closed, the classes of $a\eta,(1-a)\eta$
are proportional by vanishing of their wedge. Neither
is zero, since an integrating factor would give a
closed row. They cannot be negative multiples of
one another. Otherwise the primitives of the rescaled
coframe on the covering plane transform with opposite
logarithmic slopes as in the proof of
Theorem~\ref{t:contact-collar}, contradicting the
maximum argument there. This proves \eqref{e:hopf-period},
which already rules out constant angle on $T$.

To quantify the variation write $\eta=\eta_0+\dd H$
with $\eta_0$ constant in the product coordinates.
Take $a_*$ midway between the extreme values of $a$,
put $(c_2,c_3)=(a_*,1-a_*)$, and divide each
$R_i=e^{c_i H}\rho_i$ by its own supremum norm.
Let $\delta$ be the minimum over $T$ of the smaller
singular value of this two-row matrix. In the flat
unit coordinates we claim
\begin{equation}\label{e:hopf-oscillation}
                  (\osc_T a)\|\eta\|_\infty
                                \ge \delta^2/32 .
\end{equation}
In fact $\|(\dd+c_i\eta_0\wedge)R_i\|_\infty\le E$
with $E=(\osc_T a)\|\eta\|_\infty/2$. Suppose
$E<\delta^2/64$. If $|c_3\eta_0|\le\delta/8$ then
$\|\dd R_3\|_\infty\le E+\delta/8$. Every two-form
of mean zero on the unit square torus has a primitive
of supremum norm at most three times its own. Integrate
the part of zero first-coordinate mean in that coordinate
and the remaining mean in the second. Thus $R_3$ can be
corrected to a closed form by less than $\delta$, which
contradicts its winding.

If $|c_3\eta_0|>\delta/8$, both rows can be corrected
to solve $(\dd+c_i\eta_0\wedge)\widetilde R_i=0$
by less than $\delta/8$ each. Indeed use a correction
perpendicular to $c_i\eta_0$, solving for its coefficient
along the unit direction of $c_i\eta_0$ by integration
from the past with kernel $e^{-|c_i\eta_0|t}$,
$t\ge0$. Its norm is at most $E/|c_i\eta_0|$.
The corrected forms still make a coframe, excluded
by the same maximum argument since $c_2,c_3$ have
opposite signs. This proves \eqref{e:hopf-oscillation}.
\end{proof}

\subsection{Comparison at fixed differentiability}

In the application to Cauchy data we have a bound on
the number of reflections between two neighbouring
readings. There is no such bound from the initial
vertex to a possible common last vertex.

\begin{theorem}\label{t:hopf-comparison}
On $\TT^3$ take vacuum data $g=e^{-2L}\bar g$ with
$\bar g,\bar g^{-1},\mathcal V$ bounded at sufficiently
high fixed finite Sobolev order. Assume a simple spectrum
in the entry range of Proposition~\ref{p:exit}, with
oriented periodic eigenframe. Take $L$ sufficiently
large and suppose the lifted incident angle of
Section~\ref{s:disks} lies in $E_A$ throughout the torus.
If the count $b$ has constant finite value, the initial
positive eigendirection has Hopf invariant zero.

Consequently for nonzero Hopf invariant and bounded
count there is a nonempty proper open set attaining
the maximum $n$. All its boundary points have $D_n=0$.
\end{theorem}

\begin{proof}
Use Theorems~\ref{t:levels} and~\ref{t:counts} on the
whole torus as in Section~\ref{s:orbit-winding}. The
angle is constant by connectedness. For constant count
$n$ the common last vertex is $A_n$, with $D_n$ bounded
away from zero, by Corollary~\ref{c:maximal}. Thus
\eqref{e:counts} bounds the depth of its last arrival
uniformly. The limiting free data are regular $C^3$
vacuum data there with integrable positive row. It
suffices to compare the initial and final Hopf invariants,
since the foliation argument of
Corollary~\ref{c:hopf-angle} applies to the last one.

\smallskip\noindent\emph{An integral independent of the edge.}
Take a finite subtree containing the vertices used in
the comparison, enlarged to contain at least one edge.
For a three dimensional closed oriented triangulated
manifold suppose we have continuous, piecewise smooth
complex readings of this tree, locally obtained by
reflection from a regular vertex. Suppose the $D_v$
are transverse to zero on each face, and no adjacent
two vanish together. For an edge from $v$ to $w$
use $S$ on its axis at $v$, and either exterior row
$X$ containing that axis. On this manifold put
\[
    \mathcal J_{vw}=\mathcal I(F(S,X))
                       -c_*\,\mathrm{wind}_{C_v}D_w ,
         \qquad C_v=\{D_v=0\},
\]
where $\mathcal I$ is the trace integral above and
$c_*$ is its factor multiplying the doubled winding
in the proof of Theorem~\ref{t:hopf-path}. Both $S,X$
are nonzero since one end is regular and the pair
is unchanged across the edge up to constant signs.
The two choices of $X$ give homotopic frames by
\eqref{e:hopf-adjacent}. Reversing the edge preserves
the integral and the winding by the same Stokes
calculation. Changing from $w$ to another neighbour
$w'$ at $v$ changes the integral by exactly
\[
 c_*\big(\mathrm{wind}_{C_v}D_{w'}
                  -\mathrm{wind}_{C_v}D_w\big)
\]
by \eqref{e:hopf-ratio}, applied along $w,v,w'$.
Hence $\mathcal J$ is independent of the edge. With
one edge held fixed, it adds over the oriented
tetrahedra by integration of the three-form and of
$\dd\arg D_w/(2\pi)$ on the cut arcs.

\smallskip\noindent\emph{A finite slab of marks.}
Triangulate $\TT^3\times[0,j_*]$, using integer
levels for the marks of Section~\ref{s:disks}. Take
$j_*$ sufficiently late for the final readings to
be uniformly close to the limiting coframe. Assign
to every simplex $\sigma$ a reading at a vertex
$v_\sigma$ on a ball covering its projection, at
either level of its unit slab. For a simplex on an
integer slice use its own level. On the end
slices use the initial and last vertices respectively.
This is possible by taking a sufficiently fine mesh.
Use common original labels and the signs from
Theorem~\ref{t:levels}. On every inclusion of faces,
the two vertices are within a fixed tree distance
$J$, by the comparisons on overlapping balls at equal
or consecutive levels in \eqref{e:overlap}. Here and
below the tree is the finite subtree spanned by these
readings. In any reserved orders the jets, inverses
and relative velocity divisors cost at most $e^{Cd}$,
with $d$ the local mark depth. The depths for incident
simplices are comparable. Prediction from one reading
to the other has jet error at most $e^{-M d}$ for
any fixed prescribed $M$ by the sign comparison of
Theorem~\ref{t:levels}.

We explain how to make exact complex readings on
the three-skeleton. Use the common lifted velocity
with smooth approximation of its positive scale in
the reserved orders, as accurate as desired on this
finite slab. Regard the coframe jets at each point
as formal jets, with unused higher coefficients free.
Between two regular vertices the change of such jets
is invertible and composes exactly, by rational
continuation. In a path of length $\le J$ it costs
at most $2J$ extra orders. For any fixed output
order its Lipschitz constant near the readings is
at most $e^{C'd}$ since only endpoint inverses are
needed.

Proceed over simplices in increasing dimension $k\le3$.
In the chart $v_\sigma$ keep orders through
$r_k=r_4+2J(4-k)$ close to its reading within
$e^{-M_k d}$, with $r_4\ge1$. Choose $M_4$ large
for regularity and each $M_{k-1}$ sufficiently large
after $M_k$, then reserve the comparison precision.
Reflect the jets already assigned on its faces into
this chart. They agree on intersections by composition,
and the error through $r_k$ is less than half the
allowance by the preceding bounds. Extend smoothly
over the simplex with the same closeness in the
reserved orders. For instance extend the boundary
values first in a collar, then interpolate to a
smooth approximation of the reading. At corners use
coordinate projections to the meeting faces and
inclusion and exclusion on their intersections.
The collar can be arbitrarily thin. Higher coefficients
extend freely with their prescribed boundary values.
Make a small perturbation relative to the boundary
as in Theorem~\ref{t:hopf-path} for transversality and
avoidance of adjacent simultaneous zeros throughout
the finite tree. Only finitely many formal coefficients
are needed for these tests, however long the paths.
They impose no additional differentiability on the
actual readings. This completes the construction,
since all signed fields computed from two regular
charts coincide on their common face.

On the boundary of any four-simplex the reading in
its own chart is regular and close to the actual
reading through order $r_4$ by the same estimate.
Using an incident edge there gives zero winding and
a frame homotopic to one extending over the simplex.
Thus $\mathcal J=0$ on that boundary. Sum using a
single edge throughout. Interior contributions cancel
and the two end slices have equal $\mathcal J$.
On each we can now use its own regular vertex. The
frames are homotopic to the original real frames by
the entry estimate and uniform convergence on the last
wait. This proves equality of the Hopf invariants.
The last assertion follows from Corollary~\ref{c:maximal}.
\end{proof}
\section{Zero surfaces when the active axes change}
\label{s:singular-path}

During an alternating sequence there is a common direction
in which to count zeros. At a change of axes this direction
can itself vanish. We use its derivative to compute the
Euler characteristics of the zero surfaces. A single
vanishing direction can contribute to several successive
surfaces, with precisely one reversal of index.

Take a descending path of length $n$ with invertible
endpoints. Use the signed determinants $D_i$ and the
matrix $H$ of Section~\ref{s:inertia}. Work away from
the velocity walls, with sufficiently high fixed finite
regularity depending on the path. At a point take a maximal
block of consecutive zero determinants. Start numbering
anew at the regular vertex immediately before it, with
rows $\alpha,\beta,\gamma$ in the order of the first
two reflections and the remaining axis. Put
\[
 f=W(\alpha)/(4p),\qquad X=\alpha\times\beta,\quad
 Y=\alpha\times\gamma ,
\]
where $p$ is the velocity of $\alpha$. When $f=Xf=Yf=0$
the horizontal Hessian
\[
                 G=\begin{pmatrix}
                  X^2f&XYf\\ YXf&Y^2f
                  \end{pmatrix}
\]
is symmetric since $\alpha([X,Y])=0$ there.

\subsection{Returning to the first axis}

\begin{theorem}\label{t:singular-path}
The following list holds in general position. It also
holds without a general position assumption when the
signature satisfies $|I|=n-2$. Use $u$ at the regular
vertex before the block.
\begin{enumerate}
\item If $Xf\ne0$ the block has length one.
\item If $Xf=0$, $X^2f\ne0$ it has length two, except
in the next case.
\item If $Xf=Yf=0$, $X^2f\ne0$ and $1<u<2$, put
\[
                 m=1+\lfloor 1/(u-1)\rfloor .
\]
The block has length $m+1$. The first axis returns at
the next reflection, which gives a nonzero determinant.
Here $\sigma=\sgn\det G$ is nonzero.
\item If $Xf=X^2f=0$ then $Yf\,X^3 f\ne0$ and the block
has length three.
\end{enumerate}
Each block contributes at least one eigenvalue of each
sign to the inertia. Case 4 and case 3 with $\sigma<0$
each contribute at least two of each sign. Thus if
$N$ blocks occur at one point and $N_*$ of these are
of the latter two kinds,
\[
                         2(N+N_*)\le n-|I| .
\]
\end{theorem}

We give the general position conditions in the proof.
They hold on a residual set of sufficiently differentiable
coframes and also in the analytic charts with submersive
momentum jets of Theorem~\ref{t:all-positions}.

\begin{proof}
All matrices in the local calculation start at the
chosen regular vertex. We can add the inertias on disjoint
pieces bounded by regular vertices by Lemma~\ref{l:path}.
Every piece with an intermediate zero is indefinite.

\smallskip\noindent\emph{The first two rows.}
Write $p_1$ for the next incident velocity, $E=p+p_1$.
Put $b=H_{01}$ and $w=H_{11}$. The formulas of
Lemma~\ref{l:path} give
\begin{equation}\label{e:singular-minor}
   H_{00}=f,\quad b=Xf/(2E)+O(f),\qquad
   w=X^2 f/(8p_1 E)+O(f,Xf).
\end{equation}
The remainders have smooth coefficients. Indeed
$m_1=f\beta+l\alpha$ with $l$ regular, while the
incident row is $f\beta+\tau\alpha$,
$\tau=-Xf/(2Ef)+O(1)$. Thus $b=f(l-\tau)$.
In $w=W(f\beta+\tau\alpha)/(4p_1)+f(l-\tau)^2$
the terms in $(Xf)^2/f$ cancel, giving the last formula.
The same computation applies to signed velocities.

Hence $D_2/D_0=fw-b^2$ proves case 1. At
$f=Xf=X^2f=0$ the first two coordinate vectors span a
totally isotropic plane, which requires at least two
eigenvalues of each sign. In general position $Yf$ and
$X^3f$ are then nonzero. By the four-step calculation
in case (ii) of Proposition~\ref{p:ordinary-restart},
$D_4\ne0$. Only the central velocities enter that
calculation since their derivatives have positive weight.
To see that $D_3=0$, and to treat case 2, consider
the choice of the third axis.

If it is the first axis, at $f=Xf=0$ the absolute
ratio $|D_3/D_0|$ is $|w|^3$ by \eqref{e:hankel-step}.
Since $D_3/D_0=-wH_{02}^2$ we have $H_{02}^2=w^2$,
also at $w=0$ by continuity in the second derivative.
If the three axes are distinct, put $F=3p+\nu_\gamma$,
where $\nu_\gamma$ is the initial velocity of $\gamma$.
At $f=Xf=0$ we have
\begin{equation}\label{e:singular-turn}
             H_{02}=\frac{Yf}{2F}w,\qquad
             D_3/D_0=-w H_{02}^2 .
\end{equation}
Here and below choose row signs by keeping the unpermuted
rows in \eqref{e:row-reflection}. To verify the first
identity write
\[
 a=f\beta+\tau\alpha,\quad c=f\gamma+\omega\alpha,\qquad
 \omega=-Yf/(2Ff)+O(1),\quad X'=a\times c.
\]
With $p_2$ the third incident velocity, the column
$m_2$ modulo $\alpha$ is
\[
 (fw-b^2)\gamma+f l'\beta,\qquad
 l'=\frac{-c\cdot\curl a-\Div X'}{2(p_1-p_2)} .
\]
This follows by the first column calculation for the
pair $a,c$. Expanding the curl gives
$f l'=Xf\,Yf/(4EF)+O(f)$, using
$E+F-2p=p_2-p_1$. Now apply
$2(p+p_2)H_{02}=-\alpha\cdot\curl m_2$ and
$F+2p_1=p+p_2$. This proves \eqref{e:singular-turn}
and finishes cases 2 and 4.

\smallskip\noindent\emph{The vanishing common direction.}
In case 3 call the original axes $A,B,C$. After $A$
the next $m$ reflections alternate in $B,C$, then $A$
returns. This follows by subtracting $P-Q$ from $Q$
in the pair after the first reflection. The common
field $X'$ vanishes since
\[
 X'= f^2\beta\times\gamma+
       \left(\frac{Yf}{2F}+O(f)\right)X
       -\left(\frac{Xf}{2E}+O(f)\right)Y .
\]
It is preserved up to sign at all vertices $1,\ldots,m+1$,
so all their determinants vanish. If the given path
stopped earlier this would contradict regularity of its
endpoint.

At vertex $j$ in this range let $C_j$ be the determinant
of its neighbour across the edge in axis $A$. In particular
$C_1=D_0$, $C_{m+1}=D_{m+2}$. We show that each of these
neighbours is regular. Set
\[
       r_j=\det(H_{ab})_{1\le a,b<j},\qquad r_1=1 .
\]
As long as $r_i\ne0$ through $i=j$, we have
$H_{0i}=0$ for $1\le i\le j$. Indeed expand the
leading determinant of order $i+1$ using the previous
zeros to obtain $-r_i H_{0i}^2=0$. When $|I|=n-2$
the complementary blocks defining $r_i$ are definite.
In fact the form induced on the orthogonal complement
of the first null vector modulo that vector is definite.

Suppose $C_j\ne0$, $j\le m$. Read the rows at vertex
$j$ by starting from this neighbour and reflecting
$A$. Use $f_j,X_j,Y_j$ in the roles of $f,X,Y$, with
the next axis first among $B,C$. Write $p_j,b_j,\ell_j$
for the velocities at vertex $j$ on the next axis,
the other of $B,C$, and $A$, respectively. Thus
\[
   (p_j,b_j,\ell_j)=q(v,-1-v,-v(1+v)),\qquad
   q=(P-Q)^2,\quad v=Q/(P-Q)-j+1 .
\]
Put $E_j=p_j-\ell_j$, $F_j=b_j-\ell_j$.
The vanishing of $X'$ gives $X_j f_j=Y_j f_j=0$.
We claim
\begin{equation}\label{e:singular-return}
 w_j=\frac{X_j^2 f_j}{8p_j E_j}=\frac{r_{j+1}}{r_j},
 \qquad |C_{j+1}/C_j|=|w_j|^3 .
\end{equation}
Vary the initial jet smoothly with $f=\ep$. The
expansion along the first row and column gives
$D_i/D_0=\ep r_i+O(\ep^2)$ for $i=j,j+1$. From the
new start $f_j=D_j/C_j$ has order one in $\ep$ and
$X_j f_j=O(\ep)$. Taking the limit of $D_{j+1}/D_j$
in \eqref{e:singular-minor} gives the first identity.
The second one is just \eqref{e:hankel-step} on the
three reflections from $C_j$ to $C_{j+1}$, alternating
between $A$ and the next axis. This proves the induction
when the $r_i$ are nonzero. In particular
\[
                      D_{m+2}/D_0=-r_{m+1}^3 ,
\]
where the sign follows by expansion of the leading
determinant along the first row and column.

\smallskip\noindent\emph{The index.}
At each regular neighbour the derivative of $X'$ at
its zero has image in the plane of the incident row
in axis $A$. Its determinant on that plane is
\begin{equation}\label{e:singular-linear}
     K=\frac{\det G_j}{4 E_jF_j},
\end{equation}
where $G_j$ is the horizontal Hessian of $f_j$.
Indeed differentiate the displayed formula for $X'$
on the plane. If $K\ne0$ the plane is the image and
the same number is obtained at every neighbour.
This holds also at $j=m+1$ using signed velocities,
with $\ell_j>0$ and both other velocities negative.

In general position $K$ and the $r_i$ are nonzero.
For the latter assertion take an initial positive
diagonal horizontal Hessian. Then $K>0$ and the
derivative on its image has trace zero. At each
successive neighbour $X_j^2 f_j$ must be nonzero
since otherwise $X_j$ spans an invariant line.
Thus \eqref{e:singular-return} applies inductively.
This example shows that none of the finitely many
conditions $r_i=0$ is an identity on $f=Xf=Yf=0$.
After clearing denominators the tests are polynomial
in the remaining jets at fixed frame and velocities.
As in Proposition~\ref{p:ordinary-restart} we use
independence of the horizontal twist derivatives and
submersivity at a regular restart. Transversality to
the three equations $f=Xf=Yf=0$ or $f=Xf=X^2f=0$
and avoidance of the additional conditions of
codimension at least four give the asserted general
position. We also take $\det G\ne0$ on the former
triple even if $u>2$.

For the sign restriction use vertex $m$, where
$0<v<1$, $E_m>0$, $F_m<0$. The other choice of axis
goes back to vertex $m-1$. Thus the same limit of
ratios, now with the ascending sign, gives
\[
               \frac{Y_m^2 f_m}{8b_m F_m}
                       =-\frac{1}{w_{m-1}} .
\]
If $w_{m-1},w_m$ have the same sign, the diagonal
entries of $G_m$ have opposite signs. Hence $K>0$
and $\det G>0$ since $E,F>0$ initially. This applies
in particular when $|I|=n-2$. Otherwise, if $K<0$,
the complementary block with pivots $w_1,\ldots,w_m$
has both signs. Eliminating this block leaves a
hyperbolic plane, as its first diagonal entry is zero.
This proves the inertia assertions.
\end{proof}

\subsection{Euler characteristics}

Suppose the spatial manifold is closed and oriented.
In general position each surface $\Sigma_i=\{D_i=0\}$
is smooth except for isolated double cones. Write
$\widetilde\Sigma_i$ for the closed surface obtained
by separating the two disks at each cone point.

\begin{theorem}\label{t:singular-euler}
In general position
\begin{equation}\label{e:singular-euler}
      \sum_{i=1}^{n-1}\chi(\widetilde\Sigma_i)
                =\sum_{\text{case 3}}(m-1)\sigma .
\end{equation}
The sum on the right counts points with the indicated
blocks. In particular if $|I|=n-2$ and no zero surface
has a sphere component, all components are tori and
every block has length at most two.

If every three consecutive axes are distinct, let $c_i$
be the sum of $\sigma$ for blocks of case 3 starting
at $D_i$, zero for absent indices. Then
\[
         \chi(\widetilde\Sigma_i)=c_i-c_{i-1}+c_{i-2}.
\]
\end{theorem}

\begin{proof}
Where the leading matrix at a zero has corank one, its
kernel gives a line of covectors by applying the columns
of $M$ in Lemma~\ref{l:path}. By \eqref{e:change-start}
we can use the local numbering of the preceding proof.
The line is spanned by $\alpha$ at the point, since the
kernel is the first coordinate line. Also the derivative
of $D_j/D_0$ is $r_j\,\dd f$. This applies throughout
each block except at the middle of case 4. Indeed in
that case the first row of the block of order three
is zero, and its complementary minor must be invertible
since the block of order four is invertible.
Thus the surfaces are regular there by transversality,
and the covector restricted to the surface can vanish
only at $f=Xf=Yf=0$.

Compute the indices of these restrictions. For the
first surface the index is $\sgn\det G$. Project $X,Y$
to the tangent plane along a vector $N$ with
$\alpha(N)=1$. The components become
$-(Xf,Yf)/(Nf)$, proving the assertion. For case 3
use the same argument from the regular neighbours.
By \eqref{e:singular-linear} the index is $\sigma$
except at $j=m$, where it is $-\sigma$, since
$E_jF_j<0$ just there.

In case 2 a vanishing restriction requires $u>2$.
On the second surface the kernel vector is
$(1,-b/w)$ and its covector agrees up to scale with
$\alpha$ to first order since $m_1=f\beta+l\alpha$.
The defining function is now $f-b^2/w$. Its horizontal
Hessian differs from $G$ by
\[
        -\frac{4p_1}{E X^2 f}
                 \binom{X^2 f}{YXf}
                 \begin{pmatrix}X^2 f&YXf\end{pmatrix}.
\]
Thus the determinant is multiplied by
$1-4p_1/E=(3-2u)/(2u-1)<0$ and the two indices cancel.

\smallskip\noindent\emph{The two ends of a cone.}
At the middle of case 4, $(f,b,w)$ are coordinates by
\eqref{e:singular-minor} and transversality. Thus the
surface $fw=b^2$ is a double cone. Parametrize it by
\[
       (f,b,w)=r\,q(t),\qquad q=(c^2,cs,s^2),\quad
          c=\cos t,\quad s=\sin t,\quad t\bmod\pi .
\]
The covector from the kernel is
$(-s+lc)\alpha+r c^3\beta$. Let
$A(t)=\alpha_0(q(t))$, $B(t)=\beta_0(q(t))$
using the values at the vertex of the cone.
These are independent combinations of $c^2,cs$,
since $X$ there is in the $w$ direction.
The coefficient of $cs$ in $A$ is nonzero by $Yf\ne0$.
Hence $(A,A')$ winds once negatively, being a clockwise
ellipse enclosing the origin.

On the circle of radius $|r|$ in either disk use the
polar frame, scaling the angular vector by $1/|r|$.
Up to an overall sign the two components are
\[
  (-s+lc)\big((A,A')+O(r)\big)
                      + r c^3\big((B,B')+O(r)\big).
\]
The first scalar factor has one simple zero modulo
$\pi$, with $c\ne0$. There the two vectors are
independent since $AB'-A'B$ is a nonzero multiple
of $c^2$. Thus the components never vanish for small
nonzero $r$. In the moving basis given by the first
vector and its positive quarter turn the two directions
make opposite half turns. Indeed their first components
have just one simple zero and their second components
have opposite signs there for the two signs of $r$.
The winding of the first vector cancels the one turn
of the polar frame. This gives opposite indices
$1/2,-1/2$ at the separated ends.

These cone points are isolated and finite by compactness
and the corank condition. The remaining characteristic
points are also isolated and stay away from the punctured
ends by the calculation above. The total index on a
closed surface equals its Euler characteristic, with
turns measured in units of $2\pi$ even for unoriented
lines. Indeed quotienting the unit circle bundle by
the half turn doubles its Euler class. Summing gives
\eqref{e:singular-euler}. In the last assertion of
the theorem $m=2$ for every block of case 3, so its
three indices are $\sigma,-\sigma,\sigma$.
\end{proof}
\section{The last two reflections on the three-torus}
\label{s:terminal-flux}

A last ordinary passage everywhere on the torus leaves a
memory in the contracting directions. The periods of both
directions turn through a whole circle. This restricts the
order of the last two passages and the invariant tori of
the slow field throughout the preceding era.

Use regular free vacuum data of class $C^8$ on $\TT^3$
at constant angle $u>1$, in the normalization of
\eqref{e:surface-momentum}. Write
$(\alpha,\beta,\gamma)$ for the coframe, $m$ for its volume
and $Z,C,B$ for the dual fields in that order.

\begin{theorem}\label{t:terminal-flux}
Suppose $W(\alpha)=0$. Each of $B,C$ preserves a finite
positive measure of full support. In particular two homologous
closed oriented surfaces cannot be crossed in opposite
directions by the same field.

Suppose in addition that $W(\beta)$ or $W(\gamma)$ has
one weak sign and is nonzero somewhere. Then $\ker\alpha$
is tangent to the fibres of a torus bundle over the circle.
Positive multiples of $\beta,\gamma$ restrict to a closed
coframe on every fibre. In a fixed homology basis both
period vectors have the same nonzero winding around the
base. Neither $B$ nor $C$ admits even one closed embedded
transverse surface.
\end{theorem}

For example take $\alpha=\dd x$ and rotate $\dd y,\dd z$
through angle $2\pi n x$ in unit period coordinates.
The free momenta vanish since the rotation is independent
of $y,z$ and its logarithmic derivative has zero diagonal.
Every nonzero winding occurs.

\subsection{A measure on the space of leaves}

Locally write $\alpha=h\,\dd t$, $h>0$. For either
$\theta=\beta,\gamma$ put
\[
 a=(2+u)/(u-1/u),\qquad
 s_\beta=-a,\qquad s_\gamma=a-1,\qquad
                  \lambda=h^{-s_\theta}\theta .
\]
The restriction of $\lambda$ to each leaf is closed by the two
tangential momenta used in \eqref{e:collar-pair}.
If there is a compact leaf, Corollary~\ref{c:contact-bundle}
gives the bundle. Taking $t$ to be the circle coordinate,
$\dd t\wedge\lambda$ is closed, so the corresponding
field $B$ or $C$ preserves a smooth positive volume.

Suppose now that there is no compact leaf. We use the
description in the proof of Theorem~\ref{t:contact-terminal}.
On the universal cover the leaf parameter $t$ is a smooth
submersion with connected fibres $L_t$. A deck transformation
acts on it by $t\mapsto f(t)$ commuting with the unit
translation. We may take this translation to be a generator
of the deck lattice, passing to a finite cover if necessary.
Use the other two generators to write the action as $f_j$,
$j\in\ZZ^2$. There is an increasing homeomorphism $r$
commuting with the unit translation such that
\[
       r(f_j(t))=r(t)+\rho\cdot j ,
\]
where at least one component of $\rho$ is irrational.
For a deck map with action $f$ the pullback of
$\lambda|_{L_{f(t)}}$ is $f'(t)^s\lambda|_{L_t}$,
$s=s_\theta$.

Take a probability $\mu$ on the circle satisfying
\begin{equation}\label{e:leaf-automorphic}
         \mu(fE)=\int_E f'(t)^{-s}\,\dd\mu(t)
\end{equation}
for these maps. Such automorphic measures were studied by
Douady and Yoccoz \cite{DY99}. For simultaneous existence
fix $t_0$ and take a weak limit as $\epsilon\downarrow0$
of the normalized sums
\[
       \sum_{j\in\ZZ^2} e^{-\epsilon|j|}
                 f_j'(t_0)^{-s}\delta_{f_j(t_0)} .
\]
The derivatives grow at most subexponentially, as do
their reciprocals. Indeed each irrational generator
has uniform Birkhoff averages of its log derivative by
conjugacy to a rotation. The limit must be zero since
each iterate has integral of the derivative one. A
rational generator has finite order on the circle.
Now use the chain rule. A fixed shift of the summation
changes the exponential weights by factors tending
uniformly to one, proving \eqref{e:leaf-automorphic}.
The support is full by minimality.

Integrating $\lambda\wedge\eta$ on the leaves against
$\mu$ now defines a closed current on test one-forms
$\eta$. Indeed the two factors transform inversely,
and closedness follows in each chart by integration
by parts. Up to orientation this is integration of
$\eta(B)$ or $\eta(C)$ against a positive measure
of full support. Closedness gives invariance. One can
push this measure down from the finite cover. For a
transverse surface take a representative of its dual
class supported in a thin collar, a nonnegative bump
of integral one times the differential of the oriented
height. Its integral on the current has the crossing
sign, proving the first assertion of the theorem.

\subsection{Comparing nearby leaves}

We show that in the absence of compact leaves the twist
of $\theta$ either vanishes or takes both signs. We first
give coordinates for integration that allow folds of a
leaf over a coordinate plane.

Use linear coordinates $(z,w)\in\RR^2\times\RR$ in the
deck basis, with $w$ the direction of the unit translation
of $t$. Then $r(t)-w-\rho\cdot z$ is bounded by periodicity.
Projection $P_t$ onto $L_t$ along the lifted flow of $Z$
is defined everywhere. Indeed the increase of $r$ in
unit flow time has a positive minimum by compactness.
Projection through a bounded change of $r$ therefore
has bounded displacement, tending uniformly to zero
with that change.

Choose a smooth compactly supported $\chi$ on $\RR^2$
whose lattice translates sum to one. Set
\[
 F_t(z)=P_t\left(z,\sum_{j\in\ZZ^2}
                           \chi(z-j)f_{-j}(t)\right),\qquad
                       A_t=F_t^*\lambda .
\]
These maps are equivariant under $(z,t)\mapsto(z+j,f_j(t))$
and $(z,t)\mapsto(z,t+1)$ by construction. In particular
the projection in their definition has bounded displacement.
Both $F_t$ and the linear projection $L_t\to\RR^2$ are
proper, and their composition differs from the identity
by a bounded amount. Thus $F_t$ has degree one after
orienting the plane, with the same choice for all $t$
by the flow identification of nearby leaves.

The closed forms $A_t$ have period one in $t$ and satisfy
$A_{f_j(t)}(z+j)=f_j'(t)^s A_t(z)$. Consequently
\[
     U_n(z)=\int e^{2\pi i n r(t)} A_t(z)\,\dd\mu(t),
     \qquad U_n(z+j)=e^{2\pi i n\rho\cdot j} U_n(z).
\]
For $n\ne0$ the character is nontrivial. A primitive of
$U_n$ can be taken with the same character. Indeed the
additive constants in its transformation law can be
removed first on one generator with nontrivial multiplier,
then vanish on all generators by commutativity. Thus
$U_n\wedge\overline{U_n}$ integrates to zero on the
unit square by Stokes' theorem. At $n=0$ the wedge is zero.
By trigonometric approximation, for any continuous
periodic $\phi$,
\begin{equation}\label{e:leaf-pairing}
  \int_{[0,1]^2}\iint
   \phi(r(t')-r(t)) A_t\wedge A_{t'}\,
                            \dd\mu(t)\dd\mu(t')=0 .
\end{equation}

Support $\phi$ in $(0,\delta)$ modulo one and take the
lift with $0<r(t')-r(t)<\delta$. We may replace $A_{t'}$
in \eqref{e:leaf-pairing} by $F_t^*P_{t'}^*\lambda$.
Indeed join $F_{t'}$ to $P_{t'}F_t$ by straight interpolation
in the cover followed by $P_{t'}$. The difference of the
pullbacks is the differential in $z$ of the integral
of $\lambda$ along this homotopy, since it stays in $L_{t'}$.
The primitive transforms with factor $f_j'(t')^s$ by
equivariance. Thus the boundary terms cancel after
the two integrations in \eqref{e:leaf-pairing}.

If $W(\theta)$ has one weak sign, the wedge
$\lambda\wedge P_{t'}^*\lambda$ on $L_t$ has one weak
sign for small $\delta$, strict near any point of
nonzero twist. In fact $\lambda(Z)=0$, so the variable
time projection pulls back the covector just as at fixed
flow time. Its angular derivative along the flow has
the sign of the twist, by exterior multiplication with
$\lie_Z\lambda$. The time is uniformly small.

To integrate this sign, insert a nonnegative partition
of unity by deck translates of a compactly supported
function $\psi$ on the cover, evaluated at $F_t(z)$.
Equivariance and \eqref{e:leaf-automorphic} turn the
sum into the integral over $z\in\RR^2$, $t\in\RR$ with
periodically lifted measure, keeping the single factor
$\psi(F_t(z))$. The $z$ integral is now
\[
          \int_{L_t}\psi\,\lambda\wedge P_{t'}^*\lambda
\]
by degree one. With $\phi$ nonnegative and positive
somewhere in $(0,\delta)$, full support contradicts
\eqref{e:leaf-pairing} if the twist is nonzero anywhere.

\subsection{Rotation of the periods}

We finish the proof of Theorem~\ref{t:terminal-flux}.
In the bundle write $L_t$ for the fibre at $t$ and
use $\lambda,\eta$ for the two rescaled
contracting rows, taking $\lambda$ to have the indicated
twist. Rescale $Z$ so that $Zt=1$. The periods in a
transported homology basis are periodic, since the
fundamental group of $\TT^3$ is abelian. Their matrix
$A(t)$ is invertible by integrating the wedge. For its
first row $a(t)$, with oriented basis,
\[
       \det\begin{pmatrix}a(t)\\\dot a(t)\end{pmatrix}
          =\int_{L_t}\lambda\wedge\lie_Z\lambda .
\]
The right side has one sign and is nonzero somewhere.
Thus the first row winds, and the second has the same
winding by independence. For either contracting field
its current on a single fibre acts, up to sign, by
wedging the corresponding annihilator with the test
form and integrating. A transverse surface would give
one crossing sign wherever met. But the test class is
fixed in the transported basis, so its pairing with
the rotating periods either vanishes throughout or
takes both signs. This proves the theorem.

\subsection{Eigenlines without a global orientation}

\begin{corollary}\label{c:terminal-signs}
Allow local orthonormal eigenforms with constant changes
of sign on overlaps. At constant angle on $\TT^3$ with
$W(\alpha)=0$ the expanding line is orientable. If either
contracting line is nonorientable, the contracting plane
is tangent to the fibres of a torus bundle over a circle,
and the first Stiefel--Whitney class of each contracting
line is the pullback of the generator on the base.

With varying angle, the observer and passage conclusions
of Theorem~\ref{t:hopf} hold also with any prescribed two
initial eigenlines having the same prescribed nonzero
first Stiefel--Whitney class and the third orientable.
\end{corollary}

\begin{proof}
Use a finite torus cover orienting the lines. If there
is a compact leaf the foliation on the cover is a bundle
by Corollary~\ref{c:contact-bundle}. Each deck map acts
trivially on cohomology and therefore preserves the base
orientation by pullback of the nonzero base class. Thus
the bundle descends. A deck map preserving a fibre acts
trivially also on its first homology by injectivity into
the homology of the cover. Neither of the closed rows on
this fibre can change sign, since their period matrix is
invertible. Thus both contracting lines are orientable
on every fibre, giving the assertion.

Without compact leaves all deck maps on the universal
cover preserve the orientation of the leaf space, since
they commute with its unit translation. Suppose now that
the two contracting rows have a nontrivial common sign
character $\chi$. In the construction of
\eqref{e:leaf-automorphic} take the unit translation in
its kernel, with a nontrivial sign on one of the other
two generators. This may use a finite index sublattice,
by adjoining two independent directions to the translation.

Use $A_t,B_t$ for the two pulled back forms on the
plane, with $\mu,\nu$ their respective automorphic
measures. The Fourier averages $U_n,V_n$ now have the
same character
$\chi(j)e^{2\pi\mathrm i n\rho\cdot j}$, nontrivial
even for $n=0$. Thus $U_n\wedge\overline{V_n}$
integrates to zero for every $n$. This gives
\eqref{e:leaf-pairing} with $A_t\wedge B_{t'}$ and
$\dd\mu(t)\dd\nu(t')$. After the same projection of
nearby leaves the integrand on $L_t$ contains the wedge
of one row with the transported other row. This has
strictly constant sign for all sufficiently close leaves
since at equality it is their area form. Full support
gives a contradiction.

For the varying angle choose period $2\pi$ coordinates
so the prescribed class measures the parity of the
$x$ turns. Use the row order of Theorem~\ref{t:hopf}
at the final pair. For a nonorientable $\alpha$ take
\[
 \alpha=\cos(x/2)\dd x+\sin(x/2)\dd y,\qquad
 \beta=\cos(bx+\phi)\dd y+\sin(bx+\phi)\dd z .
\]
Choose $|b|=1/2$ or $1$ according as $\beta$ should
reverse sign or preserve it, with $\sin(b\pi+\phi)\ne0$.
For orientable $\alpha$ take $\alpha=\dd x$ and
$|b|=1/2$. In every case the rows are independent,
$W(\alpha)=0$ and the sign of $W(\beta)$ is that of $b$.
Complete the coframe on the double cover by the cross
product and a positive factor. Use
\eqref{e:solid-change} as in Theorem~\ref{t:hopf},
choosing the angle on the base since the rank condition
uses just the third line. The linear equation
\eqref{e:solid-linear} allows averaging the solution
over the cover with the indicated row signs.
Reversing the passage interchanges the first two sign
characters. In the vacuum realization the approximate
metrics descend, and the backward solutions from finite
times have the same symmetry by uniqueness. The limits
therefore descend as well.
\end{proof}

\subsection{The preceding era}

Consider a sequence of $N\ge1$ ordinary descending
reflections regular on all of $\TT^3$, with the above
regularity and constant angles at the vertices numbered
$0,\ldots,N$. At each step use $u_i\ne2$. Suppose the
last positive row is integrable.

\begin{theorem}\label{t:last-two-reflections}
The last vertex has the torus fibration and nonzero
winding of Theorem~\ref{t:terminal-flux}. If $N\ge2$,
step $N-2$ exchanges the contracting axes, and the two
last incident twists have the same sign.

For $0\le j\le N-2$ with no exchange from step $j$
through step $N-3$, all incident twists from step $j$
onwards have the same sign. On each embedded invariant
torus of $B_j$ the normal components of both other axes
at vertex $j$ take both signs.
\end{theorem}

\begin{proof}
The last incident positive row survives up to a factor
as a contracting row. It is contact, so the preceding
theorem applies. At the last incident vertex use
\eqref{e:angular-riccati}. The common field $X$ preserves
a smooth volume $e^H m$ by the fibration, allowing a
change of speed. Hence $d_X=-XH$ and
\[
 E\tau=X(H/k-\tfrac12\log|f|),\qquad
               X\tau=4fb+\tau d_X+2g\tau^2 .
\]
If $b$ has one weak sign, $\tau$ must vanish. Indeed
where it is positive it stays positive in one time
direction by the second equation, and likewise for
negative values. The primitive in the first equation
would be strictly monotone there along that half orbit,
impossible on a recurrent orbit. Recurrence in both
directions holds on a dense set. Thus also $b=0$.
For the rest assume $N\ge2$. Without an exchange at
step $N-2$, the row giving $b$ would be contact.

With the exchange, $B_{N-2}$ is the last expanding
direction $Z$ up to scale. Both last incident positive
rows annihilate it. Write $\lambda$ for the rescaled
last of these as above and $\omega$ for the preceding
one. If the twists have opposite signs, after a sign
choice
\[
       \lie_Z\lambda=l\lambda+b_1\omega,\qquad
       \lie_Z\omega=c_1\lambda+d\omega,\qquad b_1,c_1>0 .
\]
On one fibre choose a tangent field $v$ on which both
forms are positive. Its forward images by the $Z$ flow
retain this property. An invariant probability for
$v$ gives a homology class by integrating closed forms
on $v$. The periods of $\lambda$ on this class are
therefore strictly positive for all forward times,
contradicting their rotation.

Throughout steps $j$ to $N-2$ the slow field has the
direction of $Z$. Suppose two consecutive twists among
these steps have opposite signs. At the second of them
the first two rows have opposite twists since there
was no exchange. Thus in \eqref{e:angular-riccati}, up
to a row sign, the two components $p,q$ of a transported
vector satisfy
\[
 \dot p=r d_X p+b_1 q,\qquad
 \dot q=c_1 p+(1-r)d_X q,\qquad
              r=-1/k<0,\quad b_1,c_1>0 .
\]
The positive quadrant is invariant. Within it
\[
  \frac{\dd}{\dd s}\log(p^{1-r}q^{-r})
             =(1-r)b_1 q/p-r c_1 p/q\ge c_0>0 .
\]
Use the return map of $X$ on one terminal fibre.
Return times have a positive lower bound, and their
derivatives contribute only in the common kernel of
the two rows. Thus the successive images of a short
arc tangent to the open quadrant have exponentially
growing lengths. After one iterate their tangents
lie uniformly inside the quadrant by strict positivity.

On the covering plane these arcs lie in balls of
radius $O(n+1)$ at iterate $n$, since the return acts
trivially on homology. Their lengths there are at most
$O((n+1)^2)$. Indeed mark points at a small fixed arc
length spacing. Two marks cannot be arbitrarily close.
Otherwise replace the last segment up to the later
mark by the chord to the earlier one. By the uniform
angular margin and periodicity, the chord remains in
the open cone for sufficiently small spacing and a
sufficiently small distance compared to that spacing.
This would give a closed curve in the cone. Polygonal
approximation and cutting at a first intersection give
a simple polygon in the cone. Its tangent turns once,
whereas at the corners the shorter arcs between the
tangents stay in the cone, giving a direction homotopic
to a section extending over the interior. This proves
the separation of marks and the length bound by area,
a contradiction.

In the pair $\lambda,\eta$ the coefficients of
$\alpha_j,\beta_j$ each give a null homotopic direction.
Indeed the last incident positive row has constant
direction and consecutive positive rows are independent,
as are $\alpha_j,\beta_j$.

Let $S$ be an invariant torus of $B_j$. The circle
coordinate $t$ restricts to a submersion on $S$. Take
an oriented tangent field $v$ along its fibre circles.
We claim that $(\lambda(v),\eta(v))$ has nonzero winding
on some loop in $S$. Integrating the closed coframe
gives flat coordinates on each fibre modulo its period
lattice. These are global since the local diffeomorphism
to the flat torus induces an isomorphism on first homology.

On a contractible circle the tangent direction deforms
to the direction of the chord joining points half a
turn apart, by increasing the length along the circle
from zero. These chords reverse at a half turn, giving
odd winding. On an essential circle take the chord on
the covering plane all the way to one full turn. It
never vanishes by simplicity, and at the end equals
$A(t)c$ for the nonzero homology column $c$ of the circle.
This deformation works in families, using normalized
time along each circle. Follow a circle until it returns
to its component and close along that component. The
final direction winds on this loop since $A(t)c$ winds
on the base, as seen by orthogonalizing the two rows.
This proves the claim. The pairing with either coefficient
direction must now take both signs on $S$, proving the
two crossing assertions.
\end{proof}

\begin{corollary}\label{c:terminal-section}
For $j$ as in Theorem~\ref{t:last-two-reflections} let
$S$ be an incompressible torus transverse to $B_j$
and invariant under either other axis. If the tangent
axis has zero winding in torus coordinates on $S$, then
$S$ is homologous up to sign to a terminal fibre.
\end{corollary}

\begin{proof}
In the same notation choose a primitive coordinate
direction $\delta$ on $S$ with zero period of $\dd t$.
The vector $(\lambda(\delta),\eta(\delta))$ has zero
winding on every loop. Indeed $\delta$ is homotopic
through nonzero tangents to the invariant axis, and
one of $\alpha_j,\beta_j$ annihilates that axis. The
projection by $\lambda,\eta$ is invertible on $TS$.

Starting at each point follow $\delta$ for one turn,
projecting along $Z$ back to the starting fibre by
the lifted change of $t$. Take the chord of this
projected path in the covering plane of the flat fibre.
It never vanishes after the start. In fact a lifted
component of $S$ is properly embedded and separates
the universal cover, so a $Z$ orbit can meet it only
once by transversality. The path on the lifted $S$
never returns to its start by incompressibility.
Thus the direction in question deforms to that of
$A(t)c$ with $c$ the nonzero fibre class of $\delta$.
Since this winds on the base, $\dd t$ has zero periods
on $S$. Its homology plane is therefore that of a
fibre, proving the result since a nonseparating
embedded torus has primitive class.
\end{proof}

\subsection{Consecutive spatial transitions in a finite era}

The regularity of the intermediate vertices matters.
With singular intermediate rows the last contracting
plane can have dense leaves even when the whole torus
has the same final spectrum. In the following example
the same derivative drives arbitrarily many consecutive
transitions on two tori.

\begin{theorem}\label{t:finite-spike-era}
Take $m\ge2$ even and a nonquadratic irrational $w>2$
with bounded digits. For large $L$ there are analytic
vacuum data on $\TT^3$ with no local Killing fields
near the initial surface, incident pair $(m+w,1)^t$
and final pair $(w,1)^t$ at every label. The final
contracting plane is tangent to a foliation by dense
leaves.

As $L\to\infty$ there are $m/2$ successive spatial
transitions on two totally geodesic timelike hypersurfaces
issued from tori of labels. The pointed limits of
Proposition~\ref{p:visible} have just the moment $a_1$
in \eqref{e:gowdy-polynomial}, with $|a_1|=1$ at balance.
Timelike geodesics in either hypersurface read at least
$m/2$ curvature excursions and have finite proper time.
On compact subsets of the remaining labels the $m$
successive limits are ordinary Bianchi II transitions.
\end{theorem}

\begin{proof}
In coordinates $(y,z,x)$ of period $2\pi$ fix an irrational
$c$ and take final rows
\[
 \alpha=\dd y+c\,\dd z,\qquad
 \beta=\dd z+q\alpha,\qquad \gamma=\dd x+r\alpha .
\]
With $a=(2+w)/(w-1/w)$ set
\[
 q=\partial_x\varphi,\qquad
 r=-\frac{a-1}{a}(\partial_z-c\partial_y)\varphi .
\]
These solve the free momentum at pair $(w,1)^t$.
Indeed in the constant coframe $\alpha,\dd z,\dd x$
the only equation is
$(a-1)(\partial_z-c\partial_y)q+a\partial_x r=0$.
Take $\varphi$ close to $\sin x$, analytic and odd in $x$.

Reverse $m$ steps keeping the third axis. Denote by
$J_l$ the determinant after $l$ inverse steps, $J_0=1$.
In \eqref{e:inverse-moments} the common field is
$-\partial_x$, the two lengths $A,C$ are one and
$b=2w+3$. Thus
\[
 J_l=\det(f_{i+j})_{0\le i,j<l},\qquad
 f_0=-\frac{\partial_x q}{2(b-1)},\qquad
             f_{i+1}=-\frac{\partial_x f_i}{2(b+i)} .
\]
We claim that through order $m$ all even determinants
are nowhere zero and each odd determinant has simple
zeros precisely at $x=0,\pi$. Parity forces these zeros,
so it suffices to prove the claim at $\varphi=\sin x$.

There the matrix is, up to a constant and diagonal
congruence,
\[
   \left(\frac{\cos(v+(i+j)\pi/2)}{(b)_{i+j}}\right),
                    \qquad v=x-\pi/2 .
\]
Let $H=(1/(b)_{i+j})$, $S=\diag((-1)^i)$ of size $l$.
Every minor of $H$ of order $k$ has sign
$\epsilon_k=(-1)^{k(k-1)/2}$. Indeed divide each row
of the minor by its first entry. For row indices $i$
and column indices $j$ starting at $j_0$, put
$p_i=b+i+j_0$, $d=j-j_0$. The first column is one,
and the others have entries
\[
      \int_0^1 t^{p_i-1}(1-t)^{d-1}\,\dd t/(d-1)! .
\]
Expand in columns and order the integration variables
$1=t_1>t_2>\cdots>t_k>0$. Summing over permutations
gives the determinant of the powers of $t_j$ with
exponents $p_i-1$, of sign $\epsilon_k$, times the
positive determinant of the powers of $1-t_j$, $j>1$,
with exponents $d-1$. The generalized Vandermonde signs
follow by Rolle's theorem for nonvanishing and coalescing
the arguments for the sign.

By complementary minors and Cauchy--Binet, every minor of
$(-1)^{l-1}SH^{-1}SH$ is positive, since
$\epsilon_{l-k}\epsilon_k/\epsilon_l=(-1)^{k(l-1)}$.
Perron--Frobenius on the exterior powers gives distinct
positive eigenvalues. Removing the diagonal factors
$\mathrm i^j$ from the cosine matrix leaves
$(e^{\mathrm i v}H+e^{-\mathrm i v}SHS)/2$.
Thus a zero requires $-e^{2\mathrm i v}$ to be an
eigenvalue of $SH^{-1}SH$ and must be simple. For even
$l$ this requires $\sin v=0$, where the even and odd
principal blocks are both invertible. For odd $l$ it
requires $\cos v=0$, where the two diagonal blocks
vanish and have different sizes. This proves the claim.

Use the regular endpoint as initial free coframe,
choosing signs for positive orientation. It is analytic
and satisfies momentum by continuation. Apply
Theorem~\ref{t:fixed-direction} with $U=m+w$.
At any vertex whose ordinary descending path does
not pass through the final vertex, the determinant is
zero. Indeed the path to it from the final vertex
starts by descending, with the twist identically zero,
so the vanishing jet argument of
Corollary~\ref{c:terminal-tree} applies. Thus
\eqref{e:fixed-last} gives exactly the claimed final
pair. The final positive row has direction $\alpha$
by \eqref{e:extreme} on the leading coefficient of
$Y$ in \eqref{e:four}. Here all distinct weights have
distinct rates. The reflection $x\mapsto-x$ preserves
the free metric and mixed velocity, since it acts
by row signs and these persist through the reflections.
Uniqueness of the principal series gives the isometry
and hence the totally geodesic fixed hypersurfaces.

\smallskip\noindent\emph{Visibility.}
The only accessible ancestors of the final vertex are
$z_j=(U-j,1)^t$, $0\le j\le m$. Indeed a change of
the smaller member in Proposition~\ref{p:exit} would
make it less than one, and descending to the final
pair with this member fixed uses just subtraction.
Put $h_j=h(z_j)$, $\Delta_j=|J_{m-j}|$. The relevant
terms in $Z_*$ are
\begin{equation}\label{e:finite-spike-lines}
       \Delta_j^2\exp\{-2(3+2j^2)L-2h_j t\}.
\end{equation}
In fact the three depth intercepts are
$(1+2j,1-2j,1+2j^2)$ by the row reflection. For the
finite list down to the final height the readings of
Theorem~\ref{t:levels} agree with the scaled free
coefficients to $O(e^{-M L})$ for any prescribed $M$,
by retaining these targets at the initial mark and
inverting the convergent expansion to sufficiently
high order there. Lower heights have zero readings by
terminal vanishing. In particular the last arrival
has depth $O(L)$ uniformly by \eqref{e:counts} since
$\Delta_m=1$. Thus it suffices to use $t\le C L$,
where the stated errors are negligible relative to
the initial term by taking $M$ large.

On either fixed torus use the even indices and put
$l=2$. Off them use all indices and put $l=1$.
Consecutive retained terms tie at
\[
 t_{j,l}=
 \frac{2(2j+l)L+l^{-1}\log(\Delta_j/\Delta_{j+l})}
                  {2(U-j)+1-l},\qquad j=0,l,\ldots,m-l .
\]
On the indicated compact sets these times are ordered
with gaps $\gtrsim L$. At a tie just the two indicated
spectra are visible, with limiting weights $1/2$.
At times going arbitrarily far from all the ties
there is only one. Since $U-j>2$, the first model of
Proposition~\ref{p:visible} applies. Its highest nonzero
moment of index $k$ gives a nonzero minor of size $k+1$
by the antidiagonal. Hence $k=l-1$, and for $l=2$ the
missing intermediate spectrum gives $a_0=0$. This
identifies all the transitions.

On the fixed tori the times above vary by at most $O(1)$
over the torus. One may take $\varphi-\sin x$ divisible
by $\sin^{2m+3}x$, so that these times are constant
there. On a fixed incoming wing of each limiting
transition the curvature test \eqref{e:curvature-test}
is bounded below, and it tends to zero midway between
successive transitions and at entry. These statements
are uniform by the pointed limits, allowing varying
labels. Thus they hold along timelike geodesics in the
fixed hypersurfaces. The uniform Kasner estimates after
the last arrival give an integrable lapse and
$\Re\II\to\infty$.

\smallskip\noindent\emph{Breaking the continuous symmetries.}
Choose the small odd perturbation with the divisibility
just specified. At a point off the fixed tori its finite
jet is free, by trigonometric interpolation. Put
$D=\Delta_0$, $h=h_0$. On an intrinsic level of
$I=\Re\II$ near the initial slice use the first twist
$w_1^*$ and the third unit eigenvector $E_3$ as in the
proof of Theorem~\ref{t:all-positions}. Up to nonzero
constant factors their leading expressions are
\[
   e^{-L}w_1^*\ \sim\ D^{2U/h-1}J_{m-1},\qquad
   e^{-L}E_3\ \sim\ D^{-1-\nu_3/h}\partial_x .
\]
Indeed the first twist in the initial free coframe
is proportional to $J_{m-1}/D$ and its third exterior
field is $\pm\partial_x$. The level equation gives
$t=h^{-1}\log D+\mathrm{const}+o(1)$. The expressions
allow fixed derivatives. The first depends with
nonzero derivative on $\partial_x^{2m}\varphi$, since
$2U<h$ and the top cofactor in $J_m$ is $J_{m-1}\ne0$.
Thus the level differentials of the twist and its first
two successive derivatives along the eigenvector can
be made independent. At each order $2m+i+1$, $0\le i\le2$,
vary the three derivatives of $\partial_x^{2m+i}\varphi$.
This acts invertibly on the corresponding differential
without changing the earlier ones. The rank persists
for large $L$. It holds on a dense open set by analyticity,
independently of local sign choices, excluding local
Killing fields as in Theorem~\ref{t:all-positions}.
\end{proof}

\subsection{Degree of the twist and its two derivatives}

At a zero of the twist, the derivatives along both
contracting axes enter the choice of a new pair.
Their winding can be arbitrarily large on a closed
angle surface even when all observers have a last pair.

\begin{proposition}\label{p:twist-degree}
For every integer $d$ there are analytic vacuum data
on $\TT^3$ without local Killing fields near the initial
surface, with a Kasner end at every label. Read the
incident free rows from the final ones by four inverse
ordinary steps with no exchange of the contracting axes.
These incident rows are regular on the whole torus.
Their angle has a regular level component $\Sigma$
transverse to $X_3$, on which, for $f=W(\theta_1)$,
\[
          (f,X_3 f,X_2 f)/|(f,X_3 f,X_2 f)|
                          \colon\Sigma\longrightarrow S^2
\]
is defined and has degree $d$. The initial metric
and velocity can be taken as close to their incident
values as in Theorem~\ref{t:fixed-direction}.
\end{proposition}

\begin{proof}
Use the preceding construction with $c=0$, $m=4$ and
a large constant $w=w_*$ as in Theorem~\ref{t:finite-spike-era}.
Prescribe initially
\[
                    q_x=\cos x-\tfrac14\cos 2x .
\]
Then $J_4$ is nowhere zero for sufficiently large $w_*$.
Indeed after removing common and geometric factors the
moments become $b^i\partial_x^i q_x/(b)_i$. As $b\to\infty$
the size four determinant tends uniformly to the square
of the Vandermonde on $\pm\mathrm i,\pm2\mathrm i$ times
the product of the four nonzero Fourier coefficients.
The exponential factors multiply to one.

At $x=0$ we have $f_1=f_2=f_3=f_5=0$ and $f_0 f_4\ne0$
in the notation of \eqref{e:inverse-moments}. There
$J_3=\partial_x J_3=0$. Their respective differentials
are
\[
            f_0 f_4\,\dd f_2,\qquad
                  2(b+4)f_0 f_4\,\dd f_3 ,
\]
by expansion of the determinant. Thus on this torus we
can prescribe their first variations as arbitrary
trigonometric polynomials $g,h$ in the other coordinates,
by varying $\varphi$ in the preceding proof. Powers of
$\sin x$ give the required derivatives.

For the incident rows, $f$ is a nonzero constant times
$J_3/J_4$, and $X_3=\pm\partial_x$. Before the variation
the projection $V$ of $X_2$ to the torus is constant
and nonzero. The triple in the proposition therefore
has first variation a constant invertible triangular
matrix times $(g,h,Vg)$. Choose torus coordinates
$s,t$ with $Vs\ne0$ and take, for $n\ge1$,
\[
        g=\cos s+\cos(nt)-1,\qquad h=\pm\sin(nt).
\]
The simultaneous zeros have $s=\pm\pi/2$, $nt=0$
modulo $2\pi$. The last component is nonzero there,
and at the $n$ zeros where it is positive the Jacobians
of the first two entries have a common sign. Either
degree $\pm n$ is possible. A constant $g=1$ gives
degree zero. Small nonzero variations retain the degree
and the regularity of $J_4$. A further small perturbation
off the prescribed jets gives the intrinsic rank test of
the preceding proof.

For the varying angle take $w=w_*+\epsilon\sin x$,
with final rows
\[
       \dd y,\qquad \dd z+q\dd y,\qquad \dd x+r\dd y,
       \qquad \nu=k(w,1).
\]
Use $(\nu_2-\nu_1)q=\partial_x\psi$ and
$(\nu_3-\nu_1)r=-\partial_z\psi$, with
$\psi=(\nu_2-\nu_1)|_{\epsilon=0}\,\varphi$.
These solve momentum exactly since
$\nu_3-\tr\nu=1$ and the other equation is equality
of the two mixed derivatives. At $\epsilon=0$ these
are the rows already used. The incident ratio is
$w+4$, so any sufficiently small nonzero $\epsilon$
gives the required level component $x=0$.

We justify the vacuum realization under this last
perturbation. Fix a sufficiently large $L$ first.
For constant angle transfer the four convergent series
\eqref{e:four} of Theorem~\ref{t:fixed-direction} to
the final rows, including the reflected constant length
factors. This is termwise \eqref{e:extreme}, extended
through the intermediate zeros since both endpoints
are regular. The coefficients are absolutely summable
on a complex strip, also after expressing tensors in
the final coframe at time zero. In that frame each
spatial factor in the principal
calculation of Section~\ref{s:polynomials} decays at
least as $e^{-t}$, since the growing self twist vanishes.
For off-diagonal entries $ij$ of the normalized metric
and velocity the decay is at least
$e^{-(|\nu_i-\nu_j|+2)t}$. Indeed the parity argument
in Proposition~\ref{p:weighted} requires the two factors
of rates $g_i,g_j$ or the third and a self twist of
rate at least $2(w_*+1)$, where $g_i=\nu_i-\tr\nu$.
These bounds apply first to the normalized $Y,M$ and
then by division by $Z,Z^2$, respectively.

Thus the coordinate mixed velocity approaches its free
limit exponentially, and the triangular metric variables
have the ordered asymptotics of Section~\ref{s:variableend},
by the leading minors of the lower triangular final rows.
Use the continuous dependence there on the analytic
final data, keeping the constant length factors fixed.
At a fixed late time this gives nearby solutions with
the stated Kasner ends. Finite time stability back to
time zero preserves the initial estimates and rank test
for $\epsilon$ sufficiently small depending on $L$.
Removing the common incident scaling multiplies the
three components of the test by positive constants
and preserves degree.
\end{proof}
\section{A last reflection on an open part of the torus}
\label{s:last-orbits}

The preceding obstruction to retaining the slow axis
also holds on a region where the last passage disappears
at the boundary. The terminal coframe can be singular
there, so a recurrence argument with its volume requires
some care. In fact we will obtain recurrence in a different
direction. The slow flow gives a way to shorten long arcs
of this second flow, while a closed form bounds the number
of their returns.

Take free vacuum data in the normalization of
\eqref{e:surface-momentum} on an open subset of
$\TT^3$, with coframe
$(\alpha,\beta,\gamma)$ of volume $m$ and constant
irrational angle $u>1$. Set
\[
 f=W(\alpha)/4,\quad b=W(\beta)/4,\quad
 X=\alpha\times\beta,\quad Y=\alpha\times\gamma,\quad
 Z=\beta\times\gamma .
\]
Let $\alpha'$ be the incident row after one reflection,
as in \eqref{e:angular-forms}.

\begin{theorem}\label{t:last-orbits}
At sufficiently high finite order let $G$ be a nonempty
component of $\{f\ne0\}$ with closure in the
domain of the data. If $W(\alpha')=0$ on $G$, then $b$
has a zero in $\overline G$.

There is an $\epsilon>0$ depending only on $u$ such
that if also $Yf=0$ on $\partial G$, then
\begin{equation}\label{e:last-orbit-power}
                  \inf_G |b|/|f|^\epsilon=0 .
\end{equation}
For data on the whole torus with $W(\alpha')=0$
wherever $f\ne0$, either $f$ vanishes identically or
the infimum in \eqref{e:last-orbit-power} over all of
$\{f\ne0\}$ is zero.
\end{theorem}

Here we only need the momentum on $G$ and regular
extension of the incoming coframe across its boundary.
The order and $\epsilon$ can be chosen uniformly on
compact sets of irrational angles. Local rows
with signs coming from the torus are allowed by taking
a finite translation cover.

\begin{corollary}\label{c:last-orbits}
Use the whole prescribed torus of
Theorem~\ref{t:orbit-winding} with constant angle and
without the symmetry or twist assumptions. Suppose a
component of the set of counts at least $j$ has finite
maximum $n\ge2$. If step $n-2$ keeps the slow axis,
the closure of each component of the maxima meets
\[
                   \{D_{n-1}D_{n-2}=0\}.
\]
Here $D_i$ denotes the ordinary determinant. For a
global finite maximum with $D_{n-1}$ nowhere zero, the
infimum of $|D_{n-2}|/|D_n|^\epsilon$ over all maxima
is zero.
\end{corollary}

\begin{proof}
By Corollary~\ref{c:maximal} the maxima are open and
have $D_n\ne0$. On the boundary $D_n=0$ even at
the boundary of the given component, by openness of
the set of counts at least $j$. Where $D_{n-1}$ stays
nonzero on the closure we use its coframe from
Theorem~\ref{t:levels}. On the maxima the identities
are exact, with terminal vertex $A_n$. Thus up to
nonvanishing smooth factors $f$ is $D_n$ and $b$
is $D_{n-2}$, since the row of the inverse reflection
is now $\beta$. This gives the first assertion by
Theorem~\ref{t:last-orbits}. In the global case the
same identities hold on the whole torus, giving the
second assertion.
\end{proof}

\subsection{The invariant boundary}

We prove Theorem~\ref{t:last-orbits}. Throughout use
\[
 \begin{gathered}
 g=1/u,\quad E=2-g,\quad k=(2+g)/(u-g),\quad
             r=g/E,\quad D=\Div_m X,\\
 R=(u-g)/E,\quad \chi=1-R,\quad a=2r/k,\qquad
          Rk=1+2r,\qquad R-a=1/k .
 \end{gathered}
\]
In particular $0<a<1$ and $\chi\ne0$. From
\eqref{e:angular-riccati} on $G$ we have
\begin{equation}\label{e:last-orbit-system}
 \alpha'=f\beta+\tau\alpha,\qquad
 X\log|f|=-2D/k-2E\tau,\qquad
 X\tau=4fb+D\tau+2g\tau^2 .
\end{equation}
Every orbit of $X$ in $G$ is complete, by the
finite endpoint argument for \eqref{e:angular-orbit}.
Indeed an endpoint at a finite time would have a
zero of $f$ of order $2u-1$. Also $\tau$ is uniformly
bounded by the Riccati equation.

We argue under the contrary bound
$|b|\ge c|f|^\epsilon$ on $G$, where $c>0$ and the
small positive $\epsilon$ will depend only on $u$.
The signs must agree since otherwise
\[
 X(\tau|f|^{k/2})
     =|f|^{k/2}\big(4fb-(kE-2g)\tau^2\big)
\]
is strictly negative and bounded above by a negative
constant times the square of $\tau|f|^{k/2}$.
This is impossible on a complete orbit. Changing
orientation and a row sign we may suppose $f,b>0$.

We first establish the estimate
\begin{equation}\label{e:last-orbit-horizontal}
                         |Yf|\lesssim \sqrt f .
\end{equation}
It suffices to have $Yf=0$ on $\partial G$ by Taylor's
inequality on segments of $Y$ up to the boundary.
In the global assertion, if the power bound holds
wherever $f\ne0$, the sign argument applies on every
component. A simple zero of $f$ would require a sign
change of $b$, inconsistent with the bound for
$\epsilon<1$. It remains to justify the estimate for
the first assertion, where $b>0$ throughout $\overline G$.

The regular part $T$ of the boundary is invariant under
$X$. Indeed $|Xf|\lesssim |f|$ in $G$ gives comparison
of $f$ for any bounded flow time. At a regular boundary
point use this on a segment approaching from inside
to see that the image remains regular. Along $T$ write
\[
           \dd f=P\alpha+Q\beta,\qquad
                l=-2D/k-2E\tau .
\]
The functions $l=Xf/f$ and $\tau$ extend locally across
$T$ by smooth division. Differentiating along $X$ gives
\[
  XP=(l+D/k)P+4bQ,\qquad XQ=(l-(1+1/k)D)Q .
\]
The area density $\sigma$ given by division of $m$ by
$\dd f$ has $\Div_\sigma X=D-l$.

For small fixed $\delta>0$ put
\[
  \Phi=\sgn(PQ)|P|^v|Q|^{1+\delta-v}|\tau|^z,\qquad
       v=\frac{1+(k+3)\delta-kz}{k+2}.
\]
First take $z=E\delta/g$. Both powers of $|P|,|Q|$
are positive. This function is integrable on $T$
since $\int_T|\dd f|^\delta\,\dd A<\infty$ for
ordinary surface area. Indeed project where a chosen
coordinate derivative is largest. On each line the
sum of the $\delta$ powers of the derivatives at simple
zeros is bounded. Group a finite list into successive
groups of $N$ zeros. The derivatives in a group of
diameter $d$ are $O(d^{N-1})$ by Rolle's theorem,
and we take $(N-1)\delta>1$.

After multiplication by the surface Jacobian the
transport of $\Phi$ along $X$ is nondecreasing, strictly
where $Q\tau\ne0$. In fact the coefficient of $D$
cancels by the choice of $v$ and that of $\tau$ by
the choice of $z$, leaving
\[
 \Div_\sigma(\Phi X)=
         4bv |P|^{v-1}|Q|^{2+\delta-v}|\tau|^z
\]
away from zeros. The signs of $Q,\tau$ are preserved
on $T$, and crossings of $P=0$ preserve monotonicity
by continuity. Integration at any positive time now
gives $Q\tau=0$. Repeating with $z=0$ and the new $v$
gives $Q=0$, since the extra term is a multiple of
$\tau\Phi$. This proves \eqref{e:last-orbit-horizontal}.

\subsection{A finite interval on each orbit}

Write $\phi_t$ for the $X$ flow and
$J_t=\exp\int_0^t D\circ\phi_v\,\dd v$. Almost every
orbit in $G$ crosses $\tau=0$, precisely once. Indeed
with $d=1+2/k$ we have
\[
     \partial_t(J_t^{-d}(\tau/f)\circ\phi_t)
      =4J_t^{-d}(b+\tau^2/f)\circ\phi_t.
\]
If $\tau>0$ for the entire orbit, then backwards
$f\circ\phi_t\ge f J_t^{-2/k}$. Hence the integral
of $J_t^{-d-2\epsilon/k}$ backwards would be finite.
This is impossible on a set of positive volume, by
Jensen's inequality there and the uniform bound on
$\int_G J_t\,m$. Reverse time for $\tau<0$.

Let $\mathcal O$ be the open union of the crossing
orbits. Put
\[
 U=\int_{\RR} J_t\,\dd t,\qquad j=1/U,\qquad
               s=j\int_{-\infty}^0 J_t\,\dd t .
\]
Then $U$ is finite and continuous on $\mathcal O$ and
infinite on $G\setminus\mathcal O$. The latter assertion
follows from the same negative power integral. For
convergence, on the positive end with $\tau>0$ use
\begin{equation}\label{e:last-orbit-end}
 H=J_t^a f^r,\quad w=J_t/\tau,\qquad
  \partial_t\log H=-2g\tau,\quad
  \partial_t\log w=-2g\tau-4bf/\tau .
\end{equation}
Here the fields are evaluated at $\phi_t$. Thus
$-\partial_t w\ge2gJ_t$. The resulting integrability
of $J_t$ gives $J_t\to0$ by bounded logarithmic
derivative. Consequently $H\to0$, and $w\to0$ since
$w/H$ decreases. These limits are uniform on compact
subsets of starting points in $\mathcal O$, by
monotonicity after a common time and compactness.
For $J_t$ use also boundedness of $\tau$. The negative
end has the same estimates on reversing time and
negating $\tau$.

On $\mathcal O$ one has
\[
 X\log j=D,\qquad Xs=j,\qquad
      j\lesssim h,\quad |\tau|+ f^{1+\epsilon}
                \lesssim j/h,\qquad h=\min(s,1-s).
\]
Indeed a unit interval has integral of $J_t$ comparable
to its value at the centre, and the bound on $\tau$
uses $-\partial_t w\ge2g J_t$ on the appropriate end.
Integrating the last equation of
\eqref{e:last-orbit-system} for one unit of time gives
the remaining bound, since $f,j,h$ change by bounded
factors. Flow coordinates from $\tau=0$ with transverse
area $\dd A=|\iota_Xm|$ there give
\begin{equation}\label{e:last-orbit-volume}
                      |m|=J_t\,\dd t\,\dd A
                          =U|_{\tau=0}\,\dd s\,\dd A .
\end{equation}

\subsection{A commuting direction}

Put
\[
 \begin{gathered}
   \gamma'=f\gamma+\rho\alpha,\qquad
       \rho=(\gamma\cdot\curl\alpha-Y\log f/2)/(2-u),\\
   V=f^{r-1}\alpha'\times\gamma'
       =V_0-f^r\rho X,\qquad V_0=f^r(fZ+\tau Y),\\
                     \omega=\iota_V\iota_Xm=f^r\alpha'.
 \end{gathered}
\]
The two tangential momenta yield the identities
\begin{equation}\label{e:last-orbit-bracket}
   [X,V]=-RDV+L X,\qquad \Div_m V=R L,\qquad
   \dd\omega=-\chi\big(L\iota_Xm+D\iota_Vm\big).
\end{equation}
Indeed $\lie_X\omega=\chi D\omega$ by
\eqref{e:angular-forms}. The other equation gives
$\lie_V\omega=-(\chi/R)(\Div_m V)\omega$.
To see this use the rows $(\alpha',-\alpha/f,\gamma')$
before sorting. On $C=\alpha'\times\gamma'$ the
logarithmic derivative of $\alpha'$ is
\[
     \frac{u-2}{u-g}\Div_m C
                  -\frac{u+g-2}{u-g}C\log f
\]
by the momentum, accounting for determinant $f$.
Substitute $V=f^{r-1}C$. Taking the two Lie derivatives
of $\iota_V\iota_Xm$ now gives
\eqref{e:last-orbit-bracket}.

We will use the bounds
\begin{equation}\label{e:last-orbit-regularity}
 \begin{aligned}
  |\dd\tau|&\lesssim f^{-\epsilon},\\
  |\dd\omega|&\lesssim f^{r-\epsilon}
                   +|\tau| f^{r-1}(|Yf|+f),\\
  |V|+|L|+|V\log f|&\lesssim
                      f^{r-\epsilon}+ f^{r-1}|Yf| .
 \end{aligned}
\end{equation}
The first is the finite division estimate of
Section~\ref{s:division} for one step, applied to
$\alpha'$ since $W(\alpha')$ vanishes on $G$.
In the second use $|\dd f\wedge\alpha|\lesssim
|Yf|+f$. The third follows from the bracket identities
and the formulas for $V$ and $X\log f$.
The last bound belongs to $L^p(G)$ for any fixed
$p\ge1$ with $1-1/p<2r$, taking sufficient regularity.
Indeed on $f\asymp t$ use \eqref{e:last-orbit-horizontal}
on $p-1$ factors and
$\int_{f\asymp t}|Yf|\,|m|\lesssim t^{1-\delta}$
on the last for arbitrarily small fixed $\delta>0$.
Indeed on coordinate lines take intervals of length
$t^\delta$ and replace $f$ by Taylor polynomials with
$C^1$ error $O(t^2)$. On each interval the integral
of the absolute derivative where the polynomial has
modulus $O(t)$ is $O(t)$ by subdivision into a bounded
number of monotone pieces.

The choice of $U$ gives a second exact differentiation
rule
\begin{equation}\label{e:last-orbit-derivative}
                  V\log j=-L,\qquad Vs=0 .
\end{equation}
In fact
\[
  (\phi_t)_*V=J_t^R V\circ\phi_t+c_t X\circ\phi_t,\quad
  \partial_t c_t=-J_t^R L\circ\phi_t,\quad c_0=0.
\]
Taking the divergence in \eqref{e:last-orbit-bracket}
gives $VD=-XL-(R+1)DL$ since $R\ne1$. Thus
\[
                   VJ_t=L J_t+\partial_t(c_t J_t),
\]
with $L$ at the starting point. We check $c_t$ is
bounded on compact sets of starting points in
$\mathcal O$, uniformly for all $t$.
The derivative of $\gamma((\phi_t)_*V)$ is bounded by
\[
           C J_t^R f^r(f+|\tau|)
                   = C J_t^{1/k}H(f+|\tau|)
\]
since $\lie_X\gamma$ annihilates $X$. This is integrable.
Indeed $\int H|\tau|$ is bounded by
\eqref{e:last-orbit-end}, and integrating the equation
for $X\tau$ against $H$ gives a bound on
$\int H f^{1+\epsilon}$. Use H\"older's inequality
and $\int J_t<\infty$, taking $(1+\epsilon)/(k\epsilon)>1$.
Finally
$J_t^R|\gamma(V)|\lesssim J_t^R f^{r-1/2}$ is bounded.
For $r<1/2$ use $w\lesssim H$ on each end, hence
$f^r\gtrsim J_t^{1-a}$ and
$R+(1-a)(1-1/(2r))>0$.
We may therefore integrate the formula for $VJ_t$ on
either half line. Both the integrals and the integrated
derivatives converge uniformly on compact subsets,
proving \eqref{e:last-orbit-derivative}.

Consequently the two fields
\[
          X/j,\qquad W=j^R V
\]
commute and preserve volume, and $Ws=0$. These identities
are along the surfaces of the smooth plane spanned by
$X,V$, where $j,s$ are continuously differentiable.
In particular the flow of $W$ is well defined by
reparametrizing $V$, and preserves volume locally by
the change of time in flow boxes. It is complete almost
everywhere. Indeed $|W\log f|+|W\log j|$ is integrable
by \eqref{e:last-orbit-regularity}. For almost every
start its integral up to a fixed time or earlier escape
is finite by volume preservation and Fubini's theorem.
This excludes escape since a positive lower bound on
$f,j$ keeps the trajectory in a compact subset of
$\mathcal O$ by lower semicontinuity of $U$.

\subsection{Extending the closed form}

On $\mathcal O$ the form
\[
            \Xi=\iota_W\iota_{X/j}m=j^{R-1}\omega
\]
is closed. We claim that it is still closed as a
distribution on the torus when extended by zero. We
give the details since regularity in the direction
transverse to the terminal plane is not required.
In a local foliation chart $\Xi$ is a multiple of
the differential of the transverse coordinate. The
coefficient has zero derivatives along the leaves
by \eqref{e:last-orbit-bracket} and
\eqref{e:last-orbit-derivative}. Hence closedness
holds locally, and only derivatives along the two
fields enter the product rule for cutoffs.

First cut off smoothly in $s$ away from its two ends.
Here $f^{1+\epsilon}+|\tau|\lesssim j$. Additional
cutoffs at small positive $f$ and $j$, with bounded
derivatives in their logarithms, can be removed without
boundary terms. Indeed both $\dd\log f\wedge\Xi$
and $\dd\log j\wedge\Xi=j^{R-1}\dd\omega/\chi$ are
bounded in norm by a constant times
\[
        j^{R-1+(r-\epsilon)/(1+\epsilon)}
                           + j^R f^{r-1}|Yf| .
\]
Use \eqref{e:last-orbit-regularity} and
$R+r-1=(u-1)^2/(2u-1)>0$. Here the wedge with
$\dd\log j$ refers to the leaf derivatives just
described. The bound is integrable.

Now $|\Xi|\lesssim h^{R-1}$ since
$f^{1+\epsilon}+|\tau|\lesssim j/h$, $j\lesssim h$
and $\epsilon<r$. This is integrable by
\eqref{e:last-orbit-volume}. Also
$|\dd s\wedge\Xi|\lesssim |W|$. A cutoff on
$h\asymp t$ with derivative $O(1/t)$ therefore costs
at most
\[
                 C t^{R-1}\int_{h\asymp t}|V|\,|m|
                          \lesssim t^{R-1/p}
\]
by \eqref{e:last-orbit-volume}. We can take $1/p<R$
and $1-1/p<2r$ since $R+2r>1$. This proves the claim.
In particular the periods on loops inside $\mathcal O$
are given by one real covector on the deck lattice.
Indeed smooth the extended form by convolution. The
approximations are closed, have the same mean in torus
coordinates and converge uniformly on compact subsets
of $\mathcal O$.

\subsection{Shortening arcs}

On the end $\tau>0$ we will project along $X$ to levels
of the function $K$ given by
\[
 K=j f^{\lambda k/2}\tau^{\lambda-1},\qquad
 \lambda=\frac{2r-1-3\epsilon}{1+2r},\qquad
 A=a+(1-a)\lambda,\qquad
 \nu=\frac{(1-a)(1+\epsilon)}{A(k+1+\epsilon)} .
\]
The strict inequalities needed here are $A>0$ and
$0<\nu<R$. At $\epsilon=0$ we have
\[
 A=\frac{4u-1}{(2u+1)^2},\qquad
 \frac{\nu}{R}=\frac{(2u^2+1)(2u+1)}{(4u-1)u(u+2)}<1 ,
\]
since the denominator exceeds the numerator by
$(u-1)(5u+1)$. Choose $\epsilon$ small enough to
retain these and all preceding strict inequalities.

Each orbit in $\mathcal O$ meets $K=\delta$ once
for every $\delta>0$. Indeed
\[
 q=-X\log K=kEA\tau+4(1-\lambda)bf/\tau
                \gtrsim \tau+f^{1+\epsilon}/\tau .
\]
The function decreases from infinity to zero, by
\eqref{e:last-orbit-end} with $J_t$ replaced by $j$,
using $K=H^{A/a}(w/H)^{1-\lambda}$. Write $P_\delta$
for the projection along the orbit. From a compact
subset of $\mathcal O$ the flow time to the level
is $O(\delta^{-\nu})$ as $\delta\to0$. In fact
on the end, uniformly for such starting points,
\[
      K^{1-a}(\tau f^{k/2})^{-A}=w/H\lesssim1,\qquad
      \tau f^{k/2}\lesssim q^{1+k/(1+\epsilon)} .
\]
Thus $q\gtrsim K^\nu$, proving the time estimate.

On the other hand, everywhere on $\mathcal O$,
\begin{equation}\label{e:last-orbit-projection}
                      |(P_\delta)_*W|\lesssim\delta^R .
\end{equation}
To see this, the $X$ flow preserves $W$ modulo $X$,
so the projected vector at the image is
\[
                j^R\left(V_0+\frac{V_0\log K}{q}X\right).
\]
Here $V_0$ removes the component along $X$ before
estimating. In fact by \eqref{e:last-orbit-bracket},
$\chi(V_0\log j)$ is the coefficient along $X$ in
the vector dual to $\dd\omega$ in the splitting
by $X$ and $\ker\gamma$. Therefore
\[
 \begin{aligned}
 |V_0\log j|+|V_0\log f|
    &\lesssim f^{r-\epsilon}+\tau f^{r-1/2},\\
 |V_0\log\tau|&\lesssim f^{r-\epsilon}(1+f/\tau)
 \end{aligned}
\]
by \eqref{e:last-orbit-horizontal} and
\eqref{e:last-orbit-regularity}. Dividing by $q$ gives
the required bound since
\[
 j^R f^{r-1/2-3\epsilon/2}
             =K^R\tau^{R(1-\lambda)}\lesssim\delta^R .
\]

No $W$ orbit can be periodic. Its projection would
give closed curves of length tending to zero. But
the projected vectors modulo $X$ are positive
combinations of $Y,Z$. In a small flow box about any
limit point one can choose a function constant along
$X$ with strictly positive derivatives on both of
these directions, precluding such curves.

Finally take a small transverse disk to $W$ with
closure in $\mathcal O$. On the disk a primitive of
$\Xi$ together with $s$ distinguishes points after
shrinking. Indeed the primitive has nonzero differential
and on each of its levels $s$ increases along the
projection of $X$ along $W$. For an arc of $W$ of
time at most $T\ge1$ joining two visits to the disk,
its lifted displacement is
\[
           O(\delta^{-\nu}+T\delta^R)
                         =O(T^{\nu/(\nu+R)})
\]
by projecting the arc and moving its two ends,
with $\delta=T^{-1/(\nu+R)}$. Close the arc in the
disk. Its period is the difference of the two values
of the primitive up to sign, and is therefore bounded.
For a nonzero period covector the possible deck vectors
lie in a fixed width slab. A slab in a ball of radius
$l\ge1$ contains $O(l^2)$ lattice points, by bounding
one coordinate after fixing the other two. For zero
covector there is just one period.

Since $s$ stays fixed, distinct visits after the first
must have distinct periods measured from it. Thus the
number of visits in time $T$ is uniformly
$O(T^{2\nu/(\nu+R)})=o(T)$. The same bound holds for
time spent in a small flow box on the disk, up to a
constant for the two ends. This contradicts preservation
of finite volume upon integration over the initial
points. The theorem follows.

\subsection{The signs in an alternating sequence}

If several incident twists have the same sign, the
Hankel matrix of the sequence is definite. This gives
control even where all the determinants collapse at
the same boundary point.

\begin{theorem}\label{t:last-orbits-two}
Fix $n\ge2$. Start with regular free vacuum data on
an open part of $\TT^3$, at constant irrational angle
$u+n-1$, $u>1$, and sufficiently high finite order.
Use $n$ ordinary reflections, with determinants
$D_0,\ldots,D_n$. On a nonempty component of $\{D_n\ne0\}$
with closure in the domain of the data, suppose
the incident row at vertex $n$ has zero twist.
Then the path matrix of Lemma~\ref{l:path} is indefinite
throughout this component. In particular, wherever the
whole prefix is regular, the $n$ incident twists take
both signs. For $n=2$ one has $D_2/D_0<0$.

The order may be chosen uniformly on compact sets
of irrational angles.
\end{theorem}

In particular consider a component of the maxima
in Corollary~\ref{c:last-orbits}, writing $m$ for
the maximum. Suppose the last $n$ steps alternate
in two axes, with a common slow field before the
last sorting. If all $n$ twists occur with the same
sign somewhere in the component then $D_{m-n}$
vanishes somewhere in its closure. Indeed otherwise
we could start from the regular coframe at $m-n$
as in that corollary. The opposite signs can occur
in pairs of passages merging across $D_{m-1}=0$,
as in the examples of Section~\ref{s:terminal-flux}.

\begin{proof}
Suppose the path matrix is definite somewhere in
the component $G$. It stays definite there by
continuity. Reversing orientation and a row sign
if necessary we can take every
$f_i=D_{i+1}/D_i$ positive on $G$, by successive
elimination. Translate the initial coframe
$(\alpha,\beta,\gamma)$ in free time so the incident
speed at $i$ in units of the initial volume $m$ is
\[
      p_i=1+(n-1-i)g,\qquad g=1/u,\qquad u_i=p_i/g .
\]
Translation changes the ratios by positive factors.
Use determinants relative to $m$, so $D_0=1$.
Write
\[
 \begin{gathered}
 X=\alpha\times\beta,\qquad D=\Div_m X,\qquad
 p=p_{n-2}=1+g,\qquad c=g/(2+g),\qquad e=1-2c,\\
 B=D_{n-2},\quad \Delta=D_{n-1},\quad
 d=D_n,\quad f=f_{n-2},\quad
 h_i=f_i/f_{i-1}\quad(1\le i<n),\quad h=h_{n-1}.
 \end{gathered}
\]
Use $E,k,a,r,R,\chi$ as before at angle $u$.

\smallskip\noindent\emph{Bounds along the common field.}
Write the successive coframes without the last sorting,
using $t_i$ for the coefficients on the incident row,
\[
  \alpha_{i+1}=f_i\beta_i+t_i\alpha_i,\qquad
  \beta_{i+1}=-\alpha_i/f_i,\qquad
  \gamma_{i+1}=f_i\gamma_i+\rho_i\alpha_i .
\]
Thus $\alpha_{i+1}=t_i\alpha_i-h_i\alpha_{i-1}$ for
$i\ge1$. Set $t=t_{n-2}$, $\tau=t_{n-1}$ and
$N_i=\beta_i\cdot\curl\alpha_i$.
As in \eqref{e:angular-riccati}, with $h_n=0$ by
the terminal twist, we have
\begin{equation}\label{e:last-two-system}
 \begin{aligned}
 X\log f_i&=2N_i-2(2p_i-g)t_i,\qquad
                  N_{i+1}=N_i+D+2gt_i,\\
 Xt_i&=4p_{i-1}h_i+Dt_i+2gt_i^2-4p_{i+1}h_{i+1}.
 \end{aligned}
\end{equation}
The first summand in the second line at $i=0$ is
understood as $f_0 W(\beta)$. Indeed the Lie derivative
of $\alpha_i$ along $X$ is $N_i\alpha_i+4p_if_i\beta_i$.
Expansion at the next row gives the formula for
$N_{i+1}$ and the outgoing twist term
$-W(\alpha_{i+1})/f_i$.

All $X$ orbits in $G$ are complete. At a finite
endpoint $D_{n+1}$ still vanishes by continuity.
The finite order assertion of
Theorem~\ref{t:orbit-rank} applied up to the endpoint
would keep $d$ nonzero. Multiply the second equation
by $p_i$ and sum from $i=j$ to $n-1$. The $h_i$
terms cancel in pairs, leaving
\[
 (X-D)\sum_{i=j}^{n-1}p_i t_i
     =2g\sum_{i=j}^{n-1}p_i t_i^2+4p_j p_{j-1}h_j .
\]
The last term is positive for $j>0$ and bounded for
$j=0$. Hence all these sums and all $t_i$ are bounded,
since large absolute values force blowup in one time
direction. Thus $N_i$ and $X\log f_i$ are bounded.
Integrating the displayed identity over unit intervals
then bounds all $h_j$ by boundedness of $X\log h_j$.
In particular $f_i\lesssim f_j$ for $i\ge j$,
and all $\alpha_i$ are bounded.

For the last reflection put $F=d\Delta^{-e}$ and
use the coframe
\[
   (\bar\alpha,\bar\beta,\bar\gamma)
       =(\Delta^c\alpha_{n-1},\Delta^{-c}\beta_{n-1},
                                      \gamma_{n-1}/\Delta).
\]
It has volume $m$ and satisfies momentum since the
row exponents $(c,-c,-1)$ pair to zero with the
$\mu_i$ in \eqref{e:surface-momentum}. Its twists
divided by four in the first two directions are
$F$ and $p B\Delta^{-1-2c}$, with product $ph$.
The common field is still $X$. Its next incident
and third rows before sorting are
$\Delta^c\alpha_n,\Delta^{2c-1}\gamma_n$ by
\eqref{e:row-reflection}. Thus
\begin{equation}\label{e:last-two-normal}
 \begin{aligned}
 X\log F&=-2D/k-2E\tau,&
 X\tau&=4ph+D\tau+2g\tau^2,\\
 d&=B f^2 h,& F&=B^{2c} f^{1+2c}h .
 \end{aligned}
\end{equation}

\smallskip\noindent\emph{Bounds for the minors.}
We show in all variables that
\begin{equation}\label{e:last-two-grad}
       |\nabla D_i|\lesssim D_{i-1}\quad(1\le i\le n),
        \qquad |\nabla^2 d|\lesssim B .
\end{equation}
Use the local coordinates of \eqref{e:hankel} on
finitely many boxes covering $\overline G$ and set
\[
     m_l=A^2 J^l f_{l+1}^{\rm ser},\qquad
     H_j=(m_{i+l})_{0\le i,l<j},
\]
where the superscript denotes the coefficients of
the projective series in that formula. Thus
$\det H_j=D_j$ and $H_n$ is positive definite.
Let $C_j$ be the determinant with the last row of
$H_j$ advanced by one place in the moment sequence.
For $1\le j<n$ we claim $|C_j|\lesssim D_j$.

Indeed with $\rho=1+2(u+n-1)$ the moment recursion
gives
\[
 Xm_l=(2X\log|A|+lD)m_l
          +2g(\rho-2-l)m_{l+1}
                -b_0\sum_{i=0}^l m_i m_{l-i},
 \qquad b_0=2g\rho\kappa J/A^2 .
\]
It follows that
\[
 \begin{aligned}
 X\log D_j={}&2j X\log|A|+j(j-1)D\\
    &+2g(\rho-2j)C_j/D_j-b_0(2j-1)m_0 .
 \end{aligned}
\]
For the shifted moments, in the trace against
$H_j^{-1}$ only the last row contributes, or only
the last column for the part weighted by column
index. The convolution matrix is
$L H_j+H_j L^t+H_j e_0 e_0^t H_j$ with
$L_{rs}=\mathbf 1_{1\le s\le r}m_{r-s}$ on
and below the diagonal and zero above.
This proves the identity and the claim, since
$X\log D_j$ is bounded.

The monic orthogonal polynomials $P_i$ for these
moments have squared norms $f_i$ and coefficient
$-C_i/D_i$ at degree $i-1$ for $i>0$, by elimination.
In the recurrence for $xP_i$, $i<n-1$, the coefficient
of $P_i$ is therefore bounded. That of $P_{i-1}$
when $i>0$ is the squared norm ratio $h_i$, and all lower
terms vanish by orthogonality. Thus both triangular
changes between the $P_i$ and the monomials are
bounded through degree $n-1$. By Cauchy--Binet every
$j$-minor of $H_n$ is $O(D_j)$, since each product
of $j$ distinct pivots is $O(D_j)$. Differentiating
the minors proves \eqref{e:last-two-grad} as well
as $|\nabla C_j|\lesssim D_{j-1}$.

Put
\[
 N=1+\sum_{j=1}^n\frac{|\nabla D_j|}{D_j}
                      +\sum_{j=1}^{n-1}\frac{|\nabla C_j|}{D_j}.
\]
For every fixed $\eta>0$, $d^\eta N$ is integrable
at sufficient order. Use the polynomial estimate on
coordinate lines following \eqref{e:last-orbit-regularity}
on dyadic bands of $D_j$, using $d\lesssim D_j$ and
$|C_j|\lesssim D_j$. The formula for $X\log D_j$
and \eqref{e:last-two-system} now give
\begin{equation}\label{e:last-two-rows}
   |\nabla t_i|+|\nabla\alpha_{i+1}|
       \lesssim \min(N,1/f_i)\qquad(0\le i<n-1).
\end{equation}
Here we use also $|\nabla h_i|\lesssim
\min(N,1/f_i)$ for $1\le i<n-1$.

\smallskip\noindent\emph{The regular boundary.}
Set $Y=\alpha_{n-2}\times\gamma$ and
$T=\alpha_{n-1}\times\gamma$. We claim
\begin{equation}\label{e:last-two-T}
                       |Td|\lesssim\sqrt{B d}.
\end{equation}
It suffices to show $Td=0$ on the regular part $\Sigma$
of $d=0$ in $\partial G$. Indeed $|T^2d|\lesssim B$
on $G$ by \eqref{e:last-two-grad} and
\eqref{e:last-two-rows}. On approaching any singular
boundary point $Td\to0$ by continuity of $\nabla d$.
From an interior point follow $T$ in the direction
of decrease of $d$ for a small constant times the
initial $\sqrt{d/B}=f\sqrt h$, or up to the boundary.
Throughout this time $B$ stays comparable to its
initial value since $|\nabla f|\lesssim1$ and
$|\nabla\log B|\lesssim1/f$ by \eqref{e:last-two-grad}.
Taylor's inequality in the first case and integration
from the boundary in the second prove the claim.

On $\Sigma$ we have $\Delta>0$ by
\eqref{e:last-two-grad} and hence all the earlier
determinants are positive. As before, $\Sigma$ is
invariant under $X$ since $X\log d$ is bounded
in $G$. On $\Sigma$ use
\[
 \dd F=P\bar\alpha+Q\bar\beta,\qquad
 P=-B\Delta^{-2+c}Yd,\qquad Q=-\Delta^{-1+3c}Td .
\]
Here $\tau$ extends locally by smooth division.
Write $l=-2D/k-2E\tau$ and take the surface density
$\sigma$ given by dividing $m$ by $\dd F$. Then
\[
 XP=(l+D/k)P+4pB\Delta^{-1-2c}Q,\quad
 XQ=(l-(1+1/k)D)Q,\quad
 \Div_\sigma X=D-l .
\]
For small $\eta>0$ set $\zeta=1/k+(1+3/k)\eta$.
The function $\Phi=|Q|^{1+\eta}\sgn\tau|\tau|^{\zeta}$
is integrable against $\sigma$. Indeed its density
relative to ordinary surface area is bounded by
\[
 C \Delta^{c-(1-3c)\eta}|\nabla d|^\eta
\]
which is integrable by the argument at the first
boundary. We have
\[
  \Div_\sigma(\Phi X)=(2g\zeta-2E\eta)|Q|^{1+\eta}|\tau|^{\zeta+1}
\]
since $h=0$. Integration as before gives $Q\tau=0$.

Suppose $Q\ne0$ on some orbit. Put $l_1=1+3/k$,
$l_2=1+2/k$. With $J$ the volume Jacobian, we have
$Q=Q(0)J^{-l_1}$. In particular $J$ is bounded
below since $|Q|\lesssim \Delta^{3c}$.
For $n\ge3$ the equation for $t$ gives
\[
          X(t/J)=2gJ(t/J)^2+4p_{n-3}h_{n-2}/J
                            >2gJ(t/J)^2 ,
\]
impossible on a complete orbit.

For $n=2$ we have $\Delta=f$ and $T=fZ+tY$ with
$Z=\beta\times\gamma$. Set $y=J^{-l_2}P/Q$ along
the orbit, with a dot for the time derivative. Then
\[
                  \dot y=4p f^{-1-2c}J^{-l_2}.
\]
The function
$(P/Q)|Q|^{l_2/l_1}$ increases strictly with nonzero
derivative. Almost every orbit here has finite
integral over the whole line of the Jacobian relative
to the finite surface measure
$\mu=|\nabla d|^{1+\eta}\sigma f^{-e}$.
Indeed take small sections of the strictly increasing
function at rational levels. The flow from each section
is injective so the assertion follows by change of
variables and Fubini's theorem.

Take such an orbit towards an end where $|y|$ increases
from a positive value, using the past if $y<0$.
The Jacobian just described is comparable along it to
\[
                 M=J^{l_2} f^{-e}|\nabla d|^{1+\eta}.
\]
With $z=fZd/Yd$ we have
\[
 |Td|\asymp f^{1-3c}J^{-l_1},\qquad
 |Yd|\asymp f^{2-c}|y|J^{-1/k},\qquad
 M\gtrsim J^{-1/k-\eta l_1}+J^{1/2}|z|^{1+\eta}.
\]
Indeed use $Td$ for the first lower bound and $Zd$
for the second. In the latter use
$f\gtrsim J^{-l_1/(3c)}$ from the bound on $Q$.
The resulting exponent of $J$ is $2/3$ at $\eta=0$.
Thus $\int |z|<\infty$ by H\"older's inequality with
$\eta$ small. But $\dot y/y=4p(t+z)$, so the equation
$X\log f=-2D/k_0-2E_0t$ from
\eqref{e:angular-riccati}, with $k_0=(2u+3)/(u^2+2u)$
and $E_0=2+g$, gives
\[
 f\asymp J^{-2/k_0}|y|^{-E_0/(2p)},\qquad
       \dot y\gtrsim J|y|^{1+g/(2p)} .
\]
This is impossible on the whole end, proving
\eqref{e:last-two-T}.

\smallskip\noindent\emph{The second flow.}
We return to $G$. With $F,ph$ in place of $f,fb$
the argument leading to \eqref{e:last-orbit-volume}
applies unchanged, since $ph\gtrsim F$.
We obtain $\mathcal O,U,j,s$ with $\mathcal O$ of
full measure, and
\[
   j\lesssim h_*,\qquad
      |\tau|+h\lesssim j/h_*,\qquad h_*=\min(s,1-s).
\]
For $h$ use the unit interval argument with bounded
$X\log h$. The fields in \eqref{e:last-orbit-bracket}
computed with the barred rows are
\[
 \begin{gathered}
 V=d^{r-1}\alpha_n\times\gamma_n,\qquad
 V_0=d^r\alpha_n\times\gamma=d^r(\tau T-hY),\qquad
 \omega=d^r\alpha_n ,
 \end{gathered}
\]
since $er=c$. Use the finite division estimate of
Section~\ref{s:division} through the $n$ reflections
to get, for arbitrarily small fixed $\epsilon>0$,
\[
 |\nabla\alpha_n|+|\nabla(X\log d)|\lesssim d^{-\epsilon}.
\]
In particular by \eqref{e:last-two-normal} and the
formula for $X\log\Delta$,
\[
          |\nabla\tau|\lesssim d^{-\epsilon}+\min(N,1/f).
\]

We have the bounds
\begin{equation}\label{e:last-two-L}
       |V|+|L|+|V\log d|
         \lesssim d^{r-\epsilon}+d^r\min(N,d^{-1/2}).
\end{equation}
Indeed $V-V_0$ is along $X$, with
\[
 \gamma_n/d=\gamma+\sum_{i<n}(\rho_i/D_{i+1})\alpha_i,
 \qquad |V-V_0|\lesssim d^r\sum_{i<n}|\rho_i|/D_i .
\]
Here for $i<j$ we have
$|\alpha_j\times\alpha_i|+|\alpha_i\cdot\curl\alpha_j|
\lesssim f_i$. The exterior product estimate follows
from the bounded recurrence for the rows, starting at
$\alpha_i\times\alpha_{i+1}=f_i X$. For the curl use
$\lie_X\alpha_j=N_j\alpha_j-4p_jh_j\alpha_{j-1}$.
Substitute $\gamma_j/D_j$ from the same sum through
$i<j$ in the reflection formula
\[
 p_j(2-u_j)\rho_j
  =\gamma_j\cdot\curl\alpha_j
              -\tfrac12(\alpha_j\times\gamma_j)\log f_j .
\]
Each term from $i<j$ costs at most $C|\rho_i|/D_i$
after division by $D_j$, since the exterior product
is along $X$. Thus inductively
\[
 |\rho_j|/D_j\lesssim\min(N,1/f)\quad(j<n-1),\qquad
 |\rho_{n-1}|/\Delta\lesssim \min(N,1/f)+|T\log d| .
\]
Use \eqref{e:last-two-rows} and
$|\nabla\log f_j|\lesssim\min(N,1/f)$ for $j<n-1$.
Since $|T\log d|\lesssim\sqrt{B/d}$ by
\eqref{e:last-two-T} and $h|Y\log d|\lesssim 1/f$
by \eqref{e:last-two-grad}, this gives the required
estimates for $V,V\log d$.
For $L$ take the coefficient along $X$ in
\eqref{e:last-orbit-bracket} for $\dd\omega$, using
\[
 |\gamma\cdot\curl\omega|\lesssim
                    d^{r-\epsilon}+|V_0\log d| .
\]
As in \eqref{e:last-orbit-regularity} these bounds
belong to $L^p$ for $1-1/p<2r$, by using the bound
with $N$ on one factor.

We verify \eqref{e:last-orbit-derivative} in the
sense of distributions. In the preceding argument
$\gamma((\phi_v)_*V)$ stays bounded on compact sets
of starting points in $\mathcal O$ uniformly in
flow time $v$. The derivative is now bounded by
\[
 C J_v^{1/k} H (|\tau|+h),\qquad H=J_v^a F^r,
\]
integrable by \eqref{e:last-orbit-end} with $F,ph$,
integrating the equation for $\tau$ against $H$.
On any such compact set $C_0$ we thus have
\[
 \int_{C_0}|c_v J_v|\,|m|
       \lesssim \sup_{C_0} J_v+
               \sup_{C_0} J_v^R\int_G|V|\,|m|
                    \longrightarrow0
\]
by change of variables as $v\to\pm\infty$.
Integration of the identity for $VJ_v$ gives the
claimed distributional derivatives. Since the right
sides are continuous they are also classical in flow
coordinates. Hence $W=j^R V$ commutes with $X/j$,
preserves volume and $s$, and is complete almost
everywhere by \eqref{e:last-two-L} with $d$ replacing
$f$ in the escape argument.

Again $\Xi=j^{R-1}\omega$ extends by zero as a closed
form. Indeed $|\alpha_n|\lesssim|\tau|+h\lesssim j/h_*$
gives $|\Xi|\lesssim h_*^{R-1}$.
With $s$ cut off from its ends, the cost in
$\dd\log d\wedge\Xi$ and $\dd\log j\wedge\Xi$ is
bounded by a constant times
\[
               j^R d^r N+j^{R-1}d^{r-\epsilon}.
\]
This is integrable since $d\lesssim h\lesssim j$
there and $R+r>1$. The removal of the cutoff in $s$
is the same by the $L^p$ bound on $V$.

\smallskip\noindent\emph{The mean length of projected arcs.}
Use $K$ as before with $F$ in place of $f$.
The time estimate to $K=\delta$ still holds with
the same $\lambda,\nu$ since
$q=-X\log K\asymp\tau+h/\tau$ on the positive end
and $h\gtrsim F^{1+\epsilon}$.
We now bound the projected speed on average, as a
pointwise estimate can lose a negative power of an
intermediate determinant.

At the current point of this end set
\[
 M=j^R\left|V_0+\frac{V_0\log K}{q}X\right|.
\]
Then $|(P_\delta)_*W|=M\circ P_\delta$. We claim
\begin{equation}\label{e:last-two-speed}
    M\lesssim j^R d^{r-1/2-\epsilon}\sqrt B,\qquad
    qM\lesssim j^R d^{r-\epsilon}\tau^{-1}N .
\end{equation}
As before $|V_0\log j|\lesssim
d^{r-\epsilon}+|V_0\log d|$. Also
\[
 \begin{aligned}
 |V_0\log d|+|V_0\log\Delta|
      &\lesssim d^{r-1/2}\sqrt B(\tau+\sqrt h),\\
 |V_0\log\tau|&\lesssim
      d^{r-\epsilon}(1+h/\tau)\min(N,1/f).
 \end{aligned}
\]
Use \eqref{e:last-two-T} for the first and
the bound on $|\nabla\tau|$
for the second. This proves the first estimate in
\eqref{e:last-two-speed} since $f\sqrt h=\sqrt{d/B}$.
For the second simply use $d^r(\tau+h)N$ in the
first line instead.

Choose $0<\theta<1$ and put
\[
 z=-\lambda k/2,\quad b_*=1/2-2c,\quad e_*=1-(1+2c)z .
\]
The required strict inequalities are
\begin{equation}\label{e:last-two-exponents}
 z<1/2,\qquad b_*<\theta e_*,\qquad
 \theta<R-\nu,\qquad (2-\lambda)\theta<R(1-\lambda).
\end{equation}
To check them first take $\epsilon=0$.
Then $z=(2u-3)/(2(u^2-1))<1/2$ and $e_*>\max(0,b_*)$.
For $u>3/2$ use
\[
 \begin{aligned}
 (R-\nu)e_*-b_*&=
 \frac{2u^2(u-3)^2+6u^2-4u-7}
            {2u(u+2)(2u-1)(4u-1)}>0,\\
 R(1-\lambda)e_*-(2-\lambda)b_*&=
                    \frac{4u^2-10u+11}{2(2u+1)}>0 .
 \end{aligned}
\]
For $u\le3/2$ take $\theta$ sufficiently small.
Then take $\epsilon>0$ sufficiently small in either
case.

On $A_\delta=\{\tau>0,\ \delta<K<2\delta\}$ in
$\mathcal O$, using \eqref{e:last-orbit-volume} and
$\dd s=j\,\dd v$ along the orbits, we have
\[
 \begin{aligned}
 \int_\delta^{2\delta}\!\!\int_{\mathcal O}
       |(P_l)_*W|\,|m|\,\frac{\dd l}l
 &=\int_{A_\delta}M\frac qj\,|m|\\
 &\lesssim\left(\int_{A_\delta}M^{1/\theta}
                                      \frac qj\,|m|\right)^\theta .
 \end{aligned}
\]
Indeed $\int_{A_\delta}(q/j)|m|=(\log2)|m|(\mathcal O)$.
By \eqref{e:last-two-speed} the integrand on the
right is bounded by a constant times
\[
 \begin{aligned}
 &j^{R/\theta-1}d^{(r-1/2-\epsilon)/\theta+1/2} B^{(1/\theta-1)/2}\tau^{-1} N\\
 &\qquad=K^{R/\theta-1}
   \tau^{(1-\lambda)(R/\theta-1)-1}
   h^{1/2-z+\epsilon/(2\theta)}\\
 &\qquad\qquad{}\times B^{2c(1/\theta-z)+(3c-1)\epsilon/\theta}
   f^{e_*-b_*/\theta+(3c-1/2)\epsilon/\theta}N .
 \end{aligned}
\]
The powers of $\tau,h,B,f$ are positive by
\eqref{e:last-two-exponents}. Thus these factors times
$N$ are integrable by $d=Bf^2h$. We obtain a level
$l\in[\delta,2\delta]$ with
\[
              \int_{\mathcal O}|(P_l)_*W|\,|m|
                            \lesssim\delta^{R-\theta}.
\]

Almost every $W$ orbit is nonperiodic. Indeed by
volume preservation and Fatou's lemma, on almost
every orbit each bounded arc has projections of length
tending to zero along a subsequence. It suffices to
use integer time intervals. A periodic orbit with this
property, projected into a small $X$ flow box and
then onto its transverse plane, would give a simple
closed regular curve. Two points on it cannot have
the same transverse coordinates since $s$ is constant
on the original orbit and strictly increases along
each $X$ orbit. Its projected tangent is a positive
multiple of the projection of $\alpha_n\times\gamma$.
Each consecutive pair $\alpha_i,\alpha_{i+1}$ is
independent and annihilates $X$. Thus the projected
tangent deforms through nonzero vectors to the
projection of $\alpha\times\gamma$, which has winding
zero in the small box. This contradicts the turning
number of a simple closed plane curve.

Finally the mean projected length of an arc of time
$T_0$ is $O(T_0\delta^{R-\theta})$. Choose
$\delta=T_0^{-1/(\nu+R-\theta)}$.
Both this bound and the time to the level from the
fixed return disk are $O(T_0^\kappa)$ with
$\kappa=\nu/(\nu+R-\theta)<1/2$. For
$\kappa<\kappa'<1/2$, outside a set of initial
volume tending to zero the lifted displacement
between any two visits during this time is
$O(T_0^{\kappa'})$, by Markov's inequality.
The same period count thus bounds time in the
return box by $O(T_0^{2\kappa'})$ there.
Even allowing the full $T_0$ on the exceptional
set this contradicts volume preservation.
\end{proof}

\subsection{Regular vertices viewed from the final state}

The examples of Theorem~\ref{t:finite-spike-era}
have a regular vertex at every second step of an
inverse sequence. This spacing is optimal.

\begin{theorem}\label{t:inverse-spacing}
On $\TT^3$ start from a regular free vacuum coframe
at constant irrational angle, with integrable positive
row. Use either inverse sequence of
\eqref{e:inverse-moments}. Fix $l\ge2$ and take
sufficiently high finite order. If $D^{[l]}$ is
nowhere zero, then $D^{[l+1]}$ takes both signs on
some orbit of the common field $B$. The same holds
for $D^{[1]}$, possibly on another orbit.

There is a closed global section of $B$. Every
orbit meets the union of the intermediate determinant
zeros with bounded gaps in flow time.
\end{theorem}

\begin{proof}
Use the notation of \eqref{e:inverse-moments}, with
$\alpha$ the chosen contracting row and $\beta$
the positive row. Normalize the positive speed to
one in the volume of the coframe. Then $S^2=1/w$
and by the momentum along $B=\alpha\times\beta$,
\[
       A=J^a,\qquad a=\frac{w(w+2)}{2w+1},\qquad
       b=2w+3 .
\]
Indeed \eqref{e:angular-riccati} with reversed order
of the two rows gives the logarithmic derivative of
$A$ equal to $a\Div B$, also for $0<w<1$ with the
contracting rows interchanged.

\smallskip\noindent\emph{The section.}
Some intermediate determinant must vanish. Otherwise
the last two forward steps contradict
Theorem~\ref{t:last-two-reflections} since the
penultimate incident angle is $w+2$. Apply
Theorem~\ref{t:singular-era} from the regular vertex
at $l$ towards the final coframe. On the compact
invariant set of orbits missing the intermediate
zeros the transverse flow derivative would be
uniformly hyperbolic.

In fact the transverse derivatives in both directions
of time grow at most subexponentially. In the bundle
case of Theorem~\ref{t:terminal-flux} the Jacobian $J$
is bounded above and below by preservation of a smooth
volume. In the absence of compact leaves use the proof
of that theorem. The pullback of $\beta$ is
$J^{1-a}\beta$. On the cover write $\beta=h\,\dd t$
in the leaf coordinate. The endpoint of a lifted arc
of flow time $s$ starting in a fixed compact fundamental
domain can be brought back by a deck translation of
length $O(1+|s|)$. Its transverse derivative and the
reciprocal are $e^{o(|s|)}$ by the estimate preceding
\eqref{e:leaf-pairing}, and $h$ is bounded above
and below on the fundamental domain. Thus
$|\log J|=o(|s|)$ uniformly since $a\ne1$.
The triangular flow equations for $\alpha,\beta$
now give the asserted growth by integration.

Hence every orbit meets the intermediate zeros. By
the local constancy of the positive count on arcs
with regular ends in Theorem~\ref{t:singular-era},
compactness gives a uniform time bound. The circle
coordinate there can be taken with strictly positive
flow derivative by choosing the averaging interval
longer than this bound. A level after smooth
approximation gives the global section. In particular
Theorem~\ref{t:terminal-flux} excludes a weak sign
for $D^{[1]}$, since it cannot vanish identically.

\smallskip\noindent\emph{Finite rank on a half orbit.}
Neither $D^{[1]}$ nor $D^{[l+1]}$ can vanish throughout
a half orbit. For the first this follows from
\eqref{e:inverse-moments}. For the second suppose it
does. Apply \eqref{e:finite-rank-moments} at rank $l$.
By the determinant formula there and $|Z_l|\asymp1$,
\[
 J\asymp\left|\prod_\lambda (1-r\lambda)^{n_\lambda}
       \right|^\sigma,\qquad
 \sigma=\frac{b+2l-2}{l(2a+l-1)} .
\]
A finite endpoint of $r$ must be a pole since
$\dd r/\dd s=2S^2J$. At a pole of multiplicity $k$
the order of $Z_1=J^{2a} f_0$ would be
\[
             2ak\sigma-b-k+1<0 .
\]
Indeed this affine expression is negative both at
zero and at $l$, using $2a<b$. At an infinite end,
if $n_0=0$, the growth of $J$ like $|r|^{l\sigma}$
would give finite flow time since $l\sigma>1$.
If $n_0>0$, the polynomial term in
\eqref{e:finite-rank-moments} gives growth of
$|Z_1|$ like $|r|^{2a(l-n_0)\sigma+n_0-1}$.
The exponent is positive since $l\ge2$.
All cases are impossible.

For either determinant, if no orbit has both signs,
the open invariant sets of orbits encountering each
sign are disjoint and cover $\TT^3$. Hence one
sign holds globally by connectedness. This proves
the assertion for $D^{[1]}$.

\smallskip\noindent\emph{The shifted matrix.}
Suppose $D^{[l+1]}$ has one weak sign. On each orbit
form the three matrices
\[
        H=(f_{i+j}),\quad K=(f_{i+j+1}),\quad
        L=(f_{i+j+2}),\qquad 0\le i,j<l .
\]
The inertia of $K$ is intrinsic. Indeed the functions
$m_i=J^{2a+i}f_i$ are intrinsic by $m_0=Z_1$ and
\[
        Bm_i=(2a+i)(\Div B)m_i+2S^2(b+i)m_{i+1}.
\]
Thus $K$ is congruent to $(m_{i+j+1})$.
Writing $v$ for the last coordinate vector,
\[
 L=K H^{-1}K+q vv^t,\qquad
        q=\frac{\det(f_{i+j})_{0\le i,j\le l}}{\det H}
\]
by elimination. With $E=\diag((b+1)/2+i)_{0\le i<l}$
this gives
\[
 \partial_r K=EL+LE
      =E K H^{-1}K+K H^{-1}K E+(b+2l-1)q vv^t .
\]
Removing the first two terms by a time dependent
congruence gives a monotone matrix since $q$ has
fixed weak sign.

At a singular $K$ its first $l-1$ columns are
independent, being columns of $H$. Its kernel is
a line with nonzero last coordinate. Thus at a
singular time with $q\ne0$ there is strict crossing.
On a whole singular interval $q$ vanishes by the
same argument. Such an interval cannot contain a half
orbit. Consequently any singular time gives different
positive indices at two regular points on its orbit.
Indeed the ordered eigenvalues after congruence
are monotone, so the zero set of the eigenvalue
through zero is an interval, possibly a singleton.
This change of index persists on a neighbourhood,
impossible by recurrence on a dense set for $B$
by Theorem~\ref{t:terminal-flux}. Hence $K$ is
everywhere nonsingular.

By \eqref{e:orbit-shift} the row to be reflected
from $l$ towards $l+1$ is therefore independent
of $\beta$. Indeed the first transverse component
there uses the direction annihilated by $\beta$
in \eqref{e:inverse-moments}. The row annihilates
$B$, so after rescaling it is $\alpha+z\beta$
with $z$ smooth. Its twist has one weak sign and
is nonzero somewhere.

The rotation argument in Theorem~\ref{t:terminal-flux}
applies to this row. In fact its restriction to
every leaf of $\ker\beta$ agrees with $\alpha$,
so the rescaled closed forms on the leaves are
unchanged. For projection between leaves use a
transverse field on which $\beta$ is one and
$\alpha+z\beta$ vanishes. Then the wedge in
\eqref{e:leaf-pairing} has the sign of this new
twist, and in the bundle case the same sign gives
nonzero winding of the periods. Thus $B$ admits
no closed transverse surface, contradicting the
section already proved.
\end{proof}

\subsection{Realizing the optimal spacing}

The regular indices need not have constant parity.
In fact they can be specified independently on
the two inverse sequences.

\begin{proposition}\label{p:inverse-spacing}
On each of the two sequences choose an infinite
list starting at $2$ or $3$, with successive
differences $2$ or $3$. There is a single smooth
free vacuum coframe as in Theorem~\ref{t:inverse-spacing}
for which on each sequence precisely the listed positive
indices have nowhere vanishing determinant. At every
other positive index the determinant takes both signs.

For finite truncations one may take an analytic
coframe. Starting at a listed vertex on the first
sequence one obtains analytic vacuum data without
local Killing fields near the initial slice, with
the same final pair at every label.
\end{proposition}

\begin{proof}
For $b>3$ write $[b]_i=b\cdots(b+i-1)$ and
\[
           H_l(F)=\det\left(
              \frac{F^{(i+j)}}{[b]_{i+j}}
                            \right)_{0\le i,j<l}.
\]
We first find periodic analytic $F$ of mean zero for
which $H_2$ or $H_3$ is nowhere zero and every $H_i$ of smaller
positive order takes both signs. For $H_2$ use $\cos x$.

\smallskip\noindent\emph{Three steps.}
Start with $F_0=\cos x-\epsilon\cos 2x$ for small
$\epsilon>0$. Then $H_2(F_0)<0$ and $H_3(F_0)<0$
wherever $F_0\le0$. Indeed $H_3(\cos x)$ is $\cos x$
times a strictly positive linear combination of
$\cos^2x,\sin^2x$. At the two zeros of $F_0$,
\[
 b^2[b]_4 H_3(F_0)
     =\epsilon\left(-15+6\frac{b+3}{b+1}\right)
                      +O(\epsilon^2)<0 ,
\]
so the claim follows by simplicity. Choose $L$ so
that $F_0>0$ on $[-L,L]$ and $H_3(F_0)<0$ outside
$(-L,L)$ on the circle.

We change the second derivative on this interval.
For a large integer $N$ put $k=\pi(N+1)/L$,
$t=k(x+L)$. Take $Z(t)=-\cos t$ from $\pi$ to
$(2N+1)\pi$, $\sin^4(t/2)$ on the two remaining
intervals in $[0,2(N+1)\pi]$, and zero outside.
This gives a $C^3$ function. For a fixed large $A$
take the periodic primitive of mean zero satisfying
\[
         F_k''=F_0''+A(Z(t)-\overline Z),
\]
where $\overline Z$ is the circle average in $x$.
This average and $\|F_k-F_0\|_{C^1}$ are $O_A(k^{-1})$.

With primes on $Z$ denoting $t$ derivatives, the
terms of order $k^2$ in the difference
$[b]_2[b]_4(H_3(F_k)-H_3(F_0))$ are
\[
  Ak^2\left([b]_2H_2(F_0) Z''+
       A F_0\left(ZZ''-\frac{b+3}{b+2}(Z')^2\right)\right).
\]
On $[-L,L]$ the expression in the outer parentheses
is at most $-c(|Z''|+(Z')^2)$ for large enough $A$.
For the cosine part this is immediate. On the two
ends use log concavity of $\sin^4(t/2)$ where $Z''\ge0$,
and the positive lower bound for $Z$ where $Z''<0$.
The error is
$O_A(k(|Z'|+|Z''|)+|Z|+k^{-1})$ by expansion, and
$|Z|+|Z'|\lesssim |Z''|+(Z')^2$. Hence $H_3(F_k)<0$
everywhere for large $k$, since near the two ends
$H_3(F_0)$ was already strictly negative.
In the cosine part $H_2(F_k)$ takes both signs by
testing at $Z=\pm1$. Approximation by trigonometric
polynomials of mean zero preserves these conclusions.

\smallskip\noindent\emph{Adding either spacing.}
Suppose $H_l(F)$ is nowhere zero and choose $j=2$
or $3$. Use the corresponding example $G$ above
at parameter $b+2l$. Let $\psi$ be its periodic
primitive of order $2l$ and mean zero. Set
\[
        F_N=F+A[b]_{2l}N^{-2l}\psi(Nx).
\]
For $1\le i\le j$, using a superscript to indicate
the changed parameter, we have
\[
 \frac{H_{l+i}(F_N)}{A^i N^{i(i-1)}}=
     H_l(F)H_i^{(b+2l)}(G)(Nx)+O(A^{-1})+O_A(N^{-1}).
\]
Indeed multiply the last $i$ rows and columns by
$1,N^{-1},\ldots,N^{1-i}$ respectively. The perturbation
outside the last square block is $O_A(N^{-1})$, while
inside it gives $A$ times the new moment matrix.
Choose $A$ large, then $N$ large. All earlier strict
conditions persist and the new ones hold. The changes
can be arbitrarily small through order $2l-1$, allowing
smooth convergence for the infinite list by preserving
half of each strict margin in all subsequent steps.

Finally use the coframe of
Theorem~\ref{t:finite-spike-era} at the same $w,c$,
taking $\varphi=\varphi_1(x)+\varphi_2(z)$.
On the two inverse sequences the common derivatives
are up to sign $\partial_x$ and
$\partial_z-c\partial_y$. The first moments are
nonzero constant multiples of $\varphi_1''(x)$ and
$\varphi_2''(z)$ respectively. Thus the construction
applies independently at $b=2w+3$ and $b=2/w+3$ by
\eqref{e:inverse-moments}. For the finite assertion
take both functions analytic, continuing the lists
past the desired truncations. The same application
of Theorem~\ref{t:fixed-direction} and the intrinsic
rank test in Theorem~\ref{t:finite-spike-era} apply
at the chosen index $l$. Indeed the preceding minor
is nonzero somewhere by the sign witnesses. There
one may perturb the finite jet of $\varphi$ freely
by a small analytic change in all variables,
preserving the finitely many strict conditions.
\end{proof}
\section{A restriction on three passages near a torus fibration}
\label{s:near-terminal}

The last two reflections can both be regular on the whole
three-torus. We ask whether a third reflection, read backwards,
can use the remaining axis. This axis is normal to the final
contracting plane in the final frame. At a final state with
two translations it keeps zero twist. We show that small
perturbations at constant angle either preserve this zero or
produce both signs of twist.

\subsection{Coordinates on the final tori}

Use the normalization of \eqref{e:surface-momentum}. Choose the
second row for the first inverse reflection, interchanging
the two contracting rows if necessary. The velocities in
units of the positive speed are
\[
   (1,-a,-b),\qquad a=1+1/w,\qquad b=1+w,\qquad
   w>0,\quad w\ne1 .
\]
Take $w$ constant, and write $d=1+a$, $e=1+b$, $\rho=d/e$.
In the fibration of Theorem~\ref{t:terminal-flux}, with
circle coordinate $t$, the coframe is
\begin{equation}\label{e:near-final}
 \left(h\,\dd t,\ h^{-e/(e-d)}\lambda,\ h^{d/(e-d)}\eta\right),
 \qquad
 \binom{\lambda}{\eta}=A(t)(\dd y+v\,\dd t),\qquad y\in\TT^2 .
\end{equation}
Indeed the two rescaled rows restrict to a closed coframe
on each torus. Take $A(t)$ to be their period matrix in an
oriented transported basis. Their primitives, multiplied
by $A^{-1}$ and taken modulo the lattice, give the coordinates
$y$ since the local diffeomorphism has degree one. Use a
section as origin. Both $A$ and $y$ return after one turn
since the deck group is abelian.

Use volume $m=\dd t\wedge\lambda\wedge\eta$. Let $Z,E,F$
be dual to $\dd t,\lambda,\eta$, so $Z=\partial_t-v\cdot\partial_y$.
Write
\[
       \lie_Z\lambda=R\lambda+P\eta,\qquad
       \lie_Z\eta=Q\lambda-\rho R\eta .
\]
The last diagonal entry follows from the normal momentum
in \eqref{e:surface-momentum}, as the derivatives of $h$
cancel. The matrix of these derivatives of the forms is
$A'A^{-1}$ minus the matrix of $E,F$ derivatives of $Av$.
In particular the diagonal entries of $A'A^{-1}$ satisfy
the same linear relation by averaging. Thus with $v_0(t)$
the mean of $v$ on the fibre there is a unique potential
$\psi$ of mean zero on each fibre such that
\begin{equation}\label{e:near-potential}
            A(v-v_0)=
       \binom{F\psi/d}{-E\psi/e}.
\end{equation}
This follows by integrating the resulting closed one-form
of zero periods on each torus.

\begin{theorem}\label{t:near-terminal}
Fix a smooth final state \eqref{e:near-final} with
$\psi=0$. Suppose the first two inverse reflections,
in the second and third axes respectively, are regular
everywhere. In a $C^{12}$ neighbourhood of $(A,v_0,\psi)$
and for nearby constant $w$, the following alternatives hold.
Either $\psi=0$ and the remaining first row after the two
reflections has identically zero twist, or its twist takes
both signs on a single final torus. In fact in the normalization
\eqref{e:near-twist} below one has
\begin{equation}\label{e:near-sign}
   \|\psi\|_\infty\le C_*
         \sup_t\min_{\pm}\int_{\TT^2}(\pm\mathcal W)_+\,\dd y .
\end{equation}
\end{theorem}

Thus a third regular inverse step must return to the
second axis. The neighbourhood allows arbitrary positive
smooth $h$. For example one can use as reference $v_0=0$
and $A$ a rotation at any nonzero constant speed compatible
with the period.

\subsection{The remaining row}

All row lengths cancel in the changes of directions in
\eqref{e:row-reflection}. We can therefore work with
$\dd t,\lambda,\eta$. Define
\[
   c_0=\frac{2a}{3a-1},\qquad c_1=\frac{2a}{b+3a},
       \qquad c_2=\frac{2(b+2a)}{3b+8a-1}.
\]
The first twist is $P=W(\lambda)$, with $W$ taken in
volume $m$. Put $G=1/P$ and use a dot for $Z$. The new
directions from $\eta$ and $\dd t$ are respectively
\[
 \beta=\eta+q\lambda,\qquad \dd t+U\lambda,\qquad
 q=c_1(\dot G+2RG),\qquad U=-c_0 FG .
\]
Indeed $\dd\lambda=\dd t\wedge(R\lambda+P\eta)$, and
the derivative of $G$ contributes through
$\dd G\wedge\lambda/2$. Next put
\[
  Y=E-qF,\quad \Omega=qP-\rho R,\qquad
  K=W(\beta)=q^2P-(1+\rho)qR-Q-\dot q,\quad H=1/K .
\]
Thus
$\dd\beta=-(Fq)\lambda\wedge\beta+
\dd t\wedge(-K\lambda+\Omega\beta)$.
After the first reflection the two velocities on
$\dd t+U\lambda,\beta$ are $1-2a,-b-2a$.
Using \eqref{e:row-reflection} once more gives for
the remaining direction and its twist
\begin{equation}\label{e:near-twist}
 \begin{gathered}
 \omega=\dd t+U\lambda+J\beta,\qquad \mathcal W=W(\omega),\\
 J=c_2\big(YH-2H Fq-U(2H\Omega+\dot H)\big).
 \end{gathered}
\end{equation}
When $\psi=0$ all scalar coefficients depend only on
$t$, so $U=J=0$. By Theorem~\ref{t:last-two-reflections},
$P,K$ are nonzero and of the same sign at the reference
state. These properties persist in the neighbourhood.

\subsection{An estimate at the turning directions}

We prove Theorem~\ref{t:near-terminal}. Linearize
$\mathcal W$ in $\psi$ at zero, holding the nearby
$A,v_0,w$ fixed. Denote the linearization by $L$.
We claim
\begin{equation}\label{e:near-linear}
        \|\psi\|_\infty\le C\sup_t
                     \int_{\TT^2}|L\psi(t,y)|\,\dd y .
\end{equation}
Use Fourier series in $y$. On each interval of the
base translate the fibre coordinates to remove $v_0$.
This only changes Fourier coefficients by unit factors.
For a nonzero frequency $\xi$ write $f(t)$ for the
coefficient of $\psi$ and put
\[
     r=\xi(Y),\qquad s=\xi(F),\qquad l=\xi(E)=r+qs .
\]
Include $2\pi$ in the frequency. All unvaried coefficients
are evaluated at $\psi=0$. Differentiating the dual frame
gives
\[
       r'=-(R-qP)r+Ks,\qquad s'=-Pr-\Omega s .
\]
Both $r$ and $s$ have simple zeros. Indeed $Y,F$ are
periodic, each turning strictly in the plane by these
equations. Their zeros against $\xi$ are disjoint.

Here is the scalar equation for this mode. Use $\delta$
for the variation multiplied by $d$, dropping the factor
$i$ at each fibre derivative since every term in the
output has four such derivatives. From
\eqref{e:near-potential} and \eqref{e:near-twist},
\[
\begin{aligned}
 \delta P&=-s^2f,\qquad \delta R=-lsf,\qquad
 \delta Q=\rho l^2f,\qquad \delta G=G^2s^2f,\\
 \delta q&=c_1\big((\delta G)'+2R\delta G+2G\delta R\big),
                   \qquad \delta U=-c_0 s\delta G,\\
 \delta K&=q^2\delta P-(1+\rho)q\delta R-\delta Q
        +(2qP-(1+\rho)R)\delta q-(\delta q)',\\
 \delta H&=-H^2\delta K,\qquad
 \delta J=c_2\big(r\delta H-2Hs\delta q-
                            (2H\Omega+H')\delta U\big),\\
 d\,\widehat{L\psi}&=s\delta U-r\delta J .
\end{aligned}
\]
The variation of $Z$ has no effect on functions of $t$.
Set
\[
          T=Pr^2+Ks^2,\qquad \mathcal D=\frac{rs}{T}\partial_t .
\]
Then $|T|\asymp|\xi|^2$ and
\begin{equation}\label{e:near-ode}
 -\frac{d\,\widehat{L\psi}}{c_1c_2G^2H^2T^2}
              =\mathcal D^2 f+B\mathcal D f+C f .
\end{equation}
The coefficients extend continuously through the zeros with
\[
 (B,C)=
 \begin{cases}
 (-5,4+\rho/c_1)&s=0,\\
 (-3,c_0/(c_1c_2))&r=0 .
 \end{cases}
\]
For detail, near $s=0$ at unit frequency the coefficients
of $f',f$ in $(\delta q)'/c_1$ are
$-6Grs+O(s^2),4r^2+O(s)$. Near $r=0$ the leading
$f'$ term in $d\,\widehat{L\psi}$ is
$2c_1c_2HG^2rs^3 f'$. Subtracting the first derivative
in $\mathcal D^2$ uses $(rs/T)'=-1,1$ at the respective
zeros. This proves the displayed values.

Between consecutive zeros use time $\tau$ with
$\partial_\tau=\mathcal D$. It runs from $-\infty$ at
$r=0$ to $+\infty$ at $s=0$. At either end the two
characteristic roots have strictly positive real parts.
Consequently the evolution of the homogeneous first order
system for $(f,\partial_\tau f)$ from $\tau'$ to
$\tau\le\tau'$ is bounded by $C_*e^{-c_*(\tau'-\tau)}$.
Indeed the constant matrices at the ends have this bound
and variation of constants preserves it with reduced
exponent where the coefficients are sufficiently close.
The intervening time has bounded length, uniformly in
the frequency direction and nearby base data by the
uniform simple zeros and the formula for $\mathcal D$.
The solution is bounded at $+\infty$, so integration
backwards in \eqref{e:near-ode} gives
\[
        \|f\|_\infty\le C_*|\xi|^{-4}
                         \|\widehat{L\psi}\|_\infty .
\]
Summing over the nonzero frequencies proves
\eqref{e:near-linear}.

Finally the linear term has zero mean on every torus.
Its $L^1$ norm there is twice the integral of either sign
part. Since \eqref{e:near-twist} uses at most six derivatives
of $\psi$, Taylor expansion and interpolation give
\[
   \|\mathcal W-L\psi\|_\infty
   \le C'\|\psi\|_{C^6}^2
   \le C''\|\psi\|_\infty\|\psi\|_{C^{12}} .
\]
Using \eqref{e:near-linear} and absorbing this error
in a small neighbourhood proves \eqref{e:near-sign}.

\subsection{Arbitrarily many reflections in the two axes}

Near a rotating coframe one can postpone the test on the
remaining axis for any prescribed number of steps. Use
period $2\pi n$ in $t$, $n$ a positive integer, and the
reference matrix
\[
          A_\circ(t)=
           \begin{pmatrix}\cos t&\sin t\\-\sin t&\cos t\end{pmatrix}.
\]

\begin{theorem}\label{t:near-era}
Fix $N\ge3$, a constant $w$ as above and a smooth $v_0(t)$.
In a sufficiently small neighbourhood of $(A_\circ,v_0,0)$
in \eqref{e:near-final}--\eqref{e:near-potential}, at high
finite order and for nearby constant $w$, read $N$ inverse
reflections alternately in the two contracting axes of the
final frame. They are all regular. If the twist in the
remaining axis then has one weak sign on each final torus,
$\psi=0$ and that twist vanishes everywhere.
\end{theorem}

Here the regularity and neighbourhood can depend on $N$.
Taking a common neighbourhood for the shorter lists as
well, a regular history read backwards through $N+1$ steps
must use just these two axes. Theorem~\ref{t:last-two-reflections}
treats the second step. Either initial choice of contracting
axis is covered by a quarter turn in the reference matrix.

\medskip\noindent\emph{Alternating rows.}
Start with $\omega_{-1}=-\eta$, $\omega_0=\lambda$ and
$\gamma_0=\dd t$. At step $j\ge0$ reflect $\omega_j$,
using directions normalized so that
$\omega_{j-1}\wedge\omega_j=\lambda\wedge\eta$.
They all annihilate $Z$ except the remaining row
$\gamma_j$, normalized by $\gamma_j(Z)=1$. Put
\[
\begin{gathered}
  \iota_{V_j}(\lambda\wedge\eta)=-\omega_j,\quad V_jt=0,\qquad
  P_j=W(\omega_j),\qquad G_j=1/P_j,\qquad D_Z=\Div_m Z,\\
  \lie_Z\omega_j=R_j\omega_j-P_j\omega_{j-1},\qquad
  \dd_y\omega_j=\chi_j\lambda\wedge\eta
                                      \quad\text{on fibres}.
\end{gathered}
\]
Thus $V_{-1}=E$, $V_0=F$, $P_{-1}=-Q$, $R_0=R$.
The three velocities in the order
$\omega_j,\omega_{j-1},\gamma_j$ divided by $a+b$ are
$-\zeta_j,\zeta_j-1,-\zeta_j(\zeta_j-1)$, with
$\zeta_j=j+1/b$, by induction. Set
\[
            b_j=\frac{2\zeta_j}{2\zeta_j+1},\qquad
            a_j=\frac{2}{\zeta_j+2}.
\]
In this notation \eqref{e:row-reflection} gives
\begin{equation}\label{e:near-rows}
\begin{gathered}
 \omega_{j+1}=q_j\omega_j-\omega_{j-1},\qquad
                 q_j=b_j(\dot G_j+2R_jG_j),\\
 R_{j+1}=D_Z-R_j+P_jq_j,\qquad
 \chi_{j+1}=q_j\chi_j-\chi_{j-1}-V_jq_j,\\
 P_{j+1}=P_{j-1}+q_j(D_Z-2R_j)+P_jq_j^2-\dot q_j .
\end{gathered}
\end{equation}
The last three identities follow by differentiating the
first one. The other change is
\begin{equation}\label{e:near-third}
\begin{aligned}
 \gamma_{j+1}&=\gamma_j+U_j\omega_j,\\
 U_j&=a_j\big(2G_j\chi_j-V_jG_j-2\gamma_j(V_{j-1})
                         +(q_j/b_j)\gamma_j(V_j)\big).
\end{aligned}
\end{equation}
Indeed the curl of $\omega_j$ in volume $m$ is
$\chi_j Z-P_j V_{j-1}+R_j V_j$. At the reference coframe
all $P_j=1$ and $q_j=R_j=\chi_j=U_j=0$. This proves
regularity nearby. At $\psi=0$ one still has $\chi_j=U_j=0$.

Let $L_N$ be the linearization of $W(\gamma_N)$ in $\psi$
at zero, again fixing $A,v_0,w$. As above use coordinates
moving with $v_0$ and suppress $i$ in the fibre derivatives.
The function $f$ of a single frequency now has a boundary
condition $f(t+2\pi n)=z f(t)$ with $|z|=1$. Put
\[
 s_j=\xi(V_j),\qquad g_j=\delta G_j,\qquad
             \mathcal L f=d\,\widehat{L_N\psi}
                        =\sum_{j=0}^{N-1}s_j\delta U_j .
\]
The right hand side is homogeneous of degree four in $\xi$.
In fact the variations of the horizontal coefficients
$G_j,R_j,q_j$ have degree two and those of $\chi_j,U_j$
degree three. In the analysis of $\mathcal L$ take $|\xi|=1$.

\medskip\noindent\emph{The kernel for a rotation.}
We first show that at $A_\circ$ a sufficiently differentiable
solution of $\mathcal L f=0$ vanishes for every $z$.
Translate $t$ so that $s_{-1}=\cos t$, $s_0=-\sin t$.
Here $s_{j+1}=-s_{j-1}$. Linearizing
\eqref{e:near-rows} gives
\begin{equation}\label{e:near-rotation}
\begin{aligned}
 g_{j+1}&=g_{j-1}+(\delta q_j)',&
 \delta q_j&=b_j(2\delta R_j+g_j'),\\
 \delta R_{j+1}&=\delta D_Z-\delta R_j+\delta q_j,&
 \delta\chi_{j+1}&=-\delta\chi_{j-1}-s_j\delta q_j ,
\end{aligned}
\end{equation}
where $g_{-1}=\rho s_{-1}^2 f$, $g_0=s_0^2 f$,
$\delta D_Z=(1-\rho)\delta R_0$ and
$\delta R_0=-s_{-1}s_0 f$.

The coefficients of $\mathcal L$ are trigonometric polynomials
of degree at most four. Its order is $p=2N-2$ and the leading
coefficient is a nonzero constant times $s_0^2s_{N-1}^2$.
All complex zeros of this coefficient are real. They are
regular singular points. Indeed for $j\ge1$ in $g_j$ at derivative order
$2j$ the coefficient is a multiple of $s_0^2$, and at order
$2j-1$ it is divisible by $s_0$. The same holds at orders
$2j+1,2j$ for $\delta q_j$ by \eqref{e:near-rotation}.
In the last summand the two highest order contributions are
constant multiples of $s_{N-1}^2g_{N-1}$ and
$s_{N-1}s_{N-2}\delta q_{N-2}$. The remaining terms are
linear combinations with smooth coefficients of the earlier
$g_j$ and $\delta q_j$, $j\le N-2$ and $j\le N-3$
respectively. This gives a pole of order at most $k$ after
division at derivative order $p-k$, also when the leading
zero has order four.

For clarity, finite regularity suffices for analytic
continuation at these points. With $x$ the signed distance
coordinate from a zero, the vector
$B=(f,xf',\ldots,x^{p-1}f^{(p-1)})$ satisfies
$x B'=M(x)B$ with analytic matrix. Take a Taylor jet of
order larger than $\sup\|M\|+1$ locally. It extends to
a convergent solution series, since the continuation
uses $(jI-M(0))^{-1}$ of norm $O(1/j)$ on the convolution
of the previous coefficients with those of $M-M(0)$.
A geometric majorant suffices. The difference with $B$
vanishes by integration from near zero, as the growth
from $y$ to $x$ on either side, $0<|y|<|x|$, is at most
$(|x|/|y|)^{\sup\|M\|}$. Thus $f$ extends to the whole
complex plane. Outside a horizontal strip the divided
coefficients are bounded since the leading term has
degree four in both directions. Integration on vertical
lines gives at most exponential growth in the imaginary
direction, uniformly over a period. Shifting the Fourier
integrals after removing the phase $z$ proves that $f$
is a finite sum of real frequencies.

Suppose this sum is nonempty. By conjugation take its
highest frequency $\ell\ge0$ and normalize the coefficient
to one. We compute the term of frequency $\ell+4$ in
$\mathcal L f$. For each variation of fibre degree $k$
take the coefficient at $\ell+k$ multiplied by $2^k$.
In this calculation $s_j$ contributes $v_j=i^{j+1}$.
Write $\sigma=\ell+2$ and let $i z_j$ denote the
coefficient just specified for $\delta q_j$. Then
\[
   N_j=\frac{(-1)^j}{\sigma+2}\sum_{l<j,\ l\ge0}z_l,
   \qquad
   Y_j=\left(1+\frac1{2\zeta_j}\right)N_{j+1}
              -\left(1-\frac1{2\zeta_j}\right)N_j
\]
satisfy
\[
   N_0=0,\qquad Y_0=1,\qquad
   Y_{j+1}=Y_j+(\sigma^2-4)N_{j+1}+(-1)^j(\rho-1).
\]
Indeed $z_0=-b_0(\sigma+2)$ and
\eqref{e:near-rotation} gives
\[
 z_{j+1}/b_{j+1}=(\sigma+2)(\rho-1)
         -\sigma^2\sum_{l=0}^j z_l
                   +\left(1-\frac1{2\zeta_j}\right)z_j .
\]
Consequently $Y_j>0$ and $N_{j+1}>0$ by induction,
since the alternating sum added to $1$ gives $1$ or $\rho$.
Thus $\sgn z_j=(-1)^{j+1}$.

Write $l_j=z_{j-1}+z_{j-3}+\cdots$ down to index zero
or one, and $e_j=-1$ for even $j$, $\rho$ for odd $j$.
By \eqref{e:near-rotation} the coefficients for
$g_j,\delta\chi_j$ are $e_j-\sigma l_j,-v_j l_j$.
The coefficient for $s_j(2\delta\chi_j-s_jg_j)$ is
therefore
\[
                    B_j=-v_j^2(e_j-(\sigma-2)l_j)<0 .
\]
Let $S_j$ sum the coefficients for $s_k\delta U_k$
over $k=j,j-2,\ldots$ and put $S_{-1}=S_{-2}=0$.
In \eqref{e:near-third} the contribution from
$s_j\delta(\gamma_j(V_{j-1}))$ is $S_{j-2}$, since
$\omega_{j-2l}(V_{j-1})=(-1)^l$ and the opposite parity
gives zero. Hence
\[
          S_j=(1-2a_j) S_{j-2}+a_j B_j<0 ,
\]
using $1-2a_j>0$ for $j\ge2$. This contradicts
$S_{N-1}+S_{N-2}=0$, proving the kernel assertion.

\medskip\noindent\emph{Uniformity when the zeros separate.}
For $A$ near $A_\circ$ a zero of order four in the last
argument may split. We estimate the first and last changes
separately. For a sufficiently large fixed integer $k$
we claim
\begin{equation}\label{e:near-uniform}
       \|f\|_\infty\le C\|\mathcal L f\|_{C^k}
\end{equation}
uniformly for unit frequencies, arbitrary $|z|=1$ and
sufficiently close base data, using sufficiently many
derivatives of $A$.

We use an elementary estimate near a simple turning
direction. Let $\mathcal B$ be a second order operator
of the form $x^2\partial_x^2+c(x)x\partial_x+d_0(x)$
near zero, up to a nonvanishing smooth factor. For
$r$ larger than the real parts of the roots of
$l(l-1)+c(0)l+d_0(0)$,
\begin{equation}\label{e:near-euler}
 \|u\|_{C^r}+\|x u'\|_{C^r}+\|x^2 u''\|_{C^r}
     \le C\big(\|\mathcal B u\|_{C^r}+\|u\|_{C^{r-1}}\big).
\end{equation}
Indeed differentiate $r$ times. The equation for
$u^{(r)}$ has the two roots shifted by $-r$ and its
forcing is bounded by the right hand side. In time
$\log|x|$ integrate from $-\infty$ on either side, as
in \eqref{e:near-ode} with the direction of integration
reversed. This bounds $u^{(r)},x u^{(r+1)}$ and then
$x^2u^{(r+2)}$. All estimates are uniform under small
smooth changes of the coefficients. Away from the zeros
one uses the ordinary interior estimate, obtained by
solving for $u''$ and interpolating the lower derivatives.

Put $J=N-2$, $r_j=k+2(J-j)$ for $1\le j\le J$. Choose
$k$ so large that the preceding kernel assertion applies
in $C^{r_1-1}$. If \eqref{e:near-uniform} fails, take a
sequence tending to the reference data and normalize by
\[
       \|f\|_{C^{r_1}}+\|g_1\|_{C^{r_1}}=1,\qquad
                  \|\mathcal L f\|_{C^k}\longrightarrow0 .
\]
Pass to convergent frequencies and phases. Then $f\to0$
in $C^{r_1-1}$ by compactness and the kernel assertion.

For the first change, $g_1=\delta H$ is an operator on
$f$ of the form in \eqref{e:near-euler} at each zero of
$s_0$, with $x$ measured from that zero. The polynomial
is $l(l-1)+6l+4+\rho/c_1$ by the calculation preceding
\eqref{e:near-ode}. Consequently $s_0 f'$ and $s_0^2 f''$
are bounded in $C^{r_1}$. In particular $g_0$ is bounded
in $C^{r_1+2}$ and $\delta R_0,\delta D_Z,\delta q_0$ in
$C^{r_1+1}$.

The intermediate changes gain two derivatives on reversal.
More explicitly, \eqref{e:near-rows} gives
\begin{equation}\label{e:near-interior}
   g_{j+1}=G_{j+1}^2 b_j g_j''+\mathcal E_j,\qquad
               1\le j\le J.
\end{equation}
The remainder $\mathcal E_j$ is linear in
$g_j$, $g_j'$, $g_{j-1}$, $\delta R_j$, $(\delta R_j)'$
and $\delta D_Z$, with smooth bounded coefficients.
Thus for $1\le j\le J$, $g_j,\delta U_j$ are bounded
in $C^{r_j}$, $\delta R_j,\delta\chi_j$ in $C^{r_j+1}$
and $\delta q_j$ in $C^{r_j-1}$ by induction. In
particular $\mathcal E_j\to0$ in $C^{r_{j+1}}$ for
$j<J$. Here and below a loss of one derivative from
a uniform bound gives convergence to zero by compactness,
since all expressions are linear in $f$ and its derivatives.

For the last change we show
\[
             \mathcal L f=\mathcal B_*g_J+o_{C^k}(1).
\]
With $s=s_{J+1}$, the operator has the form
\begin{align*}
 \mathcal B_*g={}&-a_{J+1} b_J G_{J+1}^2s^2 g''
   +\big(-2a_{J+1}b_JG_{J+1}s_J s+O(s^2)\big)g'\\
   &+\big(-a_J s_J^2+O(s)\big)g ,
\end{align*}
where the $O$ terms have smooth bounded quotients.
Indeed in $s\delta U_{J+1}$ the two differentiated
terms come from $-s g_{J+1}$ and
$2G_{J+1}\delta\chi_{J+1}$ inside \eqref{e:near-third},
using $\delta\chi_{J+1}=-s_J\delta q_J+o_{C^k}(1)$.
The term independent of $s$ comes from $s_J\delta U_J$.
In the remainder $s^2\mathcal E_J$ only
$s^2(\delta R_J)'$ requires care. Differentiating
$R_J=D_Z-R_{J-1}+P_{J-1}q_{J-1}$ and substituting
for $(\delta q_{J-1})'$ from the last line of
\eqref{e:near-rows} leaves a multiple of $g_J$ and
terms tending to zero in $C^k$ if $J>1$. If $J=1$ the
additional terms involving $(\delta R_0)',(\delta D_Z)'$
and $g_{-1}$ are bounded in $C^k$ and converge to zero
there away from $s_0=0$, by the first change. Their
products with $s^2$ tend to zero everywhere in $C^k$,
since $s=s_2$ tends to $-s_0$ and all lower derivatives
of these terms tend to zero. This proves the formula.

At $s=0$ we have $s'=-P_{J+1}s_J\ne0$ by duality.
Thus the polynomial of \eqref{e:near-euler} here is
\[
                 l(l-1)-2l+\frac{a_J}{a_{J+1} b_J}.
\]
Its roots have real parts less than three. Applying the
estimate gives $g_J\to0$ in $C^k$. Now
\eqref{e:near-interior} gives successively
$g_j\to0$ in $C^{r_j}$ down to $j=1$, and the first
change gives $f\to0$ in $C^{r_1}$. This contradicts the
normalization and proves \eqref{e:near-uniform}.

\medskip\noindent\emph{The sign test.}
Denote the actual twist by $\mathcal W_N=W(\gamma_N)$
and take $p_0$ large enough to include all derivatives of
$\psi$ used in this expression. If $\mathcal W_N$ has
one weak sign on each torus, the zero mean of $L_N\psi$
and Taylor expansion give
\[
   \|\widehat{L_N\psi}\|_\infty
                \le C\|\psi\|_{C^{p_0}}^2 .
\]
The $C^{3k}$ norm in $t$ of the same coefficient in the
translated coordinates is at most
$C\|\psi\|_{C^{p_0+3k}}$, independently of the frequency.
Interpolate between these estimates, apply
\eqref{e:near-uniform} with the factor $|\xi|^{-4}$
restored and sum. This yields
\[
 \|\psi\|_\infty
   \le C\|\psi\|_{C^{p_0}}^{4/3}\|\psi\|_{C^{p_0+3k}}^{1/3}
   \le C'\|\psi\|_\infty
             \|\psi\|_{C^{4p_0}}^{1/3}\|\psi\|_{C^{p_0+3k}}^{1/3}.
\]
Taking the neighbourhood small completes the proof of
Theorem~\ref{t:near-era}.

\subsection{A common zero set after a change of axis}

A sign change forces a zero of one determinant. Alternating
steps can pass through such a zero if the common exterior
field crosses it, as in Theorem~\ref{t:finite-spike-era}.
Near the rotating final tori this mechanism leaves common
zeros at the end of every such list.

\begin{theorem}\label{t:near-common}
Fix $k\ge2$. Use the reference data of
Theorem~\ref{t:near-era} and take a sufficiently small
neighbourhood at high finite order, still at nearby
constant angle. Read two inverse reflections in the
two contracting axes of the final frame, then $k$
alternating inverse reflections starting in the
remaining axis, with either choice of partner. For
the signed determinants at the last two steps,
\[
              \mathcal H^1\{D_{k+1}=D_{k+2}=0\}>0 .
\]
\end{theorem}

We need a quantitative consequence of the moment
calculation in \eqref{e:variable-moments}. Use rising
products $[b]_i=b(b+1)\cdots(b+i-1)$.

\begin{lemma}\label{l:near-rank}
Fix $m\ge1$ and let $b$ range in a compact subinterval
of $(1,\infty)$. Put
\[
      h_i=h^{(i)}/[b]_i,\qquad
      H_j(h)=\det(h_{p+q})_{0\le p,q<j}.
\]
There are $M,C$ with the following property for all
sufficiently small $\epsilon>0$. On an interval of
length between one and $\epsilon^{-1}$ suppose
$\|h\|_{C^{3m}}\le1$ and at $M$ ordered points $h$
has alternating signs with modulus at least $\epsilon$.
Then at some point $|H_j(h)|\ge\epsilon^C$
simultaneously for $1\le j\le m$.
\end{lemma}

\begin{proof}
Take $M$ to exceed by two the zero bound following
\eqref{e:finite-rank-moments} for ranks up to $m$.
That proof uses only $b>0$. Argue along a sequence
$\epsilon\to0$ violating the conclusion with $C\to\infty$.
Call a quantity polynomially bounded if it is
$O(\epsilon^{-A})$ for some fixed $A$ and write
$O(\epsilon^\infty)$ for a bound by every positive power.

First, after subselection, every $H_j$ separately has
modulus at least a fixed power of $\epsilon$ somewhere.
Otherwise take $l<m$ with this property for $H_l$ and
$H_{l+1}=O(\epsilon^\infty)$ uniformly. Here $l\ge1$.
Put the origin at the chosen point. Use
$\Lambda(x^i)=h_i$ and the monic polynomial $q$ of
degree $l$ orthogonal to lower powers. Write $a$ for
its coefficient at degree $l-1$ and $B=(h_{i+j})_{i,j<l}$,
with indices starting at zero. Then
\begin{equation}\label{e:near-companion}
\begin{gathered}
 (\log |H_l|)'=-(b+2l-2)a,\\
 q'+x^2\partial_x q-lxq+aq
     =-(b+2l-1)\frac{H_{l+1}}{H_l} B^{-1}e_{l-1}.
\end{gathered}
\end{equation}
Read the right side as a vector of coefficients through
degree $l-1$. Indeed with $S$ multiplication by $x$
modulo $q$, $BS=(h_{i+j+1})$. Taking the trace of
$B^{-1}B'$ gives the first identity since
$h_i'=(b+i)h_{i+1}$. Differentiating the orthogonality
relations gives the second, using
$\Lambda(x^l q)=H_{l+1}/H_l$.

On the interval about the origin with $|H_l|\ge\epsilon^D$,
for fixed large $D$, the second right side is
$O(\epsilon^\infty)$. Put $Q=|H_l|^{-1/(b+2l-2)}q$.
In interval coordinate $s$ we get
\[
 Q(s,x)=Q_*(s,x)+O(\epsilon^\infty),\qquad
 Q_*(s,x)=(1+sx)^l Q(0,x/(1+sx)).
\]
Indeed the evolution on polynomials given by
$lx-x^2\partial_x$ is polynomial in time.
The coefficients of $Q_*$ are polynomially bounded
independently of $D$. Thus for $D$ sufficiently large
the leading coefficient of $Q$ precludes an endpoint
with $|H_l|=\epsilon^D$. We have the formula throughout.
The leading coefficient of $Q_*$ is also bounded away
from zero since $H_l$ is bounded. Its monic normalization
$q_*$ therefore agrees with $q$ up to $O(\epsilon^\infty)$.

The system $h_i'=(b+i)h_{i+1}$ for $0\le i<l$ closes
using $\Lambda(q)=0$. With $q_*$ in place of $q$ its
solution is \eqref{e:variable-moments}, with constant
$b$. We check that the evolution costs at most a power
of $\epsilon^{-1}$ in both directions. Write $S_0=S(0)$.
The determinant of $I-sS_0$ is the ratio of the leading
coefficients of $Q_*(s)$ and $Q_*(0)$, so the matrix
and its inverse are polynomially bounded. On polynomials
of degree below $l$ the moment formula uses
\[
        P\mapsto (1-sx)^{l-1}P(x/(1-sx))
\]
followed by multiplication modulo $q(0)$ by
$(1-sx)^{-b-l+1}$. The first change and its inverse
are polynomial in $s$. Triangularize $S_0$ unitarily.
The second change solves the triangular system with
matrix $(b+l-1)S_0(I-sS_0)^{-1}$. Its diagonal factors
$(1-s\lambda)^{-b-l+1}$ and their inverses have
polynomial bounds in modulus. Successive integration
gives the same bounds on the whole evolution.
Variation of constants now gives an error
$O(\epsilon^\infty)$ in replacing $h$ by a function
of \eqref{e:finite-rank-moments}. Its alternating signs
contradict the choice of $M$.

Start next on a subinterval of length at least a power
of $\epsilon$ with $|H_m|$ bounded below by such a power,
using the derivative bound. Successively retain smaller
such intervals for $H_1,\ldots,H_{m-1}$. Indeed if
$H_1=O(\epsilon^\infty)$ on the current interval,
interpolation makes the first column for $H_m$ this
small. If $|H_l|$ has the required lower bound there
and $H_{l+1}=O(\epsilon^\infty)$, set $r_i=\Lambda(x^i q)$.
Then $r_l=H_{l+1}/H_l$ and
\[
       r_i'=(b+i+l)r_{i+1}-a r_i+O(\epsilon^\infty)
                    \qquad(l\le i<m-1)
\]
by \eqref{e:near-companion}. These small errors and
$r_l$ remain $O(\epsilon^\infty)$ through $m-l$ derivatives
by interpolation on the rescaled interval, since all
required quotients have polynomial bounds through one
more derivative. Hence $r_i=O(\epsilon^\infty)$ for
$i<m$, contradicting invertibility with polynomial bounds
for the matrix of $H_m$, applied to the padded monic $q$.
Thus after subselection each new lower bound holds
somewhere and hence on a further interval by the derivative
bound. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:near-common}]
Put $f=\mathcal W$ from \eqref{e:near-twist}. The common
field of the last $k$ reflections, up to a nonzero
factor, is
\[
              X=V_j-\gamma_2(V_j)Z,\qquad j=1\ \text{or}\ 2 .
\]
Indeed it annihilates $\gamma_2$ and $\omega_j$ at the
second vertex. Let $K_*=\{D_{k+1}=D_{k+2}=0\}$.
Let $\bar X$ denote the field at $\psi=0$, with the
current $A,v_0,w$. It is horizontal and depends only
on $t$, close in $C^1$ to a unit vector rotating at
speed one. On an interval $I$ write
$E(I)=\|\psi\|_{C^p(I\times\TT^2)}$, taking $p$ large
depending on $k$ and using the whole circle when $I$
is omitted. The formulas above give
\begin{equation}\label{e:near-perturb}
         \|X-\bar X\|_{C^{3k}(I)}+\|f\|_{C^{3k}(I)}\le C E(I) .
\end{equation}

Write $\mu<0,\nu$ for the two velocities in order
$\gamma_2,\omega_j$, $\delta=-\mu-\nu>0$ and
$b_*=1-2\mu/\delta>1$. For $1\le l<k$ the zero sets
of $D_{2+l}$ are given by functions
\begin{equation}\label{e:near-minors}
     \Delta_l=(4\mu)^{-l}(2\delta)^{-l(l-1)}
                    H_l(f)+O_{C^1}(E(I)^{l+1}),
\end{equation}
where $H_l$ uses $b_*$ and differentiation by $X$.
Indeed we can take the two rows in the normalizations
above, since changing their lengths multiplies the
determinants by nonzero factors by \eqref{e:row-reflection}
and continuation. Pull back along $X$ to the initial
transverse plane in the initial basis as in
\eqref{e:inverse-moments}. In \eqref{e:hankel} we then
have $A=J=1$ initially and $X f_0=J f/A^2$ along the
orbit since $\iota_X m=\gamma_2\wedge\omega_j$.
At $\psi=0$, $A=J=1$ along the orbit as well, since
$\gamma_2=\dd t$ and $\Div_m X=0$. Thus with
$\partial_r=X/(2\delta J)$, $\rho=2-b_*$ in that
recursion,
\[
   (-1)^i f_{i+1}=\frac{X^i f}{4\mu(2\delta)^i[b_*]_i}
                         +O_{C^1}(E(I)^2)
\]
at the initial point, since the quadratic terms have
bounded coefficients. Taking determinants proves
\eqref{e:near-minors}.

\smallskip\noindent\emph{A horizontal homology class.}
Suppose $\mathcal H^1(K_*)=0$. In the complement of
$K_*$ the union $\mathcal Z$ of the zero sets in
\eqref{e:near-minors} has the intersection class of
Corollary~\ref{c:era-local}. Its value on loops depends only on
their class in the whole torus. Indeed a piecewise
smooth homotopy between two loops can be translated
by an arbitrarily small vector to miss $K_*$. The
forbidden translations have measure zero, since the
$r$ neighbourhood of the homotopy image has volume
$O(r)$ and we can cover $K_*$ by balls of arbitrarily
small sum of radii. The ends can be joined back by
the short translations. The same argument applies
to concatenations and every class has a representative
in the complement. We thus obtain an integral covector
$\ell$ since the fundamental group is abelian.

Choose $\theta>0$ with $5\theta(1+C)<1/4$ for the
exponent $C$ in Lemma~\ref{l:near-rank} with $m=k-1$
and $b=b_*$. Write $e_0=E(I)>0$ and $R=e_0^{4\theta}$.
Suppose on a fibre with margin $2R$ in $I$ there are
two points of opposite signs of $f$, both with modulus
at least $e_0^{1+3\theta}$. The values retain these
signs and at least half the size on balls of radius
$R$ by \eqref{e:near-perturb}. We construct a loop with
horizontal homology class pairing positively with $\ell$.

Within $R/10$ in the base there
is a fibre on which the $\bar X$ flow has period at most
$C/R$ and comes within $R/10$ of every point of that
fibre. In fact use the larger velocity component as
denominator for the slope. Approximate by an odd
numerator over a power of two between $C_0/R$ and
$2C_0/R$. The slope derivative is bounded away from
zero and the parallel lifts of the rational circle
have spacing at most $R/C_0$. Take $C_0$ large.
Follow an $X$ trajectory for $M+2$ such periods, with
$M$ from the lemma. Its deviation from the rational
trajectory on the cover is $O(e_0/R^2)=o(e_0^{1/4})$.
Indeed the vertical displacement is $O(e_0/R)$,
and one more integration gives the claim by
\eqref{e:near-perturb}. We may perturb the starting
point slightly to miss $K_*$ on this entire trajectory.
The union of the backward images of $K_*$ over a bounded
time interval has measure zero by the same covering
argument.

Apply Lemma~\ref{l:near-rank} to $h=f/(C_1 e_0)$ on
the first $M$ periods, with $C_1$ large and
$\epsilon=e_0^{5\theta}$. Every full period visits
both balls and the total length in time is at most
$\epsilon^{-1}$. At the resulting point all $|\Delta_l|$
are bounded below by $c e_0^{l+5\theta C}$ by
\eqref{e:near-minors}. Their derivatives are
$O(e_0^l)$, so a ball of radius $e_0^{1/4}$ misses
$\mathcal Z$. Starting here, follow $X$ for one
period and close in that ball. This loop has the
horizontal class of the rational trajectory. It meets
$\mathcal Z$ since $f$ changes sign, and all intersections
count positively.

Put $a_*=\|\psi\|_\infty>0$, since otherwise $K_*$
is the whole torus. By \eqref{e:near-sign} there is
a fibre with both signs of $f$ of magnitude at least
$c a_*$ at two points. Taking the order of the
neighbourhood sufficiently large gives
$E\le C a_*^{1-\theta}$ by interpolation. The loop
construction thus applies with $I$ the whole circle,
and $\ell$ has nonzero horizontal part $\ell_H$.

\smallskip\noindent\emph{The opposite directions.}
There is a base interval $I_0$ of length $3\pi/4$ on
which $\ell_H(\bar X)<-|\ell_H|/4$. We claim that for
$I'\subset I\subset I_0$ with margin $h_0>0$,
\begin{equation}\label{e:near-opposite}
       \|f\|_{C^0(I')}\le C h_0^{-1} E(I)^{1+\theta}.
\end{equation}
Use $e_0,R$ as above. If $2R\ge h_0$ the bound follows
from \eqref{e:near-perturb}. Otherwise a value of modulus
at least $C_2 e_0^{1+\theta}$ in $I'$ would give an
integral of that sign part at least $2 e_0^{1+3\theta}$
on the fibre, by the gradient bound for $C_2$ large.
The mean of $f$ is $O(e_0^2)$ there since $L\psi$ has
zero mean. Hence the two signs are available for the
same construction. But now the rational trajectory
pairs negatively with $\ell$, proving \eqref{e:near-opposite}.

\smallskip\noindent\emph{Local inversion.}
Let $I''\subset I'$ have margin $h_0$ and length at
least $2\pi/3$. We show that for the operator $L$ of
\eqref{e:near-linear} and some fixed $M$,
\begin{equation}\label{e:near-local}
 \|\widehat\psi\|_{C^0(I'')}\le
          C h_0^{-M}|\xi|^{-4}\|\widehat{L\psi}\|_{C^2(I')}
                         \qquad(\xi\ne0).
\end{equation}
As before translate the fibre coordinates to remove
$v_0$. At the reference rotation the consecutive zeros
of $r,s$ in \eqref{e:near-ode} are $\pi/2$ apart.
Hence for all frequencies there is at least one zero
in $I''$, uniformly for nearby base data.

At an $s$ zero the two roots of the polynomial in
\eqref{e:near-euler} have negative real parts. At an
$r$ zero the polynomial is
$l(l-1)-2l+c_0/(c_1c_2)$ with
\[
       \frac{c_0}{c_1c_2}
          =\frac{(2\zeta_0+1)(\zeta_0+3)}
                  {2\zeta_0(\zeta_0+2)}>2
                 \qquad (0<\zeta_0<1).
\]
Thus in both cases the real parts are below two and
neither zero nor one is a root. The value and first
derivative at the zero are bounded by the $C^1$ norm
of the forcing by evaluating the equation and its
derivative there. Consequently \eqref{e:near-euler}
at order two bounds the solution in $C^2$ near the
zero by the $C^2$ norm of the forcing alone. Indeed
the $C^1$ term is bounded by the two initial values
and a small multiple of the $C^2$ norm on a short
interval. The estimate from time $-\infty$ holds
on either side even if the interval is shortened.
Apply this at every zero in $I'$. On the intervening
parts and up to the ends of $I''$ the time required
in \eqref{e:near-ode} is at most $C(1+|\log h_0|)$
from one of these neighbourhoods, by simplicity of the
zeros. Integration in either direction proves
\eqref{e:near-local}.

Finally \eqref{e:near-opposite} and the quadratic Taylor
error give
$\|\widehat{L\psi}\|_{C^0(I')}\le C h_0^{-1} E(I)^{1+\theta}$.
The same coefficients are bounded in $C^q$ for $q$
as large as needed by taking a high finite order.
Interpolate to order two, sum \eqref{e:near-local}
and interpolate $\psi$ to order $p$ using its bound
in $C^q$. Choose $q$ with
$(1+\theta)(1-2/q)(1-p/q)>1+\theta/2$.
Increasing $M$ gives
\[
                    E(I'')\le C h_0^{-M} E(I)^{1+\theta/2}.
\]
Iterate on concentric intervals decreasing from $I_0$
to length $2\pi/3$ with margins proportional to $2^{-j}$.
For small initial $E$ the bounds tend to zero, as seen
by taking logarithms and summing
$\sum_{j\ge0}(1+j)(1+\theta/2)^{-j}$. Hence $\psi$ vanishes
throughout a slab and so $K_*$ contains that slab.
This contradiction proves the theorem.
\end{proof}

\readingpart{Spatial structure near a final Kasner state}
\addtocontents{toc}{\protect\newpage}
\contentspart{Kasner limits, winding and closed orbits}
\section{Return along the slow direction near a flat Kasner point}
\label{s:taub-ends}

We apply Theorem~\ref{t:gowdy-ends} to the full vacuum equations.
The slow direction of a nearly flat Kasner solution may wind
around the initial surface many times. Its limiting direction
in the initial labels has a return map at any closed orbit.
We show that this return map must preserve a real line to
first order. A pair of nonreal multipliers can therefore force
departure from the flat Kasner regime.

Use the Fermi frame and harmonic time of
Section~\ref{s:equations}, with initial lapse one. Set
$W_T=(\diag(0,0,-1),0,0)$ and use the rotation
\eqref{e:common-rotation} with $\iota=3$ throughout. Use
$X=X_3$, $X_a$ for $a=1,2$, the arrays $\mathcal L_j$ of
\eqref{e:layers}, and $c,d$ of \eqref{e:areas}. The exit
test in this section is
\begin{equation}\label{e:flat-exit-test}
                \sup |W-W_T|_{D,1}\ge\delta .
\end{equation}
It concerns the scaled second fundamental form, frame,
lapse derivatives and their first optical derivatives.

\begin{theorem}\label{t:taub-ends}
There are an absolute integer $b$ and $\delta>0$ with the
following property on a closed initial surface. Fix bounds
for the $C^1$ norms of the initial frame and inverse in
centred charts of fixed positive radius about every point.
Let $0<\sigma<\delta/10$. For sufficiently small $\eta>0$
depending on these bounds and $\sigma$, suppose initially
\begin{equation}\label{e:flat-entry-test}
 \begin{gathered}
 |W-W_T|_{D,1}<\delta,\qquad |W-W_T|_{D,b}\le1,\qquad
              2\sigma<c\pm d<4\sigma,\\
                    |\mathcal L_j|\le\eta^2\quad(1\le j\le5).
 \end{gathered}
\end{equation}
Take sufficiently high finite Sobolev regularity. Either
\eqref{e:flat-exit-test} occurs in finite time or there
are $C^1$ functions $w_a^*$ with
$|w^*|_{D,1}\le\eta^{9/10}$ such that the vector field
\[
           Y_*=X(0)+w_a^* X_a(0)
\]
has only real multipliers at every closed orbit. In the
second case the lines of $X(t)$ converge to those of
$Y_*$ in the initial labels.
\end{theorem}

There is also a tidal measurement of the departure. At
simple spectrum let $\kappa_1>\kappa_2>\kappa_3$ denote
the principal values of $K_{\rm g}$ and $E_i$ the electric
Weyl components along their unit axes. Use the sign
$E=\Ric_\gamma+(\tr K_{\rm g})K_{\rm g}-K_{\rm g}^2$.
Normalize the difference of the two transverse readings
by the contraction rates of transverse area and volume,
\begin{equation}\label{e:flat-tidal}
             \mathcal T=\frac{E_2-E_1}
                {(\kappa_1+\kappa_2)(\kappa_1+\kappa_2+\kappa_3)} .
\end{equation}

\begin{corollary}\label{c:taub-ends}
On $\TT^3$ there are nonempty relatively open sets of
vacuum data in high finite Sobolev order satisfying
\eqref{e:flat-entry-test} where every solution reaches
\eqref{e:flat-exit-test}. The initial value of the left
side can be arbitrarily small. Before this exit,
$\mathcal T$ falls below its initial minimum by a fixed
positive fraction, independent of the initial proximity
to the flat point. One may require absence of local
spacetime Killing fields at every initial point.
\end{corollary}

\subsection{Transverse decay up to the first exit}

The duration is unrestricted. We assume only
$|W-W_T|_{D,1}<\delta$ in the evolution before exit.
Write $S_j=\sup|\mathcal L_j|$ and put
\[
  \nu_j=1+(j-1)/10,\qquad
  (\rho_1,\ldots,\rho_5)=(0.8,1.3,1.6,1.9,2.2).
\]
We prove, by improving the bounds on any interval of
validity,
\begin{equation}\label{e:flat-decays}
 \begin{gathered}
 S_j\le\eta^{\nu_j}e^{-\rho_j t},\qquad
 |O-I|_{D,1}\le\delta,\qquad
 \sigma\le c\pm d\le5\sigma,\qquad \cG(k)\ge0 .
 \end{gathered}
\end{equation}
The last bound holds strictly at entry since the third
diagonal entry in the moving frame is $c$, the first block
is close to the identity and $|v|\le\eta^2$. Constants
until the improvement may depend on the chart bounds.
Choose $b$ sufficiently large first and then $\delta$
sufficiently small.

Let $d_t$ be distance in the optical metric
$\gamma_{\rm o}=N^{-2}\gamma$. For any fixed centre $p$ use
\[
 \omega_p=N^{-2}\exp(-a d_t(p,\cdot)),\qquad
             \omega_p\mu=\exp(-a d_t(p,\cdot))\dd\Vol_{\gamma_{\rm o}}
\]
with small fixed $a>0$. This measure has bounded mass.
The optical sectional curvatures are $O(\delta)$ by the
brackets and their first derivatives. Hence radial Jacobi
fields with initial data $(0,1)$ have norm at most
$r e^{C\sqrt\delta r}$ at distance $r$ by integration,
and we take $C\sqrt\delta<a/4$. Distances are nondecreasing
by $\cG(k)\ge0$. Thus
\[
 (\log\omega_p)'\le 2+C\delta,\qquad
        |D\log\omega_p|\le a+C\delta
\]
almost everywhere. Lipschitz weights suffice in the
integrations by parts below.

Here are the local comparisons used with this measure.
For a small radius $r$ the optical ball at $p$ has weighted
mass at least $C^{-1}r^3e^{-C\delta t}$. Also, with
$\|\cdot\|_p$ denoting $L^2(\omega_p\mu)$,
\begin{equation}\label{e:flat-local}
      |f(p)|\le C e^{C\delta t}\big\| |f|_{D,2}\big\|_p .
\end{equation}
Indeed $X_a'=-P_{ab}X_b$ with $P=I+O(\delta)$ in
\eqref{e:transverse}, while $X'=-cX-2v_a X_a$.
In the initial metric $X_a=O(e^{-(1-C\delta)t})$ and
$e^{\int_0^t c}X$ differs from $X(0)$ by $O(\delta)$.
In an initial chart normalized at $p$ take a transverse
disk of radius
$r e^{-(1+C\delta)t}$ through $p$, then flow it along
$X(t)$ for parameters of modulus at most $r$. This is
injective for small $r$ since the axial coordinate is
strictly increasing and $|X(t)|_{\gamma(0)}\le1$.
The map from a box of side comparable to $r$ has bounded
first derivatives into $\gamma_{\rm o}$, by
$\gamma_{\rm o}(t)\le e^{2(1+C\delta)t}\gamma(0)$ and
$|\nabla^{\rm o} X|=O(\delta)$. Its volume Jacobian is
at least $C^{-1}e^{-C\delta t}$ by the disk scale, the
axial component of $X$, $N^{-2}\ge e^{2(1-C\delta)t}$
and bounded optical divergence along the flow. This proves
the mass bound after a fixed change of radius. On a box
of fixed size apply $W^{1,2}\subset L^6$ to $f,Df$ and
then $W^{1,6}\subset C^0$ to $f$ to get \eqref{e:flat-local}.

We first allow growth at high order. For $F=W-W_T$,
\begin{equation}\label{e:flat-high}
       \big\| |F|_{D,b}\big\|_p\le C e^{2.5t},\qquad
       |D^i(W,O)|\le C e^{4it/(b-2)}
                     \quad(1\le i\le b-2).
\end{equation}
To check the first inequality commute all words through
order $b$ into \eqref{e:sym}. The action of $-\cG(k)$
on each slot is nonpositive. The constant reaction costs
at most $\sqrt2$ by Section~\ref{s:all-frequencies}, and
the weight and divergence cost $1+C(a+\delta)$. All
other terms are products of two derivatives of $F$ of
total order at most $b$, counting order zero. Their
norms are bounded by
$C_b\delta(\delta+\||F|_{D,b}\|_p)$.
Indeed, writing $M_i$ for the weighted $L^{2b/i}$ norm
of $D^iF$, $M_0=\sup |F|$, integration of one letter by
parts gives
\[
 M_i^2\le C_b M_{i-1}(M_{i+1}+M_i)\qquad(1\le i<b).
\]
Only the bounded weighted divergence and mass enter.
The resulting interpolation
$M_i\le C_b M_0^{1-i/b}(M_0+M_b)^{i/b}$ follows by the
weighted maximum argument of Section~\ref{s:damping}.
H\"older now gives the product bound. Choose $a$, then
$\delta$, to obtain the first estimate.

By \eqref{e:flat-local} the suprema through order $b-2$
are bounded by $C e^{3t}$. Interpolation in supremum norm
uses the same adjacent-order inequalities, now from
$\sup|D_i f|^2\le4\sup|f|\sup|D_i^2 f|$ along complete
integral curves. This gives \eqref{e:flat-high} for $W$
with 3 in place of 4. For $O$ differentiate
\eqref{e:common-rotation}. The linearization in $O$ at
the flat point has nonpositive rates in the coordinates
of Lemma~\ref{l:transverse}. Thus the cost on the highest
order is $C\delta$ apart from forcing by the same order
of $W$. All remaining products have lower orders adding
to at most $i$. Induction, with $C\delta<1/(b-2)$, gives
the stated bound.

In particular $|\mathcal L_j|_{D,b-10}\le C e^{5t}$.
Interpolating with \eqref{e:flat-decays}, we may use
\begin{equation}\label{e:flat-interpolation}
  |\mathcal L_j|_{D,24}\le C
       \eta^{\nu_j-0.01} e^{-(\rho_j-0.01)t}
\end{equation}
by taking $b$ large enough. In products of total transverse
order $j\le5$ involving at least two positive orders and
at most one extra full derivative on each, this gives the
bound
\[
                 B_j=C\eta^{\nu_j+0.75}e^{-(\rho_j+0.24)t}.
\]

Use the equations in the proof of
Lemma~\ref{l:transverse} before taking external derivatives.
We specify how little coefficient control is needed at
this order. The rows with principal part are $X_\perp^j W$,
with original symmetric principal matrices, constant reaction
$\cB_0-jI$, and errors bounded by
$C\delta|\mathcal L_j|+B_j$. The other rows have the
triangular constant terms of that proof with rates at
most $-j$ and the same error bound. Indeed
\eqref{e:comm-plane} either retains a transverse letter
or replaces it by a first order factor and one full
derivative. When all transverse letters fall on this
factor the coefficient uses just $D(W,O)$. Splitting
the letters between positive orders gives the products
estimated above. Thus only first derivatives of the
coefficients need be small.

At $j=5$ take the ordinary symmetric energy with weight
$\omega_p$, giving successively small positive weights
to the later transport rows. For its square root $E_5$,
\[
 E_5'\le-2.5 E_5+C B_5,\qquad
              E_5\le C\eta^{\nu_5+0.4} e^{-2.4t},
\]
since $5-\sqrt2-1>2.5$.

For $1\le j<5$ use a one dimensional energy. Given any
final time $T$ in the interval, solve
\begin{equation}\label{e:flat-tilt}
 w_T'=(H-lI)w_T+2v,\qquad w_T(T)=0,\qquad
                   Y_T=X+(w_T)_aX_a .
\end{equation}
Here $l=K_{33}$ is close to $-1$. Thus $w_T=O(\delta)$
and $Y_T'=-cY_T$ exactly. On the line covering any orbit
of $Y_T$ let $s$ be flow parameter at the current time,
zero at a fixed label. Its measure satisfies
$(\dd s)'=c\,\dd s$ at fixed labels and $|s|$ is
nondecreasing. Use weight $e^{-a|s|}\dd s$.
In the principal part write
\[
 D_i=O_{3i}Y_T+(O_{bi}-(w_T)_b O_{3i})X_b .
\]
The transverse term is bounded by $C S_{j+1}$. For the
first term rotate the positive matrix commuting with the
third principal matrix in Section~\ref{s:all-frequencies}
to the direction $(O_{3i})$. Its time and $s$ derivatives
are $O(\delta)$ and it makes the upper reaction bound
apart from $-jI$ as small as desired. With the same
triangular choice of weights the integral square root
satisfies
\[
 E_j'\le-(j-0.05)E_j+C(S_{j+1}+B_j),\qquad
 E_j(T)\le C\eta^{\nu_j+0.08}e^{-(\rho_j+0.1)T}.
\]
The constants are independent of the line and $T$.

Recover pointwise bounds at any chosen centre at time $T$.
Use radius $r=\eta^{0.03}e^{-0.03T}$ in the line or ball.
The value is bounded by
\[
 C e^{C\delta T} r^{-q/2} E_j(T)
                 +Cr\sup |D\mathcal L_j(T)|,
 \qquad q=1\ \text{or}\ 3
\]
respectively. By \eqref{e:flat-interpolation} both bounds
improve the first of \eqref{e:flat-decays}. For the second,
integrate $|v|_{D,1}$ in \eqref{e:common-rotation},
using again nonpositivity on the derivative slot.
By \eqref{e:area-wave} the quantities $c\pm d$ satisfy
\[
       (\partial_t\pm X)(c\pm d)=\mp d(c\pm d)+\mathcal R_2 .
\]
At a joint minimum the displayed reaction is nonnegative,
at a joint maximum nonpositive. By \eqref{e:R2} the time
integral of the error is less than $\sigma/2$ for small
$\eta$. This improves the last two bounds, using
$|v|^2\ll\sigma$. Continuation up to the test follows
from Section~\ref{s:local} and \eqref{e:flat-high}.
In particular if the test never holds, all the bounds
apply for $t\ge0$.

\subsection{A metric on the transverse quotient}

Suppose henceforth that the test never holds. Let $T$ tend
to infinity in \eqref{e:flat-tilt} and denote the limits by
$w,Y$. The limits exist in $C^1$ on compact time intervals.
In fact the backward integral for $w$ gives
$|w|\le C\eta e^{-0.8t}$. For $D w$ the symmetric part
of the forward coefficient is bounded below by $-C\delta$
since $H-lI$ is close to $I$ and $\cG(k)$ acts on the
derivative slot. The forcing is bounded by
$C(|w|+|Dv|)$, so \eqref{e:flat-interpolation} gives
\[
                |Dw|\le C\eta^{0.99} e^{-0.78t}
\]
and dominated convergence in the backward integral.
Set $w^*=w(0)$, so $Y=e^{-\int_0^t c}Y_*$. Since
$X_a$ contract faster than this factor, the lines of
$X(t)$ converge to those of $Y_*$.

We detail the regularity along $Y$, as high transverse
derivatives of $w$ are unnecessary. For any word of
length $i\le16$ in $\partial_t,Y$ the bounds on the
following entries after applying the word are
\begin{equation}\label{e:flat-words}
 \begin{array}{c|c}
 (W,O),D(W,O)& C e^{0.001(i+1)t}\\
 \mathcal L_j,\ D\mathcal L_j & C e^{-(\rho_j-0.05)t}\\
 w,\ Dw & C e^{-(0.76-0.005i)t}.
 \end{array}
\end{equation}
For clarity, first use $Y_T,w_T$. For the first two
rows with $D$ in place of $Y_T$ these estimates follow
from \eqref{e:flat-high}, \eqref{e:flat-interpolation} and
the equations. Each time derivative adds at most one full
derivative in a product. The equations for the arrays
preserve total transverse order, counting the terms
$\cA_W(D)$ as one full derivative. Use the zero order
bounds on $W,O$. To pass to $Y_T$ by induction, derivatives
on its coefficients use only lower words on $w_T,O$.
For the last row commute $Y_T^i$ into the two backward
equations using $[\partial_t,Y_T]=-cY_T$. The additional
diagonal is $-ic$. A coefficient differentiated $r$ times
costs at most $C e^{0.001(r+1)t}$ and multiplies a word
shorter by $r$. The terms with $Y_T^i Dv$ use the second
row. This proves the last bound by backward integration,
and time derivatives follow by substitution. On compact
time intervals the flows at time zero converge in $C^1$.
Along these parametrized lines the bounds give compactness
through order 15, since $Y_T$ is the initial generator
times $e^{-\int_0^t c}$. Thus we may use
\eqref{e:flat-words} through order 15 in the limit.

Write $\Upsilon$ for the rotated physical coframe. The
two rows
\[
          \Theta_a=\Upsilon_a-w_a\Upsilon_3
\]
annihilate $Y$ and satisfy $\Theta'=H\Theta$ exactly by
\eqref{e:flat-tilt}. On the line covering a closed orbit
of $Y_*$ take two vectors $E_1,E_2$ modulo $Y_*$, transported
by the derivative of its flow and oriented so that
$\mu(E_1,E_2,Y_*)>0$. With $s$ the flow parameter of $Y_*$
put
\[
 \dd y=\mu(E_1,E_2,Y_*)\dd s,\qquad
 T=(\Theta_a(E_b)),\qquad A=\det T .
\]
Here $T$ henceforth denotes a matrix. The coframe
determinant gives $A=\mu(E_1,E_2,Y)$, so $Y=A\partial_y$.
Since $[Y,E_a]$ vanishes modulo $Y$,
\[
 T_t=HT,\qquad YT=\bar{\mathsf V}T,\qquad
 \bar{\mathsf V}_{ba}=\mathsf V_{ba}
  +(w\cdot\alpha_\perp)\delta_{ba}+X_a w_b-\zeta_a w_b
                   +w_h(r_{ahb}-Z_{ah}w_b).
\]
Here $r_{12b}=r_b=-r_{21b}$ with zero diagonal.
Indeed evaluate $\lie_Y\Theta_b$ on $X_a$ using
$\Theta_b(X_a)=N\delta_{ba}$. Define
$\bar{\mathsf R},\bar{\mathsf K},\bar d$ from
$\bar{\mathsf V}$ as in \eqref{e:areas}. Then
$A_t=-cA$ and $A_y=\bar d$. By \eqref{e:flat-words}
the change in $\mathsf V$ is $O(e^{-0.6t})$ through
14 words.

Put $B=A^{-1/2}T$, $G=B^tB$ and $C_Z=G^{-1}ZG$ for
a derivative $Z$. We have
\[
 B_t=-\mathsf P B,\qquad
 YB=(-\bar{\mathsf R}+\bar{\mathsf K})B,\qquad
 C_t=-2B^{-1}\mathsf P B,\quad C_Y=-2B^{-1}\bar{\mathsf R}B ,
\]
where $C_t$ denotes the current for $\partial_t$.
Consequently \eqref{e:area-wave} gives
\begin{equation}\label{e:flat-area-errors}
 \begin{aligned}
 c_t+Y\bar d+\bar d^2&=e,\\
 \partial_t C_t-Y C_Y-\bar d C_Y&=B^{-1}F B ,
 \end{aligned}
\end{equation}
with $e,F=O(e^{-0.5t})$ through 12 words in
$\partial_t,Y$. Indeed the second left side conjugated
by $B$ is $-2$ times
$\mathsf P_t-Y\bar{\mathsf R}
+[\bar{\mathsf K},\bar{\mathsf R}]-\bar d\bar{\mathsf R}$.
The change from $X$ to $Y$ costs $w_a X_a$ and the original
errors contain a second order factor or two first order
ones by the proof of Lemma~\ref{l:currents}.
We will also need
\begin{equation}\label{e:flat-area-constraint}
 c_t-lc=\tfrac12(|\mathsf P|^2+|\bar{\mathsf R}|^2)
       -\alpha_3\bar d-\tfrac14(c^2+\bar d^2)+O(e^{-0.5t}).
\end{equation}
In fact the curvature contractions in that proof give
$N^2\Scal_\gamma=-2Xd+2\alpha_3d-3d^2/2-|\mathsf R|^2+
\mathcal R_2$. Equate this to
$|\mathsf P|^2+2lc-c^2/2+2|v|^2$ and eliminate $Xd$
by \eqref{e:area-wave}.

\subsection{Comparison all the way to the endpoint}

Work on any compact arc of the covering line. Use
\[
 \tau=-\log A,\qquad
 \dd\xi=(c+\epsilon)\dd y-A\bar d\,\dd t,\qquad
                    \epsilon(t,y)=\int_t^\infty e(s,y)\dd s .
\]
The form is closed by \eqref{e:flat-area-errors}. The
correction is $O(e^{-0.45t})$ through ten words in
$\partial_t,Y$. Indeed under the integral
$Y(t)=(A(t)/A(s))Y(s)$, with ratio at most
$e^{5\sigma(s-t)}$. Its logarithmic derivative by $Y(t)$
is $\bar d(t)-(A(t)/A(s))\bar d(s)$. At order $i$ this
costs at most $C e^{5i\sigma(s-t)+0.002i s}$ by
\eqref{e:flat-words}. Time differentiation first uses
$\epsilon_t=-e$.

For $\partial=e^{-\tau}\partial_\xi$,
\begin{equation}\label{e:flat-areal}
 \partial_t=c\partial_\tau-\bar d\partial,\qquad
 Y=-\bar d\partial_\tau+(c+\epsilon)\partial .
\end{equation}
At late times the determinant is comparable to $\sigma^2$
and $|\bar d|/c\le1-\kappa$ for an absolute $\kappa>0$.
There is a limit $\xi_\infty(y)$ and
\begin{equation}\label{e:flat-terminal-cone}
           |\xi(t,y)-\xi_\infty(y)|\le(1-\kappa)e^{-\tau}
\end{equation}
by integration using $A_t=-cA$. On each fixed $\tau$
the derivative of $\xi$ in $y$ is
$c+\epsilon-\bar d^2/c$, comparable to $\sigma$.
Thus a fixed strip about any interior limiting label
is covered for all large $\tau$.

Read the upper half plane coordinates $(P,Q)$ from
$G=S^tS$ where
\[
           S=\begin{pmatrix}
                 e^{P/2}&e^{P/2}Q\\0&e^{-P/2}
             \end{pmatrix}.
\]
Use $\mathcal U=(P_\tau,e^P Q_\tau,\partial P,e^P\partial Q)$.
Then
\begin{equation}\label{e:flat-gowdy-errors}
 \begin{gathered}
 |\mathcal U|\le C\delta/\sigma,\qquad
 |\partial^j\mathcal U|\le C_\sigma e^{0.003j\tau/\sigma}
                                     \quad (1\le j\le7),\\
 \mathcal U_\tau=M\partial\mathcal U+f(\mathcal U)+R,\qquad
 |\partial^jR|\le C_\sigma e^{-0.06\tau/\sigma}
                                     \quad (0\le j\le7).
 \end{gathered}
\end{equation}
Here $M,f$ are the constant principal matrix and polynomial
of the Gowdy equations of Section~\ref{s:reductions}.
The constant in the first bound is absolute. The other
constants can depend also on the arc and solution.

To verify these rates, $S C_Z S^{-1}$ has top row
$(ZP,e^P ZQ)$ and is symmetric of trace zero. Also
$B S^{-1}$ is orthogonal. Thus the first bound follows
from \eqref{e:flat-areal} and
$|\mathsf P|+|\bar{\mathsf R}|\le C\delta$. Derivatives
of the orthogonal matrix use
$ZB\,B^{-1},ZS\,S^{-1}$, the latter linear in that top
row. Successive differentiations of \eqref{e:flat-areal}
and its inverse therefore cost at most
$C_\sigma e^{0.003jt}$ at order $j$ by \eqref{e:flat-words}.
Indeed a positive order $i$ on $c,\bar d,\mathsf P$,
$\bar{\mathsf R},\bar{\mathsf K}$ costs at most
$C e^{0.001(i+1)t}$ and order zero is bounded.
Here $t\le(\tau+C)/\sigma$.
Substitute \eqref{e:flat-areal} into the second equation
of \eqref{e:flat-area-errors}. The terms without $\epsilon$
or its derivatives are
\[
   (c^2-\bar d^2)(\partial_\tau C_{\partial_\tau}
                  -\partial C_\partial)+e C_{\partial_\tau},
\]
using $\bar d_t=-Yc-c\bar d$. All other terms contain
$\epsilon$ or one of its derivatives times currents or
their first derivatives with bounded coefficients.
Conjugate by $S$ and divide by $c^2-\bar d^2$. The resulting
error through seven derivatives is $O_\sigma(e^{-0.35t})$,
which suffices since $\tau\le5\sigma t+C$. Reading the
top row gives the first two scalar equations with this
error. The last two are identities.

There is an exact $C^6$ Gowdy solution on a smaller strip
whose four readings differ from $\mathcal U$ by an
exponentially decaying error and whose hyperbolic distance
from $(P,Q)$ tends uniformly to zero. For a proof, solve
backwards from the given values at $\tau=T$ with $R=0$.
Start at a sufficiently large lower time $\tau_0$ and
allow a spatial margin $e^{-\tau_0}-e^{-\tau}$ on either
side of the smaller strip at time $\tau$. This includes
the dependence intervals for backward evolution. For the
difference $Z$ of the four readings we claim
\[
     |\partial^j Z|\le C_\sigma e^{-\mu_j\tau/\sigma},
           \qquad \mu_j=0.05-0.004j,\qquad 0\le j\le7 .
\]
Use the two pairs of null combinations in the proof of
Theorem~\ref{t:gowdy-ends}. With $|Z|\le1$ the backward
growth bound on order $j$ is $C(1+j+\delta/\sigma)$
including the commutator $[\partial_\tau,\partial]=-\partial$.
Choose $\delta$ so this is below $0.01/\sigma$.
Equation \eqref{e:flat-gowdy-errors} now gives the claim
by integration and induction. Indeed a factor
$\partial^i\mathcal U$ with $i>0$ costs $0.003i$ in
the exponent while the difference at order $j-i$ gains
$0.004i$. This also closes the order zero assumption and
gives continuation to $\tau_0$ independently of $T$.
Integrate the first two readings for the potentials from
their given final values. The definitions of the last two
readings propagate by their equations. The differences in
$P$ and in $Q$ multiplied by $e^P$ decay exponentially,
the latter by another backward integration with growth
coefficient at most $C\delta/\sigma$. Compactness on
bounded strips as $T\to\infty$ proves the assertion.

If the speed of the exact solution at $\xi_\infty(y)$
were at most one, the cone estimates of
Theorem~\ref{t:gowdy-ends} and \eqref{e:flat-terminal-cone}
would bound $|\mathcal U|$ there along the fixed label $y$
by two eventually. Thus $|\mathsf P|+|\bar{\mathsf R}|
\le C\sigma$ by \eqref{e:flat-areal}. Equation
\eqref{e:flat-area-constraint} would give $c_t<-\sigma/2$
eventually, impossible. Hence the speed is above one
on the entire smaller interval of limiting labels.
Theorem~\ref{t:gowdy-ends} gives a common endpoint,
shared by the original metric since the hyperbolic
distance tends to zero. These endpoints agree on
overlapping arcs.

At the end of one circuit the transported transverse basis
has changed by the linear return map $D_*$ on the quotient.
Accordingly $G$ changes to $D_*^t G D_*/\det D_*$.
The common endpoint is the projective limit of $G$,
represented by a rank one positive form. Its kernel is
therefore invariant under $D_*$. This proves
Theorem~\ref{t:taub-ends}.

\subsection{A drop in the transverse tidal difference}

We give extra entry conditions under which any first
exit in \eqref{e:flat-exit-test} requires the claimed
drop. Put $c_0=3\sigma$, $r_0=\sqrt{2c_0}$, $\alpha=\alpha_3$
and take a small absolute $\theta>0$. Require
\begin{equation}\label{e:flat-tidal-entry}
 \begin{aligned}
 &\left|c/c_0-1\right|+|d|/c_0+|l+1|+|\alpha|+|\mathsf K|
        +\left||\mathsf P|/r_0-1\right|+|\mathsf R|/r_0
          \le\theta^2,\\
 &|X^j(\mathsf P,\mathsf R)|\le r_0\quad(j=1,2),\qquad
                   \mathcal T\ge (1-\theta^2)2/\sqrt{c_0}.
 \end{aligned}
\end{equation}
Take $\sigma$ sufficiently small after $\theta$ and
$\eta$ sufficiently small after $\sigma$.
Suppose $\mathcal T$ stays above
$(1-\theta)2/\sqrt{c_0}$ up to the exit. We will keep
the spectrum simple and the denominator positive.

Write $u_\pm=c\pm d$, $A_\pm=\mathsf P\pm\mathsf R$.
In this calculation errors $e_*$, possibly different at
each occurrence, are bounded by $C\eta e^{-t}$ through
three optical derivatives. This is available for the
errors in \eqref{e:area-wave} by
\eqref{e:flat-interpolation}. The same minimum and maximum
argument as before keeps $u_\pm/c_0=1+O(\theta^2)$.
Moreover $B_\pm=A_\pm/u_\mp$ satisfy
\[
 (\partial_t\mp\nabla_x)B_\pm
       =-\tfrac12 u_\pm(B_\pm-B_\mp)
           +O(\eta e^{-t}/\sigma)(1+|B_\pm|).
\]
The connection is skew, so the joint maximum bound gives
\begin{equation}\label{e:flat-shear-bound}
                    |A_\pm|\le r_0(1+C\theta^2).
\end{equation}

For use also with derivatives we record the remaining
scalar equations. The two constraints and the $33$ and
lapse equations give
\begin{equation}\label{e:flat-lapse-pair}
\begin{aligned}
 Xc&=\alpha c-ld-cd/2+\mathsf P:\mathsf R+e_*,\\
 Xd&=\alpha d-lc+(c^2-3d^2)/4
                  -(|\mathsf P|^2+|\mathsf R|^2)/2+e_*,\\
 (\partial_t\mp X)q_\pm
    &=-\tfrac12(3c\mp d)q_\pm+\tfrac12 u_\pm q_\mp+u_\mp\\
    &\qquad +(c^2\pm2cd-d^2)/4-|A_\pm|^2/2+|\mathsf R|^2+e_*,
                    \qquad q_\pm=l+1\pm\alpha .
\end{aligned}
\end{equation}
Indeed the longitudinal momentum uses
$\mathsf S:H=\mathsf P:\mathsf R-cd/2$ and the other
constraint is the scalar contraction above. Substitute
both in $l'=X\alpha+Xd-\alpha d+|\mathsf S|^2+e_*$
and $\alpha'=X(l-c)-c\alpha+e_*$.
In particular \eqref{e:flat-shear-bound} gives
$q_\pm\ge-C\theta^2$ by the minimum principle, since
the diagonal damping exceeds the coupling by $u_\mp$.

Let $s=|\mathsf P|/r_0$ and suppose $s\ge1-\epsilon$
with $\theta\ll\epsilon\ll1$. By
\eqref{e:flat-shear-bound},
$|\mathsf R|\le C\sqrt\epsilon\,r_0$ and
$|A_\pm|\ge(1-C\epsilon)r_0$. The maximum principle in
\eqref{e:flat-lapse-pair} gives $|q_\pm|\le C\epsilon$.
For $\mathcal E=N^2\operatorname{tf}E_{\perp\perp}$ the
trace free part of the transverse electric block,
\[
                 \mathcal E=\mathsf P_t-l\mathsf P
                                         -\alpha\mathsf R+e_* .
\]
This follows directly from \eqref{e:R}, since transverse
lapse derivatives are of second order. In the first two
axes the eigenvalue gap is at least $r_0/2$. The tilt
$v$ changes the unit axes by $O(|v|/r_0)$, while $N^2 E$
is bounded by \eqref{e:R}. Thus
\[
 N^2(E_2-E_1)=\sqrt2\,\mathcal E:\mathsf P/|\mathsf P|
                   +O(|v|/r_0),\qquad
 N(\kappa_1+\kappa_2)=-c+O(|v|).
\]
The assumed lower bound for $\mathcal T$ yields
\[
          s'\ge (c-l)+ls-C(\theta+\epsilon^{3/2}).
\]
At $s=1-\epsilon$ this is positive. Hence the bounds
hold throughout, and the skew equation
$\mathsf K'=-c\mathsf K+[\mathsf P,\mathsf R]+e_*$
gives $|\mathsf K|\le C\sqrt\epsilon$.

We show that first derivatives alone cannot cause the
exit. The following bounds are independent of
$\epsilon,\theta,\sigma$ for $j=1,2$,
\[
 |X^j(c,d)|\le Cc_0,\qquad
 |\nabla_x^j A_\pm|\le C r_0,\qquad
 |X^j(l,\alpha,\mathsf K)|\le C .
\]
Prove them in this order at each $j$. The first follows
from the constraints in \eqref{e:flat-lapse-pair}.
For the second commute $\nabla_x^j$ into
$(\partial_t\mp\nabla_x)A_\pm=\mp u_\mp\mathsf R+e_*$.
The top terms are
\[
 -jc\nabla_x^j A_\pm-\tfrac12u_\mp
           (\nabla_x^j A_\pm-\nabla_x^j A_\mp).
\]
The others are $O(c_0r_0)$ by induction. Indeed the
commutator apart from $-c\nabla_x$ acts by
$-[ [\mathsf P,\mathsf R],\cdot]$ up to the errors
in \eqref{e:area-wave} and $-2v_a X_a$. The latter
terms, also after one differentiation, are bounded
by \eqref{e:flat-interpolation}. The damping gives the
second bound and hence $|X^j A_\pm|\le C r_0$.
Commuting $X^j$ into the last two equations of
\eqref{e:flat-lapse-pair} and the skew equation gives
additional damping $jc$ and forcing $O(c_0)$, proving
the third. The initial bounds follow from the two
entry conditions.

Finally $X^j O$ stays bounded through $j=3$ by the
same commutation in \eqref{e:common-rotation}, since the
time matrix is skew and $v$ and its derivatives decay.
Transforming the brackets back to the Fermi frame uses
one derivative of $O$. Thus
\[
      |X^2 W|\le C,\qquad |W-W_T|\le C(\sqrt\epsilon+\sqrt\sigma),
\]
using $|O-I|_{D,1}\le C\eta^{0.99}$ from the decay
estimates. Interpolate along $X$ and use
$X_a W\in\mathcal L_1$. Taking $\epsilon$ small compared
with $\delta$ and then $\theta$ small compared with
$\epsilon$ precludes \eqref{e:flat-exit-test}, as claimed.

\subsection{A closed orbit with nonreal multipliers}

We prove Corollary~\ref{c:taub-ends}. Use angles $x,y,z$
of period $2\pi$. For $0<\lambda\le1$ and small $k>0$
take the preliminary metric with orthonormal frame
\[
 E_1=\lambda\partial_y,\qquad E_2=\lambda\partial_z,\qquad
 E_3=\partial_x+k(\sin z\,\partial_y-\sin y\,\partial_z).
\]
Here $k$ denotes a scalar parameter. Set $c_0=3\sigma$,
$p=(c_0+c_0^2/4)^{1/2}$ and take preliminary second
fundamental form diagonal with entries
\[
  (d_1,d_2,d_3)+k\sin x(1,-1,0),\qquad
 (d_1,d_2,d_3)=(-c_0/2+p,-c_0/2-p,-1).
\]
Write $\gamma_0$ for the metric, $H_0=-1-c_0$ for the
constant trace and $L_0$ for the trace free part.
The brackets $[E_a,E_3]$ have only the two off-diagonal
entries $-k\cos y,k\cos z$. Thus $\Div L_0=0$ and
$\Scal_{\gamma_0}=-k^2(\cos y-\cos z)^2/2$.
With $a_0=2H_0^2/3$, solve
\begin{equation}\label{e:flat-conformal}
 -8\Delta_{\gamma_0}u+\Scal_{\gamma_0}u
                -|L_0|^2u^{-7}+a_0 u^5=0 .
\end{equation}
The vacuum data are
$\gamma=u^4\gamma_0$, $K_{\rm g}=u^{-2}L_0+H_0\gamma/3$.

For any fixed sufficiently large order we have
$u=1+O(k)$ in the original coordinates uniformly in
$\lambda$. Indeed $|L_0|^2=a_0$ at $k=0$ and
$\Delta_{\gamma_0}=E_3^2+\lambda^2(\partial_y^2+\partial_z^2)$.
The inverse of $-8\Delta_{\gamma_0}+12a_0$ is bounded
on ordinary $H^m$ uniformly at small $k$. Commute all
coordinate words through order $m$ and integrate against
the same derivatives of the unknown. Commuting with
$E_3^2$ gives $O(k)$ times derivatives of order at most
$m$ and their $E_3$ derivatives, by moving one $E_3$
to the left. These are absorbed by the positive constant
and the $E_3$ squares. The contraction mapping theorem in
$H^m$ now gives the assertion. At fixed $\lambda>0$
the solution is real analytic in the angles and $k$.
Indeed the elliptic linearization is invertible by its
positive potential, so use analytic dependence also on
translations of all the coefficients.

Start with the orthonormal frame $u^{-2}E_i$.
For small $\sigma$ and then $k$ sufficiently small
compared with $\sigma$, the first three bounds in
\eqref{e:flat-entry-test} hold strictly, with
$|W-W_T|_{D,1}=O(\sqrt\sigma+k)$. The bounds
\eqref{e:flat-tidal-entry} hold strictly as well.
At $k=0$ the tidal reading is $2p/(c_0(1+c_0))$.
The initial chart
bounds are uniform even as $\lambda$ tends to zero.
Use disks of coordinate radius proportional to $\lambda$
in $y,z$, rescaled to fixed radius and carried by the
flow of $E_3$ for a short fixed time. In these charts
the transverse frame uses the inverse derivative of the
flow in the two angles, uniformly bounded in $C^1$.
All $\mathcal L_j$ at entry tend to zero with $\lambda$.
Indeed every transverse derivative gains $\lambda$,
the transverse plane is integrable, $v=0$, and
$r,\zeta$ involve only transverse derivatives of $u$.

The line $y=z=0$ is a closed orbit with multipliers
$\exp(\pm2\pi i k)$. They persist as a nonreal pair
near that orbit for a sufficiently small $C^1$ change
of the vector field in the angle coordinates, by the
implicit function theorem for the return map. The
tolerance can be uniform for $k$ in a small compact
interval of positive values and all $\lambda$, since
the flow in the parameter $x$ is independent of
$\lambda$, and $u$ and its inverse have uniform
derivative bounds. Also
\[
 \|w_a^* u^{-2}E_a\|_{C^1(x,y,z)}
                       \le C\sup |w^*|_{D,1}.
\]
The factor $\lambda$ pays for the two transverse derivatives
and $\partial_x$ is $E_3$ minus a bounded transverse field.
Choose $\eta$ small enough for this tolerance and then
$\lambda$ small enough for strict entry bounds.
For these fixed parameters all the conditions persist in
a neighbourhood of the data, using orthonormalization
of the same initial frame. Thus the correction in
Theorem~\ref{t:taub-ends} cannot remove the nonreal
multipliers. This forces the exit.

\subsection{Breaking local symmetry}

We verify that these open sets may be chosen without
Killing germs. We use the finite jet argument of
Proposition~\ref{p:seed-killing}. For the complex Weyl
matrix $\cW$ put
\[
       I=\Re\tr\cW^2,\qquad
       J=\frac{\tr\cW^3}{(\tr\cW^2)^{3/2}},
\]
using the branch positive on positive real denominators.
At $k=0$ we have $I>0$, $nI\ne0$, $nJ=0$. For fixed
$\lambda>0$ the first variations at $k=0$ have the form
\begin{equation}\label{e:flat-killing}
     \Re\dot J=A\sin x,\qquad
     \Im\dot J=B\cos y+C\cos z,\qquad A B C\ne0 .
\end{equation}
Here dots differentiate in $k$.

For the calculation use the electric convention
$E=\Ric_\gamma+H_0 K_{\rm g}-K_{\rm g}^2$ in the
orthonormal frame. At $k=0$ its diagonal
$e_i=H_0d_i-d_i^2$ is simple. On trace free diagonals
the differential of $J$ has kernel just the radial line,
by independence of $1,e_i,e_i^2$ as three columns.
From \eqref{e:flat-conformal},
\[
 \dot u=\frac{d_1-d_2}{4(1+H_0^2)}\sin x,\qquad
 \dot K_i=(1,-1,0)_i\sin x-6(d_i-H_0/3)\dot u .
\]
The preliminary metric contributes zero to the first
variation of the Ricci diagonal since its first order
transverse connection depends only on $y,z$ and the
transverse plane is flat. The conformal change contributes
$(2,2,4)\dot u$. Thus the coefficient $a$ of $\sin x$
in the electric diagonal satisfies
$a_1=-1+O(p)$, $a_3=2p+O(p^2)$. With
$e_1=-p+O(p^2)$ and $e_3=p^2+O(p^4)$ this gives
$a_1 e_3-a_3 e_1=p^2+O(p^3)$.

For the magnetic diagonal the Codazzi formula gives,
up to overall sign, first and third entries
\[
 s(d_3-d_1)+r(d_2-d_1),\qquad s(d_1-d_2),
 \quad s=(\cos z-\cos y)/2,\quad r=(\cos z+\cos y)/2 .
\]
Indeed the connection entries with three distinct indices
come from the two off-diagonal brackets alone. For each
cosine coefficient $a$ one obtains
$a_1 e_3-a_3 e_1=\pm p^2/2+O(p^3)$.
Off-diagonal variations drop out of both traces, proving
\eqref{e:flat-killing}.

Write a Killing field as $f n+Y$ on the slice. We may
keep $nI\ne0$ throughout the parameter interval by the
uniform estimates. Eliminate $f=-YI/(nI)$ and use
\[
          \lie_Y\gamma=-2fK_{\rm g},\qquad YJ+f nJ=0 .
\]
Differentiating the metric equation and adding two
permutations minus the third expresses every second
derivative of $Y$ in terms of $z=(Y,\partial Y)$.
Thus $\partial_i z=L_i z$ with analytic coefficients.
Apply arbitrary derivatives to the displayed tests using
this system, dividing the scalar test by $k$ before
passing to zero. At $k=0$ the possible germs of $Y$
are affine Killing fields of the flat metric annihilating
both functions in \eqref{e:flat-killing}. The first forces
the $x$ component to vanish. The other two components
then generate a translation plus rotation in the
$y,z$ plane, and the second function excludes all of
these except zero. Since the limiting tests are analytic,
their jets to all orders at a single point already give
this conclusion, hence finitely many have full rank.

For fixed $\lambda$ their determinant is therefore nonzero
for a dense set of $k$ in the chosen interval. Choose such
a $k$. At any other point a vector killed by all the
differentiated tests could be transported by
$\partial_i z=L_i z$ along coordinate segments to the
first point. Every test along each segment remains zero
by analyticity, since all its derivatives vanish at the
start. Thus the vector was zero. By compactness, finite
jets suffice uniformly and this property persists at
sufficiently high finite Sobolev order. The Killing
initial data vanish, excluding a spacetime germ
\cite{KID}. This completes Corollary~\ref{c:taub-ends}.
\section{A rotating curvature signal at a repeated velocity}
\label{s:rotating-light}

At the Kasner velocity $\diag(1,-2,-2)$ both transverse
directions have the same optical contraction. It exactly
balances the growth of the twist after two differentiations.
All three entries of a transverse Hessian can therefore
persist. We find an evolution in which the principal axes
of this Hessian keep turning. Light rays visit different
parts of the resulting spatial profile in succession.

The curvature measurement here is the ratio
\[
                    \mathcal P=\Im\II/\Re\II .
\]
It compares the Pontryagin and Kretschmann scalars, up to
orientation. The signal has a period when we use the
logarithm of the curvature as a clock. In particular, at
every turn the magnetic part of the Weyl tensor acquires
both signs of its contraction with the electric part.

\begin{theorem}\label{t:rotating-light}
There is a two-parameter disk of analytic vacuum data of
trace $-1$ on $\TT^3$ with the following property at a
sufficiently high fixed finite Sobolev order. Every
sufficiently small continuous perturbation of the disk
within the vacuum constraints has a member with incomplete
timelike and null geodesics on which $\Re\II$ eventually
increases to infinity. On these geodesics, with
$s=\log\Re\II$,
\[
                 \mathcal P=F(s+s_0)+O(e^{-\nu s})
                 \qquad(\nu>0)
\]
through one derivative. The same smooth periodic function
$F$ works for the two causal types. It has transverse zeros
and $\min F<-\delta<\delta<\max F$ for some $\delta>0$
independent of the perturbation.
One may require absence of local spacetime Killing fields
at every initial point throughout the neighbourhood.
\end{theorem}

We begin with an exact solution, then show why a finite
number of parameters suffices to keep this particular
spatial dependence for all time.

\subsection{An ellipse traced by light}

Use $w=(w_1,w_2)^t$ in the two transverse directions and
$y$ in the first. Write
\begin{equation}\label{e:rotating-matrix}
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 P=\ep\diag(1,-1),\quad
 M=\tfrac c2 I+P+\kappa J,\quad
 c-\tfrac12 c^2=2\ep^2 .
\end{equation}
Take the small root, $0<\ep\ll1$, and $\kappa/\ep$ in a
compact subinterval of $(1,3/2)$. Start with the plane wave
\begin{equation}\label{e:rotating-plane}
 \widetilde\g=e^{-2\tau}(-\dd\tau^2+\dd y^2)
       +|e^{-M\tau}(\dd w-Mw\,\dd y)|^2 .
\end{equation}
Indeed for $q=\tau-y$, $U=e^{-q}$, $V=e^{-\tau-y}$,
$x=e^{-My}w$ it becomes
\[
                -\dd U\,\dd V+|e^{-Mq}\dd x|^2 .
\]
The only possible Ricci component is
$U^{-2}(\tr M-|\Sym M|^2)$ in the $UU$ position, zero by
\eqref{e:rotating-matrix}.

Invert along $\partial_y$ at fixed $w$ by
\eqref{e:twist-invert}, writing $\sigma=\lambda+i\omega$,
so that $\sigma$ is replaced by $1/\sigma$. Use harmonic
time $\dd t=e^{c\tau}\dd\tau$ for that formula. At $w=0$
choose $\omega=-\kappa e^{-2\tau}$, consistent with the
twist equation. Translation of $\tau$ by $a$ together
with $w\mapsto e^{(M-I)a}w$ multiplies the seed metric
and $\sigma$ by $e^{-2a}$. Thus the inverted metric $\g$
has a homothety of factor $e^{-6a}$ with the fibre
coordinate multiplied by $e^{-4a}$. For this last
description take the inverted connection in radial gauge
in $w$, with its time component zero at the centre. Indeed
its exterior derivative scales by $e^{-4a}$ by the twist
equation and these conditions fix the form uniquely.

Null geodesics of zero fibre momentum project in both
metrics to the same unparametrized curves. They are
horizontal lifts of the null geodesics of the quotient
metric $h$ of \eqref{e:twist-invert}, since the horizontal
metric is conformal to $h$. To find them in the seed take
$U$ as affine parameter. For any fixed $b\ne0$ put
\[
 d=e^{M^t q}b,\qquad
 H=\int_0^\infty e^{-z} e^{Mz} e^{M^t z}\,\dd z=I+O(\ep).
\]
The first integrals $x_U=e^{Mq}d$, $V_U=|d|^2$ give,
with $x,V$ vanishing at $U=0$,
\[
 x=U e^{Mq}H d,\qquad V=U d^t H d,\qquad
 r:=e^{(I-M)\tau}w=\frac{H d}{\sqrt{d^t H d}} .
\]
The fibre momentum vanishes by
$H-MH-HM^t=I$, using
$\partial_y=U\partial_U-V\partial_V-(Mx)\cdot\partial_x$.
The vector $d/|d|$ turns with angular speed of magnitude
between $\kappa-\ep$ and $\kappa+\ep$ in $q$. Also
\[
 \frac{\dd\tau}{\dd q}
   =\frac12\left(1+\frac{|d|^2}{d^t H d}\right).
\]
Consequently $r$ traverses the ellipse $r^t H^{-1}r=1$
periodically in $\tau$, with period
\begin{equation}\label{e:rotating-period}
            T=(1-c/2)\frac{2\pi}{\sqrt{\kappa^2-\ep^2}} .
\end{equation}
Here over one turn the norm of $d$ is multiplied by
$\exp(c\pi/\sqrt{\kappa^2-\ep^2})$.

In the inverted metric take the horizontal lift with
$e^{4\tau}y$ bounded, now using $y$ for the new fibre.
In fact this quantity satisfies a scalar equation with
linear part $4e^{4\tau}y$ and a periodic forcing of size
$O(\ep)$, by the homothety and smoothness at $\ep=0$
on $|r|\le2$. Integration from infinity gives the
periodic solution. The spatial direction of the light
ray in the transverse plane is $-d/|d|+O(\ep)$, through
one derivative in the angle of $d$. Indeed in coordinates
scaled back by the homothety the transverse component of
the tangent is
$\dot r-(I-M)r=-d/|d|+O(\ep)$, with dot denoting
$\dd/\dd\tau$. The transverse metric and lapse in these
units differ from the Euclidean metric and one by $O(\ep)$.

\subsection{The magnetic reading}

Compute on $\tau=0$, allowing also an additive twist
constant and a translation of $w$. Denote the value of
$\omega$ at $w=0$ by $\zeta$ and replace $Mw$ by
$Mw+\xi$. To first order in the small quantities
$P,\kappa,\xi,\zeta$ the seed has
\[
 \omega=\zeta-2(J\xi)^t w-w^t JM w,\qquad
                    \omega_t=2\kappa .
\]
Indeed the time derivative of the seed connection is
$-2(Mw+\xi)$ at this order. For the inverted metric
take temporal gauge and write $A$ for the spatial fibre
form added to $\dd y$. The first variations are
\begin{equation}\label{e:rotating-cauchy}
 \begin{aligned}
 -\curl A&=-2\kappa-4\omega,&
 \tfrac12 A_t&=Mw+\xi,\\
 \delta\gamma_{1a}&=A_a,&
 \delta(K_{\rm g})_{1a}&=A_a+(Mw+\xi)_a,\qquad
 \delta(K_{\rm g})_{\perp\perp}=-P ,
 \end{aligned}
\end{equation}
with the remaining variations zero. Here $a$ indexes
the two transverse coordinates,
$\curl A=\partial_{w_1}A_2-\partial_{w_2}A_1$ and we
omit the quadratic trace part of $M$ in linear formulas.
These identities follow by applying
\eqref{e:twist-invert} to $1/\sigma$. The initial lapse
of the inverted metric is one to this order.

The background electric part is $\diag(-4,2,2)$.
With one choice of orientation the $11$ component of
the magnetic part to first order is
$3\curl A+2\kappa$. Indeed the curl of the mixed row of
$K_{\rm g}$ contributes $\curl A+2\kappa$ and the
connection on the last index contributes $2\curl A$.
Since the magnetic part is trace free, its $11$ entry
multiplied by $-1/2$ is the first variation of
$\mathcal P$. Returning to the light ray, use $\xi=0$,
$\zeta=-\kappa$ and $r=n+O(\ep)$ with $n=d/|d|$.
By the homothety we obtain at every turn
\begin{equation}\label{e:rotating-reading}
                   \mathcal P=-4\kappa+6 n^t JP n+O(\ep^2)
\end{equation}
through one angular derivative. Thus there are four
transverse zeros per turn. The lower bound on
$\kappa/\ep$ makes the direction turn and the upper
bound makes the curvature change sign in this measurement.

\subsection{The neighbouring solutions}

To control a spacetime without a Killing field we need
exact local models for the other modes that can grow
or persist near this signal. We use the same inversion
on a family of spatially homogeneous metrics. In harmonic
time take the seed
\begin{equation}\label{e:rotating-seed}
  -(\rho A)^2\dd t^2+\rho^2\dd y^2+
     |T(\dd w-(M_0w+b_0)\dd y)|^2,\qquad A=\det T ,
\end{equation}
where $M_0,b_0$ are constant. Here $A$ is a scalar.
Let $T'T^{-1}$ be symmetric, $p=-\rho'/\rho>0$,
$\dd\tau=p\,\dd t$. Use normalized variables
\begin{equation}\label{e:rotating-vars}
 \begin{aligned}
 H_*&=\dot T T^{-1}=-\tfrac c2 I-P,&
 M&=A T M_0 T^{-1}/p=\tfrac d2 I-R+K,\quad K=\kappa J,\\
 \xi&=T b_0/\rho,&
 \zeta&=\omega(t,0)/\rho^2,\qquad
 \chi=d^2/2+|R|^2 ,
 \end{aligned}
\end{equation}
where $P,R$ are symmetric and trace free. With the
distinguished axis now first, $M$ is the matrix of the
transverse brackets with that axis, divided by $p$.
The constraints are
\begin{equation}\label{e:rotating-constraints}
 (1-c/2)d+P:R=0,\qquad
 c+(c^2-3d^2)/4=(|P|^2+|R|^2)/2 .
\end{equation}
They determine small $c,d$ smoothly. The evolution is
\begin{equation}\label{e:rotating-flow}
 \begin{aligned}
 (\log p)^{\displaystyle\cdot}&=-\chi,&
 \dot M&=[H_*,M]+(\chi-c)M,\\
 \dot P&=-[K,R]+d R+\chi P,&
 \dot\xi&=(I+H_*)\xi,\\
 \dot\zeta&=2\zeta+2\kappa(1+|\xi|^2)+2\xi^t M J\xi .
 \end{aligned}
\end{equation}
Indeed the transverse derivatives of the seed fields
vanish in this frame, the lapse is spatially constant
and the longitudinal velocity is $-p$. The first two
constraints of \eqref{e:flat-lapse-pair} and the
longitudinal velocity equation there give
\eqref{e:rotating-constraints} and $p'=-p^2\chi$.
The shear equation is \eqref{e:area-wave} with spatial
connection $-pK$. The other matrix equation follows by
differentiation. Finally the seed fibre form is
\[
    -\frac{(T(M_0w+b_0))^t T\,\dd w}
                 {\rho^2+|T(M_0w+b_0)|^2},
\]
giving the last equation by \eqref{e:twist-invert}.
The homogeneous equations preserve the constraints.

Put $E=P+R$. Two identities will be useful,
\begin{equation}\label{e:rotating-difference}
 (c-d)(1+(c+3d)/4)=|E|^2/2,\qquad
 \dot E=-[K,E]+\chi E-(c-d)R .
\end{equation}
Eliminate $P:R$ from the constraints for the first
identity and use the symmetric trace free part of
$\dot M$ for the second. On $E=0$ we have $c=d=\chi$,
constant $\kappa$
and $\dot P=[K,P]$. Thus
\begin{equation}\label{e:rotating-five}
                 e=(E,\xi,\zeta+\kappa)=0
\end{equation}
is invariant. After choosing horizontal axes, this is
precisely \eqref{e:rotating-plane} with
$T=e^{K\tau}e^{-M(0)\tau}$ and $p=e^{-c\tau}$ for
unit initial scales. The two entries of $E$ have
linear growth rate $c$ in a rotating frame, while the
two translations and the additive twist have rates
near one and two.

\subsection{Attraction on a fixed optical ball}

We describe the inverted models on a large fixed radial
ball as in \eqref{e:radial-time}. Divide the fields $W,D$
by $p$, denoting the results by hats, and use $\tau$ as
time. These profiles depend only on the small parameters
\[
                v=(P,R,\kappa,\xi,\zeta,\upsilon)
\]
where $\upsilon$ gives two tilt coordinates for the
first axis. Indeed on a given slice use
\[
 \widehat w=\frac{p T w}{\rho A},\qquad
 \widehat y=\frac{p y}{\rho^4 A}
\]
for the inverted metric and divide lengths by $\rho^3 A/p$.
For the seed use the same $\widehat w$, fibre $p y/A$,
and length unit $\rho A/p$. The normalized fibre lengths
squared are $\lambda/\rho^2$ and $\rho^2\lambda/|\sigma|^2$.
The seed twist scales like $\lambda$, so the normalized
metrics are again related by inversion. In particular the seed
has unit scales at this time and
$T(M_0w+b_0)/\rho=m=M\widehat w+\xi$.

We give some detail about choosing the Fermi frame,
since spatially varying rotations affect the twist.
In temporal gauge take the unit coframe of the inverted
metric with first row along the fibre form and horizontal
rows
\[
             |\sigma|\left(I-\frac{mm^t}{1+|m|^2}\right)^{1/2}
                                      T\,\dd w .
\]
The skew part $L(v,\widehat w)$ of its time derivative
times its inverse is smooth, independent of $y$, and
$L(v,0)=0$ if $\xi=0$. This follows from
\eqref{e:twist-invert}, since the two potentials in
this case are even in $w$ and $H_*$ is symmetric.
For the rotation to a Fermi coframe use $O U$ with
$U(v,0)=I$. Before fixing the horizontal axes the
equations along fixed labels are
\[
 \dot O=-O L(v,0),\quad
 \dot U=L(v,0)U-U L(v,\widehat w),\quad
 \dot{\widehat w}=\big((1+c-\chi)I+H_*\big)\widehat w .
\]
There is a choice of $U$ depending smoothly to any
required fixed order on the current parameters and
position. For this extend the equations for $P,R,\kappa$
by cutting off their quadratic and higher terms outside
a small ball of radius $2a$, keeping the equations on
the ball of radius $a$. Integrate $U$ from the identity
at $-\infty$ for this extended flow. In backward time of
length $l$ the variables $\xi,\widehat w$ decay at least
as $e^{-0.9l}$ and $\zeta$ stays small by its scalar
equation. Derivatives of the extended matrix flow of
any fixed order $j$ grow at most as $C_{a,j}e^{C_j a l}$
by the variational equations. The same estimates apply
to $\zeta$ and, with the additional decay factor, to
$\xi,\widehat w$. This proves convergence with derivatives
by the two skew coefficients, taking $a$ small after
the orders. The resulting frames evolve exactly while
the parameters remain in the smaller ball.

Use a rotation invariant cutoff. A constant rotation
of both horizontal axes conjugates $P,R$, rotates
$\xi$ and can be absorbed into $O$. Choosing a local
section for $O$ by its first column therefore leaves
just the two tilt coordinates. In these coordinates
\eqref{e:rotating-flow} has also the corresponding
infinitesimal horizontal rotation of size $O(|\xi|)$.
It preserves \eqref{e:rotating-five} and vanishes there.
Write $\dot v=f(v)$ for the resulting equations.

At the origin of parameter space the inverted model is
$\mathcal K_*=(\diag(1,-2,-2),0,0)$. We check the
matching in \eqref{e:attract} at this repeated velocity.
The positive entries of \eqref{e:low-words} are
$B_{11},D_2B_{11},D_3B_{11}$ of rates $2,1,1$.
The zero rates are the six constant velocities and
the four words $D_iD_jB_{11}$ with $i,j\in\{2,3\}$.
There are two independent relations, the scalar constraint
and the commutator of the two different letters in
\eqref{e:B}. At first order the latter just equates
the two mixed words.

In the fibre frame \eqref{e:rotating-cauchy} gives
the first variation
\begin{equation}\label{e:rotating-bracket}
       B_{11}=-2\kappa-4\zeta
                    +8(J\xi)^t w+4 w^t JM w .
\end{equation}
This formula holds for all tangent parameters of
\eqref{e:rotating-seed}, with $M=-R+\kappa J$ at
first order. At unit scales the frame correction has
$\delta U_{1a}=-(Mw)_a$ by its equation and $A_t$ in
\eqref{e:rotating-cauchy}, since the backward horizontal
label contracts as $e^{-l}$ at the background. Thus
the correction adds $2\kappa$ to the constant in
\eqref{e:rotating-bracket}.
The three coefficients in the Hessian are independent
since $J(-R+\kappa J)$ ranges over the symmetric matrices.
The first derivatives and constant then determine
$\xi,\zeta$. The remaining constant velocities are
spanned by $P$, the tilt and the scale. All words of
order at least three vanish at first order, by the same
formulas. The tangent space including scale is invariant
under \eqref{e:low-words} by the model evolution and has
only nonnegative rates.

For clarity we detail the use of the varying scale in
the estimate. Match the nonnegative projection of the
centre vector of the hatted fields, omitting a velocity
transverse to the scalar constraint and the antisymmetric
mixed word. These omissions are independent on the
projection. A pure velocity variation tests the first
relation. For the second, project a mixed word difference
of length two. The negative projection on the invariant
subspace of lengths at most two has zero entries in
both mixed words by \eqref{e:low-words}. The calculation above
gives $v,p$ by the inverse function theorem, locally
at each time in the current units. Put
\[
   \beta=-\dot p/p,\qquad
   \eta=(\dot v-f(v),\beta-\chi).
\]
Use $j,E_\Delta,D_*$ of \eqref{e:attract} for differences
from the matched model in the two radial charts. As
long as both normalized states are in a sufficiently
small fixed neighbourhood we have
\begin{equation}\label{e:rotating-attraction}
               D_*+|\eta|\le C e^{-\alpha\tau}D_*(0),
                    \qquad \alpha>0 .
\end{equation}
In fact a word of length $i$ in the hatted variables
gains the term $(1+i)\beta$ times itself. In
\eqref{e:radial-time} the matrix $\cG(\widehat k)$ is
replaced by $\cG(\widehat k)-\beta I$. Thus in the
centre equation of \eqref{e:attract} the extra column
of the modulation matrix is, up to sign, the scale
column with entries $(1+i)\widehat D_I\widehat W$ of
the model. Its negative projection is small and its
high words are small. The two omitted rows are bounded
as on the first line of \eqref{e:attract} by subtracting
the scalar and commutator identities. Differentiating
the matching now gives $|\eta|\le C D_*$, absorbing the
small coefficient times $|\eta|$. In particular $\beta$
is small. The high energy inequality there and integration
on the negative spectrum give \eqref{e:rotating-attraction}
with the same fixed derivative orders. As in that proof
the radial side remains strictly outgoing and the
solution continues on every finite interval on which
the bounds persist.

\subsection{Five initial variations}

We seek a solution staying in
\begin{equation}\label{e:rotating-tube}
               |e|\le b\ep e^{-\alpha\tau/2}
\end{equation}
for a small fixed $b>0$. Suppose initially the positive
eigenvalue of $P$ is close to $\ep$, $\kappa$ is close
to $5\ep/4$, and the tilt is small, with errors small
compared to $\ep$. Suppose also $D_*(0)\le\delta\ep$
with $\delta$ small after $b$. While
\eqref{e:rotating-tube} holds, \eqref{e:rotating-flow}
and \eqref{e:rotating-difference} give
\[
 |\dot\kappa|+|\dot P-[K,P]|+|\dot\upsilon|
       \le C(b+\delta)\ep e^{-\alpha\tau/2}.
\]
Thus the parameters stay small, with $\kappa$ divided by
the positive eigenvalue of $P$ in a compact subinterval
of $(1,3/2)$. At the boundary of \eqref{e:rotating-tube}
we have
\[
        \partial_\tau |e|\ge -C\ep |e|-C\delta\ep e^{-\alpha\tau}.
\]
Indeed the limiting linear part at the origin on these
variables is $\diag(0,0,1,1,2)$. The inequality gives
strict outward crossing of the shrinking boundary.

It suffices then to have a closed five-ball of choices
of data and position, with initial $e$ outside the tube
on its boundary and of nonzero degree at zero. Otherwise
the first exit, taking time zero for points initially
outside, gives a continuous extension of the boundary
map $e/|e|$ to the ball. For a solution retained for
all time the parameters converge exponentially to a
single rotating orbit \eqref{e:rotating-five}. Indeed
$\kappa$ and the tilt have limits, and conjugation of
$P$ by $e^{-K_\infty\tau}$ gives a limit by the displayed
bound. Also $p$ is asymptotic to a positive multiple of
$e^{-c_\infty\tau}$ with exponentially small relative
error. In the radial coordinates, after a constant
alignment and horizontal rotation by $e^{-K_\infty\tau}$,
the fields are exponentially close to the corresponding
inverted plane wave. The same is true of the chart
coefficients by \eqref{e:radial-time}, through any
reserved fixed order.

\subsection{Realizing the degree on a torus}

Start with flat initial metric and $K_*=\diag(1,-2,-2)$
on a rectangular torus with coordinates $y,w$. Use a
large fixed horizontal period and let $u=y/L$ have period
$2\pi$, with $L$ much larger still. To prescribe first
variations use
\begin{equation}\label{e:rotating-data}
 \begin{aligned}
 P_0&=\diag(1,-1),& M_1&=P_0+\tfrac54J,\\
 P&=\ep(P_0+B),& M&=\ep\sin u\,M_1,\qquad
 \kappa=\tfrac54\ep\sin u,\\
 \zeta&=-\kappa+\ep\sin(2u),& \xi&=0 .
 \end{aligned}
\end{equation}
The free data parameter $B$ is a small symmetric trace
free matrix. We use \eqref{e:rotating-cauchy} with $u$
held fixed on a horizontal ball larger than all the
required radial balls. Here $A$ again denotes the
spatial fibre form. Choose it divergence free in $w$
and odd in $w$, by taking the rotated gradient of
an even polynomial with the prescribed Laplacian.
The same representation holds for $G=Mw$. Cut off both
potentials evenly outside the ball, obtaining global
divergence free rows $A,G$ of horizontal mean zero.

The variations of the metric and second fundamental
form in \eqref{e:rotating-cauchy}, using $A+G$ as the
mixed row of the latter, preserve the scalar and trace
constraints to first order. Indeed the scalar curvature
variation is $2\partial_y\Div_w A=0$, and the horizontal
block of $K_*$ is scalar. The only remaining error in
the momentum constraint is $\partial_y(3A+G)$ in the
horizontal rows. This follows by raising the first index
of $K_{\rm g}$, since the diagonal connection variations
$\delta\Gamma^i_{ij}$ vanish individually. Add a horizontal
symmetric trace free block of divergence
$-\partial_y(3A+G)$ to the variation of $K_{\rm g}$.
The horizontal divergence is invertible on these matrices
at every nonzero horizontal frequency, so the block has
size $O(\ep/L)$ in any required fixed smooth norm. All
variations are even under $(y,w)\mapsto(-y,-w)$.

We can first truncate the horizontal Fourier series with
error at most $\ep/L$ in the required norms, preserving
all the linear constraints. To solve the full constraints
take the varied metric, remove the trace of the varied
second fundamental form and project to divergence free
tensors by adding the conformal Killing operator of a
vector field. Use vectors of zero coordinate mean and
subtract the coordinate mean in the equation. At the
flat metric this vector equation is invertible by its
Fourier symbol. For the even data the solution is odd
and the subtracted mean is zero. With trace $-3$ solve
the scalar conformal equation as in
\eqref{e:joint-elliptic}. Its linearization at the
constant solution is $-8\Delta+72$. The implicit
solutions are analytic in the coefficients and commute
with translations, so trigonometric inputs give analytic
vacuum data. Both corrections preserve the first
variations since these already solve the linearized
constraints. Their errors are $O_L(\ep^2)$.

Take as possible centres $(L u,w_0)$ with $u$ near
$\pi/2$ and $w_0$ near zero. On any fixed radial ball
the resulting initial data agree, to
$O(\ep/L)+O_L(\ep^2)$, with the inverted models at unit
scales and the parameters \eqref{e:rotating-data},
translated to these centres. Indeed freezing $u$ costs
$O(\ep/L)$, and the two fibre forms at first order
with the same curl differ by a change of fibre coordinate.
Translation by $w_0$ replaces $\xi$ by $M w_0$ and
$\zeta$ by $\zeta-w_0^t JM w_0$ to first order.
The model lapse differs from one only quadratically.
Use the initial orthonormal frame of each comparison
model, orthonormalized for the actual data. These choices
are continuous in the centre and data. The same error
bounds hold for the initial optical fields and matching
by the radial equations and the inverse function theorem.
Consequently $D_*(0)=O(\ep/L)+O_L(\ep^2)$ and initially
\[
 \frac e\ep=
 \left(B+(1-\sin u)P_0,\ \sin u\,M_1w_0,\
          \sin(2u)-\sin u\,w_0^t JM_1w_0\right)
                         +O(1/L)+O_L(\ep).
\]
The leading map has invertible differential at
$(0,\pi/2,0)$, since $\det M_1>0$. Use a sufficiently
small ball there and then take $b$ small compared to
its radius, $L$ large and $\ep$ small. The degree and
all the strict bounds hold also for sufficiently small
continuous perturbations of the data disk at fixed
finite order. Only two of the five parameters vary the
data.

The whole neighbourhood can be taken without local
Killing fields. We spell out the test because the
unperturbed Kasner solution has a repeated velocity.
Use $I=\Re\II$ and $\mathcal P$ in the argument of
Proposition~\ref{p:seed-killing}. At $\ep=0$ the normal
derivative of $I$ is nonzero and $\mathcal P$ vanishes
identically. The first variation of $\mathcal P$ on the
initial slice is independent of $B$ and has Fourier
support spanning $\RR^3$. Indeed before truncation
the horizontal Hessian of the $\sin u$ coefficient on
our ball is a nonzero multiple of the invertible
matrix $JM_1$ by \eqref{e:rotating-cauchy}. The added
horizontal block does not enter the $11$ magnetic
component. The Hessian stays invertible after truncation
and the frequencies occur with both signs of the
$y$ frequency for each horizontal one.

For a putative Killing field $f n+Y$ eliminate
$f=-YI/(nI)$ and differentiate
$\lie_Y\gamma=-2f K_{\rm g}$ as in that proposition.
The limiting tests on $Y$ give affine Euclidean Killing
fields annihilating this first variation, by dividing
$Y\mathcal P+f n\mathcal P=0$ by $\ep$. The only such
field is zero. Indeed the analytic identity extends to
all of $\RR^3$. Translation by each period shows that
the linear part maps it to a constant vector annihilating
the same function, necessarily zero by the Fourier
support. The constant part vanishes by the same argument.
Thus finitely many differentiated tests on
$(Y,\partial Y)$ suffice at each point, by analyticity
of the limiting tests and finite dimension. Compactness
makes the order uniform. For sufficiently small fixed
$\ep>0$ the tests persist on the whole disk and in a
finite order neighbourhood. Finally a constant length
rescaling by three changes the trace to $-1$, translating
the logarithmic curvature clock by a constant.

\subsection{Geodesics that follow the rotation}

It remains to pass from the retained solution to free
fall. In its rotating radial chart write $z$ for
position, $v$ for spatial velocity relative to the unit
normal and $a$ for inverse normal energy for unit mass,
putting $a=0$ for light. Thus
\[
    v=(u,\sqrt{1-u^2-a^2}\,n_\theta),\qquad
                n_\theta=(\cos\theta,\sin\theta)^t .
\]
We use $u,a$ small. In the exact limiting model the
geodesic equations in these coordinates are autonomous
by the homothety. In fact the change of horizontal axes
by $e^{-K_\infty\tau}$ removes precisely the rotation
of $P$ and acts on the radial chart by the same rotation.
The choice of relative Fermi frame above commutes with
this action. The periodic null ray constructed in
\eqref{e:rotating-period} lies in this chart. The argument
of its transverse velocity is a diffeomorphism of the
angle of $d$, since it differs from that angle plus
$\pi$ by $O(\ep)$ through one derivative, also after
the frame correction. Write its states as
\[
       z=z_0(\theta),\qquad u=u_0(\theta),\qquad
       a=0,\qquad \dot\theta=f_0(\theta),\quad
                            |f_0|\ge c_1\ep .
\]
Here $z_0$ has bounded first derivatives and $u_0=O(\ep)$
through one derivative.

The actual geodesic equations are exponentially close
through one derivative in the state to these model
equations by \eqref{e:rotating-attraction} and the
convergence of the parameters. To see the signs of the
rates, at $\mathcal K_*$ the equations are
\[
 \dot z=\diag(4,1,1)z+v,\qquad
 \dot v=-K_*v+K_*(v,v)v,\qquad
 \dot a=K_*(v,v)a .
\]
In general the first equation uses the chart velocity
and frame in \eqref{e:radial-time}, and the remaining
ones use just the scaled connection and the angular
velocity of the chosen frame. Thus the exact model
equations differ from these displayed equations by
$O(\ep)$ in smooth norms on the fixed ball. Subtract
the periodic ray at the current $\theta$. With
$Z=z-z_0(\theta)$ and $V=(u-u_0(\theta),a)$ this gives,
for some $\gamma>0$,
\[
 \begin{aligned}
 \partial_\tau|Z|&\ge (1-C\ep)|Z|-C|V|-C e^{-\gamma\tau},\\
 \partial_\tau|V|&\le -2|V|+C\ep(|Z|+|V|)
                         +C|V|^2+C e^{-\gamma\tau},\\
 |\dot\theta-f_0(\theta)|&\le C\ep(|Z|+|V|)+C e^{-\gamma\tau}.
 \end{aligned}
\]
Indeed at the background $\dot\theta=0$ identically
and the two linear velocity rates are $-3,-2$.

Start sufficiently late at $\tau_0$ and use
$r=b_0 e^{-\gamma'(\tau-\tau_0)}$ with
$0<\gamma'<\min(1,\gamma)$. In $|Z|\le C_0 r$,
$|V|\le r$ the first face is strictly outgoing and the
second strictly incoming, taking $C_0$ large, $b_0$ and
$\ep$ small. For any initial angle and interior velocity
there is an initial $Z$ remaining in this region forever,
by the same first exit argument on the three-ball.
We may choose either $a=0$ or $a>0$, which is preserved
by the energy equation. Integration of $1/f_0$ in the
angle variable shows exponential convergence to a time
translate of the periodic ray.

For affine parameter $l$ and normal energy $\mathcal E$
we have
\[
 \frac{\dd l}{\dd\tau}=\frac{N}{p\mathcal E},\qquad
 \frac{\dd}{\dd\tau}\log\frac{N}{p\mathcal E}
     =-\widehat h+\widehat k(v,v)+2\widehat A\cdot v+\beta .
\]
The right side is strictly negative, bounded away from
zero. Moreover $\Re\II$ times $(N/p)^4$ is close to
$24$ and $\dd\log\Re\II/\dd\tau=12+O(\ep)$ at late times.
Both geodesics are therefore incomplete. The curvature
ratio and the logarithmic derivative of $\Re\II$ converge
exponentially to their values on the limiting ray, by
the spatial curvature formulas and the evolution
equations. In the limiting solution $\log\Re\II$ gains
$12T$ over one period by the homothety. Integrating its
derivative on the actual ray gives a constant shift and
an exponentially small error. Changing to this increasing
clock in \eqref{e:rotating-reading} proves
Theorem~\ref{t:rotating-light}.
\section{What can stay near the repeated velocity}
\label{s:rotating-rigidity}

The two parameters in Theorem~\ref{t:rotating-light}
have a dynamical interpretation. They suppress shear
travelling in the other direction in the plane wave
before inversion. We show that the corresponding
restriction on the initial data has exactly codimension
two locally, even after allowing the position to vary.

Use the fixed radial ball, the scale $p$ determined
by matching and the time $\tau$ of
Section~\ref{s:rotating-light}. Say that the solution
remains near $\mathcal K_*$ at a position if it continues
there for $0\le\tau<\infty$ and its hatted fields stay
within a sufficiently small fixed radius of $\mathcal K_*$
in the norm of \eqref{e:rotating-attraction}. Use a fixed
number of additional derivatives for the comparisons
below. The radius and derivative orders are independent
of the small amplitude $\ep$ in \eqref{e:rotating-data}.

\begin{theorem}\label{t:rotating-rigidity}
At any position where the solution remains near
$\mathcal K_*$ the normalized fields on the ball
converge exponentially to a Kasner solution or track,
with exponentially small error, the inversion of
\eqref{e:rotating-plane} up to a constant change of
axes. In the second alternative one allows a general
small symmetric trace free $P$, small $\kappa$ and
$c-c^2/2=|P|^2$, including $P=0$.

For the disk constructed in Theorem~\ref{t:rotating-light}
there are an interior member, a neighbourhood of this
member in $\mathcal C^q$ and a neighbourhood of the
selected position with the following properties.
The data in the first neighbourhood for which the
solution remains near $\mathcal K_*$ somewhere in the
second form a $C^1$ submanifold of codimension two.
The position is unique there and varies in $C^1$.
All these solutions have the periodic curvature signal
of that theorem. The statement holds also in the
constraints of trace $-1$.
\end{theorem}

We use the initial lapse and frames of the disk construction
with a smooth local continuation of the frames to nearby
data. The neighbourhood of positions can be chosen
in the original coordinates. The codimension concerns
staying near this velocity throughout the evolution.
A solution leaving this region can still have infinitely
many curvature excursions.

\subsection{The limiting homogeneous equations}

The estimate \eqref{e:rotating-attraction} gives an
exact orbit of $\dot v=f(v)$ shadowing the matched
parameters, with error $O(D_*(0)e^{-\alpha\tau})$.
Indeed extend the vector field near zero by cutting off
its nonlinear terms in a small ball. Its backward flow
$\Phi_{-l}$ has differential bounded by
$C e^{\alpha l/2}$, since the linear part at zero has
no negative spectrum. For fixed $\tau$ integrate
\[
       \partial_S\big(\Phi_{\tau-S}(v(S))\big)
       =\dd\Phi_{\tau-S}(v(S))(\dot v(S)-f(v(S)))
\]
from $\tau$ to infinity. The resulting orbit stays in
the unmodified equations if the original neighbourhood
is small enough. For this orbit boundedness forces
$\xi=0$ by \eqref{e:rotating-flow}. Thus the tilt is
constant, the extra horizontal rotation vanishes and
\[
             \zeta(\tau)=-2\int_\tau^\infty
                             e^{2(\tau-l)}\kappa(l)\,\dd l .
\]

In these equations we have
\begin{equation}\label{e:rotating-product}
 \dot c=\chi c-d^2,\qquad
 \dot d=(\chi-c)d,\qquad
             (c^2-d^2)^{\displaystyle\cdot}=2\chi(c^2-d^2).
\end{equation}
The first equality follows from the area equation
\eqref{e:area-wave} in the units of
\eqref{e:rotating-vars}, the second from the trace of
$\dot M$. Both $c-d$ and $c+d$ are nonnegative by
\eqref{e:rotating-difference} and the same formula
with $R,d$ negated. If the product vanishes we have
$P+R=0$ or $P-R=0$. The latter is reduced to the
former by reversing the distinguished coordinate,
changing $M$ to $-M$ and the twist potential to its
negative. This gives precisely the plane waves in
the statement. In particular the bounded solution for
$\zeta$ is $-\kappa$.

Otherwise $\int_0^\infty\chi\,\dd\tau<\infty$ by
boundedness. Hence $d,R$ tend to zero and $c$ tends
to some $c_0>0$. Indeed $\chi$ has bounded derivative
and the product in \eqref{e:rotating-product} has a
positive limit. The skew part $K$ of $M$ obeys
\[
                    \dot K=(\chi-c)K+[P,R].
\]
It belongs to $L^2$ and tends to zero by integration
from a sufficiently late time. Thus $\dot P$ is
integrable by \eqref{e:rotating-flow} and $P$ has a
limit $P_\infty$ with eigenvalues
$\pm\delta$, $\delta^2=c_0+c_0^2/4$.

In fact $M$ decays exponentially. Its linear equation
has a limiting matrix with rates
$-c_0,-c_0,-c_0-2\delta,-c_0+2\delta$.
On a late half line integrate the three negative
components from the left and the positive component
from infinity. The integral operator on the error
from the limiting matrix has norm less than $1/2$
both in the bounded norm and with weight $e^{\gamma\tau}$
for small $\gamma>0$. Uniqueness in the first norm
gives the second. The equations then give exponential
convergence of $P,c,\zeta$. The limiting inverted seed
with $M=\xi=\zeta=0$ is Kasner, with first velocity
one and transverse matrix
$-(2+c_0/2)I-P_\infty$. In both alternatives
\eqref{e:rotating-attraction} also recovers the scale
up to a constant multiplier by integrating
$\partial_\tau\log p$. This proves the first assertion.

The Kasner alternative just obtained is impossible if
$M(0)$ on the shadowing orbit has nonreal eigenvalues.
In fact
\[
 M(\tau)=\exp\left(\int_0^\tau(\chi-c)\,\dd l\right)
                         T(\tau)M(0)T(\tau)^{-1},
       \qquad \dot T=H_*T,\quad T(0)=I .
\]
The ratio of the singular values of $T$ is at least
$e^{(2\delta-o(1))\tau}$. To see this, at late times
use an invariant cone about the faster eigenvector of
the limiting symmetric $H_*$ to bound the largest
singular value from below and use the determinant for
the product. For every unit vector $v$ the modulus of
$\det(v,M(0)v)$ has a common positive lower bound.
Taking $v$ to be the right singular vector of the
smaller singular value shows that the norm of the
conjugate is at least a fixed multiple of the ratio.
This contradicts boundedness since $2\delta>c_0$.

In a fixed small ball of $(B,u,w_0)$ about
$(0,\pi/2,0)$ in \eqref{e:rotating-data} the initial
$M$ has nonreal eigenvalues with imaginary parts of
size comparable to $\ep$, and $|P-R|\gtrsim\ep$.
Both bounds persist on the shadowing orbit at time
zero by the initial error estimate. Thus every
solution remaining near $\mathcal K_*$ here satisfies
\begin{equation}\label{e:rotating-necessary}
            |e(\tau)|+D_*(\tau)\le
                   C D_*(0)e^{-\alpha\tau}
\end{equation}
with $e$ as in \eqref{e:rotating-five}. Its limiting
wave has the strict inequalities in
\eqref{e:rotating-matrix} for the ratio of $\kappa$
to the positive eigenvalue of $P$.

\subsection{Comparing nearby retained solutions}

Use $v=(w,e)$ with $w=(P,\kappa,\text{tilt})$.
Here $w$ denotes parameters only. The residual
$\mathcal R$ consists of all hatted word readings on
the radial ball minus those of the matched model in
its own chart. For two solutions as in
\eqref{e:rotating-necessary}, compare at equal $\tau$.
Use $\Delta$ for the difference and use the same
notation for a first variation. Let $H$ be the sum of
the length below $k_0$ centre norm and the lengths
$k_0$ through $k_0+4$ energy norm of $\Delta\mathcal R$,
as in \eqref{e:attract}. Put $d_0=\max D_*(0)$ for
the solutions compared, reserving two more orders in
$D_*$. In a neighbourhood with $d_0\le\ep$ and
\eqref{e:rotating-necessary}, for some fixed
$0<\gamma<\alpha/3$ we claim
\begin{equation}\label{e:rotating-graph}
 \begin{aligned}
 \sup_{\tau\ge0} e^{\gamma\tau}
                 \big(H+|\Delta e|+|\Delta\eta|\big)
       &\le C\big(H(0)+d_0|\Delta w(0)|\big),\\
 \sup_{\tau\ge0} e^{-\gamma\tau}|\Delta w|
       &\le C\big(H(0)+|\Delta w(0)|\big).
 \end{aligned}
\end{equation}
These bounds hold also for linearizations for which
both left sides are finite. In this assertion one can
use $d_0=D_*(0)$ on the base solution.

Here are the details of the estimates. Put
$J=d_0 e^{-\alpha\tau}|\Delta v|$. Denote the low
centre vector of $\Delta\mathcal R$ by $j_1$ and its
high energy by $E_1$. The subtracted form of
\eqref{e:attract} gives
\begin{equation}\label{e:rotating-subtraction}
 \begin{aligned}
 |\Delta\eta|&\le C(H+J),\\
 |\Pi j_1|&\le C\big(|(1-\Pi)j_1|+\ep H+J\big),\\
 \big|\partial_\tau(1-\Pi)j_1-L_*(1-\Pi)j_1\big|
              &\le C(E_1+\ep H+J),\\
 E_1'&\le -E_1+C(\ep H+J).
 \end{aligned}
\end{equation}
Here $\Pi$ is the nonnegative projection at $\mathcal K_*$.
To verify the error sizes, write the equations for each
residual before taking the difference. A coefficient
evaluated on the model has difference $O(|\Delta v|)$
and any such term in the residual equations multiplies
a residual, its first derivative or a modulation error.
The one extra derivative of the second residual in
the principal terms is bounded in the energy by
$C d_0 e^{-\alpha\tau}$. The same estimates hold for
the coefficients of the radial charts. Indeed subtract
\eqref{e:radial-time} between the actual and model
profiles and then between the solutions. The terms
from varying the model times a previous difference
have bound $C J$. The terms linear in the new word
differences have the bounds of \eqref{e:cone-difference}
with the additional $|\Delta\beta|$ in the time
coefficient.

In particular the suprema of the residual differences
through length $k_0+2$ are bounded by $C(H+J)$.
For the two spatial differentiations used in the
Sobolev estimate of Section~\ref{s:terminal-tube},
a new frame difference acting on a model word has
the small factor $O(\ep)$ from its derivative.
A difference of model frames acting on a residual
costs $O(J)$. At lower orders radial integration is
linear in the word readings in each chart, so the
same absorption applies. The differentiated matching
equations now give the first bound in
\eqref{e:rotating-subtraction}, since
$|\Delta\beta|\le|\Delta\eta|+C\ep|\Delta v|$
and the term linear in $\Delta\eta$ uses the same
invertible matrix as before. In the two omitted rows
subtract the respective constraint identities to get
the second bound. The negative projection of the
modulation matrix and the high words of its columns
are $O(\ep)$. All the remaining products in the
centre and commuted energy equations beyond their
linear parts have either this small coefficient or
the bound $C J$. This proves the last two estimates,
including the change of the chart velocity multiplying
the derivative of the second residual.

Integrating first the energy and then the negative
projection, taking $\gamma$ below half the corresponding
decay rates, gives
\[
 \sup e^{\gamma\tau}(H+|\Delta\eta|)
       \le C\left(H(0)+d_0\sup e^{-\gamma\tau}|\Delta v|\right).
\]
For the $e$ equation the linear part at zero is
$\diag(0,0,1,1,2)$ and the derivative in $w$ of its
model right side is $O(|e|)$ by invariance of $e=0$.
Integration from infinity, absorbing $O(\ep)$ times
the weighted supremum of $|\Delta e|$, proves the
same bound for this supremum. The equation for $w$
has derivative $O(\ep)$ in $w$ and bounded derivative
in $e$. Integrate it forward with the weight
$e^{-\gamma\tau}$. Absorbing the terms with $d_0$
gives \eqref{e:rotating-graph}. All suprema used here
are finite for the two solutions by
\eqref{e:rotating-necessary} and boundedness of $v$.
The proof for the linearized equations is identical
with the indicated finiteness assumption.

\subsection{The local graph in the constraints}

Put $b=(B,u,w_0)$, the five variables of the degree
calculation, and let $b_*$ denote $(0,\pi/2,0)$.
On a small fixed closed ball about $b_*$ and for any
prescribed $\delta_0>0$ the construction gives
\begin{equation}\label{e:rotating-initial-graph}
 \begin{gathered}
     |e(0;b)-e(0;\tilde b)|\ge c_1\ep|b-\tilde b|,
      \qquad
     |w(0;b)-w(0;\tilde b)|\le C\ep|b-\tilde b|,\\
     D_*(0)\le\delta_0\ep,\qquad
                    H(0)\le\delta_0\ep|b-\tilde b| .
 \end{gathered}
\end{equation}
Indeed the estimates on the initial comparisons hold
through one derivative in these parameters. Translation
in $w$ costs one horizontal derivative and differentiation
in $u$ acts on the fixed sine functions before the nonlinear
correction. One may truncate with error $\ep/L^2$ and
reserve one extra derivative in the $O_L(\ep^2)$
bounds. The fibre coordinate change used in the
comparison is given to first order by integration on
the ball and has the same parameter regularity.
The lower bound follows by closeness of the rescaled
differential to the invertible differential at $b_*$
of the leading map. The upper bounds follow on taking
$L$ large, then $\ep$ small.

Existence follows from the degree argument and
uniqueness on this ball follows by inserting
\eqref{e:rotating-initial-graph} into
\eqref{e:rotating-graph}, with $\delta_0$ small.
Use local Hilbert coordinates $(B,z)$ for the data
at this member in which $z=0$ is the given family.
Indeed the two derivatives of the family are independent
by \eqref{e:rotating-data}, and the absence of Killing
fields permits the chart of \eqref{e:kernel}. To use
the same ball for existence, continue the perturbation
with parameter $z$ smoothly along the disk, equal
to the original data outside the chart. This can be
done by multiplying $z$ by a cutoff in $B$ supported
in the chart and equal to one near the selected value.
Use the same comparison frames, orthonormalized for
the perturbed data.

For each small $z$ the degree argument still gives
a retained $b$ in the ball. The first and last bounds
in \eqref{e:rotating-initial-graph} persist with $c_1/2$
and $2\delta_0$ at equal $z$. For unequal $z$ allow an
additional $C_\ep\|\Delta z\|$ in the comparisons,
by finite time differentiability. Applying
\eqref{e:rotating-graph} again gives
\[
                         |\Delta b|\le C_\ep\|\Delta z\| .
\]
Consequently the unique retained point $b=b(z)$ stays
in the region where the cutoff is one. The remaining
parameters can be restricted to product neighbourhoods
inside the original ball.

We verify continuous differentiability because the
choice of a position uses arbitrarily late times.
At a point of this graph consider the linearized
evolution with input $(h,k)$ in the variables $(b,z)$.
Require the two suprema in \eqref{e:rotating-graph}
to be finite. For each $k$ there is at most one such
$h$, by the same estimates for the linearization with
$k=0$. There is at least one. Take secants in direction
$k$ and a subsequential limit of their bounded
$b$ quotients. The evolution on every finite interval
is continuously differentiable into the orders used
in \eqref{e:rotating-graph}, by Section~\ref{s:local}
and the radial and matching equations. Thus the limiting
linearization satisfies the required bounds. The map
$k\mapsto h$ is linear by uniqueness and bounded.

More generally, take graph secants with both ends tending
to this point and divide by the length of the $z$ secant.
For a weakly converging subsequence of the unit directions
with limit $k$, every limit of the $b$ quotients is the
same $h$ just obtained. Indeed at each finite time the
readings converge weakly to the corresponding linearized
ones, so the bounds pass by lower semicontinuity.
Since the range of $k\mapsto h$ is finite dimensional,
this gives Fr\'echet differentiability with this derivative.
Applying the same weak limit argument to the linearized
bounds at converging graph points gives continuity in
operator norm. The two $B$ coordinates of $b(z)$ now
give the submanifold in the constraints, and the other
three coordinates give the position. This completes the
proof of Theorem~\ref{t:rotating-rigidity}.
\section{The Kasner state after a long rotation}
\label{s:elliptic-scattering}

A small shear travelling against the wave can change the
whole Kasner spectrum. As the size of the added shear
tends to zero along a ray, the outgoing spectrum oscillates
periodically to leading order in the logarithm of this size.
We compute the scattering map responsible for the oscillation.
Its two coordinates at the Kasner end are a velocity and an
offset. Together they preserve an explicit area form.

We use the inversion of \eqref{e:rotating-seed}. The homogeneous
seeds here are of Bianchi type $\mathrm{VII}_h$. For the Kasner
asymptotics in class B see Radermacher~\cite{Radermacher}.
We need both ends of the orbit and the connection between them.
In particular the longitudinal velocity $-p$ of the seed
changes sign, so we work in harmonic time until we have found
a scale which stays positive.

\subsection{Two rotating shears}

Write $S(z)$ for the real symmetric trace free matrix with first
row $(\Re z,\Im z)$. In \eqref{e:rotating-seed} suppose
$M_0$ has nonreal eigenvalues and positive trace. Put
\[
 h=-(\log A)',\qquad d=A\tr M_0,\qquad p=-(\log\rho)' ,
\]
with prime denoting $\dd/\dd t$. Thus $d$ here includes
the factor $p$ omitted in \eqref{e:rotating-vars}.
We take $h>d$. The area equation gives $h'=-d^2$ and
directly $d'=-hd$. Consequently
\[
 H=\sqrt{h^2-d^2},\qquad s=\arsinh(H/d),\qquad
 s'=H,\qquad h=H\coth s
\]
with $H$ a positive constant. Define
\begin{equation}\label{e:elliptic-variables}
 \begin{gathered}
  \frac{T M_0 T^{-1}}{\tr M_0}=\tfrac12 I-S(r)+kJ,\qquad
  T'T^{-1}=-\tfrac h2 I-H S(z),\\
  e=z+\frac{r}{\sinh s},\qquad W=p/H,\qquad
  k=\sqrt{a^2+|r|^2}.
 \end{gathered}
\end{equation}
Here $a>0$ is the imaginary part of the upper eigenvalue of
$M_0/\tr M_0$ and we choose axes with $k>0$. The opposite
shear of \eqref{e:rotating-difference} in units of $H$ is
$S(e)$. By \eqref{e:rotating-constraints}--\eqref{e:rotating-flow},
with the factors of $p$ restored,
\begin{equation}\label{e:elliptic-system}
 \begin{aligned}
 r_s&=-2ik z,& z_s&=\frac{(1-2ik)r}{\sinh^2 s},\\
 k_s&=-2\Im(\bar e r),&
 e_s&=-\frac{2ik e}{\sinh s}-\frac{r}{1+\cosh s},\\
 W&=\tfrac12\coth s-2\Re(\bar z r),&
 W_s&=-\frac{1/2+2|r|^2}{\sinh^2 s}.
 \end{aligned}
\end{equation}
Indeed $[J,S(z)]=2S(iz)$. These equations are regular
at $p=0$. The remaining constraint is $C=0$ with
\begin{equation}\label{e:elliptic-energy}
 \begin{aligned}
 C&=|z|^2+\frac{1/2+|r|^2}{\sinh^2s}-W\coth s-\tfrac14\\
  &=|e|^2+2\tanh(s/2)\Re(\bar e r)
                 -\frac{2|r|^2}{1+\cosh s}-\tfrac34 .
 \end{aligned}
\end{equation}
In fact $C_s=0$ even off the constraint.

\begin{theorem}\label{t:elliptic-scattering}
For fixed $a>0$ take the solutions of
\eqref{e:elliptic-system}--\eqref{e:elliptic-energy} with
$C=0$ modulo common rotation of $r,e$. They extend throughout
$0<s<\infty$. At the two ends the following limits exist,
\begin{equation}\label{e:elliptic-ends}
 \begin{aligned}
 s\downarrow0:\quad&
 k\to k_-,\qquad s^{-2ik_-}r\to r_-,\qquad
 s^{2ik_-}e\to e_-,\\
 s\to\infty:\quad&
 z\to z_+,\qquad |z_+|=\theta,\qquad
                   \log|r|-2\theta s\to B .
 \end{aligned}
\end{equation}
Each end parametrizes the solutions uniquely. The map
\[
   \alpha=r_-\bar e_-/|e_-|\ \longmapsto\ (\theta,B)
\]
is a smooth diffeomorphism from $\mathbb C$ onto
$(0,1/2)\times\RR$. It carries
$\dd^2\alpha/\sqrt{a^2+|\alpha|^2}$ to $\dd\theta\,\dd B$.

After inversion every causal geodesic towards $s=\infty$
is incomplete with a nonflat Kasner limit. The velocities
in units of $H$, with the fibre first, are
\begin{equation}\label{e:elliptic-kasner}
       \theta^2-\tfrac14,\qquad
       \theta(1-2\theta),\qquad -\theta(1+2\theta).
\end{equation}
The limits at this end are exponential, locally uniformly in
the initial values and $a$.
\end{theorem}

\begin{proof}
First, on compact subintervals of $s>0$ the first line of
\eqref{e:elliptic-energy} bounds $|z|^2+|r|^2$ by a constant
times $1+|W|$. The equation for $W$ then gives continuation.

\smallskip\noindent\emph{The wave end.}
Towards zero use
\[
        (W\sinh^2 s)_s=2|z|^2\sinh^2 s+\tfrac12(1-\sinh^2 s).
\]
Thus $W=O(s^{-2})$ and $|r|^2=O(1/s)$ by the first
constraint formula. By the second $|e|\lesssim 1+|r|$.
The equation for $k$ first gives $k=O(1+|\log s|)$,
then boundedness and finally $k=k_-+O(s)$.
Introduce $s^{-2ik}r,s^{2ik}e$ using the current $k$.
Their equations have removed both singular rotations.
On bounded sets the right sides with any $j$ derivatives
in the new unknowns are $O_j((1+|\log s|)^{j+1})$,
by the formula for $k_s$ and $1/\sinh s-1/s=O(s)$.
Thus integration to or from zero gives smooth inverse
maps, locally also in $a$. The limits are those in
\eqref{e:elliptic-ends}, with
\[
        |e_-|^2=\tfrac34+|r_-|^2,\qquad
        k_-^2=a^2+|r_-|^2 .
\]
This proves the parametrization by $\alpha$.

\smallskip\noindent\emph{The Kasner end.}
Now $W$ is decreasing and bounded below. Hence
$|r|^2/\sinh^2s$ is integrable and $z_s$ is integrable
by \eqref{e:elliptic-system}. Write $z_+$ for the limit.
The constraint gives
$W\to\theta^2-1/4$, since the integrable term has a limit.
If $\theta=0$, the equation for $r$ gives
$1+|r|=e^{o(s)}$, then $z=O(e^{-(2-o(1))s})$ by integration
from infinity. This contradicts $\Re(\bar z r)\to3/8$.

As $r_s=-2ikz$ and $k\ge a$, we now have
$u:=|r|\to\infty$, $r/u\to-iz_+/\theta$ and
$(\log u)_s\to2\theta$. This gives $\theta\le1/2$.
In case of equality $W\ge0$, so the constraint gives
$|z|\ge1/2-(1/2+u^2)/\sinh^2 s$.
Also $\Re(\bar z r)$ stays bounded. Thus at late times
\[
       (\log u)_s=2(k/u)\Im(\bar r z)/u
            \ \ge\ 1-C_1\big((1+u^2)/\sinh^2s+u^{-2}\big).
\]
The error is integrable, contradicting $u/\sinh s\to0$.
It follows that $W,z$ and $(\log u)_s$ converge
exponentially and $B$ exists.

To prescribe $(\theta,B)$ set $l=\log u$ and take
$\Im(\bar r z)>0$ at late times. Up to rotation, $l,W$
then determine $r,z$ by \eqref{e:elliptic-system} and
the constraint. Their equations are the one for $W$ and
\begin{align*}
 l_s&=2\sqrt{1+a^2 e^{-2l}}\sqrt{D},\\
 D&=W\coth s+\tfrac14-\frac{1/2+e^{2l}}{\sinh^2 s}
                       -\frac{(\tfrac12\coth s-W)^2}{4e^{2l}}.
\end{align*}
On a sufficiently late half line take
$|l-2\theta s-B|\le1$. Integrate $W$ from infinity
with limit $\theta^2-1/4$. Its error and Lipschitz
bound in the supremum norm of the remainder of $l$
are $O(e^{-c s})$ for some $c>0$. The same holds
for $l_s-2\theta$ on the right above, with $D$ bounded
away from zero. Integrating once more is a contraction
for $l-2\theta s-B$. This proves existence and uniqueness.
These estimates hold on compact parameter sets, allowing
polynomial factors in $s$ on differentiation of any fixed
order. Thus the solution depends smoothly on $\theta,B,a$
with exponential errors also through derivatives. The angle
of $r$ is recovered up to a constant by integrating
$-2k\Re(\bar r z)/u^2$.

\smallskip\noindent\emph{Area.}
Before restricting $C$, the flow preserves
$\dd^2r\,\dd^2e/k$ since the divergence of the first
two equations in $r,z$ is $k_s/k$ and the change to
$r,e$ has determinant one. Remove the factors $\dd C$
and common angular measure. At zero the changes of phase
used above preserve volume at fixed $s$, since $k$
depends only on $|r|$. In the limit the reduced density
is therefore $\dd^2\alpha/(2k_-)$, by polar coordinates
in $e_-$. At the other end write $z=(X+iY)r/u$ with
$Y>0$. Changing $X$ to $W$ and $Y$ to $C$ gives the
reduced density
\[
             \frac{u}{4kY}\,\dd l\,\dd W .
\]
In $(\theta,B)$ it tends to $\dd\theta\,\dd B/2$,
using the differentiable estimates just proved.
This gives the asserted area formula and the nonzero
Jacobian of the smooth inverse.

\smallskip\noindent\emph{Inversion.}
Put $b=1/4-\theta^2$. Up to positive constant factors
the scales $\rho,A$ are asymptotic to $e^{bs},e^{-s}$,
respectively. The equation for $T$ gives
$\|T\|\lesssim e^{-(1/2-\theta)s}$. In particular
$\rho\|T\|=O(e^{-(1/2-\theta)^2s})$.
The seed has
\[
  m=T(M_0 w+b_0),\quad \lambda=\rho^2+|m|^2,\qquad
  \omega_s=\frac{2}{\sinh s}
    \left(k\lambda+m^t(\tfrac12 I-S(r)+kJ)Jm\right)
\]
by the last equation of \eqref{e:rotating-flow}, translated
to $w$. Since $2b+2\theta<1$, $\omega$ stays bounded
on compact coordinate sets. All these estimates hold
through any fixed number of spatial derivatives.

In temporal gauge the inverted lapse and orthonormal rows
in $s$ time are, with $\sigma=\lambda+i\omega$,
\[
 \frac{|\sigma|\rho A}{H},\qquad
 \frac{\sqrt\lambda}{|\sigma|}(\dd y+F),\qquad
 |\sigma|(I-mm^t/\lambda)^{1/2}T\,\dd w .
\]
The fibre form has $\|F_s T^{-1}\|\lesssim\rho^2\|T\|$,
where we use row coefficients. Indeed the spatial
gradient of $\Im(1/\sigma)$ is $O(\rho^{-4})$.
In \eqref{e:twist-invert} the rotation times the
cofactor of the spatial quotient matrix is that matrix
times the rotation. Its factor $T^t$ on the left
cancels in the stated estimate. Thus $F_s$ decays
exponentially and $F$ stays bounded, also through
spatial derivatives.

The time derivative of these rows times their inverse
now converges exponentially to
\[
                \diag\big(-b,(2b-1/2)I-S(z_+)\big).
\]
The lapse times the horizontal frame acting on functions
of $w$ has size $O(\rho\|T\|)$, using
$A\|T^{-1}\|=\|T\|$. The spatial curl of $F$ contributes
$O(\rho^{-2})$ to the lapse times the bracket coefficients.
Thus the optical fields have the asserted Kasner limit,
also through any fixed number of frame derivatives.
The time derivatives follow from the same equations.

Along causal curves the horizontal speed is bounded by
$C_2\rho\|T\|(1+|w|)$, by the displayed rows.
The fibre speed then costs at most
$C_3(\rho^4 A+|\dd w/\dd s|)$ at late times, integrable
since $4b<1$. In particular a geodesic on the whole
coordinate space continues up to $s=\infty$.
The affine length density decays exponentially by the
energy equation used in Theorem~\ref{t:rotating-light}.
Indeed each velocity in \eqref{e:elliptic-kasner} is
strictly greater than their sum, which is the limiting
logarithmic derivative of the lapse. The nonflat Kasner
curvature diverges there.
\end{proof}

\subsection{A periodic dependence on the size of a perturbation}

Denote the first coordinate of the scattering map by
$\Theta_a$. Fix $a>0$ and $r_0\ne0$. Start at $s=s_0$
with $r=r_0$, $k=k_0=\sqrt{a^2+|r_0|^2}$ and $e$ of
fixed argument $\varphi$, determining its modulus by the
positive root in \eqref{e:elliptic-energy}. Then
\begin{equation}\label{e:elliptic-spiral}
         \theta=\Theta_a\big(r_0 e^{-i\varphi}
                    e^{-4ik_0\log s_0}\big)+o(1)
                          \qquad (s_0\downarrow0).
\end{equation}
Indeed the two opposite phases in \eqref{e:elliptic-ends}
add in $\alpha$. The error is uniform on compact sets
of these parameters. At fixed initial $d$, the added
shear $H S(e)$ has size asymptotic to a positive multiple
of $s_0$. The initial data converge to those of a plane
wave before inversion. In fact
\[
       p/d\longrightarrow\tfrac12+2|r_0|^2,\qquad
       H S(z)/d\longrightarrow -S(r_0).
\]

The periodic function in \eqref{e:elliptic-spiral} is
nonconstant on every circle $|r_0|=R>0$. Otherwise
the second coordinate would embed that circle in a line.
Moreover for fixed $a$ the range contains any prescribed
compact subinterval of $(0,1/2)$ for all sufficiently
large $R$. Indeed the images of the open disks exhaust
the strip. Once the image contains the interval at
$B=0$, each vertical line there meets the boundary of
the image, by compactness of the closed disk.
This includes every prescribed compact range of Kasner
ratios in \eqref{e:elliptic-kasner}, since the ratio of
the two negative velocities in the indicated order is
$(1-2\theta)/(4\theta)$.
\section{Prescribing the signal after the rotation}
\label{s:elliptic-disk}

We transfer the scattering of Section~\ref{s:elliptic-scattering}
to the vacuum constraints on the three-torus. The transition
between the two signals can take the solution far from the
Kasner circle. On the scale of that transition we obtain
the entire inverted Bianchi solution as a local limit.

Write $\SI_K(u)=27u^2(1+u)^2/(4(1+u+u^2)^3)$ for the
Kasner speciality index. We use the clock $l=\log\Re\II$
on the intervals where it is defined and increasing.

\begin{theorem}\label{t:elliptic-disk}
Given $U>1$, there is a two-parameter disk of analytic
vacuum data of trace $-1$ on $\TT^3$ with the following
property under every sufficiently small continuous
perturbation in $\mathcal C^q$, for $q$ sufficiently
large and finite. For every
$u\in[1,U]$ and every positive integer $n$ there is
a member with an incomplete timelike geodesic on which
\begin{enumerate}
\item $\mathcal P$ alternates at least $n$ times between
values above $\delta$ and below $-\delta$, with transverse
zeros, on an interval of the clock $l$,
\item on a subsequent interval of $l$ of length $n$,
\[
              |\mathcal P|+|\SI-\SI_K(u)|<1/n .
\]
\end{enumerate}
Here $\delta>0$ is independent of the perturbation,
$n$ and $u$. For a fixed perturbation and $n\to\infty$
the members can be selected to accumulate only at members
with the infinite signal of Theorem~\ref{t:rotating-light}
on both timelike and null geodesics.
\end{theorem}

We prove the theorem in three steps. We arrange small
initial errors even when the angular velocity in
\eqref{e:rotating-period} is very small. We then choose
the opposite shear by an argument in the initial data
and position, matching the exact evolution at a late
time. Finally we follow a geodesic through both parts
of the evolution.

\subsection{Initial data close to a specified wave}

Fix $a>0$. Take $r_0=R>0$ sufficiently large that
$\Theta_a(R e^{i\psi})$ assumes values strictly below
and above the entire interval
\[
                  I=[(4U+2)^{-1},1/6] .
\]
This is possible for every sufficiently large $R$ by
\eqref{e:elliptic-spiral} and its consequence.
The corresponding plane wave with initial $p=1$ has
\begin{equation}\label{e:elliptic-wave}
 c_*=(1/2+2R^2)^{-1},\qquad P_*=-c_* S(R),\qquad
 \kappa_*=c_*\sqrt{a^2+R^2},\qquad \ep=c_* R .
\end{equation}
We will take $R$ large after the optical radius has
been fixed. Here $\kappa_*/\ep$ can be arbitrarily
close to one. The first order calculation of
\eqref{e:rotating-reading} is uniform down to one,
since $H$ in the formula for the ellipse there is
smooth at zero amplitude and the error is estimated
in the angle of $d$. For each fixed $R$ the direction
still turns with strictly positive speed in modulus.
The estimates for $Z,V$ at the end of
Section~\ref{s:rotating-light} do not divide by that
speed. Thus the periodic ray and the sign changes
persist for all waves sufficiently close to this
one, with $R$ now fixed.

Write the matched parameters of \eqref{e:rotating-attraction}
as $(w_*,e_*)$ where
\[
 w_*=(P,\kappa,\text{tilt}),\qquad
 e_*=(P+R_{\rm m},\xi,\zeta+\kappa).
\]
Here $R_{\rm m}$ is the matrix $R$ in \eqref{e:rotating-vars}.
Use $S$ to identify the first entry of $e_*$ with a complex
number. We shall use a product of small balls in five
coordinates $(b,x,v)\in\mathbb C\times\RR^2\times\RR$,
only $b$ varying the data. With $\eta_0>0$ as small as
needed and $\delta_0>0$ sufficiently small we arrange
\begin{equation}\label{e:elliptic-degree}
 \begin{aligned}
   &|e_*(0)-\delta_0(b,x,\sin(2v))|+D_*(0)
                                             \le\eta_0\delta_0,\\
   &w_*(0)=(P_*,\kappa_*,0)+O(\delta_0).
 \end{aligned}
\end{equation}
The balls have fixed positive radii centred at zero,
less than $1/4$. Take $\eta_0$ small first, then $R$
large and $\delta_0$ small after $R$. We describe the
construction since errors of order $\ep^2$ in the wave
parameters could change the prescribed $a$.

\smallskip\noindent\emph{An exact patch.}
Use the flat repeated Kasner data of
Section~\ref{s:rotating-light} on a large rectangular torus
with coordinates $(y,w)$ and period $2\pi L$ in $y$.
On a ball about $(\pi L/2,0)$ prescribe the actual inverted
models at unit initial scales, with
\[
 P=P_*,\quad \kappa=\kappa_*,\quad
 P+R_{\rm m}=\delta_0 S(b),\quad \xi=0,\quad\zeta=-\kappa_* .
\]
Use zero tilt and integrate the spatial fibre form in
radial gauge. Include all the required comparison balls
about $(L(\pi/2-v),0)$, using an elongated ellipsoid if
needed. Prescribe the reflected data on the opposite ball
under $(y,w)\mapsto(-y,-w)$.

These prescriptions extend to even vacuum data on the
torus at arbitrarily high fixed finite order. Here is
the support argument. Cut off on slightly larger balls.
On the connected exterior $\Omega$ of the two closed
balls the constraint differential at the constant Kasner
data has a bounded right inverse
\[
        H^{j-2}_0\longrightarrow H^j_0\times H^{j-1}_0
\]
in the even spaces, for $j$ sufficiently large. Indeed
the dual estimates in the proof of Lemma~\ref{l:ten}
apply on this fixed domain. For detail, the negative
order inequality used in \eqref{e:neg-kid} holds here
by a partition in interior balls and smooth boundary
charts, using half balls in the latter. The same
regularized Poincar\'e estimate applies on a half ball.
Thus \eqref{e:prolong} bounds the dual tests in
$H^{2-j}$ by the adjoint norms and a compact term
$\|Z\|_{H^{-j}}$ in that notation. A solution of the
homogeneous adjoint equations is smooth inside. It
satisfies $\Sym\partial X=-\phi K_*$.
The compatibility equations for a symmetric gradient
give $\partial_i\partial_l\phi=0$ for $i\ne l$
using the third diagonal entry of $K_*$, and
\[
         (K_*)_{ii}\partial_l^2\phi+
         (K_*)_{ll}\partial_i^2\phi=0\qquad(i\ne l).
\]
Hence $\phi$ is affine, thus constant by the three periods
in the exterior. Then $X$ is affine and constant by the
same argument, so $\phi=0$. An invariant vector under
the reflection cannot be a nonzero constant. Compactness
now removes the last term, proving the right inverse by
duality. The constraint error of the extension belongs
to $H^{j-2}_0$ there since it vanishes inside both balls.
The implicit function theorem gives the correction in
the exterior with size $O_L(\ep+\delta_0)$.
The same right inverse argument works on the whole torus.

\smallskip\noindent\emph{The third position.}
At the flat Kasner background take the linear variation
\eqref{e:rotating-cauchy} with only $\zeta=\sin(2y/L)$
nonzero. Thus on the comparison balls the spatial fibre
form has coefficient vector $2\sin(2y/L)Jw$. Cut off
its even horizontal potential and correct the horizontal
momentum by the trace free block of size $O(1/L)$ as
in the construction of \eqref{e:rotating-data}. The
horizontal period and support can be fixed before $L$.
Add $\delta_0$ times this even variation to the extension.
The remaining error costs $O_L(\ep\delta_0+\delta_0^2)$
to correct on the whole torus, since the variation
solves the linearized constraints at the background.

Choose the centres
\[
       y=L(\pi/2-v),\qquad w=\delta_0 M^{-1}x,
\]
with $M$ of \eqref{e:rotating-vars} at the initial time.
It is invertible for all sufficiently small $\delta_0$
at fixed $R$. Translation gives $\xi=\delta_0 x$ and
changes the initial central twist by $O_R(\delta_0^2)$
in the exact patch since its spatial gradient vanishes
at zero. Freezing $\sin(2y/L)$ gives the additional
$\delta_0\sin(2v)$ in $\zeta$, up to errors bounded by
\[
       C\delta_0/L+C_L\ep\delta_0+C_{L,R}\delta_0^2
\]
in the comparison. Indeed the model variation in $\zeta$
differs from the one used above by $O(\ep+\delta_0)$
on the fixed balls. Use the model lapse and comparison
frames as in Section~\ref{s:rotating-light}. The estimate
holds in the required finite orders and passes to
\eqref{e:elliptic-degree} by the radial and matching
equations. Choose $L$ large before $R$. The strict bounds
persist for small continuous perturbations.

\subsection{Choosing the exit time and phase}

Use $s$ of \eqref{e:elliptic-variables} only for the
exact models. We first give the targets for the
five parameters $e_*$ when the complementary initial
parameters $w_*$ are specified close to
$(P_*,\kappa_*,0)$. Choose small fixed times
$0<s_c<s_1$ and allow the initial $s_i$ to range in
$(0,s_c]$. We will match the exact solution at $s_c$.

With $p=1$ initially, prescribe the direction of $P+R_{\rm m}$
by an angle $\varphi$. There is a unique small positive
size for which $H/d=\sinh s_i$, varying smoothly down
to size zero. Indeed \eqref{e:rotating-difference}
gives $H/d$ as that size times a smooth strictly
positive factor, since $d>0$ near the fixed wave.
Take $\xi=0$ and prescribe $\zeta=-\kappa$ at $s_1$,
integrating backwards. For $s_i\le s\le s_1$ these
are small models with $p>0$, and in their $\tau$ time
\begin{equation}\label{e:elliptic-time}
        \frac{\dd\tau}{\dd s}=W,\qquad
                  0<c_1\le sW\le C_1 .
\end{equation}
In fact $|r|,k$ change by $O_R(s_1)$ by the bounded
equations for their moduli at the wave end, and
\[
        p/d=\tfrac12\cosh s+2|r|^2
                            -2\sinh s\Re(\bar e r).
\]
Thus the sizes of $P,R_{\rm m},\kappa$ stay close to
the wave values in the units of \eqref{e:rotating-vars}.
The tilt stays fixed and $\kappa$ changes by $O_R(s_1)$.
The scalar equation for $\zeta$ gives
$|\zeta+\kappa|=O_R(s_1)$ throughout. Hence the target
$e_*^{\rm tar}$ at $s_i$ can be made arbitrarily small
compared with $\delta_0$ by taking $s_1$ small.

Evaluate $r,k$ at the plane wave with these $w_*$,
denoting the results by $r_w,k_w$. Choose
\[
             \varphi=\arg r_w-4k_w\log s_i-\psi .
\]
By \eqref{e:elliptic-spiral} the outgoing $\theta$
of the target is uniformly close to $\Theta_a(R e^{i\psi})$
when $w_*$ is sufficiently close to the specified value
and $s_1$ is small. Indeed the changes in $r,k$ at
entry from $r_w,k_w$ are $O_R(s_i)$, even with this
choice of phase. The variation of $a$ is allowed by
smoothness of the scattering map. Fix an interval of
$\psi$ on whose two ends the output lies strictly
below and above $I$, respectively. These choices do
not require a bound on the derivative of $\varphi$.

Fix $\theta_0=(4u+2)^{-1}\in I$. Introduce a variable
$\sigma_0\in[c_1/2,2C_1]$ and evolve the actual
solution with the matching of \eqref{e:rotating-attraction}
up to
\[
                    T=\sigma_0\log(s_c/s_i)
\]
in $\tau$ time. Work on the open set where this
evolution stays in the small neighbourhood there,
including the whole radial ball. With $v_{\rm m}$
denoting the matched parameters, let
\[
             \bar v(t)=\Phi_{t-T}(v_{\rm m}(T)),
                           \qquad 0\le t\le T ,
\]
where $\Phi$ is the extended model flow of
Section~\ref{s:rotating-rigidity} and $t$ here is
in $\tau$ units. Integration of the matching error
as in that section yields
\begin{equation}\label{e:elliptic-shadow}
             |\bar v(t)-v_{\rm m}(t)|
                    \le C\eta_0\delta_0 e^{-\alpha t}.
\end{equation}
Use the $w_*$ part of $\bar v(0)$ as input for the
targets just defined. Denote their time from $s_i$
to $s_c$ by $T_{\rm m}$. We solve
\begin{equation}\label{e:elliptic-match}
      \bar e_*(0)=e_*^{\rm tar},\qquad
      \sigma_0=\frac{T_{\rm m}}{\log(s_c/s_i)},\qquad
      \theta=\theta_0 .
\end{equation}
The ratio in the middle extends at $s_i=s_c$ by
\eqref{e:elliptic-time}.

For $s_i=s_c$ this system has nonzero degree on the
product of the balls in $(b,x,v)$ and the intervals
for $\sigma_0,\psi$. Indeed the first
equation, divided by $\delta_0$, is as close as desired
to $(b,x,\sin(2v))=0$ by \eqref{e:elliptic-degree}.
The other two have strict opposite signs on their
respective faces. Straight interpolation to separate
coordinate maps proves the assertion. Continue in $s_i$
down to any positive value. The same face bounds
hold by \eqref{e:elliptic-shadow}. At every zero the
model $\bar v$ is the prescribed exact solution up
to $s_c$. Thus the actual solution stays strictly
inside the comparison neighbourhood, by
\eqref{e:rotating-attraction} and \eqref{e:elliptic-shadow}.
On any closed interval of positive $s_i$ the times
are bounded. Continuation and finite time stability
therefore keep the zeros compact in the open domain
of comparison, proving invariance of the degree.

Take $s_i\to0$ and use these zeros. At $T$ the Cauchy
data in the radial ball converge in the current units
to the corresponding exact data at $s_c$, in the
sense that the difference tends to zero. This follows
from \eqref{e:rotating-attraction}, using
\eqref{e:radial-time} to recover the frame and integrating
the lapse gradient from the centre. We reserve sufficient
derivatives for local stability. For fixed $s_c$ the
model data at that time belong to a compact family.

\subsection{The two observations on one geodesic}

We verify that the initial ball of this last comparison
is large enough. In the models take the central line
$w=y=0$, with the inverted fibre in radial gauge and
its time component zero on that line. From $s_1$
onwards the pasts of arbitrarily late central points
meet the $s_1$ slice in a bounded set in the model
units. Indeed the last two speed bounds in the proof
of Theorem~\ref{t:elliptic-scattering} apply also
backwards from the central points. They are uniform
since the parameters at $s_1$ stay in a compact set,
independent of $s_c$. For those bounds one may use
temporal gauge, agreeing with the radial gauge on
the slice and keeping $y$ fixed on the central line.

For $s_c\le s\le s_1$ use the normalized coordinates
$\widehat w,\widehat y$ of Section~\ref{s:rotating-light}.
The horizontal light speed gives, globally,
\[
       \partial_\tau|\widehat w|
                 \ge (1-C\ep)|\widehat w|-1 .
\]
Indeed the variation of the normalization contributes
$((1+c-\chi)I+H_*)\widehat w$ in the notation there,
and the remaining term has norm at most
$\sqrt{1+|M\widehat w|^2}$. On bounded horizontal
sets $\partial_\tau\widehat y$ has linear term
$(4+c-\chi)\widehat y$ and bounded error, uniformly
on each such set. This follows from the normalized
fibre row and its radial integral, including the time
component of the form. On $|\widehat w|\le2$ the
error is at most two by comparison with the zero
amplitude solution. Thus by taking $s_c$ sufficiently
small after $s_1$, the whole past in question enters
the interior of the fixed radial ball at $s_c$,
with a uniform margin. Indeed the horizontal variable
first enters the ball of radius two backwards, then
the same holds for the fibre. The radial coordinates
there are uniformly close to the normalized coordinates
up to a rotation.

For fixed $n$ the Kasner limit now supplies a compact
late interval in $s$ on which the second observation
holds with strict margins for all causal curves
ending at the centre at the upper end. The length
in $l$ can be taken larger than $2n$ since its
derivative tends to $4(1/4+3\theta_0^2)$.
Use a common interval for the compact family and
continue the true solutions to this final point
by finite time stability on a slightly enlarged
past domain. For all sufficiently small $s_i$ the
same conclusion holds with the required margins.
Only a finite interval of comparison after $s_c$
is used for each $n$.

At time zero give a geodesic small fixed inverse
energy $a_0>0$ for unit mass and a fixed horizontal
direction in the initial comparison frame. Some
initial position in the ball sends it through the
specified final point. Indeed use the degree of
the spatial endpoint map at the central line, varying
the endpoint time from zero. The degree starts at
one, and the preimages stay in the interior by the
past inclusion just proved and the outgoing radial
boundary up to $T$. Here one can use a continuous
timelike continuation of the centre through the
second comparison, which exists by the strict margins.
The geodesics are incomplete in the maximal development
since the initial mean curvature is uniformly negative.
In fact the normal focusing inequality bounds the
lengths of maximizing curves from the compact initial
surface, hence all proper times from it.

To see the first observation take a converging
subsequence of the choices of data and initial
positions as $s_i\to0$. The limiting matched solution
stays near $\mathcal K_*$ forever and tracks the
inverted wave. This also follows directly from
\eqref{e:elliptic-shadow}, since the initial targets
tend to $e_*=0$ by \eqref{e:elliptic-time} and
backward integration of the $\zeta$ equation.
The limiting geodesic stays on the bounded radial
ball for all $\tau$. It approaches the periodic ray.
Indeed the inequalities for $Z,V$ at the end of
Section~\ref{s:rotating-light} first keep $V$ small
by boundedness of $Z$, small $a_0$ and small $\ep$.
Integration backwards for $Z$ gives
\[
    \sup_{\tau\ge t}|Z|\le C\sup_{\tau\ge t}|V|+C e^{-\gamma t}.
\]
Integrating forwards for $V$ then bounds its supremum
after $t+1$ by a fixed fraction of its supremum after
$t$, plus $C e^{-\gamma t}$. This gives exponential
tracking and the phase limit as before. The same
limiting solution admits a null geodesic tracking
the ray by the construction of Theorem~\ref{t:rotating-light}.
Any $n$ required turns on a fixed finite interval of
this limit persist by continuous dependence. The
sign margin is uniform over the limiting waves.
Taking $s_i$ sufficiently small for each $n$, with
$s_i\to0$ as $n\to\infty$, proves also the assertion
about accumulation.

Finally one may put the disk on slices of constant
mean curvature. Near the initial Kasner data the
normal graph of trace $-3$ exists by the implicit
function theorem, with linearization $\Delta-9$
up to sign. The graph is even. Approximate the even
data on it by trigonometric polynomials and project
to the constraints of the same trace as in
Section~\ref{s:rotating-light}, using arbitrarily small
errors at a sufficiently high fixed order. This gives
analytic data. Small continuous perturbations of the
resulting disk, also with variable trace, give small
continuous perturbations on the former initial graphs
by local evolution, reserving extra finite orders
before the changes of graph. The observed intervals
can start arbitrarily late, so the change of initial
slice preserves the assertions. Rescale lengths by
three for trace $-1$.

\begin{corollary}\label{c:elliptic-exact}
At arbitrarily high fixed finite order there is a single
vacuum datum of trace $-1$ on $\TT^3$ with the periodic
signal of Theorem~\ref{t:rotating-light} which, for
each $u\in[1,U]$, is the limit of data with the first
observation of Theorem~\ref{t:elliptic-disk} for $n\to\infty$
and a final Kasner state of ratio $u$ on the same geodesic.
\end{corollary}

\begin{proof}
Use the exact patches alone with $w_*=(P_*,\kappa_*,0)$
and the targets of \eqref{e:elliptic-time}. Fix the
incoming argument $\varphi$. By \eqref{e:elliptic-spiral}
and continuity we may take $s_i\downarrow0$ with
$\theta=\theta_0$. The initial central twist is still
chosen by integration from $s_1$ and tends to
$-\kappa_*$. Thus the extensions converge to the
extension of one fixed inverted wave. For each $s_i$
send the final central point to $s=\infty$ in the
preceding geodesic argument. A limit of the initial
positions gives a geodesic which remains in the
development of the patch. Indeed all the terminal
pasts meet the initial slice strictly inside it
with a common margin, and on each bounded time
interval the curves stay in a compact coordinate
region by the speed estimates. Its Kasner limit
follows from Theorem~\ref{t:elliptic-scattering}.
As $s_i\to0$ the same bounded ball argument gives
arbitrarily many turns. Change to constant mean
curvature as before, retaining the exact solutions.
\end{proof}
\section{Confinement near simple Kasner velocities}
\label{s:simple-critical}

Can light keep sampling a nonconstant curvature profile
near a simple Kasner velocity? There are infinitely many
ratios at which a derivative of the twist has zero growth
rate. At $u=2$ there are two such derivatives, of orders
one and four. They can sustain a spatial variation of
the speciality index all the way to the singularity.
We show that free fall still selects a single limiting
value.

Use the positive eigenvalue $p_o(t)$ of $k$ at the centre
as unit, writing $\bar W=W/p_o$, $\bar D=D/p_o$ and
$\bar\tau=\int p_o\,\dd t$. For a compact interval
$I\subset(1,\infty)$ write $\cK_I$ for the constant
states $(K(1,u),0,0)$ with $u\in I$, including all
constant rotations.

\begin{theorem}\label{t:simple-critical}
Take $R$ sufficiently large, $M$ sufficiently high and
$\delta$ sufficiently small. Suppose that on embedded
radial balls of radius $4R$ in the barred units
\begin{equation}\label{e:simple-confined}
 \inf_{\cK\in\cK_I}
     \sup_{|z|\le4R}|\bar W-\cK|_{\bar D,M}<\delta
                 \qquad(0\le\bar\tau<\infty).
\end{equation}
On the ball of radius $R$, up to rotations of the axes,
the normalized fields converge exponentially to one of
the following profiles.
\begin{enumerate}
\item A constant Kasner state.
\item A self-similar vacuum solution of
\eqref{e:simple-stationary} below, with a nonzero spatial
derivative of $\Im\SI$. This possibility requires
$2\in I$.
\end{enumerate}
Every causal geodesic remaining in this ball for the
future tail has finite remaining affine length.
On each, $\Re\II\to\infty$ and $\SI,\mathcal P$ converge
exponentially to constants. The exponential rates can
depend on the solution.
\end{theorem}

The axes and the comparison ratio in
\eqref{e:simple-confined} can change freely with time.
Convergence of the fields holds through any prescribed
finite order by taking $M$ sufficiently high.

\subsection{The derivatives with zero rate}

First work near a single ratio $u$. Besides changes of
constant velocity, the nonnegative entries of
\eqref{e:low-words} in units $p_o=1$ are
\begin{equation}\label{e:simple-modes}
\begin{array}{c|cc}
 &D_3^j B_{11},\quad 0\le j\le 2u&D_2 B_{11},\quad u\le2\\ \hline
 \text{rate}&2-j/u&2-u .
\end{array}
\end{equation}
Indeed $u+1/u>2$. We construct exact families spanning
the indicated entries, together with angle, scale and
the three rotations. For $2u\notin\ZZ$ these are already
given by Section~\ref{s:exit-models}. The restriction
there on irrationality enters the identification of the
outgoing states. In a sufficiently small neighbourhood
the ratio in each family is constant and the other
parameters, except scale and rotations, have strictly
positive linear rates. Thus the only solutions of the
parameter equations remaining small for all future time
are Kasner.

Suppose $m=2u$ is an integer at least five. Take units
with $g=1$, so the diagonal is $K(m/2,m/2)$. Begin
\eqref{e:gowdy} at index zero with
\[
      V_0=1+r,\quad Y_0=q,\quad W_0=X_0=0,\qquad
            \dot r=-q^2,\quad \dot q=r q .
\]
Here the dot uses Gowdy time. These are exact fields
since $e^{\tau-P_0}q$ is constant, giving $Q_{0,x}$
with $Q_{0,\tau}=0$. Make $m$ steps with the $m$
independent constants in $f_0,\ldots,f_{m-1}$.
Their rates are $1,\ldots,m$ and their highest
derivatives of $Y_m$ have orders $m-1,\ldots,0$.
The variation in $q$ starts with unit spatial derivative
of $f_0$ in $e^\tau x$. Thus its derivative of order
$m$ in $Y_m$ is $\prod_{i=1}^m 2i$ by the same recurrence.
The variation in $r$ changes the Kasner angle.
Since $r^2+q^2$ is constant, every forward orbit of
this pair tends exponentially to an equilibrium.
Successive backward integration of the scalar equations
for the bounded $f_i$ gives exponential convergence to
zero. Indeed the limiting coefficient is positive at
each step and the forcing tends exponentially to zero.

For $u=3/2$ the reference diagonal in \eqref{e:toda} is
$(-1/3,-1/3,1/6)$. Keep the trace $-1/2$ and solve
the scalar Kasner constraint and trace for $d+r,k$
in terms of $d-r,a,b$. Indeed the derivative of
$dr+(d+r)k-a^2-b^2$ in $d+r$ at fixed trace and fixed
$d-r$ is $1/2$ there.
The difference $d-r$ changes the final angle and
\eqref{e:columns} still has full rank. The rate of $a$
is now zero. Forward confinement gives $b=0$ by its
positive rate. Then
\[
        (d-r)'=4a^2,\qquad a'=-(d-r)a
\]
again describes motion on circles in $(d-r,2a)$.
The same backward integration in \eqref{e:angles}
proves exponential convergence to Kasner.

\subsection{Two critical derivatives}

For $u=2$ use the diagonal $(2,-3,-6)$ with optical
rates $(9,4,1)$. Start with \eqref{e:rotating-seed}
using $z$ for its fibre, $w=(y,x)^t$ and an upper
triangular transverse coframe. In the notation of
\eqref{e:rotating-vars} put
\[
 T=\begin{pmatrix}B&BF\\0&L\end{pmatrix},\quad
 M=\begin{pmatrix}0&2a\\0&d\end{pmatrix},\quad
 P=\begin{pmatrix}s&b\\b&-s\end{pmatrix},\qquad
 H_*=-\tfrac c2 I-P+bJ .
\]
The added angular velocity $bJ$ keeps $T$ triangular.
Set $D=1-c/2+s$ in this calculation. The two constraints
and the condition on the translation used below are
\begin{equation}\label{e:simple-variables}
    Dd=2ab,\qquad c+c^2/4=s^2+b^2+a^2+d^2,\qquad
                      D\xi_2=b\xi_1 .
\end{equation}
Thus $s,a,b,\xi_1$ are free small variables. Adding the
commutator with $bJ$ in the matrix equations
\eqref{e:rotating-flow} gives, with $\chi=d^2+2a^2$,
\begin{equation}\label{e:simple-flow}
\begin{aligned}
 \dot a&=(-2s+\chi-c)a-bd,&
 \dot b&=(2s+\chi)b,\\
 \dot s&=2a^2-2b^2+d^2/2+\chi s,&
 (\log p)^{\displaystyle\cdot}&=-\chi,\\
 \dot c&=\chi c-d^2,&
 \dot d&=(\chi-c)d .
\end{aligned}
\end{equation}
The last line is \eqref{e:rotating-product}.
The equation $\dot\xi=(I+H_*)\xi$ preserves
the last condition in \eqref{e:simple-variables} since
$\dot D=\chi D-2b^2$.

Invert first along $z$ and then along $y$. To verify
the second symmetry, take $\rho=B=L=p=1$, $F=0$ on a
given slice by constant choices of units and coordinates.
Set $m=Mw+\xi$, $S=-cI/2-P$. For the first twist, using
the orientation $y,z,x$, one has
\[
 \lambda=1+|m|^2,\qquad
 \alpha=-m^t\dd w/\lambda,\qquad
                  \nabla_w\omega=2J(I+S)m .
\]
Indeed the time derivative of the connection in these
units is $-2Sm/\lambda+2m(-1+m^t S m)/\lambda^2$
and the matrix $S^{ij}$ in \eqref{e:twist-invert} is
$I+mm^t$. Hence $\omega_y=0$ by
\eqref{e:simple-variables}. The first transformed
connection $U\,\dd y+V\,\dd x$ can be taken independent
of $y$ in temporal gauge. Write $\omega_1$ for the twist
of the next fibre, before the second inversion.

The four remaining variables at the centre are
\[
 \xi_1,\qquad \zeta=\omega_o/\rho^2,\qquad
       \eta=U_o/(\rho^3 B),\qquad
       \zeta_1=(\omega_1)_o/(\rho^4 B^2) .
\]
Their equations are successively scalar affine with
coefficients
\[
      1-c/2-s-2b^2/D,\qquad 2,\qquad 3+c/2+s,\qquad
                           4+c+2s .
\]
In fact each unscaled twist derivative is obtained
from the preceding metric alone, and $U_t$ is determined
by the first inversion. To see the units explicitly,
after that inversion take
\[
 X=\frac{p x}{\rho B},\qquad
 Z=\frac{p}{\rho^4 A}
       \left(z+\int_0^x(V-FU)\,\dd x'\right),\qquad
 Y=\frac{p(y+Fx)}{\rho L},\qquad A=BL .
\]
In length unit $\rho^3 A/p$ the fibre form is
$\dd Z+(U/(\rho^3 B))\dd Y$, up to the constant
factor. This also sets the seed scales to one as in
Section~\ref{s:rotating-light}. In particular the
next squared length has unit $\rho^4 B^2$, as does its
twist. The final length unit is $\rho^7 A B^2/p$.
The spatial equations \eqref{e:twist-invert} recover
the potentials from the central values on any fixed
box. Thus all fields in the final triangular frame in
order $y,z,x$ are smooth functions of the seven small
variables and $X,Z$.

Here is the rank calculation at the origin. Denote
first variations by the quantities themselves in unit
scales, with the spatial primitive in $Z$ removed by a
fixed change of $z$. The twist equations give
\begin{align*}
 \omega&=\zeta+2\xi_1 x+2a x^2,\qquad \omega_t=2a,\\
 U&=\eta+(2a+4\zeta)x+4\xi_1 x^2+\tfrac83 a x^3,
                         \qquad U_t=2\xi_1+4a x,\\
 \omega_1&=\zeta_1+2b z+(6\eta+2\xi_1)x+
                    (8a+12\zeta)x^2+8\xi_1 x^3+4a x^4 .
\end{align*}
Indeed $U_x=2a+4\omega$. Before the second inversion
the connection has time derivatives $6U+U_t,-2b$ in
the $z,x$ directions and $\omega_{1,t}=U_x$.
Consequently in the final triangular frame
\begin{equation}\label{e:simple-column}
                    B_{11}=-2a-4\omega-8\omega_1
\end{equation}
at first order. In succession $\zeta_1,\eta,\zeta,
\xi_1,a$ give the nonzero leading derivatives of orders
zero through four in $x$, and $b$ gives the derivative
in $z$. The change in $s$ supplies the angle. The
angular velocity uses spatial derivatives of $\omega_1$
in the fibre shears. The remaining shear has no linear
term since $V_t$ and $F_t U$ vanish at first order.
Thus the angular velocity has lower degree, giving $x$
weight one and $z$ weight four.

\subsection{The limiting spatial profile}

The quadratic part of \eqref{e:simple-flow} preserves
$s^2+a^2+b^2$ and $ab$. Their compact regular level
curves carry periodic motion. In the full system the
product $C=c^2-d^2$ of
\eqref{e:rotating-product} is again nonnegative.
If $C>0$ on a confined orbit, then
$\int_0^\infty\chi\,\dd\tau<\infty$ and $c$ is bounded
away from zero. Thus $d$ decays exponentially and $c$
has a positive limit. Integrating $\dot s$ gives
$b\in L^2$ and convergence of $s$. Both $a,b$ tend
to zero by bounded derivatives, so
$s_\infty^2=c_\infty+c_\infty^2/4$. For $s_\infty>0$,
$b$ vanishes identically and $a$ decays exponentially.
For $s_\infty<0$ use $d=2ab/D$ in $\dot a$ and
$-2s_\infty-c_\infty>0$ to obtain the reverse.
All fields therefore tend exponentially to Kasner,
using the affine equations as before.

For $C=0$ the same constraints give
\begin{equation}\label{e:simple-stationary}
    d=\pm c,\qquad s=-c/2,\qquad b=\pm a,\qquad
               2a^2=c-c^2,\qquad \chi=c ,
\end{equation}
with the same sign in both places. These are equilibria.
Take the unique bounded solutions of the four affine
equations, also constant. In this solution $\rho$
is proportional to $e^{-\tau}$, $B$ is constant and
$A/p$ is constant. The final length unit is therefore
proportional to $e^{-7\tau}$. In the radial coordinates
with axes following the central triangular frame, the
metric is $e^{-14\tau}$ times a stationary metric.
Indeed the normalized fields are stationary in these
axes, as justified below, and the chart velocity is
then stationary by \eqref{e:radial-time}.
For small nonzero $a$, the derivative of $\Im\SI$ in
the second direction is nonzero throughout the fixed
ball. At first order its $z$ coefficient is $-16b$
times the nonzero incoming derivative with respect to
$B_{11}$ at $(2,-3,-6)$, by \eqref{e:ratio} and
\eqref{e:simple-column}. Spatial
derivative terms have lower weight, as in the curvature
test \eqref{e:curvature-test}.

\subsection{Comparison in the moving units}

We detail the regularity needed to apply
\eqref{e:rotating-attraction} at the critical ratios.
At $u=2$ the velocities of the two coordinates at
fixed labels are
\[
 \dot X=(1+c/2+s-\chi)X,\qquad
 \dot Z=(4+c-\chi)Z+H(X),\qquad H(0)=0 .
\]
Here $H$ also depends smoothly on the parameters, by
differentiating the primitive using $V_t-F U_t-F_t U$.
The coordinate along the last fibre drops out of the
fields. At the other ratios use the coordinates of
Section~\ref{s:residence}. In each case the relevant
coordinates contract uniformly backwards on the small
family. Extend the equations of the variables with
zero rates by a cutoff as in
Section~\ref{s:rotating-light}. In fact the circles
in the Gowdy case already remain small. At $u=3/2$,
$b$ decays backwards and the radius in $(d-r,2a)$
changes at speed at most $2b^2$ by \eqref{e:toda}.
In the equations for $(s,a,b)$ at $u=2$
a cutoff outside twice the chosen radius suffices.
The remaining variables stay small backwards by their
positive rates and triangular equations.

As in the relative rotation equation of
Section~\ref{s:rotating-light}, integrate the spatial
rotation from the identity at $-\infty$ relative to
the centre. If $L_o,L$ are the angular velocities at
the centre and the current label, the equation for the
difference from identity has skew left and right
coefficients and source $L_o-L$. In backward time of
length $l$ the source decays as $O(e^{-\nu l})$ by
coordinate contraction. Derivatives of fixed order $j$
cost at most $C_{j,\epsilon}e^{C_j\epsilon l}$ with
parameter radius $\epsilon$. Indeed the equations for
the zero rates have differential $O(\epsilon)$ and the
positive rates damp backwards. Triangular integration
preserves exponential contraction of the coordinates
with a smaller $\nu$. This proves smooth dependence to
the required order, including at the stationary profiles.
At first order the relative rotation preserves the
degree bound on the angular velocity. Its spatial
derivative cannot change the leading columns above.

Thus in all cases the family has the required rank on
\eqref{e:simple-modes}. Its tangent has no high words
and is invariant under \eqref{e:low-words} with only
nonnegative spectrum. Apply \eqref{e:rotating-attraction}
omitting just the scalar constraint, with $p$ denoting
the matched scale and $\dd\tau=p\,\dd t$. We can use
an intermediate radius between $R$ and $4R$ after the
fixed change of units at each reference ratio, since
$p_o/p$ stays close to its reference value. Allow the
central rotation in the matching to range over the
rotation group. One may choose the axes continuously
along the interval by simplicity. Differentiating the
rotated projections in \eqref{e:attract} adds at most
the angular speed times the difference, absorbed by
smallness since the speed is $O(\epsilon)$ plus the
modulation error.

The argument of Section~\ref{s:rotating-rigidity}
now gives one exact orbit shadowing the matched parameters
exponentially. Its backward differential has the required
bound also for the central rotation, by its skew equation
forced in the variation by the other variables.
The scale is recovered by integrating its logarithmic
derivative. This proves the asserted local
convergence in axes following the centre, with
exponential errors also in the angular speed and
$-\dot p/p$.

It remains to allow motion along the entire Kasner arc.
Use the continuous central reading
$u_o=-1-\lambda_{\min}(\bar k_o)$. By
\eqref{e:simple-confined} it stays in a slightly larger
interval $I'$ containing no additional critical ratios.
Around the finitely many critical ratios take disjoint
open intervals within the local comparison ranges.
Cover the compact remainder of $I'$ by finitely many
intervals $J$ whose closures lie in larger noncritical
comparison intervals $J^+$.

If $u_o$ ever belongs to $J$, restart the comparison
there. Throughout a stay in $J^+$ the model contains
the nearby Kasner arc. Thus smooth matching and
\eqref{e:simple-confined} give $D_*=O(\delta)$, and
the angle parameter of the model differs from $u_o$
by $O(\delta)$. This parameter is constant on exact
orbits, so by \eqref{e:rotating-attraction} its total
variation until first exit is $O(\delta)$, independently
of the duration. Taking $\delta$ small compared with
the fixed margins precludes exit from $J^+$. If none
of the $J$ is ever visited, continuity confines $u_o$
to one critical interval. This proves the profile
assertion.

\subsection{Selection by free fall}

Work in the matched units and the axes just obtained.
The geodesic equations are exponentially close to an
autonomous system through one derivative, by the chart
and connection formulas as in
Section~\ref{s:rotating-light}. At a constant Kasner
state put $\Sigma=\cG(K)$, $\mathbf K=\diag(K,0)$.
For position $z$ and $X=(v,a)\in S^3$ consisting of
velocity and inverse energy, the system is
\[
   \dot z=\Sigma z+v,\qquad
   \dot X=-\mathbf K X+(\mathbf K X\cdot X)X .
\]
The stationary alternative is a small smooth perturbation
of this system on the fixed ball. Use the full sphere
by reflection across $a=0$.

All eight equilibria are hyperbolic since the entries of
$\mathbf K$ are distinct and $\Sigma>0$. For small
$\lambda>0$ the function
\[
        \mathbf K X\cdot X-\lambda |z+\Sigma^{-1}v|^2
\]
has derivative at most
$-|\dot X|^2-c\lambda|z+\Sigma^{-1}v|^2$.
The bound controls the squared distance to the equilibria.
It persists with a smaller constant for the limiting
autonomous system after translating the function in
local coordinates to the nearby equilibria. Indeed its
derivative has a negative definite quadratic part there,
and one can cut off the translations in disjoint fixed
annuli where strict negativity holds.

The actual time derivative adds an integrable exponential
error. Thus the squared distance is integrable and tends
to zero by bounded speed. Continuity selects one limit.
Convergence is exponential by integrating the stable and
unstable parts at that equilibrium from opposite ends,
as in \eqref{e:residence-tail}, with the additional
exponentially decaying forcing. The affine length formula
of Section~\ref{s:rotating-light} has strictly negative
logarithmic derivative throughout the small neighbourhood.
Also $N/p$ tends to zero exponentially and
$(N/p)^4\Re\II$ stays positive and bounded away from zero.
The normalized Weyl readings at the limiting state give
the asserted convergence on the geodesic, completing the
proof of Theorem~\ref{t:simple-critical}.
\subsection{A transverse derivative on a bounded component}
\label{s:cylinders}

There is also an obstruction on the open side of the
interface. In a model invariant under translation in one
direction, a terminal region at constant angle cannot
have bounded cross section in the plane. The obstruction
persists for small errors in just a few transverse
derivatives. The contracting plane can have any inclination,
including one that varies across the section.

In volume coordinates $(y,z_1,z_2)$ write $\Pi$ for a
disk in a section $y=\mathrm{const}$ and use bars for
horizontal components. With $d=|D|$ put
\[
 n=S/|S|,\qquad
 U_X=|S|^{1/k_X}d^{-m_X/k_X}
                 \mu_X^{(m_X-1)/k_X}X,\qquad X=B,C .
\]
Use \eqref{e:surface-fields}, with $\mu_B=Q^2,\mu_C=P^2$.
Fix the ratio $u$ on the disk and keep $m_X,k_X$
at these values in the transverse derivatives.

\begin{theorem}\label{t:cylinders}
On the prescribed disks take $y=\theta$. For a fixed
digit bound one can choose $1<L<M$ so that at sufficiently
high finite order, outside a set of angles of arbitrarily
small Hausdorff dimension, the following holds for all
ordinary targets. For small $s>0$ no nonempty open
$G\Subset\Pi$ with $d>0$ in $G$, $d=0$ on $\partial G$,
$\sup_G d=s$ satisfies
\begin{equation}\label{e:cylinders}
 Q_F^-\le s^M\quad\text{in }G,\qquad
 |\partial_y\bar n|+
       \sum_{X=B,C}|\partial_y U_X^y|\le s^M
                  \quad\text{where }d\ge s^L\text{ in }G .
\end{equation}

For the exact equations \eqref{e:surface-fields} on a
disk of constant $u$, assume the frame has a closed spin
lift on each loop in $G$ in the coordinate trivialization.
Suppose $S,B,C,D,\mu_X^{\pm1}$ extend in sufficiently
high finite order and
$d^4\lesssim |S|\lesssim d^{1-\delta}$ for sufficiently
small fixed $\delta>0$. Then vanishing of the indicated
transverse derivatives throughout $G$ excludes such a
component of any size.
\end{theorem}

\begin{proof}
We first give a planar flux estimate. Let $W$ be a
compactly supported $C^1$ vector field whose direction
has even winding on every loop where it is defined.
On a segment $I$ transverse to $W$ with normal $\nu$,
\begin{equation}\label{e:cylinder-flux}
           \int_I |W\cdot\nu|\le\int_{\RR^2}|\Div W| .
\end{equation}
Indeed there can be no return to $I$. Between consecutive
hits close the trajectory by the intervening segment.
The direction of $W$ has the winding of the tangent
of this simple loop with corners rounded, since on
the segment it stays in the same open semicircle.
The winding is thus odd, also for a periodic orbit.
The flow from $I$ sweeps area without multiplicity,
so the flux across its moving image is integrable in
positive time. Apply the divergence theorem in this
strip along a sequence of times when the flux tends to zero.

Suppose the finite order assertion fails. Take $L,M/L$,
the comparison precision and the available orders tending
to infinity and $s\to0$. In the exact case instead keep
the fields fixed and use $s\to0$ just as a cutoff parameter.
Call an error negligible if it is $O(s^N)$ for every fixed
$N$ on each $G_a=G\cap\{d\ge s^a\}$, $a>1$ fixed.
All fixed constants in the estimates can be absorbed
in $s^{-o(1)}$ by taking $s$ sufficiently small.

On $G_a$ we may take $S=C\times B$ and use
\eqref{e:surface-fields} up to negligible errors.
We have the stated bounds on $|S|$ up to factors
$s^{\pm o(1)}$, and the frame lifts on every loop there.
Indeed use the common layer of \eqref{e:plateau} for
$d\ge s^a$, with Theorem~\ref{t:positive-row} as in
Theorem~\ref{t:closed-flux}. The signed fields and
$\mu_X^{\pm1}$ cost $s^{-o(1)}$ in each required fixed
order by \eqref{e:threshold} and \eqref{e:level-count}.
Consequently normalization and fixed differentiations
cost only powers of $s^{-1}$ on $G_a$. A negligible
quantity with such second derivative bounds has
negligible disk derivatives of first order, by differences
inside $G_{a+1}$.

We will apply \eqref{e:cylinder-flux} with a cutoff.
Let $F_0$ be a smooth scalar vanishing on $\partial G$
with the same $s^{-o(1)}$ bounds as the signed fields
and $|F_0|\le s^{-o(1)}d$. Suppose on $|F_0|\ge s^R$
in $G$, for each fixed large $R$, a field $W$ has even
winding, negligible divergence and
$|W|\le s^{-o(1)}|F_0|^\eta$ for a fixed $\eta>0$.
Then $W$ is negligible there, provided its first derivatives
cost only powers of $s^{-1}$. Indeed a value at least
$s^b$ would give a transverse segment with flux at least
$s^c$ in $|F_0|>s^{R+1}$ for some fixed $c$.
Cut off at $|F_0|\asymp t=s^J$ with $J\gg R+c/\eta$,
extending by zero. The added divergence has integral
at most $s^{-o(1)}t^{\eta-1/r}$ for fixed $r>2/\eta$.
In fact $\int_{|F_0|\le 2t}|\dd F_0|
\le s^{-o(1)}t^{1-1/r}$ by Taylor expansion on coordinate
intervals of length $t^{1/r}$. On each, the polynomial
has boundedly many monotone pieces and the integrated
derivative error costs $s^{-o(1)}t$. This contradicts
\eqref{e:cylinder-flux}.

Write $A=n^y$ and $U=U_X$, $k=k_X$. Equation
\eqref{e:surface-fields} gives $\lie_U n=-k(\Div U)n$,
using $n(U)=0$. Hence
\[
     \bar U A=-k A\Div_\Pi\bar U
           -k A\partial_y U^y+(\partial_y\bar n)(\bar U).
\]
For $X=B$ apply the cutoff argument with
\[
     W=|A|^{1/k_B}\bar U_B,\qquad F_0=D S^y .
\]
Here and below identities allow negligible errors.
The divergence is negligible by \eqref{e:cylinders}.
The frame is homotopic along each loop to
$(\sgn(A)\partial_y,\bar C,\bar B)$ since the
projections are independent. Thus $\bar B$ has even
winding. Also $|U_B|\le s^{-o(1)}d^\eta$ for some
$\eta>0$ since $1-\delta>m_B$. The bound by a power
of $|F_0|$ follows by interpolation with
$|W|\le s^{-o(1)}d^{-C_0}|F_0|^{1/k_B}$.
Since $|\bar B||\bar C|\ge |S^y|$, we conclude that
$A$ is negligible.

Now let $V$ be the quarter turn of $\bar n$ in the
disk. Write $\bar U_X=f_X V$ up to negligible errors
by orthogonal projection. Restricting $\lie_U n$ to
the disk gives
\[
        (1+k)f_X\Div_\Pi V+k V f_X=0 .
\]
Indeed $\lie_{f_X V}\bar n=f_X(\Div_\Pi V)\bar n$
and the extra terms are $U^y\partial_y\bar n+
A\,\dd_\Pi U^y$. Thus the next field for the argument is
\[
        W=|f_X|^{k/(1+k)}V .
\]
On loops where $f_X$ is nonzero the frame has the
parity of $V$. In the plane perpendicular to $n$
one can deform the $X$ direction to $\pm V$ since
its component along $V$ has fixed sign. The normal
$n$ can then be moved to the horizontal, proving the
claim in the coordinate trivialization.

For $X=B$ use $F_0=D\langle\bar B,J\bar S\rangle$,
where $J$ is the same quarter turn. The bound by a power
of $|F_0|$ follows as before since $k_B/(1+k_B)>0$.
This proves $\bar B$ negligible. Thus
$|\bar C|\ge s^{o(1)}|S|$ and for $X=C$,
\[
 |f_C|\ge s^{o(1)}|S|^{1+1/k_C}d^{-m_C/k_C}
                   \ge s^{o(1)}d^{-\eta}
\]
for some $\eta>0$, since $k_C<0$ and
$(1+k_C)(1-\delta)>m_C$. Now $k_C/(1+k_C)<0$,
so we may take $F_0=D$. This would make $W$
negligible even at a maximum of $d$, contradicting
the power bounds on $f_C$ and $|V|\to1$ there.
\end{proof}
\section{A winding criterion on the quotient circle}\label{s:orbit-winding}

In the presence of two translations the directions of the
initial eigenframe give a topological test. It involves no
derivatives of the frame. The nonzero twist constant is
essential to the argument. For the oscillatory picture in
this symmetry class see Berger, Isenberg and Weaver \cite{BIW}.

Use periodic coordinates $(y,z,x)$ of volume one with all
fields invariant in $y,z$. A subscript $H$ on a form denotes
its restriction to the translation planes. Put
\[
              K=(\mathcal V^x{}_y,\mathcal V^x{}_z).
\]
This covector is constant. The momentum equations give
$\partial_x K=0$. On each slice a translation depending
on $x$ makes the metric block diagonal locally. The mixed
$x,H$ entries of the Ricci tensor and lapse Hessian then
vanish, giving $\partial_t K=0$ by the spatial equations.

Use initial data $g=e^{-2L}\bar g$ with $\bar g,\bar g^{-1}$
and $\mathcal V$ bounded at sufficiently high fixed finite
Sobolev order. Assume a simple spectrum with ordered
eigenvalues in the Kasner entry range of
Proposition~\ref{p:exit}, and $|K|$ bounded below.
Let $\theta$ be an oriented periodic orthonormal coframe
of eigenforms for $\bar g$, passing to the double cover
of the circle if necessary. Define
\begin{equation}\label{e:orbit-winding}
    r_i=X_i^x,\qquad
    n_i=\operatorname{wind}_{x}(r_j,r_k)
                     \qquad ((i,j,k)\text{ cyclic}) .
\end{equation}
At most one $r_i$ vanishes at a point, since otherwise
$\dd x$ would be an eigenform and $K=0$. Positive length
changes do not affect the winding numbers, and constant
row signs can only change their signs.

\begin{theorem}\label{t:orbit-winding}
Take $L$ sufficiently large. Suppose the lifted incident
angles of Section~\ref{s:disks} lie in $E_A$ throughout
the quotient circle. If some $n_i\ne0$, a nonempty perfect
set of quotient labels has infinitely many curvature
excursions on incomplete causal geodesics. If the count
is locally unbounded throughout some open arc, one can
take a perfect set of labels with infinite ordinary tails.

The angle hypothesis holds for actual vacuum data with
nonzero winding. For each $U$ of Theorem~\ref{t:fixed-direction}
there is a nonempty relatively open set of analytic
translation invariant free coframes at that velocity
for which almost every quotient label has an infinite
ordinary tail in the resulting spacetime.
\end{theorem}

In the finite order assertion the assumption on the lifted
angle requires it to be constant by connectedness. We use
no transversality of this angle. In particular this is
a conditional criterion in the vacuum Cauchy data.

\subsection{Transport through a singular path}

At a free vertex write
\[
            K=\sum_i \nu_i r_i \theta_{iH}/D .
\]
Every regular reflection preserves this expression. Indeed
$v^x=0$ in \eqref{e:row-reflection}, since only $x$ derivatives
occur. Thus the same is true for a path with invertible
endpoints by rational continuation. We show that the three
winding numbers are carried by a signed permutation, even
if some intermediate determinants vanish.

Reflect row $i$ before reordering and write $d=D'/D$.
Then $r_j,r_k$ are unchanged. Where $r_k=0$ the identity
$\sum r_l\theta_{lH}=0$ gives
\[
  K=(\nu_i-\nu_j)r_i\theta_{iH}/D,\qquad
  r_i'=\frac{\nu_i-\nu_j}{\nu_i'-\nu_j'}\, d^2 r_i .
\]
Thus $(r_i',r_k)$ can be joined to
$(\epsilon r_i,r_k)$ by a straight segment avoiding zero,
where $\epsilon$ is the sign of the displayed velocity ratio.
The same holds with $j,k$ exchanged. These segments give
real changes of argument from the signed input pairs.
After the row permutation they still identify each output
argument with a fixed isometry of an input circle followed
by a real increment.

For clarity we verify continuation of these increments.
Use the full one-variable jet space, allowing independent
derivatives of the input rows. Work with $K\ne0$ and
the two endpoint determinants nonzero. At a generic
hypersurface of intermediate zeros the first vanishing
twist $W(\theta_i)$ occurs at regular input with
$r_jr_k\ne0$ and simple derivative in $x$. Indeed in
the preceding regular variables the twist is a linear
form in the derivatives of $\theta_{iH}$ with nonzero
differential since $\theta_{iH}\ne0$. Its derivative
uses the same linear form on the second derivatives.
The conditions on $r_j,r_k$ are independent of these
derivatives. Regular changes of jets can be reversed
with finitely many extra orders by \eqref{e:row-reflection}.

At this zero all three continued projections are nonzero.
In fact before permutation
\[
       r_i'=\tfrac12(\partial_x d)r_j r_k
          \left(\frac1{\nu_j+3\nu_i}-\frac1{\nu_k+3\nu_i}\right)
                       \qquad(d=0).
\]
The next step uses a different axis on a simple path.
The paired step in Lemma~\ref{l:path} has invertible
endpoint since the common exterior field differentiates
the twist transversely. Its inverse is regular there too.
Both angle changes extend, since the common projection
in each changing pair is nonzero at the singular vertex.
Thus one can continue through the path by regular or
paired steps outside codimension at least two. For each
successive regular endpoint the map onto its jets of
any prescribed order is a submersion by the finite
inverse, taking enough initial orders. This justifies
the same codimension count at each test.

The sum of the real increments, with the signs of
subsequent isometries applied, extends uniquely everywhere
on the stated domain. In a small jet ball the difference
of the endpoint arguments after applying the fixed isometry
has a local real lift, and the complement of the algebraic
exceptional set is connected there. The two lifts differ
by a constant multiple of $2\pi$. Composition holds by
continuity, with reverse steps using the inverse path.
This proves the winding assertion and also gives a
continuous rule for transporting arguments along a
comparison between two marks.

For the actual comparisons use the original invariant labels.
The inverse expansion of any fixed order there gives the
same $K$ to arbitrary prescribed exponential precision in
the depth, by reserving sufficient order. Indeed the two
mixed components are unchanged even formally by the forward
substitution. Their time derivatives vanish for every
invariant metric by the block calculation above. At positive
spatial order an exponential times a polynomial with
nonzero frequency must therefore vanish. Use generic free
velocities first and then specialize by the divisor
calculation. The same identity holds for the inverse
by composition. Conversion to the fixed labels has the
exponential cost in Section~\ref{s:doubling}, absorbed in
the Taylor remainder. The common lifted velocity can also
be substituted by \eqref{e:lift}.

Consequently at every mark each argument uses a pair of
norm at least $e^{-C d}$ at depth $d$. Indeed the rows,
inverses and velocities cost at most $e^{C d}$. Express
$K$ by eliminating any one term using
$\sum r_l\theta_{lH}=0$. In the comparison of
Theorem~\ref{t:levels} follow the predicted argument by
the short correction to the measured one. The quadrilateral
argument for the spin lift in Section~\ref{s:inertia}
applies to these lifts as well. More explicitly, at a
common point the exact paths from one corner compose
to the same rule on arguments. Moving each intermediate
prediction to its measured value along the short jet
segment keeps the endpoint pairs within an arbitrarily
small fraction of their norms, by the bounded path
lengths and the endpoint inverse bounds. Hence the
real lifts, after short corrections, select the same
branch around the quadrilateral. The initial inverse
reading has the same winding as the initial eigenframe
by the entry error and the lower bound on $|K|$.
On a circle ending everywhere at the same regular
vertex with determinant bounded away from zero the
last arrival depth is bounded by \eqref{e:counts}.
The later corrections are summable, giving the signed
permutation of the initial winding numbers there.

\subsection{An interval retains its last vertex at both ends}

On the full label set use Theorems~\ref{t:levels}
and~\ref{t:counts}, taking the nets on the quotient
and extending invariantly. Their proofs use the angular
margins, with no need for an inverse angle coordinate.
If $b$ has constant finite value $n$ on an open arc,
Corollary~\ref{c:maximal} on the product with the
translation torus gives final vertex $A_n$ and
$D=D_{A_n}\ne0$. The terminal free rows there have
the given $K$. Put $S=S_1$ at that vertex. Then $S_H$
is nonzero and has constant direction since $W(S)=0$.

Where $X^x\ne0$, for $X=B,C$, restricting
\eqref{e:surface-fields} to the translations gives
\begin{equation}\label{e:quotient-power}
       |S_H|=c_X |D|^{m_X}|X^x|^{-k_X}\mu_X^{1-m_X}
\end{equation}
with a positive constant on each component. Indeed
the angle of this vertex is fixed and
$\Div X=\partial_x X^x$. If $B^x$ is ever nonzero it
is nowhere zero on the arc by \eqref{e:quotient-power}
and $k_B>0$. Thus $|S_H|\gtrsim |D|^{m_B}$ there.
Otherwise $C^x$ is nowhere zero, and $S=C\times B$
gives $|S_H|\lesssim |C^x|$. Using $-1<k_C<0$ gives
\[
                |S_H|\gtrsim |D|^{m_C/(1+k_C)} .
\]
The constants here may depend on the arc. Both exponents
are strictly below one with a uniform gap for the angle
range. Since $Q_{A_n}^-$ and all available derivatives
of $W(S)$ vanish in this open set,
Theorem~\ref{t:positive-row} gives $|S|\lesssim |D|^{1-\delta}$
for $\delta$ smaller than this gap. Consequently $|D|$
is bounded below on the arc. Its endpoints have the
same count by continuity of $D$ and $R_{n+1}$.

\begin{proof}[Proof of Theorem~\ref{t:orbit-winding}]
On any connected open arc of bounded count, take the
open set where $b$ has its maximum. Every component keeps
its value at both relative ends and hence fills the arc.
If $b$ is bounded on the circle the common terminal vertex
is therefore regular everywhere. Its positive row has
fixed horizontal direction. Since
\[
     K\wedge\theta_{1H}=(\nu_3-\nu_2)r_2r_3
                                    \,\dd y\wedge\dd z/D,
\]
either $r_2,r_3$ are nowhere zero, or one vanishes
identically and the other and $r_1$ are nowhere zero.
Every winding number is zero, contrary to transport.

The points of locally unbounded count thus form a nonempty
closed set $Y$. Each complementary interval keeps its
constant value at both endpoints. On every relative
neighbourhood in $Y$ the count is unbounded, since a bound
there would also bound all adjacent intervals meeting
a smaller neighbourhood. This rules out isolated points,
and $\{b\ge n\}$ is relatively open dense in $Y$ for
every $n$. Their intersection contains a nonempty perfect
set by nested disjoint closed neighbourhoods. For local
unboundedness on a full arc apply Proposition~\ref{p:branch}
on its product with a translation disk. Projection of the
resulting perfect set onto the quotient gives uncountably
many labels by the packing dimension bound with exponent
larger than two. This compact projection contains a nonempty
perfect subset.

For realization write
\[
    a=(2,\cos x,\sin x)^t,\quad b=\diag(\nu)a,\quad
    b_\perp=b-\frac{a\cdot b}{|a|^2}a .
\]
Take as the three columns of the coframe
\[
              b_\perp/|b_\perp|^2,\qquad
                 a\times b,\qquad a/|a|^2 .
\]
The first two columns have cross product $a$, the determinant
is one and $K=(1,0)$. To impose the remaining momentum equation
multiply the first row by $e^\psi$. This keeps $K$ unchanged
and subtracts $\mu_1\partial_x\psi$ from $\mathcal P_x$ in
\eqref{e:free-frame}. The unmodified $\mathcal P_x$ is odd.
Indeed at $-x$ the coframe matrix is the matrix at $x$
multiplied on the left by $\diag(1,1,-1)$ and on the right
by $\diag(1,-1,1)$. Thus $\psi$ can be periodic and analytic.
The first winding number remains one. The construction of
Theorem~\ref{t:fixed-direction} preserves the translations
by uniqueness of the principal series. The initial winding
and nonzero $K$ persist under small changes of these free
data. At any quotient label with infinite count there are
nonzero coefficients $c_r$ of arbitrarily small rate by
\eqref{e:fixed-last}. These are analytic functions by normal
convergence of the volume series on a complex neighbourhood.
The same coefficients are nonzero almost everywhere, proving
the ordinary conclusion by
Theorem~\ref{t:ordinarytail} and translation invariance.
\end{proof}

\subsection{An average twist without translations}

There is a remnant of the twist constant on a closed surface
carried by a common exterior field. Consider any finite simple
path of free reflections which leaves one $X$ unchanged.
Thus in the original numbering one axis is never reflected.
Use signs and orders at the two ends such that
$\theta_i\wedge\theta_j=\iota_X\mathrm{vol}$, with $i,j$
the other two axes. Assume invertible endpoints near a closed
two-sided surface $\Sigma$ tangent to $X$. Intermediate zeros
are allowed. Take a defining function $x$ near $\Sigma$ and put
\[
 \mathrm{vol}=\dd x\wedge\sigma,\qquad \lambda=\iota_X\sigma,
 \qquad \chi=\Div_\sigma X,\qquad a=\Div X-\chi .
\]
Here $a$ is the normal expansion rate, so that
$\lie_X\dd x=a\,\dd x$ on $\Sigma$. At each end define
\[
          R\lambda=(\dd x\circ\mathcal V)|_{T\Sigma},
      \qquad R=(\nu_i-\nu_j)r_i r_j/D^2,\qquad r_l=X_l x .
\]
Indeed the restrictions of $\theta_i,\theta_j$ are
$(r_j/D)\lambda,-(r_i/D)\lambda$, respectively.

\begin{proposition}\label{p:average-twist}
There is a probability measure depending only on $X,\sigma$
for which the two averages of $R$ agree. In fact $R_+-R_-$
either changes sign or vanishes identically. The winding of
$(r_i,r_j)$ on each loop in $\Sigma$ is preserved up to sign.

Suppose $R_-$ is strictly of one sign, $a$ is strictly of one
sign and at the final vertex $X$ is a contracting direction.
Then the final rows cannot satisfy \eqref{e:surface-fields}
if the final angle is constant along $X$. For variable angle a
necessary condition, writing $m,k,\mu$ for the corresponding
coefficients in \eqref{e:surface-fields}, is
\begin{equation}\label{e:average-twist}
 2\inf_\Sigma |ka|
 \le \|\chi\|_\infty\osc_\Sigma k
       +\|Xm\|_\infty\osc_\Sigma\log(|D|/\mu).
\end{equation}
\end{proposition}

\begin{proof}
Choose $Y$ tangent to $\Sigma$ with $\lambda(Y)=1$. With
$M,H$ as in \eqref{e:path-matrix}, let
$P=MH^{-1}M^t$. We claim
\begin{equation}\label{e:twist-transfer}
 2(R_+-R_-)=XF+2\chi F,\qquad F=P(Y,Y).
\end{equation}
At regular jets $P=\sum_l\alpha_l\otimes\alpha_l/d_l$
in the notation of Section~\ref{s:inertia}. To allow
continuation before restricting to $\Sigma$, take any local
one-form $n$ annihilating $X$ with $\lie_X n=0$, and write
$n=\iota_Z\iota_X\mathrm{vol}$. Then
$[X,Z]=-(\Div X)Z$ modulo $X$. At a reflection in $\alpha$
put $s=\alpha(Z)$. By \eqref{e:row-reflection} the change in
$n(\mathcal V Z)$ is
\[
 s\,n(v)=\frac{s}{d}\dd\alpha(X,Z)+\frac{s^2}{2}X(d^{-1})
       =\tfrac12 X(s^2/d)+(\Div X)s^2/d .
\]
Thus the quadratic form $n\mapsto P(Z,Z)$ on the annihilator
of $X$, differentiated by $\tfrac12\lie_X+\Div X$, gives
the change in $n\mapsto n(\mathcal V Z)$. This tensor
identity extends by Lemma~\ref{l:path} and rational
continuation. Evaluating at $n=\dd x$, $Z=Y$ subtracts
$2aF$ from $XF$ in the Lie derivative, proving
\eqref{e:twist-transfer}.

For every $C^1$ function $F$, the integral of
\[
  2\Div_\sigma\big(X F(F^2+\ep^2)^{-1/4}\big)
  =\frac{F^2+2\ep^2}{(F^2+\ep^2)^{5/4}}(XF+2\chi F)
         -\frac{2\chi F\ep^2}{(F^2+\ep^2)^{5/4}}
\]
vanishes. The last term tends uniformly to zero and the
first multiplier is bounded below by a positive constant.
This proves the sign assertion. Separating the range of
$X+2\chi$ in $C(\Sigma)$ from the open positive cone gives
the asserted measure by the Riesz representation theorem.

For the winding, order the two rows with the active row first.
With the same choice of exterior product at every vertex the
successive changes of basis are
\[
              T_l=\begin{pmatrix}\tau_l&d_l\\-1/d_l&0\end{pmatrix}
\]
up to fixed row signs, chosen here to give this display.
Lift their action on arguments by sending $\pi/2$ to $0$
for $d_l>0$ and to $\pi$ for $d_l<0$. At a generic intermediate
zero, Lemma~\ref{l:path} gives a regular two-step product
and $d_ld_{l+1}<0$ on both sides. The composed lift sends
$\pi/2$ into $(0,\pi)$ on either side by monotonicity and
antipodal symmetry. It therefore extends, since the limiting
image vector is nonzero. As in the transport of arguments
above, the exceptional jets have codimension at least two
by independence of the twist and its $X$ derivative in the
preceding regular variables. The lifted action of the product
extends by connectedness of the complement in small jet balls.
Applying it to $(\theta_i(Y),\theta_j(Y))$ proves the assertion.

Finally let $s=\theta_1(Y)$ in the final ordering, with
$\theta_1$ the expanding row. Put $h=\log(|D|/\mu)$.
For any constant $c$, equation \eqref{e:surface-fields}
gives, with $g=s\exp((1-m)(h-c))$,
\[
       Xg=-\big(ka+(1+k)\chi+(Xm)(h-c)\big)g .
\]
Indeed $\lie_X\lambda=\chi\lambda$. For any $k_0>-1$
constant along $X$ the density $|g|^{1/(1+k_0)}\sigma$
therefore changes under the flow at relative rate
\[
           -\frac{ka+(k-k_0)\chi+(Xm)(h-c)}{1+k_0}.
\]
This scaling holds also at zeros by the scalar flow equation.
If $k_0=k$ and $Xm=Xk=0$ the rate is strictly of one sign.
The same follows if \eqref{e:average-twist} fails, taking
$k_0,c$ at the midpoints of the ranges of $k,h$.
Conservation of the integral under pullback forces $s=0$.
This would give $R_+=0$, contradicting the sign assertion.
\end{proof}
\section{An average of the velocity on a translation orbit}
\label{s:translation-means}

There is a second test on the quotient circle. It uses
the mean of a two by two block of the velocity. In the
example below the three winding numbers all vanish.

Keep the assumptions and the coordinates of
Theorem~\ref{t:orbit-winding}. Write $H$ for the plane of
translations and $V_H$ for the horizontal block of a matrix
$V$, projecting along $\partial_x$. Use the mean over the
$x$ circle, denoted by brackets. Take a constant $Y\ne0$
in $H$ with $K(Y)=0$. Write $\nu_{j,n}$ for the three
velocities of $A_n$, including the incident scale.

\begin{theorem}\label{t:translation-means}
Suppose
\[
              \langle\mathcal V_H(0)\rangle Y=\lambda Y .
\]
If the count is bounded, it has a common value $n$ and
\begin{equation}\label{e:translation-mean}
             \lambda=\langle\nu_{j,n}\rangle
                          \quad\text{for some }j .
\end{equation}
Hence excluding this equality at all possible last
vertices gives a perfect set of quotient labels with
infinitely many curvature excursions on incomplete
geodesics.

For example, take any bounded digit ratio $U$ in
Theorem~\ref{t:fixed-direction} and use the analytic
free coframe
\begin{equation}\label{e:translation-example}
             \dd y+q(x)\dd z,\qquad \dd z,\qquad
                         \dd x+c\,\dd z ,
\end{equation}
with $c\ne0$ constant and $q$ periodic and nonconstant.
For $L$ sufficiently large all three winding numbers
are zero and almost every quotient label has an
infinite ordinary tail.
\end{theorem}

\begin{proof}
For either translation $Z$ the two-form $\dd Z^\flat$
has zero divergence by the Killing equation and
$\Ric(\g)=0$. Its time-space components with both indices
raised, multiplied by the spacetime volume density,
are $-2\mathcal V^i{}_Z$, since $N^2=\det g$. Thus
$\langle\mathcal V_H\rangle$ is constant.

Under bounded count we have a common last vertex and
a regular terminal coframe throughout the circle by
Section~\ref{s:orbit-winding}. The mixed velocity tends
uniformly to its free value $V$ there. Indeed the depth
of the last arrival is uniformly bounded and the
comparisons on the permanent waits in
Section~\ref{s:terminalrows} are summable with arbitrary
fixed exponential accuracy. In the finite expansion at
the limiting free data, a spatial factor in the principal
frame decays at least at rate $Q^2$ up to polynomials
in time, since the growing self twist vanishes.
Off the diagonal the parity in
Section~\ref{s:polynomials} requires, for entry $ij$,
either factors of rates $g_i,g_j$ or the third factor
and a self twist, where $g_i=h+\nu_i$. The rate is
therefore at least $|\nu_i-\nu_j|+2Q^2$, as in the
proof of Proposition~\ref{p:weighted}. This suffices
after conjugating back to the coordinate frame.

Let $a$ be the constant direction of the horizontal
part of the terminal positive row. If $a(Y)\ne0$,
then $VY$ is horizontal and
$a(VY)=\nu_{1,n}a(Y)$. Integration gives
\eqref{e:translation-mean}. Otherwise $VY$ is parallel
to $Y$ at every point. The corresponding eigenvalue
is one of the two negative ones with a fixed index
by simplicity. Integration gives the other case.
The perfect set follows by the closed set argument of
Theorem~\ref{t:orbit-winding}.

For \eqref{e:translation-example} the determinant is one
and the free momentum equation \eqref{e:free-frame}
holds, since the last row of the mixed velocity is
constant and the differentiated coframe contributes
only off the diagonal. In fact
\[
        K=(0,c(\nu_3-\nu_2)),\qquad V\partial_y=p\partial_y
\]
for the incident velocity. The twist constant and
the means persist exactly in the convergent solution.
For the means, expand the divergence equation above by
spatial degree. The integral of each positive degree
of $\mathcal V_H$ has zero time derivative, as its
right side is a spatial derivative. At a generic
constant incident velocity the degree is a finite sum
of exponentials of nonzero frequencies, so its mean
vanishes. Continuity at every fixed degree gives the
identity at $U$ by the divisor calculation in
Section~\ref{s:polynomials}. At time zero the series
for $M/Z^2$ converges by division in the small initial
scale of Theorem~\ref{t:fixed-direction}. The equality
for $K$ was checked in Section~\ref{s:orbit-winding}.

Thus $\lambda=p$ and every nonempty descending path
has strictly smaller positive velocity. For the
remaining possibility we give a version of the argument
directly on the free rows below. Applied on a lift of
the circle, Proposition~\ref{p:half-translation} gives
nonzero ordinary determinants at arbitrarily late
vertices. The last assertion of
Theorem~\ref{t:fixed-direction} applies. The projections
$r_i$ for the free coframe are constant with $r_2 r_3\ne0$,
so the initial approximation gives the stated windings.
\end{proof}

\subsection{A bounded profile on a half-line}

The same argument has a local use in the absence of
spacetime symmetries. For a fixed finite
simple path with regular endpoints use
$\mathsf P=MH^{-1}M^t$ from \eqref{e:path-matrix},
with $H$ here the path matrix. In the translation
coordinates put
$J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
For free rows depending only on $x$ the horizontal
blocks at the two ends satisfy
\begin{equation}\label{e:translation-flux}
          V_{+,H}-V_{-,H}=\tfrac12 J\partial_x
                                  (\mathsf P|_H) .
\end{equation}
Indeed at a regular step write $a$ for the column of
horizontal components of the reflecting row,
$d=W/(4\nu_i)$. Then $W=\det(a,\partial_x a)$ and
the change in the block is
\[
 2\nu_i I+
 J\left(\frac{\partial_x a}{d}
       +\tfrac12 a\partial_x(d^{-1})\right)a^t
                 =\tfrac12 J\partial_x(aa^t/d).
\]
The sum and its derivative extend across all
intermediate zeros by Lemma~\ref{l:path}.

\begin{proposition}\label{p:half-translation}
Use \eqref{e:translation-example} on a half-line,
with constant irrational ratio and constant speeds.
Fix an integer $m\ge1$. Take $q$ nonconstant of class
$C^k$ for a sufficiently large finite $k$ depending on
$m$ and the speeds. Suppose $q$ and its derivatives
through order $k$ are bounded on a sequence tending
to the infinite end. Then somewhere on this half-line
the first $m$ ordinary determinants are simultaneously
nonzero.
\end{proposition}

\begin{proof}
Write $D_i=D_{A_i}$. If the first $m$ do not occur
together, $D_m$ vanishes identically. In fact
where $D_m\ne0$ each earlier determinant is nonzero
on a dense open subset. If $D_i=0$ on an open
subinterval, take the first such index there and
shrink the subinterval to have all preceding
determinants nonzero. The positive row at $i-1$
is integrable throughout this subinterval. Every
further descending determinant is zero there by
the dilation argument of Corollary~\ref{c:terminal-tree}.

Choose the greatest $n<m$ with $D_n$ nonzero somewhere.
Then $n\ge1$ since $q'$ is nonzero somewhere.
On a component of $D_n\ne0$ the final
positive row is integrable. The two bounds in the
proof of \eqref{e:quotient-power} give
$|S_H|\gtrsim|D_n|^{1-\delta}$ with some $\delta>0$
near any finite endpoint. By the finite path estimate in
the proof of Theorem~\ref{t:positive-row},
$|S|\lesssim|D_n|^{1-\delta/2}$ there. Indeed the
initial determinant and velocities are fixed, the
finite list of jets is bounded near the endpoint and
every required derivative of $W(S)$ vanishes on this
component. Thus the component has no finite endpoint
in the interior. The same two bounds apply on the
given sequence tending to infinity, since the constants
in \eqref{e:quotient-power} are fixed throughout and the
remaining bounds use the jets at the point in question.
Hence $|D_n|$ is bounded below there.

Now $\mathsf P$ in \eqref{e:translation-flux} is bounded
along that sequence. Averages up to its points give
the same limit on $Y=\partial_y$ as at entry. The
constant horizontal direction of the
final positive row gives $p=\nu_{j,n}$ exactly as in
\eqref{e:translation-mean}, impossible for $n>0$.
\end{proof}

\subsection{Leaving a simple zero surface tangentially}

The preceding profile arises near a different kind of
boundary from the one in Proposition~\ref{p:front-exponential}.
Here the incident twist has a simple zero. The slow field
runs along the zero surface and then leaves it, possibly
with arbitrarily high order of contact. An offset in the
other contracting direction makes the first reflection
produce the two translations in the limit.

Use the coordinates and rows of \eqref{e:front-rows},
with $\xi(0)=0$, and take $u(0)>2$ irrational. Suppose
\[
      f=\xi_x=h(y,z,x)\big(\zeta(x,y)-z\big),\qquad
      h(0)\ne0,\qquad \zeta(0,0)=\zeta_x(0,0)=0 .
\]
Thus $X$ is tangent at the origin and $Z$ transverse.
Write $v(x)=\zeta(x,0)$.

\begin{proposition}\label{p:tangent-profile}
Fix $m\ge1$. Take the rows and velocities of sufficiently
high finite regularity. Suppose that for sequences
$x_i\to0$, $\lambda_i,A_i\downarrow0$, $a_i\in\RR$, we have
\[
 \frac{A_i}{\lambda_i}\to0,\qquad
 B_i=\frac{\lambda_i a_i}{A_i},\qquad
                \lambda_i B_i^2\to0.
\]
On intervals $[-R_i,0]$ with $R_i\to\infty$ put
\[
       q_i(s)=\frac{\lambda_i}{A_i}
                       (v'(x_i+\lambda_i s)-a_i).
\]
For sufficiently large fixed $k$ assume that
\begin{equation}\label{e:tangent-profile}
 \inf_i\dist_{L^2(-1,0)}(q_i,\RR)>0,\qquad
     \|q_i\|_{H^k(-R,0)}\le C\sqrt R
                                  \quad(1\le R\le R_i).
\end{equation}
Then the first $m$ ordinary determinants are simultaneously
nonzero at points of $y=0$ arbitrarily close to the origin.

Take also a retained disk of Theorem~\ref{t:select}
with $y=0$ and use the recovered rows $S_{F,j}/D_F$
at $F=A_l$ regular near the origin, with the
hypotheses above. At sufficiently high finite order
one has $b\ge l+m$ arbitrarily close to the origin on
this disk.
\end{proposition}

For example let $v(x)=\exp(-1/x^r)$ for $x>0$, zero
for $x\le0$, with $r>0$. Take $x_i\downarrow0$,
$\lambda_i=x_i^{r+1}/r$, $A_i=v(x_i)$, $a_i=0$.
Then $q_i\to e^s$ on compact intervals with all fixed
derivatives, so \eqref{e:tangent-profile} holds by
taking $R_i$ to increase sufficiently slowly.
The same test applies to
$v(x)=x^d\sin(x^{-r})$ for $x>0$, zero for $x\le0$,
with $d$ sufficiently large for the given finite
regularity. Take $x_i^{-r}=2\pi i$, the same $\lambda_i$
and $A_i=x_i^d$. The limit is $-\cos s$.

\begin{proof}
Pass to a subsequence converging in $C^{k-1}$ on
compact intervals, with limit $q$ nonconstant.
By the integral bound there is a sequence tending to
$-\infty$ where the derivatives of $q$ through order
$k-1$, including $q$ itself, are bounded. Choose $k$
for Proposition~\ref{p:half-translation} and the finite
reflection calculations below.

We describe the changes of scale, dropping the index
$i$. Choose $M\to\infty$ with $B^2=o(M)$ and
$\lambda M\to0$. Put $z_*=v(x_i)+MA$ and use
\[
 \begin{aligned}
 x&=x_i+\lambda s,\qquad
 z=z_*+A(w+c B t),\\
 y&=y_0(z)+M^2 A^2\lambda t,\qquad
 y_0'=-\xi(y_0,z,x_i),\qquad y_0(z_*)=0 .
 \end{aligned}
\]
Here $t$ is a spatial variable. Freeze the coefficients
at $(0,z_*,x_i)$, denoting the values by a star, and use
\[
       E_j=\nu_j+3p,\qquad
                c=\frac{2p_*}{h_* E_{2,*}} .
\]
On bounded boxes in $s,w,t$ with $s\le0$ one has
\begin{equation}\label{e:tangent-scale}
 \begin{aligned}
 \frac{\omega}{M^2 A^2\lambda}
   &=\dd t+O\big((1+|B|)/M\big),\\
 \frac{f}{MA}
   &=-h_*+O\big((1+|B|)/M+\lambda\big),\\
 \frac{\lambda f_x}{A}
   &=h_*(B+q_i(s))+o(1),\qquad Zf=-h_*+o(1).
 \end{aligned}
\end{equation}
The estimates hold with the fixed derivatives needed
for $m$ steps. Indeed the variation of each smooth
coefficient is $O(\lambda+A(1+|B|)+M^2 A^2\lambda)
=O(\lambda)$, also for the derivatives after rescaling.
Changing $y$ in $\zeta$ costs $O(A(1+|B|)+M^2 A^2\lambda)$,
and the corresponding cost in $\lambda\zeta_x/A$
is $o(1)$. The term from $h_x$ costs $O(\lambda M)$.
Integrating $f$ from $x_i$ at fixed $y,z$ gives the
first estimate, since the initial $\dd z$ component
is cancelled by $y_0'$ up to $O(M^2 A^2\lambda)$.

Reflect once in row one and sort. With $d=b_1^2 f/(4p)$
the new second row is $-\theta_1/d$. The new first
and third rows are respectively
\[
 \begin{aligned}
  &d\theta_2+\left(-\frac{b_1 b_2 f_x}{2E_2 f}
                                      +O(1)\right)\theta_1,\\
  &d\theta_3+\left(\frac{b_1 b_3 Zf}{2E_3 f}
                                      +O(1)\right)\theta_1 .
 \end{aligned}
\]
This is \eqref{e:row-reflection}, using $u>2$.
Divide the three pulled back rows by $MA^2,MA\lambda,
MA\lambda$, respectively. By \eqref{e:tangent-scale}
the limits up to nonzero constant factors are
\[
              \dd w-c_0 q(s)\dd t,\qquad
              \dd t,\qquad \dd s-c_1\dd t,
  \qquad c_0=\frac{2p(0)}{h(0)E_2(0)},\quad
         c_1=\frac{2p(0)}{h(0)E_3(0)} .
\]
In the first row the terms with $B$ cancel by the
choice of $c$. The errors in this cancellation are
$O((1+B^2)/M+\lambda(1+|B|))+o(1)$.
The $\rho\,\dd z$ term in the third row costs
$O(A(1+|B|)/\lambda)=o(1)$ since $a_i\to0$
by $v'(0)=0$ and the bound on $q_i(0)$.

The changes used have constant Jacobian and the
row multipliers are constant, so they preserve
nonvanishing of each determinant by
\eqref{e:row-reflection}. In fact the common row
multiplier given by the inverse square root of the
Jacobian compensates the volume change and the remaining
constant multipliers transform by the velocity matrices.
The limiting velocities are constant. With translation
variables $-w,t$ we can apply
Proposition~\ref{p:half-translation}. At some fixed $s$
the required subsequent determinants are nonzero at
$w=t=0$, so they are nonzero there for all large $i$.
These points lie on $y=0$.

For the actual disk suppose $b\le l+m-1$ on a
neighbourhood. Use Corollary~\ref{c:maximal} and
Theorem~\ref{t:levels} with the cut below all these
levels. The finite path determinant identities from
$F$ are exact there and $D_{A_{l+m}}=0$. This
contradicts the preceding calculation.
\end{proof}
\section{One periodic Killing direction}\label{s:circle-action}

With a single translation we can use periods on the quotient
in place of the two twist constants. A sign change of the
incident eigenlines forces an essential closed curve if the
number of passages is bounded. Along that curve the period
of the twist must vanish.

Use coordinates $(y,z,x)$ on $\TT^3$ of period one,
$Y=\partial_y$ and $\sigma=\dd z\wedge\dd x$. Bars denote
projection to the quotient torus. For $Y$-invariant vacuum
data in the entry range of Section~\ref{s:orbit-winding}
drop the lower bound on the twist and use instead
\begin{equation}\label{e:circle-period}
          \kappa=\iota_{\overline{\mathcal V Y}}\sigma .
\end{equation}
This form is closed by the momentum constraint. The three
ordered eigenlines have sign characters
$\chi_i\in H^1(\TT^2,\ZZ/2)$ on the quotient. Call a class
$q\in H_1(\TT^2,\ZZ)$ admissible if
\[
   q\ \text{is primitive},\qquad
   \chi_i(q)=0\quad(1\le i\le3),\qquad \int_q\kappa=0 .
\]

\begin{theorem}\label{t:circle-period}
Take sufficiently high fixed finite order and $L$
sufficiently large. Suppose the lifted incident angles
lie in $E_A$ on the entire torus. If some $\chi_i\ne0$
and there is no admissible class, the number of passages
is unbounded. In fact for every $j\ge0$ it is unbounded
on every connected component of $\{b\ge j\}$.

For every irrational $U>1$ of bounded digits there are
analytic vacuum data satisfying these conditions, with
incident pair $(U,1)^t$ and just one continuous spatial
symmetry. In these examples almost every quotient label
has an infinite ordinary tail on an incomplete geodesic.
\end{theorem}

For example, independent periods over the rationals exclude
all admissible classes. A nonzero multiple of a primitive
integral cohomology class also suffices if its reduction
modulo two differs from a nonzero $\chi_i$.

\subsection{Periods on a terminal patch}

Suppose the count has finite maximum $n$ on such a
component. Use the whole prescribed set as in
Section~\ref{s:orbit-winding}, passing to the finite
translation cover orienting the three eigenlines.
Write $G$ for the open set of maxima in this component
and use $D,S,B,C$ at $A_n$ there. By
Corollary~\ref{c:maximal}, $D\ne0$ in $G$ and $D=0$
along its entire boundary. Indeed even at the boundary
of the component the count is below $j$ by openness.
Use the corresponding statements at the entry if $n=0$.
The fields may be read invariantly under $Y$.

On $G$ the terminal row signs under deck transformations
are the original three characters in the order prescribed
by the path to $A_n$. Indeed the initial readings near the
eigenrows can be given these signs, and each reflection
commutes with the row signs up to its permutation by
\eqref{e:row-reflection}, including by continuation at
singular paths. The comparisons of Theorem~\ref{t:levels}
then keep these signs since the short corrections are
unique. We use the spin comparison in
Section~\ref{s:inertia} on loops projecting to contractible
loops in the original quotient. On these loops the initial
frame already has a closed lift.

We record why \eqref{e:circle-period} has the same periods
on $G$ when evaluated with the terminal free matrix. In
density one coordinates the projected evolution is
\[
     \partial_t(\mathcal V Y)^a
                 =\partial_b(N^2\nabla^bY^a),\qquad a,b=z,x ,
\]
where the indices of the spatial connection are raised
before restriction. This follows from \eqref{e:spatial}
by the Killing equation and $YN=0$, using
$\nabla_i\nabla^iY^a=-\Ric^a{}_iY^i$. The tensor in
parentheses on the right is skew. Thus $\partial_t\kappa$
is exact, even for spatial evolution alone.

In the formal forward substitution every positive spatial
order in $\kappa$ is closed for arbitrary invariant input.
Indeed its exterior derivative has zero time derivative.
At order $2l>0$ all the free weights have sum $2l$ in
the convention of \eqref{e:abs-table}, so no corresponding
frequency is identically zero. Compare exponential polynomials
at general velocity and then apply Lemma~\ref{l:divisors}.
Each such closed correction has zero periods. To see this,
vary the input by a common constant length scaling.
Its infinitesimal change in the correction is $4l$ times
that correction by homogeneity. Split the variation by a
partition of unity into changes supported in disks of the
quotient. Each resulting variation is closed and supported
in a disk, hence exact. The same argument applies locally
on a neighbourhood of any given compact loop.

By formal inversion the inverse substitution preserves
periods to each order as well. On a compact part of $G$
the last arrivals have bounded depth by \eqref{e:counts}.
Read the inverse at common times tending to infinity on
the last wait as in Section~\ref{s:terminalrows}.
The remainder tends uniformly to zero after conversion
to the original labels, taking sufficiently many orders
as in Section~\ref{s:orbit-winding}. The free mixed matrix
is unchanged by free time translation and converges to
the terminal one. This proves the period assertion.

\subsection{The projection of the contracting plane}

Write $d=|D|$, $s=S(Y)$. We may use volume
$\dd y\wedge\sigma$ with a new area form $\sigma$,
absorbing the positive speed $p$ of $A_n$. Indeed replacing
the volume by $p$ times itself divides $D,S,B,C$ and
the velocity densities by $p$, preserving the equations
and the twist form. The factors $\mu_X$ of
\eqref{e:surface-fields} are now constant. Throughout $G$,
Theorem~\ref{t:positive-row} gives
\begin{equation}\label{e:circle-bound}
     |S|\lesssim d^{1-\delta},\qquad
                 |X\log d|\lesssim d^{-\delta}\quad(X=B,C)
\end{equation}
for sufficiently small fixed $\delta>0$. The constants
are allowed to depend on $n$.

We will use the following observation several times.
Suppose a one-form on the covering torus is nonvanishing,
smooth to order two and closed on an invariant open set
and extended by zero off that set. Suppose there is a
smooth function $F$ on the set, with the same zero
boundary, extending in high finite order to the torus,
such that the form is $O(|F|^\epsilon)$, $\epsilon>0$.
Here $F$ is nonzero inside. Then the extension of the
form is closed as a distribution. Indeed cut off where
$|F|\asymp t$ and use
\[
       \int_{|F|\le 2t}|\dd F|\lesssim t^{1-1/r}
                   \qquad (r>1/\epsilon)
\]
as in Section~\ref{s:cylinders}, with $r$ derivatives
available. It suffices that $F$ be defined smoothly
across the boundary, with uniform bounds, and one can
restrict the cutoff to the chosen open set.

If the form has nontrivial sign character under the
deck translations then it is exact, since translations
act trivially on cohomology. A primitive is $C^1$ on
the torus and smooth to order three inside. The image
of the complement has measure zero. At a boundary
point where $F$ vanishes to order at least $r$ the
oscillation on a ball of radius $\rho$ is
$O(\rho^{1+r\epsilon})$ by the power bound. Cover by
$O(\rho^{-2})$ such balls. The remaining boundary is
covered by countably many regular arcs cut out by
derivatives of $F$. On each arc use the one dimensional
critical value theorem. The open exterior contributes
only countably many values. Thus if the open set is
nonempty it contains a regular level circle of the
primitive.

First suppose $s\ne0$ somewhere. On that open set put
\[
 h=|s|^{1/k_B}d^{-m_B/k_B},\qquad
              V=h\bar B,\qquad U=(s h)^{-1}\bar C .
\]
Both fields are divergence free and $\sigma(U,V)=1$.
Indeed apply \eqref{e:surface-fields} to $Y$ and use
$1+1/k_B=-1/k_C$, $m_B/k_B=-m_C/k_C$.
In particular $[U,V]=0$. By \eqref{e:circle-bound},
$h\lesssim |sD|^\epsilon$ for some uniform $\epsilon>0$,
since $1-\delta>m_B$. The field $V$ is complete. Both
$V\log d$ and $V\log|s|$ are bounded, using also
$h\lesssim d^\delta$ after decreasing $\delta$.

In fact on each component $G'$ of $\{s\ne0\}$ either
$G'$ fills the covering torus or all orbits of $V$
are periodic with a common period. To see this, take
a point $o$ and the maximal open interval $I$ of
its $U$ orbit. Write $\phi,\psi$ for the flows of
$U,V$ respectively. On $I\times\RR$ the map
\[
                   (t,r)\longmapsto\psi_r\phi_t(o)
\]
has derivatives $U,V$, by commutation. The maximal
$U$ interval at the image is exactly $I-t$ since
$\psi_r$ is a diffeomorphism preserving $U$. Hence
the image is invariant under both local flows and
fills $G'$. If two parameters give the same point,
their difference acts by translation on the whole
strip, by equality of the maximal intervals and
uniqueness of the flows. Thus $G'$ is the strip modulo
a discrete translation group, with Euclidean area.
Finite area requires a lattice of rank two when
$I=\RR$ and a vertical period otherwise.

If $G'$ is the whole torus, $s$ orients the first
row and $\iota_V\sigma$ is a nonvanishing closed form.
Under the character hypothesis the slow field then
has nontrivial character, making this form exact,
a contradiction. If $G'$ has boundary, the period
and the bounds on $V\log d,V\log|s|$ force the
orbit diameter to tend to zero approaching the boundary.
These small orbits are simple contractible circles
when taken once around. But the frame of $S,B$ on
the circle has the parity of its tangent by the
deformation in Section~\ref{s:cylinders}, since $s\ne0$.
This is odd, contrary to the closed spin lift.
Hence $s=0$ on $G$. In particular the conclusion on
every proper component of maxima uses no character
or period condition.

\subsection{A closed curve of zero period}

Use a fixed metric on the quotient with area form
$\sigma$ and write
\[
    S=a\iota_L\sigma,\qquad a=|S|,\quad |L|=1,\qquad
             \bar X=x_X L\quad (X=B,C).
\]
These expressions are possible since $Y\in\ker S$.
Where $x_X\ne0$, the equation for $S$ becomes
\begin{equation}\label{e:circle-tangent}
   \Div(w_X L)=0,\qquad
           w_X=(a d^{-m_X}|x_X|^{k_X})^{1/(1+k_X)} .
\end{equation}
In fact divide the equation by $x_X$ and collect the
coefficient $1+k_X$ of $\Div L$.

If $x_B$ is nonzero somewhere, apply the observation to
$w_B\iota_L\sigma$ or to its product with $\sgn(x_B)$.
Their characters are those of $S$ and $B$, respectively.
Here $F=D a x_B$ extends smoothly by contraction of $S$
with a quarter turn of $\bar B$ up to sign.
The bound $w_B\lesssim |F|^\epsilon$ follows from
\eqref{e:circle-bound}, $k_B>0$ and $a\gtrsim d^4$
by the determinant identity, decreasing $\epsilon$
as needed.
Otherwise $|x_C|\gtrsim a$ since $S=\iota_B\iota_C
(\dd y\wedge\sigma)$ and $\bar B=0$. Using $k_C<0$
and $1-\delta>m_C/(1+k_C)$ gives
\[
              w_C\lesssim a d^{-m_C/(1+k_C)}
                         \lesssim d^\epsilon .
\]
Apply the observation with $F=D$, now using $C$ in
place of $B$.

In either case project the regular level circle to the
original torus and take the resulting embedded leaf once
around. It is a leaf of a nonsingular line field in the
open set, so the projection can only introduce a covering
multiplicity. Along this leaf the tangent orients the
projection of $X$ and the normal orients $S$. Thus all
three characters vanish on it. If contractible it again
has odd frame parity. Indeed one can project $X$ to its
nonzero horizontal component within $\ker S$ and the
resulting horizontal pair turns once. This is impossible.
The class of the leaf is therefore primitive. Finally
the terminal free matrix preserves $\ker S$, so it takes
$Y$ into the plane over the leaf tangent. The period of
$\kappa$ is zero by the period comparison. This contradicts
the absence of an admissible class and proves the finite
order assertion.

\subsection{Breaking the second translation}

We construct the analytic examples directly in the free
momentum equation. Start with the columns in the proof
of Theorem~\ref{t:orbit-winding}, replacing $x$ there
by $\pi x$, and use the same periodic momentum correction.
Under $x\mapsto x+1$ the last two rows change sign.
Write $V=\theta^{-1}\diag(\nu)\theta$.
We have $V^x{}_y=1$ and $V^z{}_y$ is odd in $x$.
By adding periodic functions of $x$ to $z,y$, preserving
the volume and $Y$, arrange
\[
                      VY=\partial_x+cY
\]
with $c$ constant. Thus $\kappa=-\dd z$ for the free
matrix, and the nonzero character is $\dd x$ modulo two.

Put
\[
    H=V^z{}_x,\qquad K=V^x{}_x,\qquad J=V^z{}_z .
\]
The function $H$ is nonconstant. It is the $z$ component
of $V^2Y$ and vanishes precisely where $Y,VY,V^2Y$ are
dependent. This happens at a zero of one of the three
entries of the original first column and fails at a
generic $x$ by the distinct speeds and the column formula.

Choose a nonzero analytic periodic $A(x)$ with
$\int A H'\,\dd x=0$. Set $s=\epsilon A(x)\cos(2\pi z)$
with small $\epsilon\ne0$. For a function of zero $x$
mean let $\partial_x^{-1}$ take its primitive of zero
$x$ mean. Define
\[
 F=\partial_x^{-1}(-2H\partial_xs-sH'),\quad
 t=-s(K-J)+s^2H+\partial_x^{-1}\partial_z F,\qquad
 R=I+(tY+s\partial_x)\otimes\dd z .
\]
Replace $\theta$ by $\theta R$. The mixed matrix becomes
$\widetilde V=R^{-1}VR$, still with
$\widetilde VY=\partial_x+cY$. In the $x,z$ block its
diagonal changes by $-sH,sH$, the $z,x$ entry stays
$H$ and the $x,z$ entry increases by
$t+s(K-J)-s^2H$. In \eqref{e:free-frame} the connection
trace increases by $H\,\dd s$. Consequently the momentum
changes by exactly $\dd F$. Multiplying the first row
by $\exp(F/\mu_1)$ restores the constraint without
changing the mixed matrix.

Every infinitesimal isometry of a torus metric commutes
with $Y$ when $Y$ is Killing. Indeed connected isometries
preserve the harmonic representatives of a cohomology
basis, which form coordinates locally by integration
where their wedge is nonzero. Such an open set exists
by the cup product. The bracket vanishes there and hence
everywhere by the Killing equation. For the corrected
free metric a symmetry preserving $\widetilde V$ must
then also commute with $\partial_x$ and
$\widetilde V\partial_x$. Its components depend only on
$z$. Writing them as $W^i$, the $z$ equation is
$W^x H'=H\partial_zW^z$, whence $W^x=0$ and $W^z$ is
constant by periodicity and nonconstancy of $H$. The
$x$ equation gives $W^z\partial_z(K-sH)=0$, so $W^z=0$.
The $y$ equation gives $\partial_zW^y=0$.

Apply Theorem~\ref{t:fixed-direction} on the sign cover.
The principal series descends by invariance under constant
row signs. The initial characters agree by closeness,
and the periods agree exactly by the formal period
argument and convergence at the initial slice. There
is still only one infinitesimal symmetry for large $L$.
Otherwise take normalized Killing fields orthogonal to
$Y$ in the rescaled metrics and pass to a limit using
the elliptic Killing equation and smooth convergence.
This contradicts the free calculation. Unbounded count
gives nonzero analytic volume coefficients at arbitrarily
small rates by \eqref{e:fixed-last} and the height bound
in Section~\ref{s:counts}. Their simultaneous nonvanishing
almost everywhere gives infinite count there, and
Theorem~\ref{t:ordinarytail} gives the asserted ordinary
tails. This proves Theorem~\ref{t:circle-period}.

\subsection{An area bound at a change of the slow direction}

The period test also gives an estimate before the last
passage. We use two families of arcs on the quotient.
A bound for their intersections will allow both arcs
to be shorter than a full turn.

Suppose the two nontrivial characters are equal to
$\chi$ and work on the double cover associated to $\chi$.
Let $\kappa$ have integral periods on the original torus
with reduction modulo two independent of $\chi$.
On an open subset $G$ of the cover take a regular
$Y$-invariant coframe reached by a finite path from the
initial free coframe, with possible intermediate zeros.
Use $B=\theta_1\times\theta_2$, $C=\theta_3\times\theta_1$
at the endpoint, and write $\kappa_*$ for
\eqref{e:circle-period} there.

\begin{proposition}\label{p:circle-area}
Let $V,W$ be compactly supported $C^1$ fields in $G$
parallel respectively to $\bar B,\bar C$, with supports
in $\theta_1(Y)\ne0$ and $\theta_3(Y)\ne0$ respectively.
Then
\begin{equation}\label{e:circle-area}
 \begin{gathered}
  4\int_G |\sigma(V,W)|\,\sigma\le N(V)N(W),\\
  N(V)=\int_G\big(|\Div_\sigma V|+4|\kappa_*(V)|\big)\,\sigma .
 \end{gathered}
\end{equation}
The estimate holds also if both supports use
$\theta_1(Y)\ne0$. In a coordinate disk the two period
terms may be omitted, with no character or period
assumption.
\end{proposition}

\begin{proof}
The endpoint form has the initial periods on $G$.
Indeed at a regular reflection in row $\alpha$ the
change is $\tfrac12\dd(\lambda\alpha(Y)^2)$ by
\eqref{e:row-reflection}, using $Y$ invariance. The
sum of the primitives is
$\tfrac12(MH^{-1}M^t)(Y,Y)$ as in
\eqref{e:twist-transfer}, so this holds across singular
paths too. The argument below only needs these periods
and transport of the spin lift. Thus it applies as well
on terminal patches with the comparisons above.

Pass to the cylinder obtained by quotienting the plane
by the kernel of the period on the covering lattice.
In the disk stay in the plane. Here each nonstationary
orbit is simple and any two lifted orbits of different
families intersect at most once. Otherwise we get
a simple closed curve, either periodic or consisting
of two arcs, by using two consecutive intersections
on one of them and the joining arc of the other.
Intersections are transverse by $\theta_1(Y)\ne0$
on the first arc.

We explain the spin comparison for this curve. The
frame can be taken to be the dual ordered basis
$e_1,e_2,e_3$ with a fixed choice of orientation.
Along the $V$ arc we may use the pair $Y,\bar B$
to specify a frame, by completing with a cross product.
In the dual basis this amounts up to fixed signs to
replacing $e_1,e_3$ by $Y,e_3$ and projecting the
second vector off the first. The deformation uses
$\theta_1(Y)\ne0$, by straight interpolation from
the appropriate sign of $e_1$ to $Y$.
On the other arc use $e_3,e_2$ in the same way with
$\theta_3(Y)\ne0$, or $e_1,e_2$ in the variant.
The projected tangent can point either way along
each arc, with fixed sign on it.

At the two corners the comparison of these deformations
with rounding the tangent gives the same lift choice.
Indeed with the chosen signs the space of bases at a
corner is connected. The coordinates of $Y$ in the
basis range in the intersection of the specified open
half spaces, with connected fibre the oriented linear
maps fixing $Y$. The projected vectors stay independent
there, so turning the tangent by the angle of modulus
below $\pi$ gives a continuous comparison. The two
corners use opposite directions of this comparison.
Thus the tangent after rounding has the parity of the
transported frame in the coordinate trivialization.

For a contractible loop this is impossible since the
tangent turns once. An essential loop on the cylinder
projects to $2q$
with $q$ primitive and $\chi(q)=1$. Indeed the kernel
of the integral period on the original lattice is
generated by such a $q$ by independence modulo two.
The lifted frame on $2q$ has odd spin parity. On one
turn along $q$ the initial orthogonal frame changes by
a half turn, either lift of which squares to $-1$.
But the tangent of an embedded essential circle has
even parity. Indeed identify the
cylinder with the punctured plane by the exponential.
Both the tangent and the coordinate frame turn once.

Call an orbit segment short when the integral of
$|\kappa_*|$ along it is less than $1/2$. In the disk
use all segments. Each short arc is simple and any
two short arcs of different families intersect at
most once even on the torus. Indeed any loop obtained
from one or two such arcs has zero period by integrality
and lifts to a closed loop on the cylinder.

Put $g=|\sigma(V,W)|$. On any short $W$ arc the
integral of $g$ in flow time is at most $N(V)/2$.
Indeed sweep the arc by the forward $V$ flow, omitting
stationary points. Stop each curve at
$a(t)=\int_0^t|\kappa_*(V)|\,\dd s=1/2$, evaluating
on the moving point. Before stopping, the swept strip
has multiplicity one by the intersection assertion.
Its area Jacobian starts at $g$ and has logarithmic
derivative $\Div_\sigma V$. Multiply it by
$(1-2a(t))_+$ and integrate its negative derivative.
The upper bound is the integral of
$(\Div_\sigma V)_-+2|\kappa_*(V)|$ over the surface.
The remaining weighted cross section tends to zero
along a sequence of times by finiteness of the swept
area. This gives the claimed bound.

Finally write $\phi_t$ for the $W$ flow and $a(t,x)$
for its analogous integral. The function
\[
    H(x)=\int_0^\infty(1-2a(t,x))_+ g(\phi_t x)\,\dd t
\]
is bounded by $N(V)/2$. For $h>0$,
\[
 \int_0^h (1-2a(t,x))_+g(\phi_t x)\,\dd t
 \le H(x)-H(\phi_h x)+2a(h,x)N(V)/2 .
\]
Indeed on the remaining portion the weights differ
by at most $2a(h,x)$, on a short segment from
$\phi_h x$ or a limit of such segments. Integrate,
divide by $h$ and change variables in the translated
term. Letting $h$ decrease to zero gives
\eqref{e:circle-area}, since the positive part of the
divergence again has half its absolute integral.
\end{proof}

For example suppose the free velocities in the chosen
volume are constant, $(p,-p\sqrt{\lambda},-p\lambda)$
with $\lambda=(3+\sqrt5)/2$. At this angle each step
changes the slow direction. Set $s=D\theta_1(Y)$,
$t=D\theta_3(Y)$ and use
\[
 V_0=\frac{|s|^\lambda}{D^2}\bar B,\qquad
 W_0=\frac{D^2}{|t|^{1+1/\lambda}}\bar C,\qquad
 Q=\frac{|s|}{|t|^{1/\lambda}} .
\]
On the common domain we have
\[
  |\sigma(V_0,W_0)|=Q^{\lambda+1},\qquad
  |\kappa_*(W_0)|=p(1+\lambda)Q .
\]
In particular \eqref{e:circle-area} tests the
$(\lambda+1)$st power of a ratio of consecutive
vertical entries by taking the two fields with
cutoffs. The divergences before cutoff use only
twists. For cyclic $i,j,k$ put
\[
 H_i=\left(
 \frac{|D\theta_i(Y)|^{\nu_i-\nu_j}}{|D|^{2\nu_i}}
 \right)^{1/(\nu_j-\nu_k)} .
\]
Evaluation of the first momentum identity in
\eqref{e:two-momenta} on $Y$, with cyclic relabelling,
gives
\[
 \Div_\sigma(H_i\bar X_k)=
 -\frac{W(\theta_i)}{(\nu_j-\nu_k)\theta_i(Y)^2}
                      \kappa_*(H_i\bar X_k),
\]
since $\kappa_*(\bar X_k)=
-(\nu_i-\nu_j)\theta_i(Y)\theta_j(Y)$. The choices
$i=1,3$ give $V_0,W_0$ respectively.

There is a corresponding bound using two successive
twist forms. At the same angle let a prime denote the
next ordered frame and set $q=s^2/(D D')$ where
$D'\ne0$. Then
\[
 \kappa_*'=\kappa_*+\tfrac12\dd q,\qquad
 W_0'=V_0/q^2,\qquad
 \Div_\sigma W_0'=-4\kappa_*'(W_0')/q .
\]
Indeed $C'=B$, $t'=s$, and
$\lambda+1+1/\lambda=4$.

\begin{corollary}\label{c:circle-area-next}
In Proposition~\ref{p:circle-area} take $V=fW_0'$
and $W=hW_0$ with the same support restrictions and
$D'\ne0$ on the first support. For every interval
$J$ of length one,
\[
 \begin{gathered}
 4\int_{\{q\in J\}}
       |fh|\,\frac{Q^{\lambda+1}}{q^2}\,\sigma
 \ \le\ N_{\kappa_*'}(V)N_{\kappa_*}(W),
 \\
 N_\eta(Z)=\int_G\big(|\Div_\sigma Z|+8|\eta(Z)|\big)\,\sigma ,
 \end{gathered}
\]
integrating on the left only on the common support.
\end{corollary}

\begin{proof}
Use short arcs of length below $1/4$ in the respective
forms. They are simple as before since the forms
have the same periods. Two intersections in $\{q\in J\}$ would yield a
loop of $\kappa_*$ period of modulus below
$1/4+1/4+1/2=1$. Thus the two intersections lift to
the same pair of arcs on the cylinder, which is
impossible. Sweep only from intersections in this
band, replacing $g$ in the integral argument by
$\mathbf 1_{\{q\in J\}}g$ and the weights by
$(1-4a(t))_+$. This gives the stated factors.
\end{proof}

\subsection{The jump at the edge of a region of constant count}

An unbounded sequence of counts might at first appear
possible by nesting regions inside one another, with
one more passage in each successive region. The period
condition also restricts how the open regions can meet.

\begin{theorem}\label{t:circle-gap}
Under the finite order hypotheses of Theorem~\ref{t:circle-period}
write $O_j=\operatorname{int}\{b=j\}$ on the quotient.
Whenever $O_n\ne\varnothing$, for at least one of
$j=n,n+1$ there is a point
\[
     o\in\partial O_j,\qquad b(o)=j,\qquad
                     o\in\overline{\{b\ge j+2\}} .
\]
If there are no such points for all sufficiently large
$j$, there is an open set of locally unbounded count.
It contains a perfect set of quotient labels with
infinite ordinary tails on incomplete geodesics.
\end{theorem}

\begin{proof}
Suppose at every point of $\partial O_j$ with $b=j$
there is a neighbourhood with $b\le j+1$. We first
show that on each component of $O_j$ either $Y$ is
parallel to $B$ or $sD$ is bounded away from zero.
Here and below we use the rows at $A_j$, working on
the orienting cover as before.

On $\overline O_j$ we have $R_j=D^2$ by continuity
from Corollary~\ref{c:maximal}. Thus at the indicated
boundary points $D\ne0$. Locally there we may take
$j\le b\le j+1$ and use a regular coframe at $A_j$
throughout. Indeed the comparisons of
Theorem~\ref{t:levels} are exact since
$h_\infty\ge h_{j+1}$ by Corollary~\ref{c:maximal}.
With $\alpha=\theta_1$ put
$f=W(\alpha)/(4p)$. The open set $\{f\ne0\}$ is exactly
$O_{j+1}$ locally. On this set the new positive row is
integrable. Consequently $O_j$ is locally invariant
under $\bar B$. In fact along a $B$ orbit in $f\ne0$
reaching $f=0$ in finite time, the Riccati equation
\eqref{e:holonomy-transport} gives a zero of order
$2u-1$, as in Section~\ref{s:closed-surfaces}.
This is impossible since $2u-1$ is nonintegral and the
available order exceeds it. Thus $\{f\ne0\}$, and also
the interior of its complement, are locally invariant.

We explain the use of closed forms when the field
need not vanish at this part of the boundary.
Apply the observation following \eqref{e:circle-bound}
on a component and all its deck translates, extending
by zero elsewhere. We still have the bound by
$C|F|^\epsilon$ with the same smooth functions $F$,
but allow boundary points with $F\ne0$ if there is a
local smooth nonvanishing field preserving the open
set and annihilated by the form there. In a flow box
the extension then has the form $a(x)\,\dd x$,
where $x$ is transverse and $a$ is bounded, zero off
the selected intervals. It is closed and its primitive
maps the complement of these intervals to a null set
by absolute continuity. Cutting off near $F=0$ as before
gives closedness everywhere. The global primitive for
a nontrivial character is now Lipschitz, as is seen
also by smoothing the form and taking limits. At
$F=0$ it is differentiable with zero derivative by
the power bound, and the same covering argument applies
there. Thus we still obtain a regular level circle.

Use first $V$ on a component with $s\ne0$, with
$F=sD$. Where $F\ne0$ on its boundary, $\bar B$
gives the required flow box. The field $V$ is complete
by the bounds on $V\log|sD|$ and local invariance.
As in the proof of Theorem~\ref{t:circle-period} the
component consists of periodic orbits with a common
period. Hence its closure misses $sD=0$, since otherwise
we again obtain small contractible orbits. This proves
the second alternative on the entire component of
$O_j$ in question.

On a component with $s=0$ throughout, if $x_B$ is
ever nonzero, use \eqref{e:circle-tangent} with $X=B$
on a component of $x_B\ne0$. At boundary points with
$F=D a x_B\ne0$ use $\bar B$ again. The regular
level circle contradicts the period condition exactly
as before. Thus $\bar B=0$, proving the first alternative.

Now suppose both $j=n,n+1$ satisfy the initial
neighbourhood assumption. At any point of $\partial O_n$
with $b=n$, take a small disk as above. Throughout
$O_{n+1}$ in this disk $Y$ is parallel to the new slow
field. Indeed join any such point to the centre by a
segment and stop at the first zero of $f$. This places
a zero of the new determinant in the closure of the
same component. In particular the new twist form
$\kappa_+$ vanishes. With $\kappa_*$ the twist form at
$A_n$, we have
\begin{equation}\label{e:circle-jump}
           0=\kappa_+=\kappa_*+
                     \tfrac12\dd\big(\alpha(Y)^2/f\big)
                     \qquad\text{in } O_{n+1}
\end{equation}
by \eqref{e:row-reflection}.

It follows that no component of $O_n$ has $sD$ bounded
away from zero. Such a component cannot fill the torus
by the exact form argument for $V$. At each of its
boundary points $b=n$ and $\alpha(Y)\ne0$. But then
on the segment just used, $\alpha(Y)^2/f$ becomes
unbounded while its derivative stays bounded.

We are left with $Y$ parallel to $B$ on $O_n$.
At a point of $\partial O_n$ with $b=n$ use the same disk.
The reflection must exchange the contracting directions.
Otherwise the new slow field is the old one, giving
$\alpha(Y)=0$ throughout $O_{n+1}$ there, which would
force $f=0$. Thus $1<u<2$. The new third row is
$\pm\alpha/f$, so $\alpha(Y)\ne0$ on $O_{n+1}$.

Use the volume with $p$ constant. The horizontal part
of $\alpha$ does not vanish at the centre. Straighten
its kernel in local area coordinates, so that
\[
 \alpha=a(\dd z+v\,\dd y),\qquad
      f=-a^2 v_x/(4p),\qquad
       \kappa_*(\partial_x)=(p-\mathcal V^y{}_y)v .
\]
The last identity uses $\alpha\mathcal V=p\alpha$.
Equation~\eqref{e:circle-jump} gives on $v_x\ne0$
\[
 v v_{xx}=A v_x^2,\qquad
          A=2-\frac{p-\mathcal V^y{}_y}{2p}.
\]
At the centre $\mathcal V^y{}_y=-p(1+u)$, so on a
smaller rectangle $0<c\le A\le c'<1/2$.
No component of $v_x\ne0$ on an $x$ line can end
inside it. Indeed
$\partial_x\log|v_x|=A\,\partial_x\log|v|$,
so at such an end $v$ must tend to zero and
$|v_x|\gtrsim |v|^{c'}$. This makes $|v_{xx}|$
unbounded.

Consequently $O_n$ is locally invariant along these
$x$ lines, tangent to $\bar C$ there. We may now
use \eqref{e:circle-tangent} with $X=C$ and $F=D$,
using these lines at boundary points with $D\ne0$.
Again the regular level circle is impossible. This
proves the assertion for $O_n$.

Under the last hypothesis all sufficiently high $O_n$
are therefore empty. A sufficiently high superlevel
is open and nonempty by Theorem~\ref{t:circle-period},
and no open part of it has bounded count.
Apply Proposition~\ref{p:branch} as in
Section~\ref{s:orbit-winding}, now projecting away
only one translation.
\end{proof}

\subsection{A jump past the next change of direction}

Put $a_j=\lfloor u_j\rfloor$ for the ratio at $A_j$.
The slow exterior field at $j$ is retained for $a_j$
steps, becoming the fast contracting field at the last
one. Theorem~\ref{t:orbit-rank} allows us to follow a
boundary through this entire run.

\begin{theorem}\label{t:circle-era}
Under the hypotheses of Theorem~\ref{t:circle-period}
let $O_n\ne\varnothing$, and suppose $a_m=1$ for some
$m\ge n$. For at least one $n\le j\le m+1$ there is
a point
\[
    o\in\partial O_j,\qquad b(o)=j,\qquad
                o\in\overline{\{b\ge j+a_j+1\}} .
\]
Thus for a continued fraction with infinitely many
digits one, absence of such points for all sufficiently
large $j$ implies the conclusion on infinite ordinary
tails in Theorem~\ref{t:circle-gap}.
\end{theorem}

\begin{proof}
Take the first such $m$ and suppose no indicated point
exists. At each boundary point with count $j$ in the
given range there is a disk with $j\le b\le j+a_j$
and $D_j\ne0$. Again the comparisons are exact there
by Corollary~\ref{c:maximal}. With $B_j$ the slow field,
the $a_j+1$ successive ordinary determinants after $j$
are on the alternating path preserving $B_j$. Indeed
even after the exchange the first row still annihilates
this field, and the next determinant uses only that
row. The last determinant vanishes throughout the disk.
The finite order assertion of Theorem~\ref{t:orbit-rank}
applies on each orbit arc, with the order fixed by
the digit bound. In particular the largest $k$ with
$D_{j+k}\ne0$ is constant along it. Thus $O_j$ is
locally invariant under $\bar B_j$, since it is the
interior of the set with $k=0$ by
Corollary~\ref{c:maximal}.

The first part of the proof of Theorem~\ref{t:circle-gap}
now gives the same alternatives on each component of
$O_j$. Either $Y$ is parallel to $B_j$ or $s_j D_j$
is bounded away from zero, where $s_j=S_{1,j}(Y)$.
We claim that whenever $n\le j\le m$ and $O_j$ is
nonempty,
\[
      Y\parallel B_j\ \text{on }O_j,\qquad
                         O_{j+a_j}\ne\varnothing .
\]
Here $j+a_j\le m+1$ since $a_i$ decreases by one
at each step up to $m$.

There is a boundary point of count $j$ since otherwise
$O_j$ would be both open and closed in $\{b\ge j\}$,
contrary to Theorem~\ref{t:circle-period}. At any such
point take a disk as above and let $j+k$ be its maximum
count, $1\le k\le a_j$. On the set of maxima the new
slow field is parallel to $Y$. Indeed join each maximum
to the centre by a segment and stop at the first zero
of $D_{j+k}$. As before this excludes the second
alternative for that component of $O_{j+k}$. If $k<a_j$
we get $Y\parallel B_j$ on an open set of maxima.
The first row at $j$ is then horizontal, so its twist
vanishes there by invariance. This contradicts
Corollary~\ref{c:maximal}, since $D_{j+1}$ must be
nonzero somewhere on that open set. Thus $k=a_j$.

Suppose now a component at $j$ has $|s_j D_j|$ bounded
below. It has a boundary and its boundary has count
$j$. The field $V$ from the proof of
Theorem~\ref{t:circle-period} is smooth and nonvanishing
near the closure, so its common period on the component
gives a periodic boundary orbit $\Gamma$. Work on the
orienting cover. In a tube about $\Gamma$ covered by
the preceding disks the open set
$U=\{D_{j+a_j}\ne0\}$ is locally invariant under $V$
by the same orbit argument. It accumulates on $\Gamma$.
On $U$ the new fast contracting field is $\pm B_j$,
and the new slow one is parallel to $Y$.

Take a short transverse interval to $\Gamma$ and the
return map for one turn, defined on a neighbourhood
of its central fixed point. This increasing map
preserves a finite measure positive on each open
subinterval in $U$. In fact on $U$ use the absolute
transverse density of $w_C\iota_L\sigma$ in
\eqref{e:circle-tangent} at $j+a_j$, and zero outside.
It is bounded by the estimate for $w_C$ above.
Preservation follows from closedness on $U$ and local
invariance, taking the interval small enough to stay
in the tube for both directions of return.

Every point of $U$ on the interval sufficiently near
the centre is fixed. Otherwise in the direction of
iteration towards the centre the intervals between
successive iterates are disjoint up to endpoints and
of the same positive measure. Since $U$ meets the
interval arbitrarily near the centre by a flow box,
there is a closed orbit in $U$. Project it and take
the embedded leaf once around. Its normal orients the
new first row and its tangent orients the fast field
in projection. The spin and period argument following
\eqref{e:circle-tangent} excludes this leaf, proving
the claim.

Starting at $n$ and iterating the claim reaches $m$.
Since $a_m=1$, each of the disks at $m$ has just
the two counts $m,m+1$, with the slow field parallel
to $Y$ on the set of maxima. The scalar equation after
\eqref{e:circle-jump} and the last regular level circle
argument exclude $O_m$. This contradiction proves
the assertion.
\end{proof}

\subsection{Testing the maximum count on a boundary circle}

The two commuting flows also give a test on a disk.
The slow flow may take a long time to cross the disk,
but the variation of its crossing time is measured on
the boundary alone.

\begin{theorem}\label{t:circle-boundary}
In the circle invariant setting, fix $r\ge1$ and take
sufficiently high finite order. Let $\Omega$ be a
closed smooth disk on the quotient with $b\le i$.
Put $F=s_iD_i$. If $F$ has no zero on the boundary,
it has none on the disk. More generally, if all zeros
of $F|_{\partial\Omega}$ have order at most $r$, then
all zeros on the disk have order at most $J(r)$ in the
two variables. In particular almost every point in
$\Omega$ has count $i$. The order bound is uniform
in $i$. The test does not require a condition on the
characters or the periods.
\end{theorem}

\begin{proof}
Use the notation at $i$, suppressing the index.
On $G=\{F\ne0\}$ in the disk we are at the maximum
count by Corollary~\ref{c:maximal}. Write
\[
    h=|s|^\alpha |D|^{-\beta},\qquad
         \alpha=1/k_B,\qquad \beta=m_B/k_B .
\]
The fields $V=h\bar B$, $U=\bar C/(s h)$ satisfy
$\sigma(U,V)=1$ and both preserve area. The form
$\iota_V\sigma$ extends by zero to the differential
of a $C^1$ function $g$ on the disk, by the observation
following \eqref{e:circle-bound}. In particular with
$K=\Omega\setminus G$,
\[
     |\dd g|\lesssim |F|^\epsilon,\qquad |g(K)|=0 .
\]
Here $\epsilon>0$ is uniform for the given digit bound.
On $G$ we also have the closed form $\eta=\iota_U\sigma$,
with $\eta(V)=1$. There is no periodic orbit of $V$
in the interior by the spin argument for a contractible
circle in Theorem~\ref{t:circle-period}.

For $t\notin g(K)$ regular on the boundary let $T(t)$
be the sum of the travel times of $V$ on the components
of $g=t$, oriented by $V$. They are arcs between
boundary points. By the area formula and Stokes' theorem,
\begin{equation}\label{e:circle-travel}
\begin{aligned}
 \int_I T(t)\,\dd t &= \operatorname{area}(G\cap g^{-1}(I)),\\
 T(t)-T(s_0)&=\int_{\partial\Omega\cap\{s_0<g<t\}}\eta
                      \qquad([s_0,t]\cap g(K)=\varnothing)
\end{aligned}
\end{equation}
for intervals $I$ and regular endpoints in the second
identity. For the sign, $\dd g(U)=-1$ so $V$ gives
the negative boundary orientation at the upper level.

We first show
\[
                   g(K)\subset g(K\cap\partial\Omega).
\]
Otherwise, by the null set property there is an endpoint
$c$ of a gap in $g(K)$ outside the set on the right,
allowing the two unbounded gaps. Take the gap below $c$
for definiteness. By \eqref{e:circle-travel} the travel
times remain bounded as $t$ increases to $c$, since
$\eta$ is bounded on the part of the boundary used
near $c$. The set $\{g<c\}$ cannot accumulate on
$K\cap\{g=c\}$. Indeed we could then approach such a
point on regular levels in the gap. The endpoints of
these arcs stay away from $K$, whereas $V\log|F|$
is bounded by \eqref{e:circle-bound} and the transport
of $s$. This contradicts the time bound.

Every regular point of $g=c$ in the interior is
approached from below. Thus the compact critical
part of this level is isolated from the rest of the
level, and has an interior neighbourhood with $g>c$
on its boundary. A regular value just above $c$
now gives a closed orbit inside, a contradiction.
This proves the inclusion and hence the assertion
when the boundary has no zeros.

In the general case $g(K)$ is finite. For each $c$
in this set we claim, on both sides where applicable,
\begin{equation}\label{e:circle-time-order}
              T(t)\lesssim |t-c|^{-1+\delta}
\end{equation}
for some $\delta>0$ depending only on $r$ and the digit
bound. The constants in this estimate may depend on
the disk and $i$. Near a boundary zero use a parameter
$x$ centred there and let $m,n$ be the orders of $s,D$,
so $m+n\le r$. Put $H=\alpha m-\beta n\ge0$ by the
power bound on $h$. On each side $h$ is $|x|^H$
times a smooth unit, and $\eta$ on the boundary is
$|x|^{-m-H}$ times a smooth form. We may retain any
required fixed number of derivatives of these factors.

At a zero with value $c$ let $k$ be the order of the
restriction of $\iota_{\bar B}\sigma$ to the boundary.
If $k<r$, then $|g-c|^{1/(1+H+k)}$ is a smooth
coordinate on each side up to the endpoint, since
$\dd g=h\iota_{\bar B}\sigma$. By integrating $\eta$
in this coordinate, the contribution in
\eqref{e:circle-travel} on a side approaching $c$
has an expansion in powers of $|t-c|$ with exponents
\[
                     \frac{1-m-H+l}{1+H+k},\qquad
                                      l=0,1,\ldots
\]
through a bounded remainder, with a logarithm at
exponent zero. If the first $r$ coefficients of the
restricted form vanish, then $|g-c|\lesssim
|x|^{1+H+r}$. Integrating $|\eta|$ only where
$|g-c|\ge|t-c|$ gives \eqref{e:circle-time-order}
for this contribution directly, since
$(1-m-H)/(1+H+r)>-1$ with a uniform gap.

The sum of all terms of exponent at most $-1$
must cancel, by integrability and nonnegativity of
$T$. For every remaining power, adding one to its
exponent gives a positive integer divided by
$1+H+k$, by the displayed formula. Thus the powers
are uniformly separated from $-1$, proving the claim.

Choose $J>r$ with $(1+J\epsilon)\delta>2$. If the
set $K_J$ of zeros of $F$ through order $J$ were
nonempty, it would be compact in the interior. Take
a ball in its complement tangent to it at $o$.
Almost every point of this ball is in $G$, since
the other zeros are covered by countably many
regular arcs obtained by differentiation. On its
intersection with a ball of radius $\rho$ about $o$
we have
\[
               |g-g(o)|\lesssim \rho^{1+J\epsilon}.
\]
By \eqref{e:circle-travel} and \eqref{e:circle-time-order}
the area of the intersection is
$O(\rho^{(1+J\epsilon)\delta})$, impossible as
$\rho$ decreases to zero. This proves the order bound.
\end{proof}

\begin{corollary}\label{c:angle-boundary}
Fix $r\ge1$. On the retained angle disks of
Theorem~\ref{t:closed-flux}, at sufficiently high
finite order, let $b\le i$ on a closed smooth disk
$\Omega$. Suppose the contracting plane at $A_i$
is tangent to the disk wherever $D_i\ne0$. If the
zeros of $D_i|_{\partial\Omega}$ have order at most
$r$, then its zeros in the disk have uniformly bounded
order. In particular $b=i$ almost everywhere on
$\Omega$. This also holds for every disk in a perfect
family as in Theorem~\ref{t:closed-flux}.
\end{corollary}

\begin{proof}
The speed ratio is constant on the disk. Use the
volume normalized by $p$ and put $s=S(\partial_\theta)$
at $A_i$. Where $D_i\ne0$, tangency and preservation
of orders give $X^\theta=\partial_\theta X^\theta=0$
for $X=B,C$. On the perfect family one can differentiate
along the family at each regular point. Thus the
projection in \eqref{e:disk-projection} is exact
with $E=\partial_\theta$, and the two fields $V,U$
of Theorem~\ref{t:circle-boundary} preserve the
induced area. The spin argument in the proof of
Theorem~\ref{t:closed-flux} applies. Since
$|s|=|S|\gtrsim |D_i|^4$ in the volume coordinates,
the boundary orders of $sD_i$ are at most $5r$.
Apply the same proof to this product. In the case
of a boundary without zeros, the first part of the
travel time argument alone suffices for these exactly
tangent planes.
\end{proof}

\subsection{A drop in count inside a disk}

At a zero of the vertical entry $s_i$ the slow flow
used above stops. The preceding reflection supplies
a different flow there. Its speed is controlled by
the vertical entry at $i-1$, which can also vanish.
The two possible multiplicities in the resulting
scalar equation will be $2u$ and $2/u$, where $u$
is the preceding Kasner parameter.

\begin{theorem}\label{t:circle-two}
In the circle invariant setting let $b\le i$ on
a closed quotient disk $\Omega$, $i\ge1$, and put
$K=\{D_i=0\}\cap\Omega$. Suppose $K$ is contained
in the interior and $D_{i-1}\ne0$ on $K$.
For $i\ge2$ one may also allow zeros of $D_{i-1}$
there if
\[
 D_{i-2}\ne0\ \text{on }\Omega,\qquad
 s_{i-2}\ne0\ \text{on }K\cap\{D_{i-1}=0\} .
\]
At sufficiently high finite order all zeros of $D_i$
on the disk have uniformly bounded order. In particular
there is no open region of lower count inside.
\end{theorem}

\begin{proof}
Let $G=\Omega\setminus K$. Use volume normalized as
in \eqref{e:circle-bound}, and suppress the index $i$
on the terminal fields. Take the third row to be
the one reflected in the last step, interchanging
the contracting rows with a sign if necessary.
Use $C=X_2$, $B=X_3$ in this ordering and put
\[
  s=S_1(Y),\qquad R=S_2(Y),\qquad T=S_3(Y)=\pm s_{i-1}.
\]
On $G$ the twist form at $i$ has a potential $\phi$
by the period comparison. In the case with common
zeros take a smooth potential $\phi_0$ at $i-2$ on
$\Omega$ and choose $\phi$ with
\begin{equation}\label{e:circle-potential}
       \frac{T^2}{D}=2D_{i-1}(\phi-\phi_0)
                                  -\frac{s_{i-2}^2}{D_{i-2}} .
\end{equation}
Indeed the comparisons in Theorem~\ref{t:levels}
are exact as before. Sum \eqref{e:circle-jump} for
the two steps, using the continuation of the sum
of primitives from Proposition~\ref{p:circle-area}.
Thus near the common zeros, for any fixed bounded
range of $\phi$, we have $T^2\asymp d=|D|$.

\medskip\noindent\emph{A trajectory approaching the zeros.}
Fix a large integer $N$ to be chosen below. If
$H=\{j^N s=0\}\cap G$ does not accumulate on $K$,
Theorem~\ref{t:circle-boundary} gives the conclusion.
Indeed surround $K$ by smooth circles in this collar
of $K$ in $G$, taking the outer boundaries of a
small smooth neighbourhood. They can be chosen
with restricted zeros of order at most $N$.
At a zero of order $l\le N$ the differentials
of the derivatives of order $l-1$ either span the
cotangent space or span a line. In the first case
the points of that order are locally isolated.
In the second the leading term is a power of
a linear form, and transversality to the zero arc
of one such derivative suffices. Use generic
parallel circles, avoiding countably many points
and transverse to countably many regular arcs.

Suppose then $H$ accumulates on $K$. Through $H$
run trajectories in $H$ of the horizontal line
annihilated by $S_1$. Indeed at least one of
$\bar B,\bar C$ is nonzero and \eqref{e:surface-fields}
transports the vanishing jets of $s$.
Along such a trajectory a nonzero choice stays
nonzero. To see this, write the horizontal part of
$S_1$ as $a\iota_L\sigma$ with $|L|=1$.
For $X=B,C$ we have $\bar X=x_X L$ to first order
on $H$ since $s=\dd s=0$. Thus
\eqref{e:surface-fields} gives
\[
 k_X Lx_X=x_X\big(m_X L\log d-L\log a
                                      -(1+k_X)\Div L\big).
\]
There is no periodic trajectory or second crossing of
a short transverse interval in a flow box in $G$.
For example where $\bar C\ne0$ on the trajectory
we have $T\ne0$, so the frame deforms to the pair
$Y,\bar C$ along the trajectory and the transverse
interval. Closing up and rounding gives odd parity,
as in Section~\ref{s:closedflux}. For $\bar B$ use $R$.

One such trajectory must tend to $K$ in one time
direction. Indeed take two nested open neighbourhoods
of $K$ with closures successively inside one another
and the disk. In the larger one any end which does
not exit must tend to $K$, by a finite cover by
flow boxes on each compact part away from $K$.
If all exit, the trajectories from $H$ on the boundary
of the smaller neighbourhood stay a uniform positive
distance from $K$ up to exit in both directions,
by compactness and continuous dependence. This would
keep all of $H$ away from $K$.

On the chosen trajectory $\phi$ is constant, say $c$,
since $\mathcal V Y$ lies in $\ker S_1$. Either
$T\ne0$ throughout or $Y$ is parallel to $C$
throughout, by the assertion about the projections.

\medskip\noindent\emph{The second flow.}
Write $u,g=1/u,p$ for the parameters at $i-1$.
Thus the speeds at $i$ in our ordering are
$p(1-g,1-u,-1)$. Put $A=\nu_1-\nu_2$, and where
$T\ne0$ use
\[
\begin{gathered}
 \gamma=\frac{2}{u-g},\qquad a=\frac{\nu_1-\nu_3}A
                             =\frac{2-g}{u-g},
 \qquad m=2+\gamma,\qquad h=|T|^a d^{-m},\\
 w=1/(h d^2)=d^\gamma |T|^{-a},\qquad
 M=hR,\qquad W=w\bar C,\qquad
             \eta=h(S_2-(R/T)S_3).
\end{gathered}
\]
The form $\eta$ descends to the quotient, with
\begin{equation}\label{e:circle-second}
       \eta(W)=1,\qquad
       \dd\eta=(a-1)M\,\dd(S_3/T).
\end{equation}
For the derivative evaluate on $e_1,e_2$.
By invariance,
\[
 e_1\log|\theta_3(Y)|=\dd\theta_3(e_1,e_3)
                            +(R/T)\dd\theta_3(e_1,e_2).
\]
Also $m-1-a=\mu_1/A$ and the momentum identity
preceding Theorem~\ref{t:positive-row} gives
\[
 (\mu_1/A)e_1\log d=\dd\theta_2(e_1,e_2)
                                      +a\dd\theta_3(e_1,e_3).
\]
Substitution in the derivative of $hD(\theta_2-
(R/T)\theta_3)$ proves \eqref{e:circle-second}.
Pull $\omega=S_3/T$ back to $y=0$. Since
$\omega(W)=-w C^y$, the modified form satisfies
\begin{equation}\label{e:circle-modified}
\begin{gathered}
 \zeta=\eta-(a-1)M\omega,\qquad
 \zeta(W)=1+(a-1)M w C^y,\\
 \dd\zeta=-(a-1)\dd M\wedge\omega .
\end{gathered}
\end{equation}

Write $Z=\overline{\mathcal V Y}$, so
$\dd\phi=\iota_Z\sigma$. We have
\[
  Z=(\nu_2-\nu_3)MW+(\nu_1-\nu_3)s\bar X_1/D^2,
           \qquad \Div W=q s .
\]
The latter identity follows from the cyclic divergence
formula after Proposition~\ref{p:circle-area}.
Since $\Div Z=0$, $WM$ is a linear combination of
$s$ and its first derivatives. Hence along the chosen
trajectory, for any fixed $l<N$, the form
$\xi=\iota_W\sigma$ and the function $M$ have jets
\[
       j^{l-1}(\xi-\dd r)=0,\qquad j^l(M-P(r))=0
\]
for a transverse coordinate $r$ vanishing there and
a polynomial $P$ of degree at most $l$ with constant
coefficients along the trajectory. Indeed take
$\dd r=\xi$ on a transversal and transport $r$ by
the flow. Use $\lie_W\xi=(\Div W)\xi$ and the equation
for $WM$. This argument on any finite segment gives
the same polynomial.

These formulas also apply with the two contracting
rows exchanged, using a sign to preserve orientation.
This excludes $T=0$ throughout the trajectory. Indeed
in this case $D_{i-1}$ stays away from zero near $K$
by the hypotheses and \eqref{e:circle-potential}.
Thus $C$ is a regular exterior field at the preceding
step and $R C^y=D^2$ gives $|R|\asymp d^2$.
By \eqref{e:signed-adjacent}, evaluation of
$S_3\wedge\dd S_3$ on $B,X_1,Y$ gives
$|X_1 T|=4p|D_{i-1} R/D|\asymp d$.
With primes denoting the exchanged ordering,
$m'-2a'=2/(2-g)$, so
\[
 |\xi'(X_1)|=w'|R|\asymp d^{2/(2-g)},\qquad
 |X_1 M'|=|R|^{a'}d^{-m'}|X_1 T|\asymp d^{1-2/(2-g)} .
\]
Their ratio must be constant by the transverse jet
formula, a contradiction.

Choose $\delta>0$ small enough that
$\rho=\gamma-(1+\delta)a>0$ uniformly. We claim
that near $K$ on this trajectory
\begin{equation}\label{e:circle-speed}
              |T|>d^{1+\delta},\qquad w\le d^\rho .
\end{equation}
We will also exclude equality in the first bound
at nearby points with $|\phi-c|\le1$ where
\begin{equation}\label{e:circle-jet}
   |j^l s|+|j^{l-1}(\xi-\dd r)|+|j^l(M-P(r))|\le d^J .
\end{equation}
Here $r$ vanishes at the point and the coefficients
of $P$ may vary in a fixed bounded set.
The orders $l,J$ will be large fixed numbers.

\medskip\noindent\emph{The vertical entry at the preceding step.}
By \eqref{e:circle-potential} it suffices to treat
a neighbourhood of any limit with $D_{i-1}\ne0$
and $T=0$. Use the regular rows $\alpha,\beta$ at
$i-1$. Straighten the kernel of the horizontal part
of $\alpha$ in area coordinates as before, writing
\[
 \alpha=b_0(\dd z+v\,\dd y),\qquad
 f=\frac{D}{D_{i-1}}=-\frac{b_0^2 v_x}{4p},\qquad
 T=\pm D_{i-1}b_0 v .
\]
Thus $F=v_x$ has modulus comparable to $d$ and
$w=b_1 |F|^\gamma |v|^{-a}$ with $b_1$ a smooth
positive factor. Here $C=\pm\alpha\times\beta$.

Suppose $|T|\le d^{1+\delta}$ on a sequence in
the trajectory, or take equality with \eqref{e:circle-jet}.
Then $\beta(Y)\to0$. Indeed the new first row is
$f\beta+\tau\alpha$, where
$|\tau|\lesssim1+|C\log d|\lesssim d^{-\delta/2}$
by \eqref{e:row-reflection} and \eqref{e:circle-bound}.
Thus $Y$ is parallel to $C$ at the limit, in particular
$C^y$ is bounded away from zero. We also have
\[
                        |v|\gtrsim |F|^2.
\]
Only the exact trajectory needs proof. Otherwise
on a subsequence $|T|/d^2\to0$ and $w\to\infty$.
But $1=M w C^y+TB^y/D^2$ there with $M=P(0)$ constant,
which is impossible.

Write $V_-$ for the mixed matrix at the preceding
step. Differentiation of the potential change
$-2pv^2/F$ gives
\[
 \phi_x=(p-V_-{}^y{}_y)v-4pv+2pv^2 F_x/F^2 .
\]
On the other hand $\phi_x=Z^z$ and $C^z=-v C^y$.
Thus along $x$, to order $l-1$ at the point,
\begin{equation}\label{e:circle-scalar}
\begin{gathered}
 \frac{v F_x}{F^2}=L+b_2 w P(r),\qquad r_x=-C^y w v,\\
 L=\frac{3p+V_-{}^y{}_y}{2p},\qquad
 b_2=-\frac{(\nu_2-\nu_3)C^y}{2p}.
\end{gathered}
\end{equation}
These identities hold up to errors $O(d^{J-C_l})$
in the case \eqref{e:circle-jet}, since all divisions
cost only fixed powers. At the limit $L\to1-u/2$
and $b_2$ stays away from zero.

Use subscript $0$ for values at the point and set
\[
 \Lambda=1+|b_2(x_0) w_0 P(0)|,\qquad
 t=(x-x_0)\Lambda F_0/v_0,\qquad
 V=v/v_0,\quad U=F/F_0 .
\]
After a subsequence $1/\Lambda\to c_0$ and
$b_2(x_0)w_0 P(0)/\Lambda$ tends to $\lambda$,
with $c_0+|\lambda|=1$. The jets of $V,U$ through
order $l$ converge at zero to those of the solution
with initial values one of
\begin{equation}\label{e:circle-polynomial}
 V'=c_0 U,\qquad
 U'=\frac{U^2}{V}
             \left(c_0(1-u/2)+\lambda U^\gamma V^{-a}\right).
\end{equation}
Indeed the smooth coefficients become constant in
these jets. To check the term with $P$, we have
\[
       (1+w_0)^2 v_0^2/|F_0|\longrightarrow0.
\]
For the term with $w_0^2$ use
$|F_0|^2\lesssim|v_0|\lesssim|F_0|$.
At the two extremes the powers of $|F_0|$ are
$3-4/(u+1)$ and $1+2g/(u-g)$, both positive.
Thus from the second equation in \eqref{e:circle-scalar}
every derivative of $r$ in $t$ multiplied by $1+w_0$
tends to zero, by induction simultaneously with the
jet convergence in the first equation. Take $J$
large after $l$ to absorb all errors.

No solution of \eqref{e:circle-polynomial} has
polynomial $U$. For $c_0=0$ this follows from
$U'=\lambda U^{2+\gamma}$. Otherwise
$a-\gamma(1-u/2)=1$ gives
\[
             V^a U^{-\gamma}=c_1 V+\gamma\lambda/c_0 .
\]
If $U$ were polynomial, take a complex root of the
nonconstant polynomial $V$. Comparing residues in
the logarithmic derivative shows that its multiplicity
is $2u$ if $\lambda\ne0$, $2/u$ otherwise.
Both are nonintegral. But every derivative of $U$
of order $k>1/\delta$ through order $l$ tends to
zero by smoothness of $F$ and $|v_0/F_0|\lesssim
d^\delta$. A fixed $l$ suffices for the contradiction.
Indeed the parameters of \eqref{e:circle-polynomial}
range over a compact set, the solutions are analytic
near zero and each jet depends continuously on the
parameters. This proves the claims about
\eqref{e:circle-speed}.

\medskip\noindent\emph{Crossing time near the trajectory.}
Take the coefficient bound in \eqref{e:circle-jet}
larger by one than that on the chosen trajectory.
Surround $K$ in a sufficiently small neighbourhood
by a compact region with polygonal boundary in $G$,
transverse to $W$ wherever $|T|\ge d^{1+\delta}$.
Use the small rectangles of Section~\ref{s:closedflux},
requiring transversality only near this closed part
of the boundary. Start from a point on the trajectory
so late that in the direction of approach it stays
in the interior and satisfies \eqref{e:circle-speed}.
Use the flow of $W$ in this direction, allowing
negative time. On a fixed short transversal take
an interval of length $\epsilon$ starting there.

Up to first exit or time $\epsilon^{-2}$, whichever
comes first, temporarily assume \eqref{e:circle-speed},
$|\phi-c|\le1$ and the integral of $|\Div W|$ at most
one. By \eqref{e:circle-bound} and \eqref{e:surface-fields},
using the coefficients appropriate to $C$,
\[
 |W\log d|\lesssim d^{\rho/2},\qquad
 W(s d^{-m_C}w^{-k_C})=-k_C(\Div W)s d^{-m_C}w^{-k_C}.
\]
Thus $d^{-1}$ costs at most a fixed power of
$\epsilon^{-1}$, as do the coefficients in the
equations for $W,M$ through any required fixed order.
By transport, $|s|\lesssim\epsilon^{N-C}$ from its
initial vanishing order. Integrating the bounds on
$W\phi$ and $\Div W$, both multiples of $s$, improves
the last two temporary assumptions for large $N$.

The differential of the flow and its inverse also
cost fixed powers of $\epsilon^{-1}$. Indeed in an
area basis with first vector $W$ the variational
equation is triangular with diagonal $0,\Div W$.
The other coefficient is polynomially bounded by
using a perpendicular second vector of length
$1/|W|\le|\eta|$. The same power bounds, with larger
exponents, hold at each fixed derivative order by
variation of constants. Thus passage to and from
flow coordinates costs fixed powers in jets.
Differentiating the transport formula now gives
$|j^{l+1}s|\lesssim\epsilon^{N-C}$ with a possibly
larger fixed $C$, since derivatives of the integrated
divergence have only polynomial cost.

Use $\dd r=\xi$ on the initial interval and transport
$r$ as before, centring it at the trajectory in question.
Let $P$ be the Taylor polynomial of $M$ in this initial
coordinate. Its coefficients obey the selected bound
for small $\epsilon$. Integration in flow coordinates
gives \eqref{e:circle-jet} with error $O(\epsilon^{N-C})$,
using $\lie_W\xi=(\Div W)\xi$ and the equation for $WM$.
All power losses are independent of $N$, so this is
at most $d^J$ on increasing $N$. Thus equality in
\eqref{e:circle-speed} is excluded and the temporary
assumptions hold throughout. In particular $|M|$ is
bounded and $\dd M=P'(0)\xi+O(d^J)$. Consequently
by \eqref{e:circle-modified} we have
\[
        1/2\le\zeta(W)\le2,\qquad |\dd\zeta|\lesssim1 ,
\]
since $\xi\wedge\omega=-\omega(W)\sigma$ and $w\le d^\rho$.

The flow from the interval is injective up to exit
or this time by the same spin argument, since $T\ne0$.
Thus some point exits before an eighth of this time by the
area bound. We may exclude vertex hits by shortening
the original transversal, since each vertex is reached
from at most one point. On the open interval of such
exits through the same edge before time $\epsilon^{-2}$
the times satisfy $t_2\le 4t_1+C$ in absolute time.
Indeed the embedded strip between any two trajectories has
bounded area. Apply Stokes' theorem to $\zeta$, using
its uniform bound on the transversal and the part
of the boundary visited.
Thus for small $\epsilon$ this interval extends all
the way to the starting point. At an earlier endpoint
the exit would still occur transversely before the
time limit by continuous dependence, since $d$ stays
bounded below for fixed $\epsilon$. This forces
the starting trajectory to exit as well, a contradiction.
\end{proof}
\section{Transport at a tangency to the Killing field}
\label{s:projective}

The set where the expanding row annihilates the Killing
field has a propagation property. It holds for a bounded
number of further passages even when the row leaves this
set with all its available derivatives zero.

\begin{theorem}\label{t:projective}
In the setting of Section~\ref{s:circle-action} fix
$m\ge1$ and take sufficiently high finite order depending
on $m$. On a quotient patch suppose
\[
       D_j\ne0,\qquad \kappa_j\ne0,\qquad b\le j+m ,
\]
where $\kappa_j$ is \eqref{e:circle-period} for the
free velocity at $A_j$. Write $\alpha=S_{1,j}/D_j$.
The interior of $\{\alpha(Y)=0\}$ is a union of complete
relative orbits of the line annihilated by the horizontal
part of $\alpha$, on any chart where that part is nonzero.
The count on this interior is $j$.
\end{theorem}

Here the line is defined using a local product chart
for the circle action. On the zero set it is the
projection of $\ker\alpha$ and is independent of
that choice. The estimate behind propagation uses
a second translation which need only be approximate.

\begin{proposition}\label{p:projective}
Fix $m\ge1$ and a compact set of irrational ratios in
$(1,\infty)$. Use density one coordinates $(y,z,x)$ and
regular free vacuum rows of constant speeds, $p=1$, with
ratio in this set. Write $H$ for the $y,z$ plane,
$K=V^x|_H$ for the indicated part of the free velocity
and $D_i$ for the determinants on the descending path
starting here. Consider a segment parallel to the $x$
axis with length bounded above and away from zero.
There are $k<\infty$ and $c>0$ with the following
property for all sufficiently small $\delta>0$.
Suppose throughout the segment
\[
 |j^k\theta|+|D_0|^{-1}+|K|^{-1}\le\delta^{-c},
 \qquad
 |j^{k-1}\partial_y\theta|+|j^{k-1}\partial_z\theta|
                                  \le\delta^{1/2} .
\]
If $D_1,\ldots,D_m$ vanish at one end and
$\max|D_1|\ge\delta^c$, then
$\max|D_{m+1}|\ge\delta$.
\end{proposition}

\begin{proof}
Suppose the conclusion fails along a sequence with
$k\to\infty$, $c,\delta\to0$. Pass to a subsequence
so that the orders $\log\max|D_i|/\log\delta$ have
limits, allowing $+\infty$. By polynomial continuation
all fixed jets of the signed fields up to $m+1$ are
bounded by $\delta^{-o(1)}$, and derivatives involving
a horizontal direction by $\delta^{1/2-o(1)}$.
Let $n\ge1$ be the last index with
$\max|D_n|=\delta^{o(1)}$. Thus $n\le m$.
At this vertex put $D=D_n$, $d=|D|$, $S=S_1$.
There is an $\eta\in(0,1/4)$ such that
\[
          |j^rD_{n+1}|+|j^rW(S)|\le\delta^\eta
\]
on the segment for every fixed $r$ and all sufficiently
late members. Indeed interpolate the pure $x$ derivatives
on the segment using arbitrarily high fixed orders, then
use \eqref{e:signed-adjacent}.

Take the interval from a peak of $d$ towards the given
end up to the first point with $d=\delta^\beta$, for
$\beta>0$ sufficiently small. Given a small fixed
$\epsilon>0$, the finite path estimate in the proof of
Theorem~\ref{t:positive-row} gives
\begin{equation}\label{e:projective-row}
             |S|\le d^{1-\epsilon}
              \quad\text{at } d=\delta^\rho ,
              \qquad 0<\rho\le\beta
\end{equation}
for each fixed $\rho$. Indeed take the loss parameter
there small in terms of $\epsilon,m$, then the required
jet order $N$ and $\beta<\eta/N$. Every fixed input
and path bound $\delta^{-o(1)}$ costs an arbitrarily
small power of $d$ at these points.

On this interval $K_n=V_n^x|_H$ satisfies
$|K_n|\ge\delta^{o(1)}$. To see this,
discard all horizontal derivatives in the input jet.
The determinant changes by at most $\delta^{1/2-o(1)}$
and the endpoint velocity by at most
$\delta^{1/2-O(\beta)-o(1)}$ by its expression in the
signed fields divided by $D^2$. For a pure $x$ jet
the indicated part of velocity is unchanged on every
edge by \eqref{e:row-reflection}. This identity holds
through intermediate zeros by rational continuation,
since simultaneous regularity is dense among pure
$x$ jets by the example of Proposition~\ref{p:half-translation}.
Consequently
\[
    \delta^{o(1)}d^4\le |S_H|
                \le \delta^{-o(1)}(|B^x|+|C^x|).
\]
In fact $D^2 K_n$ is a bounded linear combination
of $B^x S_{3,H}, C^x S_{2,H}$, by subtracting the
positive velocity times the identity. Both $B^x,C^x$
are bounded by $\delta^{-o(1)}d^{-2}|S_H|$ by exterior
multiplication. The upper bound uses $S=C\times B$.

Use the exponents of \eqref{e:surface-fields} at $n$.
For $X=B,C$ we have
\[
  F_X=X^x |S_H|^{1/k_X}d^{-m_X/k_X},\qquad
           |\partial_xF_X|\le\delta^{\eta-O(\beta)-o(1)} .
\]
Indeed restrict the first equation of
\eqref{e:two-momenta} to $H$, using also its version
for $-C$. The momentum vanishes and the speeds are
constant. Replacing $\lie_X S$ by $X^x\partial_xS_H$
there and $\Div X$ by $\partial_xX^x$ costs at most
$\delta^{1/2-o(1)}$ before divisions. The term with
$D_{n+1}$ costs at most $\delta^{\eta-o(1)}$. Pairing
with $S_H$ gives the derivative bound, since the
divisions cost only fixed powers of $d^{-1},|S_H|^{-1}$.

Choose $\epsilon$ below both uniform gaps
$1-m_B$ and $1-m_C/(1+k_C)$, and $\beta$ small
enough that the derivative bound is at most
$\delta^{\eta/2}$. At $d=\delta^\beta$,
\eqref{e:projective-row} and $k_B>0$ give
$|F_B|\le\delta^{a\beta}$ for some fixed $a>0$,
and this holds on the whole interval after decreasing
$a$. At $d=\delta^\rho$ with fixed $\rho>0$
sufficiently small compared with $\beta$ it follows
that $|B^x|\le\delta^{a\beta/2}$, hence
$|C^x|\ge\delta^{o(1)}|S_H|$. Put $b_*=-k_C\in(0,1)$.
Then at this point
\[
 |F_C|\ge\delta^{o(1)} |S_H|^{1-1/b_*}d^{m_C/b_*}
 \ge\delta^{o(1)}
           d^{[m_C-(1-b_*)(1-\epsilon)]/b_*}.
\]
The exponent is strictly negative. This contradicts
the derivative bound and $|F_C|\le\delta^{-o(1)}$
at the peak.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:projective}]
Theorem~\ref{t:levels} gives the exact free path from
$A_j$ through $A_{j+m+1}$, including zero determinants,
and free momentum at $A_j$. Indeed the count and
height index differ by a bounded amount, so a fixed
list suffices to include the final jet. By
Corollary~\ref{c:maximal}, $D_{j+m+1}=0$.
Absorb $p_j$ into the volume as in \eqref{e:circle-bound}.
The ratio is constant by the angle condition. Straighten
the horizontal kernel on the quotient and arrange area
$\dd z\wedge\dd x$ by reparametrizing its lines. Thus
\[
            \alpha=h(\dd z+v\,\dd y),\qquad h\ne0 .
\]
At $v=0$ we have $V^z{}_y=0$ by the eigenrow equation,
so $V^x{}_y\ne0$ there by the twist hypothesis.
Shrink the chart to keep it bounded away from zero.
On the interior of $v=0$ the positive row is integrable,
and the following descending determinants vanish by
the dilation argument of Corollary~\ref{c:terminal-tree}.
Thus $b=j$ there by Corollary~\ref{c:maximal}
and $R_j\ge D_j^2$.

Suppose an orbit leaves the interior. In a small box,
reversing both quotient coordinates if necessary,
take a transverse interval $I$ at $x=a$ in this interior
with $v$ nonzero somewhere further along the box over
$I$. Take the first $x_\delta>a$ where
$\max_I|v|=\delta$, attained at $z_\delta$. On the
rectangle up to this first hit the jets of $v$ through
order $k$ are $O(\delta^{1-k/N})$ by interpolation
with a fixed $C^N$ bound. The side lengths are bounded
away from zero. Take $N$ large compared with $k/c$
from Proposition~\ref{p:projective}.

Pull back by $z\mapsto z_\delta+\delta z$ and
multiply $\alpha$ by $\delta^{-1}$. These operations
preserve free momentum and the zero sets of all
descending determinants in the new coordinates.
Indeed the coordinate determinant is constant, and
in \eqref{e:row-reflection} row factors $r_l$ under
this pullback give factors $(\delta r_i)^{-1}$ on the
reflecting row and $\delta r_i^2r_l$ on the others,
before sorting. The initial determinant and $V^x{}_y$
are unchanged. The new first row is
$h(\dd z+(v/\delta)\dd y)$ in pulled back coefficients.
Thus on the segment $y=z=0$, $a\le x\le x_\delta$
the jet bounds of the proposition hold, each $z$
derivative gaining a factor $\delta$. The new first
twist is $-h^2 v_x/\delta$, with maximum modulus
bounded below by the mean value theorem. The
proposition now gives a nonzero determinant at
$j+m+1$, a contradiction.
\end{proof}
\section{Propagation of a drop in count on a Killing disk}
\label{s:vertical}

The two contracting rows treat the vertical direction
differently. At an edge where the last determinant
vanishes, either one of the rows can carry essentially
the entire vertical component. We will show that the
choice is locally constant along a trajectory approaching
the edge. This will remove the conditions on the preceding
determinants in Theorem~\ref{t:circle-two}.

\begin{theorem}\label{t:vertical}
In the circle invariant setting fix the digit bound
and take sufficiently high finite order. Suppose
$b\le i$ on a closed disk in the quotient, $i\ge1$.
If $b=i$ throughout the boundary, all zeros of $D_i$
in the disk have uniformly bounded order. In particular
$b=i$ almost everywhere in the disk.
\end{theorem}

\subsection{The two vertical entries}

Use $K,G,H$ and the trajectory approaching $K$ in
the proof of Theorem~\ref{t:circle-two}. Recall that
$K=\{D_i=0\}$ in the disk and $H$ is the part of
$G$ where the jet of $s$ vanishes through a large
fixed order $N$. Only the existence of this trajectory
needs to be excluded. The boundary hypothesis gives
$K$ compact in the interior by Corollary~\ref{c:maximal},
working on a slightly smaller disk if necessary.
Use the ordering of \eqref{e:circle-second}, with
$T=\pm s_{i-1}$ and $u=u_{i-1}$. Put
\[
  g=1/u,\qquad \gamma=2/(u-g),\qquad a=(2-g)/(u-g),
        \qquad \Psi=RC^y/D^2 .
\]
Use a star for a choice of this ordering or the one
obtained by exchanging the contracting rows with a
sign. Under exchange $a_*=1/a$ and
$2+\gamma_*=(2+\gamma)/a$. In the chosen ordering
put
\begin{equation}\label{e:vertical-share}
\begin{gathered}
 w=d^{\gamma_*}|T_*|^{-a_*},\qquad
 W=w\bar C_*,\qquad \xi=\iota_W\sigma,\qquad
 M=R_* /(w d^2),\\
 \Psi_*=M w C_*^y,\qquad
               1-\Psi_*=(T_* B_*^y+s X_1^y)/D^2 .
\end{gathered}
\end{equation}
Thus when $s=0$ exchange replaces $\Psi$ by $1-\Psi$.

Here is the estimate on jets that we need. Fix a
nonnegative integer $q$ and $\eta,\delta,\epsilon_0>0$.
Take sufficiently large fixed $l,J$ and sufficiently
high finite differentiability. Suppose at the point in
$G$, for a constant $c_*>0$,
\begin{equation}\label{e:vertical-jets}
\begin{gathered}
 |T_*|\ge c_* d^2,\qquad |1-\Psi_*|\ge 1/4,\qquad
 |r|\le d^\eta ,\\
 |j^l s|+|j^{l-1}(\xi-\dd r)|+|j^l(M-P(r))|\le d^J .
\end{gathered}
\end{equation}
Here $r$ is a scalar jet and $P$ a polynomial of
order $q$ at zero. Its coefficients are bounded by
$1/c_*$ and that of degree $q$ has modulus at least
$c_*$. Then for sufficiently small $d$,
\begin{equation}\label{e:vertical-cases}
     |\Psi_*|<\epsilon_0,\qquad
                     |P'(r)w C_*^y|\le d^{-\delta}.
\end{equation}
The smallness required of $d$ may depend on the data,
$i$ and $c_*$.

\subsection{The scale of an earlier passage}

Suppose this estimate fails. As in the uniformity
argument of Section~\ref{s:division}, take a failing
sequence with all the required orders tending to
infinity and with $u$ tending to a number in the
compact set for the digit bound. Take $d$ arbitrarily
small in each member of the sequence. Use the valued
field of that argument, with
$v(c)=\lim_{\mathcal U}\log|c|/\log d$.
We can absorb any constants for the given data,
index and coefficient bounds into factors $d^{o(1)}$.
Thus every fixed Taylor coefficient of the signed
fields used below has order at least zero, including
after the volume normalization at $i$.
The same holds for the first row $\alpha=S_1/D$
at $i$ by Theorem~\ref{t:positive-row}, choosing
the losses tending to zero. Use the actual limiting
real parameters in statements about orders.

Write $v_\lambda$ for the Gauss order on the Taylor
series at scale $d^\lambda$, $\lambda>0$.
On a series with coefficients of nonnegative order
this is the minimum of the coefficient orders plus
$\lambda$ times the degree. Use differences on quotients.
Each differentiation costs at most $\lambda$.
We first show, for arbitrarily small fixed $\epsilon>0$,
that on some fixed scale $\lambda_0>0$
\begin{equation}\label{e:vertical-earlier}
                 v_{\lambda_0}(T)\le v_{\lambda_0}(D)+\epsilon.
\end{equation}

Indeed by Theorem~\ref{t:levels} one can take an
ordinary vertex $j<i$, at bounded distance, with
$v_{\lambda_0}(D_j)<\epsilon/2$ for sufficiently small
$\lambda_0$. To see this use \eqref{e:threshold} first
with exponent two and iterate the estimate with
its fixed step $b$. Since $P_i\ge d^2$ in the original
normalization up to a factor of order zero,
$P_{i-kb}$ has order at most $2^{1-k}$. Thus the
arrival depth at $i-kb$ is at most
$C2^{-k}|\log d|+o(|\log d|)$. The jet lower bound gives
\[
           v_\lambda(D_{i-kb})\le C2^{-k}+C\lambda .
\]
Take $k$ large before choosing $\lambda_0$, using
the regular entry if $i\le kb$. The same jet lower
bound gives finite order for all the intervening
determinants. Here only the arrival depths require
iteration. In the jet lower bound one uses a single
exit of bounded length, retaining all the intervening
indices in the comparisons, which are exact since
$h_\infty=h_i$.

Put $s_j=S_{1,j}(Y)$ in the ordinary ordering.
On a step back from $n$ to $n-1$, the second identity
in \eqref{e:two-momenta} gives, for $n\ge2$,
\[
 v_\lambda(s_{n-2})-v_\lambda(D_{n-1})
          \ \ge\ v_\lambda(s_{n-1})-v_\lambda(D_n)-\lambda .
\]
In fact reflect the row with signed entry $\pm s_{n-1}$
and take as companion the row which becomes the
one with entry $\pm s_{n-2}$. The identity holds
with these velocities by the same substitution
in \eqref{e:row-reflection}. After evaluation on $Y$
the right hand terms contain $s_{n-1}D_{n-1}$ with
at most one derivative on the factors. We used
$Y$ invariance and constant speeds in the normalized
volume. Also
\[
 v_\lambda(D_j)+v_\lambda(D_{j+1})
                              \ge v_\lambda(s_j)-\lambda ,
\]
since each term of $S_{1,j}\wedge\dd S_{1,j}$ contains
the vertical entry or one of its derivatives.
This proves \eqref{e:vertical-earlier} on decreasing
$\lambda_0$ further.

\subsection{Continuation of the twist potential}

In the valued field \eqref{e:vertical-jets} gives
identities of series, since division by $T_*$ costs
fixed powers of $d^{-1}$ at each fixed order. Put
\begin{equation}\label{e:vertical-differential}
 \begin{aligned}
 F&=\int_0^r P(z)\,\dd z ,\\
 \dd F=M\xi&=\pm\frac{RT}{D^3}\alpha
     =\pm\frac{T}{D^2}\iota_{\bar B}\sigma
     =\pm\frac{R}{D^2}\iota_{\bar C}\sigma .
 \end{aligned}
\end{equation}
These formulas use $s=0$. The limiting series $P$
has coefficients of nonnegative order and that of
degree $q$ has order zero. Substitution at $r$ is
valid since $v(r(0))\ge\eta$ and $\dd r=\xi$ is
nonzero. Thus $F$ is nonconstant and both $R,T$
are nonzero as series.

On every closed bidisk of scale $\lambda>0$ the
series $F$ is a quotient of convergent series.
Indeed its differential is a nonzero constant
multiple of the twist form at $i$ by the formula for
$Z$ following \eqref{e:circle-modified}.
By the same iteration of \eqref{e:threshold} choose
a vertex $E$ at bounded distance with
$v(D_E(0))<\lambda/4$, taking a largest term in
an earlier $P_{i-kb}$ or using the entry.
The coframe at $E$ is given by convergent series
on this bidisk. The twist form there has a convergent
primitive by termwise integration. The change of
primitive is meromorphic by the path matrix formula
of Proposition~\ref{p:circle-area}.

Write
\[
   d_\lambda=v_\lambda(D),\qquad
   t_\lambda=v_\lambda(T),\qquad
   r_\lambda=v_\lambda(R),\qquad
   f_\lambda=v_\lambda(F),\qquad
   \mu_\lambda=\frac{q}{q+1} f_\lambda .
\]
We claim that $F$ is convergent with $f_\lambda>0$
and
\begin{equation}\label{e:vertical-orders}
 r_\lambda+a t_\lambda-(2+\gamma)d_\lambda=
 \begin{cases}
     \mu_\lambda &\text{in the original ordering},\\
     a\mu_\lambda &\text{in the exchanged ordering}.
 \end{cases}
\end{equation}
For large $\lambda$ this follows immediately from
$M=P(r)$ since $v_\lambda(r)>0$ and the powers
of units in $M$ are given by binomial series there.

For continuation take the Euler field $X$ centred
at zero. Put
\[
     Q=XF/F,\qquad J_0=XM/M-\frac{q}{q+1}Q .
\]
In $XM/M$ use the linear combination of logarithmic
derivatives of $R,T,D$ given by the defining powers.
These expressions are meromorphic on the whole
bidisk. For large $\lambda$ we have
$J_0=A(F^{1/(q+1)})Q$,
where $A$ has coefficients of nonnegative order and
zero constant term. Indeed $F^{1/(q+1)}$ is an
invertible series in $r$ with linear coefficient of
order zero. Express $M$ in this variable and remove
the leading power $q$. Taking the product over the
$q+1$ roots gives
\begin{equation}\label{e:vertical-monic}
     J_0^{q+1}+\sum_{k=1}^{q+1}
                A_k(F)Q^k J_0^{q+1-k}=0 ,
\end{equation}
where the $A_k$ have the same coefficient bounds
and zero constant term. The equation holds for any
coordinate derivative in place of $X$ as well.

Continue \eqref{e:vertical-monic} through any compact
interval with $f_\lambda\ge c>0$ meeting the range
where it holds. Truncate the $A_k$ before degree $n$
and write the left hand side as $N_n/B_0^n$ with
convergent numerator and a fixed common denominator
factor $B_0$. On a slightly larger compact interval
in $\lambda>0$ we have $v_\lambda(N_n)\ge-Cn$
by clearing denominators. Where the equation holds,
\[
           v_\lambda(N_n)\ge n(v_\lambda(B_0)+c)-C,
\]
since the orders of $Q,J_0$ are bounded below.
Concavity of $v_\lambda(N_n)$ and continuity of
$v_\lambda(B_0)$ give the same inequality with $c/2$
a short distance to either side, independent of $n$
and the starting point. Use the chord to the endpoint
in that direction of the enlarged interval.
Thus the truncations tend to zero there and the
equation holds. Iteration proves continuation.

For the Euler field $Q$ has nonnegative order,
so $J_0$ has strictly positive order. Between break
points the order of each quotient is affine in
$\lambda$. Its slope is the residue of its logarithmic
Euler derivative, by retaining the leading homogeneous
degree in numerator and denominator. Thus the two
sides of \eqref{e:vertical-orders} have the same slopes.
Continuity proves the order identity throughout the
interval of continuation.

In fact this interval covers all positive $\lambda$.
By \eqref{e:vertical-differential} we have
\begin{equation}\label{e:vertical-nopole}
 v_\lambda(\dd F)\ \ge\
 \max\big\{\gamma d_\lambda-a t_\lambda,\,
  (\gamma-1)d_\lambda+(1-a)t_\lambda,\,
                  t_\lambda-2d_\lambda\big\}\ \ge\ 0 .
\end{equation}
Use the first bound for $t_\lambda\le d_\lambda$,
the second up to $2d_\lambda$, and the third thereafter.
Both $\gamma-a$ and $\gamma+1-2a$ are positive.
At a finite endpoint with $f_\lambda=0$ the slope
of $f_\lambda$ is nonzero on the adjacent affine
piece. There $v_\lambda(\dd F)=f_\lambda-\lambda$
by the Euler derivative, which is impossible near
the endpoint.

To see convergence of $F$ fix a bidisk, use a generic
linear change of coordinates and scale it to the unit
bidisk in $x,z$. Use $x$ for division by the denominator,
normalizing its last coefficient of minimal order
at $z=0$ to one. We can choose the direction so that
this degree is the total degree of the residue
polynomial. As in Section~\ref{s:division} the
denominator is then a monic polynomial in $x$ with
convergent integral coefficients in $z$, times a
unit. Indeed division by the monic part preserves
integrality over this coefficient ring too. It suffices
to check absence of poles on the $x$ disks at generic
constant $z$, since then the polynomial remainder of
the numerator vanishes. We can use infinitely many
ordinary complex values of $z$ preserving the orders
of the numerators and denominators of the functions
in \eqref{e:vertical-orders} and of the truncations
above. Avoid the zeros of countably many nonzero
residue coefficients. A nonzero convergent coefficient
of the remainder can vanish at only finitely many
such ordinary constants, by its own residue polynomial.

At any such $z$ centre the $x$ disk at any point
of it and decrease its radius. The starting orders
are unchanged and \eqref{e:vertical-monic} holds for
the derivative in $x$, hence for the new Euler field.
The same continuation applies, now with the slope in
the new radius parameter. In \eqref{e:vertical-nopole}
take the derivative in the original unscaled direction
and use the total exponent of the radius.
Consequently the order of $F$ stays positive even as
we shrink onto a root of its denominator. This proves
absence of poles and the claim.

\subsection{The last axis at a formal prime}

We now prove that $\Psi$ is convergent on every
one of these bidisks and takes only the values zero
and one on $D=0$. Work formally at any centre on the
bidisk, at a prime factor $\pi$ of $D$. Denote the
order there by $\operatorname{ord}$ and put
\[
        j=\operatorname{ord} D,\qquad f=\operatorname{ord} F,\qquad \mu=q f/(q+1).
\]
At every formal prime we have
\begin{equation}\label{e:vertical-prime}
 \operatorname{ord} R_*+a_*\operatorname{ord} T_*-(2+\gamma_*)j=\mu .
\end{equation}
Indeed use a derivative transverse to the prime in
\eqref{e:vertical-monic}, multiply by $\pi^{q+1}$
and reduce modulo $\pi$. If $f>0$ each $A_k(F)$
vanishes there and if $f=0$ then $\pi Q$ vanishes.
Thus $\pi J_0$ vanishes there too, giving the identity
by logarithmic residues. Here and below the resulting
linear identities in the exponents hold in particular
for their limiting real values.

Take now $j>0$.
Since $s=0$ as a series, the first row is horizontal
and integrable. The earlier coframe at $E$ is
invertible even after reduction modulo $\pi$ by the
choice of $E$. Apply the formal argument of
Section~\ref{s:division}, taking a nearest invertible
vertex $U$ modulo $\pi$ and the descending path of
length $l_0$ from it. Use a prime on the row labels
for the ordering with $T'$ in the axis of the last
reflection on this path. This can be either of the
two contracting rows. Write $u'$ for the parameter
just before that reflection and $g'=1/u'$, so
$a'=(2-g')/(u'-g')$ and $\gamma'=2/(u'-g')$.
Put
\[
     t=\operatorname{ord} T',\qquad b=\operatorname{ord} R',\qquad h=t-j .
\]
The key bound is
\begin{equation}\label{e:vertical-square}
       h>0\quad\Longrightarrow\quad j\ge h^2 .
\end{equation}

Indeed write $S_-$ and $D_-$ for the first signed
row and determinant immediately before the reflection.
We have $S_-(Y)=\pm T'$. Each term of $W(S_-)$
contains this entry or one of its derivatives.
Hence by the twist identity
\[
        \operatorname{ord} D_-+j\ge t+\operatorname{ord} S_--1 .
\]
In the notation of \eqref{e:normal-orders} this gives
$h\le1+(m-H_{l_0-1})/2$ and
$j\ge\sum_{k<l_0}H_k$. When $\beta=0$ every
$H_k\ge m-1$, so the integer $h$ is at most one.
When $\beta=1$ we have $l_0\ge a_0+1$,
$m\ge 2a_0+1$ and $H_k\ge m-2a_0$. In that case
\[
      h\le a_0+1,\qquad
      j\ge\sum_{k=0}^{a_0}(m-2k)
                  =(a_0+1)(m-a_0)\ge(a_0+1)^2 .
\]
Also in this case $\operatorname{ord}((C')^y)>0$, since
$C'$ is up to sign the slow exterior field at $l_0-1$.
In fact
$E_{a_0}=-2a_0(m-a_0)$ after sorting, both diagonal
entries are negative at the next step, and the bounds
on $y_k$ there give the assertion.

It follows that
\[
          m_1=a't-\gamma' j<1 .
\]
For $h\le0$ this is immediate. Otherwise the inequality
is equivalent to
$1-2h g'+(j+h-1)(g')^2>0$, by
\eqref{e:vertical-square} and $0<g'<1$.
By \eqref{e:vertical-prime},
\[
           b-2j+m_1=\mu\quad\text{or}\quad a'\mu ,
\]
according as this last axis agrees with the starred
choice or differs from it. In particular $b\ge2j$.

In fact $b>2j$. In the second case equality would
give $t-2j/(2-g')=\mu$, impossible by irrationality.
In the first case equality would give $\mu=m_1$.
This cannot be zero, again by irrationality, so $q\ge1$,
$f>0$ and $h>0$. But \eqref{e:vertical-differential}
gives
\[
       f-1=b+t+\operatorname{ord}\alpha-3j\ge h ,
\]
so $f\ge2$ and $\mu\ge1$. This proves strictness.
Consequently $R'(C')^y/D^2$ vanishes at the prime
and $\Psi$ or $1-\Psi$ is this quotient.
Thus $\Psi$ is formally regular at each centre
and takes the asserted values. Formal divisibility
at all centres implies convergence of the quotient
by the same monic division argument, restricting to
the $x$ disks after the divisibility is known.

\subsection{Estimating the vertical component}

By \eqref{e:vertical-earlier} and
\eqref{e:vertical-orders} there are arbitrarily
small positive scales with
\begin{equation}\label{e:vertical-low}
   v_\lambda(\Psi)\ \ge\
   \gamma d_\lambda-a t_\lambda+
          \begin{cases}
              \mu_\lambda &\text{in the original ordering},\\
              a\mu_\lambda &\text{in the exchanged ordering}
          \end{cases}
      \ \ge\ -a\epsilon .
\end{equation}
Here $\epsilon>0$ can be arbitrarily small.
Thus every coefficient of $\Psi$ at the original
centre has nonnegative order. Its values on each
bidisk differ from its central value by terms of
strictly positive order.

We claim $v(\Psi_*(0))>0$. If $v(T(0))\le1$,
\eqref{e:vertical-orders} at large $\lambda$ gives
$v(\Psi(0))\ge\gamma-a>0$. Otherwise take a scale
in \eqref{e:vertical-earlier} with
$t_\lambda<v(T(0))$, using $d_\lambda\le1$.
Then $T$ has a zero on this bidisk, by monic
division on a generic line. At this zero $\Psi$
is zero or one if $D$ vanishes, and one otherwise.
The claim now follows from $|1-\Psi_*|\ge1/4$.
This proves the first estimate of
\eqref{e:vertical-cases} on the failing sequence.
It also proves the second for $q=0$ since $M(0)$
has order zero.

Let $q\ge1$. We show that
\begin{equation}\label{e:vertical-quotient}
                        \Psi_*^{q+1}/F
\end{equation}
is convergent on each bidisk. At a formal prime
with $f>0$ and $j=0$, $T_*$ is a unit since
$1-\Psi_*$ is a unit. Then
$\operatorname{ord} R_*=\mu$ by \eqref{e:vertical-prime}.
When $j>0$ the last axis in the argument above
must be the starred one, again since $1-\Psi_*$
is a unit. Thus
\[
   \operatorname{ord}\Psi_*=b-2j+\operatorname{ord}((C')^y),\qquad
                    b-2j=\mu-m_1>0 .
\]
Since $m_1<1$, the integer $b-2j$ is at least
$\lfloor qf/(q+1)\rfloor$. This gives
$\operatorname{ord}\Psi_*\ge f/(q+1)$ except possibly when
$q=1$, $f$ is odd, $m_1=1/2$ and $\operatorname{ord}((C')^y)=0$.
In that case we have seen that $\beta=0$, hence
$h\le1$. Positivity of $m_1$ requires $h=1$.
For $j\ge2$ we have $m_1<1/2$ since
$1-4g'+(2j+1)(g')^2>0$, while for $j=1$ we have
$m_1=2g'/(1+g')\ne1/2$. This proves the required
divisibility and convergence.

On the scales in \eqref{e:vertical-low} the order of
\eqref{e:vertical-quotient} is at least $-C\epsilon$.
Indeed in the original ordering use
$(q+1)\mu_\lambda\ge f_\lambda$. In the exchanged
one $v_\lambda(\Psi)=0$ since $\Psi_*$ has positive
order, so $\mu_\lambda\le\epsilon$.
It follows that the central value of
\eqref{e:vertical-quotient} has nonnegative order.
At the centre this quotient is $(P'(r)w C_*^y)^{q+1}$
times a unit of order zero, by cancelling the powers
of $r$ in $P(r)^{q+1}/F$, also when $r=0$.
This contradicts failure of the second estimate
in \eqref{e:vertical-cases}.

\subsection{The time to the edge}

We finish by excluding the trajectory in $H$
approaching $K$. The argument is local in the
following sense. It suffices to have a compact
neighbourhood of $K$ in a coordinate disk with
outer boundary in $G$, and a tail of the trajectory
staying inside and tending to $K$. The same exclusion
works in the cylinder of Proposition~\ref{p:circle-area}
whenever the same spin comparison holds there.
Indeed a return to a short transversal is then
impossible by the parity argument, also for a loop
essential in the cylinder.

Choose $\epsilon_0>0$ sufficiently small that
$2\epsilon_0<1/4$ and
$2\epsilon_0|a_*-1|<1/2$ in both orderings.
On the trajectory $R,T$ are each either identically
zero or nowhere zero by the transport of the projected
fields. In a choice with $T_*\ne0$ we have $M=P(r)$
in jets along it, with $r=0$ there and the coefficients
constant along the trajectory as in the proof of
Theorem~\ref{t:circle-two}. If one vertical entry
vanishes, take it as $R_*$ so $\Psi_*=0$.
When both are nonzero, $M$ is a nonzero constant
in either choice. In this case at each point
choose $|1-\Psi_*|\ge1/2$, so $|T_*|\gtrsim d^2$.
Then \eqref{e:vertical-cases} for $q=0$ gives
$|\Psi_*|<\epsilon_0$ for small $d$. By continuity
this fixes the ordering on a tail. In all cases
we now have $|\Psi_*|<\epsilon_0$ on the tail.

Use the crossing time argument of
Theorem~\ref{t:circle-two}, with boundary transverse
where $|T_*|\ge c_2d^2$ for $c_2$ sufficiently small.
Run a short interval of length $\epsilon$ from a late
point on the trajectory up to first exit or time
$\epsilon^{-2}$. Temporarily assume
\[
  |\Psi_*|\le2\epsilon_0,\qquad |T_*|\ge c_2 d^2,\qquad
  d\ge\epsilon^{C_2},\qquad
                \int |\Div W|\,\dd t\le1 .
\]
The same transport and variational estimates give
$|j^l s|\lesssim\epsilon^{N-C}$ at each required
fixed order $l$, improving the divergence bound.
All losses are polynomial by the lower bounds for
$d,|T_*|$ and the form $\eta$ of
\eqref{e:circle-second} in this ordering.
The bound on $|T_*|$ improves by
\eqref{e:vertical-share}.

To fix $C_2$ use
\[
        G_0=\min(w,w|T_*|/d)\lesssim d^{\rho_0}
\]
with uniform $\rho_0>0$. For $|T_*|\ge d$ use
$\gamma_*-a_*>0$ and for $c_2d^2\le |T_*|\le d$ also
$\gamma_*+1-2a_*>0$. On the first part
$W\log w=\Div W-w\Div\bar C_*$.
On the second,
$\iota_W\sigma=\pm G_0\alpha+O(\epsilon^{N-C})$
through one derivative, by contraction with $Y$.
Use $|j^1\alpha|\lesssim d^{-\rho_0/2}$ and take
the divergence. Thus almost everywhere along the arc
\[
       |W\log G_0|\lesssim |\Div W|+G_0^{1/2}
                                      +\epsilon^{N-C}.
\]
Integrating gives $G_0\gtrsim (1+|t|)^{-2}$.
Taking $C_2>4/\rho_0$ improves the temporary lower
bound on $d$. The time on the central trajectory
extends indefinitely by the same estimate.

Keep the origin of $r$ on the central trajectory
and take $P$ to be the Taylor polynomial through order
$N-1$ on the initial transversal. If all coefficients
through a large fixed order $k$ vanish, transport
as before gives $|j^1 M|\lesssim\epsilon^{k-C}$.
Here $C$ depends on $C_2$ but not on $k,N$.
This improves the bound on $\Psi_*$ and gives
$|\dd\zeta|\lesssim1$ by \eqref{e:circle-modified}.

Otherwise take the first nonzero index $q\le k$
and use \eqref{e:vertical-cases} with
$\eta=1/(2C_2)$ and $\delta=1/C_2$. Indeed
$|r|\lesssim\epsilon$ and
\eqref{e:vertical-jets} holds by integration in
flow coordinates as in Theorem~\ref{t:circle-two},
with errors $O(\epsilon^{N-C})$. Here $l,J$ are
chosen after $k$ and $N$ last. This improves the
bound on $\Psi_*$ for sufficiently small $d$.
Throughout this argument the compact neighbourhood
can be taken in such a range. Indeed the coefficients
of $P$ are constant along the trajectory, so $c_*$
can be fixed before choosing the neighbourhood.
By \eqref{e:circle-modified} and
$\xi\wedge\omega=-\omega(W)\sigma=w C_*^y\sigma$
in the chosen ordering, we obtain
\[
         1/2\le \zeta(W)\le2,\qquad
                |\dd\zeta|\lesssim 1+d^{-\delta}
                                       \lesssim\epsilon^{-1}.
\]
The area argument now gives an exit before an
eighth of the time limit. Stokes' theorem on
the same embedded strips as before compares exit
times by $t_2\le4t_1+C\epsilon^{-1}$ in absolute
time. The entire interval back to the central point
therefore exits before the time limit, a contradiction.
This proves Theorem~\ref{t:vertical}.
\contentspart{Topology and the distribution of the last transition}
\section{Nested regions on the Killing quotient}\label{s:annuli}

On an annulus where the count remains bounded, the
two boundary circles cannot lie in open regions of
different constant counts. The count in the central
hole can be arbitrary.

Use the universal cover of the quotient torus in
Section~\ref{s:circle-action}. Alternatively use the
cylinder of the subgroup generated by $2q$ for a
primitive integral class $q$ with some $\chi_j(q)\ne0$.

\begin{theorem}\label{t:annuli}
Under the assumptions on angles and regularity in
Theorem~\ref{t:vertical}, let $\Omega$ be a
compact connected region in the plane or cylinder
above, with finitely many smooth boundary circles.
Suppose $i\ge1$ is the maximum of $b$ on $\Omega$ and
on each boundary circle either $b=i$ throughout or
$b<i$ on a relative neighbourhood of the circle.
Then every boundary circle has count $i$ throughout
and the zeros of $D_i$ inside have uniformly bounded
order.
\end{theorem}

In particular, let two circles in open regions of
constant count bound an annulus.
If the count is bounded on the annulus, these two
counts agree and almost every label in the annulus
has this same count. This excludes nesting open rings
of increasing counts with bounded count between
successive rings. On the torus, if two disjoint circles
of the same primitive class $q$ as above lie in open
regions of different constant counts, the count is
unbounded on \emph{both} complementary annuli. Indeed
lift each annulus to the cylinder, going twice around
the boundary circles.

\begin{proof}
The spin arguments apply to all embedded loops in
either cover. In the cylinder the two parities for an
essential loop are opposite, by the proof of
Proposition~\ref{p:circle-area}. Thus the same exclusion
of a second crossing of a transverse segment holds.

Put $D=D_i$, $s=s_i$, $K=\{D=0\}\cap\Omega$. The
boundary circles of count $i$ have $D\ne0$ by continuity
of $R_i=D^2$ from the interior and \eqref{e:counts}.
The other boundary circles have $D=0$ in a collar.
Suppose $K\ne\varnothing$. As in Theorem~\ref{t:vertical}
there is a large fixed $N$ such that
\[
           j^N s\ne0\qquad(0<|D|\le d_0)
\]
for sufficiently small $d_0>0$. Indeed accumulation
of zeros of this jet on $K$ again gives a trajectory
tending to $K$ by the flow box argument in
Theorem~\ref{t:circle-two}. The second flow comparison
only needs a boundary in $D\ne0$ at which to stop
the flow. Use the same polygonal cuts between $K$
and $\{|D|\ge d_0\}$ for arbitrarily small $d_0$.
All regular points near $K$ lie away from the original
boundary. The jet argument only uses local potentials.

The remaining travel time argument must allow periods.
We will label the trajectories by their first entry
through these cuts.

Choose the cuts piecewise straight in $0<|D|<d_0$.
They may be divided into finitely many open edges on
which $s$ and the restriction of $\iota_{\bar B}\sigma$
do not vanish. At each endpoint the restricted zeros
have order at most $N$. Here are details of the choice.
As in the proof of Theorem~\ref{t:circle-two}, generic
lines cross $s=0$ with bounded order. At a zero of
$\bar B$ its order is at most that of $s$, by
$s=\sigma(\bar C,\bar B)$. Apart from countably many
points the leading term at such a zero is a power of
a linear form times a nonzero vector. Indeed use all
the differentials of the preceding derivatives of
both components. If they span the cotangent space
the point is isolated among zeros of this order.
Otherwise their span determines the linear form.

On each of the resulting countably many regular
arcs avoid lines tangent to the leading vector,
and likewise those tangent to $\bar B$ on the arcs
where only $s$ vanishes. The lines to avoid have
measure zero in the space of lines, being covered
by images of smooth curves. Elsewhere tangencies
to $\bar B$ are simple on a generic line by Sard's
theorem applied to the map sending a point to its
tangent line in this direction. Thus the intersections
are isolated, including at the common zeros, giving
the asserted finite subdivision. The cuts can be
made by unions of small polygons as in
Section~\ref{s:closedflux}.

In the part on the side of $K$ use the fields $V,U$
and form $\eta$ of Theorem~\ref{t:circle-boundary}
on $sD\ne0$. Almost every point there lies on a
trajectory of $V$ between two edges. Indeed the flow
from any short transversal up to first hit is injective
and preserves area. The bound on $V\log|sD|$ excludes
finite time approach to the zeros. The orbits reaching
vertices have area zero.

On each incoming edge take a label $t$ with
$\dd t=\iota_V\sigma$. The intervals of regular exits
through a given edge are open and carry $\dd t$ to
the same differential there. The travel time $T(t)$
on each such interval changes by the integral of
$\eta$ along the corresponding subarcs of the two
edges, with signs, by Stokes' theorem. There are only
finitely many intervals. Indeed, at an endpoint with
both limiting hits interior to their edges, the
travel time stays bounded. As in Section~\ref{s:closedflux},
the limiting trajectory must then meet a vertex before
or at exit, since otherwise a transverse exit persists.
Only finitely many incoming labels can do this by
uniqueness backwards. The other endpoints either
are vertices or map in the limit to vertices, and
the image intervals on the outgoing edges are disjoint.

At an endpoint of one of these intervals use the
expansion in the proof of \eqref{e:circle-time-order}
with $r=N+1$ and $D$ nonzero at the two edge limits. The two
edge labels differ by a constant, so this gives the
same expansion for the travel time. Since $\int T\,\dd t$
is finite by the area formula, the powers of exponent
at most $-1$ cancel. Thus for all measurable sets of
incoming labels
\[
                   \int_E T(t)\,\dd t\lesssim |E|^\delta
\]
with $\delta>0$ uniform.

Suppose $D$ has an interior zero through a sufficiently
large order $J$. In the interior take a ball tangent
to the closed set of such zeros at $o$, on its complement
side. Such a ball exists because $D$ is nonzero somewhere
in the connected interior. Almost every point of this
ball sufficiently near $o$ has $sD\ne0$, by the finite
order bounds there. On a circle of small radius $\rho$
about $o$, $|V|\lesssim\rho^{J\epsilon}$ with uniform
$\epsilon>0$ by the power estimate of
Theorem~\ref{t:circle-boundary}. The incoming labels of
arcs visiting the small ball consequently have total
length $O(\rho^{1+J\epsilon})$. Indeed each arc crosses
the circle, where on every regular strip the label
differential is $\iota_V\sigma$. Integrate its absolute
value over the circle and use the one dimensional
area formula. Thus the intersection of the two balls
has area $O(\rho^{\delta(1+J\epsilon)})$, impossible
for $J$ large. This proves the bound on the order
and excludes every boundary collar of lower count.
\end{proof}
\section{Where two terminal counts meet}\label{s:fronts}

An isolated drop in the number of transitions can occur
in a region with just one count on its open subsets.
To locate the change forced by the spatial return we
look for points approached by open sets of \emph{different}
counts. A finite order of the twist at such a point
has two consequences. It determines the shape of the
interface locally and can force a whole sequence of
ordinary transitions on both sides.

On an angle disk call a point an interface point if
every neighbourhood contains two open subdisks with
distinct constant counts and nonzero ordinary prefixes.
Write $\Sigma_\theta$ for this relatively closed set.
Use the ambient jets of Section~\ref{s:levels}.

\begin{theorem}\label{t:fronts}
Fix positive integers $J,k$. At sufficiently high finite
order suppose every prescribed label in Theorem~\ref{t:disk}
has only finitely many exits. In a single chart there are
a compact perfect set of angles of positive $d_A$-dimensional
measure, a rectangle $V$ in the disk coordinates and
two open subdisks of $V$ with distinct constant counts
$n_1<n_2$ and nonzero ordinary prefixes, common to all
these angles. On each disk $\Sigma_\theta$ separates
the two subdisks in $V$. All points of $\Sigma_\theta\cap V$
have the same final vertex $F$, of count $m\le n_1$,
and $|D_F|$ has a positive lower bound throughout $V$.
One of the following holds.
\begin{enumerate}
\item $F=A_m$ and at every such interface point
\begin{equation}\label{e:front-flat}
                j^J D_G=0\qquad(B(G)>m)
\end{equation}
for all accessible vertices. In particular at each
of these points $o$,
\[
  \liminf_{\Lambda\ni x\to o}
     \frac{d_{m+1}(x)}{\log(1/|x-o|)}\ge c(J+1).
\]
\item In each rectangle the interface is a single
regular graph $g=0$, where $g$ is a common defining
function with a nonzero disk derivative. In the two
components $b\le n_i$ respectively, with equality on
dense open sets ending at $A_{n_i}$. Here $m<n_1$.
The outgoing twist $f=D_{TF}/D_F$ has a fixed finite
order $r\ge1$ on the graph and its first nonzero Taylor
term at $o$ is $c_o(\dd g_o)^r$, $c_o\ne0$.

At any point where the slow direction $B_F$ crosses
this graph one has $r>2u$ for $u=P_F/Q_F$. Write
\[
 l=\begin{cases}
 \lfloor u\rfloor+1,&\dd g(C_F)=0,\\
 \max(k,\lfloor u\rfloor+1),&\dd g(C_F)\ne0 .
 \end{cases}
\]
Then $n_1\ge m+l$. On both sides every sufficiently
close label on that disk sees $l$ ordinary peaks from
$F$ onwards, of the same sign on each side. The two
signs agree for even $r$ and are opposite for odd $r$.
\end{enumerate}
\end{theorem}

Here $B_F=X_{F,3}$ and $C_F=X_{F,2}$. In the second
case the smaller count thus tests transversality of
the contracting directions. If $n_1-m<k$, at least one
of them must be tangent at every point of the graph.
The number $k$ is chosen before the Sobolev order.

\subsection{A common final vertex on the interface}

By Theorem~\ref{t:forced} we can start with two different
open counts on a cylinder. Work in an interior disk
connecting them and retain a compact set of angles of
positive $d_A$-dimensional measure as in
Section~\ref{s:selection}. Preserve orders of vanishing
through a sufficiently large fixed $L$ to be chosen
below. In each retained disk the open sets of constant
count and nonzero prefix have dense union, by
Proposition~\ref{p:branch}. In a connected open subdisk
the interface is nonempty exactly when two such counts
occur. Indeed in its absence the unique nearby open
count is locally constant. This also proves separation
by the interface.

For each disk in a countable basis the condition on
the angle that the interface meets it is Borel.
To test for an open count $n$, use closed subdisks of
positive radius from a countable family and test for
$R_{n+1}=0$ and $\min_{i\le n}|D_i|>0$ throughout.
Discard null sets of angles corresponding to all
meetings of measure zero in a countable product basis.
In the relative closure $Y$ of the remaining interface
points every nonempty open part now meets actual
interfaces over a positive measure of angles. The
closure is taken over the original compact set of
retained angles.

On $Y$ the final vertex is constant on some relative
open patch. Indeed for each accessible $F$ use the
closed conditions
\[
               |D_F|\ge 1/j,\qquad h_\infty\ge h_F .
\]
The second is closed by \eqref{e:height-variance},
and together they specify the final vertex by
Theorem~\ref{t:levels}. Use closed subcharts for the
countably many choices and apply Baire's theorem.
Shrink the ambient box to have $|D_F|$ bounded below
and $b\ge m=B(F)$ by lower semicontinuity.
On the patch $f=D_{TF}/D_F$ vanishes, and its reserved
jets agree with those of $W(\theta_{F,1})/(4p_F)$.

Suppose first that $j^L f=0$ on this patch. We explain
why $F$ must be ordinary. If $F$ is off the ordinary
path, $T^aF=A_{\pi(F)}$ for $1\le a\le A+3$.
By \eqref{e:prefix-jet} this last vertex has nonzero
determinant jet through a fixed order $m_0$.
But vanishing of the twist jet through sufficiently
large $L$ makes that jet zero.

To see the last assertion work on the free jet at
$F$. Straighten $B_F$ and write the first row as
$h(\dd y+q\,\dd z)$ with $q=0$ at $x=0$, using a
first integral on that transverse plane. Since the twist
is a unit times $q_x$, we may replace the first row by $h\,\dd y$
for the required finite computation. For this row the
determinants at $T^iF$, $1\le i\le a$, vanish identically.
Indeed pull back by
$y=y_0+tY$, keeping $z,x$ fixed, divide the first row
by $t$ and the velocity densities by $t$. The rows
and their inverse stay bounded in fixed jets.
The powers removed from the rows begin at $(1,0,0)$.
With total coordinate weight one, at a reflection of
the first row of weight $s$ its weight becomes $1-s$
and the others gain $2s-1$, before sorting, by
\eqref{e:row-reflection}. At the first step the new
active weight is one. Thereafter the other two weights
have sum with the active weight at least one apiece,
and the active weight stays at least one. Thus the sum
of the three weights increases strictly at each step.
The determinant in the initial coordinates tends to
zero, by polynomial continuation in the rescaled jets.
This proves the assertion for all $y_0,z,x$ and hence
for the jet.

We therefore have $F=A_m$. If $B(G)>m$ and
$j^J D_G\ne0$, there is a disk ray along which
$|D_G|\ge c_o t^J$ at distance $t$ from the point.
Since $\pi(G)>m$, \eqref{e:prefix-jet} gives
$|j^{m_0}D_{m+1}|\ge c'_o t^{CJ}$ there. Take
$L>m_0+CJ$ as well as large enough for the preceding
bounded path calculation. This proves \eqref{e:front-flat}.
The depth bound follows from \eqref{e:counts} and Taylor
expansion of the finitely many determinants in $R_{m+1}$.
Choose a smaller rectangle meeting the interfaces over
positive measure. Two fixed subdisks and two different
counts work on a positive measure subset by countability.
Take a compact subset of positive measure and pass to
the support of its restricted measure.

Otherwise let $r\le L$ be the least order of $f$ on
the patch. By preservation of orders on sections, a
disk derivative of order $r$ is nonzero at some point.
Removing one differentiation gives a function $g$
vanishing on the patch with a nonzero disk derivative.
Shrink to a rectangle where $g=0$ is a graph across
the rectangle. On each angle disk meeting the
interface there, the two halves each have a unique
open count. They must be different, hence the entire
graph consists of interface points. Choose common
counts, common smaller subdisks and a compact perfect
set of angles of positive measure as before.
Corollary~\ref{c:maximal} and density give the stated
bounds and final vertices on the halves. Neither
count can be $m$, since $D_{TF}$ would vanish on
that open half, contrary to the nonzero disk derivative.
All derivatives of $f$ of order below $r$ vanish on
the graph. Differentiating those of order $r-1$ along
the graph, including in the angular variable by
perfection, gives the stated pure normal Taylor term.

\subsection{The peaks on both sides}

Fix a point of the graph at which $\dd g(B_F)\ne0$.
Equation~\eqref{e:twist-list} gives $r>2u$. Use a
coordinate $s=g$ transverse to the graph on the disk
and put $\lambda=|s|$. The following estimates are
uniform on compact subarcs where the required
transversality persists. Write $F_i=T^i F$ and apply
the same reflections and permutations as for the
velocity $\nu_F$ to the triple
\[
       v=(r/2,-1-r/2,-1-r/2),
\]
obtaining $v_i$. With coefficients at the foot of the
transverse segment, the peak times satisfy
\begin{equation}\label{e:front-times}
    t_i=\frac{v_{i,1}}{p_{F_i}}\log(1/\lambda)+O(1),
                       \qquad 0\le i<l .
\end{equation}
The coefficients of the logarithm are positive and
strictly increasing. Each homogeneous comparison
holds to $O(\lambda^\delta)$ for at least
$\delta\log(1/\lambda)$ normalized time on each
side, including the curvature observations on one
causal geodesic.

Here are the spatial orders in this calculation.
At the foot, use the extensions of the free
rows at $F$ obtained by division by $D_F$.
For each fixed finite relative list, the signed
determinant jets there agree with direct calculation
on these rows by Theorem~\ref{t:levels}. Thus along
the transverse segment one can use that calculation
to any required fixed Taylor order. Centre the
straightening of $B_F$ at the displaced point, with
the second and third rows horizontal there in the
directions $\dd z,\dd x$. Pull back by the weights
$(r+2,1,1)$ on $y,z,x$ and remove these same powers
of $\lambda$ from the rows. Divide the pulled back
velocity densities by $\lambda^{r+4}$.
The scaled jets have a limit of the form used in
Section~\ref{s:division}. In fact $q|_{x=0}=0$ and
$q_x$ is a unit times the twist. In the scaled
variables its leading polynomial after division by
$\lambda^r$ is a nonzero multiple of
\[
           (\operatorname{sgn}s+l_1z+l_2x)^r,\qquad l_2\ne0 .
\]
The remaining rows tend to constant horizontal
rows. Here $l_1\ne0$ precisely when $\dd g(C_F)\ne0$.
The shifts of centre and the straightening have
bounded derivatives and the error in each required
jet is $O(\lambda)$.

Put $M=r+4$. For any relative target $H$ on the list
let $v_H$ be the transform of $v$ along the tree path
from $F$. The weights removed from its rows are
$M/2+v_{H,j}$. Indeed the reflected row of weight
$s_1$ acquires weight $M-s_1$, the others gain
$2s_1-M$, and then the rows are permuted. This
follows from \eqref{e:row-reflection}, with continuation
at zeros. Consequently
\begin{equation}\label{e:front-orders}
 D_H=O(\lambda^{e_H}),\qquad e_H=\sum_j(v_{H,j}-v_j).
\end{equation}
For $H=F_i$, $0\le i\le l$, one has
$D_H=\lambda^{e_H}(c_i^\pm+O(\lambda))$ with
$c_i^\pm\ne0$ on the respective sides. Indeed for
$l_1l_2\ne0$ translate the horizontal linear coordinate
in the dilation calculation of Section~\ref{s:division}.
The positive factors $b_i$ there show that every
normalized twist has the initial sign at the observation
point. This proves nonvanishing and gives
$\sgn(c_i^\pm c_{i+1}^\pm)=\sgn(c_o s^r)$.
Through the first $\lfloor u\rfloor+1$ determinants
the third row is not used in the twist calculations.
One can therefore add a constant multiple of the
second horizontal row to the third to apply the same
calculation when $l_1=0$.

It remains to compare the other terms in the volume.
On any fixed compact positive range of
$Q_F^2 t/\log(1/\lambda)$ the depth is comparable to
$\log(1/\lambda)$ and the current unit to $Q_F^2$.
Indeed at the foot all targets in $Q_F^-$ vanish,
so their values are $O(\lambda)$ on the segment.
Use \eqref{e:plateau} with threshold $\lambda^\rho$
for sufficiently small fixed $\rho$ to place an $F$
mark before the range at depth comparable to
$\rho\log(1/\lambda)$. Now use \eqref{e:mark-size}
and \eqref{e:time-depth}. The concentration proof
of Proposition~\ref{p:sums} therefore retains just
a fixed finite relative list, with power small
discarded mass. Its size and all required orders
can be chosen using only the digit bound, $r$ and
the number of peaks.

At $t=\sigma\log(1/\lambda)$ the coefficient of
$\log(1/\lambda)$ in the upper bound for
$\log(|D_H|e^{-h_Ht})$ is
\[
              \sum_j(\sigma\nu_{H,j}-v_{H,j})+\sum_j v_j .
\]
At $\sigma=v_{i,1}/p_{F_i}$ the first triple at
$F_i$ has one zero and two strictly negative entries.
For $i=0$ the other entries are $1-r/(2u)$ and
$1-ru/2$. Reflection in the zero preserves the
triple before sorting. The next positive velocity
starts at a negative entry and the other entries
decrease, proving the assertion and the strict
ordering by induction. Only $F_i,F_{i+1}$ maximize
the sum. Indeed reflection in a strictly negative
entry decreases it and leaves both available entries
for continuation strictly negative, of modulus at
least the new positive entry. Iterate along the
simple path.

The nonzero leading coefficients in
\eqref{e:front-orders} now give \eqref{e:front-times}
at the exact crossing $\pi_{F_i}=\pi_{F_{i+1}}$,
with all other mass $O(\lambda^\delta)$.
Proposition~\ref{p:isolated} gives the claimed
comparisons, and the geodesic construction in
Section~\ref{s:disks} gives the curvature readings.
Between successive crossings the middle term
dominates away from the two windows by linearity
of each log ratio. Thus the count increases by
$l$ from $F$, giving $n_1\ge m+l$ on the side
of smaller count. This completes the proof.

\subsection{The scale of a flat twist}

Even when all the available jets of the twist vanish
on the interface, the twist can have a simple profile
on the distance over which its logarithm changes by
one. This distance gives a second term in the times
of the peaks.

\begin{proposition}\label{p:front-exponential}
Fix $k\ge1$. There is a finite $J$ such that at
sufficiently high finite regularity the following
holds in the prescribed charts. Let $o$ be a permanent
point ending at $F=A_m$ and set $f=D_{TF}/D_F$.
Take any sequence of prescribed labels tending to
$o$ with $f\ne0$. Suppose that along the sequence,
for some $\lambda\to0$ and covector $\xi$,
\begin{equation}\label{e:front-exponential}
\begin{gathered}
 L=-\log|f|\to\infty,\qquad l=\log(1/\lambda)=o(L),
             \qquad \lambda\,\dd\log|f|\to\xi,\\
 \lambda^j\partial^j\log|f|\to0\quad(2\le j\le J),
             \qquad \xi(B_F(o))\xi(C_F(o))\ne0 .
\end{gathered}
\end{equation}
Use the ambient jets. Then all sufficiently late
members see $k$ ordinary peaks from $F$ onwards,
all of sign $\sgn f$. With $v_i$ obtained as in
\eqref{e:front-times} but starting at
\[
                v=(L/2,-L/2-l,-L/2-l),
\]
the peak times satisfy $p_{F_i}t_i=v_{i,1}+O(1)$.
\end{proposition}

For example $|f|=b\exp(-a/s^\rho)$ with $a,b$
smooth positive, $\rho>0$ and $s$ a defining function
has this profile with $\lambda=s^{1+\rho}$ wherever
both directions cross. The first peak has no $l$ term.
At the second peak $l$ enters with coefficient
$-1$ in the product with the positive speed.

\begin{proof}
All required derivatives of $D_{TF}$ are
$O(e^{-L+o(L)})$ by \eqref{e:front-exponential}.
Thus $P_{m+1}\le e^{-cL}$ by \eqref{e:threshold}.
Also $Q_F^-\le e^{-c'L}$ by \eqref{e:prefix-jet},
since each lower target joins the ordinary path
strictly after $F$. Hence on any fixed compact
positive range of $Q_F^2 t/L$ the same finite list
argument as for \eqref{e:front-times} applies.
For this list Theorem~\ref{t:levels} lets us compute
on the rows $S_{F,i}/D_F$ up to $e^{-K L}$ for
any fixed $K$, by taking the accuracy there for
the cut at $m+1$.

Centre the straightening used for
\eqref{e:front-orders} at each label. Pull back by
the factors $(|f|\lambda^2,\lambda,\lambda)$ and
remove them from the rows, dividing the velocity
densities by $|f|\lambda^4$. In fixed jets the limit
of the twist of the first row is a nonzero multiple
of $\exp(a x+b z)$ with $ab\ne0$, after passing to
a subsequence of fixed sign. Indeed the logarithmic
derivatives give this exponential in the horizontal
variables. Each $y$ derivative gains the factor
$|f|\lambda^2$ instead of $\lambda$. The initial
row limit follows by integration from $x=0$.
The other two rows are constant and horizontal.

To see that all ensuing twists are nonzero, use
$s=ax+bz$ and subtract an exact form in $z$ by
changing $y$. Up to constant factors the first
row is now $\dd y+e^s\dd Z$, with $Z$ a nonzero
multiple of $z$. Both other rows restrict to nonzero
multiples of $\dd Z$ on $s=\mathrm{const}$. In the
coordinates $(y,Z,s)$ every row depends only on $s$.
Write its first two components as
$e^{rs}(A,B e^s)$, allowing different $r$ on each
row. The sign of its twist is the sign of $AB$
times the orientation sign, since the volume
density is constant. For a reflection in the
first row with coefficients $(A,B)$,
\eqref{e:row-reflection} replaces the coefficients
$(C,D)$ of either other row, up to a common nonzero
factor, by
\[
      (C,D)-\frac{2p}{\nu_j+3p}
                       (C/A+D/B)(A,B).
\]
This follows by cancelling $r$ against the logarithmic
derivative of the twist. The multiplier $2p/(\nu_j+3p)$
is greater than one or negative. Thus if $AB>0$ and
$(C,D)$ has one weak sign and is nonzero, the new
coefficients have one strict sign. The inverted row
retains this property.

With $M=L+4l$ the factors removed from the rows
at a relative target $H$ are $\exp(-M/2-v_{H,j})$.
Consequently
\[
      |D_H|\lesssim \exp\left(-\sum_j(v_{H,j}-v_j)\right)
\]
with the reverse bound on the indicated path.
All rescaling costs on the list are at most
$e^{C L}$, absorbed by choosing $K$ large. At
$p_F t=L/2$ the two inactive entries of
$(t\nu_F-v)/L$ tend to $-1/(2u)$ and $-u/2$.
The strict inequalities in the comparison following
\eqref{e:front-orders} therefore hold again, now
with gaps of order $L$. The compact range used above
can be chosen from the digit bound and $k$ alone.
The same two dominant terms give the claimed times
and ordinary comparisons.
\end{proof}

\subsection{A flat boundary crossed in two directions}

Suppose the first twist rises from a region where it
vanishes. There need be no first nonzero Taylor term.
We give a test for a third transition in terms of the
geometry of the first twist alone. In the angle range
used here the old third row gives the new second row.

In volume coordinates $(y,z,x)$ write the free rows at
$F$ as
\begin{equation}\label{e:front-rows}
 b_1\omega,\qquad b_2(\dd z+\ell_2\omega),\qquad
 b_3(\dd x+\rho\,\dd z+\ell_3\omega),\qquad
                 \omega=\dd y+\xi\,\dd z .
\end{equation}
Thus up to speed the slow and fast fields are
$X=\partial_x$ and $Z=\partial_z-\xi Y-\rho X$,
where $Y=\partial_y$. Put $f=W(\omega)=X\xi$.

Convexity of the fourth root of the twist modulus
along $X$ will suffice. For the square root we give two
further tests, one using the slope $Zf/Xf$ of the twist
levels in the contracting plane and the other using
their spacing along $X$. Write $l=\log|f|$ and $\lambda_0=Xl$.
For some constant $K$, for each fixed $R<\infty$,
require sufficiently near the graph that
\begin{equation}\label{e:front-spacing}
 \lambda_0(x')\le K\lambda_0(x)
        \qquad\text{if}\quad |l(x')-l(x)|\le R
\end{equation}
on the same $X$ line. The neighbourhood can depend on $R$.

\begin{proposition}\label{p:front-third}
There is an absolute $e_0>0$ with the following property.
Take $1<u=P/Q<1+e_0$ and $C^{12}$ rows and speeds
on an open box. Suppose near $o$ on a continuous graph
$x=a(y,z)$ one has
\begin{equation}\label{e:front-cross}
 f=0\ \text{below},\qquad |f|>0\ \text{and}\quad
                \sqrt{|f|}\ \text{convex in }x\ \text{above}.
\end{equation}
Assume $Zf/Xf\in L^2$ above the graph. At sufficiently
high finite order one can replace this assumption by
\eqref{e:front-spacing} or by convexity of $|f|^{1/4}$
in $x$ above the graph. The order may depend on a
compact subinterval for $u$.
Suppose the $Z$ curve through $o$ meets both strict
sides arbitrarily close to $o$. Then all three
$D_{T^j F}$, $1\le j\le3$, are simultaneously nonzero
arbitrarily close to $o$.

On the prescribed disks at sufficiently high finite order
one has the following version, excluding angles of
arbitrarily small Hausdorff dimension. Use $F=A_m$ with
$D_F\ne0$ and the rows $S_{F,i}/D_F$. Suppose the slow
field is tangent to the disk locally and the fast field
is tangent below the graph. Use $y=\theta$ and impose
the same conditions on this disk with $a=a(z)$,
testing crossing and slope by $Z_0=\partial_z-\rho X$. Then
$b\ge m+3$ arbitrarily close to $o$ on the same disk.
\end{proposition}

In particular \eqref{e:front-spacing} holds if
$f X^2 f/(Xf)^2\to1$ uniformly, since its difference
from one is $\partial_l\log\lambda_0$. In this case
even an unbounded slope needs no integrability test.
For instance, a transverse boundary with
$|f|=\exp(-h/(x-a)^j)$ above it, $j>0$, $a,h$ smooth
and $h>0$, satisfies all three tests on a sufficiently
small box.

\begin{proof}
For the disk assertion suppose $b\le m+2$ locally.
By Corollary~\ref{c:maximal} every final vertex $G$
has $\pi(G)\le m+2$, so $h_\infty\ge h_{m+2}$.
Theorem~\ref{t:levels} gives the exact reflections and
$D_{T^3 F}=0$. Use volume coordinates straightening
the projection of the slow direction onto the sections
$y=\theta$. By preservation of orders in
Section~\ref{s:selection}, the zero normal component of
the slow field has zero jets on the disk to the required
order. Hence \eqref{e:front-rows} holds there in jets.
Below the graph $\xi=0$ by fast tangency, so
$|\xi|\lesssim |f|$ on the disk by integration.
Thus replacing $Z$ by $Z_0$ in the slope costs $O(1)$.
For the full box with square integrable slope put $Z_0=Z$.

We can treat the full box under either alternative
on sections too. Below the graph $\xi$ is independent
of $x$. Choose $y'=y'(y,z)$ with $Zy'=0$ there,
$Yy'>0$, and take $x'=x/(Yy')$. Then
$\xi'=(Yy')\xi-\partial_z y'$ vanishes below the graph
and $f'=(Yy')^2 f$, preserving the conditions on $X$
lines. Drop the primes. Any short $Z$ arc from the
strict lower to the strict upper side gives a $Z_0$
arc meeting both, since the fields agree until the
first entrance into the upper side. Such a crossing
persists on nearby sections. We may therefore apply
the section argument below to arbitrarily short arcs,
using \eqref{e:log-lift} on the retained sections.

Write $g=Xf$. Convexity gives $g/f\ge2/(x-a)$ and
$f Xg/g^2\ge1/2$. On the upper side set
\[
\begin{aligned}
 p&=PQ,\qquad p_1=p-Q^2,\qquad C=p_1-(P-Q)^2/2,\\
 a_2&=(1+Q^2/(2p))\ell_2,\qquad a_3=(1+P^2/(2p))\ell_3,\\
 G&=g-fX\log p+a_2 f^2,\qquad
 H=Zf+(2Y\xi-Z\log p)f-a_3 f^2,\qquad v=H/G .
\end{aligned}
\]
In particular $G/g\to1$ and $v=Zf/G+O(1)$. Use the coefficients
\[
\begin{gathered}
 e=u-1,\quad \sigma=(2u-1)/(2u),\quad c=2e/(1+2e),
 \qquad k=(2u-1)/(u(2-u)),\\
 d=k-1,\quad A=d/c,\quad \mu=A-kd,\qquad
                 \delta=p_1/C-1=e/(2-e).
\end{gathered}
\]
The new positive row is proportional to
$\omega_1=\dd y+\xi_1\dd z$. Modulo this row the
new second row is proportional to $\eta=\dd x+s\dd z$,
where by \eqref{e:row-reflection}
\[
 \xi_1=\xi-\Delta,\qquad \Delta=\sigma f^2/G,\qquad
 s=\rho+kv,\qquad \cD=\partial_z-\xi_1Y-sX .
\]
Differentiation gives
\begin{equation}\label{e:front-t}
\begin{gathered}
 \lambda=G/f,\qquad w=X\log|G|-2X\log p+2a_2 f-X\log\sigma,
 \qquad t=w/\lambda,\qquad L=t-c,\\
 f_1=X\xi_1=\sigma f L,\qquad
               U_0=p/f,\qquad U_1=p_1/f_1=c U_0/L .
\end{gathered}
\end{equation}
Since $XG=Xg+O(|g|)$, $t\ge1/2-o(1)$, hence
$L\asymp t$ for small $e_0$. The first two determinants
therefore stay nonzero throughout the upper side.

We record the derivative bounds used below. With $q=8$,
interpolation on a left interval of length $|f|^{1/q}$
gives
\[
 |g|\lesssim |f|^{1-1/q},\quad |Xg|\lesssim |f|^{1-2/q},
 \quad t\lesssim |f|^{-2/q}.
\]
On compact inner boxes $|Yh|\lesssim |h|^{1/2}|f|^{-\zeta}$
for $h=f,g,G$ and $\zeta=1/100$. Indeed the square root
bound for tangential derivatives follows from constant
sign and bounded second derivatives. On a disk use
\eqref{e:log-lift} with the Lipschitz bound from
Section~\ref{s:components}. More explicitly, on
$|f|\asymp e^{-n}$ choose $Y_*=Y+v_*$ with $v_*$ tangent,
\begin{equation}\label{e:front-lift}
 |v_*|+|\partial_{x,z}v_*|\lesssim |f|^{-\zeta},\qquad
 |Y_* h|\lesssim |f|^{-\zeta}(|h|+|f|^{K_0})
\end{equation}
for all the smooth numerators and denominators in this
proof, with $K_0$ sufficiently large. This gives the
asserted normal bounds. The charts can all be fixed
in advance on countably many smaller boxes with nonzero
pivots, using the projection above before restricting
to an angle. We can patch the lifts by a smooth partition
in $\log|f|$, retaining \eqref{e:front-lift} with the
derivative bound enlarged to $O(|f|^{-1/2-\zeta})$.
In both versions $Y\xi_1$ and $f_1Y\log|G|$ are bounded.

Let $\cV_j$ be the mixed velocity after $j$ steps
and put $R=-\eta(\cV_2Y)/2$, $\tau=-R/U_1$.
The second reflection gives a positive row proportional
to $R\omega_1-C\eta$, by evaluating its eigenvector
equation on $Y$. In fact the $(z,x)$ components added
to $\cV_jY$ at each step $j=0,1$ are
\[
        2\big(XU_j,\,2(Y\xi_j)U_j-(\partial_z-\xi_jY)U_j\big),
                        \qquad \xi_0=\xi .
\]
Consequently
\[
\begin{aligned}
 R&=\cD(U_0+U_1)-\Delta YU_0-2(Y\xi)U_0
                        -2(Y\xi_1)U_1-\eta(\cV_0Y)/2\\
  &=d\lambda v U_0+\cD U_1-2(Y\xi_1)U_1+O(1+|v|).
\end{aligned}
\]
If the third determinant vanishes throughout, taking
the twist of $R\omega_1-C\eta$ gives
\[
 \cD R=(f_1/C)R^2+(\cD\log C+Y\xi_1-Xs)R-CYs .
\]
Thus for $V=\cD\log|G|$ and $E=1+|v|$ we obtain
\begin{equation}\label{e:front-system}
\begin{aligned}
 \cD\log|f|&=-d\lambda v+O(E),\qquad
                 V=Xv-dwv+O(E),\\
 \cD\log L&=\tau+Awv+O(E),\\
 XV+dwV-\mu w^2v&=(w-c\lambda)\tau+O(|V|+wE),\\
 \cD\tau&=-\delta\tau^2-k(Xv)\tau+A(w-c\lambda)v\tau
                             +(C/U_1)Ys+O(E|\tau|).
\end{aligned}
\end{equation}
For the first line use $ZG-XH=O(|G|+|H|)$.
The formula for $R$ gives the second and then
$\cD\log|U_1|=-\tau-A(w-c\lambda)v+O(E)$, giving
the last. For the third use
$[\cD,X]=(Xs)X+f_1Y$ to compute
$\cD w=XV+kwXv+O(|V|+wE)$ and differentiate $t=w/\lambda$.

Regularize the logarithmic slope by
$b_\epsilon=G/(f\pm\epsilon)$ with the sign of $f$,
$r=f/(f\pm\epsilon)$. Put $N=wv$, $a_\epsilon=1-r/t$.
The terms $(w-c\lambda)v\tau$ in \eqref{e:front-system}
cancel in the divergence of
$J=b_\epsilon^2(vV X-\tau\cD/A)$. More precisely,
\begin{equation}\label{e:front-energy}
\begin{aligned}
 b_\epsilon^{-2}\Div J
 &= (V+a_\epsilon N+c\tau)^2+(\mu-a_\epsilon^2)N^2
        +2cdN\tau+(\delta/A-c^2)\tau^2\\
 &\quad -(C/(AU_1))Ys+O(E(1+|V|+|N|+|\tau|)).
\end{aligned}
\end{equation}
Indeed $X\log b_\epsilon=w-r\lambda+O(1)$,
$\cD\log b_\epsilon=V+dr\lambda v+O(E)$ and
$\Div\cD=-kXv+O(E)$. The quadratic form controls
$V^2+N^2+\tau^2$. To see this use
$|a_\epsilon|\le1+o(1)$, $\mu=1+e/2+O(e^2)$,
$\delta/A-c^2=e/2+O(e^2)$ and $cd=O(e^2)$,
shrinking near the graph after fixing a compact
subinterval of $0<e<e_0$.

Put $\mathcal E=1+V^2+N^2+\tau^2$. For an interior cutoff
$0\le\chi\le1$ we obtain
\begin{equation}\label{e:front-int}
 \int\chi^2 b_\epsilon^2\mathcal E
 \le C_0\int b_\epsilon^2\big(\chi^2+|Z_0\chi|^2+
                 |f||\dd\chi|^2+v^2|X\chi|^2\big)+C_1 .
\end{equation}
Here $b_\epsilon$ is zero on the lower side, and
$|Z_0 b_\epsilon|^2\lesssim b_\epsilon^2\mathcal E$
by \eqref{e:front-system}. Constants are independent
of $\epsilon,\chi$, and only $C_1$ may depend on the
section. Indeed integrate \eqref{e:front-energy} against
$\chi^2 b_\epsilon^2$. In the box use
$\cD=Z_0+\Delta Y-kvX$, on the disk use the tangential
part $Z_0-kvX$ first. Cauchy's inequality gives the
displayed costs of differentiation, and the $v^2$
error can be absorbed since $w\to\infty$.

The coefficient $M=b_\epsilon^2 C/(AU_1)$ of $Ys$
is $O(b_\epsilon^2 |f|^{1-2/q})$ with
$YM=O(b_\epsilon^2)$. For this derivative use
\[
 G^2 f_1=fG^2-(X\sigma)f^2G-2\sigma fgG+\sigma f^2XG
\]
before dividing by $(f\pm\epsilon)^2$, and the derivative
bounds above. In the box integrate by parts in $Y$.
On the disk write
$Y=Y_*-v_*$. By \eqref{e:front-lift} and the lower
bounds on the denominators,
\[
 |Y_*s|+|Y_*\tau|\lesssim |f|^{-\zeta}(E+|\tau|),
 \quad |Y_*M|\lesssim b_\epsilon^2 |f|^{1-2/q-\zeta},\quad
 |Y_*\xi_1|\lesssim |f|^{1-\zeta}.
\]
For $s$ alone the first bound uses just $E$.
Integrate $v_*s$ by parts using $v_*M=Y_*M-YM=O(b_\epsilon^2)$.
The normal derivative in $\Div J$ is
$Y(\xi_1 b_\epsilon^2\tau/A)$. Split it the same way,
using $|Y_*\log b_\epsilon|\lesssim |f|^{-\zeta}$ and
$|\xi_1|\lesssim |f|$. Thus terms differentiating
$\chi$ have bound
$C b_\epsilon^2 |f|^{1-2/q-\zeta}
 \chi|\dd\chi|(E+|\tau|)$, sufficient for
\eqref{e:front-int}. A fixed cutoff to the small values
of $|f|$ where the lift applies on the section costs just
an additive constant, since all quantities on the left
are bounded away from this range.

All integrations can first include a further squared
cutoff rising on $\nu<|f|<2\nu$. Its extra cost on the
right of \eqref{e:front-int} tends to zero for fixed
$\epsilon$, since $b_\epsilon^2\lesssim_\epsilon
|f|^{2-2/q}$, $|Xl|\lesssim |f|^{-1/q}$ and
$|\dd l|+|v|\lesssim |f|^{-1/2-\zeta}$. Thus the estimate
also applies to cutoffs locally Lipschitz on the upper side.

First take $v\in L^2$. In a thin flow box about a short
$Z_0$ arc with endpoints on strictly opposite sides
take a smooth cutoff $\chi$, itself a square, equal to
one near a point of the graph on the arc, with $Z_0\chi$
supported at the two end caps. In \eqref{e:front-int}
the last integral on the right is bounded by
\[
 \eta\int\chi^2 b_\epsilon^2 N^2+
             C_\eta\int v^2 |X\chi|^4/\chi^2
\]
since $b_\epsilon\lesssim w$. The quotient of cutoff
factors is bounded and $\eta$ can be arbitrarily small.

Poincar\'e's inequality on the short $Z_0$ arcs now
gives a uniform bound on $\int\chi^2 b_\epsilon^2$,
since the length can be chosen small after $C_0$ and
$b_\epsilon Z_0\chi$ is uniformly bounded. But on a
positive measure family of $x$ segments across the
graph where $\chi=1$, the integral of $b_\epsilon$
grows like $\log(1/\epsilon)$ by $G=g+O(|f|)$.
This proves the result for square integrable slope.

\smallskip
\noindent\textit{Localization by twist levels.}
Under \eqref{e:front-spacing} we follow a short crossing
arc $x=x_*(z)$ of $Z_0$ on a section. We localize about
its twist value, so that the cost of rapid motion of the
levels can be absorbed on the left of \eqref{e:front-int}.
Write $x(l,z)$ for the position of a level. On the upper
side put $U=\lambda v$. We have
\begin{equation}\label{e:front-trace}
\begin{gathered}
 |Z_0 l-U|\lesssim1,\qquad
          U^2+|\partial_l U|^2\lesssim\mathcal E,\\
 |x_z(l,z)+\rho(x(l,z),z)|\lesssim (1+|U|)/\lambda_0 .
\end{gathered}
\end{equation}
Indeed $\lambda=\lambda_0+O(1)$,
$X\log\lambda=w-\lambda+O(1)$ and $w\gtrsim\lambda$,
so the middle estimate follows from the first line
of \eqref{e:front-system}. The others follow by
differentiating $l$ and its inverse.

Choose a small $h>0$ and use \eqref{e:front-spacing}
with $R=(2+\log K)/h$. Choose the arc short enough
within this neighbourhood and then $\epsilon$ small.
Put
\[
 l_*=\log\max\{\epsilon,|f(x_*(z),z)|\},\quad
 W_*=\exp(-h|l-l_*|),\qquad
                  \Lambda_*=\lambda_0(x(l_*,z),z).
\]
Use a fixed cutoff $\phi(x)$ supported inside the
neighbourhood, equal to one from below the graph
through all levels $l\le l_*+1/h+1$. This is possible
by taking the arc sufficiently close to the crossing.
With $M_*=\int\phi^2 W_*^2 b_\epsilon^2\,\dd x$ one has
\begin{align}
 M_*&\asymp \Lambda_*/h, \label{e:front-mass}\\
 M_* |U(x(l_i,z),z)|^2
   &\lesssim h^{-1}\int \phi^2 W_*^2 b_\epsilon^2
                              \mathcal E\,\dd x ,
 \qquad l_i=l_*,\,l_*+1/h .\label{e:front-point}
\end{align}
These constants may depend on $K$, independently of $h$.
Indeed $b_\epsilon^2\,\dd x\asymp r^2\lambda_0\,\dd l$.
On $[l_*,l_*+1/h+1]$ we have $r\ge1/2$ and
$\lambda_0\asymp\Lambda_*$. This gives the lower bound
and, by the trace inequality on $[l_i,l_i+1]$ and
\eqref{e:front-trace}, the point estimate. For the upper
bound sum over intervals of length $R$ on either side.
Each successive factor $K$ is offset by $e^{-2hR}$.

When the arc goes below the graph, we still need the
cutoff to decay with distance from the arc. Use
\[
 H_* = x(l_*+1/h,z)-x(l_*,z)\asymp (h\Lambda_*)^{-1},
 \qquad \psi =
  \left(1+\frac{x(l_*,z)-x_*(z)}{H_*}\right)^{-1}.
\]
The difference in the numerator is nonnegative.
Where it is positive $l_*=\log\epsilon$ is constant,
and where it vanishes $\psi=1$. Consequently
\[
 |(\log\psi)'|+h|l_*'|
       \lesssim 1+h\sum_{i}|U(x(l_i,z),z)|.
\]
For $\psi$ use \eqref{e:front-trace} at the two fixed
levels and the Lipschitz bound for $\rho$ over each
of the two differences. For $l_*$ use the first
estimate along the arc.

Choose a cutoff $\eta(z)$ equal to one across the
crossing, supported in the arc interval and varying
only where the arc is strictly to either side. Take
$\chi=\eta\psi\phi W_*$. The cost of differentiating
$\eta$ in \eqref{e:front-int} is uniformly bounded.
In fact $\psi^2 M_*$ stays bounded on both caps
by \eqref{e:front-mass}, using $\psi\lesssim
(h\Lambda_*)^{-1}$ on the strict lower cap. The cost
of $\phi'$ is bounded as well. For the other factors,
$|X\log W_*|\le h\lambda_0$ and
$|Z_0\log W_*|\le h(|U|+|l_*'|+C)$.
Thus all differentiated terms on the right together
cost at most
\[
 C\int\chi^2 b_\epsilon^2+
 Ch\int\chi^2 b_\epsilon^2\mathcal E+C' .
\]
Indeed $|f|\lambda_0^2$ is bounded, $\lambda_0|v|\lesssim
|N|$, and each point value squared costs $C/h$ by
\eqref{e:front-point} with prefactor $h^2$.
Only $C'$ depends on the chosen arc, section and cutoffs.
Take $h$ small to absorb the second term.

It follows for $M(z)=\eta^2\psi^2 M_*=\int\chi^2
b_\epsilon^2\,\dd x$ that
\[
       \int |(\sqrt M)'|^2\,\dd z
           \le C\int M\,\dd z+C'' .
\]
Indeed differentiate with $Z_0$ under the integral
and integrate $\rho X$ by parts. Use the bound for
$Z_0 b_\epsilon$ and the same cutoff estimates.
On a sufficiently short arc Poincar\'e's inequality
now gives a uniform bound on $\sup M$. This contradicts
\eqref{e:front-mass} where the arc approaches the graph
through the upper side with $|f|\ge\epsilon$, since
$\psi=1$ there and $\Lambda_*\ge2/(x_*-a)$.

\smallskip
\noindent\textit{Convexity of the fourth root.}
We now allow arbitrary spacing. We will find a sequence
of levels on which a large value of $\lambda_0$ at one
point persists across a fixed interval in $z$.
Here $f Xg/g^2\ge3/4$, so $t\ge3/4-o(1)$.
Use a section and set
\[
\begin{gathered}
 R_0=V+(d+1-1/t)N,\qquad
 K=\exp(-\kappa\sqrt{1+(l-l_*)^2}),\\
 \dd m=\phi^2 K\lambda^2\,\dd x,\qquad
 M=\int\dd m,\qquad I=\int\mathcal E\,\dd m .
\end{gathered}
\]
Take a fixed cutoff $\phi(x)$ equal to one near the graph,
varying only below or on a compact part of the upper side,
and integrate on the upper side. Choose $\kappa>0$ small
and take $l_*\to-\infty$. Then $M\to\infty$ uniformly
on compact intervals by $\lambda^2\dd x\asymp\lambda_0\dd l$
and $\lambda_0\ge 2/(x-a)$. With the interpolation order
$q>4/\kappa$ the mass is finite and continuous.
Also $I$ is locally integrable for each $l_*$. Indeed
apply \eqref{e:front-int} with $\chi=\eta(z)\phi K^{1/2}$,
absorbing the cost of differentiating $K$ by
\eqref{e:front-trace} and small $\kappa$, then let
$\epsilon\downarrow0$.

The second flux needed here is $-\lambda^2\tau\cD/t$.
Its divergence divided by $\lambda^2$ is
\[
 \frac1t\left[
    (\delta+L/t)\tau^2+2d R_0\tau-(C/U_1)Ys
                            +O(E|\tau|)\right]
\]
by \eqref{e:front-system}, since
$\cD\log t=(L/t)(\tau+A N)+O(E)$.
Add this to \eqref{e:front-energy} with $r=1$.
The resulting quadratic form bounds from below
\[
 (1-o(1))\big(R_0^2+(2t-1)U^2+\tau^2/t\big)
                        +c_e(V^2+N^2+\tau^2),\qquad c_e>0 .
\]
Here the loss can be made small by choosing $e_0$ small.
Indeed the first square is $(R_0-dN+c\tau)^2$,
and $(1-(1-1/t)^2)N^2=(2t-1)U^2$.

Put $I_1=\int(R_0^2+(2t-1)U^2)\,\dd m$,
$I_2=\int\tau^2/t\,\dd m$ and
$T=\int(1/A+1/t)\tau\,\dd m$. We need the constants
in the two bounds
\[
 \frac{|M'|^2}{4M}\le (1/5+o(1))I_1+O(M),
 \qquad
 \frac{|T|^2}{M}\le(13/3+o(1))I_2 .
\]
The errors in these constants can be made arbitrarily
small by shrinking the box, taking $\kappa$ small
and $l_*$ sufficiently negative. In fact
$X\log\lambda=(t-1)\lambda+O(1)$ gives
$\int t\,\dd m=(1+o(1))M$ by parts. Thus
$\int t(1/A+1/t)^2\,\dd m\le(13/3+o(1))M$
since $A\ge1$. Also
$Z_0\log\lambda=R_0+O(E)$ by \eqref{e:front-system},
so up to $O(M)+o(1)\sqrt{MI_1}$,
\[
     M'/2=\int R_0\,\dd m=-\int(t-1)U\,\dd m .
\]
Use $R_0=Xv+(t-1)U+O(E)$ and integrate in $x$.
The derivatives of $K$ cost at most
$C\kappa(M+\sqrt{MI_1})$, and $|v|=|U|/\lambda$.
Take the two expressions with weights $1/5,4/5$
and apply Cauchy's inequality, using
\[
 \int\frac{(t-1)^2}{2t-1}\,\dd m
   =\frac14\int\big(2t-3+(2t-1)^{-1}\big)\,\dd m
   \le(1/4+o(1))M .
\]

Test the combined divergence with $\eta^2\phi^2 K/M$.
The cost inside the integral with weight $\eta^2/M$
of differentiating the mass is bounded by
\[
       |T M'/M|\le(\sqrt{13/15}+o(1))(I_1+I_2)+O(M).
\]
All other costs are estimated as in \eqref{e:front-int}.
For clarity the coefficient of $Ys$ now contains also
$\lambda^2 C/(tU_1)$. Its $Y$ derivative is still
$O(\lambda^2)$, by $f_1/t=\sigma f(1-c/t)$ and
the bounds there for $Y(\lambda^2 f_1)$ and $Y(\lambda^2 f)$.
The lift estimates hold also for $1/t$ by $t\gtrsim1$.
Thus terms with $M'/M$ coming from normal derivatives
cost an arbitrarily small multiple of $I$ by the factor
$|f|^{1-2/q-\zeta}$ and the mass bound. One may first
truncate at $l=-R$ with a smooth cutoff of unit width.
The added costs tend to zero by local integrability of
$I$. This also justifies the weak derivative calculation
for $M$, and $1/M$ can be approximated in local $H^1$.
After absorption we have, on each compact interior
interval, uniformly in $l_*$,
\begin{equation}\label{e:front-propagation}
    \int \left(|\partial_z\log M|^2+I/M\right)\dd z\le C .
\end{equation}

Fix an interior $z_0$. For $j\to\infty$ choose $l_*=l_j$
maximizing $\lambda_0(l,z_0)e^{-\kappa|l+j|/2}$
over levels below a fixed small twist modulus.
The maximum exists by interpolation and $l_j\to-\infty$.
Write $h_j=\lambda_0(l_j,z_0)$. At $z_0$ we have
$M\asymp h_j$ by maximality and
$\partial_l\log\lambda_0\ge-1/4$.
This comparability holds on a fixed interval about $z_0$
by \eqref{e:front-propagation}. Replace $K$ in the
mass by a nonnegative smooth bump in $0<l-l_j<1$.
The new mass is at least $c h_j$ at $z_0$ and its
derivative is bounded by $C\sqrt{MI}$ by the same
calculation as for $M'$. Thus it stays above $c h_j/2$
on a smaller fixed interval. By the same bound from
below on $\partial_l\log\lambda_0$, throughout this
interval $\lambda_0\gtrsim h_j$ on $1<l-l_j<2$.
On these levels $\int U^2\,\dd l\,\dd z$ stays bounded
by \eqref{e:front-propagation}. Average $x(l,z)$ over
the unit range of levels. It tends uniformly to $a(z)$
and by \eqref{e:front-trace} its derivative tends in
$L^2$ to $-\rho(a(z),z)$. Thus the graph follows
$Z_0$ near every point, precluding the crossing.
\end{proof}
\section{Two passages at a boundary on the quotient}
\label{s:two-fronts}

Suppose the twist at a regular vertex rises from zero on
one side of a curve. A second passage changes the slope
of its level curves by a factor greater than one. When
this makes the new direction cross the boundary, we can
force a third passage without any convexity condition
on the twist. The argument uses the area swept between
two levels, even when the second determinant is allowed
to vanish between them.

Use the circle invariant hypotheses of
Section~\ref{s:circle-action} at sufficiently high finite
order. Work near a point with $D_j s_j\ne0$, and suppose
$1<u=u_j<2$. Absorb the speed $p$ at $A_j$ into the
volume as before. Use \eqref{e:front-rows} in volume
coordinates invariant under translation in $y$, and write
\[
 X=\partial_x,\qquad Z_0=\partial_z-\rho X,\qquad
 f=X\xi,\qquad k=\frac{2u-1}{u(2-u)}>1 .
\]
Indeed one can straighten the projected slow field in
area coordinates and then arrange that the slow field
itself annihilates $y$ by a translation depending on
the quotient point. Write $\dd\phi_j=\kappa_j$ with the
form \eqref{e:circle-period} at this vertex and put
\[
 F=\frac{\epsilon f}{2p+\phi_j f},\qquad \epsilon=\pm1 .
\]
This is the signed reciprocal of the potential after
one reflection. Changing the additive constant of
$\phi_j$ only relabels its levels.

\begin{theorem}\label{t:two-fronts}
Near a point on a continuous graph $x=a(z)$ suppose
$F=0$ below and $F>0$, $XF>0$ above. Write
$x=a(t,z)$ for the graph $F=t>0$ and let
$v=Z_0 F/XF$. Suppose either
\[
              0<m\le |v|\le M<km
\]
or $v\ne0$ and, on a small closed interval about the
given $z$,
\[
      \int_0^{t_0}\sup_z\frac{\dd t}
                   {|Z_0F(a(t,z),z)|}<\infty .
\]
Then there are points of count at least $j+3$
arbitrarily close to the given point.
\end{theorem}

In particular a nonzero continuous trace of the slope
suffices. In the second test the slopes need not be
bounded. Both tests concern the incoming coframe alone.

\subsection{Potentials and the projected flow}

Suppose to the contrary that $b\le i=j+2$ locally.
The comparisons of Theorem~\ref{t:levels} are then exact through $A_i$,
and $D_i\ne0$ gives the terminal coframe. Set
\[
 e=u-1,\qquad c=\frac{2e}{1+2e},\qquad
 p_1=p-Q^2,\qquad P_*=XF,\qquad \phi_0=\epsilon\phi_j.
\]
Here $u=P/Q$ as in \eqref{e:front-t}.
Use the ordering of Theorem~\ref{t:circle-two} at $i$,
with the reflected row last. Write $D=D_i$, $s=s_i$,
$T=\pm s_{j+1}$ and $C=X_2$ in this ordering.
Write $B_j$ for the slow exterior field at $A_j$.
Where $P_*\ne0$ define
\[
 \Theta=(1-\phi_0 F)\frac{F X P_*}{P_*^2}+2\phi_0 F-c,
 \qquad \cD=Z_0-kv X .
\]
The following formulas will also be used at zeros of $F$.
\begin{equation}\label{e:two-front-forms}
 \begin{gathered}
  |T|\asymp |P_*|,\qquad
  D=\frac{D_j T^2}{c s_j^2}\Theta,\qquad
  \bar C=-\frac{T}{X_1^x}\cD,\qquad X_1=\pm B_j,\\
  \phi=\frac1F+\frac{c(1/F-\phi_0)}{\Theta}
       \qquad(FD\ne0).
 \end{gathered}
\end{equation}
Here $\phi$ is the signed potential at $i$, with
$\dd\phi=\epsilon\kappa_i$ and the additive constant
given by \eqref{e:circle-potential} with the same sign.

To verify the formulas use $G,H,\sigma$ from the proof
of Proposition~\ref{p:front-third}, writing $\sigma_0$
for its scalar $\sigma$. By evaluation of the old matrix,
$X\phi_j=-2p a_2$ and $Z_0\phi_j=2p a_3$. Thus
\[
 (P_*,Z_0F)=\frac{2p\epsilon}{(2p+\phi_j f)^2}(G,H).
\]
The new first row after one step is, up to sign,
$-b_1^2 b_2 G\omega_1/(4p\sigma_0 f)$.
Now $D_{j+1}=s_j^2 f/(4pD_j)$, giving the first
comparison in \eqref{e:two-front-forms}. Also $\Theta$
is exactly $L$ of \eqref{e:front-t} by differentiation.
Use $X\xi_1=\sigma_0 f\Theta$ and
\eqref{e:signed-adjacent} for $D$. Both reflections
retain $B_j$, which becomes the positive exterior
field. The projected common field in the last reflection
has the direction $\cD$ by the formula for $\eta$ after
\eqref{e:front-rows}, with its speed given by
$\sigma(\bar C,\bar X_1)=-T$ for
$\sigma=\dd z\wedge\dd x$. Finally add the two potential
changes. The exterior identities extend to $F=0$ with
$P_*\ne0$ by continuity.

On any trajectory of $\cD$ with $P_*\ne0$, either $D=0$
throughout or $D$ never vanishes. Indeed on a compact
segment in this coordinate domain $C$ has regular
coefficients. Where $D\ne0$, the form
$S_1/|D|^{m_C}$ is transported by \eqref{e:surface-fields}
with bounded coefficient along $C$. It would tend to
zero at a first zero by \eqref{e:circle-bound}, which
is impossible. Here $m_C,k_C$ always use the coefficients
for the actual position of $C$ in the ordered frame.
Likewise on a trajectory with $D\ne0$, $s$ is identically
zero or never zero. Evaluation of $\kappa_i$ on $C$
then shows that $\phi$ is constant or strictly monotone.

\subsection{Expansion at zeros of the second determinant}

Follow $\cD$ towards smaller $F$, so that
$\cD F=-(k-1)vP_*$ and $v$ has fixed sign.
Under either hypothesis the trajectories run between
the levels $F=t_0$ and $F=t$ for all $0<t<t_0$,
after reducing $t_0$ and the interval of $z$.
More precisely, starting at either level in an inner
interval they reach the other within an outer one.
The intervals may be chosen with room for a further
restriction on either side. Under the integral hypothesis
this follows at once by integrating $|\dd z/\dd F|$.
For the first test subtract the value of $\rho$ at
the given point by a shear of $x$ and make
$2|\rho|<km-M$ uniformly with a strict margin.
Since $\partial_z a(t,z)=-\rho-v$ on the level,
$a(z)$ is Lipschitz with constant at most
$M+\sup|\rho|$. The speed $|\dd x/\dd z|$ on the
trajectory exceeds this by a fixed amount, and the
collar $0<F\le t_0$ has uniformly small width.

Label the trajectories by $r=z$ at $F=t_0$. Denote by
$J$ the modulus of $\partial_r x$ at fixed $z$. Then
$J=(k-1)|v|$ initially,
$\cD\log J=-X\rho-k Xv$, and the modulus of the
derivative of the map to $z$ at $F=t$ is
$J/((k-1)|v|)$ there. We have
\begin{equation}\label{e:two-front-jacobian}
 \cD\log\left[J(P_*/F^c)^k\right]
   =\frac{k\Theta}{1-\phi_0 F}\cD\log F+O(1).
\end{equation}
Indeed $\cD\log P_*=Xv+X\rho-(k-1)vX\log P_*$
and $|\cD F|$ is bounded. For an arbitrarily large
fixed $N$, with sufficient finite order,
\[
   P_*\lesssim F^{1-1/N},\qquad
   |X P_*|\lesssim F^{1-2/N},\qquad
   |Z_0F|\lesssim F^{1/2}.
\]
Use monotonicity and interpolation on a left interval
of length $F^{1/N}$ for the first two estimates and
nonnegativity for the last.

We claim $\Theta>0$ on all trajectories from an inner
interval. First, on an open interval where $\Theta<0$
it stays negative all the way. Consequently at $F=t$
we have, for $\delta=k(1-c)-1-(k-1)/N>0$,
\[
 J\gtrsim(t^c/P_*)^k,\qquad
 \frac{J}{(k-1)|v|}
    \gtrsim t^{kc-1/2}P_*^{1-k}
    \gtrsim t^{-1/2-\delta}.
\]
Here $N$ can be so chosen since $k(1-c)=1/(1-e^2)>1$.
The images cannot fit in the outer interval.

If $\Theta$ is zero at an interior initial label $r_0$,
then $\Theta\lesssim |r-r_0|^2$ initially. Take
$|r-r_0|\le l\sqrt t$ with $l>0$ small and fixed.
On each of these trajectories with $\Theta>0$ the
potential exceeds $1/F$ and hence tends to infinity.
It increases towards the edge and starts at least at
$2/t$ for this choice of $l$. Thus
$\Theta\lesssim t/F$ for $t\le F\le t_0$ by
\eqref{e:two-front-forms}. The same bound holds for
trajectories with $\Theta=0$. The integral of the first
term on the right of \eqref{e:two-front-jacobian}
is now uniformly bounded. This gives the very same
expansion, impossible even on an interval of length
$2l\sqrt t$. This proves the claim.

\begin{proof}[Conclusion of the proof of Theorem~\ref{t:two-fronts}]
We have $D\ne0$ and $s\ne0$ throughout this strip of
trajectories, since $\phi$ diverges on each one.
Use the divergence free pair $V,U$ of
Section~\ref{s:circle-action}, with $V$ in the
ordered slow direction and $|\sigma(U,V)|=1$.
For some fixed $\alpha>0$ we have
\[
 |V|\lesssim |D|^\alpha,\qquad
 |D|\lesssim P_*^2+F|X P_*|\lesssim F^{2-2/N}.
\]
The first estimate follows from \eqref{e:circle-bound}
and the formula for $V$, and the second from
\eqref{e:two-front-forms}.

If $e<1/2$, then $V$ is parallel to $\cD$.
Its flux through a compact initial subinterval is
nonzero and is unchanged on the corresponding arcs
of $F=t$. But these arcs have bounded length, since
$\partial_z a(t,z)=-\rho-v$, $v$ has fixed sign and
the graphs lie in a fixed box. Thus the flux tends
to zero.

If $e>1/2$, it is $U$ that is parallel to $\cD$.
Its flux through a fixed inner interval on $F=t$
is bounded above in modulus by the integral of the
absolute flux on the initial interval, using the
reverse crossing established above. But the density
of this flux has constant sign and modulus at least
\[
     \frac{(k-1)|v|}{|V|\sqrt{1+(\rho+kv)^2}} .
\]
This tends uniformly to infinity, at least along a
sequence. Indeed in the second test we can take
$t\downarrow0$ with $\inf_z |Z_0 F|\ge t$,
by integrability. Then $|v|\gtrsim t^{1/N}$, sufficient
for large $N$. These contradictions prove the theorem.
\end{proof}

\subsection{An endpoint with bounded potential}

A trajectory reaching the loss of both passages with
bounded potential sees a different geometry. No monotonicity
of the incoming twist is required here.

\begin{proposition}\label{p:two-front-end}
In the same coordinates let $b\le i=j+2$ in a
neighbourhood and take a trajectory of $\bar C$ in
$D\ne0$ tending to a point $(z_*,x_*)$ with
$F=D=0$. If $\phi$ is bounded on this end, then
$s=0$ on the trajectory and $F=D=0$ on an open
$x$ interval about $x_*$ at $z=z_*$.
On a smaller interval, if $m\ge1$ is the first
available order with $\partial_z^m F$ not identically
zero there, then
\[
           \partial_z^m F(x,z_*)=A(x-x_*),\qquad A\ne0 ,
\]
provided two more derivatives are available.
\end{proposition}

\begin{proof}
On a fixed bounded range of $\phi$ and for $F$ small,
\eqref{e:circle-potential} gives $T^2\asymp|D|$.
In particular $P_*\ne0$ and we may use $z$ as
parameter. By \eqref{e:two-front-forms},
\[
         \Theta=-c+O(F),\qquad
                          |X P_*|\lesssim P_*^2 .
\]
These estimates extend to $F=0$ by continuity. Thus
$|\cD P_*|\lesssim1$ since $|v P_*|$ is bounded.

Use the second flow of Theorem~\ref{t:circle-two}.
With $u_1=1/e$ let
\[
 \gamma=\frac{2}{u_1-e},\quad a=\frac{2-e}{u_1-e},
 \quad w=|D|^\gamma |T|^{-a},\quad W=w\bar C,\qquad
 q=s wT/D^2 .
\]
Put $K\sigma=\dd(S_3/T)$, so $K=-\sigma_0 f\Theta$.
Then
\begin{equation}\label{e:two-front-time}
 \lambda=|W^z|\asymp |P_*|^k,\qquad
 W\phi=\epsilon(\nu_1-\nu_3)q,\qquad
 \Div W=a K q,\qquad W q=(a-1)Kq^2 .
\end{equation}
Here $2\gamma-a+1=k$. For the divergence use the
cyclic formula after Proposition~\ref{p:circle-area}
with the third row. The last identity follows from
\eqref{e:surface-fields} evaluated on $Y$, since
$k_C=1/a-1$ and $m_C=2-\gamma/a$.
The time of $W$ to the endpoint is infinite, since
$|P_*|\lesssim |z-z_*|$ and $k>1$. A nonzero $q$
would keep its sign with modulus bounded below by
a constant times the reciprocal of one plus elapsed
time, contradicting boundedness of $\phi$. Thus $q=0$
and $\phi$ is constant, say $\phi_*$.

Fix an initial transversal $z=z_0$ late on this end.
Use a closed box about the limit containing the
remaining arc in its interior, with $F$ small as above
for $|\phi-\phi_*|\le1$. Write $x_c(z)$ and $\lambda_c(z)$
for position and speed on the arc. Choose $z_n\to z_*$
where $\lambda_n=\lambda_c(z_n)$ is the minimum so
far. Then
\[
       \lambda_n t_n\longrightarrow0,\qquad
       t_n=\left|\int_{z_0}^{z_n}\frac{\dd z}{\lambda_c(z)}\right|
\]
by dominated convergence.

Start nearby trajectories at $x_c(z_0)+r$ for
$|r|\le l\lambda_n$ with $l>0$ small and fixed.
As long as this family stays in the box up to $z_n$
with $|\phi-\phi_*|\le1$ and $DT\ne0$,
the bound on $X P_*$ gives $|P_*|$ comparable to
its value on the central arc at the same $z$, by
integration across the interval of trajectories.
Thus $\lambda\asymp\lambda_c$ and the elapsed time
is $O(t_n)$. Since initially $q=O(|r|)$,
\eqref{e:two-front-time} gives
\[
 |q|\lesssim |r|,\qquad
 |\phi-\phi_*|+\left|\int\Div W\,\dd t\right|
                         \lesssim |r|(1+t_n)=o(1)
\]
uniformly. The derivative of the position in $r$ at
fixed $z$ is comparable to $1/\lambda_c(z)$, since
multiplication by $\lambda$ gives the initial speed
times the exponential of the integrated divergence.
The displacement is therefore $O(l)$.
These estimates continue the family to $z_n$ for
small $l$ and large $n$, as all denominators stay
away from zero for each fixed $n$.

At $z_n$ the positions cover an interval of length
at least a fixed multiple of $l$ on each side of
$x_c(z_n)$. On a fixed smaller interval about $x_*$
we have $P_*\to0$ and $D\to0$, proving the first
assertion. For the second, $P_*=O(|z-z_*|^m)$ there.
The quadratic bound on $X P_*$ at $z_n$ makes the
leading coefficient of $F$ affine in $x$. If it
did not vanish at $x_*$, then $|v|\gtrsim1/|z-z_*|$
with fixed sign on the central arc. This precludes
a finite limit of $x_c$.
\end{proof}
\section{Transport of the reciprocal twists}\label{s:twist-moments}

At the first change of sign the area of a strip next
to the interface bounds the order of the incident twist.
The direction used to measure this area may change at
every passage. The quantity transported is a sum of
reciprocal twists. In the planar problem its derivative
in the current direction is given by two Kasner speeds.

Use coordinates $(y,z,x)$ of volume one, with
$Y=\partial_y$. Start at an ordinary vertex and number
the successive vertices from zero. Let $p_i$ denote the
positive velocity, $u_i$ the ordered ratio and $V_i$ the
mixed free matrix. Normalize the positive row to take
value one on $Y$, writing
\[
 \alpha_i=\dd y+\xi_i,\qquad
 \xi_i=q_i\dd z+l_i\dd x,\qquad F_i=W(\alpha_i).
\]
On $y=\mathrm{const}$ put
$T(a)=a_z\partial_x-a_x\partial_z$ for a form
$a=a_z\dd z+a_x\dd x$. Use the following quantities at
a passage with $F_i\ne0$,
\begin{equation}\label{e:moment-variables}
\begin{gathered}
 b_i=4p_i,\qquad c_i=2(p_i+p_{i+1}),\qquad
 J_i=b_i/F_i,\qquad \Phi_i=\sum_{j=0}^i J_j,\qquad \Phi_{-1}=0,\\
 \cR_i=T(\xi_i-\xi_0),\qquad \cX_i=\cR_{i+1}-\cR_i,\qquad
 K_i=l_i Yq_i-q_i Yl_i .
\end{gathered}
\end{equation}
Thus $\cX_i$ is the projection of $\alpha_i\times\alpha_{i+1}$.
It points along the common kernel of the two positive
rows before projection. In particular there is no need
to keep one of the contracting axes fixed.

\subsection{A bound on the area at one passage}

Here and below divergence on a section uses $\dd x\,\dd z$.
For free reflections one has
\begin{equation}\label{e:moment-transport}
 \Div \cX_i=F_{i+1}-F_i+K_{i+1}-K_i,\qquad
                  \cX_i\Phi_i=c_i+H_i(\cX_i),
\end{equation}
where, for horizontal forms $a$,
\[
 H_i=H_{\rm in}+\sum_{j\le i}
                  (2J_j Y\xi_j+(YJ_j)\xi_j),\qquad
 H_{\rm in}(T(a))=-2a(V_0Y).
\]
Indeed $\Div T(\xi_i)=F_i+K_i$. By
\eqref{e:row-reflection}, the increment of the mixed
matrix is
\[
 2p_i I+\left(J_i\curl\alpha_i+
                \tfrac12\nabla J_i\times\alpha_i\right)\otimes\alpha_i.
\]
Applying the accumulated formula to $Y$ gives
\begin{equation}\label{e:moment-mixed}
          2a(V_{i+1}Y)=T(a)\Phi_i-H_i(T(a)).
\end{equation}
Now use $a=\alpha_{i+1}-\alpha_i$. The two rows have
velocities $p_{i+1},-p_i$ respectively for $V_{i+1}$.

For instance the planar data
\begin{equation}\label{e:moment-planar}
    \dd y+\xi_0(z,x),\quad\dd z,\quad\dd x,\qquad
                      p_0,u_0\text{ constant}
\end{equation}
give $K_i=H_i=0$. A bound on the distribution of $\Phi_i$
is then available even if the individual twists are of
both signs. For $a<b$ and $0\le\chi\in C^1_c$ in the
regular region,
\begin{equation}\label{e:moment-density}
\begin{split}
 \int_{a<\Phi_i<b}\chi c_i
 \le {}&\int_{a<\Phi_i<b}\chi |H_i(\cX_i)|\\
 &+(b-a)\int_{\Phi_i>a}
 \big(\chi|F_{i+1}-F_i+K_{i+1}-K_i|+|\cX_i\chi|\big).
\end{split}
\end{equation}
Integrate the divergence of the product of $\chi\cX_i$
and $\min((\Phi_i-a)_+,b-a)$.
The same bound with the last integral over $\Phi_i<b$
follows by subtracting $b-a$ from this multiplier.

The large values at a change of sign have a more precise
area bound. Consider a rectangle $0<x<d$, $z\in I$,
with $u_0$ constant and $p_0$ bounded above and away from
zero. Suppose the rows through step $i+1$ are regular
there, and the first $i+1$ twists $F_0,\ldots,F_i$
have the same strict sign. Set
\[
              e_i=\cX_i\Phi_i-c_i,\qquad
              k_i=\Div \cX_i-F_{i+1}+F_i.
\]
Write $\cX_i^x,\cX_i^z$ for coordinate components. The
hypotheses on the direction and the errors are
\begin{equation}\label{e:moment-cost}
\begin{gathered}
 \cX_i^x\ne0,\qquad |\cX_i^z|\le g(x)|\cX_i^x|,\qquad g\in L^1(0,d),\\
 |e_i|+|\Phi_i k_i|\le g(x)|\cX_i^x\Phi_i|+\epsilon(x).
\end{gathered}
\end{equation}

\begin{proposition}\label{p:moment-tail}
Suppose $F_0\to0$ uniformly at $x=0$ and
$F_i F_{i+1}\le0$ throughout the rectangle. Under
\eqref{e:moment-cost} with $\epsilon=0$, in every smaller
rectangle up to $x=0$,
\begin{equation}\label{e:moment-area}
       |\{|\Phi_i|>t\}|\le C t^{-1/(2u_i-1)},\qquad t\ge1.
\end{equation}
With $\epsilon(x)\to0$ one can use any strictly smaller
positive exponent in place of $1/(2u_i-1)$.
\end{proposition}

\begin{proof}
Multiply $\cX_i,\Phi_i$ by the common sign to obtain
$X,U$, so $U>0$. Put $m=|X^x|$. Since $F_i\Phi_i\ge b_i$,
\[
 |XU-c_i|\le gmU+\epsilon,\qquad
       \Div X\le -(b_i-\epsilon)/U+gm .
\]
Take $\kappa=b_i/c_i=2u_i/(2u_i-1)$, or any slightly
smaller number greater than one in the second case.
Shrink $d$ so that $\kappa(c_i+\epsilon)\le b_i-\epsilon$
and $c_i-\epsilon$ is bounded below by a positive constant.
Along the flow of $X$ the integral of $gm$ is at most
$\|g\|_1$. The sign of $X^x$ must be negative. Otherwise
one could start at arbitrarily large $U$ close to the
edge and flow to a fixed $x>0$ with bounded loss in $U$.
The slope bound keeps these segments in a compact
subinterval of $I$ by making the fixed $x$ small.

Start the flow at this fixed $x$ with parameter $z_0$
in a slightly enlarged subinterval. It covers the smaller
rectangle next to the edge, by following trajectories
backwards. Up to the end of each segment its flow time
$s$ satisfies $U\asymp 1+s$ by the two bounds for $XU$.
In particular the end at $x=0$ takes infinite time.
The absolute Jacobian $L$ from $(s,z_0)$ satisfies
\[
   \frac{\dd}{\dd s}\log(LU^\kappa)
       =\Div X+\kappa X\log U\le (1+\kappa)gm .
\]
Thus $L\le C(1+s)^{-\kappa}$. Integration for
$1+s\ge ct$ proves the assertion.
\end{proof}

In the planar case only the first line of
\eqref{e:moment-cost} is needed. The exponent for one
passage is attained. For $i=0$ in \eqref{e:moment-planar}
take $F_0=x^r$, $r=2u_0-1$, $x>0$. Then
$\Phi_0=b_0 x^{-r}$, $\cX_0$ is in the $x$ direction and
$\cX_0^x=-c_0 x^{r+1}/(r b_0)$, giving $F_1=0$.

\subsection{A test at fixed differentiability}

Take a disk of Theorem~\ref{t:disk} and volume coordinates
in which it is $y=\mathrm{const}$. Let $x=0$ in the disk
be a smooth arc of count $m$ with $D_{A_m}\ne0$ there.
On one side suppose the successive waits starting at
$A_m$ are the ordinary vertices $A_m,\ldots,A_{m+N}$,
with the last one permanent, $N\ge1$. In
\eqref{e:moment-variables} use the fields of
Theorem~\ref{t:levels} at these vertices, starting at
$A_m$, with the projected rows and their indicated
ambient derivatives. In this numbering $u_0$ is the
angle at $A_m$.

\begin{corollary}\label{c:moment-front}
At sufficiently high fixed Sobolev order, independent of
$m,N$, suppose $|F_0|\le Cx^r$, $r>0$, and all the
normalized forms are bounded. Suppose also that for
$0\le i<N$ the directions have $\cX_i^x\ne0$ and bounded
slope $\cX_i^z/\cX_i^x$, and that for some $g\in L^1(0,d)$,
\begin{equation}\label{e:moment-angle}
 |Y\xi_i|+|Y\log|F_i||+
       \frac{|Y(\xi_{i+1}-\xi_i)|}{|\xi_{i+1}-\xi_i|}
                         \le g(x).
\end{equation}
Then
\[
                       r\le \max_{0\le i<N}(2u_i-1).
\]
In particular at the golden ratio an order of three or
higher excludes termination along any such sequence.
For bounded digits the same holds at a flat edge.
\end{corollary}

This tests only the variation transverse to the disk in
\eqref{e:moment-angle}. The derivatives of the twists
along the disk may be large in both directions.

\begin{proof}
We first verify the accuracy needed for the passage
equations. The signed determinant at a wait $A_{m+j}$
is bounded below in modulus by $\exp(-C d_{m+j})$
by the mark comparison of Sections~\ref{s:levels}
and~\ref{s:counts}. Indeed the first wait attaining
that count is the one in question. Its own translated
determinant has this lower bound and the errors can
be taken smaller than half of it. On the arc
$R_{m+1}=0$ in the notation of \eqref{e:counts}, so
$d_{m+1}\to\infty$ locally uniformly.

For each adjacent pair, all conversions from signed
readings to rows, projective forms and mixed matrices
through two derivatives cost at most $\exp(C d_{m+i+1})$.
For the projective division use boundedness of
$\alpha_i$ and the lower bound on the norm of the
unnormalized positive row from the determinant and
the other two rows. The common jet in
Theorem~\ref{t:levels} has precision
$\exp(-K d_{m+i+1})$ with $K$ arbitrarily large and fixed.
Indeed use a height cutoff for which arrival requires
count at least $m+i+1$, by the bounded difference
between count and ordinary height index. Without arrival
the comparison is exact. Thus
\eqref{e:signed-adjacent} gives $|F_i|\ge
\exp(-C d_{m+i+1})$ for $i<N$, by dividing its first
identity by the square of the signed positive row on $Y$.
It follows that the mixed matrix increment used for
\eqref{e:moment-mixed} holds up to $o(1)$ in the original
coordinates. The old positive row has left eigenvalue
$-p_i$ for the predicted matrix, so after summing the
increments we have
\[
                  \cX_i\Phi_i=c_i+H_i(\cX_i)+o(1).
\]
Only finitely many errors are added for the given $N$.
The precision preceding the divisions is fixed
independently of this number. The divergence formula is
exact, and $F_N=0$ by \eqref{e:terminal-zero}.

Take the first $i$ with $F_i F_{i+1}\le0$.
Each preceding sign is constant on the rectangle and
$\sum_{j\le i}|J_j|=|\Phi_i|\gtrsim x^{-r}$.
Consequently $|H_i|\le C(1+g)|\Phi_i|$ from its formula
and the smoothness of the speeds. Also
$|K_{i+1}-K_i|\le Cg|\cX_i|$. This proves
\eqref{e:moment-cost} with $\epsilon=o(1)$, after
increasing $g$. The set in \eqref{e:moment-area} has
area at least $c t^{-1/r}$ for large $t$.
Proposition~\ref{p:moment-tail} gives $r\le2u_i-1$.
\end{proof}

\subsection{A distribution on a complete section}

One can also sum the transport laws across the different
directions without a sign assumption. The result measures
how much of the mixed matrix has to concentrate if the
number of passages is finite at almost every point. We
give the calculation also for sections on which the
angular variation contributes.

Take a flat two-torus or a plane with the region of
activity in a fixed compact set. In \eqref{e:moment-planar}
one may take $\xi_0$ locally, with changes by a differential
absorbed in $y$. Put $G_{-1}$ equal to the section, and
let $G_i\subset G_{i-1}$ be the set on which the passage
at $i$ is made. More precisely, up to sets of area zero,
on $G_{i-1}$ the ordinary prefix through vertex $i$ has
regular rows with $\alpha_i(Y)=1$, and
$G_i=\{F_i\ne0\}\cap G_{i-1}$. Thus we assume that also
the last positive row can be normalized almost everywhere.
Use $C^2$ rows and $C^1$ speeds on the regular open sets, with
$F_0$ integrable and
\[
        0<|G_0|<\infty,\qquad
        \sum_{i\ge0}\int_{G_i}p_i<\infty .
\]
The sum condition holds for bounded digits and bounded
initial speeds. Write $n$ for the number of passages.
It can be unbounded.

To describe the boundary condition, use any smooth
compactly supported $\varphi$ on the line with
$\varphi(0)=0$. Read a function of $\Phi_i$ with compact
support as zero off $G_i$. Define a current
\begin{equation}\label{e:moment-current}
     L_i=\cR_i\big(\varphi(\Phi_{i-1})-\varphi(\Phi_i)\big)
       \quad\text{on }G_{i-1},\qquad L_i=0\text{ elsewhere},
                       \qquad i\ge1.
\end{equation}
Assume that for each finite sum $\sum_{i=1}^N L_i$,
whenever its ordinary divergence is integrable, the
integral of this divergence is zero. This excludes
a flux through the singular set. The condition allows
poles of the individual normalized forms, as we verify
below.

For sections with angular variation use
\[
 M_i=2\alpha_0(V_iY),\qquad
 h_i^-=\cR_i\Phi_{i-1}-2p_i+M_i,\qquad
 h_i^+=\cR_i\Phi_i+2p_i+M_{i+1}.
\]
Take $h_0^-=0$. On free data
\eqref{e:moment-mixed} gives
$h_i^-=H_{i-1}(\cR_i)$ for $i\ge1$ and
$h_i^+=H_i(\cR_i)$. Set
\begin{equation}\label{e:moment-impulse}
\begin{split}
 E_N(\varphi)=\sum_{i=0}^N\big[&
 h_i^-\varphi'(\Phi_{i-1})-h_i^+\varphi'(\Phi_i)\\
 &+(K_i-K_0)\big(\varphi(\Phi_{i-1})-\varphi(\Phi_i)\big)\big],
\end{split}
\end{equation}
setting each term to zero where its multiplier is
inactive. The definition by derivatives also applies
to measured rows and mixed matrices, including their
errors in \eqref{e:moment-impulse}.

\begin{theorem}\label{t:moment-concentration}
Suppose $n<\infty$ almost everywhere. Put
\[
              d_* = 2\int_{G_0}(p_0-p_n)>0 .
\]
For every $\delta>0$ there are $R<\infty$ and a test
$\varphi$ as above supported in $[-R,R]$, with
$|\varphi'|\le1$, such that for all large $N$,
\begin{equation}\label{e:moment-concentration}
   \int_{G_N\cap\{|\Phi_N|\le R\}} |M_{N+1}|
       +\int |E_N(\varphi)|\ \ge\ (1-\delta)d_* .
\end{equation}
In the planar problem \eqref{e:moment-planar} the second
integral is zero. Hence the first is required on sets of
area tending to zero, with the reciprocal twist sum
remaining bounded there. In particular a bounded number
of passages is impossible under these hypotheses.
\end{theorem}

\begin{proof}
Let $\Delta\varphi(v,w)$ denote the divided difference,
with value $\varphi'(v)$ on the diagonal. The transport
identity summed through a finite index is
\begin{equation}\label{e:moment-sum}
\begin{split}
 \Div\sum_{i=1}^N L_i
   ={}&\sum_{i<N}c_i\varphi'(\Phi_i)
      -\sum_{i\le N}b_i\one_{G_i}
                       \Delta\varphi(\Phi_{i-1},\Phi_i)\\
    &+(2p_N+M_{N+1})\varphi'(\Phi_N)
                         +F_0\varphi(\Phi_N)+E_N(\varphi).
\end{split}
\end{equation}
Indeed $\Div\cR_i=F_i-F_0+K_i-K_0$. The $F_i$ term
from \eqref{e:moment-current} gives the negative divided
difference, and the $F_0$ terms telescope, giving also
the divided difference at $i=0$. The two differentiations
of $\varphi(\Phi_i)$ from consecutive terms give
$2p_i+M_{i+1}+2p_{i+1}-M_{i+1}=c_i$ after removing
the two $h$ terms. This works also at a last vertex,
where the next twist is zero.

For a test with $|\varphi'|\le1$ the first two sums have
integrable majorants independent of the test and $N$.
The terms $2p_N\varphi'(\Phi_N)$ and $F_0\varphi(\Phi_N)$
tend to zero in $L^1$ for a fixed test, the latter since
$G_N$ decreases to a null set. Take a test equal to the
identity near zero and dilate it by
$\varphi(s)\mapsto R\varphi(s/R)$ so that its derivative
tends to one everywhere. First taking $N$ large and
then $R$ large, the integral of the first line tends to
\[
           -\sum_{i\ge0}\int_{G_i}(b_i-c_i)=-d_* .
\]
For a fixed sufficiently large dilation the boundary
condition now gives \eqref{e:moment-concentration} by
integration. If either absolute integral there is infinite
the conclusion is immediate.
\end{proof}

More precisely in the planar case define a finite signed
measure $\sigma$ by
\begin{equation}\label{e:moment-law}
 \int h\,\dd\sigma=\sum_{i\ge0}\int_{G_i}
 \left[b_i\int_0^1 h((1-t)\Phi_{i-1}+t\Phi_i)\,\dd t
                          -c_i h(\Phi_i)\right].
\end{equation}
If $\int_{G_N}|M_{N+1}|$ stays bounded, the signed
distributions of $\Phi_N$ with density $M_{N+1}$ on
$G_N$ converge to $\sigma$ on continuous functions
vanishing at infinity. For $h=\varphi'$ this follows
from \eqref{e:moment-sum}. Such derivatives are uniformly
dense among these functions. Indeed first approximate by
a smooth compactly supported test, then make its two
integrals over the half lines zero by adding arbitrarily
small smooth corrections of sufficiently long support.

\subsection{Cancellation at a pole of the positive row}

Here are sufficient conditions for the boundary
calculation on the plane or torus. In the free problem
write $D_i$ for the signed determinant at vertex $i$ and
$s_i=S_{i,1}(Y)$ with $S_{i,1}$ the signed positive row.
There is a regular numerator $v_i$ for
$\Phi_{i-1}=v_i/D_i$. In fact use the matrices $M,H$
of Lemma~\ref{l:path} on the path of length $i$.
Since $M H^{-1}M^t$ is the sum of the outer products of
the active rows divided by the respective $d_j$ in
Section~\ref{s:inertia}, its evaluation on $(Y,Y)$
is $\Phi_{i-1}$. Thus multiplication by $D_i=D_0\det H$
gives the regular numerator. Take $v_0=0$. On adjoining
one more step,
\[
                  D_i v_{i+1}-D_{i+1} v_i=s_i^2 ,
\]
by \eqref{e:signed-adjacent}. The signed identity
continues through intermediate zeros.

Where $r_i=(D_i,v_i)$ and $r_{i+1}$ are both nonzero,
the expression
\begin{equation}\label{e:moment-removal}
   -s_i\, T(S_{i,1}-s_i\alpha_0)
        \frac{\Delta\varphi(v_i/D_i,v_{i+1}/D_{i+1})}
             {D_i D_{i+1}}
\end{equation}
extends smoothly in the entries. Indeed if just one
quotient is infinite, use the difference of the two
test values divided by $D_i v_{i+1}-D_{i+1}v_i$.
If both are infinite the expression is locally zero.
At finite quotients it is regular even at equality.
This is $L_i$ on the regular set. The same formula
works when the second quotient is infinite at a last
vertex with $D_i s_i\ne0$. In particular it removes
the pole at $s_i=0$ between regular projective pairs.

For example one can integrate through isolated common
zeros of the components of $r_i$ at which one component
has nonzero differential and both neighbouring pairs
are nonzero. In fact the quotient in
\eqref{e:moment-removal} is bounded by
$C/(|r_i|\,|r_{i+1}|)$ by homogeneity. The preceding
identity bounds $|s_i|$ by
$\sqrt{|r_i|\,|r_{i+1}|}$. Thus the two affected currents
are bounded by $C|w|^{-1/2}$ using the component of
nonzero differential as a coordinate $w$. Cutting out
a disk of radius $\rho$ costs $O(\sqrt\rho)$ in flux.
One may also cut along finitely many smooth arcs where
the currents extend continuously by zero, since the
cost there tends to zero by a cutoff in a thin strip.
These arguments give the boundary condition when the
indicated extensions cover the section up to such sets
for each finite sum.
\section{Moments of the twist potential}\label{s:potential-flux}

The amount of concentration in
Theorem~\ref{t:moment-concentration} can itself be
unbounded. For instance at the golden ratio this is
forced by a zero of order three along an arc. We use
powers of the potential, allowing the reciprocal twists
to cancel. On a strip the corresponding test involves
a flux at the sides. With a fixed number of passages
and one Killing field we will need the direction of a
single projected field on two arcs only.

\subsection{A lower bound without a choice of sign}

For $\epsilon>0$ put
\[
 m_\epsilon=\min_{0\le t\le1}
                \frac{1+t^{1+\epsilon}}{(1+\epsilon)(1+t)} .
\]
Suppose that for some $\delta>0$ at the passages considered,
\begin{equation}\label{e:potential-gap}
                 b_i m_\epsilon-c_i\ge\delta p_i .
\end{equation}
Here $c_i/b_i=1-1/(2u_i)$. For $\epsilon=1/3$ the
minimum is the positive root of $v^4+4v=3$, as seen
by setting $v=t^{1/3}$ at the stationary point.
It exceeds $.692$, whereas at the golden ratio
$c_i/b_i<.691$.

\begin{theorem}\label{t:potential-moment}
Under the hypotheses of
Theorem~\ref{t:moment-concentration} and
\eqref{e:potential-gap}, put
\[
 \mathcal E_\epsilon
   =\sup_\varphi\limsup_{N\to\infty}\int |E_N(\varphi)| ,
\]
where $\varphi$ is smooth of compact support with
$\varphi(0)=0$ and $|\varphi'(s)|\le|s|^\epsilon$. Then
\begin{equation}\label{e:potential-moment}
\begin{split}
 &\lim_{S\to\infty}\liminf_{N\to\infty}
   \int_{G_N\cap\{|\Phi_N|\le S\}}|\Phi_N|^\epsilon |M_{N+1}|
                         +\mathcal E_\epsilon\\
 &\hspace{35mm}\ge
   \sum_{i\ge0}\int_{G_i}(b_i m_\epsilon-c_i)|\Phi_i|^\epsilon .
\end{split}
\end{equation}
The right side is infinite if on a strip of $G_0$ up
to $x=0$ of positive limiting width we have
$p_0\ge c>0$ and $|F_0|\le C x^{1/\epsilon}$.
\end{theorem}

\begin{proof}
For $w_R(s)=\min(|s|^\epsilon,R^\epsilon)$,
\begin{equation}\label{e:potential-mean}
 \int_0^1 w_R((1-t)a+tb)\,\dd t\ge m_\epsilon w_R(b).
\end{equation}
For $b\ne0$ divide the integrand by $w_R(b)$ and
bound it below by $w_1((1-t)a/b+t)$. The least
average on a segment ending at one is attained with
the other end in $[-1,0]$. The average there with
endpoint $-s$ is $(1+s^{1+\epsilon})/((1+\epsilon)(1+s))$.

Take $R>1$ and choose $L>R$ large enough that
\[
 \sum_i\int_{G_i\cap\{\max(|\Phi_{i-1}|,|\Phi_i|)>L\}}
                                      p_i<R^{-2\epsilon}.
\]
Choose a smooth compactly supported $\varphi_R$ with
$s\varphi_R(s)\ge0$, $\varphi_R(0)=0$,
$|\varphi_R'|\le w_R$ and
$|\varphi_R'-w_R|\le R^{-1}$ on $[-L,L]$.
Indeed approximate $w_R$ from below by a smooth
nonnegative even function zero near zero, cut it off
beyond $L$ and subtract a long low bump on each side
to make both half line integrals zero. Use this
function as the derivative.

For a fixed test apply \eqref{e:moment-sum} with
$S$ containing its support in $[-S,S]$.
We may suppose the two terms on the left of
\eqref{e:potential-moment} are finite, and take a
subsequence realizing the inner lower limit.
The divergence is integrable along this subsequence
for all large $N$. The terms containing $F_0$, $2p_N$
and $b_N$ tend to zero in $L^1$. Integration and passage
to the limit thus bound the left side below by
\[
 \sum_i\int_{G_i}
  \big[b_i\Delta\varphi_R(\Phi_{i-1},\Phi_i)
                          -c_i\varphi_R'(\Phi_i)\big].
\]
Replacing the derivative, including in the segment
averages, by $w_R$ costs $O(R^{-1}+R^{-\epsilon})$
by the choice of $L$. Apply \eqref{e:potential-mean}
and let $R$ tend to infinity by monotone convergence.
The last assertion uses just $\Phi_0=b_0/F_0$.
\end{proof}

\subsection{A local test with lateral flux}

Let $G$ be a strip $0<x<d$, $z_-(x)<z<z_+(x)$,
with continuous sides up to $x=0$, piecewise smooth
for $x>0$, of positive limiting width. Suppose there
are $n\ge1$ passages on an open subset of full area,
$F_i\ne0$ for $i<n$ and $F_n=0$. Work there with the
notation of \eqref{e:moment-variables}. For a bounded
$C^1$ function $U_0$ put
\[
 U_{i+1}=U_0+\Phi_i,\qquad
 \mathcal J_\varphi=\sum_{i<n}\varphi(U_{i+1})\cX_i,\qquad
 \begin{aligned}
 e_i&=\cX_i U_{i+1}-c_i,\\
 k_i&=\Div\cX_i-F_{i+1}+F_i .
 \end{aligned}
\]
For free data invariant under $Y$ one may take a local
primitive $\dd U_0=2\kappa_0$ using the twist form
\eqref{e:circle-period}. Then both errors vanish by
\eqref{e:moment-transport} since
$2\kappa_0(T(a))=2a(V_0Y)$.

\begin{proposition}\label{p:potential-strip}
Suppose $F_0$ is integrable and the speeds $p_i$ are
bounded above and away from zero. Assume
\eqref{e:potential-gap} and
$|e_i|+|U_{i+1}k_i|\le\delta p_i/2$ for $i<n$.
If for all the tests of Theorem~\ref{t:potential-moment}
with $s\varphi(s)\ge0$ one has
\begin{equation}\label{e:potential-side}
                    \int_G\Div\mathcal J_\varphi\ge-C
\end{equation}
with $C$ independent of the test, then
\[
       \sum_{i<n}\int_G|U_{i+1}|^\epsilon
                        +\int_G|F_0|^{-\epsilon}<\infty .
\]
\end{proposition}

\begin{proof}
Direct differentiation gives
\begin{align*}
 \Div\mathcal J_\varphi
    ={}&-F_0\varphi(U_0)
      +\sum_{i<n}\big[c_i\varphi'(U_{i+1})
                         -b_i\Delta\varphi(U_i,U_{i+1})\big]\\
      &+\sum_{i<n}\big[e_i\varphi'(U_{i+1})
                              +k_i\varphi(U_{i+1})\big].
\end{align*}
Use $\varphi_R$ as before with the cutoff $L$ chosen
for the pairs $(U_i,U_{i+1})$. The first integral on
the right stays bounded since $U_0$ is bounded.
The error sum is bounded in modulus by
$\sum_{i<n}\delta p_i w_R(U_{i+1})/2$ since
$|\varphi_R(s)|\le |s|w_R(s)$. By
\eqref{e:potential-mean} the middle sum has integral
at most $-\sum_{i<n}\int_G\delta p_i w_R(U_{i+1})+o(1)$.
Now use \eqref{e:potential-side} and let $R$ increase.
The last integral in the assertion is controlled by
$U_1-U_0=b_0/F_0$.
\end{proof}

For example take regular fields up to the sides and cap
away from $x=0$. If $|U_{i+1}|\to\infty$ uniformly at
that edge, and on the two sides near the edge
\[
                    U_{i+1}\cX_i\cdot\mathbf n\ge0
                         \qquad (i<n)
\]
for the outward normal $\mathbf n$, then
\eqref{e:potential-side} follows by integration.
Indeed for each test the current vanishes near the edge
and the remaining compact boundary contributes a bounded
amount. Interior poles on free data can also be allowed
since
\[
 \mathcal J_\varphi=\cR_n\varphi(U_n)
          +\sum_{i=1}^{n-1}\cR_i
                         \big(\varphi(U_i)-\varphi(U_{i+1})\big).
\]
When the first term is regular and $U_0$ extends
smoothly, the removals following \eqref{e:moment-removal}
apply to the others with $v_i$ replaced by $v_i+U_0D_i$.

\subsection{Two sides at a single passage}

We now use the quotient by one periodic Killing field
as in Theorem~\ref{t:circle-period}, with the lifted
angles in $E_A$ throughout. Use the strip $G$ above in
local volume coordinates. Suppose the count is $m$ on
the edge $x=0$ with both $D_{A_m}$ and $S_{A_m,1}(Y)$
nonzero there, and $m+n$ on the strip including its
sides for $x>0$. Here $n\ge1$. Number the ordinary
vertices from $A_m$ and use the readings of
Theorem~\ref{t:levels} in \eqref{e:moment-variables},
writing
\[
         D_i=D_{A_{m+i}},\qquad s_i=S_{A_{m+i},1}(Y).
\]
For $a>0$ assume $s_n\ne0$ in the strip and
\begin{equation}\label{e:potential-pressure}
          \min(|D_i|,|s_i|)\gtrsim R_{m+i+1}^a
                   \quad (0\le i<n)
\end{equation}
there, including the sides. The $R_j$ use the original
count in \eqref{e:counts}.

\begin{theorem}\label{t:potential-side}
At sufficiently high fixed order depending on $a$
and independent of $m,n$, after shortening the strip,
the twists $F_j$ are nonzero for $j<n$ and $F_n=0$.
Let $i$ be the first index with $F_iF_{i+1}\le0$.
If $(\sgn F_0)\cX_i$ has nonnegative outward component
on both sides near $x=0$, then
\[
                 |\{|F_0|<1/t\}|\le C t^{-1/(2u_i-1)}
                             \qquad(t\ge1).
\]
In particular $|F_0|\le C x^r$ requires $r\le2u_i-1$.
\end{theorem}

Compared with Corollary~\ref{c:moment-front}, this uses
one symmetry and the lower bounds
\eqref{e:potential-pressure}. It allows tangencies
throughout the interior and unbounded normalized rows.
The ordinary vertices used in the test may have been
skipped by the actual waits. To keep the order fixed
we construct the potential from the terminal end.

\begin{proof}
On $G$ the last vertex is $A_{m+n}$ and $D_n\ne0$
by Corollary~\ref{c:maximal}. By
\eqref{e:terminal-zero} we have $F_n=0$, and
$\kappa_n$ from the terminal free matrix is closed by
momentum. These assertions extend to the sides by
continuity and \eqref{e:counts} since $R_{m+n}=D_n^2$
on the strip. By \eqref{e:counts}, $R_{m+1}\to0$
uniformly at the edge and
$R_l\le R_k^\gamma$ for $l\ge k\ge1$ with some
$0<\gamma\le1$.

For each $j<n$ use $\kappa_j$ from the mixed matrix
read with the three rows $S_{A_{m+j},l}/D_j$.
For the last step, \eqref{e:signed-adjacent} is exact,
so $F_{n-1}\ne0$. Also
\[
 2(\kappa_n-\kappa_{n-1})=\dd J_{n-1},\qquad
                2\kappa_n(\cX_{n-1})=c_{n-1}.
\]
These are the jump in \eqref{e:circle-jump} and the two
left eigenvalues at that step. For $j<n-1$ put
$r_j=R_{m+j+2}$. For any fixed large $K$ one has
\begin{equation}\label{e:potential-back}
 \begin{gathered}
       |F_j|\gtrsim r_j^C,\qquad |\cX_j|\lesssim r_j^{-C},\\
 |2(\kappa_{j+1}-\kappa_j)-\dd J_j|
       +|2\kappa_{j+1}(\cX_j)-c_j|\lesssim r_j^K .
 \end{gathered}
\end{equation}
Indeed, take a fixed number of further ordinary
levels so that arrival by their height requires at
least count $m+j+2$, using the bounded difference
between count and height index. By \eqref{e:threshold}
and \eqref{e:counts} the common free jet in
Theorem~\ref{t:levels} gives the two neighbouring jets
to any prescribed fixed power of $r_j$.
The divisions by $D_j,s_j,D_{j+1},s_{j+1}$ through two
derivatives cost fixed powers by
\eqref{e:potential-pressure}. Apply
\eqref{e:signed-adjacent} divided by $s_j^2$ to get
the first lower bound, then use the free identities
as for the last step. All exponents lost in these
operations are independent of $m,n$. The same twist
identity at $j=0$ gives $F_0\to0$ uniformly because
$D_1^2\le R_{m+1}$ and $s_0$ stays away from zero.

On the simply connected strip choose a primitive
$\dd U_n=2\kappa_n$ and set $U_j=U_{j+1}-J_j$ backwards.
The last step is exact. For $j<n-1$, summing only
errors at $j$ and later gives
\[
 |\dd U_j-2\kappa_j|\lesssim r_j^{\gamma K},\qquad
       |\cX_j U_{j+1}-c_j|\lesssim r_j^{\gamma K-C}.
\]
Constants may depend on $m,n$. In particular $U_0$ has
bounded gradient and is bounded, since every section
at fixed $x$ near the edge meets a common line
$z=\mathrm{const}$. With $\tau=\sgn F_0$, shift all
primitives by a constant so that $\tau U_0\ge0$.

Take $U=\tau U_{i+1}$ and $X=\tau\cX_i$. Since all
twists through $i$ have sign $\tau$,
\[
 U\ge b_0/|F_0|,\qquad
 XU=c_i+O(1/U),\qquad \Div X\le-b_i/U .
\]
Indeed if $i<n-1$, \eqref{e:potential-back} gives
$U\lesssim r_i^{-C/\gamma}$, so $K$ can be chosen
once for the second assertion. For the last use
$\Div X=\tau(F_{i+1}-F_i)$ and $|F_i|U\ge b_i$.

Put $\lambda=b_i/c_i=2u_i/(2u_i-1)$, constant on the
strip. For $B$ sufficiently large and then $U$ large,
$h(U)=U^\lambda e^{B/U}$ is increasing and
$\Div(h(U)X)\le0$. Indeed
\[
          \Div X+(\lambda/U-B/U^2) XU\le0 .
\]
Shorten the strip to this range. For large $t$ freeze
$h$ at $h(t)$ on $[t,2t]$, then decrease it to zero
by $3t$. The divergence remains nonpositive and is
at most $-c t^{\lambda-1}$ on $t<U<2t$. The flux
vanishes near the edge, is nonnegative on both sides
and is bounded on the cap independently of $t$.
Integration and dyadic summation give
$|\{U>t\}|\lesssim t^{1-\lambda}$, proving the theorem.
\end{proof}
\section{Fractional linear changes of the twist potential}
\label{s:killing-fraction}

The potential of one Killing field and its squared
length give coordinates on the hyperbolic plane of the
vacuum reduction. Its isometries have been used to
construct inhomogeneous oscillatory solutions from
homogeneous ones \cite{BM}. Here we compute their
action at every vertex of the reflection tree. They
leave the projected exterior fields unchanged and add
a matrix of rank at most one to the form counting
the passages. Even when the volume and the numerator
of the twist potential vanish together there is a
well defined value of the potential on the projective
line.

\subsection{A pair of signed coefficients}

Work locally in the coordinates of
Section~\ref{s:circle-action}, writing $V$ for the mixed
free velocity. Use a $Y$-invariant free coframe $\theta$
and choose a potential $U$ by
\[
             \dd U=2\iota_{\overline{VY}}\sigma .
\]
Here only the $Y$ component of momentum is required.
For a matrix $g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
of determinant one put
\begin{equation}\label{e:fraction-free}
 \begin{gathered}
 w=cU+d,\qquad \dd\eta=-4cw V^y{}_y\,\sigma,\qquad
 A(w,\eta)=\begin{pmatrix}1/w&\eta/w\\0&wI\end{pmatrix},\\
             \theta^g=\theta A(w,\eta),\qquad
             U^g=(aU+b)/w .
 \end{gathered}
\end{equation}
The one-form $\eta$ is on the quotient. Its ambiguity
on a disk amounts to adding a function of $z,x$ to the
coordinate $y$. Take $w\ne0$ at entry and keep all
three velocities.

Use any finite simple path to $F$ with distinct
velocities and the required nonzero velocity divisors.
Use the signed rows of Section~\ref{s:terminalrows}
and the matrices of Lemma~\ref{l:path}. Define
\begin{equation}\label{e:fraction-pair}
   v_F=U D_F+\Big(\prod_j\epsilon_j\Big)D_O
             (M\adj(H)M^t)(Y,Y),\qquad
               r_F=\binom{D_F}{v_F},
\end{equation}
with $v_O=UD_O$ at entry. Thus $U_F=v_F/D_F$ is
the transported potential at a regular vertex. Indeed
the correction to $U$ is the sum of the jumps in
\eqref{e:circle-jump}, doubled for our normalization.

\begin{theorem}\label{t:fraction-free}
The change \eqref{e:fraction-free} preserves the free
momentum equations and induces the indicated change of
potential. On every path, including at singular vertices,
\begin{equation}\label{e:fraction-action}
 r_F^g=\begin{pmatrix}d&c\\b&a\end{pmatrix}r_F,\qquad
 S_{F,l}^g(Y)=S_{F,l}(Y),\qquad
                   \overline{X_{F,l}^g}=\overline{X_{F,l}}
                        \quad(1\le l\le3).
\end{equation}
At vertices regular in both problems the coframes are
related by \eqref{e:fraction-free} with $U_F,V_F$
in place of $U,V$ and a new one-form $\eta_F$.
\end{theorem}

\begin{proof}
Write $v=\overline{VY}$, $m=V^y{}_y$. The new matrix is
$A^{-1}VA$, with projected column $v/w^2$, giving
the potential. For the horizontal components of momentum
the change is
\[
          w^{-2}\iota_v\dd\eta+2m\,\dd\log|w|=0.
\]
Indeed the horizontal block of $V$ gains
$v\otimes\eta/w^2$ with $\Div(v/w^2)=0$. In the
coframe derivative term of \eqref{e:free-frame}
subtract the trace of
$(V-\tr(V)I)(\partial_j A)A^{-1}$ in component $j$, where
\[
 (\partial_j A)A^{-1}=
       \begin{pmatrix}-\partial_j\log|w|&(\partial_j\eta)/w^2\\
                        0&(\partial_j\log|w|)I\end{pmatrix}.
\]
This calculation allows
variable velocities by keeping the velocities inside
the divergence in \eqref{e:free-frame}.

At a regular reflection let the active row $\alpha$
have velocity $\nu$ and take first $\alpha(Y)\ne0$.
Put
\[
 \alpha/\alpha(Y)=\dd y+\xi,\quad
 F_*=-\dd\xi/\sigma,\quad J=4\nu/F_*,\quad
                 U_+=U+J,\qquad w_+=w+cJ .
\]
The new normalized form has horizontal part
$\xi^g=w^2\xi+\eta$. Since $\xi(v)=\nu-m$,
\[
        F_*^g=w^2 F_*+4c\nu w=w w_+F_*,\qquad
              J^g=J/(w w_+).
\]
In particular $U^g+J^g=(aU_++b)/w_+$. The active row
multiplier in \eqref{e:row-reflection} changes by
$w/w_+$. Thus the reflected active row transforms by
$A(w_+,\eta_+)$ with
\[
                  \eta_+=\eta+(w^2-w_+^2)\xi .
\]
Differentiating gives $\dd\eta_+=-4cw_+ V_+^y{}_y\sigma$
using the two velocities $\nu,-\nu$ of this direction.

For another row subtract its value on $Y$ times
$\dd y+\xi$. The resulting horizontal form gains
the inverse active multiplier in a reflection, so
after reflection its transformation factor is $w_+$.
Its evaluation on $\overline{V_+Y}$ is the new
velocity difference times the new vertical entry.
Since this vector transforms by $w_+^{-2}$, the
vertical entry transforms by $1/w_+$. This proves
the calculation for all rows before sorting. The same
rule holds for the inverse ordering on ascent.

Iteration now gives \eqref{e:fraction-action}, as
$\det A=w$ and the exterior vectors transform by
$w A^{-1}$. The identities extend by regularity of
the signed fields and \eqref{e:fraction-pair}. To see
density in the calculation, the two components of
$v$ are local coordinates among the coframe variables
at fixed simple spectrum. When $v\ne0$ use horizontal
changes of basis. At $v=0$ vary the image of $Y$
in the two other eigendirections. Thus the vertical
momentum condition is imposed simply by prescribing
the jet of $U$ for these two entries. One can make
$\alpha(Y)$ nonzero, then vary the twist freely by
a shear of the $y$ coordinate covector by a horizontal
form. This shear leaves $v$ unchanged. Regular
reflections are invertible on the resulting jets,
and one can avoid all finitely many zeros of $w$
by varying the matrix. Finally at a regular endpoint
the form in the coframe change is recovered as
\[
         D_F^2\eta_F=\sum_l X_{F,l}^y S_{F,l,H}^g ,
\]
where $H$ on a covector denotes horizontal restriction.
This gives the claimed continuation through singular
intermediate vertices as well.
\end{proof}

\subsection{A rank one change of the entire form}

In the notation of \eqref{e:path-matrix} let
$m=M^tY$ and write $\bar X$ for the matrix of
projected vector fields.

\begin{theorem}\label{t:fraction-path}
For every path as in Theorem~\ref{t:fraction-free},
\begin{equation}\label{e:fraction-path}
       H^g=H+\frac c w mm^t,\qquad
       m^g=m/w,\qquad \bar X^g=\bar X .
\end{equation}
For the horizontal components of $M$, with contraction
against $\sigma$ applied column by column,
\begin{equation}\label{e:fraction-horizontal}
      M_H^g=w M_H+\eta m^t/w-c\,\iota_{m^t\bar X}\sigma .
\end{equation}
These identities hold entry by entry through all
zeros of the determinants.
\end{theorem}

\begin{proof}
Use regular rows first, numbering the edges from
$0$ to $n-1$. Write
\[
 h_i=\alpha_i(Y),\qquad \alpha_i/h_i=\dd y+\xi_i,\qquad
 F_i=-\dd\xi_i/\sigma,\qquad J_i=h_i^2/d_i=2z_i/F_i .
\]
Let $U_i,w_i$ denote the successive potentials and
denominators starting with $U,w$. Put
$T(a)=a_z\partial_x-a_x\partial_z$ and
$B_i=T(\xi_{i+1}-\xi_i)$ for $i<n-1$. Then
\[
 B_i U_{i+1}=z_i+z_{i+1},\qquad
 B_i^g=w_{i+1}^2 B_i,\qquad F_i^g=w_iw_{i+1}F_i .
\]
Indeed the two normalized rows at the common vertex
have velocities $-z_i/2,z_{i+1}/2$, and transform
with the same horizontal shear there.

On a column of invariant functions $a$ use the sums
\[
 P_i=\sum_{j\ge i}h_j a_j,\qquad P_n=0,\qquad
 Q_i=\sum_{j\ge i}h_j(\mathcal L_0 a)_j ,
\]
where $\mathcal L_0$ is the operator in the proof of
Lemma~\ref{l:path}. Define $a^g=C a$ by $P_i^g=P_i/w_i$.
Since $h_i^g=h_i/w_i$, $C$ is upper unit triangular.
The quadratic form transforms by telescoping,
\[
 \sum_i d_i^g(a_i^g)^2
  =\sum_i\frac{w_iw_{i+1}}{J_i}
       \left(\frac{P_i}{w_i}-\frac{P_{i+1}}{w_{i+1}}\right)^2
  =\sum_i d_i a_i^2+\frac c w P_0^2 .
\]

We claim that $Q_i^g=Q_i/w_i$. In fact the curl in
$\mathcal L_0$ gives
\[
 Q_i=\sum_{j\ge i}\big[z_j+(U_j-U_i)F_j\big](P_j-P_{j+1})
       +\sum_{j=i}^{n-2}(U_{j+1}-U_i)B_jP_{j+1}.
\]
Here the differential part uses
$T(\xi_j-\xi_i)=\sum_{i\le k<j}B_k$.
In $w_i Q_i^g$ the new bracket in the first sum,
including $w_i$, is
\[
     w_i z_j+(U_j-U_i)w_{j+1}F_j .
\]
Dividing by $w_j$ or $w_{j+1}$ and subtracting the
old bracket gives respectively
$c(U_j-U_i)z_j/w_j$ and $-c(U_{j+1}-U_i)z_j/w_{j+1}$.
The excess coefficient of $P_{j+1}$ thus cancels
the derivative of $1/w_{j+1}$ in the second sum,
by $B_j U_{j+1}=z_j+z_{j+1}$.

Consequently $L=(R^g)^{-1} C R$ satisfies
$\mathcal L^g L=L\mathcal L$ on invariant functions.
Apply this equation to constant columns. Since $L$
is upper unit triangular,
\[
 (z_i-z_j)L_{ij}
     =-\sum_{k>i}\bar X^g_{ik}\cdot\nabla L_{kj}\qquad(i<j)
\]
gives $L=I$ by induction from the last row.
Thus $R^g=CR$ and the horizontal differential parts
agree. The quadratic identity and $P_0^g=P_0/w$
applied to $a=R b$ now give the first two identities
of \eqref{e:fraction-path}. For the other components
use
\[
 M_H b=\xi_0 P_0+\sum_{i=0}^{n-2}
                      (\xi_{i+1}-\xi_i)P_{i+1},\qquad
 m^t\bar X b=\sum_{i=0}^{n-2}(U_{i+1}-U)P_{i+1}B_i ,
\]
the latter by \eqref{e:path-matrix}. In the first
sum the differences transform by $w_{i+1}^2$, proving
\eqref{e:fraction-horizontal}. Continuation is as in
Theorem~\ref{t:fraction-free}.
\end{proof}

\subsection{The potential at a singular vertex}

For each $F$ form the line in $\RR^2$
\begin{equation}\label{e:fraction-line}
      \{(\delta,U\delta+m^t x): Hx=\delta m\} .
\end{equation}
When $m$ annihilates $\ker H$ it has slope
$U_F=U+m^t x$ for any solution of $Hx=m$.
Otherwise it is vertical and we put $U_F=\infty$.
This recovers $v_F/D_F$ at regular vertices.
Equation~\eqref{e:fraction-path} shows that the line
transforms by the matrix in \eqref{e:fraction-action}.
Indeed keep $x$ fixed and use $\delta^g=w\delta+c m^t x$.

\begin{corollary}\label{c:fraction-distance}
At irrational ratio let $r$ be the distance from $F$
to the regular vertices. Whenever $U_F$ is finite,
it equals the potential of every nearest regular
vertex. For $c\ne0$,
\[
 \begin{array}{c|cc}
        &r^g-r&I_F^g-I_F\\ \hline
 U_F=\infty &-1&\sgn(c/w)\\
 cU_F+d=0  & 1&\sgn(c/w)\\
 w(cU_F+d)<0 &0&2\sgn(c/w)\\
 w(cU_F+d)>0 &0&0
 \end{array}
\]
Here $I_F$ is the signature of $H$ with zero eigenvalues
omitted, and the last three rows use finite $U_F$.
\end{corollary}

\begin{proof}
By Proposition~\ref{p:nullity}, $r=\dim\ker H$.
From a nearest regular vertex to a singular one
with finite potential all the intervening potentials
are finite, since $M\ker H$ is the same line throughout
the singular component. Neighbouring matrices differ
by a border and their nullities differ by one on
this shortest path. Thus their finite potentials
agree. Indeed a kernel vector of the larger matrix
with nonzero last component exists if nullity goes
up, so we can set the last variable in $Hx=m$ to
zero. If nullity goes down the bordering column
pairs nontrivially with the old kernel, again forcing
the last variable to vanish.

For infinite $U_F$ the rank one term in
\eqref{e:fraction-path} splits off a new direction
of sign $\sgn(c/w)$ by using $m^t x$ as a coordinate
along the kernel. For finite $U_F$ restrict to the
orthogonal complement of the kernel. The determinant
there gains the factor $(cU_F+d)/w$. Monotonicity
of the rank one change gives the table.
\end{proof}

\begin{corollary}\label{c:fraction-shift}
Suppose on an open set at a regular $F$ the positive
row is integrable and $s=S_{F,1}(Y)\ne0$. For $c\ne0$
the transformed data satisfy
\[
     D_{TF}^g=c s^2/D_F,\qquad
                   I_{TF}^g=I_F+\sgn(c/w).
\]
There the positive row at $TF$ is integrable and $Y$
is parallel to the contracting direction of velocity
$-p_F$. This includes the set where $D_F^g=0$.
\end{corollary}

\begin{proof}
At a step down,
$D_F v_{TF}-v_F D_{TF}=s^2$ by the jump formula.
Thus $D_{TF}=0$ gives the stated transformed
determinant. Since $v_{TF}\ne0$, the form at $TF$
has nullity one and $U_{TF}=\infty$. By interlacing
it has the same signature as the form at $F$, since
one is a principal submatrix of codimension one in
the other. Now apply \eqref{e:fraction-path}.
At $TF$ the two signed rows coming from
inactive rows vanish in the original problem. Indeed
in \eqref{e:row-reflection} their signed expressions
use the twist and its first derivatives, all zero.
Thus the two transformed rows vanish on $Y$ by
\eqref{e:fraction-action}. In particular the new
positive row is horizontal, hence integrable by
$Y$ invariance.
\end{proof}

\subsection{The spacetime transformation}

The pair in \eqref{e:fraction-pair} occurs in the
expansion of three metric and potential quantities.
For the spacetime formulas let $\dd$ still denote
the quotient spatial differential and use a dot for
the time derivative. In density one write
\[
 \gamma=\begin{pmatrix}f&L\\ L^t&G\end{pmatrix},\qquad
 f=\gamma(Y,Y),\quad \xi=L/f,\qquad
 \dd u=2\iota_{\overline{\mathcal VY}}\sigma,\quad
                    \dot u=W(\gamma Y).
\]
Here $\gamma Y=\gamma(Y,\cdot)$. The equations for
$u$ are compatible by the evolution of
\eqref{e:circle-period}. In this subsection $u$ denotes
the spacetime potential. Put
\[
   w=cu+d,\quad H=w^2+c^2f^2,\qquad
   2\iota_{v_f}\sigma=\dd f .
\]
In the same normal coordinates the action is
\begin{equation}\label{e:fraction-spacetime}
 \begin{gathered}
  u^g+i f^g=\frac{a(u+i f)+b}{c(u+i f)+d},\qquad
  \gamma^g=A(\sqrt H,\eta)^t\gamma A(\sqrt H,\eta),
                \qquad (N^g)^2=H N^2,\\
  \dd\eta=-4cw\mathcal V^y{}_y\,\sigma-2c^2 f\,\dd L,\qquad
  \dot\eta=4cw G v_f+2cw L\,\dd L/\sigma-2c^2 f\dot L .
 \end{gathered}
\end{equation}
View $Gv_f$ as a covector. In these equations there
is no division by $f$ in the change of the coframe
or the two equations determining $\eta$.

We give some details to justify using the transformation
also in the spatial evolution. Write the four metric as
$f(\dd y+\xi)^2+f^{-1}h$ with $h$ Lorentzian, oriented
by $\dd t\wedge\sigma$. The equations with one Killing
index give the twist relation and the wave map into
the upper half plane. More explicitly, writing $\dd_3$
for the spacetime differential on the quotient, one has
\[
 \dd_3 u=-f^2 *_h\dd_3\xi,\qquad
 f\Box_h f=|\dd_3 f|_h^2-|\dd_3 u|_h^2,\qquad
 f\Box_h u=2\langle\dd_3 f,\dd_3 u\rangle_h .
\]
With these equations the horizontal spacetime Ricci
tensor is
\[
         \Ric(h)-\frac{\dd_3 f\otimes\dd_3 f+
                           \dd_3 u\otimes\dd_3 u}{2f^2}.
\]
These are the vacuum reduction formulas used in
\cite{BM}. For instance in the metric $q=f^{-1}h$
write $\phi=\tfrac12\log f$ and $B=\dd_3\xi$.
The $YY$ Ricci entry and the horizontal block by the
connection formula are
\[
 \begin{aligned}
   &-f(\Box_q\phi+|\dd_3\phi|_q^2)+f^2 B_{ij}B^{ij}/4,\\
   &\Ric(q)_{ij}-\nabla_i\nabla_j\phi-\phi_i\phi_j
                                          -f B_{ik}B_j{}^k/2 .
 \end{aligned}
\]
The mixed equation is
$\nabla^i(f^{3/2}B_{ij})=0$, with all indices here in
$q$. Conformal change gives the displayed formulas.
Thus fixing $h$ and using the isometry in
\eqref{e:fraction-spacetime} preserves spatial Ricci
evolution with vertical momentum even without the
remaining constraints.

The twist relation determines $\xi^g$ in the gauge
with zero time component. In fact
\[
 \dot u=-f^2\dd\xi/\sigma,\qquad
       f\dot\xi=2(G-f\xi^t\xi)\overline{\mathcal VY}.
\]
Substitute the fractional linear change in these
equations, keeping $f(G-f\xi^t\xi)$ fixed.
For $\eta=\xi^g-H\xi$ one obtains precisely the two
polynomial equations in \eqref{e:fraction-spacetime}.

\subsection{Extreme coefficients of a positive matrix}

Use the spatial expansion of Section~\ref{s:polynomials}.
To specify degrees, multiply spatial derivatives by
$\varepsilon$ and use the potential $u_\varepsilon$
with
\[
  \dd u_\varepsilon=2\iota_{\overline{\mathcal VY}}\sigma,
                      \qquad \dot u_\varepsilon
                                  =\varepsilon^2 W(\gamma Y).
\]
Here the operations on the right use the original
coordinates. At degree zero use $U$ on the free rows.
As for the metric, use only the time exponentials
of the indicated weight sums at higher orders.

\begin{theorem}\label{t:fraction-matrix}
For $Y$-invariant free data satisfying vertical momentum,
the matrix
\begin{equation}\label{e:fraction-matrix}
       Z\begin{pmatrix}
         1&u_\varepsilon\\
         u_\varepsilon&u_\varepsilon^2+\varepsilon^2 f^2
       \end{pmatrix},\qquad Z=\det\gamma ,
\end{equation}
has the weight support and time degree bounds of $Z$
in \eqref{e:abs-table}. The coefficient at the
weight of a vertex $F$ on its extreme orbit is
\[
                         r_F r_F^t .
\]
The formulas apply at the same irrational ratios as
the spatial expansion of $Z$.
\end{theorem}

At $\varepsilon=1$ the determinant of this matrix
is $(Z\gamma(Y,Y))^2$. Thus its determinant is known
from a single component of another of the four
quantities in \eqref{e:four}.

\begin{proof}
Use general velocities first, avoiding frequency
equalities at each fixed order. The spatial evolution
of \eqref{e:partial-H} gives zero spatial components
of spacetime Ricci. The vertical momentum persists
in the expansion by the exact time derivative of
\eqref{e:circle-period} and absence of a constant
frequency at positive degrees. We may therefore use
\eqref{e:fraction-spacetime} with parameters
$(a,b/\varepsilon,\varepsilon c,d)$ and spacetime
potential $u_\varepsilon/\varepsilon$. In particular
\[
   w=c u_\varepsilon+d,\qquad
   H=w^2+\varepsilon^2 c^2 f^2,\qquad
   (\det\gamma^g)=Z H .
\]
The coefficient of $\varepsilon^{2j}$ in the free
substitution for $\gamma$ has exponent weights of
sum $1+2j$ and that for $\mathcal V$ has sum $2j$,
in the notation $e^{2\mu(\nu)t}$. This also follows
from the common length scaling in the spatial equations.
Integrate the two time equations for $u_\varepsilon,\eta$
in exponential polynomials. At degree zero use $U$
and the primitive in \eqref{e:fraction-free}.
At each positive even degree the exponent weights
have sum equal to that degree, since the right sides
of both time equations now carry $\varepsilon^2$ and
two metric factors. This determines the integrals
uniquely and gives the spatial equations as well by
compatibility. Indeed the differences are constant in
time with no constant frequency.

For clarity, the change of mixed velocity introduces
no negative metric powers. With $A=A(\sqrt H,\eta)$
and $L_0=\dot A A^{-1}$ one has
\[
 \begin{aligned}
 \mathcal V^g&=A^{-1}\left(\mathcal V+
           \tfrac12(L_0+\gamma^{-1}L_0^t\gamma)\right)A,\\
 L_0&=\frac{\dot H}{2H}I+Y\otimes\gamma R,\\
 R&=\frac{2\varepsilon^2}{H}
   \left[cw\left(\frac{\dd L}{\sigma}Y+2v_f\right)
                                      -2c^2 f\mathcal VY\right].
 \end{aligned}
\]
Use $\dot u_\varepsilon=
-\varepsilon^2(f\,\dd L/\sigma+2L(v_f))$
to check the vertical entry. Thus the transformed
expansion has the same weight sums at every order,
with free data \eqref{e:fraction-free}. The sign of
$w$ at entry has no effect on the metric.

This identifies the full substitution by uniqueness.
Indeed at the first positive degree of disagreement
the mixed velocities would differ by a time constant,
since their time derivatives have an explicit factor
$\varepsilon^2$ by \eqref{e:spatial}. The weight sum
excludes this. The metric difference $K$ at that degree
then satisfies $\dot K=2K V$, whose frequencies have
weight sum one, again impossible.

Consequently $ZH$ has the support and degree bounds
for the volume square, with extreme coefficients
$(dD_F+cv_F)^2$ by Theorem~\ref{t:fraction-free}.
Compare the three coefficients in $c,d$ to conclude.
The comparison also removes any extra velocity
denominators introduced by time integration, since
we can use three fixed choices with $cU+d\ne0$ at
entry and apply Lemma~\ref{l:divisors} to the
transformed volume squares. The vertical momentum
condition poses no restriction on varying the speeds
by the coframe coordinates in the proof of
Theorem~\ref{t:fraction-free}.
\end{proof}

\subsection{The transformation on spacetime histories}

An isometry of the hyperbolic plane can add a last
passage or remove one. It leaves the set of labels
with infinitely many exits unchanged. We compare the
incident pairs exactly at fixed finite regularity,
even for histories with arbitrarily many changes of
the slow direction.

Use the entry of Section~\ref{s:orbit-winding} with
just $Y$ as a translation and no lower bound on a
twist constant. Write $L_*$ for the large parameter
in the initial spatial metric $e^{-2L_*}\bar g$.
Work over a quotient disk with a fixed interior
margin. Write $U(t)$ for the potential denoted by
$u$ in \eqref{e:fraction-spacetime} and fix its
initial additive constant. For a fixed $g$ take
$|cU(0)+d|$ bounded below by a positive constant
on the disk, using a bounded initial normalization
of the potential.

\begin{theorem}\label{t:fraction-histories}
Fix the digit bound $A$. At sufficiently high fixed
finite order and for large $L_*$, the labels with
lifted angle in $E_A$ agree for the two metrics.
Their lifted pairs $z$ of Theorem~\ref{t:disk}
are the same. Infinite counts occur together.
At finite count the two final pairs coincide
or are neighbours in \eqref{e:tree}.

At finite count $U(t)+i f(t)$ has a limit $q_\infty$
in the real projective boundary of the upper half
plane. The counts satisfy
\begin{equation}\label{e:fraction-count}
      b^g+\one_{\{g q_\infty=\infty\}}
                   =b+\one_{\{q_\infty=\infty\}} .
\end{equation}
An increase in count gives the ordinary successor.
A decrease reflects the contracting axis to which
the unit direction of $Y$ tends.
\end{theorem}

\begin{proof}
The transformed entry satisfies the same bounds.
Indeed $f,L$ in \eqref{e:fraction-spacetime} are
$O(e^{-2L_*})$ with the required derivatives, and
we can choose $\eta$ bounded at entry by integration
on the disk. The change of mixed velocity in addition
to conjugation is $O(e^{-4L_*})$ by the formula for
$L_0$. Reserve extra orders for these differentiations.
The two metrics in normal coordinates are related by
\eqref{e:fraction-spacetime} throughout their common
histories by local uniqueness. One can use the same
projected domains of dependence, taking whole circles
above them. Indeed the horizontal optical form on
covectors is identical in the two metrics,
\begin{equation}\label{e:fraction-quotient}
       \mathsf Q=(N^2\gamma^{ab})_{a,b=z,x},
                       \qquad \det\mathsf Q=Z f .
\end{equation}
Thus the projected past cones agree initially and
continue to agree by uniqueness. On every finite
prefix they stay in the respective coordinate
domains by the strict causal margins.

\smallskip\noindent\emph{Reading two frequencies.}
Start at a prescribed label for the first metric.
Continue the second history as long as its successive
Kasner parameters stay in the permitted neighbourhood
of $\mathcal K_A$. Include one additional entry for
the comparison, reserving the orders and radii for
the larger compact set of irrational ratios allowing
one more exit from $\mathcal K_A$.

In either history let $p(t)$ be the unit of the
current wait, retained up to reentry. Then
\[
 L_*+\int_0^t p(s)\,\dd s
      \asymp L_*+\tfrac12\log\frac{\det\mathsf Q(0)}{\det\mathsf Q(t)}
      \asymp L_*+t p(t) .
\]
Indeed the derivative of the middle expression is
$-\tr k-k(\widehat Y,\widehat Y)$ with $\widehat Y$
the unit direction of $Y$ in the orthonormal frame.
It is bounded by $C p(t)$ and bounded below by
$c_0 p(t)$ near the Kasner states. The remaining
time per exit in its units is bounded by
\eqref{e:residence}, whereas the waits have length
at least $c_0 L_*$ in their units. The last comparison
follows from \eqref{e:doubling} and the entry accuracy
after a wait of length $H$, giving at least $c_0 H$
for the next wait. Thus both depths and both units
are comparable at common times. Over bounded ratios
of depths there are only boundedly many exits in
either history.

On a long simultaneous Kasner interval normalize
$\mathsf Q$ to the identity at an interior time and
use a common time increment $s$ in comparable units.
By \eqref{e:transport}, on bounded $s$ intervals
we have in either metric
\[
 \mathsf Q(s)=\sum_{i=1}^3 e^{-2a_i s}v_i v_i^t+o(1),
 \qquad \sum_i v_i v_i^t=I_2,\qquad
                (a_1,a_2,a_3)=((P+Q)^2,P^2,Q^2) .
\]
Here $v_i$ are the projections of the optical frame
in principal axes and $(P,Q)^t$ is the current
Kasner pair in these units. Take limits as the
errors of approximation by Kasner go to zero,
passing to a convergent subsequence of the bounded
entries. At least two columns survive. By independence
of the exponentials, at least two of the three
positive numbers $P,Q,P+Q$ agree between the limiting
pairs. Given two such numbers the third is their sum
or their absolute difference. Thus up to a relative
error tending uniformly to zero the second pair
equals the first or one of its three neighbours.

\smallskip\noindent\emph{Consistency through changes of axes.}
In each wait of the second history take intervals of
elapsed time $[a,2a]$ in its units, starting at a
small fixed multiple of the entry accuracy exponent
and doubling $a$ while $2a$ is at most half the wait.
Begin with a multiple small enough that the first
interval is always available. Include the first
such interval at the additional entry. Consecutive
intervals have comparable depths and each has length
comparable to its depth in current units. In each
take an interior slice of a simultaneous Kasner
interval of comparable length. This is possible by
\eqref{e:wait-two}, \eqref{e:residence} and
\eqref{e:residence-tail} in the first history,
as in \eqref{e:intermediate}. The current pair
there is $A_j z$ up to exponentially small relative
error, with $A_j$ the product through that slice
including the intervening stationary states of the
model. We start in the first wait of both histories.

Write $B_j$ for the product of operations in the
second history at the corresponding slice, $z'_j$
for its measured pair and $R_j$ for the relative
operation found above. We have
\[
 z'_j=R_j A_j z+o(|A_j z|),\qquad
 z'_{j+1}=B_{j+1}B_j^{-1}z'_j+o(|A_j z|).
\]
The errors are uniformly small as $L_*$ increases,
by the comparison of frequencies and Proposition~\ref{p:exit}.
Both successive matrix quotients are in a fixed
finite set. Consequently
\[
       R_{j+1} A_{j+1} A_j^{-1}=B_{j+1}B_j^{-1}R_j .
\]
Indeed the difference acts on $A_j z/|A_j z|$
with arbitrarily small norm, and a nonzero integral
matrix in a finite set is separated from zero on
this compact set of irrational directions. At the
first slice $R_0=I$ by the entry comparison.
It follows that $B_j=R_j A_j$ throughout. In
particular the operations of the second history
apply to $z$ itself by the rational margins in
\eqref{e:remainders}. Its additional entry is
therefore close to $\mathcal K_A$ and continuation
follows by induction.

The mark construction of Section~\ref{s:disks} now
gives a lifted pair $z^g$ for the second history.
In fact every mark is eligible, so the limiting
reading from \eqref{e:overlap} is null and has
the accuracy of \eqref{e:lift} before testing the
initial ratio for membership in $E_A$.
Along the chosen slices, as depth tends to infinity,
$B_j z^g=z'_j+o(|B_j z|)$ by \eqref{e:lift} and
the interior wait estimates. The errors of the
frequency comparison also tend to zero along these
slices, with the same relative operations by
separation. Thus $B_j(z^g-z)=o(|B_j z|)$. Taking
determinants with $B_j z$ gives $\det(z,z^g)=0$
by unimodularity and boundedness of $B_j z$. The
same estimate then gives $z^g=z$. The inverse
transformation has the required initial denominator
bound as well. This proves equality of the prescribed
sets. The units tend to zero together, proving
the assertion for infinite counts. In the finite
case the last two pairs agree or are neighbours.

\smallskip\noindent\emph{The ideal endpoint.}
On a permanent wait $k$ converges exponentially
in the Fermi frame to a constant symmetric matrix
of eigenvalues $\nu_1>\nu_2>\nu_3$. Thus
$f=C e^{2\nu_l t}(1+o(1))$ for some $l$, $C>0$,
and $\widehat Y$ tends to the corresponding axis.
Indeed in $\Omega'=k\Omega$ one obtains a basis
of solutions asymptotic to $e^{\nu_j t}$ times
the $j$th eigenvector. After factoring out this
exponential integrate the components of rates
$\ge0$ from infinity with the prescribed limits,
and the others from a fixed late time with zero
initial value. This is a contraction on bounded
functions by integrability of the error.

In a $Y$-invariant Fermi frame,
$|N\nabla Y|\le C|B|\sqrt f$ by $[Y,e_i]=0$ and
the connection formula. Here $B$ is the bracket
matrix of \eqref{e:B}. Hence $|\dot U|\le C|B|f$
by the twist relation. For $l=1$ the endpoint
is infinity and $U/f\to0$. Otherwise the endpoint
is finite and $U-q_\infty=o(f)$. The change of
limiting negative trace is
$-\lim_{t\to\infty}(\log H)/(2t)$ by
\eqref{e:fraction-spacetime}. It is $-2\nu_l$
if exactly one of $q_\infty,g q_\infty$ equals
infinity, and zero otherwise. The heights of the
three neighbours differ from the original height
precisely by $-2\nu_i$, proving
\eqref{e:fraction-count} and the axis assertions.
\end{proof}

\subsection{The endpoint on a level of the count}

We can read the boundary value of the potential from
the determinants of \emph{any} regular representative
of the last count. This gives smoothness on each
level, even when there are arbitrarily late exits
with no change of count.

Use the original coordinates and time unit in the
signed fields of Theorem~\ref{t:levels}. Take a
label at which the count is finite and $q_\infty$
and $g q_\infty$ are both finite. The final vertex
$W$ is common to the two histories. Let $U_W$ be
the jet with
\[
    U_W(x)=q_\infty(x),\qquad
       \dd U_W=2\iota_{\overline{V_WY}}\sigma ,
\]
where $x$ is the given label. The differential is
closed to the required order by the terminal momentum
equation. The notation specifies derivatives at $x$
even before any regularity assertion about the endpoint.

\begin{theorem}\label{t:fraction-terminal}
Fix $r\ge1$ and a bound on the distance from $W$ to $F$.
At sufficiently high fixed finite order,
\[
        j_x^r (D_F^g)^2=j_x^r(d D_F+c v_F)^2 ,
\]
where \eqref{e:fraction-pair} starts at $W$ with $U_W$.
In particular, if $B(F)=B(W)$ and $D_F\ne0$, then
\begin{equation}\label{e:fraction-terminal}
  U_F=v_F/D_F,\qquad U_F(x)=q_\infty(x),\qquad
         j_x^{r-1}\dd U_F
              =j_x^{r-1}(2\iota_{\overline{V_FY}}\sigma).
\end{equation}
\end{theorem}

\begin{proof}
We compare the two inverse substitutions at late
slices on the permanent waits. A point here is that
the isometry itself approaches a change of free
coframe in the units of the slice.

At a time $t_a$ normalize the central lapse and
velocity unit as in Section~\ref{s:word-gain}.
In the slice coordinates the derivatives of order
$j$ of the metric, its inverse and the mixed velocity
are $O_j(E^j)$ with $E=e^{-\delta d(t_a)}$.
We can keep translation coordinates with the
generator of unit length at the centre. Indeed a
constant multiple of $Y$ commutes with the optical
frame, so its components, with this normalization,
satisfy the same derivative bounds by the bracket
equation. Use its flow from a transverse plane and
adjust area there for density one. Differentiating
the flow gives the estimates for the new coordinates
since the derivative of order $j+1$ costs $O_j(E^j)$.

Write $f_a=f(t_a,x)$ and $U_a=U(t_a,x)$ in the
original units. In the new ones the quantities in
the denominator are
\[
    \hat f=f/f_a,\qquad \hat U=(U-U_a)/f_a,\qquad
       \hat c=c f_a,\qquad \hat d=cU_a+d .
\]
Indeed a constant metric scaling and a change of
generator multiply the potential and squared length
by the same factor. We have $\hat c=O(E)$ on reducing
$\delta$ and $|\hat d|$ bounded below. The derivatives
of order $j\ge1$ of $\hat U$ are $O_j(E^{j-1})$
by the twist equation. Choose the spatial primitive
for $\hat\eta$ in \eqref{e:fraction-spacetime} by
integration from the centre, using a shear in the
transformed coordinates. Its derivatives of order
$j\ge1$ cost $O_j(E^j)$. Thus the transformed metric
and velocity satisfy the same derivative estimates
as the original ones.

Apply the calculation of Theorem~\ref{t:fraction-matrix}
in reverse on this slice. Count a spatial derivative
and $\hat c$ each as one, and the potential as
minus one. The identity for the forward substitutions
there is precisely an identity in these degrees.
In fact putting $\varepsilon$ on the derivatives
and $\hat c$ replaces the potential by
$u_\varepsilon/\varepsilon$. Use the two terms of
the spatial primitive of $\hat\eta$ at their own
degrees. The changes in $\gamma,\mathcal V$ from
the free substitution start at degree two. The
corrections to the potential start at degree one,
and to the shear at degree two. The leading
substitution on these variables is the identity,
so the equations invert successively in the degree.
Vertical momentum is available in this inversion
by the closed correction argument of
Section~\ref{s:circle-action}.

No additional velocity divisors are required.
At the time origin of the slice the corrections to
the potential are obtained by dividing the mixed
entry of \eqref{e:fraction-matrix} by $Z$ as a
series. The corrections to the shear follow from
$\eta=H(L^g-L)/f$ using the two metric series.
These divisions have bounded leading inverses
in the slice units. Thus the identities hold also
at the irrational ratios of the theorem. Truncating
at sufficiently high degree gives error $O(E^m)$
for any prescribed $m$, with any fixed number of
derivatives, by the bounds just proved.

Consequently the two free coframes on the slice
are related, up to row signs and this error, by
\eqref{e:fraction-free}. The free potential on the
first has central value $U_a+O(f_a E)$ in the
original units. Its derivatives are determined
by the free mixed velocity. Translate the free rows
to time zero. This commutes with their transformation
by right multiplication, since the velocities agree.
Use Theorem~\ref{t:fraction-free} on the truncated
series for the fixed path from $W$. There is no loss
at a zero along the path since the two determinant
squares are regular polynomials in the jets and
the initial inverses. Conversion to the original
labels and translation cost at most $e^{C d(t_a)}$
for the fixed jets, as in Section~\ref{s:levels}.
The choice of shear drops out of both determinants.
Let $t_a$ tend to infinity, choosing $m$ before
taking the limit. The translated jets
converge to the terminal jets by Theorem~\ref{t:levels},
and $U_a\to q_\infty$. This proves the first assertion.

For the second, the positive row at $W$ kills $Y$
since $f\to0$, by the comparison for $Z\gamma$ in
Proposition~\ref{p:sums}. With equally many descending
and ascending steps the matrix in
\eqref{e:fraction-line} has the form
\[
       H=\begin{pmatrix}0&E_0\\ E_0^t&V_0\end{pmatrix},
                      \qquad m=\binom{0}{m_0} .
\]
Indeed the first block is zero by \eqref{e:small-path}
and the corresponding columns of $M$ are parallel
to the positive row by the cross product identity
after Lemma~\ref{l:path}. Thus $m^tH^{-1}m=0$.
The differential formula follows by transport of
the free potential, continued through intermediate
zeros as in Theorem~\ref{t:fraction-free}.
\end{proof}

\begin{corollary}\label{c:fraction-level}
Set $b_*=b+\one_{\{q_\infty=\infty\}}$ at finite
count and $b_*=\infty$ otherwise. Fix $r\ge1$ and
take sufficiently high fixed finite order. On the
prescribed set $b_*$ is lower semicontinuous.
In a bounded initial normalization with $U(0)>1$
there are symmetric two by two matrices $M_n$ with
uniform $C^r$ bounds for all $n\ge0$ such that
\[
 \begin{aligned}
 \tr M_n>0 &\ \Longleftrightarrow\ b_*\ge n,\\
 b_*=n &\ \Longrightarrow\
       \operatorname{im}M_n=[1:q_\infty] .
 \end{aligned}
\]
The last expression denotes the line of slope
$q_\infty$, vertical for $q_\infty=\infty$. The endpoint on
each finite level of $b_*$ has local
$C^r$ extensions into the projective line. In an
entry frame as above with finite endpoint, the extension
can be taken with the derivatives
\eqref{e:fraction-terminal} for any regular accessible
$F$ at the last count.
\end{corollary}

\begin{proof}
Use four frames with bottom rows $(c_i,d_i)$
equal to $(0,1),(1,0),(1,1),(1,2)$, the first
being the original one. Take the sums $R_n$ of
Section~\ref{s:counts} in each frame, including
count zero with the same convention of summation.
Define $M_n$ by
\[
         (d_i,c_i)M_n(d_i,c_i)^t=R_n^{g_i}
                       \qquad (i=1,2,3).
\]
By \eqref{e:fraction-count}, $b_*$ is the maximum
of the first two counts, giving the trace assertion
by Theorem~\ref{t:counts}. At each point of a finite
level $b_*=n$, at least three frames have count $n$
and hence finite endpoint. The same remains true for
those frames nearby on the relative level.

Take one of these as the reference and write $q'$
for its endpoint. Denote the other two changes
from this frame by $h_i$, $i=1,2$, with bottom
rows $(c'_i,d'_i)$. Choose $F$
to be the final vertex at the point in the reference
frame. Its determinant stays nonzero nearby. The
distance from $F$ to any other accessible vertex
of count $n$ is uniformly bounded by
\eqref{e:relative-matrix} and the bounded difference
of height index and count. Thus
Theorem~\ref{t:fraction-terminal} gives on the
relative level
\[
          \frac{(D_F^{h_i})^2}{(c'_i)^2 D_F^2}
                        =(q'+d'_i/c'_i)^2 .
\]
Here the unmarked $D_F$ is in the reference frame.
The difference gives the asserted extension since
$d'_1/c'_1\ne d'_2/c'_2$. Its jet is that of $U_F$ by
the same theorem. The construction works with any
of the indicated nonvanishing determinants.

The identity before division by
$D_F^2$ holds for all the determinants of count $n$,
also when $D_F=0$. Indeed the same block calculation
gives $m^t\adj(H)m=0$ by continuity in $E_0$.
If a fourth frame sends the endpoint to infinity
its sums at count $n$ vanish by \eqref{e:fraction-count}.
Summation and change back to the original frame
therefore give the stated rank one matrix.
\end{proof}
\contentspart{Vacuum solutions with a prescribed last passage}
\section{A last passage on an arbitrary open set}\label{s:flatpulse}

We now construct solutions which test what one can
infer about a final transition from the vacuum equations.
These examples use their own initial surfaces. Here and
in the global construction below we use the harmonic
lapse $N=\sqrt{\det\gamma}$ from the start.

\begin{theorem}\label{t:flat-pulse}
Fix any irrational $u_*>1$. In a small coordinate box
$(Y,Z,X)$ prescribe any open
set $G$ of the transverse $(Y,Z)$ disk, with a sign
on each component. There are smooth vacuum Cauchy data
on a slightly larger box, with no local spacetime Killing
field at any initial point, for which the following holds.
Every causal curve approaching the singularity with
limiting label in the box has a nonflat Kasner limit.
It sees exactly one passage if its transverse endpoint
belongs to $G$ and none otherwise. The incident angle
is $u_*+X$, the slow direction is transverse to the
angle disks, and the sign of the growing twist on $G$
is the prescribed one. Both inverse twists of the incident
coframe are bounded away from zero. Every endpoint is attained by a timelike
geodesic from the initial surface.

The time of passage grows faster than the logarithm
of inverse distance to the complement as the boundary
is approached. It can exceed any given locally bounded
function on $G$. More precisely, prescribe on a slightly
larger disk a smooth $\psi\ge0$ positive exactly on $G$, with
$|\partial^j\psi|\le C_{j,\epsilon}\psi^{1-\epsilon}$
for $j\ge1$ and $0<\epsilon<1$. For small $\lambda>0$
the passage time on every such curve with endpoint
$(y,X)$, $y=(Y,Z)\in G$, is
\begin{equation}\label{e:flat-time}
 t_{\rm pass}=-\tfrac12\log(\lambda\psi(y))
                    +b(y,X)+O((\lambda\psi(y))^c),
\end{equation}
where $b$ is smooth and independent of $\lambda,\psi$.
As $\lambda\downarrow0$ the data converge in every
finite Sobolev norm to smooth vacuum data with no
further passage on the box.
\end{theorem}

\subsection{A free reflection with prescribed support}

Use $u=u_*+X$, $g=1/u$, $\Delta=u-g$, $a=(2+u)/\Delta$
and $\nu=K(1,u)$. Restrict to a small interval avoiding
$2$ and the finite list of divisors below. Write the determinant
one rows as
\[
 \alpha=e^H\omega,\quad\beta=e^L(\dd Z+k\omega),\quad
 \gamma_0=e^{-H-L}(\dd X+r\dd Y+s\dd Z),\qquad
                           \omega=\dd Y+q\dd Z .
\]
Their twists are
\[
 e^{2H}w,\qquad e^{2L}(k^2w-k_X),\qquad
 e^{-2H-2L}(r_Z-s_Y+r s_X-s r_X),\qquad w=q_X .
\]
In fact the free equations permit arbitrary initial
$q,w,\ell$ on $X=0$. Solve
\begin{equation}\label{e:flat-free}
 q_X=w,\quad w_X=w((1-g/2)\ell-(1+g/2)kw),\quad
              \ell_X=-g\ell^2/2-(1+g/2)kw\ell .
\end{equation}
Then by \eqref{e:row-reflection} the next positive row
is $e^{2H+L}(w\dd Z-\ell\omega)/4$ up to sign.
Its twist vanishes since $w\ell_X-\ell w_X+w\ell^2=0$.
The identity for the next determinant holds also at
$w=0$ by continuation in the initial value. Set
$\mu=(2+u+g,u,g)$, $N_0=\partial_Y-r\partial_X$,
$U_0=\partial_Z-s\partial_X-qN_0$, $V_0=N_0-kU_0$.
Evaluation of the free momentum on the dual frame gives
\begin{align*}
 L_X&=g_X/\Delta-aH_X+(a-1)kw,\\
 (1+kq)r_X-k s_X
 &=\frac{V_0\mu_1}{a\Delta}-V_0H-\frac1a V_0 L
                                  +\frac{a-1}a(kN_0q-U_0k),\\
 s_X-q r_X&=\frac{U_0\mu_2}\Delta-aU_0 H-U_0 L+(a-1)N_0q .
\end{align*}
Indeed the dual vectors are $e^{-H}V_0,e^{-L}U_0,
e^{H+L}\partial_X$, so the three components are
$e_i\mu_i+\sum_{j\ne i}(\mu_i-\mu_j)\dd\theta_j(e_i,e_j)$.
The last two equations have determinant one on the
left and are affine in $r,s$ on the right.

Write $w_0=4\lambda\sigma\psi$ with the prescribed
signs $\sigma$. The derivative bounds extend across
sign changes since all jets vanish at zeros. To see
the freedom in $\psi$, cover $G$ by countably many
disks $B_j$ with closure inside $G$ and radii $r_j<1$.
Take
\[
 \phi_j=2^{-j}a_j\exp[-1/(r_j^2-|y-y_j|^2)],\qquad
               \psi=\sum_j\phi_j,\qquad 0<a_j\le1 ,
\]
extending the bumps by zero. Derivatives of order $i$ are bounded
by $C_{i,\epsilon}2^{-j\epsilon}\phi_j^{1-\epsilon}$.
For a locally bounded lower bound $L_*(y)$ one can
take $a_j=\exp(-2\sup_{B_j}L_*^+)$.
Take $\ell=0$, $k=\pm X$, $H+L=Y+ZX$, so
\[
 w=\frac{w_0}{1+w_0\int_0^X(1+g/2)k\,\dd X'},\qquad
          (1-a)H_X=Z-g_X/\Delta-(a-1)kw .
\]
Start with $q=H=s=0$, $r=\pm Z$ on $X=0$.
At $\lambda=0$ the two inactive twists have absolute
value one at the origin. They stay uniformly nonzero
on a common small box for small $\lambda$, with either
choice of their signs. There
\begin{equation}\label{e:flat-twist}
 f=W(\alpha)/4,\qquad
 |\partial^j f|\le C_{j,\epsilon}|f|^{1-\epsilon}
                   \quad(j\ge1,\ 0<\epsilon<1).
\end{equation}
The reflected positive row is $f e^L\dd Z$.
We take $G$ inside this common box. The bump bounds
used to choose the box are independent of its shape.

\subsection{Uniform approximation through an infinite delay}

Let $\theta$ be any smooth determinant one free coframe
with these speeds, free constraints, \eqref{e:flat-twist}
and vanishing twist of the reflected positive row.
On $f\ne0$ keep the old ordering after reflection:
\[
 \begin{gathered}
 \nu'=(-1,1-g,1-u),\qquad
 \theta_1'=\alpha/f,\qquad \theta_j'=f\theta_j+B_j\alpha,\\
 B_j=\frac{\theta_j(\curl\alpha-\nabla\log|f|\times\alpha/2)}
                  {\nu_j+3}\quad(j=2,3).
 \end{gathered}
\]
Put $\zeta=e^{2t}f$, $s_*=\zeta^2/(1+\zeta^2)$ and
$b_*=(1-2s_*,-1-g+2s_*,-1-u+2s_*)$.
Use $(\Theta,l)=(e^{t\diag\nu}\theta,\sqrt{1+\zeta^2})$
on $|\zeta|\le2$ and
$(\operatorname{sgn}(f)e^{t\diag\nu'}\theta',
\sqrt{1+\zeta^{-2}})$ on $|\zeta|\ge1/2$. We claim that
on any strictly smaller box and $t\ge T$ there is a
smooth vacuum metric with
\begin{equation}\label{e:flat-metric}
 \begin{aligned}
 \Theta^{-t}\gamma\Theta^{-1}
     &=\diag(l^{-2},l^2,l^2)+O(e^{-ct}),\\
 \Theta\mathcal V\Theta^{-1}&=\diag b_*+O(e^{-ct}),\qquad
              c_{231}=4\zeta/(1+\zeta^2)+O(e^{-ct}).
 \end{aligned}
\end{equation}
The last formula is in the orthonormal frame obtained
from the indicated rows. The other independent brackets,
$D_i$ and $D_i\log N$ are $O(e^{-ct})$. These estimates
include any fixed number of ordinary derivatives with
order dependent constants, uniformly in bounded smooth
families satisfying the stated estimates.

On either side $\Theta^{\pm1}$ cost at most $e^{Ct}$
including any fixed order of differentiation, decreasing
the margin in $C$ once. On the right, $|f|^{-1}\le2e^{2t}$,
so $\partial\log|f|$ and $B_j$ with their derivatives
cost $e^{o(t)}$ by \eqref{e:flat-twist}. On the left
$e^{2t}|\partial^j f|\le C_{j,\epsilon}e^{2\epsilon t}$.
Here $e^{o(t)}$ means a bound by $C_\eta e^{\eta t}$
for every $\eta>0$. Among the exterior products and
$C_{ab}=-\Theta_a\cdot\curl\Theta_b$ only $C_{11}$
can be large. Its values are $4\zeta,4/\zeta$ respectively.
All the others decay as $e^{-\delta t}$ including
derivatives. Indeed before time scaling the right
products containing the first row are unchanged up to
sign, and the remaining one gains a factor $f$. In
the mixed curls each $1/f$ pairs with $f$, produces
a logarithmic derivative, or multiplies
$\alpha\cdot\curl\alpha=-4f$. Derivatives of the time
exponentials add only time polynomials times exterior
products. Pair sums on the right are at most
$-\min(g,u+g-2)$ and the growing self twist is zero.

Use the principal coframe expansion of
Section~\ref{s:polynomials} through degree $2k_0$.
On the whole box take a single expression computed
on the incident rows:
\begin{equation}\label{e:one-polynomial}
             \gamma_*=Y_{k_0}/Z_{k_0},\qquad
                   \mathcal V_*=M_{k_0}/Z_{k_0}^2 .
\end{equation}
We detail the estimate also for later use. If the only
possibly large factor is $C_{ii}$ and its derivatives,
the weight $\rho$ at degree $2k$ in the normalized
entries of \eqref{e:four} satisfies
$\rho_i\le2\sum_{j\ne i}\rho_j+15$.
Indeed the reflection of the total weight in that axis
has nonnegative $i$ component. Subtract the four offsets
in Section~\ref{s:polynomials}. Since $|\rho|_1=4k$,
at least $2k/3-3$ factors are small. With all such factors
set to zero the solution in principal coordinates is
exactly
\[
 a=1+(C_{ii}/(4\nu_i))^2,\qquad
 H_0=\diag(a^{-1},a,a),\qquad
 K_0=\diag\nu-2\nu_i(1-a^{-1})\diag(1,-1,-1)
\]
with the active row first, by \eqref{e:pulse}.
The normalized entries of \eqref{e:four} become
$\diag(a^2,1,1)$, $\diag(1,a^2,a^2)$, $a$, $a^2K_0$.
These polynomials end at $k=2$. Every remaining term
is bounded with fixed derivatives by
\begin{equation}\label{e:few-active}
              C_{k_0,j}e^{-(\delta/2)t\max(1,2k/3-3)} .
\end{equation}
In the reflected region the normalized twist is
$-1/\zeta$ and the diagonal velocity is the same $b_*$.
By \eqref{e:extreme} the incident truncation rewritten
on the right differs from the right truncation only
in complete weights with $c_1k_0\le k'\le C_1k_0$.
Indeed $1+k$ and $1+k'$ are comparable by nonnegativity
and the fixed linear involution. Estimate these remaining
terms on the right by \eqref{e:few-active}. By the
divisor cancellation in Section~\ref{s:polynomials}
and Lemma~\ref{l:divisors}, the finite tables exclude
only finitely many rational $u$, also on the reflected
side by \eqref{e:map}.

Thus \eqref{e:one-polynomial} is positive at late times
and gives the metric and velocity estimates there.
After clearing denominators in the evolution and
constraint equations all terms through spatial degree
$2k_0$ cancel by the recurrence and the propagation
argument of Section~\ref{s:terminalrows}. The remaining
products each have a factor at degree $\ge c k_0$.
Coordinate changes and division cost $e^{Ct}$ for a
fixed $C$ independent of $k_0$, first differentiating
in the normalized representation. Consequently by taking
$k_0$ large we get residuals $O(e^{-Rt})$ for any
fixed $R$, also after replacing $\mathcal V_*$ by
$\gamma_*^{-1}\gamma_*'/2$.

\subsection{Correction from late slices}

The two approximate coframes
$\diag(l^{-1},l,l)\Theta$ agree in their first row
on the overlap. The remaining differences are multiples
of the first incident row with coefficients
$\operatorname{sgn}(f)l_{\rm right}B_j e^{(\nu'_j-1)t}$,
exponentially small. Interpolate on the overlap with
a smooth cutoff in $\zeta^2$, then orthonormalize for
$\gamma_*$. Spatial derivatives of the mixing matrix
enter brackets with one optical factor. Thus the bracket
and speed assertions in \eqref{e:flat-metric} hold.
The skew part of the time generator is exponentially
small since the leading generators are diagonal.
Rotate to Fermi transport with limiting rotation the
identity. The change is exponentially small with
all fixed derivatives.

Use \eqref{e:sym} augmented by $(\mathfrak h,2\mathfrak m)$
as in Section~\ref{s:doubling}, adding $-2\mathfrak m$
to the last equation. With $P=e^{\kappa t}D$ for
small $\kappa>0$ and $U$ the augmented fields, the
system has the form
\begin{equation}\label{e:flat-system}
 P'=(\kappa I-\cG(k))P,\qquad
 U'=e^{-\kappa t}\mathcal A(P)\partial U+
                      \mathcal Q(U,U)+\mathcal L U .
\end{equation}
The principal matrices are symmetric for a constant
inner product. The approximate fields are bounded
with positive order derivatives $e^{o(t)}$ and
exponentially small $P$. Their residuals and constraint
fields are $O(e^{-Rt})$ after reserving the fixed costs
in \eqref{e:one-polynomial}.

Solve backwards from the approximate fields at $t=S$
on balls expanding with $t$ at speed $Ce^{-\kappa t}$.
The total lateral margin is arbitrarily small for
large $T$. For the difference $v$, while its $H^4$
norm is small, symmetric energy gives
\[
 E=\sum_{j=0}^4e^{-jt/8}\|\partial^j v\|_2,\qquad
                          -E'\le C_0 E+C_R e^{-Rt}.
\]
A positive derivative on a background coefficient
multiplying a lower order difference gains at least
$e^{-t/8}$. Principal commutators at the same order
and coefficient differences multiplying an extra background
derivative gain $e^{-\kappa t}$. Pure difference terms
use unweighted $H^4$ for their lower factor. Thus $C_0$
can be fixed before the truncation by increasing $T$.
Choose $R>C_0+10$. This closes the estimate to $T$.
Induction gives
$\|\partial^j v\|_2\le C_j e^{-(R-2+2^{4-j})t}$ for
$j\ge5$. The top zeroth order coefficient has the
same fixed bound, the top commutator is small for
$t\ge T_j$, and lower terms use the preceding margin.
At order five the two third derivatives use
$H^1\subset L^4$. Continue over $[T,T_j]$ by finite
time estimates. Comparing two such solutions at the
earlier terminal slice and applying the order zero
estimate gives smooth convergence on finite interior
strips by interpolation. The convergence is uniform
under the indicated bounds, giving continuous dependence.

The geometric definitions propagate by a second symmetric
system. On a finite strip recover the metric from $D$,
which stays invertible by its ODE. The true brackets
agree with $c$ by the linear equation \eqref{e:bracket}.
Use a subscript $g$ for geometric values and set
$a=s-s_g$, $v=2(\mathfrak m_g-\mathfrak m)$,
$h_0=\mathfrak h_g-\mathfrak h$. In the following
identities $\simeq$ suppresses smooth linear combinations
of $a,Da,v,h_0$. By differentiating $b=\Div D$ and
using \eqref{e:sym}, $a'=v-3\cG(k)a$. The residual
$E$ in the last line of \eqref{e:R} is
$D_{(i}a_{j)}$ plus terms linear in $a$. Thus
\[
 h_0'\simeq-D_i v_i,\qquad
 v_j'\simeq-D_j h_0+2D_i E_{ij}-2D_j\tr E .
\]
Indeed the extra terms in \eqref{e:constraint-prop}
are the derivatives of the constraints in the $k$
direction $E$. Set $q_0=h_0+D_i a_i$,
$F_{ij}=D_i a_j-q_0\delta_{ij}$. Commuting two $D$'s gives
\[
             q_0'\simeq0,\qquad v_j'\simeq D_iF_{ij},
                         \qquad F_{ij}'\simeq D_i v_j .
\]
Together with $a$ this is symmetric with the same speed
bound, and all four fields vanish at $S$. This proves
the geometric identities on the strip and hence in
the limit $S\to\infty$. Invertibility there
follows from $|D_*^{-1}|\le Ce^{Ct}$ and the error
estimate with $R$ larger. Finally the homogeneous symmetric
constraint block has bounded backward energy growth,
so its $O(e^{-(R-2)t})$ bound forces it to vanish.
This proves \eqref{e:flat-metric}.

\begin{proof}[Proof of Theorem~\ref{t:flat-pulse}]
Fix a common large $T$ and take $0\le\lambda\le e^{-6T}$.
On $|t-T|<1$ the incident twist times $e^{2t}$ and
its fixed derivatives are exponentially small. To check
absence of local symmetry set
$\tau=\tfrac14\log\Re\II$ and
$A=\Re(\lambda_2/\lambda_3)$ for the two Weyl eigenvalues
of positive real part in decreasing real order.
By \eqref{e:flat-metric} and Gauss--Codazzi,
$\tau=h t+\tau_0(u)+O(e^{-ct})$, $A=u+O(e^{-ct})$
with $h=1+u+g$. The gradient of $\tau$ is timelike.
On its level sets let $J=e^{-2\tau}\gamma_\tau^{-1}$
for the induced metric. The third optical direction
is the slowest, giving
\[
 J=e^{-2gt+2(H+L)-2\tau_0}
               (\partial_X\otimes\partial_X+O(e^{-ct})).
\]
The change to a graph metric has relative size
$O(|D\tau|^2)$ since $\partial_t\tau$ is bounded below.
Set $B=\tfrac12\log J(\dd A,\dd A)$ and
$C=J(\dd A,\dd B)/J(\dd A,\dd A)$ intrinsically on
these levels. With $b=-g(\tau-\tau_0)/h-\tau_0$,
\[
        (A,B,C)=(u_*+X,Y+ZX+b,Z+\partial_X b)+O(e^{-ct})
\]
in $C^1$ at fixed $\tau$. The determinant in $X,Y,Z$
is $1+O(e^{-c't})$ since leading derivatives cost
only polynomials. A Killing field annihilates the four
independent scalars $\tau,A,B,C$, including at $\lambda=0$.

The integrable speed bound gives
$|x(t)-x_\infty|+|\dot x(t)|\le Ce^{-ct}$ almost
everywhere on causal curves. Leave a lateral margin
greater than this total displacement. Normal initial
timelike geodesics continue on each finite strip since
coordinate speeds and the log affine rate derivative
are bounded there. Their endpoint map is a uniform
limit of continuous maps within the displacement bound
of the identity. The fixed point theorem on a closed
ball centred at any desired endpoint, applied to
$x\mapsto x_\infty+x-\operatorname{end}(x)$, gives
the asserted observer. Proper time is finite since
$N\le Ce^{-(h-2)t}$.

The model in \eqref{e:flat-metric} has derivatives
$e^{o(t)}$, so its normalized Weyl spectrum can be
evaluated at $x_\infty$ to $O(e^{-ct})$ accuracy
also in the derivative along any such curve. If
$f(x_\infty)=0$ this is the incident Kasner state.
Otherwise the centre is
$t_e=-\tfrac12\log|f(x_\infty)|$ and the sign is that
of $w_0$. Lemma~\ref{l:read} gives exactly one passage
and the corresponding ending when $1<u<2$.
For absolutely continuous curves use the same strict
derivative signs almost everywhere in the crossing
windows. Since $w/w_0=1+O(|w_0|)$ and
$H=H|_{\lambda=0}+O(|w_0|)$, the phase
$\tanh v=1/(2u)$ in \eqref{e:ratio} gives
\eqref{e:flat-time} with
\[
 b(y,X)=\tfrac12\left(\log\frac{u+1}{u-1}
              +\operatorname{arctanh}\frac1{2u}\right)-H|_{\lambda=0}.
\]
For the indicated bumps $\psi\le e^{-2L_*^+}$,
giving the lower bound after decreasing $\lambda$.
Both tails have $|\II|\to\infty$.
All jets of $f$ vanish on the complement, giving
$t_e/\log(1/\dist(y,G^c))\to\infty$ at the boundary
by Taylor estimates of arbitrary order. Finally take
$\lambda\downarrow0$ in the continuous family on the
common initial slice.
\end{proof}
\section{A moving spike and the order of two passages}\label{s:circuits}

Two ordinary passages of opposite sign can exchange
their order across a spike. This gives a local way of
distinguishing the spike even on a slice where one sees
only ordinary passages on the boundary of a disk.
Count the positive and negative ordinary passages there,
interpolating along an edge of the unit square during
each passage. A circuit can visit all
four vertices in order. We show that such a circuit can
persist up to the singularity in vacuum while every
observer has a last Kasner state.

\begin{theorem}\label{t:moving-spike}
Fix an irrational $3/2<u_*<2$. In a small box $(Y,Z,X)$
there are vacuum solutions of arbitrarily high prescribed
finite regularity with incoming parameter $u=u_*+Y$.
Put $g=1/u$, $h=1+u+g$ and let
\[
 \mu=\begin{cases}e^{-1/Z}&Z>0,\\0&Z\le0.\end{cases}
 \qquad a=\tfrac14\mu X e^{2t},\qquad
 b=\frac{e^L\mu}{8(2-g)}e^{(2-g)t},
\]
where $L=L(Y)$ is smooth. There are smooth positive
$F,G$ with $|F-1|+|G-1|\lesssim\mu X^2$ such that in harmonic time, with
lapse $\sqrt{\det\gamma}$, the squared volume satisfies
\begin{equation}\label{e:moving-volume}
       e^{2ht}\det\gamma=
           \big((1+b^2G)^2+a^2F^2\big)(1+O(e^{-ct})).
\end{equation}
The relative error estimate holds also after a fixed
number of time differentiations of the error.

On each $Y$ disk and at every sufficiently late $t$,
the point $a=0$, $b=1$ exhibits the Gowdy spike of
Section~\ref{s:exit-models} with a linear incoming twist,
up to exponentially small error on bounded normalized
spacetime boxes. The boundary of any fixed small rectangle
$|X|\le X_0$, $|Z|\le Z_0$ sees, in order,
the Kasner regions with counts
\[
               (0,0),\ (1,0),\ (1,1),\ (0,1),\ (0,0)
\]
and the four intervening Bianchi II profiles. One can
also find such a circuit inside $|X|\le e^{-ct}$, $0<Z<C/t$.
Every causal curve tending to the singularity in the box
has a limiting label and a nonflat Kasner limit. The final
pair is the incident pair on $Z\le0$ and its second
ordinary successor on $Z>0$.
\end{theorem}

We first arrange a variable angle in the free data.
The vanishing of a third twist is an equation here,
even when the first twist is nearly linear in $X$.
We then use the two inversions of the Gowdy construction
\cite{RW,Lim} in the region where the two passages meet.

\subsection{The final integrable plane}

Use the rows of Section~\ref{s:flatpulse} with
$H=k=r=0$, $L_Y=(u+g)_Y/(u-g)$ and $L(0)=0$.
Thus, with $w=q_X$,
\[
 \alpha=\dd Y+q\dd Z,\qquad
 \beta=e^L\dd Z,\qquad \gamma_0=e^{-L}(\dd X+s\dd Z).
\]
The free momentum equation reduces to
\[
 s_X=\frac{g_Y}{u-g}q+
                    \left(\frac{2+u}{u-g}-1\right)q_Y .
\]
For $Z>0$ set
\[
 T=1/Z,\qquad v=\mu X^2/T^2,\qquad
 q=\mu X^2 Q(v,Y,T),\qquad s=\mu X^3 S(v,Y,T).
\]
We take $Q(0,Y,T)=1/2$. Writing $D=v\partial_v$, recover
$S$ by replacing $(s_X,q,q_Y)$ in the last equation by
$((3+2D)S,Q,Q_Y)$. Put
\[
 \begin{gathered}
 c_0=\frac2{2-g},\qquad A=\frac2{2-u},\qquad
 d=A/c_0,\qquad F=2(1+D)Q,\\
 H=c_0(1+2D)F/F^2,\qquad R=H^2F+2(D-1)H .
 \end{gathered}
\]
Here $H$ now denotes a coefficient of the reflected rows.
In particular $w=\mu XF$ and $R(0)=c_0(c_0-2)<0$.

The first reflected rows, in order, are
\begin{equation}\label{e:moving-first}
 \frac{e^Lw}{4}\phi,\qquad
 \frac{e^{-L}w}{4}\left(\dd X+s\dd Z+\frac Xv B\alpha\right),
 \qquad \frac4w\alpha,\qquad
 \phi=\dd Z-\frac H{\mu X^2}\alpha .
\end{equation}
The first two signed determinants and the positive row
of the second reflection are
\begin{equation}\label{e:moving-second}
 \begin{gathered}
 D_1=w/4,\qquad D_2=\frac{e^{2L}\mu^2 F^3 R}{256(1-g)},\\
 \alpha_2=e^{-L}D_2
             \left(\dd X+X m\dd Y+T^2 X n\dd Z\right).
 \end{gathered}
\end{equation}
For the coefficients write
\[
 K=\log|R/(1-g)|,\quad
 \cL=-\partial_T+(1+2/T)D,\qquad
 U=\cL-v(Q\partial_Y+2SD).
\]
Then
\begin{equation}\label{e:moving-coeff}
 \begin{aligned}
 B&=\frac A{F^2}\big[(1+U-vS)F+2vQ_Y F\big],\\
 J&=\frac{2}{(3-u)R}\big[(2U-1+vS)H-HUK\\
   &\hspace{37mm}{}-v(2H Q_Y+K_Y)+B(2HF+2DK-3)\big],\\
 m&=(B-HJ)/v,\qquad n=J+v(S+Qm).
 \end{aligned}
\end{equation}
To check the reflection use
$V=\partial_Z-q\partial_Y-s\partial_X$ and
$l=H/(\mu X^2)=c_0w_X/w^2$.
In \eqref{e:row-reflection} the first two corrections give
$XB/v=A(2q_Y/w+Vw/w^2)$ and
$W(\phi)=l^2 w+l_X=R/(\mu X^3)$.
In the next correction put $K_1=\log|W(\phi)/(1-g)|$.
The multiple of $\phi$ added inside the middle row
of \eqref{e:moving-first} is
\[
 \frac{2}{(3-u)W(\phi)}
  \left[2Vl-2lq_Y-\partial_Y K_1-lVK_1+
                    \frac{XB}{v}(2lw+\partial_X K_1)\right]=T^2XJ.
\]
Indeed $V/T^2$ acts on functions of $(v,Y,T)$ as $U$.
Since $B(0)=A$, $J(0)=d$, the quotient defining $m$ is
regular. The equation for $\alpha_2$ to be integrable is
\begin{equation}\label{e:moving-plane}
                 \cL m-n_Y+2(m Dn-n Dm)=0 .
\end{equation}

We solve by convergent power series in $v$, using
subscripts $j$ for coefficients. For $j\ge1$ the term
containing $Q_j$ in $m_{j-1}$ is
\begin{equation}\label{e:moving-ode}
 \frac{2 A u(u-2)(2u-1)}{(u-3)(u-1)^2}\,
 j(2j+1)(j+1)
 \big[-\partial_T-(2d-1-2/T)j+d-1\big]Q_j .
\end{equation}
For example, the terms from $Q_j$ in $F_j,H_j,K_j$ are
$2(j+1)Q_j$ times, respectively,
\[
     1,\qquad c_0(2j-1),\qquad
       \frac{c_0(4j-1)+2(j-1)(2j-1)}{c_0-2}.
\]
Substitution in \eqref{e:moving-coeff} gives
\eqref{e:moving-ode}. First solve
\eqref{e:moving-plane} at degree $j-1$ for $m_{j-1}$.
Its operator is $-\partial_T-(2d-1-2/T)(j-1)$.
All other terms use $n_i$ with $i\le j-1$ and $m_i$
with $i<j-1$, hence are known. Then solve
\eqref{e:moving-ode} with the lower terms subtracted.
Use zero initial values at a fixed large $T_0$ for both
equations. In particular $m_0=-(T-T_0)d_Y$.

Here are convergence details. Take a small complex disk
$|Y|<r<1$ and a narrow sector $|\arg(T-T_0)|<\epsilon$.
Continue the logarithm from its real value, using
$-R/(1-g)$ as argument. Use the norms
\[
 \|f\|_j=\sup |f|\big((r-|Y|)/|T|\big)^j .
\]
They multiply with addition of indices and
$\|\partial_Y f\|_{j+1}\le C(j+1)\|f\|_j$ by the Cauchy
estimate. Integration on the ray from $T_0$ for either
operator gains $C/j$ in $\|\cdot\|_j$ for $j\ge2$,
and for the second also at $j=1$. Indeed after reversing
both signs the real parts of the coefficients along the
ray are $\ge c j$, and $|T|$ increases. One $T$ derivative
costs back at most $Cj$.

For clarity let $P,M,N$ be majorant series in $z$ with
zero constant term and coefficients
\[
 (j+1)^4\|Q_j\|_j+(j+1)^3\|\partial_T Q_j\|_j,\qquad
                \|m_{j-1}\|_j,\qquad \|n_j\|_j .
\]
Coefficientwise, for a convergent series $\Phi$ with
nonnegative coefficients,
\[
 \begin{aligned}
 M&\preceq C\{z(1+N)+MN\},\\
 P&\preceq C M+(z+P^2)\Phi(P),\\
 N&\preceq (z+P+M)\Phi(P).
 \end{aligned}
\]
Indeed in the first line differentiation costs at most
$Cj$ and $m_0$ is bounded in norm one. In the second,
the factor in \eqref{e:moving-ode} and integration gain
four powers. The expressions in $B,J$ use at most four
derivatives $D,\partial_T,\partial_Y$ of $Q$, at most
one in $T$. Each $Y$ derivative occurs with a factor $v$,
including $vS$. Thus the norms of the products are
majorized by convergent series in $P$ and $z$, with
only a bounded number of explicit $z$ factors. Removing
\eqref{e:moving-ode} leaves at least two positive indices
or one explicit $z$. The last line follows directly from
$n$. Equivalently one may take $\Phi$ in all three lines
to depend also on $z$. Equality in these bounds has a
convergent solution by the implicit function theorem,
since the linear terms at zero are triangular in the
order $M,P,N$. This proves convergence for
$|vT|$ small on a smaller disk. On the real box the
corrections $Q-1/2,F-1,H-c_0,R-c_0(c_0-2)$ are
$O(vT)$, and $m=O(T)$. Differentiation on smaller
complex domains costs at most fixed powers of $T$ in
the original coordinates, retaining the factor $\mu$
in $q,s$. They therefore extend smoothly by zero to
$Z\le0$.

\subsection{A uniform approximation at the spike}

Use the single polynomial quotient \eqref{e:one-polynomial}
of order $2k_0$ on the incoming rows. Once $k_0$ is
chosen, shrink the $Y$ interval to avoid the finitely
many excluded rational angles as in Section~\ref{s:flatpulse}.
To describe the
three regions in which we estimate it, set
\[
 \Delta=(1+b^2)^2+a^2,\qquad
 E=\Delta/(1+b^2),\qquad
 C=-b\big((2-g)/g+a^2/(1+b^2)\big).
\]
Fix a small $\kappa>0$ below one tenth of all pair
contraction rates of the three Kasner states and then
$0<\delta\ll\kappa$. The differentiations used below are
$\partial_t$ and
\begin{equation}\label{e:moving-scales}
  W_i=w_i\partial_i,\qquad
  w_Y=w_Z=e^{-\kappa t},\qquad
  w_X=(e^{-2gt}+e^{-2\kappa t}X^2)^{1/2}.
\end{equation}
The estimates hold after any fixed number of these
differentiations. When
$\max(|a|,b^2)\ge e^{\delta t}/2$ we have $T\lesssim t$.
In the other region a polynomial in $T$ multiplying
$a$ or $b$ costs at most a polynomial in $t$ in their
upper bounds, by the factor $e^{-T}$.

\medskip\noindent\emph{Incoming rows.}
For $\max(|a|,b^2)\le 2e^{\delta t}$ use
$\Theta=e^{t\diag\nu}\theta$ with
$\theta=(\alpha,\beta,\gamma_0)^t$ and
$\nu=(1,-1-g,-1-u)$. To exponential accuracy the
orthonormal rows are
\begin{equation}\label{e:moving-frame}
          E^{-1/2}(\Theta_1+C\Theta_2),\qquad
          E^{1/2}\Theta_2,\qquad \Delta^{1/2}\Theta_3 .
\end{equation}
The model is obtained by freezing $g,L,\mu$, putting
$q=\mu X^2/2$, $s=0$. Indeed in the Gowdy metric of
Section~\ref{s:exit-models} take
$\tau=gt$, $x=g e^{-L}X$, $(y,z)=e^{L/2}(Y,Z)$.
Start the last two transformations with
\[
     P=(2u-1)\tau-L,\qquad Q=\mu e^{2L}/(8(2-g)).
\]
The inversion parameters are $b$ and $a/(1+b^2)$.
After the first transformation $Q=\mu e^L X/4$.
After the second, $P=(2u+1)\tau-L-\log E$ and
\[
 Q=\frac{\mu X^2}2
       \left(1-(2-g)\frac{b^2}{1+b^2}\right)
                         -\frac{e^{2L}\mu}{8g} e^{-2gt}.
\]
The volume ratio is $\Delta$ by \eqref{e:gowdy-polynomial}.
This gives \eqref{e:moving-frame} exactly for the model.

To verify the approximation, in principal coordinates
the only spatial factors that need be kept at full size
are
\[
 C_{11}=4a F,\qquad
 e^{L-gt}\partial_X C_{11}=8(2-g)b(1+2D)F .
\]
Here $C_{ij}=-\Theta_i\cdot\curl\Theta_j$.
One can replace $F$ by one in both factors at exponential
accuracy since $\mu\lesssim e^{-(2-g-\delta)t}$.
All other factors, including further optical derivatives,
are $O(e^{-c_1t})$ for $c_1$ fixed before $\delta$.
Indeed the three incoming optical fields are
$e^{-(2+u+g)t}\partial_Y$, $e^{-L-ut}V$ and
$e^{L-gt}\partial_X$. Another $X$ derivative of the
linear twist is zero. The mixed curls have the decaying
pair exponent, including time polynomials from $g_Y$.
These estimates hold under \eqref{e:moving-scales}
since $w_X|\partial_X a|\le C_1(b+e^{-\kappa t}|a|)$.

In the expansion of Section~\ref{s:polynomials} the two
retained factors have row weights $(2,0,0)$ and $(3,1,0)$.
Each contributes at least one to $\rho_1-2\rho_2-2\rho_3$,
which is bounded above by 15 as in \eqref{e:few-active}.
Each individual spatial factor contributes at least $-4$.
Thus at degree $2k$ at least $(2k-30)/9$ individual
factors are small, counting the second retained expression
as two factors. With only the retained expressions,
the principal expansion gives exactly the polynomials
of \eqref{e:four} for \eqref{e:moving-frame}. To see this,
scale the spatial derivatives of the frozen quadratic
profile by $\epsilon$ at a point. This replaces
$(a,b)$ by $(\epsilon a,\epsilon^2 b)$, as follows also
by translating and dilating the argument of $q$ and
removing its constant term by a shear. The exact metric
has the prescribed free term and the recursion is unique.
All other terms of the four normalized quantities are
$O_{k_0}(e^{-c_2 t\max(1,k-20)})$ at degree $2k$
for $\delta$ sufficiently small, by the factor count.
Conversion to the displayed rows and inversion cost
only $O(e^{C_2\delta t})$ since $\Delta,E\ge1$.

\medskip\noindent\emph{First reflected rows.}
For $|a|\ge\frac12\max(e^{\delta t},b^2)$ take
\eqref{e:moving-first} with rates $(1-g,1-u,-1)$.
Use the ordinary pulse of \eqref{e:flat-metric} at
positive speed $1-g$ with parameter
\[
       \zeta=(D_2/D_1)e^{2(1-g)t}
                     =-\frac{b^2}{a}\,\frac{F^2 R}{c_0(c_0-2)} .
\]
Here and below a pulse with bounded parameter on a
negative speed row uses the same formula with signed
speed. Indeed only the first self curl need now be kept.
The third is $O(1/|a|)$ and the small quantity for
differentiating in $X$ is
\[
           e^{-gt}/|X|\lesssim b/|a|\lesssim e^{-\delta t/2}.
\]
For detail, before attaching the time factors the first
two rows have the forms
\[
  O(\mu X)\dd Z+O(1/X)\alpha,\qquad
  O(\mu X)(\dd X+s\dd Z)+O(1)\alpha
\]
up to powers of $T$. The third is $4\alpha/w$.
All the coefficient bounds persist under
$X\partial_X,\partial_Y,\partial_Z$ up to powers of $T$.
Up to signs, the pairs $(3,1)$ and $(2,3)$ give the optical
fields $e^{L-gt}\partial_X$ and $e^{-L-ut}V$.
The pair $(1,2)$ has components of sizes
$\mu^2 X^2,\mu,\mu X$ times
$e^{-(u+g-2)t}$ up to powers of $T$.
In the mixed curls the only loss of $1/|X|$ is
in the pair $(1,3)$. In fact differentiation of
the $\alpha$ coefficient against $\alpha$ cancels,
and the self curl of $\alpha$ supplies $w$.
Thus the remaining curls and every positive optical
derivative of the retained curl are exponentially small.

\medskip\noindent\emph{Second reflected rows.}
For $b^2\ge\frac12\max(e^{\delta t},|a|)$ take
the rows of \eqref{e:moving-second} with rates
$(3-u-2g,1-2g,g-1)$. Retain the inverse pulse on
the third row, of parameter $-1/\zeta$.
The first self curl vanishes by \eqref{e:moving-plane}.
After dividing the three rows by $\mu^2,\mu,\mu^{-1}$
respectively they and their inverses cost only powers
of $T$, including ordinary derivatives. Indeed the last
two rows lie in the span of $\dd Y,\dd Z$.
The third is proportional to $X^2\phi$ with a smooth
nonzero factor. The second is proportional to
\[
       X^{-2}\big(\alpha+\mu X^2 J_1\phi\big),\qquad
       J_1=\frac{2(1-g)(2HF+2DK-3)}{(2-3g)R}.
\]
Both factors and their inverses cost at most powers of
$T$. Since $J_1(0)=1/c_0$, the apparent pole cancels
and the $\dd Y$ coefficient is $O(\mu)$ up to powers
of $T$. This also proves regularity at $X=0$.
Each pair of row divisors has product at most one.
The optical field from the last two rows is
$e^{L-gt}\partial_X$ up to sign. The other two have
exponentially small components with an extra $X$ in
the $X$ component by \eqref{e:moving-second}.
Consequently all omitted curls are exponentially small.
Differentiating the retained curl optically also gives
exponential smallness, since
$e^{-gt}|\partial_X(a/b^2)|\lesssim1/b$.

In both reflected regions \eqref{e:few-active} now
applies with a fixed positive decay exponent.
All comparisons of rows through a change of chamber
use \eqref{e:extreme} as in Section~\ref{s:flatpulse}.
Two reflections still preserve comparability of one
plus the spatial degree. Thus omitted or additional
complete weights in changing truncations are exponentially
small to an order increasing linearly in $k_0$. At
$X=0$ use continuity from $X\ne0$. This proves the three
metric approximations and, by the same calculation,
those for the mixed velocity. It gives
\eqref{e:moving-volume} also on the two reflected regions.
Indeed the pulse terms there, in units of the incident
squared volume, are $a^2F^2$ and $b^4 G^2$ with
$G=F^3 R/(c_0(c_0-2))$. The omitted $1+2b^2 G$ is
exponentially small relative to their sum.

\subsection{Passing to a vacuum metric}

As in the proof of \eqref{e:flat-metric}, the residuals
of the approximate metric and of its constraints are
$O(e^{-Rt})$ for any prescribed $R$ by taking $k_0$
large. Here $R$ denotes a decay rate. Indeed after
clearing denominators in each of the three regions,
each uncancelled product contains a factor of degree
at least $c k_0$. On the reflected regions the normalized
volume is bounded below, and on the first region it is
comparable to $\Delta$. Returning to coordinate entries
and taking a fixed number of ordinary derivatives cost
$e^{C t}$ with $C$ independent of $k_0$, using
\eqref{e:moving-scales} to estimate derivatives before
conversion. The same argument permits using the actual
time derivative of the approximate metric.

We give the energy details because the gradient across
the spike can grow exponentially. Write
$P_i{}^j=D_i{}^j/w_j$ for the optical frame in
\eqref{e:moving-scales}. In the approximate metric take
a Fermi frame. We claim that $P$ and the fields of
\eqref{e:flat-system} other than $P$ are bounded with
their weighted derivatives, by constants fixed before
the truncation if the starting time is sufficiently late.

First orthonormalize in each of the displayed local
frames, using the diagonal pulse factors in the last
two regions. The orthonormalization is an exponentially
small change. The pair estimates just proved bound $P$
on the reflected regions. In \eqref{e:moving-frame} the
third optical field is $e^{L-gt}\partial_X$. The first
two are $O(e^{-ut+C_3\delta t})$ there. The brackets,
velocity and skew generator of the frame have the
model values up to exponential errors. In fact their
formulas use only the normalized curls, optical derivatives
of the frame change and its time derivative. For
\eqref{e:moving-frame} the only unsuppressed spatial
derivative is $e^{L-gt}\partial_X a=2(2-g)b$, precisely
that in the frozen calculation. Its model fields are
bounded by \eqref{e:gowdy}, including differentiation by
$a\partial_a,b\partial_b,b\partial_a$, since the two
arguments of the rotations are $b,a/(1+b^2)$. This
gives the weighted derivative bounds as well. In the
reflected regions only the bounded pulse parameter
enters the model fields. The factors $D_i\log N$ obey
the same bounds by the volume formula and the specified
optical fields.

For the change to Fermi transport one also needs
bounded weighted derivatives of frame changes on overlaps.
Here are the estimates. Between the reflected regions
the two shears added in the second reflection have
normalized coefficients bounded, up to powers of $T$,
by $\mu e^{-(u+g-2)t}$ and $e^{-gt}/|X|$. This follows
from the multiples $T^2XJ$ and $\mu X^2J_1$ of $\phi$
above and $D_2/D_1=O(\mu/X)$. Between the incoming and
either reflected region $\mu$ is exponentially small,
so in computing the frame changes one can replace
$F,H,R$ by their values at zero and drop terms with
an extra exponential gain over fixed powers of $a,b$.
More explicitly, in the overlap with the first reflection,
before the bounded pulse factors the three rows are
\[
     a\Theta_2-(b/a)\Theta_1,\qquad
     a\Theta_3,\qquad \Theta_1/a
\]
up to exponentially small errors in \eqref{e:moving-frame}.
Write $\Theta_1=\sqrt E\,e_1-C e_2/\sqrt E$,
$\Theta_2=e_2/\sqrt E$, $\Theta_3=e_3/\sqrt\Delta$
with $e_i$ the rows in \eqref{e:moving-frame}.
In the first row the combination
$a+bC/a=a/(1+b^2)-(2-g)b^2/(ga)$ removes the large terms.
All coefficients have bounded weighted derivatives since
$b^2\lesssim |a|$ and $w_X/|X|$ is bounded.
In the overlap with the second reflection $b$ is large
and $|a|\lesssim b^2$. The first row is a bounded
multiple of $b^2\Theta_3$ to exponential accuracy, the
second of $b\Theta_2$, and the third a linear combination
of $\Theta_1/b$ and $a^2\Theta_2/b^2$ with coefficients
depending smoothly on $Y$. These statements follow from
\eqref{e:moving-second}, $X^2\phi$ and the formula for
$J_1$. The sum is bounded by metric comparison. To bound
its derivatives, each term separately costs at most
$O(b)$ times smooth functions of $a/b^2,1/b,Y$ on a
compact set. Differentiating the first argument with
$W_X$ gains $O(1/b+e^{-\kappa t})$, while the transverse
derivatives gain $e^{-\kappa t}$ up to time polynomials.
This proves the spatial bounds. Time derivatives follow
from the two bounded frame generators.

Along a fixed normal we can thus use at most three
successive charts, by the exponential rates of
$|a|,b^2,b^2/|a|$. Integrate the rotation to Fermi
transport from a fixed initial time. For spatial
derivatives the factors $w_i(t)/w_i(t')$ for $t'\le t$
are at most $e^{-\kappa(t-t')}$. Equivalently, in the
differentiated rotation equation each $W_i$ contributes
the diagonal term $\partial_t\log w_i\le-\kappa$ in
addition to the skew rotation. Induction and the overlap
estimates give the claim. One can hold the switching
times fixed when differentiating locally.

Now solve backwards as in \eqref{e:flat-system}.
The principal part becomes $\sum_j\cA_j(P)W_j$ and
$\kappa P$ becomes $-P\diag(\partial_t\log w_j)$.
The commutators of the weighted derivatives have bounded
coefficients with all the required derivatives, as do
$\partial_j w_j$. For the difference take the sum of
the squared $L^2$ norms of all spatial words in $W_j$
of length through $m$, with $m$ larger than the desired
regularity by at least four. While the unweighted
$H^m$ difference is small the square root $\cE$ satisfies
\[
                   -\cE'\le C_m\cE+C_R e^{-Rt}.
\]
Indeed the top terms integrate by symmetry, derivatives
on background fields are bounded as just shown, and
in products of differences the lower factor is bounded
in supremum by the unweighted norm. Take expanding balls
of speed $C e^{-\kappa t}$ as before. Conversion back to
unweighted $H^m$ costs at most $e^{C'_m t}$. Choosing
$R>C_m+C'_m+10$ closes the estimate uniformly in the
late terminal slice. The convergence, propagation of the
geometric identities and vanishing of the constraints
follow by the order zero estimates of
Section~\ref{s:flatpulse}. In those estimates the spatial
divergence of the principal coefficients is bounded by
the bounds for $W_j P$ and $\partial_j w_j$. This gives
the claimed vacuum solution on a smaller box.

\begin{proof}[Proof of Theorem~\ref{t:moving-spike}]
At $a=0,b=1$ the incoming description gives the stated
spike. On bounded normalized boxes the approximations
hold in fixed differentiability by
\eqref{e:moving-scales}. In particular $Z$ varies there
by $O(e^{-\kappa t})$, so the change in $\log\mu$
is exponentially small. On the incoming wing of this
model the first optical derivative of the twist is
nonzero. Thus the curvature test \eqref{e:curvature-test}
gives an excursion as in Section~\ref{s:disks}.

On the fixed rectangle the lower side stays in the
incident state and the upper side tends to the second
reflected state. On either vertical side the two
parameters $|a|$ and $b^2/|a|$ pass through one at
\[
                1/Z=2t+O(1),\qquad
                1/Z=2(1-g)t+O(1)
\]
respectively. The other pulse is exponentially far
from its peak at each crossing. The signs are $\sgn X$
and $-\sgn X$ by \eqref{e:moving-first} and
\eqref{e:moving-second}. Thus the two sides take
different routes between opposite vertices of the square.

In the disk use coordinates $r=a/b$, $z=\log b$ for
$Z>0$. Draw the rectangle
\[
              |r|\le e^{\delta t},\qquad |z|\le\delta t/2 .
\]
It has the asserted dimensions since
$r=2(2-g)e^{-L}e^{gt}X$ and $z=(2-g)t-1/Z+O(1)$.
On the lower side $b$ is exponentially small, and
the pulse is at $|a|=1$ with sign $\sgn X$.
On the upper side $b$ is exponentially large, and
the pulse is at $|a|=b^2$ up to exponentially small
relative error, with sign $-\sgn X$. These claims follow
from the two inversion parameters of
\eqref{e:moving-frame} or from the reflected formulas.
On the vertical sides $|a|$ dominates both $1$ and
$b^2$ by exponential factors. Starting at the middle
of the lower side and going first to the right gives
the indicated square. The starting time and box can
be chosen with the entire circuit initially in the
incident region.

The optical speed bound gives convergence of every
causal curve to within $O(e^{-\kappa t})$ of its
limiting label. For an endpoint on $Z=0$, any positive
$Z$ along the curve therefore has $\mu$ smaller than
every exponential in $t$. The incident state is final
there and on $Z<0$. For a positive limiting $Z$ the
ratio $|a|/b^2$ tends to zero exponentially, giving
the second reflected Kasner state. All these limits
are nonflat. In particular the distance of the moving
centre from $Z=0$ is of order $1/t$, much larger than
the optical displacement still available to an observer.
\end{proof}

\subsection{Four different final counts}

The two orders above give the same final count. We now
separate them at the ends of the interface. This lets one
read off the entire square even after passing to final
values.

\begin{proposition}\label{p:four-ends}
There are solutions as in Theorem~\ref{t:moving-spike}
near $X=0$, extending to a neighbourhood of a larger
closed rectangle in the disk $u=u_*$. Use $(X,Z)$ on the
disk. There are smooth curves $x_-(Z)<0<x_+(Z)$ such
that the final counts are
\[
\begin{array}{c|ccc}
  &X\le x_-(Z)&x_-(Z)<X<x_+(Z)&X\ge x_+(Z)\\ \hline
 Z>0 &(0,1)&(1,1)&(1,0)\\
 Z\le0 &(0,0)&(0,0)&(0,0).
\end{array}
\]
Thus there are two triple points on $Z=0$. At every
late time the boundary traverses the four ordinary
passages in the order of Theorem~\ref{t:moving-spike}.
Every causal curve ending in this neighbourhood still
has a nonflat Kasner limit.
\end{proposition}

The construction uses the freedom to suppress the
second twist away from the zero of the first. Its
support has to be propagated by a transport equation.
By bending the angle disk we make it cross the edge
of this support on each side.

\begin{proof}
Start two extensions at $X=\pm X_0$, working outwards
in $X$ for a short distance. Take
\[
 u=u_*+Y+\eta(X),\qquad \Delta_0=u-g,\qquad a_0=(2+u)/\Delta_0.
\]
Here $\eta$ vanishes initially and increases outwards
to a small constant. Take the coframe
\[
  e^{H_0}\omega,\quad e^L\dd Z,\quad e^{-H_0-L}\tau,\qquad
  \omega=\dd Y+q\dd Z,\quad \tau=\dd X+s\dd Z .
\]
The momentum equations of Section~\ref{s:flatpulse}
hold if
\begin{gather*}
 (H_0,L-\log(u/u_*))=
    \frac{\eta}{2(u^2+u+1)}\big(-(u^2+1),u^2\big),\\
 (\Delta_0 s)_X=qg_Y+\Delta_0(a_0-1)q_Y .
\end{gather*}
Indeed $a_0 H_{0X}+L_X=g_X/\Delta_0$ and
$a_0 H_{0Y}+L_Y=(u+g)_Y/\Delta_0$.

Work first on $Z>0$. Keep $w=q_X$, $l=c_0 w_X/w^2$,
$\phi=\dd Z-l\omega$, and put
\begin{gather*}
 q_1=q-1/l,\qquad E_1=q_{1X},\qquad
 U_1=\partial_Z-q\partial_Y-s\partial_X,\\
 A_1=A(2q_Y/w+U_1 w/w^2).
\end{gather*}
The first reflected rows are
\[
 f e^L\phi,\quad f e^{-H_0-L}(\tau+A_1\omega),\quad
  e^{H_0}\omega/f,\qquad f=e^{2H_0}w/4 .
\]
Since $W(\phi)=l^2 E_1$, the next determinant ratio is
$f_1=f^2 e^{2L}l^2 E_1/(4(1-g))$. We prescribe the
next positive row on $E_1\ne0$ to be proportional to
$\dd P$. Write
\[
 V=s+A_1/l,\qquad
 \cT=\partial_Z-q_1\partial_Y-V\partial_X,\qquad
 M=P_Y/P_X .
\]
The conditions are
\begin{equation}\label{e:second-support}
 \begin{aligned}
 \cT P&=0,\\
 \cT\log|E_1/(1-g)|
      &=-2q_{1Y}+\tfrac12 E_1\big((1+u)A_1+(3-u)M\big).
 \end{aligned}
\end{equation}
Indeed $\tau+A_1\omega+\delta_1\phi$ annihilates $\cT$
for all $\delta_1$. Its $\dd Y$ coefficient is $M$ if
$\delta_1=(A_1-M)/l$. Substituting this in the formula
for the multiple of $\phi$ following
\eqref{e:moving-coeff}, with $XB/v$ replaced by $A_1$,
gives \eqref{e:second-support} by
$l_X=l^2(E_1-w)$. The derivatives of the row scales
cancel in this formula.

Use new scaled unknowns in the extensions,
\[
 \begin{gathered}
 (q,w,q_1,E_1,s)=\mu(Q,W,B,E_0,S),\qquad I=E_0/(1-g),\\
 P=e^{-d_0 T}\Pi,\qquad d_0=d|_{\eta=0},\qquad
 \ep=\mu/T^2,\qquad v_0=V/T^2 .
 \end{gathered}
\]
The resulting system holds through the zeros of $I$.
\begin{align*}
 Q_X&=W,\qquad W_X=W^2/(c_0(Q-B)),\qquad B_X=E_0,\\
 (\Delta_0 S)_X&=Q g_Y+\Delta_0(a_0-1)Q_Y,\\
 v_0&=d\,\frac{W-W_T+\ep(2WQ_Y-QW_Y)}{W_X}
                                      -\ep(d-1)S,\\
 \Pi_X&=\big(d_0\Pi-\Pi_T-\ep B(\Pi_Y-Td_{0Y}\Pi)\big)/v_0,\\
 M&=(\Pi_Y-Td_{0Y}\Pi)/\Pi_X,\\
 I_X&=\frac{I-I_T-\ep B I_Y+2\ep I B_Y}{v_0}
   -\frac{I E_0}2\left(
        \frac{1+u}{Q-B}(1-\ep S/v_0)+(3-u)\ep M/v_0\right).
\end{align*}
In particular derivatives of $\eta$ do not enter.

At $X=\pm X_0$ use the data of the central solution.
For $\Pi$ the tangential condition on this surface is
\[
 \Pi_Y+(m/n)\Pi_T=(Td_{0Y}+d_0 m/n)\Pi,\qquad
                  \Pi|_{Y=0}=\pm X_0 .
\]
This follows by restricting the one-form in
\eqref{e:moving-second}. Here
$m/n=-(T-T_0)d_{0Y}/d_0+O(T^2 v)$ by the convergent
series.
Thus in $(Y,\log T)$ both coefficients of the transport
equation are bounded analytic functions on a uniform
complex neighbourhood for $T$ sufficiently large. The
characteristics give a bounded analytic solution for
small $|Y|$, bounded away from zero, with
$\Pi_T=O(1/T)$. Transport by $\cT$ continues $P$ locally
in the central solution since $v_0\sim d_0 X$. Its
differential stays proportional to the positive row
by integrability. Equivalently the flow preserves the
plane field and the initial surface is transverse to it.
The scaled transport for $\Pi$ gives uniform analyticity
there as well.

Change just the datum $I$ by multiplying by $\chi(Y)$,
zero for $Y\le-b_0$, one for $Y\ge-b_0/2$, positive
in between. Here $b_0>0$ is small. Use
\[
 \chi(Y)=\frac{b(Y+b_0)}{b(Y+b_0)+b(-b_0/2-Y)},\qquad
 b(y)=\begin{cases}e^{-1/y^4}&y>0,\\0& y\le0.\end{cases}
\]
These data have uniform Gevrey bounds of order $5/4$
in $Y,T$, by Cauchy estimates on disks of radius $cy$
for $b$ at $y>0$. All denominators in the scaled equations
are bounded away from zero at the initial data, including
$\Pi_X\sim\Pi/X$. This holds uniformly for
$0\le\eta\le 2b_0$ by continuity.

We detail local solvability since spatial derivatives
enter the transport coefficients. In the three groups
\[
             (Q,W,B),\qquad(\Delta_0 S,\Pi),\qquad I
\]
numbered $j=0,1,2$, each equation has scalar real
transport in $(Y,T)$, with coefficients and source
analytic in all the values and in first derivatives of
earlier groups. Analytic bounds are uniform, since
only $\ep M$ enters the last equation.
Use $x=|X|-X_0$ for time and restrict
the $(Y,T)$ domain by moving its boundaries inwards at
a speed above the transport speeds. With $\sigma=5/4$
take derivative bounds of order $n$ proportional to
\[
 L_{n,j}(R)=R^{-n} n!^\sigma(n+1)^{-p_j},\qquad
              p_j=6+(2-j)(\sigma-1).
\]
For $R$ in a fixed compact interval of positive radii,
the coefficients and sources then have bounds
$C(n+1)L_{n,j}$. Indeed each argument has this bound
by $2(\sigma-1)\le1$ and the spacing of the $p_j$.
For analytic composition put $N_n=(n+1)L_{n,j}$.
The binomial convolution on positive indices satisfies
$(N*N)_n=o(N_n)$, by the factor
$\binom ni^{1-\sigma}$ and summable powers at the ends.
The Taylor majorant $\sum_{k\ge1} C_0^k N^{*k}$ on
positive indices is therefore bounded by $C_1 N$ by
induction from its geometric recursion. Also, suppressing
$j$,
\[
     \sum_{i=1}^n\binom ni N_i L_{n-i+1}\le C n L_n .
\]
For $i\le n/2$ use $\binom ni\ge n$ against the extra
factor $(n-i+1)^\sigma$, and for $i>n/2$ sum the
powers of $n-i+2$.

Freeze the coefficients and source at the previous
iterate, starting with the initial data. With
$R=R_0 e^{-Kx}$, choose a common multiplier of $L_{n,j}$
strictly above the initial bounds. The commutator
estimate just proved and scalar transport preserve these
bounds for $K$ sufficiently large, by induction in
$n\ge1$, since $L_{n,j}'=Kn L_{n,j}$. Use
$R\ge R_0/2$ and take $x$ small enough to retain the
domain of the coefficients. Closeness in orders zero
and one follows by integrating the equations with the
bounds through order two. For differences use the
supremum of all derivatives divided by
$e^{K'x}L_{n,j}(R_0e^{-K'x}/2)$, with $K'>K$.
The source difference including the change in transport
is bounded by this weight times $C(n+1)$ times the
preceding difference norm. This follows by linearizing
the same composition estimate, using the spare radius
on the gradient multiplied by the difference of speeds.
The commutator has the same bound with the current
difference norm. Integration along characteristics
gains $1/(K'(n+1))$. Taking $K'$ large and the smaller
radius at least $R_0/4$ proves contraction, and the same
estimate gives uniqueness on the shrinking domains.
This gives a smooth solution, with uniform transverse
bounds on an interval independent of the rate of change
of $\eta$. For fixed smooth $\eta$, boundedness of all
other derivatives follows from the equations.

Make $\eta$ increase from zero to $2b_0$ within this
interval, with strictly positive outward derivative
near $\eta=b_0$. Initially leave it zero on an open
interval. Uniqueness gives agreement with the central
solution near $Y=0$ there. Thus we have smooth free
data near the entire disk $Y=-\eta(X)$, taking
$q=s=0$ on $Z\le0$. Along the characteristics of the
last equation the solution is
\[
                I=I_*\chi(Y_*),
\]
where $Y_*$ is the initial coordinate, $I_*$ has sign
$-\sgn X$ and $|I_*|$ is bounded away from zero.
Indeed initially $I=-X+o(1)$ before the cutoff and
the equation is multiplicative. Both factors have
bounded derivatives in $Y,T,X$, and $Y_*-Y=O(\ep)$
with derivatives since the $Y$ speed is $O(\ep)$
and the $T$ speed bounded. Hence $Y_*=-b_0$ cuts the
angle disk in the two indicated smooth graphs, flat
at $Z=0$ relative to the lines $\eta=b_0$. Continue
these graphs by the lines on $Z\le0$. For each
fixed derivative order $j$ and $\epsilon>0$,
$|\partial^j I|\lesssim |I|^{1-\epsilon}$ in the scaled
variables, using the cutoff formula.

We verify the vacuum correction in the added regions,
where $|X|$ is bounded below. Put
\[
              r=f e^{2t},\qquad r_1=f_1 e^{2(1-g)t}.
\]
For $Z>0$ we have $|f|\asymp\mu$, $|f_1|\asymp\mu |I|$.
On $|r|\le2$ the incident estimates of
Section~\ref{s:flatpulse} apply. On $|r|\ge1/2$,
$|r_1|\le2$ use the first reflected rows. The two
pulse parameters there are $-1/r,r_1$, with product
$O(e^{-2gt})$. Retain the larger in absolute value.
The smaller is exponentially small with any fixed
number of ordinary derivatives by the bounds on $I$
and $T\lesssim t$. Both have derivatives $e^{o(t)}$.
The remaining curls and optical fields decay
exponentially by the same pair estimates as for
\eqref{e:moving-first}, with the coefficients of
$\omega$ in the first two rows bounded by powers of
$T$.

On $|r_1|\ge1/2$ also $|I|\gtrsim e^{-C t}$, so
logarithmic derivatives of $I$ cost $e^{o(t)}$.
Write $\omega_1=\dd Y+q_1\dd Z$. The second reflected
rows, up to factors bounded above and away from zero,
have the forms
\[
 \mu^2 I\big(\dd X+M\dd Y+(V+q_1 M)\dd Z\big),\qquad
 \mu I\dd Z+B_1\omega_1,\qquad (\mu I)^{-1}\omega_1 .
\]
Here $B_1$, the factors and their ordinary derivatives
cost $e^{o(t)}$. Indeed the middle row is
$f_1 e^{H_0}(\omega+J_2\phi)/f$, where
\[
 J_2=\frac{2(1-g)}{2-3g}
        \frac{2l E_1+\partial_X\log|E_1/(1-g)|}{l^2 E_1}.
\]
Use $\phi=-l\omega_1$ and $W(\omega_1)=E_1$.
Thus all mixed curls and optical fields decay
exponentially. The first self curl is zero by
\eqref{e:second-support}, leaving only the inverse
pulse $-1/r_1$. In changing frames the coefficients
added along the old positive row before time scaling
cost $e^{o(t)}$. For the second change this uses
$f_1\delta_1$ and $f_1 J_2/f^2$ up to bounded factors.
After time scaling both decay exponentially.
These are the estimates needed for
\eqref{e:few-active} and the correction above.
In the extensions $w_X$ of \eqref{e:moving-scales}
is comparable to $e^{-\kappa t}$, and the switch
between the two pulse parameters of the first reflection
is made at most once on a normal. The continuity
and energy arguments therefore apply on a smaller
neighbourhood of the disk.

Where nonzero in the extensions, $f,f_1$ have signs
$\sgn X,-\sgn X$. For a positive limiting $Z$ and
$I=0$ at the endpoint, $I$ along a causal curve is
smaller than any exponential by flatness and the
optical speed bound. Thus the first successor is final
there, and the second where $I\ne0$. On $Z=0$ the
same flatness argument applies to $\mu$. This proves
the asserted final values. Take the vertical sides
where $\eta=2b_0$. Each crosses just the first pulse,
since $\partial_T\log|f|$ is close to $-1$ for large
$T$ by the initial data and the short extension.
On the upper side, at fixed positive $Z$, the peaks
approach the two graphs from inside. Near either graph
the divergent logarithmic derivative of the cutoff
makes $|r_1|$ strictly monotone on its positive side.
The rest of the boundary away from these four
passages tends locally to the indicated Kasner states.
\end{proof}

\section{Two independent periods on a closed angle surface}
\label{s:compact-circuit}

Can the order of the passages be used on a whole surface,
without choosing a boundary on which to observe them?
There is a natural test at the golden ratio
$\varphi=(1+\sqrt5)/2$. A path through an ordinary
transition there comes back to the same ordered Kasner
angle. Give it increment $(1,0)$ or $(0,1)$ according to
the twist, with the opposite increment on going backwards.
On a torus two independent periods force the resulting
map of tori to have nonzero degree. In particular the
ordinary transitions alone, whose image is a graph,
cannot fill the torus.

\begin{theorem}\label{t:compact-circuit}
Let $\Lambda_0=\{(i,j)\in\ZZ^2:i+j\text{ even}\}$.
There is a vacuum solution of any prescribed high
finite regularity in a neighbourhood of a two-torus
of labels, up to the singularity. It has no nonzero
Killing field on this neighbourhood. In harmonic time
it has the following properties.
\begin{enumerate}
\item The torus is a common level $u=\varphi$ of the
local incident angles. These are submersions with changes
of parameter given by iterates of $F(u)=1/(u-1)$.
On the torus there are fixed generating circuits with
periods $(1,1)$ and $(-1,1)$. At every sufficiently
late time each of the two crossings on either circuit
has an ordinary Bianchi II profile with exponentially
small error.
\item The count map away from disjoint disks about the
junctions extends to a map to $\RR^2/\Lambda_0$ of degree
one. Around each disk it winds once around a unit square.
Each disk contains a moving spike as in
Theorem~\ref{t:moving-spike}.
\item Every causal curve tending to the singularity
in a smaller neighbourhood has a nonflat Kasner limit.
The final counts on the universal cover of the torus
take every value in $\ZZ^2$, with the same two periods.
\end{enumerate}
\end{theorem}

Here the origins for the counts are local. An integer
pair is assigned to a Kasner region and transported by
the two increments. We interpolate along the edge during
a pulse, using a continuous function of the absolute
pulse parameter, zero up to $1/2$ and one from $2$
onwards. The periods describe a spatial comparison.
In particular one can start the spacetime on a late
slice where many of the regions are already close to
their final states. On a double cover one obtains
periods $(2,0)$ and $(0,2)$.

\subsection{Joining free data across a surface}

We give the two extension arguments used in the proof.
In volume coordinates write
\[
   \theta=(\alpha,\beta,\gamma_0)^t,\qquad
   \nu=pv,\qquad v=(1,-1-g,-1-u),\qquad h=1+u+g.
\]
Choose row signs for positive determinant $D$.
It is convenient to prescribe the normalized coframe
$\hat\theta_i=e^{\lambda v_i/h}\theta_i$ with
$\lambda=\log(D/p)$. Its determinant is $p$.
This is a free time translation, preserving momentum
even for variable $\lambda$ by the null identity.
It commutes with reflection if the same translation
in time units $\lambda/(ph)$ is used on both sides,
by \eqref{e:row-reflection}. Thus the normalized
reflected coframe is independent of $\lambda$.
We may restore $\lambda$ after solving the free equations.

For normalized rows take their volume as $m$, determining
the positive density $p$ relative to the chosen coordinate
volume. Suppress the hats. Put
$\mu_i=h+v_i$, $\Delta_0=u-g$ and $a_0=(2+u)/\Delta_0$.
In the dual frame $e_i$ the free momentum is
\begin{equation}\label{e:surface-momentum}
 e_i\mu_i+\sum_{j\ne i}(\mu_i-\mu_j)
                          \dd\theta_j(e_i,e_j)=0 .
\end{equation}
Indeed the free second fundamental form has eigenvalues
$v_i$ in this normalization. Throughout the extensions,
the angle $u$ is prescribed near a piece of the surface
$S=\{u=\varphi\}$, with $\dd u\ne0$.

\medskip\noindent\emph{A band across a single transition.}
Let the band in $S$ have a central arc separating the
incident and reflected regions. At its two ends suppose
we have free data on neighbourhoods in three dimensions.
Require $B=\alpha\times\beta$ transverse to $S$ with
the same sign of $Bu$ at both ends. On one side of
the interface the twist $f=W(\alpha)/(4p)$ is zero,
on the other it has a prescribed strict sign and the
next positive row is integrable. The interface is smooth
and cuts $S$ transversely in the central arc. In a
smooth defining coordinate $z>0$ on the latter side
suppose
\begin{equation}\label{e:band-flat}
 \begin{gathered}
 |f|\le C e^{-c/z},\qquad B\log|f|=O(1),\\
 \partial^j\log|f|,\quad\partial^j(B\log|f|)
                       =O_j(z^{-C_j})\qquad(j\ge1).
 \end{gathered}
\end{equation}
The cross product here and below can use $m$. In
that volume \eqref{e:row-reflection} uses speed $v$
and gives exactly the same rows and determinant ratio,
since the curls, cross products and speeds scale alike.
We can extend through the whole band, retaining the
conditions. Also we can choose any homotopy of the
restricted pair $\alpha,\beta$ between the ends
through bases of the same orientation.

To see this take $x=\pm(u-\varphi)$ with $Bx>0$.
At the ends use $\partial_x=B/(Bx)$ and extend
this choice across the band, subject to
$\partial_x x=1$. Use the resulting flow coordinates.
Take one-forms $\omega,\sigma$ on $S$, constant in
$x$, given by the chosen interpolation of the
restricted pair. Write
\[
 \begin{aligned}
 \omega_0&=\omega+q\sigma,\qquad
 \alpha=e^H\omega_0,\qquad \beta=e^L(\sigma+k\omega_0),\\
 \gamma_0&=e^R(\dd x+r\omega+s\sigma),\qquad
                    U=H+L+R.
 \end{aligned}
\]
Thus $H,L,k,q$ vanish on $S$. Prescribe $H,k,U$
smoothly, retaining the given functions near the ends.
With $w=q_x$ the first reflection has parameter
$f=e^{2H-U}w/4$ and positive row proportional to
$w\sigma-\ell\omega_0$ where
\begin{equation}\label{e:band-transport}
 \begin{aligned}
 q_x&=w,\\
 w_x&=w\big(U_x+(1-g/2)\ell-(1+g/2)kw\big),\\
 \ell_x&=\ell\big(U_x-g\ell/2-(1+g/2)kw\big).
 \end{aligned}
\end{equation}
Indeed the second equation defines $\ell$ by
\eqref{e:row-reflection} where $w\ne0$. The last
expresses $w\ell_x-\ell w_x+w\ell^2=0$, precisely
integrability since the two forms have no $\dd x$
component. The bounded logarithmic derivative along
$B$ implies that in the end data the interface is
preserved by this flow.

Prescribe $w$ at $x=0$ by interpolation with a
fixed signed multiple of $\exp(-1/z^2)$ on $z>0$,
extended by zero. One may use nonnegative cutoffs
satisfying the derivative bounds of \eqref{e:flat-twist}
for both weights, constant over the central part of
the band. Interpolate $\ell$ there on $z>0$ as a
bounded function with derivatives of polynomial growth
in $1/z$, possible by \eqref{e:band-flat}. The equations
give a common interval of existence. The ratio
$w(x)/w(0)$ is bounded above and away from zero there,
with derivatives growing at most polynomially in $1/z$.
This follows by differentiating the ODE on a bounded
range of its arguments. Hence $w,q$ extend smoothly by
zero and $f$ has \eqref{e:flat-twist}. For the
logarithmic derivative bounds on the interpolated datum
one can use end cutoffs which are normalized pairs of
exponentials of negative inverse powers, as for $\chi$
above. Where a cutoff is smaller than
$\exp(-z^{-K})$ for $K$ large, its positive order
derivatives are negligible compared with the other
summand, by \eqref{e:band-flat}. Else its logarithmic
derivatives cost powers of $1/z$.

The third equation of \eqref{e:surface-momentum} gives
$L_x=g_x/\Delta_0-a_0 H_x+(a_0-1)kw$. For $r,s$
the other two give an affine linear ODE with left
sides $(1+kq)r_x-k s_x$ and $s_x-q r_x$, as in
Section~\ref{s:flatpulse}. Indeed the first two dual
vectors have fixed projections to $S$ and vertical
components affine in $r,s$. The derivatives of $r,s$
enter only in $\dd\gamma_0(e_i,e_3)$. Thus arbitrary
smooth initial values may be interpolated, and
uniqueness gives agreement at both ends.

\medskip\noindent\emph{A region with integrable positive row.}
Suppose now that we have normalized free data near
the boundary of a closed disk in $S$, with $\alpha$
integrable and $\alpha|_S\ne0$ on this collar.
We claim that they extend over a neighbourhood of
the disk with $\alpha$ integrable whenever the loop
of frames on its boundary is null homotopic. Here
use an oriented trivialization extending across the disk.

First suppose we have extended the frames on $S$
with $\omega=\alpha|_S$ nowhere zero. Use $x=u-\varphi$,
choosing $\partial_x$ in $\ker\alpha$ along the surface
and throughout the given collar, possible since
$\omega\ne0$. Extend it to flow coordinates as before.
Complete $\omega$ by $\sigma$ on $S$, with dual fields
$Y,T$, all constant in $x$. We use
\[
 \alpha=e^H\omega,\qquad
 \beta=a\sigma+b\dd x+q\omega,\qquad
 \gamma_0=c\sigma+d\dd x+r\omega .
\]
The given $\alpha$ already has this form on the collar
by integrability. Choose $H,b,d$ smoothly with their
prescribed traces and collar germs. Put $J=ad-bc$ and
$K=TH+\dd\omega(T,Y)$. Then
\[
 Je_2=d\,T-c\partial_x,\quad Je_3=-b\,T+a\partial_x,\quad
                    e^H e_1=Y-qe_2-re_3 .
\]
The last two components of \eqref{e:surface-momentum}
give linear ODEs,
\[
 \begin{aligned}
 \Delta_0(c_x-Td)&=-c+(\mu_2-\mu_1)(dK-cH_x),\\
 \Delta_0(a_x-Tb)&=ag_x+(\mu_3-\mu_1)(-bK+aH_x).
 \end{aligned}
\]
In the first component the derivatives still to be
found occur only as
$(\mu_1-\mu_2)e_2q+(\mu_1-\mu_3)e_3r$.
The coefficient vector of $(q_x,r_x)$ is nonzero
since $J\ne0$. Prescribe the perpendicular component
of $(q,r)$ with its given values. This leaves a
scalar transport equation for the other component,
with smooth coefficients. Thus one obtains a solution
for small $|x|$, agreeing on a smaller collar by local
uniqueness. The same argument works with finitely
many holes in the disk.

To arrange the extension of the frames, consider
the winding numbers of the two nonzero pairs
\[
               \omega,\qquad (a,c)=(\beta(T),\gamma_0(T))
\]
in a fixed trivialization on $S$, taking $T$ along the
positively rotated dual of $\omega$. These are the only
two winding conditions while $\omega\ne0$. Indeed we
may shear the normal into $\ker\alpha$ and vary the
remaining column $(b,d)$ in an open half plane while
the coefficients $q,r$ are unrestricted. The
class of the frame in $\pi_1 SO(3)$ is the sum of the
two windings modulo two, by the two plane rotations.
Consequently the two integers have the same parity.

We can insert a small disk with boundary windings
$(i,j)$ for any $i,j\in\{-1,1\}$. Use
\[
 \begin{gathered}
 u=\varphi+Y+\eta(X)+\zeta(Z),\qquad
 \alpha=e^{H_0}\dd Y,\quad \beta=e^L\dd Z,\quad
                   \gamma_0=e^{-H_0-L}\dd X,\\
 A_1(u)=-u/(u^2-1),\qquad A_2(u)=1/(u(u^2-1)),\\
 H_0=(\eta A_1'+\zeta A_2')/a_0',\qquad
 L=\log(u/\varphi)+\eta A_1+\zeta A_2-a_0H_0 .
 \end{gathered}
\]
The primes differentiate in $u$. The submersion $u$
allows this choice of coordinates. These rows satisfy
\eqref{e:surface-momentum}, since $a_0\dd H_0+\dd L$
equals $\dd\log u+A_1\dd\eta+A_2\dd\zeta$.
Take $\eta=X^2$, $\zeta=i Z^2$. Then $\alpha|_S$ has
a single zero of index $i$. The pair $(a,c)$ winds
$i$ or $-i$ times, according to the orientation of
the pair $\beta,\gamma_0$ restricted to $S$ there.
Reversing the first two rows switches this choice.
Write the boundary windings as a finite sum of these
pairs and insert disjoint disks. Both maps to the circle
now extend on the complement. For example divide out
products of angular factors about the holes and extend
the resulting real phases from the collars. All remaining
choices are scalars or positive lengths. This proves
the claim by the preceding transport construction.

\subsection{The junctions and their signs}

Work in a plane with coordinates $\xi_1,\xi_2$ on $S$.
Use the unit square lattice, writing $(i,j)$ for the
cell with lower left corner $(i,j)$, and giving this
cell count $(i,j)$. Its two outgoing edges separate
it from $(i+1,j)$ and $(i,j+1)$, with signs $+$ and
$-$ respectively. Use the quotient by $\Lambda_0$,
so that there are two cells and two vertices.

For the transverse coordinate $y$ with $S=\{y=0\}$
and for $n=i+j$ use near this cell
\begin{equation}\label{e:compact-angles}
 L_*(u_n)=(-\varphi^2)^n(\varphi^2)^{-\xi_1-\xi_2}y,
 \qquad L_*(u)=\frac{u-\varphi}{u+1/\varphi}.
\end{equation}
Only bounded differences $n-\xi_1-\xi_2$ occur.
Since $L_*(F(u))=-\varphi^2 L_*(u)$, we have
$u_{n+1}=F(u_n)$ on overlaps, and translating a
cell by a period leaves its local function unchanged
in the translated coordinates. This gives a single
transverse coordinate with all the required local
readings. In particular the sign of the derivative
of $F$ is accounted for.

Place a copy of Proposition~\ref{p:four-ends} around
each vertex. Its lower, right, upper and left regions
are respectively the southwest, southeast, northeast
and northwest cells there. Use $u_n$ of the southwest
cell as incident angle, writing
$Y=u_n-\varphi-\eta(X)$ in the copy. The transverse
derivative in \eqref{e:compact-angles} is nonzero, so
this is a coordinate change. Let $\epsilon$ be the
orientation of $(Y,Z,X)$ in the common spatial
orientation. Take $\mu=\epsilon e^{-1/Z}$ for $Z>0$.
This gives positive first twist on the right in the
common orientation. For negative $\mu$ the
series uses negative $v$, the scaled equations use
negative $\ep$, and the estimates use absolute values.
Both passage signs reverse in the local orientation.
The spike centre is at $a=0$, $|b|=1$.

We need the slow directions at the two ends of a
connecting band to cross the surface with matching
signs. Near each first passage take the lateral cut
in $\eta>5b_0/4$ with $\sgn\eta'=\epsilon$, the
derivative taken in $X$ at both ends. This is possible
by turning $\eta$ after it first reaches $3b_0/2$,
if necessary. Keep it between $5b_0/4$ and $2b_0$
thereafter. The estimates for the extensions are
independent of the derivatives of $\eta$ in choosing
the interval, and the change stays in $I=0$ on
the disk.

On $Z<0$ bend the angle also near the bottom cut,
using $u_n=\varphi+Y+\eta(X)+\zeta(Z)$ with $\zeta$
zero near $Z=0$ and $\zeta'\ne0$ at the cut. Use the
diagonal coframe just constructed for arbitrary
$\eta,\zeta$. At $\zeta=0$ it agrees with the earlier
one. The positive form on the bottom cut now restricts
to a nonzero form on $S$. The same is true on each
of the other portions of the cuts inside final regions.
For the first successor use $\phi=\dd Z-l\omega$
of the moving spike. The coefficient $1-lq$ of
$\dd Z$ stays positive by the short extension,
since initially it is close to $1-c_0/2$. For the second
use the coefficient $1-\eta'M$ of $\dd X$ on $S$
in the integrable form with $\dd X$ coefficient one
before restriction. It is positive. In the centre
$\eta'=0$, and where $I\ne0$ in the extensions
$\eta'$ has the sign of $X$ or vanishes, while $M$ has sign
$-\sgn X$ for large $T$ by the formula for $\Pi_X$
and $d_{0Y}>0$.

Use positive frame orientations, multiplying all
three rows initially by $\epsilon$ and after each
reflection by the sign of its determinant ratio.
On a lateral cut the old slow field $B$ is a positive
multiple of $\epsilon\partial_X$, so $Bu_n>0$.
On the upper cut near either passage the slow field
of the first successor is a positive multiple of
$\epsilon l\cT$. Indeed in the local orientation the
cross product of its first two rows is
$f^2 e^{-H_0}l\cT$, by \eqref{e:second-support}
and the preceding formulas. Since $\epsilon l>0$
and $\cT u_n=-q_1-\eta'V<0$ there for large $T$,
this field applied to $u_{n+1}=F(u_n)$ is positive
as well. Thus each pair of ends uses the same
orientation of the restricted incident basis.
Both kinds of ends satisfy \eqref{e:band-flat}.
On the lateral cuts use $z=Z$, $f=\mu$ times a
factor bounded away from zero with bounded $X,Y,T$
derivatives. On the upper cuts take $z=Y_*+b_0$.
The logarithmic derivative along $\cT$ is bounded by
the multiplicative equation for $I$, and all other
bounds follow from the cutoff. Normalizing the rows
there changes these estimates only by smooth nonzero
factors, since the incident determinant on each cut
is bounded away from zero.

Round the cuts within the final regions and connect
successive ends by disjoint narrow bands along the
lattice edges. The arcs separating adjacent regions
can be continued smoothly within the bands, giving
the coordinate $z$ used above. We are left with a
disk to fill in each cell. The band construction gives
the data of the lower cell. On the higher side use
their reflection where $f\ne0$. There the new positive
form restricts to a nonzero form on $S$ since it and
the incident one span the old first two rows. Use
these higher data for the filling only in collars
strictly inside the higher region. On these collars
the determinant is bounded away from zero. In the
lower region one uses the incident data up to the
collar. In particular the disk boundaries used for
the filling all have nonvanishing restricted positive
form.

The oriented rows agree at the ends without any
further sign choices. Indeed the upper region of a
junction uses the sign of the second determinant
relative to the first incident one, constant across
$X=0$. It remains to check the classes of the two
boundary frames in $\pi_1 SO(3)=\ZZ/2$. A full turn
of the interpolating basis in one band changes the
class on its incident side by one, since the third
row has nonzero normal component in the flow coordinates.
It changes the class on the other side by one as well.
We show that the two classes are equal.

Use a fixed trivialization of the ambient tangent
bundle and the orthonormal frame
\[
 (\widehat A,\widehat B\times\widehat A,\widehat B),
       \qquad A=D\alpha,\quad B=\alpha\times\beta,
\]
where hats here mean unit vectors. For positive frames
this is ordinary orthonormalization. Across a reflection
there is a continuous choice of rotation from this
frame to its successor. First rotate $\widehat A$ to
$\widehat{A'}$ about $B$, then $\widehat B$ to
$\widehat{B'}$ about $A'$, using
angles in $[0,\pi]$. This works by
\eqref{e:signed-adjacent}, and is unaffected by
multiplying all rows by $-1$. In particular, along the
higher side of a band one can deform the boundary frame
to the old frame there and then slide to the lower
side. The end paths of this homotopy first undo the
rotation at the higher end and then follow the old
frame along a short cut. These paths are unchanged by
adding a full turn inside the band, proving the assertion
about the two changes.

Apply this homotopy to the higher sides of all the
bands. In the sum of the classes the band paths
now cancel in pairs, leaving a loop around each
junction, using the short cuts and rotations just
described. Both loops are null homotopic. Indeed
on the entire upper arc one may undo the second
rotation continuously, then undo the first on the
whole arc above $Z=0$ between the two first passages.
The end rotations cancel and one is left with the
initial frame, which extends through the junction.
The only possible degeneracy in this argument is
at $X=0$ on the upper arc. There the first reflected
$A',B'$ remain nonzero and continuous. They are
proportional to $f^2\phi$ and $f^2 l\cT$, respectively,
by smooth nonvanishing factors. Indeed $f^2 l$ is
nonzero there by \eqref{e:moving-first}, and both
$q_1=q-1/l$ and $V=s+(XB/v)/l$ extend smoothly
there by \eqref{e:moving-coeff}. The second
frame is regular by \eqref{e:moving-second} and the
formula for $J_1$. The rotation formulas still apply
at a straight angle by continuity. This proves the
equality of the two classes. Add one turn if needed,
and fill both disks.

The scalar $\lambda$ in the normalization is extended
first on each band from its end data. For the filling
use its prescribed values on the collar, including
those obtained after reflection on the higher side.
It is just a smooth scalar to extend in the disk.
All comparisons have therefore been made with the
same time origin. For the harmonic volume choose a
smooth positive volume form agreeing with the local
coordinate volumes on the junctions. It can be chosen
so that all incident $p$ lie in a fixed positive
compact interval. Indeed the adjacent positive
densities $m$ differ by the factor $1-g$ and at
most two reflections are used in any comparison.
Interpolate the incident volumes by a partition of
unity off the junctions. In one filling reserve an
extra small disk for the data at $\lambda=0$ of
Theorem~\ref{t:flat-pulse}, taking its coordinate
volume there and writing $u=\varphi+X$. Here
$\lambda$ refers to the amplitude in that theorem.
The restricted positive form is nonzero on the whole
disk, so this introduces zero boundary windings.

\subsection{A vacuum solution near the torus}

\begin{proof}[Proof of Theorem~\ref{t:compact-circuit}]
Use the construction of Section~\ref{s:circuits} on
the junctions, keeping the prescribed bends. On the
bands use Section~\ref{s:flatpulse}, and in the
interiors the same construction with $f=0$. We
describe the uniformity and agreement of these solutions.

Use coordinates in which the harmonic volume has
density one, allowing smooth positive $p,D$ on the
incident rows. In
\eqref{e:flat-metric} multiply the rates by $p$ and
use $f=W(\alpha)/(4p)$ and $\zeta=f e^{2pt}$.
The retained curl on the incident side is $4p\zeta$.
The proof is unchanged since differentiating the
exponents costs only time polynomials and the pair
exponents remain strictly negative. The rates of
exponential accuracy in the normalized estimates can
therefore be fixed using just the ranges of $p,u$.
On $Z<0$ in the junctions the added bend has $f=0$.
Choose the truncation for the desired regularity
and a large residual exponent, then narrow the
transverse neighbourhood throughout to avoid the
finite rational divisors. The construction takes
place in finitely many charts, and one may take
the initial time sufficiently large after fixing all
the coefficient bounds.

On overlaps the principal approximations agree to
order $O(e^{-Rt})$ for any preassigned $R$ with a
sufficient truncation. This is immediate for the
same incident data. For a change of rows it follows
from \eqref{e:extreme} and \eqref{e:few-active},
since the reflection used to change the incident
data has parameter bounded away from zero before
time scaling. For the upper region of a junction
one can use both reflections together even at
$X=0$, by the second reflected estimate of
Section~\ref{s:circuits}. Thus the corresponding
exact metrics and velocities differ by $O(e^{-Rt})$,
also in coordinates with a fixed number of derivatives,
allowing fixed exponential costs before choosing the
residual exponent.

For clarity this accuracy gives equality on smaller
overlaps. All overlaps can be taken in regions where
the leading description is Kasner or a single ordinary
pulse. Use the same leading orthonormal rows for both
metrics there, with the interpolation of
Section~\ref{s:flatpulse} when there is a pulse.
Orthonormalize for each metric. The skew generators
are exponentially small with fixed derivatives and
differ by $O(e^{-Rt})$, reserving the fixed conversion
costs. Integrate to Fermi frames with limiting rotation
the identity. Their augmented fields in
\eqref{e:flat-system} now differ by $O(e^{-Rt})$ as
well. The backward order zero energy estimate of that
section on expanding balls bounds the difference at
$t$ by $C e^{C_0(s-t)-Rs}$ for arbitrarily large $s$.
Here the zeroth order bound is fixed before $R$, and
the first derivatives of background fields cost
$e^{o(t)}$ with the factor $e^{-\kappa t}$.
Taking $s\to\infty$ gives equality. By finite covering
and the exponentially small remaining coordinate
displacement these solutions give one vacuum metric
on a neighbourhood of $S$ for all sufficiently late
times.

In the plane of the lattice join one cell centre
to the next horizontally, then vertically upwards.
Going right or left on the first leg gives translations
$(1,1)$ or $(-1,1)$, a positive basis of $\Lambda_0$.
Route each leg through the cell interiors and the
middle of a band, where
the growing twist has absolute value
$e^{-1/z^2}$ times a smooth positive factor on $S$.
The pulse crosses at $z\asymp t^{-1/2}$ and is
unique there since $2/z^3$ dominates the $O(t)$
derivative of the rest of the log parameter.
Thus the increments are exactly the indicated ones.
The sign is that of $4p\zeta/(1+\zeta^2)$ in the
bracket of \eqref{e:flat-metric} at the peak. On
the two sides the limiting negative traces are
$ph$ and $p(h-2)$ using the incident reading.
On a boundary surrounding each junction the four
passages give the unit square by
Proposition~\ref{p:four-ends}. These boundaries can
be chosen in the end data of the bands. Interpolating
the counts gives a continuous map on the complement
with the stated periods. Each boundary loop lifts to
a closed loop in $\RR^2$ and hence extends across the
disk. Every such extension has degree one since the
induced map on the two generators is the identity
in period units.

In the cover the final counts on the bands are the
adjacent cell values, taking the lower value at
the interface. In the junctions they are the four
values of Proposition~\ref{p:four-ends} translated
by the count of the southwest cell. This proves
the assertion about final values. The optical speed
estimate holds uniformly in the finite cover.
The Kasner limits of all causal curves now follow
from the local constructions, with a common spatial
margin obtained by starting sufficiently late.
Finally the four independent curvature readings at
zero amplitude in Section~\ref{s:flatpulse} exclude
a Killing field on the reserved box. Any Killing
field on the neighbourhood vanishes throughout it
by transport.
\end{proof}

\subsection{Exchanging the signs within an era}

For $u>2$ the two passages use the same slow direction
$B$. The corresponding transport equations can then
be integrated together.

\begin{proposition}\label{p:common-slow-square}
The conclusions of Theorem~\ref{t:moving-spike} and
Proposition~\ref{p:four-ends} hold for every irrational
$u_*>1$. For $u_*>2$ one may take $F=G=1$ in
\eqref{e:moving-volume} on the central box and the interfaces
$X=x_\pm(Z)$ in the larger angle disk can be straight.
\end{proposition}

\begin{proof}
For $1<u_*<3/2$ keep the construction in
Section~\ref{s:circuits}. The last two rates of the
second reflected rows change order. Both remain
negative, $2-3g\ne0$, and $d=(2-g)/(2-u)>1$ in
\eqref{e:moving-ode}. Thus one sorts the last two
rows only after the computation.

Let $u_*>2$. Use the coframe of the lateral extensions
in Proposition~\ref{p:four-ends}, now throughout.
Keep $f,l,\phi,q_1,E_1,A_1$ as there. The first
reflected rows in decreasing velocity order are
\[
 f e^L\phi,\qquad -e^{H_0}\omega/f,\qquad
             f e^{-H_0-L}(\tau+A_1\omega).
\]
The next positive row is
$-f_1e^{H_0}(\omega+J_2\phi)/f$, with $J_2$ as in
that proof. To make this a multiple of $\dd Z$ put
$J_2=1/l$. Writing $p'=1-g$, the formula for $J_2$
gives
\[
 \partial_X\log|E_1/p'|=-l E_1/(c_0p'),\qquad
             \partial_X(p'/E_1+1/w)=0 .
\]
Use the scaled variables
$w=\mu W$, $1/l=\mu H$, $E_1=\mu p'I$.
Off $X=0$ the equations continue through $I=0$ as
\[
    W_X=W^2/(c_0 H),\qquad H_X=W-p'I,\qquad
                        I_X=-I^2/(c_0 H).
\]
In the centre take $\eta=0$, $q=\mu X^2/2$,
$(W,H,I)=(X,X^2/c_0,-X)$ and $s=0$ at $X=0$.
On the sides start at $X=\pm X_0$ with the same
data except for multiplying $I$ by $\chi(\pm Y)$
respectively. Integrate for a short distance outwards,
using the momentum equation for $s$ as before.
The interval is uniform for $|\eta|\le 2b_0$ since
no derivative of $\eta$ enters the three equations.
Take $\eta$ initially zero and then strictly increasing
in $X$ up to the cuts, reaching $2b_0$ on the right
and $-2b_0$ on the left. On $Y=-\eta(X)$ the zeros
of $I$ in these extensions start at
$\eta=\pm b_0$. The first twist has opposite signs
on the two sides and the second has sign $-\sgn X$
where nonzero.

We check the changes in the vacuum estimates.
In the centre $F=1$, $R=c_0(c_0-2)$ and $G=1$.
The incoming and first reflected estimates are
unchanged up to row order. At the second reflection
the row of rate $1-2g$ is now
$e^{2L}\mu c_0\,\dd Z/16$. The row of
rate $3-u-2g<0$ is given by \eqref{e:moving-second}
with $Q=1/2$. The cancellation $B-HJ=0$ at $v=0$
in \eqref{e:moving-coeff} still holds, so the same
row bounds apply. Its self curl is exponentially
small after time scaling, and the growing row is
integrable.

In the extensions $|f|\asymp\mu$ and
$|f_1|\asymp\mu|I|$ on $Z>0$. In the second reflected
region $|r_1|\ge1/2$ the three rows before time
scaling have the forms
\[
  c_1\mu I\dd Z,\qquad
  c_2\mu^2 I(\dd X+c_3\dd Z)+c_4\mu\omega_1,\qquad
  c_5(\mu I)^{-1}\omega_1 .
\]
Here $\omega_1=\dd Y+q_1\dd Z$. Write the middle row as
$ff_1 e^{-H_0-L}(\tau+A_1\omega+\delta_1\phi)$.
The formula after \eqref{e:moving-coeff} gives
$\delta_1=O(e^{o(t)}/|I|)$ since
$|W(\phi)|\asymp |I|/\mu$ and the bracket there
costs $e^{o(t)}/\mu$. Here each $c_j$ costs $e^{o(t)}$
with fixed derivatives, by the flat cutoff and the
equation for $I$. In mixed curls the two multiples
of $\omega_1$ contribute only through
$W(\omega_1)=\mu p'I$. Thus all mixed curls and
optical fields decay exponentially. The changes of
rows satisfy the same estimates as before since
$f_1\delta_1$ and $f_1/(lf^2)$ cost $e^{o(t)}$.
This proves the required bounds for the vacuum
correction. The pulse parameters and the argument
for the final counts are those of
Section~\ref{s:circuits}.
\end{proof}

\begin{corollary}\label{c:periodic-squares}
Let $F$ be \eqref{e:map}, $F^m(U)=U$ and
$(F^m)'(U)>0$. The torus of
Theorem~\ref{t:compact-circuit} can also be constructed
with angles $F^n(U)$ in the cells $n=i+j$ and
period lattice
\[
 \Lambda_m=\{(i,j)\in\ZZ^2:i+j\equiv0\pmod m\}.
\]
There are $m$ junctions. Generating circuits have
periods $(m-1,1)$ and $(-1,1)$, with one ordinary
passage per edge. The degree is one and every causal
curve tending to the singularity in a smaller
neighbourhood has a nonflat Kasner limit.
\end{corollary}

\begin{proof}
Write $\Gamma_n$ for the fractional linear compositions
starting at $U$, using the branches of the periodic
itinerary and extending by
$\Gamma_{n+m}=\Gamma_n\Gamma_m$. Put
$\lambda=\Gamma_m'(U)>1$, since each inversion
has derivative of absolute value greater than one.
If $U'$ is the other fixed point of $\Gamma_m$, set
$L(u)=(u-U)/(u-U')$. Then $L\circ\Gamma_m=\lambda L$.
Replace \eqref{e:compact-angles} by
\[
 u_n=(\Gamma_n\circ L^{-1})\big(\lambda^{-(\xi_1+\xi_2)/m}y\big).
\]
This is invariant under the simultaneous translations
of cells and coordinates by $\Lambda_m$, so that one
need only take a small interval in $y$ for a finite
set of representatives.

Use Proposition~\ref{p:common-slow-square} at the
junctions. Where $F^n(U)>2$, take $\mu=\epsilon e^{-1/Z}$
on $Z>0$ as before. Multiply the chosen bend $\eta$
by $\epsilon$ and use $\chi(\pm\epsilon Y)$ on the
two sides. The new slow field is the old one and
$u_{n+1}=u_n-1$. Thus $Bu_n>0$ and $Bu_{n+1}>0$
on the respective end cuts since $\epsilon\eta'>0$
there. For the upper cuts \eqref{e:band-flat} follows
from the equation for $I_X$, with the defining
coordinate $b_0\pm\epsilon Y$. The first reflected
positive form restricts to a nonzero form there
by $\eta'\ne0$, and the second is proportional to
$\dd Z$. The first reflected frame extends across
$X=0$ on the upper arc since $f^2\phi$ is nonzero
and the slow field is unchanged.

The same band homotopies therefore give zero for
the sum of the boundary classes. A turn in a band
changes both adjacent classes. Eliminate the classes
from the leaves of a spanning tree of the cells,
leaving zero at the root. This gives the fillings.
All vacuum estimates and comparisons involve just
finitely many angles. The two indicated translations
form a positive basis of $\Lambda_m$, so the same
degree argument applies.
\end{proof}
\section{A change of final state across a small circle}
\label{s:small-circle}

The nearly parallel directions in Theorem~\ref{t:small-component}
occur even when different numbers of passages are seen on
the two sides of the boundary. We construct a family in
which the first twist has a simple zero on a circle and
the second turns on to infinite order outside the circle.
The slow direction is the same through both passages.

\begin{theorem}\label{t:small-circle}
Fix any sufficiently high finite regularity and an
irrational $U_*\in(9,10)$ with bounded continued
fraction digits. On a fixed box of labels
$(Y,Z,X)$ there are vacuum solutions parametrized by
all sufficiently small $R>0$, with incident angle
$U=U_*+X$ and both inverse twists uniformly separated
from zero. They have a common initial harmonic time,
with uniform bounds at the prescribed regularity and
no local Killing fields near the initial surface.

Every causal curve tending to the singularity in the
inner box has a nonflat Kasner limit, and every inner
label is attained by an incomplete timelike geodesic.
Writing $\rho^2=Y^2+Z^2$ at the limiting label, the
number of ordinary passages from the initial surface is
\[
       \begin{array}{c|ccc}
        &\rho<R&\rho=R&\rho>R\\ \hline
         &1&0&2 .
       \end{array}
\]
As $d=\lambda(R^2-\rho^2)$ tends to zero, with $\lambda>0$
fixed below, the two passage times are
\[
       \frac{\log(1/|d|)}{2U}+O(1),\qquad
       \frac{|d|^{-1}+\log(1/|d|)}{2(U-1)}+O(1),
\]
the second for $d<0$ only.
On each angle disk take $K=\{\rho\le2R\}$,
$G=\{\rho<R\}$ and use the signed fields $D,B,C$
at the first successor, with norm the supremum on $K$.
Then
\begin{equation}\label{e:small-circle}
\begin{gathered}
  \|D\|\asymp\sup_G|D|\asymp R^2,\qquad
             D|_{\partial G}=0,\qquad Q_{A_1}^-=0
                                 \quad\text{on }G,\\
  \inf_{\dd U(W)=1}
    \max_{V=B,C}\frac{\|V-V(U)W\|}{\|V\|}\asymp R ,
\end{gathered}
\end{equation}
where the infimum is over constant vectors and the
lower determinants are taken on the retained disks.
\end{theorem}

Thus a disk of radius comparable to the square root of
the determinant size is possible with uniform bounds.
Indeed take $s=\|D\|$ and $a<1/2$. Replacing $r$ in
\eqref{e:small-component} by $r^{1+\delta}$ with
$0<\eta<\min(a,\delta/2)$ would fail uniformly in this
family, even with a regular preceding state.

\subsection{Two reflections with a common direction}

Use volume coordinates in the displayed order. At states
$j=0,1,2$ the velocities are
\[
   \nu^{(j)}=(U_j,-1-U_j,-U_j(1+U_j)),\qquad U_j=U-j .
\]
Use rows $\alpha_j,\beta_j,\gamma_j$ with
$\alpha_j\times\beta_j=\partial_X$. Write
$f_j=W(\alpha_j)/(4U_j)$,
$N_j=\beta_j\cdot\curl\alpha_j$. For $j=0,1$ a
reflection gives
\begin{equation}\label{e:circle-reflection}
\begin{aligned}
 \alpha_{j+1}&=f_j\beta_j+\tau_j\alpha_j,\qquad
 \beta_{j+1}=-\alpha_j/f_j,\qquad
             \gamma_{j+1}=f_j\gamma_j+\sigma_j\alpha_j,\\
 \tau_j&=\frac{N_j-\tfrac12\partial_X\log|f_j|}{2U_j-1},\\
 \sigma_j&=\frac{\gamma_j\cdot
       (\curl\alpha_j-\tfrac12\nabla\log|f_j|\times\alpha_j)}
                       {U_j(2-U_j)} .
\end{aligned}
\end{equation}
By taking $\partial_X$ of the first two rows,
\[
  N_{j+1}=N_j+2\tau_j,\qquad
  4U_{j+1} f_{j+1}
   = f_j\big(f_j W(\beta_j)+2\tau_j^2-\partial_X\tau_j\big).
\]
We impose $W(\beta_0)=1$, $f_1=\mu f_0$ and $f_2=0$.
Since $W(\beta_1)=4U/f_0$, these equations require just
the regular system
\begin{equation}\label{e:circle-ode}
\begin{aligned}
 \partial_X\tau_0&=2\tau_0^2+f_0-4(U-1)\mu,&
 \partial_X\tau_1&=2\tau_1^2+4U\mu,\\
 \partial_X\mu&=2\mu\big((2U+1)\tau_0-(2U-3)\tau_1\big),&
 \partial_X f_0&=2 f_0\big(N_0-(2U-1)\tau_0\big).
\end{aligned}
\end{equation}
At $X=0$ take $\tau_0=-1/2$, $\tau_1=0$ and
\[
    f_0=d=\lambda(R^2-\rho^2),\qquad
    \mu=\begin{cases}e^{1/d},&d<0,\\0,&d\ge0.\end{cases}
\]
Here $0<\lambda\le1$ will be fixed independently of $R$.
On a common small box these functions are uniformly
smooth, $f_0$ and $\mu$ are their initial values times
positive smooth units, and $\tau_0$ stays away from zero.

For the incoming coframe set
\[
 \begin{split}
 D_0&=e^{Y+XZ},\qquad N_0=-Z/(2U+1),\qquad
                 \omega=\dd Y+q\dd Z,\\
 \alpha_0&=a\omega,\qquad \beta_0=a^{-1}(\dd Z+k\omega),\qquad
 \gamma_0=D_0\dd X+c,\qquad c=v\dd Y+w\dd Z .
 \end{split}
\]
Start $a=1$, $q=k=0$, $c=Z\dd Y$ at $X=0$ and put
\[
  \partial_X q=4U f_0/a^2,\qquad
  \partial_X k=k^2\partial_X q-a^2,\qquad
  \partial_X\log a=N_0+k\partial_X q .
\]
This gives the specified $f_0,N_0,W(\beta_0)$ and
$W(\gamma_0)=1$ at the origin.
For the free momentum let
$\mu_1=(U+1)^2$, $\mu_2=U^2$, $J=2U+1$, and let $L$
be the endomorphism of the $Y,Z$ plane with left
eigenvectors $\alpha_0,\beta_0$ of eigenvalues
$\mu_1,\mu_2$.
Use \eqref{e:normal-test-momentum} on the three coordinate
fields. The $X$ equation holds by the choice of $N_0$,
and for $V=\partial_Y,\partial_Z$ we have
\[
 \partial_X\frac{c((I-L)V)}{D_0}
    =J(V\log a-kVq)+V\log D_0-\Div(LV) .
\]
Indeed $MV=LV+c((I-L)V)\partial_X/D_0$. Since $I-L$ is
invertible, integration determines $c$.

In particular $D=D_0 f_0$, $B=\partial_X$ and
\[
 C=f_0^2\gamma_0\times\beta_0+
          f_0\tau_0\gamma_0\times\alpha_0+f_0\sigma_0\partial_X .
\]
On $K$, $q=O(|d|)$ and $C^Z=f_0\tau_0 aD_0+O(d^2)$
has norm comparable to $\lambda R^2$. The $Y$ component
is $O(|d|)$ and
\[
          C^X=\frac{D_0a}{2U(2-U)}\partial_Z f_0+O(|d|).
\]
Thus $\|C\|\asymp\lambda R$. The upper bound in
\eqref{e:small-circle} follows with $W=\partial_X$ and
the lower bound by the triangle inequality applied to
$C^Z$. On $G$ the first successor is integrable.

\subsection{Uniformity at the two delays}

We verify realization by the polynomial approximation and
vacuum correction of Sections~\ref{s:flatpulse}
and~\ref{s:circuits}. It is useful here that the only
direction differentiating the narrow layer at the slow
optical rate is $\partial_X$, along which each $f_j$,
$j=0,1$, satisfies a linear scalar equation.

With $t$ harmonic time put
\[
       r_j=e^{2U_jt} f_j,\qquad
               |r_1|\le C e^{-2t}|r_0| .
\]
Use the time scaled free coframe
$\Theta_j=e^{t\diag\nu^{(j)}}(\alpha_j,\beta_j,\gamma_j)^t$
in the regions
\[
 \begin{array}{c|ccc}
 j&0&1&2\\ \hline
 & |r_0|\le2&
 |r_0|\ge1/2,\ |r_1|\le2& |r_1|\ge1/2 .
 \end{array}
\]
In each region retain the ordinary pulse as in
\eqref{e:flat-metric}, with the corresponding signed
velocity and parameter. In region zero use $r_0$ on
the first row. In region one use the larger in modulus
of $-1/r_0$ on the second row and $r_1$ on the first.
In region two use $-1/r_1$ on the second row.

We check the estimates before choosing the order of the
polynomial. Write $U_+=\sup U<10$. Allow any fixed
number of derivatives in
\begin{equation}\label{e:circle-weights}
      \partial_t,\quad e^{-t/4}\partial_X,\quad
            e^{-2U_+t}\partial_Y,\quad e^{-2U_+t}\partial_Z .
\end{equation}
Each retained curl is bounded with these derivatives,
all the other curls are exponentially small, and the
optical fields have exponentially small coefficients in
the displayed spatial operators. Indeed a bounded $r_j$
has bounded derivatives by \eqref{e:circle-ode}. The same
holds for a bounded reciprocal, using
$|f_j|^{-1}\lesssim e^{2U_jt}$ there. The smaller pulse
in region one is $O(e^{-t})$ also with derivatives.
For $r_1$ each transverse differentiation of $f_1$
costs at most a constant before its decaying weight,
and a transverse differentiation of $1/r_0$ costs
at most another bounded factor relative to $1/r_0$.

In all three regions the third optical field is
$e^{-t}\partial_X$. The mixed curls in the first two
axes cost $O((1+t)e^{-t})$ by the formulas for $N_j$
and $\Div\partial_X=0$. Before time scaling, in region
one the rows cost $O(e^{2U_+t})$ and their first
ordinary derivatives $O(e^{4U_+t})$ by
\eqref{e:circle-reflection}. The curls involving the
last row and the remaining optical fields in
\eqref{e:circle-weights} therefore cost at most
\[
       C(1+t)\exp\big((6U_+-(U-1)^2)t\big).
\]
The incoming region has the same bound directly.
In region two, $|d|^{-1}\le C(1+t)$ by the flat factor
in $f_1$. All rows of state one and the logarithmic
derivatives of $f_1$ cost only time polynomials. Hence
in state two just $\beta_2$ can cost more than time
polynomials, by a factor $e^{2(U-1)t}$. The remaining
curls and optical coefficients now cost at most a
polynomial times $\exp((4U_+-(U-2)^2)t)$. Both exponents
are strictly negative. These estimates persist under
\eqref{e:circle-weights}, and the logarithmic derivatives
of the free determinants in these weights are bounded.

Use the single incoming expression \eqref{e:one-polynomial}.
The factor count of \eqref{e:few-active} applies in each
region, since every optical derivative of the retained
curl has an exponential gain. For either reflection,
truncating before or after it changes only terms of degree
comparable to the cutoff. Thus we may also use the two
reflections successively on region two. We obtain the
pulse approximations with exponentially small errors in
\eqref{e:circle-weights} and residuals $O(e^{-Lt})$ for
any prescribed $L$. Returning to coordinate entries and
taking any fixed number of ordinary derivatives costs
$e^{C t}$ independently of the cutoff. As in
Section~\ref{s:circuits}, after choosing the cutoff shrink
the $X$ interval to avoid the finitely many rational
divisors.

On overlaps the two row additions in
\eqref{e:circle-reflection} have normalized coefficients
bounded by constant multiples of
$|\tau_j|e^{-t}$ and $|\sigma_j|e^{-U_j^2t}$, respectively,
before the bounded pulse factors. These are exponentially
small also with the weighted derivatives. Thus the Fermi
frame bounds of Section~\ref{s:circuits} apply. For the
energy estimate there the spatial weights depend only
on time, have bounded logarithmic rates and give uniformly
bounded principal coefficients after division of the
optical frame by the weights. The cost of recovering
ordinary derivatives through order $m$ is at most
$e^{2m U_+t}$. Take $m$ larger than the required order
by at least four, then the residual exponent larger than
the energy and conversion costs. The backward construction
therefore gives a vacuum metric on the smaller box for
$t\ge T$, with $T$ uniform in $R,\lambda$. The prescribed
signed readings are recovered on each permanent end by
inverting the polynomial expansion there, as in
Section~\ref{s:terminalrows}. In particular the lower
determinants in \eqref{e:small-circle} vanish on $G$.

\subsection{The observations}

Choose a fixed $0<\lambda\le e^{-100T}$. Both parameters
are initially small. The optical estimates imply
\[
 |\dot X|\le C e^{-(1/4+c)t},\qquad
 |\dot Y|+|\dot Z|\le C e^{-(2U_++c)t}
\]
on causal curves for some $c>0$. The total displacements
obey the same bounds. Hence the pulse parameters along
a curve agree to exponential accuracy with those at the
limiting label whenever bounded, and likewise for bounded
reciprocals. This includes the derivative along the curve
almost everywhere, by \eqref{e:circle-weights}. Thus at
$d=0$ the incident state persists, at $d>0$ just the first
pulse occurs and at $d<0$ both occur. The normalized
curvature has the corresponding pulse values by Gauss
and Codazzi, so Lemma~\ref{l:read} gives the counts.
The quoted times follow from $|r_j|\asymp1$ and
the smooth units in \eqref{e:circle-ode}.
The lapse is bounded by $C e^{-ct}$ since each free
determinant is bounded before the decaying time factor.
The endpoint argument of Theorem~\ref{t:flat-pulse}
now supplies the incomplete geodesics.

Finally, use the four scalars $\tau,A,B,C$ at the end
of Section~\ref{s:flatpulse} to test for local symmetry.
On $|t-T|<1$ in the region of existence, ordinary derivatives
of the incoming pulse parameter are exponentially small
by the choice of $\lambda$. Put $h=U^2+U+1$. The incident
Kasner calculation gives, with a smooth $b_0$,
\[
 \begin{aligned}
  \tau&=ht-\log D_0+b_0(U)+O(e^{-ct}),\qquad
                   A=U+O(e^{-ct}),\\
  B&=-t-b_0(U)+O(e^{-ct}),\qquad
                   C=\partial_X B|_\tau+O(e^{-ct}).
 \end{aligned}
\]
Indeed the third optical field is $e^{-t}\partial_X$.
The estimates hold in $C^1$ also on the levels of
$\tau$, by the incoming estimates and the arbitrarily
accurate correction in ordinary derivatives. Substituting
$\log D_0=Y+XZ$ in the first line, the Jacobian of
$(B,C)$ in $(Y,Z)$ at fixed $\tau,X$ is $h^{-2}$ up to
an exponentially small error. The four scalars thus have
independent differentials near the initial surface.
\section{Reading a finite history from its final coframe}\label{s:inverse}

The local example has only one passage. On a closed space
we can prescribe any finite number simultaneously for all
observers. The construction starts at the final Kasner
state. We first give the criterion for recovering the
preceding passages and solve the constraints on the torus.

\begin{theorem}\label{t:global-m}
Fix $m\ge1$, $w_*\ge0$. There are analytic vacuum
spacetimes on a three-torus with no local Killing fields
in which the passages after a common initial surface
form exactly $m$ spacelike analytic graphs. Every future
inextendible causal curve from that surface crosses
each graph once.
The successive incident angles can be made uniformly as
close as desired to
\[
                   w_*+m,\quad w_*+m-1,\quad\ldots,\quad w_*+1 .
\]
There is one ending after the last passage for $w_*<1$
and none for $w_*>1$. Either choice is possible for
$w_*=1$.

For $m\ge2$ one may instead end an era at the
penultimate transition, with the same choice at
the last one and incident angles arbitrarily close to
\begin{equation}\label{e:two-global-ends}
     m-\frac{w_*}{1+w_*},\quad\ldots,\quad
     2-\frac{w_*}{1+w_*},\quad 1+w_* .
\end{equation}
Thus for $m\ge2$ the two lists cover every initial
angle greater than $m-1$, allowing all four choices
of endings at the last two transitions as the
angle varies.

For $m=3$ and all sufficiently small $w_*>0$ we
can also end an era at both the first and the last
transition, with either choice at the middle one.
The angles can be made uniformly as close as desired to
\begin{equation}\label{e:three-global-ends}
       1+1/r,\qquad r,\qquad 1+w_*,
       \qquad r=2+w_*\quad\text{or}\quad r=1+1/(1+w_*) .
\end{equation}

An ending can also be placed arbitrarily far from
both ends of the list. Fix $k\ge0$, take $j$ sufficiently
large and then $w_*$ sufficiently large. For
$m=k+1+j$ we may end an era just at transition $k+1$.
We may also add one ending at either of the two
preceding transitions, when present. The angles
can be made arbitrarily close to $u_1,\ldots,u_m$,
where $u_m=1+w_*$ and
\begin{equation}\label{e:middle-global-end}
 u_i=\begin{cases}
      1+1/u_{i+1} &\text{at an ending},\\
      1+u_{i+1} &\text{otherwise}.
     \end{cases}
\end{equation}
In all cases every such causal geodesic ends at a nonflat
Kasner singularity at finite affine distance.
In a relative neighbourhood
of the data in a sufficiently high finite Sobolev order
every such causal curve has at least $m$ passages.
\end{theorem}

We prove the theorem in
Section~\ref{s:global-m}. The intermediate result is
useful when the final angle varies with position.

\subsection{Two sequences of determinants}

At a final pair $(P,Q)$ take either
$(R,S,\alpha)=(P,Q,\theta_2)$ or $(Q,P,\theta_3)$.
Write $\beta=\theta_1$, $B=\alpha\times\beta$, $w=R/S$,
$b=2w+3$. Let $D^{[j]}$ be the signed determinant at
$(R+jS,S)$ with $D^{[0]}=D$. On an arc of the $B$ flow
with $W(\beta)=0$, pull the two forms back to the initial
transverse plane in the initial basis, using flow time $s$.
Then
\[
 \alpha=A(1,q)^t,\quad\beta=(0,C)^t,\quad
 J=AC=\exp\int_0^s\Div B\,\dd s,\qquad
                         \dd r=2S^2 J\,\dd s .
\]
Indeed $\lie_B\beta$ is proportional to $\beta$ and
$\alpha\wedge\beta$ is the contraction of the volume
by $B$. Set $r(0)=0$. The signed ratios satisfy
\begin{equation}\label{e:inverse-moments}
 \begin{gathered}
 f_0=\frac{\partial_r q}{b-1},\qquad
 f_{i+1}=\frac{\partial_r f_i}{b+i},\\
 Z_j:=\frac{D^{[j]}}D=A^{2j}J^{j(j-1)}
                         \det(f_{i+l})_{0\le i,l<j}.
 \end{gathered}
\end{equation}
In fact put $\alpha,\beta$ first, choosing the last
sign to keep $D$. This gives repeated subtraction on
$(-(R+S),S)$. In \eqref{e:hankel} we have $\kappa=0$,
$\rho=2-b$ and projective coefficients $(-1)^{i+1}f_i$
at order $i+1$. The sign $(-1)^j$ in the determinant
cancels the simultaneous negations for the inverse
steps in \eqref{e:row-reflection}. The formula extends
across intermediate zeros and
$Z_1=W(\alpha)/(4S(R+S))$.

For example, write $L=\log|f_0|$, $\dd\zeta=b\,\dd r$
where $Z_1\ne0$. Then
\begin{equation}\label{e:second-inverse}
 \frac{Z_2}{J^2 Z_1^2}
       =\frac{b}{b+1}\left(L_{\zeta\zeta}-L_\zeta^2/b\right).
\end{equation}
Where $Z_2\ge0$ this makes $|f_0|^{-1/b_*}$ concave
for any constant upper bound $b_*$ on $b$. It cannot
diverge at an interior endpoint. On a complete $\zeta$
line with bounded $b$ either $f_0$ vanishes throughout
or it is constant. All higher determinants then vanish.

The finite rank classification also allows $w$ to vary.
If $Z_{m+1}=0$ on a connected arc, either
$f_0=0$ throughout or there is a single $1\le k\le m$
with $Z_k$ nowhere zero and all available $Z_j$, $j>k$,
identically zero. In the latter case there is a monic
real polynomial $g_0$ of degree $k$ and a linear functional
$\Lambda_0$ on $\RR[x]/(g_0)$ with nonsingular product
pairing such that
\begin{equation}\label{e:variable-moments}
 f_i(r)=\Lambda_0(W_r z_r^i),\qquad z_r(x)=\frac{x}{1-rx},
 \qquad W_r(x)=\exp\int_0^r b(s) z_s(x)\,\dd s .
\end{equation}
Write $n_\lambda$ for the root multiplicities of $g_0$,
zero for absent roots. For constant $w$ this gives
\begin{equation}\label{e:finite-rank-moments}
 f_0(r)=P_0(r)+\sum_{\lambda\ne0}\sum_{i=0}^{n_\lambda-1}
                      c_{\lambda i}(1-\lambda r)^{-b-i},
 \qquad n_0+\sum n_\lambda=k .
\end{equation}
Here $P_0$ has degree $n_0-1$ or is absent for $n_0=0$.
The nonzero $\lambda$ are distinct, conjugate terms
are paired, the top coefficients are nonzero and there
is no real pole on the arc. Powers start at one at $r=0$.

To prove this choose the largest $k\le m$ with
$Z_k$ nonzero somewhere and work on such a component,
moving the origin there. For the functional
$\Lambda_r(x^i)=f_i(r)$ on the available powers,
\[
 \partial_r\Lambda_r(h)
     =\Lambda_r(\partial_r h+x^2\partial_xh+bxh).
\]
The monic degree $k$ polynomial $g_r$ orthogonal to
$1,\ldots,x^{k-1}$ is orthogonal also to $x^k$ by
$Z_{k+1}=0$. Differentiating the first $k$ identities
shows that $\partial_r g_r+x^2\partial_x g_r-kxg_r$
is a scalar multiple of $g_r$. Thus the roots move by
$x\mapsto x/(1-rx)$ with multiplicities, by monic
normalization of $(1+rx)^k g_0(x/(1+rx))$.
Use $\Lambda_0$ on germs at the roots by interpolation
modulo $g_0$. Formula \eqref{e:variable-moments}
satisfies the differential system for the first $k$
moments with the recurrence $g_r$, hence agrees there
by uniqueness and on all higher powers by differentiation.
For $H_k=(f_{i+j})_{0\le i,j<k}$ this gives
\[
 \frac{\det H_k(r)}{\det H_k(0)}
   =\prod_{\lambda:g_0(\lambda)=0}
        \left(\frac{W_r(\lambda)}{(1-r\lambda)^{2(k-1)}}\right)^{n_\lambda}.
\]
Indeed $h\mapsto (1-rx)^{k-1}h(z_r(x))$ on degrees
below $k$ is triangular with unit diagonal. What remains
is the determinant of multiplication by
$W_r(x)(1-rx)^{-2(k-1)}$ modulo $g_0$. At a real pole
$W_r(\lambda)$ diverges since $b>3$. Thus the determinant
can neither vanish nor encounter a pole at an interior
endpoint, proving the assertion on the whole arc.
Conversely \eqref{e:variable-moments} gives exactly
rank $k$ by the same argument. Nonsingularity requires
precisely a nonzero top derivative in each local Taylor
basis. With $W_r=(1-rx)^{-b}$ these give
\eqref{e:finite-rank-moments} and its converse.

Even with variable $b$, each $f_i$ either vanishes
identically or has a bounded number of zeros depending
only on $k,i,\sup b$. Absorb $x^i$ in the functional and
replace $b$ by $b+i$, reducing to $f_0$. For a real
root $\lambda$, applying $b^{-1}\partial_r-z_r(\lambda)$
removes one multiplicity. Indeed the new functional
contains the factor $x-\lambda$, $b$ increases by one
and the result has the prefactor $(1-r\lambda)^{-1}$.
Use Rolle's theorem after an integrating factor.
For a conjugate pair put $z=z_r(\lambda)$ and apply
\[
   (b+1)^{-1}\partial_r\, b^{-1}\partial_r
                  -2\Re z\, b^{-1}\partial_r+|z|^2 .
\]
This removes both roots once, increasing $b$
by two with prefactor $|1-r\lambda|^{-2}$. The real and
imaginary parts of $W_r(\lambda)$ solve the homogeneous
equation, with monotone phase of total variation
$\int b|\Im z|\,\dd r\le\pi\sup b$. Split into boundedly
many intervals admitting a positive solution. Dividing
by that solution leaves two first derivatives with
nonvanishing integrating factors. Two applications of
Rolle's theorem on each interval complete the induction.

\subsection{A periodic solution of the free constraints}

\begin{proposition}\label{p:positive-ray}
Let $w_*>0$, $w_*\ne1$. For any prescribed finite $m$
the ratios $Z_1,\ldots,Z_m$ can be made strictly positive
everywhere on the torus with analytic free vacuum data,
$W(\beta)=0$ and $w$ arbitrarily close to $w_*$ in any
prescribed finite order. Positivity holds on both
inverse rays simultaneously.
\end{proposition}

Use coordinates $(Y,z,x)$ of period $2\pi$ with that
orientation. In order $\beta,\alpha,\gamma_0$ take
velocities $p(1,-1-1/w,-1-w)$, exchanging the negative
axes with signs when sorting for $w<1$. Write
\[
 \Delta=w-1/w,\quad a=(w+2)/\Delta,\quad h=a-1,\qquad
             p=1/|\Delta|,\qquad S^2=p/w .
\]
Here $a>1$ or $a<0$ is a local coordinate. Take positive
$c_2,c_3$ with $\dd\log c_2=-\dd(1/w)/\Delta$,
$\dd\log c_3=\dd w/\Delta$, $c_2 c_3=|\Delta|$. Put
\[
 \begin{gathered}
 \beta=e^H\dd Y,\quad
 \alpha=\ell(q\dd Y+b_0\dd z+b_1\dd x),\quad
 \gamma_0=l(r\dd Y+d_0\dd z+d_1\dd x),\\
 \ell=e^{-aH+L}/c_2,\quad l=e^{hH-L}/c_3,\quad
 U=d_1\partial_z-d_0\partial_x,\quad
 V=-b_1\partial_z+b_0\partial_x .
 \end{gathered}
\]
Take $b_0d_1-b_1d_0=1$, so the determinant is $p$.
With $\eta=H\dd a-\dd L$ the momentum equations are
\begin{equation}\label{e:periodic-momentum}
 \begin{aligned}
  \eta(U)&=\partial_x d_0-\partial_z d_1,\qquad
  \eta(V)=\partial_x b_0-\partial_z b_1,\\
  \Div(hqU+arV)&=a_Y+\eta_Y-d_1\partial_Y b_0+d_0\partial_Y b_1 .
 \end{aligned}
\end{equation}
Indeed evaluate on $U,V,\partial_Y$ and divide by
$p\Delta$, using the coordinate volume. In the last
component the mixed matrix with trace subtracted
sends $\partial_Y$ to
$p(2+w+1/w)\partial_Y-p\Delta(hqU+arV)$.
The variations of the two row lengths combine into
$\eta_Y$ and the differentials in $w$ give $a_Y$.

Row lengths cancel in the directional changes of
\eqref{e:row-reflection}. Use stars for the constants
at $w_*$. We shall let $a\to a_*$
and the rows without lengths tend to functions of
$z$ alone. At the limit only the planar columns
$P=(\theta_Y,\theta_x)^t$ of these forms enter.
The curl is $(P_2',0,-P_1')$ and the twist is
$p_P=-\det(P,P')$. Up to lengths the active column
$P$ acts on another column $Z$ by
\begin{equation}\label{e:planar-return}
 \mathcal L_k(P)Z=Z+
   kP\,\frac{\det(Z,P')-(p_P'/2p_P)\det(Z,P)}{p_P},
 \qquad k=\frac{4\nu_P}{\nu_Z+3\nu_P}.
\end{equation}
This commutes with constant changes of planar
coordinates and affine changes of the parameter.
Strict signs for a fixed finite sequence persist
under sufficiently close approximation in finite order.

First we realize the three limiting directions
\begin{equation}\label{e:rotating-columns}
  (1,0)^t,\qquad A=(\cos z,-\sin z)^t,\qquad
  C=(\sin z,\cos z)^t .
\end{equation}
Write $c=\cos z$, $s=\sin z$,
$\sigma=\sgn\Delta$, $T=|h_*c^2+a_*s^2|^{1/2}$
and set
\[
  (b_0,b_1)=(h_*c,-s)/T,\qquad
  (d_0,d_1)=\sigma(a_*s,c)/T.
\]
For the two tangential equations we need
\[
 \eta|_{Y=\mathrm{const}}
   =-(b_0d_1'+d_0b_1')\dd z+g(z)\dd x,\qquad
                      g=-(b_1d_1)'.
\]
The first coefficient is odd. To obtain the second,
choose $\epsilon>0$ small and the larger positive root
$\rho(z)$ of $\rho^2/2-\epsilon^2\rho^4=g$. Put
\[
 H_0+i\phi=\rho e^{ix}+\epsilon\rho^2 e^{-2ix}.
\]
Then $\dd H_0\wedge\dd\phi=g'(z)\dd z\wedge\dd x$.
The $x$ average of $H_0\phi_x$ is $g$, and on the
$z$ circles $H_0\dd\phi$ has zero integral by dependence
on $\rho$ alone. Thus the required form is
$H_0\dd\phi-\dd L_0$ with $L_0$ periodic analytic.
Take $\delta>0$ small and
\[
 \begin{gathered}
 a=a_*+\delta\phi,\qquad H=H_0/\delta+\sin Y,\qquad
 L=L_0+(a-a_*)\sin Y,\\
 hqU+arV=\partial_z+\delta Z\cos Y\,\partial_x,\qquad
                         Z_x=-\phi .
 \end{gathered}
\]
This solves \eqref{e:periodic-momentum} since
$\eta_Y=-\delta\phi\cos Y$. As $\delta\to0$ we have
$q\to b_0/h_*$ and $r\to d_0/a_*$ in every finite
order, proving \eqref{e:rotating-columns}.

For either contracting row, with dual vector $E$,
these data give at some point
\begin{equation}\label{e:torus-rank}
       \dd a\wedge\dd(Ea)\wedge\dd(E^2a)\ne0 .
\end{equation}
Indeed $E=\ell^{-1}U$ or $l^{-1}V$ points along the
$x$ circle at $z=\pi/2$ or $0$, respectively.
Choose a maximum of $\phi$ in $\pi/2<x<\pi$
on that circle. There $\phi_{xx}<0$, $\phi_\rho>0$.
Solve $Ea=0$ for $x$ at nearby $z$ with $\rho'\ne0$.
Then $\dd a\ne0$, $E^2a\ne0$. The dependence of $E$
on $Y$ is a factor $e^{a_*\sin Y}$ or $e^{-h_*\sin Y}$,
so the third differential is independent at $Y=0$.

\subsection{Signs along a sequence of reflections}

To prove Proposition~\ref{p:positive-ray} alternate
$\alpha,\beta$ in reverse time starting with $\alpha$.
For the directions \eqref{e:rotating-columns} we may
compute with unit lengths,
$\alpha=\dd z-s\dd x+c\dd Y$, $\beta=\dd Y$.
Indeed the $\dd z$ coefficient is immaterial in
\eqref{e:planar-return}, and changing row lengths
only multiplies successive twists by positive squares.

Here $\alpha\times\beta=-(\partial_x+s\partial_z)$.
Use $x$ along this line, $K=\exp\int c\,\dd x$
starting at the point of evaluation. In the notation of
\eqref{e:inverse-moments} the two factors $A,J$ equal
$K$, the projective coordinate is $c/K$ minus its
initial value, and $\dd r=-2S_*^2 K\,\dd x$. Thus
$f_i=(-1)^i K^{-i-2}n_i(z)$, where $b_*=2w_*+3$ and
\begin{equation}\label{e:periodic-minors}
 \begin{gathered}
 n_0=\frac1{4S_*^2(w_*+1)},\qquad
 n_{i+1}=\frac{s n_i'-(i+2)c\,n_i}{2S_*^2(b_*+i)},\qquad
 Z_j=\det(n_{i+l})_{0\le i,l<j}.
 \end{gathered}
\end{equation}
With the rising factorial $(b)_i$ this gives
\[
 n_i(z)=\frac{n_0\sin^{i+2}z}{(2S_*^2)^i(b_*)_i}
                                 \partial_z^i\csc^2 z .
\]
Hence $n_i/n_0$ are the moments of the variable
\[
 -\frac{\sin z}{2S_*^2(z-j\pi)}\,U,\qquad
     \Pr(j)=\frac{\sin^2z}{(z-j\pi)^2},\qquad
                  U\sim{\rm Beta}(2,b_*-2)
\]
with $U$ independent of $j\in\ZZ$. Indeed differentiate
$\csc^2z=\sum_{j\in\ZZ}(z-j\pi)^{-2}$ and use
$\mathbb E U^i=(2)_i/(b_*)_i$. The partial fractions
follow by taking two logarithmic derivatives of the
finite sine product and passing to the limit with
summable tails. At $z=j\pi$ only the limiting variable
$-(-1)^j U/(2S_*^2)$ remains. At every point a nonzero
polynomial therefore has strictly positive mean square.
This proves strict positivity in every fixed order,
also for the planar calculation at $w_*=1$ with
$S_*^2=1$ since only speed ratios enter
\eqref{e:planar-return}. The
other ray follows by a phase shift and $w_*\mapsto
1/w_*$. Compactness and small $\delta$ prove the
proposition.

For \eqref{e:two-global-ends} alternate $\alpha,\gamma_0$
instead. Their two planar columns are perpendicular
with constant twists, so every reflection preserves
their directions. In order $\gamma_0,\alpha,\beta$
the final velocities are
\[
        S'^2\big(v,-1-v,-v(1+v)\big),\qquad
           v=-w/(1+w),\qquad S'^2=p(1+w)^2/w .
\]

To insert an ending as in \eqref{e:middle-global-end},
start again with $j$ alternating steps in $\alpha,\beta$.
Take the planar limit and let $w_*\to\infty$ at fixed
$j$. In units of $p$ the two speeds tend to $-1,1$
in the order of reflection, while the unused speed
tends to $-\infty$. The two coefficients in
\eqref{e:planar-return} tend to $2$ and $0$.
At a uniformly rotating unit column the first action
is Euclidean reflection across the perpendicular line.
Thus after $j$
steps the two columns in order of positive and
negative speed become up to signs
\[
                   A_j,\quad A_{j+1},\qquad
              A_n=(\cos nz,-\sin nz)^t .
\]
Indeed reflecting $A_{n-1}$ in this way at $A_n$
gives $-A_{n+1}$. The unused column is still $C$.

Next reflect in $C$, ending an era. This acts on
both other columns in the limit by the invertible
matrix $M=I-\tfrac43 CC^t$. In units of $pw_*$
the new speeds in order $C,A_j,A_{j+1}$ tend to
$(1,-2,-2)$. At finite large $w_*$ the row from
$A_j$ contracts more slowly. Choose $n=j$ or $j+1$
according as the preceding transition, if present,
continues or ends an era. For the remaining $k$
steps alternate the row from $A_n$ and that from $C$,
starting with the former.

To see that every required twist stays nonzero, use
$\tau=nz$ in the limiting calculation as $j\to\infty$.
At any phase the jets of $M,C$ in $\tau$ approach
those of constants, uniformly in $z$. With these
constants frozen, applying $M^{-1}$ gives the pair
$A_n,-3C$. After a constant rotation and phase shift
these are the planar directions of
\eqref{e:periodic-minors} at $w_*=1$. All required
twists in $\tau$ are therefore bounded away from
zero, uniformly by compactness. This proves regularity
by choosing $j$, then $w_*$ sufficiently large and
finally $\delta$ small.

\subsection{Two endings separated by one transition}

To put the extra ending at $k-1$, take $k\ge2$.
After reflecting in $C$ let $P,Q$ be the columns from
$A_j,A_{j+1}$, choosing signs as in their limits.
Reflect first in $P$ and then alternate the row from
$Q$ and that from $P$ for $k-1$ more steps. The first
of these $k-1$ steps uses the faster contracting row.
Its twist becomes small near the two phases where the
columns line up. We check all ensuing twists there
by a positive moment calculation.

Apply a common constant reflection of the plane so
the limits of $P,Q$ are $M_0 A_j,M_0 A_{j+1}$, with
$M_0$ given by $M$ followed by this reflection and
$\det M_0=1/3$. Put $D=\det(P,Q)$ and
\[
 T=\frac{P'-(p_P'/2p_P)P}{\det(P,P')},\qquad
 \eta=1-\frac{4\nu_P}{\nu_Q+3\nu_P}.
\]
Here $\eta=1/(4(w_*+j)+1)$ and the columns are
analytic in $\eta$ at zero.
By \eqref{e:planar-return} the column to be used next is
\[
             Z=\eta Q+(1-\eta)DT .
\]
At $\eta=0$ we have $D=-\sin z/3$. For large fixed
$j$, $p_P>0$ and the pair $T,P$ at $\eta=0$ has
strictly positive planar twists through the prescribed
alternating steps. Indeed freezing $M_0$ in the variable
$jz$ gives, up to a common orientation preserving linear
map and constant multiples, two perpendicular uniformly
rotating columns. Off the zeros of $D$ this gives
the same strict signs for the limiting pair $Z,P$.

Near each simple zero take $t=z-z_0(\eta)$ measured
from the moving zero. By a linear map of determinant
one arrange $P(0)=(0,-1)^t$. Use \eqref{e:hankel}
for $Z,P$ as transverse columns in coordinates with
$t$ last. More explicitly, use forms with zero last
coefficient, so $J=\det(Z,P)=-D$, $X=J\partial_t$
off $t=0$, and the three dimensional twist is the
negative of the planar one. Normalize the speeds
to set the second parameter to one. The first parameter
in \eqref{e:hankel} tends to $-3/2$ since the positive
and active speeds after reflecting $P$ are in the
limiting ratio $1:-3$. Thus $\rho\to-2$ and
$\partial_r=\partial_t/2$.

In that formula $A=(Z)_1$ has a simple zero at $t=0$
and $\kappa=(Z)_1(P)_1/J=O(t)$. The initial quotient
$f_0=(Z)_2/(Z)_1$ has a simple pole with residue
$3\eta+O(\eta^2)$. Indeed $\det(P,T)=1$ and at
$\eta=0$ the multiplier of $P$ in $Q$ at the zero is
$\cos z_0$, while $D'=-\cos z_0/3$.
For the Hankel matrix $H(\eta)=(f_{i+l+1})$ of any
required order set $B=\diag(t^{i+1})$, starting at
$i=0$. Then
\[
    B H(\eta) B=B H(0) B+
              \eta\big(K+O(|t|+\eta)\big),\qquad
    K_{il}=\frac{(2)_{i+l}}{2^{i+l+1}(4)_{i+l}} .
\]
Indeed $t^{n+1}f_n$ is analytic by the recurrence
before \eqref{e:hankel}. At $t=0$ its coefficient
of $\eta$ is $3n!/(2^n(3)_n)$, since the quadratic
term contributes only from order $\eta^2$.

The matrix $K$ is positive definite by the beta
moments with parameters $(2,2)$. So is $H(0)$ through
$t=0$. In fact the projective coefficients at
$\eta=0$ are those of $T,P$, since the factor $D$
cancels. The leading minors are positive by
\eqref{e:hankel}, as the active speeds and three
dimensional twists are both negative at every step.
This proves positive definiteness after multiplication
by $B$ for small $\eta>0$. At order $m'$ the factor
$(\det B)^2$ cancels exactly the zero of
$A^{2m'}J^{m'(m'-1)}$. Hence each determinant ratio
stays strictly positive through $t=0$. Applying
\eqref{e:row-reflection} successively and using
continuity gives the required nonvanishing also
at the two alignments.

\subsection{Three consecutive endings}

For \eqref{e:three-global-ends} put $u=w_*>0$
small and keep the first two planar directions
$(1,0)^t,A$. Replace the third by
\[
          C=(R/u,1)^t ,
\]
where $R$ is smooth, positive, uniformly small,
with $R'\le1$ and a strictly positive smooth limit
as $u\to0$. Reflect first in $A$, then in the other
two columns in either order. Normalize the last two
to approach the same vector. The second reflection
then almost annihilates the third column.
Its first variation will give the last twist.

Consider the order $A,(1,0)^t,C$. Put
$k=4(1+u)/(3+2u)$ and $B=\mathcal L_k(A)(1,0)^t$.
Then $p_A=1$ and $p_B=k(1+(k-2)c^2)>0$. After
the two steps the last column is
\[
   M(u)(R/u,1)^t,\qquad
   M(u)=\mathcal L_{4/(4+u)}(B)
                          \mathcal L_{4/(3+u)}(A).
\]
The first column of $M(0)$ vanishes since
$\mathcal L_1(B)B=0$. The limiting column is therefore
$P=\partial_u M(0)(R,0)^t+M(0)(0,1)^t$ with $R$
taken at its limit. Its twist is
\[
 -\det(P,\partial_z P)-R'/12,\qquad
 -\det(P,\partial_z P)=
     \frac{s^4+s^2+5/2}{(1+2s^2)^3}+O(R)
\]
where $\partial_z$ holds $R$ fixed. Indeed the coefficient
of $R'$ is $\lim_{u\to0}\det M(u)/u=-1/12$.
For the constant term substitute
$M(0)(0,1)^t=(B'-p_B' B/(2p_B))/(3p_B)$ at $u=0$.
The fraction is at least $1/6$, proving strict positivity.

The other order has the same limit after rescaling.
After reflecting in $A$, denote the images of
$(1,0)^t,(u/R)C$ by $B_1,C_1$. They differ by $O(u)$
in all fixed orders. The coefficients for reflecting
one in the other are $4/(4+u)$ and $4(1+u)/(4+3u)$,
whose sum is $2+O(u^2)$. The resulting columns sum
to $O(u^2)$. Indeed $\mathcal L_k(P)P=(1-k)P$,
and the two actions on $B_1-C_1$ differ by $O(u^2)$.
Multiplying the second result by $-R/u$ gives the
same limiting column, also in first derivatives.

\subsection{Prescribing the third direction}

We realize this calculation by solving
\eqref{e:periodic-momentum} with
$b_0=d_1=1$, $d_0=0$, $b_1=-f$. Write $F=hq+afr$.
The equations become
\[
       \eta_z=0,\qquad \eta_x=f_z,\qquad
              F_z+(ar)_x=a_Y+\eta_Y .
\]
It suffices first to produce periodic $H_0,\phi,L$
with
\begin{equation}\label{e:profile-drift}
 H_0\dd\phi-\dd L=f'(z)\dd x+F'(z)\dd Y,\qquad
 F=h_* f G,\qquad G=\cot z+\frac{a_*R}{u h_*},
\end{equation}
where $f/\sin z$ extends as a strictly positive function
and $\phi$ has zero $x$ mean. Indeed put
$a=a_*+\delta\phi$, $H=H_0/\delta$ and
$ar=a_*R/u+\delta\partial_x^{-1}\phi_Y$
using the zero mean primitive. Then $q\to f\cot z$,
$r\to R/u$ as $\delta\to0$.

To obtain \eqref{e:profile-drift}, let $b=1/(2|h_*|)$
and take $G$ to be $\cot z+\epsilon$ flattened very
near the values $b,-b$, with $\epsilon>0$ small.
More precisely compose with a smooth nondecreasing
function equal to the identity outside intervals of
radius $\epsilon/4$ about $\pm b$, constant $\pm b$
on smaller intervals there and with derivative the
square of a smooth function. Such a modification
is obtained by integrating an even square around
each centre with unchanged integral. Use translates
of the same modification for all small $u$.
Thus $R=(uh_*/a_*)(G-\cot z)$ has the required
bounds. In the modified intervals
$R'\le(uh_*/a_*)\csc^2 z<1$ for small $u,\epsilon$,
since $uh_*/a_*\to1/2$ and $b\to1/2$.

On the four successive arcs, starting with the one
through $z=0$ and cutting in the four flat intervals,
take $f$ as in the table. The other entries give
$F'=c_i f'$ and the sign $\sigma_i$ of $f'$ off the
flat parts.
\[
 \begin{array}{c|cccc}
 i&1&2&3&4\\ \hline
 f&1/G&1/(2b-G)&-1/(3G)&-1/(G+2b)\\
 c_i&0&-1&0&1\\
 \sigma_i&1&-1&-1&-1
 \end{array}
\]
The values match at all cuts. The two poles of $G$
give simple zeros of $f$ with the desired signs.
On each arc write $f'=\sigma_i g_i^2/2$ with
$g_i$ smooth supported inside that arc. For
$\psi_i=x+c_iY$ put
\[
 H_0=\sum g_i\cos\psi_i,\quad
 \phi=\sum\sigma_i g_i\sin\psi_i,\quad
 L=\tfrac14\sum\sigma_i g_i^2\sin(2\psi_i).
\]
Disjoint supports give \eqref{e:profile-drift}.

Finally approximate $g_i,R$ by trigonometric polynomials,
preserving $\int g_i^2$ and all the relations
$\int g_i g_j=\int g_i'g_j=0$ for $i<j$. These finitely
many constraints have independent differentials at the
smooth profiles. In each component the functions $g_j,g_j'$
on their separate supports are independent. We may
include any finite jets at one point, since point
distributions are independent of these smooth functions.
Thus first approximate a finite set of variations
giving an invertible derivative by trigonometric
polynomials and use the implicit function theorem
to correct the approximation.

Keep $H_0,\phi$ as above and solve $L_z=H_0\phi_z$
with the original $z$ mean, possible by the derivative
orthogonality. The means of $\eta_x,\eta_Y$ remain
zero by the other integral relations. Thus integrate
$f_z=\eta_x$, $F_z=\eta_Y$ with their original means
and recover $r,q$ as before. This gives analytic
free data arbitrarily close in the required finite
orders at fixed small $u,\delta$.

We may impose \eqref{e:torus-rank} for
$E=\ell^{-1}\partial_z$. At a point with $g_1'\ne0$
keep the jets of $g_2,g_3$ through order three zero.
Make $g_4,g_4'''$ slightly nonzero there with
$g_4'=g_4''=0$. At $x=0,Y=\pi/4$ we then have
\[
 a_z=a_{zz}=a_{zY}=0,\qquad a_{zzz}a_Y a_{zx}\ne0 ,
\]
which proves the rank assertion.
\section{A Kasner end with three independent lengths}\label{s:weighted}

The free rows at the end of a finite sequence have widely
different lengths. We need the same accuracy in the
metric relative to each row and in the mixed velocity
in the original coordinates.

\begin{proposition}\label{p:weighted}
Let $\theta$ be an oriented analytic coframe on $\TT^3$,
$W(\theta_1)=0$, and let $K=\diag(p,-m,-n)$ be analytic
with $m,n>p>0$. Assume the free constraints and speeds
in a sufficiently small neighbourhood of a fixed such
triple $K_*$. For any sufficiently small positive constants
$\lambda_i$ there is an analytic vacuum solution for $t\ge0$
with asymptotic rows $\lambda_i\theta_i$ and speeds $K$.
Write
\[
 \begin{gathered}
 s_i=\lambda_j\lambda_l\quad(\{i,j,l\}=\{1,2,3\}),\quad
 \eta=\max\lambda_i^2,\quad \sigma_{ij}=\min(s_i/s_j,s_j/s_i),\\
 g=(m_*+n_*,n_*-p_*,m_*-p_*),\quad z=\min(m_*,n_*)-p_*,
                   \qquad b=2(z+2p_*) .
 \end{gathered}
\]
In the notation of \eqref{e:fields} with
$f=(\det\theta)\theta^{-t}$ and $L_0=\diag(s_i)$,
on a common complex strip one has
\begin{equation}\label{e:weighted-end}
 \begin{aligned}
 D&=L_0 e^{-\cG(K)t}(I+P)f,\qquad k=K+V,\\
 |P|+e^{bt}\sum_{A=2,3}|P_{A1}|&\le C\eta^2 e^{-zt/2},\\
 |V_{ij}|&\le C\eta^2\sigma_{ij}e^{-(|g_i-g_j|+z)t}.
 \end{aligned}
\end{equation}
At $t=0$ in the rows $\lambda_i\theta_i$ the metric
is $I+O(\eta^2)$, and in coordinates
$\mathcal V=\theta^{-1}K\theta+O(\eta^2)$.
The total causal displacement is $O(\eta)$.
\end{proposition}

\begin{proof}
For distinct $i,j,l$ the four bounds needed are
\[
 s_i\le\eta,\quad s_i s_j/s_l=\lambda_l^2\le\eta,\qquad
 s_i s_j\le\eta^2\sigma_{ij},\qquad s_l\le\eta\sigma_{ij}.
\]
The last follows by applying the second twice. Write
$d_i=s_i e^{-g_i t}$, $P_{A1}=e^{-bt}U_{A1}$ for
$A=2,3$ and $P_{ij}=U_{ij}$ otherwise. For $U,\partial U$
small, a repeated index connection or lapse gradient
in \eqref{e:R} carries a factor $d_i$ in the free direction.
A distinct index bracket carries $d_jd_l/d_i$. For $i=1$
it has the additional factor $e^{-bt}$, since setting
$P_{A1}$ and its derivatives to zero leaves the last
two rows tangent to the integrable plane. By
$g_j+g_l-g_i=-2(K_*)_{ii}$, these latter brackets
are bounded by $C\eta e^{-2(z+p_*)t}$ before allowing
for variation of speeds. Take the speed neighbourhood
and complex strip small enough that all such changes
and polynomial derivative losses cost at most $Ce^{zt/10}$
in the curvature expression.

The right hand side $\mathcal F$ of the last line of
\eqref{e:R} satisfies the coefficient estimate
\[
 |\mathcal F_{ij}|\le
 C\eta^2\sigma_{ij}e^{-(|g_i-g_j|+19z/10)t}.
\]
It is affine in second derivatives. For the diagonal
use any two factors. Off the diagonal, parity under
frame sign changes requires either $d_i d_j$ or
$d_l\eta e^{-2(z+p_*)t}$. Now
$\min(g_i+g_j,g_l+2(z+p_*))=|g_i-g_j|+2z$.
Use the symmetric part on independent jets.

Put $V_{ij}=\eta\sigma_{ij}e^{-(|g_i-g_j|+z)t}Z_{ij}$.
In
\[
 P'=-e^{\cG(K)t}L_0^{-1}\cG(V)L_0 e^{-\cG(K)t}(I+P)
\]
we have $\sigma_{ij}s_j/s_i\le1$. In component $A1$
the direct term gains $2(g_1-g_A)\ge b$ in the exponent
and every other term contains $P_{B1}$ with $B>1$.
Differentiate the equation for $U$ once and take
$U,\partial U,Z$ as independent. We obtain a first
order quasilinear system whose constant diagonal terms
are $0,b,|g_i-g_j|+z$ and whose remaining coefficients
are $O(\eta e^{-zt/2})$.

For a periodic function take the norm
$\sum_\xi|\widehat f_\xi|e^{r|\xi|_1}$.
The sum of the norms of spatial derivatives equals
the radius derivative of the norm. On a smaller strip
the coefficient bounds hold in this norm by Fourier
decay and Cauchy estimates in the independent variables.
Project to $|\xi|_1\le j$ and solve backwards from
zero at $T$. The diagonal is then nonpositive. For
the remaining terms the norm bound is
$B(t)(1+\partial_r E)$ with $E$ the sum of the norms
and $B=C\eta e^{-zt/2}$. Taking
$r(t)=r_0-2\int_t^\infty B(s)\,\dd s$ gives
$E\le\int_t^\infty B(s)\,\dd s$.
On a smaller strip let $j,T\to\infty$ along a convergent
subsequence on compact time intervals. The auxiliary
derivative error has a homogeneous ODE with the same
diagonal and an integrable perturbation, hence vanishes
by its limit. Integrating the $P$ equation again gives
\eqref{e:weighted-end}. Local analytic Cauchy uniqueness
gives joint analyticity. The same radius estimate for
differences from a late slice gives uniqueness with
the indicated bounds.

The scalar constraint tends to zero. In coordinate
momentum, remove the free exponential from the terms
containing $K$. These give the free momentum of the
frame $(I+P)f$ with speeds $K$ since the differential
of the null constraint vanishes along the labels.
Constant changes of row lengths preserve free momentum.
For the terms containing $V$ divide out the corresponding
optical factor $d_j$. Repeated indices use
$d_i|V_{ij}|/d_j\le C\eta^2e^{-zt}$ and distinct ones
use $g_j-2(z+p_*)-|g_i-g_l|\le0$. Both constraint errors
are thus $O_\lambda(e^{-zt/2})$ on a smaller strip.
Multiply the scalar error by $e^{zt/4}$ in the coordinate
version of \eqref{e:constraint-prop}. Off the diagonal
all coefficients with one derivative are now
$O_\lambda(e^{-zt/4})$. The same shrinking radius estimate
from infinity on a sufficiently late interval forces
zero. Uniqueness gives the constraints throughout.

Finally $L_0 P L_0^{-1}$ has equation with coefficient
$-e^{\cG(K)t}\cG(V)e^{-\cG(K)t}=O(\eta^2 e^{-zt/2})$
multiplying $I+L_0 P L_0^{-1}$. Integrate from infinity.
Using $N^2=\det D$, $\gamma=N^2D^{-1}D^{-t}$
and $\mathcal V=D^t kD^{-t}$ now gives the two initial
estimates. Also $|D|\le C\eta e^{-zt/2}$, $N$ is
integrable and Gauss and Codazzi give
$N^2\cW\to(\tr K)K-K^2$.
\end{proof}

We will use this proof after a translation to $t=TL$
with lengths $\lambda_i(x)=e^{-L b_i(x)}$,
$b_i(x)=d_i^0-TK_{ii}(x)$ for constants $d_i^0,T$.
Suppose $b_{i*}>0$ and $|b_i-b_{i*}|\le\delta$ on
the strip. Retain the true $s_i(x)$ in the optical frame
and use constant reference weights in the estimates.
Each $s_i^{\pm1}$ differs by a factor at most
$e^{2\delta L}$ from its reference, with fixed derivatives
costing additional powers of $1+L$. The coefficient
bounds use only a fixed number of these factors and
two derivatives, so it suffices to multiply $B(t-TL)$
by $C(1+L)^C e^{C\delta L}$. Choose $C\delta$ smaller
than a tenth of the least reference depth. Both initial
errors are still exponentially small in $L$ and the
strip can be kept fixed. The free momentum identity
uses first removal of the time translation $TL$,
leaving the constant log lengths $-L d_i^0$. Constraint
propagation from infinity is applied separately at each
fixed $L$.
\section{Passing through equal lengths}\label{s:kinetic}

When following the solution backwards, the two shorter
rows can exchange order at a curvature maximum. Even
all three lengths can coincide between two maxima.
We keep the full kinetic energy between curvature
windows and the full transverse kinetic energy inside
each window. Use the triangular notation
$a,b,c,C,q,\chi,w$ of Section~\ref{s:polynomials}.

\subsection{Two exact solutions}

Let $\Theta=T C$ with $T$ lower unit triangular,
chosen so that
\[
 M=C^{-1}\begin{pmatrix}
 \nu_1&0&0\\ k_b/2&\nu_2&0\\ p_\chi/2&p_w/2&\nu_3
 \end{pmatrix}C=\Theta^{-1}\diag(\nu)\Theta .
\]
For distinct velocities let $\mathcal K$ send free
variables $(L,C,\nu,p)$ to the actual triangular
variables of
\begin{equation}\label{e:all-kinetic}
 \gamma=\Theta^t\diag(e^{2L_i})\Theta,\qquad \mathcal V=M .
\end{equation}
It preserves the canonical one-form, since
\[
 \tr((M-I\tr M)\gamma^{-1}\delta\gamma)
 =2\sum_i(\nu_i-\tr M)
                   \big(\delta L_i+(\delta\Theta\,\Theta^{-1})_{ii}\big)
\]
and $\delta T\,T^{-1}$ has zero diagonal. This is the
free canonical form after substitution. Taking a spatial
derivative gives the momentum identity. Thus
$L=L^0+t\nu$ gives the exact kinetic evolution. A row
permutation just requires another triangular decomposition
with log absolute pivots added to the lengths. For an
adjacent exchange with $T_{i+1,i}=v$ the active factor
is $2(\nu_{i+1}-\nu_i)v$ and the shift of the triangular
entry is $1/v$, giving the completed swap.

Here and below let $B$ denote a polynomial bound in
a large scale $R$, allowed to increase. Suppose all
initial triangular variables, reciprocal speed gaps,
and reciprocal leading minors of every row permutation
of $\Theta$ are bounded by $B$. The actual log lengths
$\ell_i$ are the decreasing rearrangement of $L_i$
up to $O(\log B)$. The exponentials $e^a,e^b$, the
actual unit triangular matrix $C'$ and momenta are
bounded by $B$. Indeed the leading minors are
\[
  \sum_{|I|=k}e^{2\sum_{i\in I}L_i}\det(\Theta_{I,1:k})^2 .
\]
Divide by the largest exponential, also for the mixed
minors used to recover $C'$, then read the momenta
from $C'M(C')^{-1}$. In the inverse direction read
$\Theta$ using the spectral projections of $\mathcal V$
and triangular normalization. With $A=\Theta(C')^{-1}$,
\[
                     e^{2L_i}A_{ij}=e^{2\ell_j}(A^{-1})_{ji}.
\]
For each $i$ choose $j$ with $|A_{ij}(A^{-1})_{ji}|\ge1/3$.
Taking logarithms recovers $L_i$ with polynomial bounds.
Keeping the normalizing terms at the real centre fixed
gives holomorphic maps in both directions on complex
balls of radius at least $1/B$, also through equality
of lengths.

Let $\mathcal K_\perp$ use only the last two rows,
with $T_{32}=p_w/(2(\nu_3-\nu_2))$, leaving
$L_1,q,\chi,\nu_1,p_q,p_\chi$ fixed. It commutes with
$\Psi_c$ in \eqref{e:three-pulses}, since the two
transverse log lengths and velocities receive equal
increments from $\Psi_c$. The preceding two dimensional
calculation and \eqref{e:three-pulses} therefore solve
exactly the evolution of
\[
 \langle\nu,\nu\rangle+
              \tfrac12 e^{2a}p_w^2+\tfrac12 e^{2c}k_c^2
\]
by $\mathcal K_\perp\Psi_c$ on a free line. The curvature
impulse changes $p_q,p_\chi$ after solving the pointwise
equations. For nonzero $k_c$ and incoming $d=2\nu_1>0$
the inverse uses
$d=\sqrt{(d')^2+k_c^2 e^{2c'}}$, where primes denote
output. In the incoming half use
$J=k_c e^{2c'}/(d+d')$ and $c=c'+\log(2d/(d+d'))$.
In the outgoing half use $-d$ in these two formulas
then reverse the completed reflection. These choices
avoid cancellation and give polynomial bounds in
both tails and at the maximum for $d,|k_c|$ bounded
below by $1/B$. On a single weak tail the same formulas
with the sign of $d'$ allow $k_c=0$.

When $L_2,L_3\le L_1-D_0$ for $D_0\ge c_0 R$,
\begin{equation}\label{e:kinetic-overlap}
                  \mathcal K-\mathcal K_\perp=O(B e^{-2D_0})
\end{equation}
on the same free variables. Indeed write $v$ for the
lower two entries of the first column of $T$ and
$D_\perp=\diag(e^{2L_2},e^{2L_3})$. Eliminating the
first row gives the block
\[
 T_\perp^t\left(D_\perp-
 \frac{D_\perp v v^t D_\perp}{e^{2L_1}+v^t D_\perp v}\right)T_\perp .
\]
The second term has relative size $O(B e^{-2D_0})$.
The normalized minors give the same precision for
positions and the common lower mixed matrix recovers
the momenta. If also $L_1\le-D_1$ with $D_1\ge c_0R$,
the single root map in the corresponding tail differs
from identity by $O(B e^{-4D_1})$ with fixed derivatives.

\subsection{Analytic propagation in either direction}

On a complex spatial polydisk of radius at least $1/B$
consider a model interval of length at most $B$, with
the preceding bounds throughout. For a fixed $\delta>0$
suppose the actual triangular variables of the model
satisfy one of
\begin{equation}\label{e:two-intervals}
 \begin{array}{c|c|c}
 \mathcal K &\Re c,\Re(b+c)\le-\delta R & |e^a|,|e^b|\le B\\
 \mathcal K_\perp\Psi_c &\Re b,\Re(b+c)\le-\delta R & |e^a|,|e^c|\le B .
 \end{array}
\end{equation}
Analytic data at either end within $\epsilon_0\le e^{-c_0R}$
of the model give a full spatial evolution with error
\begin{equation}\label{e:kinetic-propagation}
                         B\epsilon_0+e^{-c_1R}
\end{equation}
on a smaller disk of radius at least $1/B$, including
any fixed order of differentiation on further interior
disks. Constants in the exponential may decrease.
The proof also works for $B=\exp(R^{o(1)})$ and
additional analytic parameters with the same bounds.

In fact write $g=(\ell,w,q,\chi)$ and $m$ for the
momenta including the speeds. The position equations are
\[
 \ell'=\nu,\qquad w'=e^{2a}p_w,\qquad
        (q',\chi')=(1,w)e^{2b}k_b+(0,1)e^{2(a+b)}p_\chi .
\]
By the curvature weights of Section~\ref{s:polynomials}
all omitted terms have coefficients $O(B e^{-\delta R})$
on a smaller neighbourhood. The momentum equations are
affine in second spatial derivatives of positions, at
most quadratic in first derivatives and in momenta,
and contain no momentum derivatives. Set
$\epsilon=e^{-\delta R/100}$.

For the first interval write $(g,m)=\Phi_t(Y)$ for
the free translation followed by $\mathcal K$. Adjoin
the variables $\epsilon^{j_i}\partial g_i$ with weights
$1,2,3,3$ in the displayed position order. The equation
for $Y$ uses only the omitted terms multiplied by
$(D\Phi_t)^{-1}$. Substitute the new variables and
their first derivatives. At most ten inverse powers
of $\epsilon$ are needed. In the differentiated position
equations a position derivative on the right has
strictly lower weight, and a momentum derivative is
taken using $\Phi_t$ with the full weight in front.
The enlarged system is first order with coefficients
$O(B\epsilon)$. Compatibility of the adjoined derivatives
follows in the same triangular order.

For the second interval put
$\xi=(q,\chi)$, $P=(p_q,p_\chi)$,
$z=(\xi,\partial\xi)$, $u=(\ell,\nu,w,p_w)$.
The model holds $z$ fixed and gives $u=\Phi_t(Y,z)$
pointwise. Take $z,Y,\epsilon P$ and the weighted
derivatives of $\ell,w$ as unknowns. Differentiate
the small position rates of $\xi$ to obtain $z'$
by the chain rule. In $Y'$ apply $(D_1\Phi_t)^{-1}$
to the remainder in $u$ minus $D_2\Phi_t\,z'$.
The main impulse in $\epsilon P$ uses only
$\partial z,\partial\ell_1$ in addition to the
pointwise variables. In this term differentiate
$\Phi_t$ directly, retaining the prefactor $\epsilon$.
The weighted derivative equations proceed as before,
since $\nu,p_w$ are recovered from $Y,z$. Thus again
all coefficients are $O(B\epsilon)$ and the derivative
identities are preserved.

Subtract the initial functions. In the norm given by
absolute Taylor coefficients times $r^{|\alpha|}$
summed over all powers, the right side for the increment
$v$ is bounded by $B\epsilon(1+\partial_r\|v\|_r)$
on joint smaller disks by Cauchy estimates. Truncate
the Taylor degrees and decrease $r$ at speed $2B\epsilon$
in the direction of integration. The radius loss and
increment are at most $O(B^2\epsilon)$, within the
available margins. Pass to the limit on smaller disks
by compactness. This proves \eqref{e:kinetic-propagation}
directly for the first interval, and for $u,z$ on
the second, with $|P|\le B$. Integrate the unscaled
$P$ equation once more. Its main impulse is independent
of $P$ and its arguments have the asserted accuracy
by Cauchy estimates. This gives the same bound for
$P$ and completes the comparison. Constraints propagate
by \eqref{e:constraint-prop}.
\section{A prescribed number of passages for all geodesics}\label{s:global-m}

\subsection{Realization of a regular sequence}

Start with oriented analytic free vacuum data $(\theta,\nu)$
on $\TT^3$ and a fixed sequence of $m$ ordinary reflections.
Assume all active twists are nowhere zero, the last
positive row is integrable, and at every step the
speeds are distinct and nonzero. Let $W_j$ be the
product of the first $j$ linear velocity operations,
including permutations, with $W_0=I$. Denote the
corresponding free rows and speeds by $\theta^{(j)}$
and $\nu^{(j)}=W_j\nu$. Use positive orientation
throughout. Suppose $\nu$ is sufficiently close to a
reference triple with these strict orderings.

\begin{proposition}\label{p:global-return}
For all sufficiently large $L$ there is an analytic
vacuum solution on $0\le t<\infty$ with asymptotic
rows $e^{-L(W_m\one)_i}\theta_i^{(m)}$ and velocities
$\nu^{(m)}$. Its initial data satisfy
\begin{equation}\label{e:global-surface}
 e^{2L}\gamma(0)=\theta^t\theta+O(e^{-cL}),\qquad
 e^{-L}K_{\rm g}(0)=
      \frac{\theta^t\diag(\nu)\theta}{\det\theta}+O(e^{-cL}).
\end{equation}
The estimates allow any fixed finite order. All future
inextendible causal curves from this surface see exactly
the $m$ passages on spacelike analytic graphs, separated
by at least $cL$ in harmonic time. They have total label
displacement $O(e^{-cL})$ and reach a nonflat Kasner
limit with $|\II|\to\infty$. For geodesics the affine
distance is finite.
\end{proposition}

\begin{proof}
At $s=t/L$ the depths of the three free rows in
interval $j$ are
\[
                   b^{(j)}(s)=W_j\one-s\nu^{(j)} .
\]
Indeed multiplying the input rows by $e^{l_i(x)}$
in \eqref{e:row-reflection} changes $v$ by $e^{-l_i}$
on the active axis, the two terms containing the
length derivative cancelling. The log factors thus
undergo the velocity reflection. The actual free
rows in the interval are
$e^{-L b^{(j)}_i(s)}\theta_i^{(j)}$. Free momentum is
preserved by the initial constant scaling, translation
and reflection.

At the reference triple start at $(1,1,1)$. Only the
positive velocity can bring a depth to zero. Reflect
there. The other two depths are strictly positive,
and the axis that just reached zero now goes deeper.
This gives ordered times $0<s_1<\cdots<s_m$.
Choose $T$ after the last hit and before the next zero.
Take disjoint small closed windows around the hits
with the other two depths positive and greater than
the active depth by a fixed margin on either side.
Off the windows all three depths have positive lower
bounds, with overlap at the ends. The same margins
hold after a small change of speed. The actual centre
in a window, with incident axis $i$, satisfies
\begin{equation}\label{e:global-centre}
 2\nu_i^{(j)} t
   =2L(W_j\one)_i+\log\left|\frac{4\nu_i^{(j)}}
                                   {W(\theta_i^{(j)})}\right|.
\end{equation}
Its distance from both ends is at least $cL$.

Apply Proposition~\ref{p:weighted} with the translation
to $TL$ and $d^0=W_m\one$. To return from there,
at any label make a fixed volume preserving linear
change so that the leading minors in all row orders
for the finitely many coframes are nonzero. This is
a finite intersection of open dense polynomial
conditions. A finite covering suffices, with bounded
inverses of these minors. Use complex balls of radius
$L^{-C}$ so the phases in the length exponentials
vary by a small amount. All costs in
Section~\ref{s:kinetic} are polynomial.

Between windows use \eqref{e:all-kinetic}, factoring
the unscaled rows first and absorbing log absolute
pivots into the lengths. The normalized minor formula
gives the first line of \eqref{e:two-intervals} with
$R=L$. At $TL$ the metric error in the individual
row units preserves each normalized minor to exponential
accuracy, and the coordinate mixed matrix gives the
same accuracy for momenta. In a window put the active
axis first and use $\mathcal K_\perp\Psi_c$ on the
incoming line. If $z$ is the left side of
\eqref{e:global-centre} minus the right side, the
active log length decreases by $\tfrac12\log(1+e^{2z})$
and the transverse log lengths increase by the same
amount. Thus the active row remains longer than either
of the other rows by an exponential factor, and $e^c$
is bounded. The second line of \eqref{e:two-intervals}
holds, with the transverse minor estimates through
any exchange. The contact factor stays away from zero
and the impulse costs only polynomial factors.

At the end of the window on the later side use the
completed reflection, and on the earlier side the
incoming line. In both tails use \eqref{e:kinetic-overlap}.
The errors are exponentially small with the necessary
spatial derivatives. Applying \eqref{e:kinetic-propagation}
backwards a fixed finite number of times retains
exponential accuracy. On overlaps the solutions agree
by analytic uniqueness from the common final data.
The initial kinetic solution has metric
$e^{-2L}\theta^t\theta$ and mixed velocity
$\theta^{-1}\diag(\nu)\theta$. Recovering $K_{\rm g}$
with $N=\sqrt{\det\gamma}$ gives \eqref{e:global-surface}.

In the triangular frames the optical speeds carry
products of two row lengths. Repeated index brackets
carry the same factors, and distinct ones carry
squares of row lengths. Thus all are exponentially
small except the active bracket in a window. The
orthonormal velocity entries use bounded length
ratios. In the kinetic intervals diagonalize the
exact model. In a window diagonalize its transverse
block. Both transverse speeds gain
$\nu_i^{(j)}(1+\tanh z)$ and the active speed is
$-\nu_i^{(j)}\tanh z$, with bracket
$\pm2\nu_i^{(j)}\sech z$. The remaining off-diagonal
entries are exponentially small by the length gap.
All optical derivatives cost an exponentially small
factor against polynomial bounds. Hence Gauss and
Codazzi give the pulse of \eqref{e:pulse} with
exponential precision also in the phase derivative
along every causal direction. The label dependence of
the phase costs only $O(L)$ against the exponentially
small speed. Lemma~\ref{l:read} counts one passage per
window at each fixed label and none between or after
them, using \eqref{e:weighted-end} for the final tail.
At a crossing $\dd\Im\SI$ is timelike since its
derivative has strict sign on the full future cone.
The implicit function theorem gives a spacelike
analytic graph over the torus. The same argument gives
the ending graph precisely on the inversion branch.

The finite strips and the tail give the asserted
displacement. A causal curve reaching finite $t$ has
a limiting point by bounded speed and can continue.
Thus every future inextendible one traverses each
window. It crosses the graph just once by the strict
orientation, also for absolutely continuous curves.
On a compact time strip a geodesic continues as well,
since $\dd\log(\dd t/\dd\lambda)/\dd t$ is bounded by
the geodesic equation and the coordinate speed bound.
On a null geodesic write
$E$ for the normal energy and $n$ for its unit spatial
direction. Then $\dd t/\dd\lambda=E/N$ and
$(\log E)'=-k(n,n)-n^iD_i\log N$.
Since $-\tr K-\max K_i>0$ at the end, $N/E$ decays
exponentially. For timelike geodesics use integrability
of $N$. The curvature assertion follows from the
last limit in Proposition~\ref{p:weighted}.
\end{proof}

\subsection{The times and the absence of symmetry}

\begin{proof}[Proof of Theorem~\ref{t:global-m}]
First take $w_*>0$, $w_*\ne1$. The limiting prescriptions
$0$ and $1$ follow by approximating with positive values,
from either side at $1$. Use the final coframes of
Section~\ref{s:inverse}. At a sorted angle $r>1$
the inverse step in the more slowly contracting row
gives $1+r$, that in the faster one $1+1/r$.
This gives \eqref{e:middle-global-end} for the
sequence constructed there. In \eqref{e:three-global-ends}
the inverse orders $\alpha,\beta,\gamma_0$ and
$\alpha,\gamma_0,\beta$ give respectively $r=2+w$
and $r=1+1/(1+w)$ at the middle transition.

For the first two lists of the theorem write
$(v,s_0)=(w,S^2)$ or $(-w/(1+w),S'^2)$ respectively.
Take final order $\beta,\alpha,\gamma_0$ or
$\gamma_0,\alpha,\beta$, allowing signs for orientation.
After $j$ inverse steps, exchanging the first two
axes each time, the velocities are
\[
         s_0\big(v+j,-1-v-j,-(v+j)(1+v+j)\big).
\]
At $j\ge2$ the incident angle is $v+j$. At $j=1$
it is $v+1$ for $v>0$ and $1/(v+1)=1+w$ for $v<0$.
The $j$th hit counted from the end occurs, to leading
order in $s=t/L$, at
\[
                s=\frac{2(m-j)+1}{s_0(v+j)} .
\]
Indeed the depth intercepts at a forward step change
by $(A,B,C)\mapsto(B+2A,-A,C+2A)$, starting at
$(1,1,1)$.

In every construction the nonvanishing twists make
the forward steps regular and bring us back to the
integrable positive row $\beta$. Choose $T$ for the
reference speeds just before the extrapolated depth
of $\beta$ reaches zero. Then a contracting row has
the unique largest depth, avoiding ties by a small
change of $T$. For \eqref{e:three-global-ends} it is
$\alpha$. Indeed in final order $\beta,\alpha,\gamma_0$
the intercepts $W_3\one$ are respectively
$(15,-9,23)$ and $(23,-9,15)$, and the depth of
$\alpha$ increases at rate $p(1+1/w)$.

In each case the strict bounds persist on a small
velocity neighbourhood.
Proposition~\ref{p:global-return} applies. At fixed
large $L$ the two sides of each crossing and the
derivative throughout its crossing interval have
strict margins on the whole causal cone. Finite time
continuous dependence in wave coordinates on compact
strips preserves these margins in sufficiently high
finite order. Pull back the time and label functions
by the comparison charts. Each future inextendible
causal curve must therefore have at least these $m$
crossings for every datum in the resulting neighbourhood.

It remains to exclude local symmetry. Put
$d=W_m\one$, $\lambda_i(t)=e^{-Ld_i+K_{ii}t}$
in final order, $I=\Re\II$, $J=\Re\SI$. On a bounded
interval just after $TL$,
\[
 \begin{aligned}
 \log I&=4L\sum d_i+\log I_0(w)-4\tr K(w)t+O(e^{-cL}),\\
 J&=J_0(w)+O(e^{-cL}),\qquad
 J_0(w)=\frac{27w^2(1+w)^2}{4(1+w+w^2)^3}.
 \end{aligned}
\]
Here $I_0$ depends only on $w$ since $\det\theta^{(m)}=p$.
These estimates hold with any required fixed derivatives.
Solve the leading formulas for $\widehat w,\widehat t$
as functions of $I,J$, using $J_0'\ne0$. For the
largest depth $i$ the factor
$\chi(I,J)=e^{-Ld_i+K_{ii}(\widehat w)\widehat t}$
approximates $\lambda_i(t)$ with exponentially small
relative error. On a level of $I$, $\dd t|_I=O(1+L)$
in the labels. The lapse correction to the induced
metric is therefore exponentially small in relative
norm. Its inverse multiplied by $\chi^2$ tends to
$E\otimes E$ where $E$ is the dual vector to the
row at largest depth, lifted to this level. Indeed
$\lambda_i/\lambda_j$ is exponentially small for
$j\ne i$.

By \eqref{e:torus-rank} the differentials of $a,Ea,E^2a$
are independent at one point. Since $J_0$ is a local
coordinate in $a$, the same rank holds for
$J_0,EJ_0,E^2J_0$. Move slightly to where $EJ_0\ne0$.
The triple
$J_0,(EJ_0)^2,2(EJ_0)^2E^2J_0$ still has rank three.
For $U=|\nabla_I J|^2$, $V=\langle\nabla_I J,\nabla_I U\rangle$
using the induced metric, the last two limits are
those of
\[
            \chi^2 U,\qquad \chi^4 V+
                                      \chi^2\partial_J(\chi^2)U^2 .
\]
This is an invertible triangular change together with
$I,J$. Thus the four original rational differential
invariants $I,J,U,V$ have full rank at some point.
After clearing denominators the exterior product is
analytic on the connected spacetime and nonzero on
a dense open set. Every local Killing field vanishes
there, hence identically on its domain.
\end{proof}
\section{Prescribing the reflections on an angle torus}
\label{s:angle-jets}

The normal derivatives at a single level of the incident
angle can determine a long sequence of twist signs. When
both contracting directions cross the level, one can
complete \emph{any} regular finite sequence to a last
passage at an arbitrarily prescribed later step. In fact
the odd and even derivatives give different freedoms.
The former determine the twists and the latter control
the direction which can become slow at a change of era.

Take a collar of $S=\TT^2\times\{0\}$ with normal coordinate
$x$ and volume $\dd x\wedge\sigma$, $\sigma=\dd y\wedge\dd z$.
Use $u=U+x$, $\nu=(u,-1-u,-u(1+u))$ with $U>1$,
and suppose the first $m\ge1$ ordinary steps and their
endpoint have distinct nonzero speeds at $U$. At vertex
$a$, starting with $a=0$, use ordered rows and write
\[
 r_i^{(a)}=X_i^{(a)}x,\qquad
 f_a=\frac{W(\theta_1^{(a)})}{4\nu_1^{(a)}} .
\]
Write $h_a$ for the new value of $r_1^{(a)}$ just after
the reflection, before the signed permutation.

\begin{theorem}\label{t:angle-jets}
Let $0\le l<m$. Prescribe on $S$ an oriented analytic
coframe and its normal derivatives through order $2l$
satisfying free momentum
through order $2l-1$. Suppose $f_a\ne0$ for $a<l$ and
$r_3^{(a)}\ne0$ for $0\le a\le l$. If $r_2^{(l)}\ne0$,
prescribe also arbitrary nowhere zero real analytic
functions on $S$ for all
\[
                 f_a,\ h_a,\qquad l\le a<m .
\]
There is an analytic free vacuum extension to a collar
on which $f_m=0$ and all $m$ steps are regular, with
both contracting directions transverse to the levels
of $u$ after step $l+1$ and at every subsequent vertex.

Allow $r_2^{(l)}$ to have zeros and prescribe just the
signs of $f_l,h_l$ for that step. The conclusion still
holds if the zero set contains no complete orbit of
$X_2^{(l)}$.

On a fixed inner collar these extensions give analytic
vacuum solutions with the estimates \eqref{e:global-surface}
at every sufficiently large $L$. Every future inextendible
causal curve from this collar sees exactly the $m$ passages
and ends in the prescribed Kasner regime. Geodesics have
finite affine length. One can arrange absence of local
Killing fields near the initial surface.
\end{theorem}

\subsection{The two normal derivatives}

At a reflection omit the vertex superscript, write
$(i,j,k)=(1,2,3)$, $D=\det\theta$, $f=f_a$,
$d_b=\nu_b+3\nu_i$, and $N_b=\theta_b\cdot\curl\theta_i$.
By \eqref{e:row-reflection} the new rows before
permutation are
\[
 \theta_i/f,\qquad f\theta_j+\tau\theta_i,\qquad
 f\theta_k+\rho\theta_i,\qquad
 \tau=\frac{N_j-\tfrac12 X_k\log|f|}{d_j},\quad
 \rho=\frac{N_k+\tfrac12 X_j\log|f|}{d_k}.
\]
The two other exterior fields are unchanged. Thus
\begin{equation}\label{e:angle-symbol}
\begin{aligned}
 h_a&=f^2r_i-f\tau r_j-f\rho r_k
       =\tfrac12 r_jr_k(d_j^{-1}-d_k^{-1})\partial_x f
                 +\cdots,\\
 4\nu_1^{(a+1)} f_{a+1}
      &=\frac{r_k^2}{2d_j}\partial_x^2 f+\cdots .
\end{aligned}
\end{equation}
In the second line the only term using second derivatives
of $f$ comes from $-fX_k\tau$. The dots allow tangential
derivatives of lower normal orders. More precisely the
coframe at vertex $a$ uses at most $2a$ initial derivatives.
At the top normal orders $2a+2,2a+3$ in the two lines
only the indicated terms contribute.

The momentum equations allow the required twist
derivatives. Let $e_b$ be dual to the initial coframe,
$\mu_b=\nu_b-\tr\nu$ at entry, and $H_{bc}$ the
components in that coframe of a variation of the next
normal derivative of row $b$. At order $q\ge1$ the
top terms in the momentum differentiated $q-1$ times,
evaluated in the frame and multiplied by $D$, and the
corresponding twist variation are
\begin{equation}\label{e:angle-momentum}
 \sum_b(\mu_b-\mu_c)r_b H_{bc}
      -r_c\sum_b\mu_b H_{bb},\qquad r_3H_{12}-r_2H_{13}.
\end{equation}
Here all entries are at vertex zero. The first formula
follows by differentiating \eqref{e:normal-test-momentum}
in the original volume, using the commutator of
$\diag(\mu)$ and $H$ for the change in the mixed matrix.
Solve first for $H_{12}$, then for $H_{11},H_{31},H_{32}$
using the third, first and second momenta. All four
pivots are nonzero since $r_3\ne0$.

Consequently at order $2a+1$ one can prescribe $f_a$
and at order $2a+2$ its normal derivative, provided
the earlier slow components are nonzero. The first
line of \eqref{e:angle-symbol} gives $h_a$ at will if
$r_jr_k\ne0$. After permutation the two contracting
components are up to signs $h_a,r_k$. This continues
the construction through order $2m$ in the transverse
case.

\subsection{The sign at tangency}

Work at vertex $l$. Define the vector field $V$ on $S$
and the closed set $Z$ by
\[
    \iota_V\sigma=\theta_i|_{TS},\qquad
    V=(r_j X_k-r_k X_j)/D,\qquad Z=\{r_j=0\}.
\]
On $Z$ the field $V$ is nonzero. Evaluating
$\dd\theta_i$ there on $X_j,(X_i-r_iX_k/r_k)/D$
gives
\[
       r_k N_k=D\Div_\sigma V+4\nu_i f r_i .
\]
Thus with $t=1/|f|$ the condition on the outgoing
direction is intrinsic on $Z$,
\begin{equation}\label{e:angle-sign}
 \frac{d_k h_l}{D f|f|}=
  (\nu_k-\nu_i)\sgn(f)\frac{r_i}{D}
                   -t\Div_\sigma V-\tfrac12 Vt .
\end{equation}
Take $\epsilon$ to be the prescribed sign of $f$ and
$s$ that of the left side, $Y=sV$ and
$F=2s(\nu_k-\nu_i)\epsilon r_i/D$.
It suffices to solve
\begin{equation}\label{e:angle-transport}
          Yt+2t\Div_\sigma Y<F\quad\text{on }Z,
                         \qquad t>0 .
\end{equation}
Indeed take $f=\epsilon/t$ at order $2l+1$. At the
next order, add to $\partial_x f$ a large constant
times its coefficient in $h_l$, with the desired
sign of $h_l$. This gives the right sign everywhere
by compactness since the coefficient vanishes exactly
on $Z$.

Let $\phi_v$ denote the flow of $Y$. For $T>0$ put
\[
      \psi=\int_{-T}^0(T+v)\,r_j^2\circ\phi_v\,\dd v,
       \qquad Y\psi=-\int_{-T}^0 r_j^2\circ\phi_v\,\dd v
                         \quad\text{on } Z .
\]
If $Z$ contains no complete orbit, $\psi>0$ and
$Y\psi<0$ on $Z$ by analyticity. Take $t=e^{A\psi}$
for $A$ large. This proves \eqref{e:angle-transport}
and reduces the remaining steps to the transverse case.

\subsection{Extension and realization}

Set $q=2m+1$. Use the three momenta differentiated
$q-1$ times in $x$, the equation $f_m=0$ and arbitrary
analytic right sides for the other five components
$(\partial_x^q\theta_b)(e_c)$ at entry. By
\eqref{e:angle-symbol} and \eqref{e:angle-momentum} this
system is solved for all derivatives of pure normal
order $q$, with total order at most $q$. The analytic
Cauchy theorem gives a solution on a collar, using
uniqueness on overlaps. The momenta vanish by the
prescribed jets. Regularity and the strict inequalities
hold on a smaller collar by compactness.

Proposition~\ref{p:global-return} applies on interior
collars. To see the localization, in the proof of
Proposition~\ref{p:weighted} use the sum of the absolute
Taylor coefficients weighted by $r^{|\alpha|}$ on
each coordinate polydisk, projecting to total degree
at most $j$. The product inequality and radius derivative
estimate are unchanged. The same smaller radius argument
gives the solution and uniqueness from infinity on
interior polydisks. In particular the solutions agree
on overlaps by applying uniqueness in a polydisk about
each common real point. The remaining propagation in
Section~\ref{s:kinetic} is local. Choose the collar
so that the speed margins hold uniformly, then use
the displacement estimate to retain all curves from
a fixed inner collar.

We verify that the five free functions suffice to remove
symmetry even with the prescribed jets. Use the intrinsic
levels $I=\Re\II$ of Theorem~\ref{t:all-positions} near
entry, $J=\Re\SI$, and the third unit eigenvector on
the levels scaled by $e^{-L}$. At bounded time the
limiting formulas for $J$ and this field are
\[
 \begin{aligned}
 J_0(u)&=\frac{27u^2(1+u)^2}{4(1+u+u^2)^3},\qquad
 E=e^{-\nu_3 b}e_3,\\
 b&=(\log D-\tfrac14\log I_0(u)+c)/h,\qquad
 h=-\tr\nu .
 \end{aligned}
\]
Here $b$ is the limiting time on $\log I=12L+4c$,
and $D,\nu,e_3$ refer to entry. Indeed the kinetic
estimates give the same leading metric and lapse
as there with any fixed derivatives. In particular
$J_0'\ne0$ and $Ex\ne0$.

For either $a=q,q+1$ arrange a variation of the rows
at entry of the form
\[
    \delta\theta=x^a \xi H\theta+O(x^{a+1}),\qquad
    H=\diag(\mu_2,-\mu_1,0),
\]
with arbitrary analytic $\xi$ on $S$. This uses the
free components at order $a$, since $H$ annihilates
both symbols in \eqref{e:angle-momentum}. Then
\[
 \begin{aligned}
  \delta(EJ_0)&=x^a A\xi+O(x^{a+1}),\qquad
  A=-\frac{\nu_3}{h}(\tr H) EJ_0\ne0,\\
  \delta(E^2J_0)&=a x^{a-1}(Ex) A\xi+O(x^a).
 \end{aligned}
\]
At a fixed point of $S$ take $\xi$ zero with either
of two independent differentials. The four variations
for the two orders span the variations of the two
tangential differentials on each sufficiently close
parallel torus $x\ne0$ at that point. Indeed divide
each column by $x^a$ and multiply the second pair
of rows by $x$. In the limit the two multipliers
in the second pair differ by $Ex$ after division
by $A$. Hence the level differentials of
$J_0,EJ_0,E^2J_0$ can be made independent. This rank
persists for large $L$ and holds on a dense open
set by analyticity, independently of the local sign
of the eigenvector. This excludes local Killing
fields and completes the proof of Theorem~\ref{t:angle-jets}.
\hfill$\square$

\subsection{Trapped directions}

When $Z\ne S$ there is a finite test for the exceptional
case in the theorem. Each complete orbit in $Z$ is
periodic and there are only finitely many. Indeed in
an analytic flow box a sequence of such arcs accumulating
transversely would give $r_j=0$ on the box by analyticity.
Thus the maximal invariant set in $Z$ is a compact
one-dimensional submanifold.

\begin{proposition}\label{p:angle-trapped}
For $Z\ne S$ the prescribed signs of $f_l,h_l$ are
possible exactly when on each periodic orbit of $Y$
in $Z$ the following test holds. Use flow time $v$,
period $P$ and $a(v)=2\Div_\sigma Y$ there.
\begin{itemize}
\item For $\int_0^P a<0$ there is no restriction.
\item For $\int_0^P a=0$ one needs
      $\int_0^P \exp(\int_0^v a)\,F(v)\,\dd v>0$.
\item For $\int_0^P a>0$ the periodic solution of
      $\dot t+at=F$ must be strictly positive.
\end{itemize}
\end{proposition}

\begin{proof}
These are exactly the tests for a positive periodic
solution of the strict inequality. For negative mean
use a large multiple of a positive periodic function
with logarithmic derivative $\bar a-a$. For zero mean
use the integrating factor, subtracting a positive
forcing of suitable weighted integral and then adding
a positive homogeneous solution. For positive mean the
periodic inverse is strictly positive on strictly positive
forcings, by integration from $-\infty$.

Extend these solutions to one smooth positive $t_0$
on $S$. Set $B=Yt_0+2t_0\Div_\sigma Y$. Choose $T$
small so that $t_0/T>B$ everywhere. For $t=t_0e^{A\psi}$
the left side of \eqref{e:angle-transport} on $Z$ is
bounded by
\[
       e^{A\psi}(B-A\psi t_0/T)\le B
\]
for $A\ge0$, since $Y\psi\le-\psi/T$ there. Away from
any neighbourhood of the periodic orbits it tends
uniformly to $-\infty$ on $Z$. Thus a large $A$ suffices.
Analytic approximation preserves the strict inequality.
\end{proof}

For example use $\sigma=\dd y\wedge\dd z$ and prescribe
at entry on $S$
\[
 \theta_1=\sin y\,\dd z-\dd y,\qquad
 \theta_2=-\dd z,\qquad
 \theta_3=\dd x-\sin z\,\theta_1-\sin y\,\theta_2 .
\]
Then $D=r_3=1$, $r_1=\sin z$, $r_2=\sin y$, and
$V=\sin y\,\partial_y+\partial_z$. On the two circles
of $Z$ the divergences are $1,-1$. For either $s$
one of them has $\Div_\sigma Y=1$ and $F$ has mean
zero there. Even the weak inequality in
\eqref{e:angle-transport} is impossible by integration.
Thus every nowhere zero incident twist forces the new
direction to cross a level in both senses. This already
occurs with a single last passage. Prescribe $f_0$
nowhere zero at order one and use arbitrary compatible
order two, then solve $f_1=0$ as above. The only
crossing needed for this equation is $r_3\ne0$.

\subsection{Tangencies of the slow direction}

For the slow field a whole curve of tangency has an
integer invariant. It can force many tangencies of the
next slow field on that very curve. The integer survives
zeros of the intermediate determinants.

Let $\Gamma$ be an oriented embedded circle in a regular
level $S$ of the incident angle $u$. Write $X=X_3$,
$r_i=X_i u$ at regular entry and suppose $Xu=0$ along
$\Gamma$. Use $n$ successive subtractions with $u>n$,
keeping the two rows in the order
$(\alpha,\beta)\mapsto(f\beta+\tau\alpha,-\alpha/f)$
also at the last step. Thus a possible exchange of
contracting axes has yet to be made. Assume nonzero
velocity divisors through one further reflection
and sufficient jet order. Use $D_a,S_a$
as in Theorem~\ref{t:orbit-rank} and put
\[
        w=\operatorname{wind}_\Gamma(r_2,r_1),
        \qquad b_n=X_2^{(n)}u .
\]
The latter uses the continued exterior field and is
the new slow component up to sign at an exchange.

\begin{theorem}\label{t:angle-winding}
If $S_n$ is nonzero throughout $\Gamma$, $b_n$ has
at least $2|w|$ alternations of sign in cyclic order.
If $D_n$ is nowhere zero, then
\[
       \operatorname{wind}_\Gamma(b_n,X_1^{(n)}u)=w .
\]
In full generality the zeros of $b_n$ have total order
at least $2|w|$. If $b_n$ has one weak sign, the same
bound holds counting only zeros at which
$D_n=D_{n+1}=0$. Count a zero with vanishing jet to
the available order with infinite weight.

In particular $w$ is odd if $\Gamma$ bounds a disk
in $S$ on which the entry coframe is regular and
$X$ points outwards on the boundary.
\end{theorem}

\begin{proof}
Throughout the proof a coframe jet varying along
$\Gamma$ suffices. Give the bundle of forms annihilating
$X$ a metric and orient it by the first two rows.
There is a continuous real angle in $[0,n\pi]$ from
$S_0$ to $S_n$ wherever $S_n\ne0$. Indeed where all
$S_a$ are nonzero add the angles in $[0,\pi]$ between
successive rows, using
$S_a\times S_{a+1}=D_{a+1}^2 X$. This gives a real
lift on the complement of a set of real codimension
at least two in jet space. As in
\eqref{e:hopf-ratio}, at the first adjacent determinant
zeros the two independent conditions are the vanishing
of the twist and its derivative along $X$. Conversely
an intermediate $S_a=0$ forces both adjacent determinants
to vanish by the two cross products. We use the
unrestricted jet space as in Theorem~\ref{t:hopf-path}.
In a small jet ball at
$S_n\ne0$ take a local real angle between the endpoints.
On the connected complement of the exceptional set
it differs from the sum by a constant multiple of
$2\pi$. This proves the extension.

Along $\Gamma$ choose $Y$ tangent to $S$ and $T$ with
$Tu=1$ so that the ambient volume on $(X,Y,T)$ is one.
The angle of $S_0$ in the basis dual to $Y,T$ has
winding $w$. Indeed the matrix of the first two entry
rows on $Y,T$ has determinant one and its first column
is $(r_2,-r_1)^t/D_0$. Deform this matrix to a rotation
to compare the first row and column. The same computation
applies at every regular endpoint and by continuation
$S_n(Y)=b_n$. The real lift thus proves both assertions
for a nonvanishing last row. In a trivialization on the
disk in the last assertion, the frame $(X,Y,T)$ on
its boundary makes one turn up to homotopy. The entry
frame extends over the disk, so the winding in the
two-dimensional quotient is odd.

For the general bound perturb the finite jets smoothly
along the curve to avoid all adjacent determinant zeros,
keeping the coframe values fixed and testing against
the same covector $\dd u$. Indeed any invertible value
of the initial coframe can be carried to any other of the same
determinant by a volume preserving linear map. A common
positive rescaling of the three rows changes determinant
and preserves all zero conditions by
\eqref{e:row-reflection}. Thus every fibre of fixed
coframe values has the same codimension estimate as
the full jet space. Approximate in the available
differentiability along $\Gamma$. Rolle's theorem
gives the order bound on passing to the limit.

For the weak sign assertion suppose $b_n\ge0$, reversing
both coordinates if needed. A negative interval of the
perturbed first coordinate can contribute at most one
in absolute value to the degree across the negative
horizontal ray, since its image is in an open semicircle.
At least $|w|$ such intervals must hit the ray. These
hits can accumulate only at $S_n=0$. If the orders of
$b_n$ there are finite, enclose these finitely many
points in disjoint arbitrarily small arcs with strictly
positive endpoint values. Each contributing interval
lies inside one such arc for small perturbations. Counting
both ends with multiplicity gives the asserted bound
by Rolle's theorem. Finally $S_n=0$ implies
$D_n=D_{n+1}=0$ by the cross products.
\end{proof}

\begin{corollary}\label{c:angle-return}
Suppose $\Gamma$ is a periodic orbit of $X$, oriented
by its flow. Take $Y$ tangent to $S$ with $\sigma(X,Y)=1$
for the area form defined by dividing the ambient
volume by $\dd u$. Put $Q=Y(Xu)$ there. If $D_n$ is
regular and $D_{n+1}=0$ throughout the orbit, then
$Q\ge0$ implies $w\ge0$ and $Q\le0$ implies $w\le0$.
Moreover if $\mathcal J$ is the determinant of the
linear return on the transverse plane, one multiplier
is
\[
             \mathcal J^{(1-v^2)/(2v+1)},\qquad v=u-n .
\]
Both tests hold also at $n=0$.
\end{corollary}

\begin{proof}
At this vertex put $\alpha=\theta_1^{(n)}$.
The vanishing twist gives $\lie_X\alpha=N\alpha$
on the orbit. Write $a=\alpha(Y)$, $b=\alpha(T)$.
Then $Xa=Ha-Qb$ with $H$ smooth, by evaluating
$[X,Y]$ on $u$. On each arc with $b>0$, if $Q\ge0$
then $a$ times a positive integrating factor is
nonincreasing. Thus the winding of $(a,b)$ cannot
be negative. The other sign follows likewise.

Use \eqref{e:normal-test-momentum} on $X$ in the
given volume. With $\mu_i=\nu_i^{(n)}-\tr\nu^{(n)}$
we have $(\mu_1,\mu_2,\mu_3)=q((1+v)^2,v^2,1)$ for
some positive $q$. The three diagonal Lie derivatives
are $N,\Div X-N,X\log|D_n|$. Hence
\[
       (2v+1)N=(1-v^2)\Div X+X\log(q/|D_n|).
\]
Integrate over the period and use the return of
$\alpha$ to obtain the multiplier.
\end{proof}

For irrational $u$ these tests can detect a nonzero
determinant even if none of the intermediate vertices
are known to be regular. If $D_{n+1}$ vanishes on the
whole orbit, Theorem~\ref{t:orbit-rank} gives a regular
vertex $0\le l\le n$ with $D_{l+1}=0$ on the orbit.
Thus a wrong sign of the winding, or a return missing
the displayed multiplier for every $l$, rules this out.
In particular a nonreal transverse return excludes
every such last vertex.

This gives a test for the actual count on a prescribed
angle surface. Use the initial signed fields of
Theorem~\ref{t:levels} with the finite list through
$n+1$ and sufficient differentiability. If $b\le n$
on $\Gamma$, then $D_{n+1}=0$ there by \eqref{e:counts}.
The entry determinant is nonzero and all these readings
are exact on the orbit. Indeed the possible final
heights for $b\le n$ have a common positive lower
bound in entry units, so the simultaneous assertion of
Theorem~\ref{t:levels} applies with a sufficiently long
fixed list. Thus if every candidate $l$ violates at
least one return condition, some point has $b\ge n+1$.

\subsection{Sharpness on a family of complete levels}

The sign alternations in Theorem~\ref{t:angle-winding}
can occur simultaneously at every change of slow field.
The angles in the next example have no critical points.

\begin{proposition}\label{p:angle-sharp}
For every finite ordinary sequence as in
Theorem~\ref{t:angle-jets} and integers $N,K\ge1$
there are analytic vacuum solutions on a collar with
exactly this sequence, arbitrary incident twist signs
and a Kasner end, without local Killing fields near
entry. On an open interval of complete angle tori
the free fields at \emph{every} vertex have the following
properties. Each exterior field is tangent to each
torus on at least $K$ disjoint circles. On each such
circle the pair of other normal components has absolute
winding $N$, each with exactly $2N$ simple zeros.
\end{proposition}

\begin{proof}
We first solve across an auxiliary torus $s=0$, using
volume $\dd s\wedge\dd y\wedge\dd z$ and a constant
reference angle $U$. With $M$ large take entry rows
on this torus
\[
 \begin{aligned}
 \alpha&=\cos(Nz)(\dd y-\dd s)+\sin(Nz)\dd z,\\
 \beta&=-\sin(Nz)(\dd y-\dd s)+\cos(Nz)\dd z,\qquad
 \gamma=\dd s-M(\alpha+\beta).
 \end{aligned}
\]
All the normal jet calculations in
\eqref{e:angle-symbol} and \eqref{e:angle-momentum}
work with $s$ in place of $x$, since the speeds are
prescribed analytic functions. Here use $r_i=X_i s$
and $P_i=X_i/r_i$ at each step. Initially
\[
     (r_1,r_2,r_3)=(M,M,1),\qquad
     (P_1^y,P_2^y,P_3^y)
         =(1+M^{-1}\cos(Nz),1-M^{-1}\sin(Nz),1).
\]
Prescribe constant $f$ with the given sign and large
absolute value, and $h_a=f^2r_i$ for each reflection
of row $i$. All normal components remain nonzero
constants on $s=0$.

Before permutation the only changed vector is
\[
 P_i'=P_i-c_jP_j-c_kP_k,\qquad
         c_j=r_j\tau/(r_i f),\qquad c_k=r_k\rho/(r_i f).
\]
Here $c_j+c_k=0$ and
\[
  d_jc_j+d_kc_k=4\nu_i+
       \frac{D}{r_i f}\dd\theta_i(\partial_y,\partial_z),
\]
by expanding $\dd s=\sum r_b\theta_b/D$ and using
constancy of $f$ on the torus. The last numerator
is known before choosing $f$. Thus on the torus the
change is arbitrarily close in $C^2$ to the shear
\[
           P_i\longmapsto P_i-
                     \frac{4\nu_i}{\nu_j-\nu_k}(P_j-P_k).
\]
These shears and the permutations act invertibly on
triples modulo the diagonal. In particular at every
step the two differences of the three $y$ components
from any one of them are, in the limiting calculation,
an invertible linear image of $(\cos(Nz),\sin(Nz))$.
Choose $M$ first so that every limiting $y$ component
lies in $(3/4,5/4)$, then take the successive $|f|$
large enough to keep the differences within any chosen
small $C^2$ error of these functions.

Solve the final equation on a collar as before. For
a large fixed integer $k$ put
\[
             g(y)=2\sin(ky)/k,\qquad
             x=s-g(y),\qquad u=U+\epsilon x .
\]
The analytic construction persists on an inner collar
for sufficiently small $\epsilon>0$ by analytic
dependence, with $k$ fixed first. Keep $|x|<1/k$.
On each of these tori the tangencies for row $i$
are given by
\[
                 2\cos(ky)=1/P_i^y .
\]
There is a graph $y=y(z)$ on each half period, since
the right side stays in a compact subinterval of
$(0,2)$ and has bounded first derivatives, whereas
the left side has slope of size comparable to $k$
near equality. The bounds are uniform for large $k$
by first using the reference solution, then taking
$\epsilon$ small. In particular $y'=O(1/k)$.
On this graph $X_jx=r_j(P_i^y-P_j^y)/P_i^y$. Since
$|s|\le3/k$ and $s'=O(1/k)$ there, the pair of
differences is still $C^1$ close to the indicated
linear image. This proves the counts by simplicity,
taking $2k\ge K$.

The realization argument for Theorem~\ref{t:angle-jets}
applies. For the rank argument use $(s,z,u)$ near
$s=y=z=0$, where $X_3u\ne0$. In the two variations of
orders $a=q,q+1$ use $s$ in place of $x$ and take
$\xi=1,\sin z$ at each order. On $z=0$ evaluate the
variations of the two differentials at fixed $u$.
Multiply the rows for $E^2J_0$ by $s$. After division
by $s^{a-1}$ the columns for $\xi=1$ have vanishing
$z$ entries in the limit and $s$ entries
$A(a,a(a-1)Es)^t$. After division by $s^a$ those for
$\sin z$ have bounded $s$ entries and limiting $z$
entries $A(1,aEs)^t$. Both diagonal blocks are
invertible. A sufficiently small change therefore
gives the required rank while preserving all simple
intersections.
\end{proof}
\section{A closed terminal leaf with a varying angle}
\label{s:turning-leaf}

The constant angle in the regular leaf assertion of
Theorem~\ref{t:closed-surface} matters even for a vacuum
solution with a preceding ordinary transition.
The rotating rows in Section~\ref{s:inverse} already
turn once on a coordinate circle. We give a version
in which the angle can be prescribed on the family of
meridians of the leaf. We also arrange that the angle
varies linearly with height on an embedded collar.

\begin{proposition}\label{p:turning-leaf}
Fix $u_*>1$ and an odd positive integer $n$. Prescribe
any nonconstant real analytic function $u(y)$ on a
circle of period $2\pi$ sufficiently close to $u_*$
in $C^1$. There are analytic vacuum spacetimes on
$\TT^3$ without local Killing fields in which every
future inextendible causal curve from a common initial
surface sees one ordinary passage and ends in a nonflat
Kasner limit. We can prescribe whether the passage
ends an era.

In the limiting labels there are coordinates $(r,x,y)$
of period $2\pi$. The final angle is $u(y)$, the tori
$r=\mathrm{const}$ are leaves of the contracting plane
and both contracting rows have strictly positive twist.
Along an $x$ circle the directions turn $n$ times relative
to the coordinate frame. Embed a collar of one torus
as a collar of a round torus in a ball, with
$x=\vartheta+\varphi$, $y=\varphi$ for meridian and
longitude angles $\vartheta,\varphi$. In the Cartesian
trivialization of this ball the limiting frame has a
closed spin lift on every loop of the collar.

In a second version the angle on the embedded collar
is a nonconstant affine function of height. Here $y$
is the meridian angle, $x$ the sum of the two angles,
and the final angle varies with $r$ as well.
\end{proposition}

\begin{proof}
Write $\Delta=u-1/u$, $b=2+1/u$, $c=2+u$,
$a=c/\Delta$ and take $c_2,c_3$ from
Section~\ref{s:inverse} with $w=u$. Put
\[
 U=\cos(nx)\partial_x+\sin(nx)\partial_y,\qquad
 V=-\sin(nx)\partial_x+\cos(nx)\partial_y
\]
and let $\rho,\sigma$ be their duals on the torus.
We seek final rows
\[
 \theta_1=e^H\dd r,\qquad
 \theta_2=\frac{e^R}{c_2}(\rho-\rho(T)\dd r),\qquad
 \theta_3=\frac{e^S}{c_3}(\sigma-\sigma(T)\dd r)
\]
for a tangential field $T$. Take $p=D=\det\theta$,
so that \eqref{e:surface-momentum} applies. The two
tangential equations become
\[
 VR=-a VH+n\cos(nx),\qquad
 US=(a-1)UH+n\sin(nx).
\]
Use primes for $y$ derivatives and brackets for circle
averages. Put $h=-n a'/\langle (a')^2\rangle$ and solve
\[
                 B'-2nB=a'h,\qquad P'=n(1-2B)
\]
periodically. The first equation has a unique periodic
solution with mean $1/2$, giving the second primitive.
For $A=\cos(2nx)$ and a function $l(r)$ take
\[
 H=hA,\qquad R=P+l-aH+BA,\qquad
 S=P-\kappa l+(a-1)H-BA .
\]
The two equations follow using
$VA=2n(1-A)\cos(nx)$ and $UA=-2n(1+A)\sin(nx)$.

Write $E=bU\otimes\rho+cV\otimes\sigma$. The normal
equation, allowing $r$ dependence in the angle as well,
is
\begin{equation}\label{e:turning-normal}
\begin{aligned}
 \Div_{x,y}(D ET)&=-D N,\\
 N&=\partial_r(2+u+1/u)+b\,\partial_r(R-\log c_2)
                            +c\,\partial_r(S-\log c_3).
\end{aligned}
\end{equation}
Indeed multiply the first equation of
\eqref{e:surface-momentum} by $e^H$ and expand in
$T=\xi U+\zeta V$. The differentiated components give
$bU\xi+cV\zeta$. The undifferentiated coefficients
are $D^{-1}$ times the divergences of $D bU,D cV$
by the two tangential equations.

For $u=u(y)$ we have $N=(b-\kappa c)\partial_r l$ and
\[
 D=e^{(1-\kappa)l}D_0(y),\qquad D_0=e^{2P}/\Delta .
\]
Thus take
\[
 \kappa=\frac{\langle D_0 b\rangle}{\langle D_0 c\rangle},
 \qquad ET=\partial_x+ D_0^{-1}Q(y)(\partial_r l)\partial_y,
 \qquad Q'=-D_0(b-\kappa c).
\]
At $l=0$ the twists after removing the positive length
factors are $V\xi+n\cos(nx)\xi$ and $-U\zeta-n\sin(nx)\zeta$,
respectively. They equal
\[
 \frac{n}{b}-\frac{\cos^2(nx)b'}{b^2},\qquad
 \frac{n}{c}-\frac{\sin^2(nx)c'}{c^2}.
\]
Both stay positive for $l=\delta\sin r$ with $\delta>0$
small after fixing $u$.

For the second version start with
$u=u_*+\delta_0\cos y$, $\delta_0>0$ small, and use
$u=u_*+\delta_0(1+\epsilon s)\cos y$, $s=\sin r$,
with $\epsilon>0$ still smaller. Use the same formulas
on each torus with $P$ of mean zero. Replace $-\kappa l$
in $S$ by $j(s)$ with $j(0)=0$, choosing $\dd j/\dd s$ so that
$D N$ has zero integral on the torus. Indeed after
removing $\cos r$ and the common factor $e^{l+j}$
this is a linear equation for $\dd j/\dd s$ with coefficient
$\int c e^{2P}/\Delta>0$. It gives an analytic function
converging to $-\kappa\delta$ as $\epsilon\to0$.
Add a small correction to the previous $D ET$ by
solving the resulting divergence equation with
mean zero right hand side. It suffices to integrate
the part of zero $x$ mean in $x$ and the remaining
part in $y$. Thus both signs persist. Embed the
collar near $r=0$ using tube radius $1+\epsilon\sin r$
and meridian angle $y$ measured from the top. The
height is $(1+\epsilon\sin r)\cos y$.

Rescale the first row by a constant to make $D$ of
mean one. Reparametrizing $r$ by a primitive of the
$y$ average of $D$, then $y$ at each $r$ by a primitive
of $D$ divided by that average, gives $p=D=1$.
Reflect backwards in either contracting row and use
Proposition~\ref{p:global-return}. The incident angles
are respectively $1+u$ and $1+1/u$. The constant
length factors on the final rows preserve the stated
directions and signs.

To apply the argument excluding local symmetry in
Section~\ref{s:global-m}, either contracting dual vector
$X$ satisfies the rank condition \eqref{e:torus-rank}.
Indeed $Xu$ has a nonconstant factor $e^{-l}$ or
$e^{\kappa l}$, and $X^2u/(Xu)^2$ is independent
of $r$. Where $u'\ne0$, the quotient has leading term
$n\cot^2(nx)/u'$ near $x=0$ for the first choice and
$n\tan^2(nx)/u'$ near $nx=\pi/2$ for the second.
This follows by differentiating $\sin(nx)u'$ or
$\cos(nx)u'$ along $U$ or $V$. Thus $u,Xu,X^2u$
have independent differentials somewhere for either
choice. This rank persists in the second version
by continuity.

Finally in the product trivialization the frame with
one axis normal and one along $V$ turns $n$ times along
$x$ and has zero winding along $y$. In the embedded
collar this contributes $n$ turns on each generator,
since the change of angular coordinates has constant
derivative. Orient the angles to preserve the orientation
of the collar. The usual normal and coordinate tangents
of the round torus themselves
make one turn on each generator in the Cartesian
frame. The two odd classes therefore cancel. This
comparison uses only a collar of the incompressible
torus in the vacuum solution.
\end{proof}
\section{A last passage confined to a solid torus}
\label{s:solid-torus}

A front of infinite order can close up around an
entire region in space, even with hyperbolic
characteristics on the boundary. The construction
uses a small variation of the incident angle to
solve all three momentum equations while keeping the
region and the directions of the first two rows fixed.

\begin{theorem}\label{t:solid-torus}
Fix an irrational $u_*>1$. There are smooth vacuum
data on $\TT^3$ without local spacetime Killing fields
at any initial point, and an open solid torus $G$
with smooth boundary in the limiting labels, such that
every future inextendible causal curve from the initial
surface reaches a nonflat Kasner limit. It sees one
ordinary passage for an endpoint in $G$, none otherwise.
Every endpoint is attained by a timelike geodesic.
The incident angle can be taken uniformly as close to
$u_*$ as desired.

The incident coframe is regular throughout. Its first
twist has either prescribed strict sign in $G$ and
vanishes to infinite order on $\partial G$. The first
row is normal to $\partial G$, the second has strictly
negative twist on $\overline G$, and $B$ on $\partial G$
has two hyperbolic periodic orbits. The neighbourhood
of $\overline G$ also gives a local vacuum example in
a ball with a closed spin lift on every loop.
\end{theorem}

\subsection{Solving for the lengths and the third row}

Use volume coordinates and start with any smooth
coframe $(\alpha,\beta,\gamma)$ of determinant $p>0$,
with angle $u>1$. Write $Z$ for the third dual field
and put
\[
  \Delta=u-1/u,\qquad a=(2+u)/\Delta,\qquad
  \varrho=p\Delta\,\mathrm{vol}.
\]
Let $A$ be any smooth function of $u$ with nonzero
derivative. At $ZA\ne0$ introduce
\[
       V=Z/(ZA),\qquad w=\Div_\varrho V.
\]
On a closed space suppose every $Z$ orbit meets the
open set
\begin{equation}\label{e:solid-rank}
       ZA\ne0,\qquad \dd A\wedge\dd w\wedge\dd(Vw)\ne0 .
\end{equation}
We claim that the free momentum can be set to zero
by replacing the rows by
\begin{equation}\label{e:solid-change}
     e^H\alpha,\qquad e^L\beta,\qquad
                  e^{-H-L}(\gamma+r\alpha+s\beta).
\end{equation}
The solutions can be chosen smoothly in any sufficiently
small smooth family of the initial fields.

Indeed put $\nu=ar\alpha+s\beta$ and $F=L+aH$.
For the original coframe $\theta$ with duals $e_i$
and $\mu=(2+u+1/u,u,1/u)$ take the momentum one-form
divided by $p\Delta$,
\[
 M_j=(p\Delta)^{-1}\sum_i
 \left(\partial_k(p\mu_i e_i^k\theta_{ij})
                       -p\mu_i e_i^k\partial_j\theta_{ik}\right).
\]
This is the constraint of \eqref{e:surface-momentum}.
The change of $\sum\mu_i e_i\otimes\theta_i$ is
$-\Delta Z\otimes\nu$. The change of
$\sum\mu_i e_i^k\partial_j\theta_{ik}$ is
$\Delta(\partial_j F-H\partial_j a-Z^k\partial_j\nu_k)$.
Thus the equation is linear,
\begin{equation}\label{e:solid-linear}
 M=\dd F-H\dd a+(\lie_Z+\Div_\varrho Z)\nu,\qquad
                                                \nu(Z)=0 .
\end{equation}
In \eqref{e:solid-rank} the last term can be written
$(\lie_V+w)((ZA)\nu)$. Put $Df=\dd f-(Vf)\dd A$.
The identity
\[
       (\lie_V+w)Df-D(Vf+wf)=-f Dw
\]
gives every multiple of $Dw$ with the same support.
Applying $\lie_V+w$ to $f Dw$ now gives all multiples
of $D(Vw)$ as well. Together with $\dd a$ these span.

To use this local solution, split the source into
terms in flow boxes continued to the open set
\eqref{e:solid-rank}. For a point outside this set
take a simple orbit segment ending inside it and
thicken slightly. Integrate $ZF=M(Z)$, then
$(\lie_Z+\Div_\varrho Z)\nu=M-\dd F$ along the box
with zero starting data. The second solution still
annihilates $Z$. Cut both off in the final part of
the box and solve for the remaining source there
by the local formula. Finitely many such choices with
strict margins and a partition of unity suffice.

Under \eqref{e:solid-change} the incident twist ratio
$d=W(\alpha)/(4p)$ is multiplied by $e^{2H}$. Where
$d\ne0$ the reflected row divided by $d$ is multiplied
by $e^L$, since the derivative of $H$ in
$N=\beta\cdot\curl\alpha$ cancels that in
$\tfrac12 B\log|d|$. Thus integrability of that row
is preserved.

\subsection{A choice of the angle}

We record how little variation is needed in
\eqref{e:solid-rank}. Set
\[
       \mathcal D(Z,A,\varrho)=(ZA)^8\,
                            \dd A\wedge\dd w\wedge\dd(Vw).
\]
Clearing the denominators defines a smooth three-form
everywhere, multiplied by $b^8$ on replacing $Z$ by
$bZ$. For any fixed smooth nonzero $Z$ and density
$\varrho$ on the three-torus with coordinates $(X,Y,y)$,
one can choose $A=m_y$ for a smooth function $m$ so
that $\mathcal D$ has a nonzero derivative of finite
order along $Z$ at every point, allowing order zero.
This property persists in a smooth neighbourhood
by compactness.

To prove it, take flow coordinates $(v,z_1,z_2)$ of
volume one for $\varrho$, rescaling $Z$ to $\partial_v$.
With primes denoting $v$ derivatives, $l=A'$, $b_i=A_{z_i}$,
the coefficient of $\mathcal D$ in these coordinates is
\[
       C_1 C_2'-C_2 C_1',\qquad
                  C_i=l^3(b_i/l)'' .
\]
In fact $w=-l'/l^2$ and at fixed $A$ its $z_i$
derivative is $-C_i/l^4$. It suffices that the
jets through degree six in $v$ of
\[
                     l,\quad v l,\quad b_1,\quad b_2
\]
be linearly independent. Indeed a constant linear
combination of the $C_i$ vanishing formally would
make the corresponding combination of $b_i/l$
affine, by division in Laurent series. Thus the
Wronskian is a nonzero series.

Failure of the jet condition has codimension at least
four. Either $l$ vanishes through degree five or the
first two columns are independent. In the latter case
the last two columns are arbitrary in a quotient of
dimension five, where dependence costs at least four
conditions. Choose finitely many smooth functions
whose eighth jets span at every point, using local
polynomials and cutoffs, and vary $m$ in their span.
The seventh jets of $m_y$ are free. In each flow box
the bad rank strata in positions and parameters thus
project to measure zero in the parameters, proving
the assertion.

\subsection{The reflecting rows}

Use coordinates of period $2\pi$. In the $(X,Y)$ disk
write $r^2=X^2+Y^2$ and let $\phi$ be the polar angle.
Take $G=\{r<1\}$ times the $y$ circle and put
\[
 h=c_0\exp[-1/(1-r^2)]\quad(r<1),\qquad
 h=0\quad(r\ge1)
\]
with $c_0>0$ small. For a small signed $\epsilon$ set
\[
 b=\epsilon r^2/2,\quad q(0)=1,\quad q'=-h b',
 \qquad S=q+hb,\qquad p=S/4 .
\]
The functions $q,S$ are constant outside the disk.
Use a second small parameter $\eta>0$ and set
\[
 K_0=\frac{2u_*+1}{4u_*},\qquad K=K_0+\eta m_y,\qquad
                      u=\frac{S}{4K-2S}.
\]
Near $\overline G$ take
\begin{equation}\label{e:solid-rows}
\begin{aligned}
 \alpha&=r\dd r+h(q\dd y+b\dd\phi),\\
 \beta&=\dd Y+Y(\eta\dd m+(K_0-q)\dd y-b\dd\phi)
                      -\frac{X+\eta Y m_\phi}{K}\,\alpha .
\end{aligned}
\end{equation}
All terms are smooth at the core since
$r^2\dd\phi=X\dd Y-Y\dd X$. Extend with a radial
cutoff $\chi$ equal to one on a neighbourhood of
the closed disk and zero past radius two. Replace
$r\dd r$ by $\chi r\dd r+(1-\chi)\dd y$ and multiply
the terms of $\beta$ after $\dd Y$ by $\chi$.
At $\epsilon=\eta=0$ the coefficient of
$\dd y\wedge\dd Y$ in $\alpha\wedge\beta$ is
$1-\chi+h+\chi^2(1-K_0)Y^2$. Where this vanishes,
the coefficient of $\dd X\wedge\dd Y$ is $X\ne0$.
The rows remain independent. Also on $\overline G$
at these parameters
\[
 W(\beta)=-\frac{(1-K_0)r^2+h+X h_X}{K_0}<0
\]
by the choice of $c_0$. On $r=1$ the limiting
$B$ in the coordinates $(\phi,y)$ is
$(1-K_0)\sin\phi\,\partial_\phi+\cos\phi\,\partial_y$.
The two hyperbolic circles persist at $Y=0$, and
away from them the angular component keeps its sign.

On $G$ write $\omega=\alpha/h$ and
\[
       \theta=\dd Y+Y(\eta\dd m+K_0\dd y+r\dd r/h).
\]
This form is integrable since the parenthesis is
closed. For $\epsilon\ne0$,
\[
 \omega\wedge\dd\omega=\epsilon S\,\mathrm{vol},\qquad
 R=\frac{h\partial_\phi+\partial_y}{S},\qquad
           \omega(R)=1,\qquad\iota_R\dd\omega=0 .
\]
It follows that $d=-\epsilon h^2$, also on the
complement by the extension. With
$\kappa=(2u-1)/(2u+1)$ we have $1+\kappa=S/K$,
so \eqref{e:solid-rows} gives
\[
      \beta=\theta-(1+\kappa)\theta(R)\omega,\qquad
      \frac{\alpha'}{d}
          =\beta-\frac{4u}{2u-1}\beta(R)\omega=\theta .
\]
Indeed writing $\alpha=h\omega$ gives
$N-\tfrac12 B\log|d|=h\beta\cdot\curl\omega
=h\epsilon S\beta(R)$.

Complete $\alpha,\beta$ smoothly to determinant $p$.
Use the choice of $m$ above for the fields at
$\epsilon=\eta=0$. For $\eta>0$ take
\[
                 A=\frac{1/u-1/u_*}{4\eta} .
\]
At $\epsilon=0$ this is exactly $m_y$. First fix
$\eta$ sufficiently small, then take $|\epsilon|$
sufficiently small. The finite order property
of $\mathcal D$ persists, so every orbit meets
\eqref{e:solid-rank}. Apply \eqref{e:solid-change}
smoothly in $\epsilon$ through zero. We obtain the
free constraints with
\[
          d=-\epsilon e^{2H}h^2,\qquad W(\alpha')=0
                          \quad\text{on }G .
\]

\subsection{The vacuum metric}

\begin{proof}[Proof of Theorem~\ref{t:solid-torus}]
Use Section~\ref{s:flatpulse} on the torus, with the
variable $p$ version in Section~\ref{s:compact-circuit}.
The finite rational exclusions are avoided by taking
the angles close enough to $u_*$ and
\eqref{e:flat-twist} holds uniformly for $d$.
On the common initial slice of large harmonic time
$T$, take $0<|\epsilon|\le e^{-C T}$ with $C$
sufficiently large. The phase $d e^{2pt}$ is then
exponentially small with fixed derivatives at $T$.
The endpoint argument and the passage test of
Theorem~\ref{t:flat-pulse} give the asserted limits
and counts. The lapse and the coordinate speeds have
integrable exponential bounds on the entire torus.

We give details for local symmetry since the direction
$Z$ need only detect the angle on part of each orbit.
Use the curvature coordinates $\tau,\widehat u$ of
the proof of Theorem~\ref{t:flat-pulse}. Near the
initial slice,
\[
   \tau=p h_0 t+\tau_0(u)+O(e^{-ct}),\qquad
   \widehat u=u+O(e^{-ct}),\qquad h_0=1+u+1/u .
\]
The constant term depends only on $u$ since the
determinant is $p$. On levels of $\tau$ use the
induced metric $g_\tau$ and form the intrinsic fields
\begin{align*}
  \widehat\varrho&=\Delta(\widehat u)
      e^{\tau-\tau_0(\widehat u)}\mathrm{vol}_{g_\tau},\\
  \widehat Z&=\exp\left(-2(1+\widehat u)
        \frac{\tau-\tau_0(\widehat u)}{h_0(\widehat u)}\right)
             g_\tau^{-1}\dd\widehat A,\qquad
       \widehat A=\frac{1/\widehat u-1/u_*}{4\eta}.
\end{align*}
In label coordinates these approach $\varrho$ and
$(E_3 A) E_3$ with exponentially small errors in
any fixed finite order, where $E_3$ is the third dual
field after \eqref{e:solid-change}. Indeed the graph
correction to the metric is exponentially small in
relative norm, and the other two inverse lengths are
exponentially smaller than the third. Taking derivatives
on the levels costs only fixed powers of $T$.

Consequently the intrinsic three-form
$\mathcal D(\widehat Z,\widehat A,\widehat\varrho)$
is close to $(E_3 A)^8\mathcal D(E_3,A,\varrho)$.
At $\epsilon=0$ this last form has a nonzero jet
of finite order everywhere. The field $E_3$ is a
nonzero multiple of $Z$ and neither factor can
vanish to infinite order, by the choice of $m$.
Compactness gives a common finite order, so the
same property holds for the intrinsic form for
large $T$. On its dense open nonzero set we have
three independent scalars on the level by
\eqref{e:solid-rank}. Together with $\tau$ they
exclude every local Killing field near the initial
surface.

Finally embed the neighbourhood of the solid torus
in a ball using meridian and longitude angles
$\vartheta,\varphi$ with $\phi=\vartheta+\varphi$,
$y=\varphi$. Along the core the first two rows
before the length changes are constant multiples
of $\dd y,\dd Y$. The normal disk turns once along
the core relative to the usual frame of a round
torus, which itself turns once in Cartesian coordinates.
Thus the spin lift closes there and hence along
every loop of the neighbourhood. This embedding uses
the local solution near the core circle of the
product construction on $\TT^3$.
\end{proof}
\section{The frame class of a final passage}\label{s:hopf}

On the three-torus one can prescribe whether the spin
lift of the initial eigenframe closes on each generator.
One can also prescribe any Hopf invariant of its first
direction in the Cartesian trivialization. Indeed start
with rotations around the first axis through an integral
combination of the three angles. After making the map
constant on small balls by homotopy, insert on each
ball a map to $S^3$ of degree $\pm1$ relative to its
boundary, followed by the double cover of $SO(3)$.
The first direction of this cover is the Hopf map and
changes the linking of two regular fibres by one in
absolute value. The realization by vacuum metrics works
for the entire homotopy class.

\begin{theorem}\label{t:hopf}
On any closed oriented three-manifold prescribe a homotopy
class of oriented frames, a sign and an irrational $v_*>1$.
There are smooth vacuum data with simple initial spectrum,
ordered eigenframe in that class and no local spacetime
Killing fields at any initial point. Every future
inextendible causal curve from the initial surface sees
exactly one ordinary passage of the prescribed sign and
reaches a nonflat Kasner limit. The incident angle can
be taken uniformly as close to $v_*$ as desired.
\end{theorem}

\begin{proof}
Fix a smooth volume form $m$ and work in its volume
coordinates. By the total foliation theorem of Asaoka,
Dufraine and Noda \cite[Theorem 1.1]{ADN} we can take
a dual coframe in the prescribed class with all three
rows integrable. Indeed the three cooriented kernels
determine the rows up to positive factors. The second
foliation has no sphere leaf since the other two rows
trivialize its tangent planes. Thus by the contact
approximation theorem of Eliashberg and Thurston
\cite[Theorem 2.4.1]{ET} we can perturb the second
kernel in $C^0$ to a smooth contact structure of either
sign. Take it close enough to preserve the coframe and
its class. Denote the first two rows by $\alpha,\beta$,
so $W(\alpha)=0$ and $W(\beta)$ has the prescribed
strict sign.

Use the terminal speeds and determinant
\[
     \nu=p(1,-1-1/u,-1-u),\qquad p=u/(1+u),\qquad
     u=v_*-1+\eta A .
\]
Here we keep this row order also for $u<1$.
The momentum solution \eqref{e:solid-change} works
unchanged for $0<u<1$ with signed divisor $p\Delta$
and positive density $\varrho=p|\Delta|m=|u-1|m$.
Indeed only the logarithmic derivative of the density
enters its divergence, and $a'(u)\ne0$ on both branches.

For the third dual line, determined by $\alpha,\beta$,
choose $A$ with the finite order property of $\mathcal D$
of Section~\ref{s:solid-torus} for density $m$. The same
jet argument applies on the manifold by taking the local
polynomials with cutoffs on a finite cover and varying
$A$ itself in their span, so its seventh jets are free.
The property holds also for $\varrho$ since multiplying
the density by a positive function of $A$ adds only
functions of $A$ to $w,Vw$. For small $\eta>0$ complete
to determinant $p$ and apply \eqref{e:solid-change}.
Invert one reflection in $\beta$ by \eqref{e:row-reflection}.
The incident angle is $u+1$ and the positive speed is one.
Normalize the incident determinant to one by the free time
translation of Section~\ref{s:compact-circuit}. The active
row is a nonzero multiple of $\beta$ and the next positive
row is integrable. These changes preserve the frame class
by row additions, positive scalings and constant oriented
changes of basis.

At large $T$ scale the three incident rows by
$e^{-4T/3},e^{2T/3},e^{2T/3}$ respectively. This preserves
momentum. We spell out the uniform estimates for applying
Section~\ref{s:flatpulse} from $t=T$. The phase is
$\zeta=e^{2t-8T/3}f_0$ with $f_0$ fixed and nowhere zero.
The reflected rows before reordering acquire factors
$e^{4T/3},e^{-2T},e^{-2T}$. Thus on the incident side
products of the last two lengths, including squares, are
at most $C e^{4T/3-2t}$, and mixed products with the
first gain $e^{-2T/3}$ over the unscaled bounds. On the
reflected side mixed products with the first gain the same
factor and the other products gain $e^{-4T}$. These bounds
apply to the corresponding curls with time polynomials,
the growing reflected self twist being zero. The overlap
coefficients $B_j$ gain $e^{-2T/3}$ and all frame and
inverse costs stay within $C e^{Ct}$.

Use lapse $N=\mathrm{vol}_\gamma/m$. The principal
coframe recurrence of Section~\ref{s:polynomials}
is intrinsic in volume coordinates. It uses the spatial
equations in that coframe, with optical derivatives
and the scalars $-\theta_i\wedge\dd\theta_j/m$.
Thus \eqref{e:one-polynomial} and its orthonormalization
are global. The symmetric estimates through
\eqref{e:flat-metric} apply with norms on a finite atlas,
the cutoff terms carrying a decaying optical speed.
The phase is exponentially small initially. The passage
and endpoint argument of Theorem~\ref{t:flat-pulse}
gives the asserted count and
limits. In the initial row units the eigenframe differs
from the incident one by a matrix exponentially close to
the identity by the velocity gap, preserving its class.

Finally use the intrinsic rank test at the end of
Section~\ref{s:solid-torus} with
$\widehat A=(\widehat u-v_*)/\eta$ and multiply its
$\widehat Z$ by $e^{4T/3}$ to undo the third length
factor. The third inverse length still dominates the
others exponentially at $T$. Hence the same finite order
estimates hold with the unscaled incident third dual,
which lies on the original line, and incident density
$\Delta(u+1)m$. This gives the claimed absence
of local symmetry.
\end{proof}
\section{Oscillations in every frame class}\label{s:hopf-data}

The obstruction in Corollary~\ref{c:hopf-angle} raises
an existence question on the incident side. At constant
velocity can the vacuum momentum support a positive
direction of nonzero Hopf invariant? We solve the
momentum keeping a contact plane fixed, together with
a line in that plane. The variation of this line along
the Reeb field supplies the three independent directions
needed in the solution.

\begin{theorem}\label{t:hopf-data}
On $\TT^3$ prescribe an oriented frame homotopy class,
a sign and any irrational $U>1$ of bounded digits. The
conclusions of Theorem~\ref{t:all-positions} hold on a dense
$G_\delta$ in a nonempty open analytic chart with initial eigenframe
in that class and initial positive row of the prescribed
twist sign. In particular every future inextendible
causal curve undergoes infinitely many curvature
excursions, all future causal geodesics are incomplete,
and almost every label has an infinite ordinary tail.
The spacetimes have no local Killing fields near the
initial surface.

One can also prescribe the contact isotopy class of
the initial contracting plane whenever the given frame
class has such a representative with the specified sign.
\end{theorem}

We first construct the centre of the chart.

\subsection{Keeping a plane and a line fixed}

Take the standard volume $m$ and constant speeds
$\nu=f(U)$. Write $\theta=(\alpha,\beta,\gamma)^t$
for an analytic coframe with duals $e_1,E,Z$. Suppose
$\xi=\ker\alpha$ is contact and let $\ell=\RR Z$.
The data $(m,\xi,\ell)$ are unchanged by replacing
$\theta$ by $L\theta$ for a lower triangular matrix
$L$ with positive diagonal. In the test field
formulation of \eqref{e:free-frame} put
\[
 B=(\lie_Y\theta)\theta^{-1},\qquad
 D=\diag(\mu_1,\mu_2,\mu_3),\qquad
 QY=(\Div_m Y,B_{12},B_{13},B_{23}) .
\]
The four entries of $QY$ describe the Lie derivatives
of $(m,\xi,\ell)$. Indeed the restriction of
$\lie_Y\alpha$ to $\xi$ gives the middle two entries,
and $[Y,Z]$ modulo $Z$ has components $-B_{13},-B_{23}$.

For the new coframe the change in the integrated
test is exactly
\begin{equation}\label{e:hopf-lower}
 \int\left(\tr(D(\lie_Y(L\theta))(L\theta)^{-1})
                -\tr(DB)\right)m
    =\int(-F,N_{21},N_{31},N_{32})\cdot QY\,m ,
\end{equation}
where
\[
     F=\sum_i\mu_i\log L_{ii},\qquad N=L^{-1}DL-D .
\]
In fact the term from differentiating $L$ is $YF$.
All four coefficients on the right are free. Choose
the diagonal first, then solve $DL=L(D+N)$ below the
diagonal in increasing distance from it. Only differences
of the distinct $\mu_i$ occur as divisors.

It therefore suffices to find a differential operator
$P$ with analytic coefficients satisfying
\begin{equation}\label{e:hopf-left}
                             P QY=Y .
\end{equation}
Indeed write the original integral as $\int M(Y)m$
by parts. Use $-P^*M$ for the four coefficients in
\eqref{e:hopf-lower}. This solves momentum globally.
The resulting coframe also has zero adjoint kernel
in \eqref{e:adjoint-frame}, since a solution preserves
the volume, the plane and the line.

\subsection{Projective variation along the Reeb field}

Normalize the defining form $\alpha_0$ of $\xi$ by
$\alpha_0\wedge\dd\alpha_0=\pm m$ with the original
coorientation. Denote by $R$ its Reeb field, determined
by $\alpha_0(R)=1$ and $\iota_R\dd\alpha_0=0$.
Its flow preserves the plane and its area form. Along
each orbit pull the line $\ell$ back to the starting
plane and take a projective coordinate $z(t)$ there.
Where $z'\ne0$ its Schwarzian derivative
\[
        S=\frac{z'''}{z'}-\frac32\left(\frac{z''}{z'}\right)^2
\]
is independent of the projective coordinate and defines
a scalar of $(m,\xi,\ell)$. Explicitly put $Z_0=Z$,
$Z_{i+1}=[R,Z_i]$ and
$w_{ij}=\dd\alpha_0(Z_i,Z_j)$. The condition is
$w=w_{01}\ne0$, and
\[
               S=\frac{w_{03}+3w_{12}}{w}
                            -\frac32\left(\frac{w_{02}}w\right)^2 .
\]
This follows by writing the pulled back vector as
a scalar times $(1,z)$ in a fixed basis.

After an arbitrarily small analytic perturbation of the
line within $\xi$ we can suppose
\begin{equation}\label{e:hopf-reeb}
\begin{gathered}
    (w,Rw,R^2w,R^3w)\ne0\quad\text{everywhere},\\
    \operatorname{rank}\big(\dd(R^k S)\big)_{0\le k\le5}=3
                                      \quad\text{where }w\ne0 .
\end{gathered}
\end{equation}
Indeed replace $Z$ by $Z+gE$, or $\beta$ by
$\beta-g\gamma$, varying $g$ in a finite space of
trigonometric polynomials spanning all nine-jets at
each point. In a flow box with coordinates $(t,x,y)$
take a basis of the plane transported by the flow.
The local projective coordinate $z$ has free jets,
since the change from $g$ to $z$ is pointwise fractional
linear with nonzero derivative. Failure of the first
condition sets the first four $t$ derivatives to zero.
For the second, the eighteen entries of the matrix
are independent jet coordinates. In row $k$ the
highest derivatives are
$\partial_j\partial_t^{k+3}z$ divided by $\partial_t z$,
for $j=t,x,y$. Rank at most two thus costs at least
four conditions. The projections of these bad strata
onto the parameter space have measure zero.

To prove \eqref{e:hopf-left}, apply $Y$ to the six
scalars $R^kS$. By naturality the results are linear
differential expressions in $QY$, obtained by
differentiating the scalar formulas with respect to
the volume, plane and line. Similarly $[Y,R]$ is a
linear differential expression in $QY$ everywhere.
On $w\ne0$ use the matrix of differentials in
\eqref{e:hopf-reeb} to recover $Y$. Multiplying by the
determinant of its Gram matrix on the three columns,
then clearing powers of $w$, gives
\[
                         P_0 QY=bY
\]
with analytic coefficients and $b\ne0$ where $w\ne0$.
Indeed the displayed formula for $S$ has only powers
of $w$ in its denominators after the contact normalization.
The identity extends by continuity. Bracketing with
$R$ gives successive operators $P_j$ with
$P_jQY=(R^j b)Y$, by subtracting the known bracket
term. The analytic function $b$ does not vanish
identically along any orbit by \eqref{e:hopf-reeb}.
Thus for some finite $J$, $\sum_{j=0}^J(R^jb)^2>0$
everywhere by compactness. Taking
\[
          P=\frac{\sum_{j=0}^J(R^j b)P_j}
                       {\sum_{j=0}^J(R^j b)^2}
\]
proves \eqref{e:hopf-left}.

\begin{proof}[Proof of Theorem~\ref{t:hopf-data}]
Start with a smooth coframe in the desired class with
contact first row. If only the sign is specified, take
a total foliation in the prescribed class and apply
contact approximation to the first plane as in
Section~\ref{s:hopf}. Approximate the coframe by
trigonometric polynomials in $C^1$, preserving the
contact isotopy class by straight interpolation. Make
the perturbation \eqref{e:hopf-reeb} and solve the
momentum by \eqref{e:hopf-lower}. All triangular changes
preserve the frame class and the contact plane.

The vanishing of the adjoint kernel gives the
unrestricted analytic chart of
Section~\ref{s:all-positions}. The chart submersion
and Proposition~\ref{p:ordinary-restart} therefore
give the same dense $G_\delta$ conclusion in this
chart, for every prescribed frame class. By the
initial estimates in Theorem~\ref{t:fixed-direction}
the rescaled eigenframe is close in $C^1$ to the
free coframe, so the two classes persist.

For local symmetry use again the levels of $I$ in
the proof of Theorem~\ref{t:all-positions}. The plane
of the first eigenform on a level and the third dual
line approach $\xi,\ell$ in label coordinates.
The volume $I^{1/4}\mathrm{vol}_I/I_0(U)^{1/4}$
approaches $m$ there, since the factor $D e^{-ht}$
in the spatial volume cancels. These comparisons hold
in any fixed finite derivatives. The first condition
in \eqref{e:hopf-reeb} and the positive lower bound
for $\sum_{j=0}^J(R^jb)^2$ persist for the level
data on a small chart at large $L$. Here one can
use any nearby choice of generators for the plane
and line in the cleared formulas. A local Killing
field is tangent to these levels and preserves all
three objects. Thus it vanishes by \eqref{e:hopf-left}.
\end{proof}
\contentspart{Oscillations on closed three-manifolds}
\subsection{Removing the restriction on spatial topology}
\label{s:closed-space}

\begin{theorem}\label{t:closed-space}
Let $M$ be any closed connected oriented three-manifold.
Prescribe a homotopy class of oriented frames, a twist sign
and an irrational $U>1$ with bounded digits. There are
analytic vacuum data on $M$ with these initial frame and
twist properties, with incident parameter $U$ everywhere
and without local spacetime Killing fields near the initial
surface. Every future inextendible causal curve from this
surface undergoes infinitely many curvature excursions.
Almost every limiting position has an infinite ordinary
Bianchi II tail. The contact class may be specified as in
Theorem~\ref{t:hopf-data}.

One analytic family of free coframes, parametrized by
$1<U<\infty$, suffices for all such $U$ simultaneously.
The scale $L$ in the construction of the Cauchy data can
be chosen uniformly at each fixed digit bound.
\end{theorem}

\begin{proof}
The differential left inverse in \eqref{e:hopf-left}
allows us to arrange the required jet variations using
only unconstrained analytic functions. We include the
details since the order required of the variations goes
to infinity.

Use a compact real analytic realization of $M$ in Euclidean
space. To obtain one, start with a smooth embedding, for
example using cutoffs in a finite atlas and the coordinate
functions multiplied by these cutoffs. Adding three zero
coordinates trivializes the normal bundle since $TM$ is
trivial. In a tubular neighbourhood approximate the normal
coordinates in $C^1$ on a smaller closed tube by analytic
functions. Their common zero set there is a graph by
the implicit function theorem. One can approximate smooth
functions to any fixed finite order in the same way, by
cutoff and Gaussian convolution in ambient coordinates.
In particular we can approximate a smooth coframe using
the restrictions of the ambient differentials. Take an
analytic positive volume $m$.

Use the plane and line construction of
Section~\ref{s:hopf-data}, with ambient polynomials
instead of trigonometric polynomials in the jet argument.
The ambient linear functions give local coordinates at
each point, so polynomials of degree $j$ span all $j$-jets.
Near a coframe $\theta$ satisfying \eqref{e:hopf-reeb}
use the same finite $J$ in the definition of $P$.
The positive lower bound for the denominator and the
first condition in \eqref{e:hopf-reeb} persist. The
identity $PQ=I$ persists as well, by the cleared
identities, which do not require the rank hypothesis.

Write $\mathfrak m_\theta$ for the form $M$ obtained by
integration by parts in \eqref{e:hopf-lower}. Parametrize
lower triangular changes by
$b=(-F,N_{21},N_{31},N_{32})$ and two of the logarithmic
diagonal entries. Replace $b$ by
\begin{equation}\label{e:closed-projection}
             b-P^*(\mathfrak m_\theta+Q^*b)
\end{equation}
before making the change. The resulting coframe satisfies
momentum since $Q^*P^*=I$. This formula uses the operators
of the original coframe and works also on formal jets.
There is a fixed finite loss of derivatives.

At every input the resulting map onto constrained jets
of any order is submersive. To see this, retain the
original matrix $L$ of the triangular change after
correction. Vary the output through arbitrary momentum
jets extended to sufficiently high order. Use $L$ fixed
and the varied output multiplied on the left by $L^{-1}$
for the new input coframe. With the parameters of $L$
as raw triangular parameters the correction is now zero
to the required order. These raw parameters can have
a different initial value from the given ones. Add back
their original difference in $b$ by adding
$P_{\rm new}^*(\mathfrak m_\theta+Q^* b)$, using the
unvaried expression in parentheses. This restores the
initial input and makes no difference to
\eqref{e:closed-projection}. Differentiation gives the
submersion.

Use as raw variations of the input coframe and the six
parameters independent analytic functions, in a small
open ball with the supremum norm on a fixed complex
neighbourhood of the embedded manifold. For example
take functions holomorphic on a bounded ambient tube,
continuous on its closure and real on the real locus,
using the initial analytic coframe as a basis for
the variations. On reducing the tube all resulting
coframes have a common positive analytic radius and
uniform bounds in a finite atlas, by Cauchy's estimates
and the nonvanishing denominators. The polynomial
directions realize the finite jet variations above.
Thus the countable intersection argument after
Proposition~\ref{p:ordinary-restart} applies directly
in this Banach ball.

In fact use the same raw fields for all $U$. The operators
$P,Q$ are independent of $U$, and the triangular solution
is analytic in $U>1$ with uniform bounds on compact
intervals. For each fixed $A$ the compact set of angles
with digits at most $A$ has Lebesgue measure zero, by
bounded distortion of continued fraction cylinders and
the fixed fraction removed at each refinement. Use this
set also in the compact cover for each $F,q$ in the proof
of Theorem~\ref{t:all-positions}. Each path of fixed
length is constant as a word locally on the set.
In a finite-dimensional perturbation space of dimension
$l$ the bad jets are covered locally by four independent
equations in the perturbation variables at fixed point
and angle. These equations are smooth also in the angle,
as seen in the proof of Proposition~\ref{p:ordinary-restart}.
Thus the bad parameters lie in countably many smooth
images of subsets of $\RR^{l-4}\times\RR^3$ times the
null set of angles. They still have measure zero. Take
the countable intersection also over $A$.

Use local analytic volume coordinates for $m$ in
Theorem~\ref{t:fixed-direction}. The intrinsic series
agree in overlaps, and the estimates at a label use only
a smaller coordinate ball. Finitely many such balls give
a common threshold for $L$. The finite covering also
gives the label dimension bound of Theorem~\ref{t:ordinarytail}.
The proof of Theorem~\ref{t:all-positions} now gives the
curvature assertion by compactness. The argument with the
levels of $I$ in Theorem~\ref{t:hopf-data} gives absence of
local symmetries, since the volume obtained in the limit
on the levels is precisely $m$.
\end{proof}
\section{Tidal compression through the spatial transitions}
\label{s:jacobi-collapse}

In the examples just constructed the contraction acts on
every freely falling body. A body can stretch in one or
even two directions. It is the volume in the rest frame
that has a uniform rate of decay. We prove the estimate
without differentiating the map to limiting labels. In
particular the body may pass through infinitely many
spatially structured transitions.

For a timelike geodesic let $V_J$ denote the volume of
three Jacobi fields orthogonal to the tangent. On a null
geodesic use the area of two Jacobi fields on the screen
$\dot\gamma^\perp/\RR\dot\gamma$. Let $\tau$ be the
remaining affine parameter with initial energy normalized
to one.

\begin{theorem}\label{t:jacobi-collapse}
In Theorems~\ref{t:fixed-direction} and~\ref{t:closed-space}
every future inextendible causal geodesic has finite affine
length, and
\begin{equation}\label{e:jacobi-collapse}
                    V_J\le C\tau^\delta,\qquad \delta>0 .
\end{equation}
There is no restriction on the twist of the Jacobi data.
The exponent can be chosen at fixed digit bound. In each
spacetime the constant is uniform for bounded initial
Jacobi data in orthonormal rest or screen frames. No
sequence of events tending to the future end accumulates
under a $C^1$ isometric embedding into a spacetime of the
same dimension with continuous Lorentzian metric.
\end{theorem}

This gives a strong curvature singularity in the sense
of Tipler \cite{Tipler}. The assertions hold also at
sufficiently high finite differentiability if the waits
and exits of Proposition~\ref{p:exit} with a fixed bounded
digit set cover every label of a compact initial surface
for all future harmonic time, with the margins of
Section~\ref{s:disks}.

\subsection{The Jacobi equation at large boosts}

Use the harmonic time $s$ in the current normalized
units of a comparison. For this subsection $N$ is the lapse
in these units, $E$ the energy relative to the slice
normal $n$ and $'$ denotes differentiation along the ray
in $s$. Write
\[
 U=n+v,\quad \dot\gamma=EU,\quad
 L=N/E,\quad l=(1-|v|^2)^{1/2},\quad
 S=I-vv^t/(1+l).
\]
The dot denotes increasing affine parameter, so that
$\gamma'=NU$. We have
\[
    E'/E=-k(v,v)-A\cdot v,\qquad
    L'/L=-h+k(v,v)+2A\cdot v .
\]
Let $\omega_{ij}=\g(e_i,\nabla_{\gamma'}e_j)$ in the
spatial frame. Then
$v'=-\omega v-kv-A-(E'/E)v$ and $l'=-(E'/E)l$.

Identify $\RR^3$ isometrically with $U^\perp$ for $l>0$
by sending the $i$th coordinate vector to
$B_i=S_i+(v_i/l)U$, where $S_i$ is column $i$ of $S$
in the spatial frame. The connection and tide in this
basis are
\begin{equation}\label{e:jacobi-boost}
 \begin{aligned}
 \Omega&=S^t(S'+\omega S)+v(v')^t,\\
 H_{ij}&=N^2\g(R(S_j,U)U,S_i).
 \end{aligned}
\end{equation}
Indeed $\nabla_{\gamma'}U=-(E'/E)U$ and
$\g(U,\nabla_{\gamma'}S_j)=l v_j'$, since
$\g(U,S_j)=l v_j$. Both matrices extend continuously
to the closed velocity ball. At its boundary $Hv=0$
and $\Omega v=-v'$, so the connection preserves
$v^\perp$. Its restriction is the screen connection
by direct spatial projection.

With $D_s=\partial_s+\Omega$, the Jacobi variables
$(J,P)$ satisfy
\begin{equation}\label{e:jacobi-first}
         D_sJ=P,\qquad D_sP=(L'/L)P-HJ .
\end{equation}
Here $P$ is the affine covariant derivative multiplied by
$L$. We estimate the third exterior power of the evolution
of \eqref{e:jacobi-first} on the whole closed ball, and
the second exterior power on the screen at the boundary.

\subsection{Contraction on a long Kasner interval}

Use diagonal axes in Kasner, $k_{ii}=-h p_i$. In this
model $h$ is a positive constant bounded above and away
from zero in the comparison units. The velocity equation
is
\[
       v_i'=h(p_i-\bar p)v_i,\qquad
                 \bar p=\sum p_i v_i^2 .
\]
Thus $\bar p$ is strictly increasing except at zero and
the six signed unit axes. Its derivative divided by $2h$
is the variance of the $p_i$ and zero with probabilities
$v_i^2$ and $l^2$. The exponents are distinct and no $p_i$
vanishes.

At zero, the exponents of \eqref{e:jacobi-first} for
component $i$ are $-h$ times
\[
                         p_i,\quad 1-p_i .
\]
At a signed unit axis $a$ the two screen components $i\ne a$
give $-h$ times
\[
                     p_i,\quad 1+p_a-p_i .
\]
The third component in the extended system has roots zero
and $-h(1+p_a)$. In fact the connection vanishes at the
equilibria, and in the transverse entries the diagonal
tide divided by $h^2$ is $p_i(1-p_i)$ at zero and
$p_i(1-p_i)+p_a p_i$ on the axis, by the Kasner
curvature formula.

The sum of the smaller numbers in the three pairs at
zero is either $2(1-\max p_i)$ or $1+2\min p_i$.
At an axis the sum of the two smaller screen numbers
is one of
\[
                  1-p_a,\qquad 1+3p_a,\qquad 2(1-p_j)
                    \quad(j\ne a).
\]
Indeed in the mixed choice add $p_i$ and $1+p_a-p_j$.
Adjoining the longitudinal zero to the two chosen
numbers gives the three smallest in the extended system.
All the sums have a uniform positive lower bound since
the exponents stay in a compact subset of $(-1/3,1)$.
The exterior systems in question therefore have uniformly
negative spectral abscissa at every equilibrium.

Consequently their evolution operators on an interval
of length $T$ in Kasner are bounded by $Ce^{-cT}$.
For detail, take a common block length so large that
at the equilibria the norms over one block are below
$1/4$. This is possible also for multiple roots by
triangularization of the bounded matrices. In fixed
neighbourhoods of the equilibria the norms are then
below $1/2$ by continuous dependence. Outside these
neighbourhoods $\bar p$ gains a fixed positive amount
in the first short part of each block by compactness.
Only boundedly many such blocks can occur. This proves
the bound. In particular on some fixed longer block the
contraction persists when the optical fields and their
first derivatives are sufficiently close to the Kasner
ones. One can compare in frames parallel along the ray
or use \eqref{e:jacobi-boost}, with $l$ as an additional
variable to include the null limit.

\begin{proof}[Proof of Theorem~\ref{t:jacobi-collapse}]
Use the backward comparisons of Theorem~\ref{t:all-positions}
from an arbitrary late event, including in the case of a
permanent wait. Let $S_*$ be the sum of elapsed times in
the successive normalized units up to an intermediate
event. The affine length bound there only used these
comparisons. By \eqref{e:wait-two}, \eqref{e:residence}
and \eqref{e:residence-tail}, outside bounded total time
per exit we have intervals close enough to Kasner for
the preceding contraction. There are boundedly many
such intervals per exit. On the rest the coefficients
are bounded by the optical estimates. On changing units
$P$ in \eqref{e:jacobi-first} is multiplied by a bounded
factor, and a frame change is orthogonal. Thus
\[
             V_J\le Ce^{-c S_*},\qquad
                     L\ge c e^{-C S_*}.
\]
Indeed the number of exits up to $S_*$ is
$O(1+\log(1+S_*))$ by \eqref{e:doubling}, so all
fixed costs can be absorbed. The second bound follows
by integrating the bounded logarithmic derivative.
Compare from far enough ahead to have at least one
more unit of normalized time beyond the intermediate
event. This is possible since bounded normalized times
give bounded harmonic times by the bounds on changes
of units. On that unit $L$ remains comparable, giving
$\tau\ge c e^{-C S_*}$ and \eqref{e:jacobi-collapse}.

\smallskip\noindent\emph{A continuous boundary.}
Every timelike curve going to infinite harmonic time
has a sequence of events with a Kasner limit in a
neighbourhood, with distinct exponents. Indeed take
backward comparisons from successively later events.
There must be arbitrarily long waiting interiors at
late times, since each exit uses at most a constant
times the length of the preceding wait and the number
of exits grows at most logarithmically. A last partial
wait may be used as well. Take their middle portions.
The fields and their fixed derivatives converge to
Kasner data there by \eqref{e:wait-two} and passage to
a subsequence. The strict outgoing margins keep the
events a fixed distance from the radial boundary after
one fixed interval of backward travel. In the normalized
local charts, measuring lengths in the lapse unit at the
event, this gives metric convergence on a fixed small
box with the event at the centre. Indeed the radial
equations recover the frame and lapse, and the evolution
gives the time derivatives. Four derivatives suffice.

Apply the local time separation argument of
\cite[proof of Theorem 10.3]{Prescribed}. We detail why
it applies without any control of derivatives of the
limiting label map. Suppose events at times tending
to infinity accumulate at a point of the extension.
This point lies outside the image, by openness of the
embedding and continuity of the inverse there. Use a
chart Minkowskian at the point, missing the compact
initial slice. On a subsequence choose a common future
direction. Every past directed timelike path in this
chart starting at one of the events stays in the
image, by compactness between the starting time and
the initial slice. Hence the short vertical segment
immediately to the past of the point lies in the image,
by joining each of its points to a member of the
subsequence. Its lift tends to infinite time by the
same compactness.

Take pairs of points on this vertical with first point
at a Kasner centre just obtained and second point a
fixed small normalized time later. The speed bound in
the convergent charts confines the intervening causal
diamonds to uniform convex normal neighbourhoods. Every
connection stays also in the extension chart. Indeed
replace successively longer initial segments of a causal
connection by the corresponding geodesics to deform it
to the unique connecting geodesic. In this homotopy
staying in the chart is open and closed, by the chart
cone bound and the short vertical separation. Apply
this also to the original vertical. Conversely chart
connections lift by the backward argument just given.
After division by the vertical coordinate separation
all internal time separations therefore tend to the
Minkowski values on converging configurations. In fact
the rescaled diamonds are bounded, the cone comparison
with a wider constant metric bounds lengths above and
straight timelike segments give the lower bound.

These are precisely the local hypotheses of the transverse
second variation in \cite[Section 10.3]{Prescribed}.
Recall that the connecting geodesics in the convergent
charts tend to a nonconstant causal geodesic of Kasner.
One moves a point transversely by a small fraction of
the geodesic length between the tips. The flat midpoint
identity for the squared distances from three equally
spaced points to the moved point forces
$\g(R(e,k)k,e)=0$ for every spacelike $e$ orthogonal to
the limiting tangent $k$, along the whole segment.
The Taylor expansion there uses only the first three
derivatives of the squared interval in the endpoint
variables and works even for a null limit. In Kasner
the timelike tide cannot vanish since $\Re\II>0$.
The null tide can vanish only in four fixed spatial
directions in the diagonal frame, each having two
nonzero components. Their ratio cannot be constant
on a geodesic since the corresponding exponents
differ. This excludes accumulation.
\end{proof}

\readingpart{Stability for every datum in a ball}
\contentspart{A ball in the four freely variable functions}
\section{Stability under bounds at every derivative order}\label{s:balls}

We return to the initial value problem. The four conditions
at a last passage gave a large population of oscillating
observers for generic data. To keep a population for
\emph{every} datum in a ball we shall control the simultaneous
failure of many future transitions. The construction uses
a different Cauchy surface from Theorem~\ref{t:main}.
We fix constant mean curvature, use four independent functions
on that surface, and prescribe how large their successive
derivatives may be. This also allows us to follow the
observers who leave the surface orthogonally.

The space of perturbations matters even at a given Gevrey
radius. We first give results in norms on the eigenspaces
of the flat Laplacian. They include explicit estimates for
changes in the data at the limiting radius and yield
clock laws for the freely falling observers. We then
consider norms specified directly by derivative order.
In this construction $\kappa$ denotes $K_{\rm g}$, and
the harmonic time used for the evolution starts on a
nearby regular surface. The passages and endings are
always those of \eqref{e:read}.

For an irrational $1<U<2$ define
\begin{equation}\label{e:digits}
 u_1=U,\quad d_j=\lfloor u_j\rfloor,\quad
 u_{j+1}=(u_j-d_j)^{-1},\quad
 u=u_j,\ u_j-1,\ldots,u_j-d_j+1 .
\end{equation}
The last list gives the incident parameters of the passages in
era $j$. A typical record has the limiting frequencies of all finite
words given by the digits of $t$ in $[0;d_2,d_3,\ldots]$ with law
$\gauss(\dd t)=\dd t/((1+t)\log 2)$ on $(0,1)$.

We say that a geodesic has an \emph{oscillatory end} here if its
remaining proper time, or affine length for light, is finite,
$|\II|$ tends to infinity, and it has the following history.
The readings are defined throughout. There are infinitely many
passages and endings giving \eqref{e:digits} for some $U$. Near every
late passage the metric approaches the corresponding member
of a family of vacuum Bianchi II solutions. More explicitly, put
$\beta=2/(u+1/u)$, $C=\cosh(\beta v)$. The comparison metric is
\begin{equation}\label{e:taub}
  -e^{-2v}C\,\dd v^2
  + C^{-1}(\dd z^1+\beta z^3\dd z^2)^2
  + C\big(e^{-\beta u v}(\dd z^2)^2+e^{-\beta v/u}(\dd z^3)^2\big).
\end{equation}
There are centres on the geodesic in the transitions and length
units tending to zero in which the differences from
\eqref{e:taub} tend to zero smoothly on every fixed compact box.
The point at $v=z=0$ is the centre of the curvature pulse.
The negative crossing has a known offset from it. In
Proposition~\ref{p:taub} we give growing boxes of comparison,
large enough to contain both crossings whenever there is an
ending. The estimates include $u\to1$ and $u\to\infty$,
the latter giving a flat limit in these units.

\subsection{A ball of vacuum data}\label{s:ball}

Write $d=(\gamma,\kappa)$ for the metric and covariant second
fundamental form on the initial torus, the latter with sign given
by half the normal derivative towards the singularity. Fix the
length unit by $\tr_\gamma\kappa=-1$. In harmonic spatial coordinates
with the translations fixed, we use a regular constraint chart
\begin{equation}\label{e:chart_intro}
                    d=\cD(w),\qquad w=J(d-d_*).
\end{equation}
Here $d_*$ is analytic. There are four unrestricted real functions
of three variables in $w$. Except at finitely many Fourier
coordinates, $J$ takes the two flat transverse trace-free components
of each tensor. The construction in Section~\ref{s:chart} also
shows that the chart represents the whole local quotient by small
changes of labels and slice.

We specify the norm. Use a flat torus of side $2L_{\rm box}$ with
base frequency $\omega=\pi/L_{\rm box}$. Work with a fixed integer
$s_0\ge6$, and use the spaces
\[
 E=(H^{s_0+2})^2\oplus(H^{s_0+1})^2,\qquad
 X=H^{s_0+2}(\Sym^2)\oplus H^{s_0+1}(\Sym^2)
\]
for $w$ and $d$, respectively. For $S\ge1$ measure the Gevrey
radius by
\begin{equation}\label{e:ordinary}
       |w|_{S,R}=\sup_{m\ge0}\frac{R^m}{(m!)^S}
                              \|\nabla^m w\|_E ,
\end{equation}
using the full ordered array of flat derivatives with its Euclidean
norm, and likewise for $d$ in $X$. Let $E_R$ denote the space
with finite norm \eqref{e:ordinary} at the given order.

For $n>0$ ranging over lengths of integer vectors let $H_n$ be
the real eigenspace of $-\Delta$ with eigenvalue $\omega^2 n^2$.
Write $m_n=\dim H_n$ and $w_n$ for the four columns of real
Fourier coefficients in this space, normalized in $E$. The
matrix norms below are Hilbert norms. Set
\begin{equation}\label{e:weight}
 W_n=(2+n)^{-1+1/(4S)}e^{-a n^{1/S}},\qquad
 R_*=\omega^{-1}(a/S)^S,\qquad \ell_n=\log(2+n).
\end{equation}
Take $W_0=1$ and let $\ell$ act by $\ell_n$ in each eigenspace.
The power in $W$ makes $W_n$ the size per real coefficient
which, spread over the spectrum, saturates the ordinary
norm at $R_*$.

Independently in each $H_n$ choose a four-dimensional
subspace $V_n$ with rotation invariant law. This is possible
since each $m_n\ge6$ by signs and permutations. In the
four copies of $H_n$ take the convex hull
\[
   K_n=\operatorname{conv}
        \{T B:\ B\in V_n^4,\ \|B\|\le1,\quad
                   T\text{ induced by a flat torus isometry}\}.
\]
Write $\|v_n\|_n$ for the norm with unit ball $K_n$, set
to infinity off its span. In fact almost surely the
translates alone span the whole space. Each Fourier pair
has a nonzero projection of $V_n$, and averaging translates
against the two characters isolates that pair. Use the sum
of two spaces with norm
\begin{equation}\label{e:ball}
  \|w\|_{\cE}=\inf_{w=v+g}
       \left(|v_0|+\sup_{n>0}\frac{\|v_n\|_n}{\sqrt{m_n}\,W_n}
                                 +|\ell^q g|_{S,R_*}\right).
\end{equation}
It is invariant under flat isometries. In every direction
a power of a logarithm suffices as extra weight. We prove
the continuous inclusion in $E_{R_*}$ in Section~\ref{s:chart}.

\begin{principal}[Nonlinear stability]\label{t:spectral-main}
Given $\ep>0$ and $S\ge1$, there are a torus, a chart
\eqref{e:chart_intro}, $a>0$ and an integer $q>0$ such that for almost every
choice of the spaces $V_n$ there is a nonempty open ball
in \eqref{e:ball} with the following properties.
\begin{enumerate}
\item For every $w$ in the ball the maximal globally hyperbolic
vacuum development of $\cD(w)$ has no nonzero Killing vector
field on any open set. In fact the real and imaginary parts of
$\tr\cW^2$ and $\tr\cW^3$ form local coordinates almost
everywhere in spacetime.
\item The unit normals launched from a compact set of relative
initial volume greater than $1-\ep$ have oscillatory ends and
typical records. The parameter $U$ on this set is the restriction
of a smooth submersion.
\item One may specify in advance finitely many momentum annuli
$0\le r_-<|\pi|_\gamma<r_+<\infty$. In each, a fraction greater
than $1-\ep$ of Liouville volume has oscillatory ends and typical
records, both for unit mass and for light.
\end{enumerate}
Both $w$ and $\cD(w)$ have finite norm at $R_*$ and infinite norm
at every $R>R_*$. At any point of the ball one may add
an arbitrary sufficiently small increment in the ordinary
norm \eqref{e:ordinary} at $R_*$ with \emph{any} positive
increase in the base Sobolev indices. This includes all sufficiently
small increments in $E_R$ for fixed $R>R_*$.
\end{principal}

The randomness in this statement concerns the choice of function
space. Once the space and ball have been chosen, all four functions
can vary independently throughout the ball. In particular all
bounded spectral multipliers of the flat Laplacian act boundedly
on this space, as do the Riesz transforms. Indeed
translations along a coordinate circle in $H_n$ give a
trigonometric polynomial of degree $d\le n$. Its derivative
in $\|\cdot\|_n$ costs $O(\omega n)$ by duality. For a scalar
polynomial multiply by $z^d$ on the unit circle, use the
maximum principle inside and outside to bound the result
within $1/n$ of the circle, then apply Cauchy's estimate.
Divide the derivative by $\omega n$ to get the Riesz bound.
Polynomial directions give a dense set of responses
in the smooth tangent space. We will also allow $\dim V_n$ to
increase with $n$.

There is further freedom in the ordinary norm at the
critical radius. For instance we can add to every member
of a smaller ball an arbitrary small function of two
variables, or even a product of it with a function of the
third variable, small in \eqref{e:ordinary}. We can also
allow arbitrary changes of Fourier coefficients supported
on a sufficiently sparse set chosen after seeing the data.
Theorem~\ref{t:freedom} includes these and allows prescribed
families of directions without the logarithmic weight.

\subsection{Comparing the entire histories}

For a normal observer let $\tau$ be remaining proper time and
$\tau_*$ its value at launch. Set
\begin{equation}\label{e:two_clocks}
  s=\log(1+\log(\tau_*/\tau)),\qquad
  C=\log(1+\tfrac14\log^+|\II|),\qquad
  V=(\Re\SI,|\Im\SI|).
\end{equation}
A change in the initial scale of an era can raise very small
remaining times to a different power. This accounts for the
double logarithm in the comparison.

\begin{principal}[Matching]\label{t:match}
Fix any datum $d_0$ in Theorem~\ref{t:spectral-main} and a compact set
$A_0$ of normal launches as in that theorem, chosen in the proof.
As $d$ tends to $d_0$ within the ball, there are smooth
diffeomorphisms $\Phi_d$ of the initial torus and compact sets
$A_d\subset A_0$ such that
\[
   \Phi_d\longrightarrow\id\ \text{in }C^\infty,\qquad
           \Vol_{\gamma_0}(A_0\setminus A_d)\longrightarrow0.
\]
For every $y\in A_d$, the normal from $y$ in $d_0$ and that from
$\Phi_d(y)$ in $d$ have identical era lengths at every index.
Their lifetimes differ by $o(1)$. There are increasing
smooth diffeomorphisms $\theta$ of $[0,\infty)$, one per pair, matching
the passages and endings, such that
\begin{equation}\label{e:uniform_match}
 \sup_{y\in A_d,\,s\ge0}
  \left(|\theta(s)-s|+|\theta'(s)-1|+|C_d(\theta(s))-C_0(s)|
                    +|V_d(\theta(s))-V_0(s)|\right)\longrightarrow0 .
\end{equation}
The same assertions hold on compact sets of relative
Liouville volume greater than $1-\ep$ in the stated annuli,
with a symplectic diffeomorphism of phase space for each
mass and affine length for light. It suffices throughout
to have $d\to d_0$ in $X$ within the family.

For any prescribed $\gamma>1$ the construction can give
these initial displacements $v_d$ with
\[
     \sup_{m\ge0} e^{-\eta m^\gamma}
               \|\nabla^m v_d\|_\infty\longrightarrow0
                           \qquad\text{for every }\eta>0 .
\]
\end{principal}

A consequence is continuity in total variation of the laws of
the \emph{infinite} records, comparing $A_0$ and $\Phi_d(A_d)$
with their respective normalized volumes. The effects of changing
the launch point itself are quite different. Write
$\hg=\pi^2/(6\log2)$.

\begin{principal}[Spatial resolution and time]\label{t:laws}
In Theorem~\ref{t:spectral-main} let $r_n$ be the distance on the initial
slice to the nearest retained launch with a different record
through era $n$, using the infimum and a fixed upper bound for
the diameter if the set is empty. Write $r_n^B$ for the same
distance using just the bits $\one_{\{d_i\in B\}}$, for any
fixed nonempty proper subset $B$ of the positive integers.
For each $\delta>0$
\[
   \mathbb P\{\max_{r=r_n,r_n^B}|{-n^{-1}\log r}-\hg|>\delta\}
                         \le C_\delta e^{-c_\delta n}
\]
uniformly in the ball. Here $\mathbb P$ is retained relative
volume. One may restrict the comparison to any subpopulation of
relative volume bounded below.

Let $w_n$ be the length of the interval of angles with the
given first $n$ digits and $w_n^B$ the length of the maximal
interval about $U$ with the same $n$ bits, ignoring rational
angles. Then $w_n\le w_n^B\le w_{n-2}$ for $n\ge4$. Both
\begin{equation}\label{e:record-width-law}
             \frac{r_n|\nabla U|}{w_n},\qquad
             \frac{r_n^B|\nabla U|}{w_n^B}
\end{equation}
have the uniform limiting law on $[0,1/2]$, in any fixed
positive volume subpopulation and in the empirical distribution
along almost every launch.

At the era endings the empirical law of
$Z=4\log(\tau_*/\tau)/\log|\II|$ has, almost surely, distribution
function
\begin{equation}\label{e:cdf}
   \frac1{2\log2}\log\frac{3z-2}{7-3z},
                     \qquad 3/2\le z\le2 .
\end{equation}
The same law holds in the limit at the $n$th ending in any fixed
positive-volume subpopulation.
\end{principal}

There is a second time statistic which requires no knowledge
of the remaining lifetime. At each ending divide the elapsed
time between the surrounding passages by the time from
the ending to the next passage. The ratios have a universal
distribution in the limit, with finite mean and infinite
variance. Their centred sums, divided by $n^{5/8}$ after
$n$ eras, have a stable limit of index $8/5$. The exponent
comes from the two possible orders of the receding axes
during a curvature transition. In the matching of
Theorem~\ref{t:match} the sum of the absolute changes of
all the ratios tends to zero
(Theorem~\ref{t:intervals}).

\subsection{All directions at the critical radius}

We use probability in a second way to study perturbations in
the ordinary space $E_{R_*}$. Give all real Fourier coefficients
in $E$ independent uniform distributions on $[-W_n/\ell_n,W_n/\ell_n]$. Denote the resulting random four functions,
scaled by a fixed positive constant to have $|X_1|_{S,R_*}\le1$,
by $X_1$. This law has compact support in $E_{R_*}$.

\begin{principal}[Ordinary Gevrey perturbations]\label{t:ordinary}
The centre $w^\circ$ of the ball in Theorem~\ref{t:spectral-main} can be
chosen to have the following properties.
\begin{enumerate}
\item For every $k$, every $v_1,\ldots,v_k\in E_{R_*}$ and every
$\lambda>0$, take independent copies $X_1,\ldots,X_k$ of this law.
Almost surely the conclusions on symmetry and oscillation in
Theorem~\ref{t:spectral-main} hold on a whole neighbourhood of $w^\circ$
in the affine $k$-plane with directions $v_i+\lambda X_i$.
\item For every sufficiently small $\eta>0$ and every
$|g|_{S,R_*}\le\eta$, the same conclusions hold for
$w^\circ+g+\sigma X_1$ simultaneously over
$\sigma_0(\eta)\le|\sigma|\le\eta$ with probability
at least $1-\mathfrak b(\eta)$. Here for a fixed $\gamma>0$
\[
       \sigma_0(\eta)=\exp(-e^{H/2}),\qquad
       \mathfrak b(\eta)=\exp(-e^{5H/2}),\qquad H=\eta^{-\gamma}.
\]
The bound is uniform in $g$.
\item Let $G$ be any smooth map from a neighbourhood of zero in
$\mathbb R^k$ to $E_{R_*}$ with $G(0)=0$. There is a smooth
change of $w^\circ+G(y)$, flat to every order at zero, such
that the same conclusions hold throughout a neighbourhood of zero.
\end{enumerate}
\end{principal}

In part 2 the drift $g$ is chosen before the sample. The
bound holds simultaneously on the intersection of the
$\eta$-ball with any prescribed affine space of dimension at
most $e^{2H}$. For part 1 even a bounded sequence
of prescribed directions is possible. The coefficients of
the series can range independently in intervals about zero
of lengths proportional to $i^{-1}\log^{-q-1}(2+i)$
(Corollary~\ref{c:series}). If the sequence is specified
before choosing the centre, any summable lengths up to
a common factor suffice even without the random changes
(Theorem~\ref{t:freedom}).
The regularity of the data themselves can be much lower.
In Theorem~\ref{t:smooth} the logarithm of the Sobolev norm
of the $m$th derivatives grows as a prescribed power $m^c$,
for any $c>1$. This gives open balls of data outside all
Gevrey classes. The matching of the histories is unchanged.

\subsection{Two times at which to test a failure}

We evolve the actual data to a time
between transitions. There we undo the completed reflections
and read off new incident data. Their angle changes so little
from one reading to the next that its limit determines the
entire record. Its spatial derivative survives as well. This
is what permits the change of launch points in
Theorem~\ref{t:match}.

A difficulty with this argument is that the next reading might
never become available. We test for a possible first failure
at era $j$ using two earlier surfaces. At a depth of order
$\log j$ eras one can still vary the required derivatives
independently at many positions and return the variations to
the initial slice. At a small fixed fraction of $j$ eras the
values can be read accurately enough to detect a failure. A
small difference of the linearized readings connects the two
calculations. For the normal observers an additional variation
is needed. A gravitational wave can leave the region of all
the subsequent observations and still alter the initial normal
through the mean curvature equation.

Finally a small value at many positions imposes many simultaneous
conditions on the initial Fourier coefficients. We approximate the
readings and their first variations by polynomials. Near a simultaneous failure we find a regular real zero
of a polynomial system. We estimate the volume of its neighbourhood,
counting higher degrees separately in a few low modes. This
controls every perturbation in the ball at once. This step
also permits us to test for local symmetry throughout the
development. The distinction between global and local Killing
initial data in \cite{BCS} is essential here.
\section{Four functions on a regular surface}\label{s:chart}

Here and below $H^s$ on a flat torus uses the multiplier
$\langle\xi\rangle^s$, $\xi=\omega\nu$, and a dot on $H^s$ denotes
zero flat mean. Write
\begin{equation}\label{e:physical_constraints}
 \begin{split}
  T&=\tr_\gamma\kappa,\qquad
  H=\Scal_\gamma+T^2-|\kappa|_\gamma^2,\qquad
  M=\Div_\gamma\kappa-\dd T,\\
  G^j&=\partial_i(\sqrt{\det\gamma}\,\gamma^{ij}).
 \end{split}
\end{equation}
We use positive definite spatial metrics and spacetime signature
$-+++$. A constant Kasner slice will mean $(I,K)$ with $K$ a
symmetric matrix, $\tr K=-1$, $\tr K^2=1$.

\begin{proposition}\label{p:chart}
Fix the torus. Take analytic vacuum data of mean curvature $-1$
sufficiently close in $X$ to a constant Kasner slice. Assume there
is no nonzero spatial vector field preserving both tensors.
In harmonic coordinates call the data $d_*$. One can choose three
real Fourier functionals $B$ and a bounded linear $J:X\to E$
of the form described following \eqref{e:chart_intro} such that
\begin{equation}\label{e:chart}
       H=M=G=0,\qquad T=-1,\qquad B(d-d_*)=0,\quad J(d-d_*)=w
\end{equation}
has a unique nearby solution $\cD(w)$ for all small $w\in E$.
The solution is analytic as a map to $X$. It is also analytic
from $E_R$ to $X_R$ for all sufficiently small $R>0$, with
uniform neighbourhoods. The same holds about a compact family
of interior analytic points with a common strip and bound.
\end{proposition}

\subsection{Coordinates and dimensions}

Put $V=\sqrt{\det\gamma}$. A harmonic map of the form
$Y=x+\phi$, $\int\phi\,\dd x=0$, is obtained by solving
\[
             \partial_i(V\gamma^{ij}\partial_jY^k)=0
\]
as a perturbation of the flat Laplacian on $\dot H^{s_0+3}$.
It is a diffeomorphism. Two such harmonic markings with arbitrary
origins differ by a translation, by integration by parts.
Analyticity for analytic data also follows by translating the
coefficients in this invertible equation. In the new coordinates
$G=0$. The three derivatives $\partial_i d_*$ are linearly
independent by hypothesis. Three Fourier coordinates $B$ thus
suffice to make $[B(\partial_i d_*)]_i$ invertible. The condition
on $B$ fixes the small translation uniquely. It involves only
finite dimensional rotations of Fourier coefficients.

First omit $B$ and the three means of $M$. The equation rows in
the order $H,M,T,G$ have target
\[
 H^{s_0}\oplus(\dot H^{s_0})^3\oplus H^{s_0+1}
                                    \oplus(\dot H^{s_0+1})^3 .
\]
Supplement their linearization at $(I,K)$ by the following
coordinates $J_0$. At $\xi\ne0$, writing $e=\xi/|\xi|$, take the
components of each tensor in an orthonormal basis of
\[
     \{U\in\Sym^2\mathbb R^3:Ue=0,\ \tr U=0\}
\]
with the same basis for opposite frequencies. At zero take the
ten coordinates on the kernel of the two rows $H,T$, which are
independent since $K$ is not scalar.

This augmented operator is an isomorphism. Indeed, in a nonzero
mode let $(h,l)$ be in its kernel and put $P=I+ee^t$. Harmonic
gauge gives $he=\frac12(\tr h)e$, so $h=bP$. Then
$\tr l=K:h$ and $le=\frac12(K:h)e$. In the momentum row the
contracted variation of the connection vanishes by gauge and the
other connection term contributes $-\dd(K:h)/2$. Thus
$l=(K:h)P/4$. The scalar row becomes
\begin{equation}\label{e:spectral-variance}
     2b\big(|\xi|^2+K^2:P-(K:P)^2/4\big)=0 .
\end{equation}
The last two terms in parentheses have nonnegative sum by
Cauchy--Schwarz with weight $P$. The normalized high frequency
limit has the scalar curvature and gauge rows on $h$, and the
divergence less gradient of trace and the trace rows on $l$.
The same elimination gives injectivity there, uniformly on the
unit sphere. This proves bounded invertibility and hence the
assertion about the augmented operator also at $d_*$.

Restore the three means and $B$. We claim surjectivity of all
the equation rows before adjoining any $J$. First, the four
constraint rows have closed range of finite codimension by
the preceding isomorphism. An annihilator, written in lapse and
shift variables, satisfies the Killing initial data equations
\cite{KID}. For clarity, use momentum
$\pi^{ij}=V(\kappa^{ij}-T\gamma^{ij})$. Pair the constraints
$-VH,-2VM$ with $N,X_0$ and integrate the momentum term by
parts. Differentiation in $\pi$ gives
$2N\kappa+\lie_{X_0}\gamma=0$. Differentiation in $\gamma$ gives
the vanishing momentum variation, or equivalently
\[
   \nabla_i\nabla_j N+
   N(2\kappa_i{}^a\kappa_{aj}-T\kappa_{ij}-\Ric_{ij})
                           +(\lie_{X_0}\kappa)_{ij}=0 .
\]
These identities hold distributionally. Taking the variation of
$T$ gives
\begin{equation}\label{e:lapse_cmc}
             (\Delta_\gamma-|\kappa|_\gamma^2)N=0.
\end{equation}
As $|\kappa|_\gamma^2\ge1/3$, elliptic regularity and integration
give $N=0$. The spatial Killing equation makes $X_0$ smooth
by taking a divergence and using its zero trace. The hypothesis
gives $X_0=0$.

After solving the constraints, a normal displacement with speed
$N$ changes $T$ by the left side of \eqref{e:lapse_cmc}, preserving
the constraints. This solves the trace row with $N\in H^{s_0+3}$.
A spatial pullback changes $G$ by $-V\Delta_\gamma X_0$ at our
harmonic point and preserves the preceding equations. This hits
every zero flat mean source. Translations now give the $B$ rows.

It follows that the six restored rows are onto on the kernel of
the original equation rows. In $J_0$ coordinates choose six
coordinate vectors whose images are a basis of $\mathbb R^6$.
Delete these coordinates. If $b$ of them had nonzero frequency,
the $4+b$ remaining constants fill the four constant slots and
the $b$ empty slots. This defines $J$. The resulting differential
of \eqref{e:chart} is an isomorphism. The ordinary analytic implicit
function theorem proves the first assertion.

\subsection{The radius of the solution}

The norms in \eqref{e:ordinary} are complete by closedness of
distributional differentiation. For $s\ge4$, $0<R\le1$ and
$|\cdot|_{s,S,R}$ using base space $H^s$, one has
\begin{equation}\label{e:gevrey_product}
              |uv|_{s,S,R}\le C_s |u|_{s,S,R}|v|_{s,S,R}.
\end{equation}
To see the endpoint $S=1$, distribute $m$ ordered derivatives,
$i$ to $u$, $j=m-i$ to $v$. In the Fourier convolution bound the
Sobolev weight by $C_s(\langle\xi\rangle^s+\langle\zeta\rangle^s)$.
In the first term use the $\ell^1$ sum of the lengths of the
Fourier tensors of $\nabla^j v$. This is bounded by
$C\|\nabla^j v\|_{H^2}$ and thus, for $j\ge2$, by
$C\|\nabla^{j-2}v\|_{H^4}$. Tensor multiplication and permutations
of indices cost no factor depending on $m$. After normalization
the summand is bounded, apart from the two input norms, by
$C_s\binom mi^{1-S}(1+j)^{-2S}$. The other term interchanges $i,j$.
This proves \eqref{e:gevrey_product}. Each fixed differentiation
can also be paid for in the base Sobolev indices. Hence the
equations are analytic on the indicated spaces about our analytic
point, including inversion and real powers of the positive
determinant by expansion there.

Let $A$ be the augmented differential with $J$ at the analytic
point. Conjugate by translations $z$ on domain and range, acting
trivially on finite scalar targets. The resulting $A(z)$ is
analytic in the ordinary operator norm in a fixed complex
neighbourhood of zero. The coefficients are analytic, and away
from finitely many modes $J$ commutes with translations. The
same conclusion holds for $A(z)^{-1}$. Its ordered $i$th
derivatives have square sum of operator norms at most
$(C^{i+1}i!)^2$. Differentiating the identity for translating
$A^{-1}v$ thus costs, in the norm of order $m$,
\[
 C\sum_{i=0}^m(CR)^i
          \left(\frac{(m-i)!}{m!}\right)^{S-1}
 \le 2C,\qquad CR\le\tfrac12 .
\]
Here and in the sequel differentiation can be done at each finite
order in Sobolev space. No density in the supremum norm is
needed. This proves the radius assertion of
Proposition~\ref{p:chart} by the same implicit function theorem.
Ordinary local uniqueness identifies the solutions. The argument
is uniform on the compact interior families in the statement.
Translation differentiation at each smooth point also shows that
$D\cD$ and $J$ are inverse on the corresponding smooth tangent
spaces. Trigonometric polynomials are dense in the smooth input
space.

\subsection{The critical Fourier weights}\label{s:windows}

The norm with a supremum over derivative orders has a
useful description by frequency intervals. Write
$t_n=(\omega R_* n)^{1/S}=a n^{1/S}/S$ and
$I_k=\{n:k\le\sqrt{t_n}<k+1\}$, $k=0,1,\ldots$, including
the zero mode. Then
\begin{equation}\label{e:windows}
  |w|_{S,R_*}^2\asymp_S
         \sup_k\sum_{n\in I_k}
           \frac{e^{2S t_n}}{(1+t_n)^S}\|w_n\|^2 .
\end{equation}
Indeed in the norm of order $m$ the multiplier is
$(t_n^m/m!)^S$. Dividing it by $e^{S t_n}/(1+t_n)^{S/2}$
gives a bound $C_S\exp(-c_S|\sqrt{t_n}-\sqrt m|^2)$.
For $m>0$ this follows by Stirling's estimates and
$z-1-\log z\ge(\sqrt z-1)^2$ at $z=t_n/m$, absorbing
the factor $((1+t_n)/m)^{S/2}$. For $m=k^2$ on $I_k$
the quotient is bounded below by $c_S>0$, by the reverse
inequality with a constant on $1\le z\le4$. The case
$m=0$ is direct. Sum the upper bounds over $k$ to obtain
\eqref{e:windows}.

For $0<a\le1$, with constants now allowed to depend on $a$,
we obtain
\begin{equation}\label{e:fourier_radius}
 \begin{split}
  \|w_n\|&\le C(2+n)^{1/2}e^{-a n^{1/S}}|w|_{S,R_*},\\
  \sum_{D\le n<2D}\|w_n/W_n\|^2
          &\le C D^3 |w|_{S,R_*}^2,\qquad D\ge1,\\
  |W x|_{S,R_*}&\le C\left(|x_0|+
                            \sup_{n>0}\|x_n\|/\sqrt{m_n}\right).
 \end{split}
\end{equation}
The first is immediate. For the second the block meets
$O(D^{1/(2S)})$ intervals, and the ratio of the squared
weights to those in \eqref{e:windows} is at most
$C D^{3-1/(2S)}$. Conversely a single interval meets at
most $C_S$ dyadic blocks for $k\ge1$. Within a block the
radial width of the intersection is at most
$C_S a^{-1/2}D^{1-1/(2S)}$. Counting lattice points by
enclosing unit cubes gives
$\sum m_n\le C_S a^{-1/2}D^{3-1/(2S)}$ there.
This proves the last bound, with $C$ at most polynomial
in $1/a$, since $(1+t_n)^{-S}\le C_S a^{-S}/D$.
For $k=0$ simply sum through $(S/a)^S$.

It follows that both summands of \eqref{e:ball} embed
continuously in $E_{R_*}$. The sum is Banach since the
kernel of addition is closed. An arbitrarily small positive
increase in the Sobolev exponents pays for $\ell^q$, and
any larger Gevrey radius pays for this increase by
\eqref{e:windows}. For the law of Theorem~\ref{t:ordinary}
the factor $\ell_n^{-1}$ makes the tails tend to zero
uniformly at $R_*$, proving compactness of the support.
Finally $J$ is bounded at each fixed radius, so exclusion
of larger radii for $w$ excludes them for $d$ as well.
It suffices to consider radii just above $R_*$ where $d_*$
still has finite norm.

\subsection{Changing the initial slice}\label{s:regular_marking}

We also need coordinates before the choice of surface and labels.
Call such vacuum data $b$. In a short regular development of $b$
near a constant Kasner slice there is a unique nearby graph with
$T=-1$. Indeed the graph mean curvature linearizes in normal
coordinates at the constant solution to $\Delta-1$. The implicit
function theorem in $H^{l+2}\to H^l$, $l\ge6$, applies with the
spacetime metric close in a fixed higher norm, by ordinary Cauchy
stability \cite{Cauchy}. This argument at a smooth nearby
solution uses the invertible operator of \eqref{e:lapse_cmc}
times the normal component of graph displacement.

Project the points of $b$ to this surface along its unit normals.
Use the original points as labels on the new surface, whose data
we denote by $c$. Let $f(x)$ be the signed proper time along the
normal from the new surface to $b$ at $x$. On a sufficiently short
common slab the projection is a diffeomorphism, also if the
surfaces intersect. In the other direction start from $c$ and
take the graph of $f$ in Gaussian coordinates. The two operations
are inverse by Cauchy uniqueness. Both compact spacelike graphs
are Cauchy surfaces of the slab and give the same maximal
globally hyperbolic development \cite{CBG}. At $b$ the spatial
covector of these normal geodesics is $-\dd f$. This follows
directly by restricting $-\dd\tau$ in the Gaussian coordinates
$(\tau,x)$.

Write $c=\psi^*d$ in the coordinates already constructed. We
have thus obtained a bijection in smooth neighbourhoods
\begin{equation}\label{e:marking}
   \cA(b)=(c,f)=(\psi^*\cD(w),f),\qquad
           b=\cA^{-1}(\psi^*\cD(w),f).
\end{equation}
The four physical functions $w$ and the four auxiliary functions
$(\psi-\id,f)$ vary independently. We use $H^{s_0+3}$ to normalize
the Fourier coefficients of each auxiliary function. All the
maps just used are smooth on smooth families. For example in
finite differentiations of the Cauchy solution one can solve
the successive linearized equations from correspondingly higher
Sobolev spaces. We give quantitative versions of these estimates
below. In particular the differential in the eight inputs reaches
every solution of the four linearized constraints. To see this
directly, the surjectivity argument above for the four equations
persists near the reference data. At a smooth regular point every
smooth kernel vector integrates in smooth data by solving along
the orthogonal right inverse, as detailed below for the initial
preparation. Now differentiate \eqref{e:marking}. This use of all
eight variables will permit localized variations even in the
problem with a fixed initial mean curvature.
\section{What changes at a reflection}\label{s:reflection}

The equations will be used in two directions. To pass through
a transition we integrate an explicitly solvable part exactly.
To decide which transition comes next we undo the earlier ones.
In the second operation it matters that the reflections preserve
the momentum constraint pointwise, even for a spatially varying
time of incidence. We recall the variables of \cite{DHN,Prescribed,Spatial}
and give the identities we need, including a proof of momentum
preservation by transport.
\ifdefined\manuscriptcontents
In the notation of Section~\ref{s:polynomials} the three
roots $a,b,c$ are now written $X,Y,Z$, and the mixed
matrix is multiplied by the time density $\alpha$.
We keep this density explicit because the construction
will move the initial surface.
\fi

\subsection{Hamiltonian in a triangular frame}

On a coordinate domain write $\xx=(y,z,x)$ and use harmonic time
$t$ increasing towards the singularity, with zero shift. The
coefficient $\alpha(\xx)>0$ is a fixed spatial density. Set
\begin{equation}\label{e:triangular}
 \begin{gathered}
 \g=-N^2\dd t^2+\gamma,\qquad
 \gamma=\sum_a e^{2\ell_a}(\sigma^a)^2,\quad
 \sigma=C\dd\xx,\quad
 C=\begin{pmatrix}1&q&\chi\\0&1&w\\0&0&1\end{pmatrix},\\
 V=e^{\sum\ell_a},\qquad N=V/\alpha,\qquad
             \cV=V\gamma^{-1}\kappa=\tfrac{\alpha}2\gamma^{-1}\partial_t\gamma .
 \end{gathered}
\end{equation}
In local calculations $w$ denotes the last entry of the coframe.
The dual directions and the coefficient of the curvature wall are
\begin{equation}\label{e:twist}
 \begin{gathered}
 B_1=\partial_y,\quad B_2=\partial_z-q\partial_y,\quad
 D=\partial_x-\chi\partial_y,\quad B_3=D-wB_2,\\
 \Omega=Dq-B_2\chi,\quad
 [B_2,D]=\Omega B_1,\qquad
 \sigma^1\wedge\dd\sigma^1=-\Omega\,\dd y\wedge\dd z\wedge\dd x .
 \end{gathered}
\end{equation}
Use the scalar product $\langle a,b\rangle=a^t G b$,
$G=I-\mathbf1\mathbf1^t$, $\mathbf1=(1,1,1)^t$. Its three
distinguished linear forms, called roots, are
\begin{equation}\label{e:spectral-roots}
 X(\ell)=\ell_3-\ell_2,\qquad Y(\ell)=\ell_2-\ell_1,\qquad
 Z(\ell)=2\ell_1 .
\end{equation}
Each has square two for $G^{-1}$. Write
$r^\sharp=G^{-1}r^t$, $s_r=I-r^\sharp r$ for a root $r$,
and abbreviate $r(\ell)$ to $r$ in exponentials.

For the state $\state=(\ell,C,\nu,p)$ use the momentum
densities specified by
\begin{equation}\label{e:spectral-mixed}
 \begin{gathered}
 k_X=p_w,\qquad k_Y=p_q+w p_\chi,\qquad k_Z=\Omega,\qquad v=\nu/\alpha ,\\
 C\cV C^{-1}=
 \begin{pmatrix}
 \nu_1&e^{2Y} k_Y/2&e^{2(X+Y)}p_\chi/2\\
 k_Y/2&\nu_2&e^{2X}k_X/2\\
 p_\chi/2&k_X/2&\nu_3
 \end{pmatrix}.
 \end{gathered}
\end{equation}
The canonical one-form in coordinate volume is
\begin{equation}\label{e:canonical}
 \Theta=\tr((\cV-I\tr\cV)\gamma^{-1}\delta\gamma)
       =2\langle\nu,\delta\ell\rangle
           +p_q\delta q+p_\chi\delta\chi+p_w\delta w .
\end{equation}
Indeed $\delta C\, C^{-1}$ has entries
$\delta q,\delta\chi-w\delta q,\delta w$ above the diagonal.
Denote by $\Theta_i$ the evaluation on $\partial_i\state$.
In these variables the constraints of \eqref{e:physical_constraints}
are $-V^2H=\cH=0$, $VM=\cM=0$ with
\begin{equation}\label{e:spectral-constraints}
 \begin{split}
 \cH&=\tr(\cV^2)-(\tr\cV)^2-V^2\Scal_\gamma,\\
 \cM_i&=\partial_j(\cV^j{}_i-\delta_i^j\tr\cV)-\Theta_i/2 .
 \end{split}
\end{equation}
The second formula uses \eqref{e:canonical} for the connection
in the divergence. The Hamiltonian for evolution is
$\int\cH/\alpha\,\dd\xx$. In fact the kinetic term of the
Einstein action in this slicing has momenta \eqref{e:canonical},
and the curvature term changes sign under Legendre transformation.
At fixed $\alpha$ a metric variation gives
$\delta N/N=\tr(\gamma^{-1}\delta\gamma)/2$. Thus the spatial
equations set $\mathfrak G_{ij}=\gamma_{ij}\mathfrak G_{tt}/N^2$
for the Einstein tensor, equivalently $\Ric^{(4)}_{ij}=0$ by
taking the trace. For vacuum data, general normal and spatial
displacements with speeds $V\varphi$ and $W$ have generator
\begin{equation}\label{e:generator}
                \int(\varphi\cH-2\cM(W))\,\dd\xx .
\end{equation}
The spatial term pairs the metric momentum with $\lie_W\gamma$.
One holds the tests fixed in varying the data.

The useful expansion, with no integration by parts, is
\begin{equation}\label{e:ham}
 \cH=\langle\nu,\nu\rangle+
       \tfrac12\sum_{r=X,Y,Z}e^{2r} k_r^2+
       \tfrac12 e^{2(X+Y)}p_\chi^2+e^{2(Y+Z)}\cR .
\end{equation}
Here $\cR$ is polynomial in $e^X,e^Y,C$ and first and second
spatial derivatives of $\ell,C$. Its contribution to the
Hamilton equations has the same exponential factor and uses at
most two derivatives of positions and tests.

Here is a verification. Put
\[
 e_a=e^{-\ell_a} B_a,\quad \omega^a=e^{\ell_a}\sigma^a,\quad
 \cD_a=V e_a,\quad c_{ab}^d=V\omega^d([e_a,e_b]),\qquad
                         t_a=\sum_b c_{ab}^b .
\]
Using $\varrho=e^{Y+Z}=e^{\ell_1+\ell_2}$ gives
\begin{equation}\label{e:spatial_frame}
  (\cD_1,\cD_2,\cD_3)=\varrho(e^{X+Y}B_1,e^X B_2,B_3)
\end{equation}
and the following three rows of brackets,
\begin{align*}
 c_{12}&=\varrho e^X(B_2\ell_1-q_y,-e^Y\partial_y\ell_2,0),\\
 c_{13}&=\varrho(B_3\ell_1-\chi_y+wq_y,-e^Y w_y,-e^{X+Y}\partial_y\ell_3),\\
 c_{23}&=(e^Z\Omega,\varrho(B_3\ell_2-B_2 w),-\varrho e^X B_2\ell_3).
\end{align*}
Contract the curvature using
$2V\gamma(\nabla_{e_a}e_b,e_d)=c_{ab}^d-c_{bd}^a+c_{da}^b$.
This gives
\begin{equation}\label{e:ricci_contraction}
 V^2\Scal_\gamma=
 -\tfrac14\sum(c_{ab}^d)^2-\tfrac12\sum c_{ab}^d c_{ad}^b
 -\sum t_a^2+2\sum(\cD_a t_a-t_a\cD_a\log V) .
\end{equation}
The only square lacking $\varrho^2$ is that of the twist.
Its cross terms use $c_{21}^3=0$ or $c_{31}^2=\varrho e^Y w_y$.
Since $\Div_{\xx}\cD_a=-t_a$, we can integrate the derivative of
$t_a$ by parts before varying. This proves both assertions about
the remainder.

In particular
\begin{equation}\label{e:position}
 \alpha\partial_t(\ell,q,\chi,w)=
      (\nu,e^{2Y}k_Y,w e^{2Y}k_Y+e^{2(X+Y)}p_\chi,e^{2X}k_X).
\end{equation}
At a curvature transition the derivative on the right of
\[
     \delta\Omega=(D+\chi_y)\delta q-(B_2+q_y)\delta\chi
\]
will account for the increase of spatial order on each reflection.
\subsection{Exact solution while one root is active}\label{s:pulses}

The free system keeps only $\cH_0=\langle\nu,\nu\rangle$ in
\eqref{e:ham}. Use just the lower triangular part of
\eqref{e:spectral-mixed}, including the diagonal, to define $\cV_0$.
Use this in \eqref{e:spectral-constraints} with the unchanged $\Theta$
to define $\cM_0$. A free solution has constant $(C,\nu,p)$
and $\ell=l+tv$. On the null cone any displacement of $l$
along $\nu$, with spatially varying coefficient, leaves $\cM_0$
unchanged.

For a root $r$ put $\cH_r=\cH_0+e^{2r}k_r^2/2$. At $X,Y$ include
the corresponding upper entry $23,12$ respectively in defining
$\cV_r,\cM_r$. At $Z$ keep $\cV_0,\cM_0$. On incoming data with
$b=r(\nu)>0$, $k=k_r\ne0$, use the transformation $\Psi_r$
defined by
\begin{equation}\label{e:spectral-pulse}
 \begin{gathered}
  z=r(\ell)+\log|k/(2b)|,\quad
  J=\frac{2b}k\,\frac{e^{2z}}{1+e^{2z}},\\
  \ell'=\ell-\tfrac12r^\sharp\log(1+e^{2z}),\qquad
  \nu'=\nu-\tfrac12r^\sharp kJ ,
 \end{gathered}
\end{equation}
with the following increments, all unlisted variables unchanged,
\begin{equation}\label{e:spectral-increments}
 \begin{array}{c|l}
 X & \Delta w=J\\
 Y & (\Delta q,\Delta\chi,\Delta p_w)=(1,w,-p_\chi)J\\
 Z & (\Delta p_q,\Delta p_\chi)=((D-2\chi_y)J,-(B_2-2q_y)J).
 \end{array}
\end{equation}
In this formula $J$ is a scalar field. In particular $k$ is
unchanged. The outgoing affine asymptote is given by the
\emph{completed reflection} $S_r$ on $(l,C,\nu,p)$,
\begin{equation}\label{e:spectral-reflection}
    l_+=s_r l+r^\sharp\log|2b/k|,\qquad
    \nu_+=s_r\nu,\qquad J_+=2b/k ,
\end{equation}
using \eqref{e:spectral-increments} at $J_+$. It also acts on instantaneous
affine positions $l+tv$ by the same formula.

\begin{proposition}\label{p:scatter}
Without imposing the constraints, $\Psi_r$ is canonical for compact
variations and
\[
 (\cH_r,\cM_r)\circ\Psi_r=(\cH_0,\cM_0).
\]
Consequently the two generators \eqref{e:generator} with these
subscripts are conjugate for all tests. $S_r$ is canonical and
preserves both free constraints and their generators. In both
cases the substitution and its inverse have spatial order at
most two.
\end{proposition}

\begin{proof}
Put $b'=r(\nu')$. We have
\begin{equation}\label{e:phase}
     b'=-b\tanh z,\qquad |k|e^{r(\ell')}=b\sech z .
\end{equation}
This proves the scalar identity. To invert, take
$b=((b')^2+k^2e^{2r(\ell')})^{1/2}$, $J=(b-b')/k$, and recover
the position along $r^\sharp$ from
\begin{equation}\label{e:pulse_inverse}
 r(\ell)=
 \begin{cases}
 r(\ell')+\log(2b/(b+b')),& b'\ge0,\\
 -r(\ell')+\log(2b(b-b')/k^2),& b'<0 .
 \end{cases}
\end{equation}
The expressions agree where both are defined. Subtract the
increments, using the unchanged $q,\chi$ at $Z$. For $S_r$ one
simply uses $b=-r(\nu_+)$.

The diagonal contribution to the change of $\Theta$ is
\[
 -kJ\,\delta r(\ell)-b'\delta\log(1+e^{2z})=-k\,\delta J .
\]
At a swap the coframe contribution is $k\,\delta J$. At $Z$ its
integral is $-\int J\,\delta\Omega$ by \eqref{e:spectral-increments}.
Thus the change in the integrated form is exact. The same
identities hold for $S_r$, the diagonal change being
$-2b\,\delta\log|2b/k|$. Since both linearizations preserve
compact support, the symplectic identities and scalar identities
already conjugate the scalar evolutions. In particular
\eqref{e:spectral-pulse} on $\ell=l+tv$ solves the one-root problem.

For the swap of $i,i+1$, conjugating $C\cV_0 C^{-1}$ by
$I+J e_{i,i+1}$, with $e_{ij}$ a matrix unit, gives the new
triangular-frame matrix including the one upper entry. This is
immediate from $b'=b-kJ$ and \eqref{e:phase}. Hence in the
coordinate frame $\cV_r\circ\Psi_r=\cV_0$. The equality for
momentum follows from the pointwise equality for $\Theta$. With
$J_+$ the upper entry vanishes and the argument gives the free
identity.

For $Z$ it is convenient to use spatial covariance of the free
problem. Under a change of labels with derivative $P$ from new
to old coordinates and $m=|\det P|$, factor
\begin{equation}\label{e:flag_action}
 \begin{gathered}
 CP=L\widetilde C,\qquad
 \widetilde\ell_i=\ell_i+\log|L_{ii}|,\qquad
 \widetilde\cV_0=mP^{-1}\cV_0P,\quad
 \widetilde\nu=m\nu,\quad \widetilde\alpha=m\alpha ,
 \end{gathered}
\end{equation}
where $L$ is lower triangular and $\widetilde C$ upper
unitriangular. Evaluation at corresponding points is understood.
This is defined locally at the identity. For
$A=C\cV_0C^{-1}$ write
\[
     \Theta/2=\langle\nu,\delta\ell\rangle+
              \tr((A-I\tr A)\delta C\,C^{-1}).
\]
Inserting $\delta C\,C^{-1}=\delta L\,L^{-1}
+L\delta\widetilde C\,\widetilde C^{-1}L^{-1}$ proves covariance
of the form, since the first summand contributes precisely the
diagonal shifts. Evaluation on the infinitesimal action of $W$
adds $\tr((\cV_0-I\tr\cV_0)\partial W)$ to the transport term
$\Theta_i W^i/2$. Thus $-2\int\cM_0(W)$ generates this action.

Both $\cH_0$ and $\cH_Z$ transform as densities of weight two,
since $\widetilde\Omega=(\det P)\Omega/L_{11}^2$ by
\eqref{e:twist}. Hence the rate of change of $\int\cM_0(W)$
under either scalar flow with the same test depends only on
its scalar density. Indeed the opposite Poisson bracket is the
integral of the test against the Lie derivative of that density.
On the affine trajectory and its image under $\Psi_Z$ these
densities coincide for all $t$. The momentum difference is
therefore constant. It vanishes at $t\to-\infty$ by
\eqref{e:spectral-pulse} on any compact test support, since $b/\alpha>0$
and any fixed derivatives cost at most polynomial factors in
$|t|$ on the exponential tail. The same comparison with the
outgoing affine trajectory at $+\infty$ gives the identity
for $S_Z$. Arbitrary compact tests give the pointwise result.
\end{proof}

In particular every $S_r$ commutes with the infinitesimal
relabellings \eqref{e:flag_action}, by preservation of the
generators. This will bound the size of a coframe by its
response to a linear change of coordinates. At a swap the
unchanged mixed matrix explains why the two changes of axes
$X,Y$ leave the leading tidal eigenvalues fixed. The transition
at $Z$ changes them.
\addtocontents{toc}{\protect\newpage}
\contentspart{Recovering a long history from the initial surface}
\section{Times and depths of the collisions}\label{s:spectral-geometry}

We separate two issues. Geometry controls the distance between
successive collisions once the direction of the incident line
is known. The momentum and twist determine how far to translate
each collision. In particular, an exceptionally small twist can
delay a curvature transition long enough to upset the order.
We first calculate the precision needed from the coefficients.

\subsection{The line with the shifts suppressed}\label{s:unshifted}

Let $1<U<2$ and take $R_1$ large. At the first collision use
\begin{equation}\label{e:first_line}
 v=\frac{(U,-1-U,-U(1+U))}{R_1},\qquad
 d=\frac{R_1}{U^2+2},\qquad A=(0,-d,-2d)-2d^2v .
\end{equation}
Then $A,v$ are null and $\langle A,v\rangle=-1$.
Reflect $A+s v$ in the planes $X,Y,Z=0$, keeping the three
roots nonpositive. Thus at $X,Y$ we simply sort positions in
decreasing order. Denote the continuous folded position by
$p_{U,R_1}(s)$. By homogeneity
\begin{equation}\label{e:folded}
            p_{U,R_1}(s)=R_1 p_{U,1}(s/R_1^2).
\end{equation}

At a hit on $Z=0$, name the last two axes by their velocities,
temporarily disregarding position order. Then
\begin{equation}\label{e:hit}
 \begin{gathered}
 p=(0,-d,-e),\quad v=R^{-1}(u,-1-u,-u(1+u)),\\
           u^2d+e=R,\quad s=de,\quad \xi=e/(ud).
 \end{gathered}
\end{equation}
At time $s+Rh$ the unsorted coordinates after reflection are
\begin{equation}\label{e:flight}
      -uh,\quad -d+(u-1)h,\quad -e-u(u-1)h,\qquad
                                 0\le h\le d/(u-1).
\end{equation}
At the next hit the remaining depths are $ud/(u-1)$ and
$e+ud$, with product $de+Rd/(u-1)$. If $u>2$ these are the
new $d,e$ and $(u,\xi)$ changes to $(u-1,\xi+1)$ at the same
scale. If $u<2$ exchange the depths. By substitution the new
$u$ is $1/(u-1)$ and the new $\xi$ is $1/(\xi+1)$.
Thus we recover \eqref{e:digits}, with era parameters
\begin{equation}\label{e:dual}
 \begin{gathered}
 \xi_1=2/U,\qquad \xi_{j+1}=1/(d_j+\xi_j),\qquad
 R_{j+1}=R_j u_{j+1}^2,\\
 q_0=0,\quad q_1=1,\quad q_j=d_jq_{j-1}+q_{j-2}\quad(j\ge2),\\
 x_j=1/u_{j+1},\quad y_j=q_{j-1}/q_j,\qquad
 R_j=R_1(q_j+q_{j-1}x_j)^2,\qquad
                  |\xi_{j+1}-y_j|\le q_j^{-2}.
 \end{gathered}
\end{equation}
Indeed the scale formula follows by induction. The two backwards
fractions start with $\xi_2$ and $y_1=0$ and use the same
fractional linear maps thereafter. Their determinant gives the
last bound. The integer part $d_1=1$ does not enter the
denominator recurrence. Within era $j$ the successive triples
are $(u_j-i,\xi_j+i,R_j)$, $0\le i<d_j$.

\subsection{The arithmetic exclusions}

We use positive polynomials $P$, allowed to increase in successive
estimates. Fix $C_0>2$, large $C_1,C_2$ and small $c_1>0$.
We impose
\begin{equation}\label{e:arithmetic}
 \begin{gathered}
 d_j\le C_1 j^2,\qquad \sum_{i=1}^j\log(1+d_i)\le C_2 j,\\
 \sum_{i=k}^j\log(1+d_i)\le 2C_2(j-k+1+\log(2+j))
                                    \qquad (1\le k\le j),\\
 |u_j\xi_j-1|\ge c_1(1+j)^{-C_0},\quad
 |(2u_j-1)\xi_j+u_j-2|\ge c_1(1+j)^{-C_0}.
 \end{gathered}
\end{equation}
A finite test uses only the indicated part of the expansion.
We use the interior of a digit interval and allow a fixed
factor of slack in these inequalities.

\begin{lemma}\label{l:arith}
The loss in Lebesgue measure on $(1,2)$ for imposing all the
tests can be made arbitrarily small. In each interval $I\subset(1,2)$
the failure at order $j$ has measure at most
\begin{equation}\label{e:local_arith}
                    C j^{-2}|I|+C e^{-c j}.
\end{equation}
\end{lemma}
\begin{proof}
On a prefix through $j-1$ for $j\ge2$, the conditional density
of $1/u_j$ lies between $1/4$ and $4$. The inverse branch has
derivative of magnitude $(q_{j-1}+q_{j-2}/u_j)^{-2}$ with respect
to this variable. This bounds the single digit loss by
$4/(C_1 j^2)$ and the conditional expectation of
$(1+d_j)^{1/2}$ by an absolute constant $C$. Thus the total
loss at index $j$ for the sum of logarithms is at most
$(C e^{-C_2/2})^j$ by iteration and Markov's inequality.
The shorter sums need only be checked for $k>j/2$.
Conditional on the prefix through $\lfloor j/2\rfloor$,
their total failure probability is at most
\[
      (2+j)^{-C_2}\sum_{m\ge1}(C e^{-C_2})^m
\]
by the same argument with $m=j-k+1$.
Divide both expressions inside absolute values by $u_j$ and
replace $\xi_j$ by $y_{j-1}$. Up to $O(q_{j-1}^{-2})$ we obtain
affine functions of $1/u_j$ of absolute slope at least one.
The conditional loss is bounded by
$C(c_1(1+j)^{-C_0}+q_{j-1}^{-2})$. Denominators grow at least
as fast as the Fibonacci numbers. In $I$ there are at most two
incomplete cylinders at either subdivision depth, giving the additive error in
\eqref{e:local_arith}. For global smallness, first use the
summable bound on the tail. For each earlier order the equalities
are nontrivial rational equations on every cylinder, since
$\xi_j$ has a positive limit as $u_j\to\infty$ when $j\ge2$.
At the first order use $2/U$ directly. Now decrease $c_1$.
\end{proof}

\begin{lemma}\label{l:geometry}
Under \eqref{e:arithmetic} through $j+3$, the following bounds
hold in era $j$ and on either neighbouring flight. Put $R=R_j$
and take $P=P(2+j)$.
\begin{enumerate}
\item The absolute velocities, their pairwise sums and differences
in absolute value, and the positive root speeds at incidence lie
between $1/(RP)$ and $P/R$.
\item Times of hits are between $R^2/P$ and $R^2 P$. Consecutive
hit times differ by at least $R^2/P$. At a hit both other roots
are at most $-R/P$. The sum of the two smallest depths stays at
least $R/P$.
\item Between curvature hits the possible orders of swaps are
$Y,XY,YX,XYX,YXY$. There are at most $C(1+j)^3$ hits of all
kinds through era $j$. Moreover
\begin{equation}\label{e:growth}
 R_{j+2}\ge4R_j,\qquad
            \log(R_j/R_1)\le Cj.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The quantities $u,\xi$ and their reciprocals are polynomially
bounded, as are $1/(u-1)$ and $1/|u-2|$ using the next two
digits. This proves the velocity bounds by
\eqref{e:hit}--\eqref{e:flight}. Both $d=R/(u(u+\xi))$ and
$e=u\xi d$ lie between $R/P$ and $RP$. At incidence the first
separation test gives $|e-d|\ge R/P$. At the intersection of the
first two lines in \eqref{e:flight} the distance to the third is
\[
              \frac{ud}{2u-1}|(2u-1)\xi+u-2| .
\]
The determinant of the differences of the affine lines gives
the same numerator at the other intersections with denominator
the appropriate slope difference. After at least one subtraction
$\xi\ge1+\xi_j$, and both separation bounds follow from this
and the bounds on $u-1,\xi_j$. Pairwise intersections in the
flight are thus separated. They are also at least $R/P$ in $h$
from each endpoint by the separations there. So every coordinate
at a swap has depth at least $R/P$. The sum bound follows by
linearity for each pair and the endpoint bounds. Each pair
crosses at most once and the leading axis changes, giving the
list. On every flight of an era other than the first and last,
$u>2$ and $\xi>1$. Then the last line of \eqref{e:flight}
lies strictly below the other two throughout, so the only
swap is $Y$. The remaining assertions follow from the digit
bounds, $u_j<1+d_j$ and $u_{j+1}u_{j+2}\ge2$.
\end{proof}

\subsection{Inserting the shifts}\label{s:shifts}

Complete $A,v$ to a basis with a spacelike unit vector $\eta$
orthogonal to them. Transport the three vectors by the unshifted
reflections. At the beginning allow an arbitrary intercept
\begin{equation}\label{e:intercept}
        l=F A+B\eta+c_* v,\qquad
          F\asymp1,\quad |B|\le C,\quad |c_*|\le C R_1 .
\end{equation}
At a hit of speed $a=r(v)>0$ and time $s$,
$r(A)=-sa$ and $2sa^2+r(\eta)^2=2$. Resolving the added
vector in \eqref{e:spectral-reflection} in the new basis shows that the
absolute increments of $F,B,c_*$ are respectively
\begin{equation}\label{e:basis_shifts}
        \big(a,\ |r(\eta)|,\ sa\big)\,|\log|2b/k|| .
\end{equation}
Also $|A|\le RP,\ |\eta|\le P$, by $A=p-sv$ at incidence
and $\eta=\pm(GA)\times(Gv)/\sqrt2$.

Here is the convention for quantitative bounds in the sequel.
Put $\lambda=2+\log R$. For a small fixed $\ep_*>0$ use
\begin{equation}\label{e:budget}
     \cB(\lambda)=(1+\lambda)^C\exp(C\ep_*\lambda).
\end{equation}
Each use allows an increase of $C$, independent of $\ep_*$.
In the early eras we will have the smaller bound $P(\lambda)$.
These classes absorb fixed powers and sums over any prefix
by \eqref{e:growth}. We take $\ep_*$ sufficiently small after
the finitely many power estimates, before taking the initial
scale large. Thus for example every $\cB$ used at scale $R$
can be taken less than $R^{1/100}$. When estimating smooth
limits in arbitrary fixed orders, constants depending on the
order multiply $\cB$ outside the exponential in \eqref{e:budget}.
We distinguish a bound $\cB$ on a logarithm from a bound
$\exp(\cB)$ on a coefficient. An error $\exp(-R/P(\lambda))$
retains this form on multiplication by $\exp(\cB)$, increasing
the polynomial. The larger class will allow progressively
more sensitive tests on the Cauchy data.

Suppose that at each hit of a finite word the logarithm in
\eqref{e:basis_shifts} is bounded by the corresponding $\cB$.
Then, using \eqref{e:growth}, the total change of $F$ from
scale $R$ onwards is at most $\cB/R$ using the larger class. Indeed the number of
hits in each era is polynomial in $\lambda$, while
$\cB(\lambda+h)/\cB(\lambda)\le (1+h)^C\exp(C\ep_* h)$ and at most
a bounded number of eras start in a dyadic scale interval.
Thus $F$ remains positive. The other two coefficients have
bounds $\cB,R\cB$. In particular on a free piece, extending
to its two neighbouring hits,
\begin{equation}\label{e:position_scale}
       l+tv=F(A+(t/F)v)+O(\cB).
\end{equation}
These estimates use only the completed part of the word.

In each gap take as cut the midpoint of the unshifted hit times
multiplied by the value of $F$ on that piece. In the first gap
a fixed common time $t_0$ can be used when the initial line
varies in a sufficiently small neighbourhood in scaled variables.
Take it earlier than the first scaled hit by a small fixed
fraction of $R_1^2$. At the centre label use these times for
a whole neighbourhood. Replacing the value of $F$ by that of
a neighbouring piece costs at most $R\cB$ in time, inside the
margin $R^2/P$ of Lemma~\ref{l:geometry}.

Between successive cuts take as model the exact solution of
Proposition~\ref{p:scatter} on the corresponding incoming line.
At both cuts all three roots on the respective affine pieces
are below $-R/P$. On the incoming affine extension the active
root changes sign with endpoint magnitudes at least $R/P$.
The model position differs by $O(\cB)$ from the scaled folded
line by \eqref{e:spectral-pulse}, since
$\tfrac12\log(1+e^{2z})=\max(0,z)+O(1)$. On the two linear
halves, the inactive roots have the upper bounds given by their
values at the ends. We obtain, writing a superscript $p$ for the
model,
\begin{equation}\label{e:slab}
 \begin{gathered}
 |v^p|+|k|e^{r(\ell^p)}\le P/R,\quad |\ell^p|\le RP,\qquad
 r'(\ell^p),\ \ell_1^p+\ell_2^p\le-R/P\qquad(r'\ne r).
 \end{gathered}
\end{equation}
At the cuts the errors from the affine states contain a factor
$e^{-R/P}$, by \eqref{e:spectral-pulse}--\eqref{e:phase}. These are the
estimates required of the geometry. In particular the large cost
$\exp(\cB)$ allowed on the coframe can be absorbed by the small
factor in \eqref{e:spatial_frame}.
\section{Testing many future coefficients on one surface}\label{s:spectral-jets}

A collision coefficient is a rational function of spatial
derivatives of the incident data, although the intercepts in
\eqref{e:spectral-reflection} involve logarithms. Bounding that function
by repeated division can be very expensive. Instead we control
its logarithmic derivatives. There are two ingredients. The
momentum equation gives a bound for a product of successive
coefficients. A variation of the highest derivative used in the
word gives a product in the opposite direction.

\subsection{Independent derivatives}

A jet of order $m$ is the array of ordinary partial derivatives
through $m$ at one point. Denote it by $J^m$. Use the incident
branch of the free constraint in the form
\begin{equation}\label{e:free_branch}
 \nu=\sigma(1,-1-1/u,-1-u),\qquad \sigma>0,\quad 1<u<2 .
\end{equation}
For incident fields $f_0=(l,C,\nu,p)$ put
\begin{equation}\label{e:independent}
  \zeta_m(f_0)=\big(J^m(l,q,\chi,w,\sigma,u),
                          J_{y,z}^{m-1}(p_\chi,p_w)\big).
\end{equation}
This projection is defined off the constraint by
$\sigma=\nu_1$, $u=\nu_3/\nu_2$.

\begin{lemma}\label{l:free_jet}
For $\Omega\ne0$, $m\ge2$, these entries are independent coordinates
on the free jets $J^m(l,C,\nu),J^{m-1}p$. The scalar equation is
imposed through $m$, the momentum equation on $B_3$ through $m-1$
and the other components through $m-2$. Every such jet extends
consistently to higher orders.
\end{lemma}

\begin{proof}
The scalar constraint gives \eqref{e:free_branch}. Put
$M=k_Y$, $D_\nu=\diag(\nu)-(\sum\nu_i)I$. Then
\begin{equation}\label{e:moment_product}
  \tfrac12 M\Omega=B_3^i\partial_j(C^{-1}D_\nu C)^j{}_i
                        -\langle\nu,B_3 l\rangle-\cM_0(B_3).
\end{equation}
Indeed twice the strictly lower contribution in coordinates is
\[
     (M B_2+p_\chi B_3)\otimes\sigma^1+p_w B_3\otimes\sigma^2 .
\]
It annihilates $B_3$. Contract its divergence with $B_3$ and
subtract the coframe part in $\Theta(B_3)$. The result is
$M(B_2\chi-Dq)=-M\Omega$. This determines $M$. On $B_1,B_2$
the momentum derivatives in twice the divergence are respectively
$B_2M+B_3p_\chi$ and $B_3p_w$. Thus the equations for
$(p_\chi,p_w)$ form a linear system along $B_3$ with known
coefficients and source. Since $B_3x=1$ and $B_2x=0$, solve in
order of increasing number of $x$ derivatives. Then
$p_q=M-wp_\chi$. No equation restricts the transverse derivatives
in \eqref{e:independent}.
\end{proof}

The recovery is rational. If the independent entries and
$1/|\Omega|,1/\sigma,u$ have bound $e^L$, $L\ge1$, the values
and first two differentials have bound $\exp(LP(m))$. Indeed the
first equation divides by $\Omega$, and the remaining differentiated
equations are triangular linear equations of depth $m$ with
Leibniz coefficients bounded by $e^{P(m)}$. The same bound
multiplies errors in the indicated equations when comparing
given jets to their recovery, provided the velocities are near
the stated branch. For the scalar row this follows by writing
$\nu_3=u\nu_2$ and factoring
\[
             \cH_0=-2\nu_2((1+u)\sigma+u\nu_2).
\]
The estimate holds also upon differentiation, adding to the
differentiated errors the old error times the size of the
variation.

\subsection{The degree over a long era}\label{s:hankel}

Take $n=n_j=\lceil C_3(j+6)^3\rceil$, $m=m_j=2n+10$ with
$C_3$ large enough that even $n/100$ exceeds the number of
letters allowed by Lemma~\ref{l:geometry}. Consider all
words through era $j$ allowed by \eqref{e:arithmetic}, starting
at the first $Z$. Include partial words and both ways of
reversing three axes. Compute by \eqref{e:spectral-reflection} on
the recovered jets all $C,\nu,p,\Omega,k_Y,k_X$ and root
speeds on the prefixes. No intercept is needed after the
initial recovery. List in $\cP_n$ the nonzero numerators and
denominators in lowest terms, including those for every
divisor used in these substitutions. Here nonzero means not
identically zero. Write $\cP(w)$ for just the list on
one word $w$, including its prefixes and both choices at
each reversal.

\begin{lemma}\label{l:degree}
For this list in at most $C(n+1)^3$ variables,
\begin{equation}\label{e:degree}
         \log(2+\#\cP_n)+\max_{P\in\cP_n}\log(2+\deg P)\le C j .
\end{equation}
\end{lemma}

\begin{proof}
The number of strings of $j$ digits satisfying the product
bound in \eqref{e:arithmetic} is at most
$e^{2C_2j}(\sum_{d\ge1}(1+d)^{-2})^j$. Only the first and
last flights of each era can have swaps other than $Y$.
Thus the number of prefixes, including all variants, has
the desired bound. For the degree we need to treat a long
alternation of $Z$ and $Y$ at once.

Every required division is by a nonzero rational function. For
a witness take $q=x,\chi=w=0$ with $M=p_w=\Omega=1$ and
$p_\chi=0$, constant velocity and
$-\langle\nu,\dd l\rangle=\dd x/2$. These solve the free
equations. All changes to the coframe are then constant, the
momenta and twist unchanged. Choose $u$ transcendental. The
components of $\nu$ are independent over the rationals and
each transformed root is a nonzero rational row. For this
algebraic check the speeds may have either sign.

Consider such an alternation of length $N$. Its letters
preserve $B_3=\partial_x+b\partial_y+c\partial_z$, where
$b=qw-\chi$ and $c=-w$. Along an integral curve use a prime
for $B_3$ and transport a transverse basis,
\[
        T'=\begin{pmatrix}b_y&b_z\\c_y&c_z\end{pmatrix}T,
          \qquad T(x_*)=I,\qquad m_T=\det T .
\]
In this basis the alternation reduces to one scalar recurrence.
Indeed with $v=T_{11}+qT_{21}$ put
\[
   \widehat q=\frac{T_{12}+qT_{22}}v,\quad
   \widehat\Omega=\frac{m_T\Omega}{v^2},\quad
   \widehat M=v^2 M+2vT_{21}Y(\nu),\quad
   \widehat\nu=m_T\nu .
\]
The identities
\[
  \Omega=q'+b_z+(c_z-b_y)q-c_y q^2,\qquad
  v'=(b_y+q c_y)v+T_{21}\Omega
\]
give $\widehat q'=\widehat\Omega$. At $Y$ the change of
$\widehat q$ is $2Y(\widehat\nu)/\widehat M$ and
$\widehat M$ is fixed, by substitution. At $Z$ the change
of $M$ is $J'+2(b_y+q c_y)J$ with $J=2Z(\nu)/\Omega$.
Since $Y(\nu)$ increases by $2Z(\nu)$, the change of
$\widehat M$ is $(v^2 J)'$.

Write $g_i$ for the successive active coefficients, alternately
$\widehat\Omega$ and $\widehat M$, with $g_{-1}$ the other
one on entry. Use $a_i=2r_i(\widehat\nu_i)$ at letter $r_i$
before reflection, starting at $i=0$. Since $YG^{-1}Z^t=-2$,
the speeds satisfy $a_i=a_0+i\lambda$ for a spatial function
$\lambda$. Thus
\begin{equation}\label{e:alternation}
                 g_{i+1}=g_{i-1}+(a_i/g_i)' .
\end{equation}
We use a Hankel determinant representation, cf.\
\cite[Appendix D]{CHM}. Define $f(t)=\sum_{s\ge0}\mu_s t^s$
formally by
\begin{equation}\label{e:moments}
       (a_0+\lambda t\partial_t) f
                =g_0+t(g_{-1} f^2-f').
\end{equation}
Put $D_{-1}=D_0=1$ and for $i\ge1$ set
\[
 D_{2i-1}=H_i(f)=\det(\mu_{a+b})_{0\le a,b<i},\qquad
 D_{2i}=G_i(f)=\det(\mu_{a+b+1})_{0\le a,b<i}.
\]
Then
\begin{equation}\label{e:spectral-hankel}
           D_s=\prod_{i=0}^{s-1}(g_i/a_i)^{s-i},
   \qquad  g_s=a_sD_{s-1}D_{s+1}/D_s^2.
\end{equation}
For the proof, substitution of $1/f=a_0/g_0-t f_1$ gives
\eqref{e:moments} for $f_1$ with $(a_0,g_{-1},g_0)$ replaced
by $(a_1,g_0,g_1)$, including the derivative of $a_0$.
Compare coefficients in
\begin{align*}
 \frac{f(u)-f(v)}{u-v}
   &= f(u)f(v)\frac{u f_1(u)-v f_1(v)}{u-v},\\
 \frac{u f(u)-v f(v)}{u-v}-\frac{f(u)f(v)}{f(0)}
   &=uv f(u)f(v)\frac{f_1(u)-f_1(v)}{u-v}.
\end{align*}
The factors $f(u),f(v)$ give triangular matrices with diagonal
$f(0)$. The subtraction on the left eliminates the first
row and column of the unshifted matrix. Thus
$G_i(f)=f(0)^{2i}H_i(f_1)$ and
$H_{i+1}(f)=f(0)^{2i+1}G_i(f_1)$, also with order zero
determinants one. Iteration gives \eqref{e:spectral-hankel}.

It follows that over the alternation the degrees in the
entering jets are polynomial in $1+N$. Indeed put
$B=\prod_{i=0}^N a_i$. In \eqref{e:moments}, $\mu_s$ for
$s\le N$ has denominator dividing $B^{3s+1}$, with numerator
of degree $O((N+1)(s+1))$ over this denominator. Differentiation
and division by $a_s$ each cost at most one extra power of
$B$, and the products use indices adding to $s-1$. Taking
determinants preserves a polynomial bound. We use these formulas
in the rational function field, without adding their auxiliary
denominators to the list.

The jets of $a_i,g_{-1},g_0$ through order $N$ along the
curve at $x_*$ are polynomial in the original entering jets
with degree polynomial in $N+1$. Indeed $B_3$ has polynomial
coefficients, the transport equation is linear and $v=1$ at
$x_*$. At this point the hatted quantities agree with the
original ones at every step. This gives a differential formula
at \emph{any} point by centring $T$ there. We can therefore
differentiate it transversely as well. Recover $q,\chi$ by
summing their increments, then $p_\chi$ by summing
$-(B_2-2q_y)(a_i/g_i)$ at the curvature hits, and finally
$p_w$ by summing $-p_\chi a_i/g_i$ at the swaps. Recover
$p_q=M-wp_\chi$. Only a bounded number of further derivatives
and sums of at most $N$ terms are needed. The differential
orders after reduction are those of the original substitution.

In composing these bounds, if the current fields have a
common denominator and degrees at most $D$, their derivatives
through order $b$ use its $(b+1)$st power with degrees at most
$C(b+1)D$. Hence an alternation multiplies the degree by
at most $(1+N)^C$. The same holds for a single $X$. There
are boundedly many such blocks in era $i$, of lengths
$O(1+d_i)$. Finally the free recovery through order $m$ has
polynomial degree in $m$ over a common denominator. Its
coefficients are derivatives of fixed rational functions,
and its triangular linear equations have depth $O(m)$.
Multiplying the bounds and using \eqref{e:arithmetic} gives
\eqref{e:degree}.
\end{proof}

\subsection{The logarithmic derivative test}

For a positive threshold $A$ require at $\zeta=\zeta_m$
\begin{equation}\label{e:jet_test}
          |\partial^\beta P|\le e^{A|\beta|}|P|
               \qquad (P\in\cP_n,\quad 1\le|\beta|\le\deg P).
\end{equation}
These closed inequalities force $P\ne0$ by its highest
derivatives. The volume of failures in $|\zeta|\le e^L$ is
bounded by
\begin{equation}\label{e:jet_volume}
                      \exp(-A+(1+L)P_1(n)).
\end{equation}
Indeed it suffices for success to bound the first logarithmic
derivatives of every nonzero partial derivative of every
listed polynomial, including order zero, by $e^A$. Along
coordinate lines each is a sum of simple fractions over the
roots with multiplicity. It can exceed $e^A$ in magnitude only
within $\deg(P)e^{-A}$ of the real part of some root.
Identically zero exceptional lines have transverse measure
zero. Integrate and sum using \eqref{e:degree} and the bound
$(1+\deg P)^{\dim\zeta}$ on the number of partial derivatives.
On the complex polydisc of radius $e^{-3A}$ at a successful
point every listed polynomial changes relatively by at most
$\exp((\dim\zeta)e^{-2A})-1$ by Taylor's formula. We always
take $A$ large enough that this is smaller than $1/10$.

\subsection{From derivatives to absolute values}\label{s:products}

\begin{proposition}\label{p:coefficient}
Assume \eqref{e:jet_test} for the list $\cP(w)$ of the
word under consideration. Suppose the starting independent jets
through one order higher, $1/|\Omega|,1/\sigma$ and the reciprocals
of all used speeds, including those in the alternative reversals,
are bounded by $e^L$, $L\ge1$. Then on the word the coframe,
momenta, twist and reciprocals of all active coefficients have
bound
\begin{equation}\label{e:coefficient}
                       \exp((1+A+L)P_2(n)).
\end{equation}
The same bounds hold after a fixed reduction of the complex
radius just specified. Each logarithmic shift in
\eqref{e:spectral-reflection} is bounded by $(1+A+L)P_2(n)$.
\end{proposition}

\begin{proof}
For every nonvanishing rational entry the test bounds its
logarithmic derivatives in the independent variables by $2e^A$.
A spatial derivative of the input costs $\exp(LP(n))$ by
Lemma~\ref{l:free_jet} with the extra order. So does an
infinitesimal linear change of coordinates about the point
by \eqref{e:flag_action}. At any prefix use
$P=I+t e_{21},I+t e_{31},I+t e_{32}$ there. The entries $q,\chi,w$
respectively vary as $a\mapsto a/(1+ta)$, by the lower and upper
factorization. By Proposition~\ref{p:scatter} one can differentiate
instead at the input. Thus each absolute value is bounded by its
logarithmic response. Identically zero entries need no estimate.
This also bounds first spatial derivatives of the coframe.
In this argument one can extend the initial free jet to higher
orders before changing coordinates. Equivalently, the free momentum
is a covector density by the calculation of its generator and
$B_3$ changes by a factor, so the indicated orders of the free
equations are preserved.

Let $B\ge n+2$ of size $\exp((1+A+L)P(n))$ bound the preceding
quantities, first spatial logarithmic derivatives of all active
coefficients, the velocities and their first derivatives, and
the assumed bounds. The one-form $-\langle\nu,\dd l\rangle$
changes by $b\,\dd\log|2b/k|$ at each hit. Thus
\eqref{e:moment_product} gives $|M\Omega|\le B^C$ on every
free piece. To extract the lower bound on the twist we need one
particular derivative.

When a block of swaps reverses the axes, we may use $XYX$ in
place of $YXY$ in calculating the next coframe and momenta.
Both preserve $\cV_0$, and the spans of the first $i$ rows
of $C$ are its left invariant spaces for the first $i$ diagonal
eigenvalues. For distinct eigenvalues this determines the
ordered flag, hence the upper unitriangular matrix. This proves
the identity also for derivatives. Keep the actual word for
intermediate values and the shifts. Now between successive
$Z_i,Z_{i+1}$ there is just one $Y_i$. Put $\Omega_i=k_{Z_i}$,
$M_i=k_{Y_i}$ and denote the corresponding speeds by
$b_i^Z,b_i^Y$. The twist $\Omega_i$ persists up to $Y_i$.

At first treating all initial momentum derivatives as independent,
one has
\begin{equation}\label{e:chain}
 \frac{\partial\Omega_{h+1}}{\partial(\partial_x^{2h-1}p_q)}
     =\prod_{i=1}^h\frac{-2b_i^Y}{M_i^2}
             \prod_{i=2}^h\frac{-2b_i^Z}{\Omega_i^2}.
\end{equation}
To verify the order and coefficient, write $s=x-x_*$ at the
point of evaluation and start with a variation $s^{2h-1}/(2h-1)!$
in $p_q$. The first curvature hit does not differentiate it.
An $X$ before the next $Y$ leaves the leading term of this
variation alone. At $Y_i$ it enters $q$ multiplied by
$-2b_i^Y/M_i^2$. An $X$ thereafter keeps $q,\chi$ fixed.
Computing $\Omega$ lowers the order of vanishing by one
with the same coefficient since $Ds=1$, $B_2s=0$. Unless
this is the last twist, $Z_{i+1}$ differentiates once more
into $p_q$ with factor $-2b_{i+1}^Z/\Omega_{i+1}^2$. The other
momentum variations vanish to higher order since
$B_2s=\partial_y s=0$. This proves \eqref{e:chain}, and the
same count shows that no higher initial momentum derivative
enters.

We can realize this derivative on the free constraints. Keep
the initial coframe, velocities and transverse traces fixed,
and take the independent variation
\[
    \delta l=-\frac{\Omega_* (1,0,0)^t}{2(D_\nu)_{11,*}}
                                \frac{s^{2h}}{(2h)!}
\]
with coefficients evaluated at the point. By
\eqref{e:moment_product} the leading term in $\delta M$ is
$s^{2h-1}/(2h-1)!$. In the two transport equations the only
possible derivative at the preceding order is $B_2\delta M$,
whose leading term vanishes. Thus $\delta p_\chi,\delta p_w$
vanish through order $2h-1$. The rational expressions do not
use $l$ directly. Since $(D_\nu)_{11}=(2+u+1/u)\sigma$, we may
include the absolute value of \eqref{e:chain} divided by
$|\Omega_{h+1}|$ in $B$ by the logarithmic test.

The magnitude of the right hand side of \eqref{e:chain} is
\[
   \frac{|\Omega_1|^2\prod_{i=1}^h |2b_i^Y|
                         \prod_{i=2}^h |2b_i^Z|}
        {\prod_{i=1}^h |M_i\Omega_i|^2}.
\]
The product bound therefore gives
$|\Omega_{h+1}|\ge B^{-C(h+1)}$. Swaps preserve $\cV_0$.
At $Z_i$, by \eqref{e:spectral-increments} and the logarithmic derivative
bound, the change in $\cV_0$ is at most
$B^C(1+|\Omega_i|^{-1})$. Sum and conjugate by $C$ to bound all
momenta. On either version of a swap block $2b/k$ is the change
of one bounded coframe entry. This gives the remaining reciprocal
bounds. The complex assertion follows from relative control of
all the numerators and denominators, and the shifts follow on
local branches of the logarithm.
\end{proof}

There are two useful consequences. First, derivatives of order $i$
of the listed rational functions at a successful point cost at
most $\exp((1+A+L)P(n+i))$ by Cauchy's estimate. This applies to
the shifts as well. Second, these are tests on independent variables
even when the data at hand only approximately satisfy the free
constraints. Project and recover by Lemma~\ref{l:free_jet}.
If the initial constraint errors are at most $\delta$, the
resulting errors in the words and their first two variations
on bounded input jets cost at most
\begin{equation}\label{e:jet_error}
                     \delta\,\exp((1+A+L)P(n))
\end{equation}
for a sufficiently enlarged polynomial, provided this expression
is small. For variations include the corresponding differentiated
constraint errors in $\delta$. Here is a direct justification of
the cost. Through a prefix of length $i$ the rational functions
of the initial independent jets use at most $2i+2$ orders.
Their spatial derivatives through the remaining $2(n-i)+4$
orders have the stated type of bound by the extra starting orders
and the chain rule. Thus along the recovered word all needed
intermediate jets have this bound. Each elementary map evaluated
on the full jets consumes two orders and has first three derivatives
bounded by the same type of expression, using the denominator
bounds and the product rule. Compare successively as long as
the intermediate jets stay in these neighbourhoods. The product
of the $n$ costs and the sums over one or two differentiated
steps are absorbed by increasing $P$. This proves the comparison,
including persistence of the neighbourhoods by continuity.
It is unnecessary to estimate the volume of small values in
dependent jet coordinates.
\section{A local inverse of the full constraints}\label{s:spectral-inverse}

To vary a later transition we will prescribe derivatives at a cut
and correct the variation there to satisfy the linearized vacuum
constraints. The correction must preserve small spatial supports.
A differential operator will do this. There is a difficulty with
using ordinary metric components for its construction. Their
ratios can be exponentially large in the scale $R$, even at a
cut where all three roots are deep.

We give an inverse directly in the triangular variables. Its
cost is comparable to that of the incident coframe. The key
is to use a curvature scalar to measure the normal displacement
and to use covariance of a weighted Hessian to remove the
second derivatives of the spatial displacement. We will also
need an identity away from the constraint surface, to construct
the initial vacuum data.

\subsection{Recovering the spatial displacement}\label{s:flag}

At the beginning of the word suppose $\Omega\ne0$ and the
velocities are distinct. Put $u=\nu_3/\nu_2$.
The ordered flag consisting of the plane $\ker\sigma^1$ and
the line spanned by $B_3$ inside it is determined by $\cV_0$.
At each point choose coordinates $Y,Z$ constant along $B_3$,
equal to $y,z$ on the plane of constant $x$ through the point.
Use as third coordinate $X$ the coefficient in
$\sigma^1=a(\dd Y+X\dd Z)$. On the transverse plane $a=1$,
$X=q$ and $B_3X=\Omega$ by \eqref{e:twist}. In this subsection
$X,Y,Z$ are coordinates. We impose the Wronskian condition
\begin{equation}\label{e:flag_det}
    \det\big[\partial_X^j(u_Y,u_Z,u_X,Xu_X,X^2u_X)\big]_{j=0}^4\ne0 .
\end{equation}
This permits the line $B_3$ to be tangent to a level of $u$.
For $q=x,\ \chi=w=0$ the determinant at zero is $288$ for
$u=u_*+x+x^3y+x^4z$ and $-288$ for
$u=u_*+y+x^2/2+x^4z$. The coordinate jets are
obtained successively from $B_3Y=B_3 Z=0$ and the coframe,
so the test involves only a finite jet at the point.

\begin{lemma}\label{l:flag}
Suppose a finite sequence of completed reflections is invertible
at the fields under consideration, the final density velocities
are distinct and the initial fields satisfy the above conditions.
There is a differential operator $\cT$ such that
\begin{equation}\label{e:flag_inverse}
                 W=\cT(\lie_W\cV_0)
\end{equation}
for every vector field $W$ at the final cut. Here $\cV_0$ is
the lower part of the actual fields there, and the initial fields
in the hypothesis are obtained by the inverse substitutions.
The order $d$ is at most four plus twice the number of curvature
reflections. No constraint is required.
\end{lemma}

\begin{proof}
For $A=C\cV_0 C^{-1}$ and $E=\delta C\,C^{-1}$, take the strict
upper entries of
\[
             C\delta\cV_0 C^{-1}+[E,A].
\]
They vanish. Solve in order $13,12,23$ by the diagonal gaps.
This determines $E$, then the velocity and momentum variations.
The inverse word on these quantities is independent of the
intercept and of $\alpha$. It commutes with infinitesimal changes
of labels by Proposition~\ref{p:scatter}, also when the last
affine displacement has been subtracted. Thus we know the
initial flag variation and $Wu$, since $u$ has weight zero.

Use the coordinates just constructed, keeping them fixed in
the variation. The upper representative of the flag has rows
$\dd Y+X\dd Z,\dd Z,\dd X$. For $W=(a,b,c)$ the three entries
of $E$ are
\[
 E_{13}=a_X+Xb_X,\qquad E_{23}=b_X,\qquad
 E_{12}=c+a_Z+Xb_Z-Xa_Y-X^2b_Y .
\]
Consequently
\[
 Wu-u_X E_{12}=u_Ya+u_Zb+u_X\big(-a_Z+X(a_Y-b_Z)+X^2b_Y\big).
\]
Take zero through four $X$ derivatives. Whenever an $X$
derivative falls on $a,b$ or their transverse derivatives,
the first two entries give that term using at most four
derivatives of $E$. The remaining matrix on
$(a,b,-a_Z,a_Y-b_Z,b_Y)$ is precisely \eqref{e:flag_det}.
Solving and using $E_{12}$ recovers $c$ as well. Each earlier
curvature substitution uses at most two further derivatives.
\end{proof}

\subsection{The inverse and its bounds}\label{s:tri_inverse}

Use the full and free pairs
\[
           \cF=(\cH,-2\cM),\qquad \cF_0=(\cH_0,-2\cM_0).
\]
We specify the estimates at a deep cut. The three roots are
below $-R/P(\lambda)$, $|\ell|\le RP(\lambda)$ and the velocities
and gaps satisfy Lemma~\ref{l:geometry} up to small errors.
We take $\alpha^{\pm1}$ bounded. The fields, the inverses used
in Lemma~\ref{l:flag} and the intermediate fields of the inverse
word have bounds $\exp(\cB)$ through the orders used. It suffices
to have these bounds through $20(d+10)$ for the construction,
with $d\le P(\lambda)$. In particular
$|\sum\nu_i|^{-1}\le\exp(\cB)$, and we require the same bound
on the inverse of the positive leading term in
\eqref{e:clock_leading} below. Both follow for our incident
branch from the velocity bounds and the null constraint up to
a small error.

In the proof a coefficient called small has size
$\exp(-R/\cB)$, also for the indicated derivatives. An ordinary
bound on a coefficient means $\exp(\cB)$. Products of
polynomially many ordinary bounds, and their sums over
$\exp(P(\lambda))$ terms, are still ordinary. In particular an
ordinary factor preserves smallness. We only use these conventions
under the cut hypotheses.

\begin{proposition}\label{p:tri_inverse}
In triangular variables there is a differential operator $\cP$
of order at most $d+4$ with ordinary coefficient bounds such
that
\begin{equation}\label{e:right_inverse}
             D\cF\,\cP=I+\cR_{\cM}.
\end{equation}
The remainder is a differential operator each of whose terms
contains a derivative of $\cM$, possibly of order zero, times
a coefficient with ordinary bounds. In particular $\cP$ is an
exact right inverse on vacuum data and preserves supports. For
fixed word length the formulas are analytic in a fixed finite
jet on their domains. At the first cut they use only the initial
flag. There is also a differential right inverse for $D\cF_0$
of order at most $d+1$.
\end{proposition}

For the free assertion take the formal adjoint in coordinate
volume and apply the constant symplectic identification from
\eqref{e:canonical}. The adjoint on $(\varphi,W)$ now gives the
spatial action \eqref{e:flag_action} plus $\delta\ell=\varphi\nu$.
The scalar action leaves $\cV_0$ fixed, so
\eqref{e:flag_inverse} recovers $W$. Subtract its action on
$\ell$ and divide by a nonzero velocity component. Taking the
formal adjoint of this left inverse proves the assertion.

\subsection{A curvature clock on general data}\label{s:clock_identity}

For the full pair let $L=D\cF$ and write
\[
               Z_*=\mathbb J L^*(\varphi,W)
\]
for the resulting Hamiltonian variation in triangular variables.
Here $\mathbb J$ is the constant symplectic identification.
The pure normal part has speed $V\varphi$. To calculate with it
take $\alpha=1$ locally and denote time differentiation with
multiplier one by a dot. This is just a choice for evaluating
the generator. Take formal spacetime derivatives at the cut by
$\Ric^{(4)}_{ij}=0$ and its first time derivative, with $N=V$
and zero shift. No assumption on the other Ricci components
is necessary. The first variation of data on $t=\epsilon\varphi$
is the pure normal part of $Z_*$. In fact in covariant components
it is
\begin{equation}\label{e:normal_action}
 \begin{split}
 \delta_n\gamma&=2n\kappa,\qquad n=V\varphi,\\
 \delta_n\kappa&=\nabla^2 n+
          n(2\kappa\gamma^{-1}\kappa-T\kappa-\Ric_\gamma).
 \end{split}
\end{equation}
These formulas follow by varying the graph or by using the
spatial equations at lapse $V\varphi$. The density multiplier
in the Hamiltonian is fixed, so the spatial equations hold
also off the constraints.

Let $I$ denote the squared Riemann tensor in this formal metric.
It is a scalar function of spatial jets. Use Gauss and Codazzi
for the spatial and one-normal entries and complete the two-normal
entries by setting the spatial Ricci tensor of spacetime to zero.
In particular, writing
\[
   E=\Ric_\gamma+T\kappa-\kappa\gamma^{-1}\kappa,\qquad
   B_{ijk}=\nabla_j\kappa_{ik}-\nabla_k\kappa_{ij},
\]
we have $I=8|E|^2-(\tr E)^2-4|B|^2$, with spatial metric
contractions. Indeed $E$ is the Ricci contraction of the spatial
entries, which in three dimensions have squared norm
$4|E|^2-(\tr E)^2$. With $\widehat I=V^4 I$, one obtains
\begin{equation}\label{e:clock_leading}
  \widehat I=4\Big(\sum_i\nu_i^2(\nu_i-\textstyle\sum_j\nu_j)^2
                      +\sum_{i<j}\nu_i^2\nu_j^2\Big)
                 +O(\exp(-R/\cB)).
\end{equation}
In the orthonormal frame, $V\kappa$ has diagonal $\nu$ and
small off-diagonal entries. All the scaled brackets and spatial
derivatives in \eqref{e:spatial_frame} are small at the cut.
This gives \eqref{e:clock_leading} with its derivatives and
also shows that, with $h=\log I$,
\begin{equation}\label{e:spectral-rate}
              \dot h=-4\sum\nu_i+O(\exp(-R/\cB)).
\end{equation}
Indeed all variations of $\nu,C,p$ for multiplier one are
small by \eqref{e:ham}. The differential $Dh$ in triangular
data has order two and ordinary coefficients by
$h=\log\widehat I-4\sum\ell_i$.

We claim the identity
\begin{equation}\label{e:clock_identity}
 Dh[Z_*]= W h+\varphi\dot h+
                \frac{16V}{I} E^{ij}(\partial_i\varphi) M_j ,
\end{equation}
where $M=\cM/V$ is as in \eqref{e:physical_constraints}.
For spatial changes this is covariance. On the moving graph
the true spacetime scalar varies by $\varphi\dot I$.
The only discrepancy in computing it from the graph data is
in the two-normal entries. Their replacements exceed the ambient
entries by the tangential spacetime Ricci tensor. This tensor
vanishes initially and its first variation on the graph is
$V((\partial_i\varphi)M_j+(\partial_j\varphi)M_i)$ by Codazzi,
since the time derivative of the spatial Ricci components is
zero. In contracting the two-normal entries one differentiates
$4|E|^2$. This gives \eqref{e:clock_identity}. Its last term
has ordinary coefficients on $\cM$ and $\partial\varphi$.
Indeed $V^2 E$ in the orthonormal frame is bounded and the
remaining inverse lengths enter as two factors $\cD_a^i$.

\subsection{Removing two derivatives by covariance}

Define an endomorphism density of weight two on scalars by
\[
           \mathsf H_\gamma f=V^2\gamma^{-1}\nabla^2 f,\qquad
                            A=V^2\gamma^{-1}.
\]
Its coefficients and their differentials in triangular positions
are small. For $A$ this is \eqref{e:spatial_frame}. For the
connection coefficients use
\begin{equation}\label{e:wedge}
 2 A^{il}\Gamma^k_{lj}
   =V^2(\gamma^{il}\gamma^{ka}-\gamma^{ia}\gamma^{kl})
                             \partial_l\gamma_{aj}
                    -V^2\partial_j\gamma^{ik}.
\end{equation}
The inverse metrics in the first term occur in their second
exterior power. On expanding in the triangular basis this costs
at most $e^{-2\ell_2-2\ell_3}$ times an ordinary bound.
The metric derivative costs $e^{2\ell_1}$ times such a bound,
so the product with $V^2$ contains at least the small factor
$e^{4\ell_1}$. Differentiating this expansion, including with
respect to the coframe, preserves the factors. Use
$V^2\partial_j\gamma^{-1}=\partial_j A-2A\partial_j\log V$
in the last term.

In what follows write $\equiv$ for equality modulo sums of
ordinary coefficients times derivatives of $\cM$ and derivatives
of the tests. The sums are linear in the tests. This convention
is preserved under differentiation, and we count the orders
below. Write $O_s(J^a U)$ for a linear differential expression
of order at most $a$ in $U$ with small coefficients, and
$O_b(J^a U)$ for one with ordinary coefficients.
By \eqref{e:clock_identity},
\begin{equation}\label{e:eliminate_lapse}
         \varphi\equiv(\dot h)^{-1}(Dh[Z_*]-W h).
\end{equation}
The mixed variation from \eqref{e:normal_action} is
\[
  \delta_n\cV= V\gamma^{-1}\nabla^2 n
                       -Vn\gamma^{-1}\Ric_\gamma
            =\mathsf H_\gamma\varphi+O_s(J^1\varphi).
\]
For the zeroth coefficient simply use $\dot{\cV}$, small by
\eqref{e:spectral-mixed}, \eqref{e:ham}. The first derivatives come from
differentiating $V\varphi$.

Inserting \eqref{e:eliminate_lapse} seems to require second
derivatives of $W$. However the only such term comes from
$\mathsf H_\gamma(W h)$. Naturality gives
\begin{equation}\label{e:hessian_cancel}
 \mathsf H_\gamma(W h)=
      \lie_W(\mathsf H_\gamma h)
                -(D_\gamma\mathsf H_\gamma)[\lie_W\gamma]h .
\end{equation}
The first term costs $O_s(J^1W)$. In the second use
$\lie_W\gamma=D\gamma[Z_*]-2V\varphi\kappa$. Both variations
are given in triangular positions by $Z_*$ and
$\varphi(\dot\ell,\dot C)$ respectively. Thus the second
term costs $O_s(J^1 Z_*,J^1\varphi)$. In particular no
comparison of a label derivative with a large inverse length
has been made. Since $\cV-\cV_0$ is small, we conclude
\begin{equation}\label{e:lie_bound}
     \lie_W\cV_0 \equiv O_b(J^4 Z_*)+O_s(J^1 W).
\end{equation}

\begin{proof}[Completion of the proof of Proposition~\ref{p:tri_inverse}]
We give the algebra for absorbing the differentiated error in
\eqref{e:lie_bound}. Put
\[
 U=(W C+C\partial W) C^{-1},\qquad
       A_0=C\cV_0C^{-1},\qquad D_\ell=\diag(e^{2\ell_i}).
\]
Here $W C$ denotes transport of the entries and
$(\partial W)^i{}_j=\partial_j W^i$. In the coframe the metric
variation gives
\begin{align*}
 U_{ii}&=(Z_*)_{\ell_i}-W\ell_i-\varphi\nu_i,\\
 U_{ij}+e^{2(\ell_j-\ell_i)}U_{ji}
   &=((Z_*)_C C^{-1})_{ij}
        -2\varphi e^{2(\ell_j-\ell_i)}(A_0)_{ji},\qquad i<j .
\end{align*}
These are the diagonal and upper entries after removing $D_\ell$
on the left. Also
\[
 C(\lie_W\cV_0)C^{-1}=
              W A_0+[A_0,U]+(\tr U) A_0 .
\]
Insert \eqref{e:eliminate_lapse} and \eqref{e:lie_bound}.
Regarding $W,Z_*$ as given, the system for $U$ with the small
coefficients omitted determines first its diagonal and upper
entries and then, from the last display, its entries $21,32,31$
in that order using the gaps. The inverse has ordinary size.
The full finite matrix is therefore invertible with the same
bounds, including for derivatives by the inverse rule. Hence
\begin{equation}\label{e:W_gradient}
          \partial W\equiv O_b(W)+O_b(J^4 Z_*).
\end{equation}
Use this relation successively in $d$ derivatives of
\eqref{e:lie_bound} and apply Lemma~\ref{l:flag}. We obtain
\[
            W\equiv O_b(J^{d+4}Z_*)+O_s(W).
\]
Invert the last three by three system, then use
\eqref{e:eliminate_lapse}. This constructs a differential
operator $B_*$ with
$B_*\mathbb J L^*=I$ modulo the stated errors. Its formal
adjoint identity gives \eqref{e:right_inverse} with
$\cP=\mathbb J^* B_*^*$.

For the order count, \eqref{e:eliminate_lapse} discards a
term proportional to $\cM\,\partial\varphi$ and is differentiated
at most twice up to \eqref{e:W_gradient}. The remaining
elimination differentiates at most $d$ times, with the same
bound for derivatives falling on old error terms. Taking formal
adjoints adds at most $d+4$ differentiations. All the
coefficients are thus obtained by finite jet operations,
including differentiating the inverse word and the flag
calculation. At order $O(d+1)$ a product rule, or a derivative
of a matrix inverse, uses products of polynomially many elementary
bounds with at most $\exp(P(d+1))$ terms. For a chain of linear
operators this follows by multiplying the number of choices at
each step and distributing the total number of differentiations
among the factors. For the inverse word use the known intermediate
jets in each linearization. This proves the order and coefficient
assertions. The local analytic formulas involve no divisions
by the small root exponentials.
\end{proof}

Two consequences will be used. On exact data the operator
$I-\cP D\cF$ corrects any variation into the kernel without
enlarging its support. On approximate data
$\cF(\state-\cP\cF(\state))$ is quadratic in the residual and
its spatial derivatives. Even the linear remainder in
\eqref{e:right_inverse} has a factor from the old momentum
constraint. This last property makes it possible to work on a
fixed complex neighbourhood in preparing the first cut.

For reference, if $d$ grows and the fields and intermediate
entries with $j$ additional derivatives have bounds
$\exp(b(j+1))$ for $0\le j\le M$, the coefficients of $\cP$
through order $j$ have bounds
\begin{equation}\label{e:inverse_high}
       \exp\big((b+\cB+\log(2+M))P(d+1)(j+1)\big)
\end{equation}
on increasing the ordinary bounds. Here $b\ge1$ and the starting
bounds include the extra orders specified before the proposition.
Indeed each differentiated linearization uses its own background
jets. In any product the total additional positive orders are
at most $j$, and differentiation of inverses introduces at most
$j$ additional inverse factors per fixed inversion. For the
recursion \eqref{e:W_gradient} one applies a first order linear
rule at most $d$ times. Its expansion has at most $d+1$ factors
before distributing derivatives. The same count applies to
the word of linearized reflections. The product coefficients
and choices of indices contribute at most
$\exp(P(d+1)(j+1)\log(2+M+d))$. This gives
\eqref{e:inverse_high}.

In particular there is no spacetime Killing germ meeting a
vacuum cut on the stated region. Such a field restricts to
$(V\varphi,W)$ with $Z_*=0$, whence it vanishes there. Its
first derivative vanishes as well by the Killing equation, and
the field is determined along geodesics by these data. Later
we shall exclude Killing fields also in open sets whose causal
evolution never reaches a retained cut.
\section{A regular patch with a long incident flight}\label{s:initial}

We now prepare local vacuum data. Two length scales will be
useful. In the coordinates of the incident coframe the field of
angles varies at order one. At the initial time a tiny patch in
these labels contains a large region in units of the inverse
mean curvature. We will be able to choose the patch after seeing
a finite part of the evolution.

\subsection{Analytic incident fields}

Use a small box about zero and a slightly larger complex box.
Fix $1<u_*<2$ and let $r$ be a large real number. From now on
$r$ used as a scale denotes the nominal first $R_1$.
In \eqref{e:first_line} use $U=u$, $R_1=r$ and write $A(u;r)$
for $A$. Take
\begin{equation}\label{e:preparation}
 \begin{split}
 u&=u_*+x+x^3y+x^4z+\delta u,\qquad
 \alpha=1+\delta\alpha,\qquad
 \nu=\tfrac{\alpha}r(u,-1-u,-u(1+u)),\\
 l&=(1+x/2)A(u;r)+a,\qquad (q,\chi,w)=(x,0,0)+c,\\
              (p_\chi,p_w)|_{x=0}&=(0,1)+b .
 \end{split}
\end{equation}
The ten additions are small analytic functions, the last two
of $y,z$ only. Complete the free data using
\eqref{e:moment_product} and the two transport equations of
Lemma~\ref{l:free_jet}. The transport coefficients and source are
uniformly bounded on a fixed smaller complex box, since the
$O(r)$ derivatives of $l$ occur paired with $\nu$ or its
derivatives. Integration along $B_3$ gives bounded holomorphic
momenta on a further fixed box. We have $\partial_x u>1/2$ and
uniform margins for the twist and \eqref{e:flag_det} on the
real box. The three intercept coefficients in
\eqref{e:intercept} have sizes $1+x/2+O(1/r),O(1),O(r)$,
respectively, by taking the three scalar products.

\begin{lemma}\label{l:initial_choice}
For any fixed small $\delta>0$ the additions can be chosen so
that, outside a set of relative volume at most $\delta$ in the
label box, \eqref{e:jet_test} holds for every $n=n_j$ with
$A=P(n+\log r)$. All the preceding analytic bounds are uniform.
\end{lemma}

\begin{proof}
Use independent coefficients $\epsilon_0 e^{-2|\beta|}z_\beta$
on ordinary monomials of multi-index $\beta$, with $z_\beta$
uniform on $[-1,1]$. The analytic bounds hold for every sample
for fixed small $\epsilon_0$. At any fixed real point the density
of $\zeta_m$ is bounded by
\begin{equation}\label{e:initial_density}
                      \exp(P(m+\log r)).
\end{equation}
Indeed for each three-variable function condition on coefficients
above order $m$. Recentring a polynomial is triangular with
diagonal one, and passing to ordinary derivatives multiplies
the determinant by at least one. The amplitude cost is at
most $\exp(C(m+1)^4)$. Passing to $l,C,\sigma,u$ is triangular
in the function blocks, with a further determinant cost at
most $(Cr)^{C(m+1)^3}$ from $\sigma=\alpha u/r$.
Condition next on these whole functions. The action on the
last two traces, with $Y=(y,z)$, has form
\[
  p(Y,x)=U_0(Y,x)p_0(\phi(Y,x))+b_0(Y,x).
\]
The fundamental matrix $U_0$ and the transverse flow derivative
$\partial_Y\phi$ have bounded inverses. On transverse derivatives
of order $i$ the diagonal block uses $U_0$ and the $i$th symmetric
power of $\partial_Y\phi$, with inverse norm at most $C^{i+1}$.
Conditioning on trace coefficients above $m-1$ now proves
\eqref{e:initial_density}. All these finite triangular maps are
one-to-one.

The jets have size at most $\exp(P(m+\log r))$ by analyticity.
Take $m=2n+10$ and use \eqref{e:jet_volume}, choosing the
polynomial in the threshold large enough to make the failure
probability less than $\delta\,2^{-n-1}$ at each point.
Sum and integrate over the box.
\end{proof}

For a word allowed by \eqref{e:arithmetic} the reciprocal
velocities and alternative swap speeds cost at most
$\exp(P(j+\log r))$ by \eqref{e:growth} and the pairwise gaps.
Proposition~\ref{p:coefficient} therefore gives the early
coefficient bounds through any finite number of eras on these
labels. The use of this preparation will be restricted to a
small power of $r$ eras.

\subsection{Solving the full constraints in a fixed complex box}

Take $t_0$ as in Section~\ref{s:shifts}, a fixed fraction of
$r^2$ before the central first hit. Shrink the box and the
amplitudes in \eqref{e:preparation} initially so that this
single choice works for every sample. At $t_0$ take the positions
$l+t_0 v$. The real parts of all three roots are less than
$-c r$ on a fixed smaller complex box. This follows on the real
box from \eqref{e:first_line} and the positive incidence speed,
then on the complex box by the uniform bounds after division
of positions by $r$.

\begin{lemma}\label{l:analytic_patch}
There are holomorphic triangular fields on a fixed smaller
complex box, real on the real box, satisfying the full vacuum
constraints and differing from these free fields at $t_0$ by
at most $e^{-c r}$. Here and below a positive constant $c$ may
decrease.
\end{lemma}
\begin{proof}
The residual of the free fields in $\cF$ has this bound by
\eqref{e:spectral-mixed} and \eqref{e:ham}. At this first cut the
operator in \eqref{e:right_inverse} has fixed order. Its
coefficients, and those in the residual terms with the
momentum factors removed, cost at most $r^C$. To check the
complex assertion, use the initial flag with no inverse word,
gaps of size at least $c/r$, $|\widehat I|\ge c/r^4$ and
$|\dot h|\ge c/r$. The last two bounds follow from the scaled
formulas \eqref{e:clock_leading}--\eqref{e:spectral-rate} on decreasing
the fixed width. Only differentiated logarithms occur. All
small factors in the proof of Proposition~\ref{p:tri_inverse}
retain exponential decay by their real parts. The same bounds
hold in a neighbourhood of size $r^{-C'}$ in the required
fixed number of derivatives, for sufficiently large $C'$.

Iterate $\state\mapsto\state-\cP_\state\cF(\state)$, giving up
$c_0 2^{-i}$ of width at step $i$, with $c_0$ small and fixed.
If $a_i$ bounds the sup norm of the residual, the correction
with the fixed derivatives just specified and the new residual
are bounded respectively by
\[
       r^C 2^{Ci}a_i,\qquad a_{i+1}\le r^C 2^{Ci} a_i^2 .
\]
Use Cauchy's estimate on subdivisions of the lost width, then
\eqref{e:right_inverse} and the quadratic Taylor remainder.
Since $a_0\le e^{-c r}$, increasing $r$ gives
$a_i\le e^{-c' r 2^i}$ by summing the logarithmic recurrence.
The corrections stay within the required neighbourhood and the
limit has the asserted bound on a fixed box.
\end{proof}

In particular, on any fixed smaller real box the difference is
exponentially small through $r^{\theta_1}$ derivatives for any
preassigned $\theta_1<1$. The test and volume selection above
can be made on this smaller box from the outset.

\subsection{Coordinates at fixed physical scale}\label{s:physical}

Let $o$ range over an interior box of possible centres. Write
$k=N\gamma^{-1}\kappa$ in an orthonormal frame,
$h=-\tr k$ and $h_o=h(t_0,o)\asymp 1/r$. Scale spacetime
lengths by $\mu=h_o/N(t_0,o)$. From $o$ take successive flows
of $\mu^{-1}e_i(t_0)$ for parameters $z_i$, using the triangular
orthonormal frame. Here $z=(z_1,z_2,z_3)$ denotes physical
coordinates and the old label is written $Y_o(z)$. We use
$z$ in any preassigned bounded cube. Write $\omega_{\rm fr}$
for the matrix of the orthonormal coframe at $t_0$.

\begin{lemma}\label{l:physical}
On a fixed complex neighbourhood of this cube,
\begin{equation}\label{e:physical_chart}
 \begin{split}
 Y_o(z)-o,\quad D_oY_o-I&=O(e^{-cr}),\\
 \mu\omega_{\rm fr}(Y_o)D_z Y_o&=I+O(e^{-cr}),\qquad
       \mu N(t_0,Y_o)/h_o=1+O(e^{-cr}).
 \end{split}
\end{equation}
This is a coordinate chart on the real cube. In it the scaled
data $(\mu^2\gamma,\mu\kappa)$ differ by $O(e^{-cr})$ from
$(I,K)$, with $K$ the diagonal matrix of central free velocities
divided by their negative sum. The matrices $K$ range over a
compact set of constant Kasner slices with distinct nonzero
eigenvalues. On the real cube $\|(D_zY_o)^{-1}\|\le e^{Cr}$.
\end{lemma}
\begin{proof}
At the centre each $\sum\ell_j-\ell_i$ is below $-cr$.
Hence $\mu^{-1}e_i$ and their first derivatives are exponentially
small even on a fixed smaller complex box, since
$|\partial\ell|\le Cr$ there. Their flows therefore exist
for the required complex times with exponentially small
displacement. Differentiating also in $o$ gives the first line
of \eqref{e:physical_chart}. Along these flows $\mu V$ stays
comparable in modulus to $1/r$ and $\mu N/h_o$ is exponentially
close to one. The bracket coefficients of the scaled fields
in their own basis are $c_{ij}^a/(\mu V)$, exponentially small
by the bracket formulas. Transport each earlier coordinate
derivative through each later flow in this basis. Its components
satisfy a linear equation with these bracket coefficients,
proving the second line.

Injectivity follows from the order of the flows. The first
flow changes only $y$, the second keeps $x$ fixed, and the
third is transverse to the constant $x$ planes. Undo the last
flow up to the unique intersection with the initial $x$ plane,
then the second up to the initial $z$ coordinate of the old
labels. The first flow is strictly monotone. This recovers the
three parameters uniquely, as the diagonal speeds are positive.
The inverse bound now follows from the individual scales in
\eqref{e:triangular}. Finally \eqref{e:spectral-mixed} in the orthonormal
frame has exponentially small off-diagonal entries at the cut,
and the free velocities vary by exponentially little over the
image. This proves the assertion about the data.
\end{proof}

All fixed physical derivatives in \eqref{e:physical_chart} have
the same estimates on a smaller domain. When returning to the
old labels one can use a bound
$\exp(C(m+1)(r+\log(2+m)))$ for the inverse derivatives of
order $m$, by differentiating the inverse map or using its
local complex radius $e^{-Cr}$. The absolute Jacobian of $Y_o$
is constant up to a relative $O(e^{-cr})$, by taking determinants
in \eqref{e:physical_chart}. Its reciprocal is at most $e^{Cr}$.
\section{Closing the surface and choosing the normals}\label{s:torus}

Take the flat torus $(-L_{\rm box},L_{\rm box})^3$ with opposite
faces identified. Divide it into eight cells by the three
coordinate planes. In each cell retain a concentric cube with a
fixed margin at all faces. Use the same physical patch of
Lemma~\ref{l:physical} in all eight cubes, with the charts on
opposite cells related by $z\mapsto-z$ in global torus
coordinates. The margin and the side will be fixed below, in
that order, before taking $r$ large. The complement $A$ of
the open cubes is a connected union of closed coordinate bands.

This arrangement allows us to handle the three spatial translations
of constant Kasner data by parity. It also leaves room for
variations of the data which are invisible to the subsequent
local evolution but change its initial normal observers. Parity
will only be used to prepare one smooth starting family.

\subsection{A supported solution operator}

We give the details of the small gluing argument used here.
For related work on local gluing and operators with prescribed
support see \cite{CD,CIP,CM,MOT}. Use the metric and its
momentum $\pi=V(\gamma^{-1}\kappa-TI)\gamma^{-1}$, and put
\begin{equation}\label{e:adm}
    \cC=(\cH/V,-2\cM),\qquad
   -2\cM_i=\pi^{ab}\partial_i\gamma_{ab}
                              -2\partial_a(\pi^{ab}\gamma_{bi}).
\end{equation}
Write $H_A^s$ for fields in $H^s$ on the torus supported in $A$.
An even pair means invariance under the pullback by $z\mapsto-z$.
Its constraint source consists of an even scalar and an odd
covector.

\begin{lemma}\label{l:band}
At the constant slice $(I,K)$ of Lemma~\ref{l:physical} the
linearization $L_K$ of \eqref{e:adm} has an even right inverse
on these sources,
\[
              R:H_A^s\longrightarrow H_A^{s+2}\oplus H_A^{s+1},
                    \qquad s\ge 4 ,
\]
with multiplicities understood. It extends to a bounded operator
on the whole spaces, with translation conjugates of Gevrey order
two in operator norm at each fixed $s$. The bounds are uniform
in $K$.
\end{lemma}

\begin{proof}
First recover $(n,\partial W)$ as a constant coefficient
differential operator of order at most four on $L_K^*(n,W)$.
In fact its symplectic image gives variations of the metric
and second form by \eqref{e:normal_action} and spatial Lie
derivatives. Here $V=1$ and the constraints vanish. At the
constant slice $\partial_t\log I=4$ and all spatial derivatives
of $I$ vanish, since $\cV$ is spatially constant and constant
in harmonic time on the Kasner solution. Thus
\eqref{e:clock_identity} gives $n=\delta\log I/4$. Subtract
the normal action, which uses at most two further derivatives.
The remaining metric variation gives the symmetric part of
$\partial W$ and the variation of the mixed second form gives
$[K,\partial W]$. The distinct eigenvalues determine all
off-diagonal entries. Denote the recovery operator by $T_0$.

For a scalar input there is a supported vector operator $B$ with
$\Div B f=f-\rho\int f$ for a fixed smooth bump $\rho$ of
mass one in $A$, gaining one derivative. We recall the construction
to specify the boundary and translation properties. In a lifted
box use a bump $\rho_0$ and take the segment formula
\begin{equation}\label{e:bog}
 \int B_{\rho_0} f\cdot v=
   \int f(y)\rho_0(z)\int_0^1
          (z-y)\cdot v(ty+(1-t)z)\,\dd t\,\dd y\,\dd z .
\end{equation}
Testing against gradients gives the divergence formula. Take
a finite cover by product boxes so small that an interval in
each coordinate meets at most one band of that coordinate in
the lift. Choose the bump in the product of subintervals lying
inside the band whenever one is met. An input point in $A$ has
at least one band coordinate, retained all along the segment.
Use a partition of unity on these boxes. Transfer the different
bump masses to $\rho$ by chains of intersecting balls in the
connected interior of $A$, using unit bumps in the overlaps and
the same formula on differences of bumps.

For the gain, the Fourier integrals are sums of
$\int_0^1\widehat F(t\xi)\widehat G((1-t)\xi)\,\dd t$, with
$F$ the localized input and $G$ the bump, allowing multiplication
by a coordinate. Up to $1/2$ use the input $L^1$ norm and rapid
decay. Above $1/2$ the weight
$(1+|\xi|)(1+(1-t)|\xi|)^{-2}$ has bounded integral in $t$,
also after $\xi=\zeta/t$. Put $1+|\xi|$ inside the integral,
use Cauchy--Schwarz with this weight, and change variables
in the squared integral. This gives the $H^{s+1}$ bound from
$H^s$. Use cutoffs and bumps of Gevrey order two. The conjugation
by translations in \eqref{e:bog} translates only the bump and
the localizations. The same estimates on their derivatives give
the asserted operator regularity. This construction extends to
the full spaces using the same localizations.

Write $\Lambda f$ for the integrals of the three momentum
sources and $\iota a=(0,\rho a)$. For an arbitrary source
$f=(f_0,g)$ supported in $A$, the operator
\[
              R_0 f=T_0^*(f_0,-B g)
\]
satisfies $L_K R_0=I-\iota\Lambda$ by integration by parts,
with $B$ acting on each component. To recover the derivatives,
use the principal rows of $L_K$ on $(h,p)$,
\[
           \Delta\tr h-\partial_i\partial_j h_{ij},
                                  \qquad -2\partial_i p^{ij}.
\]
The omitted momentum terms include first derivatives of $h$.
For $E f=(h,p)$ take
\[
 \begin{split}
 S_{ij}&=(B_iB_j+B_jB_i)/2,\qquad
                 (\tr h)I-h=(S_{ij} f_0)_{ij},\\
 T_{ikj}&=-S_{ik}g_j/2,\qquad
         p^{ij}=\partial_k(T_{ikj}+T_{jki}-T_{ijk}).
 \end{split}
\]
These arrays are symmetric in the output indices. In
$\partial_i p^{ij}$ the last two terms cancel, and
$\partial_i\partial_j S_{ij}$ is the identity modulo smooth
finite rank terms. Thus $Q=I-L_K E$ gains one derivative,
and $\Lambda Q=\Lambda$. The gain holds also for a full-space
extension using the explicit lower order and finite rank
remainders. Consequently
\[
             E\sum_{i=0}^5 Q^i+R_0 Q^6
\]
has the stated gains and gives $I-\iota\Lambda$ under $L_K$.
Average the operator with its conjugate by inversion. The
momentum means vanish for our even sources, proving the lemma.
\end{proof}

\subsection{Three exterior variations}\label{s:exterior}

Write $K=\diag(k_1,k_2,k_3)$. Choose a nonnegative even
nonzero bump $\psi$ of Gevrey order two on the circle supported
near $L_{\rm box}$, inside the exterior band. For
$\{i,j,l\}=\{1,2,3\}$ keep the metric flat and put
\begin{equation}\label{e:spectral-strip}
    k'_j=k_j+a\psi(z_i),\qquad k'_l=k_l-a\psi(z_i),\qquad
    k'_i=-k'_j k'_l/(k_j+k_l).
\end{equation}
This solves the scalar constraint identically and the momentum
constraint because $k'_j+k'_l$ is constant. The derivative of
the trace at zero is
\begin{equation}\label{e:trace_source}
                 g_i=\frac{k_j-k_l}{k_j+k_l}\psi(z_i).
\end{equation}

Cut the copied patches to the constant data in a part of $A$,
with fixed smooth cutoffs of Gevrey order two and a margin to
the boundary of each physical chart. Add the three linear
variations of \eqref{e:spectral-strip} with coefficients $\lambda_i$,
using the momentum coordinates of \eqref{e:adm}. Call the
combined difference from the constant data $v$. Use the
nonlinear remainder $Q_2$ of $\cC$ at the constant data.
Solve for a correction $R u$ by
\begin{equation}\label{e:even_implicit}
                  u=-L_K v-Q_2(v+Ru).
\end{equation}
For small $|\lambda|$ and large $r$ this is a contraction in
a fixed small $H^s$ ball by Lemma~\ref{l:band} and the Sobolev
product estimates. The right hand side is supported in $A$
when $u$ is, because the interior data already solve the
constraints. Iterating from zero gives the required parity and
support. Thus $L_K Ru=u$ and the solution gives exact vacuum data,
denoted by $b_\lambda$.

The data are uniformly of Gevrey order two in physical
coordinates. Indeed the full-space implicit equation for the
translated solution has coefficients obtained by translating
$v$ and conjugating $R$. Its linearized inverse in $u$ has
bounded norm. For a derivative of order $m$ on a parameter
line divide by $(m!)^S$, here with $S=2$. In the chain rule
one uses
\begin{equation}\label{e:factorial}
        k!\prod_{i=1}^k j_i!\le m!,\qquad j_i\ge1,\quad
                                         \sum_{i=1}^k j_i=m .
\end{equation}
After solving for the highest derivative the normalized
coefficients are bounded by those of an analytic implicit
equation, for instance $y=Ct+C\sum_{k\ge2}(C(t+y))^k$ with
$C$ large. Its coefficients grow at most exponentially.
Polarization adds a fixed exponential. This proves the claim
including through the support boundary. With the interior
perturbation set to zero in \eqref{e:even_implicit}, we obtain
a family $b^K_\lambda$ with first variations precisely those
of \eqref{e:spectral-strip}. The two families differ in every fixed
order by $O(e^{-cr})$, also with a fixed number of parameter
derivatives, by the same implicit equation.

\subsection{The tilt and the choice of origin}\label{s:tilt}

In Gaussian coordinates from $b_\lambda$ take the graph of
mean curvature $-1$ and write its height as $g_\lambda(z)$.
The first variation at constant data solves
$(-\Delta+1)\partial_{\lambda_i}g=g_i$ by
\eqref{e:lapse_cmc}. The periodic Green function in the $i$th
coordinate is
$\cosh(L_{\rm box}-|z_i|)/(2\sinh L_{\rm box})$.
Thus on all the interior cubes
\begin{equation}\label{e:tilt}
 \begin{split}
 g_\lambda(z)&=\sum_i\lambda_i c_i\cosh z_i+
                              O(|\lambda|^2)+O(e^{-cr}),\\
 p_b(y,\lambda)&=(\lambda_i c_i\sinh y_i)_{i=1}^3+
                              O(|\lambda|^2)+O(e^{-cr}) .
 \end{split}
\end{equation}
Here $c_i$ is the convolution at zero and has absolute value
bounded below for fixed torus. The second line is the spatial
momentum on $b_\lambda$ of the normal from this graph, with $y$
its intersection label there. Indeed at zero tilt the vertical
lines are geodesics, so the first variation of the intersection
momentum is just the differential of the height. In
\eqref{e:marking} the same momentum is $-\dd f$. The errors
hold in any fixed finite spatial order, with bounded second
parameter derivatives for the quadratic error, whose value and
first derivative vanish at zero. These assertions follow by
short-time Cauchy dependence and the graph implicit function
theorem, first for $b^K_\lambda$ and then for $b_\lambda$.

Take the $\lambda_i$ independent uniform on $[\delta,2\delta]$
for a fixed small $\delta>0$. The retained cubes avoid $y_i=0$
by a fixed margin. Thus on the slightly smaller cubes used for
launch, for small $\delta$ and then large $r$, the map
$\lambda\mapsto p_b(y,\lambda)$ is uniformly bi-Lipschitz
by comparison of its derivative with the leading diagonal
matrix. In particular
\begin{equation}\label{e:tilt_density}
 \dd y\,\dd\mathbb P_\lambda\ \text{pushed to }(y,p_b)
   \ \le C\delta^{-3}\one_{\{|p|\le C\delta\}}\,\dd y\,\dd p,
       \qquad |\partial_y p_b|\le C\delta .
\end{equation}
The constants here can depend on the torus. By construction
the data in all the interior cubes are independent of $\lambda$.

We verify that the physical charts of Section~\ref{s:chart}
can be chosen with uniform margins in this preparation. For
$b^K_\lambda$ the linear variation of the induced metric on
the constant mean curvature surface is $2K g$ with
$g=(-\Delta+1)^{-1}\sum\lambda_i g_i$. At the first cosine in
direction $i$, take the difference of the two transverse diagonal
entries. This gives a nonzero multiple of $\lambda_i$, uniformly
in $K$, by \eqref{e:trace_source} and the support of $\psi$.
Changing to harmonic coordinates adds a flat Lie derivative
at this order, with zero transverse difference in this mode.
The matrix of the three translation derivatives on the
corresponding sine entries is therefore diagonal of size at
least $c\delta$ on the diagonal up to $O(\delta^2+e^{-cr})$.
Every spatial infinitesimal isometry in harmonic coordinates is
a translation. This proves the required nondegeneracy.

For clarity, the Sobolev part of Proposition~\ref{p:chart}
works at each of these smooth harmonic representatives. One
obtains an analytic reference point in the chart by replacing
$Jd$ by a sufficiently long finite Fourier sum, keeping $Bd$
fixed and solving \eqref{e:chart}. In the translation conjugate
of the equations the prescribed Fourier sums and the translated
operators are analytic. Local uniqueness and implicit inversion
therefore give analytic dependence on translation in $X$, as
required. The constant family with exterior variations ranges
over a compact parameter set, and the copied data approach
that family in every fixed order. Finitely many analytic charts
with compact interior margins suffice. In particular their
constants can be fixed before taking $r$ large. Once the
centre is chosen, a single one of these charts will be used.
\subsection{Extending a local perturbation in the old labels}
\label{s:extension}

There is a scale issue in using the local evolution estimate.
In the original labels an entire physical cell has exponentially
small width. Using that width in the early estimates would
sacrifice the gain from the inactive exponentials. We describe
how to work on the original fixed box for \emph{any} sufficiently
small vacuum change of the physical data.

\begin{lemma}\label{l:extension}
Take two smaller concentric closed cubes inside one of the
copied patches, with fixed positive margins. Near the initial
analytic patch, vacuum data in physical coordinates extend from
the smaller cube to vacuum data on the old box, agreeing with
the original patch outside the larger cube, with the change of
scale and coordinates of Lemma~\ref{l:physical} understood.
The extension is smooth in the input. A ball of radius $e^{-Cr}$
in a fixed finite order suffices.

More precisely suppose the physical input through order $M+c$
has $C^j$ norms bounded by $e^{b_0(j+1)}$, $b_0\ge1$. Through
order $M$ the extended triangular data and their first two
variations have bounds
\begin{equation}\label{e:old_label_rate}
           \exp\big(C(j+1)(r+b_0+\log(M+2))\big)
\end{equation}
times the product of the $C^{j+c}$ norms of the directions
for variations. The integer $c$ is fixed. The difference
estimate with one direction holds also for the difference from
the unperturbed input.
\end{lemma}

\begin{proof}
Use \eqref{e:adm} and let $L$ be the linearization at the
analytic patch in physical coordinates. In the closed shell
between the two cubes use the operator $R_K$ of
Lemma~\ref{l:band} \emph{before} imposing parity, with
\[
                     L_K R_K=I-\iota\Lambda .
\]
The proof with segments works unchanged. The shell is a
connected union of bands in a box, and in the partition one
chooses each bump inside the outer cube, also retaining any
band coordinate of the input. One can extend all the operators
to full spaces on a larger box with periodic boundary.

Transform the differential inverse of
Proposition~\ref{p:tri_inverse} to physical variables, denoting
it by $\cP_{\rm ph}$. At the analytic vacuum patch this just
uses the differentials of the pointwise changes of unknowns and
the invertible transformations of the four residuals. Under
changes of coordinates these are densities and covector
densities, and the constant rescaling contributes constant
powers of $\mu$. Put
\begin{equation}\label{e:shell_inverse}
       R_1=R_K+\cP_{\rm ph}\iota\Lambda,\qquad
                  LR_1=I+(L-L_K)R_K .
\end{equation}
Thus the possibly large inverse is needed only on three smooth
bumps. It gives a finite rank correction of norm at most $e^{Cr}$
in the spaces of Lemma~\ref{l:band} at fixed order, while the
error on the right has norm $O(e^{-cr})$. Translation
derivatives of order $m$ of the correction cost at most
$e^{Cr(m+1)}(m!)^2$ after increasing $C$, by the fixed order
of the differential inverse, analyticity of the patch,
\eqref{e:physical_chart} and the bump bounds. These estimates
hold for full-space extensions, using fixed cutoffs for the
coefficients on the right of \eqref{e:shell_inverse}.

Cut off the change $v$ of the input through the shell, identically
one near the smaller cube. Write $b$ for the unaltered patch
and $Q_2$ for the nonlinear remainder at $b$. To correct $b+v$
by $R_1 u$, solve
\[
 u=-\cC(b+v)-(L-L_K)R_Ku-Q_2(v+R_1u)+Q_2(v).
\]
The first residual vanishes outside the shell. The iteration
preserves shell support and is a contraction at a fixed Sobolev
level for the indicated smallness, increasing $C$ in the
inverse radius. In the full-space equation take the first
residual as an independent input and localize coefficients by
cutoffs equal to one near the shell. This defines the mapping
even along segments of inputs whose interiors do not satisfy
the constraints.

For the estimates, conjugate the full-space equation by
translation as in \eqref{e:factorial}. After scaling the input
and unknown by fixed powers of $e^{-Cr}$ the implicit map at
the fixed level has bounded analytic norm on a fixed ball.
Indeed the derivative in $u$ at zero differs from the identity
by $O(e^{-cr})$ after moving all terms to the left, and the
higher coefficients have at most a fixed power of $e^{Cr}$
per degree. One can include the translated coefficients and
operators as arguments with the same rescaling. Through order
$j$ the chain rule uses products of derivatives of total order
at most $j$, with at most $C(j+1)$ factors. Fixed extra orders
for the Sobolev level and embeddings give precisely
\eqref{e:old_label_rate}, also with one or two input
differentiations. Integrating the first derivative gives the
difference bound. Return to the old labels using the inverse
bounds of Lemma~\ref{l:physical}. Each algebraic conversion to
triangular variables has analytic radius at least $e^{-Cr}$
and bound $e^{Cr}$, by its principal minors at the first cut.
These operations preserve \eqref{e:old_label_rate}.
\end{proof}
\section{Evolution through many transitions}\label{s:transfer}

The two estimates we need from the Cauchy problem have quite
different origins. The spatial equations in an orthonormal frame
control the highest derivatives. The triangular equations control
growth over a long time. To combine them we iterate a short
integral identity, paying a fixed number of derivatives at each
iteration. This also gives a useful estimate for inhomogeneous
linear equations. They arise even if one varies through exact
vacuum solutions, as soon as one takes two derivatives in the data.

\subsection{A frame identity with errors}\label{s:frame}

Write $\partial_t\state=\mathfrak F(\state)$ for the Hamilton
equations of \eqref{e:ham}. Along the normals take a Fermi
transported orthonormal spatial frame $e_a$, with dual $\omega^a$,
initially equal to the triangular frame. In this section use the
lapse, in place of $V$, to scale the brackets. Put
\begin{equation}\label{e:frame_fields}
 \begin{gathered}
   D_a=N e_a,\quad k_{ab}=N\kappa(e_a,e_b),\quad v_*=\tr k,\quad
   c_{abc}=N\omega^c([e_a,e_b]),\\
   A_b=D_b\log N,\qquad s_b=A_b+\sum_c c_{cbc},\qquad
                       W=(k,c,s).
 \end{gathered}
\end{equation}
Here $D_a$ also denotes a row of coordinate speeds. In vacuum
$\partial_t(D,W)=\mathfrak G(D,W)$, where the rows are
\begin{equation}\label{e:fermi}
 \begin{aligned}
  \partial_t D_a&=(v_*\delta_{ab}-k_{ab})D_b,\\
  \partial_t k_{ab}&=-D_c c_{c(ab)}+D_{(a}s_{b)}+Q_{ab}(W),\\
  \partial_t c_{abc}&=-D_a k_{bc}+D_b k_{ac}+Q_{abc}(W),\\
  \partial_t s_b&=D_c k_{bc}+Q_b(W).
 \end{aligned}
\end{equation}
The $Q$'s are universal quadratic forms. Parentheses symmetrize
with weight one. Use $|W|^2=|k|^2+|c|^2/2+|s|^2$.
Then the principal part is symmetric. At frame covector $\xi$
the block taking $k$ to $(c,s)$ has squared norm on $k$ equal to
\[
           \tfrac12\sum_{abc}|\xi_a k_{bc}-\xi_b k_{ac}|^2
                        +|k\xi|^2=|\xi|^2|k|^2.
\]
In particular the nonzero speeds are the light speeds.

Work also with an arbitrary smooth $\state$ and an affine
time variable $\tau\in[0,1]$, $T=\dd t/\dd\tau$ of either sign.
Rotate the triangular orthonormal frame by $O$ using the Fermi
rotation calculated from \eqref{e:position}. Thus the rotation
cancels the skew part of the rate of change of the orthonormal
coframe times its inverse, calculated with that equation.
Use \eqref{e:spectral-mixed} for the second form. Denote the substitution
\eqref{e:frame_fields} by
$\Psi(\state,\partial\state,O,\partial O)=(D,W)$, suppressing
the fixed $\alpha$ and writing $\partial$ for spatial derivatives.
Then
\begin{equation}\label{e:defect}
 \begin{split}
  \partial_\tau\Psi
   &= T\mathfrak G(\Psi)-2T\iota_s(D_b^i\cM_i/\alpha)
            +\partial_{\state,\partial\state}\Psi[E,\partial E],\\
  E&=\partial_\tau\state-T\mathfrak F(\state).
 \end{split}
\end{equation}
Here $\iota_s$ inserts the three entries into the last row alone.

Indeed, after subtracting the last differential one can use
the Hamiltonian rates throughout. Thus $\partial_t N=Nv_*$ and
$\partial_t e_a=-k_{ab}e_b$ in coordinate components. By
Section~\ref{s:reflection} the spatial Ricci equations
\ifdefined\manuscriptcontents
give $\partial_t k=(-N^2\Ric_\gamma+N\nabla^2N)(e_a,e_b)$
even off the scalar constraint.
\else
hold even off the scalar constraint. They give
$\partial_t k=(-N^2\Ric_\gamma+N\nabla^2N)(e_a,e_b)$.
\fi
The connection scaled by $N$ is
$(c_{abc}-c_{bca}+c_{cab})/2$, with symmetric part in $a,b$
equal to $c_{c(ab)}$. Its derivative in Ricci gives the
indicated bracket terms in the second row. Differentiating the
brackets gives the third. Now
$\partial_t A_b=(v_*\delta_{ba}-k_{ba})A_a+D_bv_*$, so that
the principal terms in the last row are $2D_bv_*-D_c k_{bc}$.
By \eqref{e:spectral-constraints},
\[
    D_b^i\cM_i/\alpha
       =N^2(\Div_\gamma\kappa-\dd\tr_\gamma\kappa)(e_b)
       =D_c k_{bc}-D_bv_*+\text{quadratic terms in }W .
\]
This gives \eqref{e:defect}, including its sign.

We use smooth local vacuum existence and uniqueness
\cite{Cauchy,CBG}. Solve the wave equation for $t$ with initial
normal derivative $1/N$ and transport the spatial coordinates
normally. The wave equation preserves $V/N$. This construction
makes \eqref{e:fermi} available as an a priori system. On compact
subdomains of a finite strip, bounds in all spatial orders and
bounds on $\gamma^{\pm1},N^{\pm1}$ suffice for continuation.
Indeed the equations then give smooth limits satisfying the
constraints and one can restart. The same argument applies on
receding cubes, with uniqueness on overlaps by the difference
energy and lateral speeds strictly exceeding the characteristic
bound. We use cones with a little space to spare at each end.

On finite strips smooth variations can be taken to every fixed
order. In the symmetric system the difference equation uses
only one derivative of the background. Subtracting its
linearization gives a source quadratic in the difference and
its first derivatives. An estimate one order higher thus proves
differentiability, and induction gives the assertion, also for
finite families of parameters. For arbitrary linearized constraint
data use the linearized vacuum Cauchy problem. For clarity, one
can first solve in wave coordinates, giving the initial coordinate
rates from the wave gauge. The linearized Bianchi identity gives
the homogeneous wave equation for the linearized gauge defect,
with zero initial value by construction and zero normal derivative
by the linearized constraints. Linearize the time and label
construction above to return to our coordinates. Local uniqueness
and the linearization of \eqref{e:fermi} then apply, with the
same propagation bound. This argument for a single variation
requires no integration of the prescribed tangent into a curve.

\subsection{The estimates}\label{s:estimates}

Consider one of the intervals between cuts in
Section~\ref{s:shifts}, or part of it, on a cube receding at
slightly more than light speed. We spell out the low order
assumptions. At scale $R$ allow a local constant $p$ of size
$\cB$ with $p^{10}\le R$, which can be increased by fixed powers
before use. The model is the single transition with
\eqref{e:slab}. The absolute values of the time endpoints are
at most $R^2p$. Assume bounds $e^p$ in $C^{12}$ on the model,
$\alpha^{\pm1}$ and the incoming affine data, and the same
reciprocal bounds on $b,k$ in \eqref{e:spectral-pulse}. Use an
$e^{-p}$ neighbourhood in $C^{12}$ of the model for the solution,
choosing its inverse radius large enough in terms of the original
bounds. The low order estimates below hold on slightly larger
neighbourhoods. These assumptions always refer to fixed times on
the whole cube. We allow smaller cubes than needed for the model.

Here and in the proof let $P$ denote a large integer, common
to a finite sequence of such intervals, dominating the local
constants after the low order estimates, the number of intervals,
the negative logarithms of the widths and $\log(2+M)$, where
$M$ is the highest order requested. Widths are at most one.
We use $P$ only polynomially. In particular it need not be small
compared with the first scale. The local and common constants
serve different purposes. For instance smallness of the light
speed times a low order coefficient is only used with the
\emph{local} coefficient.

\begin{proposition}\label{p:transfer}
There is a fixed $C$ with the following properties. Suppose
the low order assumptions hold along a smooth vacuum evolution.
In either direction, with domains receding in that direction,
\begin{equation}\label{e:tame}
 \sup\|\state\|_{C^m}\le
 e^{P^C(m+1)^2}
        \big(1+\|(\state_{\rm in},\alpha^{\pm1})\|_{C^{m+P^6}}\big),
                  \qquad 0\le m\le M .
\end{equation}
For $b_0\ge1$ take either $\sigma=0$ or $1\le\sigma\le P$.
In the second case the rest of the proposition holds
\emph{without} requiring $P\ge\log(2+M)$, even for $M=\infty$.
Suppose
\begin{equation}\label{e:input_slope}
  \|(\state_{\rm in},\alpha^{\pm1})\|_{C^j}
              \le e^{b_0(j+1)}(j!)^\sigma,\qquad 0\le j\le M+P^{60}.
\end{equation}
Then, with $B_\sharp=(1+P^{-10})b_0+P^{202}$, one has
\begin{equation}\label{e:linear_rate}
                 \sup\|\state\|_{C^m}\le e^{B_\sharp(m+1)}(m!)^\sigma.
\end{equation}
For any smooth variation $v$ with the same density let
\begin{equation}\label{e:forced}
 f=\partial_\tau v-T\mathfrak F'(\state)v,\qquad
 g=T\cM'(\state)v,\qquad
 I_j=\|v_{\rm in}\|_{C^j}+\sup\|(f,g)\|_{C^j}.
\end{equation}
Use the normalized time on each interval, and put
$I_m^*=\max_{j\le m} I_j e^{-b_0(j+1)}(j!)^{-\sigma}$. Then
\begin{equation}\label{e:linear_transfer}
     \sup\|v\|_{C^m}\le e^{B_\sharp(m+P^6)}(m!)^\sigma I^*_{m+P^6}.
\end{equation}
The latter holds in both directions given the background bounds
in one direction. In particular one may propagate terminal vacuum
variations backwards with support remaining in the available
interior. For differences of two vacuum solutions in the same
neighbourhood satisfying \eqref{e:input_slope}, use just the
initial difference in $I_j$.

More precisely, for $\Lambda\ge e^{B_\sharp}(m+P^6)^\sigma$ put
\[
    [v]_{m,\Lambda}=\max_{0\le i\le m}
                  \Lambda^{-i}\|\nabla^i v\|_{L^2}.
\]
In each direction there is a nondecreasing factor $1\le c(\tau)\le C$,
equal to one at the initial end and common to all frequencies
and orders, such that
\begin{equation}\label{e:forced-frequency}
   \sup [v]_{m,c(\tau)\Lambda}\le \Lambda^{P^5}
      \left([v_{\rm in}]_{m+P^5,\Lambda}
             +\sup[(f,g)]_{m+P^5,c(\tau)\Lambda}\right).
\end{equation}
The bound $C$ is independent of the number of transitions.

All assertions also hold for a smooth family on an interval
of parameter length one. Use a common time subdivision,
models and spatial cubes, and count the parameter among
the variables in all norms and low order assumptions.
\end{proposition}

In particular analyticity is propagated with a lower bound
on the radius through the entire sequence. For localization
at a given frequency we will often use the finite order
estimates with $\sigma=0$, replacing $I_m^*$ by $I_m$.

\subsection{Three local inequalities}\label{s:local_energy}

Normalize the time interval to $[0,1]$. For families include
the parameter as a fourth variable whenever taking norms or
commuting derivatives. There is no propagation in this variable
and the flux through its two faces is zero. The fields and
equations retain their three spatial components.

In the triangular frame
the diagonal of $k$ is $\nu/\alpha$, twice the upper entries are
\[
              (e^Y k_Y,e^{X+Y}p_\chi,e^X k_X)/\alpha .
\]
The spatial terms are given by \eqref{e:spatial_frame} and
the bracket rows there, with the additional factor $1/\alpha$.
Only $e^Z\Omega/\alpha$ and its mate can lack the factor
$e^{Y+Z}$. The rotation uses the skew part formed from the
three upper entries above. Its derivatives through
order six are bounded by $e^p$ after enlarging $p$, since
the propagators between differentiated coefficients are orthogonal
and the time length is at most $2R^2p$. Brackets differentiating
the rotation have a factor $D_a$. Thus, with local constants
enlarged and then fixed, we can use
\begin{equation}\label{e:low_frame}
 \|W\|_\infty\le p/R,\qquad \|W\|_{C^5}\le e^p,\qquad
                      \|D\|_{C^5}\le e^{-R/p}.
\end{equation}
In particular a receding speed $e^{-R/p}$ in normalized time
suffices after enlargement.

Write $\|\cdot\|_j$ for the $H^j$ norm using ordered
derivative arrays and $w_j,d_j$ for the $L^2$ norms at exactly
order $j$ of $W,D$, respectively. Take
$y_j=w_j+B_*d_j$ for a local weight $1\le B_*\le e^{Cp}$
with an absolute $C$, allowing $p$ in \eqref{e:low_frame}
to cover $\log(2+R)$. For $j\ge 4$ the symmetric energy gives
\begin{equation}\label{e:ordered_energy}
    y'_j\le (RP+Cj)y_j+
       e^{CP}\sum_{d,h} \binom jd\,y_h\sum_{v=d}^{d+3}y_v .
\end{equation}
The pairs are $1\le d\le h<j$ with $d+h=j$ and
$2\le d\le h<j$ with $d+h=j+1$. Here and below the common
$P$ can include the fixed local powers that bound coefficients
such as $|T|p/R^2$. Upper derivatives suffice. Indeed the boundary
flux has the right sign. All derivatives falling on one factor of
a quadratic cost $C|T|\|W\|_\infty$ on the diagonal. In the
commutator with $D\partial$, one derivative on $D$ costs
$Cj|T|\|\partial D\|_\infty$ and all derivatives on $D$ cost
$C|T|\|\partial W\|_\infty d_j$. Choose $B_*$ to dominate the
latter coefficient. The reverse coupling in the first row of
\eqref{e:fermi} then costs $CB_*|T|\|D\|_\infty\le1$.
For a split, fix the derivative positions on the first factor.
The ordered array norm uses the tensor product of the two arrays.
There are at most $2\binom jd$ choices. When the smaller
factor contains one preassigned derivative this uses
$\binom j{d-1}\le\binom jd$. Use three orders of Sobolev
embedding on the smaller factor. This proves
\eqref{e:ordered_energy}.

We use the remaining local inequalities only at orders with
$\log(2+j)\le 2P$. Put
\[
  E_j=\sup_\tau\|\state\|_j,\qquad
  a_j=1+\|\alpha^{\pm1}\|_{C^j},\qquad
  F_j=a_j+\|\state_{\rm in}\|_{C^j},
\]
locally on this interval. For $j\ge 4$ we have
\begin{equation}\label{e:conversion}
 \begin{split}
   E_j&\le e^{RP+P^2(j+1)}
                 \big(a_{j+1}+\textstyle\sum_{i\le j}\sup_\tau y_i\big),\\
   \textstyle\sum_{i\le j}\sup_\tau y_i
        &\le e^{P^2(j+1)}(a_{j+1}+E_{j+1})
 \end{split}
\end{equation}
and the second inequality holds also up to any intermediate
time. At the input one uses $F_{j+1}$.

Here are details concerning the order dependence. On an interval
use $n+1$ Chebyshev extrema $a_i$ in $[1,1+n^2]$, where $n\ge1$
is the highest extension order. Extend across zero by the
combination of $f(-a_i x)$ with Lagrange coefficients at $-1$.
It matches derivatives through $n$. Since the coefficients
alternate, their absolute sum is
$|T_n(1+4/n^2)|\le C$, with $T_n$ the Chebyshev polynomial.
Use a fixed Gevrey cutoff on a collar of width the interval length
divided by $4(1+n^2)$, and repeat at all faces. At order $i\le n$
the extension norm is at most $e^{CP(i+1)}$, including low orders,
since $\log n\le CP$ throughout. For a product with $j$ distributed
derivatives, give their Fourier powers to a largest frequency,
using $L^1$ of the other transforms controlled by $H^3$.
Thus the highest norm occurs linearly. Up to $C(j+1)$ factors
and $e^{C(j+1)\log(j+2)}$ terms cost at most $e^{P^2(j+1)}$
with room for the low order norms and the chain rule.
For an analytic function of jets on complex balls of radius
$e^{-p}$ with bounds $e^p$, put its outer derivatives in
$L^\infty$ by Cauchy's estimate and apply the product bound to
the differentiated arguments.

For the second inequality of \eqref{e:conversion}, derivatives
of the rotation are ordered integrals with differentiated
coefficients between orthogonal propagators. The sum of their
orders equals the derivative order. The same product argument
applies to these factors at distinct times, restricting earlier
functions to the current cube. The bracket and lapse gradient
use one additional order. For the first inequality put
$G_0=D^tD=N^2\gamma^{-1}$. Then
\begin{equation}\label{e:minor}
 \begin{gathered}
     N^2=\alpha|\det D|,\qquad \cV=\alpha D^t k D^{-t},\qquad
     h_i=N^{2i}\exp(-2\textstyle\sum_{a=4-i}^3\ell_a),\\
    -w=(G_0)_{23}/h_1,\quad qw-\chi=(G_0)_{13}/h_1,\quad
    -q=((G_0)_{12}(G_0)_{33}-(G_0)_{13}(G_0)_{23})/h_2 ,
 \end{gathered}
\end{equation}
where $h_i$ are trailing principal minors. Use their logarithms
to recover $\ell$, and \eqref{e:spectral-mixed} for the momenta.
The denominators cost $e^{CRp}$, but their logarithmic derivatives
through fixed low orders cost only $e^{Cp}$. Subdivide into
cubes of widths at least $e^{-CP}$ so that each denominator
divided by its central value lies in $[1/2,2]$. Divide the
numerator by that same value. Its low norms are controlled
by the known quotient and the normalized denominator.
Thus only the single highest norm in a product can incur the
large factor. A fixed number of conversions gives the indicated
$RP$ after inclusion of local constants in $P$.

Let $U_{\sigma,\tau}$ be evolution by the single root, from
$\tau$ to $\sigma$. It is the inverse \eqref{e:pulse_inverse},
a free flight and \eqref{e:spectral-pulse}. Denote by $\cR_r$ the
difference between $\mathfrak F$ and this one-root vector field.
For any curve in the neighbourhood, differentiation in $\tau$
at the same spatial point gives
\begin{equation}\label{e:duhamel}
 \state(\sigma)=U_{\sigma,0}(\state(0))+
     \int_0^\sigma U'_{\sigma,\tau}(\state(\tau))
                          [T\cR_r(\state(\tau))+E(\tau)]\,\dd\tau ,
\end{equation}
where the prime includes the spatial derivatives in the
substitution and $E$ is as in \eqref{e:defect}.
Hence, for a solution and $a=12$,
\begin{equation}\label{e:trade}
    E_j\le e^{P^2(j+1)}F_{j+a}
                  +e^{-R/P+P^2(j+1)}(a_{j+a}+E_{j+a}).
\end{equation}
Indeed the inverse formula chosen by the sign at the real
centre has no small cancellation. On a complex ball of low
jets of radius $e^{-p}$, after enlarging the local constant,
the change in the incident phase even at the other end is
less than $1/10$. The two real summands of $1+e^{2z}$ keep
a fixed fraction of their sum in modulus. All substitutions
are bounded by $e^p$ there, using the complementary tail for
large positive phase. The two maps of order two and the
remainder of order two fit within $a$. In \eqref{e:ham} each
omitted term has an inactive exponential, bounded along with
its derivatives on these balls by $e^{-R/P}$ after allowance
for $T$. The product estimate gives \eqref{e:trade}.
\subsection{Trading a finite number of derivatives}\label{s:trade}
\begin{proof}[Proof of Proposition~\ref{p:transfer}]
Start with \eqref{e:tame}. In the split products before Sobolev
embedding in \eqref{e:ordered_energy}, retain one derivative
on each factor if $d+h=j$, and two each if $d+h=j+1$.
The product estimate then bounds the sum by
$e^{P^2(j+1)}(1+\sum_{i<j}y_i)$, using \eqref{e:low_frame}.
Integrate successively up to row $j$ after removing a common
factor $e^{(RP+Cj)\tau}$. The first four rows are already bounded.
Since each step costs at most $e^{2P^2(j+1)}$, conversion gives
\begin{equation}\label{e:rough}
             E_j\le e^{3RP+P^3(j+1)^2}F_{j+1}.
\end{equation}
Take $L=aP^3$. If $P^2(j+L+1)\le R/(2P)$, iterate
\eqref{e:trade} $P^3$ times. The terminal cost $3RP$ in
\eqref{e:rough} is covered by the factor $e^{-P^2R/2}$.
If the inequality fails, $RP\le 2P^4(j+L+1)$ and we can
use \eqref{e:rough} directly. Thus for $m\ge0$ by three orders
of embedding, starting at least at $j=4$,
\[
  \sup\|\state\|_{C^m}\le
                e^{P^{14}(m+1)^2}F_{m+L+10}.
\]
This argument is local in time and works up to any intermediate
time. Iteration over at most $P$ intervals gives \eqref{e:tame},
with $C=30$ sufficient there. At fixed $R$ the rough estimate
also propagates every finite higher order while the low order
assumptions hold.

\subsection*{Linear cost in the order}

We prove the uniform estimate for $1\le\sigma\le P$,
working to arbitrary finite $M$. The case $\sigma=0$
then follows by using $\sigma=1$ and $m!\le e^{Pm}$,
since there will be room in $B_\sharp$. Put
\[
  b=P^{200}+(1+P^{-11})b_0,\qquad T_*=P^{50},\qquad n_*=P^{59}.
\]
First interpolate the fixed low norms against \eqref{e:tame}
at $n_*$. For $j\le 2T_*$ this gives
\begin{equation}\label{e:slope-interpolation}
 \log(2+\|(\state,\alpha^{\pm1})\|_{C^j})
 \le CP^2+(j-9)_+\big((1+P^{-51})b_0+P^{95}\big).
\end{equation}
Indeed on the extension used for \eqref{e:conversion}
the $H^{12}$ norm costs $CP^2$ in the logarithm and the
$H^{n_*}$ norm costs at most
\[
      P^{30}(n_*+1)^2+b_0(n_*+P^6+1)+CP^2(n_*+1).
\]
Here $\log(n_*+2)\le P$ and \eqref{e:input_slope} covers
the additional orders. Interpolate to $H^{j+3}$ with
exponent $(j-9)_+/(n_*-12)$ and use Sobolev embedding.

We start with $\max(M,2T_*)+2P^7$ orders and give up $L+10$
at each passage. At the input of interval $i+1$ use
\eqref{e:input_slope} through the available order $n$ with
$\beta_i=b(1+i/P^{12})$ in place of $b_0$, starting at $i=0$.
Write
\[
        B'=\beta_i+b/(2P^{12}),\qquad q_j=(j-6)_+,\qquad
        Q=\min(n-L,\max(T_*,\lfloor R/P^{40}\rfloor)).
\]
To control the largest orders we can afford the whole
growth $e^{3RP}$ of the rough estimate once. To prevent
its repetition in the quadratic terms we increase the
slope only above $Q$. With $C_0>C+1$ in
\eqref{e:ordered_energy} put
\[
 \begin{aligned}
  G_j&=(j!)^\sigma\exp\big(P^6+B'(j-7)_+\big),\\
  H_j(\tau)&=(q_j!)^\sigma\exp\big(P^6+B'q_j+P^4(j+1)
         +P^{44}(j-Q)_++(3RP+C_0 j+3)\tau\big).
 \end{aligned}
\]
We use the two bounds
\begin{equation}\label{e:spectral-split}
    E_j\le G_j\quad(j<Q),\qquad y_j\le H_j\quad(Q-1\le j\le n-1).
\end{equation}
The first uses the supremum up to the current time.
Through $T_*$ it follows strictly from
\eqref{e:slope-interpolation}. Initially the first bound
is strict also above $T_*$ by the input margin.

We record the elementary composition rule used at orders
where $\log j$ may exceed $P$. If derivatives of positive
orders $a$ have bounds $e^{Ba}(a!)^\sigma$ and we compose
with an analytic map of norm $e^{CP}$ on balls of radius
$e^{-CP}$, we can increase $B$ by $CP$. Indeed in the
chain rule the product of the factorials for a composition
of $a$ is at most $a!$. After the multinomial coefficient
and the normalized analytic coefficients are included, one
sums over at most $2^a$ compositions. Fixed dimensional
arrays cost only another fixed factor per order.

At the input the fields and their first derivatives satisfy
this rule with $B=\beta_i+b/P^{20}$. Use
\eqref{e:slope-interpolation} at orders $a\le T_*$ and
$\beta_i(a+2)$ in the exponent at larger orders, absorbing
also $(a+1)^\sigma$. The initial rotation is the identity.
Thus $y_j<H_j(0)$ at $j\ge Q-1$ by the frame formulas.
Indeed the fixed shift in $q_j$ and
$\sigma\log(j!/q_j!)\le 6P\log(j+1)$ cost less than the
remaining margin in slope times $j$ at these orders.

\subsection*{The lower orders}
For $T_*<j<Q$ all orders through $j+L$ have logarithm
at most $2P$, since $\log(2+R)\le P$. If $R<bP^{20}$,
then $j\le b/P^{20}$. Use \eqref{e:rough} directly.
The costs $3RP+P^3(j+1)^2$ and one extra order of input
are absorbed by the slope margin $b(j-7)/(2P^{12})$,
giving $E_j<G_j/2$.

Otherwise iterate \eqref{e:trade} $P^3$ times. The inputs
cost at most $2(P^3+1)e^{P^2(j+L+1)}F_{j+L}$, less
than $G_j/4$ by the same margin. To bound the last term
notice that
\[
                   y_l\le H_l(0)\qquad(l<Q-1)
\]
throughout the bootstrap. Indeed use \eqref{e:conversion}
with $G_{l+1}$, since $q_l=(l+1-7)_+$ and
$((l+1)!/q_l!)^\sigma\le e^{CP^2}$ here. For the density use
the same input margin or \eqref{e:slope-interpolation}.
The lowest orders follow from \eqref{e:low_frame}. This observation holds
in both regimes for $R$. Thus converting back at $j+L$
gives
\[
   E_{j+L}\le G_j\exp\big(5RP+C b(L+2)+CP^4(j+L+2)\big).
\]
Here the extra exponent $P^{44}(j+L-Q)_+$ is at most
$P^{44} L$. Since $R\ge bP^{20}$ and $j\le R/P^{40}$,
the factor $e^{-P^2R/2}$ from iteration makes this last
contribution less than $G_j/4$.

\subsection*{The highest orders}
For the pairs in \eqref{e:ordered_energy} and $j\ge12$
one has $q_{d+3}+q_h\le q_j-1$ and
\begin{equation}\label{e:factorial-energy}
 \sum_{d,h}\binom jd
        \left(\frac{q_{d+3}!\,q_h!}{q_j!}\right)^\sigma
                               \le C(j+1).
\end{equation}
It suffices to take $\sigma=1$. With $d+h=j+\delta$,
$\delta=0,1$, the terms for $d\le3$ are $O(j^\delta)$.
For $d\ge4$ use $h\ge j/2$ to bound
$j!(h-6)!/((j-6)!h!)$ and $(d-3)!/d!\le C d^{-3}$.
This gives $C(j+1)^\delta d^{-3}$.

In row $j\ge Q-1$ divide a split product by $H_j$.
Apart from the factorials its ratio costs at most
$e^{-b/2}$. Indeed the $B'$ exponent saves at least $b$,
and the extra constant and linear terms cost at most
$P^6+5P^4$. If a factor has order below $Q-1$, use its
bound at time zero just proved. The time exponent then
does not increase, and $(a-Q)_+$ at the remaining order
$a<j$ is at most $(j-Q)_+$. If both $v,h\ge Q-1$, then
\[
       (v-Q)_++(h-Q)_+-(j-Q)_+\le 6-Q .
\]
Here $d\ge Q-4$, ruling out $Q=n-L$ since $2d\le n$.
Hence $P^{44}(Q-6)$ exceeds the extra time exponent
$3RP+4C_0+3$. This proves the ratio bound. By
\eqref{e:factorial-energy} the total split contribution
is less than $(j+1)H_j$ and the rate at a first equality
would be strictly lower than that of $H_j$. This and the
strict lower order bounds prove \eqref{e:spectral-split}.

\subsection*{Returning to the triangular fields}
For $1\le m\le n-L-10$ the order $m$ derivatives of
$D,W,\alpha^{\pm1}$ are bounded in supremum norm by
\[
                  e^{(B'+P^{45})m}(m!)^\sigma .
\]
Indeed at orders through $m+3$ use $H(0)$ below $Q-1$
and $H(\tau)$ otherwise, then embed. In the second range
$Q$ cannot come from $n-L$ and $RP/m\le 3P^{41}$.
The density uses the input bound and
\eqref{e:slope-interpolation}. For $m+3<Q$ the same
estimate already holds for $\state$ by $G_{m+3}$.

At each point normalize every denominator in \eqref{e:minor}
and its numerator by that denominator's value there.
For $m+3<Q$ the normalized derivatives satisfy the same
bounds with $P^{46}$ in place of $P^{45}$. Use the known
derivatives of $\ell,\alpha$ in the logarithms of the
denominators, and write the numerator as the product of
denominator and known quotient, using \eqref{e:spectral-mixed}
for $\cV$. All undifferentiated quotients cost at most
$e^{CP}$. For $m+3\ge Q$ use the polynomial expressions
in $D,k,\alpha$ directly. Normalization costs at most
$e^{CRP}$, again covered since $RP/m\le 3P^{41}$.
The composition rule for the logarithms and quotients
at normalized denominator one now bounds the order $m$
derivatives of $\state$ by
$e^{(B'+P^{47})m}(m!)^\sigma$. This fits the next input
bound, since $B'+P^{47}<\beta_{i+1}$. We have proved
\eqref{e:linear_rate} with more than $P^7$ orders in reserve
and $\beta_i\le 2P^{200}+(1+3P^{-11})b_0$.

\subsection*{Inhomogeneous equations}

Differentiate \eqref{e:defect} on the background with arbitrary
variation $v$, including the induced variation of the rotation.
The extra source in the linear symmetric system is exactly
\begin{equation}\label{e:linear_defect}
      -2\iota_s(D_b^i g_i/\alpha)
                      +\partial_{\state,\partial\state}\Psi[f,\partial f].
\end{equation}
Continue with $1\le\sigma\le P$. Through $j\le M+P^6$,
\[
 \|(\state,\alpha^{\pm1})\|_{C^j}
       \le e^{CP^2+\hat b(j-9)_+}(j!)^\sigma,\qquad
        \hat b=(1+4P^{-11})b_0+P^{201}.
\]
Use \eqref{e:slope-interpolation} through $T_*$ and
the preceding bound with $\beta_i$ above it. It follows that
the coefficients $A$ of the linearized frame system,
substitutions and integral identity obey
\begin{equation}\label{e:frequency-coefficients}
  \|\nabla^a A\|_\infty
       \le H\exp\big(P^3(a+1)+\hat b(a-3)_+\big)(a!)^\sigma
\end{equation}
up to the indicated order less six. Here $H=1$ except for
$H=e^{CRP}$ in the inverse frame substitution and
$H=e^{-R/P}$ for the coefficients of $(U'\cR_r)'$ including
$T$. Indeed all these expressions use jets of order at most
six by the proof of \eqref{e:trade}. Apply the composition
rule with $\sum(a_i-3)_+\le(a-3)_+$ when $\sum a_i=a$.
This works also in the rotation integrals, where the sum
over distributions of derivatives between orthogonal
propagators uses the same multinomial coefficients.
For \eqref{e:minor} differentiate the inverse lengths using
their logarithms in terms of $\ell,\alpha$. Only a fixed
power of the undifferentiated lengths occurs.

The same estimates hold for differences of solutions.
Subtract \eqref{e:fermi} directly, using one background
for the principal part and the other in the term with
the difference of speeds. In \eqref{e:minor} clear the
denominators before subtracting. A difference of logarithms
uses the integral of the reciprocal on the segment of
positive arguments, whose derivatives obey the same bound
by the logarithmic derivative formulas at the two ends.
For \eqref{e:duhamel} use the segments between the two
nearby jets in the common analytic domains.

Put $n=m+P^6$ and take
$\Lambda\ge e^{B_\sharp-P^{15}} n^\sigma$.
At $F\ge\Lambda$, through order $n-6$ Leibniz' rule gives
\[
               [Av]_{a,F}\le H e^{2P^3}[v]_{a,F}
\]
by a geometric series with ratio $n^\sigma e^{P^3+\hat b}/F$.
Each extra derivative costs $F$ with one extra order.
For the variation energies $Y_j$ defined as for $y_j$ write
$\epsilon_i=|T|\sup\|\nabla D\|_\infty$ on interval $i$.
The top rate is $RP+Cj\epsilon_i$ since only one derivative
on the speed carries the factor $j$. The coupling from
order $j-k$ for $k\ge1$ has size at most
\[
     (j+1)e^{P^4(k+1)+\hat b k}n^{\sigma k}.
\]
Indeed the background takes at most $k+1$ derivatives with
a coefficient $\binom jk$ or $\binom j{k+1}$. Use
$\binom jk(k!)^\sigma\le n^{\sigma k}$ and
$\binom j{k+1}\le j\binom jk$. The extra factor
$(k+1)^\sigma$ fits the exponential.

On each interval set $c(\tau)=c(0)e^{(C\epsilon_i+1/P)\tau}$,
starting at the preceding final value. By
\eqref{e:low_frame} with the local constants,
$\sum_i\epsilon_i\le C$. Indeed the total time length per
era is at most $CR^2p$, $p^{10}\le R$ and
\eqref{e:growth} gives geometric increase every two eras.
Thus $F=c(\tau)\Lambda$ has the asserted bounds. In the
upper derivative of $\max_{j\le a}F^{-j}Y_j$ the growing
frequency cancels both the term with $j\epsilon_i$ and the
lower couplings. After multiplication by $F^{-k}$ the
latter sum to at most $j/P$. Write
\[
 E'_m=\sup_\tau[v]_{m,F},\qquad
 I'_m=[v(0)]_{m,c(0)\Lambda}+\sup_\tau[(f,g)]_{m,F}
\]
locally on the interval. Using \eqref{e:linear_defect} and
the initial frame substitution, each with one extra order,
then Gronwall's inequality and \eqref{e:minor}, we obtain
\[
       E'_m\le e^{CRP}\Lambda^C I'_{m+12}.
\]
On the other hand differentiation of \eqref{e:duhamel}
adds the term $U'_{\sigma,\tau}[f]$, while the remainder
retains its inactive exponential. Since $F$ only increases,
\[
       E'_m\le\Lambda^C I'_{m+12}
                  +e^{-R/P}\Lambda^C E'_{m+12}.
\]
If $C\log\Lambda\le R/(2P)$, iterate the second bound
$P^3$ times and apply the first to the last term. The
factor $e^{-P^2R/2}$ absorbs $e^{CRP}$. Otherwise
$RP\le 2CP^2\log\Lambda$ and the first bound suffices.
Each interval thus costs $O(P^3)$ orders and at most
$\Lambda^{CP^3}$ in size. This proves
\eqref{e:forced-frequency} over at most $P$ intervals.
For \eqref{e:linear_transfer} take
$\Lambda=e^{B_\sharp-P^{15}}n^\sigma$ and use three
orders of embedding. The weighted inputs cost at most
$C e^{b_0}I_n^*$, including the fixed factors per order in
passing to ordered arrays. Thus the bound is
$e^{CP+b_0}(C\Lambda)^{m+3+P^5}I_n^*$.
Use $n^m\le e^{m+P^6}m!$ and
$(P^5+3)\sigma\log n\le CP^6 n$, leaving room also for
$\sigma=0$. In that case use the proof at order one
in the factorial, absorbing $m!\le e^{Pm}$ as above.
The specified frequency in \eqref{e:forced-frequency}
then suffices since $\log n\le2P$.
\end{proof}

Two consequences will be useful. In applying the difference
estimate one can first assume a second solution still in the
low order neighbourhood, derive its higher bounds by
\eqref{e:tame} or \eqref{e:linear_rate}, then improve the
low order assumption by making the initial difference small.
This gives persistence up to the end of the prescribed finite
sequence, by continuation. For estimates just in orders
$m\le P^c$ with fixed $c$, the logarithms of the cost and of
the inverse perturbation radius are at most $b_0 P^{C(c)}$,
and $P^{C(c)}$ input orders suffice, taking the inverse of
the initial low order margin at most $e^P$. The radius concerns
only persistence of the intervals with relaxed bounds. One
may then repeat the estimates at higher orders if needed.

For higher variations the frequencies add. In fact, for
$F_i\ge1$, the multinomial formula gives
\begin{equation}\label{e:sum-frequency}
    [v_1\cdots v_d]_{m,\sum F_i}
       \le \prod_{i=1}^d\big(e^{CP} F_i^3 [v_i]_{m+3,F_i}\big).
\end{equation}
Use three orders of embedding on all but one factor, with
the same constant for arrays of any size by summing squares.
The sum of the distributed frequency powers at order $j$
is exactly $(\sum F_i)^j$. For example, a mixed second
vacuum variation $w$ with first variations $v_1,v_2$ has
defects \eqref{e:forced} quadratic in them, with at most
two spatial derivatives by \eqref{e:ham} and
\eqref{e:spectral-constraints}. Applying
\eqref{e:forced-frequency} at $\Lambda$ and $2\Lambda$ and
using \eqref{e:frequency-coefficients} on these coefficients
gives, for $n=m+3P^5$,
\[
 \sup [w]_{m,2c(\tau)\Lambda}\le
 \Lambda^{4P^5}\left([w_{\rm in}]_{n,2\Lambda}
          +\prod_{i=1}^2[v_{i,{\rm in}}]_{n,\Lambda}\right).
\]
The extra orders fit the reserve in the proof. As above
the corresponding $C^m$ bound has cost
$e^{B_\sharp(m+P^6)}(m!)^\sigma$ on the normalized initial
norms of order $m+P^6$ in \eqref{e:linear_transfer}.
\section{Recovering the incident angle from the evolving fields}
\label{s:prefix}

The incident data on a later cut will generally differ from the
ones used to predict that cut. We use these new data for the
next prediction. This is essential for the Cauchy problem.
Along a fixed line in the initial space one cannot assume
an angle will retain all of its digits under a perturbation.

\subsection{The successive tests}\label{s:tests}

Fix the functions in \eqref{e:preparation}, including the time
density. Denote the analytic vacuum patch of
Lemma~\ref{l:analytic_patch} in triangular variables by
$\state_*$. On the original fixed box consider smooth vacuum
data $\state_{\rm in}$ at $t_0$ with
\begin{equation}\label{e:prefix_input}
 \begin{gathered}
   \|\state_{\rm in}-\state_*\|_{C^{\lfloor r^{\theta_0}\rfloor}}
                    \le e^{-r^6},\qquad 0<\theta_0<1,\\
   \log(2+\|\state_{\rm in}\|_{C^m})
       \le (m+1)\big(P_0(r)+C\log(m+2)+C m^\beta\big),\qquad
                               0<\beta\le\beta_0.
 \end{gathered}
\end{equation}
One may fix $\theta_0=1/8$. We use a fixed polynomial $P_0$.
The lower bound on $r$ can depend on the constants. The
arguments concerning orders below are uniform for $\beta$ up to
any fixed finite $\beta_0\ge1$. The polynomial degrees, and
hence the exponents $\delta,\theta$ below, may depend on $\beta_0$.

The cut at the start of era $j$ is in the gap just before
its first curvature transition. Thus an era includes the swaps
leading to the next one. Let $S_{<j}$ be the ordered composition
of the completed reflections up to that gap. At time $t$ in
the gap put
\begin{equation}\label{e:incident}
 f_j(\xx,t)=S_{<j}^{-1}
       (\ell-t\nu/\alpha,C,\nu,p)(\xx,t),\qquad
 u(f_j)=(\nu_3/\nu_2)(f_j).
\end{equation}
Set $t_1=t_0$, taking $S_{<1}=I$. In determining the next
era at a point $o'$ use $f_j$ at its chosen cut $t_j$.
\emph{All spatial jets in this prescription are taken at
fixed time}, including those in the inverse substitutions.
Only after taking these jets do we evaluate at $(o',t_j)$.
Use $U_j=u(f_j)(o',t_j)$, $\sigma=\nu_1(f_j)(o',t_j)$ and
$R_1=U_j\alpha(o')/\sigma$ for the unshifted geometry. Thus
we project to \eqref{e:free_branch} for the geometry. In the
one-root solutions we use the actual data.

Here are precise tests sufficient to continue.
\begin{enumerate}
\item Use \eqref{e:arithmetic} through $j+4$, also requiring
\begin{equation}\label{e:digit_margin}
   c_2(1+i)^{-2}<u_i-d_i<1-c_2(1+i)^{-2}
\end{equation}
at the tested indices $i$. This test has the same loss
estimates as Lemma~\ref{l:arith}, by applying the
conditional density bound to $1/u_{i+1}$. After the first
test one need impose only the new index $j+4$. Old bounds
are retained with a fixed relaxation as proved below.
\item Put
\begin{equation}\label{e:spectral-threshold}
   j_0=\lfloor r^\theta\rfloor,\qquad
   n_j=\lceil C_3(j+6)^3\rceil,\quad m_j=2n_j+10,\quad
                         A_j=\exp(\ep_* j).
\end{equation}
Take $C_3$ large enough for Lemma~\ref{l:geometry}.
For $j\le j_0$ use the preparation of
Lemma~\ref{l:initial_choice}, restricted to the needed lengths,
on the original free functions. For $j>j_0$ apply
\eqref{e:jet_test} with $n=n_j$, $A=A_j$ at
$\zeta_{m_j}(f_j)(o',t_j)$, using only the list $\cP(w)$
of the actual unshifted word through era $j$. This word is
already specified by $U_j$ in the first test. Thus there
is a new test on the derivatives even when the arithmetic
prefix has not changed.
\end{enumerate}
We use strict margins when selecting data. The same estimates
below allow fixed factors in these thresholds, with $c_1,c_2$
small and $C_1,C_2$ large in the arithmetic tests. For early
selection one may check the arithmetic through $j_0+4$
at the original $u$, with stricter bounds.

Complete the word for the current era and select the remaining
cuts up to and including $t_{j+1}$ by the midpoint prescription
of Section~\ref{s:shifts}, using the projected incident line and
the shifts. Do not change the previously selected left endpoint.
The choices of time are constant over a small spatial neighbourhood
when solving the evolution. The same procedure applied at nearby
labels can give slightly different choices of these times.

\begin{proposition}\label{p:prefix}
For $\theta>0$ sufficiently small and $r$ sufficiently large,
every finite successful sequence of tests gives vacuum evolution
through the corresponding eras. At every interval of scale
$R$ with $\lambda=2+\log R$ one can use a neighbourhood
of the label of radius at least $e^{-\cB(\lambda)}$.
The solution differs from its single transition model there
by at most $\exp(-R/P(\lambda))$ in $C^m$ for $m\le R^\delta$
with fixed $\delta>0$. On the common neighbourhood one has
\begin{equation}\label{e:updates}
  \| f_{j+1}(\cdot,t_{j+1})-f_j(\cdot,t_j)\|_{C^m}
                    \le\exp(-R/P(\lambda)),\qquad m\le R^\delta .
\end{equation}
At each cut the free constraints on $f_j$ have errors of the
same size. At either end of an interval one may move the time
within a small fixed fraction of the gap, keeping the old word
for the reading, with the same estimates. Through the early
eras $j\le j_0$ all occurrences of $\cB$ here can be taken
polynomial in $\lambda$.

On infinite successful sequences the successive readings
$U_j$ converge. Their limit $U$ determines all the digits and
swap orders that were used.
\end{proposition}

\subsection{Proof of the evolution assertion}\label{s:prefix_proof}

We give the order estimates and the choice of neighbourhoods.
In particular, in an induction on the number of intervals one
must be able to go back for higher derivatives of the fields
on \emph{all} the previous intervals.

\subsubsection*{Estimates under low order bounds}
By \eqref{e:growth} the successive scales satisfy
\begin{equation}\label{e:spectral-depth}
     R_i\ge c r\,2^{i-2},\qquad
     2+\log R_i\le C(1+\log r+i).
\end{equation}
These estimates continue to hold with slightly different
incident angles provided the digits persist and $R_1\asymp r$,
by \eqref{e:dual}. Throughout the proof use the low order
hypotheses of Section~\ref{s:estimates} on the intervals already
traversed, including the assumed bounds on working widths.
All relevant local logarithmic costs are at most $\cB(\lambda)$.
For any order $m$ Proposition~\ref{p:transfer} gives
\begin{equation}\label{e:rough_prefix}
  \log(2+\sup\|\state\|_{C^m})
                   \le \cB(\lambda)(1+r+m)^D
\end{equation}
for a fixed $D$ independent of the constant in $\cB$.
Here $m^\beta\le(1+m)^{\beta_0}$ suffices. In fact
the integer in that proposition can be taken to be
$\cB(\lambda)+C\log(m+2)$, rounded upwards, using the maximal
preceding costs. Apply \eqref{e:tame} just once to the entire
sequence. In the early eras one can omit $r$ in the last
factor when $m+P(\lambda)\le r^{\theta_0}/2$, by analyticity
of $\state_*$ and \eqref{e:prefix_input}. Here and in such
uses we can include the loss from $\log(m+2)$ in the unused
half of the initial orders.

The same estimates apply after the direct and inverse words
at a cut, given their low order bounds and reciprocal bounds.
Indeed each elementary substitution $\Phi$ on this neighbourhood
satisfies
\begin{equation}\label{e:sub}
   \|\Phi(z)\|_{C^m}\le
    e^{C(m+1)(p+\log(m+2))}
                      (1+\|z\|_{C^{m+4}}).
\end{equation}
Here $p$ bounds the logarithmic costs including inverse width,
low derivatives through order six, and upper and inverse radius
bounds of the analytic substitution on jets. Include the
density among the inputs. Apply the product argument of
\eqref{e:conversion} with $m+2$ orders and substitute the
result into the embedding inequality. The map uses at most
two derivatives. Hence a word adds at most four orders per
letter, with a sum in the logarithm. There is no multiplication
of the high order exponent by $m$ at each step.
In particular \eqref{e:rough_prefix} holds also for $f_j$
and all intermediate fields. Linearizing on these backgrounds
costs at most the exponential of the right side of
\eqref{e:rough_prefix}, after increasing $D,\cB$, by the
ordinary chain rule with at most $m+1$ differentiated factors
per step. The costs multiply along the word. This also bounds
differences from a known chain of jets for input errors small
enough to remain on its inverse branches. At each step use the
derivative on the segment to the known jet, stopping at the
first possible loss of half the low order margin. The product
bound rules out that loss.

We need room for fixed powers of $\lambda$ orders, and can
in fact afford a small power of $R$. To see this first in the
early eras, all required orders for the tests and word lengths
are at most fixed powers of $j+\log r$. The costs of the
analytic preparation, including the tested reciprocal bounds,
have logarithms polynomial in $j+\log r$, before choosing
$\theta$. Choose $\delta>0$ sufficiently small. At
$m\le 2R^\delta$ the right hand side of
\eqref{e:rough_prefix} with $r$ omitted is then at most
$R^{1/3}$. When the initial orders for omitting $r$ run out,
$R^\delta$ or a polynomial of $\lambda$ is at least a fixed
multiple of $r^{\theta_0}$. Decreasing $\delta$ ensures
$r^D\le R^{1/4}$ in that case, so the same conclusion holds.
Now take $\theta$ small enough that all required early
polynomial orders lie below $r^{\min(\theta_0,\delta)/2}$
and the logarithms in comparisons with the original fields
are below $r^{1/3}$, increasing $r$ if needed. In the late
eras $r\le (1+j)^{1/\theta}$ and $\cB\le R^{1/100}$, so the
same small power estimates hold there. One can decrease
$\delta$ at the end to absorb additive losses, including at
neighbouring scales, whose ratio costs at most a polynomial
of $\lambda$. These choices use only fixed powers of the
orders in \eqref{e:rough_prefix}.

\subsubsection*{One update}
At the first cut use \eqref{e:prefix_input}. At each later
cut we have just obtained an actual state close to the outgoing
affine state from the preceding era. Undoing the word by the
difference estimate above gives the previously bounded low
order intermediates with room to spare. At a deep cut,
\eqref{e:ham} and \eqref{e:spectral-mixed} show that the difference
from the free constraints is at most $\exp(-R/P(\lambda))$, with
the indicated orders. Both free constraints are preserved
by the completed reflections. Subtracting $t\nu/\alpha$
in the position changes the momentum by a combination of the
scalar constraint and its gradient, with coefficients using
$t,\alpha^{\pm1}$ and first derivatives of the density.
This follows by differentiating the position in
\eqref{e:canonical}. Thus $f_j$ satisfies both free constraints
to the same accuracy.

In the early eras we can sum the updates \eqref{e:updates}
already proved at all orders needed in the tests. The initial
analytic error and the sum are less than $e^{-r^{1/2}}$.
Lemma~\ref{l:initial_choice} and the complex neighbourhoods
following \eqref{e:jet_volume} therefore give the required
bounds on the word, also for the actual starting jets.
In a later era project the jets to the free equations by
Lemma~\ref{l:free_jet}. The current test, Proposition~\ref{p:coefficient}
and \eqref{e:jet_error} control the word, since the errors in
the constraints on $f_j$ absorb all the comparison costs.
The same conclusion on a spatial neighbourhood is justified
below. All previously used shifts and reciprocal bounds retain
their stronger bounds at their own scales. Indeed each later
change of their inputs is estimated by \eqref{e:updates}
through the required orders. After multiplying by the costs
of the word it is still at most $\exp(-R/P(\lambda))$ at the
\emph{later} scale. One may allow relative errors $2^{-j-10}$
at update $j$.

It follows from Section~\ref{s:shifts} that all the interval
models satisfy \eqref{e:slab}. In using that argument the
difference from the null velocities is within the same small
error by the scalar row. All unshifted times, velocities and
the finite shifts vary by at most $e^{\cB}$ times the initial
jet difference on the branch, by the matrix products in
\eqref{e:dual} and the preceding substitution bounds. Hence
the old left endpoint is still well inside its gap. The
intercept conditions \eqref{e:intercept} at the beginning of
the word, the first twist, the determinant \eqref{e:flag_det}
and $\partial_x u$ of the incident fields have retained their
initial margins by the summable changes. For the arithmetic,
\eqref{e:digit_margin} gives the distance from a digit
boundary. On a fixed prefix through $j+4$ the fractional
linear maps and the two separation tests in \eqref{e:arithmetic}
have derivative bounds $\exp(C(j+1))$ by
\eqref{e:dual}. Equations \eqref{e:updates} and \eqref{e:spectral-depth}
therefore allow the same relative expenditure $2^{-j-10}$
on all old tests. In particular the test on just the new
index suffices.

On each of the current intervals assume temporarily the low
order neighbourhood bound. We can already use
\eqref{e:rough_prefix} including this partial interval.
By \eqref{e:duhamel} the difference from one-root evolution
applied to the actual entering state is bounded by
\begin{equation}\label{e:local_error}
     \exp\big(-R/P(\lambda)+\cB(1+r+m)^D\big)
\end{equation}
in $C^m$, with the convention about omitting $r$ above.
Indeed here we keep the polynomial in the denominator of
the decay exponent. In \eqref{e:duhamel} the inactive
exponentials are bounded by $e^{-R/P(\lambda)}$ directly by
\eqref{e:slab} and the assumed neighbourhood. The factors
from differentiations, the time length and the analytic
substitutions cost the second term of the exponent, by
\eqref{e:rough_prefix}. This use of the small factors follows
the high order estimate, where the weaker decay in
\eqref{e:trade} sufficed. The model differs at the cuts from the two affine states
by the same type of bound by \eqref{e:phase}. To pass through
an era, add these errors propagated by the subsequent
substitutions. Each propagation uses a product of linearized
bounds on the remaining word, with an additive loss of orders.
Thus the resulting errors are still of type
\eqref{e:local_error}. In particular the low order assumption
is strictly improved. Continuation by Section~\ref{s:frame}
gives the solution, and undoing the word at the next cut
gives \eqref{e:updates}. At times inside the deep margin of
either gap, \eqref{e:position} and the momentum equations give
the same small bound on the time derivative after subtracting
$t\nu/\alpha$. Only exponentially small terms survive there.
This proves the latitude in the endpoint times, including
rounding to integers.

This argument uses the high orders of the previous update only
to recover the bounded low orders under the inverse word.
The high order estimates at the new cut then follow afresh
from the original input by \eqref{e:tame} and \eqref{e:sub}.
Thus no assumption of infinitely many small high order errors
on the first cut has entered the induction.

\subsubsection*{Choosing the widths without circularity}

For completeness we verify that the tested values at one point
supply all the assumed low order bounds on full cubes. Put
$w_*=2+j+\log r$. For early eras the cost of the needed
derivatives of the prepared fields, including one extra order,
is known in advance. Use the accumulated comparison on the
previous cubes and extend the low order bounds from the test
point by the mean value theorem and the complex radii of the
rational tests. This takes negative logarithmic widths
polynomial in $w_*$ determined by the preparation alone.

For later eras suppose inductively that preceding inverse
widths and low order bounds have logarithms at most
$\exp(C_*\ep_* w_*)$ at their respective indices, allowing
fixed polynomial factors in $w_*$. With any proposed $C_*$
the estimates under this hypothesis have the form already
proved. To bound $\|f_j\|_{C^m}$ on the available inner cube,
use \eqref{e:rough_prefix} only through the last update of
scale at most $(w_*+m)^{K_0}$, starting at the original
data if none. For these updates the largest $\lambda$ is
$O_{K_0}(\log(w_*+m))$ by \eqref{e:dual}. This includes
adjacent scales. Take $\ep_*$ small enough in terms of
$C_*,K_0$. Thus the factor $\cB$ in \eqref{e:rough_prefix} is
less than $w_*+m$ for large $r$. On every subsequent update
sum \eqref{e:updates}, choosing $K_0>2/\delta$. The result is
\begin{equation}\label{e:before_test}
          \log(2+\|f_j\|_{C^m})\le(w_*+m)^{D'}
\end{equation}
with $D'$ independent of $C_*,K_0$, since $r\le
(1+j)^{1/\theta}$. In particular this holds \emph{before}
testing the new word.

Use this estimate through $m_j$ plus a fixed number of orders
for the inputs of \eqref{e:jet_test}. Now the logarithms of
the resulting low order bounds and inverse radii are at most
$(1+A_j)P(w_*)$. In taking further fixed derivatives for the
low order estimates one can either increase $C_3$ initially
or use the unused orders of the word in the calculation of
\eqref{e:jet_error}. Each actual letter uses at most two orders.
Along a segment of labels the change of the input jets is
bounded by one more derivative times its length. Hence we
can prescribe $C_*$ first to cover all these costs and the
low order time changes. Only afterwards are the constants in
\eqref{e:rough_prefix} and $K_0$ required. For instance for
late eras use radii $\exp(-\exp(C_*\ep_* w_*))$ with a
sufficiently large $C_*$. At the change from early to late
eras use the smaller radius. The radii can decrease by at
least a factor four per era. The loss to recession within
an era is a vanishing fraction of its radius by
\eqref{e:low_frame} and \eqref{e:spectral-depth}. This leaves room
for both forward and backward cones. It proves all the
neighbourhood assertions of Proposition~\ref{p:prefix}.

Finally \eqref{e:updates} is summable even after multiplication
by the derivatives of the fractional linear maps on the
digit intervals. The limiting
angle retains every prescribed finite prefix and the strict
separation from coincident hits. It is irrational by the
existence of the entire expansion. This completes the proof.
\hfill$\square$

\subsection{Smooth dependence on position}\label{s:angle_extension}

Here the times are the recursively chosen midpoints.
For a label passing through era $i$ let $g_i=U_{i+1}-U_i$.
Write
\[
           w_i=2+i+\log r,\qquad
           \rho_i=\exp\big(-\exp(C\ep_* w_i)\big)
\]
and use instead $\rho_i=\exp(-P(w_i))$ in the early eras.
On the $\rho_i$ neighbourhood of any set of such labels
$g_i$ has a smooth extension satisfying, for each fixed $m$
and all sufficiently large $i$,
\begin{equation}\label{e:angle_tail}
                \|g_i\|_{C^m}\le \exp(-c(r2^i)^{1/2}).
\end{equation}
The bound in $C^1$ holds from $i=1$, and all constants are
uniform on families satisfying \eqref{e:prefix_input} with
the same constants and margins.

Indeed use the actual solutions with their finite words, in
the neighbourhoods of the last proof. Keeping the label in a
few times the indicated radii preserves all the geometric
branches and the bounds on actual denominators. There is no
need to retest unused polynomials. To check the variable times,
regard the time at the start of an era as one extra argument
of the formula for the next time. With the word fixed no other
earlier time is needed in \eqref{e:incident}. Fixed numbers of
time derivatives of the fields cost at most twice as many
additional spatial orders by the equations, with bounds as
in \eqref{e:rough_prefix}. At first order in the time recursion
the costs multiply once per era. This gives the claimed radii
by \eqref{e:spectral-depth}, enlarging $C$ or $P$. On intersections
the formulas agree by induction up to the first putative
change of branch, since both digit and ordering inequalities
there are strict. The solutions agree by domain of dependence.

At fixed order $m$, the cost of this composition at late
indices is at most $\exp(C_m\cB(w_i))$ with $C$ in
\eqref{e:budget} independent of $m$. Indeed \eqref{e:rough_prefix}
and the chain rule give such a bound per level, since
$r$ is bounded by a fixed power of $w_i$ there. Early levels
use the corresponding polynomial costs for fixed $m$ and
large $r$. At most $m$ factors receive positive orders
at any level in the differentiated recursion and there are
at most $i$ levels. Thus their logarithmic costs only add,
with an extra $C_m i$ absorbed by a fixed power of $w_i$. In the increment itself, terms with no time
differentiation have the small factor in \eqref{e:updates}.
Each term with a time differentiation has the corresponding
small factor in the gap, including after any fixed further
differentiations, by \eqref{e:incident} and the equations.
This proves \eqref{e:angle_tail}. The first derivatives only
need the early powers at the first indices.

One may multiply each increment by a smooth cutoff supported
in this neighbourhood and equal to one on the half
neighbourhood, with derivatives at most $C_m\rho_i^{-m}$,
by convolution. Thus $U_1$ plus the sum of extended increments
through any stage differs in $C^1$ from the original $u$ by
$o(1)$ uniformly in that stage as $r\to\infty$. It agrees
with the actual reading on the labels reaching that stage.
On any compact set of complete labels, the infinite sum gives
a smooth extension of $U$ with $\partial_x U$ bounded below
by a positive constant. This argument also gives uniform
tails in each fixed order at fixed $r$.
\section{The observations at a complete label}\label{s:observations}

So far the digit string belongs to an incident line. We now
show how a freely falling observer sees it. The calculation will
apply to causal curves ending at suitable spatial labels,
independently of the limiting direction of motion. The choice
of such curves from regular initial conditions comes later.

\subsection{The causal margin}\label{s:causal}

Use the frame speeds $D_a$ of \eqref{e:frame_fields}, in either
the triangular or Fermi frame. Their matrix, with rows indexed
by $a$, will be denoted by $D_{\rm fr}$. On each vertical segment
of a successful evolution define $G=k-(\tr k)I$. We have
\begin{equation}\label{e:coercive}
  \frac{1}{\sqrt t\,P(2+\log t)} I\le G,\qquad
      -\tr k\ge\frac{1}{\sqrt t\,P(2+\log t)},\qquad
      |k|\le \frac{P(2+\log t)}{\sqrt t}.
\end{equation}
At a swap the two changing diagonal entries of the model $k$
have constant sum and difference of magnitude $a|\tanh z|$,
with off-diagonal magnitude $a\sech z/2$ for incoming speed $a$.
The eigenvalues are therefore just the three free velocities.
At curvature, order the remaining two axes so that
\begin{equation}\label{e:taub_data}
 \begin{gathered}
    a=2u/R,\quad A=au,\quad B=a/u,\quad p=a\tanh z,\\
    k=\tfrac12\diag(-p,p-A,p-B),\qquad
    c=N\omega^1([e_2,e_3])=\pm a\sech z .
 \end{gathered}
\end{equation}
Here $z$ denotes the phase in \eqref{e:spectral-pulse}, $u$ is the
current parameter of \eqref{e:digits}, $R$ its era scale.
These formulas use the projected velocity and are accurate to
$e^{-R/P(\lambda)}$ by Proposition~\ref{p:prefix}. At curvature the
entries of $G$ are $(A+B-2p,B,A)/2$. All the estimates follow
from Lemma~\ref{l:geometry}, including the bounds on $u-1$.
They also hold on the receding boxes with the relaxed margins.

On a vertical line the first equation in \eqref{e:fermi}
gives, for $t'\ge t$,
\begin{equation}\label{e:travel}
 \|D_{\rm fr}(t')D_{\rm fr}(t)^{-1}\|_{\op}
     \le\exp\left(-\int_t^{t'}
                \frac{\dd v}{\sqrt v\,P(2+\log v)}\right).
\end{equation}
Use it on each linear combination of columns. Changing frames
at either endpoint does not affect the norm. The right hand
side has integral at most $\sqrt t\,P(2+\log t)$ in $t'$,
increasing the polynomial, by splitting at $2t$ and using
the last half of the integration interval for $t'\ge2t$.
The same bound applies to $N(t')/N(t)$.

In the physical chart the speed of a causal curve is thus
at most a common function $h_0(t)$ with
\begin{equation}\label{e:horizon}
                  \int_{t_0}^\infty h_0(t)\,\dd t\le C_0
\end{equation}
for a constant fixed before the size of the physical cube.
Indeed by \eqref{e:physical_chart} the speed at $t_0$ is
bounded by $C/r$, also for \eqref{e:prefix_input}. On a
first interval of length $c r^2$ the eigenvalue bound can
be taken $c/r$ by the initial margins. The remaining travel
costs $e^{-cr}$ times a polynomial in $r$. Use nesting for
the vertical line back to $t_0$ at each point.

For a complete label consider causal curves which stay in its
available boxes and tend in the old labels to that label.
Along them
\begin{equation}\label{e:terminal}
      |\xx(t)-\xx(\infty)|+|\dot\xx(t)|\le e^{-R/P(\lambda)}
\end{equation}
on an interval of scale $R$. This follows by integrating the
speed bound through the remaining intervals, using
\eqref{e:spectral-depth} and the growth every two eras. Here in
\eqref{e:low_frame} one can keep the factor
$e^{-R/P(\lambda)}$ from \eqref{e:slab}, since coframe
bounds cost $e^{\cB}$.
Conversely the boxes leave much more than this much room for
curves traced backwards from the centre or nearby points.
At fixed order, errors of size \eqref{e:terminal} in position
are negligible even after taking derivatives of the model
fields. For a first derivative along the curve use also the
speed estimate there.

We describe explicitly the inclusion in a single development.
In each copied patch use Lemma~\ref{l:extension}, and in the
smaller cube let $d(z)$ be physical coordinate distance to the
complement. Use the union of the open, nested domains of
evolution with
\begin{equation}\label{e:protected}
                   d(z)>2\int_{t_0}^t h_0(v)\,\dd v .
\end{equation}
The domains agree on overlaps by local uniqueness, since
each is bounded backwards by faces moving out faster than
light. A causal curve directed towards smaller $t$ cannot
leave through those faces or through \eqref{e:protected},
and reaches the initial patch. This also applies at shrinkages
between intervals, taking interior domains with overlapping
time margins. A short development of the whole regular
torus agrees on a collar of the initial patch by local
uniqueness. Extend the transverse time field from the patch by
a cutoff to a timelike field on that collar to obtain common
product coordinates with spacelike slices. The collar and
these domains form an open spacetime in the product, with the
regular torus Cauchy by the preceding curve property.
The maximal development theorem \cite{CBG,Sbierski} gives
the desired embedding. In particular the extension in the old
labels makes no change to the observers with the indicated
causal margin. We always leave several times $C_0+1$ between
the region used for launches or terminal labels and the edge
of the prescribed data.

\subsection{Counting from the two real cuts}\label{s:weyl}

\begin{proposition}\label{p:count}
On a smooth causal curve as in \eqref{e:terminal} the crossings
of \eqref{e:read} give the entire record of the limiting angle
in Proposition~\ref{p:prefix}. In the scaled metric
$\mu^2\g$ one has, throughout the intervals,
\begin{equation}\label{e:I_clock}
  \tfrac14\log|\II|=-\log(\mu N)+O(1+\log R),\qquad
                  |\II|\longrightarrow\infty .
\end{equation}
The count is unchanged by starting on the nearby regular graph
of mean curvature $-1$ inside the copied region.
\end{proposition}

\begin{proof}
Use the scaled matrix $W=(\mu N)^2\cW$ of the rescaled metric,
equivalently $N^2\cW$ before rescaling. In the triangular
orthonormal frame, Gauss gives its electric part as
\[
       (\tr k)k-k^2+\tfrac12c^2\diag(1,-1,-1)+O(e^{-R/P(\lambda)}).
\]
Indeed only the bracket $c$ in \eqref{e:taub_data} and its
mate can be significant by \eqref{e:spatial_frame}. Derivatives
by $Ne_a$ of the frame coefficients have a small speed factor.
Insert the same bracket in the connection in Codazzi. With
diagonal entries $b_i$ of $k$ at a curvature transition the
magnetic part is, up to orientation and the same error,
\[
              \tfrac c2\diag(b_2+b_3-2b_1,b_1-b_3,b_1-b_2).
\]
For example the two terms in the first curl component use
$N\gamma(\nabla_{e_2}e_3,e_1)=c/2$ and its negative with
$2,3$ interchanged. The estimates include one time derivative
along the curve by \eqref{e:terminal}. We may evaluate the
models at the terminal label.

At a swap the magnetic part is small. The electric eigenvalues
of the model are $v_i(\sum v_j-v_i)$ with differences
$(v_i-v_j)v_l$ for the remaining index $l$. In units of
$R^{-2}$ their magnitudes and gaps are bounded below by
$1/P$. Hence $\SI$ has a model value in $(0,1)$ with inverse
polynomial margins by the determinant and discriminant of
the trace-free cubic. The same margins hold at the start,
where on the physical chart we have a regular piece of the
Kasner solution up to a small error. In a fixed short collar
of this surface the error remains small by finite time
continuity. This covers also the signed interval between
the regular surface and the nearby graph.

At curvature, using $p^2+c^2=AB$ in \eqref{e:taub_data},
the model eigenvalues are
\[
  W_2=\zeta(\zeta-B)/4,\quad W_3=\zeta(\zeta-A)/4,\quad
  W_1=-W_2-W_3,\qquad \zeta=p-ic .
\]
For $c>0$ we have $\zeta/a=(e^z-i)/(e^z+i)$.
Thus, up to conjugation, with the phase $z$ of \eqref{e:spectral-pulse},
\begin{equation}\label{e:weyl_ratio}
  s=z-\log\frac{u+1}{u-1},\qquad
  m=W_3/W_2=-u(\tanh s+i\sech s),\qquad
             \SI_0=\frac{27m^2(1+m)^2}{4(1+m+m^2)^3}.
\end{equation}
\ifdefined\manuscriptcontents
The ties of moduli in \eqref{e:ties} now give, as in
Lemma~\ref{l:read},
\else
For any eigenvalue ratio $m$ put
$X_0=|m|^2$, $Y_0=|1+m|^2$, $D_0=|1+m+m^2|^2$. Then
\begin{equation}\label{e:spectral-ties}
 \begin{aligned}
   2D_0&=(X_0-Y_0)^2+(X_0-1)^2+(Y_0-1)^2,\\
   4D_0^3\Im\SI&=27\Im m\,(X_0-Y_0)(X_0-1)(Y_0-1)
                                  (X_0Y_0+X_0+Y_0).
 \end{aligned}
\end{equation}
These identities follow by expansion and apply to the exact
matrix too. For real ratios with simple nonzero eigenvalues
the index is in $(0,1)$. At a tie, after complex rescaling
the equal pair is $e^{\pm i\theta}$ and the third eigenvalue
is $-2\cos\theta$ of modulus $b$. Then
$\SI=27b^2/(4(b^2-1)^3)$. Thus the two cuts count the ties
of the larger and smaller moduli respectively.

In the model $X_0=u^2$ and $Y_0=1+u^2-2u\tanh s$ decreases
from $(u+1)^2$ to $(u-1)^2$. The resulting events are
\fi
\begin{equation}\label{e:events}
 \begin{array}{c|c|c|c}
     &\tanh s&\SI_0&\\ \hline
  \text{passage} & 1/(2u)&-27u^4/(4(u^2-1)^3)&u>1\\
  \text{ending}  & u/2&27u^2/(4(u^2-1)^3)&1<u<2 .
 \end{array}
\end{equation}
\ifdefined\manuscriptcontents
The tests bound $V(u)$ of \eqref{e:V} polynomially.
Lemma~\ref{l:read} gives unique transverse crossings
with phase errors $e^{-R/P(\lambda)}$, as changing
to phase costs only $1/a$.
\else
To check persistence let $D=2+u+(u-1)^{-1}+|u-2|^{-1}$,
polynomially bounded by the tests. One has
$|W_2|/a^2\ge(1-1/u)/4$ and $2D_0\ge(u^2-1)^2$.
The gaps in units of $|W_2|$ are $|m-1|,|2+m|,|1+2m|$,
each at least $1/D$. The exact eigenvalues therefore give
squared ratios with errors $e^{-R/P(\lambda)}$, including a phase
derivative. Indeed the simple roots and their first derivatives
are controlled by the gaps, and changing to phase costs $1/a$.
Outside $|s|\le C\log D$ the moduli have inverse power
separations for large $C$. Inside, $-Y_0'=2u\sech^2s$ and
$|\Im m|$ have inverse power lower bounds. By \eqref{e:spectral-ties}
each indicated crossing persists uniquely and transversely,
with phase error $e^{-R/P(\lambda)}$ and in the stated order.
\fi
The endpoint phases cover this range by Section~\ref{s:shifts}.
This gives every digit, since exactly the last subtraction in
each era has incident parameter below two.

Finally $\tr W^2=2W_2^2(1+m+m^2)$ at curvature, so throughout
the evolution its magnitude lies between $R^{-4}/P$ and
$P R^{-4}$. This gives \eqref{e:I_clock} by \eqref{e:travel}
and the decay of $N$, using \eqref{e:terminal} to compare
with the central label.
\end{proof}

\subsection{The metric on growing boxes}\label{s:taub_limits}

The approximation is uniform even for a sequence of incident
parameters escaping every compact subinterval of $(1,\infty)$.
This gives a spatial and temporal version of the crossing
calculation. In particular one may follow a passage and its
ending in a single system of coordinates as their separation
in phase increases.

\begin{proposition}\label{p:taub}
At a curvature transition take
$\kappa_*=(A+B)/2$, let $t_*$ have incident phase zero at
the terminal label, and put $N_*=N(t_*,\xx(t_*))$.
Use length unit $\lambda_*=\mu N_*/\kappa_*$ and time
$v=\kappa_*(t-t_*)$. For every $0<\eta<1$ set $L=R^{1-\eta}$.
There are embeddings centred on the curve for which, in
these units, the metric differs from \eqref{e:taub} by at most
$e^{-R/P(\lambda)}$ in each fixed $C^m$ norm on
\begin{equation}\label{e:large_box}
                    |v|\le L,\qquad |z^i|\le e^{8L}.
\end{equation}
The curve stays in the box over this entire time range, and
$\lambda_*\to0$. The passage and any associated ending occur
at $|v|\le C\log(j+2)$ in era $j$.
One may use the parameters $u$ from the limiting
record. In particular at $u\to1$ the limit on fixed boxes is
the member with $\beta=1$. At $u\to\infty$ it is flat, with
time and second coordinate contributing
$e^{-2v}(-\dd v^2+(\dd z^2)^2)$.
\end{proposition}

\begin{proof}
The time extent $L/\kappa_*$ is within the margins of the
transition since $\kappa_*^{-1}\le RP$. Throughout the proof
any factor $e^{C_m L}$ can be absorbed in $e^{-R/P(\lambda)}$,
increasing the polynomial. Use the axes of
\eqref{e:taub_data}, choosing the first sign to have $c>0$.
On $t=t_*$ put $U_a=Ne_a/\kappa_*$ in the triangular frame.
They and their ordinary derivatives of each fixed order in
the old labels are $O(e^{-R/P(\lambda)})$. In their own basis,
\begin{equation}\label{e:heisenberg}
           [U_2,U_3]=\beta U_1+O(e^{-R/P(\lambda)})_U,\qquad
              [U_1,U_i]=O(e^{-R/P(\lambda)})_U .
\end{equation}
Here the coefficients of the errors have the stated bound
at the centre, and after any positive number of $U$ derivatives
throughout the region in use. Indeed the coefficients are
the brackets scaled by $N/\kappa_*$ plus the lapse gradient
terms, and $a/\kappa_*=\beta$. Their old label derivatives
cost $e^{\cB}$ by Proposition~\ref{p:prefix}. Thus the same
errors hold throughout a label distance $e^{-R/P(\lambda)}$ from
the centre as in \eqref{e:terminal}, allowing enlarged
constants in the bounds.

Take successive flows of the three fields in the \emph{original}
triangular order $3,2,1$. This is an injective chart since
the first of these has strictly monotone last coordinate,
the next fixes that coordinate and has strictly monotone
second coordinate, and the last changes only the first.
Flow parameters up to $e^{20L}$ are allowed. Indeed the
label displacements are still $O(e^{-R/P(\lambda)})$, and
\eqref{e:heisenberg} holds on the entire chart. Use the
parameters indexed by the reordered axes. In case the order
is now $2,3,1$, the coordinate derivatives in directions
$2,3$ are
\[
             U_2+\beta z^3 U_1,\qquad U_3
\]
up to the errors in \eqref{e:heisenberg}. In order $3,2,1$
they are $U_2,U_3-\beta z^2U_1$. In the latter case write
the first flow parameter for axis 1 as $z^1+\beta z^2z^3$.
Both cases give the dual forms
\[
                \dd z^1+\beta z^3\dd z^2,\qquad
                \dd z^2,\qquad \dd z^3
\]
up to $O(e^{-R/P(\lambda)})$ in every fixed order on
\eqref{e:large_box}. To justify the errors on the long flows,
the coefficients of a transported vector satisfy the bracket
equation, obtained by differentiating a pushforward. Its
constant part $J$ from \eqref{e:heisenberg} satisfies $J^2=0$.
Conjugation by $I+sJ$ on a flow of parameter $s$ thus costs
only a quadratic polynomial in $s$. The integral of the
remaining coefficient is still $O(e^{-R/P(\lambda)})$. Differentiation
in earlier flow parameters gives the same conclusion by
induction using the frame derivatives in \eqref{e:heisenberg}.
Derivatives in the current parameter follow from the equation.
This also controls the quadratic change of coordinates.

Extend the chart at constant old labels. At the central time
$N/N_*=1+O(e^{-R/P(\lambda)})$ in these coordinates by the small
frame gradients. Thus the above forms are also the initial
orthonormal coframe in the new length units to the required
accuracy. The rate of the coframe in its own basis in time
$v$ has, up to $O(e^{-R/P(\lambda)})$, the diagonal
\[
   \tfrac12(-\beta\tanh(\beta v),\
             \beta\tanh(\beta v)-\beta u,\
             \beta\tanh(\beta v)-\beta/u).
\]
This follows from \eqref{e:position} and \eqref{e:taub_data}.
The off-diagonal terms have inactive factors. The parameters
and phase can be frozen at the terminal label, since all
position changes above are exponentially small in the old
coordinates. The same error estimates hold after any fixed
number of spatial and time derivatives using the equations.
The rates are bounded uniformly in $u$, and the rate for
$\log(N/N_*)$ is their sum. Integration therefore costs at
most $e^{C_m L}$ in fixed order. It gives exactly the
coefficients of \eqref{e:taub} to the stated accuracy.
Replacing the incident angle by its limit costs the same
error by \eqref{e:updates} and the derivative bounds on the
digit intervals.

In the model, causality first bounds the derivatives of
$z^2,z^3$ by $e^{2L}$ and that of $z^1$ by
$e^{2L}(1+|z^3|)$. The same bounds with an extra factor two
hold in the actual metric by the coframe estimates.
Integration from the origin keeps the curve in the box.
The chart lies inside \eqref{e:protected} at late times by
the strict margin and the label displacement bound.
The unit tends to zero by \eqref{e:travel}. In
\eqref{e:events} divide the resulting phase by $\beta$.
For $u\le3$ the test margins bound the logarithms by
$C\log(j+2)$, and for $u>3$ the passage phase is $O(1/u)$.
This proves the time assertion. The two limiting
metrics follow by taking limits in \eqref{e:taub}, the flat
case using the ordinary hyperbolic coordinates in a Minkowski
plane.
\end{proof}
\contentspart{Variations of the data and of the observers}
\section{Moving variations between regular surfaces}\label{s:transport}

To change a late observation we will prescribe a variation on
an earlier cut and return it to the regular surface. There are
two further changes of surface in the argument. We have to
pass to the actual data of mean curvature $-1$, and we want
to test for symmetries also in regions far from the observed
histories. Here we give estimates for these operations. They
concern compact, regular time intervals.

\subsection{The constraint tangent space}\label{s:regular_inverse}

Let $b=(\gamma,\kappa)$ be smooth vacuum data on a Cauchy torus,
with no global Killing initial data. Write $L_b$ for the
linearization of $(H,M)$ in \eqref{e:physical_constraints}.
At any fixed $s\in\mathbb Z$ it has a right inverse
\begin{equation}\label{e:regular_inverse}
    R_b:(H^s)^4\longrightarrow
                  H^{s+2}(\Sym^2)\oplus H^{s+1}(\Sym^2).
\end{equation}
We can take the Hilbert right inverse at that level, including
$s=-2$ where the domain of $L_b$ is $L^2\oplus H^{-1}$.
The inverse then acts at every higher level with the same shifts in
orders, with bounds uniform at each fixed level on compact
smooth families.

Use the variables in \eqref{e:adm}. The construction of
the principal inverse in Lemma~\ref{l:band} works on the whole
torus with $B_i=\partial_i\Delta^{-1}$ off the constant mode,
zero on constants. For variable metric, replace $(\tr h)I-h$
there by
\[
        V\big(\gamma^{ij}\gamma^{ab}
                  -\gamma^{ia}\gamma^{jb}\big)h_{ab}
\]
and apply the momentum construction to $\gamma^{-1}g$.
The first change is pointwise invertible by tracing. The
principal rows are inverted modulo terms gaining one derivative,
since a derivative falling on a coefficient gives that gain.
This gives $L_b E=I-Q$ with $Q$ gaining one order at every
Sobolev level, including negative levels. The change from
\eqref{e:adm} is invertible here, and the terms with one
derivative of the metric change in the momentum row already
give the gain. The range is closed of finite codimension,
and any annihilator equals its image under $Q^*$, hence is
smooth. It gives Killing initial data by the adjoint equations
of Section~\ref{s:chart}, so it vanishes. The hypothesis of
this argument holds on every Cauchy slice of our developments.
It holds on the surface of constant mean curvature by
\eqref{e:lapse_cmc} and the choice of origin, and Killing
initial data extend uniquely to Killing fields in the vacuum
development \cite{KID,BCS}.

With the fixed Sobolev inner products the map
$L\mapsto L^*(LL^*)^{-1}$ is real analytic on the surjections.
Translation conjugation of $L_b$ just translates its coefficients.
Hence the translated $R_b$ depends smoothly in operator norm
on translation, giving the higher bounds by differentiation.
For data of Gevrey order $S$ the derivatives of order $j$
of the conjugated operator at the fixed level are bounded by
$C^{j+1}(j!)^S$. This follows from \eqref{e:factorial} and the
analytic formula, again uniformly for bounded Gevrey data in
the compact family. Finally, using the inverse at $s\ge6$,
one can integrate a smooth tangent
$v$ by solving the constraints at $b+t v+R_b u$ for $u$ near
zero. The derivative in $u$ is the identity, $u'(0)=0$, and
translation of the equation gives smoothness to every order.
This proves the tangent assertion used in \eqref{e:marking}.

\subsection{A countable collection of slices}\label{s:countable}

Allow a positive prescribed density $\alpha(t,x)$ in the
harmonic time construction. To obtain the coordinates $(T,X)$
on an existing development solve
\begin{equation}\label{e:fixed_density}
   \Box_\g T=(\partial_t\log\alpha)(T,X)\,\g^{-1}(\dd T,\dd T),
                         \qquad \g^{-1}(\dd T,\dd X)=0 .
\end{equation}
Start on the surface of the original data $b$ in
\eqref{e:marking}, which can vary freely subject to the
vacuum constraints. Give $T$ initial value zero and normal derivative
$\alpha(0,x)/V$, and use the given labels. In the resulting
coordinates $\Box_\g T=-\partial_t(V/N)/(NV)$, giving
$N=V/\alpha$. Take either time direction with the corresponding
choice of normal. On a compact strip where the gradients and
coordinate maps have regularity margins on a slightly larger
strip, this construction works on a neighbourhood of the data
and density. In fact first use ordinary wave coordinate
Cauchy stability, then solve \eqref{e:fixed_density}. The first
order wave system for $T$ and the transport of $X$ are block
symmetric hyperbolic with only zero order coupling in the
unknowns $(T,\dd T,X)$ \cite{Kato,Cauchy}. Finitely many local
steps on the compact strip suffice. One may start with the
same coordinate values on the final slice and solve back.
Uniqueness gives inverse maps on data and, by the preceding
subsection, inverse differentials on the constraint kernels.

Both directions and a countable family of positive analytic
densities suffice to put a final slice through every nonempty
open set in any such maximal development. Indeed take a
smooth Cauchy temporal function with the initial surface a
level \cite{BS} and choose another level meeting the open set.
Put the latter at time one and use the induced density with
normally transported coordinates. Approximate it on a slightly
larger strip by polynomials in time and trigonometric
polynomials in space with rational coefficients, retaining
positivity. Continuity gives the result. These final slices
are still Cauchy. In a smooth orthogonal Cauchy splitting
their projection along the time lines is a local diffeomorphism
by spacelikeness, hence a covering, and has degree one by
the homotopy from the initial slice. Each is thus a graph
between two compact levels, crossed by causal curves always
in the same direction. On any compact smooth parameter family,
the open domain of each successful strip can be exhausted by
countably many compact subsets with a little extra time and
coordinate margin. The interiors of the strips, together
with the initial surface, cover the development. Indeed for
a given point off that surface take a level strictly beyond
it and approximate on the whole strip. The final surface is
then still beyond the point in the temporal splitting. The
embedding of the closed strip covers the region between its
two boundary graphs, by local invertibility in the interior
and compactness.

\subsection{Uniform orders on a regular strip}\label{s:regular_orders}

We use the following version also with a finite cutoff $M$ in
the order. The estimates are on compact regular families just
described, with uniformly bounded low orders and the indicated
quantitative higher bounds. The densities can have any fixed
Gevrey order.

\begin{lemma}\label{l:transport}
Suppose the data and the prescribed densities have bounds
\begin{equation}\label{e:regular_order}
           \|\partial^j b\|_\infty\le A^{j+1}(j!)^\sigma,
                  \qquad 0\le j\le M+c,\quad \sigma\ge1,\quad A\ge1 ,
\end{equation}
and likewise for the density, including its time derivatives.
Then the transported data through order $M$ satisfy the same
bounds with $A$ replaced by $C A^C$. The same holds for the
spacetime fields in total order, for the two directions of
\eqref{e:marking}, including extraction of $w,\psi$, and for
the graph and Gaussian coordinates used there. The statement
allows $M=\infty$. For first and second differentials one
has, in $C^m$ with $m\le M$, the bound
\begin{equation}\label{e:regular_variation}
        (CA^C)^{m+1}(m!)^{s'}
                     \prod_i\|v_i\|_{C^{m+c}}
\end{equation}
in terms of the input directions. The constants $c,s'$ are
fixed and do not depend on $M,A$. For a regular strip they
can be chosen independently of its duration and low order
bounds, with $C$ allowed to depend on these.
\end{lemma}

\begin{proof}
Write $a=\partial_t\log\alpha$. In \eqref{e:fermi} the extra
terms are $-a(D,W)$ and $-D_b a$ in the $s_b$ row, by
$\partial_t\log N=\tr k-a$. For the sum $Y_j$ of the two
order $j$ symmetric norms the growth rate on the top terms
is at most $C_0(1+j)$. As in \eqref{e:ordered_energy}, the
split terms have sum bounded by
\[
          C_0\sum_{d,h}\binom jd\,Y_h
                              \sum_{v=d}^{d+2}Y_v .
\]
Here we may include $a,\partial a$ in the factors and use
their known bounds on the terms where all derivatives fall
on a coefficient. There is no need for a factor $(j+1)^2$.
In the case of one preassigned derivative, if the smaller
factor contains it there are $\binom j{d-1}\le\binom jd$
choices, and otherwise there are $\binom jd$ choices.

Take $p_j=(j-6)_+$ and bound $Y_j$ by
\[
                 A_0 B^{p_j}(p_j!)^\sigma e^{C_1(1+j)t}.
\]
We use elapsed time in the direction of propagation.
Take $C_1>2C_0+2$, $A_0$ fixed to cover orders through
eleven, then $B=C A^C$ large to cover initial values and
known coefficients, including fixed extra differentiations.
This is possible since $j+1\le3p_j$ for $j\ge12$.
For $j\ge12$ we have $p_h+p_{d+2}\le p_j-1$ and
\begin{equation}\label{e:fact_sum}
           \sum_{d,h}\binom jd
            \left(\frac{p_{d+2}!\,p_h!}{p_j!}\right)^\sigma
                                      \le C(j+1)
\end{equation}
by \eqref{e:factorial-energy}, which allows even $d+3$.
The time exponent of the product exceeds the output exponent
by a bounded amount on the strip. The spare power of $B$
therefore gives the induction on $j$. Constants other than
the power of $A$ can depend on the strip. The argument
through order $M$ uses only a fixed number of extra orders.

For the linearized system the coefficient on a lower variation
of order $l<j$ is at most
\[
   (C A^C)^{j-l+2}((j-l+1)!)^\sigma(j+1)^{j-l+2}
\]
by placing the known background in $L^\infty$. Weight row $j$
by $(C A^C(m+2)^C)^{-j}$ up to $m$, with sufficiently large
powers depending only on $\sigma$ and the fixed shifts in
orders. Then the column sums of the lower couplings are
bounded. The top rate remains $C(1+m)$, giving
\eqref{e:regular_variation} by removal of weights, with two
further orders for embedding. The same weighted estimate
allows an integrated source. The second variation uses
products of two first variations with at most one derivative.
Taking the first variation bounds three orders higher suffices,
with a fixed increase in $s'$.

For mixed derivatives, after increasing the spatial constant
use the pointwise majorant
\begin{equation}\label{e:mixed_regular}
       |\partial_t^i\partial_x^\beta(D,W)|
         \le C B^n L^i (n!)^\sigma/(n+1)^2,\qquad n=i+|\beta|.
\end{equation}
First take $i=0$. Induct on $i$ in the equations, distributing
$n-1$ derivatives. For terms with one derivative present,
the combination at orders $d,n-d$ has at most $\binom nd$
choices. Use the factorials and
$\sum_{d=0}^n(d+1)^{-2}(n-d+1)^{-2}\le C(n+1)^{-2}$.
The time power on the right has one less $L$, so we can
choose $L$ large. Known coefficients obey the same majorant
with $B\le CA^C$. For a variation use its input norm through
$m+c$ to normalize it, also normalizing the second variation
by the product of the two norms. The combined systems are of
the same quadratic form for this induction with a fixed
larger factorial exponent. At bounded orders the leading
constant can be fixed by using the low order bounds separately.
Algebraic recovery of the metric and second form on these
regular intervals is analytic with fixed margins.

It remains to explain the changes of coordinates and slice.
For any implicit equation in fixed Banach spaces, suppose the
linearized inverse is bounded and derivatives of total order
$j$ of its defining function are bounded as in
\eqref{e:regular_order}. Then the solution satisfies the same
type of estimate with $A$ replaced by $C A^C$. Indeed after
division by $(j!)^\sigma$ use \eqref{e:factorial} in the
ordinary implicit series. In each term a vertex of degree
one must use an input differentiation, since the unknown
linear part has been inverted. The other vertices have at
least two descendants. Thus the sum of the degrees and
the number of factors are $O(j+1)$. Equivalently the
normalized coefficients are bounded by a convergent analytic
implicit series after scaling the variables by fixed powers
of $A^{-1}$. This proof uses no orders above $j$. One or
two additional input differentials use the same rule with
the estimates for the directions and a fixed larger exponent
when necessary.

In the graph equation for $T=-1$ use the spatial translation
of the spacetime coefficients as parameter in
$H^{l+2}\to H^l$, $l\ge6$ fixed. The translated solution
is the translated graph. The function is analytic in the
values of the metric and its first derivatives at the graph
and in the graph derivatives through order two, on a uniform
spacelike neighbourhood. Total order $j$ differentiations
of evaluation, for instance of $g(f(x),x+a)$, use at most
$j+l$ ordinary derivatives of $g$ to estimate the $H^l$
norm. They obey the required bounds by
\eqref{e:mixed_regular} and the product rule. The inverse
has a low order bound by \eqref{e:lapse_cmc}. This proves
the assertion for the graph. Normal geodesics and intersection
with the other slice obey the same estimates. Use their
integral equations on a unit interval rescaled by the signed
proper time, with initial point and time as parameters.
The linear path inverse is bounded by the integral inequality
for the first variation, and the intersection is transverse.
Spatial inversion of the projection has a bounded first
inverse. Finally apply the same argument by translation to
the harmonic marking equation, the choice of origin and
\eqref{e:chart}, using analyticity of the conjugated
operators there. The finite number of algebraic operations,
compositions and fixed differentiations at the slices only
changes the fixed constants. This proves the lemma.
\end{proof}

We shall use two consequences with different choices of $A$.
For the original family $b_\lambda$ the eight functions
\begin{equation}\label{e:eight}
                  \mathfrak u=(w,\psi-\id,f)
\end{equation}
have uniform Gevrey bounds of order two. For finite cutoffs
we can start instead with $\log A=C(1+M^\beta)$,
$0<\beta\le\beta_0$ with $\beta_0$ fixed. Each of the finitely many regular operations
then costs at most $C(1+M^\beta+\log(M+2))$ per order in
the logarithm, also for the first two variations in
\eqref{e:regular_variation}. In particular this remains linear
in $1+M^\beta$, independently of how small $\beta$ is.

\subsection{A variation with much shorter wavelength}\label{s:regular_frequency}

We record a refinement for use with smooth data beyond the
Gevrey classes. Suppose $p\to\infty$, $\log F\asymp p$,
$M=\lceil p^2\rceil$. Assume the regular bounds
\eqref{e:regular_order} with $\log A=o(p)$ through $2M$
and a compact regular family as before. Thus all the
backgrounds used in the proof have bounds $e^{o(p)(j+1)}$
through $M$ with any fixed number of extra orders, uniformly
in $j$. Each fixed order also has a uniform bound.

\begin{lemma}\label{l:short_wave}
Suppose a variation has bounds $D F^j$ in $C^j$ through $M+c$.
In the first differentials of Lemma~\ref{l:transport}, and
in applying \eqref{e:regular_inverse} at a fixed level,
the outputs have bounds
\begin{equation}\label{e:regular_frequency}
                  D F^c (C p^{C_0}F)^j,\qquad 0\le j\le M.
\end{equation}
The constant $C_0$ is independent of the regular strip and
of the rate in $o(p)$. One can increase the fixed number $c$
of spare orders and the fixed power of $F$ for finite
additional differentiations.
\end{lemma}

\begin{proof}
A product with a background coefficient has the asserted
bound, by summing the product rule with weights $F^{-j}$.
Indeed a positive number $i$ of derivatives on the background
gives the summable factors $(2Me^{o(p)}/F)^i$. This proof
works also with the bounds on translated linear operators
in fixed Sobolev spaces. Their conjugates obey the same
background estimates by the analytic inverse formula, including
for $R_b$ in \eqref{e:regular_inverse}. Returning from
translated to ordinary derivatives costs fixed extra orders
for embedding.

For linearized regular evolution sum the symmetric energies
with these weights. The lower couplings in the proof of
Lemma~\ref{l:transport} are bounded by $e^{o(p)(j-i)}$
in column $i<j$, so the normalized column sums are bounded.
For a bound through order $j$, sum only through $j$.
The top rate gives $e^{C(j+1)}$ on the strip, and conversion
and embedding use fixed extra orders. For mixed derivatives
apply the equations inductively in the number of time
derivatives. For total order $j$ use the same majorant
with an extra factor $C_1$ per time derivative. The terms
with all derivatives on the differentiated variation use
one fewer time derivative and bounded undifferentiated
coefficients. All lower terms sum by the same geometric
bound. This proves the estimate for the spacetime
variation in fixed coordinates.

In composing this variation with a background map, a term
of order $j$ with $i$ derivatives on the variation uses
bounded first derivatives of the map. The factors of
orders at least two have total order at most $2(j-i)$.
Their cost $e^{o(p)(j-i)}$ is covered by $F^{j-i}$.
The number of terms including coefficients is at most
$(C j)^{Cj}$, allowed in \eqref{e:regular_frequency}.
The other term in a linearized composition is just a
product with a background derivative. Apply this rule to
the graph equation. Its linearized inverse, conjugated
by translations, again has background bounds, by inversion
at the fixed level and the bounds on coefficients at the
graph. This also treats harmonic coordinates. For the normal
geodesics compose the varied connection with the background
paths. The linear path inverse depends analytically on the
matrix of coefficients along the paths in the continuous
norm, so its derivatives in the path parameters satisfy
the background bounds by the same implicit series as before.
Transverse intersection and inversion of the spatial
projection use only products and compositions in the first
variation. This proves \eqref{e:regular_frequency}.
\end{proof}
\section{Preparing a large set of normal launches}\label{s:prepare}

A canonical family of observers starts at rest on the surface
of mean curvature $-1$. To count them one has to compare
initial and final positions. The phase flow preserves volume
in six dimensions, whereas these observers occupy a graph
of dimension three. We first select the exterior variations
in Section~\ref{s:exterior} so that up to a late regular time
the position map on most of the graph is close to the identity
in Lipschitz norm. The remaining displacement will have an
even smaller derivative after removing a few directions of
momentum.

\subsection{Arithmetic on the physical region}\label{s:select_region}

In each cell leave fixed margins as in \eqref{e:protected}
and Lemma~\ref{l:extension}. Take an inner cube $V$ for
terminal labels and a slightly smaller one for launches,
with enough space between for the travel in
\eqref{e:horizon}. Use translated, possibly reflected physical
coordinates so the label map in each is $Y_o$ of
Lemma~\ref{l:physical}. We use the same notation $V$ in
each, distinct from the volume factor in \eqref{e:triangular}.
All fixed widths can be chosen before taking $L_{\rm box}$
so large that the relative loss from these margins is as
small as desired. We use the letter $\epsilon$ for a small
loss allowance, to be taken sufficiently small in terms of
$\ep$ in Theorem~\ref{t:spectral-main}. All relative label volumes in
$V$ here are in flat physical coordinates.

Choose the arithmetic and preparation tests of
Section~\ref{s:tests} with extra strict margins and loss
$O(\epsilon)$ in the original box. This uses
$\partial_x u>1/2$. On the retained labels we can evolve
$\state_*$ through $j_0$. The same early estimates hold
within $e^{-c' r}$ of these labels for any fixed $c'>0$
and $r$ large. Indeed the logarithms of the inverse widths
and costs for the early tests were taken smaller than
$r^{1/3}$ in Section~\ref{s:prefix_proof}.
Use now just the first
\[
                       j_\sharp=\lceil C_\sharp\log r\rceil
\]
eras, with $C_\sharp$ large enough that $R_{j_\sharp}\ge r^9$.
For the analytic patch extend its reading $U_{j_\sharp}$
to the whole box by Section~\ref{s:angle_extension}. The
extension is still strictly increasing in $x$ with derivative
bounded below. Impose also the strict arithmetic tests for
this angle at every index, losing another $O(\epsilon)$.
Call the resulting set $K_*$.

There is a common centre $o$ such that, in each cell,
\begin{equation}\label{e:cell_choice}
                    |V\setminus Y_o^{-1}(K_*)|\le C\epsilon |V|.
\end{equation}
Indeed for each $z\in V$ the map $o\mapsto Y_o(z)$ has
derivative uniformly close to the identity. Average on a
fixed interior box of possible centres and integrate in $z$.
The old label diameter even of the larger physical patch is
$O(e^{-cr})$. Consequently the entire patch has the early
margins through $j_0$, and shares the early word. Use this
choice from now on, together with the eight copies.

For the inputs below we can prescribe, with $D_*>6$ as
large as needed,
\begin{equation}\label{e:micro}
         \|\state_{\rm in}-\state_*\|_{C^{\lfloor r^{\theta_0}\rfloor}}
                                  \le e^{-r^{D_*}} .
\end{equation}
The old label extension in Lemma~\ref{l:extension} will be
understood. We require \eqref{e:prefix_input} with the chosen
$P_0$. Then on $K_*$ the arithmetic tests are assured as
long as the readings are defined through $\lceil r^2\rceil$
eras. Indeed through $j_\sharp$ the difference in the readings
is at most $e^{-r^{D_*}/2}$ for $D_*$ sufficiently large,
by Proposition~\ref{p:transfer} and the cut formulas. This
comparison holds even in orders $O((j_0+6)^3)$ of the
incident fields at the cuts. The costs have logarithms
$P(r)$ independent of $D_*$, and all required input orders
fit in \eqref{e:micro} by the choice of $\theta$. For different
cut times use the same interior gap and the time derivatives
there. After $j_\sharp$ the sum of \eqref{e:updates} is at
most $e^{-r^6}$ at order zero and in the same orders through
$j_0$, by \eqref{e:spectral-depth} and the early and late bounds.
The deviation from the angle at $j_\sharp$ thus preserves
the required margins through $\lceil r^2\rceil+4$ by the
fractional linear derivative bound $\exp(O(r^2\log r))$.

For $j>r^2$ the fraction lost to a new arithmetic test, among
labels still reaching that test and measured relative to $V$,
is at most
\begin{equation}\label{e:arithmetic_tail}
                         C j^{-2}+C e^{Cr-cj}.
\end{equation}
Use the extension of the current angle with a uniform upper
and lower derivative in $x$. Intersect $Y_o(V)$ with each
line in this direction and apply \eqref{e:local_arith}
on each component interval in angle. The first term is
bounded in proportion to its length. For the endpoint errors,
the integral of the number of components over transverse
positions is bounded by the boundary area by projection,
ignoring a null set of lines. This area and the inverse
volume are bounded by $e^{Cr}$ by Lemma~\ref{l:physical}.
The Jacobian is constant up to a relative $o(1)$. This proves
\eqref{e:arithmetic_tail}. Thus the total arithmetic losses
can be made arbitrarily small, with summable tails uniform
over the inputs. When needed we simply discard all the
labels in \eqref{e:cell_choice} outside $K_*$.

\subsection{Geodesics in the first part of the evolution}
\label{s:early_geo}

Put $t_a=r^4$. The evolution up to $t_a$ is within the
first $C\log r$ eras by \eqref{e:spectral-depth}. On the required
physical regions the solution exists throughout by the
early margins. Write
\[
    \widetilde N=\mu N,\qquad
    \widetilde D=D_{\rm fr}(D_zY_o)^{-t},\qquad
    H(t,z,p)=|U|,\qquad U=(m\widetilde N,\widetilde Dp).
\]
Here $m=1$ or $0$ is mass, $p$ a column of spatial covector
components and $H$ the geodesic Hamiltonian in time $t$,
obtained from the mass shell. The spatial labels $z$ use
the coordinates of $b$. Use $m=1$ for the normal graph
\eqref{e:tilt}. Quantities are evaluated at $Y_o(z)$ as
necessary.

We record the derivative bounds used below. Work in the
Fermi frame initialized at $t_0$. Set $s=\omega_0(t-t_0)$
with $\omega_0$ the negative trace of the central free
velocity, comparable to $1/r$. For fixed $C_4$ we have
\begin{align}
  \widetilde N+\|\widetilde D\|&\le
               C\omega_0 e^{-c\min(s,r)},\qquad
  |\partial_z^j(\widetilde N,\widetilde D)|
                         \le e^{-cr}\quad (j=1,2),\label{e:short_speed}\\
  \omega_0^{-1}(\widetilde N,\widetilde D)
       &=\big(e^{-s},\diag(e^{-(1-p_i^*)s})\big)+O(e^{-cr}),
                                 \quad s\le C_4\log r ,\label{e:kas_early}
\end{align}
where $p_i^*=-k_i$ in the notation of \eqref{e:spectral-strip}, with
$p_1^*<p_2^*<p_3^*<1$ by the first line.
Indeed the undifferentiated estimate follows from the proof
of \eqref{e:horizon}. In old labels $k$ in the Fermi frame
has fixed order derivatives bounded by $e^{P(\log r)}$
using the early estimates and the orthogonal rotation on
this finite prefix. The use of a single Fermi frame costs
only a product of such rotations. Differentiating in physical
coordinates brings at least one exponentially small factor
from $Y_o$. Now differentiate the equations
$\partial_t\widetilde D=-G\widetilde D$ and
$\partial_t\log\widetilde N=\tr k$ twice, using the contraction
and \eqref{e:physical_chart} at the initial time. This proves
\eqref{e:short_speed}. For \eqref{e:kas_early} we are entirely
in the first deep gap with exponentially small rate errors
by \eqref{e:ham}, \eqref{e:position} and the initial margins.
The reciprocal of $\widetilde N$ and the inverse of
$\widetilde D$ cost at most $e^{P(r)}$ on $[t_0,t_a]$ by
integration of the same equations.

On bounded momentum regions
$|\dot p|=|H_z|\le e^{-cr}$, with the extra factor $|p|$
in the massless case. Thus all the bounded momenta in use
stay bounded, and when necessary stay away from zero.
All chosen position margins include the entire travel.
In particular for initial $|p|\le C\delta$ in the massive
case, displacement up to $t_a$ is as small as desired for
small $\delta$, then large $r$. Use the lapse bound from
\eqref{e:kas_early} on bounded $s$, then integrate
\eqref{e:short_speed} on the tail.

\subsection{A comparison of two trajectories}\label{s:shear}

For $m=1$ write $\Upsilon(y)=(z_a,p_a)$ for the phase point
at $t_a$ starting on $b$ at $(y,p_b(y))$, with $p_b=-\dd f$
as in \eqref{e:marking}. For each era $i$ and each affine
piece there let $B_3^\pm$ be the third column of the inverse
coframe on either side of a reflection, using the field read
at the start of that era. Use the unprojected field, applying
\eqref{e:spectral-reflection} within the era. Define the corresponding
vectors in the physical coordinates by
\begin{equation}\label{e:third}
       b_3^\pm(Z)=(D_zY_o(Z))^{-1}B_3^\pm(Y_o(Z)).
\end{equation}
We use $Z$ also for a terminal position when no confusion
with the curvature root can arise. These vectors have norm
at least one since the third component in old coordinates
is one and $\|D_zY_o\|<1$.

\begin{lemma}\label{l:launch}
Fix any small $d_0>0$. Choose $\delta$ sufficiently small and
then $r$ large. There is a choice of the three exterior
amplitudes and a compact set of initial $y$ in the launch
cubes losing at most $O(\epsilon)$ of their total volume,
with the following properties. They persist for all the data
in \eqref{e:micro} also sufficiently close to $b_\lambda$
on the torus, as quantified below.
\begin{enumerate}
\item Along the retained trajectories the integral of the
norm of the phase Hessian of $H$ is bounded independently
of $r$. Displacement through $t_a$ is less than $d_0$.
For $y$ retained and $y'$ anywhere in the same launch cube,
writing $\Delta$ for the difference, we have
\begin{equation}\label{e:two_point}
      \sup_{t_0\le t\le t_a}|\Delta z(t)-\Delta y|
                           \le|\Delta y|/8,\qquad
      \sup|\Delta p(t)|\le C|\Delta y|.
\end{equation}
\item For all the vectors \eqref{e:third} through $j_0$,
\begin{equation}\label{e:initial_pairing}
             |p_a\cdot b_3^\pm(z_a)|>4r^{-1}(1+i)^{-4}
                         \qquad (i\le j_0).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
First use $b_\lambda$. Until $t_a$ the interior evolution used
here is independent of $\lambda$. This permits us to use the
density \eqref{e:tilt_density} at any time, by preservation
of phase volume. In a fixed convex position and momentum box
containing the trajectories under consideration, put
\[
     A_i=\|\partial_i U\|^2/H\quad(i=z,p),\qquad
     M=\sup\|\nabla^2_{(z,p)}U\|,\qquad d=\|\widetilde D\|_{\op}.
\]
By \eqref{e:short_speed}
$M\le e^{-cr}$. We first show that after a prescribed small
loss in the joint $(y,\lambda)$ measure one has
\begin{equation}\label{e:integrated_shear}
       \int A_z\,\dd t=o_r(1),\qquad
       \delta\int A_p\,\dd t\le\epsilon_1 ,
\end{equation}
where $\epsilon_1>0$ can be set arbitrarily small before
choosing $\delta$. The $o_r(1)$ is for fixed $\delta$.

At fixed time, integrating first along a top right singular
direction of $\widetilde D$ gives
\[
     \int_{|p|\le C\delta} \frac{\dd p}{H}
           \le C\delta^2 d^{-1}
                          (1+\log^+(\delta d/\widetilde N)).
\]
The lapse part of $A_z$ is at most
$|\partial_z\widetilde N|^2/\widetilde N$. For an entry $v$
of $\widetilde D$ use $d^{-1}\le 2/(|v|+\delta_r)$ with
$\delta_r=e^{-P(r)}$ smaller than both $d$ and $\widetilde N$.
Along each position line integrate by parts with
$\operatorname{sgn}(v)\log(1+|v|/\delta_r)$ to get
\[
  \int\frac{|\partial v|^2}{|v|+\delta_r}
       \le \log(1+\|v\|_\infty/\delta_r)
             \left(2\|\partial v\|_\infty+\int|\partial^2v|\right).
\]
Use the same bound for the lapse. All logarithms cost only
$P(r)$, so \eqref{e:short_speed} proves the first estimate
in \eqref{e:integrated_shear} in mean, with exponential decay.
For $A_p$ the phase integral is bounded by
$C_\delta P(r)\sup_z d$. On $s>C_4\log r$ the time integral
of this bound tends to zero for $C_4$ large.

On the rest of the strip first discard $|(p_b)_3|<\delta'\delta$,
with $\delta'$ small by \eqref{e:tilt_density}. By
\eqref{e:kas_early} and the small momentum drift,
\[
       \delta A_p/\omega_0
                 \le C(\delta')^{-1} e^{-(1-p_3^*)s}.
\]
On a fixed bounded $s$ interval it is also $O_s(\delta)$
by the lapse. Integrate, taking $\delta$ small and then $r$
large. This proves \eqref{e:integrated_shear} by Markov's
inequality. In particular $\int\|\partial^2 H\|\,\dd t$ is
bounded since $\|\partial^2 H\|\le C(A_z+A_p+M)$.

These integrals on \emph{one} trajectory suffice for comparison
with every other trajectory in the same graph. Indeed set
$w=(z,p)$. Using $\big|U'/|U'|-U/|U|\big|\le
\min(2,2|U'-U|/|U|)$ and Taylor expansion of $U$ at the retained
trajectory gives
\begin{equation}\label{e:one_sided}
 |\Delta H_i|\le
      C\sum_{j=z,p}\sqrt{A_i A_j}\,|\Delta w_j|
                   +C(M+\sqrt{A_i M})|\Delta w|.
\end{equation}
For the second order remainder use
$\min(2,M|\Delta w|^2/H)\le C\sqrt{M/H}|\Delta w|$.
Thus no inverse energy on the intervening line is required.
By Cauchy--Schwarz the time integrals of all coefficients
except that of $A_p$ tend to zero. Put $B=\sup|\Delta w|$.
Integrating $\dot p=-H_z$ gives
$\sup|\Delta p|\le C\delta|\Delta y|+o_r(1)B$ by
\eqref{e:tilt_density}. Then $\dot z=H_p$ gives
$\sup|\Delta z-\Delta y|\le C\epsilon_1|\Delta y|+o_r(1)B$.
Take $\epsilon_1$ small and absorb. We can use $1/16$ in
place of $1/8$ in \eqref{e:two_point}. The derivative at the
retained point satisfies the corresponding bounds.

At time $t_a$ the vectors \eqref{e:third} at a fixed position
are independent of the amplitudes. The phase density bound
and their lower length bound give a loss at most
\[
              C_\delta r^{-1}\sum_{i\ge1}(1+i)^{-2}
\]
for imposing \eqref{e:initial_pairing} with $8$ in place of $4$.
Indeed each strip of momenta costs its width times $C\delta^2$,
and there are at most $C(1+i)^2$ vectors per era. Average the
total losses over all eight cells and fix one $\lambda$.
Inner regularity gives the compact set, with room in all
the finite conditions.

Finally suppose in addition to \eqref{e:micro} that
\begin{equation}\label{e:global_micro}
      \|b-b_\lambda\|_{C^{\lfloor r^{\theta_0}\rfloor}}
                                      \le e^{-r^{D_*}} .
\end{equation}
All these conclusions persist for sufficiently large fixed
$D_*$. In fact the first three derivatives of the Hamiltonian
in the early strip and the cost of changing the field in
these derivatives are at most $e^{P(r)}$ by
Proposition~\ref{p:transfer}, the coordinate bounds and the
lower bound on the lapse. The same is true for the variation
of $p_b$ by Lemma~\ref{l:transport}. The phase propagator along
a retained trajectory is bounded by \eqref{e:integrated_shear}.
Work first in a tube of radius $e^{-P_1(r)}$ so small that
the integrated change of the linearized coefficients is less
than one by the third derivative bound. The variation of
constants estimate then keeps the new trajectory and its first
derivative within $e^{-r^{D_*}/2}$ of the old ones, taking
$D_*$ after $P_1$. The same comparison for the integrals
in \eqref{e:integrated_shear} permits \eqref{e:one_sided}
to be applied on the new graph.

The early incident fields through $j_\sharp$ have the comparison
already proved after \eqref{e:micro}. For the rest up to $j_0$
their differences are bounded by $e^{-r^5}$ at the orders of
the finite words by summing the two tails of \eqref{e:updates}.
Computing the early vectors at the same position then gives
errors smaller than $e^{-r^3}$. Their first spatial derivatives
are bounded by $\exp(Cr+r^{1/3})$, by \eqref{e:physical_chart}
and the early substitution bounds. This proves persistence of
\eqref{e:initial_pairing} also at the displaced positions.
\end{proof}
\section{The final position and momentum}\label{s:endpoint}

We have an angle field on labels where all successive tests
succeed. For the geodesics to reach such labels we must handle
the derivatives of the square root in $H$. The last axis of the
triangular frame singles out the dangerous directions in the
momentum space. There is a simple test on the terminal momentum
that uses only the two affine pieces of each reflection.

\subsection{A flow with a smooth endpoint}\label{s:auxiliary}

Let $K$ be any compact set of complete labels in $V$, here in
physical coordinates. For $t\ge t_a$ write
\begin{equation}\label{e:geodesic_ratio}
 \begin{split}
   d_3&=N e^{-\ell_3}=e^{\ell_1+\ell_2}/\alpha,\\
   \frac{H}{d_3}
    &=\left|\left(m\mu e^{\ell_3},\
         \diag(e^{X+Y},e^X,1)\,C^{-t}(D_zY_o)^{-t}p\right)\right|.
 \end{split}
\end{equation}
We are using the triangular frame at the current time.
Take a smooth function $\chi$ on the positive half-line
vanishing up to one and equal to one from two onwards. Use
the auxiliary Hamiltonian
\begin{equation}\label{e:cut_ham}
                       H\chi(e^{t^{1/10}}H/d_3).
\end{equation}
Set it to zero at vanishing $H$. Cut off also outside a
large fixed momentum ball, equal to one with room on all the
momentum regions needed. On each unit interval $n\le t<n+1$
use a spatial cutoff equal to one within $e^{-n^{1/12}}$
of $K$ in physical coordinates, zero beyond three times that
distance. One obtains derivative bounds $C_j e^{C_j n^{1/12}}$
by convolution. Use successive time intervals separately.
The same construction is available at a single label and
up to a finite time in any successful prefix.

For every fixed order of phase derivatives, the Hamiltonian
so extended by zero and the time integral of its supremum
from $t$ onwards are bounded by
\begin{equation}\label{e:flow_tail}
                                 O(e^{-t^{2/5}}).
\end{equation}
This holds from $t_a$ in any preassigned fixed number of
orders for large $r$, and in each fixed order for sufficiently
late $t$ at fixed $r$. Indeed the work cubes have radii at least
$\exp(-\cB(2+\log t))$. They contain the images of
the cutoff neighbourhoods for large $r$, since $\|D_zY_o\|<1$.
The supports stay in the physical region with room to spare. By Lemma~\ref{l:geometry} and
\eqref{e:slab}, both $e^{\ell_3}$ and $d_3$ are bounded by
$\exp(-\sqrt t/P(2+\log t))$. In differentiating
\eqref{e:geodesic_ratio}, the other factors and derivatives
of logarithmic lengths cost at most
\[
              \exp\big(C_j(r+\cB(2+\log t))\big).
\]
Indeed at fixed orders use the model bounds and
Proposition~\ref{p:prefix}. The root exponentials have
bounded positive overshoot on this scale of estimates.
Early estimates are polynomial in $\log t$ for the logarithmic
costs on the first part, and the old label derivative costs
in the late part absorb fixed powers of $r$.
The extra $C_jr$ pays for fixed coordinate changes including
$\mu$. Where divisions occur the ratio is at least
$e^{-t^{1/10}}$. These costs are absorbed by $d_3$, proving
\eqref{e:flow_tail} with room to spare. All cutoffs are
within regions of common vacuum evolution for the points
where they are used.

The resulting flow from $t_a$ to infinity is a smooth
symplectic diffeomorphism. Indeed all phase derivatives
converge by the variational equations, and the map differs
from the identity by $O(e^{-t_a^{2/5}})$ in $C^2$.
The same applies to every tail starting at $t\ge t_a$.
A trajectory traced back from $(Z,p)$, $Z\in K$ and $p$
in the inner momentum ball, thus stays where the spatial
and outer momentum cutoffs equal one. Its values and
derivatives there agree with those computed using the
single label $Z$. A finite final time with position $Z$
has the same property. In particular spatial differentiation
at that label requires no differentiation of the chosen set
$K$.

\subsection{Testing the last direction}\label{s:last_direction}

Write $p^\infty$ for the terminal momentum. The test is
\begin{equation}\label{e:normal_test}
     |p^\infty\cdot b_3^\pm(Z)|>a_i,\qquad
            a_i=r^{-2}\exp(-\exp(2\ep_* i))
\end{equation}
for both affine pieces at every reflection in era $i$ meeting
$[t_a,\infty)$. We can also impose it at all earlier reflections.
Under this test the auxiliary trajectory is a genuine
geodesic.

To see this, the roots $Y,Z$ preserve $B_3$ in the single
transition. At $X$ it changes to
\[
   B_3^- -J_+ F B_2,\qquad F=\frac{e^{2z}}{1+e^{2z}},\qquad
           |J_+|\min(F,1-F)\le |J_+|\sqrt{F(1-F)}=e^{X(\ell')},
\]
with phase $z$ as in \eqref{e:spectral-pulse}. The sum of the absolute
values of the last two components in \eqref{e:geodesic_ratio}
for the model at $Z,p^\infty$ therefore dominates the pairing
at one endpoint. Position, momentum and field errors in this
comparison are at most $e^{-t^{1/3}}$, by
\eqref{e:flow_tail} and the model errors. Since
$t\ge r^4$ and $t\ge c r^2 4^i/P(2+\log t)$,
$e^{-t^{1/10}}=o(a_i)$ uniformly. In particular
\begin{equation}\label{e:real_hamiltonian}
                       H/d_3\ge a_i/2
\end{equation}
and the remaining cutoff is identically one near the
trajectory. This proves the assertion. It then obeys the
sharper speed estimate \eqref{e:terminal}.

For unit mass and light the increments of proper time and
affine parameter, respectively, are
\begin{equation}\label{e:proper}
                         \frac{\widetilde N^2}{H}\,\dd t
\end{equation}
with the affine normalization given by the covector.
This follows from the time component of the mass shell
equations. The integral is finite by
\eqref{e:real_hamiltonian} and
$\widetilde N^2/d_3=\widetilde N\mu e^{\ell_3}$.
By Proposition~\ref{p:count} there is no regular endpoint,
and Proposition~\ref{p:taub} applies.

\subsection{The six-dimensional populations}\label{s:phase_volume}

For arbitrary momenta in the stated finite list of annuli,
only the losses of terminal positions and a negligible additional
volume are needed. More precisely suppose $K$ takes all but
$O(\epsilon)$ of $V$. In physical cotangent coordinates on
$b$ take slightly trimmed annuli avoiding zero and a large
interior position cube. The losses in their Liouville volumes
relative to the original annuli can be made $O(\epsilon)$,
uniformly in the data by the initial closeness to the constant
slices. Flow to $t_a$, then by the auxiliary flow to the end,
for mass one and zero separately. Positions remain within
$V$ and momenta within a fixed ball, by the margins in
\eqref{e:horizon} and the early estimates. The maps preserve
$\dd z\,\dd p$. Thus failure of $Z\in K$ costs at most
$C\epsilon$ in relative measure. For each remaining position
the volume of momenta failing \eqref{e:normal_test} is at most
\[
                    C\sum_{i\ge1}(i+1)^2 a_i=O(r^{-2})
\]
by the length bound on \eqref{e:third}. The constants may
depend on the prescribed annuli. We can restrict to
typical angles with no further loss by the submersion
property and Gauss ergodicity.

Finally transfer the initial covectors to the surface of
mean curvature $-1$. The intersection map between the two
cotangent bundles preserves the canonical symplectic forms.
Indeed on the mass shell the Hamilton field generating the
change of intersection lies in the kernel of the restricted
symplectic form, so varying the intersection time adds
nothing to its pullback. On each section that form is the
canonical one. For sufficiently small tilt and sufficiently
large $r$ the transferred annuli lie in the desired annuli
by the strict trim and finite time continuity. The total
volumes on the two sections differ by a relative
$O(\epsilon)$ after these choices.

\subsection{Endpoint equations for normal launches}\label{s:normal_endpoint}

\ifdefined\manuscriptcontents
Take $Y$ from
\else
Let $Y$ be the compact set of
\fi
Lemma~\ref{l:launch}. Flow
$\Upsilon(y)$ from $t_a$ by the same auxiliary Hamiltonian
to infinity and denote the resulting position by $Z(y)$.
By \eqref{e:two_point} and \eqref{e:flow_tail}, for $y\in Y$
one has
\begin{equation}\label{e:normal_lipschitz}
   |Z(y')-Z(y)-(y'-y)|\le |y'-y|/4
\end{equation}
throughout the same launch cube, and the corresponding
derivative estimate at $y$. Thus the position map is injective
on $Y$ and the loss for $Z\notin K$ is bounded by a constant
times the loss in the terminal positions. For $Z\in K$,
\eqref{e:initial_pairing} implies \eqref{e:normal_test} with
room through $j_0$. Indeed $\Upsilon(y)$ differs from
$(Z,p^\infty)$ by at most $C e^{-r^{8/5}}$, and the factors
in \eqref{e:third} and their first derivatives on this
early word cost at most $e^{Cr+r^{1/3}}$. To obtain the
normal conclusion it remains to bound the terminal volume
of the \emph{first} failures of \eqref{e:normal_test} after
$j_0$.

Here is the form of these tests we will use. For a fixed
terminal position $Z$, let $P_i(Z,p)$ be the phase point at
$t_a$ given by the inverse auxiliary flow from $(Z,p)$ at
time $t_i\ge t_a$, also allowing $i=\infty$. In finite
calculations we use fixed integer times in the gaps. Keep
the spatial cutoff centred on the single terminal position.
Solve the six equations in $(y,p)$
\begin{equation}\label{e:endpoint}
                    \Upsilon(y)-P_i(Z,p)=0 .
\end{equation}
Write the solutions as $(y_i,p^i)$, suppressing the data
and the terminal position. At a retained solution for
$i=\infty$ the differential in $(y,p)$ has a bounded inverse
independent of large $r$. Indeed multiplication by the
forward auxiliary differential gives a block triangular
matrix with diagonal blocks $D_y Z,-I$. The other block
is bounded by Lemma~\ref{l:launch} and \eqref{e:flow_tail}.
The same holds on the finite branch for all sufficiently
late cuts. More explicitly, the maps $P_i$ differ in $C^2$
from $P_\infty$ by $O(e^{-t_i^{2/5}})$ near the terminal
phase point if the same cutoffs are used through $t_i$.
The map $\Upsilon$ has a second derivative bound $e^{P(r)}$
within radius $e^{-P(r)}$, by the tube argument in
Lemma~\ref{l:launch}. Consequently if $t_i^{2/5}$ dominates
a sufficiently large fixed polynomial of $r$, local inversion
gives
\begin{equation}\label{e:endpoint_tail}
        |y_i-y_\infty|+|p^i-p^\infty|\le C e^{-t_i^{2/5}} .
\end{equation}
All such finite branches have $|D_y Z_i-I|\le1/2$, where
$Z_i$ denotes forward position at that time. The needed
spatial derivatives may use a common cutoff for any compact
set of successful labels. Indeed the backwards calculation
at each such label is independent of that choice.

In what follows we call a position \emph{retained through}
a given era if all the preceding required tests and the
tests of that era hold. For failures among normals we use
only solutions of \eqref{e:endpoint} at infinity with
$y\in Y$, taking the first failure of the momentum test
on a complete gravitational history. All the preceding
bounds apply there, and up to any earlier era the auxiliary
equations agree with the true equations near the trajectory.
By Lemma~\ref{l:launch} the positions up to $t_a$ are within
$3d_0$ of $Z$, decreasing the displacement allowance there
if needed. For compact sets and margins we can use the
same construction with non-strict inequalities and replace
$a_i$ by any fixed multiple, increasing the early threshold
if needed.
\section{Detecting failure on two earlier slices}\label{s:cuts}

Suppose for example that a twist is about to vanish at
a late transition. We want to know how many initial positions
can have this property and how this number changes when one
allows a ball of perturbations. Two quite different precisions
enter the calculation. A tiny error in the twist itself could
hide the vanishing. In estimating the independence of the
underlying derivatives we have much more leeway.

\subsection{A polynomial condition}

Fix $J>j_0$, a terminal position $Z\in V$, and set
\begin{equation}\label{e:two_depths}
 h=\ep_* J,\quad A=e^h/J^{10},\qquad
 k=\lceil K\log J\rceil,\quad l=\lceil20h\rceil,\quad
 s=\lceil J^5\rceil .
\end{equation}
We choose the constant $K$ large, then $\ep_*$ small and
$r$ large enough that $k<l<J$. Here $J$ is an era index, with no relation to
the coordinate projection in \eqref{e:chart_intro}. Use the
orders $n=n_J$, $m=m_J$ of \eqref{e:spectral-threshold}. We consider
either of the following occurrences.
\begin{enumerate}
\item The gravitational tests reach era $J$ and the arithmetic
succeeds there, but \eqref{e:jet_test} fails.
\item The gravitational tests succeed throughout, and a normal
launch as in Section~\ref{s:normal_endpoint} first fails
\eqref{e:normal_test} in era $J$.
\end{enumerate}
In the first case use the reading
$\cY_*=\zeta_m(f_J)(Y_o(Z),t_J)$. In the second append to
that reading
\[
              \pi^\infty=(D_zY_o(Z))^{-t}p^\infty .
\]
As throughout, a fixed factor of slack in these tests is harmless.

In either case there is a nonzero polynomial $P$ in the
reading with
\begin{equation}\label{e:small_slope}
   |P(\cY_*)|\le e^{-100A|\beta|}|\partial^\beta P(\cY_*)|,
                     \qquad 1\le|\beta|\le\deg P.
\end{equation}
The number of variables is polynomial in $J$, and the
logarithms of the degree and of the number of choices of
$P$ are at most $C J$. We include the possibility that both
sides vanish. Indeed in the first case take the offending
polynomial, since $A_J=e^h$. In the second, compute the
offending third vector on the recovered free jets of
Lemma~\ref{l:free_jet}. Write the pairing as
\[
   \pi\cdot(qw-\chi,-w,1)=P(\zeta,\pi)/D(\zeta)
\]
using the values after the corresponding word. Thus
$\partial_{\pi_3}P=D\ne0$ at this reading. The error in
the pairing from recovery is at most $e^{-R_J/\cB}$ by
\eqref{e:jet_error}, \eqref{e:before_test} and
Proposition~\ref{p:prefix}, allowing for $|\pi^\infty|\le e^{Cr}$.
This error and $a_J$ give \eqref{e:small_slope}. The count
follows from \eqref{e:degree}. In particular the polynomials
are fixed once their discrete choices are made.

\subsection{Value and differential estimates}

Use the eight input functions $\mathfrak u$ in \eqref{e:eight}
with \eqref{e:micro}, \eqref{e:global_micro} and the bounds of
\eqref{e:prefix_input}. We suppose the inputs themselves
satisfy
\begin{equation}\label{e:smooth_inputs}
 \log(2+\|\mathfrak u\|_{C^j})\le
     C(j+1)(1+j^\beta+\log(j+2)),\qquad 0<\beta\le\beta_0,
\end{equation}
and lie in the uniform regular neighbourhood of the preparation.
The estimates on perturbations use these upper bounds along
the parameter ranges in question. For derivatives at a point
we can use arbitrary smooth directions. In particular a
\emph{raw} Fourier direction varies a real coefficient with
its base Sobolev normalization and no Gevrey weight.

For $i=k,l$ use the earlier reading $\cY_i$ consisting of
$\zeta_m(f_i)$ at the same label with the earlier word and,
in the normal case, $\pi^i=(D_zY_o(Z))^{-t}p^i$. Round the
times of these cuts to integers inside the gaps. On varying
the data keep times, words, terminal positions and the density
$\alpha$ fixed. The branch of \eqref{e:endpoint} is continued
from \eqref{e:endpoint_tail}. Put
\begin{equation}\label{e:F}
    B_J=\cB(2+\log J),\qquad
    F_J=(1+J)^C\exp(C\ep_* h).
\end{equation}
As in \eqref{e:budget} we allow fixed enlargements of $C$,
which may depend on $K$ and the powers of $J$ being used.
Throughout the proof we take
$B_J\le J^{1/1000}$ and $F_J\le A^{1/100}$, including after
these enlargements. Both follow by taking $\ep_*$ sufficiently
small for the finite collection of constants, then taking
$r$ large.

\begin{proposition}\label{p:two_cuts}
For either occurrence above,
\begin{equation}\label{e:cut_accuracy}
           |\cY_l-\cY_*|\le \exp(-20 e^{2h}) .
\end{equation}
At $k$ the reading and its first two differentials have bounds
$e^{J^{D_0}}$ using the input $C^s$ norm. Here $D_0$ can be
chosen independently of $K,\beta$ for fixed $\beta_0$. At $l$ the bounds are
$e^{F_J}$ with input order $s_*\le F_J$, also in radius
$e^{-F_J}$ in that order. The latter radius can be made
smaller in the same class to allow fixed extra margins.
For arbitrary preassigned $D_1,D_2>0$ we have, taking $K$
sufficiently large,
\begin{equation}\label{e:cut_rank}
        \|D_{\rm raw}\cY_l-D_{\rm raw}\cY_k\|\le e^{-J^{D_2}}
\end{equation}
on raw frequencies $n'$ with $\log(2+n')\le J^{D_1}$,
using Euclidean operator norm. The corresponding normal
launches satisfy $|y_l-y_k|\le e^{-J^{D_2}}$.

At a common nearby input the continuations of the readings
at $l$ use at most $\exp(CJ+P_1(r))$ choices for each position,
for a fixed polynomial $P_1$.
\end{proposition}

\begin{proof}
We have $r\le J^{1/\theta}$. By \eqref{e:spectral-depth} all common
cost parameters $P$ of Proposition~\ref{p:transfer} can be
taken to be $B_J$ through $k$, for any fixed power of
$J$ requested in the orders. Indeed $\log R_k=O_K(\log J)$.
Through $l$ we have $\log R_l\le C(\log J+h)$, so one can
use $P\le F_J$ even for orders up to $e^h$. The input
bounds follow from Lemmas~\ref{l:transport} and \ref{l:extension}
and \eqref{e:smooth_inputs}. Thus the estimates for differences
and two variations after \eqref{e:linear_transfer}, followed
by \eqref{e:sub}, give the claimed bounds on $\zeta_m(f_i)$
and its neighbourhood. At $k$, $m=O(J^3)$ and all losses
fit in $s$. At $l$, $R_l\ge c r\,2^{20h-2}$, so
\eqref{e:updates}, summed over all later changes with the
latitude in times, gives \eqref{e:cut_accuracy} for this part.

For the derivative comparison use, on each intervening era
$i$ with $\lambda_i=2+\log R_i$, the bound
\begin{equation}\label{e:differentiated_update}
    \exp\big(-R_i/\cB(\lambda_i)+\cB(\lambda_i)J^{D_3}\big)
\end{equation}
for the raw differential of the increment in the jet.
Here $D_3$ is fixed independently of $K$ and may depend on
$D_1$. To see the small factor, subtract first the perfect
scattering formula at fixed times. The direct and inverse
word cancel identically before differentiation. In
\eqref{e:duhamel} every remaining integrand still has an
inactive exponential after differentiation. In comparing
the model with its affine pieces at the two cuts we
differentiate tails in \eqref{e:phase}, retaining the small
exponential there also. For moving between two nearby times
in the same gap use the differentiated equations as for
\eqref{e:local_error}. The other factors are bounded by
\eqref{e:rough_prefix}, the differentiated substitutions
and \eqref{e:linear_transfer}. The input orders are at most
$m+\cB(\lambda_i)$ after enlargement. A unit Fourier vector
of the indicated bandwidth in that many derivatives costs
at most $\exp(\cB(\lambda_i)J^{D_3})$, including the square
root of the number of modes. These orders are within $R_i^\delta$
once $K$ is large enough. This proves
\eqref{e:differentiated_update}. Since $\cB\le R_i^{1/100}$,
the sum can be made smaller than $e^{-J^{D_2+1}}$ by the choice
of $K$.

For the normal component first note that the estimates for
$\Upsilon$ through two variations cost at most $e^{P(r)}$
in a fixed input order plus $o(J)$ orders through the prefix
to $t_a$. Indeed the required field orders there are bounded
by a polynomial in $\log r$. Use the integrated Hessian in
Lemma~\ref{l:launch} on the retained tube for the homogeneous
propagator and the bounds $e^{P(r)}$ on the source, including
the inverses of the lapse. This argument also preserves a
tube of radius $e^{-P(r)}$ with suitably enlarged polynomial.
After $t_a$ apply \eqref{e:flow_tail} on the single-label
extension. Up to two data derivatives of the Hamiltonian
and up to three phase derivatives cost in era $i$ at most
\[
                \exp(-t^{1/3}+\cB(\lambda_i)J^{D_3})
\]
on raw directions, or with the appropriate input norm.
In fact the factor $d_3$ survives differentiation, while the
cutoffs and divisions in \eqref{e:geodesic_ratio} cost
$e^{O(t^{1/10})}$. The homogeneous propagators in phase
space are uniformly bounded by \eqref{e:flow_tail}. Thus
the bounds up to $k,l$ follow for the return maps $P_k,P_l$
and then by implicit differentiation for the solutions of
\eqref{e:endpoint}. Equation~\eqref{e:endpoint_tail}
gives the claimed value accuracy. For comparison compose
$P_k$ with the return map from $t_l$ to $t_k$. The latter
differs from the identity through two phase derivatives by
$O(e^{-t_k^{2/5}})$, and its data derivative through one
phase derivative costs at most $e^{-J^{D_2+1}}$ with $D_2$
as large as desired, by integration of the preceding bound.
This proves \eqref{e:cut_rank} by implicit differentiation
again, increasing $K$ to pay also for the costs at $k$.

Finally the number of choices of the rounded $t_l$ and
word is at most $e^{CJ}$ by \eqref{e:growth},
Lemma~\ref{l:degree} and $r\le J^{1/\theta}$. Earlier times
of subdivision play no role since the actual solutions
agree on overlapping domains by uniqueness.
For \eqref{e:endpoint}, at fixed data the phase derivatives
of $P_l$ through second order have a uniform bound and those
of $\Upsilon$ cost at most $e^{P(r)}$ near each solution.
Divide the bounded $(y,p)$ region into cubes of side
$e^{-P'(r)}$ with $P'$ sufficiently large. A cube containing
a solution with the stated margins, even enlarged threefold,
contains at most one such solution by comparison to its
invertible differential. The perturbation radius can be
taken small enough for this identification to persist at
the common input. This proves the counting assertion.
\end{proof}

At a normal occurrence both finite branches still solve the
true equations up to their cuts. Indeed through era $l$ the
bound in \eqref{e:real_hamiltonian} is at least $e^{-F_J}$
and the error on the finite branch is $O(e^{-t_l^{2/5}})$
at $l$, also along its backwards trajectory, with the
corresponding bound at $k$. In comparing $H/d_3$ use the
norm representation \eqref{e:geodesic_ratio} and the
undivided derivatives there. Their cost through each cut is
absorbed by its own tail estimate. The bound persists at
$l$ with a factor of two in the appropriate $e^{-F_J}$
neighbourhood, since $e^{-t^{1/10}}=o(a_i)$ in each era.
In particular the large derivatives of the momentum cutoff
will not enter a high order calculation on these branches.
\section{Independent variations at separated positions}\label{s:access}

The reading at $k$ takes many derivatives, some of very high
order, of the actual fields. We first prescribe them on small
disjoint balls at that time. In returning the variations to the
regular surface we must control their frequencies. In particular
we cannot afford the spatial frequency loss suggested by using
\eqref{e:linear_transfer} separately at each high order.

\subsection{The two ranges of localization}

We use the following two choices of frequency and radius.
The first applies at a single point with $r$ variable. The
second applies at a fixed $r$ as $J\to\infty$, on families
satisfying also a common Gevrey bound of some fixed order
$\sigma\ge1$ on the eight inputs.
\begin{equation}\label{e:two_bands}
 \begin{array}{c|cc}
   &\log L &\rho\\ \hline
  \text{one position} & (r^B+h)/4 & L^{-1/2}\\
  \text{several positions} & S\log A & J^{b_0}/L
 \end{array}
\end{equation}
Rounding the spectral band to integer frequencies is understood
as keeping lengths at most $L$. The constants $B,b_0$ will be
sufficiently large. In the second range assume the positions
lie in a single cell with the distances between their old labels
greater than $10\rho$. In both, $\log(1/\rho)\ge c h$
and $\log L\le J^{C(B)}$ for all large $J$. We allow
different cut times and words at different positions.

We give estimates for the input variations before truncating
to this band. Write $M=\lceil J^H\rceil$, taking $H$ large.
In the first range require $\beta<1/(4000(H+1))$ in
\eqref{e:smooth_inputs}. In the second the extra Gevrey bound
will suffice. We will obtain for a linear map $T$ from the
joint output with its Euclidean norm to the eight inputs
\begin{align}
  \log(2+\|T\|_{C^s})&\le J^{D_0},\label{e:variation_low}\\
  \log(2+\|T\|_{C^M})&\le
       J^{D_0+1}+M\big(\log(1/\rho)+C_1\log J+\Gamma\big),
       \label{e:variation_high}\\
  \Gamma&=\begin{cases}
   C(1+r^{C_0}+M^\beta)&\text{in the first range},\\
   C_r&\text{in the second}.
  \end{cases}\notag
\end{align}
Here and below $C_0$ may first be increased to cover fixed
polynomial costs, then $B>40(C_0+1)$ is fixed. The exponent
$D_0$ can depend on $B$ but is chosen before $H,K,\beta,b_0$.
Take $H>D_0+12$, choose $C_1$ with $H$ fixed, and eventually
$b_0>C_1+10$. The lower bound on $K$ in
\eqref{e:two_depths} may depend on all these choices.
After fixing $K$ use \eqref{e:F}, with $\ep_*$ small, for
all the fixed powers of the costs $P$ through cut $k$.

\subsection{Return of a localized variation}

On a single successful history let $v$ solve the linearized
vacuum equations with compact support in the interior of the
work cubes, propagating from cut $k$ towards $t_0$. Use the
norms of Proposition~\ref{p:transfer} in the old labels with
$F=J^{C_2}/\rho$, for any sufficiently large fixed $C_2$.
For $0\le m\le M+O(1)$ we have
\begin{equation}\label{e:freq_transport}
     [v(t_0)]_{m,CF}
             \le \exp(P^6\log F)[v(t_k)]_{m+P^5,F},
                  \qquad P=B_J .
\end{equation}
The bounded change of frequency on the left is independent
of the number of transitions.

In fact write $u_*=(\log F)^{1/2}$. By
\eqref{e:linear_rate} and \eqref{e:old_label_rate}, through
order $2M$ the logarithms of background norms in order $j$
are bounded by
\[
         (j+1)B_J(1+r^{C_0}+J^{1/1000})
                       = o(u_*)(j+1)
\]
in the first range. Use $r^{C_0}\le (r^B+h)^{1/40}$ here.
In the second range one may replace the parenthesis on the
left by $C_r+\log(2+M)$ with a fixed constant factor. These
bounds include the reserve of input orders in
\eqref{e:input_slope}. They hold also for intermediate words
at the cuts. Indeed \eqref{e:sub} adds a fixed number of orders
per step and the number of steps is $B_J$. The fixed
orders needed for the analytic radii of each substitution
have logarithmic costs at most $B_J$ by
Section~\ref{s:prefix_proof}. This also holds through order
$O((k+1)^3)$ there. If $k$ is early one uses the initial
analytic bounds through these orders. Otherwise $r$ itself
is bounded by a power of $k$.

For a multiplier with
$|\nabla^i a|\le B' e^{u_*(i+1)}$ we have
\begin{equation}\label{e:freq_product}
                  [av]_{m,F}\le 2B'e^{u_*}[v]_{m,F}
\end{equation}
by the geometric series with ratio $2Me^{u_*}/F$.
Contractions of a fixed number of indices cost only a constant.
The preceding bounds give $B_\sharp=o(\log F)$ in
Proposition~\ref{p:transfer}, allowing fixed powers of $P$
in $B_J$. Thus \eqref{e:forced-frequency} with $\Lambda=F$
and $f=g=0$ gives \eqref{e:freq_transport}.

\subsection{Prescribing the gravitational reading}

We now construct $T$ with \eqref{e:variation_low} and
\eqref{e:variation_high} so that the joint differential of
the gravitational parts at $k$ takes $T$ to the identity.
Let $S$ in this construction denote the word $S_{<k}$ followed
by the free displacement to time $t_k$. Thus
$\state(t_k)=S(f_k)$ identically. At the point in question
recover the exact free jets of $f_k$ from their independent
entries through order
\[
                       m'=m+C(k+6)^3 .
\]
The extra orders here can cover the word in both directions,
the inverse of Proposition~\ref{p:tri_inverse} and the
constraint tests, increasing the absolute constant. Assign
the desired variation of the independent entries, setting
the extra ones to zero, and differentiate this exact recovery.
By Lemma~\ref{l:free_jet} the resulting full jet solves the
linearized free equations at the recovered jet. Represent
it by a Taylor polynomial times a fixed Gevrey bump of order
two, rescaled to the ball of radius $\rho$ and equal to one
near its centre. Denote this smooth variation by $v_0$.

On the \emph{actual} cut take
\begin{equation}\label{e:projected_variation}
       v_k=(I-\cP D\cF)DS(f_k)v_0 .
\end{equation}
The ball fits inside the work cube and physical patch, by
$\log(1/\rho)\gg B_J$ and
$\log(1/\rho)\gg Cr$ in the first range. All the hypotheses
of the differential inverse hold there, by the retained flag
and the depth of the gap. This is an exact vacuum variation
supported in the ball.

At its centre $D\cF\, DS(f_k)v_0$ is exponentially small
through all orders needed to read the correction back.
Indeed the recovered and actual jets differ by $e^{-R_k/\cB}$
with the costs of recovery allowed for. The completed
reflections preserve the free constraints, and the free
displacement changes $\cM_0$ by
$-t_k((2\alpha)^{-1}\dd\cH_0+\cH_0\dd(\alpha^{-1}))$
by \eqref{e:canonical} and \eqref{e:spectral-constraints}.
All extra terms of the full constraints at this cut carry
a deep root factor. The spatial derivatives through $m'$
in these comparisons cost at most $e^{J^{D_0}}$ for the
inputs of unit norm, by \eqref{e:rough_prefix},
Lemma~\ref{l:free_jet} and the word bounds. The coefficients
of $\cP$ satisfy \eqref{e:inverse_high}. Since $R_k$ exceeds
any prescribed fixed power of $J$ on choosing $K$ sufficiently
large, these errors after the inverse substitution and
projection to \eqref{e:independent} give an operator of norm
less than $1/2$. The uncorrected term gives exactly the
desired entries. Invert this small change of the identity.

For clarity, the norm of the localized Taylor polynomial
in $[\,\cdot\,]_{j,F}$ is bounded by $e^{J^{D_0}}$ through
$j=M+B_J$ for $C_2$ sufficiently large depending on $H$.
Its coefficients have this bound, the polynomial degree is
$O(J^3)$, and the bump derivatives cost at most
$\rho^{-i}C^{i+1}(i!)^2$. In \eqref{e:projected_variation}
all factors have coefficients satisfying the multiplier
estimate with $B'=1$, by the background bounds above and
\eqref{e:inverse_high}. There are at most $B_J$
additional orders and linear substitutions, with sums over
at most $\exp(B_J)$ terms. Hence their extra logarithmic
cost is at most $B_J\log F$, as in
\eqref{e:freq_transport}. This proves the required estimates
in the old labels at $t_0$.

Here we use linearized vacuum propagation as in
Section~\ref{s:frame}. The supports stay in the available
interiors by the backward margins of
Proposition~\ref{p:prefix} and \eqref{e:horizon}, so we can
extend by zero past the sides. For distinct positions, down
to the earliest of the prescribed cuts all supports stay
in the respective $2\rho$ balls. Indeed the earliest time
is at least $c r^2 4^k/P(k+\log r)$ and the total old label
travel afterwards is $o(\rho)$ by \eqref{e:low_frame} and
\eqref{e:spectral-depth}, increasing $K$. The same bound holds for
the domains of dependence of the other readings back to
this earliest time. Further back the supports may overlap,
with the fields and density identical on intersections.
Uniqueness of forward propagation thus gives zero response
at every other prescribed point.

Finally apply two orders of Sobolev embedding and return to
physical variables by Lemma~\ref{l:physical}, at cost
$\exp(C(j+1)(r+\log(j+2)))$ at order $j$. Take the differential
from vacuum data to the eight inputs by \eqref{e:marking}
and \eqref{e:regular_variation}. These operations cost fixed
extra orders and at most $C\log J+\Gamma$ per order in the
logarithm, enlarging the constants. Summing over the positions
costs at most $\rho^{-3}$ by separation. This gives
\eqref{e:variation_high}. For \eqref{e:variation_low} one can
simply use \eqref{e:linear_transfer} up to $s+O(1)$ and the
low order version of the same regular estimates. In particular
$D_0$ can indeed be fixed before $H$.
\section{Changing the normal with a gravitational wave}\label{s:waves}

A change of the Cauchy data also changes the position of the
surface of mean curvature $-1$. We use this effect to vary the
normal momentum in \eqref{e:endpoint}. A wave leaving the
launch region can turn the normal even though it leaves the
geometry of every subsequent transition unchanged to first
order. Superposing these waves permits independent changes on
the scale $\rho$ of the preceding section.

\subsection{Separation on a regular slice}

Work in one cell and a ball of radius $d_0$ in the terminal
positions, with $d_0$ small and fixed. Use the same $d_0$
in Lemma~\ref{l:launch}. Denote the constant mean curvature
surface by $\Sigma$, labelled by $y$ as in \eqref{e:marking}.
Use an intermediate surface $\Sigma_B$ given by
$\omega_0(t-t_0)=s_B$ with $s_B$ large and fixed. There is
a common regular evolution from $b$ to $\Sigma_B$ on
the entire torus. In fact in the time $\omega_0(t-t_0)$
use the physical density
\[
            \mu^2\omega_0\alpha(Y_o)|\det D_zY_o|
\]
extended to one outside a larger region by a Gevrey cutoff of
order two. This gives the required lapse $\mu N/\omega_0$.
The density is close to one by \eqref{e:physical_chart}.
On this fixed interval the whole torus evolution is close
to a Kasner evolution, to any required fixed finite accuracy
by taking the exterior changes small enough, then $r$ large.
We use Section~\ref{s:countable}, leaving room at both ends,
including for $\Sigma$. The Gaussian coordinates $(u,y)$ of
$\Sigma$ are regular on the strip, by the same comparison
and the geodesic equations. Here $u$ is signed proper time,
increasing towards the singularity, and $\Sigma_B$ can
be a graph in these coordinates.

Consider the light rays from the relevant part of $\Sigma$
with spatial covector in a small cone about the positive
third axis. In the Kasner solution the axial ray travels
\[
              \int_0^{s_B} e^{-(1-p_3^*)s}\,\dd s
\]
in this direction. The remaining travel of \emph{any}
causal curve after $\Sigma_B$ in the regions in use
is at most $C e^{-c s_B}+o_r(1)$, by \eqref{e:short_speed}
and \eqref{e:travel}. Thus there are disjoint open sets
$U_B,V_B$ with separated closures in the physical patch
on $\Sigma_B$, with the following properties.
\begin{enumerate}
\item $U_B$ contains the endpoints of the above rays from
a ball containing all the launches, with room on both the
ball and the cone.
\item $V_B$ contains the intersections of the normal trajectories
and the bases of the domains of dependence of all needed
subsequent metric evaluations. These include neighbourhoods
of the trajectories to $t_a$, the inverse paths from
\eqref{e:endpoint} and the readings at the selected positions.
\end{enumerate}
Indeed the launches and trajectories to $t_a$ are all within
$4d_0$ of the centre of the terminal ball. The paths after
$t_a$ stay still closer by \eqref{e:flow_tail}. Take $s_B$
large first, then a small cone and $d_0$, and use the
margins in Section~\ref{s:causal}. This argument is uniform
in the number of selected positions.

The surface $\Sigma_B$ is still deep in the first gap,
since $t-t_0=O(r)$ there. On $U_B$ the initial flag conditions
persist after the free displacement by the early estimates.
By Proposition~\ref{p:tri_inverse} we have a differential
right inverse $P_B$ of the linearized vacuum constraints $L_B$
on that region, of fixed order, with bounds $e^{P(r)}$ at
fixed orders in the physical coordinates. A tangent supported
compactly in $U_B$ returns to a variation of the data $b$
using the fixed density just chosen. Propagating it forward
again gives exactly zero in $V_B$, hence zero direct metric
variation in all the subsequent evaluations just specified.

\subsection{The first variation of a normal}

Take a covector $\xi$ in the cone with $1<|\xi|<2$. Write
$\gamma,\kappa$ for the data on $\Sigma$. Let $P$ be the
orthogonal projection to $\xi^\perp$, using $\gamma$ to
identify vectors and covectors. In self-adjoint notation put
\begin{equation}\label{e:screen}
       T=P\kappa P-\tfrac12\tr(P\kappa)P,\qquad
                        \kappa:T=|T|^2 .
\end{equation}
On the Kasner axis $|T|^2=(k_1-k_2)^2/2$ in the notation
of \eqref{e:spectral-strip}. Thus it has a uniform positive lower
bound on the cone.

Consider a normal launched from $\Sigma$ and meeting $V_B$.
For a variation supported on $\Sigma_B$ as above take the
variation of its phase point at $V_B$ and pull it back by the
differential of the unperturbed geodesic flow to the zero
section of $T^*\Sigma$. Denote the fibre component by $a(y)$.
Changes in the identification of initial positions add only
a tangent to the zero section. The identification at $V_B$
is kept fixed.

\begin{lemma}\label{l:normal_wave}
For frequency $\Lambda\ge1$ there is a complex linearized
vacuum solution with data compactly supported in $U_B$ on
$\Sigma_B$ giving, throughout the launch ball,
\begin{equation}\label{e:wave_response}
  a(y)=e^{i\Lambda\xi\cdot y}
       \left(-\frac{i\xi\,|T(y,\xi)|^2}{\Lambda|\xi|_\gamma^2}
             +\sum_{j=2}^{11}\Lambda^{-j}a_j(y,\xi)\right)
                       + O(e^{P(r)}\Lambda^{-12}).
\end{equation}
The displayed amplitudes have uniform bounds through six
derivatives in $\xi$.
\end{lemma}

\begin{proof}
We describe the construction, including how to keep an exact
support condition while using only a finite order approximation.
Take the real null phase $\phi$ with $\phi|_\Sigma=\xi\cdot y$
and the sign giving the chosen rays. It exists on the whole
tube of rays under consideration. In fact on every Gaussian
time level the position projection from the initial positions
for fixed $\xi$ is a translation in the Kasner solution and
remains close to it in $C^1$ on a slightly larger ball.
The equation for the null characteristics and this inversion
give a smooth phase there, with $|\phi_u|$ bounded below.
Use a single local lift for the initial positions.

Write $b_{\mu\nu}'$ for the spacetime metric variation.
In wave gauge the linearized vacuum system is
\[
 \mathcal L b'_{\mu\nu}=\Box b'_{\mu\nu}
             +2R_{\mu\alpha\nu\beta}(b')^{\alpha\beta}=0,\qquad
 C_\nu=\nabla^\mu\overline{b'}_{\mu\nu}=0,\qquad
 \overline{b'}=b'-\tfrac12(\tr_\g b')\g .
\]
Use the approximate solution
$e^{i\Lambda\phi}\sum_{j=0}^n\Lambda^{-j} B_j$. At $\Sigma$
take $B_0$ to be the covariant form of $\chi T$ with zero
normal entries, where $\chi$ is a Gevrey cutoff of order two
equal to one on the launch ball and supported in the slightly
larger one. With $\cT=2\nabla_{\nabla\phi}+\Box\phi$ solve
\begin{align*}
        \cT B_0&=0,\qquad i\cT B_{j+1}=-\mathcal L B_j,\\
        i(\dd\phi)^\mu\overline{B}_{j+1,\mu\nu}|_\Sigma
                     &=-\nabla^\mu\overline{B}_{j,\mu\nu}|_\Sigma .
\end{align*}
The normal derivative on the right is already known. The last
map on the left is onto by symmetry and invertibility of trace
reversal. Use its right inverse for any fixed positive definite
inner products. These data impose the gauge condition to every
order in the formal series. Indeed on a vacuum background
$\nabla^\mu\overline{\mathcal L b'}_{\mu\nu}=\Box C_\nu$
by the linearized Bianchi identity. The leading divergence
vanishes initially by \eqref{e:screen}, and each first
undetermined coefficient satisfies homogeneous transport with
zero initial value. The transported amplitudes are supported
within the ray tube. Thus for any prescribed finite number of
derivatives and power of $\Lambda^{-1}$ the equation and gauge
residuals have this accuracy by taking $n$ a sufficiently large
fixed integer. All background estimates here including the
specified $\xi$ derivatives are on the regular strip.

On $\Sigma_B$ take the induced variation $v$ of the metric
and second form. Its constraint residual has the same accuracy
by the normal components of the linearized Einstein tensor.
Replace it by
\begin{equation}\label{e:wave_projection}
                            v-P_B L_B v .
\end{equation}
Retain the lapse and shift variations on that surface, use
the corrected second form to recover the normal derivative
of the spatial metric, and determine the other four normal
derivatives by $C=0$. In an adapted orthonormal frame the
remaining symbol uses just the three normal-spatial entries
and half the normal-normal entry, up to signs. The constraints
give $\nabla_n C=0$ there for the reduced solution, by the
normal components again, hence the exact solution is vacuum.
It agrees with the approximation to error $O(e^{P(r)}\Lambda^{-m_1})$
in any required fixed orders throughout the strip, for any
preassigned $m_1$, by the linear wave energy estimate. Take
$n$ large enough to pay for the projection and the energy
estimate. Its data still vanish near $V_B$. The solution
obtained from the same intrinsic variation by the prescribed
density differs only by an infinitesimal change of coordinates
fixing the identification on $\Sigma_B$.

We can now calculate in Gaussian gauge to the same accuracy.
Add $\lie_X\g$ with $X$ an oscillatory expansion starting at
order $\Lambda^{-1}$ and supported in the same tube. Cancel
$b'_{u\mu}$ order by order, first dividing by $2i\phi_u$ for
$X_u$, then by $i\phi_u$ for the spatial entries, allowing
for the now known $\partial_i X_u$. This change vanishes near
$V_B$ on $\Sigma_B$. At $\Sigma$ the leading amplitude
is unchanged since its normal entries already vanish.

For the variation $\dot T_0$ of mean curvature of the fixed
Gaussian slices, differentiating $\partial_u\tr\kappa=-|\kappa|^2$
gives
\[
 \partial_u\dot T_0=
   -\kappa^{ij}\partial_u b'_{ij}
        +2(\kappa^2)^{ij} b'_{ij}+O(e^{P(r)}\Lambda^{-m_1})
\]
with extra orders reserved. As $\phi_u\ne0$, comparison of
the oscillatory terms first kills the order one symbol of
$\dot T_0$ and then gives its order zero amplitude on
$\Sigma$ as $-\chi|T|^2$. The height variation $g$ of the
surface of mean curvature $-1$ solves
\[
                    (-\Delta_\gamma+|\kappa|^2)g=\dot T_0 .
\]
Starting at order $\Lambda^{-2}$ divide successively by
$|\xi|_\gamma^2$ to solve for compactly supported amplitudes
on $\Sigma$. Substitution makes the residual as small as
needed in fixed orders. Since $|\kappa|^2\ge1/3$, the uniform
elliptic estimate gives \eqref{e:wave_response} for $\dd g$.

Finally, the driving term for a vertical geodesic in this
gauge, $\dot\Gamma^\mu_{uu}$, uses only $b'_{u\nu}$ and its
first derivatives since $\Gamma^\mu_{uu}=0$. The error in
the trajectory variation from that term is of the same
arbitrary order after integration to $\Sigma_B$ and
pullback. Moving the graph changes the covector at the
original surface by $\dd g$, by orthogonality to
$\partial_i+g_i\partial_u$ to first order. Its displacement
along the original geodesic makes no contribution at a fixed
intersection. The remaining change of the normal of a fixed
slice uses just the normal entries of $b'$. This proves
\eqref{e:wave_response}.
\end{proof}

\subsection{Several normals}

For the finite solutions in Section~\ref{s:cuts} indexed by
$i$ write $y_i$ for their respective launch labels at depth
$k$, $p_i$ for the terminal momenta there. Let $A_i$ be the
forward derivative of position with respect to $y_i$. It
and its inverse have uniform bounds. For
\eqref{e:wave_projection} returned to the initial inputs, at
the fixed terminal positions we have
\begin{equation}\label{e:normal_symplectic}
               \delta\zeta_m(f_k)=0,\qquad
               A_i^t\delta p_i=a(y_i).
\end{equation}
The first equality and the absence of direct metric variation
after $\Sigma_B$ follow from the separation. Pair the
trajectory variation with the tangents of the original zero
section using the symplectic form. At the launch it gives
$a(y_i)$, and at the fixed final position it gives the left
side of the second equality. This proves the formula because
all the section maps are symplectic and the adjustment
of the initial point to maintain the fixed final position
is tangent to the zero section.

The $y_i$ are at least $c\rho$ apart, by
\eqref{e:normal_lipschitz} using a common auxiliary flow,
\eqref{e:endpoint_tail} and $\|D_z Y_o\|\le1$. Choose three
independent covectors in the cone and nonnegative smooth
weights $\omega_d$ of integral one supported sufficiently
close to them, $1\le d\le3$. Write $v(\xi)$ for the exact
variation \eqref{e:wave_projection}. Use the real columns
\begin{equation}\label{e:wave_columns}
   \Re\int i\Lambda e^{-i\Lambda \xi\cdot y_j}
                       \omega_d(\xi)v(\xi)\,\dd\xi,\qquad
                         \Lambda=C_3/\rho .
\end{equation}
In fibre coordinates the diagonal leading blocks have columns
\[
     \int\omega_d(\xi)\xi\frac{|T(y_i,\xi)|^2}{|\xi|_\gamma^2}
                                               \,\dd\xi .
\]
Their inverses are uniformly bounded. All further displayed
terms in \eqref{e:wave_response} cost $O(\Lambda^{-1})$ on
the diagonal. For $i\ne j$ integrate the displayed terms by
parts six times in $\xi$. The resulting bound is
$C(1+\Lambda|y_i-y_j|)^{-6}$, with row and column sums at most
$C(\Lambda\rho)^{-6}$ by packing in dyadic shells.
The remainders cost at most $C e^{P(r)}\rho^{-3}\Lambda^{-11}$
in either sum. In the first range of \eqref{e:two_bands} take
$B$ larger than the degree in $P$, and in the second just let
$J$ grow. The Euclidean norm of the error is thus smaller
than half the inverse margin for $C_3$ large. We may prescribe
all the momenta with bounded coefficient norm while leaving
the gravitational readings unchanged. To prescribe $\delta\pi_i$
use $\delta p_i=(D_zY_o(Z_i))^t\delta\pi_i$.

We check the cost of these variations. Only the formulas at
$\Sigma_B$ in \eqref{e:wave_projection} and the regular return
map are needed for this estimate. Use \eqref{e:regular_order}
to the required order plus a fixed reserve, with
$\log A\le C(1+M^\beta)$ in the first range and a fixed
$A_r$ in the second, increasing the factorial exponent to
include order two. By Lemma~\ref{l:transport} the spacetime
coefficients, the graph and the Gaussian coordinates have the
same bounds with $C A^C$ in place of $A$. The null phase is
obtained by the ray equations and inversion of the position
projection. The amplitudes use linear transport along these
rays with only a fixed total number of extra derivatives.
Thus the implicit and integral estimates of
Section~\ref{s:regular_orders} apply to them as well.
For the coefficients of $P_B$ we can include a further
factor $e^{P(r)}$ in $A$, by the fixed order formulas of
Section~\ref{s:spectral-inverse} and the change of variables. The
lower bounds used in the finite inversions cost at most this
factor. In differentiating the real-phase exponential, each
derivative introduces at most one power of $\Lambda$.
Consequently the order $j$ norm of a single column returned
to the eight inputs is at most
\[
         (C A^C)^{j+1}(j!)^{s'}(1+\Lambda)^{j+c}
\]
with fixed $c,s'$ and the indicated enlargements. The square
root of the number of columns is $O(\rho^{-3/2})$.
For the low order bound we can repeat the argument with
$s$ in place of $M$. This proves \eqref{e:variation_low}
and \eqref{e:variation_high} for the momentum directions too.

\subsection{The rank in a finite Fourier band}

\begin{proposition}\label{p:rank}
Use either range of \eqref{e:two_bands}, with the choices
following \eqref{e:variation_high}. Allow gravitational or
normal occurrences at the selected positions in one terminal
ball as above. The joint differential of the readings $\cY_l$
in the raw Fourier directions of the eight functions with
$n'\le L$ has a Euclidean right inverse of norm at most
$e^{J^{D_4}}$ for some fixed $D_4$.
\end{proposition}

\begin{proof}
At $k$ first prescribe the gravitational components. Their
induced momentum response is bounded by $e^{J^{D_0}}$ after
enlargement, using \eqref{e:variation_low} and
Proposition~\ref{p:two_cuts}. Subtract it using the wave
directions. This proves both variation estimates for a joint
right inverse, since the coefficients of that subtraction
use only the low orders.

Project the inputs to frequencies at most $L$. The log cost
of the discarded part in $C^s$ is at most
\[
   \log(2+\|T\|_{C^M})-(M-s-4)\log L+O(M)
\]
by Fourier summation and the fixed base frequency. In the
first range $\log(1/\rho)=(\log L)/2$ and
$C_1\log J+\Gamma=o(\log L)$. In the second range the gap
between $\log L$ and the slope in \eqref{e:variation_high}
is at least $5\log J$ eventually. In both cases the error
is smaller than $e^{-M}$, since $s\log L+J^{D_0+1}=o(M)$
after increasing $D_0$ initially to cover $C(B)+6$.
The map on the prescribed outputs has therefore changed
by less than $1/4$, by the low order estimate at $k$ and
the count of positions. The raw Euclidean norm of the
truncated input is still at most $e^{J^{D_0+1}}$ by the
low order bound. Apply \eqref{e:cut_rank} with $D_1>C(B)$,
$D_2>D_0+3$, choosing $K$ accordingly. This changes the map
by less than another $1/4$. Inverting proves the result.
\end{proof}
\section{Four intrinsic coordinates}\label{s:intrinsic}

The third order derivatives on a regular slice permit a second
use of the variation argument. We can test whether the four
real scalars
\begin{equation}\label{e:spectral-intrinsic}
   \mathcal Q=(\Re\tr\cW^2,\Re\tr\cW^3,\Im\tr\cW^2,\Im\tr\cW^3)
\end{equation}
serve as local coordinates, in the spirit of Komar
\cite{Komar}. A Killing field annihilates these scalars,
so it suffices to establish the coordinate property on a
dense set. We will obtain it almost everywhere by the same
volume estimate used for the transitions. This will apply
even in a region which is causally unrelated to the selected
oscillations.

\subsection{A nonzero polynomial on vacuum jets}

On any regular slice use the ordinary variables of
\eqref{e:physical_constraints}. Give weight $j$ to a metric
derivative of order $j$, and weight $j+1$ to a derivative of
the second form of order $j$. At weight through $q$ impose
the constraints through $q-2$ derivatives. Denote the list
of all derivatives through weight $q$ with the following
entries and all their derivatives omitted by $\mathcal J_q$,
\begin{equation}\label{e:regular_jet}
    \partial_3^2\gamma_{11},\qquad
    \partial_3\kappa_{13},\quad\partial_3\kappa_{23},\quad
    \partial_3\kappa_{11}.
\end{equation}
The omitted entries are recovered rationally. Indeed the first
coefficient is $(\gamma^{31})^2-\gamma^{33}\gamma^{11}$ and
the determinant for the three others is $\gamma^{33}$ times
that coefficient. Use increasing weight and within each
weight increasing number of derivatives in the third direction.
The other terms are either known in this order or free.

Consider the determinant of $\dd\mathcal Q$ in the three
coordinate directions and the future unit normal, choosing
either orientation. It is rational in $\mathcal J_3$. To see
this write
\[
  E=\Ric_\gamma+T\kappa-\kappa\gamma^{-1}\kappa,\qquad
  B=\curl_\gamma\kappa,\qquad \cW=\gamma^{-1}(E+iB),
\]
where the curl is on the first index. One normal derivative
uses the Gaussian evolution
$\partial_u\gamma=2\kappa$,
$\partial_u\kappa=2\kappa\gamma^{-1}\kappa-T\kappa-\Ric_\gamma$.
The two imaginary rows together remove the square root from
the volume form. Thus failure of full rank is the vanishing
of a polynomial $P_{\rm curv}$ in the independent entries
after clearing nonzero denominators.

Here is an explicit jet showing that this polynomial is
nonzero. Put $H_1=\diag(0,1,-1)$, $H_2=\diag(1,0,-1)$ and
$X_{ij}=e_{ij}+e_{ji}$ in terms of matrix units. At the origin
take
\begin{align*}
  \gamma&=I-x_1^2 H_1-2x_2^2 H_2
       -\tfrac13 x_1^3(H_1+X_{23})-\tfrac13 x_2^3 H_2,\\
  \kappa&=\tfrac12 x_3^2 X_{12}.
\end{align*}
Both changes from flat data are transverse and trace-free.
As the changes and their first derivatives vanish, the
constraints through one derivative follow from the flat
linear equations. Through that order
\[
 E=H_1+2H_2+x_1(H_1+X_{23})+x_2H_2,\qquad
 B=x_3(H_1-H_2).
\]
Indeed the Ricci tensor is given to this order by
$-\Delta(\gamma-I)/2$. At the origin the diagonal of
$\partial_u B=-\curl E$ is that of $H_1$. For the two real
rows on the first two columns and the two imaginary rows on
the last two columns the matrices are respectively
\[
            \begin{pmatrix}8&10\\-24&-15\end{pmatrix},
                 \qquad
            \begin{pmatrix}-2&8\\-9&-24\end{pmatrix}.
\]
The lower left block is zero, giving determinant $14400$.

\subsection{Varying all independent derivatives}

Use the compact regular strips of Section~\ref{s:countable},
at any one of their times. Constants can depend on the strip
and compact set. Choose positions $x_i$ on this slice at
distances greater than $10\rho$ in its flat labels, with
$\rho$ as in the second range of \eqref{e:two_bands}.
Here $J$ is simply an index tending to infinity.

\begin{proposition}\label{p:regular_rank}
For fixed $q$ the joint differential of $\mathcal J_q$ at
these points has a right inverse in raw Fourier coefficients
of the eight inputs, $n'\le L$, of norm at most $e^{C h}$.
The lower bound on $b_0$ can be taken independent of the
strip, compact set and $q$.
\end{proposition}

\begin{proof}
Freeze the principal parts of the two linearized constraints
at a point. In orthonormal variables their symbols on symmetric
pairs $(H,K)$, with the irrelevant powers of $i$ omitted, are
\[
 P_\xi H=H(\xi,\xi)-|\xi|^2\tr H,\qquad
 Q_\xi K=K\xi-\xi\tr K.
\]
For each weight $a$ the homogeneous jets satisfying the frozen
equations are spanned by
\begin{equation}\label{e:polarizations}
   (\xi^{\otimes a}\otimes H,0),\quad
   (0,\xi^{\otimes(a-1)}\otimes K),\qquad
                 P_\xi H=0,\quad Q_\xi K=0 ,
\end{equation}
omitting the negative order. Indeed a linear functional
annihilating them gives two symmetric matrix polynomials
of degrees $a,a-1$. The first is a multiple of
$\xi\xi^t-|\xi|^2 I$. The entries of this generator have
no common nonconstant factor, so the multiplier is polynomial.
The second polynomial has the form
$M=\xi\odot v-(\xi\cdot v)I$, with symmetric average
$\odot$. In $N=M-\tr(M)I/2=\xi\odot v$, each $N_{ii}$
is divisible by $\xi_i$. Substitute $v_i=N_{ii}/\xi_i$
in the off-diagonal identity, clear the denominators and
set $\xi_i=0$. Thus $v$ is polynomial as well. The two
multipliers have degree $a-2$, with negative degree meaning
zero. They express precisely linear combinations of the
differentiated frozen equations, proving the span assertion.
On compact families finitely many choices with bounded
coefficients suffice, by projecting fixed polarizations to
the symbol kernels locally and using compactness.

First prescribe each free variation of weight $a$ multiplied
by $\rho^a$, so the output is measured in scaled coordinates.
For the frozen operator $L_i^0$ at $x_i$ put
\[
      M_i=L_i^0(L_i^0)^*,\qquad
      T_i=(\det M_i)I-(L_i^0)^*\operatorname{adj}(M_i)L_i^0 .
\]
These are constant coefficient operators with formal adjoints.
The two blocks separate. The operator $T_i$ is homogeneous
of order ten, with symbol at nonzero $\xi$ equal to
$\det M_i(\xi)$ times the projection onto the kernel.
In the variable $z=(x-x_i)/\rho$ apply $T_i(\partial_z)$ to
\[
  H\,(\xi\cdot z)^{a+10}\chi(z)/(a+10)!,
       \qquad K\,(\xi\cdot z)^{a+9}\chi(z)/(a+9)!
\]
in the respective blocks, with a fixed Gevrey bump of
order two supported inside the unit ball and equal to one
near zero. Divide by the nonzero factor for substitution
$\partial_z\mapsto\xi$, and multiply the second output by
$\rho^{-1}$. These generate exactly \eqref{e:polarizations}
at the centre in the scaled derivatives and zero at other
weights. Since the frozen equations allow precisely the free
entries, we get variations $w_i$ prescribing the scaled values
$t_i$ with $L_i^0 w_i=0$ and support in the disjoint balls.
They have derivative bounds
\[
   |\nabla^j w_i|\le C^{j+1}(j!)^2
          (\rho^{-j},\rho^{-j-1})|t_i|
\]
in the two components, allowing $C$ to depend on $q$.
In particular the ten derivatives on the potentials give
room to integrate by parts.

Write $L_b$ for the actual linearized constraints on this
slice and $w=\sum w_i$. We claim, for integers $-2\le j\le q$,
\begin{equation}\label{e:negative_orders}
           \|L_b w\|_{H^j}\le C\rho^{1/2-j}\|t\|_2 .
\end{equation}
In nonnegative orders the principal coefficient difference
from the frozen one costs $O(\rho)$ with each derivative
allowed to lose $\rho^{-1}$. Lower terms have weight at most
one. Thus before differentiation the size is $O(\rho^{-1}|t_i|)$
on each ball, and disjointness proves the estimate. For
$j=-d$ integrate against an $H^d$ test. Each term of size
$\rho^{-1}$ before its coefficient is a scaled derivative
of order at least ten of a bounded potential. Move $d$
scaled derivatives to the product of coefficient and test,
gaining $\rho^d$. In a principal term of size $\rho^{-2}$
with coefficient difference $O(\rho)$, do the same. If
a derivative hits this coefficient, at most $d-1$ hit the
test. Move one more derivative in that term to get the
missing $\rho$, since every positive derivative of the
unscaled coefficient is bounded. Cauchy--Schwarz over the
balls proves \eqref{e:negative_orders}.

Take the single global inverse $R_b$ of
\eqref{e:regular_inverse} starting at $s=-2$. Put
$e=R_b L_b w$. For either derivative of weight $a$ in $e$
its $H^j$ norm, $0\le j\le2$, is at most
$C\rho^{5/2-a-j}\|t\|_2$ by taking order $a+j-2$ in
\eqref{e:negative_orders}. For the scaled derivative $v$
this gives
\[
   \sum_i |v(x_i)|^2
     \le C\rho^{-3}\sum_{j=0}^2\rho^{2j}\|v\|_{H^j}^2
     \le C'\rho^2\|t\|_2^2
\]
by local Sobolev embedding on disjoint balls. Thus $w-e$ is
vacuum to first order and the error in prescribing the scaled
array has norm $O(\rho)$ independently of the number of
positions. Invert that change and use $\rho^a\le1$ to prescribe
the unscaled array.

By the translation bounds for $R_b$, the order $m$ norm of
the resulting right inverse is at most
$C^{m+1}(m!)^{s'}\rho^{-m-c}$, with fixed shifts and
factorial exponent. Indeed conjugate at the fixed level, using
two extra orders for embedding and the bounds on $w_i$.
Return it to the initial inputs by Lemma~\ref{l:transport},
preserving this form of bound. The exponent $s'$ can be
chosen in terms of the common Gevrey order alone, since $q$
only affects the constants of the fixed bumps. Truncate at
$L$ using $m=\lceil J\rceil$. The error in any fixed lower
order has logarithm at most
\[
        -m b_0\log J+s'm\log m+O(m+h) .
\]
For $b_0>s'+2$ this absorbs the fixed order forward estimate
including the square root of the number of positions. Invert
the resulting small perturbation. Using a fixed order of the
bound for the raw coefficient norm proves the proposition.
\end{proof}
\contentspart{Excluding simultaneous failures}
\section{Selecting a centre}\label{s:centre}

We now use two independent arrays of Fourier coefficients.
The first will allow a choice of a good centre for \emph{any}
fixed value of the second. The second will control all changes
in the ball from some finite era onwards, for almost every
sample at \emph{any} fixed value of the first. This order
of the quantifiers is useful because the frequency needed
for prescribing a jet also depends on the preparation scale.

\subsection{A common family in the physical chart}

Use the eight inputs of \eqref{e:eight} for the data $b_\lambda$
of Lemma~\ref{l:launch}. Replace them by a Fourier sum
$\mathfrak u_T$ through $r^{C_*}$. Choose $C_*$ so large that
the errors in \eqref{e:micro} and \eqref{e:global_micro} are
less than half the requirements there. This is possible by
the uniform order two bound of Section~\ref{s:regular_orders}.
Indeed the Fourier tails have decay $C\exp(-c n^{1/2})$,
and Lemmas~\ref{l:transport} and \ref{l:extension} cost only
$e^{P(r)}$ with a fixed number of extra orders. The degrees
in this cost are independent of the cutoff.

Use \eqref{e:weight} with
\begin{equation}\label{e:two_arrays}
 \begin{split}
     a=e^{-r^B},\quad \tau=e^{-r^D},\qquad
     W'_n&=(2+n)^{-1+1/(4S)}e^{-2a n^{1/S}}\quad(n>0),\quad W'_0=1,\\
             \mathfrak u&=\mathfrak u_T+\tau W' y+\tau W x .
 \end{split}
\end{equation}
In this section $x,y$ denote arrays in the real Fourier bases
with the normalizations of Sections~\ref{s:ball} and
\ref{s:regular_marking}. Take $y$ with entries bounded by one and $x$ with
$|x_0|\le 4$, $\|x_n\|\le4\sqrt{m_n}$ for $n>0$.
We use $B,H,\beta$ chosen as in Section~\ref{s:access}, then
take $D>B(1+1/\beta)+3$ also larger than all the fixed
polynomial degrees needed for the early margins.

All these inputs satisfy the hypotheses of
Section~\ref{s:cuts}. Indeed either addition has $C^m$ norm
at most
\[
       \exp(-r^D+C_S(m+1)(r^B+\log(m+2)))
\]
by maximizing the Fourier majorant with a summable reserve.
This gives \eqref{e:smooth_inputs} by splitting at
$m=r^{B/\beta}$. It also proves the two initial smallness
requirements by the same regular estimates as for the
truncation. At each order $m$ one may use
$\log A=C(1+(m+c)^\beta)$ in \eqref{e:regular_order} up to
that order and a fixed reserve. Thus \eqref{e:prefix_input}
holds after the regular changes, with the degree of $P_0$
independent of $B,D,\beta$. The bounds persist on doubling these bounds. At fixed $r$ the inputs have a common Gevrey bound of
order $S$. They are in the physical chart at radius $R_*$,
by \eqref{e:fourier_radius} and $R_*r^{C_*}\to0$. In fact
the positive normalized derivatives of the truncated part
are uniformly small there by its bounded base norm and
finite band.

\subsection{Closed tests and scalar slopes}

Use closed inner cubes in $V$, with arbitrarily small extra
loss, and keep the initial compact sets of Section~\ref{s:prepare}.
For each $J>j_0$ let $E_J^g,E_J^n$ be the terminal positions
of the two occurrences in Section~\ref{s:cuts}, respectively.
Use weak inequalities on all preceding tests and include
equality in the failure. Thus these sets can overlap at
successive stages. For \eqref{e:jet_test} a failure means
$|\partial^\beta P|\ge e^{A_J|\beta|}|P|$ for some listed
$P$ and some positive order through its degree. For the
normal test take the launch in the fixed compact set $Y$,
using the closed gravitational conditions to infinity.
The estimates of Sections~\ref{s:cuts}--\ref{s:waves} hold
unchanged on these sets.

These are compact conditions in position and input on compact
smooth families obeying the stated bounds. For the finite
tests use continuation on fixed branches, with the digit
and ordering margins keeping the branches away from their
boundaries. At each finite stage the list of words is finite.
For the normal condition use the single-label return map
$P_\infty$ from \eqref{e:endpoint}. It is continuous on the
closed set of complete labels, by finite time continuity and
the uniform tail \eqref{e:flow_tail}. For finite time the
cutoffs centred at the varying label are translates of fixed
functions, and we need only finitely many time steps.
Project out the compact launch set and the closed bounded
momentum region. In particular the volumes of these closed
sets are upper semicontinuous in the input. All of these
claims also hold with fixed stricter thresholds for selecting
the centre.

We give a scalar observation which handles multiple zeros.
It allows the direction of differentiation to be sampled
independently of the polynomial. This will save a large
factor in the count when we use many positions at once.

\begin{lemma}\label{l:direction}
Suppose $P$ in \eqref{e:small_slope} has degree $D_1$ in
$d$ variables, with largest absolute coefficient one. Choose
$0<s\le A$, $A\le B\le20A$, with
\[
     |v-\cY_*|\le e^{-B-4s},\qquad
               \log(2+d+D_1+|v|)=o(s).
\]
For a uniform direction vector $e$ in $[-1,1]^d$, with
probability at least $1/2$ for large $A$, some
$Q=D_e^{i-1}P$, $1\le i\le D_1$, satisfies
\begin{equation}\label{e:chosen_row}
      |Q(v)|\le e^{-B-2s}|\nabla Q(v)|,\qquad
                                    \nabla Q(v)\ne0 .
\end{equation}
On the same event there are $0\le a<D_1$ and a point
$v'$ with
\begin{equation}\label{e:real_zero}
       |v'-v|\le e^{-B},\qquad
       D_e^a P(v')=0,\qquad D_e^{a+1}P(v')\ne0 .
\end{equation}
One may replace \eqref{e:small_slope} by the existence of a
complex zero within $e^{-100A}$ of $\cY_*$, or for fixed
dimension and degree bound by $|P(\cY_*)|\le e^{-A^2}$.
\end{lemma}

\begin{proof}
Put $M_*=\max_\beta e^{-(B+3s)|\beta|}|\partial^\beta P(v)|$.
By Taylor expansion at $v$, the coefficient normalization
gives $M_*\ge e^{-(B+4s)D_1}$ for large $A$. If order zero
attains the maximum then
\[
    |P(\cY_*)|\ge(1-o(1))M_*,
   \qquad |\partial^\beta P(\cY_*)|
            \le(1+o(1))e^{(B+3s)|\beta|} M_*,
\]
since the relative tail is bounded by
$\exp(\sqrt d\, e^{-s})-1$. This contradicts any of the
stated hypotheses, with the
same Taylor estimate at the nearby complex zero in that case.

For a maximizing order $b>0$ the homogeneous polynomial
$e\mapsto D_e^bP(v)$ on the cube has supremum in modulus
at least $(b!/b^b)e^{(B+3s)b}M_*$. Indeed use polarization
on the $b$ coordinate vectors of a maximizing derivative
and divide each signed sum by $b$. On any subset of relative
volume $1/2$ the supremum is at least $(Cd)^{-b}$ times the
full supremum. To see this take rays from a maximizing point
to the boundary and use polar coordinates. On some ray the
subset occupies at least $1/(3d)$ of its length, since the
radial density on a unit segment is $d t^{d-1}$. On the
rescaled segment interpolate at $b+1$ such points separated
by $1/(10d(b+1))$, chosen by successively deleting intervals.
The sum of the Lagrange bounds is at most
$(10d(b+1))^b 2^b/b!$. Thus with probability at least $1/2$,
\[
                   |D_e^bP(v)|\ge e^{(B+11s/4)b}M_* .
\]
Maximize $e^{-(B+5s/2)i}|D_e^iP(v)|$ over all $i$.
The maximum exceeds $M_*$, so $i>0$. For
$q(t)=D_e^{i-1}P(v+te)$ this gives
$|q(0)|\le e^{-B-2s}|q'(0)|$ with $q'(0)\ne0$.
Since $|e|\le\sqrt d$, the stronger exponent $B+5s/2$
in the maximization also proves \eqref{e:chosen_row}.

Either $q$ or $q'$ vanishes within $e^{-B-s}$ of zero.
Otherwise, on the interval of this length in the direction
of decreasing modulus, $|q|\le|q(0)|$. The endpoint
derivative would be at most $2D_1^2 e^{B+s}|q(0)|$,
a contradiction. For the endpoint bound interpolate on
the Chebyshev extrema on $[-1,1]$. At 1 the derivatives
of the Lagrange basis polynomials alternate in sign by the
product formula. The sum of their absolute values is therefore
$T'_{D_1}(1)=D_1^2$. Rescale the interval. At a multiple
zero differentiate further until the zero is simple.
This proves \eqref{e:real_zero}.
\end{proof}

\subsection{One position at a time}

Use $B=18A$, $s=A$ in Lemma~\ref{l:direction} here and in
Section~\ref{s:spectral-selection}. In \eqref{e:two_arrays} take $y$
independent uniform on
$[-1,1]$ in each coordinate. We claim that for \emph{every}
fixed $x$, with probability tending uniformly to one as
$r\to\infty$,
\begin{equation}\label{e:centre_bounds}
   \frac{|E_J^g|+|E_J^n|}{|V|}\le e^{-J}
            \qquad\text{in every cell at every }J>j_0 .
\end{equation}
This includes any fixed stricter thresholds just mentioned.

Fix a terminal position and use the first range of
\eqref{e:two_bands}. Condition on $y$ above $L$. The remaining
number of coordinates has logarithm $O(1+\log L)=o(A)$ and
\[
             \min_{n\le L}\tau W'_n\ge e^{-3A},
\]
since $a L^{1/S}\le A$ and fixed powers of $r,J$ are $o(A)$
here. Subdivide each interval evenly at lengths between
$e^{-12A}/2$ and $e^{-12A}$. Work conditionally in one
product box. In a box containing an occurrence replace
$\cY_l$ by its affine expansion $v$ at the box centre with
the times and branch of that occurrence. This is well
defined by Proposition~\ref{p:two_cuts}. Indeed the map
from these raw Fourier coordinates to $C^{s_*}$ has norm
at most $e^{F_J}$ after enlargement. The variation of the
raw differential is thus at most $e^{-12A+F_J}$ and the
value error at most $e^{-24A+F_J}$. In view of
\eqref{e:cut_accuracy}, $|v-\cY_*|\le e^{-22A}$.
By Proposition~\ref{p:rank} the raw differential at the
centre still has least row singular value $e^{-o(A)}$
or larger.

Sample an independent $e$ and use Lemma~\ref{l:direction}.
For any occurrence, with probability at least $1/2$ we can
take $Q$ as in \eqref{e:chosen_row}. The differential in
$y$ includes the weights $\tau W'_n$. Some coordinate $y_i$
therefore satisfies at the occurrence
\[
    |Q(v)|\le e^{-16A}|\partial_{y_i} Q(v)|,\qquad
                             |\partial_{y_i} Q(v)|>0 .
\]
At fixed other coordinates this is a polynomial inequality
on a line. The logarithmic derivative argument of
\eqref{e:jet_volume} bounds the relative length by
$4\deg(P)e^{-4A}$. The number of coordinate choices, affine
readings at this centre, polynomials $P$ and orders $i$
has logarithm $o(A)$ by \eqref{e:degree} and
Proposition~\ref{p:two_cuts}. For fixed $e$ take the union
over these choices, then integrate in $e$ and multiply by
two. Thus the conditional probability is at most $e^{-3A}$
for large $r$. Average over boxes and
discard the conditioning. Integration in position and Markov's
inequality prove \eqref{e:centre_bounds} since
$\sum_{J>j_0}e^{J-3A}=o(1)$.
\section{Polynomial approximation in the high frequencies}
\label{s:taylor}

From now on $r$ is fixed and we use the second range in
\eqref{e:two_bands}. We allow the family \eqref{e:two_arrays}
a small extra closed ball in the ordinary norm at $R_*$,
in the first four components. All inputs still lie in a
common compact smooth family with Gevrey bounds of order $S$.
Indeed \eqref{e:fourier_radius} gives both the derivative
bounds and compactness in the smooth topology. One may keep
\eqref{e:smooth_inputs} with enlarged constants by first
using $m^\beta\gg C_r+\log m$ for large $m$ and then taking
the ball small in the finitely many remaining orders. We
also leave room for the initial strict margins. These upper
bounds are used on convex sets containing the short segments
below.

On a regular strip use $\mathcal J_{q_0}$ as reading for any
fixed weight $q_0$. On a transition
history use $\cY_l$ of Section~\ref{s:cuts}, with the indicated
continuations in the data. Use the first possible failure as
in Section~\ref{s:centre} to guarantee the margins. Write $Y$
for either reading in this section.

\begin{lemma}\label{l:taylor}
The readings preserve Gevrey order in the data. For raw
directions of Euclidean norm at most one through any
frequency $L'\ge1$ put $h'=\log(2+L')$. For directions of
norm at most one in the ordinary space at $R_*$ put $h'=1$.
Then
\begin{equation}\label{e:high_variations}
        |D^jY[v_1,\ldots,v_j]|
             \le e^{jh' F_J}(j!)^S,\qquad j\ge1 .
\end{equation}
Use the neighbourhoods of Section~\ref{s:cuts} with the common
background bounds above, or compact interior parts of the
regular strips. At $S=1$ the continued reading is analytic
on an ordinary ball of radius $e^{-F_J}$.

In particular, take $L'=C_L L$ for fixed $C_L$ and fix $0<\eta<1$.
For a change in this band of norm at most $e^{-c_0 A^\eta}$,
$c_0>0$, Taylor polynomials $L_Y$ of degree at most
$C_5 A^{1-\eta}$ give
\begin{equation}\label{e:polynomial_accuracy}
      |Y-L_Y|+\|D_{\rm raw}Y-D_{\rm raw}L_Y\|\le e^{-100A}
\end{equation}
at the changed input, taking $C_5$ sufficiently large depending
on $c_0$ and $\ep_*$ sufficiently small depending on $\eta$.
The segments are subject to the same background bounds.
\end{lemma}

\begin{proof}
Vary in one direction $v$. We count the variation parameter
as a fourth variable with zero speed, using the inputs
\[
           \mathfrak u+\theta e^{-B h'}v,\qquad
                       -1/2\le\theta\le1/2 .
\]
Here $B$ will be a sufficiently large bound of the class
$F_J$ in \eqref{e:F}. All cubes, times, density and words
are fixed as in Section~\ref{s:cuts}. Since $\log R_l=O(h)$,
the common $P$ in Proposition~\ref{p:transfer} and all its
fixed powers belong to the class $F_J$ at $\sigma=S$,
independently of the order of differentiation.

\subsection*{Regular operations}
In both cases $\|v\|_{C^a}\le e^{C_r(a+1)h'}(a!)^S$.
The input bounds in joint orders $a$ in position and
$\theta$ therefore cost $\exp((a+1)h' F_J)(a!)^S$.
These bounds persist on a regular strip by
Lemma~\ref{l:transport} with $\log A$ there of size $h' F_J$.
Its proof works for joint derivatives. In the frame energy
commute derivatives also in $\theta$ and take $L^2$ in space
at fixed $\theta$. The ordered arrays, the low norms in
the split products and the sum \eqref{e:fact_sum} give the
same estimates. The required bounded low orders hold by
regular smooth dependence, since the rescaled direction
is bounded in every fixed norm for large $J$.
In implicit equations differentiate in $\theta$ together
with the translations or path parameters. The total order
and the factorial inequality are unchanged. This applies
to \eqref{e:chart} and \eqref{e:marking}, proving
\eqref{e:high_variations} for regular readings after
undoing the rescaling.

For transitions we take the high derivatives inside the
physical patch, where they are independent of the extension
across the shell. Up to the cut $j_\sharp$ of
Section~\ref{s:select_region} use the regular frame argument
on the receding physical cubes \eqref{e:protected}.
The flux has the required sign by \eqref{e:horizon}, the
density is analytic by \eqref{e:preparation} and
Lemma~\ref{l:physical}, and all regularity margins on
this first strip are fixed at fixed $r$. The entire patch
shares the early history. Thus the joint Gevrey bounds
hold on an interior cube at this cut, also after the analytic
change back to old labels. For all the subsequent work cubes
impose the additional restriction to a cube about the terminal
label of initial radius $e^{-C r}$ in old labels, receding
at the same speed. It fits the interior by
Lemma~\ref{l:physical} and retains half its radius by
\eqref{e:low_frame} and $R_{j_\sharp}\ge r^9$. This costs
only $O(r)$ more in the negative logarithms of the widths.
The continued normal trajectories lie within these cubes
by \eqref{e:flow_tail}.

\subsection*{The full prefix}
We need the low order neighbourhood of the model jointly
in all four variables. First make the regular estimates with
$B_0=J$ in place of $B$. For $B\ge B_0$ the fields at
cut $j_\sharp$ are the restrictions of that family to parameter
$\theta e^{-(B-B_0)h'}$. Thus their difference from the
constant family at zero is bounded in joint order $12+P^6$ by
\[
                  \exp\big((F_J+B_0-B)h'\big)
\]
with $F_J$ here independent of $B$. Indeed every parameter
derivative supplies the small factor, and for the difference
of values use one such derivative and integration.
All input slopes in \eqref{e:input_slope} remain at most
$h' F_J$.

For large $B$ the inputs are in the persistence neighbourhood
of Proposition~\ref{p:two_cuts}. The joint difference bound
\eqref{e:linear_transfer} at order twelve costs at most
$\exp(h' F_J)$ on any prefix where the joint low order
assumptions hold. Taking $B$ sufficiently large thus preserves
the required neighbourhood of the original model, constant
in $\theta$, by continuity through all the intervals.
Now apply \eqref{e:linear_rate} in the four variables. We get
\begin{equation}\label{e:variation_background}
       \|\partial_\theta^i\state\|_{C^a}
             \le \exp((1+a+i)h' F_J)((a+i)!)^S ,
\end{equation}
with a final enlargement of $F_J$. At the cut the inverse
word is analytic on the required finite jets with radii
at least $e^{-F_J}$ and bounds $e^{F_J}$ by the retained
denominators and \eqref{e:sub}. In
\eqref{e:variation_background} with $a\le F_J$ use
$(a+i)!\le 2^{a+i}a!\,i!$, absorbing the fixed spatial
orders into a further enlargement of $F_J$. Analytic
composition thus proves \eqref{e:high_variations} for the
gravitational part, absorbing also $e^{j B h'}$.

\subsection*{The normal component}
Use the true Hamiltonian on the continued trajectory as
justified after Proposition~\ref{p:two_cuts}. The position
$z(t)$ and momentum $\pi(t)$ in physical coordinates solve
\[
   z(t)=Z-\int_t^{t_l} H_p\,\dd t',\qquad
   \pi(t)=-\dd f(z(t_0))-\int_{t_0}^t H_z\,\dd t' .
\]
The linear path inverse in the continuous norm is bounded.
Given a continuous residual subtract it from the unknown.
The remaining ordinary equation has source bounded in
integral norm by the residual norm times the integral of
the Hessian, bounded by Lemma~\ref{l:launch} and
\eqref{e:flow_tail}. Use the inverse of the forward position
derivative for the linear initial graph and final position
conditions.

Up to $t_a$ the coefficients are regular for fixed $r$.
Thereafter the Hamiltonian divided by $d_3$ is at least
$e^{-F_J}$ on the trajectory. By \eqref{e:geodesic_ratio}
each division costs at most $e^{F_J}$ with the common $d_3$
retained as a factor. Thus \eqref{e:variation_background}
gives a bound $\exp((d+1)h' F_J)(d!)^S$ for total
derivatives of order $d$ in the paths and $\theta$,
including integration since $\log t_l\le F_J$.
The implicit equation has the same bounds after enlargement
by the factorial argument of Lemma~\ref{l:transport}.
The fixed coordinate changes and undoing the rescaling
therefore prove the claim for the momentum as well.

Finally polarization costs at most $e^{O(j)}$. At $S=1$
Taylor's remainder on short segments in the ordinary space
gives the claimed analytic radius, since the same estimates
hold on a slightly enlarged family.
For $L'=C_L L$ choose $\ep_*$ so that
$h' F_J+\log A=o(A^\eta)$. Taylor's formula with degree
$\lceil 300 A^{1-\eta}/c_0\rceil$, also applied to the
differential with one fewer order, gives
\eqref{e:polynomial_accuracy}.
\end{proof}
\section{The volume near simultaneous zeros}\label{s:spectral-volume}

The small values detected at many positions will give
\emph{exact} nearby zeros of a polynomial system. A useful
way to count these events is to maximize a linear function
on the part of a level set in a moving box. The signs of
the normal derivatives then select the relevant faces.
We can also leave some coordinates entirely free.

\begin{proposition}\label{p:tube}
Let $F:\mathbb R^{d+p}\to\mathbb R^m$ be polynomial,
$0\le p<m\le d+p$. Let $\mathcal Z$ be the projection
onto the first $d$ coordinates of its zeros where $DF$
is onto. Suppose the degree is at most $D$ in one group
of variables and at most $E$ in the remaining $s$,
$E\ge D\ge1$. For $X$ uniform in $[-1,1]^d$ and $0<t\le1$,
when $p=0$ we have
\begin{equation}\label{e:spectral-tube}
     \mathbb P\{\dist_\infty(X,\mathcal Z)\le t\}
               \le (C D d/m)^m (E/D)^s t^m .
\end{equation}
With $p$ unrestricted auxiliary variables and $q=m-p$,
\begin{equation}\label{e:tube_free}
     \mathbb P\{\dist_\infty(X,\mathcal Z)\le t\}
               \le (CD)^m (d/q)^q (E/D)^s t^q .
\end{equation}
More generally give the variables integer weights
$1\le r_i\le A$ with $A$ an integer, and assume weighted
degree at most $A$. Put $a_i=A/r_i$ and let $e_q$ denote
the elementary symmetric function. For widths $0<t_i\le1$,
\begin{equation}\label{e:weighted-tube}
 \mathbb P\left\{\inf_{x\in\mathcal Z}\max_{i\le d}
                    \frac{|X_i-x_i|}{t_i}\le1\right\}
       \le C^m e_q(a_1t_1,\ldots,a_dt_d)\prod_{i=d+1}^{d+p}a_i .
\end{equation}
All constants are absolute.
\end{proposition}

\begin{proof}
For a square system of degree at most $D_0$ in $b$
variables the number of nonsingular complex solutions
is at most $(D_0+1)^b$. Indeed any finite collection
persists on adding $\epsilon x_i^{D_0+1}$ to equation
$i$ for sufficiently small nonzero $\epsilon$. Modulo
the new equations every monomial reduces to a combination
with exponents at most $D_0$, by lowering total degree.
Distinct solutions give independent evaluations by
polynomial interpolation.

Write the variables as $(x,u)$ with $u\in\mathbb R^p$.
At level $F=\eta$ maximize $\ell(x,u)-|u|^2$ in
$|x_i-X_i|\le t_i$, for a generic linear form $\ell$.
If this set is nonempty the maximum exists. Fix a subset
$I$ of $k$ free coordinates of $x$ on the relatively open
face containing the maximum. Write $w=x_{I^c}$ for the
fixed coordinates and $y=(x_I,u)$. For almost every
$\eta,\ell$ and almost every $w$ we must have $k\ge q$,
$D_yF$ onto, and a nonsingular solution with multiplier
$\mu$ of
\begin{equation}\label{e:critical_faces}
          F=\eta,\qquad (D_yF)^t\mu+\partial_y|u|^2=\ell_y .
\end{equation}
Indeed apply Sard's theorem at fixed $w$ to $F$ and
to the displayed map of $(y,\mu)$, then Fubini.
Give the multipliers weight $A$. The weighted degrees
are at most $2A$. Replace each variable of weight $r$
by $c+z^r$ for a generic constant $c$, giving each member
of any finite collection of nonsingular solutions a
number of nonsingular lifts equal to the product of
the weights. Thus their number before lifting is at most
\[
          \frac{(2A+1)^{k+p+m}}{A^m\prod_{i\in I}r_i
                                \prod_{i>d}r_i}
              \le C^{k+p}\prod_{i\in I}a_i\prod_{i>d}a_i .
\]

At each such solution all components of
$\ell_w-(D_wF)^t\mu$ are nonzero for almost every
$\ell_w$, by finiteness. Their signs determine
$w-X_{I^c}$ uniquely. Indeed one can vary each fixed
coordinate into the box, adjusting $y$ to stay on
the level by surjectivity. The derivative in this
direction must be nonpositive. For each choice of signs
translate $X_{I^c}$ to $w$ and integrate over
$|w_i|\le 1+t_i$. In summing the translated integrals
each solution is counted at most once, and the allowed
$X_I$ have volume at most $\prod_{i\in I}2t_i$. Summing over $I$
bounds the probability by
\[
  e^{\sum_i t_i} C^p\prod_{i>d}a_i
                     \sum_{k=q}^d C^k e_k(a_1t_1,\ldots,a_dt_d).
\]
All events used here are semialgebraic. The same bound
holds for the original event. First increase the widths slightly
and let generic levels tend to zero. Any regular zero
in the interior persists for all sufficiently small
levels. Apply Fatou's lemma and then decrease the widths.

Now $e_k^{1/k}$ decreases since $e_0=1$ and
$e_k^2\ge e_{k-1}e_{k+1}$ by comparing the binomial
coefficients of each monomial. We may suppose
$C e_q^{1/q}\le1/2$, otherwise \eqref{e:weighted-tube}
is trivial after increasing its constant.
Then $\sum_i t_i<q$. Otherwise summing over ordered
distinct indices gives
$q! e_q\ge\prod_{l=0}^{q-1}(\sum_i t_i-l)\ge q!$.
Summing the geometric bound proves \eqref{e:weighted-tube}.
Finally choose weights $K=\lceil E/D\rceil$ and one in
the two groups, with $A=\lceil DK+E\rceil$.
Each product of $m$ of the $a_i$ is bounded by
$(CD)^m(E/D)^s$. Take $t_i=t$ and use
$\binom dq\le(ed/q)^q$ to obtain the stated special cases.
\end{proof}
\section{Only a short final word needs to be tested}\label{s:suffix}

We make a further use of the success of the earlier tests.
A word through $J$ eras can have degree exponential in $J$.
The last $O(\log J)$ eras have only polynomial degree by the
short sums in \eqref{e:arithmetic}. We show that it suffices
to find a nearby zero for this last part, even when the
offending polynomial has been reduced to lowest terms using
the whole word. The beginning of the word will enter through
a well controlled change of the independent derivatives.

\subsection{Changing the free jet coordinates}

Fix an arbitrary large power $b>0$. At an occurrence of
Section~\ref{s:cuts} let
\[
       j'=J-\lceil C_b\log J\rceil,\qquad B=A/J^b ,
\]
where $C_b$ is sufficiently large, with $r$ now fixed and
$J$ sufficiently large. Write $v_*=\cY_*$ and use the
independent variables $\zeta_m$ of that reading, with
$m=m_J$. Recover a free jet and apply the completed
reflections $S_{<j'}$ to it. Take the independent entries
of the resulting jet through order $\lfloor m/4\rfloor$,
omitting the three undifferentiated intercepts. Here the
same formula \eqref{e:independent} works for $u>0$ on the
free branch with positive first velocity, including when
the remaining velocities are interchanged. The proof of
Lemma~\ref{l:free_jet} uses just the nonzero denominators.
In the normal case include the three components of the
momentum without change. Denote the resulting map by $\Phi$.

\begin{lemma}\label{l:suffix}
At both types of occurrence the following statements hold.
\begin{enumerate}
\item The map $\Phi$ is rational with degrees at most
$e^{CJ}$ over a common denominator nonvanishing in the
complex ball of radius $e^{-B}$ at $v_*$. Its value and first
two differentials are bounded there by $e^B$, and
$D\Phi(v_*)$ has a right inverse of norm at most $e^B$.
\item There is a nonzero polynomial $P$ with a complex zero
within $e^{-100A}$ of $\Phi(v_*)$. The degree and the number
of choices for $P$ are at most $J^{C}$.
\end{enumerate}
\end{lemma}

\begin{proof}
At the earlier index $j'$ the test on the actual word
succeeded. Its independent entries through $m_{j'}$ have
changed by at most $\exp(-R_{j'}/P_1(2+\log R_{j'}))$
at index $J$, by \eqref{e:updates} and \eqref{e:spectral-depth}.
Here $R_{j'}$ exceeds every fixed power of $J$, and this
error is much smaller even than $e^{-A_J}$ by the choice of
$\ep_*$. The words agree through the split by the arithmetic
margins. Thus every tested factor on the earlier word stays
nonzero in a complex ball of radius $e^{-4A_{j'}}$ about
the new entries, by the Taylor bound following
\eqref{e:jet_volume}. The same holds for the divisors in
the initial free recovery, by the initial margins.

In this ball, possibly reduced to radius $e^{-5A_{j'}}$,
the intermediate values and all the reciprocal bounds of
Proposition~\ref{p:coefficient} through the split cost at
most
\begin{equation}\label{e:split_cost}
                       \exp\big((1+A_{j'})J^{C}\big).
\end{equation}
This includes $1/|\Omega|$ at the split, since the first
curvature coefficient of era $j'$ was tested. We may use
the same type of bound for jets through $m$ with even a
fixed multiple of $m$ extra orders when the extra independent
entries are bounded by $\exp(J^{C})$. To see this extend
the independent list by such entries. The initial values
have that bound by \eqref{e:before_test}. Free recovery
costs the same type of bound by Lemma~\ref{l:free_jet}.
The rational formulas for intermediate values use only the
earlier list. Spatial differentiation of these formulas
uses their derivatives in those variables, bounded by
Cauchy's estimate, and products of at most $O(m)$ factors
from the extended jet. Use a sufficiently large extension
to allow all the differentiations. In the intercepts one
sums the shifts with constant reflection matrices, using
the same argument for derivatives of their logarithms.
Their undifferentiated values at the real point satisfy
the same bound. In particular there is no iteration of a
high power of the order in this estimate.

Only differentiated intercepts occur in $\Phi$. They are
rational, since the initial momentum recovery uses only
derivatives of $l$ and all further transformations on
$C,\nu,p$ are independent of $l$. For a common denominator
use products of the initial divisors and the tested factors
on the fixed prefix, with the additional powers needed for
differentiating them. Indeed it suffices first to write
each intermediate value in lowest terms, then differentiate
through $O(m)$ orders and sum the differentiated shifts.
The number of factors and the extra powers for this word
are polynomial in $J$. Lemma~\ref{l:degree} gives the
degree assertion.

For the differential, prolong the free jet at $v_*$ by
putting the unused high independent entries equal to zero.
Compute the image through $3m$ orders, starting for example
with $5m$ orders. Vary its independent entries by the desired
amounts at the indicated orders, keeping all others fixed,
including the three intercept values. Recover its full
variation by Lemma~\ref{l:free_jet}. Apply the differential
of the inverse word and take the initial independent entries
through $m$. This is a right inverse. Indeed the free
constraints hold throughout the forward and reverse
substitutions, and the operations on jets followed by their
inverses give the identity in the orders retained. Each
letter consumes at most two orders, so the unused orders
in both directions suffice. Equivalently one can prolong
to formal free jets before applying the inverses. The cost
of each linearization uses products of polynomially many
bounds of type \eqref{e:split_cost} at known intermediate
jets, by the chain rule. Their product along the word still
has this form. The same bounds for two derivatives of
$\Phi$ follow by Cauchy's estimate. All the powers in these
bounds are independent of $C_b$. As
$A_{j'}\le e^h J^{-C_b\ep_*}$, choosing $C_b$ large proves
part 1, with room in all the inequalities.

For part 2, first suppose a gravitational test fails. The
offending polynomial has a complex zero within $e^{-A_J/2}$
of $v_*$. Indeed in the absence of such zeros divide its
restriction to any complex line of unit direction by the
value at $v_*$. The coefficient of order $i$ would be
bounded by $\binom{D}i e^{i A_J/2}$ by factorization,
where $D$ is its degree. Polarizing gives
$(C D e^{A_J/2})^i$ for each relative derivative, contrary
to failure of \eqref{e:jet_test} since $\log D=O(J)$.

This zero cannot be on an earlier factor. For every
remaining entry of the list we have a rational identity
\[
                 N(v)/D(v)=(N'/D')(\Phi(v)),
\]
where the left side is the full reduced entry and the right
side is computed on the free jets of the final word starting
at era $j'$. This is an identity on independent jets by
free recovery and Proposition~\ref{p:scatter}. Alternatives
in the earlier three swaps do not affect $C,\nu,p$ at the
split, by the flag argument in Proposition~\ref{p:coefficient}.
The right side needs no undifferentiated intercept. After
clearing the common denominator of $\Phi$ on the right,
$N$ divides the resulting numerator and $D$ the resulting
denominator by coprimality. Thus a zero of either gives
a zero of the corresponding nonzero polynomial $N'$ or
$D'$ at the image point. Its distance to $\Phi(v_*)$
is at most $e^{B-A_J/2}$.

For a normal occurrence the final word computes the
pairing with $\pi^\infty$ by the same identity. Its error
is as in Section~\ref{s:cuts}. The coefficient of $\pi_3$
in the pairing is one, so by changing this entry by less
than $e^{-100A}$ one obtains a zero of its numerator.
Finally the product of $1+d_i$ on the final word is at
most $J^C$ by \eqref{e:arithmetic}. The counting argument
and the degree calculation of Lemma~\ref{l:degree} thus
give polynomial bounds even including all final words,
all prefixes of these words and both choices at reversals.
The initial free recovery at the split has polynomial
degree as well. This proves part 2.
\end{proof}

\subsection{The word at a common expansion point}

For fixed $r$ there is a useful improvement on the branch
count of Proposition~\ref{p:two_cuts}. Fix a position. Among
occurrences within $e^{-A^{1/2}}$ of a common input in
$C^{F_J}$, allowing the enlargements in \eqref{e:F}, the
word through era $J$ is unique. There are at most $C_r$
possible continued readings at $l$ at the common input,
using the nearest integer to the specified midpoint.
These assertions concern occurrences of one type at this
position.

Indeed take any two such occurrences. Through era $l$ the
prescribed intervals of the first persist at the second
with the relaxed bounds by the finite variation estimates
of Proposition~\ref{p:two_cuts}. This uses the actual word
with no new tests. The midpoint prescription at the second
occurrence makes the same branch choices. To see this by
induction, use the field differences at fixed cuts and
then vary the times within the margins of the gaps as in
Section~\ref{s:angle_extension}. The map from a time at
the start of an era to the next such time depends on the
earlier word and the fields evaluated at that time. Its
first derivatives in time and data, including those of
all intervening cuts, cost at most $e^{F_J}$ by the same
estimates, since through $l$ all denominators, widths,
lengths and inverse digit margins have these bounds.
The product through $l$ steps still gives errors at most
$e^{-A^{1/2}/2}$. Thus all choices agree by the margins and
there are at most two rounded times at $l$.

The unrounded angles there differ by at most
$e^{-A^{1/2}/2}$ after allowance for the same estimates.
Each is within $e^{-20 e^{2h}}$ of its angle at $J$ by
\eqref{e:cut_accuracy}, also valid without rounding.
On the first occurrence the digits and ordering through
$J$ have a neighbourhood in the angle of radius at least
$e^{-CJ}$ by \eqref{e:digit_margin}, \eqref{e:arithmetic}
and the fractional linear formulas. This gives the same
whole word, hence the same map $\Phi$. Finally, for the
normal reading at each possible rounded time we still
allow the $e^{P_1(r)}$ choices from the local inversion
in the proof of Proposition~\ref{p:two_cuts}. This proves
the count.
\section{Simultaneous control of late failures}\label{s:spectral-selection}

We can now account for the small losses of position volume.
A single perturbation causing a large loss must satisfy many
conditions at separated positions. The perturbation may be
chosen after seeing all the random coefficients. Only a
middle range of frequencies will require any restriction on
this choice.

\subsection{The range of frequencies used in one test}

Keep $r$ fixed. Use the smooth compact family of
Section~\ref{s:taylor}, allowing a small ordinary ball in all
eight inputs with the same Sobolev normalizations. The proof
there applies unchanged with this enlargement. Use the second
range of \eqref{e:two_bands} and put
\begin{equation}\label{e:middle}
 \begin{gathered}
 L=A^S,\qquad \rho=J^{b_0}/L,\qquad
     L_1=C_L L,\qquad a C_L^{1/S}>400,\\
 b_c=3b_0+10,\qquad L_c=L/J^{b_c},\qquad L_0=L^{3/5} .
 \end{gathered}
\end{equation}
Use the sample size and volume fraction
\begin{equation}\label{e:sample}
        N=\lfloor L^3/J^{3b_0+5}\rfloor,\qquad
        \delta_J=J^{-2}.
\end{equation}
Thus $N\rho^3=o(\delta_J)$ and $J L_c^3=o(N)$.
The following two tests will use the same estimate.
\begin{enumerate}
\item Use either of the sets $E_J^g,E_J^n$ of
Section~\ref{s:centre} in a fixed terminal cell.
\item On any one of the regular strips of
Section~\ref{s:countable}, on a compact subset of its
domain of data, use the set of positions where
\begin{equation}\label{e:regular_test}
        |P(\mathcal J_{q_0})|\le e^{-2 A^2}.
\end{equation}
Here $q_0$ and a degree bound are fixed. We allow any one
time in the strip and any real polynomial within this bound
whose largest absolute coefficient is one. The time and
polynomial must be common to all positions.
\end{enumerate}
In the second test take flat volume in the regular labels.

Write $\mathfrak u_{\rm mid}$ for the raw coefficients in
$L_c<n\le L_1$. In these coordinates suppose the allowed
inputs are related to a random vector $X$ by
\begin{equation}\label{e:allowed_middle}
 \begin{gathered}
      |\mathfrak u_{\rm mid}-\cT(z,\xi)|\le e^{-120A},\qquad
      |z-X|_\infty\le J^{-T},\qquad
      \xi\in[-1,1]^{p_1},\\
     X\in[-1,1]^d,\qquad d+p_1\le J L^3,\qquad p_1\le N/16 .
 \end{gathered}
\end{equation}
The law of $X$ has density at most $e^{o(N)}$ relative to
the uniform probability. Allow a list of $e^{o(N)}$
polynomial maps $\cT$ of bounded degree, affine in $z$ for
fixed $\xi$, chosen independently of $X$. For each map specify
a fixed subspace $H$ of the raw frequencies $n\le L$ of
codimension at most $N/8$. At the permitted parameters
$D_z\cT$ must have a right inverse on $H$ of norm at most
$e^{3A}$. Here $H$ has zero components
for $n\le L_c$, and its vectors are extended by zero above
$L$. Thus the omitted low modes count towards the codimension.
There are no restrictions of type \eqref{e:allowed_middle}
on the other frequencies. We use compact families of allowed
choices with closed conditions.

\begin{proposition}\label{p:selection}
There exists $T_0$ such that for each fixed $T\ge T_0$ and
all sufficiently large $J$ the probability that \emph{some}
allowed input has a tested set of relative volume at least
$\delta_J$ is at most $e^{-N\log J}$. The same $T_0$ works for
every regular strip and every fixed weight and degree bound,
with the starting index allowed to depend on them.
\end{proposition}

\begin{proof}
In the transition case subdivide the terminal cell into
finitely many equal subcubes each contained in a ball of
radius $d_0$ as in Section~\ref{s:waves}. A loss of fraction
$\delta_J$ in the cell implies at least the same relative
loss in some subcube. Work in one such subcube throughout
the joint variation argument, so a single cone of escaping
waves works at all the positions. In the regular case use
the whole slice.

Fix $N$ positions in this domain separated by more than
$10\rho$ in the original labels in the transition case and
in slice labels in the regular case. We first estimate the
probability that all these positions lie in the tested set
for a single input.

\subsection*{Reduction to finitely many polynomials}

Approximate the low frequencies $n\le L_0$ on an $e^{-140A}$
mesh in raw coordinates and set those above $L_1$ to zero.
The log count for the low part is
\begin{equation}\label{e:mesh}
           O_r(A(1+L_0^3))=O_r(A^{1+9S/5})=o(N).
\end{equation}
For the regular test also mesh the time with step $e^{-140A}$
and the polynomial coefficients with step $e^{-3 A^2}$,
retaining a coefficient of modulus one. This adds $O(A^2)$
to the log count, still $o(N)$ even for $S=1$. At the original
reading the meshed polynomial has magnitude at most $e^{-A^2}$,
by the uniform bounds on the regular strip.

Use the meshed low part alone as expansion point. The
discarded tail and the low frequency errors cost at most
$e^{-115A}$ in $C^{s_*}$ by \eqref{e:fourier_radius}, since
$s_*\le F_J$ and $F_J\log L=o(A)$. Here and below fixed
powers of the number of coefficients in the band and the
norm of the map from the band to $C^{s_*}$ are bounded by
$e^{F_J}$ after enlargement. In particular, throughout
$L_c<n\le L_1$ the error in \eqref{e:allowed_middle}
costs at most $e^{-115A}$ in this order too. The part in
$L_0<n\le L_1$ has raw norm at most $e^{-c A^{3/5}}$.
Truncating the input and meshing the low part preserve
the uniform Gevrey bounds of Lemma~\ref{l:taylor}, including
along the segment from the expansion point. Fourier projection
does not increase the ordinary norm, and the errors on the
low part are negligible there.

Write $(u,v)$ for the raw increments at this expansion
point up to $L_c$ and from there through $L_1$, respectively.
At the witness let $u$ take its exact value including
the low frequency mesh error and substitute $v=\cT(z,\xi)$.
Thus $u$ will use only $O(L_c^3)$ free coordinates and
\begin{equation}\label{e:relative_band}
             |v|\le e^{-5G},\qquad G=A/J^{b_c+1}
\end{equation}
by \eqref{e:fourier_radius}, since $a L_c^{1/S}/G\to\infty$.
All the following accuracy and differential estimates concern
this input. There is no requirement at arbitrary parameters
in the boxes.

For each position take the Taylor polynomial $L_i(u,v)$ of
the reading as in \eqref{e:polynomial_accuracy} with $\eta=3/5$.
The reading
is $\cY_l$ with the word and integer time of the occurrence,
or the regular jet at the meshed time. The continuation to
the common expansion point is available by
Proposition~\ref{p:two_cuts} or regular Cauchy stability.
In the former case there are at most $C_r$ choices there
by Section~\ref{s:suffix}, as the distance in $C^{F_J}$
is below $e^{-A^{1/2}}$. Denote by $v_{*,i}$ the reading at
the occurrence and by $Y_i$ the continued reading at $l$
at the actual input, or use the actual regular jet for both.
Then
\begin{equation}\label{e:middle_accuracy}
   |L_i-v_{*,i}|\le e^{-80 A},\qquad
        \|D_{\rm raw} L_i-D_{\rm raw}Y_i\|\le e^{-80A} .
\end{equation}
The derivatives are in raw coefficients through $L_1$
\emph{before} substitution. Use \eqref{e:cut_accuracy}
for values, and the second derivative estimates for the
tail and time changes. Apply the Taylor estimate first
to the actual truncated input. On the complex ball
$|(u,v)|\le 2e^{-c A^{3/5}}$ the first two derivatives of
the Taylor polynomial cost at most $e^{o(G)}$, by summing
\eqref{e:high_variations} with
$F_J\log(2+L_1)+S\log A=o(A^{3/5})$. This pays for the last substitution error.

\subsection*{Two degree bounds}

Use the map $\Phi_i$ of Lemma~\ref{l:suffix} with
$b=b_c+5$, or the identity for a regular test. Define
$\mathcal L_i(u,v)$ by taking
\[
                       \Phi_i(L_i(u,\zeta v))
\]
through degree $\lceil J^{b_c+3}\rceil$ in the scalar
$\zeta$ at zero and then setting $\zeta=1$. This is a
polynomial in $v$ of degree at most $\lceil J^{b_c+3}\rceil$
with rational coefficients in $u$ of degrees at most $e^{CJ}$
over a common denominator. Indeed before taking the series
the numerator and denominator have degrees at most $e^{CJ}$
by Lemmas~\ref{l:taylor} and~\ref{l:suffix}. The denominator
at $\zeta=0$ raised to one plus the truncation degree suffices,
with a corresponding increase of the numerator degree.

To justify the series at our input, allow further raw changes
of size $e^{-8A}$ and $|\zeta|\le e^G$. The argument of
$\Phi_i$ remains within $e^{-2G}$ of $v_{*,i}$ by
\eqref{e:middle_accuracy}, \eqref{e:relative_band} and the
derivative bounds on $L_i$. This is well within the radius
$e^{-B}$ of Lemma~\ref{l:suffix}, as $B=A/J^b=o(G)$.
The denominator does not vanish there. Cauchy's estimate in
$\zeta$ gives a truncation error less than $e^{-150A}$
on this ball, since $G J^{b_c+3}=A J^2$. Applying the estimate
in the raw variables on the smaller ball of radius $e^{-10A}$
bounds the errors also through two derivatives by $e^{-100A}$.

Consequently, writing $\mathcal L=(\mathcal L_i)_{i\le N}$,
we have at the witness
\[
   |\mathcal L_i-\Phi_i(v_{*,i})|\le e^{-70 A},\qquad
   D_{\rm raw}\mathcal L_i
       =D\Phi_i(v_{*,i})D_{\rm raw}Y_i+O(e^{-70A}).
\]
On the ball of radius $e^{-10A}$, $\|D^2\mathcal L\|\le e^{o(A)}$
by these same bounds. The joint raw differential through
$L$ has a right inverse at the witness of norm $e^{o(A)}$.
Indeed the original readings have such an inverse by
Propositions~\ref{p:rank} and~\ref{p:regular_rank}. Compose
it with the direct sum of the right inverses of the $D\Phi_i$
and absorb the error, whose norm is at most $C\sqrt N e^{-70A}$.

\subsection*{A regular zero for each simultaneous occurrence}

At each position use the polynomial of Lemma~\ref{l:suffix}
or the meshed regular polynomial, normalized by its
largest coefficient. Independently sample the directions
of Lemma~\ref{l:direction}. With probability at least $2^{-N}$
there are polynomials $Q_i$ of the form in \eqref{e:real_zero},
one per position, each with a regular zero at distance at most
$e^{-18A}$ from the corresponding $\mathcal L_i$. Here
$\log(2+|\mathcal L_i|)=o(A)$ by the preceding bounds.
The target changes have combined norm at most $\sqrt N e^{-18A}$.

We can realize all these changes at once by a raw
displacement through $L$ of norm at most $e^{-16A}$, with
$\mathcal L$ still a submersion. Indeed apply a right inverse
of the differential to the target change minus the Taylor
remainder. This map of the displacement ball into itself
has Lipschitz constant less than $1/2$ by the Hessian bound.
The projection of the displacement onto $H$ can be produced by
changing $z$ by at most $e^{-13A}$, using affinity and the
right inverse for $D_z\cT$. For the rest include the
coordinates on $H^\perp$ through $L$ in an orthonormal
basis, using first all the coordinates $u$ through $L_c$,
then additions to $v$ up to $L$ in the remaining orthogonal
directions. All these parameters fit in $[-1,1]$, since
$u$ already had small raw norm. Thus the equations
\begin{equation}\label{e:many_rows}
                  Q_i(\mathcal L_i)=0\quad(1\le i\le N)
\end{equation}
have a regular zero in the enlarged parameterization, with
$z$ within $2J^{-T}$ of $X$. In fact the combined linear
variations in $z$ and the new parameters reach the whole
raw space through $L$, and the $Q_i$ are regular in disjoint
output blocks. Clearing denominators preserves regularity
at this zero. This use of simple real zeros avoids any
estimate of the size of their gradients.

\subsection*{The probability estimate}

Use \eqref{e:tube_free} with $m=N$, $t=2J^{-T}$ and
$p\le N/16+N/8$. For fixed directions the number of
discrete choices of polynomials, derivative orders and
branches per position is at most $J^{C}$ for large $J$,
by Section~\ref{s:suffix}. The degrees in the system
\eqref{e:many_rows} after clearing denominators are
\[
   D\le J^C\quad\text{outside }u,\qquad
   E\le e^{CJ}\quad\text{in the }s=O(L_c^3)
                                    \text{ variables }u .
\]
The substitution for $v$ costs only a bounded factor in
$D$. In the regular case all fixed orders and constants
are absorbed for sufficiently large $J$.

Take the union over these choices, meshes and the list of
maps, integrate over the directions and multiply by $2^N$.
This is valid even with many possible witnesses. For each
successful $X$ we can use any one witness to lower bound
the probability in the directions of the finite union.
Since $(d+p)/N$ grows at most polynomially and $s\log E=o(N)$,
the log probability, allowing also for the density of $X$,
is at most
\begin{equation}\label{e:many_log}
             C N\log J +o(N) -(N-p)T\log J .
\end{equation}
A fixed $T_0$ suffices to make this at most
$-2N\log J+N\log(\delta_J/2)$, by \eqref{e:sample}.
The coefficient of $N\log J$ can be chosen independently of
the regular strip, weight and degree bound.

Now sample positions independently in the subcube or slice.
For each $X$ with a witness of volume fraction at least
$\delta_J$, the probability of sampling $N$ positions in
that set with the required separations is at least
$(\delta_J/2)^N$. At any step the excluded volume fraction
is bounded by $C_r N\rho^3$, using the fixed label changes.
All these events are measurable. For the original occurrence
conditions use compact projection and the upper semicontinuity
in Section~\ref{s:centre}, with compact coefficient and time
sets on regular strips. Strict separation is a countable
union of closed conditions. At fixed positions use compact projection for the polynomial
systems, exhausting the regularity condition by closed
lower bounds on the sum of squared maximal minors. Thus
we may integrate the estimate for fixed positions and divide
by $(\delta_J/2)^N$. The bound $e^{-2N\log J}$ so obtained
absorbs the fixed number of subcubes, proving the proposition.
\end{proof}
\section{The open ball}\label{s:open}

\subsection{Choosing the subspaces}

We prove Theorem~\ref{t:spectral-main}. We allow more generally
$m_n=\dim H_n$, $4\le r_n\le m_n$ and
\begin{equation}\label{e:spare_dimensions}
       \dim V_n=r_n,\qquad
    \sum_{0<n\le L} r_n=O\big(L^3/(\log L)^{3b_0+2q+12}\big).
\end{equation}
The sum here is over distinct lengths. In each $H_n$ first
choose an orthonormal frame $Y_n$ of $r_n-4$ columns. It may
have rotation invariant law or even be prescribed. In its
orthogonal complement choose an independent uniform orthogonal
basis $O_n$, regarded as an isometry from $\mathbb R^{m'_n}$
where $m'_n=m_n-r_n+4$. For the first four inputs in
\eqref{e:two_arrays} take
\begin{equation}\label{e:random_subspace}
   x_n=\sqrt{m_n/m'_n}\,O_n X_n,\qquad
   V_n=\ran[\,x_n,Y_n\,] .
\end{equation}
Here $X_n$ is an $m'_n\times4$ matrix of independent uniform
entries on $[-1,1]$, conditioned so that the four singular
values of $x_n/\sqrt{m_n}$ lie in $[1/3,1]$. Make the choices independently
at distinct lengths. For the constant modes and the four
auxiliary inputs use independent uniform entries of $x$
in $[-1,1]$. Take $y$ as in Section~\ref{s:centre},
independently of all these variables.

The conditioning probability at any length exceeds an
absolute positive constant. Indeed $X_n^t X_n/m'_n$ tends
in probability to $I/3$ as $m'_n\to\infty$. For each remaining
dimension one interior choice is obtained by repeating a
$4\times4$ orthogonal matrix with entries $\pm1/2$ down the
rows, filling leftover rows with zeros. Its normalized
singular values are at least $1/\sqrt7$. Thus through $L_1$
the density cost relative to independent cubes is at most
$e^{C L_1^2}$ since $n^2$ is an integer. Also $\|x_n\|\le4\sqrt{m_n}$
including the auxiliary columns. By rotation invariance the $V_n$ have
the law of Theorem~\ref{t:spectral-main} for uniform frames. For fixed
frames we get uniform four-dimensional extensions.

\subsection{Independence in the presence of the perturbation}

Condition for now on $y$ and the frames $Y_n,O_n$. Use
the input $\mathfrak u^\circ$ of \eqref{e:two_arrays} with
\eqref{e:random_subspace}, and denote its physical part by
$w^\circ$. Fix $T\ge\max(1,T_0)$ in Proposition~\ref{p:selection}
and choose an integer $q>T+3b_0+20$.
In forming $K_n$, one can choose the isometries after
seeing all the Fourier coefficients. We first show how
few choices suffice at the required precision.

Consider all changes at fixed auxiliary inputs given by
\begin{equation}\label{e:ball_changes}
    w'=w^\circ+v+g,\qquad
       |v_0|+\sup_{n>0}\frac{\|v_n\|_n}{\sqrt{m_n}\,W_n}
                       +|\ell^q g|_{S,R_*}<\tau\eta_0 .
\end{equation}
We take $\eta_0>0$ small. For the middle band let
$K=\lceil J^{2q+4}\rceil$. Each $v_n/(\tau W_n)$ is within
$\eta_0\sqrt{m_n/K}$ in Hilbert norm of an average of $K$
terms
\[
            T_j B_j,\qquad B_j\in V_n^4,\quad
                                  \|B_j\|\le\eta_0\sqrt{m_n}.
\]
Indeed sample a convex representation independently $K$
times. The mean squared error is bounded by
$\eta_0^2 m_n/K$. Resolve $B_j=x_n M_j+Y_n H_j$.
By the singular value bound, $\|M_j\|\le3\eta_0$
and $\|H_j\|\le\eta_0\sqrt{m_n}$. Mesh the operators $T_j$
and matrices $M_j$ in operator norm to $J^{-q-2}$.
A single term costs $O(J)$ in log count. For a flat
isometry take a signed permutation and a translation, the
latter with Lipschitz cost $O_r(n)$ in this norm. Retain
the bounds on $M_j$ in the mesh.

Thus, allowing choices independently at every length, put
\begin{equation}\label{e:matrix_changes}
 \begin{split}
    \mathcal S_n B&= B+K^{-1}\sum_j T_j B M_j,\qquad
                   \|\mathcal S_n-I\|\le1/4,\\
    w'_n&=w^\circ_n-\tau W_n x_n
         +\tau W_n\left(\mathcal S_n x_n+
                     K^{-1}\sum_j T_j Y_n H_j\right)
                         +(\Delta\mathfrak u)^{\rm phys}_n .
 \end{split}
\end{equation}
Here and below the $T_j,M_j,H_j$ on a shell refer to its
own choices. In $\Delta\mathfrak u$ allow arbitrary changes
of the eight functions subject in the band to
\begin{equation}\label{e:spectral-reserve}
    \sum_{L_c<n\le L_1}
        \|(\Delta\mathfrak u)_n/W_n\|^2
                           \le \tau^2 L^3 J^{-2q}.
\end{equation}
Use just this change for the auxiliary columns. This
allowance covers both the approximation errors and $g$
in \eqref{e:ball_changes}, with any fixed factor of slack
by reducing $\eta_0$. Indeed use $\sum_{n\le L_1}m_n=O(L^3)$,
the dyadic estimate of \eqref{e:fourier_radius} and
$\ell_n\asymp J$ on the band. We require the inputs to
be in the common family of Section~\ref{s:spectral-selection}.

The relative changes in \eqref{e:spectral-reserve} can be large in
individual coordinates. To apply Proposition~\ref{p:selection},
take $X$ to consist of the $X_n$ and the auxiliary cube
variables in the band. In these variables form shifts
\[
     U_n=\sqrt{m'_n/m_n}\,
          O_n^t\,\mathcal S_n^{-1}
                 \left(\frac{(\Delta\mathfrak u)^{\rm phys}_n}{\tau W_n}\right)
\]
and for the auxiliary columns divide simply by $\tau W_n$.
Account for the components parallel to $Y_n$ after inversion
by adding $\mathcal S_n(Y_n H'_n)$ inside the parentheses
in \eqref{e:matrix_changes}, with $\|H'_n\|\le L^2$.
Now use \eqref{e:matrix_changes} with $\Delta\mathfrak u=0$
and $X$ replaced by $X+U$. Here $w^\circ_n-\tau W_n x_n$
is fixed under the conditioning. Across the band
$|U|^2\le C L^3 J^{-2q}$. At most
\[
           C L^3 J^{-2(q-T)}=o(N/J)
\]
entries can exceed $J^{-T}$ in modulus. Treat these shifts
as extra free parameters in $[-L^2,L^2]$. Their possible
supports form a list of size $e^{o(N)}$ since the logarithm
of the number of coordinates is $O(J)$. Incorporate all
remaining shifts in the variable $z$ of
\eqref{e:allowed_middle}.

The log count of all the meshes is $O(J K L_1^2)=o(N)$.
After rescaling to unit boxes we have affine maps with
at most $4(K+1)\sum_{n\le L_1}r_n=o(N)$ parameters in the
$H_j,H'_n$, by \eqref{e:spare_dimensions}. Use for $H$ the
physical images under $\mathcal S_n$ of the columns
orthogonal to $Y_n$ and all auxiliary directions, for
$L_c<n\le L$. This is fixed for each choice in the list,
with codimension at most $C(1+L_c^3)+4\sum_{n\le L}r_n=o(N)$.
The right inverse in $z$ costs at most
\[
                C\max_{n\le L}1/(\tau W_n)\le e^{3A}
\]
since $a<1$. The dimension is $O(L_1^3)$ and $L_1^2=o(N)$,
so the density bound suffices. If one uses only $T_j=I$
in defining $K_n$, a single summand suffices, and the
power $3b_0+7$ suffices in \eqref{e:spare_dimensions}.

\subsection{All regular regions}

By summability, almost surely from some index onwards every
allowed input has both transition losses at most $\delta_J$
in every cell. The same holds for each regular test, with
an index depending on its compact set, weight and degree.
We use the countable covering in Section~\ref{s:countable}
and all integer bounds on weight and degree. In particular
for every input in \eqref{e:ball_changes}, on every slice of
these strips, the zero set of \emph{any} nonzero polynomial
in the free jets has zero slice volume. This assertion holds
simultaneously for all the real coefficients, by the mesh
in the proof of Proposition~\ref{p:selection}.

Apply this to $P_{\rm curv}$ of Section~\ref{s:intrinsic}.
Fubini in the regular times and coverage by the strips
give the coordinate assertion almost everywhere in the
maximal development. Any local Killing field annihilates
$\mathcal Q$ by invariance under its flow, hence vanishes by
continuity.

More generally any polynomial scalar contraction of the
curvature and a finite number of its covariant derivatives
which is nonzero on some vacuum jet is nonzero almost
everywhere. The Gaussian evolution eliminates successive
normal derivatives, leaving a rational function in a finite
regular jet. If volume forms are allowed the result lies
in the same field with $\sqrt{\det\gamma}$ adjoined.
One can clear this root by multiplying by the conjugate.
Indeed $\det\gamma$ is linear with nonzero leading coefficient
in the free variable $\gamma_{11}$, hence is not a square
in this field. The resulting numerator is therefore a
nonzero polynomial, and the denominators from the metric
and the constraint recovery do not vanish.

\subsection{Completion of the proof}

Remove the conditioning. For almost every choice of the
second array $x$ and its frames, the preceding conclusions
hold for almost every $y$ by Fubini. At each such $x$ there
is a positive probability in $y$ for \eqref{e:centre_bounds}
by taking $r$ large initially. Fix a common choice. This
works for almost every prescribed sequence of subspaces under
the stated law. Indeed one can take a countable union of compact
sets of such second arrays and frames of total measure one,
then project the compact sets to the subspaces.

Choose $J_*$ large enough for the simultaneous transition
bounds and so that the sum of the two losses after $J_*$
is arbitrarily small. Retain also the conclusion for
\eqref{e:spectral-reserve} at each such $J$ for use below. At the
finitely many earlier tests $j_0<J\le J_*$ upper
semicontinuity gives the bounds $2e^{-J}$ in a fixed smooth
neighbourhood, by \eqref{e:centre_bounds}. Use a sufficiently
small ball in \eqref{e:ball_changes} to stay in it. All
arithmetic losses, including the initial choice, are
controlled by \eqref{e:cell_choice} and \eqref{e:arithmetic_tail}.
Thus in each cell all but $O(\epsilon)$ of the terminal
volume reaches infinite time and passes every gravitational
test. The set of positions on these histories admitting a
normal launch in $Y$ with a first failed pairing also costs
at most $O(\epsilon)$. We can retain a compact subset $K$
of the complement of all the failures with the same loss,
using inner regularity. Include equality among the failures,
so the inequalities at each finite stage have strict margins
on this compact set.

Use the auxiliary flow based on $K$ for the normal launches.
By Lemma~\ref{l:launch} and \eqref{e:normal_lipschitz} the
retained initial set
\[
                       \{y\in Y: Z(y)\in K\}
\]
loses only $O(\epsilon)$ of the initial volume, and the
trajectory from each such $y$ is a true geodesic by
\eqref{e:real_hamiltonian}. The initial positions on the
marked surface of mean curvature $-1$ are $\psi(y)$.
In $y$ coordinates the volume density is uniformly close to
one by the small tilt and the regular estimates. On the
short segment between the two initial surfaces the Kasner
eigenvalues have distinct moduli and the index stays away
from both counting cuts, by compactness and closeness to
the initial constant slice. Thus the choice of surface does
not alter the record.

Propositions~\ref{p:count} and~\ref{p:taub}, and
\eqref{e:proper}, give oscillatory ends. The angle of the
normal is the composition of the smooth extension in
Section~\ref{s:angle_extension} with $Y_o$, the position
map $Z$ and the marking inverse. Its differential is nonzero
on the retained compact set. By the change of variables
theorem and ergodicity of the Gauss map, almost all its
records are typical. Restrict to a compact set of these
launches with arbitrarily small further loss. The annuli
are treated by Section~\ref{s:phase_volume}. Taking the
initial loss allowances small gives all the stated fractions.

Finally $w^\circ$ belongs to $\cE$ since $x_n$ has its
columns in $V_n$ and $W'$ decays faster than $W$.
In fact for all $w'$ in a sufficiently small ordinary ball in
$E_{R_*}$ about $w^\circ$, on each sufficiently late dyadic block,
\begin{equation}\label{e:saturation}
        c\tau^2 D^3\le
          \sum_{D\le n<2D}\|w'_n/W_n\|^2\le C\tau^2 D^3 .
\end{equation}
Indeed the estimate for the centre follows from the singular
values and the lattice count $\sum_{D\le n<2D}m_n\asymp D^3$.
The bounds persist by \eqref{e:fourier_radius}. This excludes
all larger radii in view of Section~\ref{s:windows}.
This proves Theorem~\ref{t:spectral-main}. \hfill$\square$
\contentspart{Measurements at fixed regularity}
\section{Matching all the digits}\label{s:matching}

Fix a member $d_0$ of Theorem~\ref{t:spectral-main} and let $d$
tend to it as in Theorem~\ref{t:match}. The corresponding
eight inputs converge smoothly. Indeed $J$ is continuous,
the four auxiliary functions are fixed, and the inputs lie
in a compact smooth family. The argument below also applies
when the auxiliary inputs vary and converge smoothly and
the three losses of terminal volume, arithmetic, gravitational
and normal, have uniform summable tails.

\subsection{A common set of final positions}

Choose the compact set $A_0$ of normal launches in the proof
of Theorem~\ref{t:spectral-main} with strict volume margin, and write
$K_0$ for its image in terminal positions. Work in each
of the cells in physical coordinates. The map from $A_0$
to $K_0$ is the restriction of a smooth diffeomorphism of
neighbourhoods by \eqref{e:normal_lipschitz} and the marking.
Indeed the differential is invertible and the map is
injective on the compact set, which suffices after shrinking
the neighbourhood. Denote the inverse on these neighbourhoods
by $B_0$. We show that there exist compact $K'_d\subset K_0$
and smooth extensions on fixed neighbourhoods of $K_0$ such
that
\begin{equation}\label{e:common_endpoints}
 \begin{gathered}
     |K_0\setminus K'_d|\longrightarrow0,\qquad
      B_d\longrightarrow B_0,\qquad
      \widetilde U_d\longrightarrow\widetilde U_0
                                     \quad\text{in }C^\infty .
 \end{gathered}
\end{equation}
On $K'_d$, $B_d$ gives genuine normal launches for $d$
with the indicated terminal positions. Their records are
given by $\widetilde U_d$, a submersion there.

First retain just the gravitational and arithmetic tests
on $K_0$. Every fixed finite part persists there, by
compactness, the strict margins and finite time continuous
dependence. The remaining losses are bounded uniformly by
the tails of \eqref{e:arithmetic_tail} and
Proposition~\ref{p:selection}. Thus we have a compact
subset $K^g_d$ of $K_0$ of complete labels missing a volume
tending to zero, by inner regularity. The initial label
restriction in \eqref{e:cell_choice} is common.

Extend the angle as in Section~\ref{s:angle_extension} and
compose with $Y_o$. For each fixed finite part we may
use the same cutoffs as for $K_0$, with support strictly
inside the domains of continuation. On these supports
the same branches remain available for nearby data, and
all the finite derivatives converge. Use these common
cutoffs up to an index tending to infinity sufficiently
slowly that through the first $m$ terms the sum of the
differences in $C^m$ is at most $1/m$ when stopping at $m$.
Use cutoffs about $K^g_d$ thereafter. By \eqref{e:angle_tail}
and its cutoff estimates this gives the asserted smooth
convergence, with agreement on $K^g_d$.

In the auxiliary Hamiltonian flow from $t_a$ use the same
construction. Through a fixed number of unit intervals use
the spatial cutoffs for $K_0$, and subsequently those about
$K^g_d$. Again let the number increase sufficiently slowly.
The finite phase maps converge smoothly on common phase boxes,
and the tails converge uniformly to the identity to each
fixed order by \eqref{e:flow_tail}. A trajectory traced back
from $K^g_d$ stays where both choices of spatial cutoff are
one. Thus the resulting position map from the initial graph
has the correct inverse at every such terminal point near
our chosen branch. Compose its local inverse with the
harmonic marking. This gives $B_d\to B_0$ smoothly, by the
inverse function theorem on a slightly smaller fixed
neighbourhood.

Here the initial set $Y$ of Lemma~\ref{l:launch} need not
be open. We must still make sure the new initial positions
lie in it before applying the normal loss estimate. Put
$y_d=\psi_d^{-1}\circ B_d$. For every bounded measurable
set $E$ of initial labels,
\[
           \one_E\circ y_d\longrightarrow\one_E\circ y_0
                                        \quad\text{in }L^1(K_0)
\]
by approximation by continuous functions and uniform
bounds on the inverse Jacobians. Taking $E=Y$ costs a
volume tending to zero. On the retained branch the first
finitely many momentum tests persist by continuity of the
terminal momenta and the affine pieces. The remaining losses
have the uniform summable bound already proved, since now
the launches are in $Y$. After taking a compact subset
again we have \eqref{e:common_endpoints}. On it the flow
solves the true geodesic equation. This proves the claim.

\subsection{The change of launch positions}

Near $K_0$ use the field
$W=\nabla\widetilde U_0/|\nabla\widetilde U_0|^2$ and its
flow $\varphi$. The equation
\[
           \widetilde U_d(\varphi_{a_d(Z)}Z)=\widetilde U_0(Z)
\]
has a unique small smooth solution $a_d$ on a fixed smaller
neighbourhood, tending to zero smoothly. Cut it off farther
out. The map $\phi_d(Z)=\varphi_{a_d(Z)}Z$ is then a smooth
diffeomorphism tending to the identity. Put
\begin{equation}\label{e:match_map}
      A_d=B_0(K_0\cap\phi_d^{-1}K'_d),\qquad
      \Phi_d=B_d\circ\phi_d\circ B_0^{-1}\quad\text{near } A_0 .
\end{equation}
Extend the small displacement in the last map by a fixed
cutoff to obtain the global diffeomorphism. The cells have
disjoint interior margins. The same $L^1$ argument for
$\one_{K_0}\circ\phi_d$, together with
\eqref{e:common_endpoints}, proves
$\Vol_{\gamma_0}(A_0\setminus A_d)\to0$.

The two limiting angles agree exactly. Thus
Proposition~\ref{p:count} gives identical infinite records.
The two normalized volume laws on $A_d$ and $\Phi_d(A_d)$
converge to one another in total variation under this
identification, by convergence of the densities and Jacobians.
Removing $A_0\setminus A_d$ also costs vanishing total
variation. Pushing forward to the space of infinite strings
can only decrease this distance.

\subsection{Matching the phase volumes}\label{s:symplectic_matching}

The same identification works simultaneously on the finitely
many annuli of Theorem~\ref{t:spectral-main}, by a symplectic change
of initial phase point for each mass. We give the details
since the phase volume can then be matched exactly.

Take compact initial sets of relative Liouville volume
greater than $1-\ep$ with strict margins in the construction
of Section~\ref{s:phase_volume}, trimming away from zero
momentum even for unit mass. For fixed mass take their union.
Write $P_0$ for the map to terminal phase points and $K_0^p$
for the image. Include the initial change of section and
marking in this map. As above it extends to a smooth map
on a neighbourhood using the auxiliary flow, and is there
a symplectic diffeomorphism onto its image by the section
formula and uniqueness. Use the preceding constructions
with the projection of $K_0^p$ for the compact set of terminal
positions. This gives extensions $P_d\to P_0$ smoothly
near the initial compact sets. They have inverses on a
fixed neighbourhood of $K_0^p$ for all nearby data.

Restrict $K_0^p$ to the successful positions for $d$, then
impose the terminal momentum tests. We can retain compact
$K_d^p\subset K_0^p$ with vanishing lost volume. The first
restriction costs vanishing volume by boundedness of the
momentum box. The second uses persistence of finitely
many strict tests and the summable bounds on momentum
strips in Section~\ref{s:phase_volume}. All the retained
points have true trajectories. For the angle correction
of \eqref{e:match_map} take its cotangent lift
\[
           \widehat\phi_d(Z,p)=(\phi_d(Z),D\phi_d(Z)^{-t}p).
\]
On the inverse image under $P_0$ of
$K_0^p\cap\widehat\phi_d^{-1}K_d^p$, use
$P_d^{-1}\widehat\phi_d P_0$. This loses vanishing volume
by the same $L^1$ argument, matches the digits and preserves
Liouville volume. The images remain in the respective annuli
by the strict initial margins.

For a global symplectic diffeomorphism we can make one
further trim before fixing the initial sets. Cover them up
to arbitrarily small volume by finitely many disjoint
compact subsets of small disjoint canonical coordinate
boxes, all away from the zero section. Use a fine grid
with narrow collars removed. On each box the near-identity
map $(x,p)\mapsto(X,P)$ has mixed coordinates $(x,P)$ on
a slightly smaller box still containing the compact part.
The form $p\,\dd x+X\,\dd P$ is closed by symplecticity.
Its primitive, after subtraction of $x\cdot P$ and a
constant, tends to zero smoothly. Cut off this difference
inside the box and add $x\cdot P$ back. The resulting
generating function gives the desired extension by the
implicit function theorem. For unit mass we may also
implement $\Phi_d$ on the zero section. Use the cotangent
lift of the straight interpolation of its small displacement,
cutting off the Hamiltonian $p\cdot W_t(x)$ of the generating
field $W_t$ in a disjoint neighbourhood of that section.
This proves the phase space assertion.

\subsection{Derivative growth of the identification}

We give a quantitative form of smooth matching. For a family
of functions use the common upper growth rate
\[
   \Gamma_\gamma=\limsup_{m\to\infty}
          \frac{\log(2+\sup\|\nabla^m u\|_\infty)}{m^\gamma},
                       \qquad \gamma>1 ,
\]
where the supremum is over the family. For a displacement use
the original torus or canonical phase coordinates.

\begin{proposition}\label{p:matching-growth}
Fix $\gamma>1$ before taking $\ep_*$ small. Suppose the eight
inputs in the matching argument have $\Gamma_\gamma\le D$.
On compact sets of complete labels the entire limiting free
jet in \eqref{e:incident} has a smooth extension with
$\Gamma_\gamma\le D$. The free constraints vanish to all
orders on the set. The same growth bound holds for the
submersions giving the records on the retained launches.
The changes of launch position and the symplectic maps in
Theorem~\ref{t:match} can be chosen with displacements $v_d$
satisfying, for every $\eta>0$,
\begin{equation}\label{e:matching-growth}
     \sup_{m\ge0} e^{-(D+\eta)m^\gamma}
                    \|\nabla^m v_d\|_\infty\longrightarrow0 .
\end{equation}
\end{proposition}

\begin{proof}
We first collect the regular operations that preserve the bound.
For any $D'>D$ one can add a factor
\[
                        M_j=e^{D'(j^\gamma-j)}
\]
to the factorial weights of Lemma~\ref{l:transport}. Indeed
$M_i M_j\le M_{i+j}$ and, for $k_i\ge1$, $\sum_{i=1}^a k_i=j$,
\[
                          M_a\prod_{i=1}^a M_{k_i}\le M_j .
\]
For the latter use convexity to concentrate all the excess
over one in a single $k_i$, then
$a^\gamma+(j-a+1)^\gamma\le j^\gamma+1$.
Thus the frame induction there works with $M_{p_j}$,
the mixed derivatives with $M_n$ in \eqref{e:mixed_regular},
and the implicit series with $M_j$. Fixed shifts in order
are allowed by first using a number strictly between $D$
and $D'$. Taking $D'$ down to $D$ gives the assertion for
regular evolution, changes of slice and coordinates, composition
and implicit functions with bounded inverse. It includes
Lemma~\ref{l:extension}, since the fixed cutoffs and translated
operators there have Gevrey bounds at fixed $r$.

\smallskip
\noindent\emph{Reading the limiting jet.}
Take $K$ large, to be fixed independently of $\ep_*$.
Through era $\lceil K\log(2+m)\rceil$, use
Proposition~\ref{p:transfer} with $\sigma=0$ through
$m+O((1+\log m)^3)$ orders. We can take
\[
      P^{60}=o(m),\qquad P^{202}=o(m^{\gamma-1})
\]
by \eqref{e:budget} and \eqref{e:spectral-depth}, taking
$\ep_*$ small after $K$. The incoming slope can be taken
to be $D'm^{\gamma-1}$ by the margin in $D'$. Thus
\eqref{e:linear_rate} bounds the fields in these orders
by $\exp((D'+o(1))m^\gamma)$. Moreover at every positive
order $j$ through this range the same calculation bounds
derivatives by
\begin{equation}\label{e:all-lower-growth}
                    \exp((D'+o(1))m^{\gamma-1}j)
\end{equation}
uniformly in $j$. Use the bound with $(j-9)_+$ preceding
\eqref{e:frequency-coefficients}, absorbing the factorial
at $\sigma=1$. By \eqref{e:sub} the $C^m$ bound for the
fields holds also for $f_i$ at fixed times in the gaps.
The word uses $O((1+\log m)^3)$ letters and all extra
logarithmic costs are $o(m^\gamma)$.

We explain how to use only such fixed times while agreeing
with every derivative on the compact set. At each era $i$
take a partition of unity on a grid of mesh a small fixed
multiple of $\rho_i$ of Section~\ref{s:angle_extension}.
Convolve the cell indicators with rescaled Gevrey two bumps.
Keep just the functions $h_{i,a}$ whose supports meet the
set. They still sum to one near it, have bounded overlap and
derivatives bounded by $(C/\rho_i)^{j+1}(j!)^2$.
On each support use $f_{i,a}$ with word and time fixed at
one such meeting point. Start with $f_1$ and add
\[
   \sum_{i\ge1}\sum_{a,b} h_{i,a}h_{i+1,b}
                           (f_{i+1,b}-f_{i,a}) .
\]
On overlaps the earlier word agrees and the two prescriptions
for the earlier time lie within the latitude of the same
gap, by Section~\ref{s:angle_extension}. Thus the difference
obeys \eqref{e:updates}. For $i>K\log(2+m)$ the whole summand
at $i$ has $C^m$ norm at most $\exp(-c R_i^{1/2})$, using
the minimum scale at that index. Indeed $m\le R_i^\delta$
for $K$ large, and the cutoff costs
$O((m+1)\log((m+2)/\rho_{i+1}))$ in the logarithm.
Through the earlier indices these costs are $o(m^\gamma)$.
This proves the growth bound. Near the set each finite
sum telescopes to the partition average at its final index.
At a point of the set this average agrees in each fixed order
up to a vanishing error with the jet taken at that point's
fixed cut time, by the same gap estimate. This proves the
jet assertion and hence the claim on the free constraints.
At first order all the changes have the smallness of
\eqref{e:angle_tail}, so taking $u$ of the extended free
fields gives the required submersion. For varying data keep
the grids, supports and meeting points of the original set
for a slowly increasing number of indices as in
\eqref{e:common_endpoints}, using the continued histories there.
All estimates are uniform and the extensions converge smoothly.

\smallskip
\noindent\emph{The limiting phase flow.}
After the selections of $K'_d,K_d^p$ we are free to extend
the true maps anew. In the auxiliary Hamiltonian use
exponents $\xi,\xi/2$ in place of $1/10,1/12$ for the
momentum and spatial cutoffs respectively. Write
$\log t\le C_r+C_1 i$ in era $i$. Take
$0<\xi<1/10$ with $C_1 K\xi<\gamma-1$, and $\ep_*$ sufficiently
small that $\cB(2+\log t)=o(t^{\xi/2})$ and
$e^{-t^\xi}=o(a_i)$ on the intervals of era $i$ beyond $t_a$.
These choices are possible by \eqref{e:spectral-depth}.
Use Gevrey two cutoffs. The proof of \eqref{e:flow_tail}
is unchanged. In particular the retained trajectories and
their finite time derivatives in the initial variables are
unchanged, since the cutoffs equal one near these trajectories.
The smooth convergence on neighbourhoods uses the common
cutoffs for the initial part as before.

Write $H_c$ for this Hamiltonian. In phase derivatives one has
\[
      \|\nabla^m H_c(t)\|_\infty
            \le \exp\big(-c t^{2/5}+(D'+o(1))m^\gamma\big).
\]
Indeed for $i\le K\log(2+m)$ use \eqref{e:all-lower-growth}
in \eqref{e:geodesic_ratio}. Keep the factor $d_3$ outside
the differentiated products. The cutoff derivatives, divisions
and combinatorial coefficients add at most
$C_r(m+1)(t^\xi+\cB(2+\log t)+\log(m+2))$ in the logarithm.
This is $o(m^\gamma)$ by the choice of $\xi$.
For $i>K\log(2+m)$ use
\eqref{e:rough_prefix} on every factor. The extra logarithmic
cost is at most $C_r(m+1)^{C}\cB(2+\log t)$ for a fixed
power, so all these costs are absorbed by $d_3$ on choosing
$K$ large enough first.

The integral equation of the flow on bounded continuous
paths now has the bounds with $\Gamma_\gamma\le D$, also
at the infinite endpoint. The linear path inverse is bounded
by the integrated Hessian estimate. Thus the implicit argument
at the start of the proof applies. The new extensions agree
on the selected sets, with invertible differentials there,
so one may again take their local inverses on fixed smaller
neighbourhoods.

All the remaining operations in \eqref{e:match_map} and
in the phase space identification preserve the same bound.
Use Gevrey two cutoffs also in the final extensions and take
the primitive in the generating function on straight segments.
Thus the displacements have common $\Gamma_\gamma\le D$.
Their smooth convergence gives \eqref{e:matching-growth}
by bounding the tail uniformly.
\end{proof}

For the ball of Theorem~\ref{t:spectral-main} the common
Gevrey bound gives $D=0$ in \eqref{e:matching-growth} for
any prescribed $\gamma>1$.
\section{Matching the continuous signals}\label{s:spectral-clocks}

For any of the retained launches let $\mathcal L=\log(\tau_*/\tau)$,
using affine length for light,
so $s=\log(1+\mathcal L)$. We compare signals in
\eqref{e:two_clocks} first at the scale of whole eras,
then within an individual curvature pulse. The latter
calculation will give control of the rate of the change
of time as well as its displacement.

\subsection{The two depths of an observer}

Use the lengths at the terminal label and put
\[
             D=-\sum_i\ell_i,\qquad E=-\ell_3 .
\]
On the late part of the trajectory,
\begin{equation}\label{e:two_depth_clocks}
       \tfrac14\log|\II|=D+O(\cB),\qquad
             \mathcal L=D+E+O(\cB).
\end{equation}
Here and below take $\cB=\cB(2+\log R)$, equivalently
$\cB(2+\log t)$ with adjusted constants. Bounds are uniform
for the family at the fixed preparation scale $r$.

Indeed the first assertion follows from \eqref{e:I_clock}
and \eqref{e:terminal}. For the second,
\eqref{e:geodesic_ratio} and \eqref{e:real_hamiltonian}
give $|\log(H/d_3)|\le\cB$. In particular the integrand of
\eqref{e:proper} is $\exp(-D-E+O(\cB))$. The depth $E$
arises from the energy of the observer. To integrate, note
that $D'=-\tr k$ and $E'=-k_{33}$ in the triangular frame,
with primes here denoting time derivatives at the terminal
label. The models satisfy $\tr(k^2)\le(\tr k)^2$ up to the
exponentially small scalar constraint error. A positive
eigenvalue $b$ thus obeys
$b^2+(D'+b)^2/2\le (D')^2$ up to the same error, giving
$b\le D'/3$ to this accuracy. By \eqref{e:coercive}, eventually
\[
                t^{-2/3}\le (D+E)'\le t^{-1/3}.
\]
For a lower bound integrate over $[t,t+1]$, for an upper bound
use monotonicity on $[t,2t]$ and gain $e^{-c v^{1/3}}$ at
$v\ge2t$ after extracting $e^{-D(t)-E(t)}$. This proves
\eqref{e:two_depth_clocks}. It also gives uniform tails
of proper time. Hence the lifetimes of the paired launches
differ by $o(1)$ by convergence on every fixed finite portion.
They are bounded above and away from zero by the common
regular margins and these tails.

The two depths can be read to this accuracy from the same
unshifted line. With $U$ the limiting angle there exist
$r_\infty\asymp r$ and $F_\infty\asymp1$ such that
\begin{equation}\label{e:limit_polygon}
  \ell(t)=a_\infty p_{U,1}(v)+O(\cB),\qquad
    a_\infty=F_\infty r_\infty,\qquad
    v=\frac{t}{F_\infty r_\infty^2}.
\end{equation}
Here $v$ denotes normalized time on the entire history.
Both constants for paired launches approach each other
uniformly as the data approach one another.

For the proof take $r_\infty=U\alpha/\lim_i\nu_1(f_i)$
at the terminal label. The error in replacing the current
angle and first scale by their limits in the geometry is
$e^{-R/P(\lambda)}$ even after the fractional linear
substitutions, by \eqref{e:updates} and \eqref{e:dual}.
The changes in the coefficient $F$ in \eqref{e:intercept}
are summable by \eqref{e:basis_shifts}, with tail at most
$\cB/R$. In making a new reading, the change to the values
of $F$ already calculated has bound $e^{-R/P(\lambda)}$
by the same update and the differentiated substitutions
in Section~\ref{s:prefix_proof}. This gives $F_\infty$
with the same tail bound and a positive lower bound. The
uniform convergence for pairs follows by first comparing
a fixed finite part on the compact branches of
Section~\ref{s:matching}, then using the uniform tails.

At every hit the actual centre time of the model is within
$R\cB$ of the unshifted time multiplied by $F_\infty$,
since the root speed is at least $1/(RP)$ and the intercept
and logarithmic errors in \eqref{e:position_scale} are
$O(\cB)$. The velocity bound $P/R$ absorbs these time
errors, including the change of $F$ to its limit. The
positive part approximation after \eqref{e:position_scale}
and homogeneity \eqref{e:folded} now give
\eqref{e:limit_polygon} throughout each interval. In
comparisons we can use
\[
               R=r_\infty(q_j+q_{j-1}x_j)^2
\]
on era $j$ by the preceding precision. The scales for
paired trajectories are comparable.

\subsection{Proper time through one curvature transition}

In era $j$ use on each curvature interval the incident phase
$z$ at the terminal label, affine in $t$. Use the common
width for matched records
\begin{equation}\label{e:window}
      |z|\le L_j,\qquad
      L_j=\big(r(q_j+q_{j-1}x_j)^2\big)^{1/4}.
\end{equation}
These windows, even extended by one at each end, are disjoint
and contain all the crossings, by Lemma~\ref{l:geometry},
\eqref{e:slab} and \eqref{e:events}. In the notation of
\eqref{e:hit} define
\begin{equation}\label{e:rate_lambda}
     \lambda_c=\begin{cases}
         u+1+1/(2u),& e>d,\\
         u/2+1+1/u,& e<d .
     \end{cases}
\end{equation}
Here $e,d$ are the two depths of the unshifted collision
for the limiting angle. In particular the order determining
$\lambda_c$ is the same for the matched pair. Put
\[
       I_\lambda(z)=
           \frac{e^{-\lambda z}}{\lambda}
           +\frac{e^{-(\lambda-2)z}}{\lambda-2}.
\]

\begin{proposition}\label{p:proper_pulse}
On the extended window there is a constant $K>0$ for
each pulse such that
\begin{equation}\label{e:proper_pulse}
 \tau(z)=K I_{\lambda_c}(z)(1+O(e^{-R^{1/2}})),\qquad
 \frac{\dd\mathcal L}{\dd z}=
   \frac{1+e^{2z}}{1/\lambda_c+e^{2z}/(\lambda_c-2)}
                         +O(e^{-R^{1/2}}).
\end{equation}
The relative error in the first formula and the error in
the second have these bounds with any fixed number of phase
derivatives for all sufficiently late pulses.
\end{proposition}

\begin{proof}
The two other roots are inactive. In \eqref{e:geodesic_ratio}
the last component dominates, and the last axis is unchanged
in the model. Thus throughout the whole interval between
cuts,
\[
            H/d_3=|p^\infty\cdot b_3^-|(1+O(e^{-R^{2/3}})).
\]
Indeed the lower bound on the pairing costs $e^{\cB}$,
and the momentum and position tails are controlled by
\eqref{e:flow_tail}. The remaining components are exponentially
small by \eqref{e:slab}. All these estimates persist with
fixed phase derivatives. To see this along the trajectory,
differentiate its true Hamilton equations. Every term
differentiating the phase point retains the factor $d_3$
with divisions costing at most $e^{C_m\cB}$ by
\eqref{e:real_hamiltonian}. Time derivatives on the fields
are estimated by their equations and the spatial bounds
of Proposition~\ref{p:prefix}. Each conversion to a phase
derivative costs at most $RP$.

Consequently $-\dd\tau/\dd z$ is, to the same relative
accuracy after a slight relaxation, a positive constant
times $\exp(\sum_i\ell_i+\ell_3)$ in the model. In
\eqref{e:spectral-pulse} the vector $Z^\sharp=(1,-1,-1)^t$ contributes
$\log(1+e^{2z})$ to this exponent. The affine part has
slope
\[
         \frac{\sum v_i+v_3}{2v_1}=-\lambda_c
\]
using the incoming velocities in their actual position
order, up to $e^{-R/P(\lambda)}$. This proves that the
integrand is $K e^{-\lambda_c z}(1+e^{2z})$ with a relative
error $O(e^{-R^{3/5}})$. Both possible rates satisfy
$\lambda_c\ge 1+\sqrt2$.
At the right cut $z\ge R/P(\lambda)$, so the integral
of the model beyond this cut is negligible relative to
that from the window onwards. The actual remaining time
at the cut is at most the integrand there times $e^{\cB}$
by \eqref{e:two_depth_clocks}. Integrating proves the
first formula, and division gives the second. The relative
derivative bounds follow from these same integrand bounds,
since the logarithmic derivatives of $I_{\lambda_c}$ at
each fixed order cost only $P_m(\lambda)$.
\end{proof}

\subsection{A change of time with small distortion}

In fact the increasing maps in Theorem~\ref{t:match}
can be chosen to be smooth diffeomorphisms with
\begin{equation}\label{e:small_rate}
              \sup_{y\in A_d,\ s\ge0}|\theta'(s)-1|
                                      \longrightarrow0 .
\end{equation}
There is also a comparison at the scale of the pulse
derivatives. At corresponding events take the lists
\begin{equation}\label{e:signal_jet}
            \left((\partial_{\mathcal L})^i\SI\right)_{0\le i\le m}
\end{equation}
in the two observers' own times. Use the smaller of the
Euclidean distances with and without conjugating the second
list. Its supremum tends to zero for each fixed $m$.

\begin{proof}[Proof of Theorem~\ref{t:match} and these assertions]
Use the spatial matching of Section~\ref{s:matching}. In
each window match the phases by the identity, corrected
near the crossings to take each true crossing to its mate.
The crossing phases differ by $O(e^{-R/P(\lambda)})$ by
\eqref{e:events} and Proposition~\ref{p:count}, since the
two incident parameters agree to this accuracy. Their
separations within each history are bounded below by
$1/P(j+2)$ by the same formula and the bound on $u-1$.
Thus one can add disjoint rescaled smooth bumps of these
heights to the identity, with the phase deviations still
$O(e^{-R/P(\lambda)})$ in each fixed order. Use the identity
out to the ends of the extended windows. This gives a
smooth increasing correspondence in $s$ there.

Set $\Delta=\log((a_\infty)_d/(a_\infty)_0)$. At matched
phases the two normalized times $v$ in
\eqref{e:limit_polygon} are both within
$O(R(\cB+P L_j))$ of the same unshifted time at unit
scale. Indeed the shift of each centre costs $O(R\cB)$
and the phase width costs $O(RP L_j)$ in $t$. The line has speed at most $P/R$
on these intervals, and the depths $D,D+E$ are at least
$R/P$. It follows from \eqref{e:two_depth_clocks} that
\begin{equation}\label{e:clock_shift}
    s_d-s_0=\Delta+O(R^{-1/2}),\qquad
    C_d-C_0=\Delta+O(R^{-1/2}).
\end{equation}
The constants can depend on the fixed $r$. On these same
windows
\begin{equation}\label{e:window_derivative}
       \frac{\dd s_d}{\dd s_0}
              =e^{s_0-s_d}\big(1+O(e^{-R^{1/3}})\big)
\end{equation}
by \eqref{e:proper_pulse} since its leading rate is at least
$\lambda_c-2$ and its first derivatives cost at most $P$.

First join consecutive window endpoints by linear interpolation
in $s$, taking $s=0$ at both launches. The late gaps have
length at least $1/P(\lambda)$ in $s$. Indeed the unshifted
time gap is at least $R^2/P$ and the loss to the windows
and time errors is at most $O(R(\cB+P L_j))$. Along the
unshifted line the sum of all depths plus the largest depth
increases with slope at least $1/(RP)$ on every piece,
by the eigenvalue bound used in \eqref{e:two_depth_clocks}.
Thus its increase is at least $R/P$. The error in the
clock depths is smaller, proving the gap bound.
The first estimate in \eqref{e:clock_shift} holds throughout
the gaps by interpolation. The slope of the interpolation
is $1+O(R^{-1/2}P)$.

To smooth each join, use the window correspondence a short
way into the gap and blend it with the linear map by a
smooth cutoff there. Take a blending length at most a third
of the gap, inside the extra unit of phase. The two maps
agree at the endpoint, so the error in slope from the
derivative of the cutoff is at most a fixed multiple of
the supremum of the slope difference. The displacement
estimate is preserved by convexity. The shift $\Delta$ is uniformly small when the data are close,
by \eqref{e:limit_polygon}. On each fixed finite part the
window maps, crossing corrections and linear maps converge
in $C^1$ to the identity. This follows from smooth finite
time dependence on the compact branches and the uniform
proper time tails. Thus the blended map is increasing and
satisfies \eqref{e:small_rate}. It maps onto the entire
half-line by the displacement bound.

The first estimate in \eqref{e:clock_shift} also determines
the curvature clock in the gaps. Indeed use
\eqref{e:two_depth_clocks} and \eqref{e:limit_polygon} again.
The two values on the unit line of the sum of depths plus the
largest one differ by at most $O(R^{1/2}P)$, by the bound on
$s_d-s_0-\Delta$. Their normalized times therefore differ by
$O(R^{3/2}P)$ by the lower slope bound. All pieces between
these times lie on the same flight or its neighbours, by
the endpoint estimates and the unshifted separation.
The upper speed bound gives $C_d-C_0=\Delta+O(R^{-1/2}P)$.

On the windows the model \eqref{e:weyl_ratio} is common
up to conjugation. Its derivatives in phase cost only
$P_m(\lambda)$ by \ifdefined\manuscriptcontents\eqref{e:ties}\else\eqref{e:spectral-ties}\fi.
The exponentially small
errors there persist through fixed numbers of phase
derivatives by the equations as in Proposition~\ref{p:proper_pulse}.
Use \eqref{e:proper_pulse} to take $\partial_{\mathcal L}$
derivatives. We obtain convergence of the lists
\eqref{e:signal_jet} to one another uniformly as the era
index tends to infinity. Between windows the speciality index
is within $P e^{-L_j}$, up to the analogous adjacent tail
and the exponentially small model errors, of the intervening
real Kasner value. That value is unchanged by the swaps.
Time derivatives of positive order have the same smallness
with fixed polynomial losses, by the pulse formulas.
Changing to $\partial_{\mathcal L}$ costs at most
$\exp(C_m\cB)$ by \eqref{e:proper},
\eqref{e:two_depth_clocks} and the differentiated Hamilton
equations. This is absorbed by the choice $L_j\asymp R^{1/4}$.
On every fixed finite portion the same lists converge by
regular dependence. Combining first the late estimates and
then the finite comparisons proves \eqref{e:uniform_match}
and the assertions above.
\end{proof}

The change of scale in \eqref{e:clock_shift} has an observable
effect. For a fixed pair with $\Delta\ne0$, no matching of
the crossings by an increasing differentiable change of $s$
can have uniformly continuous derivative on the half-line.
Indeed take arbitrarily long eras whose last parameter is
in $[5/4,7/4]$. These occur by typicality. Within the last
pulse the passage and ending have $s$ difference tending to
zero. The ratio of the two observers' differences tends to
$e^{-\Delta}$ by \eqref{e:window_derivative}. In contrast,
take the gap from the preceding passage to this last passage.
Its $s$ length is bounded below by $1/P(\lambda)$ and tends
to zero. To see the latter, $\xi$ on the penultimate flight
tends to infinity while $u$ is bounded away from one and
infinity. By \eqref{e:hit}--\eqref{e:flight} its duration
is $O(R^2/\xi)$ with depths of total size comparable to $R$.
The clock estimates therefore give the limit zero. By
\eqref{e:clock_shift} the ratio of these gap lengths tends
to one. The mean value theorem on the adjacent pairs of
crossings proves the assertion.
\section{Spatial resolution and the two clocks}\label{s:laws}

We give the estimates for the normal launches of
Theorem~\ref{t:laws}. They hold as well in the annuli with
Liouville volume, using any fixed smooth phase space metric
for the distance. In either setting one can take any
measurable part of the retained set of relative volume
bounded below, making all comparisons within that part.

\subsection{The measure on angles}

On the retained sets $U$ extends smoothly, with uniform
$C^2$ bounds and a uniform positive lower bound for $|\dd U|$.
These bounds can depend on the fixed $r$. They follow from
Section~\ref{s:angle_extension}, the fixed label changes,
\eqref{e:normal_lipschitz} and the auxiliary flow. For an
annulus use the full phase map in
Section~\ref{s:symplectic_matching}. The bounds are uniform
on neighbourhoods of fixed size at points of the sets, since
the early finite part has fixed margins and the extended
tails have uniform derivative bounds. The spatial metrics
are uniformly equivalent to the flat metric. In particular
for a small coordinate cube of side $b$ meeting a retained
set in dimension $a=3$ or $6$, the angles have diameter at
most $C b$, and the probability there of angles in a set
$B$ is at most
\begin{equation}\label{e:angle_box}
                         C b^{a-1}|B|.
\end{equation}
Integrate in a coordinate direction transverse to the level
sets. In particular the full angle density is bounded.

We record the continued fraction facts needed here and in
the next section, giving the estimates for clarity about
uniformity. Put $x=U-1$ and $T x=\{1/x\}$, so
$x_j=T^{j-1}x$ in \eqref{e:dual}. With respect to $\gauss$ the
transfer operator is
\begin{equation}\label{e:gauss_map}
        P f(x)=\sum_{i\ge1}\frac{1+x}{(i+x)(1+i+x)}
                                       f(1/(i+x)).
\end{equation}
The weights sum to one. As in \cite{Spatial}, their tails
$(1+x)/(i+x)$ increase with $x$. Using a common quantile
gives inverse values ordered oppositely to their arguments.
Their mean distance is therefore the absolute difference
of the values of $P\id$. Integration by parts gives
\[
    P\id(x)=(1+x)\sum_{i\ge1}(i+x)^{-2}-1
      =\int_0^\infty e^{-(1+x)t}
                      \left(\frac{t}{1-e^{-t}}\right)'\dd t .
\]
The derivative in the integral is positive. Hence the optimal
Lipschitz contraction factor is
$\rho_0=-(P\id)'(0)=1-\sum_{i\ge3}(i-2)i^{-3}<1$.
The powers of $P$ send every probability density to
one in $L^1$ by approximation, proving mixing.

We will also use the resulting relative mixing estimate.
For two events $B,D$ specified by blocks of digits separated
by $l$ unused digits, under the invariant measure,
\begin{equation}\label{e:mix}
 |\mathbb P(B\cap D)-\mathbb P(B)\mathbb P(D)|
             \le C\rho_0^l\mathbb P(B)\mathbb P(D).
\end{equation}
Indeed after any prefix the conditional density of the
tail relative to $\gauss$ has uniformly bounded logarithmic
derivative. The branch derivative is of absolute value
$(q_j+q_{j-1}x_j)^{-2}$ and the invariant density is smooth
and positive. These normalized densities have uniformly
bounded Lipschitz norms, also after mixing over prefixes.
Apply $P^l$. The estimate extends to integrable functions
of the two blocks with the product of their $L^1$ norms,
by integration of level sets and splitting signs.

Let $w_n$ be the length of the interval of angles with
the given first $n$ digits. Then
\begin{equation}\label{e:spectral-width}
      w_n=\frac1{q_n(q_n+q_{n-1})},\qquad
      -\log w_n=\sum_{j=1}^{n-1}-2\log x_j+O(1).
\end{equation}
This follows by integration and the chain rule for the
branch derivative. The mean of $-2\log x$ is
$\hg=\pi^2/(6\log2)$ by expanding $(1+x)^{-1}$.
The probability of a deviation of $-n^{-1}\log w_n$ by
any fixed positive amount from $\hg$ is exponentially small
in $n$, uniformly in our populations. The same holds for
the frequency of any fixed word about its Gauss frequency.

Here is a proof of both estimates. Centre $-2\log x$ or the
indicator of a word to get $f$. In the first case $Pf$
is Lipschitz by summing the differentiated series in
\eqref{e:gauss_map}. In the second, $P^k f$ is Lipschitz for a word of
length $k$ by the formula for the branch derivative. Thus $v=\sum_{i\ge1}P^i f$ is bounded, and
$g=f+v-v\circ T$ satisfies $Pg=0$. For small real $z$,
\[
                     P e^{zg}\le 1+C z^2,
\]
since $P(g^2 e^{|g|/4})$ is bounded by the summability of
$i^{-3/2}\log^2(2+i)$. Use $P(h(k\circ T))=(Ph)k$ successively
to bound the exponential moment of the $n$ term sum of $f$
by $\exp(C|z|+C n z^2)$. Take $z$ of either sign sufficiently
small for the desired deviation. The bounded densities
of the initial angles give uniformity.

\subsection{A single bit per era}

Let $p_n$ be the retained probability of the full prefix
of a sampled observer. We have $p_n\le Cw_n$, and the total
probability of prefixes with $p_n<e^{-\delta n/2}w_n$ is
at most $e^{-\delta n/2}$ by summing their lengths. Thus
$-n^{-1}\log p_n$ has the same exponential concentration
at $\hg$. Write $r_n^B$ for the disagreement distance using
only $\one_{\{d_i\in B\}}$, where $B$ is any fixed nonempty
proper subset of the positive integers. We have
\begin{equation}\label{e:ordinary-distance}
 \begin{gathered}
 \Pr\{\max_{r=r_n,r_n^B}|\log(r/w_n)|>s\}\le Ce^{-cs},\\
 \frac{r_n|\nabla U|}{w_n}=(1+o(1))
             \frac{\min((1+y_n)x_n,1-x_n)}{1+x_n y_n}
                         \quad\text{almost surely}.
 \end{gathered}
\end{equation}
Indeed $r_n\le r_n^B$. A disagreement within $e^{-s}w_n$
requires an angle within $Ce^{-s}w_n$ of a cylinder endpoint,
costing $O(e^{-s})$ in total. For $m\le n$ cover the preimage
of each $m$ digit interval $I$ by $C|I|^{1-a}$ boxes of
diameter $<|I|$, using submersion charts. If a box contains
a sample with $r_n^B>w_m$, the retained samples there have
the same $n$ bits. The relative length in $I$ of that
continuation is at most $(1-c_B)^{n-m}$ by bounded distortion
and one digit on each side, subdividing by the full digit
at each step. By \eqref{e:angle_box} and summation,
$\Pr(r_n^B>w_m)\le C(1-c_B)^{n-m}$.
Take $m=\max(1,n-\lfloor c_1s\rfloor)$. At $m=1$ use
the diameter bound instead, since $w_1=1$. For $0<\alpha<1/2$
the conditional probability bound $C/i^2$ for a digit of
value $i$ gives $\mathbb E[(w_m/w_n)^\alpha]\le Ce^{C_\alpha(n-m)}$.
Take $c_1$ small. This proves the tail estimate and hence
the exponential concentration in Theorem~\ref{t:laws}.

In a cylinder the fractional distance from the endpoint
$x_n=0$ is $G_{y_n}(x_n)$, where
$G_y(t)=(1+y)t/(1+yt)$, by integration of the branch
derivative. At a density point cross the nearer endpoint in
the gradient direction by a fixed small relative excess.
A ball of comparable excess radius beyond that endpoint
contains another sample. Taylor's formula gives the reverse
bound. Letting the excess tend to zero proves the second
line of \eqref{e:ordinary-distance}.

\subsection{The distance within a record interval}

For the bits let $I_n^B$ be the maximal interval about the
sampled angle on which the $n$ bits agree at all irrational
angles. Its length satisfies
\[
                 w_n\le w_n^B=|I_n^B|\le w_{n-2}\qquad(n\ge4).
\]
Indeed at either endpoint of an $(n-2)$ digit interval one
can approach with $x_{n-2}\to0$ on one side, allowing
$d_{n-1}$ arbitrarily large and $d_n$ arbitrary. At the
endpoint $x_{n-2}=1$ use the adjacent branch obtained by
increasing $d_{n-2}$ by one. Thus no such endpoint can be
interior to $I_n^B$. For the bit $d_i=1$ the intervals are
especially simple. Each $(n-1)$ digit interval splits at
$x_{n-1}=1/2$. Across each of its endpoints the final bit
changes, or the preceding one does when $d_{n-1}=1$ at
the endpoint $x_{n-1}=0$.

Let $D_n^B$ be the angular distance to the nearer endpoint
of $I_n^B$, divided by $w_n^B$. Then
\[
           r_n^B|\nabla U|/w_n^B-D_n^B\longrightarrow0
\]
in probability. At almost every launch the proportion of
errors above any fixed tolerance also tends to zero.
To see this, fix $M$ and consider
$d_{n-1},d_n\le M$. In the parent coordinate $t=x_{n-2}$
there are only finitely many possible components containing
one of these two digit cylinders. For any $\eta>0$ there is
an interval of disagreement of length $\ge c_{\eta,M,B}w_n^B$
within $\eta w_n^B$ of the nearer endpoint. At an interior
endpoint this follows by maximality and bounded distortion.
At $t=1$ use the adjacent branch above, of comparable length.
No component reaches $t=0$. Thus the same density point
argument gives an error $\le 2\eta$ eventually on these
indices. The excluded digits cost $O(1/M)$ in probability
and in upper frequency by the digit law.

For either partition the fractional position in an interval
is uniform in Lebesgue angle measure conditional on that
interval. The mesh tends to zero, so replacing any fixed
integrable angle density by its averages on these intervals
costs $o(1)$ in $L^1$. Thus the two normalized distances
each tend in law to the uniform distribution on $[0,1/2]$.
For every bounded continuous test the covariance with any
uniformly bounded function of the corresponding interval
tends to zero as well.

\subsection{Depths at the end of an era}

Consider the two-sided extension of the Gauss map
\[
         (x,y)\longmapsto
             (T x,1/(\lfloor1/x\rfloor+y)),\qquad
   \dd\widehat\mu=\frac{\dd x\,\dd y}{(\log2)(1+xy)^2}
                  \quad (0<x,y<1).
\]
It preserves $\widehat\mu$ by substitution and the first
marginal is $\gauss$. It is mixing by \eqref{e:mix} on
finite blocks, hence ergodic. The pair $(x_j,y_j)$ in
\eqref{e:dual} starts with $y_1=0$. Changing the initial
second coordinate anywhere in $[0,1]$ alters $y_j$ by
at most $C2^{-j}$, by the denominator formula. Consequently
the empirical distribution of these pairs is almost surely
$\widehat\mu$ for every population in use. Their distribution
at index $j$ tends to the same measure. Indeed one may
first take an initial second coordinate from the conditional
law of $\widehat\mu$ given $x$, then use ergodicity and
mixing with the actual initial density in $x$.

This proves the empirical version of the distance laws too.
Conditional on $y$, $G_y(x)$ is uniform under $\widehat\mu$.
For the bits restrict it to the component of the last two
bits in $x$ and rescale its image to $[0,1]$. At
$(x_{n-2},y_{n-2})$ this gives precisely the fractional
position in $I_n^B$ up to reversal. The position functions
are continuous except on a null set of cylinder boundaries.

At the ending in era $j$ put $u=1+x_j$. The ideal incoming
$\xi$ in \eqref{e:hit} is $1/\xi_{j+1}-1$. Using
\eqref{e:dual} in that formula, the two nonzero depths in
units of $a_\infty q_j^2$ are, with errors tending uniformly
to zero,
\begin{equation}\label{e:ending_depths}
        \frac{y_j(1+x_jy_j)}{1+x_j},\qquad
                 (1-y_j)(1+x_jy_j).
\end{equation}
Indeed after expressing the two depths in terms of
$\xi_{j+1}$ they are uniformly Lipschitz in this variable.
The passage from the ideal collision to the true crossing
costs $O(\cB)$ in position by \eqref{e:limit_polygon} and
\eqref{e:events}. The sum in \eqref{e:ending_depths} is
bounded below, and the larger depth gives $E$ to the same
accuracy. By \eqref{e:two_depth_clocks},
\begin{equation}\label{e:ending_law}
    \frac{4\mathcal L}{\log|\II|}
       =1+\max(p,1-p)+o(1),\qquad
       p=\frac{u(1-y_j)}{u(1-y_j)+y_j}.
\end{equation}
Under $\widehat\mu$, changing from $(x,y)$ to $(u,p)$ gives
the density
\[
     \frac1{\log2}\frac{u}{(u^2(1-p)+p)^2}.
\]
Integrating in $1<u<2$ gives $3/(2(\log2)(4-3p))$.
Folding at $p=1/2$ proves \eqref{e:cdf} and completes the
proof of Theorem~\ref{t:laws}. For bounded Lipschitz tests
of the ending ratio, fixed deviations of empirical means
also have uniform exponential bounds. Approximate each
coordinate by a fixed number of digits, uniformly by
denominator growth. Keep finitely many of these words
of sufficiently large total mass. Their frequency estimates
control the omitted mass as well.

It follows that $\log|\II|/\mathcal L$ has cluster set
$[2,8/3]$ at endings almost surely. Along the whole trajectory
the cluster set is $[2,3]$. Indeed the largest depth lies
between a third and all of the total to leading order.
The lower extreme of the fraction is approached on flights
with
\[
      1<u<2,\qquad \xi\ \text{near }\ (2-u)/(2u-1).
\]
At equality the three lines in \eqref{e:flight} meet at
$h=d/(2u-1)$. Almost every trajectory approaches such
parameters at first hits of eras by the two-sided law
applied to $(1/u_j,\xi_j)$. The comparison
\eqref{e:limit_polygon} gives the limiting fraction $1/3$,
and continuity supplies the entire interval.
\section{A ratio of three crossing times}\label{s:intervals}

The two possible rates in \eqref{e:rate_lambda} have different
statistical consequences. They can be distinguished using
three successive crossings on a single trajectory, without
knowing the time of the singularity.

Let $a_j,b_j,c_j$ be elapsed times at the last passage of
era $j$, its ending and the next passage, respectively.
For light take affine parameters. Form
\begin{equation}\label{e:time_ratio}
          T_j=\frac{c_j-a_j}{c_j-b_j},\qquad
     \alpha_0=\frac85,\qquad
     C_*=\frac{24}{25\log2}\left(\frac{40}{39}\right)^{8/5}.
\end{equation}
This ratio can be arbitrarily large even though its entire
sequence is stable in the following sense.

\begin{theorem}\label{t:intervals}
In the matching of Theorem~\ref{t:match}, uniformly over
the pairs,
\begin{equation}\label{e:interval_match}
                       \sum_{j\ge1}|T_{d,j}-T_{0,j}|\longrightarrow0 .
\end{equation}
In each fixed population of Section~\ref{s:laws} the empirical
distribution of $T_j$ converges almost surely to a universal
law with tail asymptotic to $C_* t^{-\alpha_0}$. Empirical
positive moments converge to those of this law, allowing
infinity. Write $\overline T$ for its mean. Then for $t>0$,
\begin{align}
 \mathbb P\{\max_{1\le j\le n}T_j\le n^{5/8}t\}
                         &\longrightarrow e^{-C_*t^{-\alpha_0}},
                                  \label{e:interval_max}\\
     n^{-5/8}\sum_{j=1}^n(T_j-\overline T)
                         &\ \Longrightarrow\ S_{\alpha_0}.
                                  \label{e:interval_sum}
\end{align}
The stable law on the right has characteristic function
\[
   \mathbb E e^{i\theta S_{\alpha_0}}=
    \exp\left(\alpha_0 C_*\int_0^\infty
       (e^{i\theta x}-1-i\theta x)x^{-1-\alpha_0}\,\dd x\right).
\]
\end{theorem}

\subsection{From a crossing to the next flight}

With $1<u<2$ put
\[
 \begin{split}
    B_p&=\left(\frac{u+1}{u-1}\right)^2\frac{2u+1}{2u-1},\qquad
    B_e=\left(\frac{u+1}{u-1}\right)^2\frac{2+u}{2-u},\\
    G_\lambda(u)&=
       \left(\frac{B_e}{B_p}\right)^{(\lambda-2)/2}
       \frac{1+(1-2/\lambda)/B_p}{1+(1-2/\lambda)/B_e}.
 \end{split}
\]
Here $B_p,B_e$ are $e^{2z}$ at the two ideal crossings
by \eqref{e:events}. In variables $(x,y)$ of the two-sided
map define
\begin{equation}\label{e:ratio_function}
   G(x,y)=G_\lambda(1+x),\qquad u=1+x,\qquad
   \lambda=\begin{cases}
       \lambda_+=u+1+1/(2u),&y<u/(1+u),\\
       \lambda_-=u/2+1+1/u,&y\ge u/(1+u).
   \end{cases}
\end{equation}
Write $\widehat y_j$ for the second coordinate at index
$j$ starting from an arbitrary $\widehat y_1\in[0,1]$
with first coordinate $U-1$. Then uniformly for late $j$,
\begin{equation}\label{e:ratio_error}
                 T_j=G(x_j,\widehat y_j)+O(e^{-R^{1/3}}).
\end{equation}
Indeed the remaining time at $c_j$ is exponentially small
compared with that at $b_j$, by the lower bound on the
depth increase across a gap in Section~\ref{s:spectral-clocks}.
Thus we may take the ratio of remaining times at $a_j,b_j$.
Formula \eqref{e:proper_pulse} gives exactly $G_\lambda$
at the model phases. The true phase errors are absorbed
by \eqref{e:events} and the polynomial bounds on $1/(2-u)$
and $1/(u-1)$. At the ideal hit the condition $e>d$ is
$\xi_{j+1}<u/(1+u)$. By the separation in
Lemma~\ref{l:geometry} this decision has inverse polynomial
margin. Since $|\xi_{j+1}-\widehat y_j|\le C2^{-j}$, the
choice in \eqref{e:ratio_function} is correct. This proves
\eqref{e:ratio_error}. In a pair we can use the same two-sided
orbit. Summation and continuous dependence through each
finite number of crossings give \eqref{e:interval_match}.

The measured passage value in \eqref{e:events} recovers
$u$ up to an exponentially small error, by differentiation
of the strictly increasing function there. For fixed $u$
the two possible ratios are separated. Indeed the derivative
in $\lambda$ of the leading rate in \eqref{e:proper_pulse}
is at least one by Cauchy--Schwarz. Integrate in phase from
the passage to the ending and use
$\lambda_+-\lambda_-=(u^2-1)/(2u)$. The separation of log
ratios has an inverse polynomial lower bound in $j$.
Thus late triples and the passage value tell which of the
two receding axes had the greater depth.

\subsection{The tail}

Under $\widehat\mu$ the two branches have respective
unnormalized densities in $1<u<2$
\begin{equation}\label{e:ratio_density}
           \frac1{\log2}\frac{u}{u^2+1},\qquad
           \frac1{\log2}\frac1{u(u^2+1)},
\end{equation}
by integration in $y$. Their images under $G_{\lambda_\pm}$
sum to the law in the theorem. As $v=2-u\downarrow0$ one
has $B_p\to15$ and $v B_e\to36$. It follows that
\begin{equation}\label{e:interval_peak}
 \begin{split}
  G_{\lambda_+}(u)&=K_+ v^{-5/8}(1+O(v|\log v|)),\qquad
              K_+=\tfrac{40}{39}(12/5)^{5/8},\\
  G_{\lambda_-}(u)&=K_- v^{-1/4}(1+O(v|\log v|)),\qquad
              K_-=\tfrac{76}{75}(12/5)^{1/4}.
 \end{split}
\end{equation}
Both extend continuously to $u=1$. The first density at
$u=2$ times $K_+^{8/5}$ is $C_*$. This proves the tail
asymptotic. By ergodicity, lifting the initial density
as in Section~\ref{s:laws}, we obtain the asserted empirical
laws. The small errors in \eqref{e:ratio_error} are summable
even after taking any fixed positive power of the readings,
since the readings grow at most polynomially in $j$. For moments
of order $\alpha_0$ or higher apply the same argument to
increasing bounded truncations. A countable family of powers tending
to $\alpha_0$ from below suffices for domination at all
smaller orders.

\subsection{Fluctuations}

We include the short argument transferring digit extremes
to this observable. For extremes of the digits themselves
see \cite{GKR}. First work under $\widehat\mu$ and use
stationary indices for the digits. The variable
\[
     H_j=K_+ d_{j+2}^{5/8}
           \one_{\{d_{j+1}=1,\ \widehat y_j<2/3\}}
\]
depends on only four consecutive digits. Indeed
$\widehat y_j<2/3$ means $d_j\ge2$ or
$d_j=d_{j-1}=1$, almost surely. On $d_{j+1}=1$ one has
$(1-x_j)^{-1}=1+d_{j+2}+x_{j+2}$. Hence $H_j$ has tail
$C_* t^{-\alpha_0}(1+o(1))$ by the same density calculation.

The remainder $R_j'=G(x_j,\widehat y_j)-H_j$ has finite
second moment and summable covariances. To check this,
on $v=1-x_j$ small the two thresholds for $\widehat y_j$
differ by $O(v)$. Outside this strip the error is at most
$C(1+v^{-1/4})$ by \eqref{e:interval_peak}, and within
it the error is $O(v^{-5/8})$. Thus
\[
             \mathbb E\big[|R_j'|^2\one_{\{v<\eta\}}\big]
                                             \le C\eta^{1/2}.
\]
Approximate the remaining function by one depending on
$k$ digits on either side of the point. The coordinates
are then specified to $O(2^{-k})$, and $H_j$ is known
exactly for $k\ge2$. On $v\ge\eta$ the two smooth branches
and their derivatives are bounded by $C\eta^{-C}$. The
strips of ambiguity for the cutoff and the branch have
area $O(2^{-k})$. Thus the squared approximation error
is at most $C(\eta^{1/2}+\eta^{-C}2^{-k})$, using cylinder
representatives for the truncated function. Choose
$\eta=e^{-c k}$ with $c>0$ small. For two indices a distance
$l$ apart take $k=\lfloor l/4\rfloor$ and use \eqref{e:mix}
and Cauchy--Schwarz. This proves the covariance assertion.
The centred sum of the remainders has variance $O(n)$,
and $\max_{j\le n}|R_j'|/n^{5/8}\to0$ in probability by
the union bound.

For $b_n=n^{5/8}$ consider the counts of $H_j/b_n$ in
disjoint intervals bounded away from zero, allowing an
infinite upper endpoint. They tend jointly to independent
Poisson counts of intensities
\[
                \dd\nu(t)=\alpha_0 C_*t^{-1-\alpha_0}\,\dd t .
\]
Indeed in any mixed factorial moment of total order $k$,
indices with pairwise distances greater than $\log n$
give the product limit by \eqref{e:mix} and the tail formula.
The other $O_k(n^{k-1}\log n)$ distinct tuples each require
$k$ distinct digits greater than $c n$. Their probability
is at most $(C/n)^k$ by successive conditioning on full
prefixes. This proves the moment limits, with the same
exponential bound in $k$ on the factorial moments of the
total count, so the probability generating functions converge.

The no-exceedance probability gives \eqref{e:interval_max}.
For the sum, first use points in $[\eta,M]$ and subtract
the expectation. Approximating by step functions gives
the centred Poisson integral there, since the expected
counts stay bounded. The omitted large terms have expected
absolute contribution $O(M^{1-\alpha_0})$ including centring.
For the small terms the variance of the centred normalized
sum is at most
\[
     C n b_n^{-2}\mathbb E[H_j^2\one_{\{H_j\le\eta b_n\}}]
                                    \le C'\eta^{2-\alpha_0}
\]
by \eqref{e:mix} for disjoint digit blocks and Cauchy--Schwarz
for the finitely many overlapping lags. Taking the two
cutoffs to their limits gives the stated characteristic
function. The remainder estimates give the same limits
for $G$ centred by its own mean.

Finally in an actual population the initial density relative
to $\widehat\mu$ is a bounded function of $x_1$. Thus the
negligible remainder bounds transfer directly. For the
finite-block variables $H_j$ discard any fixed initial
segment, negligible on scale $b_n$. The law of the entire
subsequent digit string approaches the invariant one in
total variation as the discarded length tends to infinity,
by \eqref{e:gauss_map}. This proves both limits for these
populations, and \eqref{e:ratio_error} gives the result for
the measured intervals. \hfill$\square$
\contentspart{Perturbations at the limiting radius}
\section{Directions with the full critical norm}\label{s:freedom}

One can remove the logarithmic cost in a large collection of
directions chosen before the centre, and in some families
even choose the directions after seeing the centre. For
example one can prescribe any finite collection of functions
of all three variables, and then add arbitrary functions of two
variables, all in the ordinary critical norm. The same result
allows the product of such a function with an arbitrary
function of the remaining variable, provided the product is
small in that norm.

Use dyadic blocks $D\le|\nu|<2D$, $D=1,2,4,\ldots$, of the
four physical inputs, with their original Sobolev
normalizations. Put $b_*=3b_0+10$ and
$M_D=D^3/\log^{b_*}(2+D)$. In each block specify a set
$\mathcal F_D$ containing zero which is a union of at most
$\exp(C M_D)$ polynomial images of $\mathbb R^{p_D}$ with
\[
                 p_D\le C M_D,\qquad \deg\le C .
\]
The maps may vary arbitrarily with $D$. Write $\mathcal F$
for all $f\in E_{R_*}$ with blocks in these sets, without a
condition at zero.

A second class allows even infinite convex combinations.
Use the Hilbert norm in one block given by
\[
       \|g\|_D^2=D^{-3}\sum_{D\le n<2D}\|g_n/W_n\|^2 .
\]
Allow any set $\mathcal K$ containing zero in $E_{R_*}$
such that its projections $\mathcal K_D$ to the blocks
satisfy, for every $c>0$,
\begin{equation}\label{e:block-cover}
   \log \mathcal N_D\big(\mathcal K_D,c\log^{-q}(2+D)\big)
                                      \le C_c M_D .
\end{equation}
Here $\mathcal N_D$ is the covering number in $\|\cdot\|_D$.
By \eqref{e:fourier_radius} this includes compact sets with
covering numbers in the ordinary norm satisfying
\begin{equation}\label{e:drift_size}
   \log\log(3+\mathcal N(\mathcal K,\delta))=o(\delta^{-1/q})
                      \qquad (\delta\downarrow0).
\end{equation}

A useful sufficient condition for \eqref{e:block-cover}
is a bound on Gaussian width. For a bounded subset $B$ of a
Euclidean space put $w(B)=\mathbb E\sup_{b\in B}
\langle Z,b\rangle$ with $Z$ standard Gaussian in that space.
In the block Hilbert spaces it suffices to have
\begin{equation}\label{e:block-width}
             w(\mathcal K_D)\le C\sqrt{M_D}\log^{-q}(2+D).
\end{equation}
For instance one can choose independently in each block any
combination $\sum_i t_i v_{Di}$ with $|t_i|\le1$ if
$\sum_i\|v_{Di}\|_D$ is bounded by the right hand side.
Thus for \emph{any} bounded sequence $v_i$ in the ordinary
space one may take all sums $\sum_i t_i v_i$ with $|t_i|\le a_i$
for any prescribed summable sequence $a_i\ge0$.
One may also use the absolute convex hull of
$\exp(C M_D\log^{-2q}(2+D))$ prescribed vectors of bounded
block norm, by the Gaussian tail bound.

To see the implication, if $b_i$, $1\le i\le M$, are
$\delta$ separated in $B$, then
\begin{equation}\label{e:gaussian-cover}
                 \delta\sqrt{\log M}\le Cw(B).
\end{equation}
Indeed let $X_i=\langle Z,b_i\rangle$ and let $Y_i$ be
independent Gaussians of variance $\delta^2/2$, also independent
of $Z$. For $\beta>0$ take $F(x)=\beta^{-1}\log\sum e^{\beta x_i}$
and $p_i=\partial_i F$ at $\sqrt t X+\sqrt{1-t}Y$.
Gaussian integration by parts gives
\[
 \frac{\dd}{\dd t}\mathbb E F(\sqrt t X+\sqrt{1-t}Y)
      =\frac{\beta}{4}\sum_{i\ne j}\mathbb E(p_i p_j)
                         \big(\|b_i-b_j\|^2-\delta^2\big)\ge0 .
\]
Let $\beta\to\infty$. The expected maximum of the $Y_i$
is at least $c\delta\sqrt{\log M}$ by the Gaussian integral
and independence. This proves \eqref{e:gaussian-cover}.
A maximal separated set supplies the required cover.

\begin{theorem}\label{t:freedom}
Given $\mathcal F,\mathcal K$, for almost every sequence in
Theorem~\ref{t:spectral-main} one can choose the ball so that all its
conclusions hold on the enlarged family
\begin{equation}\label{e:freedom}
   w=w^\circ+v+f+g,\qquad
   \|v\|_{\cE}+|f|_{S,R_*}+|g|_{S,R_*}<\eta_1,\qquad
      f\in\mathcal F,\quad g\in\mathcal K
\end{equation}
for some $\eta_1>0$. The matching and statistical conclusions
hold on this family. The centre may be chosen in common for
countably many such specifications, with a possibly different
$\eta_1$ for each.
\end{theorem}

In particular one can take any fixed subspace per block
of dimension at most $C M_D$. In this
case with $g=0$, \eqref{e:freedom} is an open ball in the sum of
the two Banach spaces, with the infimum norm. Indeed the
kernel of addition is closed by continuous inclusion in
$E_{R_*}$. One can also allow arbitrary choice of the support
within each block, of size at most $C M_D/\log(2+D)$, since
even counting ordered lists then costs at most $\exp(C' M_D)$.
A separated product in the first paragraph requires only
$O(D^2)$ parameters per block. Take the two Fourier arrays
through $2D$, multiply their entries and apply the fixed
changes of basis and weights. Thus one can even take sums
of $O(D/\log^{b_*}(2+D))$ such products per block.

\begin{proof}
Use $N=\lfloor L^3/J^{3b_0+5}\rfloor$ and $\delta_J=J^{-2}$
as in Section~\ref{s:open}. In \eqref{e:matrix_changes} add
the middle part of $f+g$. Use the nets of
\eqref{e:block-cover} in every intersecting block.
Since $\log D\asymp J$ there, the squared error in
\eqref{e:spectral-reserve} is at most $C c^2 L^3 J^{-2q}$.
Take $c$ and the original change $v$ small enough to
leave half the margins.
For $f$ restrict the maps in these blocks to the middle
coordinates and concatenate, taking all choices. The total
number of parameters and the log count including the nets
are both at most
\[
                  C_c\sum_{D\le L_1}M_D=o(N).
\]
Here the sum is dyadic. Restricting parameters first to
arbitrary finite boxes and rescaling to unit size leaves
the degree bounded. All bounds in Proposition~\ref{p:selection}
are uniform in the box size, as the new terms are independent
of $z$ and there is no bound required on polynomial
coefficients. Taking increasing boxes gives the same
probability bound. For this application one can leave all
frequencies outside the middle band unrestricted within
the common compact family. Only the middle band uses the
polynomial images and nets. Thus the events used at each
$J$ are countable unions of compact projections.

This proves the transition and regular estimates as in
Section~\ref{s:open}, with smallness in \eqref{e:freedom}
needed only for the common family and finitely many early
tests. The construction and matching in
Sections~\ref{s:open}--\ref{s:spectral-clocks} use exactly these
estimates, summable uniformly at late indices, and smooth
compactness with the same auxiliary inputs. The statistics
apply by the same angle bounds. Countably many specifications
can be imposed at once in the almost sure assertions.

Finally \eqref{e:saturation} applies to the entire family
for small $\eta_1$, proving the assertion on the radius.
\end{proof}
\section{Perturbations in the ordinary Gevrey space}\label{s:ordinary}

We now fix the centre from Section~\ref{s:open}, including
the auxiliary inputs and the margins \eqref{e:spectral-reserve}.
This time the family of directions can be specified
\emph{after} the centre. The price is a small random
perturbation. The same sample will work on an entire
family. The smallest admissible amplitude in terms of
the diameter will be doubly exponentially small.

\subsection{Uniform estimates about a drift}

Choose $0<\gamma<1/(2q)$. Put
\begin{equation}\label{e:eta}
     H=\eta^{-\gamma},\qquad
     \sigma_0(\eta)=\exp(-e^{H/2}),\qquad
           \mathfrak b(\eta)=\exp(-e^{5H/2}).
\end{equation}
Fix a Lipschitz map $G$ from a finite cube about zero to
$E_{R_*}$ with $G(0)=0$. Also fix $\lambda>0$ and any bounded
sequence $v_i$ in $E_{R_*}$. Write
$X_i=c_X (W/\ell)x_i$ for independent copies of the law in
Theorem~\ref{t:ordinary}. The constant $c_X>0$ is fixed.

For each sufficiently small $\eta$ prescribe an affine space
$F\subset E_{R_*}$ of dimension at most $e^{2H}$
and $1\le b\le e^{2H}$. We claim that with probability
at least $1-\mathfrak b(\eta)$ the conclusions of Theorem~\ref{t:spectral-main},
including the radius, hold simultaneously for
\begin{equation}\label{e:drifts}
 \begin{gathered}
     w^\circ+g+G(y)+\sum_{i=1}^b t_i(v_i+\lambda X_i)+m u,\\
  g\in F,\qquad |g|_{S,R_*}+|y|+\sum_i |t_i|\le2\eta,\qquad
       m=\max_i |t_i|\ge\sigma_0(\eta),\\
                 |\ell^{q+2} u|_{S,R_*}\le1 .
 \end{gathered}
\end{equation}
The bounds are uniform in $F$. The three terminal volume
losses have common summable bounds, so the matching
statements apply at the centre as the size tends to zero.

For the proof add to the four auxiliary inputs the sum
$\sum_i t_i Z_i$, with $Z_i$ independent of everything else,
using the same law in their respective Fourier coordinates.
The eight inputs change by at most $C\eta$ in the ordinary
norm. Thus \eqref{e:saturation} applies. For $h=\ep_* J\le H$
the square root of the left side in \eqref{e:spectral-reserve} is at
most $C\eta L^{3/2}$ by \eqref{e:fourier_radius}. Since
$\eta J^q=o(1)$, this gives \eqref{e:spectral-reserve} from the
fixed index $J_*$ onwards. The finite earlier part
persists by smallness.

For $h>H$ divide into $b$ cases according to an index $i$
attaining $m$. Condition on the samples with other indices.
Here for small $\eta$
\begin{equation}\label{e:amplitude}
       \log(1/m)\le e^{H/2}<A^{2/3},\qquad
             b+\dim F\le 2e^{2H}< A^{9/4}.
\end{equation}
Apply Proposition~\ref{p:selection}. On the middle variables
of the $i$th physical and auxiliary cubes use the formula
\eqref{e:drifts} with the auxiliary sum just given.
After division by the signed coefficient
$\lambda c_X t_i W_n/\ell_n$ of the physical cube, the last
term $m u$ produces a change of Euclidean norm at most
$C L^{3/2} J^{-q-1}$ in the band, by
\eqref{e:fourier_radius}. Thus we can allow these changes by
the same argument with exceptional entries as in
Section~\ref{s:open}. Mesh $y$ with step $e^{-140A}$,
paying $O_G(A)$ in log count with error at most $e^{-120A}$
in the raw input. Use the $t_i$ and the coordinates of $g$
in any affine basis as free parameters, scaled to unit
boxes. Their number is $o(N)$ by \eqref{e:amplitude}.
The maps have degree at most two. The derivative in the
selected cubes has a right inverse through $L$ above $L_c$
of norm at most
\[
              C m^{-1}\max_{0\le n\le L} \ell_n/W_n\le e^{3A}
\]
at the allowed parameters. These verifications are uniform
even for subspaces depending on $\eta$.

The probability bound $e^{-N\log J}$ is summable over $h>H$,
and the sum, including choices of $i$, cells and both
transition tests, is less than $\mathfrak b(\eta)$ for small $\eta$,
since $N\ge e^{(29/10)h}$. The regular estimates on the
countable collection of strips hold from some index onwards
almost surely as before. The resulting loss and regularity
statements give the geometric conclusions by the proof of
Theorem~\ref{t:spectral-main}. Project away the auxiliary samples by
Fubini, retaining physical samples for which the good section
has positive probability. One choice from that section
works for the whole family. The auxiliary increments converge
smoothly to zero with $\eta$.

There is also a version allowing arbitrary compact sets of
drifts of bounded Gaussian width. Give the middle band
of the eight columns the Hilbert norm
\[
         \bigg(L^{-3}\sum_{L_c<n\le L_1}
                       \|\mathfrak u_n/W_n\|^2\bigg)^{1/2}.
\]
In \eqref{e:drifts} allow one more summand from any fixed
compact subset of $E_{R_*}$ whose projections have bounded
Gaussian width in $\|\cdot\|_D$. Include its ordinary norm
in the size bound and require $m\ge e^{-H}$. The same
probability estimate holds. Indeed the width in the
displayed norm is bounded by the sum of the block widths
times $(D/L)^{3/2}$ over the intersecting dyadic blocks,
hence is bounded. For $h>H$, by \eqref{e:gaussian-cover}
a net of radius $e^{-H}J^{-q-3}$ has log count
\begin{equation}\label{e:middle-width}
           O(e^{2H}J^{2q+6})=o(N).
\end{equation}
After division by the selected coefficient and cube
weights, the error has Euclidean norm at most
$C L^{3/2}J^{-q-2}$ and fits the same allowance as $m u$.

\subsection{Planes and smooth families}

For a fixed number of samples and a fixed $F$ the bounds
apply almost surely at all sufficiently small dyadic
$\eta$ by summability. Take $g=y=u=0$. Whenever $\sum|t_i|$
is small and positive, choose $\eta$ between this sum and
twice its value. Then $m\ge\eta/(2b)>\sigma_0(\eta)$.
The directions are almost surely linearly independent,
as can also be seen by using the determinant at any $b$
distinct real coordinates. This proves part 1 of
Theorem~\ref{t:ordinary}. Part 2 follows directly from
\eqref{e:drifts} with $b=\lambda=1$ and $v_1=0$, taking
the single drift as an affine space of dimension zero.
Thus every point of the ordinary ball of radius $\eta$
about $w^\circ$ lies within $\sigma_0(\eta)$ of a point
with the stated histories.

For part 3 take the same single sample and $g=u=0$.
Take $G$ smooth and put
\[
          t_1(y)=\exp(-\exp(|y|^{-\gamma/2}))\quad(y\ne0),
                         \qquad t_1(0)=0 .
\]
Choose $\eta$ within a factor of two above $|y|+t_1(y)$.
For small nonzero $y$ this gives $t_1(y)\ge\sigma_0(\eta)$.
Thus almost every fixed $X_1$ gives the required change
$t_1(y)X_1$. The ordinary analyticity of $\cD$ proved in
Section~\ref{s:chart} shows that the two constrained families
also have identical derivatives at zero of all orders in
the space of the same radius. This proves
Theorem~\ref{t:ordinary}. \hfill$\square$

The construction of the flat change works even on a Hilbert
space of parameters if the image of a neighbourhood has
compact closure of bounded block widths as above. Use
$t_1(y)=\exp(-\|y\|^{-\gamma/2})$ off zero, taking $\eta$
within a fixed factor above $\|y\|+|G(y)|_{S,R_*}+t_1(y)$.
For example one can change
$G(y)=\sum_i a_i y_i v_i$ on $\ell^2$ for any bounded
sequence $v_i$ and any $a\in\ell^2$. The tails tend to
zero in operator norm by Cauchy--Schwarz. On the unit
ball the squared Gaussian width in a block is at most
$\sum_i a_i^2\|v_i\|_D^2$, uniformly bounded.

\subsection{An infinite sequence of directions}

One can specify a bounded sequence of directions after
choosing the centre. To control an infinite series we cover
its projection to the frequencies of a single test.
The cost depends on the sum of the amplitudes, irrespective
of how many terms contribute.

\begin{corollary}\label{c:series}
Let $a_i>0$ satisfy
\[
              \sum_{i>M}a_i\le C\log^{-q}(2+M).
\]
For every prescribed bounded sequence $v_i$ in $E_{R_*}$ and
every fixed $\lambda>0$, almost surely there is a $\delta>0$
such that the linear map
\begin{equation}\label{e:spectral-series}
     t\longmapsto\sum_{i\ge1}t_i(v_i+\lambda X_i)
\end{equation}
is injective on $\sup_i |t_i|/a_i<\infty$ and all additions
of \eqref{e:spectral-series} to $w^\circ$ with $\sup_i |t_i|/a_i<\delta$
satisfy the conclusions of Theorem~\ref{t:spectral-main}.
In particular one can take $a_i=i^{-1}\log^{-q-1}(2+i)$.
\end{corollary}

\begin{proof}
Include the independent auxiliary series as in
\eqref{e:drifts}. Suppose $|t_i|\le\delta a_i$,
$0<\delta\le1$, and
$e^{-k-1}\le m=\max_i|t_i|\le e^{-k}$. Splitting at
$e^{k/2}$ gives
\[
               \sum_i|t_i|\le e^{-k/2}+C\delta k^{-q}.
\]
For $h=\ep_* J\le k$ this is small enough for
\eqref{e:spectral-reserve} by \eqref{e:fourier_radius} once
$\delta$ is small and $k$ large. The finitely many early
tests persist as before.

For $h>k$ fix an index $j$ attaining $m$ and condition on
all other samples. Every direction in the sum has
bounded middle band norm by
\eqref{e:fourier_radius}. The set of sums with $i\ne j$
has Gaussian width at most $C\sum_i a_i$.
Use the net of \eqref{e:middle-width} with $H=k$,
keeping only $t_j$ as a series parameter. The extra
factor $e$ in the inverse amplitude is immaterial.
There are at most $e^{k+1}\sum_i a_i$
possible indices $j$. The transition probabilities are
summable over all $k$ and $h>k$. For the regular estimates
intersect the probability one events over $k$. The original
coefficient boxes are compact with uniform convergence
of the series, so conditioning uses measurable sections
as in Proposition~\ref{p:selection}. Shrinking $\delta$
excludes any finite number of exceptional $k$. This proves
the geometric conclusions after projection off the auxiliary
samples.

For injectivity, by scaling and a countable union take
$|t_i|\le a_i$ and $|t_j|\ge c_0>0$ for a fixed index.
Condition on all but $X_j$. If the series vanishes, then
\[
     -\lambda X_j\in
       v_j+\left\{\sum_{i\ne j}s_i(v_i+\lambda X_i):
                                   |s_i|\le a_i/c_0\right\}.
\]
In the block norm $\|\cdot\|_D$ the right side has bounded
Gaussian width. A net of radius $\log^{-2}(2+D)$ therefore
has log count $O(\log^4(2+D))$. Dividing by the cube weights
of $\lambda X_j$ gives balls of radius $O(\sqrt d/\log D)$
in the cube of dimension $d\asymp D^3$. Each has relative
volume at most $(C/\log D)^d$ by the Euclidean volume
formula. The probability tends to zero, proving injectivity.
\end{proof}
\section{Stability beyond all Gevrey orders}\label{s:smooth}

We turn to data with many more short waves. We can allow
the logarithm of the norm of the $m$th derivative to grow
as \emph{any} fixed power of $m$ greater than one. The
evolution will have exactly the same oscillations and
statistics as before. There is a change in the proof.
Here we can prescribe the variations directly on the
slice where the failure is detected. The frequency band
is wide enough that localization works even on this
later slice.

\subsection{The spaces and the result}

Fix $b>1$, $a>0$ and use $\ell_n=\log(2+n)$. Write
$\mathcal B_a$ for the space with norm
\begin{equation}\label{e:smooth_norm}
    |w|_a=|w_0|+\sup_{D=1,2,4,\ldots}
             \left(\sum_{D\le n<2D}e^{2a\ell_n^b}
                                             \|w_n\|^2\right)^{1/2},
\end{equation}
using the same Sobolev normalizations as in
Section~\ref{s:ball}, also for data. Take
\begin{equation}\label{e:smooth_weights}
 \begin{gathered}
    W_n=n^{-3/2}e^{-a\ell_n^b}\quad(n>0),\qquad W_0=1,\\
    G(z)=
     \begin{cases}
         \log(2+z),& b>2,\\
         z^\varsigma,\quad 2-b<\varsigma<1,&1<b\le2 .
     \end{cases}
 \end{gathered}
\end{equation}
In the second line one can take any exponent in the stated
range. Use the same isometry invariant norms $\|\cdot\|_n$
from Section~\ref{s:ball}, with the same law for the $V_n$.
Set
\begin{equation}\label{e:smooth_ball}
 \|w\|_{\cE_a}=\inf_{w=v+g}
       \left(|v_0|+\sup_{n>0}\frac{\|v_n\|_n}{\sqrt{m_n}\,W_n}
                                   +|e^{qG(\ell)}g|_a\right).
\end{equation}
Again any positive increase in the base Sobolev indices
pays for the extra weight.

\begin{principal}[Smooth data]\label{t:smooth}
For each $b>1$ and $G$ as above, and given $\ep$ and
annuli as in Theorem~\ref{t:spectral-main}, there are a torus,
a chart, $a>0$ and an integer $q$ such that for almost
every choice of the subspaces there is a nonempty open
ball in \eqref{e:smooth_ball} with properties 1--3 of
Theorem~\ref{t:spectral-main}. The clock and record comparisons and
the statistical laws of Theorems~\ref{t:match} and~\ref{t:laws},
including the comparison by bits, hold on the ball.
For every $w$ in it, $w$ and $\cD(w)$ belong to $\mathcal B_a$
and for either $u=w,\cD(w)$ one has
\begin{equation}\label{e:sharp_smooth}
  \lim_{m\to\infty}
       \frac{\log\|\nabla^m u\|}{m^{b/(b-1)}}
                       =\frac{b-1}{b}(ab)^{-1/(b-1)} .
\end{equation}
In particular none of these data has any finite Gevrey order.
The initial displacements in matching satisfy
\eqref{e:matching-growth} with $\gamma=b/(b-1)$ and $D$
equal to the right hand side of \eqref{e:sharp_smooth}.
For every $0<a'<a$ the initial identification on the torus
therefore satisfies
\begin{equation}\label{e:matching-smooth}
                  |\Phi_d-\id|_{a'}\longrightarrow0
\end{equation}
with any fixed base Sobolev index.

The conclusions on planes and flat changes in parts 1 and
3 of Theorem~\ref{t:ordinary} hold with $\mathcal B_a$ in
place of $E_{R_*}$, using the same prescription for the
compactly supported law with the new $W$.
\end{principal}

\subsection{The constraint chart and the sharp growth}

We first check the norm at the endpoints of the construction.
On dyadic blocks \eqref{e:fourier_radius} now takes the form
\begin{equation}\label{e:smooth_fourier}
 \begin{split}
    \|w_n\|&\le e^{-a\ell_n^b}|w|_a\quad(n>0),\\
    \sum_{D\le n<2D}\|w_n/W_n\|^2&\le 8D^3 |w|_a^2,\qquad
    |W x|_a\le C\left(|x_0|+\sup_{n>0}\|x_n\|/\sqrt{m_n}\right).
 \end{split}
\end{equation}
These follow directly by the lattice count. As before we
obtain a Banach sum and compact support for the indicated
law by the extra factor $\ell_n^{-1}$.

The chart is analytic at this weight for small $a$. Here
are details for the dyadic norm. Write $P(n)=e^{a\ell_n^b}$
for $n>0$, $P(0)=1$. Uniformly for $0<a\le1$,
\[
                 P(|\xi+\zeta|)\le C_b P(|\xi|)P(|\zeta|)
\]
in integer frequencies. Indeed for $|\xi|\ge|\zeta|$ large
the increment in $\ell^b$ is at most
$C_b \ell_{|\xi|}^{b-1}|\zeta|/|\xi|$. The function
$\ell_t^{b-1}/t$ is eventually decreasing, so this increment
is absorbed by $\ell_{|\zeta|}^b$ for large $|\zeta|$ and
bounded otherwise. With base $H^s$, $s\ge4$, this gives
the product estimate. For a larger input block $D$ and
a smaller one $E\le D$ the weighted convolution costs at
most $C E^{3/2-s}$ times the two block norms, using the
smaller block in $\ell^1$. At a given output block only
boundedly many $D$ enter with $E\le D/4$. For comparable
inputs we may sum the displayed bound over all $D$.
Constant modes are immediate.

Work directly about the prepared representatives in the
charts following \eqref{e:tilt_density}. They have uniform
Gevrey bounds of order two by Lemma~\ref{l:transport},
including for the inverse metric and powers of the determinant.
Thus the equations are analytic in the dyadic norms with
uniform bounds, by the product estimate. The augmented
differentials have uniformly bounded inverses in the base
norms. The inverse matrices in the base Sobolev normalizations
have entries bounded by $C e^{-c|\xi-\zeta|^{1/2}}$, treating
finite target coordinates as constants. Indeed the translation
conjugates have uniform Gevrey bounds of order two in operator
norm by the analytic inverse formula, as for
\eqref{e:regular_inverse}. Take a Fourier coefficient in the
translation variable. These matrices act boundedly in the
dyadic spaces. A shift by $\xi-\zeta$ costs
$C_b P(|\xi-\zeta|)$ times a fixed polynomial in its length,
since a shifted block meets at most this polynomial number
of blocks. The decay bound is summable with this cost. This
proves the chart assertion by the implicit function theorem
and base uniqueness. The uniform Gevrey bound also proves
convergence of the prepared Fourier truncations in this norm.

For the upper bound in \eqref{e:sharp_smooth} sum over blocks
and maximize $m y-a y^b$ over $y\ge0$. The sum does not change
the leading constant. For instance reserve an arbitrarily
small positive fraction of $a$ for summation and note that
the upper end of a block costs at most $(2\omega)^m$ when
$y=\log D$. Conversely \eqref{e:saturation} with the new
$W$ gives the matching lower bound for $w$, using the dyadic
block containing $\exp((m/(ab))^{1/(b-1)})$ and its smaller
frequency and smaller weight $W_n$ for lower estimates.
Changing $y$ at this maximum by a bounded amount costs
$O(m+1)$ in the exponent. Projection by $J$ gives the same
lower bound for $\cD(w)$ since the tested block tends to
infinity and $d_*$ is analytic.

\subsection{The frequency for one era}

Use \eqref{e:two_arrays} with the new $W$ and with $W'$
of the same form with $2a$. Here $0<a\le1$ is fixed and
$\tau=e^{-r^D}$ with $D$ sufficiently large. We have
\eqref{e:smooth_inputs} with $\beta=1/(b-1)$ by the same
maximization as above. The additions have $C^j$ norms at
most $\exp(-r^D+C(j+1)^{1+\beta})$. The truncated part
has the uniform bounds of order two. Thus the choices and
the preliminary smallness assertions of Section~\ref{s:centre}
apply, increasing $D$ to cover all the finite initial
requirements. As before we allow an additional small closed
ball, now in $|\cdot|_a$, in all eight functions.

Keep $h,A,l$ of \eqref{e:two_depths}. Set
\begin{equation}\label{e:smooth_band}
 \begin{gathered}
   p=(A/a)^{1/b},\qquad L=e^p,\qquad
   \rho=\begin{cases}
          L^{-1/2}&\text{at one position},\\
          L^{-1} e^{b_1 G(p)}&\text{at several positions}.
         \end{cases}
 \end{gathered}
\end{equation}
The first choice is uniform as $r\to\infty$ with $J>j_0$.
In the second fix $r$ and take $J\to\infty$.
Here $\log p\asymp J$ and $r$ is bounded by a fixed power
of $J$. Put $\varsigma=0$ in the case $b>2$. Choose
$\lambda<1$ and then $\delta>0$ so that
\begin{equation}\label{e:smooth_slack}
        \lambda+20\delta<1,\qquad
        1+20\delta<\min\{\lambda b,b-1+\varsigma\}.
\end{equation}
We take $\ep_*$ small enough depending on these choices.
In particular all uses of $F_J$ through cut $l$ below,
including fixed powers and factors polynomial in $J,r$,
can be taken at most $p^\delta$. This follows from
\eqref{e:F} and $\log p\sim h/b$. The common parameter $P$
of Proposition~\ref{p:transfer} with orders through $O(p^2)$
also obeys this convention, since the logarithm of the
order is $O_b(h)$.

\begin{proposition}\label{p:smooth_rank}
At the occurrences of Section~\ref{s:cuts}, the joint
reading $\cY_l$ has a differential with right inverse in
raw frequencies through $L$ of norm at most
$\exp(p^{1+4\delta})$. In the second range use the same
separation by $10\rho$ and localization to one ball as
in Proposition~\ref{p:rank}. The bound holds also for
regular readings as in Proposition~\ref{p:regular_rank}.
The lower bound on $b_1$ is fixed independently of the
regular strip and jet order.
\end{proposition}

\begin{proof}
For the rank calculation alone replace the eight functions
by their projections to $n\le\exp(p^\lambda)$. The error
in $C^{s_*}$ is less than $\exp(-p^{1+12\delta})$ by
\eqref{e:smooth_fourier} and \eqref{e:smooth_slack}, since
$s_*\le p^\delta$. Through two derivatives the bounds at
$l$ in Proposition~\ref{p:two_cuts} apply on this segment,
with fixed extra powers allowed in the orders. For raw
frequencies through $L$ the cost of the $C^{s_*}$ norm
is at most $\exp(p^{1+2\delta})$. Thus the error in the
joint raw differential is less than $\exp(-p^{1+10\delta})$,
even allowing $\exp(O(p))$ positions. The same holds on a
regular strip. We can work at the truncated background with
the continued word, times and normal branches. Their low
order margins persist. In particular the normal launches
are still separated by $c\rho$ since the change in launch
labels is $o(\rho)$.

The truncation is useful because of the very high orders
needed to project the returned variations into the band.
Use $M=\lceil p^2\rceil$. The projected inputs through
$4M$ have bounds $\exp(C p^\lambda(j+1))$ in $C^j$ by
Fourier summation. The regular operations, the extension,
and the whole evolution through $l$ have bounds
\[
             \exp(p^{\lambda+2\delta}(j+1)),
                         \qquad j\le 2M ,
\]
by \eqref{e:regular_order}, \eqref{e:old_label_rate} and
\eqref{e:linear_rate}. In the last application take the
initial slope $O(p^\lambda)$, with room for $P^{60}$
extra orders. For the low orders bounded by fixed powers
of $P$ and $J$ we retain the better logarithmic bounds
$p^\delta$ by applying the estimates afresh with
\eqref{e:smooth_inputs} and \eqref{e:rough_prefix}.
Here and in what follows take $\ep_*$ small after the
fixed powers have been specified.

\subsection*{Return from the cut used for detection}
Work now at $l$ itself. Use \eqref{e:projected_variation}
with $l$ in place of $k$ and the same number of extra
orders relative to the length of the word. Indeed $R_l$
is at least $c r 2^{20h-2}$. The errors in constraint
recovery at the centre of the bump still contain
$e^{-R_l/\cB}$, by the gap and the exact constraint
identities, also at the truncated background. All costs
for the specified jet and its small matrix correction
have logarithms at most $p^\delta$. The radius $\rho$
is much smaller than the work widths, and the travel
after the earliest of these cuts is $o(\rho)$. Thus the
support argument of Section~\ref{s:access} applies.
In the normal case apply the construction of
Section~\ref{s:waves} with $y_i,p_i$ at $l$. Separation
on $\Sigma_B$ and the symplectic pairing are unchanged.
The remainder in the matrix estimate is still negligible,
since $P(r)=o(p)$ for every fixed polynomial.

We detail the frequency cost. Set $F=p^{C_2}/\rho$ with
$C_2$ fixed sufficiently large. In \eqref{e:freq_product}
take $u_*=p^{\lambda+5\delta}$. The multiplier bounds hold
through $M$ plus the required reserve by the background
estimates just proved, \eqref{e:sub} and \eqref{e:inverse_high}.
In applying \eqref{e:sub} to a sequence, the high input
slope is used only once, with a shift by four orders per
letter. The number of letters is polynomial in $J$.
Since $B_\sharp\le u_*=o(\log F)$, \eqref{e:forced-frequency}
gives \eqref{e:freq_transport} with $P$ now taken through $l$.
Its logarithmic cost is at most
$p^{1+2\delta}$. The polynomial and bump at the cut have
bounded weighted norms up to $\exp(p^{2\delta})$ for large
$C_2$, since $C^j(j!)^2\le (C p^4)^j$ through $2M$.
The derivatives used in \eqref{e:projected_variation} cost
at most $P^C\log F$ in the logarithm.

Return to physical variables and then to the eight inputs.
For fixed $r$ the regular parts cost at most a factor
$C_r p^{C_0}$ in frequency and fixed powers of $F$ in
size by Lemma~\ref{l:short_wave}, using the analytic
coordinate change in Lemma~\ref{l:physical} as well.
For the waves the amplitudes on $\Sigma_B$ and their phase
have the above background bounds by the argument following
\eqref{e:wave_columns}. The derivatives of the oscillatory
factor with $\Lambda=C_3/\rho$ cost at most
$(C_r p^{C_0}F)^j$ in order $j$ by the composition estimate
in Lemma~\ref{l:short_wave}. The fixed differential
correction and the return to the inputs therefore have
the same frequency bound with fixed extra powers of $F$.
At one position with $r$ variable the coarser
\eqref{e:regular_variation} suffices. It costs
$p^{\lambda+4\delta}$ per order in the logarithm, including
any fixed polynomial in $r$, which fits in the larger
frequency gap there.

The prescribed gravitational variations may change the
normal momenta. Correct them as in Proposition~\ref{p:rank}.
The cost of the induced change uses only $s_*\le p^\delta$
orders, with logarithm at most $p^{1+3\delta}$. Consequently
the joint inverse before Fourier projection has log norm
in $C^j$, $0\le j\le M$, bounded by
\begin{equation}\label{e:smooth_return}
   p^{1+4\delta}/2+j\big(\log(1/\rho)+
       \begin{cases}
              p^{\lambda+5\delta}&\text{in the first range},\\
              C_4\log p&\text{in the second}
       \end{cases}\big).
\end{equation}
Here all terms independent of $j$ have been bounded by
$O(p^{1+3\delta})$, including the count of positions.
On a regular strip the construction of
Proposition~\ref{p:regular_rank} gives the second bound
directly. Indeed start with its scaled bumps, apply
Lemma~\ref{l:short_wave} to $R_b$ and to the return from
the strip, with only fixed extra orders. The scaled matrix
correction used only two negative orders and bounded
orders depending on the jet. Constants depending on this
fixed jet and strip are absorbed for large $p$, with $C_4$
common to all.

Choose $b_1>C_4+10$. Fourier truncation through $L$
then costs less than $e^{-M}$ in error in $C^{s_*}$, by
subtracting $(M-s_*-4)p-O(M)$ at $j=M$ in
\eqref{e:smooth_return}. The forward cost at $l$ and the
number of positions are absorbed. The raw norm is bounded
by the low orders of \eqref{e:smooth_return}. Finally
absorb the change back from the truncated background by
the differential comparison at the beginning of the proof.
This proves the proposition.
\end{proof}

\subsection{Simultaneous failures with the new weights}

The selection of a centre in Section~\ref{s:centre} now
works using the first range in \eqref{e:smooth_band} and
Proposition~\ref{p:smooth_rank}. In fact $p^{1+4\delta}=o(A)$,
the logarithm of the number of coordinates is $O(p)$ and
$\min_{n\le L}\tau W'_n\ge e^{-3A}$. The cost of the
$C^{s_*}$ norm on the band is also $e^{o(A)}$. Thus the
same affine approximation in boxes gives
\eqref{e:centre_bounds}, uniformly in $x$.

For the second range put
\begin{equation}\label{e:smooth_sample}
 \begin{gathered}
   v=G(p),\qquad u=p^{1+6\delta},\qquad
   L_0=\sqrt L,\quad L_c=L e^{-(3b_1+10)v},\quad L_1=L e^{v},\\
   N=\lfloor L^3e^{-(3b_1+5)v}\rfloor,\qquad \delta_J=J^{-2}.
 \end{gathered}
\end{equation}
In particular $N\rho^3=o(\delta_J)$. The upper cutoff
satisfies
\begin{equation}\label{e:smooth_gap}
             a(\log L_1)^b>A+200u
\end{equation}
for large $J$, since $p^{b-1}v\gg u$ by
\eqref{e:smooth_slack}. This gap is where the two
possibilities for $G$ enter.

Here is the corresponding form of Proposition~\ref{p:selection}.
In \eqref{e:allowed_middle} use
\[
   e^{-A-100u}\quad\text{for the raw error},\qquad
   e^{-T v}\quad\text{for the cube displacement},\qquad
   d+p_1\le e^{5v} L^3 .
\]
Require the right inverse in $z$ to cost at most $e^{A+u}$.
Keep all the other assumptions and tests, including
\eqref{e:regular_test}. For $T$ sufficiently large the
probability in that proposition is at most $e^{-Nv}$.

To prove this, localize and fix separated positions as in
that proof. Use mesh step $e^{-3A}$ on the low modes and
the time, and the same polynomial mesh for regular tests.
The log count is $O(A(1+L_0^3)+A^2)=o(N)$. By
\eqref{e:smooth_gap} the tail above $L_1$ costs less than
$e^{-A-150u}$ in $C^{s_*}$. Indeed on a dyadic block the
cost apart from the weight is at most
$\exp(C(s_*+1)\log(2+D))$ and $s_*\le p^\delta$.
The tail in the resulting sum decreases at least geometrically
by \eqref{e:smooth_slack}. The part above $L_0$ costs at
most $e^{-cA}$ for fixed $c>0$. The mesh errors below $L_0$
are negligible also in $\mathcal B_a$.

Taylor expansion at the common low part now needs only a
fixed degree. Through any preassigned fixed order the raw
derivatives of the continued readings through frequency
$L_1$ have norms at most $e^{p^{1+3\delta}}$ on the actual
truncated segments. To check this use the proof of
Lemma~\ref{l:taylor} through that degree, with a finite
cutoff in \eqref{e:regular_order} and $\sigma=0$ in
Proposition~\ref{p:transfer}. The spatial orders
required are at most $p^\delta$, allowing the
fixed increases of powers before choosing $\ep_*$.
The initial slope in \eqref{e:input_slope} for these
orders is at most $C(1+(M'+c)^\beta)$ for the required
maximum $M'$ with the reserve included, by
\eqref{e:smooth_inputs} and the regular estimates. Thus
all logarithmic costs except the raw directions can be
bounded by $p^\delta$ after allowing for these fixed powers.
As in \eqref{e:high_variations} the raw directions
contribute an additional factor $\log(2+L_1)=O(p)$
in the logarithm.
On a fixed regular strip the same calculation uses a
fixed finite number of derivatives.

Use degree greater than $5/c+2$ in the raw increments
through $L_1$. Taylor's estimate and the second derivative
bound for the tail and time changes prove that at the
witness, after substitution in the middle band,
\begin{equation}\label{e:smooth_approximation}
        |L_i-v_{*,i}|+\|D_{\rm raw}L_i-D_{\rm raw}Y_i\|
                                  \le e^{-A-80u}.
\end{equation}
Here the notation for the three readings is that of
\eqref{e:middle_accuracy}. Use \eqref{e:cut_accuracy} for
the difference of values. The polynomial itself has first
two derivatives bounded by $e^{p^{1+4\delta}}$ in a ball
of radius $2e^{-cA}$, so the last substitution is justified
even when the substituted input goes beyond the segment.

Use the original polynomial in \eqref{e:small_slope}
directly at each position. Its degree and the number of
choices, including branches, are at most $e^{O(J)}$.
Their logarithms are now $O(v)$. Thus the change of
variables of Section~\ref{s:suffix} is unnecessary here.
Use Lemma~\ref{l:direction} with $B=A+20u,\ s=u$, also
for the regular test. With probability at least $2^{-N}$
there are simple real zeros requiring changes in the
outputs of total norm at most $\sqrt N e^{-A-20u}$.
By \eqref{e:smooth_approximation} and Proposition~\ref{p:smooth_rank}
the joint raw differential through $L$ has a right
inverse of norm at most $e^u$. Its Hessian bound on a
ball of radius $e^{-A}$ is also at most $e^u$.
The contraction argument of Section~\ref{s:spectral-selection}
gives a raw change through $L$ of size at most $e^{-A-15u}$.
The component in $H$ costs at most $e^{-14u}$ in $z$,
and we allow the same extra parameters in $H^\perp$.
This gives a regular zero of the composed polynomials.

Apply \eqref{e:tube_free} with all degrees bounded by
$e^{C v}$. The ratio of total dimension to $N$ is at
most $e^{C v}$. There are fewer than $N/4$ free parameters,
and $u/v\to\infty$. The log probability after the unions
and averaging over directions is at most
\[
                          C Nv-\tfrac34 N T v .
\]
Since $\log(2/\delta_J)=o(v)$, sampling the positions
as before proves the asserted $e^{-Nv}$ bound.
The constants multiplying $Nv$ here are independent of
the regular strip and its fixed orders for large $J$.

\subsection{Completion of the smooth theorem}

Use the four-dimensional case of \eqref{e:random_subspace}.
Take $q_1>T+3b_1+20$ and $q>2q_1$ in
\eqref{e:smooth_ball}. Replace \eqref{e:spectral-reserve} by
\begin{equation}\label{e:smooth_reserve}
        \sum_{L_c<n\le L_1}\|(\Delta\mathfrak u)_n/W_n\|^2
                    \le \tau^2 L_1^3 e^{-2q_1 v}.
\end{equation}
This covers the contribution of $g$ by
\eqref{e:smooth_fourier}, since $G(\ell_n)/v\to1$
uniformly on the band. For the isometries take
$K=\lceil e^{(2q_1+4)v}\rceil$ terms per length and mesh
the operators and matrices to $e^{-(q_1+2)v}$. The log
count is $O(p K L_1^2)=o(N)$ and the errors fit in
\eqref{e:smooth_reserve}. There are at most
$C L_1^3 e^{-2(q_1-T)v}=o(N/p)$ exceptional shifts, so their
supports also cost $o(N)$ in log count. Since
$m'_n=m_n$ there are no $Y_n$ directions, and the right
inverse costs at most
\[
           C\max_{n\le L}1/(\tau W_n)\le e^{A+u}.
\]
The cube density and dimension meet the required bounds.
This proves all the almost sure estimates of
Section~\ref{s:open}. That argument gives
\eqref{e:saturation} by \eqref{e:smooth_fourier}, hence
\eqref{e:sharp_smooth}. The geometric construction, matching
and laws use the same summable volume losses and uniform
smooth bounds. For the initial identifications take $\ep_*$
small enough also for Proposition~\ref{p:matching-growth}.
All eight inputs have the stated upper rate by the upper
bound in \eqref{e:sharp_smooth}. To see \eqref{e:matching-smooth},
take $a'<a''<a$ and in \eqref{e:matching-growth} take
$D+\eta$ less than the constant of \eqref{e:sharp_smooth}
at $a''$. On the dyadic block starting at $N$ use order
$\lfloor b a''(\log N)^{b-1}\rfloor$ in that estimate.
The same maximization in reverse gives an unweighted block
bound $\exp(-(a''+o(1))(\log N)^b)$ uniformly in the
displacements, including the cost of any fixed Sobolev
index. This proves the convergence by a uniform tail bound.

Finally consider the random perturbations with the new $W$.
For small $\eta$ take
\[
     G(H)=\gamma\log(1/\eta),\qquad
     \sigma_0=\exp(-H^{1+\delta}),\qquad
     \mathfrak b=\exp(-e^{5H/2})
\]
with $0<\gamma<1/(2q_1)$. The proof of
\eqref{e:drifts} works with these choices, the norm
$|\cdot|_a$ and with the last term $m u$ omitted.
Indeed for $p\le H$ use \eqref{e:smooth_reserve}, since
$\eta e^{q_1 G(p)}=o(1)$. For $p>H$ allow up to $e^{2H}$
samples and affine dimension $e^{2H}$. The selected cube
inverse through $L$ costs at most
\[
     C\sigma_0^{-1}\max_{n\le L}\ell_n/W_n\le e^{A+u},
\]
where $u$ is as in \eqref{e:smooth_sample}. Mesh the
finite Lipschitz family to step $e^{-3A}$ in its parameters.
Again $N\ge e^{(29/10)p}$ so the union costs less than
$\mathfrak b$, using the eventual geometric growth of
$p$ with $J$. Apply the dyadic argument of
Section~\ref{s:ordinary}. For the flat change take the
amplitude $\exp(-H(|y|)^{1+\delta/2})$ at $y\ne0$.
It is smooth and flat at zero by the two explicit forms
of $G$, and exceeds $\sigma_0(\eta)$ for $\eta$ within a
fixed factor above $|y|$ near zero. This proves
Theorem~\ref{t:smooth}. \hfill$\square$

\readingpart{Derivative bounds and the comparison of clocks}
\contentspart{Open sets defined by derivative bounds}
\section{Open balls defined by ordinary derivatives}\label{s:ordinaryballs}

The spectral ball allows all perturbations at a slightly
higher base Sobolev order. We now keep the base order
and radius fixed and let \emph{every} Fourier coefficient
vary subject to the ordinary derivative bound. This
requires a change in what is counted. A very small
nonzero twist can postpone a transition far beyond
the time predicted by the unshifted line. We shall
retain such a position. After solving on each finite
time interval we test only the positions where a
transition is lost forever.

Use the four functions and spaces $E,X$ of
Section~\ref{s:balls}. The norm of an ordered array
of derivatives is the Euclidean norm over all its
entries, including all orders of its indices. Let
\begin{equation}\label{e:ordinary-bounds}
 \|v\|_{M,R}=\sup_{m\ge0}\frac{R^m}{M_m}\|\nabla^m v\|_E,\qquad
 M_m=(m!)^S\quad\text{or}\quad
 M_m=\exp\big((p-1)(m/p)^{p/(p-1)}\big) .
\end{equation}
We take $1\le S<\infty$ in the first case and
$p\ge10^6$ in the second. The second space contains
every ball of finite Gevrey order and positive radius
as a relatively compact set, by the ratio of the weights
and compactness in each fixed order.

For $S>1$ we will compare data even when all the signs
of the high Fourier coefficients can change independently.
Write $w_{n,\mu i}$ for the base normalized real coefficients
of the four functions in $H_n$ and take $R_*=R$ in
\eqref{e:weight}. For $B\ge1$ put
\begin{equation}\label{e:fourier-moduli}
 \delta_B(w,w')=\liminf_{D\to\infty}\frac1{D^3}
 \sum_{0<n\le D}\sum_i
 \min_{B^{-1}\le a\le B}\sum_{\mu=1}^{m_n}
 \min\left(1,\frac{(|w_{n,\mu i}|-a|w'_{n,\mu i}|)^2}{W_n^2}\right).
\end{equation}
Thus $\delta_B=0$ allows a separate bounded rescaling
on each eigenspace in each function. It also allows
arbitrary changes in a set of coefficients of vanishing
proportion along a subsequence of cutoffs.

\begin{principal}[Derivative bounds]\label{t:ordinary-balls}
Specify $\epsilon>0$ and finitely many initial momentum
annuli as in Theorem~\ref{t:spectral-main}. For either
choice in \eqref{e:ordinary-bounds} there are a torus,
a chart \eqref{e:chart_intro}, a radius $R>0$ and a
nonempty open ball with the following properties.
\begin{enumerate}
\item Each datum has a compact set of normal launches
of relative volume greater than $1-\epsilon$ with
oscillatory ends and typical records as defined in
Section~\ref{s:balls}. The same holds for relative
Liouville volume in each annulus for each mass.
The parameter $U$ of the full record is the restriction
of a smooth submersion in each case. Both $v$ and
$\cD(v)$ have finite norm at $R$ and infinite norm
at every larger radius.
\item The development has no nonzero local Killing
fields near the initial surface or along any of the
selected histories. In the analytic case and for the
second weight the four real components of
$\tr\cW^2,\tr\cW^3$ give local coordinates almost
everywhere in the maximal globally hyperbolic
development. For $S>1$ this last conclusion holds on
a dense $G_\delta$ in the ball.
\item Fix any datum $d_0$ in the ball. For $d\to d_0$
in $X$ within the ball one can match the entire lists
on compact sets of relative volume greater than
$1-\epsilon$ on both sides. The maps on launch positions
are smooth diffeomorphisms tending to identity in
$C^\infty$. In phase space they are symplectic, with
one map per mass for all the annuli. The normalized
laws of the lists on matched sets converge in total
variation. Lifetimes converge uniformly. An increasing
change of elapsed proper or affine time tending uniformly
to identity matches all crossings and makes the folded
speciality indices uniformly close. The curves of elapsed
time and folded index are uniformly close also at equal
arclength. These comparisons are possible also for two
moving data when their $X$ distance tends to zero.
\item For analytic data and for the second weight the
first population $A_0$ can be fixed with further loss
$o(1)$ from it. For $S>1$ this holds at almost every
centre constructed below and on a dense $G_\delta$
of reference data if, in addition to convergence in
$X$, $\delta_B(w,w_0)\to0$ for some fixed $B$.
In particular convergence in the same Gevrey norm
suffices. For the second weight the assertions
hold throughout a closed ball of positive radius.
\item For $S>1$ one may fix $A_0$ at \emph{every} reference
with loss $o(1)$ for convergence in $X$ through a single set
$\mathcal G$ of approaching data. This set is dense
$G_\delta$ both in the relative $X$ topology and in the
derivative norm. In the four functions this holds almost
surely for every Gaussian law of full support in
$(H^q)^4$ for sufficiently large finite $q$, and for
every law there with conditional densities on finite
Fourier blocks given the remaining coefficients, in
each case restricting the assertion to the ball.
\end{enumerate}
\end{principal}

The distinction in part 4 is between a preassigned small
loss and a loss tending to zero at a fixed reference
population. In part 5 one may also vary the approaching
data in prescribed finite dimensional families by
Proposition~\ref{p:flat-avoidance}. The changes of launch
point converge with simultaneous bounds on all derivatives
by Proposition~\ref{p:ordinary-growth}. For $1\le S<\infty$
the symplectic maps converge in every Gevrey order
above $\max(S,2)+1$, the normal maps in every order
above $\max(S,2)+3$. For the second weight the leading
coefficient of $\log M_m$ is preserved in the
symplectic matching even through arbitrarily long
waits by Proposition~\ref{p:phase-sharp}.
In every ball an arbitrarily small random perturbation
also gives the two infinite clock laws and the prediction
counts of
Theorems~\ref{t:analytic-normals} and \ref{t:ballaccuracy}.
The same random direction works at all sufficiently small
nonzero amplitudes on prescribed families, including
balls of the same Gevrey order with the logarithmic
saving in \eqref{e:sample-orders}.
These clock comparisons hold throughout closed balls
with the additional bounds of Theorem~\ref{t:clock-balls}.
As for part 2,
Theorem~\ref{t:point-separation} shows that on a dense
$G_\delta$ nine curvature scalars distinguish every pair
of events in the development.

\subsection{The same radius for data and constraints}

Write $I v_\zeta$ for Fourier coefficients normalized by
the base weights $\langle\zeta\rangle^{s_i}$,
$\zeta=\omega n$, $n\in\ZZ^3$, where $s_i=s_0+2$ for
the metric variables and $s_i=s_0+1$ for the others.
The first choice in \eqref{e:ordinary-bounds} has
exactly the estimates of Proposition~\ref{p:chart}.
For the second let
\[
 y=\log(R|\zeta|),\quad A(y)=y_+^p,\qquad
                   Z_m(\zeta)=R^m|\zeta|^m/M_m .
\]
Use the limiting conventions at zero, $Z_0=1$.
In addition to $\sup_m\|Z_m I v\|_2$ we shall use
$\sup_m\|Z_m I v\|_1$ and the following intermediate
norm. For a nondecreasing sequence $t_m\ge1$ take
\begin{equation}\label{e:near-square}
 \begin{gathered}
 t_{2m+2}\le C t_m,\qquad \sum_{k\ge1}t_{\lfloor E_k\rfloor}^{-2}<\infty,
                  \qquad E_0=1,\quad E_{k+1}=\exp E_k,\\
 \mathcal K(t,a)=\inf_{a=b+c}(\|b\|_1+t\|c\|_2),\qquad
                \|v\|_{t}=\sup_m\mathcal K(t_m,Z_m I v).
 \end{gathered}
\end{equation}
Here $t_m=(1+\log^*m)^\beta$ works for any $\beta>1/2$,
where $\log^*$ counts iterations down to one and
vanishes for $m=0,1$. We have
\[
 \|v\|_{M,R}\le\|v\|_t\le
           \min\big(\sup_m\|Z_m I v\|_1,\sup_m t_m\|Z_m I v\|_2\big).
\]
At each order an equivalent norm takes the absolute
sum of the largest $\lfloor t_m^2\rfloor$ entries and
$t_m$ times the square norm of the rest. For one
inequality use this decomposition. For the other
bound the first sum by Cauchy--Schwarz on $c$ and
discard the largest $\lfloor t_m^2\rfloor$ entries
of $b$ to estimate the remaining square norm.
All the spaces are complete by passage to each fixed
order.

For $y\ge1$ group the frequencies by $k\le y^{p/2}<k+1$.
Each of the three norms is equivalent to the supremum
of the corresponding sequence norms of $e^{A(y)}I v$
in these groups, plus the bounded low frequencies.
For the intermediate norm take $m_k=\lceil p k^{2(p-1)/p}\rceil$
in $t_{m_k}$. Indeed with $y_*=(m/p)^{1/(p-1)}$,
\begin{equation}\label{e:power-dual}
             y^p-my+\log M_m\asymp_p (y^{p/2}-y_*^{p/2})^2 .
\end{equation}
Divide by $y_*^p$ and use the second derivative at
one and the limits at zero and infinity. For $m=0$
it is immediate. Consecutive $y_*^{p/2}$ have gaps
tending to zero. The reverse estimate sums the Gaussian
bound over $k$, absorbing the polynomial cost in
$1+|k-y_*^{p/2}|$ of changing $t_{m_k}$ to $t_m$.
In particular a single unit coefficient in each of
infinitely many separated groups is allowed in all
three norms after removing the exponential weight.
A unit square norm spread uniformly over many more
than $t_{m_k}^2$ entries illustrates the difference
between the first and intermediate spaces. Dividing
that example by $t_{m_k}$ separates the intermediate
and absolute sum spaces.

The chart and its affine inverse are analytic at
the same sufficiently small $R$ in all three cases.
For $i\le m/2$,
$\log(M_m/(M_i M_{m-i}))\ge c_p i m^{1/(p-1)}$,
so $\sum_i\binom mi M_i M_{m-i}/M_m$ is bounded.
In products put the Sobolev weight on the larger
frequency. In expanding the $m$th power of the sum
of frequency lengths, interchange exponents if necessary
to put $i\le m/2$ on the smaller one. This only
increases the bound. For this factor use the absolute
sum controlled by its $H^s$ norm, $s>3/2$. For the
other use convolution by $\ell^1$ and
$t_m\le C t_{m-i}$. This proves the algebra estimate
also for the intermediate norm. Fixed derivatives
lower the base indices.

At the analytic reference the augmented differential
in \eqref{e:chart} and its inverse, after base normalization,
have matrix elements bounded by $Ce^{-c|\zeta-\eta|}$.
This follows by complex translation conjugacy as in
Proposition~\ref{p:chart}, treating finite rows as
frequency zero. Assign $i$ powers of $|\zeta|$ to the
difference frequency and $m-i$ to $|\eta|$ in the
binomial upper bound. The kernel costs $C^{i+1}i!$
in absolute sum and $t_m/t_{m-i}\le C(1+i)^C$.
Since $\log(M_m/m!)$ is eventually increasing, the
normalized sum is bounded by
$C_p\sum_{i\ge0}(CR)^i(1+i)^C$. The implicit function
theorem gives the claim with uniform margins on
compact interior analytic families. The high frequency
part of the affine inverse preserves the conclusion
about divergence at any larger radius.
\section{Recovering the rows at a finite time}\label{s:finiteinterval}

We use the four quantities of \eqref{e:four} in principal
rows. In this part $P$ will denote a time scale, with
times of order $P^2$. The required spatial order will
increase with $P$. We first give the estimates that
allow us to increase it at a later slice.

\subsection{Changing the order of a finite expansion}

Work on a complex polydisk of physical coordinates with
reference coframe $B$ in the original coordinates. Use
density one in the latter. The observed data and free
unknowns are
\[
 G=B^{-t}\gamma B^{-1},\quad J=B^{-t}\gamma\mathcal V B^{-1},
                 \qquad \theta=AB,\quad n=\diag\nu .
\]
Suppose the spatial factors of $B$ in
Section~\ref{s:polynomials} have size at most $e^{-H}$.
Let $e^l$ bound the inverse radius, the coefficients
of the original derivatives in physical coordinates,
$\partial\log\det B$, the order $K\ge1$ and the
reciprocal gaps and divisors through order $K$ at a
bounded simple diagonal $n_*$. Take $\log 2\le l=o(H)$.
Here $n_*$ may itself be holomorphic in position, with
these bounds throughout the disk.
We assume $|G-I|+|J-n_*|\le e^{-C_0 l}$ with $C_0$
sufficiently large.

Multiply spatial factors by $z$, and truncate at $z^{2K}$.
In the $\theta$ basis with the leading volume factors
removed, denote the last three sums by $Y_0,Z_0,M_0$.
Put
\[
 H_0=Y_0/Z_0,\quad J_0=\Sym(H_0M_0/Z_0^2),\qquad
                  \Phi_z(A,n)=(A^t H_0 A,A^t J_0 A).
\]
The symmetrization preserves the coefficients to this
order. On smaller disks there is a finite jet expression
$\mathcal I_K$ within $e^{-H}$ of $\Phi_0^{-1}$, with
row signs fixed, such that
\begin{equation}\label{e:finite-inverse}
        \Phi_1\mathcal I_K=\id+O(e^{-c(K+1)H}),\qquad
        \mathcal I_K\Phi_1=\id+O(e^{-c(K+1)H})
\end{equation}
on interior neighbourhoods. Both estimates allow one
variation. The individual maps have Lipschitz bounds
$e^{Cl}$ and their compatibility at different orders
uses the lower order in the exponent.

Indeed on a small $e^{-C_1l}$ neighbourhood of $I,n_*$
the optical rows of $AB$ are linear combinations of those
of $B$ with coefficients given by minors of $A$.
The curls use only the old curls and optical derivatives
of $A$. By the coefficient count in Lemma~\ref{l:complex},
a term of degree $2k$ costs at most
$\exp(-2kH+C(k+1)l)$, summed at that degree, on losing
$1/(10K+20)$ of the initial radius. Total differential
order is $O(k+1)$, so the Cauchy factors, including
factorials and differentiation of variable coefficients,
fit this bound. It uses no estimate on the condition
number of $B$.

At $|z|\le e^{H/4}$ the denominator differs from one
by at most $e^{-1.4H}$ and $\Phi_z-\Phi_0$ and its
first variation are $O(e^{-1.3H})$ on smaller balls.
Here $\Phi_0(A,n)=(A^t A,A^t n A)$. Its differential at
the centre first fixes the symmetric part of the row
variation, then the speeds and the skew part by division
by gaps. Start with $X_0=\Phi_0^{-1}(G,J)$ and iterate
\[
       X_{i+1}=\Phi_0^{-1}\big((G,J)-(\Phi_z-\Phi_0)(X_i)\big).
\]
Up to $i=K$ give up the stated width at each step.
Consecutive differences begin at degree $2i+2$.
Use the Taylor polynomial of $X_K$ through $2K$ at
$z=1$. Both compositions agree formally with identity
through this degree. On $|z|\le e^{H/8}$ the polynomials
stay in the input neighbourhood, so Cauchy estimates
give \eqref{e:finite-inverse} and the variation bound.
Uniqueness of the formal coefficients makes the free
rows independent of the choice of $B$. In particular
if the earlier order was $K'$ and the old error and
change of true data were $\eta,\delta$, increasing to
$K\ge K'$ changes the free data by at most
\[
                     e^{Cl}(\eta+\delta)+e^{-c(K'+1)H}.
\]
The new forward accuracy uses $K$ alone.

\subsection{Crossing finitely many centres}

On $[t_P,8P^2]$, $P^2\le t_P\le5P^2/4$, suppose
there are at most $C(1+\log P)^3$ curvature centres.
Assume the following bounds on the free lines between
successive centres, allowing one active self twist on
each half interval.
\begin{enumerate}
\item Row matrices and inverses cost at most $e^{CP^2}$.
Inverse spatial radii and coordinate derivative costs
have logarithms at most $P^{0.35}$. All speed divisors
and gaps needed through $K=\lceil P^b\rceil$, $b\ge6$
fixed, have polynomially bounded reciprocals.
\item The spatial factors except the active one have
size at most $e^{-P^{0.94}}$. The active ratio
$W(\theta_i)/(4\nu_i)$ stays close to its bounded
real central value on the complex disk. The logarithmic
volume derivative costs at most $e^{P^{0.4}}$.
The same bounds hold with enough room for the fixed
derivatives used in \eqref{e:R}.
\end{enumerate}
We verify these conditions below without a lower bound
on a twist whose centre has yet to occur. At the starting
slice assume all factors small as in part 2 and true
vacuum data within $e^{-P^{b+0.7}}$ of the forward
approximation. Then throughout the interval we have
true solutions with
\begin{equation}\label{e:finite-error}
 \begin{gathered}
 |(\gamma,\gamma^{-1},\mathcal V)-
  (\gamma,\gamma^{-1},\mathcal V)_{\rm app}|\le e^{-P^{b+0.6}},\\
 |\widetilde D|+|\widetilde N|\le e^{-P^{0.85}},\qquad
            |W|\le C,\qquad |\partial_s\log\widetilde N|\le C/\rho' .
 \end{gathered}
\end{equation}
Tildes denote the physical coordinates $s$ and units
of Section~\ref{s:physical}. The final radius $\rho'$
can be taken at least the original one times
$\exp[-C_b(1+\log P)^4]$. The metric is positive on
the real domain. The error in the normalized fields
relative to the single active solution is at most
$e^{-P^{0.90}}$ with fixed derivatives.

For the proof use the count in \eqref{e:few-active}.
At degree $2k$ the sum containing at least one inactive
factor has bound
\begin{equation}\label{e:inactive-sum}
        \exp\{C_b(k+1)P^{0.4}-P^{0.93}\max(1,2k/3-3)\}.
\end{equation}
The pure active terms end at degree four and their
denominators are bounded away from zero. At each centre
apply \eqref{e:extreme} to whole weights in coordinates,
using rational continuation through zero triangular
pivots. Only degrees $\ge cK$ can differ on the two
sides since $1+k$ before and after a reflection are
comparable. In the evolution equation clear denominators
before setting $z=1$, counting also the two spatial
factors in the right side. All terms through $2K$
cancel, and the remaining products have a factor of
degree at least $cK$, as in \eqref{e:one-polynomial}.
Thus the changes at the centres and the residuals in
the intervals are at most $e^{-P^{b+0.8}}$, paying
$e^{CP^2}$ for coordinate operations.

For clarity, form the orthonormal rows $H_0^{1/2}\theta$.
The skew generator is $O(e^{-P^{0.89}})$, so rotate
to Fermi transport. Adjoin the two constraints as in
\eqref{e:flat-system}. For the approximate fields the
augmented equations have error at most $e^{-P^{b+0.75}}$
by differentiating the residuals. This step uses only
the spatial evolution. The constraint variables are
bounded by the connection formulas even for lines
not satisfying the free constraints exactly. The speed
rows are bounded combinations of the optical rows and
the lapse uses $\det D$. Brackets obtain only additional
terms involving an optical derivative of the change of
frame. This proves the second line of \eqref{e:finite-error}
with margins for the approximation.

In the spatial Taylor norm at radius $\rho$, write $Z$
for the error in the augmented fields, multiplying
$\Delta\widetilde D$ by $e^{P^{0.7}}$. As in
Section~\ref{s:kinetic},
\[
 Z'\le C(Z+Z^2)+e^{-P^{b+0.73}}+
    (\rho'+e^{-P^{0.8}}+C e^{-P^{0.7}}Z)\partial_\rho Z .
\]
Here $\rho'$ denotes the time derivative in this formula.
The scaling pays the derivative of the approximate
fields multiplying $\Delta\widetilde D$, and the reverse
term contains the small optical speed. Take
$\rho'=-2e^{-P^{0.8}}$ while $Z\le e^{-P^b}$.
Taylor truncation and passage to smaller disks give the
solution as before. The homogeneous constraint equations
start at zero. The coframe and lapse ODEs and the
continuation of Section~\ref{s:equations} give the real
vacuum development. At a centre restarting with the new
positive square root costs at most $e^{CP^2}$. A change
between orthonormal frames is bounded by one in operator
norm on the real axis and by $e^{CP^2}$ on the complex
disk. Shrinking by a polynomial factor makes the change
within $P^{-10}$ of its real central value by the two
constants theorem on complex lines followed by Cauchy
estimates. Thus a single Fermi frame is also allowed.
The number of centres and the growth $e^{CP^2}$ on a
whole interval fit the stated radius and error margins.
\section{A common interval with a transverse angle}\label{s:transverse}

Here we place the variation of $U$ along the third spatial
direction. Fix $B>1000$ and choose a compact set
$E_*\subset(3/2,8/5)$ of positive measure of typical numbers
as in Section~\ref{s:spectral-geometry}. With
$f(u)=(u,-1-u,-u(1+u))$ impose also
\begin{equation}\label{e:quadratic-divisors}
       |\beta f(U)|\ge c(1+|\beta|)^{-12}
                          \quad(0\ne\beta\in\ZZ^3)
\end{equation}
and require the wait for the block $4,1,1,1,1$ from digit $j$
to be at most $C\log(2+j)$. The nonzero quadratic polynomials
here have integral coefficients and their sublevel sets at
height $s$ have length $O(\sqrt s)$ on the interval. Summation
over the $O(n^2)$ vectors of size $n$ gives the first condition.
The conditional probability of the block after any cylinder
is bounded below. Testing at disjoint five digit positions
gives a geometric bound on the wait, proving the second.
Fix a density point $u_*$ of $E_*$.

\subsection{The first surface}

Take $r$ large, $D_j=R_j/R_1$ in \eqref{e:dual}, $R_1=r$.
Use the old coordinates $(y,z,x)$ and start at $t=0$
with density one. Our free data $G_*$ are
\begin{equation}\label{e:direct-initial}
 \begin{gathered}
 u=u_*+x/10+x^3 y+x^4 z,\quad \nu=f(u)/r,\qquad
 q=x,\quad w=\chi=0,\\
 (p_\chi,p_w)|_{x=0}=(0,1),\\
 \ell=(1+x/2)A(u;r)+t_0\nu,\qquad
 t_0=2d_*^2-rd_*/10,\qquad d_*=\frac r{u_*^2+2}
 \end{gathered}
\end{equation}
with $A$ from \eqref{e:first_line}. Complete the momenta by
Lemma~\ref{l:free_jet}. By \eqref{e:moment_product} on a small
fixed complex box
\[
   \Omega=1,\qquad k_Y=1-4(1+x/2)u u_x/(u^2+2),\qquad
              |k_Y-1|,|p_w-1|<1/4 .
\]
The Wronskian \eqref{e:flag_det} equals $2!\,3!\,4!/10^3$
at the origin. There
$\ell=(0,-d_*,-2d_*)-d_*f(u_*)/10$. All three roots are
below $-cr$ and $|\ell|\le Cr$.

Let $j_b$ be the first era with $rD_j\ge r^B$ at which
the five digits centred at $j$ are $4,1,1,1,1$.
By \eqref{e:arithmetic} and the wait condition
\[
 j_b=O_B(\log r),\qquad R_0=rD_{j_b}\in[r^B,r^{B+1}],\qquad
                        K_*=\lceil R_0^{16}\rceil .
\]
On a disk of radius $r^{-C_B}$ all divisors through $C K_*$
have polynomially bounded inverses by \eqref{e:quadratic-divisors}.
Take the forward sums of Section~\ref{s:finiteinterval}
to order $K_*$. The constraint comparison for \eqref{e:four}
leaves error $e^{-cK_*r}$ since the free constraints hold.

To apply \eqref{e:right_inverse}, divide each of the four
rows by its first exponential. At spatial degree $2k$ the
extra weights lie in the positive root cone, with $Z$
coefficient $k$ and other coefficients at most $C(k+1)$.
Extracting $e^{\ell_i}$ before differentiating each coframe
row leaves only powers of $r$ from the derivatives of the
lengths. The coefficient bound of Lemma~\ref{l:complex} is
then $r^{C_B(k+1)}$ after removing exponentials. Thus each
normalized sum differs from its first coefficient by
$O(e^{-c'r})$. Taking ratios, symmetrizing and forming the
four rows again costs $e^{-cK_*r}$ by equality through
degree $2K_*$ and Cauchy estimates with $|z|\le e^{c'r}$.
The three pivots, upper entries and lower mixed entries
therefore recover the triangular data within $O(e^{-c'r})$,
also in a fixed number of derivatives. The empty word
in Proposition~\ref{p:tri_inverse} has polynomial bounds.
With disk losses $c r^{-C_B}2^{-i}$ the iteration of
Lemma~\ref{l:analytic_patch} has
$a_{i+1}\le r^{C'_B}2^{Ci}a_i^2$. This gives true analytic
vacuum data within $e^{-c'K_*r}$ of the forward sums.

\subsection{The second surface}

There are at most $N=C_B(1+\log r)^3$ letters through the
first $j_b-1$ eras. We use $P_*$ for polynomials in $\log r$.
At any letter of era $j$ the incident speeds have size
$\le P_* /(rD_j)$ on $|\mathbf x|\le c_0/D_j$ by
\eqref{e:dual} and the quadratic action on $f$. Reduce
$c_0$ by $1/(2N+2)$ of its original value at each step.
While the three active coefficients have modulus at least
$1/2$ and the triangular entries and momenta remain bounded,
the jump parameter of \eqref{e:spectral-increments} has the
same speed bound. One derivative costs $C(N+1)D_j$, giving
\[
           |\Delta C|\le P_* /(rD_j),\qquad
                  |\Delta p|+|\Delta\Omega|\le P_* /r .
\]
In the $Z$ step one differentiates the jump and the frame,
in the $Y$ step the two added terms in the first row, and
$X$ leaves $\Omega$ fixed. Summation improves the assumed
bounds. The shifts at the origin are $O_B(\log r)$.
In \eqref{e:basis_shifts}, with time $t+t_0$, the coefficient
of $A$ is $1+O(P_* /r)$ and the other intercept errors are
bounded by $P_*$ and $rD_j P_*$ in the two remaining
directions. The centre errors are $O((rD_j)^2 P_* /r)$
in time and $O(D_j P_*)$ in position, smaller than the
separations of Lemma~\ref{l:geometry}. On decreasing the
radius to $r^{-C'_B}$, all fixed time lengths, speed
exponents and logarithms of active coefficients vary by
less than any prescribed inverse power of $r$. Indeed
prefix matrices, inverse gaps and sums of transformed
shifts cost only fixed powers of $r$.

Put $U_b=u_{j_b}$ and $\xi_b=\xi_{j_b}$. Then
\begin{equation}\label{e:second-surface}
 \begin{gathered}
  3/2\le U_b\le5/3,\quad 4/5\le\xi_b\le1,\qquad
  d'=R_0/[U_b(U_b+\xi_b)],\qquad e'=U_b\xi_b d',\\
                   T_b=d'e'-R_0 d'/10-t_0\asymp R_0^2 .
 \end{gathered}
\end{equation}
On the unshifted line the position there is
$(0,-d',-e')-d'f(U_b)/10$. In particular
$X/d'\le-1/5+8/45<0$. The other two roots are strictly
negative with uniform margins, and the preceding reflected
row is still negative when followed back to this point.
Thus all three roots are below $-cR_0$ at $T_b$ and on
an interval of length $cR_0^2$ on either side.

Use one principal line between successive curvature centres.
The two sorting operations only permute principal rows up to
signs. At a centre the two shorter rows have length at most
$\exp(-rD_j/P_*)$, the active row at most polynomial length.
Removing the length factors leaves polynomial bounds on
the coframe and inverse, hence relative derivative bounds on
each row and exterior product. On the flight each exterior
product decays since the pair rates are negative. The extra
terms in the cross curls contain an exterior product times
elapsed time and a speed gradient. Follow the growing self
twist backwards and the others forwards. On each half flight
the inactive factors are bounded by $\exp(-rD_j/P_*)$,
using also the deep ends at zero and $T_b$.

Apply \eqref{e:inactive-sum} with $K_*$ and exponent $r^{0.93}$
in place of $P^{0.93}$, at cost $O_B(P_*)$ per degree in
the logarithm. The errors at joins and in the equations are
$\le e^{-K_*r^{0.8}}$. In the energy argument for
\eqref{e:finite-error} scale the speed error by $e^{r^{0.7}}$.
Continuous radius loss per interval is at most
$C R_0^2 e^{-r^{0.8}}$ and all changes of basis and growth
cost $\exp(C_B(N+1)R_0^2)$. On a disk of radius at least
$\exp(-P_*)$ at $T_b$ the true solution is therefore within
$e^{-K_*r^{1/2}}$ of the order $K_*$ sums for $G_*$ carried
along the completed word.

\subsection{Physical units}

Use Section~\ref{s:physical} at the origin with coordinates
$s$ and old label $Y(s)$. Write
$h_i=\mu^{-1}\exp(-\ell_i^{\rm vac}(0))$ for the three
initial scales of the corrected data. Since
$h_1+h_2\le h_3e^{-cr}$, the three flows give
$Y(s)=h_3s_3\partial_x+O(h_3e^{-cr})$ on any fixed physical
complex box. Consequently
\begin{equation}\label{e:transverse-angle}
 u(Y(s))=u_*+h s_3+O(h e^{-cr}),\qquad
                  h=h_3/10\in[e^{-Cr},e^{-cr}] .
\end{equation}
On the same boxes throughout this first interval
\begin{equation}\label{e:transverse-physical}
 \begin{split}
 |W|&\le C,\qquad |\widetilde D|+|\widetilde N|
                 \le (C/r)e^{-c\min(t/r,r)},\\
 |\partial_s W|+|\partial_s\widetilde D|
                     +|\partial_s\log\widetilde N|&\le e^{-cr}.
 \end{split}
\end{equation}
Indeed the Fermi rotations in Section~\ref{s:finiteinterval}
and their first old derivatives cost $e^{P_*}$ in product.
Derivatives of the rotations in the brackets multiply small
old optical rows. Thus the real frame bounds extend to the
physical box with exponentially small variation. Finally
$\dot{\widetilde D}=(\tr k\,I-k)\widetilde D$ and
$\partial_t\log\widetilde N=\tr k$. By the single pulse
formula the contraction is at least $r^{-C_B}$ throughout
and $c/r$ up to $c_1r^2$. Integration proves
\eqref{e:transverse-physical}, including fixed derivatives
on smaller boxes. For $t\ge r^4$ we may also use
$rD_j\ge r^{1.9}$, so that the exterior product bounds
absorb even the cost $e^{Cr}$ of changing coordinates.
\section{Changing the spatial resolution}\label{s:thin}

We shall repeatedly add very short wavelengths to solutions
already constructed on real time intervals. The distance
travelled by light can be large compared with the new
radius of analyticity.

\subsection{A finite Fourier sum on the regular surface}

Repeat Section~\ref{s:torus} with the local data of
Section~\ref{s:transverse}. All cutoffs may be chosen
simultaneously in every Gevrey class of order $\sigma>1$.
Convolve intervals of mass one and widths
$c/((j+1)\log^2(j+2))$. Differentiating the first $m$
factors once each, taking the next in the uniform norm
and integrating the rest gives
$C^{m+1}m!\log^{2(m+1)}(m+3)$. Integration and products
give the desired cutoffs. By translation of the supported
inverse, \eqref{e:even_implicit}, \eqref{e:factorial} and
Lemma~\ref{l:transport} the eight functions of \eqref{e:eight}
for the family $b_\lambda$ have uniform bounds of every such
order. One may work on finitely many interior charts.

Let $L=3B+30$ and cut all eight functions at physical
frequency $r^{5(L+10)}$, obtaining
$v^0=(w^0,\psi^0-\id,f^0)$. Choose $\alpha_0>0$ small
and then $\tau>0$ sufficiently small. At analytic radius
$r^{-\tau}$ the positive order part of the derivative norm
of the truncations tends to zero. Indeed take
$5(L+10)(1-1/\sigma)<\tau/2$. The multiplier at positive
orders is bounded by $r^{-\tau}|\zeta|\exp(r^{-\tau}|\zeta|)$,
absorbed by the Fourier decay $C_\sigma e^{-c_\sigma|\zeta|^{1/\sigma}}$.
The error in any fixed order is at most $e^{-2r^{L+3}}$.
The regular transport estimates at analytic order now
give a strip of width $10^4 r^{-\alpha_0/2}$ with polynomial
bounds, since the constants in \eqref{e:regular_order}
grow only as a fixed power of $r^\tau$.

The initial normal momentum $-\dd f$ of the untruncated
family is analytic on smaller interior boxes. In Gaussian
coordinates solve the prescribed mean curvature equation
on a fixed interior ball with the given boundary values.
Conjugate by $s\mapsto s+\chi(s)a$ with $\chi$ supported
inside the ball and equal to one on the smaller box.
The coefficients depend analytically on $a$ and on the
unknown graph. Its linearization is $\Delta-|\kappa|^2$
on the normal displacement, with a uniformly bounded
Dirichlet inverse near the constant solution. Analytic
implicit dependence and the short geodesic projection
give the asserted interior width. Thus both for the
regular data and for $\dd f$ one may use the two constants
theorem on complex lines, with the small real error on
a diameter. The complex error on a smaller strip is
$\le e^{-c r^{L+3}}$.

On each copy take density
$\alpha_{\rm ph}=\mu^2|\det D_sY|$ with fixed sign of the
Jacobian, so the physical lapse is $\mu V$. Initial changes
of frame and inverses cost at most $e^{Cr}$. On cubes
shrinking faster than the bound for the speed in
\eqref{e:transverse-physical}, the first solution for $v^0$
remains within $e^{-r^{L+1}}$ of that reference up to $T_b$
on complex disks of radius $2r^{-\alpha_0}$. Here is the
energy estimate. Let $Z_\rho$ be the sum through order $M$
of the $H^4$ norms of the ordered spatial derivatives
of the difference in $(\widetilde D,W)$, with weights
$\rho^m/m!$. Symmetry gives nonpositive boundary flux.
Distributing the $m$ derivatives, the positive orders on
the principal coefficient of the reference contribute
$Ce^{-cr}\rho\partial_\rho Z_\rho$, those on the difference
$CZ_\rho\partial_\rho Z_\rho$. The four fixed commutations
are bounded by the $H^3$ product estimate after one derivative
has hit the coefficient. Thus
\[
 Z_\rho'\le C(1+Z_\rho)Z_\rho+
          (\rho'+Ce^{-cr}\rho+CZ_\rho)\partial_\rho Z_\rho .
\]
Take $\rho(0)=r^{-3\alpha_0/4}$ and
$\rho'/\rho=-C'e^{-cr}$. While $Z_\rho\le e^{-r^{L+1}}$
the radius retains half its value and $e^{C T_b}$ is
absorbed by the initial accuracy. Passing to the limit
in $M$ proves the estimate. The travel distance is bounded
independently of $r$, as required in choosing the boxes.

\subsection{Perturbation on a real domain}

On a real interval of length at most $10P^2$ suppose the
background extends to disks of radius $\beta\le1$ throughout
a contracting cube of side $\ge e^{-P^{0.4}}$. Assume there
\begin{equation}\label{e:narrow-bounds}
 |W|\le C,\qquad |\partial_s^i W|\le e^{P^{0.5}}\ (1\le i\le6),
 \qquad |\partial_s^i\widetilde D|\le e^{-P^{0.8}}\ (0\le i\le6).
\end{equation}
Take the boundary speed above the nearby real characteristic
speeds. A perturbation holomorphic to width $\delta\le\beta$
of size $\eta\le\delta^{C_0}e^{-CP^2}$ gives a holomorphic
change of size at most $\delta^{-C_0}e^{CP^2}\eta$ at
width $c\delta$, for suitable absolute powers and constants.

Indeed expand $V=(e^{P^{0.65}}\Delta\widetilde D,\Delta W)$
by degree $i$ in the input. The linear equations all
have the same real symmetric principal part. With
$\lambda=e^{-P^{0.6}}$ put
\[
 Z=\sum_{i=1}^J\sum_{l=0}^{M+J-i}\sum_{j=0}^4
     \lambda^j\|\nabla^{l+j}V_i\|_2\,\rho^l/l! .
\]
For $\rho\le c_0\delta$ one has, with $E'=e^{P^{0.75}}$,
\[
 Z'\le CZ+E' Z^2+
         (\rho'+e^{-P^{0.7}}\rho+E'Z)\partial_\rho Z .
\]
The scaled linear coefficients include
$e^{P^{0.65}}\widetilde D,e^{-P^{0.65}}\partial_s W$,
bounded through four derivatives. The positive order sum
on the principal coefficients is bounded by
$C\rho e^{-P^{0.8}}$ by Cauchy applied after one derivative.
The fixed commutators cost
$\lambda^{j-1}|\partial_s^j\widetilde D|$ for $j\ge1$.
The cube size and $\lambda^{-1}$ enter products only to
fixed powers. The upper limit $M+J-i$ allows the derivative
in each nonlinear source. The initial cost is
$C\delta^{-4}e^{P^{0.65}}$. Take $\rho(0)=c_0\delta$,
$\rho'/\rho=-2e^{-P^{0.7}}$. The assumed smallness keeps
$E'Z\le e^{-P^{0.7}}\rho/2$, even for twice the input
after increasing the constants. This proves convergence
and the estimate, including complex parameter dependence.
Real vacuum continuation follows as for \eqref{e:finite-error}.

\subsection{Successive truncations}

Use the same derivative weights \eqref{e:ordinary-bounds}
for all eight functions, with base space $E$ for the
physical four and $(H^{s_0+3})^4$ for the auxiliary four.
Set $R=r^{-1}$, $P_0=\sqrt{T_b}$ and
\begin{equation}\label{e:dyadic-inputs}
 \begin{gathered}
 Q=2^nP_0,\qquad v_Q=v^0+\Pi_{\le J_Q}(v-v^0),\\
 J_Q=\begin{cases}
      \lceil Q^A\rceil,\quad A>200(S+1), & M_m=(m!)^S,\\
      \lceil\exp(Q^\theta)\rceil,\quad\theta=200/p,&\text{otherwise}.
      \end{cases}
 \end{gathered}
\end{equation}
In formulas for radius losses put $\theta=0$ in the first
case. On a sufficiently small ball the first change is
at most $e^{-P_0^{100}}$ in base norm, and the change from
$Q$ to $2Q$ at most $e^{-Q^{100}}$ by the Fourier bounds
or \eqref{e:power-dual}. In the latter case
$\log(R\omega J_Q)\ge Q^\theta/2$ from the first scale on.

For a finite band $J$ the regular transport is holomorphic
on a complex base ball of radius $J^{-C}$ at spatial width
$J^{-C}$ with cost $J^C$, increasing powers as necessary.
Indeed use the analytic norm at $c/J$ in the constraint
chart. On the fixed regular interval use the preceding
parameter expansion with $\lambda=1$, bounded low derivatives
and $\rho'/\rho=-C$. Short complex time rays use an additive
radius loss proportional to the ray length by the first
order equation. The pullback, Gaussian flow and evaluation
on the specified graph stay inside this width at a further
polynomial cost. On $[0,T_b]$ the same argument uses
$\rho'/\rho=-Ce^{-cr}$ and growth $e^{CT_b}$ by
\eqref{e:transverse-physical}.

For future reference put
\begin{equation}\label{e:narrow-width}
 L_Q=C_1r^3+C_2\big((1+\log Q)^6+Q^\theta\big).
\end{equation}
On the successive intervals of Section~\ref{s:finiteinterval}
use the same real cubes for every finer truncation. If all
previous inverse widths have logarithms at most $L_Q$, the
cost through any time $t\le8Q^2$, including the reciprocal
input tolerance at band $J_Q$, is at most
\begin{equation}\label{e:narrow-cost}
             \exp\{C(1+t)+C(1+\log Q)(1+L_Q)\}.
\end{equation}
There are $O(1+\log Q)$ applications, each retaining
a fixed fraction of the smaller width. For the final
interval its scale squared is $O(t)$. This proves
\eqref{e:narrow-cost} by multiplication. In particular
each new difference is at most $e^{-Q^{90}}$ through
six derivatives on its own narrower disks. Their sum
retains \eqref{e:narrow-bounds} with room to spare.
The same argument gives convergence at every fixed
order on the real cubes, since $L_Q=o(Q^{0.09})$.
\section{Arbitrarily long Kasner intervals}\label{s:flightdelays}

The length of a free flight has no prescribed upper bound
in this construction. Two exterior products keep track
of the decay acquired in a long wait. Write
\[
 c_{ab}=-\theta_a\cdot\curl\theta_b,\quad w_a=c_{aa},\quad
 s_a=|w_a|^{1/2},\quad D_{ab}=|\theta_a\wedge\theta_b| .
\]
These $s_a$ are twist sizes, distinct from the coordinates
$s$. Measure the rows and take curls in the old coordinates.
At an incident centre name the axes as in \eqref{e:hit},
with scale $R_i=rD_{j(i)}/\lambda$, $1/2<\lambda<2$,
where $i$ counts curvature passages after $T_b$.
The centre condition is $s_1^2=4\nu_1$. Reorder after
each flight. In estimates below $\mathcal P$ denotes a
positive polynomial which may increase.

\subsection{Two depths}

Assume relative bounds on the rows, exterior products and
self twists on complex disks, as proved below. Write
$B'$ for the cost of finitely many derivatives and inverse
gaps, allowing fixed powers. For $A_a=|\theta_a|$ at a real
point,
\begin{equation}\label{e:cross-twist}
 (A_b/A_a)^2 |w_a|\le |w_b|+B'(A_b/A_a)D_{ab},\qquad
                 |c_{ab}|\le B'(s_as_b+D_{ab}).
\end{equation}
Normalize the two forms using the bilinear dot product
and write $\beta=t\alpha+v$ with $\alpha\cdot v=0$.
Then $|v|+|\partial v|\le B'D_{ab}/(A_aA_b)$ and
$1-t^2=v\cdot v$. Comparing the two unit twists gives
the first inequality. Solving it as a quadratic gives
$(A_b/A_a)|w_a|\le s_as_b+B'D_{ab}$. Decomposing the
cross curl into the two indicated components proves the
second. This argument works in the smaller complex disks
with absolute values and constant factors. If the variation
of $w_a$ allows an extra absolute error $\delta$, use
$(|w_a|+\delta)^{1/2}$ there.

At the centre $|\lambda_{\rm row}|=1$ in
\eqref{e:row-reflection}. The coefficient adding row one
to row $a$ and its first derivatives are bounded by
$B'(s_a+D_{1a})$. Expansion gives
\begin{equation}\label{e:two-depths}
 \begin{split}
 D'_{1a}&=D_{1a},\qquad s'_1=s_1,\quad
                  s'_a\le B'(s_a+D_{1a}),\\
 D'_{23}&\le D_{23}+B'\big((s_2+D_{12})D_{13}
                                  +(s_3+D_{13})D_{12}\big).
 \end{split}
\end{equation}
In particular the derivative of the added coefficient
multiplies an exterior product in the new twist. Suppose
\[
 s_2,D_{12}\le e^{-d},\quad s_3,D_{13}\le e^{-e},
                    \quad D_{23}\le e^{-d-e}.
\]
All three bounds pass to the outgoing side up to a
factor $e^{C L(t_i)}$ where we take
\[
 L(t)=C\big(r^4+(1+\log(2+t))^7+(1+t)^\theta\big)
\]
to dominate $\log B'$. Let $x=u-1$ and
$h'=(t_{i+1}-t_i)/R_i$. By \eqref{e:flight},
$xh'\ge d-C L(t_i)$. The negative logarithms of
$s_1,s_3,D_{12},D_{23},D_{13}$ on arrival are bounded
below, up to the same logarithmic loss, by
\[
          uh',\quad e+uxh',\quad d+h',\quad
                    d+e+x^2h',\quad e+u^2h'.
\]
The first two exceed the next two by $xh'-d$, and
the last exceeds the sum of the middle pair by twice
that amount. Thus valid new depths are
\begin{equation}\label{e:delay-update}
 d'=d+h'-\Delta_i,\qquad e'=d+e+x^2h'-\Delta_i,\qquad
                     \Delta_i=C_*L(t_i),
\end{equation}
exchanged when $x<1$. Every additional wait increases
both lower bounds.

\subsection{The elapsed time}

The first centre, if present, lies at least $cR_0^2$
beyond $T_b$ by \eqref{e:second-surface} and the deep
initial bounds. Take $d=e=c_1(R_0+(t_1-T_b)/R_1)$
there, using $R_1$ here for the first remaining scale.
While $\sum\Delta_i/\min(d_i,e_i)\le1/4$, both depth
ratios are bounded by $\mathcal P(j)$. Indeed before
exchange
\[
 e'/d'\le\max\{1+(1+2\Delta_i/d)e/d,x^2\},\qquad
 d'/e'\le\max(1,x^{-2}).
\]
An exchange starts the next era with $e'/d'$ bounded
by the square of the next complete quotient. There
are at most $Cj^2$ additions per era. Also
$d'+e'\ge d+e+h'$, giving $d+e\ge c t_i/R_i$.
At $h'=d/x$ with zero losses the recurrence is exactly
\eqref{e:flight}. Monotonicity therefore bounds the depths
below by the unshifted depths times
$c\prod_{l<i}(1-\mathcal P(j(l))\Delta_l/\min(d_l,e_l))$.
As long as the product exceeds $1/2$ this proves
\begin{equation}\label{e:delay-depth}
 \min(d_i,e_i)\ge\frac{\max(R_i,t_i/R_i)}{\mathcal P(j(i))},
 \qquad R_i\le\sqrt{t_i}\mathcal P(j(i)),\qquad
             t_{i+1}-t_i\ge t_i/\mathcal P(j(i)).
\end{equation}
For the middle bound use the preceding flight and the
ratio of adjacent scales. The induction closes since
\[
 \sup_{t>0}\frac{L(t)}{\max(R_i,t/R_i)}
 \le C\frac{r^4+(1+\log(2+R_i))^7+R_i^{2\theta}}{R_i}.
\]
Even multiplied by any fixed power of $j$ the sum is
$o_r(1)$, by $R_i\ge cR_0 2^{j-j_b}$ and $j_b=O(\log r)$.

In particular $j\le C(1+\log t)$ and the number of
centres by $t$ is $O((1+\log t)^3)$. Pair sums are
negative with magnitude at least $1/(R_i\mathcal P(j))$.
On the two half flights follow the decaying twists
forwards and the growing one backwards. At most one
$s_a$ exceeds $\exp(-\sqrt t/\mathcal P(1+\log t))$.
All exterior products are smaller, as are all twists
at a midpoint. A zero growing twist allows infinite
waiting. In every interval $[T,(1+c)T]$, $c>0$ fixed,
there is a subinterval of length $T/\mathcal P(1+\log T)$
with all factors small, by avoiding the centres and
using \eqref{e:cross-twist}. The row matrices and inverses
cost at most $e^{Ct}$ by bounded centre transformations.
Up to time $T'$ all these estimates persist with incident
velocity error $e^{-(T')^{1/4}}$. Stop provisionally at
$R_i>(T')^2$. The prefix matrices and reciprocal gaps
before stopping are polynomial in $T'$ by \eqref{e:dual}
and the quadratic action. The exponent errors are $o(1)$
and \eqref{e:delay-depth} precludes the stop.

\subsection{Relative estimates with a lower cutoff}

On a cube of side $a$, suppose a function $H$ real on
the cube is holomorphic on the concentric tenfold polydisk
with $|H|\le e^B$, $B\ge1$. Apart from any prescribed
proportion $0<\eta<1/2$, one has
\begin{equation}\label{e:cutoff-relative}
 |H(z)-H(s)|\le10^{-3}(|H(s)|+e^{-B})
      \qquad\left(|z-s|_\infty<\frac{c a\eta}{B\log(2B/\eta)}\right).
\end{equation}
Apply the one variable zero count to $H+\mathrm i e^{-B}$
on any real line after rescaling. At every real point
the modulus is at least $e^{-B}$. On fixed smaller disks
there are $O(B)$ zeros by Jensen, and the logarithmic
derivative after removing the Blaschke factors is $O(B)$
by the positive real part estimate. Remove intervals of
radius $2/t$ about the real parts of the zeros. On the
remainder the sum of reciprocal distances to the zeros
has integral $O(B\log t)$. Where this sum is at most $t$
the ratio to the central value on a complex disk of
radius $1/t$ is bounded if $t\ge 2B$. Thus the total
length cost is $O(B\log t/t)$. Integrate over parallel
lines and directions. Outside twice this loss at least
half the directions are good. The degree $l$ term of
the ratio is bounded by $Ct^l$ on the corresponding
radial segments of the unit ball. Interpolating
successively on fibres of fixed positive relative length
bounds it by $C(C't)^l$ on the complex unit polydisk.
Indeed $l+1$ quantiles separated by $c/(l+1)$ give
Lagrange denominators at least $j!(l-j)!(c/(l+1))^l$.
Sum on a smaller disk and take
$t=C(B/\eta)\log(2B/\eta)$. This proves
\eqref{e:cutoff-relative}.

Use the starting slice in $[P^2,5P^2/4]$ as a common
reference time for every line used up to $9P^2$.
Assume $\log(1/a)+1+r<P^{1/3}$. At each step apply
\eqref{e:cutoff-relative} with $B=P^5$ to all rows,
exterior products, the determinant and self twists.
Until the stopping scale the velocity tests and free
exponents vary by arbitrarily
little on losing an additional polynomial in radius,
by the prefix matrix bound and \eqref{e:quadratic-divisors}.
The inverse matrix bound absorbs the absolute error
except on twists, where it leaves $e^{-P^4}$. A twist
active before $9P^2$ has modulus at least $e^{-CP^2}$
at the reference time, so that division is allowed.
The reflection commutes with free flight. Indeed changing
the active row by a factor $A$ changes $\lambda_{\rm row}$
by $A^{-2}$ and $v$ of \eqref{e:row-reflection} by $A^{-1}$
as the two gradient terms cancel. At the actual centre
the transformation and inverse are bounded by
\eqref{e:two-depths}. Returning to the reference time
therefore costs at most $e^{CP^2}$ by the total elapsed
time and number of centres. This gives the bound for
the next test also on a smaller complex disk.

Subdivide the cubes after each test, continuing only
on cubes containing positions that need the next line.
The word up to that step is fixed there, since a first
different ordering would change the sign of a velocity
form with polynomial margin. The loss $P^{-m-2}$ per
step totals at most $P^{-m}$, and the retained radius
is at least
\begin{equation}\label{e:delay-disk}
                    a\exp[-C_m(1+\log P)^4].
\end{equation}
The Cauchy costs now fit $L(t)$ in the preceding induction.
This simultaneous induction uses only centres already
tested. The cutoff error in \eqref{e:two-depths} is
absorbed since $d+e\le CP^2$ by the inverse matrix bound.
Looking ahead to $9P^2$ yields the inactive estimates of
Section~\ref{s:finiteinterval} up to $8P^2$ with exponent
$P^{0.95}$. The deep subinterval in $[4P^2,5P^2]$
has length at least $P^2/\mathcal P(1+\log P)$ as
above. An integer in its middle third works on each
sufficiently small subcube. The centre equation
$\log|w_i/(4\nu_i)|=0$ has time slope $2\nu_i$ with
polynomial lower bound, so one more polynomial shrink
moves used centres by less than one. The absolute smallness
of the growing twist prevents any further centre from
entering the chosen interval.
\section{The two possible ends on a set of large volume}\label{s:real-dichotomy}

\begin{proposition}\label{p:real-dichotomy}
For each input of Section~\ref{s:thin} and each interior
copy there is a compact set $K$ of limiting spatial positions
of relative volume greater than $1-\eta$, for $\eta>0$
specified in advance. There are smooth free data $g$ on the
whole box satisfying the free constraints to all orders
on $K$. At time zero in the initial order they give
\begin{equation}\label{e:real-angle}
 U=\nu_{g,3}/\nu_{g,2},\qquad
      (U-u_*)/h=s_3+O_{C^1}(e^{-cr}),\qquad U(K)\subset E_* .
\end{equation}
At every retained position there is a real vacuum tube
to $t=\infty$. Either the curvature passages follow $U$
indefinitely or after a finite word the positive speed
row has zero twist and the solution tends to that Kasner
line. In the normalized principal rows the single pulse
or free formulas have errors $C_m e^{-t^{0.4}}$ through
each fixed derivative order. The physical speeds and
lapse have the same decay bound. At every retained
position with a finite last word, all derivatives of
the terminal twist vanish.
\end{proposition}

\begin{proof}
At $P=2^nP_0$ use input $v_P$ and order
$K_P=\lceil P^{12}\rceil$. At $T_b$ take the reference
rows from Section~\ref{s:transverse}. In these rows the
true data for $v_{P_0}$ differ from the forward sums through
$K_{P_0}$ by at most $e^{-R_0^{1.8}}$. Indeed the truncation
costs $e^{-cK_{P_0}R_0}$, the frame change $e^{CR_0}$,
and the other errors are bounded in Sections~\ref{s:transverse}
and \ref{s:thin}. Apply \eqref{e:finite-inverse}, then
undo the flight and the completed word, to obtain
$g_{P_0}$ within $e^{-R_0^{1.5}}$ of $G_*$. The backward
operations use $O((1+\log r)^3)$ derivatives, each costing
$e^{Cr}$ times an inverse physical width, and the polynomial
denominator bounds of the first interval. This proves
\eqref{e:real-angle} initially by \eqref{e:transverse-angle}
and preserves the flag and $\Omega$ margins.

Proceed on a grid with fixed completed word and deep slice
$t_P\in[P^2,5P^2/4]$ in each cube. At that slice require
all factors below $e^{-P^{0.94}}$ and the forward error
for $g_P$ below $e^{-P^{12.7}}$. The inverse estimate
supplies this accuracy even at the first slice. By the
constraint comparison and free transport the original
free constraints of $g_P$ are bounded by $e^{-P^{12.6}}$
on smaller disks. Continue only at real points with
$\operatorname{dist}(U_P,E_*)\le e^{-P^5}$. Their velocities
have form $\lambda f(U')/r+O(e^{-P^5/2})$, $U'\in E_*$,
$\lambda=1+o(1)$ by the null equation. These tests suffice
for the next two scales by the stopping argument of
Section~\ref{s:flightdelays}.

Use \eqref{e:delay-disk} with loss $P^{-3}$ and
\eqref{e:finite-error} to reach $8P^2$ with error
$e^{-P^{12.6}}$. Choose $t_{2P}$ in the deep subinterval
of $[4P^2,5P^2]$. Replacing $v_P$ by $v_{2P}$ costs
$e^{-P^{90}}$ there by \eqref{e:narrow-cost}. Invert
at order $K_{2P}$ with the old free rows as reference.
By \eqref{e:finite-inverse} the change of rows and speeds
is at most $e^{-P^{12.5}}$, while the new forward error
now has the required accuracy for $2P$. Inverting the
whole completed word gives
\begin{equation}\label{e:real-increment}
                     |g_{2P}-g_P|\le e^{-P^{12.4}} .
\end{equation}
In fact at each old centre the active twist has a polynomial
lower bound. The inverse of \eqref{e:row-reflection} and
the free flights cost $e^{CP^2}$ per step in Lipschitz
norm on losing a fixed fraction of radius. There are only
$O((1+\log P)^3)$ steps. Recomputing all lines forward
and varying the centre times by their simple equations
still gives error below $e^{-P^{12.3}}$. Thus the real
relative derivative bounds persist, allowing at a previous
scale $P'$ an additional absolute twist error
$e^{-(P')^4/4}$, absorbed as after \eqref{e:delay-disk}.
The deep slices have room on both sides. This proves
the induction including the free constraint bounds.

The negative logarithm of the disk radius is at most
$L_P$ of \eqref{e:narrow-width}. Indeed subdivision,
relative estimates and forward and inverse operations
add $O((1+\log P)^4)$ per scale. The frequency change
adds $O(1+\log P+P^\theta)$, summable up to the stated
bound over dyadic scales. Reserve cubes inside the disks
contracting with speed $e^{-P^{0.79}}$, leaving room
$10P^2 e^{-P^{0.79}}$ for causal travel, much less than
the next grid size. Later changes use the same real tubes.
The convergent differences from \eqref{e:narrow-cost}
give the solution of the original data by uniqueness,
and the travel margins put all these tubes in the same
maximal globally hyperbolic development.

Discard a further boundary fraction $O(P^{-3})$ in each
new cube of side $a$. Multiply \eqref{e:real-increment}
by a cutoff equal to one on the retained part, vanishing
near the boundary, with derivative bounds
$(CP^3/a)^m(m!)^2$. At each scale the supports are disjoint.
Summing the changes in the initial coordinates gives the
smooth extension $g$, with
\begin{equation}\label{e:real-jet}
 |\partial_s^m(g-g_P)|\le (m!)^2
      \sum_{Q\ge P} e^{-Q^{12}+C(m+1)L_{2Q}}
\end{equation}
at retained points and the same bound on the extended
tail. In particular $\log(2+|\partial_s^m g|)$ is at most
$C_r(m+1)(1+\log(m+2))^6$ for $\theta=0$ and
$C_r(m+1)^{1+\theta}$ otherwise. The constraints pass
to all jets. The geometric losses sum to $O(P_0^{-3})$.
A point first failing the angle test has final $U\notin E_*$
by the tail estimate. This single loss tends to zero
by \eqref{e:real-angle} and the density point choice.
Finite grids and the first admissible integer deep
time give measurable choices. Take a compact subset
by inner regularity.

Every used finite word converges to that calculated from
$g$. Conversely any nonzero next growing twist reaches
its prescribed value at finite time. If that centre
were missed, at sufficiently late deep slices the growing
twist would already exceed its threshold.

For a finite last word $w$ write $S_w$ for its action on
the rows and speeds extrapolated back to time zero. Take
$P$ beyond the final centre. The self twist of the growing row of $S_w g_P$
at the retained point is $O(e^{-P^{11}})$ by
\eqref{e:real-jet} and the fixed preceding divisions.
Transport to the reference time $t_P$ multiplies it by
$e^{2\nu_1 t_P}$, since the spatial derivative of the
exponential cancels. Apply \eqref{e:cutoff-relative} on
this last line, including the unused twist in the test
at every scale. On a disk of radius $e^{-C L_{2P}}$
the twist is now $O(e^{-P^5})$. Returning to time zero
costs at most $e^{CP^2}$. Hence every fixed derivative
tends to zero by Cauchy's estimate. The limit gives the
assertion at the retained point.

Finally in a window of scale $P$ the use of $g$ in
place of $g_P$ at any
fixed order costs less than $e^{-P^{11}}$ in real jets.
The single pulse estimates hold also within $e^{-P^{0.7}}$
of a retained point using $g_P$ there, by the disk bounds
and summation of subsequent real differences. This gives
the stated errors, including the phase on causal curves
approaching that position.
\end{proof}

\subsection{The full free jet for the second weight}

Put $j=\log L$ for physical frequency $L$, and for
large $j$ write
\[
   A_j=(j+\log R)^p,\quad b(j)=(1+\log(2+j))^8,\quad
   j_P=\log(\omega J_P)=P^\theta+O(1),\quad \theta=200/p .
\]
The following refinement will also be used to detect
a final Kasner state.

\begin{proposition}\label{p:sharp-free}
For the second weight the extension in
Proposition~\ref{p:real-dichotomy} can be taken with
\begin{equation}\label{e:sharp-free}
  \|\partial^m g\|_\infty\le M_m R^{-m}
                    \exp\{C_r(m+1)(1+\log(m+2))^9\}.
\end{equation}
On the retained grids it has bounded holomorphic
representatives $g[j]$ of norm at most $e^{Cr^3}$ on
disks of radius $\exp(-j-C(r^3+b(j)))$, using the integers and the $j_P$
in increasing order. One may insert finitely many real
$j$ and use two terms at $j_P$. On the smaller disks
consecutive terms satisfy
\begin{equation}\label{e:sharp-jet-width}
            |g[j']-g[j]|\le\exp(-A_j+C j^{p/20}).
\end{equation}
\end{proposition}

\begin{proof}
In \eqref{e:narrow-width} we can keep the coefficient
one on $j_P$, with remaining cost $C(r^3+(1+\log P)^6)$.
Indeed on the fixed regular piece a finite input
at frequency $L$ has spatial width $c_r/L$ with
bounded low derivatives. Use the argument for
\eqref{e:linear-bandwidth} below. Evaluation along
Gaussian normals and local inversion lose a constant
factor by the low order margins. The constants in the reciprocal width here cost
at most $e^{Cr^3}$, by the regular margins and
\eqref{e:transverse-physical}. On $[0,T_b]$ use
$\rho'/\rho=-Ce^{-cr}$ as in Section~\ref{s:thin}.
The complex input radius can independently be reduced
to $c_r L^{-C}$.
At a change to $L'\ge L$ take the smaller of the old
width and $c_r/L'$, paying at most $\log(L'/L)$ in
addition to the losses on the old windows. These cost
$C(1+\log P)$ and the new window costs $C(1+\log P)^4$
by Section~\ref{s:thin}. Summation gives the claimed
width, also for the grid sizes and the cutoff margins.

At each $t_P$ increase the order in \eqref{e:finite-inverse}
to $\widehat K_P=\lceil P^{200}\rceil$. Call the result
after reversing the word and the free motion $g[j_P]$.
The change from $g_P$ costs less than $e^{-P^{12.5}}$
on inner disks, by the compatibility estimate at the
lower order, the deep factors and the $e^{CP^2}$ cost
per letter. The extra divisors through this order have
polynomial margins by \eqref{e:quadratic-divisors} and
require only a polynomial reduction in width. At the
same time repeat with input through $e^j$,
$j_P\le j\le j_{2P}$, using neighbourhoods of the
real points in the cube. The successive input changes
are below $e^{-A_j+O(j)}$ by \eqref{e:power-dual}.
The total cost including input differentiation,
recovery and reversal is at most $e^{CP^3}$ by
\eqref{e:narrow-cost}. This gives \eqref{e:sharp-jet-width}
since $P^3\le C j^{3p/200}$.

At $j_{2P}$ compare the two recoveries for $v_{2P}$
by propagating the higher order sum from $t_P$ to
$t_{2P}$. Relative estimates and all used divisions
persist, since the change from $g_P$ pays $e^{CP^2}$
per letter with room for the unused twist allowances.
Thus \eqref{e:finite-error} with $\widehat K_P$,
then \eqref{e:finite-inverse} at $t_{2P}$, give a
difference below $e^{-P^{200.4}}$ after reversal.
This pays $A_{j_{2P}}$ as well. The estimates start
on the old cubes, taking smaller disks for the extra
orders where necessary. All the polynomial reductions
can be included in the subdivisions.

Sum the differences with the grid cutoffs used in
\eqref{e:real-jet}, using the parent cube for changes
at its time and the child for the change of time.
On retained positions this still gives the original
jet. At a first failed angle test the previous higher
order reading differs from $g_P$ by less than
$e^{-(P/2)^{12}}$ and the subsequent changes are
smaller. At the first scale one can start with $g_{P_0}$
and cut off the first correction in the same way.
Thus the angle exclusion is unchanged. Cauchy estimates
and the cutoff derivatives cost at most
$(m!)^2 e^{mj+C_r(m+1)b(j)}$ per difference. Replace
$A_j$ by $A_{j-1}$ for large $j$, paying the error
and leaving a summable factor. The supremum of
$mj-A_{j-1}$ is $\log(M_m R^{-m})+O(m)$.
For $j>(m+2)^2$ absorb $C_r(m+1)b(j)$ in $A_j/2$,
increasing a constant for bounded orders. This proves
\eqref{e:sharp-free}.
\end{proof}

\subsection{A common analytic domain through many passages}

There is a way to avoid multiplying all the losses of
width at successive centres. Test the tensor squares of
the rows simultaneously and rotate the approximate
orthonormal frames on one common disk. In the evolution
estimate it will matter that the integrated size of the
second form can be much less than elapsed time.

For $Q$ dyadic let
\[
                 H(t)=R_0+\int_{T_b}^t R(s)^{-1}\dd s
\]
where $R(s)$ is the current era scale. We use this with
the real lines of $g_Q$ on their tested histories, in
particular up to $8Q^2$. By \eqref{e:delay-depth} and
monotonicity of $R$, on $t\asymp Q^2$ we have
$H(t)\asymp H(5Q^2)$ and $Q^{0.99}\le H(t)\le CQ^2$.
On overlapping bands the change from $g_Q$ to $g_{2Q}$
moves used centres by less than one by \eqref{e:real-increment}.
At retained points one may thus compute the depths on
the limiting lines with a fixed factor of room.

\begin{lemma}\label{l:long-window}
Let $P\le Q\le \exp(P^{0.1})$ be dyadic and work on positions
passing the old tests through $Q$. Let $H$ bound
$H(5Q^2)$ on the positions in question, $H\le C Q^2$.
There is a fixed polynomial $\Pi$ such that the following
holds with $B=H\Pi(1+\log Q)$.

Take a cube of side $a\ge e^{-P^{0.15}}$ and a holomorphic
free field $h$ in the initial chart near $G_*$ on its
tenfold disk. At the tested points require
\[
       |\partial^j(h-g_Q)|\le e^{-B},\qquad
                              j\le (1+\log Q)^4 .
\]
Suppose a true vacuum solution is given on the disk
at a deep time $s_P\in[P^2,5P^2/4]$, with a fixed
incident word, all spatial factors $\le e^{-P^{0.93}}$
and error below $e^{-K P^{0.8}}$ against the forward
sum from $h$ at order
$\max(B,P^6)\le K\le\max(P^{201},Q^3)$.

Except for a fraction $O(Q^{-4})$ of the cube, at the
tested positions the solution extends through $5Q^2$
on disks of radius $a Q^{-C}$ with error below
$e^{-K P^{0.6}}$ against the forward sums. The exponent
$C$ is independent of $a$. On these disks the relative
bounds on rows and exterior products hold simultaneously.
The physical optical quadratic form and squared lapse
are bounded by $C$ times the central trace of the form,
and the trace is comparable in modulus to the central
one. On inner real tubes the perturbation estimate of
Section~\ref{s:thin} holds with growth $e^B$ and input
tolerance $\delta^{C_0+1}e^{-2B}$ at width $\delta$.
\end{lemma}

\begin{proof}
Write $\Pi_0$ for polynomials in $1+\log Q$ determined
before choosing $\Pi$. Through $8Q^2$ the real row
matrices and their inverses cost $e^{H\Pi_0}$, also on
extrapolation to zero. Indeed each flight costs the
integral of $\Pi_0/R(s)$ in the logarithm, with
$t/R(t)\le C H$ and only $O((1+\log Q)^3)$ centres.
The same bound holds through twice the word length
plus ten derivatives. For the old lines use
$L_{2Q}(1+\log Q)^3=o(H)$. Every used twist division
at a centre has polynomial margin. In differentiated
products each reflection costs at most a power
$\Pi_0$ of $e^{H\Pi_0}$ and adds at most two orders
to the required input. The implicit centre equations
have polynomial inverse slopes. Thus for $\Pi$ large
the lines and centres can be recomputed from $h$
with error below $e^{-B/2}$, allowing unused twists
absolute errors of this size.

\smallskip
\noindent\emph{One test for all the lines.}
All the required velocity matrices have integer
entries bounded by $Q^C$ by \eqref{e:delay-depth}
and the quadratic action on \eqref{e:dual}. Thus only
polynomially many matrices need be tested. Include
permutations for each choice of a row or a pair of
rows. By \eqref{e:quadratic-divisors}, after a polynomial
reduction in side, the velocity divisors at the original
time through all the corresponding heights and through
the orders of the forward sums have polynomially bounded
inverses. Here the real velocity error at a test point
is $O(e^{-Q^5/2}+e^{-B})$, and the velocities are
bounded on the parent disk. Use the subcubes meeting
the tested set, with bounded overlap of their enlargements.

For each matrix use the tensor squares
\[
             D^2,\qquad S_i S_i^t,\qquad X_i X_i^t
\]
of Section~\ref{s:terminalrows}, writing the vectors
as columns. These are holomorphic before making any
intermediate divisions, by \eqref{e:extreme}. Their
logarithmic upper bounds are $Q^C$. Indeed the heights
are polynomial in $Q$, so the coefficient count in
Lemma~\ref{l:complex} gives this bound even with
$e^{P^{0.2}}$ per jet order. Use the initial chart of
$G_*$, where the lengths and changes of frame cost at
most $e^{Cr}$ in modulus and inverse. Include also the
twist of each column of $S_i S_i^t$, since
\[
                W((S_i)_l S_i)=(S_i)_l^2 D^2 W(\theta_i).
\]
Apply \eqref{e:cutoff-relative} to these entries, with
absolute allowance $e^{-Q^8}$ and total loss $O(Q^{-4})$.
Its proof uses only polynomial bounds on the logarithm
and the negative logarithm of the allowance. The retained
disk still has radius at least $a Q^{-C}$.

The determinant and the largest component of each vector
on a used line have lower bounds $e^{-H\Pi_0}$.
Recover the vectors using the central sign of such
a component. This gives the relative disk estimates
for the rows, exterior products, determinant and self
twists in one step, with absolute error below $e^{-Q^7}$
on the twists. A polynomial reduction makes the variations
of all free exponents and the displacements of all used
centres as small as desired. Consequently the inactive
bounds and the centres needed through $5Q^2$ persist
on one disk by \eqref{e:cross-twist} and
\eqref{e:delay-depth}. The look ahead through $8Q^2$
allows an unused growing twist.

\smallskip
\noindent\emph{One frame for the whole interval.}
Use the proof of \eqref{e:finite-error} starting at $s_P$.
All inactive estimates can use $P^{0.92}$ in the negative
exponent, and the costs $e^{H\Pi_0}$ fit the margins.
Form the changes between approximate orthonormal frames
on the common disk. At a join the matrix $J$ changing
between the frames has $J^t J-I$ of size below
$e^{-K P^{0.7}}$ by the metric error and inverse bounds.
Replace it by $J(J^t J)^{-1/2}$. Multiply these changes
successively, including the small rotations to Fermi
transport on the pieces. All partial products are
orthogonal on the real cube and cost at most $e^{Q^5}$
on the complex disk. The two constants theorem on complex
lines bounds all of them by a constant on the same
polynomially smaller disk. The initial rotation into
the frame at $s_P$ may be included if it has the same
bounds.

Thus the residuals and jumps in the augmented equations
are below $e^{-K P^{0.65}}$, also in the spatial Taylor
norm on half the disk by Cauchy estimates. The approximate
$W$ costs only $\Pi_0/R(t)$ in this norm by the pulse
formula and the inactive bounds. Estimate the approximate
constraints first. They start with the small initial
error. By \eqref{e:constraint-prop} their linear
reaction costs $C|W|$, so the integrated exponent is
at most $H\Pi_0$. The spatial cost in the Taylor
inequality is absorbed by taking
$\rho'=-2e^{-P^{0.8}}$. The total loss of radius is
negligible even over $5Q^2$ since $\log Q\le P^{0.1}$. This keeps the constraints
below $e^{-K P^{0.63}}$.

Now apply the Taylor inequality of \eqref{e:finite-error}
to the difference in $W,\widetilde D$ alone, with the
approximate constraints as forcing. The coefficient of
the linear term is at most $C\Pi_0/R(t)+e^{-P^{0.5}}$,
by the same bound for $W$ and the factor $e^{-P^{0.7}}$
on the speed difference. Add the jumps at their times.
This proves the error bound, including recovery of
the coframe and lapse, since their equations have
the same integrated cost. The optical comparison follows
as the frame relative to the free rows is uniformly
bounded with bounded inverse and the exterior products
have relative control. For the trace shrink once more
by a fixed factor and use Cauchy estimates. Its reciprocal
at the centre costs at most $e^{H\Pi_0}$ by the inverse
row bounds.

Finally the real domain perturbation of Section~\ref{s:thin}
has the same improved linear coefficient. In that estimate
the positive fixed commutations of the background use
$\lambda=e^{-P^{0.6}}$ and derivatives through six
of size at most $e^{P^{0.5}}$ on $W$ and $e^{-P^{0.8}}$
on the speed. Thus the initial cost and the integrated
linear growth fit $\delta^{-C_0}e^B$. The stated
smallness keeps the quadratic and radius costs within
the same margins, proving the claim.
\end{proof}

\subsection{The Gevrey order of the free data}

For the free jet we can improve the order by doing
the inverse at much higher degree. The relevant
separation in the angle is set by neighbouring rational
numbers.

\begin{proposition}\label{p:gevrey-free}
For $M_m=(m!)^S$ in Proposition~\ref{p:real-dichotomy}
the extension of the free data, including the angle,
can be chosen with
\begin{equation}\label{e:gevrey-free}
 \|\partial^m g\|_\infty\le C_r^{m+1}
 \begin{cases}
        (m!)^S,& S>2,\\
        (m!)^2(1+\log(m+2))^{Cm},&1\le S\le2 .
 \end{cases}
\end{equation}
The same bounds hold when reusing finitely many grids
in matching. No further loss of positions is needed.
\end{proposition}

\begin{proof}
At integer log frequency $l$ put
\[
       L=e^l,\qquad K=\lceil L^{1/S}\rceil,\qquad
       P=\text{first dyadic scale at least }l^{20}.
\]
Use the old grids of Proposition~\ref{p:real-dichotomy},
with deep cuts $t_P$. We will recover on disks of
radius
\begin{equation}\label{e:gevrey-disk}
       a_l=c_r L^{-\beta}l^{-b},\qquad
       \beta=\max(1-1/S,1/S),
\end{equation}
with $b$ a sufficiently large constant, or $b=0$
when $S>2$. Take $l$ sufficiently large throughout.

\smallskip
\noindent\emph{Distance to a velocity pole.}
On the original Kasner curve consider the genuine
velocity divisors through degree $2K$, also after
all the velocity matrices used through $8P^2$.
Their primitive forms have heights at most
$H=C_r P^C K$. Indeed the untransformed heights
are $O(K)$ by the row weights in
Section~\ref{s:polynomials}, and the matrices have
polynomial bounds by \eqref{e:delay-depth}. The
discriminants are nonpositive or equal to $1,4$
by Lemma~\ref{l:divisors} and the cancellation
argument following \eqref{e:extreme}. This applies
to the forward expressions defining $\Phi_z$,
so the inverse iteration of \eqref{e:finite-inverse}
uses in addition only the leading spectral gaps.

Every zero in the complex angle plane has distance
at least
\begin{equation}\label{e:rational-pole}
                 c H^{-1}(1+\log H)^{-6}
\end{equation}
from $E_*$. For a quadratic with negative discriminant
use its imaginary part. At a rational $a/q$ in
lowest terms the distance is at least
$c q^{-2}(1+\log q)^{-2}$ by the digit bounds, since
any closer approximation must be a convergent.
This proves \eqref{e:rational-pole} for
$q\le\sqrt H(1+\log H)^2$, including every double
root. In the remaining case the other rational zero
has denominator $q'\le C H/q$ and their separation
is at most $2/(qq')$ by the discriminant. This is
less than half the lower bound for the distance
of the other zero from $E_*$ for large $H$.
Linear polynomials have bounded denominators at
their zeros.

At a retained centre the old angle is within
$e^{-P^5}$ of $E_*$ and has bounded first derivatives
on the disks in \eqref{e:gevrey-disk} by
\eqref{e:real-increment} and Cauchy on the old
disks. The free constraint puts the velocities
within $e^{-P^5}$ of their null parametrization
on these disks. Hence the genuine divisors have
modulus $\ge e^{-C_r l}$ on any fixed enlargement
of the disks, decreasing $c_r$ if necessary.
Indeed $a_l$ is smaller than \eqref{e:rational-pole}
with room, and the coefficients of the angle
polynomials are integral before the common velocity
scaling. Changes of the velocities of size $e^{-C'l}$
with $C'$ sufficiently large are allowed.

To estimate the coefficients before cancellations
vary the velocity value on a circle of radius
comparable to $e^{-C'l}$ as in Lemma~\ref{l:complex}.
All raw divisors can be kept above $e^{-C''l}$
there, since their number and heights are bounded
by fixed powers of $H$. The maximum principle
therefore gives the same cost $e^{C(k+1)l}$ at
degree $2k$, $k\le K$, as in Section~\ref{s:finiteinterval},
apart from the spatial factors themselves. This
includes the Cauchy costs on disks of radius
comparable to $a_l$. Thus \eqref{e:finite-inverse}
holds at this order, with a fixed loss of width.
The proof of \eqref{e:finite-error} also applies,
with starting errors $e^{-K P^{0.8}}$ and final
errors $e^{-K P^{0.6}}$. In fact $\log K=O(l)$
and all log costs per degree are below $P^{0.4}$.
The joins, residuals and growth estimates are then
the same, using $K\ge P^{12}$.

\smallskip
\noindent\emph{The width of a truncated solution.}
Truncate the original input at physical frequency
$L$, denoting the result by $v[l]$. On width
$c_r L^{-1+1/S}$ it differs from $v_P$ by less than
$e^{-P^{100}}$ and the next change to $v[l+1]$
costs $e^{-c_r L^{1/S}}$, in any fixed order on
the corresponding smaller width. Indeed
$\Lambda L^{-1+1/S}\le\Lambda^{1/S}$ for
$\Lambda\le L$ and the Fourier bound is
$C_r e^{-c_r\Lambda^{1/S}}$ by \eqref{e:windows}.
The regular transport preserves these estimates
on a constant fraction of the width by the
translation and analytic energy argument for
\eqref{e:linear-bandwidth}. The input and all
fixed derivatives are uniformly bounded on the
starting strip. One may use the difference equation
there with the same radius loss, increasing the
fixed input order by one.

Continue to $t_P$ or through $8P^2$ on the old
real tubes. On a constant fraction of the width
$a_l$ the cost is at most $e^{C_r(P^2+l)}$.
For this constant fraction keep the analytic
energy sum of Section~\ref{s:thin} across the
changes of band. The solution for $v_P$ is the
common background in Fermi frames. Its old widths
have log cost $O_r((1+\log P)^6)=o(l)$ and so
are larger than $a_l$. At a band change from $Q$
to $2Q$ restrict to the next real cube and decrease
the fixed commutation weight $\lambda$ there.
The increase in the multiplier on the speed
difference costs at most $e^{(2Q)^{0.65}}$.
No conversion to a supremum is needed until the
final slice. Thus $\rho'/\rho=-2e^{-Q^{0.7}}$
on the successive bands retains a constant
fraction of the width, with total growth
$e^{CP^2}$. The input errors absorb all the
quadratic terms. The same estimate applies to the
next difference, since the coefficients through
six derivatives keep their margins by Cauchy
on the larger disks. This proves the claimed
width and cost, including the final conversion.

\smallskip
\noindent\emph{Recovery and summation.}
At $t_P$ apply $\mathcal I_K$ to $v[l]$ with
the old free rows as reference. Undo the flight
and completed word to obtain $h[l]$. On inner
disks of radius comparable to $a_l$ we have
\begin{equation}\label{e:gevrey-recovery}
       |h[l]-g_P|\le e^{-P^{11}},\qquad
       |h[l+1]-h[l]|\le e^{-c_r L^{1/S}} .
\end{equation}
For the first estimate use compatibility at
$K_P$ in \eqref{e:finite-inverse}. Reversing
the word uses $O_r((1+\log P)^3)$ operations
with the old division margins. Divide half the
available width equally among them, so each costs
at most $e^{CP^2+Cl}$. This also proves the second
estimate at an unchanged time, since compatibility
now costs $e^{-cK P^{0.93}}$.

When the scale doubles, first make the change
of frequency and order at the old cut. Carry
the new sums to the next cut by
\eqref{e:finite-error}. Their hypotheses hold
by the first estimate in \eqref{e:gevrey-recovery}
and the old relative tests, including the unused
twist allowances. Inversion at the new cut and
reversal give a discrepancy below $e^{-K P^{0.5}}$.
It suffices to obtain this last estimate on the
real part of the disk. Indeed apply the argument
at every real point of an inner disk since the
old margins hold throughout. The two recovered
fields are separately holomorphic and bounded
on the larger disk. The two constants theorem
on complex lines now gives the second estimate in
\eqref{e:gevrey-recovery} on a fixed fraction of it.

Apply cutoffs to the differences on neighbourhoods
of the points passing all tests through their current
scale. The old edge margins are much larger than
$a_l$. Within each such old cube take a cutoff equal
to one on the retained part, supported within a
sufficiently small multiple of $a_l$ of it. The
ratio $a_l/a_{l+1}$ is bounded. The old finite sum
up to the starting scale is corrected in the same
way by $h[l]-g_P$ at the first index. At any first
failed angle test the preceding reading is within
$e^{-(P/2)^{10}}$ of the one at failure, since the
old scales differ at most by a factor two. The
remaining changes cost less than $e^{-P^5}/2$
by \eqref{e:gevrey-recovery}. Thus the angle
exclusion and the limiting jet are unchanged.

For the cutoffs convolve thickened indicators in each
coordinate with intervals of mass one and widths
$c a_l/K$ for the first $K$ factors and $c a_l K/i^2$
at $i>K$. Differentiating successive factors gives
at order $m$ the bounds
\[
       (C/a_l)^m
       \begin{cases}
       K^m,&m\le K,\\
       (m!)^2 K^{-m},&m>K .
       \end{cases}
\]
Indeed $K^{2K}/(K!)^2\le e^{2K}$ in the second
range. The same estimates hold for the products
with analytic differences, retaining a factor
$e^{-c_r K}$, since each successive factor in the
bound dominates its index and the factors increase.
Write $\sigma=1+S\beta=\max(S,2)$. In the first
range maximize $K^{\sigma m}e^{-c_r K/2}$
and in the second use $K^{(\sigma-2)m}\le
e^{C m}(m!)^{\sigma-2}$. For $b>0$ the additional
factor $l^{bm}$ costs at most
$C_r^m(1+\log(m+2))^{bm}$ for $K\le(m+2)^2$,
and is absorbed in $e^{c_r K/4}$ above this range
for large $m$. The finite starting choices can use
Gevrey two cutoffs. This proves \eqref{e:gevrey-free}
by summation, also for the velocity ratio by the
product estimates. On reusing any fixed number of
levels keep the cutoffs with an inner margin.
The same estimates persist for the continued finite
representatives by continuity.
\end{proof}

\subsection{The cost of resolving one long interval}

In the finite Gevrey classes we need only one more
power of the depth to pass from the disks of the free
data to those of the metric. This will also allow us
to test optical directions chosen at different times
on a common disk.

Take a late dyadic band $5Q^2/4\le t\le5Q^2$ and on
the limiting lines round $H(5Q^2)$ up to a power of
two $H$. Write $\Pi$ for positive polynomials in
$1+\log H$ which may increase from line to line.
Put
\begin{equation}\label{e:fine-frequency}
 l=\lceil S\log(H(1+\log H)^d)\rceil,\qquad
 K=\lceil e^{l/S}\rceil,\qquad
 P=\text{first dyadic scale at least }l^{20},
\end{equation}
where $d$ is sufficiently large. Use $a_l$ as in
\eqref{e:gevrey-disk}.

\begin{proposition}\label{p:power-disks}
For $M_m=(m!)^S$ use the retained positions of
Proposition~\ref{p:real-dichotomy}, or the analytic
construction of Section~\ref{s:analyticcentres}
with $S=1$. Outside a fraction $O((1+\log Q)^{-A})$
of the box for any fixed $A$, the solution from
$v[l]$ has the conclusions of Lemma~\ref{l:long-window}
from the deep time $t_P$ through $5Q^2$ on disks of
radius
\begin{equation}\label{e:fine-disk}
                        a_l/(H\Pi).
\end{equation}
In the analytic construction use the true solution.
In the other case one may pass to all higher frequencies
$j=l+nD$, $n\ge0$, with $D$ a sufficiently large fixed
integer, using $a_j$ in place of $a_l$. The changes on
the smaller disks at each step are at most
$e^{-c_r e^{j/S}}$, including the Fermi fields and
the optical form and squared lapse divided by the
central trace.

In particular, for the first resolution write on each
half flight
\begin{equation}\label{e:fine-optical}
  \widetilde D=A_t\diag(\exp((\tr\nu-\nu_i)t))\, X,
                   \qquad |A_t|+|A_t^{-1}|\le C .
\end{equation}
The rows of $X$ are the three physical exterior products
of the free line extrapolated to zero. The bounds on
$A_t$ hold in a common Fermi frame. We can include
the relative estimates \eqref{e:cutoff-relative} for
all mixed Gram determinants of orders at most three
formed from rows of \emph{any} of these matrices $X$
and the identity, with absolute allowance
$e^{-H\Pi}$ for any prescribed polynomial in that
exponent.
\end{proposition}

\begin{proof}
Work first at a single value of $H$. On cubes of side
a small multiple of $a_l$ meeting these positions use
$h[l]$ in \eqref{e:gevrey-recovery}, or the corresponding
representatives constructed in Section~\ref{s:analyticcentres}.
These are available on enlarged cubes. In the first
case the edge margins at scale $P$ suffice. On the
retained positions of each such cube the error from
the limiting jet through $(1+\log Q)^4$ orders is
below $e^{-c_r K}$ by the successive comparisons and
Cauchy estimates. Thus the jet test of
Lemma~\ref{l:long-window} holds with the limiting lines
for comparison, taking $d$ sufficiently large.
The true solution at $t_P$ has the required forward
accuracy by \eqref{e:finite-inverse}. In the analytic
case the bounds on the compared lines follow from
\eqref{e:ordered-centres} and \eqref{e:analytic-disk},
with the same costs $e^{H\Pi}$ as in the lemma.
We detail the reductions of width in its proof.

\smallskip
\noindent\emph{Which matrices are needed.}
The era scales through $8Q^2$ are $\le H\Pi$ by
\eqref{e:delay-depth}. Hence the velocity matrices
have height at most $H\Pi$ by \eqref{e:dual}. On each
cube take the longest used word among the positions
in question. All the others are its prefixes, allowing
the different final times. Indeed the original angles
vary by at most $C_r a_l$ on these positions by the
smooth extension, and the ordering tests have distance
at least $1/(H\Pi)$ from their zeros by
\eqref{e:rational-pole}. Here and below $d$ in
\eqref{e:fine-frequency} may be increased to dominate
the finitely many such polynomials. The number of
matrices now needed on this cube is at most $\Pi$.

The tensor tests in the lemma, on the original disk,
involve divisors only to heights $H\Pi$. The angle of
$h[l]$ varies by $O_r(a_l)$ there, by the comparison
with the earlier representatives on their much larger
disks and the first derivative bound at retained
points. Its null equation holds to better than every
fixed inverse power of $H$ as in the proof of
Proposition~\ref{p:gevrey-free}. Hence the divisors
are separated from zero by an inverse power of $H$.
This gives log upper bounds $H\Pi$ for the tensors
by Lemma~\ref{l:complex}, since the inverse radius
has logarithm $O_r(1+\log H)$. The same holds for
the signed exterior products by Section~\ref{s:terminalrows},
and thus for all indicated Gram determinants. The
physical coordinate change is fixed and analytic here.
By \eqref{e:cutoff-relative} all these tests together
cost a factor at most $H\Pi$ in width, allowing any
fixed inverse power of $1+\log H$ in lost fraction.

\smallskip
\noindent\emph{Time exponents and frames.}
On the resulting disk the divisors through degree $2K$
also have polynomial bounds. Indeed after transport
they have heights at most $KH\Pi$, so
\eqref{e:rational-pole} applies on decreasing the
radius by a further factor $\Pi$. For the time
exponents note that the derivative with respect to
the original angle of a transformed velocity is at
most $\Pi$. In fact the underlying two by two matrix
has norm $\le \sqrt{R_i}\Pi$ and sends $(U,1)$ to a
vector of size $\le \Pi/\sqrt{R_i}$ by \eqref{e:dual}.
Differentiate the quadratic action, using the same
bounds on the disk since the angle change is
$\ll 1/(H\Pi)$ for the required polynomial. The
common velocity multiplier has bounded derivatives
and the error in the null equation is negligible.
Since $t\le H^2\Pi$, a factor $\Pi$ in width suffices
to make the time exponents vary by as little as any
fixed inverse power of $1+\log H$.
The active ratio on the incident line has this same
control at a centre by the relative tests. Use the
same real times of joining throughout the disk. The
corresponding change in the centre time, of size at
most $R_i$ times the variation of the log ratio,
fits the inactive margins by \eqref{e:delay-depth}.

At each join the change of free coframe and its
inverse are bounded on the disk by
\eqref{e:row-reflection} and \eqref{e:two-depths}.
Indeed the active ratio is comparable to one, and
the derivative costs are absorbed by the other twists
and exterior products. The positive square roots in
the approximate orthonormal frames are bounded with
bounded inverses by the single pulse formula.
Consequently the changes after orthogonal correction
in Lemma~\ref{l:long-window} are bounded there.
On a further $\Pi$ reduction the sum of their
variations from their real central values is less
than one by Cauchy estimates. The initial Fermi
rotation at $t_P$ is bounded as well. For $v_P$
use the old disks and the last paragraph of
Section~\ref{s:finiteinterval}, then the estimate
for $v[l]-v_P$ above. In the analytic case use
\eqref{e:analytic-disk} with the same argument up to
$t_P$. Thus the partial products stay bounded, which
gives \eqref{e:fine-optical} with the true frame by
the error estimate of the lemma. The rest of its
proof costs only fixed factors of width, since
$\log Q\le P^{0.1}$.

In particular, writing $H_t$ for the depth on the
central lines, on these disks we have
\begin{equation}\label{e:fine-decay}
 |\widetilde D|+|\widetilde N|
    \le \exp\{-H_t/\Pi_1(1+\log H_t)\},\qquad
 |\widetilde N^{-1}|\le e^{H\Pi}
\end{equation}
for a fixed polynomial $\Pi_1$. Indeed the minimum
of the two depths at a centre is at least $H_t$
divided by a polynomial in $1+\log H_t$ by
\eqref{e:delay-update}, summing the increments of
their sum and using the ratio bound. On intervening
flights use the pair rates. The analytic lines have
the same estimate by \eqref{e:ordered-centres}.
At the late band itself $H_t\asymp H$.

Finally pass to $v[j+D]$ from $v[j]$, if needed.
Through $t_P$ use the estimate in the proof of
Proposition~\ref{p:gevrey-free}. Thereafter use the
last assertion of Lemma~\ref{l:long-window} on the
same real tubes. The log growth, including frame and
trace factors, is at most $H\Pi+C_r j$. The polynomials
here are fixed before $d$ since $\log K=O(\log H)$
and the powers in the pulse and depth estimates
are fixed. The new input cost $e^{-c_r e^{j/S}}$
absorbs this growth, with room for six derivatives
to continue the argument. Choose $D$ so that
$a_{j+D}/a_j\le e^{-D/2}$ pays the fixed fractional
width loss at each step. The real travel margins use
the first width throughout. This proves the assertions
by induction. Summing over the $O(1+\log Q)$ choices
of $H$ is allowed by the arbitrary power in the loss.
\end{proof}

\subsection{Resolving a band by its optical depth}

For the second weight even the time of observation
can overestimate how many input frequencies are needed.
Use $H(t)$ above and write $\Pi$ for fixed polynomials
which may increase. In a band $5Q^2/4\le t\le 5Q^2$
round $H(5Q^2)$ upwards to a power of two $H$. Let
$P\ge P_0$ be the first dyadic scale with
\begin{equation}\label{e:depth-frequency}
                P^{200}\ge H(1+\log Q)^b ,
\end{equation}
where $b$ is sufficiently large. Then $P\le Q\le P^{210}$
and $P^\theta\le C_r+ C H^{1/p}(1+\log Q)^{b/p}$.

\begin{corollary}\label{c:depth-frequency}
For the second weight, after a further loss $O(Q^{-3})$
in each band the estimates of Lemma~\ref{l:long-window}
hold there for $v_P$ with radius
\[
             \exp[-C(r^3+P^\theta+(1+\log Q)^8)] .
\]
On smaller real tubes the solutions for all $v_L$,
$L\ge P$ dyadic, have the same bounds with $L$ in the
radius. In a common Fermi frame convention the changes
from $L$ to $2L$ on the smaller disks, including the
optical quadratic form and squared lapse divided by
the central trace, are at most $e^{-cL^{200}}$. On
each such original real tube the values of $H$ at
retained positions are comparable.
\end{corollary}

\begin{proof}
For each of the $O(1+\log Q)$ choices of $H$ take
$h=g[j_P]$ at $t_P$, using order $\widehat K_P$.
It meets the jet test of Lemma~\ref{l:long-window}.
Indeed the change to the limiting jet through
$(1+\log Q)^4$ derivatives is below $e^{-cP^{200}}$
by \eqref{e:sharp-jet-width}, while the old $g_Q$
costs $e^{-Q^{12}}$ by \eqref{e:real-jet}. Take $b$
large enough that $H\Pi(1+\log Q)=o(P^{200})$.
At $t_P$ the forward error for $v_P$ is below
$e^{-\widehat K_P P^{0.8}}$ by the deep factors.
Use the lemma on subcubes of the available disks
with bounded overlap. This proves the first assertion.
On the resulting neighbourhoods, taken inside the
parent cube at scale $P$, every other retained point
has the same comparison of its old $g_Q$ with $h$,
irrespective of its own depth. The simultaneous
relative bounds therefore give the same lines up to
displacements of centres by less than one. In particular
$H(5Q^2)$ is comparable throughout, allowing a centre
to move across the endpoint.

The change of input to $v_{2L}$ from $v_L$ costs
$e^{-c_1 L^{200}}$ by \eqref{e:power-dual}. Use
\eqref{e:narrow-cost} to $t_P$ and the last assertion
of the lemma thereafter. The additional exponent
$O(P^3+L^\theta(1+\log L)+H\Pi(1+\log Q))$ fits the
margin, even with the inverses of the frame and
central trace. Inductively the estimate applies at
every finer resolution. Indeed the bounds on $W$
and the six derivatives used in the perturbation
estimate persist by Cauchy and summation. Taking a
fixed fraction of the smaller width at each change
costs a further $O(1+\log L)$ in the negative logarithm.
The lateral margins for real travel use the original
width, with boundary speed $e^{-P^{0.79}}$.
The Fermi convention may be fixed at the first
regular slice. Orthogonal changes at the initial
time of a band are bounded on smaller disks as in
Lemma~\ref{l:long-window}. This proves the assertions.
\end{proof}
\addtocontents{toc}{\protect\newpage}
\contentspart{The volume of all finite last words}
\section{A measurement independent of the last word}\label{s:lastreading}

Simultaneous termination on a positive fraction of a box
imposes a positive fraction of all the conditions available
at a large frequency. The same measurement works however
late the final passage was.

Restrict the density points of Proposition~\ref{p:real-dichotomy}
to finitely many last words with the used denominators bounded
away from zero. Allow also lower bounds for finitely many
nonzero quantities in the proof. Denote this finite collection
of restrictions by $\mathcal C$. Thresholds on the integer
frequency $L$ can depend on $\mathcal C$. Put $l=1+\log L$.
With upward integer rounding use the following scales, taking
$Q$ the first dyadic scale at least the indicated lower bound.
\[
\begin{array}{c|rrrr|cc}
 &T&k_*&m& Q\text{ lower bound}&L_Q=O_r(\cdot)& b_L/C_{\mathcal C}\\\hline
 S>1 & l^{20}&l^{30}&l^{40}&L&l^6&(1+\log l)^7\\
 p\ge10^6 &l^{60}&l^{90}&l^{110}&l^{p/8}&l^{25}&l^{1/4}
\end{array}
\]
At time $T$ on the true solution of $v_Q$ apply
$\mathcal I_{K_Q}$ with speeds in decreasing order and put
\begin{equation}\label{e:last-reading}
 \mathcal F_T=e^{-2T n_1}W(\theta_1),\qquad
          \mathcal Y=(L^{-j}\nabla_s^j\mathcal F_T)_{0\le j\le m}.
\end{equation}
Here $W(\theta_1)$ is the signed twist of
Section~\ref{s:terminalrows}. Use orthonormal coordinates
on symmetric tensors. Row signs do not affect the reading.

\begin{lemma}\label{l:last-reading}
At the indicated points $|\mathcal Y|\le e^{-Q^9}$.
The reading extends holomorphically to the complex base
ball of radius $e^{-C_{\mathcal C}T}$ in frequencies through
$J_Q$. On a smaller ball the logarithm of its $C^2$ input
bound is $O_{\mathcal C}(l^{47})$ in the first case,
$O_{\mathcal C}(l^{136})$ in the second. Replacing $K_Q$
by $k_*$ there costs at most $e^{-l^{49}}$ and $e^{-l^{145}}$
respectively in these norms. At the same real data and
position all these local constructions give the same germ
for a given order.
\end{lemma}
\begin{proof}
Extrapolate the last free line to zero, writing $X=S_wg$
and $X^Q=S_wg_Q$ for last word $w$. On a disk of radius
$\rho_Q=\exp(-C_{\mathcal C}L_Q)$ the rows of $X^Q$, their
inverses and the speeds are bounded, and the first twist
is at most $e^{-cQ^{11}}$. Indeed at the centre all
derivatives of the limiting twist vanish. Use
\eqref{e:real-jet} through $Q^{11}$ orders, paying
$C_{\mathcal C}(j+1)L_Q$ in the logarithm for the fixed
rational substitutions. Since $Q^{11}L_Q=o(Q^{12})$,
Taylor expansion and a fixed reduction of radius give
the estimate. All earlier centres have bounded times
under $\mathcal C$. Any further completed centre would
persist in the limit by \eqref{e:real-increment}.

On $[T,t_Q]$ all spatial factors of this line are
$O(e^{-c_{\mathcal C}t})$. This follows from the negative
pair sums and the two negative speeds, with the growing
twist bounded by $e^{-cQ^{11}/2}$. Speed divisors through
$CK_Q$ have polynomial bounds in $Q$ on smaller disks.
The forward residual is at most $e^{-c_{\mathcal C}K_Q T}$.
Compare backwards from $t_Q$ using the energy proof of
\eqref{e:finite-error}, scaling the speed error by
$e^{c_{\mathcal C}T/3}$. Radius loss is at most
$CQ^2 e^{-c_{\mathcal C}T/2}\ll\rho_Q$, growth at most
$e^{C_{\mathcal C}Q^2}$. Real uniqueness identifies the
backward solution with the given one. The resulting error
$e^{-Q^{11}}$ and \eqref{e:finite-inverse} recover the
line at $T$ within $e^{-Q^{10}}$. Undoing its exponential
in \eqref{e:last-reading} and taking the derivatives proves
the first assertion. By \eqref{e:narrow-cost} the input
cost is $e^{C_{\mathcal C}T}$, and the spatial derivatives
add $C_{\mathcal C}(m+1)L_Q$ to the logarithm. The discarded
degrees give $e^{-c_{\mathcal C}k_*T}$ before these costs.
The asserted powers follow. Uniqueness of the real Cauchy
problem and of the finite inverse coefficients proves
agreement of germs.
\end{proof}

For localized variations use the larger \emph{real} box
of radius $L^{-1/8}$ around a density point. Take
$P\asymp\sqrt T$ covering $T$. Its original disks cover
this box. The argument just given with Taylor order
$\lfloor T^5\rfloor$ gives twist at time zero bounded
by $e^{-c_{\mathcal C}T^5}$ for $S_wg_P$, since
$P^{12}\asymp T^6$. In this box all real derivatives
through $10m+Ck_*$ cost at most $e^{b_L(j+1)}$ at order
$j$ in addition to the indicated bounds. Indeed for
later corrections use
\[
   j!\sum_{P'\ge P}\exp(-(P')^{90}+C(j+1)L_{2P'})
                \le e^{-T^6+b_L(j+1)}
\]
over dyadic scales, splitting at $m+2$. The same Taylor
argument applied to $g$ using \eqref{e:real-jet} controls
the free constraints and twist of $X$ in this box.
Thus the $K_P$ sums at $T$ agree with the true $v_Q$
there within $e^{-c_{\mathcal C}T^5}$ in these estimates.
These are real derivative bounds, requiring no extension
of the finer truncations to the larger disks.
\section{A supported variation of the last twist}\label{s:lastsymbol}

\subsection{The constraint inverse on a growing row}

On the real box just obtained, the true constraint differential
$L_{\rm vac}$ has a differential right inverse $\mathcal P$
of fixed order depending on $\mathcal C$, with coefficient
bounds
\begin{equation}\label{e:last-inverse}
                 \exp(C_{\mathcal C}T+b_L(j+1)),\qquad j\le10m .
\end{equation}
We supply the changes to Proposition~\ref{p:tri_inverse}
needed because the first length is now growing. In a fixed
rotation with the first two free pivots bounded below at
zero, write a superscript $0$ for the free line at $T$.
Then $X^0,Y^0,Y^0+Z^0<-c_{\mathcal C}T$ in root notation
and $\ell_1^0>c_{\mathcal C}T$. Call a quantity small
if it is $O(e^{-c_{\mathcal C}T})$ with the derivative costs
just specified. We have
\begin{equation}\label{e:last-triangular}
 (\Omega,\dot\Omega)=e^{2Y^0}O(1),\qquad
       \dot{\mathcal V},\ \mathcal V-\mathcal V^0
                          \quad\text{small}.
\end{equation}
To see this retain a sufficiently large fixed degree in
the sums, absorbing any fixed basis costs in the remainder.
Modulo the differential ideal of the free twist, the
triangular corrections have nonnegative powers of
$a=e^{2X^0}, b=e^{2Y^0}, c=e^{2(Y^0+Z^0)}$.
Indeed $\dot q,\dot\chi$ carry $b$, whence $\Omega$
carries $b$. The only possible negative power $c/b$
in the momentum equations multiplies $\Omega$ or its
derivatives. The other spatial terms carry $c$.
Induction in the original root height gives the assertion
since solving the coefficient equation preserves the
weight. The omitted ideal contributes $e^{-cT^5}$ up
to fixed basis factors. At $b=0$ the entries $12,13$
of the metric row are its $11$ entry times $q^0,\chi^0$
at each retained power of $c$. Thus recovery by ratios
preserves the factor $b$. This proves \eqref{e:last-triangular}
also in a fixed short time neighbourhood.

With $A=V^2\gamma^{-1}$ the coefficients of
$\mathsf H_\gamma=A\nabla^2_\gamma$ and their time derivatives
are small. For the connection use
\[
 2A^{il}\Gamma^k_{lj}=
 V^2(\gamma^{il}\gamma^{ka}-\gamma^{ia}\gamma^{kl})
                   \partial_l\gamma_{aj}-V^2\partial_j\gamma^{ik}.
\]
Expand the first term by exterior products of the triangular
dual vectors. Only the term with both remaining length
indices equal to one could grow. The wedge of the other
two vectors annihilates the first covector, leaving its
exterior derivative on those vectors times $e^{4\ell_1}$.
This is small by \eqref{e:last-triangular}. In the variation
$\delta\gamma=\varphi\dot\gamma$ the undifferentiated term
is $\varphi\dot{\mathsf H}_\gamma$. The remaining connection
coefficients are products of entries of $A$ and
$\mathcal V$, also small.

Now use \eqref{e:clock_identity} with $h=\log I$.
Its time derivative is $-4\tr n+O(e^{-c_{\mathcal C}T})$
with a fixed margin. The Lie derivative of $\mathcal V^0$
recovers the spatial generator by undoing the finite
word and applying \eqref{e:flag_inverse}. In fact the
update $v\otimes\theta_i$ in \eqref{e:row-reflection}
is unchanged by a local rescaling of $\theta_i$, so this
inverse uses only the mixed tensor density and derivatives.
Upon eliminating $\varphi$ use \eqref{e:hessian_cancel}.
By the small coefficients just proved, unknown terms
in the Lie derivative of $\mathcal V^0$ contain at most
one derivative of the spatial generator with small
coefficients. As in \eqref{e:lie_bound}, the metric equation
recovers the diagonal and upper entries up to small
multiples of the lower entries. The lower equations
in order $21,32,31$ have diagonal pivots the speed
differences. Solve for the first derivatives, substitute
in the finite flag inverse and absorb a small matrix.
Only the known source costs $e^{C_{\mathcal C}T}$, once
in each fixed operation. Taking the formal adjoint gives
\eqref{e:last-inverse}.

\subsection{The independent symbol}

At zero on the extrapolated line put $L_0=D(H_0,-2M_0)$,
$P_0'=I-\mathcal P_0L_0$ with the free right inverse
obtained by the same flag, and $\mathcal T=DW(\theta_1)P_0'$.
At least one coefficient of $\mathcal T$ is nonzero.
Use constant coordinates in which the coframe is identity
at the point. For row variation $a$ and velocity variation
$b$ the four principal constraint symbols and the twist
symbol, omitting constant factors, are
\[
 \begin{split}
 H&=2(G\nu)\cdot b,\qquad \delta V=\diag b+[n,a],\\
 M&=\delta V^t\xi-\xi\big(\textstyle\sum b_i+
                             (G\nu)\cdot\diag a\big),\qquad
 F=\xi_3 a_{12}-\xi_2 a_{13}.
 \end{split}
\]
At $\xi=e_2$ the minor in $b_1,a_{21},a_{11},a_{23},a_{13}$
is up to sign $2(G\nu)_1^2(\nu_2-\nu_1)(\nu_2-\nu_3)\ne0$.
Thus the symbols are independent in an open cone. In any
representation of $DW$ by differentiated rows of $L_0$,
taking the top degree with the scalar row of order zero
and the vector rows of order one eliminates all terms
above order one successively. Independence then contradicts
the representation. In particular $DW=DW\mathcal P_0L_0$
is impossible at that point.

Stratify by the highest nonzero order $d$, one scalar
input component and a positive lower bound for its
symbol norm. At density points of each stratum the
higher coefficients have all jets zero. For this scalar
input $z$ take a large fixed $k_0$ and form
\[
 \mathcal A=(I-\mathcal P L_{\rm vac})
           D(\Phi^{[k_0]}\circ F_T^0)(X)P_0' ,
\]
where $F_T^0$ is free flight and $\Phi^{[k_0]}$ the
coordinate forward sums. This is supported in the support
of $z$ and satisfies the true linearized constraints.
At the selected points
\begin{equation}\label{e:last-symbol}
 \begin{split}
 D\mathcal F_T^{[k_*]}\mathcal A z
    &=\mathcal T z+\sum_{a\le Ck_*+C_{\mathcal C}} E_a\nabla^a z,\\
 |\nabla^j E_a|&\le
         \exp(-c_{\mathcal C}(a+1)T+b_L(j+1)),\qquad j\le m .
 \end{split}
\end{equation}
Here the superscript restricts the inverse order. To check
the estimate, in the free row basis the degree $2k$
linearized inverse coefficient of derivative order
$a\le C(k+1)$ costs
\[
             \exp(-2c_{\mathcal C}kT+
                                C_{\mathcal C}(k+j+1)b_L).
\]
Indeed replace the inputs by Taylor polynomials through
$Ck_*+10m$ orders on radius $e^{-C b_L}$, using the
optical rows, curls and volume derivatives as separate
variables in the row change formula. Apply the coefficient
estimate of \eqref{e:finite-inverse} to a normalized
monomial variation and differentiate in the centre.
The same proof works with two variations. If actual row
relations are required, take $Cm$ additional Taylor orders
of the rows. Their extra tails on smaller disks are
$e^{C_{\mathcal C}T-cm}$. The fixed forward approximation
at $k_0$ and its differentiated constraint residual after
$P_0'$ cost $e^{-(c_{\mathcal C}k_0-C_{\mathcal C})T}$
with the same derivative allowance, since $L_0P_0'=0$.
Thus the true projection has only this size of effect.
The differentiated second composition in
\eqref{e:finite-inverse} gives $\mathcal T$ at this accuracy.
The positive exponential costs come only from the fixed
changes of basis, projection and final scalar reading,
independently of $k_0$. Summing higher degrees with the
displayed coefficient bound proves \eqref{e:last-symbol}
after increasing $k_0$ and decreasing $c_{\mathcal C}$.
\section{The rank at a fixed fraction of the bandwidth}\label{s:lastrank}

\begin{proposition}\label{p:lastrank}
At $N$ of the indicated density points in one box at
mutual distances $>C_{\rm sep}m/L$, the differential
of the combined measurements \eqref{e:last-reading}
in the eight input functions through frequency $L$
has rank $M=N\binom{m+3}{3}$ and a right inverse of
norm at most $e^{Cm}$. Both constants can be fixed
independently of $\mathcal C$.
\end{proposition}
\begin{proof}
We first record the frequency cost of transporting
a variation between $T$ and the input. For $F=\delta L$
with fixed $\delta>0$, bounds $D F^j$ through $n+c$
orders imply bounds
\begin{equation}\label{e:last-transfer}
             D e^{o(m)}(C F)^j,\qquad 0\le j\le n\le5m
\end{equation}
in either direction, for fixed extra orders $c$.
In reverse start with a true constraint variation supported
in a real box as in Section~\ref{s:lastreading}.
The constant $C$ is independent of $\mathcal C,\delta$.

In each time interval of scale $P\le C\sqrt T$ the real
bounds through $8m$ derivatives cost $e^{B_L(j+1)}$ on
$W$ and $e^{-P^{0.78}+B_L(j+1)}$ on $\widetilde D$,
where $B_L=o(\log L)$ as for $b_L$. Use the first disks
and the sum of real increments, reserving
\eqref{e:narrow-bounds} for the low orders. Scale the
linearized speed as in Section~\ref{s:thin}. The top
energy growth rate at order $j$ is at most
$C+C(j+1)e^{-P^{0.77}}$ since exactly one derivative
on the principal coefficient has $j$ possible positions.
With weights $F^{-j}$ the remaining column sums are bounded by
\[
 C\sum_{a\ge2}(C m e^{C B_L})^{a+1} F^{1-a}
        +C\sum_{a\ge1}(C m e^{C B_L})^{a+1} F^{-a}=o(1).
\]
Integrating gives $e^{CT+Cn}$ for all intervals together
by $\sum_P P^2e^{-P^{0.77}}<\infty$. The changes of scaling,
the final Sobolev embedding and coordinate recovery cost
$e^{o(m)}$. For the inverse frame and lapse powers use
their linear equations with background weights
$e^{-C B_L j}$, giving $e^{CT+C B_L(j+1)}$ at order $j$.
In reverse the support expands by at most the available
travel margin. Extension by zero beyond it solves the same
linear equations on all overlapping tubes and recovers
the prescribed data at every selected point.

On the fixed early interval the energy rate is $C_r(1+j)$.
For the regular part of Lemma~\ref{l:short_wave}, derivatives
of positive order on the background in products and translated
elliptic inverses cost a geometric series with ratio
$m^C e^{o(\log L)}/F$. For the second weight, through order
$j$ apply Lemma~\ref{l:transport} with the analytic majorant
$B_j^a a!$, $B_j=C\exp(C(j+c+1)^{1/(p-1)})$, so this ratio
still tends to zero. In composition, to leave $j-a$
derivatives on a variation, form the partition by $a$
mergers of pairs. There are at most $j^{2a}$ choices and
at most $2a$ positions in nonsingleton groups. First
derivatives and coordinate sums cost $C^j$, the remaining
factors another such geometric series. This proves
\eqref{e:last-transfer} with a fixed frequency multiplier.

Use $F$ initially to normalize \eqref{e:last-reading}.
The contraction of symmetric tensors of order $j+d$
against the nonzero symbol $S_d$ of $\mathcal T$ has a
right inverse of norm at most
$|S_d|^{-1}\binom{j+d}{d}^{1/2}$. Indeed the squared norm
of its adjoint on $B$ is the inner product of
$S_d\otimes B$ with its symmetrization. Permutations
preserving the blocks give $|S_d|^2|B|^2/\binom{j+d}{d}$.
Each other class grouped by the number of exchanged
indices gives a nonnegative trace of a product of Gram
matrices. Solve successively for $z_j=F^{-j}\nabla^j z$
starting at $j=d$, setting lower jets to zero. After
extracting $F^d$, terms $a$ orders below the top cost
$(C_{\mathcal C}m^{C_{\mathcal C}}e^{C_{\mathcal C}b_L}/F)^a$.
This absorbs the polynomial inverse cost. For unit input
the jets through $m+d$ have size $F^{-d}L^{o(1)}$.
Higher jets may be zero. The errors of \eqref{e:last-symbol}
cost at most a polynomial in $m$ times
\[
 \sum_{a\ge0}e^{-c_{\mathcal C}(a+1)T+b_L}F^a
                       \sum_{h\ge0}(C m e^{b_L}/F)^h=o(1).
\]

Multiply the Taylor polynomial by a cutoff supported
in a box of radius $C_1m/F$, equal to one near the point
with derivatives through $6m$ bounded by $(CF)^j$.
Convolve the indicator of an interval of length $20m/F$
with $6m$ rectangles of mass one and width $1/F$, then
with a smooth kernel of the same width, and take products.
The Taylor series bound costs $e^{C_1m}$. These boxes
are disjoint for $C_{\rm sep}>4C_1/\delta$. Apply
$\mathcal A$ and \eqref{e:last-transfer} backwards and
sum. The input bounds through $4m$ are
$e^{C_2m}(C_3 F)^j$ with constants fixed before $\delta$.
Indeed $e^{C_{\mathcal C}T},F^{C_{\mathcal C}},N$
are all $e^{o(m)}$. Truncating at $L$ gains
$(C_3\delta/\omega)^{2m}$ on the discarded tail through
$2m$ orders. Forward transport and the reading at $k_*$
therefore give error at most
$e^{C_4m}(C_3\delta/\omega)^{2m}$, as $k_*\log L=o(m)$.
Choose $\delta$ to make this less than $e^{-m}$.
Use Lemma~\ref{l:last-reading} to restore the higher order
on the retained frequencies only. The resulting map differs
from identity by $o(1)$. Invert and return to normalization
by $L$ at cost $\delta^{-m}$.
\end{proof}
\section{An ordinary ball with few terminal positions}\label{s:lastvolume}

In base normalized real Fourier coordinates use
$W_n$ of \eqref{e:weight} with $R_*=R$ if $S>1$, and
otherwise use
\[
 y_n=\log(R\omega n),\quad A_n=(y_n)_+^p,\quad
 b_n=(1+(y_n)_+)^{(p-2)/2},\qquad
 W_n=(2+n)^{-3/2}b_n^{1/2}e^{-A_n}
\]
with $W_0=1$. In a dyadic band $D<n\le2D$ each group
in \eqref{e:power-dual} has $O(D^3/b_D)$ coordinates
and there are $O(b_D)$ groups. Together with
\eqref{e:fourier_radius} this gives for both choices
\begin{equation}\label{e:band-ordinary}
 \|W x\|_{M,R}\le C\|x\|_\infty,\qquad
       \sum_{D<n\le2D}|v_n/W_n|^2\le C D^3\|v\|_{M,R}^2 .
\end{equation}
Use \eqref{e:fourier-moduli} also with these weights
and with all eight inputs. In particular
$\delta_1(v,v')\le C\|v-v'\|_{M,R}^2$ by dyadic summation.

\subsection{A quadratic budget for simultaneous zeros}

The Fourier bound \eqref{e:band-ordinary} controls a sum
of squares. We first estimate the probability of a nearby
regular zero directly in this geometry. The frequencies
with largest polynomial degrees will have the smallest
share of the perturbation budget.

\begin{proposition}\label{p:euclidean-tube}
Let $F:\mathbb R^d\to\mathbb R^m$, $1\le m\le d$, be
polynomial of weighted degree at most $A$ with integer
weights $1\le r_i\le A$. Put $a_i=A/r_i$ and let
$\mathcal Z$ be the regular zeros. For $t>0$ and $X$
uniform on $[-1,1]^d$,
\begin{equation}\label{e:weighted-cubes}
 \Pr\{\dist(X,\mathcal Z)\le t\sqrt m\}
               \le (Ct)^m e_m(a_1,\ldots,a_d).
\end{equation}
For standard Gaussian $X$ partition the coordinates
into groups $j$ with constant weight $r_j'$ and put
$D_j=A/r_j'$. Let $\Lambda$ multiply group $j$ by
$\alpha_j>0$. Then
\begin{equation}\label{e:gaussian-tube}
 \Pr\left\{\inf_{z\in\mathcal Z}
        |\Lambda^{-1}(X-z)|\le t\sqrt m\right\}
             \le\left(Ct\sum_j D_j\alpha_j\right)^m .
\end{equation}
For either law we may also discard any fixed $p_0<m$
coordinates in \eqref{e:weighted-cubes}. With $\pi$
the remaining projection and $q=m-p_0$,
\begin{equation}\label{e:discarded-tube}
 \Pr\{\dist(\pi X,\pi\mathcal Z)\le t\sqrt q\}
                 \le C^m t^q e_m(a_1,\ldots,a_d).
\end{equation}
The constants are absolute.
\end{proposition}

\begin{proof}
First, \eqref{e:weighted-tube} holds also for independent
standard Gaussians in the constrained coordinates. In the
integration over faces the coordinates in $I$ cost at most
$C t_i$ each. On fixed coordinates integrate the larger
of the two translated densities, at cost $\le1+C t_i$
by bounded variation. The same summation applies.

Give each of the coordinates retained by $\pi$ an independent
random width $t_i$ with $\Pr(t_i>u)=\exp(-u^2/t^2)$
for $u\ge0$. The box about $\pi X$ contains any given
point at distance $\le t\sqrt q$ with probability at
least $e^{-q}$.
Apply \eqref{e:weighted-tube} and take expectations, using
$\mathbb E t_i\le Ct$. That estimate holds also for widths
above one by making those coordinates free, since each
corresponding $a_i t_i\ge a_i$. With at least $q$ such
coordinates the bound is trivial. Increase $t$ slightly
and take a limit for an unattained distance. Each product
including the $p_0$ discarded weights occurs in $e_m$.
This proves \eqref{e:discarded-tube} and
\eqref{e:weighted-cubes}.

\smallskip
\noindent\emph{The Gaussian volume.}
Take almost every level $F=y$ and write $Z$ for this
smooth closed submanifold. Use $\gamma_d$ for the
standard Gaussian density. At $x\in Z$ take an orthonormal
normal frame $N$ with $m$ columns. For normal
$w=DF(x)^t\lambda$ put
\[
 B_w=D^2(\lambda\cdot F)(x),\qquad
 B(x,w)=e^{-x\cdot\Lambda^2 w}
 \det\begin{pmatrix}
         0 & N^t\Lambda\\
         \Lambda N & I+\Lambda B_w\Lambda
      \end{pmatrix}.
\]
A nearest point $x$ for the indicated distance gives
$X=x+\Lambda^2w$ with $|\Lambda w|\le t\sqrt m$. The
absolute Jacobian in surface and normal volume is the
absolute determinant above. Indeed differentiating in
the tangent directions gives $I+\Lambda^2 B_w$ on those
directions up to columns of $\Lambda^2N$, supplied by
variation of $w$ in its normal space. To obtain the
same columns in the determinant conjugate the lower
block by $\Lambda$ and expand along $N^t$.

Write $B_k$ for the part of degree $k$ in $w$.
Integration with multiplicity, discarding
$e^{-|\Lambda^2w|^2/2}$ from the density, bounds the
Gaussian volume of the tube by
\begin{equation}\label{e:gaussian-curvature}
   \sum_{k\ge0}(t\sqrt m)^{m+k}
       \int_Z\gamma_d(x)\int_{|\Lambda w|\le1}
                           |B_k(x,w)|\,\dd w\,\dd S(x).
\end{equation}

\smallskip
\noindent\emph{A polynomial count on products of spheres.}
Fix $s=m+k$ and distribute $s$ columns among the groups,
$s=\sum_j s_j$. For each $s_j>0$ let $u_j\in S^{s_j}$,
$x_j=G_j u_j$, with $G_j$ an independent standard Gaussian
matrix of the required row dimension. For $s_j=0$ take
$x_j$ standard Gaussian independently and omit that sphere.
Here $x_j$ denotes the corresponding group of $x$.
Count nonsingular solutions in the $u_j$, $\lambda$ and
scalar multipliers $\mu_j$ of
\begin{equation}\label{e:gaussian-critical}
 |u_j|^2=1,\qquad F(x)=y,\qquad
          G_j^t w_j+\mu_j u_j=b_j,\qquad w=DF(x)^t\lambda .
\end{equation}
Use independent centred Gaussian $b_j$ of covariance
$\alpha_j^{-2}I$. Give $u_j$ weight $r_j'$ and the
multipliers weight $A$. The sphere equations have
weighted degrees $2r_j'$ and all others at most $2A$.
Thus by the lifting argument of Proposition~\ref{p:tube}
the count is at most $C^s\prod_j D_j^{s_j}$.
Indeed after lifting, equations of degrees $l_i$ give
the product $\prod_i(l_i+1)$ by adding the indicated
powers separately. Each sphere equation absorbs the
one extra factor $r_j'$ from its $s_j+1$ coordinates.

At the first poles write $G_j=(x_j,H_j)$. Embed the
columns of $H_j$ in their own group and concatenate to
give a $d$ by $s$ matrix $H$. Set
\[
 Q(H,\mu)=\det
 \begin{pmatrix}
       0 & N^t H\\
       H^t N & H^t B_w H+\diag_j(\mu_j I_{s_j})
 \end{pmatrix},
 \qquad
 Q_{\mathbf s}(x,w)=
       \mathbb E_H Q\big(H,(-x_j\cdot w_j)_j\big).
\]
We claim at almost every level
\begin{equation}\label{e:gaussian-groups}
 \int_Z\gamma_d(x)\int_{|\Lambda w|\le1}
       |Q_{\mathbf s}(x,w)|\,\dd w\,\dd S(x)
    \le C^s\prod_{j:s_j>0}(D_j\sqrt{s_j}/\alpha_j)^{s_j}.
\end{equation}

To verify this, integrate the mean count against a
nonnegative test of $y$, changing variables with
multiplicity from $(u,\lambda,\mu)$ on the spheres
and multiplier spaces to $(y,b)$ in
\eqref{e:gaussian-critical}. Rotational invariance
allows evaluation at the poles and multiplication by
the sphere areas. The absolute Jacobian there is
$J^2|Q(H,\mu)|$, $J=|\det(DF\,N)|$. Indeed the radial
rows for $b_j$ eliminate $\mu_j$ and the two remaining
off-diagonal blocks are $DF\,H$ and its transpose.
Both factors of $J$ cancel on applying coarea to $x$
and changing $\lambda$ to $w$ in the normal space.
Rank deficient $x$ contribute zero.

The radial Gaussian densities in $b_j$ integrate the
absolute determinant in $\mu_j$ to at least $C^{-s}$
times its modulus at $\mu_j=-x_j\cdot w_j$. This is
one variable interpolation in each normalized Gaussian
on a set of fixed positive length in $[-1,1]$ where
the modulus is bounded by a constant times its integral.
The degree in $\mu_j$ is at most $s_j$. The tangential
densities contribute
\[
       (2\pi)^{-s/2}\prod_j\alpha_j^{s_j}
             \exp\left(-\tfrac12\sum_j
                           \alpha_j^2 |H_j^t w_j|^2\right).
\]
On $|\Lambda w|\le1$ the exponential can be removed
in the mean absolute determinant at cost $C^s$.
Indeed per column it is at least $e^{-z^2/2}$ for the
standard Gaussian component $z$ along $w_j$. The
determinant has degree at most two in that column,
so the two Gaussian integrals of its absolute value
are comparable by equivalence of norms. Use Fubini
and then the absolute value of the mean. Comparing
with the upper count and using
$|S^l|\ge(c/\sqrt l)^l$ proves \eqref{e:gaussian-groups}.

\smallskip
\noindent\emph{Summing the curvatures.}
The determinant expansion gives exactly
\begin{equation}\label{e:gaussian-polarization}
 B_k(x,w)=
       \sum_{\sum s_j=m+k}
              Q_{\mathbf s}(x,w)\prod_j\frac{\alpha_j^{2s_j}}{s_j!}.
\end{equation}
To check it, assign the $s$ columns to groups in all
orders with weight $\alpha_j^2$ per column and divide by
$s!$. Selecting the scalar diagonal in $s-l$ slots
gives $(-x\cdot\Lambda^2w)^{s-l}/(s-l)!$. In each
remaining slot the column occurs quadratically, with
summed second moment $\Lambda^2$. Expand by
Cauchy--Binet on the two sides of
$\left(\begin{smallmatrix}0&N^t\\N&B_w\end{smallmatrix}\right)$
using the first $m$ rows and columns and $l$ further
ones. Only equal row and column sets survive, each
giving $l!$ times the corresponding product of diagonal
entries of $\Lambda^2$. The factorial cancels the
remaining $1/l!$. This gives precisely the terms with
$l$ lower indices left after expanding the identity in
$B(x,w)$, of determinant degree $l-m$ in $w$.

Insert \eqref{e:gaussian-groups} and
\eqref{e:gaussian-polarization} in \eqref{e:gaussian-curvature}.
For fixed $s$ use $\sqrt{s_j}\le\sqrt s$ and the
multinomial formula. The bound becomes
\[
       \sum_{s\ge m}
           \frac{(Ct\sqrt{ms}\sum_j D_j\alpha_j)^s}{s!}.
\]
This proves \eqref{e:gaussian-tube} by geometric summation
when $t\sum_j D_j\alpha_j$ is sufficiently small. Otherwise
the estimate is trivial with a larger constant. Take good
levels tending to zero and use persistence at each regular
zero as in Proposition~\ref{p:tube}.
\end{proof}

\subsection{Volume lost to all last words}

At a Gaussian centre a change of ordinary norm $h$ in
the four physical functions costs at most $O_\tau(h^2)$
in terminal volume, even when the last word is allowed
to depend on the position and on the change.

\begin{theorem}\label{t:lastvolume}
Let $\bar v$ be any interior input of Section~\ref{s:thin}.
Use \eqref{e:fourier-moduli} on all eight functions with
the base normalizations of that section.
Take $X$ independent real uniforms
on $[-1,1]$, or independent standard Gaussians conditioned
on $\|WX\|_{M,R}\le C_0'$ for a sufficiently large constant.
For sufficiently small $\tau>0$ almost every centre
$v^\circ=\bar v+\tau WX$ has the following property for
every $0<\eta<1$. In the entire ordinary ball of radius
\begin{equation}\label{e:terminal-radius}
 \sigma=c\tau
 \begin{cases}
       \eta^{3/2}, &\text{uniform coefficients},\\
       \eta^{1/2}, &\text{Gaussian coefficients},
 \end{cases}
\end{equation}
each datum loses less than a fraction $\eta$ of each box
to all finite last words together on the retained set.
The four physical inputs and the resulting vacuum data
have exact radius $R$ throughout the ball. For either
law the same conclusions hold for every input $v$ of
Section~\ref{s:thin} satisfying, for any fixed $B\ge1$,
\begin{equation}\label{e:terminal-moduli}
             \delta_B(v,v^\circ)<\tau^2\exp(-C_B/\eta).
\end{equation}
\end{theorem}
\begin{proof}
The Gaussian conditioning can be taken to have probability
at least $1/2$. Indeed in a dyadic band of scale $D$ the
window bounds \eqref{e:windows} and \eqref{e:power-dual}
use $O(b)$ groups of at most $CD^3/b$ coordinates,
$b=D^{1/(2S)}$ or $b=b_D$. Each squared window norm of
$WX$ there is bounded by $CbD^{-3}$ times a sum of squares
of that many Gaussians. The means are bounded and the
variances of the majorants sum over groups and dyadic
bands by $\sum_D b^2/D^3<\infty$. Each window meets only
boundedly many bands. Hence the norm is almost surely
finite before conditioning.

If the loss is at least $\eta$, choose a finite collection
$\mathcal C$ as above containing density points of relative
volume at least $\eta/2$. The stratification is countable
by integer lower bounds, finite words and a countable dense
choice of rotations. Take $N=\lfloor c_1\eta(L/m)^3\rfloor$
independent uniform positions in that box. The probability
that all are in this collection and sufficiently separated
is at least $(\eta/4)^N$, by bounding the total forbidden
volume after each choice. Thus
$M=N\binom{m+3}{3}\ge c_2\eta L^3$, with $c_1,c_2$ independent
of $\eta,\mathcal C$ by Proposition~\ref{p:lastrank}.
Fix the separated positions for the moment.

\smallskip
\noindent\emph{Gevrey order.}
Take $A=L^{1/S}$, $L_0=L^{3/5}$ and $L_1=C_L L$ with
$a C_L^{1/S}>500$, $a<1$ in \eqref{e:weight}.
Grid the original coefficients through $L_0$ at step
$e^{-300A}$ and put the rest zero at each grid point.
The logarithm of the number of points is
$O_r(A(1+L_0^3))=o(L^3)$. Through $L_1$ use weights
\[
 r_n=\begin{cases}
       A_0=\lceil A\rceil,& n\le L_0,\\
       \min(A_0,\lceil n^{1/S}\rceil),& n>L_0.
     \end{cases}
\]
The increments about the grid point are $\le e^{-c r_n}$
and the omitted tail is below $e^{-450A}$. By
Lemma~\ref{l:last-reading} the grid point is inside the
holomorphic neighbourhood. Multiply the increments by
$\zeta^{r_n}$ and use Cauchy estimates on $|\zeta|=e^{c/2}$.
The Taylor polynomial through weighted degree $C_0 A_0$
has error $<e^{-200A}$ including two derivatives for
$C_0$ large, taking the estimates first on a further
$e^{-2(1+c)A}$ input ball.

At the projected true input the resulting simultaneous
polynomial has size below $e^{-190A}$, a right inverse
for its differential through $L$ of norm $e^{o(A)}$
by Proposition~\ref{p:lastrank}, and Hessian $e^{o(A)}$
within $e^{-10A}$. Contraction using that right inverse
gives a regular common zero by changing only coordinates
through $L$ by less than $e^{-150A}$. The low grid errors
are variables in this argument.

\smallskip
\noindent\emph{The second weight.}
Take $A=(\log(R\omega L))^p$, $B=(\log(R\omega L))^{p-1}$,
$L_0=L^{3/5}$, $L_1=2L$ and grid step $e^{-4A}$.
The total increment is $\le e^{-c_p A}$ and the tail
above $2L$ at most $e^{-A-20B}$ by \eqref{e:power-dual}
and $p\log2>20$. Here $Q^9/A\to\infty$ and the logarithms
of the analytic and inverse costs are $o(B)$. Ordinary
Taylor truncation to a fixed degree depending on $p$
has error $<e^{-3A}$ including two derivatives, using
$|\zeta|=e^{c_p A/2}$ on the increment before differentiating.
The projected polynomial has size below $e^{-A-18B}$
and the same contraction gives a regular zero within
$e^{-A-15B}$ through $L$. All weights may be one.
In both cases the final change divided by $\tau W_n$
tends uniformly to zero. Each grid point and sample
requires only one polynomial by agreement of germs.

\smallskip
\noindent\emph{Allowing all perturbations.}
In all coordinates through $L_1$ substitute
$\bar v_i+\tau W_i z_i$, preserving the degree bounds.
Group the positive frequencies in
$2^{-j-1}L_1<n\le2^{-j}L_1$, $j\ge0$, lowering the
weights to the minimum on each group. Use
$\alpha_j=2^{-5j/4}$, taking the constant modes
separately with multiplier one. The ratios $D_j$ of
Proposition~\ref{p:euclidean-tube} are at most
$C 2^{j/S}$ in the Gevrey case and bounded for the
second weight. Hence $\sum D_j\alpha_j\le C$. By
\eqref{e:band-ordinary} the regular zero just found
satisfies
\[
        |\Lambda^{-1}(z-X)|^2
           \le C(\sigma/\tau)^2 L_1^3\sum_{j\ge0}2^{-j/2}
           \le C'(\sigma/\tau)^2 M/\eta ,
\]
including the negligible final change for large $L$.
For the cube use $|z-X|\le|\Lambda^{-1}(z-X)|$ and
$\sum_i a_i\le CL^3$ by the same dyadic count. Thus
$e_M(a)^{1/M}\le C L^3/M\le C'/\eta$. Combining
\eqref{e:weighted-cubes} or \eqref{e:gaussian-tube}
with \eqref{e:terminal-radius}
gives probability at most $e^{-2M}$ before conditioning
by fixing $c$ sufficiently small, independently of
$\eta,\mathcal C$. After conditioning and summing over
the $e^{o(M)}$ grids this is at most $e^{-M}$.

\smallskip
\noindent\emph{Only the Fourier moduli.}
For \eqref{e:terminal-moduli} put $\rho=\tau^2 e^{-C_B/\eta}$.
There are arbitrarily large cutoffs $D$ for which the sum
in \eqref{e:fourier-moduli} is below $\rho D^3$. Choose
integer $L$ with $L_1\le D$ and $D-L_1=O(1)$. Up to $L_1$
discard the constant modes and the coordinates where the
summand is one, $p_0\le C\rho L^3+O(1)$ coordinates in all.
Choose a sign for each remaining coefficient and round
the rescalings with mesh $L^{-1}$ within their interval.
Write $T$ for this diagonal change, taking identity on
discarded entries. The number of choices including the
discarded set is $\le\exp(C L^3+O_B(L^2\log L))$,
since there are only $O(L^2)$ distinct radii.

In the polynomial substitute $T(\bar v+\tau W z)$.
This preserves all degrees and regularity. The same
regular zero in the original coordinates now satisfies
\[
         |\pi(z-X)|^2\le C B^2\tau^{-2}\rho L^3 .
\]
Indeed rounding costs $O(L)$ in the squared sum before
division by $\tau^2$, by \eqref{e:band-ordinary} for
$v^\circ$, and the final correction is negligible.
Here $q=M-p_0\ge M/2$. By \eqref{e:discarded-tube} the
probability for each choice is at most
\[
          (C/\eta)^M
          \big(C B\sqrt{\rho/\eta}/\tau\big)^q .
\]
As $M\ge c_2\eta L^3$, increasing $C_B$ again gives
$e^{-M}$ after summing over all choices and grids and
conditioning.

This last event is measurable in the positions and $X$.
At a given grid point the finite time reading with strict
margins exists on an open set of positions with locally
continuous coefficients. Existence of the regular zero
is a semialgebraic condition on those coefficients and
$X$. Fubini bounds the probability of a successful fraction
at least $(\eta/4)^N$ by $e^{-M}(4/\eta)^N$, summable
as $N=o(M)$. Any counterexample for such a centre
would give a fixed finite collection and hence such
events for arbitrarily large $L$. This deals with inputs
chosen after the centre. Take dyadic budgets and positive
integer $B$, decreasing $c$ and increasing $C_B$ to
obtain all $\eta,B$.
Finally in each physical component a proportion bounded
below of each
large dyadic band has $|v_i^\circ|\ge\tau W_i/2$
almost surely by independence before conditioning and
summable variances of the proportions. The reverse triangle
inequality in \eqref{e:band-ordinary} retains the square
sum lower bound throughout the ball for $c$ small.
Under \eqref{e:terminal-moduli} use a dyadic band in
$[D/4,D]$ along the selected subsequence. Reducing a
significant coefficient below $\tau W_i/(4B)$ costs at
least $(\tau/(4B))^2$ in the sum, so a fixed fraction
survives. Increasing $R$ makes the new weights uniformly
negligible on these bands. Apply the affine
inverse of the chart to conclude.
\end{proof}

The physical ball also has a dense $G_\delta$ of reference
data $w_0$ at which the terminal loss tends to zero as
$\delta_B(w,w_0)\to0$ for any fixed $B$, with one choice
of auxiliary functions per reference. At stage $k\ge2$
use budget $1/k$ and $B=k$. Near a successful centre
choose a product of a physical open ball and a closed
auxiliary ball of positive radius and diameter $<2^{-k}$.
For any $v_0$ in this product,
\[
  \delta_k(v,v^\circ)\le 2\delta_k(v,v_0)
                           +C k^2\|v_0-v^\circ\|_{M,R}^2
\]
by \eqref{e:band-ordinary} at each cutoff. Shrink the
product to put the second term below half the threshold
in \eqref{e:terminal-moduli}. Thus with the auxiliary
functions of $v_0$ fixed, the budget holds whenever
$\delta_k(w,w_0)$ is sufficiently small. In each parent
product take a maximal family of these products with
disjoint physical balls. Their physical union is dense,
since the theorem allows arbitrary $\bar v$ and arbitrarily
small $\tau$. Repeat inside each. Every point of the
intersection of the open dense unions determines nested
auxiliary balls with one common point by completeness.
Use $\delta_k\le\delta_B$ for $k\ge B$ to conclude.
\section{Local coordinates along a complete history}\label{s:regularcontact}

There are two questions of local symmetry for ordinary
Gevrey perturbations. On a prescribed compact part of a
regular solution a finite number of variations suffice.
Far along the tubes we can instead use the first nonzero
coefficient of a polynomial in the metric.

\subsection{Regular regions}

Write $D$ for the determinant of the differentials in
\eqref{e:spectral-intrinsic} on a regular strip. There is
a second choice of coordinates which also works where the
four gradients become dependent. For each of the four
real entries $\mathcal Q_i$ use its squared gradient
\[
               L_i=\g^{-1}(\dd\mathcal Q_i,\dd\mathcal Q_i).
\]
Given finitely many compact strips with interior margins,
in any smaller open set of inputs there is a subball on
which everywhere on these strips
\begin{equation}\label{e:regular-contact}
 \begin{split}
 \operatorname{rank}\dd\mathcal Q&\ge2,\qquad
                   \operatorname{rank}\dd(\mathcal Q,L)=4,\\
 \max_{0\le j\le4}|\partial_1^jD|&\ge c,\qquad
          \Vol_t\{|D|\le s\}\le C s\quad(0<s<1).
 \end{split}
\end{equation}
In particular four of the eight scalars suffice near
each point. We give the argument also for the singular
algebraic types of the curvature.

\smallskip
\noindent\emph{The free gradients.}
Use an orthonormal frame adapted to the slice, its first
spatial direction parallel to $\partial_1$. In the jets
\eqref{e:regular_jet} freeze variables below weight $r+2$.
The variations of the $r$th derivative of $W=E+iB$
include the principal waves
\begin{equation}\label{e:weyl-directions}
 \begin{gathered}
 c\,\zeta\zeta^t\otimes K^{\otimes r},\qquad
             c\in\mathbb C,\qquad K=(1,\pm n),\\
 n=(z+\bar z,-i(z-\bar z),1-z\bar z)/(1+|z|^2),\\
 \zeta=(1-z^2,i(1+z^2),-2z)/(1+|z|^2).
 \end{gathered}
\end{equation}
Use the spatial sign giving this choice of handedness.
Indeed take the Cauchy jets of a transverse trace free
spatial matrix times $(K\cdot x)^{r+2}/(r+2)!$ in
inertial coordinates at the point. They obey the frozen
constraints \eqref{e:polarizations}. The principal electric
curvature is a nonzero multiple of that matrix and the
magnetic part is obtained by $n\times$ on one index.
The two real polarizations thus give the displayed line.
At $r=0$ these span the complex trace free symmetric
matrices, since the quadratic products of entries of
$(1+|z|^2)\zeta$ span $1,z,\ldots,z^4$.

Put $A=\dd\mathcal Q$. For the two complex traces the
variations at $r=1$ give complex multiples of
\[
              (2P,3Q)\otimes K,\qquad
             P=\zeta^t W\zeta,\quad Q=\zeta^t W^2\zeta .
\]
View $P,Q$ as binary quartics after removing their
common denominator and homogenizing. Provided they
have no common factor of degree at least three, $A$
can vary arbitrarily at fixed $W$. Indeed multiplication
by the four covector components gives the span obtained
by multiplying by $1,z,\bar z,z\bar z$. Dependence would
give a linear relation between the quartics with linear
form coefficients, by separating powers of $\bar z$.
The same span is obtained on every open set of directions.
At $r=2$ this proves that $\nabla_v A$ can vary arbitrarily
at fixed $A,W$ for every nonzero $v$, since each mode
only gains a factor $K(v)$.

To locate the exceptional quartics, a common root means
$W\zeta$ is null and orthogonal to $\zeta$, hence
$W\zeta=\lambda\zeta$. Two such lines have nonzero
pairing, so by symmetry their eigenvalues agree and their
span is nondegenerate. With a single such line and
$\lambda\ne0$, $P$ has multiplicity exactly two there.
Indeed along the null conic its second derivative is
$2\zeta'{}^t(W-\lambda I)\zeta'$, nonzero since $W$
acts by $-2\lambda$ on $\zeta^\perp/\mathbb C\zeta$.
Thus the only cases still to treat are
\[
 W=\lambda(I-3uu^t),\quad u^tu=1,\quad\lambda\ne0,
                   \qquad\text{or}\qquad W^3=0 .
\]
For a zero eigenvalue on a null line the quotient action
is zero, giving the second case.

These cases have real codimension at least four.
The first family is connected of real dimension six,
as is seen by writing $u$ in real and imaginary parts.
When $W^2=0$ its image is totally isotropic, so the
rank is at most one and the codimension at least six.
The remaining nilpotents are regular zeros of the two
complex traces since $W,W^2$ are independent. There
$\det A=0$ costs at least one additional condition.
Indeed $P,Q$ are independent, so near two directions
with distinct ratios take two polarizations each and
perturb the four directions to make the covectors
independent. The four real trace amplitudes remain
independent, giving an invertible $A$ by summation.

\smallskip
\noindent\emph{Eight measurements.}
We show that the exceptions to the rank assertions of
\eqref{e:regular-contact} have codimension at least five.
For unrestricted $A$ the stratum of rank $r$ has
codimension $(4-r)^2$. At rank three or two fix a line
$v$ in its kernel. The equations
\[
         \dd L_i(v)=
             2\g^{-1}\big(\dd\mathcal Q_i,
                         \nabla_v\dd\mathcal Q_i\big)=0
\]
cost one independent condition per nonzero row of $A$.
At rank three all four rows are nonzero except on a set
already of codimension at least four. At rank two there
are at least two nonzero rows and choosing the line
costs at most one dimension. For $W=\lambda(I-3uu^t)$
the first complex trace alone has arbitrary complex
gradient by \eqref{e:weyl-directions}. The other gradient
is its complex multiple. Except in codimension at least
five the first two real gradients of this trace are
independent. They again give two conditions, since their
derivatives along $v$ vary freely. This proves the rank
assertions.

\smallskip
\noindent\emph{Zeros of the determinant.}
We show outside codimension at least five that some
$\partial_1^jD$ with $j\le4$ is nonzero and every zero
of $D$ critical on a spatial slice has nonsingular spatial
Hessian. At rank three with free gradients the leading
variation of the spatial derivative of order $l\ge1$
of $D$ is a multiple of $n^{\otimes l}$. Its coefficient
pairs the trace amplitude with the left null vector of
$A$ and includes $K(v)$ for the kernel direction $v$.
This is nonzero for suitable polarization on an open
set. Thus at weight $l+3$ the spatial tensor varies
freely. Vanishing through four derivatives in direction
one costs four additional conditions. A zero spatial
gradient and singular Hessian also cost at least four.

At rank two with free gradients the quadratic term of
$D$ is a nonzero constant times the determinant of
$\partial_h A$ from the kernel to the cokernel, with
$h$ a spatial increment. A principal wave adds there
a matrix
\[
                     (n\cdot h)\, a\otimes K|_{\ker A}
\]
for $a$ the projected trace amplitude. Take three waves
with independent $n$ having nonzero first components
and with each of the two lists of three factors in the
outer products pairwise independent. Such choices are
open dense by the spans on every open set. In the three
coordinates $n\cdot h$ the determinant of their sum
has zero diagonal and three nonzero mixed coefficients,
hence nonsingular Hessian. The first two waves alone
give a nonzero $\partial_1^2$ coefficient. Thus either
failure costs a further condition.

For the family with a double eigenspace it suffices
by connectedness and analyticity to exhibit one jet
with both tests nonzero. Take $W=\diag(1,1,-2)$ and
write $u_0,a,b$ for increments of $W_{33}$,
$(W_{11}-W_{22})/2,W_{12}$. Their complex gradients
are arbitrary together, since the three numerator
polynomials span $1,z^2,z^4$, giving twelve independent
products with $1,z,\bar z,z\bar z$. In orthonormal
coordinates $(t,x,y,z)$ take their linear parts to be
\[
                     u_0=t+i z,\qquad a=x+i y,\qquad b=z+y .
\]
The first trace has linear part $-6u_0$. The second
plus $3/2$ times the first has zero linear part and
quadratic part $9(a^2+b^2)-9u_0^2/4$ by expansion.
Thus the determinant has quadratic term
$\pm11664(x^2-yz)$ in this frame. These tests at rank
two use only the first curvature derivatives, since
both deficient rows annihilate the first variation of
the traces. Changes of frame and of the volume factor
in $D$ preserve nonvanishing.

\smallskip
\noindent\emph{Transfer to regular strips.}
The exceptional jets are covered by smooth pieces of
codimension at least five. Indeed the rank strata and the
incidence conditions with a kernel line are semialgebraic
in orthonormal variables, and the nonzero polynomial
tests on their free fibres have zero sets of positive
codimension. Use the single point argument of
Proposition~\ref{p:regular_rank} through weight seven.
Here one can stop at the smooth inverse and approximate
each direction by Fourier sums in a sufficiently high
fixed order. This uses no Gevrey estimate. Compactness
of the strips gives a finite set of Fourier variations
of the eight inputs giving surjectivity.
The preimages of the exceptional pieces in the product
of the parameter box and spacetime have null projections
to the parameter box. Fix a successful auxiliary marking
and an open physical subball by continuity.

At a regular spatial zero integrate in one direction.
Near a spatial critical zero use the Morse lemma with
time as parameter. Two squares in its normal form have
the same sign, so polar integration in those two variables
gives a bound $Cs$ uniformly in the critical value.
A finite cover proves \eqref{e:regular-contact} with
uniform bounds on a smaller subball.

We may include both sides of the entire initial surface
and the short passage to the regular surface in this choice.
On a dense $G_\delta$ the two rank assertions hold at
every point of the maximal development, and $D$ has a
nonzero jet through order two there. Indeed take the
countable strips of Section~\ref{s:countable}. In the
product of the physical space and smooth auxiliary markings
the successful tests on each compact strip, together
with the exterior of the closure of its domain, give an
open dense set. Project its intersection with each auxiliary
basic open set to the physical space. These projections
are open dense and the auxiliary space is second countable
and Baire. Thus one marking works on every strip for each
datum of the residual intersection.

The same conclusions hold almost surely for both laws
of Theorem~\ref{t:lastvolume}. Locally condition on all
but the finitely many Fourier coordinates used for the
submersion. They have a joint density before the norm
restriction. Countably many neighbourhoods suffice in the
smooth topology, and conditioning on an event of positive
probability preserves the null exceptions. For analytic
data one point with $D\ne0$ already gives the almost
everywhere assertion by analytic continuation.

\subsection{One set of approaching data for every reference}
\label{s:ordinary-approaches}

For $S>1$ there is also a qualitative exclusion of
\emph{every} last word on the retained set for generic
data. Here we can use Theorem~\ref{t:joint}. We verify
the tube hypotheses and the rank in the four functions.

\smallskip
\noindent\emph{The tube on a final line.}
Fix a retained position with last word $w$. On every
sufficiently late interval $t_P\le t\le t_{2P}$ all the
spatial factors in the principal rows are $O(e^{-ct})$
on disks of radius $e^{-C L_{2P}}$, with $c>0$ depending
on the final line. Indeed all pair rates and both
remaining speeds are strictly negative, and the growing
self twist has the bound $O(e^{-P^5+CP^2})$ proved at
the end of Section~\ref{s:real-dichotomy}. The fixed
rows of $S_w g_P$ at zero and their inverses stay bounded
on smaller disks by \eqref{e:real-jet} and the preceding
fixed divisions. This gives the stated exponential
bound also for the cross curls.

In \eqref{e:inactive-sum} we may therefore use exponent
$ct$ and no active terms. The optical speeds, scaled
brackets and lapse gradients are $O(e^{-c't})$ in the
orthonormal rows of Section~\ref{s:finiteinterval}.
The frame change to the original Fermi frame costs
$e^{o(t)}$ through each fixed positive number of spatial
derivatives. Indeed for the truncation it is orthogonal
on the real box and bounded by $e^{Ct}$ on the complex
disk. As at the end of that section a polynomial shrink
bounds its modulus by a constant. All finer changes in
the original frame are summable with error $O(e^{-P^{80}})$
by \eqref{e:narrow-cost}. The derivative of the rotation
in the bracket is multiplied by an optical speed. Thus
on the real box we have, through each fixed number of
ordinary spatial derivatives,
\[
        |D|+|B|+|A|=O(e^{-c''t}),\qquad |k|\le e^{o(t)}
\]
in the notation of \eqref{e:fields} and \eqref{e:B}.
Now \eqref{e:R} gives exponential convergence of $k$
at the centre, and the limiting eigenvalues are the
three final velocities. After a constant change of time
unit this gives \eqref{e:tube} to any fixed order.

Indeed every fixed optical ball stays inside the box
and the variation of $k$ across it is exponentially
small. For embeddedness first work on a ball of ten
times the required radius. The radial equation
\eqref{e:radial-time} gives a local inverse with optical
norm at most two. If two images coincide, lift the first
radial segment backwards from the second preimage.
It ends over the centre, which has no other preimage.
A nonzero $z$ returning there would give a periodic
trajectory of $z^iD_i$ in time one, whereas its velocity
changes by $o(1)$ times its initial magnitude since
$\|\partial_s D\|=o(1)$. Uniqueness of lifting now
gives injectivity.

There is a compact base graph as in Section~\ref{s:graphs}.
Extend the time independent positive density to the
initial collar. On the first interval interpolate the
height from the collar to $T_b$ using
$\int_0^t M(\tau)\,\dd\tau$ as variable, where $M$ is
the integrable upper bound on speeds in
\eqref{e:transverse-physical} with a margin. A cutoff
of sufficiently large fixed width gives optical slope
below $1/2$. On later intervals add successive heights
$O(P^2)$ with cutoffs equal to one on half the radius
$e^{-P^{0.7}}$ and supported within that radius of
the retained point. These lie on the preceding plateaux,
and the slopes are $O(P^2 e^{P^{0.7}-P^{0.8}})$.
Stop at the desired late base. This gives the horizontal
ball, with a regular extension past the graph, and
leaves a patch of the initial collar for
\eqref{e:regular-contact}. The construction applies after
any finite reuse of initial windows.

\smallskip
\noindent\emph{The physical directions.}
Take a product of balls with the initial collar test
and fix the auxiliary functions. Use $(H^q)^4$ for
the physical functions with $q$ sufficiently large.
The finite time maps to the tube base are continuously
differentiable into the orders used in
Proposition~\ref{p:secants}, by \eqref{e:marking}
and finite time stability. Here the chart inverse
estimates at higher Sobolev orders follow by differentiating
the translated equations of Proposition~\ref{p:chart}
at a smooth input. A fixed reserve of orders as in
Section~\ref{s:lift} suffices. The initial lapse may
vary with the data, since the change of harmonic time
in a fixed development still solves \eqref{e:clock-wave}.

Consequently the slow subspace in the four functions
and the three position variables has the secant property
of Theorem~\ref{t:joint}, by the proof following its
statement. Its codimension is at least four. Indeed the
patch on the collar has no Killing germs. The localized
variations of Section~\ref{s:lift} can thus be returned
to the regular surface and approximated there by smooth
constraint tangents, retaining independence modulo slow
variations. By \eqref{e:marking} the eight inputs realize
these directions. The four auxiliary ones vary the
slice and labels in a fixed spacetime. Each such change
is slow after one compensating displacement by
Section~\ref{s:joint}. Hence the four physical functions
and position alone give the same rank.

Apply the single position proof of Theorem~\ref{t:generic}.
We obtain a countable cover of the exceptional inputs
by closed sets of the form \eqref{e:param-graph} in
$(H^q)^4$. Take the union over a countable choice of
auxiliary markings dense in their ball in the base
topology. Put
\begin{equation}\label{e:ordinary-approaches}
  \mathcal G=\{\cD(w): w\text{ in the physical ball
                         outside this union}\}.
\end{equation}
The relative high Sobolev and $X$ topologies agree
by the uniform higher bounds and the affine inverse.
Each closed exception has empty interior in the
derivative norm, by tilting the testing space of
\eqref{e:thin} into a finite Fourier block. Baire in
that norm gives density in both topologies. The same
tilt gives null sections for laws with conditional
densities on those blocks. For a full support Gaussian
use the tilt into covariance eigenvectors as in
Section~\ref{s:generic}. This proves the assertions
about $\mathcal G$ in Theorem~\ref{t:ordinary-balls}.
On $\mathcal G$ every retained position is nonterminal
for each of the chosen markings. The argument below
extends this to every marking in the product.

\subsection{An arbitrary number of conditions at one position}

A last passage in the retained set gives more information
than convergence in fixed optical balls. On a much larger
coordinate box the brackets decay with all their ordinary
derivatives. In these derivatives a polynomial twist of
degree $j$ retains its full growth rate $2p$, however
large $j$ is.

\begin{proposition}\label{p:flat-avoidance}
For $S>1$ prescribe countably many maps $F_i$ from compact
subsets of finite dimensional Euclidean spaces to smooth
quadruples, Lipschitz in every finite Sobolev norm. On a
dense $G_\delta$ of $w$ in the ball, in both topologies of
Theorem~\ref{t:ordinary-balls}, the following holds for all
$w+F_i(y)$ in the ball simultaneously. Every retained
position is nonterminal for every auxiliary marking
in the product of Section~\ref{s:ordinary-approaches}. In particular
all such data can serve as approaching data in part 5 of
that theorem. The assertion holds almost surely also for
any Gaussian law of full support on smooth quadruples
and for any law there with the indicated conditional
densities, restricting to the ball.
\end{proposition}

The choices include all trigonometric polynomial changes,
with the frequencies and coefficients chosen after $w$.

\begin{proof}
Fix a derivative order $J$. We find exactly
$n_J=\binom{J+3}{3}$ independent linear conditions through
this order at one terminal position, allowing the Sobolev order
to depend on $J$ and the limiting velocities. Work near
the candidate's limit $K_*$ with positive eigenvalue $p$.
Use constant rotations and a common late base with time
reset to zero. Write $x$ for the original spatial
coordinates translated to put each position at zero.

\smallskip
\noindent\emph{Shrinking coordinate balls.}
For some $a>0$ with $10a<\min(p,\lambda_{\min}(\cG(K_*)))$
use balls $|x|\le R e^{-at}$ on which
\begin{equation}\label{e:flat-tube}
 \begin{aligned}
   |\partial_x^j(D,B,s,\partial_t k)|&\le C_j e^{-4at},
                  &|\partial_x^j k|&\le C_j,\\
        \|D\|&< aR e^{-at},
                  &|k-K_*|&\le\epsilon .
 \end{aligned}
\end{equation}
These bounds are available for any required finite list
of orders by the preceding tube proof. Choose $a$ small
before the orders, then the base sufficiently late. Indeed
these balls fit inside the boxes of radius $e^{-P^{0.7}}$
while containing the remaining causal travel with a margin.
The bound on the derivatives of $k$ follows by integration
on nested balls.

They are available uniformly also when resetting at any
later time $T$ on this solution, using the radial coordinates
$z$ of $I_T$ as new time independent labels. Now take $R$
sufficiently large and fixed. The map $I_T$ has positive
order derivatives $O_j(e^{-4aT})$ by its flow equation.
Hence the images of $|z|\le R e^{-at}$ fit in the original
balls at $T+t$, and the estimates for $W$ persist. In
these labels $D(0)$ tends to $I$ in all fixed orders by
\eqref{e:radial-time}. Use $D'=-\cG(k)D$, first without
derivatives and then successively with them, to obtain
\eqref{e:flat-tube} for the new speeds. Thus on every
fixed time interval the reset coefficients converge to
the constant Kasner evolution.

\smallskip
\noindent\emph{A bound for secants.}
Take either differences at common centred labels or a
linearization and put
\[
 Y=(\Delta W,e^{2at}\Delta D),\qquad
       b=\|Y(0)\|_{H^{m+3}(B_R)},\qquad \omega=2p-a/2 .
\]
For $m$ sufficiently large we claim
\begin{equation}\label{e:flat-secants}
 \sup_{t\ge0} e^{-\omega t}
          \sum_{j=0}^J |\partial_x^j\Delta B(t,0)|\le C b .
\end{equation}
For linearizations assume finiteness of this supremum.
Constants may be taken uniform on the late resets just
described.

First, $|\partial_x^{m+1}Y(t,0)|\le C_m e^{C_0t}b$,
with $C_0$ independent of $m$. Use the symmetric system
\eqref{e:sym} and the speed equation on the shrinking
balls. The boundary contributes with the good sign.
The two off-diagonal terms coupling speeds and fields
are $O(e^{-2at})$ with fixed derivatives by
\eqref{e:flat-tube}. At order $j$ the commutators with
the principal coefficients cost $C_j e^{-4at}$ on the
top terms. The other top coefficients are bounded
independently of $j$. Differentiated zeroth order
coefficients use only lower rows at bounded cost.
Induction in $j$ therefore adds at most a polynomial in
$t$ to a common exponential. Two orders of embedding
cost a further $C_R e^{3at/2}$, giving the assertion.

Take $m>J+C_0/a+2$. At the centre form the vector of rows
\[
        Z_j=\delta^j e^{-a(j-J)_+t}\partial_x^jY,
                               \qquad 0\le j\le m .
\]
Its constant matrix is block diagonal with copies of
\[
       (\cL_{K_*}\oplus(2aI-\cG(K_*)))-a(j-J)_+I
\]
on row $j$, with the speed block repeated by columns.
For sufficiently late $t$ the error in the equation is
bounded by $\epsilon' |Z|+C_m b e^{-at}$ with $\epsilon'$
arbitrarily small. Indeed lower rows enter with a factor
$\delta$, chosen small. The next higher row costs at
most $C\delta^{-1} e^{-3at}$, and on the last row use
the preceding exponential estimate. The diagonal errors
tend to zero up to $O(\epsilon)$, with $\epsilon$ as
small as needed by shrinking the velocity neighbourhood.

By \eqref{e:reaction} the only spectrum above $\omega$
is $2p$ in rows through $J$, with upper projection
depending only on the bracket entries. This gives
\eqref{e:flat-secants} by the two directions of integration
in \eqref{e:two-bound}. In detail, on a finite interval
ending at $T'$ the backward boundary costs at most
$C e^{-\omega T'}|\Pi_+Z(T')|$, uniformly bounded by
hypothesis for a linearization and by \eqref{e:flat-tube}
for differences. Absorb $\epsilon'$ and obtain finiteness
of the weighted supremum of the whole vector. The upper
boundary term then vanishes at each fixed time as
$T'\to\infty$ by the strict gap. Integrating again gives
the bound by $C b$.

\smallskip
\noindent\emph{Rank and return to the initial surface.}
The variations with finite supremum in
\eqref{e:flat-secants} form a closed linear space and
contain the limits of normalized secants as in
Theorem~\ref{t:joint}. Its codimension is at most $n_J$.
Indeed retain the top derivative input
$\partial^{m+1}_xY$ of the actual linearized solution as
known forcing. With the lower projection fixed at a late
base, the forward and backward integral equations for
the finite vector are a contraction in the weighted
supremum norm by the same smallness of $\epsilon'$.
Finiteness is equivalent to agreement with this solution
in the upper projection at the base, by uniqueness for
the forced equation. There is one upper entry for each
symmetric derivative through $J$.

Changes of position belong to this space by
\eqref{e:flat-tube}. So do changes of marking.
Indeed for \eqref{e:clock-wave} the same coordinate
energies grow at most polynomially, since the limiting
reaction in these two blocks is nonpositive and
$\cG(k)>0$. Thus any fixed number of derivatives at the
centre cost $O(e^{2at})$. The first equation then gives
bounded derivatives of $P_0$ by integration and the second
gives exponential decay of $Q$, differentiating in
increasing order. Equation~\eqref{e:rotate-gauge} and
the shift equation in Section~\ref{s:joint} give bounded
rotation and label variations through the required
orders. The time displacement costs $O(1+t)$. The
bracket variations therefore satisfy the claimed
condition.

For the opposite bound take the late resets and extend
\eqref{e:poly-T} in direction as well as degree. Near
$\xi=e_3$ take a symmetric matrix $T$ satisfying
\[
  T\xi=0,\qquad \tr T=K_*:T=0,\qquad T_{12}=1.
\]
These equations are invertible at $e_3$ since
$(K_*)_{11}\ne(K_*)_{22}$. Vary the velocity by
$T(\xi\cdot z)^{j+1}/(j+1)!$ for $0\le j\le J$ and use
the local constraint correction of Section~\ref{s:joint}.
In the constant limit, with $G_i=\cG(K_*)_{ii}$,
\[
 \lim_{t\to\infty}e^{-2pt}\partial_z^j\delta B_{11}(t,0)
          =\xi^{\otimes j}
       \left(\frac{\xi_3 T_{12}}{2p+G_3}
                        -\frac{\xi_2 T_{13}}{2p+G_2}\right).
\]
Indeed in \eqref{e:poly-response} ordinary derivatives
remove the optical decay of the slots. The factor is
nonzero near $e_3$ and the pure powers span every
symmetric order there. Choose a basis at each order.
In any combination use the highest degree present.
A slow unit combination for arbitrarily late resets would
pass to a slow combination on the model by
\eqref{e:flat-secants} and fixed time convergence, which
is impossible. Finiteness of the supremum is preserved
under each fixed smooth change to the reset labels.
Returning the directions by Section~\ref{s:lift} and
\eqref{e:marking} now gives, in the four functions,
\begin{equation}\label{e:flat-rank}
 \operatorname{codim}\left\{\dot w:\sup_{t\ge0}e^{-\omega t}
        \sum_{j=0}^J|\partial_x^j\delta B(t,0)|<\infty\right\}
                                  =\binom{J+3}{3}.
\end{equation}

Use countably many neighbourhoods with the chosen
bounds, taking a sufficiently high finite Sobolev order
$q$ in each. The projection argument of
Section~\ref{s:generic} gives closed exceptional sets
$F$ in $(H^q)^4$ with exponent at least $n_J-3$ in
\eqref{e:thin}, allowing three position variables.
For a prescribed map on a compact subset $A$ of
$\mathbb R^d$ take $n_J>d+3$. The set $F-F_i(A)$ is
closed. Cover the image by $O(\rho^{-d})$ balls of
radius $\rho$. The same estimate for the new exception
has exponent at least $n_J-3-d>0$, also on slightly tilted
testing spaces. The category and density arguments after
\eqref{e:ordinary-approaches} apply, since a Gaussian of
full support on smooth quadruples gives one of full
support in every such finite order.

\smallskip
\noindent\emph{Independence of the marking.}
In the countable arguments take all candidates with
the indicated tube and graph bounds, regardless of
selection by the grids. A retained last word for any
other marking gives such a candidate for every sufficiently
close marking. To see this, start on its tube with
\eqref{e:flat-tube} and take $a$ so small that $4a$
can be replaced by $20a$ in the decay and
$\min(p,\lambda_{\min}(\cG(K_*)))>40a$. The new harmonic
time is $\hat t=t+f$, with $f$ a wave small on the
fixed compact base region by continuous dependence.
Use the clock estimates above on the whole shrinking
ball. They give
\[
        \begin{gathered}
        P=1+\partial_t f,\quad Q=D f,\qquad |P-1|+|Q|<1/20,\\
        |Q|+|\partial_t P|=O(e^{-15at}).
        \end{gathered}
\]
The decay holds with fixed spatial derivatives, which
are bounded for $P$ and $O(1+t)$ for $f$. Indeed the
initial $e^{2at}$ bound leaves $e^{-18at}$ after one
optical differentiation, and integration uses nested
balls.

Write $d=\sqrt{P^2-|Q|^2}$. The new lapse is $N/d$ and
the new normals in old time have velocity
$V=-D^t Q/P$. Its derivatives are $O(e^{-35at})$.
There is a central trajectory tending to zero by
contraction of $x(t)=-\int_t^\infty V(s,x(s))\,\dd s$.
The flow to the base and its inverse have bounded
spatial derivatives. Thus a ball of new labels of
radius $R'e^{-2a\hat t}$ around this trajectory stays
in the old balls for $R'$ small. Here
$\dd\hat t/\dd t=d^2/P$ along the normals, close to one. Passing to
derivatives at fixed $\hat t$ costs only polynomials
in $1+t$ by implicit differentiation.

Boost the old frame to normal $(P n-Q_i e_i)/d$.
Its spatial rotation rate in the new flow is
$O(e^{-15at})$ with fixed derivatives, since the old
frame is Fermi and every new term uses $Q$ or a
derivative of $Q/P$ multiplying bounded scaled connection
coefficients or the identity. The correcting rotation
$O_1$ therefore has bounded spatial derivatives and
converges on the central trajectory. In old variables
the new $k$ is $O_1 k O_1^t/d$ up to $O(e^{-15at})$, and
the new speeds, scaled brackets and lapse gradients
are $O(e^{-15at})$. Indeed derivatives of the rotation
in a bracket carry an optical speed, and
$\partial_x\log N=O(1+t)$ by \eqref{e:transport}.
The same decay holds for the new time derivative of
$k$ by \eqref{e:R}. These estimates with fixed derivatives
give \eqref{e:flat-tube} with $2a$ and the rotated,
rescaled limit after a later start. The compact base
graph with a horizontal ball persists by a small change
of height in the fixed regular region. This proves the
claim and hence the assertion for every marking by
density.
\end{proof}

\subsection{A finite test on the tubes}

Consider the free mixed tensor density $\mathcal V_0$
at a point in the common interval or in the tubes of
Proposition~\ref{p:real-dichotomy}, including points within
$e^{-P^{0.7}}$ of the retained position. Write
\[
 H=rD_j\quad\text{initially},\qquad
 H=R_0+\int_{T_b}^t R(s)^{-1}\dd s\quad\text{thereafter},
                    \qquad l=1+\log H ,
\]
with $R(s)$ the current era scale. Below $\Pi$ denotes an
increasing polynomial. By \eqref{e:delay-update} and
\eqref{e:delay-depth}, $P^{0.99}\le H\le CP^2$ on late
intervals. Row matrices and inverses cost $\exp(H\Pi(l))$
and the inactive factors are below $\exp(-H/\Pi(l))$.
Indeed the sum of depths gains at least the elapsed
dimensionless time and their ratio costs a polynomial
in the era number. The same bounds hold up to a fixed
short time extension and throughout the earlier centres
for the matrix bound. The argument for the free displacement
inverse in Section~\ref{s:lastsymbol} gives
\begin{equation}\label{e:displacement-recovery}
          W=\mathcal T(\lie_W^{(1)}\mathcal V_0),\qquad
 d=\operatorname{ord}\mathcal T\le4+2\# Z=O(l^3).
\end{equation}
Here the superscript denotes density weight one. Invert
at each actual centre by the spectral projectors and
\eqref{e:row-reflection}. The active twist and gaps have
polynomial lower bounds in $H$. Linearizing separately
at each intermediate line, the product of these bounds
and all derivative costs through $O(d+1)$ orders still
costs at most $\exp(H\Pi(l))$. At the first surface use
\eqref{e:flag_det}.

Write $Z=\det\gamma,\ Y=Z\gamma$ and $I_0=\mathrm{Riem}^2$
for the spacetime contraction. A Killing field
$a\partial_t+W$ in density one satisfies
\[
 \begin{gathered}
 a\dot I_0+W I_0=0,\quad \dot W=A\,\dd a,\quad
 \dot a=\Div W,\quad A=Z\gamma^{-1},\\
 E=\gamma^{-1}(\lie_W\gamma+a\dot\gamma)=0,\qquad
 F=\lie_W^{(1)}\mathcal V+a\dot{\mathcal V}
             +\tfrac12\gamma^{-1}\lie_{A\,\dd a}\gamma=0 .
 \end{gathered}
\]
These follow by the mixed equation, subtraction of the
two traces and differentiation of the spatial equation.
Eliminate $a$ by the first equation and second derivatives
of $W$ by differentiating $E$ and adding its two cyclic
permutations with signs as in the Christoffel formula.
Differentiate these first order spatial systems through
$d$ orders and clear $Z,\det Y$ and the numerator $B_*$
of $\dot I_0$. The matrix on the spatial jet of $W$
through $d+1$ has polynomial entries in $Y,Z$ and derivatives.
For any full column minor multiply its determinant by
$B_*$ to obtain $\Delta$. The adjugate identity expresses
$\Delta W,\Delta a$ in terms of derivatives through $d+6$
of the metric Lie derivative. Indeed the eliminated
equations have exactly such errors by naturality of
$I_0$. Clearing on both sides gives the identity also
at $B_*=0$. Hence a nonzero $\partial_t^j\Delta$ forces
the value of a Killing jet through $j+d+12$ orders to
vanish. The degree, order and logarithmic coefficient
sum of these polynomials are at most $\Pi(l)$, since
the column count is $O((d+2)^3)$.

Under row scaling by $\lambda$ the leading orders of
$Z,Y$ are six and eight. The leading curvature term is
\[
 4\lambda^{-12} Z_0^{-2}
       \left(\sum_i\nu_i^2(\nu_i-\tr n)^2+
                              \sum_{i<j}\nu_i^2\nu_j^2\right)
\]
by Gauss and the normal derivative, with time derivative
$-4\tr n$ times this term. Before clearing, the leading
systems are $E^0=\gamma_0^{-1}\lie_W\gamma_0+2a^0\mathcal V_0$
and $F^0=\lie_W^{(1)}\mathcal V_0$ since $A=O(\lambda^4)$.
They recover $W$ by \eqref{e:displacement-recovery}.
In the row basis the symbols on the first derivative
matrix $U$ are $U+U^t$ and $[n,U]+(\tr U)n$, recovering
diagonal and off-diagonal entries respectively. Differentiating
recovers all columns. The left inverse and all inverse
clearing factors at leading order cost $e^{H\Pi(l)}$.
Cauchy--Binet thus gives a $\Delta$ whose lowest allowed
coefficient has modulus $\ge e^{-H\Pi_0(l)}$.

Evaluate $\Delta$ on the rows truncated at $k_0=\lceil l^A\rceil$.
Higher spatial degrees add four powers of $\lambda$ per
degree pair, preserving this coefficient. In additional
time $s$ the result is
\[
        \sum_\beta e^{(\beta\cdot\nu)s}\sum_{i=0}^{m'}b_{\beta i}s^i,
              \qquad |\beta|+m'\le\Pi_A(l).
\]
At least one $b_{\beta0}$ has the preceding lower bound
divided by the number of weights. Frequency gaps are
$\ge H^{-C_A}$ by \eqref{e:quadratic-divisors} and the
integral prefix matrices. Confluent Vandermonde inversion,
with determinant the product of factorials and the gaps
to powers $(m'+1)^2$, costs $e^{\Pi_A'(l)}$. Some derivative
of order $\le\Pi_A'(l)$ therefore exceeds $e^{-2H\Pi_0(l)}$
in modulus.

The omitted terms after these differentiations have bound
\[
       \exp\{H\Pi_2(l)-k_0 H/\Pi_1(l)+\Pi_A''(l)H^{0.1}\}
\]
by \eqref{e:inactive-sum} on a short complex time disk.
Here $\Pi_1,\Pi_2$ are fixed before $A$. Choose $A$ large
and then increase $r$. Passing from the full finite sums
to true jets costs an error below $e^{-H^2}$. In fact
recovering the rows after ratios uses the cleared
identities through the truncation order. Each time
derivative by evolution adds at most two spatial orders
and a bounded number of factors. Through any fixed
polynomial in $l$ orders this costs $e^{(1+P^2)\Pi(l)}$
or $e^{(1+R_0^2)\Pi(l)}$ in the common interval, absorbed
by \eqref{e:finite-error}, the initial accuracy and the
summable changes of Section~\ref{s:thin}. This proves
the absence of Killing germs throughout the stated tubes.

In fact four local coordinates can be selected there
among the brackets of a Weyl principal frame and their
frame derivatives of order at most $\Pi(l)$. The spectrum
is simple by \eqref{e:weyl_ratio} and the velocity gaps.
For a local choice $[e_i,e_j]=c_{ij}^k e_k$, a vector
annihilating all the indicated differentials extends
to the corresponding order of a solution jet of
$e_i X^a=X^b c_{bi}^a$. To see compatibility, interchange
adjacent derivatives successively. The only new condition
at the last two positions is the Jacobi identity with
remainder $(Xc_{ij}^a)e_a$ and its lower derivatives.
Moving $X$ to the left eliminates commutators by the
previous orders and leaves precisely the assumed zeros.
The resulting jet preserves the orthonormal frame and
thus the metric. Taking the order above $j+d+12$ forces
the vector to be zero, proving the coordinate assertion.
\contentspart{Normal launches and the length of a record}
\section{Normal observers through a possible long wait}\label{s:ordinarylaunch}

We transfer the estimates on terminal positions to the
two kinds of launches. Start with the real tubes of
Proposition~\ref{p:real-dichotomy}. We shall also use this
argument on analytic tubes with the same estimates.

\subsection{The first position map}

Write $y$ for the normal's intersection with the regular
surface $b$, so the initial phase point there is
$(y,-\dd f(y))$. Denote its position at $T_b$ by $Z(y)$.
On all but a prescribed fraction of each box we can arrange
\begin{equation}\label{e:first-position}
    |Z(y)-y|<\eta,\qquad
     |Z(y')-Z(y)-(y'-y)|\le |y'-y|/4
\end{equation}
with the other point arbitrary in the interior box.
Indeed \eqref{e:transverse-physical} gives
\eqref{e:short_speed} and the initial negative root margins
give \eqref{e:kas_early} up to scaled time $C_4\log r$.
Use the three independent exterior amplitudes in
\eqref{e:tilt_density}. The comparison of Lemma~\ref{l:launch}
now runs to $T_b$. In the integral of the inverse Hamiltonian
along the largest singular direction the extra logarithm
is $O(T_b+r)$ by the inverse frame equation. This is
polynomial in $r$, absorbed in the position part of
\eqref{e:integrated_shear} by the exponential derivative
bound. In the momentum part after $C_4\log r$ it is
absorbed by taking $C_4$ large. Before this time discard
$|p_3|<c_1\delta$ for the tilt scale $\delta$, as in
\eqref{e:third}. Thus the one sided estimate
\eqref{e:one_sided} gives \eqref{e:first-position} with
room and the integral of the Hamiltonian Hessian is
bounded by $C_\delta$ on the retained trajectories.

At $t_a=r^4$ test also the momentum against the unit
directions $b_{ij}$ of
$(D_sY)^{-1}*(\theta_i\wedge\theta_j)$ for each remaining
half flight up to $T_b$. These directions are constant
in time on their free lines. Require $|p_a\cdot b_{ij}|>2r^{-2}$
at that position. The directions for the reference are
independent of the exterior amplitudes. The bounded phase
density and $O_B((1+\log r)^3)$ tests give loss $o(1)$.
Choose the same amplitudes for the eight copies by averaging.
After $t_a$ the speeds are $\le e^{-r^{1.6}}$, with relative
bounds on the exterior products on disks of radius $e^{-Cr}$.
The remaining drift is $<e^{-r^{1.4}}$ and the pairings
stay above $r^{-2}$. Write
\begin{equation}\label{e:ordinary-H}
 D_*^2=\tr(\widetilde D^t\widetilde D),\qquad
 H_p=(m_0^2\widetilde N^2+|\widetilde Dp|^2)^{1/2},\qquad m_0=0,1 .
\end{equation}
For these normals $H_p\ge c r^{-2}D_*$ since the quadratic
form is the sum of the exterior squares with a bounded
positive matrix. Also $\widetilde N\le e^{Cr}D_*^{3/2}$
by the determinant. Consequently the root extends to
phase disks of radius $e^{-C'r}$ by reducing the variation
of its square below $r^{-10}D_*^2$.

Before $t_a$ the bound $\widetilde N^{-1}\le e^{Cr^4}$
gives disks of radius $e^{-r^5}$ with second derivatives
of the vector field bounded by $e^{2r^5}$. The integrated
Hessian bound and variation of constants thus propagate
initial disks of radius $e^{-r^6}$ with growth at most
$2e^{C_\delta}$. For the first analytic approximation
we obtain a position inverse and an analytic graph of
normalized velocities at $T_b$ on disks of radius $e^{-r^7}$,
with velocity norm at most ten. Overlap uniqueness follows
from \eqref{e:first-position}. Shrink the input ball after
fixing $r$ for the first truncation. Later truncations
have the same real margins, and retain inverse disks of
radius at least $\exp(-2r^7-C L_Q)$ with consecutive
differences below $e^{-Q^{80}}$ by \eqref{e:narrow-cost}.
The real inverse is common in domain on smaller neighbourhoods
of the selected compact set, with uniform fixed order bounds.

\subsection{Transport of the normal graph}

Use an orthonormal coframe $\omega$ and write $D_a$ for
the physical speed rows, $L=\dot\omega\omega^{-1}$,
$\tau=\partial_t\log\widetilde N$ and $[D_a,D_b]=J_{ab}^c D_c$.
For $v=(m_0\widetilde N,p(D_1),p(D_2),p(D_3))/H_p$ set
\[
 B=\diag(\tau,\tau I-L^t),\qquad
 Q_{ab}(v)=-J_{ab}^c v_c,\quad Q_{0b}(v)=v_0 D_b\log\widetilde N,
                  \qquad Q=-Q^t .
\]
The Poisson brackets of the four numerator components give
\begin{equation}\label{e:projective-motion}
 \dot x=\textstyle\sum_a v_a D_a,\qquad
 \frac{\dd}{\dd t}\log H_p=v^t Bv,\qquad
              \dot v=Bv-(v^tBv)v+Q(v)v .
\end{equation}
The real unit sphere is preserved. No late division by
a component of the normal momentum is required.

A normal momentum can be exponentially close to the
kernel of the largest optical row. We give a width
estimate which allows this to happen at any number of
times. The point is to select just three rows from the
entire interval, measuring the resolution required in
three orthogonal momentum directions. Closedness of the
momentum graph then allows the least sensitive direction
to be determined first.

\begin{lemma}\label{l:normal-radius}
Let $P\le F\le \exp(P^{0.1})$. On a time interval
of length at most $F^5$ starting
at zero write $N,D$ for $\widetilde N,\widetilde D$.
Work in a cube of side $e^{-P^{0.5}}\le a\le1$, with
holomorphic fields on its tenfold disk. Suppose
\[
 |N|+|D|\le e^{-P^{0.8}},\qquad
 |1/N|\le e^{F^5},\qquad |B|+\sup_{|v|\le1}|Q(v)|\le C ,
\]
and $\Sym B\le F^{-6}I$ on the real cube.
Start with a closed, bounded holomorphic graph of momenta
$p_0$ with $|p_0|\ge e^{-P^{0.55}}$ on the real cube.
Use mass one.

Except on a fraction $O_A(F^{-A})$ of the cube, the
graphs at \emph{all} these times and their normalized
velocities are bounded and holomorphic on disks of
radius $aF^{-C_A}$ about the remaining positions.
The position and its inverse, and the momentum at fixed
position, change by at most $e^{-P^{0.75}}$ on inner
disks. The power $C_A$ is independent of $a$.
\end{lemma}

\begin{proof}
Write
\[
 h_t(u)=(N_t^2+(D_t u)\cdot(D_t u))^{1/2},\qquad
                         g_t(u)=\dd_y h_t(u).
\]
Here $t$ as subscript denotes evaluation, $y$ denotes
position and the derivative includes the variation of
the covector field $u$ with position. The root is positive
on real data. On a graph transported by the Hamiltonian
flow we have
\begin{equation}\label{e:closed-graph}
              \partial_t p=-g_t(p)
\end{equation}
by closedness. In particular its change is estimated by
the size of the energy itself on a complex disk.

Use integer time samples together with the two ends.
We first prove an estimate conditional on having the
graphs through a positive sample $T$ on a disk of radius
$b=e^{-P^{0.55}}$ at a real point $x$, with $p,v$ bounded
by fixed constants. We will obtain the much larger radius
in the statement through the same $T$. Here any
fixed power of $F$ is absorbed in $e^{P^{0.2}}$.

\smallskip
\noindent\emph{The scales of the momentum components.}
Put $E_t=h_t(p(t))(x)$ and $\pi=p(T)$. On the small
disk the energy is nonzero since $v_0=N/h_t$ and $N$
is nonzero. The real part of its negative logarithm is
positive and is at most $F^5$ at the centre. The positive
real part estimate gives
$|\partial_y\log h_t|\le CF^5/b$ on half the disk.
By \eqref{e:projective-motion} the spatial drift in
the logarithmic rate is therefore exponentially small.
It follows that
\[
   E_s\le 2E_t\quad(s\ge t),\qquad
                E_s\asymp E_t\quad(|s-t|\le1).
\]
On a smaller disk of radius $b F^{-10}$ the energy
is within $O(P^{-4})E_t$ of its central value. By
\eqref{e:closed-graph} there
\begin{equation}\label{e:late-covector}
 |p(t)-\pi|\le e^{P^{0.56}}E_t,\qquad |D_t\pi|\le C E_t .
\end{equation}

Form the list of all rows of $D_t$ at the sample times
through $T$, divided by $E_t$, and adjoin the rows of
the identity. At $x$ choose successively a row with
longest projection perpendicular to the span already
chosen. Write $1/\lambda_i$ for these three successive
lengths. Then
\[
             e^{-2F^5}\le\lambda_1\le\lambda_2\le
                    \lambda_3\le\sqrt3 .
\]
Apply Gram--Schmidt in this order to the \emph{undivided}
rows to get the orthonormal basis $e_i(y)$. All matrix
products are continued by bilinearity.

Outside the allowed loss, on a disk of radius
$aF^{-C}$ we have
\begin{equation}\label{e:three-rows}
 |e_i|\le C,\qquad \lambda_i|D_t e_i|+|N_t|\le C E_t
                                         \qquad(0\le t\le T).
\end{equation}
Indeed apply \eqref{e:cutoff-relative} to the sampled
lapses and all minors of the matrix of inner products
of the undivided rows, of sizes at most three. Use
absolute allowance $e^{-F^8}$. The inner product of
any row with $e_i$ is the mixed Gram determinant using
it in the last slot, divided by the square root of
the product of the two successive principal Gram
determinants. The latter determinants for the chosen
rows are at least $e^{-CF^5}$ by the pivot bounds.
The absolute allowance thus suffices in every numerator.
This proves \eqref{e:three-rows} at the samples. Between
samples use $\dot D=(\tau I-L^t)D$, $\dot N=\tau N$.
A further polynomial shrink makes the variation of
each scaled entry at most $P^{-10}E_t$ throughout.

Putting $\pi_i=e_i^t\pi$, we have
$|\pi_i|\le C\lambda_i$ on the small disk of
\eqref{e:late-covector}. In fact the chosen rows applied
to $\pi$ give a triangular system after division by
their respective $E_t$ or by one for identity rows.
By the same tests the diagonal entries are comparable
in modulus to $1/\lambda_i$ and column $i$ costs at
most $C/\lambda_i$. Also $\lambda_3\ge c e^{-P^{0.55}}$
by \eqref{e:late-covector} at zero.

\smallskip
\noindent\emph{Successive recovery.}
Let $T_k$ be the last time with $E_t\ge
\lambda_k e^{-P^{0.7}}$, rounded up to a sample,
or zero if there is no such time. Then
\[
                0=T_3\le T_2\le T_1\le T_0=T.
\]
On a nonempty interval up to $T_k$ the energy is at least
$c\lambda_k e^{-P^{0.7}}$, and beyond $T_k$ it is
at most $\lambda_k e^{-P^{0.7}}$. Thus the components
$i\le k$ of the final momentum contribute negligibly
to the optical vector up to $T_k$.

Write $\Pi_{>k}$ for orthogonal projection on the last
$3-k$ basis vectors. On $[0,T_k]$ use the operation
\begin{equation}\label{e:projected-graph}
 \begin{split}
 W_k(u)&=p_0-\int_0^{T_k}g_s(u(s))\,\dd s,\\
 (\Phi_k u)(t)&=\Pi_{>k}W_k(u)+\int_t^{T_k}g_s(u(s))\,\dd s .
 \end{split}
\end{equation}
We construct bounded holomorphic approximate fixed
points $u_k$ with error $<e^{-F^7}$, starting with
$u_3=0$. Use disks of radius $aF^{-C}$, allowing
a polynomial shrink at each of the three stages. On
the nonempty intervals we maintain
\[
 |D_t(y)u_k(t,y)-D_t(x)p(t,x)|\le C P^{-6} E_t .
\]
In particular the roots are within $O(P^{-6})E_t$
of $E_t$. For $i>k$ we also maintain
\[
       |e_i(y)^t W_k(u_k)(y)-\pi_i(x)|\le C P^{-6}\lambda_i .
\]
At an empty stage take $W_k=p_0$ and $u_k(0)=\Pi_{>k}p_0$.

To pass from $k$ to $k-1$ first set
$w=e_k^t W_k(u_k)$. We claim
\begin{equation}\label{e:projected-reading}
                     |w(x)-\pi_k(x)|\le e^{-P^{0.6}}\lambda_k .
\end{equation}
On the small disk of \eqref{e:late-covector} compare
$u_k$ with $p^\flat(t)=p(t)-(I-\Pi_{>k})\pi$. Up to
$T_k$ this subtraction changes the optical vector by
$O(e^{-P^{0.8}}\lambda_k)=o(P^{-10}E_t)$. The identity
\[
 h_t(u)-h_t(v)=
       \frac{D_t(u+v)\cdot D_t(u-v)}{h_t(u)+h_t(v)}
\]
thus bounds differences of roots for these fields by
$C|D_t(u-v)|$. By Cauchy's estimate we can take a
gradient at cost $e^{P^{0.56}}$, even in $\lceil F^8\rceil$
successive steps using equal fractions of half this
disk. Hence $\Phi_k$ contracts differences in supremum
norm by $e^{-P^{0.75}}$ per step. By
\eqref{e:closed-graph}, $p^\flat$ satisfies
\eqref{e:projected-graph} up to $e^{-P^{0.65}}\lambda_k$.
Indeed the omitted integral after $T_k$ has this bound
by the energy cutoff, and the change of the integrands
before it has the stronger bound just proved.
Iterating the difference estimate gives
$|u_k-p^\flat|\le 3e^{-P^{0.65}}\lambda_k$
on the inner disk. Comparing the integrals defining
$W_k$ and $\pi$ now gives \eqref{e:projected-reading},
also when $T_k=0$.

Apply \eqref{e:cutoff-relative} to $w$ with allowance
$e^{-F^8}$, then shrink by a polynomial factor. On the
new disk $|w-\pi_k(x)|\le P^{-8}\lambda_k$.
For the next approximation start with
\[
             u(t)=u_k(\min(t,T_k))+w e_k .
\]
It has the required optical bound. Up to $T_k$ use the
smallness of $D_t w e_k$. Later use \eqref{e:three-rows}
and the recovered components, since
$u_k(T_k)=\Pi_{>k}W_k(u_k)+O(e^{-F^7})$.
The still missing components $i<k$ are negligible up
to $T_{k-1}$ as before. Here the central optical vector
can use $\pi(x)$ in place of $p(t,x)$ by
\eqref{e:late-covector}.

Iterate $\Phi_{k-1}$ from this field, measuring differences
by
\[
     \sup_{t,y}\left(\frac{|\Delta u|}{\lambda_k}
                         +\frac{|D_t\Delta u|}{E_t}\right).
\]
As long as the optical bound holds, the root difference
is bounded by this norm times
$C\min(e^{-P^{0.8}}\lambda_k,E_t)$. Therefore one step
costs at most $e^{-P^{0.75}}$ in the same norm on
losing a fraction $1/(4\lceil F^8\rceil)$ of the radius.
For the projected integral use
$|D_t\Pi_{>k-1}|\le C E_t/\lambda_k$.
For the other integral use $E_s\le 2E_t$ when $s\ge t$.
The initial defect costs at most $e^{-P^{0.6}}$.
Indeed up to $T_k$ the extra component in the projection
is exactly $w e_k$ before changing the integrands.
The change there uses $|D_t w e_k|\le C e^{-P^{0.8}}\lambda_k$.
In the added interval use $E_s\le\lambda_k e^{-P^{0.7}}$
for the absolute bound, and again $E_s\le 2E_t$ for
the optical bound on the integral from $t$ onwards.
The old defect is negligible in either norm.
These estimates preserve the optical bound and change
the recovered components by at most
$C e^{-P^{0.6}}\lambda_k$. After $\lceil F^8\rceil$
steps we have the stated defect and both bounds for
$k-1$. This completes the induction.

The relative tests just used cost $O_A(F^{-A})$ in
total. Indeed there are only polynomially many choices
of $T$, the three rows and the times $T_k$. For fixed
choices the formulas for $w$ use only the given fields,
the initial graph and positive real square roots.
They agree on overlapping real cubes. At each stage
use a grid on the current width with bounded overlap
of the enlarged cubes, testing those containing points
needing that choice. We can use any fixed power in
the volume estimate, and the logarithms of the inverse
width factors are $O_A(1+\log F)$ in all three stages.
This also permits summation over all possible final
samples $T$.

\smallskip
\noindent\emph{The exact graph.}
At $k=0$ the last iterate is closed and starts at
$p_0$, by \eqref{e:projected-graph}. It satisfies
\eqref{e:closed-graph} with residual below $e^{-F^7}$
by the bound for the last two iterates. Its normalized
velocity thus satisfies \eqref{e:projective-motion}
along its graph flow with error below $e^{-F^6}$,
since $E_t\ge e^{-F^5}$. Compare the exact velocity
to this field at the exact position. The Lipschitz
cost per unit time is bounded, since the spatial
derivative of the approximate velocity is multiplied
by $D_t$. The factor $e^{CF^5}$ is harmless. Thus
the exact velocity stays bounded on an inner disk.
The position changes by $O(F^5 e^{-P^{0.8}})$, and
so its inverse exists on a smaller disk by Cauchy.
The momentum estimate follows from
$\dot p_l=-v_0\partial_l N-\sum_a v_a p(\partial_l D_a)$
and the same bounds. This proves the conditional
estimate.

Finally the initial velocity is bounded on the small
disk after a relative test on $N_0,D_0p_0$ with the
same allowance. From a sample with the improved radius
we can always continue for one unit on a fixed fraction
of that radius. Use \eqref{e:projective-motion} near
the real unit sphere, first shrinking by a fixed
factor by Cauchy, and invert the near identity position.
The graph stays closed by symplecticity. This supplies
the conditional bounds on radius $b$ at the next
sample, since $b\ll aF^{-C_A}$. Induction proves
the lemma.
\end{proof}

\subsection{Resolving two small momentum components}

On a cube given by Proposition~\ref{p:power-disks}
use its first resolution, starting at $t_P$. Suppose
the initial momentum is a closed bounded holomorphic
graph with modulus at least $c_r>0$ on the real cube.
Then, outside a fraction $O((1+\log H)^{-A})$ for
any fixed $A$, we have the conclusions of
Lemma~\ref{l:normal-radius} through $5Q^2$ on disks
of radius
\begin{equation}\label{e:fine-normal}
                         a_l/(H^3\Pi).
\end{equation}
We prove this refinement by counting the different
tests in the lemma.

Take $F=Q$ there. The pulse bounds give
$|B|+\sup_{|v|\le1}|Q(v)|\le\Pi/R(t)$ and
$\Sym B\le Q^{-6}I$ on the real cube. Indeed on the
model pulse the symmetric part is nonpositive since
$\tr k<0$ and $\tr(k^2)\le(\tr k)^2$, and the errors
are exponentially small in a positive power of $P$.
The other bounds follow from \eqref{e:fine-decay}.
The first velocity test costs only a factor $\Pi$
in width since the inverse lapse at $t_P$ costs
$e^{CP^2}$ and $P$ is polynomial in $1+\log H$.

In selecting the three rows, replace $D_t$ by
$\diag(\exp((\tr\nu-\nu_i)t))\,X$ from
\eqref{e:fine-optical}, now at all times through
$T$, allowing both choices at joins. This gives
\eqref{e:late-covector} for the substitute rows as
well. A maximum is attained, and the directions used
in Gram--Schmidt are simply rows of the fixed
matrices $X$ or the identity. The chosen projected
lengths and the time exponentials cost at most
$e^{H\Pi}$ in modulus and inverse by
\eqref{e:fine-decay} and the flight bounds.
Thus the mixed Gram tests already made give
\eqref{e:three-rows}, using the bounded frame changes
on the disk. For the lapse use the determinant
and its relative estimate. At a further cost $\Pi$
in width the variations of the scaled entries are
at most $P^{-10} E_t$ throughout. This uses only
Cauchy estimates and $P\le\Pi$.

\smallskip
\noindent\emph{A discrete choice of the times.}
We show that a common mesh of at most $\Pi$ times
on the cube suffices for all $T_1,T_2,T_3$, even
as the final sample $T$ varies. Use the central depth
$H_t$ of \eqref{e:fine-decay}, and write
\[
             d_t=H_t/(2\Pi_1(1+\log H_t)).
\]
Thus $d_t$ is increasing, $d_t\ge P^{0.8}$ for large
$P$, and $|D_t|+|N_t|\le e^{-2d_t}$. Each substitute
row has size $\le C e^{-2d_t}$. By the logarithmic
rate in \eqref{e:projective-motion} and the estimate
on spatial drift in Lemma~\ref{l:normal-radius},
\[
          |\partial_t\log E_t|\le\Pi\,\partial_t H_t
\]
away from the joins. Here the same central scale can
be used on the cube by the pulse and frame comparison.
Take mesh intervals starting at $s$ of depth increment
$d_s/\Pi$ with denominator large enough that throughout
each interval the variation of $\log E_t$ is at most
$d_s/4$. The number of intervals is bounded by $\Pi$,
since each full step multiplies the depth by at least
$1+1/\Pi$.

Take for $T_k$ the first mesh point with
$E_t\le\lambda_k e^{-P^{0.7}}$. Such a point exists by
the last mesh point $s\le T$. In fact if the pivot
comes from time $\tau$, then
$E_\tau\le C\lambda_k e^{-2d_\tau}$.
For $\tau\le s$ use $E_s\le2E_\tau$, and for
$\tau>s$ use $E_s\le E_\tau e^{d_s/4}$.
An identity row has $\lambda_k\ge1$. We still have
$T_3=0$ since $\lambda_3\ge c'_r$. On a nonempty
interval through $T_k$ the mesh bound gives
\[
           E_t\ge\lambda_k e^{-d_t},\qquad
                         |D_t|\lambda_k\le e^{-d_t} E_t.
\]
Beyond $T_k$ we have $E_t\le2\lambda_k e^{-P^{0.7}}$.
These are the two estimates needed in the successive
recovery of the components.

For $k=3$ the reading $e_3^t p_0$ is bounded on
the disk and $\lambda_3$ has a fixed lower bound,
so Cauchy suffices at a cost $\Pi$. At $k=2,1$
the readings $w$ are independent of the final sample
once the three row directions and preceding mesh
choices including $T_k$ are given. This follows
directly from the iterates of \eqref{e:projected-graph},
in which the pivot lengths do not occur. Thus there
are only $\Pi$ different choices at each step.
Each reading is bounded and the tested scale
$\lambda_k$ is at least $e^{-H\Pi}$. Applying
\eqref{e:cutoff-relative} with a sufficiently large
polynomial in the exponent of the absolute allowance
costs at most $H\Pi$ in width at each of these two
steps, with the prescribed loss in volume. The
remaining argument of Lemma~\ref{l:normal-radius}
uses the same disks up to fixed factors, proving
\eqref{e:fine-normal}.

\subsection{The limiting normal launches}

First take finite Gevrey order. We give the real
construction on the original dyadic bands. We then
estimate the full jet by recomputing on the much
longer intervals of Proposition~\ref{p:power-disks}.

\smallskip
\noindent\emph{The inverse positions.}
On the intervals from $t_J$ to $t_{2J}$ use $v_J$
and the old cubes of Proposition~\ref{p:real-dichotomy}.
In the analytic construction of
Section~\ref{s:analyticcentres} take $J^2,4J^2$ and
the actual solution. Use Lemma~\ref{l:normal-radius}
with $P=F=J$ on subcubes leaving a boundary fraction
$J^{-A}$. Its hypotheses on the metric hold by
\eqref{e:finite-error} and the pulse comparison as
above. The Fermi frame bounds follow by real
orthogonality and the two constants estimate on the
cumulative rotations. The initial momentum lower
bound at $T_b$ persists by the small total drift.

At a change from $v_J$ to $v_{2J}$ recompute through
$t_{2J}$ from the new first graph. Keep the preceding
paths as bounded holomorphic functions of the final
position. By Cauchy a further factor
$\exp[-C_r(1+\log J)^6]$ in width puts them inside
the disks at the new resolution. On an earlier band
of scale $J'$ multiply position differences by
$e^{(J')^{0.65}}$. The Lipschitz constant for
\eqref{e:projective-motion} is then bounded since
the first derivatives in $B,Q(v)$ cost at most
$e^{(J')^{0.5}}$ while the speeds and their first
derivatives are below $e^{-(J')^{0.79}}$ by
\eqref{e:narrow-bounds}. The total growth including
changes of scale is at most $e^{C J^2}$. Thus
\eqref{e:narrow-cost} gives changes of the paths
smaller than $e^{-J^{70}}$, also after inverting
the last position once.

The total negative log width is at most
$C_r(1+\log J)^7$. Indeed the graph and subdivision
costs add $O_A(1+\log J)$ per band to the preceding
estimate. One can start at side $e^{-P_0^{0.41}}$
including the fixed costs $O(r^{10})$ in logarithms,
so the lower width hypothesis is retained throughout.
From $T_b$ on, the positions, their inverses and the
momenta change
by $O(e^{-J^{0.73}})$ in a band, also in the first
derivative on inner disks by Cauchy. In particular
the spatial paths have bounded first derivatives in
the end position.

Sum the changes of inverse position at $T_b$, evaluated
at the same final position and cut off inside the
successive cubes. Future travel fits in the edge
margins, so the sum telescopes at each retained point
to the limiting inverse $Y_\infty$. It is within
$C_m e^{-P_0^{0.65}}$ of identity in each fixed order.
Passing to the limit in \eqref{e:projective-motion}
on fixed intervals gives the actual normal. Its
position approaches the indicated label by the travel
bound. Use the same procedure for the terminal
momentum. This includes both alternatives of
Proposition~\ref{p:real-dichotomy}.

\smallskip
\noindent\emph{The jet on a late band.}
We improve the extensions of these maps. Write
$Y_t$ for the inverse position from time $t$ to
$T_b$, and keep the momentum at time $t$ in the same
variable. Use the scales $l,P,Q,H$ of
\eqref{e:fine-frequency}. Up to $t_P$ the previous
width is much larger than $a_l$.
Recomputing from $v_P$ to $v[l]$ there costs less
than $e^{-P^{90}}$, at width $c_r a_l$. Indeed
the paths have bounded first spatial derivatives,
so a constant fraction of this width suffices to
stay inside the new strips about the real paths.
Use the preceding difference estimate with the
bounds in Proposition~\ref{p:gevrey-free}. In the
analytic case no recomputation is needed.

Apply \eqref{e:fine-normal} on the disks of
Proposition~\ref{p:power-disks}. For the band
$5Q^2/4\le t\le5Q^2$ the increments from one end to
the other in $Y_t$ and in the momentum graph have
size at most
\begin{equation}\label{e:normal-band}
           e^{-H/\Pi}
       \quad\text{on disks of radius}\quad a_l/(H^3\Pi).
\end{equation}
Indeed integrate the velocity bound
\eqref{e:fine-decay} and the equation for the
covector at the end of Lemma~\ref{l:normal-radius}.
Cauchy costs in passing to the inverse are absorbed
by the same decay with a larger polynomial.

At every finer resolution $j=l+nD$ the change to
the next one costs at most $e^{-c_r e^{j/S}}$
on disks of radius $a_{j+D}/(H^3\Pi)$ throughout
the inner real tube. Here are details. Up to $t_P$
use the same first derivative and difference
estimates. From $t_P$ on, the first spatial derivatives
of $B,Q(v)$ cost at most $e^{P^{0.5}}$ by the
first disks and Cauchy summation of the changes in
Proposition~\ref{p:power-disks}. Speeds and their
first derivatives are below $e^{-P^{0.79}}$.
Weighting position differences by $e^{P^{0.65}}$
gives growth rate $\Pi/R(t)$, by the pulse bound
on $B,Q(v)$. This costs $e^{H\Pi}$, absorbed in
the input accuracy by the choice of $d$ in
\eqref{e:fine-frequency}. The covector equation
has the same estimate. At the first resolution all
spatial paths are close to identity in first
derivative from $t_P$ on, by the motion bound in
the lemma and Cauchy. Thus taking a fixed fraction
of the next width suffices to stay inside the new
strips, also after one spatial inversion. Choose $D$
large enough for these fixed losses. The small
changes preserve the derivative bounds inductively.
Keep a fixed inner real tube throughout, since
the successive complex widths are geometrically
decreasing. This proves the estimates without new
tests at the higher frequencies.

For each choice of $H$ the preceding tests use
grids on the indicated widths with bounded overlap
on enlargement. To sum the increments, use dyadic
cells of side a small multiple of the last width in
\eqref{e:normal-band}, marking those meeting the
retained positions of that depth. Use the maximal
marked cells over all depths, with one representative
point per cell. Discard edge fractions
$(1+\log Q)^{-A}$ on each grid with $A$ sufficiently
large. All the losses are summable in dyadic $Q$.
On each used cell the estimates extend to every
retained position there. Indeed their true graphs
at $t_P$ belong to the same earlier cube by its edge
margins. Travel from $t_P$ on is negligible compared
with the new width. On the enlarged cell the position
map from $t_P$ is close to identity in first derivative.
Thus its inverse on the cell agrees with the one
obtained in the original construction by uniqueness.
In particular we may sum the new band increments at
the same position on consecutive bands.

\smallskip
\noindent\emph{Summation over bands.}
Cut off each increment inside its cell using the
convolutions at the end of Proposition~\ref{p:gevrey-free}
with $K=\lceil e^{l/S}\rceil$ and width
$a_l/(H^3\Pi)$, enlarging the polynomial for the
edge margins. For later use, with a general loss
$H^q\Pi$, $q\ge0$, in place of $H^3\Pi$ the resulting sum has
order $m$ bound
\begin{equation}\label{e:fine-orders}
       C_r^{m+1}(m!)^{\max(S,2)+q}
                           (1+\log(m+2))^{C m}.
\end{equation}
In fact put $K_j=\lceil e^{j/S}\rceil$.
At resolution $j$ each successive derivative in
the bound costs at most
\[
       C(H^q\Pi/a_j)\max(K_j,i^2/K_j),
                                  \qquad 1\le i\le m .
\]
This dominates the analytic costs and the cutoff
costs at $l$ since $a_j/a_l\le C K/K_j$. These
factors increase in $i$, so the product rule costs
only a further $2^m$. The amplitude is bounded by
$\exp(-K_j/\Pi(1+\log K_j))$, now allowing polynomials
in $1+\log K_j$. Use
$H^q/a_j\le C K_j^{\max(S-1,1)+q}\Pi(1+\log K_j)$.
For $K_j\le(m+2)^2$ maximize as in
\eqref{e:gevrey-free}, bounding all polynomials by
powers of $1+\log(m+2)$. Above this range half the
decay already absorbs the derivatives at large $m$.
The remaining decay sums over frequencies and bands
since $H\ge Q^{0.99}$. This proves \eqref{e:fine-orders}
with $q=3$ for the inverse normal positions and the
terminal momenta. The finitely many initial bands use
the regular Gevrey bounds on their compact interior
domains and Gevrey two cutoffs.

\subsection{The graph with the second derivative weight}

For the second weight take the bands $[5Q^2/4,5Q^2]$
starting the first at $T_b$, with frequencies from
\eqref{e:depth-frequency}. In the
notation of Corollary~\ref{c:depth-frequency}, the
negative log widths for the normal graph can then be
taken to satisfy
\begin{equation}\label{e:depth-width}
           B_Q\le C_r H^{1/p}\Pi(1+\log H).
\end{equation}
Here and below the polynomial may increase. We verify
the change in the graph argument, since a very long
wait can make estimation by elapsed time too costly.

On each inherited cube choose a common dyadic scale
$L$ at least the required $P$ and at least the scale
used in the preceding band. We can arrange
\[
          L^{200}\le C(P_0^{200}+H(1+\log Q)^b).
\]
In fact $H$ changes by at most a constant factor from
the preceding band. Its preceding values are comparable
on the cube by Corollary~\ref{c:depth-frequency}, and
it is nondecreasing along each history. Take the largest
required scale including the earlier choices. For
common finite levels in matching one may use a fixed
extra factor of room. Subdivide to the widths of the
corollary for $v_L$ with the same boundary losses.
Every occupied subcube now has the corresponding
real tube. Use Lemma~\ref{l:normal-radius} with $Q$
in place of $P$. Indeed the frame and pulse estimates
of Lemma~\ref{l:long-window} give the bounds on $B,Q(v)$.
Here an error $e^{-P^{0.5}}$ at the earlier scale
already suffices for the bound on $\Sym B$ since
$Q\le P^{210}$. The optical rows cost
$e^{-H/\Pi(1+\log H)}$ on the complex disks by their
comparison with the central trace in that lemma.
For this trace compare at the centre to $v_Q$ by
Corollary~\ref{c:depth-frequency} and use the exterior
product bound of Section~\ref{s:regularcontact}.

At a change from $L_-$ to $L$ recompute all earlier
trajectories, including their inverses, using $v_L$.
On every earlier band the motion up to its right
endpoint remained inside its real tube with room.
For complex parameters of the later graph, take a
further factor
\[
              \exp[-C(r^7+L^\theta+(1+\log Q)^8)]
\]
in width. This puts all the preceding paths within
the complex widths at resolution $L$ by Cauchy on
the old graph, keeping the intermediate trajectories
as functions of the end position. These trajectories
are bounded there by Lemma~\ref{l:normal-radius}.
Their velocities may be read in the Fermi frame.
Indeed the rotations are orthogonal on the real
cubes and bounded on polynomially smaller disks by
the frame estimates of Lemma~\ref{l:long-window}.

In an earlier band of depth $H'$ weight the difference
of positions by $e^{(H')^{0.6}}$. The spatial derivative
of the right side in the velocity equation costs at
most $e^{(H')^{0.5}}$, by the original disks of that
band and Cauchy summation of the changes in the
corollary. The speeds and their first derivatives are
below $e^{-H'/\Pi(1+\log H')}$. Thus the linear growth
rate in the two equations together is at most
$\Pi(1+\log H')/R(t)$, by \eqref{e:projective-motion}
and the pulse bound for $W$. Including the changes
of weight and the common interval through $T_b$,
the total growth is at most $e^{H\Pi(1+\log H)}$.
The change of coefficients and first graph is below
$e^{-cL_-^{200}}$, by the corollary in each earlier
band and \eqref{e:narrow-cost} on the common interval.
These estimates use polynomials fixed before $b$
in \eqref{e:depth-frequency}. With $b$ large the change
of the trajectories is below $e^{-cL_-^{200}/2}$ by
Gronwall, inside the available margin. Cauchy estimates
give the same conclusion with a smaller $c$ after
inverting the final position. No new tests are needed
on the earlier bands.

The losses of log width are therefore bounded by
\[
       P_0^{0.41}+C\Pi(1+\log Q)+C(1+\log Q)(r^7+L^\theta)
\]
over all bands so far. This proves \eqref{e:depth-width}
and preserves $B_Q\le\min(Q^{0.5},H^{0.5})$. On these
disks use the speed bound $e^{-H/\Pi(1+\log H)}$ in
the last step of Lemma~\ref{l:normal-radius}. The
motion and momentum changes satisfy the same bound
with a larger polynomial. As in \eqref{e:normal-band},
the order $m$ cost of the
increments in this band, on the cubes of depth $H$,
is at most
\begin{equation}\label{e:depth-normal}
 (m!)^2\exp\{-H/\Pi(1+\log H)+C_r(m+1)H^{1/p}\Pi(1+\log H)\}.
\end{equation}

For either choice of weight the graphs at each time
also exist for the true input within $e^{-H(t)^{0.6}}$
of the retained positions on the late bands. There,
for each fixed $m\ge1$,
\begin{equation}\label{e:real-normal-graph}
   |\partial^m(p,v,\log H_p)|\le C_{r,m}e^{H(t)^{0.55}} .
\end{equation}
Indeed at the resolution used for the interval, Cauchy
on the graph disks gives these bounds with room. For
the logarithm use the positive real part estimate as
in Lemma~\ref{l:normal-radius}. Keep the whole inner
real neighbourhood at this time and repeat the
recomputation just through this time for all finer
resolutions. The same estimates apply on it since
the preceding trajectories have the original real
travel margins. On successive smaller complex disks
their differences are summable with all fixed derivatives,
by Cauchy and the exponential estimates for the changes
of resolution. For $\log H_p$ one may equally integrate
the rate in \eqref{e:projective-motion}. Passing to the
limit gives the claimed graphs, with no restriction
from any later interval.
\section{Matching the records in the derivative balls}\label{s:ordinarymatching}

We finish the transfer to observers. For $S>1$ take
Theorem~\ref{t:lastvolume} with a small budget and retain
a product of physical and auxiliary balls satisfying
\eqref{e:regular-contact} on the initial regular region.
Keep the reference marking fixed. For a family on which
terminal positions have zero volume the same proof below
has zero loss at this step. The two such constructions for
Theorem~\ref{t:ordinary-balls} are given in the following
sections.

\subsection{Launch volumes and the readings}

Intersect the retained nonterminal labels with the image
under $Z$ of the normal launch set at $T_b$. The loss
pulled back is bounded by a constant times the label loss
by \eqref{e:first-position}. Use $Z^{-1}Y_\infty$ for
the actual initial labels in the regular marking and
apply $\psi$ to return to the initial surface. The first
inverse is available on a fixed neighbourhood with first
two derivatives bounded by $e^{Cr^7}$, so the correction
can be cut off in that neighbourhood at $o(1)$ cost in
$C^1$ as $r$ increases. The normal launches therefore
have the required volume and finite lifetime by the
integrable lapse bound.

For each mass in \eqref{e:ordinary-H} leave small radial
margins in the prescribed annuli with positive inner radii.
For the terminal momenta require $|p\cdot b_{ij}|>R_j^{-2}$
for the three physical unit exterior directions on every
free line of era $j$. Here and below $R_j$ can include
the factor $1/\lambda$ of Section~\ref{s:delays}.
The lost momentum volume is bounded by
$C\sum_j(1+j)^2/(r2^j)^2$. On a half flight
\[
      H_p/D_*\ge cR_j^{-2},\qquad
           \widetilde N\le e^{Cr}D_*^{3/2}.
\]
Indeed the cofactor formula used for \eqref{e:first-position}
is accurate within $e^{-P^{10}}$ against $D_*^2\ge e^{-CP^2}$.
Positive spatial derivatives of the normalized quadratic
form, $\widetilde N/D_*$ and $\log D_*$ cost at most
$e^{C_k L_{2P}}$ near the retained labels by the relative
disks and \eqref{e:real-jet}. In the auxiliary flow of
Section~\ref{s:auxiliary} cut off the root below
$H_p/D_*=2P^{-C}$ with $C$ sufficiently large. Use
spatial cutoffs on a small fraction of the available
disk width and a smooth partition on overlapping
intervals.
The integrated tail of the field through each fixed
derivative order is at most $C_k e^{-P^{0.7}}$. This
gives a smooth symplectic endpoint map with true inverse
trajectories on the selected phase points. Remaining
proper or affine length is the integral of
$\widetilde N^2/H_p$, finite by the preceding bounds.
On the common interval the momentum drift is $O(e^{-cr})$
and the regular change of surface costs $O(\delta)+O(e^{-cr})$.
The latter map preserves the symplectic form as a map
between transverse sections of the mass shell.

Choose the travel margins first, the side length large,
then the fractional deletions, radial margins and tilt
small and $r$ large. The initial metric volume and the
phase volumes differ from the corresponding flat values
by relative $O(\delta)+O(e^{-cr})$ on these boxes.
Inner regularity now gives the compact populations of
relative volume $>1-\epsilon$ with strict slack.

The first $j_b-1$ eras retain all crossings by the common
interval bounds. The short change of initial surface lies
in the first free region. Later, $R_j\le P\Pi(1+\log P)$
and the dimensionless separation on each half flight is
at least $P^{0.95}$ at the relevant scale. Use
Propositions~\ref{p:count} and \ref{p:taub} with the
single pulse errors of Proposition~\ref{p:real-dichotomy}.
There is one crossing of the negative axis per passage
and one of $(1,\infty)$ exactly for $1<u<2$. The lower
bound for $V^4|\II|$ in old units is $P^{-C}$, so
$|\II|\to\infty$. For the metric comparison in
\eqref{e:large_box} take box parameter $P^{1/4}$.
The time extent $O(R_j\Pi(1+\log P)P^{1/4})$ fits the
overlapping windows. Extending the incident description
past the centre costs $e^{C P^{1/4}}$ per active factor,
absorbed in the inactive estimate. The spatial frame
flows remain injective by their exponentially small
speeds and first derivatives even on the enlarged
parameter boxes. This gives the smooth local Bianchi II
comparisons and the typical record by \eqref{e:real-angle}.
The causal travel tail keeps all these observers inside
the regions of Section~\ref{s:regularcontact}.

\subsection{The same angle on both sides}

Let $d\to d_0$ in $X$ within the ball. The affine inverse
and uniform high derivative bounds give convergence in
every fixed order. Use the reference auxiliary functions
on both sides, allowed also for $\mathcal G$ by independence
of the marking in Section~\ref{s:regularcontact}.
Fix finitely many levels of the grids
for $d_0$. On the compact population use the same cubes,
deep slices and completed words for nearby data. The
relative estimates for unused twists have an absolute
allowance and the used divisions have strict margins.
Overlapping intervals allow a centre near an endpoint
to be read on either side. Finite truncations converge
on smaller complex disks by \eqref{e:narrow-cost}.
For the extensions keep the old increments outside
the required neighbourhood and interpolate with the
same grid cutoffs. On later levels continue with the new data.
For finite Gevrey order include the grids of
Propositions~\ref{p:power-disks} and \ref{p:gevrey-free}.
For the second weight
use Proposition~\ref{p:sharp-free} and include the tests
of Corollary~\ref{c:depth-frequency}. By \eqref{e:real-jet}
and the summable increments on those grids, a diagonal
choice of an increasing number of common levels gives
$U_d\to U_0$ in $C^\infty$.
Solve
\begin{equation}\label{e:ordinary-pair}
             U_d(\varphi_d(s))=U_0(s)
\end{equation}
keeping $s_1,s_2$ fixed. The displacements can be made
smaller than all previous margins. Indeed the tail after
scale $P$ is $O(e^{-P^{11}})$ while the relative error
allowance is $e^{-P^5}$, the finite word Lipschitz cost
at most $e^{CP^3}$ and the normal inverse widths at least
$e^{-CP}$. The angle test never deletes a matched point,
since failure would put its final angle outside $E_*$.
All new geometric losses are summable tails. The extra
terminal loss is bounded by Theorem~\ref{t:lastvolume},
whose necessary conditions use only the actual reading
at time $T$ independently of the chosen finite grids.

Apply the same finite level argument to the normal
graphs, including the recomputation at changes of
frequency. Then $Y_{\infty,d}\to Y_{\infty,0}$ smoothly
and the two position maps to compare are
$\psi Z_d^{-1}Y_{\infty,d}\varphi_d$ and
$\psi Z_0^{-1}Y_{\infty,0}$. Cut off the displacement
of their quotient on a fixed interior neighbourhood.
For the annuli use the cotangent lift of $\varphi_d$
between the endpoint maps. Finitely many pairings keep
their margins by continuity and the rest have summable
loss in momentum. Extend by the mixed generating functions
of Section~\ref{s:symplectic_matching}. This gives one
symplectic map per mass. The fixed terminal budget costs
at most $C\eta$ in either construction. It becomes $o(1)$
at the reference data described after Theorem~\ref{t:lastvolume}
when $\delta_B(w,w_0)\to0$ in \eqref{e:fourier-moduli},
or whenever the approaching data have terminal volume zero,
in particular on $\mathcal G$ for every reference.
The lists agree from the first crossing. Smooth
convergence of the maps and volume
densities gives total variation convergence after normalization
and pushforward to the lists. For a fixed reference population
with vanishing additional loss its full measure may be used.

\subsection{How many derivatives can be matched at once}

The changes of launch point admit bounds simultaneous
in the order of differentiation, including in the
presence of arbitrarily long waits.

\begin{proposition}\label{p:ordinary-growth}
For the fixed reference comparisons in
Theorem~\ref{t:ordinary-balls}, the limiting free data
on the selected positions and the submersions giving
the records admit extensions satisfying the following
bounds, uniformly near the reference. They hold also
for the changes of launch point, with displacement $v_d$
tending to zero in the indicated norms.
\begin{enumerate}
\item For $1\le S<\infty$ the free data, both launch
submersions and both changes of launch point can be
taken with bounds \eqref{e:fine-orders}, with $q=0$
for the free data, $q=1$ in phase space and $q=3$
at the normals. The free data and their angle retain
order $S$ for $S>2$ by \eqref{e:gevrey-free}.
For some $R'>0,C<\infty$,
\[
     \sup_{m\ge0}
       \frac{(R')^m\|\nabla^m v_d\|_\infty}
        {(m!)^{\max(S,2)+q}(1+\log(m+2))^{Cm}}
                                      \longrightarrow0 .
\]
\item For the second weight all these conclusions hold
with weight
\[
           \exp[-C(m+1)^{p/(p-1)}(1+\log(m+2))^a]
\]
for some finite $C,a$. In particular one may use
$\exp(-\eta m^\gamma)$ for every $\eta>0$ and
$\gamma>p/(p-1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For finite Gevrey order use Proposition~\ref{p:gevrey-free}
or, for the analytic ball below, the extension in
Section~\ref{s:analyticcentres}. For the second weight
the assertion for the free data follows from
\eqref{e:sharp-free}. We use the implicit and composition
argument of Proposition~\ref{p:matching-growth}. In
addition to the Gevrey and power weights it applies to
\[
 \exp\{D(m^\beta(1+\log(m+1))^a-m(1+\log 2)^a)\},
                  \qquad D>0,\quad \beta,a\ge1 ,
\]
multiplying the factorial. Indeed its logarithm
is convex and zero at zero and one, so the same
concentration of the excess orders in one index gives
the composition bound. Likewise
$m\log(1+\log(m+2))$ is convex and can be normalized
by subtracting its value at one times $m$.
Fixed derivative shifts are
absorbed by increasing the constants. Use Gevrey two
cutoffs throughout.

Consider the phase launches at finite Gevrey order.
On the lines of era $j\ge j_b$ impose also
\[
                   |p\cdot b_{ik}|>(1+j)^{-6}
\]
on terminal momenta. This costs a further
$O(\sum_{j\ge j_b}(1+j)^{-4})$ by the same spherical
strip estimate. Consequently on a late band in
Proposition~\ref{p:power-disks} the root in
\eqref{e:ordinary-H} is at least $D_*/\Pi$ at the
selected phase points. The incoming and outgoing
halves use their respective exterior directions.
The short drift to the terminal phase point fits
this margin.

Use the disks of \eqref{e:fine-disk} and at the finer
resolutions the corresponding disks with $a_j$.
On a further factor $\Pi$ in both position and momentum
the variation of the energy square divided by the
central trace is less than half its real central
value by the optical bounds and Cauchy estimates.
Thus we have holomorphic Hamiltonians of modulus
at most $e^{-H/\Pi}$ there, with successive changes
at most $e^{-c_r e^{j/S}}$. Here $j$ is the log
frequency in Proposition~\ref{p:power-disks}. Use
the same disjoint spatial cells as for
\eqref{e:normal-band}, now with width $a_l/(H\Pi)$
and independent edge deletions. Within each cell
cut off in phase space by convolving a thickened
indicator of its retained terminal phase points
at width $a_l/(H\Pi)$ with a larger polynomial.
The supports fit in the root neighbourhoods. The
cutoff equals one near the actual trajectories by
the travel and momentum bounds. On this support
the positive real roots agree wherever two local
representatives of the same resolution are used.

The summation proving \eqref{e:fine-orders} with
$q=1$ now gives the bounds for the auxiliary phase
Hamiltonian, integrable in time since the extra
band lengths are polynomial in $H$. We can use
successive closed time intervals with either
choice at their common endpoint. At the normals
use \eqref{e:fine-orders} with $q=3$.

For the second weight we give the stronger phase
space estimate in Proposition~\ref{p:phase-sharp}
below, starting from the smooth pairing. For normal
launches sum \eqref{e:depth-normal}. With
$\gamma_0=p/(p-1)$ and
$B(H)=C_r H^{1/p}\Pi(1+\log H)$ we have, for
a sufficiently large fixed $a$,
\begin{equation}\label{e:ordinary-growth}
 \sup_{H\ge1}\left\{-\frac{H}{2\Pi(1+\log H)}+
                C(m+1)B(H)\right\}
       \le C'_r(m+1)^{\gamma_0}(1+\log(m+2))^a .
\end{equation}
Indeed for $H>(m+2)^3$ the negative term dominates
at large $H$. Below this threshold bound both polynomials
by powers of $1+\log(m+2)$ and maximize in $H$.
The other half of the decay pays for the sum over
the bands.

On the fixed initial interval use Lemma~\ref{l:transport}
and the implicit estimates of
Proposition~\ref{p:matching-growth}, including the
position inverse with the margins of \eqref{e:first-position}.
The integral equation on paths with the bounds above
then gives the phase endpoint maps, and the inverse
position sum gives $Y_\infty$. The angle equation
\eqref{e:ordinary-pair}, the cotangent lift and the
extension by a generating function preserve the bounds.
For common finite grids use the same cutoffs and
neighbourhoods, leaving an inner margin. Smooth
convergence thus proves convergence in the indicated
norms by a uniform tail bound after decreasing $R'$,
increasing $C$ or using half of $\eta$, respectively.
\end{proof}

\subsection{Which optical terms survive a long wait}

The phase space matching in fact keeps the leading
coefficient of the derivative growth even when there is
no estimate on the durations of the flights. A change
in an incident twist can have a large effect on the
next reflection. The two exterior products containing
the reflecting row pass through that reflection
unchanged, and by then the third has become small.
We use this fact also for the higher terms of the
optical quadratic form.

\begin{proposition}\label{p:phase-sharp}
For the second weight in Theorem~\ref{t:ordinary-balls}
the phase submersions can be taken with
\eqref{e:sharp-free}. For the symplectic displacements
at any fixed reference datum one can achieve
\begin{equation}\label{e:phase-sharp}
  \sup_{m\ge0}\frac{R^m}{M_m}
      e^{-C_r(m+1)(1+\log(m+2))^9}
                \|\nabla^m v_d\|_\infty\longrightarrow0 .
\end{equation}
\end{proposition}

\begin{proof}
We will approximate the Hamiltonian on phase space
at integer log frequencies $l$. Put
\[
 A=(l+\log R)^p,\quad B=A-l^{p/6},\quad
 \epsilon_l=e^{-A+l^{p/10}},\quad z_l=e^{-A+2l^{p/6}} .
\]
Take the first dyadic scales $Q\ge l^8$, $P_f\ge l^{2p}$
and set $T=5P_f^2$, $K=\lceil l^{p+3}\rceil$. All the
estimates below are for $l$ sufficiently large. We
construct bounded holomorphic representatives $H[l]$
about the selected phase trajectories from $T_b$ on
disks of radius
\begin{equation}\label{e:phase-disks}
                  a_l=e^{-l-C_r(1+\log l)^8}
\end{equation}
vanishing after $T$. On overlaps, allowing distinct
trajectories at the same time, we will have
\begin{equation}\label{e:phase-telescope}
                  |H[l+1]-H[l]|\le e^{-A+l^{p/5}} .
\end{equation}

\smallskip
\noindent\emph{The early part.}
Through the deep cut $t_Q$ of the limiting label use
the actual solution from the truncation $v[l]$ at
frequency $e^l$. Through $8Q^2$ the width follows from
the first paragraph of the proof of
Proposition~\ref{p:sharp-free}. The change to
$v[l+1]$ costs $e^{-A+O_r(l^{30})}$ by
\eqref{e:narrow-cost}. To take the root, the optical
quadratic form and squared lapse divided by the central
trace have first derivatives bounded by $e^{l^{0.02}}$
on the disks. Indeed on the first disks of each band
use \eqref{e:narrow-width} and the relative comparison.
Subsequent changes preserve the bounds by Cauchy
and summation, allowing $e^{CQ^2}$ also for the last
change from $v_Q$ to $v[l]$. On the retained orbits
$H_p/D_*\ge l^{-C_r}$ by the momentum strips. Thus
the root has the required branch on the phase disks.

\smallskip
\noindent\emph{Depths on a flight.}
For the rest of the construction use the true limiting
free lines and label the axes without reordering.
Write $D,X_i$ as in Section~\ref{s:terminalrows},
$c_{ij},s_i$ as in Section~\ref{s:flightdelays}.
We specify bounds by three nonnegative depths $\rho_i$.
Put
\[
             Z=\sum_i\rho_i,\qquad r_i=Z-\rho_i .
\]
Here $Z$ denotes a depth only in this proof. At $T_b$
start with $\rho_i=cR_0$ for small $c>0$ by
\eqref{e:second-surface}. On a flight from $s$ with
growing axis $a$, first set $d_i=\rho_i(s)-\nu_i(t-s)$.
If $d_a<0$ use
\[
            q=-d_a,\qquad \rho_a=0,\qquad
                    \rho_b=d_b-q\quad(b\ne a).
\]
Otherwise take $q=0$, $\rho_i=d_i$. The pair sums
of velocities are negative. Thus
\begin{equation}\label{e:clipped-depths}
 Z(t)-Z(s)=-(\sum\nu_i)(t-s)-q\ge2q,\qquad
                 r_i(t)\ge r_i(s).
\end{equation}
Here $-\sum\nu_i\ge3\nu_a$ by the null equation.

At a centre set the active depth to zero and subtract
$\Delta_i$ of \eqref{e:delay-update} from the others,
enlarging its constant if needed. Indeed with row
one active at the preceding centre and $x=u-1$, the
two new inactive depths before this loss are
$d+h',d+e+x^2h'$ up to $O(L(t))$ in the notation
there. This follows from $xh'\ge d-O(L(t))$.
The possible positive depth of the new active row
is also $O(L(t))$. The first flight gives both new
depths at least $c'(R_0+(t_1-T_b)/R_1)$ by
\eqref{e:second-surface}. Consequently the induction
of Section~\ref{s:flightdelays} gives
\begin{equation}\label{e:optical-weights}
 \begin{gathered}
 s_i\le C e^{-\rho_i},\qquad |X_i|\le C e^{-r_i},
       \qquad |D|\le C e^{-Z},\\
 r_i(t)\ge\sqrt t/\mathcal P(1+\log t),\qquad
        |c_{ij}|\le e^{C L(t)-\rho_i-\rho_j}.
 \end{gathered}
\end{equation}
For the growing twist use the flight law until the
depth reaches zero and the centre bound thereafter.
Use $D^2=\det(X_1,X_2,X_3)$ and \eqref{e:cross-twist}
for the remaining estimates. The total downward
jumps through time $t$ are $O(L(t)(1+\log t)^3)$,
at most $l^{801}$ up to $T$.

\smallskip
\noindent\emph{Variation up to depth $B$.}
Stop at the first $Z=B$. This is later than $8Q^2$.
We need the change of the lines when replacing the
limiting free jets by $g[l]$ of
Proposition~\ref{p:sharp-free}. At fixed times on
the same word the differences obey
\begin{equation}\label{e:optical-chord}
 |\Delta X_i|+|\Delta D|+e^{-Z}|\Delta\nabla\log D|
       +e^{-Z+\rho_i+\rho_j}|\Delta c_{ij}|
                                      \le\epsilon_l .
\end{equation}
Here $\nabla\log D$ means $\nabla D/D$.
The same estimate will apply between $g[l]$ and
$g[l+1]$ on common complex disks. We detail the cost
because estimates on the individual rows can be much
larger.

At the real label use Taylor jets through
$C_r(1+\log l)^4$ orders on radius $e^{-l^{1200}}$.
The old widths through time $T$ cost $O_r(l^{400}+
(1+\log l)^8)$ in the logarithm, so the jets of the
true lines in the scaled norms of
\eqref{e:optical-weights} cost at most $e^{C l^{1200}}$.
Use the relative disks and \eqref{e:real-jet} at
each band, allowing the absolute errors there for
unused twists. At the start the change in the input
jets costs $e^{-A+C l^{p/20}}$ by
\eqref{e:sharp-jet-width}. The velocity differences,
including their needed derivatives, retain this
bound with a larger $C$ by the polynomial prefix
matrices. Each flight and reflection will cost at
most $e^{C l^{1200}}$ on the left of
\eqref{e:optical-chord}, consuming at most three
derivatives. This fits the stated bound over the
$O_r((1+\log l)^3)$ centres.

In a free flight $D$ and $X_i$ decay. The cross curls
acquire the factor $e^{(\nu_i+\nu_j)(t-s)}$ and a term
with this same factor times the exterior product at $s$
and $(t-s)\nabla\nu_j$. The extra term is absent on
the diagonal. With the raw depths this preserves the
estimates. Passing to the clipped depths costs at most
$2q$ in the exponent for the growing self twist,
paid by \eqref{e:clipped-depths}. For distinct indices
$e^{-Z+\rho_i+\rho_j}\le1$ also pays for the exterior
difference in the extra term.

At a reflection take $a=1$ and write the other rows
in \eqref{e:row-reflection} as
$\lambda^{-1}(\theta_b+b_b\theta_1)$. Here $1/\lambda$
has modulus one for the reference rows and
$\rho_1=0$ up to the allowed log cost. The coefficients
$b_b$ are linear combinations of $c_{b1}$ and the
exterior products of rows $1,b$, with coefficients
depending on the velocities, $\lambda,\nabla\lambda$.
Omitting the cost $e^{C l^{1200}}$, they have size
$e^{-\rho_b}$ and difference at most $E e^{Z-\rho_b}$
if the incoming difference bound is $E$.
The change in $\lambda$ costs $E e^Z$, still small
with room. Thus
\[
  D'=D/\lambda,\quad X_2'=X_2,\quad X_3'=X_3,\quad
  X_1'=\lambda^{-2}(X_1-b_2 X_2-b_3 X_3)
\]
give the absolute differences in \eqref{e:optical-chord}.
Indeed each term affected by $\lambda$ is $O(e^{-Z})$.
For the curls of the new rows expand by the product
rule. Each term is a coefficient product times an
old curl or a coefficient times a differentiated
coefficient times an old exterior product. A change
of the coefficients or curls costs an extra $E e^Z$
on their weighted bounds. For an exterior difference
$E$ suffices since $r_i\le Z$. This proves
\eqref{e:optical-chord}, including the logarithmic
derivative of the determinant whose jump is
$-\nabla\lambda/\lambda$.

\smallskip
\noindent\emph{Complex neighbourhoods.}
At each $l$ make the simultaneous relative tests
of Lemma~\ref{l:long-window} on $g[l]$ through the
velocity matrices of time $T$, with absolute allowance
$e^{-l^{100p}}$. Only a fraction $O(l^{-4})$ of the
box need be lost. Start sufficiently late to fit
any prescribed volume slack. In fact the matrix heights and
the coefficient orders are polynomial in $l$ and
the velocity divisors have polynomial margins by
\eqref{e:quadratic-divisors}. Use the disks of
Proposition~\ref{p:sharp-free} with polynomial
reductions, then reduce by a further
$e^{-C(1+\log l)^6}$. The disks still include any
fixed enlargement of \eqref{e:phase-disks} by
increasing $C_r$. Up to the stop all the divisions
of $g[l]$ at centres are allowed by
\eqref{e:optical-chord}. The real row matrices and
inverses cost less than $e^{l^{6p}}$ by free flight
and the bounded centre operations. Hence the test on
tensor squares gives the relative disks for the rows,
exterior products, determinant and self twists,
with absolute allowance enlarged to $e^{-l^{10p}}$
for unused twists. In particular the same weighted
bounds hold there, with $e^{C l}$ in place of
$e^{C L(t)}$ for the cross curls by
\eqref{e:cross-twist}. The logarithmic derivative of
$D$ costs $e^{C l}$ as well.

On these disks the comparison between $g[l]$ and
$g[l+1]$ follows by exactly the scaled calculation
of \eqref{e:optical-chord}, now paying Cauchy costs
on nested disks instead of using Taylor jets.
There is room for an additional $l^{1400}$ in the
stopping depth. Two selected labels within $O(a_l)$
have common grid ancestors through the choice of
$g[l]$ by the edge margins of
Proposition~\ref{p:sharp-free}. They use the same
ordered word up to the earlier stop, allowing
passages within one unit of an endpoint. Indeed
on the common lines the used centre times for
$g[l]$ vary by less than $e^{-(1+\log l)^5}$ by
the extra disk reduction and the polynomial inverse
slopes. At either label the actual centres are
within this error by \eqref{e:optical-chord}. A new
centre on only one side is excluded by the same
comparison of the growing self twist at the first
such centre. The depth recurrences propagate these
errors with cost at most $e^{C_r(1+\log l)^4}$,
allowing the jumps at a cut. Thus both depths there
agree within $l^{1400}$.

\smallskip
\noindent\emph{The optical square.}
After $t_Q$ use the sums of the cofactor and squared
volume through order $K$ on $g[l]$, with the fixed
physical coordinate factors. Take their combination
for $H_p^2$ in \eqref{e:ordinary-H}. Through the stop
use the full sums. At the stop continue only the
terms supported on a pair of axes, by \emph{free}
motion of the line there all the way to $T$.
Add $z_l^2$ and take the square root. We verify the
estimates for this prescription.

Write $X_*=\max_i|X_i|$ for the central exterior size,
using the continued exterior products after the stop.
On the disks the sizes are bounded by $C X_*$.
At order $2k$ the cofactor terms contain two exterior
products $X_i,X_j$ and the squared volume terms contain $D^2$.
Besides these there are $2k$ spatial factors carrying
the row weights as in Section~\ref{s:polynomials}.
A factor of weight $\varepsilon_i+\varepsilon_j$
costs $e^{Cl-\rho_i-\rho_j}$ including the first
derivative cost when needed. The remaining costs
at this degree are bounded by $e^{C(k+1)l}$ by
Cauchy and the coefficient count of Lemma~\ref{l:complex}.
Indeed the reciprocal widths cost $e^{Cl}$ and $K$
is polynomial in $l$.

First consider the terms with all three entries of
$\mu$ in \eqref{e:abs-table} positive. Before the
stop their sum at each order is bounded by
\begin{equation}\label{e:three-axis}
       e^{C(k+1)l-c(k-C)_+l^7}\min(X_*^2,e^{-2Z}).
\end{equation}
The row weights $2\mu$ give the factor $e^{-2Z}$.
At least two depths exceed $c l^7$ by
\eqref{e:optical-weights}. Since
$\mu_i\le 2|\mu|_1/3$ by causality, the remaining
powers give the stated decay at large $k$, even
setting the two exterior products aside. The same
argument applies after setting $D^2$ aside, since
$|D|^2\le C X_*^3$.

Compare common terms at $l,l+1$, writing $X_*$ now
for the larger size. A change of an exterior product
or a determinant costs $\epsilon_l$ by
\eqref{e:optical-chord}. A change of any other factor
costs at most an extra $\epsilon_l e^Z$ on the
weighted estimates, including variations of the
velocity divisors. Since
$e^Z\min(X_*^2,e^{-2Z})\le X_*$, the total difference
costs at most $e^{Cl}\epsilon_l X_*$.

The remaining terms are exactly on the rays
$\mu=(k+1)(\varepsilon_j+\varepsilon_b)$ with missing
axis $i$, by causality and the strict bound for the
squared volume. They have the factor
$(X_i\cdot p)^2$ in the corresponding coordinates.
Their coefficients pass unchanged through reflections
of $j,b$, by \eqref{e:extreme}. Evaluate them by
extrapolation from the last reflection of $i$ on
its outgoing side, at time $s$, or from $T_b$ if
there has been none. With
\[
             Y=r_i(s)-(\nu_j+\nu_b)(t-s)
\]
the cost after removing the exterior square is
at most $e^{C(k+1)l-2kY}$. Indeed the $2k$ spatial
factors have equal total weights on $j,b$ and
the time polynomials cost only $e^{C(k+1)\log l}$.
Here $Y\ge c l^7$ by \eqref{e:optical-weights} and
the unchanged pair rate between reflections of $i$.
Clipping at either of the other axes preserves that
pair sum of depths. After stopping $Y$ keeps increasing.
For the variation of these coefficients the extra
factor is at most $\epsilon_l e^{Z(s)}$. Since
$|X_i(t)|\le C_r e^{-Z(s)}$ by the choice of $s$,
we again obtain a difference at most
$e^{Cl}\epsilon_l X_*$. The leading coefficient
at $k=0$ is one.

If only one prescription has stopped, on the other
side $Z\ge B-l^{1600}$ from then on by the jump bound.
Hence all three-axis terms cost at most
$e^{-2B+3l^{1600}}$ by \eqref{e:three-axis}. A ray
whose missing axis reflects after the first stop
has exterior size at most $e^{-B+2l^{1600}}$ on
\emph{both} sides from this reflection on. Indeed
at the reflecting centre $r_i=Z$ up to the jump
allowance. Before that reflection the extrapolation
from the common earlier line gives the same exterior
product within $e^{Cl}\epsilon_l$. Afterwards it
decays, with the same bound at any later reflection
of this axis. This proves the comparison of the
optical squares even through different later words.
Changing $K$ costs less than $e^{-l^{p+1}}$ by
the degree bounds. When a common centre lies between
the two choices of line use either expression within
one unit of it. The error has the same bound by
\eqref{e:extreme} and \eqref{e:inactive-sum}.
Thus for the two prescriptions, including the added
constants, the total difference of the squares costs
\[
          C z_l^2+e^{Cl}\epsilon_l X_* .
\]

\smallskip
\noindent\emph{Taking the root.}
Before stopping, the active comparison in
\eqref{e:finite-error} gives a real optical square
comparable to the free one. This also follows directly
from the positive diagonal cofactor of the active
solution and \eqref{e:inactive-sum}. Afterwards
each retained ray has scalar coefficient
$1+O(e^{-c l^7})$ multiplying the exterior square.
The annular momentum tests give a lower bound
$l^{-C}X_*^2$ for the free square whenever
$X_*\ge z_l$. Indeed the large rows still agree
with the actual exterior products within $o(l^{-C}z_l)$
by \eqref{e:optical-chord} and the preceding estimate
at any omitted reflection. The travel and momentum
tails after $t_Q$ are $O(e^{-Q^{0.7}})$, smaller
than the disk margins. Use the unit directions at
the limiting label. The test on each direction has
polynomial margin throughout this time range.
The relative disks also make the complex variation
of the leading terms smaller than $l^{-C'} X_*^2$
for any fixed $C'$, by the extra reduction in radius.
Thus the square root has positive real part at least
$l^{-C}(X_*+z_l)$, including when $X_*<z_l$.
Dividing the difference of the squares by the sum
of the roots proves \eqref{e:phase-telescope}.

When only one representative uses the early prescription
we are still within $8Q^2$, taking the earlier scale.
There the full sums agree with the corresponding
true truncation to within $e^{-l^{p+1}/2}$ by
\eqref{e:band-recovery} and \eqref{e:finite-error}
from $t_Q$. The direct sums for the cofactor and
squared volume have the same precision. Indeed on
clearing the active denominators their identities
with the expressions in the finite metric hold
through order $K$ and higher products have the
decay of \eqref{e:inactive-sum}. The added $z_l^2$
costs at most $z_l$ in the root. At the far cutoff
the exterior products on either prescription are
already $O(e^{-P_f^{0.7}}+z_l)$ by the true decay
and the estimate at omitted reflections. This
completes the verification of \eqref{e:phase-telescope}.

\smallskip
\noindent\emph{Extension and matching.}
Use Gevrey two partitions of mesh a small multiple
of $a_l$ in phase space. Keep the terms meeting the
selected trajectories at each time and place one
representative in each. One may use the same mesh
in time and choose the representative on the whole
cell, extending its prescriptions to the time in
question. The estimates have room for this motion
by the bounded velocities and the overlaps at the
cuts. Use zero beyond the far cutoff. Sum the
differences between consecutive levels with the
product of the two partition functions, starting
with the first partition average, as in
Proposition~\ref{p:matching-growth}. On the selected
trajectories the sum telescopes to the actual
Hamiltonian in every fixed order, since at fixed
time all late representatives use true truncations.
The integrated order $m$ bound per difference is
\[
    C_r (l+1)^{4p}(m!)^2
    \exp\{-A+l^{p/5}+ml+C_r(m+1)(1+\log l)^8\}.
\]
This gives \eqref{e:sharp-free} by the same maximization.
The argument uses only measurable dependence on time.

For matching, retain the finite choices on enlarged
cells through a slowly increasing number of levels.
Use the paired trajectories already obtained. Their
positions and momenta converge on each fixed time
interval, including the finite horizons of these levels.
The earlier grid choices persist with margins as in
Section~\ref{s:ordinarymatching}. Thus also on overlaps
with the first new level we can use the same earlier
cubes, words and estimates. This gives smooth convergence
of the extended flows with uniform derivative bounds.
Their restrictions and all fixed derivatives on the
selected trajectories are unchanged. Use the same
angle identification \eqref{e:ordinary-pair} and
its cotangent lift, since the preliminary pairing
already uses the free extension of
Proposition~\ref{p:sharp-free}.

Finally the regular operations and the implicit
estimates of Proposition~\ref{p:matching-growth} preserve
\eqref{e:sharp-free}, including the integral equation
for the Hamiltonian flow and the generating functions.
Indeed use the factorial times
$M_m\exp(C_r m(1+\log(m+1))^9)$, dividing the extra
factor by its value at one to the power $m$. Its logarithm
is convex and zero at zero and one. Fixed shifts in the
index of $M_m$ cost at most $e^{O(m+1)}$. Thus the
coefficient of $m^{p/(p-1)}$ is unchanged. Increasing
$C_r$ gives \eqref{e:phase-sharp} by a uniform tail bound.
\end{proof}

\subsection{Elapsed time and the length of the record}

The lifetime tails above are uniform. Compare late
passages in phase $z=2u(t-t_*)/R_j$ with equal $u$,
allowing conjugation. In $|z|\le D^{1/5}+3$,
$D=rD_j$, the complex index and each fixed phase derivative
differ from \eqref{e:weyl_ratio} by $O_k(e^{-D^{1/2}})$,
as do the derivatives of positive order of elapsed time.
Use \eqref{e:projective-motion} to differentiate the
logarithm of $\widetilde N^2/H_p$. Small smooth displacements
of the two simple crossing phases make the correspondence
exact. Join successive phase maps by positive smooth
derivatives on the intervening intervals. Both signals
there approach the same real Kasner value. Comparing a
slowly increasing finite prefix by ordinary continuous
dependence proves uniform convergence of the elapsed time
maps to identity and of the folded signals under those maps.

There is also a smooth matching of each arclength in
\eqref{e:two-curves}, with $r$ there now elapsed proper
or affine time. In the notation of that formula it satisfies
\begin{equation}\label{e:ordinary-arc}
 \|\Theta-\id\|_{C^k([0,\infty))}+
       \int_0^\infty |(F_{i,d}\circ\Theta-F_{i,0})'(s)|\,\dd s
                                \longrightarrow0
\end{equation}
uniformly in the pairs, for every fixed $k$. Indeed the
model speed in either projection is $\ge e^{-CD^{1/5}}$
on the phase intervals just used, by factoring the derivative
of \eqref{e:ratio} into its five real linear factors over
the fourth power of the quadratic denominator. Each
wing to the midpoint has length within $e^{-D^{0.45}}$
of its model integral to infinity. The error in the time
derivative is integrable with bound $Ce^{-t^{0.35}}$ and
the omitted model tail starts at phase at least $D/\Pi(j)$.
This remains valid for an arbitrarily long wait. In
arclength the positive order derivatives of the displacement
on a central interval cost $C_k e^{-D^{0.4}}$. Join to
constant displacement between intervals, smoothing on
one unit of phase at each end. The difference of the
end displacements is bounded by the wing errors, so all
fixed derivatives cost $C_k\exp(-(\min D)^{1/3})$ there.
These errors are summable, as are the intervening lengths
$O(\exp(-(\min D)^{1/5}/2))$. Apply \eqref{e:folding}
to the absolute imaginary part and use smooth convergence
on each fixed prefix. This proves \eqref{e:ordinary-arc}.
The curves are unit Lipschitz, giving uniform convergence
also at equal arclength.

\subsection{Reading distances and lengths together}

The submersion bounds give \eqref{e:angle_box} in both
launch spaces. Thus \eqref{e:ordinary-distance} and the
uniform laws \eqref{e:record-width-law} apply to these
populations, with concentration rate $\hg$ as in
\eqref{e:spectral-width}.
The measured lengths have the joint limit
\[
 \left(\frac{-\log r_n-n\hg}{\sqrt n},
       \frac{\sigma_1(n)-n\mu_*}{\sqrt n},
       \frac{\sigma_0(n)}{n^3}\right)
          \Longrightarrow (Z_1,Z_2,Y_*) ,
\]
also with $r_n^B$, where the Gaussian pair of
Theorem~\ref{t:arcs} at unit time is independent of
\eqref{e:stable-arc}. Indeed the just proved wing estimates
give the same summable model errors in Section~\ref{s:lengths},
and the angle marginal is absolutely continuous. The
exponential concentration for $\sigma_1(n)/n$ follows
from the Lipschitz sum in \eqref{e:spherical-sum}. For
$N_i(S)$ completed eras up to length $S$, inversion gives
$-\log r_{N_1(S)}/S\to\hg/\mu_*$ almost surely and
$-\log r_{N_0(S)}/S^{1/3}\Rightarrow\hg Y_*^{-1/3}$.
Use $\{N_i(S)\ge n\}=\{\sigma_i(n)\le S\}$ and the
almost sure resolution rate. These statements permit
any fixed positive volume subpopulation.
\contentspart{A fixed analytic radius}
\section{Two tangent directions for the analytic ball}\label{s:aligned}

We now take $S=1$. The analytic radius in the physical
coordinates is fixed on the ball. Its image in the
original coordinates can be exponentially thin. To use
analyticity on a surface of constant angle we shall
choose a point on each relevant curve where all finite
reflection denominators have lower bounds.

Use the set $E_*$ of Section~\ref{s:transverse}, requiring
also waits $O(\log(2+j))$ for $2,2$ by the same argument.
In \eqref{e:direct-initial} replace the angle by
\begin{equation}\label{e:aligned-angle}
             u=u_*+y+\eta z/r+x^2/2+x^4z,\qquad 0\le\eta\le H_* .
\end{equation}
Keep the remaining prescriptions, solving the free
momenta again. At zero $u_x=0$ and the Wronskian
\eqref{e:flag_det} is $-288$ for every $\eta$. The derivative
of $(u,u_x)$ in $(y,x)$ there is the identity and the three
active coefficients are one.
The full analytic correction as in Section~\ref{s:transverse}
is uniform for $|\eta/r|$ small.

\subsection{Scattering at the selected unbounded digits}

We specify the estimates needed to use
Theorem~\ref{t:scattering} here. For the original surface
use scale $r$, and on restarting at \eqref{e:second-surface}
use $R_0=rD_b$, $b=j_b$, velocity $f(u_b)/R_0$ and
$A'=(0,-d',-e')-d'e'f(u_b)/R_0$. At the restart allow
old spatial radius $e^{-C_0r}$ and upper bounds $e^{r^2}/10$
for frame, momenta and scaled variable velocity, keeping
the length margin $\epsilon_0 R_0$. At the original
surface use fixed radius and bounds. In both cases the
conclusions \eqref{e:scattering-change}--\eqref{e:scattering-limit}
apply with $\beta=1/80$, reducing the spatial widths
at the restart by $e^{-r^3}$.

Here are the changes in the proof. Take successive
observation eras with adjacent digits $2,2$ in
$Q_{\rm old}^{21/20}\le Q\le Q_{\rm old}^{11/10}$.
These exist by the wait and short sum bounds. Both
complete quotients and dual ratios there have compact
margins. The cut construction of \eqref{e:radial-word}
therefore applies there. From any intermediate era $i$
to $j$ its matrix bound becomes
$C(1+d_i)^C D_j/D_i$, by starting the two Euclidean
remainders with $(u_i,1)$ and allowing a partial first
era. There are $O((1+\log Q)^3)$ letters. The matrix
through the observation cut from the initial angle costs
$O(Q)$, so for every nonzero integral test through height
$Q^8$ the speed margin is at least
$c r^{-1}(1+C Q^9)^{-12}>Q^{-180}$ by
\eqref{e:quadratic-divisors}. This also separates unequal
frequencies.

In the circle argument of Section~\ref{s:flags} use
$\mathcal B_Q=\exp(\Pi(2+r+\log Q))$ at the restart
and omit $r$ inside $\Pi$ at the original surface.
Here and below $\Pi$ denotes fixed polynomials. The jet
dimension and word length cost powers of $\log Q$.
The initial Taylor directions and their inverse determinant
cost at most $\mathcal B_Q$, since the radius contributes
$O(r)$ per derivative and input normalization $O(r^2)$.
For \eqref{e:flag-height} with initial log jet bounds
$C(1+r^2)(m+1)^2$, the expected logarithmic cost per
letter in era $b+k$ is at most $\Pi(r+b+k)$. Transport
of these costs gives
\[
 \log|T_c|\le \frac{D_j}{D_b}
          \sum_{k\ge0}\frac{\Pi(r+b+k)}{2^{k-1}}
                   \le \Pi_1(r+b)D_j/D_b .
\]
Thus the radial loss divided by $Q$ is $o(1)$ by
choosing $B$ large. At the original surface the corresponding
bound is $C D_j$ before restoring velocity divisors.
The remaining intercept errors cost $O(R_0+\Pi(2+r+\log Q))$
at restart. Hence \eqref{e:deep-time} has
$c Q^2\le T_Q\le Q^{2.01}$ with root margins $cQ$.
Every fixed polynomial in the finite list of costs can
be made $\le Q^{1/100}$ by choosing $B$ after its degree.
In the induction the only new spatial Cauchy factor
for a change made at scale $Q$ is bounded by
$m!\exp(Cm(1+\log Q+r^3))$. Absorb $Cmr^3$ by
$C_\beta(m+1)^{1+\beta}+C_\beta r^{3+3/\beta}$
and the first $cR_0$ margin. Subsequent changes use
their own widths and \eqref{e:scattering-change}. This
recovers the same initial jet bound at every circle.
The coefficient and frequency estimates then have
the same powers as in Section~\ref{s:scattering}.
The extra $e^{r^3}$ in the constraint derivatives is
absorbed in \eqref{e:constraint-limit}. In particular
when adjusting the scaled central velocity by a multiple
of $(1,0,0)$ the scalar constraint has derivative of
modulus at least $c/R_0^2$ and forces that multiple to
vanish for matched vacuum inputs.

At the original surface use this construction with
$U$ fixed, solving for $y$ and the central velocity
scale by the last two components, as in
Section~\ref{s:calibration}. The uncorrected angle
has $u_y=1$, and \eqref{e:scattering-jets} preserves
this margin. This gives compatible free jets on
the level surfaces. The comparison across nearby angles
is given below for the narrower disks and applies here
with fixed initial widths.

\subsection{The limiting axis}

Order a curvature letter $Z$ followed by $Y$ and also
$X$ at an era end. Write $F=\Omega$, $M=p_q+wp_\chi$,
$K=p_w$, and $B_1,B_2,B_3$ for the triangular dual
vectors. Denote the original free angle by $\mathcal U$.
We claim that along this sequence, as long as
$|B_{3,i}\mathcal U|\le C D_j^{-1/2}$, all $F,M,K$
stay within $C/r$ of their initial values and
$\sum_{l\ge i}|\Delta C_l|\le\Pi(j)/(rD_j)$ through
the last tested step.

Freeze two directions tangent to the angle and one normal.
With $D=D_j$ use the product norm on jets
\[
  \sum_{\gamma=(m_1,m_2,n)}
     \frac{s^{|\gamma|}e^{-|\gamma|^{1.1}}}{\gamma!}
       D^{-2(m_1+m_2)/3-13n/12}|\partial^\gamma g|.
\]
Start with small $s$ and decrease it a fixed number of
times per letter by a fraction $c(1+j)^{-4}$. The radii
retain a positive lower bound. One derivative costs
$D^a e^{C(1+j)^{4/9}}$, $a=2/3,13/12$ respectively,
by maximizing $(m+1)e^{C(m+1)^{1/10}-cm/(1+j)^4}$.
Write $D^{o(1)}$ for a cost bounded by $C_\epsilon D^\epsilon$
for each $\epsilon>0$. The angle variation in this norm
is $O(D^{-13/12})$, as the first tangential terms vanish.
The first three derivative orders $k=0,1,2$ of the
transformed $f$ cost $\Pi(j)D^{k-1}$ by the two Euclidean
remainders. Hence each jump $J=2\rho(\nu)/k_\rho$
costs $\Pi(j)/(rD)$ while the denominators are within
$1/2$ of one in norm. The positive order part of the
frame is $O(D^{-2/3})$ by summing old jumps with the
additional factor $(D_{\rm old}/D)^{2/3}$.
Since $13/12-1/2<2/3$, differentiating $J$ along $B_3$
costs only $D^{2/3+o(1)}$ times its norm. From
\eqref{e:spectral-increments}, $p_\chi$ costs
$C+C r^{-1}D^{1/12+o(1)}$. The changes in $K,M,F$
are bounded by $C r^{-1}D^{-11/12+o(1)}$ for terms
$p_\chi J$ and $C r^{-1}D^{-1/3+o(1)}$ for the others.
Summation proves the claim.

The combination which permits a tangent point to be
followed indefinitely is
\begin{equation}\label{e:tangent-cancel}
 \tau_i=-2(\nu_{i1}+\nu_{i2}),\quad H_i=B_{2,i}/K_i,\quad
 A_i^*=B_{3,i}-\tau_i H_i,\qquad
                  \Delta A_i^*=-\tau_{i+1}\Delta H_i .
\end{equation}
Indeed only $X$ changes $\tau$, with
$\Delta B_3=(\Delta\tau)H$. Only $Y$ changes $H$, by
$J(-B_1+p_\chi H)/(K-p_\chi J)$. Thus for
$W_i=A_i^*\mathcal U$,
\begin{equation}\label{e:tangent-tail}
 |\partial^m\Delta W_i|\le C_\epsilon r^{-2}
                D^{-23/12+13m/12+\epsilon},\qquad m=0,1,2 .
\end{equation}
At $U=u_*$, $z=0$ take successively the inverse intervals
$|W_i|\le c(1+1/i)D^{-3/2}$ along the angle level.
They imply the assumed bound on $B_{3,i}\mathcal U$
since $|\tau_i H_i\mathcal U|\le\Pi(j)/(rD)$.
Their images cover the next interval by \eqref{e:tangent-tail},
as $i=O((1+j)^3)$. The derivative along $x$ remains
$1+O(1/r)$ by the summable first derivatives. The unique
intersection $o=(y_*,0,x_*)$ has limiting third direction
tangent, depends continuously on $\eta$, and has all
three denominators between $1/2$ and $2$.

Let bars denote the actual initial triangular frame.
At $o$, since $B_2$ decreases by $J_Y B_1$ and $B_3$
by $J_X B_2$, tangency gives
\[
 \bar B_3\mathcal U=
   \left(\sum_X J_X\right)B_{2,1}\mathcal U-
   \left(\sum_X J_X\sum_{Y<X}J_Y\right)B_1\mathcal U+O(e^{-cr}).
\]
The sums are positive of orders $1/r,1/r^2$ by the first
era and the tail bound. The left side is $x_*+O(e^{-cr})$,
while $B_{2,1}\mathcal U=\eta/r+x_*^4-x_*+O(e^{-cr})$.
First $x_*=O_{H_*}(r^{-2})$. The left side changes sign
between zero and sufficiently large $H_*$. Choose its zero.
Then $|x_*|+|y_*|\le Ce^{-cr}$ and
$c/r\le\bar B_2\mathcal U\le C/r$.

\subsection{Physical distances}

Use the finite representative at $o$ from the first
observation scale $\ge R_0^2$. Its central error through
any fixed order is below $e^{-R_0^2}$ by
\eqref{e:scattering-change}. The preceding jet norm bounds
the derivatives at each earlier step through $2N+C$
by $e^{C(m+1)^{1.1}}D_j^{C(m+1)}$ for $N=O_B((1+\log r)^3)$
letters. Products of the finite substitution differentials
therefore cost $e^{\Pi(\log R_0)}$. Thus on an old disk
of reciprocal radius of this size all denominators keep
their margins. By \eqref{e:scattering-limit} one can
use this representative throughout the common interval,
summing the intervening increments on their original disks.
The shifts cost $O(\log(rD_j))$ each and the lengths
at \eqref{e:second-surface} differ by $O(D_b\log r)$,
using the actual time $T_b$ divided by the central
speed multiplier $1+O(e^{-cr})$. To recover the triangular
variables there, first complete the sums in the new
chamber through height $R_0^3$. Changed terms have height
at least $R_0^{1.4}$ by \eqref{e:extreme} and the matrix
bound. The negative roots absorb these terms before
division by the principal scalars. Hence the triangular
error is $O(e^{-cR_0})$. The physical estimates
\eqref{e:transverse-physical} follow as before.

At this centre the physical scales $h_i$ of
Section~\ref{s:transverse} satisfy
\[
 \begin{gathered}
 h_3\asymp r e^{-ar},\quad h_2\asymp r e^{-br},\quad
 h_1/h_2\le e^{-cr},\\
 a=\frac{9/10}{u_*^2+2},\quad b=\frac{2-u_*^2/10}{u_*^2+2},
 \qquad 3a/2<b<2a .
 \end{gathered}
\]
The letters $a,b$ here only denote the two exponents.
The three flows give $\partial_iY=h_i(\bar B_i(o)+O(rh_3))$.
As $\bar B_3\mathcal U(o)=0$, variation in the third
direction costs $O(rh_3^2)$. For $h=h_2\bar B_2\mathcal U(o)$
the physical reference angle thus has the form
\begin{equation}\label{e:analytic-angle}
                   u_*+h s_2+O_{C^1}(h e^{-cr}).
\end{equation}
The strict exponent inequalities absorb also a factor
$e^{\Pi(\log r)}$ in the second derivative bound.
\section{An ordinary analytic ball}\label{s:analyticball}

Use the trigonometric approximation and regular transport
of Section~\ref{s:thin} with the new centre. In the four
functions allow all small perturbations at analytic radius
$R=r^{-\tau}$. The regular surface and $\dd f$ remain
within $e^{-r^{L+2}}$ of their local analytic references
at width $10^3r^{-\alpha_0}$ by the same energy and two
constants estimates, taking $\tau$ sufficiently small
after $\alpha_0$. In particular at $T_b$ the pulled back
triangular velocities $\bar\nu$ satisfy
\[
            \phi_b^{-1}(\bar\nu_3/\bar\nu_2)
                         =u_*+h s_2+O(h e^{-cr}),
\]
also through one physical derivative, where $\phi_b$
is the continued fraction branch to era $b=j_b$.

\subsection{Prescribing an angle inside a thin domain}

Use a fixed inner product box in $(s_1,\sigma,s_3)$
with zero interior to the third interval, restricting
$U=u_*+h\sigma$ to $E_*$. The relative volume tends
to one. At each point take old disks of radius
$e^{-C_0r}$ pulled back by the local inverse of $Y$,
with $C_0$ large. The matched scattering equations of
Section~\ref{s:aligned} are
\begin{equation}\label{e:thin-match}
 R_0\bar\nu/\lambda_b+t_1(1,0,0)^t
              = v_\infty=f(\phi_b(U))+O(e^{-cR_0}).
\end{equation}
Solve for $s_2,\lambda_b$ by the last two components.
Taking their ratio and applying $\phi_b^{-1}$ has
polynomial cost, and division by $h$ still leaves an
exponentially small error. Contraction in a smaller
physical strip gives $s_2=S(s_1,\sigma,s_3)=\sigma+O(e^{-cr})$,
holomorphic at fixed $U$ to width $c r^{-\alpha_0}$,
and $\lambda_b=1+o(1)$. By the constraint argument
$t_1=0$. Denote the resulting deep free jet by $f^b$,
with the scale restored, and set
$g=S_{W_b}^{-1}F_{-T_b}^0 f^b$ for the completed word
$W_b$. When taking spatial jets the scale is held constant.

For clarity we detail the smooth compatibility in $U$.
At scale $Q$ the finite representatives on disks
$c e^{-r^3}Q^{-100000}$ have fixed order central tails
$O_m(e^{-c Q^{4.8}})$, using the representative after
that step. For two sets of parameters of distance $d$
let $\Delta$ be their position and multiplier difference.
If $d+\Delta\le e^{-r^4}Q^{-110000}$, the first
representative evaluated at the second centre agrees
with the second limiting jet through $C(1+\log Q)^3$
orders within $e^{-Q^2}$. Indeed compare the two sums
for the same Cauchy solution at the second point. Use
the last observation scale there no larger in time
than the first observation, between $Q^{0.90}$ and
$2Q$. The frequencies differ by $O(Q^{-109000})$ at
the common finite reading, with polynomial separation
for unequal rows by \eqref{e:quadratic-divisors}. The
filter \eqref{e:flat-kernel} and incident recovery
\eqref{e:incident-integral} thus apply as in
Section~\ref{s:calibration}, now without a resonance
exclusion. The log cost of the extra derivatives is
below $Q^{7/2}$ in the filtering estimate, and
$0.90\cdot5/2>41/20$ absorbs the real time exponent
in the final comparison.

Initially $\Delta\le Cd+e^{-cR_0}$ by \eqref{e:thin-match}.
Using the finite angle and second velocity at both
points improves this to $Cd+e^{-Q^2/3}$ and bounds
the difference of $S-\sigma$ by $e^{-cr}d+e^{-Q^2/3}$.
Iterate to the last scale with $d\le e^{-2r^4}Q^{-120000}$,
or use the initial estimate if there is none. The final
error is smaller than any power of $d$ as $d\to0$.
Taylor expansion yields the Whitney conditions to all
orders, hence a smooth extension, bi-Lipschitz on a
neighbourhood and $C^1$ close to identity. Inverting
the common word of order $n\le\Pi(\log R_0)$ gives
\begin{equation}\label{e:thin-jets}
 |\partial^m(g-G_{\rm ref})|\le e^{-R_0^{0.8}}
                                \exp(C(m+1)^{1+1/20})
\end{equation}
on the full complex thickness at fixed angle, for the
finite original representative $G_{\rm ref}$ in
Section~\ref{s:aligned}. Indeed the input difference
costs $e^{-cR_0}\exp(C(m+1)^{1+1/80})$.
The substitution is holomorphic on jet balls of inverse
radius $e^{\Pi(\log R_0)}$. For a product of differentiated
inputs with $\sum j_i=m$ and at most $m+1$ factors use
$\sum(1+n+j_i)^{1+1/80}\le C(m+1)^{1+1/80}+C(m+1)(1+n)^2$
and the factorial cost of the chain rule. This proves
\eqref{e:thin-jets}.

On every real line with fixed $s_1,U$ there is a point
where all active factors lie in $[1/2,2]$. To verify
this let $j_*$ be the first $D_j\ge e^{ar}$, with $a$
from Section~\ref{s:aligned}. The prefix is common since
$h=o(D_{j_*}^{-13/12})$ and the digit margins cost
$D_j\Pi(j)$. Relative to the centre the jet change is
bounded by $(h_2+|s_3|h_3)\exp(C(m+1)^{1+1/20})$ by
\eqref{e:thin-jets}. Interpolate the initial frame,
momenta, angle and scalar multiplier, staying on the
null cone. In the norm of Section~\ref{s:aligned} give
the normalized parameter variation the normal weight
$D^{-13/12}$ and retain only first order in that parameter.
Then \eqref{e:tangent-tail} gives a summable cost
$Cr^{-2}D^{-5/6+\epsilon}$ for its increment. Hence
through $j_*$
\[
 |W_i|\le Cr^{-2}D^{-11/6}+C(h_2+|s_3|h_3),\qquad
       |B_{3,i}\mathcal U-W_i|\le\Pi(j)/(rD).
\]
These improve the required $D^{-1/2}$ bound.
At the first step of $j_*$ the value at $s_3=0$
is $o(h_3)$ and the derivative along the line is
$(1+o(1))h_3$ by \eqref{e:tangent-tail} and the initial
second derivative. The image contains the first interval
of width $2c(1+1/i)D_{j_*}^{-3/2}$. The nested intervals
of Section~\ref{s:aligned} now give the point claimed.

\subsection{Logarithmic integrals}

Choose a small $\delta>0$ and then $0<\alpha_0<\delta/2$.
Let $J$ be the first era with $D_J\ge e^{r^\delta}$.
The prefix up to $J$ is common on the whole complex
thickness and has bounded active factors and inverses.
Indeed its $N\le C(1+J)^3$ substitutions have jet
Lipschitz cost $e^{\Pi(J+\log r)}$ as in the common
interval. Choose $\delta$ so the logarithm is below
$r^{1/2}$. The initial differences from the centre are
$e^{-cr}$ times the jet weights in \eqref{e:thin-jets}
and retain exponential smallness through $2N+C$ orders.
The same argument works for a small constant rotation
of labels, since the finite flag pivots at the centre
have fixed margins. The input after this prefix has
log jet bounds $\Pi(r)(m+1)^2$ by the same substitution
estimate used for \eqref{e:thin-jets}.

Restart \eqref{e:flags} at $J$ with three ones. Include
the components $T_a,T_b,T_c$ and
$T_b(1+\epsilon q),T_b(1+\epsilon\chi),T_a(1+\epsilon w)$
for small fixed $\epsilon$. For each such polynomial
$P_i$ in era $j\ge J$ the bound \eqref{e:flag-height}
and its proof give
\[
  \sup\log|P_i|\le\Pi(r)D_j/D_J,\qquad
   \log|P_i(s_3^*)|\ge-\Pi(r)D_j/D_J
\]
at the tangent point $s_3^*$. Use the recurrence with
bounded factors there. Estimates include a bounded
number of extra permutations by the same jump bounds.
On a real interval in a strip of width $\rho$, an
upper log bound $M$ and one value $\ge-M$ give
$\int|\log|P_i||\le C e^{C/\rho} M$. Indeed Jensen
gives the local integral $C\rho M$, hence a point in
the last quarter with lower bound $-C'M$. Iterate
$O(1/\rho)$ times both ways. Therefore
\begin{equation}\label{e:thin-integral}
  \int|\log|P_i||\,\dd s_3\le e^{-r^\delta/2}D_j,\qquad
  \int|\log|P_i^{\,o}||\,\dd s_3\le C D_j ,
\end{equation}
where the second polynomial starts at the original
surface. For the second estimate propagate the earlier
contributions using the matrix bound in
Section~\ref{s:aligned} and sum $\Pi(k)/D_k$.

Discard for $j\ge b$ log values of $P_i^{\,o}$ below
$-\min((rD_j)^2,D_j(1+j)^m)$ with $m$ sufficiently
large. At fixed angle there are only $\Pi(j)$ tests
per era. The loss has a uniform summable tail by
\eqref{e:thin-integral} and tends to zero as $r$ increases.
For $D'=rD_j$ subdivide into cubes of side
$e^{-r^6}(D')^{-300000}$. In each occupied cube use
one deep representative at the first scale $Q\ge(D')^2$.
Then $Q\le(D')^{2.2}$, so the comparison following
\eqref{e:thin-match} applies on the enlarged cube.
After inverse transport the jet error through
$C(1+\log D')^3$ is below $e^{-(D')^{7/2}}$.
The polynomial derivative costs in \eqref{e:flag-height}
are absorbed by this accuracy. Apply the relative disk
argument of \eqref{e:cutoff-relative} at polynomial cost
in $D'$ using the retained log bounds. The exceptional
fraction can be any inverse power of $D'$ per cube.
Even after summing over $e^{Cj}$ possible prefixes
this has summable tails.

Integrate also over a small rotation of the coordinates.
For each original first row and each exterior product
the probability that the pivot is below $(D')^{-C}$
times its norm is $O((D')^{-C})$, by the spherical
strip bound. Thus the triangular entries are polynomially
bounded after the same type of loss. The short quotients
in \eqref{e:flags} control logarithmic derivatives, and
the extra polynomials control the frame derivatives.
Shrinking the disks once more for fixed time exponents
up to $(D')^3$ gives relative control of the free rows,
self twists and exterior products in both coordinate
systems on disks of radius
\begin{equation}\label{e:analytic-disk}
                         e^{-r^8}(D')^{-C}.
\end{equation}
Indeed the triangular frame and inverse have polynomial
size, and the lower triangular eigenframe entries are
ratios of momenta and gaps. One can equivalently apply
the relative test to the principal row and exterior
components after clearing the finite flag denominators.
Their norms and inverse determinants on the real centre
are bounded by $\exp((D')^2)$ after enlarging $r$,
by the shift bounds just obtained. All costs of a fixed
number of derivatives thus have logarithms bounded by
$C(r^8+\log D')$, or $C\log D'$ before $J$.
\section{Separation with large translations}\label{s:analyticcentres}

The logarithm of a small twist can exceed the distance
to the next reflecting plane. For the comparison of
different data it is useful to ensure separation by
tests whose \emph{individual} exceptional volumes are
summable, without a condition on the infinite sum of
translations.

\subsection{The signed displacement}

Number curvature passages by $i$ from the first one,
let $j=j(i)$, $D=D_j$, $u=u_j-l$ after $l$ subtractions,
and $\nu=\lambda f(u)/(rD)$ on incidence. Let $P_i$
dominate the positive logarithms of the following
quantities up to the current letter and the next one.
Include the triangular frame and its first derivatives,
the initial momenta and their first derivatives, the
velocities and their first derivatives, inverse velocity
divisors, logarithmic derivatives of active factors and
$r(2+i)$. We allow a fixed large multiplier. By
\eqref{e:analytic-disk} we can use $C\log(rD)$ up to
the end of the common prefix and $C(r^8+\log(rD))$
thereafter. Put
\[
 f_i=\log^+(1/|F_i|),\qquad m_i=\log^+|M_i|,
                  \qquad k_i=\log^+|K_i| .
\]
Omit $k_i$ when there is no last swap. Then
\begin{equation}\label{e:active-estimates}
 \begin{split}
 \log^+|F_i|+\log^+(1/|M_i|)+\log^+(1/|K_i|)&\le P_i,\\
                 m_i&\le\min(f_i,f_{i+1})+P_i,\\
 k_i&\le P_i+\max_{s\le i}(\max_{t\le s}f_t-m_s)_+ .
 \end{split}
\end{equation}
The first line follows from the curl and the triangular
jumps. To estimate $F_iM_i$ take zero initial intercept
in \eqref{e:moment_product}. The free momentum is
invariant and the length derivatives in its pairing
with the velocity cost only the logarithmic derivatives
of the jumps, by reflection invariance of the pairing.
The $Z$ step keeps the twist. The subsequent $Y$ step
changes it by at most $\exp(P_i-m_i)$ including the
first derivative cost of the jump, and $X$ keeps it.
This gives both bounds for $m_i$. Finally $p_\chi$
changes only at $Z$, by at most $\exp(P_t+f_t)$.
The increments of $K$ at $Y$ contain an extra $1/M_s$
by \eqref{e:spectral-increments}. Summing twice proves
the last line.

Write $z_i,y_i,x_i$ for the shifts $\log|2\rho(\nu)/k_\rho|$
at $Z,Y,X$ respectively, with $x_i=0$ for an omitted
letter. Let
\[
 c_i=f_i-\min(m_i,f_i,f_{i+1}),\quad A_i=\sum_{t<i}c_t,\quad
 p_i=z_i+y_i,\qquad \delta_i=p_i+(z_{i+1}-z_i)/2 .
\]
Since $f_t-f_{t+1}\le c_t$ and $f_s-m_s\le c_s$,
\[
 p_i\ge c_i-CP_i,\qquad \delta_i\ge c_i/2-CP_i,\qquad
                    -A_{i+1}-CP_i\le x_i\le CP_i .
\]
At $2\ell_1(t_i)=z_i$ put $d_i=-(\ell_1+\ell_2)$,
$e_i=-(\ell_1+\ell_3)$, $h_i=\lambda(t_{i+1}-t_i)/(rD)$.
Completing the three reflections of the incident line
gives, with $v=u-1$,
\begin{equation}\label{e:signed-centres}
 \begin{gathered}
 vh_i=d_i+\delta_i,\qquad d'=d_i+h_i,\quad
                  e'=e_i+d_i+p_i+v^2h_i,\\
 (d_{i+1},e_{i+1})=
 \begin{cases}
 (d',e'),&v>1,\\
 (e'+x_i,d'-x_i),&v<1 .
 \end{cases}
 \end{gathered}
\end{equation}
Indeed $Z$ fixes the position at the centre, and the
first row after $Y$ has value $\ell_2-y_i$ and speed
$\lambda v/(rD)$. No ordering of the $t_i$ is needed
for this computation.

Set $s_i=d_i+e_i-A_i$. Then
\[
 \begin{split}
 vh_i&\ge d_i-CP_i,\qquad
 s_{i+1}\ge s_i+d_i+(1+v^2)h_i-CP_i,\\
 d_{i+1}&\ge
 \begin{cases}d_i+h_i,&v>1,\\s_i+v^2h_i-CP_i,&v<1,\end{cases}\\
 e_{i+1}&\ge
 \begin{cases}e_i+d_i+v^2h_i-CP_i,&v>1,\\d_i+h_i-CP_i,&v<1.\end{cases}
 \end{split}
\]
The loss $A_{i+1}$ at a change of era is covered by
$A_i$ in the sum of depths and $c_i$ in $p_i$.
With the errors removed, equality holds for the
unshifted quantities of \eqref{e:flight}. Initially
the three depths exceed a fixed multiple of their
unshifted values. The comparison persists with at
least half this multiple since the total cost in the
comparison factor is bounded by
\[
 \sum_i\frac{\Pi(j(i))P_i}{rD_{j(i)}}\le
           C\log(2+r)/r+C r^8 e^{-r^\delta/2} .
\]
Here each unshifted depth is $\ge rD/\Pi(j)$ and
the ratio of adjacent scales and $1/v$ cost only
polynomials in $j$. Thus the centres are strictly
ordered. By the retained lower bounds for the flags
each shift costs at most $rD\Pi(j)$. Transporting
the translations to the current intercept costs
$\Pi(k)D_j/D_k$ from era $k$. Using $2\ell_1=z_i$
then gives
\begin{equation}\label{e:ordered-centres}
 \frac{(rD)^2}{\Pi(j)}\le t_i,\ t_{i+1}-t_i\le
             (rD)^2\Pi(j),\qquad |\ell|\le rD\Pi(j)
\end{equation}
on the intervening line. The first centre after $T_b$
retains the margin $cR_0^2$ by \eqref{e:thin-jets}.

\subsection{Recovery of the analytic solution}

We check that these centres describe the Cauchy solution.
In each of the cubes of Section~\ref{s:analyticball}
use the deep representative before reversing the common
word. For $D'=rD_j$ the preceding observation scale
$Q'$ in \eqref{e:scattering-limit} is between
$(D')^{0.85}$ and $(D')^{1.01}$ by \eqref{e:ordered-centres},
using $R_0$ on the first interval. The sum through
height $(Q')^3$ therefore has error below $e^{-(D')^{2.05}}$.
The change to the incident line costs $CD'$ in the
weight matrix, with height at most $(D')^5$. The
inner weights are all present by \eqref{e:extreme}.
Reflection covariance applies to the deep representative
since it is exactly the free translate of the forward
word on the inverse representative. Any intermediate
failure of a triangular pivot can be bypassed by
computing the rational identity in the rotated labels.

In the characteristic coframe the log norms of the
rows, inverses and determinant are bounded by $(D')^{1.1}$,
by the polynomial bounds on translations above and
\eqref{e:active-estimates}. The cost per derivative
is bounded by $\exp(Cr^8)(D')^C$ on smaller disks.
At the first centre the inactive rows are exponentially
small by the initial depths. Apply \eqref{e:two-depths}
at each centre. The exterior products decay at rates
$\ge1/(D'\Pi(j))$ and so do the two decreasing twists.
Estimate the one increasing twist backwards from the
next prescribed centre. Each half interval in
\eqref{e:ordered-centres} restores a factor
$\exp(-D'/\Pi(j))$, absorbing the derivative costs
at the centre. This gives the inactive bound
$e^{-(D')^{0.98}}$ also for the mixed curls by
\eqref{e:cross-twist}. At order $k$ the inactive
contribution in \eqref{e:inactive-sum} is bounded by
\[
 \exp\{C(k+1)(r^8+\log D')-(D')^{0.98}\max(1,2k/3-3)\}.
\]
Here the finite list of velocity divisors is controlled
by \eqref{e:quadratic-divisors}. The original error
absorbs the coframe changes. The pure active term thus
gives positivity and the single pulse estimates with
error $e^{-(D')^{0.9}}$. The first interval uses the
incoming side in the gap at $T_b$. In physical coordinates
we can retain disks of radius
$e^{-r^{10}}(R_0+\sqrt{t-T_b})^{-C}$. The integrated
future speed is below a tenth of this radius. The
domains of dependence fit together as in the proof of
Proposition~\ref{p:real-dichotomy}.

\subsection{Reference populations}

Use the dyadic construction of the inverse positions
in Section~\ref{s:ordinarylaunch} and the volume argument
in Section~\ref{s:ordinarymatching}. In the normal
graph we take the same analytic input on all
bands. At time $t\asymp P^2$ the depth $H$ is
comparable to $P$ up to powers of
$\log P$ by \eqref{e:ordered-centres}. The disk cost
$C(r^{10}+\log P)$ is absorbed by $H^{0.5}$.
The crossing and volume arguments now give the asserted
compact populations. For asymmetry impose
$\det\dd\mathcal Q\ne0$ at one regular point by a
finite Fourier variation. Analyticity gives the conclusion
on the entire development as in Section~\ref{s:regularcontact}.
By \eqref{e:windows} with $S=1$ we may occupy one real
coefficient in each of infinitely many separated windows
to any fixed small positive fraction of the window norm,
choosing the signs to increase its modulus. A smaller
ball has infinite norm at every larger radius also for
the physical data by the affine inverse.

For convergence in $X$ within this ball, interpolation
gives convergence at every strictly smaller analytic
radius, hence on the interior strips used in
\eqref{e:thin-match}. The representatives at each finite
scale and all jets at fixed $U$ converge there.

We give the extension across angles, keeping finite
Gevrey order. Retain a common compact subset of the
allowed $\sigma$'s, with arbitrarily small further loss,
at which the original set fills at least half of every
sufficiently small centred interval, uniformly in the
centre. This follows from the density theorem. Write
$X_d$ for the resulting positions
$(s_1,S_d(s_1,\sigma,s_3),s_3)$ on inner compact boxes.
Since $S_d-\sigma$ has small Lipschitz constant, at
each point of $X_d$ a fixed positive fraction of every
small ball consists of positions from the original set,
uniformly for the data.

In fact on the retained part $X'_d\subset X_d$
passing the reflection tests we obtain
\eqref{e:gevrey-free} with $S=1$. We explain the
comparison of the two kinds of finite representative
needed for this sharper bound.

Use $l,P,K,a_l$ of Proposition~\ref{p:gevrey-free}
with $S=1$. Through $P^2\le t\le8P^2$ the scales
$D'=rD_j$ are between $P/\Pi(\log P)$ and
$P\Pi(\log P)$ by \eqref{e:ordered-centres}.
At each retained point take an integer deep cut
in $[P^2,5P^2/4]$, with a gap of length at least
$P^2/\Pi(\log P)$ to the centres and all spatial
factors below $e^{-P^{0.94}}$. Such cuts exist
by the same spacing and decay bounds.

Use the representatives of Section~\ref{s:analyticball}
at the first observation scales $Q\ge(D')^2$,
returned to the original order. At nearby points of
the original set they agree with $g$ through
$C(1+\log P)^3$ derivatives within $e^{-P^{3.5}}$,
by the comparison after \eqref{e:thin-match}.
They are bounded on disks of radius $P^{-C_r}$
since the inverse common word is fixed for fixed $r$.
On an overlap about retained points at distance
$O(a_l)$ the representatives therefore agree within
$e^{-P^3}$ on any fixed enlargement of that scale.
Indeed truncate their difference at degree
$\lceil P^3\rceil$, with error $e^{-c l P^3}$.
Interpolation from the positive fraction of the real
ball above costs only $e^{C P^3}$ by the argument
of \eqref{e:cutoff-relative}.

In particular a common representative works through
the whole time band. Transport and recomputation of
the word cost $e^{C_r P^2(1+\log P)^3}$ in the first
variation, allowing for the Cauchy costs on the
$a_l$ disks, by \eqref{e:row-reflection} at the
centres. The disks \eqref{e:analytic-disk} give
relative bounds and variation of centre times less
than one there. Thus nearby retained points use
the same lines at the chosen deep cuts.
The original velocities have angle within
$e^{-P^3}$ of $E_*$ at the chosen point and
derivatives bounded by $P^{C_r}$. On the $a_l$
disk their null equation holds to accuracy $e^{-C'l}$
for any fixed $C'$. One can use the matching of the
fixed jets with those of $g$ and Taylor expansion
on the polynomial disks. This permits all the
divisor estimates of Proposition~\ref{p:gevrey-free}
by increasing $b$ in \eqref{e:gevrey-disk}.

At the chosen cut use the actual analytic solution
with $\mathcal I_K$, and undo the word as in
\eqref{e:gevrey-recovery}. The new representative
agrees with the preceding one within $e^{-P^{2.01}}$
on the disk. Indeed in the metric comparison above
all terms through spatial degree $2\lceil P^{5/4}\rceil$
are present. Their heights before changing the
incident line are $O(P^{5/4}D')<(Q')^3$.
At the cut the omitted terms cost
$O(e^{-P^{2.1}})$ by the deep factors. The original
error $e^{-(D')^{2.05}}$ pays for the frame change,
the inverse at the lower degree, compatibility with
degree $2K$ and reversal. These estimates allow
any fixed number of derivatives on inner disks.

Cover $X'_d$ by grids of mesh a small multiple of
$a_l$, using one such representative at a meeting
point of each enlarged cube. On overlapping cubes
of consecutive grids the new representatives differ
by less than $e^{-cK}$ on the enlarged disks.
Indeed change the order at the earlier of the
two deep times and propagate to the later one,
as in \eqref{e:gevrey-recovery}. The comparison with
the common representative just proved ensures
the hypotheses through all intervening passages.
For two cuts in the same interval one may start
at either earlier time. No frequency changes
are needed for this analytic solution.

Use partitions on the grids made by convolving
the cell indicators with the bumps at the end of
Proposition~\ref{p:gevrey-free}. Keep only terms
near $X'_d$. Add to the first partition average
the successive differences times the product of
the two partition functions on each overlap.
The finite sums telescope near $X'_d$. Their jets
there converge to those of $g$ by the comparison
at each cut, and the same summation gives
\eqref{e:gevrey-free}. Thus we can apply
Proposition~\ref{p:power-disks} and obtain the
launch estimates of \eqref{e:fine-orders} as well.

For any fixed number of grids keep the old cubes,
representatives and cut times for nearby data,
with a further mesh of room. Uniform convergence
of positions at the same parameters follows from
pointwise convergence and the Lipschitz bound.
Use the subsets paired by these parameters as
described below. The estimates persist on the
continued finite domains, so an increasing number
of common grids gives smooth convergence with
the same bound.

On this extension of $g$ take the ratio of the last
two velocities giving $U$. Its derivative in the second
coordinate is $h(1+O(e^{-cr}))$ on $X'_d$ by the Whitney
comparison in Section~\ref{s:analyticball}. Hence
inversion at fixed $s_1,U,s_3$ gives the required
extensions of $S_d$, of every Gevrey order above two and
converging smoothly on a common neighbourhood.
The position matching uses $S_d\circ S_0^{-1}$ in
the second coordinate. This also gives the regularity
of the identification claimed in
Section~\ref{s:ordinarymatching}.

Keep the rotation as an auxiliary variable on a compact
set of successful tests for $d_0$ with strict finite
margins. Retain labels where its section has at least
half the available measure, doubling the loss at most.
Any fixed finite number of the tests holds there for
nearby data, with smaller margins. The later deletions
have uniformly summable volumes in the product. Hence
the labels for which \emph{no} common rotation remains
cost $o(1)$ by Fubini. The normal graph and terminal
momentum tests have the same finite continuity and
uniform tail property. Taking compact subsets and
using the two launch maps in Section~\ref{s:ordinarymatching}
proves the analytic assertions of
Theorem~\ref{t:ordinary-balls}.
\section{Summable changes of shape in the analytic ball}\label{s:analyticlaws}

The two receding lengths on an ending section determine
both the curvature and the remaining lifetime. We first
give an estimate that keeps the effect of a long era
summable. An arbitrarily small additional volume loss
is allowed in this section.

\subsection{An identity at the last letter}

In the notation of Section~\ref{s:analyticcentres} the
three root speeds multiplied by $2r/\lambda$ are
\[
 B_i=4u/D,\qquad C_i=(4u-2)/D,\qquad X_i=W_i-W_{i+1},
                   \qquad W_i=2/D=B_i-C_i .
\]
In particular $X_i=0$ except at the last subtraction
and $W_i\le C_i$. For a prefix of $N$ passages put
\[
 S_N=\sum_{i\le N}(B_i\log|F_i|+C_i\log|M_i|+X_i\log|K_i|).
\]
Use $c_N=f_N-\min(m_N,f_N)$ at its end. By
\eqref{e:active-estimates} and summing the differences
of the $W_i$,
\[
 \sum_{i\le N}X_i k_i\le
      \sum_{i\le N}(X_iP_i+(W_i-W_{N+1})c_i).
\]
Consequently
\[
 S_N+\sum_{i\le N}\big(W_i f_i+(C_i-W_i)c_i\big)
                                      \le C\sum_{i\le N} B_iP_i .
\]
As $0\le c_i\le f_i$ this controls also $\sum C_i c_i$.
Since $|\log|F_iM_i|+c_i|\le CP_i$ it follows that
\begin{equation}\label{e:paired-weights}
 \begin{split}
 &\sum_{i\le N}
 \big[W_i(|\log|F_i||+|\log|M_i||)+C_i|\log|F_iM_i||
                                      +X_i|\log|K_i||\big]\\
 &\hspace{25mm}\le C\Big(-S_N+C'\sum_{i\le N} B_iP_i\Big),\\
 & S_N=-2\langle (r/\lambda)\nu_{\rm end},
                         H\log|T_{\rm end}|\rangle .
 \end{split}
\end{equation}
The identity follows by pairing \eqref{e:flags} with
the reflected velocity using $H$ of Section~\ref{s:flags}.
Each step adds $-\rho((r/\lambda)\nu)\log|k_\rho|$
to the pairing.

Apply this calculation starting at $J$ with the original
weights and the flags restarted at one. Through the end
of era $j$ the final normalized velocity is $O(1/D_j)$.
By \eqref{e:thin-integral} the integral of $|S_N|$
is $\le C e^{-r^\delta/2}$. The $B_iP_i$ sum from $J$
is bounded by $\sum_{j\ge J}\Pi(j)(r^8+\log r+j)/D_j$
and satisfies the same bound. Integrate, take the
monotone limit of the left side and apply Markov's
inequality. Including the common prefix gives, with
$\omega_i=u/D$,
\begin{equation}\label{e:summable-shifts}
 \sum_i\big(|z_i|/D+\omega_i|p_i|+X_i|x_i|+\omega_iP_i\big)
                                           \le C\log(2+r).
\end{equation}
Here $p_i=z_i+y_i$ retains the cancellation between
the first two translations of a long era.

\subsection{A contraction at the end of an era}

Set
\[
 \Gamma_i=-\langle (r/\lambda)\nu,\ell\rangle
             =(u^2d_i+e_i-u z_i)/D,\qquad
 G_j=\Gamma_{\text{first passage of }j}.
\]
The change of $\Gamma$ in a flight is
$(B_i z_i+C_i y_i+X_i x_i)/2$. Thus $\Gamma$ has
total variation $O(\log(2+r))$ and $G_j\asymp r$.
Since $\omega_i-\omega_{i+1}=1/D$ and
$z_i-z_{i+1}\le |p_i|+CP_i$, summation by parts through
era endings gives
\[
 \sum_i\omega_{i+1}|z_{i+1}-z_i|
 +\sum_j\left(\max_{i\text{ in }j}\omega_i|z_i|
       +\frac{\max_{i:\,j(i)\le j}|z_i|}{D_j}\right)
                                  \le C\log(2+r).
\]
For the boundary term use $\omega_i\le2/D$ at the last
letter, summing within an era up to that letter. For the
last maximum use $\sum_{j\ge k}1/D_j\le C/D_k$.
In particular $\sum_{\rm last}|x_i|/D\le C\log(2+r)$
by \eqref{e:active-estimates} even at small $X_i$.

Let $a_j=\lfloor u_j\rfloor$, $x_j^*=u_j-a_j$,
$\xi_1=2/U$, $\xi_{j+1}=1/(a_j+\xi_j)$. There are
$b_j\ge0$, $\sum b_j\le C\log(2+r)$ such that for each
$u=u_j-l$,
\begin{equation}\label{e:ending-shape}
 u^2\left|\frac{d_i}{D}-\frac{G_j}{u(u_j+\xi_j)}\right|
 +\left|\frac{e_i}{D}-\frac{G_j(\xi_j+l)}{u_j+\xi_j}\right|
                         +\frac{u|z_i|}{D}\le b_j .
\end{equation}
Indeed $A=ud_i/D$ increases by $\delta_i/D$ within
an era by \eqref{e:signed-centres}. The sum of
$\omega_i|\delta_i|$ over these steps is $O(\log(2+r))$
since $\omega_i/\omega_{i+1}\le2$. At the end, $v=x_j^*$,
\[
 A_{\rm next}=v\left(\Gamma_i-vA+
                     \frac{u z_i+p_i+v\delta_i+x_i}{D}\right).
\]
The model $G_j/(u_j+\xi_j)$ obeys this update with
$\Gamma_i$ and $G_j$ replaced by $G_{j+1}$ and no shifts.
In the error weighted by the new $u_{j+1}=1/v$, the old
weighted error has factor $v/(1+v)\le1/2$. The term
with $z_{i+1}$ costs $\omega_{i+1}|z_{i+1}|/2$.
All additive errors are therefore summable. The initial
weighted error is $O(\log(2+r))$ by the initial intercept
and $e=2d$ before translation. Sum the contraction and
recover $e_i$ from $\Gamma_i$ to obtain \eqref{e:ending-shape}.

\subsection{The two observations}

At the actual ending use $D_{\rm vol}=-\log\widetilde N$,
$E_{\rm inv}=\log(D_*/\widetilde N)$ in physical units.
Then for the last passage $i$ of each era
\begin{equation}\label{e:ending-volume}
 \sum_{j\ge b}\frac{|D_{\rm vol}-d_i-e_i|
          +|E_{\rm inv}-\max(d_i,e_i)|}{D_j}\le C_r .
\end{equation}
Indeed the incident lengths are
$(z_i/2,-d_i-z_i/2,-e_i-z_i/2)$. Passing to the actual
crossing costs $\Pi(j)$ in the logarithms by the pulse
formula. The triangular frame, momenta and lower triangular
eigenframe matrix and inverse cost at most
$CP_i+C\max_{t\le i}|z_t|$ in positive logarithms, by
summing the increments of $p_\chi$ and using
$p_q=M-wp_\chi$. Use the determinant and
$D_*/\widetilde N=(\tr\gamma^{-1})^{1/2}$ in the
corresponding spatial coordinates. The fixed change of
units costs $O_r(1)$ and motion of the observer is covered
by the relative disks. This proves \eqref{e:ending-volume}.

Write $B_j=\frac14\log|\II|$,
$\mathcal L_j=\log(\tau_*/\tau_j)$ at the ending, with
$C_j,s_j$ as in \eqref{e:two_clocks}. Define
\[
 H(x,y)=(1+xy)\left(\frac{y}{1+x}+1-y\right),\qquad
 P(x,y)=1+\frac{\max(y,(1+x)(1-y))}{y+(1+x)(1-y)} .
\]
For $x=x_j^*$, $y=q_{j-1}/q_j$ we have
\begin{equation}\label{e:analytic-clocks}
 \begin{split}
 \sum_j\big(|C_j-\log(G_j q_j^2 H(x,y))|
                         +|\log(G_{j+1}/G_j)|\big)&\le C_r,\\
 \sum_{j\ge j_0}\big(|s_j-C_j-\log P(x,y)|
                 +|\mathcal L_j/B_j-P(x,y)|\big)&\le C_r .
 \end{split}
\end{equation}
The first line holds for both populations, the second
for the phase annuli. Here $j_0$ is large enough that
$B_j$ is uniformly positive.

To see this put $Y=\xi_{j+1}$ in \eqref{e:ending-shape}.
The two leading depths divided by $G_jD_j$ are
$Y/((1+x)(1+xY))$ and $(1-Y)/(1+xY)$. Replace $Y$ by
$y$ at cost $C/q_j^2$ and multiply by $(1+xy)^2$.
Their sum gives $H$, and adding their maximum gives
$HP$. Moreover $B_j=D_{\rm vol}+O_r(1+j)$ by the
curvature estimate, with $D_{\rm vol}\ge crD_j$
at late endings by the depth comparison and $z_i\ge-CP_i$.
This proves the first line.

For $I=\widetilde N^2/H_p$ in a band of size $T^2$,
\eqref{e:projective-motion} and the negative pair sums
give $-CT^{-0.95}\le(\log I)'\le-T^{-1.04}$.
Integration on one unit interval and then over dyadic
bands bounds $\int_t^\infty I/I(t)$ between a positive
constant and $C(1+T)^2$. Thus
$\mathcal L_j=2D_{\rm vol}+\log H_p+O_r(1+j)$.
For the phase populations the pairing tests give
$\log H_p=\log D_*+O_r(1+j)$, proving the second line.
For normals use $\widetilde N\le H_p\le C_r$ from
\eqref{e:projective-motion} to obtain
$\mathcal L_j\asymp rD_j$.

Hence both clock rates $(C_j-C_1)/j,(s_j-s_1)/j$ have
exponential concentration at $\hg$ by Theorem~\ref{t:laws}
and its proof for absolutely continuous angle marginals
of bounded density. For phase launches the empirical
and single ending laws of $\mathcal L_j/B_j$ are
\eqref{e:cdf} on every fixed positive volume subpopulation.
Indeed the natural extension density is
$(1+xy)^{-2}/\log2$ and its image by $P$ is the law
computed there. Finite digit approximation gives
exponential tails for fixed deviations of bounded
Lipschitz empirical averages, with an additional $O_r(1/n)$
error from \eqref{e:analytic-clocks}. For two matched
phase launches the changes in $s_j-C_j$ and
$\mathcal L_j/B_j$ are absolutely summable. The first
line also shows that the change in $C_j$ is a convergent
sequence plus a summable error.

\subsection{Reading the larger depth along a normal}

The initial hypersurface prescribes the momentum of a
normal observer. A spatial bracket relates its projections
at different endings and allows us to recover the distribution
from a single normal history.

\begin{proposition}\label{p:normal-empirical}
For the normal launches of the analytic ball put
$Z_j=\mathcal L_j/B_j$, $P_j=P(x_j^*,q_{j-1}/q_j)$ and
$E_j=|Z_j-P_j|+|s_j-C_j-\log P_j|$. Then
\begin{equation}\label{e:normal-average}
 \begin{split}
 \sum_{j\ge j_0}\dist(Z_j,[3-P_j,P_j])&<\infty
                                            \quad\text{almost surely},\\
 \Pr\left\{\sum_{j\in I} E_j>\epsilon |I|\right\}
           &\le C_\epsilon e^{-c_\epsilon |I|}
                                     \qquad(\epsilon>0)
 \end{split}
\end{equation}
uniformly in the datum and the finite interval $I$ of
consecutive indices $j\ge j_0$. Thus the empirical law is
\eqref{e:cdf}, with the joint laws at fixed translates
given by the same natural extension and exponential
concentration for fixed deviations of bounded continuous
averages. Almost surely the laws hold simultaneously on
all intervals with $|I|/\log(2+\min I)\to\infty$. On
matched launches the differences of $Z_j$ and of $s_j-C_j$
tend to zero in absolute mean on the same intervals.
\end{proposition}

Write $A_j=B_3$ on entry to era $j$. It stays fixed until
the last swap $X$. Write $\log^- t=\max(0,-\log t)$. In
this proof convergence to zero in frequency means that
for every $\eta,\epsilon>0$ the probability of exceeding
$\eta$ in modulus on more than $\epsilon |I|$ indices of
$I$ is at most $Ce^{-c|I|}$. Fixed translates and finite
sums preserve this property. We prove below that for each
fixed $h\ge1$
\begin{equation}\label{e:normal-twist}
 \frac{\log^-|\det(A_j,A_{j+h},[A_j,A_{j+h}])|}{D_j}
                   \longrightarrow0\qquad\text{in frequency}.
\end{equation}
Use the same rotated coordinates and hold the word fixed
in taking spatial derivatives. We work on the product with
the rotations of Section~\ref{s:analyticball}. Each
retained label admits at least half their measure by
Section~\ref{s:analyticcentres}, so estimates for the
observations pass to launch volumes by integration.

The terminal momentum $\pi$ of the normals has a smooth
extension with $\dd\pi=0$, $|\pi|\ge c_r$ on the retained
set. Indeed, with $v$ from \eqref{e:projective-motion},
\[
 \dot p_k=-v_0\partial_k\widetilde N
                      -\sum_a v_a p(\partial_k D_a).
\]
For given $v$ this is affine in $p$. On each band of
Section~\ref{s:ordinarylaunch} the map on momenta differs
from identity by $O_m(e^{-H^{0.7}})$ through each fixed
order $m$ in the exit position. The speed derivatives cost
$O_m(e^{-H^{0.8}})$ and those of the bounded projective
solution cost $O_m(e^{C_m H^{0.55}})$ by the disk bounds.
Cut off the affine increments at the same edges as the
position inverses. The compositions converge smoothly and
preserve the initial momentum margin at $T_b$. Each finite
graph near a retained point is the image of the closed
initial graph under the symplectic flow, giving closedness
there in the limit.

Set
\[
 \beta_j=D_j^{-1/20}+D_j^{-1}\max_{j(i)\le j} f_i .
\]
Then $\sum\beta_j<\infty$ by \eqref{e:summable-shifts}
and $\sum_{j\ge k}1/D_j\le C/D_k$. At the last passage $i$
of era $j$, both $g=\pi(A_j)$ and $g=\pi(B_{2,i})$ satisfy
almost surely, for all late $j$ and integers
$D_j^{1/2}\le k\le D_j^2$,
\[
                |g|\le e^{-k}\quad\Longrightarrow\quad
                             |\partial g|\le e^{-k/4}.
\]
Indeed use the frame representatives on \eqref{e:analytic-disk}
with error below $e^{-D_j^3}$ through first order. On a
coordinate line with second derivative bounded by $M\ge1$,
the length where $|g|\le b$, $|g'|\ge a$ is at most
$C(1+M/a)b/a$, by subdivision at length $a/(2M)$.
Here $M$, the number of boxes and the number of words
cost at most $e^{C_r j}$, so $b=2e^{-k}$, $a=c e^{-k/4}$
give exceptional volumes $\le C e^{-c2^{j/2}}$.

Apply this with $k=\lfloor 8\beta_jD_j\rfloor$.
If both values were this small then $|\pi(B_1)|\ge D_j^{-C_r}$
by the frame bounds. But
$[A_j,B_{2,i}]=-F_i B_1+(B_{2,i}w)B_{2,i}$,
$|F_i|\ge e^{-\beta_jD_j}$ and $\dd\pi=0$ would contradict
the derivative estimates. Moreover
\begin{equation}\label{e:normal-projection}
              D_j^{-1}\log^-|\pi(A_j)|\longrightarrow0
                          \qquad\text{in frequency}.
\end{equation}
Indeed if $|\pi(A_j)|\le e^{-\eta D_j}$ on $\epsilon |I|$
indices, discard the first $\epsilon |I|/4$ indices of
$I$. The derivative tests hold thereafter except at
exponentially small probability in $|I|$. Some gap
$1\le h\le4/\epsilon$ still occurs between at least
$c_\epsilon |I|$ consecutive pairs of small values when
$|I|$ is large. Closedness gives
\[
 \pi([A_j,A_{j+h}])=A_j\pi(A_{j+h})-A_{j+h}\pi(A_j).
\]
Expanding the determinant along $\pi$ now bounds it by
$e^{-\eta D_j/6}$ for all late such pairs. Apply
\eqref{e:normal-twist} for the finitely many possible gaps.

To pass to the event write $d^0,e^0$ for the two leading
depths after \eqref{e:analytic-clocks}, including $G_jD_j$
and using $Y=q_{j-1}/q_j$. Allow errors $O(\epsilon_j D_j)$
in logarithms, for a summable sequence $\epsilon_j$ covering
$\beta_{j-1}+\beta_j$ and the errors in \eqref{e:ending-shape}
and \eqref{e:ending-volume} after normalization. The last
incident frame gives the two components of $p$ contributing
to $H_p/\widetilde N$ at these depths, up to factors
$e^{O(\epsilon_jD_j)}$, as
\[
 e^{d^0}p(B_{2,i}-L_{32} A_j),\qquad e^{e^0}p(A_j),
             \qquad L_{32}=\frac{K}{2(\nu_3-\nu_2)} .
\]
Here $K=p_w$ on incidence. Invert the lower triangular
eigenframe in \eqref{e:spectral-mixed} and use the pulse
comparison as in \eqref{e:ending-volume}. The first component
costs only $e^{O(\epsilon_jD_j)}$. Replacing each pairing by its
terminal value costs at most
$\exp(-\min(d^0,e^0)+O(\epsilon_jD_j))$ before the displayed
depth factors. Indeed the remaining change of position and
momentum is $\le D_j^{C_r}D_*(t)$ at the event. The first
spatial derivatives of the speeds cost a polynomial times
$D_*$ on the relative disks. The logarithmic time derivative
of $D_*$ is a weighted directional average of the symmetric
part of $\tau I-L^t$ and is $\le -T^{-1.04}$ up to an
exponentially small spatial drift on the band of size $T^2$.
Integrate as for $I$ above and use \eqref{e:ending-volume}.
The coefficients of the two directions and first derivatives
cost $e^{O(\epsilon_j D_j)}$ by \eqref{e:active-estimates}.

Thus $\log(H_p/\widetilde N)$ lies between the lesser and
greater depth to this accuracy. For the lower bound use
the simultaneous projection test and the inverse triangular
change when $\min(d^0,e^0)>C\epsilon_jD_j$, and otherwise
use $H_p\ge\widetilde N$. This proves the summability in
\eqref{e:normal-average}. Restrict now to $Y\in[\delta,1-\delta]$
so that the lesser depth is $\ge c_{r,\delta}D_j$.
If $e^0\ge d^0$ use \eqref{e:normal-projection} directly.
If $d^0>e^0$ then $Y>1/2$ and $a_j=1$. The passage follows
the preceding $X$ immediately, so by \eqref{e:spectral-increments}
\[
           B_{2,i}-L_{32} A_j=A_{j-1}/J_{X,j-1} .
\]
Here $J_{X,j-1}$ is the completed jump, with logarithmic
cost $O(\epsilon_jD_j)$. Use \eqref{e:normal-projection}
one era earlier. In both cases the normalized error in
reading the greater depth tends to zero in frequency,
since $\sum\epsilon_j\le C_r$. The omitted fraction can
be made arbitrarily small except at exponentially small
probability by finite word approximation and the estimates
after \eqref{e:spectral-width}. Indeed a long fixed past
determines $Y$ up to a uniformly small error. The same
estimates apply on every interval by Gauss invariance and
the bounded angle densities. Since $Z_j$ is bounded above
and away from zero this gives \eqref{e:normal-average}.
Approximation on finite digit blocks gives the joint
laws, discarding large digits by the same estimate for
their frequency. Summing the probabilities over intervals
of length at least $C_\epsilon'\log(2+\min I)$ and taking
countably many tolerances and a dense set of continuous
tests gives the almost sure assertions. The matching maps
preserve null sets and the two copies of $P_j$ agree.

\subsection{Small values of the twists}

We prove \eqref{e:normal-twist}. The argument uses the
reversibility of a complete era. Very small values recurring
at positive frequency would give a recurrent system of
differential relations on the spatial jets. On returning
to such a system, the growth of $D_j$ reduces the normalized
logarithmic loss.

Let $\mathbf z_j$ consist of the spatial jets of
$(q,w,\chi,p_q,p_w,p_\chi,\nu)$ at era entry. We have
$\mathbf z_{j+1}=\Phi_{a_j}(\mathbf z_j)$ where $\Phi_a$
applies $a$ pairs $ZY$ followed by $X$. Each letter is a
rational involution by \eqref{e:spectral-reflection}.
For an integer differential polynomial $R$ use the size
$m$ given by the maximum of its order, degree and
$\log(2+\|R\|_1)$ in coefficient norm. Write
\[
 v_j(R)=\min\{D_j^{1/20},D_j^{-1}\log^-|R(\mathbf z_j)|\}
\]
with the upper value at a zero. We record three estimates.

First, for each fixed $R$ the numerator and denominator
of $R\circ\Phi_a^{\pm1}=N/H$ can be taken of size
$\le(1+a)^C$, with
\begin{equation}\label{e:jet-value}
 |\log|H||\le(1+a_j)^C C_r\beta_j D_j
\end{equation}
on the actual entry or exit jets for $a=a_j$. Indeed
all velocity matrices within this word or its reverse
have polynomial size in $a$ since $ZY$ takes $f(u)$
to $f(u-1)$ and its three coefficient vectors form a
basis. Restart \eqref{e:flags} at one in each direction.
All flag degrees and orders are polynomial in $a$. The
polynomials are integral by clearing the successive
divisions, since each divisor is primitive by
\eqref{e:flag-test}. To bound their coefficients use
independent jets through twice the word length at the
origin in a polydisk of radius $e^{-(1+a)^B}$ about
\eqref{e:flag-test} with zero velocity. Their Taylor
polynomials differ from this fixed solution by at most
$Ce^{-(1+a)^B}$ on a fixed spatial disk. Each letter
multiplies the error by at most $C(1+a)^C$ on losing
$c/(1+a)$ of the radius. For large $B$ all factors
stay near one, so the log moduli of the flags are
polynomially bounded by the velocity matrices acting
on \eqref{e:flags}. Cauchy estimates and translation
to zero give the coefficient bound. The coframe and
active factors are short quotients of these polynomials.
Sum the increments of $p_q,p_\chi$ first and then those
of $p_w$ in \eqref{e:spectral-increments}. Thus a fixed
power of the product of all prefix flags suffices for
$H$, also after fixed differentiation. Now use
\eqref{e:active-estimates} in \eqref{e:flags} for
\eqref{e:jet-value}, since each active factor is unchanged
by its own letter.

Second, for each fixed $A$ and $R$, almost surely for
all late $j$,
\begin{equation}\label{e:jet-differentiation}
 \begin{gathered}
 \log^+|\partial^\alpha\mathbf z_j^{(0)}|\le C_r\beta_jD_j,\qquad
 v_j(\partial^\alpha R)\ge v_j(R)-\beta_j,\qquad |\alpha|\le j^A ,
 \end{gathered}
\end{equation}
where the superscript denotes the undifferentiated variables.
On \eqref{e:analytic-disk} the representatives satisfy
the first bound by the same sums of increments and Cauchy.
Their jet errors through $j^A$ are below $e^{-D_j^3}$.
Indeed in the comparison after \eqref{e:thin-match} one
can take $(1+\log Q)^{A+5}$ derivatives. With $m$ extra
derivatives the filter degree is $O(Q^3+m)$ and the
additional Cauchy and product costs have logarithms
$O_r(m\log(Q+m))$, absorbed in the same strict powers.
Reversing the common prefix still gives error
$e^{-(rD_j)^{7/2}}$. Differentiating the prefix flags
and short quotients uses log cost $\le D_j^2\Pi_{r,A}(j)$
by \eqref{e:flag-height}, \eqref{e:thin-jets} and the
retained lower bounds for the original flags.

On one cylinder take $D$ comparable to $D_j$ by
\eqref{e:dual}. Subdivide into real cubes of side
$e^{-D^{2/3}}$ and use one representative in each
occupied cube. Its value under $R$ has log upper bound
$O_r(D)$ on the polynomial disk. On the doubled complex
cube the Taylor polynomial of degree $\lfloor D^{1/2}\rfloor$
has error below $e^{-D^{1.1}}$. Except on a fraction
$e^{-D^{1/10}}$ of the real cube the polynomial is at
least $e^{-D^{3/4}}$ times its complex supremum in modulus.
Indeed interpolation from relative volume $\theta$ costs
$(C/\theta)^{Cn}$ at degree $n$. Take fibers of relative
length at least $\theta/2$ over a base of relative volume
at least $\theta/2$ and iterate the one dimensional Lagrange
formula at $n+1$ points separated by $c\theta/(n+1)$.
The total cube volume per cylinder is bounded and the
number of cylinders is $\le e^{Cj}$ by \eqref{e:arithmetic}.
The losses are summable. Cauchy on the cube now costs
$O_A(j^A(D^{2/3}+\log j))$ in the logarithm, proving
\eqref{e:jet-differentiation} simultaneously for the
countable tests.

Third, fix a nonempty digit word $V$. Write $A_W$ for
$B_3$ after an arbitrary word $W$, starting at the current
jets, and $A=A_\varnothing$. Take $R_*$ to be the cleared
numerator of $\det(A,A_V,[A,A_V])$, and $R_W$ that of
$R_*\circ\Phi_W$, including $R_\varnothing=R_*$. Clear
only the successive flag denominators above, so $R_W$
vanishes whenever $W$ is defined and $R_*$ vanishes at
its output. For every fixed $W$ we claim
\begin{equation}\label{e:word-numerator}
                  \sup_j\mathbb E\,v_j(R_W)\le C_{r,W,V}.
\end{equation}
To see this, append $WV$ at the tangent point of
Section~\ref{s:analyticball}, even when the appended
digits differ from the actual ones. Put $D=D_j$ and
start $(P,Q)=D^{-1/2}(u_j,1)$. Each digit $a$ takes
this pair to $(Q,P-aQ)$, since the entry velocity
times $r/\lambda$ is $(PQ,-Q(P+Q),-P(P+Q))$.
No speed ordering is needed. In the original coordinates
the bounds preceding \eqref{e:tangent-tail} persist for
these finitely many letters. Indeed the speed and its
first two angle derivatives cost $D^{-1+o(1)},D^{o(1)}$,
$D^{1+o(1)}$ by the same linear forms. Thus the jumps
cost $D^{-1+o(1)}$, preserving tangency to $O(D^{-1/2})$,
and
\[
 |\partial J|\le D^{1/12+o(1)},\quad
 |B_3J|\le D^{-1/3+o(1)},\quad |\partial C|\le D^{5/12+o(1)},
 \quad |\Delta K|\le D^{-11/12+o(1)} .
\]
In particular $F,M,K$ retain fixed margins.

Index the suffix $V$ from zero just after $W$ and denote
its successive second linear forms by $Q_l$, $0\le l\le h$.
Let $\widehat q_l,K_l$ denote $q,K$ at swap $X$ of
digit $l$, with subscript zero on entry to $V$. Then
\[
 \begin{split}
 A_{WV}&=A_W-J B_2(\bar q),\qquad
 \bar q=\sum_l J_l \widehat q_l/J,\quad B_2(q)=\partial_z-q\partial_y,\\
 J&=\sum_{l=1}^h\frac{2\lambda}{rK_l}(Q_{l-1}^2-Q_l^2)
   =\frac{2\lambda}{rK_0}(Q_0^2-Q_h^2)+O(D^{-1-11/12+o(1)}),
 \end{split}
\]
where $J_l$ denotes the summand. The forms $Q_h,Q_0$
are independent since the lower left entry of a nonempty
digit product is nonzero by the continuant recurrence.
Thus $D^{1/2}(Q_0\pm Q_h)$ are nonzero integer linear
forms in $(u_j,1)$, of modulus at least $(1+j)^{-C}$.
Indeed near a fixed rational use one of its two finite
expansions and \eqref{e:arithmetic} on the next digit.
Hence $|J|\ge D^{-1-o(1)}$. The jumps give
$|\bar q-\widehat q_0|\le D^{-1+o(1)}$ and
$|A_W(\bar q-\widehat q_0)|\le D^{-1/3+o(1)}$ by differentiating
$\sum J_l(\widehat q_l-\widehat q_0)/J$, since each $B_3$ differs from
$A_W$ by $O(D^{-1+o(1)})$. By \eqref{e:twist} the
determinant at this suffix has modulus
$J^2(|F_W|+o(1))$ with $|F_W|\ge c$. Small rotations
preserve the bound up to constants by \eqref{e:flag_action}.
Indeed the $B_3$ lines are the common kernels of the
first two rows, the pivots stay bounded away from zero,
and rescaling two vectors multiplies their bracket
determinant by the square of the product of the factors.

For a bound independent of the starting era of a sample,
recover all momenta using only the flags at entry and
two additional swaps. Use superscripts for the swaps
applied in the indicated order. By \eqref{e:flags},
\begin{equation}\label{e:flag-momenta}
 \begin{split}
 K&=T_aT_a^X/T_b,\qquad M=T_b T_b^Y/(T_aT_c^2),\\
 p_\chi&=\frac{K(M^X-M)}{2X(\nu)}
        =\frac{T_aT_b^{XY}-T_a^XT_b^Y}{2X(\nu)T_c^2},
          \qquad p_q=M-wp_\chi .
 \end{split}
\end{equation}
Indeed $X$ adds $2X(\nu)/K$ to $w$ and fixes the momenta.
These are rational identities so the extra swaps need
no nonvanishing test. For $R_W(\mathbf z_j)=N_j/H_j$
in the original jets, $H_j$ now uses only fixed powers
of the three entry flags and $2X(\nu)$. At fixed $s_1,U$
on the complex strip we obtain
\[
       \log^+(|N_j|+|H_j|)\le C_{r,W,V}D_j,\qquad
       \log^-|N_j(s_3^*)|\le C_{r,W,V}D_j .
\]
For the upper bound use \eqref{e:flag-height} as in
Section~\ref{s:analyticball}, including fixed spatial
derivatives by Cauchy in the independent jets with
\eqref{e:thin-jets}. For the lower bound use the tangent
estimate just proved, the bounded factors there in
\eqref{e:flags} and the polynomial speed margin.
The strip argument of \eqref{e:thin-integral} bounds
the integral of $\log^-|N_j|$ by $C_{r,W,V}D_j$.
Integration in the remaining parameters proves
\eqref{e:word-numerator}.

\subsection{Loss under elimination of spatial derivatives}

Work in the polynomial ring over $\mathbb Q$ in the
spatial jets with its three commuting derivatives.
For each proper radical differential ideal $I$ there
are a finite set $G_I\subset I$ and a polynomial $S$,
all with integer coefficients, giving the following
estimates. When $I$ is prime we have $S\notin I$. Put
$v_j(I)=\min_{R\in G_I}v_j(R)$, including zero in the set.
For each fixed $A$, all late $j$ and every integer
polynomial $R\in I$ of size $m\le j^A$,
\begin{equation}\label{e:loss-ranks}
 \begin{split}
 v_j(R)&\ge v_j(I)-(2+m)^C(v_j(S)+\beta_j),\\
 v_j(R)&\ge (2+m)^{-C}v_j(I)-(2+m)^C\beta_j .
 \end{split}
\end{equation}
The first bound keeps the coefficient one away from
the zeros of $S$. The second controls large digits
even near these zeros. Both persist on enlarging $G_I$
inside $I$.

Order the jets by total order, then multi-index
lexicographically, then component. Rank a polynomial
by its highest jet (leader) and degree in that jet.
Successively take a nonzero $R_i\in I$ of least rank
among polynomials reduced with respect to earlier choices,
meaning no proper derivatives of their leaders and
strictly lower degree in each leader. The leaders $L_i$
increase and are incomparable under differentiation, so
the list terminates. Indeed an infinite sequence in
$\mathbb N^3$ has a coordinatewise nondecreasing
subsequence. Rank lists in lexicographic order, with
proper extensions lower, admit no infinite descent,
since successive entries would stabilize to an infinite
such list. The leading coefficients $c_i$ and
$s_i=\partial R_i/\partial L_i$ lie outside $I$ by
minimality. Use integer $R_i$ and take $S=\prod_i c_i s_i$.

For $R\in I$ of size $m$ one has
\[
        S^N R=\sum C_{i,\alpha}\partial^\alpha R_i
\]
with $N$, the orders, number of indices $(i,\alpha)$ and
sizes of the integer polynomials $C_{i,\alpha}$ bounded
by $(2+m)^C$. Here are the details of the cost.
Eliminate each proper derivative $T=\partial^\alpha L_i$
using $\partial^\alpha R_i=s_i T+Q_T$, keeping the left
side as an independent symbol. Give $\partial^\nu z_b$
positive integer weight $c\cdot\nu+d_b$ realizing the
jet order on the finite variables of the $R_i$. This
order persists under common differentiation. Thus in
each monomial of $Q_T$ every factor has weight below
$w={\rm wt}(T)$ and their sum is at most $w+C_0$.
For large $w$ the sum of squares is at most
$(w-1)^2+(C_0+1)^2<w^2$. Low weights cost a fixed
number of replacements by strict decrease. Hence in
any expanded monomial one starting factor costs
$O((1+w)^2)$ replacements. Each uses denominator $S$
with complementary factor $S/s_i$ free of proper
derivatives. There are at most $m$ starting factors
of weight $O(1+m)$ and each replacement costs at most
$e^{C(1+m)^2}$ in coefficient norm by Leibniz. This
gives polynomial size after clearing powers of $S$.
Extract a derivative of an $R_i$ from each term containing
a reserved symbol and restore the others. On the remaining
polynomial perform ordinary pseudo-division by the $R_i$
from highest leader down. Each leader takes at most
the current degree plus one steps, each increasing
degree and log coefficient norm by a bounded amount.
The reduced remainder belongs to $I$, hence vanishes
by construction. Complete the multiplier to a power
of $S$.

In particular prime differential ideals are countable
in number and satisfy the ascending chain condition.
For a prime, $S\notin I$ and the identity recovers $I$
from the finite list by saturation. A larger ideal of
the same rank list would admit the same choices and
hence be contained in $I$. Taking $G_I$ to include the
$R_i$, the identity and \eqref{e:jet-differentiation}
give the first line of \eqref{e:loss-ranks}, using a
larger fixed order exponent as needed.

For the second line descend in rank list. For each
factor $c_i$ or $s_i$, denoted by $c$, take the radical
$I_c$ of the differential ideal generated by $I,c$.
This is differential since the formal Taylor map modulo
the radical annihilates the ideal and has reduced target.
Its list has lower rank by the choice of $c$, or it
is the unit ideal with test $1$. Each member of $G_{I_c}$
has some fixed power in the differential ideal generated
by $I,c$. Include in $G_I$ the finitely many elements
of $I$ used in these expressions. By
\eqref{e:jet-differentiation},
\[
 v_j(I_c)\ge c_0\min(v_j(I),v_j(c))-C\beta_j,\qquad c_0>0 .
\]
If the $v_j(S)$ term in the first bound costs more than
$v_j(I)/2$, some factor has $v_j(c)\ge (2+m)^{-C'}v_j(I)$,
also with the truncation. Apply the second bound for
$I_c$ to $R\in I_c$. This proves \eqref{e:loss-ranks}
by finite branching and strict descent.

\subsection{Recurrence under the Gauss map}

Suppose $v_j(R_*)$ fails to tend to zero in frequency.
There are $\eta,\epsilon>0$ and intervals of lengths
$n\to\infty$ for which $v_j(R_*)\ge\eta$ at $\epsilon n$
or more indices with probability $\ge e^{-o(n)}$. Allow
the datum to vary with $n$. Discard the first
$\lfloor\epsilon n/2\rfloor$ indices and denote the
remaining interval by $J_n$. We can choose a label in
each exceptional event, on a subsequence, such that
\begin{enumerate}
\item the digit frequencies on $J_n$ tend to the Gauss
frequencies of every fixed word and the average of
$\log(1+a_j)$ tends to its Gauss mean,
\item \eqref{e:jet-differentiation} holds on $J_n$ for
each fixed $A,R$ eventually,
\item for each fixed $W$,
$\max_{i\in J_n}v_i(R_W)\le e^{o(n)}$.
\end{enumerate}
Indeed the complement of any finite set of tests at
fixed tolerances costs $Ce^{-cn}$. For the first use
the proof after \eqref{e:spectral-width}, also valid
for the digit logarithm since its image by $P$ is
Lipschitz. For the second use the cube estimates and
$D_i\ge2^{i-2}$. For the last use \eqref{e:word-numerator}
and Markov's inequality with threshold $e^{\delta n}$,
$\delta>0$. Take a diagonal sequence.

Now sample $j$ uniformly in $J_n$. Independently choose
$t$ uniformly on $[1/4,1/2]$ and set $s=n^{-t}$. For
all integer polynomials $R$ and fixed translates $k$
take a joint weak limit of
\[
       a_{j+k},\qquad \beta_{j+k}/s,\qquad v_{j+k}(R)/s
\]
in the countable product with infinity adjoined. We may
use almost sure convergence on a common probability space
by coupling finite partitions of decreasing mesh and
null limit boundaries with summable mismatch probabilities
on a subsequence. The limit is stationary by translation
of the sampling interval. Its digits have the two-sided
Gauss law. The second coordinate tends to zero in mean
by summability. Each last coordinate tends almost surely
to zero or infinity, since the chance of hitting a fixed
compact subinterval of $(0,\infty)$ is $O(1/\log n)$
conditionally on $j$.

At translate $k$ the polynomials with infinite limit
form a proper prime differential ideal $I_k$, clearing
fixed rational denominators. Indeed positive logarithms
are $o(D_{j+k}s)$ for each fixed polynomial, so addition
and products give the ideal and primality assertions,
and \eqref{e:jet-differentiation} gives closure under
differentiation. With positive probability $R_*\in I_0$.
At fixed translates the digits eventually stabilize and
the successive $D$ ratios stay bounded. Thus by
\eqref{e:jet-value} neither forward nor inverse
denominators vanish in the corresponding residue fields.
For a digit $a$ the relations of $\Phi_a$ applied to
the residue classes define a map $f_a$ on ideals, using
the fraction field of the quotient. Clearing denominators
shows $I_{k+1}=f_{\omega_k}(I_k)$ for the limiting digits
$\omega_k$. On their domains these maps are injective
and preserve inclusion in both directions by the same
numerator test with the inverse.

Let $p(\omega)$ be the countable conditional probability
vector of $I_0$ given the digits. Under the shift it is
pushed forward by $f_{\omega_0}$. Couple two digit sequences
with common nonnegative digits and conditionally independent
pasts. The $\ell^1$ distance between their vectors is
preserved by forward shifts. Its expectation tends to zero
by approximating $p$ in $L^1$ by finite window functions,
as the shifted sequences agree on growing windows. Thus
$p$ depends only on the future. The inverse gives dependence
only on the past. The natural extension density is equivalent
to product measure, so $p$ is constant. Consequently every
digit permutes the positive mass ideals preserving their
masses.

Choose a maximal such ideal containing $R_*$ by the
ascending chain condition. Its orbit $\cO$ is finite
by equality of masses and consists of maximal elements
of the support. From each $\mathfrak q\in\cO$ a forward
word $W$ returns to the chosen ideal, since inverse
permutations on a finite set are positive powers.
Then $R_W\in\mathfrak q$. Include this test in
$G_{\mathfrak q}$ and put
\[
 L_i=\max_{\mathfrak q\in\cO}v_i(\mathfrak q),\qquad
 Y_i=\log\max(1,L_i/s).
\]
By the third test $L_i\le e^{o(n)}$ throughout $J_n$,
so the minimizing tests avoid the upper truncation.
Take a minimizing $R$ for $\mathfrak q$ and write
$R\circ\Phi_{a_i}^{-1}=N/H$. Then
$N\in f_{a_i}(\mathfrak q)$ and
\[
 v_{i+1}(N)\le(D_i/D_{i+1})v_i(\mathfrak q)
                               +(1+a_i)^C C_r\beta_i .
\]
Use the second line of \eqref{e:loss-ranks} at $i+1$,
since $a_i\le Ci^2$, and take the maximum to obtain
\[
      L_{i+1}\le(1+a_i)^C
             \big((D_i/D_{i+1})L_i+\beta_i+\beta_{i+1}\big).
\]
Thus the positive increments of $Y_i$ at $i=j,j+1$
are uniformly integrable. They are bounded by
$C\log(1+a_i)+(\beta_i+\beta_{i+1})/s$, and the first
test gives convergence of the digit logarithm in law
and mean. Here and below we omit the last two indices
when sampling $j$, which leaves the same limit.

In the coupling, $L_{j+k}/s$ tends to infinity exactly
on $I_k\in\cO$, and to zero otherwise. Indeed divergence
for a test set forces its ideal inside $I_k$ by the
second bound in \eqref{e:loss-ranks}, hence equality by
maximality. On the orbit event only $I_k$ eventually
realizes the maximum. Now the digit is eventually fixed
and $v_{j+k+1}(S_{I_{k+1}})=o(s)$ by primality and the
choice of $S$. The first bound in \eqref{e:loss-ranks}
therefore gives
$L_{i+1}\le (D_i/D_{i+1})L_i+o(s)$ for $i=j,j+1$.
Since $D_{j+2}\ge4D_j$, the upper limit of $Y_{j+2}-Y_j$
is at most $-\log4$ on this invariant event of positive
probability and zero elsewhere. Uniform integrability
of the positive part makes the upper limit of the means
strictly negative. Yet summing over $j$ at fixed $s$ gives
a mean at least $-o(1)$ since the first two $Y_i$ are
$o(n)$. This contradiction proves $v_j(R_*)\to0$ in
frequency.

When the actual word of length $h$ is $V$, the denominator
in the definition of $R_*$ costs at most
$C_V D_j\sum_{i=j}^{j+h-1}\beta_i$ in absolute logarithm
by \eqref{e:jet-value}, since $D_{j+h-1}/D_j$ is bounded
on this word. Use $\sum_i\beta_i\le C_r$ and take finitely
many such words of arbitrarily large combined probability,
with the exponential frequency estimates after
\eqref{e:spectral-width}. This proves \eqref{e:normal-twist}
and completes the proof of Proposition~\ref{p:normal-empirical}.

\subsection{A common perturbation in each ordinary ball}

We now control \emph{each} late ending in all the
spaces of \eqref{e:ordinary-bounds}. At any fixed radius
$R'\ge R$ take the law of $X_1$ in Theorem~\ref{t:ordinary}
with the corresponding $S$, allowing $S=1$. For the
second weight use $W_n$ of Section~\ref{s:lastvolume}
at $R'$ in the same prescription. Thus in the four
functions the real coefficients before multiplication
by $W_n/\ell_n$ are independent uniform variables in
$[-1,1]$, up to a common scale. Write $\Xi$ for the
sample. Its support is compact at $R$ by
\eqref{e:fourier_radius} and \eqref{e:band-ordinary}.

The perturbation can be arbitrarily small and one sample
will work for many different data. Take a compact set
$\cK$ in $E$ with a uniform margin inside a ball of
Theorem~\ref{t:ordinary-balls}. Denote its covering
number at radius $e^{-s}$ in $E$ by $N_{\cK}(s)$.
Suppose for some $\eta>0$ that
\begin{equation}\label{e:sample-entropy}
 \log N_{\cK}(s)=
 \begin{cases}
   O\big(s^{1+3S}(\log s)^{-12-\eta}\big),&\text{Gevrey},\\
   O\big(e^{3x}x^{p-10-\eta}\big),\quad x=s^{1/p},
                                            &\text{second weight}.
 \end{cases}
\end{equation}
For example one may vary the data in a translate of a
bounded ball at \emph{any} positive radius with the
respective bounds
\begin{equation}\label{e:sample-orders}
 \|\nabla^m v\|_E\le C^{m+1}M_m
   \begin{cases}
       (\log(m+2))^{-a m},&a>4,\\
       (m!)^{-a/(p-1)},&a>3 .
   \end{cases}
\end{equation}
Thus the order $S$ or the power and leading constant in
$\log M_m$ can stay the same. This includes bounded
balls of every strictly smaller Gevrey order in the
first case and of every strictly larger $p$ in the
second.

Indeed in the Gevrey case use order $\lceil s\rceil$
to discard frequencies above $C' s^S(\log s)^{-a}$
with error $<e^{-s}/2$. Covering the remaining ball
costs $O(s)$ per coordinate in logarithms. For the
second bound take $3<a'<a$. With $y$ the logarithm
of frequency, the tail costs at most
$\exp(-(y+a'\log y)^p)$ for large $y$. Use order
$\lfloor p(y+a'\log y)^{p-1}\rfloor$ and
\eqref{e:power-dual}. Keep frequencies up to
$y_*=x-a'\log x+2$. At distance $l\le x/2$ below
$y_*$ a coordinate costs $O((1+l)x^{p-1})$ in
log covering number, allowing also $O(x)$ to obtain
the required accuracy in square norm. The unit band
there has $O(e^{3y_*-3l})$ coordinates. Lower bands
cost $O(s)$ per coordinate. Summing gives
$O(e^{3x}x^{p-1-3a'})$, as claimed.

Use independent samples also on the four auxiliary
functions of \eqref{e:eight}, with their respective
Sobolev normalizations and with a fixed small positive
scale. Keep their centre fixed in the preparation.

\begin{proposition}\label{p:sample-shifts}
Almost surely, simultaneously for all
\begin{equation}\label{e:sample-family}
                       w+\epsilon'\Xi,\qquad w\in\cK,\quad
                                  0<|\epsilon'|\le \epsilon_0
\end{equation}
with $\epsilon_0>0$ sufficiently small, at almost every
retained position the free jet $g$ at the original time
zero satisfies \eqref{e:jet_test} for all sufficiently
large eras $j$ with
\begin{equation}\label{e:sample-budget}
                    A=A_j=\exp(j/\log(2+j)).
\end{equation}
For a compact Lipschitz family of finite dimension or
under the bounds $\log N_{\cK}(s)=O(s^{1+3S'})$ with
$S'<S$ or $O(\exp(s^{1/p'}))$ with $p'>p$, respectively,
one may take $A_j=\exp((1+\log(2+j))^{10})$.
In particular every passage takes place. The absolute
logarithms of all active coefficients and the positive
logarithms of the coframe entries and momenta in era $j$
are eventually bounded by $A_j^2$. For $\epsilon'$ in a
compact set $I$ of the indicated punctured interval the
relative position volume failing the jet test at $j$
is at most $j^{-3}$ for all sufficiently large $j$,
uniformly over $w\in\cK$, $\epsilon'\in I$ and the choices of
retained sets in the construction.
\end{proposition}

We use the freedom to correct the constraints at an
\emph{early} time. A variation of the free data gives an
approximate variation in the vacuum constraints at a much
later time, in a gap that may follow an arbitrarily long
wait. We transport its tiny constraint error back along
with it. This avoids any requirement on the condition
number of a constraint inverse at the later time.
For the entropy estimate we will use only one coordinate
of the jet per position in the volume comparison.

\begin{proof}
Work with fixed margins inside the preparations. Constants
may depend on them and on $R',I$. Exhausting by countably
many such $I$ will suffice. In a small interior ball in
a cell we test many positions at once. A fixed finite
cover by these balls suffices. Put
\begin{equation}\label{e:sample-frequencies}
\begin{gathered}
 (L,\mu)=
   \begin{cases}
       (\lfloor c_0s^S\rfloor,s/20),&\text{Gevrey},\\
       (\lfloor c_0e^x\rfloor,s/x),\quad x=s^{1/p},
                                            &\text{second weight},
   \end{cases}\\
 \Lambda=\log L,\quad H=j+\Lambda,\quad
 M=\lceil H^3(1+\log H)^9\rceil,\\
 F=\delta L,\quad \rho=C_0M/F,\qquad
 N_*=\lfloor c_1 j^{-3}\rho^{-3}\rfloor .
\end{gathered}
\end{equation}
Here $s=A_j$ or later $s=A_j^{20}$. Take $c_0$ small
so that in raw base coordinates every independent
sampling interval through $L$ has length at least
$e^{-s+8\mu}$. This follows from the weights, since
$(x-C)^p=s-(pC+o(1))\mu$ for fixed $C$.
Take $C_0$ large, then $\delta,c_1$ sufficiently small.
The log cost of covering $\cK\times I$ at radius
$e^{-s-10\mu}$ is $o(N_*\mu)$ by \eqref{e:sample-entropy}.
Indeed in \eqref{e:sample-budget} we have $j\asymp
\log s\log\log s$, and in the second case
$(s+10\mu)^{1/p}=x+O(1)$. With the alternative $A_j$
the same conclusion follows under the indicated stronger
bounds since $j=s^{o(1)}$.
A bad set of position volume
$\gtrsim j^{-3}$ contains $N_*$-tuples separated by $10\rho$
of product volume at least $(c j^{-3})^{N_*}$. Indeed each
point already chosen excludes volume $O(\rho^3)$.

Fix first one position in such a tuple with $s=A_j$.
Use $g_P$ of Proposition~\ref{p:real-dichotomy} at a
deep time $t_P\in[P^2,5P^2/4]$ for the truncation $v_P$.
Here $P$ is dyadic starting at $P_0$, $K_P=\lceil P^{12}\rceil$.
We use
\begin{equation}\label{e:free-prefix-reading}
       g_P=S_P^{-1}\mathcal I_{K_P}(u_P(t_P)),
       \qquad S_P=F_{t_P}^0 S_w ,
\end{equation}
where $S_w$ acts on principal rows, $u_P$ is the Cauchy
solution and the result is converted back to triangular
variables near the initial flag. The time can be an
integer by the gap lengths in Section~\ref{s:flightdelays}.
In the real construction the free constraints at
$g_P$ have size $\le e^{-P^{12.6}}$
on smaller disks. The logarithmic width cost is
$O(L_P)$ as in \eqref{e:narrow-width}. The same convention
allows a further fixed number of disk reductions. Through
the word the number of steps is $O((1+\log P)^3)$.

For the analytic construction the same readings tend to
the jet of \eqref{e:thin-match}. Here are details so we
can use just one argument for all the weights. Use the
same truncations \eqref{e:dyadic-inputs}, choosing $t_P$
away from the known centres in Section~\ref{s:analyticcentres}
by at least $P^2/\Pi_r(1+\log P)$. The inactive and
active factors there are all below $e^{-P^{0.96}}$.
The finite representative of \eqref{e:scattering} at the
observation scale $Q'\ge P^{0.84}$ gives the expansion
through spatial degree $2\lceil P^{1.25}\rceil$ there
with error below $e^{-P^{2.04}}$ on disks of inverse
polynomial width in $P$. Indeed the tail estimate of
\eqref{e:scattering-limit} applies before replacing the
representative by its limiting jets. The required inner
weights fit through original height $(Q')^3$ since the
matrix cost is $O(P^{1.01})$, and the higher spatial
degrees have the bound of \eqref{e:inactive-sum} with
the depth $P^{0.96}$. The change to $v_P$ costs less
than $e^{-P^{90}}$ by the real interval estimate of
Section~\ref{s:thin}. Use \eqref{e:finite-inverse},
including its compatibility in order. At these cuts
\eqref{e:ordered-centres} bounds the log cost of the
row matrices by $P^{1.1}$, hence that of the entire
inverse word by $P^{1.2}$. Thus \eqref{e:free-prefix-reading}
agrees with the representative through each fixed order
within $e^{-P^{1.9}}$. The relative disks, next word
and centres persist by the same bounds. In particular
the proof of \eqref{e:real-increment} applies between
these cuts with the full $K_P$, giving the stronger
error \eqref{e:real-jet} on summation. We can start
this argument at any sufficiently large $P$.

\smallskip
\noindent\emph{The differential of the reading.}
Take $m=m_j$ of Section~\ref{s:hankel} and $P$ the
first dyadic scale $\ge H^{1.44}$. The inequalities
needed below are
\[
 \begin{gathered}
 L_P+\log M=o(\Lambda),\qquad (1+\log P)\Lambda=o(P^{0.7}),\\
 P^{2.08}+m(1+\log M)=o(M),\qquad
                   m\Lambda=o(P^3).
 \end{gathered}
\]
We claim that the differential
of $\zeta_m(g_P)$ jointly at the $N_*$ positions on the
raw Fourier modes through $L$ has a right inverse
of norm $\le e^{P^4}$. Here we vary $v_P$ in \emph{all}
these modes, including any above its original cutoff.
The positions, their possibly different times and
words are held fixed. Weight derivatives of order $i$
by $F^{-i}$, including in the prescribed jet. A right
inverse on unit weighted jets suffices since every unit
unweighted jet has weighted norm at most one.

For prescribed unit variations of the independent jets
use the linearized free recovery of Lemma~\ref{l:free_jet}
through $m+c$ orders with a fixed reserve $c$. Set all
extra independent entries to zero. The recovered
weighted jets cost $e^{o(M)}$. Indeed at order $i$ in
the momentum variables one needs only $i+1$ orders
of the other variables by \eqref{e:moment_product}
and the two transport equations. Products in solving
these equations have total differentiation order
$O(m+1)$ and at most $(C(m+1))^{C(m+1)}$ summands.
The bounded low orders and Cauchy costs
$O(L_P+\log(m+2))$ per order suffice since
$m L_P=o(M)$ for both weights.

Multiply the Taylor polynomial of this variation
by a cutoff equal to one near the centre and supported
on a ball of radius $\rho$. As in
Proposition~\ref{p:lastrank}, convolve an indicator with
$100M$ rectangles of width $1/F$ and then a Gevrey two
kernel of the same width in each coordinate. Weighted
derivatives cost $C^i$ through $100M$, allowing a further
$(l!)^2$ for $l$ excess derivatives. The polynomial
on this support costs $e^{C M}$ in these norms by
the exponential series.
Apply
\[
                     I-\mathcal P_0 D\mathcal F_0(g_P)
\]
with the free right inverse of Proposition~\ref{p:tri_inverse}
for the empty word. The flag margin \eqref{e:flag_det}
holds there at the original time. The free inverse uses
only the spatial action and the scalar displacement, so
this projection is exact on the background $g_P$ even
before imposing its constraints. Call the result $h$.
At the centre its independent entries agree with the
prescribed ones within $e^{-P^{12.5}}$ by the constraint
bound and the same recovery estimates.

On the true slice at $t_P$ use the variation
\begin{equation}\label{e:approximate-tangent}
                  v=D(\Phi^{[K_P]}\circ S_P)(g_P)h
\end{equation}
with the forward sums of Section~\ref{s:finiteinterval}.
For $0\le i\le10M$ it satisfies
\begin{equation}\label{e:return-cost}
 \begin{split}
  \|\partial^i v\|_\infty
       &\le F^i e^{C M},\\
  \|D\mathcal F(u_P(t_P))v\|_{C^{10M}}
       &\le e^{-P^{12.3}},\\
  \big|D(\zeta_m S_P^{-1}\mathcal I_{K_P})v
                         -D\zeta_m(g_P)h\big|
       &\le e^{-P^{12.3}} .
 \end{split}
\end{equation}
The last differential of the inverse is evaluated on the
true slice. To verify the bounds, differentiate each
reflection at its centre as in the proof of
\eqref{e:real-increment}. The matrix coefficients cost
$e^{CP^2}$ per step on disks with log width cost
$O(L_P)$, using the velocity gaps and the lower bound
on the active twist there. The inverse has the same
bounds. Thus the differential of the whole word costs
$e^{o(M)}$ with a loss of $O((1+\log P)^3)$ orders.
Indeed the log cost is $O((P^2+\Lambda)(1+\log P)^3)$.
In the product rule, positive orders on the background
coefficients of the composed operator cost a geometric
sum with ratio $P^C e^{C L_P}/F$ by Cauchy on the
inner disks. The same estimates hold relative to the
final principal coframe.

In this basis a differentiated spatial factor still
contains an optical row or a curl, by the row change
formula of Section~\ref{s:finiteinterval}. At degree
$2k$ the differential therefore has the additional
factor
\[
                  \exp(-2kP^{0.93}+C(k+1)(P^{0.4}+\Lambda)).
\]
A term uses at most $C(k+1)$ derivatives of the variation,
including any excess orders of the cutoff in this cost.
This proves the estimate for smooth variations through
the indicated finite orders by using their Taylor jets.
In the constraint comparison following
\eqref{e:translate-coefficient} each degree through
$2K_P$ contains a free constraint or its variation.
These are zero or have the stated smallness after
the word, by free transport and $D\mathcal F_0(g_P)h=0$.
For the inverse composition use the second identity
of \eqref{e:finite-inverse}. In both calculations the
remaining terms have degree $\ge cK_P$, by clearing
the fixed denominators or by Cauchy in the spatial
degree parameter. The true background differs from
the forward sum by $\le e^{-P^{12.7}}$. The cost of
$i\le10M$ further derivatives and all changes of bases
is absorbed in these errors. This proves \eqref{e:return-cost}.

\smallskip
\noindent\emph{Returning the constraint error.}
Return $v$ to the regular surface $b$ by the linearized
spatial equations in the prescribed density. For precision,
this propagation is available for arbitrary compactly
supported metric and second form variations. Prescribe
the linearized Einstein tensor in the background
orthonormal frame by
\[
           S_{nn}=a,\qquad S_{ni}=b_i,\qquad S_{ij}=a\delta_{ij},
\]
where $n$ is the unit time normal. Set $a,b_i$ initially
by the normal components of the constraint variation.
Solve $\nabla^\mu S_{\mu\nu}=0$. Its principal equations
are $na=e_i b_i$, $nb_i=e_i a$, so the system is
symmetric with light speeds. The linearized wave gauge
problem with this source and the given Cauchy variation
has zero gauge defect by conservation and the initial
normal equations, as in Section~\ref{s:frame}. Return
to the prescribed density and labels there. The source
is unchanged at first order since the background is
vacuum. As $\tr S=2a$, the spatial Ricci variation
vanishes. Thus this gives precisely the desired evolution.

For the scaled source $N^2(a,b_i)$ the lower coefficients
are linear in $W$ of \eqref{e:frame_fields}. Indeed the
connection enters multiplied by $N$, and differentiating
the weight uses $\tr k,D_i\log N$. The source contributes
only a bounded coupling to \eqref{e:defect}. It retains
the bound $e^{-P^{12.1}}$ through $6M$ orders at $b$.
The propagated variation through order $i\le 6M$ has
bound, with $C$ fixed before $\delta$,
\begin{equation}\label{e:free-return}
                             F^i e^{C M}.
\end{equation}
Indeed use the proof of \eqref{e:last-transfer} with
weights $F^{-i}$ through the requested order. On earlier
real bands the log cost per background derivative through
$10M$ is $O_r(L_P+\log M)$, from the original disks for
$v_P$ and \eqref{e:narrow-cost}. This is $o(\log F)$.
The lower column sums there are bounded by geometric
series, and the integrated top rate costs $CP^2+Ci$
in the logarithm, including the scaled speed changes
between bands. Use the same argument first for the
source alone. The fixed frame powers at the ends cost
$e^{CP^2}$ with the same derivative allowance. The
support stays in the available interiors by the travel
margins in Proposition~\ref{p:real-dichotomy}. Indeed
$\rho\ll e^{-C L_P}$ for each fixed $C$, so the
initial support fits inside the reserved edges on all
these bands. Thus extension by zero is possible at $b$.

For all $N_*$ positions superpose these variations. Their
supports stay in disjoint $2\rho$ balls until the earliest
of the cuts by the travel bound $e^{-P^{0.7}}$. Overlaps
before that time use the same background and prescribed
density. One may return the sum from the earliest cut,
with the sources transported to that cut. On propagating
it forward again through any of the cuts, the other
summands give zero at the position in question by finite
speed. Summation and passage to operator norms cost
$O(\Lambda+\log P)$ in logarithms.

Correct the returned variation by $I-\mathcal P D\mathcal F$
at $b$ with the empty word of Proposition~\ref{p:tri_inverse}.
The correction has size $<e^{-P^{12}}$ through $5M$
orders by the fixed flag margins on the initial patch.
On forward propagation the corrected variation therefore
recovers $v$ within $e^{-P^{11}}$ through $4M$ orders
by the same estimates, now with the opposite small source
for the difference. Take the differential of \eqref{e:marking}
on the corrected data. Through $4M$ orders its eight inputs
satisfy \eqref{e:free-return} with a larger $C$.
Use the regular part of \eqref{e:last-transfer} with
$\log A=O_r(1)$ for Gevrey inputs and
$O_r(1+M^{1/(p-1)})$ for the second weight. In both
cases $M^C A^C/F=o(1)$ for every fixed $C$.

Truncate these inputs at $L$. First use order
$k_*=\lceil P^{2.08}\rceil$ in the differential of the inverse.
On the variation $v$ at the cut this has the last
estimate of \eqref{e:return-cost} with error
$<e^{-P^3}$, since the omitted degrees start at
$c k_*$ and $k_*P^{0.93}\ge P^{3.01}$. Now $o(M)$
orders suffice for the reading. Indeed a contribution
of degree $2k$ in the inverse uses at most $C(k+1)$
orders, as differential orders add in composition
and every nonlinear correction has positive degree.

Through $2M$ weighted orders the discarded Fourier tail
costs $e^{C M}\delta^M$ by \eqref{e:free-return},
including fixed powers of the base frequency.
The same estimates forward to the cut through $M$
orders and the subsequent reading cost at most
$e^{C'M}$. To see this for the inverse at the cut,
replace the variation by its Taylor polynomial of
degree $M$ on the disk of radius $1/F$ at the point.
It has norm at most a constant times its weighted
jet norm. Apply \eqref{e:finite-inverse} with log
width cost $O(\Lambda)$, then undo the word on
inner disks as above. Recovering $m$ weighted orders
by Cauchy costs $e^{O(m\log M)}$. Thus taking
$\delta$ small gives error below $e^{-M}$. On the
retained Fourier band restore the high order on the
analytic neighbourhood specified next, with error
below $e^{-P^3}$. We have recovered the prescribed
entries up to $o(1)$ in operator norm. Inversion proves
the right inverse claim.

\smallskip
\noindent\emph{Changing the observation time.}
For every dyadic $B\ge P$ denote by $Y_B$ the joint
readings $\zeta_m(g_B)$ at the respective cuts $t_B$.
Use the same raw directions through $L$ at $v_B$.
Even including all modes through $J_B$ as well, the
germ is holomorphic on a ball
of radius $e^{-B^3}$, with the first two differential
norms there bounded by $e^{5B^3}$. The assertion also
holds for the lower inverse order used above. Indeed
use the regular and real interval estimates of
Section~\ref{s:thin}. The extra bandwidth allows a log
width cost
\[
           C_r(1+\log B)(L_B+\Lambda)=o(B^{0.7}).
\]
Use \eqref{e:finite-inverse} on the deep disks in the
reference row basis and the bounds on the inverse word
in \eqref{e:return-cost}. Their log costs including the
observation of $m$ derivatives are $o(B^3)$, so the
assertion follows by Cauchy. At $B=P$ the discarded
inverse degrees cost $e^{-c k_*P^{0.93}}$ before this
differentiation.

For a common real variation in this ball we still have
$|Y_{2B}-Y_B|\le e^{-B^{12.2}}$ on radius $e^{-10B^3}$,
using the larger germ at each scale. To see this keep
the cuts, words and domains from the unvaried position.
The perturbed free lines at $B$ and their continuations
through $t_{2B}$ change by less than $e^{-B^3}$ on
the smaller disks. At centre times use the same
reflection at the fixed time, with the active ratio
within $e^{-B^3}$ of its previous value up to the old
spatial variation. The velocity divisors used through
these two scales have inverse polynomial margins by
\eqref{e:quadratic-divisors}. All small spatial factors keep
the margins of \eqref{e:inactive-sum}, using $B^{0.7}$
in place of $B^{0.4}$ in the positive term there.
The actual log width cost $o(B^{0.7})$ still fits
the scaling of the speed difference and the radius
loss in the proof of \eqref{e:finite-error}.
The change from
the perturbed $v_B$ to the perturbed $v_{2B}$ is still
smaller than $e^{-B^{90}}$ at the comparison time,
since their input difference is unchanged. The proof
of \eqref{e:real-increment} therefore applies. No later
tests on the perturbed data are used. Taking a difference
quotient at step $e^{-B^6}$ and using the second
differential bound gives
\[
              \|DY_{2B}-DY_B\|\le e^{-B^5}.
\]
Consequently the right inverse through $L$ at any such
$B$ costs at most $2e^{P^4}$.

\smallskip
\noindent\emph{Volume in independent jet coordinates.}
Take $B$ the first scale $\ge A_j^{1/8}$, so $J_B\ge L$.
Continue to use raw base coordinates for the samples.
There are $d\le C N_* (1+j)^9$ outputs. Among the
$O_r(L^3)$ columns of the differential choose a
$d$-column minor of largest absolute determinant.
Every other column is a linear combination of these
with coefficients bounded by one, by Cramer's rule.
Thus the inverse on the chosen coordinates costs at
most $e^{o(\mu)}$, since the extra factor is at most
$C_I\sqrt{d L^3}$. Sum over the choices of columns and
condition on all other coordinates. The log number of
minors is $O_r(d\log L)$. The choices of times, words,
velocity orders and row signs cost
$O_r(N_*(1+\log B)^3)$ in logarithms. Both costs are
$o(N_*\mu)$.

Subdivide the selected intervals into equal parts of
length between $e^{-s+8\mu}$ and $e^{-s^{0.995}}$,
leaving short intervals whole. Use also the cover of
$\cK\times I$ in \eqref{e:sample-frequencies}.
For each discrete choice, box and element of the cover
with an occurrence use one such occurrence as centre.
Its germ gives all readings there with the same choices.
Indeed the actual data agree by uniqueness on the common
domains and the simple eigenvalues with row signs fix
the zeroth inverse. All higher coefficients are then
determined by inversion in degree, independently of the
reference coframe used in the estimates.

Freeze $w,\epsilon'$ at this centre. The change costs
at most $e^{-s-9\mu}$ in the readings by the cover
radius and the differential bound. Include also the
error $<e^{-B^{11}}$ by \eqref{e:real-jet}. A position
failing the test at $s$ thus fails at $s-\mu$ in the
frozen reading. Indeed from success at $s-\mu$ expand
each polynomial and all its derivatives in Taylor
series. The relative error in the value, and the
errors in the derivatives relative to their respective
bounds, are at most $\exp(2d e^{-10\mu})-1$.

With the parameters frozen, enlarge the box about
its midpoint by a factor $1+1/d$. On this larger box
the reading is injective with Jacobian varying by
a factor at most two. In fact the second differential
bound times the diameter and the inverse norm is
$o(1/d)$. The image of the enlarged box thus has
volume at most $2e$ times that of the original
image. It contains around each point of the original
image a cube of radius $e^{-s+7\mu}$ by the inverse
bound and contraction. Here the edge margin in the
input is at least $e^{-s+8\mu}/(2d)$ and
$\log d= o(\mu)$.

For each of the $N_*$ positions choose one jet
coordinate and one polynomial derivative witnessing
failure by its first logarithmic derivative, as in
\eqref{e:jet_volume}. Along that coordinate, with the
others fixed, the failing length is at most
$e^{-s+\mu+o(\mu)}$ off a null set of fibres. The log
number of choices per position is polynomial in $j$
by \eqref{e:degree}. Integrate in just these $N_*$
coordinates, separately for each choice. The selected
sections of the enlarged image have volume at least
$e^{(-s+7\mu)N_*}$ over the projection of the original
image. The failing fraction of the original image is
therefore at most $2e\exp((-6\mu+o(\mu))N_*)$.
Pull back by the Jacobian and average over the boxes.
Including all choices and the parameter cover, the
chance of simultaneous failure at this tuple is below
$e^{-4N_*\mu}$.

Integrate in the tuple of positions. By the packing
estimate following \eqref{e:sample-frequencies},
Markov's inequality and summation in $j$ this gives
the asserted volume bound. Here and below one may use
completed measures. The occurrence tests are projections
of Borel sets, allowing all the stated margins. Indeed
one can record the times, words, disks and finite
truncations at the countably many scales. The estimates
are tests on compact subdomains and limits of the finite
readings. Smooth graphs on the inner domains can likewise
be included with their countably many derivative bounds
and the equations defining them. Thus existential tests
over data and admissible choices at the fixed tuple are
universally measurable. Only the volume of this projected
set of tuples is needed to bound failures for every
single choice.

Proposition~\ref{p:coefficient} and \eqref{e:real-jet}
give the coefficient bound, with room for any fixed
polynomial in $j$ in the logarithms. Every prefix is
invertible and a permanent last word is therefore
impossible.
\end{proof}

\subsection{Recovering the larger depth at each ending}

The same perturbations control which contracting direction
a normal observer sees. Given a pair of data in a set of
large probability we can now match the two infinite clocks
as well as the elapsed times.

\begin{theorem}\label{t:analytic-normals}
Almost surely for all members of
\eqref{e:sample-family} one can take the populations
of Theorem~\ref{t:ordinary-balls} with
\begin{equation}\label{e:normal-series}
                       \sum_{j\ge j_0} E_j<\infty
                              \qquad\text{almost everywhere}
\end{equation}
also for normals, where $E_j$ is as in
Proposition~\ref{p:normal-empirical}. In fact with
$t_j^c$ the last centre of era $j$,
\begin{equation}\label{e:normal-energy}
   \sum_j\frac1{D_j}\sup_{T_b\le t\le t_j^c}
                  |\log(H_p(t)/D_*(t))|<\infty
\end{equation}
along almost every such normal, starting with $t_j^c\ge T_b$.
Thus one can read $\log(\tau_*/\tau(t))$ throughout
these intervals as $2D_{\rm vol}(t)+\log D_*(t)$ with the
same summability of the maximum error. Both lines of
\eqref{e:analytic-clocks} hold with a finite bound after
arbitrarily small further volume loss. At the $j$th ending
$Z_j$ has limiting law \eqref{e:cdf} on every fixed positive
volume subpopulation, also jointly at fixed translates
with the law given by the natural extension.

Fix $I$ as in Proposition~\ref{p:sample-shifts}. For
every $\delta>0$ there is a compact set of samples
$\Xi$ of probability $>1-\delta$ such that on the
whole compact family \eqref{e:sample-family} with
these samples and $\epsilon'\in I$, the three numbered
conclusions of Theorem~\ref{t:clock-balls} and the
sharp estimates of Theorem~\ref{t:clock-cost} hold.
Use convergence in $X$ within this family.
\end{theorem}

We first work with the eight samples and the normal
graphs of Section~\ref{s:ordinarylaunch}. We shall use
three variations of the normal which change the late
geometry very little. Subtracting the equations on
two momentum graphs will give estimates even when
\emph{both} measured energies are small.

\begin{proof}
Work on sets where the tests in
Proposition~\ref{p:sample-shifts} hold from a fixed
index on. This fixes bounds also on any finite prefix.
For the time estimates below constants can depend on
this index. Write $R_j=rD_j/\lambda$. We may use
\eqref{e:speed-polygon} and \eqref{e:two-volumes}
with errors $O(C A_j^4)$. Indeed in the proof in
Section~\ref{s:speedpolygon} the shifts cost $C A_j^2$
and $\log A_{j+1}-\log A_j\to0$, so all the weighted
geometric sums there have the asserted bounds. To
check positivity of $F_\infty$ here, use the centre
equation in the incident basis. The actual time plus
$t_0$ equals $F_\infty$ times the unshifted one up to
$O(C R_j A_j^4)$ without any sign assumption. By
\eqref{e:delay-depth} at one sufficiently late fixed
era the actual time is at least $R_j^2/\Pi(j)$. This
gives a uniform positive lower bound for $F_\infty$.
Hence times and separations have the bounds in
Section~\ref{s:speedpolygon}. In particular the scale
\[
                B(t)=(R_0^2+t-T_b)^{1/2}
\]
and $R_j$ are comparable up to powers of $1+j$ at
late times, as is the depth used in the normal graphs.

Write $\pi$ for the limiting physical covector of a
normal on the graph over the terminal position $z$.
It exists by the momentum equation following
\eqref{e:normal-twist}, which applies also on the real
bands. On each incident or outgoing line of era $j$
take any of the three physical unit exterior directions
$u$ of Section~\ref{s:ordinarymatching}. We prove
\begin{equation}\label{e:sample-pairing}
                   |\pi\cdot u|\ge e^{-A_j^{20}}
\end{equation}
outside a set of relative position volume at most
$j^{-3}$ for all sufficiently large $j$, almost surely
uniformly as in Proposition~\ref{p:sample-shifts}. The
unit direction uses the two principal rows with the
individual length factors removed.

\smallskip
\noindent\emph{Changing the normals.}
Put
\[
        M_*=A_j^{20},\qquad P\asymp M_*^{1/4},\qquad
        T=M_*^4,\qquad n=\lceil M_*^{0.90}\rceil ,
\]
taking $P$ dyadic as in \eqref{e:free-prefix-reading}.
Use \eqref{e:sample-frequencies} at $s=M_*$.
Fix $N_*$ positions $z_i$ separated by $10\rho$ in a
small ball. Consider occurrences for which their launch
labels are at least $c\rho$ apart. This holds for
every tuple in one retained population by the common
position inverse $Y_\infty$ and \eqref{e:first-position}.

Use the regular slice $\Sigma_B$ early in the first
gap as in Section~\ref{s:waves}. The ray separation
there holds by \eqref{e:transverse-physical}. Use the
fixed extra physical margins for the supports when
choosing the cells. The inverse $P_B$ exists, since
the early free displacement preserves the flag and
velocity ratio, with exponentially small errors in
the original labels through the fixed orders, by the
initial root margins. Use \eqref{e:flag_det} also for
\eqref{e:aligned-angle}. Apply Lemma~\ref{l:normal_wave}
with $\Lambda_*=C/\rho$ and the columns \eqref{e:wave_columns}.
At each intersection with $T_b$ evaluate the response
of the momentum graph at fixed position. The joint
$3N_*$ by $3N_*$ matrix has a uniformly bounded inverse
in the maximum norm. Indeed use \eqref{e:normal_symplectic}
with the position derivative of \eqref{e:first-position}.
The off-diagonal row sums are small by the packing
estimate after \eqref{e:wave_columns}, taking $C$
large and then $j$ large.

Combine these inputs so that the responses are an
arbitrary array $h=(h_i)$ of three-vectors. Write
$|h|=\max_i|h_i|$. The direct metric variations on
$\Sigma_B$ vanish on $V_B$ containing all the subsequent
domains needed. Truncate the returned inputs at
$L<J_P$ of \eqref{e:sample-frequencies}. For $|h|\le1$
their lengths in the raw sample coordinates are at
most $e^{o(\mu)}$, with truncation error through
$10n$ orders below $e^{-M_*^{0.96}}$.

Indeed take cutoffs in the regular wave construction,
including the density extension, of order $\sigma=1.005 S$
in the Gevrey cases and order two otherwise. In the former
the returned directions before truncation have bounds
\[
                   e^{C_r\Lambda_*^{1/\sigma}} C_r^{i+1}(i!)^\sigma .
\]
In differentiating $e^{i\Lambda_*\phi}$ a term with $l$
positive order factors from the real phase costs at
most $C_r^{i+1}(i!)^\sigma\Lambda_*^l/(l!)^\sigma$,
since $l!\prod_{a=1}^l i_a!\le i!$ for $i_a\ge1$,
$\sum i_a=i$. Sum in $l$. The additional fixed powers
of $\Lambda_*$ and the number of columns are absorbed.
One retains $\sigma$ in the regular transport by
normalizing the variation by the exponential above.
In the proof of \eqref{e:regular_order} a linearized
split with $a\ge1$ orders on the principal coefficient
costs $\binom ia C_r^{a+1}(a!)^\sigma$ times the variation
of order $i-a+1$. Use the induction \eqref{e:fact_sum},
taking the background one order higher for its differentiated
factor multiplying the variation. The implicit series
use one distinguished variation. This applies also to
the finitely many ray equations and amplitude operations
in Lemma~\ref{l:normal_wave} and to the fixed projection.
Optimization in derivative order gives Fourier tails
at frequency $l\ge L$ bounded by $C_r e^{-c_r l^{1/\sigma}}$
since $\Lambda_*=o(L)$. This proves the asserted error
even after summing with the $10n$ powers.

For the second weight take $m'=\lceil M_*^{0.97}\rceil$.
Through $i\le m'$ orders the bounds are
$(C_r\Lambda_*)^{i+c}$. Indeed background derivatives
through $m'+c$ cost $e^{o(\log\Lambda_*)}$ per order,
using Lemma~\ref{l:transport} with
$\log A=O_r(1+(m'+c)^{1/(p-1)})$, and first derivatives
are bounded. In differentiating the phase exponential,
a term with $i-a$ factors uses at most $2a$ orders
in nonsingleton factors. Its multiplicity costs
$(m'+c)^{2a}$ by successive mergers. Thus the loss
of $\Lambda_*^a$ pays for all higher phase derivatives.
The fixed projection, amplitudes and regular return
use the same bounds by the regular estimate of
\eqref{e:last-transfer}. Truncation at $L$ now gains
$(C_r\Lambda_*/L)^{m'}$, absorbing the $10n$ powers
of $L$ since $n\log L=o(m')$.
For either case the cost in fixed orders is polynomial
in $\Lambda_*$ by the proof following \eqref{e:wave_columns}.
This gives the length bound since $I$ avoids zero.

Fix all higher modes and subdivide the remaining
intervals into boxes as in the jet estimate, with
sides between $e^{-M_*+8\mu}$ and $e^{-M_*^{0.995}}$.
Use the same cover of $\cK\times I$ as before with
$s=M_*$. Group the occurrences in each box and element
of the cover, at each position, by $t_P$, its completed
word with discrete row choices, the prefix through
era $j$ and the particular direction being tested.
Use one occurrence of the group as reference. Freeze
there the linear map from $h$ to the truncated cube
directions. Compare any two occurrences whose difference
in cube coordinates is the image of $h$. Write $\Delta$
for this change.

Through $5n$ orders the changes of the local data on
$V_B$ are at most $|h|e^{-M_*^{0.95}}+e^{-M_*-8\mu}$.
Indeed on freezing $w,\epsilon'$ at the reference, the
additional raw change is $O(e^{-M_*-10\mu})$ in base norm,
hence $<e^{-M_*-9\mu}$ through $6n$ orders by interpolation
with the uniform bounds through $\lceil M_*^{0.95}\rceil$
orders. Their log cost is $o(\mu)$ and the exponent
lost by interpolation is $O(M_*^{0.95})=o(\mu)$. The true
input and the truncation at $J_P$ differ by less than
$e^{-P^{90}}$ in these orders. Use the same chord also
at that truncation. Through the regular interval the
cost for two variations is at most $e^{M_*^{0.92}}$
by \eqref{e:regular_variation}, including the $C^{5n+c}$
norms of unit cube directions and those of the wave
inputs for $|h|\le1$. For the latter use the factor
$(1+\Lambda_*)^{i+c}$ at order $i$ as after
\eqref{e:wave_columns}. This absorbs the box diameter
and the Fourier error above. At the reference positions
on $T_b$ the changes of the momentum graph are therefore
$h_i+o(|h|)+o(e^{-M_*})$. The frozen map to cube
directions is injective since its linearized responses
are $h_i+o(|h|)$ there. The box diameter and the fixed
order bound on this differential give
$|h|\le e^{-M_*^{0.99}}$ on a chord.

\smallskip
\noindent\emph{Effect on the geometry.}
Choose common orthonormal frame conventions on the
two paths. On the overlapping graph neighbourhoods
from $T_b$ to $T$ we claim, with norms in the physical
position, that
\begin{equation}\label{e:analytic-optical-change}
 \begin{split}
 \|(\Delta\widetilde N,\Delta\widetilde D)\|_{C^1}
 &\le
 \big(|h|e^{-M_*^{0.89}}+e^{-M_*-2\mu}\big)
 \begin{cases}
       1,&t\le t_P,\\
       e^{-B(t)^{0.8}},&t>t_P ,
 \end{cases}\\
       |\Delta u|&\le |h|e^{-M_*^{0.89}}+e^{-M_*-2\mu} .
 \end{split}
\end{equation}
Here and below work at any one $z=z_i$, uniformly
over the tuple. At late times use the neighbourhood
$|s-z|\le e^{-B(t)^{0.6}}$ inside the graph disks, allowing
a fixed reduction.

Up to $t_P$ use Fermi frames starting on $\Sigma_B$.
At the $J_P$ truncation the difference on $V_B$ propagates
with log cost $\le M_*^{0.92}$ through $3n$ orders by
the energy argument of \eqref{e:free-return}. Indeed the
frequency for the derivative weights can have logarithm
$O_r(L_P+\log n)$ with a large multiplier. The entire
chord stays in the real domains with room by the radius
estimate for $Y_P$ above. Passing to the true metrics
adds less than $e^{-P^{80}}$ error by
\eqref{e:narrow-cost}. At $t_P$ take
$\lceil M_*^{0.88}\rceil$ in place of $K_P$ in the
inverse. The error is below $e^{-M_*^{1.06}}$ through
$n$ derivatives, since the depth exceeds $P^{0.93}$.
The retained orders and the inverse word cost at most
$e^{M_*^{0.92}}$ by the degree estimates of
\eqref{e:return-cost}, using $<3n$ input derivatives.
Consequently, for each of the later representatives
$g_Q$ through $Q\le 2\sqrt T$ and also for $g$,
\begin{equation}\label{e:chord-jet}
     |\Delta J^n g_Q(z)|\le
                    |h|e^{-M_*^{0.93}}+e^{-M_*-6\mu} .
\end{equation}
Here we used \eqref{e:real-jet}, since
$n L_{2Q}=o(M_*^{0.91})$. To obtain the estimate
of $\Delta u$ compute the incident frame at era $j$
on these terminal jets. The rational formulas through
the word cost at most $e^{C A_j^3}$ in the first
differential and inverse neighbourhood size, by
Proposition~\ref{p:coefficient} and triangular
recovery. This includes normalized exterior products
since the coframe inverse has the same bound.

For $t>t_P$ take the representative on the band covering
$t$, separately for the two metrics. Their jets satisfy
\eqref{e:chord-jet} also when the two band choices
differ, by comparison to $g$. At $|s-z|\le e^{-B(t)^{0.6}}$
the same bound holds through $n/2$ orders with $0.92,5$
in place of $0.93,6$. Indeed expand the derivatives
at $z$ through total order $n$. The Taylor remainder has
logarithm at most
\[
       C_r n(L_{2Q}+\log n)-c n B(t)^{0.6}
                                         \le -M_*^{1.04}.
\]
Only eras $k\le C\log M_*$ occur before $T$. Thus the
number of substitutions and the log costs $C A_k^3$
are $M_*^{o(1)}$. The velocity matrices and the time
factors in the lengths cost powers of $M_*$. It follows
that the individual log lengths and the coframe entries
without their length exponentials differ through $n/4$
orders by at most
\[
                       |h|e^{-M_*^{0.91}}+e^{-M_*-4\mu} .
\]
To see the derivative cost directly, the undifferentiated
substitutions at each prefix have denominators bounded
below by $e^{-C A_k^2}$ at $z$ by
Proposition~\ref{p:sample-shifts}. They keep half these
margins on jets through the word order changed by
$e^{-M_*^{o(1)}}$ for a sufficiently large bound
$M_*^{o(1)}$. This follows by composing the elementary
rational maps through the remaining word orders, which
are $O((1+\log M_*)^3)$. Thus the estimates apply to
the representatives at $s$ as well. For the higher
derivatives use their Taylor polynomials on radius
$e^{-M_*^{0.005}}$ there. The positive orders of the
initial fields are bounded by Cauchy with log width
cost $O_r(L_{2Q})$ and hence retain the margins on
these disks. Differentiate the entire word by Cauchy
on smaller disks. This costs at most $e^{M_*^{0.91}/2}$
even for $n/4$ orders. The centre times have the same
difference estimate by the scalar centre equation.
At a change of half passage either common formula can
be used within a unit of the centre by
\eqref{e:inactive-sum} and reflection covariance.

On these late lines the individual lengths are bounded
above by $M_*^{o(1)}$, by their values at the adjacent
centres and the signs of the speeds. Every pair sum
is $\le -B(t)^{0.96}$ by the depth estimate. In the
positive principal row representation use the orthonormal
rows $H_0^{1/2}\theta$, including the small metric
error in $H_0$. Their optical rows carry the pair sums
in the exponent and the lapse the full sum. In $H_0$
it suffices to retain degree through
$2\lceil M_*^{0.88}\rceil$. Indeed in this normalized
basis \eqref{e:inactive-sum} bounds the tail by
$e^{-cM_*^{0.88}B(t)^{0.93}}$, and the comparison to
the full sums was already made with $K_Q$ at each
band. For the retained terms of degree $2i$, all
product and derivative costs in the difference are at
most
\[
                   \exp(C(i+1)M_*^{0.005}).
\]
In fact evaluation uses $O(i+1)$ derivatives, with
polynomially bounded velocity divisors, factorial
costs and the preceding Taylor disk bounds. The
length exponentials need only the indicated upper
bound. This gives a log cost $<M_*^{0.90}$ for the
whole difference. The matrix and its inverse are bounded
at the positive active pulse, so the square root obeys
the same estimate. One spatial derivative is allowed
throughout. With the exterior factors this proves
\eqref{e:analytic-optical-change}.

\smallskip
\noindent\emph{Two normal graphs.}
Write $p,p'$ for the momentum graphs on the common
tube about $z$ up to $T$. They are closed by symplectic
transport. On the late bands,
\[
       |\partial p|+|\partial v|+|\partial\log H_p|
                  \le C e^{C B(t)^{0.56}}
\]
for either graph with $v$ of \eqref{e:projective-motion}.
These estimates follow from \eqref{e:real-normal-graph}
and the comparison of depth with $B(t)$. They allow the frames
in \eqref{e:analytic-optical-change}. Indeed changes of
orthonormal frame are real orthogonal and have polynomial
log cost on the disks before the graph construction.
Thus their derivatives cost $e^{C L_Q}$ by the two
constants argument after \eqref{e:inactive-sum}. For
the true fields one uses also the summable changes
in \eqref{e:narrow-cost}.

Write $H=H_p$, $H'=H'_{p'}$ and take the second value
minus the first in $\Delta$. Set
\[
 (V_0,V)=\frac{Hv+H'v'}{H+H'},\qquad
 a=\widetilde D^t V,\qquad
 b=V_0\Delta\widetilde N+V\cdot(\Delta\widetilde D)p'.
\]
Subtracting squares gives $H'-H=a\cdot\Delta p+b$.
The coefficients $(V_0,V)$ have norm at most one and
the same derivative bound as $v$ by the logarithmic
estimate. Since $\partial_t p=-\dd H$ on a closed
Hamiltonian graph, we have exactly
\begin{equation}\label{e:normal-secant}
    (\partial_t+a\cdot\nabla)\Delta p
                      =-(\nabla a)^t\Delta p-\dd b .
\end{equation}
In particular $|a|+|\nabla a|\le e^{-B(t)^{0.78}}$
at late times and the backward characteristic from
$z,T$ stays in the common tube. On earlier bands use
the depth parameter of Section~\ref{s:ordinarylaunch}.
If the two depths differ take $\widetilde D$ in $a$
from the graph of larger depth and the opposite $p$
in $b$. With $H_*$ this larger depth the bound on
$|a|+|\nabla a|$ is $e^{-H_*^{0.78}}$ by the same
graph estimates. The shared edges have room
$e^{-H_*^{0.6}}$, since either trajectory approaches
$z$ with the travel bound for its own depth. This
also verifies the common domain at these earlier times.

The homogeneous transport in \eqref{e:normal-secant}
is uniformly invertible. By \eqref{e:analytic-optical-change}
the integral of $|\dd b|$ costs $o(|h|)+o(e^{-M_*})$.
We compare the homogeneous transport with the one
on the reference normal. We need a rate in position
since the initial variations now oscillate on scale
$\rho$. Up to $T_0=M_*^{0.1}$ the metrics in the
Fermi frames differ from the reference through two
orders by at most $e^{-M_*^{0.98}}$ by the box diameter,
\eqref{e:narrow-cost} at scale $P$ and its tail.
The same holds for the momentum graphs at $T_b$ on
the common neighbourhood by \eqref{e:first-position}
and regular dependence. Use \eqref{e:normal-secant}
between either graph and the reference to obtain
$|p-p_{\rm ref}|\le e^{-M_*^{0.97}}$ on the inner
tube through $T_0$. Since $\widetilde N\ge e^{-C(1+t)}$,
the velocity $a$ differs from the reference velocity
there by at most $e^{-M_*^{0.96}}$.

The travel after $T_0$ costs at most $e^{-M_*^{0.03}}$
for all three paths, by integrating their speed bounds.
Hence at $T_b$ the backward characteristic is within
$C e^{-M_*^{0.03}}$ of the reference position by the
integrable Lipschitz bound. This error absorbs every
fixed power of $\Lambda_*$, including the spatial derivative
of the initial responses for $|h|\le1$. To compare
the linear transports use convergence through one
derivative on each fixed interval by interpolation
with the second derivative disk bounds, then the
uniformly vanishing tail of the integral of $|\nabla a|$.
The difference of the transports is $o(1)$. Finally
the remaining change at $T$ in position and momentum
costs $e^{-T^{0.3}}$, allowing also the position derivative
of the momentum graph. Thus with uniformly invertible
three by three matrices $U_i$ from the reference
transport,
\[
             \Delta\pi_i=U_i h_i+o(|h|)+o(e^{-M_*})
\]
uniformly over the tuple.

Subdivide the groups also by a spherical net of mesh
$1/j$ for each unit direction $u_i$. In each $h_i$ use
one coordinate whose column in $U_i$ has pairing with
$u_i$ uniformly away from zero throughout this group.
Along this $N_*$-dimensional space, by \eqref{e:analytic-optical-change},
\[
           \max_i|\Delta(\pi_i\cdot u_i)|\ge c|h|-o(e^{-M_*}).
\]
Thus in each parallel section of the cube box the
occurrences violating \eqref{e:sample-pairing} at every
position have diameter at most $C e^{-M_*}$ in the
maximum norm on the parameters. Passing to cube lengths
costs at most $e^{o(\mu)}$. In dimension $d=O_r(L^3)$
the projected $(d-N_*)$-volume perpendicular to the
section is at most $2^{N_*}\binom d{N_*}$ times the
largest face volume of this dimension. Indeed a vertex
of any nonempty section has at least $N_*$ active faces
of codimension one. Integrate over the parallel sections
and divide by the box volume. This uses at most $N_*$
inverse side lengths, each bounded by $e^{M_*-8\mu}$.
The log cost of the groups is $O_r(N_*(1+j)^3)$ in
addition to the $o(N_*\mu)$ for the parameter cover.
Hence the conditional probability of simultaneous
failure is below $e^{-4N_*\mu}$. The
same integration in positions and summation in $j$
as before prove the claim.

\smallskip
\noindent\emph{Populations and matching.}
By the positive comparison of exterior products in
Section~\ref{s:ordinarymatching} we now have
\[
                |\log(H_p/D_*)|\le C A_j^{20}
\]
throughout every sufficiently late era. Indeed the
changes from terminal position and momentum at these
times are exponentially smaller than the pairing
margin, also after allowing for the derivatives of
the row directions. The upper bound uses bounded
momenta and $\widetilde N\le e^{Cr}D_*^{3/2}$.
This proves \eqref{e:normal-energy}. Integration of
the lifetime as after \eqref{e:analytic-clocks} costs
$O_r(1+j)$ in logarithms, with a constant allowed to
depend on the first successful index. The proof of
\eqref{e:ending-shape} applies since all the shifts
are now absolutely summable with any polynomial in $j$
divided by $D_j$. In particular $G_j$ tends to the
positive coefficient $F_\infty r_1$ of the limiting
polygon. Indeed at zero shift $\Gamma=-\langle
r_1\nu,\ell\rangle$ reads its coefficient in the
basis of Section~\ref{s:speedpolygon} times $r_1$.
Thus \eqref{e:ending-volume} and the proof of
\eqref{e:analytic-clocks} give \eqref{e:normal-series}.
For phase launches use the momentum strips in
Section~\ref{s:ordinarymatching}. The distribution
statements now follow as for phase launches above.

By Fubini fix the auxiliary sample so the uniform
volume estimates hold for almost every physical sample.
Apply the jet estimates first. For a fixed $I$ take
a common starting index for the bounds $j^{-3}$ outside
a set of arbitrarily small probability. Increase that
index until their sum is below the available volume
slack. On the retained stratum do the same for the normal
estimates, using also the stratum where the jet thresholds
$A_j$ are increased by one. All estimates on this stratum
are unchanged, and we can take all starting indices in a
countable list. By inner regularity this yields a compact
set of physical samples of probability $>1-\delta$ with
common bounds. Its family \eqref{e:sample-family} for
$\epsilon'\in I$ is compact in $X$.

Take the first populations with strict finite margins,
allowing the jets the wider thresholds and halving the
normal pairing margins when passing to nearby data.
Use \eqref{e:ordinary-pair} or its second coordinate
version and the cotangent lift for phase points. The
fixed auxiliary functions work on the whole family.
As in Sections~\ref{s:ordinarymatching} and
\ref{s:analyticcentres}, all fixed prefixes are inherited
on the paired labels. This includes the new tests,
by \eqref{e:real-jet} and the uniform momentum tail.
All remaining losses tend to zero by the uniform
summable volume bounds. Thus one may keep the reference
population with additional loss $o(1)$. Two moving data
can be compared by passage to a common limit, as in
Section~\ref{s:weightedclocks}.
The estimates used in Sections~\ref{s:clockrate}
and \ref{s:weightedclocks} now hold uniformly there.
The shifts and logarithmic pairing costs are below
$C\exp(Cj/\log(2+j))$, the scale of the common polygon
is bounded above and away from zero, and fixed prefixes
converge under the pairing.
The time changes and their optimality, including the
interval and accumulation laws, follow by the proofs
there. This proves the theorem.
\end{proof}
\contentspart{Incoming radiation at the limiting derivative order}
\section{A prescribed family of incoming waves}\label{s:criticalwaves}

We turn to the second weight in \eqref{e:ordinary-bounds}.
A zero set of positive measure would impose identities
of arbitrarily high order on the radiative degrees of
freedom. At order $m$ one can test these identities by
a wave whose frequency is determined by $m$. We shall
choose a single centre containing all the waves needed
for this test, before specifying the point of observation,
the last word or the background metric.

\subsection{Local waves in a closed ball}

Here $p>2$ suffices. Let $\Lambda=|D|$ in flat physical
coordinates and use $I$ of Section~\ref{s:ordinaryballs}
followed by the orthogonal identification with two flat
transverse trace free matrices, omitting the finitely many
low modes of the chart. Choose the same real bases at
opposite frequencies. This is an isometry on the high
modes. Put
\[
 \lambda_m=R^{-1}\exp((m/p)^{1/(p-1)}),\qquad
                  Z_m=R^m\Lambda^m/M_m .
\]
In small flat balls take phases $\phi=\pm|x-z|$ with
$z$ outside the ball in its Euclidean lift, or affine
phases, with $|\nabla\phi|=1$. Take a pair of complex
symmetric matrices projected to the trace free plane
transverse to $\nabla\phi$, multiply by a translated
and rescaled smooth bump inside the ball and normalize
to $\int|a|^2=1$. Use rational parameters, with the
projected norm between half and twice its nonzero central
value. In particular $|a|\le C|\text{ball}|^{-1/2}$.

There exists one $w^{\rm in}$ of finite derivative norm
such that on a subsequence for each of these countably
many choices,
\begin{equation}\label{e:spherical-waves}
 Z_m I w^{\rm in}=\sqrt2\,\Re(a e^{i\lambda_m\phi})+o_{L^2}(1).
\end{equation}
List every choice infinitely often. Take successive $m$
so large that $\log(R\lambda_m)$ increases by at least two.
For $\lambda=\lambda_m$ project the real wave to
$|\Lambda-\lambda|\le\lambda^{2/3}$ and then to the
transverse trace free matrices, obtaining $b_m$.
The first error is $O(\lambda^{-2/3})$ by applying
$-\Delta-\lambda^2$, whose leading term cancels.
The divergence of the wave is $O(1)$ in $L^2$, giving
an additional error $O(\lambda^{-1})$. Integration by
parts at twice the phase gives $\|b_m\|_2\to1$.
On this band set $I w^{\rm in}=e^{-A(\log(R\Lambda))}b_m$
and set it to zero off the union. In the coordinate
$y^{p/2}$ of \eqref{e:power-dual} each band has width
$o(1)$ and the separations tend to infinity. The
multiplier $Z_m e^{-A}$ is $1+o(1)$ on the chosen band
and the other bands have vanishing total contribution.
This proves \eqref{e:spherical-waves} and boundedness
by the same Gaussian sum.

For the trigonometric centre $v^0$ of Section~\ref{s:thin}
and sufficiently small fixed $\sigma>0$ take
\begin{equation}\label{e:deterministic-ball}
  \|v-v^0-\sigma w^{\rm in}\|_{M,R}\le\sigma/100 .
\end{equation}
On the subsequence for any wave $f_m=a e^{i\lambda_m\phi}$
every member satisfies
\[
 \limsup_m\|\sigma^{-1}Z_m I v-\sqrt2\,\Re f_m\|_2\le1/100 .
\]
This also proves divergence at each $R'>R$ for $v$ and
$\cD(v)$, by multiplication by $(R'/R)^m$ and application
of the affine inverse.

Let $(Y,\eta)$ be either homogeneous null flow from the
initial surface to a regular observation surface. Write
$A=Y_x,B=Y_\xi$ at an initial unit covector $\xi$.
Then $AB^t=BA^t$, $\operatorname{rank}[A\ B]=3$
and $B\xi=0$. Thus $(A+iB)(A^t-iB^t)$ is positive
definite. For some nonzero real $b$ the matrix $A+bB$
is invertible. A spherical phase with gradient $\xi$
and Hessian $b(I-\xi\xi^t)$ realizes this differential
for $Y_\phi(x)=Y(x,\nabla\phi(x))$, by taking
$z=x-\xi/b$ and the sign of $b$. If the arrival point
is a density point of $E$, we may obtain
\begin{equation}\label{e:focus}
             \int_{Y_\phi^{-1}(E)}|a|^2>9/10
\end{equation}
with any desired accuracy in the central polarization.
Indeed on a ball of radius $\rho$ the mass missed is
$O(\rho^{-3})o(\rho^3)$ by the local inverse and the
supremum bound on $a$. Rational approximations moving
the central image by less than $\rho$ suffice. The
argument uses only the local symplectic differential
and therefore applies also to the limiting flows below.

\subsection{Reduction to one linear equation}

Use a compact regular slab with margins in either time
direction, in generalized wave coordinates
$\Box_{\g}x^\alpha=F^\alpha(x)$ with analytic $F$,
initial lapse one, shift zero and the initial spatial
marking. Such slabs cover the maximal development.
Indeed start with a smooth Cauchy foliation, transport
spatial labels normally and multiply its time near
zero by the initial lapse. Join the factor to one by
a cutoff varying slowly in $\log|t|$, retaining positive
time derivative and spatial derivative $O(|t|)$.
Approximate the resulting coordinate sources on a
larger slab by polynomials in time and trigonometric
polynomials in space. Solve for the new coordinates
with those sources evaluated at the new coordinates,
using periodic differences. Continuous dependence keeps
a coordinate system with margins. Countably many such
interiors suffice.

The reduced equations have analytic right hand sides
in $(x,\g,\partial\g)$ with linearization
\[
                  Lh=g^{ab}\partial_{ab}h+B^a\partial_a h+C h=0 .
\]
For a local analytic expression $\cP$ of any fixed order
$q\ge2$ in the metric and $k=m+s_0+2-q$, let $e$ be any bounded
spacetime vector field at the observation surface.
All contractions are made after differentiation.
Write $v_N=\one_{\Lambda\le N}v$, $\lambda=\lambda_m$
and $J=\lambda^\delta$, $0<\delta<1/4$. Then
\begin{equation}\label{e:one-linear}
 \frac{R^m}{M_m}e^{\otimes k}\partial^k
 \big(\cP(v)-D\cP(v_J)[\one_{\lambda^{1/2}<\Lambda\le\lambda^2}v]\big)
                                              =o_{C^0}(1).
\end{equation}

We give the bandwidth estimate used here. For inputs
$w$ on the segments and triangles between the high
truncations and increments $h_i$ supported in
$\Lambda\le2N$, $a=0,1,2$, we have
\begin{equation}\label{e:linear-bandwidth}
 \|\partial_{t,x}^l D^a\cP(w)[h_1,\ldots,h_a]\|_\infty
    \le C^{l+1}((l+1)!)^C N^{l+C}\prod_i\|h_i\|_E .
\end{equation}
Indeed all fixed orders are bounded on this family.
Complex translation through $c/N$ changes any fixed
Sobolev norm by $O(1/N)$ using one more order. Translating
the finite chart equations too gives the same width
for the data and wave gauge, allowing complex increments
of size $N^{-C_0}$ in $E$ for large fixed $C_0$.
Reduce to the symmetric first order system for the metric
and its normal and spatial derivatives $U$. For
$(U,\nabla U)$ use the positive order sum $Z$ of the
$H^b$ energies in norm, $b\ge5$, weighted by
$\rho^i/i!$ at order $i$, first through a finite order.
The analytic products cost $C(\rho+Z)$ when $Z$ is
small. The principal matrices depend on $U$ alone, so
their positive order sum is bounded by $C\rho(1+Z)$
using $\nabla U$. Leibniz' rule gives
\[
            Z'\le C(\rho+Z)+(\rho'+C\rho)\partial_\rho Z .
\]
The fixed base commutators use the real principal energy.
Take $\rho(0)=c'/N$, $\rho'/\rho=-C'$ on a fixed
finite subdivision. For a complex increment estimated
about the real principal part the additional terms
are $C Z_\Delta^2+C Z_\Delta\partial_\rho Z_\Delta$
with order zero included. They are absorbed since
$Z_\Delta=o(\rho)$ for large $C_0$. This retains width
$c''/N$. Substitution for time derivatives and Cauchy
estimates in the two parameters give
\eqref{e:linear-bandwidth}.

Put $y=\log(R\lambda)$, so $m=py^{p-1}$ and
$\log(M_m/R^m)=m\log\lambda-y^p$.
The full low input through $\lambda^{1/2}$ contributes
at most $\exp(-m\log\lambda/2+y^p+O(m\log(m+2)))$.
Add the remaining dyadic bands by integration of the
first variation. At $z=\log(RN)$ the exponent is
\[
 m(z-y)+y^p-z^p+O(m\log(m+2)+z).
\]
The principal part is nonpositive and $\le-c z^p$
above $\lambda^2$. On the intermediate bands replacing
the base by $v_J$ costs the second variation times
$\|v-v_J\|_E\le e^{-c_\delta y^p}$. Summation proves
\eqref{e:one-linear}.
\section{The two null roots at high derivative order}\label{s:criticalgraphs}

In \eqref{e:one-linear} it matters how the norm of the
linear reading compares with its response on a single
ray. A constant depending on the slab could exhaust the
margin in \eqref{e:deterministic-ball}. We record the
normalization, including the treatment of caustics.

\subsection{A phase on short intervals}

For a time root $\tau_\pm$ take the Hamiltonian
$-\tau_\pm$ and divide the interval into $n$ short
pieces, with $n$ fixed, moving the division times
proportionally to the observation time. Use the generating
functions $S_j(x_j,\xi_j)$ with initial position
$\partial_{\xi} S_j$ and final covector $\partial_x S_j$.
They are the initial position paired with $\xi_j$ since
the action integral vanishes by homogeneity. Put
\begin{equation}\label{e:many-phase}
 \begin{gathered}
 x_0=y,\quad x_n=x,\qquad
 \Phi=\sum_{j=1}^n(S_j(x_j,\xi_j)-x_{j-1}\cdot\xi_j),\\
 z=(\xi_1,x_1,\ldots,x_{n-1},\xi_n),\qquad
 \xi=\xi_1,\quad r=\partial_z\Phi,\quad
               \Delta=\prod_{j=1}^n|\det (S_j)_{x\xi}|.
 \end{gathered}
\end{equation}
Use short lifts and fixed compact frequency annuli away
from zero. At $r=0$, $\Phi=0$,
$\partial_{t,x}\Phi=(\tau_\pm,\eta)$ and
$\partial_y\Phi=-\xi$. Successive solution for
$x_1,\xi_2,\ldots,\xi_n,x_n$ gives coordinates
$(y,\xi,r)$ with Jacobian $\Delta$.

For matrix amplitudes supported in this neighbourhood
with each fixed derivative $N^{o(1)}$ let
\[
 T_N f=(N/2\pi)^{3n}\int e^{iN\Phi}a_N(x,y,z)f(y)\,\dd y\,\dd z,
              \qquad a_N^0=a_N|_{r=0} .
\]
With a uniformly bounded supremum we have
\begin{equation}\label{e:graph-norm}
 \|T_N\|_{2\to2}\le \sup\|a_N^0\|/\sqrt\Delta+o(1).
\end{equation}
Also $\|T_N\|\le C\|a_N\|_{C^d}$ for a fixed $d=d(n)$.
Indeed compute the left symbol of $T_N^*T_N$ at
$(v,\zeta)$ by applying it to the plane wave with lattice
frequency $N\zeta$. The phase after removal of the wave is
$\Phi(x,y,z)-\Phi(x,v,z')+(y-v)\cdot\zeta$.
The unique stationary point follows the same ray twice
with $y=v$, $\xi=\xi'=\zeta$, by invertibility of the flow.
The absolute Hessian determinant is $\Delta^2$. Separate
the two final positions and add their equality as an
equation, eliminate $r,r'$ and $\xi=\zeta$, then take
the determinant of the final position and momentum
differences in $(y,\xi')$. The last determinant is one
in modulus by symplecticity. The signature is zero by
shortening all pieces continuously to the identity.

Thus the symbol is $(a_N^0)^*a_N^0/\Delta$ up to
$O(N^{-1+o(1)})$ through six position derivatives.
For this estimate reduce the Taylor quadratic with
integral remainder by a smooth local congruence.
Fourier inversion of the amplitude against the fixed
quadratic phase gives an error bounded by $C|\omega|^2/N$
in the Fourier integrand after extracting the determinant.
Differentiate in parameters in these coordinates.
Away from the critical point integrate by parts with the
phase gradient, using $y$ alone for large $|\zeta|$.
This uses just finitely many derivatives and gives the
coarser bound as well. Six derivatives bound the absolute
row and column sums of the Fourier matrix
$\widehat b(j-h,\omega h/N)$ for a symbol $b$.
Products and adjoints with all fixed derivatives
$N^{o(1)}$ therefore cost $O(N^{-1+o(1)})$ beyond the
symbol operations by the mean value theorem at the
intermediate frequency. Apply this to the matrix square
root of $(s_N^2+\epsilon)I-(a_N^0)^*a_N^0/\Delta$ with
$s_N$ the supremum in \eqref{e:graph-norm}, then let
$\epsilon\downarrow0$.

For $f=b e^{iN\phi}$ with $Y_\phi$ locally invertible
and injective on the support neighbourhood, the same
calculation gives
\begin{equation}\label{e:graph-wave}
 T_N f(x)= e^{iN\phi(y)+i\pi\mu/4}
    \frac{a_N^0(y,\nabla\phi(y)) b(y)}
          {\sqrt{\Delta\,|\det Y_\phi'(y)|}}+o_{L^2}(1),
                \qquad y=Y_\phi^{-1}(x).
\end{equation}
The leading term is zero outside the image. Here $\mu$
is the locally constant signature. The equations are
$r=0,\xi=\nabla\phi(y),x=Y_\phi(y)$ giving the indicated
determinant, and the output phase gradient is $\eta$.

\subsection{An approximation through increasing orders}

For the background $v_J$ and
$\lambda^{1/2}/2\le N\le 2\lambda^2$ take input
$I^{-1}\Lambda^{-m}\chi_0(\Lambda/N)f$ where $\chi_0$
is a Gevrey two cutoff in a fixed annulus. We project
general input matrices first. The two contributions to
the linearized metric have the preceding integral form
with amplitudes
\begin{equation}\label{e:wave-expansion}
 N^{-m-s_0-2}|\xi|^{-m}\chi_1(r)
                 \sum_{j=0}^{K}N^{-j}a_j(t,y,\xi),
                         \qquad K=10m .
\end{equation}
Here $\chi_1$ is Gevrey two, equal to one near zero.
We detail the errors needed when $m\to\infty$.

By \eqref{e:linear-bandwidth} the background has complex
width $c/J$ with any fixed number of bounded low orders.
The flows, $S_j$ and phase coordinates with their inverses
retain a fixed fraction of this width by the differential
equations and the low order margins. Use the product norm
$\sum_{|\alpha|\le d}B^{-|\alpha|}\|\partial^\alpha a\|_\infty/\alpha!$
with $B=(C(m+2)J)^C$, $d\le C_*m$. One derivative costs
$C_*mB$ and one order. Restriction to $r=0$ and integration
along $r\mapsto u r$, $0\le u\le1$, preserve the bound.

Write $g^{ab}\Phi_a\Phi_b=D\cdot r$ by integration along
these radii. With $V=2g^{ab}\Phi_a\partial_b$, one
integration by parts in $z$ reduces the wave operator on
the full amplitude to
\[
 iN\big(V-D\cdot\partial_z+g^{ab}\Phi_{ab}
                         +B^a\Phi_a-\Div_z D\big)+L .
\]
Here $B^a$ denotes the first order wave coefficients.
Since $V r_l=\partial_{z_l}(g^{ab}\Phi_a\Phi_b)$, the
transport vector is tangent to $r=0$, where it equals
$2g^{0a}\Phi_a\partial_t$ at fixed $(y,\xi)$.
The $\xi$ component of $D$ there vanishes by differentiating
in $y$. To lower any remaining amplitude subtract its
restriction times $\chi_1$, write the difference as
$\sum r_l A_l$ and replace it by
$iN^{-1}\sum\partial_{z_l} A_l$ in the integral. Use
radial integration near zero and division by $|r|^2$
on the outer annulus. Each reduction costs at most two
orders and a fixed power of $B$, including differentiation
of $|\xi|^{-m}$ after extracting it again. The equations
on the graph are
\begin{equation}\label{e:wave-transport}
 2g^{0a}\Phi_a\partial_t a_j+
   (g^{ab}\Phi_{ab}+B^a\Phi_a-\Div_z D)_0 a_j=b_j ,
                 \qquad b_0=0 ,
\end{equation}
where $b_j$ uses only lower orders. The fundamental
matrix and inverse have bounded product norms, by the
same complex width. From $i$ to $j$ at most $C(j-i)$
derivatives are used.

At time zero eliminate the intermediate variables by
Fourier inversion. The phase is then
$\sum(x_j-x_{j-1})\cdot\xi_j$ and the reduced symbol is
a right symbol at $(y,\xi)$. Removing the cutoff away
from $r=0$ costs arbitrarily many inverse powers of $N$
by integration by parts with $r\cdot\partial_z/|r|^2$.
The consecutive position and frequency differences
control all the intermediate variables and lifts, so a
fixed extra number of operations makes the sum absolute.
Determine the spatial data $(\delta\gamma,N^{-1}\delta\kappa)$
first. Divide the Hamiltonian, momentum, mean curvature
and spatial harmonic equations by $N^2,N^2,N,N$
respectively. Multiply the two prescribed transverse
trace free projections by $\Lambda^4/N^4$ to make them
differential, using
\[
    U\mapsto PUP-\tfrac12\tr(PU)P,\qquad
                         P=I-\xi\xi^t/|\xi|^2 .
\]
After the common factor in \eqref{e:wave-expansion} the
two radial weights start with $|\xi|^{-s_0-2}$ and
$|\xi|^{-s_0-1}$, followed by the Taylor series in
$N^{-2}|\xi|^{-2}$. The homogeneous constraints and gauge
require the two matrices to be transverse trace free in
the actual initial metric. The prescribed flat projections
are an isomorphism on these planes near the reference.
At later orders the first remaining projection errors
belong to the same target planes by the exact trace and
divergence identities. Solve the frozen matrix at each
order by the reduction just described. The low mode
conditions cost only the cutoff errors, since the right
symbol at time zero has high output frequencies. Recovering
the original projection costs at most $CN^4$ on nonzero
modes.

Use $\delta g_{0\mu}=0$, $\partial_t h_{ij}=2\delta\kappa_{ij}$
and the wave conditions for the remaining components.
The two rows for the new coefficients are the sum of
the two root amplitudes and their sum weighted by
$i\tau_\pm$. These are independent. The time derivative
of an earlier amplitude is given by \eqref{e:wave-transport}.
Starting with sufficiently large $C_*$ and summing over
ordered compositions of $j$ gives
\[
       |\partial^l a_j|\le(C(m+2)J)^{C(j+l+1)},\qquad
                  j\le K,\quad l\le C_1m .
\]
The leading amplitude has uniform bounds in every fixed
order. Through $m+s_0+10$ derivatives the residuals in
the initial equations and the wave equation for unit
$L^2$ input cost at most
$N^{-K+C}(C(m+2)J)^{C'(K+m+1)}$, by absolute integration
and $K+O(m)$ integrations by parts on the cutoff errors.
The translated inverse of the chart at width $c/J$ and
the real first order wave energy cost a further
$(C(m+2)J)^{C''(m+1)}$. Indeed weighting derivative
row $l$ by $(C(m+2)J)^{-Cl}$ bounds the commutator
column sums by $C(m+1)$. Time derivatives follow from
the equation. Choose $\delta$ sufficiently small after
these constants. Since $m=N^{o(1)}$, the metric error
through $m+s_0+2$ orders is $\le N^{-m}$.

On either root the leading wave maps the four physical
components onto the two gravitational polarizations.
At the initial surface the second form alone supplies
an arbitrary transverse trace free matrix, with vanishing
leading time components by the gauge equations. Each
root receives a nonzero multiple. The linearized Ricci
operator in covariant form has second derivative terms
$-\nabla^a\nabla_a h_{\alpha\beta}+\nabla_\alpha C_\beta+
\nabla_\beta C_\alpha$ after multiplication by two, with
$C=\Div h-\frac12\dd\tr h$. The coordinate condition
makes $C$ algebraic in $h$. Thus modulo
$K_\alpha u_\beta+K_\beta u_\alpha$ the transport is
parallel transport times a nonvanishing scalar, where
$K$ is the null covector along the ray.

\subsection{A directional reading}

Normalize each outgoing spacetime covector $K$ by unit
initial spatial frequency. Let $A(x,K)$ be the principal
symbol of $D\cP$ on the leading transported amplitude,
divided by $\sqrt\Delta$, taking $iK$ for derivatives
and omitting the cutoffs. For a smooth real observation
vector $e(x)$ with $|e\cdot K|\le1$ on both roots and
a cutoff $0\le\chi\le1$ put
$s_*=\max_{|e\cdot K|=1}\|\chi A\|$, zero on an empty
set. There are real linear operators $U_m$ with
\begin{equation}\label{e:directional-wave}
 \chi\frac{R^m}{M_m} e^{\otimes k}\partial^k\cP(v)
      = U_m Z_m I v+o_{L^2}(1),\qquad \|U_m\|\le 2s_*+o(1).
\end{equation}
For a wave as in \eqref{e:focus} suppose $\chi=e\cdot K=1$
on the chosen image and the other root from the same
initial phase has strict slack on $\supp\chi$. Then
\begin{equation}\label{e:directional-mass}
 \lim_m\|\one_E U_m(\sqrt2\,\Re f_m)\|_2^2
       =\int_{Y_\phi^{-1}(E)}|A(Y_\phi(y),K)a(y)|^2\,\dd y .
\end{equation}

Indeed $k+q=m+s_0+2$ phase derivatives cancel the power
of $N$ in \eqref{e:wave-expansion}. On the graph the
normalized leading row becomes
$i^k\chi_0(|\xi|)(e\cdot K)^k\chi A$. The $v_J$ graph
and row differ from the true ones by $O_L(J^{-L})$
in all fixed orders for each fixed $L$. A deficit of
$l$ powers of $N$ leaves at least $(k-2l)_+$ single
phase factors $b=e\cdot\partial_{t,x}\Phi/|\xi|$,
since a group of $d\ge2$ derivatives costs $d-1$.
After these factors are removed the remaining amplitude
through order $j$ costs $(C(m+2)J)^{C(l+j+1)}$ by
the product rule. On $|r|\le2m^{-2}$ the powers of
$b$ are bounded, with fixed derivatives $N^{o(1)}$.
Use \eqref{e:graph-norm} for the leading term and its
coarse bound for the others, which sum to $o(1)$
after decreasing $\delta$. Outside $|r|\le m^{-2}$
integrate by parts $m$ times. With a Gevrey two cutoff
the bound is
\[
 C^m N^{3n-m}\sum_{l=0}^{O(m)}N^{-l}
                         (C(m+2)J)^{C'(l+m+1)}=o(1).
\]
These high derivatives are in $z$ and hold $e$ fixed.
Only equality rays survive in the supremum limit.

Take $N=\lambda$ with cutoff one on $[1/2,2]$. The
remaining $O(\log\lambda)$ bands in \eqref{e:one-linear}
have the same bounded operator estimates and total
input norm $O(\log\lambda\,e^{-c(\log\lambda)^{p-2}})$
by \eqref{e:power-dual}. This proves \eqref{e:directional-wave}.
Apply \eqref{e:graph-wave} on the chosen root and the
strict inequality on the other. The cross term for a
real wave tends to zero even on $E$ by $L^1$ approximation
and integration by parts at twice the output phase,
whose gradient is nonzero. This gives
\eqref{e:directional-mass}.

One may measure the derivatives in any analytic change
of spacetime coordinates, integrating on the original
observation slices. In \eqref{e:linear-bandwidth} the
chain rule costs at most another $C^{l+1}l!$. In
\eqref{e:directional-wave} use the transformed covectors
$K$. Losing $l$ leading derivatives in this change
involves at most $2l$ indices in nonsingleton groups
and costs at most $(C(m+2))^{Cl}$ by analyticity and
the same product count. Thus the estimates with a
deficit of phase factors apply unchanged.
\section{Curvature coordinates throughout the development}\label{s:criticalrank}

One scalar curvature measurement contains information
about all light directions. The growth of its successive
derivatives detects the support function of the arriving
null covectors. This also tests relations among curvature
derivatives of any fixed order.

In a local orthonormal frame take the $r$th covariant
derivative of the Weyl tensor, retaining its electric and
magnetic matrices as $W=E+iB$ and symmetrizing over
spatial derivative indices. Let $\cW_{r+2}$ denote the
orthogonal projection of this array onto
\[
 V_{r+2}=\left\{U\in\operatorname{Sym}^r\mathbb C^3
      \otimes\operatorname{Sym}^2_0\mathbb C^3:
                \sum_i U_{iI,ij}=0\right\}.
\]
The subscript zero denotes trace free matrices. Omit the
contraction at $r=0$. Thus $\cW_2=W$ and $\cW_3$ consists
of its three covariant spatial derivatives. These arrays
through order $r+2$ recover the entire Weyl jet through
$r$ derivatives. Indeed commuting derivatives gives
products of lower curvature derivatives. After commuting
a time derivative next to the curvature, the Bianchi
equations replace it by spatial derivatives. The same
equations give the contraction above up to the known
commutators, so the projection loses no further information.

At $x$ in a regular wave slab let $\mathcal N_x$ be the
set of null covectors on both roots normalized to unit
initial spatial frequency, as in \eqref{e:directional-wave}.
Put
\[
                    H_x(v)=\max_{K\in\mathcal N_x}|K(v)|.
\]
Use wave coordinates or any analytic change of them,
with frame analytic in the coordinates and the
undifferentiated metric.

\begin{theorem}\label{t:critical-rank}
For every datum in \eqref{e:deterministic-ball}, let
\[
                 f(x)=P(x,\cW_2(x),\ldots,\cW_q(x))
\]
with $P$ a nonzero real analytic function on a connected
open subset of the coordinate and array spaces. Then
$f$ vanishes only on a set of spacetime measure zero
where defined. If $P$ depends on the curvature variables,
then for almost every $x$ and almost every spacetime
vector $v$,
\begin{equation}\label{e:curvature-growth}
 \limsup_{k\to\infty}
 \left(\frac{R^k}{M_k}\left|
     v^{\otimes k}\partial^k f(x)\right|\right)^{1/k}=H_x(v).
\end{equation}
At almost every $x$ the corresponding upper bound holds
for every $v$.
In particular \eqref{e:spectral-intrinsic} gives local
coordinates almost everywhere in the maximal globally
hyperbolic development. The theorem requires only $p>2$
and the regular chart near the constant Kasner data.
\end{theorem}

\begin{proof}
We first prove \eqref{e:curvature-growth} where
$D_{V_q}P\ne0$. For $k=m+s_0+2-q$ the change from
$R^m/M_m$ to $R^k/M_k$ costs $e^{o(k)}$ in either
direction since $\log(M_{m+1}/M_m)=O(m^{1/(p-1)})$.
Write $P_k(x,v)=(R^k/M_k)v^{\otimes k}\partial^k f(x)$.

\smallskip
\noindent\emph{The upper bound.}
Fix $v$ on an observation slice and use $e=v/c$ on
an inner patch where $H_x(v)<c$, cutting it off within
this strict inequality. By \eqref{e:directional-wave}
and the derivative bound on the initial data, $c^{-k}P_k$
has $L^2$ norm at most $e^{o(k)}$ on each inner patch.
For any $c'>c$ the probabilities of $|P_k|>(c')^k$
are summable. Using countably many patches and constants,
then Fubini in time and $v$, proves the upper bound
almost everywhere.

We record a polynomial estimate to pass between individual
directions and balls. On a ball $B\subset\mathbb R^4$,
a polynomial of degree $k$ bounded by one off a fraction
$\epsilon$ has supremum at most $\exp(C k\epsilon^{1/8})$
for small $\epsilon$. From any point take a ray to the
boundary with exceptional fraction at most $\epsilon$
in radial volume, hence at most $\delta=\epsilon^{1/4}$
in length. On rescaling to $[0,1]$, use interpolation
at the good quantiles of lengths
$y_i=(1-\delta)(1-\cos(i\pi/k))/2$, $0\le i\le k$,
discarding any excess good length. The nodes lie in
$[y_i,y_i+\delta]$ and have spacings at least those of
the $y_i$. Hence the absolute Lagrange sum at zero is
bounded by that at $-\delta$ for the $y_i$. The alternating
signs give the Chebyshev value
$\cosh(k\operatorname{arcosh}((1+\delta)/(1-\delta)))$,
as required.

Thus for almost every $x$, simultaneously for balls
with rational data,
\begin{equation}\label{e:growth-ball}
 \limsup_k\ \sup_{v\in B}|P_k(x,v)|^{1/k}\le\sup_{v\in B} H_x(v).
\end{equation}
Indeed for any strict increase in the right side the
exceptional fraction tends to zero. Shrinking these
balls gives the upper bound in every direction.

\smallskip
\noindent\emph{The available polarizations.}
On any open set of null directions the principal curvature
waves span $V_{r+2}$ for every $r$. The contraction in
its definition is onto. The adjoint on homogeneous
polynomials sends $b(\xi)$ to the trace free symmetric
part of $\xi\otimes b(\xi)$, injective at every nonzero
real $\xi$. Thus the complex dimension is
$5\binom{r+2}{2}-3\binom{r+1}{2}=(r+1)(r+5)$.
For a spatial unit direction $n$ and oriented transverse
pair $e,f_0$, the electric part is a nonzero multiple
of the transverse trace free polarization and the magnetic
part comes from $n\times$ on one index. Gauge terms
cancel in the alternating second derivatives. Thus at
order $r$ the waves give the complex line
$n^{\otimes r}\otimes\zeta\zeta^t$, $\zeta=e+i f_0$,
up to conjugation and the common Fourier factor.
Use the stereographic coordinates of \eqref{e:weyl-directions}.
The products of two entries of the numerator of $\zeta$
span $1,z,\ldots,z^4$. At order $r$ the numerators span
$z^i\bar z^j$, $0\le i\le r+4$, $0\le j\le r$.
Indeed multiplying by $z,\bar z$ fills the next rectangle
except at two opposite corners, supplied by $1-z\bar z$.
These $(r+1)(r+5)$ functions are independent on every
open set, proving the assertion.

\smallskip
\noindent\emph{Detection on a ball.}
If \eqref{e:growth-ball} were strict on a set of positive
volume where $D_{V_q}P\ne0$, take a time slice and a set
$E$ of positive spatial measure there on which, for fixed
$b,k_0$,
\[
   \sup_{v\in B}|P_k(x,v)|\le b^k\quad(k\ge k_0),\qquad
                              \sup_{v\in B}H_x(v)>b .
\]
Take a density point $x_0\in E$ and $d\in B$ with
$H_{x_0}(d)>b$. The normalized covectors form a compact
smooth centrally symmetric surface by reversibility and
homogeneity. Maximize $K(d)+\lambda|K|^2/2$ there at
$K_*$ with $\lambda>0$ small. Identifying vectors and
covectors by the coordinate Euclidean metric, for
$d_*=d+\lambda K_*$ we have
\[
      (K_*-K)(d_*)\ge\tfrac12\lambda|K-K_*|^2,\qquad
         d_*\in B,\qquad c_*=K_*(d_*)>b .
\]
Thus $d_*/c_*$ supports $K_*$ with negative definite
tangential Hessian. Nearby covectors have smooth supporting
vectors $e$ with $c_*e\in B$, by projecting to the normal
space and rescaling. This persists near $x_0$. By the
spanning calculation and surjectivity of wave transport
choose such a $K_0$ with $a_*=\|A(x_0,K_0)\|>0$ for
the expression $f$.

Trace the ray back and use \eqref{e:focus} to choose a
listed wave, retaining $|Aa|\ge a_*|a|/2$. On the image
take the supporting vector for its actual direction,
and a cutoff equal to one there and supported in a
slightly larger neighbourhood. By continuity the two
equality rows have norms at most $2a_*$. The other
root from the same positive phase has strict slack
since the opposite equality ray starts with the opposite
covector. On $E$ the left side of \eqref{e:directional-wave}
is $O((b/c_*)^k e^{o(k)})$. By \eqref{e:directional-mass}
and the closed ball margin this would imply
\[
             \sqrt{9/10}\,a_*/2\le4a_*/100 ,
\]
a contradiction.

Consequently equality holds in \eqref{e:growth-ball}
for almost every such $x$ and every rational ball.
If the lower bound in \eqref{e:curvature-growth} failed
on a positive measure set of directions at one of these
points, take a density point of a set on which
$|P_k|^{1/k}\le b<H_x(v)-\eta$ for all $k\ge k_0$
with fixed $b,\eta>0$. In shrinking rational balls
containing that point the polynomial estimate contradicts
equality in \eqref{e:growth-ball}. This proves
\eqref{e:curvature-growth} where $D_{V_q}P\ne0$.

\smallskip
\noindent\emph{Analytic relations.}
If $f$ vanishes on a positive measure set, all its jets
vanish at the density points by the first nonzero Taylor
polynomial test. Thus $D_{V_q}P$ vanishes almost everywhere
there. Repeating with its components gives the same for
all derivatives in the last array. Restrict to a product
box containing a positive measure part of the graph.
Analyticity in the last variable gives vanishing there
with that variable fixed to any value in its box. Choose
one for which the restricted function is nonzero and
repeat with one fewer array. We reach a nonzero analytic
function of the coordinates vanishing on positive measure,
a contradiction. Applying the result to a nonzero partial
derivative in the highest array on which $P$ depends
completes the growth assertion.

Finally the differential determinant of
\eqref{e:spectral-intrinsic} is a nonzero polynomial in
$V_2\oplus V_3$ by the example of determinant $14400$
in Section~\ref{s:intrinsic}. Use countably many frames.
A local Killing field annihilates all four coordinates
and hence vanishes by continuity.
\end{proof}

\begin{corollary}\label{c:scalar-metric}
Within this family the single function $\Re\tr\cW^2$
on an open set in the indicated coordinates determines
the metric there.
\end{corollary}
\begin{proof}
For almost every point and direction the growth in
\eqref{e:curvature-growth} determines $p$, since
$\log M_k$ has power $p/(p-1)>1$ and $H_x(v)>0$ for
$v\ne0$. Even with unknown $R$ it gives $H_x/R$ by
continuity in $v$. This determines the closed convex
hull of $\mathcal N_x/R$ by separation. Every exposed
point is null, and the strict support construction above
exposes an open patch of directions. A quadratic form
vanishing on such a patch is a multiple of the inverse
metric. In an orthonormal frame evaluate at $(1,n)$
and extend to the whole unit sphere by analyticity.
The odd part removes the mixed terms and the spatial
part must be scalar. Thus the conformal class is fixed
almost everywhere, hence everywhere by continuity.
Under $\g\mapsto\Omega^2\g$ the given scalar changes by
$\Omega^{-4}$. It is nonzero almost everywhere by
Theorem~\ref{t:critical-rank}, fixing the scale as well.
\end{proof}

\subsection{Distinguishing events by nine curvature scalars}

The preceding calculation at fixed order also allows
two observations at distinct points, including points
on the same light ray. For the four entries of
\eqref{e:spectral-intrinsic} take the eight measurements
of \eqref{e:regular-contact} and one mixed product,
\begin{equation}\label{e:nine-scalars}
  \mathcal F=(\mathcal Q,L,G_{13}),\qquad
  G_{13}=\g^{-1}(\dd\mathcal Q_1,\dd\mathcal Q_3).
\end{equation}

\begin{theorem}\label{t:point-separation}
On a dense $G_\delta$ in each of the balls of
Theorems~\ref{t:spectral-main} and \ref{t:ordinary-balls},
$\mathcal F$ is an injective immersion on the maximal
globally hyperbolic development. Even up to simultaneous
reversal of the signs of $\mathcal Q_3,\mathcal Q_4,G_{13}$
it separates all points. Thus every local isometry in that
development fixes every point of its domain. The result
holds also at almost every centre of Theorem~\ref{t:lastvolume}.
\end{theorem}

\begin{proof}
Work in the regular wave slabs of Section~\ref{s:criticalwaves}.
Use both time directions in the same coordinates, so any
pair $x\ne x'$ is interior to such a slab. In the physical
inputs the joint differential of
\[
     (\cW_2,\ldots,\cW_q)(x),\qquad
     (\cW_2,\ldots,\cW_q)(x')
\]
is onto for each fixed $q$. We give the argument since
arbitrary pairs need not lie on a common spacelike slice.

First, an open set of null directions through $x$ misses
$x'$. For distinct times lift to the universal cover
and start at a lift of $x$. On the level of $x'$ the
reachable set in the corresponding time direction is
compact with interior. Indeed the speeds are bounded,
and causal curves parametrized by time have causal limits
by closed convexity of the velocity balls. Each boundary
point is reached by a null geodesic, since a timelike
connection reaches an open set and a causal curve failing
to be a null geodesic can be deformed to a timelike one.
If every ray went through $x'$, the connected sphere of
initial directions would give a single endpoint in the
discrete fibre above $x'$. This cannot contain the boundary
of the reachable set in $\mathbb R^3$. At equal times every
direction works.

Trace one such ray to the initial surface. Choose a
spherical phase there for which the two position maps
are locally invertible at both observation times. In
the argument preceding \eqref{e:focus} only finitely
many values of $b$ have to be avoided. Use a smooth
amplitude supported close to the starting point. Prescribe
a transverse trace free polarization on the chosen root
and zero on the other. This is possible by the two
initial equations in Section~\ref{s:criticalgraphs},
since we may prescribe independently the leading spatial
metric and second form in the actual transverse planes.
The time rows then vanish at leading order by the wave
conditions.

Here we use \eqref{e:wave-expansion} with $m=0$, a fixed
smooth background and a fixed truncation order as large
as needed. All coefficient bounds then use only finitely
many smooth norms. The residual bound is $O(N^{-K+C_q})$
through the orders needed for point evaluation after
evolution. Use an annular cutoff equal to one near unit
frequency, so the input variations are finite Fourier sums.
In \eqref{e:graph-wave} ordinary stationary phase now
gives a pointwise remainder $O(N^{-1})$ after removal
of the leading power, also for each normalized derivative
$N^{-1}\partial$. Indeed the stationary Hessians are
invertible for all four maps on the support, and off
their images integration by parts applies. Multiply
the input by $N^{s_0+2-q}$ and choose the constant phase
before taking the real part. The variation in order $q$
at $x$ tends to any prescribed curvature wave of
\eqref{e:weyl-directions} with its derivative indices
restricted to space. The order $q$ variation at $x'$
and all lower orders tend to zero. This uses the
nonvanishing transport on the polarization space and
the choice of a ray missing $x'$. The variations of the
frame itself are lower order. By the span in the proof
of Theorem~\ref{t:critical-rank}, a functional annihilating
the joint differential has zero top component at $x$
and by interchange also at $x'$. Descent proves surjectivity.

We now count conditions in the two independent curvature
jets. If at one point the gradients are free as in
Section~\ref{s:regularcontact}, prescribing $\mathcal Q$
costs four conditions on $W$ since the trace free parts
of $W,W^2$ are complex linearly independent. Prescribing
$L,G_{13}$ costs at least five further conditions on
$A=\dd\mathcal Q$. Indeed for the first and third rows
with given Gram matrix the first row varies in dimension
at most three and, if nonzero, the third row in dimension
at most two. The quadratic form restricted to the affine
hyperplane of the mixed product is nonconstant even
for a null first row. If the first row is zero the pair
varies in dimension at most three. Each other row costs
at least one condition.

If both points are exceptional, they already cost eight
conditions. For either matrix with a double eigenspace,
equality of the first complex traces costs more since
$\tr W^2=6\lambda^2$. The case $W^2=0$ has codimension
at least six on its own. For two remaining nilpotents
the first trace gradients are free by \eqref{e:weyl-directions}
and equality of $L_1$ costs another condition. The same
counts work with the stated change of signs.

Thus coincidence lies in semialgebraic sets of codimension
at least nine. The single point rank failures for the
first eight measurements have codimension at least five
by the same calculation as in \eqref{e:regular-contact},
using the arrays through $q=4$. On compact interior slabs
with pairs separated by a fixed positive coordinate
distance, finitely many physical Fourier coordinates give
the submersions. The bad projections are null since the
pair and point spaces have dimensions eight and four.
Use the countable slabs, exhaust the complement of the
diagonal and apply the open dense and conditioning
arguments of Section~\ref{s:regularcontact}. All finite
Fourier variations are allowed in the indicated norms.
Finally reversal of spacetime orientation conjugates the
two complex Weyl traces. This gives the assertion for
local isometries.
\end{proof}
\subsection{Separation for Sobolev data}
\label{s:sobolev-separation}

The same nine measurements apply to the Sobolev
open sets of the first part. On a closed manifold
two families of observers in disjoint regions can
exclude refocusing of an entire light cone to the
future.

\begin{theorem}\label{t:sobolev-separation}
In Theorems~\ref{t:central-observers},
\ref{t:central-physics} and~\ref{t:central-closed}
one can choose the open sets so that on a dense
$G_\delta$ the map \eqref{e:nine-scalars} is an
immersion throughout the maximal globally hyperbolic
development. In particular no point admits a nonzero
Killing germ.

The map separates points, even with the sign change
of Theorem~\ref{t:point-separation}, on the whole
future of the initial surface. If the fundamental
group is infinite it does so on the entire development.
Every local isometry within the indicated region is
therefore the identity on its domain. These assertions
also hold in the relative topology at mean curvature $-1$.
\end{theorem}

\begin{proof}
\emph{Smooth variations in the constraints.}
Shrink about the smooth data with no Killing initial
data of Corollary~\ref{c:central-entry-killing} or
Theorem~\ref{t:central-closed}. For the latter use at
least two balls, subdividing one if necessary.
Write $P$ for the constraint map, adjoining
$\tr_\gamma K_{\rm g}+1$ in the constant mean curvature
case. The derivative at the smooth centre has a right
inverse from $(H^{q-2})^4$, with an extra $H^{q-1}$
in the latter case, to $H^q\times H^{q-1}$.
Indeed the principal inverse in
Section~\ref{s:regular_inverse} localizes by a partition
of unity, since all cutoff commutators gain one
order in the remainder. The annihilator is again
smooth and consists of Killing initial data.
For the extra equation, normal displacement by $f$
uses at most two derivatives of $f$ in the second
form and none in the metric. It varies the mean curvature by
$(\Delta_\gamma-|K_{\rm g}|_\gamma^2)f$ while
preserving the constraints to first order. This is
invertible with $f\in H^{q+1}$ since
$|K_{\rm g}|_\gamma^2\ge1/3$.

Take the Hilbert right inverse $R$ at the centre.
Solving $P(b+Ru)=0$ defines a local retraction of
ambient data $b$. It preserves smoothness, also for
smooth finite parameter families. Indeed conjugate
by compositions of flows of smooth vector fields
spanning the tangent spaces. The conjugated $R$
depends smoothly in operator norm by its formula
in Section~\ref{s:regular_inverse}, since the smooth
centre and the Sobolev inner products are pulled
back together. The implicit function theorem then
gives smooth dependence of the pulled back solution
on the flow parameters. This proves smooth density
and integrates smooth tangents. At a nearby smooth
solution $b$ one may use $R(DP_b R)^{-1}$ as right
inverse, with the same smoothness property.

\smallskip\noindent\emph{Testing two events.}
Use the countable regular wave slabs of
Section~\ref{s:criticalwaves} in both time directions.
On a general closed manifold use wave maps into
a smooth reference metric on the product. Indeed
start with a Cauchy temporal function having the
initial surface as a level \cite[Theorem~2.14]{MinguzziTemporal}.
Arrange initial lapse one and shift zero as in
Section~\ref{s:criticalwaves}.
The identity is a wave map for the actual product
metric as target. Approximation of this target on
a larger compact slab by a countable smooth family
and Cauchy stability therefore give coordinates with
margins covering any given pair. Only a fixed finite
order is needed here. The domains of the compact
slabs with margins are open, with continuous dependence
through five metric derivatives.

At a smooth solution consider a point, or a pair
for which some null geodesic through each point
misses the other. The submersion proof of
Theorem~\ref{t:point-separation} applies to the arrays
through $\cW_4$. To see the freedom in the initial
wave take the spherical phase $\phi$ there in a
coordinate ball. In $(\dot\gamma,N^{-1}\dot K_{\rm g})$
use compactly supported amplitudes times $e^{iN\phi}$.
Take leading amplitudes $H,i\tau H/2$ with $H$
transverse trace free for $\dd\phi$ in the actual
metric and $\tau$ the desired time root. This kills
the other root. Solve the linearized constraints
successively in powers of $N^{-1}$ by the symbols
in \eqref{e:polarizations}, adjoining $\tr K$ in
the second block when needed. The symbols are onto
also with this row, as is seen with $\xi=e_3$.
Thus for any fixed $k$ the errors can be made
$O(N^{-k})$ in the target Sobolev norms. Remove
them by the right inverse at $b$ before taking real
parts. The correction is negligible by linear wave
energy. The propagation in \eqref{e:graph-wave}
uses only short coordinate pieces, and the wave map
condition still makes the linearized gauge covector
algebraic in the metric variation. Hence the same
two polarizations arrive, with arbitrary phase and
nonzero transport factor.

On each compact slab exhaust these pairs by requiring
in each direction that the maximum distance of the
null arrival from the other point on its time slice
be at least $1/m$, in a fixed auxiliary metric.
This is a closed test depending continuously on the
data. Use finitely many smooth variations for the
single points and the pairs with margin $1/(2m)$,
which cover the required sets for nearby data.
The codimensions five and nine in the proof of
Theorem~\ref{t:point-separation} give density by projection from these finite
parameter families. Success is open by compactness.
Adjoin the exterior of the closure of the slab
domain and intersect the open dense sets over the
slabs and $m$.

For infinite fundamental group the argument in
Theorem~\ref{t:point-separation} works on the
noncompact universal cover, since deleting one
point leaves it connected. On any closed manifold,
if every null geodesic from the earlier point
passes through the later one, the causal future
of the former contains the entire later Cauchy
slice. Indeed its intersection is closed with
interior and only the later point could be on
the boundary. The reverse refocusing implies the
forward one, since the map between the two spheres
of directions is then continuous and injective,
hence onto. For two events to the future of launch
this is impossible. Both inextendible observers
from the disjoint balls cross the later slice.
An initial point in the causal past of the earlier
event would then belong to both disjoint compact
sets in Section~\ref{s:central-closed}.
\end{proof}
\contentspart{Radiation on a last Kasner interval}
\section{What a last Kasner interval would imply}\label{s:magnetic}

We return to $p\ge10^6$ and the closed ball
\eqref{e:deterministic-ball}. The regular initial marking
is now kept fixed. Suppose there is a positive volume of
terminal positions among the retained labels of
Proposition~\ref{p:real-dichotomy}. Take a positive volume
compact set $K$ of density points with one last word,
fixed row signs, positive lower bounds on all used
divisors and all spatial jets of the last twist zero.
This is possible by countable exhaustion and the density
argument in Section~\ref{s:criticalrank}. Constants below
may depend on these restrictions. Write $X$ for the
final free rows and speeds extrapolated to zero, with
$n_1>0>n_2>n_3$.

\subsection{Recovery at the original spatial radius}

Use $j,A_j,b(j),j_P$ of Proposition~\ref{p:sharp-free}.
After the last centre, apply the fixed word to $g[j]$
and denote the resulting lines at time zero by $X_j$.
They agree with recovery at $t_P$ through order
$\widehat K_P$ followed by extrapolation to zero,
since the preceding reflections cancel. On smaller
disks the fixed differentials and divisions cost at
most $e^{C(j+1)}$, so \eqref{e:sharp-jet-width} holds
also for $X_j$ and the jets converge to those of $X$.

Writing $W(X)=-X_1\cdot\curl X_1$, we have
\begin{equation}\label{e:sharp-flat}
 \begin{split}
 |\nabla^a X(x)|&\le M_a R^{-a}
                \exp(C(a+1)(1+\log(a+2))^9),\\
 |W(X_j)|&\le \exp(-c j^{p-1}(1+\log j)^{40})
 \quad\text{on disks of radius }e^{-j-C(1+\log j)^{41}}.
 \end{split}
\end{equation}
The first bound follows as in \eqref{e:sharp-free}.
For the second bound the limiting zero jet and the tail
of \eqref{e:sharp-jet-width} give errors $\le e^{-cj^p}$
through $\lfloor c_1 j^{p-1}\rfloor$ orders at $x$ for
small $c_1$. Taylor's remainder on the indicated disk
gives the result, also with any fixed additional derivatives.

\subsection{A necessary magnetic condition}

Write $\mathcal N$ for the harmonic lapse and put
\[
 T=m(1+\log(m+2))^{20},\quad k=m+s_0+1,\qquad
              \mathcal B=\mathcal N^4\Im\tr\cW^2 .
\]
With the cutoffs of \eqref{e:one-linear}, for every
sufficiently large $m$,
\begin{equation}\label{e:vanishing-magnetic}
 \frac{R^m}{M_m}\sup_K\left(
 |\nabla^k\mathcal B(v,T)|+
 |\nabla^k D\mathcal B(v_J,T)[\one_{\lambda^{1/2}<\Lambda\le\lambda^2}v]|
                                      \right)\le e^{-cT}.
\end{equation}
Here all derivatives are spatial. To prove the estimate
extend each $v_L$, $L\ge J$, through $T$ with disk
width $\exp(-j-C(1+\log(2+j))^{43})$. For variations
through frequency $2L$ of unit base norm the cost for
$a=0,1,2$ is
\begin{equation}\label{e:magnetic-band}
 |\nabla^k D^a\mathcal B(v_L,T)|\le L^k
  \exp\{CT+C(1+j)^2+C(k+1)(1+\log(2+j))^{43}+Ck\log(k+2)\}.
\end{equation}
Indeed take $j_P\le j<j_{2P}$. Up to $8P^2$ use the
old windows to time $T$ or their end with the smaller
width, adding the higher frequencies at cost
$\exp(CT+C(1+j)^2)$ for input differentiation as in
\eqref{e:narrow-cost}. If $T>8P^2$, use the new recovery
at $t_P$. We have
\[
 P^{200}\asymp j^p,\qquad
           T=o(j^{p-1}(1+\log j)^{40}),\qquad j=o(P^2).
\]
By \eqref{e:sharp-flat} the growing twist through $T$
is smaller than $e^{-C_*T}$ for every fixed $C_*$.
The other factors are $O(e^{-ct})$. The order $P^{200}$
sum has initial and residual errors below $e^{-P^{200.6}}$.
Weight the speed difference by $e^{c'P^2}$ as in
Lemma~\ref{l:last-reading}. Width loss $CTe^{-c'P^2}$
and amplification $e^{CT}$ permit complex input radius
$\exp(-C'T-C'(1+j)^2)$, giving \eqref{e:magnetic-band}.
Real uniqueness gives common solutions on overlaps.
For the intermediate bands one may start at $v_J$
and add any fraction of the intervening frequencies,
since the change $\le e^{-c_\delta(\log\lambda)^p}$
fits this margin.

Choose $P_*\asymp\sqrt T$ covering $T$, $j_*=j_{P_*}$.
Replacing $v$ by $v_{\exp j_*}$ costs less than $e^{-T^3}$
through order $k$ by \eqref{e:magnetic-band} and
$A_{j_*}\asymp T^{100}$. Reduce the high order sum to
order $\lceil T^2\rceil$ at cost $e^{-cT^3}$ since every
spatial factor there costs $e^{-cT}$ and each derivative
has log cost $o(T)$. For $\log J\le j\le j_*$ translate
$X_j$ to $T$ and evaluate this same normalized expression
setting the first diagonal twist and its derivatives to
zero in the spatial factors. This substitution is
algebraic in the characteristic frame. At $j_*$ its
cost through order $k$ is below $e^{-T^3}$ by
\eqref{e:sharp-flat}. The remaining exponentials have
rates $n_a+n_b$ for $a\ne b$ or $2n_i$ for $i\ge2$.
Logarithmic volume derivatives add at most a linear
factor in $T$. Every magnetic term contains a scaled
spatial derivative or bracket, so the modified expression
is $O(e^{-cT})$ on the wider disks of
\eqref{e:sharp-jet-width} reduced by $T^{-C}$ for the
divisors. Cauchy estimation in the free rows at parameter
radius $T^{-C}$ gives successive changes
$\le e^{-cT-A_j+Cj^{p/20}}$, reducing $c$ if necessary.
After $k$ derivatives the additional log cost is
$kj+Ck b(j)+C(k+1)\log T$. Up to $3\log\lambda$ the
excess over $\log(M_m/R^m)$ after subtracting $A_j$
is $O((m+1)(1+\log m)^9)=o(T)$. Above it the negative
$A_j$ absorbs the excess, and the starting term at
$\log J$ has strict slack. This proves the first bound.
Apply the band argument of \eqref{e:one-linear} using
\eqref{e:magnetic-band}. The additional exponent is
$o((\log\lambda)^p)$ on the middle bands and absorbed
by $A_j$ on the far tail. This gives the second bound.
\section{The null directions of a terminal interval}\label{s:terminalrays}

We must now evaluate the linear functional in
\eqref{e:vanishing-magnetic}. Its two time frequencies
approach zero. A spatial derivative can still distinguish
one of the incoming rays, since the corresponding light
cones start at different positions.

\subsection{A common late frame}

Localize near a density point of $K$. For the background
$v_J$ of Section~\ref{s:magnetic} work from a large fixed
$t_0$ to $T$. Use the Fermi variables \eqref{e:frame_fields}.
There are smooth spatial fields $\kappa>0,u>1,b\ne0$,
depending on $J$, and a time independent oriented rotation
such that
\begin{equation}\label{e:terminal-frame}
 \begin{gathered}
  n=\kappa f(u),\qquad
  \bar k=\diag n+O(e^{-ct}),\qquad(\bar c,\bar s)=O(e^{-ct}),\\
  \bar D=e^{-\kappa t}(e_3\otimes b+O(e^{-ct})).
 \end{gathered}
\end{equation}
The coefficients can be extended to a fixed neighbourhood
retaining these estimates. They are the true ones within
distance $\rho(t)=\exp(-C_0\min(t^{\theta/2},1+\log J))$
of $K$. All fixed order estimates hold with possibly
smaller $c$. Up to any prescribed $C_*m$ derivatives,
order $l$ can cost $G^{C(l+1)}$, $G=C(m+2)J$.
The parameters converge in fixed orders within $O_M(J^{-M})$
for every $M$.

Indeed on a window $t\asymp P^2$ first use
\eqref{e:sharp-flat} at $j_P\le\log J$ and then add
frequencies up to $J$ with errors $e^{-cP^{100}}$ by
\eqref{e:narrow-cost}. On later windows use the direct
extension for $v_J$ in the proof of \eqref{e:magnetic-band}.
In the normalized incident frame the metric is
$I+O(e^{-ct})$ and its positive square root gives an
orthonormal coframe with angular velocity $O(e^{-ct})$.
The changes at overlapping windows are summable by
\eqref{e:sharp-jet-width}. Rotate to the transported
frame. The three speed rows are exterior products with
rates $d_i=\sum n_a-n_i$, namely
$-\kappa(1+u)^2,-\kappa u^2,-\kappa$. This gives the
last line, including the spectral gap. Spatial derivatives
of the rotation in the brackets are multiplied by
$\bar D$. Cauchy estimates on the smaller disks give the
claimed derivative costs.

For the extension read the axes by spectral projection
of $\bar k$, the parameters by
$-(\bar n_1+\bar n_2),-\bar n_1/(\bar n_1+\bar n_2)$
and the third projection of $e^{\kappa t}\bar D$.
Changes between successive integer times are $O(e^{-ct})$.
Sum them with cutoffs one within $4\rho(t+2)$ and zero
outside $10\rho(t+2)$, using local rotation coordinates.
Convolving thickened indicators with a Gevrey two kernel
costs $C^{l+1}(l!)^2\rho^{-l}$ at order $l$. Extend the
decaying remainders by the same cutoffs with a smooth
time partition. The fixed order convergence follows by
comparing to the true solution through
$c_2(\log J)^{2/\theta}$ with small $c_2$ using
\eqref{e:narrow-cost}, then summing the exponential tails.
The remaining causal displacement is less than
$\rho(t)/100$. Thus the extended coefficients suffice
for the linear calculation.

Let $V=(\delta k,\delta c,\delta s,\delta D)$.
In the fixed Euclidean energy of \eqref{e:fermi} write
\begin{equation}\label{e:late-linear}
 V_t=\sum_i A^i\partial_i V+B V,\qquad
 A^i=\sum_a\bar D_a^i\mathcal A_a,\qquad B=B_\infty+O(e^{-ct}).
\end{equation}
The $\mathcal A_a$ are constant symmetric matrices.
Suppressing variation signs, the first three blocks of
$B_\infty$ on $(k,c,s)$ are
\[
 0,\quad (\textstyle\sum n_i-n_a-n_b+n_c)c_{abc},\quad
 d_b s_b+2d_b\big(s_b-\sum_j c_{jbj}\big)
                         +2\sum_j(n_b-n_j)c_{jbj}.
\]
These follow by differentiating the brackets and using
the momentum equation in the $s$ row of \eqref{e:fermi}.
The $D$ rows have rates $d_i$ and can feed the other
rows via background derivatives. There is no such term
in $C=c_{231}$ since the limiting off diagonal entries
of $\bar k$ vanish identically. If $e_C$ denotes this
unit coordinate with its antisymmetric partner, then
\begin{equation}\label{e:late-gap}
 \|\exp((B_\infty-2n_1 I)s)-e_C e_C^*\|\le C_0 e^{-cs},\qquad s\ge0 .
\end{equation}
In fact the remaining blocks are triangular with rates
$2n_2,2n_3,d_i,3d_i,0$. At the terminal time
\begin{equation}\label{e:late-magnetic}
 D\mathcal B=(\ell e_C^*+L_0)V+L_1\partial_x V,\qquad
              \ell=\kappa^3 u(u+1)^2(u+2)(2u+1),
\end{equation}
up to the overall magnetic sign, with $L_0$ bounded and
$L_0e_C,L_1=O(e^{-cT})$. Indeed the scaled electric
diagonal is $n_i d_i$. For $C=1$ the magnetic diagonal
variation from the connection
$(c_{abc}-c_{bca}+c_{cab})/2$ is
$\kappa(-u^2-4u-1,u(u+2),2u+1)/2$ by Codazzi.
Twice its contraction with the electric diagonal gives
$\ell$.

\subsection{Two limiting canonical maps}

From the regular surface of Section~\ref{s:thin} the
time integral of the maximum speed is bounded and that
of the spatial Lipschitz bound on $|\bar D p|$ for unit
$p$ is $o_r(1)$ on the causal past of $K$. Up to $T_b$
use \eqref{e:transverse-physical} and the common interval
estimates. On later bands the integral is $\le Ce^{-P^{0.7}}$
by the exterior product disks, using the triangle inequality
on the three contractions before taking their norm.
This argument needs no lower bound on a momentum pairing.
On the last extension use \eqref{e:terminal-frame}.
Thus the final spatial covector $\eta$ and initial one
$\xi$ satisfy
\[
                    c_0\le|\eta|/|\xi|\le C_0 .
\]
For equal final $x,\eta$, $|\eta|=1$, the two inverse
rays start a positive distance apart. Indeed in short
lifts their displacements projected on $\eta$ are
$\mp\int|\bar Dp|\,\dd t+o_r(1)$ by homogeneity and
the small integrated force. The first unit of scaled
time contributes a fixed lower bound by
\eqref{e:kas_early}. Take the period larger than four
times the travel bound and the initial change of surface
small. These choices can be made before fixing $r$.

Put $b_*=b(x_c)/|b(x_c)|$ at a density point and choose
$d>0$ small. On $|b_*\cdot\eta|>d|\eta|$ after localizing,
\[
 |\bar D\eta|=e^{-\kappa(x)t}(|b(x)\cdot\eta|+O(e^{-ct}))
\]
on fixed annuli. From a late enough $t_0$ the tail fits
one generating function close to identity in each fixed
order. Indeed the Hamiltonian derivatives are integrable,
and in an order $l$ flow derivative the sum of branching
orders minus one over the branching vertices is at most
$l-1$. Iterating the variational equations thus costs
at most $G^{C(l+1)}$ including $(Cl)^{Cl}$ allocations.
The same applies to the inverse. Along a ray ending at
$x_f$ use $\kappa(x_f)$ in the exponential since
$t|x(t)-x_f|=O(te^{-ct})$. Passing to the limit gives
two homogeneous symplectic maps. At final $x$ normalize
by $|\xi|=1$ to get two smooth radial surfaces
$\Sigma_x^-=-\Sigma_x^+$ on these cones. The finite
maps at $T$ for $v_J$ approximate them to every fixed
order within $O_M(J^{-M})$ by the background comparison.

\subsection{A spatial supporting vector}

Maximize $v\cdot\eta$ on each surface for unit $v$
near $b_*$. Maximizers are in the interior of
$b_*\cdot\eta>2d|\eta|$ by the uniform radial bounds.
In any smaller open set of directions there is a ball
of unique nondegenerate maxima on both sheets. Indeed
maximize $v\cdot\eta+\epsilon|\eta|^2/2$ on the first.
At a maximum $q$,
\[
      (v+\epsilon q)\cdot(\eta-q)\le-\epsilon|\eta-q|^2/2 .
\]
Use the open margin about this new direction and repeat
on the other sheet. On a smaller ball one sheet has
strictly greater support, or the two support functions
agree identically. In the latter case their gradients
in the homogeneous extension are the same maximizing
point.

By countable selection of rational balls and margins
there is a positive measure compact $E\subset K$ with
one such alternative on the same ball. Equality can be
tested on a countable dense subset. Take a density point
$x_0\in E$. For a smooth choice $q(x)$ near a maximizing
point on the selected sheet choose its normal $e(x)$
normalized by $e\cdot q=1$. Then on $E$
\begin{equation}\label{e:spatial-support}
     |e\cdot\eta|\le1\quad(\eta\in\Sigma_x^+\cup\Sigma_x^-)
\end{equation}
with equality only at $\pm q$, possibly with both roots.
On the $2m^{-2}$ neighbourhood the bound becomes
$1+O(m^{-2})$ by smoothness, also for the finite maps.
The other root from the same initial phase point has
strict slack near this image or leaves the cone. Arrival
at $q$ would violate the separation of initial positions,
and arrival at $-q$ would require the opposite initial
covector.

For later use fix $\rho_*=2^{-10}$ and arrange a positive
matrix $L$ with
\begin{equation}\label{e:transverse-matrix}
 L^2=a^2I+C_2^2 b_*b_*^t,\qquad |L^{-1}e|\le1,\qquad
 |L\eta|\le\rho_*/4\quad\text{if }|b_*\cdot\eta|\le10d|\eta|
\end{equation}
for rays with $1/4\le|\xi|\le4$. Take $C_2>8/c_0$,
then $a,d$ small and finally the opening about $b_*$
much smaller than $ac_0$. By the force estimate take
$t_0$ so late that the remaining change in direction
is less than $d/10$. This permits a smooth partition
at $t_0$ with the transverse part in
$|b_*\cdot\eta|\le4d|\eta|$ and the other part in
$|b_*\cdot\eta|\ge3d|\eta|$.
\section{Propagation into the last interval}\label{s:terminalentry}

Use the same unit $L^2$ inputs as in
\eqref{e:wave-expansion}, $1/4\le|\xi|\le4$,
$k=m+s_0+1$. In the two root integrals at $t_0$
the Fermi data have amplitude
\begin{equation}\label{e:fermi-entry}
    N^{-k}|\xi|^{-m}\chi_1(r)
                  \sum_{a=0}^{K_*}N^{-a}b_{\pm,a}(y,\xi),
       \qquad |\partial^l b_{\pm,a}|\le G^{C(a+l+1)}
\end{equation}
with $K_*$ any sufficiently large fixed multiple of $m$.
The leading coefficient has bounded fixed derivatives.
We justify the entry formula and separate the part for
which the time frequencies may coalesce early.

\subsection{Gauge and polarization}

A change of harmonic time and normal labels acts by
$\lie_X\g$ with $X=\varphi\partial_t+Y^i\partial_i$,
\[
 \ddot\varphi=\alpha^{-1}\partial_i
   (\alpha(\bar D^t\bar D)^{ij}\partial_j\varphi),\qquad
 \dot Y^i=(\bar D^t\bar D)^{ij}\partial_j\varphi,\qquad
 \alpha=\sqrt{\det\gamma}/\mathcal N .
\]
These equations follow from harmonicity and zero shift.
The lapse has relative change $X\log\mathcal N+\dot\varphi$.
Consequently the change of the measured scalar is
$X\mathcal B+4\dot\varphi\,\mathcal B$, independent of
frame rotation. If the initial gauge data at $t_0$ have
order $l$ norms $\le C^m N^{-m+C}(CN)^l$ through $k+C$,
these bounds persist with a further $C^m$.
Indeed for $(\dot\varphi,\bar D\nabla\varphi)$ the second
diagonal block is $(\tr\bar k)I-\bar k<0$ and the
other zero order coefficients are exponentially small.
In energies weighted by $(C_1 N)^{-l}$ the same order
growth is $C(1+l)e^{-ct}$, the lower order column sums
$\le\sum_{a\ge1}G^{C(a+1)}(C_1 N)^{-a}=O(N^{-1/2})$
for small $\delta$. Integrate for $Y,\varphi$.
By \eqref{e:terminal-frame} the scalar and its derivatives
have a decaying factor $e^{-cT}$, each derivative on the
background costing $G^C/N$ relative to the gauge data.
Thus the gauge contribution after $k$ derivatives is
$\le e^{-cT} C^m N^C$, exponentially small since
$\log N=o(m)$ and $m=o(T)$.

On the finite part use Gaussian coordinates initially
and join to the actual harmonic time and normal marking
before $t_0$, choosing the background wave source there.
The two regular coordinate systems can be joined with
a fixed Gevrey two cutoff of their difference after
aligning the reference time parameters on a short slab.
Smallness preserves the spacelike margin. Outside the
past domain extend lapse, shift and positive spatial
metric with this same regularity. The sources are fixed
for the linear wave and the time source vanishes at
the late end. All background derivatives through $C_*m$
have the bounds used in Section~\ref{s:criticalgraphs}.
The actual variation of the marking differs by a gauge
as above, with the required estimates at $t_0$ by
the finite interval energy and translation conjugacy
of the chart inverse. Indeed each extra background
derivative in those estimates costs $G^C/N$.

Near $t_0$ remove the linearized shift by integrating
$\dot Y^i=-\gamma^{ij}h_{0j}$ and integrate the angular
velocity for the frame rotation. For a phase integral
take the amplitude divided by $iN\Phi_t$, differentiate
and repeat on the lower order error. The denominator
is bounded away from zero near the graph after removing
$N$. Use the resulting values at $t_0$ as exact gauge
and rotation initial values. Each step costs $G^C/N$.
Off the graph use integration by parts as in
Section~\ref{s:criticalgraphs}. Passing to $k,c,s$
in \eqref{e:frame_fields} uses at most one metric
derivative and $D$ starts one power lower. This gives
\eqref{e:fermi-entry} after reduction to the graph,
with errors through $k+C$ derivatives $\le N^{-c_1m}$
for any preassigned $c_1$ by increasing the truncation.
Even growth $e^{C(T+m)}G^{C(m+1)}$ leaves these errors
exponentially small, since $T=o(m\log N)$ and $\delta$
is chosen last.

Each time root separately satisfies the coefficient
equations of \eqref{e:late-linear}. Indeed the linearized
wave condition satisfies the homogeneous wave equation
by Bianchi, up to first derivatives of the residual.
Its initial value and normal derivative vanish to the
computed orders by the gauge and constraints. The
invertible two initial rows and the transport recursion
\eqref{e:wave-transport} give zero at each order on each
root. The shift and rotation primitives therefore give
the Fermi equations separately. Coefficients on a graph
are unique by testing a first nonzero one on a local
wave \eqref{e:graph-wave}.

Write $\zeta=\bar D\eta/|\bar D\eta|$. The leading
matrix of the second form satisfies
$k\zeta=(\tr k)\zeta$ by the momentum constraint.
Its transverse trace free part is the transverse
metric polarization times $i\Phi_t/2$, hence the map
onto that plane is surjective. The remaining longitudinal
line $\zeta\zeta^t$ is transported to itself. Indeed a
scalar gauge wave of order one lower with the same phase
gives precisely the spatial Hessian of its normal
displacement at leading order and has nonvanishing
scalar transport. This identifies the quotient used
below.

\subsection{Transverse frequencies}

For the transverse part of \eqref{e:transverse-matrix}
put $F=\rho_*N$, $j_*=k+m+4$ and
$\|h\|_j=\sum_{l=0}^j F^{-l}\|(L\nabla)^l h\|_2$,
using all ordered indices. We claim
\begin{equation}\label{e:transverse-negligible}
 \|\lambda^{\beta(x)}e^{-2n_1(x)T}e(x)^{\otimes k}
             \partial_x^k D\mathcal B(T)\|_{L^2(E)}
                      \le e^{-cm}
\end{equation}
for any bounded $\beta$. Initially
$\|V(t_0)\|_{j_*}\le4^m N^{-k+C}$.
Indeed on $|r|\le2m^{-2}$ the factor
$|L\partial_x\Phi|$ is below $\rho_*/2$. A deficit
$l$ in $a$ powers of $N$ leaves at least $(a-2l)_+$
single factors. After weighting, a term from amplitude
$i$ costs
$C N^{3n-k}4^m 2^{-(a-2l)_+} N^{-l-i}G^{C(l+i+1)}$.
Outside, integrate by parts $C_3m$ times. Fixed spatial
cutoffs with the same bounds are allowed.

Let $Z=e^{-2n_1(x)t}V$, $B_0=B_\infty-2n_1I$.
Then $Z_t=B_0 Z+\mathcal R(t)Z$ with
$\mathcal R=A^i\partial_i+B-B_\infty+2tA^i\partial_i n_1$.
By symmetry and $\int_{t_0}^\infty\|\nabla A\|_\infty$
arbitrarily small, the top order commutators cost
at most $m$ in the integrated exponent. Lower orders
cost $O(N^{-1/2})$ per unit time by the column sum
above, hence
\[
            \|Z(t)\|_{j_*}\le C4^m N^{-k+C} e^{C(t-t_0)+m}.
\]
Use this estimate directly to $t_d=C_d\log N$. Afterwards
$e^{B_0s}$ is a uniformly bounded multiplier by
\eqref{e:late-gap}. Its positive derivatives act on the
decaying complement, costing $G^{C(l+1)}(1+s)^l e^{-cs}$
at order $l$, summable with the chosen weights.
Also $\|\mathcal R h\|_j\le C_L N e^{-ct}\|h\|_{j+1}$.
For large $C_d$ each Duhamel insertion costs $N^{-3}$
and one derivative. After $m$ insertions
\[
 \|Z(T)\|_{k+1}\le C\|Z(t_d)\|_{j_*}
          +N^{-3m}\sup_{[t_d,T]}\|Z(t)\|_{j_*}
                    \le C4^m N^{-k+C'}e^m .
\]
In \eqref{e:late-magnetic} one additional derivative
costs $CN$ and derivatives on the removed exponential
cost $(1+T)G^C$ each. By $|L^{-1}e|\le1$ the output
costs at most $CN^{C''}(4\exp(1)\rho_*)^m$, giving
\eqref{e:transverse-negligible}.
\section{The persistence of a radiative polarization}\label{s:signedtransport}

In the other cone fix a sign $\varsigma=\pm1$ for the
time root. After fixing the number of pieces in
\eqref{e:many-phase} take $\epsilon>0$ small and then
$\delta$ small. With $\kappa_0$ the limiting parameter
at $x_0$, let
\begin{equation}\label{e:join-time}
 t_b=(1-\epsilon)\log N/\kappa_0,\qquad
      N^{\epsilon/2}\le Ne^{-\kappa(x)t_b}\le N^{2\epsilon} .
\end{equation}
The inequalities hold on a sufficiently small fixed
patch. This time is local to the wave calculation.

\subsection{Transport on one root}

Stop the earlier subdivision times a short fixed interval
before $t_0$, joining the last moving subdivision by a
Gevrey two interpolation. Extend the last generating
function $S$ alone on the cone of
Section~\ref{s:terminalrays}. In the entire phase
neighbourhood $\Phi_t=\varsigma|\bar D S_x|$ and
$\nabla_x\Phi=S_x$. Put
\[
 \mathcal L=\partial_t-A^i\partial_i-B,\quad H=|\bar D S_x|,\quad
 Q=\varsigma H I-A^i S_{x_i},\qquad \zeta=\bar D S_x/H .
\]
For a symmetric matrix $K'$ set
\[
 L_\zeta K'=(-\zeta_a K'_{bc}+\zeta_b K'_{ac},K'\zeta),\quad
 E K'=(K',\varsigma L_\zeta K',0),\quad
 E^\dagger=E^*/2,\quad P=E E^\dagger .
\]
Here $E$ denotes the embedding, distinct from the set
of observation points. By \eqref{e:fermi}, $P$ projects
orthogonally onto $\ker Q$,
$P A^i P=\varsigma H_{\eta_i}P$ by differentiating
$QE=0$, and $\|Q_\perp^{-1}\|\le1/H$ on the complement.

Use the amplitudes of \eqref{e:fermi-entry} now depending
also on $t,x,z$, with coefficients $a_j=E p_j+c_j$,
$P c_j=0$. Solve
\begin{equation}\label{e:signed-recursion}
 \begin{gathered}
 c_0=0,\qquad c_{j+1}=iQ_\perp^{-1}\mathcal L a_j,\qquad
        E^\dagger\mathcal L a_j=0,\\
 \mathcal T p_j=M p_j-E^\dagger\mathcal L c_j,\qquad
 \mathcal T=\partial_t-\varsigma H_{\eta_i}\partial_i,\qquad
 M=E^\dagger(BE-\partial_t E+A^i\partial_i E).
 \end{gathered}
\end{equation}
The first two equations cancel every row of
$iQ a_{j+1}+\mathcal L a_j$. The variables
$(y,\xi,r)$ stay fixed under $\mathcal T$ by the
phase equation. In particular no shrinking of the
$r$ neighbourhood is needed.

We explain the matching at $t_0$. Reduce to the graph
as in \eqref{e:wave-transport}. At order $j$ the new
contribution is $a_j|_{r=0}$, all others being known.
Two reduced representations solving the equations and
agreeing to order $j-1$ differ at order $j$ by a vector
$w$ with $Q_0 w=0$. The next equation projected by
$P_0$ gives an ordinary transport equation for $w$.
Indeed the first reduction of $iNQ$ differentiates
in $z$ the product of $|\xi|^{-m}w$ with
$\int_0^1\partial_{r_l}Q(t,y,\xi,sr)\,\dd s$. The identity
$P(\partial_r Q)P=0$ eliminates differentiation of the
scalar and the projected part of the derivative of
$w=P_0 w$. The remaining terms are order zero.
Hence one can take $p_j(t_0)$ to be $E_0^\dagger$
of the target coefficient minus the known contributions,
extending constantly in $r$ near zero. Uniqueness recovers
also the complementary rows. Multiply each initial value
by an angular cutoff one above $4d$ and zero below $3d$
in the ratio of Section~\ref{s:terminalrays}. All
remaining initial coefficients, including derivatives
of this cutoff, lie in the transverse part already
estimated. Spatial cutoffs outside a neighbourhood of
the causal past contribute only nonstationary errors
there.

\subsection{The limiting screen}

Let $x_f$ be the final position at fixed $(y,\xi,r)$
and use a subscript $f$ for evaluation there. Along
the last ray, $\zeta=\operatorname{sgn}(b\cdot S_x)e_3+
O(e^{-ct})$. Thus
\[
                  M=G_f+O(e^{-ct}),\qquad
                   e^{-\kappa_f t}Q_\perp^{-1}=O(1).
\]
The matrix $G_f$ is obtained by projecting $B_\infty$
onto either moving subspace at the third direction.
Dropping $f$ on the coefficients, substitution gives
\begin{equation}\label{e:terminal-screen}
 \begin{aligned}
 (G_f K')_{ij}&=-\kappa K'_{ij}/2 &&(i,j\le2),\\
 (G_f K')_{i3}&=(3d_i-n_i+n_3)K'_{i3}/2 &&(i\le2),\\
 (G_f K')_{33}&=-3\kappa K'_{33}/2+
                           \sum_{i\le2}(n_3-n_i+\kappa)K'_{ii}.
 \end{aligned}
\end{equation}
Its shift by $\kappa I/2$ has bounded semigroup and a
gap off the zero eigenvalue. Thus $e^{\kappa_f t/2}p_0$
is bounded and its upper two by two block converges
with error $O(e^{-ct})$, also in fixed derivatives.
Use Duhamel with the shifted semigroup and the integrable
error. In the limiting true background take smooth
transverse axes tending to the first two. The physical
trace free screen $P_s$ has no longitudinal source by
the gauge argument in Section~\ref{s:terminalentry}.
It satisfies
\[
   \frac{\dd}{\dd t}(e^{\kappa_f t/2}P_s)
                     =O(e^{-ct})e^{\kappa_f t/2}P_s .
\]
The fundamental matrix and inverse have limits by
integration. The initial map onto this plane is
surjective. Consequently
\begin{equation}\label{e:surviving-row}
          K_b=e^{\kappa(x)t_b/2}(a_0(t_b))_{k_{12}}
\end{equation}
converges to a nonzero row on rays arriving in the
retained set, with the cutoffs equal to one. The
longitudinal contribution tends to zero. The assertion
for $v_J$ follows by convergence on each finite interval
and uniform tails. Replacing $\kappa_f$ by $\kappa(x)$
costs $O(t_b e^{-ct_b})$ in the exponent.

\subsection{Error through the joining time}

For $l\le C_*m$ we have
\begin{equation}\label{e:signed-bound}
 \big|\partial^l(e^{(1/2-j)\kappa(x)t_b}a_j(t_b))\big|
                                  \le G^{C(j+l+1)} .
\end{equation}
In coordinates $(y,\xi,r)$ use the weights
$e^{(1/2-j)\kappa_f t}$. In the complement recursion
the new weight absorbs the factor $e^{\kappa_f t}$ in
$Q_\perp^{-1}$. The transported part has generator
$G_f+\kappa_f I/2-j\kappa_f I+O(e^{-ct})$ and the source
uses at most one derivative of the weighted complement.
Derivatives falling on weights cost $O((j+1)(1+t))$
times parameter derivatives. In the product norm of
Section~\ref{s:criticalgraphs} with base $G^{C'}$ the
propagator is uniformly bounded. Indeed order $l$
inserts at most $l$ differentiated matrices between
bounded propagators, with total order $l$, over time
$O(\log N)$. This costs $G^{C(l+1)}$. Estimate the
integral first in parameter derivatives and obtain
time derivatives from the equation, where each increase
in order gains $G^{-C'}$ in the norm. At the entrance
the weight ratio from order $i$ to $j$ costs at most
$C^{j-i}$. Thus the total derivative loss and exponent
of $G$ from $i$ to $j$ are $O(j-i)$, giving
\eqref{e:signed-bound} by summing over the compositions
of $j$. The final coordinate change is made once.

If necessary first propagate to a later fixed time
$t_1$ so the remaining travel lies well inside the
patch in \eqref{e:join-time}. Cut off the $p_j$ there
and reconstruct the complementary rows by the recursion,
which preserves all jets where the cutoff is one.
Since $N^{-1}e^{\kappa_f t}\le N^{-\epsilon/2}$ up to
$t_b$, the last residual through $k+4$ derivatives is
at most $N^{-\epsilon K_*/2+C}C^m G^{C'(K_*+m+1)}$.
The real symmetric energy to $t_b$ costs a further
$N^C e^{Cm}G^{C'(m+1)}$ by the weighted column estimate
of Section~\ref{s:terminalentry}. First take $K_*/m$
large, then $\delta$ small. This gives any prescribed
accuracy $N^{-c_1m}$.
\section{Conversion of a wave into growing twist}\label{s:magneticexit}

Let $\Phi_b,\Phi_f$ be the same phase continued to
$t_b,T$ respectively. At fixed position $x$ put
\[
 \eta_f=\partial_x\Phi_f,\quad h=|b\cdot\eta_f|,\quad
 d=\operatorname{sgn}(b\cdot\eta_f),\quad
 z(t)=N(h/\kappa)e^{-\kappa t},\quad
                  \beta=2u+\tfrac12,\quad \nu=1+2u .
\]
In this section $d$ is a sign and $z$ without a time
argument in a scalar differential equation is the
decreasing frequency $z(t)$. The two outgoing phases are
\begin{equation}\label{e:outgoing-phases}
  \Psi_\pm=\Phi_b\pm z_b/N,\qquad
  N(\Psi_\varsigma-\Phi_f)=O(N^{-c_0}),\qquad
          \Psi_{-\varsigma}-\Phi_f=O(N^{-1+3\epsilon}).
\end{equation}
Indeed integrate the equation for $S_t$ at fixed $x$,
using $S_x=\eta_f+O(e^{-ct})$ and
\eqref{e:terminal-frame}. After multiplication by $N$
the error costs $CN^{2\epsilon}e^{-ct_b}$, also in
fixed derivatives after decreasing $c$. Only the last
generating function is changed. The graph margins persist.

\subsection{A three dimensional system}

First freeze the coefficients at $x$ and take the
generator $i d\kappa z\mathcal A_3+B_\infty$.
With
\[
  k^\#=d k_{12},\qquad a=(c_{231}-c_{312})/2,\qquad
                          b'=(c_{231}+c_{312})/2
\]
the equations close for arbitrary data,
\[
 \dot k^\#=i\kappa z a,\qquad
 \dot a=i\kappa z k^\#-\kappa a+\kappa\nu b',\qquad
 \dot b'=\kappa\nu a-\kappa b' .
\]
The $D$ columns vanish in these rows because the limiting
gradients of $\bar c,\bar s$ and the off diagonal
$\bar k$ vanish. For $g=a/z$, $f=b'/z$ one gets
\begin{equation}\label{e:cross-bessel}
 z^2g''+zg'+(z^2-\nu^2)g=0,\qquad
 f'=-\nu g/z,\qquad g'=-i k^\#/z-\nu b'/z^2 ,
\end{equation}
where primes on $f,g$ are $z$ derivatives.

At zero use the regular solution
$j_\nu=z^\nu\sum_{l\ge0}d_l z^{2l}$ with $d_0=1$ and
$d_l=-d_{l-1}/(4l(l+\nu))$. Reduction of order gives
$j_\nu(z)\int_z^{z_*}(s j_\nu(s)^2)^{-1}\dd s$
with leading term $z^{-\nu}/(2\nu)$. Hence
$\mathfrak b(g)=\lim_{z\downarrow0} z^\nu g$ exists and
$\lim z^{2u}c_{231}=2\mathfrak b(g)$ by integrating $f'$.
This includes integer $\nu>3$. At infinity take conjugate
solutions $g_\pm=z^{-1/2}e^{\mp iz}(1+O(z^{-1}))$
with the corresponding differentiated expansions.
For $\sqrt z\,g$ use the sine integral from infinity
with potential $(\nu^2-1/4)/z^2$. Subtracting successive
powers of $1/z$ before iteration gives the expansions
with any fixed number of derivatives. The Wronskian is
$2i/z$, so
\[
                 b_\pm(\nu)=\mathfrak b(g_\pm)\ne0 .
\]
Otherwise both would be proportional to the same real
regular solution. The formula
$2\nu\mathfrak b(g)=z(j_\nu'g-j_\nu g')$
also shows smooth dependence on $\nu$.

Solving for the coefficients at $z_b$ gives the limiting
$C=c_{231}$ component of the evolution with generator
shifted by $-2n_1 I$, multiplied by
$Z_*=(Ne^{-\kappa t_b})^\beta$, as
\begin{equation}\label{e:two-bessel}
 (h/\kappa)^{-\beta}\sum_{\mu=\pm1}e^{i\mu z_b}
 \left[b_\mu(\nu)(a_b+\mu k_b^\#)
                   +R_\mu(z_b,\nu)(k^\#,a,b')_b\right].
\end{equation}
Indeed the unmultiplied limit equals
$2z_b^{-2u}\mathfrak b(g)$. After removing the radial
factor the exact row is
$\sqrt{z_b}\big(j_\nu'(z_b)a_b+
j_\nu(z_b)(ik_b^\#+\nu b'_b/z_b)\big)/\nu$.
The errors $R_\mu$ are $O(1/z_b)$ also after fixed
logarithmic and parameter derivatives. For high ordinary
derivatives use $C^{l+1}l!$ by Cauchy on a fixed small
complex neighbourhood of $z_b\ge1$ and the compact
$\nu$ interval. The same sine integral on horizontal
rays is bounded there by ordered iteration, and the
Wronskian at one controls $b_\pm$.

\subsection{Freezing through the final observation}

We justify this calculation with the variable coefficients.
Remove $e^{iN\Phi_f}$, the common $N^{-k}|\xi|^{-m}$
and the integral normalization from the solution.
Multiply its remaining amplitude by
$\exp(\kappa t_b/2-2n_1(t-t_b))$ and call it $W$.
It satisfies
\[
 \begin{split}
 W_t&=\mathcal K W+\mathcal R W,\quad
        \mathcal K=iN A^i(\eta_f)_i+B-2n_1 I,\\
 \mathcal R&=A^i\big(\partial_i+2(t-t_b)\partial_i n_1
                                      -(t_b/2)\partial_i\kappa\big).
 \end{split}
\]
Initially $W=e^{iN(\Phi_b-\Phi_f)} W_b^0$ with
\[
 W_b^0=e^{\kappa t_b/2}a_0(t_b)
         +O_l(G^{C(l+1)}N^{-\epsilon/2})
\]
by \eqref{e:signed-bound}, writing $O_l$ for order $l$.
The initial exponential costs another $N^{2\epsilon l}$
and powers of $G$. For the frozen generator
$\mathcal K_*=i d\kappa z\mathcal A_3+B_\infty-2n_1 I$,
\[
 \int_{t_b}^T|\partial^l(\mathcal K-\mathcal K_*)|\,\dd t
                 \le G^{C(l+1)}N^{-c_0}
\]
by \eqref{e:terminal-frame}, since the undifferentiated
error is $O((Ne^{-\kappa t}+1)e^{-ct})$.

Products of propagators of either generator on $a$
ordered disjoint intervals cost at most
$C^a N^{C_0\epsilon}$. Up to
$t_c=(1+4\epsilon)\log N/\kappa_0$ use the skew Hermitian
principal part, paying $e^{C(t_c-t_b)}$ only once.
Later $Ne^{-\kappa t_c}\le N^{-\epsilon}$ and the
perturbation of \eqref{e:late-gap} has bounded integral.
Each positive derivative of a propagator inserts a
differentiated generator with integral at order $l$
bounded by $G^{C(l+1)}N^{2\epsilon}$. Each $\mathcal R$
insertion has integrated coefficients costing
$G^{C(l+1)}N^{-1+2\epsilon}$ and uses at most one more
derivative. Hence the $j$th Duhamel term satisfies
\begin{equation}\label{e:outgoing-error}
 |\partial^l W^{(j)}|\le
 G^{C(j+l+1)}N^{C_0\epsilon+2\epsilon l-(1-4\epsilon)j}.
\end{equation}
In fact at most $l+j$ derivatives are distributed over
all factors. Inserting differentiated generators keeps
their intervals ordered, so the loss $N^{C_0\epsilon}$
occurs once in the whole integral. The number of
distributions is bounded by $(C(m+2))^{C(j+l+1)}$.

Stop at $2m$ insertions. In the residual
$\mathcal R W^{(2m)}$, $k+4$ spatial derivatives cost
at most $N^{k+C}C^m G^{C'(m+1)}$ with the phase restored,
using also \eqref{e:outgoing-error} through $k+5$.
The factor $N^{-k}$ cancels the principal cost.
The energy and weight changes cost at most
$e^{C(T+m)}G^{C''(m+1)}$. Thus the error is
$O(N^{-c_1m})$ for some $c_1>0$. At $T$ the desired
normalization $N^\beta e^{-2n_1T}$ leaves just $Z_*$
since $2n_1+\kappa/2=\kappa\beta$. Through any
preassigned fixed order $D$ the terms $j\ge1$ after
multiplication by $Z_*$ are $O(N^{-1/2})$ by
\eqref{e:outgoing-error}. A single insertion of the
generator difference bounds the error of freezing by
\[
    G^{C(D+1)}N^{-c_0+(C_0+2\sup\beta+2D)\epsilon}.
\]
Choose $\epsilon$ after $D$, then $\delta$ small.
The complementary projection of the frozen propagator
costs $O(e^{-cT})$ times powers of $N,G$ by using
\eqref{e:late-gap} on $[T/2,T]$. The same holds for
replacing its $C$ row by the limit, integrating the
remaining $O(Ne^{-\kappa t})$ from $T$ to infinity.
This also absorbs the derivative in \eqref{e:late-magnetic}.

Apply \eqref{e:two-bessel} to $W_b^0$.
Its leading components are $k_b^\#=d K_b$,
$a_b=\varsigma d K_b+O(e^{-ct_b})$, $b'_b=O(e^{-ct_b})$.
The result for the normalized magnetic reading has
leading phase $\Psi_\varsigma$ and amplitude
\begin{equation}\label{e:magnetic-row}
           2\varsigma d\,\ell\,b_\varsigma(1+2u)
                                  (h/\kappa)^{-\beta}K_b .
\end{equation}
Keep the errors with their own phases $\Psi_\pm,\Phi_f$.
Their amplitudes through order $D$ are $O(N^{-\gamma})$
for some $\gamma>0$ by \eqref{e:join-time} and the
Wronskian estimates. All amplitudes through $l\le C_*m$
cost $G^{C(l+1)}N^{3\epsilon l}$ by
\eqref{e:outgoing-error} and the complex estimates for
$R_\mu$. Keeping both phases avoids differentiating
their rapidly varying quotient in the small error.
\section{Excluding all finite last words on a closed ball}\label{s:nontermination}

\begin{theorem}\label{t:nontermination}
For every member of \eqref{e:deterministic-ball} with
$p\ge10^6$, the terminal alternative of
Proposition~\ref{p:real-dichotomy} has zero volume among
the retained labels. This holds also after reusing any
finite number of admissible initial windows in the
matching construction.
\end{theorem}

\begin{proof}
Continue with the putative positive measure set $E$
of Section~\ref{s:terminalrays}. Normalize the limit
of \eqref{e:magnetic-row} by $\sqrt\Delta$ at unit
initial frequency with the cutoffs one. Call the row
$A_\varsigma(x,\eta)$. It is nonzero on the equality
rays by \eqref{e:surviving-row}, \eqref{e:late-magnetic}
and the Wronskian. Opposite rays give conjugate rows.
For a cutoff $0\le\chi\le1$ supported on the chosen patch
set $a_*=\max\|\chi A_\varsigma\|$ over the equality
rays in \eqref{e:spatial-support}, $x\in E$.

We claim the existence of real operators from the two
flat matrix inputs to $L^2(E)$ with
\begin{equation}\label{e:magnetic-operator}
         \|U_m Z_m I v\|_2=o(1),\qquad
         \|U_m\|\le4a_*+o(1),
\end{equation}
and with the response \eqref{e:directional-mass} for
a selected incident wave. On the band $N$ take the
exact output
\[
       \chi N^{\beta(x)}e^{-2n_1(x)T}e^{\otimes k}
                      \partial_x^k D\mathcal B(v_J,T)
\]
on the input of \eqref{e:wave-expansion}. Gauge and
transverse terms tend to zero by Section~\ref{s:terminalentry}.
In the remaining integrals insert a cutoff equal to one
on $E$ and supported within $2m^{-2}$ of it by convolution.
For each phase $\Psi$ in Section~\ref{s:magneticexit},
$b_\Psi=e\cdot\partial_x\Psi/|\xi|$ satisfies
$|b_\Psi|\le1+O(m^{-2})$ on the graph by
\eqref{e:outgoing-phases}. After $k$ phase derivatives
the leading row divided by $\sqrt\Delta$ there is
\[
 i^k b_{\Psi_\varsigma}^k\chi_m\chi\chi_0(|\xi|)
        |\xi|^{-\beta(x)}\big(A_\varsigma(x,\eta_{\rm unit})+o(1)\big)
\]
near the equality set, where $\chi_m$ is the inserted
cutoff. Indeed the entrance row has homogeneity
$-s_0-1$, cancelled by the remaining $k-m$ powers,
and $h$ in \eqref{e:magnetic-row} has degree one.

Choose $D$ above the fixed order of the coarse operator
bound of Section~\ref{s:criticalgraphs}. Apply the same
$m^{-2}$ graph cutoff there. In its interior amplitude
errors of order $O(N^{-\gamma})$ stay small with the
fixed polynomial costs in $m$. A deficit of $l\ge1$
powers of $N$ costs at most
$N^{-l+3\epsilon(2l+D)}G^{C(l+D+1)}$ in the coarse
bound after retaining $(k-2l)_+$ phase factors.
This includes differentiating $N^{-\beta}e^{2n_1T}$
before applying the normalization. Outside the cutoff,
$m$ integrations by parts give at most
$C^m N^{3n-m+3\epsilon(2k+m)}G^{C'(m+1)}$.
These errors tend to zero for the choices above.
Thus \eqref{e:graph-norm} applies to the displayed row.

Take $U_m$ at $N=\lambda$ with the radial cutoff one
near one and supported where $|\xi|^{-\beta(x)}\le2$.
Each root costs at most $2a_*+o(1)$. The rest of the
middle frequencies have bounded operators in their
own normalizations and cost at most $\lambda^C$ to
change to the common one. Their total input is
$O(\log\lambda\,e^{-c(\log\lambda)^{p-2}})$ by
\eqref{e:power-dual}. Hence \eqref{e:vanishing-magnetic}
proves the first assertion of \eqref{e:magnetic-operator}.
For the localized wave use \eqref{e:graph-wave}.
The phase difference multiplied by $\lambda$ tends to
zero by \eqref{e:outgoing-phases} and the convergence
of the limiting graph to all powers of $J^{-1}$.
The other root has the strict margin or the transverse
bound. Squaring as in \eqref{e:directional-mass}
proves the claim.

At a density point of $E$ choose a maximizing point
of the support function, taking the larger row norm
$a_0>0$ if both roots occur there. By continuity and
compactness shrink the patch and direction ball so
$a_*\le2a_0$. Follow this root back to the initial
surface. Use \eqref{e:focus} and the freedom of
polarization to obtain a listed wave with
$|A_\varsigma a|\ge a_0|a|/2$ and choose $e$ normal
to its image covectors as in \eqref{e:spatial-support}.
Take $\chi=1$ on the image. Along its subsequence
\eqref{e:deterministic-ball}, \eqref{e:magnetic-operator}
and the mass formula would give
\[
                  \sqrt{9/10}\,a_0/2\le8a_0/100 .
\]
This is impossible. The estimates began after a fixed
last word and allow any fixed initial window choices
by \eqref{e:sharp-jet-width}. This proves the theorem.
\end{proof}

\subsection{Two moving initial data}

Theorem~\ref{t:critical-rank} supplies the four intrinsic
coordinates throughout the same closed ball. Apply
Sections~\ref{s:ordinarylaunch} and \ref{s:ordinarymatching}.
For each new datum the preimage of the terminal part
under the angle matching has measure zero by
Theorem~\ref{t:nontermination}. Only summable geometric
and momentum tails remain. This proves all assertions
of Theorem~\ref{t:ordinary-balls} for the second weight.

In fact in all cases of Theorem~\ref{t:ordinary-balls}
we can compare two moving data. Take the balls with
closed margins and give the volume estimates slack,
for instance starting with $\epsilon/4$. For any two
sequences $d_i,d_i'$ with $\|d_i-d_i'\|_X\to0$ the matched
compact populations can have relative volumes $>1-\epsilon$
on both sides and satisfy all the same comparisons of
records, elapsed time and arclength. Each closed ball
is compact in the base norm by fixed order compactness
and passage to each closed derivative inequality.
If a finite accuracy were impossible, pass to a common
limit. Match both sequences from its fixed compact
population, intersect the retained subsets there and
compose the two maps. The lost volume tends to zero
apart from at most two terminal budgets $C\eta$ for
$S>1$, absorbed by the slack. Smooth convergence of
the maps gives the comparison of laws on the intersection.
Total variation of the curves is preserved by increasing
time changes. This proves the claim at each finite
accuracy, and a diagonal choice gives all fixed orders.
\contentspart{Incoming radiation with one fixed derivative bound}
\section{Radiation at a fixed finite order}\label{s:dyadic}

An upper bound for the energy in each octave gives another
way of testing the possibility of a last transition. The
order of differentiation now stays fixed. Two difficulties
arise in using the magnetic measurement of
Section~\ref{s:magnetic}. There is no frequency selected
by a large derivative. Also, at a density point a frequency
projection can use values outside the set of observations.
We take differences along the limiting slow direction.
Their size in $L^2$ will allow us to use just finitely many
observations in the set itself.

Use flat coordinates on the initial torus, write
$\Lambda=(1-\Delta_{\rm flat})^{1/2}$ in this section and
give a pair $(h,k)$ the norm
\begin{equation}\label{e:octave}
   \|(h,k)\|_{s,\infty}=
   \sup_{L\ge1}\left\|
     \one_{[L/2,2L]}(\Lambda)\Lambda^s
                             (h,\Lambda^{-1}k)\right\|_2 .
\end{equation}
This gives $B^s_{2,\infty}\times B^{s-1}_{2,\infty}$.
All orders $s$ below are finite integers. Write $\mathcal U$
for the open set of Theorem~\ref{t:main} at a fixed base
order $q$, taking $s>q+2$. We allow a prescribed mean
curvature as in that theorem.

\begin{theorem}\label{t:octave}
For each $U>1$ and all sufficiently high $s$ there
is a nonempty relatively open ball in the vacuum constraints
in \eqref{e:octave}, contained in $\mathcal U$, in which
every datum has the following property. Among the labels
of Theorem~\ref{t:main} the terminal positions with final
ratio $u\le U$ form a set of volume zero.
\end{theorem}

The order required here can depend on the upper bound
for the \emph{last} ratio. There is no bound on the
number or sizes of the preceding digits. The distinction
between a supremum in \eqref{e:octave} and a square sum
is essential to the construction of the ball.

\subsection{The incident amplitudes}

Near a smooth seed in $\mathcal U$ use the projection and
correction of \eqref{e:kernel}. Denote by $\mathcal D(v)$
the resulting datum with ambient argument
$v=(h,\Lambda^{-1}k)$, in the metric and second form
variables. Thus before making the constraint correction
we project the variation to the seed kernel. Equivalently
conjugate the chart by the change to ADM momentum, using
its differential at the seed for the fixed splitting.
The derivative has order zero with these weights. Its
principal symbol maps onto the symbol kernel at the new
datum. Indeed in the formula for the derivative one
inverts the constraint symbol on the chosen complement.
It is invertible there by continuity. This kernel contains
the two independent transverse trace free inputs at each
nonzero covector, with transversality in the new metric.

These coordinates apply also in \eqref{e:octave}.
For clarity, at positive order $j>3/2$ the corresponding
single norm is an algebra norm up to a constant. In the
product of two dyadic pieces put the lower one in
$L^\infty$ by Bernstein's inequality. For pieces of
comparable frequency $R$ projecting to $L\lesssim R$
one can sum the bounds $O(R^{3/2-2j})$ over $R$.
Smooth functions of the variables near the seed in the
constraint map have the same estimates by power series.
The fixed smooth inverses at Sobolev orders on either
side of the desired order have the required mapping
properties by applying the two bounds to each input
octave and summing the geometric gains on either side
of the output frequency.
Thus the implicit function theorem applies. Images of
small open balls in the ambient argument are relatively
open, since we can add changes in the linear coordinates
directly to that argument.

At a regular initial point use the cotangent norm of the
flat coordinates for specifying an incident frequency.
For a wave of large frequency, either physical time root
has two polarizations. At a single incident phase point
one can assign the two polarizations on each root
independently over $\mathbb C$, with a uniformly bounded
right inverse in a small initial neighbourhood. In fact
on the transverse trace free inputs the two symbols are
the combinations of second form and metric obtained by
solving the two initial equations of
Section~\ref{s:criticalgraphs}. After dividing out the
frequency the two coefficients of the metric have
opposite signs and modulus bounded below. The same
description applies to the principal part in Fermi
variables by Section~\ref{s:terminalentry}. In particular
for a row on one screen one can obtain at least a fixed
fraction $c_*>0$ of its operator norm on unit ambient
input, with the other screen zero. This constant depends
only on the initial neighbourhood, even if the row
itself depends on the entire subsequent development.

Here is the measurement to be used on a set of positive
volume. Take a compact set $E$ of terminal labels of that
kind, with $1<u\le U$. We shall shrink it, always keeping
positive volume. Use a common late base time and a constant
time unit in which
\[
           n_1=\kappa u,\qquad n_2=-\kappa(u+1),\qquad
           n_3=-\kappa u(u+1),\qquad |\kappa-1|<1/20
\]
for the final velocities. Use also \eqref{e:tube}, with
uniform positive convergence rate and common radius, for
all these centres. Such choices follow by countable
exhaustion, including a lower bound for $u-1$ which may
be arbitrarily small.

Put $\beta=2u+1/2$. We will have the slow field $b$ of
\eqref{e:terminal-frame} and two limiting canonical maps
from the initial surface for terminal covectors
$b\cdot\eta\ne0$. For either map write
$(y_\pm,\xi_\pm)$ for the inverse image of $(x,\eta)$.
Use amplitudes on half densities, so that the invariant
row of a graph operator in \eqref{e:many-phase} is
$a^0/\sqrt\Delta$. Recall that $\mathcal B=\mathcal N^4
\Im\tr\cW^2$.

\begin{proposition}\label{p:octave}
There are an integer $d$ and a constant $B$, depending
only on $U$, with the following properties for all
sufficiently high finite $s$. Put $m=s-d$, $l=\lceil s/10\rceil$
and $T=B\log\lambda$
for a large frequency $\lambda$ and use
\[
 \mathcal P_\lambda=
  \lambda^{d-1+\beta(x)}
  \Delta_{v_0/\lambda}^{\,l}
       \left(e^{-2n_1(x)T} b(x)^{\otimes m}
                                     \partial^m\mathcal B(T,x)\right)
\]
for any fixed vector $v_0$, where $\Delta_a f=f(\cdot+a)-f$.
The fields $b,n_1,\beta$ are extended from $E$ as specified
below. There are smooth cutoffs $\chi_\lambda$ equal to
one on $E$, supported in shrinking neighbourhoods of $E$,
such that
\begin{equation}\label{e:octave-small}
   \|\chi_\lambda\mathcal P_\lambda\|_2=O(1),\qquad
              \|\chi_\lambda\mathcal P_\lambda\|_1=o(1).
\end{equation}

Test this reading against $a(x)e^{i\lambda\psi(x)}$ with
smooth amplitude of small compact support and sufficiently
regular real phase, $b\cdot\dd\psi\ne0$. Up to $o(1)$ the
pairing equals that of the same test with the sum of
two graph operators on $\Lambda^s v$, multiplied on
output by $\chi_\lambda$. Only arbitrarily small fixed
neighbourhoods of the two inverse images of the test
are needed, with frequencies divided by $\lambda$. On
each graph the invariant row at $(x,\eta)$ is
\begin{equation}\label{e:octave-row}
  (e^{i v_0\cdot\eta}-1)^l(i b\cdot\eta)^m
        |\xi_\pm|^{1-s} |b\cdot\eta|^{-\beta(x)}
                                   H_\pm(x,\eta) .
\end{equation}
Here $H_\pm$ is homogeneous of degree zero, continuous
and nonzero over $E$, and factors through the corresponding
incident screen. The graph and rows have the norm and
wave formulas \eqref{e:graph-norm}, \eqref{e:graph-wave}
with the indicated normalization. In the norm bound
one can take the supremum over $E$ on the closed support
of any additional fixed spatial and frequency cutoffs.
\end{proposition}

In this statement the graph formulas use the limiting
phases. Any finite number of regular pieces of a ray
is allowed before entry into the last interval. The
regularity needed of the test phase is bounded in terms
of the dimension alone.

\subsection{Choosing the centre before the terminal set}

\begin{proof}[Proof of Theorem~\ref{t:octave} from
Proposition~\ref{p:octave}]
Take the countable list of spherical and plane waves of
Section~\ref{s:criticalwaves} with arbitrary complex pairs
of symmetric matrices in the ambient argument. Use
amplitudes $a_j$ of unit $L^2$ norm, with phases $\phi_j$.
At frequencies $\lambda_j$ with successive ratios tending
to infinity insert
\[
  \one_{|\Lambda-\lambda_j|\le\lambda_j^{2/3}}
            \sqrt2\,\Re(a_j e^{i\lambda_j\phi_j})
\]
in $\Lambda^s v^\circ$. Use zero on the remaining
frequencies. Choose the frequencies so that every octave
meets at most one such band and the projection error
tends to zero, repeating each choice infinitely often.
This is possible by the estimate for
\eqref{e:spherical-waves}. Use the open ball
\[
     \sup_{L\ge1}
     \|\one_{[L/2,2L]}(\Lambda)
              \Lambda^s(v-\sigma v^\circ)\|_2<\epsilon_0\sigma
\]
with $\sigma$ small and $\epsilon_0$ sufficiently small
in terms of $c_*$.

If a positive measure set of the indicated terminal
positions exists, take a density point of the restricted
$E$ and a covector with $b\cdot\eta\ne0$. By homogeneity
and choice of $v_0$ arrange that the larger norm $a_*>0$
of the two rows in \eqref{e:octave-row} occurs at unit
incident frequency, taking the common difference
multiplier nonzero. Indeed the relative size at the two
inverse images is unchanged by radial dilation. In small
neighbourhoods of both images the norms are at most
$2a_*$ and the input frequencies on each lie within a
single octave.

Choose the incident phase for this ray with invertible
projection to the final position, using $A+bB$ as after
\eqref{e:deterministic-ball}. Use polarization giving
response at least $c_* a_*$ and zero on the other screen
at this incident point. The conjugate phase cannot send
a wave into the same final covector from the same spatial
point with opposite initial covector. On the chosen root
this follows from invertibility, and on the other root
it follows by conjugation, which reverses the final
covector as well. If the other inverse image coincides
with the chosen phase point, the response on its graph
can be made arbitrarily small by continuity and the
choice of polarization. Otherwise use disjoint phase
neighbourhoods.

Take a listed approximation on a small ball for which
the $L^2$ mass squared over $E$ on the chosen image is
at least $9/10$ before applying the row. This follows
as in \eqref{e:focus}, by the density point property and
the local diffeomorphism with bounded inverse derivative,
first shrinking the ball and then approximating the
parameters. On the image use for $\psi$ the transported
phase. Take the test amplitude of norm one in the direction
of the output in \eqref{e:graph-wave}, allowing a smooth
approximation. Thus by that formula and
$\chi_\lambda\to\one_E$ almost everywhere, the pairing
along this subsequence has modulus at least
$\sigma c_*a_*/3$ from the centre. Here we have included
the factor $1/\sqrt2$ and made any contribution from
the other screen less than $\sigma c_* a_*/20$.
There are no contributions from the other listed bands
at comparable frequencies. By \eqref{e:graph-norm} the
change costs at most $4a_*\epsilon_0\sigma+o(1)$.
This contradicts the $L^1$ assertion of
\eqref{e:octave-small}. The relatively open image contains
the desired ball.
\end{proof}
\section{Derivatives on a set of last intervals}\label{s:tubederivatives}

On a single Kasner tube the estimate for a spatial word
depends on the contracting velocities. On a set of positive
measure we can differentiate instead in the centre of the
tube. The number of derivatives lost in this argument is
bounded independently of the order of the data.

Take the compact set of Section~\ref{s:dyadic}, with
uniform tube bounds through a sufficiently large order
depending only on $U$. We can start Theorem~\ref{t:main}
at a higher base order for these bounds. Equivalently,
for data in the original open set it suffices to have
the tube bounds of Section~\ref{s:terminal-tube} through
a fixed low order and the higher regularity on the
initial surface, as explained below. Shift the late base
as necessary. In the time and velocity units used here
the minimum contraction rate is at least $19/20$.

\begin{lemma}\label{l:centre-orders}
There is $d_0=d_0(U)$ such that, after restriction to
a positive measure compact subset $E$, the ordinary
spatial derivatives in the original labels through
order $s-d_0$ satisfy on $E$
\begin{equation}\label{e:centre-orders}
 \begin{split}
 \partial^a(k,c,s_{\rm f})&=\partial^a(K,0,0)+O(e^{-t/2}),\\
 \partial^a D&=O((1+t)^{|a|}e^{-\kappa t}).
 \end{split}
\end{equation}
Here $s_{\rm f}$ is the lapse variable $s$ in
\eqref{e:frame_fields}, $K$ is in the original Fermi
frame, and derivatives of limits denote limits of the
derivatives. Constants can depend on all fixed orders
and on the restricted set.
\end{lemma}

\begin{proof}
Write $R_x(t,z)$ for the Fermi fields $W$ pulled back
by $I_t$ with centre $x$, on a common ball. Choose its
radius so the backward boundary is strict. In these
coordinates the principal transport includes $Y$ of
\eqref{e:radial-time}. The two coefficients $P,Y$ are
smooth functions of $R_x$ in $H^j$ for $j\ge4$ near a
constant state. This is the ODE proof of
\eqref{e:cone-difference}, also for any fixed number
of variations. More explicitly, evaluation at $\rho z$
is uniformly bounded as a map in $H^j$ for $0<\rho\le1$,
by embedding for the first two orders and
$\rho^{i-3/2}$ for order $i\ge2$. The variation
matrices are obtained by ordered integration and
inversion of a matrix close to identity. This also
gives tame high order bounds, linear in the highest
norm at bounded low norm, by the product inequality
in the ODE.

We record the order count on this ball. Use the
subtraction of the constant velocity and start with
exponential smallness through a low order, say six.
At sufficiently high order $j$ the energy norm of the
words of length $j$ has growth rate at most
\[
          \|\cL_K\|+h_\infty-j\kappa+o(1)
\]
up to an exponentially decaying source.
For the nonlinear terms use the product estimate with
one factor small in supremum norm. In detail the word
norm through $j$ is equivalent to the ordinary $H^j$
norm of the subtracted field, uniformly for all late
times.
Expand $(P\partial_z)^j$. Beyond the leading
term each product has a positive derivative of $P$
and one of $R_x$, of total order $j$. Interpolation
between the low norm and the high norm, with the tame
bound just proved, bounds their sum in $L^2$ by
$o(1)\|R_x-\mathcal K\|_{H^j}$. The same argument
applies to commuted products of the $W$ fields.
The top word equations now give the stated rate since
$\cG(K)\ge\kappa I$ and the boundary term has good sign.
The top derivatives and the low norm control the
intermediate ones by interpolation. Thus at any available
high order the subtracted field decays exponentially.
This works through $j=s-6$, since the data in
\eqref{e:octave} give $H^{s-2}$ Fermi fields by
\eqref{e:fermi} on the regular part, including the
fixed base. If necessary reduce the radius by a fixed
factor to stay inside the starting tube.

Take the integer $k_0$ of \eqref{e:cut-order} with the
present time units, using any bound greater than $U$
and increasing $k_0$ by ten. We describe a consequence
of the two end estimate \eqref{e:both-ends}.
For a variation on the ball tending exponentially to a
constant velocity variation $A$, write
\[
  \mathfrak n_j(Z,A)=|A|+
             \sup_{t\ge0}e^{\gamma' t}\|Z(t)-\iota A\|_{H^j}.
\]
Here $\iota A$ denotes the constant field. At any
$j\ge k_0+5$ the linearized equation about $R_x$ with
a source $F$ gives
\[
 \mathfrak n_j(Z,A)
 \le C\left(\|Z(0)\|_{H^j}+
             \sup_{t\ge0}e^{\gamma't}\|F(t)\|_{H^j}\right)
\]
for small enough $\gamma'>0$ below the rate of the given
decay.
Indeed one can use ordinary $z$ derivatives here.
At the constant solution $P=I$, $Y=-\cG(K)z$,
so the words of orders $k_0$ through $j$ have precisely
the contraction in \eqref{e:cut-order}. The other
coefficients from variation of $P,Y$ multiply a decaying
spatial derivative of $R_x$. Through order $j$ these
errors are bounded by
$Ce^{-\gamma t}\|Z\|_{H^j}$ using one further order
on the background. The centre equations below $k_0$
are \eqref{e:low-words} with these errors. The high
energy and centre values give the full norm by
integration. This proves the estimate by
\eqref{e:two-bound} and absorption of the error
in $A$ as in Proposition~\ref{p:secants}.
Take the late base after fixing $j$ and the spectral
gaps on a small patch. The same estimate applies to
differences of two such fields with their respective
limiting constants, by keeping the principal coefficients
of one of them.

For the induction retain density points at each step.
At order zero we have the decay just proved. Differences
for two centres are bounded in $\mathfrak n_{s-7}$
by $C|x-x'|$, since their initial values have this
bound. At a density point use secants tending to each
coordinate direction. At every finite time the centre
derivatives exist. The divided constant differences are
bounded and their limits along converging subsequences
are unique, by taking the time to infinity after the
secant limit. This gives the same decay for the centre
derivative.

At centre order $i$ use $j=s-6-i$.
The equation for this derivative has principal linear
part the variation about $R_x$. Its other terms involve
lower centre derivatives, with at most one $z$ derivative
on one factor. Subtract the equations for two centres
at order $i-1$ and estimate at $j$. Each lower difference
is available at $j+1$, as is the undifferenced
order $i-1$ when a principal coefficient is subtracted.
After subtraction of limiting constants the source is
$O(|x-x'|e^{-\gamma t})$ in $H^j$, reducing $\gamma$
if needed. In fact pure constant velocity variations of
any orders give zero reaction and zero spatial derivative.
The coefficient functions of the radial ODE have bounded
variations of all these fixed orders. Thus the two end
estimate and the same secants prove the induction. The
loss of one spatial order at each stage is already
included in $j=s-6-i$.

At $z=0$ we have the ordinary spatial derivatives in
question. The equation for $D$ in \eqref{e:fermi} and
bounded derivatives of $k$ give the second bound of
\eqref{e:centre-orders} by induction. We can now improve
the decay rate in the first bound, losing one order.
At each centre treat $D\partial W$ and its differentiated
terms as exponentially small sources. The constant
reaction in the $c,s_{\rm f}$ rows is triangular with
one positive rate $2n_1$ and all others $\le-\kappa$,
by Section~\ref{s:terminalrays}. Integrate the positive
one backwards, the negative ones forwards and the velocity
from its limit. At order zero the nonlinear errors
double the current decay exponent up to the rate of the
source. At higher orders use the improved lower orders
and repeat the integration, allowing polynomial factors
in time. This gives $O(e^{-t/2})$ throughout the claimed
range, for example with $d_0=k_0+20$.
\end{proof}

\subsection{Space for a difference quotient}

Choose
\[
          d\ge d_0+20,\qquad B>100(d+U+20),\qquad
                  T=B\log\lambda,\qquad J=\lambda^\rho
\]
where $\rho>0$ will be small. We will use the following
bounds for arbitrarily many \emph{fixed} low orders $r$
chosen before $s$. Fix also a large constant $C_1$ and
a small $\delta>0$ with $\delta B\ll\rho$ and
$\delta(r+10)<10^{-3}$. Within $10w(t)$ of $E$, where
$w(t)=w_*e^{-\delta t}$, we can use the actual solution
through time $t$, with bounded derivatives in the
original labels through $r$ and with
\begin{equation}\label{e:octave-late}
 \begin{aligned}
      k&=K(x)+O(e^{-t/4}),\qquad c,s_{\rm f}=O(e^{-t/4}),\\
      e^{\kappa t}D
        &= e_3\otimes b(x)
          + e^{-(u^2-1)\kappa t}e_2\otimes b_2(x)
                                             +O(e^{-t/30}).
 \end{aligned}
\end{equation}
Here and in the linear equation use time independent
axes diagonalizing $K$. The $b_2$ term is only needed
on patches where $(u^2-1)\kappa<1/6$, and $b$ is
nowhere zero. The errors allow $r$ derivatives.
We can use precisely the same low order bounds up
to $T$ for every truncation of $v$ above frequency $J$,
including any partial addition of an octave, with
differences from the true solution $\le\lambda^{-C_1}$
in these low orders. We may require $C_1$ arbitrarily
large before taking $s$ large. Frequencies always
refer to the ambient input to $\mathcal D$.

Here are details of the neighbourhood assertion.
At a nearby centre $x+h$, $x\in E$, use the Taylor
polynomial of $R_x$ in the centre through order $j$,
with $j$ large after $\delta,r$. Its coefficients are
uniformly bounded on the radial ball by the preceding
proof, reserving $r+12$ derivatives there. In the
radial equations including the radial ODE the residual
is $O(|h|^{j+1})$ in $H^{r+9}$. The initial error has
the same bound. An input truncation costs in addition
$O(J^{-s+C_r})$ initially by finite time dependence.
The difference energy through order $r+8$, keeping the
principal part of the true equation at the new centre
and using \eqref{e:cone-difference}, costs at most
$C e^{C_rt}$ on a small fixed bootstrap neighbourhood.
The growth constant is independent of $j,s$. Indeed
the polynomial is close in the indicated norms to the
constant solution after reducing $w_*$ and taking the
late base sufficiently late. For the centre derivatives
of the difference through $r+2$ one can start with
$2r+15$ orders instead and differentiate, dropping one
order for each derivative. The same estimate then
holds with $|h|^{j-r-1}$ and a larger $C_r$, by
triangular integration. These arguments use a fixed
energy on the radial ball. While the comparison holds,
the label velocity $-Y$ at its boundary is strictly
outgoing. The maps $I_t$ remain embedded since tracing
$-Y$ backwards to the initial radial ball and applying
$I_0$ gives $I_t$. The frame stays invertible on
each finite interval by its equation. Thus local
continuation and uniqueness on overlaps justify the
bootstrap on the smaller ball.

Taking $j$ and then $s$ sufficiently large makes
the errors $O(e^{-10t})$ for $|h|\le 12w(t)$.
The truncation comparison to the actual solution
uses just the input term in the energy. At the
centre $z=0$ we thus have Taylor approximation by the
jets of Lemma~\ref{l:centre-orders}. In particular
the first line of \eqref{e:octave-late} follows
with a fixed extension of $K$. To construct it, sum
successive unit time increments of $k$ with cutoffs
equal to one on $10w(t+1)$ and zero outside $11w(t)$,
using smoothened indicators, starting late. Each
increment before cutoff is $O(e^{-t/2})$ through the
reserved orders. The sum agrees to this precision
with the reading at time $t$ up to the derivative
costs of the cutoffs. Off $E$ one can project to
the Kasner cone by retaining $n_1,\kappa$ and using
the eigenvectors of the sum. This preserves the
estimate, since the jets of the limiting matrix at
density points satisfy the constraint on the cone.
Indeed differentiate the Hamiltonian constraint at
the centre and use \eqref{e:centre-orders}.

In the fixed limiting axes the equation for the
rescaled $D$ now has rates
$-\kappa((u+1)^2-1),-\kappa(u^2-1),0$, with an
exponentially small matrix error. Integration gives
the second line and the same summation of increments
extends the limiting coefficients. Where the second
gap is at least $1/10$ we can omit that term.
The limiting third row is nonzero on $E$. Starting
late with identity, the propagator with these rates
has limiting third row arbitrarily close to $e_3^t$
by the small integral of the error. The initial matrix
multiplying it is invertible. The same argument for
two rescaled rows when the second gap is below $1/6$
gives independent $b,b_2$.

We use the linearized equation \eqref{e:late-linear}
for the variation of these Fermi fields, including
$D$. The axes can be rotated spatially at the start of
the late interval. Use the actual brackets after this
rotation. Alternatively apply the rotation algebraically
to the linear equation. In the latter convention terms
containing its spatial derivative in the transport
coefficients decay with $D$. The zero order columns
on $\delta D$ involve first derivatives of the
background. In limiting axes use the actual brackets
and rotate the background as well as the variation, by
the same fixed rotation, as in \eqref{e:terminal-frame}.
This avoids off-diagonal limiting gradients. A frame
change in the linearized fields at the joining slice
is algebraic in these fields and involves at most the
first derivatives of the fixed rotation.

For use up to $T$ extend the truncated coefficients as
in Section~\ref{s:terminalrays}, using the cutoffs above
at radius $w(t)$ and summing increments only through
$T$. Use smooth axes from this construction. Extend
$K$ and the slow coefficients within small neighbourhoods
of constants by reducing the initial patch and joining
smoothly to the central values, preserving the indicated
gaps. The remainders are cut off. For all extensions
the low order errors in \eqref{e:octave-late} hold on
a fixed neighbourhood, also for finitely many time
derivatives of the remainders, by the equations.
They hold for the true extension with the same limiting
fields, and on $E$ the truncations approximate all
finite interval coefficients to $O(\lambda^{-C_1})$
before the choice of limiting axes. The error of
cutting off the limiting increments at $T$ is at
most $O(e^{-T/30})$ in low orders.

Take a fixed $t_0$ so late that the integral of the
maximum speed after each $t\ge t_0$ is less than
$w(t)/100$. The true linearization can then be used
on the causal past of $E_{2w(T)}$ after $t_0$, where
$E_a$ is the open $a$ neighbourhood of $E$. Indeed
the extended fields coincide with the prescribed
coefficients there. The construction before $t_0$ is
on a regular region and may use a regular spacelike
graph horizontal on this patch as in
Section~\ref{s:terminal-tube}. In wave calculations
extend the initial finite slab smoothly outside the
required causal past as in Section~\ref{s:terminalentry}.
A fixed finite subdivision suffices. Only the norms
of its operators, up to the principal amplitudes, will
be used uniformly in the number of pieces.

\subsection{Separating one linear response}

Hereafter $C$ in an exponent of frequency in the
following estimates may be chosen in terms of $U$ and
$B$, independently of the order of derivative or the
initial regular part of the solution. Multiplicative
constants may depend on all fixed choices. If $v_N$
has cutoff $O(N)$ with $N\ge J$, including a partial
octave as above, and $h_1,h_2$ have this cutoff with
unit $L^2$ norm in the ambient coordinates, then on
$E_{2w(T)}$ we have
\begin{equation}\label{e:octave-tame}
 \|\partial^j D^a\mathcal B(v_N,T)[h_1,\ldots,h_a]\|_2
                            \le C_j N^{j+C},\qquad a=1,2 .
\end{equation}
Here $D^a$ denotes input differentiation. In this
bound when $N$ can be as small as $J$ the exponent
may also depend on $\rho$. More precisely the bound
is $C_j N^{j+C}e^{C T}$ with $C$ independent of $\rho$.

We give the details of this power bound since taking
an exponent proportional to $j$ in the evolution would
not suffice. The regular part and the initial chart cost
$C_jN^{j+10}$ also in supremum norm for variations of
orders one and two. For example differentiate the chart
equation at a fixed low Sobolev order, with the fixed
smooth projection. To estimate higher orders apply its
translated equation to $v_N(\cdot+h)$, translating
the seed and the fixed coefficients as well. Each
derivative costs $N$, and each unit input costs only
a fixed low Sobolev power. One can use order four for
the elliptic inverse, with higher fixed powers in
place of ten when taking the evolution through the
regular slab. The same bounds there follow by commuting
\eqref{e:fermi} with ordinary derivatives. The background
has the improved bound $C_j(1+N^{j-r'})$ in supremum
norm for any fixed reserve $r'$ sufficiently below $s$.
For instance in the translation argument keep $r'+10$
bounded derivatives on the input in the low norms.
Distribute further derivatives by the product rule,
using $\sum_i(j_i-r')_+\le(\sum_i j_i-r')_+$.
For the regular evolution use the energy at increasing
orders with the top order on one factor and the
product estimate. Equivalently one can commute first
with $r'+5$ derivatives and then weight each further
derivative by $N^{-1}$.

On the late region apply the energy on shrinking
neighbourhoods of $E$, or on balls ending at a radius
comparable to $w(T)$ with earlier radii increased by
the integral of the speed bound. Use a fixed larger
multiple of $w(t)$ for the low order estimates there.
Sobolev embedding on each ball costs at most $C N^3$
besides two derivatives, since $w(T)^{-1}\le C N$
and the ball volume is bounded. One can take the
supremum over such balls.

For the background commute orders $r'$ through $j+2$
with weights $N^{r'-i}$ at order $i$. Reserve bounded
low orders through $2r'+10$ in \eqref{e:octave-late}.
The diagonal energy rate is at most $C(U)$ plus an
integrable function depending on $j$. Indeed the terms
linear in the order $i$ fields are the reaction at
bounded velocities, the commutator with $\nabla D$
and the column $\partial W$ acting on the differentiated
$D$. Use a large constant weight on $D$ to make the
last column small. The reverse coupling then has the
decaying factor $D$. The commutator costs
$C_j\|\nabla D\|_\infty$, integrable by
\eqref{e:octave-late}. If two derivative orders are
at least $r'$, use embedding on the smaller one,
costing at most $C N^5$ in the weighted norms. This
gives at most $C_j N^{6-r'}$ times the square of the
weighted norm. The other strictly lower couplings
cost $C_j/N$ or are bounded sources, since the low
orders are bounded. Thus a bootstrap gives
$C_j e^{C(U)T}$ for the weighted norm, taking
$r'>20+3C(U)B/\rho$.

For the first variation use weights $N^{-i}$.
The corresponding strictly lower couplings from
the background orders $\ge r'$ are now bounded by
$C_j N^{6-r'}e^{C(U)T}$, and the same diagonal
estimate applies. For the second variation the new
source costs at most a fixed further power of $N$
times the product of first variation norms with
three extra derivatives. Finally $\mathcal B$ is
polynomial in the Fermi fields and their first spatial
derivatives by Gauss and Codazzi. This proves
\eqref{e:octave-tame}, also for $a=0$.
The extended smooth linear coefficients for background
$v_J$ consequently have spatial derivatives through
each needed order $j$ bounded by $C_j J^{C(j+1)}$,
with absolute $C$ after increasing $r'$ by a fixed
factor. Indeed below $2r'$ we have the low estimates,
and above that order the reserve absorbs $e^{C(U)T}$
and the factors $e^{C(U)T}$ used in the rescaling.
Products, spectral projections, the increment sums
and cutoffs of cost $C_j e^{j\delta T}$ preserve such
a bound. One may keep any fixed number of low orders
uniformly bounded before choosing $s$.

For the external $n_1,\beta,b$ in
Proposition~\ref{p:octave} use a smooth approximation
of the fixed extensions at scale $J^{-1}$.
Take a convolution kernel of integral one with
sufficiently many vanishing positive moments.
Increasing the fixed low reserve after $\rho$ gives
errors $O(\lambda^{-C_1})$ through the needed low
orders, with $C_i J^i$ bounds at arbitrary high
orders. This convention applies to the normalizations
and contractions, with the original limiting fields
used in the graph formulas.

In Proposition~\ref{p:octave} we may replace
$\mathcal B$ by
\begin{equation}\label{e:octave-linear}
   D\mathcal B(v_J,T)
       [\,\one_{\lambda^{1/2}<\Lambda\le\lambda^{A}}v\,],
                     \qquad A=B/\sqrt d ,
\end{equation}
at cost $o(1)$ in $L^2$ on $E_{w(T)}$, including the
normalization. Take $\rho<1/100$ sufficiently small
after $B,U$ and $s$ sufficiently
large. Indeed the difference operator on the reading
through $\lambda^{1/2}$ costs $\lambda^{-l}$ with
$l$ further derivatives. For the initial cutoff $J$
use the bound $C_jJ^{m+l+C}e^{CT}$. After normalization
this costs $C_s\lambda^{d-1+\sup\beta+CB-l}
J^{m+l+C}(1+\log\lambda)^l=o(1)$ by the choice of $l$.
For successive octaves $J\lesssim N\le\lambda^{1/2}$
multiply the bound with $j=m+l$ by $N^{-s}$. Thus
after normalization each costs at most
\[
       C\lambda^{d-1+\sup\beta+CB-l}
                            N^{l-d+C}
\]
with harmless additional powers of $\log\lambda$.
Use $J^i\le C_i N^i$ on the external derivatives
of order $i$ and $C\lambda^{-1}\ll w(T)$ here.
The sum is $o(1)$
for the stated choice of $l$.

For $N\ge\lambda^A$ use instead $j=m$ and the bounded
difference operator. The sum costs at most
$C\lambda^{d-1+\sup\beta+CB+A(C-d)}$. In making
the preceding choices take $d$ so large depending on
$U$ that $\sqrt d>100(1+U+C)$, with $C=C(U)$ from
the energy bound, then take $B>100(d+U+20)$.
We can increase $d$ by any fixed amount depending on
$U$ before this choice. Finally for a middle octave
compare its differential with the one at $v_J$.
Using the second variation with cutoff $O(N)$
and the sum of the $L^2$ sizes of the octaves
above $J$ gives an extra factor $O(J^{-s})$ over
the first variation bound. All fixed powers of
$\lambda$ are absorbed by taking $s$ large. For
fixed $\lambda$ the frequency limits used here are
also the actual readings by finite time stability.
This proves \eqref{e:octave-linear}.
\section{The part of the radiation seen in a slow derivative}
\label{s:longitudinal-finite}

We prove the linear estimate for \eqref{e:octave-linear}.
The frequency in the direction $b$ can be much smaller
than the full frequency. We let the part on which we
use geometric optics grow as the speeds of the waves
decrease. Until a direction enters that part an energy
estimate suffices. In this way the order required of
the initial data can be uniform as the two contracting
velocities approach one another.

Use the extensions of \eqref{e:octave-late}. We can
shrink the patch and take $|\kappa-1|$ as small as
needed. In this section $N$ is an incident frequency,
$\lambda^{1/2}/2\le N\le 2\lambda^A$, and $L$ is
frequency on a late slice, with $N^{1/2}\le L\le N^2$.
Take $d$ sufficiently large as in the preceding section.
Thus
\[
             \tfrac13\sqrt d\log L\le T\le 5B\log L .
\]
Write $\mathcal Q(T)V$ for the linear magnetic
measurement \eqref{e:late-magnetic} on the solution
of \eqref{e:late-linear}. In the estimates below we
use the smooth truncated background, including its
extensions. The normalizations $n_1,\beta,b$ outside
the measurement use the smooth approximations of
the fixed limiting fields in Section~\ref{s:tubederivatives}.
On the shrinking neighbourhoods of interest these
choices agree through the required low orders up to
$O(\lambda^{-10})$ by the choice of $C_1,T$.
The $m$ derivatives are taken before contraction.
Up to $l$ further derivatives can fall on the
external coefficients, with the high order powers
of $J$ paid by the corresponding derivative weights.

\subsection{An estimate on a cone}

Start at time $t_i\ge t_0$. Use a cutoff on a fixed
annulus in $\xi$ with physical frequency $L\xi$,
supported where
\[
     |b(x)\cdot\xi|\ge c r,\qquad
     L^{-a_0}\le r\le1,\qquad
     t_0+C_0\log(1/r)\le t_i\le t_0+2C_0\log(1/r)+C_0 .
\]
Constant factors in $r$ are allowed by increasing $t_0$.
Here $C_0$ is large, $a_0>0$ small, both depending
only on $U,B$. We use smooth cutoffs with derivatives
of order $j$ bounded by $C_j r^{-2j}$ in the low
orders. The annulus can be enlarged by any fixed factor.
At high orders allow also $J^{C(j+1)}$. We use only
a fixed number of derivatives for $L^2$ bounds. We use
further ones for differentiating the output of a smooth
frequency cutoff.

For data $V_i$ localized by this operator we claim
\begin{equation}\label{e:octave-cone}
  L^{\beta(x)} e^{-2n_1(x)T}\mathcal Q(T)V
             =\sum_{\sigma=0,\pm1} F_{\sigma,L} V_i
                       +\text{error}.
\end{equation}
Here a slightly larger cutoff may be applied on the
right. The three operators have the graphs of the
stationary and two light roots through time $T$.
The invariant rows have norm at most $C r^{-M}$,
with $M$ depending only on $U,B$. For $r$ fixed the
rows at the two light roots converge, and the stationary
row tends to zero. We describe differentiated versions
and the error below.

Let $\eta=S_x$ along the phase under consideration.
On the late slab the phases solve
$S_t=\sigma|\bar D S_x|$, $S(t_i)=x\cdot\xi$, with
$\sigma=0$ allowed. In the specified cone
\[
  H=|\bar D\eta|\ge c' r e^{-\kappa t}.
\]
Indeed the first derivatives of the Hamiltonian
on fixed annuli cost $C(1+t)e^{-\kappa t}$ by
\eqref{e:octave-late}, using the triangle inequality
before differentiation. The remaining travel and
change of covector are therefore $\ll r$, and the
third component gives the lower bound. Higher
Hamiltonian derivatives of fixed order $j$ cost
$C_j(1+t)^{C_j}r^{-C(j+1)}e^{-\kappa t}$. Thus the
flow is close to identity through two derivatives by
taking $C_0,t_0$ large enough. It has a single
generating function there. One can for example
smooth the norm below $c'r e^{-\kappa t}/2$ in the
whole annulus in this construction. Higher derivatives
of the flow and inverse cost powers of $1/r$, with
exponent at most $C(j+1)$, allowing also
$J^{C(j+1)}$ beyond the low orders. This follows by
the variational equations, since in an order $j$
variation the sum of the excesses over one of the
branching orders is $j-1$. In time exponentials
along a ray one can use the final position $x_f$
instead of the moving one, at bounded cost.

We use the recursion \eqref{e:signed-recursion} for
the two light roots. For the stationary root take
the orthogonal complement of the two light spaces,
using an orthonormal embedding in place of $E$.
The complementary inverse has norm at most $1/H$
in all three cases. The three leading projections
sum to the initial matrix. At each subsequent order
subtract the three already determined complementary
parts at $t_i$ and resolve the remaining initial
error by the same projections.

\smallskip\noindent\emph{The cost of changing direction.}
For the third direction the two projected reaction
matrices are given by \eqref{e:terminal-screen}.
On the stationary space $k=0$,
\[
   c_{3ab}=-c_{3ba}\quad(a,b\le2),\qquad
        s_3=0,\qquad s_a=c_{3a3}\quad(a\le2).
\]
The independent entries $c_{12a}$ have rates
$d_{3-a}$ for $a=1,2$ and $c_{123}$ has rate $2n_3$.
The skew entry has rate $d_3$. On the equal entries
$s_a=c_{3a3}$ the projected diagonal is
$d_a+n_a-n_3=d_3$, by averaging their two equations.
The remaining couplings are triangular, from the
$c_{12j}$ and from the $D$ entries with rates $d_i$.
Thus after adding $\kappa I/2$ the three constant
semigroups are bounded, with exponential decay for
the stationary one. This uses a uniform gap for that
space and for the complement of the upper two by two
block in \eqref{e:terminal-screen}.

For a moving direction $\zeta=\bar D\eta/H$ rotate the
last two axes so the third is in the direction of its
projection to their plane, up to sign, and remove the
small remaining tilt. The latter and its time derivative
are $O(r^{-C}e^{-t/30})$, with bounded integral by
the choice of $C_0$. Set $\omega=(u^2-1)\kappa$ at
the final position. The angle in the last two axes
has sine bounded by
\[
      C\min(1,C r^{-1}e^{-\omega t})+
                                     C r^{-C}e^{-t/30}.
\]
Its time derivative has the same bound with the
first term multiplied by $\omega$.
Indeed before the small error the tangent is a
constant times $e^{-\omega t}$ with constant of size
at most $C/r$, by freezing the slowly varying entries at
$x_f,\eta_f$. The change of $\eta$ on a ray and the
change of the entries in moving to the final position
give only integrable errors of size
$C r^{-C}(1+t)^C e^{-t/2}$. The same estimates apply
to $\partial_t$ at fixed $x$ in the phase construction.

The change of the diagonal velocity matrix under the
first rotation costs at most $C\omega$ times the absolute
sine. By equivariance the same bound applies to the
projected algebraic reactions on $(k,c,s_{\rm f})$.
The connection terms from spatial changes of basis are
multiplied by $\bar D$, hence integrable with bounded
integral. The $D$ columns at the stationary root may
instead be estimated triangularly. The rate of $D$ on
this space is at most $-\kappa$ up to integrable error,
and its input to the other equations has bounded norm.
The $D$ component of either light space is zero.
Now
\[
      \int_{t_i}^\infty
             \omega\min(1,C r^{-1} e^{-\omega t})\,\dd t
                                    \le \log^+(C/r)+1 .
\]
Thus the propagators shifted by $\kappa(x_f)/2$
cost at most $C r^{-C'}$ on any subinterval. The
exponent is independent of the solution, since in
the sine bound one may use $\min(1,C r^{-1}e^{-\omega t})$
with no outside factor, up to the integrable error.
The same holds with exponential decay at a reduced
fixed rate for the stationary root.

Denote by $a_j$ the coefficient at $L^{-j}$ of an
initial matrix parametrix, so the leading input has
order zero. For every fixed truncation order $K_1$
we have, with $\kappa_f=\kappa(x_f)$,
\begin{equation}\label{e:octave-transport}
  |\partial_t^i\partial_{x,\xi}^h a_j|
   \le C_{ijh}\, r^{-C(i+j+h+1)}(1+t)^{C_{ijh}\one_{h>0}}
              e^{(j-1/2)\kappa_f t},
             \qquad j\le K_1 ,
\end{equation}
allowing an additional $J^{C(i+j+h+1)}$ beyond
the reserved low orders. At order zero absorb
$e^{\kappa_f t_i/2}$ in the power of $1/r$. Each
differentiation of a propagator inserts a differentiated
coefficient between propagators, producing polynomial
time factors. The complementary equation adds
$e^{\kappa_f t}$ at each step and in the transport
equation for $j>0$ the additional shift gives
integrable convolution with $e^{-j\kappa_f t}$.
For the estimate without spatial or frequency derivatives,
each use of a spatial derivative on the preceding
coefficient is accompanied by $\bar D$, absorbing
its polynomial. Time differentiation itself uses the
transport equation and the differentiated complementary
inverse, which has the same time bound as the inverse.
This proves \eqref{e:octave-transport} by induction.
For the linear dependence of the exponents on the orders,
each passage in the recursion uses at most two
differentiations and a fixed number of factors.
In differentiating a product the total number of new
differentiations is the order being estimated. The
constants in the exponents may depend on $C_0,U$.

\smallskip\noindent\emph{Passage to small frequency.}
Take $t_b=(1-\epsilon)\log L$ with $\epsilon$ small
and $|\kappa-1|<\epsilon/10$. Let
$Z(t)=L e^{-\kappa(x)t}$. Then
$L^{\epsilon/2}\le Z(t_b)\le L^{2\epsilon}$.
In \eqref{e:octave-transport} one may use the present
position instead of $x_f$. From $t_b$ on use
the carrier $S_T$ and the pointwise ODE of
Section~\ref{s:magneticexit}, initially keeping both
contracting directions. More explicitly, after removal
of $e^{iLS_T}$ and multiplication by
$L^{\beta(x)}e^{-2n_1(x)t}$ its generator is
\[
     \mathcal K(t)=iL\mathcal A(\bar D\nabla S_T)
                            +B(t,x)-2n_1(x)I .
\]
Here $B(t,x)$ is the matrix in \eqref{e:late-linear}.
The remaining operator is
\[
 \mathcal R=\sum_i A^i\big(\partial_i+
                 2t\partial_i n_1-(\log L)\partial_i\beta\big).
\]
The ODE propagator from $t$ to any later time is
bounded by $C(1+Z(t))^{C(U)}$. Use the skew principal
part through $Z=1$, with the weight on the $D$
columns as in Section~\ref{s:tubederivatives}, and
then the bounded semigroup \eqref{e:late-gap} with
integrable perturbation. This argument works also
on ordered disjoint subintervals with a fixed factor
per interval and the same total power since the times
above unit frequency add.

For later use we spell out the size of the errors.
For any required fixed $P$ we can make the solution
errors $O(L^{-P})$ in $L^2$ with spatial derivatives
of orders $j\le m+l+3$ weighted by $L^{-j}$.
The same assertion holds after the normalization in
\eqref{e:octave-cone}. First use
\eqref{e:octave-transport} through order $K_1$ up to
$t_b$. Its last residual has the gain
$L^{-K_1\epsilon/2}$ apart from powers of $1/r$
and the indicated derivative costs. On the remaining
interval insert $\mathcal R$ by Duhamel as in
\eqref{e:outgoing-error}. The term with $j$ insertions
after $h$ parameter or spatial derivatives costs at most
\begin{equation}\label{e:octave-ode}
 C_{jh} L^{C(U)\epsilon+3\epsilon h-(1-5\epsilon)j}
          r^{-C(K_1+j+h+1)}
\end{equation}
with an additional $J^{C(K_1+j+h+1)}$ allowed.
Indeed a derivative of the ODE propagator inserts
a matrix with integral bounded by
$C L^{2\epsilon}$ times powers of $1/r$, $\log L$
and the indicated derivative costs. This works also
for the initial phase difference $L(S_{t_b}-S_T)$.
One insertion of $\mathcal R$ has integrated coefficient
$O(L^{-1+2\epsilon})$ apart from logarithms, and
requires one derivative. Estimate the time ordered
products as above, absorbing the logarithms with
the spare powers. No factor $J$ is required at fixed
low orders.

To verify the choices, real energy with the indicated
derivative weights costs $C_m e^{C(U)T}$. The only
same order commutator cost proportional to $m$ is
integrable as in \eqref{e:octave-tame}. The higher
coefficient derivatives are paid by the weights since
$J\le C L^{4\rho}$. The same estimates work with
weights $(\delta_* L)^{-j}$ for any fixed
$\delta_*>0$. In a differentiated oscillatory integral
each lost power of $L$ allows at most two additional
orders on the coefficients or phase, with undifferentiated
phase gradients bounded. Thus after choosing $\epsilon$
small, $K_1$ large and sufficiently many insertions,
take $a_0,\rho$ small. Losses per missing power are
then less than $L^{1/2}$, including the high order
$J$ factors. Pay $L^4$ for absolute estimation of a
single phase integral and absorb the energy and fixed
normalizations by the truncation orders. This proves
the stated error bound independently of $m$. In using
cutoffs one can start with the single phase operator
whose left symbol is the specified initial cutoff,
so the initial value is exact. An additional cutoff
equal to one on a larger region changes it by arbitrary
inverse powers by integrations by parts.

For the leading symbol we may consequently discard
all terms with at least one $\mathcal R$ insertion.
By \eqref{e:octave-ode} their derivatives through any
preassigned fixed order are $O(L^{-1/2})$ with the
same sequence of choices. It remains to bound the
zeroth term without a power loss in $L$.

\smallskip\noindent\emph{A second comparison of the leading term.}
Fix $R\ge2$. In estimating just the value of the ODE
solution at each $(x,\xi)$ use the geometrical expansion
further, to $Z=R$ at this point. Compare
\[
  L^{\beta(x)} e^{-2n_1(x)t} e^{iL(S_t-S_T)}
                            \sum_{j\le K_1} L^{-j}a_j
\]
with the solution of the pointwise ODE starting at
$t_b$. The discrepancy in their final values, after
propagating both from $Z=R$ by the ODE, is bounded by
\begin{equation}\label{e:octave-join}
       C r^{-M_1}\left(R^{-1}+L^{-1/2}\right).
\end{equation}
Indeed the residual of the geometrical expansion at
this normalization is bounded by
$C r^{-M_1} Z^{\beta-K_1}$ by
\eqref{e:octave-transport}. Integrate it against
$C(1+Z)^{C(U)}\,|\dd Z|/Z$ with $K_1$ large.
The additional discrepancy is $\mathcal R$ on the
displayed expansion. A spatial derivative of its phase
difference with factor $L$ costs at most
$C r^{-C}(1+t)^C Z$, by integration of the phase
equation. Thus this discrepancy costs at most
\[
          C r^{-M_1} L^{-1}(1+t)^{C'} Z^{\beta+2}
\]
for $Z\ge R$. Use $Z\le L^{2\epsilon}$ and choose
$\epsilon$ sufficiently small depending on $U$.
Only low orders of the coefficients are used here.

With $R=2$ this gives the required bound by a power
of $1/r$. At the final time the magnetic measurement
uses also $L_1\partial$ in \eqref{e:late-magnetic}.
It costs $O(e^{-T/4})$ times $L$ and the crude symbols
of \eqref{e:octave-ode}, hence is negligible after
the choice of $d$. On fixed cones, first let $L$ tend
to infinity at fixed $R$. On the interval below $R$,
in the time variable relative to $Z=R$, the ODE converges
to the shifted equation of \eqref{e:cross-bessel}.
The coefficient errors have vanishing integral there,
including the second direction since $u>1$ is bounded
away from one on the chosen patch. The final time in
this variable tends to infinity. The complement of
$e_C$ tends to zero by \eqref{e:late-gap} and the
integrable tail of the frequency. The initial phase
difference at $Z=R$ tends to
$-\sigma R |b\cdot\nabla S_\infty|/\kappa$, by the
same integration as in \eqref{e:outgoing-phases}.
On the light spaces the incoming vector, after removal
of its common size $R^\beta$ and phase, has the limit
of the leading transported vector with the shift
$\kappa/2$, up to $O_r(R^{-1})$. This follows from
\eqref{e:octave-transport} for the higher terms.
On the stationary space the leading vector tends to
zero by the stronger decay.

Now send $R$ to infinity. The map from this incoming
vector to the surviving row, with the factor $R^\beta$
included, stays bounded by \eqref{e:two-bessel}.
Equation \eqref{e:octave-join} thus gives the limit
\eqref{e:magnetic-row} on each light space. All these
statements are uniform on each fixed closed cone.
In particular no choice of truncation order involves
the gap $u-1$ on that cone.

\smallskip\noindent\emph{Norms and derivatives.}
For a sufficiently small fixed $\zeta>0$ we may take
the derivatives through the fixed orders in the
single phase proof of Section~\ref{s:squarewaves}
bounded by $O(L^\zeta)$ for the amplitudes just estimated
and the derivatives of the generating function of
order two or higher. Indeed use \eqref{e:octave-ode},
taking $\epsilon$ small and then $a_0,\rho$ small.
The single phase norm estimate then has leading
constant the supremum of the invariant row, with
$o(1)$ additive error. For the varying phase this
follows by the same stationary phase proof. The
stationary point for the square is
$\eta=\xi,\ S_\xi(x,\xi)=y$. The inverse mixed
derivative is uniformly bounded, so differentiating
the stationary point and reducing the quadratic
phase costs at most a fixed power of $L^\zeta$ in
the finite error estimate. Away from the stationary
point the gradient dominates distance up to a fixed
constant by closeness through two derivatives.
Choose $\zeta$ so this power costs less than $L^{1/4}$.
The square root estimate there applies also with
polynomial growth of the supremum, by dividing first
by its maximum with one, or using a fixed positive
margin for bounded families.

Suppose on the initial support we also have
$|b\cdot\xi|\le C\omega_0$, $r\le\omega_0\lesssim1$.
Then $|b\cdot S_x(T)|\le C'\omega_0$. For $j\le l$
apply $m$ derivatives contracted with $b^{\otimes m}$
and $j$ further derivatives to the measurement. With
the normalization in \eqref{e:octave-cone} and weight
$L^{-m-j}$ the norm is at most
\begin{equation}\label{e:octave-differentiated}
           C_m r^{-M}\big(\omega_0^m+L^{-1/3}\big)
                                  +O_m(L^{-P}).
\end{equation}
The same estimate applies when the $j$ further
derivatives fall after multiplication by $e^{-2n_1T}$
or contraction, including derivatives of these
coefficients. To see this, the principal symbol gains
the indicated phase factors. A deficit of $h\ge1$
powers of $L$ leaves at most $2h$ additional derivatives
on phases and amplitudes. The bounds used after
\eqref{e:octave-ode} give a gain at least $L^{-h/2}$
in those terms even through the fixed orders for the
operator norm, taking the small constants with slack.
This includes the logarithms on differentiating the
normalization. All numbers of low orders and powers
$M,P$ needed for this argument can be fixed before
choosing $m$ large. The leading rows at fixed $r$
are given by multiplication by the phase factors,
with $o(1)$ operator error.

\subsection{Small longitudinal frequency}

We prove the following assertion for arbitrary data at
$t_0$ with bounded norms
\[
           \sum_{j\le m+l+H} N^{-j}\|\partial^j V(t_0)\|_2
                                                          \le C .
\]
Here $H$ is a sufficiently large fixed integer. In
\eqref{e:octave-differentiated} one can use $N$ in
place of $L$, with a constant bound on the whole
operator. Moreover the contribution from the initial
part at $t_0$ with
\[
             \frac{|b\cdot\zeta|}{(N^2+|\zeta|^2)^{1/2}}
                                                    \le r_0
\]
can be made arbitrarily small as $r_0\downarrow0$,
provided $t_0$ starts sufficiently late for this
cutoff. In the latter assertion we allow the initial
norm to grow as $e^{C(U)t_0}$ and use
$t_0=t_*+C_0\log(1/r_0)$, starting with any sufficiently
late fixed $t_*$. Constants in the argument will be
independent of $r_0$. The norms through $t_0$ from the
fixed base have just this allowed growth by the weighted
energy estimate above. We consider first the equation
on a fixed extended patch. Spatial cutoffs at its
initial slice can be taken fixed and equal to one
on the required domain.

Use the time dependent left symbol
\[
   P(t)=\chi\left(
    \frac{b_J(x)\cdot\zeta}{r(t)(N^2+|\zeta|^2)^{1/2}}
            \right),\qquad r(t)=e^{-(t-t_*)/C_0},
\]
where $\chi$ is smooth, zero for absolute argument
at most one and one above two, and $b_J$ is the
smooth truncated choice. End at $t_e$ with
$r(t_e)=N^{-a}$, $a$ small compared to $a_0$.
For each fixed $r_0$ we have $t_e<T$ for all large $N$.

The term $P(t_e)V(t_e)$ propagated to the observation
time is the sum of the propagation of $P(t_0)V(t_0)$
and of the sources
\[
       [\,\partial_t-\sum A^i\partial_i-B,P(t)\,]V(t)
                                   \qquad (t_0\le t\le t_e).
\]
The sources have order zero and lie where the ratio
in this cutoff is between $1/2$ and $3$ in modulus,
up to errors of arbitrarily high inverse power of $N$
in the weighted norms. Here and below we use smooth
frequency partitions. We detail the estimates so the
dependence on the size of the angular strip is explicit.

On an annulus $|\zeta|\asymp L$ a derivative in
$\zeta$ costs at most $C/(r\max(N,L))$ and a spatial
derivative a factor $C/r$ through the low orders.
The leading multiplication commutes since the symbol
is scalar. In a product with a coefficient of frequency
$\eta$ expand the symbol at $\zeta+\eta$ in $\eta$.
Each retained commutator term has a derivative of
the cutoff and at least one factor
$\max(N,L)^{-1}$ when the coefficient multiplies a
derivative of the unknown. The remainder of degree
$k-1$ costs $C_k\max(N,L)^{1-k}r^{-C(k+1)}$
using $k+8$ bounded coefficient derivatives.
Indeed for $|\eta|\le c\max(N,L)$ use Taylor's integral
formula and six spatial derivatives for absolute
Fourier sums, and for larger frequencies sum the
coefficient tail, reserving four more derivatives.
The weighted output estimates follow by the product
rule. At high extra orders derivatives of the coefficients
cost $J^{C(j+1)}$ but are accompanied by
$\max(N,L)^{-j}$ when estimating at that scale.
Thus arbitrary required powers follow by taking $k$
large and $a,\rho$ small before choosing the low
regularity reserve.

In particular the data on these annuli for the
sources have $L^2$ norm bounded by
\[
    C_m r^{-M_2}\min\{1,(N/L)^{m+l+H}\}.
\]
Use the energy through $t$ and the cutoff estimates,
with a relaxed cutoff as in \eqref{e:octave-cone}.
The exponent $M_2$ is independent of $m$.
The same bound holds at the initial slice for
$P(t_0)$ with $r=r_0$. We may omit $L>N^2$ at a
cost $O(N^{-P'})$ after the required derivatives
weighted by $N^{-1}$ per derivative and the magnetic
normalization. In fact the extra $H$ orders give
$N^{-H}$ up to a fixed power, and real energy until
$T$ costs a fixed power independent of $m$. The
cutoff also requires $L\gtrsim r N$. On this range
$L^{-a_0}\le r$ by the choice of $a$, and the
lower bound for the longitudinal component at
unit $L$ is $c r$.

Apply \eqref{e:octave-differentiated}. For each
source annulus use
$\omega_0\lesssim\min(1,r\max(1,N/L))$.
At spatial point $x$ the ratio of the required
normalizations is $(N/L)^{\beta(x)-m-j}$.
For $rN\lesssim L\le N$ the $m$th power therefore
gives $C_m r^m$, apart from the factor at most
$C r^{-\sup\beta}$. For $L>N$ use the additional
orders of input to sum. Inserting also the operator
errors, the sum for one source time is at most
\[
 C_m(1+|\log r|) r^{-M_3}
                         (r^m+N^{-1/7})
\]
with $M_3$ fixed independently of $m$. Taking $m$
large and $a$ small, integration costs
$O_m(r_0^2)+o(1)$.

For the initial $P(t_0)$ term the same summation
with $\omega_0\lesssim1$ is bounded for fixed $r_0$.
If the input has a cutoff to longitudinal ratios at
most $C r_0$, use instead the preceding source bound.
All assertions with cutoffs are unchanged by the
commutator errors just estimated, taking $P,P'$ larger
than the fixed energy losses.

It remains to propagate $(I-P(t_e))V(t_e)$. Choose
$\alpha>0$ small compared with $a$, and at order $j$
use ordinary derivatives divided by $N$ and any number
$h\le j$ of them replaced by $b_J\cdot\partial$
divided by $N^{1-\alpha}$. These weighted norms at
$t_e$ are bounded by $C_m N^{C(U,B)}$ through order
$m+l+1$, independently of $m$ in the exponent. In
the symbol of the data each longitudinal differentiation
of the phase costs $C N^{-a}(N+|\zeta|)$ before
division. Differentiation of coefficients or of the
cutoff loses a phase power and at most two additional
derivatives. This gives the bound by the same Fourier
sum calculation, with the extra orders $H$ to sum
above $N$.

The norms propagate at cost $C_m e^{C(U)T}$. Indeed
a commutator replacing a longitudinal derivative by
an ordinary one costs at most
$C N^\alpha e^{-t/2}$, integrable after $t_e$, and
two or more differentiations of a coefficient leave
extra inverse powers of $N^{1-\alpha}$. The differentiated
$f$ in $(b_J\cdot\partial) f$ can always be commuted
through an ordinary derivative with error
$(\partial b_J)\cdot\partial f$. In the evolution
these commutators too carry a speed. Equivalently
commute each ordered word letter by letter using
\eqref{e:late-linear}.
The order zero column on $\delta D$ is treated
by the fixed weight as before. At the output the
$h=m$ contraction has the gain $N^{-\alpha m}$.
Passing from ordered derivatives to contraction uses
the same product estimate, and each replacement of
$b_J$ by $b$ costs an additional $O(N^\alpha
\lambda^{-10})$ in the weighted norms of this
contraction. Here one can use the more precise
$O(e^{-T/30}+\lambda^{-C_1})$ bound, taking $C_1$
large after $A$. The one extra derivative in the
measurement is harmless. Thus the remaining term
is negligible for $m$ large.

These choices are compatible. First choose the time
constant $C_0$ and the fixed energy and error powers,
then $\epsilon$ and the finite truncation orders in
the cone calculation. Take $a_0,a,\alpha,\rho$ small
in this order, including $a M_3<1/14$. The low order
reserve in Section~\ref{s:tubederivatives} can now be
chosen and $\delta$ decreased. Only then is it necessary
to take $s$ sufficiently large.

\subsection{Identifying the signal on a measurable set}

\begin{proof}[Proof of Proposition~\ref{p:octave}]
At $t_0$ the linear Fermi data arising from an octave
of $\Lambda^s v$ satisfy the input bounds just used
after removing $N^{1-s}$, times the $L^2$ norm of
that octave. At the initial surface the elliptic
projection in \eqref{e:kernel} has this estimate
before the one Fermi derivative costs $N$. To see
the elliptic estimate use the zero order variables
for the unknowns and put the constraint rows in
order zero by inverse powers of $\Lambda$. The
linear inverse on the complement is bounded on
$L^2$ in these weights, by ellipticity at the
smooth seed and a Neumann series in low coefficient
norms. Commute derivatives divided by $N$. A
differentiated coefficient is bounded using the
low orders and then the bounds $J^{C(j+1)}$ of
Section~\ref{s:tubederivatives}. On the initial slice
one can also use translation of the inverse. The
estimate propagates by the weighted real energy,
first through the fixed regular slab and then from
$t_*$ to $t_0$ as above. This proof requires no
pointwise frequency restriction at $t_0$.

Take $0\le\chi_\lambda\le1$ equal to one on $E$
and supported within $w(T)/2$ of it. The norm on
$E_{w(T)}$ for a single octave in
\eqref{e:octave-linear}, with the difference and the
normalization in Proposition~\ref{p:octave}, is
bounded by a fixed multiple of
\[
 \sup_x(\lambda/N)^{d-1+\beta(x)}
                            \min\{1,(N/\lambda)^l\}.
\]
Indeed use the just proved estimate with $j=0,l$,
integrating the order $l$ derivative along the
difference segments for $N\le\lambda$. Variation of
the powers over these segments costs $1+o(1)$.
The octave norms of $\Lambda^s v$ are bounded
and this factor is summable on both sides, uniformly
in $\lambda$. This proves the $L^2$ bound.

For $x$ and every one of its $l$ translates in $E$
we can instead use Lemma~\ref{l:centre-orders}
directly. The differentiated magnetic scalar of order
$m$ is $O(e^{-t/3})$ there by Codazzi, since every
magnetic term contains a bracket, a lapse derivative
or a derivative with a factor $D$. Thus the normalized
difference tends to zero uniformly at these points.
The rest of the support of $\chi_\lambda$ has measure
tending to zero by continuity of translations in
$L^1$ and compactness of $E$. Cauchy--Schwarz proves
the second bound in \eqref{e:octave-small}.

For the pairing we can consequently restrict first to
a fixed finite range of octaves about $\lambda$ and
to $P(t_0)$ at a fixed small $r_0$, with an arbitrarily
small error. In this range use $\lambda$ as frequency
unit. On each of the resulting fixed cones the earlier
finite propagation and the limiting light graphs in
\eqref{e:octave-cone} compose to the two homogeneous
canonical maps. In the common late frame these graphs
converge in fixed low derivatives since $b\cdot\eta$
is bounded away from zero there. The phases at $T$
can be replaced by their limits with errors
$o(\lambda^{-1})$ in these derivatives, by integration
of the speed bound and comparison to the true extension
through $T$. The same is true on the finite regular
part by the input tail estimate. The stationary branch
on the late interval has zero limiting response.

For precision about this composition, at the initial
surface the leading multiplier is the frozen projection
followed by the Fermi symbol. Substitution of the
symbol in the elliptic equations and application of
the bounded complement inverse gives an $O(N^{-1})$
error in $L^2$ in the scaled variables. This follows
also by the Fourier expansion at a shifted frequency
used for the commutator above. On a regular time
piece the three projections and the transport recursion
of \eqref{e:signed-recursion} with the additional
stationary space give the principal operators with
$o(1)$ norm error. Two correction orders suffice by
the single phase norm bound and the energy on this
piece. All errors satisfy bounds at the higher
frequency weighted orders used above, so one can also
interpolate with a fixed further order. At a join the
leading ranges are the three distinct spectral spaces.
Thus no stationary input contributes on a light graph.
The physical part of each light transport is the one
in Sections~\ref{s:criticalgraphs} and
\ref{s:terminalentry}. In fact the momentum symbol
forces zero transverse trace and zero mixed entries
of $k$ there. The longitudinal line is invariant by
the gauge calculation in Section~\ref{s:terminalentry}.
The same calculation applies in the original normal
marking since a change of marking has zero leading
screen. On this fixed regular slab these symbol
arguments require only finitely many bounded derivatives
on each piece.

One may apply the norm and localization calculations
piece by piece even when the number of pieces is
large. For an output multiplier with fixed smooth
symbol, conjugation by a single phase operator gives
the symbol pulled back by its graph, with the invariant
matrix and its adjoint on the two sides. This follows
by the same stationary calculation as
\eqref{e:graph-norm}, inserting the symbol at the common
outgoing covector. Iterate with additive $o(1)$ errors
in operator norm. The leading products are just matrix
products along a ray, using a fixed number of continuous
derivatives independently of the number of pieces.
The limiting amplitudes at fixed cones can be
approximated uniformly by smooth ones here, by the
norm estimate and the derivative bounds for its
error. For the wave formula one may take the spherical
curvature parameter to avoid singular projections at
all the finitely many joins simultaneously, since at
each join only finitely many parameters are excluded
by the determinant argument after
\eqref{e:deterministic-ball}. Apply \eqref{e:graph-wave}
successively. For the norm localized on $E$, first
majorize $\chi_\lambda$ by a smooth cutoff on a fixed
larger neighbourhood and then shrink that neighbourhood.

The differentiated factors now give $(i b\cdot\eta)^m$.
The spatial translations give the displayed difference
factor in \eqref{e:octave-row} by Taylor expansion of
the phase and the symbol bounds. All other factors follow
from \eqref{e:magnetic-row}, with $|\xi|^{1-s}$ from
the incident data. Thus $H_\pm$ is the two dimensional
screen transport followed by the nonzero Bessel row,
including the remaining scalar factors and the half
density normalization. It is nonzero by
\eqref{e:surviving-row} and the independent initial
polarizations. The power of $|b\cdot\eta|$ is the
one in \eqref{e:magnetic-row} since $\eta$ here is
in units of $\lambda$.

In the pairing we may replace $\chi_\lambda a$ by a
fixed smooth approximation to $\one_E a$ in $L^2$,
with arbitrarily small error. Localization to the
test phase then follows from the single piece symbol
calculation, or by integration by parts on the last
piece and transport of the resulting cutoff back
through the regular pieces. On the relevant fixed
test patch the two inverse covectors are bounded
above and away from zero. Their images at all
sufficiently late $t_0$ lie strictly inside the
longitudinal cutoff. Thus once the octave range is
wide enough and $r_0$ small enough the localized
graphs and rows are independent of those restrictions.
Letting the discarded norm bounds tend to zero
proves the pairing assertion.
\end{proof}
\section{Regularity on the whole last cone at large ratios}
\label{s:fast-centre}

There is a loss of orders in \eqref{e:cut-order} when
the last Kasner parameter is large. At the centre of a
light cone a polynomial of arbitrarily high degree can then
grow. We will distinguish these polynomials by observation
on a line segment. The derivatives needed on the segment
can be kept fixed. The main point is that the part of the
reaction of size $2n_1$ couples waves travelling in
opposite directions. Integration by parts along their
different characteristics removes it from the high
order estimate.

Use the notation of \eqref{e:tube} and Section~\ref{s:dyadic}.
Rotate to the final axes and use units in which
\[
  K=\kappa\diag(u,-1-u,-u(1+u)),\qquad
  G=\cG(K)=\kappa\diag((1+u)^2,u^2,1),\qquad
  H_0=\kappa u^2 .
\]
The units are common on a patch, with $|\kappa-1|<1/20$.
We can make this last bound arbitrarily small.
Constants in estimates can depend on a compact
neighbourhood of the particular $u$.

\begin{theorem}\label{t:fast-centre}
There are absolute $U_0,M_0,d_0$ with the following
property. Suppose a positive volume set of Kasner tubes
has $u\ge U_0$ and $2u\notin\ZZ$, with the bounds
\eqref{e:tube} through $M_0$. Suppose the Fermi fields
on the regular part are of order $H^{s-2}$, $s$ sufficiently
large. After restriction to a compact set $E$ of positive
volume the estimates \eqref{e:centre-orders} hold through
$s-d_0$ on the whole of each smaller cone
$I_{t,x}(B_R)$, $x\in E$. In the estimates one uses
the limiting derivatives at $x$, and differentiates
the fields in the original labels before evaluation.
For $D$ one can allow a fixed polynomial in $t$ in
front of $e^{-\kappa t}$.

In the frame \eqref{e:transverse} with $\chi=I$, $J=0$,
the arrays $\mathcal L_1$ and the label coefficients
of the two transverse fields $X_a$ are
$O(e^{-H_0 t/3})$ through the same ordinary orders.
The rotation starts near the final axes on a late base.
\end{theorem}

In particular neither the regularity required of the
tubes nor the difference between the initial order and
the number of centre derivatives grows with $u$.
The radius can be any sufficiently large fixed one
with the margins of \eqref{e:tube}. As usual take a
common late base on the restricted set, using smaller
patches for the final parameters. All subsequent
restrictions to density points and compact subsets
can be made with positive volume.

\subsection{Transverse derivatives at low orders}

We first establish a low order estimate on a somewhat
larger ball. The number of low derivatives here can be
any fixed constant, with $M_0$ and $U_0$ chosen accordingly.
Rotate the original Fermi frame by $O$, starting at the
identity in axes sufficiently close to the final ones.
Write $X_i=O_{ij}D_j$. Then
\begin{equation}\label{e:fast-small}
         |\mathcal L_1|_{D,l}\le C e^{-H_0t/4}
\end{equation}
through the chosen low order $l$.

Here are details accommodating a tube with a side
boundary. In time units $H_0$ the fields in
\eqref{e:tube} are as close as desired to the flat
point of \eqref{e:flat-energy} by taking $U_0$ large.
Use these units just in the proof of \eqref{e:fast-small},
with time $\theta=H_0t$. The rotation and all its required
optical derivatives stay close to a constant rotation.
In fact along a label its third axis solves the
equation for the normalized vector obtained from
$a'=-ka$. Its linearization on the transverse
plane near the limiting axis has rate close to $-1$.
The remaining horizontal rotation has limiting derivative
zero. At each label in the tube at time $\theta$ the
bounds for $W-K$ hold back to the base, so the tilt
decays exponentially, with a rate allowed to depend
on the tube. Commuting optical derivatives gives an
additional strictly negative rate on each derivative
slot. Induction gives small derivatives through any of
the low orders with a margin in $M_0$, on starting
sufficiently late. This argument uses only exponential
convergence and positive $G$. It applies on a decreasing
region in the initial labels since the side of a large
radial ball has strict outward speed in the moving
coordinates.

Use the low order estimates in the proof of
\eqref{e:flat-decays} with two transverse orders.
On a large radial ball let $M_1(\theta)$ be the
supremum of $\mathcal L_1$, and let $E_2$ be the
order two energy of Lemma~\ref{l:transverse} with
optical volume. We can choose the radius large enough
for the retreat required there. Indeed in the present
units both the radius and the inverse of the smallest
expansion have been multiplied by $H_0$. The logarithmic
derivative of optical volume at fixed labels is
$2h/H_0=2+o(1)$ in these units. It adds $1+o(1)$ to the
rate of the norm. Use the proof of \eqref{e:layer-energy}
with density $N^{-2}\mu$, since the added spatial
logarithmic derivatives of the weight are small.
Taking enough fixed derivatives in $E_2$ for embedding
gives
\[
 E_2'\le-0.8 E_2+C M_1^{1.9},\qquad
                    \sup|\mathcal L_2|\le C E_2 .
\]
Indeed the product at order two is bounded by the
square of a fixed derivative norm of $\mathcal L_1$.
Interpolate each factor between the supremum and a
bounded high order, retaining exponent at least $0.95$.
The constants may depend on the radius and speed.
The embedding and interpolation take place on a fixed
ball in radial coordinates with uniformly controlled
frame and inverse.

For the first order use the one dimensional estimate
along $Y_T$ of \eqref{e:flat-tilt}. At any point at
time $T$ take a backward strip on its line ending
at this point, with backward end speeds a fixed
number larger than the longitudinal characteristic
speeds. Trace these two speeds backwards from the
point, using the flow parameter $s$ of $Y_T$.
This keeps the strip inside the ball by its strict
retreat, choosing the ball first for those speeds.
For the backward integration defining the tilt one
may cut the small coefficients relative to the flat
point to zero in a larger ball at each time. Only
their smallness is needed outside the strip. Within
the strip $Y_T'=-c Y_T$ holds exactly, and at fixed
labels $(\dd s)'=c\,\dd s$ with $c$ small and
positive.
The line energy on the strip with density
$e^{-a|s|}\dd s$ as in the proof of
\eqref{e:flat-decays} satisfies
\[
                  E_1'\le-0.8 E_1+C E_2 .
\]
The transverse principal part costs $\mathcal L_2$
and the terms with one derivative along the line are
estimated using the matrix commuting with the third
principal matrix in \eqref{e:flat-energy}. The same
weights on the transport rows as before work.
The term from the measure is small since $c$ is small
and $|s|$ is nondecreasing at fixed labels. These line
estimates require only a small tilt. They use the
time and line derivatives of $O$ and the exact
transport of $Y_T$.

For $T\ge1$ take $r=e^{-T/2}$. At $T-r$ the segment
has length at least $r$ on each side of the chosen
label. Hence at time $T$ the value at this label is
bounded by
\[
           C r^{-1/2}E_1(T-r)+C r
               \sup\big(|D\mathcal L_1|+|\mathcal L_1'|\big)
\]
using the final interval. The latter supremum is
arbitrarily small on starting late, by the low order
bounds and the equations. Thus a bound
$M_1\le b e^{-0.4\theta}$ improves strictly, since the
product gives $C b^{1.9}e^{-0.76\theta}$ in both energies
and $0.76-1/4>0.4$. Take $b$ small and then the initial
norms small compared to $b$, also treating $T\le1$.
Interpolation proves \eqref{e:fast-small}.

\subsection{A radial chart with prescribed rotations}

Return to the original units and use a cylinder
$|w|\le R_1$, $|z|\le R_1$ in a slightly larger fixed
ball, with $w\in\RR^2$. Use successively smaller such
domains when necessary. Write $y=(w,z)$.
In the radial chart of $X_i$ let $Q(t,y)$ be the
rotation $O$. For comparison with a second solution
keep this function of $t,y$ fixed. Namely the radial
curve at $\rho y$, $0\le\rho\le1$, is now generated by
\[
                          y^i Q_{ij}(t,\rho y)D_j .
\]
It is a chart for every tube considered here since in
its Fermi radial chart the defining equation is close
in $C^1$ to that for a constant frame. We call $Q$
the prescribed rotation. Thus even when $Q$ is obtained
from the first solution, no variation of a rotation is
needed to obtain differences in these coordinates.

Use $P,Y$ as in \eqref{e:radial-time} for the Fermi
frame and time displacement in this chart. In the
radial variation equation replace $y$ by
$a=Q(t,\rho y)^t y$ at every occurrence on the right
and $\delta y$ by the variation of $a$ at fixed $\rho$.
In particular the spatial matrix depends only on
the bracket, $Q$ and its first derivatives, by integration
along rays and matrix inversion. The time coefficient
uses in addition $\partial_t Q$ and the velocity.
For the first solution, through any required fixed
low order, the coefficients converge exponentially
to those of a constant Kasner solution. Indeed $Q$
converges exponentially to a constant. At the centre
this follows from the rotation equation above. The
positive optical words of $O$ decay exponentially by
the same commuted equations, and integration along
radii gives the assertion throughout the ball.
After a constant rotation assume the limiting third
axis is the third Fermi axis. We have the additional
estimate
\begin{equation}\label{e:fast-axis}
       |\partial_w(P^z,Y^z)|\le C e^{-H_0t/5}
\end{equation}
through any required low orders, where $P^z$ is the
column multiplying $\partial_z$. To see this use
the radial equation in the actual $X_i$ frame.
All spatial bracket coefficients with output along
$X_3$ are $O(e^{-H_0t/4})$ by \eqref{e:fast-small}.
Thus the third component of a spatial displacement
differs from $\delta z$ by this error, and consequently
$\partial_w Q$ has the same bound by
\eqref{e:fast-small}. The third time component uses
$-c z-2v_a w_a$ in place of the time column in
\eqref{e:radial-time}. Since $\partial_w c$ also has
this bound, the time equation gives
\eqref{e:fast-axis}.

For a fixed integer $p$ large compared with
$1+\sup\|\cL_K\|/H_0$, take $j\ge6$ and set
\begin{equation}\label{e:fast-norm}
 \mathcal N_j(Z)=
  \sum_{a<p}\|\partial_w^a Z(0,z)\|_{H^j_z}
                +\sum_{a=p}^{p+2}\|\partial_w^a Z\|_{H^j}.
\end{equation}
Here and below derivative orders in a norm include
all derivatives of the indicated kind.
This is equivalent to $\sum_{a\le p+2}
\|\partial_w^a Z\|_{H^j}$. Indeed at each $z$ the
higher $w$ derivatives give the supremum of the
$p$th derivatives by two dimensional embedding.
Integrate from zero in $w$, also after differentiation
in $z$. The converse follows by the same embedding.
In particular this norm bounds the trace of
$\partial_w^p Z$ in $H^j_z$.

The multiplication and radial integration estimates
used in \eqref{e:cone-difference} hold for this norm.
For products distribute the $w$ derivatives first and
use the algebra estimate in $H^j$. For the linear
radial equation differentiate with respect to $w$
up to order $p+2$. At positive orders $a$ any highest
derivative coefficient at $\rho y$ acquires the
factor $\rho^a$. Composition with $\rho y$ is bounded
on $H^j$ uniformly for $0<\rho\le1$, by the argument
in Lemma~\ref{l:centre-orders}. Induction in $a$ and
the integral equation therefore give local Lipschitz
bounds in \eqref{e:fast-norm}, allowing one derivative
more on the prescribed $Q$. The argument for $Y$ uses
the same estimates with $\partial_t Q$. The ordinary
$H^j$ estimates at higher orders follow by the same
proof.

\subsection{The estimate on a segment}

Consider
\begin{equation}\label{e:fast-linear}
   \partial_t Z=\sum_{a=1}^3 A^a\partial_a Z+L Z+F,
          \qquad A^a=Y^a I+\cA_W(P^a),\qquad L=\cL_K .
\end{equation}
We also use any of the optical word equations at
the constant state, thus including in $L$ the
subtraction of $G$ on each slot. We allow extra
transport components with principal part $Y$ and
reaction $-G$, and boundedly many copies of these
systems. The transport components can feed the wave
equations with any sufficiently small coefficient,
treated as a source. The number of copies and slots
can depend on $s$.

We need the compressions of $L$ on the eigenspaces
of $\cA_W(e_3)$ to have no positive real spectrum.
One must check this on the individual blocks, since
just using the symmetric part of $L$ would cost an
order increasing with $u$. Use the variables of
\eqref{e:sym} and divide the rates by $\kappa$ for
this calculation. The longitudinal principal part pairs
the transverse symmetric $k$ with $-\Sym(c_{3ab})$,
$k_{33}$ with $s_3$, and $\sqrt2 k_{a3}$ with
$l=(s_a-c_{3a3})/\sqrt2$. Each pair has the exchange
matrix. The remaining components have zero speed.
For the first pair of arrays the diagonal compression
of the reaction on the bracket side is $-1$.
Indeed the diagonal entries $c_{3aa}$ have that
rate, and the two rates $2u,-2(1+u)$ average to $-1$
on the symmetric combination and also on its
antisymmetric complement. The coupling to $s_3$,
of diagonal rate $-3$, is triangular. In the last
pair put $\sigma=G_a/\kappa$, $r=c_{bab}$ with $b$
the other transverse index. The rates on $c_{3a3},r$
are both $-\sigma$. In the $s_a$ equation the
coefficient of $c_{3a3}$ is $4\sigma-2$ and that
of $s_a$ is $-3\sigma$ by \eqref{e:reaction}.
Thus the diagonal on $l$ is $1-4\sigma$, and that
on $(s_a+c_{3a3})/\sqrt2$ is $-1$. The coupling from
$r$ is triangular. The remaining bracket $c_{123}$
has negative rate. The extra slots only decrease
these bounds. Choosing inner products on the three
speed spaces, their compressed reactions therefore
have upper quadratic form bound $1/10$ in the
original units. The equivalence constants are allowed
to depend on $u$.

Here is the resulting energy estimate. Use $j\ge6$,
a sufficiently large absolute $p$ and coefficients
sufficiently close to their limiting ones through
$j+p+4$ derivatives, including one time derivative
when used in a weight. Only the low order version
of \eqref{e:fast-axis}, through $p+3$, is needed.
For $0\le b\le1/4$ let $\|\cdot\|_b$ denote a
supremum with weight $e^{bt}$ from the reset base
up to any finite time. Then
\begin{equation}\label{e:fast-compact}
 \begin{aligned}
 \|\mathcal N_j(Z)\|_b\le C\big(&
       \mathcal N_j(Z(0))+\|\mathcal N_{j-1}(Z)\|_b+
                     \|\mathcal N_j(F)\|_b\\
       &+\|a(t)\|Z(t)\|_{H^{j+p+4}}\|_b\big),
 \end{aligned}
\end{equation}
where $0\le a(t)\le a_* e^{-H_0t/5}$ with $a_*$
arbitrarily small on a sufficiently late base.
In the last term the inner norm is spatial.

To prove this, first commute $\partial_w^a$ for
$p\le a\le p+2$ and take the full $H^j$ energy.
The rate at the constant solution is bounded above by
\[
             \|\cL_K\|+h_\infty-a H_0 ,
\]
since the transverse slots give at least $aH_0$,
the additional slots have nonpositive contribution
and the volume term is $h_\infty$. The side terms have
the favourable sign. At the limiting constant horizontal
rotation one diagonalizes the transverse expansion by
a constant change of axes, or uses the full squared
tensor norm. The small coefficient errors are absorbed
apart from an arbitrarily small multiple of
$\mathcal N_j(Z)$ in the norm inequality and the
last error in \eqref{e:fast-compact}. Indeed the only
derivative which can cost an extra order arises when
a transverse derivative hits $A^3$ and the derivative
$\partial_z$ on $Z$ is left over. If all of the extra
$j$ derivatives hit $Z$, use \eqref{e:fast-axis}.
Otherwise the total number of $z$ derivatives is
at most $j$ and the full term is controlled by the
equivalent norm after \eqref{e:fast-norm}.

For $a<p$ restrict the commuted equation to $w=0$.
Its transverse principal terms use the trace at order
$a+1$, with no extra $z$ derivative, and the commutators
obey the same error bounds. The trace inequality for
an extra $z$ derivative here is included in the four
spare orders in \eqref{e:fast-compact}. In the longitudinal
principal matrix choose a smooth orthogonal change to
its three speed spaces. This is possible since
$P^z$ is close to the third unit vector. The three
scalar speeds are $Y^z$ and $Y^z\pm|P^z|$ with
derivatives close to $-\kappa$. Use the chosen inner
products on those spaces. At order $j$ in $z$ the
diagonal estimates have rate at most
\[
               -(j-1/2)\kappa-aH_0+1/10+o(1)
\]
by integration by parts. Here $o(1)$ tends to zero
on resetting the base. Derivatives of the rotation
of the speed spaces give only such errors.

For two different speeds $v_i,v_l$ the off-diagonal
contribution to the derivative of the squared energy
is a sum of terms
$\int (\partial_z^j U_i)^t C_{il}\partial_z^j U_l$
with $U$ the rotated trace. Subtract from that energy
the corresponding terms
\[
       \int(\partial_z^{j-1} U_i)^t
               \frac{C_{il}}{v_i-v_l}\partial_z^j U_l .
\]
In the time derivative the two transport terms give
exactly the required cancellation. All remaining
interior products are bounded by an arbitrarily small
multiple of the top squares plus a constant times
the lower order squares and the squared sources.
At the ends absorb the top trace by strict outflow
and bound the squared trace of order $j-1$ by
$\epsilon\|U\|_{H^j}^2+C_\epsilon\|U\|_{H^{j-1}}^2$.
The added energy has this latter bound as well.
Thus after integration with the squared time weight
one obtains the desired bound from the next transverse
order. Descending from $p-1$ to zero and absorbing
the small multiples of the full norm proves
\eqref{e:fast-compact}.

\subsection{A bound independent of the number of growing polynomials}

Fix a large absolute $C_0$. Ordinary full energies
in \eqref{e:fast-linear} have growth rate at most
$C_0 H_0/2$ in any of the fixed orders used here,
on starting late enough. In fact $\|L\|$ on the
original array and the volume cost are $O(H_0)$,
and the action on the derivative slots and on any
additional word slots has nonpositive upper bound.
Choose a fixed integer $L_0$ so large that
\[
                  (p+5)(C_0+1)/L_0<1/20 .
\]
In addition to the low norm use
\[
               \mathcal H_j(Z)=\sup_{t\ge0}
                  e^{-C_0H_0t}\|Z(t)\|_{H^{j+L_0}} .
\]
By interpolation, the last error in
\eqref{e:fast-compact} is at most
$C a_*(\|\mathcal N_j(Z)\|_b+\mathcal H_j(Z))$.

We first upgrade the regularity of a single tube to
within an absolute number of the initial orders.
The ordinary optical words of $W-\mathcal K$ through
$s-4$ have full $L^2$ growth bounded by
$C_s e^{C_0 H_0t}$ on the cylinder. Indeed in commuting
the equations, the highest order linear part is the
one in \eqref{e:low-words}, with the principal part
retained. Products beyond it cost a small multiple
of the full norm by the low order smallness and the
product estimate. Here one can use the ordinary
interpolation inequalities in optical words, as
in the proof of Lemma~\ref{l:centre-orders}. To see
the uniformity in the chart, first use the Fermi
radial ball. The radial equation gives
$\|P-I\|_{H^l}\le C_l\|W-\mathcal K\|_{H^l}$
at bounded small low norms, by differentiation along
rays. Thus conversion between words and coordinate
derivatives at order $l$ costs only $l-1$ derivatives
on $P$, and induction with the product inequality
gives the norm equivalence. In particular one may
take the full growth estimate on this larger ball
and restrict the word integrals to the rotated chart.

Now take $j=6$ in \eqref{e:fast-compact} and apply
it to the array $Z_i$ of optical words of length $i$,
for increasing $i$. In these estimates the rotated
chart coefficients are needed only through fixed low
orders. At orders $i>0$ the extra old slots give just
the indicated subtraction of $G$ in the limiting
reaction. All remaining products are small multiples
of $\mathcal N_6(Z_i)$ or use words of lengths
at most $i-1$. This follows by commuting in the Fermi
frame before evaluation on the cylinder. Further,
\[
                 \mathcal N_5(Z_i)\le C\mathcal N_6(Z_{i-1})
\]
by writing the new letter in the radial chart. Start
with the assumed low order decay. For the interpolation
error use the full growth estimate, reserving $6+L_0$
derivatives beyond $i$ and this many low derivatives
in the radial coefficients. Indeed coordinate derivatives
of $Z_i$ up to this fixed order use only the coefficients
and the optical words through $i+6+L_0$. Thus with
some fixed $b>0$ below the given decay rate we get
exponential decay at each order, on first using finite
intervals. The loss of orders is absolute.

This gives the same decay in ordinary Sobolev norms
in the Fermi radial chart. In this chart $O$ solves
its transport equation with velocity $-Y$. It too
converges exponentially to a constant through these
orders with a fixed further loss. For example, along
a path traced back from a fixed radial point the
differential of the backward characteristic from $t$
to $l$ is $O(e^{-0.9(t-l)})$, by
\eqref{e:cone-frame}. Its higher derivatives obey
the same bound by induction. The rotation equation
has, at its limit, a stable tilt and a constant
horizontal rotation, so its forward variational
matrices are bounded by variation of constants with
integrable error. Differentiating along these paths
gives exponential decay of the spatial derivatives,
since each forcing by a derivative of $k$ has
exponential decay and a derivative of the path.
One can use embedding first and lose two orders.
The change to the rotated radial chart is now an
ordinary spatial flow with uniformly bounded derivatives
and inverse. The same estimates hold for $Q$ there and
for its time derivative by the equations. This justifies
the higher coefficient assumptions in
\eqref{e:fast-compact} to within a fixed loss.

We next record the two-sided estimate needed to take
differences of centres. For the system with no word
slots choose $0<b<1/4$ so that none of the numbers
\begin{equation}\label{e:fast-rates}
    \lambda-i\kappa-j_1G_1-j_2G_2,\qquad
      i,j_1,j_2\in\NN_0,\quad \lambda\in\operatorname{spec}L ,
\end{equation}
equals $-b$, writing $G_a=G_{aa}$. We can take $b$
arbitrarily small and fix a neighbourhood with the
same separation. The extra transport rates may be
included. For solutions tending to a constant
$\iota A$ in the velocity slots use
\[
     \mathcal B_j(Z,A)=
       |A|+\|\mathcal N_j(Z-\iota A)\|_b+\mathcal H_j(Z).
\]
Here $\mathcal B_j(Z,A)$ is a norm used only in this
proof. With a finite left side one has
\begin{equation}\label{e:fast-two-ends}
 \mathcal B_j(Z,A)\le C\big(
 \|Z(0)\|_{H^{j+L_0}}+\|\mathcal N_j(F)\|_b+\mathcal H_j(F)\big).
\end{equation}
The base can be reset arbitrarily late.

We prove this assertion to account for the possible
large number of nonnegative rates in \eqref{e:fast-rates}.
The full energy gives the $\mathcal H_j$ bound by the
right side. Suppose \eqref{e:fast-two-ends} fails on
successively later bases. Normalize the left side
to one and take a sequence with right side tending
to zero. On each fixed interval the fields tend to zero
in the full norm by the energy estimate. Hence $A$
tends to zero by the weighted bound, taking the interval
arbitrarily long. By \eqref{e:fast-compact} applied to
$Z-\iota A$ the weighted norm of order $j-1$ must stay
bounded below at times tending to infinity. Translate
to these times and multiply by the constant weight
at the new origin. Compactness on finite time intervals
gives a nonzero entire solution at the constant coefficients
with $\mathcal N_j$ bounded after multiplication by
$e^{bt}$. Indeed the equations bound the time derivative
in $\mathcal N_{j-1}$, using its equivalent spatial
norm, and the embedding to that norm is compact.
We use subsequences of the parameters and limiting
rotations, within the stated separation.

For the constant equation the higher transverse
energies decay at a rate greater than one. Integration
from the distant past makes all those derivatives
zero. At the highest remaining transverse order the
trace therefore solves the constant one dimensional
equation, with the corresponding shift of reaction.
We explain why it too must vanish. Its solution operator
$T(t)$ on $H^j_z$ preserves the polynomials of degree
at most $m$ for every $m$. The energy proof on the
segment with a time weight of rate $1$ gives
\[
 \|T(t)h\|_{H^j}\le C e^{-t}\|h\|_{H^j}
                              +C_t\|h\|_{H^{j-1}} .
\]
For this bound use the ordinary finite time estimate
in $H^{j-1}$ for the lower order term. Fix $t$ large
and then $m$ large. On the $H^j$ orthogonal complement
of these polynomials $\|h\|_{H^{j-1}}/\|h\|_{H^j}$
is uniformly small by compactness and polynomial
density. Thus the induced operator on the quotient has
norm strictly less than $e^{-bt}$. Iterating from the
past puts the solution in the polynomial space.
There the rates are exactly among \eqref{e:fast-rates}
by triangularity in degree. No such solution is
bounded with the indicated weight in both directions.
Descend through the transverse orders to obtain the
contradiction. This proves \eqref{e:fast-two-ends}.

\subsection{From motion of the centre to ordinary derivatives}

We give the details of this step because a loss of a fixed
number of orders \emph{at each differentiation} would
change the conclusion. From now on decrease $b$ if needed,
with the separation in \eqref{e:fast-rates}. Take the
exponential rates obtained so far strictly greater than $b$.

For a first difference use the rotation $Q$ of the first
centre as prescribed rotation for both. Write $I_{t,x}[Q]$
for the map to labels, $R_x=W(t,I_{t,x}[Q])$. We have
the bounds just proved for both $R_x,R_{x'}$ on the same
cylinder, using the larger Fermi balls. Subtract their
equations, keeping the principal matrices of $x$. Use
$j=s-C_1$ where $C_1$ exceeds the fixed losses so far
by $2L_0+2p+30$. In the resulting equation for
$\Delta R$ take $L=\cL_{K(x)}$. The extra terms are
\[
       \Delta A^a\,\partial_a R_{x'},\qquad
       \cQ(\Delta R,R_{x'}-\mathcal K(x')),\qquad
       \cQ(R_x-\mathcal K(x),\Delta R)
\]
with the appropriate order of the factors, and a term
linear in $\Delta R$ with coefficient $O(|K(x')-K(x)|)$
annihilating pure velocities. These statements follow
by bilinearity and the vanishing of the reaction on all
pure velocities. The bound for the first term uses the
radial equation with the same $Q$ on both sides. Thus
the two source norms in \eqref{e:fast-two-ends} together
are an arbitrarily small multiple of
$\mathcal B_j(\Delta R,\Delta K)$, by restriction to
a small parameter patch and a late base. The small
decaying factors here have a rate greater than $b$.
This norm is finite before dividing by the distance
between centres. The initial difference is Lipschitz
by the finite time regularity, so
\begin{equation}\label{e:fast-lip}
        \mathcal B_j(\Delta R,\Delta K)\le C |x'-x|.
\end{equation}

At a density point take secants in each coordinate
direction. For each finite $t$ the derivative at fixed
$Q$ exists by the spatial flow equation. The divided
differences of $K$ have unique limits, since the
derivative of $R$ differs from any subsequential limit
by $O(e^{-bt})$ at every $t$. We use the same reasoning
below, taking weak limits for the top Sobolev bounds.
In particular the first variation of $Y$ in these
charts is uniformly bounded in $C^{j-3}$, vanishing at
$y=0$.

Write $F(l,t,y)$ for the position at time $l\le t$
on the trajectory of $-Y$ ending at $y$ at time $t$.
We have
\[
        I_{t,x}[Q](y)=I_{0,x}[Q](F(0,t,y)),\qquad
        I_{0,x}[Q](0)=x .
\]
The backward flow has norm $O(e^{-0.9(t-l)})$ in
$C^{j-5}$. The derivative in the centre has norm at
most $C(1+t-l)e^{-0.9(t-l)}$ there. Indeed in its
variation of constants the source vanishes at zero,
and its composition with $F$ has this exponential
bound without the polynomial. For positive orders
of the spatial derivatives one uses the same backward
differential bound and the product rule. Consequently
\begin{equation}\label{e:fast-motion}
       \partial_x I_{t,x}[Q]=I+O(e^{-0.8t})
\end{equation}
through these orders. This matrix is needed only for
large $t$. Thus the ordinary first derivatives of $W$
pulled back to the chart converge exponentially to
constant pure velocities. Also the ordinary first
derivatives of $D$ there decay exponentially, by
differentiating
\[
          D_i^\mu(t,I_{t,x}[Q])=
                       P_i^a\partial_a I_{t,x}^\mu[Q].
\]
This proves the first order bounds with many orders
left on the cylinder.

For subsequent differences we use the actual rotated
chart at each centre. We verify that $Q$, including its
time derivative, is Lipschitz in the centre in
$C^{j-12}$, uniformly in time. First compare $O$ in the
two charts with the same prescribed rotation. The
transport equation there is
\[
          (\partial_t-Y\cdot\partial_y)O=\Omega O .
\]
By \eqref{e:fast-lip} the velocity difference converges
to $\Delta K$ with exponentially decaying error times
$|x'-x|$, and $\Delta Y=O(|x'-x|)$. For this comparison
alone rotate the Fermi components of the second solution
by a constant rotation of size $O(|x'-x|)$ aligning
the two limiting third eigenvectors. This is possible
by the gap and \eqref{e:fast-lip}. The difference of
the limiting velocity matrices now has zero mixed
entries. In the rotation equation its contribution
at the first rotation is therefore
$O(|x'-x|e^{-bt})$, since the third axis there tends
to the limiting eigenvector. The term
$\Delta Y\cdot\partial_y O$ has the same bound.
The linear part on the difference of rotations has
bounded forward propagators. In local coordinates for
the third axis and horizontal rotation, the tilt
block is strictly stable, the horizontal block has
zero limit, and coupling from the horizontal variable
to the tilt vanishes. In fact the third axis evolves
independently by the normalized vector equation.
All departures from the limiting coefficients are
integrable uniformly along the trajectories, also
for the interpolation of the two rotations in these
coordinates. Integrating from the base gives the asserted
Lipschitz bound for $O$. Positive spatial derivatives
follow by differentiation along the backward flow, or
by the additional strictly stable slots in the transport
equation. The bounds in this argument hold through
$j-7$ derivatives.

In the chart with prescribed rotation the change to
the actual rotated chart of the second solution is
obtained by the spatial flow of $O P$ there. Its
difference from identity and that of its time
derivative are $O(|x'-x|)$ by the bounds for $O,P,Y$
and the evolution equations, on a slightly smaller
domain. Here for the first solution the change is
exactly identity. This proves the claimed Lipschitz
bound for $Q$, and hence also for the coefficients
$P,Y$ in the two actual charts. It proves
\eqref{e:fast-motion} for the actual charts at the
reserved orders since the extra displacement is
multiplied by the spatial differential of $I_{t,x}[Q]$.
The actual chart depends smoothly on the centre at
every finite time, with the original rotation started
on a common regular patch. We henceforth use one fixed
smaller cylinder.

For multi-indices of length $i$ let $Z_i,T_i$ now
denote respectively the ordinary label derivatives
of $W,D$ evaluated in the actual charts. For $i\ge2$
use
\[
       j_i=s-C_2-i,\qquad C_2=C_1+2L_0+2p+50,
\]
stopping at $j_i=8$. We prove finiteness with uniform
bounds in $\mathcal B_{j_i}$, the limit being a pure
velocity in $Z_i$ and zero in $T_i$. We also prove
the Lipschitz bound in this norm for the preceding
order $i-1$. Order one is available from the preceding
argument, also with the required reserves on the
cylinder.

At order $n=i-1$ commute the original equations with
ordinary derivatives before pulling back. The principal
part is \eqref{e:fast-linear}, with transport for $T_n$.
The reaction on $Z_n$ is $\cL_K$ up to a coefficient
decaying exponentially to zero. On $T_n$ it is $-G$
with such an error and a source linear in $Z_n$ with
coefficient $D$. The other products, omitting constant
contractions and numerical factors, are
\begin{align*}
 Z_a Z_{n-a},\quad T_a Z_{n+1-a}
     &\quad\text{in the first equation},\\
 Z_a T_{n-a}
     &\quad\text{in the second}.
\end{align*}
In the first type and the last type $1\le a<n$,
and in the middle type $1\le a\le n$. In the first
type the reaction vanishes on two pure velocities.

Subtract at two centres and apply
\eqref{e:fast-two-ends} at $j_i$. We spell out the
bounds for these products. A subtracted principal
coefficient costs $C|x'-x|$ times a spatial derivative
of the undifferenced array. This derivative annihilates
the limit, and $j_{i-1}=j_i+1$ supplies both norms.
The differences of lower orders through $n-1$ are
already bounded by $C|x'-x|$ with the same reserve.
Their decaying parts thus cost $C|x'-x|e^{-bt}$ in
$\mathcal N_{j_i}$. A nondecaying part is multiplied
by a factor with zero limit, or is annihilated by the
reaction on pure velocities. In the high norm use
the product bound with one factor in $H^{j_i+L_0}$
and the others in the bounded low norm. Thus the
weight in $\mathcal H_{j_i}$ is used just once.
The same bounds apply to the coefficient differences
from the undifferentiated fields.

The remaining top differences have arbitrarily small
coefficients, except for the input of $\Delta T_n$
into the first equation with coefficient $Z_1$.
In detail $T_1$ and $D$ are small even at the high
orders needed here, and the velocity difference from
the first limiting matrix is small after restriction,
with any nondecaying velocity coefficient annihilating
pure velocities in the reaction. The estimate of the
$Z_1$ input uses the zero limit of $T_n$. Weight the
second equation by a sufficiently large constant
before imposing smallness on the input in the reverse
direction. This includes $n=1$, where the middle
product is just $T_1 Z_1$. The norms are finite by
the previous step and the initial differences have
the stated Lipschitz bound by finite time regularity.
Absorption proves the Lipschitz assertion.

At density points the secant argument now gives
the same bounds for the centre derivative of the
pulled back array of order $n$. This is exactly
the array of order $i$ contracted on the new slot
with the matrix in \eqref{e:fast-motion} for the actual
chart. Its inverse differs from identity by an
exponentially small term at all the needed orders
for large $t$. This proves the induction. In particular
the loss at each stage is just one derivative. The
extra transverse derivatives in \eqref{e:fast-norm}
have been kept throughout.

\subsection{The rates of the first transverse terms}

All the preceding limits in the cylinder are independent
of the radial variable. First improve the rate for
$T_i$ by its transport equation. Along every label
evaluated in the cylinder the estimates hold back to
the base. The propagator of $-\cG(k)$ from $l$ to $t$
is bounded by $C e^{-\kappa(t-l)}$ there, since
$k-K$ is integrable. Induction gives
$C_i(1+t)^i e^{-\kappa t}$ for $T_i$, including $i=0$.
To improve the rate for $Z_i$, use the equation at
\emph{fixed radial variable}. Its additional term
$Y\cdot\partial_y Z_i$ is bounded by
$C e^{-\kappa t}|Z_{i+1}|$ since $\partial_y I_t$
is a bounded linear combination of the rows of $D$.
All differentiated spatial terms are likewise
$O((1+t)^{i+1}e^{-\kappa t})$. We can therefore
integrate the growing reaction from infinity exactly
as in Lemma~\ref{l:centre-orders}, with the negative
rates integrated from the base. At order zero double
the decay exponent until reaching $1/2$ and at higher
orders use the preceding ones. Equivalently one can
first obtain any exponent strictly below $0.9$,
allowing polynomial factors at the higher orders.
This gives \eqref{e:centre-orders} throughout the
cylinder, leaving one order for the spatial terms.

Finally the ordinary derivatives of $O$ have at most
polynomial growth by its along-label equation. The
tilt is strictly stable and the horizontal variation
is bounded with bounded input, so this follows by
induction on the differentiated products. The equation
$X_a'=-P_{ab}X_b$ in \eqref{e:transverse} now gives
a polynomial times $e^{-H_0t}$ through these orders
for the label coefficients of $X_a$. Here the least
eigenvalue of the symmetric part of $P$ tends
exponentially to $H_0$. Thus $X_a(W,O)$ satisfies
the same estimate with one order reserved. For
$(v,\alpha_\perp,r,\zeta,Z)$ use \eqref{e:plane-eq}
with $R=0$ in that equation. As in the proof of
Lemma~\ref{l:transverse} the derivative terms in
$v'$ use only transverse derivatives, and the
remaining terms have a first order factor. After
division of rates by $H_0$ the limiting transport
matrix is as close as desired to the triangular
one there with diagonal at most $-1$. A constant
weighted norm gives rate at most $-0.7H_0$ on
starting late. After ordinary differentiation the
same system applies with lower orders multiplied by
polynomially bounded coefficients. Integrating on
labels from the base gives the asserted rate $-H_0/3$
through the reserved orders. This completes the proof
of Theorem~\ref{t:fast-centre}, increasing $d_0$ by
an absolute constant for the last embeddings and
spatial derivatives.
\section{Observing the last growing polynomial}\label{s:last-polynomial}

Write $2u=n+\delta$ with $n$ a nonnegative integer
and $0<\delta<1$. The magnetically growing constant
mode of a Kasner solution has rate $2u$ in the area
time. A wave of frequency $L$ can travel a time
$\log L$ in this clock before exciting the mode.
Thus the coefficient of growth at infinity contains
a small factor $L^{-2u}$. The highest degree growing
polynomial of Section~\ref{s:exit-models} has rate
only $\delta$. We will read its coefficient using a
fixed number of derivatives, even as the degree tends
to infinity.

There are two operations in the construction. We
undo the transformations \eqref{e:gowdy} on a segment,
then observe a single growing mode of a system with
velocity between $-1$ and zero. Inverting an individual
transformation requires a spatial integration. At
high frequency the principal part just interchanges
two components.

\subsection{A scalar condition on a segment}

Use the four Gowdy equations of Section~\ref{s:reductions}
in the coordinates $(\tau,z)$ with $z=e^\tau(\xi-\xi_c)$.
Write $U=(V,W,X,Y)$ for their unknowns in this section,
using $X$ also for the third spatial vector field when
reading the physical data. The equations are
\begin{equation}\label{e:last-system}
  \begin{gathered}
       U_\tau=(M-z I)U_z+f(U),\qquad
 M U=(X,Y,V,W),\\
 f(U)=(W^2-Y^2,-VW+XY,-X,(V-1)Y-XW).
  \end{gathered}
\end{equation}
For $V=-\delta$ the growing component at constant
order is $W$. We work on a compact subinterval of
$0<\delta<1$, shrinking it at will. Spatial intervals
can have any fixed radii between two and four.
The ends are strictly outgoing.

\begin{lemma}\label{l:last-graph}
In a neighbourhood of $(-\delta,0,0,0)$ in
$H^r_z$, $r=6$, there is a smooth real function
$\Phi$ with derivative one on the constant $W$
vector. Its zero set consists locally of data
remaining close for all future time and converging
exponentially to nearby constant velocities. At the
constant solution its derivative is
\begin{equation}\label{e:last-row}
  \ell_\delta U=c_\delta\int_{-1}^1
                  (1-z^2)^{\delta-1/2}(W+zY)\,\dd z,\qquad
      c_\delta^{-1}=\int_{-1}^1(1-z^2)^{\delta-1/2}\,\dd z .
\end{equation}
The description holds also on a small spacelike graph
$\tau=h(z)$ by reading $\Phi$ at $\tau=1$, with a
smaller interval there. Denote the resulting function
by $\Phi_h$.

Suppose a trajectory from the graph has an error $F$
in \eqref{e:last-system} and converges exponentially
to such a constant. Then $|\Phi_h|$ is bounded by
$C\sup e^{a\tau}\|F\|_{H^r_z}$, with $a>0$ sufficiently
small. This bound differentiates in parameters, using
the product rule, provided the trajectory and graph
are in bounded sets of the indicated regularity.
At order $m$ in parameters one may use mixed orders
through $m+r+4$ for the graph, solution and error.
Each differentiated term of the bound contains at
least one error factor.
\end{lemma}

\begin{proof}
The linearization at a fixed reference constant
preserves the polynomials of degree less than $r$.
On the quotient the $L^2$ norm of $\partial_z^r U$
is an equivalent norm, and gives rate at most
$\delta+1/2-r$ by integration by parts. Within the
polynomials the diagonal entries at degree $i$ are
$-i,\delta-i,-1-i,-1-\delta-i$. This gives an
exponential splitting into the two constant vectors
in $V,W$ and a stable space. Indeed project by any
bounded projection onto the polynomials. The time
one map is upper triangular with exponentially
decaying quotient block. Summing the inputs from
the quotient to the two nondecaying components from
the future gives the stable complement. The splitting
is invariant under all times by the characterization
by decay. The row \eqref{e:last-row} follows also by
direct integration of the linear equations. The flux
at the endpoints contains $(1-z^2)^{\delta+1/2}$,
and $\ell_\delta U$ has derivative $\delta\ell_\delta U$.

For clarity use this fixed splitting and prescribe
the initial centre and stable projections. Write the
solution as a limiting constant plus a deviation in
the norm $\sup e^{a\tau}\|\cdot\|_{H^r_z}$ with $a$
below the spectral gaps. Integrate the stable projection
of the nonlinear terms and of $F$ from the initial
time, the growing projection from infinity and the
centre from the prescribed value. Use the latter
integral to infinity to give the new limiting constant.
In the nonlinear terms after the reference linearization
every product has a deviation factor, since all nearby
constant velocities are equilibria. Thus this map is
a contraction on a small ball, also with the limiting
constant in the norm. It depends smoothly on data and
source by the product bound and inversion of identity
minus its differential. Subtract the resulting initial
growing projection for $F=0$ from the given one to
obtain $\Phi$, using the constant $W$ vector for the
coordinate. At any nearby constant the tangent space
is the decaying and centre space there by the same
integrals, proving \eqref{e:last-row} throughout the
arc. The construction estimates the change with $F$
by integration of its first differential along a
segment in the source space. This gives the asserted
differentiated bounds.

On the finite part from the graph to $\tau=1$ use
the characteristics of the two scalar speeds $z\pm1$.
They remain in the given domain when traced backwards.
For example the initial coordinate $z_0$ of a
characteristic of speed $z-\sigma$ satisfies
\[
     (z_0-\sigma)e^{-h(z_0)}
                  =(z-\sigma)e^{-\tau},\qquad \sigma=\pm1 .
\]
This gives the finite time assertion by ordinary
differentiation of the integral equations. More
explicitly, one spatial or parameter differentiation
uses at most one derivative on the data, graph and
coefficients. An endpoint term from the lower limit
of an integral is evaluated on the graph, with one
fewer differentiation on the integrand. Induction and
the integral inequality on a bounded interval give
the stated orders, using embedding if needed. The
difference from the unforced evolution has a source
factor by subtraction. This proves the lemma.
\end{proof}

We record a consequence of the proof. For a small
unforced solution on the zero set tending to
$(-\delta_f,0,0,0)$, let $l_t=D\Phi(U(t))$ on flat
slices. With $\mathcal E(t,s)$ the linearized evolution,
\begin{equation}\label{e:last-dual}
       l_s=e^{-\int_s^t a_1}\,l_t\,\mathcal E(t,s),
       \qquad
       a_1(t)=l_t D f(U(t))e_W
                          =\delta_f+O(\epsilon e^{-a t}).
\end{equation}
Here $e_W$ is the constant unit $W$ vector and
$\epsilon$ bounds the initial distance from the
constant. Indeed the two rows have the same kernel
by invariance and codimension one, first over short
times. Evaluate on $e_W$ over an infinitesimal
interval using $l_t e_W=1$. The rate follows from
the smooth graph and exponential convergence. These
arguments can first be made on a dense set with one
further derivative. The identity holds on $H^r$ by
continuity.

\subsection{The two ends of the observation interval}

The derivative on oscillatory data has order
$-\delta_f-1/2$ even at nonconstant profiles on the
zero set. We need the estimate also when the direction
of an incident wave varies.

\begin{lemma}\label{l:last-ends}
Take the differential of $\Phi_h$ at small data on
its zero set. Vary the values of $U$ on the initial
graph by $A(z,\omega)e^{iL\phi(z,\omega)}$, keeping
the graph fixed. Here $\omega$ ranges over a fixed
parameter domain, $|\phi_z|\ge b>0$ and $L\ge1$.
With $\beta_f=\delta_f+1/2$ the response has the form
\begin{equation}\label{e:last-ends}
   L^{-\beta_f}\sum_{\sigma=\pm1}
             e^{iL\phi(\sigma,\omega)} H_\sigma(L,\omega).
\end{equation}
The coefficients are bounded with any prescribed
finite number of $\omega$ derivatives, given sufficiently
many bounded derivatives of $A,\phi,h$ and the initial
background. The bounds are linear in the amplitude
norm and polynomial in $1+b^{-1}$ and the phase norms.
The background and $L$ are independent of $\omega$.

For bounded families with $b$ bounded below, as $L\to\infty$
and the graph and profile tend to the flat slice and
constant state, the coefficients differ by $o(1)$ from
\begin{equation}\label{e:last-principal}
 e^{\delta_f} c_{\delta_f}2^{\beta_f-1}
 \Gamma(\beta_f)\,
 e^{-i\sigma\operatorname{sgn}(\phi_z(\sigma))\pi\beta_f/2}
 |\phi_z(\sigma)|^{-\beta_f}
                     (A_W+\sigma A_Y)(\sigma,\omega).
\end{equation}
It suffices that the profiles converge in the finite
norms used in the estimates.
\end{lemma}

\begin{proof}
All the high background norms needed on the half
line follow from the same splitting as in
Lemma~\ref{l:last-graph}. In fact at higher orders the
integral solution lies in the lower order graph by
uniqueness. To compare graphs one can use the same
centre and growing projections defined on the lower
space, since the restrictions have just the same
stable and nondecaying spaces. Take the neighbourhood
small in these fixed higher norms. The limiting
velocity and the deviation have bounded norms there,
the latter with exponential decay.

We give the high frequency argument to avoid any
regularity assumption on an integral kernel for
$\Phi_h$. Let $\Pi_\sigma=(I+\sigma M)/2$ and denote
the linear reaction by $B=Df(U)$. At every constant
velocity the compression $\Pi_\sigma B\Pi_\sigma$
is $-\Pi_\sigma/2$. Indeed the sums of the two
diagonal entries in each travelling pair are $-1$.
Use the phases
\[
      \phi_\sigma(\tau,z)=
        \phi(g_\sigma((z-\sigma)e^{-\tau}),\omega),
        \quad g_\sigma=\big[z\mapsto(z-\sigma)e^{-h(z)}\big]^{-1}.
\]
The domains of these inverses include the required
backward characteristics. Factor out
$e^{iL\phi_\sigma}$ and use amplitudes
$\sum_{j=0}^P L^{-j} A_{\sigma j}$. With
$\mathcal T=\partial_\tau-(M-zI)\partial_z-B$ the
equations are
\[
 \begin{split}
    \Pi_\sigma\mathcal T A_{\sigma j}&=0,\\
    i(\sigma I-M)\partial_z\phi_\sigma\,
                \Pi_{-\sigma} A_{\sigma,j+1}
                &=-\Pi_{-\sigma}\mathcal T A_{\sigma j}.
 \end{split}
\]
The complementary part is zero at order zero.
Give the projected equation the projected data
at order zero and, successively, subtract the known
complementary part of the other phase on the initial
graph. This matches the sum of the amplitudes there.

For boundedly many derivatives in $z,\tau,\omega$
we have
\[
            |A_{\sigma j}|\le C_j e^{(j-1/2)\tau}
\]
also after differentiation. The inverse of the
phase derivative costs $C e^\tau$ with the same
exponent on its derivatives. For transport use
the compression above plus an integrable error, with
the other block already known. The backward spatial
differential is $e^{s-\tau}$ from time $\tau$ to a
flat slice $s$, and meeting the initial graph has
bounded derivatives by its slope. Thus for $j>0$
the shifted integral costs at most a constant times
$\int^ \tau e^{-j(\tau-s)}\dd s$. Time derivatives
use the equation itself. All inverse powers and
differentiations are finite algebraic operations in
the phase estimates, proving the stated polynomial
dependence.

Stop at $\tau_*=\log(L/R)$ for a fixed $R\ge1$.
For bounded $L$ one can simply use the differential
at finite norms. At the stopping time apply
\eqref{e:last-dual} from time one. For the error use
the same identity on the Duhamel integral of the
residual, and ordinary propagation below time one.
Split the residual into its two phases. After removing
$e^{iL\phi(\sigma,\omega)}$, each parameter derivative
of an exponential costs at most $C L e^{-\tau}$
since $g_\sigma(0)=\sigma$. Thus for $k$ parameter
derivatives the integrated error after multiplication
by $L^{\beta_f}$ is bounded by
\[
  C\int_{\min h}^{\tau_*}
            (L e^{-\tau})^{\beta_f+r+k-P}\,\dd\tau
                  \le C' R^{\beta_f+r+k-P}
\]
with $P>r+k+3$, increasing $P$ for a finite derivative
reserve on the graph. This follows directly from
$L^{-P}\mathcal T A_{\sigma P}$ and
$e^{-\int_1^\tau a_1}\le C e^{-\delta_f\tau}$.
The part on the initial finite region obeys the same
bound with the reserve, by characteristic integration.
At the stopping time all remaining phases after removal
have bounded derivatives for fixed $R$. Taking $R$
fixed proves the symbol bounds.

To identify the limit one may stop at any fixed large
$R$ in the \emph{same} decomposition. Indeed at two
stopping times the difference of the propagated
approximation on each phase is exactly the integrated
residual on that phase. Compare at fixed $R$ with the
calculation for the limiting constant $-\delta_f$ on
the flat graph, keeping $A,\phi$ fixed. The normalized
amplitudes $e^{(1/2-j)\tau} A_{\sigma j}$ differ by
$o(1)$ throughout. For $j=0$ this follows from the
integrable small difference of the compressions and
the explicit characteristics, and for $j>0$ from
the shifted integral just used. The rephased
exponentials at the stopping time differ by $o(1)$
through the required $z$ orders, since
$g_\sigma(v)=\sigma+(1+o(1))v$ and
$L e^{-\tau_*}=R$. The rows there converge by
\eqref{e:last-dual}. Letting $R$ tend to infinity
removes the integrated error for both calculations.
At the constant solution the exact answer is
$e^{\delta_f}\ell_{\delta_f}$ applied to the input.
The two endpoint integrals have leading terms
\eqref{e:last-principal}, by changing to phase
distance and using the Fourier integral of
$x^{\beta_f-1}$ on the positive half line. For
example regularize with $e^{-\epsilon x}$, integrate
the gamma integral and remove the cutoff away from
zero by integrations by parts. To identify each end
separately, use a smooth partition of the input near
the ends and in the interior. An input vanishing near
$\sigma$ gives zero in the limit for that phase,
since its transported coefficients at fixed $R$
then vanish for large $L$. This proves the formula.
\end{proof}

\subsection{Constructing the reading from physical data}

Return to Theorem~\ref{t:fast-centre}. We specify a real
scalar $\Psi(T,x)$ depending only on the Fermi fields
on a segment at time $T$, with one spatial derivative
allowed. We use an oriented eigenframe of $k$ near
the final axes with a continuous choice of signs.
Use the actual brackets in that frame. Write the
fields of \eqref{e:areas} along the flow of its
third row $X$, with parameter $l=0$ at $x$. We use a
fixed smooth nonnegative weight $\chi$ of integral
one supported in $|l|<1/4$ for several choices of
constants of integration.

Solve on this line
\[
 \rho_l=d\rho,\quad y_l=\rho,\quad \xi_l=c\rho,\qquad
               \int\chi\log\rho\,\dd l=0.
\]
Choose the additive constants in $y,\xi$ by zero
weighted averages. Put
\begin{equation}\label{e:last-graph}
 z=(\xi-\xi_c)/\rho,\qquad
 \frac1\pi\int_0^\pi y(l(\cos s))\,\dd s=y(0),
 \qquad h(z)=-\log\rho(l(z)).
\end{equation}
The middle equation determines $\xi_c$ by
\eqref{e:anchor}. In fact $z_l=\Delta=c-zd$, and
the derivative of the average with respect to $\xi_c$
is $\langle\Delta^{-1}\rangle$. This is precisely the
centred interval of Section~\ref{s:segment}, extended
here through $|z|\le4$ using $\Delta>0$. All the required
lengths are bounded by a fixed constant. The weighted
normalizations make the variations of the primitives
ordinary integrations against smooth weights.

Write
\[
    \Theta_t=-\mathsf P-\mathsf Q_t,\qquad
    \Theta_x=-\mathsf R-\mathsf Q_x,
    \qquad
    \begin{pmatrix}\Theta_t\\ \Theta_x\end{pmatrix}
     =\begin{pmatrix}c&-d\\-d&c\end{pmatrix}
                         \begin{pmatrix}\Theta_0\\\Theta_1\end{pmatrix}.
\]
Only the symmetric part of $\Theta_t$ will be needed
in the reading. For a unit two-vector $a$ close to
$(1,0)^t$ solve
\begin{equation}\label{e:last-project}
             a_l=(I-aa^t)\Theta_x a
\end{equation}
with weighted average of its angle zero. The solution
is unique near the constant for small perturbations,
since the derivative of the angle with respect to
its initial value is positive. In the oriented basis
with first vector $a$, take twice the top row of the
symmetric part of $\Theta_0$ for $(V,W)$, and similarly
of $\Theta_1$ for $(X,Y)$. This defines $U$ on
$\tau=h(z)$. Its constant limit is
$(1+2u,0,0,0)$.

Now make the following reduction $n$ times. First put
\begin{equation}\label{e:last-reduction}
             \widehat U=(1-V,-Y,-X,-W).
\end{equation}
On the graph solve
\begin{equation}\label{e:last-f}
 \frac{\dd g}{\dd z}
   =\widehat X g+\widehat Y+
     h'(z)\big((\widehat V-z\widehat X)g+
                                \widehat W-z\widehat Y\big),
                     \qquad \int\chi(l) g(z(l))\,\dd l=0 .
\end{equation}
Apply target inversion to $\widehat U$, with the
function $g$ in place of $f$ in \eqref{e:gowdy}.
Explicitly the matrix on each pair of components
$(\widehat V,\widehat W)$ and $(\widehat X,\widehat Y)$ is
\[
       \begin{pmatrix} c_g&s_g\\-s_g&c_g\end{pmatrix}.
\]
The result has limiting velocity one less than the input.
After these $n$ reductions apply \eqref{e:last-reduction}
once more, giving limiting velocity $-\delta$.
Define
\begin{equation}\label{e:last-segment-value}
                     \Psi(T,x)=\Phi_h(U_{\rm final}).
\end{equation}
All operations are defined in a neighbourhood of the
indicated segment. Its size can depend on $u$.

\begin{proposition}\label{p:last-small}
There is an absolute $d_1$ such that, through ordinary
orders $s-d_1$ at the centres of Theorem~\ref{t:fast-centre},
\begin{equation}\label{e:last-small}
                 |\partial_x^i\Psi(T,x)|\le C_s e^{-H_0T/6}.
\end{equation}
The differential of the reading through any fixed low
order uses only a fixed number of derivatives of the
physical data, independently of $n$.
\end{proposition}

\begin{proof}
We track the calculation through the future of the
segment. In the following estimates take any available
mixed orders in time, the centre and the segment,
reserving an absolute number of the orders of
Theorem~\ref{t:fast-centre}. We explain why only this
one reserve is needed. We can use errors
$O(e^{-H_0t/4})$ in the physical equations. In fact
the eigenframe differs by a horizontal rotation and
a tilt of size $O(e^{-H_0t/3})$ from the frame of
that theorem. The tilt has the same bound with
derivatives by the gap between the third and the
other two eigenvalues. Horizontal rotations act by
the connection rule of Section~\ref{s:segment}.
Their ordinary derivatives have at most polynomial
growth by the frame estimates and the gap. Time
derivatives have the corresponding bounds by the
evolution, with one spatial derivative available per
time derivative. For the transverse terms this follows
also directly from \eqref{e:plane-eq}, the calculation
of the $v$ row in Lemma~\ref{l:transverse}, and
$X_a'=-P_{ab}X_b$ before the change of frame.
Consequently the errors in \eqref{e:area-wave} and
the transverse drift in $X'=-cX$ are within our
allowance. One can use for $J$ in $\mathsf Q_t=-J$
the horizontal spin of the chosen frame.

Compute the segment at each $t\ge T$ with the same
centre. The use of the whole cone in
Theorem~\ref{t:fast-centre} ensures that the parameter
derivatives in the spatial flow have bounded norms.
Indeed its generator and all its ordinary derivatives
are polynomial times $e^{-\kappa t}$, and its length
parameter is bounded. At fixed $z$ differentiation
in $t$ on the segment agrees with
$\partial_t+qX$ up to our error, where
$q=(d-zc)/\Delta$. This is the centring calculation
of \eqref{e:lax}--\eqref{e:segment-bound}. It continues
to $|z|\le4$ by the commutator of $\partial_t+qX$
with $\partial_z+\Delta^{-1}X$ on the product with
the $z$ interval. Equivalently vary the ODE
$\dd l/\dd z=\Delta^{-1}$ using the base velocity
at the zero of $I$. All denominators stay bounded
away from zero. This proof differentiates by the
same ODE, with bounded interval and coefficients.

Use $\rho$ at later times normalized to have at $l=0$
its original value at $T$ multiplied by
$\exp(-\int_T^t c(s,x)\dd s)$. On the moving interval
put $\tau=-\log\rho$. Then
\begin{equation}\label{e:last-clock}
 \tau_z=-d/\Delta,\qquad
      \tau_t=c-qd+O(e^{-H_0t/4})
             =(c^2-d^2)/\Delta+O(e^{-H_0t/4}).
\end{equation}
Indeed the logarithmic change of $\rho$ relative to
its central value was computed just before the end
of the proof of Proposition~\ref{p:segment}, with
$b_0=-c+qd$ there. The clock has positive speed
close to $\kappa$. Its derivatives and those of the
inverse change of time cost at most polynomials in
$t-T$ at bounded orders. Thus, writing
$E_0=\partial_\tau+z\partial_z$, $E_1=\partial_z$
in the new variables, the physical derivatives at a
label and along $X$ are represented by
\[
                cE_0-dE_1,\qquad -dE_0+cE_1
\]
up to the same errors with harmless polynomial factors.
Here and below all these differentiated statements
at centres refer to derivatives of the finite time
equations before restriction.

To verify the Gowdy equations let $\Theta$ be the
matrix form with values $\Theta_0,\Theta_1$ on
$E_0,E_1$. Write $S_i=\Sym\Theta_i$, $B_i=\Theta_i-S_i$.
By \eqref{e:area-wave} we have, to the stated accuracy,
\begin{equation}\label{e:last-current}
 \begin{split}
       \dd\Theta-\Theta\wedge\Theta&=0,\\
   E_0 S_0-[B_0,S_0]-E_1 S_1+[B_1,S_1]&=0 .
 \end{split}
\end{equation}
The first identity is the spin and spatial current
equations, using $[\partial_t,X]=-cX$ up to error.
In the second, after substitution in the velocity
equation, the coefficients of the two undifferentiated
currents cancel by $c'+Xd+d^2=d'+Xc+cd=0$ up to error.
The common coefficient left is $c^2-d^2$.

Continue $a$ by its projective equation in the
$\partial_\tau$ direction at fixed $z$. The spatial
equation then has an exponentially small error.
Indeed the derivative in time of the discrepancy
in the spatial equation equals the linearization of
the projective time equation on that discrepancy plus
the action of the first error of \eqref{e:last-current}.
This follows by commuting $\partial_\tau,\partial_z$
on the angle, or differentiating normalized linear
transport. Initially the discrepancy is zero by
\eqref{e:last-project}, since the tangent is
$\partial_z+h'\partial_\tau$. The time equation at
the limit has angle derivative $-(1+2u)$, as
$\Theta_0-z\Theta_1$ tends to the diagonal matrix
with entries $\pm(1+2u)/2$. The angle stays small
and converges exponentially to zero by integration.
The coefficients have these limits also for the
skew parts, by \eqref{e:centre-orders}, the equation
for $k'$ and the eigenvalue gaps. For spatial and
centre derivatives use the same stable diagonal
equation with differentiated lower terms. In
particular the errors after this integration are
bounded by
\[
                 C e^{-H_0T/5}e^{-a_2(\tau-\min h)}
\]
for a positive $a_2$, allowed to decrease below.
The fields themselves approach their limiting
constants with an exponential rate, including the
mixed derivatives, with the limiting derivatives
in the centre slots as in Theorem~\ref{t:fast-centre}.
Polynomial factors from \eqref{e:last-clock} against
a decaying factor are harmless.

Rotate by the matrix $L$ with first row $a^t$ and
use $L\Theta L^t+\dd L\,L^t$. Its lower left entry
is the projective discrepancy, up to sign. Thus
on $E_0,E_1$ the two matrices have the form
\[
        \begin{pmatrix}V/2&W\\0&-V/2\end{pmatrix},\qquad
        \begin{pmatrix}X/2&Y\\0&-X/2\end{pmatrix}
\]
up to the errors just obtained. Substitution in
\eqref{e:last-current}, using $[E_0,E_1]=-E_1$,
gives \eqref{e:last-system} up to errors of the same
type. We have used one additional derivative of the
projective discrepancy here.

It remains to check the order count through arbitrarily
many reductions. Transformation \eqref{e:last-reduction}
preserves the equations by direct substitution, with
a constant linear change on the four errors. The
hatted velocity at every inversion is strictly negative.
Continue $g$ in \eqref{e:last-f} by
\[
         g_\tau=(\widehat V-z\widehat X)g+
                                  \widehat W-z\widehat Y .
\]
The discrepancy $p=g_z-\widehat Xg-\widehat Y$
equals zero initially and satisfies
\[
     p_\tau=(\widehat V-z\widehat X)p
                                  -F_X g-F_Y ,
\]
where $F$ is the error on the right in the hatted
equations. The coefficient is strictly negative and
$g$ tends exponentially to zero. Thus $p$ is bounded
at the same orders as $F$ by the above error estimate,
with possibly reduced $a_2$. In differentiating the
target inversion the new error is a smooth linear
combination of $F$ and $p$, since the transformation
uses only the fields and $g$, and is exact when the
two equations for $g$ hold without errors. No derivative
of either error occurs. The differentiated integrations
are triangular in order and lossless. This proves the
asserted estimates for the final $U$, with $a_2>0$
for each finite $n$.

Apply Lemma~\ref{l:last-graph} with $a<a_2$, decreasing
it also below the rate of convergence. To apply its
differentiated version at a point one only needs the
jets there. Indeed in the contraction equations each
derivative solves the differentiated integral equations
with the given stable and centre initial derivatives
and source derivatives. The decaying solutions are
unique by inversion of the same differential. Thus
the bounds apply even when the interval of existence
at nearby labels is finite. The reserve for mixed
derivatives, embeddings, and the finite passage from
the graph is absolute. Enlarging $d_1$ by this reserve
proves \eqref{e:last-small}.
\end{proof}
\section{Propagation to the segment}\label{s:segment-response}

We calculate the linear response of \eqref{e:last-segment-value}.
Here frequency on the regular surface can still be
large in optical units at the time of observation.
It is essential to keep the phases at the two ends
of the segment. Their difference can be large even
in an arbitrarily small neighbourhood of a terminal
position.

\subsection{Variation of the spatial integrations}

Write $y_x(l)$ for the position on the $X$ line
in the original labels, distinguishing this from
the scalar primitive $y$ of \eqref{e:last-graph}.
Let
\[
       y_\pm=y_x(l(\pm1)),\qquad
       b_T=e^{\kappa T} X(T,x),\qquad
       \beta=\delta+1/2 .
\]
In expressions before taking the limit one may use
$\kappa=c(T,x)$ and $\delta=2k_1(T,x)/c(T,x)-n$
in these normalizations, where $k_1$ is the top
eigenvalue. The errors are $O(e^{-T/2})$ on the
terminal set. We only use $T$ proportional to the
logarithm of a frequency, with positive proportionality
constant on each fixed patch.

We first consider the response on the segment to
an input in the Fermi variables $(k,c_{ijm},s_{\rm f},D)$
of the form
\begin{equation}\label{e:segment-frequency}
     A(y,\omega)e^{i L S(y,\omega)},\qquad
     \lambda_1=L e^{-\kappa T},\qquad
     \varphi(l)=e^{\kappa T}\big(S(y_x(l),\omega)-S(x,\omega)\big).
\end{equation}
Assume $\lambda_1\ge L^{9/10}$, $|S_y|\le C$,
$|\varphi_l|\ge b_0$ throughout, $0<b_0\le1$.
For bounds on a single wave we allow powers of
$b_0^{-1}$ and the derivative bounds of $S,\varphi$,
and linear dependence on the amplitude norms. For
fixed cones these derivative bounds will be uniform
in the orders used for the leading term. We may take
$H_0 T$ as large a fixed multiple of $\log L$ as
required in the estimates involving a fixed number
of derivatives. The constants in the estimates can
depend on $u$, the number of orders and the patch.
The necessary powers of frequency and numbers of
derivatives below are absolute for any fixed number
of symbol estimates.

\begin{lemma}\label{l:segment-symbol}
The response of $\Psi$ to \eqref{e:segment-frequency}
at a terminal centre, multiplied by $\lambda_1^\beta$,
is a sum
\begin{equation}\label{e:segment-symbol}
       \sum_{\sigma=\pm1} e^{i L S(y_\sigma,\omega)} H_\sigma
                        +e^{i L S(x,\omega)} H_c .
\end{equation}
The coefficients admit the stated bounds through
any fixed number of $\omega$ derivatives, and $H_c$
gains at least $\lambda_1^{-1/2}$. Terms bounded
even without oscillation by $C L^C e^{-H_0T/7}$
may be left out. In the limit on a fixed cone the
two end coefficients for a light wave with
$A_D=o(1)$ and
\[
          -\Sym(A_{c_{3ab}})=\nu A_{k_{ab}}+o(1),
                      \qquad \nu=\pm1,
\]
in final axes, have the following property. The end
$-\nu$ gives $o(1)$. The end $\nu$ has leading term
\begin{equation}\label{e:segment-limit}
      C_\nu(\delta,\kappa,\operatorname{sgn}(b\cdot S_y))
              |b\cdot S_y|^{-\beta}\,A_{k_{12}},
                     \qquad C_\nu\ne0 .
\end{equation}
Here $b$ is the limiting slow row in the corresponding
orientation. In this formula we use amplitudes and
gradients at the centre, assuming bounded first
derivatives, and the statement is uniform for bounded
families with the indicated errors.
\end{lemma}

\begin{proof}
We use Lemma~\ref{l:last-ends} at a profile on the
zero set. If necessary change the final data on the
graph by a constant $W$ component of size
$O(e^{-H_0T/6})$. Indeed the derivative in this
direction tends to $e^\delta$ by the linear evolution.
The error in the variation is bounded by
$C L^C e^{-H_0T/6}$ by the fixed order smoothness in
Lemma~\ref{l:last-graph}. The unforced solution from
the adjusted graph has limiting parameter $\delta_f$
within $O(e^{-cT})$ of $\delta$ for some $c>0$,
by that same lemma and convergence of the profiles.
Thus $\lambda_1^{\beta-\beta_f}=1+o(1)$. For a variation
of the graph use the data variation at fixed coordinate
$z$ minus $U_\tau\,\delta h$ on the graph, where
$U_\tau$ is taken in the unforced evolution. This is
the chain rule for the Cauchy restriction, also
obtained by differentiating the characteristic
equations.

We describe the spatial integrations in the differential.
A scalar or matrix primitive with a smooth weighted
initial condition on the line maps an oscillatory
input to another with the same phase and with
amplitude of order $\lambda_1^{-1}$, to arbitrary
finite accuracy. For a linear ODE $v_l=Bv+f$, conjugate
by its fundamental matrix. A weighted normalization
fixes the constant by an invertible finite matrix.
An approximate particular solution is obtained by
successive divisions by $i\lambda_1\varphi_l$ and
differentiations. Its weighted integral against a
smooth interior weight is of arbitrarily small order
by integration by parts. The error in the ODE has
the same bound after sufficiently many steps, also
at fixed derivative orders, counting a power of
$\lambda_1$ for each derivative on the exponential.
This proves the assertion and applies to the
linearizations of \eqref{e:last-project} and
\eqref{e:last-f}. All constants of integration so
chosen are smooth functions of the coefficients.

In varying the spatial flow the displacement solves
\[
       v_l=(\partial X)(y_x(l))v+\delta X(y_x(l)).
\]
We can use zero weighted average for $v$ in place of
$v(0)=0$. Their difference is the derivative of the
whole flow in its centre, applied to a single
displacement. Its contribution to the reading is
therefore an ordinary first derivative of $\Psi$
times this displacement, within the allowed error by
\eqref{e:last-small}. The averaging matrix is close
to identity since $\partial X$ is small. This argument
uses the original reading before the small change
of graph data. In particular no primitive based at
a single point enters the leading order through the
motion of the line.

In \eqref{e:last-graph} vary first at fixed $l$.
The oscillatory parts of $\delta\rho,\delta\xi$ have
order $-1$ in $\lambda_1$, and $\delta y$ has order
$-2$ since $y_l=\rho$. In the change to fixed $z$,
\[
             \delta l=\frac{\delta\xi_c-\delta\xi+z\delta\rho}
                                      {\rho\Delta}.
\]
The variation of $\xi_c$ is a sum of two end terms
of order $-3/2$ and a centre term of order $-2$.
Indeed differentiate the average in \eqref{e:last-graph}
using this formula. Its coefficient on $\delta\xi_c$
is bounded below, its integrand on the other terms
has order at most $-1$, and the averaging density in
$z$ is $1/(\pi\sqrt{1-z^2})$. The centre evaluation
is just $\delta y(0)$. The end bounds, with derivatives
after removal of the respective end phases, follow
by integration by parts away from the ends and the
one dimensional endpoint estimate. In detail, on
a dyadic interval of distance and size $r$ from one
end the integral after removal costs
\[
     C_P\lambda_1^{-1}r^{1/2}
     (1+\lambda_1 r)^k(1+b_0\lambda_1 r)^{-P}
\]
for $k$ parameter derivatives, allowing powers of
$b_0^{-1}$ and the phase norms. This follows by using
the difference of the two phase values on the
interval. Summation gives the assertion. These
scalar terms multiply smooth profiles under all
subsequent operations, so can be treated separately.
Since $\beta<3/2$, they give $o(1)$ in the limit
after normalization.

We check that the algebraic frame choice does not
differentiate the incident oscillation in the
remaining terms. For the calculation of a variation,
keep the horizontal basis parallel under the change
of the third direction. This amounts to setting the
horizontal block of $\delta O\,O^t$ to zero. The
connection transformation in Section~\ref{s:segment}
shows that this is just a change of coordinates for
the projective equation. Its normalization changes
by an average of the varying horizontal angle against
$\chi$, hence is of arbitrarily small order on the
oscillatory part. Indeed the horizontal angle of the
eigenbasis is algebraic in the variation of $k$, with
the eigenvalue gaps bounded away from zero. In
$\bar c_{a3b}$ the derivative terms are
\[
          (X_a O_{3i})O_{bi}-(X O_{ai})O_{bi}.
\]
The second is skew in $a,b$, and has no derivative
of the varying rotation in this parallel choice since
the corresponding block vanishes identically. The
first differentiates the varying rotation only with
an exponentially small transverse coefficient, at
cost $C L^C e^{-H_0T/4}$. The variation of the
derivative vector itself uses just $(\delta k,\delta D)$.
All ordinary derivatives of the background eigenbasis
used here are bounded by \eqref{e:centre-orders}
and the gaps. This proves the order assertions also
for $d$ and the spin in the projective equation.

Consequently the oscillatory part in the variation of
the data for $\Phi_h$ has order zero and phase
$S(y_x(l(z)),\omega)$. In particular the variation
of $h'$ in \eqref{e:last-f} costs order zero since
$h'=-d/\Delta$. One can perform the successive
primitive expansions to a single fixed order at all
$n$ steps. To see the derivative count, bound the
coefficient of $\lambda_1^{-i}$ through $p-i$
derivatives if the original coefficients are bounded
through $p$. The successive divisions and derivatives
in a primitive preserve these bounds since each
differentiation of a coefficient costs an inverse
power. The unexpanded remainder in any fixed low
norm is estimated by the bounded integral operator
on that norm at the next step. All occurrences of
the graph derivative use the algebraic identity just
given. In particular the power of $1/b_0$ in the
bounds for a fixed expansion is bounded independently
of $n$. A path through the linear differential
containing $i$ nontrivial integrations of the
oscillatory part costs at least $i$ inverse powers.
Scalar averages and remainder estimates may be made
at each such step, propagating their errors by ordinary
bounded operators. This observation is useful when
$u$ is large.

Apply Lemma~\ref{l:last-ends} with the phase
$\varphi(l(z))$ and frequency $\lambda_1$. This proves
\eqref{e:segment-symbol}. To read the leading entries
at the constant limit, all the primitives of the
oscillation have lower order. The variation of the
projective direction thus contributes no leading
term. The tilt variation of the frame does not
change the horizontal block of the limiting diagonal
velocity. In the two off-diagonal readings we obtain
\[
            (A_W,A_Y)=\frac{2}{\kappa}
                     (1,\nu) A_{k_{12}}+o(1).
\]
Here the first pair before change to area units
comes from $\delta k_{12}$ and
$-\Sym(\delta c_{3ab})_{12}$. The changes of $c,d$
multiply diagonal matrices, which explains why the
trace components are immaterial. A reduction using
both \eqref{e:last-reduction} and the inversion swaps
$A_W,A_Y$ at leading order, since $g\to0$ and its
variation has lower order. The last
\eqref{e:last-reduction} is minus the swap. The
pair is therefore multiplied by $-\nu^{n+1}$.
Finally $\partial_z\varphi\to b\cdot S_y/\kappa$
in the sense of an $o(1)$ difference. Formula
\eqref{e:last-principal} gives precisely
\eqref{e:segment-limit}.
\end{proof}

\subsection{Differentiating the reading}

We give estimates with two frequency scales. They
will also describe the uniformity needed when applying
Lemma~\ref{l:segment-symbol} to a parametrix. Below
$0<r_0\le1$ denotes an angular scale. Suppose that
on the segment
\begin{equation}\label{e:segment-angle}
        c_* r_0\le|\varphi_l|\le C_* r_0 ,
        \qquad L^{-a_0}\le r_0\le1 .
\end{equation}
Use $k_*=6$ derivatives in $\omega$. We allow a
common bound $B_A$ on the amplitudes, factored out
in all estimates. Suppose derivatives of order $i$
of the background fields, $S_y,A/B_A,\varphi$ are
bounded by
\[
           C_i r_0^{-C(i+1)} J^{C(i+1)},\qquad
                       1\le J\le L^{a_0},
\]
with the powers of $J$ omitted through any required
fixed low orders. For the background fields there
is no angular cost. The bound includes centre
derivatives of the segment, with $e^{\kappa T}$ on
$y_x(l)-x$ and its spatial derivatives, allowing
also $(1+T)^{C(i+1)}$ for these rescaled derivatives.
Here $C$ in exponents is absolute. The low order
bounds and exponentially small errors used in
Lemma~\ref{l:segment-symbol} are assumed through
sufficiently many fixed orders. They may hold with
an additional error smaller than any required fixed
inverse power of $L$. The same is true of the first
few derivatives of \eqref{e:last-small}. These
conditions will be used on shrinking neighbourhoods
of the terminal set.

For $m,j\ge0$ apply
\begin{equation}\label{e:segment-derivatives}
              L^{-m-j}\partial_x^j
                        (b_T^{\otimes m}\partial_x^m)
\end{equation}
to the linear reading before multiplication by
$\lambda_1^\beta$. The result after multiplication
has the form \eqref{e:segment-symbol}, allowing
also finitely many phases $S(y_x(l_*),\omega)$
at smooth interior parameters as specified below,
with coefficients
bounded through $k_*$ parameter derivatives by
\begin{equation}\label{e:segment-gain}
      C_{m,j} B_A r_0^{-M}
                          \big(r_0^m+L^{-1/4}\big).
\end{equation}
We can take $M$ and the low order reserve absolute,
$a_0$ sufficiently small, and $H_0T/\log L$
sufficiently large, all independently of $m,j$.
For $r_0$ bounded below the leading coefficients for
$j=0$ are those already found multiplied by
$(i b_T\cdot \partial_x(S(y_\sigma,\omega)))^m$.
The corresponding assertion holds for $j>0$ with the
additional phase factors. Terms negligible without
using oscillation can be made $O(B_A L^{-10})$.
The estimate also holds if some of the last $j$
derivatives fall on the normalization, with at most
polynomial costs in $\log L$ per such derivative in
addition to their inverse powers of $L$.

Here are details concerning high derivatives in this
assertion. We include them since the size of $m$
cannot be used in choosing the large velocity
threshold. Freeze the normalizing frequency $\lambda_1$
during differentiation at each given $x$. First pass
to the flat slice $\tau=1$ along the finite evolution
from the graph. All dependence on differentiated
arguments of oscillatory functions can be resolved
\emph{before} applying the differential of the smooth
function on $H^r_z$. On the finite passage use the
two-phase recursion of Lemma~\ref{l:last-ends} through
a fixed large order. The phases on the slice are
\[
 S\big(y_x(l(g_\sigma((z-\sigma)e^{-1}))),\omega\big).
\]
The scalar terms from $\delta\xi_c$ can be taken
out of the finite propagation. The remaining
operations before propagation use just the primitives
and pointwise operations of Lemma~\ref{l:segment-symbol}.
Thus each wave on the slice has a smooth coefficient
and the indicated composed phase. The part transported
on either speed into the opposite end has zero
principal coefficient there at the constant state,
by the projection $\Pi_\sigma$ and
\eqref{e:last-principal}. More generally on the flat
slice the two ends of either wave use the two
corresponding images of $z=\pm1$ under the displayed
phase.
The extra parameters in the statement are therefore
$l(g_\sigma(-2\sigma e^{-1}))$. For fixed $r_0$ the
amplitudes at these interior images tend to zero.
In fact the leading amplitude is in $\Pi_\sigma$
on the flat slice, so \eqref{e:last-principal}
annihilates it at $-\sigma$. At the matching end
the amplitude is transported up to time one with
factor $e^{-1/2}+o(1)$ at the constant limit, and
the phase slope gains $e^{-1}+o(1)$. The flat
differential there is normalized without the
$e^{\delta_f}$ of \eqref{e:last-principal}. Thus
the two factors give back $e^{\beta_f-1/2}$
as required. These uses of Lemma~\ref{l:last-ends}
on a flat slice refer to $D\Phi$ itself, with time
origin at that slice.

For the derivative count the following rules suffice.
\begin{enumerate}
\item In a product obtained by the chain rule let $q$
be the deficit in the power of $L$ relative to all
the differentiations falling singly on exponentials.
There are at most $2q$ derivatives on the amplitudes,
other factors and phase derivatives of order two
or higher, counting the latter with their full order.
The remaining first phase derivatives are bounded.
For a contracted first derivative there is a gain
$C r_0$ throughout the segment. Indeed for fixed $l$
the spatial flow sends $X(T,x)$ to $X(T,y_x(l))$.
Varying $l$ multiplies the latter vector by an additional
scalar $X(T,x)l$, bounded and tending to zero for
each of the parameters above. Hence the assertion
by \eqref{e:segment-angle}. Fixed additional derivatives
on these factors may lose a fixed number of the gains.
In particular $k_*$ parameter derivatives cost only
a fixed power of $1/r_0$. Here the uncontracted first
derivatives are bounded by the spatial flow estimate
and $|S_y|\le C$.
\item Coefficient costs for deficit $q$ are at most
\[
      C_{m,j}r_0^{-C'(q+1)}J^{C'q}(1+\log L)^{C'(q+1)}
\]
after factoring out $B_A$, for an absolute $C'$.
This follows by the product rule from the derivative
hypotheses. At the fixed expansion orders needed,
the extra differentiations on any one factor are
bounded by a fixed number plus $2q$. In the smooth
compositions only positive orders beyond the low
reserve require powers of $J$, and their sum is
bounded by a constant times $q$. The ODEs for
changes of variable and primitives have the same
bounds by their variational equations. For repeated
inversions this can be seen in the $l$ variable,
where all coefficients multiplying the fields in
\eqref{e:last-f} use only $c,d,z$ and the fields
themselves. One can then change the output to $z$.
Thus each additional derivative costs only one
derivative on the input, uniformly in the number of
inversions. The angular powers obey the same rule
by the inverse power count in
Lemma~\ref{l:segment-symbol}. For $q=0$ the
undifferentiated coefficients have no logarithmic
cost when the corresponding input bounds have none.
\item Remainders in the primitive expansions and the
finite transport may be estimated after the scaled
differentiations. Indeed the unexpanded source has
a factor $\lambda_1^{-P}$ at order $P$, with the
preceding bounds on its coefficients. A derivative
on an oscillation costs at most $C L$, paid by
\eqref{e:segment-derivatives}. The same count holds
under the finite characteristic integrals, whose
endpoints have bounded low derivatives. Higher
derivatives of these endpoints use the deficit rule.
Through any fixed orders for the final $H^r_z$ norm
and parameter derivatives there is a fixed additional
power of $L$. Take $P$ larger than twice this power
plus $40$, and then $a_0$ small. The terms with a
deficit absorb their coefficient costs by $L^{-q}$.
The remaining integrals cost $O(B_A L^{-10})$ even
after normalization. The analogous estimate for a term
with a small factor $e^{-H_0T/7}$ requires smallness
of that factor only through fixed low orders. If
more derivatives hit it, the deficit alone pays the
fixed extra powers. This applies also to the affine
change of centre in the flow variation. Its coefficient
is $\partial_x\Psi$ and so is small through the
reserved low orders. For the high orders of the
reading one uses the finite characteristic estimates
and smoothness on $H^r_z$.
\item On the flat slice distribute the differentiated
factors between the data wave and the functional
$D\Phi$ evaluated on that wave. For $q\ge q_*$,
with a sufficiently large absolute $q_*$, the direct
$H^r_z$ bound costs at most $C L^{r+k_*+2}$
besides the coefficient bounds above. Thus one may
include this whole part in the absolute error, taking
$a_0$ small. For $q<q_*$ the flat background can
be put on the zero set through those derivatives by
subtracting its $\Phi$ times $e_W$. The change is
within the small error by the assumed bounds on the
reading, since $\Phi$ has derivative one on $e_W$.
Apply the proof of Lemma~\ref{l:last-ends} to the
data wave, allowing these fixed differentiations in
the \emph{background} of the row at fixed input.
The phases on the flat domain in that proof are
independent of the background. Its stable solution
and row have the differentiated bounds by the
contraction equations, and differentiating
\eqref{e:last-dual} costs at most one power of
$1+\tau$ per derivative of its exponential after
the exponential itself is factored out. The
compressed reaction at a constant is independent
of the limiting velocity. Thus the same proof
costs only fixed powers of $1+\log L$ in addition
to the coefficient bounds. These costs occur for
positive deficit and are absorbed by $L^{-q}$.
\end{enumerate}

For the scalar end terms from $\delta\xi_c$ one uses
the same deficit rule on the differentiated integrals,
keeping the two ends fixed in $z$. In the term with
no deficit, the endpoint bounds require only fixed
additional derivatives of the phase factors, so the
gain is again $C_m r_0^{m-M}$ with a fixed $M$.
Finally in every zero deficit term Lemma~\ref{l:last-ends}
uses a fixed number of derivatives of the amplitude
for the parameter estimates. Each can remove at
most one contracted phase factor, and costs only
a fixed power of $1/r_0$. This proves
\eqref{e:segment-gain}, including the leading
coefficient assertion.

One localization of this calculation will be used
below. It is sufficient to assume
\eqref{e:segment-angle} on the support of the input
amplitude on the line. The upper derivative bounds
are still assumed throughout. Indeed the divisions
by the phase slope in the primitive expansions use
only this support, and the oscillatory coefficients
remain supported there. The same holds along the
transported support in the phase recursion, since
every coefficient is obtained from the initial data
and their derivatives at the foot of that characteristic.
One may smoothly cut off the inverse slope below
half its lower bound. The difference of the phase
from its value at either end, used to differentiate
the rephased residual, needs only the derivative
upper bounds on the intervening interval. In the
scalar end integrals the integrations by parts also
take place on the amplitude support. All these
bounds therefore remain valid even if the phase
has a stationary point elsewhere on the line.

\section{A ball at one finite order for all last velocities}
\label{s:large-octaves}

We can now remove the bound on the last Kasner ratio
from Theorem~\ref{t:octave}. The distinction between
initial data of finite order and smooth data is relevant
here. At the fixed order in the following theorem an
entire sequence of incident wave amplitudes can be
protected in an open ball.

\begin{theorem}\label{t:all-octaves}
For every $\epsilon>0$, at a sufficiently high base
order $q$ in Theorem~\ref{t:main} and for all sufficiently
large finite integers $s$, the vacuum constraints
contain a nonempty relatively open ball in
\eqref{e:octave} with the following property. For
\emph{every} datum in the ball a set of limiting labels
of relative volume greater than $1-\epsilon$ has
infinitely many complete eras of ordinary Bianchi II
transitions. The observers of Theorem~\ref{t:main}
at these labels are incomplete, with $|\II|\to\infty$.
One can also take a ball in the constraints with
mean curvature $-1$.
\end{theorem}

Our argument gives zero volume of the terminal subset
of $G$. One can therefore retain the phase volume
conclusion of Theorem~\ref{t:main} as well, by the
volume preserving map there. The topology in
Theorem~\ref{t:all-octaves} uses the supremum over
octaves. The ball constructed below is disjoint from
the closure of smooth data in this topology.

We prove the following variant of Proposition~\ref{p:octave}.
Take $E$ as in Theorem~\ref{t:fast-centre}, on a
sufficiently small parameter patch, and let $H_*$
be a common value within a factor $1.01$ of $H_0$.
The symbol $K_*$ below denotes a positive numerical
constant. Set
\[
 T=K_* H_*^{-1}\log\lambda,\qquad
       \beta=2u-\lfloor2u\rfloor+1/2,\qquad m=s-d .
\]
We now use the reading
\begin{equation}\label{e:large-reading}
 \mathcal P_\lambda=
 \lambda^{d-1}\Delta_{v_0/\lambda}^{\,l}
       \left(e^{\kappa T/2}(\lambda e^{-\kappa T})^\beta
                     b_T^{\otimes m}\partial_x^m\Psi(T,x)\right),
\end{equation}
with the normalizations read at time $T$ as in
Section~\ref{s:segment-response}, using the smooth
truncation $v_J$ below for $b_T,\kappa,\beta$.
Take $l=\lceil s/10\rceil$. All derivatives inside
the contraction are ordinary spatial derivatives.

\begin{proposition}\label{p:large-octaves}
For sufficiently large absolute $U_0$ the conclusions
\eqref{e:octave-small} and \eqref{e:octave-row} of
Proposition~\ref{p:octave} hold for
\eqref{e:large-reading} on $u\ge U_0$, with the new
$\beta$ and with nonvanishing rows on the two screens.
The order $d$, the constant $K_*$ and the lower
bound on $s$ are absolute.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{t:all-octaves} from
Proposition~\ref{p:large-octaves}]
Use the very same incident waves and ball as in
Section~\ref{s:dyadic}. Choose the orders for the
bounded part there with $U=U_0$, after the absolute
choices of the present section. Take $q$ high enough
for the low tube estimates of both proofs. A positive
volume terminal set would contain a positive volume
compact subset for one of the two propositions, since
the final ratio is finite and irrational. In both cases
the ratio of the two row norms is unchanged by radial
dilation. The incident polarization estimate uses the
same $c_*$, independent of the last parameter and
the number of regular pieces. The pairing argument
after \eqref{e:octave-row} therefore gives a contradiction
in either case. The statement about the closure follows
also from the incident waves. The local inverse to
the constraint chart is the projection of the difference
from the seed. In the ambient waves include a repeated
input polarized in the kernel of the linearized
constraint symbol at the seed. For example take
transverse trace free data at one phase point and
localize so the projected norm is bounded below.
The projected octaves then do not tend to zero, by
the principal symbol and the off-band estimates of
Section~\ref{s:dyadic}. Reduce the radius if necessary.
Smooth constrained coordinates have octave norms
tending to zero.
\end{proof}

\subsection{Regularity in the centre variable}

We will need a few derivatives of the limiting optical
maps on a compact set of centres, and estimates near
that set up to time $T$. A difficulty is that the
diameters of individual cones in the two transverse
directions can be much smaller than the incident
wavelength. We use the family of cones. In the
following construction all low orders can be fixed
before $s$, independently of the size of $u$.

Use Fermi radial coordinates and write
$R_x(t,z)=W(t,I_{t,x}(z))$. For every required fixed
order $p$ the centre jets of $R_x$ on $E$ are
Whitney jets through $p$ with values in the space of
profiles converging to a constant velocity, in any
required fixed spatial norm on the radial ball and
with a small exponential weight on the deviation.
Take $s$ sufficiently large depending on these orders.
We verify this stronger version of the first
difference estimate \eqref{e:fast-lip}.

First all the jets have the stated separate bounds.
Indeed differentiate the spatial flow defining $I$
with respect to its initial point, using the ordinary
bounds on the entire ball in
Theorem~\ref{t:fast-centre}. Its difference from
$x$ is $O((1+t)^C e^{-\kappa t})$, also with these
derivatives. The chain rule gives the assertion for
$R_x$. It holds also in a chart with the prescribed
rotation of any one of the nearby centres, keeping
that prescription fixed in the differentiations.
Take several nested balls or cylinders with fixed
margins for these changes.

For two centres $x,x'$ prescribe the rotation of
$x'$ for both and use the Taylor polynomial at $x$
through degree $p+1$ in the centre. In the radial
equations the residual of this polynomial at $x'$
is $O(|x'-x|^{p+2})$ with exponential decay in time
in the spatial norms needed in \eqref{e:fast-two-ends}.
This follows by substitution since the spatial
derivative of a limiting profile vanishes, the
reaction of all pure velocities vanishes, and
the radial coefficient maps have bounded derivatives
of every fixed order in these norms. Take the
exponential weight smaller than the given decay rate.
The initial mismatch has the same power of
$|x'-x|$. Comparison with the actual profile at
$x'$ by \eqref{e:fast-two-ends}, exactly as for
\eqref{e:fast-lip}, gives the claimed Taylor bound
at order zero. At centre order $i$ compare the
derivative of the true profile there with the
derivative of the polynomial. The residual now
has power $p+2-i$. The principal variation is
the same as before, and differences of lower jets
are available with one further radial derivative,
so give that power with the exponential weight.
Here one may use only the low part of the resulting
bounds on lower jets, choosing $j$ in
\eqref{e:fast-two-ends} higher by $L_0+p'+10$ at
each preceding step, where $p'$ is the fixed
transverse order of \eqref{e:fast-norm}. This is
a finite cost for the present low orders. Induction
proves the Taylor bounds. Changing back to Fermi
radial coordinates preserves them by the smooth
spatial flow, with a finite reserve for composition.
This proves the assertion.

Extend these jets to a neighbourhood of $E$. One
may take the usual partition of unity on cubes of
side comparable to their distance from $E$, applying
it to the profile Taylor polynomials about nearest
points. The preceding remainder bounds with one spare
order prove the extension estimates directly, since
a derivative on the partition costs the inverse
side length and there is bounded overlap. The limit
velocity of the extension stays close to the prescribed
arc. It need not solve the field equations away from
$E$. Form $P,Y$ there by the radial ODE and define
$I_{t,x}$ by tracing $-Y$ back to the common initial
maps as in \eqref{e:fast-motion}. These constructions
extend the jets on $E$, since they agree as
differentiated equations there. Uniformly on the
extension
\begin{equation}\label{e:large-chart}
       I_{t,x}(z)=x+O(e^{-0.8t}),\qquad
             \partial_x I_{t,x}(z)=I+O(e^{-0.8t})
\end{equation}
through the required low orders. This follows by
the contracting backward equation, decreasing the
lower bound for its rate from $0.9$ to absorb
polynomials. Ordinary first derivatives of $k$
at points in the cones can therefore be extended
using the centre derivative and the inverse of
$\partial_x I_{t,x}$. At bounded times one may
use the original finite time extension.

There is also an actual solution near this family
up to $T$. Fix small $\theta,\rho>0$ with
$\theta<\rho/10$ and put
\[
              w=\lambda^{-\theta},\qquad J=\lambda^\rho .
\]
For centres within $20w$ of $E$ the true profiles
agree with the extended profiles through time $T$
to $O(\lambda^{-P_0})$ in all required low derivatives,
for any fixed $P_0$, by taking enough orders above
and $s$ sufficiently large. The same is true after
truncating the ambient argument of $\mathcal D$
at any frequency above $J$, allowing partial octaves.
Indeed use the Taylor polynomial of high degree $p$
at a nearest centre as approximate solution in the
Fermi radial chart. The error and its derivatives
through order $i$ are $O(w^{p-i})$ by the radial
equations, with an additional initial error
$O(J^{-s+C_i})$ from truncation. The comparison
energy of Section~\ref{s:tubederivatives} costs
$C_i e^{C H_* t}$ with $C$ absolute at any of the
required fixed low orders, increasing the initial
order for the centre derivatives. To see the
uniformity, the limiting reaction and volume term
have norm $O(H_*)$, the differentiated slots have
nonpositive contribution, and the remaining diagonal
errors are as small as desired on starting late.
Additional centre derivatives give a triangular
estimate with at most polynomial costs in $t$,
absorbed by increasing $C$ by one. A small fixed
bootstrap and the strict side inequality give the
comparison, since $H_* T=K_*\log\lambda$.
First choose $p$ and then $s$. This also proves
continuation up to $T$ for those centres exactly
as in the proof of \eqref{e:octave-late}.

The estimates extend to physical derivatives at all
the points of these cones by \eqref{e:large-chart}.
One can first obtain $D$ from $P$ and $\partial_z I$,
then differentiate with respect to the centre at
fixed radial variable. In particular the transverse
bounds of Theorem~\ref{t:fast-centre} hold there in
the eigenframe and \eqref{e:last-small} holds at
the new centres, in the chosen low orders, with
additional error $O(\lambda^{-P_0})$. Use Taylor
expansion at the nearest centre in the bounds for
these expressions themselves. A further fixed increase
in $p$ pays for any factors $e^{C H_*T}$ from
rescaling. We take $P_0$ sufficiently large in what
follows. In this region write
\begin{equation}\label{e:large-directions}
       \bar D=O^t(X_1,X_2,X)^t,\qquad
       X_a=O(e^{-H_*t/4}),\quad
       X=e^{-\kappa(x)t}(b(x)+O(e^{-ct})).
\end{equation}
In the last formula the field is evaluated in the
cone with centre $x$, $c>0$, and $O$ is its
instantaneous eigenframe rotation. Use
$\kappa(x)=-(n_1+n_2)$ also for the extended limit.
Indeed the least rate is the third diagonal entry
of $\cG(K)$. In limiting axes the equation for
$e^{\kappa t}D$ has one zero rate, the other two
strictly negative with a gap. This proves the
assertion including $b\ne0$ as in
\eqref{e:octave-late}, first at the centre and
then on the cone by bounded ordinary derivatives
of $D$ times the diameter. In physical derivatives
of the last estimate we will only need the upper
bound $C_i(1+t)^{C_i}e^{-\kappa(x)t}$ on the rows
of $D$. It follows from the same equation.
In particular $X/|X|$ has bounded low spatial
derivatives. For instance in the transported frame
of Theorem~\ref{t:fast-centre} its time derivative
uses $v_a X_a/|X|$ and has integrable derivatives.
Changing to the eigenframe gives an exponentially
small difference.

For use on the extended profiles away from the true
solution there is a convenient way to retain the
short travel in the two transverse directions.
Along the curves of $-Y$ solve for $D$ and its first
ordinary derivatives by \eqref{e:transport} and its
first differentiated equation with the extended
$k,\partial k$. Carry the rotation with $\chi=I$
as in Theorem~\ref{t:fast-centre}, including its
first physical derivative. Take the original fields
on the common base. In this rotation the transverse
rows solve $X_a'=-P_{ab}X_b$ of \eqref{e:transverse}.
Thus these rows and their first physical derivatives
have bound $C e^{-H_*t/2}$ also with any of the
required derivatives in the profile variables $(x,z)$.
Indeed derivatives of the rotation have at most
polynomial growth along the backward paths, and
the transverse rate is at least $0.9H_*$ after
restriction. The third row has norm comparable
to $e^{-\kappa(x)t}$, by convergence of the tilt and
the propagator argument for $D$. Its derivatives
and first physical derivatives have this bound
times polynomials. These extended arrays agree
with the true jets on $E$, and approximate the true
ones through time $T$ on the smaller neighbourhood
to the fixed inverse powers above, by the ODEs.
The estimates use the transported rotation just
to write the norm $|D\eta|$. The physical Hamiltonian
is independent of this choice.

\subsection{Reduction to a finite range of linear waves}

We detail the power estimates. In this section $C$
in a growth rate $C H_*$ or a frequency power $N^C$
can be taken absolute, separately from constants
in front. Take the union of the radial cones above
over centres at distance less than $b w$ from $E$,
for fixed $1\le b\le 18$. These unions admit the
ordinary physical energy estimate. The boundary of
each cone is strictly outgoing, for the true and
the truncated equations on their respective cones.
One can integrate first on finite unions, using
the exposed portions of the boundaries. Equivalently,
for cutoffs $0\le f_i\le1$ increasing to their
indicators from the interior and satisfying
$\partial_t f_i+|D\dd f_i|\le0$ in the late region,
use $1-\prod(1-f_i)$. A countable exhaustion proves
the assertion. The unions have nested interior
margins of order $w$ for each fixed increase in $b$,
since varying the centre at fixed radial parameter
moves the label by a map with derivative uniformly
close to identity. We use this on late intervals.
Fixed initial pieces can always use a regular
extension on a larger region.

For an ambient truncation at $N\ge J$, the reading
and its first two differentials in unit $L^2$ directions
of frequency at most $2N$ satisfy
\begin{equation}\label{e:large-tame}
 \left\|\partial^i D^a\Psi(T)\right\|_{L^\infty(E_{2w})}
               \le C_i N^{i+C}e^{C H_* T},
                 \qquad 0\le a\le2 .
\end{equation}
Here $E_b$ denotes the $b$ neighbourhood and the
differential is with respect to the ambient input.
To verify this use the weighted energy proof of
\eqref{e:octave-tame}, with $C H_*$ in the diagonal
estimate. The $k,c_{ijm},s_{\rm f}$ reaction has
norm at most $C H_*$. The column on the $D$ variation
has a bounded coefficient controlled by a large
constant weight on $D$, with the reverse input
exponentially small on starting late. The commutator
in order $i$ costs $C_i\|\partial D\|_\infty$ in
the top norm, with finite integral. For the
background start with $r'$ bounded orders, with
$r'>100+10 C K_*/\rho$, and use bounds through
$2r'+20$ in the low norm. At order $i\ge r'$
multiply the energy norm by $N^{r'-i}$. In a
product with two orders at least $r'$ use earlier
energies through $i-1$ on a slightly larger union,
putting the lower factor in supremum by local
embedding. This costs at most $C_i N^5$ including
two differentiated orders since $w^{-1}\le N$.
The remaining gain is at least $N^{r'-6}$ in
the denominator, absorbing even the growth of
the product up to time $T$. This gives the bound
$C_i e^{C H_*t}$ by induction, leaving a fixed
margin in the diagonal rate for lower terms.
For the first and second differentials use $N^{-i}$
as in \eqref{e:octave-tame}, using finitely many
nested unions. The new source in the second has one
additional derivative and a product of first
differentials, costing a fixed extra power only.
The finite initial estimates there apply unchanged.

For the subsequent calculation of $\Psi$ each spatial
derivative costs one power of $N$. In a product the
sum of the excesses beyond the low reserve is bounded
by the total number of derivatives. In a composition
of maps with bounded first derivatives one can use
the excess over one instead. The finite spatial
flows, primitives and their inverses have these bounds
by the variation equations, and the $n$ reductions
in \eqref{e:last-f} require no additional spatial
derivatives, using $h'=-d/\Delta$. Use the finite
characteristic calculation of Lemma~\ref{l:last-graph}
to time one and the smooth differential on $H^r_z$
there. The fixed $r$ derivatives on a factor are
covered by the low reserve on background factors.
There are at most two factors carrying differentiated
inputs. This proves \eqref{e:large-tame}. In particular
at $v_J$ the smooth background has all the high
derivative bounds used for \eqref{e:segment-gain}.
Above the low reserve the cost of $e^{C H_*T}$,
or of rescaling a field by $e^{\kappa T}$,
is absorbed in the allowed $J^{C(i+1)}$.

We may consequently use in \eqref{e:large-reading}
\begin{equation}\label{e:large-linear}
     D\Psi(v_J,T)[\one_{\lambda^{1/2}<\Lambda\le\lambda^A}v]
\end{equation}
in place of $\Psi$, with error $o(1)$ in supremum
on $E_w$. Here $A$ is a large absolute constant.
We give the choices to clarify the regularity
requirement. Take $K_*=100(d+10)$, take $A$ so
large that
\[
                d+4+C K_*+A(C-d)<-10
\]
for all sufficiently large $d$, and then take $d$
large, in particular $d>d_1+10$. The constant $C$
here is from \eqref{e:large-tame}, enlarged by an
absolute amount for the normalizations. On a band
$N\ge\lambda^A$ the bound after normalization and
the bounded difference operator is
$C_s\lambda^{d+3+C K_*}N^{C-d}$. For
$J\le N\le\lambda^{1/2}$ it is
\[
         C_s\lambda^{d+3+C K_*-l} N^{l+C-d}
                                      (1+\log\lambda)^l
\]
by integrating $l$ derivatives along the difference
segments. In these estimates the $j$ derivatives
on the external coefficients cost at most
$C_j J^j(1+\log\lambda)^j$ relative to their
normalizing powers. This follows from the low
bounds and the improved background weights
$J^{r'-i}$ above, using the reserve to absorb the
rescaling. The initial term at $J$ costs
$C_s\lambda^{d+3+C K_*-l}J^{m+l+C}(1+\log\lambda)^l$.
Take $\rho<1/100$ and $s$ large, so this too tends
to zero. Finally on each intervening octave replace
its differential by the one at $v_J$, with the
additional small factor $C J^{-s}$ from the argument
difference in the second differential estimate.
This proves \eqref{e:large-linear}, first for finite
truncations and then by regular finite time convergence.
The choice of $l$ pays for the smooth initial term
for every large $s$, without requiring low order
estimates through $l$ on the true solution.

\subsection{Resolving the direction at the time of observation}

We next propagate a single octave from
\eqref{e:large-linear}. Write $N$ for its frequency
and remove the factor $N^{1-s}$ and its
$\Lambda^s L^2$ norm. Denote the resulting linearized
Fermi solution by $V$. Through each required order
$i$ on an inner union it satisfies
\begin{equation}\label{e:large-energy}
  \sum_{j\le i} N^{-j}\|\partial^j V(t)\|_2
                  \le C_i e^{C H_*t}.
\end{equation}
Indeed the initial estimate is the one in the proof
of Proposition~\ref{p:octave} for the normalized
elliptic projection, and the weighted estimate just
proved gives the propagation. A cutoff at any time
inside these estimates with derivatives
$C_j w^{-j}$ is allowed. The exponent $C$ is
independent of $i$. In particular a fixed number
of extra frequency powers in a crude estimate can
be used at any order of differentiation.

Use a spatial frequency decomposition on the
\emph{last} slice, with annuli of size $L$ in the range
\[
       N^{1/2}\le L\le N^2 .
\]
The harmless endpoint factors two in frequency
cutoffs will be understood. Reduce the patch, increase
$d$ after $A$, and then take $U_0$ sufficiently large
that for all these annuli
\begin{equation}\label{e:large-times}
       \lambda_1=L e^{-\kappa T}\ge L^{9/10},\qquad
       \frac{H_*T}{\log L}\ge \frac{K_*}{3A},\qquad
       \frac{H_*T}{\log L}\le 5 K_* .
\end{equation}
In particular the second bound suffices for the
fixed order small errors of Section~\ref{s:segment-response}.
On the annulus use left symbols cutting in
\[
        \frac{X(T,y)\cdot\eta}{|X(T,y)|},
        \qquad \text{physical covector }L\eta .
\]
Use smooth dyadic bands of absolute size
$r_0$ between $\lambda^{-a}$ and a fixed upper
constant, separating the two signs. The remaining
central band has absolute value at most
$C\lambda^{-a}$. We choose $a>0$ small, then $\rho$
and $\theta$ smaller. Take a cutoff of the physical
fields in a larger union equal to one at distance
$\gg w$ around all the segments used for $E_{2w}$.
These operations sum to identity there.

We estimate the contribution of the central band
and the omitted spatial frequencies first. Use
\eqref{e:segment-derivatives} with $N$ in place
of $L$ and the normalization
\[
                      e^{\kappa T/2}(N e^{-\kappa T})^\beta .
\]
It suffices here to use the crude operator bound
of the segment differential on a fixed spatial norm.
For a final plane wave, the gain for each single
phase derivative in the contraction is at most
$C L\lambda^{-a}$ on the central band. In fact a
contracted differentiation of $y_x(l)$ is just
$e^{\kappa T}X(T,y_x(l))$ at fixed $l$. The additional
derivatives of the scalar parameter when changing
variables or following the two finite characteristic
families multiply this same vector by bounded
coefficients. The directional bound holds on the
support of the input symbol, also for differentiated
cutoffs. In using the crude norm we apply this rule
to the waves on the original segment. The flow
variation is an integral of these waves, the other
ODEs use products and integrals, and the finite
Gowdy evolution uses the same compositions with
bounded low derivatives. The differential on the
flat slice uses only $r$ further derivatives on the
oscillation.

More explicitly a deficit of $q$ in $m+j$ phase
powers costs at most $C_{m,j}(\lambda^a J)^{C(q+1)}$
on the remaining factors and loses at most $2q$
contracted first derivatives. The fixed additional
derivatives in the crude norm can lose a further
fixed number. Since $L\ge c\lambda^{1/4}$, take
$a,\rho$ so small that the factor $L^{-q}$ pays
these costs for $q>0$ with room to spare. For the
finite evolution this count follows by differentiating
its linear characteristic integral equation. The
curved initial argument is explicit as in
Lemma~\ref{l:last-graph}, and after one solution of
the linear equation its parameter derivatives have
the same count by induction. Equivalently change the
graph first to a flat initial coordinate by a smooth
time change equal to identity above the initial
strip. A derivative of a resulting transport
coefficient costs an extra spatial derivative on
the transported variation. This too is an $l$
derivative of a wave at its foot, with phase gain
$C L e^{-\kappa T}\lambda^{-a}$, or an amplitude
derivative with the deficit just counted. The
finite characteristic integrals have bounded norms
at the fixed low orders. This justifies the count
also for a varying graph.

By Cauchy--Schwarz on the Fourier integral and
\eqref{e:large-energy} the resulting bound per central
band is at most
\[
  C_{m,j}\lambda^{C K_*+C A}\lambda^{-a m}
        (L/N)^{m+j}\min(1,(N/L)^{m+j+10}).
\]
Here all fixed derivative and volume powers have
been included in $C A$. Below $N^{1/2}$ use the
same crude bound without the angular gain, with
$(L/N)^{m+j}$ replaced by
$((L+J^{C})/N)^{m+j}$, reducing $\rho$.
Above $N^2$ use $2(m+j)+100$ extra orders in
\eqref{e:large-energy} and retain the fixed powers
of $L$ inside the sum. These three contributions
are $o(1)$, indeed smaller than any prescribed fixed
inverse power of $\lambda$ by taking $s$ sufficiently
large after the other choices.

\subsection{A short light propagation for each angular band}

For each remaining band start the calculation at
\begin{equation}\label{e:large-start}
       t_i=t_*+C_0 H_*^{-1}\log^+(1/r_0),
\end{equation}
where $t_*$ is fixed sufficiently late and $C_0$
is a large absolute constant. We choose $a$ small
enough that $t_i<T$. The growth in
\eqref{e:large-energy} up to $t_i$ is only
$C_i r_0^{-C}$ with an absolute exponent.
The factor $H_*^{-1}$ here is critical. The
direction of the third vector becomes constant
along a label much faster than its length changes.

Write $H=|\bar D\eta|$ for the Hamiltonian on a fixed
covector annulus. On the indicated sign cone, with
$\nu=\operatorname{sgn}(X\cdot\eta)$, we can use
\begin{equation}\label{e:large-hamiltonian}
       H=\nu X\cdot\eta+R,\qquad
       |\partial^i R|\le C_i r_0^{-C(i+1)} e^{-H_* t/8}
\end{equation}
in low orders from $t_i$ on. Indeed rationalize the
square root and use \eqref{e:large-directions} with
$|X\cdot\eta|\ge c r_0|X|$. We may extend this signed
formula in the annulus by cutting off the remainder
below a smaller absolute angular bound times $r_0$.
The same estimates hold for the extended profiles
using the transported rotation, with its corresponding
third row. The two choices give the same physical
Hamiltonian on the required cone. On the extended
profiles first ordinary derivatives of the Hamiltonian
are formed with the extended first derivative arrays.
In the physical region the bounds at higher orders
allow the additional factors $J^{C(i+1)}$ and
polynomials in $t$. For order above the low reserve
this follows also by crude differentiation, absorbing
$e^{C H_*T}$ into the reserved powers of $J$.
The inverse of $H$ where needed costs
$C r_0^{-1} e^{\kappa t}$.

The angular lower and upper bounds with fixed enlarged
constants persist on all backward rays from the band.
Indeed for the first term on the right in
\eqref{e:large-hamiltonian} the Hamiltonian derivative
of $X\cdot\eta$ along a ray, apart from its explicit
time derivative, is zero. In the transported rotation
$X'=-cX-2v_a X_a$. In the eigenframe the extra error
is exponentially small at the transverse rate by
Theorem~\ref{t:fast-centre}. Thus along either light ray
\[
       \frac{\dd}{\dd t}(X\cdot\eta)
          =-c X\cdot\eta+O(r_0^{-C}e^{-H_*t/8}).
\]
The integral of $c-\kappa(x)$ within the cone at $x$
is bounded, and as small as desired on a late base.
The error after rescaling and integration is much
smaller than $r_0$ by \eqref{e:large-start}. The
same bound holds on the stationary ray.
This proves persistence by continuation, including
on a slightly enlarged band. In particular the
signed continuation in \eqref{e:large-hamiltonian}
is used only to estimate derivatives and to compare
rays.

Use the three phases $S$ with initial phase
$y\cdot\xi$ at $t_i$ and speeds $0,\pm H$ as in
Section~\ref{s:longitudinal-finite}. They are single
phases on the required domains since the first
variations of the physical Hamiltonian flow differ
from identity by as little as desired. Indeed the
first two derivatives of the linear part in
\eqref{e:large-hamiltonian} are integrable in time
with small integral, and the same is true of
the remainder through any of a fixed few orders by
\eqref{e:large-start}. Higher differentiations in
the physical variables and frequency cost powers
$r_0^{-C(i+1)}$, with $J^{C(i+1)}$ above the low
reserve, as in the argument preceding
\eqref{e:octave-transport}. The bound also holds
for the inverse mixed change. In particular we can
construct the phases locally by tracing rays
backwards from any output point and solving for the
terminal covector that gives initial covector $\xi$.
On this ray $S=y_i\cdot\xi$ by homogeneity, with
$y_i$ its position at $t_i$.

We record the spatial comparison needed for $L^2$
bounds on a union of very thin cones. For any of the
end or interior evaluations of
Section~\ref{s:segment-response} put
$\mathcal S(x,\xi)=S(T,y_x(l_*),\xi)$, also allowing
$l_*=0$. On each signed branch we have
\begin{equation}\label{e:large-mixed}
 \begin{split}
 |\partial_\xi\mathcal S(x,\xi)
       -\partial_\xi\mathcal S(x',\xi)-(x-x')|
       &\le\tfrac12 |x-x'|,\\
 |\partial_\xi^j(\mathcal S(x,\xi)-\mathcal S(x',\xi))|
       &\le C r_0^{-C}|x-x'|,\qquad 2\le j\le6 ,
 \end{split}
\end{equation}
on the common amplitude support for $x,x'\in E_{2w}$.
Ordinary pointwise derivative bounds in physical
coordinates alone would not give this comparison
across gaps in the union.

Here is a proof using the extended profiles. In a
cone with centre $x$ write $z$ for the Fermi radial
position. For the two physical speeds the ray equations
in $(z,\eta)$ have the form
\[
 \dot z=-Y\mp P^t \frac{\bar D\eta}{H},\qquad
              \dot\eta=\pm H_y .
\]
In the signed extension the fraction in the first
equation is replaced by the signed third unit vector
in the transported rotation plus a correction
$O(r_0^{-C}e^{-H_*t/8})$ cut off as above. This is
the estimate for the normalized direction itself,
from \eqref{e:large-directions}. The equation for
$\eta$ uses \eqref{e:large-hamiltonian}. All estimates
hold with the low derivatives in $(x,z,\eta)$.
The $z$ derivative of the first equation has symmetric
part $\ge 0.8 I$ since $-Y$ supplies the expansion
and the radial derivatives of the extra direction
term are small. For the transported rotation this
last fact follows by its transport along $-Y$,
whose backward differential contracts. The first
equation has bounded $x$ derivatives, and its
$\eta$ derivatives are small. The second has
derivatives with arbitrarily small integral through
the fixed orders by taking $C_0$ and then $t_*$
large. The radial point of the prescribed final
evaluation is obtained by the spatial flow of the
eigenframe in this chart and has bounded centre
derivatives, as do the chosen parameters $l_*$.
This includes the moving graph parameters in
Section~\ref{s:segment-response}.

Thus the mixed problem with terminal $z$ and
initial $\eta=\xi$ is uniformly regular. Explicitly
integrate $z$ backwards given $\eta$, with differential
bounded by $C e^{-0.8(s-t)}$ from $s$ to $t$,
then integrate $\eta$ forwards. This is a contraction
on the covector paths near $\xi$ by the small integral
in the second equation. Trajectories remain inside
the enlarged radial ball by the strict boundary
inequality. Differentiating the same integral
equations gives bounded derivatives through the
fixed orders, with powers of $1/r_0$ allowed at
higher orders. Consequently
$y_i=I_{t_i,x}(z(t_i))$ differs from $x$ by
$O(e^{-0.8t_i})$ also through the first mixed
orders, by \eqref{e:large-chart}. The same applies
to the required extensions of $y_i\cdot\xi$.
This proves the comparison on the extended family.
For the actual family the difference through the
required orders is smaller than any required
fixed inverse power of $\lambda$, by the earlier
profile comparison. For $|x-x'|\ge w$ this is
negligible. At shorter distance differentiate along
the segment in $E_{4w}$ using the signed formulas
on the actual family. This proves \eqref{e:large-mixed}.

\subsection{The local wave operators}

We justify the use of the three phase formulas with
an angular cutoff applied at the output. We include
details of localization and of the error bound. Use
the linear equation \eqref{e:late-linear} on the
truncated background. For the angular band applied
on the final slice, the result there, at every point
of the required segments, is a sum of operators
\begin{equation}\label{e:large-wave}
       (L/2\pi)^3\int e^{iL S(T,y,\xi)}
                 A(T,y,\xi)\widehat V(t_i,L\xi)\,\dd\xi
\end{equation}
up to errors of any fixed inverse power of $L$.
Use Euclidean Fourier transform after the interior
cutoff at $t_i$. The frequency support is in a fixed
annulus and satisfies \eqref{e:segment-angle} on
the support, since $S_y$ is the terminal covector.
The estimates below allow derivatives divided by $L$
up to $m+l$ plus any fixed reserve on the error.
The exponent desired on the error will always be
chosen before $s$. We may decrease $a,\rho,\theta$
after that choice.

To see this representation, at a given final output
$y$ write the kernel of the final cutoff against a
variable $y'$ by plane waves
$e^{iL(y-y')\cdot\eta}$. Restrict $|y'-y|\le c w$
by a smooth cutoff equal to one on a smaller ball.
The lost part is negligible by integrations by parts
in $\eta$, since $L w r_0\to\infty$ with a fixed
positive power. For the same estimates differentiated
in $y$ first divide each derivative by $L$. Derivatives
on the symbol and spatial cutoff then have this
gain with at most $(J/(w r_0))^{C(i+1)}$ at order $i$,
and the undifferentiated plane factors cost only
bounded frequency powers. If necessary use a smaller
cutoff radius $c w r_0^2$ so that the angular condition
persists throughout its support. We use this smaller
radius below.

Propagate these plane waves by the adjoint equation
from $T$ to $t_i$. The terminal cutoff has support
in a ball contained in the union, whose backward
domain lies in a larger union. Use the usual three
projected transport equations of
\eqref{e:signed-recursion}, with transposed lower
terms and reversed time, extending by zero away from
the rays of the support. We describe why the bounds
are uniform in this use of geometric optics.
On the support every ray satisfies the preceding
angular bounds, and the mixed generating functions
exist with differentials close to those for zero
propagation. Smooth localization uses an enlarged
cone and a slightly enlarged ball. No high derivative
of a cutoff is taken outside this regular domain.
The inverse of the symbol on a complementary speed
space costs at most $C r_0^{-1}e^{\kappa t}$.
Under spatial or covector differentiation the unit
direction and inverse norm cost additional powers
of $1/r_0$ and polynomials in $t$, also allowing
$J^{C(i+1)}$ above the low reserve. This follows
by first dividing all the rows of the spatial
frame by their slow size.

The homogeneous projected propagators, multiplied
by $e^{\kappa(x)(t'-t)/2}$ on a path from $t$ to
$t'\ge t$, are bounded by $C r_0^{-C}$, with
additional exponential decay for the stationary
one. For the adjoint we take the propagator backwards
from $t'$ to $t$. Indeed the limiting compressions
in Section~\ref{s:longitudinal-finite} apply, since
the direction differs from the third direction by
at most $C r_0^{-1} e^{-H_*t/8}$ in the eigenframe.
The direction derivatives along a ray are integrable
with bounded integral by the same estimate with
a fixed power of $1/r_0$ and \eqref{e:large-start},
and the convergence of the eigenframe. Contributions
from spatial derivatives of the speed have integrable
norm. The $D$ column on the stationary branch can
also be estimated triangularly, since the $D$ rows
have rate at most $-\kappa$ at the limit. These
arguments use the limiting matrix at the centre
$x$ for a ray arriving on its segment. All such
rays lie in the larger cone at $x$. The variation
of the final point in the cutoff ball can instead
be treated with a nearby centre, changing the
exponential by a bounded factor since $T w=o(1)$.

In the recursion at order $p$, each further
complementary inversion therefore costs at most
$C r_0^{-1}e^{\kappa T}$ before the inverse power
of $L$. Transport costs polynomial time factors.
As in \eqref{e:octave-transport}, derivatives of
coefficients through order $i$ cost at most
\[
         C_{p,i}(J/(w r_0))^{C(p+i+1)}
                                   (1+T)^{C(p+i+1)}
\]
besides $e^{p\kappa T}$, also including the spatial
localization. Here and below it suffices to have a
fixed exponent for each fixed $p$ and low $i$.
At high $i$ the exponent is at most linear in $i$
for each of the finite recursions, by distributing
the derivatives among the factors. For time
derivatives of the phase slopes use the equations,
with the same order count. Thus by
\eqref{e:large-times} each successive inverse power
pays at least $L^{-1/2}$ on choosing the small
exponents after the required truncation orders.
The Duhamel error is estimated against the actual
solution using \eqref{e:large-energy}, at cost
$\lambda^{C K_*}$ and a fixed power of $L$ from the
plane integral. All residuals are compactly supported
in the larger union, so this pairing needs no boundary
values. Choosing the order sufficiently high gives
the asserted error. Differentiations with respect
to the output $y$ in this construction fall only
on the initial plane multiplier and its cutoffs,
so division by $L$ per derivative gives the same
estimate, uniformly in the choice of $m,l$ in the
exponent.

Insert the Fourier integral for the data at $t_i$.
In the two integration variables, initial position
and final plane covector $\eta$, the stationary
point is the unique ray with prescribed final position
$y$ and initial covector $\xi$. Its phase is
$S(T,y,\xi)$ above. Indeed differentiation in
the initial position recovers the initial covector
of the adjoint plane, and differentiation in $\eta$
recovers its final position. The mixed Hessian is
uniformly close to that of the Fourier inversion
phase by the small differential bounds on the flow.
The full Hessian is thus uniformly invertible.
Stationary phase gives \eqref{e:large-wave} to the
stated accuracy. To make the remainder uniform one
can use the small ray neighbourhoods within the
larger cutoffs. Off the critical point the gradient
dominates distance to it there by the same differential
bound, or dominates a constant times $1+|\xi|$
outside a fixed annulus. The localization radius
can cost inverse powers of $w r_0^2$. At each fixed
order the quadratic reduction and off-critical
integrations by parts therefore cost fixed powers
of $J/(w r_0)$ and $1+T$. Take $a,\rho,\theta$
sufficiently small and the orders sufficiently high
to give any specified finite accuracy, using extra
integrations for summation in $\xi$. If a stationary
point lies just outside the support use the enlarged
patch and zero amplitudes. Equivalently one can
change variables first from initial position and
$\eta$ to the final position and initial covector
of the corresponding ray. On the supported patch
this change and its inverse have bounded first
differentials, by the flow estimates. For scaled
$y$ derivatives the same stationary expansion can
be differentiated. A deficit of $q$ powers of $L$
then costs only $C(q+1)$ additional derivatives on
the coefficients, as in the proof of
\eqref{e:segment-gain}. In the original integral
the output phase is linear in $y$, and factors of
$\eta$ from these derivatives are bounded on the
fixed support. This gives the error even in the
scaled norms.

In the stationary coefficients the spatial cutoff
about $y$ is constant at the stationary point. Hence
the higher terms, with $e^{\kappa T/2}$ restored,
are $O(L^{-1/2})$ through the fixed low symbol orders,
by \eqref{e:large-times} and the preceding recursion
with small exponents. At high orders they satisfy
the bounds for \eqref{e:segment-gain}. The leading
term is the forward transport on its speed space
times the final angular and annular cutoff. For
example this follows by pairing polarized waves on
a small ray patch. The projected forward and backward
equations preserve the pairing with the ray volume
determinant by the product rule for the equation
and its adjoint. The determinant in stationary phase
is exactly the change from final plane to initial
plane, so the transported matrix on half densities
is the forward one. Equivalently test the local
formula on a plane wave constant in amplitude near
the initial foot. Its leading value is given by
the forward recursion there, with the same residual
estimate and final multiplier.

There are two useful refinements for this leading
term. After multiplication by $e^{\kappa(x)T/2}$
its $\xi$ derivatives at fixed terminal $y$ on the
segment cost powers of $1/r_0$ without powers of $T$.
Indeed the spatial variation of the ray at an earlier
time $t$ with final point held fixed is bounded by
$C r_0^{-C} e^{-ct}$, also for further fixed covector
derivatives, by integrating
\eqref{e:large-hamiltonian} backwards from $T$.
Any direct covector differentiation of the normalized
direction has the transverse exponential bound, since
the signed limiting direction is independent of the
covector. Thus differentiating a projected transport
inserts only integrable coefficients with polynomial
cost in $1/r_0$. Derivatives in physical position
allow powers of $1+T$, but derivatives along the
segment in $l$ have the extra factor $e^{-\kappa T}$
on every positive spatial order. Consequently the
normalized amplitude, as a function on the segment,
has the fixed order bounds required for
\eqref{e:segment-gain}. In particular any logarithmic
cost from ordinary spatial differentiation occurs
only at a positive deficit there. The shape of
$\varphi$ has the same bounds by the estimates of
the physical phases.

Second, for fixed $r_0$ the normalized leading matrix
on the light branches converges on the terminal set.
The projected evolution with the shift $\kappa/2$
has integrable errors about its constant limit and
an exponentially stable complement to the upper
two by two block, by \eqref{e:terminal-screen}.
The stationary matrix tends to zero. The light
matrix has zero $D$ row and satisfies the polarization
relation of Lemma~\ref{l:segment-symbol}, with
\begin{equation}\label{e:large-sign}
             \nu=\sigma\,\operatorname{sgn}(b\cdot S_y)
\end{equation}
for the root $S_t=\sigma H$. This follows from
the exchange of $k_{ab}$ with $-\Sym(c_{3ab})$
in \eqref{e:sym}. In the physical transverse trace
free screen the surviving map has rank two. For
clarity, on a sufficiently late portion of a fixed
cone the map from the screen to the limiting
transverse trace free block after the shift is as
close to the identity as desired in the corresponding
orthonormal frames, by the integrable estimates.
On the preceding regular ray the screen transport
is invertible by the transport calculation of
Section~\ref{s:terminalentry}. The longitudinal
and trace inputs of a physical wave contribute
no additional screen row, by the same calculation.
Thus \eqref{e:segment-limit} gives a nonzero
functional on the incident screen.

\subsection{Summation and the limiting phase}

Apply \eqref{e:segment-gain} to
\eqref{e:large-wave}, taking out the factor
$e^{-\kappa(x)T/2}$ from the amplitude at the
segment. An operator with any of the resulting
phases, acting on the annulus in the initial Fourier
transform, has norm bounded by its amplitude bound
through six $\xi$ derivatives times $C r_0^{-C}$.
Indeed the kernel of its product with its adjoint
is bounded by
\[
      C r_0^{-C} B^2 L^3 (1+L|x-x'|)^{-4}
\]
if $B$ is that amplitude bound. Integrate in $\xi$
using \eqref{e:large-mixed}, and then apply the
integral norm estimate. This argument works directly
on the measurable output set. Absolute errors in
the symbol need only pay the factor $O(L^{3/2})$
by Cauchy--Schwarz.

With the normalization at $N$ used for the central
band, \eqref{e:large-energy} at $t_i$ now bounds
each term by
\begin{equation}\label{e:large-sum}
 C_{m,j} r_0^{-M}
      (r_0^m+L^{-1/4})\,
      \sup_x(L/N)^{m+j-\beta(x)}
                   \min\{1,(N/L)^{m+j+10}\}.
\end{equation}
Increase the absolute $M$ for the cost of propagation
to $t_i$. For absolute parametrix errors without an input
annulus restriction we need only use $L/N\le
N^{1/(m+l)}$ when $L>N$. Up to this size the change
in derivative normalization costs at most $N$, so
the absolute errors of order $L^{-10}$ suffice.
For $L/N>N^{1/(m+l)}$ repeat the crude final plane
estimate without angular gain. Use
$C(1+K_*+A)(m+l)$ further orders in
\eqref{e:large-energy}, with a sufficiently large
absolute $C$. The gain in $N/L$ then pays the entire
fixed loss and the sum tends to zero. This uses
only high derivatives of the smooth truncation.

The $L$ sum in \eqref{e:large-sum} is geometric on
both sides of $N$. Since $L\gtrsim\lambda^{1/4}$,
take $a M<1/32$ and $m>M+3$. The $r_0$ sum is
bounded, with contribution $O_m(r_*^2)+o(1)$
from $r_0\le r_*$. In the full reading
\eqref{e:large-reading}, restore $N^{1-s}$ and use
$j=l$ for $N\le\lambda$, $j=0$ above. For an
octave of unit norm in $\Lambda^s v$ this gives
\[
           C_s\sup_x(\lambda/N)^{d-1+\beta(x)}
                                 \min\{1,(N/\lambda)^l\}.
\]
Here the difference segments lie in the larger
region and variation of normalizing powers along
them is $1+o(1)$. The errors tending to zero before
this final change of normalization are multiplied
by the same summable bound. This proves the first
estimate of \eqref{e:octave-small} with a cutoff
supported in $E_w$ and one on $E$. On the subset
where every translated point belongs to $E$,
\eqref{e:last-small} proves uniform convergence
to zero, since $H_0 T/6>(d+5)\log\lambda$.
The remaining set has measure tending to zero by
translation continuity and compactness. This proves
the second estimate of \eqref{e:octave-small}.

It remains to identify the two graphs in the pairing.
As in the proof of Proposition~\ref{p:octave} we can
restrict to the set $E$ on output, with arbitrarily
small error, and keep finitely many octaves of $N,L$
about $\lambda$ and a fixed positive lower angular
cutoff. Take $\lambda$ itself as the frequency unit
there. We can use the actual coefficients on all
fixed regular pieces and on the last interval in
the phases, by the comparison to the prescribed
inverse powers of $\lambda$. On the latter interval
the change in the ray maps and phases is controlled
by the differential bounds above. For the following
phase comparison take a fixed signed branch.

For an endpoint $y_\nu(t,x)$ of the segment built
at each time $t$, \eqref{e:lax} and the centring
equation give
\begin{equation}\label{e:large-endpoint}
       \frac{\dd}{\dd t}y_\nu(t,x)
              =-\nu X(t,y_\nu(t,x))+O(e^{-H_*t/5})
\end{equation}
on $E$, since $q=-\nu$ at $z=\nu$. This is the
reason for using the centred interval. For the
light phase with \eqref{e:large-sign},
\eqref{e:large-hamiltonian} gives
\[
  \frac{\dd}{\dd t} S(t,y_\nu(t,x),\xi)=O(e^{-H_*t/8}).
\]
At the matching end, therefore,
\begin{equation}\label{e:large-phase}
    S(T,y_\nu(T,x),\xi)
          = S_\infty(x,\xi)+O(e^{-H_*T/8}) .
\end{equation}
The error is smaller than $\lambda^{-5}$ for the
chosen constants. Without this estimate the phase
change over the remaining length of the cone would
generally be much larger than a wavelength.

The limiting phase has smooth extensions through
all the required fixed low orders. To verify this
directly, use the extended mixed problem in the
proof of \eqref{e:large-mixed}. As $T\to\infty$ the
outgoing endpoint condition on the bounded radial
position has exponentially decreasing influence at
any fixed earlier time. Indeed compare two final
times $T'\ge T$. The change in the radial condition
at $T$ is bounded, and its backward propagation to
$t$ costs $C e^{-0.8(T-t)}$. The feedback to the
covector has integral $O(e^{-cT})$ by the integrable
exponential bound on the derivatives of the second
equation. Absorb the mixed terms by the same
contraction. This gives convergence in the extended
phase, and in lower derivatives by interpolation
from the uniform bounds. This proof also identifies
the limiting covectors at both ends over $E$,
since $\partial_x y_\nu=I+o(1)$ and the gradients
of the finite phases are the physical covectors.
The mixed differential is arbitrarily close to
identity on starting sufficiently late at fixed
angular cutoff. The limiting transformation thus
has precisely the canonical graph of propagation
to the limiting label. Its extension away from $E$
will only be used to describe this graph in local
coordinates.

On these fixed cones the coefficients in the
normalized wave formulas converge in operator norm
to the ones evaluated with \eqref{e:large-phase}
and \eqref{e:segment-limit}. For the amplitude
errors, uniform convergence in value with uniform
bounds through six covector derivatives suffices,
by interpolation through four derivatives and the
kernel estimate after \eqref{e:large-mixed}. For
the phase replacement use \eqref{e:large-phase}
directly with Cauchy--Schwarz. The other end,
stationary and interior contributions tend to
zero in norm by the same kernel estimate. This
argument allows limiting amplitudes merely continuous
in $x$ on $E$ with these covector bounds. One can
approximate them by smooth amplitudes in the kernel
estimate, for example by interpolation on small
spatial patches after local extension in the
covector. For a finite difference on $E$ omit the
vanishing measure where some translate is outside
$E$, using the uniform single term bound. Taylor
expansion of the extended limiting phase and
continuity of the rows give the multiplier
$(e^{iv_0\cdot\eta}-1)^l$.

Compose with the regular graphs to $t_i$ as in
Section~\ref{s:longitudinal-finite}. Their invariant
matrix already accounts for the change of ray
density. The additional maps $x\mapsto y_\nu$ have
Jacobian tending to one, and the mixed determinants
converge by the same comparison. The first Fermi
derivative on the input supplies $|\xi_\pm|^{1-s}$
in the normalized coordinates. The $m$ contractions
give $(i b\cdot\eta)^m$ and the segment supplies
$|b\cdot\eta|^{-\beta}$ times the nonzero screen row.
Thus one obtains \eqref{e:octave-row}, including the
graph norm and wave formulas there. At the two
specified inverse images one can remove the angular
and frequency cutoffs by summing their symbols.
Indeed each fixed ray off $b\cdot\eta=0$ is in a
finite number of overlapping bands and the transport
is independent of the intermediate time. The omitted
ranges have arbitrarily small norm by
\eqref{e:large-sum} and the octave bound. As usual
one may shrink the support to small neighbourhoods
of the inverse images of the test, by nonstationary
phase on the regular graphs and approximation of
$\one_E$ in $L^2$ against a bounded test. This is
the pairing assertion of Proposition~\ref{p:large-octaves}.

For clarity the choices in the proof are compatible
in the following order. Fix the absolute losses of
Theorem~\ref{t:fast-centre}, Proposition~\ref{p:last-small}
and the fixed symbol orders of
\eqref{e:segment-gain}. Choose $A$ by the power in
\eqref{e:large-tame} with $K_*=100(d+10)$, then $d$
large for \eqref{e:large-times}, and $U_0$ large.
Choose $C_0$ in \eqref{e:large-start} for the low
flow bounds and fix the parametrix orders for the
energy losses in \eqref{e:large-energy}. All the
angular losses in the summation are now fixed.
Take $a,\rho,\theta$ small in that order, then fix
the low reserve, the accuracy in the neighbourhood
construction and its Taylor orders. Only at this
point is it necessary to take $s$ sufficiently large.
The transverse estimate \eqref{e:fast-small} in
the proof of Theorem~\ref{t:fast-centre} uses only
the absolute low orders of the energy proof there.
All higher transverse bounds used here follow from
the ordinary derivatives in that theorem. In
particular no parameter choice requires an upper
bound for $u$. This completes the proof of
Proposition~\ref{p:large-octaves}.
\section{A ball defined by bounded weak derivatives}
\label{s:bounded-jets}

Radiation at arbitrarily high frequencies can also be
protected by an integer number of ordinary derivative
bounds. At this regularity the initial energy of a
whole octave, in the norm \eqref{e:octave}, necessarily
tends to zero. We concentrate the radiation on small
subsets of the initial surface. We will have to find
these subsets after propagation to a set of observers
which may have empty interior.

Use the relative topology of the vacuum constraints in
\begin{equation}\label{e:bounded-jets}
          W^{s,\infty}(\TT^3)\times W^{s-1,\infty}(\TT^3).
\end{equation}
At the highest orders the bounds are essential suprema.
Write $J_s d=(\partial^s\gamma,\partial^{s-1}K_{\rm g})$
for the two arrays of ordered derivatives in the flat
coordinates.

\begin{theorem}\label{t:bounded-jets}
For $\epsilon>0$ and all sufficiently large finite
integers $s$ there is a nonempty relatively open ball
in \eqref{e:bounded-jets} with the following property.
For each member there is a compact set of limiting
labels of relative volume greater than $1-\epsilon$
in which a dense $G_\delta$ has infinitely many
complete eras of ordinary Bianchi II transitions.
In every nonempty relative open subset these labels
have Hausdorff dimension three. Each of them is reached
by incomplete timelike and null geodesics with these
transitions and with $|\II|\to\infty$. Their initial
physical velocity may be prescribed. The data have
no local spacetime Killing fields at the initial surface.
One can also take a ball at mean curvature $-1$.
\end{theorem}

We first show that the family of distributions of
observers in Theorem~\ref{t:main} can be taken compact
in the sense needed to test it on small subsets.
We then give the wave measurement in a form involving
only $J_s d$ at the initial surface. Finally we construct
one centre of the ball by successively inserting waves
on sets of decreasing volume.

\subsection{A family of distributions on the initial labels}

Use the data of Theorem~\ref{t:main} in a smaller
neighbourhood of a smooth seed $d_0$, and write $\dd x$
for normalized coordinate volume. There are densities
$g_d$ with the following properties, uniform in this
neighbourhood.
\begin{enumerate}
\item $0\le g_d\le C$, and the family is relatively
compact in $L^1(\dd x)$.
\item $G_d=\supp(g_d\dd x)$ has initial volume fraction
greater than $1-\epsilon$. At every point of $G_d$
the alternative, with the geodesic conclusions, of
parts 1 and 2 of Theorem~\ref{t:main} holds.
\item The terminal labels in $G_d$ are covered by
countably many relatively closed sets with uniform
last tube estimates on each.
\end{enumerate}
The uniformity in the last assertion is for fixed
bounds on the time of the last entry, the regular
regions up to that entry, the tube constants and a
compact set of final parameters separated from the
exceptional values. The union may use all such bounds.

Here are details about compactness. In an initial sampling
ball take the position distributions of
Proposition~\ref{p:sampling}, including stops. Cut a
record at its first $Q\ge L$ or at a stop, whichever
comes first. At a cut with $Q\ge L$ take normalized
volume on the new sampling ball, as in the construction.
The position distribution before any further restrictions
has density $g_{d,L}'$. For fixed $L$ these densities
form a relatively compact family in $L^1$. Indeed
\eqref{e:increments} bounds the number of charts and
all scales for each individual history. After fixing
the earlier choices, the last volume is on a ball, or a
stopped block, pulled back by the finite sequence of
position changes. The side lengths have positive lower
bounds. The changes and inverses have uniform bounds
through two derivatives on the required sets, by
\eqref{e:projection} and the finite scale estimates.
One can use the original cubes for a stop, since that
decision is for a whole block. The bounds give a common
$L^1$ translation modulus, by the Jacobian formula
on the interior and the volume of a boundary strip.
Integration over the earlier choices preserves this
modulus. In particular no regularity in the parameter
deciding between a wait and a passage is needed.

The final distribution has density $g_d'$ with
\[
     g_d'\le(1+\epsilon_L)g_{d,L}',\qquad
      \int(g_{d,L}'-g_d')\,\dd x\le\epsilon_L ,
                      \qquad \epsilon_L\longrightarrow0 .
\]
Indeed the first inequality on each remaining ball
follows by iterating \eqref{e:return-volume}, the second
by summing the losses starting at $L$. They pass to
the original coordinates by integration and weak limits.
Thus convergence is uniform in $L^1$. Take the finite
weighted sum over initial balls as in
Section~\ref{s:volume}, and multiply by
$\one_{\mathcal A}(Y)$ with $\mathcal A$ a compact
subset of the allowed angles at arbitrarily small
additional cost. This preserves relative compactness.
Approximate the indicator in length by continuous
functions and use \eqref{e:volume-angle} and the
uniform $C^1$ bound on $Y$. We can also restrict
to fixed compact inner parts of the initial balls.
The volume assertion follows as in
\eqref{e:dominate-reference}, starting with a smaller
loss there.

We explain the use of the support in this argument.
A limit of these surviving positions has records
through each finite scale, allowing the closed margins
of the estimates. To see this, take limits successively
on finite prefixes, fixing the discrete choices including
the transition or wait. At bounded scales the times,
units and inverse coordinate bounds are finite and the
centres range over compact sets. The normalized frames
and solutions on smaller balls converge after passage
to subsequences by the estimates on the larger balls
and finite time uniqueness. The boundary strips and
the projection bounds in Section~\ref{s:sampling}
leave the limiting position in the evolution charts.
The estimates on the fields, the error bounds in the
comparisons, and the strict crossing tests persist,
using the slack in the block tests. Equality in a
decision about which grid to use requires no new
estimate. The angle is in $\mathcal A$, so the strict
arithmetic margins used to exclude stops persist as
well. A diagonal choice now gives the same alternative
at the limit. The geodesic estimates use just these
bounds on the charts and the prescribed angle gaps.
This proves the support assertion.

At a terminal point take the last tube of
Section~\ref{s:terminal-tube}. Use a common later base
time on each piece, rotating the local initial frames
in finitely many charts if needed. Taking relative
closures with fixed bounds gives the same tube on
slightly smaller balls. Indeed on each finite time
interval one has continuous dependence, and the
exponential convergence and the compact velocity
bounds pass to the limit. One may include bounds on
the regular slabs and a lower margin for their domains
in this exhaustion. This proves the third assertion.

\subsection{Testing on a part of the support}

We allow a further deletion at any stage of the argument.
For $0<t<3$ rational let $U$ be any union of open
coordinate balls with radii $r_i$ satisfying
$\sum_i r_i^t\le1$. Include the empty union. The family
\[
                   g_{d,U}=g_d\one_{\TT^3\setminus U}
\]
still has a common $L^1$ translation modulus for each
fixed $t$. Indeed balls of radius below $r$ have total
volume at most $Cr^{3-t}$ and the remaining balls
are bounded in number by $r^{-t}$. Apply the boundary
strip estimate to these and use boundedness of $g_d$.
This observation will give the dimension assertion.

Suppose the support of $g_{d,U}\dd x$ has a nonempty
relatively open part on which the labels are terminal
with uniform tube bounds.
Localize to a small coordinate ball in this part and
let $g=\chi g_{d,U}$ for a nonnegative smooth cutoff of
compact support there, with positive integral. We
use the compact set $E=\supp(g\dd x)$. Every relative
open part of $E$ has positive volume. The centre
estimates of Lemma~\ref{l:centre-orders} and
Theorem~\ref{t:fast-centre} hold throughout $E$ here.
In their proofs take secants at density points at
each order, then extend the estimates at finite time
by continuity. The density points are dense in $E$.
Uniform convergence identifies the limits of the
derivatives. The same argument works on passing
to smaller open balls meeting the support.

Use $\mathcal P_\lambda$ and the two graphs of
Proposition~\ref{p:octave} or~\ref{p:large-octaves},
according to the ratio. Write $R_\pm$ for the rows
in \eqref{e:octave-row} and
\[
                 v=(\gamma-\gamma_0,
                      \Lambda^{-1}(K_{\rm g}-K_{{\rm g},0})) .
\]
In the ambient chart of Section~\ref{s:dyadic} this
argument gives exactly $d$, by uniqueness in the
chosen complement. Take a real phase $\psi$ with
$b\cdot\dd\psi\ne0$ and write
\[
      (y_\pm(x),\xi_\pm(x))
         =\Gamma_\pm^{-1}(x,\dd\psi(x)),\qquad
       j_\pm=|\det\partial_x y_\pm|
\]
for the two inverse graphs. We work locally where the
projections to position at the initial surface and at
the finitely many regular joins are nonsingular on
both graphs. Shrink the patches to have injectivity.
Use smoothness through a sufficiently high fixed
number of orders for phases, including local extensions
from $E$. For a unit covector $e$ use the norm one
map on the two arrays
\[
       A(e)(H,L)=\left(
             (-\mathrm i)^s H(e,\ldots,e),
             (-\mathrm i)^{s-1} L(e,\ldots,e)\right),
\]
identifying vectors and covectors in the flat metric.

\begin{lemma}\label{l:bounded-test}
For a smooth cutoff $a$ supported on the phase patch
one has, with locally constant phase factors
$|\omega_\pm|=1$,
\begin{equation}\label{e:bounded-test}
   \sum_{\pm}\omega_\pm
        \int e^{-\mathrm i\lambda\psi(x)}a(x)g(x)
                \sqrt{j_\pm}\,R_\pm
       A\left(\frac{\xi_\pm}{|\xi_\pm|}\right)
               J_s(d-d_0)(y_\pm(x))\,\dd x=o(1).
\end{equation}
This is uniform at bounded norm \eqref{e:bounded-jets}
and bounded tube and regular propagation constants,
with the phase patches, derivatives, cutoff norms,
inverse bounds and strict margins also fixed.
In particular the choices may range over a countable
exhaustion by such bounds.
\end{lemma}

\begin{proof}
First
\[
    \int e^{-\mathrm i\lambda\psi}a g\,\mathcal P_\lambda\,\dd x
                                      \longrightarrow0 .
\]
Indeed if all the difference translates lie in $E$
the uniform pointwise estimates in the proofs of the
two propositions apply. On points of $E$ for which
$x+h\notin E$, $\|g\|_2$ restricted to these points
is bounded by $\|g(\cdot+h)-g\|_2$. Relative compactness
in $L^1$ and boundedness give a common $L^2$ modulus.
Now use the uniform $L^2$ bound of \eqref{e:octave-small}.
The same estimate permits removal of the missing
translates in the graph calculation. Equivalently,
move the differences to the test and replace translated
densities by $g$, using the single term estimate
on the retained octaves.

We give details of uniformity in passing to the
graphs. The octave bounds and angular estimates in
Sections~\ref{s:longitudinal-finite}
and~\ref{s:large-octaves} discard the tails with
arbitrarily small norm uniformly under the fixed
bounds. On each of the remaining finitely many pieces
use the limiting phase and amplitudes on $E$ before
taking the adjoint. These replacements are in operator
norm on this set. In particular the small phase error
in \eqref{e:large-phase} is needed only on $E$.
The phases extend to a neighbourhood by the respective
centre estimates. The amplitudes on the fixed cones
can be approximated there, in the norm calculation,
by smooth amplitudes with fixed derivative bounds
for fixed approximation error. Indeed their low
covector derivatives have a common spatial modulus
on $E$. Truncate the converging transports at a fixed
late time, using the uniform exponential errors and
the centre bounds, and use finite time continuity
with bounded derivatives up to this time. Alternatively
interpolate their values over small spatial patches
with the covector bounds of the kernel estimates.
Consequently each retained graph can be used on the
whole small patch with uniform $L^2$ bound, before
multiplication by $g$. Replace $g$ there by a smooth
approximation in $L^2$ with uniform derivative bounds,
using the translation modulus. These arguments do
not require the volumes of neighbourhoods of $E$ to
converge uniformly to its volume.

Apply the adjoint wave formula \eqref{e:graph-wave}
to the resulting test. The inverse wave at $y_\pm(x)$
has phase $\psi(x)$ by homogeneity, covector $\xi_\pm$
and amplitude with factor $1/\sqrt{j_\pm}$. The
change back to $x$ in the integral gives $\sqrt{j_\pm}$.
Only the indicated nonzero covectors contribute,
so the finite cutoffs can be summed there. The
errors in stationary phase are uniform on the
bounded patches, and all approximations can now
be removed by the same norm bounds. The multiplier
recovering $\Lambda^s v$ from $J_s(d-d_0)$ on nonzero
frequencies has principal symbol $A(\xi/|\xi|)$.
Indeed the sum of the squares of the ordered monomials
of degree $k$ is $|\xi|^{2k}$. Apply this multiplier
on the test side as well. The constant Fourier mode
is negligible by the frequency restriction.
This gives \eqref{e:bounded-test}.
\end{proof}

\subsection{Changing the highest derivatives on small balls}

We next construct constrained data with a prescribed
sequence of incident waves. We give the local details
since an elliptic projection of order zero need not
preserve bounded functions.

Write $\mathcal C$ for the constraint map, optionally
including the mean curvature equation. Use a fixed
smooth complement as in \eqref{e:kernel}. Fix
$0<\alpha<1/2$ and write $|\,\cdot\,|_r$ for
$C^{r,\alpha}\times C^{r-1,\alpha}$ on data and
$C^{r-2,\alpha}$ on the constraints with
$C^{r-1,\alpha}$ on the additional equation.
At a smooth constrained datum $d'$ in our neighbourhood
a smooth change $u$ small in a fixed low order $r$
can be corrected by $v$ in the complement with
\begin{equation}\label{e:jet-correction}
    |v|_s\le C_{d'}\left(
     |\mathcal C(d'+u)|_s+
        (1+|u|_s)|\mathcal C(d'+u)|_r\right).
\end{equation}
Here $r$ is sufficiently large, fixed before $s$.
Indeed the smooth inverse of the linearized map on
the complement acts in both pairs of spaces by
elliptic estimates. For the two constraints one can
use \eqref{e:right-inverse} with the fixed seed
coefficients in the complement, and for the extra row
also the scalar elliptic inverse of Section~\ref{s:lift}.
The coupled principal symbol stays invertible in the
neighbourhood. The Sobolev inverse and elliptic regularity
therefore give the H\"older inverse. Solve first at
order $r$, giving $|v|_r\le C_{d'}|\mathcal C(d'+u)|_r$.
At order $s$ the terms beyond the fixed differential
in the equation for $v$ cost at most
\[
   C_{d'}\big((|u|_r+|v|_r)|v|_s+|u|_s|v|_r\big)
\]
by the product inequality, giving \eqref{e:jet-correction}.
One can first differentiate the elliptic equations for
the complement variables successively to obtain
smoothness. The leading coefficients remain close at
low order, so the same absorption works at each order.
The constants here may depend on the current smooth
datum. Only the low order neighbourhood for invertibility
at the seed has to be fixed throughout.

We describe a local operation on $J_s(d'-d_0)$. Set
$0<\sigma\ll1$ and keep $d'-d_0$ sufficiently small
in $C^{s-1}\times C^{s-2}$ compared with $\sigma$.
At a point $y$ retain the two homogeneous Taylor terms
of degrees $s,s-1$ in the difference. Within error
$\sigma/10$ in their top derivatives they can be
taken in the kernel of the frozen principal constraints
at $d'(y)$. Indeed differentiate the equations at
$d'$ and $d_0$ through $s-2$ orders, and the trace
through $s-1$. All remaining differences are small
by the assumed lower order bound. The fixed dimensional
linear equations have constant rank by a change of
orthonormal basis, giving the assertion.

In these equations the metric term satisfies the
principal scalar curvature equation and the second
form term satisfies
\[
   \Div k-\dd\tr k=0,\qquad
          \tr k=0\quad\text{if the trace is prescribed},
\]
with the frozen metric. For either system $P(\partial)$
each homogeneous polynomial solution $H$ is
$Q(\partial)F$ for a homogeneous polynomial $F$,
where $Q$ is homogeneous and $P Q=0$. To verify
this set
\[
       Q(\xi)=\det(PP^t)I-P^t\adj(PP^t)P
\]
with real polynomial symbols. All terms have the
same degree, also with the trace row of order zero.
The kernel of multiplication by $Q^t$ on polynomial
columns is precisely the range of multiplication by
$P^t$. Indeed this holds over the rational functions
since $P$ has full rank at every real $\xi\ne0$.
The rational coefficients in that range representation
have no poles, since $P$ has full rank even at every
complex $\xi\ne0$. For the scalar row this follows
from $\xi\otimes\xi-|\xi|^2 I\ne0$, using the bilinear
square. For the other rows
$\Sym(\xi\otimes z)$ cannot be a nonzero multiple
of the identity, by rank, and it vanishes only if
$z=0$. Thus the coefficients are polynomials by
cancelling irreducible factors. Dualize degree by
degree with the pairing for which differentiation is
adjoint to multiplication to get the asserted formula.
The polynomial inverses on their ranges have uniform
bounds by using orthonormal coordinates.

Choose a ball of radius $R$ about $y$. Multiply each
potential $F$ by a cutoff $\chi$ between zero and one
equal to one in radius $R e^{-L}$ and supported in
radius $R$, with
\[
             |\partial^i\chi(z)|\le C_i L^{-1}|z-y|^{-i}
                                       \quad(i\ge1).
\]
Use a smooth function of the logarithmic radius,
$L\ge1$. Subtract the resulting $Q(\partial)(\chi F)$
from the datum. Its top derivative is that of $H$
times $\chi$, up to $C\|J_s(d'-d_0)\|_\infty/L+
C\sigma/L$, by homogeneity. We can do this on
arbitrarily many disjoint balls of the same radius.
Hold $L$ fixed and take $R$ small. The variation of
the previous jets across each ball is arbitrarily small.
At order $s$ the H\"older norm of the total change
is $O_{d',L}(R^{-\alpha})$ and at order $r$ it is
$O_{d',L}(R^{s-r-\alpha})$. These bounds are independent
of the number of balls, by extending the individual
changes by zero. The constraint error in $|\,\cdot\,|_s$
is $O_{d',L}(R^{1-\alpha})$. In fact the principal
terms at the centre vanish on each entire change,
the coefficient differences cost a factor $R$,
and lower terms have at least one spare power of $R$.
The low order error is $O_{d',L}(R^{s-r-\alpha})$.
Thus the correction in \eqref{e:jet-correction} tends
to zero even at order $s$.

Consequently if the original top arrays have norm
at most $M\sigma$, $M\ge2$, we can reduce their norm
to $\sigma/2$ in all the inner balls, increasing
the overall bound by at most $\delta\sigma$ for
arbitrarily small $\delta>0$. First choose $L$ large
in terms of $M,\delta$, then take $R$ small. In the
annuli use the convex combination of the original
top derivative and the one with its polynomial
removed. The change at one lower order can be made
arbitrarily small. Its $J_s$ norm in $L^2$ is bounded
by $C M\sigma$ times the square root of the total
outer volume, plus an arbitrarily small error.

\subsection{Choosing waves on a grid}

We use a countable list of small coordinate balls $B$
on the initial surface, real quadratic phases $\phi$
with $1/2<|\dd\phi|<2$ on $\overline B$, and complex
pairs of symmetric tensors of norm at most one.
Take a dense list with rational parameters, repeating
every choice infinitely often. At step $j$ we will
use the indicated ball and a grid of mesh $h_j$,
with outer balls of radius $\rho_j h_j$ about the
grid points in $B$. Keep only balls contained in $B$,
taking $\rho_j<1/10$. In each outer ball perform
the operation above with $\delta=2^{-j}$, using $L_j$
large. Put
\[
              \theta_j=\rho_j e^{-L_j}/4 .
\]
Inside the cleared region put the same smooth envelope
$w_j$ on each ball, between zero and one, supported
in radius $2\theta_j h_j$ and equal to one in radius
$\theta_j h_j$. Let $a_j^0$ be the sum of translates
of a fixed nonnegative smooth bump of height one
and positive integral, scaled to radius $\theta_j h_j$
on this same grid.

With $d_j'$ the smooth constrained datum just obtained,
project the listed tensors onto transverse trace free
pairs in the metric of $d_j'$ at $\dd\phi$.
Call the result $(H_j,K_j)$, using physical second
form coordinates. Add the wave
\begin{equation}\label{e:bounded-wave}
   u_j=\sigma w_j\Re\left[e^{\mathrm i\lambda_j\phi}
     \left(\lambda_j^{-s} H_j,\lambda_j^{1-s} K_j\right)
                                       \right].
\end{equation}
Here $w_j$ denotes the whole envelope, zero off the
indicated balls. Take $\lambda_j$ arbitrarily large
after the grid has been fixed. The leading constraint
terms vanish by the polarization. Thus the
$|\,\cdot\,|_s$ error in the constraints is
$O_j(\lambda_j^{-1+\alpha})$, the low order error
$O_j(\lambda_j^{r-s+\alpha})$ and $|u_j|_s=O_j(\lambda_j^\alpha)$.
Equation \eqref{e:jet-correction} gives smooth
constrained data $d_j$ with
\[
          |d_j-d_j'-u_j|_s\longrightarrow0
                         \quad(\lambda_j\to\infty).
\]
The wave has top derivatives bounded by $C_s\sigma$
independently of the step, since every derivative
falling on the envelope or a coefficient saves a
power of $\lambda_j$. Take the first bound for $M$
greater than $C_s+4$, and allow the summable increases
$2^{1-j}$ in $M$ for the two operations. Each new wave
is supported where the previous difference from
$d_0$ has top derivatives at most $\sigma/2$.

We specify the order of choices, including the
uniformities needed when we select an observer.
At step $j$ take $\rho_j$ so small that the total
change in $J_s$ in $L^2$ is as small as desired for
all the preceding steps. This is possible since
the total outer volume is at most $C\rho_j^3$.
After fixing $L_j$ take $h_j$ sufficiently small,
then $\lambda_j$ sufficiently large. Keep changes
in $C^{s-1}\times C^{s-2}$ summably small, with sum
as small as desired. In particular the uniform
neighbourhood and the polynomial approximation
used above apply at every step. We can and do obtain
a limit $d^\circ$ in $H^s\times H^{s-1}$ with
\begin{equation}\label{e:bounded-tail}
 \|J_s(d^\circ-d_j'-u_j)\|_2\le 2^{-j}\sigma\theta_j^3 .
\end{equation}
For instance use half the allowance at the insertion
and a geometric sum for all later steps. The uniform
bounds pass to weak derivatives of $d^\circ$, and
the vacuum equations pass to the limit.

There are two further requirements at these choices.
We record them explicitly to allow sets of observers
depending on the final datum.
\begin{enumerate}
\item For any fixed phase patch as in
Lemma~\ref{l:bounded-test}, either sign and any fixed
smooth nonnegative $a$ supported where $y_\pm(x)$
is in the interior of the listed ball, we require
\begin{equation}\label{e:bounded-sample}
  \int a(x)g(x)a_j^0(y_\pm(x))\,\dd x
   =\theta_j^3\left(c_0\int a(x)g(x)\,\dd x+o(1)\right)
\end{equation}
along the repetitions, where $c_0>0$ is the integral
of the unit bump in Euclidean coordinates. For each
fixed $\theta_j$ this follows as $h_j\to0$ by averaging
on cubes after changing to $y_\pm$. The input densities
after this change are relatively compact in $L^1$
under fixed bounds on the cutoff, the coordinate
maps and inverses through order two and the separation
from the edge. Indeed approximate $g$ in $L^1$ first,
then use the derivative and Jacobian bounds. The
averaging error is therefore uniform. Choose $h_j$
to give absolute error at most $2^{-j}\theta_j^3$
for bounds up to $j$.
\item Use the cutoff $a(x)a_j^0(y_\pm(x))$ in
Lemma~\ref{l:bounded-test}. On all patches with fixed
bounds we require the error to be $o(\theta_j^3)$.
Require the same for the integral in that lemma with
$J_s(d_j'-d_0)$ in place of the displayed input,
and for terms from \eqref{e:bounded-wave} with
a nonstationary difference of phases, omitting the
factor $\sigma$. In the latter two cases use a positive
lower bound on the phase gradient. These choices are
possible by increasing $\lambda_j$ with everything else
at the step fixed. Indeed for fixed $j$ the extra
smooth factors, including $d_j'$ and the envelopes,
have finite bounds. For nonstationary phase use the
same smooth approximations of $g$ and of the rows
as in Lemma~\ref{l:bounded-test}, followed by one
integration by parts. Include also the errors from
differentiations off the phase of the wave. Use the
first $j$ sets of bounds in an increasing exhaustion,
with absolute accuracy $2^{-j}\theta_j^3$, allowing
the additional cutoff costs of this step.
\end{enumerate}
In both choices use the first $j$ rational exponents
$t$ in a fixed enumeration, with all the allowed
deletions for each of them.
In these choices the bounds on the unknown data are
those of a fixed ball about the seed at order $s$,
chosen in advance to contain all the constructed
data and their small perturbations. The other bounds
can be taken integral, including the numbers of regular
joins, inverse lower margins and derivative bounds,
using smaller coordinate patches as necessary.
The conclusions thus apply to each fixed admissible
test on the eventual solution.

\subsection{The two projections of a test wave}

\begin{proof}[Proof of Theorem~\ref{t:bounded-jets}]
Take the relative open ball
\[
          \|d-d^\circ\|_{W^{s,\infty}\times W^{s-1,\infty}}
                                      <\delta_0\sigma
\]
with $\delta_0>0$ to be chosen. Suppose there is a
nonempty terminal patch with uniform tube bounds as
above. At a point $x_*$ of the support choose a final
covector $\eta$ with $b\cdot\eta\ne0$. Choose the
second derivative of the final phase to make both
initial projections and all regular joins nonsingular.
For each of the finitely many symplectic differentials
with top blocks $A_1,B_1$, $\det(A_1+tB_1)$ is a
nonzero polynomial. Indeed $A_1B_1^t=B_1A_1^t$ and
$A_1A_1^t+B_1B_1^t>0$, so $t=\mathrm i$ gives an
invertible matrix. This proves the choice with a real
scalar Hessian.

Among the two branches select the larger of
\begin{equation}\label{e:bounded-size}
             \sqrt{j_\pm}\,\|R_\pm(x_*,\eta)\| .
\end{equation}
Here use any common nonzero difference multiplier.
By homogeneity, scaling the entire phase preserves
the ratio, including the Jacobians. Arrange that
the selected initial covector has length one, and
choose $v_0$ so the difference multiplier is nonzero
at this scale. Write $*$ for this branch, $o$ for
the other and $A_*>0$ for the larger number.

The final phase can be taken to come exactly from
a listed incident quadratic phase on branch $*$.
Indeed first transport the final phase back, using
the graph extensions in the proof of
Lemma~\ref{l:bounded-test}. Take its quadratic jet
at the incident point and transport forward.
This gives the same final covector and Hessian.
The phase values agree along the graph by homogeneity.
Small perturbations of the incident quadratic
coefficients preserve all the strict projection
conditions, with the corresponding changes of
the initial point over $x_*$. Thus we may use the
rational list. On a small patch the new phase satisfies
\[
                \psi(x)=\phi(y_*(x)),\qquad
                  \dd\phi(y_*(x))=\xi_*(x).
\]
Both quantities in \eqref{e:bounded-size} are
at most $2A_*$ on this patch.

Use the uniform constant $c_*$ of Section~\ref{s:dyadic},
decreased if necessary. At the selected unit incident
covector we may take a transverse trace free pair
of norm at most one with response at least $c_* A_*$
including $\sqrt{j_*}$, and with the other time
polarization zero. In fact the constraint projection
is the identity on these pairs at principal order.
Choose the listed pair close to this one and the ball
$B$ sufficiently small. The projections defining
$H_j,K_j$ change the desired pair by arbitrarily
little, uniformly in the repetitions. Here all the
metrics can be kept sufficiently close in low order
to the one seed, by the choices before and during
the construction. This closeness is needed only in
terms of $s$ and the fixed initial projection bounds,
since the downstream amplification is included in
\eqref{e:bounded-size}.

Take $a\ge0$ with $\int ag>0$ supported on a smaller
patch. In \eqref{e:bounded-test} use the amplitude
$a(x)a_j^0(y_*(x))$ on the repetitions of this choice.
Write $I_j$ for its integral against $g$. By
\eqref{e:bounded-sample}, $I_j\ge c\theta_j^3$.
On this support $w_j(y_*)=1$. For the positive phase
of the wave the contraction $A$ on $J_s$ gives,
apart from the exponential and $\sigma/2$,
\[
             (|\xi_*|^s H_j,|\xi_*|^{s-1} K_j)
\]
up to the derivative errors already reserved.
By the choices at $x_*$ and continuity, after a
constant rotation in the complex plane its contribution
has real part at least $\sigma c_* A_* I_j/4$.
The conjugate has nonstationary phase.

If the two inverse phase points were different at the
original choice, the other branch has either no support
or a nonstationary phase difference. For the conjugate
one also uses that the opposite time branch takes the
opposite incident covector to the opposite final
covector, by uniqueness of light propagation.
Take the approximations close and the patches small
enough to preserve these separations. In the coincidence
case the conjugate is still nonstationary. The other
positive phase has response at most
$\sigma c_* A_* I_j/20$ in modulus, by the vanishing
polarization at coincidence, $0\le w_j\le1$ and
continuity. This bound needs no separation of phases.

By \eqref{e:bounded-tail} and the Jacobian bounds,
the cost of the later insertions and the present
constraint correction is $o(\theta_j^3)$. The smooth
input $d_j'-d_0$ and all nonstationary terms have
this same bound by the frequency choice.
Finally the arbitrary perturbation costs at most
\[
                         C_s\delta_0\sigma A_* I_j
\]
by the pointwise derivative bound on the two inverse
images. The Jacobian in \eqref{e:bounded-size} allows
the constant here to be independent of the development.
Taking $C_s\delta_0<c_*/10$ contradicts
\eqref{e:bounded-test}.

Thus none of the closed terminal pieces has relative
interior on any of the indicated supports. With the
empty deletion their complement in $G_d$ is the
required dense $G_\delta$ by Baire's theorem and
the alternative on $G_d$. If in a nonempty relatively
open subset the oscillatory labels had Hausdorff
dimension less than $t<3$ with $t$ rational, cover
them by $U$ as above with arbitrarily small total
volume. The support of $g_{d,U}\dd x$ still meets
this open subset. Every point of the support there
is now terminal, contradicting Baire's theorem on
this support. This gives the dimension assertion.
The geodesic and
symmetry statements follow from the initial choice
in Theorem~\ref{t:main}.
\end{proof}

As in the frequency ball, the radius can be taken
small enough that the ball misses the closure of
smooth data in its own norm. Indeed on a repeated
patch with a nonzero projected coefficient, test
the top arrays directly against the incident phase
on the inner grid. The same averaging and tail bounds
give a response bounded away from zero after division
by $\theta_j^3$, whereas a fixed smooth field gives
zero in the limit by increasing the frequencies as
above. In the square integrable derivative norm the
cost of all insertions after any given step tends to
zero with that step.
\contentspart{Stability in remaining time and curvature}
\section{Stability in the two infinite clocks}\label{s:clockballs}

The previous closed ball gives matching on the entire
elapsed lifetime. A shift of the scale of a late Kasner
interval has little effect on elapsed time but can multiply
the logarithm of the remaining time by a fixed factor.
We now compare that factor as well. This requires control
of how long every free interval lasts and of the projection
of the normal momentum onto the fastest direction.

Write $\|v\|_{\rm W}=\sup_m\|Z_m I v\|_1$ for the
Wiener norm of the weighted derivatives, using the base
weights also on the finitely many low modes. Use the
second weight in \eqref{e:ordinary-bounds}. The extra
control will be needed only at a sparse set $\cJ$ of
derivative orders. We can even average it over these orders.
For $z_m=Z_m I v$ use
\begin{equation}\label{e:sparse-orders}
 \|v\|_{t,\cJ}=\max\left(\|v\|_{M,R},
          \sup_{m\in\cJ}\mathcal K(t_m,z_m)\right).
\end{equation}
For weights $\lambda_m>0$ on $\cJ$ put
\begin{equation}\label{e:averaged-orders}
 \|v\|_\lambda=\max\left(\|v\|_{M,R},
 \inf_{z_m=b_m+c_m}
 \max\left\{\sup_{m\in\cJ}\|b_m\|_1,\
          \Big(\sum_{m\in\cJ}\lambda_m\|c_m\|_2^2\Big)^{1/2}
                       \right\}\right).
\end{equation}
The infimum uses separate decompositions at the indicated
orders. It is attained for finite norm by coordinatewise
compactness and Fatou's lemma, which also give completeness.

\begin{principal}[Remaining time and curvature]\label{t:clock-balls}
Fix $p,\epsilon$ and the annuli as in Theorem~\ref{t:ordinary-balls}.
There is an infinite set $\cJ$ of positive integers with
$\sum_{m\in\cJ} m^{-\eta}<\infty$ for every $\eta>0$.
For any $t$ of \eqref{e:near-square} there are weights on
$\cJ$, zero elsewhere, with
\begin{equation}\label{e:order-weights}
 \sum_m\lambda_m=\infty,\qquad
 \sum_m\lambda_m/t_m^2\le1,\qquad
 \lim_{M\to\infty}(\log M)\sum_{M\le m\le2M}\lambda_m=0 .
\end{equation}
For each of $\|\cdot\|_\lambda$, $\|\cdot\|_{t,\cJ}$,
$\|\cdot\|_t$ and $\|\cdot\|_{\rm W}$ there is a closed
ball of positive radius with all conclusions of
Theorem~\ref{t:ordinary-balls}, including a fixed
reference population at every datum. The following
assertions hold for normals and the phase populations of
both masses.
\begin{enumerate}
\item In the clocks of \eqref{e:two_clocks} the matching
satisfies \eqref{e:uniform_match}. For each pair there
is a common limiting translation
$\Delta=\log(a_{\infty,d}/a_{\infty,0})=o(1)$, uniformly
in the pairs. Put
\[
 F=(\theta-\id-\Delta,\ C_d\circ\theta-C_0-\Delta,\
                                     V_d\circ\theta-V_0).
\]
Then uniformly for each fixed $0\le\alpha<1$,
\begin{equation}\label{e:variation-match}
    \sup_{s\ge0} e^{\alpha s}|F(s)|+
       \int_0^\infty e^{\alpha s}|F'(s)|\,\dd s\longrightarrow0 .
\end{equation}
For the folded index alone this holds for every fixed
$\alpha\ge0$. If $\Delta\ne0$ the integral for the time
displacement diverges at $\alpha=1$.
\item The distribution \eqref{e:cdf}, the resolution and
arclength laws of Section~\ref{s:ordinarymatching} and
the interval laws of Theorem~\ref{t:intervals} hold.
For almost every retained launch the accumulation set
of $\log|\II|/\log(\tau_*/\tau)$ is $[2,8/3]$ at
endings and $[2,3]$ over the full history.
\item For two moving data in the ball with distance
tending to zero in $X$ the same comparisons hold with
matched compact sets of relative volume $>1-\epsilon$
on both sides.
\end{enumerate}
\end{principal}

Resolving the wings of the pulses more finely gives
a sharp relation between the accuracy of the signal
and that of the time change. Theorem~\ref{t:clock-cost}
computes the critical variation of the latter from
the passage counts alone and the relative scale
$e^\Delta$. On the same populations the spatial
matching preserves the leading coefficient in
$\log M_m$ by Proposition~\ref{p:clock-growth}.

Use the same centre in all four balls. By
\eqref{e:order-weights},
\[
       \|v\|_\lambda\le\|v\|_{t,\cJ}\le\|v\|_t
                                                   \le\|v\|_{\rm W}.
\]
Thus in the ordinary derivative norm at the same radius
it suffices to multiply the weight at $m\in\cJ$ by
$(1+\log^*m)^\beta$ for any $\beta>1/2$. An arbitrarily
small positive increase in base Sobolev order also suffices
by \eqref{e:power-dual}.

In \eqref{e:averaged-orders} even across a whole interval
of orders $[M,M^a]$ for fixed $a>1$, the extra square sum
costs $o(1)$ times the ordinary norm by dyadic summation.
One can use the ordinary norm
alone on \emph{any} collection of windows $k$ in
\eqref{e:power-dual} with
\[
    \sum_{m\in\cJ:\,m_k/2\le m\le2m_k
              \ \text{for some chosen }k}\lambda_m\le1 .
\]
Indeed take $b_m=0$. Outside the sum the Gaussian estimate
gives $\|z_m\|_2\le C e^{-cm}\|v\|_{M,R}$ for such inputs.
In particular the averaged ball allows perturbations of
infinite $\|\cdot\|_{t,\cJ}$ norm. Choose a rapidly increasing
subsequence of marked orders with total weight of the
enlarged intervals below one, possible by \eqref{e:order-weights}.
In the window nearest each such order $m$ spread a unit
weighted square norm uniformly over $\gg t_m^2$ frequencies.
Its $\mathcal K$ cost is $\gtrsim t_m\to\infty$. The same
construction in gaps of the marked orders separates
$\|\cdot\|_{t,\cJ}$ from $\|\cdot\|_t$. Indeed the indices
$(m/p)^{p/(2p-2)}$, $m\in\cJ$, leave arbitrarily large
$k$ at distance $\ge\sqrt{k}$ from them by dyadic counting.

The chart and affine inverse remain analytic at the same
radius in \eqref{e:sparse-orders} and \eqref{e:averaged-orders}.
Use Section~\ref{s:ordinaryballs} for the term with all
derivatives on the larger frequency, or on the input in
the linear inverse. Convolution by a fixed absolute sum
acts boundedly on both $b_m,c_m$ with the same constant
at every $m$. For a split with $i\ge1$ on the smaller or
difference frequency use ordinary square norms and put
the output in $c_m$. Indeed for products the earlier sum
restricted to $1\le i\le m/2$ is $O_p(e^{-c_p m^{1/(p-1)}})$.
For the linear kernels the same bound holds for
$\sum_{i=1}^m (CR)^i\binom mi i! M_{m-i}/M_m$ by convexity
of $\log M_m$. This absorbs polynomial $t_m$ and is square
summable against the bounded weights $\lambda_m$.

\subsection{Plane waves in separated radial intervals}

Use $B>1000$ in Section~\ref{s:transverse}, $R=r^{-1}$,
$P_0$ of Section~\ref{s:thin} and
$\sigma=\exp(-P_0^{300})$. The trigonometric preparation
admits changes of size $C_p\sigma$ in these norms.
Indeed it has the fixed margins of the regular chart
by the Gevrey estimates there. At the first cutoff count
the change from $v^0$ to $v_{P_0}$ as one of the narrow
perturbations of \eqref{e:narrow-cost}. The difference
on the disks of width $c/J_{P_0}$ is below $e^{-P_0^{100}}$
and remains below $e^{-P_0^{90}}$ to $T_b$. In
\eqref{e:first-position} start on disks of radius
$e^{-2r^7-CP_0^\theta}$ using the real integrated Hessian
bound. This width suffices for the first normal grid.

Hereafter $l=\log N$, $A(l)=(l+\log R)_+^p$. For each
integer $L\ge\lceil P_0^{1000}\rceil$ take a maximal
$L^{-20}$ separated set of directions and a fixed
$\delta_1$ net in the unit sphere of the complex four
dimensional polarization space at each direction.
Start the set with a maximal $\rho_L^3$ separated subset,
where $\rho_L=L^{-1/d_L}$ and $1\le d_L\le(\log L)^{1/10}$
tends to infinity sufficiently slowly as specified in
Section~\ref{s:opticalcaps}.
Give each pair a separate $l_*\in[L-1/10,L+1/10]$
with separation $4L^{-100}$. There are $O(L^{40})$
pairs. Round $e^{l_*}\xi$ to a nearest lattice point
$\zeta$ for direction $\xi$, updating $l_*$ and the
polarization by orthogonal identification. The errors
are $O(e^{-L})$. Set
\begin{equation}\label{e:clock-planes}
 I(v^\circ-v^0)_\zeta=\sigma e^{-A(l_*)}a_\zeta,\qquad
 \|v-v^\circ\|_{\lambda}\le\delta_2\sigma
       \quad\text{or}\quad \|v-v^\circ\|_{\rm W}\le\delta_2\sigma .
\end{equation}
Use conjugate coefficients at opposite points. In
$[L+1/4,L+1/3]$ add one pair from a countable dense
list of lattice directions and polarizations, repeating
each infinitely often. Delay each first appearance
until its primitive lattice vector has length $<e^{L/2}$.
Use the same choice at all selected $L$ of a block
in Section~\ref{s:allshifts}, with each choice repeated
in infinitely many blocks.
At each selected integer put into
$\cJ$ the order nearest to $A'(l_*)$ for this extra pair
and for the $\rho_L^3$ net with all its polarizations.
This uses $O(\rho_L^{-6})=L^{o(1)}$ orders there.

For the input $(v-v^\circ)/\sigma$ fix a decomposition
in \eqref{e:averaged-orders}. Write $E_L$ for the average
of $\|c_m\|_2^2$ over the orders marked at $L$, giving
half the mass to the extra order and dividing the rest
equally. The weights below give each block total mass
bounded below. Hence we can pick one selected $L$ per
block with $E_L\to0$. In the Wiener case take $E_L=0$.

The chosen pairs occupy separate windows of
\eqref{e:power-dual} with growing gaps. Thus the centre
costs at most $C_p\sigma$ in Wiener norm. If
$m=A'(l_*)+O(1)$, Taylor expansion of the dual weight
gives
\begin{equation}\label{e:integer-order}
 M_m R^{-m}=\exp\{m l_*-A(l_*)+O_p((l_*+\log R)^{2-p})\}.
\end{equation}
The perturbation at the chosen frequency therefore
costs at most $(1+o(1))\delta_2\sigma e^{-A(l_*)}$.
For $\delta_2\le1/100$ all inputs and corresponding
data have divergent ordinary square norms at every
larger radius. In particular they are outside every
finite Gevrey class.

\subsection{Curvature coordinates with planar initial phases}

Theorem~\ref{t:critical-rank} and Corollary~\ref{c:scalar-metric}
hold also in \eqref{e:clock-planes}. To see why plane waves suffice
even in the presence of focusing, write $A=Y_y$,
$B=\eta_y$ at fixed initial covector $\xi$. Along
each ray, $A^t B=B^t A$ and $A^t\eta=\xi$ by
symplecticity and homogeneity. At a singularity of $A$,
$B$ sends $\ker A$ isomorphically to $(\operatorname{im} A)^\perp$
and this space contains no nonzero radial vector.
For $u,v\in\ker A$,
\[
          (Bv)^t\dot A u=(Bv)^t H_{\eta\eta}B u .
\]
The Hamiltonian is linear plus or minus the square root
of a positive quadratic form, so the right hand side
is definite on the kernel. Eliminating the invertible
block of $A$ shows that the singular times are isolated.
Fubini and the phase diffeomorphism imply that at almost
every spacetime point almost every direction on each
root has invertible position projection. At fixed
arrival point $\partial_\eta\xi=A^t$ by the inverse
symplectic matrix, so the corresponding initial directions
cover an open set locally.

It suffices to prove the reverse bound in
\eqref{e:growth-ball}. At a density point $x_0$ of the
putative exceptional set $E$ in Section~\ref{s:criticalrank}
having the preceding projection property, use the same
open set of strictly supported covectors.
Choose a nonzero reading with regular projection and
an initial direction $\xi_0$ from the extra list. Write
$b_*=\|A(x_0,K_0)\|/\sqrt{|\det Y_y|}$ in the notation
of \eqref{e:directional-wave}. Take the polarization
from the list giving modulus at least $b_*/2$ with this
normalization on a small neighbourhood. Restrict $E$
to this neighbourhood, retaining positive measure.
Choose $e(x)$ supporting the ray of this same incident
direction there, still with $c_*e(x)$ in the chosen
ball of directions. Uniformly for unit
plane inputs $F$,
\[
                \|\one_E U_m F\|_2\le2b_*|E|^{1/2}+o(1).
\]
Indeed away from the two equality neighbourhoods use
the strict gap and \eqref{e:graph-norm}. Within them
the opposite initial directions have disjoint neighbourhoods,
so at most one contains a stationary point for a given
input plane. Use \eqref{e:graph-wave} with the local
inverse, shrinking so the normalized row is at most
$2b_*$. For the selected positive frequency the leading
term has modulus $\ge b_*/2$.

Along its subsequence take $m$ nearest to $A'(l_*)$.
Then $e^{l_*}/\lambda_m\to1$, and $\sigma^{-1}Z_m I v$
equals the selected plane plus its conjugate, an
$\ell^1$ error of norm at most $2\delta_2+o(1)$ and
an $\ell^2$ error of norm $o(1)$. Indeed the other
central frequencies cost $e^{-c L^{p-202}}$ locally
by convexity and separation, with a summable far tail.
Use \eqref{e:averaged-orders} along the choices with
$E_L\to0$. The square part costs at most $(2E_L)^{1/2}$
at the extra order. By \eqref{e:directional-wave}
the reading on $E$ tends to zero, whereas the conjugate
pair has limiting lower bound $b_*|E|^{1/2}/\sqrt2$
and the errors cost at most $4\delta_2 b_*|E|^{1/2}+o(1)$.
This contradiction proves the assertion.
\section{Derivatives of a long sequence of reflections}\label{s:alternating}

We next give the test that rules out an excessively long
wait. It compares a derivative of the \emph{first} small
coefficient with the maximal amplification of a wave up
to that coefficient. We can start at any incident curvature
row. Regard the first $F_1$ as an independent scalar
until we substitute the actual free fields.

Write $A=\partial_x+b\partial_y+c\partial_z$,
$B=\partial_z-q\partial_y$, $b=qw-\chi$, $c=-w$,
$H=p_\chi$, $M=p_q+wH$, $K=p_w$.
Let $J_\rho=\beta_\rho/k_\rho$, $\beta_\rho=2\rho(\nu)$.
Read $F_i$ before $Z_i$, $M_i,H_i$ after $Z_i$,
$K_i$ after $Y_i$, and $F_{i+1}$ immediately after
$Y_i$, before a possible $X_i$. Use $M_i^-$ before
$Z_i$. By \eqref{e:spectral-increments},
\begin{equation}\label{e:alternating}
 \begin{array}{ll}
 Z&\Delta M=AJ_Z+2(b_y+qc_y)J_Z,\quad
                          \Delta H=-BJ_Z+2q_yJ_Z,\\
 Y&\Delta q=J_Y,\quad\Delta\chi=wJ_Y,\quad\Delta K=-HJ_Y,\\
  &\Delta F=AJ_Y+(c_z-b_y-2qc_y)J_Y-c_y J_Y^2,\\
 X&\Delta w=J_X,\qquad \Delta M=HJ_X .
 \end{array}
\end{equation}
In particular $Y$ preserves $A$. These equations are
unchanged if derivatives and $F$ are divided by the
same $\Lambda\ge1$. In the new units assume a whole
background word of $n$ pairs on a unit polydisk.
Allow bounds $e^{CP}$, $P\ge1+\log(2+n)$, for the
triangular frame, velocities, velocity divisors and
matrices of the velocity substitutions, the inverses
of used $M,K$, and each used active coefficient relative
to its central value in both directions. Require the
same upper bounds for $M_i^- F_i,M_i F_i,M_i F_{i+1}$
when the corresponding factors have already been used.
The momentum identity \eqref{e:moment_product} on the
three successive lines gives these product estimates
on smaller disks. No lower bound on the final output
is assumed.

\subsection{Absolute and relative changes}

Use central values and set
\begin{equation}\label{e:alternating-gains}
 \begin{gathered}
 a_i=-\log|F_i|,\quad b_i^*=\log|M_i|,\quad c_i^*=\log|K_i|,\qquad
 G_1=0,\quad G_{i+1}=G_i+2a_i-2b_i^*,\\
 T_i=G_i+a_i,\quad S_i=G_i+2a_i,\qquad U_i=S_i-b_i^* .
 \end{gathered}
\end{equation}
The absolute exponents $\mathfrak B$ for outputs $F_i,M_i$
are $G_i,S_i$ respectively. The relative ones
$\mathfrak V=\mathfrak B-\log|k_\rho|$ are $T_i,U_i$.
For a zero output set $\mathfrak V=+\infty$. Up to
$CP$ per comparison,
\[
    T_i\le U_i\le T_{i+1},\qquad G_i\le G_{i+1},\quad S_i\le S_{i+1}
\]
since $b_i^*\le\min(a_i,a_{i+1})+CP$.
Use $a_i\ge-CP$ from the frame derivatives.

Let $V_*$ be the maximum of zero and the relative exponents
strictly before an output $\mathcal F$ and let
$D_*=C_*(1+n)^3P$. For perturbations of all initial
fields bounded by $h\le e^{-V_*-D_*}$ the output is
holomorphic on the half disk with
\begin{equation}\label{e:alternating-change}
                |\delta\mathcal F|\le h e^{\mathfrak B+D_*}.
\end{equation}
For $h$ at most half this limit the quadratic remainder
has the additional factor $2h e^{V_*+D_*}$.
When starting with $M_1$ or later one may also use
the respective input bounds
\begin{equation}\label{e:weighted-entry}
   h\ \text{for }F_1,\qquad h e^{T_1}\ \text{for }q,\chi,w,\nu,K,
               \qquad h e^{S_1}\ \text{for } M_1^-,H .
\end{equation}

Indeed divide the loss of radius equally among the
letters. After factoring out $h$, use exponents
$T_i,S_i,G_i$ on entrance to $Z_i$ for the frame and
velocities, $M_i^-$ and $F_i$ respectively. Then
$\delta J_Z$ costs $a_i+T_i=S_i$, as do
$\delta M_i,\delta H_i$. The relative difference of
$M_i$ costs $U_i$, and $\delta J_Y$ costs
$U_i-b_i^*=G_{i+1}$. The new twist costs
$\max(G_i,G_{i+1},T_i-b_i^*)\le G_{i+1}+CP$.
The frame difference costs $\max(T_i,G_{i+1})$.
Every comparison with an earlier step adds at most
$C(1+n)P$ including Cauchy losses.

For the last swap put $d_i=\log(1+\|H_i\|)$ on the
current disk. Summing the $Z$ increments backwards
gives $\log(1+\|H_l\|)\le
\max(d_i,\max_{l<t\le i}a_t)+CP$ for $l\le i$.
Summing $\Delta K=-HJ_Y$ for the difference therefore
costs
\[
          \max(U_i,G_{i+1}+d_i)+O((1+n)P).
\]
Indeed $S_l-b_l^*=U_l$ and $G_{l+1}+a_t\le U_i+CnP$
for $l<t\le i$. When using $X_i$, the twist $F_{i+1}$
has already been tested. The product bounds before and
after $M_{i+1}^-=M_i+H_i J_X$ give
$d_i-c_i^*\le a_{i+1}+CP$. Thus the relative difference
of $K_i$ costs $T_{i+1}$ and that of $J_X$ has the
same bound. The absolute change of $M_{i+1}^-$ costs
at most
$\max(S_i,S_i-c_i^*,d_i+T_{i+1}-c_i^*)\le S_{i+1}+CP$.
With the cumulative margin $D_*$ each already used
divisor changes by less than half its modulus, closing
these difference estimates. Cauchy on each input line
gives the quadratic error.

\subsection{The highest derivative}

For an independent first twist variation write $f_i,m_i$
for the leading symbols of the two outputs, omitting $i$
as imaginary unit. Their orders are $2i-2,2i-1$ and
\begin{equation}\label{e:alternating-symbol}
 f_1=1,\qquad
 m_i=-\frac{\beta_{Z_i}}{F_i^2}A_i(\eta) f_i,\qquad
 f_{i+1}=-\frac{\beta_{Y_i}}{M_i^2}A_i(\eta)m_i .
\end{equation}
Only the differentiated jump attains each new order
in \eqref{e:alternating}. All other inputs have at
most these orders. At $\eta=\dd x$ each $A_i(\eta)=1$
and the modulus is $\ge e^{\mathfrak B-CnP}$.
If $|A_i(\eta)|\ge e^{-P'}$ pay another $2nP'$ in
the exponent. Lower order coefficients obey
\eqref{e:alternating-change} by using normalized
monomials as inputs.

For a fixed covector $\pi$, after $X_i$ the order
$2i-1$ symbol of $\pi(A^+)$ is
\[
 J_XJ_Y\left[
 \left(-\pi_y+\pi(B^+)H_i/K_i\right)m_i/M_i
                 -\pi(B^+) h_i/K_i\right],\qquad
 h_i=\beta_{Z_i}B_i(\eta)f_i/F_i^2 .
\]
This follows by differentiating $A^+=A-J_XB^+$,
$B^+=\partial_z-(q+J_Y)\partial_y$. When
$\pi(A^+)=0$ and $\pi\ne0$ both coefficients cannot
vanish, since $\partial_y,B^+,A^+$ form a basis and
$A_i,B_i$ are independent. With input and inverse
bounds $e^{P_1}$ including $|\pi|^{\pm1}$, the larger
coefficient is at least $e^{-C'P_1}$ if
$|\pi(A^+)|\le e^{-CP_1}$, by solving in this basis.
The change in the covector of an actual normal will
be treated separately.
\section{A necessary cancellation at the first small divisor}\label{s:twobands}

Fix an integer $L\ge\lceil P_0^{1000}\rceil$ and put
\begin{equation}\label{e:two-band-scales}
 d=L^{0.98},\quad a=L-2d,\quad b=L+2d,\quad
 v[l]=\one_{\Lambda\le e^l}v,\qquad |m-A'(L)|\le L^{p-1.03}.
\end{equation}
Here $\Lambda$ in the Fourier projection denotes frequency.
Consider any word with at most $L^{0.001}$ curvature
letters and log moduli of the used velocities and gaps
bounded in absolute value by $L^{0.01}$. Read the outputs
in the order of Section~\ref{s:alternating}, in original
units. Work on the retained labels of
Proposition~\ref{p:real-dichotomy} and a small constant
rotation of the original coordinates, with normalized
product measure. Spatial derivatives are in physical
coordinates throughout. We prove that, except for volume
$O(e^{-L^{0.01}})$, the conditions
\begin{equation}\label{e:first-large}
 \max_{\rm earlier}\mathfrak V\le A(L-8d),\qquad
                        \mathfrak V_{\rm current}\ge A(L+5d)
\end{equation}
at an output $\mathcal F$ imply simultaneously
\begin{equation}\label{e:must-cancel}
 \begin{gathered}
   |\nabla^m Y|\le
          \exp(\mathfrak B+mL-A(L)-L^{p-0.05}/4),\\
   Y=D\mathcal F(g_a)D\mathcal G(v[a])[v[b]-v[a]],\qquad
                      g_a=\mathcal G(v[a]).
 \end{gathered}
\end{equation}
The finite recovery $\mathcal G$ is defined below.
We can test up to $e^{L^{0.005}}$ words and outputs
at once. Only the divisors strictly before the current
output need be nonzero.

\subsection{Resolving the input frequencies}

Use Proposition~\ref{p:sharp-free}, with $j_P=\log(\omega J_P)$.
In particular on consecutive steps $l\le l'\le l+1$,
including the $j_P$ and prescribed intermediate values,
we have
\[
 \rho_l=e^{-l-C(P_0^4+(1+\log l)^8)},\qquad
 \|g[l]\|_{\rho_l}\le e^{C P_0^4},\qquad
 \|g[l']-g[l]\|_{\rho_{l'}}\le e^{-A(l)+C l^{p/20}} .
\]

Take $Q$ the first dyadic scale $\ge L^8$. At $t_Q$
recover to degree $\lceil L^{p+3}\rceil$ and reverse
the earlier word using the same time and rows on each
$Q$ cube. This defines $\mathcal G$. For $L/2\le l\le2L$
we have on the above disks
\begin{equation}\label{e:band-recovery}
 \|\mathcal G(v[l])-g[l]\|\le e^{-L^{p+1}},\qquad
                   \|D^i\mathcal G\|\le e^{C L^{30}},\quad i=1,2 .
\end{equation}
For the derivatives take input frequencies through $e^l$
at the lower cutoffs and their convex combinations.
Indeed $j_Q=o(L)$, and from $v[j_Q]$ the old windows
and the inverse allow a complex base ball of radius
$e^{-C_1 L^{25}}$, since $Q^3=O(L^{24})$. The input
tail is below this by $A(j_Q)\asymp Q^{200}$.
For the first inequality carry the same degree from
$Q$ to the window containing $l$, where $P^{200}\asymp l^p$.
It is at least $(P')^{190}$ on every intervening
window $P'$ and the width costs less than $(P')^{0.3}$
in negative logarithm. Each comparison costs less than
$e^{-L^{p+3}(P')^{0.4}}$ in error. Changing degree
on the final window costs $e^{-P^{200.4}}$.
This proves \eqref{e:band-recovery}. In particular
through $L^{0.01}$ derivatives at the real point,
\begin{equation}\label{e:band-jet}
 |g-g_a|\le e^{-A(a)+L^{p/15}},\qquad
 |g-g_a-D\mathcal G(v[a])[v[b]-v[a]]|\le e^{-A(b)+L^{p/15}} .
\end{equation}
Sum the Cauchy bounds on successive differences from
$a,b$ respectively and use the quadratic error in
\eqref{e:band-recovery}. The actual limiting jet is
used here only at retained points.

\subsection{Control before the output}

Perform the earlier divisions first on $g_a$, stopping
temporarily at modulus $<e^{-L^{p+1}}$. For all permutations
of each set of available characteristic rows require
pivots of their unit first row and unit first exterior
product above $e^{-L^{0.03}}$. The Haar loss is
$O(e^{-L^{0.03}})$ per test by the spherical strip bound,
since the rows prior to rotation are specified by
\eqref{e:row-reflection}. The triangular entries and
the inverses of used $M,K$ now cost $e^{C L^{0.03}}$
by taking differences of entries for swaps.

For a fixed rotation apply the relative disk estimate
\eqref{e:cutoff-relative} successively to the frame
components and divisors, adding $i e^{-L^{p+5}}$ to
each scalar. On enlarged disks each new positive log
bound is $\le L^{p+4}$. Indeed sum the $Z$ increments
of $p_q,p_\chi$ and the $Y$ increments of $K$, using
at most two powers of earlier inverses per jump and a
spatial derivative costing $e^{O(L)}$. Reduce widths
by $e^{-C L^{0.05}}$ per step at fractional loss
$O(e^{-2L^{0.04}})$. Subdivide only occupied cubes,
so the loss is counted once at each step. On the
remaining disks used factors vary relatively by less
than $1/10$. Use the new derivative units of
Section~\ref{s:alternating} with
\[
               \Lambda_{\rm loc}=\exp(a+L^{0.15}),\qquad
                               P=L^{0.08}.
\]
Frame derivatives and logarithmic derivatives cost
$e^{CP}$ and the momentum products have the required
bounds by \eqref{e:moment_product}, starting with zero
intercept and bounded initial free momentum constraint.
Changing units adds $\log\Lambda_{\rm loc}$ to $a_i$
and costs $C(n+1)L$ in the exponents. Hence each
available $\mathfrak B$ in original units is $\ge-L^2/4$
by \eqref{e:alternating-gains}.

Transfer the earlier tests in order. Suppose previous
relative differences are below $e^{-L^{p-0.1}}$.
Then the absolute exponent for this output changes by
at most $Cn e^{-L^{p-0.1}}$. Insert the Taylor polynomial
of the jet difference through $4n+10$ orders in the unit
disk. By \eqref{e:band-jet} and \eqref{e:alternating-change}
the absolute difference in the output is at most
$e^{\mathfrak B-A(a)+L^{p/10}}$. An earlier true output
has modulus at least $e^{\mathfrak B-A(L-8d)}$ by
\eqref{e:first-large}. This proves the inductive relative
bound and avoids the temporary stop. For $X_i$ first
read $F_{i+1}$, then apply the cumulative $K_i$ estimate
in Section~\ref{s:alternating}. In particular all used
factors and inverses cost at most $e^{10 L^p}$ and
the current $\mathfrak B\ge-L^2$.

On disks of radius $e^{-a-L^{0.2}}$ the same estimates
apply to independent perturbations of the required jet
entries of $g_a$ by a Taylor polynomial at each point.
Restoring units and rotating costs at most $e^{L^2}$.
Thus with $F^0=\mathcal F(g_a)$,
\[
 |F^0|\le e^{\mathfrak B+L^{p/20}},\qquad
 |\mathcal F(g_a+z)-F^0|\le e^{\mathfrak B+L^{p/20}}|z|
                        \quad(|z|\le e^{-A(L-7d)}).
\]
For the first bound use the last $Y$ jump for $F$,
and the product before $Z$ and its increment for $M$.
The second follows with room from the earlier relative
bounds only.

\subsection{Two interpolations}

Set $Y_a=F^0$, $Y_b=F^0+Y$. For $l=a,b$ these fields
on disks of radius $e^{-l-L^{0.3}}$ have modulus
$\le e^{\mathfrak B+L^{p/10}}$. On the real set in
\eqref{e:first-large} it is $\le e^{\mathfrak B-A(l)+L^{p/10}}$
by \eqref{e:band-jet} and Cauchy for the quadratic
remainder, since $2A(a)-A(L-7d)\ge A(b)+c_p L^{p-1}d$.
A common upper $\mathfrak B$ on each coarse cube costs
$O(nP+1)$ by relative control.

At each scale subdivide into real cubes of side
$\asymp e^{-l-L^{0.9}}$ and discard the tested points
in cubes where their fraction is below $e^{-L^{0.1}}$.
Use the original tested set for both subdivisions.
The Taylor polynomial of degree $k=\lceil L^{p-0.8}\rceil$
at a tested point has error below $e^{\mathfrak B-10L^p}$
on the quadrupled complex cube. Interpolation from
a fraction $\rho$ on the real cube to the doubled
complex cube costs $(C/\rho)^{3k}$, by successive
one dimensional Lagrange interpolation at equal measure
subdivisions on fibres of at least half the current
fraction. Cauchy's estimate yields
\[
 \log|\nabla^m Y_l|\le \mathfrak B+ml-A(l)
 +O(L^{p/10}+k L^{0.1}+mL^{0.9}+m\log(m+2)).
\]
The extra cost is $O_p(L^{p-0.1})$ and
$A(l)-A(L)-m(l-L)\ge c_p L^{p-0.04}$ by
\eqref{e:two-band-scales}. Subtracting gives
\eqref{e:must-cancel} even after summing the exceptional
volumes over the indicated words. The same bound with
a smaller fixed coefficient on the last power allows
contraction with vectors of norm up to $e^{L^{0.5}}$.
\section{A wavelength between successive curvature maxima}\label{s:horizon}

The derivative in \eqref{e:must-cancel} probes a wave
which has already stopped oscillating in time when it
reaches the output. We locate the earlier flight where
this happens. For the rest of the optical calculation
write $R_k=rD_k/\lambda$ in era $k$, where $\lambda$
is the common speed factor, and write $d_i,e_i$ for
the two depths. The width $d$ without an index remains
that of \eqref{e:two-band-scales}.

\subsection{A recurrent block of digits}

Require at the first curvature encounter in era $k$
\begin{equation}\label{e:horizon-block}
          |u_k-1.5|<10^{-4},\qquad |\xi_k-0.87|<10^{-4}.
\end{equation}
A fixed word suffices by choosing cylinders strictly
inside the two intervals, reading the second backwards
and allowing an extra first digit for entry into the
unit interval. Adjoin this word to the requirements
on the compact angle set in Section~\ref{s:transverse}.
Waits from index $j$ of at most $C\log(2+j)$ cost
arbitrarily little measure. On each disjoint trial the
conditional probability is bounded below by the ratio
four bound on continued fraction derivatives.

Suppose through this encounter the absolute logarithms
of the moduli of the used $F,M,K$ in era $j$ are at
most $R_j^{0.02}$, and the frame entries and momenta
are bounded by $\exp(R_j^{0.03})$. At the encounter
itself we need only $F$. Then
\begin{equation}\label{e:horizon-depth}
        t_i\asymp R_k^2,\qquad d_i\asymp R_k,\qquad
                      1.300<e_i/d_i<1.310 .
\end{equation}
Indeed the increments of
$(u^2 d_i+e_i-u z_i)/D_j$ in \eqref{e:signed-centres}
are bounded by $P(j)R_j^{0.02}/D_j$, with $P$ a fixed
polynomial, and sum to $O(r^{0.02})$. The initial
value is $r+O(r^{0.02})$. For the two depths use
the same bound for the sources, including the next
$z$ when needed, since adjacent scales have polynomial
ratio. In the scaled error in $d_i$ the coefficient
across an era after multiplication by $u_{j+1}$ is
at most $1/2$, as in Section~\ref{s:analyticcentres}.
At step $l'$ in the era, $u=u_j-l'$, this gives
\[
 d_i=\frac{rD_j}{u(u_j+\xi_j)}+O(r^{0.02}D_j/u^2),
\qquad
 e_i=\frac{rD_j(\xi_j+l')}{u_j+\xi_j}+O(r^{0.02}D_j).
\]
No outgoing estimate is needed at the last centre.
For the time increments divided by $R_j$ the errors
are at most $Cr^{0.02}D_j/(u^2(u-1))+CP(j)R_j^{0.02}$.
Sum inside each era and use $D_{j+1}^2/D_j^2=u_{j+1}^4$
at its last step. This gives the upper bound for time.
At the preceding centre the active row passes to the
third position with log length still $O(R_k^{0.02})$,
so $(t_i-t_{i-1})/R_k=e_i/[u(1+u)]+o(d_i)$.
This gives the lower bound.

Choose any integer $L$ with $1.185<d_i/L<1.188$.
For the incident line let
\begin{equation}\label{e:horizon-times}
 \kappa=R_k^{-1},\qquad t_h=t_i-(d_i-L)/\kappa,\quad
 t_b=t_h-\epsilon_b L/\kappa,\qquad t_f=t_h+\epsilon_f L/\kappa
\end{equation}
with $0<\epsilon_b<\epsilon_f<10^{-4}$, chosen in
reverse order. These local times are of order $L^2$
and stay at distance $\ge cL^2$ from both ends.
On their interval
\begin{gather*}
 -\ell_1/L\in(0.27,0.29),\quad -\ell_2/L\in(0.71,0.73),
 \quad -\ell_3/L\in(0.82,0.88),\\
           \ell_1+\ell_2=-L-\kappa(t-t_h).
\end{gather*}
Substitute the free velocity and position
$(z_i/2,-d_i-z_i/2,-e_i-z_i/2)$ at $t_i$.
Write the principal rows as
$\theta=\diag(e^{\ell_a})L_0 C$ with $L_0$ unit lower
triangular and $C$ unit upper triangular, choosing row
signs. Both matrices and inverses cost at most $e^{L^{0.06}}$
by the momentum and gap bounds. The third optical row
in the physical labels $s$ is
$e^{-L-\kappa(t-t_h)}b_0^t$ where
\[
 b_0=(D_sY)^{-1}(qw-\chi,-w,1)^t,\qquad
                e^{-L^{0.08}}\le |b_0|\le e^{L^{0.08}} .
\]
The coordinate rotation is included in $Y$ and the common
metric and spatial scaling cancels.

\subsection{The vacuum coefficients}

Put $j=L^\gamma$, $\gamma=1-1/(4p)$, and
$G=\exp(C(j+L^{0.5}))$. On the solution from $v[j]$
there is a Fermi frame with
\begin{equation}\label{e:finite-frame}
 \begin{aligned}
 \bar k&=\kappa\diag(u,-1-u,-u(1+u))+O(e^{-c_0 L}),
           &|\bar c|+|\bar s|&\le e^{-c_0 L},\\
 \widetilde D&=e^{-L-\kappa(t-t_h)}
                     (e_3 b_0^t+O(e^{-c_0 L})) .
 \end{aligned}
\end{equation}
Here $\widetilde D$ denotes the optical matrix in physical
coordinates. The fixed $c_0>0$ is independent of the
two small time fractions. Use a single analytic free
representative on the interval at the chosen point,
keeping the two times fixed nearby. The errors in its
central parameters are $<e^{-L^5}$. The bounds hold
on a disk of radius $G^{-C}$, costing $G^C$ per derivative
through any prescribed multiple of $K=\lceil L^{p+3}\rceil$.
For $v[a]$ one can replace $j$ by $a$ in this width.

Indeed use a window containing this whole short relative
interval at $P\asymp L$. On the relative disks for
principal rows and their exterior products, the first
pivot and the second leading minor lose factors at most
$e^{L^{0.07}}$ at the centre by $L_0 C$. Shrink by
$e^{-L^{0.09}}$. The row bounds are $e^{\ell_a+L^{0.1}}$
and similarly for pairs. Thus the curl coefficients
are $O(e^{-0.5L})$, the first two optical rows gain
$e^{-0.08L}$ relative to the third exponential, and
the optical derivative of log volume is exponentially
small. Each spatial factor in the principal row
expansion costs at most an extra $e^{O(L^{0.2})}$,
so the zeroth order error is $O(e^{-0.3L})$. Subsequent
narrow changes of input cost less than $e^{-P^{70}}$
on their respective disks, allowing even the change
of basis $e^{O(P^2)}$. The normalized metric square
root in this basis gives an orthonormal frame with
angular velocity $O(e^{-0.2L})$ by the equation for
$\dot\theta$ and the second form. Fix the rotation at
$t_b$ and transport. For variations the rotation is
held fixed, adding to the transformed connection terms
only its first derivatives times $\delta\widetilde D$.
This proves \eqref{e:finite-frame}.
\section{Two families of incident directions}\label{s:opticalcaps}

For $t_f\asymp L^2$ consider the phases $S_\pm$ with
initial plane $x\cdot\xi$ on the CMC surface and roots
$\pm H$, $H=|\widetilde D S_x|$, in the zero shift
region. Allow lifts of the spatial chart. Let $\mathcal C$
be a small fixed cap at the initial slowest optical
direction $e_3$. We work at a physical label $x_*$.

\subsection{Relative control of the light cone}

After a loss of relative volume at most $r^{-10}$ made
once on the common early background, the following
construction works for both truncations of
Section~\ref{s:horizon}. Start the first time band at
$t_e=C_*\omega_0^{-1}\log r$ with $\omega_0\asymp r^{-1}$
the initial negative trace. Give $[t_e,T_b]$ the
index $P=r$, then use the dyadic vacuum bands starting
at $P_0$. In each band there are $\le C(1+\log P)^3$
unit vectors $b_{P,l}$ such that, for
$1/3\le|\eta|\le3$,
\begin{equation}\label{e:optical-strips}
 \min_l|\eta\cdot b_{P,l}|\ge P^{-4}\quad\Longrightarrow\quad
  |\widetilde D(t,x)\eta|\ge cP^{-4}D_*(t),\qquad
                   D_*(t)=|\widetilde D(t,x_*)| .
\end{equation}
Use balls of radius $h_P=e^{-P^{0.25}}$ in later bands.
There for $0\le i\le k_0+10$, $k_0=4\lceil p\rceil+100$,
\[
 D_*\le e^{-P^{0.8}},\quad
 |\partial_x^i\widetilde D|\le D_*e^{(i+1)P^{0.1}},
 \qquad |\partial_x^i W|\le C e^{(i+1)P^{0.1}} .
\]
In the first band use $h_r=r^{-C_1}$, replace $e^{P^{0.1}}$
by $r^{C_1}$ and take $D_*\le r^{-C_2}$ for $C_2$ as
large as required, choosing $C_*$ last.

To see this, normalize the three exterior products on
each half passage after changing to the physical labels.
Their directions are fixed in time. The quadratic form
$\widetilde D^t\widetilde D$ is a uniformly positive
combination in this basis up to $e^{-P^{10}}$, while
$D_*\ge e^{-CP^2}$. Relative disks for each exterior
product give the derivative bounds, using a bounded
complex frame rotation on a polynomially smaller disk.
For the rotation one can interpolate between orthogonality
on the real axis and log bound $O(P^2)$ on the disk,
or integrate the angular velocity in the normalized basis.
Further narrow changes use their own widths and the error
$e^{-P^{70}}$ at fixed orders. The retained interior
margins contain the balls above.

In the first band take the reference solution on the
fixed physical neighbourhood. Apply the relative disk
estimate to each optical entry at integer times and the
two ends, with absolute cutoff $e^{-r^{3B+10}}$. There
are at most $Cr^{2B+2}$ times and
$D_*\ge e^{-C(T_b+r)}$. Taking sufficiently large
polynomial parameters gives common disks of radius
$r^{-C_3}$ with the indicated volume loss. Between these
times use
$\partial_t\widetilde D=((\tr\bar k)I-\bar k)\widetilde D$
and the early complex bounds. Take $C_1>C_3+20$ and
use the pure active metric comparison at the centre
for \eqref{e:optical-strips}. The early change of input
through these fixed orders is below $e^{-r^{3B+5}}$
with preparation accuracy $3B+30$. The optical tail
after the start of each band is now much smaller than
$h_P^{k_0+5}$.

\subsection{Supporting directions on both roots}

Up to $t_e$ the two position projections for incident
planes in $\mathcal C$ are regular. Their gradients
$q_\pm=\partial_x S_\pm$ at $t_e$ are as close to
$\xi$ in $C^{k_0+3}$ as desired by small tilt and
short regular travel. Indeed in scaled time $\omega_0 t$
use \eqref{e:kas_early}. For the constant solution the
position map is a translation and all fixed momentum
derivatives of $H$ in the cap are bounded by
$C_i\omega_0 e^{-c\omega_0 t}$. The least singular
value through $t_e$ loses only a power of $r$, absorbed
by exponential accuracy in the comparison.

Extend the Hamiltonians by cutting off near each ball
boundary and smoothing the square root in
$H^2/(D_*^2|\eta|^2)$ below the threshold in
\eqref{e:optical-strips}, retaining homogeneity. The
integrals of the resulting Hamilton fields through order
$k_0+2$ are $<e^{-P^{0.65}}$ in later bands and
$<r^{-100(k_0+1)}h_r^{k_0+5}$ in the first. Thus the
flows and inverse position maps give
\[
               \|q_\pm-\xi\|_{C^{k_0}}\le\delta_0
                       \qquad(t_e\le t\le t_f)
\]
with arbitrarily small fixed $\delta_0$. The difference
from the terminal gradient at $x_*$ in each band costs
the remaining tail plus $C|x-x_*|$.

For $e$ in a smaller cap let
\begin{equation}\label{e:two-heights}
 h_\pm(e)=\max_{\xi\in\mathcal C} e\cdot q_\pm(t_f,x_*,\xi),
 \quad \xi_\pm(e)=\arg\max_{\xi\in\mathcal C} e\cdot q_\pm,
 \qquad \eta_\pm=q_\pm(t_f,x_*,\xi_\pm).
\end{equation}
The maximizers are interior and unique with loss
$\ge c|\xi-\xi_\pm|^2$. Both $\xi_\pm$ and the
normalized $\eta_\pm$ are $C^1$ close to the identity
as functions of $e$. Given at most $L^{0.01}$ additional
unit vectors $u_i$, select a disk of radius $L^{-12}$
on which
\begin{equation}\label{e:omit-strips}
 |\eta_\pm\cdot b_{P,l}|\ge20P^{-4},\qquad
                 |\eta_\pm\cdot u_i|\ge20L^{-6}.
\end{equation}
With doubled thresholds the strips cost at most
$C\sum_P P^{-4}(1+\log P)^3+CL^{-5}$ in area.
As $P=O(L)$ any surviving point supplies the disk.

Write $s_*=\sup|h_+-h_-|$ there. On a subdisk of radius
$c_p L^{-12}$ some sign $\varsigma$ satisfies
\begin{equation}\label{e:two-supports}
 |\eta_+-\eta_-|\le C_p L^{12}(s_*+L^{-2p}),\qquad
 h_\varsigma-h_{-\varsigma}\ge c_p L^{-1}s_*
                           \quad\text{if }s_*>L^{-p}.
\end{equation}
Indeed Taylor approximation through $\lceil p\rceil$
on the rescaled unit disk has $C^1$ error $<L^{-2p}$.
Use the derivative bound for fixed degree polynomials
near a maximum of the modulus and the fact that the
gradients of the homogeneous support functions are
$\eta_\pm$. The image under $\xi_\varsigma$ contains
a disk of comparable radius, so the net in
\eqref{e:clock-planes} applies. Rounding by $O(e^{-L/2})$
costs $o(1)$ relatively in powers through $2pL^{p-1}$.

We give a second choice for at most
$\exp((\log L)^{0.6})$ additional directions. A fixed
fraction of the coarser $\rho_L^3$ net of
Section~\ref{s:clockballs} then satisfies
\eqref{e:omit-strips}, \eqref{e:two-supports} at the
corresponding maxima, with $s_*$ taken on squares of
side $\rho_L$ in a fixed angular chart.

Indeed the support functions have uniform $C^k$ bounds
for every fixed $k$, allowing constants depending on
$k,r$. In the late bands the same relative disks,
smooth cutoffs and narrow comparisons bound the integrated
Hamilton fields through order $k+2$ by
$C_{k,r}\exp(-P^{0.8}+C_{k,r}P^{0.25})$. On the fixed
early interval use the uniform smooth bounds and the
position inverse. Differentiate the flows and the
nondegenerate maximum successively. These estimates
use only the ordinary derivative bounds and apply also
to the common graphs of Section~\ref{s:squarewaves}.
Thus we may choose $d_L\to\infty$ sufficiently slowly
that the bounds through $n+2$, $n=\lceil4p d_L\rceil$,
are $\le L$. Start with $d_L=1$ by the $k_0$ estimate.

Write $\rho=\rho_L$. Enlarge the excluded strips by
$C\rho$ in angle. The additional area lost is
$O(\rho((1+\log L)^4+\exp((\log L)^{0.6})))=o(1)$.
Hence disjoint squares of side $\rho$ with the full
margins cover a fixed positive area. On each, the
degree $n$ Taylor approximation to $h_+-h_-$ has
$C^1$ error $\le L(C\rho)^n\le L^{-3p}$. Interpolation
from a fixed positive fraction of the square to the
doubled complex square costs $e^{O(n)}$, by the argument
of Section~\ref{s:analyticlaws}. Consequently the
gradient costs $e^{O(n)}\rho^{-1}(s_*+L^{-2p})$.
When $s_*>L^{-p}$, at least half of the concentric
half square has height difference of modulus
$\ge 2\rho s_*$, since $e^{O(n)}\rho=o(1)$. Choose
the higher sign there, or either sign for $s_*\le L^{-p}$.
Moving to a nearest net direction under $\xi_\varsigma$
changes $e$ by $O(\rho^3)$ and preserves
\eqref{e:two-supports}. The maps $\xi_\pm$ are uniformly
bi-Lipschitz, so each net direction accounts for area
$O(\rho^6)$ over both signs. This proves the fraction
asserted.

For either root and $|\xi-\xi_\pm(e)|\le c_1P^{-4}$
the extension agrees with the true phase through this
band on the required causal past. Indeed the accumulated
tail and the position error in the inner quarter ball
preserve the margins of \eqref{e:omit-strips} in all
previous bands. If the distance test first fails in
band $P$, already on its entrance slice
\begin{equation}\label{e:stopped-phase}
 |e\cdot q_\pm|\le h_\pm-c'P^{-8}
                      \qquad (|x-x_*|\le h_P/4)
\end{equation}
by the quadratic loss. Outside the cap and its negative
there is a fixed loss on a short regular slice by the
constant solution comparison. Negative caps interchange
the roots under conjugation. All these bounds allow
polynomially many chosen end times. At fixed orders the
two truncations differ through $CL^2$ by $<e^{-L^{p-1}}$
since $A(j)\asymp L^{p-1/4}$ and optical inversion costs
$e^{O(L^2)}$. Use the same smooth extensions with slightly
reduced margins.

At \eqref{e:horizon-times} the retained directions have
$|b_0\cdot\eta_\pm|\ge cL^{-4}|b_0|$ by
\eqref{e:finite-frame}. Moreover $NH\ge e^{\epsilon_b L/2}$
up to $t_b$ for $|\log N-L|\le d$ as long as the true
phases are used. Indeed the positive part of
$\tr\bar k-\bar k(\zeta,\zeta)$ has bounded integral
uniformly over unit $\zeta$ by the free constraint and
nonnegative active potential, allowing the summable
errors on each band. Thus earlier $D_*$ are bounded
below by a fixed multiple of the value at $t_b$. Apply
\eqref{e:optical-strips} and the initial comparison.
\section{Changing the time and the spatial labels}\label{s:opticalgauge}

The same transformation which recovers free rows from
vacuum data carries coordinate changes to free coordinate
changes. This observation allows the two optical roots
to be read without a third stationary phase.

\subsection{The symplectic identity}

In original coordinates of density one put
$\cC=(\mathcal H,-2\mathcal M)$ for the constraints,
$\cC_0$ for their free parts. Denote the Hamiltonian
field of $\int(\varphi\mathcal H-2Y^j\mathcal M_j)$
by $\mathfrak g(\varphi,Y)$ and its free analogue by
$\mathfrak g_0$. Integrate by parts with compactly
supported tests. Write $\Phi$ for the full formal
principal row substitution with parameter $z$ counting
spatial degree. For the physical and free symplectic
forms we have the differential operator identity
\begin{equation}\label{e:formal-symplectic}
                     (D\Phi)^*\Omega D\Phi=\Omega_0 .
\end{equation}
Indeed at degree zero the canonical one form pulls back
to $2\tr((n-I\tr n)\delta\theta\,\theta^{-1})$, the
free one form in triangular coordinates. Nondegeneracy
follows also by recovering the simple eigenvalues and
rows. The Hamiltonian evolution with potential multiplied
by $z^2$ preserves $\Omega$ and is formally conjugate
to the free evolution. Hence the left side is invariant
along the free flow.

At positive degree $2k$, write variations using
$\delta\theta\,\theta^{-1},\delta n$. Every coefficient
has total row weight $4k$ under common scaling of the
three rows. Paired bases and spatial integrations by
parts preserve this count. Along the free flow with
moving variations the time dependence is a finite sum
of exponentials of row weights times polynomials.
Off diagonal variations add row differences and spatial
derivatives add only powers of time. For independent
nonresonant velocities no weight with sum $4k$ is
constant in time. After moving all derivatives off
one variation the coefficients are uniquely determined
pointwise, so they vanish at that degree. Rational
continuation gives \eqref{e:formal-symplectic} wherever
the divisors used are defined.

Write $\cC\circ\Phi=\mathcal T\cC_0$ as in the constraint
comparison, with $z^2$ on the spatial scalar potential
and the momentum in its first derivative form. For
vacuum data $u$ in Section~\ref{s:finiteinterval},
$f=\mathcal I_K(u)$, this gives
\begin{equation}\label{e:gauge-inverse}
 D\mathcal I_K(u)\mathfrak g(\varphi,Y)=
 \mathfrak g_0(T^*(\varphi,Y))(f)
                   +O(e^{-cKH})\|(\varphi,Y)\|.
\end{equation}
Here $H$ is the spatial depth there, $KH$ dominates
the log cost of changing bases, and $T^*$ is the
transpose of $\mathcal T$ through degree $2K$. It has
norm $\le2$ from the larger to the inner disk. Indeed
its zeroth term is the identity and at degree $2k$
transposition redistributes at most $C(k+1)$ derivatives
while retaining $2k$ spatial factors. Thus the cost is
$\exp(-2kH+C(k+1)l)$ with $l$ the width cost there.

Differentiating the constraint functional and applying
\eqref{e:formal-symplectic} gives the free generator
and an error linear in $\cC_0$ and its derivatives from
differentiating the coefficients of $\mathcal T$.
Variation of a curl retains a curl factor or an optical
row times a derivative of the variation. Variation of
an optical row also retains a spatial factor. The same
count applies after transposition. The recovered free
constraint is $O(e^{-cKH})$, paying for the fixed basis
powers in $\Omega_0^{-1}$. For the truncation error
compose the forward sum on $f$ with the differentiated
inverse at $|z|\le e^{H/16}$. The log bound is a constant
times $H+l$ plus the basis cost by \eqref{e:finite-inverse}.
Its coefficients through $2K$ are the formal ones, so
Cauchy bounds the tail by $e^{-cKH}$. Returning from
this forward sum to $u$ costs the same by the second
derivative bound on a smaller disk. This proves
\eqref{e:gauge-inverse}, including finite Taylor tests
through the total order actually used.

\subsection{The differentiated observation}

Before taking Cauchy derivatives in the interpolation
at $a$ in Section~\ref{s:twobands} we obtained
\[
       |\mathcal F(g_a)|\le e^{\mathfrak B-A(a)+L^{p-0.5}}
                   \quad\text{on radius }e^{-a-2L^{0.9}} .
\]
For an $M$ output the same right side with a larger
constant on $L^{p-0.5}$ bounds one. Include the next
row permutation in the rotation tests, so the inverse
of this $M$ at the centre is at most $e^{CL^{0.03}}$.
A zero from coincident projected rows belongs to the
excluded rotations.

Apply \eqref{e:gauge-inverse} at $t_Q$ with depth
$\ge Q^{0.9}$ and width cost $O(L)$. Test jets through
$C(K+m+n)$ may have Taylor norm $e^{L^{50}}$ on radius
$e^{-b-L^{0.9}}$. Reversing the earlier reflections
costs $e^{O(Q^3)}$ and $O((1+\log Q)^3)$ derivatives.
The free flow preserves the span of the two generators,
adding only a scalar test to a spatial test. Completed
reflections preserve the generators by the free constraint
identities. Scalar displacement along the free velocity
leaves the frame, momenta and velocity unchanged. For a
spatial field $Y_0$ the twist changes by $Y_0 F$ and
a term bounded by $C(1+|C_{\rm fr}|)^C|\partial Y_0||F|$
by the exterior product of the normalized first row
with its derivative. For $M$ the $21$ entry of the
triangular conjugation gives $Y_0 M$ and the same bound
with $|M|+|\nu|$ in place of $|F|$. The frame
$C_{\rm fr}$ and speeds are controlled by the prefix.
Consequently the contribution of one such change to the
$m$th reading is bounded by
\begin{equation}\label{e:small-gauge}
      \exp\{\mathfrak B+mL-A(a)+O_p(md+L^{p-0.5})\}
\end{equation}
by Cauchy. The truncation error with the cost of the
remaining word in \eqref{e:alternating-change} is smaller.

For the rest of the argument take $|m-A'(L)|\le C_p L^{p-2}$.
Relative to $\exp(\mathfrak B+mL-A(L))$, the sum of
the following changes in the band costs
$O(\exp(-cL^{p-1/4}))$. Omit modes with $|l-L|>d$,
$l=\log N$, change $v[a]$ to $v[j]$ only in $D\mathcal G$,
and allow the preceding changes of coordinates on the
new background, with tests now bounded on the individual
radius $e^{-l-L^{0.5}}$.
Indeed a unit mode allows radius $e^{-l-L^{0.1}}$ in
\eqref{e:band-recovery}, and the final word has coefficient
bounds $e^{\mathfrak B+L^{p/20}}$ on radius $e^{-a-L^{0.2}}$.
The cost beyond $ml$ is $O(mL^{0.3})$ for derivatives.
Use the convexity loss $c_p L^{p-0.04}$ outside the
central band and the input difference $e^{-A(j)+O(j)}$
inside, where $m(l-L)-A(l)+A(L)\le C_p L^{p-2}$.
In the gauge term return the generator first to the
initial free line, then change its coefficients there
to those at $g_a$. This costs $e^{-A(j)+O(L^{30})}$
times the test norm on the individual radius, adding
at most $O(mL^{0.6})$ to the derivative exponent.
Now use \eqref{e:small-gauge} and sum the input
amplitudes, at most $e^{-A(a)+O(b)}$ in total.
\section{Transport through the earlier reflections}\label{s:redshift}

Use $\mathcal L,V=(\delta W,\delta\widetilde D)$ as
in \eqref{e:late-linear} on the background $v[j]$.
We first show why an incident direction which leaves
the cones of Section~\ref{s:opticalcaps} need never
be followed through a caustic.

\subsection{Directional energy}

For $L^{-10}\le\delta\le1/10$ put
$B_e=(ee^t+\epsilon^2 I)^{1/2}$, $\epsilon=c_1\delta$,
and take $F_*\asymp N$. The energy
\[
          \sum_{l'=0}^s F_*^{-l'}\|(B_e\nabla)^{l'}V\|_2
\]
on the contracting domains from $t_s$ to $t_Q$ grows
by at most $\exp(CL^{20}+c_2\delta s)$, provided
$\epsilon^{-1}\int_{t_s}^{t_Q} C\|\nabla\widetilde D\|_\infty
\,\dd t\le c_2\delta$. For the coarse bound use $B_e=I$
and a constant in place of $c_2\delta$. All estimates
allow $s\le C_* K$ and integrated sources.

Indeed on later bands weight $\delta\widetilde D$ by
$e^{P^{0.65}}$, bounding both the coupling to
$\partial\bar W$ and its reverse by the six derivative
estimates and optical decay. By the narrow widths and
Cauchy the coefficients at derivative order $l'$ cost
$G^{C(l'+1)}$, including factorials. The principal part
is symmetric with nonpositive lateral flux. Exactly
one derivative on the principal coefficient costs
$C(1+s)\epsilon^{-1}\|\partial\widetilde D\|_\infty$.
The remaining column sums are bounded by
$\sum_{l'\ge1}G^{C(l'+1)} F_*^{-l'}=O(e^{-L/2})$.
Time lengths, changes of weights, and recovery of point
values with two extra derivatives and fixed inverse
powers of box widths fit $e^{CL^{20}}$. Applying the
coarse estimate also to the scalar gauge wave of
Section~\ref{s:terminalentry} and integrating for the
spatial field shows that entrance bounds
$e^{L^{30}}(CN)^s$ give the individual Taylor test
required in Section~\ref{s:opticalgauge}.

Suppose a phase $e^{iNS}c$ at $t_s$ satisfies
$|e\cdot\nabla S|\le h-\delta$ on the causal section,
$1/2\le h\le2$, with $|\nabla S|\le C$,
$|\partial^{l'}\nabla S|\le G^{C(l'+1)}$ and the
same derivative bounds for $c$ with prefactor
$e^{CL^{30}}$. Then the single mode contribution
after recovery and the final word is at most
\begin{equation}\label{e:energy-penalty}
                e^{\mathfrak B+L^{60}}(Nh)^m e^{-cm\delta}
\end{equation}
in the $m$th derivative along the fixed vector $e$.
In fact use $F_*=N(h-\delta/2)$ and small $c_1,c_2$.
We have $|B_e\nabla S|\le h-3\delta/4$.
If $l'$ powers of $N$ are missing, at most $2l'$
indices enter higher phase derivatives or the amplitude.
The loss is bounded by $G^{C(l'+1)}N^{-l'}$, giving
initial energy at most $e^{CL^{31}}$.

At $t_Q$ the conversion from $V$ to the metric and
mixed matrix in the reference basis costs $e^{O(L^{30})}$.
Use $\det\widetilde D=\mathcal N^2/\alpha$ and the
vanishing density variation of each oscillatory root.
In the differentiated inverse, degree $2k$ costs
$e^{CL^{30}-ckQ^{0.9}}$ and at most $C(k+1)$ derivatives
by the parameter disk of \eqref{e:finite-inverse},
testing on monomials. Reversal to the start costs
$e^{O(Q^3)}$. The final differentiated word costs
$e^{\mathfrak B+O(L^2)}$ by the local units in
Section~\ref{s:twobands}. Every derivative on these
coefficients costs at most $Ne^{-L^{0.97}}$ by the
widths at $j$ and $a$, since $l\ge L-d$. Thus such
Leibniz terms are summable. Take the energy through
$s=m+C(k+1)+CL^{0.01}$. Only the additional derivatives
require undoing $B_e$ at cost $\le e^{2L}$ each with
the frequency included. Sum over $k$ and use
$F_*^m e^{c_2\delta m}\le(Nh)^m e^{-cm\delta}$.
This proves \eqref{e:energy-penalty}. Errors bounded by
$N^s e^{-C_*'KL}$ for sufficiently large $C_*'$ are
negligible by the coarse estimate. The integral hypothesis
at \eqref{e:stopped-phase} with $\delta=c'P^{-8}$ follows
from the optical tail estimates. For the fixed loss
outside both caps use the small full integral of the
optical gradient after a short regular passage.

\subsection{The constrained propagator}

On each remaining root use the notation in
\eqref{e:signed-recursion} with $\bar D=\widetilde D$.
Until $t_b$, or the earlier stopping time of this root,
$NH\ge e^{\epsilon L}$ for fixed $\epsilon>0$. A unit
mode in the four initial functions gives, modulo the
coordinate changes already estimated,
\begin{equation}\label{e:finite-optics}
 \begin{gathered}
      V_\varsigma=N^{-s_0-1}e^{iNS}
                            \sum_{l'=0}^{M}N^{-l'}a_{l'},\qquad
                            M=\lceil C_\epsilon K\rceil,\\
 |\partial^s a_{l'}|\le H^{1/2-l'}G^{C(l'+s+1)},\qquad
 |\nabla^s\mathrm{error}|\le N^s e^{-C_*'KL}
                   \qquad(s\le C_* K).
 \end{gathered}
\end{equation}
The amplitude estimates include time and incident
direction derivatives. On the initial short regular
passage the plane has one graph per root. Apply
\eqref{e:fermi-entry} by successive elliptic symbol
inversion and transport, solving the two initial
matching equations at each order. Low modes are
controlled by integration by parts. Each time primitive
for the shift or rotation divides by $iNS_t$. On this
passage the background width $ce^{-j}$ bounds every
additional order by $G^C$. Begin with a sufficiently
large multiple of $K$ orders. The two phases separately
solve the formal vacuum equations and have zero density
variation since its time derivative vanishes and
$S_t\ne0$. The difference in the actual marking has
the entrance bounds of the preceding subsection by
the coarse regular energy. On each true graph one can
continue the formal equations in wave coordinates
and take the time primitives, ensuring the constraints
at every order. We estimate them in the Fermi frame.

Along the ray,
$\mathcal T\log H=\tr\bar k-\bar k(\zeta,\zeta)$, so
$H(t)\le C H(s)$ for $s\le t$ by the positive part
bound in Section~\ref{s:opticalcaps}. The momentum
symbol in the eigenspace $Ew$ imposes
$w\zeta=\zeta\tr w$. Thus we have the trace free
screen and the longitudinal line $\zeta\zeta^t$.
Writing $\mathcal J$ for the absolute position Jacobian
from the CMC slice and $\mathcal P_t$ for parallel
transport in the polarization quotient, we have
\begin{equation}\label{e:redshift-screen}
 w_0^\perp(t)=\frac{i\varsigma}{2}
 \left(\frac{H(t)\sqrt{\det\gamma_{\rm in}}|\xi|_{\gamma_{\rm in}}}
                 {\alpha(t)\mathcal J(t)}\right)^{1/2}
                              \mathcal P_t h_{\rm in}.
\end{equation}
Here $h_{\rm in}$ is the metric amplitude of this root
after removing $N^{-s_0-2}$. Indeed
$2\nabla_{\dd S^\sharp}h+(\Box S)h=0$ on the quotient,
so the flux of $|h|^2\dd S^\sharp$ is conserved. The
terminal flux density is $\alpha H$ and the second
form multiplies by $i\varsigma H/2$. The position
Jacobian has fixed upper and lower bounds and
$\alpha\asymp r$ in physical labels. Every screen
polarization is attainable.

A pure time gauge wave one frequency order below the
metric has longitudinal leading coefficient equal up
to sign to its scalar amplitude times $H^2$, by the
normal Hessian. It has the same scalar flux law.
Consequently the longitudinal propagator is bounded
by $C(H(t)/H(s))^{3/2}$, the screen quotient by
$C(H(t)/H(s))^{1/2}$. These solutions span the
constrained subspace. The sole remaining coupling from
screen to longitudinal has size $\le G^C$. One
integration on an interval of length $O(L^2)$ gives
the full bound $G^C(H(t)/H(s))^{1/2}$ on every subinterval.

To verify the derivative count, relative control of
$\widetilde D/D_*$ on the disks at $j$ and
\eqref{e:optical-strips} bound derivatives of $H$
relative to $H$, of $\zeta$, the projections and
$H Q_\perp^{-1}$ by $G^{C(s+1)}$, with $Q$ here
the symbol in \eqref{e:signed-recursion}. Time derivatives
use the equations. First ray variations and inverses
are bounded. Higher variations use the same estimates
since the sum of branching orders minus one at each
vertex is at most $s-1$, with at most $(CK)^{Cs}$
distributions. This argument uses only true graphs.
After division by $\sqrt H$, derivatives of the
constrained propagator have the same bounds by
variation of constants with the projection connection.

Finally the momentum constraint at order $l'$ fixes
the complementary part of $w_{l'}$ from $c_{l'}$
in \eqref{e:signed-recursion} and $H^{-1}$ times
$a_{l'-1}$ and its first derivatives. Its algebraic
inverse reads two mixed entries and the transverse
trace in axes with $\zeta=e_3$. Project the remaining
transport onto the three constrained components.
After differentiating, weight order $l'$ by
$(\min_{s\le t}H(s))^{l'}$ in the divided variables.
This pays for each new inverse $H$ and the weight ratio
in forward integration is at most one. Each increase
of order uses boundedly many derivatives. The total
number of differential indices and propagators is
$O(l'+s+1)$ with at most $(CK)^{C(l'+s+1)}$ assignments.
The minimum is comparable to $H(t)$, proving the
first estimate in \eqref{e:finite-optics}. The last
residual gains $e^{-\epsilon ML}$ up to the indicated
$G$ powers. Take $C_\epsilon$ large and use the coarse
energy to obtain the error estimate. The roots can
therefore be stopped independently.
\section{Reading the free twist after the frequency decays}\label{s:freewave}

Fix a surviving root and write
$S_f=S(t_f,x,\xi)$, $\eta=\partial_x S_f$,
$d_3=\operatorname{sgn}(b_0\cdot\eta)$. In this section
the decreasing frequency is
\begin{equation}\label{e:decaying-frequency}
 \begin{gathered}
 z(t)=N|b_0\cdot\eta|\,e^{-L-\kappa(t-t_h)}/\kappa,\qquad
       \log z_b=(\epsilon_b+o(1))L,\quad
       \log z_f=(-\epsilon_f+o(1))L,\\
 A_*=(\kappa/(N\alpha))^{1/2},\qquad A_c=A_*z_f^{-2u},
                      \qquad A_F=e^{-2\ell_1(t_f)}A_c .
 \end{gathered}
\end{equation}
Let $T_\varsigma$ be the linear row
\[
 T_\varsigma=
 \left(\frac{\sqrt{\det\gamma_{\rm in}}|\xi|_{\gamma_{\rm in}}}
                         {\mathcal J_b}\right)^{1/2}
                    (\mathcal P_b h_{{\rm in},\varsigma})_{12}
\]
using the screen basis close to the first two axes
and the arrival position $x$ at $t_b$. In the order
$K$ free recovery at $t_f$ remove
$N^{-s_0-1}e^{iNS_f}$. On unit polarization inputs
the resulting amplitudes satisfy
\begin{equation}\label{e:free-wave}
 \begin{aligned}
 \delta F&=A_F(i d_3 b_\varsigma(1+2u)T_\varsigma+O(e^{-cL})),\\
 |\delta q|+|\delta\chi|+|\delta w|+|\delta\nu|
             +|\delta p_w|+|\delta\ell|&\le A_F e^{-0.2L},\\
                  |\delta M^-|+|\delta p_\chi|&\le A_F e^{0.3L}.
 \end{aligned}
\end{equation}
Use $CA_F$ for the first row and allow a further
$e^{aL/5}$ in all rows for $1\le a\le C_* K$ spatial
derivatives of the amplitudes. The negligible wave
tail of \eqref{e:finite-optics} is kept separately.

\subsection{Propagation across unit frequency}

Set $U=\delta\widetilde D\,\widetilde D^{-1}$. The
optical equation and the fixed density give, for the
orthonormal coframe $\omega$ in old coordinates,
\begin{equation}\label{e:optical-variation}
 \begin{aligned}
 \dot U&=[(\tr\bar k)I-\bar k,U]+\tr(\delta k)I-\delta k,\\
 \delta\log\mathcal N&=\tr U/2,\qquad
             \delta\omega\,\omega^{-1}=(\tr U/2)I-U^t .
 \end{aligned}
\end{equation}
The leading amplitude of $U$ at $t_b$ vanishes and
the higher ones obey \eqref{e:finite-optics}. In the
first equation each next term is obtained by dividing
by $i\varsigma H$. Only the negligible tail requires
the optical matrix inverse. Thus the initial size of
$(\delta W,U)$ is at most $A_* z_b^{1/2}G^C$, with
a further $e^{-\epsilon_b L/3}$ on $U$. Frame rotation
acts on $U$ by conjugation and its additional connection
term contains $U\widetilde D$.

Remove the final phase and use ordered integration as
in Section~\ref{s:magneticexit}. Freeze the generator
at $i d_3\kappa z\mathcal A_3+B_0$, using the Kasner
matrix on $\delta W$ and \eqref{e:optical-variation}
with diagonal background on $U$. The latter feeds back
only through $U\widetilde D\,\partial\bar W$ in the
actual system. The time integral of the difference
of the matrices with $a$ spatial derivatives is
$\le e^{-c_0L/2}G^{C(a+1)}$ by \eqref{e:finite-frame}
for $\epsilon_b<c_0/10$. The coefficients differentiating
amplitudes have corresponding bounds
$e^{(-1+2\epsilon_b)L}G^{C(a+1)}$. The oscillatory
principal part is skew Hermitian and $B_0=O(\kappa)$.
Thus products of propagators on ordered disjoint
intervals cost at most $e^{C(\epsilon_f+\epsilon_b)L+o(L)}$.
A positive derivative inserts a differentiated generator
of integral norm $\le e^{2\epsilon_b L}G^{C(a+1)}$,
also the bound for derivatives of $N(S_b-S_f)$.
The term with $j'$ insertions differentiating the
amplitudes therefore costs, in units of $A_*$,
\begin{equation}\label{e:ordered-free}
 G^{C(j'+a+1)}
 \exp\{(C_1\epsilon_f+2\epsilon_b a-(1-4\epsilon_b)j')L\}.
\end{equation}
Indeed at most $j'+a$ derivatives are distributed,
and the propagator cost is paid once. Stop at a large
multiple of $K$ and use the coarse energy on the
residual. At order zero the positive insertion terms
are $O(e^{-L/2})$ and the freezing error is
$O(e^{-c_0 L/4})$ in these units by choosing
$\epsilon_f$ small first.

For the frozen $\delta W$ use the crude bound down
to $z=1$. Thereafter the largest real part of the
constant matrix is $2u\kappa$ on $c_{231}$ and its
antisymmetric partner, with a uniform gap in scaled
time by \eqref{e:late-gap}. The remaining perturbation
has integral $\int_{z\le1}\kappa z\,\dd t\le1$. Thus
$|\delta W|\le A_c e^{C_2\epsilon_b L+o(L)}$ and
$|U|\le A_c e^{C_1\epsilon_f L+o(L)}$ at $t_f$.
Take $C_2\epsilon_b<\epsilon_f/100$. In the three
variables of \eqref{e:cross-bessel} the initial vector,
in phase $S_b$, is by \eqref{e:redshift-screen}
\[
 A_*z_b^{1/2}\left[\tfrac{i\varsigma d_3}{2}
           T_\varsigma(1,\varsigma,0)+O(e^{-\epsilon_b L/4})\right].
\]
The longitudinal part contributes exponentially little
since $\zeta=d_3e_3+O(e^{-c_0L/2})$. Fixed position
integration gives $N(S_f-S_b)=\varsigma(z_b-z_f)+
O(e^{-c_0L/4})$. The finite endpoint version of
\eqref{e:two-bessel}, using the small $z_f$ expansions
there, now gives
\[
 \delta c_{231}=A_c\left(i d_3 b_\varsigma(1+2u)T_\varsigma
                                              +O(e^{-cL})\right).
\]

\subsection{The coframe in the inverse}

Take the varying $\omega$ as reference, writing the
recovered rows as $\theta=J\omega$. The inputs of
the normalized inverse are $I,\bar k$ and degree zero
is orthogonal diagonalization with gaps $\ge c/L$.
On the background $J-I=O(e^{-c_3 L})$. Use
\begin{equation}\label{e:optical-scaling}
 \lambda'=Ne^{\epsilon_f L/8},\qquad
 \partial'=(\lambda')^{-1}\partial,\quad D'=\lambda'D,\quad
                        \theta'=\sqrt{\lambda'}\,\theta .
\end{equation}
This scales both spatial coordinates and keeps the
numerical curl, mixed matrix and normalized equations
unchanged. On a unit disk all background spatial factors
are $\le e^{-3\epsilon_f L/4}$. On that disk Taylor
polynomials of variations through the required order
obey
\[
    |\delta W|\le A_c e^{\epsilon_f L/30},\qquad
                |U|\le A_c e^{2C_1\epsilon_f L}.
\]
Indeed the carrier costs $O(N)$ per derivative and
one missing carrier derivative absorbs the prefactor
in \eqref{e:ordered-free}.

The inverse can use $D,c,\bar s,\bar k$ alone. Replace
the volume derivative by
$D_b\log|\det\omega|=\bar s_b-\sum_j\bar c_{jbj}$
in density one. For $J\omega$ only $D\log\det J$ and
terms with $DJ$ are added. Ordered optical derivatives
are preserved in the recursion, since removing the
diagonal frequency from $\partial_t(D_a f)$ for a term
of weight $\rho$ leaves the optical derivative of its
nilpotent part and $D_a(\rho(n))f$. In a positive
degree variation of $k,c,s$ at least one small background
factor remains. When a $D$ varies, the innermost
$UD$ at that variation acts on a pure background
expression. This derivative costs only $G^C$ in original
units, retaining a factor $e^{-c_4L}$ to absorb the
larger estimate for $U$. Later derivatives may all
fall on $U$ and use the new units. Degree $2j'$ has
$O(j')$ derivatives with divisor and distribution cost
$e^{o(L)(j'+1)}$ using equal disk losses through $K$.
Consequently $|\delta J|+|\delta\nu|\le A_c e^{\epsilon_f L/15}$.
These substitutions are made on the full geometric
variation before separating roots. Recovering the
coframe and its first derivatives costs $e^{O(L^2)}$
and fixed additional derivatives on the negligible
tail, so no separate exact constraint for a truncated
phase is needed.

In $W_1=-\theta_1\cdot\curl\theta_1=e^{2\ell_1} F$
the expression in this basis is
\[
 \sum_{a,b}J_{1a}J_{1b}\bar c_{jkb}
       -\sum_{a,b}J_{1a}\omega_a\cdot(\nabla J_{1b}\times\omega_b),
            \qquad (a,j,k)\ \text{cyclic}.
\]
The second sum has the form $JDJ$. Thus
$\delta W_1=\delta c_{231}+O(A_c e^{-cL})$ using
$|D'|\le e^{-3\epsilon_f L/4}$ on $\delta J$.
Write $H_0=\diag(e^{\ell_a})$ and
$V_\theta=\delta\theta\,\theta^{-1}$. The matrix
$L_0^{-1}H_0^{-1}V_\theta H_0L_0$ splits into
$L_0^{-1}\delta(\log H_0)L_0+L_0^{-1}\delta L_0$
and $\delta C C^{-1}$. Entry $ab$ involves only
$e^{\ell_j-\ell_i}(V_\theta)_{ij}$ with $i\le a,j\ge b$.
The diagonal and upper entries lose $e^{o(L)}$, entry
$32$ loses $\le e^{0.18L}$ and the rest $\le e^{0.62L}$.
Read $p_w=2(\nu_3-\nu_2)(L_0)_{32}$ and the other
momenta from $2L_0^{-1}nL_0$. Since $A_F\ge A_c e^{0.54L}$
these are precisely the margins of \eqref{e:free-wave}.
The term $W_1\delta\ell_1$ is exponentially small.

For positive amplitude derivatives remove the carrier
first, replacing $D$ on the varied expression by
$D+iN D S_f$. Use the finite Taylor norm at radius
$e^{-L/8}$. The phase term is $\le e^{-3\epsilon_f L/4}$
in this norm and \eqref{e:ordered-free} gains
$e^{-(1/8-2\epsilon_b)L}$ per derivative before the
$G$ costs. The same bounds persist on a smaller disk.
Extracting coefficients costs at most $e^{a L/5}$
including factorials, as claimed.
\section{The part of the word still to come}\label{s:opticalsuffix}

Write $\mathcal S$ for the completed free substitutions
up to $t_f$, including the constant final free time
and the agreed order of axes. The pending curvature
step is $i_0$. Set $\mathcal G_j=\mathcal G(v[j])$.
We first move the inverse from $t_Q$ back to $t_f$,
allowing even a permanent final flight between the two.

\subsection{Moving the observation slice}

For one incident mode with the coordinate choice of
Section~\ref{s:opticalgauge} and fixed density,
\begin{equation}\label{e:inverse-return}
 D\mathcal S(\mathcal G_j)\delta\mathcal G_j
 =D\mathcal I_f\,\delta(\gamma,\mathcal V)(t_f)+E,\qquad
       |\partial^s E|\le e^{-L^{p+2}}\quad (s\le2m+L^{0.1}).
\end{equation}
Here $\mathcal I_f$ is the order $K$ inverse there,
and the estimate includes reading the twist.

Indeed in the units \eqref{e:optical-scaling} principal
row reflections commute with the change of scale. By
the optical evolution and the integrated positive part
bound, $|\widetilde D(t)|\le C|\widetilde D(t_f)|$ up
to $t_Q$. The relative exterior product disks and
the positive normalized metric comparison, with factor
at most $e^{Cr}$ between labels, give
$|D'|+|\widetilde D'|\le e^{-3\epsilon_f L/4}$ on a
fixed disk throughout. The old negative log widths
are at most $j+O(P_0^4+(1+\log Q)^8)=o(L)$, and the
further input changes on each window are $<e^{-P^{70}}$.
Free brackets are unchanged under the scaling, so all
inactive ones retain their small bounds.

Between successive deep slices use the original windows,
cutting the first at $t_f$, with order $K$ and common
depth $h=L^{0.8}$. Shrink radii by polynomial factors
at each step for total negative log cost
$O_p((1+\log Q)^6)$. By \eqref{e:inactive-sum} each
nonzero term at degree $2k$ uses at least
$\max(0,2k/3-3)$ inactive factors, and a mixed term
uses at least one. Costs are
$e^{C_p(k+1)(r+(1+\log Q)^7)}$ by the digit margins
and $\log K=O_p(\log L)$. Pure active sums retain their
original denominator bounds. The equations and overlaps
after clearing denominators have residual $e^{-cKh}$.
Use weight $e^{h/3}$ on the optical difference and
radius loss rate $2e^{-h/2}$ in the augmented evolution
of Section~\ref{s:finiteinterval}. The latter costs
negligible width in time $O(Q^2)$. The next recovered
line agrees to $e^{-K L^{0.6}}$.

For differentiation allow complex symmetric increments
of $\gamma,\gamma\mathcal V$ at $t_f$ of size $e^{-L^{40}}$
on radius four in the new variables. The augmented
equations propagate these increments with difference
$<e^{-L^{39}}$, allowing $e^{CP^2+O(L)}$ at each
change of frame and $O(Q^2)$ time. The analytic equations
preserve the constraint definitions also for such data
by local uniqueness. At each deep slice the low and high
order comparison with its own reference gives error
$<e^{-P^{12.3}}$ from the original $P^{12}$ sum. This
suffices locally since the fixed centres and word cost
$\le e^{CP^3}$ on that window. Start the high order
comparison anew at each slice and return only the
$e^{-K L^{0.6}}$ differences along the completed word.
The cumulative inverse cost is $\le e^{CQ^3}$ since
the active divisors at the actual centres are bounded
below by inverse powers. Returning past $t_f$ and
replaying to $t_f$ cancel exactly. The two analytic maps
in \eqref{e:inverse-return} before differentiation thus
agree to $e^{-K L^{0.5}}$ on radius
$e^{-O_p((1+\log Q)^7)}$. Cauchy costs $e^{2L^{40}}$
for the variation and $e^{O((s+1)L)}$ for spatial jets.

To pass to the real variation use its Taylor polynomial
through $CK$ at $t_f$. The coarse energy gives bounds
$e^{L^{32}}(C_0N)^a$ on these derivatives. In radius
$3/\lambda'$ the remainder through $C'K$ derivatives
is $\le N^a e^{-(C-C')\epsilon_f KL/10}$. The remaining
optical distance in new coordinates is much smaller
than one. The augmented symmetric energy with weights
$N^{-a}$ costs $e^{CL^{30}+O(C'K)}$, and the last
inverse, reversal and replay at most $e^{C''KL+O(L^{30})}$.
Choose $C'$ for all required derivatives and then $C$
large. This proves \eqref{e:inverse-return} for smooth
variations and the negligible density errors as well.

After the substitutions of Section~\ref{s:freewave}
denote the right hand operator on $V$ by $\mathcal R_f$.
On a physical disk of radius $e^{-o(L)}$, its derivative
coefficients of spatial order $s\le C(k+1)$ from degree
$2k$ are bounded by
\[
               e^{C L^{30}-ck L^{0.8}}(\lambda')^{-s}.
\]
Use the parameter disk $|z|\le e^{h/8}$ of the inverse
at each point, differentiating in $D,c,\bar k,\bar s$
and testing on normalized monomials in scaled units.
One unweighted variation of $D'$ can lose $e^{O(h)}$,
and the coframe conversion costs $e^{O(L^2)}$.
Analytic outer operations allow a smaller parameter
disk and summation of the tail with order $\le C(K+1)$.
It follows that \eqref{e:energy-penalty} still holds
at this new slice for any stopped root. The extra
$CN/\delta$ per derivative is absorbed by $\lambda'$.

\subsection{The symbol after the slice}

Let $w$ consist of the $Z,Y$ operations from $F_{i_0}$
to the tested output strictly after it, leaving all
$X$ operations in place but omitting them in $d_w=\#w$.
At $g_a$ put
\begin{equation}\label{e:suffix-product}
 P_w(\eta)=\prod_{\rho\in w}
    \frac{-\beta_\rho}{k_\rho^2}A_\rho((D_sY)^{-t}\eta),\qquad
 u_\rho=\frac{(D_sY)^{-1}A_\rho}{|(D_sY)^{-1}A_\rho|}.
\end{equation}
The plane directions in \eqref{e:omit-strips} are
chosen also for all $u_\rho$. When $|\eta|\le2$ and
$|u_\rho\cdot\eta|\ge L^{-6}$,
\[
 |\log|P_w(\eta)|-(\mathfrak B-G_{i_0})|\le L^{0.09},
                              \qquad |G_{i_0}|\le L^{0.1}.
\]
Sum the logarithms using the relative comparisons at
$a$, the pivot bounds and the assumed prehistory of
\eqref{e:horizon-depth}.

In $D\mathcal F(g_a)\delta\mathcal G_j$ insert
$D\mathcal S^{-1}(\mathcal S\mathcal G_j)
D\mathcal S(\mathcal G_j)$. Use \eqref{e:inverse-return}
on the second factor. In the first change the base point
to $\mathcal S g_a$. The coefficient change on radius
$e^{-a-L^{0.2}}$ is $\le e^{-A(j)+CL^{30}}$ since
only the actual completed prefix is used. The single
mode output from $\mathcal R_f$ has crude bounds
$e^{CL^{32}}(CN)^s$. Thus Leibniz costs only
$e^{O(m\log(m+2)+L^{40})}$ beyond
$e^{\mathfrak B+ml-A(j)}$. After summing with the
input amplitudes the error in the units of
Section~\ref{s:opticalgauge} is $O(e^{-c L^{p-1/4}})$.
The exact cancellation leaves only the derivative of
the remaining word at $\mathcal S g_a$ on $\mathcal R_f$.

For a positive cap direction with
$|\xi-\xi_\mu(e)|\le L^{-40}$ put
$\eta=q_\mu(t_f,x,\xi)$, $h=e\cdot\eta$. On root
$\mu$ the $m$th derivative in direction $e$ now equals
\begin{equation}\label{e:suffix-wave}
 \begin{aligned}
  &e^{iNS_f}(iNh)^m N^{-s_0-1}(iN)^{d_w}
                     P_w(\eta)A_F(N,\eta)\\
  &\hspace{27mm}{}\times
      \left(i d_3 b_\mu(1+2u)T_\mu+O(e^{-L^{0.8}})\right).
 \end{aligned}
\end{equation}
The error is absolute on unit polarizations. Elsewhere
on surviving graphs the bound is
$e^{\mathfrak B+L^{60}}(Nh)^m$. Use conjugation and
root interchange on the opposite cap.

Indeed apply \eqref{e:weighted-entry} starting at $i_0$
in units $\Lambda_{\rm loc}=e^{a+L^{0.15}}$.
On independent twists the coefficient bound is the
local absolute gain times $e^{2D_*}$,
$D_*<L^{0.1}$. On the other two groups gain also
$e^{-T'_1},e^{-2T'_1}$ respectively, where
$T'_1=\log\Lambda_{\rm loc}-\log|F_{i_0}|$. Relative
to $A_F/\Lambda_{\rm loc}$ both groups in
\eqref{e:free-wave} therefore gain $e^{-0.15L}$.
The highest derivatives on the twist yield
\eqref{e:alternating-symbol}, with all unit changes
cancelling. Each missing order gains
$\Lambda_{\rm loc}/N\le e^{-d/2}$. Each derivative
on a coefficient gains the same margin by its disk.
If $v$ factors of $N$ are lost in the oscillatory
product rule, at most $2v$ indices enter higher phase
derivatives or amplitude derivatives. The latter cost
at most $e^{L/5}$ per index and the former
$G^{C(v+1)}$ in total. Counting assignments gives a
relative bound $e^{O(D_*)-Lv/2}$ for $v\ge1$.
This gives \eqref{e:suffix-wave} and without division
by the leading symbol gives the crude estimate.

\subsection{A common scale for the two roots}

Choose $\varsigma$ as in \eqref{e:two-supports},
$h_*=h_\varsigma(e)$, $N_*=e^{l_*}$ with $|l_*-L|\le1$,
and define
\begin{equation}\label{e:common-height}
 \mathcal B_*=N_*^{d_w-s_0-1}|P_w(\eta_\varsigma)|
              A_F(N_*,\eta_\varsigma),\qquad
                   |\log\mathcal B_*-\mathfrak B|\le L^3 .
\end{equation}
For $|l-l_*|\le L^{-200}$ and $m=A'(l_*)+O(1)$ all
single root readings have norm $\le C(Nh_*)^m\mathcal B_*$.
For incident direction within $Ce^{-L/2}$ of the chosen
maximum the modulus outside the parentheses in
\eqref{e:suffix-wave} is $(1+o(1))(Nh_*)^m\mathcal B_*$.
Indeed beyond distance $L^{-40}$ the height loss
$cL^{-80}$ absorbs the crude costs. Near a maximum the
positive log ratio of the prefactors to $\mathcal B_*$
is at most
\[
 C(1+n)(L^{-200}+L^6|\eta-\eta_\varsigma|).
\]
Take ratios separately for each factor using
\eqref{e:omit-strips}. On the other root the additional
distance is $\le C_pL^{12}(s_*+L^{-2p})$. This costs
$o(1)$ if $s_*\le L^{-p}$ and otherwise is absorbed
by the loss $c_p m s_*/L$. The screen row has bounded
norm by \eqref{e:redshift-screen}. The estimates apply
also at the adjacent order $m+1$.
\addtocontents{toc}{\protect\newpage}
\contentspart{Transverse forces and the launch of a normal}
\section{A simultaneous square sum estimate}\label{s:squarewaves}

The word in \eqref{e:suffix-wave} may vary measurably
from point to point. Summing its errors in absolute
value over all modes would lose the square norm. Instead
we separate every coefficient depending on this word
from a common family of propagators.

\subsection{One phase on each root}

On a fixed convex frequency patch in a compact annulus
let $z=\zeta/N_*$ and consider
\[
 Af(x)=\sum_\zeta e^{iN_*S(x,z)}a(x,z)\widehat f(\zeta).
\]
Use normalized torus measure, $S-x\cdot z$ periodic,
a fixed $C^{240}$ bound on local lifts,
$|S_{xz}-I|\le1/4$ and an invertible position map
$x\mapsto S_z$ on a neighbourhood of the support.
If $a$ is supported inside the patch and
\begin{equation}\label{e:graph-bounds}
 |a|\le C,\qquad |\partial_{x,z}^d a|\le N_*^{(d+1)/1000}
                                    \quad(1\le d\le100),
\end{equation}
then $\|A\|_{2\to2}\le C'$. Indeed the left symbol of
$A^*A$ at $(v,z)$ is given by Poisson summation with
phase $S(x,z)-S(x,\eta)+(v+\ell)\cdot(\eta-z)$ in
$(x,\eta)$ for each period $\ell$, amplitude
$a(x,\eta)^*a(x,z)$ and factor $(N_*/2\pi)^3$.
Sixteen integrations by parts in $\eta$ for large
periods or in the phase gradient away from stationarity
give $O(N_*^{-2}(1+|\ell|)^{-6})$ through six $v$
derivatives. At the unique critical point $\eta=z$,
$S_z=v+\ell$ the Hessian has absolute determinant
$|\det S_{xz}|^2$ and signature zero. The symbol is
\[
          b_0+O_{C_v^6}(N_*^{-4/5}),\qquad
                    b_0=a^*a/|\det S_{xz}|.
\]
After translation and smooth reduction to a quadratic
phase the critical value is zero. Fourier inversion in
six variables bounds the error by integrating the
squared frequency divided by $N_*$ with ten additional
amplitude derivatives. This gives the stated margin
even with the six parameter derivatives. The remainder
has vanishing Fourier row and column sums. For
$C_0\ge\sup|b_0|$ use $D=((1+C_0)I-b_0)^{1/2}$.
Its first twelve derivatives cost $O(N_*^{1/30})$ and
\[
 \operatorname{Op}(D)^*\operatorname{Op}(D)
       =\operatorname{Op}(D^*D)+O_{2\to2}(N_*^{-4/5}).
\]
Replacing the intermediate frequency by the right
frequency costs their distance divided by $N_*$ with
one derivative. Eight position derivatives suffice for
each weighted Fourier sum. This proves the bound.
One may glue compatible formulas on balls of radius
$N_*^{-o(1)}$ by a bounded overlap partition whenever
the derivative estimates have slack. Even an error
$O(N_*^{-5})$ per mode is harmless.

For each block and fixed $t_f$ the two phases of
Section~\ref{s:opticalcaps} can be chosen simultaneously
for all retained labels. In each band take the union
of the smaller balls there, using convolution of an
intermediate neighbourhood for a position cutoff of
derivative costs $C_k h_P^{-k}$. Use the local
$|\widetilde D(t,x)|$ in place of $D_*(t)$ to smooth
the square root. They differ by bounded factors.
The Hamilton field integrals through 300 derivatives
are $\le e^{-P^{0.6}}$ on later bands and arbitrarily
small on the first. The common initial graph at $t_e$
extends by cutting off its small deviation from a
translation on a larger block. Thus both graphs have
the required bounds, with a true neighbourhood of
radius $e^{-C L^{0.4}}$ in position and $cL^{-4}$
in direction at successful points. Use these common
graphs already in choosing the supporting directions.
The times in \eqref{e:horizon-times} may be restricted
to a fixed number of pairs for each $L$ by using grid
spacing $c'\epsilon_b L^2$ in $[cL^2,CL^2]$. The
two fractions then vary by at most ten percent within
their strict margins.

\subsection{Derivatives in position and frequency}

Fix one such pair, rotation, root $\mu$ and incident
support direction for one of the roots. The latter
determines $e=e(x)$ by local inversion in
\eqref{e:two-heights}. Write $h_0=h_\mu(e)$,
$\eta_0=\eta_\mu(e)$, $A_0=A_F(N_*,\eta_0)$.
Let $B_g(x,z)$ be the full amplitude of each component
in \eqref{e:free-wave}, with the base factor and carrier
removed. Set $\beta_g=0$ for $F$, $0.3$ for
$M^-,p_\chi$ and $-0.2$ otherwise. For
$|\log|z||\le2L^{-200}$ and
$|\xi-\xi_\mu(e)|\le2L^{-40}$, on position neighbourhoods
of radius $e^{-o(L)}$ we can use
\begin{equation}\label{e:mixed-optics}
 \begin{gathered}
 |B_g|\le C A_0 e^{\beta_g L},\qquad
 |\partial_{x,z}^b(A_0^{-1}\partial_x^a B_g)|
 \le C e^{\beta_g L+aL/5+\sigma_1 L(b+1)},\\
                  a\le C_* K,\qquad b\le110
 \end{gathered}
\end{equation}
for any prescribed $\sigma_1>0$ by choosing
$\epsilon_f,\epsilon_b$ sufficiently small.

Indeed use the actual order $K$ inverse at $t_f$,
ordered by speeds. The pivots have relative margins
$e^{-L^{0.08}}$, and $\kappa=-\nu_1-\nu_2$,
$u=\nu_1/\kappa$ and $z_f=N|b_0\cdot\eta|
e^{\ell_1+\ell_2}/\kappa$ determine the normalization
without differentiating an encounter index. Relative
disk bounds persist on radius $G^{-C}$ and fixed positive
derivatives of $\log A_0$ cost $e^{o(L)}$. The ratio
$A_F(N,\eta)/A_0=1+o(1)$ follows from the angular margins.

Use the actual finite transport sums and ordered integrals
for the amplitudes, using the frozen equation only for
the size estimate. This avoids differentiating an
unspecified small remainder. The true graphs give
compatible formulas by uniqueness, taking the same
oriented eigenframe at $t_b$. At entrance each radial
derivative costs polynomial factors and angular derivatives
obey \eqref{e:finite-optics}. In the remaining phase
$N(S_b-S_f)=-\mu N\int_{t_b}^{t_f}H\,\dd t$ each positive
mixed derivative costs $e^{3\epsilon_b L}G^{C(a+b+1)}$,
as does each differentiated generator insertion.
Thus \eqref{e:ordered-free} in the same units becomes
\[
 G^{C(j'+a+b+1)}
 \exp\{(C_1\epsilon_f+4\epsilon_b(a+b)-(1-6\epsilon_b)j')L\}.
\]
In the inverse, derivatives in $z$ preserve the optical
factor even on the carrier, and the innermost varied
optical derivative still acts on the background. Use
the Taylor norm of radius $e^{-L/8}$ as before. In units
of $A_c$ the cost is at most
$e^{(C_2\epsilon_f+C_2\epsilon_b(b+1))L}G^{C(b+1)}$.
Take the exponent less than $\sigma_1 L(b+1)/4$.
The triangular losses and $A_0/A_c\ge e^{0.54L}$
leave the margins in \eqref{e:mixed-optics}. For
$a=b=0$ use \eqref{e:free-wave} directly.

\subsection{Variable words}

For $m$ nearest to $A'(l_*)$, $s=m,m+1$ and
$|l-l_*|\le L^{-200}$ write $D_w$ for the linear
reading after the replacements of
Section~\ref{s:opticalsuffix}. On unit base modes
$F_\zeta$ with coefficients $b_\zeta$ in the two
initial matrix spaces, we have
\begin{equation}\label{e:square-optics}
 \left\|\sup_w\left|\sum_\zeta
     \frac{\partial_e^s D_w(F_\zeta)}{(Nh_*)^s\mathcal B_*}
                             \right|\right\|_{L^2(dx)}
       \le C\left(\sum_\zeta|b_\zeta|^2\right)^{1/2}.
\end{equation}
The supremum allows all admissible choices at each
point with the specified incident direction, up to
the fixed rounding of the net. Derivatives freeze $e$.
Projection of the initial matrices onto transverse
trace free components is smooth in direction.

Treat the roots separately. With $d'=d_w$ let
$B_0=N_*^{d'-s_0-1}|P_w(\eta_0)|A_0$. The comparison
after \eqref{e:common-height} gives
$(h_0/h_*)^s B_0/\mathcal B_*\le C$, a measurable left
multiplier. Use $h_0,B_0$ on this root. Cut off smoothly
to the region of \eqref{e:mixed-optics}, retaining the
half widths. The lost directions cost $O(e^{-L^2})$
per mode by the height penalty. Write $q=q_\mu(t_f,x,\xi)$,
$h=e\cdot q$. For all derivatives on the twist carrier
the normalized amplitude up to a measurable unit factor
is
\[
 |z|^{-s_0-1}(h/h_0)^s\frac{B_F}{A_0}\,
 |z|^{d'}\prod_{\rho\in w}
       \left(1+\frac{u_\rho\cdot(q-\eta_0)}{u_\rho\cdot\eta_0}\right).
\]
The first three factors satisfy \eqref{e:graph-bounds}
with slack for $\sigma_1<10^{-6}$. The height ratio is
at most one and $s$ is polynomial in $L$. Expand the
others in $L^{100}(|z|-1)$ and components of
$L^{25}(q-\eta_0)$. These factors have modulus at
most one and fixed derivatives of polynomial cost.
Grouping by ordered component lists, the sum of the
suprema of the measurable coefficients is at most
\[
 \sum_{a,b\le D}\binom{D}{b}L^{-100b}
              \binom{D}{a}3^a L^{-19a}\le C,\qquad
                         D=\lceil3L^{0.001}\rceil.
\]
Thus \eqref{e:graph-bounds} applies without counting
the number of words.

For the lower terms write the differentiated word
as $\sum c_{g,I}(x)\Lambda_{\rm loc}^{-|I|}\partial_I
(\delta g)$ in original input units, $k=|I|\le d'$.
By \eqref{e:weighted-entry} and Cauchy on the disks
at $a$,
\[
 |\partial_e^b c_{g,I}|\le |P_w(\eta_0)|\Lambda_{\rm loc}^{d'}
        e^{L^{0.2}+b(L-2L^{0.98}+L^{0.3})} w_g ,
\]
where $w_g=\Lambda_{\rm loc}^{-1}$ for $M^-,p_\chi$
and one otherwise. Indeed the twist input costs
$\Lambda_{\rm loc}^{-1}$, each curvature jump gains
$\Lambda_{\rm loc}^2$ and a twist output recovers
$\Lambda_{\rm loc}$. The two other groups use
$2T'_1,T'_1$ as before. Remove the bounded measurable
coefficient in this inequality. If $b$ derivatives
hit it and $v$ powers of $N$ are missing among the
remaining $s-b+k$, the normalized smooth term costs
\[
 e^{2L^{0.2}+Cd'}w_g e^{\beta_g L}
                 e^{-L^{0.98}(d'-k+b)-Lv/2}.
\]
Use \eqref{e:mixed-optics} and the count of at most
$2v$ indices on higher phase derivatives or the amplitude.
There are at most $e^{Cd'}(C(s+d'+1))^{C(b+v)}$
assignments including multiplicities. Terms with
$d'-k+b\ge20L^{0.02}$ or $v\ge30$ cost $<e^{-8L}$
in total per mode. Of the remaining $\le e^{L^{0.1}}$
terms each except the leading twist gains at least
$e^{-L^{0.97}}$. Separate also by $d'\le D$.
Only common graph factors, normalized amplitudes and
phase derivatives of orders $\le2v+1$ remain. After
pulling $e^{-L^{0.96}}$ into the left multiplier the
smooth factors satisfy \eqref{e:graph-bounds}, since
their additional derivatives cost only polynomial
factors and $e^{\sigma_1 L(i+1)}$ at order $i$.
Their operator norms sum to $o(1)$. The same lists
dominate the pointwise supremum by taking absolute
values of the common outputs. This proves
\eqref{e:square-optics}.
\section{Bounds for all reflection shifts}\label{s:allshifts}

Keep the notation of Theorem~\ref{t:clock-balls}. Write
$W_j=P_0+j$, $R_j=rD_j/\lambda$ and $\tau=1/(1000p)$.
In the Wiener ball put
\begin{equation}\label{e:polynomial-budgets}
         H_j=W_j^{30000p},\qquad T_j=W_j^{3\cdot10^7p^2}.
\end{equation}
For the ball in \eqref{e:averaged-orders} retain these bounds for
$j<Y_0=\lceil P_0\rceil$. Set
\begin{equation}\label{e:era-budgets}
 Y_{i+1}=\lceil\exp(Y_i^{1/10})\rceil,\qquad
 H_j=e^{Y^{0.3}},\quad T_j=e^{Y^{0.5}}
                      \quad (Y=Y_i\le j<Y_{i+1}).
\end{equation}
Require the frequency of the fixed block of
\eqref{e:horizon-block} to converge uniformly to its
Gauss frequency on the initial angle compactum. This
is possible by Egorov before choosing the density point.

\begin{proposition}\label{p:allshifts}
With arbitrarily small further loss in labels and
rotations all reflections continue and in era $j$
each output satisfies
\begin{equation}\label{e:ordinary-shifts}
 \begin{aligned}
 &|\mathfrak V|+|\mathfrak B|+|\log|F||+|\log|M||
        +|\log|K||+\log(2+|C_{\rm fr}|+|p_{\rm can}|)\\
 &\hspace{45mm}\le \min(R_j^{0.01},H_j).
 \end{aligned}
\end{equation}
Omit the $K$ logarithm when the swap is absent.
The indicated variables, velocities, used inverses
and log shifts through this era have physical jets
through $(1+j)^{b_0}$ bounded by $e^{CH_j}$ for any
preassigned $b_0<100$. The right side of
\eqref{e:ordinary-shifts} may be decreased to
$\min(R_j^{0.005},H_j^{0.9})$. Starting after any
inherited finite prefix with the wider bounds, the
additional losses have uniformly vanishing tails.
\end{proposition}

\subsection{The volume at one frequency}

At a given $L$, under the conditions of
Section~\ref{s:horizon} at an earlier encounter, the
event \eqref{e:first-large} for any admissible later
output has product volume bounded by
\begin{equation}\label{e:single-loss}
        C_r E_L+
                              C e^{-L^{0.01}} .
\end{equation}
The first term is absent in the Wiener ball. In
\eqref{e:averaged-orders} take a selected $L$ as specified
below and words with at most $\frac14\exp((\log L)^{0.6})$
letters. The estimate includes the exceptional set of
\eqref{e:must-cancel}.

For each possible failure use the common graph and
times of Section~\ref{s:squarewaves}. With doubled
strip widths in \eqref{e:omit-strips} a fixed positive
area remains. A maximal packing supplies $\ge cL^{24}$
disjoint disks of radius $c'L^{-12}$ centred there.
On a subdisk of each, \eqref{e:two-supports} gives
a sign whose incident image contains at least
$c_p L^{16}$ net directions away from the boundary.
Images for equal signs are disjoint by invertibility.
Thus at least $c_p L^{40}$ directions are usable.
For the sparse orders use instead the second choice
of Section~\ref{s:opticalcaps}, giving $\ge c\rho_L^{-6}$
usable directions among $O(\rho_L^{-6})$. The additional
strips here come from the factors of \eqref{e:suffix-product}.

For each direction choose a complex unit polarization
with $|T_\varsigma|\ge c$ and $T_{-\varsigma}=0$
if the other maximum is within $2L^{-40}$ of this
direction. At the constant initial metric the two
screen components satisfy $h_++h_-=h$ and
$i(h_+-h_-)=2l_{\rm II}$, where $h,l_{\rm II}$ are
the transverse trace free metric and second form
amplitudes. The joint inverse stays bounded even when
the two rows are taken at different nearby initial
metrics. Prescribe the transported $12$ component on
one screen and zero on the other. The fixed polarization
net changes these rows by $O(\delta_1)$, and rounding
costs $o(1)$ by the $e^{o(L)}$ first direction derivative
bound. Use geometric matrix coordinates before projection.
If the other direction is farther away its contribution
already has the height penalty.

For $m$ nearest to $A'(l_*)$, $s=m,m+1$ use the units
\begin{equation}\label{e:carrier-units}
             Q_s=\sigma e^{-A(l_*)}(N_*h_*)^s\mathcal B_* .
\end{equation}
The positive central mode on the selected root gives
$z+o(1),iz+o(1)$, $c_1\le|z|\le C_1$, by
\eqref{e:suffix-wave} and the nonzero Wronskian.
The opposite root costs at most $C\delta_1+o(1)$ even
for coincident heights. After adding the conjugate,
at least one order has modulus $\ge c_1$ in these
units for sufficiently small $\delta_1$. Outside
$|l-l_*|\le L^{-200}$ in the central band,
\[
       A(l)-A(l_*)-s(l-l_*)\ge c_p L^{p-402}.
\]
This absorbs the crude costs, the number $e^{O(L)}$
of modes and $1/\sigma$. All earlier replacements
and \eqref{e:must-cancel} cost $o(Q_s)$ since
$|\log Q_s-(\mathfrak B+sL-A(L))|\le C_p L^{p-1}$.

In the remaining interval only this pair belongs to
the centre. For the perturbation $v-v^\circ$ set
\begin{equation}\label{e:two-splittings}
 b_\zeta=\frac{N^{s'}I(v-v^\circ)_\zeta}
                   {\sigma N_*^{s'}e^{-A(l_*)}},\quad
 b=b^{(1)}+b^{(2)},\quad
 \|b^{(1)}\|_1\le3\delta_2,\qquad
 \|b^{(2)}\|_2\le2\|c_m\|_2 .
\end{equation}
Here $s'=s$. The same decomposition holds for
$s'=s-s_0-3$ below. Use \eqref{e:integer-order} at
the single order $m$ before projecting to the interval.
This order is marked for the sparse net. On the interval
$(N/N_*)^{s'-m}=1+o(1)$ for all these choices.
The first term contributes $\le C\delta_2<c_1/4$ by
\eqref{e:common-height} and its comparison. In the
Wiener ball this suffices. Otherwise \eqref{e:square-optics}
and Chebyshev bound the volume on which the second
term can supply $c_1/2$ at one of the two orders.
Integrate in rotation, sum over the fixed number of
slice pairs, polarizations and signs and all directions
of the chosen net, then divide by the lower bound on
the multiplicity. The sum of the squared norms divided
by that multiplicity is $\le C E_L$.
This proves \eqref{e:single-loss}.

\subsection{The first eras and the Wiener ball}

For all available permutations of the principal rows
require the two normalized pivots to exceed $(r+j)^{-10}$
in modulus. Include the incident line of a possible
zero twist. The rotation loss is
$C\sum_j j^2(r+j)^{-10}$. Then
$|C_{\rm fr}|\le C(r+j)^C$ and
$|1/M|+|1/K|\le e^{C(j+\log r)}$ for the swaps by
differences of frame entries. Make also the single
early deletion of Section~\ref{s:opticalcaps} and
the summable relative disk and interpolation deletions
for all $L\ge P_0^{1000}$.

For each fixed $C_*$ the strengthened bounds through
$R_j\le r^{C_*}$ follow from the regular preparation
$G$. The first $O_{C_*}(\log r)$ digits used here agree
with those of $u_*$ by the exponential angle error and
polynomial cylinder margins. Shrinking the disks of
$G$ over $O_{C_*}((1+\log r)^3)$ letters gives changes
$\le P(\log r)/(rD_j)$ for the frame and $\le P(\log r)/r$
for momenta and twist per step by \eqref{e:alternating}.
The initial three coefficients near one retain fixed
margins. A small constant rotation gives a lower
triangular factor close to identity, dividing $F$ by
the square of its first diagonal entry. The $21,32$
momentum entries change by near unit factors plus
bounded multiples of speed differences. Thus the
margins persist. Through any fixed polynomial in
$\log r$ orders the actual jet differs from $G$ by
$<e^{-R_0^{1.3}}$ by the first recovery and summing
the window errors with \eqref{e:narrow-width}.
Its finite Taylor polynomial therefore transfers the
bounds, with total cost exponential in a polynomial
in $\log r$.

If $R_j\le W_j^{10^8p}$ this applies since the
exponential lower bound on $D_j$ implies $j=O_{B,p}(\log r)$.
Otherwise suppose the bounds hold up to era $j-1$.
In $[W_j^{13000},W_j^{14000}]$ there is an earlier
$R_k$ satisfying \eqref{e:horizon-block}, $k<j-1$.
Indeed first cross the lower threshold in $O(\log W_j)$
digits and use the waiting bound and short block digit
bounds, increasing the scale by at most a power of
$1+\log W_j$. For its encounter $i_0$ take
\[
 L_0=\lfloor75d_{i_0}/89\rfloor,\qquad
               L_{s+1}=L_s+\lceil20 L_s^{0.98}\rceil .
\]
Through $10Cj^3+10$ steps the change is $o(L_0)$.
All these integers are between $W_j^{12000}$ and
$W_j^{15000}$ with the same admissible flight and word
length $Cj^3<L_s^{0.001}$. The prefix through $F_{i_0}$
satisfies the first bound in \eqref{e:first-large}
at $L_0$. Test successively $M_{i_0},F_{i_0+1},\ldots$
through the last $M$ of era $j$. Outside the Wiener
exceptional sets,
\[
       \mathfrak V_{\rm current}<A(L_s+5L_s^{0.98})
                            <A(L_{s+1}-8L_{s+1}^{0.98}).
\]
This also excludes zero twists. Read the next $F$
before using $X$ and stop at the last $M$ without
assuming another nonzero twist.

At one additional $\widehat L$ use the relative disks
of Section~\ref{s:twobands}. Insert the Taylor polynomial
of $g-g_a$ through $C(1+n+(1+j)^{b_0})<\widehat L^{0.01}$
orders. Its norm $\le e^{-A(a)+\widehat L^{p/10}}$
lies in the perturbation disk of
\eqref{e:alternating-change}. All used divisors and
inverses cost $\le e^{20\widehat L^p}$. Sum the $Z$
increments of $p_\chi$ and the $Y$ increments of $K$
for the momenta. For the last $K$ if needed use its
rotation bound at the centre and shrink the disk by
$e^{-C\widehat L^p}$. Cauchy bounds the logarithms of
jet norms by $C((1+j)^{b_0}\widehat L^p+\widehat L^{p+1})$,
below both strengthened bounds. This proves the Wiener
assertion. In the averaged ball for $j<Y_0$ only
finitely many intervals are needed. Their absolute
sums are bounded by $C_r\delta_2$ from the square norm,
so choose $\delta_2$ small also for this finite set.

\subsection{One volume estimate over many eras}

Suppose the first failure of the strengthened bounds
occurs at $Y\le j<Y_{i+1}$, allowing termination or
a failure of the jet estimates. There are at most
$Cj^3\le e^{4Y^{0.1}}$ actual readings, stopping at
the first zero with exponent $+\infty$. The uniform
block frequency supplies $\ge cZ$ indices $k\in[Z,2Z]$
satisfying \eqref{e:horizon-block} for each
$Y^{0.205}\le Z\le Y^{0.21}$. Take integers $L$ with
$1.185<d_{i_0}/L<1.188$ at each such encounter.
Since $ck\le\log R_k\le Ck+\log r$ and
$R_{k+2}\ge4R_k$, a fixed spacing gives disjoint
intervals covering a fixed fraction of
$c_2Z\le\log L\le C_2Z$, with $c_2,C_2$ fixed.
In particular $e^{Y^{0.2}}\le L\le e^{Y^{0.22}}$.

Use $Z$ running over powers of a fixed integer
$B>\max(4,2C_2/c_2)$. For each such $Z$ take $L$ by
rounding $e^z$ on a uniform grid of mesh $e^{-Y^{0.15}}$
in $[c_2Z,C_2Z]$. On this grid a fixed fraction still
belongs to the disjoint intervals, each of fixed positive
log length. Exclude $L$ for which a finite reading is
strictly between $A(L-8L^{0.98})$ and $A(L+5L^{0.98})$.
Each excludes log length $O(L^{-0.02})$ around
$\log(\mathfrak V^{1/p}-\log R)$, hence at most one
grid point. There are $\le e^{4Y^{0.1}}$ readings,
negligible beside the grid size and also below
$\frac14\exp((\log L)^{0.6})$ even counting all letters.
On the remainder all earlier flight and speed conditions
hold. If no reading reaches the upper threshold, all are
below or at the lower one. The last disk argument then
bounds the log jet costs by
$C((1+j)^{b_0}L^p+L^{p+1})\le H_j^{0.8}$, contradicting
failure. Thus a fixed fraction of each grid witnesses
\eqref{e:first-large}.

For the normal test in Section~\ref{s:endpointbands}
use also powers $Y^{0.38}\le Z\le Y^{0.42}$ of $B$,
taking $L$ by rounding $e^z$ for integers $z\in[Z,2Z]$.
These two families give the selections for
\eqref{e:averaged-orders}. Average first on each grid
and then equally over $Z$ in each family, giving the
families equal mass. Denote this average in block $i$
by $\mathbb E_i$. Choose $0<\gamma_i\le i+1$ increasing
to infinity so slowly that $\sum_i\gamma_i/t_{Y_i}^2\le1$.
This is possible by \eqref{e:near-square} since
$Y_{i+2}\ge\exp Y_i$. Distribute weight $\gamma_i$
by this average, then at each $L$ according to $E_L$.
Thus identically for the decompositions of
\eqref{e:averaged-orders},
\[
          \sum_i\gamma_i\mathbb E_i E_L
                  =\sum_{m\in\cJ}\lambda_m\|c_m\|_2^2
                  \le\delta_2^2 .
\]

We verify the sparsity and \eqref{e:order-weights}.
Each block has $O(Y^{0.42}+Y^{0.21}e^{Y^{0.15}})$
selected $L$, each marking $L^{o(1)}$ orders
$m\asymp L^{p-1}$. Successive blocks have disjoint
ranges even for $\log m$, separated by ratios tending
to infinity. Hence $\#(\cJ\cap[M,2M])\le M^{o(1)}$,
giving sparsity by dyadic summation.
Since $m\ge Y_i$ the first two weight conditions follow.
Each late interval $[M,2M]$ meets at most one block and
$O(1)$ choices of $Z$ since $\log m\asymp Z$. On each
such grid it occupies a fraction $O(1/Z)$, since
$\log m=(p-1)z+O_p(1)$. Its weight is therefore
$O(\gamma_i/((\log Y_i)\log M))=o(1/\log M)$.

Averaging \eqref{e:single-loss} bounds the loss for the
entire block by
\begin{equation}\label{e:block-loss}
            C_r\mathbb E_i E_L+
                        C\sum_{L\ge e^{Y^{0.2}}}e^{-L^{0.01}} .
\end{equation}
The sum of the first terms from block $i$ onwards
is at most $C_r\delta_2^2/\gamma_i$, uniformly in
the averaged ball. Choose $r$ first, then one
positive $\delta_2$. After any inherited prefix the
estimates use only the blocks intersecting the new
tail, or $L\ge(P_0+J)^{12000}$ in the Wiener case
after era $J$, and the rotation tail. Wider inherited
bounds still give the hypotheses of
\eqref{e:horizon-depth}. This proves the proposition.
\section{A common polygon in velocity order}\label{s:speedpolygon}

On each free line write $\theta_i=e^{\ell_i}a_i$,
performing $Y$ and the possible $X$ immediately after
$Z$ in velocity order. Only curvature centres divide
the time axis. Let $\ell^\downarrow$ denote the
decreasing rearrangement. With $r_1=r/\lambda$ and
$t_0$ of Section~\ref{s:transverse}, there is a
rotation independent $F_\infty\asymp1$ such that
\begin{equation}\label{e:speed-polygon}
 \ell^\downarrow(t)=F_\infty r_1\,p_{U,1}
       \left(\frac{t+t_0}{F_\infty r_1^2}\right)+O(B_j),
 \qquad B_j=\min(R_j^{0.04},C_r e^{Cj^{0.3}}).
\end{equation}
In the Wiener case the second bound may be taken as
$C_p W_j^{30002p}$. Each curvature centre in $t+t_0$
is within $O(R_j B_j)$ of its unshifted time multiplied
by $F_\infty$. Both centre times and successive
intervals are between $R_j^2/P(j)$ and $R_j^2P(j)$
for a fixed polynomial $P$. The constants $F_\infty,r_1$
for paired trajectories converge to each other uniformly
when the jets on each fixed prefix do so at equal angle.

Indeed write the intercept as $F A+B\eta+c v$ with
$A=A(U;r_1)$, $v=f(U)/r_1$ and $\eta$ the unit spacelike
normal to their span, transporting all three vectors
by linear reflections. Initially
$F=\lambda(1+x_{\rm old}/2)+O(1/r)$,
$B=O(1)$, $c=O(r)$ by the preparation and the bounded
log changes under the initial rotation. At each step
\[
   |A|\le R_j P(j),\qquad |v|\le P(j)/R_j,\qquad
                         |\eta|\le P(j).
\]
Indeed between two unshifted curvature collisions the
velocity order simply permutes the three lines. Subtract
velocity times collision time for $A$, and take the
metric dual cross product for $\eta$. For a shift
$z=\log|2\rho(v)/k_\rho|$ the change of intercept
is $\rho^\sharp z$. Pairing with the new basis gives
\[
 |\Delta F|\le P(j)|z|/R_j,\quad |\Delta B|\le P(j)|z|,
                              \quad|\Delta c|\le P(j)R_j|z|.
\]
This is \eqref{e:basis_shifts} without assigning times
to the permutations.

Use \eqref{e:ordinary-shifts}, the $O((1+j)^2)$ updates and
$R_{j+2}\ge4R_j$. The future absolute sum for $F$,
the size of $B$ and that of $c$ are bounded respectively
by $b_j/R_j,b_j,R_j b_j$ with
$b_j=\min(R_j^{0.025},C_r e^{Cj^{0.3}})$, or second
bound $C_p W_j^{30001p}$ in the Wiener case. Sum the
two estimates separately, using
$(j+k)^{0.3}\le j^{0.3}+k^{0.3}$. This gives a positive
limit and the uniform convergence for pairs. Inserting
these bounds into $2\ell_1=z$ gives the stated time
error by the incident speed lower bound. On overlapping
ends multiply the time error by the speed bound and
use that rearrangement contracts the maximum norm.
This proves \eqref{e:speed-polygon}. The actual centre
time is independent of rotation by the principal row
formula, so the limiting ratio $F_\infty$ is also.

At the unshifted centres both depths and their difference
in modulus are $\ge R_j/P(j)$. Between them one row
descends and another rises, with the third always below
$-R_j/P(j)$ after enlarging $P$. Each moving row is
also below this level on the opposite half. The errors
above preserve these inequalities with adjusted constants.
Thus at most one length is larger than $-R_j/P(j)$,
and \emph{all} pair sums are below that threshold.
The exceptional twist has modulus $4|\nu_i|$ at its
centre and decays on either side by the signed row
reflection. In a band $t\asymp P^2$, $t\ge T_b$,
$P^{0.99}\le R_j\le P^{1.01}$ and the threshold can
be replaced by $-P^{0.97}$. The two deeper rows retain
their depth order throughout the small phase window.
The rows $a_i$ and inverse matrix cost at most
$\exp(\min(R_j^{0.02},CH_j))$ by triangular recovery.
Positive comparison in this basis now gives
\begin{equation}\label{e:two-volumes}
 -\log V=-\sum_i\ell_i+O(1),\qquad
 \log|\widetilde D|=\sum_i\ell_i-\min_i\ell_i+O_r(B_j).
\end{equation}
The first volume is in the original coordinates.
For the second formula compare the largest of the
three exterior products, allowing the fixed physical
coordinate cost. No position ordering of the triangular
frame is needed.
\section{Contraction of the initial normals}\label{s:normalcone}

An almost orthogonal momentum can hide the largest
optical row from an observer. For phase volume we can
exclude narrow strips in momentum directly. For the
normal graph we need a second frequency test. The
relevant phase will be the initial position on the
CMC slice.

Choose the sign of the third exterior amplitude so that
$\lambda_3 c_3<0$ in \eqref{e:tilt}, keeping the three
absolute values independent on $[\delta,2\delta]$.
Reflect all labels together on reflected blocks.
Let $y$ be the position on $b$, $\zeta=\psi(y)$
the initial harmonic label, and $X_t(\zeta)$ the
normal position at time $t$. Use $s=\omega_0t$.
On the retained sets, for any fixed large $C_0$ we
can choose $S>1$, then $\delta$ small, then $r$ large
so that on a fixed cap about $e_3$ and its negative
\begin{equation}\label{e:normal-contraction}
       |D_\zeta X_t v|\le(1-C_0\delta)|v|\qquad(s\ge S).
\end{equation}
The full derivative stays as close to identity as
desired. In contrast to the time dependent normal
positions the optical covectors of both signs on
$s=S$ have length $\le1+C_1\delta$ on the whole unit
sphere with $C_1$ independent of $S,C_0$.

In fact on boxes away from the three coordinate planes,
\[
 \pi_b=(\lambda_i c_i\sinh y_i)_i+O(\delta^2+e^{-cr}),\quad
 D_y\pi_b=\delta\diag(a_i)+O(\delta^2+e^{-cr}),\quad
    a_3\le-c,\quad |a_i|\le C.
\]
Here $c\delta\le|\pi_{b,3}|\le|\pi_b|\le C\delta$,
$D\psi=I+O(\delta+e^{-cr})$. Put
$\beta=-f(u_*)/(1+u_*+u_*^2)$, $d_i=e^{-(1-\beta_i)s}$
and $h_s=(e^{-2s}+\sum_i d_i^2\pi_i^2)^{1/2}$.
For the constant background the position derivative
in $y$ is $I+T_sD_y\pi_b$, $T_s=\int_0^s
\partial_\pi^2 h_v(\pi_b)\,\dd v$. With
$s_c=\log(1/\delta)/\beta_3$, $m_s=\min(s,s_c)\ge1$,
$b_i=2\beta_i-1$ we have
\[
 (T_s)_{33}\asymp e^{b_3m_s},\qquad
 0\le(T_s)_{ii}\le C(1+m_s)e^{\max(0,b_i)m_s}
                                      \quad(i=1,2).
\]
The Hessian is positive. Until $s_c$, $h_s\asymp e^{-s}$
and the rank one subtraction in entry $33$ leaves
at least the fraction $e^{-2s}/h_s^2$. Afterwards
$h_s\ge c\delta d_3$ and the tail integral of diagonal
entry $i$ is $\le C e^{b_i s_c}$. Hence by positivity
and $b_3>\max(0,b_1,b_2)$ the matrix $T_s/(T_s)_{33}$
tends uniformly to $e_3 e_3^t$ for $m_s\ge S$ as
$S$ increases. Also $\delta\|T_s\|\le
C\delta^{(1-\beta_3)/\beta_3}$. The linear term in
the squared norm on $|v_3|>3|v|/4$ is thus negative
of size at least $c'\delta(T_s)_{33}|v|^2$, dominating
the quadratic error and the $O(\delta)$ coordinate
change. This gives \eqref{e:normal-contraction} with
room on a smaller cap.

Through $s_e=C_4\log r$ the constant propagator has
upper right block $T_s-T_{s'}$ and identity diagonal.
For fixed $\delta$ it is bounded, so the exponential
comparison with polynomial inverse costs transfers the
estimate. For optical rays the initial graph changes
momenta by $O(\delta)$ on a short strip. The constant
momenta thereafter are fixed, with actual error
$C_S e^{-cr}$ through $S$. Position projections are
$C_S(\delta+e^{-cr})$ perturbations of translations.
This proves the optical assertions with $C_1$ chosen
before $S$.

From $s_e$ to $T_b$ the integrated Hamiltonian Hessian
can be made $o_r(1)$ in the choice of
\eqref{e:first-position}, with additional loss $o_r(1)$.
Indeed both expected diagonal integrals in
\eqref{e:integrated_shear} are then $o_r(1)$, controlling
the mixed part by their geometric mean, and the second
derivatives of lapse and optical rows are integrably
small. Use Markov's inequality and the common first
truncation margins. After $T_b$ use the auxiliary
Hamiltonian on the permanent compactum, smoothing
$H_p/|\widetilde D|$ below $2e^{-P^{1/4}}$ with spatial
cutoffs on neighbourhoods of order $e^{-P^{1/5}}$.
The relative exterior bounds and optical decay give
tail $O_i(e^{-P^{0.7}})$ in every fixed order. This
proves \eqref{e:normal-contraction} to the auxiliary
endpoint $x$ with covector $\pi^\infty$. Between
retained points \eqref{e:first-position} holds there
with $1/3$ in place of $1/4$. The flow in a band is
actual if all free unit exterior directions $u$ there
satisfy $|\pi^\infty\cdot u|\ge e^{-P^{0.1}}$, by
positive comparison and the tail. At a finite late
time with these previous margins we may re-solve for
position $x$ by changing the initial point by a constant
times the tail, using the position inverse.

For every preassigned $C_*$ we can further require
\begin{equation}\label{e:initial-pairing}
       |\pi^\infty\cdot u|\ge r^{-2}\qquad(R_j\le r^{C_*})
\end{equation}
on every incident and outgoing line. Include these
$O_{C_*}((1+\log r)^3)$ directions of the reference $G$
in the test at $t_a=r^4$ of Section~\ref{s:ordinarylaunch}
with threshold $4r^{-2}$. They are independent of the
tilt and their physical derivative costs at most
$e^{Cr+P_{C_*}(\log r)}$ by the initial prefix argument.
The loss is $O_\delta(r^{-2}(1+\log r)^3)$. The remaining
motion and the change from $G$ to the true jet are below
$e^{-r^{1.3}}$, giving \eqref{e:initial-pairing}.
\section{Two approximations to the final covector}\label{s:endpointbands}

Put $B_j^\pi=\min(R_j^\tau,T_j)$ with $\tau=1/(1000p)$.
Our aim is to retain
\begin{equation}\label{e:all-pairings}
                  |\pi^\infty\cdot u|\ge e^{-B_j^\pi}
\end{equation}
for all three physical unit exterior products on
each line of era $j$, even with $B_j^\pi/2$ on the
reference set. This section establishes the necessary
cancellation at a first failure.

In the polynomial range of \eqref{e:polynomial-budgets}
we may assume $R_j>W_j^{10^{12}p^3}$ and take
$L=\lceil W_j^{10^7p}\rceil$. Indeed the remaining
initial range falls under \eqref{e:initial-pairing}
for a fixed $C_*$ by the exponential growth of $D_j$.
For a block \eqref{e:era-budgets} take any selected
$L$ in the second family of Section~\ref{s:allshifts},
so $Y^{0.37}\le\log L\le Y^{0.43}$. In both cases $B_j^\pi=T_j$,
$T_j/2>10A(2L)$, $H_k\le L^{0.0031}$ through $j$,
and the number $n$ of letters through $j$ plus ten
satisfies $Cn\le L^{0.001}$. Use $Q,K,a,b$ of
Section~\ref{s:twobands} and let $P_f$ be the first
dyadic scale $\ge L^{2p}$. By \eqref{e:speed-polygon}
all transitions through $5P_f^2$ precede this era.
The inherited pairings are $\ge e^{-P^{2\tau}}$
in each band, where $P_f^{2\tau}<L^{0.005}$.
We may therefore solve to these times on the actual
branch with prescribed final position $x$.

For a truncated input $w$, write $\pi_Q(w)$ for the
graph at $t_Q$ starting with $-\dd f$ on $b$ and
inverting position. We will use on each coarse cube
an analytic scalar
\begin{equation}\label{e:normal-functional}
 \begin{aligned}
 \Xi(w)(x)&=u(\mathcal G(w))(x)\cdot
       [\pi_Q(w)(x)+\mathcal C_x(\mathcal G(w),\pi_Q(w))],\\
 |\mathcal C_x|+\|D\mathcal C_x\|+\|D^2\mathcal C_x\|&\le e^{-L^5}.
 \end{aligned}
\end{equation}
The functional uses sup norms on complex disks of
radius $\rho=e^{-L^2}$ about $x$. The small correction
is needed for the accuracy of interpolation. Except
for volume $O(e^{-L^{0.1}/2})$, a first failure at any
such $u$ requires
\begin{equation}\label{e:normal-cancel}
 \begin{gathered}
 |\nabla^s D\Xi(v[a])[v[b]-v[a]]|
             \le e^{sL-A(L)-cL^{p-0.05}},\\
                        |s-A'(L)|\le L^{p-1.03}.
 \end{gathered}
\end{equation}
The derivatives hold all chosen times fixed.

\subsection{The early graph and the free input}

For $j_Q\le l\le2L$ add to $v[j_Q]$ a complex increment
of base norm $\le e^{-L^{32}}$ and frequencies through
$e^l$. The graph, position inverse, intermediate orbits
and $\mathcal G$ are analytic on radius $e^{-l-L^{0.1}}$,
with first and second input derivatives $\le e^{CL^{32}}$
on interior domains. For the free data use
\eqref{e:band-recovery}. For the flow before $T_b$ use
the real propagator bound of Section~\ref{s:normalcone}
and $H_p^{-1}\le e^{C(T_b+r)}$. The fixed derivative
costs through order three at the first cutoff are
$e^{C(P_0^4+j_Q+(1+\log Q)^8)}=e^{o(L^{0.02})}$.
On later bands divide $\widetilde D^t\widetilde D$
and $\widetilde N^2$ by the squared real central
optical norm. Relative disks bound their fixed derivatives
by $e^{C_i(r^3+P^\theta+(1+\log P)^8)}$ before further
narrow changes. Each new layer $P'\ge P$ retains
error $<e^{-(P')^{70}}$ up to order three allowing
the inverse cost $e^{CP^2}$. Shrink by a further
$e^{-C(P^{2\tau}+r^3+P^\theta+(1+\log P)^8)}$
for the square root. Then the Hamiltonian through
order three costs at most $e^{-P^{0.75}}$.
The complex increment changes fields in these orders
by $<e^{-L^{31}}$ even with $e^{CQ^2+Cl}$ costs.
Variation of constants about the real orbit and
local inversion give the claimed disks with room.
The graph for $v[2L]$ differs from the true finite
graph by $<e^{-10L^p}$ in the real $\rho$ neighbourhood.
Indeed sum the subsequent unit log frequency increments
$e^{-A(l)+O(Q^3+(1+l)(1+\log Q))}$ at fixed orders.

Use Proposition~\ref{p:allshifts} with $b_0=10$.
Through $2n+10$ orders the used divisors and inverses,
frame and momenta cost $<e^{L^{0.005}}$ at the centre.
On the input jet ball of radius $e^{-L^{0.04}}$
the finite substitutions, shifts, intercepts and unit
exterior products have Lipschitz bound $e^{L^{0.03}}$,
including rows without lengths and their inverse.
Indeed take the Taylor norm at radius $e^{-L^{0.01}}$.
Each derivative costs $(2n+10)e^{L^{0.01}}$ and
positive degree parts of divisors are relatively below
$1/4$. Each step of \eqref{e:alternating} costs
$e^{CL^{0.01}}$, using the linear update on log lengths.
This pays also for $5P_f^2$ times a velocity change.

On radius $e^{-l-L^{0.16}}$ the jets for $l=a,b,2L$
and $l_c=L^{1-1/(4p)}$ differ from the central true
ones by $<e^{-L^{0.06}}$. At the centre use
\eqref{e:band-jet} and \eqref{e:band-recovery}. For
variation in position use the wider disk at $j_Q$
and the high frequency change $e^{-A(j_Q)+CL^{33}}$
on the narrow disk. This bounds the next order by
$e^{L^{0.04}}$ before multiplying by the displacement.
The same holds for the momentum graph, with central
tail $<e^{-L^5}$. Additional input changes of norm
$e^{-L^{35}}$ through a higher cutoff $l'\le2L$
are allowed on the corresponding smaller disk. On the
$\rho$ disks the two function inputs can further vary
independently by $e^{-L^3}$ since $CnL^2=o(L^3)$.

\subsection{The correction from the remaining flight}

Between $t_Q$ and $5P_f^2$ use a representative's
free word and real centre times. On each segment
evaluate the normalized forward sum through order $K$
from the two local inputs and use its metric for the
Hamiltonian evolution. Let $D_P(t)$ be the square root
of the sum of the squared free physical exterior products
at the representative. It lies between $e^{-CP^2}$ and
$e^{-P^{0.92}}$. The velocity divisors through $K$
and $\widehat K_P=\lceil P^{200}\rceil$ have polynomial
margins on this band by the digit conditions. These
survive the preceding neighbourhood estimates since
$\log P_f=O_p(\log L)$. Lengths and exterior directions
change by $<e^{-L^{0.05}}$ and the inactive spatial
factors are $<e^{-P^{0.90}}$ by the pair sums and
diagonal twist formula. The active twist divided by
$4\nu_i$ has modulus $\le2$ on its half, with the
positive real denominator margin. By \eqref{e:inactive-sum}
the mixed terms of degree $2k$ cost at most
\[
        \exp\{C_p(k+1)P^{0.4}-P^{0.88}\max(1,2k/3-3)\}.
\]
This holds also on the smaller radius
$\min(\rho,e^{-P^{0.30}})$ since $L^2\le P^{1/4}$.
Dividing the optical quadratic form and squared lapse
by $D_P^2$ gives bounded coefficients with positive
comparison. The preceding pairings give a square root
branch for momentum changes $<e^{-L^{0.04}}$.
On inner disks the Hamiltonian through two derivatives
costs $<e^{-P^{0.8}}$, allowing even additional analytic
input variation $e^{-P^{0.33}}$ since $CnP^{0.30}=o(P^{0.33})$.
Hence its field has input derivative $\le e^{-P^{0.75}}$
there.

Integrate backwards from $(x,\pi)$ to $(x+z,\pi+w')$
at $t_Q$. The displacements and their first derivatives
are $<e^{-Q^{0.75}}$ up to a fixed adjustment of the
interior margins, with tail $<e^{-P^{0.74}}$ from
each band. Solve $\pi+w'=\pi_Q(x+z)$ by contraction,
even allowing $\rho^{-1}$ for the derivative of $\pi_Q$.
Then $\mathcal C_x=\pi-\pi_Q(x)$ is holomorphic of
size $<e^{-Q^{0.72}}$ on the $e^{-L^3}$ input ball.
Cauchy gives \eqref{e:normal-functional}, jointly with
the translated centre on radius $e^{-l-L^{0.19}}$.

\subsection{Accuracy and interpolation}

For $l=a,b$ the resulting approximation satisfies
\begin{equation}\label{e:normal-accuracy}
       |\Xi(v[l])(x)-u(g)(x)\cdot\pi^\infty(x)|
                                  \le e^{-A(l)+L^{p/12}}.
\end{equation}
First fix the actual position to be $x$ at $5P_f^2$,
costing $O(e^{-P_f^{0.7}})$. Compare with $v[2L]$
in each real neighbourhood of radius
$\min(\rho,e^{-P^{0.30}})/100$, containing both backward
orbits by their tails.
If $j_P\le2L$ then $P\le C_p L^{p/200}$. Transport
the order $K$ sum from $Q$ as in \eqref{e:band-recovery}.
The errors $e^{-K Q^{0.4}}$ at the word entrance
cost at most $e^{C_pP^3}$ to reach this band, retaining
$e^{-L^{p+1}}$. The real frequency tail from $2L$
costs $<e^{-10L^p}$ even with the coordinate inverse.
If $j_P>2L$ recover locally at $\widehat K_P$ on
$v[j_P]$. The substitution error is $e^{-P^{200.5}}$
and the true cutoff error is $\le e^{-A(j_P)+O(P^3)}$.
On radius $e^{-P^{0.30}}$ sum the free differences
from $2L$ to $j_P$ and use \eqref{e:band-recovery}.
The resulting input difference $<e^{-10L^p}$ enters
the local Hamiltonian derivative bound directly.
Changing the order costs
$e^{-cP^{0.8}\min(\widehat K_P,K)}$ by the mixed
term estimate. Thus in both ranges the final error
at $2L$ is $<e^{-5L^p}$ by the integrable field
derivative and position inverse. Change $2L$ to $l$
using the input tail and $e^{CL^{35}}$ operator bounds,
and use \eqref{e:band-jet} for the direction. This
proves \eqref{e:normal-accuracy}.

Within a $Q$ cube use nested cubes of sides comparable
to $e^{-a-L^{0.9}}$ and $e^{-b-L^{0.9}}$. Take a
representative per coarse cube, word and exterior
product. The early branch agrees by the one sided
position bound and the wider inverse disk at $j_Q$.
The free jets at $a$ vary by $<e^{-a/2}$ on the coarse
cube, also for the true jets with a fixed factor.
The centre times through the next adjacent encounter
therefore vary by much less than one since the linear
equations cost at most $e^{L^{0.03}}P_f^C$. Both
overlapping formulas extend one time unit. Hence the
fixed divisions work throughout the tested set on this
cube. Apply the two interpolations of
Section~\ref{s:twobands} to $\Xi(v[l])$ with absolute
exponent zero. The quadratic input remainder is
$\le e^{-2A(a)+CL^{36}}$ on radius $e^{-b-L^{0.2}}$,
still negligible after $s$ derivatives. The choices
of words and products cost $e^{O(L^{0.001})}$ in
volume. This proves \eqref{e:normal-cancel}.
\section{The initial phase in the normal momentum}\label{s:launchsymbol}

Linearize \eqref{e:normal-functional} on $w=v[l_c]$,
$l_c=L^{1-1/(4p)}$, at an incident mode $N\xi$,
$|l-L|\le L^{0.98}$. Let $\zeta_Q(x)$ be the harmonic
launch position giving position $x$ at $t_Q$. Put
$M=D_x\zeta_Q$, $v_e=Me$, $h_e=|v_e|$,
$u_0=u(\mathcal G(w))(x)$. For $e$ in a smaller fixed
third cap, $h_e>1+c\delta$. Write $H_0$ for the
leading initial metric amplitude after removing the
carrier and $N^{-s_0-2}$, and $\kappa$ here for the
initial second form. It is $H_0$ that is transverse
trace free in the actual metric, with prescribed flat
projection. For $m=A'(l_*)+O(1)$,
\begin{equation}\label{e:normal-symbol}
 \begin{aligned}
 \frac{\partial_e^m\dot\Xi}{N^{-s_0-3}(Nh_e)^m}
   &=i^m e^{iN\zeta_Q\cdot\xi}
       \left(\frac{\xi\cdot v_e}{h_e}\right)^m\mathcal A+o(1),\\
 \mathcal A&=-i(u_0\cdot M^t\xi)
              \frac{\kappa:H_0(\zeta_Q,\xi)}{|\xi|_\gamma^2}.
 \end{aligned}
\end{equation}
The error is absolute and uniform for unit polarizations.

\subsection{Displacement of the CMC surface}

Use background Gaussian coordinates $(u,\zeta)$ through
the fixed regular strip ending at $\omega_0t=S$.
Choose their wave sources for the linearized metric,
initial lapse one and shift zero. By the regular
comparison the strip has a uniform margin, all incident
planes have regular projections and $|\partial_u\phi_\pm|$
is bounded below on the two phases. With
$G=\exp(C(l_c+L^{0.9}))$ the expansion on each root is
\[
 N^{-s_0-2}e^{iN\phi_\pm}\sum_{k=0}^{J}N^{-k}H_{\pm,k},
          \qquad |\partial^iH_{\pm,k}|\le G^{C(k+i+1)} .
\]
Use the elliptic and wave recursions of
Section~\ref{s:terminalentry}, starting with $J$
a large multiple of $K$. The absolute residual through
$C_*K$ orders is $<e^{-C_*'KL}$ with arbitrarily
prescribed $C_*'$. The initial conditions
$h_{0\mu}=0$, $\partial_u h_{ij}=2\dot\kappa_{ij}$
and the wave conditions give zero highest time
components on each root by transversality and the
zero trace. Their spatial leading parts sum to $H_0$.

Add an oscillatory $\lie_X\g$ to annihilate $h'_{u\mu}$
to the same precision. Solve first for $X_u$ by dividing
by $2iN\phi_u$, then for $X_i$ with $\partial_i X_u$
in the source. The first term of $X$ at order $N^{-s_0-3}$
vanishes initially. For the trace variation on fixed
Gaussian slices use
\[
       \partial_u\dot T_0=-\kappa^{ij}\partial_u h'_{ij}
                                  +2(\kappa^2)^{ij}h'_{ij}.
\]
Comparing on each root eliminates the order one term
after removing $N^{-s_0-2}$ and leaves initial coefficient
$-\kappa:H_0$ at degree zero. The normal displacement
$g_1$ of the CMC slice solves
$(-\Delta_\gamma+|\kappa|^2)g_1=\dot T_0$.
Equivalently $g_1=-X^u|_\Sigma$. Successive inversion
gives
\begin{equation}\label{e:normal-sign}
 \dd g_1=N^{-s_0-3} e^{iN\zeta\cdot\xi}
       \left(-i\xi\frac{\kappa:H_0}{|\xi|_\gamma^2}
                           +\sum_{k=1}^{J'}N^{-k}a_k\right)
                     +O(e^{-C_*'KL})
\end{equation}
with the same coefficient bounds and enough orders
left. Vertical geodesic forcing in this gauge depends
only on $h'_{u\mu}$ and first derivatives, hence is
negligible. The initial relabelling is tangent to the
zero section. Orthogonality to the displaced graph
gives the fibre change $\dd g_1$. Propagated by the
background to fixed final position it gives
$M^t\dd g_1(\zeta_Q)$, by symplectic pairing with
each initial tangent to the zero section.

\subsection{The strict frequency gap}

We bound the change back to the actual marking at
$S$ and the subsequent metric forcing. In the physical
marking the full ordered derivative tensors satisfy
\begin{equation}\label{e:launch-metric}
 |\nabla^i\dot V|\le e^{L^{30}}[N(1+C_2\delta)]^i
                            \quad (i\le C_* K,\ t\le t_Q)
\end{equation}
for the Fermi variables, with $C_2$ independent of
$S$. On $b$ compute the embedding from the original
wave solution before adding $\lie_X\g$. Write the
normal integration parameter as $u=\sigma' f(y)$,
$0\le\sigma'\le1$. All phases
$\phi_\pm(\sigma'f(y),\psi(y))$ have gradient length
$\le1+C\delta$ on this short segment. The full tensor
from the first phase derivatives has exactly the
corresponding power norm. Losing $k$ frequencies puts
at most $2k$ indices on other factors, costing
$G^{C(k+1)}N^{-k}$. The additional fixed derivatives
in the induced data cost $e^{O(L)}$. From $b$ use
the energy of Section~\ref{s:redshift} with $B_e=I$,
since $\int\|\nabla\widetilde D\|_\infty\dd t=o_r(1)$.
The same order cost $e^{o_r(1)i}$ fits into the indicated
base. Algebraic recovery of lapse and metric and fixed
derivatives replaces the prefactor by $e^{L^{32}}$.
For $\dot{\mathcal G}$ use $e^{L^{40}}$ through $3K$
by the inverse degree bound $e^{C L^{30}-ckQ^{0.9}}$,
allowing $e^{2L}$ per additional derivative.

The difference of the two markings is $\lie_Y\g=h^Y$.
On $b$ its field is given by the embedding variation
and the restriction of $X$, with time derivative from
$h^Y_{0\mu}$. On the fixed strip use
\[
 2\nabla_\alpha\nabla_\beta Y_\gamma
 =\nabla_\alpha h^Y_{\beta\gamma}
  +\nabla_\beta h^Y_{\alpha\gamma}-\nabla_\gamma h^Y_{\alpha\beta}
                                            +\mathrm{Rm}*Y .
\]
Along fixed spatial positions this is an ordinary
system for $Y,\nabla Y$. Use \eqref{e:launch-metric}
for the physical metric and the optical gradient
bound $1+C_1\delta$ for the Gaussian calculation.
Hence the same frequency base, increasing $C_2$
independently of $S$, controls the change of position
and cotangent lift on the fixed section at $S$.

Choose $C_0>100(1+C_1+C_2)$ in
\eqref{e:normal-contraction}. The finite inverse
branch on $v[l_c]$ retains this estimate with half
the margin by the input and endpoint errors in
Section~\ref{s:endpointbands}. Thus for $x_t(x)=X_t(\zeta_Q(x))$,
\[
 h_e\ge(1-C_0\delta/2)^{-1},\qquad
       |\partial_e x_t|\le(1-C_0\delta/2)h_e
                             \quad(S\le\omega_0t\le\omega_0t_Q).
\]
Use variation of constants along $x_t$ for the section
change, the subsequent Hamiltonian forcing and the
tangent adjustment to fix position. The propagation
matrices are bounded on radius $e^{-l_c-L^{0.2}}$
by the integrated Hessian and the position inverse.
The forcing uses at most one derivative of the metric
variation with coefficients $\le e^{O(Q^2+r)}$.
Every first inner derivative has the strict contraction
above and higher terms gain $G^C/N$ per missing
frequency. Therefore for $s\le m$
\[
 |\partial_e^s(\dot\pi_Q-M^t\dd g_1(\zeta_Q))|
       +|\partial_e^s\dot{\mathcal G}|
              \le e^{L^{45}}(Nh_e)^s e^{-c\delta s}.
\]
An extra $q\le K$ derivatives cost $e^{CqL}$, paying
a fixed factor for each interrupted first derivative.
For the initial term itself use
$C N^{-s_0-3}(Nh_e)^s$ with the same extra cost,
since $|\xi\cdot v_e|\le h_e$ even at a zero pairing.

On the translated disk of radius $\rho=e^{-L^2}$ the
same bounds hold with factor two by summing
$e^{CqL}\rho^q$ and using the single mode analytic
bound on radius $e^{-l-L^{0.2}}$ for the Taylor tail,
at most $\exp(CL^{35}+s(l+L^{0.3})-KL^2/2)$.
The derivative of $\mathcal C_x$ has norm $\le e^{-L^5}$
also on the larger centre disk at $l_c$. Derivatives
on these coefficients gain $G^C/N$ each. The variation
of $u$ uses only $O(n)$ derivatives of $\dot{\mathcal G}$
with cost $e^{L^{0.04}}$. Hence after normalization at
$m$ the terms other than the initial displacement
cost $O(e^{L^{50}-c\delta m}+e^{-L^5/2})$. Taking
all first phase derivatives in \eqref{e:normal-sign}
proves \eqref{e:normal-symbol}. For
$e=M^{-1}\xi/|M^{-1}\xi|$ the height ratio is one.
On a fixed subcap $|u_0\cdot M^t\xi|\ge c$ by the
strip bound. The initial transverse trace free
projection of $\kappa$ has a positive lower bound
there by $|\beta_1-\beta_2|/\sqrt2$ at the constant
solution. Thus some unit polarization gives
$|\mathcal A|\ge c_*>0$ uniformly.

\subsection{The coefficient in areal coordinates}

One can check the sign in \eqref{e:normal-sign} on
$e^{2f}(-\dd t^2+\dd z^2)+t(e^P\dd x^2+e^{-P}\dd y^2)$
with $P=a\log t$, $b=(a^2-1)/4$, $C=b+1$,
$f=\log C+b\log t$. Launch towards decreasing $t$.
The variation $\dot P=q(t)e^{iNz}$, $\dot f=a\dot P/2$
is vacuum to first order for $q''+q'/t+N^2q=0$.
At $t=1$ the trace is $-1$ and its variation has
coefficient $a(q(1)-q'(1)/C)/2$. Divide by
$1+N^2/C^2$ for $g_1$. The momentum coefficient is
\[
 iN\left(g_1-\frac{aC}2\int_t^1 s^b q(s)\,\dd s\right).
\]
Multiply the integral by $N^2$ and integrate twice
using the equation to obtain
$[-s^b q'+(b-1)s^{b-1}q]_t^1-(b-1)^2\int_t^1s^{b-2}q\,\dd s$.
For a single Hankel solution with $q(1)=1$ on a fixed
regular strip the upper $q'(1)$ term cancels, the
lower endpoint has the propagated phase and the last
integral gains another inverse frequency. The initial
term is $iaC/N+O(N^{-2})$, in agreement with
$-i(\kappa_{11}-\kappa_{22})C^2/N$ in orthonormal axes.
\section{Pairing every contracting direction with the observer}\label{s:normalreadings}

We complete the proof of \eqref{e:all-pairings}.
Fix an incident direction $\xi_*$ in the smaller cap,
use $e=M^{-1}\xi_*/|M^{-1}\xi_*|$ and $h=|Me|$.
For $s$ nearest to $A'(l_*)$ or one more, the modes
of \eqref{e:square-optics} satisfy
\begin{equation}\label{e:normal-square}
 \left\|\sup_u\left|\sum_{|l-l_*|\le L^{-200}}
  \frac{\partial_e^sD\Xi(v[l_c])[F_\zeta]}{N^{-s_0-3}(Nh)^s}
              \right|\right\|_{L^2(dx)}
                  \le C\left(\sum_\zeta |b_\zeta|^2\right)^{1/2}.
\end{equation}
This allows the choice of word, section and exterior
product at each label.

Indeed all terms except $u_0\cdot M^t\dd g_1(\zeta_Q)$
inside the derivatives cost $<e^{-L^3}$ per mode after
normalization. In \eqref{e:normal-sign} the term of
order $k$ with $v$ first frequency factors missing
is bounded by $N^{-k-v}\exp(o(L)(k+v+1))$ since
only $2v$ indices need leave the first phase derivatives.
The rest give $i\xi\cdot\xi_*$. Terms with $k+v\ge8$
cost $O(e^{-6L})$ per mode. Replace the common phase
by $e^{i\zeta_\infty(x)\cdot\zeta}$, where $\zeta_\infty$
is the inverse to the actual datum's auxiliary position
map. The difference in position is $<e^{-L^4}$ by
the $e^{-Q^{0.65}}$ tail, input difference
$e^{-A(l_c)+O(L^{35})}$ and bounded inverse. Thus
all discarded terms can be summed absolutely.

For $k+v<8$ expand at most fourteen exceptional indices
in components. Each unexpanded power
$(i\xi\cdot\xi_*)^{s-b}$, $0\le b\le14$, is a fixed
multiplier of modulus at most one. With a smooth
frequency cutoff to $1/2<|z|<2$, $z=\zeta/N_*$, the
other coefficients have six $z$ derivatives bounded
in total by $e^{-L/2}$ for $k+v>0$ and by a constant
for the leading symbol, by \eqref{e:normal-symbol}
and the finite elliptic and wave expansions. Expand
in Fourier series in $z$ alone. The suprema over
positions and choices of the coefficient bounds are
summable by $\sum_{n\in\ZZ^3}(1+|n|)^{-6}<\infty$.
Parseval after the bi-Lipschitz change $\zeta_\infty(x)$
proves \eqref{e:normal-square}.

For any failed direction a fixed fraction of the
$L^{-20}$ net, or of the marked $\rho_L^3$ net in
\eqref{e:averaged-orders}, has the pairing and polarization
margins of Section~\ref{s:launchsymbol}, since the
subcap there has a fixed positive radius.
Choose the fixed polarization net and use its rounded directions
to define $e$. At the two orders the positive central
mode gives $z+o(1),iz+o(1)$ with $|z|\ge c_*$ up
to decreasing the constant, now in units
\[
       Q_s=\sigma e^{-A(l_*)}N_*^{-s_0-3}(N_* h)^s .
\]
The conjugate gives a fixed lower bound at one order.
Use \eqref{e:two-splittings} with $s'=s-s_0-3$,
\eqref{e:normal-symbol} and \eqref{e:normal-square}.
In the rest of the band the convexity penalty is
$\ge c_p L^{p-402}$ beyond log distance $L^{-200}$.
The change of background from $v[a]$ to $v[l_c]$
costs $e^{-A(l_c)+CL^{36}}$ per mode before spatial
derivatives on radius $e^{-l-L^{0.2}}$. For
$|l-L|>L^{0.98}$ use the first derivative on that
radius at $a$ and the convexity penalty $c_p L^{p-0.04}$.
Both errors are $o(Q_s)$ after summation, whereas
$|\log Q_s-(sL-A(L))|\le C_p L^{p-1}$. Thus
\eqref{e:normal-cancel} again requires a large square
part, with volume bounded by \eqref{e:single-loss}
by counting directions with multiplicity.

In the Wiener ball the loss beyond an inherited era
$J$ is at most $C\sum_{j>J}\exp(-(P_0+j)^{10^6p}/2)$
in addition to the shift losses. In the averaged
ball the finite initial range is treated by the same
finite absolute sum choice as before. Each selected $L$
of the second family suffices for every possible first
failure in its block. Averaging over that family gives
\eqref{e:block-loss} again.
This proves \eqref{e:all-pairings} with the asserted
reference margins.

By \eqref{e:two-volumes} and positive exterior product
comparison the auxiliary normal now satisfies
\begin{equation}\label{e:normal-rate}
       c e^{-B_j^\pi}|\widetilde D|\le H_p\le C|\widetilde D|.
\end{equation}
Use the larger adjacent budget at boundaries. The
endpoint margin $\ge e^{-P^{2\tau}}$ in each band
dominates the backward position and momentum errors.
Thus these are genuine geodesics and the auxiliary
covector is their true limit. For the phase populations
of either mass use the same Hamiltonian cutoffs and
remove the momentum strips of width $e^{-B_j^\pi/2}$
at each terminal label. The cost is bounded by a
constant times $\sum_j(1+j)^2 e^{-B_j^\pi/2}$ on the
bounded momentum domains, by symplectic volume and the
fixed annular margins. This also gives
\eqref{e:normal-rate} and uniformly vanishing tails
on both mass shells.
\contentspart{Late readings of time and curvature}
\section{Local rates of the two clocks}\label{s:clockrate}

For the observations of Section~\ref{s:normalreadings}
write $\mathcal L=\log(\tau_*/\tau)$ and
$A_c=\tfrac14\log|\II|$ as in \eqref{e:two_clocks}.
In this and the next section write $R=R_j$ and allow
$P$ to increase among bounds $C_r\exp(C_r j/\log(2+j))$.
They can be fixed polynomials in $2+j$ for the Wiener
ball. These bounds absorb fixed products of the shifts
and log pairing costs, and satisfy $P=R^{o(1)}$.
The dot is the derivative along the orbit in harmonic
time.

\subsection{Decay of the remaining length}

With $H=H_p$ of \eqref{e:ordinary-H} set
$q=\widetilde D\pi/H$, $w=-\dot\tau=\widetilde N^2/H$.
The Hamilton equations give $\dot H=\partial_t H$.
Thus exactly
\begin{equation}\label{e:observer-rate}
 \frac{\dot H}{H}=\tr k-q^tkq,\qquad
 \frac{\dot w}{w}=\tr k+q^tkq+2\dot x\cdot\nabla\log\widetilde N .
\end{equation}
The last term is exponentially small. The negative
trace lies between $1/(RP)$ and $P/R$ by the free and
active formulas. As in Section~\ref{s:spectral-clocks},
the model bound $\tr(k^2)\le(\tr k)^2$ implies a
positive eigenvalue is at most $-\tr k/3$ up to
exponentially small errors. Since $|q|\le1$,
\begin{equation}\label{e:ordinary-rate}
          \frac1{RP}\le -\dot w/w,\ \dot{\mathcal L}=w/\tau
                                                   \le P/R .
\end{equation}
For the second quantity use the first on $[t,2t]$
with $R$ comparable to $\sqrt t$ up to factors $P$.
Integration over the first $R/P$ units gives the lower
bound on $\tau$, and for $v\ge2t$ integration just
over $[v/2,v]$ gives $w(v)\le w(t)e^{-v^{0.4}}$.

On the terminal free line set $D=-\sum_i\ell_i$,
$E=-\min_i\ell_i$, $a_\infty=F_\infty r_1$ and
$v=(t+t_0)/(F_\infty r_1^2)$. Write
$\mathfrak d=-\sum_i(p_{U,1})_i$ and
$\mathfrak e=-\min_i(p_{U,1})_i$. Then
\begin{equation}\label{e:observer-depths}
 \begin{gathered}
 A_c=D+O(P),\quad \mathcal L=D+E+O(P),\qquad
 (D,E)=a_\infty(\mathfrak d(v),\mathfrak e(v))+O(P),\\
 R/P\le\mathcal L,A_c\le RP,\qquad
       1/(R^2P)\le\dot s\le P/R^2,\qquad |\dd C/\dd s|\le P .
 \end{gathered}
\end{equation}
Indeed \eqref{e:two-volumes} and \eqref{e:normal-rate}
give $\log w=-D-E+O(P)$. The lifetime has uniform
positive upper and lower bounds. In the original
volume units $V_{\rm vol}^4|\II|$ lies between
$R^{-4}/P$ and $PR^{-4}$ up to the fixed scaling.
Use also the phase derivative of the same curvature
formula, the exponentially small motion tail and
\eqref{e:speed-polygon}. The slopes of $\mathfrak d$
and $\mathfrak d+\mathfrak e$ on each linear segment
are between $1/(RP)$ and $P/R$ by the free diagonal
case of \eqref{e:observer-rate}.

\subsection{A pulse in velocity order}

For $z=2u(t-t_i)/R$ the formulas
\eqref{e:rate_lambda} and \eqref{e:proper_pulse} hold
throughout $|z|\le R^{1/4}+2$ with all fixed phase
derivatives. We will also use the following accuracy
out on the wings. For any fixed $0<\beta<\gamma<1$,
on $|z|\le R^\beta$ the relative error for $\tau$,
the error for $\dd\mathcal L/\dd z$ and those for
\eqref{e:weyl_ratio} up to conjugation are
$O(e^{-R^\gamma})$, also in each fixed order.

Indeed the small spatial factors of
Section~\ref{s:flightdelays} have the stronger bound
$\exp(-\sqrt t/\mathcal P(1+\log t))$ there.
Here $\sqrt t$ and $R$ are comparable up to powers of
$1+j$ by \eqref{e:speed-polygon}. Thus at any fixed
$\gamma<\gamma'<1$ one can use $R^{\gamma'}$ in
place of $P^{0.93}$ in the exponent of
\eqref{e:inactive-sum}, with $P$ there the band scale.
The radius costs and the changes of positive square
root are absorbed as in \eqref{e:finite-error}.
The error relative to the whole finite sum, and the
replacement of its free jet by the limiting one, are
already smaller by \eqref{e:finite-error} and
\eqref{e:real-jet}. The same accuracy holds along the
observer by integration of the optical speed and
momentum equation. The relative disk and pairing costs
in the logarithms are $o(R^{\gamma'})$ for $\gamma'$
sufficiently near one.

Use first $|z|\le R^{\gamma'}$, taking the preceding
error exponent a little larger still. The deepest axis $k$ is
the deeper inactive one with gap $\ge R/P$. Write
$l$ for the other inactive index. In the incident
basis the normalized metric is to leading order
$\diag(h^{-1},h,h)$, $h=1+e^{2z}$. Its volume squared
factor is $h$ and its cofactor entries are $h^2,1,1$.
Hence the leading optical vector is the physical
exterior product of $\theta_1,\theta_l$, with coefficient
one. The other products and the mass term are exponentially
smaller after even the pairing cost of \eqref{e:normal-rate}.

On the outgoing side \eqref{e:row-reflection} keeps
this exterior product up to sign at the same extended
time, with the same exponent $\sum\nu_i-\nu_k$.
The free volume ratio is $e^z$ and the outgoing squared
volume factor is $1+e^{-2z}$. Thus the two true half
intervals give the same integrand in incident variables,
\[
 -\dd\tau/\dd z=K e^{-\lambda_c z}(1+e^{2z})
                 (1+O(e^{-R^{\gamma'}})),\qquad
             -\lambda_c=(\textstyle\sum\nu_i+\nu_k)/(2\nu_1)
\]
for a common positive $K$. Since $\lambda_c\ge1+\sqrt2$,
\eqref{e:ordinary-rate} bounds the omitted upper tail
from $R^{\gamma'}$ by a relative $O(e^{-R^\gamma})$
on the inner window. Integration and division give
\eqref{e:proper_pulse} with the stated accuracy.

For derivatives use the relative optical bounds of
Section~\ref{s:opticalcaps} to any fixed order.
The Hamilton equations give $|\dot x|\le|\widetilde D|$
and $|\dot\pi|\le C(|\partial_x\widetilde N|+
|\nabla\widetilde D|)$. In differentiating $q$, the
pure time terms are $((\tr k)I-k)q-q\dot H/H$ and
the other terms retain a small optical factor.
Each division by $H$ on relative quantities costs
at most $e^P$. This preserves the exponential margins
under fixed phase derivatives. It also gives on the
complement of the windows
\[
 |\partial_t^i\log w|+|\partial_t^i\mathcal L|
                         \le R^{-i}P_i\qquad(i\ge1)
\]
by the corresponding $R^{-1-a}P_a$ bounds on time
derivatives of $k$ and \eqref{e:observer-rate}.

\subsection{Between changes of the deepest direction}

Remove for this estimate neighbourhoods of radius
$RP_1$ in normalized time of the curvature centres
and all pairwise intersections of the three unshifted
lines. Outside them
\begin{equation}\label{e:clock-slope}
 \frac{\dd C}{\dd s}
   =\frac{\mathfrak d+\mathfrak e}{\mathfrak d}
      \frac{\mathfrak d'}{\mathfrak d'+\mathfrak e'}+O(P/R).
\end{equation}
Indeed choose $P_1$ large enough for the same axis to
remain deepest for a further $RP_2$ time units with
length gaps and pulse distances dominating all the
logarithmic costs. By \eqref{e:speed-polygon} and
the speed gaps this is possible for any fixed $P_2$
of the indicated growth. Then $q$ in principal axes
is within $R^{-10}$ of a signed deepest axis, and
the metric and second form have the same free accuracy.
Thus $-\dot w/w=-\sum\nu_i-\nu_k+O(R^{-9})$ and
$\dot A_c=-\sum\nu_i+O(R^{-9})$. Integrate over
$RP_2$ using \eqref{e:ordinary-rate} for a relative
tail of size $O(R^{-6})$ to obtain
$\dot{\mathcal L}=(-\sum\nu_i-\nu_k)(1+O(R^{-5}))$.
Now apply \eqref{e:observer-depths}. The total $s$
length of the neighbourhoods per era is $\le P/R$
by the same formula and the number of flights.
\section{Matching with a limiting translation}\label{s:weightedclocks}

We prove Theorem~\ref{t:clock-balls}. Use the populations
constructed above, with strict margins and with the
smaller losses in Proposition~\ref{p:allshifts} and
\eqref{e:all-pairings}. For a fixed datum one can
take one rotation per block by averaging. For comparison
keep instead compact sets of successful label and rotation
pairs, retaining labels with more than half the rotations
successful. This costs at most twice the loss, allowing
inner regular approximation. The physical readings are
independent of the rotation.

\subsection{The reference population}

In the closed ball convergence in $X$ gives convergence
in every fixed order. The ball is compact in $X$ by
the derivative bounds and the affine inverse. The
norm inequalities pass to the limit by taking coordinatewise
limits along a subsequence of the two parts at each marked
order in \eqref{e:sparse-orders} or \eqref{e:averaged-orders}
and applying Fatou's lemma.
Use \eqref{e:ordinary-pair} on a slowly increasing
number of common levels, with displacement below a
tenth of the margins for the old spatial cutoffs.
Each fixed prefix of the free jets and directions
converges. The wider inequalities therefore hold there
for nearby data. A lost label for which no common
rotation remains costs at least half a fibre of rotation
volume, so integration and the bounded position Jacobian
give a new loss tending to zero by the tails of
Sections~\ref{s:allshifts} and \ref{s:normalreadings}.

More explicitly, first use auxiliary flows on interior
compact sets of permanent labels, with the old spatial
and momentum cutoffs on the common levels. The uniform
smooth tail of Section~\ref{s:normalcone} gives smooth
convergence of the endpoint maps before the new pairing
tests. The normal position map is injective on the
reference compactum by the one sided bound, with
uniformly invertible derivative. It has a smooth inverse
on a fixed neighbourhood by compactness and local
inversion, shared after shrinking for nearby data.
Compose this new inverse with $\varphi_d$ of
\eqref{e:ordinary-pair} and the old position map,
cutting off the resulting displacement in that
neighbourhood. For phase space use the cotangent lift
of the same $\varphi_d$ between the two symplectic
endpoint maps as in Section~\ref{s:ordinarymatching}.
Both constructions converge smoothly to identity.
Each fixed prefix of pairings is inherited and all
new failures have vanishing volume. Inner approximation
gives the required compact sets. The typical records,
metric comparisons, submersions and total variation
assertions follow as in Section~\ref{s:ordinarymatching},
with the rank statement of Section~\ref{s:clockballs}.

\subsection{The derivative cost of spatial matching}

Once the shifts and the momentum projections have been
resolved, the maps matching the two infinite records
can be taken at the leading growth rate of the input.

\begin{proposition}\label{p:clock-growth}
In Theorem~\ref{t:clock-balls} and on the compact families
of Theorem~\ref{t:analytic-normals} for the second weight,
the launch submersions admit extensions with
\eqref{e:sharp-free}. At each reference datum the normal
and symplectic changes of launch point can be chosen with
\begin{equation}\label{e:clock-growth}
  \sup_{m\ge0}\frac{R^m}{M_m}
      e^{-C_r(m+1)(1+\log(m+2))^9}
                \|\nabla^m v_d\|_\infty\longrightarrow0
\end{equation}
for their displacements $v_d$, with a fixed $C_r$.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{p:phase-sharp} also on the
normal trajectories, using their stronger control
of the shifts. We give the changes to its proof.
In its notation, through $T=5P_f^2$ the era index
is $O_{r,p}(\log l)$. Thus the shifts and logarithmic
pairing costs are $l^{o(1)}$ by
\eqref{e:ordinary-shifts}, \eqref{e:normal-rate} or
the bounds in the proof of \eqref{e:sample-pairing}.
In particular $H_p/D_*\ge e^{-l^{0.01}}$ throughout.
The early disks still apply with this margin.

After $t_Q$ use the full sums through $T$. There
is no need to stop the reflections or to add $z_l^2$.
Through $C(1+\log l)^3$ orders for each fixed $C$,
the log costs of the frame and momentum jets are
$l^{o(1)}$. For Proposition~\ref{p:allshifts} use
its jet assertion through a sufficiently large multiple
of $1+\log l$ with $b_0=10$. In the sample families
use \eqref{e:jet_test} at the same multiple and
\eqref{e:sharp-free}. Indeed a spatial differentiation
of a polynomial in the jet variables uses their next
derivatives, and the ratios of its partial derivatives
of order $i$ to the value cost at most $e^{iA_j}$.
The quotient rule and the number of terms through the
indicated orders still give $l^{o(1)}$ in logarithms.

On the disks \eqref{e:phase-disks} the required jets
of $g[l]$ differ from the central true ones by
$<e^{-l/2}$. At the centre use \eqref{e:sharp-jet-width}.
For the variation sum Cauchy estimates from preceding
representatives, including one extra derivative,
as in \eqref{e:sharp-free}. The elementary substitutions
through the word on this jet neighbourhood cost at
most $e^{l^{0.04}}$ in Lipschitz norm by the Taylor
norm at radius $e^{-l^{0.01}}$ of
Section~\ref{s:endpointbands}. The bounds include
the log lengths, centre times and unit exterior
directions. Keep the rotation of one representative
on the disk by \eqref{e:row-reflection}. Thus the
variation of the leading optical terms relative
to the central trace costs $<e^{-l/3}$.
This gives the root branch even with the smaller
momentum margin.

The comparison on overlaps is now direct. Nearby
labels have the same earlier cubes, the centres
move by less than one, and changing the half passage
there costs $<e^{-l^{p+1}}$ by \eqref{e:extreme}
and \eqref{e:inactive-sum}. On the disks the
normalized sums of Section~\ref{s:endpointbands}
allow even a holomorphic variation $e^{-l^3}$ of
the free input on enlarged disks. Through the word
orders this costs at most
$e^{-l^3+O(l(1+\log l)^3)}$ by Cauchy, and the
remaining derivatives are paid by the inactive
factors since $O(l)<Q^{0.3}$. Hence
\eqref{e:sharp-jet-width} gives
\eqref{e:phase-telescope}. The same telescoping
construction applies to the normal trajectories.
The position inverse has a fixed margin on the
compact sets by \eqref{e:first-position} and the
tail estimates of Section~\ref{s:ordinarylaunch}.
The implicit estimates in the proposition give
\eqref{e:clock-growth}.
\end{proof}

\subsection{The cost of resolving the wings}

An observer following the folded index to greater
precision can distinguish a longer part of each pulse
from its limiting Kasner values. This restricts how
quickly a time change matching the pulses can approach
a translation. We compute the cost at the critical
exponent in terms of the observed numbers of passages.

Fix $0<b<1$, $c>0$ and put $\alpha_*=1-b$.
Write $f=\theta-\id-\Delta$, $g=C_d\circ\theta-C_0-\Delta$,
$h=V_d\circ\theta-V_0$. Use $s_n$ for $s$ at ending $n$
of the reference trajectory and put
\[
 \mathsf M_n=\sup_{0\le s\le s_n}e^{\alpha_*s}|f(s)|,\qquad
 \mathsf V_n=\int_0^{s_n}e^{\alpha_*s}|\theta'(s)-1|\,\dd s .
\]

\begin{theorem}\label{t:clock-cost}
In Theorem~\ref{t:clock-balls} one can choose the time
changes to satisfy \eqref{e:variation-match} for each
$0\le\alpha<\alpha_*$ and
\begin{equation}\label{e:signal-weight}
  \sup_{s\ge0}\exp(c e^{bs})|h(s)|
      +\int_0^\infty\exp(c e^{bs})|h'(s)|\,\dd s
                                      \longrightarrow0 .
\end{equation}
For each matched pair with typical record the same
choice gives
\begin{equation}\label{e:critical-cost}
  \frac{\mathsf M_n}{\max_{j\le n}d_j}\longrightarrow
           c|1-e^{-\Delta}|,\qquad
  \frac{\mathsf V_n}{\sum_{j\le n}d_j^2}\longrightarrow
           2c|1-e^{-\Delta}|.
\end{equation}
These constants are lower bounds on the respective
lower limits for \emph{every} smooth increasing matching
of the crossings with $|h(s)|=O(\exp(-c e^{bs}))$.
These assertions hold also on the compact families
of Theorem~\ref{t:analytic-normals} and in
Theorem~\ref{t:match} on choosing the spectral ball
for the given $b$. In Theorems~\ref{t:clock-balls}
and \ref{t:analytic-normals} if $\Delta\ne0$, no
matching with $\theta(s)-s\to\Delta$ can have
$|h(s)|=O(\exp(-c e^s))$ for any $c>0$.
\end{theorem}

\subsection{Windows and gaps}

We prove the two time comparisons together, using $b=0$,
$\alpha_*=1$ for Theorem~\ref{t:clock-balls}.
The lifetime tails are uniform by \eqref{e:ordinary-rate}
and \eqref{e:observer-depths}. Thus lifetimes converge
and $\Delta=o(1)$ uniformly by \eqref{e:speed-polygon}.
Allow $P=R^{o(1)}$ as in Section~\ref{s:clockrate}.
For $b<\beta<\gamma<1$ use the pulse estimates there
on $|z|\le R^\beta$.

For the spectral assertion with $b>0$ choose $\ep_*$ in
\eqref{e:budget} small enough to bound all the fixed
logarithmic costs $\cB$ here by $R^{b/10}$. This is
permitted before the choice of the spectral weight.
Use \eqref{e:limit_polygon} and \eqref{e:two_depth_clocks}.
The proof of Proposition~\ref{p:proper_pulse} gives
the same accuracy $O(e^{-R^\gamma})$ on these windows.
Indeed the inactive factors, travel and pulse errors
are $O(e^{-R/P})$ by \eqref{e:slab}, \eqref{e:terminal}
and Proposition~\ref{p:prefix}. The momentum tail has
this bound too by integrating the Hamilton equations
as in \eqref{e:flow_tail}, using the true denominator
\eqref{e:real_hamiltonian}. The right cut is at
$z\ge R/P$. The rate bounds \eqref{e:ordinary-rate}
and the second line of \eqref{e:observer-depths}
follow from \eqref{e:observer-rate} and \eqref{e:coercive}.
For \eqref{e:clock-slope} remove neighbourhoods of
normalized width $R^{1+b/3}$ about all hits, including
swaps. Outside them the gaps in lengths and the
absolute phases exceed $R^{b/4}$ for a further
$R P_2$ units of time, for any fixed polynomial
$P_2$ in $j$. Hence the last component in
\eqref{e:geodesic_ratio} dominates to relative
accuracy $R^{-10}$. The calculation in
Section~\ref{s:clockrate} gives the slope
formula with error $O(R^{-1+b/3})$.

Number passages by $i$ and let $S_i$ be the reference
$s$ at a passage of era $j$. At the two passages $e^s$
lies between $R/P$ and $RP$. The two $s$ readings differ
by $\Delta+O(P/R)$ in the derivative balls, or
$\Delta+O(R^{-1+b/3})$ for the spectral assertion. Indeed
each normalized time lies within $RP$ or $R^{1+b/4}$
of the same unshifted hit and the slope of the unit
depths is bounded by $P/R$.
At each sufficiently late passage take the common window
\[
 |z|\le L_i=\begin{cases}
      (2+j)^2, & b=0,\\
      (1+1/j)c e^{bS_i}, & b>0 .
 \end{cases}
\]
Include an extra unit of phase at each end. The crossing
phases have errors $O(e^{-R^\gamma})$ and separation
at least $1/P$. Match phases by the identity corrected
by disjoint smooth bumps near the crossings. Each fixed
order of correction costs at most $e^{-R^\gamma/2}$.
If $\lambda_i$ is the common $\lambda_c$ in
\eqref{e:rate_lambda}, the leading rate of
\eqref{e:proper_pulse} lies in $[\lambda_i-2,\lambda_i]$
with $\lambda_i-2\ge\sqrt2-1$. Thus on the window
\begin{equation}\label{e:window-clock}
 |s-S_i|+|f|+|g|\le P R^{-\alpha_*},\qquad
 \theta'=e^{s-\theta}(1+O(e^{-R^\gamma/3})).
\end{equation}
Here we used $|\dd C/\dd s|\le P$. The two lists
of $\partial_{\mathcal L}^k\SI$ at corresponding times
agree up to simultaneous conjugation to the same
exponential accuracy in each fixed order.

For $b>0$ we keep the leading displacements.
At the two ends $s_i^\pm$ one has, with
$\delta=e^{-\Delta}-1$,
\begin{equation}\label{e:wing-displacements}
 e^{\alpha_*S_i} f(s_i^\pm)
             =\pm c\delta\lambda_i+o(1)\lambda_i+O(1).
\end{equation}
Indeed the change in $e^s$ from the passage is
$\pm L_i(\lambda_i+O(1))+O(P)$ on each side of the
matching. Expand its logarithm at each passage,
using the estimate for the two readings there.
The quadratic error after weighting is
$O(P R^{-\alpha_*})$. The maximum of the weighted modulus
inside is $c|\delta|\lambda_i+o(1)\lambda_i+O(1)$,
and the contribution of the window
to $\mathsf V_n$ is $2c|\delta|\lambda_i+o(1)\lambda_i+O(1)$
by the derivative formula.

Extend $f$ at each end to a constant by cutting off
its derivative smoothly in the extra unit of phase
with a cutoff between zero and one. The added length
in $s$ is at most $P/R$. Bring this constant to zero
by a smooth monotone cutoff on the next interval of
length $R^{-\alpha_*/2}$. These intervals are disjoint
since the gaps have length at least $1/P$. The slope
change on the second interval is at most
$P R^{-\alpha_*/2}$. For $b>0$ the two continuations
together cost at most $2c|\delta|\lambda_i+o(1)\lambda_i+O(1)$
in $\mathsf V_n$, since the weight varies by a factor
$1+o(1)$. On the rest use exact translation. On a fixed
initial portion use smooth convergence, matching the
finitely many transverse crossings by small displacements.
The resulting smooth bijections are increasing, with
$\|\theta'-1\|_\infty\to0$.

On a gap the displacement bound gives an $O(P R^b)$
difference of the two unit readings of
$\mathfrak d+\mathfrak e$ by \eqref{e:observer-depths}
or \eqref{e:two_depth_clocks}. The slope bounds on the
common flight and its end neighbourhoods thus give
$|v_d-v_0|\le P R^{1+b}$,
$|\mathfrak d(v_d)-\mathfrak d(v_0)|\le P R^b$ and
$|g|\le P R^{-\alpha_*}$. Exclude neighbourhoods of
width $P R^{1+b}$ with a larger $P$ when comparing
slopes across changes of axis. These have total $s$
length $\le P R^{-\alpha_*}$, with $|g'|\le P$.
Elsewhere the two times lie in the same linear piece,
so \eqref{e:clock-slope} gives
$|g'|\le P(R^{-\alpha_*}+|f'|)$. Including the windows
and increasing $P$, we obtain per era
\begin{equation}\label{e:variation-era}
   \sup(|f|+|g|)+\int(|f'|+|g'|)\,\dd s\le P R^{-\alpha_*}.
\end{equation}

\subsection{Variation of the folded signal}

On a window the complex indices and first derivatives
in phase agree with a common ideal signal up to
conjugation within $\eta=e^{-R^\gamma/3}$. For its
imaginary part $F$, taking absolute values costs in
addition the integral of $2|F'|$ on $|F|\le2\eta$ per
comparison. This is $O(\eta)$ since $F$ is rational in
$e^z$ of bounded degree. Variation is invariant under
increasing changes of variable.

Between windows use the common real Kasner value and
zero positive derivatives. Within $j^{-2}$ in $s$ of
a window its pulse tail and first $s$ derivative are
bounded by $RP e^{-L_i}$. For $b>0$ the weight has
$c e^{bs}\le (1-1/(2j))L_i$ there. Farther from this
window in the same gap its tail costs $O(e^{-R/P})$,
since travelling $j^{-2}$ costs at least $R/P$ in
phase by \eqref{e:observer-depths}. Use the same
estimates from the other end with its adjacent scale.
The inactive errors satisfy the latter bound throughout
and changes of axes preserve the Kasner value.
Conversion to fixed $\partial_{\mathcal L}$ orders
costs only $P_k$ by Section~\ref{s:clockrate}, or
$e^{C_k\cB}$ for the spectral comparison where $b>0$.
Thus the lists converge uniformly, also in the gaps.

These bounds are uniformly summable with the weights
of \eqref{e:signal-weight} for $b>0$ and every fixed
$e^{\alpha s}$ for $b=0$, since $R_{j+2}\ge4R_j$ and
$\log R_j\le C_r+Cj$. Formula~\eqref{e:variation-era}
gives the strict range $\alpha<\alpha_*$ for the clocks.
On fixed portions use $C^1$ convergence before folding.
Derivatives after absolute value or positive part
converge in $L^1$ by dominated convergence since an
absolutely continuous function has zero derivative
almost everywhere on its zero set. Compactness gives
uniformity. Recover elapsed time by
$\tau=\tau_*\exp(1-e^s)$.

\subsection{Critical exponents}

For the exponent $\alpha=1$ choose infinitely many endings
with $5/4\le u\le7/4$ by typicality. The last passage
and ending have a common limiting comparison in
$\mathcal L$ by \eqref{e:proper_pulse}, with separation
bounded above and below. The difference of the two
$s$ readings at the passage tends to $\Delta$. Thus
each reference interval starting at $s_a$ has length
$\asymp e^{-s_a}$ and the ratio of matched lengths
tends to $e^{-\Delta}$. If $\Delta\ne0$ each disjoint
interval contributes a fixed positive lower bound to
$\int e^s|\theta'-1|\,\dd s$ under any crossing preserving
change of time.

To prove optimality take $b>0$ and any matching as in
Theorem~\ref{t:clock-cost}. Fix
$0<a<c$ and use the points $z=\pm a e^{bS_i}$ in
the reference signal. For $u$ above a fixed sufficiently
large constant, their images have phases within one
of these same values at the matched pulse. To see this,
write $w=z-\log((u+1)/(u-1))$. The model
\eqref{e:weyl_ratio} gives
\[
     \frac{4u^2}{27}\SI_0
        =(\tanh w-i\sech w)^2+O(1/u).
\]
On each outer wing the modulus of the imaginary part
of this normalized signal decreases with $|z|$, with
derivative of magnitude comparable to $e^{-|z|}$,
by the rational expression in $e^{-|z|},1/u$.
On the remaining fixed middle interval the real part
is separated from the two limiting wing values.
The allowed errors after normalization are
$o(\exp(-a e^{bS_i}))$ on the reference interval.
This excludes an image phase short by one. An overshoot
by one is excluded by applying the same comparison at
the preimage of the phase half a unit farther out,
using the matched passage and monotonicity.
Consequently \eqref{e:wing-displacements} holds at
these points with $a$ in place of $c$.

Except for the first passage in an era,
$\lambda_i=u+1+1/(2u)$ by \eqref{e:hit} and
\eqref{e:dual}. In particular over an era
$\max\lambda_i=d_j+O(1)$ and
$\sum\lambda_i=d_j^2/2+O(d_j)$, the latter also
after omitting the first and all bounded $u$.
Typicality gives $\max_{j\le n}d_j\to\infty$ and
$n^{-1}\sum_{j\le n}d_j^2\to\infty$ by truncation.
This proves the lower bound for $\mathsf M_n$ on
letting $a\uparrow c$, and both upper bounds by the
construction.

For $\mathsf V_n$ the two points of each retained pulse
cost at least $2a|\delta|\lambda_i-o(1)\lambda_i-O(1)$
by their displacement difference. Between successive
such pulses of the same era the displacements have
opposite leading signs again. Using the smaller weight
at the left endpoint costs an error at most
$C d_j$ times the intervening $s$ length. The sum of
these lengths in the era is $O(\log(2+d_j))$. Indeed
after one subtraction $\xi\ge1$ in \eqref{e:hit},
so $d+e=R(1/u+\xi)/(u+\xi)$ lies between
$R/(d_j+3)$ and $R$. Use the depth comparison at the
passages. Thus the gaps supply as much again up to
$O(d_j\log(2+d_j))+o(1)d_j^2$ per era, including the
two boundary losses. These errors are negligible in
the sum by truncation. Let $a\uparrow c$ to get
\eqref{e:critical-cost} and its lower bounds.

Finally consider the second passage of each era with
a fixed sufficiently large digit. Such eras recur.
Here $e^{S_i}\asymp R$, and the two inactive depths
and their separation are $\ge c_0 R$ by \eqref{e:hit},
since $\xi$ lies between one and two. On $0\le z\le a_0R$
with $a_0$ small these margins persist. In the derivative
balls the single pulse comparison at the instantaneous
spatial position then costs $O(e^{-c_1R})$ for some
$c_1>0$. Indeed each inactive self twist and each
exterior product has this accuracy by the depths,
\eqref{e:ordinary-shifts} and \eqref{e:two-volumes}.
Use \eqref{e:cross-twist} and \eqref{e:inactive-sum}
with these margins. The position error changes the
model $u,z$ by $o(1)$ by the travel and disk estimates.
Thus on the outer wing the imaginary part in modulus
is given to relative $o(1)$ by the model after decreasing
$a_0<c_1$. The integrand calculation of
Section~\ref{s:clockrate} likewise gives the proper
time formula to relative $o(1)$ up to $a_0 R/2$.

If $|h(s)|=O(\exp(-c e^s))$, choose $0<a<a_0/2$ with
$aR<c e^{S_i}/2$. The same comparison of wings forces
the image of $z=aR$ to have phase $aR+O(1)$. On
both trajectories $e^s$ has therefore increased since
the passage by $(\lambda_i-2)aR+o(R)$. This is comparable
to $e^{S_i}$. The ratio of the readings of $e^s$ cannot
tend to $e^\Delta\ne1$ at both points.

\subsection{Statistics and two moving data}

At an ending with $u=1+x_j$, the two inactive depths
in units of $a_\infty q_j^2$ are
\[
       (1+x_j y_j)(y_j/u,1-y_j)+O(P/q_j^2)
\]
by \eqref{e:speed-polygon}, since the reverse fraction
differs from $y_j$ by at most $q_j^{-2}$. The active
depth is $O(P)$ before division. By
\eqref{e:observer-depths} we recover \eqref{e:ending_law}
and hence \eqref{e:cdf}. The argument of
Section~\ref{s:laws} for the two accumulation sets
uses only errors negligible compared with the total
depth and the common polygon. The same resolution
and arclength comparisons apply by the submersion and
the summable phase errors.

In \eqref{e:time_ratio} use $T_j$ now for the measured
ratio. The branch in \eqref{e:ratio_function} is stable
by the inverse polynomial separation of the two depths.
The remaining length at the next passage relative to
that at the ending is $O(e^{-R^{0.4}})$ by
\eqref{e:ordinary-rate} and the centre spacing. Formula
\eqref{e:proper_pulse} therefore gives \eqref{e:ratio_error}
on the same two-sided orbit for a pair. The sum in
\eqref{e:interval_match} tends to zero even with any
fixed weights $e^{cj}$. The proof of
Theorem~\ref{t:intervals} now applies without change.

Finally for two moving sequences at vanishing $X$
distance use compactness to pass to a common limit.
Intersect the two retained subsets of the fixed
reference set and compose the spatial matchings.
Use the time construction directly for these pairs,
since their fixed prefixes converge to one another
and the same tail estimates hold. The volume slack
persists. This proves the moving assertions of both
theorems by the subsequence criterion.
\section{Extremes seen in the preceding era}\label{s:pairedextremes}

In a fixed positive volume part of a population of
Theorem~\ref{t:clock-balls} or~\ref{t:spectral-main},
sample once at launch. Put
$A_j=-\SI$ at the last negative crossing of era $j$,
and at that era's ending put
\[
 B_j=\tfrac14\log|\II|,\qquad Z_j=\mathcal L_j/B_j,\qquad
 D_j^{\rm pos}=B_j r_j|\nabla U|/a_\infty .
\]
Here $r_j$ is the launch distance of \eqref{e:ordinary-distance}.
Work from a fixed $j_0$ with $B_j$ bounded below by a
positive constant. Use $T_j$ from \eqref{e:time_ratio} and
$K_\pm$ from \eqref{e:interval_peak}. Write
$\kappa=27/32$, $c_*=9\sqrt3\,\pi/8$.

\begin{theorem}\label{t:pairedextremes}
With limiting probability $2/5$ the largest value of
$A_j$ up to $n$ occurs one era after the largest value of
$T_i$. More precisely, let $\mathcal P$ have Poisson
intensity
\[
          \dd\nu=\frac{\dd s\,\dd z\,\dd y\,\dd w}{(\log 2)z^2},
                  \qquad 0<s,y,w<1,\quad z>0 .
\]
Put $H=K_+z^{5/8}\one_{\{y>3/5\}}$. The points with
$A_j/n^3$ away from zero converge in law as point measures
with the following marks, one per point of $\mathcal P$,
\begin{equation}\label{e:pairedpeaks}
 \left(\frac jn,\frac{A_j}{n^3},Z_j,nD_j^{\rm pos},
                     \frac{T_{j-1}}{n^{5/8}}\right)
 \ \longrightarrow\
 \left(s,\kappa z^3,1+\max(y,1-y),\frac1z,H\right).
\end{equation}
When $y>1/2$, the additional mark $nD_{j-1}^{\rm pos}$
tends to $(3y-1)/(2z)$, and $r_{j-1}=r_j$ with probability
tending to one above each fixed cutoff. When $y<1/2$ the
additional mark tends to infinity. For $1/2<y<3/5$ the
ratio $T_{j-1}/n^{1/4}$ has mark $K_-z^{1/4}$, and for
$y<1/2$ the preceding ratio stays bounded.

Jointly, for $u>0$,
\begin{equation}\label{e:closest}
 \Pr\left\{n\min_{j_0\le j\le n}D_j^{\rm pos}>u\right\}
 \longrightarrow
 \exp\left[-\frac{u}{\log2}
           \left(\frac12+\frac23\log4\right)\right].
\end{equation}
The joint limit of
\[
 \left(\frac{\sigma_0(n)}{n^3},\
       \frac{\sum_{j\le n}A_j}{n^3},\
       \frac{\sum_{j\le n}(T_j-\overline T)}{n^{5/8}}\right)
\]
is
\begin{equation}\label{e:joint-extreme-law}
 \left(c_*\int z^3\,\dd\mathcal P,\
       \kappa\int z^3\,\dd\mathcal P,\
                 \int H\,\dd(\mathcal P-\nu)\right).
\end{equation}
These limits are independent of the limiting Gaussian
pair for $-\log r_n$ and $\sigma_1(n)$. In particular
$\sigma_0(n)/\sum_{j\le n} A_j$ tends in probability to
$4\sqrt3\,\pi/3$.
\end{theorem}

\begin{proof}
We first add a backwards coordinate to the point limit
in Section~\ref{s:fluctuations}. With $d_j$ as in
\eqref{e:digits}, the points are
$(j/n,d_{j+1}/n,y_j,x_{j+1})$. Under $\widehat\mu$ the
density at $d_{j+1}=k$ in the last two coordinates is
\[
              \frac{\dd y\,\dd w}{(k+w+y)^2\log2},
\]
by $x_j=1/(k+w)$. This gives the intensity by Riemann
sums. Truncate each of the two coordinates to $m$ digits
with error $O(2^{-m})$. For fixed $m$, the factorial
moment argument of Section~\ref{s:intervals} applies
to boxes in these coordinates. Distinct indices require
distinct large digits even when their blocks overlap.
For order $l$ the tuples with two indices within
$(\log n)^2$ contribute $O_l((1+\log n)^2/n)$ on a
fixed amplitude interval away from zero. The other
probabilities factor by \eqref{e:mix}. The displayed
density controls the boundary errors as $m\to\infty$.

For independence from the two Gaussian coordinates use
the blocks of Section~\ref{s:fluctuations}, now with
$m=\lceil(\log n)^2\rceil$ digits on each side, block
length $b=\lfloor n^{1/4}\rfloor$ and gaps $5m$.
The discarded Gaussian terms have variance $o(n)$ by
summable correlations. The two summands, before centring,
are $-2\log x$ and the bounded Lipschitz function of
\eqref{e:spherical-sum}. Their truncation errors are
$O(2^{-m})$ by $-\log x=\log(k+Tx)$. In a block the
covariance of the Fourier and Laplace factors is bounded
by $C b^2(1+\log n)n^{-3/2}$. Indeed the Laplace factor
differs from one only if a digit exceeds $c n$, and
the expectation of $1+|\log x_i|$ on such an event at
a given digit is $O((1+\log n)/n)$ by conditioning on
prefixes. Sum over blocks and use \eqref{e:mix}.
Changing the initial backwards coordinate costs $O(2^{-j})$
at index $j$. Dropping a fixed prefix and then increasing
its length gives the same limit for every absolutely
continuous initial angle law by \eqref{e:gauss_map}.
This remains true after reweighting by any fixed bounded
nonnegative function of the original sample, giving joint
independence also from any fixed initial random vector.

On the scale $d_{j+1}/n\to z>0$ one has
$x_j\sim1/(nz)$. The crossing value is
$\kappa x_j^{-3}(1+O(x_j))$ up to the summable errors.
The two depths give the asserted $Z_j$, and
\eqref{e:ordinary-distance} gives almost surely
\[
 D_j^{\rm pos}=(1+o(1))
       \left(1-y_j+\frac{y_j}{1+x_j}\right)
                    \min\left(x_j,\frac{1-x_j}{1+y_j}\right).
\]
For $d_j=1$, $x_{j-1}=1/(1+x_j)$ and
$y_j=1/(1+y_{j-1})$. Substitution gives the preceding
mark. The child and parent cylinders share the endpoint
at $x_j=0$. Their other endpoints are at distance at least
$c w_j$ from the sampled angle. A sequence approaching
the distance infimum for the child therefore crosses
the shared endpoint and leaves the parent as well.
This proves equality of the two distances. For $d_j\ge2$
and $y_j$ bounded away from zero the preceding expression
is bounded below. The discarded neighbourhoods of
$0,1/2,3/5$ in $y$ have vanishing limiting cost.

For $d_j=1$ the fast branch at $j-1$ is given by
\[
 y_{j-1}<\frac{1+x_{j-1}}{2+x_{j-1}}
       \quad\Longleftrightarrow\quad
                  y_j>\frac{3+2x_j}{5+3x_j}.
\]
Use \eqref{e:interval_peak}. The other digits have
$x_{j-1}\le1/2$. Conversely a ratio exceeding $c n^{5/8}$
requires the next digit to be one and the following digit
to exceed $c'n$. Extra indices at the ends cost $o(1)$
in probability. The largest amplitude is unique almost
surely and has uniform mark $y$, giving $2/5$. Given
$Z_j$ in the limit, the fast branch has probability zero
below $8/5$ and $1/2$ above, by the two equal weights.

The expression for $D_j^{\rm pos}$ is comparable to
$\min(x_j,1-x_j)$. Thus every possible minimum on this
scale is counted by using $c(y)/z$ once per point, with
$c(y)=1$ below $1/2$ and $(3y-1)/2$ above. The void
probability uses $\int_0^1\dd y/c(y)$, proving
\eqref{e:closest}. For \eqref{e:joint-extreme-law} apply
the point limit on $\eta\le z\le M$ and then remove
the cutoffs. For the first two coordinates use
Section~\ref{s:lengths}, the error $O(1+d_{j+1}^2)$
in the cubic term and the truncated expectation
$O(\eta^2)$ for the normalized small terms. The probability
of a digit above $Mn$ is $O(1/M)$. For the last coordinate
the four digit condition in Section~\ref{s:intervals}
is precisely $\widehat y_j>3/5$ for the term at $j-1$.
The centred remainder has variance $O(n)$, the normalized
small terms variance $O(\eta^{1/4})$ and the normalized
large terms first moment $O(M^{-3/8})$. These bounds
transfer from the invariant law by bounded angle density.
This gives the compensated integral, in mean square at
the lower end, with the same large jumps as the other
two observations.
\end{proof}

For a fixed pair of data matched as in
Theorem~\ref{t:clock-cost}, choose any fixed positive
volume part of the matched population. The least
asymptotic costs in \eqref{e:critical-cost} then have
the following joint law with Theorem~\ref{t:pairedextremes},
\begin{equation}\label{e:cost-extremes}
 \left(\frac{\mathsf M_n}{n},\frac{\mathsf V_n}{n^2}\right)
    \ \Longrightarrow\
    c|1-e^{-\Delta}|\left(\max_{\mathcal P} z,\
                                      2\int z^2\,\dd\mathcal P\right).
\end{equation}
Here the scale change retains its launch law, independent
of the limiting points and Gaussian paths. Indeed use
the reweighting in the proof above and \eqref{e:critical-cost}.
The shift by one digit costs $o(1)$ in probability in
these units, and the normalized squares at digits below
$\eta n$ have total expectation $O(\eta)$ under $\gauss$.

\subsection{Removing the large excursions}

The two real crossings of the last pulse in each era
predict the planar length to successive orders. The negative
crossing accounts for the cubic term. Averaging its
magnitude with the positive reading removes a further
fluctuation of order $n^2$. One more correction leaves
fluctuations on the scale of the spherical length.

Take any fixed positive volume part of a population in
Theorem~\ref{t:spectral-main} or~\ref{t:ordinary-balls},
or use the observers of Section~\ref{s:lengths}. Write
$M_j=M_j^{\rm end}$ as there. Since the ending cuts the
last pulse in two, complete its variation using
\[
 W(u)=\int_0^{\arccos(u/2)}
                   u|\mathcal R'(-u e^{i\theta})|\,\dd\theta,
 \qquad \Psi_n=\sigma_0(n)+W\big(\sqrt{A_n/M_n}\big).
\]
Put
\[
 \Theta_j=\sqrt{\frac{A_j-M_j}{2\kappa}},\qquad
 Q_n=\sum_{j\le n}\frac{A_j+M_j}{2\kappa},\qquad
 \mathcal D_n=\Psi_n-c_*\left(Q_n+\tfrac16\sum_{j\le n}\Theta_j\right).
\]
Omit the correction terms at any initial indices where
$1<A_j/M_j<4$ fails. Let $Y_1$ and $b_n$ be the limit
and the centring integral of \eqref{e:stable}, respectively.
The same points give the positive stable variable
$Y_2=\int z^2\,\dd\mathcal P$ of index $1/2$.

\begin{theorem}\label{t:arc-cancellations}
Almost surely
\[
 \frac{\kappa\Psi_n}{c_*\sum_{j\le n}A_j}\longrightarrow1,
 \qquad
 \frac{\kappa\sigma_0(n)}{c_*\sum_{j\le n}A_j}
              \quad\text{has cluster set }[\chi,1].
\]
Jointly with \eqref{e:stable-arc}, for the constant $\mu_0$
below,
\begin{equation}\label{e:arc-scales}
 \begin{aligned}
 \frac{\Psi_n-(c_*/\kappa)\sum_{j\le n}A_j}{n^2}
      &\ \Longrightarrow\ -c_*Y_2,\\
 \frac{\Psi_n-c_*Q_n}{n}-\frac{c_*b_n}6
      &\ \Longrightarrow\ \mu_0+
         \frac{c_*}6\left(Y_1+\frac{1-\log(3/2)}{\log2}\right).
 \end{aligned}
\end{equation}
The centred paths of $-\log r_j,\sigma_1(j),\mathcal D_j$,
with rates $\hg,\mu_*,\mu_0$ and scaling as in
Theorem~\ref{t:extremes}, converge jointly to a Brownian
motion with positive definite covariance, independent of
the Poisson limits. Use $d_j$ for the distance in
Section~\ref{s:lengths}. The corresponding one-bit
distances give the same path. On the populations of
Theorem~\ref{t:pairedextremes} all the limits hold jointly
with that theorem. In \eqref{e:arc-scales} and in the
Gaussian limit at unit time one can use $\sigma_0(n)$
in place of $\Psi_n$.
\end{theorem}

\begin{proof}
Write $k_{j+1}=\lfloor1/x_j\rfloor$ for the next digit
in either convention. At $u=1+x_j$, $\lambda=\log u$,
the model readings in \eqref{e:events} give
\[
 (A,M)=\frac{\kappa}{\sinh^3\lambda}
                   (e^\lambda,e^{-\lambda}),\qquad
 \Theta=\frac1{\sinh\lambda}
        = k_{j+1}+x_{j+1}+\frac1{2+x_j}.
\]
All substitutions in the corrections cost summable errors.
Indeed $u-1$ and $2-u$ have inverse polynomial lower bounds
in the digit cutoffs, and the derivatives of $W$ cost only
powers of their inverses. The full model arcs in
\eqref{e:model-arc} also give the lengths to summable
errors as in Section~\ref{s:lengths}. For the balls use
the phase and tail estimates of Sections~\ref{s:spectral-clocks}
and~\ref{s:ordinarymatching}, including on arbitrarily long waits.

We first compute the singular terms of $A_0(u)$.
For $s=\lambda+i(\theta-\pi/3)$ write
$P=1-2\cosh(s+i\pi/3)$. At $r=-e^{s+i\pi/3}$,
\[
 \mathcal R=\frac{27(1+P)}{4P^3},\qquad
 \left|\frac{\dd\mathcal R}{\dd s}\right|
   =\frac{9\sqrt3}{4|s|^4}\left|1-is/\sqrt3+O(s^4)\right|.
\]
The last factor is real analytic and even in $\lambda$
by $\mathcal R(1/r)=\mathcal R(r)$. Its even part in
$t=\theta-\pi/3$ is $1+\lambda^2/6+O(|s|^4)$. Integrating
the two displayed terms on the real line gives
$c_*(\lambda^{-3}+\lambda^{-1}/6)$. Subtracting them
leaves a $C^3$ contribution from a neighbourhood of this
pole, up to $\lambda=0$ from the right. Indeed expand
the even factor through degree six on a symmetric interval.
The degree four and six integrals reduce by division by
$(\lambda^2+t^2)^2$ to powers and arctangents with
one-sided Taylor expansions. The remainder $O(|s|^8)$
allows three differentiations under the integral.

Put
\[
 \begin{aligned}
 S(u)&=c_*\left(\frac{\cosh\lambda}{\sinh^3\lambda}
                             +\frac1{6\sinh\lambda}\right),\\
 B_i(x)&=\sum_{k\ge1}A_i(k+x),\qquad
 G_0(x)=B_0(x)-B_0(1/x)-S(1+x).
 \end{aligned}
\]
The singular terms of $S$ are exactly the two just found.
Away from the pole the absolute derivative in the
integrand is locally Lipschitz, also at a zero. Thus $G_0$
extends to a Lipschitz function on $[0,1]$, using the
large $u$ bounds of Section~\ref{s:lengths}. Each completed
era contributes $B_0(x_j)-B_0(1/x_{j-1})$. The shifted
sum has bounded boundary terms since $B_0$ is bounded
on $[1,\infty)$. Hence
\[
       \mathcal D_n=\sum_{j\le n}G_0(x_j)+O(1),\qquad
                   \mu_0=\int G_0\,\dd\gauss .
\]
In particular the bounded remainder here persists if
each $x_j$ is replaced by $\sqrt{A_j/M_j}-1$. One can
even use just the negative readings, inverting the first
entry of \eqref{e:events} for $u$ and evaluating all
model corrections at this $u$. The same polynomial bounds
on derivatives again give summable errors.

Now $\sum\Theta_j^2/n^2\Rightarrow Y_2$ by the point
limit, since digits below $\eta n$ contribute $O(\eta)$
in normalized expectation under $\gauss$. The sum of
$\Theta_j-k_{j+1}$ divided by $n$ tends almost surely
to $\int(x+1/(2+x))\,\dd\gauss=(1-\log(3/2))/\log2$.
The shift by one digit costs $o(n)$ in probability.
Use \eqref{e:stable} and
$\sum A_j/\kappa=Q_n+\sum\Theta_j^2+O(1)$ to get
\eqref{e:arc-scales}. At any single final index the
completion costs $O(1+k_{n+1}^3)$, tight by absolute
continuity and invariance of $\gauss$.

The path and independence proof of Theorems~\ref{t:arcs}
and~\ref{t:pairedextremes} applies to the extra Lipschitz
summand. For the first path in the balls use
\eqref{e:spectral-width} and \eqref{e:ordinary-distance},
whose logarithmic error is almost surely $O(\log j)$.
To prove full rank we distinguish $G_0,G_*$ at the fixed
points of the branches. As $x\downarrow0$,
\[
 \begin{aligned}
 (G_0,G_*)(x)&=P_3(x)+\tfrac12\log(1/x)
   \left((x^2-x^3)v+(\tfrac14x^2-\tfrac5{16}x^3)v'\right)
   +o(x^3),\\
 v&=(15,57/4),\qquad v'=(6,3),
 \end{aligned}
\]
where $P_3$ is a vector polynomial of degree at most three.
Indeed, for $z=w+it$ with $w$ the radial logarithmic
displacement and $t$ the angular displacement,
\[
 \begin{aligned}
 \mathcal R(-e^z)&=27z^2/4+O(z^4),\qquad
 \mathcal R(e^z)=1-3z^2/4+O(z^4),\\
 \mathcal R(-2e^z)&=\mathcal R(2e^z-1)=1-3z^2+3z^3+O(z^4).
 \end{aligned}
\]
The two endpoints for $u=1+x$ thus contribute the
integrand $|z|v$ with $w=\log(1+x)$, and the endpoint
at $-2$ contributes $|z|(1-3w/2)v'$ with
$w=\log(1+x/2)$. In both cases the remaining integrand
is $|z|$ times an analytic factor vanishing to second
order, with $C^3$ integral. Integrating $|z|$ on a
one-sided interval gives $\tfrac12w^2\log(1/w)$ up to
smooth terms. This yields the expansion. The pole is
regular for the spherical integral by inversion. The tails
$B_i(1/x)$ also have polynomial expansions to this order.
Indeed choose a cubic $Q$ vanishing at zero to match the
terms of orders $u^{-2},u^{-3},u^{-4}$ of $A_i(u)$ by
$Q(1/(u-1))-Q(1/u)$, and sum the $O(u^{-5})$ errors.

As in Theorem~\ref{t:arcs}, zero variance forces the
coefficient of $-2\log x$ to vanish and the remaining
combination to be constant at every fixed point
$x=1/(k+x)$. Both logarithmic coefficients must then
vanish since these points accumulate at zero. They are
linearly independent, proving full rank.

Finally $n^{-1}\sum_{j\le n}k_{j+1}^3\to\infty$ almost
surely by truncation and ergodicity, so all sums of lower
powers are negligible by comparison. This gives the first
almost sure assertion and, by \eqref{e:arc-pair},
\[
 \frac{\kappa\sigma_0(n)}{c_*\sum_{j\le n}A_j}
  =1-(1-\chi)\frac{k_{n+1}^3}{\sum_{j\le n}k_{j+1}^3}+o(1).
\]
For any open subinterval of $(0,1)$ the last fraction
has a cluster point there with positive probability.
Indeed prescribe two Poisson points in small boxes in
the first and second halves of the time interval with
$z_2^3/(z_1^3+z_2^3)$ strictly inside. With positive
probability there are no other points above a small cutoff
and all remaining cubic mass is arbitrarily small, by
independence and the $O(\eta^2)$ expectation below $\eta$.
Joint convergence of the points and total cubic mass
therefore places the fraction at some index in $[n/2,n]$
in a fixed compact subinterval with probability bounded
below. Take the limsup of these events. The cluster set
is unchanged on dropping a digit. Ergodicity under $\gauss$
and a countable base give the whole interval $[0,1]$
almost surely, as required.
\end{proof}

\readingpart{Instability of spatial regularity}
\contentspart{Spatial regularity at a vacuum singularity}
\section{Spatial regularity under changes of the data}\label{s:spatialinstability}

The estimates on the balls of Theorems~\ref{t:ordinary-balls}
and~\ref{t:clock-balls} control the spatial variation of the
fields all the way to the singularity. How much of this regularity
can persist under arbitrary smooth changes of the data? We now
allow the observer, the clock and the sequence of transitions
to change together. The decisive length is the distance light
can still travel in transported coordinates.

Consider a time when the coordinate speed of light is very small.
It is natural to compare an observer with all the observers in a
neighbourhood rather larger than the remaining light travel distance.
A positive H\"older exponent in this comparison would allow the
spatial derivatives to be large, even arbitrarily large at the
observer. We show that in vacuum even this condition has dynamical
consequences. It restricts the development to an exceptional set in
the space of Cauchy data.

\subsection{The observation}

Let $\Sigma$ be a closed smooth three-manifold. Consider smooth
solutions $(\gamma_0,K_0)$ of the vacuum constraint equations
\[
 \Scal_{\gamma_0}+(\tr_{\gamma_0} K_0)^2-|K_0|_{\gamma_0}^2=0,
 \qquad \Div_{\gamma_0} K_0=\dd\tr_{\gamma_0}K_0
\]
in their relative $C^\infty$ topology. We also consider the space
with $\tr_{\gamma_0}K_0$ fixed at any nonzero constant.
The spacetime is the maximal globally hyperbolic development
\cite{CBG,Sbierski}. All observations can be made in either time
direction.

Use a local time function satisfying $\Box_{\g}t=0$ and carry the
spatial labels along the normals. Write
\[
 \g=-N^2\dd t^2+\gamma_{ij}\dd x^i\dd x^j,\qquad
 \sqrt{\det\gamma}=\alpha(x)N,\qquad N>0 .
\]
The second identity is the harmonic time equation. Let $e_i$ be
an orthonormal spatial frame with zero spatial rotation along the
normals. We use the fields
\begin{equation}\label{e:regularity-observables}
 D_i=N e_i,\qquad k_{ij}=\tfrac12(\partial_t\gamma)(e_i,e_j),
 \qquad c_{ij}{}^l=N\gamma([e_i,e_j],e_l).
\end{equation}
In a fixed set of labels write $D$ for the matrix with rows $D_i$.
Then $\|D\|_{\op}$ is the greatest coordinate speed of light.
Here and below we take the second fundamental form with the
sign of half the normal derivative of the metric, using the normal
in the chosen direction of time.

Fix a label $o$. The chart and frame are smooth down to a regular
initial disc about $o$. Each vertical segment in use goes back to
that disc. We consider balls in the labels for all sufficiently
large $t$, with
\begin{equation}\label{e:speed}
 |x-o|<R(t)=\exp(-L(t)^\theta),\qquad
              \|D(t,x)\|_{\op}\le C\exp(-L(t)).
\end{equation}
Here $0<\theta<1$ and $L$ is nondecreasing and locally Lipschitz
with $L(t)\ge t^\beta$ and $L'(t)\le t^C$ almost everywhere, for
some $\beta>0$. In particular the remaining light travel distance
of any ray staying in these balls is at most $e^{-L(t)/2}$ for
large $t$. Indeed $L(s)\ge\max(L(t),s^\beta)$ for $s\ge t$.

\begin{principal}[Spatial regularity at one observer]\label{t:regularity-main}
In either space of data there is a dense $G_\delta$ set on which
no chart, frame and label as above satisfy \eqref{e:speed} together
with
\begin{equation}\label{e:holder}
 \big|(k,c)(t,x)-(k,c)(t,o)\big|
             \le C e^{L(t)^\theta}|x-o|^\sigma
 \qquad (|x-o|<R(t))
\end{equation}
for any $\sigma>0$. All the choices in these estimates may depend on
the development.
\end{principal}

For example, with $L=t^\beta$ the H\"older constant may grow as
$C e^{t^a}$ on balls of radius $e^{-t^a}$, for any $0<a<\beta$.
One need only compare each point with the centre. Neither the
metric in the labels nor the values of the two fields at the
centre are subject to a size condition. Even if the perturbed
data are allowed to select a new observer with a different
infinite sequence of oscillations, the estimates cannot hold on
a nonempty open set. This also rules out stability in a relative
finite order Sobolev neighbourhood of smooth data.

A different way to measure spatial structure uses derivatives in
the optical metric $N^{-2}\gamma$. Its orthonormal frame is $D_i$.
Write $\cD^p$ for the array of all ordered words
$D_{i_1}\cdots D_{i_p}$ on component functions, and
$\cB_t(o,r)$ for the open optical ball. Put
\[
                  A_i=D_i\log N,\qquad W=(k,c,A).
\]
The next assertion measures the cost of keeping the variation small
without specifying its modulus of continuity.

\begin{principal}[Growth of derivatives]\label{t:derivatives}
There is a fixed positive integer $p_*$ such that on the same
residual set the following holds. Suppose \eqref{e:speed} holds and
\begin{equation}\label{e:osc}
          \osc_{|x-o|<R(t)}(k,c)\le C e^{-t^\delta},
                           \qquad \delta>0 .
\end{equation}
For every $0<\nu<\beta$ and some $\delta_1>0$,
\begin{equation}\label{e:necessary}
 \liminf_{t\to\infty} t^{-\delta_1}
        \log^+\sup_{\cB_t(o,\exp(t^\nu))}|\cD^{p_*}W|>0 .
\end{equation}
If \eqref{e:osc} includes $A$, one can take $\delta_1=\delta$.
\end{principal}

Here $\osc$ denotes the supremum of the norms of the differences,
and $\log^+a=\log\max(1,a)$. The ball in \eqref{e:necessary}
lies well inside the one in \eqref{e:speed} by the bound on the
speed. The lower bound concerns every sufficiently late slice.
Recovering Theorem~\ref{t:regularity-main} from it will require controlling
the shape of optical balls. A bound on their diameter using
\eqref{e:speed} alone can lose too much when one principal
direction is close to a Taub direction.

The rate of contraction alone can rule out such an
observer. On the same residual set, \eqref{e:speed} and
\eqref{e:osc} imply that for $m(t)=-\log\|D(t,o)\|_{\op}$
and every fixed $K>1$,
\[
               \liminf_{t\to\infty} m(Kt)/m(t)=1
\]
by Corollary~\ref{c:taub}. Thus even a comparison
$m(t)\asymp t^\alpha$ for any $\alpha>0$ suffices to
exclude the observation, by taking $K$ large.
Corollary~\ref{c:orderrecovery} also gives a test on a
single regular disc. The weaker the contraction in the
slowest direction, the more derivatives the test uses.

In fact we can test spatial regularity on a sparse set of radii
in the labels. Write $T(t)=-\log N(t,o)$. Under \eqref{e:speed}
and \eqref{e:osc} this tends to infinity. Consider a sequence
$a_j\downarrow0$ and \emph{arbitrary} numbers $b_j>0$.
For each fixed $j$ suppose that eventually
\begin{equation}\label{e:profile}
 \sup_{|x-o|\le \exp(-a_j T(t))}
 |(k,c)(t,x)-(k,c)(t,o)|
                   \le \exp(-b_j T(t)).
\end{equation}
The starting time may depend on $j$.

\begin{principal}[Separated spatial scales]\label{t:profile}
On the residual set of Theorem~\ref{t:derivatives}, no chart and
label satisfying \eqref{e:speed} and \eqref{e:osc} obey
\eqref{e:profile}.
\end{principal}

For instance we may take $b_j=\exp(-1/a_j)$. Equivalently, for
every observer satisfying \eqref{e:speed} and \eqref{e:osc}
on the residual set there is an $a_*>0$ such that on every
ball of radius $e^{-aT}$ with $0<a<a_*$ the variation exceeds
$e^{-bT}$ at arbitrarily late times, for every $b>0$.
Theorem~\ref{t:regularity-main} follows. Indeed, first increase $\theta$
slightly in the radius so that \eqref{e:holder} gives
\eqref{e:osc}. The determinant identity below gives
$L^\theta=o(T)$, so the same comparison gives \eqref{e:profile}
with $b_j=\sigma a_j/2$.

Finally one can dispense with all the finer comparisons if
one measures the set of observers on the initial disc.

\begin{principal}[Volume of observers]\label{t:null}
On the same residual set, in every fixed harmonic chart with
transported labels, the labels admitting \eqref{e:speed}
and \eqref{e:osc} form a set of volume zero for any smooth
positive density. The functions $L$, the exponents and the
initial Fermi frame may be chosen separately for each label.
\end{principal}

The exceptional set is a countable union of sets whose
$\ell$-neighbourhoods have volume at most
$\exp(-|\log\ell|^\eta)$ for all small $\ell$, with some
$\eta>0$ for each set. The estimate in
Theorem~\ref{t:derivatives} requires rapid growth near every
such observer. We will show that curvature energy and the
constraints leave little room for growth of this kind.

\subsection{The instability mechanism}

In a free Kasner epoch the eigenvalues of $k$ are nearly constant.
In the time orientation towards a contracting end one of them,
say $p$, is positive. A component of the spatial commutator in
this direction grows at rate $2p$. The nonlinear effect of this
term is a Bianchi~II transition. As it turns the positive
eigenvalue negative, the instability moves to another axis.
This is the setting in which an instability of a single Kasner
epoch can be compatible with a stable sequence of transitions.

We shall exploit two successive changes in direction. To describe
the calculation, let $\ell=\log N$ and write $P,Q$ for the
components of the bracket active in two consecutive transitions.
A small spatial variation of $\ell$ can be introduced at the end
of the first transition by a compact change of vacuum data.
Here the density $\alpha$ stays fixed, so the variation changes
the spatial volume. In the intervening epoch of length $\Delta$
the change in $Q$ contains a term proportional to
\[
                   e^{2p\Delta} X^2\delta\ell ,
\]
where $X$ is the remaining row of $D$ at entry, in principal
axes. In the next transition a relative change of $Q$ produces
a change of $\ell$. The cost of two derivatives along $X$ may
appear prohibitive in view of \eqref{e:speed}. But a commutator
has to be large at \emph{each} end of the epoch. These two
facts give a lower bound on $e^{2p\Delta}|X|^2$. After restricting
the perturbation to a small ball, each passage gives a large
factor. An arbitrarily small change in a prescribed finite number
of derivatives can then be detected in the values of the fields.

The changes must solve all four constraints, including in the
region joining them to the unaltered data. On a Kasner slice, compactly supported waves can
supply momentum of either sign. We use them to control both
translations and rotations, uniformly as two exponents coincide. We also have to allow an epoch so long
that the following transition is inaccessible at the chosen
scale. There a change of shear already gives a contradiction
during free evolution.

The other part of the proof works backwards from an observation.
Small variation of $k,c$ controls their absolute size and the
lapse gradient. Ordered derivative estimates and the vacuum
momentum constraint recover spatial regularity in the labels.
They lead to a choice between a final nonflat Kasner epoch
and an infinite sequence of transitions. This analysis yields
late slices appropriate for the perturbation in both cases.
A comparison back to the initial surface has to deal with many
observers at once. Each has its own preferred times and sizes
of balls. We make a finite selection, solve towards the initial
surface with a weight depending on the lapse, and use uniqueness
also for observers outside the selected balls.

The construction of the perturbation uses the separation of
a supported inverse from its finite dimensional obstructions
as in \cite{MOT}. We will need the inverse again when prescribing
a last transition in Section~\ref{s:fixedmarks}.
\section{Vacuum equations in a transported frame}\label{s:regularity-equations}

We collect the identities needed to use the constraints at
different scales. Spatial frame indices are raised with the
Euclidean metric. We use the Frobenius norm on arrays unless
an operator norm is indicated. In the labels $\partial$ denotes
ordinary spatial differentiation. A prime denotes $\partial_t$
at fixed labels.

\subsection{Transport and curvature}

Write $\Omega$ for the matrix whose rows are the coframe dual to
$e_i$. Choose the local orientation so that $\det\Omega>0$.
Put
\[
 \ell=\log N,\quad H=-\ell,\quad h=-\tr k,\quad G=hI+k,\quad
 b_j=\Div_\alpha D_j=\alpha^{-1}\partial_a(\alpha D_j^a).
\]
Here $a$ in the divergence is a coordinate index. In the frame,
\begin{equation}\label{e:regularity-transport}
 \begin{gathered}
 H'=h,\qquad \Omega'=k\Omega,\qquad
 D=N\Omega^{-t},\qquad D'=-GD,\qquad \alpha\det D=N^2,\\
 b_j=\sum_i c_{iji},\qquad
 [D_i,D_j]=c_{ijm}D_m+A_iD_j-A_jD_i,\qquad
 A'=-GA-\cD h .
 \end{gathered}
\end{equation}
The superscript $-t$ denotes the inverse transpose. In fact
$\partial_t e_i=-k_{ij}e_j$ in coordinate components by Fermi
transport. The divergence formula follows from taking the
Riemannian divergence of $e_j$ with volume $\alpha N\dd x$.
In particular $b$ is controlled by the spatial bracket, even when
there is no estimate for the components of $\partial D$.

Let $\Gamma_{ijk}=N\gamma(\nabla_{e_i}e_j,e_k)$ denote the scaled
spatial connection. With the convention
$R(X,Y)=[\nabla_X,\nabla_Y]-\nabla_{[X,Y]}$ set
$\cR_{ijkl}=N^2\gamma(R(e_i,e_j)e_k,e_l)$. Then
\begin{equation}\label{e:regularity-R}
 \begin{aligned}
  2\Gamma_{ijk}&=c_{ijk}-c_{jki}+c_{kij},\\
  \cR_{ijkl}
    &=(D_i-A_i)\Gamma_{jkl}-(D_j-A_j)\Gamma_{ikl}\\
    &\quad+\Gamma_{jkm}\Gamma_{iml}-\Gamma_{ikm}\Gamma_{jml}
                     -c_{ijm}\Gamma_{mkl},\\
  k'_{ij}&=-\cR_{mijm}+D_i A_j-\Gamma_{ijm}A_m .
 \end{aligned}
\end{equation}
The last line is the spatial Einstein equation
$k'=-N^2\Ric_\gamma+N\nabla^2 N$ in the Fermi frame. In obtaining
it, $\ell'=\tr k$ cancels the trace term in the evolution of the
second fundamental form.

Use the dual of the first two bracket indices,
\begin{equation}\label{e:regularity-B}
 B_{ij}=\tfrac12\epsilon_{iab}c_{abj}=n_{ij}+\epsilon_{ipj}u_p,
 \qquad n=n^t,\qquad u=-b/2 .
\end{equation}
Thus $c_{ijm}=\epsilon_{ija}n_{am}+u_i\delta_{jm}-u_j\delta_{im}$.
Writing
\[
 \mathcal S(n)=\tfrac12(\tr n)^2-|n|^2
                       =\tr(\adj n)-\tfrac12 |n|^2 ,
\]
we obtain from the constraints
\begin{equation}\label{e:regularity-constraints}
 \begin{aligned}
 |k|^2-h^2=N^2\Scal_\gamma
        &=\mathcal S(n)-6|u|^2-2D_i b_i+2 A_i b_i ,\\
 D_iG_{ij}&=(GA)_j+\Gamma_{iim}k_{mj}+\Gamma_{ijm}k_{im}
                                      =:M_j .
 \end{aligned}
\end{equation}
For the first line contract \eqref{e:regularity-R} using
$\Gamma_{iji}=b_j$ with $i$ summed. The quadratic connection
terms for $u=0$ give $\mathcal S(n)$ on diagonalizing $n$, those
for $n=0$ give $-6|u|^2$, and the mixed contraction vanishes by
symmetry of $n$. For the second line expand the divergence of
$k/N$ in the same frame. Taking the trace of the evolution equation
now gives the wave equation
\begin{equation}\label{e:regularity-Hwave}
  H''=|k|^2-h^2+\Div_\alpha\big((D_iH)D_i\big).
\end{equation}

Differentiating the brackets, we find
\begin{equation}\label{e:regularity-bracket}
 \begin{aligned}
 c'_{ijm}&=-h c_{ijm}-k_{ia}c_{ajm}-k_{ja}c_{iam}+k_{ma}c_{ija}
                               -D_i k_{jm}+D_j k_{im},\\
 B'_{ij}&=(kB+Bk)_{ij}-\epsilon_{iab}D_a k_{bj}.
 \end{aligned}
\end{equation}
The cancellation of the trace in the second equation is useful.
For example, the homogeneous part of $n'$ is exactly $kn+nk$,
even if $B$ has a skew part.

\subsection{Energy and domains of dependence}

The linear change of variables $s=A+b$ symmetrizes the equations.
Indeed $b'_j=-G_{ji}b_i-M_j$ by the time independence of $\alpha$,
so the system reads
\begin{equation}\label{e:regularity-sym}
 \begin{aligned}
 k'_{ij}&=-D_m c_{m(ij)}+D_{(i}s_{j)}+Q_{ij}(W),\\
 c'_{ijm}&=-D_i k_{jm}+D_j k_{im}+Q_{ijm}(W),\\
 s'_j&=D_i k_{ij}-(Gs)_j-2M_j .
 \end{aligned}
\end{equation}
Parentheses denote symmetrization by averaging, and all the
undifferentiated terms are fixed quadratic forms. We write
$W'=\cA^i D_i W+\cQ(W,W)$, allowing the use of either $A$ or $s$
with the corresponding constant change of inner product. The
matrices $\cA^i$ are symmetric for
$|k|^2+\tfrac12|c|^2+|s|^2$. At a frame covector $\xi$ the block
mapping $k$ to $(c,s)$ satisfies
\[
 \tfrac12\sum_{i,j,m}(\xi_i k_{jm}-\xi_j k_{im})^2
                    +|k\xi|^2=|\xi|^2 |k|^2 .
\]
Thus all propagation speeds are bounded by the speed of light.

We use \eqref{e:regularity-sym} on vacuum solutions. Local existence and
uniqueness follow from the smooth vacuum Cauchy theorem
\cite{Cauchy}, by solving for harmonic time with the prescribed
positive normal derivative and transporting the labels and frame.
The symmetric system together with \eqref{e:regularity-transport} gives
uniqueness on common domains by the difference energy. In
particular a ball whose radius decreases faster than the light
speed admits estimates towards increasing $t$ without incoming
boundary data. On a finite time interval, bounds for $N^{\pm1}$,
the metric and its inverse, and all spatial derivatives on
interior closed regions give continuation there. The equations
give the time derivatives, the limits satisfy the constraints,
and the local theorem restarts the solution. We give the
estimates needed for uniform interior limits when we pass to the
space of data.

\subsection{Scales of the estimates}

On a tube \eqref{e:speed} put $T(t)=H(t,o)$. The determinant
identity implies
\begin{equation}\label{e:Tlower}
                    T(t)\ge \tfrac32 L(t)-C .
\end{equation}
We call $T$ the depth. We write $\cE$ for a quantity bounded by
$C\exp(-t^\xi)$ for some $\xi>0$. An exponent may decrease a
finite number of times. Multiplication by a polynomial in $t$ and
integration over a time tail preserve this convention.
Uniform statements about a family of tubes use common constants
and common smooth bounds on the compact initial regions in use.
Whenever a strictly retreating boundary is needed in a tube with
nonincreasing radius, we may use
$\lambda(1+t^{-1})R(t)$ with $0<\lambda<1$. At late times its
inward speed exceeds any fixed multiple of $e^{-L(t)}$.
The same convention applies on replacing $\theta$ by an exponent
strictly between $\theta$ and one.
\section{From variation to absolute size}\label{s:size}

We start with \eqref{e:speed} and \eqref{e:osc}. These conditions
give neither the value of the mean curvature at the observer nor
a bound for $A$. There is also a cancellation in the scalar
constraint. The matrix $n=\diag(a,a,0)$ has $\mathcal S(n)=0$
for every $a$. To control this possibility we compare the
evolution of the second minors with that of the mean expansion.

\begin{proposition}\label{p:size}
Under \eqref{e:speed} and \eqref{e:osc}, eventually on the whole ball,
\[
             (2t)^{-1}\le h\le C,\qquad |k|+|c|\le C .
\]
Consequently $T\le Ct$ and $\beta\le1$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{p:size}]
Take spatial averages at $o$ with respect to $\alpha\dd x$,
with a kernel of radius $\exp(-L/4)$. Use the square of a fixed
smooth compactly supported function of the rescaled labels,
normalized to have integral one. Denote averages by a bar and put
\[
 K=\bar k,\quad p=\bar h,\quad n_0=\bar n,\quad
 E=\overline{|A|^2},\qquad
 M=\overline{(H-\bar H)(h-p)} .
\]
Fix $\ep=\exp(-t^\eta)$ with $0<\eta<\min(\beta,\delta,1)$.

\subsection*{A covariance estimate}
The following inequalities keep track of the two quantities
$|K|$ and $E$ which may still be large. We claim
\begin{equation}\label{e:cov}
 \begin{aligned}
 n_0'&=K n_0+n_0 K+O(\ep^8),\\
 |p'-(|K|^2-p^2)|+\big||K|^2-p^2-\mathcal S(n_0)\big|
                      &\le C\ep^8(1+\sqrt E),\\
 |M|&\le C\ep^8,\qquad
 M'\le -E/2+C\ep^8(1+|K|).
 \end{aligned}
\end{equation}
Indeed the time derivative of the averaging kernel has zero mass
and $L^1$ norm bounded by a polynomial in $t$. For a product of
two fields the error in taking the product of the averages is
bounded by the product of their oscillations. The average of
$b_i$ is $O(e^{-3L/4})$ by the divergence identity. Thus
$b=O(\ep^{10})$ on the whole ball. In averaging $D_i k$ and
$D_i c$ we may first subtract constants and integrate by parts.
This proves the first line by \eqref{e:regularity-bracket}. The second
follows from \eqref{e:regularity-constraints} and \eqref{e:regularity-Hwave}. The
divergence in \eqref{e:regularity-Hwave} contributes at most
$Ce^{-3L/4}\sqrt E$ by Cauchy--Schwarz and the square in the
kernel.

On the original ball $\osc H$ is bounded and tends to zero.
To see this, integrate the difference of $h$ on vertical
segments. A fixed early interval gives a difference tending to
zero by smoothness, and the rest is bounded by the tail integral
of \eqref{e:osc}. This proves the bound on $M$. In differentiating
$M$ the term from $H'$ is the variance of $h$. The algebraic
term from $h'$ may be paired with $H-\bar H$ after subtracting
$|K|^2-p^2$. Integration by parts in the divergence term gives
$-E$ plus an error bounded by $C e^{-3L/4}\sqrt E$.
This gives the last inequality in \eqref{e:cov}.

\subsection*{Normalizing the minors}
Let $l=p-\ep M$. Then
\begin{equation}\label{e:lowerl}
 l'\ge |K|^2-p^2+\ep E/4-C\ep^6(1+|K|).
\end{equation}
Since $|K|\ge |p|/\sqrt3$ and $p-l=O(\ep^9)$, the function
$1/t$ is a strict lower barrier for large $t$. Further,
$l-h(t,o)$ is integrable, so \eqref{e:Tlower} forces $l$ to
reach or exceed $1/t$. Thus $l\ge1/t$ eventually. This argument
is uniform with bounded initial values on a common late slice,
by comparing the increase of $T$ with the logarithm of the ratio
of the times.

Write $J=\adj n_0$. Differentiating the minors and using
\eqref{e:cov} gives
\begin{equation}\label{e:adj}
 \begin{aligned}
 J'&=-(pI+K)J-J(pI+K)+O(\ep^8 |n_0|),\\
 |n_0|&\le C\big(l+|J|^{1/2}+\ep^4(1+E^{1/4})\big).
 \end{aligned}
\end{equation}
The first identity holds also at singular matrices by polynomial
continuation. The second follows by dropping $-|K|^2$ in the
bound for $|n_0|^2/2$ from $\mathcal S(n_0)$.
The homogeneous growth rate of $|J|$ is at most $2(|K|-p)$.
The exact comparison with \eqref{e:lowerl} is
\[
 |K|^2-p^2-2l(|K|-p)=(|K|-l)^2-(p-l)^2 .
\]
Consequently, wherever $Z=|J|/l\ge1$,
\[
 Z'\le\big(C\ep^5(1+l^{-1})-\ep E/(4l)\big)Z+
                       C\ep^8 |n_0|/l
      \le C\ep^3 Z .
\]
Here the square absorbs the error linear in $|K|$.
In the last step use $l^{-1}\le t$ and \eqref{e:adj}, absorbing
the term in $E^{1/4}$ by the one in $E$. We conclude that
\begin{equation}\label{e:adjbound}
                            |\adj n_0|\le C l .
\end{equation}

\subsection*{Positive scalar curvature}
Now $d=\det n_0$ satisfies $d'=-2p d+O(\ep^8 l)$. Since
$p\ge(1-o(1))/t$, the equation for $t^{7/4}d$ has damping at
least $p/8$ and source bounded by $C t^{7/4}\ep^8 p$.
In particular $|d|\le Ct^{-7/4}$. For any real symmetric
three by three matrix $n$,
\begin{equation}\label{e:positive}
                 \mathcal S(n)\le C|\det n|^{2/3}.
\end{equation}
Indeed, for eigenvalues of absolute values $x\ge y\ge z$ the
left side is at most $-(x-y)^2/2+z(x+y)-z^2/2$.
This is nonpositive if $x\ge6y$, and otherwise
$xz\le C(xyz)^{2/3}$.

Return to \eqref{e:cov} with the opposite sign of the covariance.
Using \eqref{e:adjbound}, \eqref{e:positive} and
$|K|\le C(1+|p|+\ep^4 E^{1/4})$, we find
\[
 (p+\ep M)'\le Ct^{-7/6}+C\ep^5(1+|p|)-\ep E/8 .
\]
Thus $p$ is bounded. This proves both bounds for $h$.

On $[t,t+1]$, \eqref{e:cov} first gives
$\int|K|^2\le C+C\ep(t)^8(\int E)^{1/2}$ and
$\int E\le C\ep(t)^8(1+(\int|K|^2)^{1/2})$. Hence both
integrals are bounded. By \eqref{e:adj} and \eqref{e:adjbound}
there is a point of the interval where $|n_0|\le C$. Integrate
the equation for $n_0$ in both directions, using the $L^1$
bound for $K$. This bounds $n_0$ and hence $c$ everywhere.
Finally the average of \eqref{e:regularity-R} gives
$|K'|\le C(1+\sqrt E)$. In particular
$|\overline{D_i A_j}|\le C\ep^8\sqrt E$ by the divergence
formula. The two integral bounds now give a pointwise bound on
$K$, which completes the proof by \eqref{e:osc}.
\end{proof}
\section{Recovering the lapse gradient}\label{s:lapse}

The wave equation \eqref{e:regularity-Hwave} makes it possible to estimate
a spatial gradient from the oscillation of a time derivative.
We will compare averages of the gradient at scales differing by a
factor of two. A preliminary energy bound is needed only to count
the number of scales.

\begin{proposition}\label{p:lapse}
Under \eqref{e:speed} and \eqref{e:osc}, for each fixed $0<d<1$,
\[
       |A|+|H-T|=\cE\qquad (|x-o|\le dR(t)).
\]
\end{proposition}

\subsection{An energy estimate up to the moving boundary}

Fix a late $t_0$ and a terminal time $v>t_0$. Restrict integration
to
\[
 \mathcal C_v=\{t_0\le t\le v,\quad
                  |x-o|\le d_0(1+1/t)R(t)\},\qquad d<d_0<1 .
\]
Choose $t_0$ so that the inward speed exceeds $1000 C e^{-L}$
with the constant of \eqref{e:speed}. Put
\[
 M=1+\sup_{\mathcal C_v}|A|,\qquad
 Q=2+M^2+\sup_{\mathcal C_v}|\cD W| .
\]

\begin{lemma}\label{l:log}
There are constants independent of $M,v$ such that
$\log Q\le C_0+C v M$.
\end{lemma}

\begin{proof}
By Proposition~\ref{p:size} we can choose
$\lambda=\ep_0/(C_* M)$ so that in the units
\[
       L_0=\lambda\partial_t,\quad X_i=\lambda D_i,\quad
       U=\lambda W
\]
we have $|U|\le\ep_0$. Here $\ep_0$ is a small absolute constant.
The equation $L_0 U=\cA^i X_i U+\cQ(U,U)$ has the same
coefficients as before. All commutator coefficients of $L_0,X_i$,
and their divergences with respect to
$\dd\mu=\lambda^{-1}\dd t\,\alpha\dd x$, are linear in $U$.

Split time into intervals of unit length in the $L_0$ units,
shortening the last one if necessary. Fix an interval $I$ and let
$I^-$ contain it and its predecessor. For a constant vector
$|\omega|\le1$ set $V=L_0+\omega^i X_i$. For $1\le j<p\le3$,
\begin{equation}\label{e:pastGN}
 \|V^j U\|_{L^{2p/j}(I)}
 \le C\ep_0^{1-j/p}
       \big(\|V^pU\|_{L^2(I^-)}+\|U\|_{L^2(I^-)}\big)^{j/p}.
\end{equation}
These are spacetime norms for $\mu$. To prove the inequality,
look back along the flow of $V$ for any length $r\le1$.
The whole segment stays in the tube. On it, the integral
remainder in Taylor's formula and the moments of the Taylor
polynomial give
\[
 |V^j U|\le C\big(
       r^{-j}\min(\ep_0,\mathcal M |U|)
               +r^{p-j}\mathcal M |V^p U|\big),
\]
where $\mathcal M$ is the one-sided maximal function on these
segments. Minimize over $r\le1$. The result is bounded by
$C\ep_0^{1-j/p}(\mathcal M|V^pU|+\mathcal M|U|)^{j/p}$.
For the $L^2$ maximal inequality label the flow lines at the
start of $I^-$. Each meets the moving region in an initial
interval, and the volume distortion has an absolute bound.
Extension by zero along the lines gives \eqref{e:pastGN} by the
one-dimensional maximal inequality.

Let $Z$ be the sum of the $L^2(\mu)$ norms of $X^j U$ for
$0\le j\le3$ on $I$ and the preceding two intervals. Here and
in this proof powers of $X$ include all ordered words.
Expanding $V^j U$ as a polynomial in $\omega$ recovers the
symmetrized spatial words from a fixed finite set of values.
For the upper norms in \eqref{e:pastGN} replace time derivatives
by the equation. In order two the products are $U XU$ and $U^3$,
so the right hand norm is at most $C Z$. Using the estimate on
both intervals of $I^-$ gives
\[
                    \|XU\|_{L^4(I^-)}^2\le C\ep_0 Z .
\]
This bounds also the product of first derivatives in $V^3 U$
on $I^-$. All other terms are bounded in $L^2$ by $C Z$.
Thus \eqref{e:pastGN} in order three gives
\[
              \|XU\|_{L^6(I)}\|X^2U\|_{L^3(I)}
                                     \le C\ep_0 Z .
\]
The commutator needed to recover ordered second derivatives is
$O(U XU)$ and satisfies the required $L^3$ estimate by
$\|U\|_6\le\ep_0^{2/3}Z^{1/3}$.

Use the symmetric energy of $X^j U$, $0\le j\le3$. The lateral
flux is nonpositive, all undifferentiated coefficients cost at
most $C\ep_0$, and the intermediate products are the two just
estimated. Integrating the square root inequality, the spatial
energy norm at any point of $I$ is at most its initial value plus
$C\ep_0 Z$. The latter $Z$ is bounded by a constant times the
sum of the three successive spatial suprema in time. Take
$\ep_0$ sufficiently small and absorb the current one. The first
two intervals can use the smooth bounds up to $t_0+1$.
There are at most $1+C v M$ intervals, with a fixed factor of
growth per interval. Returning to unscaled units costs only a
fixed power of $M$.

For the pointwise estimate, $\|D^{-1}\|\le e^{Ct}$ by
\eqref{e:regularity-transport} and Proposition~\ref{p:size}. On each ball
use $H^1\subset L^6$ on $\cD W,\cD^2 W$, then
$W^{1,6}\subset L^\infty$ on $\cD W$. Each step uses
$\partial F=D^{-1}\cD F$ with the coordinate index understood.
The cost of the inverse and of the radius is at most $e^{Cv}$.
This proves the lemma up to the moving boundary.
\end{proof}

\subsection{A mean value estimate on the optical scales}

Let $(t,x)\in\mathcal C_v$ with $t\ge t_0+1$. Write
\[
 q(t)=\sup_{t-1\le s\le t}\osc_{|y-o|<R(s)}H(s,y),\qquad
 \ep(t)=C e^{-(t-1)^\delta}.
\]
We first know only that $q(t)\to0$. For $0<r\le r_0\le c/M$
with $c$ small, let $\Phi_r(z)$ be obtained from $x$ by flowing
successively along $D_i(t-r)$ for parameters $z_i$, $|z|\le8r$.
These paths lie in the ball of $\mathcal C_v$ at $t-r$ by the
speed of retreat. Indeed, over the first
$\min(r,t^{-C-2})$ of the time interval starting at $t-r$
the speed bound $Ce^{-L}$ changes by at most a fixed factor,
while the inward speed exceeds this bound by more than any
fixed power of $t$. Thus we can use the same map at times
$t-2r\le s\le t-r$.

Measured in the frame $D(s)$, the differential of $\Phi_r$ is
$I+O(Mr)$. Indeed a transported vector has components governed by
the brackets in \eqref{e:regularity-transport}, followed by the change of
frame in time. The pullback of $\alpha\dd x$, divided by its
density at zero, is $(1+O(Mr))\dd z$ by the determinant identity
and $|\cD H|\le M$. All calculations can be done on the parameter
ball with a local diffeomorphism. Set
\[
 F_r(y)=\frac{H(t-r,\Phi_r(ry))-H(t-r,x)}{r},\qquad
 a_r=\int\eta(y)\nabla F_r(y)\,\dd y ,
\]
where $\eta$ is a smooth radial function of integral one with
support in the open unit ball. For any fixed smooth test function
$\psi$ of integral zero supported in $|y|<3$ we have
\begin{equation}\label{e:laptest}
       \left|\int F_r\Delta\psi\,\dd y\right|
                    \le C_\psi(\ep(t)+rM^2).
\end{equation}
To prove this, pull back \eqref{e:regularity-Hwave} and integrate from
$t-2r$ to $t-r$ against $\psi$ in the variables $z=ry$.
Use the normalized spatial density above. On the two time faces
the constant part of $h$ pairs to zero up to $O(rM)$, and its
oscillation costs $O(\ep(t))$. The algebraic source costs $O(r)$.
In the divergence term integrate once by parts. Replacing the
density and the inverse optical metric in $z$ by the Euclidean
ones costs $O(rM^2)$, since the spatial gradient in $z$ is
$O(M)$. The remaining expression is the time average of the
pairing of $\Delta\psi$ with the corresponding difference quotient
at $s$. Its difference from $F_r$ is $O(\ep(t))$ by the bound
on the oscillation of $h$. This proves \eqref{e:laptest}.

It follows that
\begin{equation}\label{e:dyadicA}
                   |a_r-a_{r/2}|\le C(\ep(t)+rM^2).
\end{equation}
First keep the same chart and time and replace $\eta$ by
$\eta_{1/2}(y)=8\eta(2y)$. Solve
$\Delta p=\eta-\eta_{1/2}$ radially, setting $p=0$ off the unit
ball. The solution is smooth and compactly supported by the zero
integral. Use $\psi=\partial_i p$ in \eqref{e:laptest}.
Next compare the two charts. On $|y|\le1/2$,
\[
             F_{r/2}(2y)=2F_r(y)+O(\ep(t)+Mr).
\]
The time difference is estimated as before. For the change of
the map, the endpoints with equal flow parameters $ry$ are at
optical distance $O(r^2)$ on the slice $t-r$. Indeed the two
sets of vector fields differ by $O(r)$ in that frame. The
differential of each original flow and its inverse have norm at
most $\exp(CMr)$ by the bracket equation. Pulling the changed
path back by the original flow on each of the three legs gives
the distance bound. Thus the difference of $H$ divided by $r$
costs $O(Mr)$. Transferring the gradient to the averaging
function proves \eqref{e:dyadicA}.

\begin{proof}[Proof of Proposition~\ref{p:lapse}]
We have $|a_{r_0}|\le Cq(t)/r_0$ by integration by parts and
$|a_r+A(t,x)|\le C Qr$ by the spatial first derivatives and
$A'=-GA-\cD h$. Stop halving at the first $r\le\sigma/Q$,
$0<\sigma\le1$. Summation of \eqref{e:dyadicA} gives
\begin{equation}\label{e:Aabsorb}
 |A(t,x)|\le C\left(\frac{q(t)}{r_0}+M^2r_0+\sigma+
              \ep(t)(1+\log Q+|\log\sigma|)\right).
\end{equation}
In this estimate take $v=t$. First choose $r_0=c/M$,
$\sigma=1$. Take $c$ so small that the second term with its
constant is at most $M/8$. Since $q(t)\to0$ and
$t\ep(t)\to0$, Lemma~\ref{l:log} bounds the whole expression by
$M/2+C'$ at sufficiently late times. Taking suprema and including
the fixed early part shows that $M$ is uniformly bounded.

Now $\partial H$ is bounded by $e^{Ct}$ on this tube. For two
labels in its ball at $t$, compare $H$ first at $s=t^{\beta\theta/2}$
and then integrate the difference of $h$. The first cost is
$O(e^{Cs} R(t))$, the second is $\cE$. This gives $|H-T|=\cE$.
In \eqref{e:Aabsorb} we may now use $q$ measured on this inner
tube, since all the charts used in the proof lie in it.
With $q(t)\le Ce^{-t^\xi}$, take
$r_0=\sigma=e^{-t^{\xi/2}}$. The uniform bound for $M$ and
Lemma~\ref{l:log} prove the assertion.
\end{proof}
\section{Contraction and ordered derivatives}\label{s:contraction}

At this stage the spatial derivatives in the evolution equations
may still be very large. Their averages nevertheless have a
useful sign. We retain the averaging convention of
Section~\ref{s:size} and put $z=\lambda_{\min}(G)$.

\begin{proposition}\label{p:contraction}
Assume \eqref{e:speed} and \eqref{e:osc}. On each fixed strictly
smaller tube, eventually
\begin{equation}\label{e:algebra}
 \begin{gathered}
 (2t)^{-1}\le h\le C,\qquad t^{-b_0}I\le G\le 2h I,\qquad
              |W|\le C_*h,\\
 b,\ A,\ \adj n,\ [k,n]=\cE,\qquad
              h^2=|k|^2+\tfrac12 |n|^2+\cE,\\
 \lambda_{\max}(k)\le h/3+\cE,\qquad
          \|\wedge^2 D\|\le C e^{-2T/3}.
 \end{gathered}
\end{equation}
Here $b_0$ is finite and $C_*$ can be chosen absolute. More precisely,
\[
                        z\gtrsim T^{1-1/\beta}.
\]
Moreover,
$W-\bar W=\cE$ and
\begin{equation}\label{e:averaged}
 \begin{aligned}
 \bar G'&=-\bar n^2+\cE,&
 \bar h'&=-|\bar n|^2/2+\cE,&
 \bar n'&=\bar k\bar n+\bar n\bar k+\cE .
 \end{aligned}
\end{equation}
In particular $h(t,o)$ has a nonnegative limit and
\begin{equation}\label{e:cint}
 \int^t\sup_x\frac{|c|^2}{h}\,\dd s=O(1+\log t),\qquad
 \int^t\sup_x |c|\,\dd s=o(T(t)).
\end{equation}
The lower limit of each integral is a fixed sufficiently late
time.
\end{proposition}

\begin{proof}
By Propositions~\ref{p:size} and~\ref{p:lapse}, averaging any
quadratic expression in $W$ gives the expression on $\bar W$ up
to $\cE$. Every first derivative $D_i W$ averages to $\cE$ by
integration by parts, since $b=\cE$. Thus
$\bar W'=\cQ(\bar W,\bar W)+\cE$, and the constraints hold on
$\bar W$ with derivatives set to zero, up to $\cE$.

The determinant of $\bar n$ solves
$d'=-2\bar h d+\cE$. Integrate from $s=t^{\beta/2}$ to $t$.
The homogeneous factor is $O(e^{-2T(t)+2T(s)})$ and the
inhomogeneous integral is $\cE$. Hence $d=\cE$.
By \eqref{e:positive} and the scalar constraint,
$|k|^2\le h^2+\cE$ and $G\ge-O(\cE)I$.
The propagator of $-G$ at $o$ is
$F(t,v)=D(t,o)D(v,o)^{-1}$. It is bounded on every subinterval
of $[s,t]$, and $F(t,s)=\cE$ by \eqref{e:speed} and
$\|D(s,o)^{-1}\|\le C e^{2T(s)}$. In the first equation of
\eqref{e:adj} replace $pI+K$ by $G(t,o)$, an error of size
$\cE$. The same integration, now with a propagator on each
matrix index, proves $\adj\bar n=\cE$.

For the averaged momentum equation, the two connection terms in
\eqref{e:regularity-constraints} with $b=0$ reduce, in a diagonal frame for
$n$, to the cyclic components of the commutator of $k$ with $n$,
up to sign. For example the component with $j=2$ is
$(n_{33}-n_{11})k_{13}$. This proves $[k,n]=\cE$. In the same
frame the algebraic Ricci tensor for $u=A=0$ has first entry
$(n_{11}^2-(n_{22}-n_{33})^2)/2$ and its cyclic counterparts.
The off-diagonal entries vanish. Since the products of any two
distinct indexed eigenvalues are $\cE$, the algebraic part of
$k'$ is $|n|^2 I/2-n^2+\cE$. This proves \eqref{e:averaged}
and the scalar relation in \eqref{e:algebra}.
In particular $|W|\le C_*h$. Dividing the equation for $\bar h$
by $\bar h$ and integrating proves the first part of
\eqref{e:cint}. The second follows by Cauchy--Schwarz since
$\log t=o(T)$.

To obtain strict contraction, start at $o$ at time $t$ with a
unit vector in a least eigenspace of $G$. Let $w'=-Gw$ with
that initial vector and $\hat w=w/|w|$. By \eqref{e:averaged},
\[
 (\hat w^t\bar G\hat w)'=-|\bar n\hat w|^2
       -2|(I-\hat w\hat w^t)\bar G\hat w|^2+\cE .
\]
For $v\ge t$ bounded by a fixed power of $t$ this gives
\begin{equation}\label{e:minrate}
  \log\|D(v,o)D(t,o)^{-1}\|_{\op}\ge
      \log|w(v)|\ge -(v-t)z(t,o)-O(\cE(t)).
\end{equation}
On the other hand $|w(v)|\le C e^{-v^\beta+2T(t)}$.
Take $v=(4T(t))^{1/\beta}$, permitted by \eqref{e:Tlower}
and $T(t)=O(t)$. This proves the claimed lower bound for $z$
at the centre and hence throughout the ball by \eqref{e:osc}.
The upper bound for $G$ follows also from positivity and
$\tr G=2h$.

Finally $p=\lambda_{\max}(k)$ satisfies
$p^2+(h+p)^2/2\le h^2+\cE$, so $p\le h/3+\cE$.
Use $\Omega'=k\Omega$ to get $\|\Omega\|\le Ce^{T/3}$ and
$\|\wedge^2D\|=N\|\Omega\|/\alpha$ in operator norm.
\end{proof}

\subsection{An exponent independent of the number of derivatives}

Each ordered spatial derivative feels the contraction generated
by $G$. We will retain even the weakest part of this effect.
Fix a late $t_0$ and put
\[
               Z(t)=\int_{t_0}^t z(s,o)\,\dd s .
\]
In particular $\|D(t,x)\|\le C e^{-Z(t)}$ by integration of
\eqref{e:regularity-transport}, since $G(t,x)-G(t,o)=\cE$ at each preceding
time on a fixed smaller tube.

\begin{lemma}\label{l:ordered}
Under the hypotheses of Proposition~\ref{p:contraction}, on a
fixed smaller tube and for every fixed integer $j\ge1$,
\begin{equation}\label{e:ordered}
   |\cD^j(W,D,H)|\le e^{-j Z+o_j(T)},\qquad
      |\partial^j(W,D,H)|\le e^{C_j T}.
\end{equation}
Fixed mixed words on $W$ in the $D_i$ and $\partial_t$ obey the
first bound with $j$ counting only spatial derivatives.
\end{lemma}

\begin{proof}
Choose a smooth cutoff in the ratio of $|x-o|$ to a retreating
radius, one on a smaller ball and decreasing to zero on an
interior annulus. Then
\[
   \chi_t\le-|\cD\chi|,\qquad
   |\cD\chi|\le C e^{-Z(t)+L(t)^\theta}\le e^{-Z(t)+o(T)}.
\]
Use $L^p(\alpha\dd x)$ and put, for $m\ge2$,
\[
 Z_m=\|\chi^m\cD^m W\|_2,\qquad
 B_m=\|\chi b\|_{2m},\qquad U_m=\|\cD\chi\|_{2m}.
\]
We will estimate $Y_m=Z_m+B_m^m$. Keeping the divergence in
this energy allows us to recover the full factor $e^{-m Z}$.

For the intermediate products let $f=W-W(t,o)$ and put
$L_i=\|\chi^i\cD^i f\|_{2m/i}$ for $1\le i\le m$,
$\Lambda=L_0=\|f\|_\infty$ on the ball. Integration by parts
of one outermost derivative gives, for $0<i<m$,
\[
        L_i^2\le C_m L_{i-1}(L_{i+1}+(B_m+U_m)L_i).
\]
Indeed the total weight in the integral is $\chi^{2m}$.
Differentiating the weight uses the spare power of $\chi$ from
the factor of order $i-1$. In the divergence term this power is
paired with $b$. Both use H\"older with the missing exponent
$2m$. For positive $\Lambda$ divide by $\Lambda^2 K^{2i}$, where
\[
          K=\max\big(B_m+U_m,(Z_m/\Lambda)^{1/m}\big).
\]
We may add an arbitrarily small positive constant to $K$.
The rescaled numbers are bounded by $C'_m$. Indeed any
successive ratio larger than $2C_m$ forces the next ratio to be
at least the given one divided by $2C_m$. A first rescaled
value exceeding $(2C_m)^{mi}$ at index $i$ would force the
last value to exceed one. Thus $L_i\le C_m\Lambda K^i$, and
\begin{equation}\label{e:gncontract}
  \|\chi^m\cD^i W\,\cD^{m-i}W\|_2
        \le C_m\Lambda\big(Z_m+\Lambda(B_m^m+U_m^m)\big).
\end{equation}
When $\Lambda=0$ all these derivatives vanish.

In the energy of \eqref{e:regularity-sym}, $\partial_t$ commuted past an
ordered word contributes $-G$ in each slot plus products of the
kind just estimated. Each slot contributes at most $-z(t,o)+\cE$
to the logarithmic growth of the norm. The spatial commutators
and the divergence of the principal part cost
$Cm(|c|+|A|)$ at top order, one term per slot and one
divergence. The flux at the cutoff has the
good sign. The derivative of the reaction term on the whole
order $m$ tensor costs only $C h$, since it acts on the field
index alone.

For the divergence use $b'_j=-G_{ji}b_i-D_i G_{ij}$, so
\[
 B_m'\le(-z(t,o)+\cE)B_m+C L_1,\qquad
 B_m^{m-1} L_1\le C_m\Lambda^{1-1/m}(Y_m+U_m^m)
\]
by the same interpolation and Young's inequality, taking
$\Lambda\le1$. Since $\Lambda=\cE$, addition now yields
\begin{equation}\label{e:ordereng}
 Y_m'\le\big(-m z(t,o)+C h(t,o)+Cm|c(t,o)|+C_m\cE\big)
                                     Y_m+C_m\cE\,U_m^m,
\end{equation}
with $C$ independent of $m$. We can take the errors $\cE$
independent of $m$ and $C_m\le\exp(Cm^2\log(m+1))$. Indeed
$\Lambda^{1-1/m}\le\sqrt\Lambda$, the adjacent norm inequality
costs $O(m)$ by Cauchy--Schwarz on the arrays, and the
commutator and product expansions contain at most $C^m$ terms.
Multiply by $e^{mZ}$. By
\eqref{e:cint} and $t=e^{o(T)}$ we have
$Z_m\le e^{-mZ+C T+o_m(T)}$. Use the two embeddings in
Lemma~\ref{l:log} on an inner ball for $\cD^m W$, paying at most
$e^{4T+o(T)}$ in addition, independently of $m$.

To remove this fixed exponential loss use unit segments of the
flows of $e^{Z-2L^\theta}D_i$ on a slightly smaller ball. Any
fixed number of segments fits by the bound on $D$. For these
rescaled fields every order $m\ge2$ has pointwise bound
$e^{(C+4)T+o_m(T)}$. On each segment the one-dimensional
interpolation inequality bounds the first derivative by
$C_p(a+a^{1-1/p}b^{1/p})$ when the function is bounded by $a$
and its $p$-th derivative by $b$. Begin with $W$ bounded and
use this argument successively on each lower word, taking $p$
arbitrarily large at each step. This gives $e^{o_j(T)}$ at
every fixed order for the rescaled fields. Since $L^\theta=o(T)$,
this proves the first estimate for $W$. The equations dispose
of time derivatives.

Apply the same interpolation to $H-T$, using $\cD H=-A$ to
bound its high orders with an extra factor $e^Z$ independent
of order. For $D$, commute $\cD^j$ through
$D'=-GD$. The top order terms are $-G$ on the row and on all
derivative indices. All sources use lower words on $D$ and the
bounds for $W$. Multiplication by $e^{(j+1)Z}$ and induction give
$|\cD^j D|\le e^{-(j+1)Z+o_j(T)}$.
Finally use $\partial=D^{-1}\cD$ and $\|D^{-1}\|\le C e^{2T}$.
Induct on the coordinate order, estimating $\partial^j W$ with
derivatives of $D$ through $j-1$, then integrating the equations
for $\partial^j D,\partial^j H$. This proves the second estimate.
\end{proof}
\section{From coordinate balls to optical balls}\label{s:scales}

The determinant controls the volume of the light cone but can
give a very poor estimate for its diameter. We show how to pass
from a comparison at the centre to a diameter bound on selected
slices. Throughout this section assume \eqref{e:speed},
\eqref{e:osc} and \eqref{e:profile}. Write $b_j>0$ for the
coefficient in the exponent on the right of \eqref{e:profile}.
Set
\[
       d_s(x)=\|D(s,x)\|_{\op},\quad d_s=d_s(o),\quad
       m(s)=-\log d_s,\qquad
       F_x(t,s)=D(t,x)D(s,x)^{-1}.
\]
The last matrix propagates $-G$ and has norm at most one at
late times. Write $t_V$ for the time at depth $V$, so
$T(t_V)=V$. In an interval $\rho S\le T\le S$, $0<\rho<1$
fixed, time and inverse polynomial gaps are bounded by powers
of $S$. In this section $E$ denotes a quantity $O(e^{-cS})$
for some $c>0$ and $\cE$ denotes $O(e^{-S^\xi})$ for some
$\xi>0$. The latter notation agrees with
Section~\ref{s:regularity-equations} up to decreasing the exponent.

\begin{proposition}\label{p:optball}
There are $a,\nu>0$ and times $t\to\infty$ at which
\begin{equation}\label{e:smallimage}
                \cB_t(o,e^{t^\nu})\subset\{|x-o|\le e^{-aT(t)}\}.
\end{equation}
On the optical balls of half this radius, for every fixed
$j\ge1$ we have $|\cD^j W|\le C_j e^{-c_j T(t)}$ with $c_j>0$.
\end{proposition}

One useful consequence of the profile condition, for each fixed
$r>0$, is
\begin{equation}\label{e:expcentre}
 \big|(k,c,H,D)(s,y)-(k,c,H,D)(s,o)\big|=E
 \quad\text{if}\quad |y-o|\le 10e^{-rS},\quad \rho S\le T(s)\le S .
\end{equation}
For $k,c$ take $a_j<r$ in \eqref{e:profile}. To include $H,D$,
start at depth $\rho_0 S$ with $0<\rho_0<\rho$ so small that
the coordinate first derivatives in \eqref{e:ordered} cost at
most $e^{rS/2}$. Integrate to $s$ using \eqref{e:profile} and
the contraction of $F_y$. The same argument will be used with
a fixed larger multiple of the radius. Once \eqref{e:smallimage}
holds, \eqref{e:expcentre} gives the second assertion of the
proposition by unit flow interpolation as in Lemma~\ref{l:ordered}.
Use the bound $e^{o(S)}$ on all the higher words, beginning with
$k,c,H$ and using $A=-\cD H$.

\subsection{The fastest direction in logarithmic depth}

There is an immediate case of \eqref{e:smallimage}. If $Z(t)$
is comparable with $T(t)$ along a sequence, the bound
$\|D(t,x)\|\le C e^{-Z(t)}$ on the smaller tube gives the
inclusion by integration along paths. We may therefore assume
\begin{equation}\label{e:zsmall}
                         Z(t)=o(T(t)).
\end{equation}
At most depths the fastest direction then contracts very
little on the scale of the depth.

\begin{lemma}\label{l:blocks}
Under \eqref{e:speed}, \eqref{e:osc} and \eqref{e:zsmall},
\[
             \frac1{\log R}\int_{S_0}^R
               \frac{m(t_S)}{S}\,\frac{\dd S}{S}\longrightarrow0
\]
for any sufficiently large $S_0$. In particular
$\liminf m/T=0$.
\end{lemma}

\begin{proof}
For fixed $0<\lambda<1/4$ and $t_{\lambda S}\le u\le t_{2\lambda S}$
we have
\[
     m(t_S)\le 4\lambda S+t_S z(u,o)+O(1)
\]
by \eqref{e:minrate} and $\|D(u,o)^{-1}\|\le C e^{2T(u)}$.
Since $\bar h$ decreases up to an integrable error in
\eqref{e:averaged}, $h(v,o)\le C T(v)/v$ at late times.
Thus $t_{2\lambda S}-t_{\lambda S}\gtrsim t_{\lambda S}$.
Averaging in $u$ gives
\[
  \frac{m(t_S)}S\le 4\lambda+
       C\frac{t_S}{t_{\lambda S}}\frac{Z(t_S)}S+O(S^{-1}).
\]
The logarithm of the time ratio has bounded mean in
$\dd S/S$, since by subtraction and \eqref{e:Tlower}
\[
   \int_{S_0}^R\log\frac{t_S}{t_{\lambda S}}\frac{\dd S}S
   \le |\log\lambda|\log t_R+O_\lambda(1)=O_\lambda(\log R).
\]
Here we may raise the lower limit for fixed $\lambda$.
Where the ratio is at most $M$ the second term tends to zero.
On the rest use $0\le m(t_S)\le 2S/3+O(1)$ from the determinant.
The upper limit of the mean is at most
$4\lambda+C_\lambda/\log M$. Send $M$ to infinity and then
$\lambda$ to zero.
\end{proof}

\subsection{Transverse estimates when a row is long}

Fix $0<r_0<\rho/20$ and put $d=d_s(y)$. If $d_s\ge e^{-aS}$
for $a>0$ small, \eqref{e:expcentre} gives
$d/d_s=1+E$ for $|y-o|\le 10 e^{-r_0 S}$. Let $e$ be a unit
left singular vector for $d$, and $P=I-ee^t$. In this region
\begin{equation}\label{e:transversejets}
     |PD|\le C e^{-2\rho S/3+aS},\qquad
                   |\cD^i P|\le e^{iaS+o_i(S)}\quad(i\ge1).
\end{equation}
The first bound is \eqref{e:algebra}. For the second, the
spectral projection is a smooth function of the matrix divided
by its norm, on a fixed set with the top singular value simple
and separated. Use \eqref{e:ordered}. These estimates hold as
well with $e$ replaced by $f=D\xi/|D\xi|$ for a constant unit
covector $\xi$ such that $|D(s,o)\xi|\ge e^{-aS}$, using this
lower bound in the exterior product estimate.

\begin{lemma}\label{l:transversejets}
There are constants $c_0,c_1>0$ depending on $\rho,r_0$ and
\eqref{e:expcentre} such that for any fixed integer $J\ge2$,
if $Ja<c_1$ we have on $|y-o|\le5e^{-r_0 S}$
\begin{equation}\label{e:transall}
   |P^{\otimes i}\cD^i(k,c,H,D)|\le C_J e^{-c_0 S}
                                      \quad(1\le i\le J).
\end{equation}
The projections act only on the derivative indices. The same
estimate holds with $f$ in place of $e$ as in
\eqref{e:transversejets}.
\end{lemma}

\begin{proof}
Let $Y_i=P_{ij}D_j$. Any fixed number of unit flows stays in the
larger ball by \eqref{e:transversejets}. A word of length $p$ in
these fields on any of the indicated functions has bound
$e^{paS+o_p(S)}$ by expansion and \eqref{e:transversejets}.
Start with oscillation at most $Ce^{-c_* S}$ from
\eqref{e:expcentre}. To append one outer derivative at each step
use one-dimensional interpolation with highest order $2J$ along
the new flow. The highest word used has length at most $3J$.
After $i\le J$ steps the exponent divided by $S$ is at most
\[
      -c_*(1-1/(2J))^i+3Ja+o_J(1)\le -c_*/2+3Ja+o_J(1).
\]
Take $c_1$ sufficiently small. The same positive order words
on $P$ are exponentially small by the chain rule, which costs
at most $e^{JaS}$ in addition. Expanding the $Y$ words now gives
\eqref{e:transall}. The terms with a derivative on $P$ each
contain an exponentially small differentiated projection and
ordinary frame words bounded by $e^{o_J(S)}$.
\end{proof}

Two consequences at a point will be useful. In a constant
orthonormal basis with first vector $e$ and transverse indices
$A,B=2,3$, apply the transverse bracket to the coordinate
functions and take the component in the top right singular
direction. By \eqref{e:transall} this gives $n(e,e)=E$.
The two by two minors of $n$ then give $ne=\cE$. Also
$M=\cE$ in \eqref{e:regularity-constraints} by \eqref{e:algebra}.
With $X=e^iD_i$ we have
\begin{equation}\label{e:centrediv}
           (XG)e=\cE,\qquad P(XD)=d\,O(\cE).
\end{equation}
In the first equation eliminate the transverse derivatives in
the momentum constraint. In the second write the coordinate
derivative of a transverse row along $X$ as the derivative of
the first row along that transverse row plus the bracket. The
coefficient in the first direction in the bracket is $\cE$ by
$ne=\cE$ and \eqref{e:algebra}. The other rows are exponentially
small, with room to divide by $d$. The same argument for $f$
uses $\xi$ in the bracket calculation and $|D\xi|$ in place
of $d$ for the transverse bound.

\subsection{A change in the slow direction}

We next show that the longest row has to contract by an
exponential factor on some intervals of comparable depths.
First,
\begin{equation}\label{e:zgap}
                         \limsup_{t\to\infty} z(t,o)/h(t,o)>0 .
\end{equation}
Otherwise the least eigenvalue $\lambda$ of $\bar k$ is
$-(1+o(1))h$ and is separated from the other two by at least
$h/2$. Let $w$ be a corresponding unit vector. Then
$\bar n w=l w+\cE$, $l=w^t\bar n w$, by the commutator estimate.
The derivative of $w$ is polynomially bounded by the gap.
Consequently $l'=2\lambda l+\cE$ by \eqref{e:averaged}. Integration
from $t^{\beta/2}$ gives $l=\cE$. Thus the derivative of the
least eigenvalue of $\bar G$ is $\cE$, by the same equations.
Since the eigenvalue tends to zero, this contradicts its
polynomial lower bound.

\begin{lemma}\label{l:longdirection}
There is a constant $\kappa_0>0$ with the following property.
If $m(t_S)\le\kappa_0 S$, take a top right singular vector $\xi$
of $D(t_S,o)$ and put
\[
 l=|D\xi|,\qquad f=D\xi/l,\qquad P_f=I-ff^t,\qquad
                 g=f^tG f .
\]
At the centre, on $S/4\le T\le S$, $g$ differs from a constant
$q$ by $\cE$ and $|P_f Gf|=E$. In particular
\begin{equation}\label{e:qold}
             m(t_{S/2})-m(t_{S/4})
                  =\int_{t_{S/4}}^{t_{S/2}} z(v,o)\,\dd v+\cE .
\end{equation}
\end{lemma}

\begin{proof}
Use $\rho=1/32$ in the preceding estimates. At the centre
$l\ge e^{-\kappa_0 S}$ throughout the interval from depth
$\rho S$ since
\[
                 l'=-g l,\qquad f'=-P_f Gf .
\]
The same lower bound up to a factor two holds in the small
coordinate ball by \eqref{e:expcentre}. In particular the
integral of $g$ on any subinterval is at most $\kappa_0 S+O(1)$.
In this proof the exponent in $E$ can be kept uniformly positive
as $\kappa_0$ is decreased. Use Lemma~\ref{l:transversejets} with
$J=2$.

We prove that the mixed part of $k'$ is exponentially small.
A useful feature of the covector $\xi$ is that the transverse
planes are tangent to the surfaces $\xi\cdot x=\mathrm{const}$.
First use the three projected rows $Y=P_f D$. They obey the
exact equation
\[
             Y'=(-P_f G P_f+f(Gf)^t)Y=:B_0 Y .
\]
All transverse derivatives $Y_i B_0$ are $E$ by
\eqref{e:transall} and the formula for $f$.
The divergences $b^*_i=\Div_\alpha Y_i$ therefore satisfy
$(b^*)'=B_0 b^*+O(E)$ and
$f^t b^*=-\sum_i Y_i f_i=O(E)$.
For a unit vector transverse to $f$, the lower bound for the
quadratic form of $G$ is
\begin{equation}\label{e:transgap}
 h-\sqrt{2hg}-O(\cE)\ \ge\ h/2-g-O(\cE),
\end{equation}
by subtracting $(-h+g)^2$ from the bound on $|k|^2$.
Initially $|b^*|\le e^{\kappa_0 S+o(S)}$ by
\eqref{e:transversejets}. In the equation for $|b^*|$ the
term with range spanned by $f$ contributes only $O(E)$.
Integrating \eqref{e:transgap} from $\rho S$ gives
$b^*=O(E)$ from depth $S/16$ on. For the inhomogeneous
term one can use $G\ge0$.

At any of these times complete $f$ locally to an orthonormal
basis $(f,u_2,u_3)$ with $u_A$ smooth functions of $f$ on one
of finitely many patches. The variation of $f$ across the ball
is $E$. Write $X=f^i D_i$, $Y_A=u_A^iD_i$, and use a star for
the actual coefficients in this frame, including differentiation
of the basis. Then $\Div_\alpha Y_A=E$, since the extra
transverse derivatives of $u_A$ are $E$. Further,
\[
 c^*_{AB1}=0,\qquad A^*_A=-Y_A H=E,\qquad
 c^*_{1A1}=A_A^*-Y_A\log l=E .
\]
The bracket identities follow by testing on $\xi\cdot x$.
There are only two transverse indices. Thus the divergence
formula gives $c^*_{ABC}=E$. In particular
$\Gamma^*_{ABC}=E$. For any $j,k$,
$\Gamma^*_{Ajk}=O(1)$ and $Y_B\Gamma^*_{Ajk}=E$ by the formula
for a change of orthonormal frame and \eqref{e:transall} through
order two. This step differentiates the basis only tangentially.

By the symmetry of the spatial Ricci tensor its $1A$ entry
uses only $\cR^*_{BA1B}$ summed over $B$. In \eqref{e:regularity-R} the
derivatives are transverse and every product term either vanishes
by antisymmetry or has an exponentially small factor. In
particular the coefficient of $\Gamma^*_{11B}$ is zero.
The mixed Hessian can also be taken from the transverse side.
In the original Fermi frame we have obtained
\[
                        u_A^t k' f=Y_A A_1^*+O(E).
\]
Average over a coordinate ball of radius $e^{-r_0 S}$ with a
smooth kernel as in Section~\ref{s:size}. The right side is
$O(E)$ by integration by parts, since $\Div_\alpha Y_A=E$
and $|Y_A|\le C e^{-2\rho S/3+\kappa_0 S}$ in coordinates.
On the left we may use the central values of the basis, as
$|k'|\le e^{o(S)}$. We may also use the central value of $k'$.
Indeed \eqref{e:expcentre} and $|k''|\le e^{o(S)}$ give the same
exponential estimate for the variation of $k'$ by one-sided time
interpolation. We conclude that
\begin{equation}\label{e:mixcentre}
                         P_f k'f=O(E)
\end{equation}
at the centre from depth $S/16$ on.

For $w=P_f k f$ we now have
\[
 P_f w'=-(P_f G P_f-gP_f)w+O(E),\qquad
             |w|'\le(-h/2+2g+O(\cE))|w|+O(E).
\]
The homogeneous factor from depth $S/16$ to depth $S/4$ is
at most $\exp(-3S/32+2\kappa_0 S+o(1))$. On any subinterval
the factor is at most $\exp(2\kappa_0 S+O(1))$.
For sufficiently small $\kappa_0$ this gives $w=E$ on the
claimed interval. As above $nf=\cE$, so
$(f^t\bar G f)'=\cE$ by \eqref{e:averaged}. This proves the
assertion about $g$.

By integrating $g$ over the last half in depth and using the
near monotonicity of $\bar h$, we get
$q\le 3\kappa_0 h+\cE$ between depths $S/4$ and $S/2$.
Consequently $g=z+\cE$ there by \eqref{e:transgap} and the
estimate for $w$. The top left singular line differs from the
line of $f$ by $O(E)$ since
$\|P_fD\|\le\|\wedge^2 D\|/l$ and $l\ge e^{-\kappa_0 S}$.
The logarithmic rate of decrease of $d$ is the Rayleigh quotient
of $G$ on that top line. This proves \eqref{e:qold}.
\end{proof}

Equations \eqref{e:zgap} and Lemma~\ref{l:longdirection} imply
$\limsup m/T>0$. Indeed choose $t_i$ with
$z(t_i,o)\ge c h(t_i,o)$ and set $S=2T(t_i)$. If $m(t_S)$
were less than a sufficiently small fixed multiple of $S$, then
$g(t_i)\ge c h(t_i,o)$ and $g$ would stay within $\cE$ of this
value to depth $S$. The integral of $g$ would be at least
$c S/2-o(1)$, by the equation for $\bar h$. This contradicts
the bound on $m(t_S)$.

Choose $0<\kappa<\kappa_0$ strictly below this upper limit.
Starting from times with $m/T\to0$ given by Lemma~\ref{l:blocks},
take the first subsequent
depths $S$ where $m(t_S)=\kappa S$. Then for each fixed
$0<\rho\le1/4$,
\begin{equation}\label{e:weakstart}
                       m(t_{\rho S})=o(S).
\end{equation}
In fact apply \eqref{e:qold} successively at $S,S/2,S/4,\ldots$
as long as the depth is past the starting depth. Each difference
is $o(S)$ by \eqref{e:zsmall}. After any fixed number $n$ of
steps the remaining earlier value is at most
$2^{-n}\kappa S$ or at most the starting value, by monotonicity
of $m$. Let $n$ tend to infinity. This also deals with a first
crossing whose depth is close to the starting depth.

\subsection{Projection onto a transverse plane}

Fix $\rho=1/8$, $v=t_{\rho S}$ and $t=t_S$ in
\eqref{e:weakstart}. We keep these depths throughout the argument.
A derivative of a row need not in general be small compared to
the row. The starting scale in \eqref{e:weakstart} allows the
following comparison with the largest row.

\begin{lemma}\label{l:relcentral}
For $v\le s\le t$ such that $d_s\ge e^{-aS}$ we have
\[
       |\cD^iD(s,y)|\le d_s e^{o_J(S)},\qquad
            |y-o|\le 4e^{-r_0S},\quad 1\le i\le J ,
\]
for every fixed $J$, with $a>0$ sufficiently small
independently of $J$.
\end{lemma}

\begin{proof}
First suppose \eqref{e:transall} holds through order $J$
at $y$ on the entire interval from $v$ to $s$, with $c_0>2a$.
By \eqref{e:expcentre} the largest singular value is
$d_u(y)=d_u(1+E)$ at every $u$ on it. If $e(u)$ is the
corresponding left singular vector, then
\[
        \|F_y(s,u)\|\le1,\qquad
        |F_y(s,u)e(u)|\le d_s(y)/d_u(y),
\]
the second estimate by applying $D(u,y)$ to the corresponding
unit right singular vector.

The homogeneous equation for $\cD^i D$ acts by $-G$ on every
derivative index and on the row index. Each source is a
contraction of
\[
                     \cD^l G\,\cD^{i-l}D,\qquad 1\le l\le i ,
\]
in which all $l$ derivative indices on $G$ are free output
indices, by commuting time one slot at a time. Induct on
$i\le J$.
At $u$ the product costs at most $d_u e^{o_J(S)}$. If any of
the $l$ indices is along $e(u)$ the propagator on that index
replaces $d_u$ by $d_s$. If all are transverse,
\eqref{e:transall} more than pays for that replacement since
$d_s\ge e^{-aS}$. For the initial term use \eqref{e:ordered}
and $d_v^{-1}=e^{o(S)}$. Integration costs only a polynomial
factor. This proves the relative bounds through order $J$.

We now double the order. Start at $J=2$ by
Lemma~\ref{l:transversejets}. Given the relative bounds through
$J$, the chain rule for the top spectral projection improves
\eqref{e:transversejets} to
\[
       |\cD^p P|\le \exp\big(paS/(J+1)+o_p(S)\big).
\]
Indeed each differentiated factor of $D$ is divided by the
top speed. This costs at most $e^{o(S)}$ through order $J$,
and at most $p/(J+1)$ factors can have higher order.
Thus words of length at most $6J$ in the fields $P_{ij}D_j$
on $(k,c,H,D)$ cost at most $e^{6aS+o_J(S)}$. Repeat the
interpolation in Lemma~\ref{l:transversejets} with highest
order $4J$ along each flow. Up to order $2J$ the exponent
divided by $S$ is at most
\[
               -c_*(1-1/(4J))^{2J}+6a+o_J(1)
                         \le -c_*/2+6a+o_J(1).
\]
Here $c_*$ is the fixed rate in \eqref{e:expcentre} at
$r_0$. This again gives exponentially small positive order
words on $P$ by the chain rule, hence \eqref{e:transall}
through order $2J$ with the same $c_0$, taking for example
$c_0\le c_*/8$ and $a\ll c_0$. The first argument now gives
the relative bounds through order $2J$. For any finite
number of doublings the flows fit by \eqref{e:transversejets},
using successive inner balls with radius decreasing from
$5e^{-r_0S}$ to $4e^{-r_0S}$. This proves the lemma.
\end{proof}

We can now take $a=a_j$ small, $b=\min(a,b_j)$,
$r=e^{-aS}$ and $\zeta=\rho b/8$. Require $4a<\kappa$
and apply Lemma~\ref{l:relcentral} with
$J=\lceil3a/\zeta\rceil+2$. Choose $a$ so small also
that all the fixed exponential errors in \eqref{e:expcentre}
at $r_0$ and \eqref{e:transall} cost at most $O(r^4)$, including
after division by $e^{-aS}$. On $|x-o|\le r$ and $v\le s\le t$,
\eqref{e:profile} and variation of the propagator give
\begin{equation}\label{e:nearF}
 |G(s,x)-G(s,o)|\le Ce^{-8\zeta S},\qquad
       |F_x(t,s)-F_o(t,s)|\le e^{-7\zeta S}.
\end{equation}

Take a path of terminal optical length at most $e^{t^\nu}$
from $o$, up to the first exit from $|x-o|\le r$.
Here $\nu>0$ will be taken sufficiently small. Its optical
length on every earlier slice under consideration is at most
the terminal length. Fix any $s$ with
\begin{equation}\label{e:dslarge}
                       d_s\ge r e^{\zeta S}.
\end{equation}
Choose constant unit vectors $\xi,e$ with $D(s,o)\xi=d_s e$.
For the flow $\Phi_\lambda$ of $X=e^iD_i(s)$ we claim that every
point $x$ of the path can be written
\begin{equation}\label{e:regularity-lift}
 x=\Phi_\lambda(y),\quad \xi\cdot(y-o)=0,\quad
 |y-o|\le e^{-r_0 S},\qquad
                     |\lambda|\le 2|x-o|/d_s .
\end{equation}

First consider $|y-o|\le 2e^{-r_0 S}$ in the plane and
$|\lambda|\le4r/d_s$. By Taylor expansion at $y$,
\[
       D(s,\Phi_\lambda y)=D(s,o)+o(d_s),\qquad
                   X(\xi\cdot x)|_{\Phi_\lambda y}\ge d_s/2.
\]
\articlelink{Indeed the positive order coefficients through order $J$ are
bounded by $d_s e^{o_J(S)}$ by Lemma~\ref{l:relcentral}.}%
{Lemma~\ref{l:relcentral} bounds the coefficients of orders
one through $J$ by $d_s e^{o_J(S)}$.}
The remainder costs at most
$|\lambda|^{J+1}e^{o_J(S)}=o(d_s)$ by \eqref{e:ordered}.
The flows stay in the original tube by \eqref{e:speed}.
Thus the map is locally invertible and the bound for $\lambda$
in \eqref{e:regularity-lift} holds.

Lift the path beginning at the origin of this map. In optical
norm the differential of the flow and its inverse have a
uniform bound, since the bracket coefficients with $X$ are
bounded. Along the lift, with dots denoting path derivatives,
\[
           \dd\Phi_{-\lambda}\dot x=\dot y+\dot\lambda X(y).
\]
Applying $\xi$ and using $|D(s,y)\xi|\le2d_s$ gives
$|\dot\lambda|+|\dot y|_{\mathrm{opt}}\le C|\dot x|_{\mathrm{opt}}$
on this slice. On the plane the coordinate velocity is bounded by
\[
 |\dot y|\le
    \frac{\|\wedge^2 D(s,y)\|}{|D(s,y)\xi|}\,|\dot y|_{\mathrm{opt}}
       \le C e^{-2\rho S/3+aS}|\dot y|_{\mathrm{opt}} .
\]
This follows by taking the component perpendicular to $D(s,y)\xi$
in the frame. For $t^\nu=o(S)$ the lift remains strictly
inside the prescribed plane disc. Both parameters therefore
continue along the path, proving \eqref{e:regularity-lift}.

\subsection{The momentum constraint along the path}

The point of this lift is the stronger comparison
\begin{equation}\label{e:Gdiff}
     |(G(s,x)-G(s,o))D(s,o)|\le
                         \cE\, |x-o|+O(r^3)
\end{equation}
at all the times in \eqref{e:dslarge}. In fact the two transverse
rows of $D(s,o)$ cost at most $Ce^{-2\rho S/3+aS}$.
At $y$ in \eqref{e:regularity-lift} we have $(XG)e=\cE$ by
\eqref{e:centrediv}. Changing the singular direction at $y$ to
the constant $e$ costs only an exponentially small error by
\eqref{e:expcentre}, \eqref{e:ordered} and the gap at $d_s$.
Up to $x$ the variation of this derivative is bounded by
$|\lambda|e^{o(S)}$ using \eqref{e:ordered} in order two.
Integrate along the flow using $d_s|\lambda|\le 2|x-o|$.
The remaining comparison at $y$ is \eqref{e:expcentre}.
This proves \eqref{e:Gdiff}. When \eqref{e:dslarge} fails,
\eqref{e:nearF} already gives a bound $C r e^{-7\zeta S}$
on the same left hand side.

We next estimate the initial variation at $v$.
There \eqref{e:dslarge} holds by \eqref{e:weakstart}.
The second identity of \eqref{e:centrediv} gives
$|(I-ee^t) X D(v,y)|\le d_v O(\cE)$, now with $e$ chosen at $v$.
This persists to $x$ by the second derivative bound, since
$d_v^{-1}=e^{o(S)}$ and $|\lambda|\le2r/d_v$.
For the longitudinal component use
\[
   |F_x(t,v)e|\le d_t/d_v+e^{-7\zeta S}\le 2e^{-7\zeta S}.
\]
Its derivative before propagation costs only $e^{o(S)}$.
Integrating with the propagator held fixed at $x$ gives
\[
 |F_x(t,v)(D(v,x)-D(v,o))|\le\cE\,|x-o|+O(r^3).
\]
Finally
\[
 \begin{aligned}
 D(t,x)-D(t,o)={}&F_x(t,v)(D(v,x)-D(v,o))\\
 &-\int_v^t F_x(t,s)(G(s,x)-G(s,o))D(s,o)\,\dd s .
 \end{aligned}
\]
We have proved $\|D(t,x)\|\le r\,O(\cE)$ along the entire
stopped path. Taking $\nu$ small enough that $e^{t^\nu}\cE=o(1)$
rules out an exit. This proves Proposition~\ref{p:optball}.
\section{Regularity from one order on selected slices}\label{s:regularity-initial}

We return to \eqref{e:speed} and \eqref{e:osc}, without
\eqref{e:profile}. By Proposition~\ref{p:lapse}, on a slightly
smaller tube
\begin{equation}\label{e:Wosc}
                      \osc W\le C e^{-t^{\delta_1}}
\end{equation}
for some $\delta_1>0$. We use any such $\delta_1$, including
$\delta$ if \eqref{e:osc} already includes $A$.

\begin{theorem}\label{t:recovery}
There is an absolute integer $p_*$ with the following property.
Suppose that for some $0<\nu<\beta$ and a sequence $u\to\infty$,
\begin{equation}\label{e:start}
  \log^+\sup_{\cB_u(o,\exp(u^\nu))}
                         |\cD^{p_*}W(u)|=o(u^{\delta_1}).
\end{equation}
On each inner tube of radius $\exp(-L^{\theta'})$,
$\theta<\theta'<1$, for each fixed $j\ge1$ and $i,l\ge0$,
\begin{equation}\label{e:recovery}
 \begin{aligned}
 |\partial^j(W,H,D)|&\le e^{o_j(T)},&
 |\cD^j W|&=\cE,\\
 |\partial^i\partial_t^lD|&\le e^{-m+o_{i,l}(m)},&
 m&\le-\log\|D(t,x)\|_{\op}\le C' m ,
 \end{aligned}
\end{equation}
where $m=-\log\sup_x\|D(t,x)\|_{\op}$ on that ball.
The constants and rates for a family with common bounds are
uniform if \eqref{e:start} holds uniformly on common slices
and the interior smooth bounds on fixed finite time intervals
are uniform.
\end{theorem}

We give the proof in several steps. First choose coordinates
using only finitely many derivatives on a single slice $u$.
In these coordinates we shall bound high order energies with an
exponential rate independent of the order. In a long epoch close
to a Taub solution, one row of $D$ may be too large to use
this bound directly. We isolate that direction and study two
wave equations, one for the transverse area and one for the
gravitational polarizations. This will suffice to close the
energy estimate and return to the original coordinates.

\subsection{Enlarging a ball in the optical metric}

Let $p$ be large, to be fixed independently of the exponents in
the hypotheses, and take $p_*=p+10$. On a slice in
\eqref{e:start}, use successive unit flow interpolation starting
with $W-W(u,o)$. If the words of length $i$ are bounded by
$C e^{-c_i u^{\delta_1}}$ with $i+1<p_*$, interpolate along the
next flow with highest order $p_*-i$. Its cost is
$e^{o(u^{\delta_1})}$. Thus all words of positive order less
than $p_*$ are exponentially small in $u^{\delta_1}$ on half
the optical ball.

At the centre perform a constant rotation so that the direction
of a largest absolute eigenvalue of $n$ is first. By
\eqref{e:algebra} the only unsuppressed bracket coefficient in
$[D_i,D_j]$ is then the coefficient of $D_1$ in $[D_2,D_3]$
and its negative. It equals a bounded constant on this slice
up to $\cE$, by \eqref{e:Wosc}. Choose
\[
           B=u^{\nu'},\qquad 0<\nu'<\min(\beta,\nu,\delta_1)
\]
with $\nu'$ small enough that all the preceding small errors
can absorb $\exp(100(p+10)B)$. In this and the next sections
$B$ without indices denotes a depth parameter. Form
\[
 (X_1,X_2,X_3)=(e^{2B}D_1,e^B D_2,e^B D_3)(u),\qquad
 \Phi(y)=\exp(y_1 X_1)\exp(y_2 X_2)\exp(y_3 X_3)o .
\]
For $|y|\le4$ the whole construction stays in the half ball.
In the enlarged frame $X_i$ the differential of $\Phi$ has
columns given by the matrix
\[
                  I-\lambda y_2 E_{13}+o(1),
\]
with the error through order $p+2$, where $\lambda$ is the
coefficient just described and $E_{13}$ is the elementary
matrix. Indeed the components of a pushed vector along the $i$-th
flow satisfy the linear equation with matrix
$-([X_i,X_j]^k)_{kj}$. Its only nonzero limiting entries come
from $[X_2,X_3]^1=\lambda+o(1)$. The third column is pushed
through the second flow, and all columns are unchanged to this
accuracy through the first flow. Differentiating the integral
equation in the parameters proves the stated order of the error
by induction. Each further coefficient derivative is a bounded
combination of enlarged frame words up to that order, using the
already bounded columns.

Thus $\Phi$ is a local diffeomorphism. We work on its parameter
domain, without requiring global injectivity. Keep $\Phi$ fixed
in time. Until we return to the labels write $D,\partial,\alpha$
in these new coordinates, and use $D_x$ for the original speed
matrix. At $u$,
\begin{equation}\label{e:initialbounds}
 \begin{gathered}
 \|D\|_{C^{p+2}}\le C_p e^{-B},\qquad \|D^{-1}\|\le C e^{2B},\\
 |\partial^i(W,H,\log\alpha)|\le C_p \qquad(1\le i\le p+1).
 \end{gathered}
\end{equation}
For $H$ use $\cD H=-A$ and for $\log\alpha$ use
\eqref{e:regularity-transport}, first factoring the constant row scales out
of $D$. No small lower bound on the volume density is needed.

Put $S(t)=B+T(t)-T(u)$. Wherever vertical segments remain in the
tube of \eqref{e:Wosc}, we have
\begin{equation}\label{e:regularity-chart}
 \begin{gathered}
 \|D\|\le C\min(e^{-B}, e^{Cu-L(t)}),\qquad
 \|D^{-1}\|\le C e^{2S},\qquad
              \|\wedge^2D\|\le C e^{-2S/3},\\
 \|\dd\Phi\|\le C\min(e^{2B-L(u)},e^{2S-L(t)}).
 \end{gathered}
\end{equation}
Indeed $D(\dd\Phi)^t=D_x$ at every time. At $u$ the inverse of
$\dd\Phi$ costs at most $e^{Cu}$ by \eqref{e:regularity-transport}.
For the subsequent evolution use $0\le G\le2hI$ and the sum
of the two least eigenvalues of $G$, which is at least
$2h/3-O(\cE)$ by \eqref{e:algebra}. Use also $H=T+\cE$.
In particular $S\le Ct$ and both $S$ and
$\max(B,L(t)-Cu)$ dominate a fixed positive power of $t$,
uniformly for $t\ge u$. For $t^\beta\le 2Cu$ use $B=u^{\nu'}$,
and for larger $t$ use \eqref{e:Tlower}, increasing $C$ if
needed.

\subsection{Transported balls}

When $T(u)$ is much larger than $L(u)$, a fixed coordinate
ball in the new chart need not stay in the tube. We describe a
moving region which both fits and allows estimates with no
incoming flux. Choose
\[
                 \theta<\theta_1<\theta_2<\theta' .
\]
Let $V(t)$ be the closure of the set of points obtained at $t$
by starting at any $v\ge t$ in $|y|\le e^{-L(v)^{\theta_1}}$
and following $\dot y=D^t a$, $|a|\le2$, back to $t$. Put
\begin{equation}\label{e:regions}
             U_t=V(t)+\overline B(0,b(t)),\qquad
             b(t)=e^{-S(t)^{\theta_2}} .
\end{equation}
Here the second summand is a Euclidean ball.
Both sets decrease with $t$ since the curves may stand still.
The total coordinate displacement from $t$ onwards is at most
$e^{-B/2}$ in $y$ by \eqref{e:regularity-chart}, splitting the time
integral at $(2Cu)^{1/\beta}$. In $x$ it is at most
$e^{-L(t)/2}$ by \eqref{e:speed}. At the starting point at $v$
the image distance from $o$ is at most $Ce^{-L(v)^{\theta_1}}$
by the first bound for $\dd\Phi$. This leaves strict room for
the curves. In adding the ball of radius $b$, if $2S<L/2$ use
the second bound for $\dd\Phi$. Otherwise
$b\ll e^{-L^{\theta_1}}$ and use the first. Each argument holds
up to a first exit, so the regions lie in $|y|<2$ and their
images in the tube of \eqref{e:Wosc}. For fixed $u$, their images
eventually contain the ball in Theorem~\ref{t:recovery} by the
local inverse at zero.

The sets $V(t)$ are locally Lipschitz in Hausdorff distance.
Over a short time interval the loss is bounded by the light
travel distance times two and the change in the starting
radius. We will use
\begin{equation}\label{e:slope}
                          |\partial D|\le t^{-6}
\end{equation}
as a bootstrap bound on $U_t$. Where
$d(t,y)=\dist(y,V(t))$ is differentiable and $b/2<d<b$,
let $v$ be a nearest point and $\xi=(y-v)/d$. Moving $v$
backwards at any allowed speed gives
\[
 d_t\ge 2|D(t,v)\xi|,\qquad
           |D(t,y)\xi|\le |D(t,v)\xi|+C t^{-6} b .
\]
Since $-b'/b=\theta_2 S^{\theta_2-1}T'\gg t^{-6}$,
a decreasing cutoff in $d/b$ close to one has nonpositive
boundary flux. By taking a limit we may integrate on $U_t$.
Also individual curves of speed $\dot y=D^t a$, $|a|\le1$,
can be followed backwards inside $U_t$ by comparing to the
same control from a nearest point in $V(t)$. The boundaries
have measure zero, since every point is in a closed interior
ball of radius $b$ and boundary points cannot be density points
of the boundary. Thus the corresponding volume integrals are
continuous in time.

\subsection{Interpolation and a high order bound}

Write $Z_p(F)$ for the $L^2(\dd y)$ norm on $U_t$ of the array
of all order $p$ coordinate derivatives, with the symmetric
inner product for $W$. We will use
\begin{equation}\label{e:coordGN}
 \|\partial^i F\|_{2p/i}
 \le C_p\|F\|_\infty^{1-i/p}
          \big(Z_p(F)+b^{-p}\|F\|_2\big)^{i/p},\quad 0<i<p .
\end{equation}
One may first subtract a spatial constant. To check uniformity
in the shape of $U_t$, each point belongs to a closed ball of
radius $b$ in $U_t$. For $r\le b$ take inside this ball a ball
of radius $r/4$ at distance at most $r$ from the point. Average
Taylor's formula from the point to this small ball. On rescaling,
the coefficients of the polynomial are bounded by its absolute
mean with a uniform constant. The integral remainder along the
segments is bounded using the maximal function on the concentric
dilates about the point. This gives the pointwise bound
\[
 C_p\left(r^{-i}\min(\|F\|_\infty,\mathcal M |F|)
                 +r^{p-i}\mathcal M|\partial^p F|\right)
\]
using Euclidean maximal functions after extension of the
absolute values by zero. Optimizing for $r\le b$ and using the
$L^2$ maximal inequality gives \eqref{e:coordGN}.
The same interior balls give the ordinary pointwise Sobolev
interpolation estimates, with losses $b^{-C_p}=e^{o_p(S)}$.

Take an absolute $C_*>100$ larger than the norm of the linearized
reaction divided by $h$ in \eqref{e:algebra}, with a margin of
at least $100$. On an interval starting at $u$ assume
\eqref{e:slope} and
\begin{equation}\label{e:regularity-high}
              Z_p(W)\le\Lambda(t)=e^{C_* S(t)} .
\end{equation}
Both hold strictly at $u$. For a fixed low order limit $J=80$
and any fixed $\eta>0$, however small, choosing $p$ sufficiently
large gives
\begin{equation}\label{e:low}
                |\partial^i(W,D,H)|\le e^{\eta S}
                       \qquad(1\le i\le J).
\end{equation}
For $W$ the interpolation cost is at most
$C_p\Lambda^{i/(p-3/2)}+e^{o_p(S)}$. Make the exponent small
compared to $\eta/J$. For $H,D$ integrate their equations, using
contraction at top order and induction for the lower products.
The time length costs only $e^{o(S)}$.

One further estimate will be used repeatedly. If $F'=-G F$,
then on $[s,t]$ within this interval
\begin{equation}\label{e:matrixenergy}
 Z_p(F)(t)\le C_p Z_p(F)(s)+C_p\int_s^t
                \|F\|_\infty(\Lambda+b^{-p})\,\dd v .
\end{equation}
Indeed the top order term has the favourable sign, and by
\eqref{e:coordGN} the intermediate products cost at most
\[
 C_p\big(\osc W\, Z_p(F)+\|F\|_\infty(\Lambda+b^{-p})\big).
\]
Here use $G$ minus its central value and the weighted arithmetic
and geometric mean inequality. Apply Gronwall with
\eqref{e:Wosc}. The same argument applies on the fixed terminal
region with $b=b(t)$. In particular $Z_p(D)\le C_p(1+t)\Lambda$.

In what follows all small constants in the geometric estimates
will be chosen independently of $p$ and of the time powers.
The number $u$ is increased only after $p$ and the exponents
involved in \eqref{e:regularity-chart} have been fixed.
\contentspart{From one regular slice to the sequence of transitions}
\section{The slow contraction rate}\label{s:regularity-axis}

We work under \eqref{e:slope} and \eqref{e:regularity-high}. For this and
the next two sections $d=\|D(t,y)\|_{\op}$ and
$m(t)=-\log\max_{U_t}d$. In particular $m$ is continuous and
nondecreasing. By \eqref{e:regularity-chart},
\begin{equation}\label{e:m}
        \max(B-C,L(t)-Cu)\le m(t)\le 2S+C,\qquad
                         \log t=o(m).
\end{equation}
Here $E$ is $O(e^{-cS})$ for a fixed $c>0$ which may decrease.
In particular $E$ is $\cE$ by \eqref{e:regularity-chart}.

\subsection{Small mixed shear}

Where $d\ge e^{-10\kappa S}$, with $\kappa$ small, let $e$ be
a unit top left singular vector, chosen with a local sign. Set
\[
          P=I-ee^t,\qquad X=e^t D,\qquad g=e^t G e .
\]
Here $X$ denotes both the row and the corresponding vector field.
We will rotate the Fermi frame to a frame whose first vector is
in direction $e$. We use the actual bracket of the rotated
frame, so that it includes derivatives of the rotation.

\begin{lemma}\label{l:shear}
There is an absolute $\kappa>0$ such that for sufficiently small
$\eta$ in \eqref{e:low}, on $d\ge e^{-\kappa S}$ we have
\begin{equation}\label{e:long}
           PD,\quad Pk e,\quad e',\quad n(e,e)=O(E),
                  \qquad -(\log d)'=g .
\end{equation}
In a smooth orthonormal completion depending on $e$, the rotated
brackets are $O(E)$ except for $c^*_{1AB}$ and their negatives,
$A,B\in\{2,3\}$. The transverse $A_A^*$ are $O(E)$.
All exponential estimates hold also through ten spatial
derivatives. Furthermore
\begin{equation}\label{e:gbar}
       ne=\cE,\qquad \bar g=e^t\bar G e,\qquad
                       g-\bar g=\cE,\qquad \bar g'=\cE .
\end{equation}
\end{lemma}

\begin{proof}
On the larger region, $\|PD\|\le Ce^{-2S/3}/d$.
The spectral projection formula gives
\[
     e'=-PG e+O(E),\qquad -(\log d)'=g .
\]
Indeed $(DD^t)'=-GDD^t-DD^tG$. In each complementary
eigendirection the correction in the first formula has a
factor bounded by a constant times the square of the ratio of
the second singular value to the first.
The derivatives through order $J$ of the projection and its
first time derivative cost at most $e^{C_J(\kappa+\eta)S}$ by
\eqref{e:low}. We can interpolate on balls of radius comparable
to $e^{-20\kappa S}$ on the inner region $d\ge e^{-5\kappa S}$.
Indeed the bound for $\partial D$ leaves the required margin
in $d$, and \eqref{e:regions} supplies an interior ball even
at the boundary. Thus $PD$ and the error in $e'$ remain $E$
through order $20$, by interpolating with order $40$.
Here and below these exponents have a common positive lower
bound for all sufficiently small $\kappa$ and $\eta\ll\kappa$.

In the rotated frame, the two transverse rows $Y_A$ and their
derivatives are $E$. In the coordinate brackets
$[X,Y_A],[Y_A,Y_B]$ take components along $X$.
Since the transverse rows are perpendicular to $X$ in
coordinates, division by $d$ gives
$c^*_{1A1},c^*_{AB1}=O(E)$, using also
$A_A^*=-Y_A H=O(E)$. The divergences $\Div_\alpha Y_A$ give
$c^*_{ABC}=O(E)$. The coefficients $c^*_{1AB}$ and their
derivatives cost at most $e^{C_J(\kappa+\eta)S}$ before any
further estimates. In \eqref{e:regularity-R} the remaining terms in
the mixed Ricci and Hessian entries vanish. Indeed retaining
only derivatives along $X$, $c^*_{1AB}$ and $A^*_1$ is
invariant under simultaneous change of sign of the two
transverse vectors. This proves $Pk'e=O(E)$.
The first component of the bracket of the transverse rows in
the original frame at this point differs from $c^*_{231}$ by
transverse derivatives of the basis, which are $E$. Thus
$n(e,e)=O(E)$.

If $d\ge e^{-2\kappa S}$ we may go back vertically to $S/2$
by \eqref{e:m}, staying in the preceding region. On this
interval $\int g\le 2\kappa S+O(1)$.
For $w=Pk e$ the same calculation as after
\eqref{e:mixcentre} gives
\[
           |w|'\le(-h/2+2g+O(\cE))|w|+O(E).
\]
The homogeneous gain is at most $e^{4\kappa S+O(1)}$ on every
subinterval and at most $e^{-S/4+4\kappa S+O(1)}$ on the
whole interval. This gives the remaining zeroth order
estimates, and another interpolation gives the stated ten
orders on the inner region. Only two derivatives on a rotated
row were used for the mixed curvature calculation. The order
$J=80$ in \eqref{e:low} leaves room for all these interpolations.
Finally the second minors of $n$ give $ne=\cE$, and
\eqref{e:averaged} proves \eqref{e:gbar}.
\end{proof}

\subsection{One direction on the entire section}

Fix a terminal time $t_f$ and write $S_f=S(t_f)$.
In this part of the proof $t_V$ denotes the time with $S=V$.
Let $R$ be the last depth up to $S_f$ at which
$m\ge\sigma S$, for a fixed small absolute $\sigma>0$. There
is such a depth by \eqref{e:m}, and $m(t_f)\ge\sigma R$.
Here $R$ measures depth, not a coordinate radius. We take $K$
large in terms of $\kappa$ and then $\sigma$ sufficiently small.
If $S_f\le10KR$, \eqref{e:low} with
$10K\eta\ll\sigma$ already gives
\begin{equation}\label{e:goalfirst}
                  |\partial D|+|\cD W|=\cE \quad\text{at }t_f .
\end{equation}
For $\partial D$ interpolate between orders zero and two on
the interior balls of \eqref{e:regions}.

\begin{lemma}\label{l:interval}
If $S_f>10KR$, there are a constant unit vector $f_*$ and
a number $q>0$, independent of space and time on this interval,
such that
\begin{equation}\label{e:q}
 \begin{gathered}
 |G f_*-q f_*|=\cE,\qquad q\ge t_R^{-b_0}/2,\qquad
        q(t_V-t_R)\le C\sigma V+o(1)\quad (R\le V\le S_f),\\
 d\ge e^{-\kappa S}\quad(KR/2\le S\le S_f),\qquad
        |e-f_*|+|g-q|=\cE\quad(KR\le S\le S_f).
 \end{gathered}
\end{equation}
In the last interval the sign of $e$ is taken accordingly.
Putting $t_1=t_{KR}$, $\tau=t-t_1$, $L_*=R+q\tau$, we have
\begin{equation}\label{e:qest}
 \begin{gathered}
 c e^{-2KR-q\tau}\le d\le C e^{-\sigma R-q\tau},\qquad
             m\asymp L_*,\\
        |\partial^i e|\le e^{C_J\eta K R}\qquad(1\le i\le8).
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
At each $V>R$ take a point of maximum $d$ on $U_{t_V}$.
Back to $V/2$ it has $d\ge e^{-2\sigma S}$. Here $V/2>B$,
since $m(t_V)\ge B-C$ and $m(t_V)<\sigma V$.
Set $f_V=e(t_V)$, $q_V=g(t_V)$ at that point. By
\eqref{e:long}, \eqref{e:gbar} and \eqref{e:Wosc},
\[
 |G f_V-q_V f_V|=\cE\quad(V/2\le S\le V),\qquad
 q_V(t_V-t_{V/2})\le\sigma V+o(1)
\]
on the whole moving region. For the second inequality use
the integral of $g$ on the selected vertical segment.
The transferred errors are uniform since
$c(u+V)\le t_V\le C(u+V)^{1/\beta}$.

Starting at $S_f$ multiply the endpoints successively
by $2/3$ until $R<V\le3R/2$. Consecutive intervals overlap in
depth $V/6$, where $V$ is the larger endpoint. At some time
in the overlap both rates are at most $20\sigma h(t,o)$ by
the integral inequalities. The directions must then agree up
to sign and $\cE$, and the rates agree up to $\cE$. Indeed
there is room for only one such eigenvalue of $G$ by
\eqref{e:transgap}, with gap at least $h/2$.
Take $f_*=f_{S_f}$ and $q=q_{S_f}$.
The errors sum from larger to smaller endpoints to $\cE$ at
the current time. This follows by geometric summation in $V$
above $u$, with at most $O(\log u)$ further terms below it.
Adding the time inequalities gives the first line of
\eqref{e:q}, using \eqref{e:algebra} at $R$ for the lower
bound for $q$.

Choose $0<\delta'\ll\kappa$ with $\sigma\ll\delta'$. Until
$S_0=(1-\delta')S_f$, the last half interval shows
$q\le C\sigma h/\delta'$ by near monotonicity of $\bar h$.
Thus $G\ge(q-O(\cE))I$ and the slow eigenvalue is simple with
gap at least $h/2$. The propagator of $qI-G$ has bounded norm.
Apply it from $t_R$ to $f_*$, whose residual is $\cE$ by the
first line of \eqref{e:q}. The result differs from $f_*$ by
$o(1)$. By \eqref{e:regularity-chart} this gives
$d\ge c e^{-2R-q(t-t_R)}$ to $S_0$ at every point.
The remaining loss is at most $e^{3\delta'S_f}$
using $G\le2hI$. Taking $K$ large, $\delta'$ small and
$\sigma$ small proves the lower bound for $d$ in \eqref{e:q}.

For $KR\le S\le S_0$ the line of $e$ agrees with the slow
eigenline up to $E$. On the preceding half interval in depth,
\eqref{e:long} and the gap force it to be either close to this
line or almost perpendicular to it throughout. In the second
case $g\ge h/3$ there, contradicting $\int g\le\kappa S+O(1)$.
This gives the comparison with $f_*,q$ to $S_0$.
On the remaining part integrate $e'$ and $\bar g'$ using
\eqref{e:long} and \eqref{e:gbar}. All times here are bounded
by a fixed power of $t_{S_0}$. Integration of $-(\log d)'=g$
now gives the first line of \eqref{e:qest}.

At depth $KR$ the derivatives of the simple eigenline of $G$
cost at most $e^{C_J\eta KR}$ by \eqref{e:low} and the gap.
To differentiate the comparison with $e$, project
$(G-gI)e=O(E)$ to the fast complement and invert there.
Differentiated inverses cost at most
$e^{C_J(\kappa+\eta)S}$ by the projection formula for $e$,
absorbed by the exponential error as in Lemma~\ref{l:shear}.
This gives the same derivative bounds for $e$ at $KR$.
Afterwards integrate the derivatives of $e'$ in
\eqref{e:long}.
\end{proof}
\section{Area and polarization waves}\label{s:regularity-waves}

We continue on $KR\le S\le S_f$ in Lemma~\ref{l:interval}.
Choose the orthonormal completion of $e$ smoothly near $f_*$.
The transverse vectors can be chosen on one patch, with all the
bounds uniform in $f_*$. In this frame put
\[
 \begin{gathered}
   r=\Div_\alpha X,\qquad a=A_1^*,\qquad d_0=k^*_{11},\qquad
   J_0=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\\
   k^*_\perp=U-\tfrac12 gI,\qquad
       (c^*_{1AB})=P+\omega J_0-\tfrac12 r I .
 \end{gathered}
\]
In this section $P,U$ are symmetric trace free two by two
matrices. The trace identities are exact since
$g=-\tr k^*_\perp$ and $r=\sum_i c^*_{i1i}$.
Also $r=\cE$, since $r=e^i b_i+D_i e^i$ and
$D_i e^i=e^t Xe+O(E)=O(E)$.

\subsection{The equations along the long row}

Up to $E$ in each equation we have
\begin{align}
 X'&=-gX,\qquad
     g'=-Xr-r^2,\qquad r'=-Xg-gr, \label{e:area}\\
 U'&=-XP-rP+2\omega J_0 P,\qquad
 P'=-XU-gP+2\omega J_0 U, \label{e:polar}\\
 \omega'&=-g\omega+\tfrac12\tr(J_0^t[P,U]), \label{e:rot}\\
 d_0'&=Xa+Xr-ar+|P|^2+r^2/2,\qquad
                   a'=Xd_0-Xg-ga . \label{e:longscalar}
\end{align}
The errors retain this bound through four spatial derivatives.
For clarity, the rotation in time costs $O(E)$ in the
evolution of $k,A$ and its first spatial derivatives cost $O(E)$
in that of the bracket. Dropping transverse differentiations
and the small coefficients in Lemma~\ref{l:shear} leaves the
connection entries
\[
 \Gamma_{1AB}^*=\omega (J_0)_{AB},\qquad
 \Gamma_{A1B}^*=-P_{AB}+\tfrac12 r\delta_{AB},
\]
and their negatives on exchanging the last two indices. Inserting
these in \eqref{e:regularity-R} gives the transverse trace
$-Xr-r^2+ar$ of the scaled Ricci tensor and $ar$ of the scaled
lapse Hessian. The trace free transverse equation is the first
one of \eqref{e:polar}, and the $11$ entry gives $d_0'$.
For $C=(c^*_{1AB})$ the bracket equation gives
\[
                   C'=-gC+[C,U]-X k^*_\perp+O(E).
\]
Its three parts give the remaining bracket equations. Finally
$h=g-d_0$. This derives \eqref{e:area}--\eqref{e:longscalar}
without differentiating an approximate constraint.

\subsection{Derivatives of the transverse area}

Take $0<\rho<\sigma/20$ and define
\[
       A_0=\rho R+q\tau/2,\qquad Y=e^{A_0}X,\qquad
       L_*=R+q\tau .
\]
By \eqref{e:q} and \eqref{e:qest}, $|Y|\le C e^{-A_0}$.
After decreasing $\sigma$ as necessary, the errors in
\eqref{e:area} still have exponential room after multiplication
by $e^{A_0}$. We shall use, for any prescribed small
$\lambda>0$ with $\lambda\ll\rho$,
\begin{equation}\label{e:areaC1}
                    |\partial(g,r,Y)|\le e^{\lambda L_*},
\end{equation}
taking $\eta$ sufficiently small after $\lambda$.
At $t_1$ the estimate holds with $\lambda/4$ in place of
$\lambda$ by \eqref{e:low}, \eqref{e:qest} and interpolation of
$X$ between orders zero and two. In the last interpolation
$|X|\le Ce^{-\sigma R}$ and the inverse radius of the interior
balls is $e^{o(R)}$.

For a coordinate derivative put
$V_\pm=\partial_i(g\pm r)$ and $Z=\partial_i Y$. Then
\begin{equation}\label{e:areaC}
 \begin{aligned}
 (\partial_t\pm X)V_\pm
  &=-\tfrac g2(V_\pm-V_\mp)-2r\partial_i r
       \mp r\partial_i g\mp e^{-A_0}Z\cdot\partial(g\pm r)+O(E),\\
 Z'&=-(g-q/2)Z-Y\partial_i g+O(E).
 \end{aligned}
\end{equation}
The first term has the favourable sign at the largest absolute
component, and $g-q/2\ge0$ by \eqref{e:q}. Temporarily bound the
first derivatives by $e^{A_0/2}$. All other coefficients are
bounded by $C(|r|+e^{-A_0/2})$, with uniformly integrable tails
by \eqref{e:m} and \eqref{e:qest}. Scalar comparison along the
two characteristic families and the verticals gives
\eqref{e:areaC1}, improving the temporary bound. The backwards
curves used here stay in $U_t$ by Section~\ref{s:regularity-initial}.

Together with $D=eX+O(E)$ and \eqref{e:qest}, this proves
$|\partial D|=\cE$. It also gives $\cE$ bounds for
$Xg,Xr,X^2 e,Xe$. For $X^2e$ use \eqref{e:qest} through
order two. Below we use the same area estimate at higher orders
once \eqref{e:low} is available for arbitrary fixed $J$ with
arbitrarily small $\eta$. In that case
\begin{equation}\label{e:areahigher}
        |\partial^i(g,r,Y)|\le e^{o_i(L_*)}\quad(i\ge1)
\end{equation}
as $R\to\infty$ on the long intervals. Indeed repeat
\eqref{e:areaC} at the top order. The coefficients other than
the signed terms still have integrable bounds, by the first
derivative estimate. Products of lower derivatives cost
$e^{o_i(L_*)}$ by induction, and the integration length has
logarithm $o(L_*)$. At $t_1$ use interpolation for $X$ with
twice the desired order. The errors $E$ in the equations are
available to the required order by taking $J$ large and
$\kappa$ small in Lemma~\ref{l:shear}.

\subsection{Two polarizations and a rotation}

There is no need to compare $\int|\omega|$ with the possibly
very slow contraction $\int g$. For $\epsilon=\pm1$ write
$U_\epsilon=U-\epsilon P$ and $U_0=\omega$.
Equations \eqref{e:polar} and \eqref{e:rot} give
\begin{equation}\label{e:equal}
 (\partial_t-\epsilon X)U_\epsilon
   =-\tfrac12(g-\epsilon r)(U_\epsilon-U_{-\epsilon})
               -2\epsilon\omega J_0 U_\epsilon+O(E).
\end{equation}
The last displayed coupling with the same speed is skew for the
Frobenius norm. The dependence of the rotation equation on
$U_\pm$ will be handled by a change involving one fewer derivative.

We prove $X^j(U,P,\omega)=\cE$, first for $j=1$ under
\eqref{e:low}. The identical argument applies to each higher $j$
in the setting of \eqref{e:areahigher}. In the latter case all
positive $X$ derivatives of $e,g,r$ used below are $\cE$ by
\eqref{e:areahigher}, \eqref{e:qest} and the higher order form of
the bound on $e$. The rotated variables have bounded values,
since the extra bracket from the rotation uses $Xe$ and
transverse derivatives of $e$. Their differences from spatial
constants are $\cE$. For these constants take the entries of
$\bar W(t)$ in the fixed basis at $f_*$ and use \eqref{e:q}.
They have bounded time derivatives by the averaged equation.

Set $Z_\epsilon=X^j U_\epsilon$ for $\epsilon=0,\pm1$.
Using $[\partial_t,X]=-gX+O(E)\cdot\partial$, the diagonal
terms in the equations for $Z_\pm$ are
\[
 -\big(jg+(g-\epsilon r)/2\big) Z_\epsilon
          -2\epsilon\omega J_0 Z_\epsilon .
\]
For $Z_0$ the diagonal term is $-(j+1)gZ_0$.
All remaining top order terms couple distinct speeds, and
we may replace their coefficients by spatial constants
$L_{\epsilon\mu}(t)$ as just described, at cost
$O(\cE)(1+\sum|Z_\epsilon|)$. Indeed \eqref{e:equal} gives
the opposite wave and the differentiated factor $\omega$,
and \eqref{e:rot} gives the two waves in the rotation equation.
Products of lower positive derivatives are $\cE$ by induction.

For $j=1$ put $V_\mu=U_\mu$ minus its indicated spatial
constant. For $j>1$ put $V_\mu=X^{j-1}U_\mu$.
In both cases $V_\mu=\cE$ and
\[
    (\partial_t-\epsilon X)V_\mu
                  =(\mu-\epsilon)Z_\mu+O(\cE).
\]
At order one this uses the averaged evolution of $\bar W$.
In the fixed basis the discarded mixed components are $\cE$,
so its algebraic equations are precisely the reaction terms
of \eqref{e:polar}--\eqref{e:rot} up to $\cE$.
Now set
\[
       \widetilde Z_\epsilon=Z_\epsilon-
               \sum_{\mu\ne\epsilon}
                      \frac{L_{\epsilon\mu} V_\mu}{\mu-\epsilon}.
\]
The off-diagonal terms cancel. For the norm along each
characteristic we obtain
\begin{equation}\label{e:scalarbound}
 (\partial_t-\epsilon X)|\widetilde Z_\epsilon|
       \le -jg|\widetilde Z_\epsilon|+
               C\cE\big(1+\max_\mu|\widetilde Z_\mu|\big),
\end{equation}
with the upper derivative at a zero.

The initial values at $t_1$ are $\cE$, by the factor
$|X|\le C e^{-\sigma R}$ in each differentiated term and
\eqref{e:low}, \eqref{e:qest}. Dropping the damping first
gives a uniform bound by integration of the error tail.
To see decay in the current time $t$, if
$t\le t_1^{2b_0+10}$ the same tail and the initial bound
already suffice. Otherwise on $[t/2,t]$ the damping has
integral at least $c\sqrt t$ by \eqref{e:q}. This proves the
assertion at order $j$.

Finally apply $X^j$ to \eqref{e:longscalar}. The derivatives
of $Xr,Xg$ now needed are $\cE$ by the area estimates. For
$j=1$ this uses \eqref{e:areaC} also in order two, giving
$|\partial^2(g,r,Y)|\le e^{3\lambda L_*}$ by integration of
the lower products. The two combinations $X^j(d_0\pm a)$
have common damping $jg$, with the additional terms
$\mp g X^j a$ from the equation for $a$. These terms have
nonpositive contribution at the larger absolute value of the
two combinations. All other sources are $\cE$. The comparison
just used for \eqref{e:scalarbound} applies again.

Returning to the Fermi components adds positive derivatives of
the rotation, all $\cE$. This includes the derivative of the
bracket correction, which uses one extra derivative of $e$.
Transverse rows times coordinate derivatives are $E$.
Consequently we have proved \eqref{e:goalfirst}, strictly
improving \eqref{e:slope}. In the higher order setting we
obtain $\cD^j W=\cE$ for every fixed $j$. To see this directly,
write the operators as $D_i=e_i^{\rm comp} X+(PD)_i$ where
$e_i^{\rm comp}$ is the $i$-th component of the unit vector
$e$. Terms with a transverse row or its derivatives are $E$
and the other terms use the estimates for the powers of $X$.
\section{The highest coordinate derivatives}\label{s:commutation}

We close \eqref{e:regularity-high}. The difficulty is a derivative on
the direction of the long row. A high order derivative of $D$
multiplying an ordinary coordinate gradient of $W$ would be too
expensive in a long interval of slow contraction. We will factor
the row so that its most recent high order variation multiplies
a derivative of $W$ already estimated in Section~\ref{s:regularity-waves}.

\subsection{Separating the earlier direction}

At any terminal time $t_f$ of the estimates, let
$S_f=S(t_f)$, $m_f=m(t_f)$. We claim
\begin{equation}\label{e:topcomm}
                \|[\partial^p,D]W\|_2\le \cE\,\Lambda(t_f).
\end{equation}
Here $D$ acts as an array of vector fields. The argument also
works with $\Lambda=K_p e^{C_*S}$ for a constant $K_p\ge1$
and initial bounds $Z_p(D)(u)+Z_p(W)(u)\le\Lambda(u)$.
In this case we assume the low order estimates already proved
with constants independent of $K_p$.

If $m_f\ge 2\eta S_f$, consider the interval starting at
$S=\max(B,(1-\eta/8)S_f)$ and restrict to the fixed terminal
region. There $\|D\|_\infty\le C e^{-7\eta S_f/4}$ by
$G\le2hI$. Equation \eqref{e:matrixenergy} gives
\[
           Z_p(D)(t_f)\le e^{-3\eta S_f/2}\Lambda(t_f).
\]
The initial term either uses the depth difference and
$C_*>100$, or uses \eqref{e:initialbounds} when the interval
begins at $u$. In the version with $K_p$ the former alternative
suffices at all sufficiently large times. By \eqref{e:coordGN}
applied to $\partial D,\partial W$ at order $p-1$,
\[
 \|[\partial^p,D]W\|_2\le
 C_p\big(\|\partial D\|_\infty Z_p(W)
        +\|\partial W\|_\infty Z_p(D)\big)+e^{2\eta S_f+o_p(S_f)} .
\]
This proves \eqref{e:topcomm} by \eqref{e:goalfirst}.

Now let $m_f<2\eta S_f$. Since $m_f\ge\sigma R$, for sufficiently
small $\eta$ we are in Lemma~\ref{l:interval}, with
$KR<S_f/10$. At $s_0=t_{S_f/2}$ choose the simple slow
eigenvector $f_0(y)$ of $G(s_0,y)$ pointing towards $f_*$.
Write $F(t,s_0)$ for the propagator of $-G$ at the same $y$.
On $[s_0,t_f]$ factor exactly
\begin{equation}\label{e:factor}
 \begin{aligned}
 D&=B_1 V+\mathcal R ,\\
 V&= e^{-q(t-s_0)} f_0^t D(s_0),\qquad
 B_1=e^{q(t-s_0)}F(t,s_0)f_0,\\
 \mathcal R&=F(t,s_0)(I-f_0 f_0^t)D(s_0).
 \end{aligned}
\end{equation}
The row $V$ carries the earlier spatial dependence. The column
$B_1$ carries the full subsequent time dependence of this
component. At $t_f$, with $L_*=R+q(t_f-t_1)$,
\begin{equation}\label{e:factorbounds}
 \begin{aligned}
 \|V\|_\infty&\le C e^{-\sigma R-q(t_f-t_1)},&
 \|\partial V\|_\infty&=\cE,&
 Z_p(V)&\le t_f^{C_p}\Lambda(s_0),\\
 \tfrac12\le |B_1|&\le 2,&
 \|\partial B_1\|_\infty&\le e^{3\lambda L_*},&
 Z_p(B_1)&\le t_f^{C_p}\Lambda(t_f),\\
 \|\mathcal R\|_{C^1}&\le e^{-4\eta S_f},&&&
 Z_p(\mathcal R)&\le e^{-4\eta S_f}\Lambda(t_f).
 \end{aligned}
\end{equation}

For the first row use \eqref{e:qest} and \eqref{e:areaC1}.
At $s_0$, $f_0-e=O(E)$ through first order.
The $p$-th derivatives of the map taking a matrix to its
oriented simple eigenline are bounded by a power of the inverse
gap. Thus the bound for $Z_p(V)$ follows by the chain rule
and \eqref{e:coordGN} at $s_0$ on its own region. Indeed the
exponents of the high norms in each product add to one.
The same estimate applies to $\mathcal R(s_0)$, which also
has $C^1$ norm at most $C e^{-c S_f/2}$ by \eqref{e:long}.
The propagator is contractive and its first derivative costs
at most $C t_f e^{\eta S_f}$ by variation of constants.
Use \eqref{e:matrixenergy} with the small zeroth order bound
to get the last line of \eqref{e:factorbounds}, taking
$\eta\ll c$.

To prove the middle line compare $B_1$ with
\[
             \widehat B=e(t)
                  \exp\left(-\int_{s_0}^t(g-q)\,\dd v\right).
\]
This column is within $\cE$ of $f_*$ by \eqref{e:q}, and its
first derivatives are bounded by $e^{2\lambda L_*}$ by
\eqref{e:areaC1} and \eqref{e:qest}. The residual in
$B_1'=(qI-G)B_1$ is
$(e'+PG e)\exp(-\int_{s_0}^t(g-q))$ with $C^1$ norm at most
$Ce^{-c S_f/2}$. The same bound holds for the initial difference.
Since $q(t_f-s_0)\le m_f+o(1)$ by the last maximum point in
Lemma~\ref{l:interval}, the propagator and its first derivative
cost at most $e^{4\eta S_f}$ throughout. This proves the low
order estimates for $B_1$ and $\osc B_1=\cE$.

At order $p$ the equation for $B_1$ gives on the terminal region
\[
 Z_p(B_1)'\le(q+\cE) Z_p(B_1)+
                       C_p(\Lambda+ e^{o_p(S_f)}).
\]
Use \eqref{e:coordGN} after subtracting spatial constants from
$G,B_1$ for the intermediate products. In this entire interval
$S\ge S_f/2$, and $q\le 2T'+O(\cE)$ by \eqref{e:q}.
Divide by $\Lambda$ and integrate. The bound for $f_0$ just
used at $s_0$ gives the desired initial estimate, completing
\eqref{e:factorbounds}.

\subsection{Closing the energy}

The remainder $\mathcal R$ in \eqref{e:factor} is handled as
in the case $m_f\ge2\eta S_f$. Put $Z=V\cdot\partial W$.
Then
\[
 [\partial^p,B_1 V\cdot\partial]W
   =[\partial^p,B_1]Z+B_1[\partial^p,V\cdot\partial]W .
\]
The second term satisfies \eqref{e:topcomm} since
$\Lambda(s_0)/\Lambda(t_f)=e^{-C_*S_f/2}$. For the first,
$\|Z\|_\infty=\cE$ by \eqref{e:goalfirst}, the lower bound
on $|B_1|$ and the small remainder. Use \eqref{e:coordGN}
twice, first at order $p$, then at order $p-1$, to obtain
\[
 \begin{aligned}
 \|\partial^{p-1}Z\|_2
    &\le C_p\big(\|V\|_\infty Z_p(W)
            +\|W\|_\infty Z_p(V)+e^{o_p(S_f)}\big),\\
 \|[\partial^p,B_1]Z\|_2
    &\le C_p\big(\|\partial B_1\|_\infty\|\partial^{p-1}Z\|_2+
                     \|Z\|_\infty Z_p(B_1)\big)
                       +e^{3\lambda L_*+o_p(S_f)} .
 \end{aligned}
\]
Here $\|\partial B_1\|_\infty\|V\|_\infty=\cE$ since
$3\lambda\ll\sigma$, and $L_*=O(S_f)$. This proves
\eqref{e:topcomm}.

The symmetric energy of $\partial^p W$ now gives
\begin{equation}\label{e:topenergy}
            Z_p(W)'\le(C_0 T'+\cE)Z_p(W)+\cE\,\Lambda
                              \qquad(C_0<C_*) .
\end{equation}
The principal divergence uses only \eqref{e:goalfirst}, and
intermediate reaction products use \eqref{e:coordGN} on
$W-W(t,0)$. At the two ends of the Leibniz expansion the
reaction costs an absolute constant times $h$.
The flux has the sign established for \eqref{e:regions}.
The inequality is understood in integrated form on the moving
regions.

All choices for the low order estimates were absolute. In
order, take $C_*$, $\kappa$, $K$, $\delta'$, $\sigma$, $\rho$,
$\lambda$, then $\eta$ sufficiently small, and finally $p$ so
large that \eqref{e:low} follows. Powers of time affect only
the threshold for $u$. For this $p$ divide
\eqref{e:topenergy} by $\Lambda$. The uniformly integrable error
tails and the initial margin in \eqref{e:initialbounds} give
$Z_p(W)\le\Lambda/2$ by taking $u$ sufficiently late. Together
with \eqref{e:goalfirst} this closes both bootstrap bounds by
continuity on any finite interval.

\begin{proof}[Completion of the proof of Theorem~\ref{t:recovery}]
Keep this one chart. For any fixed larger order $p'$ use
$K_{p'} e^{C_* S}$ in place of $\Lambda$ in the high order
calculation. All the low order estimates are already available.
The constants multiplying the integrable errors in
\eqref{e:topenergy} are independent of $K_{p'}$, by the linear
dependence of the product estimates on the high bounds. First
choose a time after which their tail integral is sufficiently
small, then choose $K_{p'}$ so the bounds hold with a factor
four to spare up to that time, including the initial $D$ norm.
The same division by $\Lambda$ proves the bound in order $p'$.
Interpolation with arbitrarily high $p'$ therefore gives
$|\partial^j(W,H,D)|\le e^{o_j(S)}$ on $U_t$ by the argument
for \eqref{e:low}.

For clarity, we verify the remaining estimates on arbitrary
sequences of terminal times. If $m_f\ge c S_f$ along a
subsequence for a fixed $c>0$, positive frame words on $W$
are $E$, since one factor of $D$ is undifferentiated.
The logarithms of the inverse speeds are comparable on the
whole region by \eqref{e:regularity-chart}. Otherwise pass to
$m_f=o(S_f)$. For any prescribed finite orders repeat
Lemmas~\ref{l:shear} and~\ref{l:interval} with $J$ sufficiently
large and $\kappa$ sufficiently small. We have $R\to\infty$.
Indeed, if the last depth with $m\ge\sigma S$ were bounded,
start the overlap argument at an arbitrarily large fixed depth
$R'$ beyond it. The first line of \eqref{e:q} then gives a
fixed positive lower bound for $q$. But
$q(t_f-t_{S_f/2})\le m_f+o(1)$ and
$t_f-t_{S_f/2}\ge c S_f$, a contradiction. Also $R=o(S_f)$.
Thus \eqref{e:qest} gives comparability and
\eqref{e:areahigher} and the higher order proof in
Section~\ref{s:regularity-waves} apply. At any given finite list of
orders the needed small exponents in \eqref{e:low} are now
available. This proves $\cD^j W=\cE$.

We detail the estimate for coordinate derivatives of speed.
On the long interval, \eqref{e:areahigher} and
\eqref{e:qest} give $|\partial^i D|\le e^{o_i(m_f)}$ at the
terminal time, since $D=eX+O(E)$ and $m_f\asymp L_*$.
This holds also with any prescribed number of time
derivatives. Indeed the errors in \eqref{e:area}, $e'$ and
$PD$ are $E$ with sufficiently many spatial derivatives on
the last unit time interval. Their higher time derivatives
have crude bounds $e^{C_j\kappa S_f+o_j(S_f)}$ by the
equations and differentiation of the spectral projection.
Use one-sided interpolation with twice the desired time order,
decreasing $\kappa$ in advance. Their time derivatives remain
$E$. Thus use \eqref{e:area} repeatedly for $g,r,X$ to obtain
the mixed estimates. At order zero in space,
$\partial_t^l D$ is bounded at each point by a constant times
$d$ since all time derivatives of $G$ are now bounded by the
equations. In the case $m_f\ge c S_f$ we already have the
mixed crude bounds $e^{o_{i,l}(m_f)}$.

Return to the original labels on the ball of the theorem.
For fixed $u$ the local inverse has fixed smooth bounds,
and $S=T+O_u(1)$. The new minimum of the logarithmic inverse
speed is comparable with $m_f$ by the estimates just proved.
The logarithm of the reciprocal radius is $o(m)$ by
\eqref{e:speed}. Hence interpolation between the zeroth spatial
bound $C_l e^{-m}$ and arbitrarily high bounds
$e^{o_{i,l}(m)}$ gives the third estimate in
\eqref{e:recovery}, with the coefficient one on $m$.
The argument by sequences yields uniform rates as well. If
a stretched exponential bound failed with every exponent,
choose violating times for exponents tending to zero and use
the two alternatives above. All constants in the fixed-order
comparisons are common under the uniform hypotheses of the
theorem, including the inverse near the origin of the one
fixed chart chosen for each member at the same $u$.
\end{proof}
\section{The sequence seen by one observer}\label{s:dynamics}

We now identify the possible motions at the centre of a tube.
The qualitative distinction can already be made under
\eqref{e:speed} and \eqref{e:osc}. In the presence of
\eqref{e:start} we can also read it from spacetime curvature.

\begin{proposition}\label{p:dynamics}
Suppose \eqref{e:speed} and \eqref{e:osc} hold. Put
$h_\infty=\lim h(t,o)=\lim T(t)/t$.
If $h_\infty>0$, then $n=\cE$ and $k=k_\infty+\cE$ at $o$,
where the eigenvalues of $k_\infty$ are nonzero and
$|k_\infty|^2=(\tr k_\infty)^2$.

If $h_\infty=0$, there is a sequence of disjoint successive
intervals $[a_i,b_i]$ with centres $t_i\to\infty$ and parameters
$q_i>0$, $u_i>1$. In a constant orthonormal basis for each
interval put
\[
   \omega_i=q_i u_i,\qquad w=2\omega_i(t-t_i),\qquad F=\tanh w .
\]
With subscripts $i$ suppressed, the following estimates hold
throughout that interval at $o$,
\begin{equation}\label{e:typeII}
 \begin{aligned}
 k&=q\diag(-uF,uF-1,uF-u^2)+\cE,\\
 n&=\pm 2\omega\sech w\, e_1e_1^t+\cE .
 \end{aligned}
\end{equation}
Here $e_1$ denotes the first basis vector in component space.
Both endpoint values of $|w|$ exceed $t_i^\xi$ for some
$\xi>0$. The estimates on $[b_i,a_{i+1}]$ are
\begin{equation}\label{e:free}
  n=\cE(t),\qquad
  k=\diag(v_i^+)+\cE(t_i),\qquad
  v^+=q(-u,u-1,-u(u-1)).
\end{equation}
The two triples on the sides of \eqref{e:typeII} are $v^+$ and
$v^-=q(u,-1-u,-u(1+u))$ on the outgoing and incoming sides,
respectively. The parameters can be chosen to satisfy exactly
\begin{equation}\label{e:BKL}
 (q_{i+1},u_{i+1})=
 \begin{cases}
 (q_i,u_i-1),& u_i>2,\\
 (q_i(u_i-1)^2,1/(u_i-1)),&1<u_i<2 .
 \end{cases}
\end{equation}
The second case occurs infinitely often. There is a constant
$C$ such that
\begin{equation}\label{e:gaps}
        b_i\le a_i^C,\qquad
        q_i^{-1}+q_{i+1}^{-1}+u_i+(u_i-1)^{-1}\le t_i^C.
\end{equation}
\end{proposition}

\begin{corollary}[Time spent near flat Kasner]\label{c:taub}
On the residual set of Theorem~\ref{t:derivatives}, any observer
satisfying \eqref{e:speed} and \eqref{e:osc} has $h_\infty=0$.
For $\mathcal T=\{-vv^t: |v|=1\}$ we have at this observer
\begin{equation}\label{e:taubdensity}
   \frac{1}{T(t)}\int_{t_0}^t
   \left(\dist^2(k/h,\mathcal T)+|c/h|^2+|A/h|^2\right)\dd T
                                  \longrightarrow0 .
\end{equation}
The logarithms of the three principal light speeds also
approach the flat Kasner ratios in logarithmic mean.
If $m_i(t)$ are the negative logarithms of the singular
values of $D(t,o)$, ordered by $m_1\le m_2\le m_3$, then
\begin{equation}\label{e:lightspeeddensity}
  \frac1{\log T(t)}\int_{t_0}^t
    \left|\frac{(m_1,m_2,m_3)}{T}-(0,1,1)\right|
                  \frac{\dd T}{T}\longrightarrow0 .
\end{equation}
The era digits are unbounded. For every fixed $K>1$
and the sequence $s_j$ of centres at ends of eras,
\begin{equation}\label{e:slowdilations}
           \frac{T(Ks_j)}{T(s_j)}\longrightarrow1,\qquad
      \liminf_{t\to\infty}\frac{m_1(Kt)}{m_1(t)}=1 .
\end{equation}
\end{corollary}

\begin{proof}
Equation \eqref{e:ordered} on the ball in \eqref{e:necessary}
gives $Z=o(T)$, since otherwise the indicated derivative tends
to zero on a subsequence. The nonflat Kasner limit would give
$\lim z/h>0$, so $h_\infty=0$. With Frobenius distance,
\[
  \dist^2(k/h,\mathcal T)+\frac{|n|^2}{2h^2}
   =\frac{|k|^2+|n|^2/2}{h^2}+1+
           2\frac{\lambda_{\min}(k)}{h}=\frac{2z}{h}+\cE .
\]
Use $|c|^2=2|n|^2+\cE$, $A=\cE$ and $\dd T=h\,\dd t$.

By Cauchy--Schwarz in \eqref{e:taubdensity},
$\int^t(\lambda_{\max}k)_+\,\dd s=o(T)$, so
$\Omega'=k\Omega$ gives $\|\Omega\|\le e^{o(T)}$.
Hence $m_3\le T+o(T)$ by duality.
Since $\sum m_i=2T+O(1)$, the integrand norm in
\eqref{e:lightspeeddensity} is at most $C m_1/T+o(1)$.
Apply Lemma~\ref{l:blocks}.

At an end of an era $z(s_j)\gtrsim h(s_j)$ by
\eqref{e:typeII}. Since $z$ decreases up to $\cE$
by \eqref{e:averaged}, we have
$s_j h(s_j)\lesssim Z(s_j)=o(T(s_j))$. Near monotonicity
of $h$ gives the first limit in \eqref{e:slowdilations}.
The other conclusions follow from $Z=o(T)$ by the
growth criterion of Theorem~\ref{t:contractiongrowth}
proved below.
\end{proof}

Thus even a positive upper density in depth away from the flat
points is incompatible with \eqref{e:osc} for generic data.
The conclusion uses only values of the observed fields. We
next prove Proposition~\ref{p:dynamics}.

\subsection{The two limits}

Use the averaged matrices in \eqref{e:averaged}, dropping the
bars for this proof. Replacing them by their actual values at
the end costs $\cE$. If \eqref{e:start} is available we may use
the actual matrices throughout, by Theorem~\ref{t:recovery} and
\eqref{e:regularity-R}, \eqref{e:regularity-bracket}. In either case we have
\eqref{e:algebra} and
\begin{equation}\label{e:reduced}
      G'=-n^2+\cE,\qquad h'=-|n|^2/2+\cE,\qquad
                             n'=kn+nk+\cE .
\end{equation}
Thus $|n|^2$ is integrable, $n\to0$ by boundedness of $n'$,
and $k$ converges. When $h_\infty>0$ the limiting Kasner
matrix has no zero eigenvalue. Otherwise its spectrum would be
$(-h_\infty,0,0)$, contrary to \eqref{e:zgap}. No sum of two
eigenvalues is zero either. On symmetric matrices the operator
$M\mapsto k_\infty M+M k_\infty$ therefore has a spectral gap
at zero. Integrate the negative part from a late time $v$ and
the positive part from infinity, using boundedness of $n$.
This gives
\[
 |n(t)|\le C e^{-c(t-v)}
   +C\int_v^\infty e^{-c|t-s|}
      \big(|k(s)-k_\infty|\,|n(s)|+|\cE(s)|\big)\,\dd s .
\]
Take the supremum with weight $\exp(\min(t,M)^\xi)$ for small
$0<\xi<1$. The weighted kernel has uniformly bounded integral.
Choose $v$ large to absorb the first integrand and let
$M\to\infty$. This gives $n=\cE$ and integration gives
$k-k_\infty=\cE$.

\subsection{Finding the centres when the limit is zero}

Write $z=\lambda_{\min}(G)$. By \eqref{e:algebra} we may
increase $b_0$ so that $z\ge t^{-b_0}$ also for the averaged
matrices. Choose $\rho>0$ with $b_0\rho<1/4$ smaller than the
exponents in all the errors of \eqref{e:algebra} and
\eqref{e:reduced} divided by $2(1+b_0)$. Choose
$0<\nu<\min(1/4,\rho/3)$ and put
\begin{equation}\label{e:regularity-threshold}
                   d(t)=\exp(-\max(t^\nu,z^{-\rho})) .
\end{equation}
Thus any fixed power of $d^{-1}$ can be absorbed in these
errors. Where $|n|\le 2d$, the two eigenvalues of $k$ besides
$-h+z$ have sum $-z$ and product
\[
                      -z(h-z)+|n|^2/4+\cE .
\]
Since $z\le 2h/3$, they have opposite signs and absolute values
at least $c z$. On each interval where $|n|\le d$ the total
variation of $k$ from any time $s$ up to the right endpoint
is $\cE(s)$ by direct integration of \eqref{e:reduced}.
Such an interval cannot extend to infinity, by the lower bound
on $h$.

Where $|n|\ge d/2$, let $l$ be the largest modulus of an
eigenvalue of $n$, $e$ a local unit eigenvector and $p=e^tke$.
The second minors make the other two eigenvalues $\cE$,
and the commutator gives $ke=pe+\cE$. The off-axis components
of $n'e$ are then $\cE$, so $e'=\cE$. Consequently
\begin{equation}\label{e:regularity-phase}
 \begin{gathered}
  p'=-l^2/2+\cE,\qquad l'=2p l+\cE,\qquad
  k'=l^2(I/2-ee^t)+\cE,\\
  a=(4p^2+l^2)^{1/2},\qquad v=\arsinh(-2p/l),\\
  a',\ (h-p)'=\cE,\qquad v'=a+\cE,\qquad
               p=-a\tanh v/2,\quad l=a\sech v .
 \end{gathered}
\end{equation}
In particular $p$ decreases strictly. No interval with
$|n|\ge d$ goes to infinity since $h-p\ge h/2$ and
$h\to0$.

In the band $d/2\le|n|\le 2d$ we have $|p|\ge c z$ and
$(\log |n|)'=2p+\cE$. The absolute derivative of $\log d$
is $o(z)$ almost everywhere in this band. Indeed the derivative
of $z^{-\rho}$ costs at most
$\rho z^{-1-\rho}(|n|^2+|\cE|)$, and when $t^\nu$ dominates
we have $z\ge t^{-\nu/\rho}$. Thus each crossing has a definite
direction and crossings have no finite accumulation point.
On each sufficiently late component $[a_i,b_i]$ of $|n|\ge d$
the entry has $p>0$ and the exit $p<0$. Take the unique zero
of $p$ as $t_i$.

On this component $a\ge c z(a_i)$ by integration of $a'$.
The two endpoint phases have absolute values bounded above by
$C(1+b_i^{1/4})$ by \eqref{e:regularity-threshold}. Integration of $v'$
gives $b_i-a_i\le C a_i^{b_0}(1+b_i^{1/4})$, proving the time
bound in \eqref{e:gaps}. At either endpoint $|v|$ is also
bounded below by $t^\nu/2$ since $|p|\ge c z$ there.
In particular both absolute phases exceed a fixed positive
power of $t_i$. Errors integrated from either end remain
$\cE(t)$ on the component.

Take the first axis along $e(t_i)$ and diagonalize $k$ on its
orthogonal plane by compression. The trace and the scalar
constraint imply that the two remaining diagonal entries have
sum $-h(t_i)$ and product $l(t_i)^2/4+\cE$. Thus they are
$-q,-qu^2$ in some order with $u\ge1$, and
$2qu=a(t_i)+\cE$. Integrating \eqref{e:regularity-phase} gives
\eqref{e:typeII} and the estimates at the two ends. Integration
in the following low interval proves \eqref{e:free}.

\subsection{An exact sequence}

For the parameters just obtained,
\begin{equation}\label{e:endrates}
 \begin{aligned}
   (z,\lambda_{\max} k)(a_i)&=(q_i,q_i u_i)+\cE(t_i),\\
   (z,\lambda_{\max} k)(b_i)&=
       (q_i\min(1,(u_i-1)^2),q_i(u_i-1))+\cE(t_i).
 \end{aligned}
\end{equation}
Indeed these are the rates for $v^-,v^+$. Since $z$ has a
polynomial lower bound at both ends, $u_i>1$ and
\eqref{e:gaps} follows by comparing the second line with the
first at $i+1$. This comparison costs $\cE(t_i)$
independently of how long the low interval lasts.
Take $\epsilon_i=1$ for $u_i<2$ and zero otherwise, and set
$f_0(v)=1+v$, $f_1(v)=1+1/v$. Division in
\eqref{e:endrates} gives
\begin{equation}\label{e:inverse}
 |u_i-f_{\epsilon_i}(u_{i+1})|
  +|\log q_{i+1}-\log q_i+2\epsilon_i\log u_{i+1}|=\cE(t_i).
\end{equation}
Successive centres are eventually separated by at least one
in time, by \eqref{e:regularity-phase} and boundedness of $a$. Thus any
fixed number of successive tail sums of these errors are
$\cE(t_i)$.

The two inverse branches have Lipschitz constant one on
$[1,\infty)$. It follows by telescoping that
\[
          \hat u_i=\lim_{j\to\infty}
                 f_{\epsilon_i}\cdots f_{\epsilon_{j-1}}(u_j)
                           =u_i+\cE(t_i)
\]
exists. Each $\hat u_i=f_{\epsilon_i}(\hat u_{i+1})$ is finite
and greater than one. In particular none is two, and the
reciprocal branch must occur infinitely often since a tail of
subtractions would pass below one. Put
\[
    \log\hat q_i=\log q_i+\sum_{j\ge i}
       (\log q_{j+1}-\log q_j+2\epsilon_j\log\hat u_{j+1}).
\]
By \eqref{e:inverse}, $\log(\hat q_i/q_i)=\cE(t_i)$.
This gives \eqref{e:BKL} exactly and proves
Proposition~\ref{p:dynamics} on dropping the hats.

\subsection{Space and time available for a perturbation}

Put $T_i=T(t_i)$. There is $\xi>0$ such that
\begin{equation}\label{e:core}
  T_i\ge c u_i t_i^\xi,\qquad
  |T-T_i|=o(T_i) \quad\text{on }\ |w|\le t_i^{\xi/2}.
\end{equation}
In fact on \eqref{e:typeII}, $h/(2\omega_i)\asymp u_i$.
Use the lower bound on the incoming phase length and decrease
$\xi$ if needed. We call the interval in \eqref{e:core} the
central part. Between two central parts, \eqref{e:free} holds
with errors $\cE(t_i)$ in both fields. On each half of a
transition, replacing $k$ by the corresponding free matrix in
an integral costs $O(1)$, since the difference is bounded by
$C\omega_i e^{-2|w|}+\cE$. The rate of the expanding direction
in the intervening epoch is
\begin{equation}\label{e:nextp}
              p_i=q_i(u_i-1)=q_{i+1}u_{i+1}.
\end{equation}

If two successive centre times are bounded by powers of a late
scale $S$ and $t_i\ge S^c$, $c>0$, all nonzero gaps in the
two incoming spectra are bounded below by inverse powers of
$S$, by \eqref{e:gaps}. In particular $|u_i-2|$ is bounded
below by such a power by applying \eqref{e:BKL} at $i$ and
\eqref{e:gaps} at $i+1$. The axes of the two constant bases
therefore match up to signs and errors $O(\exp(-S^{c'}))$
for some $c'>0$, by comparing the diagonalizations in
\eqref{e:free}. The next order in the preceding axes is
$(2,1,3)$ when $u_i>2$ and $(2,3,1)$ when $u_i<2$.
We always adjust signs to preserve orientation.

The least eigenvalue may switch directions during a
transition. Its integral $Z$ gives a lower bound on
$m=-\log\|D(t,o)\|_{\op}$ up to a bounded error.
The speed bound limits how much the two can differ.
The comparison will determine a spatial scale in
Section~\ref{s:maximal}.

\begin{proposition}\label{p:leastintegral}
Under \eqref{e:speed} and \eqref{e:osc}, $Z(t)\ge t^\epsilon$
eventually for some $\epsilon>0$. In the oscillatory case
let $s_j$ be the centre times at the ends of eras.
If $Z(s_j)=o(m(s_j))$, then $m(t)=o(\sqrt t)$.
More precisely, for $0<\lambda<1$,
\begin{equation}\label{e:contractionpower}
  Z(s_j)=O(m(s_j)^\lambda)
    \quad\Longrightarrow\quad
       1/\beta-1\ \ge\ (1+\sqrt{1-\lambda})^2 .
\end{equation}
\end{proposition}

\begin{proof}
The first assertion is immediate for a nonflat Kasner limit.
Otherwise put $S_j=T(s_j)$, $M_j=m(s_j)$ and let $r_j$
be the value of $q$ in era $j$. By \eqref{e:BKL},
$r_{j+2}\le r_j/4$ since two consecutive initial values of
$u$ have product greater than two. On $[s_j,s_{j+1}]$,
\[
           h\le C r_j,\qquad z\ge c r_{j+1}
\]
by \eqref{e:typeII}--\eqref{e:gaps}. Indeed the two
inactive diagonal entries of $G$ in \eqref{e:typeII}
are $qu^2,q$, and the active one is at least $q$ on
entry and $q(u-1)^2$ on exit, up to $\cE$.
The incoming half at $s_j$ contributes at least
$c s_j^\xi$ to $Z(s_j)$ by
\eqref{e:core} since $u<2$ there. As $r_{j+1}\ge s_j^{-C}$,
$Z(t)\gtrsim s_j^\xi+(t-s_j)s_j^{-C}$ on this interval,
giving the first assertion.

We also have, at all late times,
\begin{equation}\label{e:weakline}
            m(t)\le C\big(S_j+r_{j+1}(t-s_j)_+\big).
\end{equation}
At the outgoing edge of the central part of $s_j$,
$T\le2S_j$ and $z=r_{j+1}+\cE(s_j)$. Start a solution
$w'=-G w$ there in the least eigendirection, of unit
length. By the calculation before \eqref{e:minrate},
$-(\log|w|)'\le 2r_{j+1}$ at all later times, since the
integrated error is $\cE(s_j)$. Use the initial inverse
matrix bound $\|D^{-1}\|\le e^{C S_j}$ and monotonicity
at earlier times. Thus with $b=1/\beta-1$,
\[
 \begin{aligned}
 r_{j+1}^{-1}&\lesssim S_j^b,\qquad
        M_{j+1}\lesssim S_j+Z(s_{j+1}),\\
 S_{j+1}&\le S_j+C(r_j/r_{j+1})Z(s_{j+1}).
 \end{aligned}
\]
The first inequality uses \eqref{e:speed} at
$t=S_j/r_{j+1}$ and the other two use the bounds on $h,z$.

If $Z(s_j)=o(M_j)$ we obtain $Z(s_{j+1})=o(S_j)$, hence
\[
       r_{j+1} S_{j+1}
          \le(r_{j+1}/r_j+o(1))r_j S_j.
\]
Every two steps contract, so $r_j S_j\to0$. On
$S_j/r_j\le t\le S_{j+1}/r_{j+1}$ both terms in
\eqref{e:weakline} are then $o(\sqrt t)$.

Now let $Z(s_j)=O(M_j^\lambda)$, so that
$Z(s_{j+1})=O(S_j^\lambda)$. Write $x_j=\log S_j$,
$y_j=-\log r_j$ and $\rho=\liminf y_j/x_j\in[1,b]$.
On steps with $y_{j+1}-y_j\le(1-\lambda)x_j/2$,
$x_{j+1}-x_j=O(\exp(-(1-\lambda)x_j/2))$, summable since
$x_j\gtrsim j$. Consequently the lower limit can be
taken just after the remaining steps, by monotonicity
of $y_j$. Take such a subsequence with
$y_{j+1}/x_{j+1}\to\rho$ and $y_{j+1}/x_j\to d\le b$.
Then $d>\rho$ and the last inequality for $S_{j+1}$ gives
\[
        1<d/\rho\le\max(1,d-\rho+\lambda).
\]
Thus $\rho>1$ and
$b\ge d\ge\rho(\rho-\lambda)/(\rho-1)
\ge(1+\sqrt{1-\lambda})^2$.
\end{proof}

\subsection{A test on one fixed slice}

The ratio $T/Z$ measures how many derivatives one needs to
compensate for the change of volume in passing from an integral
to a pointwise bound. This gives a test for recovery using
only the growth of the spatial orders on a fixed disc.

\begin{corollary}\label{c:orderrecovery}
Assume \eqref{e:speed} and \eqref{e:osc}. Take a sufficiently
late fixed slice $t_*$ and measure supremum norms on
$B(o,R(t_*)/2)$ there. There are an absolute $K$ and an
$\eta>0$ depending on the tube such that if along a sequence
$t\to\infty$
\begin{equation}\label{e:ordertest}
 n=\lceil K T(t)/Z(t)\rceil\le T(t)^\eta,\qquad
 \max_{1\le i\le n}\frac{\log^+\|\cD^i W(t_*)\|_\infty}{i}
                              \le Z(t)/10 ,
\end{equation}
then \eqref{e:start} and \eqref{e:recovery} hold.
In particular, suppose $\log^+\|\cD^i W(t_*)\|_\infty=O(i^B)$
for some finite $B$. In the oscillatory case it suffices that
the initial values $U_j$ of $u$ in the eras satisfy
$\log U_j=o(\log(1/r_j))$, where $r_j$ is the corresponding
value of $q$.
\end{corollary}

\begin{proof}
Write $V=T(t)$ and $v=t_{\sqrt V}$.
We estimate the orders $n-2,n-1,n$ in \eqref{e:ordereng}.
First, up to $v$ take the ordinary energy of each order
$i\le n$ on the balls of radius $(1+1/s)R(s)/4$ at time $s$,
with no cutoff. Write $E_i$ for one plus the supremum of
the $L^2$ norm of $\cD^i W$ there over $[t_*,v]$.
The lateral flux has the good sign. At top order the
undifferentiated coefficients cost at most $C i h$ by
\eqref{e:algebra}. For $i\ge6$ every other product has orders
$a\ge b\ge1$, $a+b=i$. Bound the lower factor in supremum
using the two embeddings in Lemma~\ref{l:log}, at cost
$e^{C\sqrt V}\sum_{j=b}^{b+2}E_j$, with $b+2<i$.
Time costs a power of $V$ by \eqref{e:Tlower}. We obtain
\[
 E_i\le e^{Cn\sqrt V}\left(
    1+\|\cD^i W(t_*)\|_\infty+
              \sum_{a,b} E_a\sum_{j=b}^{b+2}E_j\right).
\]
For $i\le5$ use \eqref{e:ordered}. Put $w_i=\max(1,i-4)$.
Since $w_a+w_{b+2}\le w_i$, iterating this bound gives
\[
              \log E_i\le w_i Z(t)/2+O(n^2\sqrt V).
\]
Indeed the initial order $i$ costs at most $w_i Z(t)/2$
by \eqref{e:ordertest}, and a product expansion has at most
$w_i$ final factors and $w_i-1$ splittings.

Now use \eqref{e:ordereng} on $[v,t]$ with a cutoff supported
in the preceding balls. For $n-2\le l\le n$ the factor $C_l$
in front of $\cE$ is absorbed by its decay, since $v\gtrsim
\sqrt V$ and $\eta$ can be chosen sufficiently small.
Also $l\int_v^t |c(s,o)|\,\dd s=O(n\sqrt{V\log V})$
by \eqref{e:cint}. After multiplication by $e^{lZ}$ the
cutoff term costs at most $e^{O(nV^\theta)}$ and the
initial factor $e^{lZ(v)}$ at most $e^{O(n\sqrt V)}$.
Take $\eta<\min(1/4,1-\theta)$. All these exponents and
the preceding $O(n^2\sqrt V)$ are $o(V)$. The energy bound,
followed by the same two embeddings on an inner ball, gives
\[
      |\cD^{n-2}W(t)|\le \exp\big(- (n-2) Z(t)/2+C V+o(V)\big).
\]
Here $C$ is absolute, so choose $K$ large to make this
less than one and $n-2>p_*$. On unit flow segments the
Taylor polynomial of a function with derivative of order $l$
bounded by one differs from the function by at most $1/l!$.
Its derivative at zero costs $O(l^3)$ times its supremum
by expansion in Chebyshev polynomials. As in
Lemma~\ref{l:ordered}, append one derivative at a time,
taking $l=n-2-i$ on a word of length $i<p_*$. The cost
is polynomial in $n$, proving \eqref{e:start}.

Finally $h/z\lesssim r_j/r_{j+1}=U_{j+1}^2$ between $s_j$
and $s_{j+1}$. Since $1/r_{j+1}$ is bounded by a power of
$T(s_j)$, the condition on $U_j$ gives $h/z\le T^{o(1)}$
and hence $Z\ge T^{1-o(1)}$. Thus $n=T^{o(1)}$ and the
polynomial bound in the order gives \eqref{e:ordertest}.
\end{proof}

At an end of an era, $1<u_i<2$, the least eigenvalue of $G$
at the centre is at least $h/6$. On each inner tube as in Theorem~\ref{t:recovery}, assume
\eqref{e:start} from now on. There is then a constant $\kappa>0$ such that
\begin{equation}\label{e:after}
             \|D(t,x)\|_{\op}\le e^{-\kappa T_i}
               \qquad\text{if } T(t)\ge2T_i .
\end{equation}
Indeed the argument following \eqref{e:zgap} gives the estimate
at the centre when $T=2T_i$. Equation \eqref{e:recovery} extends it to the whole
ball. It then persists by positivity of $G$. In the terminal
Kasner case we have directly $\|D\|_{\op}\le e^{-\kappa T}$
on the inner tube since $z$ has positive limit.
\section{A curvature interpretation}\label{s:curvature}

The expanding direction changes in a transported frame.
There is also a way to count the transitions without choosing
axes. Let $\mathcal W$ be the complex trace-free matrix of the
Weyl tensor, electric plus $i$ times magnetic part in an
oriented orthonormal frame. Write
\[
       \mathcal I=\tr\mathcal W^2,\qquad
       \mathfrak S=6(\tr\mathcal W^3)^2/\mathcal I^3 .
\]
These are the quadratic trace and the speciality index.
A change of orthonormal frame acts by similarity on the
self-dual representation, with possible complex conjugation
on reversing orientation.

\begin{corollary}\label{c:weyl}
Under \eqref{e:speed}, \eqref{e:osc} and \eqref{e:start} the
normal at $o$ has finite remaining proper time, with
\[
                         \log|\mathcal I|=4T+O(\log t).
\]
If $h_\infty>0$, $\mathfrak S$ has a limit in $(0,1]$.
If $h_\infty=0$, each sufficiently late transition has exactly
one transverse crossing of the negative real axis by
$\mathfrak S$, and there are no others at late times.
\end{corollary}

\begin{proof}
Proper time has element $e^{-T}\dd t$. For the curvature use
$M=N^2\mathcal W$. By Gauss the real part is
$-kG+N^2\Ric_\gamma$ in frame components. By Codazzi the
imaginary part is the scaled spatial curl of the second
fundamental form. All terms with derivatives of $W$ or factors
of $A$ are $\cE$, also through one time derivative by
\eqref{e:recovery}, \eqref{e:regularity-transport} and \eqref{e:regularity-sym}.
In the terminal Kasner case $M\to-k_\infty G_\infty$,
a real nonsingular trace-free matrix. The assertion about
$\mathfrak S$ follows by the discriminant of the trace-free
cubic. On the low intervals $M=-kG+\cE(t)$ where each
eigenvalue of $kG$ has modulus at least $c z^2$ by the
product estimate following \eqref{e:regularity-threshold}. Here the
real part of $\mathfrak S$ is strictly positive and
$|\tr M^2|$ is bounded below by an inverse power of $t$.

On a transition use \eqref{e:typeII} for the actual matrices,
as allowed in the proof of Proposition~\ref{p:dynamics}. The
errors hold also through a phase derivative, by
\eqref{e:reduced} and \eqref{e:gaps}. We give the calculation
of the curvature cut as in \cite{Spatial}, allowing $u$ to
approach two without a prescribed separation. Put
$a=2qu$, $l=a\sech w$, $\zeta=a F-i l$ and write $\lambda_j$
for the model diagonal entries of $k$. The real part has the
additional term $l^2\diag(1,-1,-1)/2$. The imaginary part,
up to sign, is
\[
      \tfrac12 l\,\diag(\lambda_2+\lambda_3-2\lambda_1,
                             \lambda_1-\lambda_3,\lambda_1-\lambda_2),
\]
by inserting $c_{231}=l$ in the connection formula.
Thus two diagonal entries, in some order, are
\[
       M_2=\tfrac14\zeta(\zeta-a/u),\qquad
       M_3=\tfrac14\zeta(\zeta-au).
\]
The third is $-M_2-M_3$. We use the ratio, up to conjugation,
\[
  \mu=M_3/M_2=-u(\tanh s+i\sech s),\qquad
                        s=w-\log((u+1)/(u-1)).
\]
In particular $|M_2|\ge a^2(1-1/u)/4$. For
$X=|\mu|^2=u^2$, $Y=|1+\mu|^2=1+u^2-2u\tanh s$,
$D_0=|1+\mu+\mu^2|^2$ we have
\[
           2D_0=(X-Y)^2+(X-1)^2+(Y-1)^2 .
\]
The model quadratic trace is $2M_2^2(1+\mu+\mu^2)$.
This proves the lower bound on the entire transition by
\eqref{e:gaps}, and hence the assertion about $\mathcal I$.

For a trace-free triple in the ratios $1,\mu,-1-\mu$, set
$\mathfrak S_0=27\mu^2(1+\mu)^2/(4(1+\mu+\mu^2)^3)$.
Direct expansion gives
\[
  4D_0^3\Im\mathfrak S_0
   =27\Im\mu\,(X-Y)(X-1)(Y-1)(XY+X+Y).
\]
A negative value requires a tie of the two largest moduli.
Indeed a real ratio gives a nonnegative value, and a tied pair
can be scaled to $e^{\pm i\theta}$ with third modulus $r$,
giving $27r^2/(4(r^2-1)^3)$. These facts apply to the
actual eigenvalues as well.

The three model moduli in units of $|M_2|$ are
$1,u,\sqrt{Y}$. Every actual eigenvalue is within $\cE$
of this diagonal model in the complex plane, with multiplicities
under an enlargement by a fixed factor. This follows by the
resolvent bound for a diagonal matrix and continuation along
the segment of perturbations. Hence a tie of the largest two
requires $Y=X+\cE$ since $u-1$ has a polynomial lower bound.
It is confined to within $\cE$ of $\tanh s=1/(2u)$.
This phase is in the interior by \eqref{e:gaps} and the
endpoint phase bounds. There
\[
            \mathfrak S_0=-27u^4/(4(u^2-1)^3).
\]
The factorization gives a nonzero imaginary derivative,
bounded below in modulus by an inverse power of $t_i$,
and all model derivatives through second order have polynomial
bounds. The actual index agrees through first order up to
$\cE$ by the trace bound. Thus precisely one transverse
crossing persists, even if the smaller pair of eigenvalues is
nearly coincident later in the transition.
\end{proof}
\contentspart{Amplification under a change of the expanding direction}
\section{A local perturbation problem}\label{s:regularity-local}

Fix a solution and label satisfying the hypotheses of
Corollary~\ref{c:weyl}. We call this the reference solution.
Write
\[
        m_x(t)=-\log\|D(t,x)\|_{\op}.
\]
Our perturbations will be made at depths where $m_o$ and $T$
are comparable. A perturbation may be detected much later,
when the two scales have separated.

\begin{theorem}[Local perturbation]\label{t:local}
Fix $0<\lambda<1$, an integer $m$ and $A_0,\delta>0$.
There are arbitrarily late times $t_*$, with $S=T(t_*)$,
a point $x_*$ within $e^{-S^\lambda}$ of $o$, a radius
$r=\exp(-d S)$ and a final time $t_f\le S^C$ with the
following properties. Here $d>0$ can vary in a compact
subinterval of $(0,\infty)$ along the sequence. On
$[t_*,t_f]$ the reference solution exists on the $20r$ ball
about $x_*$ and
\begin{equation}\label{e:localtimes}
             m_o\asymp m_x\asymp S,\qquad
                      \|D\|_{\op}\le e^{-4d S}
\end{equation}
there. There is a smooth change of vacuum data on $t_*$,
supported in the $10r$ ball, keeping $\alpha$ fixed, with
\begin{equation}\label{e:accuracy}
     \|\delta(\gamma,K,D,H,W)\|_{C^m_x}\le e^{-A_0 S}.
\end{equation}
The frames can be taken equal outside the change. In these
frames the new solution cannot exist smoothly on this entire
cylinder with
\begin{equation}\label{e:test}
              G\ge0,\qquad
               \osc_{|x-x_*|<20r} W\le e^{-S^\delta}
\end{equation}
at every time. The same conclusion holds if the initial frame
for the test is rotated by a smooth orthogonal field with
first spatial derivative bounded by one in the labels.
\end{theorem}

The norms of $K$ in this statement use coordinate components.
Any fixed increases in $m,A_0$ are allowed. In proving the
theorem we first select intervals of the reference solution.
We then derive estimates common to two actual solutions that
pass the test. The choice of the change on $t_*$ uses only
the reference solution. We will describe its effect before
solving the constraints to construct it.

\subsection{Conventions on the selected intervals}

Use a large parameter $R\to\infty$ comparable with $S$ and the
notation
\begin{equation}\label{e:BEP}
       \mathsf B=e^{o(R)},\qquad E=O(e^{-cR}),\qquad
                          \cP=O(R^{-\infty}).
\end{equation}
The exponent $c>0$ may decrease. A $\mathsf B$ bound means an
upper bound, so it also applies to quantities tending to zero.
Positive quantities comparable within factors $\mathsf B$ in
both directions will be said to have ratio $\mathsf B^{\pm1}$.
All intervals used for estimates have times at most a fixed
power of $R$, with $t\ge cR$. The notation $\cP$ means a bound
by every negative power of $R$, with constants allowed to depend
on the power. In particular $\cE(t)$ is $\cP$. Spatial balls
for estimates have radius at least $\mathsf B^{-1}$ in the
coordinates under consideration.

In the oscillatory case call the interval between two centres
an epoch, including the adjacent half transitions. Its length
$\Delta=t_{i+1}-t_i$ enters the argument through
\begin{equation}\label{e:length}
      L=p_i\Delta,\qquad
      T_{i+1}-T_i=\big(u_i+(u_i-1)^{-1}\big)L
                                 +O(1)+\Delta\,\cE(t_i).
\end{equation}
Use \eqref{e:nextp} and the integral estimate following
\eqref{e:core}. At the right end the integrated error from its
half transition is $O(1)$, independently of the waiting time.
The same formula holds for a prefix, with its actual length.
In particular the integral of the positive part of
$\lambda_{\max}k$ over a prefix of length $s$ is
$p_i s+O(1)+s\,\cE(t_i)$.

We list the intervals needed for the proof. All subsequences
below are chosen for the one fixed reference observer.

\begin{enumerate}
\item\label{case:free}
There may be a free interval containing all depths from $R_0$
to any fixed multiple of $R_0$ as $R_0\to\infty$, on which
\begin{equation}\label{e:boundedfree}
 k=q\diag(u,-1-u,-u(1+u))+\cP,\qquad 1\le u\le U<\infty
\end{equation}
in fixed axes at $o$, with $q^{-1}$ at most a power of $R_0$.
The parameters can depend on $R_0$. We will make the change
at $R=K_0R_0$ for a sufficiently large fixed $K_0$. This
includes the terminal nonflat Kasner limit, by parametrizing
its positive eigenvalue and two negative eigenvalues using
their sum and sum of squares.
\item\label{case:centre}
There may be a sequence of centres with $T_i=R$,
$m_o(t_i)\ge\kappa R$ for fixed $\kappa>0$. The change
will be made on the outgoing side at phase $w=R^\nu$
for sufficiently small fixed $\nu>0$. By \eqref{e:core},
$u_i R^\nu=o(R)$ and $S=R+o(R)$.
\item\label{case:middle}
Alternatively, there are epochs with left centre of depth
between $R$ and $2R$, with $m_o\ge\kappa R$ at $T=2R$,
and right centre of depth much greater than $R$, in the
sense that $T_{i+1}/R\to\infty$. Here $u_{i+1}\to\infty$.
We make the change in the free part at $T=KR$ for a
sufficiently large fixed $K$.
\end{enumerate}

Indeed, when $h_\infty=0$ take a sequence of ends of eras of
depth $R'$ and the first centre of depth at least $2R'$ after
each. Use \eqref{e:after}. If this centre has depth $O(R')$,
case~\ref{case:centre} applies. Otherwise pass to a subsequence
where the ratio tends to infinity. If the new $u$ stays
bounded we have case~\ref{case:free} starting at $3R'$ by
\eqref{e:core}, \eqref{e:free} and \eqref{e:gaps}. In the
remaining case take $R=R'$ in case~\ref{case:middle}.

\subsection{Finite strings and very long waits}

For cases~\ref{case:centre} and \ref{case:middle} we will
require a fixed finite number of following epochs. The number
is chosen after the size required of the perturbation is known.
In case~\ref{case:middle} count first the remainder of the
initial epoch and use its remaining length in $L$.
Pass to a subsequence on which the ratios $L/R,T_i/R$ and the
parameters $u_i$ in question all have limits in the extended
half line. Stop on the first epoch with $L/R\to\infty$,
using only the prefix
\begin{equation}\label{e:stop}
                      0\le s\le (D_0+1)R/p_i
\end{equation}
from its start, for any prescribed large constant $D_0$.
We also revert to case~\ref{case:free} whenever the first step
from bounded to unbounded $T_i/R$ has bounded $u_{i+1}$.
This is allowed even after choosing the number of epochs,
since that case will use a single free interval.

Here are the bounds on the resulting string.
Where $T_i=O(R)$, $t_i$ is at most a power of $R$ and
$q_{i+1}\ge R^{-C}$ by \eqref{e:gaps}. At the first transition
to unbounded depth ratio, $u_{i+1}\to\infty$. All the following
steps in this finite string subtract one, with $q_{i+1}$
unchanged. Thus each $p$ in use is bounded below by an inverse
power of $R$. The lengths of all intervals used, including
\eqref{e:stop}, are at most a power of $R$. The gaps of the
free spectra have inverse power bounds by \eqref{e:gaps}
and \eqref{e:BKL}, also for the truncated epoch since its
incoming parameter at the remote right centre tends to
infinity. No estimate at that remote centre is needed for
the prefix. On this prefix the right central part has not
begun, by \eqref{e:core} and \eqref{e:length}.

In particular on the selected intervals
\begin{equation}\label{e:growthint}
                    \int(\lambda_{\max} k)_+\,\dd t=O(R)
\end{equation}
at $o$. If the depth ratio becomes unbounded there is, from
some time $\tau$ of depth $O(R)$ onwards, a \emph{single}
unit vector $f_0$ in Fermi components such that
\begin{equation}\label{e:fastassumptions}
 \begin{gathered}
   G f_0=q_s f_0+\cP,\qquad
   G\ge(q_s-|\cP|)I,\qquad
   G|_{f_0^\perp}\ge(q_s+h/2)I,\\
   \int_\tau^{t_f}(q_s+\|k|_{f_0^\perp}\|+|c|)\,\dd t=O(R).
 \end{gathered}
\end{equation}
Here $q_s=q_{i+1}$ at the first such step. Take $\tau$ at the
end of the left central part, or at $T=3R$ in
case~\ref{case:middle}. The direction is the old third or
first axis according as $u_i\to\infty$ or $u_i\to1$, and
subsequently the third axis of every transition. This follows
from the matching after \eqref{e:nextp}. Indeed in
\eqref{e:typeII} the third diagonal entry of $G$ is identically
$q$ in the model. The transverse speeds of expansion are
$O(p)$ in each free interval. The integrated errors on the half
transitions are $O(1)$, including the integral of $|c|$.
These observations prove \eqref{e:fastassumptions} with room
in the gap, including on the part of the first epoch after
$\tau$.

We verify that the estimates are available on one spatial
ball. At a depth $O(R)$ we have $\|D^{-1}\|\le e^{C R}$ by
\eqref{e:regularity-transport}. On the part with
\eqref{e:fastassumptions},
\begin{equation}\label{e:slowlower}
        e^{\int_\tau^t q_s}\,D(t)D(\tau)^{-1} f_0=f_0+\cP .
\end{equation}
Indeed the rescaled propagator has bounded norm on each
subinterval and the constant vector has residual $\cP$.
Thus $m_o\le CR$ throughout the string. Since $L(t)\le m_o+C$
in \eqref{e:speed}, a ball about $o$ of radius
$e^{-R^{\lambda'}}$ for any fixed $\lambda'$ sufficiently
close to one is contained in the inner tube of
Theorem~\ref{t:recovery} at all these times. Take
$\lambda'>\lambda$. The estimates extend to this ball by
\eqref{e:Wosc}, with $\cP$ errors. Also $H=T+O(1)$ by
integration of $h$. On the part used from the time of strong
contraction onwards, $m_x\ge\kappa'R$ by \eqref{e:recovery}
and monotonicity. In case~\ref{case:free} integrate $G\ge c_U h I$
up to the chosen depth for the same conclusion.

We use $r=e^{-dR}$ from now on, with $0<d<\kappa'/20$.
This amounts to a bounded change of the exponent in
Theorem~\ref{t:local}. In the coordinates $y=(x-x_*)/r$
the density becomes $r^3\alpha(x_*+ry)$ and the rows of
$D$ are divided by $r$. Both the reference ball before
rescaling and the interior of the $20$ ball afterwards will
be used in the estimates.
\section{The two rapidly contracting directions}\label{s:fast}

In an epoch close to a Taub direction the depth can grow
by much more than the integral in \eqref{e:growthint}.
Two of the speeds can then be smaller than every fixed
exponential in $R$. We will differentiate differences of
these speeds at their own scale. A useful identity expresses
each of the fast rows by a cross product with the slow row.

\begin{proposition}\label{p:fast}
Consider the intervals above, starting at depth comparable
with $R$, on a ball of radius at least $\mathsf B^{-1}$.
Assume the following estimates in Fermi components, uniformly
on the ball,
\begin{gather*}
 H=T+O(1),\quad h\asymp T',\quad h^{-1}\le R^C,\quad
 G\ge0,\quad |W|\le C h,\quad\osc W=\cP,\quad
                          \|D\|\le e^{-\eta R},\\
 |\log\alpha|\le CR,\qquad |\partial^j\log\alpha|\le\mathsf B
                                           \quad(j\ge1).
\end{gather*}
Assume \eqref{e:growthint} and, if the final depth divided by
$R$ tends to infinity, \eqref{e:fastassumptions}, taking spatial
suprema inside the integrals. At the initial time suppose
$(W,H,D)$ is bounded through every fixed spatial order by
$\mathsf B$. Times and $T$ are bounded by a power of $R$,
and $h$ is bounded above. On a slightly smaller ball,
\begin{equation}\label{e:fastcrude}
   |\partial^j(W,D,H)|\le\mathsf B,\qquad
         |\partial^j\Omega|\le e^{C R+o_j(R)}
\end{equation}
for every fixed $j$, with $C$ independent of $j$.

On the part with \eqref{e:fastassumptions} let $f$ be the unit
least eigenvector of $G$ close to $f_0$. For $T\ge K R$
with $K$ sufficiently large, on a common subball of radius
at least $\mathsf B^{-1}$, take any orthonormal completion
with derivatives bounded by $\mathsf B$. Denote the first
index by $0$, the other two by $A,B$. In this frame
\begin{equation}\label{e:fast}
 \begin{gathered}
 e^{-C R}\le |D_0|,\qquad e^T |D_A|\ge e^{-C R},\\
 |\partial^j(D_A,A_A,c_{0A}{}^0,c_{AB}{}^C,f')|
                     \le e^{-T+C R+o_j(R)},\qquad
 |\partial^j c_{AB}{}^0|\le e^{-2T+C R+o_j(R)} .
 \end{gathered}
\end{equation}
Here $C$ in a subscript or superscript of a bracket denotes
a transverse index. The constants $C,K$ in the estimates are
independent of $j$. These speed
and bracket estimates still hold on an interval of time length
at most one if we keep the frame Fermi from one end. The mixed entries $k_{0A}$
then satisfy the same bound as $D_A$ in \eqref{e:fast}.
\end{proposition}

\subsection{An initial bound at the scale of the depth}

Take $D_*=e^{2\zeta R}D$ with $0<5\zeta<\eta$. Shrink the ball
at speed $2e^{-2\zeta R}$ and suppose temporarily that
\begin{equation}\label{e:fastboot}
                \|\partial(W,D_*)\|_\infty\le e^{\zeta R}.
\end{equation}
Initially each fixed order of $D_*$ is exponentially small,
by interpolating $D$ with twice the order.
At spatial order $j$ the $L^2$ energy norm $Z_j$ of
$(W,D_*)$ satisfies
\[
       Z_j'\le (C h_*(t)+C_j(|\cP|+e^{-\zeta R}))Z_j+\mathsf B,
                 \qquad h_*(t)=\sup_x h(t,x).
\]
In fact apply \eqref{e:regularity-sym} and $D_*'=-G D_*$. In a product
with all derivatives on one factor, the linearized reaction
costs $C h_*+O(e^{-\zeta R})$, independently of $j$. For
intermediate products subtract the spatial constants and use
\eqref{e:coordGN}. For the commuted principal part use that
inequality on first derivatives, with the factor
$e^{-2\zeta R}$ and \eqref{e:fastboot}. This also controls the
interior divergence. The boundary flux has the favourable sign,
and all inverse radius costs at each fixed order are
$\mathsf B$. By integration $Z_j\le e^{C T+o_j(R)}$.
Interpolation with arbitrarily high order and integration
of $H'=h$ give
\begin{equation}\label{e:fastfirst}
          |\partial^j(W,D_*,H)|\le e^{o_j(T)}.
\end{equation}
Here $T\ge c R$. In particular \eqref{e:fastboot} improves
as long as $T=O(R)$.

We also obtain $|\partial^j\Omega|\le e^{C R+o_j(T)}$,
with $C$ independent of $j$. Initially use
$\Omega=\alpha e^H\operatorname{cof}D$. For $\Omega'=k\Omega$,
divide each differentiated equation by the same factor
$\exp(\int\sup(\lambda_{\max}k)_+)$ and use induction.
This is where \eqref{e:growthint} is used.

\subsection{A frame adapted to the speed}

Suppose the final depth ratio tends to infinity. From $\tau$
onwards \eqref{e:slowlower} gives a lower bound $e^{-C R}$ on
the largest singular value $d$ of $D$. Take $T\ge K_1 R$
with $K_1$ large. The next singular value is bounded by
$N\|\Omega\|/(\alpha d)$, so the top line is simple.
Let $e$ be its unit left singular vector. Put
$X=e^tD$ and use a smooth orthonormal completion as in
Lemma~\ref{l:shear}. Write $Y_1,Y_2$ for the transverse rows,
$\omega_0,\omega_1,\omega_2$ for the corresponding coframe.
With the indicated cyclic order,
\begin{equation}\label{e:cross}
 X\cdot Y_A=0,\qquad
       \omega_0=N X/d^2,\qquad
 X\times Y_1=(N/\alpha)\omega_2,\qquad
 Y_2\times X=(N/\alpha)\omega_1 .
\end{equation}
These are the duality and cofactor identities for $D$,
using $\alpha\det D=N^2$. At this stage derivatives of $e$
cost $e^{C_j R+o_j(T)}$, by the gap after division of $D$
by $d$. Hence
\[
 |\partial^j Y_A|+|\partial^j\omega_0|
                       \le e^{-T+C_j R+o_j(T)} .
\]
Indeed for the transverse rows cross once more with $X$ and
divide by $d^2$. This recovers a whole factor of $N$.

The transverse lapse gradients, $c_{0A}{}^0$ and
$c_{AB}{}^C$ have the same upper bound in this frame. Use
\begin{equation}\label{e:exterior}
        c_{ij}{}^k=-N^{-1}\dd_x\omega_k(D_i,D_j)
\end{equation}
for $c_{0A}{}^0$ and then $\Div_\alpha Y_A$ for the last
terms. It also gives the bound $e^{-2T+C_j R+o_j(T)}$ for
$c_{AB}{}^0$. By the change of signs used in
Lemma~\ref{l:shear}, $P_e k'e$, where $P_e=I-ee^t$, is
bounded by $e^{-T+C R+o(T)}$. Here $k'$ is differentiated
in the Fermi frame. Terms with transverse derivatives have a
factor $Y_A$, and each of the remaining mixed terms has at
least one of the small coefficients just listed.

We need the full exponent also for mixed shear. In the
orthogonal plane write $w=P_e k e$, $g=e^t G e$,
$U_*=(P_e k P_e)|_{e^\perp}$ and
$M=(P_e DD^t P_e)|_{e^\perp}$. Then
\begin{equation}\label{e:mixedsharp}
 \begin{aligned}
       e'+w&=-2(d^2 I-M)^{-1}M w,\\
       P_e w'&=(-hI+g I-U_*)w+
                 (U_*+(h-g)I)(e'+w)+P_e k'e .
 \end{aligned}
\end{equation}
The first equation follows by differentiating the top
eigenvector, the second by differentiating $w$.
We have $\int g\le C R$ along every vertical, since
$g=-(\log d)'$. Moreover
$\|U_*\|\le\|k|_{f_0^\perp}\|+C g+|\cP|$. Indeed
$h\sin^2\angle(e,f_0)\le C g+|\cP|$ by
\eqref{e:fastassumptions} and the mixed entries in the
$f_0$ frame are $\cP$. The integral of $\|U_*\|$ is thus
$O(R)$. Multiply the second equation by $e^H$ and integrate
from $T=K_1R$. We get
\begin{equation}\label{e:wsharp}
                  |w|+|e'|\le e^{-T+C R+o(T)} .
\end{equation}
All constants here depend only on the bounds and integrals up
to the time being considered.

For large fixed $K_2$ and $T\ge K_2R$ it follows that $e$
is close, up to sign, to the least eigenvector $f$ of $G$.
Indeed some earlier time with $T\ge K_2 R/2$ has $g<h/8$
by the bound on $\int g$. At such a time
$|e-f|\le C |w|/h$ with the appropriate sign. The spectral
gap prevents exit from this alternative by continuity and
\eqref{e:wsharp}. In particular for each prescribed finite
order $j$, on $T\ge K_j R$ with $K_j$ sufficiently large,
the estimates for $w,e'$ and $e-f$ through that order are
$O(e^{-cT})$. Interpolate with the crude bounds
$e^{C_{2j}R+o_j(T)}$ on the smooth expressions in
$D,k$ and their derivatives, using one-sided estimates near
the boundary. At depth $K_j R$, $f$ has $\mathsf B$
derivatives by \eqref{e:fastfirst} and its gap. Hence so does
$e$ on the rest of the interval by integration of $e'$.

\subsection{Removing the dependence on the final depth}

Use the $e$ frame for \eqref{e:area}--\eqref{e:longscalar},
relabeling the long index as $0$. For each desired finite
number of derivatives, on $T\ge K_jR$ the errors are
$O(e^{-cT})$, by \eqref{e:cross}--\eqref{e:wsharp} with
a few extra orders. First consider just
\[
          V=(g,r,U,P,\omega,e^{2\zeta R}X)
\]
in the notation of Section~\ref{s:regularity-waves}. Its oscillation is
$\cP$ since $e=f_0+\cP$ with the chosen sign, its derivatives
are $\mathsf B$, and the extra terms in the brackets contain
$D\partial e$. Also
\[
                     \int\sup|V|\,\dd t\le C R
\]
with $C$ independent of $K_j,j$. This uses
\eqref{e:fastassumptions} and $e=f_0+\cP$ for the supremum
in space.

For clarity, one can use a maximum estimate here. The
combinations $g\pm r$, $U\pm P$ together with $\omega$ and
the scaled row have transport speeds $0,X,-X$. At order $j$
let $Z$ be the maximum of their differentiated components
on the shrinking ball. Along the corresponding curves,
the derivatives of the reaction terms are bounded by
\[
               (C\sup|V|+C_j|\cP|)Z+\mathsf B .
\]
For intermediate products use the supremum version of
\eqref{e:coordGN} with spatial constants subtracted.
The commutators have bound $C_j E Z+\mathsf B$ by the same
interpolation on first derivatives, using
\eqref{e:fastboot}, the bounds on derivatives of $e$ and
the factor $e^{-2\zeta R}$. The initial derivatives at
$T=K_jR$ are bounded by $\mathsf B$, including for the
scaled row by \eqref{e:fastfirst}. Thus $Z\le e^{C R+o_j(R)}$
with $C$ independent of $j,K_j$. To obtain the bound
$\mathsf B$ at a fixed lower order, for any desired small
exponent first take $j$ large and interpolate. At depths before
$K_jR$ use \eqref{e:fastfirst} directly in the Fermi frame.
The estimate for $V$ is needed only beyond this threshold.
More precisely, on a sequence with $T/R\to\infty$ we can
use every fixed $j$ in this argument, so all fixed orders
of $V$ are $\mathsf B$ there. All estimates at bounded depth ratios needed for the original
variables follow from \eqref{e:fastfirst}.

For $d_0,a$ in \eqref{e:longscalar} the transport equations
for $d_0\pm a$ are linear once $V$ is estimated. To see
uniformity at the start of this last estimate, fix the order
and a small exponent $\epsilon>0$. On $T\ge K(\epsilon)R$
we have bounds $e^{\epsilon R}$ for $V$ up to two extra
orders, and $E$ for the corresponding orders of $X$, by
the preceding interpolation. The initial bounds for
$d_0,a$ are $\mathsf B$ by \eqref{e:fastfirst} and the
estimates for $e$, taking $K(\epsilon)$ sufficiently large.
In the equations for $d_0\pm a$ the terms $\mp g a$ have
nonpositive contribution at the largest absolute component.
The terms $-ar$ cost $\cP$ by $\Div_\alpha X=r$.
Commuting and integrating along the curves gives a bound
$e^{C_j\epsilon R+o_j(R)}$ by induction, with $C_j$
independent of $\epsilon$. Let $\epsilon$ decrease. Transforming
back to Fermi components now gives the $\mathsf B$ bounds
for $(W,D_*,H)$ on arbitrary sequences with unbounded depth
ratio. For $H$ use $H'=h$. This proves the strict improvement
of \eqref{e:fastboot} on every prefix. It also proves
\eqref{e:fastcrude} by repeating the argument for $\Omega$
with this improved estimate.

\subsection{Relative differentiation}

It remains to make the constants in the exponents for the
fast components independent of derivative order. Fix $K$
large independently of $j$. At $T=K R$ restrict to a ball
of radius $\mathsf B^{-1}$ on which $d$ is comparable with
its supremum. We explain the interpolation used here and
later. For a field $F$ with
$|\partial^j F|\le e^{C R+o_j(R)}$ at every order, where $C$
is fixed, on any of the balls under consideration we have
\begin{equation}\label{e:regularity-relative}
       \|\partial^j F\|_\infty
          \le\mathsf B(\|F\|_\infty+e^{-M R})
\end{equation}
for each fixed $j,M$. Interpolate with order $l>j$ and take
the upper limit of the logarithm of the ratio divided by $R$.
It is at most $j(C+M)/l$ for large $M$. Let $l$ tend to
infinity. The inverse radius cost is $\mathsf B$. Applying
this to $D$, using $d\ge e^{-C R}$, proves the assertion
about a subball near a maximum. On that subball comparability
persists since $-(\log d)'=q_s+\cP$. It follows from
\eqref{e:regularity-relative} that $\partial^j D$ is bounded by
$\mathsf B d$ there, uniformly at each time.
In particular $e$ has $\mathsf B$ derivatives by the singular
value gap. Derivatives of $d^{\pm1}$ have bound
$\mathsf B d^{\pm1}$.

Now \eqref{e:cross} gives bounds $e^{-T+C R+o_j(R)}$ for the
transverse rows and the longitudinal coframe at all orders,
with $C$ independent of $j$. Equations \eqref{e:exterior} and
\eqref{e:regularity-R} give the same bound on the mixed curvature term
in \eqref{e:mixedsharp}. Differentiate \eqref{e:mixedsharp}
after multiplication of $w$ by $e^H$. In a smooth completion
of $e$ the extra rotation on the plane is skew. The
undifferentiated coefficient has growth bounded in integral
by $C R$, using the bounds on $g,U_*$ and the small first
line of \eqref{e:mixedsharp}. Its derivatives are bounded by
$\mathsf B$ by \eqref{e:fastcrude} and the relative bounds for
$d$. As for $\Omega$, divide all differentiated equations by
the same growth factor before integrating. The initial values
at $T=K R$ cost at most $e^{K R+o_j(R)}$. This proves
\[
         |\partial^j(w,e',e-f)|\le e^{-T+C R+o_j(R)}
\]
for a common $C$. For $e-f$ use the gap, or apply the inverse
of $G-gI$ on $f^\perp$ to the projection of $w$ there.
The time differentiated bound for $e-f$ follows by the same
formula, since $w'$ has this bound and $G'$ and $f'$ have
$\mathsf B$ bounds before refinement. Thus $f'$ has the
desired bound as well.

Changing to $f$ preserves the estimates for the transverse
rows and longitudinal coframe. Indeed the new longitudinal
coframe is a multiple of $\omega_0$ plus the transverse
coframes with coefficients of size $e^{-T+C R+o_j(R)}$.
The coframes cost at most $e^{C R+o_j(R)}$. Use
\eqref{e:exterior} once more. The lower bounds follow from
\eqref{e:slowlower} and $\|\Omega\|\le e^{C R+o(R)}$.
On an interval of length at most one the same change of
basis argument applies to a frame kept Fermi from an endpoint,
by integration of $f'$ and boundedness of $T'$. This proves
Proposition~\ref{p:fast}.
\section{Equations in principal axes}\label{s:directions}

We need bounds on individual rows, including a row which is
much shorter than either of its neighbours. All brackets in
a moving orthonormal frame in the rest of the proof are
computed in that frame, with the derivatives of the change
of basis included.

\subsection{Which derivatives can be taken at relative cost}

Use Proposition~\ref{p:fast} first on the reference ball.
Later we shall use it for a second solution on a ball in $y$.
A frame diagonalizing $k$ will be used whenever its eigenvalues
are separated by inverse powers of $R$. In this frame write
\[
 \lambda_i=k_{ii},\qquad G_i=\lambda_i-\tr k,\qquad
       n_i=B_{ii},\qquad d_i(t)=\sup|D_i(t,\cdot)|.
\]
The supremum is on the ball in use. We may restrict the ball
before making any of the estimates. All frame rotations here
have spatial derivatives bounded by $\mathsf B$, by the
projection formula and the gap. We have
\begin{equation}\label{e:drelative}
                 \|\partial^j D_i\|_\infty\le\mathsf B d_i
\end{equation}
for every fixed $j$. At bounded depth ratios use
\eqref{e:regularity-relative} and the determinant bound on $D^{-1}$.
At greater depths, use \eqref{e:fast} and apply
\eqref{e:regularity-relative} to $e^T D_i$ for a fast row. The factor
$e^T$ is spatially constant.

More generally we can apply \eqref{e:regularity-relative} to any one
of the components of $k,B,A,D,\ell$, or to a difference
between two solutions in their respective frames. When needed
we first multiply by $e^{j_0 T}$, $j_0=1$ for a fast row
or an entry with an odd number of transverse indices in
$k,c,A$, and $j_0=2$ for $c_{AB}{}^0$ in the notation of
\eqref{e:fast}. We can thus differentiate a supremum bound
with the loss of a factor $\mathsf B$ whenever the bound is
at least $e^{-j_0 T-C R}$ for some fixed $C$. This applies
also if the proposed bound contains a factor representing an
unknown supremum which has been increased by one. We use
this observation to estimate derivatives in the equations
before obtaining bounds for the undifferentiated fields.
We always take the difference before applying interpolation.

\subsection{The momentum constraint}

For distinct $i,j,l$ let $B_{ij}^*$ denote the coefficient
of $D_j$ in $[D_i,D_j]$. Then
\begin{equation}\label{e:moment}
 \begin{aligned}
     B_{ij}^*&=c_{ij}{}^j+D_i\ell\\
      &=\frac{-D_iG_i+(\lambda_l-\lambda_i)b_i-2\lambda_l D_i\ell}
                    {\lambda_j-\lambda_l},\qquad
       b_i=\Div_\alpha D_i .
 \end{aligned}
\end{equation}
Indeed \eqref{e:regularity-constraints} in principal axes gives
\[
        D_iG_i-G_iD_i\ell+
                      \sum_{j\ne i}(\lambda_j-\lambda_i)c_{ij}{}^j=0.
\]
Eliminate one coefficient by $\sum_{j\ne i} c_{ij}{}^j=-b_i$.
Conversely one equation \eqref{e:moment} for each $i$
suffices for momentum, given the volume relation. In
particular
\begin{equation}\label{e:axisb}
                  |A_i|+|b_i|+|B_{jl}|+|B_{lj}|\le\mathsf B d_i ,
\end{equation}
also with fixed spatial derivatives. It follows directly from
the vector bracket $[D_j,D_l]$ that
\begin{equation}\label{e:bracketcost}
                        |n_i D_i|\le\mathsf B d_jd_l .
\end{equation}
This estimate does not cost the reciprocal of the angle
between any two rows in the labels.

Let $R_{ij}$ be the skew angular velocity relative to the
Fermi frame, so that $D_i'=-G_iD_i+\sum_j R_{ij}D_j$.
The equations in these axes are
\begin{equation}\label{e:axes}
 \begin{aligned}
  n_i'&=2\lambda_i n_i+F_i,\qquad
       F_i=[R,B]_{ii}+\sum_{a,b}\epsilon_{iab}D_a R_{bi},\\
  G_i'&=n_i(n_j+n_l-n_i)+J_i,\qquad
                              \ell'=\sum_a\lambda_a .
 \end{aligned}
\end{equation}
There is no sum on $i$. For the first equation differentiate
the bracket in the rotating frame in \eqref{e:regularity-bracket}.
The diagonal of the curl of a diagonal matrix vanishes.
For the second use the expression for Ricci in the proof of
Proposition~\ref{p:contraction}, retaining all three diagonal
entries of $B$.

The following bounds hold through each fixed spatial order,
\begin{equation}\label{e:weights}
   |R_{jl}|\le\mathsf B(d_i+d_jd_l),\qquad
   |F_i|\le\mathsf B(d_j^2+d_l^2),\qquad
   |J_i|\le\mathsf B\sum_a d_a^2 .
\end{equation}
For use in differences we spell out the structure behind them.
After \eqref{e:moment} the remaining variables are the scalars
$\lambda_i,n_i,\ell,\log\alpha$ and the rows $D_i$.
Count a spatial derivative of a row as one occurrence of the
row. A change of frame signs $\sigma_i=\pm1$ with
$\prod\sigma_i=1$ fixes the scalars. Each $D_i$ and each
field on the left in \eqref{e:axisb} has sign $\sigma_i$.
To obtain $R_{jl}$, divide the off-diagonal entry in
\eqref{e:regularity-R} by the signed eigenvalue gap. It has sign
$\sigma_i$, so each term contains either a row $i$ or the
product of rows $j,l$. There are at most two rows. Similarly
$J_i$ has only terms with two equal row indices, since all
terms without rows have already been displayed.
In $F_i$ each term has a row $j$ or $l$ multiplying a
rotation with that same sign, possibly differentiated. It is
thus quadratic in row $j$ or $l$, or contains all three
rows. This proves \eqref{e:weights}. Coefficients are smooth
expressions in the scalars, their spatial derivatives and
reciprocals of gaps. This description also applies on taking
differences by the product and quotient rules.

\subsection{Brief intervals of coincident model velocities}

The eigenvalues in \eqref{e:typeII} can coincide on the
outgoing side at
\[
                   F=1/(2u),\qquad F=u/2\quad(u<2).
\]
The other gap is constant $q(u^2-1)$. The time distances
between distinct coincidences, their distances from the
centre, and the slopes of the crossing differences have
inverse power lower bounds by the gaps in
Section~\ref{s:regularity-local}. In the last incoming half only
$u-1$ needs such a bound. Delete intervals of length
$R^{-C}$ around each coincidence, with $C$ sufficiently
large. The boundaries and all remaining times have gaps
at least an inverse power of $R$. Indeed the model gaps are
affine in $\tanh w$ and the two limiting triples have the
stated gaps on the sides used. We match to the free triples
outside \eqref{e:core}. The errors in the matrices are
$\cP$, so the same intervals work for both solutions whenever
their aligned Fermi components differ by $\cP$.

On each deleted interval keep the entering principal axes
Fermi, then rotate to the principal axes at the far end,
following the model order across the coincidence. Either
direction of traversal is allowed. We call such an interval
a bridge. The aligning rotation at exit is $I+\cP$ by
comparison with the fixed model axes. For its off-diagonal
entries we need the more precise bound
$\mathsf B(d_i+d_jd_l)$ in positions $jl,lj$, with $d_i$
now the suprema on the bridge. The same bound holds for
the off-diagonal entries of $G$ in the bridge frame.

To prove this, collect the components of $k,B,A$ with
sign $\sigma_i$ in a group of supremum $m_i$. These are
the $jl,lj$ entries of the matrices and $A_i$. Initially
$m_i\le\mathsf B d_i$. All $m_i$ are $E$ throughout the
bridge by \eqref{e:regularity-sym}, since all spatial terms contain
an exponentially small row and the undifferentiated
coefficients are bounded. Now use the signs in the same
equations. The linear terms with bounded coefficients can
be integrated by Gronwall, giving
\[
          m_i\le\mathsf B(d_i+m_jm_l+d_j m_l+d_l m_j).
\]
Here a derivative of a member of group $l$ may be bounded
by $\mathsf B(m_l+d_l)$ by \eqref{e:regularity-relative}, including
on deep bridges by Proposition~\ref{p:fast}. Equivalently,
with $s_i=m_i+d_i$,
$s_i\le\mathsf B(d_i+s_j s_l)$. Substitute the other two
bounds into the product and absorb $E s_i$. This gives the
asserted estimate. The spectral projection formula at exit
preserves it. In detail, a principal projector is a quadratic
polynomial in $k$ divided by the product of two gaps. Its
off-diagonal terms have the same signs and its corresponding
diagonal entry is near one. Apply the projector to the
corresponding coordinate unit vector and normalize.

Consequently in propagating $D_i$ with the diagonal coefficient
alone, the omitted term, including an exit jump, has bound
\begin{equation}\label{e:rowsource}
                      \mathsf B d_jd_l+E d_i .
\end{equation}
The diagonal coefficients are the negative diagonal entries of
$G$, with the diagonal rotation factor at each jump. If
$d_i$ on a bridge is taken up to an interior time the same
argument works on the prefix before the jump. For the jump
itself we can use the pre-jump bounds.
\section{A lower bound on the length of an epoch}\label{s:regularity-lengths}

At the beginning of an epoch the first row is subject to
\eqref{e:bracketcost}. At its end it is the second row.
We compare these restrictions using the propagation of all
three rows. This also gives the sizes needed for following
a change of the data.

\subsection{The three weights}

Set the first centre at time zero, the second at $\Delta$,
using $t$ for time relative to the first centre in this
section. Suppress the epoch index. Put
\begin{equation}\label{e:rates}
 \begin{gathered}
    \omega=qu,\qquad p=q(u-1),\qquad
            (\lambda_1^0,\lambda_2^0,\lambda_3^0)=(-\omega,p,-up),\\
    (g_1,g_2,g_3)=q((u-1)^2,u^2,1).
 \end{gathered}
\end{equation}
These are the free values of the eigenvalues of $k$ and $G$.
Use the order of the first centre, including at the second.
Write $Z=D_1$, $Y=D_2$, $X=D_3$ in the frames of
Section~\ref{s:directions}. We choose
\begin{equation}\label{e:UVW}
 \begin{aligned}
   a&=d_2(0),\quad b=d_3(0),&
   U&=ab e^{-g_1t},\quad V=a e^{-g_2t},\quad W_b=b e^{-g_3t},\\
   v&=VW_b/U=e^{-2\omega t},&
   w&=UW_b/V=b^2 e^{2pt},\qquad w_+=w(\Delta).
 \end{aligned}
\end{equation}
Here $w$ is a weight on the epoch, distinct from the phase
in \eqref{e:typeII}. Note also
\begin{equation}\label{e:weightprod}
          vw=W_b^2,\quad UV/W_b=a^2 e^{-2up t},\quad
                  V(1+w)=V+U W_b .
\end{equation}
For each row its diagonal propagator $K_i(t,s)$, including
the diagonal jump factors, is comparable to
$e^{-g_i(t-s)}$ in both time directions, uniformly in space.
This is the integrated estimate following \eqref{e:core}
with the $\cP$ errors on our polynomial time interval.
The weights change by at most constant factors on each bridge.

On the original ball the brackets at the centres give
\begin{equation}\label{e:twoends}
       d_1(0)\le\mathsf B ab,\qquad
       d_2(\Delta)\le\mathsf B d_1(\Delta)d_3(\Delta).
\end{equation}
In fact the two active entries of $B$ are bounded below in
modulus by inverse powers by \eqref{e:typeII}, the change to
principal axes costing $E$ in the derivative terms. Apply
\eqref{e:bracketcost}. Set
\[
                         \rho=d_1(\Delta)/U(\Delta).
\]

\begin{lemma}\label{l:twoends}
For a complete epoch,
\begin{equation}\label{e:rho}
           \rho\le\mathsf B,\qquad \rho w_+\ge\mathsf B^{-1},
                 \qquad p\Delta\ge-\log b-o(R) .
\end{equation}
Uniformly throughout the epoch,
\begin{equation}\label{e:refthree}
 \begin{aligned}
        |Z|&\le\mathsf B U(\rho+v),&
        |Y|&\le\mathsf B V(1+\rho w),\\
        X(t)&=K_3(t,0)X(0)+E W_b .
 \end{aligned}
\end{equation}
On any prefix, using only the left bound in \eqref{e:twoends},
we have
\begin{equation}\label{e:forward}
     |Z|\le\mathsf B U,\qquad |Y|\le\mathsf B V(1+w),
          \qquad X(t)=K_3(t,0)X(0)+E W_b .
\end{equation}
\end{lemma}

\begin{proof}
First temporarily allow a factor $e^{\epsilon R}$ in the
three bounds relative to $U,V+UW_b,W_b$ with $\epsilon>0$
small. Since $U(V+UW_b)\le 2a^2 W_b$, \eqref{e:rowsource}
gives the last formula of \eqref{e:forward} directly.
Put $N_1=\sup |Z|/U$ on the prefix. For the second row,
\[
        |Y-K_2(t,0)Y(0)|\le\mathsf B N_1 U W_b+ E V .
\]
Indeed $U W_b/V$ is increasing, and the small diagonal error
can be absorbed by integrating the inequality after division
by $V$. On a bridge take suprema to absorb that same error,
and use the pre-jump estimates for the exit. Inserting this
bound in the first row and using $V W_b\le U$ and
$W_b^2\le b^2$ gives $N_1\le\mathsf B+E N_1$.
The estimates improve the temporary bounds, including after
each of the bounded number of jumps, proving
\eqref{e:forward} and the upper bound on $\rho$.

Now propagate the first row from the right, the second from
the left. Put $U_*=\rho U$ and denote the supremum ratios to
$U_*+VW_b,V+U_* W_b$ by $M_1,M_2$. Then
\begin{align}
 |Z-K_1(t,\Delta)Z(\Delta)|
   &\le \mathsf B M_2(VW_b+U_* W_b^2)
                         +E M_1(U_*+VW_b),\nonumber\\
 |Y-K_2(t,0)Y(0)|
   &\le\mathsf B M_1(U_* W_b+V b^2)
                         +E M_2(V+U_* W_b).\label{e:tworows}
\end{align}
Indeed $VW_b/U$ decreases and $U_*W_b/V$ increases.
All time lengths can be included in $\mathsf B$.
In the first integral use the second estimate together with
the homogeneous term instead of the full $M_2$ bound.
The homogeneous term gives $\mathsf B V W_b$. The first
two terms with $M_1$ give
$\mathsf B M_1(U_*W_b^2+V W_b b^2)$. This yields
\[
    M_1\le\mathsf B+E(M_1+M_2),\qquad
    M_2\le\mathsf B(1+M_1)+E M_2,
\]
proving \eqref{e:refthree}. Finally the homogeneous term of
the second row has supremum at least $c V(\Delta)$ at exit.
The second line of \eqref{e:tworows} and \eqref{e:twoends}
give
\[
     V(\Delta)\le\mathsf B\big(d_2(\Delta)+U_*(\Delta)W_b(\Delta)\big)
                   \le\mathsf B U_*(\Delta)W_b(\Delta).
\]
This proves $\rho w_+\ge\mathsf B^{-1}$ and hence the length
bound.
\end{proof}

The forward proof also works starting at an intermediate
time with starting row bounds $\mathsf B U,\mathsf B V,
\mathsf B W_b$ there. The homogeneous term in the third row
then starts at that time. More generally the left inequality
of \eqref{e:twoends} suffices if we start at a free time
with the indicated weights and with the same integrated
control on the diagonal coefficients.

\subsection{One location for all the comparisons}

We make a finite selection of rows at specified times. These
include the two inactive rows at every centre, and may include
the three rows at an initial free time. For each one in turn,
near its maximum on the current ball take a subball of radius
$\mathsf B^{-1}$ on which its length is at least one third
of that maximum. This is possible by \eqref{e:drelative}.
Only a fixed finite number is used. On the final ball each
of the selected lengths is comparable to its own supremum
there. Reapply Lemma~\ref{l:twoends} on this ball. Choose
$x_*$ inside with room for the $20r$ ball. By taking the
original radius exponent $\lambda'>\lambda$ in
Section~\ref{s:regularity-local} this choice has the required distance
from $o$.

Use $y=(x-x_*)/r$. From now on in the comparison of the two
solutions define $a,b$ and the right endpoint size in
$\rho$ using the selected reference suprema divided by $r$.
The pointwise lengths of the selected rows still have these
scales, including on every smaller ball. Under this rescaling
$U$ acquires $r^{-2}$, $V,W_b$ acquire $r^{-1}$, $v$ stays
unchanged and $w,\rho$ acquire $r^{-2},r$ respectively.
Thus the estimates \eqref{e:refthree} and \eqref{e:forward}
still hold, and we now have
\begin{equation}\label{e:gain}
           \rho\le\mathsf B r,\qquad
           \rho w_+\ge(\mathsf B r)^{-1},\qquad
                            w_+\ge\mathsf B^{-1}r^{-2}.
\end{equation}
For example, the $U v$ term in the first row upper bound
only increases relative to the row. In the following $d$ is
the fixed exponent in $r=e^{-dR}$.

We record the range of the weights on the intervals in use.
On a complete epoch $p\Delta=O(R)$, so $b\ge e^{-C R}$
by \eqref{e:rho}. At the start of a truncated epoch the same
lower bound holds, with $C$ independent of $D_0$. At bounded
depth ratios use the determinant, and at unbounded ratios
the third row is the slow one. Use \eqref{e:slowlower}
and the preceding integrated bound up to this centre.
Thus $w$ and $w^{-1}$ are bounded by $e^{C R}$ throughout
each interval used. On complete epochs this holds also for
$\rho,\rho^{-1}$.

The rows and their weights in very deep parts have one
additional scale. In crossing from bounded to unbounded
depth ratio, if $u\to1$ then $U$ is the slow weight and
$V,W_b$ are fast. If $u\to\infty$, $W_b$ is slow and $U,V$
are fast. In subsequent epochs at unbounded depth ratios the
latter order persists. In either case the slow weight and the
two fast weights multiplied by $e^T$ lie between $e^{-C R}$
and $e^{C R}$. Indeed the slow $g_i$ has integral $O(R)$,
and each fast $g_i$ has integral $T(t)-T(0)+O(R)$ by
\eqref{e:fastassumptions}. At an already deep left centre
$a$ includes the factor $e^{-T(0)}$. This proves the
assertion and justifies relative differentiation with these
weights by Section~\ref{s:directions}. The possibly much
smaller $v$ will be used only as an upper bound away from
the left end.

\subsection{Growth of the inverse speed}

One can test boundedness of the number of transitions
per era by following a single speed. The test compares
$m=-\log\|D(t,o)\|_{\op}$ at times of fixed ratio.

\begin{theorem}\label{t:contractiongrowth}
Under \eqref{e:speed} and \eqref{e:osc}, the following
conditions are equivalent.
\begin{enumerate}
\item For some $K>1$ and $\epsilon>0$, eventually
               $m(Kt)\ge(1+\epsilon)m(t)$.
\item $m\asymp T$.
\item $Z\asymp T$.
\item Either $h_\infty>0$ or the era digits are bounded.
\end{enumerate}
Each condition implies \eqref{e:recovery}, and then
the first holds for every fixed $K>1$ with a suitable
$\epsilon>0$.
\end{theorem}

\begin{proof}
We first show that the time comparison implies
$th\lesssim m$ at $o$. For any unit covector $v$ attaining
$\|D\|_{\op}$ at time $t$ let $f=Dv/|Dv|$. By the calculation
before \eqref{e:minrate}, the rate $g=f^tGf$ satisfies
$g(s)\ge g(t)-\cE(s)$ on $[t/2,t]$. Its integral there
is at most $m(t)$ since $|D(t/2,o)v|\le1$. Hence
\[
                      z(t)\le g(t)\le C m(t)/t .
\]
Thus $P=th/m$ is bounded along a sequence by \eqref{e:zgap}.
Fix a large $A$ above that bound and consider any interval
$[a,t]$ with $P(a)=A$ and $P\ge A$. We can assume
$t\ge 2Ka$, since otherwise $P(t)\le 3KA$ by the near
monotonicity of $h$.

On this interval $z\le Ch/A$, so the least eigenline of
$\bar G$ has gap at least $h/2$ by \eqref{e:transgap}.
Its unit vector $e$ satisfies $e'=\cE$ by
$[\bar k,\bar n]=\cE$ and \eqref{e:averaged}. As in
\eqref{e:zgap}, $l=e^t\bar n e$ satisfies
$l'=-2(h-z)l+\cE$. For $2a\le s\le t$ integration from
$s/2$ gives $l(s)=\cE(s)$ since
$\int_{s/2}^s h\gtrsim s^\beta$. Thus the least eigenvalue
of $\bar G$ has derivative $\cE(s)$ and
$z(s)=z(2a)+\cE(a)$ on this whole interval.

At $2a$ a unit top left singular vector $f$ has
$|e^t f|\ge1/2$ by the gap and the bound on $g$.
The propagator
\[
       F(s)=\exp\left(\int_{2a}^s z\right)
                       D(s,o)D(2a,o)^{-1}
\]
has norm at most one and $(e^t F)'=\cE(s)$.
Applying it to $f$ gives
\[
          m(s)=m(2a)+\int_{2a}^s z+O(1).
\]
The increase at $s=2Ka$ now gives $a z(2a)\gtrsim m(2a)$.
Consequently $m(t)\gtrsim t z(2a)$, while
$h(t)\le h(a)+\cE(a)\lesssim A z(2a)$. This bounds $P$
everywhere at late times. Integrate $h\lesssim m/t$
over successive intervals $[K^{-i-1}t,K^{-i}t]$ and
sum the geometric series to get $T\lesssim m$.
The reverse bound follows from the determinant.

Suppose now $m\asymp T$. Lemma~\ref{l:blocks} gives
$\limsup Z/T>0$, so \eqref{e:ordered} gives \eqref{e:start}
on a sequence of slices. Hence \eqref{e:recovery} holds.
In the oscillatory case any successive centres with
$T_{i+1}=O(T_i)$ now satisfy
\[
                  p_i\Delta_i\gtrsim T_i.
\]
Indeed on a common inner ball of radius $e^{-o(T_i)}$
all rows are $O(e^{-cT_i})$ for some $c>0$, and all fixed
derivatives in the labels cost $e^{o(T_i)}$. Time and
inverse spectral gaps cost at most powers of $T_i$.
These are the estimates of Lemma~\ref{l:twoends} at
$R=T_i$, giving the claim by \eqref{e:rho}.
In particular \eqref{e:length} bounds both $u_i$ and
$(u_i-1)^{-1}$ for such pairs.

If the next era starts with $U\to\infty$, take $t_i=s_j$
at the preceding end. Up to $t_{i+1}$ we have
$h\gtrsim r_j$ in the notation of
Proposition~\ref{p:leastintegral}, since $r_{j+1}U^2=r_j$.
Then \eqref{e:weakline} gives
\[
   T_{i+1}\lesssim m(t_{i+1})
                \lesssim T_i+U^{-2}T_{i+1}.
\]
Thus $T_{i+1}=O(T_i)$, contradicting $(u_i-1)^{-1}=U$.

Finally in the fourth case $z\gtrsim h$ by the models in
Proposition~\ref{p:dynamics}, giving $Z\asymp T$ and hence
$m\asymp T$ by contraction. In the oscillatory case
the same spacing estimate gives $T_{i+1}\ge(1+c)T_i$
for some $c>0$. Thus $h$ varies by at most a bounded factor
between depths $T/2$ and $T$, by the bounded number of
transitions and \eqref{e:typeII}--\eqref{e:free}.
This holds also for $h_\infty>0$. Therefore $th\gtrsim T$,
and $m'\ge z\gtrsim m/t$ almost everywhere, giving the
first condition.
\end{proof}
\section{Two brackets and a second derivative of the lapse}\label{s:momentum}

We next identify the variable that carries a perturbation from
one expanding direction to the next. The calculation uses the
constraint equations on just one slice. Keep the notation of
Section~\ref{s:directions} in principal axes, and put
\[
 P=n_1=c_{23}{}^1,\qquad Q=n_2=c_{31}{}^2,\qquad
                Z=D_1,\quad Y=D_2,\quad X=D_3 .
\]
Assume $P\ne0$ and write $p_P=\log|P|$. Use $\beta_{ij}$
for the expression on the right of \eqref{e:moment}, also
when the momentum constraint has yet to be imposed.

\subsection{An exact elimination}

Two of the momentum equations and the volume relation allow
us to eliminate $Z$,
\begin{equation}\label{e:eliminate}
 \begin{aligned}
          P&=\alpha e^{-2\ell}\det([Y,X],Y,X),\\
     \cU=P Z&=[Y,X]+\beta_{32}Y-\beta_{23}X .
 \end{aligned}
\end{equation}
Indeed the bracket decomposition gives the second equality,
and the determinant of $D$ gives the first. Conversely these
formulas produce the required determinant and impose
\eqref{e:moment} in directions 2 and 3, for prescribed
$Y,X,\ell,\lambda_i$ with the displayed determinant nonzero.
Define
\[
 \mathcal J=\frac{-\cU G_1+(\lambda_2-\lambda_1)
              (\Div_\alpha\cU-\cU p_P)-2\lambda_2\cU\ell}
                         {\lambda_3-\lambda_2}.
\]
This is $P\beta_{13}$. The remaining momentum equation is the
following vector identity,
\begin{equation}\label{e:double}
      [X,\cU]-(X p_P+\beta_{31})\cU+\mathcal J X=P Q Y .
\end{equation}
In fact the $Z$ coefficient is already zero on subtracting the
two sides by the equation in direction 3. The $Y$ coefficient
defines $P Q$. Only the $X$ coefficient remains to be imposed.

Make the change
\begin{equation}\label{e:sliceshift}
              \widetilde X=X,\qquad
        \widetilde Y=Y+\vartheta X,\qquad
                    \widetilde\ell=\ell+\psi ,
\end{equation}
allowing the velocities to change too. Then
$\widetilde P=P e^{-2\psi}$, exactly. With the new velocities
prescribed, $\widetilde P\widetilde Q$ is independent of
$\vartheta$ and the remaining equation for $\vartheta$ is a
linear ordinary differential equation along $X$, with highest
order term $-X^2\vartheta$.
To see this use the old basis $\cU,Y,X$. We have
\begin{equation}\label{e:changeU}
 \begin{aligned}
  \widetilde{\cU}&=\cU+\mu Y+\zeta X,\qquad
  \mu=\widetilde\beta_{32}-\beta_{32},\\
  \zeta&=-X\vartheta+\widetilde\beta_{32}\vartheta
                       -\widetilde\beta_{23}+\beta_{23}.
 \end{aligned}
\end{equation}
Here $\widetilde\beta_{31},\widetilde\beta_{32}$ are independent
of $\vartheta$. In $\zeta$ the coefficient of $X\vartheta$ is
$-(\widetilde\lambda_3-\widetilde\lambda_2)/
(\widetilde\lambda_3-\widetilde\lambda_1)$ by the divergence
of $\vartheta X$. In \eqref{e:double} every change due to
$\vartheta$ is along $X$. The coefficient just computed
is multiplied by $1+(\widetilde\lambda_2-\widetilde\lambda_1)/
(\widetilde\lambda_3-\widetilde\lambda_2)$ at the second
derivative, giving $-1$.

There is a cancellation of mixed second derivatives of $\psi$.
For brevity use the current velocities without tildes and set
\begin{equation}\label{e:C3}
     C_3=\frac{-2\lambda_1}{\lambda_2-\lambda_1},
           \qquad C_2=\frac{-2\lambda_1}{\lambda_3-\lambda_1}.
\end{equation}
In the current basis the derivative terms of the lapse in
$\cU$ are $C_3(X\ell)Y-C_2(Y\ell)X$. In the left side of
\eqref{e:double} the mixed second derivative therefore has
coefficient
\[
       -C_2+\frac{\lambda_2-\lambda_1}{\lambda_3-\lambda_2}
                             (C_3-C_2)=0 .
\]
Commuting $X,Y$ here adds first derivatives only. Thus all
the second derivatives of $\psi$ occur in the single term
$C_3(X^2\psi)\widetilde Y$ when using
\eqref{e:sliceshift}. In particular they disappear from the
equation obtained on subtracting
$\widetilde P\widetilde Q\,\widetilde Y$.

\subsection{Reading the change without inverting a frame}

Let $a,b>0$ and put $\bar Y=Y/a$, $\bar X=X/b$.
Suppose these normalized rows, the reciprocals of their
lengths, $\lambda_i,\ell,\log\alpha,p_P$ and the reciprocals
of the gaps have $\mathsf B$ bounds. In this calculation
assume all their positive spatial derivatives are $E$.
Then in the same spatial derivatives
\begin{equation}\label{e:oldU}
              \cU/(ab)=E,\qquad
          P Q/b^2=E,\qquad P n_3/a^2=E .
\end{equation}
The first bound follows by dividing \eqref{e:eliminate} by
$ab$, the next by dividing \eqref{e:double} by $ab^2$ and
using the lower bound on $|\bar Y|$. Exchange indices 2 and
3 with a sign adjustment for the third bound.

Consider a second set of constrained data with the same
density and take the difference $\delta$ in principal axes.
For $\epsilon>0$ exponentially small, suppose
\begin{equation}\label{e:doubleinput}
 \delta\bar X,\ \delta\bar Y,\ \delta\lambda_i=E\epsilon,
       \qquad |\delta\ell|+|\delta p_P|\le\mathsf B\epsilon
\end{equation}
including the required derivatives. Then
\begin{equation}\label{e:readout}
               \frac{\delta(P Q)}{b^2}
                    = C_3\bar X^2\delta\ell+E\epsilon .
\end{equation}
Here the two data sets can be arbitrary subject to the
estimates. Indeed use the normalized vector identity as in
\eqref{e:oldU}. Terms containing a positive derivative of
an original coefficient, a factor $\cU/(ab)$, or two
differences cost $E\epsilon$. This includes the derivatives
of $\delta p_P$ since they are multiplied by $\cU/(ab)$.
The only surviving terms have two derivatives of
$\delta\ell$ and have just been computed. The vector
remainder of size $E\epsilon$ is projected against $\bar Y$
and divided by $|\bar Y|^2$. This proves \eqref{e:readout},
even when the normalized rows are nearly parallel. In the
free velocities \eqref{e:rates}, $C_3=2u/(2u-1)$ is between
one and two.
\section{Response through a curvature transition}\label{s:regularity-phase}

Centre a transition at $t_0$ and write
\[
              z=2\omega(t-t_0),\qquad \omega=qu .
\]
Use the two sections $z_\pm=\pm\sigma R$, for sufficiently
small fixed $\sigma>0$. On a complete epoch the sections
from adjacent centres are in the right order by
\eqref{e:rho}, since $p\le\omega$ and both section times
are at distance at most $\sigma R/(2p)$ from their respective
centres. Here $p$ is the positive velocity between the centres.
Where the string begins or ends we need only the part of
a transition within the time interval being used.

Consider the reference solution and, when taking differences,
a second solution with aligned Fermi components of $W$ within
$\cP$ of the first. We assume the estimates of
Proposition~\ref{p:fast} for both, and a common density.
These hypotheses will follow from the test in
Theorem~\ref{t:local}. Use the numbering of the transition
under consideration, with first axis active. The model for
both is \eqref{e:typeII} to accuracy $\cP$ on $[z_-,z_+]$.
Indeed outside the central part this follows by using the
corresponding free matrix there. The same holds for the
diagonal entries in the frames of Section~\ref{s:directions},
including the bridges.

Put $P=n_1$, $l=k_{11}$ in the working frame, and set
\begin{equation}\label{e:phasequant}
    A_*=(l^2+P^2/4)^{1/2},\qquad
    F=\arsinh(-2l/|P|),\qquad l=-A_*\tanh F,\quad
                            |P|=2A_*\sech F .
\end{equation}
In this section $F$ is the phase itself. Let $a_0,b_0$ be
the sizes of the inactive rows $Y,X$ of the reference solution
at the centre, using the selection in Section~\ref{s:regularity-lengths}.
Define
\begin{equation}\label{e:ab}
             a=a_0 e^{-qu^2(t-t_0)},\qquad
             b=b_0 e^{-q(t-t_0)} .
\end{equation}

\subsection{Single-solution bounds and differences}

For the reference solution, throughout the transition,
\begin{equation}\label{e:phaseone}
 \begin{gathered}
    |Y|/a,\ |X|/b=\mathsf B^{\pm1},\qquad
                    F=z+\cP,\quad A_*=\omega+\cP,\\
    |P(z_\pm)|\asymp \omega e^{-\sigma R}.
 \end{gathered}
\end{equation}
We use the selected ball so that the row comparisons hold
pointwise at the centre. They will imply in particular that
$a,b$ are exponentially small. All single-solution estimates
can first be made in the original labels and then on the
$y$ ball.

We detail the equations that improve the stopping condition
and control the errors for two solutions. Allow provisionally
\[
       |P|\ge e^{-2\sigma R},\qquad
       |Y|/a,\ |X|/b\ \in[e^{-\sigma R},e^{\sigma R}]
\]
for each solution. For a difference scale
$e^{-C'R}\le J\le e^{-c'R}$, $c',C'>0$, let $\mathcal N$ be
one plus the supremum of the absolute values of
\[
   J^{-1}\big(\delta k_{ii},\delta n_i,\delta\ell,
                                      \delta Y/a,\delta X/b\big)
\]
over the portion being compared, including the two values
at each frame change. We shall use
\begin{equation}\label{e:phaseeq}
 \begin{gathered}
       G_2',\ G_3',\quad l'+P^2/2,\quad P'-2lP,\quad
                             A_*^2-G_2G_3=O(e^{-c_0R}),\\
       Y'+G_2Y=a\,O(e^{-c_0R}),\qquad
       X'+G_3X=b\,O(e^{-c_0R}).
 \end{gathered}
\end{equation}
Here $G_i$ means the diagonal entry also on a bridge.
The differences of all the errors have the same bounds
times $J\mathcal N$. At a frame change the jumps of the
evolving quantities have these error bounds. The constant
$c_0>0$ stays bounded away from zero for sufficiently small
$\sigma$.

We prove these claims. On the separated parts
\eqref{e:eliminate}, or \eqref{e:bracketcost}, and then
the bracket identities for $[X,Z],[Z,Y]$ yield
\begin{equation}\label{e:phaseodd}
    |Z|\le\mathsf B e^{C\sigma R}ab,\qquad
    |n_2|\le\mathsf B e^{C\sigma R} b^2,\qquad
    |n_3|\le\mathsf B e^{C\sigma R} a^2 .
\end{equation}
For the differences use \eqref{e:eliminate} for $Z$ and
subtract the vector identities for $n_2Y,n_3 X$, projecting
on the corresponding reference row. The bounds
\eqref{e:phaseodd} acquire just the factor $J\mathcal N$,
allowing $C$ to increase. For example the derivative of
$\delta Z$ is bounded after estimating its value by
\eqref{e:regularity-relative}. All costs $e^{C\sigma R}$ in these
computations are from a fixed finite number of operations,
including division by $P$ and by the two normalized row
lengths. In the deep part the third row is slow on a
transition, $a$ contains $e^{-T}$, and
\eqref{e:fast} supplies precisely the factors $e^{-T}$
for $Z,Y$ and $e^{-2T}$ for $n_3$. This applies also to
\eqref{e:ab}, since on a half transition the two inactive
rates have the same integrals to within $O(1)$ as their
adjacent free rates. The first transition with bounded $T_i/R$
and large $u_i$ may itself extend to large depth on its
outgoing tail. Its third direction is again the slow one there.
Thus all uses of \eqref{e:regularity-relative} have the required lower
threshold for the proposed bound.

Equation \eqref{e:phaseeq} now follows on separated parts
from \eqref{e:weights}, \eqref{e:axes} and the scalar
constraint \eqref{e:regularity-constraints}. In particular
$|k|^2-h^2=2(l^2-G_2G_3)$ for diagonal $k$. The terms in the
equations for $Y,X$ other than diagonal propagation are bounded
by $\mathsf B e^{C\sigma R}$ times $ab^2,ba^2$, respectively,
up to additional terms containing the row itself times the
square of a small row. The same proof applies to differences,
by substituting the bound with factor $J\mathcal N$ on one
factor of each product in turn.

\subsection{The error on a bridge}

For completeness we give the difference argument at a
coincidence. Use the three signs in
Section~\ref{s:directions} with weights
\[
                     s_1=ab,\qquad s_2=a,\qquad s_3=b .
\]
In the temporary bounds $a,b$ are at most $e^{-(\eta-\sigma)R}$
if all rows are at most $e^{-\eta R}$. The weights vary only
by bounded factors on the bridge, and
\[
           s_2s_3/s_1=1,\qquad
           s_1s_3/s_2=b^2,\qquad s_1s_2/s_3=a^2 .
\]
By \eqref{e:rowsource} the first row is bounded by
$\mathsf B e^{C\sigma R}s_1$ from its entrance value.
Thus all the variables of sign $\sigma_i$ have bounds
$\mathsf B e^{C\sigma R}s_i$, by the bridge argument of
Section~\ref{s:directions}. This includes spatial derivatives
needed in the equations. For $n_2,n_3$ use \eqref{e:regularity-bracket}
itself. Apart from the diagonal growth, the terms in the
equation for $n_i$ are products of two members of the same
group $j\ne i$, counting a directional derivative as one row.
This proves \eqref{e:phaseodd} including on the bridge.

For each sign let $L_i$ be the supremum of the row difference
divided by $Js_i$, and $M_i$ the corresponding supremum for
the other members of the group, namely the off-diagonal
entries of $k,B$ and the component of $A$. Put
$M=\sum_i(L_i+M_i)$. Then $L_2,L_3\le\mathcal N$. Using
$C_\sigma=\mathsf B e^{C\sigma R}$, with a fixed finite
number of changes to $C$, the equations give
\begin{align*}
 L_1&\le C_\sigma(\mathcal N+M_2+M_3),\\
 M_i&\le C_\sigma(\mathcal N+L_i)
                      +C_\sigma(s_j s_l/s_i)M,\qquad \{i,j,l\}=\{1,2,3\}.
\end{align*}
In the last term only $L_j,L_l,M_j,M_l$ are needed.
Indeed in $D_1'=-G_{1a}D_a$ the only same-group propagation
is the bounded diagonal coefficient. For the fields in
\eqref{e:regularity-sym}, the same-sign linear reactions also have
bounded coefficients, already integrated on the bridge.
A row differentiating a diagonal field costs the first group
of terms in the $M_i$ estimate. All other differentiated
terms have the two different signs $j,l$, so one uses
\eqref{e:regularity-relative} on the differentiated difference with
the weight of its own group. The same rule applies to the
remaining quadratic products. Entrance bounds are given by
\eqref{e:axisb}, \eqref{e:eliminate} and the separated
difference estimates. Thus $M_2+M_3\le C_\sigma\mathcal N+
C_\sigma(a^2+b^2)M$. Substitution in the two estimates for
group 1 gives $M\le C_\sigma\mathcal N$ by absorption.
In particular the bounds for $n_2,n_3$ and their differences
follow with the same factors as on the separated parts.

The diagonal terms in \eqref{e:regularity-R} and \eqref{e:regularity-bracket}
now yield \eqref{e:phaseeq} on the bridge. Besides the displayed
terms, they contain a small diagonal bracket or two like
nontrivial signs. The scalar constraint has the additional
squares of the mixed entries of $k$. The change at the end
of the bridge preserves these estimates. For the off-diagonal
entries of the rotation use the projector formula of
Section~\ref{s:directions} and its difference. The diagonal
entries differ from one quadratically in off-diagonal entries
by orthogonality. For the bracket the additional rotation
terms in a diagonal entry are products of a row and a
derivative of an off-diagonal rotation of matching sign,
or higher products with the same bound. This gives the
stated jump estimates. It proves \eqref{e:phaseeq}
with all its difference bounds.

\subsection{Phase integration}

The model gives $A_*=\omega+\cP$ with polynomially bounded
reciprocal. Under the provisional bounds the preceding
equations imply
\begin{equation}\label{e:Fdot}
              A_*'=O(e^{-c_1R}),\qquad F'=2A_*+O(e^{-c_1R}).
\end{equation}
The errors and jumps again have differences bounded by
$J\mathcal N$ times these bounds. Indeed
$F'=-(l'-lP'/P)/A_*$, so the calculation requires only
fixed powers of $e^{2\sigma R}$. Across a jump use the
smooth difference formula for \eqref{e:phasequant}, since
the changes are much smaller than $|P|$. Decrease $\sigma$
so $c_1>0$ is uniform. For the reference solution integrate
from the centre, where $F=\cP$. This gives $F=z+\cP$,
hence the strict improvement on $|P|$. The integrals of
$G_2-qu^2,G_3-q$ are $\cP$ by the model. Dividing the row
equations by $a,b$ and integrating improves the other two
provisional bounds as well. This proves \eqref{e:phaseone}
by continuation in either direction.

In $y$ coordinates the reference $Y/a,X/b,\log|P|$ have
positive order derivatives $E$ at both sections. Use
\eqref{e:drelative} on the selected original ball followed
by multiplication by the appropriate power of $r$.
For $P$ use \eqref{e:phaseone} and
\eqref{e:regularity-relative} on the same ball. The same arguments hold
at interior phases, using the ratio bound for $|P|$ pointwise
from \eqref{e:phasequant}.

\begin{lemma}[Transfer of the incoming bracket]\label{l:phase}
In the setting above suppose that at $z_-$ the two values
of $P$ have the same sign, and in $y$ coordinates
\begin{equation}\label{e:phasein}
    \delta\log|P|=J(\phi+E),\qquad
             \delta\ell,\ \delta\lambda_i,\ \delta Y/a,\ \delta X/b=EJ
\end{equation}
where $\phi$ and its fixed order derivatives are $\mathsf B$.
At $z_+$ we have
\begin{equation}\label{e:phaseout}
 \begin{gathered}
    \delta\ell=J(\phi+E),\qquad
          \delta\lambda_i,\ \delta Y/a,\ \delta X/b=EJ,\qquad
                    \big|\delta\log|P|\big|\le\mathsf B J .
 \end{gathered}
\end{equation}
The estimates at the sections include every fixed spatial
order, provided the initial estimates do.
\end{lemma}

\begin{proof}
Starting at the left, the argument for \eqref{e:phaseone}
applies also to the second solution. Its initial phase is
within $\mathsf B J$ of the first, and its model error
in $A_*$ and the two inactive rates is $\cP$. This closes
the provisional bounds independently of $\mathcal N$.

At the left, $\delta G_2,\delta G_3,\delta A_*=EJ$ and
$\delta F=J(\phi+E)$ by \eqref{e:phasequant}, since
$\tanh F=-1+E$. Thus throughout, by \eqref{e:phaseeq}
and \eqref{e:Fdot},
\[
       \delta G_2,\delta G_3,\delta A_*=EJ\mathcal N,\qquad
               \delta F=J\phi+EJ\mathcal N .
\]
Integrate the inactive row equations. The two normalized
differences are $EJ\mathcal N$. Since
$\ell'=-G_2-G_3-l$, we have from any starting point $v$
\begin{equation}\label{e:cosh}
 \ell(t)-\ell(v)=-\int_v^t(G_2+G_3)\,\dd s+
             \tfrac12\log\frac{\cosh F(t)}{\cosh F(v)}+E,
\end{equation}
with difference of the errors $EJ\mathcal N$.
Use \eqref{e:phasequant} to recover $l,P$ and the two
remaining velocities from $G_2,G_3,l$. Together with the
difference bounds in \eqref{e:phaseodd} this gives
$\mathcal N\le\mathsf B+E\mathcal N$.
At the right endpoint the derivative of $\tanh F$ is $E$.
The two endpoint derivatives of $\log\cosh F$ are
$-1+E,1+E$. The formulas now give \eqref{e:phaseout}.

For derivatives apply \eqref{e:regularity-relative} to the remainders
at the sections, dividing first by the indicated spatially
constant row sizes or phase scales where appropriate.
For the logarithms one can first do this for $P$ divided
by $e^{-\sigma R}$, whose reciprocal has a $\mathsf B$
bound by \eqref{e:phaseone}, and then take the logarithmic
difference. These uses of interpolation cost no fixed
fraction of the exponent.
\end{proof}

There is a second starting condition of interest. Suppose
we start on either tail with $|F|\to\infty$, $|F|=o(R)$,
and
\begin{equation}\label{e:seedin}
 \begin{gathered}
  \delta\ell=J\phi+EJ,\qquad
  \delta\log|P|=-2J\phi+EJ,\qquad |\delta l|\le\mathsf B J,\\
             \delta G_2,\ \delta G_3,\ \delta Y/a,\ \delta X/b=EJ ,
 \end{gathered}
\end{equation}
using the same signs of $P$ and the same branch of $l$.
Then $\delta A_*=EJ$ initially by the scalar constraint
in \eqref{e:phaseeq}. Here the separated estimates
\eqref{e:phaseodd} use just the instantaneous differences
of $P,\lambda_i,\ell,Y/a,X/b$, all bounded by $\mathsf B J$.
Consequently the initial $\delta F$ equals
$2J\phi/\tanh F(v)+EJ$. Formula \eqref{e:cosh} proves
\eqref{e:phaseout} with $\phi$ replaced by
$\phi/\tanh F(v)$. In this factor the reference phase can
be evaluated at one point whenever its spatial variation is
$E$, as on the outgoing tail at $z=R^\nu$.
\section{Amplification between transitions}\label{s:flight}

We now follow a perturbation through a free interval. We
will only need the two solutions to have $\cP$ difference
in $W$ in aligned Fermi frames on the ball of comparison.
The growing component at the right end will be calculated
to a relative accuracy much better than this assumption.
All spatial orders refer to $y$ derivatives. Use
\eqref{e:rates}--\eqref{e:weightprod} in the order of the
left centre. Set
\begin{equation}\label{e:flighttime}
       s=\frac{\sigma R}{2\omega},\qquad
       t_-=\Delta-\frac{\sigma R}{2p},\qquad
       f=1+w,\quad j=1+\rho w .
\end{equation}
The two times correspond to the right section of the first
transition and the left section of the next. Take
$\sigma<d/4$ sufficiently small for Section~\ref{s:regularity-phase}.
By \eqref{e:gain},
\begin{equation}\label{e:flightends}
   w(s)=E,\qquad w(t_-)=w_+e^{-\sigma R},\qquad
            w(t_-)^{-1}+(\rho w(t_-))^{-1}=E .
\end{equation}
In a truncated epoch put $t_-=D_0R/p$, $\rho=1$ and use
\eqref{e:forward} instead of \eqref{e:refthree}. In this
case require $D_0$ large enough that $w(t_-)^{-1}=E$
and use both solutions through the extra time $R/p$.

Assume the estimates of Proposition~\ref{p:fast} for both
solutions. In particular each has exponentially small rows
in this chart. The reference rows have the upper bounds of
Section~\ref{s:regularity-lengths}. At $s$ assume the two-sided
reference estimates there for $Y/V,X/W_b$ and
$|P|/v$, with ratios $\mathsf B^{\pm1}$, and positive
derivatives of $Y/V,X/W_b,\lambda_i,\log|P|,\ell,\log\alpha$
of size $E$. These estimates follow from
\eqref{e:phaseone} on the outgoing section. On $[s,t_-]$
both solutions have separated spectra with
$\lambda_i=\lambda_i^0+\cP$, in their own principal frames.

\begin{proposition}\label{p:flight}
Suppose at $s$, for $e^{-C'R}\le\epsilon\le e^{-c'R}$
and $\phi$ bounded by $\mathsf B$ in each fixed order,
\begin{equation}\label{e:flightin}
 \begin{gathered}
 \delta\ell=\epsilon(\phi+E),\qquad
             \delta\lambda_i,\ \delta Y/V,\ \delta X/W_b=E\epsilon,\\
   P\widetilde P>0,\qquad
                   \big|\delta\log|P|\big|\le\mathsf B\epsilon,
                  \qquad n_3,\widetilde n_3=E .
 \end{gathered}
\end{equation}
Let $e$ be the unit direction of $X(s)$ at any reference
point of the ball. Then at $t_-$
\begin{equation}\label{e:flightout}
 \begin{aligned}
 \delta Q&=\epsilon w(t_-)
                  \big(C_*\partial_e^2\phi+E\big),\\
 \delta\ell,\ \delta\lambda_i,\ \delta n_1,\ \delta n_3,\
           \delta Z/(\rho U),\ \delta X/W_b&=E\epsilon w(t_-)
 \end{aligned}
\end{equation}
for a spatial constant $C_*$ with $|C_*|=\mathsf B^{\pm1}$.
The estimates include fixed spatial derivatives. No smallness
assumption on $\epsilon w(t_-)$ is made.
\end{proposition}

\subsection{Errors in the free motion}

The smallness used in the proof first comes from each
solution separately. On the free interval all $n_i$ are
$E$. For the two decaying components use
\eqref{e:axes}, \eqref{e:weights} and their left values.
For $Q$ integrate backwards from
$\Delta-\sigma R/(4p)$, using just a bounded value there.
The second velocity is at least $p/2$ throughout, including
the extra part, and the forcing is $E$. In the truncated
case use the extra $R/p$ in precisely this argument.
The rates therefore satisfy
\[
                         G_i'=E .
\]
Since the velocities start with oscillation $E$, they
retain it, as does $\ell$ by integration. By
\eqref{e:regularity-relative} their positive derivatives are $E$.
In particular the diagonal growth factors for each of the
two solutions after removing the constant free rates differ
from one by $\cP$ and vary in space by only $E$.

Apply \eqref{e:oldU} and \eqref{e:readout} with $a,b$ there
equal to $V(s),W_b(s)$. Since $W_b^2=vw$, at $s$ we have
\begin{equation}\label{e:qstart}
 \begin{aligned}
  |\delta Z|&\le\mathsf B\epsilon U,\qquad
                 \delta n_1,\delta n_3=E\epsilon,\qquad Q/w=E,\\
  \frac{\delta Q}{\epsilon w}
       &=\frac{C_3 v}{P}\frac{|X|^2}{W_b^2}\partial_e^2\phi+E .
 \end{aligned}
\end{equation}
Here $\delta Z$ follows from \eqref{e:eliminate} using
$V W_b=vU$. For $n_3$ exchange the two inactive directions
and use $V^2/v=a^2 e^{-2up t}$. In the second line the
term containing $Q\,\delta P$ is smaller by \eqref{e:oldU}.
We can take the coefficient at one point since the normalized
row and scalar derivatives are $E$. Its modulus and reciprocal
are $\mathsf B$ by \eqref{e:C3}.

Starting the forward part of Lemma~\ref{l:twoends} at $s$
gives row bounds $\mathsf B(U,Vf,W_b)$ for the second
solution. For the reference we can use
$\mathsf B(U j/f,Vj,W_b)$, since
\begin{equation}\label{e:regularity-products}
 \begin{gathered}
   f(\rho+v)\le C j,\qquad j\le f,\qquad
   vf=v+W_b^2=E,\qquad \frac{UV f}{W_b}
                         =a^2 e^{-2up t}+U^2=E,\\
        U,\ Vf,\ W_b=E,\qquad
                 \frac{f}{w}(W_b^2+U^2)=E .
 \end{gathered}
\end{equation}
For the last bound use $U^2/w=a^2 e^{-2(g_1+p)t}$.
These estimates hold throughout $[s,t_-]$. For the reference,
\begin{equation}\label{e:qsmall}
                               Q f/w=E .
\end{equation}
Indeed $Q=E$ already. Divide its equation in \eqref{e:axes}
by $w$ and integrate from \eqref{e:qstart}. The forcing
divided by $w$ is $E$ by \eqref{e:weights} and
\eqref{e:regularity-products}, and the integrated rate error is $\cP$.

\subsection{The nonlinear difference}

Let $N_0$ be one plus the supremum ratio of
$\delta(\lambda_i,n_i,\ell)$ to $\epsilon f$.
Let $N_1,N_2,N_3$ be one plus the respective supremum
ratios of $\delta Z,\delta Y,\delta X$ to
\[
             \epsilon Uj,\qquad\epsilon V f j,\qquad
                                             \epsilon W_b f .
\]
Write $N_*=\sum_{i=0}^3 N_i$. All suprema are over
$[s,t_-]$ and the working ball. By the scale bounds at
the end of Section~\ref{s:regularity-lengths}, \eqref{e:regularity-relative}
can be applied to differences with these weights. In
particular all differentiated coefficients in
\eqref{e:weights} can be estimated in this way before
integrating the difference equations.

Here are the product estimates we need,
\begin{equation}\label{e:rotationdiff}
 \begin{aligned}
 |\delta R_{12}|&\le\mathsf B\epsilon W_b f(N_0+N_3+|E|N_*),\\
 |\delta R_{23}|&\le\mathsf B\epsilon U j(N_0+N_1+N_3+|E|N_*),\\
 |\delta R_{13}|&\le\mathsf B\epsilon V f j N_*,\\
 |\delta F_2|&\le\mathsf B\epsilon f(W_b^2+U^2)N_*,\\
 |\delta F_1|+|\delta F_3|+\sum_i|\delta J_i|
                            &\le |E|\epsilon f N_* .
 \end{aligned}
\end{equation}
For details, the three rotations have respectively the row
factors
\[
             (X, ZY),\qquad (Z,YX),\qquad (Y,ZX),
\]
allowing derivatives of any factors. When a scalar coefficient
takes the difference, keep the reference row factors. The
reference rotation bounds in this order are
$\mathsf B(W_b,U j/f,Vj)$, and the other bounds are
$\mathsf B(W_b,U,V f)$. In the first pair
$\delta(ZY)$ costs at most $\mathsf B\epsilon U V f j N_*$,
smaller than $\epsilon W_b f N_*$ by \eqref{e:regularity-products}.
In the second use
$(\delta Y)\widetilde X+Y\delta X$ with cost at most
$\mathsf B\epsilon V W_b f j N_*$, again gaining $vf$.
In the third use $(\delta Z)\widetilde X+Z\delta X$,
which costs at most $\mathsf B\epsilon U W_b j N_*$
and $U W_b=Vw$. These bounds prove the first three lines.
For $F_2$ the terms have the sign of a common missing
index in their two factors, either 1 or 3, as seen in
\eqref{e:axes}. The products cost
$\mathsf B\epsilon N_*(U^2j+W_b^2 f)$. For terms with
index 2 in the other equations the cost is at most
$\mathsf B\epsilon N_* V^2 f^2 j$, which is
$E\epsilon f N_*$ by \eqref{e:regularity-products}. This proves
\eqref{e:rotationdiff}.

Since all $n_i$ of both solutions are $E$, integrate the
$G_i$ equations and then the two decaying bracket equations
in \eqref{e:axes}. We obtain
\begin{equation}\label{e:diffscalar}
          \delta\lambda_i,\quad \delta n_1,\quad \delta n_3,\quad
                   \delta\ell(t)-\delta\ell(s)=E\epsilon f N_* .
\end{equation}
For the growing component keep $2\widetilde\lambda_2$
as the homogeneous coefficient. On division by $\epsilon w$
the remaining terms $2Q\delta\lambda_2$ and $\delta F_2$
cost $E N_*$ by \eqref{e:qsmall} and \eqref{e:regularity-products}.
Hence
\begin{equation}\label{e:diffq}
  \frac{\delta Q(t)}{\epsilon w(t)}
   =\exp\left(2\int_s^t(\widetilde\lambda_2-p)\,\dd v\right)
                    \frac{\delta Q(s)}{\epsilon w(s)}+E N_*.
\end{equation}
Thus $N_0\le\mathsf B+|E|N_*$.

For the three rows use the second solution's diagonal
propagation. Removing $U,V,W_b$ respectively, these
propagators are bounded. The diagonal differences acting
on the reference rows are estimated by
\eqref{e:diffscalar}. In the first row the two off-diagonal
differences cost at most
$\mathsf B\epsilon V W_b f j N_*$. For $R_{12}Y$ use
$(\delta R_{12})Y+\widetilde R_{12}\delta Y$, and for
$R_{13}X$ use
$(\delta R_{13})\widetilde X+R_{13}\delta X$.
After division by $Uj$ there is the gain $vf$.
In the third row the two products cost at most
$\mathsf B\epsilon U V f j N_*$ by keeping the reference
rotation next to the row difference. Division by $W_b f$
gives the gain $UVj/W_b$. In the second row use
\[
  \widetilde R_{21}\delta Z+(\delta R_{21})Z,\qquad
             (\delta R_{23})\widetilde X+R_{23}\delta X .
\]
Since $U W_b/V=w$ the leading terms involve only
$N_0,N_1,N_3$. We conclude, using monotonicity of $f,j$,
\begin{equation}\label{e:diffrows}
 \begin{aligned}
   |\delta Z|/U&\le\mathsf B\epsilon+|E|\epsilon j N_*,
         &|\delta X|/W_b&\le |E|\epsilon f N_*,\\
   |\delta Y|/V&\le\mathsf B\epsilon f j(N_0+N_1+N_3)
                     +|E|\epsilon f j N_* .
 \end{aligned}
\end{equation}
The first line and the estimate on $N_0$ inserted into the
second give $N_*\le\mathsf B+|E|N_*$. Thus $N_*\le\mathsf B$.
Use \eqref{e:flightends} in \eqref{e:diffscalar}--\eqref{e:diffrows}
and take the exponential in \eqref{e:diffq} at one point,
since its spatial variation is $E$. This and
\eqref{e:qstart} prove \eqref{e:flightout}. The derivative
statements follow from \eqref{e:regularity-relative} as at the end
of Lemma~\ref{l:phase}. This completes the proof of
Proposition~\ref{p:flight}.
\section{Choosing the disturbance}\label{s:iteration}

We explain how to use the transfer formulas if the appropriate
perturbations can be made on one slice. This will specify the
accuracy needed in solving the constraints.

\subsection{Comparison with the unchanged exterior}

Suppose a change supported on the $10r$ ball satisfies
\eqref{e:accuracy} with $m,A_0$ increased as necessary. We
will arrange initial bounds $\mathsf B$ for all fixed spatial
orders of $W,H,D$ on $|y|\le2$ in a suitable orthonormal
frame. This frame will be the principal frame at $t_*$ in
the separated cases, and a specified frame close to a Fermi
frame in case~\ref{case:free}. It can be matched to the
initial test frame by a constant rotation up to $E$ in
value and in first $y$ derivatives. In the separated cases
this follows from the gap and the first derivatives on the
reference slice, since the perturbation can be taken small
in $C^2_x$. It is enough here to control rotations on the
inner ball. They stay constant in time on each vertical.

Assume \eqref{e:test} throughout the local cylinder.
Positivity of $G$ and the initial bounds imply exponentially
small speeds in $y$. In any polynomial time the travel
distance is $o(1)$. At a point with $|y|=15$ the two
spacetimes and their harmonic charts therefore agree by
uniqueness. Align the test frame there by a constant
rotation. A rotation used at $t_*$ as allowed in
Theorem~\ref{t:local} changes by $O(r)$ over the ball, and
the extra bracket terms there and later are exponentially
small since they contain a speed times a spatial derivative.
The reference $W$ has oscillation $E$ in $y$ by
Proposition~\ref{p:fast} on the larger ball in the labels.
It follows that, in the interior Fermi frames described
above and after constant alignment,
\begin{equation}\label{e:match}
            \widetilde W-W=\cP,\qquad
                       \widetilde H-H=\cP .
\end{equation}
For the second comparison integrate $H'=h$. In particular
the hypotheses of Proposition~\ref{p:fast} transfer to the
new solution on the inner ball. The lower bounds for $h$
and the gaps on separated parts are inverse powers, and the
time integral of each additional error is $\cP$. We get all
the required derivative bounds on a ball in $y$ of radius
at least $\mathsf B^{-1}$, allowing a further restriction
for \eqref{e:fast}. All reference row weights and two-sided
bounds at the sections apply on every such subball.

\subsection{Iteration from a transition}

Suppose first that we can start on an outgoing tail at phase
$R^\nu$, as in case~\ref{case:centre}. We require a change
with \eqref{e:seedin} of size $J=\epsilon$, where
\begin{equation}\label{e:regularity-budget}
                  e^{-M_1 R}\le\epsilon\le e^{-M R}.
\end{equation}
The lower threshold on $M$ can depend on \eqref{e:accuracy}
and the bounds at the initial slice. It must be independent
of the degree of the polynomial $\phi$, the number of
successors and the finite constant $M_1$ to be chosen later.
We require the estimates on the inner ball to any prescribed
finite order with only the lower threshold on $R$ allowed
to depend on this order. This suffices for every use of
interpolation above. Indeed along the sequence take the
order increasing to infinity sufficiently slowly. We can
also require the estimates for polynomials with coefficients
varying in a fixed bounded set at the chosen degree.

Under the test, \eqref{e:match} and \eqref{e:seedin} give
\eqref{e:flightin} by the last part of Section~\ref{s:regularity-phase},
with an initial scalar multiple of $\phi$ bounded above and
away from zero. For a complete epoch put
\[
                              F_i=w_+ .
\]
Proposition~\ref{p:flight} gives at the next incoming
section, if the current size is $J$,
\begin{equation}\label{e:readin}
          \delta Q=J F_i e^{-\sigma R}
                        (C_i\partial_{e_i}^2\phi+E),
               \qquad |C_i|=\mathsf B^{\pm1}.
\end{equation}
Here $e_i$ denotes the direction in the labels used for this
epoch. If $J F_i$ is exponentially small, $Q$ retains its
sign since $|Q|\asymp p_i e^{-\sigma R}$. The spatial
derivatives of $\log|Q|$ are $E$ for the reference solution.
Taking the logarithmic difference replaces $C_i$ by another
spatial constant of the same class and removes
$e^{-\sigma R}$. Moreover $Z,X$ are precisely the inactive
rows there. Their reference sizes have ratios
$\mathsf B^{\pm1}$ to $\rho U,W_b$ by \eqref{e:phaseone},
\eqref{e:refthree} and the definition of $\rho$.
Consequently \eqref{e:flightout} gives the remaining
conditions in \eqref{e:phasein}, after the signed permutation
of the axes. Lemma~\ref{l:phase} gives a new outgoing size
$J F_i$ and a new profile equal to the indicated constant
times $\partial_{e_i}^2\phi$. Each intermediate coefficient
and its reciprocal have bound $\mathsf B$.

\subsection{Making only the last signal large}

We allow one preliminary interval before the usual sequence
of epochs. This option will be used in
case~\ref{case:middle}. Its complete transfer, if needed,
will have a factor $F_0$ between $e^{-C_0 R}$ and $e^{C R}$,
where $C_0$ is fixed at entry. It will apply either zero,
one or two directional derivatives with a coefficient of
modulus $\mathsf B^{\pm1}$. Take $F_0=1$ and no preliminary
derivatives in case~\ref{case:centre}. Fix $M$ and choose
a number $l$ of ordinary epochs with
\begin{equation}\label{e:number}
                          2ld>M+C_0+2d+2 .
\end{equation}
Now perform the finite subsequence choices in
Section~\ref{s:regularity-local}, reverting to
case~\ref{case:free} if indicated there.

If all the epochs are complete take
\begin{equation}\label{e:regularity-tune}
                      \epsilon=\frac{e^{dR}}{\prod_{i=0}^l F_i}.
\end{equation}
It lies in \eqref{e:regularity-budget} for some fixed $M_1$ since
$|\log F_i|\le C R$ and every ordinary $F_i$ is at least
$e^{2dR-o(R)}$ by \eqref{e:gain}. Each intermediate size
is at most $e^{-dR+o(R)}$ by looking at the remaining factors.
At the last incoming section the multiplier in
\eqref{e:readin} has become $e^{(d-\sigma)R}$.

Take one polynomial
\[
                          \phi(y)=(v\cdot y)^n ,
\]
where $n$ is the total number of differentiations up to and
including the last comparison. The unit vector $v$ is chosen
so every derivative direction used has scalar product of
absolute value at least $1/(2n)$ with $v$. Indeed each
forbidden band removes at most this fraction of the area
of the unit sphere. The directions can all be chosen from
the reference solution in advance, since the normalized
directions vary by $E$ over the whole inner ball.
The last derivative is thus a spatial constant of modulus
at least $\mathsf B^{-1}$, on any subball used in the proof.
The right hand side of \eqref{e:readin} is unbounded,
contrary to \eqref{e:match}. We use the test through the
last centre so the backwards integration in
Section~\ref{s:flight} is available.

If there is a first truncated epoch let $F_{\rm prev}$ be
the product of the completed factors before it, with empty
product one. Put
\begin{equation}\label{e:tunestop}
         M'=M+C_0+2,\qquad
                          \epsilon=e^{-M' R}/F_{\rm prev}.
\end{equation}
Again \eqref{e:regularity-budget} holds with all intermediate sizes
exponentially small. At this last entry $b\ge e^{-C_bR}$
with $C_b$ independent of $D_0$. Take $D_0>M'+2C_b+2$.
At $t_-=D_0R/p$ the factor $w(t_-)$ is $b^2e^{2D_0 R}$.
This gives the same contradiction by \eqref{e:flightout}
with the degree adjusted to this shorter sequence. For a
truncated preliminary interval we shall obtain the same
conclusion with $b$ or $b^2$ in front of $e^{2D_0 R}$.
\contentspart{Local vacuum disturbances}
\section{A supported inverse near Kasner data}\label{s:kasner}

We turn to the construction of vacuum perturbations. A source
in the constraints need not be orthogonal to local Killing
fields. At nonflat Kasner data there are spatial translations,
and one extra rotation if two exponents coincide. It will be
convenient to set aside all six Euclidean moments throughout,
including rotations which are not symmetries. This gives an
estimate uniform in the gaps of the exponents.

Use a metric $g$ in three dimensions and a symmetric
contravariant momentum density
$\pi=\sqrt{\det g}\,(K^i{}_j-(\tr K)I)g^{-1}$, where the
matrix in parentheses uses mixed components. Set
$\mathcal F=(\mathcal H,\mathcal M)$ with
\begin{equation}\label{e:ADM}
 \begin{aligned}
   \mathcal H&=\frac{\tr((\pi g)^2)-(\tr(\pi g))^2/2}{\sqrt{\det g}}
                           -\sqrt{\det g}\,\Scal_g,\\
   \mathcal M_i&=\pi^{ab}\partial_i g_{ab}
                                      -2\partial_a(\pi^{ab}g_{bi}).
 \end{aligned}
\end{equation}
Vanishing of these densities is equivalent to the two vacuum
constraints. Reversing $K$ reverses the momentum equation.
In the following proposition use the sign for which the
comparison Kasner data have trace one.

Let $A$ be a fixed closed cube centred at zero and $A^+$
a slightly larger concentric cube. Use full-space Sobolev
norms with supports in $A$, and write
\[
       \mathcal X_s=H_A^{s+2}\times H_A^{s+1},\qquad
                             \mathcal Y_s=H_A^s
\]
with the tensor multiplicities in \eqref{e:ADM}.

\begin{proposition}\label{p:cube}
Let $P=\diag(p_i)$, $\sum p_i=\sum p_i^2=1$, $p_i\ne0$,
$d_*=(I,P-I)$ and $D=2+\max_i|p_i|^{-1}$. For each integer
$s\ge3$ there is a constant $C$ depending only on the cubes
and $s$ with the following property. For smooth data $d$
on $A^+$ and a smooth source $f$ supported in $A$, suppose
\[
        \|d-d_*\|_{C^{s+3}(A^+)}+\|f\|_{\mathcal Y_s}\le D^{-C}.
\]
There is a smooth correction $z$ supported in $A$ satisfying
\begin{equation}\label{e:cube}
          \mathcal F(d+z)-\mathcal F(d)=f,\qquad
                \|z\|_{\mathcal X_s}\le D^C\|f\|_{\mathcal Y_s}^{1/2}.
\end{equation}
\end{proposition}

The equation allows a background with nonzero constraint
error. The exponent $1/2$ is necessary in general even for
$d=d_*$. The translation moments are exactly quadratic in
the correction there.

\subsection{Inverting the linearization with six moments removed}

Write $\Pi=P-I=\diag(\pi_i)$ and $L=D\mathcal F(d_*)$,
using $D$ also for the differential here. For metric and
momentum variations $(u,v)$ direct differentiation gives
\begin{equation}\label{e:lincube}
 \begin{aligned}
  L_0&=\Delta\tr u-\partial_i\partial_j u_{ij}+2P:(v+\Pi u),\\
  L_i&=\partial_i(\Pi:u)-2\sum_j\partial_j(v_{ji}+\pi_j u_{ji}).
 \end{aligned}
\end{equation}
On scalar and momentum sources let
\[
          \Lambda(f_0,g)=\left(\int g,\ \int x\times g\right).
\]
Choose a fixed smooth interior right inverse $\iota$ for
$\Lambda$ and put $\mathcal P_0=I-\iota\Lambda$. For
example use unit mass radial bumps with constant vector
values near zero and at three points on distinct axes.
Their moments are the vectors $(e,x\times e)$ from their
values $e$ and centres $x$, which can span six dimensions.

We first construct an inverse with derivative loss.
For $L^*(n,X)=(B,a)$ one has, without summation on free indices,
\begin{align*}
 a_{ij}&=\partial_i X_j+\partial_j X_i+2p_i n\delta_{ij},\\
 B_{ij}&=(\delta_{ij}\Delta-\partial_i\partial_j)n
       +2p_i\pi_i n\delta_{ij}+\pi_i\partial_iX_j+\pi_j\partial_jX_i
                              -\pi_i\delta_{ij}\Div X .
\end{align*}
For distinct indices,
\begin{align*}
 \partial_{ii}a_{jj}+\partial_{jj}a_{ii}-2\partial_{ij}a_{ij}
                         &=2(p_j\partial_{ii}n+p_i\partial_{jj}n),\\
 \partial_{ij}a_{kk}+\partial_{kk}a_{ij}
             -\partial_{ik}a_{kj}-\partial_{jk}a_{ik}
                         &=2p_k\partial_{ij}n .
\end{align*}
The first three equations after division by two have
determinant of modulus $2|p_1p_2p_3|$ on the diagonal
second derivatives. We recover all of $\partial^2 n$.
Since
\[
    B_{ii}=(\Delta-\partial_{ii})n
                  +\pi_i(a_{ii}-\tr a/2+n),
\]
use an index with $p_i<0$ to get $n$ and then recover
$\operatorname{sym}\partial X$. For the remaining components
$\omega_{jl}=(\partial_j X_l-\partial_l X_j)/2$ use
\begin{equation}\label{e:rotationrecover}
    \partial_i\omega_{jl}
      =(\partial_j a_{il}-\partial_l a_{ij})/2
                 -p_l\delta_{il}\partial_j n+p_j\delta_{ij}\partial_l n .
\end{equation}
These reconstructions cost at most three derivatives and
coefficients bounded by $D^C$.

For a smooth interior bump $\rho$ of integral one, write
$\mathcal B$ for the supported divergence operator on the
cube defined by
\begin{equation}\label{e:regularity-bog}
 \int\mathcal B g\cdot w
     =\int g(y)\rho(z)\int_0^1
           (z-y)\cdot w(ty+(1-t)z)\,\dd t\,\dd y\,\dd z .
\end{equation}
Thus $\Div\mathcal B g=g-\rho\int g$.
We recall the estimate $H^s_A\to H_A^{s+1}$ for integers
$s\ge0$. The Fourier transforms are sums of integrals
$\int_0^1\widehat F(t\xi)\widehat G((1-t)\xi)\,\dd t$,
with $F$ the input or a coordinate times the input and
$G$ from the bump in the same way. Up to $t=1/2$ use the
$L^1$ bound on $F$ and rapid decay of $\widehat G$.
For $t\ge1/2$ the weight
$(1+|\xi|)(1+(1-t)|\xi|)^{-2}$ has bounded integral in $t$,
also after $\xi=\zeta/t$. Move $s$ powers of $1+|\xi|$
to $\widehat F(t\xi)$ with cost $2^s$ and use the remaining
power with the decay of $\widehat G$ to get this weight.
Cauchy--Schwarz in $t$ with the weight and then the stated
change of variables prove the bound. Convexity gives support.
Translation conjugation is smooth in the same operator norms,
since it simply moves the bump, with compact input cutoffs
if extended to the full spaces.

For $\Lambda(f_0,g)=0$, integrate $\int X\cdot g$ by parts
using $\mathcal B$ componentwise. The coefficient of each
$\omega_{jl}$ has integral zero, by evaluating on the
corresponding rotation field. Apply $\mathcal B$ again
to this coefficient and integrate by parts. Thus
$\int(n f_0+X\cdot g)$ is a pairing of $(B,a)$ with
supported fields obtained from the source, by
\eqref{e:rotationrecover} and the preceding reconstructions.
Transposing these differential formulas and starting with
$\mathcal P_0 f$ gives an operator $R_0$ with
$L R_0=\mathcal P_0$ losing at most three orders.

\subsection{Gaining the derivatives}

We include the construction of a principal inverse as the
treatment of its mean matters here. For a scalar source
$f_0$ let $S_{ij}=\mathcal B_{(i}\mathcal B_{j)}f_0$ and
solve $(\tr u)I-u=S$. Subtract $\rho\int u$ from $u$.
For the vector source $g$ put
\[
     T_{ikj}=-\mathcal B_{(i}\mathcal B_{k)} g_j/2,\qquad
       v_{ij}=\partial_k(T_{ikj}+T_{jki}-T_{ijk}) .
\]
The last two terms cancel on applying $\partial_i\partial_k$
to the tensors. Taking two divergences in the first term,
and likewise in $S$, gives the prescribed principal sources
up to smooth finite rank terms. Thus the map $E:f\mapsto(u,v)$
has the gains in $\mathcal X_s$ and $J=I-LE$ gains one
order. In particular the lower order terms in
\eqref{e:lincube} have this gain.

Although $\Lambda L$ need not vanish, we have
$\Lambda LE=0$. Indeed for a rotation field $V$,
\[
        \int V\cdot L_{\rm mom}(u,v)
                 =2\sum_{i,j}\pi_j\partial_j V_i\int u_{ji}=0
\]
by the mean subtraction. Therefore $J$ preserves all six
moments. Telescoping gives
\begin{equation}\label{e:cubeinverse}
 R=\left(E\sum_{l=0}^4J^l+R_0J^5\right)\mathcal P_0,\qquad
      LR=\mathcal P_0,\qquad
       \|R\|_{\mathcal Y_s\to\mathcal X_s}\le D^C.
\end{equation}
All translation conjugates are smooth in the indicated norms.
For extension to full spaces take cutoffs equal to one near
$A$ and use the expanded expression for $J$ as a sum of
operators gaining a derivative and smooth finite rank terms.

\subsection{Waves of either sign}

The remaining moment for a Euclidean translation or rotation
$V$ has quadratic part
\begin{equation}\label{e:cubecharge}
            Q_V(u,v)=\int v^{ab}(\mathcal L_V u)_{ab}.
\end{equation}
Indeed pairing the momentum density with $V$ and integrating
by parts gives the corresponding expression for $\pi,g$,
when taking a compactly supported difference. The linear
term on the range of $R$ vanishes by \eqref{e:cubeinverse}.
We next construct compactly supported elements of $\ker L$
to control all six quadratic terms. For high frequency control of charges in null gluing see
Czimek and Rodnianski \cite{CR}. We work directly on a
spacelike slice.

All operators just in this construction have constant
coefficients. Put $M=L L^*$ and
\[
             \mathcal T=\det(M)I-L^*\adj(M)L .
\]
Then $L\mathcal T=0$. Give the four rows of $L$ orders
$2,1,1,1$ and denote their principal symbol by $L_*(\xi)$.
For $\xi\ne0$ it has full rank. Indeed the three momentum
rows act by divergence on $v$, and the scalar row has the
nonzero trace difference on $u$. Expanding by row orders
shows that $\mathcal T$ has order ten, with leading symbol
$\det(L_*L_*^*)$ times orthogonal projection onto
$\ker L_*$. At each coordinate unit covector $e_i$ let $U$
be the unit symmetric matrix supported on the two off-diagonal
positions complementary to $i$. Then $(U,0)$ and $(0,U)$
belong to this kernel. The determinant $d_i$ there is bounded
away from zero by compactness of the whole Kasner circle.

In a small interior ball with a real smooth bump $\chi$,
$\int\chi^2=1$, take
\[
     w=\frac{\sqrt2}{d_i k^{10+1/2}}
           \mathcal T(\chi U\cos(k x_i),\ \mp\chi U\sin(k x_i)).
\]
The two leading terms are the inputs times $\sqrt{2/k}$,
with $L^2$ errors $O(k^{-3/2})$ and first derivative errors
$O(k^{-1/2})$. By \eqref{e:cubecharge} and integration by
parts in the doubled frequency, the six moments are
\[
                    \pm(e_i,x_0\times e_i)+O(\eta)
\]
for a ball sufficiently close to $x_0$ and then $k$ large,
given any small $\eta>0$. The index terms in the rotational
Lie derivative contain no frequency and contribute $O(k^{-1})$.

Choose the three directions at zero, and for cyclic $(i,j,l)$
choose direction $e_l$ at $c e_j$ with fixed small $c>0$.
The six ideal columns have determinant $c^3$ in the appropriate
order. Apply this fixed change of basis to the six moment
coordinates. For each column and each sign take seven copies
on disjoint supports, with all supports pairwise disjoint.
This is a fixed finite choice, so the balls and frequencies
may be fixed for the entire Kasner circle. We have obtained
elements $w_{i,\pm,l}$, $1\le i\le6$, $1\le l\le7$, with
$\mathcal X_s$ norms bounded by a constant depending only on
$s$ and the choices, whose moment vectors are within $\eta$
of the signed coordinate vectors. The same holds for each
unit linear combination of the seven copies, since all
quadratic cross terms vanish.

\subsection{Solving the six equations}

Take $w$ in the span of the waves and solve for $z=w+y$ by
\begin{equation}\label{e:cubecontract}
 y=R\big(f-(\mathcal F(d+w+y)-\mathcal F(d)-L(w+y))\big).
\end{equation}
On a ball of radius $D^{-C}$ this is a contraction for small
enough $w,f$ and $d-d_*$. Here and below exponents in
smallness requirements may be increased successively. In
fact $H^s$ is an algebra, the metric is uniformly invertible,
and the remainder after subtracting $L$ has derivative at zero
of norm at most $C_s\|d-d_*\|_{C^{s+3}}$. Its derivatives
of orders two through four are bounded on a fixed small ball
by the product rule. With \eqref{e:cubeinverse} these give
the contraction, and bounds by $D^C$ for the corresponding
implicit derivatives in $w,f,d$. The projected equation
holds since $Lw=0$.

The remaining map in the chosen six coordinates is
\[
          G(w,f)=\Lambda(\mathcal F(d+w+y)-\mathcal F(d)-f).
\]
We have $G(0,0)=0$. At $d_*$ its quadratic part in $w$ at
$f=0$ is exactly \eqref{e:cubecharge}, since
$y=O(\|w\|^2)$ and $\Lambda L y=0$. In the data neighbourhood
it differs by at most $\eta$ as a quadratic form in the
wave coefficients, by the implicit derivative bounds and
a further decrease of the neighbourhood. In each group
of seven copies choose a unit real combination $\zeta_{i,\pm}$
in the kernel of $D_wG(0,0)$. This is possible for every $d$
since the target has dimension six.

For small $b\in\mathbb R^6$ set
$Z(b)=\sum_i((1+b_i)\zeta_{i,+}+\zeta_{i,-})$. Taylor's
formula gives, uniformly on a small fixed ball,
\[
 t^{-2}G(tZ(b),f)
   =(2b_i+b_i^2)_{i=1}^6
    +O_{C^1_b}\big(\eta+D^C(t+\|f\|_{\mathcal Y_s}/t^2)\big).
\]
Choose $\eta$ sufficiently small. For nonzero $f$ take
$t=D^{C+10}\sqrt{\|f\|_{\mathcal Y_s}}$ and decrease the
upper bound on the source as necessary. The displayed
map has a zero since subtracting half of it from $b$ gives
a contraction into the same ball. For $f=0$ take $z=0$.
This proves the norm bound in \eqref{e:cube}.

For smoothness, extend the operators and coefficients with
the cutoffs described after \eqref{e:cubeinverse}, using a
neighbourhood of $A$ inside $A^+$. Take the contraction
margin also for these extensions, and fix the chosen wave.
Conjugating \eqref{e:cubecontract} by translations gives a
smooth family of equations on full spaces with invertible
linearization in $y$. Uniqueness and the implicit function
theorem show that the translates of $y$ depend smoothly on
the translation in $\mathcal X_s$. Thus $y$ is smooth also
across the boundary. No regular dependence of the chosen
combinations on the data is required. This completes the
proof of Proposition~\ref{p:cube}.
\section{Correcting a constraint error on a deep slice}\label{s:patches}

We describe how to apply Proposition~\ref{p:cube} in the
coordinates $y$. An ordinary ball in $y$ can have a very
large diameter and a large aspect ratio in the induced metric.
We only use estimates on balls of fixed radius in units of
inverse mean curvature.

\begin{lemma}\label{l:patches}
On a bounded open region in $y$ suppose
\begin{equation}\label{e:patch}
 \begin{gathered}
 H\asymp R,\qquad R^{-C}\le h\le C,\qquad
    \min|\lambda_i(k)|\ge R^{-C},\qquad
                     \|D\|\le e^{-\eta R},\\
      |c|+\big||k|^2-h^2\big|=\cP,\qquad
        |\partial^j(W,H,D,\log\alpha)|\le\mathsf B .
 \end{gathered}
\end{equation}
Assume also $|\log\alpha|\le CR$. Here $\ell$ is determined
by the metric and density, and $k$ denotes the scaled second
fundamental form on this slice. No constraints are assumed.
Given $m,A>0$ there are $m',A'$ such that for any smooth
source $f$ in \eqref{e:ADM}, of $C^{m'}_y$ norm at most
$e^{-A' R}$, supported at distance at least $e^{-\eta R/3}$
from the boundary, there is a correction satisfying
\[
       \mathcal F(d+z)-\mathcal F(d)=f,\qquad
                          \|z\|_{C^m_y}\le e^{-A R}.
\]
The correction is smooth and supported in the
$e^{-\eta R/2}$ neighbourhood of the source support.
Only finitely many orders in \eqref{e:patch} are needed.
All conclusions hold also when the data to be corrected
are sufficiently close in a fixed finite order to data
satisfying \eqref{e:patch}, with closeness $e^{-C'R}$ for
a sufficiently large $C'$.
\end{lemma}

\begin{proof}
Set $\mathsf H=h/N$ and $F_i=D_i/h$. The $F_i$ are
orthonormal for $\mathsf H^2\gamma$ and have first coordinate
derivatives $o(1)$. Indeed at distance at least
$e^{-\eta R/3}/2$ from the boundary, interpolate with order
two using the zeroth bound $R^C e^{-\eta R}$ and the second
order bound $\mathsf B$. The boundary term costs at most
$O(R^C e^{-2\eta R/3})$. Higher derivatives have the
original $\mathsf B$ bounds.
The brackets $[F_i,F_j]=f_{ij}{}^l F_l$ have coefficients
$\cP$, with the same bound in any prescribed number of $F$
derivatives. Indeed use \eqref{e:regularity-transport} and the bound
on $D$, also for $A=-\cD H$. Each positive word has an
undifferentiated $F$ row.

At an interior point $p$ put
\[
             \Phi(v)=\operatorname{Fl}_{v_i F_i}^1(p),
                                        \qquad |v|\le10^4 .
\]
The coordinate diameter of its image is less than
$e^{-2\eta R/3}$. The variation with respect to $v_j$
at flow time $s$, expressed as $a^l F_l$, satisfies
\[
          (a^l)'=\delta_j^l-v_i a^k f_{ik}{}^l,\qquad a^l(0)=0 .
\]
Consequently the differential at time one in these components
is $I+\cP$. Differentiating this same integral equation
proves the estimate through each required order in $v$, using
the bounds on the $F$ derivatives of the coefficients.
The pulled back metric $\mathsf H^2\gamma$ is therefore
Euclidean up to $\cP$ in these orders.

We check injectivity without estimating a condition number.
A constant combination $V=v_i F_i$ has coordinate Lipschitz
constant $o(1)$. For $v\ne0$, its velocity along the flow
differs from $V(p)$ by $o(|V(p)|)$ by Gronwall. Thus $p$
has only the preimage zero. If $\Phi(v)=\Phi(w)$ for
$|v|,|w|\le10^3$, lift the path $\Phi((1-s)v)$ from $w$.
Length comparison bounds the length of the lift by
$2\cdot10^3$, so it stays in the larger ball and extends
by local inversion. It ends at zero. Uniqueness of the
reversed lift gives $v=w$. The same argument lifts paths
from $p$ of length at most $100$. This yields a chart
containing the corresponding metric ball.

Use now the \emph{constant} length factor $\mathsf H(p)$.
The variations of $\log\mathsf H$ and $k/h$ in this chart
are $\cP$ with all required derivatives, by integration of
their $F$ derivatives. Make a constant rotation at $p$.
The normalized eigenvalues of $-k/h$ have sum one and sum
of squares $1+\cP$ by \eqref{e:patch}. Project to the
Kasner circle radially in the plane of sum one, at cost
$\cP$. The reciprocals of the resulting exponents are
bounded by a power of $R$. Thus in the chart the metric
and second fundamental form, with the appropriate normal,
satisfy the hypotheses of Proposition~\ref{p:cube} with
$D$ at most a power of $R$. The transformations to and
from this chart through order $j$ cost at most $e^{C_j R}$.
For the inverse use the determinant in \eqref{e:regularity-transport}
and differentiate the inverse map. On scaling lengths by a
constant $a$, $g,K$ in covariant components scale by $a^2,a$,
$\pi$ stays fixed and the two densities in \eqref{e:ADM}
scale by $a,a^2$ respectively. The coordinate transformations
of the sources are those of a density and a covector density.

Take a maximal set of points of the support separated by
distance one in $\mathsf H^2\gamma$. The unit balls cover
the support. In each chart take the fixed cube of half side
three, which contains the ball of radius two and lies in
the ball of radius ten. Each cube meets at most a fixed
number of others, by packing the disjoint balls of radius
$1/3$ in a ball of radius $30$ and using the chart just
proved. Thus the cubes can be divided into a bounded number
of families of disjoint cubes. Split $f$ by a smooth partition
subordinate to the cubes, with derivatives of order $j$
at cost $e^{C_j R}$ in $y$. For example normalize a sum
of cutoffs equal to one on the unit balls and supported
on the balls of radius two, with a smooth bounded extension
of the reciprocal below $1/2$.

Correct one family at a time. In each cube solve
\eqref{e:cube} for the corresponding part of the source
fixed at the outset, using the current data, including
all preceding corrections. The changes of the constraint
densities then sum exactly to $f$. At a given order $j$ use
$s\ge j+3$ in Proposition~\ref{p:cube} and Sobolev embedding.
One family costs a square root of the source size times
$e^{C_j R}$ and needs only fixed higher orders of the source
and the preceding data. The number of cubes within a family
does not enter the supremum estimates. Working backwards
through the bounded number of families specifies finite
$m',A'$ which also keep the data in every subsequent cube
within the required polynomial tolerance. This proves both
the estimate and the assertion for nearby data.
\end{proof}

We will use the following consequence. Work on $|y|\le20$,
with \eqref{e:patch} on a neighbourhood of $|y|\le12$.
Suppose an approximate perturbation on $|y|\le12$ itself
satisfies \eqref{e:patch} in any prescribed finite number
of orders and has constraint error smaller than any prescribed
$e^{-L R}$ in any prescribed finite order, by a choice of
approximation.
Suppose that for each fixed order $j$ its difference from
the reference data is at most $e^{C_jR}\epsilon$, with
$C_j$ independent of the final accuracy of the constraint
error. We can first correct the perturbation to exact
vacuum data on $|y|\le10$, by using the negative error cut off
to zero outside $|y|<11$. The correction can be made as small
as desired in any fixed finite order, in particular smaller
than any prescribed exponential times $\epsilon$ in
\eqref{e:regularity-budget}.

Next interpolate the two exact data sets in
$5<|y|<8$ by a fixed cutoff in the variables of
\eqref{e:ADM}. Apply Lemma~\ref{l:patches} to the negative
error with the original solution as the nearby reference.
The correction lies in $4<|y|<9$ and leaves the inner
calculation intact. Only the final $m,A_0$ in
\eqref{e:accuracy} determine the orders and exponents needed
in this second correction. Indeed recovering $N$ by the
volume identity, orthonormalizing the original frame for
the new metric by the positive square root, and returning
to $x$ all cost at most $e^{C_j R}$ at each fixed order.
Thus we can choose $M$ in \eqref{e:regularity-budget} for this
outer correction first. Further inner accuracy and orders
are chosen afterwards. This order of choices is essential
for \eqref{e:number}.
\section{Changing the lapse with the constraints imposed}\label{s:lapsechange}

Consider a free slice satisfying \eqref{e:patch} in $y$,
with principal gaps bounded below by inverse powers of $R$.
Use the notation of Section~\ref{s:momentum}. Assume
\[
      |P|^{-1}\le\mathsf B,\qquad
    e^{-C R}\le a=|Y(0)|,\ b=|X(0)|\le e^{-\eta R},
\]
where the two length bounds apply to both rows. The origin
here is the centre of the $y$ ball. Suppose on $|y|\le20$
that the normalized rows $\bar Y,\bar X$ and their reciprocal
lengths have $\mathsf B$ bounds, and that the positive
derivatives of the fields in the hypotheses of
\eqref{e:oldU} are $E$. This holds at the outgoing time in
case~\ref{case:centre} by Sections~\ref{s:regularity-lengths}
and \ref{s:regularity-phase}. In particular $P$ is then of order
$\omega e^{-R^\nu}$ and $|c|=\cP$.
We allow either sign of $\lambda_1$ with $|\lambda_1|$
bounded below by an inverse power.

\begin{lemma}\label{l:lapsechange}
For $\epsilon$ in \eqref{e:regularity-budget} with $M$ sufficiently
large, there is a smooth vacuum change satisfying the support
and accuracy conditions of Theorem~\ref{t:local}, with
\eqref{e:seedin} for $J=\epsilon$ on $|y|\le2$.
The new $W,H,D$ in the new principal frame there have
$\mathsf B$ bounds. The order and size conventions of
Section~\ref{s:iteration} apply.
\end{lemma}

\begin{proof}
We begin on a flow box inside $|y|\le20$. Hold $G_2,G_3$
fixed, so for a tentative function $v$ the changes of the
three eigenvalues are $(v,-v,-v)$. Use \eqref{e:sliceshift}
with
\[
                  \psi=\epsilon\phi,\qquad
                            \vartheta=(a/b)\theta .
\]
Suppose $v$ has size $\mathsf B\epsilon$ in the orders in
use. Equations \eqref{e:eliminate} give
$\widetilde P=P e^{-2\psi}$ and the new row
$\widetilde Z$ as a function of $\theta$. By
Section~\ref{s:momentum} it remains to solve one equation.

\subsection*{The equation along the third row}

We claim this equation takes the form
\begin{equation}\label{e:theta}
      -\bar X^2\theta+b_1\bar X\theta+b_0\theta+f=0,\qquad
                      b_1,b_0=E,\qquad f=E\epsilon .
\end{equation}
In particular the source gains an exponential factor beyond
the size of the lapse change. This is needed to retain the
coefficient of the second derivative in \eqref{e:readout}.

To check the estimates without dividing by a small angle,
use \eqref{e:changeU} in the old basis $\cU,Y,X$. Put
$L=X\widetilde p_P+\widetilde\beta_{31}$. Taking the $Y,X$
coefficients respectively gives
\begin{align*}
  \widetilde P\widetilde Q&=P Q+X\mu+(\beta_{32}-L)\mu,\\
 0&=X\zeta-L\zeta-\beta_{23}\mu+
        \widetilde{\mathcal J}-\mathcal J
                       -\widetilde P\widetilde Q\,\vartheta .
\end{align*}
Divide the second line by $ab$. We have
$\beta_{32},\beta_{31}=b E$, $\beta_{23}=a E$,
$\mathcal J=ab E$ and \eqref{e:oldU}. The inputs of
$\widetilde\beta_{31},\widetilde\beta_{32}$ have no
$\theta$. Hence $L/b$ and
$\widetilde P\widetilde Q/b^2$ are $E$.
The coefficient of the second derivative in \eqref{e:theta}
was computed after \eqref{e:changeU}. The remaining coefficients
of $\theta,\bar X\theta$ contain derivatives of the normalized
rows or the scalar inputs, a normalized divergence or
$\widetilde P\widetilde Q/b^2$. Thus they are $E$.
For $\theta=0$ use the exact constancy of $G_2,G_3$ to get
\[
          \mu/b=C_3\bar X\psi+E\epsilon,\qquad
                \zeta/a=-C_2\bar Y\psi+E\epsilon .
\]
In $\widetilde{\mathcal J}$ a derivative of the change in
$G_1$ is multiplied by $\widetilde{\cU}/(ab)=E$.
The second derivatives of $\psi$ in the equation cancel by
Section~\ref{s:momentum}. The commutator left in interchanging
the two normalized rows is $E$ in coordinates, since their
positive derivatives are $E$. This proves the claimed bound
for $f$.

Use the plane through zero perpendicular to $\bar X(0)$ for
zero initial values of $\theta,\bar X\theta$. The row $\bar X$
differs from its unit value there by $E$ throughout. For
example the flow box with transverse radius $13$ and absolute
flow time at most $13$ contains $|y|\le12$ and is inside
$|y|\le20$ for large $R$. This is a fixed domain for all
the choices of $v$. The ordinary differential equation gives
$\theta=E\epsilon$ through every prescribed finite order.
Also the difference between the solutions for two choices
of $v$ is bounded in $C^j$ by $\mathsf B$ times the difference
of the inputs in $C^{j+c}$ with a fixed finite $c$. Indeed
the coefficients just computed contain only finitely many
derivatives, with gaps of polynomial inverse size, and the
flow does not depend on $v$. Differentiate on the box and
apply Gronwall successively. The momentum equations are
now all satisfied.

\subsection*{Accuracy in the scalar equation}

Use the basis $\cU/(ab),Y/a,X/b$ for computing brackets.
All its structure coefficients are bounded by $\mathsf B$.
For example \eqref{e:double} gives those of the bracket of
the third and first vectors directly, with coefficients
$(X p_P+\beta_{31})/b,PQ/b^2,-\mathcal J/(ab)$.
The exchanged identity and \eqref{e:eliminate} give the
others. In this basis the change to the new normalized
vectors is triangular with unit diagonal by
\eqref{e:changeU}. Conversion to $\widetilde Z$ costs
$\widetilde P^{-1}$ in addition to the specified row factors.
Consequently $\widetilde n_2,\widetilde n_3$ have bounds
$\mathsf B b^2,\mathsf B a^2$, and all the off-diagonal
entries of $\widetilde B$ are $O(\mathsf B(a+b))$ by
\eqref{e:moment}. The same bounds hold for differences on
varying $v$, multiplied by the $C^{j+c}$ norm of its change
at output order $j$, increasing $c$ if needed. Every
unnormalized directional differentiation also contributes
a factor at most $\mathsf B(a+b)$.

The scalar constraint \eqref{e:regularity-constraints} now reads
\begin{equation}\label{e:seedscalar}
       2\big((\lambda_1+v)^2-G_2G_3\big)
                    +\widetilde P^2/2+\mathcal R(v)=0 .
\end{equation}
Every term of $\mathcal R$ has at least one of these small
factors. Thus for some $c_1>0$ independent of the finite
orders under consideration,
\begin{align*}
 \|\mathcal R(v)-\mathcal R(w)\|_{C^j}
             &\le e^{-c_1R}\|v-w\|_{C^{j+c}},\\
 \|\mathcal R(0)-\mathcal R_{\rm old}\|_{C^j}
             &\le e^{-c_1R}\epsilon .
\end{align*}
The second line uses the same calculation for the change
of $\ell$ and the induced change of $Y$ at $v=0$.
The first bracket $\widetilde P$ is independent of $v$.

Start with $v=0$ and use the preceding $\mathcal R(v)$
to solve \eqref{e:seedscalar} for the next $v$, taking
the square root with the sign of $\lambda_1$. The inverse
power lower bound on $|\lambda_1|$ makes this operation
uniform up to polynomial factors. By comparison with the
old equation, $v$ has size
$O(\mathsf B P^2\epsilon)+E\epsilon$ at order zero and
$\mathsf B\epsilon$ in each fixed order.
At every step recompute $\theta$. Successive differences
gain $e^{-c_1R/2}$ with the fixed derivative loss.
For any prescribed $L,j$, a finite number of steps therefore
makes the constraint error at most $e^{-L R}$ in $C^j$.
There is no limit in the iteration count at fixed $R$.

The approximate fields satisfy \eqref{e:patch}. In particular
$\widetilde P=\cP$ and all the other bracket and lapse
gradient terms are exponentially small. Converting to the
variables of \eqref{e:ADM} costs at most $e^{C_j R}$ for
values and differences, by \eqref{e:regularity-transport} and the
determinant bound. The exponent at each fixed order is
independent of the number of steps, since the normalized
estimates have that property. Apply the two corrections
after Lemma~\ref{l:patches}. For the inner accuracy the
cost of returning to principal frames, dividing by $a,b$
and taking $\log|P|$ is at most $e^{C_jR}$. This is covered
by choosing $L$ and the input order after $M_1$.
The outer correction needs only the prescribed final
accuracy. This proves the lemma.
\end{proof}

In particular case~\ref{case:centre} is now proved whenever
the selection of Section~\ref{s:regularity-local} continues from the
specified centre, by \eqref{e:regularity-tune} or \eqref{e:tunestop}.
\section{Entering between two transitions}\label{s:middle}

Consider case~\ref{case:middle}. We can reach a slice where
the speeds are small, but the first transition after that
slice can be very far away in depth. We distinguish two
ways in which a small change on this slice can reach it.
If one of two brackets is large enough to serve in
\eqref{e:eliminate}, we can use the change of lapse already
constructed. If both are very small we will create the
growing component by shearing one spatial direction along
another.

\subsection{The geometry at entry}

Start time at the slice $T=K R$. Write $\Delta$ for the
remaining time to the next centre, with parameters $q,u$
at that centre, $u\to\infty$. Number the axes in its order,
so that $P$ will grow. The free velocities and rates are
\begin{equation}\label{e:middlerates}
 \begin{gathered}
    p=qu,\qquad\omega=q(u+1),\qquad
                (\lambda_1^0,\lambda_2^0,\lambda_3^0)
                          =(p,-\omega,-u\omega),\\
     g_z=q(u+1)^2,\qquad g_y=qu^2,\qquad g_x=q,\qquad
                                g_z-g_y-g_x=2p .
 \end{gathered}
\end{equation}
These are the rates of the rows $Z,Y,X$ respectively.

We first choose $K$. On $3R\le T\le KR$ the integral of
$p+q$ is $o(R)$ for each fixed $K$, since $h\asymp qu^2$.
Starting at $3R$ we have $|D^t f|\ge e^{-C R}$ for the slow
direction of $G$ by \eqref{e:slowlower}. The two fast rows
at $K R$ have sizes at most $e^{-K R+C R+o(R)}$ with $C$
independent of fixed $K$. Indeed the coframe bound from
\eqref{e:growthint} up to this time has such a constant, and
\eqref{e:cross}--\eqref{e:wsharp} apply with this same
independence. In these estimates one may use the coordinate
derivative bounds from Theorem~\ref{t:recovery} directly,
since $T=O(R)$. Choose $K$ large. After the selection of
Section~\ref{s:regularity-lengths} for the three initial rows and the
later centres, use $y$ and set $z,a,b$ equal to the lengths
of $Z,Y,X$ at $y=0$ on this initial slice. For some $C,C_b$
we then have
\begin{equation}\label{e:myrows}
 e^{-C R}\le\min(z,a,b),\qquad
    z+a\le b^{10},\qquad e^{-C_b R}\le b\le e^{-\eta R}.
\end{equation}
The lower bounds use the determinant and the preceding slow
direction bound. Here $C_b$ can be chosen independently of
the later times and of $D_0$ in \eqref{e:stop}. So can the
lower threshold on $M$ in the changes we shall use.

The normalized rows $Z/z,Y/a,X/b$ at entry have values bounded
above and lengths bounded below by constants on $|y|\le20$,
with positive derivatives of size $\mathsf B r$, by
\eqref{e:drelative} in the original labels. The same derivative
estimate holds for $\lambda_i,\ell,\log\alpha$ there.
Equation \eqref{e:moment} gives bounds $\mathsf B r$ times
the length of row $i$ for $b_i,\beta_{ij}$. Thus at entry
\begin{equation}\label{e:smallpq}
      |P|z\le\mathsf B r ab,\qquad
      |Q|a\le\mathsf B r zb,\qquad
      |n_3|b\le\mathsf B r za .
\end{equation}
For example subtract the two repeated-index terms in
$[Y,X]$ and project the remaining vector on $Z$.
These estimates include fixed spatial orders by the normalized
row bounds and the same calculation. All hypotheses of
\eqref{e:patch} hold since the slice lies between central
parts. In particular all three diagonal brackets are $\cP$.

Pass to limits of $-\log |P(0)|/R$ and $-\log |Q(0)|/R$
in the extended half line, with zero bracket assigned
infinite logarithmic cost. A zero limit gives a reciprocal
bounded by $\mathsf B$ on the $20$ ball and positive
logarithmic derivatives of size $E$. A positive limit gives
the bound $E$. Indeed the original spatial derivatives have
$\mathsf B$ bounds, and the ball in the labels has radius
$20r$. By \eqref{e:smallpq} at most one limit is zero.

\subsection{The growing bracket can be used}

First suppose $|P(0)|^{-1}\le\mathsf B$. Up to the centre
or a truncation there is no model coincidence. By monotonicity
of the speed and \eqref{e:myrows} all rows on the comparison
ball are bounded by $\mathsf B b$, so $|F_1|\le\mathsf B b^2$
in \eqref{e:axes}. The absolute integral of the difference
of $\lambda_1$ from $p$ is bounded. On a full interval or
a prefix ending at $t'$ backwards integration gives
\begin{equation}\label{e:pinverse}
                 |P(0)|\le\mathsf B(e^{-2pt'}+b^2).
\end{equation}
This excludes truncation and forces $p\Delta=o(R)$.
We are already on the incoming tail at a phase of modulus
$o(R)$. The proof of \eqref{e:phaseone} from the centre
can be used down to time zero in these coordinates. At
entry the phase is negative with $\tanh F\to-1$ since
$P=\cP$ and $\lambda_1$ has a positive inverse power
lower bound. Use Lemma~\ref{l:lapsechange} with the positive
branch. The last formula of Section~\ref{s:regularity-phase} yields
the outgoing profile $\phi/\tanh F(0)$ up to the prescribed
error at size $\epsilon$. This is the preliminary transfer
of Section~\ref{s:iteration} with factor one and degree
unchanged.

\subsection{The decaying bracket can be used}

Suppose instead $|Q(0)|^{-1}\le\mathsf B$. Exchange the
first two axes, adjusting a sign to preserve orientation.
The velocities \eqref{e:middlerates} are precisely outgoing
velocities with parameter $u+1$ and scale $q$. We may use
time zero as the left endpoint in Section~\ref{s:regularity-lengths}.
Indeed at the selected point the length of the old $Y$
is comparable with its original supremum. There the
bracket bound \eqref{e:bracketcost} and the lower bound on
$|Q|$ give the left inequality of \eqref{e:twoends} on
the entire selected original ball. All diagonal integral
bounds still hold. Hence \eqref{e:gain} applies on a
complete interval and \eqref{e:forward} on a prefix.

Use Lemma~\ref{l:lapsechange} with the negative branch.
The phase of this already decaying component starts positive
with $F(0)=o(R)$ and $\tanh F(0)\to1$. Integrate to
$s=\sigma R/(2\omega)$ as in Section~\ref{s:regularity-phase}.
For clarity, in the new axis order $G_2,G_3$ are their
free values up to $\cP$ throughout this part, and the two
inactive row weights are their initial lengths times the
corresponding free diagonal propagation. Thus
\eqref{e:phaseeq}--\eqref{e:Fdot} with the separated proof
apply starting at zero, giving
$F(s)=F(0)+\sigma R+\cP$. This improves the provisional
lower bound on the bracket and yields the required
$\mathsf B^{\pm1}$ ratio of its modulus to $e^{-\sigma R}$
at $s$. The positive spatial derivatives of its logarithm
in $y$ are $E$, by the reference bounds on the original
ball and $\sigma<d/4$. We recover \eqref{e:flightin}
with the initial factor $1/\tanh F(0)$ as before.
Proposition~\ref{p:flight} gives a preliminary transfer
with two derivatives and the usual factor $w_+$, or the
truncated contradiction of Section~\ref{s:iteration}.
\section{A transverse shear}\label{s:shearchange}

It remains in case~\ref{case:middle} to handle
$P(0),Q(0)=E$. It is then useful to change $Y$ by adding a
multiple of $Z$. The derivative of this multiple along $X$
appears directly in the growing bracket $P$.

\subsection{How large a change in the other variables is allowed}

Let $\Delta_*=\Delta$ for a complete interval and
$\Delta_*=D_0R/p$ for a truncated one, and write
\[
           J(t)=e^{2pt},\qquad J_+=J(\Delta_*).
\]
In the reference solution,
\begin{equation}\label{e:Jlarge}
       J_+^{-1}=E,\qquad |Q(0)|/J_+=E b^2,\qquad
   |P(t)|/J(t)\le\mathsf B(J_+^{-1}+b^2)
                                \quad(0\le t\le\Delta_*).
\end{equation}
Indeed for a complete interval use \eqref{e:axes} with
$|F_1|\le\mathsf B b^2$ as in \eqref{e:pinverse}. Integrating
forwards to the inverse power lower bound on $|P(\Delta)|$
gives $J_+^{-1}\le\mathsf B(|P(0)|+b^2)$. Multiply by
$|Q(0)|$ and use \eqref{e:smallpq} to obtain the second
estimate. The last estimate is the backwards integration.
In the truncated case take $D_0>C_b+1$ for the first two
estimates. The last still follows from the bounded endpoint
value. Choose a sufficiently small fixed $\tau>0$ and put
\begin{equation}\label{e:m0}
   m_0=e^{-\tau R}\min(1/b,b J_+),\qquad
           b\le m_0,\quad b m_0=E,\quad
           Q(0)=E b m_0,\quad m_0/(b J_+)=E .
\end{equation}
These assertions follow from \eqref{e:Jlarge},
$Q(0)=E$ and \eqref{e:myrows}. The bound on $Q(0)$ extends
to derivatives by \eqref{e:regularity-relative}. The number $m_0$ can
be large, but $m_0\le e^{C_bR}$. We take $M>C_b+1$ in
\eqref{e:regularity-budget}.

\begin{lemma}\label{l:shearstart}
Under these assumptions there is a smooth vacuum change with
the support and accuracy of Theorem~\ref{t:local} such that
at time zero in the inner ball
\begin{equation}\label{e:shearstart}
 \begin{gathered}
  \delta P=\epsilon b(-\partial_e\phi+E),\qquad
                     e=X(0,0)/b,\\
  \delta\ell,\ \delta\lambda_i,\ \delta Q,\ \delta n_3,\
                       \delta X/b=E\epsilon m_0,\\
  |\delta Z|\le\mathsf B\epsilon m_0 z,\qquad
               |\delta Y|\le\mathsf B\epsilon(z+m_0a).
 \end{gathered}
\end{equation}
As in Lemma~\ref{l:lapsechange} we have the inner $\mathsf B$
bounds and can use every prescribed fixed order, choosing
$M$ for the outer accuracy and the entry bounds alone.
\end{lemma}

\begin{proof}
Use the same flow box for $\bar X=X/b$ as in
Section~\ref{s:lapsechange}. Put $\theta=\epsilon\phi$ and
seek the following change of determinant one,
\begin{equation}\label{e:trichange}
 \begin{gathered}
 \widetilde Z=Z+w X,\qquad
       \widetilde Y=Y+\theta Z+v X,\qquad \widetilde X=X,\\
       (\delta\lambda_1,\delta\lambda_2,\delta\lambda_3)
                                      =(n,-\mu-n,-n).
 \end{gathered}
\end{equation}
Thus $\ell,G_2$ are fixed and $\delta G_3=\mu$.
Here $n$ is a scalar input to be adjusted in the scalar
constraint. In this proof let $\beta_{ij}$ denote the
actual coefficient of $D_j$ in $[D_i,D_j]$. Direct expansion
of $[\widetilde X,\widetilde Z]$ and
$[\widetilde Y,\widetilde X]$ gives
\begin{equation}\label{e:tribracket}
 \begin{aligned}
 \widetilde Q&=Q,\qquad
 \widetilde\beta_{31}=\beta_{31}-Q\theta,\qquad
                          \widetilde\beta_{32}=\beta_{32}+Q\theta,\\
 \widetilde P&=P-X\theta+(\beta_{32}-\beta_{31})\theta+Q\theta^2,\\
 \widetilde\beta_{13}&=\beta_{13}-Xw+\widetilde\beta_{31}w+Q v,\\
 \widetilde\beta_{23}&=\beta_{23}+\theta\beta_{13}-Xv-\widetilde P w+\widetilde\beta_{32}v .
 \end{aligned}
\end{equation}
In particular $\widetilde P$ already has the required first
variation, independently of $w,v$, by \eqref{e:smallpq},
\eqref{e:m0} and the normalized bound on $X$.

Suppose $n$ has size at most $\mathsf B\epsilon m_0$
in the orders in use. Imposing \eqref{e:moment} for
$\widetilde\beta_{31}$ gives
\begin{equation}\label{e:mushear}
 X\mu=-\mu b_3+2(\mu+n)X\ell-(\mu+2n)\beta_{31}
                           +(\widetilde\lambda_1-\widetilde\lambda_2)
                                      Q\theta .
\end{equation}
Divide by $b$ and solve from zero on the central plane of
the flow box. The old coefficients divided by $b$ are
bounded by $\mathsf B r$, and $Q\theta/b=E\epsilon m_0$.
Thus $\mu=E\epsilon m_0$. Also the map $n\mapsto\mu$ has
Lipschitz constant $E$ in each fixed $C^j$ norm.

Use next the last two equations of \eqref{e:tribracket}
and \eqref{e:moment}, with
\[
 \widetilde b_1=b_1+Xw+w b_3,\qquad
 \widetilde b_2=b_2+\theta b_1+Z\theta+Xv+v b_3 .
\]
The coefficients of $Xw,Xv$ after moving the divergence
terms to the left are respectively
\[
   -\frac{\widetilde\lambda_3-\widetilde\lambda_1}
             {\widetilde\lambda_3-\widetilde\lambda_2},
   \qquad
   -\frac{\widetilde\lambda_3-\widetilde\lambda_2}
             {\widetilde\lambda_3-\widetilde\lambda_1}.
\]
Thus for $w,v$ we have a linear system along $\bar X$.
Measure them in units
\[
                      m_0 z/b,\qquad (z+m_0 a)/b
\]
respectively. The normalized diagonal coefficients cost
$\mathsf B(r+\epsilon m_0)$, and the two couplings are
bounded by
\[
     \frac{\mathsf B |Q|(z+m_0 a)}{b m_0 z},\qquad
      \frac{\mathsf B|\widetilde P|m_0 z}{b(z+m_0 a)} .
\]
They are $E$ by \eqref{e:m0}, \eqref{e:smallpq} and
$|\delta P|\le\mathsf B b\epsilon$. At $w=v=0$ the raw
sources are bounded by $\mathsf B\epsilon m_0 z$ and
$\mathsf B\epsilon(z+m_0a)$. Indeed the first uses only
the changes of velocities along $Z$, while the second
also contains $Z\theta$ and old coefficients in direction
$Z$ times $\theta$. Integration with zero initial values
gives
\begin{equation}\label{e:wv}
       |w|\le\mathsf B\epsilon m_0 z/b,\qquad
                |v|\le\mathsf B\epsilon(z+m_0 a)/b .
\end{equation}
These estimates hold in $C^j$ as well. For differences
between two inputs $n$ replace $\epsilon$ on the right by
$\mathsf B\|\delta n\|_{C^{j+1}}/m_0$. To check this,
the raw source differences are bounded by $\mathsf B$
times $z$ and $a+|\theta|z$, respectively, times the
velocity differences in $C^{j+1}$. Changes of the
coefficients multiply the bounds just proved, with the
same gap factors. The normalized estimates follow by
$\epsilon m_0=E$ and differentiation along the fixed flow.

It remains to verify the scalar error. Compute
$[\widetilde Z,\widetilde Y]$ in the old basis, then use
the triangular inverse of \eqref{e:trichange}. If $w=v=0$
the coefficient of $X$ is unchanged since the extra term
in $[Z,Y+\theta Z]$ is $(Z\theta)Z$. All remaining changes
of $n_3$ contain $w,v$ or first derivatives of them,
with bounded or $\mathsf B$ coefficients.
By \eqref{e:wv} their sizes are bounded by
$\mathsf B\epsilon(z+a)/b^2=E\epsilon m_0$,
and their Lipschitz bounds in the input $n$ gain an
exponential factor since $z+a\le b^{10}$ and $m_0\ge b$.
The off-diagonal bracket changes satisfy the same estimates
using \eqref{e:moment} in directions 1 and 2 and the two
changes $\mp Q\theta$ in direction 3. The third divergence
is fixed. In the scalar curvature formula of
\eqref{e:regularity-constraints} the only possibly larger change
$\delta P$ is multiplied by another exponentially small
coefficient in every difference, since the derivative
terms involve only the divergences. Hence
\[
     \delta(N^2\Scal_\gamma)=E\epsilon m_0 ,
\]
with Lipschitz constant $E$ in $n$ allowing a fixed loss
of derivatives.

Solve
\[
       2\big((\lambda_1+n)^2-G_2(G_3+\mu)\big)
                              =N^2\Scal_{\widetilde\gamma}
\]
by taking the positive square root with $\mu$ and the
right side from the preceding iterate. By
\eqref{e:mushear} and the curvature estimate,
$n=E\epsilon m_0$ at every step and each update gains
a fixed exponential in the residual. Recompute the
momentum solution at each step. The finite iteration and
the two corrections after Lemma~\ref{l:patches} now apply
as in Section~\ref{s:lapsechange}. All conversions cost
at most $e^{C_j R}$ at a fixed order by \eqref{e:myrows}
and $m_0\le e^{C_bR}$. This yields \eqref{e:shearstart}.
\end{proof}
\section{Propagation of the shear}\label{s:sheartravel}

Use Lemma~\ref{l:shearstart}, the exterior comparison in
Section~\ref{s:iteration} and the notation of
\eqref{e:middlerates}--\eqref{e:m0}. Put
$t_-=\Delta-\sigma R/(2p)$ in the complete case and
$t_-=\Delta_*$ in the truncated case. The first is positive
for small $\sigma$ by \eqref{e:Jlarge}. We will prove
\begin{equation}\label{e:sheartravel}
 \begin{aligned}
    \delta P(t_-)&=\epsilon b J(t_-)(-c_*\partial_e\phi+E),
                          \qquad |c_*|=\mathsf B^{\pm1},\\
    \delta\ell,\ \delta\lambda_i,\ \delta X/|X|,\ \delta Y/|Y|
              &=E\epsilon b J_+
                    \quad\text{at }t_-\text{ in the complete case}.
 \end{aligned}
\end{equation}
Both solutions have $P,Q,n_3=E$ up to $t_-$ by integrating
backwards for $P$ and forwards for the decaying components
as in Section~\ref{s:flight}. In particular the two sets of
velocities have spatial derivatives $E$ by the initial
bounds and \eqref{e:axes}. The test includes the extra time
specified in \eqref{e:stop} for truncated intervals.

\subsection{A possible cancellation in a fast row}

The two transverse rows at entry can have very different
sizes. When following their difference from the left, we
must still use the reference value of one of them from the
right. In the complete case let $a'$ be the selected
supremum of the reference $Y$ at $\Delta$ in units of $y$,
multiplied by $e^{g_y\Delta}$. For a truncated interval
put $a'=a+z$. Define
\begin{equation}\label{e:shearweights}
 \begin{aligned}
   U&=a'e^{-g_yt},& V&=z e^{-g_zt},&
   C_z&=z e^{-g_yt},& W_b&=b e^{-g_xt},\\
   Z_0&=V+U W_b,& Y_0&=U+V W_b .
 \end{aligned}
\end{equation}
Since $g_x\Delta_*=O(R/u)=o(R)$, $W_b/b=\mathsf B^{\pm1}$.
We claim on the reference solution
\begin{equation}\label{e:shearsizes}
 \begin{gathered}
  |Z|\le\mathsf B Z_0,\quad |Y|\le\mathsf B Y_0,\quad
                              |X|/W_b=\mathsf B^{\pm1},\\
       a\le\mathsf B(a'+bz),\qquad
       a'\le\mathsf B(a+z),\qquad z/a'\le\mathsf B r b J_+ .
 \end{gathered}
\end{equation}
First for both solutions $|X|\le\mathsf B W_b$ by speed
contraction. The row equations \eqref{e:rowsource} for
$Z,Y$ after removal of $e^{-g_y t}$ have coupling at most
$\mathsf B W_b$ and $g_z>g_y$. Integration using
\eqref{e:shearstart} gives
\begin{equation}\label{e:smallfast}
         |Z|+|Y|\le\mathsf B(a+z)e^{-g_y t}
                         \le \mathsf B W_b^8 .
\end{equation}
For the reference solution these estimates extend to the
centre in the complete case since the integrated deviations
from the free rates are bounded. The equation for $X$
gives the matching lower bound using its initial size,
and we have $a'\le\mathsf B(a+z)$.

For the complete interval repeat the two-ended integration
in \eqref{e:tworows}, now with $Y$ prescribed on the right
and $Z$ on the left. Explicitly $e^{g_y t}V W_b$ is
decreasing and $e^{g_z t}U W_b$ increasing. The backwards
source for $Y$ is bounded by $\mathsf B$ times the ratio
of $Z$ to $Z_0$ times $VW_b+U W_b^2$, and the forwards
source for $Z$, after integration, by $\mathsf B$ times
the ratio of $Y$ to $Y_0$ times $U W_b+V b^2$, apart from
the small diagonal errors. Substitution as in that proof
gives the two row bounds in \eqref{e:shearsizes}. At the
left this gives $a\le\mathsf B(a'+bz)$. At the right,
the homogeneous term of $Z$ must satisfy
$V(\Delta)\le\mathsf B U(\Delta) W_b(\Delta)$ by
\eqref{e:bracketcost}, since $Z$ is active there.
Do this last calculation first on the selected original
ball. Conversion to $y$ inserts a further factor $r$ on
the right. As $g_z-g_y-g_x=2p$ this is precisely the last
inequality of \eqref{e:shearsizes}. In the truncated case
\eqref{e:smallfast} already gives $|Y|\le\mathsf B U$,
and forward integration gives the $Z$ bound. The last
inequality then uses $D_0>C_b+1$ and small $d$.

At $t_-$ in the complete case $|Y|\ge U/\mathsf B$ by
\eqref{e:phaseone}. All the fast weights in
\eqref{e:shearweights} after multiplication by $e^T$
and their reciprocals are bounded by $e^{C R}$. Indeed
$g_y t,g_z t=T(t)-T(0)+O(R)$ and $|\log a'|=O(R)$
by \eqref{e:shearsizes}. We can thus apply
\eqref{e:regularity-relative} as in Section~\ref{s:flight}.

\subsection{The first derivative at the next transition}

Set
\[
    \eta=m_0+bJ,\qquad Z_1=\eta Z_0,\qquad
             Y_1=C_z+\eta U,\qquad X_1=\eta W_b .
\]
The elementary products used in estimating the difference
are
\begin{equation}\label{e:shearprod}
 \begin{gathered}
  C_z W_b=bJ V,\qquad
  \eta V W_b=C_z(bm_0/J+b^2)e^{-2g_xt}=E C_z,\\
  \eta Y_0\le\mathsf B Y_1,\qquad
  W_bY_1\le Z_1,\qquad W_b Z_1\le |E|Y_1,\qquad
                             \eta W_b^2/(bJ)=E .
 \end{gathered}
\end{equation}
They follow by substitution and \eqref{e:m0}.
Let $N_0$ be one plus the supremum ratio of
$\delta(\lambda_i,n_i,\ell)$ to $\epsilon\eta$.
Use $N_Z,N_Y,N_X$ for the corresponding ratios of the row
differences to $\epsilon Z_1,\epsilon Y_1,\epsilon X_1$,
again increased by one. Write $N_*$ for their sum including
$N_0$.

From \eqref{e:weights} and the product structure there,
\begin{align*}
 |\delta R_{12}|&\le\mathsf B\epsilon X_1
                                     (N_0+N_X+|E|N_*),\\
 |\delta R_{13}|&\le\mathsf B\epsilon Y_1
                                     (N_0+N_Y+N_X+|E|N_*),\\
 |\delta R_{23}|&\le\mathsf B\epsilon Z_1 N_*,\\
 |\delta F_i|+|\delta J_i|&\le\mathsf B\epsilon\eta W_b^2 N_* .
\end{align*}
As before, when a coefficient takes the difference keep
the reference rows. For $ZX$ and $YX$ keep the reference
fast row next to $\delta X$. Thus $Z_1 W_b$ gains the
small factor in the second line while $Y_1 W_b\le Z_1$
in the third. Both differences in $ZY$ have the extra
gain by \eqref{e:smallfast} and
$Y_1/\eta\le C_z/b+U\le\mathsf B W_b^7$. In the last
line use that each term contains at least two rows.

It follows from \eqref{e:axes} as in \eqref{e:diffscalar}
that
\begin{equation}\label{e:shearscalar}
               \delta\lambda_i,\ \delta Q,\ \delta n_3,\
                               \delta\ell=E\epsilon\eta N_* .
\end{equation}
For $P$ we need that
\[
  \frac{\eta |P|}{bJ}\le |P|+
              \mathsf B\frac{m_0}{b}(J_+^{-1}+b^2)=|E|
\]
by \eqref{e:Jlarge}--\eqref{e:m0}. Thus on dividing the
difference equation by $\epsilon bJ$ the error has size
$E N_*$, by \eqref{e:shearprod}. We get
\begin{equation}\label{e:shearproduct}
 \frac{\delta P(t)}{\epsilon bJ(t)}
   =\exp\left(2\int_0^t(\widetilde\lambda_1-p)\,\dd s\right)
                       \frac{\delta P(0)}{\epsilon b}+E N_*.
\end{equation}
This gives $N_0\le\mathsf B+|E|N_*$.

In the row equations use the second diagonal propagators.
The weights after removal of their respective free
decays are nondecreasing. The third row has off-diagonal
difference $E\epsilon X_1N_*$ by \eqref{e:smallfast}.
For the second use
$\widetilde R_{21}\delta Z+(\delta R_{21})Z$ and
$(\delta R_{23})\widetilde X+R_{23}\delta X$, with combined
bound $\mathsf B\epsilon W_b Z_1 N_*=|E|\epsilon Y_1 N_*$.
For the first use $\widetilde R_{12}\delta Y+(\delta R_{12})Y$
and $(\delta R_{13})\widetilde X+R_{13}\delta X$.
Now $W_bY_1\le Z_1$ suffices since the leading terms involve
only $N_0,N_X,N_Y$. Diagonal differences use
\eqref{e:shearscalar}. With the initial bounds
\eqref{e:shearstart}, $a\le\mathsf B(a'+bz)$ and $bm_0=E$,
this proves
\[
 N_X+N_Y\le\mathsf B+|E|N_*,\qquad
       N_Z\le\mathsf B(1+N_0+N_X+N_Y)+|E|N_* .
\]
Hence $N_*\le\mathsf B$. Formula \eqref{e:shearproduct}
proves the first line of \eqref{e:sheartravel} since the
exponential factor has variation $E$.

Keeping the initial accuracy in the third and second rows
gives $|\delta X|\le |E|\epsilon X_1$ and
$|\delta Y|\le\mathsf B\epsilon(C_z+m_0 U)+|E|\epsilon Y_1$.
At $t_-$ in the complete case use
$C_z/U=z/a'\le\mathsf B r b J_+$, $m_0=E b J_+$,
$\eta\le\mathsf B b J_+$, and the lower bounds on both
row lengths. This proves the second line of
\eqref{e:sheartravel}, with fixed spatial orders by the
same relative interpolation.

In particular the complete preliminary factor is
$F_0=b J_+\ge e^{-C_bR}$. Since $J(t_-)=J_+e^{-\sigma R}$
and $|P(t_-)|\asymp p e^{-\sigma R}$, taking a logarithmic
difference at the exponentially small intermediate size
in Section~\ref{s:iteration} gives \eqref{e:phasein} with
one directional derivative. For truncation the gain is
$b e^{2D_0R}$. The three possibilities in
case~\ref{case:middle} are now covered by the choices of
Section~\ref{s:iteration}.
\section{An arbitrarily long nonflat Kasner interval}\label{s:free}

We complete the proof of Theorem~\ref{t:local} in
case~\ref{case:free}. The two contracting velocities can
coincide. We use only the isolated expanding direction,
allowing the full symmetric matrix of the second fundamental
form to vary when we impose the constraints.

\subsection{A slice with a short expanding row}

Measure time $s$ from $T=R_0$ and write
\[
       k=K_0^*+\cP,\qquad
       K_0^*=q\diag(u,-1-u,-u(1+u)),\qquad
  h_0=-\tr K_0^*,\quad \mu=q,\quad p=qu .
\]
The ratio $u$ is in $[1,U]$, and $h_0,p,\mu$ are comparable
with polynomially bounded reciprocals. Estimates on any fixed
multiple of the depth $R_0$ hold on the original ball in
Section~\ref{s:regularity-local}. In particular
$\partial^j(W,D,H)$ are bounded by $\mathsf B$ by
Theorem~\ref{t:recovery}. In this section take $R=K_0R_0$
for a sufficiently large constant $K_0$.
In the original labels we have
\begin{equation}\label{e:freeD}
       e^{-C R_0-\mu s}\le\|D\|_{\op}\le\mathsf B e^{-\mu s},
                    \qquad |\partial^j D|\le\mathsf B e^{-\mu s}.
\end{equation}
Indeed $\mu$ is the minimum of the constant model $G$.
Use the variation formula for $D$, inducting on derivatives
after multiplication by $e^{\mu s}$. For the lower bound
apply the rescaled propagator to a constant least eigenvector
as in \eqref{e:slowlower}. The cost of the initial inverse
is $e^{C R_0}$ independently of the later depth multiple.
This argument permits a multiple least eigenvalue.

On any specified prefix also
\begin{equation}\label{e:freec}
                 |c|+|A|\le\mathsf B e^{-\mu s}.
\end{equation}
To see this, use the full matrix $B$ in \eqref{e:regularity-bracket}
in Fermi components. The source containing a spatial
derivative satisfies this bound by \eqref{e:freeD}.
Use the constant operator $B\mapsto K_0^*B+BK_0^*$
and put the $\cP$ perturbation on the right. All rates
except the $11$ rate $2p$ are at most $-\mu$.
Integrate the latter entry backwards from a later endpoint
$s_f$ and all others forwards from zero. The weight
\[
                       e^{-\mu s}+e^{-2p(s_f-s)}
\]
has the property that each integration kernel times the
weight at its source, divided by the weight at the evaluation
time, is bounded by one. Thus the error $\cP$ times the
polynomial length can be absorbed in the weighted supremum.
The endpoint values are bounded. Choose $s_f$ sufficiently
far that the second term is no larger than the first on
the prefix. This requires only a larger fixed depth multiple.
The estimate for $A$ follows from $A=-\cD H$.
By \eqref{e:regularity-relative} both bounds extend to any fixed
spatial order since $\mu s=O(R)$. Equation \eqref{e:regularity-R}
then yields $|k'|\le\mathsf B e^{-2\mu s}$.

Let $f$ be a unit positive eigenvector. Its derivative
has size at most $\mathsf B e^{-2\mu s}$ by its gap.
In $(f^tD)'$ the decay rate is $h_0+p+\cP$ and the forcing
has bound $\mathsf B e^{-3\mu s}$. At time $s_*$ with
$T=R$, integration from $T=R/2$ gives
\begin{equation}\label{e:veryshort}
                   |f^t D|\le e^{-c_1 R}e^{-\mu s_*}.
\end{equation}
Here $c_1>0$ depends only on $U$, since $\mu/h_0$ and
$(h_0+p-\mu)/h_0$ are bounded below. Similarly choose
$\kappa>0$ depending only on $U$ such that at $s_*$
the speed is at most $e^{-\kappa R}$. Fix $0<d<\kappa/20$,
then take $K_0$ large so $C/K_0\ll\min(c_1,d)$ in
\eqref{e:freeD}.

Use $x_*=o$, $y=(x-o)/r$, $r=e^{-dR}$, and rotate the Fermi
frame by a spatial constant to diagonalize $k$ at $s_*,o$.
Take $Z=D_1$ as the positive row and $X=D_3$ the longer
of the other two rows there. Put $Y=D_2$.
At this point in the rescaled coordinates let $b=|X|$,
$e=X/b$, $v=Y/b$ so $|v|\le1$. On $|y|\le20$ at $s_*$
we obtain
\begin{equation}\label{e:freeentry}
 \begin{gathered}
  e^{-C_1R}\le b\le e^{-\kappa R/2},\quad
          Z/b=E,\qquad X/b=e+E,\qquad Y/b=v+E,\\
  (c,A)/b=E,\qquad k-k_*=E,\qquad
                k_*=k(s_*,o)=\diag(p_*,-m_*,-n_*) .
 \end{gathered}
\end{equation}
In fact \eqref{e:veryshort} gives the first small ratio at
the origin, and \eqref{e:freeD} bounds positive $y$
derivatives of the normalized rows by $\mathsf B r e^{C R_0}$.
This is also the bound on $(c,A)/b$ by \eqref{e:freec}.
All estimates include fixed spatial orders. The three
positive numbers $p_*,m_*,n_*$ have polynomially bounded
reciprocals and $p_*-p=\cP$. With this same Fermi frame
$k-k_*=E$ and $(c,A)/b=E$ persist for the prefix under
consideration by the bound on $k'$ and \eqref{e:freec}.

\subsection{A triangular equation for the stress}

Take $\epsilon=e^{-M R}$. Keeping $Z,X,\ell$ fixed change
$Y$ to $Y+\epsilon\phi Z$. This preserves the volume and
gives in this frame
\begin{equation}\label{e:freeshear}
 \delta B_{11}=\epsilon b(-\partial_e\phi+E),\qquad
     \delta B_{ij}=E\epsilon b\quad ((i,j)\ne(1,1)),\qquad
                       \delta A=E\epsilon b .
\end{equation}
Indeed $[Y+\epsilon\phi Z,X]$ gives the first term, and
$[Z,Y+\epsilon\phi Z]$ adds only $\epsilon(Z\phi)Z$.
The other terms from the basis change contain old small
coefficients. Use $A_i=D_i\ell$ for the lapse terms.

With the changed frame fixed, use the symmetric matrix $G$
as unknown. The equations are
\begin{align*}
   |G|^2-\tfrac12(\tr G)^2-N^2\Scal_\gamma&=0,\\
  b^{-1}\big(D_iG_{ij}-A_iG_{ij}
           -\Gamma_{iia}G_{aj}-\Gamma_{ija}G_{ia}\big)&=0 .
\end{align*}
Here the two trace terms in replacing $k$ by $G$ in
\eqref{e:regularity-constraints} cancel. At unchanged $G$ the residual
is $E\epsilon$ in both equations. In the momentum equation,
after division by $b$, the leading bracket change in
\eqref{e:freeshear} affects only connection entries with
three distinct indices. Their contractions with the diagonal
comparison matrix vanish. In the scalar equation derivative
terms have a row factor and algebraic terms are quadratic.

Put $X_0=e\cdot\partial_y$, $Y_0=v\cdot\partial_y$. On
variations of the form
\[
                  V=\begin{pmatrix}
                  r_1&0&s_1\\0&0&t_1\\s_1&t_1&v_1
                  \end{pmatrix}
\]
the linearization is
\begin{equation}\label{e:stress}
   V\longmapsto
     \big(2(p_* r_1-n_*v_1),X_0s_1,X_0t_1,Y_0t_1+X_0v_1\big)
\end{equation}
up to an operator of order one with coefficients $E$.
Indeed the scalar differential is $2k:V$ and the
momentum symbol uses the three normalized rows of
\eqref{e:freeentry}. A right inverse of \eqref{e:stress}
takes just integrations along $X_0$ for $s_1,t_1$,
then for $v_1$, and division by $2p_*$ for $r_1$.
Use zero integration data on the central plane as before.
It costs $\mathsf B$ and one derivative, including when
$v$ is parallel to $e$.

Apply this right inverse to the negative residual successively.
The differential differs from \eqref{e:stress} by $E$ also
after changes of size $E\epsilon$. The only nonlinear
remainder is the algebraic quadratic term in the scalar
equation. Each correction therefore gains a fixed exponential
in the new residual with loss of at most two derivatives,
and the total change of $G$ is $E\epsilon$. Apply the two
corrections after Lemma~\ref{l:patches}. Here the limiting
Kasner triples stay uniformly away from flat ones, and
Proposition~\ref{p:cube} requires no separation of the
negative velocities. As in Section~\ref{s:lapsechange} take
$M$ first for the final accuracy, then the finite iteration
count and orders for the inner accuracy. Orthonormalize the
proposed inner frame after the first correction by the
positive square root. We retain \eqref{e:freeshear} as well
as
\begin{equation}\label{e:freepert}
                         \delta D/b,\ \delta k,\ \delta H=E\epsilon
\end{equation}
on the inner ball. The frame itself is close in low orders
to the original test frame, as required in
Section~\ref{s:iteration}, by taking $M$ sufficiently large
for the low order conversions using the determinant.

\subsection{Growth before the end of the free interval}

Measure time $\tau$ from $s_*$. We test until
$\tau=(D_0+1)R/p$ and compare up to $\tau=D_0R/p$, for a
large fixed $D_0$ chosen after $M$. This requires only a
fixed multiple of $R$ in depth since $u$ is bounded.
Choose the prefix for \eqref{e:freec} accordingly.
Assume \eqref{e:test}. Section~\ref{s:iteration} gives
\eqref{e:match} and the $\mathsf B$ derivative bounds for
both solutions. In this comparison keep the Fermi components
from \eqref{e:freeshear}--\eqref{e:freepert}. In particular
both speeds are at most $\mathsf B b$ by contraction, and
$\widetilde k-k_*=\cP$.
To improve the latter estimate, integrate \eqref{e:regularity-bracket}
with constant matrix $k_*$ as in the proof of \eqref{e:freec}.
The forcing is $E$, the initial bracket is $E$, and we
can use the weight
\[
               e^{-cR}+e^{-2p_*((D_0+1)R/p-\tau)}
\]
for sufficiently small fixed $c>0$. All rates except
$2p_*$ are negative by the inverse power margins of the
free model. This gives $\widetilde B=E$ up to $D_0R/p$.
Also $\widetilde A=E$ by its definition. Thus
$\widetilde k'=E$ and $\widetilde k-k_*=E$ on this shorter
interval.

Let $J=e^{2p_*\tau}$, $f_1=1+bJ$. Denote by $\mathcal N$
one plus the sum of the supremum ratios of
$\delta k,\delta H,\delta D/b$ to $\epsilon f_1$, and of
$\delta B$ to $\epsilon bJ$. From $A=-\cD H$ and
\eqref{e:regularity-R}, with relative interpolation as before,
\[
       |\delta A|\le\mathsf B\epsilon b f_1\mathcal N,\qquad
                  |\delta k'|\le |E|\epsilon f_1\mathcal N .
\]
Indeed a differentiated bracket is accompanied by a row,
and products involving its difference contain another
small coefficient. Integrate for $k,H$, then use contraction
of the second solution's row equation. This gives
\[
          \delta k,\quad\delta H,\quad\delta D/b
                                   =E\epsilon f_1\mathcal N .
\]
In \eqref{e:regularity-bracket} the reference $B$ has size at most
$\mathsf B b$, and the source difference uses $f_1\le 2J$.
Consequently
\[
       \delta B'=k_*\delta B+\delta B\,k_*+E\epsilon b J\mathcal N .
\]
The largest growth rate is $2p_*$. It follows that
$\mathcal N\le\mathsf B+|E|\mathcal N$ and
$\delta B_{11}=\epsilon bJ(-\partial_e\phi+E)$.
Taking $\phi=e\cdot y$ and $2D_0>M+C_1+1$ contradicts
boundedness at $D_0R/p$. This proves case~\ref{case:free}
and completes the proof of Theorem~\ref{t:local}.
\addtocontents{toc}{\protect\newpage}
\contentspart{The absence of persistent spatial bounds}
\section{Returning the changes to a common slice}\label{s:cover}

We now pass from one observer to all observers. The depth needed
to return a change to a regular slice is $H$. The size of the
ball in which to look for its effect will be determined by
$m_x=-\log\|D(t,x)\|_{\op}$. The ratio $H/m_x$ need not be
bounded.

\subsection{A closed condition on data}

First use the space $\mathfrak D$ of all smooth vacuum data on
$\Sigma$, without prescribing mean curvature. Choose a chart on
$\Sigma$, compact boxes $P\subset\operatorname{int}P^+$ in the
chart, a smooth positive density $\alpha$ and three smooth
independent vector fields on a neighbourhood of $P^+$. Choose
a time direction. Use harmonic time $t$ starting at a large
integer $B$, with lapse $\sqrt{\det\gamma}/\alpha$ on that
slice. Orthonormalize the chosen fields there in the order given
and transport the frame. All these choices are fixed as the data
vary.

Take fixed rational numbers and positive integers satisfying
\[
  0<\theta_1<\rho<\theta_2<\theta_3<1,\qquad
        b\ge2,\quad C\ge2,\qquad 0<\delta<\theta_1/(10b).
\]
For $\theta_1\le a\le\theta_3$ and $C\le M\le10C$, write
$V(a,M)$ at $o$ for existence of a smooth vacuum solution in
this gauge from the specified data on the tube
\[
    t\ge B,\qquad |x-o|<r_a(t,o)=\exp(-m_o(t)^a),
\]
with the following estimates throughout it:
\begin{equation}\label{e:regularity-V}
 \begin{gathered}
 t^{1/b}\le M m_x,\qquad M^{-1}m_o\le m_x\le M m_o,\\
 (Mt)^{-1}\le h\le M,\qquad G\ge M^{-1}t^{-b}I,\qquad
                                      |W|\le M h ,\\
 \osc W\le M e^{-t^\delta},\qquad
 |\cD^j W|+|\cD^j D|\le M\quad(1\le j\le p_*).
 \end{gathered}
\end{equation}
The oscillation is on each entire ball. It suffices here to use
solutions on the indicated coordinate domains. All subsequent
operations with them use local uniqueness. In particular two
such solutions for the same data agree on their intersection.
Indeed,
\[
   M^{-1}t^{-b}\le m_o'\le 2M
\]
almost everywhere by \eqref{e:regularity-transport}. We require $B$ large
enough that the balls fit in the given chart with room to spare
and the inward speed of their boundaries exceeds
$10^4 e^{-m_o/M}$. This is possible uniformly even for
$M=10C$, since $m_o\ge t^{1/b}/M$. A backwards cone from the
intersection remains inside both balls. To justify the
comparison, first restrict both balls
to closed inner fractions close to one on a compact time
interval. Where the solutions agree, both lateral speeds have
a strict margin over the common light speed. By continuity
this margin persists for a short time on the intersection,
so the difference energy with either principal part continues
the equality. Increase the fractions to one. We will also compare
solutions very close in relative speed in this way.

\begin{proposition}\label{p:closed}
For the choices above the following subset of $\mathfrak D$ is
closed and nowhere dense:
\begin{equation}\label{e:fixedset}
         \{d:\ V(\theta_1,C)\text{ holds at some }o\in P\}.
\end{equation}
\end{proposition}

We first give the compactness argument, valid also with $P^+$
and any fixed $a,M$ as above. Suppose the data converge smoothly
and the centres converge. On each fixed finite time interval the
functions $m_o$ have uniformly bounded initial values and a
common Lipschitz bound. Pass to a subsequence with uniform
convergence on compact intervals. Both $N^{\pm1}$ and
$D^{\pm1}$ are bounded there by \eqref{e:regularity-transport}. All
derivatives have common bounds on strictly interior tubes.
For example, use the proof of Lemma~\ref{l:ordered} with
cutoffs equal to one on any fixed inner fraction sufficiently
close to one, supported in a larger such fraction. On a finite
interval all coefficients in the energy inequality are bounded
at each order, since $\Lambda$ there need only be bounded.
The embeddings and the equations for $D,H$ give the assertion
also in coordinates and with time derivatives. Thus the limit
is smooth on the open balls, with the specified initial data,
and obeys the equations and \eqref{e:regularity-V}. The limiting radius
is the one prescribed by the limiting $D$. This proves
closedness, allowing the centres to vary over a compact box.

\subsection{Choice of balls}

Fix $d\in\mathfrak D$ and form the compact set
\[
            K=\{o\in P^+: V(\theta_2,10C)
                              \text{ holds for }d\}.
\]
If it is empty we are done. Otherwise take the common solution
on
\[
          \mathcal U_t=\bigcup_{o\in K} B(o,r_{\theta_3}(t,o)).
\]
On these balls the bounds of Theorem~\ref{t:recovery} hold
uniformly at late times. Indeed take $L=m_o/(10C)$ and an
exponent strictly between $\theta_2$ and $\theta_3$ in
\eqref{e:speed}, reducing $\beta$ below $1/b$. Condition
\eqref{e:start} holds with a common bound on every late slice
by \eqref{e:regularity-V}. Finite time bounds are uniform by the preceding
argument. In particular on each ball
\begin{equation}\label{e:returnbg}
  H=H(t,o)+\cE,\quad H\ge c t^{1/b},\quad
  |W|\le10C h,\qquad |\cD^j W|=\cE\quad(j\ge1)
\end{equation}
at late times. For $H$ use Proposition~\ref{p:lapse}.

Prescribe an arbitrary finite order of approximation on the
initial slice. We shall choose the order and accuracy required
in Theorem~\ref{t:local} sufficiently large depending on it and
on this common background. Fix $\theta_3<\lambda<1$. At each
$o_i\in K$ choose a change given by that theorem with exponent
$\delta/2$ in \eqref{e:test}. Denote its times by $t_i,l_i$,
its depth by $S_i=H(t_i,o_i)$, and its entire comparison ball
of radius $20r$ by $Q_i$. We require $S_i\ge Y$ with $Y$ large.
Put
\[
          r_i=e^{-S_i^\rho},\qquad R_i(t)=r_{\theta_3}(t,o_i).
\]
We can arrange
\begin{equation}\label{e:returnscales}
 R_i(t_i)<r_i/100,\qquad Q_i\subset B(o_i,R_i(t)/100)
                                   \quad(t_i\le t\le l_i).
\end{equation}
Indeed $m_{o_i}\asymp S_i$ throughout this interval and
$Q_i\subset B(o_i,2e^{-S_i^\lambda})$. Constants of
comparability denoted by $\asymp_i$ in what follows may depend
on the sequence from Theorem~\ref{t:local} at this centre.
We take each $S_i$ sufficiently large along its sequence that
the strict power separations used below hold with those
constants. No uniform waiting time is needed.

Take a finite subcover of $K$ by the $r_i$ balls. In decreasing
order of radius keep a ball if it is disjoint from those already
kept. Relabel the retained choices. Then
\begin{equation}\label{e:disjoint}
 |o_i-o_j|\ge r_i+r_j\quad(i\ne j),\qquad
 K\subset\bigcup_i B(o_i,3r_i),\qquad
 \#\{i:n\le S_i<n+1\}\le C' e^{3(n+1)^\rho}.
\end{equation}
The last bound follows from ordinary volume comparison.

\subsection{One estimate for the return}

Starting with the common solution above all the $t_i$, solve
towards $B$ on $\mathcal U_t$. At $t_i$ insert the chosen data
on the side of smaller $t$, keeping $\alpha$ unchanged. The
solution so obtained is piecewise smooth with jumps confined
to the prescribed changes. We justify the construction and
its accuracy together.

As long as the new speed is at most twice the reference speed,
the difference is supported in
\begin{equation}\label{e:supportreturn}
           \bigcup_{j:\,t_j\ge t} B(o_j,R_j(t)/20)
\end{equation}
by finite propagation, since these balls expand sufficiently
fast towards $B$. At $t_i$ no earlier insertion in this
construction could have reached $B(o_i,R_i(t_i))$. For if
the ball from $j\ne i$ meets it, comparison of $m_x$ at the
intersection using \eqref{e:regularity-V} gives
\[
 (10C)^{-2}m_{o_i}(t_i)\le m_{o_j}(t_i)
                         \le (10C)^2m_{o_i}(t_i).
\]
Thus $R_j(t_i)$ and $R_i(t_i)$ are both less than $r_i/10$
by $\rho<\theta_3$, contradicting \eqref{e:disjoint}. This
also permits simultaneous insertions. Each change therefore
replaces exact vacuum data in an unaltered neighbourhood,
with an unchanged collar. The same argument at $t_j\le t_i$,
using the scale $S_j$, shows that the tube of radius $R_i(t)$
up to $t_i$ encounters no other jump.

Use tildes for the solution being constructed. Define
\[
  F=\widetilde W-W,\qquad Z=\widetilde D D^{-1}-I,\qquad U=hZ .
\]
Here $Z$ denotes a relative matrix. With $G(F)$ the linear
change of $G$ we have
\begin{equation}\label{e:returneq}
 \begin{aligned}
  F'={}&\cA^i(\delta_{ij}+Z_{ij})D_j F+\cA^i Z_{ij}D_j W\\
       &+\cQ(W+F,W+F)-\cQ(W,W),\\
  U'={}&(h'/h)U+[U,G]-hG(F)(I+Z).
 \end{aligned}
\end{equation}
Choose $m\ge6$ sufficiently large and then $\Lambda>0$.
Consider the square of the norm
\[
 \mathcal N^2=\sum_{j=0}^m\int_{\mathcal U_t}
      e^{2\Lambda H} \big(|\cD^j F|^2+|\cD^j U|^2\big)
                                               \alpha\,\dd x ,
\]
using the reference word derivatives and the symmetric product
for $F$. Between insertions, under $\mathcal N\le e^{-Y}$, we
claim that for large fixed $\Lambda$
\begin{equation}\label{e:returneng}
           -(\mathcal N^2)'\le a(t)\mathcal N^2,\qquad
               a\ge0,\qquad \int_B^\infty a(t)\,\dd t<\infty
\end{equation}
independently of the choices of times.

Indeed, at late times $|h'/h|\le C' h$ by \eqref{e:regularity-sym} and
\eqref{e:returnbg}, and the positive order derivatives of all
background coefficients in \eqref{e:returneq}, including
$h'/h$, are $\cE$. Factors of $1/h$ cost at most a power of
$t$. Undifferentiated commutator coefficients and divergence
terms cost $C_m h$. On the linear terms, using $U$ absorbs the
relative matrix cost, since $|\cD W|/h=\cE$. Differentiation
of the weight in space costs $O(\Lambda |A|)$ while in time it
gives $-2\Lambda h$ in the return direction. Choose $\Lambda$
to dominate the multiples of $h$.

For products of differences, one difference has order at most
$m-2$ after expanding the differentiated principal part, apart
from the term kept in divergence form in the energy. For every
point of the support, the two embeddings used in
Lemma~\ref{l:log} on its containing ball in \eqref{e:supportreturn},
enlarged to radius $R_j(t)$, bound such a factor by
\[
             C_m e^{(C_m-\Lambda)H}\mathcal N .
\]
Here and below one can allow a further fixed multiplier depending
on $\Lambda$. Indeed the lower bound for the weight uses the
infimum of $H$ on the ball, which differs from the value at the
point by $O(1)$. The inverse matrix costs $O(e^{2H})$ and the
inverse radius costs $e^{o(H)}$. Thus $C_m$ in the exponent
is independent of $\Lambda$. Taking $\Lambda$ larger if necessary
gives an integrable bound for these terms, also for the
derivatives of $Z$ arising in the divergence of the principal
part. This proves \eqref{e:returneng}, since the initial
compact time interval only adds a bounded coefficient.
The difference extends by zero across the edge of
$\mathcal U_t$ by \eqref{e:supportreturn}, so no regularity
of that edge is required.

At $t_i$ the norm increases by at most
$e^{-(A_0-\Lambda-C_m)S_i}$, using \eqref{e:accuracy} in
sufficiently many derivatives and \eqref{e:ordered}. Choose
$A_0>\Lambda+C_m+5$. Integrating \eqref{e:returneng} and
summing by \eqref{e:disjoint} gives $\mathcal N\le e^{-2Y}$
for large $Y$. This improves both the norm and the relative
speed bounds. The local solutions continue on each finite
interval between changes. In detail, solve first on a compact
neighbourhood of the support, using the given solution on the
collar by uniqueness. The norm bounds give coordinate bounds
there through order $m-2$ and uniform nondegeneracy on that
finite interval. Higher orders satisfy the differentiated
energy inequality with bounded coefficients, by induction
using the lower orders in products. Thus one can restart as
in Section~\ref{s:regularity-equations}. This gives the asserted piecewise
solution down to $B$.

By taking $m$ and then $\Lambda$ sufficiently large we have
through any prescribed finite coordinate order
\begin{equation}\label{e:returnerror}
    \sum_{k=0}^j|\partial^k(F,Z,\widetilde D-D,\widetilde H-H)|
                            \le e^{-Y-H}
\end{equation}
pointwise, with the right side evaluated at the point in
question. Indeed replacing frame derivatives by coordinate
derivatives costs at most $e^{C_j H}$ by \eqref{e:ordered}, and
the lapse follows from the determinant. The same reasoning
applies to the induced metric and second fundamental form.
We include at least $p_*+3$ orders. At $B$ extend the new data
by the original data outside the changed region. The result
$d_Y$ is smooth, satisfies the vacuum constraints and lies in
the prescribed neighbourhood of $d$.

\subsection{The new observer may be anywhere}

\begin{proof}[Completion of the proof of Proposition~\ref{p:closed}]
Suppose $d_Y$ admits $V(\theta_1,C)$ at $z\in P$. Call the
corresponding solution the candidate. To identify it on the
return region, first align its initial frame with the returned
one. The rotation is a function of the labels, within $e^{-Y/2}$
of the identity through order $p_*+1$ by \eqref{e:returnerror},
and is the identity outside the changed region on $B$. The
same rotation applies at all later times. It preserves $m_x$,
$h$ and the spectrum of $G$.

Suppose first that $|z-o_i|\le4r_i$ for some $i$. We claim
that up to $t_i$ the candidate contains $B(o_i,5r_i)$.
Use a first possible arrival of its $m_z$ at $C_*S_i$, where
$C_*$ is a sufficiently large fixed constant. Up to and
including this time the claim follows from
$\theta_1<\rho$. The same holds at $B$ since the initial
inverse speeds are bounded uniformly in $Y$.
On the intersection with $B(o_i,R_i(t))$ up to $t_i$ there
are no intervening jumps. Uniqueness from $B$ identifies the
candidate there with the returned solution, using the trace
from below at $t_i$. At $o_i$ the reference $m_{o_i}$ is at
most $2S_i+O(1)$ by the determinant and monotonicity of $H$.
The returned value differs by at most one. Thus \eqref{e:regularity-V}
rules out the first arrival, for example with $C_*=4C$ and
$S_i$ large.

At $t_i$ the candidate consequently has the prescribed changed
data on $Q_i$. Repeat the argument up to $l_i$, now with a
larger constant allowed to depend on the sequence at $o_i$.
As long as $m_z$ stays below this new threshold times $S_i$,
the candidate still contains $Q_i$. At a point of distance
$15r$ from the centre of $Q_i$ the candidate agrees in metric
with the reference solution throughout this part of the test.
Indeed at entry there is an unchanged annulus. By $G\ge0$
the speed cannot increase at any fixed label, and even the
entire length of the interval times the speed bound
\eqref{e:localtimes} is $o(r)$. Thus the domain of dependence
of the point misses the change. Its $m_x$ is at most $C_i S_i$
by \eqref{e:localtimes}. Taking the threshold above $2CC_i$
rules out arrival there as well. This choice can be made before
selecting $S_i$ along the sequence. The test \eqref{e:test} on
$Q_i$ would now hold in the candidate's own frame since
$t_i\ge cS_i$ and $C e^{-t_i^\delta}<e^{-S_i^{\delta/2}}$.
This contradicts Theorem~\ref{t:local}, including its allowance
for the initial rotation.

It remains to rule out
\begin{equation}\label{e:far}
                        |z-o_i|>4r_i\quad\text{for all }i .
\end{equation}
Choose $\rho<a<\theta_2$ and restrict the candidate to the
smaller tube of radius $r_a(t,z)$ computed with its own speed.
This tube meets no jump. Otherwise take the first such time
$t_i$. Up to this time the aligned candidate coincides with
the piecewise solution wherever the two are both defined on
this smaller tube. This follows by comparing on its intersection
with each of the retreating balls in $\mathcal U_t$.
At a point of contact, taking the trace from below and using
\eqref{e:returnerror}, the candidate $m_x$ is within one of
the reference value. Hence $m_z\asymp_i S_i$ there by
\eqref{e:regularity-V} and \eqref{e:localtimes}. Its smaller radius at
$t_i$ is less than $r_i/10$ since $a>\rho$, which contradicts
\eqref{e:returnscales} and \eqref{e:far}. The argument applies
to contact on the boundary as well, by taking limits from the
interior.

On this smaller tube replace the aligned candidate inside
$\mathcal U_t$ by the reference solution, keeping the aligned
candidate elsewhere. The two agree on an inner collar of the
edge by \eqref{e:supportreturn} and uniqueness. Thus this gives
a smooth solution with the original data and original frame at
$B$. We verify $V(\theta_2,10C)$ at $z$.

First, the replacement changes $m_x$ by at most one. The ball
computed with exponent $\theta_2$ for the resulting solution
fits strictly inside the smaller tube. Bounds for $m_x,h,G$
in \eqref{e:regularity-V} follow with room to spare by \eqref{e:returnerror}
and $H\ge c t^{1/b}$ on the replacement region, allowing also
the fixed finite interval. The same error bound controls the
changes of all quantities in the last line of \eqref{e:regularity-V} on
that region. In particular the coordinate derivatives of the
reference fields cost only $e^{o_j(H)}$ at each fixed order by
\eqref{e:recovery}. It remains to account for the alignment.
The bracket transforms by the orthogonal action plus terms
with a factor $D$ applied to the rotation. The latter are
bounded by $C' e^{-Y/2}\|D\|$. The variation of the rotation
on the smaller ball is at most $2e^{-Y/2}r_a(t,z)$. Both errors
are smaller than the allowance in the oscillation by the choice
of $\delta$. In the ordered derivatives of $W,D$ the leading
term is again an orthogonal action. Each remaining term uses
a positive coordinate derivative of the rotation, and at most
$p_*$ frame derivatives of $D,W$. These errors are uniformly
$O(e^{-Y/2})$. This proves \eqref{e:regularity-V}, including the bound
relative to $h$.

Consequently $z\in K$, contrary to \eqref{e:disjoint} and
\eqref{e:far}. We have obtained data outside \eqref{e:fixedset}
in an arbitrary neighbourhood of $d$.
\end{proof}
\section{Freedom to change the time function}\label{s:timechange}

The fixed choices at a regular slice in Proposition~\ref{p:closed}
will suffice because one regular observation persists under
small changes of the clock on a sufficiently late disc. The
perturbations here take place within a single spacetime.

\begin{lemma}\label{l:clock}
Suppose \eqref{e:speed}, \eqref{e:osc} and \eqref{e:start} hold.
For suitable parameters of Section~\ref{s:cover} and all
sufficiently large integers $B$, take a disc of $t=B$ about
$o$ with a margin inside the original tube. Use the original
labels on the disc. The following choices can be varied in an
open neighbourhood in the smooth topology:
\begin{enumerate}
\item the disc, as a parametrized spacelike graph,
\item the initial positive density and the three fields defining
      the initial frame.
\end{enumerate}
The choices at the centre of this neighbourhood give the original
disc, density and frame. For every such choice the harmonic
time $\tau$ starting at $B$ on the new disc admits
$V(\theta_1,C)$ at some label in a fixed interior box about $o$.
The disc and box may shrink with $B$.
\end{lemma}

\subsection{An estimate for a scalar wave}

Take
\[
           \theta<\theta'<\lambda<\theta_1<1 .
\]
Use \eqref{e:recovery} for $\theta'$ and work on retreating
balls of radius a fixed multiple of $e^{-L^\lambda}$, with
the factor $1+1/t$ as needed. For example, take the original
disc with radius $10e^{-L(B)^\lambda}$ and work subsequently
with factors between one and four. All estimates in this
section require only a fixed finite number of derivatives,
taken sufficiently far above $p_*$. Errors called $\cE$ can
be taken uniform for a sufficiently small neighbourhood chosen
after $B$. We describe below how to make the exponents independent
of $B$.

Write
\[
    u=\tau-t,\qquad P=u_t,\qquad Q=\cD u .
\]
First take the wave data on $t=B$. The scalar wave equation is
\begin{equation}\label{e:scalar}
 P_t=D_i Q_i+b_i Q_i,\qquad Q_t=-GQ+\cD P .
\end{equation}
The coordinate derivatives of $D$ are bounded by
$e^{-m+o(m)}$ for $m$ in \eqref{e:recovery}, as are those of
$GD=-D'$ and of $b=\Div_\alpha D$. It is useful to have this
bound on the commutator with multiplication by $G$ even though
the derivatives of $G$ itself may be large. For coordinate
multi-indices, denoting derivatives by subscripts, we have
\[
       (GQ)_I-GQ_I
       =\sum_{0<J\le I}\binom IJ
          \big((GD)_J-GD_J\big)\partial_x u_{I-J}.
\]
This follows by expanding $Q=D\partial_x u$. The highest order
of $u$ on the right is $|I|$.

Consequently the $L^2(\alpha\,\dd x)$ norm $Z_j$ of $P,Q$
through coordinate order $j$ satisfies
\[
       Z_j'\le C_j e^{-m+o_j(m)}
                     \big(Z_j+\|u\|_{H^j}\big)
\]
on the moving ball. The top order $-G$ has good sign. The
last norm is bounded by its initial value plus the time
integral of $Z_j$ since the balls decrease. As $m\ge L-O(1)$,
the coefficient times $1+t$ is integrable. We obtain uniform
bounds on $Z_j$ linear in the initial norms. The losses in
the coordinate Sobolev embeddings are at most $e^{O_j(L^\lambda)}$.
Now use $Q=D\partial_x u$ and
\[
      P_t=\alpha^{-1}\partial_a\big(
                  \alpha(D^t D)^{ab}\partial_b u\big).
\]
In each prescribed lower order $Q,P_t$ have coordinate bounds
$e^{-m+o(m)}$. Integration gives bounded derivatives of $P$
and $O(1+t)$ bounds for those of $u$. The corresponding time
derivatives follow by differentiating the same formulas and
using the mixed estimates of \eqref{e:recovery}. In particular
we can ensure $|P|+|Q|\le1/4$.

These arguments give a solution on the indicated domains
by linear hyperbolic continuation. If the initial disc moves,
use finite time continuous dependence up to $t=B+1$, on
interior balls with a margin, and start the estimates there.
The short band is available since the light travel distance is
much smaller than the margins. At the fixed $B$ all the needed
initial differences on this band can be made as small as desired
in any prescribed finite orders. The same reasoning applies to
changes of parametrization and of the initial orthonormal frame.

\subsection{The new labels}

Put
\[
 v=-Q/(1+P),\qquad F=\big((1+P)^2-|Q|^2\big)^{1/2},\qquad
                   V=\partial_t+v^i D_i .
\]
The new lapse is $N/F$ and the new normals, parametrized by $t$,
have tangent $V$, with $V\tau=F^2/(1+P)$. In particular
$\tau\asymp t$. Denote the new labels by $y$, so $Vy=0$ with
the prescribed values on the new disc. The spatial velocity
and its coordinate derivatives are bounded by $e^{-2m+o(m)}$.
Its integral from $t$ on is at most $e^{-L(t)}$ by monotonicity
of $L$ and $L\ge t^\beta$. The flow therefore stays inside the
larger balls when followed back to the disc. The spatial
differential of $y$ at fixed $t$ and its inverse are uniformly
close to the identity, and its prescribed higher derivatives
are bounded by differentiation of the flow. The limit
\[
                   y_*=\lim_{t\to\infty} y(t,o)
\]
exists and $|y(t,o)-y_*|\le C e^{-L(t)}$. Thus at all late
times the image of the working ball contains a ball of radius
$c e^{-L(t)^\lambda}$ about $y_*$. Its inverse is well defined
there. These statements include the short initial band with
the indicated margins by decreasing the neighbourhood.

In an orthonormal four-frame, boost first by $v$ and then
rotate the three spatial vectors to the new Fermi frame. Before
the rotation, the matrix of new speeds in the new labels is
\begin{equation}\label{e:newD}
    F^{-1}\big(I+(\sqrt{1-|v|^2}-1)\hat v\hat v^t\big)
                         D(\partial_x y)^t ,
\end{equation}
where $\hat v=v/|v|$ and the formula extends smoothly at zero.
Indeed, the boost in direction $v$ acts on the label functions
using $\partial_t y=-v^iD_i y$. Thus the optical speed at the
same event changes by bounded factors on both sides.

Let $t$ correspond to $(\tau,y_*)$. The new central logarithmic
inverse speed $\tilde m_{y_*}$ is comparable with $m(t)$ by
\eqref{e:recovery}. Hence the radius
$\exp(-\tilde m_{y_*}^{\theta_1})$ is much smaller than
$e^{-L(t)^\lambda}$. On changing $y$ within this new ball at
fixed $\tau$, the old time changes by at most
\[
                  C(1+t)\exp(-\tilde m_{y_*}^{\theta_1}).
\]
Indeed at fixed old time the label derivatives of $\tau$ are
$O(1+t)$ and the time derivative at fixed new labels is bounded
below. These estimates hold up to a first exit and preclude
one, since $L'$ is polynomially bounded. The comparability of
$m_x$ with $m(t)$ persists on the resulting graph by
\eqref{e:regularity-transport}. This proves the needed estimates for
the new speeds and their domain. At a common old time all
the paths under consideration remain in the larger ball
back to the base by the speed margin.

\subsection{The rotating frame}

Let $O$ be the spatial rotation, acting on the columns of the
boosted basis. With $Z_\mu=(\partial_t,D_i)$ the scaled original
four-frame, its equation has the form
\[
            VO=C_1 O,\qquad C_1^t=-C_1 .
\]
Each term of $C_1$ contains $v$ or a $Z_\mu$ derivative of $v$.
Indeed the old connection multiplied by $N$ is linear in $W$,
and the spatial rotation along the old normal vanishes. Applying
the product rule to the boosted basis gives precisely the
assertion. Thus $C_1$ and its required ordered derivatives are
$\cE$ by \eqref{e:recovery} and \eqref{e:scalar}. We claim
\begin{equation}\label{e:rotation}
                  |\cD^j O|=\cE\qquad(1\le j\le p_*+1).
\end{equation}
The commutator is
\[
  [V,D_i]=-G_{ik}D_k+v^j[D_j,D_i]-(D_i v^k)D_k .
\]
Except for $-G$ the coefficients and their required frame
derivatives are $\cE$. By induction, the equation for each
order has $-G$ on every derivative index and an integrable
error bounded by $\cE(1+|\cD^j O|)$. This first gives a
uniform bound along the new normals. For decay take
$s=t^{\beta/3}$, reducing $\beta\le1$ if necessary. From $s$
to $t$ replace $G$ on a normal by $G(\cdot,o)$, at cost
$\cE$ by \eqref{e:osc}. The propagator in each index is now
$D(t,o)D(s,o)^{-1}$, of norm at most $C e^{-L(t)+O(s)}$.
On all subintervals it is a contraction. This proves
\eqref{e:rotation} when $s\ge B+1$. If $s<B+1$, start at
$B+1$ with rotation close to the identity through the required
orders, say within $e^{-B}$ in coordinates. The error tail
from $B+1$ then still gives a stretched exponential in $t$.
All positive mixed derivatives in the $Z_\mu$ of the required
orders are likewise $\cE$ by the rotation equation.

We also need small oscillation of $O$ itself. On two normals
reaching the new ball at a common new time, compare at the
earlier old time
\[
                s=\max(B+1,t^\eta),\qquad
                       0<\eta<\beta\theta_1/3 ,
\]
outside the short band. The later rotations cost
$\int_s^\infty|\cE|=\cE(t)$. Up to $s$ a first coordinate
derivative of $O$ costs at most $e^{C's}$ by \eqref{e:ordered},
the wave estimates and differentiation along the flow. The
two labels at $s$ differ by at most a constant times the new
radius. When $s=t^\eta$ this suffices since
$\tilde m_{y_*}\ge c t^\beta$. When $s=B+1$ use the initial
closeness instead. We have proved $\osc O=\cE$.

\begin{proof}[Completion of the proof of Lemma~\ref{l:clock}]
On the new slices the connection in units of the new lapse
is obtained from the old one by the boost, rotation, the
factor $F^{-1}$, and terms with first derivatives of the
change of basis. In particular
\[
       \widetilde k=F^{-1}O^t k O+\cE,\qquad
       \widetilde G=F^{-1}O^t G O+\cE .
\]
The remaining fields have the same transformation to this
accuracy, with the orthogonal action on all indices.
Compare values of $W$ first at a common old time, then use
$W'=O(1)$ for the small time difference. Equations
\eqref{e:Wosc} and \eqref{e:rotation} and the bounded spatial
derivatives of $P$ at fixed old time give $\osc\widetilde W=\cE$. The new
spatial word derivatives use the old $D_i$ and $\partial_t$
with bounded coefficients, the latter with coefficients
$\cE$. Old words with a spatial derivative of $W$ are $\cE$,
also with time derivatives by the equations. The pure time
derivatives are bounded. The same holds for $P$. It follows
from the transformation of the connection that all required
positive new word derivatives of $\widetilde W$ are $\cE$.
For the matrix of speeds use \eqref{e:newD} and the rotation,
with the bounds for the label map.

Choose $b,C$ sufficiently large using \eqref{e:algebra} and
the speed comparisons, then $\delta$ smaller than the finitely
many decay exponents and $\theta_1/(10b)$. These choices allow
strict margins in \eqref{e:regularity-V} for every large $B$. The bounds
used to choose them are independent of $B$ once the initial
neighbourhood has been made sufficiently small on the short
band. In particular the cases in which the comparison starts
at $B+1$ use only times bounded by a fixed power of $B+1$.
Finally take $B$ large, then choose that neighbourhood.
The centre $y_*$ may be kept in a box of radius
$e^{-L(B)^\lambda}/4$ about the original centre, with ample
room for the new balls. This proves the lemma.
\end{proof}
\section{Two Cauchy surfaces}\label{s:regularity-slices}

We finish the passage to general initial data. There are two
reasons to move the initial surface. A harmonic time starting
on the given Cauchy surface need not reach the region being
observed. Also the return in Section~\ref{s:cover} is free to
change the mean curvature.

The space $\mathfrak D$ and its subspace of fixed nonzero
constant mean curvature are second countable and completely
metrizable. Indeed positive definiteness is open and the
equations are relatively closed in the smooth topology. Use
a countable atlas, compact coordinate boxes with rational
endpoints, the integer and rational parameters in
Section~\ref{s:cover} and countable dense choices of the
density and initial fields on the larger coordinate boxes.
There is room to extend data given on a smaller disc to such
a box. For a positive function or an invertible matrix of
component functions on a disc, compose on a slightly smaller
disc with a smooth radial map into the given disc
equal to the identity where the data are needed. In particular
one can keep the coordinate neighbourhood for the test fixed
even as the disc shrinks. Both directions of time are included.
By Proposition~\ref{p:closed} the complement of the union of
all these sets \eqref{e:fixedset} is a dense $G_\delta$ in
$\mathfrak D$. Denote it by $\mathfrak R$.

\subsection{Open maps of regular solutions}

Write $\mathfrak D_0$ for either data space. Fix one direction
of observation and let $\mathfrak L$ consist of the following
objects with the smooth topology:
\begin{itemize}
\item a smooth vacuum metric on $[-2,2]\times\Sigma$ for which
the first coordinate $s$ is temporal, increasing in the
observation direction, and $\partial_s$ is timelike, with data
at $s=0$ in $\mathfrak D_0$,
\item a smooth spacelike graph $s=f(x)$, $0<f<1$, with a
diffeomorphism $\varphi$ of $\Sigma$ giving the parametrization
$x\mapsto(f(\varphi(x)),\varphi(x))$.
\end{itemize}
Use a consistent normal orientation for taking data on the two
slices. This space too is second countable and completely
metrizable by openness of the strict inequalities and relative
closedness of the equations. The graph is Cauchy in the interior
of the slab. Every inextendible causal curve traverses the full
range of $s$ by compactness and the cone bounds, and crosses the
graph in just one direction.

Taking parametrized data gives continuous maps
\[
       p_0:\mathfrak L\longrightarrow\mathfrak D_0,\qquad
       p_1:\mathfrak L\longrightarrow\mathfrak D .
\]
Both are open, and $p_0$ is onto. Surjectivity uses a short
regular development with a rescaling of time. For openness,
perturb the data on the chosen surface. Use finite time Cauchy
stability in wave map gauge with the given metric as background,
fixing the coordinates, lapse and shift on that surface
\cite{Cauchy}. This gives nearby vacuum metrics on the original
slab. More explicitly, first extend the smooth reference metric
a little at the two ends by the local Cauchy theorem. One can
evolve from either surface in both directions, using a Cauchy
time through that surface \cite{BS} and finitely many regular
time intervals covering the compact slab. Restrict back to the
original coordinates. The strict causal inequalities persist.

For $p_1$ when a nonzero mean curvature $k_0$ is prescribed at
the first slice, solve also for a small normal graph near $s=0$.
Its mean curvature linearization at the given metric, up to
an overall sign, is
\[
                    -\Delta_{\gamma_0}+|K_0|_{\gamma_0}^2 .
\]
This is the first variation under normal displacement, using
the vacuum equation. Since $|K_0|^2\ge k_0^2/3$, this elliptic
operator is invertible on the closed slice. The implicit
function theorem in H\"older spaces and elliptic regularity
give the nearby smooth graph, depending continuously in the
smooth topology. Pull it back to $s=0$ by a small
diffeomorphism supported away from the second slice. This
proves openness also in this case.

It follows that for a dense $G_\delta$ of $d\in\mathfrak D_0$
the slabs with $p_1\in\mathfrak R$ are dense in $p_0^{-1}(d)$.
In fact write $p_1^{-1}(\mathfrak R)=\bigcap_n O_n$ with
$O_n$ open dense. For every basic open set $V$ in a countable
base of $\mathfrak L$, $p_0(V\cap O_n)$ is open dense in
$p_0(V)$. Remove the closures of the differences from
$\mathfrak D_0$. On every remaining fibre each $O_n$ is
relatively open dense. The fibres are closed, so the assertion
follows by Baire's theorem.

\subsection{A late disc in the development}

\begin{proof}[Proof of Theorems~\ref{t:derivatives},
\ref{t:profile} and \ref{t:regularity-main}]
Take $d$ with the fibre property just proved, for both
directions. Suppose its maximal development admits
\eqref{e:speed}, \eqref{e:osc} and \eqref{e:start} in one
direction. By Corollary~\ref{c:weyl} the central normal leaves
every regular compact slab. Use a global Cauchy temporal
function increasing in that direction and zero on the
original Cauchy surface \cite{BS}. Its value on the normal
tends to $+\infty$, since bounded time slabs are compact.
This escape holds uniformly on the shrinking late discs used
in Lemma~\ref{l:clock}. Indeed for a fixed global level, first
pass that level on the central normal, then on a neighbourhood
by continuity. All subsequently smaller discs contained in
that neighbourhood in the labels are past the level by
monotonicity on vertical lines.

We check acausality of a sufficiently late disc in the whole
development. Fix an earlier compact base of a retreating tube,
using \eqref{e:speed}, with all relevant later discs in its
interior. Any causal curve going back from a disc towards
smaller $t$ must reach the base before leaving the tube,
since the side retreats faster than light. If such a curve
could join two points of the same disc, it would have to leave
the tube since $t$ is temporal there. The second point would
then lie in the causal diamond of the compact base with itself,
by following its vertical segment back to the base. This
contradicts the uniform escape for late discs.

Thus a slightly enlarged closed disc of $t=B$ can be extended
to a smooth spacelike Cauchy surface strictly on the observation
side of the first by the extension theorem of Bernal and
S\'anchez \cite{BS}, applied on that side. In the orthogonal
splitting through the first surface, rescale the global time to
place the second graph strictly between zero and one. This
gives a slab in $p_0^{-1}(d)$. We may choose its second
parametrization to agree on the working disc with the original
labels up to a translation and, if necessary, a reflection.
For instance shrink a parametrized disc inside a slightly
larger one, linearize the embedding there and move its centre
and frame in a connected coordinate component. The resulting
isotopy of the smaller disc extends to an ambient one by
extending the velocity fields with a cutoff and integrating
them. Use the chart in the corresponding component of
$\Sigma$.

All nearby slabs in this fibre induce nearby parametrized
second surfaces in the same development. To see the continuity
in this statement, put the nearby metrics in wave map gauge
relative to the given one, with initial map the identity at
$s=0$ and the normals identified there. On a slightly shorter
compact slab containing both surfaces, continuous dependence
for the map equation gives maps close to the identity and
hence invertible onto their images. Uniqueness in wave gauge
identifies the metrics there, consistently with uniqueness of
the maximal development \cite{CBG,Sbierski}.

Apply Lemma~\ref{l:clock}, choosing $B$ large as there, and
choose the density and fields from the countable dense
families inside its neighbourhood. Take rational boxes around
the possible new centres, with the required exterior margins.
The lemma gives $p_1\notin\mathfrak R$ throughout a nonempty
open subset of the fibre. This contradicts the fibre property.
We have simultaneously excluded every chart and observer
satisfying \eqref{e:start}. Taking $\delta_1$ as in
\eqref{e:Wosc}, failure of \eqref{e:necessary} would supply
just such a sequence. This proves Theorem~\ref{t:derivatives}.
Proposition~\ref{p:optball} then gives Theorem~\ref{t:profile},
decreasing $\nu$ if needed. The reduction following
Theorem~\ref{t:profile} proves Theorem~\ref{t:regularity-main}.
\end{proof}
\section{An estimate in the volume of the labels}\label{s:regularity-volume}

We turn to observers for which only \eqref{e:speed} and
\eqref{e:osc} are given. An energy estimate in the fixed measure
$\alpha\,\dd x$ will allow us to count such observers. The
estimate must remain effective when almost all the time in
depth is spent close to the flat Kasner states of
Corollary~\ref{c:taub}.

Fix a chart and frame, and take a family of centres $o$ in
a compact interior box with common parameters and constants
in \eqref{e:speed}, \eqref{e:osc} and a common starting time.
Allow a separate $L_o$ at each centre, writing
$R_o=e^{-L_o^\theta}$. Take $L_o\le Ct$ by
Proposition~\ref{p:size}, increasing $C$ or grouping the
observers by integer bounds as necessary. Write
\[
              V_t(a)=\bigcup_o B(o,aR_o(t)).
\]
The notation $\cE$ is uniform for this family. As necessary
take compact closure of $(o,L_o)$ in the topology of convergence
of the centres and locally uniform convergence of the functions.
The bounds on $L_o,L_o'$ give compactness on finite intervals.
On every strict inner fraction of a limiting tube and every
finite time interval the solution is already given by the
original chart, by convergence of the balls. This gives common
smooth bounds on compact interior pieces and permits all the
uniform estimates of Sections~\ref{s:size}--\ref{s:contraction}.

\begin{proposition}\label{p:volume}
For each fixed $j\ge1$,
\begin{equation}\label{e:volume}
           \int_{V_t(1/16)}|\cD^j W|^2\alpha\,\dd x=\cE .
\end{equation}
We can localize this estimate. Suppose the centres lie in
a ball of radius $r$ and write $Z_o(t)=\int_{t_0}^t z(s,o)\,\dd s$
as in Section~\ref{s:contraction}. Put
\[
 V_t^r(a)=\bigcup_o B(o,a\min(r,R_o(t))),\qquad
          b_r(t)=r+\sup_o e^{-Z_o(t)} .
\]
Then, uniformly in $r$ and the selected centres,
\begin{equation}\label{e:localvolume}
   \int_{V_t^r(1/16)}|\cD^j W|^2\alpha\,\dd x
                             \le b_r(t)^3\,\cE .
\end{equation}
\end{proposition}

The curvature equation has a sign which survives even at
the slowest contraction rates. Two further energies for the
lapse and the frame then control all derivatives of the same
order.

\subsection{Weights and products}

Take any integer $p\ge5$ and then a constant $M$ large.
Let $\bar h_o$ denote the average from Section~\ref{s:size}
at $o$, and $C_0\ge\sup\bar h_o$. Take $\psi$ smooth,
nonincreasing, one on $[0,1]$ and zero from two on. Put
\[
 \begin{aligned}
  b_o&=r+e^{-Z_o},\qquad
      a_o=\min\left\{\frac{(1+1/t)R_o}{16},
           b_o+C\int_t^\infty e^{-\max(L_o,Z_o)}\,\dd s\right\},\\
  \chi&=\sup_o\psi(|x-o|/a_o)
                \left(b_o^{-3}(\bar h_o/C_0)^M\right)^{1/(2p)},
           \qquad w=\chi^{2p}.
 \end{aligned}
\]
It suffices to take $r$ bounded, since one large fixed $r$
gives \eqref{e:volume}. Both bounds on $a_o$ retreat faster
than light for large fixed $C$, by \eqref{e:speed} and
$\|D\|\le C'e^{-Z_o}$. On each support
$\bar h_o=h+\cE$ and $\bar h_o'=-|c|^2/4+\cE$ by
\eqref{e:averaged}. The Lipschitz weight satisfies
\begin{equation}\label{e:volweight}
 \begin{aligned}
   \|\chi\|_{2p}+\|\cD\chi\|_{2p}&\le C t^{C},\\
   w_t+|\cD w|&\le\big(3z-M|c|^2/(4h)+\cE\big)w .
 \end{aligned}
\end{equation}
Indeed $a_o\le C t^C b_o$ by splitting the integral where
$s^\beta=2Z_o(t)$ and using $Z_o(t)\le Ct$. Group the
$b_o$ in dyadic ranges $[b,2b]$, at most $O(t)$ ranges.
In each group all supports lie in one ball of radius
$C t^C b$, and the terms under the supremum and their frame
derivatives are $O(b^{-3/(2p)})$ since $\|D\|\le C a_o$.
This proves the first estimate. For the second use
$-b_o'/b_o\le z(t,o)=z(t,x)+\cE$ and first integrate along
$\partial_t+v^iD_i$ using the common upper bound for the
coefficient on the right, for each fixed $|v|\le1$.
The estimate passes to the supremum.
A countable dense set of $v$ gives the differential inequality
almost everywhere. On $V_t^r(1/16)$ we have
$w^{-1}\le C t^C b_r(t)^3$.

Use $\|F\|_w^2=\int w |F|^2\alpha\,\dd x$ and
$Z=\|\cD^p W\|_w$. For positive $i_j$ with sum $l\le p$,
excluding just the single factor of order $p$, we have
\begin{equation}\label{e:volprod}
        \left\|\chi^p\prod_j \cD^{i_j} W\right\|_2
                                 \le \cE(1+Z).
\end{equation}
To use the interpolation of Lemma~\ref{l:ordered} on this
union, we only need a function $W_0$ with
$|W-W_0|+|\cD W_0|=\cE$ on $\chi>0$. Average in coordinates
about $x$ with a smooth kernel of radius
\[
        s(x)=\tfrac18\sup_o (R_o/4-|x-o|)_+ .
\]
For an attaining centre the averaging ball is in $B(o,R_o/4)$.
Also $x$ belongs to some ball of radius $3R_{o'}/16$, so
$s(x)\ge R_{o'}/128$ and $\|D(t,x)\|/s(x)=\cE$. The bound on
the derivative of the average follows from the Lipschitz
bound on $s$. Now let
$L_i=\|\chi^i\cD^i W\|_{2p/i}$, $i\ge1$. At $i=1$ split
one factor as $\cD(W-W_0)+\cD W_0$ and integrate by parts
only on the first term. This gives
$L_1^2\le C_p L_0(L_2+L_1)$ with a common $L_0=\cE$,
absorbing the powers of $t$ from \eqref{e:volweight}.
For $1<i<p$ the adjacent order inequality is unchanged, with
a polynomial coefficient on $L_i$. Normalizing with
$\max(Ct^C,(Z/L_0)^{1/p})$ as in Lemma~\ref{l:ordered} gives
$L_i\le C t^C L_0^{1-i/p}(L_0+Z)^{i/p}$.
H\"older with the remaining $p-l$ factors of $\chi$ proves
\eqref{e:volprod}.

In weighted quadratic forms below we suppress errors of size
$\cE(1+Z)^2$. In particular we may permute spatial derivatives
in a word of order $p$ using \eqref{e:regularity-transport} and
\eqref{e:volprod}. Also for $u,v$ components of order $p-1$,
\begin{equation}\label{e:exchange}
         \int w\, D_i u\,D_a v\,\alpha\,\dd x
           =\int w\, D_a u\,D_i v\,\alpha\,\dd x
                               +O(\cE)(1+Z)^2 .
\end{equation}
The identity still holds with $G_{ab}$ inserted on both sides.
Integrate by parts twice. A derivative on the weight pairs
$\cD\chi$ in $L^{2p}$ with one field of order $p-1$
estimated by $L_{p-1}$.
A derivative on $G$ combines with that field in
\eqref{e:volprod}. The commutator and divergence terms obey
the same bound.

\subsection{Curvature and two divergences}

For spacetime curvature use the convention
\[
 e_0=N^{-1}\partial_t,\qquad
      \mathsf R_{abcd}=N^2\g(R^{\g}(e_a,e_b)e_d,e_c).
\]
Define
\[
 \mathsf E_{ij}=\mathsf R_{i0j0},\qquad
 \mathsf B_{ij}=\tfrac12\epsilon_{iab}\mathsf R_{abj0},\qquad
 \mathsf W=(\mathsf E,\mathsf B),\qquad \tau=\tr k .
\]
In the magnetic part $a,b$ are spatial. Both matrices are
symmetric and trace free in vacuum. For all ordered words
$I,J$ of lengths $p-1,p$ respectively put
\begin{equation}\label{e:UVP}
 U_I=\cD^I\mathsf W,\qquad V_J=\cD^J(\tau,A),\qquad
           P_{I,jk}=\cD^I(D_i\Gamma_{ijk}).
\end{equation}
Here $\cD^I$ denotes one word. We have
\begin{equation}\label{e:volhodge}
 Z\le C_p\|(U,V,P)\|_w+\cE(1+Z),\qquad
 \|(U,V,P)\|_w\le C_p(1+Z).
\end{equation}
Indeed the Gauss, Codazzi and momentum equations give
\[
 \begin{aligned}
 D_a\Gamma_{ijk}-D_i\Gamma_{ajk}
     &=\mathsf R_{aikj}+O(W^2),\\
 D_a k_{ij}-D_i k_{aj}&=\epsilon_{ail}\mathsf B_{lj}+O(W^2),&
              D_i k_{ij}&=D_j\tau+O(W^2).
 \end{aligned}
\]
The notation $O(W^2)$ means a fixed quadratic form. The
remaining spatial curvature components satisfy
$\mathsf R_{aikj}=-\epsilon_{aim}\epsilon_{kjn}\mathsf E_{mn}$.
After $p-1$ derivatives the quadratic terms are controlled by
\eqref{e:volprod}. Apply \eqref{e:exchange} to
$Y_i=\cD^I\Gamma_{ijk}$ and $Y_i=\cD^I k_{ij}$ to obtain
\[
 \|\cD Y\|_w^2=\|D_iY_i\|_w^2+
       \tfrac12\|D_aY_i-D_iY_a\|_w^2+O(\cE)(1+Z)^2 .
\]
Together with the invertible linear relation of $\Gamma$ to
$c$ this proves \eqref{e:volhodge}.

\subsection{The growth rate for curvature}

Let $\mathcal C$ be $N$ times the spatial curl, taken on one
index and symmetrized. With $\operatorname{tf}$ denoting the
trace free part, the vacuum Bianchi equations give
\begin{equation}\label{e:bianchi}
 \begin{aligned}
 \mathsf E'&=\mathcal C\mathsf B+
     3\operatorname{tf}\operatorname{sym}(k\mathsf E)
                                    +O(|A||\mathsf W|),\\
 \mathsf B'&=-\mathcal C\mathsf E+
     3\operatorname{tf}\operatorname{sym}(k\mathsf B)
                                    +O(|A||\mathsf W|).
 \end{aligned}
\end{equation}
Here the last terms are bilinear. To see the coefficient,
expand $\nabla^\mu R^\g_{\mu ij0}=0$ using the spacetime
index convention above. The scaled connections with a time
index on a spatial derivative are $k_{ij}$ for
$\nabla_{e_i}e_0$ and for the $e_0$ component of
$\nabla_{e_i}e_j$. Their three contributions to $\mathsf E'$
are $-\tau\mathsf E$, $k\mathsf E$ and the contraction of
$k$ with the purely spatial curvature. The latter contributes
$2\operatorname{sym}(k\mathsf E)-\tau\mathsf E$ up to trace.
Differentiating $N^2$ adds $2\tau\mathsf E$. Symmetrizing
and removing the trace gives the first equation, and duality
gives the second. The curl $\mathcal C$ is formally self-adjoint
for $\alpha\,\dd x$ since $\alpha N\,\dd x$ is spatial volume.

For any symmetric trace free three by three matrix $X$,
$\tr(X^4)=|X|^4/2$ by the characteristic equation. Thus
$|(X^2)_{\rm tf}|=|X|^2/\sqrt6$, and
\begin{equation}\label{e:tfbound}
 \begin{aligned}
     3\tr(kX^2)
       &\le\big(-h+\sqrt{3/2}\,|k_{\rm tf}|\big)|X|^2\\
       &\le\big(-3|n|^2/(8h)+\cE\big)|X|^2 .
 \end{aligned}
\end{equation}
Here \eqref{e:algebra} gives
$3|k_{\rm tf}|^2/2=h^2-3|n|^2/4+\cE$ and $1/h\le2t$.

For a system with the principal part of \eqref{e:bianchi}
or the scalar wave, commute $q=p-1$ or $p$ spatial derivatives.
The contribution from the derivative indices to the pointwise
quadratic form for the half squared norm is bounded by
\begin{equation}\label{e:slots}
  \left(-qz/2+C_p |c|^2/h+\cE\right)|X_{\rm all}|^2 ,
\end{equation}
where $X_{\rm all}$ denotes the full differentiated array.
In fact one gets $-G$ in each slot from time and a bounded
matrix times the bracket in one slot from space. For
$z\ge h/64$ use $C_p|c|\le qz/2+C'_p|c|^2/h$.
Otherwise each component with a transverse slot has at least
$h/4$ extra damping. A spatial commutator pairing two entirely
longitudinal words uses only $c_{1A1}$ and $A_i$, which are
$\cE$ by the gap and $[k,n]=\cE$. Absorb all other products
with the extra damping using Cauchy's inequality. The
pointwise rotation for this argument is never differentiated.

By \eqref{e:tfbound} the undifferentiated $k$ in
\eqref{e:bianchi} costs at most $\cE$. A positive derivative on
a coefficient times the remaining derivatives of $\mathsf W$
uses \eqref{e:volprod}, since $\mathsf W$ is linear in
$\cD W$ plus quadratic terms in $W$. The curl flux is
absorbed by \eqref{e:volweight}, using that its symmetric
principal symbol has norm at most one on unit covectors.
The weight derivative absorbs the positive term in
\eqref{e:slots} for large $M$. The cost $3z$ of local
normalization is paid by $qz$ in the squared norm. Thus
\begin{equation}\label{e:U}
               (\|U\|_w^2)'\le\cE(1+Z)^2 .
\end{equation}

\subsection{The two sign identities}

The wave equations for the lapse variables are
\[
      \tau'=D_i A_i+b_i A_i+\tau^2-|k|^2,\qquad
                         A_i'=D_i\tau-G_{ij}A_j .
\]
After $p$ derivatives the only reaction of undetermined sign,
up to the small errors, is $-2G_{ab}\cD^J k_{ab}$ in the
first equation. Write $u=\cD^I\tau$, $K_{ab}=\cD^I k_{ab}$.
In its pairing with the differentiated trace we have, with
$\alpha\,\dd x$ understood,
\[
 \int w\,D_i u\, G_{ab} D_i K_{ab}
 =\int w\,D_i u\,G_{ab} D_a K_{ib}
 =\int w\,D_a u\,G_{ab} D_i K_{ib}
 =\int w\,D_a u\,G_{ab} D_b u .
\]
Here and in the next calculation the displayed equalities omit
errors. The three steps use Codazzi, \eqref{e:exchange} and
momentum, respectively, so their total cost is bounded by
$C_p\|U\|_w\|V\|_w+\cE(1+Z)^2$. The final integral is
nonnegative. Apply \eqref{e:slots} to the remaining terms,
increasing $M$ as necessary. We obtain
\begin{equation}\label{e:Vwave}
       (\|V\|_w^2)'\le C_p\|U\|_w\|V\|_w+\cE(1+Z)^2 .
\end{equation}

For the last energy differentiate
$\Gamma_{ijk}=\g(\nabla^{\g}_{D_i}e_j,e_k)$, using
$\nabla^{\g}_{\partial_t} e_j=A_j e_0$. This gives
\[
    \Gamma_{ijk}'=-G_{ia}\Gamma_{ajk}+\mathsf R_{0ikj}
                              +A_j k_{ik}-A_k k_{ij}.
\]
Consequently
\[
 \begin{aligned}
 P_{I,jk}'={}&-\sum_{\text{slots of } I} G\cdot P_{I,jk}
            -2G_{ia}D_i\cD^I\Gamma_{ajk}\\
        &+k_{ik}\cD^I D_i A_j-k_{ij}\cD^I D_i A_k+\mathcal R_{I,jk},\\
              \|\mathcal R\|_w\le{}& C_p\|U\|_w+\cE(1+Z).
 \end{aligned}
\]
In the sum $G$ acts on the indicated derivative slot.
In fact $D_i\mathsf R_{0ikj}$ is a sum of products of $W$
with $\mathsf W$ by the vacuum curvature divergence equation
with second index zero. The time derivative is absent by
antisymmetry. Only $W\cD^I\mathsf W$ needs to be retained.
Also $D_i G_{ia}$ is algebraic by momentum, so that the term
$\Gamma_{ajk}\cD^I(D_iG_{ia})$ uses \eqref{e:volprod}.

Put $Y_i=\cD^I\Gamma_{ijk}$. For the term with coefficient
$-2$ we have
\[
 \int w\,(D_bY_b)G_{ia}D_iY_a
    =\int w\,G_{ia}D_iY_b\,D_bY_a
    =\int w\,G_{ia}D_bY_i\,D_bY_a .
\]
This uses \eqref{e:exchange} and the curl of $\Gamma$. The
cost is at most $C_p\|U\|_w(\|U\|_w+\|P\|_w)+\cE(1+Z)^2$
by the divergence and curl estimate for $Y$. The last integral
is nonnegative. Thus
\begin{equation}\label{e:Pdiv}
 (\|P\|_w^2)'\le C_p\big(\|U\|_w^2+
        (\|U\|_w+\|V\|_w)\|P\|_w\big)+\cE(1+Z)^2 .
\end{equation}

\begin{proof}[Proof of Proposition~\ref{p:volume}]
By \eqref{e:volhodge}, \eqref{e:U}, \eqref{e:Vwave}
and \eqref{e:Pdiv}, the logarithmic derivative of
\[
            1+\|U\|_w^2+t^{-4}\|V\|_w^2+t^{-8}\|P\|_w^2
\]
is at most $C_p t^{-2}+\cE$. This gives a polynomial bound
for $Z$. Choose $p$ also larger than $j$. The single lower
order factor in \eqref{e:volprod} then gives
\eqref{e:localvolume} by the bound on $w^{-1}$.
\end{proof}
\section{Counting observers by frame flows}\label{s:maximal}

There is a simple way to use \eqref{e:volume} even when the
large derivatives occur away from the observer. In one direction
we vary the parameters of a frame flow to cover a ball about
the observer. In the other we vary its starting point, with
the parameters fixed. The latter change of variables preserves
the volume of labels to high accuracy.

\begin{lemma}\label{l:maximal}
With the hypotheses of Proposition~\ref{p:volume}, for each
fixed $j\ge1$ there are $\nu,\eta>0$, with $\nu<\beta$, such
that for all sufficiently late $t$
\begin{equation}\label{e:maximal}
  \int_{V_t(1/32)} \sup_{y\in\cB_t(x,\exp(t^\nu))}
                   |\cD^j W(t,y)|^2\,\alpha(x)\,\dd x
                                  \le e^{-t^\eta}.
\end{equation}
On $V_t^r(1/32)$ as in \eqref{e:localvolume} the right hand
side can be replaced by $b_r(t)^3 e^{-t^\eta}$.
\end{lemma}

\begin{proof}
Set $R=e^{t^\nu}$ with $\nu$ sufficiently small. Use exponential
coordinates of the first kind,
\[
        \Phi_x(a)=\exp(a^iD_i)x,\qquad |a|\le C_1R^2 ,
\]
at fixed $t$, starting in $V_t(1/32)$. Here the exponential
is the time one flow of the indicated vector field. All these
flows stay in the corresponding balls of $V_t(1/16)$ by
\eqref{e:speed}. For fixed $a$ the map of $x$ is injective
and its Jacobian with respect to $\alpha\,\dd x$ is
$1+\cE$, since its generating field has divergence $a^i b_i$.

Fix $x$ instead. On its containing ball the bracket of the
$D_i$ agrees up to $\cE$ in frame components with a constant
bracket $[\cdot,\cdot]_0$ of the form
\[
       B_a v=[a,v]_0=\lambda\det(f,a,v)f,\qquad |f|=1 .
\]
This follows from \eqref{e:algebra}, diagonalizing $n$ at
the centre and retaining just the largest eigenvalue in
absolute value. In particular $B_a B_v=0$ for all $a,v$.
In the frame at the image,
\begin{equation}\label{e:expmap}
       \dd_a\Phi_x=I-\tfrac12 B_a+O(\cE),\qquad
      (\dd_a\Phi_x)^{-1}=I+\tfrac12 B_a+O(\cE).
\end{equation}
Indeed the variation of the flow in parameter direction $v$
has frame components satisfying
$u'=v-B_a u+O(\cE)|a|u$ with $u(0)=0$.
The propagator of $-B_a$ and its inverse are linear in flow
time. Conjugating by it costs only a power of $R$, absorbed
by the error for small $\nu$.

Lift a path of optical length at most $R$ from $x$, starting
at $a=0$. Its parameter displacement perpendicular to $f$ is
at most $2R$ by \eqref{e:expmap}. Since $B_a$ only uses this
perpendicular component, the full displacement is at most
$C'R^2$. Take $C_1>2C'$. The lift cannot leave the parameter
domain and has a unit ball to spare at the endpoint. On this
unit ball use $H^1\subset L^6$ for $U$ and $\cD U$ pulled
back by $\Phi_x$, then $W^{1,6}\subset L^\infty$ for $U$.
Each step uses only the bound $C R^2$ on $\dd_a\Phi_x$ in
the moving frame. Taking $U=\cD^j W$ gives
\[
 \sup_{\cB_t(x,R)}|\cD^j W|^2\le
     C R^8\int_{|a|\le C_1R^2}\sum_{i=j}^{j+2}
                            |\cD^i W(\Phi_x(a))|^2\,\dd a .
\]
No injectivity of the parameter chart was needed. Integrate
in $x$, using the Jacobian for fixed $a$, and then in $a$.
The loss is at most $C R^{14}$. In the local assertion
all flows from $V_t^r(1/32)$ stay in $V_t^{r'}(1/16)$
with $r'=C R^2 b_r(t)$, by $\|D\|\le C'e^{-Z_o(t)}$
on each ball. Thus \eqref{e:localvolume} costs at most
$C R^6 b_r(t)^3$ in place of the volume factor one.
Choose $\nu$ small enough in terms of the decay exponents
in the three orders.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:null}]
Use $j=p_*$ in Lemma~\ref{l:maximal}. Even without a
genericity hypothesis, summing over integer slices shows that
almost every centre in such a family admits \eqref{e:start}
and hence \eqref{e:recovery}. On the residual set the bound
\eqref{e:necessary} requires that eventually at every centre
\[
           \sup_{\cB_t(o,R/2)}|\cD^{p_*} W|>1 .
\]
Here use \eqref{e:necessary} with an exponent smaller than
$\nu$. Group the centres by an integer starting time for
this inequality and call one such group $K$. Since
$\|D^{-1}\|\le e^{C't}$, for fixed large $A$ every point
within $e^{-At}$ of $K$ lies in $V_t(1/32)$ at optical
distance less than one from some point of $K$. Thus the
integrand in \eqref{e:maximal} exceeds one throughout this
neighbourhood. Taking $t=|\log\ell|/A$ and decreasing $\eta$
gives the stated neighbourhood estimate, also in outer volume.

For the countable grouping use interior boxes, starting times,
integer bounds on constants, smaller positive rational
$\beta,\delta$ and a larger rational $\theta<1$. No grouping
by the functions $L_o$ is needed. On a fixed chart use a
common smooth Fermi frame locally. Passing to it from another
such frame is a rotation depending only on the labels.
Proposition~\ref{p:size} shows that this changes the oscillation
bound by at most $O_o(R_o+e^{-L_o})$, which is still $\cE$.
This allows the same countable grouping after the change and
finishes the proof.
\end{proof}

In particular one can measure the exceptional volume on
the scale given by the integrated least contraction rate.
For each group $K$ in the proof there are $\nu_1,\eta_1>0$
such that for any ball $B$ of radius $r$ and all large $t$,
\[
  \left|\bigcup_{\substack{o\in K\cap B\\ e^{-Z_o(t)}\le r}}
           \cB_t(o,\exp(t^{\nu_1}))\right|_3
                 \le C r^3 e^{-t^{\eta_1}}.
\]
Indeed take $\nu_1<\min(\nu,\eta)$ and $\eta_1<\eta$.
The integrand in \eqref{e:maximal} exceeds one on the
whole union. Apply the local assertion with just the
indicated centres and radius $C\exp(t^{\nu_1})r$,
since their light speeds are bounded by $C'e^{-Z_o(t)}$
and by \eqref{e:speed}.
For instance if $\beta\ge1/2$, Proposition~\ref{p:leastintegral}
allows $r=e^{-c m(t)}$ at arbitrarily late era endings
at the given observer, for some $c>0$. More generally if
$1/\beta-1<(1+\sqrt{1-\theta})^2$, one may take
$r=\exp(-m(t)^\lambda)$ for some $\lambda>\theta$
on such a sequence. Both radii lie well inside the tube
of \eqref{e:speed}.

\readingpart{The last transition at fixed marks}
\contentspart{The duration of a prediction at fixed marks}
\section{The duration of a fixed observation}\label{s:fixedmarks}

The preceding estimates permit a change of regularity along
a history that continues to oscillate. To give a prescribed
observer a last transition, we must control both the growing
curvature component and the arrival of the observer in the
region where it vanishes. We return to the initial surface
with the mark held fixed and allow all smooth vacuum changes
in a finite Sobolev ball.

\subsection{The comparison}

Let $d=(\gamma_0,K_0)$ be smooth vacuum data on a closed
three-manifold $\Sigma$. Work in the maximal globally
hyperbolic development \cite{CBG,Sbierski} and choose either
time direction. A mark $z$ specifies an initial point and
spatial covector, for a particle of unit mass or for light
with nonzero covector. Use the same mark in each development.
For instance, zero covector gives the normal geodesic of
the same point in the new metric.

Use the electric and magnetic parts of the Weyl tensor in
any orthonormal frame to form $\cW=E+iB_{\rm mag}$. Measure
\[
    \mathfrak S=\frac{6(\tr\cW^3)^2}{(\tr\cW^2)^3},
       \qquad V=\tfrac14\log|\tr\cW^2|
\]
in fixed curvature units. A transverse crossing of the
negative real axis by $\mathfrak S$ records a transition of
strength $\cA=-\mathfrak S$. The BKL parameter $u>1$ at
the transition gives to leading order
\[
                      \cA=\frac{27u^4}{4(u^2-1)^3}.
\]
The value $u=2$ separates continuation of the era from
its end. Thus we count an end at $\cA\ge4$. To deal with
arbitrarily close approaches to 2 we allow the threshold
$4+\tau e^{-\sqrt V}$, $0\le\tau\le1$, at large $V$.
Consecutive ends give a digit, the number of crossings
between them including the second. Proposition~\ref{p:calibration}
shows that these are the digits of an exact BKL sequence.

We assume a \emph{regular oscillatory tail} on the reference
geodesic. Here is one sufficient set of conditions. In
harmonic time $t$ tending to infinity use labels transported
along the normals, and let $o$ be the limiting label of the
geodesic. Write $k$ for the expansion tensor and $c$ for
the spatial commutators in a nonrotating orthonormal frame,
both multiplied by the lapse. Suppose that on
$|x-o|<\exp(-t^a)$, $0<a<b$, the coordinate speed of light
is at most $C e^{-t^b}$ and
\[
    |(k,c)(t,x)-(k,c)(t,o)|\le C e^{t^a}|x-o|^\sigma,
       \qquad \sigma>0,\qquad
                    \tr k(t,o)\longrightarrow0 .
\]
The geodesic runs inside these balls eventually. The chart
extends along the verticals to a regular disc.
Definition~\ref{d:regular} gives the more general assumption
used below. The reduction to an infinite sequence of
transitions and the spatial estimates on these tubes use
Sections~\ref{s:size}--\ref{s:curvature}. The hypotheses apply only
to the reference development. All changes of data will be
smooth and solve the full vacuum constraints, with no
symmetry imposed. For the finite sets below one can also
prescribe the original nonzero constant mean curvature on
$\Sigma$.

Start counting sufficiently late in a free epoch, fixing
the affine parameter of this starting point from $\Sigma$.
We discard the incomplete first era. For a small initial
error $\ep=e^{-Y}$ put
\[
 J_z(Y)=\#\{\text{ends of eras before the first time } V=Y
                              \text{ on the reference geodesic}\}.
\]
Take distance in $H^q\times H^{q-1}$ for sufficiently large
fixed $q$, in a fixed smooth atlas.

\begin{principal}[Length of a prediction]\label{t:prediction}
Fix finitely many marks with regular oscillatory tails.
For almost every common $\tau$ and all sufficiently large
$Y$, the following hold for each of them.
\begin{enumerate}
\item Every perturbation of size less than $e^{-Y}$
preserves the first $J_z(Y)-C$ complete digits.
\item One perturbation of this size gives all these marks
at most $J_z(Y)+C$ ends of eras each. They enter open
regions with a single nonflat Kasner asymptote.
\end{enumerate}
Here $J_z(Y)\to\infty$ and $J_z(Y)=O(\log Y)$.
There is no bound assumed on the gaps between transitions
or on the digits. If successive crossing depths $V_i$
satisfy $V_{i+1}\le V_i^{C_0}$ eventually, one can take
$\tau=0$.
\end{principal}

This is Proposition~\ref{p:horizon} and
Theorem~\ref{t:finite}. On the new ends
$|\tr\cW^2|\to\infty$ and $\mathfrak S$ tends to a real
number in $(0,1]$ along every inextendible causal curve
starting sufficiently far inside. The changes therefore
affect the fate of whole neighborhoods of the marks.
By taking increasing finite sets and orders, one sequence
converging in $C^\infty$ gives every mark of a prescribed
countable set a last transition for all sufficiently large
indices, depending on the mark.

\subsection{Populations}

Let $\Lambda_0$ denote canonical phase volume on the two
copies of the cotangent bundle used for particles and
light. Any smooth positive density gives the same null
sets. A population launched normally has zero phase
volume. More generally one can prescribe a field of
observers by a smooth one-form $P$ on part of $\Sigma$,
taking the covector at each point $x$ to be $P(x)$.

For measures on the full space of marks we will also use
the following condition on an individual history. In the estimates
\eqref{e:est} let $e^{-m}$ be the greatest coordinate speed
of light at the center and $e^{-m^\theta}$ the tube
radius. Suppose that for some $D>1$ with $\theta D<1$,
every sufficiently late interval
\[
                   X\le V\le X^D
\]
contains a crossing of strength at least one. This allows
the ratios of consecutive crossing depths to be unbounded.

\begin{principal}[A common perturbation]\label{t:population}
There exist smooth vacuum data $d_j\to d$ in $C^\infty$
such that for $\Lambda_0$ almost every mark with a regular
oscillatory tail, the same mark has a single Kasner end
for all sufficiently large $j$. Its retained initial record
tends to infinite length.

The same conclusion holds for any given finite Borel
measure on a prescribed smooth field of particles or
light rays, including all the normals. For a general
finite Borel measure it holds on restricting to regular
oscillatory tails satisfying the interval condition above.
\end{principal}

These statements allow individual choices of clock and
frame. For phase volume, light fields and the general
measure with the interval condition one may keep a
prescribed nonzero constant mean curvature, by
Theorem~\ref{t:phase} and Corollaries~\ref{c:field}
and~\ref{c:pop}. For particle fields we move the initial
surface. Theorems~\ref{t:normal} and~\ref{t:radialfield}
give geometric conditions under which one can keep its
mean curvature. For moving particles a change of the
magnitude of the launch covector can compensate for
focusing in one direction.

Theorems~\ref{t:fields}, \ref{t:normal},
\ref{t:radialfield} and~\ref{t:adaptive}
give the upper count of Theorem~\ref{t:prediction} on
compact uniform families under their respective hypotheses.
The exceptional fraction can be at most $\ep^M$ for
any fixed $M$, with the constant in the count depending
on $M$. Corollary~\ref{c:list} allows the choice of a
probability distribution of perturbations before choosing
the population.

\subsection{The spatial and gravitational accuracies}

In the vacuum solutions on the three-torus constructed
in \cite{Spatial} the normal observers of a compact set
$K$ of initial volume fraction arbitrarily near one have
infinite records. These solutions have four freely variable
functions and trivial conformal group. Use the era count
from launch with threshold 4. For $x\in K$ let $r_n(x)$
be the distance to a point of $K$ differing in its first
$n$ digits. Take the infimum, and define $e_n(x)$ similarly
as the smallest error in the gravitational data for which
the normal at $x$ can fail to reproduce these digits.
An end before completion counts as failure.

\begin{principal}[Two accuracies]\label{t:accuracy}
For the solutions of \cite[Theorems A and B]{Spatial}
every sufficiently small perturbation has a development
with trivial conformal group. For volume almost every
$x\in K$,
\[
    \log\log(1/e_n(x))=-\log r_n(x)+O_x(\log(n+1)),\qquad
    \lim_{n\to\infty}\frac{\log\log(1/e_n(x))}{n}
                      =h_G=\frac{\pi^2}{6\log2}.
\]
At $n=\lfloor Nt\rfloor$, center both quantities by $nh_G$
and divide by $\sigma\sqrt N$, with the Gauss standard
deviation $\sigma>0$. Under volume sampling in any fixed
positive volume subset of $K$, the two interpolated
processes converge jointly to the same Brownian motion.
\end{principal}

The precise radius conventions are in Theorem~\ref{t:radii}.
For example, to predict $n$ eras the necessary order of
spatial resolution is exponential in $n$, while the
corresponding accuracy of the initial data is doubly
exponential. With simultaneous uncertainties $s$ in position
and $\ep$ in the data, the smaller of $\log(1/s)$ and
$\log\log(1/\ep)$ determines the length of the prediction.
Section~\ref{s:radii} gives the count up to bounded error
and a realization by the same changes for all small $s$.

\subsection{How a transition can be the last}

The homogeneous dynamics in \cite{Ring,RT} provide examples
of the continued return of a growing mode. There is also
a stable regime for Kasner behavior, in particular with
polarization in four spacetime dimensions \cite{FRS}.
Which curvature terms can grow depends on the symmetry,
as in the Gowdy problem of \cite{LiG}. We make use of
the very change of direction that allows continued growth
in the absence of symmetry.

In a free epoch with one expanding axis, the bracket of the
other two axes projected on the first can grow exponentially.
Even if it vanishes on a Cauchy section, the curl of the
expansion tensor can regenerate it. In the singular initial
value problem for a final Kasner epoch, one imposes
integrability of the contracting plane on the asymptotic
data \cite{FL,AF}. Theorems~\ref{t:end} and~\ref{t:ending-match}
bring this condition to a \emph{finite} section. A single
scalar differential expression beginning with the dangerous
bracket measures the error to any fixed order. The estimates
allow the two contracting exponents to coincide. Near a
Taub direction they allow two light speeds to be arbitrarily
small compared with the third.

We control this function by changing the gravitational
field several epochs earlier. During a free flight a
derivative of the earlier field grows into the bracket
which drives the next transition. A change of its size
shifts the transition in time and changes the lapse.
It is this change of lapse which can be amplified in the
next direction. The estimates of Sections~\ref{s:spatialinstability}--\ref{s:maximal} detect a loss
of spatial regularity this way. To end the oscillations we
need the response on a whole ball, up to and including the
value where the growing bracket vanishes. The leading
operator is a product of directional derivatives. We
invert it a finite number of times and match an exact
Kasner end. Sections~\ref{s:entrance}--\ref{s:packing}
give this construction and bound the number of strong
passages it costs, even if most of the time is spent
close to Taub.

Finally we have to hit the resulting regions with the
specified geodesics. The intrinsic size of a region that
we can match may be much smaller than the displacement of
a particle caused by the first change. For phase volume
one can transport a set of successful observers back to
the initial surface. For a field of particles the change in
the initial covector needed to reach the desired region is,
after pullback, an exact differential. Its primitive tells
us how far to move the surface along each particle path.
Another way to control the arrivals is to change data
outside the regions kept at late times. A gravitational wave
passing close to a geodesic has a quadratic effect on the
arrival phase. We compute the singularity of this effect
as the separation tends to zero. The transverse displacement
gives a pole, and the time measurement a logarithm.
Different magnifications on a return distinguish repeated
images even in the presence of conjugate points. This
gives the control and density results of
Theorem~\ref{t:arrivals}. They apply whenever the retained
terminal positions form a compact set of empty interior.
Sections~\ref{s:finite}--\ref{s:radii}
use them to recover the initial marks and the count.
\section{Velocity, light and the constraints}\label{s:ending-frame}

Choose a time orientation towards the singularity. In harmonic
time $t$ with labels $x$ transported along the normals, write
\[
 \g=-N^2\dd t^2+\gamma,\qquad
 \sqrt{\det\gamma}=\alpha(x) N,\qquad \ell=\log N,\quad H=-\ell .
\]
An orthonormal spatial frame $e_i$ is transported without rotation
along the normals. The rows $D_i=N e_i$ describe the ellipsoid of
light velocities in the labels. The expansion tensor in units of
this clock and the spatial brackets in the same units are
\[
 k_{ij}=\tfrac12(\partial_t\gamma)(e_i,e_j),\qquad
 c_{ijm}=N\gamma([e_i,e_j],e_m),\qquad A_i=D_i\ell .
\]
Thus $k/N$ has the sign of expansion. We use $G(k)=k-(\tr k)I$,
$h=-\tr k$, and orient the frame locally so that $\det D>0$.
A prime means $\partial_t$ at fixed $x$. We have
\begin{equation}\label{e:frame}
 \begin{gathered}
 D'=-G(k)D,\quad H'=h,\quad N^2=\alpha\det D,\quad
 \gamma=N^2 D^{-1}D^{-t},\\
 [D_i,D_j]=(c_{ijm}+A_i\delta_{jm}-A_j\delta_{im})D_m .
 \end{gathered}
\end{equation}
Here $-t$ as a superscript denotes inverse transpose. Repeated
spatial indices are summed unless held fixed.

Let $\Gamma_{ijk}=N\gamma(\nabla_{e_i}e_j,e_k)$. With
$R(X,Y)=[\nabla_X,\nabla_Y]-\nabla_{[X,Y]}$ the spatial equations
$\Ric_{\g}(e_i,e_j)=0$ take the form
\begin{equation}\label{e:spatial}
 \begin{aligned}
 2\Gamma_{ijk}&=c_{ijk}-c_{jki}+c_{kij},\\
 \cR_{ijkl}
   &=(D_i-A_i)\Gamma_{jkl}-(D_j-A_j)\Gamma_{ikl}
     +\Gamma_{jkm}\Gamma_{iml}-\Gamma_{ikm}\Gamma_{jml}
       -c_{ijm}\Gamma_{mkl},\\
 k'_{ij}&=\mathcal F_{ij}(D)
       :=-\cR_{mijm}+D_iA_j-\Gamma_{ijm}A_m .
 \end{aligned}
\end{equation}
Indeed $\cR_{ijkl}=N^2\gamma(R(e_i,e_j)e_k,e_l)$, and the last
two terms give $N\nabla^2 N$. The term from differentiating the
lapse in $k$ cancels the mean curvature term. We will also use
\begin{equation}\label{e:ending-bracket}
 B_{ij}=\tfrac12\epsilon_{iab}c_{abj},\qquad
 B'_{ij}=(kB+Bk)_{ij}-\epsilon_{iab}D_a k_{bj},
\end{equation}
obtained by differentiating the brackets in \eqref{e:frame}.
In a diagonal epoch the coefficient of $B_{11}=c_{231}$ in its
own equation is twice the expansion rate of the first axis.
The last term is one reason why setting $B_{11}$ equal to zero
on a slice need not prevent the next transition.

We record the constraint propagation also for an error
$S=k'-\cF(D)$. Use $k^x=D^t k D^{-t}$ for the mixed tensor in
coordinates and $G^x=G(k^x)$. The scalar and covector that vanish
on vacuum Cauchy data are
\begin{equation}\label{e:ending-constraints}
 \begin{aligned}
 \mathfrak h(D,k)&=|k|^2-(\tr k)^2-N^2\Scal_\gamma,\\
 M_i(D,k)&=\alpha^{-1}\partial_j(\alpha (G^x)^j{}_i)
              -\tfrac12\tr(G^x\gamma^{-1}\partial_i\gamma).
 \end{aligned}
\end{equation}
In particular
\begin{equation}\label{e:div}
 D_j^a M_a=D_iG(k)_{ij}-(G(k)A)_j
                 -\Gamma_{iiu}k_{uj}-\Gamma_{iju}k_{iu}.
\end{equation}
For any $D,k$ satisfying \eqref{e:frame} with $k$ symmetric,
\begin{equation}\label{e:ending-prop}
 \begin{aligned}
 \mathfrak h'
   &=-2\alpha^{-1}\partial_i\big(\alpha (D^tD)^{ij}M_j\big)
                         +2\tr(G(S)k),\\
 M_i'&=-\tfrac12\partial_i\mathfrak h+M_i(D,S).
 \end{aligned}
\end{equation}
To see the signs, the Einstein tensor on two unit normals, on
one normal and $\partial_i$, and in the mixed spatial indices is,
respectively,
\[
 -\frac{\mathfrak h}{2N^2},\qquad
 \frac{M_i}{N},\qquad
 \frac{D^t G(S)D^{-t}-\mathfrak h I/2}{N^2}.
\]
Substitution in its divergence with volume density $\alpha N^2$
gives \eqref{e:ending-prop}. Equivalently the two source terms are the
derivatives of the constraints with respect to $k$ in direction $S$.
\section{Oscillations measured by curvature}\label{s:records}

Return to harmonic time measured from a regular disc. Write
$W=(k,c,A)$ and let $\cD^j$ denote all words of length $j$
in the $D_i$ applied to component functions. Distances in the
labels are Euclidean. The optical metric $N^{-2}\gamma$ makes
the $D_i$ orthonormal, and $\cB_t$ denotes a ball in this metric.

\begin{definition}\label{d:regular}
A causal curve has a \emph{regular oscillatory tail} if it
eventually runs to $t=\infty$, $x=o$ inside a smooth transported
harmonic chart of Section~\ref{s:ending-frame} satisfying the following
conditions. All verticals in use go back to the regular disc.
For some $0<\theta<1$ and nondecreasing locally Lipschitz function
$L\ge t^\beta$, $\beta>0$, with $L'\le t^C$ a.e., assume on
each sufficiently late ball $|x-o|<e^{-L^\theta}$ that
\begin{equation}\label{e:ending-tube}
        \|D\|_{\op}\le C e^{-L},\qquad
        \osc W\le C e^{-t^\delta},\qquad \delta>0 .
\end{equation}
For the absolute order $p_*$ in \articlelink{\cite[Theorem 7.1]{OI}}{Theorem~\ref{t:recovery}} require
on some sequence of slices tending to infinity that
\begin{equation}\label{e:slices}
       \log^+\sup_{\cB_t(o,\exp(t^\nu))}
                     |\cD^{p_*} W|=o(t^\delta),\qquad 0<\nu<\beta .
\end{equation}
Finally $h(t,o)\to0$. The curve is required to lie in the
indicated balls for all sufficiently late times.
\end{definition}

The choice of chart, initial frame and exponents is individual
to the curve. For example a spatial H\"older bound on $k,c$
relative to the center with constant $C\exp(L^\theta)$ suffices
for the regularity assumptions, given the speed bound. Increase
the radius exponent slightly and use \articlelink{\cite[Propositions 4.1
and 6.1]{OI}}{Propositions~\ref{p:lapse} and \ref{p:optball}} for $A$ and \eqref{e:slices}. In particular no
bound on coordinate derivatives of the metric is part of the
definition.

\subsection{Estimates used from the regularity theory}

Write
\[
       T(t)=H(t,o),\quad m_x(t)=-\log\|D(t,x)\|_{\op},\qquad
       m=m_o .
\]
We call $T$ the depth. We denote by $\cE(t)$ a bound
$C e^{-t^\xi}$ for some $\xi>0$ which may decrease. We summarize
the inputs of \articlelink{\cite[Sections 3--8, 11 and 28]{OI}}{Sections~\ref{s:size}--\ref{s:regularity-axis}, \ref{s:dynamics} and \ref{s:cover}} to fix in
particular the distinction between $T$ and $m$. On an inner
tube $|x-o|<\exp(-m^\theta)$, increasing $\theta$ within
$(0,1)$ as needed, one has for some $C$ and $b\ge2$
\begin{equation}\label{e:est}
 \begin{gathered}
 t^{1/b}/C\le m_x\asymp m,\quad m\le 2T/3+C,\quad
 T'=h(t,o),\quad C^{-1}t^{-b}\le m'\le C\ \text{a.e.},\\
 C^{-1}t^{-b}I\le G\le C h I,\quad (Ct)^{-1}\le h\le C,\quad |W|\le C h,\\
 |W-W(t,o)|+|H-T|+|\cD^j W|=\cE(t),\\
 |\partial^j(W,H,D)|\le e^{o_j(T)},\quad
 |\partial^i\partial_t^l D|\le e^{-c m+o_{i,l}(m)}
                       \quad(j\ge1,\ i,l\ge0).
 \end{gathered}
\end{equation}
Here $\partial$ denotes label derivatives. The determinant gives
the upper bound on $m$. For $H-T$ compare first at $t^\epsilon$
using the coordinate derivative bound, with $\epsilon$ small
relative to $\theta/b$, then integrate $h-h(t,o)$.
We call a family uniform if the tube estimates have common
parameters, thresholds and rates, with common smooth bounds
on compact interior regions at finite times. One can use
the inequalities of \articlelink{\cite[(28.1)]{OI}}{\eqref{e:regularity-V}} as the starting
conditions on a fixed disc. They imply \eqref{e:slices} on
every late slice and the uniform estimates on a slightly
smaller tube.

Here is the description of the centers $t_i$ and the transitions
around them from \articlelink{\cite[Proposition 11.1]{OI}}{Proposition~\ref{p:dynamics}}. There are $q_i>0$
and $u_i>1$ with
\begin{equation}\label{e:bkl}
 (q_{i+1},u_{i+1})=
 \begin{cases}
 (q_i,u_i-1)&u_i>2,\\
 (q_i(u_i-1)^2,1/(u_i-1))&u_i<2 .
 \end{cases}
\end{equation}
The second branch occurs infinitely often. In axes constant
in the transported frame on each transition put
$\omega=q u$, $w=2\omega(t-t_i)$, $F=\tanh w$, suppressing
the index $i$. Then in the tube, with $B$ as in \eqref{e:ending-bracket},
\begin{equation}\label{e:model}
 k=q\diag(-uF,uF-1,uF-u^2)+\cE(t),\qquad
 B=\pm 2\omega\sech w\, e_1e_1^t+\cE(t).
\end{equation}
The first axis is active. The free velocities on the two sides are
\begin{equation}\label{e:vel}
 v^- =q(u,-1-u,-u(1+u)),\qquad v^+=q(-u,u-1,-u(u-1)).
\end{equation}
The transition intervals are disjoint with both endpoint phases
of modulus at least $t_i^\xi$, and each endpoint time is between
fixed positive powers of $t_i$. Also
\begin{equation}\label{e:gap}
 q_i^{-1}+q_{i+1}^{-1}+u_i+(u_i-1)^{-1}\le t_i^C,\qquad
 T_i:=T(t_i)\ge c u_i t_i^\xi .
\end{equation}
We can restrict the central part to $|w|\le t_i^{\xi/2}$, on
which $T=T_i+o(T_i)$. Between central parts $B=\cE(t)$ and
$k'=\cE(t)$. In particular one can compare with the incoming
matrix at the next transition to accuracy $\cE(t)$ by integrating
from the current time, irrespective of the preceding wait.
Replacing either half transition by its free matrix in an
integral costs $O(1)$, by the exponential phase tails. Thus
writing $\Delta_i=t_{i+1}-t_i$ and $p_i=q_i(u_i-1)=q_{i+1}u_{i+1}$,
\begin{equation}\label{e:increment}
 T_{i+1}-T_i=(u_i+(u_i-1)^{-1})p_i\Delta_i
                                     +O(1)+\Delta_i\cE(t_i).
\end{equation}
On intervals of polynomially comparable late times the next
axes in the old ones are $(2,1,3)$ or $(2,3,1)$, respectively,
up to signs and $\cE(t_i)$. This follows by matching the
free matrices with polynomial spectral gaps. In particular
$|u_i-2|$ has an inverse power lower bound there, by
\eqref{e:bkl} and \eqref{e:gap} at $i+1$.

On a compact uniform family with $h_\infty=0$ the estimates
can start at a common late time. Indeed $h'\le\cE(t)$ gives
uniform convergence to zero by monotonicity after adding an
integrable tail. The construction of \articlelink{\cite[Section 11]{OI}}{Section~\ref{s:dynamics}}
uses crossings of a threshold for the norm of the symmetric
part of $B$. In the threshold band they have a strict direction.
For every label there are three late times with the norm
successively below, above and below this threshold. These
inequalities persist near that label. A finite cover gives
a uniform upper bound on the first full transition used. All
the subsequent errors, including the tail sums in choosing
\eqref{e:bkl}, use only the common bounds.

\subsection{A scalar record}

Use a fixed curvature unit and define
\begin{equation}\label{e:record}
 \cI=\tr\cW^2,\qquad
 \mathfrak S=\frac{6(\tr\cW^3)^2}{\cI^3},\qquad
             V=\tfrac14\log|\cI| .
\end{equation}
Here $\cW=E+iB_{\rm mag}$ as \articlelink{in the introduction}{in Section~\ref{s:fixedmarks}}. The traces are spacetime
invariants, up to conjugation on changing orientation. Whenever
$\mathfrak S$ crosses the negative real axis transversely record
$V$ and $\cA=-\mathfrak S$. On a regular oscillatory tail each
sufficiently late transition gives exactly one record. There are
no others, and
\begin{equation}\label{e:ending-read}
 V=T+O(\log t),\qquad V_i=T_i+o(T_i),\qquad
 \cA_i=f(u_i)+\cE(t_i),\qquad f(u)=\frac{27u^4}{4(u^2-1)^3}.
\end{equation}
We recall the argument of \cite{Spatial} and
\articlelink{\cite[Corollary 12.1]{OI}}{Corollary~\ref{c:weyl}} since we will use it also on perturbed
finite segments.

In the free region $N^2\cW=-kG+\cE(t)$ is close to a real
matrix with all eigenvalues bounded away from zero by inverse
powers of time. On a transition two model eigenvalues have
ratio, up to conjugation,
\[
             \mu=-u(\tanh s+i\sech s),\qquad
             s=w-\log((u+1)/(u-1)).
\]
In fact Gauss and Codazzi give these eigenvalues as
$\zeta(\zeta-2\omega u)/4,\ \zeta(\zeta-2\omega/u)/4$
where $\zeta=2\omega(\tanh w-i\sech w)$. The third eigenvalue
is minus their sum. Write $X=|\mu|^2=u^2$,
$Y=|1+\mu|^2=1+u^2-2u\tanh s$ and $D_0=|1+\mu+\mu^2|^2$.
Then
\[
 2D_0=(X-Y)^2+(X-1)^2+(Y-1)^2 .
\]
This and \eqref{e:gap} bound $|\tr(N^2\cW)^2|$ below by an
inverse power. A negative value of the index requires a tie
of the two largest moduli. Indeed scale the quadratic
trace to be negative real. Then the cubic trace is real, so
the cubic has the form $x^3+ax+b$ with real $a>0,b$. For its
real root $r$ the conjugate pair has squared modulus $a+r^2$. The actual matrix is within
$\cE$ of a diagonal one, so its eigenvalues are this close
as a multiset, by the diagonal resolvent bound. Since $u-1$
has an inverse power lower bound, only $X=Y+\cE$ can give a
crossing. For the model the imaginary part times $4D_0^3$ is
\[
       27\Im\mu\,(X-Y)(X-1)(Y-1)(XY+X+Y).
\]
Thus at $\tanh s=1/(2u)$ the crossing is transverse with
inverse power margin, and the real value is $-f(u)$.
The bounds hold through a phase derivative since the model
equations and \eqref{e:est} control time derivatives and motion
along any causal curve adds a bounded combination of the $D_i$.
Polynomial bounds on the second model derivative give uniqueness.
The phase displacement is $O(1+\log t_i)$, so \eqref{e:gap}
proves the stated estimate for $V_i$. These arguments require
only errors smaller than every inverse power on a finite
string at polynomially comparable times.

\subsection{Reading an exact era sequence}\label{s:era}

An era ends at the second branch of \eqref{e:bkl}. We have
$f(2)=4$ and $f'/f=-2(u^2+2)/(u(u^2-1))$. If
$T_{i+1}\le T_i^C$, the polynomial gap from 2 shows that
$\cA_i\ge4$ detects this branch. A very long wait can remove
the margin. In that case we specify which exact sequence to
follow by a convention on the measured curvature.

\begin{proposition}\label{p:calibration}
For any fixed $0\le\tau\le1$, set on the late records
\begin{equation}\label{e:ending-threshold}
   \epsilon_i=\mathbf1_{\{\cA_i\ge 4+\tau \exp(-\sqrt{V_i})\}}.
\end{equation}
This is the branch sequence of an exact orbit \eqref{e:bkl}
with the same approximations \eqref{e:model}--\eqref{e:ending-read},
using $\epsilon_i=1$ for the second branch. The index difference between
successive ones is the corresponding BKL digit.
For almost every $\tau$, for every $\lambda>0$ and all
sufficiently late records,
\begin{equation}\label{e:margin}
           |\cA_i-4-\tau e^{-\sqrt{V_i}}|>e^{-\lambda V_i}.
\end{equation}
One can use the same $\tau$ for countably many tails, or for
almost all tails with respect to a given finite measure.
\end{proposition}

\begin{proof}
A change from the old branch requires both $|u_i-2|$ and
$|\log u_{i+1}|$ to be $\cE(t_i)$ by \eqref{e:ending-read} and
\eqref{e:bkl}. Thus with $F_0(v)=1+v$, $F_1(v)=1+1/v$,
\[
 u_i-F_{\epsilon_i}(u_{i+1}),\qquad
 \log(q_{i+1}/q_i)+2\epsilon_i\log u_{i+1}=\cE(t_i).
\]
The inverse branches are 1-Lipschitz on $[1,\infty)$, and
successive centers are eventually at least one unit apart in
time. Consequently the limits
\[
 \begin{aligned}
 \hat u_i&=\lim_{j\to\infty}
        F_{\epsilon_i}\cdots F_{\epsilon_{j-1}}(u_j),\\
 \log\hat q_i&=\log q_i+
       \sum_{j\ge i}\big(\log(q_{j+1}/q_j)+2\epsilon_j\log\hat u_{j+1}\big)
 \end{aligned}
\]
exist with $\hat u_i-u_i,\log(\hat q_i/q_i)=\cE(t_i)$. Each
$\hat u_i$ comes from a finite next value and is greater than
one. This proves the exact recursion and retains the model
bounds. It also forces infinitely many ones. When the adjacent
depths are polynomially related no late branch changes.

For a fixed $\lambda$ the excluded parameter intervals have
lengths at most $2\exp(-\lambda V_i+\sqrt{V_i})$, a summable
sequence. Use the positive rational $\lambda$, excluding also
the countable set of exact ties, and apply Fubini for a measure
of histories. The records are measurable by transverse crossing,
using countably many regular parameter intervals.
\end{proof}
\section{A Kasner end with a prescribed initial scale}\label{s:ending-kasner}

In the singular initial value problem one can prescribe a
Kasner limit by making the plane of the two contracting directions
integrable \cite{FL,AF}. We need to know how much of a given
Cauchy surface can be retained when imposing this condition.
We first construct the end in units determined by the light
speeds on that surface. The local time $t$ starts at zero there.

Let $R\to\infty$. A factor denoted by $\subexp$ is at least one
and has logarithm $o(R)$. It may increase at each occurrence.
In particular any fixed power of $\subexp$ still has this form.
Put
\begin{equation}\label{e:L}
 L=\diag(s_1,s_2,s_3)=\eta\diag(\vartheta,\vartheta,1),
 \qquad \eta=e^{-aR},\qquad 0<\vartheta\le1 .
\end{equation}
The number $a$ ranges over a compact subinterval of $(0,\infty)$.
We impose no lower bound on $\vartheta$. Fix reference velocities
and rates
\begin{equation}\label{e:g}
 \begin{gathered}
 K_*=\diag(p,-m,-n),\quad n\ge m>p>0,\quad z=m-p,\\
 G(K_*)=\diag(g_1,g_2,g_3)=\diag(m+n,n-p,z).
 \end{gathered}
\end{equation}
We can take $K_*$ on the Kasner cone $H_0(K_*)=0$, where
$H_0(K)=\tr(K^2)-(\tr K)^2$. Take $p,m,n,z$ and their
reciprocals bounded by $\subexp$. We use two choices of axes.
In the first $K$ is diagonal. In the second $\vartheta=1$,
$n-m\le 10^{-6}z$, and $K$ is symmetric and preserves the first
axis. This allows a repeated eigenvalue in the other plane.

For an oriented frame $f$ write $[f_i,f_j]^l_f$ for the
coefficient of $f_l$ in the bracket. Set
\[
 M_0(f,K)=M(f,K).
\]
As $L$ commutes with $K$, the free motion
$D=L e^{-G(K)t}f$ with fixed $f$ has $k^x=f^tKf^{-t}$. It satisfies
\begin{equation}\label{e:freeM}
 M(L e^{-G(K)t} f,K)=M_0(f,K)-\tfrac t2\,\dd_x H_0(K).
\end{equation}
At $t=0$ the factors $L$ cancel by cyclicity in the trace in
\eqref{e:ending-constraints}. Differentiating, use
$\gamma^{-1}\gamma'=2k^x$ and the vanishing of the trace of
$G^x$ times a commutator with $k^x$. The identity applies
pointwise in time also when the frame on both sides is $f(t)$.

\begin{theorem}\label{t:end}
Let $f^0,K,\alpha$ be real analytic with $f^0$ positively
oriented and $\alpha>0$. On a complex polydisc of radius at least
$\subexp^{-1}$ assume
\[
 |f^0|+|(f^0)^{-1}|+|\log\alpha-\log\alpha(0)|\le\subexp,
 \qquad |K-K_*|\le10^{-6}z .
\]
With either choice of axes above, suppose
\begin{equation}\label{e:freeconstraints}
 H_0(K)=0,\qquad M_0(f^0,K)=0,\qquad [f^0_2,f^0_3]^1_{f^0}=0 .
\end{equation}
On a smaller polydisc of radius at least $\subexp^{-1}$ there is
a spatially analytic vacuum solution for $0\le t<\infty$ of the form
\[
 D=L e^{-G(K)t}(I+P)f^0,\qquad k=K+V .
\]
Put $b=2(p+m)$. Define $\sigma_{ij}=1$ if $i=j$ or $i,j\le2$,
and $\sigma_{ij}=\vartheta$ otherwise. Then
\begin{equation}\label{e:end}
 \begin{aligned}
 |P|_b&:=|P|+e^{bt}\sum_{A=2,3}|P_{A1}|
                          \le\subexp\eta^2 e^{-zt/2},\\
 |V_{ij}|&\le\subexp\eta^2\sigma_{ij}
                         e^{-(|g_i-g_j|+z)t}.
 \end{aligned}
\end{equation}
The estimates hold with any fixed number of spatial derivatives.
The total travel of light in the coordinates is at most
$\subexp\eta$. Every future inextendible causal curve from the
inner half of the real ball at $t=0$ reaches a nonflat Kasner
singularity in finite proper time.
\end{theorem}

\subsection{The two integrations}

The equations to be solved with zero values at infinity are
\begin{equation}\label{e:two}
 V'=\cF(D),\qquad
 P'=-e^{G(K)t}L^{-1}G(V)L e^{-G(K)t}(I+P).
\end{equation}
The key feature of the first integration is the extra decay of
each off-diagonal component. In the second this decay compensates
for the different rates of the two axes.

Put $P_{A1}=e^{-bt}U_{A1}$ for $A>1$ and $P_{ij}=U_{ij}$ elsewhere.
In the first equation regard $U$ and its first derivatives as
independent small variables. The equation is affine in the second
derivatives. Assign a row $D_i$ and its spatial derivatives the
weight $d_i=s_i e^{-g_it}$. In a full curvature term we allow
a further factor $\subexp e^{zt/10}$. Indeed for a diagonal
exponential the errors in the rates are at most $4\cdot10^{-6}z$.
In the plane case subtract the scalar $g_3$ on the plane before
estimating the exponential and its inverse. The errors are then
less than $10^{-5}z$ also in complex norm. There are fewer than
twenty such factors in each term of \eqref{e:spatial}, expanding
the bracket through $D$ and $D^{-1}$. Differentiating the
exponentials costs only additional factors $\subexp(1+t)^C$,
absorbed since $1/z\le\subexp$.

The quantities $A_i$ and $c_{ijj}$ have weight $d_i$. A component
$c_{jli}$ with three distinct indices has weight $d_j d_l/d_i$.
For $i=1$ there is a further $e^{-bt}$. Indeed if the two entries
$U_{A1}$ and their derivatives vanish, the last two rows span the
integrable plane in \eqref{e:freeconstraints}. This argument
continues to hold after differentiating the bracket. Since
$g_j+g_l-g_i=-2(K_*)_{ii}$, all these distinct-index terms are
bounded in weight by
\begin{equation}\label{e:three}
             \eta e^{-2mt}
      \begin{cases}
        \vartheta^2 & i=3,\\
        1 & i=1,2 .
      \end{cases}
\end{equation}
The estimate for $i=1$ uses $b-2p=2m$.

A term in $\cF_{ij}$ has two connection or lapse gradient
factors, or one such factor differentiated along a row. Thus a
diagonal component has weight at most $\eta^2e^{-2zt}$. For
$i\ne j$ the two possibilities are $d_i d_j$ and
$d_l\eta e^{-2mt}$ with $l$ the remaining index. This follows
also by changing signs of pairs of frame vectors. If $i$ or $j$
is 3, either possibility includes a factor $\vartheta$. Using
\[
       \min(g_i+g_j,g_l+2m)=|g_i-g_j|+2z
\]
gives, with the allowance above, the coefficient estimate
\begin{equation}\label{e:ending-weight}
 \cF_{ij}(D)\ :\qquad
       \subexp\eta^2\sigma_{ij}e^{-(|g_i-g_j|+19z/10)t}.
\end{equation}
One can first expand on actual jets, then substitute independent
variables for their entries. We take the symmetric part of the
right hand side in this extension.

Now write $V_{ij}=\eta\sigma_{ij}e^{-(|g_i-g_j|+z)t}Z_{ij}$.
In the second equation $\sigma_{ij}s_j/s_i\le1$ and at least
$z$ of decay remains before rate errors. In the $A1$ entry
the direct source $V_{A1}$ has a further decay
$2(g_1-g_A)\ge b$ in the exponent. All other contributions
there contain some $P_{B1}$ with $B>1$. Thus after removing
the weights the nonlinear terms in both equations have
coefficients bounded by $\subexp\eta e^{-zt/2}$.

\subsection{Analytic evolution and the constraints}

Adjoin variables $Y$ for $\partial U$, differentiating the second
equation once in space. For $w=(U,Y,Z)$ the system has the form
\[
 w'=\Lambda w+B(t,x,w)+C^i(t,x,w)\partial_i w ,
\]
where $\Lambda$ is diagonal with entries $0,b,|g_i-g_j|+z$.
The coefficients $B,C^i$ are holomorphic on a smaller polydisc
and a fixed small ball in $w$, with the bound just obtained.
Only $\partial Y$ is needed for the second derivatives in the
curvature, and $\partial Z$ for the differentiated transport.

Use the sum of absolute Taylor coefficients times $r^{|\beta|}$
as spatial norm $\|\cdot\|_r$. For $r$ less than a fixed small
fraction $r_*$ of the available radius and $\|w\|_r$ small,
Cauchy estimates and the algebra inequality bound the terms
after $\Lambda w$ by
\[
 b_*(t)(1+\partial_r\|w\|_r),\qquad b_*=\subexp\eta e^{-zt/2},
\]
since $\sum_i\|\partial_i w\|_r=\partial_r\|w\|_r$. Project to
total degrees at most $j$ and solve the finite system backwards
from zero at $T$. Take $r(t)=r_*-2\int_t^\infty b_*(u)\dd u$.
In backwards time the diagonal contributes nonpositively and the
radius derivative absorbs the spatial derivatives. Projection
does not increase the norm. Thus the upper derivative in that
direction is at most $b_*(t)$, the radius stays above $r_*/2$
and $\|w\|_{r(t)}\le\subexp\eta e^{-zt/2}$. Let $j,T\to\infty$
on strictly smaller discs, using absolute convergence and
equicontinuity on compact time intervals. The difference
$Y-\partial U$ now satisfies a homogeneous ordinary equation with
the same sign on the diagonal and an integrable perturbation.
It tends to zero, so it vanishes. The bound on $Z$ and another
integration of the transport equation give \eqref{e:end}.

By \eqref{e:ending-weight} and the same estimates for spatial curvature,
$\mathfrak h\to0$. For $M(D,K)$ apply \eqref{e:freeM} to
$f=(I+P)f^0$ at each time. For $M(D,V)$ divide the $j$th frame
component in \eqref{e:div} by $d_j$. The differentiated terms
and the connections with repeated indices use
\[
                 d_i |V_{ij}|/d_j\le\subexp\eta^2 e^{-zt}
\]
and its derivative bounds. For three distinct indices use
\eqref{e:three} and
\[
       g_j-2m-|g_i-g_l|\le0,\qquad \eta\sigma_{il}/s_j\le1 .
\]
After division by the $d_j$ the change back to coordinates costs
only $\subexp$ and the small rate errors already allowed. Thus,
also on a smaller complex disc,
\[
 |\mathfrak h|+|M|\le\subexp\eta^2e^{-zt/2}.
\]
Apply the decreasing radius argument to \eqref{e:ending-prop} with
$S=0$ and variables $(e^{zt/4}\mathfrak h,M)$. The backwards
diagonal is nonpositive and all other coefficients are bounded
by $\subexp e^{-zt/4}$. On a sufficiently late tail their
integrals consume arbitrarily little radius, and the bound by
the terminal norm is uniform in the terminal time. Sending that
time to infinity gives zero. Local analytic uniqueness on finite
slabs, or repeated short radius estimates and spatial analytic
continuation, gives zero back to $t=0$.

\subsection{The end seen by a causal observer}

We have $|D|\le\subexp\eta e^{-zt/2}$. A causal curve from the
inner half stays inside and has a limiting label. It can be
continued if its time stays bounded. Also $\int_0^\infty N\dd t$
is finite. Write $\cW$ for the electric plus $i$ times the
magnetic Weyl tensor in the orthonormal frame. Gauss and Codazzi
give, along each such inextendible curve,
\begin{equation}\label{e:endcurv}
 N^2\cW\longrightarrow(\tr K)K-K^2,\qquad
 |\tr\cW^2|\longrightarrow\infty,\qquad
 \frac{6(\tr\cW^3)^2}{(\tr\cW^2)^3}\longrightarrow s\in(0,1].
\end{equation}
Here $K$ is evaluated at the limiting label. All scaled spatial
terms tend to zero by the row and bracket bounds. The real
trace-free limiting matrix has three nonzero eigenvalues by
\eqref{e:freeconstraints} and the signs in \eqref{e:g}.
The last assertion follows from its discriminant. In particular
the endpoint cannot lie in a smooth extension. This proves
Theorem~\ref{t:end}.
\section{One function on a finite section}\label{s:inversion}

We invert the two integrations of Section~\ref{s:ending-kasner} in
a finite jet. The asymptotic scalar and momentum equations will
follow to the same order from the Cauchy constraints. This
leaves just the integrability equation to be imposed on the
section.

Use a star for the given smooth vacuum data $D_*,k_*,\alpha$.
In the labels $y$ put
\begin{equation}\label{e:jets}
 F=L^{-1}D_*,\quad C_{ij}^l=[F_i,F_j]^l_F,\quad
 \ell_*=\tfrac12\log(\alpha\det D_*),\qquad
 \cJ=(k_*,F,C,\partial_y\ell_*).
\end{equation}
Suppose $\cJ$ and its fixed order derivatives are bounded by
$\subexp$. We allow $F^{-1}$ in these labels to be arbitrarily
large. Take $|k_*-K_*|\le10^{-8}z$ and work in principal axes
with all spectral gaps at least $\subexp^{-1}$. Alternatively,
for $\vartheta=1$ and $n-m\le10^{-8}z$, take just the first
axis principal, keeping the symmetric negative block. All
bounds involving jets require only finitely many orders for
each assertion.

\begin{theorem}\label{t:ending-match}
For each positive integer $d$ there is a scalar differential
expression invariant under changes of labels,
\begin{equation}\label{e:ending-U}
 \cU_d=\eta C_{23}^1+O(\subexp\eta^3)
      =c_{231}+O(\subexp\eta^3).
\end{equation}
For any fixed $j$ the difference of the remainders in $C^j$ is
bounded by $\subexp\eta^3\|\Delta\cJ\|_{C^l}$ for some finite $l$,
locally for exponentially close inputs at the same scales and
with the same choice of axes.

Given $A>0$, $j$ and $0<a'<a$ with $a'$ and $a-a'$ bounded
below, there exist fixed $d,j',A'$ with the following property.
Suppose in coordinates centered with $F(0)=I$ that
\eqref{e:jets} has the stated bounds and $|F^{-1}|\le\subexp$
on a ball of radius at least $\subexp^{-1}$. If on this ball
\begin{equation}\label{e:smallU}
                 \|\cU_d\|_{C^{j'}}\le e^{-A'R},
\end{equation}
one can replace the data on the ball of radius $e^{-a'R}$ by
vacuum data from Theorem~\ref{t:end}. With the original density
and a suitable orthonormal frame on the section they satisfy
\begin{equation}\label{e:matched}
 \|\Delta(L^{-1}D)\|_{C^j}
 +\sum_{i,l}\|\Delta k_{il}/\sigma_{il}\|_{C^j}
 +\|\Delta\ell\|_{C^j}\le e^{-AR}.
\end{equation}
Any fixed multiple of the indicated radius works. All future
inextendible causal curves from the inner half have the end
\eqref{e:endcurv}.
\end{theorem}

\subsection{Extension off the integrable planes}

For trial $f^0,K$ ignore the free constraints. To keep
\eqref{e:two} integrable write $J=I+P$, $f=J f^0$ and in
computing the brackets of $D$ replace
\begin{equation}\label{e:ending-sub}
 [f_2,f_3]^1_f\quad\longmapsto\quad
 [f_2,f_3]^1_f-
   \det((J_{AB})_{A,B=2,3})(J^{-1})_{11}[f^0_2,f^0_3]^1_{f^0}.
\end{equation}
Apply the same rule with reversed sign and under derivatives,
and use the symmetric part of $\cF$. This simply removes the
old bracket coefficient from the expansion of this one
component. If $P_{A1}$ and their derivatives vanish, the new
component vanishes even with a nonzero upper right block. Thus
\eqref{e:three} and \eqref{e:ending-weight} hold. The equations agree
with the original equations on integrable input.

Starting with $P_0=V_0=0$, integrate the first equation with
$P_{i-1}$ to get $V_i$. Then solve the linear transport for
$P_i$ with this $V_i$, both times from zero at infinity. The
weighted first column solves an equation with nonpositive
backwards diagonal and integrable remaining coefficients. Write
\[
 |V|_*=\max_{a,b}\sigma_{ab}^{-1}e^{(|g_a-g_b|+z)t}|V_{ab}|.
\]
For each fixed $i\ge1$ and spatial order $l$ we have
\begin{equation}\label{e:iterate}
 |\partial^l(P_i-P_{i-1})|_b+
 |\partial^l(V_i-V_{i-1})|_*\le\subexp\eta^{2i}.
\end{equation}
Indeed after division by the velocity weights a difference in
the curvature equation costs $\subexp\eta^2 e^{-zt/2}$ times
the weighted difference in $P$ through two more derivatives.
Transport costs $\subexp e^{-zt/2}$ times the weighted difference
in $V$, plus $\subexp\eta^2e^{-zt/2}$ times the difference in
$P$ at the current step. The latter term is absorbed.
Differentiating any fixed number of exponentials costs a
polynomial in $t$ with $\subexp$ coefficients, within the margin
in \eqref{e:ending-weight}. The same bounds hold after a derivative
in bounded input directions, by the product rule or complex
extension on balls of radius $\subexp^{-1}$ in the finite jet
variables. On the analytic solutions of Theorem~\ref{t:end}
the estimates starting from \eqref{e:end} give an error at
$t=0$ of at most $\subexp\eta^{2d+2}$ after $d$ steps.

These computations make sense in the original $y$ coordinates
with $f^0=B_0F$, where $B_0,B_0^{-1}$ have $\subexp$ bounds.
The brackets of $f^0$ use only $B_0$, its derivatives, $F$
and $C$. The spatial differential of $\ell$ uses those of
$\ell_*$, $\log\det B_0$, $\log\det J$ and $t\tr K$. Thus
$F^{-1}$ never enters. In estimating differences we can treat
the entries of \eqref{e:jets} as independent inputs in these
formulas.

\subsection{Inverting a finite number of integrations}

Allow a rotation $O=\exp W$ of the frame at the initial
section, $W^t=-W$, setting $W_{23}=0$ in the plane case. The
unknowns are $K,W,B_0$ near $k_*,0,I$. We seek
\begin{equation}\label{e:ending-inverse}
 O(K+V_d(0))O^t=k_*,\qquad L^{-1}OL(I+P_d(0))B_0=I .
\end{equation}
Omit $V_d,P_d$ for a moment. The pointwise map is invertible
near the indicated point. Its first component has differential
$\delta K+[W,k_*]$, invertible by the gaps between the chosen
blocks. The second then determines $B_0$. Measure entries in the
first component and in $W$ in units of $\sigma_{ij}$. Since
\[
 \sigma_{ij}\sigma_{jl}\le\sigma_{il},\qquad
                  \sigma_{ij}s_j/s_i\le1 ,
\]
products and the conjugated exponential are bounded in the
indicated norms. The inverse and all its fixed derivatives cost
at most $\subexp$ on a ball of radius $\subexp^{-1}$, by the
quantitative inverse function theorem.

Move the omitted terms evaluated at the previous iterate to
the right and apply this pointwise inverse $d$ times starting
at $k_*,0,I$. By \eqref{e:iterate} and its input derivative
each update gains $\subexp\eta^2$ at a finite cost in spatial
derivatives. Hence the error in \eqref{e:ending-inverse} is at most
$\subexp\eta^{2d+2}$ in every required norm. Define, with this
output,
\begin{equation}\label{e:obstruction}
              \cU_d=\eta[f^0_2,f^0_3]^1_{f^0}.
\end{equation}
The bounds for $B_0-I$ and its input derivative are
$\subexp\eta^2$, which proves \eqref{e:ending-U} including the difference
bound. The operations involved are frame derivatives, brackets,
pointwise matrix operations and integration at fixed label.
In particular the density transformation in \eqref{e:frame}
makes the construction invariant under relabeling.

\subsection{Propagation back to the free constraints}

Now work in the centered coordinates of the second assertion.
Fix $B>A+2$, take $2da>B+2$, and $A'>B+a+2$. All estimates
below may be requested through any finite order by increasing
$j'$ and the threshold for $R$.

First make the plane exactly integrable. Replace $f^0_2$ by
$f^0_2+v f^0_1$. With $c^l_{ij}$ temporarily denoting the
brackets of the old $f^0$, the equation is
\[
 f^0_3 v=c_{23}^1+v(c_{13}^1-c_{23}^2)-v^2c_{13}^2.
\]
Solve from zero on a central transverse section. Shrink the
radius, still keeping it at least $\subexp^{-1}$, so the flow
time times the coefficient bounds is small. By
\eqref{e:smallU} the change costs at most
$\subexp e^{-A'R}/\eta$ through the required orders. Use the
new $f^0$ from now on. Repeating the forward integrations, the
error in \eqref{e:ending-inverse} is at most $e^{-(B+1)R}$.

Write $D_d=L e^{-G(K)t}(I+P_d)f^0$, $k_d=K+V_d$. They obey
the exact transport equation in \eqref{e:frame}. By
\eqref{e:iterate} and the curvature difference estimate,
\[
 S=k_d'-\cF(D_d),\qquad |\partial^l S|_*\le\subexp\eta^{2d+2}.
\]
All brackets here are actual brackets. Both sources in
\eqref{e:ending-prop} are bounded by $\subexp\eta^{2d+2}$, using for
$M(D_d,S)$ the estimate for $M(D,V)$ in Section~\ref{s:ending-kasner}.
At zero the vacuum input and the approximation
\eqref{e:ending-inverse} give errors at most $\subexp e^{-(B+1)R}$
in the constraints. Indeed one can first rotate the given
frame by $O^t$. The contribution of $K$ to the momentum uses
\eqref{e:freeM} at zero. All remaining mixed matrix entries
are controlled by the $\sigma_{ij}$ bounds. For the scalar
curvature every bracket factor with distinct indices has
$s_js_l/s_i\le\eta$. These estimates avoid a loss of
$\vartheta^{-1}$ at the initial section.

Up to $t_*=(4B+10)R/z$ the two constraints have crude
$\subexp$ bounds in every required spatial norm by
\eqref{e:freeM} and the same weighted estimates. Taking these
norms uniformly on the interval, integration of \eqref{e:ending-prop}
gives
\[
 \begin{aligned}
 \|\mathfrak h\|_l&\le\subexp
          (e^{-(B+1)R}+\eta^2\|M\|_{l+1}),\\
 \|M\|_l&\le\subexp
          (e^{-(B+1)R}+\|\mathfrak h\|_{l+1}).
 \end{aligned}
\]
A fixed number of substitutions brings both down to
$\subexp e^{-(B+1)R}$. At $t_*$ the differences from $H_0(K)$
and $M_0(f^0,K)-t_*\dd_x H_0(K)/2$ are at most
$\subexp\eta^2e^{-zt_*/2}$ by the estimates at infinity,
including the integrated bound for $P_d$. Consequently
\begin{equation}\label{e:freeerror}
                   |H_0(K)|+|M_0(f^0,K)|\le e^{-BR}
\end{equation}
with any prescribed finite number of derivatives. The extra
derivatives used here affect $j'$ but do not change $d$.

\subsection{Analytic data with the required jet}

Use \eqref{e:freeerror} to correct the positive eigenvalue
at cost $\subexp e^{-BR}$, writing
\[
 K=\diag\left(\frac{s(r-w^2)}{1+r},
                   -s\begin{pmatrix}1&w\\w&r\end{pmatrix}\right).
\]
Here $w=0$ in principal axes. We view $\log\alpha$ minus its
central value as free. For the four remaining equations in
\eqref{e:freeconstraints} take the third coordinate as Cauchy
direction. In principal axes solve for
$(f^0_2{}^1,f^0_1{}^3,f^0_2{}^3,s)$, replacing the third
unknown by $w$ in the plane case.

For clarity, at $f^0=I$ with $w=0$ the coefficient matrix for
normal derivatives in the
bracket followed by the three momentum equations is
\begin{equation}\label{e:ending-symbol}
              \diag(-1,p+n,n-m,1/(1+r))
\end{equation}
with the actual diagonal velocities. Indeed for normal
variation $U=\partial_3 f^0$ the mixed matrix varies by
$\partial_3 G+[U^t,G]$, and for $L=I$ the metric variation
divided by its scalar factor is
$(\tr U)I-U-U^t$ plus the density term. Substitution in
\eqref{e:ending-constraints} gives \eqref{e:ending-symbol}. For a plane
the first two pivots are $-1$ and $K_{11}+sr$. On the last
two rows the $(w,s)$ columns are the differential of
\[
            (-sw,s(1+w^2)/(1+r)),
\]
of determinant $-s(1-w^2)/(1+r)$. Both inverses are bounded
by $\subexp$. This persists at the actual center since
$f^0-I=O(\subexp\eta^2)$.

Take degree $J$ Taylor data at the center for the free
functions and on the central plane for the four unknowns.
The analytic Cauchy theorem gives solutions on a polydisc
of radius at least $\subexp^{-1}$ with $\subexp$ bounds.
Indeed after subtracting central values the normal form is
$\partial_3 u=A_i(x,u)\partial_i u+b(x,u)$, $i=1,2$. Its
coefficients are bounded by $\subexp$ on a polydisc of radius
$\subexp^{-1}$ by the pivot bounds. The Taylor norm argument
of Section~\ref{s:ending-kasner} in the two tangential variables,
decreasing the radius at rate $\subexp$ along complex radial
segments in the third coordinate, absorbs the derivative
terms. Taking the segment lengths sufficiently small, still
$\subexp^{-1}$, keeps the values in the coefficient domain.
Successive determination of normal derivatives and
\eqref{e:freeerror} give errors at most $\subexp e^{-BR}$
in the central jet through order $J$.

Choose $l$ to cover the input orders for $d$ integrations and
the desired $j$, then $J$ with $a'(J+1-l)>A+2$. On the stated
ball the Taylor remainders through order $l$ are at most
$\subexp e^{-a'(J+1-l)R}$. Apply Theorem~\ref{t:end} and
compare at zero by \eqref{e:iterate} and \eqref{e:ending-inverse}.
Use $O$ only to match the frame there. Changing the analytic
density back to the given one rescales $N,D,k$ by the same
factor close to one, preserving the metric and second
fundamental form. This proves \eqref{e:matched}. Finally
$\subexp\eta\ll e^{-a'R}$, so the travel estimate gives the
causal assertion.
\contentspart{The gravitational field before the last transition}
\section{Choosing the time of the change}\label{s:entrance}

Suppose a fixed precision is required on a regular slice. We
will have to return our change of data through a depth $S$, at
a cost exponential in $S$. The amplification available on a
single free interval has a different exponent, the product of
its duration with its positive velocity. We choose the interval
or string of intervals so that a bounded number of strong
transitions suffices. This will account for the additive
constant in the count of eras.

\subsection{How often strong transitions can occur}

Fix $U\ge2$ and count centers with $u_i\le U$. The estimates
below are uniform for the families of Section~\ref{s:records}.
For depth as independent variable we sometimes write $m[T]$.

\begin{lemma}\label{l:count}
For every $b>1$ there is a uniform bound on the number of
centers with $u_i\le U$ in $[Y,bY]$ in depth. For a sufficiently
small $\kappa>0$ define
\[
    R=\min\{T\ge 2Y:m[T]\ge\kappa T\}.
\]
Then $R$ is finite, and the number of such centers in $[Y,bR]$
is bounded independently of $Y$.
\end{lemma}

\begin{proof}
We use two estimates from \articlelink{\cite{OI}}{Sections~\ref{s:spatialinstability}--\ref{s:maximal}}. We give their scales of
application here. First, where $m\le\kappa_0 T$ with $\kappa_0$
small, the largest singular value of $D$ is simple. Its left
unit vector $e$ and $g=e^tG e$ satisfy, along the central vertical,
\begin{equation}\label{e:slow}
       m'=g,\qquad |e'|+|e^t B e|\le e^{-cT},
       \qquad g'=\cE(t).
\end{equation}
Indeed \articlelink{\cite[Lemma 8.1]{OI}}{Lemma~\ref{l:shear}} applies directly with depth $T$ in
the labels. The finite derivative bounds used for interpolation
there are $e^{o(T)}$ by \eqref{e:est} on balls of radius
$e^{-o(T)}$. In particular the product of the top two
singular values is $O(e^{-2T/3})$. Indeed
$\operatorname{cof}D=N\Omega/\alpha$ for the dual coframe
$\Omega$, and $\Omega'=k\Omega$ with
$\lambda_{\max}(k)\le h/3+\cE$ from $|k|^2\le h^2+\cE$. The derivative of $g$ follows also from
$G'=-n^2+\cE$, $n=(B+B^t)/2$, and $ne=\cE$, since $n$ has
second minors $\cE$. Consequently
\begin{equation}\label{e:ending-after}
               u_i\le U\quad\Longrightarrow\quad
                         m[2T_i]\ge c_U T_i .
\end{equation}
At the center $G\ge c'_U h I$ by \eqref{e:model}. If $m$ stays
below $\kappa_0 T_i$, integrate \eqref{e:slow} from the center
to depth $2T_i$ using $h(t)\le 2h(t_i)$ and
$h(t_i)\ge 1/(Ct_i)$. Otherwise use monotonicity.

Second, if two successive centers lie in $[Y,bY]$ and
$m[T_i]\ge c_0Y$, then
\begin{equation}\label{e:spacing}
                        p_i\Delta_i\ge c_1Y.
\end{equation}
Indeed take a common inner ball of radius $e^{-o(Y)}$ in the
labels. The speed there is at most $e^{-c_2Y}$, time and
the inverses of all spectral gaps at free times are bounded
by powers of $Y$, and all fixed spatial derivatives in
\eqref{e:est} are $e^{o(Y)}$. A row has length at least
$e^{-C_bY}$ by the determinant. These are the hypotheses of
the two endpoint estimate \articlelink{\cite[Lemma 16.1]{OI}}{Lemma~\ref{l:twoends}}, which gives
$p_i\Delta_i\ge-\log b_3-o(Y)$ with $b_3$ the supremum of
the third row length at the first center. We give the row
estimates explicitly in Section~\ref{s:ending-ordinary}.

Consider the first end of an era in $[Y,bY]$ and the next
two centers, if they are still in this interval. Their three
active axes are orthogonal up to $\cE$ in the transported
frame, by the reciprocal branch and the matching after
\eqref{e:increment}. At the third center $m\ge\kappa_0Y$,
decreasing $\kappa_0$ if necessary. Otherwise \eqref{e:slow}
holds from the first to the third, and one nearly fixed vector
is nearly perpendicular to all three axes by \eqref{e:model}
and \eqref{e:gap}. This is impossible. Thereafter successive
depths differ by at least a fixed multiple of $Y$ by
\eqref{e:spacing} and \eqref{e:increment}. This bounds the
number of ends of eras. Each era, including a partial one,
contains at most $\lceil U\rceil$ centers counted here.

There are infinitely many ends of eras, so \eqref{e:ending-after}
gives the existence of $R$ for $2\kappa<c_U$. There is no
center with $u_i\le U$ in $[2Y,R/2)$ by minimality of $R$.
Apply the first assertion on $[Y,2Y]$ and $[R/2,bR]$.
\end{proof}

\subsection{The local assertion}\label{s:ending-local}

Use a fixed required order $j$ and constant $A_0>0$. Accuracy
on an entrance slice of depth $S$ means
\begin{equation}\label{e:ending-accuracy}
      \|\Delta(\gamma,K_{\rm II},D,H,W)\|_{C^j_x}\le e^{-A_0S}
\end{equation}
in the original labels, with $K_{\rm II}$ the covariant second
fundamental form. Changes are smooth, satisfy the vacuum
constraints and keep $\alpha$ fixed. In counting later passages
we allow every crossing of the negative axis.

\begin{theorem}\label{t:ending-local}
For all large $Y$ choose $R$ as in Lemma~\ref{l:count}. There
is an entrance time $t_*$ of depth $S$ with
\begin{equation}\label{e:entrance}
       R\le S\le C R,\qquad m[S]\ge c S,\qquad
       \#\{i:Y\le T_i\le S,\ u_i\le U\}\le C .
\end{equation}
The construction uses times at most $S^C$ up to the start of
the Kasner ends, with $m\asymp S$ on the reference segment
from the entrance. Let $a=e^{-o(S)}$ with $B(o,100a)$ inside
the common inner tube there. In particular one may use
$a=e^{-S^\rho}$ for any fixed $\theta<\rho<1$.
For any open $O\subset B(o,2a)$ there is a change compactly
supported in $O$ with accuracy \eqref{e:ending-accuracy} as follows.

Give the entrance positions and momenta of massive or massless
geodesics any finite measure with position density at most
$C_0$ in the labels. From
\begin{equation}\label{e:interior}
              x\in O,\qquad \dist(x,O^c)> e^{-c S}
\end{equation}
all but mass $C_0 e^{-c S}a^3$ enter open regions with
\eqref{e:endcurv}, making at most $C$ more crossings. One may
include fixed verticals in this assertion. The constants are
uniform for a compact uniform family and the entrance is chosen
before $O$ and the measure.

There is a second assertion for a free interval containing
all fixed depth multiples of $R$ beyond a fixed multiple,
along a sequence with $m[R]\ge\kappa R$. In that case the
entrance can be taken in this interval with $S\asymp R$. On
$B(o,a)$, allowing support in $B(o,2a)$, the exceptional
mass can be made at most $e^{-c S}$ times the given mass for
\emph{any} finite measure, after passage to a subsequence.
\end{theorem}

In the last assertion the next central part has depth divided
by $R$ tending to infinity. A free interval refers to the
region between central parts, in the sense after \eqref{e:gap}.
For the ball and tube statements one can always leave a fixed
additional factor of room. The estimates for a varying radius
use $|\log a|/S\to0$ uniformly.

\subsection{Three choices of entrance}

We prove Theorem~\ref{t:ending-local} along arbitrary sequences
$Y\to\infty$ and labels, passing to subsequences. This form of
the proof suffices for uniform constants. Otherwise take
counterexamples with $Y\ge j^2$, requiring all finite upper
bounds at most $j$ and all positive lower bounds at least $1/j$.
The estimates on a subsequence will contradict these choices.
We keep the notation $\subexp=e^{o(R)}$ and put
\[
                   \tinyerr=O(e^{-cR}),\qquad
                   \cP=O(R^{-\infty}).
\]
All times used in each finite construction are between fixed
positive powers of $R$. Thus $\cE(t)$ gives $\cP$, whereas
$\tinyerr$ has a fixed positive exponent in $R$.

Take the first center with $T_i\ge2R$. If $T_i=O(R)$, try to
start at phase $R^\nu$ just after that center, with $\nu>0$
small enough in \eqref{e:gap}. Then $S=T_i+o(R)$ and
$m[S]\ge\kappa R$. Fix the number of successors needed at
this entrance as in Section~\ref{s:ending-ordinary}. If all their
depths are $O(R)$ use this string. We call it the bounded
case. It satisfies \eqref{e:spacing} with constants along
the subsequence.

If any of these centers, including the first, has depth
divided by $R$ tending to infinity, use the first such gap
and start afresh inside it. We can do the same given the long
interval in the last assertion of the theorem. Start the
estimates at $R_0=C_0R$ beyond the preceding central part,
leaving a fixed depth multiple as a margin. For every fixed
$K$ the interval $[R_0,KR_0]$ is free for large $R$. At $R_0$
the speed is at most $e^{-cR}$ and $|D^{-1}|\le e^{CR}$.
Use the parameters $q,u$ of the remote incoming matrix in
\eqref{e:vel}. The minimum rate of $G$ at $R_0$ is $q+\cE$,
so $q^{-1},u$ are bounded by powers of $R$. This follows by
integrating from $R_0$ to the right central part as after
\eqref{e:gap}. We have two possibilities.

\begin{enumerate}
\item If $u$ stays bounded, use a single long nonflat
interval starting at $S=KR_0$ for a sufficiently large fixed
$K$. A multiple contracting eigenvalue is allowed in the limit.
\item If $u\to\infty$, use $S=KR_0$ and a finite number of
transitions of the same era. The first flight uses the
remaining time from $S$. Stop on the first flight with
$p\Delta/R\to\infty$, if any, using a prefix of length
$D_0R/p$ with a further $R/p$ available in the reference
solution. Here $p$ is the positive free velocity and $D_0$
is a large fixed constant. We call this the Taub case.
\end{enumerate}

All finite choices of ratios can be made by subsequence
selection. In the Taub case \eqref{e:bkl} keeps $q$ fixed and
subtracts one each time. Thus the times in use are polynomially
bounded, including those before a possible truncation. The
unused right central part is beyond the indicated prefix by
\eqref{e:gap}. The third axis $f_0$ in the first free model
persists to accuracy $\cP$ through the string. From $R_0$
on, throughout the region used,
\begin{equation}\label{e:ending-taub}
 \begin{gathered}
 G f_0=q f_0+\cP,\qquad G\ge(q-|\cP|)I,\qquad
             G|_{f_0^\perp}\ge(q+h/2) I,\\
 \int q\,\dd t=o(R),\qquad
 \int\sup_x\big(\|k|_{f_0^\perp}\|+|c|\big)\dd t=O(R).
 \end{gathered}
\end{equation}
Indeed $\int p\,\dd t=O(R)$ with $q/p\to0$ on every flight,
and the integrals of the departures from the free spectra
and of the active brackets are bounded on each half transition.
The propagator $e^{q(t-s)}D(t)D(s)^{-1}$ is bounded and carries
$f_0$ to $f_0+\cP$, by the first line. Thus $m=O(R)$ even at
the largest depths. In the other cases this follows from
$T=O(R)$. It justifies using one ball as in the theorem
throughout, first arguing at $o$ and then using \eqref{e:est}
to obtain the estimates uniformly in space. Monotonicity
gives the lower bound for $m$ and Lemma~\ref{l:count} controls
the number of strong centers up to each entrance.

This choice confines the use of estimates at depths $\gg R$
to a single era with a common slow direction. We will prove
the stronger assertion for prescribed locations in both
long interval cases.
\section{A finite change of the outgoing signal}\label{s:response}

For a point $x_*$ near $o$ choose a radius $r_*$ between
$e^{-CR}$ and $e^{-cR}$, and write $y=(x-x_*)/r_*$. Thus
$D$ in these coordinates has been divided by $r_*$ and
$\alpha$ multiplied by $r_*^3$. In the bounded case we make
one local selection, whose exceptional volume will be
estimated below. On a ball of radius $\subexp^{-1}$
about $x_*$ in the original labels, require that at each
of the selected centers the two inactive row lengths in
principal axes are comparable with their respective suprema,
with ratio at least $1/3$. In either long interval case we may
use any $x_*$ in the ball under consideration. In all cases
$|y|\le20$ is available.

End the comparison at $t_f$, either a section of phase
$-\sigma R$ before the last center or a point in a long
free interval. Take $\sigma>0$ small, as specified below. At
$t_f$ take the first axis expanding, ordering the contracting
axes by increasing contraction rate, or allowing the plane
choice of Section~\ref{s:inversion}. The quantity
\[
             Q_f=c_{231}(t_f)
\]
is independent of oriented rotation of that plane. Set
\begin{equation}\label{e:target}
 q_*=e^{-\sigma R},\qquad \eta=e^{-\sigma R/2},\qquad
 \vartheta=
 \begin{cases}
  1&T_f=O(R),\\
  e^{-T_f+K_1R}&T_f/R\to\infty ,
 \end{cases}
 \qquad T_f=T(t_f)
\end{equation}
with $K_1$ a sufficiently large fixed number. Use these
parameters in \eqref{e:L} and \eqref{e:jets}.

\begin{proposition}\label{p:signal}
For a required entrance accuracy \eqref{e:ending-accuracy} one can
choose the string, the radius, $t_f$ and a size
$e^{-C R}\le\epsilon_*\le e^{-M R}$ with $M$ sufficiently
large as follows. On $|y|\le2$ one may make any fixed finite
number of successive changes of the vacuum entrance data.
Each has size parameter $\epsilon_*\delta$ with
$e^{-C'R}\le\delta\le1$ and input a smooth $\phi$ with
$\subexp$ derivative bounds. Here $C'$ can be any fixed
constant. The inputs can depend on earlier solutions.

All the solutions exist up to $t_f$ with arbitrarily small
fixed losses in the radius, and $W,\ell$ in aligned Fermi
frames stay within $\tinyerr$ of the reference. For one
successive difference one has
\begin{equation}\label{e:response}
     \Delta Q_f=q_*\delta(c_0\cL\phi+\tinyerr),\qquad
     |c_0|+|c_0|^{-1}\le\subexp,
\end{equation}
where $\cL$ is a product of constant unit directional
derivatives. The operator and the spatial constant $c_0$ can
be computed before the change. The unperturbed $Q_f$ is
$O(\subexp q_*)$. At the final section the hypotheses on the
input \eqref{e:jets} hold and
\begin{equation}\label{e:jetsdiff}
              F=\tinyerr,\qquad |F^{-1}|\le e^{C R},
      \qquad |\Delta\cJ|\le\subexp q_*\delta/\eta .
\end{equation}
The estimates include any fixed orders in $y$, with the
exponent of the error in \eqref{e:response} independent of
these orders, $C'$ and the fixed number of changes.
The resulting data can be joined to the reference outside
$|y|<10$ with accuracy \eqref{e:ending-accuracy}.
\end{proposition}

The proof occupies the next sections. We describe two common
points first.

\subsection{Precision in the constraints}

We use the local correction theorem \articlelink{\cite[Lemma 22.1]{OI}}{Lemma~\ref{l:patches}}
in the following form. Work on a bounded coordinate domain on
a slice with
\begin{equation}\label{e:correct}
 \begin{gathered}
 H\asymp R,\quad R^{-C}\le h\le C,\quad
 \min |\lambda_i(k)|\ge R^{-C},\quad |D|\le e^{-\chi R},\\
 |c|+\big||k|^2-h^2\big|=\cP,\quad
 |\log\alpha|\le CR,\quad
 |\partial^j(W,H,D,\log\alpha)|\le\subexp .
 \end{gathered}
\end{equation}
Here $\chi>0$. Write the data as the metric and the momentum
density $\pi^{ij}=\sqrt{\det\gamma}(K_{\rm II}^{ij}
-(\tr_\gamma K_{\rm II})\gamma^{ij})$. The errors are the
densitized scalar and momentum constraints of
\articlelink{\cite[(21.1)]{OI}}{\eqref{e:ADM}}. Any prescribed small source can be added to
these constraints by a smooth change of the data supported
within $e^{-\chi R/2}$ of its support, provided that the latter
is at distance at least $e^{-\chi R/3}$ from the boundary.
For output $e^{-AR}$ in a fixed order, a sufficiently large
fixed exponent and order of smallness of the source suffice.
This also holds on sufficiently close data in a fixed finite
order. In these statements the order required is independent
of the desired exponent. The exponents for the sizes can be
bounded independently of a further decrease of $\chi$, given
fixed bounds on $H/R$ and $|\log\alpha|/R$. Indeed the proof
uses cubes in units of inverse mean curvature. Coordinate
conversion in each order $j$ costs $e^{C_j R}$ by the
determinant, and a bounded number of families of disjoint
cubes suffice. In each cube the change costs a square root
of the source times this conversion factor. The exponent
$\chi$ enters the support margin and the lower threshold on
$R$.

For each change we first solve the constraints up to an
arbitrarily small $e^{-L R}$ with an arbitrary finite number
of derivatives. We correct on a smaller ball by multiplying
the negative residual by a cutoff equal to one there. This
inner correction can thus be made negligible even after
division by $\epsilon_*\delta$ and any of the row factors.
In iterating we only use the exact inner data. Integrations
along a nearly constant unit row from the central transverse
plane need arbitrarily little extra radius, by comparison
with straight segments. We reserve a small fixed margin for
each correction. At the end we interpolate in $(\gamma,\pi)$
on an outer annulus and correct there, now to the prescribed
entrance accuracy only. This requires the original changes to
be sufficiently small in a fixed number of orders. The conversion
from order $j$ in $y$ to the original labels, including return
to orthonormal frames, costs at most $e^{C_jR}$ by the
determinant and the lower bound for $r_*$. Thus it suffices to
choose $M$ first to cover this last step, provided the direct
entrance formulas at order $j$ cost at most
$e^{C_jR}\epsilon_*\delta$ independently of the later choices.
The order and accuracy for the inner correction can then be
chosen after the gain, the final section and $C'$ are known.

\subsection{Continuing the perturbed solution}

On each ball require $|D|\le e^{-\chi R}$ at the entrance in
$y$ and decrease its radius at speed $e^{-\chi' R}$ for
sufficiently small $0<\chi'<\chi$. On the part already solved
suppose provisionally
\begin{equation}\label{e:boot}
                 |\widetilde W-W|\le e^{-\epsilon_0 R}
\end{equation}
in aligned Fermi frames, with $\epsilon_0>0$ chosen last.
The model has polynomial margins for $G>0$. Thus the speed
stays small and $|\Delta H|\le R^C e^{-\epsilon_0R}$ given
the entrance bound. The derivative estimate of
\articlelink{\cite[Proposition 14.1]{OI}}{Proposition~\ref{p:fast}} applies to both solutions. In
detail, $h\asymp T'$, $|W|\le Ch$, $\osc W=\cP$,
$\int\sup(\lambda_{\max}k)_+\dd t=O(R)$, and all the
initial derivatives are $\subexp$. At unbounded depth ratio
one also has \eqref{e:ending-taub}, which persists by
\eqref{e:boot}. Hence
\begin{equation}\label{e:ders}
           |\partial^j(W,H,D)|\le\subexp,\qquad
           |\partial^j\Omega|\le e^{CR+o_j(R)}
\end{equation}
with $C$ independent of $j$. One can use the closed
retreating ball throughout that proof. The energy boundary
term has the favorable sign, interpolation holds up to the
boundary, and the curves for the area and polarization
estimates, of speeds $0,\pm X$ for a row $X$, stay inside
when traced back. The estimates start on a slightly larger
open ball. All time intervals have polynomial length, so the
radius loss tends to zero.

We repeatedly use the following consequence. If the derivatives
of $f$ of every fixed order are at most $e^{CR+o_j(R)}$ with
$C$ independent of $j$, then for every fixed $j,L$
\begin{equation}\label{e:ending-interp}
       \|\partial^j f\|_\infty\le\subexp
                            (\|f\|_\infty+e^{-LR}).
\end{equation}
Interpolate with order $l>j$ on a ball of radius at least
$\subexp^{-1}$. The upper limit of the logarithm of the ratio
divided by $R$ is at most $j(C+L)/l$, and $l$ is arbitrary.
In particular we take differences before applying this estimate.
Every use for a prescribed order and a fixed exponential
margin needs only a finite higher order. Equivalently one may
arrange the orders in the inner corrections to tend to infinity
sufficiently slowly along the sequence. Powers of $R$ and fixed
products of $\subexp$ are then absorbed in exponential margins.

We will improve \eqref{e:boot} on every prefix by comparison
with the reference for the first change, and with the preceding
solution thereafter. Estimates \eqref{e:ders} and the lapse
and determinant identities give finite smooth bounds for
continuation at any finite time in use, for fixed $R$. The
local vacuum Cauchy theorem with harmonic time and transported
labels therefore extends the solution. Equivalently one can
take the smooth limit on the retreating ball at a first
possible failure, using a finite high order for continuation
and persistence of higher regularity. The same strict margin
over light speed keeps the comparison inside the domain of
dependence.
\section{Changing several successive transitions}\label{s:ending-ordinary}

We prove Proposition~\ref{p:signal} in the bounded case.
The mechanism is a second derivative of the log lapse at the
start of a free flight. It enters a growing bracket. The
change in the time of the next transition turns it back into
a change of the log lapse, now taken at the next outgoing
section. We need the response on a whole ball and for an
already changed solution, including when the last bracket
passes through zero.

\subsection{Rows and amplification}

Work in principal axes on separated portions. At each short
interval of a model coincidence use Fermi transport from its
left endpoint and rejoin principal axes at its right endpoint,
following the model order. The intervals can be taken of
length $R^{-C}$ with $C$ sufficiently large since all centers
here have depth $O(R)$, and \eqref{e:gap} applies on both
sides of each full transition. At the last center only the
incoming side is needed. In this frame put
\[
   Z=D_1,\quad Y_2=D_2,\quad X=D_3,\qquad
   P=c_{231},\quad Q=c_{312},\quad n_3=c_{123},
   \qquad \lambda_i=k_{ii}.
\]
We use $Y_2$ to distinguish the second row from the depth
parameter $Y$. Write $G_i=\lambda_i-\sum_j\lambda_j$ and
$\beta_{ij}=c_{ijj}+D_i\ell$ for $i\ne j$, without summing.
For distinct $i,j,l$ in principal axes, eliminating one
bracket by $b_i=\Div_\alpha D_i=-\sum_j c_{ijj}$ in
\eqref{e:div} gives
\begin{equation}\label{e:ending-moment}
       \beta_{ij}=
       \frac{-D_iG_i+(\lambda_l-\lambda_i)b_i-2\lambda_l D_i\ell}
            {\lambda_j-\lambda_l}.
\end{equation}
If $d_i=\sup|D_i|$, \eqref{e:ending-interp} and \eqref{e:frame}
therefore give
\begin{equation}\label{e:brcost}
       |A_i|+|b_i|+|\beta_{ij}|\le\subexp d_i,\qquad
                         |B_{ii}D_i|\le\subexp d_j d_l .
\end{equation}
These estimates require no lower bound on angles between the
rows. The error in propagating a row with just $-G_i$ has
bound $\subexp d_jd_l+|\tinyerr|d_i$, including the change at
rejoining principal axes \articlelink{\cite[(15.7)]{OI}}{\eqref{e:rowsource}}.

For a complete epoch of length $\Delta$ use time $t$ from
the left center, its order of axes throughout, and
\[
 \omega=qu,\qquad p=q(u-1),\qquad
 (\lambda_i^0)=(-\omega,p,-up),\qquad
        (g_i)=q((u-1)^2,u^2,1).
\]
With $a=d_2(0),\,b=d_3(0)$ define
\begin{equation}\label{e:uvw}
 \begin{gathered}
 U=ab e^{-g_1 t},\quad V_2=a e^{-g_2 t},\quad W_3=b e^{-g_3t},
       \qquad \rho=d_1(\Delta)/U(\Delta),\\
 v=V_2W_3/U=e^{-2\omega t},\qquad
 w=UW_3/V_2=b^2 e^{2pt},\qquad w_+=w(\Delta).
 \end{gathered}
\end{equation}
Here $w$ is a weight, distinct from the phase of
\eqref{e:model}. First take suprema on the original comparison
ball. The active entries of $B$ at both centers have inverse
power lower bounds. Thus $d_1(0)\le\subexp ab$ and
$d_2(\Delta)\le\subexp d_1(\Delta)d_3(\Delta)$. The two
endpoint estimate \articlelink{\cite[Lemma 16.1]{OI}}{Lemma~\ref{l:twoends}} gives
\begin{equation}\label{e:ending-ordinary}
 \begin{gathered}
      \rho\le\subexp,\qquad \rho w_+\ge\subexp^{-1},\\
 |Z|\le\subexp U(\rho+v),\qquad
 |Y_2|\le\subexp V_2(1+\rho w),\qquad |X|/W_3=\subexp^{\pm1}.
 \end{gathered}
\end{equation}
The last lower bound uses the selection of the inactive
rows at $t=0$. In the proof one propagates $Z$ from the right
and $Y_2$ from the left. The errors after removing diagonal
propagation have respective sizes $\subexp(V_2W_3+\rho U W_3^2)$
and $\subexp(\rho U W_3+V_2b^2)$ since $v$ decreases and $w$
increases. Substitution of the latter into the former absorbs
the coupled errors. The homogeneous term of $Y_2$ at the right
has supremum at least $c V_2(\Delta)$, giving the lower bound
on $\rho w_+$ and hence \eqref{e:spacing}.

Take $r_*=e^{-dR}$ with $d$ fixed much smaller than the
entrance speed exponent. Use the same formulas now dividing
all actual row sizes by $r_*$ and keeping the original
comparison ball for the reference suprema. Thus $U$ acquires
$r_*^{-2}$ and $\rho$ acquires $r_*$. The row bounds persist
and
\begin{equation}\label{e:ending-gain}
      \rho\le\subexp r_*,\qquad
      \rho w_+\ge(\subexp r_*)^{-1},\qquad
                        w_+\ge\subexp^{-1} e^{2dR}.
\end{equation}
All weights and reciprocals cost at most $e^{C R}$. By
\eqref{e:ending-interp} on the comparison ball, positive derivatives
of the selected rows divided by their sizes in the $y$ chart
are $\tinyerr$. The same holds for scalar components of the
reference fields. In phase intervals the inactive rows
propagate by their diagonal factors up to relative $\tinyerr$
by \articlelink{\cite[(18.3)--(18.5)]{OI}}{\eqref{e:phaseone}--\eqref{e:phaseodd}}.

\subsection{Starting the signal and crossing a center}

Use sections of phase $\pm\sigma R$ about each center,
$0<\sigma\ll d$. They are separated as in \eqref{e:spacing}.
Begin at phase $R^\nu$ on the first outgoing side, where
$P=\cP$ and $|P|^{-1}\le\subexp$. By
\articlelink{\cite[Lemma 23.1 and (18.10)]{OI}}{Lemma~\ref{l:lapsechange} and \eqref{e:seedin}} the constraint change of
size $J$ can be made with
\begin{equation}\label{e:ending-seed}
 \begin{gathered}
   \Delta\ell=J(\phi+\tinyerr),\qquad
    \Delta\log|P|=-2J\phi+\tinyerr J,\qquad
                      |\Delta\lambda_1|\le\subexp J,\\
   \Delta(G_2,G_3,Y_2/V_2,X/W_3)=\tinyerr J .
 \end{gathered}
\end{equation}
Indeed the change in the log lapse is prescribed, $X$ is
fixed and a multiple of $X$ is added to $Y_2$. Equation
\eqref{e:ending-moment} gives
\begin{equation}\label{e:ending-eliminate}
     P=\alpha e^{-2\ell}\det([Y_2,X],Y_2,X),\qquad
     PZ=[Y_2,X]+\beta_{32}Y_2-\beta_{23}X .
\end{equation}
This gives the logarithmic change of $P$. The remaining
momentum equation is second order along $X$ for the multiple,
and the scalar constraint determines the signed square root
for $\lambda_1$ with $G_2,G_3$ fixed. The iteration in
\articlelink{\cite[Section 23]{OI}}{Section~\ref{s:lapsechange}} uses only fixed derivative bounds on
$\phi$, so applies to $\subexp$ inputs by the same estimates.
The cost of the approximate change in fixed order $j$ is
$e^{C_jR}J$ with $C_j$ determined at the entrance.

For a full passage the incoming condition instead is
\begin{equation}\label{e:in}
  \Delta\log|P|=J(\phi+\tinyerr),\qquad
       \Delta(\ell,\lambda_i,Y_2/a_t,X/b_t)=\tinyerr J,
\end{equation}
where $a_t,b_t$ are the inactive lengths at the center
propagated by rates $qu^2,q$ respectively. In either case,
at the outgoing section
\begin{equation}\label{e:out}
 \Delta\ell=J(\phi_s+\tinyerr),\qquad
 \Delta(\lambda_i,Y_2/V_2,X/W_3)=\tinyerr J,\qquad
                    |\Delta\log|P||\le\subexp J .
\end{equation}
Here $\phi_s=\phi$ in \eqref{e:in}. In \eqref{e:ending-seed} it is
$\phi$ divided by the hyperbolic tangent of the incoming
value of the phase variable
$\Phi=\arsinh(-2\lambda_1/|P|)$ at one point of the starting
section. In fact with $A_*^2=\lambda_1^2+P^2/4$ one has
$A_*^2-G_2G_3,A_*',G_2',G_3',\Phi'-2A_*=\tinyerr$
by \articlelink{\cite[(18.4)--(18.6)]{OI}}{\eqref{e:phaseeq}--\eqref{e:Fdot}}. The log lapse increment from
$v$ to $t$ is
\begin{equation}\label{e:ending-cosh}
 -\int_v^t(G_2+G_3)\dd t'
       +\tfrac12\log\frac{\cosh\Phi(t)}{\cosh\Phi(v)}+\tinyerr.
\end{equation}
In these equations and in the normalized inactive row
equations the errors have differences bounded by
$|\tinyerr|J$ times one plus the supremum ratio of the
differences to $J$. The estimates on the short intervals of
coincidence use the Fermi frame as in \articlelink{\cite[Section 18]{OI}}{Section~\ref{s:regularity-phase}}.
Only the portion already solved is needed. Integrating and
recovering $\lambda_1,P$ from $A_*,\Phi$ bounds the supremum
ratio by $\subexp$ after absorption and keeps the sign and
lower bound $|P|\ge e^{-2\sigma R}$. The two endpoint factors
from differentiating $\log\cosh$ give \eqref{e:out}. This is
the phase estimate \articlelink{\cite[Lemma 18.1]{OI}}{Lemma~\ref{l:phase}} including its
partial passage version.

\subsection{A forward comparison up to a possible zero}

On the free flight $s=\sigma R/(2\omega)\le t\le
t_-=\Delta-\sigma R/(2p)$, put $f=1+w$, $j=1+\rho w$.
Use an input with $Jf(t_-)\le e^{-cR}$. The twice bracketed
identity obtained from $[X,PZ]$ in \eqref{e:ending-eliminate} gives
at $s$, for a unit direction $e$ of $X(s)$ taken at one point,
\begin{equation}\label{e:second}
 \frac{\Delta Q}{J w}=
    \frac{-2\lambda_1}{\lambda_2-\lambda_1}\,
       \frac{v}{P}\frac{|X|^2}{W_3^2}\partial_e^2\phi_s+\tinyerr,
                      \qquad Q/w=\tinyerr .
\end{equation}
In $[X,PZ]$ the second derivatives of $\Delta\ell$ contribute
$-2\lambda_1 X^2(\Delta\ell)Y_2/(\lambda_2-\lambda_1)$
after imposing the last momentum equation. Mixed derivatives
cancel, and terms containing derivatives of the original
normalized rows or scalars cost an extra $\tinyerr$. Project
onto $Y_2$ after eliminating the other coefficients as in
\articlelink{\cite[(17.2), (17.6)--(17.8), (19.5)]{OI}}{\eqref{e:double}, \eqref{e:oldU}--\eqref{e:readout}, \eqref{e:qstart}}, and use
$W_3^2=vw$. In particular the prefactor in \eqref{e:second}
has modulus and reciprocal bounded by $\subexp$ and varies by
$\tinyerr$. The same computations give
$|\Delta Z|\le\subexp J U$ and $\Delta(P,n_3)=\tinyerr J$.

We detail the use of the flight estimate
\articlelink{\cite[Proposition 19.1]{OI}}{Proposition~\ref{p:flight}} since the last crossing can now
disappear altogether. In the reference solution the three
diagonal brackets are $\tinyerr$ between sections. For $Q$
one integrates back from half the remaining phase distance
to the next center, using \eqref{e:brcost} and the rotation
bounds of \articlelink{\cite[(15.6)]{OI}}{\eqref{e:weights}} for the forcing. For the solution
under construction the same smallness follows directly from
\eqref{e:boot}, the spectral gaps and the small rows.
The exponent in this preliminary bound may depend on
$\epsilon_0$. It will only be used in absorption and in
errors multiplying the size of the change.

On any prefix of the flight take $\mathcal N$ to be one
plus the supremum ratios of
$\Delta(\ell,\lambda_i,P,Q,n_3)$ to $J f$ and
$\Delta(Z,Y_2,X)$ to $J(Uj,V_2 f j,W_3 f)$, componentwise.
The estimates \articlelink{\cite[(19.8)--(19.11)]{OI}}{\eqref{e:rotationdiff}--\eqref{e:diffrows}} give
\begin{equation}\label{e:ending-flight}
 \begin{aligned}
 \Delta(\lambda_i,P,n_3),\quad
     \Delta\ell(t)-\Delta\ell(s)&=\tinyerr J f\mathcal N ,\\
 \frac{\Delta Q(t)}{J w(t)}
    &=e^{2\int_s^t(\widetilde\lambda_2-p)\dd t'}
                            \frac{\Delta Q(s)}{J w(s)}
                               +\tinyerr\mathcal N ,\\
 |\Delta Z|/U&\le\subexp J+|\tinyerr|Jj\mathcal N,\qquad
 |\Delta X|/W_3\le|\tinyerr|Jf\mathcal N .
 \end{aligned}
\end{equation}
For clarity the single-solution bounds used for these
inequalities are \eqref{e:ending-ordinary} for the reference, and
$\subexp(U,V_2 f,W_3)$ for the new rows, which follow by
forward propagation alone. Indeed the last active bracket
feeds its equation with forcing of size
$\subexp(W_3^2+U^2)$ whose difference is bounded by
$\subexp J f(W_3^2+U^2)\mathcal N$. Since
$f(W_3^2+U^2)/w=\tinyerr$, integration first gives
$Q f/w=\tinyerr$ for the reference, then the second line of
\eqref{e:ending-flight} with the new growth coefficient. In the
first and third row errors the factors after division are
$vf$ and $UV_2 j/W_3$, respectively, both $\tinyerr$. The
remaining second row ratio costs $\subexp$ times the sum of
the other ratios plus $|\tinyerr|\mathcal N$ since
$UW_3/V_2=w$. Thus $\mathcal N\le\subexp$ by absorption.
None of these forward inequalities uses a positive lower
bound on the new $|Q(t_-)|$.

At $t_-$ use $w=w_+e^{-\sigma R}$ and
$(\rho w)^{-1}=\tinyerr$. The exponential in
\eqref{e:ending-flight} is $1+\cP$ and varies by $\tinyerr$ in
space. Evaluating it and the coefficient in \eqref{e:second}
at one point yields
\begin{equation}\label{e:next}
      \Delta Q(t_-)=J w_+ q_*(C_*\partial_e^2\phi_s+\tinyerr),
       \qquad |C_*|+|C_*|^{-1}\le\subexp.
\end{equation}
At intermediate centers $J w_+$ is exponentially small,
so we can divide by the incoming $Q$ of size comparable
to $p q_*$ and take logarithms. The two inactive rows
$Z,X$ at that section have lengths comparable within
$\subexp$ factors to $\rho U,W_3$ respectively by the
right endpoint selection and \articlelink{\cite[(18.3)]{OI}}{\eqref{e:phaseone}}.
Consequently \eqref{e:in} is recovered after signed
permutation, with size $J w_+$ and profile a spatial
constant times $\partial_e^2\phi_s$. Interpolation first on
the normalized rows and $Q/q_*$ gives the derivative
estimates. At the last section retain \eqref{e:next} itself.

\subsection{Choosing sizes and repeating}

Fix $M$ from the entrance costs, including the cost of
support in a smaller cell by a second annular correction.
These costs use only fixed upper bounds for the entrance
depth divided by $R$, $|\log r_*|/R$ and the density exponent.
Choose a number of flights $l$ with $2ld>M+2$ and then
perform the subsequence selection of Section~\ref{s:entrance}.
For the bounded case take
\[
                   \epsilon_*=\prod_{i=1}^l(w_{+,i})^{-1}.
\]
By \eqref{e:ending-gain} the starting sizes $J$ for all flights are
at most $\delta e^{-2dR+o(R)}$ and $J f(t_-)$ at the last
one is at most $2\delta q_*$. These estimates close the
continuation argument. In fact all diagonal differences are
bounded by $\subexp$ times the current difference scale, and
the mixed terms, the lapse gradient, the frame angles and their
jumps are bounded by $\subexp$ times a small row bound from
the entrance, by \articlelink{\cite[Section 15]{OI}}{Section~\ref{s:directions}}. On a bridge use the
corresponding off-diagonal bounds in the Fermi frame. Hence
\eqref{e:boot} improves for sufficiently small $\epsilon_0$.

The same weights work for a further change. The reference
row upper bounds in the flights can be taken to be
$\subexp(Uj/f,V_2j,W_3)$ since $f(\rho+v)\le Cj$.
The accumulated changes in these units are at most
$\subexp J f$, summed over the preceding changes with
their own $J$. The inactive lower bounds at the sections
and every intermediate sign are therefore preserved.
The last flight still has $Qf/w=\tinyerr$ by
\eqref{e:ending-flight}, including if its endpoint value vanishes.
The entrance formulas can be reapplied since their normalized
fields have changed by $\tinyerr$, the residual in the inner
correction being as small as required. All fixed exponential
margins come from the entrance, the row bounds, the sections
and the upper bounds on $J f$. A smaller input only changes
the finite order used in \eqref{e:ending-interp}. This proves
\eqref{e:response} with two derivatives per flight.

At the final section all diagonal brackets other than the
incoming one are $O(\subexp e^{C\sigma R})$ times a squared
small row bound, by \articlelink{\cite[(18.5)]{OI}}{\eqref{e:phaseodd}} for the reference and
\eqref{e:ending-flight} for the changes. Mixed brackets are bounded
by \eqref{e:ending-moment}. Thus $c,A=O(\subexp q_*)$ and their
differences, as well as those of $k,\partial\ell,D$, are
$O(\subexp q_*\delta)$. The free gaps are bounded below by
inverse powers, so use principal axes. In \eqref{e:target}
we have $\vartheta=1$, so the brackets of $F=D/\eta$ are
those of $D$ divided by $\eta$. This proves
\eqref{e:jetsdiff}, the inverse bound following from the
determinant.
\section{One long nonflat interval}\label{s:nonflat}

Suppose now that the first remote center has bounded $u$.
Here a single derivative suffices and the location can be
prescribed. We give the estimates which permit repeated
changes even when the two contracting rates approach each other.

Measure time $s$ from $T=R_0$ and set
$K_0=\diag(v^-)$, $p=qu$, $h_0=-\tr K_0$. Then $h_0,p,q$
are comparable with polynomially bounded reciprocals and
$k=K_0+\cP$ on every fixed multiple of this depth. In the
original coordinates \articlelink{\cite[(27.1)--(27.3)]{OI}}{\eqref{e:freeD}--\eqref{e:veryshort}} give
\[
 e^{-CR_0-qs}\le\|D\|_{\op},\qquad
       |D|+|c|+|A|\le\subexp e^{-qs},\qquad |k'|\le\subexp e^{-2qs}.
\]
Indeed the lower bound uses a least eigenvector for free
transport. In \eqref{e:ending-bracket} all rates except $2p$ are
at most $-q$. Integrate the exceptional term from a later
depth and the others from the left, absorbing the $\cP$
coefficient error with weight $e^{-qs}+e^{-2p(s_f-s)}$.
Choose $s_f$ far enough beyond the required interval.
The bounds hold with fixed derivatives by \eqref{e:ending-interp}.
At $S=KR_0$, $K$ sufficiently large, the expanding row has
an additional $e^{-c S}$ in this upper bound. In the positive
eigendirection its decay rate is $h_0+p+\cP$ and the change
of direction costs $\subexp e^{-2qs}$ by the spectral gap.
Integrate from depth $S/2$.

Fix $r_*=e^{-d S}$ with $d$ small relative to the speed
exponent, then $K$ so large that $C/K\ll d$ in the lower
bound. At $x_*$ take a constant rotation diagonalizing the
entrance $k$, retaining this Fermi frame later. Let $X$ be
the longer contracting row there, $Y_2$ the other one and
$Z$ the expanding row. In $y$ coordinates set
$b=|X(0)|$, $e=X(0)/b$, $v=Y_2(0)/b$, and write
$k_*=\diag(p_*,-m_*,-n_*)$ at that point. Here the subscript
on the velocity $p_*$ refers to this section only. On the
working ball the estimates just obtained give
\begin{equation}\label{e:ending-freeentry}
 \begin{gathered}
 e^{-C R}\le b\le e^{-cR},\quad X/b=e+\tinyerr,\quad
 Y_2/b=v+\tinyerr,\quad Z/b=\tinyerr,\\
                 (c,A)/b=\tinyerr,\qquad k-k_*=\tinyerr .
 \end{gathered}
\end{equation}
For normalized derivatives of the rows at entrance the cost
is $\subexp r_* e^{CR_0}$. The second line persists on the
prefix of interest. These estimates use only the positive
gap.

\subsection{A shear at the entrance}

Keep $Z,X,\ell$ fixed and change $Y_2$ to
$Y_2+\epsilon\phi Z$. After solving the constraints one has
\begin{equation}\label{e:shear}
 \begin{aligned}
 \Delta B_{11}&=\epsilon b(-\partial_e\phi+\tinyerr),\qquad
    \Delta B_{ij}=\tinyerr\epsilon b\quad((i,j)\ne(1,1)),\\
 \Delta A&=\tinyerr\epsilon b,\qquad
              \Delta(D/b,k,H)=\tinyerr\epsilon .
 \end{aligned}
\end{equation}
Here is the argument from \articlelink{\cite[Section 27]{OI}}{Section~\ref{s:free}}. Before
correction the bracket change follows from
$[\phi Z,X]=\phi[Z,X]-(X\phi)Z$. In the scalar constraint
and the momentum constraint divided by $b$, the errors are
$\tinyerr\epsilon$. The leading connection terms with three
distinct indices contract to zero against the diagonal matrix.
For the correction of $G$ vary its entries $11,13,23,33$
symmetrically by $r,s,t,v_1$. Up to a first order operator
with $\tinyerr$ coefficients the linearization is
\[
        (2p_* r-2n_*v_1,\ \partial_e s,\ \partial_e t,\
                           \partial_v t+\partial_e v_1).
\]
Integrate along $e$ first for $s,t$, then for $v_1$, and
divide by $2p_*$ for $r$. Repeated application to the negative
residual gains a fixed exponential at each step with at most
two derivatives lost. Use the inner correction of
Section~\ref{s:response} and orthonormalize by the positive
square root in the proposed frame. This proves \eqref{e:shear}
and permits further applications using the original axes and
scales.

\subsection{Comparison up to the last section}

Measure time $t$ from the entrance. Stop at $t_f=D_0R/p$,
taking $D_0$ large after the entrance precision is given.
Write
\[
 J(t)=e^{2p_* t},\qquad f_1=1+bJ,\qquad
              \epsilon_*=\frac{q_*}{bJ(t_f)} .
\]
Since $p_*-p=\cP$, this gives the required size range. For
a change $\epsilon=\epsilon_*\delta$ take $\mathcal N$ one
plus the supremum ratios of $\Delta(k,H,D/b)$ to
$\epsilon f_1$ and of $\Delta B$ to $\epsilon bJ$. Under
\eqref{e:boot} one has $\widetilde B=\tinyerr$ and
$\widetilde k-k_*=\tinyerr$ on the prefix already solved.
Thus \eqref{e:spatial}, \eqref{e:ending-interp} and $A=-\cD H$ give
\[
 |\Delta A|\le\subexp\epsilon b f_1\mathcal N,\qquad
                 |\Delta k'|\le|\tinyerr|\epsilon f_1\mathcal N .
\]
Integrate and use contraction for $D$ to obtain
$\Delta(k,H,D/b)=\tinyerr\epsilon f_1\mathcal N$. Then
\[
 \Delta B'=k_*\Delta B+\Delta B\, k_*+
                           \tinyerr\epsilon b J\mathcal N .
\]
For this step the earlier solution has
$|B|\le\subexp b(1+\epsilon_*J)$ after any fixed number of
changes. The term involving its product with $\Delta k$
uses
\[
      \frac{(1+bJ)(1+\epsilon_*J)}{J}
                   \le 1+b+\epsilon_*+b\epsilon_*J\le 2 .
\]
For the first comparison one may simply use \eqref{e:ending-freeentry}.
The largest growth rate is $2p_*$. Integration and absorption
give $\mathcal N\le\subexp$ and
$\Delta B_{11}=\epsilon bJ(-\partial_e\phi+\tinyerr)$,
which also verifies the bound for the next comparison.
Since $\epsilon bJ\le q_*$, \eqref{e:boot} improves for small
$\epsilon_0$. The estimates hold with derivatives by
\eqref{e:ending-interp}.

At the final section take the positive eigenvector, whose
rotation from the first axis is $\tinyerr$ and whose change
is $\tinyerr\epsilon f_1$. The derivative terms in rotating
a bracket carry a row factor. Rotation in the other plane
leaves the measured component unchanged. Either the relative
gap of the contracting velocities stays bounded below along a
subsequence or it tends to zero, in which case we keep the
plane block. The reference $B$ is smaller than $q_*^2$ for
small $\sigma$. The difference estimates therefore give
\eqref{e:response} and \eqref{e:jetsdiff} with $\vartheta=1$,
as in Section~\ref{s:ending-ordinary}.
\contentspart{Control through a long era}
\section{A prescribed point in a long era}\label{s:taubstart}

We turn to the Taub case of Section~\ref{s:entrance}. The
third row $X$ remains long compared with the transverse rows
$Z,Y_2$. In the labels, either transverse row at the prescribed
point can be very short even relative to its own nearby maximum.
We normalize $X$ alone and transfer the signal by an identity
along this row.

\subsection{The two possible changes}

Take principal axes in the order of the first target. At the
entrance $S=KR_0$, in the original coordinates, we have
\begin{equation}\label{e:initialtaub}
  e^{-C R_0}\le |X|\le e^{-\kappa_1 R},\qquad
                |Y_2|+|Z|\le e^{-S+C R_0}.
\end{equation}
Here the constant $C$ is independent of sufficiently large
fixed $K$. To see this, from $R_0$ to $S$ one has
$\int (q+qu)\dd t=o(R)$ and \eqref{e:ending-taub}. The propagator
in that equation gives the lower bound on the largest speed.
Use the coframe and mixed shear estimates
\articlelink{\cite[(14.4)--(14.8)]{OI}}{\eqref{e:fastfirst}--\eqref{e:wsharp}} up to $S$. In detail the coframe
has size at most $e^{C R_0}$ since its growth rate is at most
$qu+\cP$. The next singular value at depth $T$ is at most
$e^{-T+C R_0}$ by the cofactor formula. In the top singular
frame the transverse rows and mixed curvature terms have
the same bound at large fixed multiples of $R_0$. For the
latter use the transverse rows, the exterior derivative of
the coframe dual to the long direction and the transverse
divergences as in \articlelink{\cite[(14.5)--(14.6)]{OI}}{\eqref{e:cross}--\eqref{e:exterior}}. The mixed shear
after multiplication by $e^H$ has reaction bounded by a
constant times $g+\|k|_{f_0^\perp}\|+|\cP|$, with $g$ the
rate of the top singular value. Its integral is $O(R_0)$,
by the lower speed bound. Thus the top singular vector and
the least axis of $G$ agree to $e^{-T+C R_0}$ at $S$, giving
\eqref{e:initialtaub}. For fixed $K$, interpolation gives
the upper estimates through fixed derivatives at cost
$\subexp$.

Decreasing $\kappa_1$ one has also $|P Q|\le e^{-\kappa_1 R}$.
Indeed if the supremum $M$ is greater than this, the product
has modulus at least $M/2$ on a subball of radius
$\subexp^{-1}$ by \eqref{e:ending-interp}. On this subball let
$z,a,b'$ be the suprema of $|Z|,|Y_2|,|X|$. By \eqref{e:brcost}
we have $Mz\le\subexp ab'$ and $Ma\le\subexp zb'$. Their
product proves the assertion.

At the given $x_*$ pass to a subsequence on which the limits
of $-R^{-1}\log |P|$ and $-R^{-1}\log|Q|$ exist in
$[0,\infty]$, with zero bracket assigned infinite cost.
At most one limit is zero. Choose $d>0$ so small that
$1000d<\kappa_1$ and all positive limits are larger than
$200d$. Put
\begin{equation}\label{e:normalX}
        b=e^{-dR},\qquad r_*=\frac{|X(x_*)|}{b},\qquad
                            f_0^*=e^{-S/2}.
\end{equation}
Taking $K$ sufficiently large in \eqref{e:initialtaub}, in
the new coordinates $y$ we have
\begin{equation}\label{e:tinyshort}
 \begin{gathered}
 X/b=e+O(b^{100}),\quad |e|=1,\qquad |Z|+|Y_2|\le f_0^*,\\
        |\partial^j(\lambda_i,\ell,\log\alpha,P,Q)|\le b^{100}
                                                      \quad(j\ge1).
 \end{gathered}
\end{equation}
The normalized long row costs just $b^{-1}$ times the
unscaled derivative at first order, with additional $r_*$
factors at higher orders. The bounds in the first line hold
through fixed orders. A bracket with positive limit is now
$O(b^{100})$ on the ball, and one with zero limit has
reciprocal bounded by $\subexp$. Put $r=\Div_\alpha X$,
$a=X\ell$ for the rest of this calculation. By
\eqref{e:ending-moment}, $r,a,\beta_{3A}=b\tinyerr$ and
$\beta_{Aj}=O(\subexp f_0^*)$ for transverse $A$. Subtracting
the transverse components of $[Z,Y_2]$ and projecting onto
$X$ gives $|n_3|\le\subexp(f_0^*)^2/b$.

\begin{lemma}\label{l:starttaub}
For $e^{-C'R}\le\epsilon\le e^{-M R}$ the following successive
changes are possible, with $M$ chosen for the entrance precision
before $d$ and the number of successors.
\begin{enumerate}
\item If both limits are positive, put $J_0=\epsilon b$.
Then one can achieve
\begin{equation}\label{e:taubshear}
 \begin{aligned}
 \Delta P&=J_0(-\partial_e\phi+\tinyerr),\\
     \Delta(Q,\ell,\lambda_i,X/b),\quad\Delta(PQ)/b^2
                                 &=\tinyerr J_0 .
 \end{aligned}
\end{equation}
\item Otherwise name the bracket with zero limit $P$, exchanging
the transverse axes and adjusting signs if necessary. Write
$l=\lambda_1$, $g=G_3$. Put $J_0=\epsilon$. One can achieve
\begin{equation}\label{e:taublapse}
 \begin{gathered}
  \Delta\ell=J_0\phi+\tinyerr J_0,\qquad
       \Delta\log|P|=-2J_0\phi+\tinyerr J_0,\qquad
                             |\Delta l|\le\subexp J_0,\\
  \Delta(g,G_2,X/b)=\tinyerr J_0,\qquad
  \frac{\Delta(PQ)}{b^2}=
        \frac{2l}{2l+g}(X/b)^2\Delta\ell+\tinyerr J_0 .
 \end{gathered}
\end{equation}
\end{enumerate}
In both cases $\Delta r/b=\tinyerr J_0$ and
$|\Delta(Z,Y_2)|\le\subexp J_0 f_0^*/b$.
\end{lemma}

\begin{proof}
For the first case use the shear of \articlelink{\cite[Section 25]{OI}}{Section~\ref{s:shearchange}}
with $\theta=\epsilon\phi$,
\[
 \widetilde Z=Z+wX,\quad
 \widetilde Y_2=Y_2+\theta Z+vX,\quad \widetilde X=X,\qquad
        \Delta\lambda=(n,-\mu-n,-n).
\]
This keeps $\ell,G_2$ fixed and changes $g$ by $\mu$. The
two brackets with $X$ give
\[
 \begin{aligned}
 \widetilde Q&=Q,\quad
 \Delta\beta_{31}=-Q\theta,\quad \Delta\beta_{32}=Q\theta,\\
 \widetilde P&=P-X\theta+(\beta_{32}-\beta_{31})\theta+Q\theta^2,\\
 \Delta\beta_{13}&=-Xw+\widetilde\beta_{31}w+Qv,\\
 \Delta\beta_{23}&=\theta\beta_{13}-Xv-\widetilde P w+
                                          \widetilde\beta_{32}v .
 \end{aligned}
\]
For trial $|n|\le\subexp\epsilon b$ solve the longitudinal
momentum equation
\[
 X\mu=-\mu r+2(\mu+n)a-(\mu+2n)\beta_{31}
                     +(\widetilde\lambda_1-\widetilde\lambda_2)Q\theta .
\]
Divide by $b$ and integrate from zero on the central plane
normal to $e$. By \eqref{e:tinyshort}, $\mu=\tinyerr\epsilon b$
with Lipschitz constant $|\tinyerr|$ in $n$. The two remaining
momentum equations use \eqref{e:ending-moment} for the last two
displayed bracket changes. On moving the divergence terms to
the left the coefficients of $Xw,Xv$ are
$-(\widetilde\lambda_3-\widetilde\lambda_1)/
  (\widetilde\lambda_3-\widetilde\lambda_2)$
and its reciprocal. After division by $b$ the diagonal
coefficients are $\tinyerr$, and the couplings cost at most
$\subexp(|Q|+|\widetilde P|)/b=|\tinyerr|$. The undivided
sources cost $\subexp f_0^*\epsilon$, since each involves a
transverse row or its derivative. Thus
$|w|+|v|\le\subexp f_0^*\epsilon/b$. For differences of inputs
$n$ one may replace $\epsilon$ by
$\subexp\|\Delta n\|_{C^{j+1}}/b$ at output order $j$.
These derivative bounds follow by varying the coefficients
on the same fixed flow of $X/b$.

Project $[\widetilde Z,\widetilde Y_2]$ onto $X$ after
subtracting the two components computed by momentum. This gives
$|\Delta n_3|\le\subexp\epsilon(f_0^*)^2/b$ with the same input
difference rule. The only bracket change of order $\epsilon b$
is multiplied by another small factor in the scalar curvature.
Indeed the contracted derivative terms use only the divergences,
with $r$ fixed. Thus the scalar curvature in lapse units changes
by $\tinyerr\epsilon b$, with an exponentially small Lipschitz
constant in $n$ allowing finitely many more derivatives.
Solve $2((\lambda_1+n)^2-G_2(g+\mu))=N^2\Scal_{\widetilde\gamma}$
by the positive square root with the preceding $\mu$ and
curvature. Each update gains a fixed exponential in the
residual. Since $Q=O(b^{100})$, this proves \eqref{e:taubshear}
after the inner correction.

For the second case prescribe $\Delta\ell=\psi=\epsilon\phi$,
$\Delta\lambda=(v,-v,-v)$, $\widetilde X=X$ and
$\widetilde Y_2=Y_2+\theta X$. Use \eqref{e:ending-eliminate} with
the expressions \eqref{e:ending-moment} on the right. Then
$\widetilde P=P e^{-2\psi}$ and for $\cU=PZ$,
\[
 \widetilde{\cU}=\cU+\mu Y_2+\zeta X,\qquad
 \mu=\Delta\beta_{32},\qquad
 \zeta=-X\theta+\widetilde\beta_{32}\theta-\Delta\beta_{23}.
\]
The remaining momentum equation is the $X$ component of
\begin{equation}\label{e:remaining}
 [X,\cU]-(X\log|P|+\beta_{31})\cU+\mathcal J_1 X=P Q Y_2,
 \quad
 \mathcal J_1=P\beta_{13},
\end{equation}
for the new fields, computing $\beta_{13}$ by \eqref{e:ending-moment}.
Indeed the $\cU$ coefficient is already correct. For
$|v|\le\subexp\epsilon$ the $Y_2$ coefficient and $\mu$ give
\[
 \begin{aligned}
 \mu&=\frac{2l}{2l+g}X\psi+\tinyerr\epsilon b,\\
 \widetilde P\widetilde Q
   &=P Q+X\mu+
      (\beta_{32}-X\log|\widetilde P|-\widetilde\beta_{31})\mu .
 \end{aligned}
\]
This uses constancy of $g,G_2$ and gives the last line of
\eqref{e:taublapse}. Both formulas are independent of $\theta$.

For detail put $L_1=X\log|\widetilde P|+\widetilde\beta_{31}$.
The $X$ equation after subtraction is
\[
       X\zeta-L_1\zeta-\beta_{23}\mu+
             \Delta\mathcal J_1-\widetilde P\widetilde Q\theta=0.
\]
In $\zeta$ the coefficient of $X\theta$ is
$-(\widetilde\lambda_3-\widetilde\lambda_2)/
  (\widetilde\lambda_3-\widetilde\lambda_1)$.
The divergence in $\mathcal J_1$ multiplies this coefficient
at the second derivative by its negative reciprocal, giving
$-1$. After division by $b^2$ the equation is
\[
       -(X/b)^2\theta+\tinyerr(X/b)\theta+\tinyerr\theta
                              =O(\subexp f_0^*\epsilon/b^2).
\]
Indeed the other coefficients use normalized derivatives of
the long row, positive scalar derivatives, $r/b$ or
$\widetilde P\widetilde Q/b^2$. At $\theta=0$ every term of
the difference has a short row via $\cU,\beta_{23}$ or $Y_2$.
Integrating with zero values of $\theta,X\theta$ gives
\[
       |\theta|\le\subexp f_0^*\epsilon/b^2,\qquad
               |\zeta|\le\subexp f_0^*\epsilon/b .
\]
For differences of $v$ replace $\epsilon$ by the input
difference through a fixed higher order. Thus $n_3$ and $Q$
have Lipschitz constants at most
$\subexp(f_0^*)^2/b^2$ and $\subexp b^2$, by projection and
the product formula. Changes of the remaining divergences and
repeated brackets have an exponentially small Lipschitz
constant as well. Consequently the scalar square root
iteration of \articlelink{\cite[(23.2)]{OI}}{\eqref{e:seedscalar}}, now taking the original sign
of $l$, applies. The term $\widetilde P^2/2$ is independent
of $v$, and $|l|$ has an inverse power lower bound.

All the estimates in the entrance coordinates use only
the upper cost bounds for $b^{-1},r_*^{-1}$ and the
determinant at $S$. The direct changes at order $j$ cost
at most $e^{C_jR}\epsilon$ with $C_j$ bounded as $d$ decreases.
Thus the corrections of Section~\ref{s:response} apply. Choose
$M$ large enough that \eqref{e:tinyshort} and the bracket
alternatives with their margins persist, allowing fixed factors
in the bounds. This proves the assertion for successive changes.
\end{proof}
\section{Transport through a Taub transition}\label{s:longitudinal}

The long row gives a way of measuring the product of the
two transverse brackets, even where the two transverse
velocities cross. This will remove an inverse short length
from the comparison.

\subsection{The longitudinal equations}

Keep the third direction on the simple eigenline of $k$
near $f_0$. Choose zero rotation within the transverse plane
during a passage, starting from principal axes on the left.
Use principal axes again during free flights. In the first
of these frames write
\begin{equation}\label{e:plane}
 \begin{gathered}
 k=\diag(K,d_0),\qquad
 K=\begin{pmatrix} l&L\\ L&-g-l\end{pmatrix},
 \qquad g=G_3,\quad r=\Div_\alpha X,\quad a=X\ell,\\
 C=(c_{3AB})_{A,B=1,2}
       =\begin{pmatrix} d-r/2&Q\\-P&-d-r/2\end{pmatrix}.
 \end{gathered}
\end{equation}
Here $d$ is a bracket component, distinct from the fixed
radius exponent in \eqref{e:normalX}. Put $G_2=-d_0-l$.
With only longitudinal derivatives and the displayed
components retained, \eqref{e:spatial}, \eqref{e:ending-bracket} give
\begin{equation}\label{e:ending-long}
 \begin{aligned}
 X'&=-gX,& \ell'&=d_0-g,\\
 g'&=-Xr-r^2,& r'&=-Xg-gr,\\
 P'&=2lP+2dL+XL,& Q'&=-2(g+l)Q+2dL-XL,\\
 d'&=-gd+(P+Q)L-X(l+g/2),&
 L'&=-(P+Q)d+(X+r)(P-Q)/2,\\
 l'&=-(P^2-Q^2)/2-(X+r)(d-r/2).&&
 \end{aligned}
\end{equation}
The longitudinal momentum equation is exact,
\begin{equation}\label{e:longmom}
             (2l+g)d=g a-Xg-(g/2+d_0)r+(P-Q)L .
\end{equation}
We divide by $2l+g$ only in principal axes at a section.
Two further useful equations in the same approximation, with
$A_*^2=l^2+P^2/4$, are
\begin{equation}\label{e:longamp}
 \begin{aligned}
  G_2'&=X(d-a-3r/2)+r(a+d-r)+P Q-Q^2-2d^2,\\
 2(A_*^2-gG_2)&=-2(L^2+d^2)+P Q-Q^2/2-3r^2/2-2Xr+2ar .
 \end{aligned}
\end{equation}
For example $C'=-g C+[C,K]-XK$ gives the two bracket
equations and the equations for $d,r$. In \eqref{e:spatial}
the longitudinal diagonal entry has derivative
$X(a+r)-ar+2d^2+(P-Q)^2/2+r^2/2$, giving the first line of
\eqref{e:longamp} on adding $l'$ and reversing sign. The
second is the scalar constraint, since the spatial scalar
curvature in these units is
$-(P-Q)^2/2-2d^2-3r^2/2-2Xr+2ar$.

Consider the combination
\begin{equation}\label{e:I}
       I=P Q-d^2+Xd-X^2\ell .
\end{equation}
It obeys
\begin{equation}\label{e:Iprime}
 I'+2gI=2Q XL+L X(P+Q)+2d Xl+
                          X^2(G_2+g/2)+(Xg)a .
\end{equation}
Indeed $(P Q-d^2)'+2g(PQ-d^2)=(Q-P)XL+2d X(l+g/2)$.
Differentiation of $Xd$ changes $Q-P$ into $2Q$ in front of
$XL$ and cancels $dXg$. Finally commute the two $X$ derivatives
with time in $X^2\ell$. The large $P$ now occurs only under
a spatial derivative on the right.

We specify the error in these equations. Suppose that
$|X|/b_t=\subexp^{\pm1}$ for a spatial constant $b_t$, and
the transverse rows have upper bound $F\ll b_t^{10}$.
Use the same upper bounds with factors $\subexp$ for fixed
derivatives, and $\subexp$ bounds on unscaled components of
$W$. Then the omitted terms are
\begin{equation}\label{e:rem}
                             O(\subexp F^2/b_t)
\end{equation}
also with fixed derivatives. If two fields differ by at most
$J$ in these units, with $\subexp$ factors allowed, the
differences of these errors acquire a factor $J$.

To verify this, solve for $c_{3A3}$ from transverse momentum.
After substituting $c_{3A3}+c_{BAB}=\Div_\alpha D_A$ for
$B\ne A$, the coefficient matrix in the connection terms is
$d_0 I_2-\adj K$. Its inverse is polynomially bounded by the
gap of $d_0$. The source uses a short row or its derivative.
Thus $c_{3A3},c_{BAB},A_A$ are $O(\subexp F)$.
Projection in $[Z,Y_2]$ gives $c_{123}=O(\subexp F^2/b_t)$.
The mixed angular velocity of the frame is
$O(\subexp F)$ by the mixed entries in \eqref{e:spatial}
and the same gap. Under reversal of both transverse axes,
odd terms have at least one short factor, and the remaining
even errors have two or contain $c_{123}$. In particular
the change of $X$ due to rotation contains a short row, and
the bracket change from a derivative of this mixed rotation
uses a transverse derivative. In \eqref{e:Iprime} one also
differentiates the error in $X'$. This gives \eqref{e:rem}
by the product rule, with the asserted difference bounds.

\subsection{The two short rows}

Measure time $t$ here from the entrance and keep $T$ as the
original reference depth. Define
\begin{equation}\label{e:Ft}
 b_t=b e^{-qt},\qquad
 F_t=e^{-S/4}\exp\left(-T(t)+S+\int_0^t H_2(v)\dd v\right),
\end{equation}
where $H_2$ bounds the operator norm of the model $K$, using
its free value between central parts. We can take
$H_2\le T'/2$, $\int H_2\dd t=O(R)$, with errors $\cP$
absorbed by a polynomially small increase of the upper bound.
Then $b_t/b=\subexp^{\pm1}$ and $F_t\ll b_t^{100}$.
Throughout the comparison
\begin{equation}\label{e:rowT}
 X/b_t=\chi(t)e+\tinyerr,\qquad
 r,a=\tinyerr b_t,\qquad |D_\perp|\le\subexp F_t,\qquad
 D_\perp=(Z,Y_2)^t ,
\end{equation}
where $\chi(t)=\exp(-\int_0^t(g(v,0)-q)\dd v)=1+\cP$
can depend on the solution. As usual these estimates include
fixed derivatives.

Here are details of the proof. In the transported frame
\eqref{e:ders} holds under \eqref{e:boot}. For the reference
it holds also on the original ball, so in $y$ all positive
derivatives of the scalar fields are $\tinyerr$.
The same small variation holds for the perturbed fields
by \eqref{e:boot} and \eqref{e:ending-interp}. For the change of
frame one uses the spectral projection at a gap and the
integral of the angular velocity of a smooth completion of
the third direction to set the plane rotation to zero.
The time derivative of the third axis is obtained by projecting
$k'$ and dividing by the gap. Thus the same bounds hold for
these scalar components including the actual brackets in
the rotating frames. Indeed derivative terms in changing
brackets carry a row, and time lengths are polynomial.
The two row equations are
\begin{equation}\label{e:rowsT}
 \begin{aligned}
  D_\perp'&=(-h I-K+\mathcal R_\perp)D_\perp+\xi X,\\
        X'&=-g X-\xi^tD_\perp ,
 \end{aligned}
\end{equation}
with $\mathcal R_\perp$ skew and $\xi$ the mixed angular
velocity. In a free part $|\mathcal R_\perp|\le\subexp b_t$
by \eqref{e:ending-moment} and the off-diagonal curvature, whereas
in the passage it is zero.

Temporarily take $1/2\le|X|/b_t\le2$ and $|D_\perp|\le F_t$.
Up to a fixed large depth $K'R$, \eqref{e:ending-interp} applies
with these weights, so $|\xi|\le\subexp F_t$ by the error
calculation above. The homogeneous propagation for the first
row system divided by $F_t$ has norm at most $1+\cP$ and
frame jumps are orthogonal. The source divided by $F_t$ costs
$\subexp b_t$. The initial size $f_0^*\ll F_0$ gives a strict
improvement. Integration of the second equation and the small
spatial variation of $g$ give the first formula of
\eqref{e:rowT}, hence the estimates for $r,a$.

At $K'R$ the top singular value is now comparable throughout
the ball. Thus the relative derivative part of
\articlelink{\cite[Proposition 14.1]{OI}}{Proposition~\ref{p:fast}} applies on the whole retreating
ball. The only restriction to a subball in that argument was
to secure this comparability, which persists since the top
rate is $q+\cP$. In particular
\begin{equation}\label{e:fastD}
             |\partial^j(e^T D_\perp)|\le e^{C R+o_j(R)}
\end{equation}
with $C$ independent of $j$, and likewise for the mixed
angular velocity. As $e^T F_t\ge e^{-CR}$, we may apply
\eqref{e:ending-interp} to these scaled quantities. The preceding
argument now gives \eqref{e:rowT} to the end of any prefix.

\subsection{Comparison in a moving plane}

On a passage or a free interval let $J(t)$ be a nondecreasing
difference scale with $e^{-C'R}\le J(t)\le e^{-cR}$. Suppose
$|\Delta D_\perp|\le\subexp F_t J$ at entry. On a prefix use
$\mathcal N_0$ for one plus the supremum ratio of
\[
        \Delta(K,d_0,\ell,P,Q,d,X/b_t)
\]
to $J$, and $\mathcal N_1$ for the corresponding ratio of
$\Delta D_\perp$ to $F_t J$. Write
$\mathcal N=\mathcal N_0+\mathcal N_1$. In principal axes
$d$ can be recovered from \eqref{e:longmom} and omitted in
$\mathcal N_0$. Use \eqref{e:ending-interp} on the differences before
computing the mixed terms. This gives
\[
 |\Delta\xi|\le\subexp F_t J\mathcal N,\qquad
 |\Delta\mathcal R_\perp|
       \le\subexp J(\mathcal N_0+b_t\mathcal N_1).
\]
For the latter use \eqref{e:ending-long} for $L'$ divided by the
gap in a principal frame. Contributions containing short
row differences come from \eqref{e:rem}. Integration in
\eqref{e:rowsT} now yields
\begin{equation}\label{e:N1}
               \mathcal N_1\le\subexp\mathcal N_0+
                                     |\tinyerr|\mathcal N .
\end{equation}
In \eqref{e:rem} the differences cost an extra
$J\mathcal N$. We include a rotation back to principal
axes at the exit after estimating the scalar differences.

\subsection{Location of the sections}

Use sections of phase $z=2\omega(t-\tau)=\pm\sigma R$ about
each center $\tau$, with $\sigma$ sufficiently small relative
to the exponent in $b$. We explain why these are available.
For each complete flight between real centers
\begin{equation}\label{e:lengthT}
                      p\Delta\ge c_2 R
\end{equation}
with $c_2>0$ determined before choosing the number of flights
and the prescribed point. In the original labels the third
row is at most $e^{-\kappa_1 R}$ by monotonicity, decreasing
$\kappa_1$ once if needed. Apply \articlelink{\cite[Lemma 16.1]{OI}}{Lemma~\ref{l:twoends}} there
to obtain \eqref{e:lengthT}, for example with
$c_2=\kappa_1/2$. On the part beyond bounded depth ratios
one may first restrict to a ball of radius $\subexp^{-1}$
where the top speed at a sufficiently large fixed multiple
of $R$ is comparable to its maximum. Such a ball exists by
\eqref{e:ending-interp}. The estimates for the short rows multiplied
by $e^T$ in \articlelink{\cite[Proposition 14.1]{OI}}{Proposition~\ref{p:fast}} then allow the same
relative differentiation proof of that lemma. Only the time
length is obtained from this auxiliary selection.

At entrance consider first the original order of axes, so
$P$ is incoming. If $|P|^{-1}\le\subexp$ then $p\Delta=o(R)$
on this first interval, which cannot be truncated. Indeed
integration of its principal-axis equation backwards gives
$|P(0)|\le\subexp(e^{-2pt'}+b^2)$ where $t'$ is the end
used, by \articlelink{\cite[(15.5)--(15.6)]{OI}}{\eqref{e:axes}--\eqref{e:weights}} and the bounded integrated
rate error. We use \eqref{e:taublapse} and pass directly from
this incoming tail through the first center.

Otherwise $|P(0)|\le b^{100}$ and $p\Delta\ge -\log b-o(R)$
by forward integration to the first peak of inverse power
size, or by the choice of truncation. If $|Q(0)|^{-1}\le
\subexp$ exchange the axes as in Lemma~\ref{l:starttaub}.
Treat the entrance as an outgoing tail with parameter $u+1$
and nominal left center at time zero. In this case
\eqref{e:lengthT} still holds. In the original labels the
decaying bracket is bounded below by $\subexp^{-1}$ on a
subball of radius $\subexp^{-1}$ around the chosen point,
by \eqref{e:ders}. This gives the left endpoint estimate
\eqref{e:brcost} required in the two endpoint proof.
One can restrict further for the relative derivative estimates
just described. The proof uses only this left inequality,
the integrated diagonal rates, and the actual center at the
right. We first run to $2q(u+1)t=\sigma R$, then use a full
flight. If both initial brackets are $O(b^{100})$, use
\eqref{e:taubshear} and start immediately with a free flight.

\subsection{The reference passage}

On a passage let $\Phi=\arsinh(-2l/|P|)$. At each real
section in use,
\begin{equation}\label{e:phT}
               \Phi=z+\cP,\qquad
                         |P|\asymp\omega e^{-\sigma R}.
\end{equation}
On the nominal outgoing portion starting at zero,
$\Phi(t)=\Phi(0)+2\omega t+\cP$, where
$\Phi(0)\to+\infty$, $\Phi(0)=o(R)$, so at its exit
$|P|/q_*=\subexp^{\pm1}$.

Here is a verification that also gives the estimates for
comparison. At the initial principal section $L=0$ and
$d=\tinyerr b_t$ by \eqref{e:longmom}. In the equations for
$(d,L)$ the coupling is skew, there is damping $-gd$ and
the sources are $\tinyerr b_t$ by \eqref{e:rowT} and positive
derivative bounds. Thus $d,L=\tinyerr b_t$ on the passage.
At a real center rotate briefly to principal axes. The angle
and its derivatives are $\tinyerr b_t$ by the polynomial gap.
There $|Q|\le\subexp b_t^2$. Indeed if its supremum is larger
than $b_t^2$, take a subball of radius $\subexp^{-1}$ attaining
half that supremum, where $P$ has inverse power lower bound.
The two inequalities \eqref{e:brcost} eliminate the transverse
lengths. In this use of \eqref{e:ending-interp} each transverse row
times $e^T$ has lower bound $e^{-CR}$ by \eqref{e:fastD},
the bound on $X$ and the determinant. Rotation back adds
at most $O(\subexp b_t^2)$. Integrating the $Q$ equation
in both directions yields
\begin{equation}\label{e:QT}
                        |Q|\le\subexp e^{C\sigma R} b_t^2 ,
\end{equation}
since $\int|g+l|\dd t\le C\sigma R+o(R)$ on a passage.
On the nominal tail integrate from its small entrance value.

It follows from \eqref{e:ending-long}, \eqref{e:longamp} that
\begin{equation}\label{e:ATA}
   P'-2lP,\quad l'+P^2/2,\quad A_*^2-gG_2,\quad
     G_2',\quad g'=O(\subexp e^{C\sigma R}b_t^2).
\end{equation}
While $|P|\ge e^{-2\sigma R}$ this gives $A_*'=\tinyerr$
and $\Phi'=2A_*+\tinyerr$, choosing $\sigma$ small before
the comparison. Integrate from the center with
$A_*=\omega+\cP$, $\Phi=\cP$, or from the nominal endpoint.
The lower bound improves and \eqref{e:phT} follows. Positive
derivatives of $\log|P|$ at the sections are $\tinyerr$.
For the reference use the original coordinate derivative
bounds and $r_*$ in \eqref{e:normalX}, choosing $\sigma$
small, or interpolate on the normalized $P/q_*$ after the
first derivative estimate.

\subsection{Transferring the product}

For a full passage assume at the incoming section in
principal axes, with $J$ constant,
\begin{equation}\label{e:tin}
 \begin{gathered}
 PQ/b_t^2=\tinyerr,\qquad
    \Delta(PQ)/b_t^2=\tinyerr J,\qquad
    \Delta\log|P|=J(\phi+\tinyerr),\\
       \Delta(\lambda_i,\ell,X/b_t)=\tinyerr J,\qquad
                  |\Delta D_\perp|\le\subexp F_t J .
 \end{gathered}
\end{equation}
The two $P$ have the same sign. For a start with
\eqref{e:taublapse} use that formula instead. In both cases
$\Delta r/b_t=\tinyerr J$ and
$|\Delta Q|\le\subexp e^{2\sigma R}b_t^2 J$ initially.
For the new solution, \eqref{e:boot} and the third-axis gap
still give exponentially small spatial variation in the
transported plane. The skew system gives
$d,L=\tinyerr b_t$, and \eqref{e:QT} now follows by forward
integration from the initial product bound. Thus
\eqref{e:ATA} and the phase improvement hold on each prefix
before estimating differences, using the initial phases
on the same branch.

Use $\mathcal N$ on such a prefix. Initially we have only
$|\Delta r|\le\subexp b_t J\mathcal N$ during the passage.
The equation for $g'$ improves the bound for $\Delta g$,
then \eqref{e:rowsT} and the divergence improve those for
$\Delta X,\Delta r$. This gives
\[
           \Delta(g,X/b_t,r/b_t)=\tinyerr J\mathcal N .
\]
In the difference system for $(d,L)$ retain the new skew
coupling and damping. Changes of coefficients multiply the
old $\tinyerr b_t$ and all other sources are bounded by
$\subexp b_t J\mathcal N$. The initial difference of $d$
has this bound by \eqref{e:longmom}. Integrating, and then
using the $Q$ equation, gives
\[
 |\Delta(d,L)|\le\subexp b_t J\mathcal N,\qquad
 |\Delta Q|\le\subexp e^{C\sigma R}b_t^2 J\mathcal N .
\]
By \eqref{e:longamp} the errors in \eqref{e:ATA} have
differences bounded by its right hand side times
$J\mathcal N$. The smallness of $\sigma$ absorbs any fixed
number of divisions by $|P|$ in differentiating the phase.
At the start $\Delta(g,G_2,A_*)=\tinyerr J$, using the
scalar constraint also for \eqref{e:taublapse}. Hence, with
$v$ the start time,
\[
 \Delta(g,G_2,A_*)=\tinyerr J\mathcal N,\qquad
 \Delta\Phi(t)=\Delta\Phi(v)+\tinyerr J\mathcal N .
\]
Use \eqref{e:ending-cosh}, whose error difference again costs
$\tinyerr J\mathcal N$, and recover
$l=-A_*\tanh\Phi$, $|P|=2A_*\sech\Phi$. Thus
$\mathcal N_0\le\subexp+|\tinyerr|\mathcal N$ and
\eqref{e:N1} gives $\mathcal N\le\subexp$. The estimates
extend to derivatives by \eqref{e:ending-interp}, normalizing $P$
before taking its logarithm. In particular the outgoing
profile of $\Delta\ell/J$ is
\[
 \phi_s=
 \begin{cases}
  \phi &\text{for \eqref{e:tin}},\\
  \phi/\tanh\Phi(v)&\text{for \eqref{e:taublapse}}
 \end{cases}
\]
up to $\tinyerr$, with the initial phase evaluated at one
point in the second case. Indeed the two initial phase
differences are $J\phi+\tinyerr J$ and
$2J\phi/\tanh\Phi(v)+\tinyerr J$ respectively.

We now use the cancellation in \eqref{e:Iprime}. Its right
hand side is $\tinyerr b_t^2$ with difference
$\tinyerr J b_t^2$. For example $\Delta L$ multiplies a
small derivative of $P+Q$, and $\Delta(Xl)$ multiplies
$\tinyerr b_t$. The differences involving $G_2,g$ have the
improved bound above. Since initially $I/b_t^2=\tinyerr$,
integration gives this bound throughout and
\begin{equation}\label{e:carryI}
 \frac{\Delta I(t)}{b_t^2}=
  e^{-2\int_v^t(g-q)\dd s}\frac{\Delta I(v)}{b_v^2}+\tinyerr J .
\end{equation}
Return to principal axes at the exit. For rotation by angle
$\vartheta$ taking the first row to $cD_1+sD_2$, $c=\cos\vartheta$,
$s=\sin\vartheta$, the changed components are
\[
 Q^*=c^2 Q+s^2P-2csd+X\vartheta,\qquad
 d^*=(c^2-s^2)d+cs(Q-P).
\]
The angle is $\tinyerr b_t$ with difference
$O(\subexp b_t J)$ by $L$ and the gap. Since at exit
$P,Q,\Delta P/J,\Delta Q/J$ are $\tinyerr$, this changes
$\Delta I/b_t^2$ by $\tinyerr J$ at most. It preserves the
short row difference bound. At either principal endpoint
\eqref{e:longmom} gives
\[
 \frac{\Delta I}{b_t^2}=\frac{\Delta(PQ)}{b_t^2}
        -\frac{2l}{2l+g}(X/b_t)^2\Delta\ell+\tinyerr J .
\]
For a start at \eqref{e:taublapse} this uses the small positive
derivatives of the original fields, although $\Delta l$ itself
need only be $O(\subexp J)$. Thus the incoming difference in
\eqref{e:carryI} is $\tinyerr J$ in either case. At the
outgoing section we have proved
\begin{equation}\label{e:tout}
 \begin{gathered}
 \Delta\ell=J(\phi_s+\tinyerr),\qquad
 \Delta(\lambda_i,X/b_t)=\tinyerr J,\qquad
                   |\Delta\log |P||\le\subexp J,\\
 \frac{P Q}{b_t^2}=\tinyerr,\qquad
 \frac{\Delta(P Q)}{b_t^2}
   =J\left(\frac{2l}{2l+g}(X/b_t)^2\phi_s+\tinyerr\right).
 \end{gathered}
\end{equation}
The coefficient in the free limit here is $2u/(2u-1)$.
In particular the same second derivative as in
\eqref{e:second} is transmitted without division by a
transverse row length.
\section{The remaining flights of the era}\label{s:taubflight}

Retain the order of the left center $\tau$. For the nominal
one take $\tau=0$. Put
\begin{equation}\label{e:flightT}
 \begin{gathered}
 p=\omega-q,\qquad s=\tau+\sigma R/(2\omega),\qquad
 w(t)=b_\tau^2 e^{2p(t-\tau)},\qquad f_t=1+w(t),\\
     F_i=w(\tau+\Delta_*),\qquad
             b_t^2/w(t)=e^{-2\omega(t-\tau)} .
 \end{gathered}
\end{equation}
Here $\Delta_*$ is the full length or the truncation length
$D_0R/p$. We use $F_i$ for the gain of a flight, distinguished
from the continuous short row bound $F_t$ in \eqref{e:Ft}.
At the last time $t_-$ in the flight, $w(t_-)=F_i q_*$
if ending at the next incoming section, and $w(t_-)=F_i$
at a truncation. We have $w(s)=\tinyerr$ and
$F_i\ge e^{c_2R}$ by \eqref{e:lengthT}, taking the exponent
of $b$ sufficiently small. At $s$, \eqref{e:tout} gives
\begin{equation}\label{e:tseed}
          Q/w=\tinyerr,\qquad
          \frac{\Delta Q}{J w}=C_s\partial_e^2\phi_s+\tinyerr .
\end{equation}
The coefficient at one point is
$C_s=2l\chi(s)^2 e^{-\sigma R}/((2l+g)P)$, of modulus and
reciprocal at most $\subexp$ also at the nominal section.

\subsection{Amplification and the next product}

Assume $J f_t$ stays exponentially small. Use this varying
scale in the comparison norms of Section~\ref{s:longitudinal}.
The two brackets $P,Q$ are $\tinyerr$ on the free interval.
For the reference use backward integration of the growing
one from a later point, leaving half the remaining phase
distance or $R/p$ at a truncation. For the new solution
use \eqref{e:boot}. Again this preliminary use of smallness
will be needed only for absorption or in terms multiplying
the input.

In principal axes one has
\begin{equation}\label{e:freeT}
 \begin{gathered}
     P'=2\lambda_1 P+F_P,\qquad Q'=2\lambda_2 Q+F_Q,
                \qquad \lambda_i=\lambda_i^0+\cP,\\
   |F_P|+|F_Q|\le|\tinyerr| b_t^2,\qquad
   |\Delta F_P|+|\Delta F_Q|\le\subexp b_t^2 J f_t\mathcal N.
 \end{gathered}
\end{equation}
For the extra small factor in the first forcing bound, note
$d=\tinyerr b_t$ by \eqref{e:longmom} and $L=0$. The angle
rate enforcing $L=0$ is the $L'$ of \eqref{e:ending-long} divided,
up to sign and the error \eqref{e:rem}, by the signed gap.
Thus it is $\tinyerr b_t$ by \eqref{e:rowT} and small spatial
variation. It enters the bracket equations multiplied by $d$
or under an $X$ derivative. For the differences the extra
small factor is lost. Also $\Delta G_i'=\tinyerr J f_t
\mathcal N$ by \eqref{e:ending-long} and \eqref{e:longamp}, as all
terms without row factors are at least quadratic in small
brackets.

Integrating first for $Q/w$ gives $Q f_t/w=\tinyerr$, since
$b_t^2/w=\tinyerr$ and $Q$ itself is small. Keeping the new
growth coefficient in the difference and using
$b_t^2 f_t/w=\tinyerr$, we get
\begin{equation}\label{e:tread}
 \frac{\Delta Q(t)}{Jw(t)}=
 e^{2\int_s^t(\widetilde\lambda_2-p)\dd v}
            \frac{\Delta Q(s)}{Jw(s)}+\tinyerr\mathcal N .
\end{equation}
Integrate the velocity and decaying equations and then
\eqref{e:rowsT}. The result is
\[
 \Delta(\lambda_i,P,X/b_t),\qquad
        \Delta\ell(t)-\Delta\ell(s)=\tinyerr J f_t\mathcal N .
\]
Here $\Delta P(s)=\tinyerr J$ uses the logarithmic estimate in
\eqref{e:tout}. Thus $\mathcal N_0\le\subexp+
|\tinyerr|\mathcal N$, and \eqref{e:N1} closes the bound.
The exponential in \eqref{e:tread} is $1+\cP$ with variation
$\tinyerr$.

One more estimate is needed to repeat the calculation.
There is an exact product equation
\[
      (\partial_t+2(g-q))\frac{P Q}{b_t^2}
                         =\frac{P F_Q+Q F_P}{b_t^2}.
\]
The right hand side is $\tinyerr$ and its difference is
$\tinyerr J f_t$, using both bounds in \eqref{e:freeT}.
Hence $PQ/b_t^2=\tinyerr$ and
\[
                 \Delta(PQ)/b_t^2=O(\subexp J)+\tinyerr J f_t .
\]
At the next incoming section this is $\tinyerr J_{\rm next}$
with $J_{\rm next}=J F_i$. Exchange the transverse axes,
adjusting signs. The product is unchanged. If
$J_{\rm next}$ is exponentially small, divide
\eqref{e:tread} by the incoming bracket and take a logarithm.
By \eqref{e:phT} and \eqref{e:tseed} we recover
\eqref{e:tin} with profile $C_*\partial_e^2\phi_s$, where
$|C_*|+|C_*|^{-1}\le\subexp$. If this is the last flight,
use the absolute change in \eqref{e:tread}.

For the shear start \eqref{e:taubshear} retain the original
axes, so $P$ grows and $Q$ decays on the first interval.
Use $J(t)=\epsilon b e^{2pt}$, with $p$ now the incoming
positive velocity. Divide $\Delta P$ by $J(t)$ directly in
\eqref{e:freeT}. The forcing costs $\subexp b_t^2\mathcal N$
and the rate difference multiplies the old $P=\tinyerr$.
The same argument yields \eqref{e:tread} for this quotient
with initial value $-\partial_e\phi+\tinyerr$. The velocity,
log lapse, decaying bracket and normalized long row differences
are $\tinyerr J(t)$, and so is $\Delta(PQ)/b_t^2$. The gain
on this first interval is $b e^{2p\Delta_*}\ge
b^{-1}e^{-o(R)}$ by the entrance length estimate.
For a direct start through the first peak use gain one
before its outgoing section.

\subsection{The terminal signal}

Choose the fixed number $l$ of full flights after the first
target so that $lc_2>M+3$, using the entrance cost $M$ of
Lemma~\ref{l:starttaub}. Truncate if required as in
Section~\ref{s:entrance}, with $D_0$ large enough for the
truncated gain alone to exceed $e^{(M+3)R}$. With the first
factor included take
\[
 \epsilon_*=
 \begin{cases}
        (\prod_i F_i)^{-1}&\text{ending before a center},\\
        q_*(\prod_i F_i)^{-1}&\text{ending on a truncation}.
 \end{cases}
\]
Every gain is at most $e^{CR}$ along the subsequence. This
choice gives the required exponential upper and lower bounds
on $\epsilon_*$. For $\epsilon=\epsilon_*\delta$ the size at
any passage still to be crossed is exponentially small.
On the final flight the size at $t_-$ is at most
$\subexp q_*\delta$. The bounds for the scalar differences,
together with the mixed and angular bounds of
Section~\ref{s:longitudinal}, improve \eqref{e:boot}.
In detail every off-diagonal term, lapse gradient, accumulated
angle and change of frame at a section has absolute bound
$\subexp b_t$, using \eqref{e:ders}, the gaps and the skew
system for $d,L$. This bound does not require a fixed value
of the small exponent in \eqref{e:boot}. The diagonal
differences are bounded by $\subexp$ times the current input
scale. Taking $\epsilon_0$ small now closes the continuation.

After each change \eqref{e:rowT} holds, the intermediate
bracket signs and sizes and the small product in
\eqref{e:tout} persist, and the free forcing has the first
bound of \eqref{e:freeT}. On the last flight $Q/w=\tinyerr$
persists by \eqref{e:tread}. No inverse of the final growing
bracket is required. Thus the estimates apply with the
difference scale of each new change. We have
\eqref{e:response} with every derivative along $e$, two per
ordinary flight and zero, two or one in the initial step.
The reference final bracket has size $O(\subexp q_*)$ by
\eqref{e:phT} or $O(q_*^4)$ by backward integration from the
extended prefix. The decaying bracket is bounded by the small
product and \eqref{e:phT} at a real section, or by forward
decay and \eqref{e:freeT} on a truncation.

Finally $e^T F_t\le e^{CR}$ and $b_t^{-1}\le e^{CR}$.
The short rows and their differences therefore have bounds
$e^{-T_f+CR}$ and $e^{-T_f+CR}q_*\delta$ through fixed
derivatives, with $C$ independent of the order. The repeated
brackets follow the corresponding rows by \eqref{e:ending-moment}.
The projection formula for $c_{123}$ gives bounds
$e^{-2T_f+CR}$ and $e^{-2T_f+CR}q_*\delta$, since normalized
long row derivatives cost only $\subexp$. Take $K_1$ in
\eqref{e:target} larger than these constants with a fixed
margin. In $F=L^{-1}D$ the first two rows gain the factor
$(\eta\vartheta)^{-1}$, the third only $\eta^{-1}$.
The two transverse output brackets with distinct indices
cost $\eta^{-1}$ and the last costs $(\eta\vartheta^2)^{-1}$.
Together with the scalar estimates this gives
\eqref{e:jetsdiff} and the required bounds on \eqref{e:jets}.
Indeed $\det F=e^{-2H}/(\alpha\eta^3\vartheta^2)\ge e^{-CR}$.
This completes the proof of Proposition~\ref{p:signal}.
\section{Canceling the signal on a ball}\label{s:tuning}

We now use the freedom in the profile, keeping the full
nonlinear constraints at each step. The first cancellation
of $c_{231}$ by itself would leave an error of an uncontrolled
sign which could excite another transition.

\begin{proposition}\label{p:tune}
With the choices of Proposition~\ref{p:signal}, fix any $A>0$
and finite order $j$. A single change on the entrance ball
can be made so that the following holds at $t_f$.
For every center in $|y|\le1$ take the flow coordinates of
$F=L^{-1}D$ there. On the ball of radius
\begin{equation}\label{e:ending-rho}
                        \rho=e^{-\sigma R/8}
\end{equation}
in these coordinates the data can be replaced by those of a
single Kasner end with accuracy \eqref{e:matched}.
One can use any fixed multiple of $\rho$. The replacement
can be chosen separately at each center.
\end{proposition}

\begin{proof}
Use Theorem~\ref{t:ending-match} with $a=\sigma/2$, $a'=\sigma/8$,
obtaining $d,A',j'$. Keep the same axes convention in the
successive changes. Since $q_*=\eta^2$, the initial value
of $\cU_d$ has bound $\subexp q_*$. By \eqref{e:ending-U} and
\eqref{e:jetsdiff} the change of the higher terms in $\cU_d$
is at most
\[
              \subexp\eta^3 q_*\delta/\eta .
\]
Thus for a change with input $\phi$ and size
$\epsilon_*\delta$,
\begin{equation}\label{e:ending-tune}
              \Delta\cU_d=q_*\delta(c_0\cL\phi+\tinyerr)
\end{equation}
in the original $y$ variables, through every fixed order.
Here one exponent $2c>0$ works in $\tinyerr$ for all the
changes required. We use differences throughout, so the
constraint corrections need no smooth dependence on data.

For a unit vector $e$ set
\[
  I_e f(y)=\int_0^{e\cdot y} f\big(y-(e\cdot y)e+se\big)\,\dd s .
\]
This gives a right inverse to $\partial_e$ on centered balls
with bounded cost in each fixed order. In particular the
cost for a product of derivatives is independent of the
angles between the directions. For
$\cL=\partial_{e_1}\cdots\partial_{e_n}$ take
\[
           \phi=-I_{e_n}\cdots I_{e_1}
                     \left(\frac{\cU_d}{c_0 q_*\delta}\right).
\]
Starting with $\delta=1$, this gives $\subexp$ bounds and by
\eqref{e:ending-tune} permits replacing $\delta$ by
$\delta e^{-cR}$ in the next step. After at most
$\lceil(A'+2)/c\rceil$ steps we have
\[
                    \|\cU_d\|_{C^{j'}_y}\le e^{-(A'+1)R}
\]
on a ball of radius strictly greater than one. Use a fixed
small margin per step for cutting off the input and for
domain of dependence, with total margin less than one.

At $y_0$ in the unit ball let
\begin{equation}\label{e:flow}
              \Phi(x)=\operatorname{Fl}_{x_i F_i}^1(y_0).
\end{equation}
The fields are $\tinyerr$ with fixed derivatives and their
structure coefficients in \eqref{e:jets} are bounded by
$\subexp$. In particular $\Phi-y_0$ and its fixed derivatives
are $\tinyerr$. Take a ball of radius at least $\subexp^{-1}$
so that its radius times the coefficient bound is below
$10^{-3}$. The variation along the flow in $x_j$ expressed
as $a^l F_l$ satisfies
\[
              \dot a^l=\delta_j^l-x_i a^k C_{ik}^l,\qquad a(0)=0 .
\]
Thus the differential in $F$ components is within $1/10$
of $I$, with fixed derivatives bounded by $\subexp$.
For injectivity, the speed along the flow differs from its
initial vector by $o(1)$ times the initial length by the
Lipschitz bound. Only zero maps to $y_0$. For two putative
preimages in the inner tenth, lift the image of the segment
from one to zero starting at the other. Length comparison
in $F$ components keeps the lift in the ball, so it too ends
at zero. Uniqueness of the reversed lift proves injectivity
as in \articlelink{\cite[Lemma 22.1]{OI}}{Lemma~\ref{l:patches}}.

The pulled back $F$ and its inverse now have $\subexp$
bounds, $F(0)=I$, and $\log\alpha$ has the required derivative
bounds by \eqref{e:frame}. Each inverse coordinate conversion
of order $i$ costs at most $e^{C_iR}$ by \eqref{e:jetsdiff}.
Invariance of $\cU_d$ gives \eqref{e:smallU} by the forward
map alone. Theorem~\ref{t:ending-match} proves the proposition.
\end{proof}
\section{Returning through a long Taub era}\label{s:return}

The last section may have depth much greater than $R$.
A direct backward energy estimate from there would cost
$e^{C T_f}$, beyond the accuracy of Proposition~\ref{p:tune}.
The difficulty comes from the longitudinal velocity, whose
absolute integral can be of order $T_f$. In a frame adapted
to one spatial coordinate we find a triangular system in which
this large coefficient drops out. The error contains two
powers of the lapse. We will need only a finite number of
solutions of this system.

\begin{proposition}\label{p:return}
Suppose $T_f/R\to\infty$. Use the adjusted solution of
Proposition~\ref{p:tune} as background in any chart
\eqref{e:flow}, keeping the coordinates $x$ fixed along the
verticals. For any given order $m$ take a sufficiently large
fixed $K$ and let $T(t_b)=KR$. Consider vacuum data at $t_f$
satisfying \eqref{e:matched} with exponent $A$ and sufficiently
many derivatives on $|x|\le\rho$. Use the background $\alpha$.

For all sufficiently large fixed $A$ the solution reaches
$t_b$ on $|x|\le\rho/2$. There the differences of
$(\gamma,K_{\rm II},D,W,H)$ through order $m$ are at most
$e^{-(A-C_m)R}$. The estimate for $(D,W,H)$ holds on the
whole interval in aligned Fermi frames. The total light
travel in $x$ is at most $\subexp\eta$. The loss $C_m$ can
depend on $K$ and the required number of derivatives is
independent of $A$.
\end{proposition}

\subsection{A frame adapted to the last section}

Write 0 for the slow axis, formerly the third, and use
$A,B$ also as transverse indices. Write $\varphi=x^0$. In
a moving orthonormal frame set
\begin{equation}\label{e:adapt}
 \begin{gathered}
     D_0=X,\qquad D_A=N V_A,\qquad
                     X\varphi>0,\qquad V_A\varphi=0,\\
 k=\begin{pmatrix}d&N v^t\\ N v&K_\perp\end{pmatrix},\qquad
 K_\perp=U-gI/2,\qquad \tr U=0 .
 \end{gathered}
\end{equation}
Take the angular velocity $\cO$ in $D'=(-G+\cO)D$ to have
$\cO_{A0}=Nv_A$, $\cO_{AB}=0$. This preserves
$V_A\varphi=0$. Put
\[
 a=X\ell,\qquad
 C_{AB}=[X,V_A]^B_{X,V}=c_{0AB},\qquad
 C=P+\omega J-rI/2,\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}
\]
with $P$ symmetric trace free. By \eqref{e:frame},
\begin{equation}\label{e:adaptc}
 \begin{aligned}
      c_{AB0}&=0,& c_{ABC}&=N[V_A,V_B]^C_{X,V},\\
      c_{0A0}&=N(V_A\ell-V_A\log(X\varphi)),&
      A_A&=N V_A\ell .
 \end{aligned}
\end{equation}

For any finite list of derivative orders one can take $K$
large so that throughout the interval and the ball the
background satisfies
\begin{equation}\label{e:adaptbounds}
 \begin{gathered}
 X\varphi\ge c\eta,\qquad
 |\partial^i X|\le\subexp\eta,\qquad
 |\partial^i(V,v,(X,V)^{-1})|\le e^{C_i R},\\
 |g,r,U,P,\omega,d,a|\le C T',\qquad
       \int_{t_b}^{t_f}\sup_x|g,r,U,P,\omega|\,\dd t\le C R,\\
       |\partial^i(g,r,U,P,\omega,d,a,\ell)|\le|\tinyerr|
                                                \quad(i\ge1).
 \end{gathered}
\end{equation}
Here $\partial$ is in $x$ and the first line includes order
zero. The constants in these bounds can be taken before $K$.
We explain in particular the estimate for the long row.

Take the least unit eigenvector $f$ of $G$ close to $f_0$ in
the Fermi frame, signed according to the last chart. By
\articlelink{\cite[(14.2)]{OI}}{\eqref{e:fast}}, $f'$ and the two transverse rows have
bounds $e^{-T+C R+o_i(R)}$ through fixed derivatives in $y$.
Indeed the changed solution satisfies \eqref{e:ending-taub} with
the same margins. In $x$ components the bounds become
$e^{-T+C_i R}$. For scalar functions of $y$ with $\subexp$
derivative bounds each positive derivative of the pullback
is $\tinyerr$, by \eqref{e:flow}. Write $X_f=f^t D$. Then
\[
          X_f'=-(f^t G f)X_f+(f')^tD,\qquad
               |\partial^i((f')^tD)|\le e^{-2T+C_iR}
\]
by expanding $f'$ in the transverse frame first. The scalar
rate is $q+\cP$ with integral $o(R)$ by \eqref{e:ending-taub}, and
its positive derivatives are $\tinyerr$ by the spectral
gap. At $t_f$, $X_f/\eta$ is a row of the flow frame, with
$\subexp$ derivative bounds and $X_f\varphi/\eta=1+o(1)$.
Backward integration gives the first two estimates of
\eqref{e:adaptbounds} for $X_f$.

The replacement of $f$ by $D\varphi/|D\varphi|$ costs
$e^{-T+C_iR}$ through fixed orders. Its effect on $X_f$
costs only $e^{-2T+C_iR}$ by orthogonality. Rotate the last
principal frame accordingly by a small rotation and use
the prescribed angular velocity backwards. The mixed entry
of $k$ and this angular velocity are bounded by
$e^{-T+C_iR}$ with derivatives. The rotation from Fermi
components has positive derivatives $\tinyerr$ at $t_f$
by \eqref{e:flow} and the gap, hence throughout. The brackets
in this frame thus have the remaining bounds by
\eqref{e:ders}, \eqref{e:ending-taub} and the bracket rule for
a rotating frame. Here $H=T+O(1)$, the inverse of $T'$
and the length of the interval are polynomially bounded,
and $\det(X,V)=1/\alpha$ with $|\log\alpha|\le CR$ in
the chart. This proves \eqref{e:adaptbounds}.

Apply the same rotation prescription to the given data at
$t_f$. In all variables of \eqref{e:adaptbounds}, including
$\ell$ itself, the initial difference for backward integration
is bounded by $e^{-(A-C_i)R}$. Indeed the short row differences
carry $\eta\vartheta$ by \eqref{e:matched}. The tilt and
the mixed entry of $k$ change by at most
$\subexp\vartheta e^{-AR}$, so division by $N$ costs at
most $e^{K_1 R+O(1)}$ after removing $\vartheta$. For the
brackets use \eqref{e:adaptc} and the inverse of $(X,V)$.

\subsection{The longitudinal equations}

Use the spatial equations $k'=\cF(D)+[\cO,k]$ without the
constraints. Exactly,
\begin{equation}\label{e:backward}
 \begin{aligned}
   X'&=-gX-2N^2 v_A V_A,&\ell'&=d-g,\\
   V'&=-K_\perp V,& v'&=(gI-K_\perp)v+\mathcal J,\\
   \mathcal J_A&=N^{-1}\cF(D)_{A0}.
 \end{aligned}
\end{equation}
Here $\mathcal J$ can be written using $X,V,\ell$ and their
spatial derivatives through order two without any negative
powers of $N$. Each mixed term contains a transverse
differentiation or one of the small quantities in
\eqref{e:adaptc}. Use $\partial N=N\partial\ell$.

Write $\equiv$ for equality modulo $N^2$ times a differential
expression through order two, with bounds and local Lipschitz
constants in spatial $C^i$ at most $e^{C_iR}$ under
\eqref{e:adaptbounds}, allowing two additional input derivatives.
Then
\begin{equation}\label{e:longreturn}
 \begin{aligned}
  g'&\equiv-Xr-r^2,& r'&\equiv-Xg-gr,\\
  U'&\equiv-XP-rP+2\omega JP,& P'&\equiv-XU-gP+2\omega JU,\\
  \omega'&\equiv-g\omega+\tfrac12\tr(J^t[P,U]),\\
  d'&\equiv Xa+Xr-ar+|P|^2+r^2/2,& a'&\equiv Xd-Xg-ga .
 \end{aligned}
\end{equation}
Indeed in the unmixed curvature equations the terms involving
a short row or the small quantities in \eqref{e:adaptc}
contain two such factors by parity under negating both
transverse axes. In the remaining terms the connection is
given by
\[
      (\Gamma_{0AB})=\omega J,\qquad
                 (\Gamma_{A0B})=-P+rI/2
\]
and skew symmetry in the last indices. Substitution in
\eqref{e:spatial} gives the equations for $g,U,d$. Direct
differentiation of $[X,V_A]$ gives
$C'\equiv-g C+[C,K_\perp]-XK_\perp$. Differentiate $X\ell$
for the last equation. These calculations define the errors
in \eqref{e:longreturn} exactly by subtraction, using
\eqref{e:backward} for $X',V',\ell'$ in the geometric
definitions of $C,a$. The denominators in these errors use
only the frame $(X,V)$ and its inverse.

\subsection{Successive solutions from the last section}

For now regard $C,a$ as independent variables. Put the term
$-2N^2v_A V_A$ in $X'$ and all the errors of
\eqref{e:longreturn} in a source $F_0$. For a prescribed
source we can solve in this order.
\begin{enumerate}
\item The fields $g\pm r,U\pm P,\omega,X$ have speeds
$0,\pm X$ and quadratic reactions in these fields alone.
Their suprema have time integrals $O(R)$.
\item Now $d\pm a$ solve linear equations along $\pm X$.
Their coefficients use only the preceding fields, and the
forcing uses one more derivative. Integrate $\ell'$ next.
\item Integrate the two linear equations for $V$ and then
$v$. Compute $\mathcal J$ from the actual $X,V,\ell$, using
up to two additional derivatives.
\end{enumerate}

Use balls receding backwards at speed $\sqrt{\rho\eta}$,
with total loss less than $\rho/10$. For sufficiently close
data and sources these solutions exist back to $t_b$.
More precisely, writing the entire list of variables as $Z$
and taking spatial norms, we have on each suffix
\begin{equation}\label{e:backcost}
 \sup_{[t,t_f]}\|\Delta Z\|_i
  \le e^{C_iR}\left(\|\Delta Z(t_f)\|_{i+4}
             +\sup_{[t,t_f]}\|\Delta F_0\|_{i+4}\right).
\end{equation}
In the first group integrate differences along the
characteristics of one solution. The change in speed
multiplies a first derivative of the other, of size
$\tinyerr$. At each order the top order coefficients are
bounded by a constant times the first group and
$C_i|\tinyerr|$. Lower orders cost at most polynomial factors
before integration. The same argument works for the second
group. In particular $d$ never occurs in a large coefficient
multiplying a difference. In the last two equations the
algebraic operations can cost $e^{C_iR}$, but the homogeneous
coefficients again use only the first group. This proves
\eqref{e:backcost}. For comparison with the background take
the speed difference against the background derivatives
also at the highest order. The bounds thus continue by
the characteristic existence theorem, starting with a small
$C^1$ margin and using \eqref{e:backcost} to preserve it.
For comparisons of two new solutions one reserves an extra
order for the background estimates. All constants here can
still be chosen before $K$.

Start with the background $Z_0$. At step $l\ge1$ evaluate
$F_0$ geometrically on $Z_{l-1}$, and solve with the new final
values to obtain $Z_l$. Then
\begin{equation}\label{e:successive}
 \sup_{[t,t_f]}\|Z_l-Z_{l-1}\|_i
     \le e^{-A R+C_{i,l}R-2(l-1)T(t)} .
\end{equation}
For the first difference use the final estimate. At every
later step \eqref{e:backcost} gains $N^2\le C e^{-2T(t)}$ on
the whole suffix with a fixed cost in derivatives. This
proves \eqref{e:successive} for any fixed number of steps,
taking $K,A$ sufficiently large, and gives an equation error
bounded by
\begin{equation}\label{e:residual}
                       e^{-A R+C_{i,l}R-2lT(t)} .
\end{equation}

To restore the geometry, $a-X\ell$ and
$C_{AB}-[X,V_A]^B_{X,V}$ have zero final values. Their
equations are multiplication by $-g$ and, for the second,
also commutation with $K_\perp$, up to \eqref{e:residual}
with one more derivative of the error of $X'$. Thus these
differences have bound \eqref{e:residual} after increasing
$C_{i,l}$. Now keep $v,V,\ell,d,K_\perp$ and solve the
equation of $X$ exactly, changing it by at most
\eqref{e:residual}. This restores the exact transport of
$D$ with angular velocity $\cO$ and the given density.
The error $S=k'-[\cO,k]-\cF(D)$ satisfies
\eqref{e:residual}, since the bracket formulas
\eqref{e:adaptc} do not cost $e^T$. Rotate back to Fermi
frames, aligning at the last section. Only the integral of
$\cO$ is needed, so these estimates persist.

\subsection{Two backward energies}

For the approximate solution write $Y_i=2D_i^a M_a$. In a
Fermi frame \eqref{e:ending-prop} gives
\begin{equation}\label{e:retconstraints}
 \begin{aligned}
  \mathfrak h'&=-D_iY_i-b_iY_i+2\tr(G(S)k),\\
  Y_i'&=-G_{ij}Y_j-D_i\mathfrak h+2D_i^a M_a(D,S).
 \end{aligned}
\end{equation}
Both final values vanish. By \eqref{e:div} the last source
costs one derivative of $S$. We have $|W|\le C T'$ and positive
derivatives $\tinyerr$, and $D$ with fixed derivatives is
bounded by $\subexp\eta$. The spatial Sobolev norm
$\mathcal N_i$ of the two constraints on the receding balls
therefore satisfies
\begin{equation}\label{e:retenergy}
      -\mathcal N_i'\le(C_i T'+|\tinyerr|)\mathcal N_i+
                                 e^{-AR+C_{i,l}R-2lT}.
\end{equation}
Indeed the principal part is symmetric and the boundary speed
absorbs the flux. The coefficient of $T'$ is independent of
$l,K,A$, coming from undifferentiated coefficients. For
$2l>C_i+1$ the backward integral retains \eqref{e:residual}
since $T(s)\ge T(t)$ for $s\ge t$. Embedding on the ball
costs powers of $\rho^{-1}$, absorbed in $C_{i,l}$.

For the second energy recall the symmetric vacuum evolution
\articlelink{\cite[(2.7)]{OI}}{\eqref{e:regularity-sym}}. With $s=A+b$ the principal terms are
\begin{equation}\label{e:ending-sym}
 \begin{aligned}
 k'_{ij}&=-D_m c_{m(ij)}+D_{(i}s_{j)}+\cQ_{ij}(W),\\
 c'_{ijm}&=-D_i k_{jm}+D_j k_{im}+\cQ_{ijm}(W),\\
 s'_j&=D_i k_{ij}+\cQ_j(W),
 \end{aligned}
\end{equation}
with fixed quadratic forms. This follows from
\eqref{e:spatial} and \eqref{e:ending-bracket}, using the momentum
constraint twice in the last equation. Thus our approximate
solution satisfies \eqref{e:ending-sym} up to \eqref{e:residual}.
The symmetrizer is $|k|^2+|c|^2/2+|s|^2$ and the speeds are
bounded by light speed, by squaring the symbol from $k$ to
$(c,s)$.

Solve the vacuum Cauchy problem with the same final data
\cite{Cauchy}. Estimate the difference in $(W,D/\sqrt\eta)$
in spatial Sobolev order $i\ge5$, using the principal part
of the true solution. The speed difference multiplies a first
derivative of the approximation. In the transport equation
for the scaled speed the difference of velocities multiplies
a field of size $\subexp\sqrt\eta$. Thus \eqref{e:retenergy}
holds again for the difference norm, with a possibly larger
$C_i$. For nonlinear terms bootstrap this norm below
$e^{-AR/2}$. The inverse powers of $\rho$ in products and
embedding are then absorbed for $A$ sufficiently large. With
$2l>C_i+1$ the bound \eqref{e:residual} improves the bootstrap,
keeps the speed at most $\subexp\eta$ and gives continuation
to $t_b$. Integrate $\ell'=\tr k$ as well.

Choose the energy and embedding orders for $m$ first, then
$l$ to cover both growth constants. Reserve the finite
additional derivatives in \eqref{e:successive} and choose $K$
for \eqref{e:adaptbounds} at those orders. Lastly take $A$
large. At $T=KR$ the conversion to metric and second fundamental
form costs at most $e^{C_mR}$ with $C_m$ now allowed to depend
on $K$. Together with \eqref{e:successive} this proves
Proposition~\ref{p:return}.
\section{Matching many ends on one slice}\label{s:packing}

Two quite different lengths occur in the change. The first
is the radius $r_*$ used to produce the signal. The second
is determined by the final light ellipsoid and can be much
shorter in some directions. For a measure concentrated on
one geodesic, an error small on the first scale could miss
the final region altogether. We choose the regions by the
arrival measure \emph{after} the first change, and make the
second change small even on the shorter scale.

\subsection{Comparing arrivals}

Use $t_b=t_f$ for $T_f=O(R)$, and otherwise use $t_b$ in
Proposition~\ref{p:return}. At $t_b$ the adjusted solution
of Proposition~\ref{p:tune} satisfies \eqref{e:correct} in
$y$. Indeed when $t_b<t_f$, choose $K$ in the free interval
between the last central part of depth $O(R)$ and the first
remote one. In either case the solution is $\cP$ close in
$W$ to a free Kasner state with inverse power margins. In
$y$ the positive derivatives of $(W,H)$ and all derivatives
of $D$ are $\tinyerr$ from $t_*$ to $t_b$, by
\eqref{e:ders}, \eqref{e:ending-interp} and the scaling of the
reference data at the entrance. Also
\[
                  \int_{t_*}^{t_b}\sup h\,\dd t=O(R).
\]

Consider now a second change at $t_b$ supported in $|y|<1/2$,
of size $e^{-LR}$ in a sufficiently high fixed order in $y$.
It can be returned through this interval with field error
$e^{-(L-C)R}$ in any given lower order, with support still
in $|y|<3/4$. In fact the backward difference energy of
\eqref{e:ending-sym} and \eqref{e:frame} has rate at most
$C_i\sup h+|\tinyerr|$ in Sobolev order $i\ge5$, as in
\eqref{e:retenergy}, now on a fixed ball with compact support
by finite propagation. Conversion to and from coordinate
data costs $e^{C_iR}$ by the determinant.

For a mark of mass $\mu=1$ or $0$ write $p$ for the spatial
covector, nonzero in the second case. Its initial three-velocity
and the equations along the geodesic in Fermi components are
\begin{equation}\label{e:geod}
 \begin{gathered}
 u=\frac{Dp}{(\mu^2N^2+|Dp|^2)^{1/2}},\qquad
                        \dot y=D^t u,\\
 \dot u_a=-A_a-(ku)_a+(A\cdot u+k(u,u))u_a+c_{iaj}u_i u_j .
 \end{gathered}
\end{equation}
These follow by separating the normal and spatial parts of
the geodesic equation, with dot denoting differentiation
along the path in time $t$. The closed unit ball is invariant.
The dependence on relative changes of frame and lapse in the
first formula is uniformly Lipschitz in $p$. Thus at fixed
entrance marks the second change affects arrival positions
at $t_b$ by at most $e^{-(L-C')R}$. This follows by integration
since the Lipschitz bound of the right hand side has integral
$O(R)$. We may also use three-velocities as marks, or keep
the labels fixed for verticals.

\subsection{Regions on the second slice}

Give any finite measure on marks with entrance $|y|\le1/4$.
In the first solution the arrivals at $t_b$ have $|y|\le1/3$.
Use on the labels the Riemannian metric making the final
$F$ orthonormal. In the charts \eqref{e:flow} on $|x|\le2\rho$
the length ratios to Euclidean are in $[9/10,11/10]$, by
the variation formula, and short paths from the center lift
to the chart. Take a maximal $\rho/100$ separated subset of
the closed third ball in $y$ in this metric. The balls of
radius $\rho/100$ cover. All the charts stay in $|y|<1/2$.
Only a bounded number meet any one, by packing disjoint
metric balls of radius $\rho/400$ in a larger chart. Use
\eqref{e:flow} with a larger fixed multiple of $\rho$ for
this comparison.

Put
\begin{equation}\label{e:pack}
               w=\rho e^{-\sigma R/32} .
\end{equation}
In each chart $x_i$ choose a radius $s_i\in[\rho/10,\rho/6]$.
By averaging the radii one can discard all arrivals with
$\big||x_i|-s_i\big|\le40 w$ for some $i$ at cost at most
$Cw/\rho$ times the given mass. Each point sees only boundedly
many charts and the bad fraction for each is at most
$Cw/\rho$. Order the balls arbitrarily and assign each
remaining point to the first ball containing it.

For the $i$th region use a smooth cutoff equal to one for
$|x_i|\le s_i-10w$ and zero for $|x_i|\ge s_i-5w$, multiplied
by factors for preceding neighbors $j$ which are zero for
$|x_j|\le s_j+5w$ and one for $|x_j|\ge s_j+10w$, extended
by one outside those charts. Supports are separated by at
least a fixed multiple of $w$. At every retained arrival the
cutoff of its region is one on at least the $10w$ neighborhood.
Every fixed derivative costs at most $e^{C_jR}$ by the chart
bounds.

In these regions interpolate the metric and momentum density
to those of the respective matched solutions returned to
$t_b$ on $|x_i|\le\rho/2$. To correct the constraints use
\eqref{e:correct} in coordinates $x_i/\rho$ with
$\chi=\sigma/4$. Indeed speed there is at most
$\subexp\eta/\rho=\subexp e^{-3\sigma R/8}$, by
\eqref{e:adaptbounds} or $D=L F$ at $t_f$. Positive
derivatives of the pulled back background $H,W,\log\alpha$
are bounded by $\subexp$, using \eqref{e:flow} and
$\alpha\det D=N^2$ at $t_f$. The support enlargement is
at most $\rho e^{-\sigma R/8}=o(w)$. One may therefore make
all corrections separately, retaining the returned solution
on a $w$ neighborhood of each chosen arrival. The total
change through a given order in $y$ can be made at most
$e^{-LR}$ for any fixed $L$. In detail, first specify the
orders for the energy, coordinate changes and constraint
correction. Then choose $K$ in Proposition~\ref{p:return}.
The cost exponents for the charts and for propagating to
$t_*$ can now be fixed. Take $L$ to cover these costs,
$1/w$ and the required entrance accuracy, then the exponent
and orders in Proposition~\ref{p:tune}. The estimates do not
use the number of charts.

By \eqref{e:geod} the true arrivals move by $o(w)$ in the
final charts. From there the total travel of light through
$t_f$ and on the entire Kasner end is at most $\subexp\eta$,
which is $o(w)$. At $t_f$ we can restore the analytic density
on the far side with the same spatial labels. Thus all the
retained marks run into open regions of the indicated ends.

\subsection{Domain of dependence and the number of records}

We detail the locality being used here and below. In a maximal
globally hyperbolic vacuum development $M$ of a Cauchy surface
$\Sigma$, the open domain of dependence of $U\subset\Sigma$
open is itself the maximal development of $U$. Indeed embed
it in the latter development $M_U$ by Cauchy uniqueness
\cite{CBG,Sbierski}. Glue $M$ to $M_U$ on this domain.
If corresponding points tend on both sides to boundary
points $x\in M$, $y\in M_U$, say to the future of the
surfaces, there is a point $b\in\Sigma\setminus U$ causally
before $x$. Take $b_l\to b$ on $\Sigma$ strictly before $x$,
by spacelike transversality. For each $l$, $b_l$ is strictly
before all sufficiently late points of the sequence, along
curves in the common domain. Thus all $b_l$ lie in a compact
subset of $U$, the intersection of the causal past of a
compact neighborhood of $y$ with its Cauchy surface. This
is impossible. At $x\in\Sigma$ project the sequence locally
to the surface along short timelike segments for the same
argument. The other time direction is identical. The gluing
is therefore Hausdorff, and $\Sigma$ remains Cauchy since a
curve entering the common future domain towards $U$ stays
there until it reaches $U$. Maximality proves the claim.

In applying this fact one can concatenate the local slabs
along their common data using vacuum uniqueness. Work inside
strictly receding boundaries starting from the initial disc
and then from the smaller discs on the intermediate sections.
Every past causal curve from the added future pieces reaches
the initial disc. Include an open past collar of that disc,
so these domains give developments of its data. The strict
light travel margins just proved keep the future curves in
question in their interiors. By \eqref{e:endcurv} no such
curve acquires an additional regular endpoint in the ambient
development.

Up to $t_b$ the field comparison and \eqref{e:ending-sym} give the
finite string accuracy in \eqref{e:ending-read}, also through one
time derivative and the required frame derivatives. From
$t_b$ to $t_f$ use Proposition~\ref{p:return} and
\eqref{e:adaptbounds} in the final charts for the same
conclusion. Thus each central part gives at most one
crossing. A truncated free flight gives none, and the last
incoming section, when used, lies before the next crossing.
On the Kasner end $N^2\cW$ stays within an exponentially small
error of the real matrix in \eqref{e:endcurv} evaluated at
the current label, by \eqref{e:end} and the spatial estimates
of Section~\ref{s:ending-kasner}. Its determinant and quadratic trace
have inverse power lower bounds in this application. Thus
$\Re\mathfrak S>0$ throughout the end. The number of crossings
is bounded by the fixed number of passages in the construction.

\subsection{Which positions admit the construction}

We finish the proof of Theorem~\ref{t:ending-local}. In the bounded
case we need a ball of radius at least $\subexp^{-1}$ about
$x_*$ with the row comparisons of Section~\ref{s:response}.
Here we work again in the original labels. Each of the
finitely many rows $f$ has bounds
\[
          |f|\ge e^{-C_0R},\qquad
                  |\partial^j f|\le e^{C_0R+o_j(R)}
\]
with $C_0$ independent of $j$, by the determinant, the gaps
at the centers and \eqref{e:est}. One can use the spectral
projections applied to $D$ to avoid signs.

For $0<\epsilon<1/4$ fixed divide space into cubes of side
$s=e^{-\epsilon R}$. On the triple cube, rescaled to unit
size, take the central Taylor polynomial of degree $n$,
$n\epsilon>2C_0+4$. Its $C^1$ error is at most
$e^{-(C_0+2)R}$. If $M$ is the supremum of $|f|$ there,
the rescaled derivative is bounded by $C_n M$ by polynomial
norm equivalence. Hence at any point of the original cube
with $|f|\ge e^{-\epsilon R} M$ the row has ratio of maximum
to minimum at most three on the ball of radius $s^3$.

The other points occupy a fraction at most
$C_n e^{-\epsilon R/n}$. Indeed from a maximum of the
polynomial norm on the triple cube project onto that value's
direction and integrate on each radial segment. If the
absolute value is at most $\delta$ times the maximum on a
length fraction $l$, take $n+1$ such points separated in units
of segment length by at least $l/(2n+2)$. Interpolating
at the initial endpoint gives $1\le C_n l^{-n}\delta$.
Polar integration with $\delta=3e^{-\epsilon R}$ gives the
claim.

Use the counterexample sequence of Section~\ref{s:entrance}
with required loss exponent $1/j$. For each fixed
$\epsilon=1/k$ the cubes meeting $B(o,2a)$ have total volume
$O(a^3)$ and their triples lie in the comparison region.
The exceptional volume for all the rows is at most
$e^{-3S/j}a^3$ for large $j$. Let $k$ increase sufficiently
slowly to retain both conclusions and to keep
$\epsilon R\gg1+|\log a|$. The good points now have the
required balls of radius $e^{-o(R)}$. This diagonal choice
avoids requiring a uniform small value estimate as the
polynomial degree tends to infinity.

Use all closed grid cubes of side $r_*/10$ contained in $O$,
where $r_*=e^{-dR}$ as in Section~\ref{s:ending-ordinary}. They
cover \eqref{e:interior} with $c=1/j$. Cubes containing
no good point cost at most the exceptional volume. On each
remaining cube take a good point for $x_*$. The cube lies
in the quarter ball in its $y$ coordinates. The preceding
construction can be used on all these cubes with common
finite costs and positive margins after subsequence selection.
Indeed if no such constants exist, choose a sequence of
failing cubes with required upper bounds tending to infinity
and lower bounds tending to zero. Their good points and
comparison balls give precisely the hypotheses of the bounded
case on a subsequence. All choices there are fixed on this
subsequence, a contradiction. This reasoning requires no
measurable choice of solutions.

Use $\tau=e^{-\delta R}$ for a sufficiently small fixed
$\delta>0$. In each cube interpolate at the entrance to the
original data between distances $3\tau r_*$ and $6\tau r_*$
from its faces, using products of smooth cutoffs. Apply
\eqref{e:correct} in the larger $y$ ball. The correction
enlargement and the light travel to $t_b$ are $o(\tau)$ in
$y$. Thus discarding the strips of width $10\tau r_*$
suffices. This costs at most $C C_0\tau a^3$. The order $i$
cutoff costs at most $C_i e^{iR}$ for $\delta<1$ in $y$, a
cost included when choosing $M$ in Proposition~\ref{p:signal}.
The corrections have disjoint supports. With the exponentially
small relative loss of the second change, the total loss is
less than $C_0 e^{-S/j}a^3$. This contradicts failure in the
bounded case.

\subsection{Prescribed positions on a long interval}

In the two remaining cases one can start at \emph{any}
$x_*$, but $r_*$ can depend on the position. The entrance
time in Sections~\ref{s:nonflat} and \ref{s:taubstart}
is chosen before the position. There are common bounds
\[
                         e^{-C R}\le r_*\le e^{-c R}
\]
and common finite costs and positive margins by the same
counterexample argument using a sequence of positions.
Here one first fixes the order needed in \eqref{e:correct}
and in the backward energies. The second precision can be
any fixed function of the chart and energy costs after
these are obtained. Thus the uniformity argument applies
to the full construction.

For the second assertion of Theorem~\ref{t:ending-local} cover
$B(o,a)$ by balls with radii $r_i/20$, $r_i=r_*(x_i)$, so
that the balls of radii $r_i$ have multiplicity $O(R)$.
In each class $2^{-k-1}<r_*\le2^{-k}$ use a maximal
$2^{-k}/100$ separated subset. There are $O(R)$ classes.
Order the balls by decreasing $r_i$. Choose new radii
$s_i\in[r_i/16,r_i/8]$ by averaging, discarding entrance
marks within $50\tau r_i$ of any new sphere at relative
cost $O(R\tau)$ for $\tau=e^{-\delta R}$. Each retained
mark belongs to the first ball containing it.

Use the same product of cutoffs as on the second slice,
now with width parameter $\tau r_i$ for each sphere in its
own coordinates in the original labels. In the $i$th
rescaled coordinates $y_i$ earlier spheres have widths at
least $\tau$. Their number where the factors vary is $O(R)$,
so fixed order costs are at most $C_l R^l e^{l\delta R}$.
Use the entrance correction separately in each $y_i$ ball.
For small fixed $\delta$ its enlargement is $o(\tau)$, so
the corrected supports are disjoint. The first solution
covers the entire travel to $t_b$ and the final charts needed
at each retained arrival, since both travel and chart
diameters in $y_i$ are $o(\tau)$. Applying the second
construction to the measure of the assigned marks gives a
total relative loss exponentially small in $R$.

For the first assertion simply cover the subset
\eqref{e:interior} by this method, using centers there.
The support lies compactly in $O$ for $c$ sufficiently
small in \eqref{e:interior}. Its measure estimate follows
from the relative estimate. This proves Theorem~\ref{t:ending-local}.

We record the order of choices for later use. The entrance
regions and their first solutions can be fixed before the
arrival measures at $t_b$. On the interiors at distance
$20\tau r_i$ from the cutting spheres (or $10\tau r_*$ from
the grid faces), the second change can then be made with
arbitrarily high fixed exponential precision reserved in
advance. One can restrict it to charts about the actual
arrivals. A change in the rule assigning the marks between
the two steps is harmless if the new positions at $t_b$
in each chart differ by $o(w)$ after the second change.
This is why the first precision has to cover only the
entrance scales.
\contentspart{Matching the observers to the modified region}
\section{A common clock for different tails}\label{s:common}

Let $\Sigma$ be a compact smooth Cauchy surface without
boundary with smooth vacuum data. Choose the time direction of
observation, called future below. A mark is a point of
\begin{equation}\label{e:ending-marks}
          \mathcal Z=T^*\Sigma\ \sqcup\ (T^*\Sigma\setminus 0)
\end{equation}
for particles and light respectively. It specifies the starting
point and spatial covector. The mass shell and the time
orientation determine the four-momentum. Write $\mathcal Z_o$
for the marks having a regular oscillatory tail in the sense
of Definition~\ref{d:regular}.

\begin{proposition}\label{p:common}
The set $\mathcal Z_o$ is Borel. Given a finite Borel measure
on it, after arbitrarily small loss of mass one can work on
a compact set of marks with the following properties.
\begin{enumerate}
\item There is a common smooth Cauchy surface strictly to
the future of $\Sigma$, with finitely many separated coordinate
regions. The retained tails pass through these regions. In
the regions harmonic time is the absolute value of one scalar
wave and starts at the same large value $B$.
\item On each region the terminal labels form a compact
set in its interior and depend continuously on the marks.
There is a common transported frame and the estimates of
Section~\ref{s:records} hold uniformly for these centers.
The marks stay on inner tubes from $B$ onwards. One can
increase $B$ further, transporting the necessary discs.
\end{enumerate}
\end{proposition}

\subsection{The slope of a wave}

Fix a regular tube. For a smooth global solution of
$\Box_{\g}\psi=0$, on an inner tube one has
\begin{equation}\label{e:ending-slope}
 \begin{gathered}
 |\partial_x^j\psi|\le C_j(1+t),\qquad
 |\partial_x^j\psi_t|\le C_j,\qquad
 |\partial_x^j(\cD\psi,\psi_{tt})|\le C_j e^{-c m}.
 \end{gathered}
\end{equation}
This is the linear estimate of \articlelink{\cite[Section 29]{OI}}{Section~\ref{s:timechange}} before
imposing smallness on the change of clock. In detail,
$P=\psi_t$, $Q=\cD\psi$ satisfy
\[
        P'=D_i Q_i+b_i Q_i,\qquad Q'=-GQ+\cD P.
\]
For coordinate multi-indices $I$ the commutator with $G$ is
\[
 \partial^I(GQ)-G\partial^I Q
  =\sum_{0<J\le I}\binom IJ
     \big(\partial^J(GD)-G\partial^J D\big)\partial_x\partial^{I-J}\psi .
\]
Use $GD=-D'$ and \eqref{e:est}. The symmetric energies of
$(P,Q)$ on retreating balls have favorable $-G$ term and
growth bounded by $C_j e^{-c m}$ times the norm plus the
same coefficient times the norm of $\psi$ through the same
order. The latter costs at most one time integral.
Embedding costs $e^{o(m)}$. First use
$Q=D\partial_x\psi$ and $P'=\Div_\alpha(D^t Q)$ to gain
exponential decay, then integrate $P'$ to get \eqref{e:ending-slope}.
The constants depend linearly on a finite number of norms
on a fixed disc.

Consequently
\[
                     a(\psi,o)=\lim_{t\to\infty}\psi_t(t,o)
\]
is a continuous linear functional of smooth wave data on
$\Sigma$ by the global wave Cauchy theorem \cite[Ch.~3]{BGP}.
It is nonzero. A sufficiently late closed disc inside the
tube extends to a Cauchy surface \cite{BS}. Indeed the
central line escapes every compact time band by \eqref{e:ending-read},
and so do the shrinking discs uniformly, by monotonicity
along the verticals. A past causal curve from a disc stays
in the tube until an earlier fixed compact base. Two points
of the disc cannot then be causally related since they are
on one time level in the tube and both beyond the base in a
global Cauchy time. This is the argument of
\articlelink{\cite[Section 30]{OI}}{Section~\ref{s:regularity-slices}}. Extend data of the wave $t$ from such
a disc. Uniqueness gives slope one on the central line.

If $a\ne0$, then on a sufficiently late inner tube
$\tau=\sgn(a)\psi=|\psi|$ satisfies
\[
          \tau_t=|a|+\cE,\qquad
          \tau=|a|t+O(1),\qquad \cD\tau=\cE .
\]
For the first two bounds integrate at the center and compare
across the shrinking radius using \eqref{e:ending-slope}. The change
of clock in \articlelink{\cite[Lemma 29.1]{OI}}{Lemma~\ref{l:clock}} now applies on a late tube.
We specify the uniformity needed here. The new normal has old
three-velocity $v=-\cD\tau/\tau_t$ and label speed $D^t v$,
exponentially small in $m$ with fixed coordinate derivatives.
Thus the maps of labels and their inverses starting on a
fixed late disc have bounded derivatives, and the center has
a limiting new label. The new speed matrix at the same event
differs by bounded invertible factors on the left and right
by \articlelink{\cite[(29.2)]{OI}}{\eqref{e:newD}}. Across a new ball the old times differ
by at most its radius times $C(1+t)$. An arbitrarily small
increase in the radius exponent keeps this ball in the
old tube. In passing from the boosted to the new Fermi frame
the rotation rate contains $v$ or a frame or time derivative
of $v$. Its positive frame derivatives decay as in
\articlelink{\cite[(29.3)]{OI}}{\eqref{e:rotation}}. Indeed their transport has $-G$ on each
derivative slot and errors $\cE$. From $s=t^\epsilon$ to
$t$, for small $\epsilon>0$, the central propagator
$D(t,o)D(s,o)^{-1}$ has norm $O(e^{-m(t)+O(s)})$ and replacing
$G$ by its central value costs $\cE(t)$. For spatial
oscillation compare rotations first at $s$ using the
coordinate derivative bound $e^{Cs}$ and then integrate
the rate. These arguments need only a positive lower bound
on $\tau_t$ and a finite upper bound. They give
$\tilde h=h/|a|+\cE$ and the bounds of \articlelink{\cite[(28.1)]{OI}}{\eqref{e:regularity-V}}.
They are uniform on compact uniform families with
$|a|\ge c>0$. The tail of the old curve reaches the same
limiting new label by the light travel bound.

\subsection{Countable choices}

Take a countable dense family of global wave data, allowing
both signs. Every tail admits one of these clocks by the
nonzero functional just proved. On each positive integer
level where the wave is temporal in the required direction,
take a countable cover by relatively compact coordinate
discs. Fix a smooth orthonormal frame initially in each
disc, and extend by normal flow and Fermi transport on the
open domain of the flow. The change of starting frame only
introduces a smooth label rotation, allowed by the preceding
estimates.

For clarity the countable tests for a center $o$ on a compact
box can be taken to be, on the closed balls with radius
$e^{-m_o^\theta}$ for $t\ge B$,
\begin{equation}\label{e:ending-test}
 \begin{gathered}
 t^{1/b}\le C m_x,\quad C^{-1}m_o\le m_x\le C m_o,\quad
 (Ct)^{-1}\le h\le C,\quad G\ge C^{-1}t^{-b}I,\quad |W|\le C h,\\
 \osc W\le C e^{-t^\delta},\qquad
      |\cD^j(W,D)|\le C\quad(1\le j\le p_*),\qquad
                                h(t,o)\to0 .
 \end{gathered}
\end{equation}
Use rational parameters with $0<\theta<1$, $\delta>0$ and
$B$ sufficiently large. These are the tests of
\articlelink{\cite[(28.1)]{OI}}{\eqref{e:regularity-V}} with the last limit added. They follow
on smaller tubes from \eqref{e:est} and conversely imply
Definition~\ref{d:regular} after a small increase in
$\theta$. Use $L=m_o/C$, and the optical balls in
\eqref{e:slices} lie inside by the speed bound for sufficiently
small $\nu$.

On every finite interval the central segment must exist,
an open condition. On that set the radii are continuous in
the center and time. Inclusion of the closed tube in the
flow domain and the displayed bounds are Borel tests by
compactness. For the limit use suprema over unit intervals.
For the geodesic require entry at a positive rational affine
parameter followed by existence inside the chart up to each
larger integer time. These finite conditions are open and
the intersections continuous. Require convergence in label
at the integers, the tests for the resulting limit and
eventual containment in the half balls, checked on each
compact time segment. These too are Borel. The half radius
is available by the light tail estimate from \eqref{e:est}.
This proves the Borel assertion.

Up to arbitrarily small mass take finitely many such
families and disjoint compact subsets in them, with common
bounds for entry. One can impose compact interior margins
in the finite time tests by compact exhaustion on each
integer interval with summable losses. Then the label
limits are continuous by the uniform light travel tail.
The estimates of \articlelink{\cite[Section 28]{OI}}{Section~\ref{s:cover}} discussed after
\eqref{e:est} give uniformity on the resulting compact
families.

\subsection{Combining the clocks}

Write $\psi_i$ for the chosen waves. On family $i$ the slope
of $\psi_i$ in its own time is one. For coefficients $b_j$
independent and uniform in $[-1,1]$,
\[
   a\big(\textstyle\sum b_j\psi_j,o\big)
                 =b_i+\sum_{j\ne i}b_j a(\psi_j,o).
\]
The slopes are continuous on each compact family by
\eqref{e:ending-slope}. The probability of absolute value below
$\epsilon$ is at most $\epsilon$. Integrating over the
marks gives a fixed combination $\psi$ with absolute slope
at least $\epsilon$ outside this fraction of the mass.
The retained sets are compact.

On each family take a late base beyond which $|\psi|$ is
temporal on the required tubes. In a global Cauchy time
zero on $\Sigma$, let $s_0>0$ be above all these compact
bases. For $B_0$ sufficiently large the closed discs of
$|\psi|=B_0$ in use, with margins, are above $s_0$. The
escape argument is uniform by compactness. Every past causal
curve from them remains in its old tube until the base,
with $|\psi|$ strictly decreasing, and thereafter has global
time below $s_0$. Thus the union is acausal. Overlaps belong
to a single smooth spacelike level.

Transport labels from this level. Assign the limiting labels
to the first members of a finite coordinate cover containing
them. By inner regularity of the projected measure retain
disjoint compact subsets up to arbitrarily small loss, and
separate them by relatively compact coordinate neighborhoods.
On each choose one initial frame. All necessary changes of
labels and frame use smooth maps on fixed interior sets.
Increase the time to a common $B$ so that the required
shrinking discs, traced back to $B_0$, stay inside these
neighborhoods. Only the discs in use must extend to $B$.
Enlarge them slightly in the flow domains to compact regions
with smooth boundary. The same argument gives acausality of
their union. The Cauchy extension theorem \cite{BS}, applied
strictly to the future of $\Sigma$, gives the desired common
surface. This proves Proposition~\ref{p:common}.
\section{Propagation from either surface}\label{s:ending-comparison}

Call the common surface of Proposition~\ref{p:common} the
base. Use compact uniform families as there, working separately
in the disjoint coordinate regions. On the regular slab
between $\Sigma$ and the base we can pass changes of size
$\epsilon$ in sufficiently high finite order on either
surface to changes of size $C\epsilon$ in any prescribed
lower order on the other \cite{Cauchy}. Indeed use Cauchy
stability in wave map gauge on a slightly longer compact
slab and the difference energy in the reference coordinates,
fixing lapse and shift on the starting surface. Finitely many
regular time intervals and Sobolev embedding suffice.
This includes the arrival maps of compact sets of marks
and their fixed lower derivatives by the geodesic equation.

If $\Sigma$ has nonzero constant mean curvature $H_0$ and
we are returning from the base, take a new normal graph near
$\Sigma$ of the same mean curvature. Its linearization in
the graph height is, up to overall sign,
\begin{equation}\label{e:jacobi}
                -\Delta_{\gamma_0}+|K_0|_{\gamma_0}^2
\end{equation}
by the normal variation formula in vacuum. This is invertible
since $|K_0|^2\ge H_0^2/3$. The elliptic implicit function
theorem and regularity give the same estimates for data and
marks on this graph, parametrized from $\Sigma$, as in
\articlelink{\cite[Section 30]{OI}}{Section~\ref{s:regularity-slices}}.

\subsection{A relative frame}

Use the same harmonic density on the base and orthonormalize
the same starting fields for forward comparison. For backward
comparison first choose aligned frames at the entrance of
each change, then carry them back. Write the principal part
in \eqref{e:ending-sym} as $\mathcal A^i D_i$ and define
\[
     F=\widetilde W-W,\qquad Z=\widetilde D D^{-1}-I,\qquad U=h Z .
\]
Then
\begin{equation}\label{e:rel}
 \begin{aligned}
 F'&=\mathcal A^i(\delta_{ij}+Z_{ij})D_j F+
       \mathcal A^i Z_{ij}D_j W+\cQ(W+F)-\cQ(W),\\
 U'&=(h'/h)U+[U,G]-hG(F)(I+Z),\qquad
                 \widetilde H-H=-\tfrac12\log\det(I+Z).
 \end{aligned}
\end{equation}
For $G(F)$ use the velocity part of $F$.
Consider the norm
\begin{equation}\label{e:weightenergy}
       \mathcal N^2=\sum_{j=0}^n\int e^{2\Lambda H}
               (|\cD^j F|^2+|\cD^j U|^2)\alpha\,\dd x ,
\end{equation}
using the symmetric product for the first term, $n\ge6$.

First take $\Lambda=0$ on a single tube up to depth $S$.
Decrease the tube radius to $e^{-2m^\theta}$ or increase
$\theta$ slightly, leaving room for all the estimates. The
boundary recedes faster than twice the reference light speed
by \eqref{e:est}. Under a bound $\mathcal N\le e^{-C_n S}$
for sufficiently large $C_n$ one has
\begin{equation}\label{e:forwenergy}
                        \mathcal N'\le C_n h(t,o)\mathcal N .
\end{equation}
Indeed $|h'/h|\le Ch$, the commutators of frame derivatives
with each other and time have coefficients $O(h)$, and the
same is true for the divergence. Positive frame derivatives
of these coefficients are $\cE$. The factor $h$ in $U$
makes the linear couplings $O(h)$ since $|\cD W|/h=O(h)$.
In nonlinear products at top order after taking the symmetric
principal term, a difference factor has order at most $n-2$.
Bound it pointwise by $e^{C S}\mathcal N$. For this bound
use $H^1\subset L^6$ then $W^{1,6}\subset L^\infty$ on
the words themselves, with one extra index each time,
$\|D^{-1}\|\le C e^{2H}$ and inverse radius $e^{o(S)}$.
The exponential smallness absorbs all polynomial factors,
including powers of $1/h$. This proves \eqref{e:forwenergy}.
Conversion of any required lower orders to coordinates costs
$e^{C_n S}$ by \eqref{e:est}.

For backward comparison suppose the differences are supported
inside a union of tubes with a collar. At every point of
support require a whole comparison ball as above with
$H$ varying by $O(1)$ and inverse radius $e^{o(H)}$.
On each smooth interval take $\Lambda$ large after $n$.
The calculation of \articlelink{\cite[(28.7)--(28.9)]{OI}}{\eqref{e:returneq}--\eqref{e:returnerror}} gives
\begin{equation}\label{e:backenergy}
             -(\mathcal N^2)'\le a(t)\mathcal N^2,\qquad
                 a\ge0,\qquad \int_B^\infty a(t)\,\dd t\le C .
\end{equation}
Each linear term in the integrand costs $C_n h$ as before.
Differentiating the weight costs $O(\Lambda |A|)$ in space
and gives $-2\Lambda h$ in time in the return direction.
In the two embeddings the small factor now has bound
$C_\Lambda e^{(C_n-\Lambda)H}\mathcal N$ with $C_n$
independent of $\Lambda$. This gives an integrable rate
for the nonlinear terms when $\mathcal N\le1$. Integrate
on the union once, extending differences by zero in the
collar. No count of overlapping balls enters. For any fixed
$\lambda>0$ and fixed order $j$ this proves
\begin{equation}\label{e:backfield}
   |\partial_x^{\le j}(F,Z,\widetilde H-H)|
                      \le C_\Lambda e^{-\lambda H}\mathcal N
\end{equation}
by increasing $n$ then $\Lambda$. The same estimates hold
between two solutions close to the reference in these
bounds, reserving additional orders for the first one.
The difference of principal coefficients then multiplies
a first derivative of that solution's difference from the
reference. Three additional orders give the same pointwise
bounds for these terms.

In either direction the speed remains within the strict
margin once the estimates improve the assumed bounds.
On finite intervals smooth continuation follows from
\eqref{e:rel} and the metric identities. Higher derivatives
beyond the controlled orders obey linear growth estimates
at each order on compact subintervals, with constants allowed
to depend on the interval. One restarts by the local vacuum
theorem, as in Section~\ref{s:response}.

\subsection{Following a geodesic in the same units}

In transported labels the Hamiltonian for a mark at time $t$ is
\[
       L=(\mu^2N^2+|Dp|^2)^{1/2},\qquad
                       x'=L_p,\qquad p'=-L_x .
\]
Here primes on a trajectory denote its total time derivative.
The flow between spacelike sections preserves the volume
$\dd x\,\dd p$. Indeed the canonical two-form on the spacetime
cotangent bundle restricted to the mass shell has the
Hamiltonian direction in its kernel and pulls back to the
spatial canonical form on either section. This applies also
to light with affine scale retained. On a compact family
from the base there is a uniform upper bound on $|p|$ since
\begin{equation}\label{e:pbound}
               |p'|\le\mu|\partial N|+|\partial D|\,|p| .
\end{equation}
The coefficients have integrable bounds by \eqref{e:est}
and $N=e^{-H}$. The same holds with \eqref{e:backfield}.

Let $v=Dp/L$ and $\Gamma=L/N$. The velocity satisfies
\eqref{e:geod}, and
\[
                       (\log\Gamma)'=-A\cdot v-k(v,v).
\]
Interpolate in a parameter $s\in[0,1]$ between $W$ and
$W+F$, $D$ and $(I+Z)D$, and solve these equations with
interpolated starting values, in either time direction.
Write $w=(I+sZ)^t v$ so that $x'=D^t w$. Express the
position variation as $x_s=D^t q$. Using the background
brackets $[D_i,D_j]=C_{ij}^l D_l$ and interchanging
derivatives gives
\begin{equation}\label{e:variation}
          q'=w_s+G^t q+\sum_{i,j}q_i w_j C_{ij},
\end{equation}
where $w_s$ includes the motion of the label. With
$h_*=h(t,o)$ put
\[
              J=h_*|q|+|v_s|+|(\log\Gamma)_s|.
\]
The factor $h_*$ is needed because the coefficient of $v_s$
in $w_s$ is of order one. By $|h_*'|\le Ch_*^2$,
$|C_{ij}|\le Ch_*$ and $|\cD W|\le Ch_*^2$ we have
\begin{equation}\label{e:raycost}
            |J'|\le C h_* J+C(|F|+h_*|Z|).
\end{equation}
This uses $|\cD F|\le Ch_*^2$, $|\cD Z|\le Ch_*$, ensured by
the preceding estimates. For two close fields interpolate
between their respective relative matrices and use their
differences on the right.

In particular the forward cost to depth $S$ is at most
$e^{CS}$, including conversion of the output to labels. For
backward comparison with the same $(x,p)$ at $S$ the initial
$J$ is at most $C(|Z|+|\widetilde H-H|)$ by the formulas for
$v,\Gamma$, independently of the momentum. If
\eqref{e:backfield} holds with $\mathcal N\le\epsilon$ and
$\lambda>C+2$, integration gives $J(B)\le C'\epsilon$,
since $H=T+O(1)$ and $\int_B^\infty e^{-T}\dd t<\infty$.
On the compact set at the base convert back by
$p=N\Gamma D^{-1}v$. The backward bound is independent of
the ending depth.

\subsection{How much of the record is stable}

For a compact uniform family start counting at a late time
inside a free interval, with a margin. The starting point
on each curve can be specified by a fixed affine parameter
from $\Sigma$ and the same parameter used for perturbations.
We may use finitely many pieces of the family to ensure
common margins, by continuity on regular slabs.
With $\tau$ as in \eqref{e:ending-threshold} let $J_z(Y)$ count
the indicated ends of eras on the reference mark $z$ before
the \emph{first} attainment of $V=Y$. Our counts start only
at the specified points. Write $\ep=e^{-Y}$.

\begin{proposition}\label{p:horizon}
For sufficiently large fixed $q$ take the distance of data
in $H^q\times H^{q-1}$ in a fixed smooth atlas. Then
$J_z(Y)\to\infty$ and
\begin{equation}\label{e:count}
    J_z(Y)=O(\log Y),\qquad J_z(bY)=J_z(Y)+O_b(1)
                                      \quad(0<b<\infty).
\end{equation}
For some fixed $b>0$ every smooth vacuum perturbation of
size at most $\ep$ retains the individual crossings up to
the first attainment of $V=bY$ in the reference, with
exponentially small errors in $V,\cA$. The matching is
in order, without intervening crossings.

On any family with uniform margins \eqref{e:margin} and no
ties this preserves at least $J_z(Y)-C$ complete initial
digits of the exact orbit selected by \eqref{e:ending-threshold}.
In particular this holds for any finite family with almost
every common $\tau$, choosing the starting points sufficiently
late. If $T_{i+1}\le T_i^{C_0}$ uniformly at late times one
can take $\tau=0$.
\end{proposition}

\begin{proof}
For the count, \eqref{e:ending-read} places all the centers between
the two attainments in a fixed multiple interval about $Y$.
Those contributing have $u_i\le3$ at late times. Apply
Lemma~\ref{l:count} and sum over dyadic intervals. Divergence
follows from Proposition~\ref{p:calibration}. It is uniform
on compact uniform families since in each pair of
successive ends one has $u\le 5/3$. Indeed if the first has
$u>5/3$, the next value is less than $3/2$ by \eqref{e:bkl}. These crossings with a strict margin persist
on an open neighborhood, so any finite count follows
uniformly by compactness.

For the matching, pass to the base on the fixed regular
slab. Apply \eqref{e:forwenergy} to $S=2bY$. For $q$ high
and $b$ small the field and mark errors are at most
$C\exp(-Y+C' bY)$, by \eqref{e:raycost}. Indeed all Sobolev
and coordinate conversions, including the derivatives
needed for curvature, cost at most $e^{C S}$. Thus the
bootstrap in \eqref{e:forwenergy} improves and the moving
marks stay well inside the tubes up to this depth by a first
exit argument. The comparisons of $N^2\cW$ through a time
derivative along the paths have the same bound after increasing
$C'$. Use \eqref{e:ending-read} and its proof. Inverse power losses
are absorbed, and reducing $b$ leaves room for the full
crossing neighborhoods. On the initial fixed compact
portions use transversality and the same exclusion of other
crossings. This proves the matching.

The threshold error is exponentially small as well. With a
sufficiently small fixed $\lambda$ in \eqref{e:margin} this
preserves all branch choices in the matched prefix. Discard
the partial digits at the ends and use \eqref{e:count}.
For polynomially related depths use the inverse power gap
from 2 as after \eqref{e:ending-read}.
\end{proof}
\section{A single sequence for phase volume}\label{s:ending-phase}

Write $\Lambda_0$ for canonical volume on the two components
of \eqref{e:ending-marks}. We first deal with $\Lambda_0$ without
any bound on the spacing of the records. The entrances can
occur at unrelated depths. We give the return construction
also for more general disjoint regions, as it will be used
again.

\subsection{Returning changes made at different times}

On a compact uniform family use finitely many centers $o_i$
and entrances $t_i$ with depths $S_i=T_{o_i}(t_i)\ge Y$,
$m_{o_i}(t_i)\asymp S_i$. In this section $t_i$ denotes an
entrance time, independently of the earlier indexing of
centers of transitions. In each coordinate region suppose
we have disjoint bounded open sets $Q_i$ with
\begin{equation}\label{e:ending-regions}
 \begin{gathered}
 \overline Q_i\subset
        B(o_i,e^{-m_{o_i}(t)^{\theta'}}/10)
      \quad(B\le t\le t_i),\qquad \theta<\theta'<1,\\
          \log^+\#\{i:n\le S_i<n+1\}=o(n)
 \end{gathered}
\end{equation}
uniformly for the choices in use. We take $\theta$ as in
\eqref{e:est}. Let $P_i\Subset Q_i$ be compact, at distance
at least $e^{-\chi S_i}$ from the complement, for $\chi>0$
sufficiently small. The changes at $t_i$ are supported in
$P_i$ and have accuracy \eqref{e:ending-accuracy} with $S=S_i$.

\begin{lemma}\label{l:return}
For any given finite order $j$ and $\lambda>0$, by taking
the entrance order and $A_0$ sufficiently large we can make
these changes by one change on the base. The support there
lies within the specified coordinate regions. On the
returning domains from $P_i$ to the base the estimates are
\begin{equation}\label{e:piece}
    |\partial_x^{\le j}(F,Z,\widetilde H-H)|
                           \le e^{-Y-\lambda H}.
\end{equation}
The data at each $t_i$ are realized in an open neighborhood
of $P_i$ together with the solutions from there to the base.
The same bound holds on the whole comparison region for
the piecewise smooth fields obtained by inserting the
changes successively towards decreasing times.
\end{lemma}

\begin{proof}
Use the tubes of \eqref{e:ending-regions}, with full radius
$e^{-m_{o_i}(t)^{\theta'}}$, and the common solution on
their union. One may equally use $e^{-2m_{o_i}(t)^\theta}$
for this radius and in \eqref{e:ending-regions}. Both choices have
inverse radius $e^{o(H)}$ and leave a collar within
\eqref{e:est}. Start above all the entrances, and at each
$t_i$ insert the indicated change on the side of smaller
times. In a backward evolution with relative speed error
less than one, both the propagation from $P_i$ and the past
cones of its points up to the base are contained in
\begin{equation}\label{e:enlarge}
   \{x:\dist(x,P_i)<e^{-c_2 m_{o_i}(t)}\},\qquad B\le t\le t_i .
\end{equation}
Indeed choose $c_2>0$ small using $m_x\asymp m_{o_i}$.
The derivative lower bound in \eqref{e:est} makes the
enlargement faster than twice light speed. It stays within
the interior of the larger tube. For $t_k\le t_i$, $k\ne i$,
an intersection with $P_k$ would imply
$m_{o_i}(t_k)\gtrsim m_{o_k}(t_k)\gtrsim S_k$ by comparison
at the intersection. Thus the enlargement is $o(e^{-\chi S_k})$
if $\chi$ is small enough, impossible by separation.
Consequently each insertion uses unchanged vacuum data with
a collar. Simultaneous insertions work as well.

The norm \eqref{e:weightenergy} on the union increases at
an insertion by at most $e^{-(A_0-\Lambda-C_n) S_i}$,
by the determinant and the coordinate estimates at the
entrance. First choose $n,\Lambda$ for \eqref{e:backfield}
and then choose the entrance order and
$A_0>\Lambda+C_n+5$. Sum using \eqref{e:ending-regions} and
\eqref{e:backenergy} to get $\mathcal N\le e^{-2Y}$,
improving the bounds and giving \eqref{e:piece}. This
justifies the evolution between successive insertions,
including extension by the reference field across a collar.
For each $i$ the region \eqref{e:enlarge} avoids every
other insertion on the way to the base. It gives a genuine
development there, identifiable by the domain of dependence
argument of Section~\ref{s:packing}. At the base take the
original data elsewhere.
\end{proof}

For one entrance at depth $S$ one may replace $Y$ in the
exponent of \eqref{e:piece} by any fixed multiple of $S$
by increasing $A_0$. The same observation applies to a
difference produced by a second, more accurate, change.
The derivative orders needed for either comparison can be
chosen before the exponents.

\subsection{Almost every mark}

\begin{theorem}\label{t:phase}
There is a sequence of smooth vacuum data converging to the
given data in $C^\infty$ such that for $\Lambda_0$ almost
every $z\in\mathcal Z_o$, for all sufficiently large indices
the geodesic of the same mark enters an open region with
\eqref{e:endcurv}. The remaining number of crossings from
the chosen starting point is finite and tends to infinity
along the sequence. One can keep the original nonzero
constant mean curvature when prescribed.
\end{theorem}

\begin{proof}
Restrict to a compact momentum range, away from zero on the
light component. Fix once a countable partition by the tests and starting
points of Sections~\ref{s:common} and \ref{s:ending-comparison},
retaining only tails from a free starting point onwards.
Up to arbitrarily small loss of phase volume use finitely
many disjoint compact pieces of this partition and a compact
set $K$ of Proposition~\ref{p:common} inside their union.
Choose the base beyond these starting points. Arrival
positions in a common chart at each $t$ have uniformly
bounded density with respect to $\dd x$. Indeed use
\eqref{e:pbound} and phase volume preservation on the
restricted domains. Each trajectory from the base has a
unique intersection at time $t$ in its chart, and the
inverse flow to the base is unique. The same density bound
holds for the terminal labels by taking the limit against
continuous test functions.

Take $\theta<\theta'<\rho<1$. At each terminal label take
arbitrarily late entrances as in Theorem~\ref{t:ending-local}, with
depths $S_i\ge Y$ and
\[
                       a_i=e^{-S_i^\rho},\qquad
                       Q_i=B(o_i,a_i).
\]
These are a fine cover of the label set. By the Vitali
covering theorem choose disjoint balls covering up to
Lebesgue measure zero, then retain finitely many so the
loss of phase volume is arbitrarily small. Remove also
terminal labels within $6a_i^2$ of the respective boundaries,
at cost $O(\sum_i a_i^4)=o(1)$ since $\sum_i a_i^3$ is bounded.
At time $t_i$ the retained marks of this ball are still at
distance at least $5a_i^2$ from the boundary. Indeed for
such a terminal label $o$ one has $m_o(t_i)\asymp S_i$ by
comparison on the tube of $o_i$. The remaining light travel
on its own tube is at most $C e^{-c S_i}$ by monotonicity
and the time power bound in \eqref{e:est}.

In $O_i=B(o_i,a_i-a_i^2)$ apply Theorem~\ref{t:ending-local}
to these reference entrance marks. The additional loss is
at most $C\sum_i e^{-c S_i}a_i^3=o(1)$. Retain compact
subsets of the successful marks with preimages $K_i\subset K$,
losing arbitrarily little. The successful portions used in
the proof are given by finite time arrivals on the indicated
interiors, hence are measurable. Use Lemma~\ref{l:return}
with $P_i=\overline O_i$. Indeed \eqref{e:ending-regions} holds by
monotonicity and the packing bound $C e^{3(n+1)^\rho}$.
Return the base data to $\Sigma$, taking the graph of
\eqref{e:jacobi} if needed.

For $z\in K_i$ take its reference spatial phase $(x,p)$ at
$t_i$, put exactly this pair on the changed section, and
follow it back to the new initial surface. Denote the resulting
mark by $\Psi z$. These are successful marks by construction.
Each piece of $\Psi$ preserves phase volume. The images are
disjoint since equal marks would agree on the base and
then on the earlier entrance, contrary to the separation
proved for \eqref{e:enlarge}. By the backward estimate
\eqref{e:raycost} and regular slab stability,
\[
                \sup_{\bigcup K_i}\dist(\Psi z,z)=o(1)
\]
uniformly in the relative depths. In particular, writing
$G_Y=\Psi(\bigcup K_i)$ and $K^\delta$ for a metric
neighborhood on the mark space,
\[
    \Lambda_0(K\setminus G_Y)
      \le\Lambda_0(K)-\sum_i\Lambda_0(K_i)
                         +\Lambda_0(K^{o(1)}\setminus K).
\]
Compactness makes the last term tend to zero. This recovers
the conclusion for the \emph{same} marks. Take the displacement
smaller than the separation of the finitely many compact
pieces. On $K\cap G_Y$ the starting point convention then
agrees with that of the preimage. From there to the base
only finitely many transverse passages occur, uniformly for
sufficiently small changes on this fixed slab, by compactness
and the strict crossing estimates in \eqref{e:ending-read}. From
the base to $t_i$ use the tube of $o_i$ and
\eqref{e:piece} with the same crossing estimates. Theorem
\ref{t:ending-local} bounds the remaining number.

Exhaust the momentum ranges and prescribe losses at most
$2^{-n}$ on the $n$th range, increasing the required orders
and precision on $\Sigma$. Summability proves the assertion.
The count follows from finite time stability and
transversality of every fixed late crossing. For light
directions alone apply Fubini on a compact interval of
positive affine scales. A smooth identification by
three-velocities using the initial metric also works, by
composing on the compact mark sets with a change converging
to the identity in $C^1$.
\end{proof}
\contentspart{Gravitational waves and the arrival map}
\section{Controlling arrivals on a late surface}\label{s:arrival}

Phase volume assigns zero mass to all the normals of a
Cauchy surface. To follow one such normal, or light emitted
in a prescribed direction, we will use a different freedom
in the vacuum data. We keep the late data near the observed
ends and vary them elsewhere. A gravitational wave passing
close to a marked worldline changes the geodesic flow to
second order. We will use the singular dependence of this
change on the distance of closest approach.

Use finitely many marks, or a compact family as in
Proposition~\ref{p:common}. In a tuple identify repeated
marks and keep one representative of each set of positively
proportional light covectors at one point. Read each arriving
phase in six dimensions, including the scale on light rays.
For particles one may also read the proper time from $\Sigma$
to the late surface. In addition to fixed covectors we allow
initial covectors determined smoothly by a fixed finite jet
of the initial data at the emission point with prescribed
reference values. This includes three-velocities using an
orthonormalization of given initial fields.

For a compact family we require only that the compact
set of terminal labels have empty interior in each chart.
This includes surfaces and allows arbitrarily small loss
for any finite measure. Indeed with $\theta$ for the
uniform tubes choose
$\theta<\rho_1<\rho_2<1$. For every sufficiently large integer
$R$ require that in each chart some translated cubical grid
of side $a_R=e^{-R^{\rho_1}}$ satisfies
\begin{equation}\label{e:grid}
      \dist(o,\text{grid faces})\ge20 w_R,\qquad
                w_R=e^{-R^{\rho_2}}
\end{equation}
for every retained label $o$. For any finite measure we can
achieve this on a compact subset with arbitrarily small loss.
Average the translate separately for each $R$. The mass
removed is at most $Cw_R/a_R$ times the total mass, summable
with arbitrarily small tail. In particular the compact label
set is totally disconnected. Any finite set satisfies
\eqref{e:grid} without loss for large $R$.

\begin{theorem}\label{t:arrivals}
Fix the order of the mark prescriptions and any finite
order of precision on the initial and late surfaces.
There is a smooth compact Cauchy surface $\Sigma_B$ to the
future of $\Sigma$, with finitely many disjoint compact
regions with smooth boundary containing the required tails
in their interiors at that surface. These may be taken
to be three-discs under \eqref{e:grid}. They leave room for
the return of Lemma~\ref{l:return} from sufficiently late entrances.
The following assertions hold.
\begin{enumerate}
\item For a given finite tuple we can prescribe both a small
smooth vacuum change supported in the interiors of the discs
and nearby arrivals and particle times on $\Sigma_B$.
If the total size prescribed is at most $\epsilon$, the
required change of initial data is $O(\sqrt\epsilon)$.
\item For a compact set of tuples of length at most $k$ from
a compact family whose terminal labels have empty interior,
prescribe a vacuum change of size at most $r^2$ inside
the retained regions. There
is one smooth family of vacuum data with parameters uniform
in a fixed finite dimensional ball, giving these changes in
the regions and total changes $O(r)$. For each tuple the $n$
readings have joint density bounded by $C r^{-2n}$. Almost
every parameter gives a surjective differential of the
readings for \emph{every} tuple at once. For any prescribed
finite $j$, one can also arrange, with a smooth parameter
density supported inside the ball, a joint density bounded
in $C^j$ in the normalized coordinates of \eqref{e:normalize}.
\end{enumerate}
The size prescribed in the regions uses a sufficiently high
fixed order. In both parts we can keep a prescribed original
nonzero constant mean curvature. In the first part with
this prescription the targets are attained before an overall
rescaling $\g\mapsto\lambda^2\g$, $|\lambda-1|=O(\sqrt\epsilon)$.
The marks are fixed after rescaling. The arrival positions
and light covectors are unchanged by it, and particle arrival
covectors and proper times are multiplied by $\lambda$.
The second part uses no rescaling.
\end{theorem}

We first choose the rays and the surface using the reference
spacetime. We will then compute the response on the regular
slab and solve the combined constraint and arrival equations.
The distributions in the second assertion will in fact
reflect the individual singular values of the first variation.
\section{Rays through a given observer}\label{s:sky}

Fix one tuple. We seek a null geodesic through an event $q$
on a marked geodesic $\gamma$, transverse there. We allow
refocusing in a fixed earlier regular slab. We will show
that any refocusing which persists on an open set of
directions has unequal transverse magnifications. This is
what will distinguish the response at $q$ from all earlier
ones.

\subsection{Three distinct scales on the sky}

Let $d_1\ge d_2\ge d_3$ be the singular values of $D$ on
$\gamma$. There are arbitrarily late open intervals on which
\begin{equation}\label{e:splittings}
                  d_2/d_1+d_3/d_2\le e^{-t^\delta}
\end{equation}
for some $\delta>0$. Indeed infinitely many centers have
$4/3\le u_i\le3$. An end with $u_i<4/3$ is followed by
an era passing through $[2,3]$. Use the incoming side with
$t_i^a\le-w\le2t_i^a$, $a>0$ sufficiently small. For
$K=\diag(v^-)$, $h_0=-\tr K$, the three entries of
$G(K)/h_0=\diag(g_j)$ have fixed positive gaps. In time
$\tau=h_0(t-t_{\rm start})$ the interval has length
comparable with $t_i^a$ and along the mark
\[
          \frac{\dd D}{\dd\tau}
            =-(\diag(g_j)+E_1)D+D E_2,\qquad
         (E_2)_{ba}=v_j\partial_b D_j^a/h_0 ,
\]
where $v$ is the three-velocity. Both errors are
$O(e^{-c t_i^a})$ by \eqref{e:model} and \eqref{e:est}.
Take an inner interval of length $L=t_i^{a/2}$ and reset
the origin. Solving the two multiplication equations gives
\[
      D(\tau)=(I+o(1))\diag(e^{-g_j\tau})D(0)(I+o(1)).
\]
Conjugation by the diagonal solution costs at most $e^{CL}$,
independently of the condition number of $D(0)$.

For the intermediate rows $r_j=e^{-g_j\tau}D_j(0)$ the
log lengths are three lines with separated slopes. So are
the log areas $\log|r_j\wedge r_l|$. Delete $\sqrt L$
neighborhoods of the finitely many intersections within each
group. On a remaining open interval the largest row and
area each dominate their competitors by $e^{c\sqrt L}$.
If $r_i$ is the largest row the largest area must involve
it, since
\[
 |r_j\wedge r_l|\le
 \frac{|r_j|\,|r_i\wedge r_l|+|r_l|\,|r_i\wedge r_j|}{|r_i|}.
\]
If this largest area is $|r_i\wedge r_j|$, the first two
singular values are comparable to $|r_i|$ and that area
divided by $|r_i|$. The determinant bounds the third by
$C|r_i\wedge r_l|/|r_i|$. This proves \eqref{e:splittings}.

Choose $q$ in such an interval, with $a=t(q)$ now denoting
its time. Use the unit sphere of \emph{coordinate} covectors
$p$ at $q$ to label test rays, with tangent $k$. In a cap
of fixed positive size we can arrange that the pairing with
the first right singular direction has modulus at least
$1/2$ and that the inner product of the test and marked
three-velocities is at most $1/2$. Use one of the two
opposite caps in \eqref{e:splittings}. Writing $V$ for the
marked tangent, we have
\begin{equation}\label{e:frequency}
 |k\cdot V|\ \gtrsim\
  \begin{cases}
       d_1/N&\text{for a particle},\\
       d_1d_3/N^2&\text{for light}.
  \end{cases}
\end{equation}
Indeed the particle energy in the frame is at least one,
and the light mark has $|p_\gamma|\ge c>0$ by
\eqref{e:pbound}. Both lower bounds tend to infinity by
$\alpha d_1d_2d_3=N^2$. On a fixed earlier regular slab
the frequencies are bounded uniformly in $a$, first by
\eqref{e:pbound} on the backward part in the tube and then
by compactness. The number of intersections of a test ray
there with the tuple is also uniformly bounded. On sufficiently
short time intervals both curves between two intersections
would lie in one convex normal neighborhood and coincide.

An elementary application of Sard's theorem will be useful.
The parameters on a causal geodesic at which it is reached
by a null ray from a fixed point with different direction
form a null set. In local coordinates write $X(z)$ for the
light cone map with two angular variables and affine time,
$p(z)$ for its terminal covector. At an intersection with
$\gamma(s)$, $p(z)$ annihilates $\dd X$ and pairs nontrivially
with $\dot\gamma$. Solve
\[
                   p(z)\cdot(\gamma(s)-X(z))=0
\]
for $s(z)$. All true intersections are critical points. Use
countably many such patches, including at caustics. Thus $q$
can be chosen away from the other marked lines and with
test rays in the cap missing all initial marked points.
For tangency the coincident null direction is excluded.
The assertion also works backwards from a later fixed point.

\subsection{No further intersections on the late portion}

Fix a large tube base $t_0$ well before $a$. Distinct
terminal labels of this tuple have separated tubes from
$t_0$ onwards. Use the common clock. The past of a late
point in one such tube, down to $t_0$, stays in that tube
for the inner points under consideration. We can therefore
restrict attention to the marks with the same label $o$.
Write $d(t)=\|D(t,o)\|_{\op}$. A polynomial $P(t)$ below
can increase at each occurrence. By monotonicity, the
lower bound $d(t)\ge e^{-Ct}$ and the stretched exponential
upper bound,
\begin{equation}\label{e:travelsky}
          \int_t^\infty s^j d(s)\,\dd s\le P_j(t)d(t).
\end{equation}
Split at a sufficiently large power of $t$. Thus
$|x(t)-o|\le P(t)d(t)$ on a curve tending to $o$, by
backward integration with $|\partial D|=\cE$. This holds
also back from $b$ if $|x(b)-o|\le P(b)d(b)$, increasing
the polynomial. One has $D(t,x)=D(t,o)+\cE(t)d(t)$ on
these paths and their straight connections.

Consider light with $|p|\asymp1$ and
$|D p|\ge t^{-M}d(t)$ for fixed $M$. The Hessian blocks
of $L=|Dp|$ satisfy
\begin{equation}\label{e:hesslight}
   0\le A=L_{pp}\le P(t)d(t)I,\qquad
    J=L_{px}=\cE(t),\qquad |C|=|L_{xx}|\le|\cE(t)|/d(t)
\end{equation}
by two differentiations. For variations $w,z$ of position
and momentum,
\begin{equation}\label{e:lightdiff}
 \begin{aligned}
   w'&=Jw+Az,\qquad z'=-Cw-J^t z,\\
   (w\cdot z)'&=z^t A z-w^t Cw .
 \end{aligned}
\end{equation}
On a segment with $w$ zero at both ends put
$I=\int z^t A z\,\dd t$. Integrating backwards using
$|Az|^2\le\|A\|_{\op}z^t A z$ and \eqref{e:travelsky} gives
\[
    |w(t)|^2\le P(t)d(t)I,\qquad
    I=\int w^t Cw\,\dd t\le |\cE(t_0)| I .
\]
Thus $I=0$ and $w=0$. The variation $z$ is a constant
multiple of the momentum by $\ker L_{pp}=\mathbb R p$.

At the integers $l$ from $\lfloor t_0\rfloor$ to
$\lceil a\rceil+1$ let $e_l$ be a first right singular
direction at $(l,o)$. Remove the bands
$|p\cdot e_l|\le 2l^{-M}$ for fixed $M>3$. Their total
area is small for large $t_0$. We retain a ball of radius
$c a^{-M}$ in the cap with $|p\cdot e_l|>l^{-M}$ throughout.
Thus \eqref{e:hesslight}, with a larger exponent, applies
on the backward rays from the event down to $t_0$.
Use the position bound after \eqref{e:travelsky}, the
momentum change $\cE(t)$ from $a$ back to $t$, and the
bounded $G$ between integers. These choices hold on a
small closed interval of emission times about $a$, missing
the other marked lines.

\subsection{Escaping a closed set of ends}

We show that some open set of emission times and angles
in this product misses the marked lines after emission
and stays away from the late tubes of the compact label
set $E$. The only topological condition on $E$ will be
empty interior. We use the latest event from which a
given label can be reached.

In the chart containing $o$, choose $\theta<\eta<\rho_1$ and put
\[
 U(t)=\bigcup_{y\in E}
       \overline B\big(y,e^{-2m_y(t)^\eta}\big).
\]
Use the portion of $E$ in this chart. Every mark there
is well inside $U(t)$ by \eqref{e:travelsky}. Extend
$\chi D$ by zero in the labels, using a smooth spatial
cutoff $0\le\chi\le1$ equal to one on a neighbourhood
of these sets, supported in the tubes and satisfying
\[
       |\chi D|+|\partial(\chi D)|=\cE(t).
\]
Indeed, at integer $l$ group centers by
$n=\lfloor m_y(l)\rfloor$ and use balls of radius
$e^{-3n^\eta/2}$ with centers on a maximal net at one
tenth this radius. Use cutoffs equal to one on half
the balls, saturate the sum smoothly at one and use a
time partition on $|t-l|<1$. There is bounded overlap
at each $n$, and $n\le Cl$. The derivatives cost
$O(e^{2n^\eta})$ on each group, absorbed by \eqref{e:est}.

For $s$ in the emission interval consider the endpoints
$Y=x(\infty)$ of
\[
 x(s)=x_\gamma(s),\qquad
           \dot x=(\chi D)^t u,\qquad |u|\le1 .
\]
The pairs $(s,Y)$ form a compact set. Indeed bounded
measurable controls have weak star convergent subsequences,
the paths converge along a subsequence on compact time
intervals by the integral equation, and the travel tails
are uniformly small. Fixing a control from any finite time
onwards maps positions there diffeomorphically onto the
limiting positions, by the integrable derivative bound
and the backwards equation.

Fix a unit covector $p_*$ at the center of the retained
angular ball. At $s=a$ maximize $p_*\cdot Y$.
Every maximizing path has a covector $p$ satisfying
\begin{equation}\label{e:skysupport}
    \dot p=-(\partial_x((\chi D)^t u))^t p,\quad
    p(\infty)=p_*,\qquad u\cdot(\chi D)p=|(\chi D)p| .
\end{equation}
Indeed vary $u$ towards any other control $v$. Pairing
the linearized equation with this adjoint gives
\[
  p_*\cdot\delta Y=\int_s^\infty (v-u)\cdot(\chi D)p\,\dd t
                    \le0 .
\]
The derivative passes to the limit by the integrable
bounds. This proves \eqref{e:skysupport} almost everywhere.
In particular the path starts as a null geodesic, with
$p(a)=p_*+\cE(a)$ strictly inside the angular ball after
normalization.

Choose one maximizing endpoint $Y_0$. It cannot be reached
from a later emission in the interval. Prepending the
marked segment would give a maximizing path with the
wrong initial velocity. From each earlier emission $Y_0$
is an interior point of the reachable set. Indeed the
marked segment followed by the chosen ray admits a
timelike shortcut by transversality. This gives an open
set of reachable positions shortly after $a$ on the
plateau of $\chi$, and we can use the fixed remaining
control. Hence for $Y$ near $Y_0$ there is a latest
emission $s(Y)$ in the interior of the interval, with
$s(Y)\to a$ by compactness.

Every latest path satisfies \eqref{e:skysupport} for
some unit terminal covector in place of $p_*$. Otherwise
the derivatives $\delta Y$ for controls varied towards
$v$ contain zero in the interior of their convex hull,
by separation. Use finitely many such controls and a
positive combination of their derivatives giving zero.
At small positive multiples of these coefficients the
endpoint error is of smaller order, with differential
onto. The inverse function theorem corrects the error
while keeping the coefficients positive with sum less
than one. The same is possible starting slightly later,
a contradiction. Here the endpoint and its coefficient
derivatives are continuous in the starting time by the
integrable bounds, restricting the same controls.

Thus each latest path is determined by its initial
direction, since \eqref{e:skysupport} is Hamilton's
equation for $\chi|Dp|$, extended by zero, smooth for
$p\ne0$. For $Y$ close enough to $Y_0$ all such directions
are in the retained ball. Otherwise a limiting path by
compactness would maximize at $a$ with initial direction
outside it, using smooth dependence on a short initial
segment. The timelike shortcut now proves lower
semicontinuity of $s(Y)$ at every such $Y$, and compactness
gives upper semicontinuity.

Take an open ball of these $Y$ disjoint from $E$. The
latest paths must leave $U(t)$ in finite time. Up to
their first departure they are actual light rays. For
fixed $s(Y)$ each other marked line can intercept at
most one such direction before or at departure. Indeed
if two rays meet it at different times, follow the first
to the earlier meeting and the mark to the later one.
A corner gives a timelike shortcut to the second path,
allowing later emission. For equal meeting times join
the first ray to the continuation of the second, again
with a corner. All these changes are on the plateau.
Tangency would imply coincidence with the mark, excluded
at emission. The same argument applies to a return to
$\gamma$ itself.

Consequently some latest path misses all the marked lines
through departure. Otherwise the continuous real function
$s(Y)$ on a ball would have fibers of uniformly bounded
finite size. This is impossible by joining two points
with distinct values by arbitrarily many arcs disjoint
except at the endpoints. Continue the chosen ray slightly
to a time $b$ still on the plateau with $x(b)\notin U(b)$.
This exclusion persists on an open set of angles and
emission times. It precludes any later meeting with a
mark or entry into $U(t)$ at arbitrarily late times.
Indeed pulling back from a mark at $t>b$ gives distance
at $b$ at most $P(b)d_y(b)$ from its center $y$. Pulling
back from a ball of $U(t)$ adds at most twice its radius,
by \eqref{e:travelsky} and $|\partial D|=\cE$ on the
larger tubes. This tends uniformly to zero as $t\to\infty$.
The common clock separates the other charts.

Finally choose the emission time also satisfying the Sard
exclusions above. Between $t_0$ and emission, meetings
are isolated in angle and time. The two angular variations
are independent by \eqref{e:lightdiff} and annihilated
by the arriving covector by first variation. The relative
time derivative pairs nontrivially with it. Thus we can
remove the meetings on this compact portion too, using
local convexity near emission. Shrinking the choices
gives strict separation also for nearby marks and events.

\subsection{The magnification on an earlier return}

From $\Sigma$ to the fixed tube base, intersections with
the tuple on one ray are finite and nontangent. Near each
one, one spatial component of the separation determines a
smooth candidate meeting time by the implicit function
theorem. Actual meeting is closed there. Thus on a smaller
open subcap each candidate either disappears or is a meeting
for the entire subcap. No new intersections appear by
compactness. For a meeting on the entire subcap the event
$q'$ is fixed. Indeed the angular variation is orthogonal
to the ray, whereas the velocity of the mark pairs nontrivially
with it, so the parameter on the marked line has zero
differential.

The screen of the test ray is $k^\perp/\mathbb R k$ with
its positive definite metric. A displacement in the screen
at $q$ gives a screen displacement at $q'$ by Jacobi
propagation with zero initial covariant velocity variation.
Write $A_{q'}$ for this map. We claim it is invertible and
nonconformal. To check this, first vary the initial covector
at $q$, including affine scale, keeping $q$ fixed. In
\eqref{e:lightdiff} one has $w(a)=0$, and on $[t_0,a]$
\[
   |w(t)|\le P(t)d(t)\sup_{[t,a]}|z|,\qquad
   |z(t)-z(a)|\le|\cE(t)|\sup_{[t,a]}|z|.
\]
Use \eqref{e:travelsky} first for $w$ then the factor
$d^{-1}$ in the equation for $z$. Thus the map from $z(a)$
to the full variation at $t_0$ is bounded above and below
uniformly. The same holds on a regular slice through $q'$
by the flow and inverse flow on a compact slab. There the
position variation is zero. The resulting map between
three-dimensional covector variations preserves the lines
of radial variations and induces a map of bounded condition
number on the quotients. In an orthonormal frame at $q'$
the latter norm is the screen norm, up to bounded factors.

At $q$ the map from the unit covector sphere to the
covariant velocity variation on the screen is
\[
            N^{-1}\operatorname{pr}_{(Dp)^\perp} D|_{p^\perp}.
\]
Without $N^{-1}$ its singular values are comparable with
$d_2,d_3$. The inverse is the corresponding projection of
$D^{-1}$ and the product of the singular values is
$|\det D|/|Dp|$. For a lower bound $d_2$ on the larger one,
take a unit vector in the first two right singular directions
whose image is perpendicular to $Dp$, then remove its
component along $p$. By \eqref{e:splittings} the condition
number tends to infinity.

In parallel screens write the Jacobi propagator from $q$ to
$q'$ in blocks $\left(\begin{smallmatrix}A_{q'}&B_1\\
C_1&F_1\end{smallmatrix}\right)$. It is symplectic by
curvature symmetry. The open family of common endpoints
gives $B_1=0$, hence $A_{q'}=F_1^{-t}$. Changes of endpoint
affine parameter do not affect either screen component.
The map $F_1$ compares precisely the angular differentials
computed above. Thus its condition number, and that of
$A_{q'}$, tend to infinity. Taking $q$ sufficiently late
proves the claim simultaneously at all earlier meetings.

\subsection{Displacement off the marked lines}

Let $E_Q=(\mathbb R k+\mathbb R V)^\perp$ at any meeting $Q$
with marked tangent $V$. This plane represents the screen
isometrically. At $q$ displace the initial point by
$w\in E_q$ and parallel transport $k$ to it, using the
exponential map. Near each meeting adjust the two line
parameters so the difference of the points has zero component
in the original Lorentz plane of $k,V$. This is possible
by transversality. The remaining displacement of the test
ray from the marked line is
\begin{equation}\label{e:impact}
       b_q(w)=w+O(|w|^2),\qquad
       b_{q'}(w)=A_{q'}w+O(|w|^2).
\end{equation}
Indeed the variation is orthogonal to $k$, so adjustment
along the marked line is zero to first order. Compactness
and invertibility ensure that small nonzero displacements
miss every mark.

We can choose two distinct events $q$ on each mark in
one sufficiently short interval of \eqref{e:splittings}.
For a Jacobi field $J$ not everywhere tangent to that mark,
at one of the two events an allowed direction has
$\operatorname{pr}_{E_q}J\ne0$. Otherwise $J$ is parallel
to $V$ at both events, since the intersection of the
planes spanned by $V,k$ for an open set of $k$ is just
$\mathbb R V$. The Jacobi equation modulo $V$ is a linear
second order system. Zero endpoint values on a sufficiently
short interval force the solution there to vanish and
hence to vanish identically. The events can be chosen
before the Jacobi field is given.
\section{Separating the ray endpoints from the data to be kept}
\label{s:discs}

The rays will carry waves with Cauchy data near their
intersections with $\Sigma_B$. These points must lie outside
the retained regions and off the light cones of the emission
points. We arrange this on one surface even for a compact set
of tuples. A ray for one tuple only has to avoid the cones
belonging to that tuple.

\subsection{A finite selection of neighborhoods}

We describe the choices for two types of tests on a tuple.
In the first, take a nonzero collection of initial phase
variations modulo radial momentum variations of light.
A representative gives Jacobi fields along the marks.
If one of these fields were everywhere tangent, it would
vanish initially by transversality to $\Sigma$. Its covariant
velocity variation would be proportional to the velocity,
hence zero for a particle by normalization and radial for
light. Thus we can use the nonzero projection at $q$ in
Section~\ref{s:sky}. In the second test give real coefficients
$c_j$ to the marks, at least one nonzero. At a selected $j$
with $|c_j|\ge c_*\max_l|c_l|$ and fixed $c_*>0$ require
\begin{equation}\label{e:dominate}
          |k\cdot V_j|(q)>
          2 c_*^{-1}\sum_{Q\ne q}|k\cdot V_{j(Q)}|(Q) .
\end{equation}
Here $j(Q)$ indexes the mark at an earlier meeting. We can
also require this for any specified member of the tuple,
by \eqref{e:frequency} and the earlier uniform bound.

For the first test take the unit sphere in a smooth
complement of the radial directions. For the second we can
take each mark in turn. These parameter sets over the given
compact families are compact in finitely many charts. For
each test take a ray and shrink its open set of directions
as above. The essential properties persist on a neighborhood
of the tuple, event parameter, test and angle. To explain
the earlier intersections, on nearby rays every such
intersection is in one of the old candidate neighborhoods,
with the same transversality. The map of screen displacements
with zero initial covariant velocity variation remains
invertible and nonconformal by continuity, whether or not
there is refocusing on the whole nearby cap. Keep a strict
margin in \eqref{e:dominate} by bounding all the candidate
frequencies. The late exclusions persist by the limit
argument in Section~\ref{s:sky}. One can postpone the last
shrinking to an open cap with common earlier intersections
until the surface has been fixed. Take a finite subcover,
using smaller compact neighborhoods in these open choices.

\subsection{One level of the light speed}

First construct a surface $\Sigma_{B,0}$. In each chart
write $E$ for the compact set of retained labels. For a
large fixed integer $R$ use the level
\[
          m_F(t,x)=-\tfrac12\log\tr(DD^t)=R .
\]
On the tubes $\partial_t m_F\ge c t^{-b}$ by the frame
equation while $|\cD m_F|\le C|\partial D|=\cE(t)$.
In particular $m_F$ increases strictly along causal arcs.
Over the $10a_R$ neighbourhood of $E$ the level is a
smooth spacelike graph. Indeed at a nearest label take
times with $m_o=R/C,CR$ for a sufficiently large fixed
$C$. The vertical interval lies in the tube throughout
and $m_F$ crosses $R$ there by \eqref{e:est}. The times
tend uniformly to infinity and cost at most powers of $R$.

Retain the graph over a compact smooth neighbourhood of
$E$, containing its $w_R$ neighbourhood and lying within
distance $3a_R$. Under \eqref{e:grid} take rounded inner
cubes, at distance at least $8w_R$ from the faces and
keeping the sets at distance at least $10w_R$. Leave a
collar around the retained regions on the same graph.
All marks pass through the interiors. Indeed their
positions at the level are within $O(e^{-cR})$ of their
labels by the travel estimate. This leaves room for
the support enlargements \eqref{e:enlarge} from sufficiently
late entrances, which meet the graph at $m_o\asymp R$.
The graph with its collar is acausal. The past from any
of its points stays in the tube back to the common base,
where different charts are already separated. An earlier
meeting on the graph would violate monotonicity of $m_F$,
and a curve going further back cannot return by the
common clock argument in Section~\ref{s:common}.

For large $R$ all the chosen compact test families miss
this graph, including the collar. Indeed it lies in $U(t)$
of Section~\ref{s:sky} since $\eta<\rho_1$ and $m_o\asymp R$.
Extend to a Cauchy surface by
\cite{BS}, beyond the compact earlier portions containing
all chosen events. This is possible by uniform escape,
applying the theorem to the future of a regular Cauchy
slice. Each connected component of the open exterior
on a component carrying marks meets a collar. Thus the
test footprints in that component can be joined in the
exterior to a small root cube in the collar, still inside
the regular tube.

All return estimates apply to these regions. One may
first return to the earlier constant time base by
Lemma~\ref{l:return} and restrict to the graph, with only
a fixed finite slab cost. If $J_0,\widetilde J_0$ are the
phase maps from that base to the graph for the reference
and returned metrics, respectively, a correction $\Xi$
taking a returned phase to its reference prediction
becomes $J_0\Xi\widetilde J_0^{-1}$ here. Both slab maps
preserve phase volume and are close in all required orders.
Once the returning data are fixed in the retained regions,
changes in the exterior leave the future comparisons
unchanged by domain of dependence.

\subsection{A timelike curvature gradient}

At each sufficiently late point of the tubes at least one
of $V,\Re\mathfrak S,\Im\mathfrak S$ in \eqref{e:record}
has timelike gradient. In fact the spatial derivatives in
$D$ are $\cE$ by \eqref{e:est} and the polynomial lower bound
on $|\tr(N^2\cW)^2|$ proved after \eqref{e:ending-read}.
On a transition where $\sech w\ge t^{-A}$, $A>0$ fixed,
use the ratio $\mu$ there. The model index is
\[
          \frac{27\mu^2(1+\mu)^2}{4(1+\mu+\mu^2)^3}.
\]
The derivative of this function has only real zeros.
Both $|\Im\mu|$ and $|\mu'|$ have inverse power lower bounds,
so the same holds for $|\partial_t\mathfrak S|$ by the
differentiated comparison. On the rest, taking $A$
sufficiently large, $\partial_t V=h+o(h)$ follows from the
free matrix estimate through one derivative. Thus every
local Killing field is spacelike wherever nonzero on these
cubes, since it annihilates the curvature scalars.

\subsection{Avoiding the initial light cones}

We make a small graph change of $\Sigma_{B,0}$ away from
the retained regions. In each local choice above take
$m>D$, where $D=6k$ bounds the dimension of the tuple
parameters. Choose $m$ test rays in the event interval and
angular cap with distinct footprints on $\Sigma_{B,0}$.
Indeed after choosing finitely many, apply the Sard argument
in Section~\ref{s:sky} backwards from their footprints to
avoid them by varying the event. Continue the choices
smoothly in local tuple coordinates by fixing the event
parameters and angles in local frames. Shrink neighborhoods
and take a finite subcover once more, so the $m$ footprints
of each choice stay in pairwise disjoint open sets.

Give each of the $m$ sets its own graph height $a_i$ with
a cutoff identically one around the corresponding footprints
and zero near the other $m-1$. Sum these graph changes for
all choices, allowing overlap between different choices.
Use a sufficiently small common open box of parameters to
preserve all margins and the Cauchy property. Write $b$
for all other parameters in considering one choice. Each
intersection $Y_i(z,a_i,b)$ with the graph has derivative
in $a_i$ a nonzero multiple of the ray tangent, where $z$
is the tuple.

Suppose the $i$th footprint lies on the cone from one of
the marked emission points. Write the cone as
$X_i(z,\vartheta_i)$, with terminal covector
$p_i(z,\vartheta_i)$ and three parameters $\vartheta_i$
of direction and affine time. At the meeting,
\[
     p_i\cdot\partial_{a_i}Y_i\ne0,\qquad
                       p_i\cdot\partial_{\vartheta_i}X_i=0 .
\]
The first assertion uses that the test ray itself misses
the emission point. Solve $p_i\cdot(Y_i-X_i)=0$ locally as
$a_i=f_i(z,\vartheta_i,b)$. At all true meetings
$\partial_{\vartheta_i} f_i=0$. Thus simultaneous failure
at all $m$ footprints gives a critical value of the map
\[
          (z,\vartheta_1,\ldots,\vartheta_m,b)
                           \longmapsto(f_1,\ldots,f_m,b).
\]
The rank there is at most $D+\dim b<m+\dim b$. Use Sard's
theorem on open parameter charts, allowing countably many
local inversions and the finitely many choices of initial
points. Almost every graph works for every tuple in each
choice. The initial cones on the resulting $\Sigma_B$ are
compact images of direction spheres. Hence we can still use
an open cap at the successful event, and arrange the common
earlier intersections as in Section~\ref{s:sky}. This
finishes the geometric choices.
\section{The quadratic response of a gravitational wave}
\label{s:beams}

From now on the slab between $\Sigma$ and $\Sigma_B$ is
fixed and regular. All the frequency limits in the proof
concern variations at its given smooth vacuum metric. We
measure a Taylor coefficient, with no factor of two in the
quadratic term.

\subsection{Variables on the slab}

Near $\Sigma_B$ prescribe the spatial metric, its momentum
density, lapse and shift. Determine the metric derivatives
normal to $\Sigma_B$ by the second fundamental form and
the wave map condition, with the reference metric as target.
Evolve towards $\Sigma$ by the reduced Ricci equation
\[
 \Ric^H(\hat\g)=\Ric(\hat\g)-\tfrac12\mathcal L_{C(\hat\g)}\hat\g=0,
 \qquad C^a=\hat\g^{bc}(\hat\Gamma^a_{bc}-\Gamma^a_{bc}).
\]
Here $H$ as superscript denotes the harmonic reduction.
Temporarily allow constraint errors. If the constraints
hold, the normal derivative of $C$ vanishes initially and
the Bianchi identity gives $C=0$. The metric is then vacuum.

At $\Sigma$ use fixed Gaussian coordinates of the reference
metric. We may hold the starting slice fixed or solve for a
graph of prescribed nearby constant mean curvature as in
\eqref{e:jacobi}. All readings below are $C^4$ in the data
and the finite dimensional parameters in sufficiently high
finite Sobolev orders. To see the order convention, vary
the reduced equation successively, keeping its linearization
on the left. Products on the right require at most two more
derivatives of lower variations. The difference quotient
equations and the linearized energy estimate give each
derivative with, for example, two further orders reserved
per differentiation. Use the same argument with additional
orders for finite jets and restriction to the slices, then
the elliptic implicit function theorem for the graph and
the ordinary differential equations of the geodesic flow.
Only a fixed number of derivatives is needed on this slab.

For each mark use coordinates $\Delta z$ for the change of
arrival phase pulled back by the reference inverse flow.
Use the pairing $\omega(\Delta z,\zeta)$ with an initial
phase variation $\zeta$, where $\omega=\sum\dd x^i\wedge
\dd p_i$. For a particle also use
\begin{equation}\label{e:propertime}
                    \Delta s+p_B\cdot\Delta x_B ,
\end{equation}
with $s$ proper time and $p_B$ the reference arrival
covector. These readings are coordinates on the target
near the reference. At fixed initial mark and fixed slices
the Hamiltonian for the linearized change pulled back to
$\Sigma$ under a spacetime metric variation $b$ is
\begin{equation}\label{e:action}
                  I_\gamma(b)=-\tfrac12\int_\gamma b(V,V)\,\dd s ,
\end{equation}
where $s$ is affine time for light. Indeed solving the mass
shell for the negative temporal covector gives variation
$-b(V,V)/(2V^t)$ in a regular time coordinate. Pull back
by the reference flow and integrate to get \eqref{e:action}.
Thus the phase pairing to first order is the initial phase
derivative $\dd I_\gamma(b)[\zeta]$. The first variation
of \eqref{e:propertime} is $I_\gamma(b)$ by the endpoint
formula. A change of starting graph adds the initial endpoint
term $\g(V,\Delta X_\Sigma)$ to this last variation.
For light, variation along $\zeta=(0,c p)$ gives
$c I_\gamma(b)$ by homogeneity. An initial displacement
adds $c\,\g(V,\Delta X_\Sigma)$ to this pairing, by the
null action formula. Neither endpoint formula has a term
from changing the initial velocity alone.

\subsection{A linear wave in any thin ray neighborhood}

Take a test null geodesic $\alpha$ with affine tangent $k$,
disjoint from the marked lines and with the endpoint
properties of Section~\ref{s:discs}. We will later move it
close to a meeting. For an arbitrarily large frequency
$\Lambda$ there are smooth real directions in the data on
$\Sigma_B$ supported in any prescribed neighborhood of
the footprint. Their linear reduced solutions $h$ are
concentrated along $\alpha$. We describe the construction
to specify the gauge and normalization.

Write $P$ for the linearization of $\Ric^H$, so
\[
            P h=-\tfrac12(\Box h+2\operatorname{Rm}\cdot h)
\]
with the curvature action of the linearized Ricci equation.
The linear gauge vector is the divergence of the trace
reversal $\bar h=h-\g\tr_{\g}h/2$. The contracted Bianchi
identity gives
$\Div\overline{P h}=-\Box\Div\bar h/2$ in vacuum, as in
\cite{FH}. Use a Gaussian beam of the form
\begin{equation}\label{e:beam}
       \Lambda^{-1/4}\Re\left(e^{i\Lambda\phi}
                     \sum_{j=0}^J\Lambda^{-j}B_j\right).
\end{equation}
The phase has value zero and differential $k^\flat$ on the
ray and solves the eikonal equation to high transverse order.
In coordinates on a spacelike section start with positive
imaginary spatial Hessian $I$ and real Hessian zero. Along
the ray transport the complex graph of phase derivatives by
the Hamiltonian flow. At the linear level the real symplectic
flow sends $(I,i I)$ to $(A,B)$ with
\[
  A^* B-B^* A=2iI,\qquad
           \Im(B A^{-1})=(A^{-1})^* A^{-1}.
\]
Thus $A$ stays invertible. Higher jets are obtained by
formally inverting the position map, using the complex
linear extensions of the real jets of the flow. The graph
is Lagrangian to every order and the time derivative of
the phase is fixed by the Hamiltonian. This yields the jets
through caustics on the whole compact interval. A smooth
transverse Taylor realization in a thin tube has
$\Im\phi\ge c|x-x_\alpha(t)|^2$.

Solve $2\nabla_{\nabla\phi}B_0+(\Box\phi) B_0=0$ in jets,
with the higher transports forced by the preceding wave
operator, obtained by substituting \eqref{e:beam}. On the
ray use a nonzero parallel symmetric trace free screen
polarization times a scalar amplitude. Impose initially
\[
  (\dd\phi)^a\bar B_{0,ab}=0,\qquad
                 i(\dd\phi)^a\bar B_{j+1,ab}=-\nabla^a\bar B_{j,ab}
\]
in spatial jets, determining normal derivatives on the right
from the transports. This is possible since contraction of
a symmetric tensor by a nonzero vector is onto, and trace
reversal is invertible. The divergence identity then
propagates the conditions. In the wave expansion of the
gauge vector the first possibly nonzero amplitude solves
homogeneous transport with zero initial jets. Repetition
gives vanishing to every required order.

Truncate in order and cut off smoothly inside the tube. In
any fixed finite norms $P h$ and the gauge error for this
approximation are $O(\Lambda^{-M})$ for any prescribed $M$
by choosing enough terms and transverse jets. Each vanishing
order supplies $\Lambda^{-1/2}$, each derivative costs at
most $\Lambda$, and the cutoff errors are exponentially
small. Use the induced linear data at $\Sigma_B$, replacing
the four remaining normal derivatives by the linear wave
map condition. This costs $O(\Lambda^{-M})$. On the fixed
slab the true linear reduced solution differs by that order
in the required norms by the wave energy, with extra orders
reserved. The linearized constraint residual also has this
smallness. In every fixed Sobolev order the data norm has a
polynomial frequency bound whose exponent can be chosen
before $M$.

\subsection{The averaged source and the constraint moments}

Normalize the scalar amplitude by a constant so that in
distributions with spacetime volume,
\begin{equation}\label{e:beamenergy}
       \nabla_a h_{ij}\nabla_b h^{ij}\ \longrightarrow\
                   k_a k_b\delta_\alpha,\qquad
          \langle\delta_\alpha,f\rangle=\int_\alpha f\,\dd\lambda ,
\end{equation}
where $\lambda$ is the affine parameter and tensor indices
in this section are spacetime indices. Indeed the three
transverse Gaussian integrations give $\Lambda^{-3/2}$,
canceling the derivative and amplitude powers. The terms
with doubled real phase vanish by integration by parts.
For the scalar transport factor $b_0$,
$|b_0|^2\sqrt{|\det\g|}\,|k^t|\,|\det A|$ is constant by
the transport equation, and $|\det A|$ is the inverse square
root of the determinant of the imaginary spatial Hessian.
This gives $\dd t/|k^t|$ along the ray, as in the energy
description of Gaussian beams \cite{GB}. On a fixed spacelike
section with its induced volume the corresponding mass at
the intersection is divided by $|k\cdot n|$, $n$ the unit
normal.

For straight variation of the data at $\Sigma_B$ write
$\hat\g=\g+s h+s^2 b+\cdots$ with $s$ now the variation
parameter. Then
\begin{equation}\label{e:ending-quadratic}
         P b=-\Ric^H_2(h,h)\ \longrightarrow\
                      \tfrac14 k^\flat\otimes k^\flat\delta_\alpha .
\end{equation}
To check the coefficient, the total derivatives of quadratic
Christoffel terms and of the second order gauge vector have
zero limit since $h\nabla h$ has transverse integral
$O(\Lambda^{-1})$. Terms involving the first gauge vector
are negligible. In the remaining quadratic expression
\[
            \Gamma^i_{ij}(h)\Gamma^j_{ab}(h)
                        -\Gamma^i_{bj}(h)\Gamma^j_{ai}(h)
\]
the $\Gamma(h)$ are linearized Christoffel symbols. Insert
a derivative in the direction $k^\flat$ and the principal
polarization. Trace freeness kills the first term, and
transversality and nullity leave just
$-\nabla_a h_{ij}\nabla_b h^{ij}/4$ in the second.
Terms vanishing to first order on the ray gain a half
power. The same computation holds on a fixed spacelike
section. A total derivative of a term with no rapid phase
costs at most $\sqrt\Lambda$ there, and the doubled phase
has nonvanishing spatial differential. This is the null
stress in the high frequency expansion \cite{Touati}, here
only at second order on a fixed background.

The second order Cauchy data for $b$ consist at most of
$h^2,h\nabla h$ terms by the data conversion and gauge
condition. They tend to zero against smooth tests, also after
tangential derivatives by integration by parts. For the
unreduced Einstein tensor the same quadratic limit as for
Ricci holds since the trace of the limit vanishes and the
first order Ricci error is negligible. With the convention
of Section~\ref{s:ending-frame} the two constraint densities are
$-2$ times the normal and mixed Einstein components times
the induced volume. Conversion to the straight variation
in metric and momentum density adds only the linearized
constraints applied to quantities of order $h^2,h\nabla h$,
which vanish against smooth tests. Hence at the footprint,
writing $k=\kappa(n+e)$, the quadratic constraint term
paired against a smooth scalar and vector $(u,X)$ has limit
\begin{equation}\label{e:momentlimit}
                           \frac{\kappa}{2}(u-X\cdot e).
\end{equation}
The vector sign changes with the second fundamental form
convention.
\section{When the wave passes close to an observer}
\label{s:grazing}

Consider the linear combination of readings given by phase
variations $\zeta_j$ and coefficients $c_j$ of
\eqref{e:propertime} for the particles. Let $J_j$ be the
Jacobi fields of the phase variations. At a meeting $Q$ use
the index $j=j(Q)$ of its marked line. All scalar products
of vectors in $E_Q$ use the positive metric there.

\begin{proposition}\label{p:grazing}
Use the displaced ray $\alpha_w$ of \eqref{e:impact}, first
fixing $w\ne0$ and sending $\Lambda$ to infinity. The
linear readings can be made smaller than any prescribed
inverse power of $\Lambda$. Their quadratic Taylor
coefficients have a limit whose given linear combination
satisfies
\begin{equation}\label{e:pole}
 Q(w)=-\frac1{8\pi}\sum_Q |k\cdot V_j|
               \frac{\langle b_Q(w),J_j(Q)\rangle}{|b_Q(w)|^2}
                           +O(1+|\log |w||)
\end{equation}
as $w\to0$. If the particle phase variations vanish and
all light phase variations are radial, $\zeta_j=(0,c_jp_j)$,
then
\begin{equation}\label{e:log}
 Q(w)=\frac{\log |w|}{8\pi}\sum_Q c_j|k\cdot V_j|+O(1).
\end{equation}
The frequencies here are taken at the undisplaced meetings.
Away from meetings and with the endpoint exclusions the
limit is smooth in the test ray. For finitely many mutually
disjoint test rays avoiding the marks, all mixed quadratic
readings tend to zero.
\end{proposition}

\subsection{The first variations at the emission points}

The linear beam is negligible to the stated precision in
a fixed neighborhood of every marked line. A return to
prescribed mean curvature also involves an elliptic
equation on $\Sigma$. Its inverse in \eqref{e:jacobi} has
smooth kernel away from the diagonal. The first variation
of the graph height is again negligible near the emission
points. More precisely, near the beam it has an expansion
with the same phase, starting with an extra $\Lambda^{-1}$
relative to \eqref{e:beam}. The change in mean curvature
costs at most one derivative of $h$. The spatial principal
symbol on $\dd_x\phi$ at the center is nonzero and stays
nonzero in a small neighborhood. Divide by it successively
and estimate the remainder by the elliptic inverse. This
gives the expansion with arbitrary prescribed finite
precision also for derivatives.

In the second variation of the graph equation the terms
other than the linear response to $b$ integrate against
smooth tests to $O(\Lambda^{-1})$. Indeed with only the
metric varying they are of types $h^2,h\nabla h$. A graph
factor can be differentiated at most twice, and the
second derivative occurs linearly. Evaluation of a metric
derivative at the moving graph can give two derivatives of
$h$ times an undifferentiated graph factor. Thus at most
one power of $\Lambda$ multiplies the product of two
beam envelopes, whose spatial integral is
$O(\Lambda^{-2})$. Since the emission points miss the beam,
the direct quadratic graph response in each required jet
there tends to zero. All products of first variations of the
flow and initial jets in the readings are negligible as well.
This proves the first order assertion and reduces the second
order readings to the linear response to $b$ in
\eqref{e:ending-quadratic}.

\subsection{Restriction of the adjoint solution to a ray}

We justify the use of the weak limit in \eqref{e:ending-quadratic}
for this response. Compose the linear reading with the
solution operator of $P$ from $\Sigma_B$ towards $\Sigma$.
It now acts on sources in the interior and Cauchy data
at $\Sigma_B$. For interior sources its wave front set,
apart from conormals to the marked lines, is contained in
the null directions propagated from the emission points
and those along the marked null geodesics themselves.

Indeed the kernel of the advanced or retarded solution
operator for a normally hyperbolic system has the diagonal
and the corresponding null bicharacteristic relation
\cite{BSt}. In the adjoint calculation propagation is
towards $\Sigma_B$. The integral \eqref{e:action} and
its derivative in initial phase have interior wave front
only conormal to the line, as in the light ray transform
\cite{LOSS}. A timelike line has no null conormal. A null
line has only the multiples of its own metric dual among
null conormals. The initial cutoff can give every light
direction at emission. The graph and jet terms are Cauchy
functionals at $\Sigma$ singular only at the same points.
One can extend the lines past $\Sigma_B$ in computing the
interior adjoint, since the later cutoff cannot propagate
back into the slab. Near the test footprint on $\Sigma_B$
the resulting Cauchy functionals have smooth kernels,
by the exclusions of Section~\ref{s:discs}. The interior
adjoint is smooth up to each boundary near the respective
test endpoint, from inside the slab.

At each interior point of $\alpha_w$ no wave front covector
annihilates the test tangent. For the null directions this
would require a parallel null direction, hence coincidence
with a marked ray or passage through an emission point.
The remaining conormals are excluded by disjointness. Thus
the adjoint admits restriction to $\alpha_w$. For clarity,
straighten this ray to $y=0$ in coordinates $(t,y)$ and
localize near a short segment. The Fourier transform of
the localized adjoint decays rapidly off a cone
$|\tau|\ge c|\xi|$, with $\tau$ dual to $t$. The
nonoscillatory terms of the source have the form
$\Lambda^{3/2}F_\Lambda(t,\sqrt\Lambda\, y)$ with uniform
smooth bounds and rapid decay in the second variable,
up to negligible errors. Their Fourier transforms are
bounded uniformly and decay to arbitrary fixed order in
$\tau$. Dominated convergence inside and outside the cone
therefore gives the pairing with the restriction.

For the doubled real phase, $\partial_t\phi(t,0)=0$ and
$\dd_y\Re\phi(t,0)\ne0$. On shrinking the patch, in the
cone and at frequencies below a small multiple of
$\Lambda$ the Fourier phase gradient has lower bound
$c'(\Lambda+|(\tau,\xi)|)$. Integration by parts costs at
most $\sqrt\Lambda$ per amplitude derivative. Elsewhere
use the rapid decay of the adjoint transform. At the
endpoints use only derivatives tangential to the sections.
This proves convergence, including vanishing of the Cauchy
terms for $b$ at $\Sigma_B$. Only finitely many estimates
are needed against the fixed distributions and one can
choose the beam orders accordingly. We have also proved
that the first variation as a functional of data at
$\Sigma_B$ is smooth near the test footprints, a fact
we shall use for the constraints.

\subsection{The logarithmic kernel}

Apply \eqref{e:action} to the solution with the limiting
source, before taking the phase derivative. Away from
small parameter neighborhoods of the meetings the
integral is smooth in both lines, including at $w=0$.
Indeed away from the diagonal the null kernel relation
has no covectors annihilating both tangents. That would
force both lines to follow the same null geodesic.
At marked initial points and test endpoints use the cone
exclusions as above. These arguments apply to parameter
derivatives by the wave front criterion for integration
in the curve parameters, with compact cutoffs. In
particular the emission jet and graph terms are smooth.
If different lines have a meeting at the same event we
compute their contributions separately.

Near one meeting retain only covectors close to the common
annihilator of $k,V_j$ on the diagonal. In all other
directions the same integration criterion gives smooth
terms. The retained covectors are spacelike since the
two tangents span a Lorentz plane. Here local elliptic
inversion gives a pseudodifferential kernel with principal
symbol $2\id/\g^{-1}(\xi,\xi)$. We give the reduction of
the integral to the common screen. Take orthonormal
coordinates at the original meeting with the first two
axes in the Lorentz plane. Write
\[
             \gamma_j(s)-\alpha_w(\lambda)=(r,b(r)),
                       \qquad r\in\mathbb R^2.
\]
Use $r$ in place of the two affine parameters. The absolute
Jacobian at the meeting is $|k\cdot V_j|$, from the Gram
determinant. Here $b(0)=-b_Q(w)$ and at the undisplaced
meeting $D_rb(0)=0$. We can also vary the initial mark.

Write $b(r)=b(0)+L(r)r$ and shift the first two Fourier
variables to $\xi_\parallel+L(r)^t\eta$, with $\eta$ the
screen covector. Integration in $r$ and the shifted
variables gives phase $b(0)\cdot\eta$ and a classical
symbol of order $-2$. Indeed after dividing the shifted
variables by $|\eta|$ we have compact angular support and
the stationary phase Hessian with two interchanged
identity blocks. Its factor $|\eta|^{-2}$ cancels the
Jacobian of the dilation. With inverse Fourier convention
$(2\pi)^{-2}$ in the two remaining variables the leading
symbol is evaluated at $r=0$, $\xi_\parallel=-L(0)^t\eta$.
The error has order $-3$, also after line parameter
derivatives of the symbol.

At the original meeting the resulting principal term is
\[
       -\frac12\cdot\frac14\cdot\frac2{|\eta|^2}
                   \frac{(k\cdot V_j)^2}{|k\cdot V_j|}
                   =-\frac{|k\cdot V_j|}{4|\eta|^2}.
\]
The first two factors come from \eqref{e:action} and
\eqref{e:ending-quadratic}. On moving the lines the numerator
changes smoothly, and the denominator uses a smoothly
varying positive quadratic form. The kernel of the high
frequency part of $|\eta|^{-2}$ in two dimensions is
$-(2\pi)^{-1}\log |b|$ up to a locally smooth function.
Use a linear change for the varying form. The order $-3$
remainder has bounded kernel with first derivatives
$O(1+|\log |b||)$, by summing on dyadic shells up to
$|b|^{-1}$ and integrating by parts beyond.

Consequently the contribution to the action is
\[
                  \frac{|k\cdot V_j|}{8\pi}\log|b_Q(w)|+O(1).
\]
In taking its derivative use the symbol estimates just
proved. The variation of the test displacement from the
mark is $-\operatorname{pr}_{E_Q}J_j(Q)+O(|w|)$.
Differentiation of the smooth coefficients costs at most
a logarithm. This gives \eqref{e:pole}. Radial variation
on light multiplies the action by $c_j$, while the
particle time reading already uses the action itself.
Now \eqref{e:impact} gives \eqref{e:log}.

Finally cut off the beams in disjoint tubes when using
finitely many disjoint rays. All mixed sources and data
are negligible to the needed order by the linear wave
estimate and the localization of the first graph response.
This proves Proposition~\ref{p:grazing}.
\section{The constraints outside the retained regions}
\label{s:ending-exterior}

We can now change arrivals without changing the given late
data near the observers. We first reduce the exterior
constraint problem to finitely many scalar equations. We
will keep these equations together with the readings in
testing the effect of the waves.

\subsection{Supported variations}

Work on $\Sigma_B$ with $(g,\pi)$ denoting the spatial
metric and momentum density
$\pi=\sqrt{\det g}\,(K^i{}_j-(\tr K)I)g^{-1}$ in mixed
matrix notation. The constraints used in
\eqref{e:momentlimit} are
\begin{equation}\label{e:ending-ADM}
\begin{aligned}
 \mathcal H&=\frac{\tr((\pi g)^2)-(\tr(\pi g))^2/2}
                     {\sqrt{\det g}}-\sqrt{\det g}\,\Scal_g,\\
 \mathcal M_i&=\pi^{ab}\partial_i g_{ab}
                       -2\partial_a(\pi^{ab}g_{bi}).
\end{aligned}
\end{equation}
Denote their joint linearization by $P_i$ when working in
a cube $A_i$ below. Use full-space Sobolev spaces with
support in this closed cube,
\[
      \mathcal X_s=H^{s+2}_{A_i}\times H^{s+1}_{A_i},
                \qquad \mathcal Y_s=H^s_{A_i},
\]
with tensor multiplicities. Use $s$ sufficiently large for
the slab and all prescribed orders. The lapse and shift
can be varied as well in $H^{s+2}_{A_i}$.

In each relevant component use the root cube $A$
of Section~\ref{s:discs}. Use chains of small cubes in
the open exterior of the retained regions from the selected
test footprints to this root, with consecutive interiors
overlapping. We need only finitely many, by the compact
choices of test patches, with room for small variations.
Equivalently one can cover a compact connected neighborhood
of paths and footprints by small cubes and take a tree
of overlaps. We arrange that each child contains a ball
in its overlap with its parent, of fixed relative radius.
Indeed take the cubes sufficiently small along finitely
many compact paths and a finite open cover of the patches,
using subdivisions with bounded coordinate changes on a
compact atlas.

We give the local linear inverse for this tree.
On each child take the ten moments $\Lambda_i$ consisting
of scalar integrals against affine functions and momentum
integrals against Euclidean translations and rotations.
They have a smooth right inverse $\iota_i$ supported in
the overlap ball by independence on any open ball. Normalize
length and coordinates to a fixed cube with center metric
$I$. Then the data tend to $(I,0)$ as the cube size tends
to zero, with one power of length multiplying the second
fundamental form. For the flat linearization
\[
 L_{\rm fl}(u,v)=\left(\partial_a\partial_b
                  (\delta_{ab}\tr u-u_{ab}),-2\partial_a v_{ab}\right)
\]
there is a bounded supported operator
$B_i:\mathcal Y_s\to\mathcal X_s$ with
$L_{\rm fl} B_i=I-\iota_i\Lambda_i$. To see this remove
the moments and use the divergence inverse $\mathcal B$
of \articlelink{\cite[(21.5)]{OI}}{\eqref{e:regularity-bog}}. On a scalar source use it twice.
After the first application the integrals of the vector
components vanish by the affine moments. Symmetrize the
result and solve for $(\tr u)I-u$. On a momentum source
$g_b$ put
\[
 U_{ab}=\mathcal B_a(-g_b/2),\qquad W_{ab}=U_{[ab]},\qquad
 T_{cab}=\mathcal B_c W_{ab},\qquad
 v_{ab}=U_{(ab)}-\partial_c(T_{abc}+T_{bac}).
\]
The rotation moments give $\int W_{ab}=0$ and antisymmetry
gives $\partial_a v_{ab}=\partial_a U_{ab}$. Each
$\mathcal B$ gains one derivative. With uniform choices
of overlap balls the bounds are uniform in normalized
units. Therefore for small cubes
\begin{equation}\label{e:child}
   Q_i=B_i[I+(P_i-L_{\rm fl}) B_i]^{-1},\qquad
   P_i Q_i f=f-\iota_i\Lambda_i[I+(P_i-L_{\rm fl}) B_i]^{-1}f .
\end{equation}

On the root use the same ten moments with $\iota_A$
supported in a fixed interior ball of the normalized
cube. Put $\mathcal P_A=I-\iota_A\Lambda_A$. Formula
\eqref{e:child} gives directly
\begin{equation}\label{e:root}
              \mathcal P_A P_A Q_A=\mathcal P_A .
\end{equation}

\subsection{Moving sources along the tree}

Use direct sums of the spaces on the cubes, adding the
variations to obtain actual data. In a fixed order of
addition use the difference of \eqref{e:ending-ADM} before and
after each addition, with the new value first, as equation
on that cube. Each difference has the stated support. For
each child add a variable $a_i\in\mathbb R^{10}$ and put
$+\iota_i a_i$ in its equation and $-\iota_i a_i$ in its
parent's equation, converting the densities between the
two coordinate and length units. Denote this map by
$\mathcal F$. The added terms cancel upon summation, so
$\mathcal F=0$ gives the exterior vacuum constraints. The
prescribed vacuum change $b$ in the retained regions is independent
of these equations.

Let $\mathcal P$ use $\mathcal P_A$ on the roots and the
identity everywhere else. Then $\mathcal P D\mathcal F(0)$
has a bounded right inverse $R$ on $\ran\mathcal P$.
Start at the leaves. On each child use \eqref{e:child}
and fill the missing source with $a_i$, adding the
corresponding request to the parent. Finish with
\eqref{e:root}. All changes of units are now fixed.
Consequently $D\mathcal F(0)$ has closed image of finite
codimension. The same is true on adjoining any finite list
of readings to $\mathcal F$. Indeed solve the projected
part first and take the image of its kernel in the
remaining finite space of moments and readings. This
gives a bounded right inverse on the image and a complement
in the finite space.

These inverses preserve smoothness. In the finite space
one can choose smooth preimages using density in the
projected kernel, by applying $I-R\mathcal P D\mathcal F(0)$
to smooth approximations. The same holds for the full
kernel. We will use the corresponding nonlinear elimination.
For $v$ in the projected kernel solve
\[
       u=v-R\mathcal P\{\mathcal F(u)-D\mathcal F(0)u\}.
\]
This is a contraction in a small ball. The other image
equations use just the finite dimensional implicit function
theorem on smooth directions. The correction is quadratic
when starting in the full kernel at zero target.

For smooth finite parameter inputs the solved data are
smooth. Here are details for the supported operators when
different charts occur. Conjugate by the flows of smooth
vector fields on the surface. With smooth cutoffs on
slightly larger patches the kernel of $\mathcal B$ is,
up to sign,
\[
           (x-y)\int_1^\infty \rho(y+r(x-y))r^2\,\dd r ,
\]
with a fixed interior smooth bump $\rho$. Near the diagonal
it is $|x-y|^{-2}$ times a smooth function of position,
direction and radius. This description persists under
conjugation, smoothly in the parameters. On a shell
$|x-y|\asymp2^{-l}$ the Fourier transform in $x-y$ with
any fixed base derivatives has bounds
$C_N 2^{-l}(1+2^{-l}|\xi|)^{-N}$. Sum the shells and
Fourier transform also in the base to obtain
$C_N(1+|\xi|)^{-1}(1+|\zeta|)^{-N}$ with $\zeta$ dual
to the base. Convolution proves smooth dependence in
operator norm with the one derivative gain.

The differential operators, moments and compositions in
\eqref{e:child} and \eqref{e:root} have the same conjugation
property in their indicated orders. Extend the operators to full spaces
with cutoffs equal to one on neighborhoods of the supports,
using the small coefficient errors on slightly larger cubes
for the Neumann inverses. The contraction still works there.
The implicit function theorem after conjugation proves
smoothness along all the flows, hence spatial smoothness.
The projected equation involves no propagation across the
slab. Once the data are smooth the remaining finite
parameter maps are smooth by the wave and graph equations.
\section{Prescribing the arrivals of a finite tuple}
\label{s:signs}

Let $\mathcal R$ denote all phase and time readings of the
tuple, centered at the reference, using the coordinates in
Section~\ref{s:beams}. We allow one more real parameter.
For unrestricted data translate the initial surface a
constant small amount along the reference normals. To keep
mean curvature $H_0\ne0$ use instead a parameter $\lambda$
near one. In the unscaled solution solve for a graph with
mean curvature $\lambda H_0$, then rescale the spacetime
metric by $\lambda^2$. Evaluate the readings before this
last operation, with initial data for the marks determined
after it. In unscaled units this means dividing initial
particle covectors by $\lambda$ and keeping light covectors.
Indeed proper time and particle covectors scale by $\lambda$.
For light we can multiply the affine tangent by
$\lambda^{-2}$ and preserve the covector.

Write $\varphi$ for the derivative of the normal displacement
of the starting point with respect to this real parameter
alone. In the first case it is one. In the second,
\[
                 (-\Delta_{\gamma_0}+|K_0|^2)\varphi=-H_0 .
\]
It has one strict sign by the maximum principle. Its value
is fixed on $\Sigma$ independently of the choice of
$\Sigma_B$.

\subsection{The dual equations}

Set $\mathcal G=(\mathcal F,\mathcal R)$ and write $L_1$
for its derivative at the reference with $b=0$. Let $\ell$
be a nonzero functional annihilating $\ran L_1$, written as
constraint functionals $\psi_i=(u_i,X_i)$ on the cubes and
reading coefficients $(\zeta,c)$ as in
Proposition~\ref{p:grazing}. At each test footprint in a
cube interior $\psi_i$ is smooth locally. Indeed
\[
             P_i^*\psi_i=-(D_i\mathcal R)^*(\zeta,c)
\]
there, with $D_i$ denoting variation of the spatial data
on the cube. The right side is smooth by
Section~\ref{s:grazing}. On the left differentiate the
momentum variation equation once. The resulting second
order system has principal parts in orthonormal coordinates,
up to invertible factors,
\[
       (\delta_{ab}\Delta-\partial_a\partial_b)u_i,
               \qquad \partial_l(\partial_a X_{i,b}+\partial_b X_{i,a}).
\]
The joint symbol is injective away from zero. Composing
with the formal adjoint gives interior elliptic regularity.
For a pure constraint functional this holds everywhere
in the interiors.

Use a beam direction $v_\Lambda$ in just the cube at the
chosen footprint. Write $\mathcal G_2$ for the quadratic
Taylor coefficient. By \eqref{e:momentlimit} and
Proposition~\ref{p:grazing},
\begin{equation}\label{e:both}
          \lim_{\Lambda\to\infty}\ell\mathcal G_2(v_\Lambda)
                    =Q_{\zeta,c}(\alpha)+\tfrac\kappa2(u_i-X_i\cdot e)
\end{equation}
for a disjoint test ray $\alpha$, using physical units at
the footprint. The limit is continuous under small changes
of the disjoint ray. We show that it takes both strict
signs.

\subsection{Displacements, delays and constraint moments}

If some particle phase variation is nonzero or some light
phase variation is nonradial, choose a meeting $q$ with
nonzero screen projection of the corresponding $J_j$.
Such tests were included in Section~\ref{s:discs}. With
$w=t v$, $t\downarrow0$, the product of \eqref{e:both}
by $t$ tends by \eqref{e:pole} to
\begin{equation}\label{e:odd}
             \frac{L(v)}{|v|^2}
                     +\sum_{q'}\frac{L_{q'}(v)}{|A_{q'}v|^2}
\end{equation}
with linear forms and $L\ne0$. This odd function is not
identically zero. Otherwise clear denominators. The
irreducible real binary form $|v|^2$ would divide
$L(v)\prod_{q'}|A_{q'}v|^2$, impossible by
nonconformality. Opposite displacements in a suitable
direction now give both signs.

Suppose there are only particle time and radial light
readings with coefficients $c_j$, at least one nonzero.
Vary just the starting parameter. By the endpoint formulas
following \eqref{e:action}, annihilation of the derivative
requires
\begin{equation}\label{e:balance}
               \sum_j c_j E_j\varphi(x_j)=0,\qquad
                         E_j=-\g(V_j,n_\Sigma)>0 .
\end{equation}
A change in the initial momentum contributes zero here,
also for the prescription by jets. Both signs occur among
the $c_j$, each with at least one magnitude at least
$c_*\max_j|c_j|$, where we can use
\[
       c_*=\min_j E_j|\varphi(x_j)|\bigg/
                                   \sum_l E_l|\varphi(x_l)| .
\]
This is the constant to use in \eqref{e:dominate}. Taking
a test for each of those two coefficients gives opposite
logarithmic divergences by \eqref{e:log}. The constraint
term stays bounded.

Finally suppose the reading functional vanishes. On at
least one root $\psi_A\ne0$, by surjectivity for
$\mathcal P D\mathcal F(0)$. There $P_A^*\psi_A=0$ is the
Killing initial data equation. Thus $(u,X)$ are the normal
and spatial parts of a local Killing field, up to sign
conventions \articlelink{\href{https://doi.org/10.1088/0264-9381/14/1A/007}{(Beig and Chru\'sciel)}}{\cite{KID,CIP}}.
Both constraint densities have the same factor relative to
the normal and mixed Einstein components. By the curvature
gradient in Section~\ref{s:discs}, $|X|>|u|$ on an open
set of this cube.

We can choose footprints in this set off the emission cones,
which on the surface are finite unions of smooth images of
two-spheres. The choices of $e$ giving either strict sign
in \eqref{e:both} are open. Rays meeting any one line are
contained in a countable union of smooth images of dimension
at most three in the five dimensional space of unscaled
directions and positions. Thus both signs can avoid the
marked lines. This completes the three cases.

\subsection{Solving the finite equations}

Write $W_1$ for the cokernel of $L_1$ and $\pi_1$ for the
quotient map. Take a smoothness preserving right inverse
$R_1$ on $\ran L_1$ as in Section~\ref{s:ending-exterior}.
If $W_1=0$ ordinary image elimination suffices.
Otherwise \eqref{e:both}, evaluated on its dual, gives a
vector in $W_1$ for each ray. By compactness of the dual
unit sphere finitely many of these vectors $a_i$ have zero
in the interior of their convex hull. Perturb the rays
slightly to be mutually disjoint, retaining this property
by openness and the preceding dimension count. Use beams
in disjoint tubes at a common large frequency and set
\[
             V_{i,\Lambda}=v_{i,\Lambda}-R_1 L_1 v_{i,\Lambda}.
\]
The correction is negligible in the quadratic term. Indeed
the norms of the variations have at most fixed polynomial
growth and $L_1 v_{i,\Lambda}$ is as small an inverse
power as needed by the linear constraint estimate and
Proposition~\ref{p:grazing}. By vanishing of mixed terms,
\begin{equation}\label{e:cone}
 \pi_1\mathcal G_2\left(\sum_i x_i V_{i,\Lambda}\right)
                     \ \longrightarrow\ \sum_i x_i^2 a_i
\end{equation}
in $C^1$ on bounded sets. The limit has a regular zero.
Use a relation $\sum_i t_i a_i=0$ with all $t_i>0$,
obtained by assigning a little weight to every vector
before using the convex hull. At $x_i=\sqrt{t_i}$ the
derivative is onto. Fix a sufficiently large finite
frequency for which the left side also has a regular zero.

Use the corresponding $V_i$ as kernel directions in
image elimination with interior change $b$ and target
$d$ for the readings. Write the remaining equations as
$F(x,b,d)=0$. For a small scale $r$,
\[
 r^{-2} F(r x,0,0)=
          \pi_1\mathcal G_2\left(\sum_i x_i V_i\right)+O_{C^1_x}(r)
\]
near the regular zero, by the quadratic size of the image
correction and $\pi_1 L_1=0$. Replacing $(0,0)$ by
$\|b\|+|d|\le c r^2$ changes the rescaled map there by
$O_{C^1_x}(c)$ by bounded derivatives. Invert a fixed
minor to obtain a zero for $c,r$ sufficiently small.
The total change is $O(r)$, also on $\Sigma$ in the
requested orders. This proves part one of
Theorem~\ref{t:arrivals}. In this proof all high frequency
limits preceded the choice of $r$.
\section{One family for a compact set of observers}
\label{s:density}

Return to the fixed initial slice or its graph with the
\emph{same} prescribed nonzero mean curvature. We will now
use only the exterior data variables and no rescaling of
the spacetime. A single probability distribution on smooth
vacuum perturbations will give bounded joint densities for
every tuple. We give the density estimate in the directions
where the first variation becomes small as well as where
it has full size.

\subsection{High rank in the missing directions}

Eliminate the image equations of the exterior constraints
alone, writing
\[
     H=\ker D\mathcal F(0),\qquad
     W=\operatorname{coker}D\mathcal F(0),\qquad w=\dim W .
\]
For $v\in H$ the remaining constraint map $f(v)\in W$
has $f(0)=Df(0)=0$. Denote the tuple by $z$ and its $n$
readings after this elimination by $g_z(v,b)$, allowing
the given interior change $b$. Use local coordinates as
in Section~\ref{s:beams}. Set
\[
          Q=\tfrac12 D^2f(0),\qquad A_z=D_vg_z(0,0),
                  \qquad B_z=\tfrac12 D_v^2g_z(0,0)
\]
with the quadratic terms also used as symmetric bilinear
forms. Use finitely many charts with bounds through any
required finite order on the fixed slab, reserving the
corresponding orders as in Section~\ref{s:beams}.

We claim that for any nonzero dual pair $(\xi,\eta)$ with
$\eta A_z=0$,
\begin{equation}\label{e:infinite}
           \xi Q+\eta B_z\quad\text{has infinite rank on }H .
\end{equation}
Indeed split the constraint target into image and cokernel.
On its image use the functional $-\eta D\mathcal R_z R_F$,
where $R_F$ is the right inverse for the image and
$\mathcal R_z$ the readings before elimination. On the
complement use $\xi$. With reading coefficient $\eta$
this annihilates the whole linearization since
$I-R_F D\mathcal F(0)$ takes values in $H$. Its pairing
with the original quadratic terms on $H$ is exactly the
form in \eqref{e:infinite}, by differentiating the image
equations twice.

For $\eta\ne0$ the limit \eqref{e:both} is nonzero on
an open set of disjoint tests. Use \eqref{e:odd} or
\eqref{e:log} with \eqref{e:dominate} for a largest
coefficient. Here one sign suffices, so we need no starting
parameter or balance relation. For $\eta=0$ use the
spacelike constraint functional on a root. Take arbitrarily
many mutually disjoint rays from the open set and project
their linear directions to $H$ with $R_F$. As in
\eqref{e:cone}, the pairing matrix tends to a nonsingular
diagonal matrix. This proves \eqref{e:infinite} on smooth
directions. Also $Q$ alone has a regular zero in a smooth
finite dimensional subspace, by the two signs for the
constraint functionals and \eqref{e:cone} without readings.
This last condition is void if $W=0$.

Write $d=w+n$ and let $D=6k$ bound the dimension of the
tuple charts. For the requested density order $j$ take
integers $p>n+j$ and $N$ with
\[
                           N-w-d>\max(D,2p)
\]
for all tuple sizes. There is a fixed finite dimensional
space $E\subset H$ of smooth directions, with Euclidean
norm, on which $Q$ has a regular zero and, for every $z$
and every unit pair $(\xi,\eta)$, either
\begin{equation}\label{e:alternative}
     |\eta A_z|\ge c
       \quad\text{or}\quad s_N(\xi Q+\eta B_z)\ge c .
\end{equation}
Here and below the maps are restricted to $E$ and $s_i$
are decreasing singular values with zeros included.
Indeed if $\eta A_z$ on $H$ is nonzero choose one smooth
test vector. Otherwise use \eqref{e:infinite} to choose a
nonvanishing minor of order $N$. Each test persists in a
neighborhood. Take a finite cover of the unit pairs over
the compact tuples and include the directions of the
regular zero as well.

Near this zero solve $r^{-2}f(rV)=0$ on $E$. The function
extends to $Q(V)$ at $r=0$. By the implicit function theorem
we get $V=V_r(x)$, a smooth graph over a fixed ball in
$\mathbb R^{\dim E-w}$, defined also on a slightly larger
ball. It has uniform derivative bounds through order $p+1$.
The range of $D V_r$ is exactly the kernel of $Df(rV_r)$
and its least singular value is bounded below. For $w=0$
use a ball in $E$ itself. This defines our vacuum family
with $x$ uniform in the smaller ball.

\subsection{The natural widths of the readings}

For every $z$ with $\|b\|\le r^2$ put
\begin{equation}\label{e:normalize}
 \begin{aligned}
 M&=(I+r^{-2} A_z A_z^t)^{-1/2},\\
 J(V)&=\left(r^{-2} f(rV),\
                r^{-2}M\big[g_z(rV,b)-g_z(0,b)\big]\right).
 \end{aligned}
\end{equation}
The exact identity
\[
             |r^{-1}\eta M A_z|^2=|\eta|^2-|\eta M|^2
\]
and $\|M\|\le1$ give a uniform $C^{p+1}$ bound on a fixed
large ball of $V$. For a unit pair $a=(\xi,\eta)$ we have
\begin{equation}\label{e:scaled}
        a\,D J(V)=r^{-1}\eta M A_z
             +2(\xi Q+\eta M B_z)(V,\cdot)+O_{C^1_V}(r).
\end{equation}
If $|(\xi,\eta M)|$ is below a small fixed constant the
first term is bounded below in norm and dominates. Otherwise
use \eqref{e:alternative} on the normalized $(\xi,\eta M)$.
Since $|\eta M A_z|\le r$, only the second alternative
is possible for small $r$. The derivative in $V$ of
\eqref{e:scaled} then differs by $O(r)$ from a constant
matrix with at least $N$ singular values bounded below.
No local constancy of the rank of $A_z$ is needed.

\subsection{Probability of a small singular value}

Let $\delta(x)=s_d(D J(V_r(x)))$. We claim
\begin{equation}\label{e:small}
        \Pr\{\delta\le t\}\le C t^{N-w-d},\qquad 0<t<1.
\end{equation}
First fix $a$. For small $t$, $|a\,D J|\le 2t$ is
possible only in the second case of \eqref{e:scaled}.
Restricting its derivative to a codimension $w$ subspace
and composing with $D V_r$ leaves at least $N-w$
singular values bounded below. On boxes of fixed small
size the derivative changes by an arbitrarily small
fixed amount, by \eqref{e:scaled} and the $C^2$ bound for
$V_r$. In each box select $N-w$ corresponding input and
output directions at one point. On fibers with complementary
input coordinates fixed the projected map has a uniformly
Lipschitz inverse on its image, by comparison with the
frozen derivative. Integration gives a bound $Ct^{N-w}$.
Now cover the dual sphere by $Ct^{-d}$ points at mesh a
sufficiently small multiple of $t$, using the bound for
$D J$. This proves \eqref{e:small}, also on a slightly
larger parameter ball.

Let $\Phi_z(x)$ consist of the last $n$ components of
$J(V_r(x))$. Then
\begin{equation}\label{e:last}
                          s_n(D\Phi_z(x))\ge c\delta(x).
\end{equation}
Indeed for each unit $\eta$ choose $\xi$ so that
$(\xi,\eta) D J$ vanishes on the orthogonal complement
of $\ran D V_r$. The first $w$ rows span the dual of this
complement. The pair has length at least one, so the norm
on the remaining subspace is at least $\delta(x)$. Use
the lower bound for $D V_r$. At fixed $r,b$ the Lipschitz
bound in the tuples may depend on $r$. A further net with
$C_r t^{-D}$ points in the tuple charts and
\eqref{e:small} still give a probability tending to zero.
Thus for almost every $x$ the readings are submersive for
all the tuples simultaneously.

\subsection{The density estimate}

Use a fixed smooth density supported in the larger ball.
For a unit vector $a$ put $\phi=a\cdot\Phi_z$. By
\eqref{e:last}, $|\nabla\phi|\ge c\delta$. Integrate
$e^{i\lambda\phi}$ against the density by parts $p$ times
with $\nabla\phi/(i\lambda|\nabla\phi|^2)$. First insert
a smooth cutoff vanishing for $|\nabla\phi|\le\epsilon$
and equal to one above $2\epsilon$. Each derivative of
the vector field or cutoff costs at most another factor
$C/|\nabla\phi|$ by the uniform derivative bounds.
Consequently the integral costs
\[
 C|\lambda|^{-p}\int\delta^{-2p}\,\dd x\le C'|\lambda|^{-p}
\]
by \eqref{e:small}, uniformly as $\epsilon\downarrow0$.
Fourier inversion gives a uniform $C^j$ density for
$\Phi_z$. In particular, by taking a smooth majorant
of the uniform law on the smaller ball, that law too
gives uniformly bounded density.
Multiplication by $\det(r^{-2}M)$ gives the following
bound for the original readings,
\begin{equation}\label{e:density}
               C\prod_{i=1}^n\frac1{r(r+s_i(A_z))}
                          \ \le\ C r^{-2n}.
\end{equation}
In the left singular directions their widths are at most
$C r(r+s_i(A_z))$ by \eqref{e:normalize}. Thus the bound
has the order required by the volume of the containing
box for this family. Under a smooth parameter law the
$L^1$ norms of density derivatives through order $j$ are
at most $C_j r^{-2j}$ since the smallest width is at
least of order $r^2$. Changes to the actual arrival phases
and times have uniformly bounded Jacobian and inverse.
The solved data are smooth and $O(r)$ in all requested
orders. This proves the second part of
Theorem~\ref{t:arrivals}. For a single particle or light ray
using just its phase we will use the bound $Cr^{-12}$.
It holds also on a fixed open neighborhood of the compact
set of reference marks, for all small $r$ and all allowed
changes $b$. Indeed the finite dimensional alternatives
\eqref{e:alternative} persist with a smaller $c$ there by
continuity on the regular slab. The subsequent density
proof only uses those alternatives and the uniform bounds
for the smooth maps on that slab.
\contentspart{One perturbation for a population}
\section{Ending a prescribed finite set of histories}
\label{s:finite}

We first obtain an estimate with no relation between the
successive depths, even on a single history. We count
strong crossings by $\cA\ge1$. Thus every end of an era
in \eqref{e:ending-threshold} is counted.

\begin{theorem}\label{t:finite}
Fix finitely many marks with regular oscillatory tails and
use the starting points and norm of
Proposition~\ref{p:horizon}. For every sufficiently large
$Y$ there are smooth vacuum data at distance less than
$e^{-Y}$ for which every specified geodesic enters an open
region with \eqref{e:endcurv}. From the end of the matched
prefix through $V=bY$ there are at most $C$ further strong
crossings on each line. Here $b$ can be decreased by a
fixed factor. For almost every common $\tau$ the total
number of recorded ends of eras for each $z$ is at most
$J_z(Y)+C$. One may keep the initial nonzero constant mean
curvature when prescribed.
\end{theorem}

A useful consequence of the two types of entrance in
Theorem~\ref{t:ending-local} is that we can allow any fixed
exponential rate of concentration of the incoming marks.
This will also be used to treat arbitrary distributions.

\begin{lemma}\label{l:dense}
Fix the order and precision in \eqref{e:ending-accuracy}, $U$ in
Lemma~\ref{l:count} and $D_*>0$. Write
\begin{equation}\label{e:firstR}
                   R=\min\{T\ge Y_0:m[T]\ge\kappa T\}.
\end{equation}
For $Y_0$ large there is an entrance of depth $4R\le S\le CR$
with $m[S]\ge\kappa R$ and $m\le CR$ throughout the reference
segment used after the entrance. Use $a,O$ as in
Theorem~\ref{t:ending-local}. Give marks in $B(o,a)\cap O$
any measure of mass at most one with position density at
most $e^{D_*R}$. Of those at distance greater than $e^{-cR}$
from $O^c$, all but mass $e^{-cR}$ can be brought to the
Kasner ends with at most $C$ further crossings. The change
is compactly supported in $O$. The entrance can be chosen
before $O$ and the measure.
\end{lemma}

\begin{proof}
Pass to subsequences as in Section~\ref{s:entrance}.
For a large fixed $K$ put
\[
              R'=\min\{T\ge 2K R:m[T]\ge\kappa T\}.
\]
If $R'=O(R)$ use Theorem~\ref{t:ending-local} with lower depth
$K R$, so $R'\le S\le C R'$. The exceptional mass in the
interior is bounded by $e^{D_*R-c_1 S} a^3$, with $c_1$
independent of $K$. Use $2Kc_1>D_*+2$.

It remains to consider $R'/R\to\infty$. The first center
at or beyond $2K R$ either has $T_i/R\to\infty$ or, on
a subsequence, has $T_i=O(R)$. In the latter case, if
$u_i$ is bounded, follow the bounded number of subtractions
up to an era end. If all those depths are $O(R)$,
\eqref{e:ending-after} at the end gives $R'=O(R)$, a contradiction.
Use the first gap leaving this range after passage to a
subsequence. If instead $u_i\to\infty$,
$T_{i+1}=O(R)$ would give $p_i\Delta_i\gtrsim R$ by
\eqref{e:spacing} since $m[T_i]\ge\kappa R$. This contradicts
\eqref{e:increment}. In all cases there is an interval free
on every fixed multiple of $R$ beyond some fixed multiple.

Use the second assertion of Theorem~\ref{t:ending-local},
starting beyond depth $4R$. Its proof in
Section~\ref{s:packing} starts with balls of radii at most
$e^{-c_2R}$ centered at arbitrary prescribed positions.
Using only the positions in the indicated interior and
taking $c<c_2$ keeps all supports in $O$. The loss is now
relative, independently of the density. Both cases give
fixed positive exponents and finite upper bounds on a
subsequence. This proves uniformity as in
Section~\ref{s:entrance}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:finite}]
Take the surface of Theorem~\ref{t:arrivals} with distinct
terminal labels in distinct discs. Use one representative
of repeated marks and of proportional light marks. On each
disc we seek a change of its data and nearby arrival phases
of total cost at most $e^{-MY}$, $M>3$ fixed, in the
orders needed for that theorem.

Fix one disc and label $o$. Choose $U$ so that any late
strong crossing requires $u_i\le U$ allowing a small fixed
error in \eqref{e:ending-read}. Use \eqref{e:firstR} with
$Y_0=2LY$ for a large fixed $L$. Between $bY/2$ and any
fixed multiple of $R$ there are only boundedly many such
centers by Lemma~\ref{l:count}. Choose the entrance precision
to give \eqref{e:piece} on return to $\Sigma_B$ with $Y$
there replaced by $2S$, including the required derivatives,
and $\lambda$ large enough for \eqref{e:raycost}.
The changes fit in the disc by \eqref{e:enlarge} and
Section~\ref{s:discs}.

On $\Sigma_B$ take the equal mixture of uniform probability
on six dimensional balls of radius $e^{-dR}$ about the
reference phases. Predict their entrance phases by the
\emph{reference} flow. Take $d$ so large that up to depth
$R$ the error in position and frame velocity is at most
$Ce^{-dR+C_2 R}\le e^{-R}$ by \eqref{e:raycost}. Use
Lemma~\ref{l:dense} with $D_*>6d+1$, $a=e^{-S^\rho}$
for $\theta<\rho<1$ and $O=B(o,a)$. The reference marks
at depth $R$ are within $O(e^{-cR})$ of $o$. From there
to the entrance the whole light travel in the tube is
$O(e^{-c'R})=o(a)$ by monotonicity and \eqref{e:est}.
Thus all predicted positions reach the inner half of
the ball. Their density is at most $e^{D_*R}$ by phase
volume preservation and \eqref{e:pbound}.

The loss in Lemma~\ref{l:dense} is less than one component
of the mixture. For each mark take a successful phase
and trace that same entrance position and momentum back
to $\Sigma_B$ in the returned solution. Its change from
the predictor there is $O(e^{-2S})$ by \eqref{e:raycost}.
Taking $L$ large gives the required precision.

Perform these choices on the finitely many discs. Use the
selected phases as targets in Theorem~\ref{t:arrivals},
keeping the reference particle times before any final
rescaling. The initial cost $C e^{-MY/2}$ is less than
$e^{-Y}$ for large $Y$. The future evolution of the chosen
phases in the retained regions is fixed by their data.
A common rescaling leaves $\mathfrak S$ unchanged and
shifts $V$ by $-\log\lambda$.

Up to the matched depth use Proposition~\ref{p:horizon}.
After that and up to $S$, all crossings satisfy
\eqref{e:ending-read} with the reference at the disc center, by
\eqref{e:piece} and the estimates along any causal direction.
Indeed $V=T+O(\log t)$ there, including a bounded change
from any rescaling. The count from $bY/2$ to $S=O(R)$
therefore suffices, allowing for crossings at the cuts.
Lemma~\ref{l:dense} bounds even the total count after $S$.
For a calibrated threshold with \eqref{e:margin}, use
\eqref{e:count} for the prefix.
\end{proof}

Increasing the orders, the number of marks and the required
finite prefixes gives one sequence converging in $C^\infty$
for any countable set. Each specified mark then has a
single Kasner end for every sufficiently large member of
the sequence.
\section{A prescribed field of observers}\label{s:fields}

Consider first all the normals to the initial surface.
They form a set of zero phase volume. We will follow
them even with a singular measure on the starting points.
The difficulty is that an earlier change could move a
normal away from an arbitrarily small target chosen for
it much later. We compensate for this motion by changing
the initial surface. The compensation can be made smooth
to high order even across the boundaries of the regions
used for matching.

\begin{theorem}\label{t:fields}
On an open part of $\Sigma$ prescribe a smooth one-form
$P$ and take the marks $(x,P(x))$. Use either particles
or light, requiring $P\ne0$ for light. Take a compact
family $K$ as in Proposition~\ref{p:common} on this graph
and use the starting points and norm of
Proposition~\ref{p:horizon}. Give $K$ any finite Borel
measure $\mu$. For any $M>0$ and all sufficiently large
$Y$, one smooth vacuum perturbation of size less than
$e^{-Y}$ sends the same marks, except for mass at most
$e^{-MY}\mu(K)$, into open regions with \eqref{e:endcurv}.
From the end of the prefix of crossings matched through
$V=bY$ there are at most $C_M$ further strong crossings.
For almost every fixed $\tau$ each successful history
has at most $J_z(Y)+C_M$ recorded ends of eras, allowing
the same total exceptional mass. One can keep a prescribed nonzero constant mean curvature
for light. Different prescriptions are allowed on
separated compact sets of starting points.
\end{theorem}

No spacing condition is needed. On sets with the uniform
margins of Proposition~\ref{p:horizon} and no ties we may
use the given threshold for the count. We will also see
how to bound the mass of ambiguous decisions without
first imposing uniform margins.

\subsection{A change of phases on the base}

We first allow \emph{any} compact family and measure as
in Proposition~\ref{p:common}. Normalize to mass one. For a
map $C$ of spatial phases write $\lambda=p\,\dd x$ and call
$\mathcal A_C$ an action if
\[
                 C^*\lambda=\lambda+\dd\mathcal A_C .
\]
With the convention $\iota_{X_F}\dd\lambda=-\dd F$, a flow
generated by $F_t$ has action given by integrating
$\lambda(X_{F_t})-F_t$ along it. Use
\[
        \mathcal A_{UV}=\mathcal A_V+\mathcal A_U\circ V,
        \qquad \mathcal A_{U^{-1}}=-\mathcal A_U\circ U^{-1}.
\]
For the map between spacelike surfaces along unit mass
geodesics take minus the proper time, by first variation.
For light take zero.

We claim that one perturbation and one such map $C$ of
initial phases, both of size $O(e^{-2Y})$ about the original
data and the identity, give the upper conclusion of the
theorem on the marks $Cz$, with loss $O(e^{-cY})$.
The count is compared with $J_z(Y)$. For now count strong crossings after the matched portion.
We can use any prescribed
finite orders, including the same small bound for the action
on a fixed neighborhood of the marks. For light the action
will vanish there. This claim allows the original nonzero
constant mean curvature.

Let $\Psi_t$ be the reference Hamiltonian flow from the
base, in the coordinates of Proposition~\ref{p:common}.
On each finite interval extend the positive coefficients
$N,D^tD$ smoothly over the base, agreeing on the closed
interior regions needed for the returns. The extensions
will only be used to define maps. In tracing back from
these regions to the base every reference trajectory
stays in the comparison tube by \eqref{e:enlarge}.
For fixed compact initial momenta, bounded away from zero
for light, we have there
\begin{equation}\label{e:flowcost}
       |\partial^j_{x_B,p_B}\Psi_t|\le C_j e^{C_j H(t,x(t))}.
\end{equation}
Indeed the first variations satisfy \eqref{e:variation}
and \eqref{e:raycost}. Differentiate their equations in
initial phases. A differentiation of a background coefficient
acts by $q_iD_i$. In the differentiated system for $q$,
$v_s$ and $(\log\Gamma)_s$ the highest variations have the
same linear part. The other terms are products of lower
variations and bounded frame derivatives. Thus induction
with the weight $h_*$ in \eqref{e:raycost} costs powers
of time and $e^{C_j T}$, since $1/h_*$ is polynomial and
$T$ is increasing. Use $x_s=D^t q$, $p=N\Gamma D^{-1}v$
and the determinant in \eqref{e:frame} to convert back.
This proves \eqref{e:flowcost} also for paths obtained by
extending the coefficients, whenever their endpoints lie
in the indicated regions.

\subsection{Spreading the predictions at different times}

For each label choose $R$ by \eqref{e:firstR} with $Y_0=2Y$.
These depths are bounded for fixed $Y$. Indeed each label
has a later depth with $m>\kappa T$ by \eqref{e:ending-after},
and this strict test persists on a neighborhood. Use
compactness. Fix $\theta<\theta'<\rho<1$. At a label of
depth $R$ select the dyadic cube containing it of side
in $[e^{-R^\rho},2e^{-R^\rho})$ in a translated nested
grid. Keep the maximal selected cubes $Q_i$, writing
$o_i,R_i,a_i$ for a selecting label, its depth and the
side. Use half-open cubes for assignment and open interiors
for the changes. Set
\[
                             g_i=e^{-\chi R_i}
\]
with $\chi>0$ sufficiently small. By translating the grid
we may discard marks with label within $10g_i$ of any
retained face of their cube at total cost $O(e^{-cY})$.
Indeed for a fixed label test all grid faces at every
possible scale, before selecting cubes. In $n\le R<n+1$
there are boundedly many such scales and the probability
under uniform translation is at most
$C\exp(-\chi n+(n+1)^\rho)$. Sum and average. There are
at most $C\exp(3(n+1)^\rho)$ retained cubes in this range.

Write $s_i$ for the time of depth $R_i$ at $o_i$ and
$t_i$ for the entrance of Lemma~\ref{l:dense}, of depth
$S_i\in[4R_i,C R_i]$. For every assigned label $o$ we have
$m_o(s_i)\gtrsim R_i$ since $o$ is well inside the tube
of $o_i$ there. The reference position at $s_i$ differs
from $o$ by $O(e^{-c' R_i})=o(g_i)$, by \eqref{e:est}.
Light travel in the tube of $o_i$ from $s_i$ to $t_i$
is also $o(g_i)$. The entire cube with a fixed multiple
of its side to spare fits in the inner tubes needed through
the construction, by the upper bound on $m$ in
Lemma~\ref{l:dense}.

At time $s_i$ use a Hamiltonian in the labels of this cube,
\begin{equation}\label{e:spread}
        r_i\,\psi_i(x)\big(\alpha_i\cdot p+
            (\beta_i\cdot x) f(p)\big),\qquad
        r_i=e^{-dR_i},\qquad
        f(p)=\begin{cases}1&\text{particles},\\
                           |p|&\text{light}.\end{cases}
\end{equation}
Here $\psi_i$ vanishes within $2g_i$ of the faces and
outside the cube, equals one at distances at least $4g_i$
inside and costs $C_j g_i^{-j}$ through order $j$.
Take $(\alpha_i,\beta_i)$ uniform in the unit ball in
six dimensions. Pull these Hamiltonians back by $\Psi_{s_i}$
and add them on the base. Their supports are disjoint.
Indeed \eqref{e:enlarge} applies also at the times $s_i$,
where $m_{o_i}\ge\kappa R_i$. A trajectory through a later
support must therefore miss the earlier one. Cut off in
momentum on the base, with a fixed plateau containing a
neighborhood of all phases in use. Call the time one map
of the sum $U$. By \eqref{e:flowcost}, taking $d$ large
enough makes the map's difference from the identity and
its action $O(e^{-3Y})$ in the requested orders. For light
the action is zero on the smaller neighborhood by homogeneity.

At each retained phase the effect in the reference solution
at $s_i$ is exactly the time one map of \eqref{e:spread},
by symplectic conjugacy. Throughout this short auxiliary
flow $\psi_i=1$. Momenta are bounded and for light bounded
away from zero by \eqref{e:pbound} and its reverse bound.
Dividing the displacement by $r_i$, its derivative in the
parameters differs by $O(r_i)$ from the linear map
\[
      (\alpha,\beta)\longmapsto
        \big(\alpha+(\beta\cdot x)\partial_p f,-f\beta\big).
\]
This has uniformly bounded inverse. Thus for each mark the
phase density at $s_i$ is at most $C r_i^{-6}$. The same
holds at $t_i$ by preservation of phase volume. Positions
stay at distance at least $8g_i$ inside $Q_i$, so motion
to $t_i$ uses the true reference solution.

Mix these predictions for each cube with the mark measure.
Their position density at $t_i$ is at most $e^{D_*R_i}$
for $D_*>6d+1$. This follows from the upper momentum bound,
adding the two mass classes. Use Lemma~\ref{l:dense} with
$a=4a_i$ and $O$ the part of the cube at distance greater
than $5g_i$ inside. It gives one change there with failure
mass at most $e^{-c R_i}$. We choose the orders and weight
of Lemma~\ref{l:return} first, then $d,D_*$, then the
entrances and their uniform constants. We can take $\chi$
last, since the choice of $d$ works for all $\chi\le1$
in the derivative bounds. In particular $g_i$ exceeds
the interior margin of Lemma~\ref{l:dense}. The changes
are made for the mixtures. Summing the losses by the cube
count and averaging now gives a single choice of $U$ with
total failure mass $O(e^{-cY})$.

\subsection{Compensating for the return}

Use Lemma~\ref{l:return} with the cubes and the closures of
the indicated sets $O$. Condition \eqref{e:ending-regions} follows
from the bounds on $m$ and $S_i$ and the cube count.
On the base consider the time dependent Hamiltonian
\[
                    F_t=(\widetilde L-L)\circ\Psi_t
\]
using the two geodesic Hamiltonians of
Section~\ref{s:ending-comparison}. Use the piecewise smooth
returned fields, extending the difference by zero in the
collars and after the last entrance. Use the same momentum
cutoff as before. For any prescribed finite order $j$ we
can ensure
\begin{equation}\label{e:flowreturn}
                \|F_t\|_{C^{j+2}}\le C_j e^{-2Y-t^\xi}
\end{equation}
for some $\xi>0$, independently of the ratios among the
entrance depths. Indeed on the support use
\eqref{e:flowcost} and \eqref{e:piece} with $\lambda$
there larger than all fixed order losses. Denominators
from the square roots cost at most $e^{C_j H}$ by the
determinant, also between the two close frames. Use
$H\gtrsim t^{1/b}$ and $S_i\ge 8Y$.

Let $\Xi_t$ denote this flow from the base and $\Xi_\infty$
its final value. These maps and their inverses are within
$O(e^{-2Y})$ of the identity in $C^{j+1}$ and their actions
have the same bound in $C^j$. On the plateau the perturbed
piecewise geodesic flow is
\[
                        \widetilde\Psi_t=\Psi_t\Xi_t
\]
by differentiation. If $w$ is a successful predicted phase
on the base after applying $U$, $F_t$ vanishes near $w$
for $t>t_i$ in its assigned cube's construction. A reference
trajectory reaching any of the later supports would come
back at $t_i$ within the enlargement of another cube,
excluded by \eqref{e:enlarge}. Hence
$\Xi_\infty^{-1} w=\Xi_{t_i}^{-1}w$. The phase on the
entrance is thus matched exactly. Tracing back from there
stays in the genuine returned development, by the same
separation with the interior margins.

Write $J,\widetilde J$ for the two regular slab maps from
the initial surfaces to the base, using \eqref{e:jacobi}
if needed. The desired map is
\begin{equation}\label{e:exactmark}
               C=\widetilde J^{-1}\Xi_\infty^{-1}U J .
\end{equation}
Its size and the bound for its action follow from the
composition rules and regular slab stability. For light
each action vanishes on the neighborhoods used here.
The prefix comparison of Proposition~\ref{p:horizon} also
allows an initial mark change of size $O(e^{-2Y})$, by
\eqref{e:raycost}. After that comparison we count strong
crossings in the tube of $o_i$ from at least $bY/2$ to
$S_i=O(R_i)$, using \eqref{e:piece}. As in
Theorem~\ref{t:finite}, Lemmas~\ref{l:count}
and~\ref{l:dense} bound the remaining number, including
all the passages after $t_i$. This proves the claim.

\subsection{Keeping every launch covector on the graph}

\begin{proof}[Proof of Theorem~\ref{t:fields}]
On the prescribed graph put
\[
       (y(x),p'(x))=C(x,P(x)),\qquad A(x)=\mathcal A_C(x,P(x)).
\]
Pulling back the canonical form gives
\begin{equation}\label{e:pull}
                            p'\,\dd y=P+\dd A .
\end{equation}
For light $A=0$, so use $y$ as the new parametrization of
the initial surface. For a particle let $V$ be the unit
future velocity at $y(x)$ with spatial covector $p'(x)$.
Move the initial point along its geodesic for signed
proper time $A(x)$, obtaining a new embedding $X(x)$.
If $V_A$ is the transported velocity, then
\[
                   \g(V_A,\dd X)=p'\,\dd y-\dd A=P .
\]
Indeed at fixed proper time the pairing of the velocity
with a variation field is constant by unit normalization.
Varying the terminal time adds the negative differential
of that time. Thus these same geodesics are launched with
the prescribed covectors on the new surface. No closedness
of $P$ is required.

Both constructions extend by smooth cutoff on slightly
larger fixed neighborhoods in a regular slab. In local
normal coordinates of the surface one cuts off the height
and the displacement in the surface, using a fixed auxiliary
exponential map for the latter. The resulting small graphs
are spacelike Cauchy surfaces. Their induced data pulled
back by the new parametrizations have the required bound by
taking sufficiently many derivatives in \eqref{e:flowreturn}.
The comparison from the given starting points persists
by finite time stability.

To bound the mass of ambiguous decisions, consider all
reference crossings up to depth $2Y$. There are at most
$C Y^C$ by \eqref{e:est}, \eqref{e:gap} and separation
in time. For any small fixed $a>0$, a given crossing
satisfies
\begin{equation}\label{e:ambiguous}
                |\cA-4-\tau e^{-\sqrt V}|\le e^{-aY}
\end{equation}
on a set of parameters of length at most
$2e^{-aY+\sqrt{2Y}}$. Integrate over the marks. By Markov's
inequality and summation over integer $Y$, for almost
every $\tau$ the mass of marks with any such decision is
at most $e^{-aY/2}$ for all large integers $Y$. Take $a$
small enough for the errors in Proposition~\ref{p:horizon}.
Outside this exceptional set every decision through the
matched portion agrees. In particular this estimate also
gives the lower bound on digits for \emph{every} perturbation
of size less than $e^{-Y}$, outside an exponentially small
exceptional mass, reducing the exponent for real $Y$.

For the construction use the integer ceiling of a sufficiently
large fixed multiple of $Y$. This gives the required
exceptional mass for the upper bound. Between the two
matched depths the number of strong crossings is bounded
by Lemma~\ref{l:count}, by allowing a fixed margin in the
strength test. Use \eqref{e:count} to complete the proof.
\end{proof}

\begin{corollary}\label{c:field}
For the fields of Theorem~\ref{t:fields} give the starting
points any finite Borel measure. There is a sequence of
smooth vacuum data converging in $C^\infty$ on which
almost every mark with a regular oscillatory tail enters a
Kasner end for all sufficiently large indices. Its retained
initial record tends to infinite length.
\end{corollary}

\begin{proof}
Use Proposition~\ref{p:common} with summable losses,
choosing the initial free segments once on countably many
pieces as in Theorem~\ref{t:phase}. Increase the orders in
Theorem~\ref{t:fields}. Each fixed finite segment of the
record persists by transversality.
\end{proof}

\subsection{A particle field on a surface of constant mean curvature}

In some cases \eqref{e:pull} also gives the corollary for
particles on keeping the nonzero constant mean curvature.
Suppose on a neighborhood of the starting points there is
a smooth vector field $V$ such that
\[
                         P(V)=1,\qquad \iota_V\dd P=0 .
\]
For example take a normalized dual for a nonvanishing
closed form or the Reeb field for a contact form. Suppose
the starting measure has densities in the flow direction
of $V$. This means that in a flow box it has the form
$\rho(u,v)\,\dd u\,\dd\nu(v)$, where $V=\partial_u$ and
$\nu$ is an arbitrary finite transverse measure. This
condition survives restriction to compact sets.

In fact put $P_s=P+s\,\dd A$, and let $\phi_s$ be generated by
\[
                   W_s=-\frac{A}{P_s(V)}V,\qquad 0\le s\le1 .
\]
Use a cutoff outside a fixed neighborhood. Since
$\partial_s P_s+\mathcal L_{W_s}P_s=0$ near the compact
set, $\phi_1^*(P+\dd A)=P$ there. Parametrize the constant
mean curvature surface by $y\circ\phi_1$. Now the successful
points are pulled back by $\phi_1$. Their mass changes by
$o(1)$, uniformly over the sets of success. Indeed for the
fixed restricted measure,
\[
                  \|(\phi_1)_*\mu-\mu\|_{\rm TV}=o(1)
\]
by $C^1$ convergence to the identity along the flow lines.
Use finitely many smaller boxes and approximate the densities
in $L^1$ by continuous functions. On each fixed compact
piece the error can therefore be made arbitrarily small
by increasing $Y$, as required in Corollary~\ref{c:field}.
\section{Particle fields at prescribed mean curvature}\label{s:normal}

For normals the displacement in \eqref{e:pull} changes the
mean curvature. We give two geometric tests on the reference
congruence under which one can keep that curvature even for
a singular distribution of starting points and arbitrarily
long gaps between strong transitions. The two tests concern
the direction of travel and the focusing of neighboring
normals.

Use a compact uniform family of normals in
Proposition~\ref{p:common}. Write $X_t(x),p_t(x)$ for the
position and covector at time $t$ of the normal from $x$.
Let $o=o(x)$ and $p_\infty=p_\infty(x)$ be their limits.
The second limit follows from \eqref{e:pbound}, with
uniform error $O(e^{-c m_o(t)})$, so both limits are
continuous on the family. Suppose for some
$\theta<\theta_0<1$ that at all large times
\begin{equation}\label{e:angle}
          \sup_{|y-o|<\exp(-m_o(t)^{\theta_0})}\|D(t,y)\|_{\op}
                        \le C |D(t,o)p_\infty| .
\end{equation}
For example this holds if $D$ on these balls has the form
$A(t,y)\diag(d_i(t,y))B(y)$ where both matrices and their
inverses are uniformly bounded, the respective $|d_i|$ are
comparable with their central values and every component of
$B(o)p_\infty$ is bounded away from zero. The second test is
\begin{equation}\label{e:nofocus}
               \liminf_{t\to\infty} s_3(\dd_x X_t)>0 ,
\end{equation}
where $s_3$ is the least singular value. This permits focal
points at earlier times.

\begin{theorem}\label{t:normal}
Let $\Sigma$ have nonzero constant mean curvature. For
a compact uniform family of normals with \eqref{e:angle}
and \eqref{e:nofocus}, all the conclusions of
Theorem~\ref{t:fields} hold at this same mean curvature.
\end{theorem}

The idea is to compensate only for the change of the
\emph{limiting position}. We will use an ordinary smooth
map of starting points for this purpose. The actual
limiting position need not even be defined off the given
compact family. This gives control of the distribution of
positions at the entrance. To handle the much smaller targets
on the second slice we match the ends in order of increasing
depth, using the arrivals produced by the preceding changes.

\subsection{A smooth extension of the terminal position}

Use the common base of Proposition~\ref{p:common}, treating
its separated regions individually. Write $J$ for the
reference map to that surface. In each region we construct
a smooth map $E$ near the phases $w_x=J(x,0)$ such that
\begin{equation}\label{e:terminalprojection}
        E(w_x)=o(x),\qquad
      \dd(E\circ J|_{0})(x)=\lim_{t\to\infty}\dd_x X_t .
\end{equation}
Here $J|_0$ is the restriction to the zero section. The
following additional property is needed. Fix any $\delta>0$.
If $w$ is sufficiently close to $w_x$ and
\begin{equation}\label{e:approach}
                  |E(w)-o(x)|\le e^{-\delta m_o(t)}
\end{equation}
for some sufficiently late $t$, its reference trajectory
stays in the tube through $t$ and its position there is
within $C e^{-c m_o(t)}$ of $E(w)$. The exponent $c>0$
can be chosen independently of $\delta$.

To see this, extend the reference particle Hamiltonian $L$
with cutoffs in both variables, starting at a fixed late
time after a regular reference segment. Put $m=m_o(t)$.
On half the balls in \eqref{e:angle},
\[
       |\partial_y^j D|\le e^{-m+o_j(m)},\qquad
       |\partial_y^j N|\le e^{-T+o_j(T)} .
\]
For $D$ interpolate the supremum bound from \eqref{e:angle}
between orders zero and an arbitrarily high fixed order
in \eqref{e:est}. For $N$ use $H=T+O(1)$. Thus on compact
momenta and where $L\ge c_1 e^{-m}$ all fixed derivatives
in position and momentum of $L$ cost at most
$e^{-m+o_j(m)}$, by factoring $e^{-m}$ before taking
the square root. By \eqref{e:angle}, for a small fixed
$c_1>0$ the lower bound with $2c_1$ holds whenever
\[
              |p-p_\infty|<c_1,\qquad |y-o|\le e^{-\epsilon m}
\]
for any fixed $\epsilon>0$ and all sufficiently late times.

Here are details of the cutoffs. On each unit time interval
group the centers by the integer part $n$ of $m$ at its
left endpoint. Then $m=n+O(1)$ on the interval. Place smooth
spatial cutoffs about these centers of radius
$e^{-2n^{\theta_0}}$, equal to one on half the radius.
At each $n$ use a maximal subset separated by one tenth
of this radius. Multiply each cutoff by a smooth function
of $e^n L$ vanishing below a small positive constant and
one above twice that constant. Choose the constant small
using $c_1$ and the bound for $m-n$. Use a fixed momentum
cutoff with a plateau containing the required compact
range. Combine these cutoffs by a smooth function of
their sum, zero near zero and one from one onwards. On
their supports $-\log\|D(t,y)\|_{\op}=n+O(1)$ since
$N\ll e^{-n}$. Hence they have bounded multiplicity,
and every fixed derivative costs at most $e^{o(n)}$.
The resulting Hamiltonian agrees with $L$ in the indicated
neighborhoods at late times, and each fixed derivative is
bounded by $e^{-n+o(n)}$ on the supports. Piecewise smooth
dependence on time suffices. Extend by zero elsewhere.

The bounds for all positive derivatives are integrable in
time by \eqref{e:est}. Thus the modified flow converges
smoothly on compact sets by differentiating its integral
equation. Its position limit, composed with the regular
segment, gives $E$. The reference normals remain on the
plateaus with strict margins from the fixed late time
onwards, so all variations at each finite time are the
true ones. This gives \eqref{e:terminalprojection}.

To verify the assertion following \eqref{e:approach}, at
time $s$ consider points $y$ in the half tube of $o$ in
\eqref{e:est}. If a cutoff at time $v\ge s$ is active at
$y$, it uses a center $o'$ whose tube at $s$ contains $y$,
by monotonicity. Thus $m_{o'}(v)\gtrsim m_o(s)$ by overlap
at $s$. Together with the time power bound this gives total
possible displacement $C e^{-c m_o(s)}$ from $s$ onwards
while inside this fixed half ball. Under \eqref{e:approach}
the modified trajectory has its limit well inside that ball
for every sufficiently large $s\le t$. Integrating backwards
from infinity it therefore stays inside the ball for
$v\ge s$, with the stated travel bound. Its momentum stays
uniformly close to that of the original normal by smooth
dependence of the modified flow. Taking $\epsilon$ smaller
than both $c$ and $\delta$ shows that it lies on the
plateaus for all sufficiently large $s\le t$. On the
remaining fixed interval use closeness to $w_x$.
This proves the assertion.

\subsection{Relabeling a surface of constant mean curvature}

\begin{proof}[Proof of Theorem~\ref{t:normal}]
Normalize the measure to mass one and use the desired orders
for \eqref{e:flowreturn}. We first aim for data of size
$O(e^{-2Y})$ with an exponential exceptional mass. Choose
the translated cubes of Section~\ref{s:fields} with
$Y_0=L_0Y$ in \eqref{e:firstR}, $L_0$ a sufficiently large
fixed constant. Use Theorem~\ref{t:ending-local} directly at each
$o_i$ with lower depth $Y_0/2$ so that $R_i\le S_i\le C R_i$.
Inside each cube take $O$ at distances greater than $5g_i$
from the faces, $g_i=e^{-\chi R_i}$. Use the two steps
of Section~\ref{s:packing}. Fix first the entrance regions
and their solutions up to the second slice $t_b$ of that
construction. Use volume in choosing those regions. Among
positions at distances at least $8g_i$ inside the cube,
\begin{equation}\label{e:failset}
    |\{\text{excluded entrance positions}\}|_3
                                      \le C e^{-c_0 R_i}
\end{equation}
for fixed $c_0>0$, independent of further decreases in
$\chi$. This includes the strips needed to keep the final
charts and their return inside the first regions. The
estimate is independent of momentum. For later use, choosing
volume also in the second step gives the same bound, with
possibly smaller $c_0$, for unsuccessful entrance phases in
any fixed bounded momentum range.

For now leave the second choices open. Reserve precision
$e^{-L R_i}$ in the entrance data for this step, with $L$
sufficiently large as specified below. For any partial or
complete set of choices, return the changes to the common
base by Lemma~\ref{l:return}, and form $\Xi_\infty$ as in
\eqref{e:flowreturn}. Write $\widetilde J$ for the map
from the new initial surface of the prescribed mean
curvature, using \eqref{e:jacobi}. Consider near the
starting points
\[
        F(y)=E\big(\Xi_\infty\widetilde J(y,0)\big),
                    \qquad F_0(x)=E(w_x).
\]
These maps differ by $O(e^{-2Y})$ through any required
fixed order. By \eqref{e:nofocus} and
\eqref{e:terminalprojection} the reference differential
is invertible on a neighborhood of the compact set.

Take independent parameters $\alpha_i$ uniform
in the three dimensional unit ball. In the terminal labels
put
\[
                 u=\sum_i e^{-d R_i}\psi_i\alpha_i,\qquad
                        0<3d<c_0/2,
\]
with $\psi_i$ as in \eqref{e:spread}. Here $d$ can be
small since the cutoff derivatives cost only powers of
$g_i^{-1}$. Choose $\chi$ small after $d$ and the required
orders and take $L_0$ large. Then $u=O(e^{-2Y})$ in these
orders. On the initial surface solve
\begin{equation}\label{e:relabel}
                 F(y(x))=(\id+u) F_0(x)
\end{equation}
for the solution near $x$. The implicit function theorem
gives $y-\id=O(e^{-2Y})$ in the desired orders. Local
solutions agree by uniqueness near each point, regardless
of coincidences of limiting labels farther away. Extend
by cutoff as in Theorem~\ref{t:fields}. Pull back the new
data by this diffeomorphism. The normal at $x$ now passes
through the phase $\widetilde J(y(x),0)$.

Fix a retained mark in $Q_i$. Vary
$v=e^{-dR_i}\alpha_i$. In \eqref{e:relabel} the right
side is $o(x)+v$. The phase
$w'=\Xi_\infty\widetilde J(y(x),0)$ has uniformly bounded
first derivative in $v$ and satisfies \eqref{e:approach}
at $t_i$, since $m_o(t_i)\asymp R_i$. Its reference position
there is within $Ce^{-c'R_i}$ of $o(x)$, at distance at
least $8g_i$ inside the cube for $\chi$ sufficiently small.
This position has derivative $I+o(1)$ in $v$, by the uniform
$C^1$ convergence to $E$ of the modified flow and
$E(w')=o(x)+v$. Thus the entrance position has density at most
$Ce^{3dR_i}$. As in \eqref{e:exactmark},
$\Xi_\infty^{-1}w'=\Xi_{t_i}^{-1}w'$, so the predicted phase
$\Psi_{t_i}w'$ is the actual one. In particular the probability
of an excluded entrance in \eqref{e:failset} is at most
$Ce^{-c_0 R_i/2}$.

Now visit the cubes in order of increasing $R_i$. At cube
$i$ compute these predictions with the second changes made
so far. On the retained interiors take the distribution of
arrivals on the second slice of each first solution, mixing
the parameters $\alpha_i$ and the given measure on marks.
Use Section~\ref{s:packing} for these distributions. This
fixes the second change for cube $i$ with an exponentially
small additional loss. The choices are independent of the
realized parameters.

We verify that the predictions used in this step remain
accurate enough. The present and all subsequent changes
have entrance sizes bounded by $e^{-LR_j}$ with $R_j\ge R_i$.
Hence they change $\Xi_\infty,\widetilde J$ and the solution
of \eqref{e:relabel} by at most $e^{-(L-C)R_i}$, increasing
$C$ if necessary. Indeed use the difference version of
\eqref{e:backfield}, summing the jumps as in
Lemma~\ref{l:return} by the subexponential cube count,
then \eqref{e:flowreturn} and regular slab stability.
By \eqref{e:flowcost} the conversion to the phase at $t_i$
costs at most $e^{C R_i}$. The segment of nearby phases
stays in the comparison tube by the strict margin and this
same estimate up to a first exit. The change of entrance
phase therefore moves the predicted arrival at $t_b$ by at
most $e^{-(L-C')R_i}$ in the final charts, by
\eqref{e:geod} and the chart bounds of Section~\ref{s:packing}.
The second change of the local fields obeys the same estimate.
Its support on returning to the entrance stays strictly
inside the first regions, so the corrections near their
boundaries stay fixed.
The constants here require only the orders and cost bounds
through $t_b$ and in the return to the base. They can be
fixed before reserving the second precision, as at the end
of Section~\ref{s:packing}. Choose $L$ so the total error is
$o(w)$ for the width in \eqref{e:pack}. This retains the
successes on the final interiors.

Sum over the cubes, add the discarded mass near faces and
average once in the parameters to obtain the required
exponential loss.
The strong count from $bY/2$ to $S_i$ is bounded by
Lemma~\ref{l:count}, as $L_0$ is fixed. Use
\eqref{e:ambiguous} and the final change of scale in
Theorem~\ref{t:fields} for the stated precision and mass.
Taking summable losses and increasing orders gives the
sequence assertion as in Corollary~\ref{c:field}.
\end{proof}

\subsection{Normals approaching a transverse direction}

The angle in \eqref{e:angle} can tend to a right angle.
We use a gravitational perturbation on the exterior to
control the momentum even after the starting point has
been chosen to realize a prescribed arrival position.

\begin{corollary}\label{c:slowangle}
Retain \eqref{e:nofocus}. On compact families whose
terminal labels have empty interior, Theorem~\ref{t:normal}
holds if, for every
$\epsilon>0$, uniformly at late times with $m=m_o(t)$,
\begin{equation}\label{e:slowangle}
   \sup_{|y-o|\le e^{-\epsilon m}}\|D(t,y)\|_{\op}
                         \le e^{\epsilon m}|D(t,o)p_\infty|.
\end{equation}
This includes compact sets of starting points with empty
interior. On arbitrary compact families one still has
the counts with exceptional mass $o(1)$ and the sequence
conclusion.
\end{corollary}

\begin{proof}
Keep the first and second choices and their order in
Theorem~\ref{t:normal}. We describe the changes to the
phase map and to the probability estimate. Let $d$ be
the exponent for the position shifts there. Take $\eta>0$
small compared with $d$, the reciprocal of the bound on
$m_o(t_i)/R_i$ and the reciprocal of the number of derivatives
required for \eqref{e:relabel}.

In the Hamiltonian cutoffs use spatial radius $e^{-\eta n}$
and energy cutoff zero below $e^{-(1+3\eta)n}$ and one
above twice this value. On these balls the bounds
$|\partial^jD|\le e^{-n+o_j(n)}$ follow by interpolation
as before, using \eqref{e:slowangle} on larger balls with
arbitrarily small fixed $\epsilon$. In particular the
largest speed is comparable to $e^{-n}$ and the overlap
is bounded. Each differentiation of the modified
Hamiltonian costs at most a factor $e^{3\eta n+o(n)}$
against its bound $C e^{-n}$. Thus all derivatives needed,
including two spare orders, are $O(e^{-n/2})$. The
reference trajectories stay on the plateaux by
\eqref{e:slowangle} and the travel and force bounds.

Use the full modified phase $(E,P)$ at a common finite
time beyond all $t_i$, taken so late that on the reference
normals the errors from $(o,p_\infty)$ are smaller than
$e^{-10\max_i R_i}$. This gives smooth maps preserving
phase volume, with uniform bounds in the required orders.
The uniform $C^1$ convergence gives the same invertibility
in \eqref{e:relabel}. With the small error allowed in
$F_0(x)$, that equation puts $E(w')$ within $2e^{-dR_i}$
of $o$ for a retained mark in $Q_i$. For each sufficiently
late $s\le t_i$ the modified phase there differs from
$(E,P)(w')$ by $O(e^{-c m_o(s)})$, by the backwards travel
argument after \eqref{e:terminalprojection}, now also using
the momentum bound. The exponent $c$ is independent of small
$\eta$. Hence the spatial cutoffs have their full value.
To keep the energy cutoff at one it suffices that
\begin{equation}\label{e:slabnormal}
     |D(s,o)P(w')|\ge e^{-(1+\eta)m_o(s)}
\end{equation}
at the integer times, including the integer just before
$t_i$ if necessary. Indeed the logarithmic speed and the
logarithm of this norm have bounded rates at fixed momentum,
and $\eta$ may be taken so small that
$d R_i\ge 10\eta m_o(t_i)$.

The limiting position on the initial zero section agrees
locally with a $C^1$ diffeomorphism by the same cutoffs
continued to infinity and \eqref{e:nofocus}. Thus empty
interior of the compact starting set suffices by a finite
cover.
For each partial choice of interior data use the family
of Theorem~\ref{t:arrivals}, part 2, with parameter $\gamma$
and $r=e^{-3Y}$. Use its regions for the base and take $L_0$
large enough that the interior change and
$\Xi_\infty-\id$ have size below $r^2$ and $|v|\le r$.
The maps on the regular slab are uniformly Lipschitz in
these data in the orders used here, by the construction
of Section~\ref{s:density}. The relabeling now also depends
on $\gamma$. For fixed position shift $v$ and mark $x$ put
\[
   (F_\gamma(y),P_\gamma(y))
          =(E,P)\big(\Xi_\infty\widetilde J_\gamma(y,0)\big),
       \qquad F_\gamma(y_\gamma)=F_0(x)+v .
\]
Thus $|y_\gamma-x|\le Cr$ and
$|P_\gamma(y_\gamma)-p_\infty|\le Cr$. We claim that
$P_\gamma(y_\gamma)$ has density bounded by $Cr^{-9}$.
For a compact momentum set $A$ and small $\delta>0$, an
arrival in $A$ gives a whole ball of radius $c\delta$
about $y_\gamma$ on which
\[
    |F_\gamma(y)-F_0(x)-v|<\delta,\qquad
                      \dist(P_\gamma(y),A)<\delta .
\]
At fixed $y$ the joint density is at most $Cr^{-12}$
by \eqref{e:density} on a fixed neighborhood and phase
volume preservation. Integrate over $|y-x|\le 2Cr$,
divide by the ball volume and let $\delta$ decrease to
zero. This proves the claim.

Take $L_1>40/\eta$. Up to $m_o(s)=L_1 Y$ the bound
\eqref{e:slabnormal} follows from \eqref{e:slowangle}
with $\epsilon<1/L_1$. Later, for $n\le m_o(s)<n+1$,
failure puts $P_\gamma(y_\gamma)$ in a slab of width
$C e^{-\eta n}$ perpendicular to a largest right singular
direction. There are only polynomially many integer times
per $n$ by \eqref{e:est}. The total probability of
failure is $O(e^{-c'Y})$ by the density bound. On the
remaining events the modified trajectory is the true
reference trajectory up to $t_i$. For each fixed $\gamma$
the modified position there has derivative $I+o(1)$ in
$v$ as before. Averaging over both parameters therefore
retains \eqref{e:failset} with the same probability bound
apart from this additional loss.

Use both parameters in the arrival measures for the
second choices. Subsequent changes are compared at fixed
parameters along the true trajectories by \eqref{e:flowcost}
exactly as before. This proves the exponential estimate,
with the same final change of scale. For the last assertion
impose \eqref{e:grid} with arbitrarily small loss. The
exponents and $L_0$ use only the original uniform estimates
and the required orders. The new fixed slab affects the
threshold for $Y$, so the count stays uniform as the
preliminary loss decreases.

For a single fixed order on the initial data, it suffices
to impose \eqref{e:slowangle} for one sufficiently small
$\epsilon>0$. Indeed up to the required finite order $j$
the interpolation loss in the bound on $\partial^jD$
can be taken to be $e^{(j+2)\epsilon n}$, by using the
larger ball and increasing the top interpolation order
in \eqref{e:est}. Take $(j+2)\epsilon\ll\eta$ and
$\epsilon<1/L_1$.
\end{proof}

\subsection{Varying the magnitude of the launch covector}

For a particle field the magnitude of the initial covector
provides another test for focusing. Take the smooth field
$P$ of Theorem~\ref{t:fields}. Write $X_t(x,\lambda)$ for
the position of the particle launched at $(x,\lambda P(x))$.
We will use only derivatives at $\lambda=1$. Under
\eqref{e:slowangle} along the given field the limits
\[
     A=\lim_{t\to\infty}\dd_x X_t(x,1),\qquad
     W=\lim_{t\to\infty}\partial_\lambda X_t(x,1)
\]
exist by the $C^1$ convergence in Corollary~\ref{c:slowangle}.

\begin{theorem}\label{t:radialfield}
For a compact uniform family on the particle field satisfying
\eqref{e:slowangle}, suppose at every retained point
\begin{equation}\label{e:radialfield}
                W\ne0,\qquad \ran A+\mathbb R W=\mathbb R^3 .
\end{equation}
All conclusions of Theorem~\ref{t:fields} hold at the
prescribed nonzero constant mean curvature, without
\eqref{e:grid}. In particular the neighboring launches on
the field itself may focus in one direction.
\end{theorem}

\begin{proof}
We give the replacement for \eqref{e:relabel}. Work near
one launch, with coordinates $x^1,x^2,x^3$ so that the
first two columns of $A$ together with $W$ are independent.
Use the modified Hamiltonian up to the common finite
time in Corollary~\ref{c:slowangle}, writing $\Phi$ for the
resulting smooth symplectic map from the base. We can
reserve any required finite orders by decreasing $\eta$.
For any partial choice of the second regions put
\[
       C=\Phi\Xi_\infty\widetilde J,\qquad C_0=\Phi J,
             \qquad (y,q)=C^{-1}(a,z)
\]
in position and momentum coordinates. Locally take an
action $B$ for $C^{-1}$, so $q\,\dd y=z\,\dd a+\dd B$.
Use a fixed normalization for this primitive. By the
block inverse formula for a symplectic matrix, if $C^x$
is the position component,
\[
        B_z=(\partial_z y)^t q=-(\partial_q C^x)q .
\]
Thus on the reference graph $(a_0,z_0)=C_0(x,P(x))$ we
have $B_{0,z}=-W+o(1)$ and $\dd_x a_0=A+o(1)$.

Prescribe $a=(\id+u)a_0$ with the same random shifts
as in Theorem~\ref{t:normal}. We seek $z(x)$ and a scalar
$S(x)$ satisfying
\begin{equation}\label{e:radialaction}
       S=B(a,z),\qquad
       \partial_j S=P_j-z\cdot\partial_j a\quad(1\le j\le3).
\end{equation}
Then $C^{-1}(a,z)$ gives a parametrization $y(x)$ of the
surface with $q\,\dd y=P$. Thus the particles have exactly
the prescribed launch covectors after pullback.

Solve the first equation and the equations for $j=1,2$
algebraically for $z$ as a function of
$(x,S,\partial_1 S,\partial_2 S)$ near the reference
solution. The three rows in $z$ are independent by
\eqref{e:radialfield}. The last equation is now a scalar
Hamilton--Jacobi equation with time $x^3$. Set
$S_0=B_0(a_0,z_0)$, the reference solution. On the
coordinate plane through the chosen launch, taken as
origin, prescribe
\[
       S=S_0+r(\gamma_0+\gamma_1 x^1+\gamma_2 x^2),
              \qquad r=e^{-3Y}
\]
with $\gamma$ uniform in the unit ball, independently
of the position shifts. On a smaller fixed box the
solution is smooth and close to $S_0$.
Indeed for $\partial_3 S=G(x,S,p)$,
$\bar x=(x^1,x^2)$ and $p=\partial_{\bar x}S$, follow
\[
       \dot{\bar x}=-G_p,\qquad \dot S=G-p\cdot G_p,
                    \qquad \dot p=G_{\bar x}+G_S p .
\]
The spatial projection is initially the identity and
stays invertible on a fixed short interval. Differentiating
these equations gives locally Lipschitz dependence, and
the corresponding first variation bounds, in each fixed
order with finitely many extra orders on $C$ and $a$.
These bounds include $z$ and $y-\id$ by the algebraic
formulas. In particular no closedness of $P$ is needed.

At fixed $x$ and fixed position shifts, $z(x)$ has density
at most $Cr^{-3}$. To see this, divide the differential
of $(S,p)$ in $\gamma$ by $r$. On the initial plane this
gives the identity at the origin and a shear nearby. On
a sufficiently small box the differential is uniformly
close to the identity by the characteristic equations,
giving injectivity and a Jacobian bound. Now use the
algebraic change from $(S,p)$ to $z$.
This freedom of the initial action supplies the momentum
distribution used in Corollary~\ref{c:slowangle} directly
on the surface of prescribed mean curvature.

Take finitely many such boxes covering the compact
set. Inside them take balls still covering the set
while their radii vary in small fixed intervals. By
averaging choose the radii to lose mass $O(e^{-\nu Y})$
within $10e^{-\nu Y}$ of the spheres. Use each solution
on its ball outside the preceding balls, cutting the
displacement to zero in the discarded strips. This gives
one smooth diffeomorphism. Indeed the local displacements
can be taken $O(e^{-3Y})$ through the required orders by
increasing $L_0$, and the cutoffs cost $O(e^{j\nu Y})$
in order $j$. Take $\nu$ small. The resulting data have
size $O(e^{-2Y})$ relative to the original ones.

For a retained mark in $Q_i$ the modified terminal
position is within $2e^{-dR_i}$ of $o$, and the momentum
within $Cr$ of $p_\infty$. Use the slab estimate
\eqref{e:slabnormal} with this momentum, losing probability
$O(e^{-c'Y})$ in $\gamma$. For the other choices the
trajectory is on the plateaux through $t_i$.

At fixed $\gamma$ the variation of the phase on the
base in $v=e^{-dR_i}\alpha_i$ now costs $C e^{C'\chi R_i}$,
by the characteristic equations and the derivative bounds
on $\psi_i$. Its modified position at $t_i$ still has
derivative $I+o(1)$ in $v$. In fact the derivative on the
base of the position tail is $O(e^{-c'R_i})$, by integrating
the second Hamiltonian derivatives along the modified
trajectory after $t_i$ as in \eqref{e:approach}, using the
bounded derivative of the flow. Take $C'\chi<c'/2$.
This proves the entrance density estimate for the modified
positions before removing the slab events. The later changes
at fixed shifts have the same bounds as before by the
local Lipschitz estimates for \eqref{e:radialaction}.
The successive choices of second regions, averaging and
rescaling of $Y$ in Theorem~\ref{t:normal} complete the proof.
\end{proof}

\subsection{Prescribing a tangent vector}

\begin{corollary}\label{c:fixedvector}
On a compact uniform family prescribe a smooth nonvanishing
vector field $V$ on the initial surface as a particle
three-velocity, of norm less than one, or as a direction
of emission of light. For light normalize it in each
metric. Assume \eqref{e:slowangle} and suppose the limiting
derivative of terminal position in the initial covector
has rank three for particles or two for light. Then the
conclusions of Theorem~\ref{t:radialfield} hold with this
prescription.
\end{corollary}

\begin{proof}
Use the same $C,a$ and inverse $(y,q)$ as above.
Write $g$ for the metric on the surface before relabeling
and use flow coordinates of $V$. For particles $y_z$
is invertible by the symplectic inverse formula, so we
can take $z=z(a,y)$. Solve along $V$ the ordinary
differential equation
\[
        \dd y\,V=q^\sharp/\sqrt{1+|q|_g^2}
\]
with $y=x+r\gamma$ on a transverse plane. As before
$r=e^{-3Y}$ and $\gamma$ is uniform in a ball. This
prescribes the velocity after pullback. The flow in $y$
has bounded Jacobian and inverse on a small box, giving
the bound $Cr^{-3}$ for the density of $z$.

For light use the same spatial cutoffs and apply the energy
cutoff to $L/|p|$. This keeps homogeneity on the momentum
range in use, including a fixed neighborhood of the
reference scales. Thus $y$ and $n=q^\sharp/|q|_g$ depend
only on $a$ and $\omega=z/|z|$. In angular coordinates
$y_\omega$ has rank two by the hypothesis and
$q\,y_\omega=0$ by homogeneity and symplecticity. Solve
\[
             y_\omega\dd\omega\,V-\lambda n
                              =-y_a\dd a\,V
\]
for the two angular derivatives and $\lambda$. This is a
regular ordinary differential equation for $\omega$ with
$\lambda>0$ by comparison with the reference. It gives
$\dd y\,V=\lambda n$. Vary the initial angles as for $y$
above, with two parameters. Their density stays bounded
by $Cr^{-2}$, and a slab of width $\delta$ through zero
cuts area $O(\delta)$ on the unit sphere. This suffices
for \eqref{e:slabnormal} using the reference magnitude
of $z$, since affine scale does not affect the path.

Both ordinary differential equations give the variation
bounds used after \eqref{e:radialaction}. The cutoff
argument at each mark uses only its own reference
momentum, and all the position and count estimates apply.
\end{proof}
\section{A simultaneous count for arbitrary measures}
\label{s:adaptive}

For many observers the same small change will give the
count of Theorem~\ref{t:finite} except on a set of arbitrarily
small prescribed mass. We give a condition directly on the
depths of strong curvature records. In each compact uniform
family let $\theta$ be the width exponent in \eqref{e:est}.
Suppose that for some $D>1$ and all sufficiently large $X$,
\begin{equation}\label{e:ending-gaps}
        \text{there is a record with }\quad
       \cA_i\ge1,\quad X\le V_i\le X^D,\qquad \theta D<1 .
\end{equation}
This permits unbounded digits and ratios of consecutive
depths. We use $\tau=0$ in \eqref{e:ending-threshold}. Indeed
taking $X=2T_i$ in \eqref{e:ending-gaps} gives
$T_{i+1}\le T_i^{D'}$ for any $D'>D$ eventually, by
\eqref{e:ending-read}. Thus the threshold has an inverse power
margin.

\begin{theorem}\label{t:adaptive}
Let $K$ be a compact set of marks as in
Proposition~\ref{p:common}, with terminal labels of
empty interior and \eqref{e:ending-gaps}
uniform on the finitely many pieces.
One can also use $X\le V_i\le\delta X^{1/\theta}$ in
that condition, with $\delta>0$ sufficiently small for
the uniform family and the required orders.
Use the starting points and norm of
Proposition~\ref{p:horizon}, and give $K$ any finite
Borel measure $\mu$. For every $M>0$ and all sufficiently
large $Y$ one smooth vacuum perturbation of size less than
$e^{-Y}$ brings all marks except for mass at most
$e^{-MY}\mu(K)$ to open regions with \eqref{e:endcurv}.
For each successful mark the total number of ends of eras
is at most $J_z(Y)+C_M$. Any smooth vacuum perturbation of
this size preserves at least $J_z(Y)-C$ complete initial
digits on every mark in $K$. One may keep the original
nonzero constant mean curvature when prescribed.
\end{theorem}

Two points in the proof concern small exceptional sets.
The occupied positions on an entrance slice can be highly
concentrated, including when all observers start normal to
one surface. We will predict their distribution using the
reference spacetime and transfer the successful phases back
by volume preservation. Also the width of the available tube
may vary greatly from one observer to the next. We will
choose the spatial mesh at each label from the light speed
at a depth where we can still track the individual observers.

\subsection{An ellipsoid of predicted arrivals}

For each mark $z$ use the six phase readings on $\Sigma_B$
in the family of Section~\ref{s:density}, centred at its
reference arrival. In these coordinates take $\nu_z$
uniform on the ellipsoid
\[
                 r^2 M^{-1} B(0,C_0)
\]
with $M$ as in \eqref{e:normalize} and $C_0$ fixed large.
This choice depends only on the reference solution and
the family. The radii are comparable to $r(r+s_i(A_z))$,
so the density is at most $C r^{-12}$ and all displacements
are $O(r)$. Use a Borel choice from finitely many charts.

Let $G_b(x)$ be the actual arrival with the common random
parameter $x$ and interior change $b$. For any fixed
volume preserving diffeomorphism $\Xi$ on the base with
$\|b\|+\sup|\Xi-\id|\le r^2$, and any Borel set $U$,
\begin{equation}\label{e:probability}
                 \Pr\{\Xi G_b(x)\in U\}\le C\nu_z(U).
\end{equation}
Indeed \eqref{e:normalize} bounds the normalized readings,
$g_z(0,b)=O(r^2)$, and the smallest radius is at least
$C_0r^2$. Thus the corrected arrivals remain in the
ellipsoid. Their density is bounded by a constant divided
by its volume by \eqref{e:density}, since the reading
coordinates have bounded Jacobian and inverse.

\subsection{Choosing a width}

Normalize $\mu(K)=1$ and first seek exponential bounds
with some positive exponent. Fix $\Sigma_B$ from
Theorem~\ref{t:arrivals} for the individual marks, and take
$r=e^{-Y}$. Put $Y_0=\beta Y$ with $\beta>0$ small enough
that a phase change $O(r)$ on $\Sigma_B$ in the reference
solution gives position and frame velocity errors at most
$e^{-Y/2}$ up to $T_o=Y_0$, by \eqref{e:raycost}.
Here $o$ denotes the terminal label of the mark. Write
$s_o$ for this last time and $M_o=m_o(s_o)$. Choose
$R_o$ by \eqref{e:firstR} and take the entrances of
Lemma~\ref{l:dense} with $D_*>13/\beta$, using $U$ as
for Theorem~\ref{t:finite}. The required order and precision
in \eqref{e:ending-accuracy} are fixed so that the return to
$\Sigma_B$ will give the errors required by
\eqref{e:probability}.

The key consequence of \eqref{e:ending-gaps} is
\begin{equation}\label{e:ending-width}
    M_o\ge c R_o^{1/D},\qquad
    M_o\ge c (R_o/\delta)^\theta
                   \quad\text{in the respective cases}.
\end{equation}
Indeed take $X=(R_o/8)^{1/D}$ or $(R_o/(8\delta))^\theta$.
By \eqref{e:ending-read} the
corresponding center has depth in $[X/2,R_o/4]$ and
$u_i\le U$. By \eqref{e:ending-after}, $m_o[2T_i]\ge 2\kappa T_i$.
Minimality of $R_o$ implies $2T_i<Y_0$, which proves
\eqref{e:ending-width}.

It suffices hereafter that, with $c_*>0$ sufficiently small,
\begin{equation}\label{e:weakgap}
                         R_o^\theta\le c_* M_o .
\end{equation}
Take dyadic lengths $a_o$ comparable to
$\exp(-L R_o^\theta)$ with $L$ fixed large enough that
$1000a_o$ fits with margin in all tubes from the late surface
through the last reference section. Indeed
$m_o\le C R_o$ there by Lemma~\ref{l:dense} and we may
use the radius $e^{-2m_o^\theta}$ in Lemma~\ref{l:return}.
For any fixed small $\eta>0$ we can arrange
\[
       |\log a_o|=o(R_o),\qquad
       |\log a_o|\le\eta\min(M_o,Y)
\]
by taking $c_*$ small after $L,\eta$, since $M_o\le CY$.
These choices can be made measurably. The first
attainment for $R_o$ is a closed test on each compact depth
interval since the central depths and the speeds depend
continuously on the label there.

\subsection{Predicting the occupied cells}

Take the predicted phases on $\Sigma_B$ with law
$\nu_z$, and follow them in the reference
solution. For each $o$ let $\tau_o$ be the time at which
$m_o=\nu Y$, with $\nu>0$ a small fixed constant. All
predicted positions at $\tau_o$ are in $B(o,a_o/10)$.
If $\tau_o\le s_o$, use the comparison up to $s_o$ and
the light travel tail $C e^{-c\nu Y}$ from $\tau_o$.
Otherwise use the comparison to $s_o$ and the light travel
from there to $\tau_o$, at most $C e^{-c M_o}$ by
monotonicity and the time power bound of \eqref{e:est}.
Indeed the speed is bounded by a geometric mean of the
bounds from these two estimates. The tube remains wide
enough since $m_o\le\nu Y$ and $R_o\ge\beta Y$. This
argument uses the same trajectories for every choice of
mesh below.

Translate the nested dyadic grids in each region by one
common vector. For every $o$ use the cubes of side $a_o$
at distance at most $2a_o$ from $o$. Retain the maximal
cubes under inclusion, writing these as $Q_i$, of sides
$a_i$. They have disjoint interiors. Give each a label $o_i$ which selected
it at its own scale. Every predicted position at $\tau_o$
lies in a retained cube with $a_i\ge a_o$, so
$|o-o_i|\le5a_i$ for that cube. The fixed groups belonging
to different regions have positive separation and can be
treated separately.

Put $g=e^{-\chi Y}$ for $\chi>0$ sufficiently small. For
one fixed predicted position the probability of being
within $10g$ of the faces at \emph{any} of the scales is
at most $C g e^{\eta Y}$ for translation uniform in a unit cube.
Sum the inverse dyadic lengths up to the finest scale.
Integrate over the marks and their predicted phases,
then fix a translation with at most this loss. This use of
all faces precedes the choice of representatives and
requires no measurable selection of entrances. Assign
each remaining prediction to its cube at $\tau_o$.

Write $t_i$ for the entrance time at $o_i$, with depth
$S_i$ and $R_i=R_{o_i}$. Then $t_i>\tau_o$ for every
assignment to this cube. Indeed $o$ lies in its inner
tube at $t_i$ so
\[
          m_o(t_i)\ge c\,m_{o_i}(t_i)
                       \ge c\kappa R_i\ge c\kappa\beta Y .
\]
Take $\nu<c\kappa\beta$. Conversely at $\tau_o$,
$m_{o_i}\gtrsim \nu Y$. Hence the travel up to $t_i$ is
$o(g)$ if $\chi$ is sufficiently small. Take $\eta<\chi/2$
also small enough for the travel comparison at $\tau_o$.
All assigned
predictions reach the entrance at distance at least $8g$
from the faces, and have uniformly bounded momentum by
\eqref{e:pbound}.

\subsection{Returning the successful set}

For each cube mix the predictions assigned to it using the
mark measure and send them to $t_i$. Their selection used
different times $\tau_o$, but the flow from the base to
$t_i$ is the same volume preserving map for all of them
in each mass class. The mixture is a subprobability with
position density at most $C e^{12Y}$ by the ellipsoid bound and
the momentum bound. Apply Lemma~\ref{l:dense} with
$a=6a_i$ and $O$ the part of $Q_i$ at distance greater
than $4g$ from the faces. Take $\chi$ smaller than the
interior exponent of that lemma times $\beta$. Thus all
assigned predictions are included in the interior test.
For $n\le R_i<n+1$ there are at most
$C e^{3L(n+1)^\theta}$ cubes by their sizes. Summing
the additional losses gives $O(e^{-cY})$.

Use Lemma~\ref{l:return} for these changes, with the
interiors of the $Q_i$ and with the radius
$e^{-2m^\theta}$ there. The supports are at distance at
least $4g$ from the cube faces. The number bound and
$S_i\ge4\beta Y$ give \eqref{e:ending-regions}, and we take
$\chi$ sufficiently small also for the support separation.
Stop the returns at $\Sigma_B$. By
Section~\ref{s:discs} the enlargements \eqref{e:enlarge}
there lie in the interiors of the retained regions.

Take $\Xi=\Xi_\infty$ of \eqref{e:flowreturn} without
the spreading map. Since $S_i\ge4\beta Y$ the return
precision can ensure $\|b\|+\sup|\Xi-\id|\le r^2$.
If $\Xi G_b(x)$ is a successful prediction, the actual
arrival $G_b(x)$ reaches exactly the predicted entrance
phase by \eqref{e:exactmark}. The successful sets can
be taken Borel by the finite time tests in the interiors
of the regions of Section~\ref{s:packing}. Apply
\eqref{e:probability} to their complements.
Integrating over $\mu$ gives one member with unsuccessful
mass $O(e^{-cY})$ and total change $O(e^{-Y})$ on $\Sigma$.
For the count apply Proposition~\ref{p:horizon} first.
From the matched portion to $t_i$ the actual path lies
in the tube at $o_i$ by \eqref{e:enlarge}, so use
\eqref{e:ending-read} there with \eqref{e:piece}. Its depth
$T_{o_i}$ at the cut is at least a small fixed multiple
of $Y$ because $V=T_{o_i}+O(\log t)$. The number of
strong crossings up to $S_i\le C R_i$ is bounded by
Lemma~\ref{l:count}, and the remaining number by
Lemma~\ref{l:dense}. Finally replace $Y$ throughout the
construction by a sufficiently large fixed multiple of
$Y$, using \eqref{e:count}. This proves
Theorem~\ref{t:adaptive}.
\section{Which populations can be followed?}\label{s:measures}

\subsection{A choice of initial surface}

There are two cases where we can omit the terminal label
hypotheses altogether in Theorem~\ref{t:adaptive}.
They will be useful for keeping an entire specified
population in the quantitative estimate.

\begin{proposition}\label{p:nogrid}
For unrestricted data Theorem~\ref{t:adaptive} holds for any
compact label set for fixed covectors or for velocities specified
by the metric at the emission point, including all normals.
For fixed nonzero constant mean curvature the same holds for
fixed covectors away from zero.
\end{proposition}

\begin{proof}
Use the common base of Proposition~\ref{p:common} for
$\Sigma_B$. All we need in the proof is a smooth family
giving \eqref{e:probability} for each single
mark, with prescribed data on the base. Return these data
to a regular slab about $\Sigma$. In Gaussian coordinates
take small graphs and compose the parametrizations with
small diffeomorphisms of $\Sigma$. In the second case use
only diffeomorphisms of the graph of the required constant
mean curvature. Use graphs given by linear combinations of
fixed functions and diffeomorphisms given by the time one
flows of linear combinations of fixed vector fields. Their
first jets can span all first jets at every point by using
cutoffs of affine functions in a finite cover. Multiply
the parameters in a fixed ball by $r$.

At the reference parameter the values of the vector fields
give arbitrary position changes. With value fixed at zero,
a graph variation with differential $\beta$ gives covector
change $E\beta$ on the original surface, with $E>0$ the
initial energy. Indeed the spacetime covector has normal
component $-E$ and its pullback to the graph is prescribed.
At that point the induced metric has zero first variation,
so this also holds for the stated velocity conventions.
Alternatively a diffeomorphism variation of zero value and
derivative $B$ gives $-B^t p$ for fixed covectors. This is
onto if $p\ne0$. Transport to the base preserves rank by
invertibility of the flow.

On a compact set we therefore have a six dimensional minor
with all singular values bounded below by $cr$ at each
mark, uniformly on the parameter ball for small $r$, with
finitely many possible minors. Freezing the other parameters
gives injectivity by comparison with the reference derivative.
Thus the density is at most $C r^{-6}$. Take $\nu_z$
uniform on a ball of radius $C_0 r$ about the reference
arrival. For $C_0$ sufficiently large this gives
\eqref{e:probability}, also after the stated correction.
\end{proof}

\subsection{An individual choice of tube}

\begin{corollary}\label{c:pop}
Give the mark space any finite Borel measure. Restrict to
marks admitting a regular oscillatory tail with
\eqref{e:ending-gaps} in a tube satisfying \eqref{e:est}.
There is a sequence of smooth vacuum data converging to the
original data in $C^\infty$ such that almost every such
mark enters an open region with \eqref{e:endcurv} for
every sufficiently large index. Its retained initial
record tends to infinite length. The initial surface may
have prescribed nonzero constant mean curvature throughout.
\end{corollary}

\begin{proof}
Use the countable tests in Proposition~\ref{p:common}.
For the gap test use integer lower endpoints, increasing
$D$ slightly, and rational exponents with the strict
inequality in \eqref{e:ending-gaps}. The strong threshold may be
relaxed to $\cA\ge1/2$ when passing from a mark to a central
vertical. Indeed the readings differ by $\cE$, and the
proof of \eqref{e:ending-width} uses only a fixed upper bound on
$u_i$. This also permits selection of the tests by terminal
label for multiple marks with that label. Equivalently the
test on each history uses its own transverse records,
a countable Borel test as in Proposition~\ref{p:calibration}.
For \eqref{e:est} one can use the finite tests
\eqref{e:ending-test} on the stated tube and leave room for a
slight increase of $\theta$. All the strict inequalities
persist in the common clock by Section~\ref{s:common}.

One can use different $D,\theta$ on finitely many compact
pieces. If pieces share labels, select one permissible
pair on the center using the first qualifying tests.
Retain separated compact sets of labels by inner regularity
as in Proposition~\ref{p:common}. Their common base can be
taken later, with separated regions. Impose \eqref{e:grid}
as well. Each of these selections costs arbitrarily little
mass. Apply Theorem~\ref{t:adaptive} with orders increasing
and total omitted masses summable. This proves the claim.
\end{proof}

For instance \eqref{e:ending-gaps} works with any width exponent
$\theta<1$ when the logarithms of successive large strong
readings of $V$ in increasing order have ratio tending to
one. If $h(t,o)\le C t^{-\delta}$ for some $\delta>0$, the
interval test in \eqref{e:ending-gaps} holds with some finite $D$.
Indeed in a free portion at $T=2X$ the $q$ of the next
transition equals the minimum rate of $G$ up to $\cE$
by \eqref{e:vel} and the incoming comparison. Thus it is
bounded below by an inverse power of $X$. At a central
part use \eqref{e:gap} for the same conclusion. Through
the next end of an era this $q$ is unchanged by the
subtractions. In particular $h$ at that end is bounded
below by a fixed multiple of $q$, so the ending time
is bounded by a power of $X$. The record there suffices,
including the case that the initial central part itself
ends an era. This gives the corollary when the width
exponent can be taken sufficiently small for that $D$.

\subsection{Choosing the perturbations before the population}

The exceptional fraction can be made uniform in a different
sense. A finite list of vacuum perturbations can be fixed
before specifying even a single observer. The list uses
no sampling law for the marks.

\begin{corollary}\label{c:list}
In Theorem~\ref{t:adaptive}, including the cases of
Proposition~\ref{p:nogrid}, take $M>0$. For each sufficiently
large $Y$ there is a probability distribution of finite
support on the allowed data at distance less than $e^{-Y}$.
For every $z\in K$ the probability of entering a Kasner
end with at most $J_z(Y)+C_M$ recorded ends of eras is at
least $1-e^{-MY}$. Thus any group of at most $e^{MY/2}$
marks, specified after the distribution is chosen, succeeds
together with probability at least $1-e^{-MY/2}$.

The same conclusions hold for Theorems~\ref{t:fields},
\ref{t:normal} and~\ref{t:radialfield} on sets with uniform
margins and no ties, including Corollary~\ref{c:slowangle}
when the terminal labels have empty interior.
Without margins we may draw one common $\tau$ uniformly
in $[0,1]$ independently of the data.
\end{corollary}

\begin{proof}
Use the preceding proof with $2M$. Its constants and
threshold for $Y$ are independent of the measure. In
particular the grid shifts, choice of parameter and selection
of interiors for the final matching may depend on that
measure, but use only the uniform estimates.

For fixed resulting data each successful mark has a relative
neighborhood of success in $K$, allowing a bounded increase
in the count. To see this, follow the mark to the interior
of the final region. On this finite segment all the negative
crossings are transverse, the index is defined and avoids
zero, and the final portion has positive real part. Nearby
marks have the same number of crossings, starting on the
same piece. All the decisions up to the matched cut are
strict by Proposition~\ref{p:horizon}. From the cut onward
the proof bounds the number of crossings even with the
relaxed test $\cA\ge1$. Thus ties in the last few decisions
do not matter. The reference value $J_{z'}(Y)$ for points
$z'$ close to $z$ is at least $J_z(Y/2)$, by strict
decisions on a fixed finite segment on which $V\le Y/2$.
Use \eqref{e:count} and the interior light travel margin
at the final section. We obtain for each choice of data
an open set of success with one common enlarged constant.

In the case without margins apply this argument just to
the bound on strong crossings after the matched portion,
with $Y$ replaced by a sufficiently large multiple $Y'$
of $Y$. Use the continuous cut at central depth $bY'/2$
in the common chart for this purpose. This only adds a
bounded number by Lemma~\ref{l:count}, leaving room in
the matching estimate. The upper bound on the number
with strength at least one after this cut is open on the
successful segments, allowing one extra crossing at the
cut. For any single mark, \eqref{e:ambiguous} and the bound
on the number of crossings give probability less than
$e^{-2MY}$ of any ambiguous decision up to the cut, for
$Y'/Y$ sufficiently large. Thus it suffices to obtain the
finite law for the open sets, with the other $e^{-2MY}$
of the probability allowed for the independent choice
of threshold.

Let $F$ denote the closed complement of each such set.
With $a=e^{-MY}$, or $a=e^{-2MY}$ in the last case,
the conditions $\mu(F)<a$ give an open cover of
the compact space of probability measures on $K$ in the
weak topology. Use a finite subcover $F_1,\ldots,F_l$.
The convex hull of the vectors
$(\mathbf1_{F_j}(z))_{j=1}^l$, $z\in K$, is a compact
polytope disjoint from $[a,\infty)^l$. Indeed any
intersection would be witnessed by a finite atomic
measure. Strict separation gives a normal with nonnegative
components, which we normalize to sum to one. These are
the required probabilities. The last assertion follows
by addition.
\end{proof}
\section{Spatial resolution and accuracy of the initial data}
\label{s:radii}

There are two ways to lose a prediction of the first $n$
eras. We may displace the observer on a given initial
surface, or change the gravitational data while keeping
the observer fixed. In the spatially varying solutions of
\cite{Spatial}, these two accuracies have very different
orders. Their fluctuations are nevertheless the same.

Use the vacuum three-tori and their compact retained set
$K$ of normal observers from \cite[Theorems A and B]{Spatial}.
The volume fraction of $K$ can exceed $1-\epsilon$ for any
$\epsilon>0$. Use the normal geodesic from the same point
of the initial torus in each perturbed development. In this
section count the first era from launch and use $\cA\ge4$
for an ending. For $x\in K$ put
\begin{equation}\label{e:radii}
 \begin{aligned}
  r_n(x)&=\dist(x,\{y\in K:\text{the first $n$ digits differ
                                    from those of }x\}),\\
  e_n(x)&=\inf\{\|\widetilde d-d\|_q:\text{the normal at }x
       \text{ fails to reproduce the first $n$ digits}\}.
 \end{aligned}
\end{equation}
Here $d$ is the given data and the infimum is over smooth
vacuum data with the norm of Proposition~\ref{p:horizon}.
Failure includes an end before completing the digits.
For definiteness require the finite record to be regular
through the last required reading. This means $\cI\ne0$,
only transverse intersections with the negative real axis,
no threshold ties and no passage through zero on this part
of the index curve. These open conventions hold on the
reference histories. Cap either radius at $e^{-1}$, which
only affects the initial indices in the almost sure results.

\begin{theorem}\label{t:radii}
The maximal developments of all sufficiently close smooth
vacuum data have trivial conformal group. For almost every
$x$ with respect to volume on $K$,
\begin{equation}\label{e:twoerrors}
 \begin{aligned}
            \log\log(1/e_n(x))&=-\log r_n(x)+O_x(\log(n+1)),\\
       \lim_{n\to\infty}\frac{\log\log(1/e_n(x))}n
              &=h_G,\qquad h_G=\frac{\pi^2}{6\log 2}.
 \end{aligned}
\end{equation}
With $x$ sampled by volume in any fixed positive volume
subpopulation, linearly interpolate the pairs
\begin{equation}\label{e:path}
   \left(\frac{-\log r_n-nh_G}{\sigma\sqrt N},
         \frac{\log\log(1/e_n)-nh_G}{\sigma\sqrt N}\right)
                         \quad\text{at }t=n/N ,
\end{equation}
starting at zero. They converge in law locally uniformly
to $(B_t,B_t)$, where $B$ is standard Brownian motion and
$\sigma^2>0$ is the Gauss variance of
\cite[(2.13)]{Spatial}.
\end{theorem}

We first verify the hypotheses and the assertion about
symmetry, then compare the radii with a single continued
fraction interval.

\subsection{The retained population}\label{s:ending-retained}

Here is the dictionary with the construction in
\cite[Sections 3--8]{Spatial}. Its time $t$ is harmonic
by (3.1) there. In its notation put $T_*=\sqrt t$ and
allow $P$ to be a polynomial in $1+\log T_*$. The estimates
(4.13), (6.6) and Theorem 6.1 there give on tubes of radius
$e^{-P}$
\[
          \|D\|\le e^{-T_*/P},\qquad
          1/(T_*P)\le h\le P/T_*,\qquad
                         T_*/P\le H\le T_* P .
\]
The triangular orthonormal frame gives bounds $e^P$ for
all fixed label derivatives of $k,c,A$, changing $P$
with the order. Indeed in (3.5) there the off-diagonal
terms in orthonormal components use the first powers of
the swap exponentials. The brackets use the curvature
exponential and the scaled spatial derivatives. Each
active exponential has the same moderate bounds on the
single transition profiles and the inactive ones are small.
The rotation to the Fermi frame preserves these bounds.
Its generator consists of the off-diagonal rates of the
triangular frame. Differentiate the rotation equation and
use the orthogonal propagator at each order, integrating
over a time interval of length at most $T_*^2$ on the
nested tubes. The new brackets add only first frame
derivatives of the rotation. A fixed initial regular part
has bounded derivatives.

Thus \eqref{e:ending-tube} and \eqref{e:slices} hold on smaller
tubes, with $L=t^{1/3}$ for example and arbitrarily small
fixed $\theta>0$. Indeed positive label derivatives cost
$e^P$ against the smaller radius, and each optical
derivative uses a row of $D$ with its small bounds.
The normal positions have the required margins by (6.8)
there. Use the one common chart of this construction, with
the base extended as in Section~\ref{s:common}. The closed
neighborhoods needed on one late section can all be taken
inside the original chart by compactness of the retained
set. Condition \eqref{e:ending-gaps} follows either from the hit
times or the power bound for $h$ at the end of
Section~\ref{s:measures}. In the former argument the
scales $R_j$ of consecutive eras in \cite[(4.2)]{Spatial}
differ by at most a polynomial in $j$ by (4.4) there, and
grow at least exponentially. Each ending has depth
comparable with $R_j$, as recalled below.

The ending convention agrees with that of \cite{Spatial}
on the reference. Indeed formula (7.4) there gives our
$f(u)$ at the negative crossing, followed by the other
crossing indicating an ending precisely for $u<2$.
The inverse polynomial margins from $2$ and single pulse
accuracy preserve the test at $4$, from the start by
choosing the first scale large. The same estimates for
the eigenvalues exclude zero and give transversality.
The initial fixed part therefore presents no ambiguity in
using Proposition~\ref{p:horizon}.

\subsection{Persistence of the absence of symmetry}\label{s:ending-persistent}

We include the argument since the changing data need not
belong to the family of \cite{Spatial}. On a regular slab
the reference has a point where the curvature operator on
two-forms is invertible, and a nowhere umbilic Cauchy torus
of nonzero constant mean curvature. Both facts persist,
by finite time stability and \eqref{e:jacobi}. Use these
tori also in comparing different nearby data. The arguments
of \cite[Sections 7.1 and 8.1]{Spatial} imply that a conformal
self-map is a homothety and preserves the torus and its time
orientation. We recall why their hypotheses suffice.
For a vacuum conformal change $f^{-2}\g$, $\nabla^2 f$
is a constant multiple of $\g$ and curvature annihilates
$\nabla f$. Hence $f$ is constant by invertibility on
an open set. A homothety preserves
$|\tr K|^3\Vol$ of a constant mean curvature surface.
Two distinct compact Cauchy tori of that kind with equal
value are excluded by the comparison following (8.6)
there. Opposite signs would give a maximal Cauchy torus,
forcing flatness. For equal signs the normal volume
comparison from the torus of larger absolute mean
curvature is strict by initial nonumbilicity. The image
therefore coincides with the torus, so the scale is one
and nonzero mean curvature fixes the normal.

If nonidentity restrictions $\phi_j$ existed for data
converging to the reference, a subsequence would converge
smoothly in the available finite orders to an isometry of
the original torus preserving its second form. Indeed the
metric equation bounds first derivatives and the connection
equation bounds successive derivatives. By Cauchy uniqueness
and triviality on the reference the limit is the identity.
Write the displacement in fixed exponential coordinates,
dividing it by its nonzero $C^1$ norm. The connection
equation bounds the second derivatives of these normalized
displacements uniformly. In coordinates,
\[
   \partial_{ab}\phi_j^k
      =\Gamma^l_{j,ab}\partial_l\phi_j^k-
        \Gamma^k_{j,il}(\phi_j)
                      \partial_a\phi_j^i\partial_b\phi_j^l ,
\]
whose right side vanishes at the identity for each $j$.
A $C^1$ limit of the normalized displacements is thus
nonzero. Subtract and divide the two pullback equations
to obtain a Killing field of the reference spatial metric
preserving the second form. Its flow contradicts triviality
as before. A time oriented isometry fixing the torus
pointwise has identity first jet and is the identity.
All uses of convergence here require only fixed finite
orders, available for $q$ sufficiently large.

\subsection{One cylinder for both errors}\label{s:ending-twoerrors}

Write $w_n(x)$ for the length of the continued fraction
interval of the first $n$ digits of the initial parameter
$U(x)$. With the convergent denominators of
\cite[(2.3)]{Spatial}, $q_0=0$, $q_1=1$, we have
\begin{equation}\label{e:cylinder}
      w_n=\frac1{q_n(q_n+q_{n-1})},\qquad
      q_{n+1}=d_{n+1}q_n+q_{n-1},\qquad d_n\le C n^2.
\end{equation}
Use $a_n=-\log w_n$ and put
$N_x(L)=\max\{n:a_n(x)\le L\}$ for $L\ge0$.
In particular $w_{n+1}/w_n\le1/2$ and each step increases
$a_n$ by at most $C\log(n+1)$.

At the last curvature transition of era $n$ the depth
is comparable to
$R_n=R_1(q_n+q_{n-1}t_n)^2$ with $0<t_n<1$, uniformly
on $K$. Indeed the two nonzero depths $d,e$ of the
unshifted collision in \cite[(4.1)]{Spatial} satisfy
$u^2d+e=R_n$ with $1<u<2$. The shift multiplies their sum
by a bounded positive factor bounded away from zero with
additive error polynomial in $\log R_n$, as in (7.5)
there. Changing from the ending to the negative passage
has the same error by the phase bounds. Use \eqref{e:ending-read}
and monotonicity of $T$ to compare the first attainment of
$V=Y$ with these depths. Up to and including the $n$th
ending the maximum of $V$ is between $c/w_n$ and $C/w_n$.
Consequently counting here from launch,
\begin{equation}\label{e:inversecount}
                     J_x(Y)=N_x(\log Y)+O(1)
\end{equation}
uniformly. Errors in the first finitely many digits only
change the constant.

Apply Theorem~\ref{t:adaptive} and
Proposition~\ref{p:nogrid}. Every perturbation of size at
most $e^{-Y}$ preserves at least $N_x(\log Y)-C$ digits
for every $x$. One perturbation ends the record after at
most $N_x(\log Y)+C_M$ digits except on a fraction
$e^{-MY}$ of the given measure. The constants are uniform
over probability measures on $K$. In particular one can
use a unit atom at any $x$. Substituting $\log Y=a_{n+c}$
and $\log Y=a_{n-c}$ for one sufficiently large fixed
integer $c$ gives
\begin{equation}\label{e:sandwich}
        a_{n-c}(x)\le\log\log(1/e_n(x))\le a_{n+c}(x).
\end{equation}
The first bound can always be witnessed by a genuine
Kasner end before completing the $n$ digits.

These radii are measurable for completed volume. For
$e_n$ the successful finite record is open in smooth data
and the point of $K$ by its strict tests. Each strict
sublevel of the infimum below the cap is a countable union
of projections of closed sets, by restricting the norm
to closed balls of smaller rational radii. We recall the
measurability argument. The smooth vacuum data form a
Polish space as a relatively closed subspace of the
open set of smooth Riemannian pairs. Cover it recursively
by countably many closed subsets of decreasing diameters
tending to zero, each family covering its parent. For
each restricted projection take a Borel hull of its outer
measure inside its closure. Apart from a null set, each
hull is covered by the hulls of the children, by minimality
in measure. A point of the first hull outside the countably
many exceptional sets admits a nested branch. Approximating
it along this branch gives a convergent sequence of data
in a complete metric and a point of the original closed
set. This proves the assertion. The same argument allows
the additional choice of $y\in K$ in a ball about $x$ by
exhausting the open distance condition with closed ones.

On the spatial side the distance in $U$ to the nearer
endpoint is bounded below by $c w_n\min(t_n,1-t_n)$
using the derivative of the inverse branch.
Here $t_n=[0;d_{n+1},d_{n+2},\ldots]$. One has
\[
    \min(t_n,1-t_n)\ge\frac{1}{4d_{n+1}d_{n+2}},\qquad
       \frac{w_{n+2}}{w_n}\le\frac{2}{(d_{n+1}d_{n+2})^2}
\]
by separating $d_{n+1}=1$ from the other cases.
For the other direction increase digit $n$ by one and
keep all earlier digits, $n\ge2$. The new interval is
adjacent to the old one, with length between $w_n/3$
and $w_n$ by \eqref{e:cylinder}. We may require any
fixed number $b$ of following digits to be one, leaving
a subinterval of length at least $c_b w_n$. At a density
point of $K$ we can find a retained point in this
subinterval within distance $C_x w_n$ for all large $n$.
Indeed by the submersion a fixed positive fraction of
the ball projects into the subinterval, and the missing
fraction tends to zero. Thus with the Lipschitz bound for
$U$ we get
\begin{equation}\label{e:ending-separate}
                   c w_{n+2}\le r_n\le C_x w_n .
\end{equation}
This and \eqref{e:sandwich} prove the first line of
\eqref{e:twoerrors}. The second follows from the almost
sure rate in \cite[Theorem A]{Spatial}.

For the process limit use \cite[Lemma 2.4]{Spatial} with
its parameter $L=h_G N$. It gives the assertion for
$a_n$, allowing a shift of one index by \eqref{e:cylinder}.
It applies to every absolutely continuous initial law
of the fractional part of $U$. Indeed tightness transfers
by absolute continuity from Gauss measure. In the proof
with successive twisted transfer operators the first
projection uses only the integral of the initial density
for Lipschitz densities, and $L^1$ approximation gives
the general case. The submersion gives absolute continuity
also on a fixed subpopulation. By \eqref{e:sandwich}
and \eqref{e:ending-separate} the differences of the two paths
from this same process on any fixed time interval are
$O_x(\log(N+1)/\sqrt N)$ almost surely. This proves
Theorem~\ref{t:radii}.

\subsection{Uncertainty in both the point and the field}

For $s>0$ write $l_x(s)$ for the largest common prefix
of $x$ and all $y\in K$ with $\dist(x,y)<s$, allowing
infinity. Let $P_x(s,Y)$ be the number of initial digits
of $x$ guaranteed for every such $y$ and every smooth
vacuum perturbation of size less than $e^{-Y}$. Then
\begin{equation}\label{e:ending-joint}
           P_x(s,Y)=\min\{l_x(s),N_x(\log Y)\}+O(1)
\end{equation}
uniformly. The two upper bounds follow respectively from
the unchanged data and the single mark construction.
For the lower bound put $j$ equal to the minimum. If
$j>0$ the cylinder of length $j$ is identical for all
these $y$. Thus $N_y(\log Y)\ge j$ and the prefix guarantee
at $y$ gives the result.

At any density point of $K$, by \eqref{e:ending-separate} and
geometric decay of $w_n$,
\begin{equation}\label{e:min}
         P_x(s,Y)=N_x(L)+O_x(1),\qquad
                      L=\min(\log(1/s),\log Y).
\end{equation}
There is a simultaneous realization of this bound. For a
single change $\widetilde d$ write $P_x(s,\widetilde d)$
for the common length required above using just that change.
For integer $Y\to\infty$ there are perturbations $d_Y$ of
size less than $e^{-Y}$ such that at almost every $x$,
\begin{equation}\label{e:onechange}
                    P_x(s,d_Y)=N_x(L)+O_x(1)
\end{equation}
for all sufficiently large $Y$ and all sufficiently small
$s$ at once.

Indeed use the single change from Theorem~\ref{t:adaptive}
at each $Y$, with exceptional fractions summable. The
length at $x$ itself is eventually at most
$N_x(\log Y)+C$. For the spatial upper bound take
$n=N_x(\log(1/s))+k$ with fixed $k$ large enough that
$C_x w_n<s$. Use the adjacent cylinder in the proof of
\eqref{e:ending-separate} with $b$ following ones, where $b$
exceeds the uniform error in the guaranteed prefix relative
to $N_y(\log Y)$. The resulting $y$ has
$w_{n+b}(y)\ge c_b w_n(x)$. If $N_x(\log Y)\ge n+j$
with $2^j c_b\ge1$, then $w_{n+b}(y)\ge1/Y$.
Hence the different $n$th digit of $y$ persists under
\emph{every} allowed perturbation. Otherwise the bound
at $x$ suffices. Together with \eqref{e:ending-joint} this gives
\eqref{e:onechange}.

One can also prescribe the law of the changes before
selecting a point. Draw $d_Y$ for each integer $Y$ from
Corollary~\ref{c:list}, with any coupling across $Y$.
For each fixed density point $x$ of $K$, with probability
one \eqref{e:onechange} holds eventually, simultaneously
in $s$ as above. Only the count at $x$ used the choice of
the perturbation and its failure probabilities are summable.

In particular as $L\to\infty$, under the sampling of
Theorem~\ref{t:radii},
\begin{equation}\label{e:jointlaw}
         \frac{P_x(s,Y)-L/h_G}{\sigma h_G^{-3/2}\sqrt L}
                               \ \Longrightarrow\ \mathcal N(0,1).
\end{equation}
This follows by inverting the central limit law for $a_n$,
since $N_x(L)\ge n$ is exactly $a_n\le L$. The same law
holds for \eqref{e:onechange}. Thus the spatial and
gravitational uncertainties have a common fluctuation
even when $\log(1/s)$ and $\log Y$ agree within the width
of the normal limit.

\readingpart{Terminal populations and measurements at emission}
\addtocontents{toc}{\protect\newpage}
\contentspart{Simultaneous termination without a bound on gaps}
\section{Phase density without a bound on the gaps}\label{s:densitymarks}

The measure in Theorem~\ref{t:adaptive} can charge an
arbitrarily thin set of directions. For long intervals
without a strong crossing we can use a different hypothesis,
on the density of nearby regular phases. In particular it
applies to measures singular in phase space.

Use the common regular base $\Sigma_B$ of
Proposition~\ref{p:common}. Write $J$ for the reference
phase map from $\Sigma$ to $\Sigma_B$. On one of its
separated regions take a compact set $E$ of terminal labels
with uniform \eqref{e:est} and $h_\infty=0$. Let $A$ be
a compact set of phases on the base with these regular tails
to $E$, with uniform margins, bounded momenta and light
momenta away from zero. Consider a compact family $K$ with
$J(K)\subset A$.

\begin{theorem}\label{t:densitymarks}
Given $M>0$, for every sufficiently large $Y$ one probability
law on smooth vacuum changes of size less than $e^{-Y}$ in
the given fixed finite order satisfies for every $z\in K$
\begin{equation}\label{e:densitymarks}
 \Pr\{\text{failure at }z\}
   \le C r^{-6}|B(Jz,Cr)\setminus A|_6+e^{-MY},
                          \qquad r=c_* e^{-Y}.
\end{equation}
Success means arrival in a nonflat Kasner end with at most
$C_M$ strong crossings after the matched part up to depth
$bY$ for some fixed $b>0$. A strong crossing has strength
at least one. With uniform decision margins the total
number of endings is at most $J_z(Y)+O_M(1)$. With nonzero
launch covectors bounded away from zero we may retain a
prescribed nonzero constant mean curvature.

For any finite measure $\mu$ on $K$ with
\begin{equation}\label{e:mean-density}
       \int r^{-6}|B(Jz,r)\setminus A|_6\,\dd\mu(z)\to0
                                  \qquad(r\downarrow0),
\end{equation}
one perturbation suffices at every sufficiently large $Y$
outside mass $o(1)$. This conclusion at fixed nonzero mean
curvature includes zero launch covectors. For almost every
common calibration the two counts $J_z(Y)\pm O(1)$ hold
with $o(1)$ loss, the lower one for all changes. There is
a sequence converging in $C^\infty$ with eventual termination
almost everywhere.
\end{theorem}

\begin{proof}[Proof for unrestricted changes and nonzero covectors]
Put $Y_0=L_0Y$ and choose
$R_o=\min\{T\ge Y_0:m_o[T]\ge\kappa T\}$ at each $o\in E$
by Lemma~\ref{l:count}. The strict contraction after a turn
and compactness bound these depths for each fixed $Y$.
Choose $\theta<\rho<1$ and the dyadic cube containing $o$
of side in $[e^{-R_o^\rho},2e^{-R_o^\rho})$ in one grid.
Keep maximal half-open cubes $Q_i$ with representatives
$o_i$, depths $R_i$ and $g_i=e^{-\chi R_i}$, $\chi$ small.
At $n\le R_i<n+1$ there are at most $C e^{3(n+1)^\rho}$.

Use Theorem~\ref{t:ending-local} with lower cutoff $Y_0/2$
and the volume choice \eqref{e:failset}. The entrance at
$t_i$ has depth in $[R_i,CR_i]$ and $m_{o_i}(t_i)\gtrsim R_i$.
The number of strong passages from depth $bY/2$ to this
entrance is bounded by Lemma~\ref{l:count}, first over the
fixed ratio to $Y_0$, then up to the first contraction and
over another fixed ratio. Support the change at distance
greater than $5g_i$ from the faces. At distances at least
$8g_i$ the unsuccessful entrance phases have volume at most
$C e^{-c_0R_i}$ in the fixed momentum range supplied by
\eqref{e:pbound}. Lemma~\ref{l:return} realizes all changes
at once with returned error below $e^{-3Y}$ for large $L_0$.

Let $\Psi_t$ be the old phase flow from the base. For an
endpoint $o\in Q_i$ the remaining travel after $t_i$ is
$o(g_i)$ by overlap with the tube at $o_i$. Therefore a
failed margin requires a position within $10g_i$ of the
faces at $t_i$. Use volume preservation under $\Psi_{t_i}$
separately for each cube and sum
$C(g_i+e^{-c_0R_i})$. Outside volume $C e^{-cY_0}$ of $A$
the phase $w$ thus has a successful entrance $\Psi_{t_i}w$.
Use \eqref{e:flowreturn}--\eqref{e:exactmark} with no
additional spreading map. There is one symplectic correction
$\Xi_\infty$ within $C e^{-2Y}$ of identity in the required
orders for which the new phase $\Xi_\infty^{-1}w$ has
exactly this entrance. By \eqref{e:enlarge} no later support
reaches the interior in question, so the correcting
Hamiltonian vanishes there from $t_i$ onwards.

Only now randomize the emission using graphs and
reparametrization at scale $r$ as in
Proposition~\ref{p:nogrid}. For each mark the resulting
base phase composed with $\Xi_\infty$ lies within $Cr$ of
$Jz$ with density at most $Cr^{-6}$. Indeed the value of
the reparametrization gives all three position directions.
The graph gradient at zero height gives all momentum
directions with multiplier the positive emission energy.
For nonzero $p$ the derivative $B$ of a reparametrization
alone gives $-B^tp$. Finitely many parameters generate
the first jets uniformly, and after division by $r$ a
six dimensional minor is bounded away from zero. Condition
on the remaining parameters and compare with the limiting
linear map. The regular flow has a bounded inverse. Taking
$c_*$ small and $cL_0>M+7$ proves \eqref{e:densitymarks}.

Integrate the estimate under \eqref{e:mean-density}.
For a general calibration use \eqref{e:ambiguous} and
Proposition~\ref{p:horizon}, giving exponentially small
additional exceptional mass for almost every fixed
calibration. For phase volume one can take $A=J(K)$ by
the Lebesgue density theorem. For an arbitrary measure
supported at density points of $A$ apply bounded convergence.
If $J(K)$ is interior to $A$, \eqref{e:densitymarks} gives
the exponential bound even for singular measures. This
includes compact inner populations in a whole box of
uniform regular tails, by the travel bound integrated
back from each limiting position. Selecting summable
losses and increasing the orders gives the sequence claim.
\end{proof}

\subsection{Arrivals on one scale at fixed mean curvature}

We give the remaining argument, including the zero
section. In the setting of part 2 of Theorem~\ref{t:arrivals}
let $G_z$ be the difference in the $n$ arrival readings
of a tuple. For a fixed $B>2$ sufficiently large put
$s=e^{-BY}$ and prescribe an interior change $b$ of norm
at most $s$. There is one probability law of changes of
size less than $e^{-Y}$ at the same mean curvature, without
rescaling, such that for each $\delta>0$ and large $Y$
\begin{equation}\label{e:balanced-arrivals}
       \Pr\{G_z\in U\}\le
          \delta+C_\delta s^{-n}|U\cap B(0,C_\delta s)|_n
\end{equation}
for all tuples and Borel $U$. The same law works for
every $\delta$.

For the exterior constraints use $L=D\mathcal F(0)$ and
the inverse $R_F$ onto the image in
Section~\ref{s:ending-exterior}, with $LR_F$ a projection
along smooth representatives of the finite quotient $W$.
Write $\pi$ for the quotient map and $\mathcal R_z$ for
the readings before eliminating the constraints. At an
interior beam footprint away from the emission cones and
arrivals the functional $D\mathcal R_z R_F$ on sources
has a smooth kernel. Indeed all iterated commutators of
$R_F$ with a smooth vector field remain bounded in the
same orders by the full extensions and flow conjugation
there. Localize the vector field near the footprint and
move the derivatives through $R_F$. Positive derivatives
on $D\mathcal R_z$ have smooth kernels there by the adjoint
argument of Section~\ref{s:grazing}. Hence all distributional
derivatives have a common negative Sobolev bound locally.
This proves smoothness and uniformity on compact separated
families. The quotient dual is smooth by interior elliptic
regularity.

For a beam $v_\Lambda$ of Section~\ref{s:beams} put
$V_\Lambda=(I-R_F L)v_\Lambda$. Its norm is $O(\Lambda^a)$
in the chosen orders and the correction is as small a
negative power as required. Eliminate the image equation
on $\ker L$, writing $f,g_z$ for remaining constraints
and readings. The quadratic coefficients $Q,B_z$ satisfy,
on a separated trial ray $\alpha$,
\[
 (Q,B_z)(V_\Lambda)\to(a(\alpha),c_z(\alpha))
       =(\pi m,\mathcal Q_z(\alpha)-D\mathcal R_z R_F m).
\]
Here $m$ is the weak constraint limit \eqref{e:momentlimit}
and $\mathcal Q_z$ the uncorrected response. The image
correction at this order is $-R_F\mathcal F_2(V_\Lambda)$,
so the smoothness just proved permits the weak limit.
Mixed terms of disjoint rays vanish in the limit and the
linear readings are $O(\Lambda^{-M})$ with prescribed $M$,
uniform on fixed separated compact sets by the Fourier
estimates of Sections~\ref{s:beams} and~\ref{s:grazing}.

The columns span $W\oplus\mathbb R^n$. A dual with a
nonzero reading component detects an unbounded pole or
logarithm by Proposition~\ref{p:grazing} and
Section~\ref{s:signs}. The footprint terms stay bounded,
so an already displaced ray has nonzero pairing. For the
constraint dual alone one has either sign on the root
region. Take finitely many columns by compactness, adding
root columns with zero interior to their constraint convex
hull if $W\ne0$. Perturb the rays to be pairwise disjoint
and retain small closed parameter boxes about them with
the same open conditions. Incidence with a fixed curve
has measure zero in the five ray parameters.

Take the rays independently uniformly in their boxes and
write $A,C_z$ for the two column matrices. With
$\Lambda=e^Y$, $B/2>3a+2$, $M>B+3a+2$, use
$v=\sqrt s\sum_i\sqrt{t_i}V_{i,\Lambda}$ on a fixed box of
positive weights. Uniformly in $C^1$ of these weights,
\[
 s^{-1} f(v)=At+o(1),\qquad
 s^{-1}(g_z(v,b)-g_z(0,b))=C_z t+o(1)
\]
where the second estimate uses fixed separation from
the tuple. Indeed the errors beyond the quadratic limits
cost $O(\Lambda^{-M}/\sqrt s+\sqrt s\,\Lambda^{3a}
+\sqrt s\,\Lambda^a)$ and $g_z(0,b)=O(s)$. Choose a strictly
positive central solution $At^0=0$. Solve a fixed full
constraint minor for the corresponding weights, taking
the other weights uniformly in a small fixed ball. The
solutions stay positive and converge in $C^1$ to the
linear solutions. The induced derivative $C_z|_{\ker A}$
is onto. On a separated compact set a minor gives a
Jacobian at least $cs^n$ and injectivity by comparison
with its linear limit. This gives the required density
and displacement there. For each tuple the bad incidences
with its curves or emission cones have probability zero.
Their closed relation on a compact product implies that
the probabilities of shrinking neighbourhoods tend to
zero uniformly in the tuple, by taking a convergent
subsequence otherwise. Removing such a neighbourhood after
choosing the law proves \eqref{e:balanced-arrivals}.

To finish Theorem~\ref{t:densitymarks} impose \eqref{e:grid}
with arbitrarily small mass loss. Move to the discs of
Theorem~\ref{t:arrivals}, keeping a relative neighbourhood
in $A$ of the retained compact set by continuity of the
endpoint. The fixed regular flow preserves \eqref{e:mean-density}
up to constant radius factors. Choose $c L_0>6B+1$ and
the interior changes small enough that both their norm
and the compensating displacement are $O(s)$, with the
former at most $s$. Use \eqref{e:balanced-arrivals} on
single phases and volume preservation of $\Xi_\infty$.
The failure probability at a retained mark is at most
\[
 \delta+C_\delta s^{-6}
       \big(|B(Jz,C_\delta s)\setminus A|_6+e^{-cL_0Y}\big).
\]
Integrate, let $Y\to\infty$, then let $\delta$ and the
preliminary mass loss tend to zero. The exponent $B$
depends on the orders, and $c$ on the original local
volume and margin estimates. The new fixed base changes
the threshold for $Y$ only. Thus the bound on the number
of strong crossings is uniform, as required.
\section{Density at a terminal label}\label{s:densitylabels}

Use the regular family of Section~\ref{s:densitymarks}.
Write $w=Jz$ and $(x(t),p(t))=\Psi_t w$. At terminal
label $o$ put $m(t)=-\log\|D(t,o)\|_{\op}$,
$T(t)=-\log N(t,o)$ and
\[
   \lambda(t)=\big(\mu_0^2N(t,x(t))^2+
                    |D(t,x(t))p(t)|^2\big)^{1/2},
                    \qquad \mu_0=0,1 .
\]
By \eqref{e:pbound} the momenta have limits $p_\infty$,
nonzero for light.

\begin{theorem}\label{t:densitylabels}
There is a set of labels of Hausdorff dimension at most
two depending only on the frame. Outside this set the
following holds for all marks with
\begin{equation}\label{e:energy-two}
            \limsup_{t\to\infty}\frac{\log(1/\lambda(t))}{m(t)}<2 .
\end{equation}
One can choose a single compact regular phase set $A$
containing the marks on the base such that for every $P>0$,
\begin{equation}\label{e:label-phase}
 r^{-6}|B(w,r)\setminus A|_6
    \le C r^{-3}|B(o,Cr)\setminus E|_3+C_P r^P
\end{equation}
for small $r$. In particular Theorem~\ref{t:densitymarks}
applies whenever the terminal label law is absolutely
continuous and \eqref{e:energy-two} holds almost everywhere.
The terminal momentum need not be continuous in the label.
\end{theorem}

\begin{proof}
Outside a set of labels of Hausdorff dimension at most
two we have, for every $\epsilon>0$ and fixed order $j$,
on $|y-o|\le e^{-\epsilon m(t)}$,
\begin{equation}\label{e:relative-speed}
 |\partial^jD(t,y)|\le e^{-m(t)+o_j(m(t))},\qquad
 |\partial^jN(t,y)|\le e^{-T(t)+o_j(T(t))}.
\end{equation}
The lapse estimate follows from \eqref{e:est}.

Here is a polynomial estimate for the first bound. In a
unit cube the set
\[
                 |\partial_e^j P|\ge M^j|P|
\]
for a nonzero polynomial of bounded degree, unit direction
$e$ and $j\ge1$ meets only $O(M^2)$ grid cubes of side
$1/M$ in dimension three. Indeed its volume is $O(1/M)$.
On almost every line parallel to $e$, factor the restriction
over $\mathbb C$. The inequality requires a root within
$C/M$, by the product rule. The boundary in the cube
lies on the zero set of a nonzero polynomial of bounded
degree. Such a zero set in dimension $d$ meets $O(M^{d-1})$
cubes. Induct on dimension and degree, starting with the
root bound. Count cubes with a zero on a face by restriction
to grid hyperplanes, including the bounded number of
identically zero restrictions per direction. In any
remaining cube with a zero, the boundary has constant
sign. An interior extremum gives a zero of a fixed
nontrivial first derivative, as needed.

Use integer times $l$ with $n\le m_o(l)<n+1$, at most
$C n^b$ possibilities. Fix $j\ge1$, $\eta>0$ and cover
the labels by cubes of side $R=e^{-\delta n}$ for
$0<\delta<\eta/(2j)$. In each cube meeting this class,
Taylor approximation of $D$ to sufficiently high fixed
degree has error below $e^{-3n}$ through order $j$ by
\eqref{e:est}. Wherever $|\partial^j D(l,o)|>e^{-n+\eta n}$,
a component polynomial satisfies the preceding test
after rescaling, with $M=\lfloor R e^{\eta n/(2j)}\rfloor$.
Use finitely many directions by polarization and
$|P|\le C e^{-n}$ at the label. Thus the failures at
level $n$ are covered by $O(n^b R^{-3}M^2)$ cubes of
side $R/M$. Their limsup has dimension at most
$2+2j\delta/\eta$. Send $\delta$ to zero and take
countably many $\eta$ decreasing to zero.

This proves the derivative estimates at the labels at
integer times. Taylor expansion now gives the same bounds
on balls of radius $e^{-\zeta m}$ for any fixed $\zeta>0$.
Contraction bounds the speeds on these balls between
integers, since the logarithmic rate at the centre is
bounded. Taylor approximation and polynomial norm
equivalence on smaller balls then cost $C e^{j\zeta m}$
for order $j$. Taking $\zeta$ arbitrarily small gives
\eqref{e:relative-speed}. For any finite list of tests
one has uniform thresholds on compact pieces after
arbitrarily small volume loss.

Fix a large $K_0$ and take $m(s)=K_0\log(1/r)$. We claim
\[
               \Psi_s B(w,r)\subset B(\Psi_s w,Cr).
\]
On the spatial ball of radius $e^{-m/(2K_0)}$ and bounded
momenta, $B=(\mu_0N,Dp)$ and its first two phase derivatives
are bounded by $b=e^{-m+o(m)}$. For $L=|B|$ and the
reference phase $z_0(v)$,
\[
 |\,\dd L(z)-\dd L(z_0)|\le
          C(b+b^2/\lambda(v))|z-z_0|.
\]
Indeed the unit vectors differ by at most
$2|B(z)-B(z_0)|/|B(z_0)|$. Only the reference trajectory
needs the lower energy bound. The coefficient is integrable
by \eqref{e:energy-two} and the power lower bound on $m$.
Gronwall gives the claim, since the available radius is
at least $\sqrt r$ and the reference displacement from
$o$ is $O(e^{-cm})$. Increase $K_0$ if necessary. The
factor $C$ can be fixed independently of $K_0$. Beyond
a late time depending on $K_0$ take the integral of
the coefficient below one. Up to this time shrink $r$
and use the integrable central Hessian with an additional
unit of integral.

Take $A$ to include all phases in a slightly enlarged
compact momentum range remaining within closed margins
$Ce^{-c m_y(v)}$ of a common $y\in E$ at all late times.
Use a fixed late base and pull back to $\Sigma_B$ if
necessary. This is compact by projection of the closed
conditions with $y\in E$ and finite time dependence.
From any later slice at position $y\in E$ and in the
required momentum range the backward change to time $s$
is at most $C e^{-c m_y(s)}$ in phase by \eqref{e:pbound}
and the speed integral, remaining inside these margins.
Consequently in a box $B_0$ of side $C'r$ containing the
displayed image at $s$, the volume of $\Psi_s A$ is at
least
\[
     |(E\times\mathbb R^3)\cap B_0^{-\delta}|_6,\qquad
                    \delta=C e^{-c' K_0\log(1/r)} ,
\]
where the superscript removes the boundary strip. Indeed
$m_y(s)\gtrsim m_o(s)$ there by overlap, and the indicated
set can be pulled back from arbitrarily late times, preserving
volume. Every subsequential limit is in $\Psi_s A\cap
\overline B_0$ by the closed margins. Use outer regularity.
Thus the missing volume is at most
$C r^3|B(o,C''r)\setminus E|_3+C r^5\delta$. Choose
$K_0$ to make $\delta\le r^{P+1}$ and pull back by the
injective phase map. This proves \eqref{e:label-phase}
without a uniqueness assumption at infinity.
\end{proof}

By \eqref{e:relative-speed} the position and momentum
tails are $e^{-m+o(m)}$. Thus
$D(t,x(t))p(t)=D(t,o)p_\infty+O(e^{-2m+o(m)})$.
It suffices that $|D(t,o)p_\infty|\ge e^{-(2-\eta)m}$
eventually for some $0<\eta<1$. This holds almost surely
if the conditional law at $o$ assigns every slab
$|e\cdot p|\le d$ for unit $e$ mass at most $C_o d^{a_o}$
with $a_o>0$. Use a largest right singular direction at
integer times and sum the bounds for
$d=e^{-(1-\eta)m}$. The equation $D'=-G D$ fills the
gaps on decreasing $\eta$. For particles the condition
$T\le(2-\eta)m$ alone also suffices.

\subsection{Symplectic extensions of the terminal map}

Even when the terminal labels have empty interior we can
retain a canonical change of phase coordinates.

\begin{theorem}\label{t:phasejets}
Fix a positive integer $k$. Over the labels satisfying
\eqref{e:relative-speed}, consider the marks with
\begin{equation}\label{e:phaseorder}
              \limsup_{t\to\infty}
             \frac{\log(1/\lambda(t))}{m(t)}<1+1/k .
\end{equation}
On countably many pieces covering these marks, the
map from the base to $(o,p_\infty)$ agrees with a local
$C^k$ symplectomorphism. The derivatives through order
$k$ of the finite time maps converge there to its
derivatives.

Outside a set of Hausdorff dimension at most five in
the six terminal coordinates the assertion holds for
every $k$. For any finite Borel law on this complement
one can use smooth symplectomorphisms on countably many
pieces of full measure. For light the exceptional
dimension is at most four after suppressing the scale.
\end{theorem}

\begin{proof}
Take $\sigma<1/k$ with strict room in \eqref{e:phaseorder},
and small $\delta>0$ with $k\sigma+(k+1)\delta<1$ and
$\delta$ below the exponent in the travel bound
$Ce^{-cm}$. Work in bounded momentum ranges and on
pieces with uniform thresholds, keeping room also in
the finitely many tests of \eqref{e:relative-speed}
below. Countably many choices suffice.

On $[l,l+1)$ group labels by $n\le m_o(l)<n+1$. In
each group take a maximal net of spacing
$R_n/10$, $R_n=e^{-\delta n}$. Use cutoffs one on
the half balls of radius $R_n$ and supported in the
balls. There and throughout this unit interval
\[
  \|D\|_{\op}\asymp e^{-n},\qquad
        |\partial^j(D,N)|\le e^{-n+\delta n/2}
                                      \quad (1\le j\le k+1)
\]
by \eqref{e:relative-speed}, taking the comparison
radius slightly larger. In particular only $O(1)$
different $n$ overlap. Divide the cutoffs by a smooth
function of their sum, positive and equal to the sum
when it is at least one. This gives a partition near
every trajectory in the piece.

On a ball of index $n$ replace the Hamiltonian
$|(\mu_0 N,Dp)|$ by the same norm smoothed inside radius
$e^{-(1+\sigma)n}$ in its argument, by rescaling a fixed
smooth function. Use also a fixed momentum cutoff.
The sum with the partition weights agrees with the
actual Hamiltonian near each trajectory by the strict
margin. Its derivatives of order $j\le k+1$ cost at most
\[
       C_j\exp\big((-1+(j-1)_+\sigma+j\delta)n\big)
\]
per summand by the chain rule. As $n\gtrsim l^{1/b}$,
the vector field has integrable $C^k$ norm. The flows
from a late slice and their inverses therefore converge
in $C^k$ to inverse symplectomorphisms by the variation
equations. Compose with the original finite flow from
the base. All jets through order $k$ are the original
ones along the selected trajectories.

For the dimension bound, labels excluded in
\eqref{e:relative-speed} cost at most five dimensions
with the momentum. For the others it suffices that
\[
                  |D(t,o)p_\infty|\ge e^{-(1+\eta)m(t)}
\]
eventually for every $\eta>0$, by the comparison after
Theorem~\ref{t:densitylabels}. Fix $\eta>0$ and again
use integer times, allowing a constant in a failure.
For $0<\epsilon<\eta$ work on pieces with uniform
first derivative bound $e^{-n+\epsilon n}$ in
\eqref{e:relative-speed} on label cubes of side
$e^{-\eta n}$. Use one representative in each cube.
All failures there require $p_\infty$ in a slab of width
$C e^{-(\eta-\epsilon)n}$ normal to a largest right
singular direction at the representative. In a bounded
momentum range this costs $O(e^{(2\eta+\epsilon)n})$
momentum cubes of the same side. The limsup therefore
has dimension at most $5+\epsilon/\eta$, using the
polynomial bound on the number of times. Let $\epsilon$
decrease to zero. For light on the faces of a unit cube
use one fewer momentum coordinate, since a slab meeting
the face has a normal with tangential component bounded
below.

Finally after arbitrarily small loss in the given law
use uniform thresholds for every fixed order and every
fixed rational loss. In the preceding construction take
$\delta,\sigma$ tending to zero sufficiently slowly with
$l$, common to all groups at that time, retaining the
bounds through an increasing number of orders. Then
every fixed derivative costs $e^{-n+o(n)}$, proving the
smooth assertion.
\end{proof}
\section{Wave fronts at the terminal end}\label{s:wavefronts}

A terminal field of momenta permits much smaller energies
than \eqref{e:energy-two}. We first give a volume estimate
that allows the spatial error at the end to be larger than
every fixed power of the launch error.

\subsection{Completing the flow}

At a sufficiently late base extend the geodesic Hamiltonian
by a spatial cutoff $\chi$. On $[l,l+1)$ group labels
by $n\le m_o(l)<n+1$ and take maximal nets of spacing
$a_n/10$, $a_n=e^{-n^{\theta_0}}$, $\theta<\theta_0<1$.
Use a smooth truncation of the sum of bumps, one on the
half balls and supported on the balls of radius $a_n$.
There is bounded overlap per group and only comparable
$n$ meet. Thus $|\partial^j\chi|\le e^{o_j(n)}$, and
the velocity and its spatial derivatives on each support
are $O(e^{-cn})$. In the Hamiltonian $\chi L$ with
$L=|(\mu_0 N,Dp)|$ one has
\begin{equation}\label{e:cutoff-motion}
      |\dot x|\le\chi\|D\|,\qquad
      |\dot p|\le\mu_0|\partial(\chi N)|+
                              |\partial(\chi D)|\,|p| .
\end{equation}
The coefficients are integrable by \eqref{e:est}. For
light stay on a larger compact annulus, using both momentum
bounds. The auxiliary symplectic flows converge uniformly
on the compact sets in use to a continuous map
$\Phi_\infty=(X_\infty,P_\infty)$ satisfying
\[
               |\Phi_\infty^{-1}(U)|_6\le |U|_6
\]
for Borel $U$, by Fatou on open sets and outer regularity.
The preimage may be restricted to the compact set.

If a trajectory is within $e^{-2m^\theta}/2$ of $o$
at any time after $s$, $m=m_o(s)$, its total motion on
$[s,\infty)$ is $O(e^{-cm})$. Indeed in the doubled ball
any active centre $y$ at $v\ge s$ has
$m_y(v)\ge m_y(s)\gtrsim m$ and $T_y(s)=T_o(s)+O(1)$
by overlap at $s$. Combine this bound with the time power
bound and integrate in both directions. Thus trajectories
ending in $E$ remain in the true plateaux and conversely
the prescribed trajectories are retained. The same applies
with $a_n=e^{-\sigma n}$ for sufficiently small $\sigma>0$
when only finitely many derivative costs are needed.

Let $\nu$ be the measure of the marks on the base, supported
on a compact $K$, and $A$ the phases with $X_\infty\in E$
within a slightly larger compact set. For $0\le d\le3$
suppose
\begin{equation}\label{e:fibervolume}
 \begin{gathered}
 \nu(B(w,r))\le Cr^{3+d},\qquad
     \Phi_\infty(K^{+r})\subset
          \{(y,p):y\in E^{+\epsilon(r)},\ p\in F_r(y)\},\\
                |F_r(y)|_3\le Cr^{3-d},\qquad \epsilon(r)\to0 .
 \end{gathered}
\end{equation}
Here the superscript denotes an open neighbourhood and the
graph of the sections is measurable. Fubini gives
\begin{equation}\label{e:voltransfer}
 \int r^{-6}|B(w,r)\setminus A|_6\,\dd\nu(w)
 \le Cr^{d-3}|K^{+r}\setminus A|_6
 \le C'|E^{+\epsilon(r)}\setminus E|_3 .
\end{equation}
The last step uses the preimage bound and integration over
the momentum sections. The right side tends to zero. By
density truncation this suffices also for all measures
absolutely continuous with respect to $\nu$.

\subsection{A terminal one-form}

We can resolve the momentum distribution even at the scale
of its initial thickness. For a closed one-form the linear
change of that thickness is the inverse transpose of the
spatial deformation on the graph.

\begin{theorem}\label{t:wavefronts}
Suppose the terminal label marginal is absolutely continuous
and $p_\infty=\pi(o)$ with $\pi$ a smooth one-form near $E$,
nonzero there for light. Put
\[
 U=(\mu_0 N,D\pi),\qquad l_o(t)=|U(t,o)|,\qquad
                   C_\pi=(\partial_i\pi_j-\partial_j\pi_i)_{ij}.
\]
If almost everywhere
\begin{equation}\label{e:finite-energy-exponent}
       \limsup_{t\to\infty}
         \frac{\log(1/l_o(t))}{m_o(t)}<\infty,\qquad
            |C_\pi D^t|(t,o)\le l_o(t)e^{o(m_o(t))},
\end{equation}
the conclusions under \eqref{e:mean-density} hold, also
for measurable mixtures. The second test is automatic
for closed forms. For unit mass and $\pi=0$ the same
follows under the alternative bound
$|\partial H|+|\partial^2 H|\le e^{o(m_o(t))}$ on inner
tubes, without any bound on $T/m$.

On compact pieces exhausting the law up to a null set,
the completed flow from a sufficiently late base carries
a $C^1$ graph $p=p^*(x)$ onto the terminal graph of $\pi$.
Its position map $\phi$ is a $C^1$ diffeomorphism. For
any joint density of $(x,\zeta)$ on this base with
$\phi(x)$ in the selected labels almost surely, start at
$(x,p^*(x)+r\zeta)$. As $r\downarrow0$ one has convergence
in total variation of the laws
\begin{equation}\label{e:frontlaw}
   \left(X_\infty,\frac{P_\infty-\pi(X_\infty)}{r}\right)
            \ \longrightarrow\ (\phi(x),B(x)\zeta)
\end{equation}
where $B$ is continuous with $\det B\det\partial\phi=1$.
For closed $\pi$, $B=(\partial\phi)^{-t}$.
\end{theorem}

\begin{proof}
Write $l=l_o(t)$, $m=m_o(t)$. In fact the proof applies
on any compact uniform set satisfying, for some
$\theta<\vartheta\le1$ and every small $\epsilon>0$,
\begin{equation}\label{e:front-comparison}
 \begin{gathered}
 \sup_{|y-o|\le e^{-\epsilon m^\vartheta}}
 \left(|\partial U|+|\partial^2U|+
            |\partial^{\le1}(C_\pi D^t)|\right)(t,y)
                                      \le l e^{o(m^\vartheta)},\\
 l_o(v)\le C_0 l_o(t)
        \min(1,e^{C_0m_o(t)-c_0m_o(v)^\vartheta})\qquad(v\ge t).
 \end{gathered}
\end{equation}
The second bound follows already from $T^\vartheta=O(m)$,
by the determinant, $l_o(v)\le C e^{-m_o(v)}$ and
monotonicity of $l$. For \eqref{e:finite-energy-exponent}
take $\vartheta=1$. On pieces with $l\ge e^{-C_2 m}$ use
the same argument and repeat the proof of
\eqref{e:relative-speed} with $(U,C_\pi D^t)$ and Taylor
error $e^{-(C_2+3)n}$, grouping also by the integer part
of $\log(1/l)$. Between integer times use contraction of
each column by $D'=-GD$ and the bounded logarithmic rates.
For the alternative assumption use the lapse derivative
bounds and $m'\le C T'$ directly.

\subsection*{Transport of a graph}
Use the cutoffs above with radii $e^{-2a(n)}$,
$a(m)=\epsilon m^\vartheta$. Along a trajectory up to
its last activity on a finite interval use the label
$o$ of that last ball, including the closures at integer
times. At all earlier times the position belongs to the
comparison ball in \eqref{e:front-comparison}, by the
travel estimate and monotonicity. There $|U|\asymp l$
and $D$ with two derivatives costs $d=e^{-cm}$ for small
fixed $c>0$. The first two cutoff derivatives cost
$e^{C a(m)}$ by overlap. Use the nonincreasing weight
\[
       b(t)=\sup_{v\ge t}l_o(v)e^{K a(m_o(v))},
         \qquad l e^{K a(m)}\le b(t)\le l e^{c m/2}.
\]
Fix $K$ sufficiently large before decreasing $\epsilon$.
The upper bound follows by splitting at
$c_0 m_o(v)^\vartheta=2C_0m$ in \eqref{e:front-comparison}.

In $q=p-\pi(x)$ put $H_1=\chi|U+(0,Dq)|$. The equations
become
\[
       \dot x=A=(H_1)_q,\qquad
       \dot q=F=-(H_1)_x+C_\pi A .
\]
Start with $q=0$ at a finite final time and integrate
backwards. Since $|F|\le C e^{C a}(l+d|q|)$, we have
$|q|\le b$ by integration using $K>C+1$ and
$m\gtrsim t^{1/b_0}$ for some $b_0$. In particular
$d|q|/l\le e^{-cm/2}$. Direct differentiation gives
\begin{equation}\label{e:front-two}
 |A_x|+|F_q|\le C d e^{C a},\qquad
 |A_q|\le C d^2/l,\qquad |F_x|\le C l e^{C a} .
\end{equation}
Indeed the derivative of the unit vector in position
costs $C e^a$ and in momentum costs $C d/l$. The curl
term pairs that vector with $\chi C_\pi D^t$.

The graph slope $P=\partial_x q$ obeys
\[
            \dot P=F_x+F_qP-P(A_x+A_qP).
\]
For $|P|\le b$ the right side is at most $C b e^{-a}$
on increasing $K$, so integration improves this bound
to $|P|\le b/2$ on a late base. The spatial differential
on the graph evolves by $A_x+A_qP=\cE(t)$. Thus it stays
uniformly near the identity, and the graph continues
backwards by invertibility of the position projection.
All deformations are supported away from the chart boundary.

Take a subsequential limit of the graphs on finite
intervals. The bounds give local uniform convergence
by compactness, and the slopes converge as well. Indeed
along each trajectory replace the slope by zero at a
large intermediate time $s$ and integrate its equation
back. The cost is $\cE(s)$ since the equation is Lipschitz
in $P$ with coefficient $\cE(t)$ on $|P|\le b$, and
$b(s)\le C e^{-m_o(s)/2}$. If activity has ended the
slope is already zero. With $s$ fixed use continuous
dependence along the convergent trajectories.
This gives a $C^1$ graph $p^*(t,x)$ tending uniformly to
$\pi$, with position flow converging in $C^1$ to $\phi$.

\subsection*{A thin distribution about the graph}
For an arbitrary orbit subtract the graph at its own
position, writing $z=p-p^*(t,x)$. Then
\begin{equation}\label{e:front-tail}
             |\dot z|\le |\cE(t)|\,|z|.
\end{equation}
Indeed at fixed $x$ subtract the two values of $F-PA$.
The estimates of $F_q,A_q$ in \eqref{e:front-two}
apply to these differences after multiplication by $|z|$.
Use the bound $C d|z|/l$ on the difference of unit
vectors, taking the divisor at the graph. This also shows
that all orbits with $p_\infty=\pi(X_\infty)$ lie on it.

For fixed time $s$ the differential in the coordinates
$(x,z)$ at $z=0$ is block triangular with diagonal blocks
$\partial\phi_s,B_s$ of product determinant one, where
$\phi_s$ is the position flow on the graph. For closed
$\pi$ the finite final graphs are Lagrangian, hence so is
their limit. The translations are then symplectic and
$B_s=(\partial\phi_s)^{-t}$. By \eqref{e:front-tail},
$B_s$ converges uniformly to $B$, and $z(\infty)/r$
converges to $B(x)\zeta$ uniformly for bounded $\zeta$.
Indeed first truncate at $s$ with error $O(|\zeta||\cE(s)|)$
and differentiate there. The positions converge uniformly
on compact sets by the travel estimate.

The map in \eqref{e:frontlaw} on the left has preimage
volume at most target volume, since both momentum
rescalings have the same factor. The limiting map on
the right preserves volume by slicing. For volume on any
compact set in $(x,\zeta)$ the new density is thus at
most one and supported in a shrinking neighbourhood of
the limiting image. Its mass equals the volume of that
image, giving convergence in $L^1$. Approximation proves
\eqref{e:frontlaw}.

Finally a bounded label density gives base ball mass
$O(r^3)$ and \eqref{e:front-tail} gives terminal momentum
sections of volume $O(r^3)$. We may take
$\epsilon(r)=C e^{-c|\log r|^\alpha}$ in
\eqref{e:fibervolume} for some $\alpha>0$. Indeed the
extra position velocity relative to the graph costs
$C\min(d,d^2r/l)$ and the graph velocity has integrable
spatial derivative. Use $1/l\le e^{Ct}$ up to a small
multiple of $|\log r|$ and the speed thereafter. For
$l\ge e^{-C_2m}$ a geometric mean gives $C r^{c'}$
instead. Apply \eqref{e:voltransfer} and
\eqref{e:densitymarks}. In particular on a uniform set
with bounded density the latter strong count costs at
most $C|E^{+C\epsilon(e^{-Y})}\setminus E|_3+C e^{-cY}$
in exceptional mass, allowing smaller exponents.
The enlarged regular set can be
common to all pieces and fields by the travel margins.
Fixed finite changes of base preserve the density test.
Truncate densities and integrate \eqref{e:mean-density}
over the mixing law by bounded convergence.
\end{proof}
\section{The action for a particle at rest at the end}\label{s:restaction}

For unit mass we can remove the lapse hypothesis of
Theorem~\ref{t:wavefronts} when $p_\infty=0$. The issue is
that $H$ may have large transverse derivatives for a long
time. The position map on the relevant Lagrangian graph
can shear considerably while changing volumes very little.

\begin{proposition}\label{p:restaction}
For any compact uniform set $E$ of regular labels the
completed flow on a sufficiently late base admits an
invariant graph
$p^*=\partial S$. With $V=H(t,x)$, $d=\|D(t,x)\|_{\op}=e^{-m}$
and $L=\chi\sqrt{N^2+|Dp|^2}$ one has on the comparison
regions below
\begin{equation}\label{e:restaction}
 S_t+L(t,x,\partial S)=0,\quad
 |\partial^j S|\le N e^{o_j(V)}\ (j\ge0),\quad
                  |D\partial S|/N=\cE(t).
\end{equation}
Time derivatives are taken within the intervals of the
cutoff. All graph trajectories have $p_\infty=0$. Over $E$
they exhaust the particles with this property, one per
terminal position. From each late event on such a particle,
its continuation uniquely maximizes remaining proper time
among all causal arcs ending in $E$. This time equals $S$.
The graph velocity
$B=L_p(t,x,p^*)$ has $\Div B=\cE(t)$. Its position
flow $\Phi_t$ and inverse have Jacobian determinants between
$1/2$ and $2$ and derivatives of each positive order $j$
bounded by $e^{o_j(V)}$ up to depth $V$. Label volume on
$E$ pulls back to a density between $1/2$ and $2$ on
these particles' base positions.
\end{proposition}

\begin{proof}
In the net construction of Section~\ref{s:wavefronts}
use $a_n=e^{-A(n)}$ with $A(n)=o(n)$ nondecreasing,
of bounded increments and $A(n)/n^\theta\to\infty$.
Derivatives of the cutoffs cost $e^{o_j(m)}$.
A path ending in an active ball stays inside the larger
comparison balls of radius $a_n^{1/2}$ about that label
at earlier times, with $n$ evaluated there. Indeed the
remaining travel from time $s$ costs $O(e^{-c m_o(s)})$
as in \eqref{e:cutoff-motion}. Stop at the last active
point on a finite path and use its label $o$ throughout
the estimates along this path. Thus $V=T+\cE(t)$ and
$m\asymp m_o$. We use $m_o$ for the time subdivisions.

For $m_o\le4\kappa T$ with $\kappa$ small use
\eqref{e:slow} and Lemma~\ref{l:shear} to write locally
\begin{equation}\label{e:restlong}
 D=d e v^t+Z,\qquad |e|=|v|=1,\quad X=dv,\qquad
       Z,\ \partial_t e,\ \partial_t v=O(e^{-cV}).
\end{equation}
Here $X$ also acts as a derivative. The bound for $v_t$
follows from $D'=-GD$ and the singular value gap.
For $j\ge1$ the projection formula and \eqref{e:est}
give $d^j|\partial^j(e,v,\log d)|\le C_j d^{c_0}$
for some $0<c_0<1$. The errors
retain an exponential bound at each required order by
interpolation with the coarse bounds $e^{o_j(V)}$ on
inner balls. We may fix $c$ before decreasing $\kappa$.

\subsection*{Differentiation in an earlier direction}
Fix $s$, $V_0=T(s)$ with $m_o(s)\le 2\kappa V_0$,
and stop at depth $4V_0$ or at $m_o=3\kappa V_0$.
Write $Y=X(s)$, $u=T(t)-V_0$, $a=d(t,x)/d(s,x)$.
For arbitrarily small fixed $\epsilon>0$ and any fixed
positive orders, taking $\kappa$ sufficiently small,
\begin{equation}\label{e:restY}
 \begin{gathered}
 |Y^j(W,H)(t)|+|Y^j\chi|\le\cE(s)e^{\epsilon u},\qquad
 a\le1,\qquad
       |Y^j a|+|aY\chi|+|aYH|=\cE(s).
 \end{gathered}
\end{equation}
For the cutoffs use $m(t)\le m(s)+2u+O(1)$.
For $a$ differentiate
\[
      a=e(s)^tD(t)v(s)/d(s)+O(e^{-c'V_0}).
\]
Each positive derivative on $D(t)$ is $\cE$ and a factor
$d(s)$ pays for the divisor. Undifferentiated $D(t)$
costs at most $d(s)$, and the remaining terms use the
scaled projection estimates at $s$. For $aYH$ use
$A_i=-D_i H$ and \eqref{e:restlong}.

Here are details for the other lapse terms. In a flow
parameter $y$ of $Y$, $D_i(t)=e_i(s)aY+
O(e^{-c'V_0})\cdot\partial$. The symmetric equations for
$W$ give
\[
      W_t=a M(y) W_y+\mathcal Q(W,W)+O(e^{-c' V_0}),
\]
where $M$ is orthogonally conjugate to a fixed symmetric
matrix. Positive $y$ derivatives of $M,a$ and initially
of $W$ are $\cE(s)$ by the preceding bounds and \eqref{e:est}.
The ratios $a$ agree across the tube up to factors
$1+\cE(s)$. Indeed on verticals starting at depth $V_0/2$
the top rate $g$ of \eqref{e:slow} changes by $\cE(s)$.
Its integral to $s$ is at most $C\kappa V_0$, so by
near monotonicity of $\bar h$ it is below $h/10$ at
the starting depth. There it is the least eigenvalue
of $G$ up to $\cE$ by \eqref{e:algebra}, hence common
to this accuracy by \eqref{e:est}. Integrate $m'=g$.
For an estimate up to $t_1$ use intervals
\[
 |y|\le b(t)=e^{-\lambda u}+
                C\int_t^{t_1}d(w,o)/d(s,o)\,\dd w
\]
about the label in question. Their spatial cost is
$O(e^{-c_\lambda m_o(t)})$, within the larger balls,
since $|Y|\le e^{-c m_o(s)}$ and $m_o(t)-m_o(s)\le2u$.
Large $C$ contains the backwards
characteristics. For the sum $Z_p$ of suprema of the
characteristic components of $\partial_y^p W$, the top
reaction rate is at most $C_0h(t,o)$ independently of $p$.
Differentiated coefficients and basis changes cost
$C_p\cE(s)(1+Z_p+b^{-p})$. The same holds for intermediate
products in the reaction by subtracting the central value
and interpolating on the interval, since the oscillation
is $\cE(s)$. Take $\lambda p\le1/4$. Integration gives
$Z_p\le C_p\cE(s)e^{(C_0+1)u}$. Interpolating with the
oscillation, taking $p$ sufficiently large, gives
$\cE(s)e^{\epsilon u}$ through the prescribed orders. Integrate
$H_t=h$ with the initial bounds from $A$, absorbing
polynomial time factors in $\cE(s)$.

\subsection*{The graph at a finite final time}
Start with $S=0$ at $t_f$ and solve backwards. As long
as the graph is smooth,
$\dot p=-L_x$, $\dot S=p\cdot L_p-L$. Thus the bounds
in \eqref{e:restaction} at orders zero and one follow
from \eqref{e:cutoff-motion} and the exponential tail
in depth. Put $P=\partial^2 S$. Assume temporarily
\begin{equation}\label{e:restbootstrap}
 |P|\le N e^{\nu V},\qquad
 |XS|+|X^2 S|\le N e^{-t^\gamma}\quad(m_o\le2\kappa T)
\end{equation}
for $\nu$ small and $\gamma$ much smaller than the
decay power in \eqref{e:restY}. Use the backwards images
of the closed active supports with both sides at integers.
At the boundary $m_o=2\kappa T$ the ordinary bounds imply
the directional bounds with room.

From $s$ use the interval of \eqref{e:restY}, stopping
earlier at $t_f$ or the last activity. At its right
endpoint either $p=P=0$ or $u\ge c\kappa V_0$. Put
$b=YS$, $l=Y^2 S$, $F=\chi\sqrt{N^2+a^2 b^2}$ and
differentiate in $y$ at fixed $b$. Along the actual
characteristics,
\begin{equation}\label{e:restRic}
 \begin{aligned}
 \dot b&=-F_y+O(N e^{-c' V_0}),\\
 \dot l&=-F_{yy}-2F_{yb}l-F_{bb}l^2+O(N e^{-c' V_0}).
 \end{aligned}
\end{equation}
Indeed the error in replacing $L$ by $F(t,x,Y\cdot p)$,
divided by $N$ and differentiated in $x,p/N$ through order
two, is exponentially small by \eqref{e:restlong}. Third
derivatives of $S$ cancel with transport. At most two
factors $P/N$ remain, absorbed by taking $\nu$ small.

Write $E_u=\cE(s)e^{\epsilon u}$. Since
$X(t)=aY+O(e^{-c'V_0})$ and
$X(t)^2 S=a^2 l+a(Ya)b+O(N e^{-c'V_0})$, one has
\[
 \begin{aligned}
 |F_y|&\le C N E_u+C|Ya|\,|b|,\\
 |F_{yb}|&\le C(|aY\chi|+|Ya|+|aYH|)=\cE(s),\\
 |F_{bb} l|&\le a^2|l|/N\le C e^{-s^\gamma}+\cE(s).
 \end{aligned}
\]
Above the cutoff $m_o=2\kappa T$ use the ordinary Hessian
bound instead. The diagonal coefficients have integral
$o(1)$. Since $N(t)/N(s)\asymp e^{-u}$, taking
$4\nu\ll\epsilon\kappa$ absorbs the terminal terms even
at intermediate times with the factor $e^{\epsilon u}$.
First obtain $|b|\le N E_u$, then
$|F_{yy}|\le N\cE(s)e^{2\epsilon u}$ by differentiation.
Integration gives $|l(s)|/N(s)=\cE(s)$, improving the
second bound in \eqref{e:restbootstrap}.

For the mixed derivatives use the exact equation
\[
       \dot P=-L_{xx}-L_{xp}P-P\,\partial B ,
                  \qquad \partial B=L_{px}+L_{pp}P .
\]
In the slow interval put $b=vS$ and
$F=\chi\sqrt{N^2+d^2 b^2}$. Then
$B=\ell v+O(e^{-c' V})$, $\ell=F_b(t,x,b)$, through
one derivative. We have
\[
      |v\ell|=\cE(t),\qquad
           |\partial_x^p F_b|\le d^{1+c_0} e^{o(V)},
\]
where $\partial_x^p$ holds $p$ fixed in $b=v\cdot p$.
Indeed for $v\ell$ the terms with $b$ fixed cost
$C(d|v\chi|+d|vH|+|vd|)$ and $|F_{bb}vb|\le d^2|vb|/N$
is small by $X^2 S=d^2 vb+(vd)db$. For the second
estimate differentiate $F_b=\chi d^2 b/\sqrt{N^2+d^2b^2}$
using $|p|\le N e^{o(V)}$ and the scaled projection bounds.

Set $M=P v$. In $\dot M$ the terms with
$\ell\partial_v v$ cancel. In $L_{xp}M$ the derivative
on $v$ costs $\cE(t)|M|$ and that on $F_b$ multiplies
$v\cdot M$. Since $|L_{xx}|\le N e^{o(V)}$, this gives
\[
 \begin{aligned}
    |\dot M|&\le \cE(t)|M|+N e^{o(V)}
                     +d^{1+c_0}e^{o(V)}|v\cdot M|,\\
    |v\cdot M|&\le N e^{o(V)}\min(e^{\nu V},d^{-2}) .
 \end{aligned}
\]
The second line uses the bootstrap and the bound on
$d^2 vb$. Thus the last term in the first line costs
$N e^{(1-c_0)\nu V/2+o(V)}$. For $m_o(s)\le\kappa V_0$
integrate to the earlier of $m_o=2\kappa V_0$,
$T=2V_0$ with the same final time convention. This
bounds $M(s)$ by the same expression at $s$.
Consequently
\[
             |DP|\le N e^{(1-c_0)\nu V/2+o(V)}
\]
also using the ordinary bootstrap when $m_o>\kappa T$.

In $\dot P$ the second derivative of the norm pairs
two copies of $\partial_x(N,Dp)+(0,DP)$ across a
projection, divided by $\sqrt{N^2+|Dp|^2}$. Only
$\partial(\chi D)$ multiplying $P$ remains to be
estimated. Thus
\[
       |\dot P|\le N e^{(1-c_0)\nu V+o(V)}+\cE(t)|P|
\]
and backwards integration strictly improves the first
bound in \eqref{e:restbootstrap}.
These improvements are uniform in $t_f$ and $\nu$
can be taken arbitrarily small by increasing the
threshold, giving $P=N e^{o(V)}$ as an upper bound.
Bounded $P$ on finite intervals keeps the linearized
position projection invertible. A local diffeomorphism
obtained by a compactly supported deformation of the
identity here has degree one, hence is invertible, so
the graph continues to the fixed base.

\subsection*{Volume and shear}
For $m_o\ge\kappa T/2$ we have $\partial B=O(e^{-cV})$.
For $m_o\le\kappa T$ we have, through one derivative of
the error,
\[
 B=\ell v+O(e^{-c V}),\quad \ell=F_b,\quad
 |\ell|\le d,\quad |\partial\ell|\le e^{o(V)},\quad
             |v\ell|+|\ell\partial v|=\cE(t).
\]
This proves the divergence and Jacobian bounds. For a
variation $\zeta$ set $w=v\wedge\zeta$. Then
\begin{equation}\label{e:restshear}
 \begin{aligned}
 |\dot\zeta|&\le\cE(t)|\zeta|+e^{o(V)}|w|,\\
 |\dot w|&\le\cE(t)|w|+C e^{-cV}|\zeta|.
 \end{aligned}
\end{equation}
Indeed $\ell\partial_v v\wedge\zeta$ and
$v\wedge\ell\partial_\zeta v$ cancel for $\zeta$ parallel
to $v$. Divide depth into $[U,(1+\xi)U]$, $\xi$ small.
By monotonicity and $\dd m_o/\dd T\le2$, each interval
admits either the small full derivative estimate or
\eqref{e:restshear} throughout. In the latter case use
$|\zeta|+e^{\eta U}|w|$ in both directions for small
$\eta>0$. The integral of its growth rate is $o(1)$.
Since $\sum U\le C_\xi V$, letting $\eta$ decrease gives
the propagator bound $e^{o(V)}$ also on subintervals.

At order $j\ge3$ in the action equation the top derivatives
after transport enter by $\partial B$ on each covariant
index. All other terms are $N e^{o_j(V)}$ by induction
using $p/N$ as variable. Integrate with the position
propagators to get \eqref{e:restaction}. Differentiating
$B$ and the position flow gives their higher estimates.
Take $t_f\to\infty$ by diagonal compactness on finite
intervals and continuity at integers. The limiting graph
has $p_\infty=0$, since the tails for $p,S$ are uniformly
small by \eqref{e:cutoff-motion} and $|\dot S|\le\chi N$.

\subsection*{Uniqueness and density}
Put $J_t=\partial\Phi_t^{-1}$. We need
\begin{equation}\label{e:restJ}
 \|J_t D^t\|\le e^{-m+o(m)},\qquad
 |J_t v|=e^{o(m)}\quad(m_o\le\kappa T/2),
\end{equation}
where the latter estimate includes the reciprocal.
For $m\gtrsim V$ use the ordinary bound. Otherwise go
back to the last central ratio $m_o/T=3\kappa/4$ or
the base, at depth $U\le Cm(t)$. Along the graph
$\dot J_t=-J_t\partial B$, so
$(J_tv)^{\displaystyle\cdot}=-(v\ell)J_t v+O(e^{-c V})$.
The terms with $\ell\partial_v v$ cancel. Since
$|J_t v|\ge e^{-o(V)}$, the logarithmic derivative has
integrable absolute value. This proves \eqref{e:restJ}
by the bound at $U$ and \eqref{e:restlong}.

Translate to $q=p-p^*$, with Hamiltonian
$G=L(t,x,p^*+q)-L(t,x,p^*)$. On an original orbit with
$p_\infty=0$, \eqref{e:cutoff-motion} gives $|p|\le N e^{o(V)}$.
If $m\gtrsim V$ then $|\dot q|\le e^{-cV}|q|$.
Otherwise set $z=v\cdot q$ and write
$G=F(t,x,b+z)-F(t,x,b)+R$ with the moving $v$.
By \eqref{e:restlong}, $|\partial_xR|\le e^{-cV}|q|$,
$|R_q|\le e^{-cV}$. At fixed $z$ the ordinary and $v$
derivatives of the difference cost $e^{o(V)}|z|$ and
$\cE(t)|z|$ by the mixed derivative estimates at $b+\tau z$.
The two terms in $(\partial_v v)\cdot q$ cancel, so
\begin{equation}\label{e:restq}
 |\dot q|\le\cE(t)|q|+e^{o(V)}|z|,\qquad
 |\dot z|\le\cE(t)|z|+C e^{-cV}|q| .
\end{equation}
The argument of \eqref{e:restshear} propagates $q$ backwards
at cost $e^{o(V)}$. Sending the final depth to infinity
forces $q=0$.

The position flows converge uniformly. Thus each $o\in E$
is reached by a graph orbit, by compactness applied to
$\Phi_t^{-1}(o)$. For any such orbit pull the curve
$x(r)$ for $r\ge t$ back by the single map $\Phi_t^{-1}$.
The resulting speed is bounded by
\[
 \min\{e^{-c m_o(t)},\, e^{o(T(t))-c m_o(r)}\}.
\]
For the first bound use \eqref{e:restJ} and
$\|D(r)D(t)^{-1}\|\le1$ at a fixed label. For the second
use \eqref{e:est}. Splitting at a large power of $t$
gives a vanishing integral. Hence $\Phi_t^{-1}(o)$ tends
to the base position, proving uniqueness. By the
integrable bound on $\Div B$ the Jacobian determinants
converge uniformly as well. The limiting position map
therefore sends base volume weighted by this limit to
label volume, by testing against continuous functions.
Restricting to $E$ gives the assertion on densities.

Finally for any causal arc ending in $E$ write at its
position
\[
 u=(v_{\rm arc},\sqrt{1-|v_{\rm arc}|^2}),\qquad
                   u_*=(Dp^*,N)/L(t,x,p^*).
\]
The arc
lies on the plateau by backwards travel, so
\begin{equation}\label{e:propercalibration}
 -\frac{\dd}{\dd t}S(t,x(t))
    =N\sqrt{1-|v_{\rm arc}|^2}
         +\tfrac12 L(t,x,p^*)|u-u_*|^2.
\end{equation}
Since $S$ tends to zero, this proves maximality with
equality only along the graph.
\end{proof}
\section{The momentum volume near the graph}\label{s:restvolume}

At spatial points where the lapse varies rapidly an
individual transverse momentum can move by much more
than the original phase error. We estimate the area swept
out by the two transverse momenta at a fixed longitudinal
one.

\begin{theorem}\label{t:restvolume}
For particles of unit mass with $p_\infty=0$ and absolutely
continuous terminal label marginal, the conclusions of
Theorem~\ref{t:densitymarks} under \eqref{e:mean-density}
hold without an additional lapse or energy condition.
For any $E$ in Proposition~\ref{p:restaction} take a
compact part $K$ of the graph on the base ending in $E$.
For $r=e^{-Z}$ the completed flow satisfies
\begin{equation}\label{e:restvolume}
 |K^{+r}\cap\{x_\infty\notin E\}|_6
  \le C r^3 |E^{+\epsilon(r)}\setminus E|_3 ,
       \qquad \epsilon(r)\le C e^{-c Z^\alpha}
\end{equation}
for some $\alpha>0$. In fact the section in terminal
momentum over every $y$ has volume $O(r^3)$.

Let $\Phi_\infty$ denote the limiting position map on the
graph. For any joint density of $(x,\zeta)$ with
$\Phi_\infty(x)\in E$ almost surely, the law of the terminal
position from $(x,p^*(x)+r\zeta)$ in the completed flow
converges in total variation to the law of $\Phi_\infty(x)$.
\end{theorem}

\begin{proof}
Choose $0<\eta\ll\gamma\ll\kappa$ with $\gamma$ much
smaller than the error exponent in \eqref{e:restlong}.
Use $V_\pm=(1\pm\eta)Z$. Up to depth $V_-$ every point
of $K^{+r}$ stays within $e^{-\eta Z+o(Z)}$ in position
of a corresponding graph trajectory and satisfies
\begin{equation}\label{e:restQ}
                 |Q|=|J_t(x)^{-t}q|\le Cr .
\end{equation}
Indeed after translation to $q$ take the cotangent lift
of $X=\Phi_t^{-1}(x)$ on the graph. The transformed
Hamiltonian is $G-B\cdot q$ in these variables. The
constant and linear terms vanish, so for $|Q|\le C_1 r$
\[
      |\dot X|\le e^{o(V)}|Q|/N,\qquad
      |\dot Q|\le e^{o(V)}|Q|^2/N
\]
by Proposition~\ref{p:restaction}. Now $|q|/N\le
e^{-\eta Z+o(Z)}$. Integrate and use the bounds on
$\partial\Phi_t$ to improve the temporary assumptions
$|Q|\le C_1r$ and position error at most $e^{-\eta Z/2}$.
All segments stay inside the larger comparison balls.
This argument allows a bounded increase in $V_-$.

Fix a possible $y=x_\infty$. Let $s$ be the
time at which the vertical $y$ reaches $V_-$. Indeed at
this depth on the original label the distance of the
perturbed point from the label is at most
$e^{-\eta Z+o(Z)}+C(1+t)^C d(t,o)$. Remaining travel
is $O(e^{-c m_o(t)})$ by Section~\ref{s:wavefronts}.
Thus $y$ lies on the plateau there and one unit of depth
later, with depth error $\cE(t)$. This proves existence,
\eqref{e:restQ} at $s$ for all such paths and the spatial
margin in \eqref{e:restvolume}. For $y\notin E$ let $t_e$ be the last
time $y$ meets a closed tripled cutoff ball, including
both sides at integers. It is finite since $E$ is compact.
Every visit of a path to an active ball places $y$ in
its triple by the travel bound. Thus by $t_e$ all the
paths are stationary at $y$ and $p^*(t_e,y)=0$.
For $y\in E$ put $t_e=\infty$.
Backwards comparison from this last ball permits the use
of $m,V$ on the vertical $y$ with lapse depth errors
$\cE(t)$. In fact $|x(t)-y|\le C t^C d(t,y)$ there.
Use $|\dot x|\le d(t,y)+\cE(t)|x-y|$ by \eqref{e:est}
and split the integral at a large power of $t$, using
monotonicity of $d$ and then its stretched exponential bound.
In particular $d(t,x)\asymp d(t,y)$ on balls of this size.

\subsection*{Reduction to one momentum}
To prove the uniform bound on momentum volume take any
sequence of $y,Z$ with $Z\to\infty$, passing to subsequences.

If $m(s,y)\gtrsim Z$, the remaining travel is
$O(e^{-cZ})$ and $|q(s)-p_\infty|\le r e^{-cZ}$.
In fact subtraction in $G$ gives
\[
 |\dot q|\le (|\partial(\chi D)|+C d e^{o(V)})|q|,\qquad
 |\dot p|\le N e^{o(V)}+|\partial(\chi D)|\,|p| .
\]
The difference of unit vectors costs $2d|q|/N$ at the
graph. Use the first bound to depth $2Z$ and the second
thereafter with $|p^*|\le N e^{o(V)}$. The tails cost only
time powers, and \eqref{e:restQ} gives $|q(s)|\le r e^{o(Z)}$.
Thus $|J_s(y)^{-t}p_\infty|\le Cr$. The determinant bound
gives terminal momentum volume $O(r^3)$.

Now let $m(s,y)=o(Z)$. Denote by $s_+,s_2$ the
times of $V_+$ and $m=3\gamma Z$, capped at $t_e$.
Then $s\le s_+\le s_2$ by the depth derivative bound.
As soon as $|q(s_2)|\le r e^{o(Z)}$ the same argument gives
\begin{equation}\label{e:restfreeze}
       |x(s_2)-y|+|q(s_2)-p_\infty|/r\le e^{-cZ},
\end{equation}
trivially if $s_2=t_e$. On $[s,s_2]$, in the balls of
radius $Ct^C d(t,y)$, we have for $1\le j\le 3$
\begin{equation}\label{e:restD}
       |\partial^j(\log d,e,v)|\le e^{o(Z)},\qquad
       |\partial^j D|\le d e^{o(Z)} .
\end{equation}
Indeed these estimates start at $s$ by \eqref{e:est}
and the projection formula, since $d(s,y)^{-1}=e^{o(Z)}$.
On each vertical integrate first $e',v'$ from
\eqref{e:restlong}, then the area equation \eqref{e:area}
\[
       g'=-X\Div_\alpha X-(\Div_\alpha X)^2+O(e^{-cV}),
                   \qquad X=e^tD.
\]
Every ordinary derivative of $D$ needed here is bounded
by \eqref{e:est}, and $s_2\le CZ^C$. Thus the derivatives
of $g$ stay bounded by $e^{o(Z)}$ even if $V/Z$ grows.
Integrate $(\log d)'=-g$ and use \eqref{e:restlong}.

Use flow coordinates
$u=(\lambda,\xi)$ of $v_0=v(s,\cdot)$ from the normal
plane through $y$. On the required spatial scale
$C(1+s)^C d(s,y)$ the first derivatives in both directions
are bounded by two by the scaled projection estimates after
\eqref{e:restlong}, higher ones by $e^{o(Z)}$ by
\eqref{e:restD}. On $[s,s_2]$ we have
$D=d e v_0^t+O(e^{-c_0Z})$ through the required orders,
by integration of \eqref{e:restlong} on the verticals.
Take cotangent coordinates divided by $r$,
\[
       (a,b)=r^{-1}(\partial_u x)^t q,\qquad
            a=v_0\cdot q/r,\qquad b\in\mathbb R^2,
\]
with Hamiltonian $G/r$. On $[s,s_+]$ the calculation of
\eqref{e:restq} gives
\[
 |\dot q|\le\cE(t)|q|+e^{o(Z)}r|a|,\qquad
 |\dot a|\le\cE(t)|a|+e^{-cZ}|q|/r.
\]
Indeed under $|q|\le r e^{\eta Z}$ the cost of fixed
powers of $|q|/N\le e^{3\eta Z}$ is absorbed in the
exponential remainder. The weighting of \eqref{e:restshear}
improves this to $|q|\le r e^{o(Z)}$. Thus
\begin{equation}\label{e:restcomp}
       \tfrac12 |a(s)|-e^{-cZ}\le |a(t)|
                          \le2|a(s)|+e^{-cZ}.
\end{equation}
Past $s_+$ use the bound on $\dot p$ with
$N e^{o(V)}\le r e^{-\eta Z/2}$ to retain the $q$ bound
until $s_2$. This proves \eqref{e:restfreeze}.

On $[s_+,s_2]$ the vector giving the first norm of $G/r$
is $(0,da e)$ up to $O(e^{-cZ})$ through one derivative
in $(u,a,b)$, by the bound on $N e^{o(V)}$ and
\eqref{e:restlong}. The subtracted norm and its spatial
derivatives are exponentially small. Since
$|\partial_\lambda(\chi d e)|=\cE(t)$ we have
$|\dot a|\le\cE(t)|a|+e^{-cZ}$ even at $a=0$.
Define $(a_\infty,b_\infty)$ using $p_\infty$ at $y$.
Thus \eqref{e:restcomp} holds up to this pair by
\eqref{e:restfreeze}, and $|b_\infty|\le e^{o(Z)}$.
In fact $a_\infty=(1+o(1))a(s)+O(e^{-cZ})$ since
the coefficient of $|a|$ has vanishing integral.
The section $|a_\infty|<e^{-\beta Z}$ therefore costs
$o(r^3)$ in momentum volume for any small fixed $\beta>0$.

On the rest $a$ has fixed sign and $|a|\ge e^{-2\beta Z}$
for sufficiently small $\beta$. On $[s_+,s_2]$ we have
in $C^1$ of $(u,a,b)$
\[
                   G/r=\chi d|a|+O(e^{-cZ}).
\]
Indeed compare unit vectors against that of the main
term. Its relative derivative costs $e^{o(Z)}$ in
position by \eqref{e:restD} and $|a|^{-1}$ in momentum,
even when $dr|a|<N$. By \eqref{e:restcomp} and \eqref{e:restQ},
\begin{equation}\label{e:resth}
 |a_\infty|\asymp |a(s)|\le C h_s(x(s)),\qquad
                  h_s(x)=|J_s(x)v_0(x)|.
\end{equation}

\subsection*{Backwards comparison at fixed longitudinal momentum}
For two retained paths at the same $y,a_\infty$ we claim
\begin{equation}\label{e:restback}
 |\Delta u(s)|+|\Delta a(s)|+
             |\Delta b(s)-\Delta b_\infty|\le e^{-cZ}.
\end{equation}
At $s_2$ this follows from \eqref{e:restfreeze}. Back to
$s_+$ the main Hamiltonian $\chi d|a|$ is independent
of $b$ and the signs agree. Its spatial coefficient
has gradient $\cE(t)$ and Hessian $e^{o(Z)}$.
Compare positions first
and then momenta. Line segments in $u$ stay in the larger
balls by the travel bound. The losses are $e^{o(Z)}$.

On $[s,s_+]$ put $p_0=\partial_\lambda S$ and write
\[
 F(t,u,p)=\chi\sqrt{N^2+d^2p^2},\qquad
 f(t,u,a)=\frac{F(t,u,p_0+ra)-F(t,u,p_0)}r .
\]
The Hamiltonian is $f+O(e^{-cZ})$ in $C^1$ by the frozen
direction estimate and $N/r\le e^{\eta Z+O(1)}$.
Using $d(t,y)$ for the common speed scale we have
\begin{equation}\label{e:restbounds}
 \begin{aligned}
 |f_\lambda|/|a|+|f_{\lambda a}|&\le\cE(t),&
 |a|\,|f_{aa}|&\le C d,\\
 |f_{\lambda\lambda}|/|a|&\le
              \min\{d e^{o(Z)},\cE(t)/d\},&
 |\partial_u^j f_a|&\le d e^{o(Z)}\quad(0\le j\le2).
 \end{aligned}
\end{equation}
We detail the third directional derivative needed here.
In the notation of \eqref{e:restRic} let $k=Y^3 S$.
One more derivative along the actual flow gives
\[
 \dot k=-3(F_{yb}+F_{bb}l)k
    -\sum_{i=0}^3 \binom{3}{i}
             (\partial_y^{3-i}\partial_b^i F)l^i
                      +O(N e^{-c'V_0}).
\]
The fourth derivatives cancel. The ordinary estimates now
hold at all required orders. Since $|b|/N,|l|/N$ there
are at most $\cE(s)e^{2\epsilon u}$, the sum costs
$N\cE(s)e^{C\epsilon u}$ by \eqref{e:restY}. Integration
for small $\epsilon$ gives $X^3S/N=\cE(t)$, whence
$d^j|\partial_\lambda^{j-1}p_0|/N=\cE(t)$ for $1\le j\le3$
by the scaled bounds on $\log d$ after \eqref{e:restlong}
and the frozen direction estimate.
Now $f_a=\chi d w/\sqrt{1+w^2}$ for $w=d(p_0+ra)/N$.
Derivatives of order $j\le2$ of the scalar fraction in $w$
cost $C_j(1+|w|)^{-j}$. Relative spatial derivatives of
$w$ with denominator $1+|w|$ cost $e^{o(Z)}$, and in
direction $\lambda$ cost $\cE(t)/d^j$ for $j=1,2$ by
the preceding estimates and $XH,X^2H=\cE(t)$.
Use $|a\partial_a w|\le |w|+d|p_0|/N$ and integrate
$f_a$ from zero to prove \eqref{e:restbounds}.

Take $\rho=\log|a|$. At $s_+$ the difference in $\rho$
is exponentially small since $|a|\ge e^{-2\beta Z}$ with
$\beta$ small. The difference in $\xi$ stays exponentially
small as $f$ is independent of $b$. From
$\dot\lambda=f_a$, $\dot\rho=-f_\lambda/a$ up to errors,
\[
 \begin{aligned}
 |\Delta\dot\lambda|&\le \cE(t)|\Delta\lambda|
                 +Cd|\Delta\rho|+e^{-c_2Z},\\
 |\Delta\dot\rho|&\le\cE(t)|\Delta\rho|
       +\min\{d e^{o(Z)},\cE(t)/d\}|\Delta\lambda|+e^{-c_2Z}.
 \end{aligned}
\]
Here transverse differences use the ordinary derivative
bounds and $c_2>0$ allows division by $|a|$. Go backwards
first on $m(t,y)\ge c_2Z/4$ using the first term of the
minimum. On the rest use the second with
$|\Delta\lambda|/d+Z^k|\Delta\rho|$ for $k$ larger than
the time length exponent. The sign from $d$ is favourable
backwards, and $CZ^{-k}+CZ^k\cE(t)$ has bounded integral.
Initial terms and sources remain exponentially small.
Integration of $\dot b=-f_\xi+O(e^{-cZ})$ proves
\eqref{e:restback}.

\subsection*{Area of a section}
We keep the leading constant for momentum perturbations.
Suppose on the base $q/r\in B(\zeta_0,L_0)$, a fixed ball
which may in particular contain all the initial errors of
$K^{+r}$. At $s$ we have $Q/r\in B(\zeta_0,L_0+o(1))$ by
the proof of \eqref{e:restQ}. We claim a bound on the
terminal momentum volume at $y$ of
\begin{equation}\label{e:restarea}
       r^3\big(|B(\zeta_0,L_0)|+o(1)\big)|\det J_s(y)|.
\end{equation}
When $m(s,y)\gtrsim Z$ this follows directly by
$J_s(y)^{-t}p_\infty=Q(s)+o(r)$ above.

In the other case put $w=J_s(y)v_0(y)$, $h=|w|$. We have
\[
   J_s(x(s))v_0(x(s))=w+o(h),\qquad
     \det J_s(x(s))=\det J_s(y)+o(1).
\]
Indeed follow the two positions back on the graph to
the earlier depth $U$ used in \eqref{e:restJ}, with
the label of the last cutoff ball or $y$ itself in $E$.
We have $U\to\infty$ uniformly by \eqref{e:ending-after}
and compactness, using a finite cover by strict crossings
after any fixed depth. There the positions are within
$d_U^{1-o(1)}$ of each other, where $d_U$ is the norm
of $D$ there on the vertical $y$ and $-\log d_U\asymp U$.
This follows by the same travel
estimate as at $s$. Thus $v$ differs by $O(e^{-cU})$
by the scaled projection bound, and the same holds for
$J$ by its derivative bound. On the remaining interval
use $|Jv|\ge e^{-o(V)}$ and the integrable equations
for $Jv$ and $\det J$ in Proposition~\ref{p:restaction}.

By \eqref{e:resth} we have $|a_\infty|\le Ch$. In each
nonempty section with $|a_\infty|\ge e^{-\beta Z}$ take
one path and its position $u_c$ at $s$.
Set $M=J_s(x(u_c))\,\partial_u x(u_c)$. Then
$M e_1=w+o(h)$ and $|\det M|=|\det J_s(y)|+o(1)$
since $\partial_u x$ is orthogonal up to $o(1)$.
By \eqref{e:restback}, after a common translation the
$b_\infty$ lie in the section of
$M^t B(\zeta_0,L_0+o(1))$ at the first coordinate $a(s)$
of the chosen path. Replacing the matrix and the first
coordinate of each path by the central ones only costs
$o(1)$ in the radius, since derivatives and inverses cost
$e^{o(Z)}$. Slice the ball normal to $M e_1$ before
the linear change. Since $a(s)=a_\infty+o(h)$, the area
is at most
\[
 \frac{\pi|\det J_s(y)|}{h}
  \left[\left(L_0^2-
     \left(\frac{a_\infty-\zeta_0\cdot w}h\right)^2\right)_+
            +o(1)\right].
\]
Integrating and restoring $r$ proves \eqref{e:restarea}
since $|\det\partial_u x(0)|=1$. One may work with
compact images and then use an exhaustion. No choice of
the central path enters the bound.

\subsection*{Convergence of the position laws}
It suffices by $L^1$ approximation to take volume on
$K_0\times B(\zeta_0,L_0)$ for a compact set $K_0$ of
base positions on the graph with $E_0=\Phi_\infty(K_0)
\subset E$. By the volume inequality in
Section~\ref{s:wavefronts}, \eqref{e:restarea} divided
by $r^3$ bounds the terminal position density. It is
uniformly bounded on a shrinking neighbourhood of $E_0$
and vanishes outside. On $E_0$ the bound converges to
the exact density at $r=0$. Indeed $\Phi_s^{-1}(y)$
converges to the unique point of $K_0$ above $y$, and
the forward Jacobian determinants converge uniformly
by Proposition~\ref{p:restaction}. Thus the integral of
the positive part of the density difference tends to
zero. Equal masses prove the total variation assertion.

Use the volume inequality again with the spatial margin
to obtain \eqref{e:restvolume}.
By Proposition~\ref{p:restaction} bounded terminal label
density gives base ball mass $O(r^3)$. Now the first
inequality of \eqref{e:voltransfer} proves
\eqref{e:mean-density}. Use a common enlarged regular set
before restricting the labels and truncating their density.
The losses are arbitrarily small, with no uniform rate
required, and Theorem~\ref{t:densitymarks} applies.
\end{proof}
\section{Varying the momenta along a wave front}\label{s:momentumsections}

The covectors normal to a wave front can vary in magnitude
along the front. More generally work in fixed smooth spatial
coordinates with a smooth one-form $\pi_0$ and
$\iota a=(a,0)$ for $a\in\mathbb R^k$, $0\le k\le3$.
On $E$ write
\begin{equation}\label{e:terminalspan}
 \begin{aligned}
 p_\infty&=\pi_0(o)+\iota a,\qquad
 l^2=\mu_0^2 N^2+|D\pi_0|^2+\|D\iota\|_F^2,\\
 L_*^2&=\mu_0^2 N^2+|Dp_\infty|^2,\qquad
 d=\|D(t,o)\|_{\op}=e^{-m}.
 \end{aligned}
\end{equation}
Here $F$ denotes the Frobenius norm and energies are
evaluated at $o$. For light require $p_\infty\ne0$.
Write $V=(\mu_0 N,D\pi_0,D\iota,C_{\pi_0}D^t)$,
where the last term is zero for a closed form.

\begin{theorem}\label{t:momentumsections}
Suppose the terminal label law is absolutely continuous,
$a=A(o)$ is Lipschitz and almost everywhere
\begin{equation}\label{e:spanpower}
 \begin{gathered}
    C_*=\limsup_{t\to\infty}\frac{\log(1/l)}m<\infty,
                  \qquad L_*\ge l e^{-o(m)},\\
                  |C_{\pi_0} D^t|\le l e^{o(m)} .
 \end{gathered}
\end{equation}
Then the conclusions under \eqref{e:mean-density} hold,
including for measurable mixtures. In place of the graph
one may assume, on compact pieces, that the joint measure
of $(o,a)$ gives each ball of radius $r$ mass at most
$C r^{3+d_*}$ and the support lies within $r$ of at most
$C r^{-d_*}$ uniformly Lipschitz graphs for each small $r$,
$0\le d_*\le k$.

For the graph we have a stronger assertion on the
compact pieces used below. Write $w(o)$ for the phase
of the mark on a fixed sufficiently late base. For any
joint density of $(o,\eta)$ with $\eta\in\mathbb R^6$,
the law of the terminal position from $w(o)+r\eta$ in
the completed flow converges in total variation to the
original label law.

In this graph case, including for the count, one may
replace \eqref{e:spanpower} by $L_*\ge c l$ and the
following conditions. Use the second line of
\eqref{e:front-comparison} with the present $l$ and some
$\theta<\vartheta\le1$. For $1\le j\le4$ and every
small $\epsilon>0$ require on $|x-o|\le e^{-\epsilon m^\vartheta}$
\begin{equation}\label{e:spander}
       |\partial^j D|\le d e^{o(m^\vartheta)},\qquad
       |\partial^{\le j}V|\le l e^{o(m^\vartheta)} .
\end{equation}
\end{theorem}

For example take $p_\infty=A(o)\dd\varphi(o)$ for a smooth
submersion $\varphi$ and $|A|$ bounded away from zero.
Use $\varphi$ as one coordinate. The comparison $L_*\ge cl$
is automatic and $C_*$ is finite if $T/m$ is bounded,
by $\alpha\det D=N^2$. For light even an arbitrary law
of positive multiples gives the same paths by homogeneity.
The covering condition also permits a fractional dimension
of momentum magnitudes with a law varying over the front.

\subsection{Coordinates following the family of graphs}

Work on compact pieces with uniform estimates. Under
\eqref{e:spanpower} use $l\ge d^{C_0}$ with $C_0>2$
and $\vartheta=1$. The second line of
\eqref{e:front-comparison} and \eqref{e:spander} hold
after arbitrarily small label loss as in
Theorem~\ref{t:wavefronts}. Put $u=m^\vartheta$ and
use the spatial cutoffs there with radii $e^{-2\rho u}$
for sufficiently small $\rho>0$. Reserve a travel bound
$C e^{-c_0m}$ as after \eqref{e:cutoff-motion}, with
$c_0$ independent of small $\rho$.

Use $q=p-\pi_0(x)-\iota a$ for a fixed $a$ in a bounded
range slightly larger than needed. We smooth the
Hamiltonian at small energies. Let $n$ be smooth on
$\mathbb R^4$ and equal to the norm outside its unit ball.
Set
\[
 \begin{gathered}
    H^r(t,x,a,q)=\chi R_r\,n\big((\mu_0 N,Dp)/R_r\big),\\
    R_r=(l_x+r d_x)e^{-\rho|\log d_x|^\vartheta},
      \qquad d_x=\|D(t,x)\|_F ,
 \end{gathered}
\]
where $l_x$ denotes the formula for $l$ at $x$. On the
comparison balls $l_x\asymp l$, $d_x\asymp d$, by
\eqref{e:spander}. This Hamiltonian depends on $a,q$
only through $p$. The speed and force still obey the
travel bound for $0\le r\le1$, since the extra derivatives
of $R_r$ cost $O(d e^{C\rho u})$.

For $H^0$ solve backwards from $q=0$ at the end, obtaining
graphs $q=P(t,x,a)$ as in Theorem~\ref{t:wavefronts}.
They satisfy, on the active supports,
\begin{equation}\label{e:spanorbit}
       |\partial_{x,a}^{\le2}P|\le l e^{m/2}.
\end{equation}
Here are the details needed for uniformity in $a$. Use
the weight $b=\sup_{v\ge t}l_o(v)e^{K\rho m_o(v)^\vartheta}
\le l e^{m/4}$ from that proof along the trajectory to
its last activity. For $|q|\le b$,
\[
      |\partial_{x,a}^i\partial_q^j H^0|
                   \le C e^{C\rho u}l^{1-j}d^j,\qquad i+j\le4.
\]
Use \eqref{e:spander}, including the relative derivative
bounds on $R_0$. In the graph equation
\[
      P_t+P_x H_q^0=F^0,\qquad F^r=-H_x^r+C_{\pi_0} H_q^r ,
\]
the right side and velocity, composed with $P$, thus
cost $C e^{C\rho u}l$ and $C e^{C\rho u}d$ through
order three as long as $P$ through those orders costs
$b$. In the curl term use $C_{\pi_0}D^t$ on the
derivative of the smoothed norm. Commuting the
derivatives gives the first bound
also for the transported derivatives of $P$, since
$bd\le l$. Backwards integration closes the estimates
for large fixed $K$. The position projection is invertible
and compactness gives a $C^2$ graph in $(x,a)$ in
the limit. At any active point $d,l$ are comparable
with their values at the centre of the last ball at the
current time, giving \eqref{e:spanorbit}. The map
$x\mapsto X=\phi_t(x,a)$ to terminal position on this
graph differs from the identity by $\cE(t)$ through
two derivatives.

Each original mark lies on the graph with its terminal
$a$. Indeed on this trajectory $q(\infty)=0$ and
$|\dot q|\le C e^{C\rho u}(l+d|q|)$ by \eqref{e:spander}.
Thus $|q|\le b$. Its energy is at least $l e^{-o(u)}$
by the terminal lower bound, the travel from $o$
and $db\ll l$. Hence the trajectory uses $H^0$ throughout
the late part. The difference $q-P(t,x,a)$ satisfies
\eqref{e:front-tail} by the derivative estimates above,
so vanishes.

\subsection{Initial errors of size \texorpdfstring{$r$}{r}}

Let $\jmath$ insert the remaining $3-k$ components.
Use coordinates
\[
      X=\phi_t(x,a),\qquad
      p=\pi_0(x)+\iota a+P(t,x,a)+r\jmath z .
\]
For $r>0$ these are invertible near the graphs by
\eqref{e:spanorbit}, first solving for $a$ at fixed $x$
from the first $k$ momentum components. At infinity they
become ordinary position and the components of
$p_\infty-\pi_0$ with the last ones divided by $r$.

In these coordinates the $H^r$ flow from the fixed late
base satisfies at every later time, including infinity,
on each fixed bounded range of $z$,
\begin{equation}\label{e:spanforward}
 \begin{gathered}
   X_t=X+O_{C^1}(\delta_r),\qquad a_t=a+O_{C^1}(r),\\
   z_t=O_{C^1}(1),\qquad |\partial_z z_t-I|\le\epsilon_0 .
 \end{gathered}
\end{equation}
Here $\epsilon_0$ is as small as desired for a late base
and small $r$, and $\delta_r\to0$. For $l\ge d^{C_0}$ take
$\delta_r=r^\gamma$ for any fixed $0<\gamma<1/(C_0-1)$,
choosing $\rho$ small enough. The subscript $C^1$ includes
all initial coordinates displayed above.

Indeed let $\Delta A,\Delta F$ be the differences between
$(H_q^r,F^r)$ at $P+r\jmath z$ and $(H_q^0,F^0)$ at
$P$, holding $q$ fixed in the partial derivatives.
In $(x,a,z)$,
\[
     \|\Delta A\|_{C^1}\le C e^{C\rho u}d\min(1,rd/l),
       \qquad \|\Delta F\|_{C^1}\le C e^{C\rho u}rd .
\]
For $rd\ge l$ use the two bounds separately, rescaling
by $l+rd$ and $l$ respectively. For $rd<l$ integrate
the derivative in $r$, which costs $C e^{C\rho u}d/l$
relative to the separate bounds. In both cases
$d|\partial_{x,a}^{\le2}P|\le l e^{-m/2}$.
The equations are
\[
  \begin{aligned}
    (\iota+P_a)\dot a+r\jmath\dot z&=\Delta F-P_x\Delta A,\\
    \dot X&=(\partial_x\phi_t)\Delta A+(\partial_a\phi_t)\dot a .
  \end{aligned}
\]
Thus the velocities of $a,z$ through one derivative cost
$r|\cE(t)|,|\cE(t)|$. The undifferentiated bound on
$\dot z$ grows at most linearly in $|z|$ by using
$|\Delta F|\le C e^{C\rho u}rd(1+|z|)$ and the corresponding
bound on $\Delta A$. Hence a fixed enlargement suffices.
For $X$ use $\min(1,rd/l)\le(rd/l)^\gamma$ in the finite
exponent case. In general the bound for $\Delta A$ tends
to zero on each fixed interval and is integrable uniformly
on the rest. Integration proves \eqref{e:spanforward}.
For the last inequality let $r$ decrease to zero, using
the same integrable bounds. The limiting velocities
of $X,a$ vanish and that of $z$ is affine in $z$ by
differentiation in $r$, with linear part $\cE(t)$
independent of the chosen bounded range.

\subsection{Removing the smoothing}

About a given mark use initial coordinates
\begin{equation}\label{e:spannoise}
             (X,a,z)=(o+r\xi,a_0+r c,z)
\end{equation}
where $a_0$ is its terminal parameter. A uniform law
on a phase ball of radius $r$ is dominated by a constant
times volume on a fixed box in $(\xi,c,z)$. We compare
the true completed flow with \eqref{e:spanforward}
for volume on any fixed such box.

First suppose \eqref{e:spanpower} holds. Set
$Z=\log(1/r)$ and take $A_*$ so large that $c_0 A_*>6$.
Through $m_o(t)\le A_* Z$ the smoothed orbit stays on
the plateau of $o$, since its position differs by
$O(r^\gamma)$ from the graph orbit by \eqref{e:spanforward}.
Take $\rho$ sufficiently small compared with
$\gamma/A_*$. If the norm first reaches the smoothing
threshold there, then at the preceding integer time,
using $m,d,l$ there at $o$,
\begin{equation}\label{e:spancancel}
   |(\mu_0 N,Dp)|\le C e^{-\rho m}(l+rd),\qquad
           l\le rd e^{\rho m/3},\qquad m\ge c'Z .
\end{equation}
Indeed until first contact the logarithmic energy has
bounded derivative, as do the central scales. Use
\eqref{e:spander} and \eqref{e:spanorbit} to compare
with the original lower bound $l e^{-o(m)}$. The change
from the graph orbit costs at most
$C rd+C l e^{C\rho m}r^\gamma$. This proves the second
inequality, and $l\ge d^{C_0}$ gives the third.
Use an integer base, where there is no contact.

At this integer time choose a unit $e$ with
$|e^tD(t,o)\jmath|\ge d/2$, possible since
$\|D\iota\|\le l\ll d$. In particular contact is
impossible for $k=3$. At fixed $\xi,c$, throughout the
noise box,
\begin{equation}\label{e:spanslab}
       \partial_z(e^t D(t,x_t)p_t)
                =r e^tD(t,o)\jmath+O(\epsilon_0 rd)+o(rd).
\end{equation}
The position and $a_t$ derivatives in $z$ cost
$O(r^\gamma)$, contributing $O(l e^{C\rho m}r^\gamma)$
from the graph and $O(rd e^{C\rho m}r^\gamma)$ from the
matrix on $z_t$. Both are $o(rd)$ by \eqref{e:spancancel}.
Use also $D(t,x_t)=D(t,o)+o(d)$.
Slicing in this direction of $z$ costs $O(e^{-\rho m/2})$
in volume for the event. Summing over the polynomially
many integers costs $O(r^{c_1})$ for some $c_1>0$.

Outside this exceptional set both terminal phases are
within $O(r^6)$ of the common phase at $m_o=A_*Z$
by the travel bound. This gives a comparison in total
variation, even when $E$ has empty interior. Indeed
pull the true terminal phase back by the inverse of
the smoothed terminal map. This map preserves volume
in physical coordinates by $C^1$ convergence of the
finite maps. On a fixed enlargement in scaled coordinates
its inverse is uniformly Lipschitz. Indeed in
\eqref{e:spanforward} the first two blocks are close to
the identity and at fixed first two coordinates the
last block has derivative close to the identity in $z$.
Thus the pulled back noise is
within $O(r^4)$ of the initial noise. Its density on the
good set is at most $1+O(r)$ by the preimage volume
inequality of Section~\ref{s:wavefronts}. Indeed the
Jacobian from noise to physical phase is $r^6$ times a
positive $C^1$ factor with bounded inverse. The missing
mass and boundary strip give a total variation error
$O(r^{c_2})$ for some $c_2>0$, uniformly on the marks.
Pushing forward again gives the claim for their terminal
distributions.
\section{Energy and the regularity of a momentum field}\label{s:holdersections}

\begin{theorem}\label{t:holdersections}
In the graph case of Theorem~\ref{t:momentumsections}
under \eqref{e:spanpower} it suffices that $A$ be
H\"older of exponent $0<\beta\le1$ with
$(1-\beta)(C_*-1)<1$ almost everywhere. This includes
the total variation assertion. In particular any
positive exponent suffices when $C_*\le2$.
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{t:momentumsections}
and~\ref{t:holdersections}]
First give the labels a bounded density on a compact
piece and take volume on a noise box in \eqref{e:spannoise}.
Choose $C_0$ with $1-\beta<1/(C_0-1)$ in the finite
exponent case, and then $1-\beta<\gamma<1/(C_0-1)$.

\subsection*{The alternative without an energy exponent}
When $L_*\ge c l$ and $A$ is Lipschitz, we can remove
the smoothing using the label density directly, with
$\delta_r\to0$ arbitrarily slow. We detail this step
since at very small energies even the spatial width
of the comparison tube may be less than $\delta_r$.

Consider first contact with the smoothing region on an
active support. At the preceding integer $t$ use the
centre $y$ of this support. The position is in the
comparison ball about $y$ by travel. There
$|(\mu_0N,Dp)|\le C e^{-\rho u}(l+rd)$ with the scales
at $y$. Indeed along the true completed flow the extra
logarithmic energy rate due to the cutoff is bounded by
$\|D\||\partial\chi|$, and the central rates are bounded.
One may include the two sides at an integer. Since
$x_t=o+O(\delta_r+r)+\cE(t)$ by \eqref{e:spanforward},
the parameter $a_t$ is close to $A(y)$, uniformly for
a late base and small $r$. Hence
\eqref{e:spander} and $L_*\ge c l$ give a lower bound
$cl/2$ for the norm on the graph at $(x_t,a_t)$.
Thus $l\le C rd$, and $t\gtrsim\log(1/r)$ by the
determinant.

Extend $A$ as a Lipschitz function. For fixed noise the
map $o\mapsto x_t$ is the identity plus a function with
vanishing Lipschitz constant, by \eqref{e:spanforward}
and the bounds on $\phi_t$. Its inverse has bounded
Jacobian and varies with $z$ at Lipschitz cost $O(\delta_r)$,
enlarging $\delta_r$ to at least $r$. Fix $x_t$ instead
of $o$ in \eqref{e:spanslab}, using $D(t,x_t)$ on the
right. The matrix is now fixed. The variation of $a_t$
in $z$ costs $O(\delta_r)$, contributing only
$O(l\delta_r)$ to the derivative on the graph since
$\|D\iota\|\le C l$ and $D\partial_aP=O(l e^{-m/2})$.
The extra contribution to $\partial_z z_t$ is
$O(\delta_r)$. This proves the same slicing bound with
$O(e^{-\rho u})$ in volume. These comparisons apply
throughout the noise interval using the extension and
solving for $o$ on a slightly larger fixed neighbourhood.
Only one centre is needed at a given $x_t$, since $d,l$
are comparable there with their values at $x_t$ and
$m$ differs by $O(1)$. Integrate over the bounded
position range. The sum of these costs tends to zero
by $m\gtrsim t^{1/b_0}$ for some $b_0$. Off the exceptional
set the two flows agree. This proves the comparison for
the alternative hypotheses.

\subsection*{A graph and its spatial smoothing}
It now suffices in both cases to prove convergence for
the smoothed terminal position. By \eqref{e:spanforward}
it has the form
\[
   o+r\xi+g_r(o+r\xi,A(o)+r c,z),
                         \qquad \|g_r\|_{C^1}\le C\delta_r .
\]
In the Lipschitz case for fixed noise this differs from
the identity by a function tending to zero in Lipschitz
norm. Its pushforward of any integrable label density
converges in total variation, by change of variables
and approximation with continuous densities.

For the H\"older case extend $A$ preserving its exponent
and mollify at scale $r$, giving $A_r$ with
\[
         |A-A_r|\le C r^\beta,\qquad
                       |\partial A_r|\le C r^{\beta-1}.
\]
Replacing $A$ by $A_r$ changes the displayed position
by $O(r^{\gamma+\beta})=o(r)$. At fixed $o,c,z$ the
two maps of $\xi$, after subtracting a common centre
and dividing by $r$, are both $C^1$ close to the
identity on the box. Thus the change of law
is $o(1)$ in total variation. With $A_r$ the maps of
$o$ are again Lipschitz close to the identity since
$r^{\gamma+\beta-1}\to0$.

These assertions pass to arbitrary joint densities
in labels and noise by $L^1$ approximation with products.
In particular they apply to $w(o)+r\eta$ in physical
coordinates. For fixed $o$ the change from $\eta$ to
$(\xi,c,z)$ converges on bounded sets in $C^1$ to an
invertible linear map by the base chart, using the
coordinates $(X,a,rz)$. Apply change of variables in
each fibre and bounded convergence to the conditional
probabilities. This proves the asserted total variation
limit. Since the original positions at infinity are
in $E$, the probability of leaving $E$ is $o(1)$.
Using uniform noise on a ball gives \eqref{e:mean-density}.

\subsection*{A covering by graphs}
For the covering assertion use again \eqref{e:spannoise}
and the finite exponent comparison. At fixed $c,z$
and fixed mark the terminal position under the smoothed
map has density at most $C r^{-3}$ from the $\xi$ box.
For a given terminal position consider any covering
graph. Among the marks within $r$ of it, two contributing
pairs obey
\[
  |o-o'|\le C r+C\delta_r(|o-o'|+|a_0-a_0'|),
             \qquad |a_0-a_0'|\le C(r+|o-o'|).
\]
Thus they belong to one ball of radius $C'r$ in
$(o,a_0)$. Multiplying its mass by the density bound
and summing over the graphs gives a bounded position
density supported within $C\delta_r$ of $E$. This
again gives \eqref{e:mean-density} by \eqref{e:spannoise}.
The common enlarged regular set, truncations and mixtures
are as in Theorem~\ref{t:wavefronts}.
\end{proof}

\subsection{Using the depth of the next contraction}

For termination we can use much smaller energies and
dispense with the span in \eqref{e:terminalspan}. The
only delicate case is a long wait for contraction. Then
the ellipsoid of light speeds has one long axis, and the
Hamiltonian becomes nearly linear on each side of the
plane perpendicular to this axis.

We also allow momentum laws that have no pointwise modulus
of continuity. For the joint terminal law $\nu$ of
$(o,p_\infty)$ use half-open dyadic cubes $I,I'$ about
$o$ of sides $2^{-n},2^{-3n}$ and $P$ about $p_\infty$
of side $2^{-\lfloor\beta n\rfloor}$, $0<\beta\le1$. Put
\begin{equation}\label{e:conditionalratio}
    D_n=\frac{\nu(I'\times P)/|I'|_3}{\nu(I\times P)/|I|_3},
       \qquad
    \lim_{M\to\infty}\limsup_{n\to\infty}\nu\{D_n>M\}=0 .
\end{equation}
The quotients need only be defined almost everywhere.
This tests how much the label density can increase on
refining the position reading at fixed momentum resolution.
A sufficient condition is $\sup_n\int\log D_n\,\dd\nu<\infty$.
Indeed $\int D_n^{-1}\,\dd\nu\le\nu(\mathbb R^6)$ by
summing over $I'\subset I$, so the negative parts have
bounded integrals.

\begin{theorem}\label{t:holdercount}
In Section~\ref{s:densitymarks} let the terminal
label law be absolutely continuous. Suppose that
$p_\infty$ is a H\"older function of $o$ of any
positive exponent, or more generally that
\eqref{e:conditionalratio} holds for some $\beta>0$.
With $\lambda$ from Section~\ref{s:densitylabels}
and $L_*$ from \eqref{e:terminalspan}, suppose almost
everywhere that for some $\kappa_0>0$, $0<\sigma<1$,
eventually
\begin{equation}\label{e:longenergy}
     m\le\kappa_0 T\quad\Longrightarrow\quad
             \max\{\lambda,L_*\}\ge e^{-\sigma T}.
\end{equation}
Then the simultaneous termination and counts under
\eqref{e:mean-density} hold, also for measurable mixtures.
The exponents may vary between fields. In particular
finiteness almost everywhere of the limsup in
\eqref{e:energy-two} suffices, and likewise of $C_*$
under \eqref{e:spanpower}.

One may also use conditional momentum laws giving each
ball of radius $\rho$ mass at most $C\rho^j$, $0\le j\le3$.
Require on compact pieces that over any label ball of
radius $\rho$ the momenta can be covered by $C\rho^{-j\beta}$
balls of radius $\rho^\beta$, for every small $\rho$.

In all these assertions one need only impose
\eqref{e:longenergy} during sufficiently long waits.
More precisely, with the width exponent $\theta$ of
\eqref{e:est}, put
\[
      R_b(X)=\min\{T\ge X:m_o[T]\ge bT\}
\]
for small $b>0$. It suffices that on the depths $X\to\infty$
where \eqref{e:longenergy} fails,
\begin{equation}\label{e:hybridgap}
                 R_{\kappa_0}(X)^\theta=o(m_o[X]),
\end{equation}
decreasing $\kappa_0$ if necessary. The same perturbation
can include any additional measure satisfying
\eqref{e:mean-density}, or one satisfying
\eqref{e:hybridgap} at almost every mark on all depths,
with arbitrary label and momentum laws.
\end{theorem}

For instance, in a unit label cube with Lebesgue measure
let a component of the momentum have as its binary
digits the bits at places $2^j$, $j\ge1$, of the first
coordinate. Take the other components constant. Refining
$I$ to $I'$ reveals at most two more of these bits, so
$D_n\le4$. On every set of positive volume the field fails
every positive H\"older bound. At a density point take
cubes just before bit $2^j$ is revealed. Both choices
of this bit with the next two selected bits zero occur
on the set for large $j$, giving oscillation at least
$2^{-j-1}$.

\begin{proof}
The conditional laws with the stated ball and covering
bounds satisfy \eqref{e:conditionalratio} on pieces of
bounded label density. Indeed with $\rho=2^{-n}$ the
numerator is at most $C_1\rho^{j\beta}$. For each $I$
only $O(\rho^{-j\beta})$ cubes $P$ occur. Those with
denominator below $C_1\rho^{j\beta}/M$ thus cost at
most $C_2|I|_3/M$ in all. This includes H\"older fields
with $j=0$. The test passes to restrictions and smaller
$\beta$. For a restriction first omit coarse cells
retaining less than a fraction $\delta$ of their mass,
at cost at most $\delta\nu(\mathbb R^6)$, then use the old
bound divided by $\delta$. Grouping momentum cubes replaces
$D_n$ by a weighted average with weights $\nu(I\times P)$.
In every new fine cell where this average exceeds $2M$,
the old part with $D_n\le M$ accounts for at most half
the mass.

Use $R_o$ of \eqref{e:firstR} with $Y_0=Y$ and a fixed
$\kappa$ from Lemma~\ref{l:count}. Put $Z=BY$, $r=e^{-Z}$
for $B$ large enough for \eqref{e:balanced-arrivals}
and for the forward cost in \eqref{e:flowcost} through
depth $Y$ to be below $e^{BY/2}$. Fix $A$ so large that
the phase travel bound $Ce^{-c_0m}$ from
Section~\ref{s:momentumsections} has $c_0 A>6$.
These choices will be independent of the exponents.

First work on compact pieces with common exponents,
bounded label density and uniform \eqref{e:relative-speed}. Put
$\eta=(1-\sigma)/10$ and choose $\kappa_1<\min(\kappa,\kappa_0)$
sufficiently small. For $H_0=aY$, $0<2Aa<\kappa_1$,
introduce an earlier test for contraction,
\[
   U_o=\max(Y,R_{\kappa_1}(H_0)).
\]
Then $Y\le U_o\le R_o$ and $m_o[U_o]\ge a\kappa_1 U_o$.
When $U_o>Y$, the whole interval $H_0\le T<U_o$
has $m<\kappa_1T$ and contains the time $m=A H_0$.

\subsection*{A nearly linear Hamiltonian}
Suppose $U_o>Y$ and \eqref{e:longenergy} holds at $H_0$.
Write on this interval, near the reference label,
\[
        D=d e v^t+S,\qquad d=\|D(t,x)\|_{\op},\quad
                        |e|=|v|=1,\quad S^t e=Sv=0 .
\]
For any fixed small $\zeta>0$ on $|x-o|\le e^{-\zeta m}$,
with $m=m_o(t)$, we have
\begin{equation}\label{e:longaxis}
 \begin{aligned}
 |\partial^{\le3}d|&\le e^{-m+o(m)},&
 |\partial^{\le3} v|&\le e^{o(m)},\\
 |\partial^{\le3}(S,N)|+|\partial_t v|&\le e^{-(1-\eta)T}.
 \end{aligned}
\end{equation}
Indeed along any of these verticals
$m_x'=g=e^t G e$ almost everywhere with a top singular
vector. By $|k|^2\le h^2+\cE$ and $e^t k e=g-h$,
$|k-(g-h)ee^t|^2\le 2hg+\cE$, whence
$\lambda_{\max}(k)\le C\sqrt{hg}+\cE$.
The coframe equation $\Omega'=k\Omega$ thus gives
$\|\Omega\|\le C\exp(C\sqrt{T m})$ by Cauchy--Schwarz.
The cofactor identity in Lemma~\ref{l:count} bounds
$\|S\|$ by $C\exp(-T+m+C\sqrt{T m})$. Here
$m_x=m+o(1)$ by \eqref{e:relative-speed}. The gap and
the same derivative bounds give the first line, also
for $e$ as for $v$, through any fixed order. Interpolate
on slightly larger balls to retain the second line for
$S$, taking $\kappa_1$ small. Differentiating the top
projection of $D^tD$ with $D'=-GD$ costs $C\|S\|/d$
for $\partial_t v$.

Put $Q=v\cdot p$ and $L=(d^2Q^2+|Sp|^2+\mu_0^2N^2)^{1/2}$.
On geodesics
\[
     \dot Q=-(dQ^2/L)\partial_v d+O(e^{-(1-2\eta)T}).
\]
The terms with $\partial_v v$ cancel, while $|Sp|/L$
and $\mu_0 N/L$ are at most one. Thus
$|Q|\ge c e^{-\sigma H_0}$ throughout this interval
on the reference geodesic. For the lower bound on
$\lambda$ at depth $H_0$ this follows by integration since
$|\partial_v d|$ has small integral. For the bound on
$L_*$ use first the time $m=A H_0$. There
the phase differs from $(o,p_\infty)$ by $O(e^{-6H_0})$ and
$v$ differs from its value at the label at depth $H_0$
by $O(e^{-(1-2\eta)H_0})$, by \eqref{e:longaxis}. Integrate
in both directions.

At a time $s$ in this interval with $m\le AZ$ the inverse flow
$F=\Psi_s^{-1}$ has
\begin{equation}\label{e:longinverse}
   \|DF\|+\|(DF)^{-1}\|+\|D^2 F\|\le e^{C H_0}
\end{equation}
on the ball of radius $e^{-2H_0}$ about
the reference phase at $s$. Here $C$ is independent of
$a$. Indeed choose $\zeta$ with $\zeta AB<a$ and
$\zeta<c_0/4$. Backward travel keeps this ball inside
the comparison regions and on the true plateaux up to
$s$. By \eqref{e:longaxis} the terminal change of $Q$
is $O(e^{-2H_0+o(Y)})$, so its lower bound persists by
backward integration. At $T\ge10H_0$,
$L=|dQ|+O(e^{-T/2})$ through three phase derivatives
by \eqref{e:longaxis}, since $|dQ|\ge c e^{-H_0-\kappa_1 T}$.
The vector field has integrable derivatives through
order two. For $T\le10H_0$ use \eqref{e:flowcost} and
symplecticity, differentiating the inverse identity.

\subsection*{The image of a small ball}
Choose $0<\epsilon<\beta/20$ and take $a$ sufficiently
small that $e^{C H_0}<r^{-\epsilon}$ and $20a<B\beta$.
Take the marks with $U_o>2AZ/\kappa_1$ and
\eqref{e:longenergy} at $H_0$. We prove \eqref{e:mean-density}
restricted to them at scale $r$, also with any
fixed multiple of $r$. Write $q_o=(o,p_\infty)$ for
the terminal phase of a contributing mark. Take $s$
at $m=AZ$ in \eqref{e:longinverse}. For $w=Jz$ ending
at $q_o$, every point $u\in\Phi_\infty(\overline B(w,r))$
of the completed flow satisfies
\[
       |u-q_o|\le r^{1-2\epsilon},\qquad
                         |F(u)-F(q_o)|\le 2r .
\]
Indeed the ball reaches $s$ within $r^{1-\epsilon}$
of the reference phase by integrating the inverse
differential in \eqref{e:longinverse}. Remaining phase
travel is $O(r^6)$ by the choice of $A$.

Use $n=\lfloor Z/(2\log 2)\rfloor$ in
\eqref{e:conditionalratio}, omitting the marks with
$D_n>M$. Fix a terminal position $y$ in the images and
group the contributing marks by $I\times P$. In each
group choose one mark to define $s,F$. Other contributing
labels $o'$ lie within $2r^{1-2\epsilon}$ of $o$,
and $|q_{o'}-q_o|\le C r^{\beta/2}$ by the grouping. Their
reference and perturbed phases also have $O(r^6)$
travel after this same $s$, by the travel bound near
$o$ applied backwards from their limits. Thus for any
contributing $u'=(y,p')$ we have
$|F(u')-F(q_{o'})|\le2r$ with this common $F$.
By \eqref{e:longinverse},
\[
                  |DF(q_o)(u'-q_{o'})|\le 3r .
\]
Let $V_3$ be the volume of the position projection of
the ellipsoid $|DF(q_o)u|\le 3r$. Its volume in phase
is $O(r^6)$ and every momentum section has volume
$O(r^6/V_3)$ by linear slicing. The contributing labels
lie in the translated position projection. The fine cubes
$I'$ meeting it have total volume $O(V_3)$, since their
side is $O(r^{3/2})$ and its least radius is at least
$r^{1+\epsilon}$. Hence the contributing mass in the
group is at most
\[
          C_1 M V_3\,\nu(I\times P)/|I|_3 .
\]
The projection volume cancels against the reciprocal in
the momentum bound. Summing over $P$ costs at most the
bound on the label density, and only boundedly many
$I$ occur near $y$.

More precisely apply the preimage volume inequality of
Section~\ref{s:wavefronts} to each ball, then integrate
the volumes of its terminal momentum sections over
the marks and over $y\notin E$. The image relation on
compact sets is compact, so Fubini applies. After division
by $r^6$ and restoring the omitted marks the bound is
\[
       C_2 M |E^{+2r^{1-2\epsilon}}\setminus E|_3
                     + C_3\nu\{D_n>M\}.
\]
Let $Y$ tend to infinity and then $M$ to infinity.

\subsection*{An entrance before a distant contraction}
We need an entrance at a depth comparable to $U_o$, with
the number of strong crossings independent of how small
$a$ and $\kappa_1$ are. Choose the entrance precision for
the return bound $O(r^2)$ on the change and on
$\Xi_\infty-\id$, using $U_o\ge Y$. Fix $D_*>6B+1$.
If $R_o\le K_1 U_o$ use Lemma~\ref{l:dense} at $R_o$.
The entrance depth is at most $C R_o$, where neither
this $C$ nor the count involves $K_1$.

For $R_o>K_1 U_o$ and sufficiently large $K_1$ depending
on $a,\kappa_1$, one can instead use the prescribed
positions of Section~\ref{s:packing} at an entrance of
depth between $U_o$ and $C_{a,\kappa_1}U_o$, with no
further strong crossings. To verify this, pass to a
sequence with $R_o/U_o\to\infty$. As in Lemma~\ref{l:dense},
there is no strong centre on $[Y,R_o/2)$ by
\eqref{e:ending-after}.
Consider the first centre beyond $2U_o$. If its depth
is $O(U_o)$ and $u_i$ stays bounded, the finite string of
subtractions up to the era end must leave this depth range.
If instead $u_i\to\infty$, already its successor must leave
the range by \eqref{e:spacing} and \eqref{e:increment},
since $m[U_o]\ge a\kappa_1U_o$. In all cases, passing
to a subsequence, we have the free interval
of the second assertion of Theorem~\ref{t:ending-local}
with $U_o$ in place of $R$ and contraction threshold
at most $a\kappa_1$. For a bounded remote $u$
the construction stays in the free part. Otherwise all
its finitely many transitions have $u\to\infty$, hence
are weak. This proves the claim by subsequence selection,
with an exponentially small relative loss on the
interior as in Lemma~\ref{l:dense}.

\subsection*{Combining both lengths of wait}
To treat both lengths of wait with a single change,
impose \eqref{e:grid} with arbitrarily small mass loss
and move to the discs as after \eqref{e:balanced-arrivals}.
Keep a compact relative neighborhood of the retained
labels within $E$ on these discs, still denoted by $E$.
Take dyadic grid sizes $a_o$ comparable to
$\exp(-L U_o^\theta)$, with $L$ large for both entrance
choices, as in Section~\ref{s:adaptive}. Fix small
$\nu,\chi>0$, with $\nu$ sufficiently small compared
with $a\kappa_1$ and $\chi$ sufficiently small compared
with $\nu$ and the entrance margins.
For any $\delta>0$ use the following measure of predicted
phases $w$ on this fixed base,
\[
    C_\delta r^{-6}\mathbf1_{\{|w-Jz|<C_\delta r\}}\,
                      \dd w\,\dd\mu(z).
\]
The constants can absorb the fixed coordinate changes.
For $w$ in the enlarged regular set of
Section~\ref{s:wavefronts} use its terminal label $y\in E$
as predicted position. Otherwise allow a
second test. Require $a_o\ge e^{-\chi Y/4}$ and use
the predicted position at $m_o=\nu Y$ if reached within
$a_o/10$ of $o$ in the tube. Discard the other predictions.

The first test suffices up to mass $o(1)$ under
\eqref{e:mean-density}, in particular on the long waits
treated by the ellipsoid estimate. The second test
succeeds whenever $U_o=Y$, and for $Y<U_o\le 2AZ/\kappa_1$
if \eqref{e:longenergy} holds at $H_0$. Indeed
$a_o=e^{-o(Y)}$ and at $m_o=\nu Y$, before $U_o$, the
position is within $e^{-cY}$ of $o$. Use the travel
estimate and \eqref{e:flowcost} up to depth $Y$, then
\eqref{e:longinverse} if needed.

For \eqref{e:hybridgap} we need only consider $U_o>Y$.
Then $U_o\le R_{\kappa_0}(H_0)$ and
$|\log a_o|=o(m_o[H_0])$ on the indicated depths.
Again the second test succeeds. Follow the prediction
to $H_0$ with \eqref{e:flowcost} and use the remaining
travel $O(e^{-c m_o[H_0]})$ as in Section~\ref{s:adaptive}.
If $m_o=\nu Y$ is reached earlier, use the travel of
the reference from there. These pointwise conclusions
suffice by bounded convergence.

Use maximal translated cubes $Q_i$ as in
Section~\ref{s:adaptive}, activating all cubes of side
$a_o$ within $2a_o$ of each $o\in E$. For the selecting
depth $U_i$ and side $a_i$ take
\[
       g_i=\begin{cases}
             e^{-\chi Y}& a_i\ge e^{-\chi Y/4},\\
             e^{-\chi U_i}&\text{otherwise}.
           \end{cases}
\]
Fix a translation losing $O_\delta(e^{-c'Y})$ mass of
predictions to the strips of width $10g_i$ about the
faces. Indeed for a fixed predicted position sum the
strip probabilities over the coarse grid sizes, then
sum $C_L e^{-\chi n+L(n+1)^\theta}$ over $n\le U_i<n+1$,
$n\ge\lfloor Y\rfloor$. Each remaining prediction reaches
its entrance at distance at least $8g_i$ from the faces.
For a terminal label use backward travel. For the second
test $a_i\ge a_o$ so $g_i=e^{-\chi Y}$.
As in Section~\ref{s:adaptive}, $m_o(t_i)\gtrsim a\kappa_1 U_i$
and travel from $m_o=\nu Y$ to $t_i$ is $o(g_i)$.

On each entrance the position density of predictions is bounded by
$C_\delta' r^{-6}$ by phase volume preservation. Use
the two entrance choices above after division by a fixed
mass bound, and the returns of Section~\ref{s:fields}
without the spreading map. Summing as there loses $o(1)$
of the original predicted mass. For the
resulting interior data use \eqref{e:balanced-arrivals}
on single phases. Composing the arrivals with $\Xi_\infty$
preserves volume, so up to mass $\delta\mu(K)$ their law
is bounded by the predicted measure with suitably enlarged
constants. Every retained successful prediction gives the
exact entrance by \eqref{e:exactmark}.

The count uses Lemma~\ref{l:count} at the cube centre,
then the entrance bounds. It is uniform in both losses
and in the exponents, since the second choice starts
inside the long free interval before the first strong
centre after depth $Y$. For mixtures first use the tests
with $\beta,\kappa_0\ge1/n$ and $\sigma\le1-1/n$. The
discarded probabilities are bounded independently of
$n$ at fixed $\delta$, and tend to zero for each piece
with these exponents. Take the upper limit in $Y$, then
let $n$ increase, using bounded convergence for the
mixture. Finally let $\delta$ and the grid loss tend to
zero. The calibration and sequence arguments are those
of Theorem~\ref{t:densitymarks}.
\end{proof}
\contentspart{The terminal phase and local measurements at emission}
\section{The full terminal phase map}\label{s:fullterminal}

The phase limit of a light ray includes its affine scale.
The most delicate question concerns a ray almost orthogonal
to the direction of largest optical speed. Two rays can then
have very different velocities even though their covectors
are close. We prove the uniqueness asserted in
Theorem~\ref{t:liouville} and the following version for
individual regular ends.

\begin{theorem}\label{t:fullterminal}
For each regular oscillatory label $o$ and covector $p_\infty$
there is a unique unit mass geodesic tail in the regular
tube with phase limit $(o,p_\infty)$. For light the same
holds precisely for $p_\infty\ne0$. The freedom of translating
the affine parameter is understood. On a fixed sufficiently
late base the inverse phase maps satisfy
\begin{equation}\label{e:inverse-terminal}
          \Psi_t^{-1}(o,p_\infty)=\mathscr R(o,p_\infty)+\cE(t)
\end{equation}
where $\mathscr R$ gives the data of the tail. Convergence
is uniform on compact families with uniform tube estimates
and compact ranges of momenta, away from zero for light.
On such sets $\mathscr R$ is a homeomorphism onto its image.
\end{theorem}

We will bound the length left on the base when a late
geodesic arc is pulled back by a single symplectic map.
The estimate uses the derivative of the late Hamiltonian
with respect to the earlier phase. It applies equally to
the finite regularity population of Section~\ref{s:liouville},
including the labels with a last transition.

In the smooth setting we work inside \eqref{e:est}. Every
tail in Definition~\ref{d:regular} eventually lies there.
Indeed its remaining travel is $O(e^{-L(t)/2})$ by
\eqref{e:ending-tube}. On this smaller tube apply
\eqref{e:recovery} and integrate the speed again to obtain
$O(e^{-c m(t)})$, using monotonicity of $m$ and its power
lower bound. We use the same notation at finite regularity,
with
\[
       T=S,\qquad G=\cG(k),\qquad
       m=-\log\|D(t,o)\|_{\op},\qquad \mu_0\in\{0,1/R\}
\]
for the normalization in \eqref{e:ham-original}. Here $o$
denotes a label of $G_*$, and $\cE(t)$ will denote a bound
$C e^{-c T^{1/2}}$. We stay in \eqref{e:arrival} with
a fixed enlargement. In either setting we allow a geodesic
arc followed by a vertical with frozen covector. We write
$\Psi_t$ for the geodesic flow from the base to time $t$.

The volume selections at finite regularity involve finitely
many choices. We use the following convention to avoid
fixing the small exponents prematurely. If the bound
\eqref{e:terminalXiF} below with right side
$e^{-T(t)^{2/5}}L(s)$ cannot be achieved, take a sequence
of failures with initial scales tending to infinity.
At index $j$ use Lemmas~\ref{l:centres} and
\ref{l:earlier-optical} with $\eta\le1/j$, depth ratio
$K=j+1$ in the latter, and $\epsilon_1\le1/j$ in
\eqref{e:slow-derivatives}. Take the required finite order
and the initial scale large enough for these estimates,
including their volume bounds. Only fixed low derivatives
will be used. Along this sequence ordinary derivatives of
$W,\log N$ cost $e^{o(T)}$ and the second line of
\eqref{e:earlier-optical} costs $e^{o(d)}$ at every bounded
depth ratio. A contradiction gives a single finite choice
valid at all sufficiently large initial scales.

We use $\mathfrak p(V)$ for factors polynomial in a depth $V$ in
the smooth case and bounded by $\exp(C V^{1/5})$ in the
finite order case. These include time and $h^{-1}$ by
\eqref{e:est} or the estimates after \eqref{e:centre-grid}.
They are absorbed by $\cE$ for comparable depths.

\subsection{Dissipation in all directions}

Write $h_*=T'$, $z=\lambda_{\min}G(t,o)$. For smooth
regular ends use the averages of Proposition~\ref{p:contraction}.
There exist
$0<a<1$ and $\delta>0$ such that
\begin{equation}\label{e:terminaldiss}
                       \int_{t^a}^t z(r)\,\dd r\ge t^\delta .
\end{equation}
First $t h_*(t)\ge t^b$ for some $b>0$. At a centre use
$2q_i u_i t_i$ greater than the incoming absolute phase,
and between centres use the free value of $h$ and the
ratio $(u^2+u+1)/(u^2-u+1)\le3$ across one transition.
The errors are absorbed by near monotonicity of $\bar h$
and the inverse power bounds. Choose $2a$ below one and
the power $\beta$ of the speed estimate. If
\eqref{e:terminaldiss} fails along a sequence with
$\delta<\min(\beta,2ab)$, then $z/h_*=o(1)$ throughout
$[t^{2a},t]$, by $(s-t^a)z(s)\le t^\delta+\cE(t^a)$
from \eqref{e:averaged}. The least line of $\bar G$ has
gap at least $h_*/2$ by \eqref{e:algebra}. Its unit vector
$e$ has $e'=\cE$ by $[\bar G,\bar n]=\cE$. Transport it
with the factor $\exp(-\int z)$ from $s_0=t^{2a}$.
The error in the equation with generator $-G(t,o)$
integrates to $\cE(s_0)$ by contraction. Decrease $\delta$
below $2a$ times this decay power. The propagator then
has norm at least $e^{-t^\delta}/2$, whereas
$\|D(t,o)D(s_0,o)^{-1}\|\le C e^{-t^\beta+2T(s_0)}$,
a contradiction.

At finite order $z\ge h_* T^{-.001}$, so the integral
over the last half of the depth exceeds $T(t)^{.99}$ when
$T(t)\ge2a_0$. We can use $h_*,G(t,o)$ themselves for
the barred fields. Both $h_*$ and $z$ are nonincreasing
up to $\cE$ by \eqref{e:pulse} and
\eqref{e:physical-window}, including changes of frame.
In the initial frame
\begin{equation}\label{e:terminal-bracket}
             \int_0^t (|c|+|A|)\,\dd r\le C T(t)^{1/10}
\end{equation}
on the arcs under consideration. Indeed each pulse costs
a constant by \eqref{e:pulse}, waits cost summable errors,
and full steps have length at least $T^{.95}$ in depth.
The spatial rotation errors are summable by
\eqref{e:initial-frame}.

Use four components $y=(f,\mu_0 N)=(Dp,\mu_0 N)$,
$L=|y|$, $u=y/L=(v,w)$ and $\mathcal B=\diag(G,h)$.
The bracket in \eqref{e:frame} gives
\begin{equation}\label{e:terminalF}
 \begin{aligned}
 \dot x&=D^t v,\qquad \dot y=F=-\mathcal B y+L C(x,t,u),\\
 C_i&=\widehat c_{bi}{}^j v_bv_j-w^2 A_i,\qquad
 C_4=w A\cdot v,\qquad
 \widehat c_{bi}{}^j=c_{bi}{}^j+A_b\delta_i^j-A_i\delta_b^j .
 \end{aligned}
\end{equation}
For an interval of frozen $x,p$ use $\dot x=0$,
$F=-\mathcal B y$. In either case
$-(\log L)^{\displaystyle\cdot}=g_L=u^t\mathcal B u$.
The propagator for $\dot U=F_y U$ with all four components
varied independently satisfies
\begin{equation}\label{e:terminalvar}
 \|\mathcal T(t,s)\|\le \mathfrak p(T(t))
                \exp\left(-\tfrac12\int_s^t z(r)\,\dd r\right).
\end{equation}
At finite order this follows immediately by
\eqref{e:terminal-bracket} and $G(t,x(t))=G(t,o)+\cE$.
For smooth ends put $d=u^t\overline{\mathcal B}u$,
$V=|(\overline{\mathcal B}-dI)u|$. Since $u\cdot C=0$,
the equation of $u$ and \eqref{e:averaged} give
\[
 (d/\bar h)^{\displaystyle\cdot}
       \le -V^2/\bar h+C_0|\bar n|^2/\bar h+\cE.
\]
Indeed the two differentiated $u$ factors contribute
$-2V^2+O(V(|\bar n|+\cE))$ in the numerator. Hence
$\int^t(V^2+|c|^2)/h_* =O(1+\log t)$ by \eqref{e:cint}.
The matrix $R=\partial_y(LC)$ costs $C_0(|c|+\cE)$.
For $z\ge h_*/32$ absorb it using half the damping at
cost $O(|c|^2/h_*+\cE)$. Otherwise take the first axis
along the least averaged eigenline. The other three
components have extra damping at least $h_*/2$ and
absorb all terms except $R_{11}$. Since
$\widehat c_{b1}{}^1=\cE$ by \eqref{e:algebra},
\[
 R_{11}=\widehat c_{b1}{}^1 v_b-
           v_1\widehat c_{b1}{}^jv_bv_j+O(\cE),\qquad
 |R_{11}|\le C|c|\,|v_1|(1-v_1^2)+\cE .
\]
The variance of the four rates with weights $u_i^2$
gives $V\ge c_0 h_*|v_1|\sqrt{1-v_1^2}$. Thus the
integral of $|R_{11}|$ in this region costs $O(1+\log t)$.
This proves \eqref{e:terminalvar}, including a switch to
frozen phase at any prescribed time.

\subsection{Transporting an earlier direction}

Along either kind of arc put $a=v$ on a geodesic and
$a=0$ when frozen. Keep the velocity components fixed
in the following test variation,
\begin{equation}\label{e:terminalXi}
     \Xi(s)=D(s,x(s))^t l,\quad |l|\le1,\qquad
                    \dot\Xi=(\partial_\Xi D)^t a.
\end{equation}
In particular $|\Xi|\le 2\|D(s,x(s))\|_{\op}$ by
\eqref{e:est} or \eqref{e:speed-jets}. The estimate we need, with $y$ fixed
in the partial derivative, is
\begin{equation}\label{e:terminalXiF}
           |\partial_{\Xi(t)}F(t,x(t),y(t))|\le\cE(t)L(s).
\end{equation}
We prove it first for $T(t)\le C T(s)$. In this case,
when $m(t)\gtrsim T(t)$ and $z(t)/h_*(t)=o(1)$, we
also prove for the least eigenpair $(\lambda,b)$ of $G$
\begin{equation}\label{e:terminalXib}
         |\partial_{\Xi(t)}(\lambda,b)|L(t)\le\cE(t)L(s).
\end{equation}
Here and below $m$ at nearby labels is comparable to
its central value. Use \eqref{e:est} in the regular tube.
In the finite order case even the operator norms agree
to relative accuracy $\cE$, by \eqref{e:speed-jets} along
radii. We can argue by subsequences. In the smooth case
failure of a uniform stretched exponential bound gives
a sequence exceeding $e^{-t^{1/j}}$ at its $j$th term.
In the finite order case we use the sequence fixed above.
A bound $\cE$ on a subsequence contradicts either failure.

Let $V=T(s)$ and write $E=O(e^{-cV})$ with $c$ allowed
to decrease. If $m(s)\gtrsim V$ use the ordinary derivative
bounds $e^{o(V)}$ directly. Suppose $m(s)=o(V)$.
Until $m=\rho V$ for small fixed $\rho$, or $t$ if
earlier, we have
\begin{equation}\label{e:oldrow}
 D=eX+E,\qquad e'=E,\quad Ge=g e+E,\quad
               X'=-gX+E,\quad g=q+\cE
\end{equation}
where $e$ is the leading left singular vector, $X=e^tD$,
$g=e^t G e$ and $q>0$ is constant. For smooth ends use
Lemma~\ref{l:shear}. The first four
estimates hold through any prescribed finite orders by
interpolation, choosing $\rho$ small before using the
singular projections, of cost $e^{C_j\rho V+o_j(V)}$.
For constancy to the stated accuracy compare two verticals
at depths $[V/2,V]$. Each has $\int g=o(V)$ there, so
both rates are below $h_*/10$ at some common time. Their
directions then agree up to sign and $\cE$ by the gap
and small oscillation of $G$. Integrate $e'=E$ and
\eqref{e:gbar} on the verticals.

At finite order choose $\rho\ll\lambda_0$. The interval
lies in a single run of slow intervals by
\eqref{e:centre-grid}. Use \eqref{e:long-system} with
its ordinary derivative bounds. The leading left singular
projection differs from $nn^t$ by $E$ through the required
orders by the same gap estimate. Differentiating $DD^t$
in time gives $e'=E$ from the eigenvector error. The
rate $c$ in \eqref{e:long-row} changes by $\cE$ on
verticals by \eqref{e:long-system}, since $d=\Div_\alpha X$
there and \eqref{e:speed-jets}, \eqref{e:slow-derivatives}
bound its derivative in the long direction.
Its variation across a box is $\cE$ by radial integration
of \eqref{e:slow-derivatives} using \eqref{e:long-size}.
This proves constancy to the stated accuracy, including
the jumps. In both settings $e$ and $g$ themselves have
ordinary derivatives bounded by $e^{o(V)}$ here. For $e$
start at $s$, where $m(s)=o(V)$, and integrate $e'=E$.

On the moving arc,
\[
 \dot X-(\partial_XD)^t a=-(g+a\cdot Xe)X+E,\qquad Xe=\cE.
\]
Indeed the projection formula gives
$|Xe|\le C |\partial D|=\cE$ since the length of $X$
pays for the denominator. Thus the solution of
\eqref{e:terminalXi} starting at $X(r_0)$ is
\begin{equation}\label{e:oldtransport}
                   e^{q(r-r_0)+O(\cE)} X(r)+E .
\end{equation}
Use the bounded propagator and $\int g\le C\rho V$.
The short rows at $s$ contribute only $E$. While
$q\le\bar h/8$, $g=z+\cE$ and $L(r)/L(s)\le C e^{-q(r-s)}$.
This cancels the growth in \eqref{e:oldtransport}, and
$XW=\cE$ suffices. If $m$ reaches $\rho V$ during this
part the energy has already lost an exponential factor,
so ordinary derivatives suffice subsequently.

Restart at the first $b_0$ with $q\ge\bar h/8$, possibly
$s$, with $\Xi(b_0)=X(b_0)$ and comparison energy $L(b_0)$.
Thereafter $h_*\asymp q$ and $g\ge h_*/10$ until the end
$r_1$ of \eqref{e:oldrow}. Freeze $\mathcal X=X(b_0)$
as a spatial field. With $D_0(r)=T(r)-T(b_0)$,
\[
 X(r)=\chi(r)\mathcal X+E,\qquad
 \chi=\exp\left(-\int_{b_0}^r g\right)\asymp e^{-q(r-b_0)}
                                    \le C e^{-D_0/10}.
\]
Here the integral is at fixed label. Thus
$\Xi=(1+\cE)\mathcal X+E$ along the arc.

For every prescribed small $\eta>0$ on this interval
\begin{equation}\label{e:oldder}
 |\mathcal X^j(W,\log\chi)|\le C_\eta \mathfrak p(V) e^{\eta D_0}
                               \quad(1\le j\le3),
\end{equation}
with bound $\cE$ for $D_0\le V^\epsilon$. At finite
regularity take $\epsilon=7/10$. At $b_0$ the derivatives
of $e$ in $D(b_0)$ are $\cE$ by the projection formula,
\eqref{e:speed-jets} and \eqref{e:long-size}, or by the
comparison with $n$. Hence Lemma~\ref{l:earlier-optical}
bounds the indicated words in $W$. To obtain the bounds
for $\log\chi$ integrate the words in $g=e^tG e$, keeping
$e$ at $b_0$ up to $E$. The time cost is included in
$\mathfrak p(V)$.

For smooth ends take $\epsilon>0$ sufficiently small.
In the flow parameter $y$ of
$\mathcal X$, \eqref{e:regularity-sym} gives
\[
 W'=\chi M(y)W_y+\cQ(W,W)+E,\qquad
 (\log\chi)'=-e(b_0)^tG e(b_0)+E .
\]
The symmetric matrix $M$ has fixed spectrum. Its positive
$y$ derivatives are $\cE$ since in each derivative of the
projection a factor $|X|^{-1}$ is paid by the direction
$X$. Use \eqref{e:est} for all initial derivatives.
Around a point at $r_{\rm end}$ use intervals of radius
\[
 R(r)=e^{-\lambda_0 D_0(r)}
            +C_1\int_r^{r_{\rm end}} e^{-q(v-b_0)}\,\dd v ,
                       \qquad 0<\lambda_0<1/20 .
\]
They contain the backwards characteristics and cost at
most $C V^C e^{-m(b_0)-\lambda_0 D_0(r)}$ in labels,
within the wider tube of logarithmic cost
$C(m(b_0)+D_0(r))^\theta$.

For clarity, take $p$ large and estimate the $p$th
derivatives of $W,\log\chi+q(r-b_0)$, the latter weighted
by $V^{-C_2}$ with $C_2$ above the exponent for $h_*^{-1}$.
Spatial oscillations are $\cE$ and
$\chi(|W_y|+|(\log\chi)_y|)=\cE$, the latter by integrating
$\chi(r)g_y(v)$ with bounded $\chi(r)/\chi(v)$.
Let $H_p$ include the top norms and $R^{-p}+1$. In a
commutator product of total order $p+1$ with at least
two positive factors, interpolate each order $i$ from
$b=1$ on two factors and $b=0$ on the rest. The top
exponents $(i-b)/(p-b)$ sum to $\alpha\le1$. The first
derivative exponents sum to $1+p(1-\alpha)$. Pair one
with $\chi$ and bound the rest by $C_p H_p^{1/p}$.
The interval terms are included by $R^{-p}$ and the
temporary omission of the weight costs only powers of $V$.
Thus commutators cost $\cE H_p$, as do intermediate
reaction products by interpolation from the oscillation.
Integrate along characteristics in a smooth orthogonal
basis. Its variation costs $\cE$. The growth rate of the
top norms is at most $C_3 h_*+\cE$ with $C_3$ independent
of $p$, and the source costs $\cE(1+R^{-p})+E$.
Take $\lambda_0 p<1/4$ to obtain
$H_p\le C_p V^{C_2}e^{(C_3+1)D_0}$. Interpolation with
the oscillation proves \eqref{e:oldder} including its
short interval estimate.

\subsection{A change of the slow direction}

We return to the proof for both classes of ends. With
$b_{\rm div}$ the vector of row
divergences in density $\alpha$,
\begin{equation}\label{e:oldsmall}
 |(\cD W,A,b_{\rm div})|+
 |\mathcal X(\cD W,A,b_{\rm div})|
                              \le\cE e^{-c_2 D_0}.
\end{equation}
Each differentiated frame term has the factor $\chi$.
For $H=-\log N$ integrate $\mathcal X^j h$ for $j=1,2$,
using $\mathcal X H=-e\cdot A$ at $b_0$.
For the divergences use
$\Div_\alpha D_i=e_i\chi\Div_\alpha\mathcal X+
\mathcal X(e_i\chi)+E$ and
$\Div_\alpha X=e_j b_{{\rm div},j}+D_j e_j$ at $b_0$.
One may take $c_2=1/40$ for small $\eta$. Beyond $r_1$
if $m\ge\rho V$, the left side is $E$ by \eqref{e:est}
or by \eqref{e:speed-jets} and Lemma~\ref{l:centres}.
In fact there the same smallness holds with ordinary
first derivatives.

Suppose $z\le h_*/64$ from $r_0$ onwards on a subinterval.
Write $P=I-bb^t$, $n_0=b^t n b$ for the least eigenline
$b$ of $G$ and $n=(B+B^t)/2$ in \eqref{e:ending-bracket}.
With $J$ denoting errors satisfying \eqref{e:oldsmall}
including one $\mathcal X$ derivative, we have
\begin{equation}\label{e:oldslow}
 Pnb=J,\quad b'=J,\quad n_0'=-2(h-\lambda)n_0+J,\quad
                 \lambda'=n_0(\tr n-2n_0)+J .
\end{equation}
Indeed momentum gives $[G,n]=J$ and the omitted terms
in $G'$ leave the polynomial $n(\tr n-2n)$ by the
algebraic curvature calculation in Proposition~\ref{p:contraction}.
Use the gap and \eqref{e:ending-bracket}, allowing
$\mathfrak p(V)e^{\eta D_0}$ for a differentiated projection and
decreasing the error exponent. Beyond $r_1$ use $E$.

Write $d_1=T(r)-T(r_0)$. Integration, first for $n_0$
then its derivative, gives for $c_4=1/300$ and small $\eta$
\begin{equation}\label{e:oldb}
 \begin{aligned}
  |n_0|&\le \mathfrak p(V)e^{-c_4d_1},&
  |\mathcal X n_0|&\le \mathfrak p(V)e^{\eta D_0(r_0)-c_4d_1},\\
  |\mathcal X b|+|\mathcal X\lambda|&\le \mathfrak p(V)e^{\eta D_0(r_0)} .
 \end{aligned}
\end{equation}
In the differentiated equation the derivatives of $h,\lambda$
multiply $n_0$, so the coarse bound \eqref{e:oldder}
suffices. In the equation for $\lambda$ the derivative
of $\tr n$ has the same decay factor. If
$D_0(r_0)\le V^\epsilon/2$ the derivative bounds gain
$\cE$, using the short interval estimate first and then
$d_1\ge V^\epsilon/2$ with a slightly smaller $c_4$.
If $d_1\gtrsim V$ on reaching $r_1$ the first two terms
remain $E$ afterwards and the last bound persists by
\eqref{e:oldslow}.

Put $y_{\rm tr}=(Pf,\mu_0 N)$. For input $(a_1 b,0)$
we have $F=(-a_1\lambda b,0)+|a_1|J$ by
$\widehat c_{bj}{}^b=J$, including a derivative of the
composite for either sign. Moving the derivative of $b$
to the other side and using $|F_y|\le C h_*$ gives
\begin{equation}\label{e:oldF}
 |\partial_{\mathcal X}F|\le
   \mathfrak p(V)e^{\eta D_0(r_0)}L+
                      \mathfrak p(V)e^{\eta D_0(r)}|y_{\rm tr}|.
\end{equation}
The first coefficient gains $\cE$ for short initial depth
as in \eqref{e:oldb}. The second can be replaced by $e^{o(V)}$
after $r_1$. The derivative of $b$ along the path includes
$a_j D_j b$, controlled by \eqref{e:oldsmall}. Hence
\[
 |y_{\rm tr}|^{\displaystyle\cdot}
 \le(-h_*/2+C|c|+\cE)|y_{\rm tr}|
                         +\cE e^{-c_3D_0}L(r_0)
\]
with $c_3=1/100$, and source $E L(r_0)$ after $r_1$.
Using $C|c|\le h_*/8+C'|c|^2/h_*$ and \eqref{e:cint},
or \eqref{e:terminal-bracket} at finite order, gives
$|y_{\rm tr}|\le \mathfrak p(V)e^{-c_4 d_1}L(r_0)$,
remaining $E L(r_0)$ after crossing with $d_1\gtrsim V$.

To conclude, if $m(b_0)\gtrsim V$ the energy at $b_0$
is already exponentially small relative to $L(s)$.
Otherwise put $D_*=D_0(r_1)$. For $D_*\le V^\epsilon$
use the short interval estimate directly. In the remaining
case let $r_0$ be the first time the least averaged rate
falls below $\gamma q$ with $\gamma$ small enough that
$2\gamma q<h_*/64$ up to $r_1$. Until this time
$L(r)/L(b_0)\le e^{-c_5 D_0(r)}$ with $c_5=\gamma/30$.
If there is no such time, \eqref{e:oldder} with
$\eta<c_5/10$ proves the claim. Otherwise the least
rate remains below $\gamma q+\cE$ by \eqref{e:averaged}.
In \eqref{e:oldF} the first term uses the energy loss
or the short initial gain. The second costs at most
\[
   \mathfrak p(V)\exp(\eta D_*-c_5D_0(r_0)
                           -c_4(D_*-D_0(r_0)))L(b_0).
\]
This proves \eqref{e:terminalXiF} up to $r_1$.

If $r_1<t$ then $D_*\gtrsim V$. Unless the energy has
lost an exponential factor, pass to a subsequence with
$\int_{b_0}^t z=o(V)$. Indeed otherwise $L(t)/L(b_0)$
absorbs all the ordinary derivative costs at $t$. Thus $D_0(r_0)=o(V)$ and
$z(r_1)=o(q)$. For the latter use near monotonicity
and $h_*\asymp q$ on the last part of the interval.

We show that $h_*\ge c q$ up to $t$. At $r_1$ fix
$e_1=e(r_1,o)$ and $q_1=g(r_1,o)\asymp q$. Then
$n e_1=E$ at the centre. Indeed in
$[D_i,D_j]=\widehat c_{ij}{}^k D_k$ the left side costs
$C\|D\||\partial D|$. Insert $D=eX+E$ with
$|X|=\|D\|_{\op}$ and divide by $|X|$. The quotient
of the original error is still exponentially small for
small $\rho$, and $|\partial D|+|A|+|b_{\rm div}|=E$
at this depth. Thus $B e_1=E$ and the skew part of $B$
is $E$.

On the central vertical for $r\ge r_1$ we have
$G'=n(\tr n-2n)+E$ and $n'=kn+nk+E$. Put
$H_1=|ne_1|+|Ge_1-q_1e_1|$ and
$k_+=\max(0,\lambda_{\max} k)$. Then
\[
           H_1'\le(2k_++C|n|+H_1)H_1+E .
\]
Indeed $k e_1=(q_1-h_*)e_1+O(H_1)$ and
$q_1-h_*\le k_++H_1$. By $|k|^2\le h_*^2+\cE$
we have $k_+\le C\sqrt{h_*z}+\cE$. Thus
$\int_{r_1}^t k_+=o(V)$ by the small integral of $z$.
Also $\int_{r_1}^t |n|=o(V)$ by Cauchy--Schwarz and
\eqref{e:cint}, or directly by \eqref{e:terminal-bracket}.
Gronwall gives $H_1=E$ by continuation, and
$q_1\le 2h_*+E$ as required.
Beyond $r_1$ the approximation of $\Xi$ by a bounded
multiple of $\mathcal X$ up to $E$ persists, since $D$
and $\partial D$ are $E$ there and $\partial\mathcal X$
costs $e^{o(V)}$. Thus $z\le h_*/64$ continues and the estimates
after \eqref{e:oldb} apply with $d_1\gtrsim V$. This proves
\eqref{e:terminalXiF} and also \eqref{e:terminalXib} by
multiplying the last bound in \eqref{e:oldb} by $L(t)$.
If $r_1=t$ with $m(t)\gtrsim V$ the same end argument
applies without crossing. Restore the normalization in
\eqref{e:oldtransport} using the early energy loss.

\subsection{Unbounded depth ratio}

Now put $V=T(t)$, $M=m(t)$ and suppose $T(s)=o(V)$.
In either normalization $|p(t)|+\mu_0\le C(|p(s)|+\mu_0)$
by \eqref{e:pbound} and the integrable speed derivatives.
Using $\|D(s)^{-1}\|+1/N(s)\le C e^{2T(s)}$ and
$\|D(t)\|+N(t)\le C e^{-c M}$ gives
\begin{equation}\label{e:terminalratio}
          L(t)/L(s)\le C e^{-cM+2T(s)} .
\end{equation}
At finite order the first bound uses
$\|D(s)\|\le C/R$ and the determinant in \eqref{e:transport}.
The second uses $a_0\le T(s)=o(V)$.
If $M\gtrsim V$ use ordinary derivatives. Otherwise take
$M=o(V)$ and let $R$ be the last depth with $m\ge\sigma T$
before $V$, for small $\sigma>0$. In this subsection $R$
is a depth. In the smooth case $R\to\infty$ by
\eqref{e:ending-after}. Even for varying ends the last
such depth must tend to infinity. Otherwise on the
whole interval after a fixed large depth the leading
line satisfies \eqref{e:slow}. Its rate there has a
uniform inverse power lower bound which dominates the
integrated error in $g'$. This contradicts $M=o(V)$
since $h_*$ is bounded above. In the finite order
sequence $R\ge a_0\to\infty$. In either case $R\lesssim M$. With $T(w)=K R$ for
large fixed $K$, we have on $[w,t]$
\[
 \begin{gathered}
 D=eX+O(e^{-cT}),\quad e'=O(e^{-cT}),\quad
 Ge=g e+O(e^{-cT}),\\
 g=q+\cE,\quad m(r)\asymp R+q(r-w),\\
 G\ge(q-\cE)I,\qquad
 G|_{e^\perp}\ge h_*/2\qquad(KR\le T\le V/2).
 \end{gathered}
\]
Here $q$ is constant and the first three errors include
the required low spatial derivatives. For smooth ends this
is Lemma~\ref{l:interval}. At finite order choose
$\sigma\ll\lambda_0$ so that one run of slow intervals
covers these depths. Use \eqref{e:long-system} and the
singular projection as in \eqref{e:oldrow}, with errors
exponential in the current depth. Take $q=g(t,o)$.
Integrating the rate equation backwards from $t$ to $r$
gives error $\cE(r)$, by the same divergence and radial
bounds as in \eqref{e:oldrow}. Now integrate $m'=g$
from $w$ with initial $m(w)\asymp R$. Since
$q(t-w)\le C M=o(V)$ and $h_*$ is nearly nonincreasing,
$q=o(h_*)$ through depth $V/2$. Thus the line is the
least line up to the stated errors, with the other two
rates at least $h_*/2$ by \eqref{e:pulse}.

We also have
\begin{equation}\label{e:terminalstable}
 \begin{gathered}
 |\partial^j(e,g)|\le e^{o(R)}\quad(j=1,2),\\
 |\partial(e,g)(r,x(r))-\partial(e,g)(w,x(w))|
                                          \le Ce^{-cR}.
 \end{gathered}
\end{equation}
At $w$ the least eigenpair agrees to exponential accuracy
by the gap, also through the required orders by the
differentiated equation $Ge=g e+O(e^{-cT})$. This gives
the initial bounds $e^{o(R)}$. Integrate the estimate on
$e'$ also for higher fixed orders. In the area equation
$g'=-Xr_X-r_X^2+O(e^{-cT})$, $r_X=\Div_\alpha X$,
each row derivative costs at most $e^{-c m}$ since
$X=e^tD$. Moving the label adds at most
$C\|D\|e^{o(R)}$. Integrate using $m\gtrsim R$
and the time power bound in the smooth case. At finite
order use also $m\ge T^{9/10}$ up to a fixed factor and
$\dd t/\dd T\le e^{T^{1/10}}$.

Set $b_1=\max(s,w)$. For $V/2\le T(r)\le V$,
\[
        |(I-ee^t)f(r)|+\mu_0 N(r)\le C e^{-cV}L(b_1).
\]
Indeed on $[V/4,V/2]$ in depth rotate with $e$, using
the actual brackets of the rotated frame. The spatial
derivative of the rotation along the path is then included
in the brackets. For longitudinal input the transverse
forcing costs $O(e^{-cV})$ times its length by
$\widehat c^*_{1A}{}^1=O(e^{-cV})$. For smooth ends use
Lemma~\ref{l:shear}. At finite order the two transverse
fields and their first derivatives are $O(e^{-cV})$ by
\eqref{e:long-system}. Bracket either one with $X$ and
divide the longitudinal component by $|X|\ge e^{-o(V)}$.
Time rotation costs the same. The rest costs
$C(|c|+\cE)$ times the transverse length since $Xe=\cE$.
Integrate with the transverse damping to $V/2$, then
with $G\ge0$ and $\int |c|=o(V)$ in both cases.
This proves the bound
also for a frozen portion. Consequently
\[
       L(t)/L(b_1)\le C e^{-q(t-b_1)}+C e^{-cV}
\]
by the early lower bound on $G$ and the late equation
for $g_L$. In the Fermi frame, for any bounded $\Xi$,
\begin{equation}\label{e:terminalproject}
 |\partial_\Xi F(t)|\le C L(t)
      (|\partial_\Xi(e,g)(t)|+e^{-cM})+C e^{-cV}L(b_1).
\end{equation}
Project the input onto $(e,0)$ with the preceding error,
using $\partial W\le e^{o(V)}$. For this input the
coefficient left after subtracting $-g e$ and its first
derivatives are $O(e^{-cM})$ by the rotated bracket
bounds and \eqref{e:terminalstable}. Returning from the
rotation contributes a row of $D$. Moving the derivative
of the input across costs $C h_*|\partial_\Xi e|$.

If $T(s)=o(M)$ or $m(s)\gtrsim M$, use
\eqref{e:terminalratio}, \eqref{e:terminalstable} and
$|\Xi|\le2\|D(s)\|$. Otherwise $T(s)\gtrsim M$ and
$m(s)=o(M)$. When $s\ge w$ or $R=o(M)$ we have
$q(t-b_1)\gtrsim M$ by the two bounds for $m$,
so energy decay suffices. In the remaining case
$s<w$, $R\asymp M$, the depths at $s,w$ are comparable,
$m(w)\gtrsim T(w)$ and $z(w)=o(h_*(w))$. The last
claim follows from $q(t-w)\lesssim M=o(V)$ and near
monotonicity of $\bar h$. Apply \eqref{e:terminalXib}
at $w$, then \eqref{e:terminalstable} and
$|\Xi(t)-\Xi(w)|\le C e^{-cR}$ in \eqref{e:terminalproject}.
The error $\cE(w)$ still gives stretched exponential
decay in $t$ in the smooth case by the power lower
bound on $M$. At finite order $T(w)\gtrsim M\ge cV^{9/10}$
in this last case, so the error is $O(e^{-c V^{9/20}})$.
This proves \eqref{e:terminalXiF} in the smooth case and
rules out the finite order sequence of failures. Fix
a successful finite choice. From now on in this case we
write $\cE$ for $O(e^{-cT^{2/5}})$.

\subsection{Pulling back a late arc}

\begin{proof}[Proof of Theorem~\ref{t:fullterminal} and uniqueness in Theorem~\ref{t:liouville}]
For a unit initial phase variation on a fixed late base
$t_0$ let $U=\delta y$. Then
\[
   \delta\dot x=(\partial_{\delta x} D)^t a+D^t J U/L,
             \qquad \dot U=F_y U+\partial_{\delta x}F ,
\]
where $J$ is the first three rows of $I-uu^t$ or zero
on the frozen part. Variation of constants in the first
equation gives exactly the directions \eqref{e:terminalXi}.
The initial spatial variation is a bounded combination
of these at $t_0$, with constants allowed to depend on
the fixed base. The factor $L(s)$ in \eqref{e:terminalXiF} cancels the
denominator. Hence
\[
       |\partial_{\delta x}F(t)|\le
             \cE(t)\left(1+\int_{t_0}^t |U(s)|\,\dd s\right).
\]
By \eqref{e:terminalvar}, exchanging integrals gives
$|U(t)|\le \mathfrak p(T(t))(1+\int_{t_0}^t\cE(s)|U(s)|\,\dd s)$.
Divide by $\mathfrak p(T(t))$ and apply Gronwall for a bound of
this same order. Apply the propagator again. Early
sources are suppressed by \eqref{e:terminaldiss}, or by
the last half of the depth at finite order. On the
remaining interval use the displayed estimate directly. Thus $|\delta y(t)|+|\delta L(t)|=\cE(t)$.
For $r\ge t$ freeze the phase from $t$ to $r$ to obtain
\begin{equation}\label{e:terminalpull}
                   |\dd(L_r\circ\Psi_t)|=\cE(r)
\end{equation}
where $L_r$ is the Hamiltonian at time $r$.

Put the prescribed terminal phase on a finite slice $s_1$
and integrate back. The initial momenta stay compact,
away from zero for light, by \eqref{e:pbound}. For $t\le s_1$
regard the entire arc $(x(r),p(r))$, $t\le r\le s_1$,
as points on the one slice $t$. Every point can be
pulled back to $t_0$ and its vertical is available from
$t$ to $r$ by the travel margins. In the finite order case
the new path consists of a causal segment back to the
base, the vertical, and the original remaining tail. The length
argument for \eqref{e:arrival} applies to this path too. Its tangent $X_{L_r}$
pulls back by $\Psi_t^{-1}$ to $X_{L_r\circ\Psi_t}$ by
symplecticity. The length on the base is therefore
bounded by $\int_t^\infty\cE(r)\,\dd r=\cE(t)$ by
\eqref{e:terminalpull}. This gives the uniform Cauchy
estimate. Continuous dependence on finite intervals
and the position and momentum tails give the prescribed
limit. Apply the same length bound to any realizing
infinite trajectory and send $s_1$ to infinity to obtain
uniqueness. The inverse map is continuous by uniform
convergence and injective by forward uniqueness, giving
the assertion on compact sets. At finite order pull
back also to the initial slice. The forward map is
continuous by \eqref{e:f-integral} on compact sets of
associated launches and locally in their relative topology,
by applying the force bound with locally bounded initial
momenta. This proves the homeomorphism assertion there.
\end{proof}
\section{Fixed measurements at emission}\label{s:frozenjets}

Let $E$ be the finite set of ends of the marks of
Theorem~\ref{t:finite}, identified on the common late
surface. At each of finitely many measurement points
on $\Sigma$ suppose at least one light ray does not end
in $E$. The ray may cross the retained tubes.

\begin{theorem}\label{t:frozenjets}
Under this escape condition Theorem~\ref{t:finite} holds
with the initial metric through any prescribed order
$m\ge2$ and the second fundamental form through order
$m-1$ exactly unchanged at all measurement points.
These may include emission points. The spacetime metric
in Gaussian coordinates then agrees through order $m$.
For fixed $E$ at most $|E|$ points of $\Sigma$ fail the
escape condition.
\end{theorem}

\begin{proof}
If the entire sky at a point ends in $E$, its endpoint
is continuous by backwards travel in the late tubes and
hence constant. Indeed every ray ending in a given tube
crosses a fixed sufficiently late embedded slice with
uniform tail margins. At unit emission covector the
limiting momenta vary continuously and stay away from
zero by \eqref{e:pbound} and finite time dependence.
Normalize at the end. The resulting map of spheres is
injective by Theorem~\ref{t:fullterminal} and homogeneity.
It is onto by invariance of domain. All rays ending at
this label pass through the point and intersect $\Sigma$
only once, proving the bound.

Leave components without marks unchanged. At each remaining
measurement point a closed cap about an escaping
direction misses all retained discs for a sufficiently
late choice in Section~\ref{s:discs}. Otherwise a sequence
of directions tending to that ray would meet shrinking
discs at arbitrarily late times, and backwards travel
would put the limiting ray at a retained end. Include
the cap footprints in the exterior constraint construction,
joining them to the same root. In the grazing tests avoid
also the measurement points and their light cones by
the same Sard argument.

\subsection*{The allowed jets}
Allow spatial changes of coordinates fixing the measurement
and emission points and, without a mean curvature prescription,
normal graphs with zero first jet there. Use finitely
many parameters for the Taylor coefficients. Write $P$
for local coordinates on the allowed Cauchy jets, extended
nearby before eliminating constraints. They satisfy the
four constraints through order $m-2$ and, when required,
prescribed trace through order $m-1$. At each layer $l$
of metric order $l$ and second form order $l-1$ the
highest symbols in orthonormal coordinates are
\begin{equation}\label{e:frozensymbol}
 A\mapsto|\nu|^2\tr A-A(\nu,\nu),\qquad
 Z\mapsto Z\nu-\tr Z\,\nu,\qquad Z\mapsto\tr Z .
\end{equation}
The first two enter from $l=2$, the last only at fixed
mean curvature. Their transpose on polynomial tensors
is injective by full row rank in each nonzero real
direction. Thus these are smooth jet manifolds with
submersive projections to the lower layers.

Let $D\mathcal R_0$ denote just the particle time
readings and the symplectic pairings against radial
light variations $(0,c p)$. With the common parameter
of Section~\ref{s:signs} fixed,
\begin{equation}\label{e:frozenrank}
       DP(\ker D\mathcal F\cap\ker D\mathcal R_0)
                                      =T_{P_*}\{\text{allowed jets}\}.
\end{equation}
To prove this, start with the whole metric at order zero
by spatial reparametrization. At each higher layer the
homogeneous term of degree $l+1$ gives metric variations
$(\nu\odot b)\otimes\nu^{\otimes l}$ with lower layers
and this layer of the second form zero. When available,
the normal graph of degree $l+1$ gives second form
variations $\nu\otimes\nu\otimes\nu^{\otimes(l-1)}$.
The events are fixed, so neither affects the indicated
readings by \eqref{e:action}.

Use the beams of Section~\ref{s:beams} from a measurement
point in each direction $\nu$ of the cap. Normalize
$-\partial_n\phi=1$ there and take spatial polarization
$B$ with $B\nu=0$, $\tr B=0$ and normal components zero.
With principal amplitude $i^{-l}\Lambda^{-l}$ take the
real part. Support the late data near the footprint
in a single exterior cube and correct the linear constraint
error by its image inverse. The error can be made as
small an inverse power as needed, including after
return. The limiting variations at this layer are
\begin{equation}\label{e:frozenpolar}
       (B\otimes\nu^{\otimes l},
                    -\tfrac12 B\otimes\nu^{\otimes(l-1)}).
\end{equation}
The opposite convention for the second form reverses
the second sign. Lower layers and the other points have
zero limit. For the constant mean curvature graph the
leading first order source vanishes at the point by
the polarization. Inverting $-\Delta+|K|^2$ in the same
phase gives principal graph amplitude $\Lambda^{-l-1}$
times a factor vanishing there, by division by the
nonzero spatial symbol and elliptic control of the
remainder. Thus graph derivatives through order $l+1$
tend to zero at all the points. Even along a marked
light ray the metric amplitude $O(\Lambda^{-l})$ makes
the linear action tend to zero. The joint image of the
readings and jets is finite dimensional, so contains
these limits.

A remaining dual is represented by homogeneous polynomial
matrices $P_1(\nu),P_2(\nu)$ of degrees $l,l-1$.
Their combination from \eqref{e:frozenpolar} has zero
trace free projection on $\nu^\perp$ on the cap, hence
on the unit sphere by polynomial continuation. Parity
separates the two projections. The spatial variations
then give $P_1=c(\nu)(|\nu|^2I-\nu\nu^t)$, with polynomial
$c$ since the entries have no common factor. Also
$P_2=\nu b^t+b\nu^t+aI$ with polynomial $b,a$.
Indeed the coefficient matrix has full column rank at
every nonzero complex direction by rank at most two of
the first two terms and injectivity in $b$. Its maximal
minors therefore have no common factor, so rational
solutions have no denominators. Without prescribed trace
the graph test gives $a=-2\nu\cdot b$. This is exactly
the transpose image of \eqref{e:frozensymbol}, with
coefficients of negative degree zero. Successively
filling the layers proves \eqref{e:frozenrank}.

\subsection*{The signs after fixing the jets}
Add $P$ to $(\mathcal F,\mathcal R)$ in Section~\ref{s:signs},
reading the jets after any final scaling and coordinate
change. A nonzero particle phase or nonradial light
coefficient still gives both signs in \eqref{e:odd}.
The added functional is bounded in this test since the
new adjoint singularities lie at the measurement points
and their light cones, separated from the footprints,
and the rays miss the points. The interior regularity
argument and the graph calculation of Section~\ref{s:grazing}
therefore apply. If only time and radial readings remain,
\eqref{e:frozenrank} forces the jet coefficient to vanish.
The common parameter again gives \eqref{e:balance}, hence
both logarithmic signs. Pure constraint functionals are
tested on the root as before. The separated trial rays
have rapidly vanishing linear jet response and vanishing
mixed quadratic response. The regular zero argument of
\eqref{e:cone} therefore prescribes jets, arrivals and
interior changes of total size $\epsilon$ at cost
$O(\sqrt\epsilon)$.

Set the jets equal to their original values and choose
the arrivals as in Theorem~\ref{t:finite}. With fixed
mean curvature the particle covectors and clocks are
controlled before rescaling and the jets after it.
The Gaussian evolution recovers the claimed spacetime
jets recursively. Increasing the orders diagonally gives
smooth convergence with eventual exact agreement at
every fixed order.
\end{proof}
\section{Extending constrained variations from small balls}\label{s:punctured}

To keep a whole neighbourhood fixed we will need to
extend variations of the data on balls of radius $r$.
The cost away from the balls will have a power of $r$
independent of the number of derivatives measured there.
At the reference data the extension solves the linearized
constraints even in the presence of Killing fields.

On the closed initial surface write $G=(g,K)$ and let
$L_G$ be the differential of
\[
 \mathcal C(G)=\left(\Scal_g+(\tr K)^2-|K|^2,\
                     \Div K-\dd\tr K\ [,\ \tr K-H_0]\right)
\]
with the last equation present for prescribed nonzero
constant mean curvature. Set
\[
 X_s=H^{s+2}\oplus H^{s+1},\qquad
 Y_s=H^s\oplus H^s\ [\oplus H^{s+1}],\qquad s\ge s_0\ge6.
\]
Let $G_*$ be the reference vacuum data with
$\mathcal C(G_*)=0$. Use the smooth intersections, with ordinary restriction
norms on closed regions unless support there in full
space is specified. Tame bounds below allow a fixed
loss independent of $s$, possibly increasing with the
number of parameter derivatives \cite{Hamilton,HT}.

\begin{proposition}\label{p:punctured}
Let $K_r$ be the union of coordinate
balls of radius $r$ about finitely many points and $U$
a fixed open neighbourhood of the points. For sufficiently
small $r_0$ and $r=2^{-j}r_0$ there is near the reference
a smooth tame linear extension in the variation
$E_{r,G}w=w^{\rm loc}+w^{\rm out}$ from $\ker L_G$ on
$K_r$ to the whole surface, satisfying
\[
    L_G E_{r,G}w=\iota_0 d_{r,G}w,\qquad d_{r,G_*}=0 .
\]
Here $\iota_0$ has finitely many fixed smooth columns
away from the balls, with zero trace slot if present.
The local term has support in a fixed compact subset of
$U$ and
\begin{equation}\label{e:punctured}
 \|w^{\rm loc}\|_{X_{s_0}}+\|w^{\rm out}\|_{X_l}+|d_{r,G}w|
        \le C_l r^{-D}\|w\|_{X_{s_0}(K_r)},\qquad l\ge s_0,
\end{equation}
where $D$ is independent of $l$ and each estimate uses
only fixed finite bounds on $G$. For fixed $r$ the local
term preserves order and the other term gains any fixed
number of derivatives.
\end{proposition}

\begin{proof}
On a smooth compact region $A$ use first the reference
operator $L$. There is a supported operator from $Y_s$
to $X_s$ with
\begin{equation}\label{e:puncturedB}
                 LB=I-J,\qquad J:Y_s\longrightarrow Y_{s+1}.
\end{equation}
Use a partition in flattened boundary boxes and interior
boxes. Apply the segment inverses of \eqref{e:regularity-bog}
and Section~\ref{s:ending-exterior}, with one face on
the boundary and the partition cut off before the other
faces. Their full space extensions are smooth under
simultaneous conjugation by smooth changes of coordinates,
by the kernel estimates there. For a prescribed trace
variation $f$ start with $\delta K=(f/3)g$ and add
$2\dd f/3$ to the momentum source. We describe the
remaining inverse for divergence of a symmetric trace
free tensor.

In orthonormal coordinates every vector valued homogeneous
cubic $p$ has a unique symmetric trace free quadratic
matrix $P$ with $P(\nu)\nu=p(\nu)$. Both spaces have
dimension 30. Under the pairing transposing multiplication
and differentiation the dual kernel consists of homogeneous
cubic conformal Killing fields. With $\psi=\Div X/3$,
\[
 \partial_{ij}X_k=\partial_i\psi\,\delta_{jk}
       +\partial_j\psi\,\delta_{ik}-\partial_k\psi\,\delta_{ij}.
\]
Contraction with $\partial_k$ gives
$\partial_{ij}\psi=-\Delta\psi\,\delta_{ij}$, hence
$\nabla^2\psi=0$ and $X=0$. Apply the quadratic operators
for each monomial $\nu_i\nu_j\nu_k$ to the corresponding
three segment inverses $\mathcal B_i\mathcal B_j\mathcal B_k$
and sum. Taking divergence collapses the three sums up
to smooth finite rank errors. For variable metric put
the pointwise transformed coefficients outside the
derivatives. A derivative hitting them leaves at least
one gain. Metric terms in the trace and momentum equations
already gain an order. The scalar equation uses the
double divergence as before, giving \eqref{e:puncturedB}.

The range is closed of finite codimension. Choose smooth
interior representatives $\iota$ of its quotient. Complete
these with columns $L v_i$ for smooth interior variations
to a basis of the cokernel of $I-J$, using density.
Take smooth integral coordinates on its kernel to supply
the coefficients of these columns. This gives an invertible
operator $M$ by finite rank correction. Its inverse gains
regularity successively from the equation. Adding the
corresponding $v_i$ and finite slots to $B$ and composing
with $M^{-1}$ gives a right inverse $R$ of $(L,\iota)$.
For a full space extension first extend $M$ as identity
plus an operator gaining one order. Its full space kernel
restricts injectively to the exterior of $A$ by supported
invertibility. Pair with smooth exterior functions and
add smooth cokernel columns to make the extension invertible
without changing its action on supported arguments.
Thus the inverse also has smooth conjugates. On nearby
backgrounds use $R[I+((L_G-L),0)R]^{-1}$. Invert at low
order and differentiate by simultaneous conjugation with
flows of vector fields spanning the tangent bundle.
The product estimates give bounds at order $s$ of the form
\[
 C_s\left(\|f\|_{Y_s}+
                 (1+\|G\|_{C^{s+c}})\|f\|_{Y_{s_0}}\right).
\]
Differentiation of the inverse identity gives the smooth
tame parameter estimates. Supported smooth spaces are
tame summands by extending from the exterior in flattened
charts and subtracting, as in the supported construction
of \cite{Spatial}.

\subsection*{Removing the measurement points}
A functional annihilating the supported range is an
adjoint solution in the interior, and zero there implies
zero by density. For multipliers $(u,X,f)$ with $f=0$
in the four equation case, variation in $K$ determines
the trace free symmetric gradient of $X$ by $u$ and
determines $f$ from $u,\nabla X$. Variation in $g$
determines $\nabla^2u-g\Delta u$, hence $\nabla^2u$,
by $u,X,\nabla u,\nabla X,f$. The preceding conformal
Killing calculation now gives $\nabla_{ij}X_k$ in terms
of $\nabla\psi$ and lower terms in $X,u,\nabla u$.
One more divergence determines $\nabla^2\psi$, commuting
derivatives and using the equation for $\nabla^2u$.
Thus the covariant derivative of
$(u,X,\nabla u,\nabla X,\nabla\psi)$ is a smooth linear
function of this tuple. This implies interior smoothness
even for distributional solutions and uniqueness along
paths.

On the closed surface, test with arbitrary normal graphs.
The four constraints have zero variation, and the
remaining variation is $\pm(-\Delta+|K|^2)$ on the
height. Since $|K|^2\ge H_0^2/3$, we have $f=0$.
The remaining adjoint solutions are Killing initial
data \cite{KID,CIP}. Puncturing the surface at the
given points creates no new solutions. Radial
integration of the first order system bounds the tuple,
and its oscillation on small spheres is $O(r)$. It
extends continuously and satisfies the system
distributionally, hence smoothly. For small $\delta$ the
adjoint solutions on $\Sigma\setminus K_\delta$ already
extend to the whole surface. Indeed their tuples at one
fixed point per component form a decreasing family of
finite dimensional spaces as $\delta$ decreases. Once
these stabilize, uniqueness gives a consistent extension
to the punctured surface. Consequently the supported
quotient on this exterior is detected exactly by the
global adjoint solutions. We may choose representatives
$\iota_0$ in the first four slots since $f=0$.

\subsection*{Passing between radii}
Take $K_{8r_0}\Subset U$ and the exterior inverse with
$\delta=r_0$, including the columns $\iota_0$. Extend
from $K_r$ by scaled ordinary
extension on unit balls, cutting off by $2r$. The low
order cost is polynomial in $1/r$. The residual lies
in the shells $[r,2r]$. Transfer a source on $[b,2b]$
through $[b,4b]$ to $[2b,4b]$, doubling successively.
In unit coordinates use $g(bx),bK(bx)$ and scale sources
by $b^2,b^2,b$ respectively. The resulting operator
$L_b$ is close at low order to the flat operator.
For the latter all errors of \eqref{e:puncturedB} can
be smooth of finite rank in $2<|x|<4$. Indeed partition
the annulus by small angular caps and for each cap choose
the ends of the segment inverse in a ball near radius
three in that direction. The segments stay in the annulus
by projection on the initial radial direction. In the
successive divergence sums only smooth terms at those
ends remain. Writing $L_{\rm fl} B_{\rm fl}=I-F$, use
\[
 B_b=B_{\rm fl}[I+(L_b-L_{\rm fl})B_{\rm fl}]^{-1},\qquad
 L_b B_b=I-F[I+(L_b-L_{\rm fl})B_{\rm fl}]^{-1}.
\]
The low order bound is uniform. The uncorrected part
lies in one fixed smooth finite dimensional space.
Changing units to the next scale costs a fixed factor.
After $O(1+\log(r_0/r))$ steps apply the exterior inverse
to the last source at fixed radius. At the reference the
resulting residual $\iota_0 d_{r,G_*}w$ pairs to zero
with every global adjoint solution since it is the image
under $L_{G_*}$ of the extended variation. Thus it vanishes.
The product
of the low order bounds costs a fixed power of $1/r$,
also for any fixed higher norm of the last source by
finite dimensionality. Counting the extension and shell
corrections in the local term gives \eqref{e:punctured}.
For fixed $r$ this is a finite composition with the
stated tame estimates.
\end{proof}

\subsection{A complement on the balls}

Use ordinary spaces on the balls, with zero Dirichlet
values on $a,Y\in H^{s+2}$ and no boundary condition on
$\zeta\in H^{s+1}$. In reference orthonormal coordinates put
\[
 \mathcal T(a,Y,\zeta)=(aI,\mathcal D_0Y+\tfrac13\zeta I),
 \quad
 (\mathcal D_0Y)_{ij}=\partial_iY_j+\partial_jY_i-
                    \tfrac23\Div Y\,\delta_{ij}.
\]
Omit $\zeta$ without the trace prescription.
Then $L_G\mathcal T$ is an isomorphism onto $Y_s(K_r)$
for small $r$ and nearby $G$. Scale to unit balls, with
$\zeta$ multiplied by $r$. The flat blocks are
\[
         -2\Delta a,\qquad \Delta Y+
             \tfrac13\nabla\Div Y-\tfrac23\nabla\zeta,\qquad \zeta .
\]
The two Dirichlet blocks are invertible by coercivity and
elliptic regularity. Invert by perturbation at low order.
Eliminating $\zeta$ algebraically leaves a second order
elliptic system close in principal part to these blocks.
Interior and boundary tangential differentiation, then
solving for the two normal derivatives, give the higher
estimates by product interpolation. For fixed $r$ the
inverse is smooth tame by differentiation of the inverse
equation. The same proof works for the average of $L_G$
along a short segment of data.
\section{Wave propagation away from the light front}\label{s:waveseparation}

We need a regularity estimate in a compact smooth slab
between two spacelike Cauchy surfaces. Let $U$ be the
Cauchy evolution for a normally hyperbolic system with
scalar principal part and coefficients $b$ in a fixed
foliation. Use $D_j=H^j\oplus H^{j-1}$. Suppose no null
geodesic from a compact set $K$ on the first surface
reaches the support of a smooth cutoff $\chi$ on the
second, with a strict margin. This includes rays beyond
conjugate points.

\begin{lemma}\label{l:waveseparation}
For data $v$ supported in $K$ and any fixed integer
$a\ge1$, for $j\ge j_0$ with $j_0$ sufficiently large,
\begin{equation}\label{e:waveseparation}
 \|\chi Uv\|_{D_{j+a}}\le C_j\left(\|v\|_{D_j}+
       (1+\|b\|_{C^{j+c_a}})\|v\|_{D_{j_0}}\right).
\end{equation}
Here $c_a$ is independent of $j$. Each fixed output order
is bounded by $C_l\|v\|_{D_{j_0}}$ with sufficiently many
fixed coefficient bounds. The estimates persist in a
low order neighbourhood, pulling moving surfaces back
to the slab.
\end{lemma}

\begin{proof}
Divide into $N$ sufficiently short slabs, allowing each
intermediate time to move independently in a short open
interval, with disjoint closures. Partition the data on
each starting slice into finitely many charts with room
for the local domain of dependence. For
$P=g^{\alpha\beta}\partial_{\alpha\beta}+B^\alpha\partial_\alpha+C$
start the two optical phases $\phi_\pm$ at $z\cdot n$,
$|n|=1$, using the two temporal roots. Over a short
slab the projections from initial feet are diffeomorphisms
by closeness to identity in enlarged charts. The phase
is the initial value at the inverse foot by homogeneity.
For $\xi=\lambda n$, $\partial_\xi(\lambda\phi)$ is the
initial foot, by differentiation of the Hamilton equations.

At high frequencies use on the initial Fourier pair
$(\widehat f,\lambda^{-1}\widehat h)$ the multiplier
\[
       \sum_\pm e^{i\lambda\phi_\pm}
                  \sum_{r=0}^L\lambda^{-r} A_r^\pm,
         \qquad L\ge a+12 .
\]
For each sign solve $i T_\phi A_r=-P A_{r-1}$ with
$A_{-1}=0$ and
$T_\phi=2g^{\alpha\beta}\phi_\alpha\partial_\beta+
g^{\alpha\beta}\phi_{\alpha\beta}+B^\alpha\phi_\alpha$.
The initial sums of $A_r^\pm$ and $i\partial_s\phi_\pm A_r^\pm$
are respectively $\one_{r=0}(I,0)$ and
$\one_{r=0}(0,I)-\sum_\pm\partial_s A_{r-1}^\pm$.
The roots are separated. This leaves equation and initial
velocity errors of order $\lambda^{-L}$. The phase and
amplitude coefficients in $C^k$ cost
$C_{k,L}(1+\|b\|_{C^{k+c_L}})$ including initial time and
direction derivatives, by differentiation of the ray
flow, inverse projection and the finitely many transports.
In each flow derivative the orders in excess of one sum
to at most $k-1$, giving the linear dependence on the
top norm by interpolation.

After $k\le j+a$ derivatives, if $d$ positive powers of
frequency arise from the exponential, the remaining
coefficient costs only $k-d+c'_L$ derivatives of $b$.
Use $\max(0,d-a)$ derivatives of $f$ and
$\max(0,d-a-1)$ of $h$ in bounding the errors in Fourier
space. The remaining powers are integrable in dimension
three. Interpolation gives \eqref{e:waveseparation} for
the errors since for $l=d-a>0$ we have $k-d\le j-l$.
Commute the usual first order wave energy through order
$j+a-1$ for the remainder. A single differentiated
coefficient times the top unknown is bounded at low
coefficient order, and the other terms use product
interpolation with the fixed low energy controlling
$C^1$ of $(u,\partial u)$. This gives the same estimate
for the remainder, also for low frequencies. The
calculation takes place on enlarged domains followed
by cutoffs. The finite expansion itself preserves order
by subtraction from the true evolution. Thus in the
telescoping product every term with a remainder already
gains $a$ derivatives, using the higher order subsequently.

The exact product is independent of the intermediate
times. Average them with smooth compactly supported
weights of integral one. For the product of expansions
write the total phase as the sum over slabs of
\[
       \phi_i(s_i,z_i;s_{i-1},\xi_i)-y_{i-1}\cdot\xi_i ,
\]
now with homogeneous phases. Use the two chart coordinates
of each intermediate event with Jacobian in the amplitude.
Decompose $\xi_i=\lambda_i\eta_i$ dyadically on compact
annuli and put $\Lambda=\max_i\lambda_i$. For $v'$ the
list of all $\eta_i$ and all intermediate spacetime events,
the phase $\Theta$ satisfies
\begin{equation}\label{e:timephase}
                  |\partial_{v'}\Theta|\ge c\Lambda .
\end{equation}
Divide by $\Lambda$ and allow the ratios to vanish in
taking limits. At a stationary point no positive ratio
can be adjacent to zero by the spatial momentum condition.
Thus all are positive. Frequency derivatives give the
actual ray feet. At each end the event derivative of the
phase gives the final covector or the negative initial
covector by variation of the null action, including the
time component. Stationarity in the intermediate times
therefore precludes reversal of the temporal root. The
segments would form one ray from $K$ to $\supp\chi$.
Compactness proves \eqref{e:timephase}.

After $k$ output derivatives paying $d$ frequency powers,
integrate by parts $d+M$ times with the phase gradient
divided by $i|\partial_{v'}\Theta|^2$, $M>4N+3$ fixed.
No derivative hits the input data. Each step gains
$\Lambda^{-1}$ and adds at most one high derivative to
the total budget, the first phase derivative counting at
low order. Thus the order in coefficients is at most
$(k-d)+(d+M)+c'_L$. The frequency volumes and Cauchy
multipliers cost at most $\Lambda^{4N}$. The bound
$C_k\Lambda^{4N-M}(1+\|b\|_{C^{k+c'}})\|v\|_{D_{j_0}}$
sums over at most $O((1+\log\Lambda)^N)$ choices per
maximum scale, proving the result. The gain is needed
only for the operator itself. Its parameter derivatives
are smooth tame with fixed losses by differentiating the
wave equation and using ordinary energy estimates.
\end{proof}
\section{The same vacuum data on an open emission region}\label{s:frozenregions}

\begin{theorem}\label{t:frozenregions}
At finitely many measurement points suppose
no light ray ends in the finite set $E$ of
Section~\ref{s:frozenjets}. Then Theorem~\ref{t:finite}
holds with the metric and second fundamental form unchanged
on a fixed open neighbourhood of the points, independent
of precision and order. Thus along a sequence converging
smoothly the developments agree on the domain of dependence
of this neighbourhood. At a particle emitted there they
agree for a positive interval of proper time.

More generally, on the components carrying marks in
part one of Theorem~\ref{t:arrivals} one can also
prescribe independent smooth vacuum data
on slightly larger closed balls about the points, subject
to the prescribed trace when required. This target is read
after the final scaling. The same cost $O(\sqrt\epsilon)$
holds for total target size $\epsilon$ in sufficiently
high fixed orders.
\end{theorem}

The separation condition includes light after caustics.
For a measurement at the emission point of one of the
marked light rays the finite order assertion of
Theorem~\ref{t:frozenjets} is the applicable one.

\begin{proof}
Work on the components carrying marks, leaving the
others unchanged.
Choose the late surface sufficiently far out that all
rays from a fixed neighbourhood $U$ miss slightly enlarged
retained discs with a strict margin. Otherwise compactness
of initial directions and backwards travel give a ray
from a measurement point ending in $E$. Denote the closed
exterior of the enlarged discs by $A$. It contains the
test footprints and root cubes in its interior, and is
connected within each relevant component.

\subsection*{The finite constraint error}
Use the four late constraints $\Phi$ in \eqref{e:ending-ADM}
at late data $B_*$. Let $\iota$ represent the finite
supported quotient on $A$ as in \eqref{e:puncturedB}.
For $a$ supported in $A$ impose
\[
       \mathcal F(a,\eta)=\Phi(B_*+a)-\iota\eta=0 .
\]
The differential at zero is $(L_A,-\iota)$ with right
inverse $R$. Correct arbitrary raw parameters $(a_0,\eta_0)$
along $R$ as in Section~\ref{s:ending-exterior}. The
differential in the raw parameters is
\begin{equation}\label{e:regionprojection}
           I-R(D_{a,\eta}\mathcal F R)^{-1}D_{a,\eta}\mathcal F .
\end{equation}
This acts as identity on current tangent directions.
At zero $D\eta=0$ by independence of the quotient columns.
Use $B_*+a+b$ as late data with $b$ supported in the
original discs. To recover vacuum for any prescribed
vacuum change $b$ it suffices to obtain $\eta=0$.
This allows all global Killing fields to enter the
same finite system as the arrivals.

Return by the reduced Ricci equation of
Section~\ref{s:beams} with free lapse and shift
changes supported in $A$. Include the emission coordinates,
graphs and common parameter of Section~\ref{s:frozenjets},
now using smooth functions for coordinate and graph
changes with the same point conditions. Denote all raw
parameters by $X$, the scaled initial data by $G(X,b)$
and the centred finite outputs by
$M(X,b)=(\eta,\mathcal R)$, with the readings of
Theorem~\ref{t:arrivals}. These maps are smooth tame
by the supported inverse construction and wave energies
on the regular slab. For the constant mean curvature
graph the normal linearization at the reference is
$-\Delta+|K|^2$ up to sign and an invertible normal factor. After the low
order implicit solution, differentiating the elliptic
equation and interpolating products gives the higher
bounds with fixed loss.

\subsection*{Prescribing a tangent field on the balls}
Write $\Gamma=G|_{K_r}$ using Proposition~\ref{p:punctured}.
For sufficiently small dyadic $r$ we claim that
$(D_X\Gamma,\mathcal T)$ has a smooth tame right inverse
near the reference, with $\mathcal T$ from
Section~\ref{s:punctured}. At the reference $D_X\Gamma$
alone maps onto $\ker L_{G_*}$ on $K_r$ with right
inverse $S_r$ satisfying
\begin{equation}\label{e:regioninverse}
             \|S_r w\|_{s_0}\le C r^{-D}\|w\|_{X_{s_0}(K_r)} .
\end{equation}
Here $s_0$ may be any sufficiently high fixed order,
with the late pair in $X_{s_0}$, free time components
in $H^{s_0+2}$ and any fixed extra orders for initial
graph and coordinate parameters.

Take $L_G w=0$ on the balls. Undo the scaling of
$E_{r,G}w$ on the actual emission surface, supply zero
free time components and choose the remaining normal
derivatives to give $Z=\delta C=0$ there, for the wave
gauge vector $C$ of Section~\ref{s:beams}. Evolve this
metric variation $h$ by the linearized reduced equation
to the late surface. Returning all its wave data would
recover the extension. Even at fixed mean curvature the
returning graph would have zero variation since the
trace slot in Proposition~\ref{p:punctured} vanishes.

The key estimate away from the vacuum locus is that
$Z$ has the same wave regularity $D_{s+2}$ as $h$ for
input in $X_s$. Indeed the Bianchi identity gives
\[
  \Box_{\hat\g} C^\mu+\widehat{\Ric}^\mu{}_\nu C^\nu=0 .
\]
Outside the scalar principal part the second derivatives
of the metric cancel in coordinates. In fact
\[
 \begin{aligned}
 \hat\g^{ab}\partial_a\hat\Gamma^\mu_{b\nu}
     +\widehat{\Ric}^\mu{}_\nu
  &=\hat\g^{ab}\partial_\nu\hat\Gamma^\mu_{ab}
      +O(\hat\Gamma^2)\\
  &=\partial_\nu C^\mu+\text{terms of order at most one}
 \end{aligned}
\]
by contraction of the curvature and the definition of
$C$. Thus in the wave equation for $Z$ the source
involves only $h,\partial h$. To read the normal
derivative of $Z$ use
\[
  2\operatorname{Ein}(\hat\g)
   =\mathcal L_C\hat\g-(\operatorname{div}_{\hat\g}C)\hat\g .
\]
The linearized normal and mixed components determine
this derivative algebraically, since tangential
derivatives of $Z$ vanish initially. They are given by
the smooth residual of Proposition~\ref{p:punctured}
and terms of order at most one in $h$. Both the initial
velocity and the source are therefore in $H^{s+1}$,
giving the assertion by wave energy. The same identity
on the late surface gives $\delta\Phi\in H^{s+1}$, and
resetting $Z$ to zero there changes the remaining
normal metric derivatives by terms in $H^{s+2}$.
At the reference $C=0$ and the residual vanishes, so
$Z$ and $\delta\Phi$ vanish identically.

Cut off the late data and free components to keep the
footprints of all rays from $U$ and have support in the
interior of $A$. Insert these raw parameters with
$\dot\eta=0$ in \eqref{e:regionprojection}, calling the
input map $\mathcal B$. The removed part gains any fixed number of
orders by Lemma~\ref{l:waveseparation} on the local term
and \eqref{e:punctured} on the other. The correction
in \eqref{e:regionprojection} thus gains at least one
order by the bound on $\delta\Phi$. Returning by
ordinary wave energy and the elliptic graph estimate,
the error $e(w)=D_XG\,\mathcal B w-E_{r,G}w$ gains
one order at fixed $r$, with tame bounds. Indeed the
conversion to wave data uses the one order difference
of the slots, and the graph equation gains two orders
on the mean curvature variation. At the reference the
error is tangent and satisfies
\[
           \|e_*(w)\|_{X_l}\le C_l r^{-D}\|w\|_{X_{s_0}(K_r)}
\]
with $D$ independent of $l$.

Put $H_G=(L_G\mathcal T)^{-1}L_G$, $P_G=I-\mathcal T H_G$,
counting their polynomial scaling cost at low order
in $D$. Take $l_0>D+s_0+5$. By \eqref{e:frozenrank}
fix a smooth right inverse $T$ to the allowed jets of
order $l_0$ of $D_XG$ at the reference. The beams can
be supported in the present $A$, their linear residuals
still negligible after \eqref{e:regionprojection}. For
arbitrary input $u$ on the balls use
\[
 \left(\mathcal B P_G u-TJ^{l_0} e_*(P_*u),\ H_G u\right)
\]
as approximate inverse. The jet correction is fixed at
the reference, where it makes the error vanish through
the specified orders at every centre. Taylor's formula
then bounds the error in $X_{s_0}(K_r)$ by
$C r^{l_0-s_0-2-D}\|u\|_{X_{s_0}(K_r)}$. For such a
fixed small $r$ the error operator still has norm below
$1/2$ nearby. Indeed it gains one order uniformly with
fixed coefficient bounds, and its first parameter
derivative is bounded with a fixed loss by ordinary
differentiated energies. Interpolate between these
orders for the difference, taking $s_0$ sufficiently
large. Invert identity plus error at low order and
substitute successively using the gain for higher tame
estimates. Differentiating the inverse equation gives
smooth tame dependence. At the reference all variations
$D_XG$ satisfy the linearized constraints since $D_X\eta=0$.
Thus the second component of the resulting inverse
vanishes on tangent inputs, giving \eqref{e:regioninverse}.

\subsection*{Keeping a regular zero}
Take derivatives now at the reference in $X$. In the
finite target space $F$ of $M$, the descending subspaces
$DM(\ker DP_l)$ for jets $P_l$ of $G$ stabilize at some
$\ell$, with value $U_*$. Use linear coordinate selections
$P_l=J_l G$ on the allowed jets, keeping the choices on
each lower layer as in Section~\ref{s:frozenjets}. Let
$T_\ell$ be a right inverse of $DP_\ell$. In $F/U_*$ consider
\begin{equation}\label{e:regionQ}
           Q(v)=[M_2(v)-DM\,T_\ell(P_\ell)_2(v)]
\end{equation}
using quadratic Taylor coefficients. For $l\ge\ell$ the
same class results with the higher jet inverse on
$\ker DP_l$ by truncation.

On $\ker(DM,DP_l)$ this quadratic map has a regular zero
on a finite dimensional space of smooth directions.
Indeed lift each nonzero dual of $F/U_*$ to a joint
annihilator using the jet coefficient of \eqref{e:regionQ}.
Before constraint elimination include the constraint
dual given by composing the negative linear functional
on raw parameters with $R$. Differentiating the constraint
twice gives precisely the quadratic pairing in
\eqref{e:regionQ}. Nonzero arrival or clock coefficients
give both signs by Section~\ref{s:frozenjets}.
For a pure $\eta$ coefficient, $D\eta=0$ since the columns
of $\iota$ represent the quotient. Thus the jet coefficient
vanishes. The constraint dual annihilates $L_A$ and
pairs nontrivially with $\iota$. By the first order
adjoint system and connectedness it is nonzero on a
root cube. The curvature gradient in Section~\ref{s:discs}
makes the spatial component longer than the normal one
on an open set there, giving both signs again. Use the
separated rays, linear corrections and positive weights
of \eqref{e:cone}, at sufficiently large fixed frequency.
If the quotient vanishes use the zero direction.

Fix $s_0$ controlling $DM,DP_\ell$ and \eqref{e:regionQ},
then choose $l$ large relative to $D+s_0$ in
\eqref{e:regioninverse}. Take the regular zero directions
and preimages of a basis of $U_*$ in $\ker DP_l$.
For each of these smooth $v$ the approximation
\[
         v_r=v-S_r D\Gamma\,v\in\mathcal V_r=\ker D\Gamma
\]
has error $O_v(r^{l-s_0-2-D})$ at order $s_0$ by Taylor's
formula. Hence $DM(\mathcal V_r)=U_*$ by approximation
of the basis and the opposite inclusion from the jets.
Subtract the small reading errors of the other directions
using these same basis directions. On the resulting
subspace of $\mathcal V_r\cap\ker DM$ the coefficients
of $Q$ converge, so the regular zero persists. Fix such
an $r$ and write the finite combination as $v(z)$ with
regular zero at $z_*$.

\subsection*{Solving the two prescriptions}
Set $b=\alpha^2 b'$, $X=\alpha v(z)+\alpha^2 y$. For
unknowns $(y,h,z)$ take the output
\begin{equation}\label{e:regionsolve}
 \left(\alpha^{-2}(\Gamma(X,b)-\Gamma_*)+\mathcal T h,\
                        \alpha^{-2} M(X,b)\right).
\end{equation}
This extends smoothly and tamely through $\alpha=0$ by
Taylor's integral formula, since $v(z)\in\ker(D\Gamma,DM)$.
At $\alpha=0,b'=0$ the output is
\[
       (D\Gamma\,y+\mathcal T h+\Gamma_2(v(z)),\
                                  DM\,y+M_2(v(z))).
\]
Here the failure of $\Gamma_2(v)$ to be tangent is
linear in $\eta_2(v)$. Indeed on the late surface the
constraint error is $\iota\eta$, the gauge vector is
zero and its normal derivative is algebraic in this
error. Since $D\eta=0$, the quadratic gauge coefficient
propagates by the reference homogeneous wave equation
from data linear in $\eta_2(v)$. Reading the Einstein
tensor at emission and using $D\Gamma\,v=0$ gives
\[
               L_{G_*}\Gamma_2(v)=\Pi\eta_2(v)
\]
for a fixed linear map $\Pi$, with zero trace slot.
Set $h=-B\eta_2(v)$ where
$B=(L_{G_*}\mathcal T)^{-1}\Pi$, and solve the first
equation for zero by $S_r$. The remaining class is
\[
 Q(v)+[DM\,T_\ell J_\ell\mathcal T B\eta_2(v)] .
\]
This is an invertible triangular change of $Q(v)$
since its $\eta$ component is $\eta_2(v)$ and $D\eta=0$.
At $z_*$ correct $y$ by the basis directions in
$\mathcal V_r$ to get zero.

Near this point the first slot has derivative in $(y,h)$
equal to $(D_X\Gamma,\mathcal T)$ with the right inverse
just constructed. After eliminating it the basis directions
give $U_*$ at the point and $z$ supplies the quotient by
regularity of the zero. Correct these finitely many
directions by the first inverse nearby and invert a fixed
minor. This is a smooth tame right inverse family for
the full differential. Include $(\alpha,b')$ as identity
outputs and apply the surjective Nash--Moser theorem
\cite{Hamilton,HT}. One can restrict the unknowns in
any prescribed finite list of norms. The targets of size
$c\alpha^2$ in sufficiently high fixed orders are attained
with $\eta=0$. For constrained targets, $\Gamma+\alpha^2
\mathcal T h$ and $\Gamma$ both satisfy the initial
constraints, so the averaged isomorphism of
Section~\ref{s:punctured} forces $h=0$. The initial cost
is $O(|\alpha|)$. Choosing the original target on the balls
and the arrivals of Theorem~\ref{t:finite} proves the result.
\end{proof}
\section{Emission windows near any regular oscillatory end}\label{s:latewindows}

To keep a region at emission we used separation from the
entire light cone of the end. We now show how often this
condition holds, allowing caustics.

\begin{theorem}\label{t:lighttrace}
The light rays ending in a fixed finite set of regular
oscillatory ends meet any smooth spacelike Cauchy surface
in a compact countably $2$-rectifiable set of finite
area. Even with the directions recorded the set can be
covered by $O(\epsilon^{-2})$ balls of radius $\epsilon$.
On every smooth timelike curve the times of incidence
form a relatively closed set of Hausdorff dimension zero.
More precisely, on each compact arc the times within
distance $\epsilon$ of the rays are covered by
$O_\eta(\epsilon^{-\eta})$ intervals of proper time
length $\epsilon$, for every $\eta>0$. Use any auxiliary
smooth Riemannian metric for the distance in spacetime.
More generally, let a smooth compact spacelike curve or
surface move smoothly with timelike velocity on a compact
time interval. The same bound holds for times of approach
within $\epsilon$ if the ray direction is also within
$\epsilon$ of the normal directions at the point of
approach.

The same covering estimate holds for the remaining proper
times of all particles leaving a fixed event and ending in
the given finite set. It holds even when the emission
point varies on a compact smooth submanifold of a spacelike
Cauchy surface, provided emission is orthogonal to the
submanifold.

In particular along \emph{each} particle with such an end,
at almost every emission time Theorem~\ref{t:frozenregions}
applies on a fixed neighbourhood of the event in a Cauchy
surface through it. The surface can be chosen to make the
particle initially normal.
\end{theorem}

The geometry behind this assertion also controls particles
with a specified end. We include the affine scale of a
light ray when differentiating phase maps.

\begin{theorem}\label{t:terminalfibres}
On a smooth spacelike Cauchy surface record the data of
all geodesics with one specified regular oscillatory end,
parametrized by the terminal momentum $q$. For particles
use $q\in\mathbb R^3$. For light take directions at the
end and on the surface. Write $k=3,2$ respectively.
On compact parameter boxes the image is countably
$k$-rectifiable and can be covered by $O(\epsilon^{-k})$
balls of radius $\epsilon$. Parameter volume pushes to a
measure equivalent to $\mathcal H^k$ on the image.
Outside an exceptional set of Hausdorff dimension at most
$k-1$ both in parameters and in phase, the map has Taylor
expansions of every order and rank $k$. For each $j$ it
agrees on countably many pieces there with local $C^j$
immersions.

In any smooth foliation by spacelike Cauchy surfaces
the position map alone has rank $k$ almost everywhere,
with the same equivalence of measures, on all but
countably many leaves.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{t:terminalfibres}]
One end $o$ suffices. We shall estimate momentum variations
of the inverse in Theorem~\ref{t:fullterminal}. Their
largest values can occur on very thin sets.

\subsection*{An earlier optical frame}
Write $D_s(x)=D(s,x)$, $N_s(x)=N(s,x)$ and put
\[
       P(r,s,x)=D_r(x)D_s(x)^{-1},\qquad b(r,s,x)=N_r(x)/N_s(x).
\]
For $r\ge s$ in the tube, on verticals through the arcs
in Section~\ref{s:fullterminal},
\begin{equation}\label{e:verticalframe}
   |P|+b\lesssim \exp\left(-\int_s^r z\right),\qquad
             |D_{s,i}(P,b)|=\cE(r).
\end{equation}
The first bound follows from \eqref{e:est} and $h\ge z$
at the centre. For the second differentiate the equations
with generators $-G,-h$, starting with zero variation.
The sources are $\cE(r)$ by \eqref{e:terminalXiF} on
a wholly frozen vertical. For $P$ take light with arbitrary
$D_s p$ of unit length and for $b$ use the particle with
$p=0$. The propagator obeys the first bound. Split the
source integral at $r^a$ in \eqref{e:terminaldiss}.

On an arc $\dot x=D_r^t v$ transport a direction by
\eqref{e:terminalXi} with $v$ held fixed. Write
\[
   \Xi(r)=D_s(x(r))^t Z(r,s)l,\qquad Z(s,s)=I,\qquad
   \zeta=Zl,\quad w=P^t v.
\]
Then by the bracket in \eqref{e:frame}
\[
  \dot\zeta=((\zeta_i D_{s,i})P)^t v+
                  \widehat c(s,x(r))[\zeta,w] .
\]
Here the bracket acts on the two vectors in their
displayed order. By \eqref{e:model} in axes chosen at $s$
the second term is a multiple of
$(\zeta_2 w_3-\zeta_3w_2)e_1$ with bounded coefficient,
up to $\cE(s)|w||\zeta|$. The corresponding matrices
have pairwise zero products. Since $\int_s^\infty |P|\dd r
\le Cs^C$ by \eqref{e:terminaldiss}, their propagator and
inverse cost only $Cs^C$. All other coefficients have
integral $\cE(s)$ by \eqref{e:verticalframe}. Thus
\[
                  |Z(r,s)^{\pm1}|\le Cs^C
\]
also at $r=\infty$, where the limit exists. If $B(s,o)=\cE(s)$
then $Z=I+\cE(s)$ throughout.

For a ray ending at $(o,p_\infty)$ at time $t$,
finite or infinite, $(p\cdot\Xi)^{\displaystyle\cdot}=0$.
For a particle the derivative is $-(N/L)\partial_\Xi N$.
Since $D_{s,i}N_r=N_s(D_{s,i} b+b A_i(s))$ and
$A_i(s)=\cE(s)$ by \eqref{e:algebra}, integration gives
\begin{equation}\label{e:terminalenergy}
  D_s(x(s))p(s)=Z(t,s)^t D_s(o)p_\infty+\cE(s)N_s(o),
\end{equation}
with zero remainder for light.

\subsection*{Variations of the terminal momentum}
Fix a late base $t_0$. For light one may take terminal
directions on the faces of a cube with one component
of $q$ fixed at $\pm1$. Write
$\ell_s(q)=(|D_s(o)q|^2+\mu_0^2N_s(o)^2)^{1/2}$ and
$d_s=\|D_s(o)\|_{\op}$.
For $\mathscr R_t(q)=\Psi_t^{-1}(o,q)$ we have
\begin{equation}\label{e:angularpull}
   |\dd\mathscr R_t|\le C|\dd q|
        +\int_{t_0}^t \cE(s)
                      \frac{|D_s(o)\dd q|}{\ell_s(q)}\,\dd s .
\end{equation}
Indeed by symplecticity we must bound $\dd q\cdot\delta x(t)$
for unit variations on the base. In the variation equations
preceding \eqref{e:terminalpull} the initial position
term stays bounded. Each source at $s$ reaches $t$ as
$D_s(o)^t Z(t,s) J(s)\delta y(s)/L(s)$. Use
$|\delta y(s)|=\cE(s)$ there and
\[
        s^{-C}\ell_s(q)\le L(s)\le s^C\ell_s(q)
\]
from \eqref{e:terminalenergy} and \eqref{e:est}.

Set $\phi_{si}(q)=\operatorname{arsinh}(e^{3T(s)}D_{s,i}(o)q)$.
By $\ell_s(q)\gtrsim e^{-2T(s)}$ the fraction in
\eqref{e:angularpull} is bounded by $C\sum_i|\dd\phi_{si}|$.
These functions are monotone on line segments. Thus the
length of the image of $[q,q']$ is bounded uniformly by
a constant times the distance
\[
 d(q,q')=|q-q'|_1+\int_{t_0}^\infty
        e^{-s^\xi}\sum_i|\phi_{si}(q)-\phi_{si}(q')|\,\dd s
\]
for small $\xi>0$.

\subsection*{Regular directions}
We obtain smooth extensions in the momentum variables
alone even at labels excluded in \eqref{e:relative-speed}.
Fix an order $j\ge1$. Work on compact pieces with a common
threshold for
\begin{equation}\label{e:goodq}
                  \ell_s(q)\ge d_s^{1+\delta}
                                    \quad\text{eventually},
\end{equation}
taking $\delta$ sufficiently small below. All trajectories
with endpoint $(o,q)$ at a later finite time or at
infinity satisfy, for some $0<c<1/4$,
\begin{equation}\label{e:fibretravel}
         |x(s)-o|\le Cs^C d_s,\qquad
                         |p(s)-q|\le d_s^c .
\end{equation}
Indeed in the speed estimate use
$\|D_s(x)\|\le d_s+d_s^{2c}|x-o|$ from \eqref{e:est}
and integrate backwards, using \eqref{e:terminaldiss}
for the integral of $d_s$. The same split, or the power
lower bound on $m$, integrates the force estimate after
decreasing $c$.

Put $a_s=d_s^{1-c}$ and $X=(x-o)/a_s$. On $|X|\le2$
all fixed derivatives in $X$ of $(D_s,N_s)$ cost at
most $C d_s$ by \eqref{e:est}. As in
Theorem~\ref{t:phasejets}, smooth the Hamiltonian norm
inside radius $d_s^{1+2\delta}$ in its argument. Use
a spatial cutoff on this ball in $X$, one for $|X|\le1$,
and a fixed momentum cutoff. Denote the resulting
Hamiltonian expressed in $(X,p)$ by $L_*$. Then
\[
        (\dot X,\dot p)=(-a_s' X/a_s,0)
               +a_s^{-1}(\partial_p L_*,-\partial_X L_*) .
\]
The first term contracts backwards. The second costs
$O(d_s^{c-2(j+1)\delta})$ through order $j+1$.
Take $100(j+2)\delta<c$. Thus all backward flow maps
have bounded derivatives through order $j+1$ from any
later time to a fixed late base, by the variation
equations. From terminal $(0,q)$ they converge in $C^j$
as the final time tends to infinity. Indeed at $s$ the
change from adding any later segment costs $O(d_s^{c/2})$
through order $j$ by integration. The additional derivative
pays for composition back to the base. In particular
at a sufficiently late base the momentum derivative is
close to identity.

The modified equations agree near the prescribed paths
by \eqref{e:fibretravel} and the energy comparison
after \eqref{e:angularpull}. This gives $C^j$ immersions
on the pieces with convergence of the original jets.
The extensions also give the Taylor expansions of the
actual inverse, even for increments leaving the piece.
Indeed for $h=|q'-q|$ take $m(s)=(8(j+2)/c)\log(1/h)$.
Through that time we still have $\ell_r(q')\ge
d_r^{1+\delta}/2$. Compare the original and modified
tails at $s$ using \eqref{e:fibretravel} and the preceding
$C^j$ estimate. Their displacement there in $(X,p)$ is
$O(d_s^{c/2})=o(h^j)$, and the earlier equations agree
along the original path. Finally propagate on a fixed
slab to the required section. For light the radial
variation maps to the radial variation by homogeneity
of the true flow, so the rank after projection is two.

\subsection*{Exceptional directions}
On a parameter box or any affine section of dimension
$l$ the distance $d$ admits a covering by $O(\epsilon^{-l})$
balls of radius $\epsilon$, uniformly in the section.
Indeed $d$ is the mass of the hyperplanes separating
the points for a finite measure on hyperplanes. For each
$\phi_{si}$ take its level sets with Lebesgue measure
in the level, omitting constant functions. The range
is $O(1+T(s))$. Use also the coordinate functions.
Normalize this measure to probability, rescaling $d$.

We use \href{https://doi.org/10.1016/0097-3165(95)90052-7}%
{Haussler's packing argument}.
Take $M$ points at pairwise distance at least $\epsilon$
and cut by $n=\lceil 4l/\epsilon\rceil$ independent
samples. Join occupied cells differing in one sign,
weighting the edge by the lesser population.
On any $V$ cells there are at most $lV$ edges. Indeed
delete the last sign and take the union and intersection
of the two resulting lists. Edges not changing the
last sign are bounded by the sum for these lists, and
the others by the size of the intersection. The common
patterns occur on the last hyperplane by convexity, so
induction on the cuts applies to the intersection with
$l-1$ in place of $l$. Summing over population levels
gives total weight at most $lM$.

Omit one hyperplane. When it is restored a cell with $m$
points splits into counts $i,m-i$. The expected weight
from this cell is at least
$\mathbb E[i(m-i)/m]\ge (m-1)\epsilon/2$ by counting
separated pairs. Summing over omissions gives
$lM\ge n\epsilon(M-\mathbb E V_{n-1})/2$ where $V_{n-1}$
counts occupied cells. Since $n$ cuts form $O(n^l)$
cells by the same induction, this proves the bound.

Failure of \eqref{e:goodq} at $s$ puts $q$ in a slab
of thickness $C e^{-\delta m(s)}$ normal to a largest
right singular direction at $\lfloor s\rfloor$, by
bounded logarithmic rates. On a cube face any such slab
meeting the face has a normal with tangential component
bounded below. Even in $d$ the slab is within $e^{-s^\gamma}$
of its central hyperplane in a slightly larger box for
some $\gamma>0$. Indeed split the distance integral at
$s^\rho$ with $0<\rho<1/b$ in \eqref{e:est}. Earlier
gradients cost $e^{O(s^\rho)}$ and the tail is $\cE(s)$.
The section bound for $l=k-1$ thus gives Hausdorff
dimension at most $k-1$ in $d$ for the limsup, by summing
over integer times. This bounds the dimensions both in
parameters and in phase by \eqref{e:angularpull}. The
regular pieces and rank $k$ now give rectifiability and
equivalence of measures by the area formula. Compactness
follows from Theorem~\ref{t:fullterminal}.

\subsection*{Projecting to a Cauchy surface}
At a regular parameter the tangent vectors satisfy
$\delta p\cdot\delta' x=\delta' p\cdot\delta x$ by
symplecticity at finite times and derivative convergence.
Any loss of position rank is isolated along a smooth
foliation. Indeed on the kernel, $\delta p$ annihilates
the position image, and
\[
                \delta\dot x=\mathcal H_{pp}\delta p
\]
for the geodesic Hamiltonian in the chosen time.
The momentum Hessian is positive definite, for light
modulo the radial direction by the square root formula.
For light the kernel here uses only angular variations,
independent modulo radial ones by the rank assertion.
Thus the first derivatives of the kernel columns are
independent modulo the position image, proving isolation.

On a compact time interval the number of such times is
therefore finite at each regular parameter. It is
measurable there since the rank test is closed on compact
regular pieces, and one can count times first with any
fixed positive separation. On the set with at most $l$
such times, summing the measures of parameters losing
rank on any finite list of leaves costs at most $l$
times the parameter volume. Thus only countably many
leaves can have a positive measure of rank loss. The
area formula proves the remaining assertion of
Theorem~\ref{t:terminalfibres}.

\end{proof}

\subsection{Variations of an arrival and of a clock}

For a clock introduce one extra spatial coordinate $z$
with metric $\g+\dd z^2$. The light Hamiltonian is
$L=|\widehat D(p,\mu)|$ for $\widehat D=\diag(D,N)$ and
momentum $\mu\ge0$ conjugate to $z$. For $\mu>0$ the
projection is a particle with unit mass covector $p/\mu$,
and $\dot z=\mu N^2/L$ measures its proper time.
Normalize the terminal momentum $Q=(q,\mu)$ on faces of
the unit cube and take terminal position $(o,0)$.
Denote the finite inverse by $\widehat{\mathscr R}_t$.

Estimate \eqref{e:inverse-terminal} holds uniformly on
these faces, including for $z$. Indeed the argument for
\eqref{e:terminalpull} already uses the four components
of $\widehat D(p,\mu)$, with
\eqref{e:terminalXiF} homogeneous in the momentum and
the fourth position absent from the coefficients. One
may vary $\mu$ in the initial variation of $y$. The bounds
on $|p|+\mu$ above and below are uniform by \eqref{e:pbound}.
The symplectic length argument therefore applies to all
four positions. With terminal $z=0$, its negative at
emission tends to the remaining proper time by convergence
on finite intervals and the integrable lapse bound.

\begin{proposition}\label{p:skyorder}
Let $\tau$ be a unit tangent vector of a face and $Q$
a point of that face. For every fixed $j\ge1$,
\begin{equation}\label{e:skyorder}
  |\partial_\tau^j\widehat{\mathscr R}_t(Q)|
    \le C_j t^{C_j}
     \left(1+\sup_{t_0\le r\le t}
         \frac{|\widehat D_r(o)\tau|}{|\widehat D_r(o)Q|}\right)^j .
\end{equation}
Thus small energy costs little in directions where the
energy of the variation is comparably small.
\end{proposition}

\begin{proof}
We first verify the optical derivatives needed to vary
$Z$. With $D_s P$ denoting the row derivatives and
$\cD_r$ denoting words in $D_r$, for $i\ge1$,
\begin{equation}\label{e:skyjet}
          |\cD_r^i(P,D_s P)(r,s,x)|\le C_i r^{C_i}.
\end{equation}
Ordinary derivatives of $P$ cost $e^{o(T(r))}$ by
differentiating $P'=-GP$ and using contraction. Thus
\eqref{e:est} suffices if $M=m(r)\gtrsim V=T(r)$.
Pass to $M=o(V)$.

\subsection*{An earlier vertical frame}
For $T(s)\le V/4$ we in fact have
$|\partial^j P(r,s)|\le e^{o(M)}$ for any prescribed
fixed orders. To see this, start at $T(w)=K M$ with
$K$ sufficiently large. On $[w,r]$ use the line and
rate $e,g$ of \eqref{e:oldrow}. As in
\eqref{e:terminalstable} we have
\[
   |\partial^j(e,g)|\le e^{o(M)},\qquad
           e',\,Ge-ge=O(e^{-cT})
\]
including the prescribed derivatives in the errors.
Indeed $m\le M$ there. Increasing $K$ allows any fixed
orders by interpolation in Lemma~\ref{l:shear}. The
rate is constant up to $\cE$ with integral $O(M)$,
so it is $o(h)$ up to depth $V/2$ by near monotonicity
of $\bar h$. Use the gap at $w$ for the initial derivatives
of $e$, integrate $e'$ and then use the area equation
for $g'$ after \eqref{e:terminalstable}. Each derivative
of its divergence terms contains a row or a derivative
of $D$.

Now $e^t P$ has derivative in time $-g e^t P+O(e^{-cT})$
on $[\max(s,w),r]$, with the same accuracy in ordinary
derivatives. Its initial spatial derivatives cost
$e^{o(M)}$ and the elapsed time is polynomial in $M$,
so integration gives the same bound at $r$. The
transverse component of $P$ is $O(e^{-cV})$ by damping
between depths $V/4,V/2$ and contraction thereafter.
This holds through the required spatial orders by
interpolation. This proves the asserted ordinary bounds
and hence \eqref{e:skyjet}.

\subsection*{Comparable depths}
Suppose $T(s)>V/4$. In what follows errors
$O(e^{-cV})$ through fixed orders can be dropped since
ordinary costs are $e^{o(V)}$. Put $Y=X(s)$ in
\eqref{e:oldrow}, so at intermediate times $u$
\[
 D_u=e(s)\chi(u)Y,\qquad
 \chi(u)=\exp\left(-\int_s^u g\right)\asymp e^{-q_0(u-s)}
\]
with $q_0$ the constant rate up to $\cE$. Here $\chi$
is the ratio $a$ of \eqref{e:restY}. While
$q_0\le\bar h/8$ we have $G\ge(q_0-\cE)I$ and
for fixed $l\ge1$,
\[
  \chi^l |Y^l G|=\cE(r),\qquad
       \chi^l |Y^l P(u,s)|\le\cE(r)\chi .
\]
Indeed $(\chi Y)^l G=\cE(r)$ by the frame estimates.
Expand by induction using $Y^j\chi=\cE$ for positive
orders by \eqref{e:restY}. Differentiate $P'=-GP$ and
integrate with propagator of norm $O(\chi(u)/\chi(v))$
from $v$ to $u$ to get the second bound.

Restart at the first $b_0$ with $q_0\ge\bar h/8$, or
at $r$ if none. Write $Y_0=X(b_0)=\chi_0Y$,
$\chi_0=\chi(b_0)$. In positive powers of $Y_0$ the
coefficients $e(s),\log\chi_0$ cost $\cE$ and
$P(b_0,s)$ costs $\cE\chi_0$. Put $D_*=T(r)-T(b_0)$.
By \eqref{e:restY} starting at $b_0$, positive words
in $Y_0$ on $G$ cost at most $\cE(r)e^{\eta D_*}$
for arbitrarily small $\eta$. So do those on $P(r,b_0)$
by integrating its differentiated equation, starting
with smaller $\eta$. In \eqref{e:skyjet} the factor
$\chi_0^{-1}$ from $D_s$ is paid by $P(b_0,s)$ in
$P(r,s)=P(r,b_0)P(b_0,s)$. The outer directions
use $X(r)=(\chi(r)/\chi_0)Y_0$ with the ratio
$O(e^{-D_*/10})$ and bounded derivatives in $Y_0$.
Taking $\eta$ small proves the estimate.

For the fourth direction $\widehat P=\diag(P,b)$.
The additional scalar obeys $b'=-hb$ and is exponentially
small through fixed orders for $T(s)\le V/4$. At comparable
depths the same word estimates apply since $h=\tr G/2$
and $h\ge q_0-\cE$ on the first interval. The additional
brackets are $[\widehat D_i,\widehat D_4]=A_i\widehat D_4$
for $i\le3$. Thus \eqref{e:verticalframe}, the bounds
on $Z^{\pm1}$ and \eqref{e:skyjet} all hold for the
extended frame.

\subsection*{Varying the velocity}
Suppress hats and use all four components of
$x,p,v,q$, with $q=Q$ and the corresponding generator
$G=\diag(G(k),h)$. First prescribe the velocity
components $v$ and propagate with the linear Hamiltonian
$v\cdot Dp$. The momentum in the frame at $s$ is
\[
         f(s)=D_s(x(s))p(s)=Z(t,s)^tD_s(o)q .
\]
Through every fixed order the derivatives of $Z$ in
bounded velocity variations cost only powers of $t$.
Indeed for the variation $h$ of $v$ put
$X=D_r(x(r))^{-t}\delta x$. Then
\[
       \dot X=GX+\widehat c[X,v]+h,\qquad X(t)=0 .
\]
Its backwards propagator from $r$ to $s$ is
$Z(r,s)^{-1}P(r,s,x(r))^t$. Differentiating gives
polynomial bounds through all fixed orders for $X$
by \eqref{e:est}, since a derivative on a coefficient
uses an optical direction. The coefficients in the
equation for $Z$ therefore have the same bounds by
\eqref{e:skyjet}. For $\widehat c(s,x(r))$ use
$D_r=P D_s$ and \eqref{e:est}. The propagator for $Z$
is polynomially bounded as well. These calculations
only require variations at the true ray on a finite
interval.

The light equation is $v=F(v,q)=f/|f|$. In the
supremum norm along the ray we claim
\[
             \|h\|\le Ct^C\|h-F_v h\|.
\]
Put $g=h-F_v h$. The variation with fixed terminal
phase and velocity change $h$ solves the linearized
geodesic equations with added Hamiltonian forcing
$g\cdot Dp$. Pairing symplectically with a homogeneous
variation from time $s$ therefore gives at $s$, up to
sign, $\int_s^t g\cdot\widetilde{\delta}f\,\dd r$.
For the tests
\[
   (\widetilde X,\widetilde{\delta} f)(s)=(0,l)
                 \quad\text{or}\quad(l,0),\qquad |l|\le1,
\]
one has $|\widetilde{\delta} f(r)|\le Ct^C$ or
$Ct^C |f(s)|$, respectively. Indeed in the argument for
\eqref{e:terminalpull} the source now costs
\[
       \cE(r)\left(|f(s)|\,|\widetilde X(s)|
                   +\int_s^r|\widetilde{\delta} f|\right)
\]
by \eqref{e:terminalXiF}. Use \eqref{e:terminalvar}
and Gronwall there. The first tests thus bound $|X(s)|$
by $Ct^C\|g\|$. In the second tests the pairing differs
from $\delta f(s)\cdot l$ up to sign by a bracket term
of size $O(|f(s)|\,|X(s)|)$, by \eqref{e:frame}.
This gives $|\delta f(s)|\le Ct^C |f(s)|\,\|g\|$,
which proves the claim.

Write $H$ for the parentheses on the right of
\eqref{e:skyorder}. Mixed derivatives of $F$ with $b$
derivatives in direction $\tau$ cost at most $Ct^C H^b$,
by the formula for $f$ and the bounds on $Z^{\pm1}$.
Differentiate $v=F(v,q)$ successively, using the claim
on the highest variation at each order. This gives
$\|\partial_\tau^j v\|\le C_j t^{C_j}H^j$ and thus
\eqref{e:skyorder} by the fixed base formulas for $x,f$.
\end{proof}

\subsection{Times of orthogonal incidence}

\begin{proof}[Proof of Theorem~\ref{t:lighttrace}]
The first assertion follows by projection from
Theorem~\ref{t:terminalfibres}. For light use local
spacelike sections at time $r$ containing the moving
set $Y(r,u)$, with $u$ absent for a curve of events.
Such sections exist locally by completing its spacelike
tangents to a spacelike three-plane transverse to the
motion. Write $x_r,p_r$ for the position and momentum
on them. For particles write $Y(u)$ on the given
Cauchy surface and denote the data by $x,p$ and the
remaining proper time by $\tau=-z$.

Use the finite inverses with integer $t$ comparable
to a sufficiently large power of $\log(1/\epsilon)$.
On compact charts the error in these data is
$o(\epsilon^8)$ by \eqref{e:inverse-terminal} and
smooth propagation on fixed slabs. Work near the
incidences by compactness, recording momenta with the
normalization of Proposition~\ref{p:skyorder}. For
light they have lengths bounded above and below.
Proximity in spacetime gives $O(\epsilon)$ proximity
on the same section by the local speed bound. Thus
we need cover the $r$ or $\tau$ values satisfying
respectively
\begin{equation}\label{e:timecontact}
 \begin{aligned}
   |x_r-Y|+|p_r\cdot\partial_uY|&\le C\epsilon
                                        &&(\mu=0),\\
   |x-Y|+|p\cdot\partial_uY|&\le\epsilon^7
                                        &&(\mu>0)
 \end{aligned}
\end{equation}
for the finite rays. When $0<\mu<\epsilon^2$, $\tau$
is already $O(\epsilon)$. Indeed $\dot z\le C t^C\mu$
through time $t$, by $L(s)\ge c s^{-C}e^{-2T(s)}$
from the formula for $f(s)$ and \eqref{e:est}. We
can therefore impose $\mu\ge\epsilon^2$ in the second
line.

On each momentum face, restricted to $\mu=0$ for
light, cut by the dyadic levels of either sign of the
components of $\widehat D_l(o)Q$, for
integer $l$ from the late base to $t$. Stop below
$e^{-C t}$, smaller than the least possible norm
by \eqref{e:est} and \eqref{e:frame}. Triangulate
the cells of this arrangement of polynomially many
hyperplanes. On each simplex every edge vector $e$
satisfies
\[
       |\widehat D_s(o)e|\le C|\widehat D_s(o)Q|
\]
throughout, first at integers by the cuts and then
by the bounded logarithmic rates. Hence after affine
pullback to unit simplices all derivatives of fixed
orders cost only powers of $t$ by \eqref{e:skyorder}
and polarization. This includes mixed derivatives
after propagation on the fixed slabs.

Subdivide these simplices and the remaining variables
$r,u$ to mesh $h=\epsilon^{7/j} t^{-B_j}$ for fixed
$j\ge2$ and large $B_j$. Taylor polynomials of degree
$j-1$ for the entries inside the norms in
\eqref{e:timecontact} and for $\tau$ then have errors
at most $\epsilon^7$. Impose the polynomial constraints
with right sides $2C\epsilon,\epsilon^6$ respectively.
On each small box the range of $r$, or of the
polynomial for $\tau$, can be traversed on $O_j(1)$
paths of length $O_j(h)$ in the constrained set,
including single points. Indeed select one preimage
for each value by semialgebraic choice. Taking all
coefficients and box endpoints as parameters, cell
decomposition and monotonicity give uniformly many
pieces of continuity and coordinate monotonicity
\cite[Chapters~2 and~3]{Coste}. This gives the
length bound.

By homogeneity of the Hamiltonian and the common
finite endpoint, $p\cdot\dd_Q x+\mu\,\dd_Q z=0$
on a fixed section. Along the selected paths for
light this gives
\[
 \dd r=
 \frac{p_r\cdot\dd(x_r-Y)+(p_r\cdot\partial_uY)\,\dd u}
      {p_r\cdot(\dot x_r-\partial_rY)} .
\]
The denominator stays bounded away from zero by
timelikeness. The coefficients of $\dd(x_r-Y)$
are bounded and their variation costs $Ct^C h$.
Integration by parts therefore bounds the range of
$r$ on the path by $C_j\epsilon$. For particles use
\[
 \dd\tau=\frac p\mu\cdot\dd(x-Y)
                     +\frac{p\cdot\partial_uY}\mu\,\dd u .
\]
The corresponding bound is
$C_j\epsilon^6(\epsilon^{-2}+t^C h\epsilon^{-4})
\lesssim\epsilon$. Here the small errors in
\eqref{e:timecontact} hold along the paths with a
fixed enlargement of the polynomial thresholds.
The integrals may be taken in arc length.

There are at most $Ct^C h^{-6}$ boxes. Taking $j$
arbitrarily large gives the claimed bounds, also
in proper time on a compact timelike arc. Incidence
is relatively closed by compactness of the terminal
sky and continuity on Cauchy sections.

To prescribe the normal at such an event, take Gaussian
coordinates about a Cauchy surface through it and an
orthonormal spatial chart at the point. The required graph
has slope $b$ with $|b|<1$. Use $(b\cdot x)\chi(|x|)$,
with $\chi$ one near zero and supported in a small ball.
A cutoff in $\log|x|$ makes $|x||\chi'|$ arbitrarily
small. Thus the new graph is spacelike and still Cauchy,
lying between two nearby Cauchy surfaces.
\end{proof}

\subsection{Multiple arrivals}

\begin{theorem}\label{t:arrivalcounts}
Fix one regular oscillatory end. Outside a set of
Hausdorff dimension at most two on any smooth spacelike
Cauchy surface, only finitely many particles from each
event end there. All have full position rank and their
proper times are pairwise distinct. At almost every
point of the light trace in surface area there are at
most two rays, necessarily opposite if there are two.
In any smooth Cauchy foliation there is just one almost
everywhere on the trace on all but countably many leaves.

More generally, in spacetime or on the given Cauchy
surface of dimension $d=4$ or $3$ respectively, use
the covectors of the emitted geodesics, restricted to
the surface in the second case. The following sets of
events have Hausdorff dimension at most $d-l$.
\begin{enumerate}
\item Light arrives at the end with $l$ independent
emission covectors.
\item At least $l+1$ particles reach the end with
the same proper time and affinely independent emission
covectors of unit mass.
\end{enumerate}
On compact sets with a positive lower bound on a rank
minor and bounded momenta, normalizing also the light
covectors, these bounds hold for upper box dimension.
In spacetime any
three distinct light directions are independent and
any three distinct unit mass covectors are affinely
independent.
\end{theorem}

\begin{proof}
Use local coordinates $(r,y)$, suppressing $r$ on
a given surface. Again approximate by finite rays
as in \eqref{e:timecontact}. Work on compact sets
with a selected minor bounded below, formed from the
$l$ light covectors or the $l$ differences from the
first particle covector. For particles $\mu$ stays
away from zero by compactness and the normalization
at the end. By homogeneity, for data on each branch
$i$, the covector form $\lambda_i=p_i\cdot\dd y-
\mathcal H_i\dd r$ satisfies
\[
     \lambda_i=p_i\cdot\dd(y-x_i)
                       +\mu_i\,\dd\tau_i .
\]
Here $\mathcal H_i$ is the Hamiltonian in time $r$
of the lift. Indeed $p_i\cdot\dd x_i-\mu_i\dd\tau_i=
\mathcal H_i\dd r$ by the endpoint condition and
Euler's identity. Divide by $\mu_i$ for particles.

Use the same small boxes and polynomial approximation
as for \eqref{e:timecontact}, imposing $y=x_i$ and
in the particle case $\tau_i=\tau_1$, to error
$C\epsilon$. The selected minor remains invertible
on each relevant box. Subdivide the $d-l$ coordinates
outside its columns into intervals of length $\epsilon$.
In each resulting box use semialgebraic choice as before
for each of the $l$ remaining coordinates in turn.
Along the selected paths their differentials are linear
combinations of the differentials of the subdivided
coordinates, the position errors and the clock differences,
by inverting the minor. The coefficients have bounded
size and variation $O_j(t^{C_j}h)$. Integration by parts
therefore covers each coordinate range by $O_j(1)$
intervals of length $\epsilon$. The number of balls
needed is at most
\[
           C_j t^{C_j}h^{-C}\epsilon^{-(d-l)}
\]
with $C$ independent of $j$. This gives the dimension
bound. The assertions on triples follow from strict
convexity of the unit mass hyperboloid and of a
spacelike section of the future null cone.

On a fixed Cauchy surface, critical values of the
position map outside the exceptions of
Theorem~\ref{t:terminalfibres} have Hausdorff dimension
at most $k-1$. Indeed on a $C^j$ extension near rank
$i<k$ use coordinates $(y,z)\mapsto(y,g(y,z))$ with
$i$ entries in $y$. Where $\partial_z g=0$, points
with some nonzero derivative of $\partial_z g$
through order $j-1$ lie on countably many $C^1$
hypersurfaces, by the first nonzero derivative.
At the other points boxes of widths $\epsilon$ in
$y$, $\epsilon^{1/j}$ in $z$ have image diameter
$O(\epsilon)$ by Taylor's formula, locally. Let $j$
tend to infinity.

Omit also the light trace and the equal clock set for
pairs of particles, whose spatial momenta are necessarily
distinct. All particle preimages are isolated by the
full rank Taylor expansion. They form a compact set since
escape to infinite momentum would give a light ray by
the compactification before Proposition~\ref{p:skyorder}.
This proves finiteness. For light the pair bound gives
the assertion about opposite rays. Outside area zero on
each leaf it suffices to consider regular parameters of
full position rank. Their traces in spacetime lie in
countably many immersed hypersurfaces normal at these
points to the light covectors, by the $C^1$ extensions
and the same endpoint identity. Distinct rays therefore
give transverse intersections, covered by countably many
surfaces of finite area. Only countably many disjoint
leaves can meet these in positive area.
\end{proof}

\subsection{Maximizing the remaining proper time}

For most directions the late cones have a stronger
separation property. In the labels of the regular
tube the set of events at a given late time from
which one can reach $o$ even has a strict supporting
plane at the ray.

\begin{theorem}\label{t:exposedrays}
In the parametrizations of Theorem~\ref{t:terminalfibres},
outside a set of Hausdorff dimension at most $k-1$,
on \emph{every} sufficiently late slice the position
map has rank $k$ and the geodesic is the unique
maximizer of remaining proper time from its event to
$o$ among all causal curves. For light this means
there is only one causal curve. More precisely, write
$x(s),p(s)$ for the geodesic data and $\tau$ for its
remaining proper time. For any other causal arc ending
at $o$, with tildes denoting its data,
\begin{equation}\label{e:supporttau}
        p(s)\cdot(\tilde x(s)-x(s))>
                    \mu_0(\tilde\tau-\tau)
\end{equation}
unless the arcs agree from $s$ onwards.
On compact boxes the parameter volume needing a
threshold later than $s$ is $O(e^{-c m(s)})$.

The particle with $p_\infty=0$ is also the unique
maximizer from each of its sufficiently late events.
\end{theorem}

\begin{proof}
Use \eqref{e:goodq} with a sufficiently small fixed
$\delta$. Its exceptions have the indicated dimension
by the slab argument after \eqref{e:angularpull}.
Summing the slab volumes over integers after $s-1$
gives the stated volume bound by the power lower
bound and monotonicity of $m$. We also omit the
exceptional set of Theorem~\ref{t:terminalfibres}.
All competitors are in the tube for large $s$ by
the travel bound applied backwards from the end.

Use the lift with the extra position $z$, taking
$\dot z$ to be the proper time rate also on the
competitor. Thus the two controls $u,\tilde u$ in
the frame $\widehat D$ have unit length. Put
\[
      B=\int_s^\infty L(r)|\tilde u-u|^2\,\dd r,
              \qquad y=\tilde x-x .
\]
On both curves $|x(r)-o|\le Cr^C d_r$ as in
\eqref{e:fibretravel}, so $\|\widehat D_r\|\le C d_r$
and $|\partial^j\widehat D_r|\le d_r^c$ for $j=1,2$
by \eqref{e:est}. Take $20\delta<c$ so that using
$L(r)\ge d_r^{1+2\delta}$ and integrating backwards
gives
\[
       |y(r)|^2\le C B\int_r^\infty d_a^2/L(a)\,\dd a
                         \le C B d_r^{1-3\delta}.
\]
Here the coefficient $d_r^c$ in the difference equation
is integrable. Hamilton's equations and Taylor's formula
give
\[
 \frac{\dd}{\dd r}\big(p\cdot y+\mu_0(\tilde z-z)\big)
   =-\tfrac12 L|\tilde u-u|^2+
          O\big(d_r^c(|y|^2+|y|\,|\tilde u-u|)\big).
\]
The error integrates to $\cE(s) B$ by Cauchy--Schwarz
since $d_r^{2c}|y|^2/L\le C B d_r^{2c-5\delta}$.
This proves \eqref{e:supporttau} with margin at least
$B/3$.

The same proof applies up to a common finite endpoint
at $t>s+1$. Compare two nearby terminal momenta, applying
the estimate in both directions. At fixed $t$ the
lower energy bound persists for small increments,
allowing a factor two. Divide the sum by the squared
increment and take the derivative. By convergence of
the jets in Theorem~\ref{t:terminalfibres}, passing
to infinity gives
\[
       -\delta p(s)\cdot\delta x(s)
               \ge \tfrac23\int_s^{s+1}L|\delta u|^2\,\dd r .
\]
Thus $\delta x(s)=0$ forces $\delta u(s)=0$, contradicting
the phase rank for a nonzero parameter variation.

For zero terminal momentum apply \eqref{e:propercalibration}
with $E=\{o\}$. This even gives the exact deficit along
the competitor.
\end{proof}

\subsection{Reading the remaining time from any geodesic}

There is a uniform estimate even at exceptional directions.
During a transition the relevant term is the signed area
in the two directions transverse to the active axis.
We give the estimate with a displacement at emission to
also determine the shape of the late cone.

\begin{proposition}\label{p:latewindows}
Let a particle or light ray from an event at time $s$ end
at the regular oscillatory label $o$. Its remaining proper
time is within $N_s(o)\cE(s)$ of the supremum over all
causal arcs with these endpoints. All such geodesics have
initial three-velocities within $\cE(s)$ of one another in
the normal frame. Both conclusions also hold for a common
finite endpoint in the tube at any time $t>s$.

The particle with $p_\infty=0$ has speed $\cE(s)$
relative to the normals. At \emph{every} sufficiently
late event on it, a whole neighbourhood is free of
light rays ending at $o$.
\end{proposition}

\begin{proof}
Use the lift with terminal $z=0$ and allow either sign of
the fourth momentum. A control $u=(v,u_4)$, $|u|\le1$,
gives $\dot x=D^t v$ and $\dot z=Nu_4$. Thus the attainable
values of $-z(s)$ along a spatial path range from minus
to plus its proper time. We also allow just three components
when considering light without a clock. In formulas below
omit the fourth entries in that case.

\subsection*{Displacement in the earlier optical frame}

Use \eqref{e:verticalframe} and write
$w=(P^t v,b u_4)$. Choose axes at $s$ as in \eqref{e:model}
and put $B(s,o)=b_* e_1e_1^t+\cE(s)$, taking $b_*=0$
outside the central parts. Denote components $2,3$ by
$\perp$, the positive quarter turn by $J$, and planar
determinants by $[a,c]=Ja\cdot c$. In the flow coordinates
$\Phi_s$ of \eqref{e:flow} for $D_s$ based at $o$ define
the displacement $Y$ by
\[
        x(s)=\Phi_s(-Y_{1:3}),\qquad z(s)=-N_s(o)Y_4 .
\]
Then for $a(r)=\int_s^r w_\perp\,\dd t$,
\begin{equation}\label{e:opticalarea}
  Y=\int_s^\infty\left(w+\tfrac{b_*}2[a,\dot a]e_1\right)
                         \dd r+\cE(s),\qquad |Y|\le Cs^C .
\end{equation}

Indeed the spatial path has length at most $Cs^C$ in the
frame $D_s$ by \eqref{e:verticalframe} and
\eqref{e:terminaldiss}. On balls of any fixed polynomial
radius the differential of the chart at $\xi$ in frame
components is
\[
       u\longmapsto u-\tfrac{b_*}2[\xi_\perp,u_\perp]e_1
                              +\cE(s)|u| .
\]
Use the variation equation after \eqref{e:flow}. As for
$Z$, the leading matrices have pairwise zero products.
The inverse has the opposite sign. Thus a lift backwards
from zero costs at most the length plus $\cE(s)$ in the
plane and $O(s^C)$ in the first component.
It fits by continuation. The chart is injective on these
balls. Only zero maps to $o$ by the Lipschitz bound
in \eqref{e:est} as in \eqref{e:flow}. From any other
coincidence lift a reversed radial segment back to $o$
from both preimages. The lifts stay in a larger polynomial
ball and agree by uniqueness. Integrating the inverse
differential gives \eqref{e:opticalarea}, since the planar
coordinate is $a(r)-a(\infty)+\cE(s)$ and $N_s(x)/N_s(o)=
1+\cE(s)$.

For the geodesic put
\[
   \eta(r)=\widehat D_s(x(r))(p(r),\mu),\quad
        \eta(s)=\nu,\quad |\nu|=1,\qquad
   f=(P\eta_{1:3},b\eta_4),\quad L=|f|,\quad u=f/L .
\]
The equation for $Z$ and the lapse estimate in
\eqref{e:terminalenergy} give
\[
       \eta_1=\nu_1+\cE(s),\qquad
       \eta_\perp=\nu_\perp+b_*\nu_1 Ja+\cE(s),\qquad
       \eta_4=\nu_4+\cE(s).
\]
In the displacement coordinates the negative of the
initial spatial covector, including the clock, is
\[
        \Lambda=\nu+\tfrac{b_*}2\nu_1 JY_\perp+\cE(s),
\]
inserting the planar term in slots $2,3$.

For another control use tildes, $\Delta Y=\tilde Y-Y$,
$h=\tilde u-u$ and $d=\tilde a-a$. At a given $r$
the pairs $P,b$ on the two paths differ by $\cE(r)$,
by comparison of their vertical equations as in
\eqref{e:verticalframe}. Therefore
\begin{equation}\label{e:raydeficit}
 \begin{aligned}
 \int_s^\infty L\big(1-|\tilde u|^2+|h|^2\big)\dd r
  &=2\int_s^\infty\eta\cdot(w-\tilde w)\dd r+\cE(s)\\
  &=-2\Lambda\cdot\Delta Y+
       b_*\nu_1\int_s^\infty [d,\dot d]\dd r+\cE(s).
 \end{aligned}
\end{equation}
Here integration by parts in \eqref{e:opticalarea} gives
the boundary term $-[a(\infty),d(\infty)]$ in the area
difference.

\subsection*{Controlling the signed area}

We claim that for a fixed $c>0$,
\begin{equation}\label{e:clocksupport}
 \Lambda\cdot\Delta Y+c\int_s^{s+1}|h|^2\dd r+
      \tfrac12\int_s^\infty L(1-|\tilde u|^2)\dd r
                  \le C|\Delta Y|^2+\cE(s).
\end{equation}
This is immediate if $b_*=0$. Otherwise take $r_*$
on the outgoing side of transition $i$ at phase
$t_i^\xi/2$ with $\xi$ as in \eqref{e:gap}, so
$r_*>s+1$. Write $\chi(r)=2qu_i(r-t_i)$ for the phase.
Then $|b_*|=2qu_i\sech\chi(s)$. On $[s,r_*]$ both matrices
$P$ equal $\diag(P_1,P_2,P_3)+\cE(s)$ with
\[
  P_2=e^{-qu_i^2(r-s)},\qquad P_3=e^{-q(r-s)},\qquad
  P_1=P_2P_3\frac{\cosh\chi(r)}{\cosh\chi(s)}
\]
by \eqref{e:model}. Thus $L\ge P_1|\nu_1|-\cE(s)$.
At $r_*$ the second column is $\cE(s)$ and hence
$\int_{r_*}^\infty |\dot d_2|\dd r=\cE(s)$ by further
contraction and \eqref{e:terminaldiss}.

Put $\delta=|\Delta Y|$, $H_1=\|h\|_{L^2[s,s+1]}$.
Take $A$ to be the primitive of $P_2 h_2$ from $s$,
subtracting its value at $r_*$ times a smooth step
from zero to one on the first unit interval. That value
is $\Delta Y_2+\cE(s)$. Integration by parts gives
\[
   \int_s^\infty [d,\dot d]\dd r
       =2\int_s^{r_*} A P_3 h_3\dd r+
                   O(\delta^2+\delta H_1)+\cE(s).
\]
Indeed replace $d_2$ by $d_2-d_2(\infty)$ in
$2\int d_2\dot d_3$ at cost $O(\delta^2)+\cE(s)$.
On the first unit interval the step costs $O(\delta H_1)$.

Set $W_*=P_1/P_2^2$. Its logarithmic derivative
$l=q(u_i^2-1)+2qu_i\tanh\chi$ satisfies
$W_*\dot l=b_*^2 P_3^2/P_1$. With $b_0$ equal to
$b_*$ times the sign of $\nu_1$ (either sign at zero),
integration by parts using the zero endpoint values gives
\[
 \begin{aligned}
 D_*&=\int_s^{r_*}\left(W_*(\dot A+lA)^2+
              P_1(h_3-b_0 P_3 A/P_1)^2\right)\dd r\\
    &=\int_s^{r_*}\left(W_* \dot A^2+
                    P_1 h_3^2-2b_0 A P_3 h_3\right)\dd r .
 \end{aligned}
\]
The integral of $W_* \dot A^2$ differs from that of
$P_1 h_2^2$ by $O(\delta^2+\delta H_1)+\cE(s)$.
On $[s,s+1]$ the weights are bounded above and below.
Integrating $\dot A+lA$ from $A(s)=0$ therefore gives
\[
       \int_s^{s+1}(h_2^2+h_3^2)\dd r
                              \le C(D_*+\delta^2)+\cE(s).
\]
Thus after subtracting the area term from
$\int L|h|^2$, we retain $|\nu_1|D_*$ and the energy
with weight $L-|\nu_1|P_1$ in these two components,
up to $O(\delta^2+\delta H_1)+\cE(s)$. The other
components retain their full weight. Since $L\gtrsim1$
on the first unit interval, absorption proves
\eqref{e:clocksupport}.

\subsection*{Comparing two clocks}

Let the given geodesic measure time $\tau$ and take
any competitor with proper time $\tilde\tau>\tau$.
Lift it with fourth velocity equal to
$\sqrt{1-|\tilde v|^2}$ times $\tau/\tilde\tau$.
Now $\Delta Y=0$, so \eqref{e:clocksupport} gives
\[
  (1-\tau^2/\tilde\tau^2)
    \int_s^\infty L(1-|\tilde v|^2)\dd r=\cE(s).
\]
By \eqref{e:terminalF} and \eqref{e:algebra},
$L\gtrsim\exp(-4(T(r)-T(s))/3)$. Thus
$\int_s^\infty N_r(\tilde x)^2/L\dd r\le Cs^C N_s(o)^2$
by \eqref{e:terminaldiss}. Cauchy--Schwarz gives
$\tilde\tau^2-\tau^2\le N_s(o)^2\cE(s)$.
For two geodesics use the shorter clock as reference,
also allowing equality. The spatial velocities have
bounded derivatives by \eqref{e:terminalF}, so the
first integral in \eqref{e:clocksupport} gives the
velocity estimate by interpolation.

For a finite endpoint use the same argument based at its
label, stopping at $t$ and replacing $r_*$ by $\min(t,r_*)$.
The earlier tube bounds hold by backwards travel.
When $t-s<1$ use the available interval for the step and
the velocity estimate. The cost is at most a fixed power
of $(t-s)^{-1}$, absorbed for $t-s\ge e^{-s^\delta}$
with sufficiently small $\delta$. For shorter times the
clock bound is immediate. The displacement of either
geodesic divided by $t-s$ has spatial part
$v(s)+O(t-s)+\cE(s)$ by the chart differential.

Finally apply \eqref{e:terminalenergy} with $p_\infty=0$
and use closedness in Theorem~\ref{t:lighttrace}.
\end{proof}

Extend the harmonic slice through such an event to a
closed Cauchy surface as in Proposition~\ref{p:common}.
Theorem~\ref{t:frozenregions} gives on one fixed ball
the same initial data and the same emitted particle,
with infinite oscillations in one development and
termination after arbitrarily long matching prefixes
in smooth approximations. The surface is fixed before
choosing the accuracy.
On a prescribed constant mean curvature surface one
uses the separation hypothesis on that surface itself.

\subsection{The shape of the late cone}

Use the displacement coordinates $Y$ of \eqref{e:opticalarea}.
In dimension $d=3$ let $K_s$ be the set of positions from
which $o$ can be reached. In dimension $d=4$ include all
the allowed clock readings. Thus over a position the
fourth component ranges from minus to plus the maximal
proper time divided by $N_s(o)$. Write $F_s(Q)$ for the
displacements from terminal directions $Q\in S^{d-1}$,
using light in three dimensions and light in the lift
in four. In particular the two hemispheres give the two
signs of the particle clock.

During a transition we use the dilations
\[
      \delta_r(Y_1,Y_\perp,Y_4)=(r^2Y_1,rY_\perp,rY_4),
          \qquad R(Y)=\left.\partial_r\delta_r Y\right|_{r=1}.
\]
The square in the active direction accounts for the area
in \eqref{e:opticalarea}. Outside the central parts use
ordinary dilations.

\begin{theorem}\label{t:latecone}
On every sufficiently late slice $K_s$ is a closed ball
in the following radial coordinates,
\[
   K_s=\{\delta_r\omega: \omega\in S^{d-1},
                      \ 0\le r\le\rho_s(\omega)\},
                   \qquad c\le \rho_s\le Cs^C .
\]
The boundary is Lipschitz. Every $Y=F_s(Q)=\delta_r\omega$
satisfies
\begin{equation}\label{e:radialsky}
 \begin{gathered}
       0\le\rho_s(\omega)-r\le \cE(s),\\
   |\rho_s(\omega')-r-\ell_Y(\omega'-\omega)|
                    \le Cs^C|\omega'-\omega|^2+\cE(s).
 \end{gathered}
\end{equation}
Here $\ell_Y$ is given by the initial covector as in
\eqref{e:radialcovector} below. The initial frame
velocities of any two of these geodesics satisfy
\[
       |\nu-\nu'|\le Cs^C|\omega-\omega'|+\cE(s).
\]
The direction map
$Q\mapsto\omega$ has degree one. In each direction
the radii of these geodesics have upper box dimension
zero. Outside a set of directions of Hausdorff dimension
at most $d-2$, there is an odd finite number of geodesics,
all with distinct radii.
\end{theorem}

\begin{proof}
First we show
\begin{equation}\label{e:radialcovector}
    \Lambda\cdot R(Y)\ge c,\qquad
       \ell_Y(v)=-\frac{r\Lambda\cdot\delta_r v}
                               {\Lambda\cdot R(Y)} .
\end{equation}
The second formula defines the linear form. If $b_*=0$
and we use ordinary dilations, the pairing equals
$\int_s^\infty L\,\dd t+\cE(s)$ by \eqref{e:opticalarea}.
With the other dilations the area terms combine to give
\[
      \Lambda\cdot R(Y)=
                 \int_s^\infty (L+\nu_1 w_1)\dd t+\cE(s).
\]
Up to $r_*$ the second term is nonnegative up to
$\cE(s)$. Indeed $L v_1=P_1\nu_1+\cE(s)$ and
$w_1=P_1v_1+\cE(s)$. At $r_*$ the second column of
$P$ and at least one of the other two are $\cE(s)$.
For $u_i\ge2$ use $q(u_i-1)^2(r_*-s)\gtrsim t_i^\xi$
for the first, and otherwise use $q(r_*-s)\gtrsim t_i^\xi$
for the third. This smallness is integrable on the
remaining interval by \eqref{e:terminaldiss}. If only
the first column remains, $\nu_1 w_1=L|v|^2$ up to an
error with integral $\cE(s)$. The first unit interval
therefore gives \eqref{e:radialcovector}.

The attainable set is compact by backwards travel,
compactness of the controls as in Section~\ref{s:sky}
and the uniform tails. Its interior contains zero by
vertical timelike travel. Every boundary point is some
$F_s(Q)$. Otherwise a realizing curve would admit a timelike
shortcut on a finite part, giving an open neighbourhood
of attainable displacements. Indeed the absence of such
a shortcut makes the curve a light geodesic, in the lift
when $d=4$, and the force bound gives a nonzero limiting
covector. On the first short segment of a geodesic, the
past cone of a point slightly to the future provides an
interior tangent region of $K_s$, with outer normal
$\Lambda$ by first variation. Its timelike side lies in
the interior. Thus by \eqref{e:radialcovector} at every
boundary point a short radial segment just inside it
lies in the interior. On each radial half-line a gap
would have a right endpoint violating this property.
Hence contractions $\delta_r$, $0<r<1$, also send
interior points to interior points. There is just one
boundary point on each half-line and $\rho_s$ is
continuous. Its two size bounds follow from
\eqref{e:opticalarea}, \eqref{e:radialcovector} and
$|\Lambda|\le C(1+|Y|)$.

For any $Y=F_s(Q)$ apply \eqref{e:clocksupport} to
$\delta_{1+a}Y$ as long as it belongs to $K_s$, $0<a<1$.
Then $ca\le Cs^C a^2+\cE(s)$, proving the first bound in
\eqref{e:radialsky} by the interval property.

Here are details for the angular estimate. At every
such $Y$ the interior tangent region gives
\begin{equation}\label{e:innerclock}
  |V|\le s^{-C},\quad \Lambda\cdot V<-s^C|V|^2
                 \quad\Longrightarrow\quad Y+V\in K_s .
\end{equation}
Indeed in the displacement chart the optical spacetime
metric and its inverse have derivatives through order
three of polynomial cost on the first unit interval.
For the frame at $s$ differentiate the variation equation
of $\Phi_s$ using the polynomial bound on its propagator
and the frame derivatives of the brackets. For $P,b$
use the vertical equations, since $P^{-1}$ stays bounded
there, so derivatives in $D_s$ reduce to those in the
current frame. These estimates also give the time
derivatives by the equations. Thus one may use a point
on the geodesic a time $s^{-B_0}$ later with $B_0$ large.
In coordinates orthonormal at emission and rescaled by
$s^{-B_0}$ the metric is close to the flat one through
order three on a fixed ball. The local cone is smooth
near emission with bounded second derivatives in these
coordinates by the geodesic equation. Returning to $Y$
costs powers of $s$, and the lower bound on the radial
derivative in \eqref{e:radialcovector} yields a radial
graph on a neighbourhood of inverse power radius.
More precisely the cone gives \eqref{e:innerclock} by
Taylor's formula and, on $|\omega'-\omega|\le s^{-B}$
for fixed large $B$,
\[
 \rho_s(\omega')\ge r+\ell_Y(\omega'-\omega)
                                    -Cs^C|\omega'-\omega|^2 .
\]

At boundary points this already gives the Lipschitz
bound $Cs^C$ by interchanging the two angles. Now
apply \eqref{e:clocksupport} to the boundary point at
$\omega'$ and expand $\delta_{\rho_s(\omega')}\omega'$.
The first bound of \eqref{e:radialsky} and Lipschitz
continuity bound all quadratic terms by the required
error. This proves the other inequality, with more
distant angles covered by increasing the polynomial.

Compare the two affine estimates of $\rho_s$ on a
patch of diameter $|\omega-\omega'|+\sqrt{E_s}$, where
$E_s=\cE(s)$ bounds the remainders at coincident angles.
Subtract at points separated by this scale in each
coordinate direction. Thus the tangential coefficients
of $\ell_Y$ in smooth spherical coordinates differ by
at most $Cs^C|\omega-\omega'|+\cE(s)$. By
\eqref{e:radialcovector} they determine the normal
normalized to take value one on $R(Y)$. Indeed the
columns $R(Y),\delta_r T_\omega S^{d-1}$ have an
inverse of polynomial cost by $r\ge c$. The chart
differential and unit normalization recover $\nu$ with
the claimed bound.

For the degree take the inverse from $(o,0)$ at finite
time $t>s$ with the same $Q$, omitting the extra
coordinate for $d=3$. The transversality proof applies
up to $t$, with lower bound $c\min(1,t-s)$.
Indeed for $t-s<1$ the integrated errors in the
displacement and pairing are $O((t-s)|\cE(s)|)$
by the chart differential. Thus the displacements
avoid zero. They converge uniformly to $F_s$ by
\eqref{e:inverse-terminal}, and divided by $t-s$ they
tend as $t\downarrow s$ to the normalized image of $Q$
under the speed matrix at $o$. This has degree one.
Projection along the indicated dilations is homotopic
to ordinary radial projection by varying the exponent.

For fixed $\omega$, approximate $Y=F_s(Q)$ by the
finite displacements as in the proof of
Theorem~\ref{t:lighttrace}. Impose $Y=\delta_r\omega$
to error $C\epsilon$ on the same small boxes, now
including $r$. Along the selected paths the finite
contact identity gives
\[
  \dd r=-\frac{\Lambda\cdot\dd(Y-\delta_r\omega)}
                     {\Lambda\cdot\partial_r\delta_r\omega}.
\]
The denominator is bounded away from zero for fixed
$s$ by \eqref{e:radialcovector}. The integration by
parts after \eqref{e:timecontact} therefore gives upper
box dimension zero.

Finally the exceptional and critical values of the
direction map have dimension at most $d-2$, by the
argument in Theorem~\ref{t:arrivalcounts}. For the
lift the equator already has image dimension at most
two. On compact subsets of each open hemisphere the
additional coordinate obeys the same estimates as
the positions in Theorem~\ref{t:terminalfibres}.
Indeed its finite derivatives follow from the contact
identity $\mu\,\dd z=-p\cdot\dd x$ with $|\mu|$ bounded
below, and the regular extensions can include $z$ by
integrating the $\mu$ derivative of the modified
Hamiltonian. Thus the full rank preimages are isolated
and have degrees $\pm1$, giving the count by compactness.
Coincidences of radii have the same dimension bound by
the pair argument of Theorem~\ref{t:arrivalcounts}.
For the lifted pairs keep the common $\tau$ as a fourth
coordinate, with two independent rows $(p_i,-1)$ for
unit mass, by reflection using just the upper hemisphere.
Opposite light covectors are excluded by the strict sign
in \eqref{e:radialcovector}.
\end{proof}

\subsection{The clock at the edge of the cone}

\begin{corollary}\label{c:clockdegree}
On each sufficiently late slice let $x$ have spatial
displacement $\delta_r\omega$ with $0\le r\le\rho_s(\omega)$
in dimension three. Its maximal remaining proper time
to $o$, divided by $N_s(o)$, satisfies
\[
  s^{-C}\big(\rho_s(\omega)-r\big)
     \le M_s(x)^2\le s^C\big(\rho_s(\omega)-r\big).
\]
For some $\delta>0$, if $M_s(x)$ or $\rho_s(\omega)-r$
is at least $e^{-s^\delta}$, then the position map
from terminal particle momenta has absolute degree
one at $x$. Outside a set of Hausdorff dimension at
most two the number of particles from such an $x$
to $o$ is odd, all with distinct proper times.
\end{corollary}

\begin{proof}
Put $\rho=\rho_s(\omega)$, $a=\rho-r$. The displacement
$(\delta_\rho\omega,0)$ in the lift is on the boundary
and comes from a light ray with $\nu_4=0$. Indeed a
positive proper time would make its spatial position
interior. For $0<a\le s^{-B}$ apply \eqref{e:innerclock}
there with
\[
            V=(\delta_r\omega-\delta_\rho\omega,
                                           s^{-A}\sqrt a).
\]
By \eqref{e:radialcovector} the pairing is at most
$-ca/\rho+Cs^Ca^2$, and $|V|^2\le Cs^C a^2+s^{-2A}a$.
Take $A$ large and then $B$ large to obtain the lower
bound. For larger $a$ use the dilations of the lifted
ball from $r=\rho-s^{-B}$, and for $r$ near zero use
the fixed ball about zero it contains.

Conversely put $M=M_s(x)>0$. The top point
$(\delta_r\omega,M)$ lies on the lifted boundary.
On its geodesic $M\le Cs^C\nu_4$ by integrating
$\dot z=\mu N^2/L$ as after \eqref{e:clocksupport}.
Thus $\Lambda_4=\mu N_s(o)\gtrsim s^{-C} M$.
Use \eqref{e:innerclock} here with
\[
        V=\big(\delta_{r+s^{-2A}M^2}\omega-\delta_r\omega,
                                                   -s^{-A}M\big).
\]
All size and derivative costs are polynomial.
For $A$ sufficiently large the negative fourth term
dominates both the spatial pairing and $s^C|V|^2$.
Hence $r+s^{-2A}M^2\le\rho$, proving the upper bound.

For the degree take the spatial projection of $F_s$ on
the closed upper hemisphere in dimension four. At zero
displacement its boundary has degree one by the light
case of Theorem~\ref{t:latecone}. Under either threshold
with $\delta$ small, \eqref{e:radialsky} keeps the entire
radial segment to $x$ off this boundary image. This gives
the degree. The regular preimages in
Theorem~\ref{t:arrivalcounts} have local degrees $\pm1$,
giving the count.
\end{proof}

\readingpart{Prediction rates and prescribed histories}
\contentspart{Prediction rates and their spatial distribution}
\section{The gain in prediction with increasing accuracy}\label{s:predictionrates}

Theorem~\ref{t:prediction} expresses the guaranteed count
in terms of the curvature along the reference geodesic. Its
increase with accuracy measures how quickly the eras recur.
As with the different sampling conventions in \cite{HU}, the
choice of unit matters here.

For an error $\ep$, put
\[
                         Y=\log(1/\ep),\qquad T=\log Y .
\]
Doubling the number of accurate digits adds $\log2$ to $T$.
As a long run average, each such doubling can give at most
\[
            \frac{\log2}{2\log\varphi}=0.7202\ldots
                  \quad\text{eras},\qquad
                      \varphi=\frac{1+\sqrt5}{2},
\]
on the class of histories studied here. The bound is sharp.
In a single spacetime one can have observers who attain it,
others for whom the gain per doubling tends to zero, and
others who see the full range along subsequences. We will
estimate the size of each of these populations.

\subsection{What is guaranteed}

Keep the marks, curvature depth $V$ and threshold
$4+\tau e^{-\sqrt V}$ of Section~\ref{s:fixedmarks}.
We use the threshold four when the calibration permits.

Take distance between smooth vacuum data in
$H^q\times H^{q-1}$ in a fixed atlas, at sufficiently large
fixed integer order $q$. Define
\begin{equation}\label{e:guarantee}
 \mathscr N_z(Y)=\max\{n:\ \text{every change of size }<e^{-Y}
             \text{ preserves the first }n\text{ complete digits}\}.
\end{equation}
All changes solve the vacuum constraints. Start sufficiently
late in a free epoch, at a fixed affine parameter from
launch, discarding a partial first era. In the examples
with a prescribed beginning count from launch. Require a
regular finite reading through the digits in question,
with $\mathcal I\ne0$, only transverse crossings, no
threshold ties and no passage of $\mathfrak S$ through
zero. An end before completion is a failure.

By Theorem~\ref{t:prediction}, $\mathscr N_z(Y)$
agrees up to a bounded error with the number of eras before
the curvature length $e^{-V}$ first reaches $e^{-Y}$ on
the reference curve. The upper comparison is by a change
that gives the observer a single nonflat Kasner asymptote.
This reduces a question about the nonlinear response to
all small changes of vacuum data to a clock on the given
solution. We study how this clock runs.

\begin{principal}[A bound on every range of accuracies]\label{t:rate-main}
On a regular oscillatory tail as in Definition~\ref{d:rate-regular},
for almost every $\tau$, put $P(T)=\mathscr N_z(e^T)$.
For every $\delta>0$ and all $T\ge S$ sufficiently large,
\[
     0\le P(T)-P(S)\le (r_*+\delta)(T-S)+C_\delta,
                         \qquad r_*=\frac1{2\log\varphi}.
\]
There is a nondecreasing $r_*$-Lipschitz function $f$ on
$[0,\infty)$ starting at zero with $P(T)=f(T)+o(T)$.
Conversely, for every such $f$ there are vacuum data on
a three-torus for which all particles and light rays from
a common open region satisfy, with $\tau=0$,
\[
                   P(T)=f(T)+O(\log(2+T)).
\]
The error can be bounded if $f(AT)-f(T)\ge1$ for some
$A>1$ and all sufficiently large $T$. The region can have
volume fraction arbitrarily close to one, with no local
conformal symmetries along the oscillations.
\end{principal}

One sufficient hypothesis for the bound uses a transported
harmonic chart near the limiting position of the observer.
If light speeds are at most $Ce^{-t^b}$ on balls of radius
$e^{-t^a}$, $0<a<b$, assume a spatial H\"older estimate
relative to the center with constant $Ce^{t^a}$ on the
expansion and bracket coefficients in lapse units, with
the trace of the expansion in these units tending to zero.
The bound uses no size assumption on the spatial metric.
There is a sharper bound for each individual record.
If $Q_j$ is the denominator of $[0;d_1,\ldots,d_j]$,
Theorem~\ref{t:holder} gives $V\ge Q_j^{2-o(1)}$ at the
$j$th ending on every regular oscillatory tail. Even a
single large digit has its full quadratic cost in this
estimate. If the fields on a single late slice satisfy
the summability condition \eqref{e:slicelog}, of the
same form as \eqref{e:summed-orders}, then
Theorem~\ref{t:logorders} gives $V\gtrsim Q_j^2$ and
one can take $\delta=0$ in Theorem~\ref{t:rate-main},
with bounded error in the Lipschitz approximation.
This includes Gevrey fields. Even double exponential
growth of the derivative norms, $\log\log M_l=O(l)$
in Proposition~\ref{p:powersmooth}, gives error
$O(\log(2+T))$.
On any regular oscillatory tail, the reverse bound
$V\le Q_j^{2+o(1)}$ is equivalent
to $-\log\|D(t,o)\|_{\op}\le t^{1/2+o(1)}$ for the greatest
light speed by Theorem~\ref{t:lightspeedlaw}. In this
case transition times already sample the lower power
$1/\mu$ of this logarithm in harmonic time, where $\mu$
is the irrationality exponent of the digit sequence.
Under the size hypothesis \eqref{e:size}, the
lower power sampled at the endings of eras alone is
$\mu/(3\mu-2)$. Theorem~\ref{t:localclock} resolves the
difference in a long era. With harmonic time rescaled
so that the middle transition occurs near one, the
fraction of transitions passed by time $s>0$ tends to
$s/(1+s)$. The same fraction of the final depth has
then been reached.

Under \eqref{e:slicelog}, $V/Q_j^2$ either tends to infinity
or has a positive limit after division by a factor between
$1$ and $9/8$ determined by the past and future digits.
By Theorem~\ref{t:clockalternative} the finite limit
occurs precisely when $-\log\|D(t,o)\|_{\op}=O(\sqrt t)$.
The coefficient of this depth law can also be read from
the spatial metric. For principal lengths $e^{-\beta_a}$
put
\[
           2\mathcal R=\Big(\sum_a\beta_a\Big)^2-\sum_a\beta_a^2 .
\]
On every regular tail $\mathcal R'$ is eventually positive.
By Theorem~\ref{t:radialbounds}, boundedness of either
$\mathcal R'$ or $\mathcal R/t$ is equivalent to the
square root bound on the logarithm of the inverse speed.
Under \eqref{e:slicelog} these two quantities
and the coefficient $\Lambda_j$ of \eqref{e:localcoefficient}
have a common limit in $(0,\infty]$. In the finite case
the oscillations of $\mathcal R'$ within individual eras
are summable, even for unbounded digits. More generally,
by Theorem~\ref{t:radialvariation}, $V=Q_j^{2+o(1)}$
on a regular tail precisely when the sum through era $j$
of the oscillations of $\log\mathcal R'$ is $o(\log Q_j)$.
Whenever consecutive coefficients have ratio tending to
one, Theorem~\ref{t:intrinsicclock} gives
$\mathcal R'(t)\sim\mathcal R(t)/t\sim\Lambda_j$
throughout the following era. The size bound
\eqref{e:size} suffices, and under \eqref{e:sumsize}
the derivative has finite total variation.

On every regular tail the hyperbolic arc length swept
out by $\beta/\sqrt{\mathcal R}$ differs from
$\log\sqrt{\mathcal R}$ by a convergent term.
By Theorem~\ref{t:radiallength} it is asymptotic
to $\tfrac12\log t$ precisely when $V=Q_j^{2+o(1)}$.
When consecutive
coefficients have ratio tending to one, a single
plane lattice determines all three scale factors.
Its normalized conorms follow a geodesic with
reflections in the hyperbolic triangle of ordered
nonnegative triples. In particular, put
$\xi=[0;d_1,d_2,\ldots]$. With the time normalization
$q_*$ of Section~\ref{s:dual}, Theorem~\ref{t:latticeclock}
gives at every late time
\[
    -\log\|D(t,o)\|_{\op}\sim
       \min_{(n,p)\in\mathbb Z^2\setminus\{0\}}
        \left(\frac{\mathcal R(t)}{q_*t}n^2+q_*t(n\xi-p)^2\right).
\]
In the finite case of Theorem~\ref{t:clockalternative},
the largest relative errors on successive eras sum,
as do the squares of the largest hyperbolic distances
between the normalized triples with this time parameter.
Thus for Lipschitz observables of the normalized
contraction the lattice gives even the integrals in
logarithmic time up to a convergent error, by
Theorem~\ref{t:lengthcost}.
The ratio of the logarithmic contraction to $\sqrt{\mathcal R}$ must
oscillate. Its lower limit is twice the reciprocal of
the Lagrange number of $\xi$, hence at most $2/\sqrt5$.
Its upper limit lies between $1$ and $2/\sqrt3$.
All three bounds are sharp by Corollary~\ref{c:lagrangespeed}.
Already under $V=Q_j^{2+o(1)}$ the lattice gives the
time averages of compactly supported observations of
both position and direction on the hyperboloid.
In the finite case the integrals again agree up to
a convergent error for smooth observations respecting
the reflection near tangency to the wall of zero conorm.
Theorem~\ref{t:billiardaverage} identifies the precise
condition for this to hold for every Lipschitz observation
of compact support. Only a delay of the first transition
in a long era enters this condition.
Theorem~\ref{c:tangentlaw} shows why the prediction
rate matters even when every finite digit word has
its usual frequency for the Gauss map. If the rate
is $r$, the limiting distribution on compact sets in
logarithmic time is normalized hyperbolic area with
uniform tangent angle, multiplied by $r/r_G$,
where $r_G=6\log2/\pi^2$. All fractions in $[0,1]$
occur on open regions. The missing mass escapes to
the cusp. The full law holds precisely for Gauss
frequencies together with rate $r_G$.
In this case the logarithmic growth rate $t m'/m$
of the contraction $m=-\log\|D(t,o)\|_{\op}$ has
the arcsine law, independent of $m/\sqrt{\mathcal R}$
in the limit.
This law holds for almost every normal in the population
below and can also be prescribed on a whole open region.
The converse assertion of Theorem~\ref{t:rate-main}
is Corollary~\ref{c:open}.

\subsection{Many rates in one spacetime}

We next choose the family of spatially varying
singularities in \cite{Spatial} so that every rate occurs
on a single initial surface. The data have four freely
variable analytic functions of three variables as inputs
on a ball of power series. Distinct inputs give conformally
inequivalent developments. For normal observers use
threshold four and let $P_x(T)=\mathscr N_x(e^T)$.

For a word $v$ of positive integers write $Q(v)$ for its
denominator with integer part zero. Set
\begin{equation}\label{e:spectrum}
    D(r)=\inf_{s>1/2}\left\{s+r\lim_{n\to\infty}\frac1n
                 \log\sum_{|v|=n}Q(v)^{-2s}\right\},
                        \qquad 0\le r\le r_* .
\end{equation}
This concave function is the continued fraction Lyapunov
spectrum of \cite{KS,FLWW} in the reciprocal variable.
It has $D(0)=1/2$, $D(r_*)=0$ and a unique maximum of
one at $r_G=6\log2/\pi^2$.

\begin{principal}[The populations at different rates]\label{t:many}
In each member of the family there is a compact set $K$
of normal observers with initial volume fraction greater
than $1-\epsilon$ for any prescribed $\epsilon>0$ in
the construction. The maximal development and those of
all sufficiently close data have trivial conformal group.
The following hold.
\begin{enumerate}
\item For each sufficiently large $Y$ one change of size
less than $e^{-Y}$ gives \emph{every} $x\in K$ a last
transition. It brings the normal into an open region
with a single nonflat Kasner asymptote within a bounded
number of eras of $\mathscr N_x(Y)$, uniformly in $x,Y$.
\item In every open set $O$ meeting $K$ and for every
$0\le a\le b\le r_*$, the points of $K\cap O$ with
cluster set $[a,b]$ for $P_x(T)/T$ have dimensions
\[
       \dim_H=2+\min\{D(a),D(b)\},\qquad
       \dim_P=2+\max_{a\le r\le b}D(r).
\]
For volume almost every point the rate tends to $r_G$.
On a dense $G_\delta$ in $K$ the cluster set is $[0,r_*]$.
\item The same dimensions and limiting assertions hold for
the number of digits shared with all observers of $K$
within distance $e^{-T}$ of $x$ in the original data.
\end{enumerate}
\end{principal}

Thus even the observers with the longest predictions have
a common perturbation that ends their oscillations close
to the predicted length. The set $K$ is chosen once for
all sufficiently large Sobolev orders. With uncertainty
in both position and data, use the smaller of
$\log(1/\text{distance})$ and $\log\log(1/\ep)$
as the argument of the count, as made precise in
\eqref{e:rate-joint} and \eqref{e:rate-min}.

\subsection{The profile and its volume cost}

Two observers with the same count at one accuracy may
have reached it quite differently. To retain that information
use the entire graph
\[
                  t\longmapsto P_x(Lt)/L,\qquad 0\le t\le1 .
\]
Interpolate linearly from integer arguments of $P_x$,
extending constantly below a fixed starting value.
Let $\cX$ consist of the nondecreasing $r_*$-Lipschitz
functions on $[0,1]$ starting at zero. Set
\[
               E(g)=\int_0^1 D(g'(t))\,\dd t,\qquad g\in\cX.
\]
For $f$ as in Theorem~\ref{t:rate-main} let $\cC(f)$ be the set of uniform
limits of $f(L\,\cdot)/L$ along sequences $L\to\infty$.

\begin{principal}[Changes of rate]\label{t:profiles}
In the setting of Theorem~\ref{t:many} the following hold in every
open set meeting $K$.
\begin{enumerate}
\item For every such $f$, the points with $P_x(T)=f(T)+o(T)$
have Hausdorff and packing dimensions
\[
             2+\inf_{g\in\cC(f)}E(g),\qquad
             2+\max_{g\in\cC(f)}E(g),
\]
respectively. The same dimensions hold on prescribing only
the cluster set $\cC(f)$ of the profiles.
\item Under normalized volume on this part of $K$, the
profiles satisfy a large deviation principle in the uniform
metric at speed $L$, with rate $1-E$ on $\cX$ and infinite
rate outside. A dense $G_\delta$ in $K$ has all of $\cX$
as its cluster set.
\end{enumerate}
\end{principal}

Observe the pair $(v,2tv')$, $v=\beta/\sqrt{\mathcal R}$,
in logarithmic time up to $t=e^{2L}$. On compactly
supported tests the same population realizes every
invariant subprobability of the reflected geodesic flow
in the triangle. Theorem~\ref{t:phaselaw} recovers the
counts per unit resolution of all finite words from
this distribution and conversely. Prescribe the smallest and
largest surviving fractions $a,b$ of the mass, using
a supremum at the upper end. For $0\le a\le b\le1$
the dimensions in every open set meeting $K$ are
\[
             \dim_H=\frac{5+a}2,\qquad
             \dim_P=\frac{5+b}2 .
\]
By Theorem~\ref{t:wordclusters} and \eqref{e:escapedimension}
these dimensions are attained even if the limiting
distributions are required to be exactly $c\nu$ for
$a\le c\le b$, where $\nu$ is normalized hyperbolic
area with uniform tangent angle. For a final distribution
$c\nu$ the volume cost at speed $L$ is $(1-c)/2$.
Theorem~\ref{t:ldp} gives this same cost for every
compatible history of the observations and determines
the corresponding prediction profile. Conditioning
only on a positive prediction rate selects a probability
law with no escape. By Corollary~\ref{c:conditionalphase}
the laws selected at different rates are mutually singular.
Each such law at an interior rate $r$ can be prescribed
on an open region with error in the count relative to
$rT$ growing arbitrarily slowly. A bounded error is
impossible for that law by Theorem~\ref{t:openwords}.

For any finite list of word counts and time integrals
the cost is analytic in the interior of the range of
averages. Conditioning on one such average selects a
unique probability law of position and direction.
These laws are mutually singular, although averages
of further measurements vary analytically between them.
Theorem~\ref{t:finitepressure} determines the cost
and the selected laws from one pressure function.

At the scale $\sqrt L$ the predicted counts and the time
integrals fluctuate together as Brownian motions.
Theorem~\ref{t:moderate} determines the joint cost of
departures on every scale between $\sqrt L$ and $L$.
The entire distribution in position and direction
has this fluctuation law in local $H^{-s}(\mathbb R^6)$
for $s>5/2$. Theorem~\ref{c:jointall} shows that the
threshold is sharp for both the measured curve and
its Gaussian limit.
The prediction fluctuation still has positive variance
given any finite number of time integrals of compactly
supported Lipschitz tests. By Corollary~\ref{c:countfield}
it can nevertheless be recovered in mean square from
the collection of these measurements.
For fixed $\alpha>1$, on almost every record the fluctuations at
resolutions $L=\alpha^k$ also recover the quadratic
cost up to a cutoff. At the scale
$\sqrt{2L\log\log L}$, a path of energy
$d<1$, twice the cost in \eqref{e:moderatecost},
is seen in $N^{1-d+o(1)}$ of the trials
$N\le k<2N$, in the limit of shrinking fixed
neighborhoods. By Theorem~\ref{t:recordfluctuations}
the cluster set consists of exactly the paths of
energy at most one.

The proof of Theorem~\ref{t:rate-main} starts with a quantity involving
two rows of the light speed matrix which is almost
nondecreasing through both kinds of change of era parameter.
For very long eras we combine the turning of a transverse
coframe with a current of the polarization equations.
An area transported backwards through the era gives a
complementary upper bound for the depth. These estimates occupy
Sections~\ref{s:regular}--\ref{s:dual}.

For Theorems~\ref{t:many} and~\ref{t:profiles} there is a further difficulty.
Excluding a set of very small volume in the vacuum
construction might remove every observer of interest
at a particular rate. We keep entire distributions of
continuations of a finite record through the construction,
including the choice of a single terminal perturbation.
This is done in Sections~\ref{s:pressure}--\ref{s:population}.
Sections~\ref{s:profiles}--\ref{s:deviations} give the
dimension and volume estimates. The use of successive
distributions is related to the treatment of lower and
upper Lyapunov exponents in \cite{GR}. The unit of
resolution in the volume estimate differs from the unit
of word length in the denominator deviations of
\cite{Takahasi}. Finally Section~\ref{s:prescribed} treats
regions of common predictions using the prescribed
histories of \cite{Prescribed}.
\section{Curvature records and the vacuum clock}\label{s:regular}

We give the regularity hypotheses and collect the inputs from
\articlelink{\cite{OI,Terminal}}{Sections~\ref{s:spatialinstability}--\ref{s:records}}. They apply in four spacetime dimensions.
The estimates in the next three sections concern only the
unperturbed solution.

\subsection{The frame}

In a transported harmonic chart let
\[
  \g=-N^2\dd t^2+\gamma,\qquad \sqrt{\det\gamma}=\alpha(x)N,
       \qquad H=-\log N .
\]
Use an oriented spatial orthonormal frame $e_i$ carried along
the normals without rotation. Put
\[
 \begin{gathered}
   D_i=N e_i,\qquad \Omega=N D^{-t},\qquad
   k_{ij}=\tfrac12(\partial_t\gamma)(e_i,e_j),\qquad
   h=-\tr k,\qquad G=k+hI,\\
   c_{ijl}=N\gamma([e_i,e_j],e_l),\qquad
   B_{ij}=\tfrac12\epsilon_{iab}c_{abj},\qquad
   n=(B+B^t)/2,\qquad A_i=-D_i H .
 \end{gathered}
\]
Here $D_i$ are rows, a superscript $-t$ means inverse transpose
and a prime denotes differentiation in time at fixed labels.
Thus the spatial coframe $\Omega$ gives the metric
$\gamma=\Omega^t\Omega$. We will use
\begin{equation}\label{e:rate-frame}
 \begin{gathered}
  H'=h,\qquad D'=-GD,\qquad \Omega'=k\Omega,\qquad
  N^2=\alpha\det D,\qquad \operatorname{cof}\Omega=\alpha D,\\
  [D_i,D_j]=c_{ijl}D_l+A_iD_j-A_jD_i,\qquad
                         \Div_\alpha D_i=-\sum_j c_{ijj}.
 \end{gathered}
\end{equation}
The last divergence uses the fixed density $\alpha\,\dd x$.

\begin{definition}\label{d:rate-regular}
A \emph{regular oscillatory tail} of a mark runs eventually
to $t=\infty$, $x=o$ in such a smooth chart, with verticals
extending back to a regular disc. It stays eventually inside
balls $|x-o|<e^{-L(t)^\theta}$ on which
\begin{equation}\label{e:regular}
       \|D\|_{\op}\le C e^{-L(t)},\qquad
       \osc W\le C e^{-t^\delta},\qquad W=(k,c,A).
\end{equation}
Here $0<\theta<1$, $\delta>0$ and $L\ge t^\beta$, $\beta>0$,
is nondecreasing and locally Lipschitz with $L'\le t^C$
almost everywhere. On a sequence of slices tending to infinity
assume
\[
 \log^+\sup_{\cB_t(o,\exp(t^\nu))}
                 |\cD^{p_*}W|=o(t^\delta),\qquad 0<\nu<\beta ,
\]
where $\cB_t$ is a ball for $N^{-2}\gamma$, $\cD^p$ denotes
the words of length $p$ in the $D_i$ on components and $p_*$
is the absolute order in \articlelink{\cite[Theorem 7.1]{OI}}{Theorem~\ref{t:recovery}}.
Finally $h(t,o)\to0$.
\end{definition}

Given the speed and limit conditions, one sufficient spatial
assumption is
\begin{equation}\label{e:rate-holder}
       |(k,c)(t,x)-(k,c)(t,o)|
             \le C e^{L(t)^\theta}|x-o|^\sigma,\qquad \sigma>0
\end{equation}
on the indicated balls. Increase $\theta$ slightly in the
definition and use \articlelink{\cite[Propositions 4.1 and 6.1]{OI}}{Propositions~\ref{p:lapse} and \ref{p:optball}}.
The geodesic with limit $o$ is then still inside the smaller
balls by integration of the speed bound on its tail.

\subsection{Estimates on a tube}

Write
\[
  T(t)=H(t,o),\qquad m_x(t)=-\log\|D(t,x)\|_{\op},\qquad m=m_o .
\]
The two logarithms measure depth and contraction of the cone
of light, respectively. Use $\cE(t)$ for an error bounded by
$C\exp(-t^\xi)$, where $\xi>0$ may decrease.
By \articlelink{\cite[(3.3)]{Terminal}}{\eqref{e:est}}, on the inner tube
$|x-o|<\exp(-m^\theta)$ for some $\theta<1$ and $b\ge2$,
\begin{equation}\label{e:rate-tube}
 \begin{gathered}
       c t^{1/b}\le m_x\asymp m,\qquad m\le 2T/3+C,\qquad
       c t^{-b} I\le G\le C h I,\qquad c/t\le h\le C,\quad |W|\le C h,\\
       |H-T|+|W-W(t,o)|+|\cD^j W|=\cE(t),\\
       |\partial^j(W,H,D)|\le e^{o_j(T)},\qquad
       |\partial^a\partial_t^l D|\le e^{-c m+o_{a,l}(m)}
                        \qquad (j\ge1,\ a,l\ge0).
 \end{gathered}
\end{equation}
Here $\partial$ denotes label derivatives. In particular $m$
is nondecreasing. If $m_x\le\kappa T$ for a sufficiently small
absolute $\kappa$, the largest singular value of $D$ is
simple, and for its unit left singular vector $e$,
\begin{equation}\label{e:rate-slow}
             |e'|+|e^t B e|\le C e^{-cT}.
\end{equation}
This is the pointwise estimate of \articlelink{\cite[Lemma 8.1]{OI}}{Lemma~\ref{l:shear}},
as applied in \articlelink{\cite[Lemma 6.1]{Terminal}}{Lemma~\ref{l:count}}. We use it also
at points interior to the tube with room for a ball of
radius $e^{-o(T)}$. Indeed the finite derivative bounds
in its proof are supplied by \eqref{e:rate-tube}. The product
of the first two singular values is at most $Ce^{-2T/3}$
by $\operatorname{cof}D=N\Omega/\alpha$ and
$\lambda_{\max}(k)\le h/3+\cE(t)$ from $|k|^2\le h^2+\cE(t)$.
One integrates on the same vertical from a fixed earlier
slice, using the nesting of the tube.

\subsection{The transitions}

The following description includes the choice of threshold
\articlelink{in the introduction}{in Section~\ref{s:predictionrates}}. By \articlelink{\cite[Section 3]{Terminal}}{Section~\ref{s:records}}, in
particular \articlelink{Proposition 3.2 there}{Proposition~\ref{p:calibration}}, there are infinitely many
centers $t_i$ and exact parameters $q_i>0,u_i>1$ with
\begin{equation}\label{e:rate-bkl}
 (q_{i+1},u_{i+1})=
 \begin{cases}
 (q_i,u_i-1),&u_i>2,\\
 (q_i(u_i-1)^2,1/(u_i-1)),&1<u_i<2 .
 \end{cases}
\end{equation}
Near a center, in axes constant in the transported frame,
suppress $i$ and put $\omega=qu$, $w=2\omega(t-t_i)$,
$F=\tanh w$. The model on the tube is
\begin{equation}\label{e:rate-model}
 k=q\diag(-uF,uF-1,uF-u^2)+\cE(t),\qquad
 B=\pm 2\omega\sech w\,e_1 e_1^t+\cE(t).
\end{equation}
The first axis is active. With $S_i=T(t_i)$,
\begin{equation}\label{e:rate-gaps}
 q_i^{-1}+q_{i+1}^{-1}+u_i+(u_i-1)^{-1}\le t_i^C,
                  \qquad S_i\ge c u_i t_i^\xi .
\end{equation}
One can use disjoint central parts $|w|\le t_i^{\xi/2}$
after decreasing $\xi$. There $T=S_i+o(S_i)$ and the times
are between fixed positive powers of $t_i$. Between central
parts $B,k'=\cE(t)$. Thus the incoming free matrix at the
right end approximates $k$ to accuracy $\cE(t)$ throughout
the intervening free region, by integrating from $t$ to
the right. The integral of the deviation of either half
of the model from its free value is bounded by an absolute
constant.

We often indicate passage to the next center by a superscript
$+$. Set
\begin{equation}\label{e:step}
       p=q(u-1)=q^+u^+,\qquad \Delta=t_{i+1}-t_i,\qquad
       L=p\Delta .
\end{equation}
Here $L$ is a displacement in a single flight.
When $t_{i+1}\le t_i^C$, matching the two free matrices
gives the new axes in the old order as $(2,1,3)$ on the
first branch of \eqref{e:rate-bkl} and $(2,3,1)$ on the second,
up to signs and $\cE(t_i)$. All free gaps then have inverse
power lower bounds by \eqref{e:rate-gaps} at the two centers.
The outgoing free eigenvalues of $k,G$ and the increase
in depth are
\begin{equation}\label{e:rate-flight}
 \begin{gathered}
       (-\omega,p,-up),\qquad q((u-1)^2,u^2,1),\\
                   S^+=S+uL+q\Delta+O(1).
 \end{gathered}
\end{equation}

\subsection{From the crossings to the guaranteed count}

There is just one negative real crossing per late transition
and no others. Its $V_i$ is $S_i+o(S_i)$, and
\[
             \cA_i=\frac{27u_i^4}{4(u_i^2-1)^3}+\cE(t_i).
\]
In the entire tail $V=T+O(\log t)$. The second branch
of \eqref{e:rate-bkl} occurs exactly at the counted ends of
eras. It occurs infinitely often. Use complete eras
$j=1,2,\ldots$ with digits $d_j$ from a sufficiently late
start. Write
\begin{equation}\label{e:denom}
 \begin{gathered}
 U_j=[d_j;d_{j+1},\ldots],\qquad
 Q_j=\operatorname{den}[0;d_1,\ldots,d_j],\qquad Q_0=1,\\
        U_1\cdots U_j=Q_j+Q_{j-1}/U_{j+1}.
 \end{gathered}
\end{equation}
Thus $U_j$ is the first $u_i$ in era $j$. Denote by $Z_j$
the $S_i$ of its last center. A bounded change of the
starting index changes $\log Q$ by a bounded amount at
corresponding ends, by the continuant identity in
Section~\ref{s:pressure}.

We take a threshold parameter for which, at all sufficiently
late crossings for each $\lambda>0$,
\begin{equation}\label{e:rate-margin}
        |\cA_i-4-\tau e^{-\sqrt{V_i}}|>e^{-\lambda V_i}.
\end{equation}
Almost every common $\tau$ works for any countable collection
of marks, since the lengths of the exceptional intervals
are summable for every positive rational $\lambda$.
With polynomially related consecutive times one may take
$\tau=0$ by the gap from $u_i=2$.

Here and below the comparison with actual changes of vacuum
data uses the following result of \articlelink{\cite[Theorem A and
Proposition 17.1]{Terminal}}{Theorem~\ref{t:prediction} and Proposition~\ref{p:horizon}}. For each mark with the stated
margin and at a sufficiently large fixed Sobolev order,
\begin{equation}\label{e:comparison}
       \mathscr N_z(Y)=J_z(Y)+O(1)
            =\#\{j:Z_j\le Y\}+O(1),
\end{equation}
where $J_z(Y)$ counts era endings before the first attainment
of $V=Y$ on the reference curve. The upper bound can be
realized on a finite list by one change giving each mark
a last transition. Indeed the lower comparison uses
\eqref{e:rate-margin}, and the construction for the upper bound
counts even the subsequent strong transitions. The second
equality follows by bounding $V$ by $T+O(\log t)$ on either
side and using the bounded number of ends with depth in
$[Y/2,2Y]$ from \articlelink{\cite[Lemma 6.1]{Terminal}}{Lemma~\ref{l:count}}. The estimates
on $Z_j$ below hold for every $\tau$, including when the
margin is unavailable.
\section{How fast can eras recur?}\label{s:lower}

The square of the denominator gives a lower bound for
depth on a logarithmic scale. We first prove enough of
this estimate to determine the fastest possible prediction
rate. This allows a cutoff in one factor of each complete
quotient. Section~\ref{s:winding} removes the cutoff.

\begin{theorem}\label{t:truncated}
For every $A>1$ and $\epsilon>0$, on every regular oscillatory
tail and all sufficiently late strings of eras,
\begin{equation}\label{e:truncated}
 \frac{Z_{j+n}}{Z_j}\ge c_\epsilon e^{-\epsilon n}
            \prod_{l=j+1}^{j+n}U_l\min(U_l,A).
\end{equation}
The threshold may depend on $A,\epsilon$ and the tail, and
the estimate is uniform in the length $n$.
\end{theorem}

\subsection{Two rows on the same ball}

Put $w_i=q_i(u_i^2+u_i+1)$, the incoming free value of $h$.
We have
\[
       w-w^+=2qu,\qquad w^+\ge w/3 .
\]
Let $W_j$ denote $w_i$ at the last center of era $j$. By
\eqref{e:rate-bkl}, $q$ is divided by $U_{j+1}^2$ in passing
to the next era. Since $1<u_i<2$ at an ending,
\begin{equation}\label{e:rate-weights}
      \frac37\prod_{l=j+1}^{j+n}U_l^2
        \ \le\ \frac{W_j}{W_{j+n}}\
        \le\ \frac73\prod_{l=j+1}^{j+n}U_l^2 .
\end{equation}

Starting at the last center of an era, with depth $R$,
stop at depth $2R$ or at the second subsequent center,
whichever comes first. At this time $s$,
\begin{equation}\label{e:rate-start}
                     m(s)\ge c_*R .
\end{equation}
This is the contraction after an era ending in the proof
of \articlelink{\cite[Lemma 6.1]{Terminal}}{Lemma~\ref{l:count}}. At depth $2R$ use \articlelink{(6.2)
there}{\eqref{e:ending-after}}. In the other case the three active axes are mutually
orthogonal up to $\cE$ by the reciprocal branch, since
all times with depth in $[R,2R]$ are polynomially related.
If $m$ stays below $\kappa R$ the same slow direction in
\eqref{e:rate-slow} is nearly perpendicular to all three by
\eqref{e:rate-model} and \eqref{e:rate-gaps}, a contradiction.

\begin{lemma}\label{l:bounded}
Fix $B,N_0$ positive integers. If $1\le n\le N_0$ and
$d_{j+1},\ldots,d_{j+n}\le B$, then eventually
\begin{equation}\label{e:block}
                  W_{j+n} Z_{j+n}\ge c_0 W_j Z_j
\end{equation}
with $c_0>0$ independent of $B,N_0$.
\end{lemma}

\begin{proof}
Take $R=Z_j$. We need only consider $Z_{j+n}\le R W_j/W_{j+n}$,
so the depths lie in $[R,C_{B,N_0}R]$. Skip the first
two flights. If there are no more, use $w^+\ge w/3$.
Otherwise $m\ge c_*R$ by \eqref{e:rate-start}. Use a single
interior ball of radius $e^{-o(R)}$ for the rest of the
string. All fixed spatial derivatives of $W,D,H$ cost
$e^{o(R)}$ by \eqref{e:rate-tube}. Every unit linear combination
of the speed rows has length between $e^{-C_{B,N_0}'R}$
and $e^{-cR}$, by the determinant and the speed bound.
The upper bound has $c$ independent of the two integers.

At each center use the actual eigenframe of $k$ in the
order of \eqref{e:rate-model}. Let $a_1,a_2,a_3$ be the suprema
of the lengths of the three rows of $D$ on this ball.
Introduce
\begin{equation}\label{e:loweraction}
            X=-\log a_3,\qquad Y=-\log a_2,\qquad
                        F=q(Y+u^2 X).
\end{equation}
The active bracket gives $a_1\le e^{o(R)}a_2a_3$ as in
\articlelink{\cite[(16.4)]{OI}}{\eqref{e:twoends}}. Thus by the determinant
\begin{equation}\label{e:XY}
             X,Y\ge cR,\qquad X+Y\le S+o(R).
\end{equation}
The suprema need not be attained at the same point.

At the right center temporarily retain the old order,
denoting these suprema by $a_l(\Delta)$. Put
\[
        \rho=\frac{a_1(\Delta)}
               {a_2a_3\exp(-q(u-1)^2\Delta)},\qquad r=-\log\rho.
\]
The two endpoint estimate \articlelink{\cite[Lemma 16.1]{OI}}{Lemma~\ref{l:twoends}} gives
\begin{equation}\label{e:rows}
 \begin{aligned}
      &r\ge-o(R),\qquad 2(L-X)\ge r-o(R),\\
      X'&:=-\log a_3(\Delta)=X+q\Delta+O(1),\\
      Y'&:=-\log a_1(\Delta)=Y+X+(u-1)L+r.
 \end{aligned}
\end{equation}
Indeed times and inverse spectral gaps cost powers of $R$,
and the integral of the positive velocity is $O_{B,N_0}(R)$.
In the notation of that lemma $\rho\le e^{o(R)}$ and
$\rho a_3^2 e^{2L}\ge e^{-o(R)}$. The third row is its
diagonal propagation plus an exponentially small error
in units of $a_3 e^{-q\Delta}$. The diagonal factor is
comparable to $e^{-q\Delta}$, so evaluation near the
initial maximum gives the lower estimate on its supremum.
All these comparisons precede any selection of a point
near several maxima.

On the subtraction branch $(X^+,Y^+)=(X',Y')$, and on
the reciprocal branch $(X^+,Y^+)=(Y',X')$. In both cases
\begin{equation}\label{e:increase}
 \begin{aligned}
           F^+&=q(Y'+(u-1)^2 X'),\\
        (F^+-F)/q&=2(u-1)(L-X)+r+O((u-1)^2)\ge-o(R).
 \end{aligned}
\end{equation}
Here $u\le B+1$. The lower bound on $X$ controls the
relative loss on at most $BN_0$ steps. At the starting
center $F\ge c w R/3\ge c W_j R/27$. At the last center
$F\le W_{j+n}(Z_{j+n}+o(R))$ by \eqref{e:XY}.
This proves the lemma.
\end{proof}

\subsection{The first half of a long era}

\begin{lemma}\label{l:long}
Along any sequence with $j\to\infty$, $U=U_{j+1}\to\infty$,
\begin{equation}\label{e:rate-long}
                 Z_{j+1}/(Z_j U)\longrightarrow\infty .
\end{equation}
\end{lemma}

\begin{proof}
Suppose $R=Z_j$ and $Z_{j+1}\le M R U$ for a fixed $M$.
By \eqref{e:rate-gaps} at the end of era $j$, $U$ costs at most
a power of $R$, since the last $u$ there is $1+1/U$.
All times through the next era are bounded by a power of $R$.

Use the time $s$ in \eqref{e:rate-start}, and stop at center
$\lfloor U/2\rfloor$ of the new era. With $q$ of the new
era, in fixed Fermi axes one has throughout
\begin{equation}\label{e:half}
 \begin{gathered}
   h\asymp qU^2,\qquad G f=q f+\cE,\qquad
   G\ge (q-|\cE|)I,\qquad G|_{f^\perp}\ge(q+h/2)I,\\
               \|k|_{f^\perp}\|+|c|\le C q U .
 \end{gathered}
\end{equation}
Here $f$ is the third axis of the new era, retained under
each subtraction. The errors in matching polynomially many
axes are still $O(\exp(-R^\xi))$ for some $\xi>0$.
If $s$ lies before the first new transition, the preceding
central part ended at depth $R+o(R)$, and $f$ in the free
region is the old first axis. The bounds now follow directly
from \eqref{e:rate-model}.

For all times under consideration,
\begin{equation}\label{e:halfcone}
       c_* R\le m(t)\le C R+q(t-s),\qquad
                         q(t-s)\le C Z_{j+1}/U^2 .
\end{equation}
Indeed $e^{q(t-s)}D(t,o)D(s,o)^{-1}$ has bounded norm and
maps $f$ to $f+\cE$ by \eqref{e:half}. The inverse at $s$
costs at most $e^{CR}$ by $T(s)\le 2R$. The last inequality
integrates $h$. This argument applies whenever the times
through the era are bounded by a fixed power of $R$.

In the present case $\int qU\,\dd t\le C M R$ and
$m\asymp R$. We explain why the lower bound on $L$ in
\eqref{e:rows} still applies to each complete flight in
the indicated part, even if $T/R$ becomes unbounded.
Use a common ball of radius $e^{-o(R)}$. The initial
derivative bounds at $s$ cost $e^{o(R)}$, the speed is
at most $e^{-cR}$ and \eqref{e:half} holds throughout the
ball by \eqref{e:rate-tube}. The integrals of the positive
expansion, the smallest eigenvalue of $G$, the transverse
velocities and the brackets are $O_M(R)$ with spatial
suprema inside. These are precisely the bounds for the
two rapidly contracting directions in \articlelink{\cite[Proposition
14.1]{OI}}{Proposition~\ref{p:fast}}. \articlelink{Sections 15 and 16 there}{Sections~\ref{s:directions} and \ref{s:regularity-lengths}} apply to each flight
with this preliminary interval. At unbounded depth ratios
one multiplies the two fast rows by the spatial constant
$e^T$ before estimating their derivatives relative to
their suprema. The cost remains $e^{o(R)}$. The estimates
are uniform over the choice of a flight, by taking any
sequence of such choices.

Consequently $L\ge cR/2$ on each of at least $U/3$
flights, whereas their sum is at most $\int q U\,\dd t$.
This is impossible as $U\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:truncated}]
By \eqref{e:rate-weights} and Lemma~\ref{l:bounded}, each
bounded string costs a factor $c_1\in(0,1)$ in a lower
bound by the product of the $U_l^2$, independently of
$N_0,B$. Choose $N_0$ so $-\log c_1<\epsilon N_0$.
By Lemma~\ref{l:long} choose $B$ so large that every late
digit $d_l>B$ gives $Z_l/Z_{l-1}\ge A U_l/c_1$.
Divide each remaining string into blocks of length $N_0$
and a remainder. The next large digit pays the cost of
the remainder, except possibly for the very last one.
This proves \eqref{e:truncated}.
\end{proof}

\subsection{An upper bound on every prediction profile}

On any $n$ consecutive eras the product of complete quotients
is at least the Fibonacci number $F_{n+1}\ge\varphi^{n-1}$ by
\eqref{e:denom}. The same lower bound holds with each factor
truncated at $3$. Indeed apply the untruncated estimate
between successive truncations and use $3>\varphi^2$.
Thus
\begin{equation}\label{e:universal}
   \log Z_j\ge \log Q_j+j\log\varphi-o(j),\qquad
   \log(Z_{j+n}/Z_j)\ge (2\log\varphi-\epsilon)n-O_\epsilon(1)
\end{equation}
with the second inequality uniform after absorbing a finite
prefix.

Put $r_*=1/(2\log\varphi)$. By \eqref{e:comparison}, for
$P(T)=\mathscr N_z(e^T)$ and every $\delta>0$,
\begin{equation}\label{e:univinc}
          P(T)-P(S)\le (r_*+\delta)(T-S)+C_\delta,\qquad
                          0\le S\le T .
\end{equation}
Use the depth estimate starting with the first ending above
$e^S$, leaving this one ending out of the increment. Extend
$P$ constantly below a fixed starting value. It is
nondecreasing by inclusion of the perturbation balls.
Consequently
\[
         f(T)=\inf_{0\le S\le T}
                  \{P(S)-P(0)+r_*(T-S)\}
\]
is nondecreasing, starts at zero and has Lipschitz constant
at most $r_*$. We have $P(T)=f(T)+o(T)$ by
\eqref{e:univinc}. This proves the universal assertion
about profiles, including for digits with no limiting
frequencies.

\subsection{The sizes of the two rows}

Two elementary facts about the cone will be useful
even when $S_i$ is much larger than $m_i=m(t_i)$.
First, for a fixed unit covector $v$ write $f=Dv/|Dv|$,
$m_v=-\log|Dv|$. Then
\begin{equation}\label{e:concavespeed}
   m_v'=f^tG f,\qquad
   m_v''=f^tG'f-2|(I-ff^t)G f|^2\le\cE(t),
\end{equation}
since $G'=-n^2+\cE$ by the equations and the models.
It follows by integration from $t/2$ that
$t m_v'(t)\lesssim m_v(t)$.

Second, on any interior cube of the tube containing $o$,
the inactive depths of \eqref{e:loweraction} satisfy
\begin{equation}\label{e:twoaxisdepths}
            \min(X_i,Y_i)\asymp m_i,\qquad
            \max(X_i,Y_i)\asymp S_i.
\end{equation}
For $m_i\gtrsim S_i$ use the speed and determinant.
Otherwise pass to $m_i=o(S_i)$. Throughout the cube
at $t_i$ the top left singular vector $e$ agrees to
$O(e^{-c S_i})$ with an actual eigenline of $G$.
Indeed differentiating the eigenvector equation for
$DD^t$ and using \eqref{e:rate-slow} gives
$|(I-ee^t)Ge|\le |e'|$, and the gaps have inverse
power bounds. The line is inactive by the bound on
$e^t B e$, and is the same choice throughout the cube.
The other rows are $O(e^{-c S_i})$ by the singular
value product bound. Either inactive line must be
allowed after a reciprocal step.

\subsection{Spatial orders from a single slice}

To make the cost of the comparison of two eras summable
we shall use spatial derivatives of increasing order.
The required orders depend on the growth of derivatives
on just one disc.

\begin{proposition}\label{p:powersmooth}
On a sufficiently late fixed slice of the tube put
\[
          M_l=3+\max_{k\le l}\|\partial^k(W,D)\|_\infty .
\]
There is $\chi>0$ such that on a narrower tube
\begin{equation}\label{e:powersmooth}
   \max_{k\le l}|\partial^k(W,D)|\le e^{CT}
        \quad\text{if}\quad
          l\le T^\chi,\qquad \log M_{l+2}\le\sqrt T .
\end{equation}
In particular one can take a positive power of $T$
for $l$ if $\log M_l$ grows at most polynomially,
as for Gevrey fields. Under
\begin{equation}\label{e:slicelog}
              \sum_{n\ge0}2^{-n}\log\log M_{2^n}<\infty
\end{equation}
one can choose orders $J_j$ valid throughout
$Z_j\le T\le Z_{j+1}$ with $\sum_j 1/J_j<\infty$.
\end{proposition}

Indeed take the largest admissible $l$ at $T=Z_j$.
Then
\[
       \frac1{J_j}\lesssim Z_j^{-\chi}
          +\sum_{\{n:\log M_{2^n}>\sqrt{Z_j}\}}2^{-n}.
\]
For each $n$ there are at most $C(1+\log\log M_{2^n})$
such $j$ by \eqref{e:universal}. This proves the last
claim from \eqref{e:powersmooth}.

\begin{proof}[Proof of \eqref{e:powersmooth}]
Use the symmetric system
\articlelink{of \cite[Section 2]{OI}}{\eqref{e:regularity-sym}},
with matrices linear in $D$ and reaction quadratic in $W$,
together with $D'=-GD$. Work on cubes of radius
$b=\exp(-m^{\theta'})$, $\theta<\theta'<1$.
Their boundaries retreat faster than the light speed
by \eqref{e:rate-tube}, since $m'\gtrsim t^{-C}$ almost
everywhere. Write $Y_j(F)$ for the spatial $L^2$ norm of
the ordered derivatives of order $j$ of $F$, and $Y_j$ for
this norm of $(W,D)$ in the symmetric inner product.
Fix a terminal depth $V$, take $l$ maximal in
\eqref{e:powersmooth} there and put $p=l+2$.
All choices below allow $\chi$ sufficiently small,
independently of $V$.

\subsection*{The earlier part}
Let $a$ be the initial time. For $a\le v\le s$ we have
on the cube at $s$
\begin{equation}\label{e:pastgrad}
        |D(v)\partial W(s)|\le
                 e^{C(T(s)-T(v))}\,|\cE(s)|.
\end{equation}
Apply \eqref{e:rate-tube} at $s$. Going back to $v$
in the first factor costs at most
$\exp(C(T(s)-T(v))+O(1))$ by $D'=-GD$.

For $j\ge6$ let $L_j$ be the sum of the norms of the
products with both derivative orders below $j$ in the
differentiated equations, including their coefficients.
We have
\[
        L_j\le e^{C(j+T)}
           \sum_{\substack{i,k<j\\i+k\le j+3}}Y_iY_k .
\]
Put the factor of lower order in supremum by two
more derivatives, using the scaled Sobolev inequality.
The only difficult top term in the energy is
$\partial^j D(s)\partial W(s)$. In the equation for
$\partial^j D$ use the contractive propagator. By
\eqref{e:pastgrad} the norm of this term is at most
\[
   e^{CT(s)}\left(Y_j(a)+\int_a^s L_j(v)\,\dd v\right)
   +C|\cE(s)|\int_a^s e^{C(T(s)-T(v))} Y_j(v)\,\dd v .
\]
The last integral comes from $(\partial^j G)D$.
All other top terms cost $C(h+j|\cE|)Y_j$, including
the principal divergence. Thus up to $T=\sqrt V$,
\[
     \sup Y_j\le e^{C(j+\sqrt V)}
                       (1+Y_j(a)+\sup L_j).
\]
Indeed apply Gronwall to the running maximum of
$e^{-K T}Y_j$ with $K$ larger than the constant in
the integral. Its coefficient from that integral is
at most $Cs|\cE(s)|$.

Iterate to order five, where \eqref{e:rate-tube} applies.
Every product obtained has at most $j$ final factors,
since the weights $\max(1,i-4)$ of its two factors
at each division add to at most the parent weight.
Taking maxima and including the number of terms in the
exponential therefore gives
\[
     \log Y_*\lesssim p(\sqrt V+p+\log M_p)=o(V),\qquad
           Y_*=1+\max_{j\le p}\sup_{T\le\sqrt V} Y_j .
\]

\subsection*{Uniform growth at the higher orders}
For $\sqrt V\le T\le V$ use the bound
$Y_j\le\Lambda=Y_* e^{K T}$ through order $p$, with
$K$ a sufficiently large absolute constant. We justify
it by continuity. In the interpolation inequality
\articlelink{of \cite[Section 7]{OI}}{\eqref{e:coordGN}}
on a cube,
\[
 \|\partial^i F\|_{2j/i}
   \le C_j\|F\|_\infty^{1-i/j}
           (Y_j(F)+b^{-j}\|F\|_2)^{i/j},
\]
we can take $C_j\le e^{Cj\log(2+j)}$. Indeed in the
averaged Taylor proof use a subcube containing the
point. Each derivative of a polynomial of degree $j$
on the unit cube costs $C(1+j)^3$ in supremum. Indeed
on each line use the Chebyshev expansion, whose
coefficients are bounded by twice the supremum and
whose basis has first derivatives bounded by $j^2$
on $[-1,1]$. Thus the absolute mean controls the
maximum at cost $C(1+j)^9$.
The integrated remainder costs at most $C^j$ by
dilation about the point.

On this range $b^{-p}=e^{o(T)}$. Factors up to
$e^{C p^2\log V}$ can be absorbed by the stretched
exponential errors below, by taking $\chi$ small.
These factors include the constants in the chain
rule for a simple spectral projection with inverse
power gap. Indeed each matrix derivative of order $i$
costs at most $i! V^{C i}$, and the powers of the
highest norms in each interpolated product add to one.

We give the details of the commutator estimate
\articlelink{of \cite[Section 10]{OI}}{\eqref{e:topcomm}}
that ensure this dependence on $p$. At time $s$ write
$T=T(s)$, $m=m(s)$. First
\[
            Y_j(D)(s)\le e^{-cm}\Lambda(s).
\]
Use contraction in the differentiated equation.
After subtracting a spatial constant from $G$ for
intermediate products, interpolation bounds the source by
$C_j(\osc G\,Y_j(D)+e^{-cm}\Lambda)$.
Integrate from $\sqrt V$, using
$m(s)-m(v)\le C(T(s)-T(v))$. If $m\ge\kappa T$
for fixed small $\kappa$, interpolation on the first
derivatives of $W,D$ now gives
\begin{equation}\label{e:quantenergy}
   \|[\partial^j,D\partial]W\|_2\le |\cE(s)|\Lambda(s).
\end{equation}
Here $\partial W$ costs $e^{o(T)}$ and $\partial D$
is exponentially small in $m$.

For $m<\kappa T$ use the simple top direction $e$ on
the last half in depth, and put $g=e^tGe$, $X=e^tD$.
We record why
\[
          |\partial e|+|\partial g|\le e^{o(m)}
\]
throughout this half. Start instead at depth $A m$
with $A$ a sufficiently large fixed constant and
$A\kappa$ small. On this whole interval
$\|(I-ee^t)D\|+|e'|+|(I-ee^t)Ge|$ is exponentially
small in the current depth, through four spatial
derivatives by
\articlelink{\cite[Lemma 8.1]{OI}}{\eqref{e:long}}.
Indeed $m_x\le C m$ and the fixed order bounds in
\eqref{e:rate-tube} allow arbitrarily small exponents.
At some depth between $A m$ and $2A m$ one has
$g\le h/8$ at $o$ since $\int g\le m$ there.
The corresponding eigenline of $G$ has gap at least
$c h$ by the model. It agrees with $e$ up to exponential
errors on the cube by continuity and the same gap.
Thus $e$ has derivatives through order four bounded by
$e^{o(m)}$ there, and afterwards by integrating $e'$.
For $g$ use
\articlelink{\cite[Section 9]{OI}}{\eqref{e:area}},
\[
   g'=-X r-r^2+O(e^{-c T(v)}),\qquad r=\Div_\alpha X ,
\]
with one derivative on the error at time $v$.
The differentiated right side costs $e^{o(m)}$
by \eqref{e:rate-tube}. This proves the claim.

Choose $v$ with $T/2\le T(v)\le 3T/4$ and the same
gap, again by $\int g\le m$. Write $f$ for this
eigenvector, $P$ for the propagator of $-G$ from $v$,
and $\lambda=\int_v^\cdot g(\tau,o)\,\dd\tau$.
Factor on the final cube
\[
 \begin{aligned}
     D&=B_1 R+\mathcal R,\qquad
        B_1=e^\lambda P f,\qquad R=e^{-\lambda} f^t D(v),\\
     \mathcal R&=P(I-ff^t)D(v).
 \end{aligned}
\]
Here $|B_1|\asymp1$ and $|\partial B_1|\le e^{o(m)}$.
Indeed compare it with
$e\exp(\lambda-\int_v^\cdot g(\tau,x)\,\dd\tau)$.
The exponent is $\cE(s)$ by the oscillation of $G$
and the gap at $v$, integrating $e'$ afterwards.
The initial discrepancy and residual are exponentially
small in $T$ through first order, absorbing the cost
$e^{m+o(T)}$ of the normalized propagator and its
derivative. At the final time
$\|R\|_{C^1}\le e^{-cm}$ by
$\lambda=m-m(v)$, and $\|\mathcal R\|_{C^1}\le e^{-cT}$.
With $C_p^*=\exp(Cp^2\log V)$ we also have
\[
 \begin{aligned}
   Y_j(R)&\le C_p^*\Lambda(v),\qquad
   Y_j(B_1)\le C_p^*\Lambda(s),\qquad
   Y_j(\mathcal R)\le e^{-cT}\Lambda(s).
 \end{aligned}
\]
Use the projection bound at $v$ and the same
interpolation as for $Y_j(D)$, allowing growth
$\lambda'\le C h$ for $B_1$. For $\mathcal R$ the
undifferentiated factor is exponentially small and
$\Lambda(v)/\Lambda(s)\le e^{-KT/4}$.

This gives \eqref{e:quantenergy} for $\mathcal R$
and $R$ separately by interpolation on first derivatives.
For the remaining term $[\partial^j,B_1]Z$ with
$Z=R\partial W$, one has $\|Z\|_\infty=|\cE(s)|$ from
$D\partial W$, and
\[
       Y_{j-1}(Z)\le C_j\big(e^{-cm}\Lambda(s)
                           +Y_j(R)+e^{o(T)}\big)
\]
by interpolation at order $j$. Interpolation on
$\partial B_1,Z$ at order $j-1$ now proves
\eqref{e:quantenergy}.

The energy gives $Y_j'\le C hY_j+|\cE|\Lambda$
with $C$ independent of $p$. For intermediate reaction
products interpolate on $W-W(t,o)$ and $D$.
Division by $\Lambda$ closes the estimate for large
$K$. Pointwise Sobolev bounds with two extra orders
prove \eqref{e:powersmooth}.
\end{proof}
\section{The transverse coframe through a long era}\label{s:winding}

A single flight has a minimum length even deep in an era,
where the depth can be much greater than the logarithm
of the inverse light speed.

\begin{proposition}\label{p:length}
On every regular oscillatory tail, given $C_0<\infty$,
late adjacent centers $\tau,\sigma$ with
$m(\sigma)\le C_0m(\tau)$ satisfy
\begin{equation}\label{e:rate-spacing}
                    p(\sigma-\tau)\ge c\,m(\tau)
\end{equation}
for some $c>0$.
\end{proposition}

We follow two transverse lengths along the direction of
fastest propagation. Each active coframe row turns in a
definite sense on its own slice. Its angle can make only
polynomially many turns on a path of exponential optical
length. To pass this information between slices we use
a current of the vacuum polarization equations. Its flux
through a transition measures the square of a length, and
its flux between transitions measures a product of lengths.
The two measurements will impose the same integral bound
throughout a string of flights.

\subsection{Reduction to two alternating axes}

Suppose along a sequence that $M=m(\tau)\to\infty$,
$m(\sigma)\le C_0 M$ and $p(\sigma-\tau)=o(M)$.
All times up to $\sigma$ are bounded by a power of $M$.
Write $\cE$ for $O(\exp(-M^\xi))$ with $\xi>0$ allowed to
decrease, and $E$ for $O(\exp(-cM))$ with $c>0$ also
allowed to decrease.

If $T(\tau)=O(M)$ we can use \eqref{e:rows} on just
this flight. On a common ball of radius $e^{-o(M)}$ the
speed is at most $e^{-cM}$ and the integrated positive
expansion is $O(M)$. If $T(\sigma)/M\to\infty$, the incoming
parameter at $\sigma$ tends to infinity by \eqref{e:rate-flight}.
After the left central part we then have the single slow
axis of the incoming model and the integral bounds of
\articlelink{\cite[Section 14]{OI}}{Proposition~\ref{p:fast}}
as in Lemma~\ref{l:long}. In either case \eqref{e:rows}
gives $p(\sigma-\tau)\gtrsim M$. Pass therefore to a sequence
with $T(\tau)/M\to\infty$.

On $KM\le T\le T(\sigma)$ with $K$ large and fixed,
$m_x\le C M$ on the common inner tube. The top left
singular vector $e$ changes by at most $E$ by
\eqref{e:rate-slow}. In the axes at $\tau$ it is perpendicular
up to $\cE$ to the first two directions by applying that
estimate to the two active brackets. Choose $e=e_3+\cE$.
All centers in this interval have alternating first and
second active axes. Indeed a reciprocal step followed by
another step would give three distinct active axes.
The errors of matching even polynomially many sets of
axes are $\cE$ by \eqref{e:rate-gaps}.

Put $q=q(\tau)$. From depth $2KM$ to $\sigma$ we have
\begin{equation}\label{e:commonq}
      m_x'=e^tG e=q+\cE,\qquad k_{11}+k_{22}=-q+\cE .
\end{equation}
These follow from \eqref{e:rate-model}, also on the incoming
half at $\sigma$ if the last step is reciprocal. A central
part with center before depth $KM$ ends before
$2KM$. In the free part use the axes of the next center.

We select consecutive centers $t_1,\ldots,t_{n+1}$ ending
with $t_n=\tau$, $t_{n+1}=\sigma$. Write
\[
    \omega_i=q_i u_i,\qquad
    \omega_{i+1}=\omega_i-q,\qquad
    \rho_i=(\omega_i+\omega_{i+1})/2,\qquad
    \Delta_i=t_{i+1}-t_i .
\]
In particular $\omega_{n+1}=p$, and only this last
frequency can be smaller than $q$. We use one of the
following two beginnings, with a fixed $\lambda>0$.
\begin{enumerate}
\item[(i)] $a=t_1$ and $m(t_1)\le(1-\lambda)M$.
\item[(ii)] $a=t_0=t_1-\lambda M/\omega_1$ is in the
free interval preceding $t_1$, with at least the same
length of flight available before $t_0$. Write
$\rho_0=\omega_1+q/2$ and $\Delta_0=t_1-t_0$.
\end{enumerate}
In both cases we require $m(a)\ge M/2$ and
$T(a)/M\to\infty$.

Here is the selection. Let $s$ have depth $2KM$.
If $m(s)\le(1-2\lambda)M$, with $\lambda<1/4$, start
looking for a center when $m=(1-3\lambda/2)M$. The depth
there divided by $M$ tends to infinity. Indeed at any
time of bounded depth ratio between $s$ and $\tau$ the
next incoming parameter tends to infinity, since otherwise
$h\lesssim q$ up to $\tau$ and $q(\tau-s)\le M+O(1)$.
Up to such a time $h/q$ tends uniformly to infinity
by the subtraction rule. Thus the increase of $m$ up to
that time is $o(M)$. The first center found gives (i),
or the excess wait before it gives (ii) by
\eqref{e:commonq}, decreasing $\lambda$.

It remains to consider $m(s)=M+o(M)$. If the wait
from $s$ to the first center, multiplied by its incoming
frequency, is bounded below by a positive multiple of
$M$, take (ii). The depth at the cut is then much greater
than $M$ since the incoming parameter tends to infinity.
Otherwise pass to a subsequence on which this product
is $o(M)$. The first complete flight starting there has
$L\gtrsim M$. Indeed if $L=o(M)$ the bounds \eqref{e:half}
apply from $s$ through this flight, with the first incoming
parameter in place of $U$, and $\int qU\,\dd t=O(M)$.
The argument following \eqref{e:halfcone} gives
\eqref{e:rows} with $R=M$. This first flight therefore
precedes the one under test. Cut inside it to obtain (ii).
In all uses of (ii) we leave room on both sides of $t_0$
by taking $\lambda$ smaller if needed.

\subsection{One path on all the slices}

Let $X_t=e^t D$ on the slice $t$, where the superscript on
$e$ denotes transpose. Define
\[
 X=|X_a|\,X_\sigma/|X_\sigma|,\qquad
 b=|X_t|/|X_a|=(1+\cE)e^{-q(t-a)},\qquad b_i=e^{-q(t_i-a)} .
\]
The choice of the direction at the \emph{last} time gives,
on $[a,\sigma]$,
\begin{equation}\label{e:pairedrows}
    \|X_t-b X\|_{C^1}\le e^{-cT(t)},\qquad
              |\partial X|=E,\qquad e^{-CM}\le b\le 1 .
\end{equation}
In fact the top right singular vector changes at rate
$O(e^{-cT})$. In singular axes the mixed entries of
$(D^tD)'=-2D^tG D$ contain the smaller singular value,
whose ratio to the largest is $O(e^{-2T/3+CM})$.
Integrate from $t$ to $\sigma$. Every fixed spatial
derivative of the singular directions and $b^{\pm1}$
costs at most $e^{C_j M}$ by the gap and
\eqref{e:rate-tube}. Interpolation gives the first
derivative estimate on a slightly smaller ball.
For the second assertion take $t=a$ and use
$|\partial X_a|\le C|\partial D(a)|$.

In a ball of radius $e^{-m(a)+\eta M}$ about $o$, with
small fixed $\eta>0$, $X$ differs from $X(o)$ by
$e^{-m(a)}E$. Follow $X$ from $o$ for
$0\le s\le e^{\delta M}$, with $0<\delta<\eta$ sufficiently
small. Transport two oriented orthonormal columns in the
plane perpendicular to $X(o)$ by the differential of the
flow. The columns $P(s)$ differ from $P(0)$ by $E$.
All subsequent spatial derivatives in $s$ refer to this path.

Rotate by a smooth function of $e$, close to the identity,
to make the third speed row $X_t$. In this frame put
\[
     V=\frac{\Omega_\perp P}{\sqrt{\det(\Omega_\perp P)}} ,
\]
using the two transverse coframe rows. The determinant
in the denominator is $\alpha X_t$ paired with the cross
product of the columns and is at least $e^{-CM}$.
In the next formulas the brackets include the derivatives
of the rotation. Define
\[
  U=(k_{\perp\perp})_{\rm tf},\qquad
  (c_{B3A})_{A,B=1,2}=S+K_1+\tfrac12 d I,\qquad
                      d=\Div_\alpha X_t ,
\]
where $U,S$ are symmetric and trace free and $K_1$ is
skew. The terms differentiating the rotation cost $E$ since
$|X_t||\partial e|\le C|\partial D|$. We will use
\begin{equation}\label{e:transversepair}
 \begin{aligned}
    \partial_t V&=(U+O(e^{-cT}))V,\\
    b\partial_s V&=(S+K_1+O(e^{-cT}))V,\\
    \partial_t U&=X_t S-[K_1,S]+d S+O(e^{-cT}).
 \end{aligned}
\end{equation}

To verify the errors, first note that $\Omega$ and its
first spatial derivatives cost $e^{o(T)}$. At each point
fix a unit covector $\zeta$ attaining the top speed at
the time in question. Along the preceding vertical write
$f=D\zeta/|D\zeta|$. Then
\[
    \int^t f^tG f\,\dd r=O(M),\qquad
        |k+hff^t|^2\le 2h f^tG f+\cE(r).
\]
The first identity follows by integrating $-(\log|D\zeta|)'$.
The second uses $|k|^2\le h^2+\cE(r)$ in the running
time $r$ by the models and the scalar constraint.
The integral of $(\lambda_{\max} k)_+$ is $O(\sqrt{TM})$
by Cauchy--Schwarz. Use $\Omega'=k\Omega$ and its first
derivative with \eqref{e:rate-tube}. The same subexponential
bound holds after rotation and for $V^{\pm1}$.

The rotation in time costs $O(e^{-cT})$ by
\eqref{e:rate-slow}. The third coframe row is
$N X_t/|X_t|^2$, giving the first equation in
\eqref{e:transversepair}. For the second one the transported
columns give the Lie derivative along $X$. Replace $bX$
by $X_t$ using \eqref{e:pairedrows}. The term differentiating
$b$ costs $O(e^{-cT})$ since the transverse coframe
annihilates $X_t$. Now
$\mathcal L_{X_t}\Omega_A=\sum_B c_{B3A}\Omega_B$.
In both equations the determinant normalization removes
the trace.

The third equation is the polarization equation
\articlelink{\cite[Section 9]{OI}}{\eqref{e:polar}}
with transverse symmetric bracket $-S$. Indeed the
transverse speeds and the third coframe row with their
first two derivatives are $O(e^{-cT})$ by the singular gap
and interpolation. Thus $A_A,c_{A33},c_{AB3},c_{ABC}$
have that bound also after one frame derivative.
Use the bracket of the speed rows paired with $X_t$
and the divergences of the transverse speeds.
In the spatial Ricci tensor the remaining connection
entries up to skew symmetry are
$\Gamma_{A3B}=S_{AB}+d\delta_{AB}/2$ and
$\Gamma_{3AB}=(K_1)_{AB}$. The terms with $A_3$ cancel
against the lapse Hessian, giving the stated equation.

Fix a unit column $v$, write $w=Vv$, and use the oriented
area $[u,v]=\det(u,v)$ for columns. With
\[
                   J=[w,Uw],\qquad F=[w,Sw]
\]
we obtain the current identity
\begin{equation}\label{e:polarcurrent}
              \partial_t J=\partial_s(bF)+b E |w|^2 .
\end{equation}
In fact $U^2,S^2$ are scalar and the commutator in
\eqref{e:transversepair} accounts for the rotation of
$w$ in the spatial derivative. Use
$d=\partial_s b+b\Div_\alpha X+O(e^{-cT})$ and
$\Div_\alpha X=E$. Here and below $e^{-cT}$ absorbs
every fixed power of $b^{-1}$.

\subsection{Turning on a spatial interval}

Let $a_i$ be the row of $V(t_i)$ on the active axis,
using the fixed alternating order of the model, and
$\epsilon_i$ the sign in \eqref{e:rate-model}. Then
\begin{equation}\label{e:turn}
        \gamma_i=\det(a_i,\partial_s a_i)
            =(1+\cE)\frac{2\epsilon_i\omega_i}{b_i}.
\end{equation}
Indeed the corresponding off-diagonal entry in the
spatial equation is $B_{11}$ for the first row and
$-B_{22}$ for the second. Write $x_i=a_i v$. We claim
that on a single interval of length at least
$e^{\delta M/2}$,
\begin{equation}\label{e:smallprojection}
    x_i\ne0,\qquad
        |w_{\rm inactive}(t_i)|\le|\cE|\,|x_i|
                    \qquad(1\le i\le n+1),
\end{equation}
where the inactive component refers to the other transverse
axis.

For this, a continuous lift of the angle of each row
has oscillation at most polynomial in $M$. To see it,
use the first two \emph{unrotated} coframe rows evaluated
on $P(0)$, giving a matrix $V_0$ on the ball. Its
determinant is at least $e^{-CM}$ all the way back to
$T=KM$. Indeed the right singular direction stays close
to $X(o)/|X(o)|$ and $e=e_3+\cE$. Also
$\|\Omega\|\le C\|V_0\|$ by perpendicularity of the
rotated transverse rows to $X_t$ and the formula for the
third coframe row. For a two by two matrix $B$ put
\[
    Z(B)=B_{11}+B_{22}+i(B_{12}-B_{21}),\qquad
       |Z(B)|^2=\|B\|_{\rm F}^2+2\det B .
\]
Its argument for positive determinant is the angle of
the first row of the orthogonal polar factor. At $T=KM$
all fixed spatial derivatives of $\Omega=\alpha e^H
\operatorname{cof}D$ cost at most $e^{KM+o(M)}$.
Approximate $Z(V_0)$ on the ball by a Taylor polynomial
of sufficiently large fixed degree. Since $m(a)\ge M/2$
the error is less than half its minimum modulus. The
argument of the polynomial along any radius varies by
at most $\pi$ times its degree by factorization in one
variable. In time the argument of $Z(V_0)$ changes at
rate at most $Ch$ by $\Omega'=k\Omega$. At each $t_i$
using the rotated rows and $P(s)$ changes this lift by
a bounded amount, by relative closeness in matrix norm.
Each row makes angle less than $\pi/2$ with its own
polar row. This proves the claim about lifts.

By \eqref{e:turn} each lift is monotone. Thus all the
$x_i$ for $1\le i\le n+1$ together have only polynomially
many zeros. Take a long interval avoiding them and put
$z=w_{\rm inactive}(t_i)/x_i$. With the appropriate
row sign, \eqref{e:transversepair} gives
\[
    b_i\partial_s z=\cE+\cE z+
                     (\pm 2\omega_i+\cE)z^2 .
\]
Outside a range $|z|\le e^{-M^{\xi'}}$ for sufficiently
small $\xi'>0$, the quadratic term controls both sign
and magnitude. Integration of $1/z$ in the direction
of growth would give a pole within
$C b_i e^{M^{\xi'}}/\omega_i$.
Trim the ends of the interval to obtain
\eqref{e:smallprojection}. In particular $|\log |x_i||$
is polynomially bounded by the bounds for $V^{\pm1}$.

\subsection{Two measurements of the same lengths}

Take $v^\perp$ with $\det(v,v^\perp)=1$. For every flight
put
\[
    \ell_i=\det(a_i,a_{i+1}),\qquad
    \Phi_i=\frac{a_{i+1}v^\perp}{x_{i+1}}
             -\frac{a_i v^\perp}{x_i}
          =\frac{\ell_i}{x_i x_{i+1}} .
\]
In case (ii) take $a_0$ to be the other row at $t_0$
relative to the active axis at $t_1$. Use the same
definitions for $i=0$ wherever $x_0\ne0$.
The row at $t_0$ has $|\gamma_0|\le C$.
We have
\begin{equation}\label{e:slopedifference}
  |\ell_i|\asymp e^{\rho_i\Delta_i},\qquad
     \partial_s\Phi_i=\frac{\gamma_{i+1}}{x_{i+1}^2}
                          -\frac{\gamma_i}{x_i^2}.
\end{equation}
For the first estimate use the time equation in
\eqref{e:transversepair}. In the two successive active
axes the free matrix is $\diag(-\rho_i,\rho_i)$.
The two half transitions change either integrated diagonal
entry by $O(1)$ and the off-diagonal entries are $\cE$.
The propagator divided by $e^{\rho_i\Delta_i}$ thus has
second diagonal entry of modulus comparable to one.
Indeed the normalized diagonal propagators are bounded
on all subintervals, so variation of constants costs
$\cE$. The determinant follows since $\det V=1$.
The slope identity is exact.

Between $t_i$ and $t_{i+1}$ let $t_i^*(s)$ be the time
when the two components of $w$ have equal modulus.
In case (ii) use the same rule on the initial partial
flight, taking $t_0^*=t_0$ if there is no such time.
Define the fluxes
\[
 J_i=\big(J+b F\,\partial_s t_i^*\big)(t_i^*,s),
 \qquad I_i=\int_{t_{i-1}^*}^{t_i^*} b F\,\dd t .
\]
Here $I_i$ is used for $1\le i\le n$ in (ii), and for
$2\le i\le n$ in (i). We will show
\begin{equation}\label{e:pulseflux}
 \begin{aligned}
    I_i&=(1+\cE)\epsilon_i b_i x_i^2,\qquad
       \partial_s I_i=J_i-J_{i-1}+E |I_i|,\\
    J_i&=(1+\cE)\frac{2\rho_i x_i x_{i+1}}{\ell_i}
                                              &&(1\le i<n),\\
    J_n&=(1+o(1))\frac{2\rho_n x_n x_{n+1}}{\ell_n},\\
    J_0&=(1+\cE)\frac{2\rho_0 x_0 x_1}{\ell_0}
                        +E |I_1| &&\text{in case (ii)} .
 \end{aligned}
\end{equation}

First suppose $\omega_{n+1}/q$ is bounded below.
Each equality of moduli occurs outside
$\omega_i|t-t_i|\le M^{\xi'}$ at both adjoining centers,
decreasing $\xi'$ as needed. This follows from
\eqref{e:smallprojection} by the time equation, since the
off-diagonal entries are $\cE$ and the norm on this part
is $O(\omega_i)$. Elsewhere on the flight the diagonal
free approximation has error $\cE$. The log ratio of the
second to the first modulus in the order of the two
active axes has derivative $2\rho_i+\cE$ at equality.
This proves uniqueness, and
$b|\partial_s t_i^*|=\cE$ by the spatial equation.
The cut at $t_0$ gives a Lipschitz graph with the same
estimate almost everywhere.

At equality $J$ is $2\rho_i$ times the oriented product
of the two components, up to relative error $\cE$.
The graph term satisfies the same error bound.
To compute this product, pull back the two rows $a_i$
and $a_{i+1}$ to the graph, writing each as a row
times $V(t_i^*)$. By the same normalized propagation as
in \eqref{e:slopedifference}, backwards for the first
row and forwards for the second, these rows are multiples
of their respective coordinate rows up to relative
error $\cE$. Their determinant is $\ell_i$. Since the
components on the graph have equal modulus, the oriented
product is therefore $(1+\cE)x_i x_{i+1}/\ell_i$.
If the initial graph was cut without equality, the
component on the active axis of $t_1$ dominates all
the way back to $t_0$. Its backward decay gives
$|w(t_0)|\le C e^{-\rho_0\Delta_0}|x_1|$. Both the
flux there and the proposed main term are
$O(e^{-2\omega_1\Delta_0} b_1 x_1^2)$.

It remains to integrate across a center. The active
component $w_*$ dominates on the interval of integration.
There its logarithmic rate is
$q/2-\omega_i\tanh(2\omega_i(t-t_i))+\cE$, so
\[
       b |w_*|^2=(1+\cE)b_i x_i^2\sech(2\omega_i(t-t_i)).
\]
In the central range $\omega_i|t-t_i|\le M^{\xi'}$
the other component is $\cE$ times this component.
By \eqref{e:rate-model} the coefficient of $w_*^2$
in $F$ is $\epsilon_i\omega_i\sech(2\omega_i(t-t_i))+
\cE$. The integral of $\omega_i\sech^2(2\omega_i(t-t_i))$
on the line is one. The tails cost relative error $\cE$,
proving the formula for $I_i$. Its derivative now follows
by integrating \eqref{e:polarcurrent}.

For the only other case pass to $\omega_{n+1}/q\to0$.
The incoming half transition at the last center can now
extend to the point of equal moduli. Up to that center
the second diagonal entry there is
\[
        q/2-\omega_{n+1}\tanh(2\omega_{n+1}(t-t_{n+1}))
                         +\cE=(1+o(1))\rho_n .
\]
Also $|S|+|K_1|=o(q)$ there. Thus the crossing is still
unique, $b|\partial_s t_n^*|=o(1)$, and the estimate for
$J_n$ holds with relative error $o(1)$. The central
range about $t_n$ is unaffected. On its outgoing tail
the formula for $b|w_*|^2$ holds within constant factors
since the integrated change of diagonal rate is bounded.
This suffices for both estimates of $I_n$.

\subsection{Propagation of the integral bounds}

For $1\le i\le n$ put
\[
   \mathsf A_i=\frac{\rho_i x_{i+1}}{\epsilon_i b_i\ell_i x_i},
   \qquad \mathsf B_i=\frac{\rho_i x_i}
                   {\epsilon_{i+1} b_{i+1}\ell_i x_{i+1}} .
\]
Each of these scalar functions has constant sign on
our spatial interval. Equations \eqref{e:slopedifference}
and \eqref{e:pulseflux} give
\begin{equation}\label{e:twologarithms}
 \begin{aligned}
  \tfrac12\partial_s\log|\Phi_i|
    &=(1+\cE)\frac{\omega_{i+1}}{\rho_i}\mathsf B_i
                        -(1+\cE)\frac{\omega_i}{\rho_i}\mathsf A_i,\\
  \tfrac12\partial_s\log|I_i|
    &=(1+\cE) \mathsf A_i-(1+\cE) \mathsf B_{i-1}+E\qquad (2\le i\le n).
 \end{aligned}
\end{equation}
For $i=n$ the relative error on $\mathsf A_n$ in the second
line is replaced by $o(1)$.

On \emph{every} subinterval of length $e^{\nu M}$ for
any small fixed $\nu>0$, all these functions have the
same sign and the averages of their moduli are comparable
within polynomial factors. In fact the two logarithms in
\eqref{e:twologarithms} have polynomial bounds. Start at
the last flight with
\begin{equation}\label{e:lastproduct}
         \sqrt{|\mathsf A_n \mathsf B_n|}\asymp
               \frac{\rho_n e^{-p(\sigma-\tau)}}{b_n}
                           \ge b_n^{-1}e^{-o(M)} .
\end{equation}
At least one of the averages has this lower bound.
The first equation transfers it to the other up to
polynomial factors and forces the same sign. Apply
the second equation at $n$, then continue alternately
backwards. The frequency ratios telescope and are bounded
in product by a power of $M$. The errors $\cE$ sum to
$\cE$, and the single $o(1)$ costs a bounded factor.
The additive errors remain exponentially small after
taking averages. In particular
\begin{equation}\label{e:firstaverage}
             \operatorname{avg}|\mathsf A_1|\ge b_n^{-1}e^{-o(M)} .
\end{equation}

This already excludes beginning (i). Indeed
$b_n\le C e^{-\lambda M}$ by \eqref{e:commonq},
whereas $b_1=1$. The bound for the normalized propagator
used in \eqref{e:slopedifference} and
\eqref{e:smallprojection} give $|\mathsf A_1|\le C$.

For beginning (ii) define
\[
                 Y=\frac{\rho_0 x_0 x_1}{I_1\ell_0}.
\]
It is continuous also where $x_0=0$. Write
$\widetilde{\mathsf A}_1=(1+o(1))\mathsf A_1$ for the outgoing term
$J_1/(2I_1)$. Then
\begin{equation}\label{e:leftcurrent}
 \begin{aligned}
    \tfrac12\partial_s\log |I_1|
              &=\widetilde{\mathsf A}_1-(1+\cE)Y+E,\\
    \partial_s Y&=-2\widetilde{\mathsf A}_1 Y+
                       (q/\rho_0+\cE)Y^2+ E .
 \end{aligned}
\end{equation}
Indeed the first line follows from \eqref{e:pulseflux}.
Differentiate $Y=\rho_0/(I_1\Phi_0)$ using
\eqref{e:slopedifference}. The coefficient of $Y^2$
is $2-2\omega_1/\rho_0+\cE=q/\rho_0+\cE$.
The term from $\gamma_0$ is
$\rho_0\gamma_0 x_1^2/(I_1\ell_0^2)=E$ since
$b_1\ell_0^2\asymp e^{2\lambda M}$. A term $E Y$
is absorbed by $E+\cE Y^2$. The differentiated identity
holds through zeros by using the quotient
$x_0 x_1/\ell_0$ directly.

Reverse the parameter and the signs of $Y,\widetilde{\mathsf A}_1$
if necessary so that $\widetilde{\mathsf A}_1>0$. Since
$q/\rho_0\le2/3$, we have $(|Y|)'\le C |Y|^2+E$ almost
everywhere, with prime here denoting $\partial_s$.
Choose $\nu$ so small that the errors $E$ in
\eqref{e:leftcurrent} are $O(e^{-5\nu M})$. If at any
point with length $e^{\nu M}$ ahead we had
$|Y|\le e^{-2\nu M}$, then $|Y|\le2e^{-2\nu M}$ throughout
that following length by integration. This contradicts
the first line of \eqref{e:leftcurrent} and
\eqref{e:firstaverage}.

Thus on an interior interval of length $e^{\nu M}$,
$Y$ has fixed sign, and its logarithmic modulus is
polynomially bounded. The first line forces that sign
to be positive and the average of $Y$ to be
$(1+o(1))$ times that of $\widetilde{\mathsf A}_1$. But dividing
the second line by $Y$ and integrating gives
\[
    2\operatorname{avg}\widetilde{\mathsf A}_1
       \le (2/3+o(1))\operatorname{avg}Y+O(e^{-\nu M/2}),
\]
a contradiction. This completes the proof of
Proposition~\ref{p:length}.

\subsection{The speeds inside an era}

The coefficient of the increase in $m$ can be read more
precisely from \eqref{e:lastproduct}. This matters when
many small increases are multiplied together. Fix
$\theta<\theta'<1$ with $\theta$ from \eqref{e:rate-tube}.
For the pairs in Proposition~\ref{p:length}, write
$M=m(\tau)$ as before. If there is a time $v\le\tau$
with $T(v)/M\to\infty$ and $r=m(v)\ge M^{\theta'}$,
then eventually
\begin{equation}\label{e:recoverlength}
                   p(\sigma-\tau)\ge M-3r .
\end{equation}

Indeed suppose this fails. From $v$ onwards we have
\eqref{e:commonq}. Take $t_1$ to be the first center
at or after $v$. If $m(t_1)\le2r$, start at $a=t_1$.
Otherwise start at $a=t_0=v+r/(4q)$. This is a free time
with $\omega_1\Delta_0\ge q\Delta_0\ge r/2$, since the
central ranges can be taken with widths $o(r/q)$ here.
In both cases $r\le m(a)\le2r$.

Repeat the path argument with spatial interval of length
$e^{\delta r}$ and errors $E=O(e^{-cr})$. There is room
in the tube since $M^\theta=o(r)$. In the angle estimate
take the Taylor polynomial at $T=Kr$. The singular
directions change by $O(e^{-cr})$ between that slice and
$a$ since $m_x\lesssim r$ there. After $a$ we still have
$T/M\to\infty$, as needed in \eqref{e:transversepair}.
Now the product in \eqref{e:lastproduct} has square root
at least $e^{r-o(r)}$ by
$q(\tau-a)=M-m(a)+\cE$. Thus the same averaging on each
length $e^{\nu r}$ gives
$\operatorname{avg}|\mathsf A_1|\ge e^{r-o(r)}$.
This contradicts $|\mathsf A_1|\le C$ for the first start.
For the second, $b_1\ell_0^2\gtrsim e^r$, so the argument
of \eqref{e:leftcurrent} gives the same contradiction
as before with $r$ in place of $M$ in the error and
interval exponents. This proves \eqref{e:recoverlength}.

Number the centers within era $j+1$ from $1$ to
$d=d_{j+1}$, independently of the preceding proof. Write
$U=U_{j+1}$, $R=Z_j$, $q=q^{(j+1)}$ for the value of $q$
in this era, $u_i=U-i+1$ and $m_i=m(t_i)$.

\begin{theorem}\label{t:holder}
On every regular oscillatory tail, for $3\le i\le d$,
\begin{equation}\label{e:withinera}
     S_i\gtrsim R U i,\qquad
      q t_i\gtrsim R\,\frac{i}{u_i},\qquad
      m_i\gtrsim R\,\frac{U}{u_i}.
\end{equation}
In particular $Z_{j+1}\gtrsim U_{j+1}^2 Z_j$.
For every $\epsilon>0$,
\begin{equation}\label{e:rate-quadratic}
     \log (Z_{j+n}/Z_j)\ge 2
            \sum_{l=j+1}^{j+n}\log U_l-\epsilon n-O_\epsilon(1).
\end{equation}
In particular $\log Z_j\ge (2-o(1))\log Q_j$.
\end{theorem}

\begin{proof}
We can restrict to times bounded by a fixed power of $R$.
Beyond a sufficiently large power all three estimates
follow from \eqref{e:rate-tube} since $U,q^{-1}$ are
polynomial by \eqref{e:rate-gaps}. Here $\cE$ denotes
$O(\exp(-R^\xi))$ for some $\xi>0$. From the time $s$
in \eqref{e:rate-start} up to the last center we have
\[
       c_* R\le m(t)\le C R+q(t-s).
\]
Indeed the rescaled propagator in the proof of
\eqref{e:halfcone} still works. The model has
$G_{33}=q$ and $G\ge q I$ up to the last center.

For $3\le i\le U/2$, if $q(t_i-s)\le R$, all contractions
from the second center are comparable to $R$. Each of
the $i-2$ flights then gives $q\Delta\gtrsim R/U$ by
Proposition~\ref{p:length}. Thus $q(t_i-s)\gtrsim R i/U$
in either case. Integration of $h\asymp qU^2$ gives the
depth estimate here and by monotonicity for the rest
of the era. The same argument gives \eqref{e:withinera}
directly on bounded digits, where $u_i\asymp U\asymp1$.

Suppose $U\to\infty$ and put $l=\lfloor U/2\rfloor$.
On the remaining subtraction steps
$m_{i+1}\ge m_i+q\Delta_i-|\cE|$ by $G\ge qI-|\cE|I$.
If $m_{i+1}\le 2m_i$ use Proposition~\ref{p:length},
and otherwise use the doubling itself. This gives,
for some fixed $c>0$,
\[
      m_{i+1}\ge (u_i/(u_i-1))^c\,m_i .
\]
Thus $m_i\ge6m_l$ by the time $u_i\le U/C_1$ for a
large fixed $C_1$. Before that the bound on $m_i$ in
\eqref{e:withinera} already holds with a smaller constant.

Now consider $m_i\le R U$, since beyond that value the
desired lower bound holds up to the end. Take
$r=\max(m_l,m_i^{\theta'})$ and choose $v\in[t_l,t_i]$
with $m(v)=r$. Then $T(v)/m_i\gtrsim U\to\infty$.
For $m_{i+1}\le2m_i$, \eqref{e:recoverlength} gives
$L_i\ge m_i-3r$. Consequently, including also the
doubling case, for $m_i\ge6m_l$,
\[
   m_{i+1}-3m_l\ge
   (m_i-3m_l)\frac{u_i}{u_i-1}
                 \left(1-C\frac{m_i^{\theta'-1}}{u_i}\right).
\]
The losses sum to $O(R^{\theta'-1}\log U)=o(1)$.
Multiplication from $u_i$ of order $U/C_1$ gives the
asserted bound for $m_i$. For $u_i\le U/2$ we already
have $q t_i\gtrsim R$ from the first half. Thus
$m_i\le C R+q t_i$ proves the remaining time bound.

The estimate \eqref{e:rate-quadratic} follows from the
next comparison, which keeps the error at each ending.
\end{proof}

\subsection{The cost of each era}

The current gives more than a lower bound for depth
on the logarithmic scale. In favourable regularity
classes one loses at most a constant factor, even
across an arbitrarily long string of large digits.

\begin{theorem}\label{t:logorders}
On a regular oscillatory tail let $J_j\to\infty$ be
orders such that, on the tube of \eqref{e:rate-tube},
\begin{equation}\label{e:logorders}
   \max_{k\le J_j}|\partial^k(W,D)|\le e^{C T}
                   \qquad(Z_j\le T\le Z_{j+1}).
\end{equation}
Then
\begin{equation}\label{e:orderloss}
  \log\frac{Z_{j+n}}{Z_j}\ge
       2\sum_{l=j+1}^{j+n}\log U_l-C
                    -C\sum_{l=j}^{j+n-1}\frac1{J_l}.
\end{equation}
In particular for $\sum_j1/J_j<\infty$,
\begin{equation}\label{e:constantloss}
      \frac{Z_{j+n}}{Z_j}\gtrsim
          \prod_{k=j+1}^{j+n} U_k^2 .
\end{equation}
In this case $Z_j\gtrsim Q_j^2$ and one can take
$\delta=0$ in \eqref{e:univinc}, with $P(T)=f(T)+O(1)$.
\end{theorem}

By \eqref{e:rate-tube} orders as in \eqref{e:logorders}
always exist. This gives \eqref{e:rate-quadratic}.
By Proposition~\ref{p:powersmooth} the single slice
condition \eqref{e:slicelog} suffices for
\eqref{e:constantloss}. More generally the proof of
\eqref{e:univinc} gives
\[
         P(T)=f(T)+O\Big(1+\sum_{j\le CT}1/J_j\Big).
\]
Thus even $\log\log M_l=O(l)$ gives error $O(\log(2+T))$,
since in this case one can take $J_j\gtrsim j$.

We prove an estimate from one ending to the next.
The main case is a large digit $U+O(1)$. Depth can
then grow much faster than $m$ over many transitions.
We follow a spatial path whose optical length nearly
reaches the reciprocal speed on a logarithmic scale.
The current then gives the sharp lower bound on the length
of each flight over most of the era.

\subsection*{The two inactive rows}
Use $F_i,X_i,Y_i$ of \eqref{e:loweraction} on cubes
about $o$ in principal axes. At the ending of era $j$
use radius $\exp(-\eta_j Z_j)$, where
\begin{equation}\label{e:sloworders}
  \eta_j=\max_{l\le j}\sqrt{Z_l/Z_j}\,
                    \max\{J_l^{-1},(\log Z_l)^{-2}\},
              \qquad \psi_j^{-1}=\max(\eta_j,\eta_{j+1}).
\end{equation}
Start at a sufficiently late fixed ending. This makes
the cubes nested, with radius exponents increasing at
least as the square root of depth. By \eqref{e:universal},
$\psi_j\to\infty$ and
\[
       \sum_{l=j}^{j+n-1}\psi_l^{-1}\lesssim
                   1+\sum_{l=j}^{j+n-1}J_l^{-1}
\]
by geometric summation. Also $\psi_j\le J_j$.

Let $r=u_i-1$. With primes on $X,Y$ denoting
the next center in the old order, set
\begin{equation}\label{e:rowincrements}
\begin{aligned}
   a_i^L&=L_i-X_i,\qquad a_i^X=X'-X_i-q_i\Delta_i,\\
   a_i^Y&=Y'-Y_i-X_i-rL_i,\\
   (F_{i+1}-F_i)/q_i&=2r a_i^L+a_i^Y+r^2 a_i^X,\\
   N_i&=q_i\big(2r(a_i^L)_-+(a_i^Y)_-+r^2(a_i^X)_-\big)
\end{aligned}
\end{equation}
where $a_-=\max(0,-a)$. We keep the separate losses
for the limiting coefficient in Section~\ref{s:dual}.

Take the ending of era $j$ as center $0$ and number
the new era as above from $1$ to $d$. Write
\[
      R=S_0,\qquad \mathcal T=S_d,\qquad
               U=U_{j+1},\qquad q=q_0/U^2 .
\]
Our claim is
\begin{equation}\label{e:endingloss}
                       F_d\ge(1-O(\psi_j^{-1}))F_0 .
\end{equation}
We may suppose $F_d\le2F_0$. Then
$\mathcal T\lesssim R U^2$ by \eqref{e:twoaxisdepths}.
By \eqref{e:rate-gaps} all times and inverse gaps
in use cost at most powers of $R$. Write $\cE$ for
$O(e^{-R^\xi})$ with $\xi>0$ allowed to decrease.

It suffices to prove \eqref{e:endingloss} with error
$O(1/\ell)$ for every choice
\[
       \ell^{\gamma+\lambda}=\psi_j,\qquad
       \gamma=1+8\lambda,\quad 0<\lambda<1/20,\quad
                                  \ell^\lambda\to\infty .
\]
Indeed $\lambda$ may vary with $j$. On a subsequence
where the relative loss times $\psi_j$ tends to infinity,
choose $\psi_j/\ell=\ell^{9\lambda}$ tending to infinity
more slowly. This would contradict the weaker bound.

Keep the cube of center zero fixed while $m\lesssim R\ell^3$.
It lies well inside the tube and includes the entire
era for $U\le\ell^{1+2\lambda}$. Use the values of
$X_i,Y_i$ on this cube until otherwise indicated.
Passing at any stage to the smaller cube of center $d$
can only increase both depths.

On the initial cube the cost of spatial differentiation
in the row estimates is
$\mathsf B(t)=\exp(C T(t)/\ell^\gamma)$, allowing fixed
increases of $C$. On the final cube one can take the
constant cost with $\mathcal T$ in place of $T(t)$.

To see this, on subcubes of radius $e^{-K T/\ell^\gamma}$
take the Taylor polynomial of degree $N-1$ with
$N=\lfloor\ell^\gamma\rfloor$. For large fixed $K$ the
error through order $N/2$ is at most $e^{-40T}$ by
\eqref{e:logorders}. Each differentiation of the
polynomial costs $C N^3 e^{K T/\ell^\gamma}$ in supremum
by the estimate on lines in the proof of
Proposition~\ref{p:powersmooth}. Thus for $W,D$ each
differentiation costs a factor $\mathsf B(t)$.
For fixed orders of $H$ integrate $H'=h$.

Passing to the principal axes preserves the estimates
through order $N/4$. Indeed the spectral projections
are analytic on balls of inverse power radius by the gap.
The factorials in the chain rule cost $e^{O(N\log R)}$.
On the short intervals of coincident model velocities
use the Fermi axes from entry as in
\articlelink{\cite[Section 15]{OI}}{Section~\ref{s:directions}}.
Repeat the Taylor estimate through order $\lfloor N/8\rfloor$
with larger $K$. This gives for each rotated entry $A$
and any fixed order $l$
\[
        \|\partial^l A\|_\infty\le
                   \mathsf B(t)(\|A\|_\infty+e^{-20T}).
\]
The subcubes cover the cube up to its boundary.
On the final cube use $\mathcal T$ in the radii and
costs. By the determinant any row supremum absorbs
the floor $e^{-20T}$. In particular at each center
\begin{equation}\label{e:sumrowupper}
                   X_i+Y_i\le S_i+C\log\mathsf B(t_i)
\end{equation}
by the active bracket and determinant.

\subsection*{A forward estimate}
On a flight put $s=t-t_i$, $r=u_i-1$ and
\[
      g_1=q_i r^2,\qquad g_2=q_i u_i^2,\qquad
           g_3=q_i,\qquad p=q_i r .
\]
Write $d_l$ for the speed row suprema in the old order.
Row $l$ propagates diagonally with rate $-g_l$ up to
bounded factors. The source is bounded by
\[
         \mathsf B(t)\big(d_j d_k+(d_j^2+d_k^2)d_l\big)
\]
with $j,k$ the remaining indices. Indeed the off-diagonal
entry multiplying row $j$ is bounded by
$\mathsf B(t)(d_k+d_l d_j)$, including at a jump, by
\articlelink{\cite[Section 15]{OI}}{\eqref{e:weights}
and the bridge estimate following it}. For the third
row the diagonal factor is $(1+\cE)e^{-q_i s}$ since
the model rate is constant on both halves.

With constant cost $\mathsf B=e^{o(m_i)}$ we claim
\begin{equation}\label{e:goodloss}
        (a_i^X)_-\le|\cE|,\quad
        (a_i^Y)_-\lesssim\log\mathsf B,\quad
        (a_i^L)_-\lesssim\log\mathsf B .
\end{equation}
Use the three weights
\[
       U_*=e^{-X_i-Y_i-g_1s},\qquad V_*=e^{-Y_i-g_2s},\qquad
       W_*=e^{-X_i-g_3s}.
\]
We have $d_1\le\mathsf B U_*$ and $d_3\le(1+|\cE|)W_*$.
Indeed assume temporarily $d_3\le2 W_*$ and let $A_1$
be the running supremum of $d_1/U_*$. For the second
row with diagonal propagator $K_2$, integration gives
\[
    |D_2(t)-K_2(t,t_i)D_2(t_i)|
        \le \mathsf B A_1 U_* W_*+ C e^{-cm_i}V_* ,
\]
since $U_* W_*/V_*$ increases. Polynomial time factors
are included in $\mathsf B$. Inserting this estimate
into the first row gives
$A_1\le\mathsf B+e^{-cm_i}A_1$ by the bracket at entry
and $V_* W_*/U_*=e^{-2q_i u_i s}$. The third row
estimate follows since $U_* V_*/W_*\le e^{-2Y_i}$.
The feedback from the first term in the second row
error contributes only the small factors $W_*^2$
and $U_*^2$, respectively. This closes the estimates,
using the same bounds up to each jump. At exit the
bracket gives $d_2\le\mathsf B d_1d_3$. Since the
homogeneous term has supremum at least $c V_*$, we get
$1\lesssim\mathsf B U_* W_*/V_*=\mathsf B e^{2(L_i-X_i)}$,
proving \eqref{e:goodloss}.

\subsection*{A very small contraction at entry}
Write $D_*=R/\ell$. Suppose $m_i<D_*$ and stop at
$m=D_*$ or the end of the flight, whichever comes
first. Throughout this part $T\le2R$ by \eqref{e:rate-start}.
This can arise only on the first two flights.
The top left singular line agrees with one fixed model
axis up to $\cE$ by \eqref{e:rate-slow}, necessarily
inactive at entry. Let $j,k$ be the two remaining indices,
and $d_l$ the row suprema on the initial cube. We claim
in principal axes away from the brief coincidences that
\begin{equation}\label{e:fastdepth}
      d_j(t)+d_k(t)\le
       (d_j(t_i)+d_k(t_i))\exp(-\min(g_j,g_k)s+C D_*) .
\end{equation}

Indeed put $d=\|D\|_{\op}$ pointwise, let $e$ be its
top left direction and write $P_e=I-ee^t$, $Y=P_e D$.
By differentiating the squared Frobenius norm of $Y$,
the terms containing $e'$ vanish by orthogonality.
On the transverse plane $G$ is bounded below by
$\min(g_j,g_k)I$ up to a bounded cost in integral, by
the models. Thus \eqref{e:fastdepth} holds for $Y$.
Every fixed number of spatial derivatives of $Y$
obeys the same bound with an increased $C$. Indeed
through order $P_0=\lfloor\ell^\gamma/4\rfloor$,
each differentiation of $e,D$ costs a factor $e^{C D_*}$ by the gap,
since $d\ge e^{-C D_*}$. Interpolate on subcubes of
radius $e^{-K D_*}$ as above, using $P_0 D_*\gg R$.

Now $P_e k'e$ obeys the same estimate as $Y$. In the
mixed curvature calculation
\articlelink{of \cite[Lemma 8.1]{OI}}{in Lemma~\ref{l:shear}}
one uses at most two derivatives of $Y$ and fixed powers
of $1/d$. Put $w=P_e k e$. By
\articlelink{\cite[Section 14]{OI}}{\eqref{e:mixedsharp}}
\begin{equation}\label{e:dw}
 P_e(d w)'=-P_e G(d w)+d P_e k'e
                           +O((|Y|/d)^2)d|w| .
\end{equation}
The derivative of $d$ cancels the longitudinal rate.
Initially $d|w|\lesssim d_j(t_i)+d_k(t_i)$ by projection
in principal axes. Thus $d w$ satisfies the same bound
as $Y$ by integration. Project back on the principal
axes using the inverse power gaps to get
\eqref{e:fastdepth}.

If the flight ends before the cutoff, the surviving
axis must be the third since the second is active at
exit. Thus $X_i+g_3\Delta_i\lesssim D_*$ by integrating
$m'$, and $Y'\ge X_i+Y_i+g_1\Delta_i-C D_*$ by
\eqref{e:fastdepth}.
If the cutoff is reached, use its time $v$, moved
to the end of a coincidence interval if needed.
This changes $T,m$ by $O(1)$. If the third survives
then $X_i+g_3(v-t_i)\lesssim D_*$, and if the second
survives then $Y_i+g_2(v-t_i)\lesssim D_*$. In either
case \eqref{e:fastdepth} bounds the other two rows
at $v$ by
\[
                 \exp(-X_i-Y_i-g_1(v-t_i)+C D_*) .
\]
Use this as the initial weight on both, with
$e^{-c D_*}$ on the surviving row, and multiply by
$e^{-g_l(t-v)}$ for row $l$. Denote these weights by
$U_*,V_*,W_*$ in the same order. For
$\log\mathsf B=o(D_*)$ the forward estimate now gives
\begin{equation}\label{e:cutrow}
 \begin{gathered}
    d_1\le C U_*,\qquad d_3\le C W_*,\\
    |D_2(t)-K_2(t,v)D_2(v)|
       \le\mathsf B U_*W_*+C e^{-c D_*}V_* .
 \end{gathered}
\end{equation}
In fact $V_*W_*/U_*$ and $U_*V_*/W_*$ start exponentially
small in $D_*$ and decrease, whereas $U_*W_*/V_*$
increases. Inserting the second row estimate in the
other two gives only the additional small factors
$W_*^2,U_*^2$. When the second survives, retain
$d_1^2+d_3^2$ in its source to replace $e^{-cD_*}$
by $e^{-cR}$.

Thus on a flight starting below the cutoff,
$(a_i^X)_-+(a_i^Y)_-\lesssim D_*$. Also
$L_i\ge X_i-O(D_*)$. Only the second surviving needs
consideration for the last bound. Its homogeneous
term at $o$ at exit is at least
$c e^{-C D_*}e^{-g_2(t_{i+1}-v)}$. It is bounded by
$C\mathsf B U_*W_*$ by \eqref{e:cutrow} and the exit
bracket, which gives the bound.

For $U\le\ell^{2\lambda}$ we have
$\mathcal T/\ell^\gamma=o(D_*)$. Hence the last estimates
and \eqref{e:goodloss} give
\begin{equation}\label{e:directloss}
                     \sum_{i<n}N_i\lesssim q_0 D_*
\end{equation}
up to $n=d$ since $\sum_{i<d}q_i u_i\lesssim q_0$.
This proves \eqref{e:endingloss} for these digits.

\subsection*{Entering a long era}
Henceforth $U>\ell^{2\lambda}$. Set $A=X_0+Y_0\asymp R$.
Take a free time $a_*$ at depth between $R\ell^\lambda$
and $2R\ell^\lambda$, before the third new center.
This is possible by \eqref{e:withinera} and the widths
of the central parts. Up to $a_*$ the row becoming
the third of the new era satisfies
\begin{equation}\label{e:entereddepth}
          d_{\rm new\,3}(t)\le
                       \exp(-A-q(t-t_0)+C D_*) .
\end{equation}
Indeed up to this time $\log\mathsf B=C T(a_*)/\ell^\gamma
=o(D_*)$ suffices on the initial cube. On the flight
from center zero use the first row estimate above with
$g_1=q$, also before a cut by \eqref{e:fastdepth}.
On the at most two following flights use the third
row estimate. If one starts below the cutoff, the
third row is already short at entry, so the second
survives and $g_2(v-t_i)=O(D_*)$. This gives the
stated bound throughout, using principal axes
outside the coincidence intervals.

We record that \eqref{e:directloss} still holds for
$n\le5$ with $S_n\lesssim R U$ when $U\le\ell^{1+2\lambda}$.
Use the running cost $\log\mathsf B(t)=C T(t)/\ell^\gamma$,
which is $o(D_*)$ up to depth $3R$ and $o(R)$ throughout
this prefix. In \eqref{e:goodloss} one may then use
$\mathsf B(t_i)$ for $a_i^Y$ and $\mathsf B(t_{i+1})$
for $a_i^L$. The same applies to \eqref{e:cutrow}
with cost $\mathsf B(t)$, giving errors $O(D_*)$ for
$a_i^X,a_i^Y$ and $O(D_*+\log\mathsf B(t_{i+1}))$ for
$a_i^L$ on flights starting below the cutoff.

To check the weights, use
$\mathsf B(t)^C e^{-2 q_i u_i(t-v)}\le C'\mathsf B(v)^C$
from the cut or from $v=t_i$, since $u_i\lesssim U$
and $U=o(\ell^\gamma)$. This controls $V_*W_*/U_*$.
For $T>3R$ all three weights are $O(e^{-cR})$. Indeed
this holds from the start if $m_i\gtrsim R$.
Otherwise the start is before depth $2R$. On the first
flight the first weight starts this small and the
other two decay at rates comparable to $h$. On the
second flight use \eqref{e:entereddepth} at entry
for the third weight and the same decay for the other
two. The factor $U_*V_*/W_*$ absorbs fixed powers of
$\mathsf B(t)$ since it starts exponentially small in
$D_*$ and decays at rate $2u_i p\gtrsim h/U$ in the
free model. These are all the small factors used in
the forward estimate. Thus the stated errors hold.
They give \eqref{e:directloss}, using
$\log\mathsf B(t_n)\lesssim U D_*$ and $u_0-1=1/U$.

Take $J$ to be the first index with
$u_J\le\max(\ell^\lambda,U/\ell)$. Up to this center
after $a_*$,
\[
      m\lesssim R+qt,\qquad qt\lesssim T/u_J^2,\qquad
              m\lesssim R\ell^2,\qquad m=o(T)
\]
by \eqref{e:speedline}, the lower bound on $h$ and
$\mathcal T\lesssim R U^2$. Throughout the initial
cube the top line agrees with the third model axis up
to $\cE$. Indeed at $a_*$ one has $cR\le m\le CR$
by \eqref{e:rate-start} and \eqref{e:halfcone}.
On the preceding half in depth $G$ has an isolated
least eigenvalue $q+\cE$. The top line agrees with
its eigenline up to $\cE$ since $\int e^t G e\le C R$
and $e'$ is exponentially small. Continue by
\eqref{e:rate-slow}, so \eqref{e:commonq} holds
uniformly in space.

Put $\mu(t)=-\log\sup\|D(t)\|_{\op}$ on the initial
cube. By \eqref{e:entereddepth} and \eqref{e:commonq},
\begin{equation}\label{e:pathscale}
 \begin{gathered}
      A+q(a_*-t_0)-O(D_*)\le\mu(a_*)\le C R,\qquad
      \mu(t)=\mu(a_*)+q(t-a_*)+\cE,\\
                |\partial X_t|\le e^{-\mu(t)+o(D_*)}.
 \end{gathered}
\end{equation}
For the last assertion first apply the relative
derivative estimate at $a_*$ on this cube. The inverse
radius costs $e^{o(D_*)}$. Derivatives of $e$ through
order four cost $e^{o(D_*)}$ by the gap there and by
integrating the derivatives of $e'$ afterwards, as in
Proposition~\ref{p:powersmooth}. In the same way
$|\partial g|\le e^{o(D_*)}$ by the area equation and
\eqref{e:rate-tube}. Now differentiate
$X_t'=-g X_t+O(e^{-cT})$ with the same error through
one derivative. At each time $m=o(T)$, so the error
absorbs every fixed power of $e^m$.

\subsection*{The beginning of the path}
We need a free time $a\ge a_*$, still with
$\mu(a)\lesssim R$, followed by a center $t_k$ such that
\begin{equation}\label{e:largecap}
           \omega_k(t_k-a)\ge\mu(a)-D_*,\qquad k\le4 .
\end{equation}
Take $a=a_*$ if this works. Otherwise let $t_i$ be
the first center after $a_*$. We claim
\begin{equation}\label{e:firstsharp}
                    L_i\ge\mu(t_i)-o(D_*) .
\end{equation}
Then take $a$ just after its central part, with
$\omega_i(a-t_i)=o(D_*)$, and $k=i+1$.
We need only prove \eqref{e:firstsharp} for $L_i=O(R)$.
Thus from $a_*$ to $t_{i+1}$ the integral of the
transverse velocities and of $|c|$ is $O(R)$, while
$q(t_{i+1}-a_*)=O(R/U)$. We show on this interval that
\begin{equation}\label{e:earlyhigh}
       \max_{j\le P}|\partial^j(W,D,\widehat\Omega)|
              \le e^{CR},\qquad P=\lfloor\ell^{1+\lambda}\rfloor,
              \qquad \widehat\Omega=N(t_0)\Omega/\alpha .
\end{equation}
The factor on the coframe allows us to start with
$\widehat\Omega(t_0)=\operatorname{cof}D(t_0)$.

Use the simple least eigenline $f$ of $G$ for the
longitudinal direction. This keeps the inverse gap
polynomial at all derivative orders. In fact $e-f$
with suitable signs and $f'$ are $O(e^{-cT})$ through
two spatial derivatives, by \eqref{e:rate-slow},
the mixed curvature estimate
\articlelink{in \cite[Lemma 8.1]{OI}}{of Lemma~\ref{l:shear}}
and the gap. Thus in this frame all the exponentially
small errors in
\articlelink{\cite[Section 9]{OI}}{\eqref{e:area}--\eqref{e:longscalar}}
are $O(e^{-cT})$. This remains true through order $P+3$.
Indeed the errors with $f$ in place of $e$ use only
$W,D,f$ and fixed derivatives. Through order $4P$
the crude bound for these expressions is
$\exp(CP T/\ell^\gamma)=e^{o(T)}$ by the polynomial
estimate from \eqref{e:logorders}.
Interpolate from order zero. In particular $f'$ has
the improved bound, so derivatives of $f$ through
order $P+3$ cost $e^{o(R)}$ by integration from $a_*$.
Here $P T(a_*)/\ell^\gamma=o(R)$.
Work first on twice the cube, shrinking at twice the
maximum speed of light, so the fixed cube is retained.

In the $f$ frame write $X_t=f^t D$ in the transport
equations. Use the variables
$g\pm r$, the sums and differences of the two symmetric
trace free fields, their scalar rotation coefficient
and $e^{\zeta R}X_t$, with $\zeta>0$ small. Here $r$
denotes $\Div_\alpha X_t$ as in the area equation,
computed by the bracket trace. The three velocities
are $0,\pm X_t$. Denote the array by $Z$. Its oscillation
is $\cE$, and $\int\|Z\|_\infty\le C R$ by the integral
bounds above. The maximum $M_j$ of the derivatives
of order $j=P+2$ satisfies along the characteristics
\[
       M_j'\le (C\|Z\|_\infty+|\cE|)M_j+e^{o(R)} .
\]
Indeed assume temporarily $\|\partial Z\|_\infty
\le e^{\zeta R/2}$. Use supremum interpolation on the
reaction products with spatial constants subtracted,
and on first derivatives for the commutators, which
carry $e^{-\zeta R}$. The order constants
$e^{O(P\log P)}$ are absorbed by $\cE$, and the
inverse radius to power $P+2$ costs $e^{o(R)}$.
Initially $M_j\le e^{o(R)}$ by that estimate
and interpolation for the speed with twice the order.
Thus $M_j\le e^{CR}$, improving the first derivative
bound by interpolation. For the two remaining longitudinal
components use their sum and difference. The equations
are linear in these components with coefficients
bounded by $C|Z|$ and sources using at most one
derivative of $Z$. The identical first derivative
argument through order $P$ now has forcing $e^{CR}$,
so it gives the same bound with a larger $C$.
The transverse speeds in this frame are exponentially
small in depth through these orders by the same
interpolation as for the errors. Rotating back gives
\eqref{e:earlyhigh} for $W,D$ in Fermi axes.

Consequently derivatives of $k$ of orders $l\le P$
cost $e^{C l R/P}$ by interpolation. Before $a_*$
from center zero this follows directly by
\eqref{e:logorders} and polynomial interpolation.
On this entire time interval
$\int(\lambda_{\max} k)_+\le C R$, since before
$a_*$ the growing velocity costs $O(T(a_*)/U+1)$
in integral. In differentiating $\widehat\Omega'=k\widehat\Omega$
each iterated integral has product of propagator norms
bounded by the same growth factor $e^{C R}$.
The derivative orders on $k$ add to at most $P$ and
all time powers and combinatorial factors cost
$e^{O(P\log R)}$. This proves \eqref{e:earlyhigh}.

At either center $t_j$ let $A_1,A_2$ be the active and
the other transverse coframe row in principal axes.
Both have supremum at least $e^{-CR}$ by their cross
product and \eqref{e:earlyhigh}, since
$N(t_0)/\alpha=e^{-R+O(1)}$.
Their spatial derivatives cost $e^{o(D_*)}$ relative
to their respective suprema. Indeed interpolate
\eqref{e:earlyhigh} after the rotation by the spectral
projections. The normalizing factor of the coframe has
bounded ratio of maximum to minimum and logarithmic
derivative at most $e^{o(D_*)}$ by $H'=h$. We have
\[
                  \mathcal L_{D_3} A_1=c_{131}A_1+c_{231}A_2 .
\]
Here $|c_{231}|$ has an inverse power lower bound, and
$|c_{131}|\le e^{-\mu(t_j)+o(D_*)}$ by
\articlelink{\cite[Section 15]{OI}}{\eqref{e:moment}}
and \eqref{e:pathscale}. Indeed $D_3$ differs from
$X_t$ by $O(e^{-cT})$ through one derivative by the gap.
Therefore
\begin{equation}\label{e:transverseratio}
          \|A_2\|_\infty\le e^{-\mu(t_j)+o(D_*)}\|A_1\|_\infty.
\end{equation}

Between the centers follow principal axes with the
short bridges
\articlelink{of \cite[Section 15]{OI}}{of Section~\ref{s:directions}}.
The off-diagonal entries in the transverse evolution
are bounded by $e^{-\mu(t)+o(D_*)}$, including jumps.
Indeed by \eqref{e:earlyhigh} and interpolation all
fixed derivatives needed of $W$ cost $e^{o(D_*)}$,
and those of $D$ are bounded by $e^{-\mu(t)+o(D_*)}$.
Use the momentum formula and the rotation estimate
\articlelink{there}{\eqref{e:weights}}. For the bridge
one needs only absolute bounds here. The initial
off-diagonal brackets and lapse gradients and all
spatial terms have this same bound, and the algebraic
equations preserve diagonal matrices. Gronwall and
projection at exit suffice. The longitudinal coframe
is $O(e^{-cT})$ by comparison with the direction of $e$.

Write $\omega=q u_i$, $p=q(u_i-1)$ and $\Delta=\Delta_i$.
The diagonal rates in the order of the two active axes
are $-\omega,p$ up to bounded integrated corrections.
By \eqref{e:transverseratio} and variation of constants
the active supremum on the right is at most
$e^{L_i-\mu(t_i)+o(D_*)}$ times the one on the left.
The reverse estimate has the same factor. To verify
it let $s=t-t_i$ and divide by the right active supremum.
Both rows are bounded by $C e^{\omega(\Delta-s)}$.
Inserting this estimate in the second row improves
its bound to
\[
      C e^{-p(\Delta-s)}
           +e^{\omega(\Delta-s)-\mu(t)+o(D_*)}.
\]
Hence the first row on the left costs at most
$e^{\omega\Delta-\mu(t_{i+1})+o(D_*)}$.
Indeed for the first term integrate
$e^{-(\omega+p)(\Delta-s)-\mu(t)}$, and for the
second use $2\mu(t_i)>\mu(t_{i+1})$.
Now $\omega\Delta-\mu(t_{i+1})=L_i-\mu(t_i)+\cE$.
Multiplication proves \eqref{e:firstsharp} and hence
\eqref{e:largecap}.

\subsection*{The interval at nearly the full spatial scale}
Consider consecutive centers from $t_k$ in
\eqref{e:largecap} through $t_J$. Put $\mu=\mu(a)$.
We show for every complete flight in this string that
\begin{equation}\label{e:sharppath}
                 L_i\ge\mu+q(t_i-a)-12D_* .
\end{equation}

Here are the changes in the current argument
\eqref{e:pairedrows}--\eqref{e:leftcurrent}. Reindex
so $k=1$, and end the string just after the flight
under test, with $t_n=t_i$. Use beginning (ii) with
$t_0=a$. Near a maximum of the speed on the cube
there is room for a ball of radius $e^{-2D_*}$ where
the speed at $a$ is comparable with $e^{-\mu}$, by
\eqref{e:pathscale}. Follow $X$ for length
$e^{\mu-3D_*}$ there. Its derivative costs at most
$e^{-\mu+o(D_*)}$ by \eqref{e:pairedrows} and
\eqref{e:pathscale}, so the transported columns change
by $o(1)$. In \eqref{e:polarcurrent} one can take
$|E|\le e^{-\mu+D_*}$, since it comes from
$\Div_\alpha X$ and errors exponentially small in
depth. Use $q(t-a)\le m(t)+O(1)=o(T(t))$ at each time
to absorb powers of $b^{-1}$. For the first estimate
in \eqref{e:pairedrows} interpolate the time derivative
of the right singular direction before integrating it
to the last slice. At each intermediate time the crude
spatial derivatives cost $e^{O(m)+o(T)}$ by the gap,
so the differentiated error still decays as $e^{-cT}$.

For the bound on the lifts use the slice $a_*$.
The argument of $Z(V_0)$ is unchanged on replacing
$\Omega$ by $\operatorname{cof}D$ there. The modulus
after replacement is at least $e^{-C R \ell^\lambda}$
by the cross product. Thus a Taylor polynomial of degree
$\lceil \ell^{1+2\lambda}\rceil$ on the above ball suffices by
\eqref{e:logorders}. The lifts are still polynomially
bounded. After removing the zeros and trimming the
ends we have \eqref{e:smallprojection} on a single
interval of length $e^{\mu-4D_*}$.

Suppose \eqref{e:sharppath} fails. In
\eqref{e:lastproduct} the square root is then at least
$e^{-\mu+11D_*}$. On every subinterval of length
$e^{\mu-5D_*}$ the same integration of
\eqref{e:twologarithms} gives
\[
              \operatorname{avg}|\mathsf A_1|
                           \ge e^{-\mu+10D_*},
\]
since the logarithmic endpoint terms divided by
length are at most $e^{-\mu+6D_*}$ and all losses
in transmission are polynomial.
In \eqref{e:leftcurrent} the first additive error
is $O(e^{-\mu+D_*})$ and the second
$O(e^{-2\mu+3D_*})$. For the latter use
$b_1\ell_0^2\gtrsim e^{2\mu-2D_*}$ by \eqref{e:largecap}
and absorb a term $O(e^{-\mu+D_*}|Y|)$ into this error
and $\cE Y^2$. The differential inequality for $|Y|$
now precludes $|Y|\le e^{-\mu+4D_*}$ at any point
with a full subinterval ahead. Otherwise the modulus
stays below twice this bound there, contrary to the
first equation of \eqref{e:leftcurrent}. As before,
integration on a further such subinterval gives
both $\operatorname{avg}Y=(1+o(1))\operatorname{avg}
\widetilde{\mathsf A}_1$ and the incompatible factor
$2$ on the latter from the logarithmic derivative of
$Y$. This proves \eqref{e:sharppath}.

Undo the reindexing and, if necessary, increase $k$ to
three so $3\le k\le4$. By \eqref{e:sharppath},
$\mu+q(t_i-a)-12D_*$ increases by at least the
factor $u_i/(u_i-1)$ per step. Thus on $k\le i<J$,
\begin{equation}\label{e:gaineddepth}
 L_i\ge\mu(t_i)-13D_*
           \ge\frac{(U-O(1))(A-O(D_*))}{u_i}.
\end{equation}
The second bound holds also at $J$.

\subsection*{The two transverse directions}
To convert the flight lengths to a bound at the next
ending, the loss in estimating a fast row is allowed
to be of order $\mathcal T/\ell$ in its logarithm
over the whole era. We use the current once more.
The following pointwise consequence will also recover
the metric on the given vertical.
For two successive flights there is a choice of column
which makes their contributions to the current cancel
except for the difference of their frequencies.

\begin{lemma}\label{l:rowjump}
In the long era case of \eqref{e:sharppath}, put
$\nu_i=\mu+q(t_i-a)$. At any point of the final cube
use the normalized transverse
coframe $V$ of \eqref{e:transversepair}, with $a_i$ its
active row and $\ell_i=\det(a_i,a_{i+1})$.
Whenever both adjoining flights are in that string,
\begin{equation}\label{e:rowjump}
       \frac{a_{i+1}}{\ell_i}
           +\frac{a_{i-1}}{\ell_{i-1}}=\sigma_i a_i,
                  \qquad |\sigma_i|\le e^{-\nu_i+42D_*}.
\end{equation}
\end{lemma}

\begin{proof}
Use the path of \eqref{e:sharppath}, now starting at
this point and running in both directions for length
$e^{\mu-3D_*}$. This is possible by \eqref{e:pathscale}.
The bound on $\partial X$ keeps $X$ close to its initial value
in relative norm by integration along its own flow.
The formulas \eqref{e:turn} and \eqref{e:slopedifference}
apply on the whole path.

Suppress $i$ on $\sigma_i$. The rows
\[
      w^+=a_{i+1}/\ell_i,\qquad w^-=-a_{i-1}/\ell_{i-1}
\]
both have determinant one with $a_i$, so $w^+-w^-=\sigma a_i$.
Moreover both equal the other row of $V(t_i)$, with the
appropriate sign, plus $\cE a_i$ by the normalized time
propagators. In particular $\sigma=\cE$.
Put $w_0=(w^++w^-)/2$ and denote differentiation in $s$
by a dot. Write $\dot a_i=\lambda a_i+\gamma_i w_0$.
Differentiating the two normalized rows gives
\begin{equation}\label{e:pairedcolumn}
 \begin{aligned}
    \dot\sigma &=-2\lambda\sigma+P_--P_+,\qquad
       \dot w_0=-\lambda w_0+\zeta a_i,\\
    \zeta&=\gamma_i\sigma^2/4-(P_-+P_+)/2,\qquad
       P_-=\gamma_{i-1}/\ell_{i-1}^2,\quad
       P_+=\gamma_{i+1}/\ell_i^2 .
 \end{aligned}
\end{equation}
Indeed $\dot w^\pm=-(\lambda\mp\gamma_i\sigma/2)w^\pm-P_\pm a_i$.
By \eqref{e:sharppath} and
$|\ell_i|^2\asymp e^{2L_i+q\Delta_i}$ we have
\[
                |P_\pm|\lesssim b_i^{-1}e^{-2\nu_i+24D_*}.
\]

On any open interval with $|\sigma|>e^{-\nu_i+40D_*}$
use the columns $v,v_2$ dual to $a_i,w_0$. Thus
\[
   x_i=1,\qquad x_{i-1}=\ell_{i-1}\sigma/2,\qquad
   x_{i+1}=\ell_i\sigma/2,\qquad
   \dot v=-\lambda v-\zeta v_2,\quad
                |\zeta|\lesssim \sigma^2/b_i .
\]
At all three centers the inactive component of $Vv$
is $\cE$ times the active one. Indeed at the two
neighbours the ratios are at most $|\cE|$ plus
$C/(|\ell_{i-1}|^2|\sigma|)$ or $C/(|\ell_i|^2|\sigma|)$,
respectively. Both extra terms are exponentially small
by \eqref{e:sharppath}.

Use the two graphs of equal moduli in \eqref{e:pulseflux}.
We claim that with this varying column
\[
    I_i=(1+\cE)\epsilon_i b_i,\qquad
    \dot I_i=-2\lambda I_i-q\sigma+\cE|\sigma|.
\]
To check the graph terms, at each equality
$|Vv|^2\asymp|\sigma|$ by the determinant computation
in \eqref{e:pulseflux}. Between the graphs the product
$|Vv||Vv_2|$ is bounded. In fact on either side the
first factor decays as $e^{-\rho |t-t_i|}$ up to
constant factors and the second grows at most at the
inverse rate, with $\rho=\rho_i$ or $\rho_{i-1}$ on
the respective flight. Hence $b/b_i\lesssim|\sigma|^{-1/3}$
there by $q/(2\rho_{i-1})\le1/3$ on the left.
The contribution of $\dot v$ to $b$ times the spatial
derivative of the angle of $Vv$ on either graph has
modulus $b|\zeta|/|Vv|^2\lesssim|\sigma|^{2/3}$.
Thus the graph terms still have relative error $\cE$,
and
\[
       J_i-J_{i-1}=(\rho_i-\rho_{i-1})\sigma+\cE|\sigma|
                                    =-q\sigma+\cE|\sigma|.
\]
The formula for $I_i$ is unchanged. Its derivative
acquires $-2\lambda I_i$ and a mixed term bounded by
\[
   C|\zeta|\int b|S|\,|Vv||Vv_2|\,\dd t
                      \lesssim |\sigma|^{5/3}
\]
since the integral of $|S|$ across the pulse is bounded.
The error in \eqref{e:polarcurrent} costs at most
$C b_i e^{-\mu+D_*}$. This proves the claim.

The terms containing $\lambda$ cancel exactly in the
quotient $y=\sigma/I_i$. Thus \eqref{e:pairedcolumn} gives
$\dot y=(q+\cE)y^2$ on the indicated interval.
If \eqref{e:rowjump} failed there, then
$|y(0)|\ge e^{-\mu+41D_*}$. In the direction of increasing
modulus the interval condition would persist, and $1/y$
would reach zero before the end of the path. This is
impossible.
\end{proof}

We now estimate the two fast rows on the final cube.
We give details of the change of frame since a small
angle can still be important for these rows.

\subsection*{Transport in the transverse plane}
Write $\mathcal P(t,s)$ for the propagator on this plane
of $k_{\perp\perp}$ with the rotation of the $e$ frame,
and $\mathcal E_*=\mathcal T/\ell$. We work after $a_*$
on intervals where $m=o(T)$ and the longitudinal line
continues along the third model axis up to $\cE$.
Write
\[
     \nu(t)=\mu(a_*)+q(t-a_*),\qquad
     \kappa_x=m_x(a_*)-\mu(a_*),\qquad
     \nu_x=m_x-\kappa_x=\nu+\cE .
\]
Here $0\le\kappa_x\lesssim R$. The derivative estimate
in \eqref{e:pathscale} continues to hold with $\nu$ in
place of $\mu$, by the same integration on this cube.
At each point the propagator is, up to an error of
relative norm $O(e^{-cT(s)})$,
\begin{equation}\label{e:planeprop}
                  e^{-(\nu_x(t)-\nu_x(s))/2}V(t)V(s)^{-1}
                  \qquad (t\ge s).
\end{equation}
In fact in \eqref{e:transversepair} the trace is removed,
and $\tr k_{\perp\perp}=-m_x'$. The term coupling to
the longitudinal coframe in the equation for $V$
costs $e^{-T+o(T)}$, since that coframe is $N X_t/d^2$
and $|V^{\pm1}|\le e^{o(T)}$. Use variation of constants
in this basis. Conjugating the resulting error at $s$
costs $e^{o(T(s))}$.

Let $\mathsf J$ denote a quarter turn on the plane.
In \eqref{e:dw} put
\[
      Z=e^{H-\nu_x}\mathsf J^{-1}d w,\qquad
      M(t)=1+\sup_x e^{\kappa_x}\|\Omega(t,x)\|.
\]
Then in the rotating frame
\begin{equation}\label{e:planeinhom}
        Z'=(k_{\perp\perp}+\text{rotation})Z
              + O\big(e^{-\nu+C\mathcal T/\ell^\gamma}M(t)\big).
\end{equation}
Indeed $\mathsf J^{-1}(-k_{\perp\perp})\mathsf J
=k_{\perp\perp}+m_x'I$, while the rotation commutes
with $\mathsf J$. Also $|Y|/d\le e^{-T+o(T)}$.

To check the mixed curvature source in
\eqref{e:planeinhom} put $\mathsf B=\exp(C\mathcal T/\ell^\gamma)$.
In the $e$ frame we have
\begin{equation}\label{e:fastweighted}
   d\big(|Y|(1+|\partial X_t|/d)+|\partial Y|+d|\partial^2Y|\big)
                    \le\mathsf B e^{-T} M(t).
\end{equation}
Use the cross product of
\articlelink{\cite[Section 14]{OI}}{\eqref{e:cross}},
which writes each transverse speed as $N/(\alpha d)$
times the corresponding coframe rotated about $X_t/d$.
The first two derivatives of $\Omega$ cost $\mathsf B$
relative to its supremum by the polynomial estimate on
$\operatorname{cof}D$ and $H'=h$. Derivatives of $e$
and $X_t$ cost $\mathsf B$ as in \eqref{e:pathscale}.
In differentiating $X_t/d$ or the factor $1/d$ in
relative units, use
\[
       |\partial X_t|/d\le e^{\kappa_x+o(D_*)},\qquad
              e^{\kappa_x}\|\Omega(t,x)\|\le M(t).
\]
A second derivative costs at most another factor
$\mathsf B/d$. This proves \eqref{e:fastweighted}.

In particular $d|P_e k'e|\le\mathsf B e^{-T}M(t)$
by the mixed curvature calculation of \eqref{e:fastdepth}.
Indeed the small brackets and transverse lapse gradients
there are bounded by
$\mathsf B(|\partial Y|+|Y|(1+|\partial X_t|/d))$
by projection on $X_t$ and divergence. A further
derivative along $X_t$ supplies another factor $d$.
Terms with a transverse derivative already contain $Y$.
This proves \eqref{e:planeinhom}.

At any center in this range the principal fast rows
therefore satisfy
\begin{equation}\label{e:principalplane}
       d_1+d_2\le
        R^C e^{-T+\nu}\big(M(t)+\|Z(t)\|_\infty\big).
\end{equation}
Use the cofactor formula for $Y$ and the inverse power
gap to estimate the projection by $C R^C d|w|$.
Conversely at a center, $e^{-T+\nu}(M+\|Z\|_\infty-1)$
is bounded by $C(d_1+d_2)$ by taking the cofactors
of $D$ and projecting $e$ in principal axes.

\subsection*{Summing the contributions of the long flights}
Write
\[
       \nu_i=\nu(t_i),\quad
       h_i=(L_i-\nu_i)_+,\quad
       B_i=S_i+(u_i^2-1)\nu_i .
\]
For $k\le i<J$, by \eqref{e:rate-flight},
\begin{equation}\label{e:idealinc}
    B_{i+1}-B_i=(2u_i-1)(L_i-\nu_i)+O(1),\qquad
           u_{i+1}\nu_{i+1}-u_i\nu_i=L_i-\nu_i.
\end{equation}
The negative terms $L_i-\nu_i$ have modulus at most
$13D_*$ by \eqref{e:gaineddepth}.

Suppose on the final cube that $M+\|Z\|_\infty\le e^B$
at $t_k,t_{k+1}$ with $B\ge1$. We claim for $k<i\le J$
that
\begin{equation}\label{e:planecontrol}
 \log(M(t_i)+\|Z(t_i)\|_\infty)
             \le B+2\sum_{l=k}^{i-1} h_l+
                           C(U D_*+\mathcal T/\ell^\gamma).
\end{equation}
It suffices to prove the estimate at $J$, since we can
stop the recursion at any earlier center.
First consider $V$. For any constant column $v$ put
$x_i=e^{-\nu_i/2}a_i v$. By \eqref{e:rowjump},
\[
          |x_{i+1}|\le e^{h_i+C D_*}
                         \max\{|x_i|,|x_{i-1}|\} .
\]
Indeed $|\ell_i|\asymp e^{L_i+q\Delta_i/2}$, and for
the second coefficient use
$L_{i-1}+q\Delta_{i-1}\ge\nu_i-13D_*$.
At the final center the other row satisfies the same
upper bound by $w^-$ in Lemma~\ref{l:rowjump}.
The transverse coframe differs from $e^{-\nu_i/2}V$
on the transported columns at this point by a scalar
comparable to $e^{-\kappa_x/2}$, by its determinant.
The columns span a plane nearly perpendicular to $X_t$
and the transverse rows annihilate $X_t$. The longitudinal
coframe is $O(e^{-T+o(T)})$. Thus
\[
         M(t_i)\le\exp\Big(B+\sum_{l=k}^{i-1} h_l+C U D_*\Big).
\]
On each intervening flight use the sum of the two endpoint
bounds times a constant, by integrating the expanding
second row backwards and the others forwards in model
axes and absorbing $\cE$ times the supremum.

For $s\in[t_i,t_{i+1}]$ the same recursion gives
\begin{equation}\label{e:propbound}
         \|\mathcal P(t_J,s)\|\lesssim
              \exp\Big(\nu(s)+\sum_{l=i}^{J-1}h_l+C U D_*\Big).
\end{equation}
Indeed start \eqref{e:planeprop} with a unit vector at
$s$. At the two adjacent centers it costs at most
$C e^{\omega_i(s-t_i)}$ backwards and
$C e^{p(t_{i+1}-s)}$ forwards, each bounded by
$C e^{\nu(s)+h_i}$.
Consequently the source in \eqref{e:planeinhom} integrated
to $t_J$ has the bound in \eqref{e:planecontrol}, since
only the flight containing $s$ counts twice.
To bound the homogeneous
term use both initial values. Subtract the source on
the first flight from $Z(t_{k+1})$. By the same calculation
the norm at that center is at most
$\exp(B+2h_k+C(U D_*+\mathcal T/\ell^\gamma))$.
Now use the two values in
the recursion, starting from $k+1$. Indeed
\eqref{e:planeprop} from $t_k$ also gives these values
up to a negligible error at $t_{k+1}$ in units of
$e^{B+h_k}$, since $L_k\le h_k+\nu_k$ with
$\nu_k=O(R)$ and $T(t_k)\gtrsim R U$.
This proves \eqref{e:planecontrol}.

Use $X_J,Y_J$ on the final cube. Thus $X_J\ge\nu_J+\cE$,
and \eqref{e:principalplane} gives
\begin{equation}\label{e:restartmedium}
  F_J/q\ge B_J-B-2\sum_{i=k}^{J-1} h_i-C\mathcal E_*
                                 +u_J^2(X_J-\nu_J).
\end{equation}
If $U\le\ell^{1+2\lambda}$ and $S_{k+1}\le K R U$
with $K$ fixed, use the estimates through $k+1$ on
the initial cube. There $X_i=\nu_i+\cE$
at $k,k+1$. By the converse in \eqref{e:principalplane}
and the active bracket we may take
\[
              B=B_k-F_k/q+h_k+C\mathcal E_* .
\]
Indeed at $k$ the difference $B_k-F_k/q$ is
$S_k-X_k-Y_k+\cE$, bounded below by $-C\mathcal E_*$
by \eqref{e:sumrowupper}. At the next center the
increase of this difference is at most
$h_k+C\mathcal E_*$ by the lower row estimates
in \eqref{e:directloss}. From \eqref{e:idealinc} we get
\begin{equation}\label{e:mediumgain}
   F_J/q\ge F_k/q+\tfrac32\sum_{i=k}^{J-1}u_i h_i+
                  u_J^2(X_J-\nu_J)-C\mathcal E_* .
\end{equation}

In all other cases we may take
\begin{equation}\label{e:largeseed}
        B=C(R\ell^\lambda+S_{k+1}/U+\mathcal T/\ell^\gamma).
\end{equation}
Indeed the integral of the positive velocity of $k$
from $t_0$ costs $O(1+S_{k+1}/U)$ up to these two
centers. Thus $\log M\lesssim R+S_{k+1}/U$.
Use \eqref{e:planeinhom} from $a_*$ with the same
bound on integrated growth and
$\log^+\|Z(a_*)\|_\infty\lesssim T(a_*)\lesssim R\ell^\lambda$.
In particular $B=o(S_{k+1})+O(\mathcal E_*)$
since $S_{k+1}\gtrsim R U$ by \eqref{e:withinera}.
Since $F_0/q=U^2 A+O(U R)$ and $\nu_{k+1}\ge A-C D_*$,
\eqref{e:restartmedium} gives for some $c>0$,
\begin{equation}\label{e:mediumlarge}
 \begin{aligned}
 F_J/q\ge{}&F_0/q+c S_{k+1}+c U^2(\nu_{k+1}-A)_+
          +\tfrac32\sum_{i=k+1}^{J-1}u_i h_i\\
          &\hspace{18mm}+u_J^2(X_J-\nu_J)-C\mathcal E_* .
 \end{aligned}
\end{equation}
Here $2h_k$ is absorbed since $L_k\lesssim S_{k+1}/U$.
For $K$ large the error $O(U R)$ is absorbed by
$c S_{k+1}$ or, for
$U>\ell^{1+2\lambda}$, by $O(\mathcal E_*)$. Thus in
both cases $F_J\ge F_0-O(F_0/\ell)$.

When $U\le\ell^{1+2\lambda}$ we have $u_J\lesssim\ell^{2\lambda}$.
On the final cube
$\mathcal T/\ell^\gamma=o(m_J)$ since
$m_J\gtrsim R U/u_J$ by \eqref{e:withinera}.
Apply \eqref{e:goodloss} on the remaining flights to get
\[
            \sum_{J\le i<d}N_i\lesssim
                         q u_J^2 \mathcal T/\ell^\gamma
                           \lesssim F_0/\ell .
\]
This proves \eqref{e:endingloss} for these digits.

\subsection*{The last part of a large digit}
For $U>\ell^{1+2\lambda}$ put $A_*=U^2 A$.
By \eqref{e:idealinc}, since $u_J\lesssim U/\ell$
and $\nu_{k+1}=O(R)$,
\[
 \begin{aligned}
       u_J^2\nu_J&\le C\mathcal E_*+
                         u_J\sum_{i=k+1}^{J-1}h_i ,\\
       S_J-A_*&\le S_{k+1}+U^2(\nu_{k+1}-A)_+
                    +2\sum_{i=k+1}^{J-1}u_i h_i+C\mathcal E_* .
 \end{aligned}
\]
Hence \eqref{e:mediumlarge} and \eqref{e:sumrowupper} give,
for a fixed $0<c<1/3$,
\[
         S_J+C\mathcal E_*\ge Y_J\ge
                    A_*+c(S_J-A_*)-C\mathcal E_* .
\]
Thus $S_J\ge A_*-C'\mathcal E_*$. We continue the
estimate for the two fast rows on the final cube.

Let $b_0$ be the first
center with $u_{b_0}\le\ell^\lambda$. If
$m_{b_0}\ge\mathcal E_*$ take $v=t_{b_0}$ and
$b=b_0$. Otherwise take $v$ at the first subsequent
attainment of $m=\mathcal E_*$ and $b$ the first
center at or above that cutoff. If there is no
attainment put $v=t_d$ and $b=d$.

From $t_J$ up to $v$ we have $m=o(T)$, first by
$m\lesssim R+T/u_{b_0}^2$ and then by
$T(t_{b_0})\gtrsim\mathcal T$. Thus \eqref{e:planeinhom}
holds on the final cube. Use $p(t)$ for the positive
free velocity of $k$ on each flight. For $t_J\le s\le t\le v$,
\[
     \|\mathcal P(t,s)\|\le C\exp\Big(\int_s^t p+C U\Big),
   \qquad M(t)\le M(t_J)\exp\Big(\int_{t_J}^t p+C U\Big)
\]
by the models. The bracket and the converse in
\eqref{e:principalplane} give $M(t_J)+\|Z(t_J)\|_\infty
\le\exp(S_J-Y_J+C\mathcal E_*)$. Integrate
\eqref{e:planeinhom} and use \eqref{e:principalplane}
at $v$, moving the cut to the end of a coincidence
interval if needed. This gives
\begin{equation}\label{e:integratedfast}
     d_1+d_2 \le
          \exp\Big(-Y_J-\int_{t_J}^v(h-q-p)+C\mathcal E_*\Big).
\end{equation}
Up to bounded integrated corrections per flight,
$h-q-p$ is the lesser transverse rate $g_1$ and is
at least $h/3$ on the subtraction steps.
If $s=t_b-v>0$, apply \eqref{e:cutrow} with the third
row surviving and the weights in \eqref{e:integratedfast}
on the first two. The constant derivative cost with
$\log\mathsf B=C\mathcal T/\ell^\gamma=o(\mathcal E_*)$
suffices. Hence, also for $s=0$,
\begin{equation}\label{e:restartrows}
   X_b\ge q s-O(1),\qquad
   Y_b\ge A_*+c(T(v)-A_*)+q u_b^2 s-C\mathcal E_* .
\end{equation}
In particular $F_b\ge F_0-O(F_0/\ell)$, since
$F_0=q(A_*+O(R U))$. Finally \eqref{e:goodloss} gives
\[
              \sum_{b\le i<d}N_i\lesssim
                    q u_b^2\mathcal T/\ell^\gamma\lesssim F_0/\ell .
\]
This proves \eqref{e:endingloss} in every case.

Finally $F_i\asymp W_j Z_j$ at an ending by
\eqref{e:twoaxisdepths}. Multiply \eqref{e:endingloss}
over the string and use \eqref{e:sloworders} and
\eqref{e:rate-weights}. This proves Theorem~\ref{t:logorders}.
\section{The largest light speed and the depth of an era}\label{s:dual}

The depth $Z_j$ and the denominator $Q_j$ determine much
more than the number of eras. Together they give the entire
history of the fastest light speed up to constant factors
in its logarithm.

\begin{theorem}\label{t:lightspeedlaw}
On every regular oscillatory tail, for large $t$,
\begin{equation}\label{e:speedenvelope}
       m(t)\asymp \sup_j\min\{Z_j,t/Q_j^2\}.
\end{equation}
For every $a>0$ this gives
\begin{equation}\label{e:speedpower}
        Z_j=O(Q_j^{2a})\quad\Longleftrightarrow\quad
                   m(t)=O(t^{a/(1+a)}).
\end{equation}
For $a=1$ both bounds are also equivalent to either of
\[
            h(t,o)m(t)=O(1),\qquad m(t)T(t)=O(t).
\]
The equivalences hold also with little $o$, or with a
subpower loss in each upper bound.
Whenever $m(t)=O(t^{1-\eta})$ for some $\eta>0$, successive
center times are polynomially related and one may use the
unshifted threshold $\tau=0$.
\end{theorem}

\begin{proof}
In \eqref{e:concavespeed} at $o$ subtract from each $m_v$
$\int_t^\infty (s-t)E(s)\,\dd s$ for a common positive
error bound $E=\cE$ on the right. All the resulting
functions are concave and eventually positive, hence so
is their infimum, $m$ minus the same integral. In particular
\begin{equation}\label{e:nearconcave}
                  m(t)\le C(t/s)m(s)\qquad(t\ge s\gg1).
\end{equation}

Let $s_j$ be the last center of era $j$ and $q^{(j)}$ its
value of $q$, so $q^{(j)}\asymp Q_j^{-2}$ by \eqref{e:denom}.
At the time used in \eqref{e:rate-start} we have $m\ge cZ_j$.
Up to that time after $s_j$, $h\gtrsim q^{(j)}$ since
the free value falls by at most a factor three at each
transition. Also $h'=-|n|^2/2+\cE(t)$ gives
$s_j h(s_j,o)\le Z_j+O(1)$ by integration.
Thus the time in \eqref{e:rate-start} is at most
$C Z_j Q_j^2$. Use \eqref{e:nearconcave} and monotonicity
to obtain $m(t)\gtrsim\min\{Z_j,t/Q_j^2\}$.

At the end of the central part of $s_j$ the least eigenvalue
of $G$ is $q^{(j+1)}+\cE(s_j)$ by \eqref{e:rate-flight}.
Choose $v$ so that $f$ there lies on this eigenline. The
bound on $m_v''$ and \eqref{e:rate-gaps} give
$m_v'\le 2q^{(j+1)}$ from then on. Initially $m_v\le C Z_j$
by the determinant. Including the short outgoing part by
monotonicity gives
\begin{equation}\label{e:speedline}
               m(t)\le C\big(Z_j+q^{(j+1)}(t-s_j)_+\big).
\end{equation}
For $Z_j Q_j^2\le t\le Z_{j+1} Q_{j+1}^2$ this proves
\eqref{e:speedenvelope}, since the supremum equals
$\max(Z_j,t/Q_{j+1}^2)$ on that interval. Dividing by
$t^{a/(1+a)}$, the maximum ratio on each such interval
is attained at an endpoint for the indicated supremum.
Its value at $Z_j Q_j^2$ is $(Z_j/Q_j^{2a})^{1/(1+a)}$.
This proves \eqref{e:speedpower}, including the variants
by taking limits or increasing $a$ by arbitrarily little.
In particular $m(t)=O(t^{1-\eta})$ gives a polynomial
bound for $Z_{j+1}$ in $Q_{j+1}$, hence in $s_j$ by
\eqref{e:rate-gaps}. The lower power bound on $T$ in
\eqref{e:rate-tube} bounds $s_{j+1}$ by a power of $s_j$.
This gives the same comparison for all adjacent centers
and allows $\tau=0$ in \eqref{e:rate-margin}.

For $s_j\le t\le s_{j+1}$ write $B_j=q^{(j)}Z_j$.
Using $m',T'\le Cq^{(j)}$ and \eqref{e:speedline} we get
\[
        m(t)T(t)-m(s_j) Z_j
                     \le C(B_j+B_{j+1})(t-s_j).
\]
Indeed use $Z_j$ times the increase of $m$ plus $m(t)$
times the increase of $T$, bounding the latter increase
also by $Z_{j+1}$. Sum these bounds, using
$Q_{j+1}\le s_j^C$ from \eqref{e:rate-gaps} for the
subpower version. This proves the product bound from
the depth bound. It implies the other two bounds since
$m\le T$ and $h\lesssim T/t$. Conversely $hm$ is at least
$cB_j$ at the time in \eqref{e:rate-start}, which is at most
$CZ_j Q_j^2$. This gives the converse also with subpower loss,
by absorbing $Z_j^{o(1)}$ on the left.
\end{proof}

\subsection{The coframe on a single vertical}

The lower estimate used a family of verticals through
a short spatial path. For the other direction we transport one
covector backwards through an era. Its length at the left
end of each flight measures an area spanned by coframe
rows. This gives an upper bound on the duration even if
the coframe is controlled only on the central vertical.

\begin{theorem}\label{t:dual}
On a regular oscillatory tail suppose at the centers alone
that
\begin{equation}\label{e:size}
               A_i^*=\log^+\|\Omega(t_i,o)\|=o(m_i),
                         \qquad m_i=m(t_i).
\end{equation}
Then $t_{i+1}\le t_i^C$ eventually, one can take $\tau=0$
and
\begin{equation}\label{e:upper}
     Z_j\le Q_j^{2+o(1)},\qquad h(t,o)m(t)\le t^{o(1)},
                    \qquad m(t)T(t)\le t^{1+o(1)} .
\end{equation}
If for some $\epsilon>0$
\begin{equation}\label{e:sumsize}
                A_i^*=O\big(m_i/(\log m_i)^{1+\epsilon}\big),
\end{equation}
then $Z_j\le C Q_j^2$, $h(t,o)m(t)\le C$ and
$m(t)T(t)\le Ct$.

More generally let
\begin{equation}\label{e:weightedframe}
      \mathcal W_j=\sum_{s_j\le t_i\le s_{j+1}} q_i u_i A_i^* .
\end{equation}
For \eqref{e:upper} it suffices that
$\mathcal W_j=o(q^{(j)}Z_j)$, and for the bounds with a
constant it suffices that $\sum_j\mathcal W_j<\infty$.
\end{theorem}

In fact in each era with centers $a$ through $b$ one may
choose a new label $x$ and measure the coframe at $x$ for
indices $a-1$ through $b+1$. The vertical segment must stay
inside the tube of \eqref{e:rate-tube} and the bounds must hold
uniformly on the chosen segments. We prove this version,
using $A_i^*$ for the largest of the tested logarithms at
center $i$.

\subsection{The propagators}

On one such vertical put
\[
      P=\Omega^+\Omega^{-1},\qquad
      C_D=D^+D^{-1}=(N^+/N)P^{-t}.
\]
The generators are $k$ and $-G$, respectively.
First take $s$ at the end of the left central part, so
$T(s)\le2S_i$ and $s\le t_i^C$. On the remaining interval
to $t_{i+1}$ use the right incoming axes. The integral of
the matrix error against the model is $\cE(s)$, independently
of the length of the wait. Indeed on the free interval
integrate $k'=\cE(t)$ backwards from the incoming end as
in Section~\ref{s:regular}. The positive free velocity is
$p$, and the least free eigenvalue of $G$ is $q^+\le p$.
Normalize the two propagators on each subinterval of length
$l$ by $e^{-pl}$ and $e^{q^+ l}$, respectively. The diagonal
models are then bounded on all subintervals with a positive
lower bound on the corresponding extremal component. The
half transition costs a constant. Variation of constants
gives the same bounds for the actual propagators.

The inverses of $D,\Omega$ at $s$ cost at most $e^{C S_i}$
by the determinant and speed bounds. Use the lower bound
for the $D$ propagator at $o$, and that for the $\Omega$
propagator at the chosen point. They yield
\[
       m_{i+1}\le C S_i+p(t_{i+1}-s),\qquad
       p(t_{i+1}-s)\le C S_i+A_{i+1}^* .
\]
Thus $p(t_{i+1}-s)=O(S_i)$ under \eqref{e:size}.
Under either weighted hypothesis $p A_{i+1}^*\lesssim S_i$
since $p=q_{i+1}u_{i+1}$. In both cases this proves
polynomial comparability by \eqref{e:rate-gaps}, before
any matching of axes on the two sides of the wait.

We can now compare on the entire flight using the left axes
with the ordering in \eqref{e:rate-flight}. The following
normalized propagators differ from the corresponding
diagonal models by $\cE(t_i)$.
\begin{enumerate}
\item For $e^{-L}P$ the second model entry is between two
positive constants and the other entries are bounded.
\item If $u>2$, the model of $e^{q\Delta}C_D$ has third entry
one and the other entries at most one. Indeed on both half
transitions $G_{33}=q$ and $G\ge qI$ in the model.
\item If $1<u<2$, for $e^{-\omega\Delta}P^{-t}$ the first
model entry is bounded above and below by positive constants,
and the other entries are bounded.
\end{enumerate}
For the last assertion $-\omega$ is the most negative free
velocity. In each case the model with this normalization
is bounded on every subinterval, so that the comparison
again follows by variation of constants.

\subsection{An exact length recursion}

At the last center of an era use the flight to the first
center of the next era. Set $b_*=e^{-L}P^t e_2$ and let
$f_i$ be the normalized orthogonal projection of $e_3$ on
$b_*^\perp$. The preceding estimates give
$f_i=e_3+\cE(t_i)$. At each earlier center of this era set
\begin{equation}\label{e:back}
                 f_i=e^{q\Delta} C_D^t f_{i+1},
      \qquad x_i=-\log|D(t_i,x)^t f_i| ,
\end{equation}
using the definition of $x_i$ also at the last center.
Choose consistent signs for the third axes. Then
$f_i=e_3+\cE(t_i)$ throughout since the normalized model
has norm one and preserves this axis, and the errors sum
to $\cE(t_i)$ as the center times are eventually at least
one unit apart. Thus
\begin{equation}\label{e:x}
      c m_i\le x_i\le S_i+A_i^*+C,\qquad
                  x^+=x_i+q\Delta\quad(u>2).
\end{equation}
The upper bound uses $D^{-t}=\Omega/N$. The equality
follows directly from \eqref{e:back}. In particular no
quotient of two approximate small rows occurs here.

On a subtraction step let $v$ be the normalized projection
of $e_2$, in the old order at the right end, on
$f_{i+1}^\perp$. Then $b_*=e^{-L}P^t v$ satisfies
$b_*\perp f_i$ by the relation between the propagators.
On the last step use $v=e_2$ with the same orthogonality
by construction. In both cases $|b_*|\asymp1$ so we can
choose bounded $a_*$ with $b_*\times a_*=f_i$. It follows
from the cofactor identity in \eqref{e:rate-frame} that
\[
     \alpha |D^t f_i|
     =|\Omega^t b_*\times\Omega^t a_*|
                  \le C e^{-L}\|\Omega^+\|\,\|\Omega\| .
\]
Hence
\begin{equation}\label{e:cap}
                      L\le x_i+C+A_i^*+A_{i+1}^* .
\end{equation}

To pass to the next era use its chosen vertical on this
last flight and take $v=e^{-\omega\Delta}P^{-t}e_1$.
The new third axis is the old first axis, so
$|v\cdot f_{i+1}|\ge c$ and
$|(\Omega^+)^t v|\le e^{-\omega\Delta}\|\Omega\|$.
Pairing this coframe row with $(D^+)^t f_{i+1}$ gives
\begin{equation}\label{e:turncap}
    x^+\le S^+-\omega\Delta+C+A_i^*
               \le S+(u-1)L+C'+A_i^* \qquad (1<u<2).
\end{equation}
The row directions at the two chosen points need never
be compared.

\subsection{Summing with the losses in expansion}

Now take
\[
   F_i=q_i\big(S_i+(u_i^2-1)x_i\big),\qquad w_i=q_i(u_i^2+u_i+1).
\]
By \eqref{e:x} we have $F_i\gtrsim w_i m_i$.
Set $r=u-1$ and
\[
    a_i=L-x_i,\qquad
    b_i=\begin{cases}
           0,&u>2,\\
           x^+-S_i-r L,&1<u<2 .
         \end{cases}
\]
Substituting \eqref{e:rate-flight} and \eqref{e:x} yields
\begin{equation}\label{e:rate-diff}
 \frac{F^+-F_i}{q}=\alpha_i a_i+\beta_i b_i+O(1),\qquad
 (\alpha_i,\beta_i)=
 \begin{cases}
       (2u-1,0),& u>2,\\
       (u^2-1,1-r^2),&1<u<2 .
 \end{cases}
\end{equation}
The expansion loss is $w_i-w_{i+1}=2q_i u_i$. Here
$\alpha_i+\beta_i\le2u_i$ and $\alpha_i\le3(u_i-1)$.
Hence the two coframe estimates \eqref{e:cap} and
\eqref{e:turncap} give
\begin{equation}\label{e:framecost}
   \sum_{s_j\le t_i<s_{j+1}}
       q_i\big(\alpha_i(a_i)_++\beta_i(b_i)_++1\big)
                  \lesssim q^{(j)}+\mathcal W_j .
\end{equation}
Indeed the cost at the right end has weight at most
$3q_{i+1}u_{i+1}$ even on a reciprocal step, and
$\sum_{s_j\le t_i<s_{j+1}} q_i u_i\lesssim q^{(j)}$.
Denote the value of $F$ at $s_j$ by $b(j)\ge q^{(j)} Z_j$.
If $\mathcal W_j=o(q^{(j)}Z_j)$ we have
$b(j+1)\le(1+o(1))b(j)$ and hence $b(j)\le e^{o(j)}$.
If the $\mathcal W_j$ sum, then $b(j)$ is bounded.
The same holds if $\sum_j\mathcal W_j/(q^{(j)}Z_j)<\infty$
by summing the relative increases, since the $1/Z_j$
sum by \eqref{e:universal}. In this case the $\mathcal W_j$
therefore sum as well. Use \eqref{e:denom} and
Theorem~\ref{t:lightspeedlaw} to conclude.
To deduce the weighted bounds from \eqref{e:size} and
\eqref{e:sumsize} we look inside the era.

\subsection{The clock within one era}

The size hypothesis already fixes the depth of each
long era within a constant factor relative to the preceding
one. In the notation of Theorem~\ref{t:holder}, under
\eqref{e:size} we have
\begin{equation}\label{e:eracomparison}
  Z_{j+1}\asymp U^2 Z_j,\qquad
  S_i\asymp R U i\qquad(3\le i\le d).
\end{equation}
For the two other estimates in \eqref{e:withinera} the
reverse bounds hold with a factor $C_\epsilon(U/u_i)^\epsilon$
for every $\epsilon>0$. Already for
$A_i^*=O(m_i/\log m_i)$ one can take $\epsilon=0$.

Indeed on entering the era,
\[
         x_1\lesssim R,\qquad q t_1\lesssim R/U,\qquad
                       S_1\lesssim R U .
\]
The flight from the preceding end has $L\le C R+o(x_1)$
by \eqref{e:cap} and \eqref{e:x}, while
\eqref{e:turncap} gives $x_1\le C R+L/U$. Use
$q s_j\lesssim R/U^2$, $q(t_1-s_j)=L/U$ and
\eqref{e:rate-flight}. On subtraction steps,
\[
   (u_i-1)(x_{i+1}-x_i)=L_i
                     \le x_i+\eta(x_i+x_{i+1}),\qquad \eta=o(1).
\]
Thus $x_{i+1}/x_i\le (u_i/(u_i-1))(1+C\eta/u_i)$, giving
$x_i\lesssim_\epsilon R(U/u_i)^{1+\epsilon}$. For
$A_i^*=O(m_i/\log m_i)$ we have $\eta\log U=O(1)$ by the lower
power bound on $m$ and $\log U=O(\log R)$. In both
cases $L_i\le C x_i$.
The time estimate now follows by summing
$q\Delta_i=L_i/(u_i-1)$ and using
\[
           \sum_{k<i}\frac{U}{u_k(u_k-1)}
                         =\frac{i-1}{u_i}.
\]
For depth sum the bounds $C R U (U/u_k)^{1/2}$ for
the increments, using $\epsilon=1/2$. Their sum through
$i$ is $O(R U i)$ by splitting at $U/2$. This proves
\eqref{e:eracomparison}, including the end comparison
for one or two centers by monotonicity.

Thus, numbering the preceding ending as center zero,
\[
      q_0 u_0 m_0+ q\sum_{i=1}^d u_i m_i
      \lesssim q_0 R + q R U^{3/2}\sum_{i=1}^d u_i^{-1/2}
      \lesssim q_0 R .
\]
This gives $\mathcal W_j=o(q_0 R)$ under \eqref{e:size}
and $\mathcal W_j/(q_0 R)\lesssim(\log R)^{-1-\epsilon}$
under \eqref{e:sumsize}, since $m_0\ge R^c$.
The latter bound is summable by \eqref{e:universal}.
This proves Theorem~\ref{t:dual}.

At an era ending the contraction and the time remember
the previous depth as well. Set $l=j$ for $d_j\ge2$
and $l=j-1$ for $d_j=1$. For both $B=m(s_j)$ and
$B=q^{(j)}s_j$ we have
\begin{equation}\label{e:endtime}
        Z_{l-1}U_l\lesssim B
                     \lesssim_\epsilon Z_{l-1} U_l^{1+\epsilon}.
\end{equation}
The lower bound holds on every regular tail. The upper
uses \eqref{e:size}, with $\epsilon=0$ allowed as above.
In this last case both quantities are comparable to the
geometric mean of $Z_{l-1}$ and $Z_l$.

For $d_j\ge3$ this follows directly. For $d_j=2$ or
two successive ones the two centers after $s_{l-1}$
have frequencies comparable to $q^{(j)}$.
At the second, $m\gtrsim Z_{l-1}$ by \eqref{e:rate-start}.
If $q^{(j)}s_j=o(Z_{l-1})$, then $m$ is comparable to
$Z_{l-1}$ at both centers since $m'\le C h$ and
$h\lesssim q^{(j)}$ between them, while
$T\le Z_{l-1}+O(q^{(j)}s_j)$ there.
This contradicts Proposition~\ref{p:length}.
The upper bounds follow from \eqref{e:eracomparison} and
$q^{(j)}s_j\lesssim Z_j$. Finally, for a single one after
a digit of at least two, the lower bounds persist by
monotonicity and the two values of $q$ are comparable.
The increase in either $m$ or $q^{(j)}t$ over this last
flight is $O(L)$. By \eqref{e:cap} the displacement is at
most the preceding $x$ plus $O(1)+o(m(s_{j-1})+m(s_j))$.
Absorption gives the upper bounds.

\subsection{A limiting coefficient for the depth}

The two estimates can be compared more precisely if one
keeps both neighbouring complete quotients at an ending.
Put
\[
     \Pi_j=U_1\cdots U_j,\qquad q_*=q^{(1)}U_1^2 ,
                    \qquad q^{(j)}=q_*/\Pi_j^2 .
\]

\begin{theorem}\label{t:depthlimit}
If $\sum_j\mathcal W_j<\infty$, in particular under
\eqref{e:sumsize}, then for some $\Lambda\ge0$,
\begin{equation}\label{e:depthlimit}
  \frac{Z_j}{\Pi_j\big(Q_j-Q_{j-1}/(1+U_{j+1})\big)}
                         \longrightarrow \frac{\Lambda}{q_*}
\end{equation}
with finite total variation. The limit is positive precisely
when $\limsup m(t)/\sqrt t>0$. In this case
$Z_j\asymp Q_j^2$ and $\mathscr N_z(Y)=\max\{j:Q_j^2\le Y\}+O(1)$.
\end{theorem}

\begin{proof}
Summing \eqref{e:framecost} and using positivity of $F_i$
in \eqref{e:rate-diff} gives
\begin{equation}\label{e:totaldiff}
  \sum_i \big(|F_{i+1}-F_i|
        +q_i(\alpha_i|a_i|+\beta_i|b_i|)\big)<\infty,\qquad
                       F_i\longrightarrow\Lambda .
\end{equation}

For a center $i$ in era $j$ write
\[
   \chi_i=q_i u_i x_i,\quad c_j=Q_{j-1}/\Pi_j,\quad
               E_i=(u_i-1/u_i)(\chi_i-c_j F_i).
\]
On subtraction $\chi^+=\chi_i+q a_i$. At an ending,
$r=1/U_{j+1}$ and
\[
   \chi^+=r F_i-r^2\chi_i+q r(r a_i+b_i),\qquad
                    c_{j+1}=r-r^2 c_j .
\]
Consequently $|E^+|\le |E_i|+\delta_i$ on subtraction
and $|E^+|\le \tfrac23|E_i|+\delta_i$ at an ending, with
$\sum_i\delta_i<\infty$. In fact $u_i c_j\le1$, and
in the second case the multiplier of $|E_i|$ is
$(1-r^2)(1+r)/(2+r)\le2/3$.
The other terms cost at most a constant times the
summand in \eqref{e:totaldiff}.
Hence the maxima of $|E_i|$ over successive eras sum.
Now
\begin{equation}\label{e:fractiondepth}
  q_i S_i=\big(1-(u_i-1/u_i)c_j\big)F_i-E_i .
\end{equation}
At the ending the coefficient is
$(Q_j-Q_{j-1}/(1+U_{j+1}))/\Pi_j\asymp1$.
This proves \eqref{e:depthlimit}, including the variation
bound. The remaining claims follow from
Theorem~\ref{t:lightspeedlaw} and \eqref{e:comparison}.
In particular \eqref{e:slicelog} ensures
$\Lambda>0$ by Theorem~\ref{t:logorders}.
\end{proof}

In terms of the future $x=1/U_{j+1}$ and reversed past
$y=Q_{j-1}/Q_j$, the denominator in \eqref{e:depthlimit}
divided by $Q_j^2$ is
\[
             (1+xy)\left(1-\frac{xy}{1+x}\right)
                        =1+\frac{x^2y(1-y)}{1+x}.
\]
This recovers the factor in the curvature law for the
prescribed solutions of \cite[Section 16]{Prescribed}.
Here it follows from the transport equations on the
observed tail. For example if the pairs are dense
in the unit square, the cluster set of $Z_j/Q_j^2$ is
$(\Lambda/q_*)[1,9/8]$.

One can also test positivity directly on the coframes.
Take the area and, at an ending, the height
\[
 \mathfrak A_i=|\Omega^t a_*\times(\Omega^+)^t v|,\qquad
 \mathfrak H_i=
  \frac{|(\Omega^t e_1)\cdot((D^+)^t f_{i+1})|}
             {|(D^+)^t f_{i+1}|},
\]
using for each quantity the vertical and vectors in
the proof of \eqref{e:cap} and \eqref{e:turncap},
respectively. Put $\mathfrak H_i=1$ elsewhere.
The cofactor and pairing identities there give
$\log\mathfrak A_i=a_i+O(1)$ and
$\log\mathfrak H_i=b_i+O(1)$. Under $\sum_j\mathcal W_j<\infty$,
$\Lambda>0$ if and only if
\[
    \sum_i\frac{q_i}{F_i}
       \big(\alpha_i\log^+(1/\mathfrak A_i)
                +\beta_i\log^+(1/\mathfrak H_i)\big)<\infty .
\]
Necessity follows from \eqref{e:totaldiff}, and sufficiency
by summing the relative decreases in \eqref{e:rate-diff}.
Indeed $q_i u_i/F_i\lesssim\log(w_i/w_{i+1})/m_i$.
Through $\log t_i\le 2^k$ the logarithms sum to $O(2^k)$
by \eqref{e:rate-gaps}, while $m_i\gtrsim t_i^{1/b}$.

\subsection{The correction from the two inactive rows}

Write
\begin{equation}\label{e:localcoefficient}
    K_j=\frac{Q_j-Q_{j-1}/(1+U_{j+1})}{\Pi_j}\asymp1,\qquad
    \Lambda_j=q^{(j)}Z_j/K_j .
\end{equation}
We compare the sequence $\Lambda_j$ with the row quantity
$F_i$ of \eqref{e:loweraction}, using the cubes in the proof
of Theorem~\ref{t:logorders} with any choice of orders
in \eqref{e:logorders}.
Keep $c_j$ from the proof of Theorem~\ref{t:depthlimit}
and for a center in era $j$ put
\[
   D_i^*=q_i(S_i-X_i-Y_i),\quad
   \chi_i=q_i u_i X_i,\qquad
   E_i=u_i(\chi_i-c_j F_i).
\]
This weight retains the accuracy of $\chi_i$ even
at an ending with $u_i$ close to one. In place of
\eqref{e:fractiondepth} we have
\begin{equation}\label{e:fractionrows}
   q_i S_i=\big(1-(u_i-1/u_i)c_j\big)F_i+D_i^*-(1-u_i^{-2})E_i .
\end{equation}
At the ending, the coefficient of $F_i$ is $K_j$.
For the next estimate use the local numbering $0,\ldots,d$
from the ending of era $j$ through that of era $j+1$.
In particular $F_0\asymp\Lambda_j$, $F_d\asymp\Lambda_{j+1}$
by \eqref{e:twoaxisdepths}.

\begin{lemma}\label{l:rowcorrection}
On every regular tail, with $R=Z_j$, $\psi_j$ from
\eqref{e:sloworders}, $U=U_{j+1}$ and
$\delta_j=|F_d-F_0|+F_0/\psi_j$,
\begin{equation}\label{e:rowcorrection}
 \begin{aligned}
   F_d&\ge(1-C/\psi_j)F_0,\\
   |D_d^*|&\le U^{-2}|D_0^*|+C\delta_j,\qquad
   |E_d|\le\tfrac12|E_0|+C\delta_j .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
The first estimate is \eqref{e:endingloss}. For the others
we can assume $F_d\le2F_0$, since $|D_d^*|+|E_d|\lesssim F_d$.
As in that proof it suffices to work with $\ell$ in place
of $\psi_j$ in $\delta_j$, letting $\psi_j/\ell$ tend
to infinity arbitrarily slowly.
Use \eqref{e:rowincrements} and write $r=u_i-1$.
The exact transport up to the bounded depth error
in \eqref{e:rate-flight} is
\[
\begin{aligned}
 D_{i+1}^*&=\frac{q_{i+1}}{q_i}D_i^*
             +q_{i+1}(a_i^L-a_i^X-a_i^Y+O(1)),\\
 \chi_{i+1}&=
 \begin{cases}
   \chi_i+q_i(a_i^L+r a_i^X),&u_i>2,\\
   r F_i-r^2\chi_i+q_i r(r a_i^L+a_i^Y),&1<u_i<2 .
 \end{cases}
\end{aligned}
\]
Hence $|D_i^*|$ and $|E_i|$ propagate with respective
multipliers $q_{i+1}/q_i$ and $1$ on subtraction,
$q_{i+1}/q_i$ and at most $1/2$ at an ending, with
additive errors at most
\begin{equation}\label{e:rowcost}
             C\big(|F_{i+1}-F_i|+N_i+q_i\big).
\end{equation}
Indeed the three terms in the increment of $F_i$
have sum of absolute values $F_{i+1}-F_i+2N_i$.
These weights cover also the errors in the second
line multiplied by $u_{i+1}$. At an ending the
multiplier of $|E_i|$ is $u_{i+1}r^2/u_i=1/(U+1)$
by $c_{j+1}=r-r^2 c_j$.
The first multiplier has product at most $1/4$ over
two consecutive eras since $U_j U_{j+1}\ge2$.

Use the fixed cubes in the proof of \eqref{e:endingloss}.
The final restriction
to a smaller cube, if needed, increases $X_d,Y_d$.
It therefore changes both errors by at most a constant
times the increase in $F_d$ and can be included in the
total variation below.

For $U\le\ell^{2\lambda}$ we proved
$\sum_{i<d}N_i\lesssim F_0/\ell$. Thus the sum of
\eqref{e:rowcost} is $O(\delta_j)$, since
$\sum_{i<d}q_i\lesssim q_0$ and the total variation
is bounded by the endpoint difference plus twice
the sum of the $N_i$.

In the other cases the same bound on \eqref{e:rowcost}
holds on the final portion, from $J$ or $b$ in the
proof of \eqref{e:endingloss}, since there we have the
same estimate on $\sum N_i$ and $F_0-O(F_0/\ell)\le
F_J$ or $F_b$. For $U>\ell^{1+2\lambda}$,
\eqref{e:restartrows} and $S_b=T(v)+q(u_b^2+u_b+1)s+O(1)$
give
\[
       q\big(|T(v)-A_*|+u_b^2 X_b+u_b^2 q s\big)
                                         \lesssim \delta_j .
\]
Here $F_0=q A_*+O(F_0/\ell)$. Thus
$|D_b^*|+|E_b|\lesssim\delta_j$ by \eqref{e:sumrowupper}
and $u_b c_{j+1}\lesssim 1/\ell$.

For intermediate digits first suppose
$S_{k+1}\le K R U$ as in \eqref{e:mediumgain}. That
estimate gives
\[
    |F_k-F_0|+q u_J\sum_{i=k}^{J-1}|L_i-\nu_i|
                +q u_J^2 |X_J-\nu_J|\lesssim\delta_j .
\]
Use \eqref{e:directloss} through $k$ and
\eqref{e:gaineddepth} for the negative terms. Hence
through $k$ the sum of \eqref{e:rowcost} is $O(\delta_j)$.
Now $u_J|\chi_J-\chi_k|\lesssim\delta_j$ by
\eqref{e:idealinc}, with $X_k=\nu_k+\cE$. Consequently
$|E_J|\le|E_k|+C\delta_j$ since $u_J\le u_k$ and
$u_J c_{j+1}\le1$. By the bound on $Y_J$ used in
\eqref{e:restartmedium} and the choice of $B$ there,
\[
       -C F_0/\ell^\gamma\le D_J^*
                  \le D_k^*+C\delta_j .
\]
The lower bound uses \eqref{e:sumrowupper}. This gives
the two required estimates from center $k$ to $J$.

Finally if $S_{k+1}>K R U$, equation \eqref{e:mediumlarge}
and the same bounds for negative terms give
\[
 q\Big(S_{k+1}+U^2|\nu_{k+1}-A|
           +u_J\sum_{i=k+1}^{J-1}|L_i-\nu_i|
           +u_J^2 |X_J-\nu_J|\Big)\lesssim\delta_j .
\]
Again $|D_J^*|\lesssim\delta_j$ by the bound on $Y_J$.
Also $u_J|\chi_J-q U A|\lesssim\delta_j$ by
\eqref{e:idealinc}. Since $c_{j+1} F_0=q U A+O(qR)$
and $q U R\lesssim\delta_j$, this bounds $|E_J|$
as required.
\end{proof}

\begin{theorem}\label{t:clockalternative}
If \eqref{e:logorders} holds with $\sum_j1/J_j<\infty$,
the quotient in \eqref{e:depthlimit} tends to a positive
finite limit or to infinity. In the finite case it has
bounded total variation. This case occurs precisely when
$m(t)=O(\sqrt t)$, and then
\[
           \mathscr N_z(Y)=\max\{j:Q_j^2\le Y\}+O(1).
\]
In particular the alternative holds under \eqref{e:slicelog}
on a single slice, hence for Gevrey fields there.
\end{theorem}

\begin{proof}
At the endings $F_i\asymp\Lambda_j$. By
\eqref{e:sloworders} and \eqref{e:rowcorrection} the
relative decreases from ending to ending sum.
After division by the product of the lower factors, which
is bounded away from zero, these values are nondecreasing.
Thus they tend to infinity or have finite total variation
and converge to $\Lambda>0$. We work in the latter case.

We then have $\sum_j\delta_j<\infty$.
By \eqref{e:rowcorrection}, $|D_i^*|$ and $|E_i|$ sum
over the endings, since the multiplier for $D_i^*$ has
product at most $1/4$ over two consecutive eras.
Equation \eqref{e:fractionrows}
now gives $\Lambda_j\to\Lambda$ with bounded total
variation. The remaining assertions follow from
Theorem~\ref{t:lightspeedlaw} and \eqref{e:comparison}.
\end{proof}

\subsection{The radial motion of the logarithmic scale factors}

The same coefficient has a geometric meaning between
transitions. At $o$ let $e^{-\beta_a}$ be the principal
lengths of the spatial metric relative to a fixed
Euclidean metric on the labels. Put
\[
    M=-\tfrac12\log(DD^t),\qquad
    \mathcal R=\tfrac12\Big(\Big(\sum_a\beta_a\Big)^2
                              -\sum_a\beta_a^2\Big)
        =T^2-\tfrac12\tr M^2+\tfrac12(\log\alpha)^2 .
\]
Indeed $M-TI=\tfrac12\log(\Omega\Omega^t)$ and
$\tr M=2T+\log\alpha$ in orthonormal label coordinates.
Thus $2\mathcal R$ is the squared radius in the Lorentzian
geometry of the scale factors\articlelink{}{ of \cite[Section 3.3]{DHN}}.
We use the principal lengths so that no triangular
decomposition or limiting spatial frame is needed.

\begin{theorem}\label{t:radialclock}
On a regular oscillatory tail let
\[
    \mathcal P_j=\int_{s_j}^{s_{j+1}}
               \big(\tr((M-TI)n^2)\big)_+\,\dd t .
\]
If $\mathcal P_j=o(q^{(j)}Z_j)$, then
\begin{equation}\label{e:slowcoefficient}
                      \Lambda_{j+1}/\Lambda_j\longrightarrow1
\end{equation}
and uniformly for $s_j\le t\le s_{j+1}$,
\begin{equation}\label{e:radialclock}
      \mathcal R'(t)\sim \mathcal R(t)/t\sim\Lambda_j,\qquad
      \int_{s_j}^{s_{j+1}}|\mathcal R''|\,\dd t=o(\Lambda_j).
\end{equation}
If $\sum_j\mathcal P_j<\infty$, then $\mathcal R'(t)$,
$\mathcal R(t)/t$ and $\Lambda_j$ approach the same
finite limit $\Lambda\ge0$, and $\mathcal R'$ has bounded
total variation.

Both assertions hold with $\mathcal W_j$ in place of
$\mathcal P_j$ at $o$, in particular under \eqref{e:size}
and \eqref{e:sumsize}, respectively. The conclusion
\eqref{e:slowcoefficient} from the first bound on $\mathcal W_j$
also holds with the changing verticals of Theorem~\ref{t:dual}.
\end{theorem}

\begin{proof}
We first give the radial equation. In an eigenbasis of $M$
with eigenvalues $\lambda_a$ put $x_{ab}=\lambda_a-\lambda_b$.
Differentiating $DD^t=e^{-2M}$ in the transported frame
gives $M'_{ab}=x_{ab}\coth(x_{ab})G_{ab}$ in this basis,
using the continuous value one at zero. Indeed the
coefficient in the derivative of the exponential is the
divided difference of $e^{-2\lambda}$, and
$(DD^t)'=-GDD^t-DD^tG$. Consequently
\begin{equation}\label{e:radialdissipation}
 \begin{aligned}
    \mathcal R'&=2Th-\tr(MG),\\
    \mathcal R''+\mathcal J
       &=\tr((M-TI)n^2)+\tfrac12|n|^2+\cE(t),\\
    \mathcal J&=\sum_{a,b}\big(x_{ab}\coth(x_{ab})-1\big)
                           |G_{ab}|^2\ge0 .
 \end{aligned}
\end{equation}
Here $G'=-n^2+\cE$ and $2h^2-\tr G^2=|n|^2/2+\cE$
by the equations and \eqref{e:rate-model}.
Since $2h'=-|n|^2+\cE$, it follows that
\begin{equation}\label{e:radialvariation}
 \int_{s_j}^{s_{j+1}}\big(|\mathcal R''|+\mathcal J\big)\,\dd t
 \lesssim \mathcal P_j+q^{(j)}
                 +|\mathcal R'(s_{j+1})-\mathcal R'(s_j)| .
\end{equation}
The increase of $\mathcal R'$ alone is at most
$\mathcal P_j+O(q^{(j)})$.

Whenever adjacent times are polynomially related,
in particular under either weighted coframe hypothesis
at $o$, we have $\mathcal P_j\lesssim q^{(j)}+\mathcal W_j$.
Indeed
the largest eigenvalue of $M-TI$ is $\log\|\Omega\|_{\op}$.
On each flight the supremum of $\|\Omega\|$ is bounded by
a constant times the sum of the two endpoint norms.
Use the matched axes, integrating the expanding second
row backwards and the other two forwards. The diagonal
propagators cost a constant in these directions, and the
off-diagonal errors cost $\cE$ times the supremum and
are absorbed. On the outgoing half of the left central
part one has even $\log\|\Omega\|\le A_i^*+C(1+|w|)$
by the upper eigenvalue of $k$ in \eqref{e:rate-model}.
Thus that half costs $O(q_i u_i(1+A_i^*))$ in $\mathcal P_j$,
and the right half at most
$C q_{i+1}u_{i+1}(1+A_i^*+A_{i+1}^*)$. Sum as in
\eqref{e:framecost}, using $\cE(t)$ on the free regions.

\subsection*{Comparison at the endings}
Denote the value of $F$ at $s_j$ in Lemma~\ref{l:rowcorrection}
by $a_j$. Write $b_j=\mathcal R'(s_j)$. At any center
in principal axes,
\[
     \mathcal R'(t_i)=q_i(M_{22}+u_i^2 M_{33})
                         +O(q_i(1+u_i^2)).
\]
By concavity of the logarithm $M_{ll}\ge-\log |D_l|$.
At the ending, therefore, $M_{22}\ge Y_i$, $M_{33}\ge X_i$
and $M_{11}\ge X_i+Y_i-o(S_i)$ by the active bracket
used in \eqref{e:sumrowupper}. Thus
\begin{equation}\label{e:radialrows}
       a_j-O(q^{(j)})\le b_j
           \le a_j+C|D_i^*|+o(\Lambda_j)
\end{equation}
by the trace, since $u_i<2$ here. In particular
$b_j\asymp a_j\asymp\Lambda_j$ on every regular tail.

When $\mathcal P_j=o(q^{(j)}Z_j)$ we now have
\[
    a_{j+1}\ge(1-o(1))a_j,\qquad b_{j+1}\le(1+o(1))b_j .
\]
For the assertion with changing verticals use instead
for $b_j$ the ending value of the backwards transport
in \eqref{e:rate-diff}. Again $b_j\asymp\Lambda_j$
since $A_0^*=o(Z_j)$ there, and the second inequality
holds by \eqref{e:framecost}. The same estimate bounds
the sum in \eqref{e:totaldiff} over this passage by
$C|b_{j+1}-b_j|+o(b_j)$. Thus the corresponding ending
errors $E_i$ in \eqref{e:fractiondepth} contract
with factor at most $2/3$ and this additive bound.

Take any $j\to\infty$ and divide all quantities at
endings $j+k$ by $\Lambda_j$ for each fixed integer $k$.
The three sequences $a,b,\Lambda$ are bounded above and
away from zero with common bounds in the limit, by
iterating the opposite inequalities and using comparability.
Extract limits simultaneously for all $k\in\mathbb Z$,
including the normalized errors and the bounded coefficients
in their recursions. The limits of $a$ are nondecreasing
in $k$ and those of $b$ nonincreasing. The increments
of both tend to zero as $k\to\pm\infty$. Thus the errors
$D^*,E$ tend to zero at both ends by \eqref{e:rowcorrection}
and the corresponding bound for the backwards transport,
taking two steps for $D^*$. By \eqref{e:fractionrows}
and either \eqref{e:radialrows} or \eqref{e:fractiondepth},
the two monotone sequences agree at both ends.
They are constant and equal. The contractions now give
zero errors everywhere, so the common constant is one.
This proves \eqref{e:slowcoefficient}. If that relation
is given directly, omit $b$ in the argument. The normalized
$\Lambda_{j+k}/\Lambda_j$ already tend to one for each $k$.
In particular under \eqref{e:slowcoefficient} alone,
at endings
\begin{equation}\label{e:endingsaturation}
           a_j\sim\mathcal R'(s_j)\sim\Lambda_j,\qquad
                         |D_i^*|+|E_i|=o(\Lambda_j).
\end{equation}

For the small relative bound on $\mathcal P_j$,
\eqref{e:radialvariation} gives \eqref{e:radialclock}
for the derivative. To integrate, note that
$s_i/s_j\lesssim 2^{i-j}$ for $i\le j-2$ by
\eqref{e:endtime} and \eqref{e:denom}. Indeed
$q^{(j)}s_j\gtrsim Z_i\gtrsim q^{(i)}s_i$.
Thus after division by $t\Lambda_j$ the contributions
from earlier eras have a summable geometric bound by
\eqref{e:slowcoefficient}, and on any fixed number of
recent eras $\mathcal R'/\Lambda_j\to1$ uniformly.
This proves the assertion for $\mathcal R/t$.

Finally, if the $\mathcal P_j$ sum, the positive variation
of $\mathcal R'$ is finite. Since $b_j>0$ eventually,
the total variation is finite as well. If the limit
vanishes, $\Lambda_j\to0$ by comparability. Otherwise
$\mathcal P_j=o(q^{(j)}Z_j)$ and \eqref{e:radialclock}
applies.
\end{proof}

\subsection{Radial bounds without a coframe hypothesis}

\begin{theorem}\label{t:radialbounds}
On every regular oscillatory tail,
\begin{equation}\label{e:radialbounds}
       \Lambda_j\lesssim\mathcal R'(t)
         \lesssim\frac{m(t)T(t)}t\lesssim\Lambda_{j+1}
                     \qquad(s_j\le t\le s_{j+1}) .
\end{equation}
The lower limits of $\mathcal R'$, $\mathcal R/t$,
$mT/t$ and $\Lambda_j$ are comparable, and so are the
upper limits. In particular in the divergent case of
Theorem~\ref{t:clockalternative} the radial derivative
tends to infinity.
\end{theorem}

\begin{proof}
Order the $\beta_a$ decreasingly, so $\beta_1=T-m$,
and write $\beta_\perp=(\beta_2,\beta_3)$. At almost
every time $\beta'$ is the negative diagonal of $k$
in a principal frame of $\Omega\Omega^t$, by
differentiation, diagonalizing the derivative on a
multiple eigenspace. Hence $|\beta'|\le h+|\cE|$
and $|\beta|\le T+C$. With $g=m'$ we obtain
\[
     |\beta_\perp|\lesssim\sqrt{Tm},\qquad
     |\beta_\perp'|\lesssim\sqrt{h g},\qquad
     \mathcal R'\lesssim hm+Tg\lesssim mT/t
\]
by \eqref{e:concavespeed} and $h\lesssim T/t$.
For the last bound in \eqref{e:radialbounds} sum the
increases of $mT$ in the proof of Theorem~\ref{t:lightspeedlaw}.
Indeed $\Lambda_i\lesssim 2^{(j-i)/2}\Lambda_j$ for $i\le j$
by \eqref{e:rowcorrection} and comparability to $a_i$,
while $s_i/s_j\lesssim 2^{i-j}$ as above.
This gives also $m(s_j)Z_j/s_j\lesssim\Lambda_j$.

For the lower bound we use the direction of the scale
factors at an earlier time. Since
$|\beta(t)-\beta(v)|\le T(t)-T(v)+C$,
\begin{equation}\label{e:pastradius}
       \mathcal R'(t)\ge (T(v)-C)h(t)
                        -\beta(v)\cdot\beta'(t)-|\cE(t)|
                          \qquad(v\le t).
\end{equation}
Put $R=Z_j$, $q_0=q^{(j)}$, $U=U_{j+1}$ and $q=q_0/U^2$.
From $s_j$ to the first new center set $u=U$, and
thereafter use $u=u_i$ on flight $i$ of the new era.
Then $h\asymp q u^2$ and $g\ge q-|\cE|$ by the models.

Suppose first that $u/U\to0$. Take $v$ at center
$\lfloor U/2\rfloor$ of the new era. By \eqref{e:withinera},
$T(v)\gtrsim R U^2$, while $m(v)\lesssim T(v)/U^2$
by \eqref{e:speedline} and $h\gtrsim q_0$ up to $v$.
In \eqref{e:pastradius} we have
$\beta_1(v)=T(v)(1+O(U^{-2}))$ and
$|\beta_\perp(v)|\lesssim T(v)/U$. Since
$h/g\lesssim u^2$, this gives
$\mathcal R'(t)\ge(1-o(1))T(v)g(t)\gtrsim Rq_0$.

It remains to exclude a sequence with $h(t)\asymp q_0$
and $\mathcal R'(t)=o(Rq_0)$. We may take times of
differentiability by continuity of $\mathcal R'$.
By \eqref{e:pastradius}, for every $v\le t$ with
$T(v)\asymp R$,
\[
     |\beta(v)|\sim T(v),\qquad
     \beta(v)/T(v)=\beta'(t)/h(t)+o(1).
\]
If $m(s_j)=o(R)$ this direction is $(1,0,0)+o(1)$.
Thus $g(t)=o(h(t))$, and by \eqref{e:rate-start}
$t$ is before the second new center and before depth
$2R$, with $m=o(R)$ throughout. This is impossible.
Indeed $U\to\infty$ since $g\gtrsim q$, and the slow
line in \eqref{e:rate-slow} stays perpendicular up to
$\cE$ to the first axis at $s_j$, by the active bracket
there. On the plane perpendicular to that first axis,
$G\gtrsim q_0 I$ up to $t$, by the model at $s_j$
and the first two of the new era.

Finally suppose $m(s_j)\gtrsim R$. For small fixed
$\delta>0$ the interval
\[
       [a,b]=[s_j-\delta R/q_0,s_j+\delta R/q_0]
\]
has $m\gtrsim R$ and contains only this transition.
Indeed both adjacent center spacings are $\gtrsim R/q_0$.
Use Proposition~\ref{p:length} when the two contractions
are comparable, and $m'\le C h\lesssim q_0$ otherwise.
The adjacent central widths are negligible against these
spacings by \eqref{e:rate-gaps}, since their center depths
are at most $R$ plus $Cq_0$ times the corresponding spacing.
We can assume $t\le b$. Otherwise $\mathcal R(b)=o(R^2)$
by the preceding direction estimate, while
$\mathcal R(s_j)\ge-CR$. Averaging gives a time in
$[s_j,b]$ with the same small derivative.

Put $z=1+1/U$ and $p_*=z/(z^2-z+1)$. Smallness of
$\mathcal R'$ at $t$ gives
\[
       \frac{TI-M}{T}=-\frac{k}{h}+o(1),
                 \qquad |k|/h\to1
\]
by equality in the limit in Frobenius Cauchy--Schwarz.
Thus we have the outgoing free velocities up to $o(q_0)$.
The largest $\beta_a/T$ is $p_*+o(1)$, on the first
axis to this accuracy. In the model order,
\[
       -\log|D_1(t)|\le M_{11}(t)=(1-p_*)T(t)+o(R),
              \qquad m(a)=(1-p_*)T(a)+o(R)
\]
by the common direction estimate.
But the first row has already contracted faster on
the incoming side. In the principal axes with the
short bridges of \articlelink{\cite[Section 15]{OI}}
{Section~\ref{s:directions}}, all off-diagonal coefficients
and jumps are $O(e^{-cR})$ by
\articlelink{the rotation estimate there}{\eqref{e:weights}}
and \eqref{e:rate-tube}. Here $c>0$ is independent of
small $\delta$. Thus
\[
      -\log|D_1(t)|\ge m(a)+\int_a^t G_{11}\,\dd s-O(1).
\]
Indeed the omitted terms cost at most $e^{-m(a)-cR/2}$,
whereas the diagonal factor is at least $e^{-C\delta R}$.
Now $G_{11}-(1-p_*)h=k_{11}+p_*h$ is at least $q_0$
in the incoming free model and vanishes in the outgoing
one. The two halves cost $O(1)$ in integral, leaving
an excess of at least $\delta R-O(1)$, a contradiction.

This proves \eqref{e:radialbounds}. The lower and upper
limits for the derivative and $mT/t$ follow by evaluation
at $s_j$. For $\mathcal R/t$ use also
$\mathcal R\lesssim mT$ and integrate the lower estimate.
In particular for a sufficiently large fixed $k$ we have
$s_{j+k}\ge2s_j$, and $\mathcal R'\gtrsim\Lambda_j$
through those $k$ eras by \eqref{e:rowcorrection}.
\end{proof}

\subsection{Variation across an era}

The change of one row quantity bounds the error in
the radial velocity throughout an era, independently
of the number of transitions.

\begin{lemma}\label{l:eraosc}
On every regular oscillatory tail, use $a_j$ from
\eqref{e:radialrows} and $\delta_j$ from
Lemma~\ref{l:rowcorrection}. With the coframe measured at $o$,
\begin{equation}\label{e:eraosc}
 \sup_{s_j\le t\le s_{j+1}}|\mathcal R'(t)-a_j|
       +\max_{s_j\le t_i\le s_{j+1}}q_i u_i A_i^*
                   \lesssim \delta_j+|D_0^*| .
\end{equation}
Here $D_0^*$ refers to the ending at $s_j$.
\end{lemma}

\begin{proof}
Use the local numbering $0,\ldots,d$ of
Lemma~\ref{l:rowcorrection}. Put $R=Z_j$, $U=U_{j+1}$,
$q=q_0/U^2$ and $V=R U^2$. The left side is always
$O(\Lambda_{j+1})$. For the second term use
$A_i^*\lesssim\sqrt{S_i m_i}$, $u_i^2 m_i\lesssim V+S_i$
by \eqref{e:speedline} and $h\gtrsim q u_i^2$ up to $t_i$
for $i\ge1$. Use \eqref{e:radialbounds} for the first.
Since $a_j\asymp q V\asymp\Lambda_j$ we need only consider
$\delta_j+|D_0^*|=o(a_j)$. Then $S_d\asymp V$ and all
times are polynomially related. As in the proof of
\eqref{e:endingloss} we can use
\[
         \epsilon=\frac{|a_{j+1}-a_j|+|D_0^*|}{a_j}
                                     +\frac1\ell
\]
as relative error, with $\psi_j/\ell$ tending to
infinity arbitrarily slowly.

It suffices to prove the two bounds in \eqref{e:eraosc}
at the centers with error $C\epsilon a_j$.
Indeed on each flight the positive variation of
$\mathcal R'$ costs at most
$C(q_i u_i(1+A_i^*)+q_{i+1}u_{i+1}(1+A_{i+1}^*))$
by the proof of \eqref{e:radialvariation} and
$q_{i+1}u_{i+1}\le q_i u_i$. Use the left endpoint
for the upper bound and the right one for the lower bound.

At a center in principal axes, with $\mathsf B$ the
derivative cost in the proof of \eqref{e:endingloss}, put
$\Delta^*=1+\log\mathsf B+|D_i^*|/q_i$.
The active bracket and the cofactor give
\begin{equation}\label{e:rowcoframe}
 \begin{aligned}
     -\log|D_l|&\ge (S_i,Y_i,X_i)_l-C\Delta^*,\\
     -\log|\Omega_l|&\ge (0,X_i,Y_i)_l-C\Delta^* .
 \end{aligned}
\end{equation}
Thus $A_i^*+|M_{11}-S_i|\lesssim\Delta^*$ by Jensen's
inequality applied to $M$ and to $TI-M$. At center
zero we also have $0\le M_{22}-Y_0,M_{33}-X_0
\lesssim\Delta^*$ by the trace. Thus both estimates
hold there since $\Delta^*\lesssim\epsilon R$.

\smallskip
\noindent\textit{The third direction.}
With $A=X_0+Y_0=R+O(\epsilon R)$ put
$\bar X_i=A+q(t_i-t_0)$. At every new center we have
\begin{equation}\label{e:thirdcoordinate}
      \bar X_i-C\epsilon R\le X_i\le M_{33}
                             \le \bar X_i+C\epsilon R .
\end{equation}
For the upper bound follow the first principal axis
at $t_0$ by $e^{q(t-t_0)}D(t)D(t_0)^{-1}$ at $o$.
Its image at $t_i$ has norm comparable to one and
agrees in direction with the third axis up to $\cE$.
Indeed $G\ge qI-|\cE|I$, and the diagonal decay on
that axis is $q+\cE$ after the first outgoing half,
whose additional integrated cost is bounded. For the
unit image $v$ use $v^t M v\le\log|D^{-1}v|$ and
$\log\|D(t_0)^{-1}\|\le R+A_0^*$. This proves the bound.
The middle inequality is again Jensen's.

For $U\le\ell^{2\lambda}$ the lower bound follows
from the first estimate on $Y'$ and the subsequent
ones on $X'$ in the proof of \eqref{e:directloss},
since $(u_0-1)L_0=q(t_1-t_0)$. Otherwise use
\eqref{e:entereddepth} up to $a_*$ and then
\eqref{e:pathscale} at $a_*$ and $G\ge q I-|\cE|I$.
These bounds hold on each of the cubes in use.

Consequently at the new centers, since
$\tr M=2T+\log\alpha$,
\begin{equation}\label{e:radialcenter}
 \begin{aligned}
    \mathcal R'(t_i)
       &=q\big(S_i+(u_i^2-1)\bar X_i\big)
                          +O\big(\epsilon a_j+q|M_{11}-S_i|\big)\\
       &=F_i+O(\epsilon a_j+q\Delta^*).
 \end{aligned}
\end{equation}

\smallskip
\noindent\textit{The portions estimated directly by the rows.}
We use the second formula on every portion treated by
\eqref{e:directloss} or the final application of
\eqref{e:goodloss}. On such a portion where $F_i$ at
both ends differs from $a_j$ by $O(\epsilon a_j)$,
\[
        \sum (|F_{i+1}-F_i|+N_i)\lesssim\epsilon a_j .
\]
Thus the same bound for the difference holds throughout.
Also a bound $u_i|D_i^*|\lesssim\epsilon a_j$ propagates
from the start of such a portion. Indeed
\[
  u_{i+1}D_{i+1}^*
      \le \frac{u_{i+1}q_{i+1}}{u_i q_i}\,u_i D_i^*
      +C q_{i+1}u_{i+1}\big((a_i^L)_+
                       +(a_i^X)_-+(a_i^Y)_-+1\big).
\]
The displayed sum controls the cost of $(a_i^L)_+$,
since $q_{i+1}u_{i+1}=q_i(u_i-1)$. For the other terms
use the bounds in \eqref{e:goodloss} and
\eqref{e:directloss}. On the initial portion of at
most five flights the cost per flight inside the
parentheses is $O(U D_*)$ apart from $(a_i^L)_+$.
On a whole small digit or the final portion it is
$O(\mathcal T/\ell^\gamma)$ with
$u_i\lesssim\ell^{2\lambda}$, allowing also $O(D_*)$
on the first two flights of a small digit.
Thus these errors sum to $O(a_j/\ell)$ after weighting.
The same bounds on $\log\mathsf B$ and
\eqref{e:sumrowupper} give the lower bound on $u_i D_i^*$.
Hence $q u_i\Delta^*\lesssim\epsilon a_j$ there,
as needed for \eqref{e:radialcenter} and $A_i^*$.
This proves the result for $U\le\ell^{2\lambda}$.

\smallskip
\noindent\textit{The long flights.}
For the other digits use centers $k$ to $J$ in
\eqref{e:planecontrol}. Throughout this string
$\nu_i=\bar X_i+O(\epsilon R)$ by \eqref{e:pathscale}
and the upper bound in \eqref{e:thirdcoordinate}.
We claim
\begin{equation}\label{e:bulkstart}
    |B_k-a_j/q|+\sum_{i=k}^{J-1}u_i h_i\lesssim\epsilon V ,
\end{equation}
where $B_i=S_i+(u_i^2-1)\nu_i$ and $h_i=(L_i-\nu_i)_+$.
Indeed $F_J\le a_j+O(\epsilon a_j)$ if $U\le\ell^{1+2\lambda}$
by the final estimate of \eqref{e:goodloss}. In the case
of \eqref{e:mediumgain}, use \eqref{e:directloss} to get
$F_k=a_j+O(\epsilon a_j)$ and the sum bound.
The preceding direct argument applies up to $k$ and gives
$u_k|D_k^*|\lesssim\epsilon a_j$. This proves
\eqref{e:bulkstart} since $X_k=\nu_k+\cE$ on the initial cube.
The same bound on $u_i|D_i^*|$ holds at $k+1$ by the
one step estimate above and $h_k=O(\epsilon V/U)$.
Thus we can take $B=C\epsilon V/U$ in
\eqref{e:planecontrol} by the converse in
\eqref{e:principalplane} and the bracket.

In the other case \eqref{e:mediumlarge} gives
\[
          S_{k+1}+\sum_{i=k+1}^{J-1}u_i h_i\lesssim\epsilon V.
\]
For $U>\ell^{1+2\lambda}$ use here also the subtraction
of $u_J^2\nu_J$ in the proof of \eqref{e:integratedfast},
which leaves at least half this weighted sum in the
lower bound on $Y_J$, and
$S_J\le S_d\le a_{j+1}/q+O(\epsilon V)$ by
\eqref{e:rowcorrection}. Now $U^{-1}\lesssim\epsilon$,
since $S_{k+1}\gtrsim R U$. Up to $k+1$ we have
$q(t_i-t_0)\lesssim\epsilon R$ for $i\ge1$ and
$A_i^*\lesssim R+S_{k+1}/U\lesssim\epsilon V/U$
as in \eqref{e:largeseed}. Thus \eqref{e:bulkstart}
and both desired estimates up to $k+1$ follow from
$u_i=U+O(1)$, $U L_k\lesssim S_{k+1}$ and the first
formula of \eqref{e:radialcenter}.

In both cases \eqref{e:bulkstart}, \eqref{e:idealinc}
and \eqref{e:gaineddepth} give
$|B_i-a_j/q|\lesssim\epsilon V$ up to $J$.
Moreover $u_i A_i^*\lesssim\epsilon V$ there by the
estimate for the coframe supremum $M(t_i)$ alone in the proof of
\eqref{e:planecontrol}, starting with $\log M\lesssim
\epsilon V/U$ at $k,k+1$. For $D_i^*$ on the final
cube, \eqref{e:planecontrol} and \eqref{e:principalplane}
give
\[
       |D_i^*|/q\lesssim
         B+\sum_{l=k}^{i-1}h_l+U D_*+\mathcal T/\ell^\gamma
                                            \lesssim\epsilon V.
\]
Indeed $X_i\ge\nu_i+\cE$ and the second row gives
the lower bound on $Y_i$. Use \eqref{e:sumrowupper}
for the opposite sign. This proves the required
radial estimate by the first formula of
\eqref{e:radialcenter} and \eqref{e:rowcoframe}.
For $U\le\ell^{1+2\lambda}$ this last estimate for
$|D_i^*|$ still holds at $J$ with an extra factor $u_J$
on the left. Use $u_J\lesssim\ell^{2\lambda}$ and
$u_J\ell^\lambda\lesssim U$ in \eqref{e:largeseed}.
The direct argument therefore applies from $J$ to $d$.

Finally when $U>\ell^{1+2\lambda}$, the bounds preceding
\eqref{e:integratedfast} give
\[
          S_d-S_J+u_J^2\bar X_J\lesssim\epsilon V .
\]
For $i\ge J$ we still have $u_i^2\bar X_i\lesssim\epsilon V$
by integrating $h\gtrsim q u_i^2$. Also
$u_i A_i^*\lesssim\epsilon V$, since the positive
velocity of $k$ up to $t_i$ from $t_J$ is $O(h/u_i)$.
Now $M_{11},M_{22}\le S_i+A_i^*$, and the trace and
\eqref{e:thirdcoordinate} give $|M_{11}-S_i|\lesssim\epsilon V$.
Use the first line of \eqref{e:radialcenter} once more.
This proves \eqref{e:eraosc}.
\end{proof}

For a geometric test of the depth law consider the
variation of the radial velocity from its least to its
greatest value in each era. Put $I_j=[s_j,s_{j+1}]$ and
\[
 L_j^*=
  \left|\log\frac{\Lambda_{j+1}}{\Lambda_j}\right|
  +\sup_{t\in I_j}\left(
        \left|\log\frac{\mathcal R'(t)}{\Lambda_j}\right|
       +\left|\log\frac{\mathcal R(t)}{t\Lambda_j}\right|\right)
  +\log\left(1+\max_{t_i\in I_j}
                  \frac{q_i u_i A_i^*}{\Lambda_j}\right).
\]
These logarithms are defined eventually. Indeed
$\mathcal R'\gtrsim\Lambda_j$ on $I_j$,
$\Lambda_j\ge e^{-o(j)}$ by \eqref{e:rate-quadratic}
and $s_j/s_{j+k}\lesssim2^{-k}$.

\begin{theorem}\label{t:radialvariation}
On any regular tail,
\begin{equation}\label{e:pointwiseclock}
    \limsup_j\frac{\mathcal R'(s_{j+1})}{\mathcal R'(s_j)}
       \le1
    \quad\Longleftrightarrow\quad \Lambda_{j+1}/\Lambda_j\to1
    \quad\Longleftrightarrow\quad L_j^*\to0 .
\end{equation}
With orders as in \eqref{e:logorders} and sums starting
at a fixed late index,
\begin{equation}\label{e:velsum}
       \sum_{j<n}L_j^*
         \lesssim 1+\log^+\Lambda_n+\sum_{j<n}1/J_j .
\end{equation}
Consequently the following conditions are equivalent,
\begin{equation}\label{e:averageradial}
   \log(Z_n/Q_n^2)=o(n),\qquad
   \sum_{j<n}\osc_{I_j}\log\mathcal R'=o(n),\qquad
   \sum_{j<n}L_j^*=o(n).
\end{equation}
One can replace $o(n)$ throughout by $o(\log Q_n)$.
If $\sum_j1/J_j<\infty$, one can also replace it throughout
by $O(1)$, in which case the three conditions characterize
the finite limit in Theorem~\ref{t:clockalternative}.
\end{theorem}

\begin{proof}
The first condition in \eqref{e:pointwiseclock} is
exactly the bound $b_{j+1}\le(1+o(1))b_j$ used to
prove \eqref{e:slowcoefficient} by comparison at the
endings. That conclusion gives \eqref{e:endingsaturation},
so $\delta_j+|D_0^*|=o(\Lambda_j)$ in \eqref{e:eraosc}.
Passing from derivative to quotient as in
Theorem~\ref{t:radialclock} now gives $L_j^*\to0$.
The last condition clearly implies the first.

Write $v_j=|\log(a_{j+1}/a_j)|$.
By the lower bound in \eqref{e:rowcorrection} the sum
of the $v_j$ has the bound in \eqref{e:velsum}, since
the negative increments cost at most $C/\psi_j$ each.
After division by $a_{j+1}$ the other estimates there
propagate $(|D^*|+|E|)/a$ at endings with a strict
contraction every two steps and additive errors
$O(v_j+1/\psi_j)$ per step. Indeed $a_j/a_{j+1}\le1+o(1)$
and $\delta_j/a_{j+1}\lesssim v_j+1/\psi_j$.
Thus these normalized errors have the same sum bound.
So does $|\log(a_j/\Lambda_j)|$ by \eqref{e:fractionrows}.
Now \eqref{e:eraosc} gives the estimate for every term
except the one involving $\mathcal R/t$. For large $v_j$
use also $\mathcal R'\gtrsim a_j$ in \eqref{e:radialbounds}
and take logarithms on both sides of the upper bounds.

Put $d_j^*=\mathcal R(s_j)/(s_j\Lambda_j)$, bounded above
by a fixed $K\ge1$ by $\mathcal R\lesssim m T$ and the
ending estimate in the proof of Theorem~\ref{t:radialbounds}.
On $I_j$, $\mathcal R(t)/(t\Lambda_j)$ averages $d_j^*$
and the normalized derivative with weights $s_j/t$ and
$1-s_j/t$. For $0\le r\le1$ and $0<d\le K$,
\[
        |\log(rd+1-r)|\le\frac{r K}{r K+1-r}|\log d|
\]
by differentiation in $\log d$. Replacing the $1$
inside the logarithm by the mean normalized derivative
costs at most $\sup_{I_j}|\log(\mathcal R'/\Lambda_j)|$.
At $t=s_{j+1}$ include the change of $\Lambda_j$.
Since $s_j/s_{j+k}\lesssim2^{-k}$, the multipliers
contract over a fixed number of eras. This proves
\eqref{e:velsum} by summation.

Finally $\mathcal R'(s_n)\asymp\Lambda_n\asymp Z_n/Q_n^2$,
and the middle sum in \eqref{e:averageradial} bounds
the absolute change in $\log\mathcal R'$ between the
endpoints. The assertions now follow by
$\sum_{j<n}1/J_j=o(n)$ and $\log Q_n\gtrsim n$.
\end{proof}

\subsection{A lattice formula at every time}

In a long era the scale of the final depth can be much
larger than either $T$ or $m$. We give a relative estimate
for each of them by varying the coordinate scales of
one plane lattice. A related lattice gives the distribution of
curvature readings at common proper time in \cite{Spatial}.

Write $\xi=[0;d_1,d_2,\ldots]$. For a lattice $\Gamma$
in the plane let $m_\Gamma$ be the squared length of a
shortest nonzero vector and put
\[
     T_\Gamma=\tfrac12\min_{v,w}
                   \big(|v|^2+|w|^2+|v-w|^2\big)
\]
over bases. For a minimizing basis write $\beta_\Gamma$ for
the decreasing rearrangement of
\href{https://doi.org/10.5948/UPO9781614440253.003}%
{Conway's three conorms}
\begin{equation}\label{e:conorms}
                v\cdot w,\qquad v\cdot(v-w),\qquad w\cdot(w-v).
\end{equation}

For two triples $b,c$ with positive sum and positive
radius $\rho(b)=\sqrt{((\sum b_i)^2-|b|^2)/2}$, define
$d(b,c)$ by
\[
       \cosh d(b,c)=
        \frac{(\sum b_i)(\sum c_i)-b\cdot c}{2\rho(b)\rho(c)} .
\]
This is hyperbolic distance after radial projection
to the unit hyperboloid. It resolves the small scale
factors even during an excursion towards a null direction.

\begin{theorem}\label{t:radiallength}
On every regular oscillatory tail let $\ell(t)$ be arc
length along $\beta/\sqrt{\mathcal R}$ in this metric,
measured from a fixed late time. Then for some constant
$C_0$ and all large $j$,
\begin{equation}\label{e:radiallength}
 \int_{s_j}^\infty
 \left|\ell'-\frac{\mathcal R'}{2\mathcal R}\right|\dd t
           \lesssim\frac1{Z_j},\qquad
 \ell(t)=\log\sqrt{\mathcal R(t)}+C_0+O(1/Z_j)
                  \quad(t\ge s_j).
\end{equation}
In particular
\[
     Z_j=Q_j^{2+o(1)}
       \quad\Longleftrightarrow\quad
                       \ell(t)\sim\tfrac12\log t .
\]
The three quantities $\Lambda_j$, $\mathcal R'$ and
$\mathcal R/t$ have a common limit in $[0,\infty]$ as
soon as any one of them has a limit.
\end{theorem}

\begin{proof}
In a principal frame for $M$, diagonalizing $G$ on
each multiple eigenspace, we claim
\[
       \int_a^\infty\sum_{l\ne r}|G_{lr}|^2\,\dd t
                                           \lesssim h(a)
\]
for every late $a$. Put $C_\pm=e^{\pm2M}$ and
$P_\pm=C_\pm/\tr C_\pm$. Then $C_\pm'=\pm(GC_\pm+C_\pm G)$.
The difference $f=\tr((P_+-P_-)G)$ satisfies
\[
 f'=\tr((P_+-P_-)G')
        +2\sum_{\pm}\left(\tr(P_\pm G^2)-(\tr(P_\pm G))^2\right).
\]
In each variance we can discard the diagonal part.
The weight of $|G_{lr}|^2$ for $l<r$ in the sum
is at least $1/3$, since in dimension three the pair
includes a largest or a smallest eigenvalue of $M$.
Integrate using $|f|\lesssim h$ and
$\int_a^\infty|G'|\lesssim h(a)$ by $G'=-n^2+\cE$
and $2h'=-|n|^2+\cE$.

Consequently $\int_a^\infty|h^2-|\beta'|^2|\lesssim h(a)$
since $\beta'$ is the negative diagonal of $k$ almost
everywhere and $h^2-|k|^2=|n|^2/2+\cE$.
The metric gives
\[
       (\ell')^2=\left(\frac{\mathcal R'}{2\mathcal R}\right)^2
                       -\frac{h^2-|\beta'|^2}{2\mathcal R}.
\]
The absolute difference of speeds on $I_j$ is therefore
at most $|h^2-|\beta'|^2|/\mathcal R'$.
By \eqref{e:radialbounds} its integral there is
$O(h(s_j)/\Lambda_j)=O(1/Z_j)$. Sum using
\eqref{e:universal}.

Under the stated depth bound, $\log(\mathcal R/t)$
is $o(\log Q_{j+1})$ on $I_j$ by \eqref{e:velsum},
and $\log Q_{j+1}\lesssim\log s_j$ by \eqref{e:rate-gaps}.
Conversely, if $\ell(t)\sim\tfrac12\log t$, then
\[
    \Lambda_j\lesssim\mathcal R(2s_j)/s_j=s_j^{o(1)}
\]
by the last argument in Theorem~\ref{t:radialbounds}.
Use $s_j\lesssim Z_j Q_j^2$ and \eqref{e:rate-quadratic}.

For the limit assertion only the implication from
$\mathcal R/t\to L\in(0,\infty)$ needs proof, by
Theorems~\ref{t:radialbounds} and~\ref{t:radialvariation}
and integration. Then $a_j\asymp\Lambda_j\asymp1$.
Take shifted limits as in the proof of \eqref{e:endingsaturation}.
The limiting $a$ on $\mathbb Z$ are nondecreasing,
and the limiting $D^*,E$ tend to zero at both ends.
By \eqref{e:eraosc}, the oscillation of $\mathcal R'$
about those values of $a$ also tends to zero at both
ends. Over any fixed sufficiently large number of
successive eras the mean derivative tends to $L$,
since the time at least doubles. Thus both end limits
equal $L$. The sequence is constant, so the contractions
give zero errors and \eqref{e:fractionrows} gives
$\Lambda_j\to L$.
\end{proof}

\begin{theorem}\label{t:latticeclock}
Assume \eqref{e:slowcoefficient}. Let $\lambda(t)>0$
satisfy $\lambda(t)\sim\Lambda_j$ on $[s_j,s_{j+1}]$.
One can use $\mathcal R(t)/t$, or a positive finite
limit of the $\Lambda_j$ when it exists. Form the lattice
\begin{equation}\label{e:metriclattice}
     \Gamma(t)=\left\{\left(
          \sqrt{\lambda(t)/q_*}\,n,\,
          \sqrt{q_*t}\,(n\xi-p)\right): n,p\in\mathbb Z\right\}.
\end{equation}
Then $d(\beta,\beta_{\Gamma(t)})\to0$ and
\begin{equation}\label{e:metricequivalent}
       T(t)\sim T_{\Gamma(t)},\qquad m(t)\sim m_{\Gamma(t)},\qquad
       \frac{\beta(t)}{T(t)}-\frac{\beta_{\Gamma(t)}}{T_{\Gamma(t)}}
                     =o\!\left(\frac{\sqrt{\mathcal R(t)}}{T(t)}\right).
\end{equation}
In particular
\[
                  1-o(1)\le\frac{mT}{\mathcal R}\le2+o(1).
\]
\end{theorem}

We recall the elementary reduction of a binary form.
The entries in \eqref{e:conorms} are nonnegative, since
otherwise changing the sign of one of the two factors
in a negative product shortens the third vector.
Conversely for any basis with nonnegative entries
$B_1,B_2,B_3$ in \eqref{e:conorms},
\[
    |a v+b w|^2=B_1(a+b)^2+B_2a^2+B_3b^2 .
\]
For any other basis and its difference each of the
three integer linear forms contributes a sum of squares
at least two. On any nonzero lattice vector at least
two forms are nonzero. Thus this basis minimizes the
sum and, with $\sigma=\beta_\Gamma$ its ordered triple,
\begin{equation}\label{e:latticedeterminant}
    T_\Gamma=\sum_i\sigma_i,\qquad m_\Gamma=\sigma_2+\sigma_3,\qquad
       (\operatorname{area}\Gamma)^2
          =\sigma_1 m_\Gamma+\sigma_2\sigma_3 .
\end{equation}
The area is that of a fundamental parallelogram.
The triple is therefore unique, and
$1\le m_\Gamma T_\Gamma/(\operatorname{area}\Gamma)^2\le2$
by $\sigma_1\ge\sigma_2\ge\sigma_3$. These quantities
are continuous on nondegenerate bases, since locally
only finitely many integer pairs enter either minimum.
For \eqref{e:metriclattice} the squared area is $\lambda t$.
In fact the normalized triple of conorms follows a
piecewise geodesic curve in
\[
                 s=\log(q_*\sqrt{t/\lambda}) .
\]
Where the minimizing basis and order are fixed it has
the form $e^{-s}b+e^s c$ with constant unit radius, so
the distance between two values is the absolute change
in $s$. On compact intervals there are only finitely
many changes, by local finiteness and the affine
dependence of the squared lengths on $e^{2s}$ after
multiplication by $e^s$ and normalization to area one.
At a change of order the curve reflects by interchanging
two entries. At a zero of the third conorm, replacing
$v$ by $v-w$ while keeping $w$ acts, up to order, by
\[
                 (a,b,c)\longmapsto(a+2c,b+2c,-c).
\]
This preserves the radius and fixes $c=0$ pointwise,
so it too is a hyperbolic reflection. These reflections
give the curve in the triangle of nonnegative ordered
triples. In particular changing $\log\lambda$ by
$\delta$ costs at most $|\delta|/2$ in distance, and
at most $|\delta|$ in $\log m_\Gamma$.
When $\Lambda_j\to\Lambda\in(0,\infty)$, taking
$\lambda=\Lambda$ gives $s=\ell(t)+\log(q_*/\Lambda)-C_0+o(1)$
by \eqref{e:radiallength} and \eqref{e:pointwiseclock}.
Thus the comparison holds also at equal arc length
after a constant shift of the origin.

\subsection{The error over successive eras}

The following estimate proves Theorem~\ref{t:latticeclock}
and gives a summable error for the normalized contraction.
Write
\[
       f_\xi(s)=\min_{(n,p)\ne(0,0)}
                    \{e^{-s}n^2+e^s(n\xi-p)^2\}.
\]

\begin{theorem}\label{t:lengthcost}
Use $\lambda(t)=\mathcal R(t)/t$ in \eqref{e:metriclattice}.
On every regular tail Theorem~\ref{t:radialvariation}
remains true on adding
\begin{equation}\label{e:latticeerror}
    \mathcal L_j=\sup_{t\in I_j}\left(
        \left|\log\frac{m(t)}{m_{\Gamma(t)}}\right|
             +\log\cosh d(\beta(t),\beta_{\Gamma(t)})\right)
\end{equation}
to $L_j^*$. In the finite case of
Theorem~\ref{t:clockalternative} the squared distances
therefore sum over the eras, and
\[
        \int^\infty
        \left|\frac{\beta}{T}-\frac{\beta_\Gamma}{T_\Gamma}\right|^2
                                  \frac{\dd t}{t}<\infty .
\]
Also, for every Lipschitz function $f$ on $[0,\infty)$ and
fixed sufficiently large $a$,
\begin{equation}\label{e:speedaverage}
 \int_a^b f\left(\frac{m}{\sqrt{\mathcal R}}\right)\frac{\dd t}t
       =2\int_0^{\log(q_*\sqrt{b/\Lambda})} f(f_\xi(s))\,\dd s
                                                 +C_f+o(1)
\end{equation}
as $b\to\infty$, where $\Lambda=\lim\Lambda_j$.
\end{theorem}

\begin{proof}
At the ending $s_j$ put
\[
   e_j=L_j^*+\left|\log(a_{j+1}/a_j)\right|
           +\frac{|D_0^*|+|E_0|}{a_j}+\frac1{\psi_j}.
\]
The $e_j$ have the sum bound in \eqref{e:velsum} by its
proof, and $e_j\to0$ under \eqref{e:slowcoefficient}
by \eqref{e:endingsaturation}. We will prove
\begin{equation}\label{e:threeerrors}
           \mathcal L_j\lesssim e_{j-2}+e_{j-1}+e_j .
\end{equation}
To convert this bound into \eqref{e:metricequivalent},
put $\widehat T=\sum\beta_i=T-\log\alpha$,
$X=\widehat T/\sqrt{\mathcal R}$, $Y=T_\Gamma/\sqrt{\lambda t}$.
Directly from the definition,
\begin{equation}\label{e:angularerror}
 2\big(\cosh d(\beta,\beta_\Gamma)-1\big)
       =\frac{(X-Y)^2}{XY}+
          \frac{XY}{2}\left|\frac{\beta}{\widehat T}
                            -\frac{\beta_\Gamma}{T_\Gamma}\right|^2 .
\end{equation}
Under \eqref{e:slowcoefficient} the right side of
\eqref{e:threeerrors} tends to zero. We can then make
the stated changes of $\lambda$ by the geodesic estimate.
This gives Theorem~\ref{t:latticeclock} by
\eqref{e:latticedeterminant}.

We prove \eqref{e:threeerrors} with $\lambda=\Lambda_j$
fixed on $I_j$, since the cost of this change in both
terms is at most $C L_j^*$. Set
\[
   R=Z_j,\quad q_0=q^{(j)},\quad U=U_{j+1},\quad
   q=q_0/U^2,\quad y=Q_{j-1}/Q_j,\quad B=\Lambda_j Q_j^2/q_* .
\]
Put
\[
   z_3=B+qt,\qquad z_2=B y^2+q_0t,\qquad
   z_1=B(1-y)^2+q_0(1+1/U)^2t .
\]
These are the squared lengths for $Q_j,Q_{j-1}$ and
their difference with the corresponding numerators.

\smallskip
\noindent\textit{A coarse comparison.}
For $t\in I_j$,
\[
       m\asymp \min(R,q_0 t)+qt .
\]
The lower bound follows from \eqref{e:speedenvelope}
since $q t\lesssim Z_{j+1}$. For the upper bound use
\eqref{e:speedline} and $m\lesssim q_0t$ by the ending
estimate $m(s_j)\lesssim q_0s_j$ in the proof of
Theorem~\ref{t:radialbounds} and $m'\lesssim q_0$.

Every vector independent of the first convergent here
has squared length at least $\Lambda_j t/z_3$.
When $q_0t\ge R$ this gives
\[
       m_\Gamma\le z_3\asymp m,\qquad
       \frac{m}{m_\Gamma}\lesssim
         1+\frac{z_3^2}{\Lambda_j t}\lesssim
         1+\frac{\Lambda_{j+1}}{\Lambda_j}.
\]
For $q_0t\le R$ we get $m_\Gamma\gtrsim q_0t$. With $l$
from \eqref{e:endtime}, the smaller of $Q_{j-1}$ and
$Q_j-Q_{j-1}$ is $Q_{l-1}$. Thus
\[
      m_\Gamma\le\min(z_1,z_2)\lesssim
      q_0 t+Z_{l-1}\frac{\Lambda_j}{\Lambda_{l-1}},
                    \qquad Z_{l-1}\lesssim q_0 t
\]
by \eqref{e:endtime}. This proves the bound for the first term
with an additional constant on the right.
The same holds for the second. Indeed
$\mathcal R\lesssim mT\lesssim t\Lambda_{j+1}$ and
$m_\Gamma T_\Gamma\asymp\Lambda_j t$. Thus
$|\log(X/Y)|\lesssim1+L_j^*+|\log(m/m_\Gamma)|$.
In \eqref{e:angularerror} use $|\beta_\perp|\lesssim\sqrt{mT}$
and $|(\beta_\Gamma)_\perp|\le m_\Gamma$.

\subsection*{The ideal flight times}
It remains to consider sequences with the right
side of \eqref{e:threeerrors} tending to zero.
Use $\epsilon$ for that side, again allowing $1/\ell$
in place of $1/\psi_j$ as in Lemma~\ref{l:eraosc}
and likewise on the preceding two eras. All times
here are polynomially related.
Number the centers from $t_0=s_j$ to $t_d=s_{j+1}$ and write
\begin{equation}\label{e:metriccenters}
 \begin{gathered}
  V=\Lambda_j/q=B(U+y)^2,\qquad u_0=1+1/U,\qquad u_i=U-i+1
                 \quad(1\le i\le d),\\
       \tau_0=\frac{B y(1-y)}{q U(U+1)},\qquad
             \tau_i=\frac{B(y+i-1)}{q u_i}\quad(1\le i\le d).
 \end{gathered}
\end{equation}
For the convergents $P_l/Q_l$ use the vectors with $(n,p)=(Q_l,P_l)$.
Take $l=j$ and $l=j-1$, then add $k$ times
the first vector to the second. Up to reflection the
new basis divided by $\sqrt B$ is
\[
             (1,\sqrt r),\qquad (a,-u\sqrt r),
                    \qquad a=y+k,\quad u=U-k ,
\]
where $r=qt/B$, by the identities for the convergent
errors. Thus the triple \eqref{e:conorms} divided by $B$ is
\begin{equation}\label{e:metricbasis}
          a-u r,\qquad 1-a+(u+1)r,\qquad
                         a(a-1)+u(u+1)r .
\end{equation}
For $k=i-1$ this triple is nonnegative throughout
$[\tau_{i-1},\tau_i]$, as one checks at the endpoints.
Its sum times $B$ is $T_\Gamma$ with slope
$H_i=q(u_i^2+u_i+1)$ on this interval, and
\begin{equation}\label{e:metricideal}
 \begin{gathered}
       T_\Gamma(\tau_0)=R=z_3(\tau_0),\\
       T_\Gamma(\tau_i)+(u_i^2-1)z_3(\tau_i)=V
                           \qquad(1\le i\le d).
 \end{gathered}
\end{equation}
On $[\tau_0,\tau_d]$ the shortest squared length
is exactly $\min(z_1,z_2,z_3)$. Indeed use
\eqref{e:metricbasis} on each of its intervals.
For $k=0$ the three squared lengths are exactly those
displayed. For $k\ge1$ the second vector has squared
length at least $z_3$, and so does the difference
unless $k=1$, when its squared length is $z_2$.

\subsection*{The three affine functions}
We first prove on $I_j$ that
\begin{equation}\label{e:affinecone}
      m(t)=\min(z_1,z_2,z_3)+O(\epsilon R).
\end{equation}

At the preceding ending
\[
 \begin{gathered}
     R=z_3(\tau_0),\qquad
     X_0=z_2(\tau_0)+O(\epsilon R),\qquad
     Y_0=z_1(\tau_0)+O(\epsilon R),\\
                   q_0|s_j-\tau_0|\lesssim\epsilon R .
 \end{gathered}
\]
Indeed $c_j=y/(1+y/U)$ and
$q_0 u_0 X_0=c_j\Lambda_j+O(\epsilon\Lambda_j)$ by
\eqref{e:fractionrows} and the definition of $E_0$.
Use $X_0+Y_0=R+O(\epsilon R)$.
By \eqref{e:rowcoframe} the matrix of speed rows with
their indicated lengths divided out has norm and inverse
at most $e^{C\epsilon R}$, using its determinant.
Thus the logarithmic scale factors at $s_j$ are
$0,X_0,Y_0$ up to order and $O(\epsilon R)$.
Now $z_1(\tau_0)z_2(\tau_0)=\Lambda_j\tau_0$, and
$\mathcal R(s_j)=\Lambda_j s_j(1+O(\epsilon))$.
This gives the time estimate.

Follow the three axes from $s_j$. For the old first
direction the normalized propagator in the proof of
\eqref{e:thirdcoordinate} works at every time, giving
$m\le z_3+O(\epsilon R)$. For the others take unit
covectors whose images by $D(s_j)$ point along the
respective axes. By \eqref{e:rowcoframe} and
$D^{-1}=\Omega^t/N$, their initial logarithmic costs
are at most $Y_0+C\epsilon R,X_0+C\epsilon R$.
The initial derivatives are $q_0u_0^2,q_0$ up to
$\cE$. Thus \eqref{e:concavespeed} gives the upper
bound in \eqref{e:affinecone}.

For the lower bound it suffices to use the first two
flights, stopping also at $T=K R$ with $K$ a sufficiently
large fixed constant. On either flight with $T\le K R$
the weights $U_*,V_*,W_*$ in \eqref{e:goodloss} give
\begin{equation}\label{e:threeweights}
       d_1\le e^{C D_*}U_*,\qquad
       d_2\le e^{C D_*}(V_*+U_*W_*),\qquad
       d_3\le e^{C D_*}W_* ,
                       \qquad D_*=R/\ell .
\end{equation}
Here $\log\mathsf B=o(D_*)$. To include a start with
$m_i<D_*$, use \eqref{e:fastdepth} up to the cut.
If the third row survives, $W_*\ge e^{-C D_*}$ and
both fast rows are bounded by $e^{C D_*}U_*$.
If the second survives then $V_*\ge e^{-C D_*}$
and $U_*,W_*$ are comparable up to $e^{C D_*}$.
After the cut apply \eqref{e:cutrow}, using also
that $U_*W_*/V_*$ increases. This proves
\eqref{e:threeweights} outside the short coincidences.
The change of $m$ and of the affine functions over
each of them is $o(D_*)$ by \eqref{e:rate-gaps}.

On the first flight the three weights have logarithmic
depths $z_3,z_1,z_2$ up to $O(\epsilon R)$. If the
second flight is reached, $X_1\ge z_3(t_1)-C\epsilon R$,
$Y_1\ge z_2(t_1)-C\epsilon R$ on the same cube.
Now $g_1\ge q$, $g_2=q_0$ and $g_3=q$, so
\eqref{e:threeweights} gives $m\ge\min(z_2,z_3)-C\epsilon R$.
At the second center the second row in this order is
active and bounded by $\mathsf B d_1d_3$. Thus
$m\ge z_3-C\epsilon R$ there. The same follows if
$T=K R$ is reached first, since then $U\ge2$ by
$S_d\lesssim R U^2$ and $q_0(t-s_j)\gtrsim(K-1)R$.
Continue by $G\ge qI-|\cE|I$ to the ending.

\smallskip
\noindent\textit{Identifying the shortest vector.}
At the new ending the time estimate used at $s_j$ gives
\[
                q|s_{j+1}-\tau_d|\lesssim\epsilon R U^2
\]
by \eqref{e:rowcorrection} and $L_j^*\le\epsilon$.
Here $Q_{j+1}=(d+y)Q_j$ and the new past is $1/(d+y)$.
Thus on sequences with $m\gtrsim R$ this proves the desired
estimate, also just outside the interval. At the left
end $q_0 t\gtrsim R$, so a time displacement
$O(\epsilon R/q_0)$ changes all lengths by relative
$O(\epsilon)$. The same applies on the right for bounded
$U$. If $U\to\infty$ and $t>\tau_d$, we have
$R U\lesssim qt\lesssim R(U+\epsilon U^2)$.
Then $z_3^2/(\Lambda_j t)=o(1)$, so $z_3$ itself
is the shortest squared length by area.

Finally let $m=o(R)$. Use $l$ from \eqref{e:endtime}.
By that lower bound and the bounded ratios of consecutive
$\Lambda$ we have $Z_l\asymp R$, $U_l\to\infty$ and
$Z_{l-1}=o(R)$. Thus at $s_l$ the last part of the
proof of \eqref{e:affinecone} in era $l$ gives
\[
       m(s_l)=\Lambda_{l-1} Q_{l-1}^2/q_*+q^{(l)}s_l
                                         +O(\epsilon Z_{l-1}).
\]
This formula persists up to $t$. Indeed the penultimate
center of era $l$ already has depth $\gtrsim R$ by
\eqref{e:withinera}. The top singular line is fixed up
to $\cE$ from there to $t$ by \eqref{e:rate-slow}.
It is perpendicular up to $\cE$ to the last two active
axes of era $l$, hence follows the third axis, which
becomes the second after the reciprocal step. It cannot
reach the next central part on which this axis is active.
Thus $m'=q^{(l)}+\cE$ throughout by the models.
Replacing $\Lambda_{l-1}$ by $\Lambda_j$ costs
$O(\epsilon Z_{l-1})$. The resulting squared length
for $Q_{l-1}$ is comparable to $q_0t\asymp m$
by \eqref{e:endtime}. Since $m^2=o(\Lambda_j t)$
it is shortest by area. Hence in all cases
$|m-m_\Gamma|\lesssim\epsilon m$.

\subsection*{The depth between centers}
Write $P$ for $T_\Gamma$ on $[\tau_0,\tau_d]$, extended
linearly at both ends with slopes $H_1,H_d$.
We first claim
\begin{equation}\label{e:timeerror}
 \sup_{I_j}|T-P|+\max_{1\le i\le d} q u_i^2|t_i-\tau_i|
                                      \lesssim\epsilon V .
\end{equation}
Indeed the proof of Lemma~\ref{l:eraosc} gives
$|M_{11}(t_i)-S_i|\lesssim\epsilon V$ at the new centers,
and $\bar X_i=z_3(t_i)+O(\epsilon R)$ in
\eqref{e:thirdcoordinate}. Hence \eqref{e:radialcenter} gives
\[
       S_i+(u_i^2-1)z_3(t_i)=V+O(\epsilon V).
\]
Compare this with \eqref{e:metricideal}.
At $t_0,t_d$ the required depth bound follows from the
time estimates already proved. On each flight
$[t_{i-1},t_i]$ the increase of $T$ on any subinterval
is given by slope $H_i$ up to $O(1)$ by
\eqref{e:rate-model}. Replace $T$ by the polygon with
these slopes at total cost $O(d)$.

Since the slopes decrease, a positive maximum of the
difference with $P$ occurs at an endpoint or at a
$t_i\ge\tau_i$. In the latter case
$S_i\le P(\tau_i)+O(\epsilon V)\le P(t_i)+O(\epsilon V)$.
A negative minimum occurs at an endpoint or at a
$\tau_i\ge t_i$, where
$T(\tau_i)\ge S_i\ge P(\tau_i)-O(\epsilon V)$.
This proves the first bound. The second follows since
$P+(u_i^2-1)z_3$ has slope at least $q u_i^2$.

Outside the ideal interval at the right,
$|T_\Gamma-P|\lesssim\epsilon V$ by monotonicity and
concavity of $T_\Gamma$, and $P\asymp V$.
At the left we have $|T_\Gamma-P|\lesssim\epsilon R$.
To see this for $t<\tau_0$, the third conorm in
\eqref{e:metricbasis} for $k=0$, with the factor $B$
restored, lies in $[-C\epsilon R,0]$.
If $\epsilon R=o(m)$,
the other two exceed $2C\epsilon R$, since each sums
with the third to a squared length. A single reflection
therefore gives the reduced triple, proving the estimate.

If $m\lesssim\epsilon R$, then $q_0t\lesssim\epsilon R$
and $U_l^{-1}\lesssim\epsilon$ by \eqref{e:endtime} and
$Z_l\asymp R\asymp Z_{l-1}U_l^2$. In the preceding
shortest vector formula for $Q_{l-1}$ the first term
is $O(\epsilon q^{(l)}t)$, so
\[
         T_\Gamma=\frac{\Lambda_j t}{m_\Gamma}+O(m_\Gamma)
                  =\frac{\Lambda_j}{q^{(l)}}+O(\epsilon R)
                  =R+O(\epsilon R).
\]
For the last equality use \eqref{e:localcoefficient}
with $y=O(\epsilon)$ for $l=j$ or
$1-y=O(\epsilon)$ for $l=j-1$. This proves the bound
at the left since $P=R+O(\epsilon R)$ there.

\smallskip
\noindent\textit{The first two flights.}
To obtain a relative estimate suppose $T=o(V)$.
Then $U\to\infty$ and
\[
               T\asymp R(1+x),\qquad x=q_0t/R=o(U^2).
\]
Indeed only $o(U)$ centers have passed for either
polygon by \eqref{e:withinera}, \eqref{e:metricideal}
and \eqref{e:timeerror}. Their slopes so far are
comparable to $q_0$. A change of a center from
$\tau_i$ to $t_i$ costs at most
$2q u_i|t_i-\tau_i|\lesssim \epsilon R U$ in depth,
since $H_i-H_{i+1}=2q u_i$.
The number of changes seen by time $t$ is
$O(1+x/U)$ by the same center bounds.
Thus $|T-T_\Gamma|\lesssim\epsilon T$ if $x\gtrsim U$.
Here and below the polygon error through $i$ flights
is only $O(i)$.

For $x=o(U)$ at most the first two changes occur.
Their total effect is $O(q_0t/U)$, which suffices
if $U\ge1/\epsilon$. For smaller $U$ even the second
change cannot occur. Indeed $\tau_2\gtrsim R U/q_0$,
and if $t_2\le t$ we have $S_2=o(RU)$ with $U\le\ell$.
Then $L_1\ge X_1-o(R)\gtrsim R$ by the estimates for
\eqref{e:directloss} and \eqref{e:thirdcoordinate},
contrary to $x=o(U)$.
If $t_1<\tau_1$ and $t_1\le t$, these same estimates give
\[
      qU(\tau_1-t_1)\le X_0-L_0+C\epsilon R
         \lesssim D_*+\log\mathsf B(t_1)+\epsilon R
         \lesssim\epsilon T ,
\]
using $qU(\tau_1-\tau_0)=z_2(\tau_0)$.
Consequently throughout the era
\begin{equation}\label{e:deptherror}
       |T-T_\Gamma|\lesssim\epsilon T+\sqrt{\epsilon mT}.
\end{equation}
The second term is needed only for $U\to\infty$,
$x=o(U)$ and $t\ge\tau_1$. Indeed the extra cost is at
most $C R\min(\epsilon U,x/U)\lesssim R\sqrt{\epsilon x}$
and $mT\asymp\Lambda_j t\asymp R^2 x$.

\subsection*{The smaller scale factors}
Write $z=\beta_3$, $w=(\beta_\Gamma)_3$ in decreasing
order. We have
\[
  \mathcal R=(T-m)m+z(m-z)+O(T),\qquad
          \Lambda_j t=(T_\Gamma-m_\Gamma)m_\Gamma
                                +w(m_\Gamma-w).
\]
Subtract and use the relative estimate for $m$ to get
\[
        |z-w|\,|m-z-w|\lesssim
                     \epsilon mT+m|T-T_\Gamma| .
\]
Since $z\le m/2+O(1)$ and $w\le m/2+C\epsilon m$,
we obtain $|z-w|\lesssim\sqrt{\epsilon mT}$
whenever $|T-T_\Gamma|\lesssim\epsilon T$.
In the remaining range $w\le B U r=o(m)$ by
\eqref{e:metricbasis} with $k=1$, since
$m\asymp R\min(x,1)$ and $x=o(U)$.
So $m-z-w\gtrsim m$, and the same result follows
from \eqref{e:deptherror}, using the previous case
when $m\le\epsilon T$.

The two smaller entries thus differ from the lattice
values by $O(\sqrt{\epsilon mT})$. After normalization
by the respective sums the difference of the triples
is $O(\sqrt{\epsilon m/T})$, using
\eqref{e:deptherror} and the bound $m_\Gamma$ on
the smaller conorms. Since $X/Y=1+O(\sqrt\epsilon)$
and $XY\asymp T/m$, this proves \eqref{e:threeerrors}
by \eqref{e:angularerror}.

\smallskip
\noindent\textit{Integrating in logarithmic time.}
In the finite case $\sum e_j<\infty$. Write
$s(t)=\log(q_* t/\sqrt{\mathcal R})$. Then
$2t s'=1+O(e_j)$ on $I_j$ and
$m_\Gamma/\sqrt{\mathcal R}=f_\xi(s(t))$ for
$\lambda=\mathcal R/t$. Moreover
\[
       \int_{I_j}\frac{m(t)}{\sqrt{\mathcal R(t)}}
                      \,\frac{\dd t}t\lesssim1 .
\]
Indeed split at $R/q_0$ in the coarse comparison and
use $\mathcal R\asymp q_0 R t$, $s_{j+1}\lesssim R U^2/q$.
This integral bound also holds with the square of the
integrand by the uniform bound on $m/\sqrt{\mathcal R}$.
Hence the integral of the squared difference of the
two normalized triples is finite by \eqref{e:angularerror},
since $1/(XY)\asymp m/T\asymp m^2/\mathcal R$.
For $f(0)=0$ the difference between the integrands
in \eqref{e:speedaverage}, using $s=s(t)$, therefore
has finite absolute integral by \eqref{e:threeerrors}.
Since $s(b)=\log(q_*\sqrt{b/\Lambda})+o(1)$ and $f_\xi$
is bounded by \eqref{e:latticedeterminant}, this proves
\eqref{e:speedaverage}. A constant term in $f$ changes
only the additive constant in the comparison.
\end{proof}

\subsection{From the digits to the metric}

Use $R,q_0,U,q$ and the numbering from \eqref{e:metriccenters}.
The natural scale for the whole era is
\[
      V=\Lambda_j/q,\qquad c=c_{j+1}=Q_j/\Pi_{j+1},
          \qquad \xi_i=c/u_i,\qquad \eta_i=1-c u_i .
\]

\begin{theorem}\label{t:intrinsicclock}
On every regular tail satisfying \eqref{e:slowcoefficient},
uniformly on $[s_j,s_{j+1}]$,
\begin{equation}\label{e:intrinsicclock}
                  \mathcal R'(t)\sim \mathcal R(t)/t\sim\Lambda_j .
\end{equation}
At the centers of the new era,
\begin{equation}\label{e:centercoordinates}
        \frac1{V}(S_i,m_i,q t_i)=
         \big(\xi_i+\eta_i,\min(\xi_i,\eta_i),\xi_i\eta_i\big)+o(1).
\end{equation}
In fact for $t_{i-1}\le t\le t_i$ put $z=q(t_i-t)/V$
and $u=u_i$. Then up to decreasing rearrangement,
\begin{equation}\label{e:scaleflight}
       \frac{\beta(t)}{V}=
       \big(u z,\ \xi_i-(u+1)z,\ \eta_i-u(u+1)z\big)+o(1).
\end{equation}
Both errors are uniform in $i$. Under the hypotheses
of Theorem~\ref{t:clockalternative},
$\mathcal R'$, $\mathcal R/t$ and $\Lambda_j$ have
a common limit in $(0,\infty]$.
\end{theorem}

\begin{proof}
Equation \eqref{e:intrinsicclock} follows from
\eqref{e:pointwiseclock}. To compare a time in
$[t_{i-1},t_i]$ with the corresponding ideal flight,
take its nearest point $t'$ in $[\tau_{i-1},\tau_i]$.
By \eqref{e:timeerror}, with $\epsilon=o(1)$ as there,
\[
     q u_i^2 |t-t'|\lesssim\epsilon V,\qquad
        |T(t)-T_\Gamma(t')|\lesssim\epsilon V
\]
for $\lambda=\Lambda_j$. For the latter estimate use
the bounds at the endpoints in \eqref{e:metricideal}
and the common slope $H_i$.
Likewise $|m(t)-m_\Gamma(t')|\lesssim\epsilon V$ by
\eqref{e:affinecone}. Indeed for the first two flights
all three slopes are $O(q u_i^2)$. From the third on
the minimum on the ideal interval equals $z_3$,
and $m(t)=z_3(t)+O(\epsilon R)$ there on the actual
flight by the proof of \eqref{e:affinecone}.
Also $\mathcal R(t)=\Lambda_j t'+O(\epsilon V^2)$.
Consequently the ordered triples $\beta(t)$ and
$\beta_\Gamma(t')$ agree to $O(\sqrt\epsilon V)$ by
the sum and product of their two smaller entries.
At $t_i$ take $t'=\tau_i$ in this argument.

Now $q\tau_i/V=\xi_i\eta_i$, and \eqref{e:metricbasis}
at $t'$ divided by $(U+y)^2$ is exactly the triple on
the right of \eqref{e:scaleflight} with
$z=q(\tau_i-t')/V$. Changing to $q(t_i-t)/V$ costs
$O(\epsilon)$, as required.
Finally the common limit follows from
Theorems~\ref{t:clockalternative} and~\ref{t:radialbounds}
together with \eqref{e:intrinsicclock} in the finite case.
\end{proof}

\subsection{The shape of a long era}

In a long era the error in \eqref{e:centercoordinates}
can be large compared with the contraction itself.
The shortest vector gives its scale.

\begin{theorem}\label{t:localclock}
On any regular tail satisfying \eqref{e:slowcoefficient},
along every sequence with $U\to\infty$ we have
\begin{equation}\label{e:longshape}
  \frac{S_i}{R U^2}=\frac{i-1}{U}+o(1),\qquad
  \frac{u_i m_i}{R U}=1+o(1),\qquad
  \frac{u_i q t_i}{R U}=\frac{i-1}{U}+o(1).
\end{equation}
The first estimate holds uniformly over the entire era.
All three hold uniformly for $2\le i\le d$ with
$u_i\ge\eta U$ for any fixed $\eta>0$. Under
\eqref{e:sumsize} they hold uniformly through the last
center for $i\ge2$, even if the limit in
\eqref{e:depthlimit} vanishes.
\end{theorem}

\begin{proof}
By \eqref{e:timeerror} and \eqref{e:metricideal},
$S_i/V=\xi_i+\eta_i+O(\epsilon)$ and
$q t_i/V=\xi_i\eta_i+O(\epsilon/u_i^2)$ with
$\epsilon=o(1)$ as above. Using $c=1/(U+y)$ and
$V\sim R U^2$ gives the depth formula and the time
formula when $u_i\ge\eta U$. For the contraction
use $m_i=B+qt_i+O(\epsilon R)$ from the second
center on by the proof of \eqref{e:affinecone}.

For the assertion through the last center, it suffices
under \eqref{e:size} to assume along these eras that
\begin{equation}\label{e:erasumsize}
                 \sum_{i=1}^d\frac{A_i^*}{u_i m_i}=o(1).
\end{equation}
This follows from \eqref{e:sumsize} since
$\log U=O(\log R)$ and $m_i\ge R^c$. In the estimate
following \eqref{e:eracomparison} use
$\epsilon_i=(1+A_i^*)/m_i$ instead of a common error.
We obtain
\[
  u_{i+1}x_{i+1}\le u_i x_i
             \big(1+C(\epsilon_i+\epsilon_{i+1})/u_i\big).
\]
The product of the factors is $1+o(1)$. Thus the reverse
bounds in \eqref{e:withinera} hold with constant loss.

For $i\ge3$ we have $x_i=m_i+O(R)$. In fact $T/m\gtrsim U$
between successive centers in this range by the two bounds.
On the chosen vertical the top direction therefore agrees
with the third axis up to sign and $\cE$, by
\eqref{e:rate-slow} and the two active axes. Thus $x_i$
is the logarithmic inverse speed there up to $\cE$ by
projection. This speed logarithm and $m$ at $o$ both
have derivative $q+\cE$ and start at $O(R)$ at $t_3$.

Take $l=\lfloor U/2\rfloor$ and start the last comparison
at $u_i=\eta U+O(1)$ for small fixed $\eta$. The upper
estimate for $u_i x_i$ just proved gives
$u_i m_i/(R U)\le1+C\eta+o(1)$ from here to the end.
For the lower bound repeat the iteration in
Theorem~\ref{t:holder} for $u_i(m_i-3m_l)$. Indeed
$m_i\ge6m_l$ here, $m_{i+1}\asymp m_i$ and
$T(t_l)/m_i\gtrsim U$, so the relative losses sum to
$o(1)$. This gives the reverse bound $1-C\eta-o(1)$.
Let $\eta$ decrease to zero and use $m'=q+\cE$ from
$t_3$ on to conclude.
\end{proof}

The formulas resolve the time at which the contraction
is smallest relative to the square root of harmonic time.
Under \eqref{e:slowcoefficient}, as $U\to\infty$, put
$s=qt/R$. Locally uniformly for $0<s<\infty$,
\begin{equation}\label{e:longtime}
       \frac{T(t)}{R U^2}\longrightarrow \frac{s}{1+s},
       \qquad \frac{h(t,o)}{q U^2}\longrightarrow\frac1{(1+s)^2},
       \qquad \frac{m(t)}{R}\longrightarrow1+s .
\end{equation}
Indeed the fraction of centers passed tends to $s/(1+s)$
by \eqref{e:longshape}. Use monotonicity of $m,T$ and
the model for $h$ between adjacent centers. Consequently
\[
  \min_{Z_j Q_j^2\le t\le Z_{j+1}Q_{j+1}^2}
           \frac{m(t)}{\sqrt t}
       =(2+o(1))\sqrt{q R}
       =(2+o(1))\frac{\sqrt{\Lambda_j}}{U},
        \qquad t_{\min}\sim R/q .
\]
In fact the two endpoints in $s$ tend to zero and infinity.
By \eqref{e:speedenvelope} the ratio divided by $\sqrt{q R}$
is bounded below by $c\max(\sqrt s,1/\sqrt s)$, so its
minimizers remain in a compact subinterval where the
limiting function $(1+s)/\sqrt s$ has a unique minimum.

\subsection{The oscillation of the contraction}

Write $\mathscr L(\xi)$ for the Lagrange number
\[
       \mathscr L(\xi)=\limsup_{n\to\infty}
                    \big(n\,\operatorname{dist}(n\xi,\mathbb Z)\big)^{-1}.
\]

\begin{corollary}\label{c:lagrangespeed}
Under \eqref{e:slowcoefficient},
\begin{equation}\label{e:lagrangespeed}
 \begin{aligned}
    \liminf_{t\to\infty}\frac{m(t)}{\sqrt{\mathcal R(t)}}
        &=\frac2{\mathscr L(\xi)}
         =\frac{2}{\limsup_j(U_{j+1}+Q_{j-1}/Q_j)}
                                                \le\frac{2}{\sqrt5},\\
    1&\le\limsup_{t\to\infty}\frac{m(t)}{\sqrt{\mathcal R(t)}}
                                                \le\frac2{\sqrt3}.
 \end{aligned}
\end{equation}
All three bounds are attained on open regions of initial
positions in vacuum spacetimes. The difference of the
upper and lower limits is smallest precisely for an
eventual string of ones.
\end{corollary}

\begin{proof}
Use $\lambda=\mathcal R/t$ in \eqref{e:metriclattice}
and set $s=\log(q_*t/\sqrt{\mathcal R})$. By
\eqref{e:intrinsicclock}, $t s'\to1/2$. Thus we run
through all sufficiently large $s$ and
\[
     \frac m{\sqrt{\mathcal R}}\sim\min_{(n,p)\ne(0,0)}
                \{e^{-s}n^2+e^s(n\xi-p)^2\}.
\]
The minimum is bounded by $2/\sqrt3$ since the squared
area in \eqref{e:latticedeterminant} is at least
$3m_\Gamma^2/4$. This follows by replacing $\sigma_1$
by $\sigma_2$ and using $\sigma_2\ge\sigma_3$.
The minimizing values of $|n|$ tend to infinity.
At every change between distinct primitive pairs up to
sign, both are shortest, so their determinant gives
the lower bound one for the upper limit.

By the arithmetic and geometric mean inequality and
choosing $s$ to equate the terms, the lower limit is
$2\liminf_{n\to\infty}n\,\operatorname{dist}(n\xi,\mathbb Z)$.
The convergents minimize the error for $0<n<Q_{j+1}$
as recalled below, and
$Q_j|Q_j\xi-P_j|=(U_{j+1}+Q_{j-1}/Q_j)^{-1}$.
This proves the formula in \eqref{e:lagrangespeed}.
The denominator there is $\sqrt5$ for a tail of ones.
It is at least three if infinitely many digits exceed
two, and at least $8/3$ if eventually all digits are at
most two with infinitely many twos.

For sharpness, at the tie between the two consecutive
convergents in \eqref{e:metricbasis} with $k=0$, we have
\[
     r=\frac{1-y^2}{U^2-1},\qquad
            \cos\angle(v,w)=\frac{U y-1}{U-y}.
\]
Here $r=e^{2s}/(Q_j\Pi_{j+1})^2$ in the normalized
lattice. For a constant digit string $U y\to1$, so the
two squared lengths at a tie tend to one. The tie times
increase eventually with spacing tending to $2\log U$.
Between consecutive ties the squared length for the
common convergent is convex in $s$, giving upper limit
one. For the string $3,2,4,2,5,2,\ldots$ we have
$U\to\infty$, $y\to1/2$ along the twos. At these ties
the bases approach an equilateral pair of area one
up to rotation and reflection. Thus the shortest squared
length tends to $2/\sqrt3$ by \eqref{e:latticedeterminant}.
Both examples satisfy \eqref{e:irr} and occur with a
positive finite limiting coefficient by
Theorem~\ref{t:prescribed} and its proof.
\end{proof}

\subsection{Position and direction in logarithmic time}

The lattice also predicts the direction of motion.
The most sensitive comparison occurs near a geodesic
tangent to the wall of zero third conorm. A delay of
the first transition of a long era can then have a
first order effect on the direction. Write
\[
 v(t)=\beta(t)/\sqrt{\mathcal R(t)},\qquad
 w(s)=\beta_{\Gamma_0(s)},\qquad
 \Gamma_0(s)=\{(e^{-s/2}n,e^{s/2}(n\xi-p)):n,p\in\mathbb Z\}.
\]
Thus $w$ follows the reflected unit speed geodesic
of Theorem~\ref{t:latticeclock}. Denote the reflection
at the zero conorm by
\[
            Jb=b+2b_3\mathbf e,\qquad \mathbf e=(1,1,-1).
\]

\begin{theorem}\label{t:billiardaverage}
On every regular tail with $Z_j=Q_j^{2+o(1)}$, for each
continuous function $F$ of compact support on
$\mathbb R^3\times\mathbb R^3$ and fixed large $a$,
\begin{equation}\label{e:billiardaverage}
 \int_a^b F(v,2t v')\,\frac{\dd t}t
       =2\int_0^{(\log b)/2}F(w,w')\,\dd s+o(\log b).
\end{equation}
Derivatives are taken almost everywhere. In the finite
case of Theorem~\ref{t:clockalternative}, the error for
Lipschitz $F$ is $o(\sqrt n)$ when $s_n\le b<s_{n+1}$.
For $F\in C_c^2$ with $F(Jv,Ju)=F(v,u)$ near $v_3=u_3=0$,
we have the sharper formula
\begin{equation}\label{e:tangentaverage}
 \int_a^b F(v,2t v')\,\frac{\dd t}t
       =2\int_0^{\log(q_*\sqrt{b/\Lambda})} F(w,w')\,\dd s+C_F+o(1),
          \qquad \Lambda=\lim\Lambda_j .
\end{equation}

In this finite case \eqref{e:tangentaverage} holds
for \emph{all} compactly supported Lipschitz tests
if and only if, with the local numbering and ideal
times of \eqref{e:metriccenters},
\begin{equation}\label{e:firstdelay}
  \sum_j \zeta_j(K)<\infty\quad\text{for every fixed }K>0,\qquad
  \zeta_j(K)=\frac{2qU}R
            \big(\min(t_1,K R/q_0)-\tau_1\big)_+ .
\end{equation}
The size condition \eqref{e:sumsize} suffices.
In both assertions giving \eqref{e:tangentaverage}
the local error is absolutely integrable, in the sense that
\[
  \int^\infty |F(v,2t v')-F(w(s),w'(s))|\,\frac{\dd t}t<\infty,
        \qquad s=\log(q_*t/\sqrt{\mathcal R}).
\]
\end{theorem}

\begin{proof}
On a subinterval of $I_j$ compare integrals with
corresponding endpoints under $s(t)=\log(q_*t/\sqrt{\mathcal R})$.
Take $\epsilon=e_{j-2}+e_{j-1}+e_j$ as in
\eqref{e:threeerrors}, again allowing $1/\ell$ for
$1/\psi$ in small error estimates. As there, a bound
uniform for arbitrarily slow divergence of $\psi/\ell$
gives the stated bound by contradiction.

\smallskip
\noindent\textit{Time on the support.}
Set $x=q_0t/R$. The coarse comparison in the proof
of \eqref{e:threeerrors} gives
\[
      \frac{m(t)}{\sqrt{\mathcal R(t)}}
            \lesssim e^{\epsilon/2}
             \left(\min(\sqrt x,1/\sqrt x)+\frac{\sqrt x}{U^2}\right),
                 \qquad x\lesssim U^4 e^\epsilon .
\]
On a compact part of the unit hyperboloid the sum
of the two smallest coordinates is bounded below by
a positive constant. For $v$ this sum is
$(m-\log\alpha)/\sqrt{\mathcal R}$, and for $w(s(t))$
it is $m_\Gamma/\sqrt{\mathcal R}$ with
$\lambda=\mathcal R/t$. Thus by \eqref{e:threeerrors}
the two integrands vanish except where
\[
      \min\{|\log x|,|\log x-4\log U|\}\le C_F(1+\epsilon).
\]
These intervals and their images under $s$ have length
$O_F(1+\epsilon)$ in $\log t,s$, respectively, since
$|\log(\mathcal R/(t\Lambda_j))|\le\epsilon$.
By continuity of $s$ they cover the necessary part of
the second integral even without monotonicity. This
bounds the error by $O_F(\epsilon)$ if $\epsilon$ is
bounded away from zero.

Henceforth take $\epsilon$ small. We can use
$\sigma=\log(q_*\sqrt{t/\Lambda_j})$ for the comparison,
at cost $O_F(\epsilon)$ at the two endpoints. In fact
the support now requires $1/K\le x\le K$ for some
fixed $K=K_F$. Indeed for $U\to\infty$ and
$\epsilon\to0$ we have $x=o(U^4)$ even at $s_{j+1}$
by \eqref{e:timeerror} and \eqref{e:metriccenters}.
Throughout this compact range $m,T,\sqrt{\mathcal R}$
are comparable to $R$.

\smallskip
\noindent\textit{The first transition.}
Write $b_*(t)=\sqrt{\Lambda_j t}\,w(\sigma)$ for the
lattice triple and
\[
             \Delta_*(t)=2qU\big(\min(t,t_1)-\tau_1\big)_+ .
\]
We claim on $1/K\le x\le K$ that
\begin{equation}\label{e:compacttriple}
        \beta=b_*+\Delta_*\mathbf e+O_K(\epsilon R),\qquad
        \int|\beta'-b_*'-\Delta_*'\mathbf e|\,\dd t\lesssim_K\epsilon R .
\end{equation}

First suppose $U$ stays bounded. There are boundedly
many flights. In the axes of the outgoing model, start
the ideal triple at $\tau_0$ with entries
$(0,z_2(\tau_0),z_1(\tau_0))$. Its slopes on a flight
are $(\omega,-p,up)$ by \eqref{e:metricbasis}, with
$u,\omega,p$ at the preceding center. Permute at the
next center as in \eqref{e:rate-flight}. Continue
these affine entries over the actual flight. The
differences at its endpoints from the corresponding
ideal center values cost $O(\epsilon R)$ by
\eqref{e:timeerror} and the estimate for $s_j-\tau_0$.
Thus the continued entries after sorting agree with
$b_*(t)$ to this accuracy. At the outer endpoints use
also unit speed in $\sigma$ on the compact range.

To compare with the metric, at each actual center the
two inactive depths $X_i,Y_i$ agree with the corresponding
ideal coframe entries up to $O(\epsilon R)$. This holds
at the start by the proof of \eqref{e:affinecone}.
Given it at entry to a flight, $p(t-t_i)\le X_i+C\epsilon R$
there since the next active entry reaches zero at the
ideal endpoint. Hence $U_*W_*/V_*\le e^{C\epsilon R}$
in \eqref{e:threeweights}. That estimate applies on
all these flights, by the forward estimate
\eqref{e:goodloss} after the first two. The three speed
row suprema are therefore bounded by the exponentials
of the continued coframe entries minus $T$, up to
factors $e^{C\epsilon R}$. At the next center
\eqref{e:sumrowupper} gives the matching inactive
depths, proving the induction. At every time, dividing
the rows by these exponential bounds without their
error factors gives norm and inverse at most
$e^{C\epsilon R}$ by the determinant. Taking singular
values proves the first bound in \eqref{e:compacttriple},
since $\Delta_*=O(\epsilon R)$. The short coincidences cost
$o(\epsilon R)$ in all logarithms by \eqref{e:rate-gaps}.

Now let $U\to\infty$. Only the first transition can
occur before $x=K$. Indeed if the second occurred,
$S_2\lesssim_K R$ and $X_1\ge z_3(t_1)-C\epsilon R$
by the proof of \eqref{e:affinecone}. Thus
$q(U-1)(t_2-t_1)\gtrsim R$ by \eqref{e:goodloss}
or the bound following \eqref{e:cutrow}, which is
impossible. The ideal second transition also lies
beyond this range. For an early first transition with
$x(t_1)\le K$, we have $qU(\tau_1-t_1)\lesssim_K\epsilon R$
by the proof of \eqref{e:deptherror}. Hence comparing
the two slopes $H_1,H_2$ with difference $2qU$ gives
\[
                    T-T_\Gamma=\Delta_*+O_K(\epsilon R).
\]
If $x(\tau_1)>K$, we have $\Delta_*=0$.
On the first flight up to $x=K$ the preceding row
argument still applies, since $p(t-s_j)\le X_0+C\epsilon R$.
If the second flight starts before $x=K$, the continued
entries at $t_1$ for the two flights differ by
$O_K(\epsilon R)$ after permutation, since each slope
changes by $O(qU)$. Thus the same induction works
using the continued values at $t_1$ instead of the
values at $\tau_1$.

It remains to consider $x(\tau_1)\le K$, so $Uy\lesssim_K1$.
The first conorm in \eqref{e:metricbasis} with $k=0$, or its reflection
with $k=1$, is now the smallest on our compact range.
Consequently $|w_3|+|w_3'|\lesssim_K 1/U$. By
\eqref{e:timeerror} the size of $\Delta_*/R$ is at most
\[
           \zeta_j(K)\lesssim_K\min(\epsilon U,1/U).
\]
Put $z=\beta_3$. The relative bound on $m$ and the
identity for $\mathcal R$ in the proof of
\eqref{e:threeerrors} give
\[
        (z-b_{*,3})(m-z-b_{*,3})=-m\Delta_*+O_K(\epsilon R^2).
\]
Since $z\le m/2+O(1)$ we get first
$|z-b_{*,3}|\lesssim_K \Delta_*+\epsilon R$, then
$z-b_{*,3}=-\Delta_*+O_K(\epsilon R)$, using
$\Delta_*/U+\Delta_*^2/R\lesssim_K\epsilon R$.
This proves the first estimate since $\beta_1=T-m$.

For the second estimate divide at the actual transitions,
the changes of affine piece of $b_*$ and the corners of
$\Delta_*$. There are boundedly many pieces on this range.
Indeed every minimizing lattice basis has bounded
integer coefficients in one fixed minimizing basis
on a compact interval in $\sigma$ with bounded $w$.
Basis and order changes are affine comparisons in $t$.
On a subinterval $[l,r]$ of one flight,
\[
   \int_l^r \min(t-l,r-t)|k'|\,\dd t\lesssim1
\]
by $|k'|\lesssim|n|^2+|\cE|$ and \eqref{e:rate-model}.
Both $m$ and $z=-\log\|\Omega\|_{\op}$ have second
derivative bounded above by $C|k'|$ in distributions.
Indeed for a fixed unit vector the negative logarithm
of the image length has this bound by differentiation
and the sign of the variance. Take the infimum after
subtracting a common primitive. Thus each differs
from a concave function by a term of supremum and
total variation $O(1)$, using the Dirichlet Green
function on $[l,r]$. The same holds for $T$. A
concave function within $C\epsilon R$ of an affine
one differs from it by at most $4C\epsilon R$ in
total variation. Apply this to $T,m,z$ to obtain
the integral estimate in \eqref{e:compacttriple}.

\smallskip
\noindent\textit{Accumulating the errors.}
Put $\delta=\Delta_*/\sqrt{\Lambda_j t}$ and $\dot \delta=2t \delta'$.
On the compact range \eqref{e:compacttriple} and
$L_j^*\le\epsilon$ allow replacement of $(v,2t v')$ by
\[
               (w+\delta\mathbf e,w'+\dot \delta\mathbf e)
\]
in the integral at cost $O_F(\epsilon)$ for Lipschitz
$F$. This pair also misses the support outside that
range, increasing $K$ if needed, since $\delta\ge0$ and
the sum of the entries of $w$ increases by $\delta$.
Moreover
\[
  \sup \delta+\int|\dot \delta|\,\frac{\dd t}t\lesssim_K\zeta_j(K),
                \qquad \sup|\dot \delta|\lesssim_K 1/U
\]
there. Thus dropping the correction costs
$O_F(\sqrt\epsilon)$. For the stated smooth tests it
costs only $O_F(\epsilon)$. Indeed where the correction
is present $Uy$ is bounded. The two derivatives of
$F$ in the directions of the corrections vanish at
$v_3=u_3=0$ by $J\mathbf e=-\mathbf e$. Hence their
sizes throughout the change are $O_F(1/U)$, giving
the improved bound.

For $s_n\le b<s_{n+1}$ put
$H_n=1+\log^+\Lambda_{n+1}+\sum_{j\le n}1/J_j$
with orders as in \eqref{e:logorders}. By
\eqref{e:velsum} the sum of the $\epsilon$ and
$|s(b)-(\log b)/2|$ are $O(H_n)$. Thus the error
in \eqref{e:billiardaverage} for Lipschitz tests is
$O_F(H_n+\sqrt{n H_n})$.
Here $H_n=o(\log Q_{n+1})$ by hypothesis, and
$n\lesssim\log Q_{n+1}\lesssim\log s_n$ by \eqref{e:rate-gaps}.
Uniform approximation gives the assertion for
continuous tests. In the finite case the $\epsilon$
sum over all eras. Cauchy--Schwarz on the tail
gives the little $o$ for Lipschitz tests, while for
the indicated smooth tests the errors are summable.
Since $s(b)=\log(q_*\sqrt{b/\Lambda})+o(1)$, this proves
\eqref{e:tangentaverage}, also for all Lipschitz tests
under \eqref{e:firstdelay}.
For the absolute estimate replacing $\sigma$ by $s$
in the integrand also costs $O_F(\epsilon)$ in integral.
Indeed $|s-\sigma|\lesssim\epsilon$, and on the compact
range $w''=w$ between boundedly many changes of direction.
The intervals within $O(\epsilon)$ of these changes have
total length $O_F(\epsilon)$.

\smallskip
\noindent\textit{Detecting a delay.}
If \eqref{e:firstdelay} fails for $K$, consider just
the terms with $U$ sufficiently large, since those
with bounded $U$ are summable. Choose $X>K$ large
and fixed. Then $[X,2X]$ in the variable $x$ lies
inside each such era by \eqref{e:metriccenters},
the estimate at $s_j$ and \eqref{e:withinera}.
There $w$ is uniformly bounded and
$\delta\gtrsim_X\zeta_j(K)$. Test by a smooth function of
the sum of the entries, decreasing with derivative
$-1$ over this bounded range, nonincreasing for
positive sums and vanishing for large sums. This
test can be cut off smoothly in position and direction
without changing any late comparisons on the two
lattice pairs. Indeed bounded corrected sum implies
bounded original sum, hence compact $x$ range and
bounded directions as above. Its change on adding
the correction is everywhere nonpositive, with
integral at most $-c_X\zeta_j(K)$ on the indicated
eras. Thus the discrepancy tends to $-\infty$.

Finally at the first new center, by \eqref{e:cap},
\[
           qU(t_1-s_j)\le X_0+A_1^*+O(\epsilon R).
\]
Indeed $A_0^*\lesssim\epsilon R$ and the scaled
speed rows at $s_j$ in \eqref{e:rowcoframe} have inverse
of norm at most $e^{C\epsilon R}$. Thus the depth $x_0$
in \eqref{e:back} is at most $X_0+C\epsilon R$ since
$f_0=e_3+\cE$. Now
$X_0=qU(\tau_1-s_j)+O(\epsilon R)$ and
$m_1\lesssim R+q(t_1-s_j)$.
Under \eqref{e:sumsize},
$A_1^*/m_1\lesssim(\log R)^{-1-\eta}$ for some
$\eta>0$ by \eqref{e:rate-tube}. Absorbing the
time term gives $\zeta_j(K)\lesssim
\epsilon+(\log R)^{-1-\eta}$, proving \eqref{e:firstdelay}.
\end{proof}

\subsection{Prediction and escape to the cusp}

A record can have the usual frequency of every finite
word and still spend almost all its logarithmic time
outside every compact set. The relevant counts here are
occurrences of words per unit of resolution. The entire
distribution in position and direction can be recovered
from these counts, and conversely.

On the space $\Sigma$ of two-sided sequences of positive
integers write
\[
          U=[d_1;d_2,\ldots],\qquad y=[0;d_0,d_{-1},\ldots].
\]
For a finite shift invariant measure $\eta$ let $\eta[p]$
be the mass of the cylinder for a word $p$, with
$r(\eta)=\eta[\varnothing]$ its total mass. Use
\begin{equation}\label{e:wordmass}
   \chi(\eta)=\int 2\log U\,\dd\eta,\qquad
   \mathfrak M=\{\eta:\chi(\eta)\le1\}.
\end{equation}
Writing $b(p)=2\log Q(p)$ for twice the log denominator
with integer part zero, \eqref{e:denom} gives
\begin{equation}\label{e:wordheight}
   0\le k\chi(\eta)-\sum_{|p|=k} b(p)\eta[p]\le 2r(\eta)\log2
\end{equation}
when $\chi$ is finite. Hence $r(\eta)\le r_*$ on
$\mathfrak M$ by Fibonacci growth. This convex set is
compact for convergence on cylinders. In fact every
digit has tail mass above $A$ at most $1/(2\log A)$,
giving tightness on the product by taking a summable
sequence of tail bounds. Thus cylinder convergence here
is weak convergence and $\chi$ is lower semicontinuous.

Write $M_p$ for the sum of the point masses at all
$|p|$ shifts of the periodic continuation of $p$, with
$M_\varnothing=0$. Thus $M_p[v]$ counts occurrences of
$v$ read cyclically. By \eqref{e:denom},
$\chi(M_p)\in[b(p),b(p)+2\log2]$.
Let $\nu$ denote normalized hyperbolic area on
\[
            \rho(v)=1,\qquad v_1\ge v_2\ge v_3\ge0 ,
\]
with uniform angle on the unit tangent circle at $v$.
Write $\gamma$ for the stationary Gauss probability
on $\Sigma$, giving each cylinder the mass of its
continued fraction interval under $\dd x/((1+x)\log2)$.

\begin{theorem}\label{t:phaselaw}
There is a linear correspondence $\eta\mapsto\cB\eta$
from $\mathfrak M$ onto all invariant subprobabilities
of the reflected unit speed geodesic flow in the triangle.
It is a homeomorphism for vague convergence in
position and direction in $\mathbb R^6$. The mass
of $\cB\eta$ is $\chi(\eta)$
and $\cB(r_G\gamma)=\nu$, where $r_G=6\log2/\pi^2$.
At a wall identify velocities related by its reflection.
The walls have zero mass for every such measure.

On every regular tail with $Z_j=Q_j^{2+o(1)}$, let
$p=p(S)$ be the longest initial word with $b(p)\le S$.
For any continuous $F$ of compact support,
\begin{equation}\label{e:wordtime}
  \frac1{2S}\int_a^{e^{2S}} F(v,2t v')\,\frac{\dd t}t
     =\left(\cB\frac{M_p}{S+2\log2}\right)(F)+o(1).
\end{equation}
In the finite case of Theorem~\ref{t:clockalternative}
the error is $o(S^{-1/2})$ for Lipschitz $F$, and
$O_F(1/S)$ whenever \eqref{e:tangentaverage} applies
to such a test.
\end{theorem}

\begin{proof}
\textit{The integral over an era.}
By \eqref{e:metriccenters}, the intervals of
\eqref{e:metricbasis} are consecutive in
$s=\log(Q_j\Pi_{j+1}\sqrt r)$.
Write $h_j=2\log Q_j$ and $b_j$ for the left endpoint
in $s$ for the whole era of digit $d_{j+1}$. Then
\[
 b_j=h_j+\delta(U,y),\qquad
 \delta(U,y)=\tfrac12\log\frac{(U+y)^2 y(1-y)}{U(U+1)}
\]
with $U=U_{j+1}$ and $y=Q_{j-1}/Q_j$.
For $0\le k<d=\lfloor U\rfloor$ put
$u=U-k$, $a=y+k$, $z=\frac12\log r$. Before sorting,
\begin{equation}\label{e:tangentcoordinates}
 w=\frac{e^{-z}D+e^z E}{u+a},\qquad
 D=(a,1-a,a(a-1)),\quad E=(-u,u+1,u(u+1)).
\end{equation}
The range of $z$ is exactly positivity of $w$,
and $\dd s=\dd z$. These formulas define the integral
$\Phi_F(U,y)$ of $F(w,w')$ over the era for any
$U>1$ nonintegral, $0<y<1$, using the sorted pair.
Set
\[
                     (\cB\eta)(F)=\int\Phi_F(U,y)\,\dd\eta .
\]

For compactly supported $F$ the function $\Phi_F$ is
bounded. On the support both
$e^{-z}|D|/(u+a)$ and $e^z|E|/(u+a)$ are bounded
by using $w\mp w'$. Their product is comparable to
$\min(1+a,u)^2$. Thus only boundedly many $k$ at
the two ends contribute, each over bounded length.
The function is continuous by dominated convergence,
since ties in sorting occur only at isolated points.
This proves vague continuity.

The duration is
\[
 \Phi_1=2\log(d+y)+\delta(U',y')-\delta(U,y)
   =\tfrac12\log\frac{(d-1+y)U(U+1)}{(U-d+1)y(1-y)}
   \ge\tfrac12\log(U+1),
\]
where $U'=1/(U-d)$, $y'=1/(d+y)$.
Here $\delta$ is integrable since $|\log(y(1-y))|$
is bounded by a constant plus the logarithms of the
preceding two digits. The shift preserves $\eta$, and
$U'+y'=(U+y)U'/(d+y)$, so the means of $\log(d+y)$
and $\log U$ agree. This proves the mass formula.
For the inverse, order the coordinates so that $e=w+w'$
has its one negative coordinate first and its positives
increasing. By nullity $e$ is proportional to $E$ for
$u=e_3/e_2$. Likewise $f=w-w'$ has $f_1>0$ and
$f_1+f_2>0$ by future nullity and positivity of $w$.
Thus $f$ is proportional to $D$ for $a=f_1/(f_1+f_2)$.
The scales give $z$ by unit radius. Recover
$k=\lfloor a\rfloor$, $U=u+k$, $y=a-k$. These formulas
work off the finitely many ties in each era, even for
singular $\eta$. The image of $\cB\eta$ under recovery
is $\Phi_1\,\eta$ in these coordinates. Since $\Phi_1$
is positive, the map is injective, hence a homeomorphism
onto its image by compactness.

\smallskip
\noindent\textit{Invariant measures.}
At a collision $e^{2z}=a/u$ reflect across the zero
of the first coordinate of \eqref{e:tangentcoordinates}
as in Theorem~\ref{t:latticeclock}. Ordering again by
the future null vector gives
\[
 (u,a,z)\longmapsto
 \begin{cases}
 (u-1,a+1,z),&u>2,\\
 \big(1/(u-1),1/(a+1),z+\log((u-1)/(a+1))\big),&1<u<2 .
 \end{cases}
\]
This follows by applying the reflection to $D,E$.
Other changes of order simply sort the triple. At a
corner with a zero coordinate the swap of the other
two commutes with this reflection.
Thus with irrational $u,a$ the return after an era
is exactly the shift $(U,y)\mapsto(U',y')$.

The exceptional directions have zero mass for any
finite invariant measure. Indeed a rational future null
direction, meaning one proportional to a rational vector,
escapes to the cusp. If it has a negative entry the
algorithm on rational $u$ reaches $u=1$ after finitely
many steps, allowing $2\mapsto1$. At the next reflection
$E$ becomes a coordinate vector, giving escape directly.
A nonnegative null direction is already on such an axis.
The same argument applies backwards to a rational past
direction. Recurrence excludes both. In particular a
geodesic contained in a wall is excluded, since a repeated
or zero entry of a null direction makes it rational.
All other wall visits are isolated and so have zero mass
by time integration.

Off these exceptions the recovery above parametrizes
the flow by the digit string and elapsed time in an era
of length $\Phi_1$. The invariant measures are precisely
$\dd\eta$ times Lebesgue measure in that time. Indeed
take the mass over a set of strings in the first $b$
units divided by $b$, with $0<b<\tfrac12\log2$.
Translation within each era gives this same density
throughout, first on rectangles below the duration
graph, then by subdivision. Transporting the final $b$
units to the next initial strip gives shift invariance
of $\eta$, which also suffices for invariance of the
product under the flow. The duration bound ensures
$\chi(\eta)<\infty$ for finite mass. By the mass formula,
subprobabilities give exactly $\eta\in\mathfrak M$.

\smallskip
\noindent\textit{The measure of area and angle.}
The Gauss probability in these coordinates is
\[
   \dd\gamma=\frac1{\log 2}\frac{\dd U\,\dd y}{(U+y)^2}.
\]
Indeed this density is invariant under $(U,y)\mapsto
(U',y')$ by substitution, and has the required marginal
in $1/U$, which determines all finite blocks.
The rectangles for the successive $k$ in
\eqref{e:tangentcoordinates} tile $u>1,a>0$ up to
null sets. The resulting measure
$\dd u\,\dd a\,\dd z/(u+a)^2$ is, after sorting, half
the product of area and angle.
\articlelink{For the Jacobian choose a unit tangent perpendicular to
$w'$. The components of $\partial_a D,\partial_u E$
in it have absolute value one by nullity and direct
differentiation. In this direction the differentials of
$w,w'$ therefore give determinant $2/(u+a)^2$ in
$a,u$, while $\partial_z w=w'$.}
{This is the change of variables in the proof of
Theorem~\ref{t:length-triangle}, with $a$ the past
coordinate, phase $\log(ru/a)$ and the order reversed.}
The area of the ordered triangle is $\pi/6$, as seen
also below. Thus $\cB(r_G\gamma)=\nu$.

\smallskip
\noindent\textit{Comparison with a finite word.}
We claim for compactly supported Lipschitz $F$ that
\begin{equation}\label{e:finiteera}
      \int_0^S F(w,w')\,\dd s
                  =\int\Phi_F\,\dd M_p+O_F(1).
\end{equation}
Indeed $h_{j-2}-C\le b_j\le h_j+C$ since
$y(1-y)\ge Q_{j-2}^2/Q_j^2$. By Fibonacci growth
the partial and omitted end eras thus cost $O_F(1)$.

To pass to the periodic continuation suppose $m\ge3$
digits agree on each side of the current cut. The
absolute changes of $U,y$ and relative changes of
$y,1-y$ are $O(\epsilon)$ with
$\epsilon=\varphi^{-2m}$, by the cylinder lengths
(applied also after removing the first two past digits).
The endpoints in $z$ change by $O(\epsilon)$ by
\eqref{e:metriccenters}. On the union of the contributing
portions the unsorted pair in \eqref{e:tangentcoordinates}
changes by $O_F(\epsilon)$ since $|D|\asymp(1+a)^2$ and
$|E|\asymp u^2$. A reversal in sorting two components
with original difference $f=Ae^{-z}+Be^z$ costs
at most $O_F(\epsilon+|f'|)$ in the integrand. But
$\int_{|f|\le C_F\epsilon}|f'|\,\dd z\le4C_F\epsilon$
by the two intervals of monotonicity. Hence the
change of $\Phi_F$ is $O_F(\epsilon)$. Summing from
both ends proves \eqref{e:finiteera}.

Now apply Theorem~\ref{t:billiardaverage}, using
$n=O(S)$ for $s_n\le e^{2S}$ by \eqref{e:rate-gaps}.
Changing $S$ to $S+2\log2$ in the denominator on the
right costs $O_F(1/S)$. Uniform approximation gives
the result for continuous tests.
\end{proof}

Say that a record has \emph{Gauss frequencies} if the
frequency of every finite word equals its probability
under $\gamma$.

\begin{theorem}\label{c:tangentlaw}
On a regular tail take a threshold with \eqref{e:rate-margin}
and put $P(S)=\mathscr N_z(e^S)$.
If $Z_j=Q_j^{2+o(1)}$, then the pair $(v,2t v')$
escapes every compact set in logarithmic density
precisely when $P(S)/S\to0$. Under this depth bound and
Gauss frequencies, for every continuous compactly
supported $F$,
\begin{equation}\label{e:predictedmass}
 \int_a^b F(v,2t v')\,\frac{\dd t}t
      =\frac{2\mathscr N_z(\sqrt b)}{r_G}\int F\,\dd\nu
                    +o(\log b),\qquad r_G=\frac{6\log2}{\pi^2}.
\end{equation}
Every limiting mass in $[0,1]$ occurs with Gauss
frequencies on open sets of initial positions as in
Theorem~\ref{t:prescribed}.

On any regular tail, convergence in law in logarithmic
time to $\nu$ is equivalent to Gauss frequencies together
with $P(S)/S\to r_G$. In that case
the normalized value $m/\sqrt{\mathcal R}$
and the logarithmic growth rate $t m'/m$ have a product
law in the limit, with respective densities
\begin{equation}\label{e:arcsinespeed}
 \frac3\pi\left(1-2\sqrt{(1-x^{-2})_+}\right)
          \quad(0<x<2/\sqrt3),\qquad
 \frac1{\pi\sqrt{y(1-y)}}\quad(0<y<1).
\end{equation}
This convergence holds for volume almost every normal of the set $K$
in Theorem~\ref{t:many}.
\end{theorem}

\begin{proof}
Write $h_j=2\log Q_j$. Under the depth bound,
$n=|p(S)|=P(S)+o(S)$ by
\eqref{e:comparison} since $\log Z_j=h_j+o(h_j)$
and the $Q_j$ have at least Fibonacci growth.
By Theorem~\ref{t:phaselaw}, escape is equivalent to
$M_p/(S+2\log2)\to0$, hence to $n/S\to0$.
Gauss frequencies give $M_p/n\to\gamma$ on cylinders
since endpoint effects cost a bounded count for each
fixed word. Applying \eqref{e:wordtime} on subsequences
where $n/S$ converges proves \eqref{e:predictedmass}.

\smallskip
\noindent\textit{Characterization of the full law.}
Gauss frequencies imply
$\liminf h_j/j\ge 1/r_G$. Indeed
$h_j=2\sum_{l\le j}\log U_l+O(1)$ by \eqref{e:denom}.
Truncate $\log U$ and use its mean under $\gamma$ as
computed at \eqref{e:rg}. If also $P(S)/S\to r_G$,
then $\log Z_j/j\to1/r_G$ by \eqref{e:comparison}.
Together with \eqref{e:rate-quadratic} this implies
$h_j\sim\log Z_j$. Thus \eqref{e:predictedmass} gives
the full law since $\nu$ is a probability.

Conversely suppose the logarithmic time observations
have any limiting probability law supported on unit
tangents. Put $p=2t\ell'$ and $L=\sum v_i$.
On $L\le K$ the speed $p$ is bounded by $C_K$ using
\eqref{e:radialbounds} and the formula for $(\ell')^2$,
so its difference from one tends to zero in mean there.
On $L>K$ use
\[
    \frac{t\mathcal R'}{\mathcal R}
          =\frac{2th}{T-\log\alpha}
                   -2t\,\frac{\dd}{\dd t}\log L .
\]
The left side differs from $p$ by an integrable error
in logarithmic time by \eqref{e:radiallength}.
The first term is bounded. The last term integrated
over $L>K$ contributes at most $2\log^+(L(a)/K)$
by using the primitive $-2\log^+(L/K)$.
Tightness and $K\to\infty$ now give mean speed one,
so Theorem~\ref{t:radiallength} gives the depth law.

If the limiting law is $\nu$, Theorem~\ref{t:phaselaw}
therefore applies. Its inverse gives
$M_p/(S+2\log2)\to r_G\gamma$. Taking total mass gives
$P(S)/S\to r_G$, and using $S=2\log Q_j$ for each
large $j$ gives Gauss frequencies by division.

For \eqref{e:arcsinespeed} use the coordinates
\[
        Y=\frac1{v_2+v_3},\qquad X=Yv_3 .
\]
Then $v_1=Y-X(1-X)/Y$, and the triangle is
$0\le X\le1/2$, $Y^2\ge1-X^2$, with metric
$(\dd X^2+\dd Y^2)/Y^2$ by substitution. Its area is
$\pi/6$. Slicing at $x=1/Y$ gives the first density
since $v_2+v_3=(m-\log\alpha)/\sqrt{\mathcal R}$.
Further, the derivative of $-\log Y$ on a uniform
unit tangent is the cosine of a uniform angle,
independently of the point. On $2t v'$ it equals
\[
             \frac{2t m'}{m-\log\alpha}
                      -\frac{t\mathcal R'}{\mathcal R}.
\]
The last term tends to one in logarithmic density.
Indeed on any compact part of the sheet, eras with
$\epsilon>\delta$ in the preceding proof contribute
at most $O_\delta(\sum\epsilon)=o(\log b)$ in logarithmic
time, and elsewhere on this compact part the error is
$O(\delta)$. Use tightness and then let $\delta$ decrease.
This gives the second density and independence.

For the population $K$ use \eqref{e:product},
\eqref{e:spatialdepth} and the Gauss ergodic theorem
recalled at \eqref{e:rg}. The angle is a smooth
coordinate and the extraction of the digits can
discard a fixed prefix.

\smallskip
\noindent\textit{Prescribing the mass.}
Start with any typical string having Gauss frequencies
and $h_j/j\to1/r_G$. Insert a digit $\lceil e^{c k}\rceil$
after the $k^2$th original digit for every $k$, with
$c\ge0$. All finite word frequencies persist, while
$h_j/j\to1/r_G+c$ by \eqref{e:join}, since there are
only $O(\sqrt j)$ joins. Inserting $\lceil e^{k^2}\rceil$
instead gives $h_j/j\to\infty$. In both cases
\eqref{e:irr} holds, by Fibonacci growth for the
insertions and the original limit for the other steps.
Thus Theorem~\ref{t:prescribed} realizes any finite list
of these masses, each for all particles and light rays
from the corresponding open region.
\end{proof}

\subsection{Reading the two bounds in digits}

Together with Theorem~\ref{t:holder}, either
\eqref{e:size} or the weaker bound
$m(t)\le t^{1/2+o(1)}$ gives
\begin{equation}\label{e:law}
       \log Z_j=(2+o(1))\log Q_j,\qquad
       \mathscr N_z(Y)=\max\{j:Q_j^2\le Y\}+o(\log Y).
\end{equation}
The first claim follows from the two bounds, and the
second from \eqref{e:comparison} since $Q_{j+2}\ge2Q_j$
converts a factor $Y^{o(1)}$ into $o(\log Y)$ digits.
The upper bound on $Z_j$ alone gives the lower bound on
$\mathscr N_z$ in this formula, with a bounded error
under the stronger size condition.

The same denominators determine both power exponents of
the fastest light speed. Let
$\mu(\xi)$ be the supremum of the exponents $\lambda$ with
$|\xi-p/q|<q^{-\lambda}$ for infinitely many rationals $p/q$.
On every regular oscillatory tail,
\begin{equation}\label{e:irrationalspeed}
 \limsup_{t\to\infty}\frac{\log m(t)}{\log t}\ge\frac12,\qquad
 \liminf_{t\to\infty}\frac{\log m(t)}{\log t}\ge\frac1{\mu(\xi)} .
\end{equation}
Equality in the first bound is equivalent to the depth
law in \eqref{e:law} and implies equality in the second.
Indeed the two extreme ratios in \eqref{e:speedenvelope}
occur at $Z_j Q_j^2$ and $Z_j Q_{j+1}^2$ respectively,
up to $o(1)$. Apply Theorem~\ref{t:holder} to
$\log Z_j/(\log Z_j+2\log Q_l)$ for $l=j,j+1$.
For $l=j+1$ this gives the lower limit at least
$(1+\limsup\log Q_{j+1}/\log Q_j)^{-1}$,
with equality under \eqref{e:law}.
To verify the identification, write $P_j/Q_j$ for the
convergents. Their errors $Q_j\xi-P_j$ alternate in sign
and have modulus between $1/(2Q_{j+1})$ and $1/Q_{j+1}$
by the continuant formula. For $0<q<Q_{j+1}$, express
$(p,q)$ in the integer basis of convergents $j,j+1$.
The first coefficient is nonzero and the two coefficients
have opposite signs if both are present. Thus
$|q\xi-p|\ge |Q_j\xi-P_j|$, giving the stated exponent.
At the level of constant factors, \eqref{e:speedenvelope}
also shows that $m(t)\asymp\sqrt t$ holds precisely when
$Z_j\asymp Q_j^2$ and the digits are bounded.

Sampling at era endings gives the lower exponent
\[
       \liminf_{j\to\infty}\frac{\log m(s_j)}{\log s_j}
                 \ge \frac{\mu(\xi)}{3\mu(\xi)-2},
\]
with right side $1/3$ for infinite $\mu$ and equality
under \eqref{e:size}. In fact $q^{(j)}s_j\lesssim m(s_j)$
by \eqref{e:speedenvelope} and $q^{(j)}s_j\lesssim Z_j$.
Also $Q_j\asymp Q_l$, and \eqref{e:endtime} gives
$\log m(s_j)\ge\log Q_{l-1}+\log Q_l-o(\log Q_l)$.
Under \eqref{e:size} both choices of $\log B$ in
\eqref{e:endtime} have this asymptotic value. Taking
the upper limit of $\log Q_l/\log Q_{l-1}$ gives the
assertion, since every digit greater than one is included.
Sampling at all centers gives the lower exponent
$1/\mu(\xi)$ of continuous time under the depth law
in \eqref{e:law} alone. Indeed $s_j\lesssim Z_j Q_j^2$
and \eqref{e:rate-gaps} now imply $Q_{j+1}\le Q_j^C$.
For $\mu(\xi)>2$ take a subsequence attaining the
upper limit of $\log Q_{j+1}/\log Q_j$. At the middle
center $i$ of each such long era, with $R=Z_j$ and
$U=U_{j+1}$, we have
\[
       R\lesssim q t_i\lesssim Z_{j+1}/U^2=R^{1+o(1)},
                    \qquad m_i\lesssim R+q t_i
\]
by \eqref{e:withinera}, $h\gtrsim q U^2$ up to this
center from $s_j$, and \eqref{e:speedline}.
These times give equality. The same exponents hold at the negative
real crossings. Their phase offsets are $O(1+\log t_i)$
while $t_i\omega_i\gtrsim t_i^\xi$ from the incoming
transition interval. Thus their times are $(1+o(1))t_i$,
and monotonicity and the concavity argument of
\eqref{e:nearconcave} apply to $m$.

There is a simple test for attaining the maximum rate.
Write $D_j=\sum_{l\le j}\log d_l$. Changing one digit
at a time from the all-one word, as in the proof of
Lemma~\ref{l:words}, gives
\[
              D_j/3\le \log(Q_j/F_{j+1})\le D_j .
\]
Thus a necessary condition for
$\limsup_{Y\to\infty}\mathscr N_z(Y)/\log Y=r_*$
is $\liminf D_j/j=0$. Indeed at accuracies approaching
the maximum use $j=\#\{l:Z_l\le Y\}$ in
\eqref{e:universal}. Under \eqref{e:law} it is also
sufficient, by taking $Y=Z_j$ on the indicated subsequence.
For a limit equal to $r_*$ the corresponding condition
is $D_j/j\to0$. Necessity follows by taking $Y=Z_j/2$
and using $\mathscr N_z(Y)\le j+O(1)$, and sufficiency
under \eqref{e:law} follows by using consecutive $Z_j$
to bracket $Y$.
\contentspart{Populations at every rate}
\section{Counting words at a given resolution}\label{s:pressure}

For a word $v$ of positive integers let $Q(v)$ be the
denominator of $[0;v]$, with $Q(\varnothing)=1$. Put
\[
             b(v)=2\log Q(v),\qquad r_*=\frac1{2\log\varphi},
             \qquad \varphi=\frac{1+\sqrt5}{2}.
\]
The interval of numbers beginning with $v$ has length
between $\tfrac12 e^{-b(v)}$ and $e^{-b(v)}$. We shall use
\begin{equation}\label{e:join}
   0\le b(vw)-b(v)-b(w)\le 2\log2,\qquad
                        b(v)\ge |v|/r_*-O(1).
\end{equation}
Indeed the continuant of $vw$ is $Q(v)Q(w)$ plus the product
of the continuants with the last digit of $v$ and the first
of $w$ deleted, for nonempty words. The minimum at length $n$
is the Fibonacci number $F_{n+1}$.

For $s>1/2$ use the pressure
\begin{equation}\label{e:pressure}
       P(s)=\lim_{n\to\infty}\frac1n
                      \log\sum_{|v|=n} e^{-s b(v)} .
\end{equation}
The sum is finite since $Q(v)\ge\prod v_i$. Its logarithm
is between $nP(s)$ and $nP(s)+2s\log2$ by
\eqref{e:join} and subadditivity. Define
\begin{equation}\label{e:D}
         D(r)=\inf_{s>1/2}\{s+rP(s)\},\qquad 0\le r\le r_* .
\end{equation}
This is the continued fraction Lyapunov spectrum in the
reciprocal variable \cite{KS,FLWW}. We give the counting
argument because the lower bounds will require a choice of
finite sets of words with uniform lengths and small digits.

The counts of all words give a finer spectrum. For
$\eta\in\mathfrak M$ put $r=r(\eta)$ and set
\begin{equation}\label{e:wordentropy}
 \begin{gathered}
    H_k(\eta)=-\sum_{|v|=k}\eta[v]\log(\eta[v]/r),\qquad
    h(\eta)=\lim_{k\to\infty} H_k(\eta)/k,\\
              D(\eta)=h(\eta)+\tfrac12(1-\chi(\eta)).
 \end{gathered}
\end{equation}
Use the same entropies for all stationary measures with
finite $\chi$ and take them to be zero at zero. The last term
is half the mass lost at the cusp in Theorem~\ref{t:phaselaw}.
The same factor occurs in the entropy bound for escaping
mass in rank one flows
of \href{https://doi.org/10.1007/s11856-015-1252-y}%
{Einsiedler, Kadyrov and Pohl, Theorem~A}.
Here it comes from digits that occupy a negligible fraction
of the word and a positive fraction of its height.

Use either of the following pairs of a space of slopes
and a count,
\[
       \cA=[0,r_*],\quad \mathsf C(v)=|v|,\qquad\text{or}\qquad
       \cA=\mathfrak M,\quad \mathsf C(v)=M_v.
\]
In the second case enumerate the finite words $v_i$
including the empty word and use the norm
\[
            \|z\|=\sum_{i\ge1}\frac{2^{-i}|z[v_i]|}{1+|v_i|}.
\]
This gives the cylinder topology on $\mathfrak M$. In
both cases
\begin{equation}\label{e:cyclic}
        \mathsf C(v)/(b(v)+2\log2)\in\cA,\qquad
        \|\mathsf C(vw)-\mathsf C(v)-\mathsf C(w)\|\le2
\end{equation}
since at most $2|v_i|$ occurrences change at the joins.

We shall also need the pressure when a finite number
of observations is specified. This gives the law selected
by conditioning on those observations and the covariance
of their fluctuations from the same calculation.

\begin{lemma}\label{l:tilt}
Let $A$ be a bounded vector function on $\Sigma$ whose
variations on strings agreeing for $n$ digits on both
sides of the cut are $O(\rho^n)$ for some $\rho<1$.
This includes cylinder indicators and the functions
$\Phi_F$ for compactly supported Lipschitz $F$ by the
proof of \eqref{e:finiteera}. Put $l=2\log U$.
For real $\lambda$ and $s>1/2$ the pressure
\begin{equation}\label{e:analyticpressure}
  P_A(\lambda,s)=
   \lim_{n\to\infty}\frac1n\log\sum_{|v|=n}
              \exp\int(\lambda\cdot A-sl)\,\dd M_v
   =\max_\zeta\left(h(\zeta)+\int(\lambda\cdot A-sl)\,\dd\zeta\right)
\end{equation}
is real analytic. The maximum over stationary
probabilities of finite $\chi$ is attained at a unique
ergodic law $\zeta$ with
\begin{equation}\label{e:gibbsweight}
     \log\zeta[v]=\int(\lambda\cdot A-sl)\,\dd M_v
                                      -|v|P_A(\lambda,s)+O(1).
\end{equation}
In a direction $(a,b)$ put $B=a\cdot A-bl$.
The first derivative is $\bar B=\int B\,\dd\zeta$
and the second is
\begin{equation}\label{e:pressurevariance}
   \sum_{j\in\mathbb Z}
        \int (B-\bar B)(B-\bar B)\circ\mathsf S^j\,\dd\zeta .
\end{equation}
This series converges absolutely. It vanishes exactly
when $\int B\,\dd M_v=|v|\bar B$ for every nonempty word.
\end{lemma}

\begin{proof}
Replace the past of $x\in\Sigma$ by a fixed past
to obtain $x^+$. Then
\[
     b_A(x)=\sum_{i\ge0}
       \big(A(\mathsf S^i x)-A(\mathsf S^i x^+)\big),
                  \qquad A_+=A-b_A+b_A\circ\mathsf S
\]
are bounded with exponentially decreasing variations
by splitting the sum at $n/2$. The latter depends
only on the future. Increase $\rho<1$ as needed and
use the metric $\rho^n$ on futures with common prefix
of length $n$. Write $\phi=\lambda\cdot A_+-sl$ and
on bounded Lipschitz functions use
\[
        L f(x)=\sum_{d\ge1}e^{\phi(dx)}f(dx).
\]
The weights are comparable to $d^{-2s}$ and their
logarithms have uniformly bounded Lipschitz constants.
The latter bound persists for words of any length by
geometric summation. Thus the partition sums in
\eqref{e:analyticpressure} multiply under concatenation
up to fixed factors and are comparable to $L^n1(x)$
by comparison with the periodic extensions.
As for \eqref{e:pressure} the limit $p$ exists and
$e^{-np}L^n1$ is bounded above and below by positive
constants, with bounded Lipschitz norms.

Take a pointwise limit of a subsequence of Ces\`aro
averages of these functions, using a countable dense
set and equicontinuity. The limit $h_0$ satisfies
$L h_0=e^p h_0$ by dominated convergence. Put
\[
                    P f=e^{-p}L(h_0 f)/h_0 .
\]
The weights in $P^n$ sum to one and still have uniformly
Lipschitz logarithms. At two futures their common mass
is at least a fixed $c>0$. Pairing the same words on
this common part and using the variation of the weights
gives
\[
 \begin{aligned}
    \osc(P^n f)&\le(1-c)\osc f+\rho^n\operatorname{Lip}f,\\
    \operatorname{Lip}(P^n f)&\le C\osc f+\rho^n\operatorname{Lip}f .
 \end{aligned}
\]
Thus a fixed iterate contracts
$\osc+\delta\operatorname{Lip}$ for small $\delta>0$.
It follows that $P^n f$ converges exponentially in norm
to a constant $\zeta(f)$, since successive differences
in supremum are bounded by the oscillations.

These constants are expectations for a stationary
probability. Indeed on cylinders the limits are
consistent, with one digit tails bounded by
$C\sum_{d>D}d^{-2s}$ at each position. Use
$P(f\circ\mathsf S)=f$ for stationarity, extend to
two-sided strings and approximate Lipschitz functions
by cylinders. The operator $P$ is conditional expectation
over the preceding digit by $P(f\,g\circ\mathsf S)=g\,P f$.
For integrable functions of two blocks separated by
$k$ unused digits their covariance is bounded by
$C\rho_1^k$ times the product of their mean absolute
values for some $\rho_1<1$. Indeed for a function $f$
of the first $n$ digits the Lipschitz norm of $P^n f$
is at most $C\zeta(|f|)$ by the weight bounds. This
proves ergodicity and, by block approximation over
one third of the separation, absolute convergence
in \eqref{e:pressurevariance}.

The word probabilities satisfy \eqref{e:gibbsweight}
by the weights in $P^n$. Thus $\chi(\zeta)<\infty$.
For any stationary probability $\mu$ of finite $\chi$
the entropies are finite by comparison with the digit
law proportional to $d^{-2}$. The relative entropy of
its $n$-digit law against that of $\zeta$ is
\[
         np-H_n(\mu)-n\int\phi\,\dd\mu+O(1)
\]
by the same uniform variation bound. This proves the
variational formula, with equality for $\zeta$.
For any maximizer these relative entropies are bounded
since $H_n\ge n h$. Grouping into an event and its
complement shows that $\mu(E)\log(1/\zeta(E))$ is
bounded for all finite block events. Approximation
gives absolute continuity, hence uniqueness by ergodicity.

\smallskip
\noindent\textit{Derivatives.}
For a parameter increment in the indicated direction put
$B_+=a\cdot A_+-bl$ and consider
$P_z f=P(e^{z B_+} f)$. This operator is analytic
near zero, also jointly in complex parameter increments,
by summability of the weights with $s$ slightly decreased.
The eigenvalue and eigenfunction near one are analytic
after normalizing the latter to have $\zeta$ mean one.
Indeed the implicit function theorem applies since
$I-P$ on functions of mean zero has inverse $\sum_{j\ge0}P^j$.
For real increments the eigenfunction is positive and
bounded away from zero, so the log eigenvalue equals
the pressure increment by taking powers.

Differentiating at zero gives the first derivative
$\bar B$ and the eigenfunction derivative
$c=\sum_{j\ge1} P^j f$ with $f=B_+-\bar B$.
Here $P f$ is bounded Lipschitz by the digit weights.
The second derivative of the log eigenvalue is therefore
\[
         \int (f^2+2fc)\,\dd\zeta
             =\int G^2\,\dd\zeta,\qquad
          G=f+c-c\circ\mathsf S,\qquad P G=0 .
\]
The last integral is the limiting variance per digit
of the sums of $B$, since they differ after centring
from the sums of these orthogonal differences by a
bounded term. This gives \eqref{e:pressurevariance}.
If it vanishes, $G=0$ everywhere by continuity and full
support, giving the periodic identities. Conversely
these identities bound every centred sum by a constant
by comparison with the periodic repetition of its word.
\end{proof}

\begin{lemma}\label{l:words}
In either space $D$ is concave and upper semicontinuous.
It is affine on $\mathfrak M$.
The scalar spectrum is continuous and strictly concave,
with $D(0)=1/2$, $D(r_*)=0$, and
\begin{equation}\label{e:wordslope}
            D(r)=\max_{\eta\in\mathfrak M:\,r(\eta)=r}D(\eta).
\end{equation}
There is a unique maximizer $\eta_r$ in \eqref{e:wordslope},
continuous in $r$. For $r>0$ it satisfies $\chi(\eta_r)=1$
and $\eta_r/r$ is ergodic.
The two spectra attain their common maximum one only at
\begin{equation}\label{e:rg}
          r_G=\frac{6\log2}{\pi^2}\qquad\text{and}\qquad r_G\gamma .
\end{equation}

If $B\to\infty$ and $W$ consists of words of a common
length with $b(v)=B+o(B)$ and $\mathsf C(v)/B\to a\in\cA$
uniformly on $W$, then
\begin{equation}\label{e:countwords}
           \limsup B^{-1}\log\# W\le D(a).
\end{equation}
Conversely for every sufficiently large integer $l$ and
every $a\in\cA$ there are a nonempty set $W$ of words
of length $l$ in $\{1,\ldots,l\}$ and an integer $B$
such that
\begin{equation}\label{e:catalog}
 \begin{gathered}
     B\le b(v)<B+1\quad(v\in W),\qquad
          c l\le B\le 2l\log(l+1),\\
     \mathsf C(v)/B=a+o(1),\qquad B^{-1}\log\# W=D(a)+o(1).
 \end{gathered}
\end{equation}
The errors tend to zero uniformly in $a,v$ as $l\to\infty$.
\end{lemma}

\begin{proof}
\textit{Entropy.}
The entropies are finite by comparison with the
probabilities proportional to $e^{-s b(v)}$ for $s>1/2$,
using \eqref{e:wordheight}. The limit defining $h$
is an infimum by subadditivity. Thus
\[
   D(\eta)=\inf_{\substack{s>1/2\\ k\ge1}}
       \left\{s+\frac1k\left(H_k(\eta)
                -s\sum_{|v|=k}b(v)\eta[v]\right)\right\}.
\]
Indeed each term bounds $D$ from above, with equality
in the limit $k\to\infty$, then $s\downarrow1/2$.
The parentheses equal $r$ times the log partition sum
less $r$ times the relative entropy of the normalized
word masses against the above probabilities. This is
concave and upper semicontinuous by the log sum inequality,
since relative entropy is the supremum over finite
partitions, obtained already by grouping all but finitely
many words together. Moreover $h$ is affine. For a
mixture of two laws the gain in $H_k$ over the mixture
of the entropies is at most the total mass times $\log2$,
by recording which law was used. Divide by $k$.

Taking the probabilities $\gamma[v]$ gives
$h(\eta)\le\chi(\eta)$ since $-\log\gamma[v]=b(v)+O(1)$.
Equality holds for $\gamma$, with $\chi(\gamma)=1/r_G$
by integration of $-2\log x$ using the alternating
square sum.

\smallskip
\noindent\textit{Pressure.}
Write $d(r)$ for the right side of \eqref{e:wordslope}.
All masses occur since the sequence of ones has mean
height $1/r_*$. By compactness and \eqref{e:wordentropy},
$d$ is upper semicontinuous and concave, hence continuous
on its closed interval. In particular $d(0)=1/2$ ensures
the maximum in \eqref{e:rate-dual} below is attained.
If independent words of length $n$ with a finitely
supported law $\pi$ are concatenated and the origin
chosen uniformly in a block, the stationary probability
$\zeta$ satisfies
\[
 h(\zeta)\ge H(\pi)/n,\qquad
 \chi(\zeta)\le\bigg(\sum b(v)\pi(v)+2\log2\bigg)/n .
\]
Indeed condition on the origin and count whole blocks
in a long interval for the entropy, and use \eqref{e:join}
and \eqref{e:wordheight} for the height. For the
pressure use $P(s)=P_A(0,s)$ since
$\chi(M_v)=b(v)+O(1)$. Thus by Lemma~\ref{l:tilt},
\begin{equation}\label{e:rate-dual}
    P(s)=\sup_\zeta \{h(\zeta)-s\chi(\zeta)\}
             =\max_{0<r\le r_*}\frac{d(r)-s}{r}.
\end{equation}
The supremum is over stationary probabilities with
finite $\chi$. For the second equality take $\eta=r\zeta$.
Since $s>1/2$, $(D(r\zeta)-s)/r$ increases in $r$
up to $1/\chi(\zeta)$.

At the other endpoint $d(r_*)=0$. Indeed changing one digit
from $1$ to $k$ multiplies the continuant by
\[
        1+\frac{k-1}{1+x+y}\ \ge\ \frac{k+2}3\ \ge\ k^{1/3},
\]
where $x,y\in[0,1]$ are the continued fractions on either
side, read away from the digit with integer part zero.
Thus $\chi(\eta)\ge r/r_*+\frac23\int\log d_1\,\dd\eta$,
forcing all ones for mass $r_*$. Also
$P(s)\le -s/r_*+\log\sum_{k\ge1}k^{-2s/3}$ for $s>3/2$,
so $D(r_*)=0$. At an interior $r$ take a line $s_0+p r'$
supporting $d$ from above at $r'=r$. Then $s_0\ge1/2$,
so \eqref{e:rate-dual} gives $P(s)\le p$ for $s>s_0$.
Thus $D(r)\le d(r)$, proving equality since the reverse
follows directly from \eqref{e:rate-dual}. In fact
$s_0>1/2$ since $P(s)\ge \log\sum k^{-2s}-2s\log2$.
Hence $P(s_0)=p$ by \eqref{e:rate-dual}.

\smallskip
\noindent\textit{The law at a given rate.}
At $\lambda=0$ the probabilities of Lemma~\ref{l:tilt}
are the Gibbs probabilities of the continued fraction
map \cite{KS,FLWW}. For $s>1/2$ the unique maximizer
$\gamma_s$ in the first variational formula of
\eqref{e:rate-dual} is ergodic and satisfies
\begin{equation}\label{e:predictiongibbs}
          -\log\gamma_s[v]=s b(v)+|v|P(s)+O_s(1).
\end{equation}
In particular $\gamma_1=\gamma$ since $P(1)=0$ by
the interval lengths.

Thus at any interior $r$ the argument for
\eqref{e:rate-dual} forces $\chi(\eta_r)=1$ and
$\eta_r=r\gamma_{s_0}$. At the endpoints we have
zero and the measure of mass $r_*$ on the sequence
of ones. Continuity follows by compactness, upper
semicontinuity and uniqueness in \eqref{e:wordslope}.
Equality on a nontrivial chord of $D(r)$ would make
the corresponding mixture of maximizers a maximizer
at an interior rate. This contradicts ergodicity when
both rates are positive, and $\chi=1$ otherwise.
Finally $D(\eta)\le(1+\chi(\eta))/2\le1$ and equality
requires $\chi=h=1$, giving \eqref{e:rg}.

\smallskip
\noindent\textit{Counting.}
For the upper bound use the stationary construction
with $\pi$ uniform on $W$ and put
$\eta=n\zeta/(\max_W b+2\log2)\in\mathfrak M$.
Its entropy is at least $\log\#W/(B+o(B))$. Its mass,
or $\eta$ itself in the second case, tends to $a$.
Indeed each cylinder of length $k$ loses at most $k$
positions per block in comparing with cyclic counts.
Upper semicontinuity proves \eqref{e:countwords}.

For the converse fix $\eta\in\mathfrak M$ with $r>0$.
Reserve
\[
                t=\left\lfloor\frac{l(1-\chi(\eta))}
                                      {2r\log l}\right\rfloor
\]
places at the end of the word. In the first $l-t$ places
use blocks of length $k$ with multiplicities approximating
the $k$-digit distribution of $\eta/r$. Use every
permutation and fill fewer than $k$ remaining places
with ones. As $l\to\infty$ this gives at least
$\exp(l h(\eta)/r-o(l))$ different beginnings of height
$l\chi(\eta)/r+o(l)$, with cylinder frequencies tending
to those of $\eta/r$. Indeed first truncate the block
distribution to a finite set, approximating both its
entropy and its mean height. Round the multiplicities
for this fixed law. Stirling's formula gives the block
entropy per block. The height error from joining is
$O(1)$ per block by \eqref{e:join}, and a test word of
length $j$ loses at most $j$ positions per block.
Use stationarity and \eqref{e:wordheight}, letting $k$
and the truncations grow sufficiently slowly that the
digits are at most $l$ and all these errors per digit
tend to zero.

Choose the remaining $t$ digits freely in $[l/2,l]$.
This adds $2t\log l+O(t)$ to the height and
$t\log l+O(t)$ to the logarithm of the count.
Thus $b(v)=l/r+o(l)$ and the lower bound in
\eqref{e:catalog} follows upon keeping a most numerous
unit band. Indeed $Q(v)\le\prod(v_i+1)$ gives only
$O(l\log l)$ bands. For $\eta=0$ take all $l$ digits
in $[l/2,l]$. The matching upper bound follows from
\eqref{e:countwords}. For a scalar target take a maximizer
in \eqref{e:wordslope}. Finite nets in the graph of $D$
inside $\cA\times[0,1]$, with mesh decreasing sufficiently
slowly, give the uniform version.
\end{proof}
\section{Continuations of an observed record}\label{s:continuations}

The set of observers in the vacuum construction is obtained
by successive exclusions. A set of very small volume could
contain every observer with a given atypical rate. We shall
test the exclusions against many different distributions of
the initial angle. Each distribution begins with ordinary
volume, so that a continuation can be started in any part
of the observation region. It will also have some freedom
at arbitrarily late digits, even for the fastest prediction.

\subsection{Two restrictions at a curvature transition}

Use the angle
\[
 U=u_1=[1;d_2,d_3,\ldots]\in(1,2),\qquad d_1=1,\qquad
 u_j=[d_j;d_{j+1},\ldots].
\]
An interval $I_n$ of order $n$ fixes the digits through $n$.
Write $q_0=0,\ q_1=1,\ q_n=d_n q_{n-1}+q_{n-2}$ for $n\ge2$.
The two clocks on this interval will be
\begin{equation}\label{e:clock}
   a_n=-\log |I_n|=\log(q_n(q_n+q_{n-1})),\qquad
   N(L)=\max\{n:a_n\le L\},\quad L\ge0.
\end{equation}
In particular $a_n=b(d_2\ldots d_n)+O(1)$.
The other coordinate of the reflected line in
\cite[(4.2)]{Spatial} satisfies
\[
      \xi_1=2/U,\qquad \xi_{j+1}=1/(d_j+\xi_j).
\]
The restrictions in \cite[(4.4)]{Spatial} may be taken as
\begin{equation}\label{e:ar}
 \begin{gathered}
  d_j\le C_0 j^2,\qquad
  |u_j\xi_j-1|,\ |(2u_j-1)\xi_j+u_j-2|
                         \ \ge\ c_0(1+j)^{-100}.
 \end{gathered}
\end{equation}
Here $C_0$ can be large and $0<c_0\le1$ small. The last
two bounds separate collisions. For example if all digits
are one, $\xi_j\to1/\varphi$ exponentially and the first
separation fails. The extremal rate will require a different
continuation.

For $j\ge2$ put $x_j=1/u_j$ and
$z_j=q_{j-2}/q_{j-1}$. We have
$|\xi_j-z_j|\le q_{j-1}^{-2}$ by the determinant of the
inverse branches. Dividing the two expressions by $u_j$
gives, up to errors at most $2q_{j-1}^{-2}$,
\begin{equation}\label{e:forbidden}
            z_j-x_j,\qquad (2-x_j)z_j+1-2x_j .
\end{equation}
Thus, given the preceding digits, two closed intervals
of lengths $O(j^{-100})$ in $x_j$ contain all failures
of separation. Use the sublevel intervals of absolute
value at most $(1+j)^{-100}+2q_{j-1}^{-2}$. The constants
are uniform by Fibonacci growth. Under Lebesgue measure
conditional on the preceding digits, $x_j$ has density
at most four by the inverse branch formula.

\subsection{The distributions of the angle}

Keep the first $M$ digits of a uniform point of $(1,2)$,
with $M$ sufficiently large. At $m=M+1$ choose a single
digit by the rule below. It is followed by a word of length
\[
                         l(m)=\lfloor\sqrt{\log m}\rfloor
\]
chosen uniformly from a specified nonempty subset of
$\{1,\ldots,l(m)\}^{l(m)}$. At $m+1+l(m)$ choose a single
digit again and continue in this way. We call the single
digits separators. We allow stopping immediately after any
separator and filling the remaining interval by conditional
Lebesgue measure. The word sets are deterministic, with at
most $10(1+\log n)^3$ changes up to any position $n$.
This includes changes in the length. All draws use fresh
randomness.

At a separator $m$ the choices are
$1,\ldots,\lceil(\log m)^2\rceil$ with the following
exceptions. Consider $j$ from just after the preceding
separator through $m$, starting at $j=2$ for the first
separator. The digits from $j$ to $m-1$ confine $x_j$
to an interval of length $w$, with $w=1$ for $j=m$.
If $w\ge j^{-10}$, omit any choice whose closed subinterval
intersects either forbidden interval at $j$. Choose uniformly
from what remains.

Indeed $w\ge j^{-10}$ implies $m-j=O(\log j)$, so that
$j$ is large and comparable to $m$. Each choice has length
at least $c w/(\log m)^4$ in $x_j$ by bounded distortion.
Each forbidden interval therefore removes at most two
choices. We have removed $O(\log m)$ and at least half
remain. After the first separator the test $w\ge j^{-10}$
always applies. In fact the intervening word contributes
at most $O(\sqrt{\log m}\log\log m)$ to $-\log w$.

For small changes of rate we also use a second choice
after the same ordinary start of $M$ digits. List the
finite rational linear combinations of digit cylinder
indicators bounded in modulus by one, with $l(f)$ the
number of digits used, at least one. In $K_0\le\log M$
disjoint finite intervals $J_i$ of indices after $M$,
choose $f_i$ from the first $M$ functions. Multiply
conditional Lebesgue measure by
\begin{equation}\label{e:smalltilt}
     \exp\left(\sum_{i=1}^{K_0}\theta_i
                        \sum_{j\in J_i} f_i(d_j,d_{j+1},\ldots)\right),
       \qquad |\theta_i|K_0 l(f_i)\le 1/100 ,
\end{equation}
and normalize. Include these laws and ordinary Lebesgue
measure among the stopped laws. Denote the entire family
of distributions by $\sigma$.

\begin{lemma}\label{l:uniform}
These laws have the following properties with common constants.
\begin{enumerate}
\item The probability of a failure of \eqref{e:ar} at some
$j\ge J$ tends to zero uniformly as $J\to\infty$.
\item For every interval $I$ of length at most one,
\begin{equation}\label{e:modulus}
          \sigma(I)\le C\exp(-c\sqrt{\log(1/|I|)}).
\end{equation}
Given any initial interval $I_n$ of positive probability,
the conditional probability of a specified continuation of
$k$ digits is at most
\begin{equation}\label{e:branchprob}
             C\exp\left(-\frac{ck}{\sqrt{\log(2+n+k)}}\right).
\end{equation}
\item For each $n$ one can take at most $\exp(n^{o(1)})$
representative laws so that through $n$ digits every law
is bounded by a fixed constant times one representative.
\end{enumerate}
\end{lemma}

\begin{proof}
Consider first \eqref{e:smalltilt}. Conditional on any
prefix, the law of the next $k$ digits is dominated by
$C e^{k/50}$ times the corresponding Lebesgue law. Indeed
in the exponent the terms crossing either cut have total
modulus at most $1/50$. Terms inside cost at most $k/100$,
and the integral of the exponential of the remaining
future terms varies by at most a fixed factor by bounded
distortion. This also covers a block containing the end
of the ordinary start, by conditioning there. Thus
\eqref{e:branchprob} holds. In the next continued fraction
coordinate any interval of length $w$ meets intervals
of order $k=\lceil2\log(1/w)\rceil+1$ of total length
$O(w)$ by Fibonacci growth. Its conditional probability is
$O(w^{9/10})$, giving both the modulus bound and summable
losses for \eqref{e:ar} by \eqref{e:forbidden}.
Through $n>M$ digits delete the terms starting beyond $n$
and round the $\theta_i$ towards zero to multiples of $1/n$.
Again the omitted future changes prefix probabilities by
at most a bounded factor, as does the rounding. These
choices give at most $\exp(O(\log^2(2+n)))$ representatives.

Now consider the continuations with separators.
The digit bound costs $O(\sum_{j\ge J}j^{-2})$ in the
Lebesgue portions, and holds automatically far out in the
chosen portion. For a separation missed at the first
separator with $w<j^{-10}$, the original uniform point
must have $x_j$ within $j^{-10}$ of a forbidden interval
computed from its own past. This costs $O(j^{-10})$.
The remaining separations have either been imposed or are
tested under conditional Lebesgue measure. This proves
the first statement.

A string of $k$ prescribed digits in a Lebesgue part
has conditional probability at most $C\varphi^{-2k}$.
In the chosen part each separator costs at least a factor
two in probability. Counting them proves
\eqref{e:branchprob}, also for a string starting in a
partially drawn word or crossing either junction.

For \eqref{e:modulus} put $L=\log(1/|I|)$ large and
$n=\lfloor L^{3/4}\rfloor$. If $M\ge n/2$, intervals
of order $\lfloor n/2\rfloor$ meeting $I$ have total
length at most $|I|+C\varphi^{-n}$. Otherwise the original
intervals of order $M$ meeting $I$ of length at most
$e^{-L/2}$ have total length at most $|I|+2e^{-L/2}$.
In the longer ones all descendants up to order $n$ or
the stopping separator, whichever comes first, have
length at least
\[
                   e^{-L/2-Cn\log\log n}> e^{-2L/3}.
\]
At most two at this last order meet $I$. If stopped, use
conditional Lebesgue measure there. Otherwise use
\eqref{e:branchprob} for the last $n-M$ digits.

Finally the starting and stopping positions through $n$
have $O((1+n)^2)$ possibilities. The logarithm of the
number of choices of a word set at a position is at most
$l(m)^{l(m)}=n^{o(1)}$. Listing the change positions and
the successive sets gives the claim, since the separator
rule is fixed by the past.
\end{proof}
\section{A vacuum development supporting the continuations}
\label{s:rate-selection}

We work in the family of \cite[Theorems A and B]{Spatial}.
We describe how to choose its background. The point is to
make the estimates of \cite[Proposition 4.3]{Spatial} hold
also for the singular distributions just constructed.
Their total losses need not be small. We need the losses
in the tail of the construction to tend to zero uniformly.

Use original terminal labels $(y,z,x)$ in an observation
box with $x$ bounded away from zero on the positive side.
By \cite[(3.25)--(3.26)]{Spatial},
\[
 U=u_*+x+x^3y+x^4z+x^5(b_c+Q_2),\qquad U_x>3/4 .
\]
The function $b_c$ is part of the background, and $Q_2$
is the last of the four free functions. The three others
prescribe the remaining canonical data. Take the box and
ball of inputs as there. Use also a slightly larger box with
the same strict bounds. Let
\begin{equation}\label{e:product}
               \mu_\sigma=\dd y\,\dd z\,\dd\sigma(U)
\end{equation}
in the coordinates $(y,z,U)$, restricted to the box.
In particular $\mu_{\rm Leb}$ is equivalent to coordinate
volume with bounded density and bounded inverse density.

\begin{proposition}\label{p:rate-selection}
For every prescribed positive volume loss one can take the
four-function family in \cite[Theorem B]{Spatial} so that
for every member the following holds.
There is a compact set $G$ of normal observers with less
than the prescribed loss on the initial torus. In terminal
labels it is defined by a fixed compact observation region
and countably many finite conditions. The region has
boundary of zero volume. Its map to initial positions is
a smooth diffeomorphism on a neighborhood. The conditions
have these properties.
\begin{enumerate}
\item The measure under \eqref{e:product} of the union
of the failures beyond the first $j$ tends to zero as
$j\to\infty$, uniformly in $\sigma$.
\item We can impose slightly stricter closed conditions
with the same assertions and volume allowance. For almost
every point of this smaller set in ordinary volume, each
individual stricter condition holds on a neighborhood.
\end{enumerate}
The regular oscillations, the absence of conformal
symmetries and the distinction of the four inputs in
\cite[Theorems A and B]{Spatial} hold with these choices.
\end{proposition}

\subsection{Tests on the initial jets}

We recall the features of \cite[Section 4.3]{Spatial}
used in the proof. For dyadic $n$ consider the words of
at most $n$ steps there, including all possible orders of
the indicated reflections. The vector $\zeta$ contains
the position, jets of the four profiles through order
$2n+10$ including $U$, transverse jets of the two momentum
primitives and the inverse derivative of a change of spatial
coordinates $\Phi$. Its dimension is $O(n^3)$.
After clearing denominators there is a list of nonzero
polynomials $p$ in these variables. With all their nonzero
partial derivatives adjoined, the number is at most
$\exp(Cn^5)$ and the degrees at most $\exp(Cn^2)$.
The conditions are
\begin{equation}\label{e:jet}
  p\ne0,\qquad |\partial_i p|\le e^{A_n}|p|,
              \qquad A_n=n^{40},
\end{equation}
and $|p|\ge e^{-A_n}$ for the incidence numerators.
The latter are nonzero integer polynomials of degree at
most two in $U$. The list includes their derivatives too.
Fixed multiples of $A_n$ are allowed. These tests bound the
fields of each prescribed reflection and all the derivatives
needed to assemble the spacetime by
\cite[Proposition 4.3]{Spatial}.

For clarity, the randomization used there adds small
polynomials in $x,y-y_i,z-z_i$ on transverse squares
of spacing $h=e^{-n^3}$, with independent coefficients of
size $\delta e^{-n^9}$ and smooth cutoffs. The powers extend
through the jet order, using two variables for the traces
and linear polynomials for the coordinate change. The sums
over scales have bounds
$\exp(Cn^3)$ on $\zeta$ and its first spatial derivatives.
For fixed input and $m$ points of pairwise transverse
separation greater than $10h$, sampled by ordinary label
volume, the joint law of the jet vectors including the
positions has density at most
\begin{equation}\label{e:jetdensity}
                            \exp(Cn^{12}m)
\end{equation}
without renormalization, by \cite[(4.11)]{Spatial}.
At each position the polynomials on a plateau of the cutoff
give independent jets by translation of the monomial basis.
The two integration segments stay in their own transverse
squares and the trace contribution is triangular.
The chosen plateaux for the different points have disjoint
supports. This is the reason for imposing separation only
in the transverse variables.

\begin{lemma}\label{l:singular}
One choice of the background works for all the inputs and
all the laws $\sigma$. At each sufficiently large dyadic
$n$ the failed mass for \eqref{e:jet} with $2A_n$ in place
of $A_n$ is at most $e^{-n^3}$ under \eqref{e:product},
including the incidence tests with the same change.
\end{lemma}

\begin{proof}
For the same transverse separation, sampling the $m$
points by \eqref{e:product} still gives \eqref{e:jetdensity}
relative to
\begin{equation}\label{e:jetbase}
            \prod_{\nu=1}^m
               \dd\sigma(U_\nu)\,\dd\zeta_{\nu,\ne U}.
\end{equation}
Here the second differential is Lebesgue measure in all
the other components, including $x_\nu$.
In fact first smooth the angle law with a density
$\rho(U)$. The change of sampling multiplies ordinary
label volume by $\rho(U)U_x$ at each point. The first
factor is a function of the jet vector and the second is
bounded. Remove the smoothing by testing the inequality
on nonnegative continuous functions compactly supported
inside the larger box and in the separated region.
For fixed background the inverse in $x$ is continuous,
and the integrals converge also in expectation by bounded
convergence. This proves the domination on the interior,
which suffices on the smaller box.

For one jet vector, any nonzero polynomial has zero set
of measure zero for this product, by successive slicing
and absence of atoms. On a nontrivial line in coordinate
$i$ the logarithmic derivative of a polynomial of degree
$d$ is a sum of at most $d$ simple fractions. A failure
of \eqref{e:jet} puts this coordinate within $d e^{-A_n}$
of the real part of a root. For the additional incidence
test the corresponding distance is at most $e^{-A_n/2}$
since the leading coefficient has absolute value at least
one. Even in the $U$ coordinate these intervals have
measure at most $\exp(-c n^{20})$ by \eqref{e:modulus}.
The logarithms of the box volume, the number of tests
and the degrees are $O(n^6)$. Thus \eqref{e:jetdensity}
and \eqref{e:jetbase} bound the expected mass of separated
tuples all of whose members fail by
$\exp(-c' n^{20}m)$.

Put $m=\lceil A_n^4\rceil$. If the failed mass exceeds
$e^{-n^3}$ then such tuples have mass at least
$(e^{-n^3}/2)^m$. At each successive draw the excluded
transverse area costs at most $Cmh^2$, even for the
singular laws. The probability of this excess is therefore
at most $\exp(-c''n^{20}m)$.

Use these estimates on an input net of cardinality
$\exp(C A_n^4)$ as in \cite[Section 4.3]{Spatial}.
Its mesh $e^{-10A_n}$ on an intermediate complex polydisc
changes the jets by at most $e^{-8A_n}$ at fixed position.
For the angle laws use the representatives through
$\lceil n^{44}\rceil$ digits. Their number is
$\exp(n^{o(1)})$ by Lemma~\ref{l:uniform}. The sum of
the failure probabilities over both nets and all dyadic
$n$ from a sufficiently late start is less than one.
We can impose the ordinary volume estimates of
\cite[Section 4.3]{Spatial} at the same time.

To pass from the nets, change the prefix law of the
representative to that of the given draw, keeping its
conditional tails. This costs only a bounded factor in
mass by Lemma~\ref{l:uniform}, absorbed by first testing
the net at $e^{-3n^3/2}$, still much greater than $mh^2$.
Couple by the common prefix with the same $y,z$. The angles differ by
at most $C\varphi^{-2\lceil n^{44}\rceil}$.
The inverse in $x$ moves by at most $e^{-7A_n}$ including
the input change. Use a slightly enlarged observation box
for the net, still interior to the box for the density
argument. The jets now differ by less than $e^{-6A_n}$.
At a successful vector \eqref{e:jet} gives
$|\partial^\alpha p|\le e^{|\alpha|A_n}|p|$ for every
listed polynomial. Taylor expansion gives relative change
$o(1)$ throughout this displacement, also for the listed
derivatives. Hence every net success transfers with
$2A_n$ as asserted.
\end{proof}

\subsection{The remaining exclusions}

\ifdefined\manuscriptcontents
\begin{proof}[Proof of Proposition~\ref{p:rate-selection}]
Lemma~\ref{l:uniform} bounds the tails in \eqref{e:ar}. The grid exclusions of
\cite[(6.1)]{Spatial} satisfy the same bound by transverse integration.
\else
\begin{proof}[Proof of Proposition~\ref{p:rate-selection}]
The angle tests \eqref{e:ar} have the required tail bound
by Lemma~\ref{l:uniform}. The grid exclusions of
\cite[(6.1)]{Spatial} have it by transverse integration.
\fi
Indeed at fixed $U$,
\[
                  x_y=-U_y/U_x,\qquad U_y=x^3+O(x^5),
                  \qquad U_z=x^4+O(x^5).
\]
Each of the three coordinates of $\Phi(y,z,x)$ has a
derivative in $y$ or $z$ bounded away from zero on the
observation box. Take $\Phi$ sufficiently close to the
identity in $C^1$ after fixing its positive lower bound
for $x$. The sections at fixed $U$ along either transverse
variable are intervals by monotonicity. At mesh $h_i$
the loss within $\beta_i h_i$ of the faces is therefore
$O(\beta_i)$, where $\sum_i\beta_i<\infty$.

Apply the assembly in \cite[Sections 6 and 8.1]{Spatial}
using all labels satisfying the closed conditions with
fixed room in the relaxed ones. We recall the order of
selection. For ordinary volume first make the losses small
on the box, take a root cube with small lost fraction
and choose the insertion chart by averaging its center.
A compact part of the strict successes persists for each
finite list on a smaller input ball with slightly relaxed
thresholds. Take the list so long that the remaining
ordinary losses are small even multiplied by the fixed
Jacobian bound of the chart. This works also for the
second population used there to distinguish the inputs.
The assembly requires only the resulting neighborhood
bounds at each finite step. Lemma~\ref{l:singular} supplies
these with the same polynomial dependence on $n$ as before.
The geodesic construction in \cite[Section 6.3]{Spatial}
gives the smooth position map on a neighborhood. Use the
part in the closed central insertion box with the prescribed
interior margins, trimming its faces slightly if needed.
This gives $G$. Restricting the tail estimates to this
region preserves their uniformity even if its label volume
is very small.

For the closed conditions one may impose the digit bounds
at all orders. The resulting angle set is compact in
$(1,2)$ by the continued fraction expansion with finitely
many choices at each index. Every finite digit test holds
on a neighborhood of each successful angle. For the jets,
the closed derivative inequalities alone force $p\ne0$,
since at a zero they would force a nonzero constant
derivative to vanish. Keep room for slightly stricter
thresholds throughout the selection. For each input we may
choose these intermediate thresholds separately so that
the equality sets for the continuous scalar tests have
zero ordinary volume. Indeed each such function has only
countably many levels of positive volume. This also works
for the jet ratios on $p\ne0$ and for the two separations
on each digit interval. The grid faces have zero volume.
We obtain both assertions of the proposition.
\end{proof}
\section{One change of the data at each accuracy}
\label{s:simultaneous}

Write $\mathscr N_x(Y)$ for the number of initial digits
guaranteed at the normal from $x$ for perturbations of
size less than $e^{-Y}$. Throughout this section the
Sobolev order $q$ is sufficiently large and fixed. We can
work with positions either on the initial torus or in the
terminal labels of Proposition~\ref{p:rate-selection}.

For all $x\in G$,
\begin{equation}\label{e:ideal}
                   \mathscr N_x(Y)=N_x(\log Y)+O_q(1).
\end{equation}
Here $N_x$ is \eqref{e:clock} for the angle at $x$.
This is the comparison in \articlelink{\cite[Section 32]{Terminal}}{Section~\ref{s:radii}}.
We recall the scales. The harmonic time $t$ of
\cite{Spatial} has speed bounded by $e^{-\sqrt t/P}$
on tubes of radius $e^{-P}$, where $P$ is polynomial in
$1+\log t$. The normal positions have the required
margins in the tubes. The comparison with the regular
oscillatory tails and the persistence of triviality of the
conformal group are proved in \articlelink{\cite[Sections 32.1--32.2]{Terminal}}{Sections~\ref{s:ending-retained}--\ref{s:ending-persistent}}.
At the end of era $j$ the depth is comparable to
\begin{equation}\label{e:spatialdepth}
                R_1(q_j+q_{j-1}/u_{j+1})^2
                              \asymp \exp a_j
\end{equation}
by \cite[(4.1)--(4.2)]{Spatial}, with the fixed scale
$R_1$ absorbed in the constants. The logarithm of the
inverse curvature length has maximum of this order through
that ending. Thus \articlelink{\cite[(32.5)]{Terminal}}{\eqref{e:inversecount}} gives the ideal
count up to bounded error. Use the stability estimate
there and the upper construction with one point.
The convention at strength four is allowed at every mark
by the digit bounds and the accuracy of the transition
profiles.

We need the upper construction on a large set chosen once,
including the observers with atypical rates. Small losses
in ordinary volume would suffice to do this for typical
observers only. First we quantify how much a successful
observer can move in a fixed perturbed spacetime.

\begin{lemma}\label{l:margin}
Give $G$ any probability measure. For all sufficiently
large $Y$ there are smooth vacuum data of distance less
than $e^{-Y}$ and a set of marks of mass at least
$1-e^{-3Y}$ such that the following holds. Every $x\in G$
within distance $e^{-Y^3}$ of this set enters a Kasner end
under these data, with at most $N_x(\log Y)+C_q$ ends of
eras in total. The constants and the threshold for $Y$
are independent of the measure.
\end{lemma}

\begin{proof}
Use \articlelink{\cite[Theorem 28.1]{Terminal}}{Theorem~\ref{t:fields}} for the field of normals.
We give the details of the margins because openness at
each fixed $Y$ alone does not give this assertion.
In the proof there replace $Y$ by a sufficiently large
fixed multiple to obtain the stated mass and size.
Write $R$ for the first depth in \articlelink{(27.1) there}{\eqref{e:firstR}} with the
resulting lower cutoff. It satisfies
\[
                     cY\le R\le C Y(1+\log Y)^4 .
\]
Indeed take the next center of an era ending beyond the
cutoff. By \eqref{e:spatialdepth}, Fibonacci growth and
\eqref{e:ar} its depth is at most the stated upper bound
with a fixed factor. At twice its depth the speed test
holds by \articlelink{(6.2) there}{\eqref{e:ending-after}}. This applies to all the representative
depths $R_i$ in the proof of that theorem.

We follow a successful mark in the construction of
\articlelink{\cite[Sections 15, 27 and 28]{Terminal}}{Sections~\ref{s:packing}, \ref{s:finite} and \ref{s:fields}}. The following
three comparisons all have costs at most $e^{C R_i}$
in the cube selected for the mark.
\begin{enumerate}
\item The terminal label has margin at least
$10g_i$ in the translated cube, where
$g_i=e^{-\chi R_i}$. A nearby label with displacement
$o(g_i)$ stays in this same maximal cube and the cutoff
in the Hamiltonian \articlelink{(28.2)}{\eqref{e:spread}} stays one along the auxiliary
flow. The predicted phase at the entrance of depth
$S_i\in[4R_i,C R_i]$ is obtained from the regular slab
map, the small map on the base and the reference flow.
The first two have bounded first derivatives. The third
costs at most $e^{C R_i}$ by \articlelink{(28.1)}{\eqref{e:flowcost}}, since the depth on
the entrance region is $O(R_i)$. These estimates extend
along the comparison while inside the enlarged cube,
so by continuation a displacement $e^{-Y^3}$ changes
the entrance phase by at most $e^{-Y^3+C R_i}$.
One can use the extended reference flow for this estimate.
Its entrance point stays interior by the $g_i$ margin
and the travel bounds after the spreading section.
\item At the entrance, the grid cubes or the successive
balls in \articlelink{Section 15}{Section~\ref{s:packing}} have radii at least $e^{-C R_i}$
and strips of relative width $e^{-\delta R'}$, with
$R'=O(R_i)$. This holds in both alternatives of \articlelink{Lemma 27.2}{Lemma~\ref{l:dense}}.
Successful positions have room inside the plateaux of
the cutoffs by a fixed fraction of these widths. The
exact compensation \articlelink{(28.4)}{\eqref{e:exactmark}} applies throughout this
interior. In fact after the entrance no support belonging
to another cube can be reached in the reference comparison,
by \articlelink{(18.3)}{\eqref{e:enlarge}}. Hence the phase at the entrance is the predicted
one also for the neighboring mark. The graph used to
restore zero covector acts on the whole field of normals.
\item In the rescaled coordinates of that entrance,
integrating the first variations of \articlelink{(15.1)}{\eqref{e:geod}} up to the second
matching slice $t_b$ costs at most $e^{C R_i}$.
The spatial derivatives in those coordinates are small
and the integral of $\sup h$ is $O(R_i)$. Conversion of
the initial covector to three-velocity costs at most this
order by the lapse and determinant bounds. The entrance
rescaling and the charts at $t_b$ also cost at most
$e^{C R_i}$. The second matching in \articlelink{(15.2)}{\eqref{e:pack}} leaves a
neighborhood of width $w\ge e^{-C R_i}$ in the last
chart about each retained arrival, with the displacement
due to the second change and all subsequent light travel
$o(w)$. These widths concern $t_b$ even when there is a
much longer flight after $t_b$.
\end{enumerate}
Thus the nearby mark reaches the same region of a Kasner
end. Indeed $Y^3/R_i\to\infty$ uniformly and the finite
costs and positive margins in those constructions are uniform.
Equivalently one may add the indicated fixed order costs and
reciprocal exponents to the bounds in the subsequence proof
of \articlelink{Lemma 27.2}{Lemma~\ref{l:dense}}. In the comparisons one uses the interior
of each retained strip, allowing half the original spare
width. The bound on the number of subsequent strong
crossings applies throughout these regions, including
the comparison in the representative tube before the
entrance. For the initial matched part apply the lower
comparison in \articlelink{\cite[Proposition 17.1]{Terminal}}{Proposition~\ref{p:horizon}} at the
neighboring mark itself, with the count up to the matched
depth given by \articlelink{(32.5) there}{\eqref{e:inversecount}}. This proves the lemma.
\end{proof}

\begin{proposition}\label{p:all}
One can add countably many closed conditions to the stricter
ones in Proposition~\ref{p:rate-selection}, preserving its tail
and neighborhood assertions and losing arbitrarily little
further volume. Denote the resulting compact set by $G^+$.
For each sufficiently large integer $q$ and every
sufficiently large $Y$ one smooth vacuum perturbation of
size less than $e^{-Y}$ in order $q$ sends \emph{every}
normal of $G^+$ into a Kasner end with at most
$N_x(\log Y)+C_q$ ends of eras.
\end{proposition}

\begin{proof}
Fix $q$ and first take integer $Y$. Use the original $G$
in Lemma~\ref{l:margin}. Put $\eta=e^{-Y^3}$. Partition
a fixed slightly larger observation box into cells of
diameter at most $\eta/100$ in $(y,z,U)$. For any cell
within $\eta/100$ of $G$ choose one point of $G$ within
$\eta/25$ of the cell, using these coordinates also for
the distance in the lemma. A fixed change of coordinates
only costs a fixed factor in its proof.

Use the representatives through $\lceil Y^4\rceil$ digits.
Send their product measures on
these cells to the chosen points, adding over all
representatives. The total mass is at most $\exp(Y^{o(1)})$
by Lemma~\ref{l:uniform}. Apply Lemma~\ref{l:margin} to
the normalized sum, which has positive mass before
normalization since ordinary volume on the box occurs
among the laws. Let $F_Y$ be the closed subset of $G$
outside the open $\eta$-balls about the successful points
of this finite list.

For every $\sigma$,
\begin{equation}\label{e:simloss}
        \mu_\sigma\{x:\dist(x,F_Y)<\eta/500\}
                                                    \le e^{-2Y}.
\end{equation}
Indeed use the common prefix coupling of
Lemma~\ref{l:singular} with the same transverse coordinates.
The difference of angles is at
most $C\varphi^{-2\lceil Y^4\rceil}=o(\eta)$. If a point
in the observation box lies in the indicated set, its
coupled draw lands in a cell within $\eta/100$ of $G$.
A successful representative point there would be within
$\eta$ of a point of $F_Y$, a contradiction.
The total unnormalized mass of all these cells, even
after the bounded change of prefix law, is at most
$e^{-3Y}\exp(Y^{o(1)})$. This proves \eqref{e:simloss}
without requiring the coupled draw to belong to $G$.

Exclude distances to $F_Y$ smaller than a number in
$(\eta/1000,\eta/500)$ chosen to have level of zero ordinary
volume. An empty $F_Y$ requires no test. Impose these
conditions on $G$ in addition to its stricter conditions.
Take the starting integer for each $q$ so large that
the sum of the bounds \eqref{e:simloss} over $q,Y$ is
as small as desired, also after conversion to initial
volume. Finally use the ceiling of $Y$ for real
$Y$. This changes $N_x(\log Y)$ by a bounded amount
since $|I_{n+1}|\le |I_n|/2$.
\end{proof}
\section{A population with nearby different records}
\label{s:population}

In a set of positive volume the distance to the nearest
different record can be estimated at almost every point by
ordinary density. To do this at exceptional points as well
we choose the population so that a different continuation
can always be found a little further back in the record.

\begin{proposition}\label{p:population}
There is a compact subset $K\subset G^+$ losing arbitrarily
little further volume, equal to the support of its volume
measure. If an open set $O$ meets $K$, then for arbitrarily
large $M$ and some $c_O>0$,
\begin{equation}\label{e:retain}
            \mu_\sigma(K\cap O)\ge c_O
\end{equation}
for \emph{every} distribution of Section~\ref{s:continuations}
beginning with $M$ ordinary digits, including all the
stopped distributions. Furthermore at every $x\in K$,
writing $\ell_x(s)$ for the number of initial digits shared
with all points of $K$ at distance less than $s$,
\begin{equation}\label{e:rate-position}
         \ell_x(e^{-L})=N_x(L)+O(\log^2(2+L))\quad (L\ge0)
\end{equation}
uniformly. Distances here are on the initial surface.
\end{proposition}

\begin{proof}
Use coordinates $(y,z,U)$, with product measures on a fixed
transverse rectangle times $(1,2)$. Write
\[
     n_0\ \text{large},\qquad
     n_{i+1}=n_i+\lceil(\log n_i)^2\rceil,\qquad
     t_i=n_i^{-2}.
\]
Call the following the branching condition at $i$. For each
point there is a second point of the set with the same
$y,z$ and first $n_i$ digits, differing by digit $n_{i+1}$
at the latest. On $G^+$ every fixed finite list of digits
is continuous. Thus the condition passes to the closure
of a union of compact sets having it, by compactness of
the witnesses.

First let $A$ be any Borel subset of $G^+$. At fixed $y,z$
discard the part in an interval of order $n_i$ if it
occupies less than $t_i$ of its conditional $\sigma$-mass,
discarding also null intervals. For a finite last level $j$
do this from $j$ down to $k$, each time testing what is
left. These are measurable operations by integration in
the angle, and the total mass removed is at most
\begin{equation}\label{e:prune}
                             C\sum_{i\ge k} t_i .
\end{equation}
The surviving sets decrease as $j$ increases by monotonicity
of each operation. At every level $i\ge k$ a surviving
interval has conditional mass of survivors at least $t_i$
in the limit. Indeed the earlier operations discard whole
intervals of this order or leave their content unchanged.
No single continuation to $n_{i+1}$ has conditional mass
as large as $t_i/2$, by \eqref{e:branchprob} for large
$n_0$. The support of the restricted measure therefore
has branching at every $i\ge k$. To see the assertion for
the support, first restrict to fibers where the complement
of the support contains a null set of survivors, as holds
almost everywhere by Fubini. At a surviving point in such
a fiber a positive mass of choices of the second point
remains in the support. Pass to limits for the other
support points.

Let $K$ be the closure of the union of all compact subsets
of $G^+$ which have branching at every level and are
supports of their restricted ordinary volume. It has both
properties itself. Its volume is as claimed by applying the
preceding procedure with ordinary volume, $A=G^+$ and
$k=0$, since the Jacobians are bounded and $n_0$ can be
taken arbitrarily large.

Now choose a closed subregion $O'\subset O$ with a
positive volume of $K$ in its interior. Put $M=n_k$ for
large $k$. Let $A$ consist of those points of $G^+\cap O'$
whose transverse coordinates and first $M$ digits agree
with those of some point of $K$. This is compact by
projection. Couple the draw to ordinary volume by identical
transverse coordinates and first $M$ digits. When the
ordinary draw is in $K$ in the interior of $O'$, its
new point is within $C\varphi^{-2M}$. Almost every such
ordinary draw satisfies each finite list of conditions
on a neighborhood, by Propositions~\ref{p:rate-selection}
and~\ref{p:all}. Take a finite list leaving a uniform
tail loss smaller than a quarter of this positive mass.
For $k$ large the new draw satisfies the finite list and
lies in $O'$ except for a further loss smaller than a
quarter, uniformly over the continuations. Thus $A$ has
mass bounded below independently of the law and of large $k$.

Apply \eqref{e:prune} from level $k$ onwards. For a
stopped law the resulting measure is absolutely continuous
in ordinary volume. Its support is therefore the support
of ordinary volume restricted to that support. Adjoin it
to $K$. The branching conditions before $k$ follow from
the old witnesses in $K$ because the first $n_k$ digits
and transverse coordinates have been preserved. By
maximality the added support already lies in $K$. This
proves the lower bound on $K\cap O'$ for the stopped laws.
An infinite continuation is the weak limit as the stopping
separator tends to infinity. Closedness of $K\cap O'$ gives
\eqref{e:retain}.

Finally take $n=N_x(L)$. The distance in angle to either
endpoint of $I_j$ is at least $c|I_{j+2}|$, by the inverse
branch derivative and
\[
 \min(x_{j+1},1-x_{j+1})\ge(4d_{j+1}d_{j+2})^{-1},
 \qquad |I_{j+2}|/|I_j|\le 2/(d_{j+1}d_{j+2})^2.
\]
The position map and its inverse are Lipschitz on the
compact set. Since each digit decreases length by a factor
at least two, $\ell_x(e^{-L})\ge n-C$. Take the first
$n_i\ge n+C'$ with $C'$ sufficiently large. The second
point in the branching condition lies within $e^{-L}$
and differs by digit $n_{i+1}$ at the latest. This proves
\eqref{e:rate-position} since $n=O(1+L)$.
\end{proof}

\subsection{Changing the launch point and the data}

Let $P_x(s,Y)$ be the number of digits of $x$ guaranteed
for every launch in $K$ at distance less than $s$ and every
allowed change of the data. Let $P'_x(s,Y)$ use just the
one change of Proposition~\ref{p:all} at $Y$. Uniformly
in $x\in K$ and $s>0$,
\begin{equation}\label{e:rate-joint}
     P_x(s,Y),\ P'_x(s,Y)
           =\min\{\ell_x(s),N_x(\log Y)\}+O_q(1).
\end{equation}
Indeed up to the indicated minimum every launch shares
the same cylinder, so its own ideal count is at least
that minimum. This gives the lower bound by \eqref{e:ideal}.
The change at $x$ gives one upper bound. For the other
take a point $y$ with first disagreement at
$j=\ell_x(s)+1$, when finite. If $N_y(\log Y)\ge j+C_q$
with $C_q$ large enough, the differing digit survives.
Otherwise the chosen change ends the record at $y$ with
at most $j+O_q(1)$ digits. Thus the same data work
throughout all the balls. In particular both counts equal
\begin{equation}\label{e:rate-min}
             N_x(A)+O_q(\log^2(2+A)),\qquad
                A=\min(\log(1/s),\log Y),\qquad s\le1 .
\end{equation}
When $\log(1/s)\ge\log Y$ the one-sided bound
$\ell_x(s)\ge N_x(\log(1/s))-C$ suffices.
\contentspart{Profiles of prediction and their dimensions}
\section{Prediction over a range of accuracies}\label{s:profiles}

We treat the number of predicted eras and the counts
of all words together. In either convention of
Section~\ref{s:pressure}, put
\[
     p_x(T)=d_2\ldots d_{N_x(T)},\qquad
                  Y_x(T)=\mathsf C(p_x(T)).
\]
The scalar count is $N_x(T)-1$, since $d_1=1$ is fixed
on $K$. In the other convention the count of any given
word differs from the ordinary number of occurrences
by at most its length, from reading across the join.

Let $\cX$ consist of functions on $[0,1]$ starting
at zero with all secant slopes in $\cA$. It is compact
in the uniform metric since $\cA$ is compact and convex.
In the scalar case these are just the nondecreasing
$r_*$-Lipschitz functions starting at zero. In both cases
put
\[
                     E(g)=\int_0^1 D(g'(t))\,\dd t .
\]
Indeed all coordinates are Lipschitz. Simultaneous
differentiation and compactness of the slopes give a
derivative in norm almost everywhere, with the increments
given by integration. A function $f$ on $[0,\infty)$
with these same bounds gives profiles $f_L(t)=f(Lt)/L$.
Let $\cC(f)$ be their cluster set as $L\to\infty$.

Every $Y_x$ admits an approximation $f_x$ of this kind.
By \eqref{e:join} applied after omitting the digit crossing
the level $S$,
\begin{equation}\label{e:Lip}
           N_x(T)-N_x(S)\le r_*(T-S)+C,\qquad T\ge S\ge0 .
\end{equation}
For the scalar count this gives a bounded error by taking
\begin{equation}\label{e:envelope}
 f_x(T)=\inf_{0\le S\le T}\{N_x(S)-1+r_*(T-S)\}.
\end{equation}
The infimum is nondecreasing by monotonicity of $N_x$
and the slope bound follows by keeping earlier competitors.

For all words use on $[j^2,(j+1)^2]$ the constant slope
$M_v/(b(v)+2\log2)$ for the intervening block $v$,
with $f_x(0)=0$. By \eqref{e:ar} and \eqref{e:join},
$b(v)=2j+1+O(\log(2+j))$ since the deficit at
either level is at most one digit in height.
Summing \eqref{e:cyclic} and using \eqref{e:Lip} in
the last interval gives in either convention
\begin{equation}\label{e:profileerror}
 \|f_x(T)-Y_x(T)\|\le C\sqrt{1+T}\log(2+T),\qquad X_L(x)=(f_x)_L .
\end{equation}
For each $L$, $X_L$ is continuous on $K$ since only
finitely many digits are needed.

\subsection{Time spent in a set of positions and directions}

For the normals of $K$ we can compare \emph{uniformly}
with the logarithmic time accumulated up to any stage
of the prediction. Use the harmonic chart of \cite{Spatial}
at the limiting label, with $v=\beta/\sqrt{\mathcal R}$
as in Theorem~\ref{t:billiardaverage}. For large fixed $a$
form the path of measures
\begin{equation}\label{e:phaseprofile}
   \mathcal P_L(x)(u)=\frac1{2L}\int_a^{e^{2Lu}}
                   \delta_{(v,2t v')}\,\frac{\dd t}t,\qquad 0\le u\le1 ,
\end{equation}
taking zero for an empty interval. Use the topology of
uniform convergence against each continuous compactly
supported test. On measures of mass at most one it
suffices to use a countable dense family of such tests.

\begin{lemma}\label{l:phaseprofile}
On $K$ the difference between $\mathcal P_L(x)$ and
$\cB X_L(x)$ tends uniformly to zero, with $\cB$
applied pointwise to the profile of all word counts.
In fact for each compactly supported Lipschitz $F$,
uniformly in $x\in K$ and $S\ge0$,
\begin{equation}\label{e:spatialphase}
    \frac12\int_a^{e^{2S}} F(v,2t v')\,\frac{\dd t}t
            =\int\Phi_F\,\dd M_{p_x(S)}+O_F(1).
\end{equation}
\end{lemma}

\begin{proof}
Allow $P$ to be a polynomial in $1+\log t$ that can
increase from line to line. Write $b^\circ(s)$ for the
decreasing rearrangement of the depths of the unshifted
reflected line of \cite[(4.1)--(4.3)]{Spatial}.
For a constant $A=F_\infty$ depending on the label and
bounded above and below away from zero, we have
\[
     \beta(t)=A b^\circ(t/A)+O(P),\qquad
     \mathcal R(t)=A t+O(P\sqrt t),\qquad
     h+\lvert k\rvert\le P/\sqrt t .
\]
Indeed the first estimate is the broken line comparison
of \cite[(4.15), Theorem 6.1 and Proposition 13.2]{Spatial}.
The triangular factor and its inverse cost $e^P$, so
the singular values give the same logarithms up to $O(P)$.
The quadratic form on $b^\circ(s)$ equals $s$ and
$|b^\circ(s)|\le P\sqrt s$. The bounds on expansion and
shear are recalled in
\articlelink{\cite[Section 32.1]{Terminal}}{Section~\ref{s:ending-retained}}
and \eqref{e:rate-tube}.

In particular $\log^+\|\Omega\|\le P$, so
\eqref{e:radialdissipation} gives
$\mathcal R''\le P|n|^2+\cE$.
As $2h'=-|n|^2+\cE$, the positive variation of
$\mathcal R'$ on $[t/2,2t]$ is $O(P/\sqrt t)$.
Comparison with its means on $[t/2,t]$ and $[t,2t]$
gives $\mathcal R'=A+O(P/\sqrt t)$.

In $\sigma=\frac12\log(t/A)$ write dots for derivatives
and put $w^\circ=e^{-\sigma}b^\circ(e^{2\sigma})$.
Thus $v-w^\circ=O(P/\sqrt t)$.
On $T\le t\le2T$ the ideal curve has at most $P$
geodesic pieces by \cite[Lemma 4.1]{Spatial} and
Fibonacci growth. Divide at the corresponding affine
changes of $b^\circ(t/A)$ and subdivide further into
intervals of length at most $T^{3/4}$. As in
\eqref{e:compacttriple}, on each interval $I$ the total
variation of $\beta(t)-A b^\circ(t/A)$ is at most
$C(P+T^{3/4}\int_I |k'|\,\dd t)$. Thus its total
variation on the whole interval is at most $P T^{1/4}$
since $\int_T^{2T}|k'|\,\dd t\lesssim h(T)\le P/\sqrt T$.
After normalization, using the estimates on
$\mathcal R,\mathcal R'$, this gives
\[
        \int_{T\le t\le2T}|\dot v-\dot w^\circ|\,\dd\sigma
                           \le P/T^{1/4}.
\]
Summing over dyadic $T$
shows that replacing the pair in \eqref{e:spatialphase}
by $(w^\circ,\dot w^\circ)$ costs $O_F(1)$.

In era $j\ge2$ the ideal curve is exactly
\eqref{e:tangentcoordinates} with $U=u_j$, $y=\xi_j$
from Section~\ref{s:continuations} and
$z=\sigma+\log((U+y)/R_j)$.
Indeed at $e^{2z}=(y+k)/(U-k)$ its first unsorted
depth vanishes and the other two, before normalization,
are $R_j/(u(u+a'))$ and $R_j a'/(u+a')$ for
$u=U-k$, $a'=y+k$. The incoming slopes are $E/R_j$
in $s=e^{2\sigma}$, as in \cite[(4.1)]{Spatial}.
Since $R_j=R_1(q_{j-1}U+q_{j-2})^2$, the era starts at
\[
             \sigma=2\log q_{j-1}+\delta(U,y)+O(1)
\]
with $\delta$ from the proof of Theorem~\ref{t:phaselaw}.
For $j\ge4$, $y(1-y)\gtrsim(q_{j-3}/q_{j-1})^2$ by
the reversed continued fraction. Thus the number of
completed eras differs from $N_x(S)$ by $O(1)$.
The comparison with periodic digits in \eqref{e:finiteera}
now gives \eqref{e:spatialphase}.

Finally $b(p_x(S))\le S$. Apply the uniform continuity
of $\cB$ on $\mathfrak M$ to $M_{p_x(S)}/(S+2\log2)$
and $f_x(S)/S$, using \eqref{e:profileerror}. For
$S=Lu$ multiply by $u$, absorbing bounded $S$ in
$O_F(1/L)$. Approximation gives the claim for continuous
tests.
\end{proof}

\subsection{The time spent near a point of phase space}

To resolve all fluctuations together we need a local
estimate, including the short intervals in which a
reflection can nearly stop the projected motion.
Position and velocity together still move through a ball
of radius $r$ in time of order $r$ up to logarithms.

Write $\Psi(U,y)$ for the measure with integrals
$\Phi_F(U,y)$ from \eqref{e:tangentcoordinates}.

\begin{lemma}\label{l:phaseball}
Uniformly on $K$ for all sufficiently large $T$,
$z\in\mathbb R^6$ and $0<r\le1$,
\begin{equation}\label{e:phaseball}
   \int_T^{2T}\mathbf 1_{\{|(v,2t v')-z|\le r\}}
                     \,\frac{\dd t}t\le P(1+\log T)\,r .
\end{equation}
For $s>5/2$, $\Psi$ is bounded in every local $H^{-s}$
seminorm and has exponentially decreasing variations
there on strings with a common block about the cut.
Equation \eqref{e:spatialphase} holds with bounded error
in the same seminorms for the measures themselves.
\end{lemma}

\begin{proof}
Set $R=\sqrt T$. Use $\sigma$, dots and $P$ as in
Lemma~\ref{l:phaseprofile}, and write $E$ for errors
smaller than any fixed inverse power of $R$.
By the collision separation and pulse estimates of
\cite[Lemma 4.1, (4.15)--(4.17), Sections 5.1 and 7.1]{Spatial},
there are at most $P$ collisions to consider, separated
by $R^2/P$, with slopes normal to the respective walls
between $1/(RP)$ and $P/R$ in harmonic time. Take windows
of width $R P_0$, for a sufficiently large polynomial
$P_0$, about the corresponding ideal times.

Recall why we can use principal lengths in this comparison.
The triangular coframe is a diagonal matrix times a
matrix with norm and inverse at most $e^P$. Across a
gap $D$ of its ordered diagonal logarithms the left
singular subspace of larger lengths is within
$C e^{2P-D}$ of the corresponding coordinate plane
or line. Indeed the rows on the smaller side are
bounded by $e^P$ times its largest length and the
singular values on the larger side are at least
$e^{-P}$ times its least length. Outside the windows
choose $P_0$ so every gap exceeds $2P+\log^2 R$ and
the hyperbolic functions in the pulse differ from
their free limits by $E$. Thus $\beta'$ agrees with
the ideal slopes up to $E$, and $\dot v=\dot w^\circ+O(P/R)$
by the preceding lemma. On each ideal piece some component
of $\dot w^\circ$ has modulus bounded away from zero by
unit hyperbolic speed. The choice and sign can be fixed
on boundedly many subintervals since each component is
a linear combination of $e^\sigma,e^{-\sigma}$.
This gives \eqref{e:phaseball} there.

\smallskip
\noindent\textit{Inside a window.}
Write $a_*$ for the incoming speed of the active root
in \cite{Spatial}. At curvature take $g=\beta_3$.
At a swap take $g=\beta_i-\beta_j$ for the adjacent
entries involved, $i<j$. In both cases $|g|\le P$,
while the other gaps are at least $R/P$. We have
\begin{equation}\label{e:wallaccelerate}
  |\mathcal R''|\le P/R^2,\qquad
  g''\ge-|E|,\qquad
  g''\ge c a_*^2\quad\text{where }|g'|\le a_*/4 .
\end{equation}

Indeed in the principal frame of $M$, at simple eigenvalues
$\lambda_i=H(t,o)-\beta_i$,
\[
   \lambda_i''=(G')_{ii}
          +2\sum_{l\ne i}\coth(\lambda_i-\lambda_l)|G_{il}|^2 .
\]
Here $G'$ is the derivative in the transported frame
evaluated in these axes. The formula follows from
$\lambda_i'=G_{ii}$ and the expression for $M'$ in
\eqref{e:radialdissipation}. At curvature all axes agree
with the triangular axes up to order, sign and $E$.
The active axis corresponds to $\beta_3$. Thus for the
pulse parameter $z_*$ in \cite[(7.1)]{Spatial} we have
$g'=a_*\tanh z_*/2+E$ and $g''=a_*^2\sech^2 z_*/2+E$
by $G'=-n^2+\cE$ and $2h'=-|n|^2+\cE$.

At a swap $n=E$ and the third axis decouples up to $E$.
The two eigenvalues of $k$ in the swapping plane have
gap $a_*+E$ by the pulse formula. Hence for $g>0$,
\[
       (g')^2+4|k_{ij}|^2=a_*^2+E,\qquad
                 g''=4\coth g\,|k_{ij}|^2+E .
\]
At a tie $M'$ on the double space equals the restriction
of $G$ and has simple spectrum. Thus the tie is isolated
and $g'$ jumps upwards by twice the gap of this restriction.
The lower bound on $g''$ holds in distributions.
Finally \eqref{e:radialdissipation} gives the asserted
bound on $\mathcal R''$. At curvature the trace term
uses just $-g$ times the squared bracket up to $E$,
and at a swap the only relevant gap in $\mathcal J$
is $g=O(P)$.

We can now divide the window into at most three parts
by the monotone function $g'+R^{-10}t$, cutting at
$\pm a_*/5$. On the two outer parts
$\partial_\sigma(g/\sqrt{\mathcal R})$ has constant
sign and modulus at least $1/P$. On the middle part
\[
     \partial_\sigma^2(g/\sqrt{\mathcal R})
             =4t^2 g''/\sqrt{\mathcal R}+O(P)\ge R/P
\]
by \eqref{e:wallaccelerate}. Thus either a fixed linear
coordinate of $v$ or the corresponding coordinate of
$2t v'$ gives \eqref{e:phaseball}.

\smallskip
\noindent\textit{Testing the measure.}
The same ball bound holds for the ideal motion. For
$\Psi$ on a fixed compact set the factor $P$ can be
replaced by a constant since only boundedly many pieces
meet the set, as in the proof of \eqref{e:finiteera}.
For a measure $\mu$ of bounded mass and compact support
with $|\mu|(B(z,r))\le C r$ we have, for $B\ge1$,
\[
      \int_{|\xi|\le B}|\widehat\mu(\xi)|^2\,\dd\xi
      \lesssim B^6\iint e^{-cB^2|x-y|^2}
                            \,\dd|\mu|(x)\,\dd|\mu|(y)
      \lesssim B^5 .
\]
Use a Gaussian majorant in frequency. Summing dyadic
shells proves the local $H^{-s}$ bound for $\Psi$ and
the bound $P$ for each dyadic time interval, also
for subintervals. In particular integrating up to a
variable endpoint gives continuous paths in these
spaces, by truncation in frequency.

For $s>4$ the comparison of measures on $[T,2T]$ in
Lemma~\ref{l:phaseprofile} costs $O(P T^{-1/4})$ in
local $H^{-s}$ since $H^s$ controls the Lipschitz norm.
Likewise the variation bound of \eqref{e:finiteera}
is exponential in this norm. Interpolating the Fourier
norms gives a summable bound over dyadic $T$ and an
exponential variation bound for every $s>5/2$.
Summing as in \eqref{e:spatialphase} proves the claim.
\end{proof}

\subsection{The cost of a finite profile}

For a partition $\pi$ of $[0,1]$ into intervals $J$ put
\[
              E_\pi(g)=\sum_{J\in\pi}
                    |J|D\left(\frac{\Delta_J g}{|J|}\right).
\]
Write $E_j$ for the equal dyadic partition into $2^j$ intervals.
These upper semicontinuous functions decrease to $E$.
Indeed Jensen's inequality bounds them below by $E$
and gives monotonicity. The reverse bound on the limit
follows by differentiation and reverse Fatou since $D$
is upper semicontinuous and bounded. Thus $E$ is upper
semicontinuous and takes
a maximum on each nonempty compact subset.
For the counts of all words, affinity in
Lemma~\ref{l:words} gives the stronger identity
\begin{equation}\label{e:affineprofile}
               E(g)=D(g(1))\qquad(\cA=\mathfrak M),
\end{equation}
since it holds on every finite partition.

\begin{lemma}\label{l:profileupper}
Let $F\subset\cX$ be nonempty and closed. The part of $K$
with $X_L(x)\in F$ is covered in the angle coordinate by
at most
\[
              \exp\big(L(\max_F E+o(1))\big)
\]
intervals of length at most $\exp(-L+O(\log(2+L)))$.
The assertion also holds with distances to $F$ tending
uniformly to zero.
\end{lemma}

\begin{proof}
Fix a dyadic partition with endpoints $t_i$ in increasing
order and record $p_i=N_x(Lt_i)$. There are polynomially
many tuples for this fixed partition by \eqref{e:Lip}.
Since $d_n\le C_0 n^2$, the overshoot
$a_{p_i+1}-Lt_i$ and the deficit $Lt_i-a_{p_i}$ are
$O(\log(2+L))$. Thus on each interval $J=[t_{i-1},t_i]$
the word of digits from $p_{i-1}+1$ through $p_i$
satisfies
\[
                  b(v)=L|J|+O(\log(2+L))
\]
by \eqref{e:join}. Also record a nearest net point
in $\cA$ to $\mathsf C(v)/(b(v)+2\log2)$. Choose the
mesh tending to zero slowly enough that the total number
of tuples is $\exp(o(L))$. Use intervals of order
$p_{\rm last}$ for the cover. Take a tuple contributing
the largest number and a witnessing profile. Along any
sequence realizing the upper exponential rate, pass to
a subsequence where these profiles tend to $g\in F$.
Then on each $J$, $\mathsf C(v)/L\to\Delta_J g$
uniformly for that tuple by \eqref{e:profileerror} and
\eqref{e:cyclic}. Multiplying the bounds of
Lemma~\ref{l:words} gives rate at most $E_j(g)$.
Finally $\max_F E_j\downarrow\max_F E$ by compactness,
as seen by taking a limit point of maximizers.
\end{proof}

\subsection{Building profiles from words}

We give a selection of words on the absolute scale
$T=\log\log(1/\ep)$, so that even a part of the profile
with slope zero receives its correct share of this scale.
Start at any sufficiently large ordinary prefix length
$M$ in Section~\ref{s:continuations}. Let $F$ be polygonal
with slopes in $\cA$ and $F(0)=0$.
We allow infinitely many pieces, locally finite, with at
most $C(1+\log(2+T))^2$ changes of slope up to $T$.
For a fixed $C$ we can take $M$ large enough below.

At the first separator set $T_0=0$. If the current
separator is $m_i$ with nominal height $T_i$, take
\eqref{e:catalog} with $l=l(m_i)$ and $a$ the right
slope of $F$ at $T_i$. Use a fixed choice for each
$(l,a)$, writing the set and its band edge as $W_i,B_i$.
Put
\[
             m_{i+1}=m_i+l(m_i)+1,\qquad T_{i+1}=T_i+B_i .
\]
One has $T_i\le C' m_i\log(2+\log m_i)$. Hence the
number of changes of word set, including changes in
$l$, satisfies the bound of Section~\ref{s:continuations}
if $M$ is sufficiently large. The choices are independent
of which actual words have been drawn.

For all draws in $K$, as $i\to\infty$,
\begin{equation}\label{e:track}
 \begin{aligned}
       a_{m_i}&=T_i+o(T_i),&
       Y_x(a_{m_i})&=F(T_i)+o(T_i),\\
       -\log\sigma(I_{m_i})&\ge
              \int_0^{T_i}D(F'(s))\,\dd s-o(T_i).
 \end{aligned}
\end{equation}
These estimates are uniform for fixed $M,C$, and hold up
to and including a stopping separator. To check the first,
note that $a_M$ is bounded on $K$ for fixed $M$. Each
separator costs $O(1+\log\log m_i)$ in height, including
the bounded costs of joining. This is $o(B_i)$ since
$B_i\ge c l(m_i)$. The other formulas follow by summing
\eqref{e:catalog}. The count errors from joins and
separators are bounded per word by \eqref{e:cyclic},
and the probability of any sequence of complete words
is at most the product of the reciprocal cardinalities.
In these sums the intervals
$[T_i,T_{i+1}]$ containing a change of slope cost a
negligible total length. Indeed $m_i\le M+1+C'T_i$
and the maximum step through height $T$ is
$O_M(\sqrt{\log(2+T)}\log(2+\log(2+T)))$. This also
bounds the last incomplete step.

For an infinite law it follows that
\begin{equation}\label{e:realization}
                      Y_x(T)=F(T)+o(T)
\end{equation}
on the selected records in $K$. For the product measure
restricted to $K$ we have in addition
\begin{equation}\label{e:ballmass}
 \mu_\sigma(K\cap B(x,e^{-L}))
         \le \exp\big(-L(2+E(F_L))+o(L)\big)
\end{equation}
at every selected point. Indeed the ball contributes
$O(e^{-2L})$ in the transverse variables. In angle
it stays in the interval of order $N_x(L)-C'$ by the
endpoint estimate in Proposition~\ref{p:population}.
Use the last separator up to that order. Its nominal
height is $L+o(L)$ by \eqref{e:track}, \eqref{e:ar}
and the step bound. A fixed coordinate change costs
only a fixed factor in the radius.

There is a finite version. For a fixed polygonal
$g\in\cX$ on a finite partition, use $F(T)=Lg(T/L)$
up to $L$ and extend by a constant. Stop when $T_i\ge L$
for the first time. For the resulting $\sigma_L$,
\begin{equation}\label{e:finite}
 \begin{split}
      \|X_L(x)-g\|_\infty&=o(1),\\
      \frac{\dd\mu_{\sigma_L}}{\dd\Vol}(x)
                      &\le \exp\big(L(1-E(g))+o(L)\big)
 \end{split}
\end{equation}
on its selected points in $K$, using induced initial
volume in the chart. In fact the final nominal height is
$L+o(L)$. The estimates in \eqref{e:track} give uniform
tracking with error $o(L)$ up to this height, using
\eqref{e:Lip} also if the actual height falls short of
$L$. At stopping, the density in the angle is exactly
$\sigma_L(I_{m_i})\exp a_{m_i}$ on each chosen interval.
The remaining Jacobian is bounded.
\section{Dimensions of the exceptional populations}\label{s:dimensions}

The quantities determining dimension are the entropies
of the profiles seen along subsequences of accuracies.
Use either of the two spaces of slopes $\cA$.
For each $f$ on $[0,\infty)$ starting at zero with
secant slopes in $\cA$ set
\begin{align*}
  A(f)&=\{x\in K:Y_x(T)=f(T)+o(T)\},\\
  B(\cC)&=\{x\in K:\cC(f_x)=\cC\}.
\end{align*}
We use Hausdorff and packing dimension in the initial
metric. For packing dimension we use its equivalent
definition as the infimum over countable covers of the
supremum of the upper box dimensions of the covering sets.

\begin{theorem}\label{t:path}
Take $\cC=\cC(f)$ and let $O$ be any open set meeting $K$.
For either $A=A(f)$ or $A=B(\cC)$ one has
\begin{equation}\label{e:pathdim}
    \dim_H(A\cap O)=2+\inf_{g\in\cC}E(g),\qquad
    \dim_P(A\cap O)=2+\max_{g\in\cC}E(g).
\end{equation}
\end{theorem}

\begin{proof}[Upper bounds]
We have $A(f)\subset B(\cC)$ by uniform convergence of
$(f_x)_L-f_L$ to zero. Use integer $L$ to compute cluster
sets, which suffices by the Lipschitz bound.
In Lemma~\ref{l:profileupper}, covering also the two
transverse directions by balls of radius $e^{-L}$ adds
$2+o(1)$ to the exponential rate, including the subdivision
of the angle intervals to this radius.
For any $g\in\cC$ all the points in $B(\cC)$ visit a closed
$\delta$-ball of profiles about $g$ infinitely often.
Summing the covers over integer $L$ bounds their Hausdorff
dimension by two plus the largest $E$ on that ball.
Let $\delta\downarrow0$ and use upper semicontinuity.
For packing dimension, all sufficiently late profiles must
belong to the closed $\delta$-neighborhood of $\cC$.
Take the countable union over the starting integer, using
the upper box estimate for each part. Letting $\delta$
decrease gives the claimed upper bound.
\end{proof}

For the lower bounds one might try to approximate $f$
by polygons as closely as possible. This could lose entropy
on a sequence of very fine oscillations that disappear in
all the limiting profiles. We give the choice of mesh.

\begin{lemma}\label{l:mesh}
There exists a polygonal $F$ as in Section~\ref{s:profiles}
with $F(T)=f(T)+o(T)$ and
\[
      \liminf_{L\to\infty} E(F_L)\ge\inf_{g\in\cC} E(g),
      \qquad
      \limsup_{L\to\infty} E(F_L)\ge\max_{g\in\cC} E(g).
\]
\end{lemma}

\begin{proof}
Take $g_+\in\cC$ maximizing $E$. Choose integers
$p_j\ge 2^j$, $p_{j+1}\ge p_j+j+2$, with
\[
 \dist(f_L,\cC)\le 2^{-5j}\quad(L\ge2^{p_j}),\qquad
 \|f_{L_j}-g_+\|_\infty\le 2^{-5j}
          \quad\text{for some }L_j\in[2^{p_j},2^{p_{j+1}}).
\]
This is possible by compactness. For $p_j\le p<p_{j+1}$
divide $[2^p,2^{p+1}]$ into $2^j$ equal pieces.
On each use as slope of $F$ a maximizer of $D$ on
the closed $2^{-j}$-ball in $\cA$ about the secant
slope of $f$. Start by linear interpolation to $2^{p_1}$
and join the pieces continuously. The accumulated error
in the increments is $o(T)$, and the relative mesh tends
to zero. This gives the required approximation. The
count of pieces has the stated bound since $2^j\le p$.

Now take $L$ in the $j$th range and $g\in\cC$ within
$2^{-5j}$ of $f_L$, using $g_+$ at $L_j$. Retain the
whole pieces in normalized time inside $[2^{-j},1]$.
They belong to ranges $j-1,j$ and cover all but
$O(2^{-j})$ in length. Each has length at least
$2^{-2j-1}$. Thus the secant slopes of $g$ and $f_L$
there differ by $O(2^{-3j})$, within the allowance on
the corresponding piece. Its contribution to $E(F_L)$
therefore dominates that to $E(g)$ by Jensen's
inequality. This proves both lower bounds.
\end{proof}

\begin{proof}[Lower bounds in Theorem~\ref{t:path}]
Use this $F$ in \eqref{e:track} with $M$ as in
\eqref{e:retain}. The product measure restricted to
$K\cap O$ has positive mass and is carried by $A(f)$ by
\eqref{e:realization}. Its ball bound \eqref{e:ballmass}
at all large $L$ gives the Hausdorff lower bound by
summing over covers. For the packing lower bound take
the sequence realizing the upper limit in the mesh lemma.
Any set of positive outer measure for this restriction
needs at least $\exp(L(2+e_+-o(1)))$ balls of radius
$e^{-L}$ along the sequence, by the same estimate with a
fixed enlargement of radius. Here $e_+=\max_{\cC} E$.
Every countable cover of $A(f)\cap O$ has such a member.
\end{proof}

\subsection{Which sets of profiles occur?}

For $v\ge0$ define the operation of looking back to a
coarser accuracy by
\[
               (R_v g)(t)=e^v g(e^{-v}t).
\]
The following criterion describes the range of
Theorem~\ref{t:path} using only the unit interval.

\begin{proposition}\label{p:clusters}
A nonempty compact $\cC\subset\cX$ is a cluster set
if and only if $R_v\cC\subset\cC$ for all $v\ge0$ and
the following condition holds. For any $g,h\in\cC$ and
$\delta>0$ there is a finite sequence
$g=g_0,\ldots,g_m=h$ in $\cC$, $m\ge1$, with
\[
          \|R_{v_i}g_i-g_{i+1}\|_\infty<\delta
               \quad(0\le i<m),\qquad v_i\ge1 .
\]
\end{proposition}

\begin{proof}
For necessity use $R_v f_L=f_{e^{-v}L}$. Take a late
visit near $h$ and a still later one near $g$ separated
by at least one in $\log L$. Subdivide the intervening
logarithmic interval into lengths in $[1,2]$ and traverse
it backwards. Approximate all intermediate profiles by
points of $\cC$, possible with arbitrarily small error
uniformly far out by compactness. The operators used have
Lipschitz constants at most $e^2$.

Conversely choose a sequence visiting every open part of
$\cC$ arbitrarily late. Join successive targets by the
stated chains from the later to the earlier, with errors
tending to zero. Reading these in order of increasing
resolution gives $g_i\in\cC$ with
$\|R_{v_i}g_{i+1}-g_i\|_\infty=\delta_i\to0$.
Take $L_0=1$, $L_{i+1}=e^{v_i}L_i$, and $f=g_0$ on
$[0,1]$. On $[L_i,L_{i+1}]$ use
$L_{i+1} g_{i+1}(T/L_{i+1})$ with the constant added
for continuity at $L_i$. If
$b_i=\|f_{L_i}-g_i\|_\infty$, then
\[
  \|f_L-R_{\log(L_{i+1}/L)}g_{i+1}\|_\infty
        \le (L_i/L)(b_i+\delta_i),\qquad L_i\le L\le L_{i+1}.
\]
This follows on the old part from the chain inequality
and on the added part by the matching constant. Hence
$b_{i+1}\le e^{-1}(b_i+\delta_i)$ tends to zero.
All limits belong to $\cC$ and every prescribed target
is approached. The resulting $f$ satisfies the required
slope bounds.
\end{proof}

\subsection{Rates and limiting distributions}

\begin{theorem}\label{t:wordclusters}
In either convention, the possible cluster sets of
$Y_x(L)/L$ are exactly the nonempty compact connected
sets $C\subset\cA$. In any open $O$ meeting $K$ the
points of $K\cap O$ with prescribed cluster set $C$
have dimensions
\begin{equation}\label{e:wordclusters}
        \dim_H=2+\inf_C D,\qquad \dim_P=2+\max_C D .
\end{equation}
For the vague cluster set of $\mathcal P_L(x)(1)$ one
can prescribe any nonempty compact connected family of
invariant subprobabilities in the triangle, and only
such a family. Writing it as $\cB C$, $C\subset\mathfrak M$,
the dimensions are again \eqref{e:wordclusters}.
\end{theorem}

\begin{proof}
Use the continuity of $f_x(L)/L$ in $L$ for necessity.
For sufficiency take the linear profiles $g_a(t)=ta$,
$a\in C$. Each is fixed by $R_v$ and connectedness gives
chains of arbitrarily small steps between any two slopes.
Proposition~\ref{p:clusters} and Theorem~\ref{t:path}
therefore give the lower bounds. For the upper bounds
use the covers in that theorem with visits arbitrarily
close to $g(1)=a$ for each $a\in C$ and eventual proximity to
$g(1)\in C$, respectively. Jensen's inequality gives
$E(g)\le D(g(1))$. The assertion on distributions
follows by Lemma~\ref{l:phaseprofile} and the homeomorphism
of Theorem~\ref{t:phaselaw}. These also transfer the
full profile statement of Theorem~\ref{t:path} to
$\mathcal P_L$, applying $\cB$ pointwise to the profiles.
\end{proof}

In the scalar case $C=[a,b]$ and the infimum is
$\min(D(a),D(b))$. For a different example, prescribe
the smallest mass $a$ and the supremum $b$ of the
masses of the limiting time distributions. For every
$0\le a\le b\le1$ the local dimensions are
\begin{equation}\label{e:escapedimension}
                \dim_H=\frac{5+a}2,\qquad
                \dim_P=\frac{5+b}2 .
\end{equation}
Indeed the slopes of mass at most $c$ in time,
$\{\eta:\chi(\eta)\le c\}$, form a compact set and
$D(\eta)\le(1+c)/2$ there. Visits arbitrarily close
to this set for $c=a$ and eventual proximity for $c=b$
give the respective upper bounds as before. The bounds
are attained even on prescribing exactly
$\{c\nu:a\le c\le b\}$ as the cluster set. Take
$\eta=c r_G\gamma$, for which $D(\eta)=(1+c)/2$
by \eqref{e:wordentropy}.

If the prediction rate must also converge to a given
$r>0$, the exact range becomes $r/r_*\le a\le b\le1$.
The dimensions are then $2+D(r,a)$ and $2+D(r,b)$ with
\[
                D(r,c)=\tfrac12(1-c)+c D(r/c) .
\]
Indeed a slope of mass $r$ with $\chi(\eta)=c$ gives
$\eta/c\in\mathfrak M$, hence $r/c\le r_*$ and
$D(\eta)\le D(r,c)$ by \eqref{e:wordslope}.
This bound increases in $c$ by concavity and $D(0)=1/2$.
Apply the same covers with the additional closed condition
$r(\eta)=r$. Equality follows by prescribing the compact
connected set $\{c\eta_{r/c}:a\le c\le b\}$.
At rate zero the only limiting measure is zero.
\section{The volume cost of a change in prediction rate}
\label{s:deviations}

Take normalized induced volume $\mathbb P_O$ on $K\cap O$
for any open $O$ meeting $K$. Use continuous paths on
$[0,1]$ in the real line or in the weighted $\ell^1$
space of Section~\ref{s:pressure}, with the uniform norm.
Set
\begin{equation}\label{e:rate-cost}
   I(g)=
    \begin{cases}
           1-E(g), & g\in\cX,\\
           +\infty, & g\notin\cX.
    \end{cases}
\end{equation}
It has compact sublevel sets. The scalar cost per unit
of logarithmic resolution, $1-D(r)$, corresponds to the
denominator rate function of \cite{Takahasi} after changing
the unit from digits to resolution.

\begin{theorem}\label{t:ldp}
For either type of count, for closed $F$ and open $V$
in the respective path space,
\begin{equation}\label{e:ldp}
 \begin{aligned}
       \limsup_{L\to\infty} L^{-1}\log\mathbb P_O\{X_L\in F\}
                                      &\le-\inf_F I,\\
       \liminf_{L\to\infty} L^{-1}\log\mathbb P_O\{X_L\in V\}
                                      &\ge-\inf_V I.
 \end{aligned}
\end{equation}
The same principle holds for the logarithmic time paths
$\mathcal P_L$ of \eqref{e:phaseprofile}, with rate
\begin{equation}\label{e:phaseldp}
       I_{\rm time}(\cB g)=1-D(g(1)),\qquad
                  g\in\cX,\quad\cA=\mathfrak M,
\end{equation}
and infinite rate outside this compact image. It holds
jointly with the scalar prediction profile, which must
be $u\mapsto r(g(u))$ for finite rate.
The time paths of finite rate are precisely those starting
at zero whose increments are nonnegative invariant measures
of mass at most the length of the interval.
\end{theorem}

\begin{proof}
The upper bound follows from Lemma~\ref{l:profileupper}
by summing the lengths, since ordinary volume has bounded
density in the angle. For the lower bound take $g\in
V\cap\cX$. Interpolate on a sufficiently fine finite
partition to obtain $g_0\in V\cap\cX$. By concavity
$E(g_0)\ge E(g)$. Use \eqref{e:finite} with ordinary
prefix length $M$ chosen from Proposition~\ref{p:population}.
The selected points in $K\cap O$ have profiles in $V$ for
all large $L$. Their mass for the stopped law is bounded
below independently of $L$ by \eqref{e:retain}. Converting
to ordinary volume gives
\[
        \mathbb P_O\{X_L\in V\}\ge c\exp(-L(1-E(g_0))+o(L)).
\]
Take the supremum of the lower rates over $g$.

For the last assertion use the continuous map
$g\mapsto(\cB g,r(g))$ on the compact space of profiles
of all words. Taking preimages gives the bounds with
\eqref{e:phaseldp} by \eqref{e:affineprofile} and
injectivity. By Lemma~\ref{l:phaseprofile} and
\eqref{e:profileerror} the actual paths differ uniformly
from these images by $o(1)$. Such errors preserve the
bounds by taking closed neighborhoods and open subsets
at positive distance from the complement, using compactness.
The description by increments follows from
Theorem~\ref{t:phaselaw} applied to each secant slope.
The time paths are measurable since the derivatives in
\eqref{e:phaseprofile} can be taken as almost everywhere
limits of difference quotients.
\end{proof}

The same conclusions hold if we sample the counts at
integer $T\ge0$, interpolate in $T$ and divide by $L$ at
$T=Lt$. For the gravitational count take $Y=e^T$ and for
the spatial count $s=e^{-T}$. One may hold all counts
constant below a fixed starting value of $T$. This includes
the joint count, and the number of digits preserved by the
single chosen perturbation at each sampled accuracy, as
well as the number guaranteed for all perturbations.
For the counts of all words use the corresponding prefix.
Indeed the errors in \eqref{e:ideal}, \eqref{e:rate-position}
and \eqref{e:rate-min} are uniformly $o(L)$ on the full
interval, also in the word norm by \eqref{e:cyclic}.
Thus \eqref{e:ldp}, the cluster sets and the pointwise
asymptotics of Theorem~\ref{t:path} persist.

For measurability, the finite agreement test at fixed
smooth data is open relative to $K$ by transversality
and the strict decisions up to the required digit.
Requiring it for all perturbations in a ball gives the
complement of a projection of a Borel set in a product
of Polish spaces, measurable for completed volume as in
\articlelink{\cite[Section 32.3]{Terminal}}{Section~\ref{s:ending-twoerrors}}. For joint counts use the
same argument with one more position variable and the
open distance condition. Smooth vacuum data use the
smooth topology for this measurability argument.

For the scalar count at $t=1$ the rate is $1-D(r)$ on $[0,r_*]$
and infinite elsewhere, by Jensen's inequality and the
linear profiles. For instance, near a profile with slopes
$r_1,r_2$ on the two halves, the cost tends as the
neighborhood shrinks to
\[
                   1-\tfrac12(D(r_1)+D(r_2)).
\]
This can exceed the cost of seeing just their mean in
the final count.

For observations of position and direction, the final
distribution already determines the cost of every
compatible path. For example, for $0\le c\le1$ the paths
ending at $c\nu$ with finite rate are exactly
\[
       u\longmapsto p(u)\nu,\qquad p(0)=0,\quad p(1)=c,
                     \qquad 0\le p'\le1
\]
with $p$ absolutely continuous. All have cost $(1-c)/2$
and scalar prediction profile $r_G p$. Indeed
$g(1)=c r_G\gamma$ by injectivity, so each $g(u)$ is
an invariant measure dominated by $c r_G\gamma$, hence
a multiple of $\gamma$ by ergodicity. The slope constraint
then gives exactly the displayed range.

\subsection{Conditioning on finitely many measurements}

Use a finite list of measurements $B_A(S)$. For a finite
word $p$ take the count in the predicted prefix at resolution
$S$, with the interpolation above. The empty word counts
the digits themselves. For a compactly supported Lipschitz
function $F$ take the time integral in \eqref{e:spatialphase}
including the factor $1/2$. On the digit space of
Theorem~\ref{t:phaselaw} the respective functions are
$A=\mathbf 1_{[p]}$ and $A=\Phi_F$. Write
\[
    l=2\log U,\quad m_A=r_G\int A\,\dd\gamma,\qquad
                  g_A=A-m_A l .
\]
In particular $m_{\Phi_F}=\nu(F)$. For centred functions
use the covariance form
\begin{equation}\label{e:predictioncov}
   [f,g]=r_G\sum_{j\in\mathbb Z}\int f\,g\circ\mathsf S^j\,\dd\gamma,
                 \qquad \mathsf V_{AB}=[g_A,g_B].
\end{equation}
These series converge absolutely by Lemma~\ref{l:tilt}.

Use $A$ also for the vector of all functions in the list.
Its range of possible averages and the corresponding
spectrum are
\[
  C_A=\{a(\eta):\eta\in\mathfrak M\},\quad
  a(\eta)=\int A\,\dd\eta,\qquad
  D_A(y)=\max_{a(\eta)=y}D(\eta).
\]
Take interiors and derivatives relative to the linear
span of $C_A$. This compact convex set contains zero.
Each interior average selects a unique distribution
of position and direction. Its dependence on the
average can be analytic even though distinct selected
laws are mutually singular.

\begin{theorem}\label{t:finitepressure}
The paths $u\mapsto B_A(Lu)/L$ satisfy a large deviation
principle at speed $L$ with rate
\[
              \int_0^1(1-D_A(g'(u)))\,\dd u
\]
for paths $g$ starting at zero with secant slopes in
$C_A$, and infinite rate otherwise. The rate for an
endpoint $y\in C_A$ is $1-D_A(y)$.
The dimension formulas and cluster criteria of
Theorems~\ref{t:path}, \ref{t:wordclusters} and
Proposition~\ref{p:clusters} hold for these measurements
with $C_A,D_A$ in place of $\cA,D$.
Define $s_A(\lambda)>1/2$ by $P_A(\lambda,s_A(\lambda))=0$.
Then
\begin{equation}\label{e:finitepressure}
 \lim_{L\to\infty}\frac1L
           \log\mathbb E_O e^{\lambda\cdot B_A(L)}
    =s_A(\lambda)-1
    =\max_{y\in C_A}\{D_A(y)+\lambda\cdot y-1\}.
\end{equation}
The gradient of $s_A$ is an analytic diffeomorphism
onto the interior of $C_A$, with positive definite
derivative there. At zero,
\[
      s_A(0)=1,\qquad \nabla s_A(0)=m_A,\qquad
                         \nabla^2 s_A(0)=\mathsf V .
\]
On the interior $D_A$ is analytic with negative definite
Hessian. For each interior $y$ the maximizer $\eta_y^A$
defining $D_A(y)$ is unique. The $\mu_y^A=\cB\eta_y^A$
are mutually singular probabilities whose integrals
on compactly supported Lipschitz tests depend analytically
on $y$.

Conditioning on the endpoint near such a $y$ selects
the path $u\mapsto u\mu_y^A$ for $\mathcal P_L$.
Conditioning on a profile near $g$ with $g'$ in the
interior almost everywhere selects
\[
                  \rho^A_g(u)=\int_0^u\mu_{g'(w)}^A\,\dd w .
\]
In either case for every open neighborhood of the selected
path the conditional probability of its complement is
at most $e^{-cL}$ for some $c>0$, for all sufficiently
small fixed conditioning radii and all sufficiently
large $L$.
\end{theorem}

\begin{proof}
The map $a$ is continuous by the cylinder topology and
Theorem~\ref{t:phaselaw}. Thus $D_A$ is concave and
upper semicontinuous. Apply Theorem~\ref{t:ldp} to
$G\mapsto a(G)$ on the profiles of all words, using
the uniform comparisons there. For $a(G)=g$ the cost
is at least the stated integral since $a(G')=g'$ almost
everywhere, by continuity on the secant slopes. For
the reverse inequality interpolate $g$ on dyadic
partitions, lifting each slope to a maximizing measure.
These lifts cost at most the integral by Jensen's
inequality, so a limit point gives the required lift.
The endpoint formula follows by linear interpolation.
This gives the equality of the limit and the maximum in
\eqref{e:finitepressure} by taking a finite cover and
using the two deviation bounds, since the normalized
measurements stay bounded.

For the dimension upper bounds pull back the closed
profile sets under the same map and apply
Lemma~\ref{l:profileupper}. For the lower bounds
apply Lemma~\ref{l:mesh} in $C_A$, which uses only
compactness, convexity and upper semicontinuity and
concavity of the spectrum. Lift each slope of the
resulting polygon to a maximizing measure as above.
The number of pieces is unchanged, so \eqref{e:track}
and \eqref{e:ballmass} give the projected bounds.
The construction of chains in Proposition~\ref{p:clusters}
uses only the secant condition, and the endpoint
argument of Theorem~\ref{t:wordclusters} applies verbatim.

The pressure decreases strictly in $s$ with derivative
$-\chi(\zeta)$ by Lemma~\ref{l:tilt}. It goes from
$+\infty$ to $-\infty$ since it differs from $P(s)$
by at most $\|\lambda\cdot A\|_\infty$. Thus $s_A$
exists and is analytic. At this root the variational
formula gives
\[
 D(\eta)+\lambda\cdot a(\eta)
           \le \tfrac12+(s_A(\lambda)-\tfrac12)\chi(\eta)
           \le s_A(\lambda).
\]
Equality requires and is attained by $\eta=\zeta/\chi(\zeta)$
for the maximizing probability in \eqref{e:analyticpressure}.
This proves \eqref{e:finitepressure}. Differentiation gives
$\nabla s_A=a(\eta)$, and the second derivative in
direction $b$ is \eqref{e:pressurevariance} divided by
$\chi(\zeta)$ for $B=b\cdot(A-a(\eta)l)$. At $\lambda=0$
use $\zeta=\gamma$ to get the three identities.

If that second derivative vanishes, the sums of $B$
vanish on every periodic word. Taking a single digit
tending to infinity gives $b\cdot a(\eta)=0$ by
boundedness of $A$. Thus all periodic sums of $b\cdot A$
vanish. Comparison with the periodic repetition of each
block bounds all sums uniformly. Integration shows that
$b$ annihilates $C_A$. This proves positive definiteness
in the indicated span. Consequently the gradient is
one-to-one and open. It reaches each interior $y$
since $s_A(\lambda)-\lambda\cdot y$ tends to infinity
as $|\lambda|\to\infty$ in this span by
\eqref{e:finitepressure}. At its minimum $D_A(y)$ equals
the minimum value, with Hessian the negative inverse
of that of $s_A$. The equality case above identifies
$\eta_y^A$. Integrals of further tests are derivatives
of the pressure root for the enlarged list, with new
parameters set to zero. Distinct $y$ give distinct
ergodic probabilities $\zeta$, hence mutually singular
laws also after applying $\cB$ by recovery in
Theorem~\ref{t:phaselaw}.

For the endpoint constraint the unique minimizing
lift ends at $\eta_y^A$. Each increment is invariant
and dominated by this measure, hence proportional to it
by ergodicity. Since $\chi(\eta_y^A)=1$ the path is
linear. For the profile constraint every minimizing
lift has $G'=\eta_{g'}^A$ almost everywhere by uniqueness
in the integral. Thus both constraints select the
stated time paths. The cost off a fixed neighborhood
with the closed conditioning constraint exceeds the
optimal cost at zero tolerance by a fixed positive
amount for small tolerances, by compactness. Apply
the joint upper bound there and the lower bound on
the open conditioning event.
\end{proof}

\begin{corollary}\label{c:conditionalphase}
For any of the interpolated scalar prediction profiles
the conditioning conclusions hold on the entire
interval $[0,r_*]$, using $\eta_r$ of Lemma~\ref{l:words}
and $\mu_r=\cB\eta_r$. In particular the $\mu_r$ for
$r>0$ are mutually singular probabilities,
$\mu_{r_G}=\nu$, and the mass selected at time one by
a profile $g$ equals the length of $\{w:g'(w)>0\}$.
\end{corollary}

\begin{proof}
The two endpoint maximizers are unique as well, being
zero at $r=0$ and supported on the string of ones at
$r=r_*$. Thus the proof applies throughout, and the
mass formula follows by integration.
\end{proof}

\subsection{From ordinary fluctuations to deviations of the prediction}

The finite volume law on the retained set matters also
at resolutions between the central limit scale and the
scale of Theorem~\ref{t:ldp}. Conditioning on an arbitrary set
of positive volume could suppress deviations on any of
these intermediate scales. The quadratic form in the
following theorem is the Hessian of the cost at the
typical average, by Theorem~\ref{t:finitepressure}.

\begin{theorem}\label{t:moderate}
Under $\mathbb P_O$ the paths
\[
             u\longmapsto \frac{B_A(Lu)-m_A Lu}{\sqrt L},
                       \qquad 0\le u\le1 ,
\]
converge jointly to Brownian motion with covariance matrix
$\mathsf V$. The variance per unit resolution for the
prediction count is
\articlelink{$r_G^2[l-1/r_G,l-1/r_G]>0$}
{$r_G^3\sigma_{\rm G}^2$ of \eqref{e:variance}}.
For any $b_L\to\infty$ with $b_L=o(\sqrt L)$, divide the
same paths by $b_L$. They satisfy \eqref{e:ldp} in the
uniform metric at speed $b_L^2$ with rate
\begin{equation}\label{e:moderatecost}
     \frac12\int_0^1 |\dot z(u)|_{\mathsf V}^2\,\dd u,\qquad
     |v|_{\mathsf V}^2=\sup_\lambda
           \big(2\lambda\cdot v-\lambda^t\mathsf V\lambda\big)
\end{equation}
on absolutely continuous paths $z$ starting at zero,
and infinite rate otherwise.
\end{theorem}

\begin{proof}
\textit{Sums over a fixed number of digits.}
Take a centred function $f$ given by a multiple of $l$
plus a bounded function with exponentially decreasing
variations as in Lemma~\ref{l:tilt}. At $\lambda=0$,
$s=1$ in that lemma write $f_+$ for its representative
depending only on the future, and
\[
       c=\sum_{j\ge1} P^j f_+,\qquad
       G=f_++c-c\circ\mathsf S,\qquad P G=0.
\]
Thus $f$ and $G$ differ by a bounded coboundary and
$v_f=\int G^2\,\dd\gamma=[f,f]/r_G$.

The analytic eigenfunction in the proof of
Lemma~\ref{l:tilt} gives, for small complex $z$,
\[
    P(e^{z f_+} h_z)=e^{z^2v_f/2+O(|z|^3)}h_z,\qquad
                  h_z=1+O(|z|).
\]
For $S_n f=\sum_{j=0}^{n-1} f\circ\mathsf S^j$ we obtain,
with real $z$ in the first estimate,
\begin{equation}\label{e:phasemgf}
 \begin{aligned}
   \log\mathbb E_\gamma e^{zS_n f}
       &=n z^2 v_f/2+O(n|z|^3+|z|),\\
   \Pr_\gamma\big\{\max_{k\le n}|S_k f|\ge x\big\}
       &\le C\exp(-c x^2/(n+x)).
 \end{aligned}
\end{equation}
Indeed for the first estimate condition successively
on the future, inserting and removing $h_z$ at the
endpoints. Thus the estimate adds over finitely many
consecutive blocks with different fixed functions.
For imaginary $z=i/\sqrt L$ and blocks of total
length $O(L)$ this gives the characteristic function
of independent Gaussian increments up to $O(L^{-1/2})$.
Each change of eigenfunction or bounded coboundary
costs $O(|z|)$ since the operators are contractions
in supremum norm for imaginary $z$.

For the second estimate apply the maximal inequality to the
exponentials of the reversed martingale sums of $G$
with both signs, taking $|z|$ a small multiple of
$x/(n+x)$. Use the first estimate at the final index
and write a forward sum as a difference of two reversed sums.

\smallskip
\noindent\textit{Changing to resolution.}
Read the digits from $d_2$ onwards, adjoining any past.
Use the sums $S_n g_A$ up to $n=\lfloor r_G L u\rfloor$,
with linear interpolation. After division by $\sqrt L$
these converge under $\gamma$ to the stated Brownian
motion by the characteristic functions and tightness
from \eqref{e:phasemgf}. The convergence holds for any
absolutely continuous law of $1/u_2$ by first dropping
a fixed number of digits and then taking that number large.
Indeed the remaining density tends to one in $L^1$ by
mixing on prefix densities and approximation. Changing
the past costs only a bounded error in the sums.

After division by $b_L\sqrt L$, on any fixed partition
the log moment generating function of the path increments
tested at $b_L^2\lambda_i$, divided by $b_L^2$, tends to
\[
                  \tfrac12\sum_i |J_i|\lambda_i^t
                                     \mathsf V\lambda_i ,
\]
where $J_i$ are the partition intervals. Thus the upper
bound for closed sets of increments follows by exponential
Chebyshev and a finite cover on bounded sets, since large
values have arbitrarily large cost. The rate is
\eqref{e:moderatecost} for the interpolating polygon.
On a uniform mesh of $m$ intervals the probability of
error greater than $m^{-1/4}$ from this polygon has upper
logarithmic rate at most $-c\sqrt m$ by the second
estimate of \eqref{e:phasemgf}. This proves the closed
set bound on paths by letting $m$ increase. Indeed
polygons of bounded cost are uniformly equicontinuous
by Cauchy--Schwarz and the cost is lower semicontinuous,
being the supremum of the partition costs. For this
last identity, finite cost on all partitions with a
common bound gives an $L^2$ derivative in the range of
$\mathsf V$ by weak compactness on the successive dyadic
partitions. Averaging an $L^2$ derivative then gives
the identity by approximation.

These comparisons apply to $K$. Its angle law has bounded
density relative to $\gamma$. Uniformly there, with
$n=N_x(Lu)-1$, the measurements equal $S_n A$ up to
$O_A(\log^2(2+L))$ by \eqref{e:spatialphase}, the
variation estimate in \eqref{e:finiteera} and the bounds following
Theorem~\ref{t:ldp}. Also $S_n l=Lu+O(\log(2+L))$
by \eqref{e:denom} and \eqref{e:ar}. By \eqref{e:phasemgf}
the chance of a time change $|n-r_G Lu|>\delta L$
anywhere on the path is $O(e^{-c_\delta L})$. On the
complement use the same maximal estimate over overlapping
intervals of length $2\delta L$ up to $C L$. For every
fixed tolerance the error of replacing $S_n g_A$ by
the sums at the deterministic indices therefore tends
to zero in probability on the central limit scale.
On the larger scale the upper logarithmic rate of this
error tends to $-\infty$ as $\delta\downarrow0$.
This proves the convergence and the upper bound.

\smallskip
\noindent\textit{Retention under a change of law.}
For the lower bound it suffices to reach polygons
with slopes $\mathsf V\lambda_i$ on the $J_i$, by
interpolation. Approximate $\lambda_i\cdot g$ in the
seminorm $[f,f]^{1/2}$ by centred cylinder functions
$H_i$ obtained by scaling and centring members of the
list in \eqref{e:smalltilt}. Indeed one can pass to
$f_+$ at zero cost. Fixing the tail after $k$ digits
then costs $o(1)$, since the error is uniformly $O(\rho^k)$
and has a common exponential bound on variations.
For fixed $k$ the seminorm on centred $k$-digit functions
is bounded by $C_k$ times the $L^2$ norm by mixing, so
finite rational approximations suffice.

Take $M$ in \eqref{e:retain} large enough for this fixed
list and partition. Use \eqref{e:smalltilt} with exponent
\[
      Z=\frac{b_L}{\sqrt L}
           \sum_i\sum_{j/(r_G L)\in J_i} H_i\circ\mathsf S^j ,
\]
omitting the ordinary start and counting each endpoint once.
The coefficients are admissible for all large $L$.
The resulting angle law has density comparable to
$e^Z/\mathbb E_\gamma e^Z$ relative to $\gamma$
by bounded distortion after the ordinary start.
By \eqref{e:phasemgf},
\[
     b_L^{-2}\log\mathbb E_\gamma e^Z\ \longrightarrow\
         D_0/2,\qquad D_0=\sum_i|J_i|[H_i,H_i].
\]
Under this law $Z/b_L^2\to D_0$ in probability and the
scaled paths of the sums tend to the polygon with
slopes $([g_A,H_i])_A$. Indeed apply the same moment
estimate with small positive and negative multiples
of each tested increment added to $Z$. This gives
concentration on every fixed partition. Uniform control
follows from the mesh estimate by Cauchy--Schwarz since
$\mathbb E_\gamma e^{2Z}=\exp(O(b_L^2))$. The replacement
by the measurements on $K$ is valid by the same argument.

By \eqref{e:retain} the intersection with $K\cap O$
still has mass bounded below. Undoing the change of law
there gives a lower logarithmic rate at least $-D_0/2$
in every neighborhood of this polygon. Letting the
approximations improve gives exactly the negative of
\eqref{e:moderatecost} on the desired polygon. This
completes the proof.
\end{proof}

\begin{theorem}\label{c:jointall}
Theorem~\ref{t:moderate} holds jointly for all words in the
norm of Section~\ref{s:pressure} and for the centred time
measures $\sqrt L(\mathcal P_L(u)-u\nu)$ in
$H^{-s}_{\rm loc}(\mathbb R^6)$ for every $s>5/2$,
with uniform convergence in the path parameter. The
rate is the supremum of \eqref{e:moderatecost} over finite
lists of words and smooth compactly supported tests.
The index $5/2$ is sharp for both the time measures
and their Gaussian limit at time one.
\end{theorem}

\begin{proof}
Cut off smoothly on increasing boxes and on each box
use Fourier series on a larger box, with squared norm
the sum of the squared moduli of the coefficients
times $(1+|k|)^{-2s}$. These seminorms give the local
topology. The finite dimensional estimates apply to
each finite list of real and imaginary parts.

\smallskip
\noindent\textit{A maximal bound.}
Use first the Hilbert norm with exponent $s_0$ strictly
between $5/2$ and $s$ on a fixed box, taking $A$ to
be $\Psi$ with its cutoff. For the words use
$A=(\mathbf 1_{[v_i]})_i$ and the Hilbert norm
\[
                 \|z\|_H^2=\sum_{i\ge1}
                    \frac{2^{-i}|z[v_i]|^2}{(1+|v_i|)^2}.
\]
In either space the centred function $A-m_A l$ is
a sum of a bounded coboundary and a reversed martingale
difference $G$ with $\|G\|\le C(1+l)$. For $\Psi$ the
construction of $b_A,c$ in Lemma~\ref{l:tilt}
applies in norm by Lemma~\ref{l:phaseball}.
For a word there is no past dependence and $c$ is
$O(1+|v_i|)$ by mixing, giving a bounded transfer
function in $\|\cdot\|_H$.

The maximal inequality of \eqref{e:phasemgf} holds
in these norms. Indeed $P\exp(c\|G\|)$ is bounded
for some $c>0$ by the digit weights. The Hessian of
$D(x)=\cosh(\lambda\|x\|)$ has norm at most $\lambda^2D(x)$.
Thus conditionally on the future the expectation of
$D(x+G)$ is at most $(1+C\lambda^2)D(x)$ for future
measurable $x$ and $0<\lambda<c/2$, by Taylor's formula
and $PG=0$. Applying the maximal inequality to $D$ of
the reversed sums and optimizing $\lambda$ proves the
bound.

On $K$ the centred measurements are sums up to some
index at most $CL$, with errors $O(\log^2(2+L))$ in
these Hilbert norms. Use Lemma~\ref{l:phaseball} and,
for words, the bound $2|v_i|$ on the counting error
at a join. Thus after normalization by $b_L\sqrt L$,
allowing also $b_L=1$, the probability of exceeding
$M\ge1$ in uniform path norm in either space is at
most $C\exp(-c M b_L^2)$ for large $L$. For Fourier
frequencies above $N$ the weaker norm gains a factor
$O(N^{s_0-s})$, and for words past the $N$th the
weighted $\ell^1$ norm gains $O(2^{-N/2})$ by
Cauchy--Schwarz.

Consequently truncation to finitely many coordinates
has arbitrarily small error in probability, and for
$b_L\to\infty$ its error above any fixed tolerance has
upper logarithmic rate tending to $-\infty$.
Use a product metric with each box distance capped by
$2^{-m}$ for box $m$. This proves tightness for
the Brownian limit. For the deviations truncate and
pad by zeros in the product of coefficient spaces,
as in the polygon argument. Bounded costs give
compactness also along the truncations. Indeed the
variance of any linear functional of unit dual norm
in either Hilbert space is bounded by a common constant
by the martingale representation. Thus \eqref{e:moderatecost}
gives a common bound and modulus $C\sqrt{|u-u'|}$
in each of the stronger norms. The closed set bound
now follows by taking limits. For an open ball choose
a truncation with error cost greater than the proposed
finite cost at its centre and use the lower bound in
the retained coordinates. This also shows that finite
cost requires compatibility of the cutoffs, since it
is a closed condition satisfied by the time measures.
Other smooth tests are continuous by Fourier expansion,
so adjoining them leaves the same supremum rate.

\smallskip
\noindent\textit{Sharpness for the observed curve.}
The squared $H^{-5/2}$ norm of a positive measure of
compact support in six dimensions is finite only if
its energy with kernel $|x-y|^{-1}$ is finite. Indeed
integrate the Gaussian Fourier identity in the proof
of Lemma~\ref{l:phaseball} with weight $B^{-6}\dd B$
over $B\ge1$, using the Gaussian itself on the left.
Any smooth free portion of the observed curve gives
infinite such energy by integration in two times over
that portion. Subtracting the mean cannot help since
$\nu$ has locally bounded density on a smooth three
dimensional sheet and hence finite local energy.

\smallskip
\noindent\textit{Sharpness for the limit.}
Fix a small box in $(x,y,z)$ with $x=1/U$ on the
part $k=0$ of \eqref{e:tangentcoordinates}, away from
all ties and endpoints. These are smooth local
coordinates on the unit tangent sheet by the inverse
in Theorem~\ref{t:phaselaw}. For a nonzero smooth
cutoff $f(x,y)$ and a smooth $\psi(z)$ of integral one
supported inside this box take tests whose restrictions are
\[
       f(x,y)e^{2\pi i k\cdot(x,y)}\psi(z),
                     \qquad k\in\mathbb Z^2 .
\]
Extend smoothly with compact support in a slightly
larger chart. Thus the digit functions are exactly
$A_k=f(x,y)e^{2\pi i k\cdot(x,y)}$.
Write $Z_k$ for the corresponding Gaussian values
at time one. We claim that
\begin{equation}\label{e:gaussshell}
     \lim_{N\to\infty}
        \frac1{N^2}\sum_{k\in[N,2N)^2}\mathbb E|Z_k|^2
                           =r_G\int |f|^2\,\dd\gamma>0 .
\end{equation}

Indeed $m_{A_k}$ decreases faster than any inverse
power of $N$ by smoothness of the density. In the
covariance series \eqref{e:predictioncov} with complex
conjugation, the tail past $C\log N$ tends uniformly
to zero by the block approximation there, with
variations $O(N\rho^j)$ for blocks of radius $j$.
For the remaining positive lags $j$, averaging in
the first frequency gives the bound
\[
       C\int\min\left(1,\frac1{N\,\operatorname{dist}
                      (x-x\circ\mathsf S^j,\mathbb Z)}\right)
                                 \dd\gamma=O((\log N)/N)
\]
up to the negligible centring terms. In fact the
probability of distance less than $h$ is $O(h)$
uniformly in $j$. On every inverse branch $x=\phi(t)$
with $t=x\circ\mathsf S^j$ we have $|1-\phi'|\ge3/4$
since the derivative is negative or at most $1/4$.
Sum using $\sup|\phi'|\lesssim|\phi((0,1))|$.
The negative lags give conjugate terms, proving
\eqref{e:gaussshell}.

If the Gaussian distribution belonged locally to
$H^{-5/2}$, its localized Fourier coefficients in a
chart straightening the sheet would have finite
weighted square sum. Smooth changes of coordinates
preserve this local norm by duality and the chain
rule, using the half order difference integral for
the second derivatives in $H^{5/2}$. Use the cutoff
$f\psi$ times a normal cutoff equal to one at zero.
The Fourier coefficients at $(k,0,l)$, $l\in\mathbb Z^3$,
then equal $Z_k$ almost surely, up to signs of the
frequencies. Indeed extensions agreeing on the sheet
have difference of variance zero. Summing the weights
over $l$ would give
\[
                     \sum_k\frac{|Z_k|^2}{1+|k|^2}<\infty .
\]
But the expectations of the partial sums diverge by
\eqref{e:gaussshell} on dyadic shells. For any such
partial sum $S$, diagonalizing the real Gaussian
covariance gives $\mathbb E e^{-S}\le
(1+2\mathbb E S)^{-1/2}$. Thus the series diverges
almost surely.
\end{proof}

The finite lists in Theorems~\ref{t:finitepressure}
and~\ref{t:moderate} can thus also include compactly
supported $H^s$ tests with $s>5/2$, pairing them with
the occupation measures. Indeed Lemma~\ref{l:phaseball}
gives the same boundedness, exponential variation and
uniform comparison with word counts. In particular
the map on slopes remains continuous by approximation
with smooth tests.

\subsection{How much of a fluctuation can be observed}

There is a difference between recovering the prediction
from a distribution, as in Theorem~\ref{t:phaselaw},
and recovering its fluctuation from a finite number
of readings.

\begin{corollary}\label{c:countfield}
In the Gaussian limit of Theorem~\ref{t:moderate} the
prediction count has positive conditional variance at
time one given the entire paths of any finite number
of the compactly supported Lipschitz or $H^s$ time
measurements above. Yet the
closed linear spans in $L^2$ of the word fluctuations
and of the time fluctuations at time one coincide.
Smooth compactly supported time tests suffice.
\end{corollary}

\begin{proof}
A linear combination with zero variance has centred
function a bounded coboundary, as proved above. Its
sum therefore vanishes on every periodic word. If
the count were a linear combination of finitely many
time fluctuations, for the sum $F$ of the weighted
tests this would give
\[
   |p|-\int\Phi_F\,\dd M_p=(r_G-\nu(F))\chi(M_p)
\]
for all nonempty $p$. On single digits tending to
infinity the left side is bounded, so $r_G=\nu(F)$.

But for $p=(d)$ and $p=(d,1)$ the integrals on the left
have the same limit as $d\to\infty$. Indeed in the
large era $U\sim d$ and $y\sim1/d$ or $1-y\sim1/d$,
respectively. In \eqref{e:tangentcoordinates} only
$k=0,1$ can meet the support. For bounded $u$ the
constraint $e^{2z}\le a/u$ forces $e^{-z}|D|/(u+a)$
to diverge. For bounded $a$ one needs $e^z\asymp 1/d$,
so $e^{2z}\ge(a-1)/(u+1)$ forces $k\le1$.
In $s=z+\log d$ the two curves on compact intervals
both tend, with their directions almost everywhere,
to the sorted triple
\[
                         (0,e^{-s},e^s).
\]
Indeed $k=0$ starts at $s\to-\infty$ and ends at
$s=o(1)$ or $s\to\infty$, respectively. In the first
case $k=1$ covers the rest up to $s\to\infty$.
The additional era of digit one has $y\sim1/d$ and
$e^z=O(1/\sqrt d)$ and misses the support.
Use dominated convergence for Lipschitz tests and
then smooth approximation with the uniform bound of
Lemma~\ref{l:phaseball} for the Sobolev tests.
The common limit contradicts the different
word lengths. In a Gaussian vector this proves the
assertion about paths, since the residual after linear
projection at time one is orthogonal to all the other
paths by Brownian covariance.

For the reverse approximation fix a cylinder $[p]$,
allowing the empty word. Its indicator depends only on
$U$. Smoothly cut the indicator off within $\delta$
of its finite endpoints and near $U=1$, at $U\ge1/\delta$
and near $y=0,1$. This gives a function $\phi_\delta(U,y)$
with derivatives of first order $O(1/\delta)$ and
squared $L^2(\gamma)$ error $O(\delta)$. In the covariance
seminorm the centred error also tends to zero. Use
Cauchy--Schwarz for lags up to $C\log(1/\delta)$,
then the block approximation from the proof of
\eqref{e:predictioncov} with variations $O(\rho^n/\delta)$.
The change in the multiple of $l$ in $g_A$ tends to zero.

In fact $\phi_\delta=\Phi_F$ for a smooth compactly
supported $F$. On the part $k=0$ in \eqref{e:tangentcoordinates}
use $\phi_\delta(u,a)$ times a smooth function of integral
one supported in
\[
             0< z-\tfrac12\log\frac{a(1-a)}{u(u+1)}
                                         <\tfrac12\log2 .
\]
This lies before the first collision since the length of
this part is $\tfrac12\log((u+1)/(1-a))$. Use zero on
the other parts. The inverse formulas of
Theorem~\ref{t:phaselaw} give a smooth test on a neighborhood
of its support, using the order of $w+w'$ even at ties
of $w$. The cutoffs keep this support compact and away
from ties of $w+w'$, so a smooth extension with compact
support is possible. Thus every word fluctuation belongs
to the closed span of the time fluctuations.

Conversely the cylinder approximation in the proof of
Theorem~\ref{t:moderate} applies to
$\Phi_F-\int\Phi_F\,\dd\gamma$. Centred cylinder
functions are linear combinations of the $g_A$ for
words including the empty word. The remaining centred
multiple of $l$ is supplied by the count. This proves
equality of the two spans.
\end{proof}

\subsection{Fluctuations along a single record}

One observer can also measure the cost of a fluctuation.
Increase the resolution geometrically, and count how often
the observed path enters a specified neighborhood. At the
scale of the iterated logarithm the quadratic cost acquires
a sharp cutoff.

\begin{theorem}\label{t:recordfluctuations}
In either Theorem~\ref{t:moderate} or Theorem~\ref{c:jointall}
put
\[
       Y_L(u)=\left(\frac{B_A(Lu)-m_A Lu}
                         {\sqrt{2L\log\log L}}\right)_A ,
\]
and let $J$ be twice the corresponding rate in
\eqref{e:moderatecost}. For almost every observer of $K$
the paths $Y_L$ as $L\to\infty$ are relatively compact
and their cluster set is exactly $\{J\le1\}$.

For each fixed $\alpha>1$, almost surely the empirical laws
\[
                 \frac1N\sum_{k=N}^{2N-1}\delta_{Y_{\alpha^k}}
\]
satisfy a large deviation principle at speed $\log N$
with rate $J$ on $\{J\le1\}$ and infinite rate elsewhere.
\end{theorem}

\begin{proof}
Write $L_k=\alpha^k$ in this proof. For closed $F$,
Theorems~\ref{t:moderate} and~\ref{c:jointall}
bound the probability of $Y_{L_k}\in F$ by $k^{-d}$
eventually for any $d<\inf_F J$. Thus the distance
to the compact set $C=\{J\le1\}$ tends to zero almost
surely, by summing on the complements of shrinking
neighborhoods of $C$.
For $d<1$ the expected number of visits in $[N,2N)$
is $O(N^{1-d})$. Markov's inequality and summation over
dyadic $N$ give the upper bound, since two consecutive
dyadic intervals cover any such window. These estimates
hold simultaneously for a countable base of closed balls
and rational $d$. For an arbitrary closed $F$ cover
$C\cap F$ by finitely many interiors of such balls in
$\{J>d\}$, using lower semicontinuity. All sufficiently
late visits to $F$ lie in their union by compactness.
If $C\cap F$ is empty the visits cease.

For the lower bound fix $z$ with $J(z)<d<1$ and a
neighborhood of $z$. It suffices to have
$\|\pi Y_{L_k}-\pi z\|_\infty<r$ with $r>0$ small for a
finite list $\pi$ of coordinates, since they separate
points of $C$ and the distance to $C$ tends to zero.
We may use a countable collection of such requirements.
Indeed take a countable dense set in each $\{J\le d'\}$
for rational $d'<1$, and use rational radii and the
coordinates of Theorem~\ref{c:jointall} in the joint case.

For this finite list take the sums of $g_A$ up to
$\lfloor r_G L_k u\rfloor$ with the normalization above.
In these sums discard the first $\lfloor\eta r_G L_k\rfloor$
terms and keep only $\lceil C_0\log L_k\rceil$ digits
on each side of the cut in each remaining term, extending
by fixed digits. The latter change costs $o(1)$ uniformly
for large $C_0$ by exponential variation. By
\eqref{e:phasemgf} the discarded prefix costs more
than $r/8$ in uniform norm with probability $O(k^{-3})$
under $\gamma$ if $\eta>0$ is small. The replacement
of the actual measurements by the original sums has the
same probability bound on $K$ by the time change estimate
in Theorem~\ref{t:moderate}.

Let $E_k$ be the event that the resulting truncated
path is within $r/2$ of $\pi z$. The lower bound of
Theorem~\ref{t:moderate} on the ball of radius $r/4$
and the bounded density of the angle imply
$\gamma(E_k)\ge k^{-d}$ eventually. Take just the $k$
divisible by a fixed integer $m$ with $\eta\alpha^m>2$.
The digit ranges defining two such events are separated
by at least $c L_k$ digits for the earlier index $k$.
For fixed $1<b<\sqrt2$ the number of these events in
$[M,bM)$ therefore has mean at least $c M^{1-d}$
and variance at most twice the mean under $\gamma$,
by the mixing estimate used in \eqref{e:predictioncov}.
Chebyshev's inequality and summation over $M=b^j$
give at least half the mean eventually in every such
interval. Each $[N,2N)$ contains one. This conclusion
passes to $K$ by absolute continuity and the summable
replacement errors. Letting $d$ decrease proves the
lower bound, including at $J=1$ by approaching along
multiples of $z$ from below.

This proves the cluster assertion on the geometric
sequence. For $L_{k-1}\le L\le L_k$ and $c=L/L_k$,
the path is $c^{-1/2}Y_{L_k}(c\,\cdot)$ up to the factor
$(\log\log L_k/\log\log L)^{1/2}\to1$. The displayed
rescaling preserves $C$ by \eqref{e:moderatecost},
giving the full assertion.
\end{proof}

For example, along subsequences on which a fixed finite
list of compactly supported Lipschitz time measurements
has zero limiting fluctuation on this scale, the possible
limits of the count path almost surely are all absolutely
continuous $z$ starting at zero with
\[
                    \int_0^1|\dot z|^2\le\sigma_{\rm res}^2 .
\]
Here $\sigma_{\rm res}^2>0$ is the conditional variance
in Corollary~\ref{c:countfield}. Indeed subtract the
linear projection on those measurements from the count.
Its residual has zero covariance with each of them,
so \eqref{e:moderatecost} gives exactly this section
of the cluster set.

\subsection{Volume and category}

Only the line of slope $r_G$ or $r_G\gamma$, respectively,
has zero cost by \eqref{e:rg}. Applying the upper bound
at integer $L$ and summing gives convergence to this
line at almost every point. There is also a dense $G_\delta$
in $K$ on which the cluster set is all of $\cX$. In fact
for each member of a countable base of nonempty open
subsets of $\cX$, a visit by $X_L$ at some integer beyond
any prescribed bound is open relative to $K$ and dense
by the lower estimate in every $O$. The intersection of
these requirements is the indicated set. Its Hausdorff
dimension is two and its packing dimension three locally.
Indeed the dense intersection is nonempty, so $\cX$
itself occurs as a cluster set. Apply Theorem~\ref{t:path}
with the extremal and typical lines. For $\mathcal P_L$
the typical limit is $u\mapsto u\nu$ and the corresponding
residual cluster set is the entire image $\cB\cX$.
\section{A common prediction rate on an open region}\label{s:prescribed}

In the preceding construction the normal observers of any
populated open set realize all the profiles. One can also
make an entire open region agree, including observers with
arbitrary initial velocities. We use the spacetimes of
\cite[Theorem 19.1]{Prescribed}. Their time variable was
chosen to synchronize the transitions across a box. We first
check that the hypotheses for comparing nearby vacuum data
hold in a harmonic chart.

\begin{theorem}\label{t:prescribed}
Take a finite list of digit strings such that in each
\begin{equation}\label{e:irr}
                           Q_{j+1}\le C Q_j^C
\end{equation}
with the denominators in \eqref{e:denom}. There are smooth
vacuum data on a three-torus with disjoint nonempty open
sets of initial positions, one per string. Every particle
and light ray from each open set reads the assigned digits,
and for the strength threshold four
\begin{equation}\label{e:rate-patch}
       \mathscr N_z(Y)=\max\{j:Q_j^2\le Y\}+O(1).
\end{equation}
With one string the starting volume fraction can be
arbitrarily close to one. Only the identity preserves
the conformal structure even locally on the union of the
oscillatory regions. All sufficiently small changes of
the data still exclude nonzero global conformal Killing
fields.

On a compact set of these marks the lower estimate holds
uniformly. For each $M>0$ and any finite Borel measure on
the set, one change of size less than $e^{-Y}$ realizes
the upper estimate, with constant allowed to depend on $M$,
and gives a Kasner end except for a fraction at most
$e^{-MY}$ of the mass. A prescribed finite list of marks
can be treated without exception.
\end{theorem}

\subsection{A frame through the exchanges of axes}

In the following estimates the reference is \cite{Prescribed}.
Write $s$ for the time there, $d=e^L$ for the volume
relative to the fixed label density $\alpha$, and $\nu d$
for the lapse. Initially scale the orthonormal frame by
$d$, so the speed matrix in this unit is
$\mathbb D=d\Omega^{-t}$. Let $\mathsf B$ denote a bound
$\exp((\log s)^C)$ with the exponent allowed to depend on
the derivative order. Let $E$ denote $O(e^{-c s^\eta})$
for some $\eta>0$ which may decrease.

The sum $P_2$ of the two least depths in Lemma 4.1 there
satisfies $P_2\ge c s^\eta$. Indeed at a collision
$P_2\gtrsim R_1 q_{j-1}q_{j-2}$ and on the flight
$\sqrt s\le R_{j+1}$ by (4.16), (4.17) and their proof.
The $q_j$ there are denominators of $[d_1;\ldots,d_j]$
and are comparable to $Q_j$ for a fixed string. Use
$R_j\asymp R_1 q_j^2$, monotonicity of $P_2$ and
\eqref{e:irr}. In particular these strings are admissible
for the construction there.

We record the estimates used from (5.2), Theorem 8.4 and
Lemmas 9.1 and 9.2 on fixed inner boxes. The lapse factor
$\nu$ is bounded above and below by positive constants.
It and $L$ cost $\mathsf B$ through every fixed derivative
order. For $L$ in a multiple window one uses the determinant
of the block or the complex estimate of Lemma 9.2.
Let $U$ be the second fundamental form in orthonormal
components multiplied by $d$ and put $h=-\tr U$.
We have $h\to0$ and $U+hI\ge0$ late. Indeed the free
velocities have negative pair sums with reciprocals
bounded by $\mathsf B$. An exchange of axes preserves
the spectrum in the model. During a curvature transition
the three velocities interpolate affinely between the
two free triples in the principal order. The errors are
smaller than every fixed inverse quasipolynomial.

In the triangular frame $\mathbb D$ and all its fixed
derivatives are $O(e^{-cP_2})$, as are the scaled brackets
apart from the $23$ bracket in direction one,
$c_{\rm B}=e^{2\ell_1}Q$ in the notation there, and its
negative. On the gaps and single windows the triangular
variables and derivatives cost $\mathsf B$. In a multiple
window, either a pair $X,Z$ or a reversal of three axes,
$P_2\asymp\rho=\sqrt s$. The triangular change at a
fixed order may cost $\exp(C\theta)$ with
$\theta=\rho\exp(-10(\log\log\rho)^2)=o(P_2)$.
This still preserves the exponential estimates but is
too large for a bound by $\mathsf B$.

Let $O$ take triangular components to Fermi components,
$K=OUO^t$, $v=Oe_1$. By (9.1) there, writing $T(U)$ for
the upper triangular matrix with the diagonal of $U$
and twice its strict upper part,
\begin{equation}\label{e:rate-fermi}
  O_s=-\nu O(T(U)-U),\qquad
       K_s=\nu c_{\rm B}^2(I/2-vv^t)+O(e^{-cP_2}).
\end{equation}
We claim that $K$, the Fermi brackets and $\mathbb D\log d$
in this frame cost $\mathsf B$ through every fixed spatial
and time order.

First spatial differentiation of the rotation equation
gives the rough bound $e^{o(P_2)}$ by induction. The top
order coefficient is skew and one uses monotonicity of
$P_2$ and $\log s=o(P_2)$. Thus the error in the second
equation retains its exponential bound. So do the terms
in the brackets differentiating $O$, since these contain
a speed row.

On the gaps and single windows together, the spatial
derivatives of $O$ of each order are controlled by their
values at entry plus the integral of $\mathsf B$ times
lower orders, again by skew symmetry. In a reversal
$c_{\rm B}$ is exponentially small with derivatives because
all three logarithmic scales are negative of order $\rho$.
In a pair $X,Z$ the mixed entries $U_{12},U_{13}$ are
$O(e^{-cP_2})$ through fixed orders by the triangular
formula in \articlelink{Section 9.1}{\cite[Section 9.1]{Prescribed}} and the gap between the first scale
and the other two. Thus $v_s$ is exponentially small,
whereas $c_{\rm B}$ with its derivatives costs $\mathsf B$
by the scalar transition formula of \articlelink{Lemma 9.2}{\cite[Lemma 9.2]{Prescribed}}. In either
kind of multiple window \eqref{e:rate-fermi} bounds the
derivatives of $K$ in terms of those of $O$ at entry.

At exit the derivatives of the triangular $U$ again cost
$\mathsf B$, and its spectral gaps have inverses of this
size by the free endpoint estimates. In differentiating
$K=OUO^t$ to order $a$ recover the skew part of
$(\partial^a O)O^t$ by inverting the commutator with $K$,
which costs at most a constant times the inverse gap.
The symmetric part is known from lower orders by
orthogonality. With lower orders controlled, the estimate
at order $a$ thus multiplies the entry bound by at most
$\mathsf B$ and adds at most $\mathsf B$. By Lemma 5.1
there are only $O(\log s)$ multiple windows. Combining
the intervening intervals by integration gives
$\mathsf B$ at every exit by induction on $a$.
Inside the windows the preceding argument controls
$K$ and $c_{\rm B}vv^t$, the latter giving the dual
bracket matrix up to exponential errors. For time
derivatives use \eqref{e:rate-fermi} and the same estimates
on $c_{\rm B}$ and $v_s$ in the respective windows.
This proves the claim. In the rest of the proof $\mathbb D$
denotes the rotated rows, still $O(e^{-cP_2})$ with all
fixed derivatives.

\subsection{A harmonic chart on the box}

Solve the scalar wave equation for $t$ with $t=s_0$,
$t_s=\nu$ on a sufficiently late section $s=s_0$. Put
\[
             P=t_s/\nu,\qquad Q=\mathbb D t,\qquad
                           G_F=K+h I .
\]
With the original label density the equations are
\begin{equation}\label{e:wave}
   P_s=\Div_\alpha(\nu\mathbb D^t Q),\qquad
   Q_s=-\nu G_F Q+\nu\mathbb D P+P\mathbb D\nu .
\end{equation}
Indeed the spacetime density is $\nu\alpha d^2$ and
$(\mathbb D)_s=-\nu G_F\mathbb D$. Use boxes retreating
faster than light. A fixed interior box remains since
the tail integral of the speed is $E$.

In the symmetric energies for $\alpha\,\dd x$ the boundary
flux is favorable and the highest order term $-\nu G_F$
is nonpositive. Commutators of the principal part at the
same order have coefficients $E$, and the remaining terms
are bounded by $\mathsf B$ times lower orders. Thus by
integration and induction every energy of fixed order
is bounded by $\mathsf B$, uniformly for $s_0$ sufficiently
late. On a smaller box embed and integrate $t_s$ to obtain
the same derivative bounds for $t$. The definition of $Q$
and the first equation now give $Q,P_s=E$ through fixed
spatial orders, and \eqref{e:wave} gives the time orders.
Consequently $|P-1|\le C e^{-c s_0^\eta}$ and $t\asymp s$.

Write $\Lambda=(P^2-|Q|^2)^{1/2}$. The new lapse is
$d/\Lambda$, and the unit normal is
$(P n-Q_i e_i)/\Lambda$ with $n,e_i$ the old frame.
The normal speed in $s$ coordinates is
$-\nu\mathbb D^t Q/P$, with all fixed spatial derivatives
$E$. Transport the labels by this flow. Both the relabeling
and its inverse have bounded derivatives of fixed orders
and conversion to fixed $t$ costs $\mathsf B$ by implicit
differentiation. Apply the Lorentz boost to the new normal.
Its difference from the identity is $E$. The new speed
rows are $E$ and the scaled second fundamental form and
brackets are the old ones divided by $\Lambda$ up to $E$,
at every fixed order. Indeed in computing $d\nabla$ one
uses only $K$, the old scaled brackets,
$\mathbb D\log(\nu d)$ and derivatives in
$\nu^{-1}\partial_s,\mathbb D$. The new scaled lapse
gradient is $E$. The spatial rotation rate of the boosted
frame in the new time is $E$ since the old frame was
Fermi. Integrating this skew rotation recovers a Fermi
frame with the same quasipolynomial bounds.

This proves Definition~\ref{d:rate-regular} with $L(t)=t^\beta$
for small $\beta>0$ and with an arbitrarily small positive
width exponent. Indeed the speed rows and their derivatives
are exponentially small in a power of $t$ and the other
fields have quasipolynomial derivative bounds. The remaining
travel distance satisfies the same exponential bound.
All statements hold uniformly on compact interior
populations, including continuity of the limiting labels.
We also have \eqref{e:sumsize}. In the triangular frame
the norm of $\Omega$ is bounded by $\mathsf B$ off the
multiple windows and by $e^{C\theta}$ on them, by the
scale estimates in the proof of Lemma 9.1 there.
Pulling back to fixed $t$ increases the bound by at most
a constant. Indeed the old spatial coordinates have
bounded derivatives in the new labels there, since the
normal speed is $E$, and the time contribution to the
induced metric is nonpositive. Now $m\gtrsim P_2$ and
$\theta=o(P_2/(\log s)^A)$ for every fixed $A$ on the
multiple windows.

\subsection{Predictions on the prescribed regions}

The negative crossings with the test at strength four
give the assigned digits by \cite[Section 9.3]{Prescribed}.
At the last negative crossing of era $j$,
\[
                           V\asymp Q_j^2
\]
by (16.3) there. Uniform constants follow also from the
bounds on the sum of the two depths at the last hit and
(9.4) there. In the harmonic chart $V=T+O(\log t)$
and $T$ is increasing, so the count before first reaching
$Y$ differs by a bounded amount from that in
\eqref{e:rate-patch}. In particular the limit in
\eqref{e:depthlimit} is positive and the profile
\eqref{e:longshape} applies when there are unbounded digits.
Further, by \eqref{e:irr} every large
$[X,X^D]$ contains such an ending for $D$ sufficiently
large. The tube exponent can be taken smaller than $1/D$.

Use a common late section on each box. Compact starting
sets have the causal margins of \cite[Section 19]{Prescribed}.
The necessary closed discs extend together to a Cauchy
surface, as in \articlelink{\cite[Section 16]{Terminal}}{Section~\ref{s:common}}. The protected
regions of distinct boxes are separated, and within each
box the travel estimate keeps any connecting causal
segment in the same time chart. One can extend the wave
data from these discs to the surface. Thus the common
chart hypotheses hold without a loss of marks.
\articlelink{Proposition 17.1, Theorems 27.1 and 30.1 and Proposition
31.1 of \cite{Terminal}}{Proposition~\ref{p:horizon}, Theorems~\ref{t:finite} and \ref{t:adaptive} and Proposition~\ref{p:nogrid}} give \eqref{e:rate-patch} and the
claims about simultaneous changes. The finite part from
launch is preserved by compactness and transversality.

Local conformal rigidity is part of the construction in
\cite[Theorems 12.3 and 19.1]{Prescribed}. To see persistence
of the absence of a global infinitesimal symmetry, work in
a fixed regular ball of that region. For a conformal
Killing field $\mathcal L_X\g=2\psi\g$, the infinitesimal
conformal change of the Ricci tensor gives
$\nabla^2\psi=0$ in vacuum by taking the trace and
substituting back. Commuting derivatives of the conformal
Killing equation expresses $\nabla^2 X$ in curvature times
$X$ and the gradient of $\psi$. Thus the tuple
$(X,\nabla_{[a}X_{b]},\psi,\nabla\psi)$ obeys a linear
transport system. A nonzero global solution on a connected
development has a nonzero tuple at the center of the ball.
If such solutions existed on arbitrarily nearby data,
normalize there and pass to a subsequence. Transport on
radial segments and finite time stability give a nonzero
solution in the reference ball, a contradiction. This
completes the proof of Theorem~\ref{t:prescribed}.

We first prescribe the number of eras. We then include
the counts of all words and the corresponding distributions
of the scale factors.

\begin{corollary}\label{c:open}
For any finite list of nondecreasing $r_*$-Lipschitz
functions $f$ on $[0,\infty)$ starting at zero one can
choose the regions so that on each of them
\[
                \mathscr N_z(e^T)=f(T)+O(\log(2+T))
\]
for every particle and light ray, with its assigned $f$.
Among the histories satisfying \eqref{e:irr}, a bounded
error is possible precisely when there is an $A>1$ with
\begin{equation}\label{e:gain-on-dilations}
                   f(AT)-f(T)\ge1
             \qquad\text{for all sufficiently large }T .
\end{equation}
\end{corollary}

\begin{proof}
Use the height
\[
      T_j=2\log(Q_j+\varphi^{-1}Q_{j-1}),\qquad
                       Q_{-1}=0,\quad Q_0=1 .
\]
It differs from $2\log Q_j$ by a bounded amount. With the
first $j-1$ digits fixed, the candidate height $T_j(d)$
for digit $d$ satisfies
\[
 T_j(1)=T_{j-1}+1/r_*,\qquad
 0<T_j(d+1)-T_j(d)
   =2\log\left(1+\frac1{d+\varphi^{-1}+Q_{j-2}/Q_{j-1}}\right)
   \le1/r_* .
\]
Thus the count in \eqref{e:rate-patch} at $Y=e^T$ is
$\max\{j:T_j\le T\}+O(1)$.

Suppose \eqref{e:gain-on-dilations} holds. At each step
take the least digit with $f(T_j(d))\ge j$. Such a digit
exists since $f$ is unbounded. The two height bounds and
the Lipschitz condition give $j\le f(T_j)\le j+1$ by
induction. Moreover $f(AT_{j-1})\ge j$ eventually, so
$T_j\le AT_{j-1}+1/r_*$. This gives \eqref{e:irr} and
the bounded error by Theorem~\ref{t:prescribed}.

Conversely \eqref{e:irr} gives $T_{j+1}\le B T_j$
eventually for some $B>1$. The count of these heights
therefore increases by at least one from $T$ to $BT$.
Taking a fixed number of such steps absorbs any bounded
error and gives \eqref{e:gain-on-dilations}. It also shows
that for $f=0$ the error must be at least of order $\log T$.

For general $f$ apply the construction to
\[
            \int_0^T\max\{f'(s),r_* /(1+s)\}\,\dd s .
\]
This function satisfies \eqref{e:gain-on-dilations} for
any $A>e^{1/r_*}$ and exceeds $f(T)$ by at most
$r_*\log(1+T)$. The constructions in the different regions
are independent.
\end{proof}

\subsection{Prescribing the history at a given precision}

For $G$ starting at zero on $[0,\infty)$ with secant slopes
in $\mathfrak M$, put $f(T)=r(G(T))$. Let $Y_z(T)$ count
all words cyclically in the first $\mathscr N_z(e^T)$
digits. Write $\eta_*$ for the measure of mass $r_*$
on the sequence of ones.

\begin{theorem}\label{t:openwords}
On the open region of Theorem~\ref{t:prescribed} one can
arrange for every particle and light ray that
\begin{equation}\label{e:wordtracking}
        Y_z(T)=G(T)+o(T),\qquad
        \mathscr N_z(e^T)=f(T)+O(\log(2+T)).
\end{equation}
The logarithmic time profiles then approach $\cB G_L$.
In particular every cluster set in
Theorem~\ref{t:wordclusters} can be common to all these
observers. Under \eqref{e:gain-on-dilations} one can
replace the logarithmic error by $o(\omega(T))$ for any
prescribed $\omega(T)\to\infty$.

When $f(T)=rT$, $r>0$, a bounded error in this count
is possible precisely when
\begin{equation}\label{e:uniformwordheight}
          \sup_v\big| b(v)-|v|/r\big|<\infty ,
\end{equation}
where $v$ ranges over the words of positive mass for at
least one cluster point of $G(T)/T$.
More generally on any regular tail with \eqref{e:rate-margin},
$Y_z(T)=G(T)+o(T)$ and $\mathscr N_z(e^T)=rT+O(1)$,
condition \eqref{e:uniformwordheight} is equivalent
to $Z_j=Q_j^{2+o(1)}$.
\end{theorem}

\begin{proof}
Use the corrected heights $T_j$ of Corollary~\ref{c:open}.
By \eqref{e:rate-patch} and \eqref{e:cyclic} a bounded
error suffices in passing between the two counts of
eras, and hence between the two vectors of word counts.
The assertion on time follows from
Theorem~\ref{t:phaselaw}, using uniform continuity on
$\mathfrak M$ as in Lemma~\ref{l:phaseprofile}.

\smallskip
\noindent\textit{A diverging allowance.}
Assume \eqref{e:gain-on-dilations}. Otherwise replace
$G'$ by $(T G'+\eta_*)/(1+T)$, changing $G$ and $f$ by
$O(\log(2+T))$ and giving the condition. In this case
use $\omega(T)=\log(2+T)$. We can take $\omega$
nondecreasing by taking a tail infimum. Let $A_j$
be the first height with $f(A_j)=j$. Then
$A_{j+1}-A_j\ge c_*=1/r_*$ and $A_{j+1}=O(A_j)$
eventually. Given $T_j\le A_j$, the largest digit
with $T_{j+1}\le A_{j+1}$ leaves a deficit at most
$c_*$ by the bounds in Corollary~\ref{c:open}.

Starting at digit count $m$ with $0\le A_m-T_m\le c_*$,
take a block of $l$ digits where $l\to\infty$ sufficiently
slowly that $l\le\log m$ and $l=o(\omega(c_*m/2))$.
Use single digits of the preceding rule initially.
Write
\[
   B=A_{m+l}-A_m,\qquad \eta=\frac{G(A_{m+l})-G(A_m)}B,
                         \qquad r=r(\eta)=l/B .
\]
We choose the block $v$ with
$M_v=B\eta+o(B)$ and finish it with the same deficit bound.

Let $\delta=\delta_l\to0$ so slowly that $l\delta^2\to\infty$
and the errors in \eqref{e:catalog} for lengths at least
$l/2$ are at most $\delta^5$. If $r<\delta$ use the single
digit rule throughout, since the count error is at most
$2l=o(B)$. If $r>r_*-\delta$ take $l-1$ ones and apply
the rule to the last digit. This works since $\eta$ tends
uniformly to $\eta_*$ in this case by compactness and
uniqueness at the endpoint.

Otherwise reserve $k=\lceil\delta l\rceil$ digits.
Take a word $w$ of length $l-k$ from \eqref{e:catalog}
for $\eta$. Its height is $(1+o(1))B$ and leaves room
for $k$ ones, since
\[
      B-k c_* -\frac{l-k}{r-\delta^5}
        \ge k(1/r-c_*)-C l\delta^3\longrightarrow\infty .
\]
Indeed the increase in corrected height costs $b(w)+O(1)$
by \eqref{e:join}. Append $k-1$ ones and choose the final
digit by the rule. The count estimate follows by
\eqref{e:cyclic}. In the last two cases the whole height
increase is $O(l/\delta)=o(m)$, so \eqref{e:irr} holds.
In the first case use $A_{j+1}=O(A_j)$.

Summing the count estimates gives the required $o(T)$
at block ends. Within a block the scalar count and $f$
differ by $O(l+1)$, since each runs between $m-O(1)$
and $m+l+O(1)$. This also bounds the norm of each
vector increment and proves \eqref{e:wordtracking}
with the stated improvement.

\smallskip
\noindent\textit{Bounded allowance.}
For $f(T)=rT$ a bounded error forces $T_j=j/r+O(1)$.
By \eqref{e:join} the bound in \eqref{e:uniformwordheight}
then holds on every block of the record. Each word in
the stated range occurs there, since reading cyclically
changes its count by a bounded amount.

Conversely suppose \eqref{e:uniformwordheight} holds.
If $r=r_*$ take all ones. Otherwise the allowed words
in that condition use a bounded alphabet. Appending any
one of them changes $T_j-j/r$ by a bounded amount, also
at each intermediate index since all prefixes are allowed.
After each block we can restore the discrepancy to
$[-c_*,0]$ in a bounded number of digits. While it is
positive use ones, reducing it by $1/r-c_*>0$ per step,
then apply the single digit rule with $A_j=j/r$.
The digits used for correction are bounded.

To select the blocks divide the digit indices from $n$
to $2n$, $n$ dyadic, into $k$ nearly equal intervals.
For fixed $k$ the probability
\[
              \frac{G(j/r)-G(i/r)}{j-i}
\]
on each interval from $i$ to $j$ approaches the set
of invariant probabilities supported on the allowed
words. Indeed every limit is dominated by a bounded
multiple of a cluster point of $G(T)/T$.
Thus we can approximate its $k$-digit law within $1/k$
in total variation by that of such a probability.
Use a list of allowed $k$-blocks with these proportions
rounded to a common denominator depending only on $k$,
with further error at most $1/k$. Repeat the list with
the indicated corrections and use single digits of the
rule for any remainder shorter than a full corrected list.
Take $k\to\infty$ so slowly that the approximation holds
and the list length in digits is $o(n/k)$.

For each fixed test word of length $h$ the boundaries
and corrections cost $O(h+1)$ positions per block.
Stationarity therefore gives the prescribed increments
up to $o(n/k)$ on each interval. The same holds in norm
by summability of its weights. Summing and allowing
$O(n/k)$ inside an interval gives the target $G$ up to
$o(T)$ everywhere, since $T_j=j/r+O(1)$.

\smallskip
\noindent\textit{The obstruction on general tails.}
By \eqref{e:comparison} the bounded count error gives
$\log Z_j=j/r+O(1)$. Thus the digits are bounded by
Theorem~\ref{t:holder}. Each word $v$ in the stated
range occurs arbitrarily late, so \eqref{e:orderloss}
applied at those occurrences gives
$b(v)\le |v|/r+C$ with a common $C$. Indeed take the
starting index to infinity at fixed word length.

On this finite alphabet $\chi$ is continuous. Hence
$Z_j=Q_j^{2+o(1)}$ is equivalent to $\chi(\eta)=1$
for every cluster point $\eta$, by applying
$\chi(M_p)=b(p)+O(1)$ to the prefixes at $T=\log Z_j$
and between successive such levels. The two-sided bound
in \eqref{e:uniformwordheight} gives $\chi(\eta)=1$
by \eqref{e:wordheight}. Conversely on the support of
any such $\eta$ take $\phi=2\log U-1/r$ and let $H$
be the supremum of its forward partial sums including
the empty sum. We have $0\le H\le C+2\log2$ by the
upper bound just proved. For the shift $\sigma$,
$H\ge\phi+H\circ\sigma$, with equality almost everywhere
since $\int\phi\,\dd\eta=0$. Telescoping now gives the
common lower bound on all partial sums almost everywhere
and hence on all words of positive mass by \eqref{e:denom}.
\end{proof}

For example the law $\mu_r$ selected by volume in
Corollary~\ref{c:conditionalphase} can be prescribed
at any interior rate $r$ with arbitrarily slowly growing
count error. A bounded error is impossible for that law,
since \eqref{e:predictiongibbs} gives positive mass to
every digit.
\contentspart{Finite accuracy on the balls of oscillatory data}
\section{Finite accuracy at a datum in a derivative ball}\label{s:ballaccuracy}

We now apply the fixed mark estimates to the derivative balls.
Take a datum from the spectral ball of Theorem~\ref{t:spectral-main},
the ordinary analytic ball of Section~\ref{s:analyticball}
or any of the balls of Theorem~\ref{t:clock-balls}. We
also allow the compact families of Theorem~\ref{t:analytic-normals},
so the result holds almost surely after an arbitrarily
small perturbation in each ordinary ball.
Measure the distance to \emph{any} smooth vacuum datum in
$H^l\times H^{l-1}$, for a sufficiently large fixed $l$ in
a fixed atlas. We may require the original constant mean
curvature. Keep the mark in \eqref{e:ending-marks}, including
the zero covector for a normal. In this comparison the
perturbed datum need not be in spatial harmonic coordinates.

Count the transverse negative crossings with strength
$\cA>4$ as era ends. As in Section~\ref{s:predictionrates},
require a regular finite reading, stopping on a missing
digit, a threshold tie or a loss of transversality. Begin in
a free interval with strict margins, at fixed elapsed proper
time or affine parameter on each of finitely many pieces.
Discard the first incomplete era and restore the fixed index
offset on the reference record. A finite earlier part of the
two crossing record can also be required. Write $L_\delta(z)$
for the last complete era guaranteed at $z$ for \emph{all}
perturbations of size less than $\delta$. Put
\begin{equation}\label{e:denominator-stop}
 Y=\log(1/\delta),\quad
 J_z^0(Y)=\max\{j:q_j^2\le Y\},\qquad
 q_0=0,\quad q_1=1,\quad q_{j+1}=d_{j+1}q_j+q_{j-1}.
\end{equation}

\begin{theorem}\label{t:ballaccuracy}
For every such datum one can fix
compact launch sets for the normals and for both masses in
the prescribed annuli, still of relative volume greater
than $1-\epsilon$, such that uniformly on them
\begin{equation}\label{e:ballaccuracy}
                 |L_\delta(z)-J_z^0(Y)|\le C
\end{equation}
for all sufficiently small $\delta$. The lower count
includes the exponential comparison of the crossing
readings. Given $M>0$ one can choose a probability law of
finite support on smooth vacuum perturbations of size less
than $\delta$ such that each mark has probability at least
$1-\delta^M$ of at most $J_z^0(Y)+C_M$ ends followed by
a single nonflat Kasner asymptote. Thus given any finite
Borel measure on each set, one perturbation gives this
conclusion apart from relative mass $O_M(\delta^M)$ on
each set.
\end{theorem}

\begin{proof}
We first check regularity, including also the histories
with arbitrarily long waits of Theorem~\ref{t:ordinary-balls}.
In physical labels about a retained
oscillatory endpoint $o$ take $P\asymp\sqrt t$. On the ball
of radius $\exp(-P^{0.7})$, the Fermi variables of
Definition~\ref{d:regular} satisfy, for each fixed spatial
order $i$,
\[
 |\partial^i D|\le C_i e^{-P^{0.75}},\qquad |W|\le C,\qquad
 |\partial^i W|\le C_i e^{P^{0.6}}\quad(i>0).
\]
Indeed use the inner disks of \eqref{e:narrow-width} in
Proposition~\ref{p:real-dichotomy}. Each fixed derivative
costs a fixed power of the inverse width. The Fermi
rotation can be carried from the preceding window, adding
the previous width losses. The later changes in
\eqref{e:narrow-cost} are summable after these costs. The
real travel margins contain the stated ball and the
approaching geodesic. For the analytic ball use the
polynomial widths of Section~\ref{s:analyticcentres}.
For the spectral ball, $R$ differs from $P$ by at most
powers of $1+\log P$. Apply \eqref{e:low_frame} through
each fixed order using \eqref{e:rough_prefix} and the
inactive factors of \eqref{e:slab}. The derivative costs
have logarithms $O_i(R^{1/3})$ and the speeds retain
the exponential in \eqref{e:terminal}. With $L=t^{0.36}$
and radius $e^{-L^{0.99}}$ we obtain \eqref{e:ending-tube}.
Even the optical ball of radius $\exp(t^{0.1})$ stays inside, by
integrating the speed bound up to first exit. Each positive
order optical word retains at least one factor $D$ after
expansion. Thus \eqref{e:slices} holds. On era $j$ put
$D_j=(q_j+q_{j-1}x_j)^2$ as in \eqref{e:dual}. The
pulse estimate gives
\[
     -\tr k\le C(1+d_j)^2/(rD_j)+o(1)\longrightarrow0
\]
by $D_j\ge2^{j-2}$ and $d_j\le C(1+j)^2$. In particular
Theorem~\ref{t:phase} already gives one sequence converging
smoothly with unchanged mean curvature on which almost
every retained phase mark of both masses eventually has
a single Kasner end.

Let $V_j^-$ be the value of $V$ at the last negative
crossing of era $j$. In Theorems~\ref{t:clock-balls}
and \ref{t:analytic-normals},
\eqref{e:speed-polygon}, \eqref{e:observer-depths}
and \eqref{e:ending_depths} give
\begin{equation}\label{e:strongdepth}
 V_j^- =a_\infty q_j^2(1+x_jy_j)
          \left(\frac{y_j}{1+x_j}+1-y_j\right)
                             +O_r(e^{C_r\sqrt{1+j}}).
\end{equation}
For the spectral ball use \eqref{e:two_depth_clocks},
\eqref{e:limit_polygon} and \eqref{e:ending_depths}
with error $O(\cB)$ in \eqref{e:strongdepth}.
For the analytic ball \eqref{e:analytic-clocks} gives
$B_j\asymp G_jq_j^2\asymp q_j^2$ at late endings since
$H$ is bounded above and away from zero. Moving from the centre to either
crossing costs at most a polynomial in $j$ in the volume
depth by the phase locations and the slope bound.
Thus throughout we have $V_j^-\asymp q_j^2$ and
consecutive depths have ratio at most $C(2+j)^4$.
Since $\log V_j^-\ge cj-C$, the first such crossing beyond
$X$ is below $X^D$ for every fixed $D>1$ and large $X$.
The threshold is strict by \eqref{e:ending-read} and the
inverse polynomial margins about $u=2$.

Apply Proposition~\ref{p:common} and impose \eqref{e:grid}
on the sum of the normalized launch volumes, allowing
arbitrarily small loss from each. Take compact subsets
with strict finite initial margins. Changing the wave
clock changes the negative log speed by bounded amounts
and preserves the scalar $V$. With the resulting tube
exponent $\theta<1$, choose $D>1$ with $\theta D<1$.
Theorem~\ref{t:adaptive} and Corollary~\ref{c:list} now
apply, including the option of retaining the mean curvature.

To compare $J_z(Y)$ there with \eqref{e:denominator-stop},
the earlier crossings have $q_j^2\le C Y$ by
\eqref{e:strongdepth}. At later crossings $q_j^2\ge cY$,
since $V=T+O(\log t)$ along the tail by
Section~\ref{s:records} and $T$ is increasing with a
positive power lower bound. Thus no monotonicity of $V$
is needed. Use $q_{j+2}\ge2q_j$ to bound the index
difference. The earlier finite part persists by continuous
dependence, and the errors of Proposition~\ref{p:horizon}
are smaller than the threshold margins. For the upper
count use the bound on all crossings of strength at least
four, normalizing and adding the given measures. For a
single mark take a unit atom.
\end{proof}

There is also a one-sided conclusion for the whole of
Theorem~\ref{t:ordinary-balls}. Even with arbitrarily long
waits, $V_j^-\ge c_r q_j^2$ at late endings. Indeed the
comparison before \eqref{e:delay-depth} bounds $d_i+e_i$
below by a fixed multiple of the unshifted sum, at least
$c_r q_j^2$ at the last passage by \eqref{e:ending_depths}.
The three exterior product bounds there give
\[
        |\det\theta|^2\le D_{12}D_{13}D_{23}
                                \le e^{-2(d_i+e_i)} .
\]
Passing to the pulse and the crossing as for
\eqref{e:ending-volume} costs $O_r(1+\log t_i)$ in volume
and curvature logarithms, absorbed by \eqref{e:delay-depth}.
Thus $J_z(Y)\le J_z^0(Y)+O(1)$. For any fixed finite set
of retained marks Theorem~\ref{t:finite} gives this upper
count simultaneously, also at prescribed mean curvature.
For the normals with unrestricted perturbations the
finite law and measure conclusion above follow from
Theorem~\ref{t:fields} and Corollary~\ref{c:list}. The
threshold margins in both applications follow from the
inverse polynomial digit margins and $j=O_r(1+\log t_i)$.
\section{How many eras a given fraction can predict}\label{s:reliability}

Use normalized launch volume on any one of the fixed sets
of Theorem~\ref{t:ballaccuracy}, or on a fixed measurable
part of positive volume. In addition to $r_j$ consider the
distance $r_j^B$ in \eqref{e:ordinary-distance} for a single
bit per digit. Let $\rho_j$ be the supremal open radius in
the data guaranteeing $j$ complete eras at the sampled
mark, capped at a fixed small constant. Write
$t=\log Y$, $h=\hg$ and $\sigma=\sigma_{\rm G}$ of
\eqref{e:variance}.

\begin{theorem}\label{t:reliability}
For sufficiently large $j,Y$ and all $s\ge0$, with
$L=L_\delta(z)$,
\begin{equation}\label{e:accuracy-tail}
 \begin{split}
 \Pr\{|\log\log(1/\rho_j)+\log r_j|>s\}&\le C e^{-cs},\\
 \Pr\{|\log(Yr_L)|>s\}&\le C e^{-cs}.
 \end{split}
\end{equation}
One may use $r^B$ in either line, either clock $s_j,C_j$
in place of $-\log r_j$ in the first, and $J_z^0(Y)$ in
place of $L$ in the second.

Let $N_\eta(\delta)$ be the greatest number of complete
digits reproduced by a fraction at least $\eta\in(0,1)$ of
these launches for every admissible perturbation. One may
compare at fixed marks or choose for each perturbation a
smooth diffeomorphism of the launch space within any
prescribed $o(1)$ of the identity in $C^1$, optionally
symplectic in phase space. With $\Phi$ the standard normal
distribution function,
\begin{equation}\label{e:population-quantile}
 N_\eta(\delta)=\frac{t}{h}
       +\frac{\sigma}{h^{3/2}}\Phi^{-1}(1-\eta)\sqrt t
                                                +o(\sqrt t).
\end{equation}

Count also the passages $D(k)=\sum_{i\le k}d_i$ in the
$k$ reproduced complete digits. Write $n=\lfloor t/h\rfloor$
and
\[
  b_n=\int a_1\one_{\{a_1\le n\}}\,\dd\gauss
      =\frac{\log(n+1)-n\log(1+1/(n+1))}{\log2}.
\]
Let $Z$ denote the stable variable of \eqref{e:stable}.
For $u,w\in\mathbb R$ the supremum of the fractions
guaranteed both $n+u\sqrt n$ eras and $n(b_n+w)$
passages tends to
\begin{equation}\label{e:joint-guarantee}
              (1-\Phi(hu/\sigma))\Pr\{Z>w\}.
\end{equation}
In particular the passage count guaranteed to a fraction
$\eta$ is $n(b_n+w_\eta)+o(n)$ with $\Pr\{Z>w_\eta\}=\eta$.
Both population laws hold also for the spatial harmonic
representatives at fixed mean curvature.
\end{theorem}

\begin{proof}
We use completed measures. For given digits and starting
piece, successful finite readings are Borel in the mark and
the smooth datum, by continuous dependence through a short
extension past the last transverse crossing. Existence of
a failure in an open ball is a projection of a Borel set
in the product with the separable space of smooth
constraint data, hence universally measurable. For the
distances one may take closures of the individual
cylinder subsets.

Set $S_j=2\log q_j$. Testing \eqref{e:ballaccuracy} at
$Y=q_{j\pm k}^2$ with a fixed sufficiently large integer
$k$ gives
\[
     S_{j-k}\le\log\log(1/\rho_j)\le S_{j+k}.
\]
Each fixed number of increments has a uniform exponential
tail, by $q_{i+1}/q_i\le1+d_{i+1}$ and the conditional
probability bound $C/l^2$ for $d_{i+1}=l$. Such estimates
are first made in Lebesgue angle measure and then transferred
by \eqref{e:angle_box}. The first line follows from
\eqref{e:ordinary-distance}, $e^{-S_j}/2\le w_j\le e^{-S_j}$
and the uniform bounds
\[
                    |s_j-S_j|+|C_j-S_j|\le C_r .
\]
Indeed the two depths at an ending are comparable to
$q_j^2$ by \eqref{e:ending_depths} with \eqref{e:two_depth_clocks}
or \eqref{e:observer-depths}. In the analytic case use
\eqref{e:analytic-clocks} and the estimate
$\mathcal L_j\asymp rD_j$ for normals.

For the random last era put $\nu(t)=\min\{i:S_i>t\}$,
so $J_z^0(Y)=\nu(t)-1$. The stopping cylinders are disjoint.
We have
\begin{equation}\label{e:stopping-excess}
            \Pr\{S_{\nu(t)}-t>u\}\le C e^{-u/2}\qquad(u\ge0).
\end{equation}
Indeed given a prefix with $S_i\le t$ the chance to
exceed $t+u$ next is at most $C e^{-(t+u-S_i)/2}$.
The sum of $e^{-(t-S_i)/2}$ over these $i$ is bounded
pointwise since $S_{i+2}\ge S_i+\log4$. Any fixed number
of further increments preserves an exponential tail.

Increase $k$ so $|L-\nu(t)|\le k$. For the small distance
tail use $r_{\nu(t)+k}$. Except for probability $Ce^{-cs}$
the corresponding $S$ is at most $t+s/2$. In each such
cylinder a disagreement within $e^{-s}/Y$ requires the
angle to lie within $C e^{-s}/Y$ of an endpoint. The
relative length is $O(e^{-s/2})$. Sum on the stopping
partition. For the other tail it suffices to consider the
bit distance and $s\le t+C_0$ by the diameter bound.
Put $m=\nu(t-s/2)$ and $b=\lfloor c_0s\rfloor$ for small
$c_0>0$. Then
\[
                 \Pr\{\nu(t)-k<m+b\}\le Ce^{-cs}.
\]
Indeed remove an overshoot larger than $s/4$ using
\eqref{e:stopping-excess}. The next $b+k$ increments
would have to exceed $s/4$ in sum, and their moment at a
fixed small positive exponential parameter is at most
$C_1^{b+k}$. On the remaining samples $r_L^B>e^s/Y$
implies $r_{m+b}^B>w_m$. Cover the preimage of each
stopping cylinder $I$ by $C|I|^{1-a}$ boxes of diameter
less than $|I|=w_m$, in dimension $a=3$ or $6$. If a
box has such a sample, the next $b$ bits are fixed on
the retained samples in that box and cylinder. Its mass
there is at most $C|I|^a(1-c_B)^b$ by \eqref{e:angle_box}
and one digit of each sign. Sum over boxes and cylinders.

The formula for $b_n$ follows by summing the digit
tails and subtracting $n\gauss\{a_1>n\}$. For any
$j=n+u\sqrt n+O(1)$,
\[
 \left(\frac{S_j-hj}{\sqrt n},\frac{D(n)}n-b_n\right)
             \Longrightarrow (\sigma G,Z),
\]
where $G$ is standard normal and independent of $Z$, by
Theorem~\ref{t:extremes}. The initial digit $d_1=1$ only
shifts the indexing. The event $J_z^0(Y)\ge j$ is
$S_j\le t$. In particular $J_z^0(Y)=n+O_{\mathbb P}(\sqrt n)$.
Replacing $n$ by $J_z^0(Y)+O(1)$ inside $D$ costs
$o_{\mathbb P}(n)$ by the truncation argument of
Corollary~\ref{t:inverse-clock}. The stable variable has
a real analytic density, since by \eqref{e:intensity}
the log modulus of its characteristic function is
$-c|v|$, $c=(\log2)^{-1}\int_0^\infty(1-\cos y)y^{-2}\,\dd y>0$.
Hence its upper quantiles are unique.

Identity matching guarantees the first $J_z^0-C$ digits.
For the converse use the single terminating perturbation
of Theorem~\ref{t:ballaccuracy}. A $C^1$ change tending to
identity sends only $o(1)$ of each fixed measurable starting
piece outside itself, by continuous approximation in $L^1$.
Refine the pieces by the finitely many possibilities for
the discarded initial digits. The Jacobian tends uniformly
to one, so only $o(1)$ of the original marks are sent into
the exceptional set of mass $O_M(\delta^M)$.

Suppose the perturbation at a remaining image mark $z'$
reproduces $k$ digits of $z$. Then $k\le J_{z'}^0+C_M$,
and the unperturbed records at $z,z'$ agree through
$k-C_M-C$, since at least $J_{z'}^0-C$ digits of $z'$
are preserved. Their denominators there coincide, so
$k\le J_z^0+C_M+C$. Thus even with matching the counts
are bounded above in terms of the \emph{original} mark
by $J_z^0+O(1)$ and $D(J_z^0+O(1))$. The joint limit gives
\eqref{e:joint-guarantee}. Testing either marginal on both
sides of its quantile proves \eqref{e:population-quantile}
and the passage formula.

For the upper bound in harmonic coordinates preserve the
mean curvature and first use a higher fixed order and
size $\delta^2$. Elliptic dependence of the harmonic
representative makes the resulting error less than
$\delta$ and the change of labels tends to identity.
Use its cotangent lift on phase space. The composition
with the allowed matching still tends to identity, and
$t$ changes by only $\log2$. The lower bound already
includes these representatives. The pointwise upper
bound in \eqref{e:ballaccuracy} uses the original marking.
\end{proof}

\subsection{Changing the accuracy along one history}

At precisions $\delta_j=\exp(-e^{hj})$ put $L_j^*=L_{\delta_j}(z)$.
The next comparison also holds with one sequence of smooth
perturbations chosen in advance, using for $L_j^*$ the
actual number of era ends before a Kasner asymptote. Indeed
the exceptional volumes in Theorem~\ref{t:ballaccuracy} are
summable. Thus we can arrange the same bounded error in
\eqref{e:ballaccuracy} eventually at almost every launch
in all the populations at once.

\begin{corollary}\label{c:prediction-path}
Take any of the readings
\[
 R_j^{\rm obs}=-\log r_j,\quad -\log r_j^B,\quad
        \log\log(1/\rho_j),\quad C_j,\quad s_j .
\]
The paths with values $(R_j^{\rm obs}-hj)/\sqrt n$ and
$-h(L_j^*-j)/\sqrt n$ at $j/n$, interpolated as in
Theorem~\ref{t:extremes}, converge jointly to $\sigma$
times the same Brownian motion. Independently in the limit,
the reference passage count $D(L_n^*)=\sum_{i\le L_n^*}d_i$
obeys \eqref{e:stable} with the same normalization and
centring as for $n$ complete eras. One can set the readings
and counts to zero at any exceptional initial indices.

For the guaranteed count put $H_i=\log\log(1/\rho_i)$,
$K_n(v)=\max(\{i:H_i\le hnv\}\cup\{0\})$ and
$i_n=\min\{i:D(i)\ge nb_n\}$. Jointly, for $0\le v\le1$,
\begin{equation}\label{e:passage-precision}
 \begin{split}
 \frac{D(K_n(v))}{n}-v b_n&\Longrightarrow
 Z(v)=\lim_{\epsilon\downarrow0}\left(
   \sum_{\mathcal P,\,s\le v,\,z>\epsilon} z
                        -\frac{v\log(1/\epsilon)}{\log2}\right),\\
 b_n\left(\frac{\log\log(1/\rho_{i_n})}{hn}-1\right)
            &\Longrightarrow -Z(1).
 \end{split}
\end{equation}
Use the Skorokhod $J_1$ topology for the passage path.
The process $Z(v)$ is independent of the Brownian motion.
Prescribing the passage count changes the scale of the
fluctuations in required precision from $\sqrt n$ to $n/b_n$.
\end{corollary}

\begin{proof}
Almost surely $R_j^{\rm obs}=S_j+O(\log j)$ by the exponential
tails above. Also $i=L_j^*$ satisfies $i=O(j)$ and
$S_i=hj+O(\log j)$, by \eqref{e:ballaccuracy} and
$d_l\le C l^2$. Thus $i/j\to1$ almost surely.
As in Corollary~\ref{t:inverse-clock}, tightness of the
centred paths of $S$ shows that the two paths differ by
$o_{\mathbb P}(1)$ uniformly.
Apply Theorem~\ref{t:extremes} to the angle $U-1$ with
digits $d_2,d_3,\ldots$. The change of upper index in
the passage sum costs $o(n)$ in probability by the
truncation argument of Corollary~\ref{t:inverse-clock},
since $L_n^*-n=O_{\mathbb P}(\sqrt n)$.

To prove \eqref{e:passage-precision} work on $0\le v\le2$,
extending the Poisson intensity to that interval. The
guarantees are nested, so $H_i$ is nondecreasing. By path
tightness through $3n$, $\sup_{i\le3n}|H_i-hi|=O_{\mathbb P}(\sqrt n)$
and hence $\sup_v|K_n(v)-nv|=O_{\mathbb P}(\sqrt n)$. For
fixed $\epsilon>0$ the steps from $d_i>\epsilon n$ occur
at $H_i/(hn)=i/n+o_{\mathbb P}(1)$ uniformly. By
\eqref{e:marks} these steps converge in $J_1$ to the
corresponding Poisson sum. Indeed the limiting finite
list has distinct times away from both endpoints, so a
piecewise linear adjustment aligns its jumps.

For $m=\lfloor\epsilon n\rfloor$ use
$f_m=a_1\one_{\{a_1\le m\}}-b_m$. Its image by $P$ has
Lipschitz norm $O(\log(2+m))$ by \eqref{e:gauss_map}.
As in \eqref{e:variance} a coboundary of this size
leaves a function $g_m$ with $Pg_m=0$ and
$\int g_m^2\,\dd\gauss\le Cm$. The reverse partial sums
through $3n$ are thus a martingale. The square maximal
inequality, subtracting the reverse sums from the total,
gives
\[
 \int\max_{k\le3n}\left|\sum_{0\le i<k}
                 f_m\circ T^i\right|^2\dd\gauss\le C n m .
\]
The same estimate holds under the bounded angle density.
Since $b_n-b_m\to\log(1/\epsilon)/\log2$ and
$b_m\sup_v|K_n(v)/n-v|\to0$ in probability, this
justifies the compensation uniformly as $\epsilon\downarrow0$.
For the Poisson sums the compensated small steps have
expected squared supremum $O(\epsilon)$ by the same
inequality. This proves the first limit.

Finally $v_n=H_{i_n}/(hn)$ is the first time
$D(K_n(v))/n$ reaches $b_n$, hence $v_n\to1$ in probability.
The centred process at $v_n$ and its left limit bracket
$b_n(1-v_n)$. Both converge jointly to $Z(1)$ by
continuity of the limiting path at this fixed time almost
surely. This proves the second limit.
\end{proof}

\subsection{The error in reading an inverse clock}

At the next scale the difference of the two paths has a
distinct law. The displacement in era number is of order
$\sqrt n$. Within this shorter interval a fresh fluctuation
of order $n^{1/4}$ enters the reading. The same effect is
present when inverting either physical clock of
Corollary~\ref{t:inverse-clock}.

\begin{theorem}\label{t:inverse-error}
Take $R_j=R_j^{\rm obs}$ and $I_j=L_j^*$ as in
Corollary~\ref{c:prediction-path}. More generally let the
initial angle have an absolutely continuous law and suppose
almost surely, with $S_j$ twice the log denominator,
\begin{equation}\label{e:inverse-assumptions}
         R_j=S_j+O(\log j),\qquad S_{I_j}=hj+O(\log j).
\end{equation}
This includes the three readings of Theorem~\ref{t:extremes}
paired with either count of Corollary~\ref{t:inverse-clock},
by \eqref{e:log-rates} and \eqref{e:continuous-era}.

For the error $E_j=R_j-hj+h(I_j-j)$, almost surely for
each sign,
\begin{equation}\label{e:prediction-path}
   \limsup_{j\to\infty}
      \frac{\pm E_j}{j^{1/4}(\log j)^{1/2}(\log\log j)^{1/4}}
                          =\frac{2^{1/4}\sigma^{3/2}}{\sqrt h}.
\end{equation}
For its local law fix $v>0$ and put
$m=\lfloor\sqrt n\rfloor$, $j=\lfloor nv\rfloor+\lfloor m u\rfloor$.
Let $\sigma W$ be the limiting Brownian path for
$(S_{\lfloor nv\rfloor}-hnv)/\sqrt n$, and put
$X=-\sigma W(v)/h$. Independently of the large scale limits
take independent two-sided copies $\widehat W,\widehat Z$
of $W$ and of the compensated process in
\eqref{e:passage-precision}, starting at zero with stationary
independent increments. With $D$ the digit sum we have
jointly
\begin{equation}\label{e:local-error-law}
 \begin{split}
  E_j/\sqrt m
       &\Longrightarrow \sigma\big(\widehat W(u)-\widehat W(u+X)\big),\\
  \frac{D(I_j)-D(j)-b_m(I_j-j)}m
       &\Longrightarrow \widehat Z(u+X)-\widehat Z(u).
 \end{split}
\end{equation}
Use linear interpolation and uniform convergence in law on
compact $u$ intervals in the first line. The second holds
at finitely many $u$ and also in $J_1$ if $I_j$ is
nondecreasing, as for the guaranteed count. At finitely
many distinct $v$ use independent pairs of local processes.
In particular the first error at a fixed $u$ is conditionally
Gaussian in the limit, with variance $\sigma^2|X|$.
\end{theorem}

\begin{proof}
Put $F_j=S_j-hj$. Up to a uniformly bounded error each
increment $F_{i+k}-F_i$ equals both the centred sum of
$f=-2\log x-h$ on the corresponding block and the centred
logarithm of the inverse width for that block alone.
Use the chain rule in \eqref{e:spectral-width}. Thus the
increment can always be tested using only the $k$ digits
at a bounded cost in the threshold.

\subsection*{Moderate deviations}
Work first under $\gauss$. For the function $g$ in
\eqref{e:variance}, $P(g^2)$ is Lipschitz. Indeed on
the branch $1/(i+x)$ the function $g$ has size
$O(\log(2+i))$ and bounded Lipschitz constant.
Consequently $c=\sum_{l\ge1}P^l(g^2-\sigma^2)$ is bounded.
With $\phi_z=1+z^2 c/2$, for small real $z$,
\[
          P(e^{zg}\phi_z)/\phi_z
              =1+\sigma^2 z^2/2+O(|z|^3)
\]
uniformly, by $Pg=0$ and the summable exponential moment
used in Theorem~\ref{t:extremes}. Iteration, using positivity
and the bounded coboundary, gives for $Y=F_{i+k}-F_i$
\[
      \log\mathbb E e^{zY}
          = k\sigma^2 z^2/2+O(k|z|^3+|z|).
\]
Thus uniformly in $i$, if $a\to\infty$ and $a=o(\sqrt k)$,
\begin{equation}\label{e:moderate-increments}
 \Pr\{\pm Y>\sigma\sqrt k\, a\}
                           =\exp\big(-(1+o(1))a^2/2\big).
\end{equation}
For the upper bound take $z=\pm a/(\sigma\sqrt k)$.
For the lower bound tilt by $(1+\epsilon)z$.
Under this law $\pm Y/(\sigma\sqrt k\,a)$ tends in
probability to $1+\epsilon$, by applying the same
moment estimate at $(1+\epsilon\pm\epsilon/2)z$.
Undo the tilt on $[1,1+2\epsilon]$ and let $\epsilon\downarrow0$.
We use also
\begin{equation}\label{e:rough-maximal}
 \Pr\{\max_{l\le k}|F_{i+l}-F_i|>s\}
                          \le C e^{-c_1\min(s^2/k,s)}.
\end{equation}
Indeed the reversed sums of $g$ form a martingale.
Apply the maximal inequality to their exponentials with
both signs, using the moment bound, and subtract the
reversed sums from the total.

\subsection*{The largest inverse errors}
Write $A_n=(\sigma/h)\sqrt{2n\log\log n}$ and
$B_n=\sigma\sqrt{A_n\log n}$. We give the details of
the two different maxima that enter the answer. First,
almost surely,
\[
 \limsup_n\frac{\pm F_n}{hA_n}=1,\qquad
 \max_{n\le j\le(1+\eta)n}|F_j-F_n|
                   \le C\sqrt\eta\, h A_n\quad\text{eventually}
\]
for every fixed rational $0<\eta<1$. For the second
estimate cover $[N,4N]$ at dyadic $N$ by $O(1/\eta)$
intervals of length $4\eta N$, overlapping by half.
Apply \eqref{e:rough-maximal} and sum over $N$, taking
$C$ large independently of $\eta$. For the first upper
bound use \eqref{e:moderate-increments} at
$n=\lfloor(1+\eta)^l\rfloor$ with threshold
$(1+\eta)h A_n$, then the second estimate with $2\eta$ and let
$\eta\downarrow0$.

For the lower bound use $n=R^l$ with a large integer $R$.
Leave a fixed gap of $b$ digits after $R^{l-1}$ and test
the rest of the block with threshold $(1-\eta)h A_n$.
By \eqref{e:mix}, with $b$ large the conditional chance
given all digits through $R^{l-1}$ is at least half
the block probability, allowing bounded threshold changes
as above. The latter is
$l^{-(1-\eta)^2/(1-1/R)+o(1)}$. For $R$ large this is
nonsummable, so by successive conditioning the test
succeeds infinitely often. The initial part through the
gap costs at most $(R^{-1/2}+o(1))h A_n$ by the upper
bound. Let $R\to\infty$ and then $\eta\downarrow0$.

The second maximum is over short intervals. Almost surely
for every fixed rational $d>0$,
\begin{equation}\label{e:short-maximal}
   \limsup_n \max_{\substack{1\le i,j\le 2n\\|i-j|\le d A_n}}
                 |F_j-F_i|/B_n\le\sqrt d .
\end{equation}
Indeed on a grid of spacing $\lfloor\epsilon A_n\rfloor$
there are $n^{1/2+o(1)}$ pairs with distance at most
$(d+2\epsilon)A_n$. For threshold
$(\sqrt d+\delta)B_n$, \eqref{e:moderate-increments}
gives an upper bound per distinct pair of
$n^{-(\sqrt d+\delta)^2/(2d+4\epsilon)+o(1)}$.
Off the grid the probability of a further error
$\delta B_n$ per cell is at most
$C n^{-c_2\delta^2/\epsilon}$ by \eqref{e:rough-maximal}.
For small enough $\epsilon$ these bounds after summation
are summable along $n=\lfloor(1+\delta)^l\rfloor$.
Compare intermediate $n$ to the next grid size in this
sequence and let $\delta\downarrow0$.

Conversely, in every interval $[n,(1+\eta)n]$ we have
eventually for each sign
\[
       \max_j \pm(F_j-F_{j-\lfloor A_n\rfloor})
                                   \ge(1-\eta)B_n .
\]
Indeed test disjoint blocks of length $\lfloor A_n\rfloor$
with the same fixed gaps. There are $n^{1/2+o(1)}$ tests
and the conditional chance of success is at least
$n^{-(1-\eta)^2/2+o(1)}$ by \eqref{e:moderate-increments}.
The chance of no success is summable even over all $n$.

Now $I_j/j\to1$ by \eqref{e:inverse-assumptions}.
Since $h(I_j-j)=-F_{I_j}+O(\log j)$, the first maximum
gives $|I_j-j|\le(1+o(1))A_j$. Thus
$E_j=F_j-F_{I_j}+O(\log j)$ has modulus at most
$(1+o(1))B_j$ by \eqref{e:short-maximal}. For the reverse
bound choose $n$ with $F_n\sim h A_n$. Throughout
$[n,(1+\eta)n]$ we then have
\[
             I_j-j=-A_n+O(\sqrt\eta\, A_n),
\]
using $B_j=o(A_n)$ there. Replacing $I_j$ by
$j-\lfloor A_n\rfloor$ costs at most $O(\eta^{1/4} B_n)$
in the error by \eqref{e:short-maximal}. The two signs
of the last block estimate and $\eta\downarrow0$ prove
\eqref{e:prediction-path}. This almost sure argument
transfers by absolute continuity.

\subsection*{The local law}
Write $k=\lfloor nv\rfloor$. Jointly with the limits at
scale $n$, the paths
\[
 \frac{F_{k+\lfloor mu\rfloor}-F_k}{\sqrt m},\qquad
 \frac{D(k+\lfloor mu\rfloor)-D(k)-b_m\lfloor mu\rfloor}{m}
\]
converge on compact intervals to
$\sigma\widehat W(u),\widehat Z(u)$. To see independence,
separate these local blocks from the rest by
$\lceil\log n\rceil$ unused digits on either side.
Deleting the blocks and gaps from the centred sums on
scale $n$ costs $o_{\mathbb P}(1)$ in the normalized paths.
For $F$ use \eqref{e:rough-maximal}, for the digits use
truncation at $n$ as in Corollary~\ref{t:inverse-clock}.
Approximate the increments of $F$ by the block widths,
with bounded errors even for partial blocks.
Under $\gauss$, \eqref{e:mix} now separates the laws of
the finitely many blocks up to $o(1)$ in total variation.
For each local block apply the path and digit limits in the
proof of \eqref{e:passage-precision} with scale $m$,
subtracting the value at its centre. As in
Theorem~\ref{t:extremes} one may first discard a fixed
initial segment and approximate the remaining density by
one in $L^1$.

Uniformly for bounded $u$, $(I_j-k)/m$ consequently
converges jointly in law to $u+X$ by
\eqref{e:inverse-assumptions} and \eqref{e:prediction-path}.
Substitution gives the first line of \eqref{e:local-error-law}
by continuity, and the second at fixed $u$ since the random
translation is independent of $\widehat Z$. For a
nondecreasing count, truncate the local digits first at
$\epsilon m$, keeping the larger ones. With probability
one each limiting jump and its translate have distinct
times, also distinct from the times of the other jumps
and their translates, since $X$ has a density.
Monotonicity and convergence to $u+X$ align the finitely
many translated jumps by a time change tending uniformly
to the identity, even if some indices are skipped.
Work on a larger compact interval to contain the translated
arguments with arbitrarily high probability. The compensation
and removal of the cutoff are uniform there by the maximal
bound in the proof of \eqref{e:passage-precision}. This proves
the asserted $J_1$ convergence.
\end{proof}
\contentspart{From a prescribed history to a last transition and back}
\section{Adding one arbitrarily late transition}\label{s:addone}

The last transition in Theorem~\ref{t:ballaccuracy}
depends on the launch. We now construct a single connected
open region on which even the \emph{total} number of
transitions is the same for all causal curves. We shall
need to add one transition to an actual Kasner end, leave
the earlier solution as close as desired on compact sets
and recover another end to which we can do the same.

Use \eqref{e:triangular}--\eqref{e:ham} with $\alpha=1$
in a real box in $(y,z,x)$, allowing a margin. Subscript
$o$ denotes the original units. First fix $u>1$,
$v=(u,-1-u,-u(1+u))^t$, $a=u^2-1$. The free asymptote is
\begin{equation}\label{e:add-in}
 \ell_o=L+vt,\quad C_o=I,\quad \nu_o=v,\qquad
       (p_{q,o},p_{\chi,o},p_{w,o})=(A,B,0),
\end{equation}
with analytic $L,A,B$ and exponential convergence in a fixed
complex neighbourhood. We use labels with
$\langle v,L\rangle$ constant and $A_z+B_x=0$. Locally this
costs no restriction. Indeed \eqref{e:spectral-constraints}
gives $\langle v,L\rangle=\psi(y)$, $A_z+B_x=2\psi'(y)$.
Set $\lambda=\exp(\psi/(v_1-v_2))$ and replace $(y,z)$ by
$(\int_0^y\lambda(b)\,\dd b,z/\lambda)$. The Jacobian has determinant one.
By the strict order of the speeds, taking the first two
principal minors replaces $L$ by $L+(-\log\lambda,\log\lambda,0)^t$
with limiting coframe still $I$. The mixed matrix remains
lower triangular in the limit with last momentum zero.
Thus the new pairing and the new divergence both vanish.

\begin{theorem}\label{t:addone}
After fixing a sufficiently late $T$, the vacuum end
$g_0$ with \eqref{e:add-in} exists uniquely on the inner
box for $t\ge T$. For every sufficiently large $R$ there
is an analytic vacuum solution $g_R$ there, converging to
$g_0$ on each fixed compact time interval in analytic norm
at rate $O(e^{-R/100})$. It passes through one curvature
transition at $R+O(1)$ and has another end of the form
\eqref{e:add-in} after the change of order and scale
in \eqref{e:add-order} below. At $u=2$ the two new contracting
speeds agree and $u'=1$. For a further application we
require $u'>1$.
\end{theorem}

\subsection{The two scales}

Put $\epsilon=e^{-2uR}$, $\tau=t-R$,
$r=Z^\sharp=(1,-1,-1)^t$, $s=I-rZ$, and write
\[
 \ell=\ell_o-uRr,\quad (Q,F)=(q_o,\chi_o)/\epsilon,\quad
 (P,D)=\epsilon(p_{q,o},p_{\chi,o}).
\]
Keep $w,p_w,\nu$ unchanged. Using $y/\epsilon$ and the
metric $\g/\epsilon$ replaces $\partial_y$ by
$\epsilon\partial_y$ in the equations. Here $D$ denotes
a momentum. Set
\[
 \begin{gathered}
 d=e^{2(Y+Z)},\quad E=e^{2X},\quad M=e^{2Y},\quad S=e^{2Z},\\
 H=Q_x-F_z+\epsilon(QF_y-FQ_y),\qquad J_0=SH,\qquad K=P+wD .
 \end{gathered}
\]
Separate the potential $S H^2/2$ from the rest of the
spatial curvature. In the notation of \eqref{e:ham},
\begin{equation}\label{e:add-system}
 \begin{aligned}
 \dot\ell&=\nu,\quad \dot Q=MK,\quad
        \dot F=w\dot Q+EMD,\quad \dot w=E p_w,\\
 \dot\nu&=-\tfrac12 r HJ_0-\tfrac12
     (X^\sharp E p_w^2+Y^\sharp M K^2+(X+Y)^\sharp EMD^2)+R_\nu,\\
 \dot P&=(\partial_x-\epsilon F\partial_y-2\epsilon F_y)J_0+R_P,\\
 \dot D&=-(\partial_z-\epsilon Q\partial_y-2\epsilon Q_y)J_0+R_D,\quad
 \dot p_w=-\dot Q D+R_w .
 \end{aligned}
\end{equation}
For $E\lesssim\sigma\le1$, $w=O(E/\sigma)$ with its
derivatives and $Q,F,\partial\ell$ bounded with theirs,
the curvature terms satisfy
\begin{equation}\label{e:add-small}
 R_P=O(\epsilon d E/\sigma),\quad R_D=O(\epsilon d),\qquad
        (R_\nu,R_w)=O(d+\epsilon^2 d E M/\sigma).
\end{equation}
Indeed put $B_2=\partial_z-\epsilon Q\partial_y$,
$B_3=\partial_x-\epsilon F\partial_y-wB_2$. In
\eqref{e:ricci_contraction}, up to divergences, there
remain $dE$ times quadratics in $B_2\ell_i,\epsilon Q_y$,
$d$ times quadratics in $B_3\ell_i,\epsilon F_y,\epsilon
wQ_y,B_2w$, and terms of the forms
\[
 \epsilon^2dEM\,\ell_{i,y}\ell_{j,y},\qquad
             \epsilon^2dM w_y^2,\qquad \epsilon d H w_y .
\]
A $Q$ variation of the second group retains $w$ or a
derivative. The last term retains a derivative of $w$ in
both variations. This proves \eqref{e:add-small}, also
for the coefficients of second derivatives, which occur
linearly. The factor $\epsilon$ will be spent in restoring
the original momenta.

\subsection{The new end}

Take $U$ near $4ux$ in analytic norm. Put
$L_c=L+(0,-R,-u^2R)^t$, $v^+=sv=(-u,u-1,-u(u-1))^t$,
$\Delta=v_1^+-v_2^+$. Prescribe
\begin{equation}\label{e:add-out}
 \begin{gathered}
 \ell^+=sL_c+v^+\tau,\quad Q^+=U,\quad F^+=w^+=P^+=D^+=0,\\
 \nu^+=v^+,\qquad p_w^+=-2\epsilon\Delta\int_0^x U_y(y,z,b)\,\dd b .
 \end{gathered}
\end{equation}
The primitive cancels the divergence in
\eqref{e:spectral-constraints}. The scalar constraint is
preserved by reflection. With $w=O(E)$ and exponentially
decaying $MK,EMD$, the limiting mixed matrix in original
units is
\[
   \cV_{o,\infty}=\diag(v^+)+\epsilon\Delta U e_{12}
                                           +(p_w^+/2)e_{32}.
\]
In particular the reordering and time multiplier are
\begin{equation}\label{e:add-order}
 \begin{array}{c|c|c|c}
 &\pi&c&u'\\ \hline
 u\ge2&(2,1,3)&1&u-1\\
 1<u<2&(2,3,1)&(u-1)^2&1/(u-1).
 \end{array}
 \qquad \pi v^+=c\,v(u').
\end{equation}
After eliminating $\dd z$ the remaining form is
\[
 e^{2\ell_{3,o}}\dd x^2+
 \frac{e^{2\ell_{1,o}}}{1+e^{-2Y_o}q_o^2}
                 \big(\dd y+(\chi_o-q_o w)\dd x\big)^2 .
\]
For $u<2$, $e^{2(\ell_{1,o}-\ell_{3,o})}$ tends to zero,
so taking $\dd x$ next also gives identity limiting
coframe. The new momenta are bounded and the last tends
to zero. Integrate the position equations from infinity
to bound the new $q,\chi$ by the new $e^{2Y}$. In time
$t'=ct$ and metric $\g/c$ the density is again one and
\begin{equation}\label{e:add-again}
 \begin{aligned}
 L'&=\pi(sL_c-Rv^++uRr)-\tfrac12\log c\,\mathbf1,\\
 (A',B')&=c^{-1}
 \begin{cases}
 (2\epsilon\Delta U,p_w^+),&u\ge2,\\
 (p_w^+,2\epsilon\Delta U),&1<u<2 .
 \end{cases}
 \end{aligned}
\end{equation}
The arguments are permuted as well. These data satisfy
both conditions following \eqref{e:add-in}.

\subsection{One scalar impulse}

The diagonal kinetic energy and $S H^2/2$ give the solution
\begin{equation}\label{e:add-model}
 \begin{gathered}
 J=4u/U_x,\quad l=L_c+r\log J+v\tau,\qquad
 \rho=J^{-2}e^{2Z(l)},\\
 \ell_*=l-\tfrac12r\log(1+\rho),\qquad J_*=\frac J{1+\rho},
      \qquad \nu_*=\dot\ell_*,\\
 P_*=-\partial_x J_*,\qquad
 D_*=(\partial_z-\epsilon U\partial_y-2\epsilon U_y)J_* ,
 \end{gathered}
\end{equation}
with the other entries as in \eqref{e:add-out}. In fact
$J_*=\int_t^\infty e^{2Z(\ell_*)}U_x\,\dd t$. In the full
solution write $I(t)=\int_t^\infty J_0(b)\,\dd b$. Then
\begin{equation}\label{e:add-impulse}
 \begin{aligned}
 P(t)&=-I_x(t)+\epsilon\int_t^\infty(F\partial_y+2F_y)J_0\,\dd b
                                      -\int_t^\infty R_P\,\dd b,\\
 D(t)&= I_z(t)-\epsilon\int_t^\infty(Q\partial_y+2Q_y)J_0\,\dd b
                                      -\int_t^\infty R_D\,\dd b.
 \end{aligned}
\end{equation}
Choose $j_x=-A,j_z=B$, possible by \eqref{e:add-in}.
To recover both momenta at an earlier section $t_b$ we
will arrange $I(t_b)=1+\epsilon j+o(\epsilon)$. Indeed
$Q\to4ux,F\to0$ on the interval of integration, the
absolute integral of $J_0$ is bounded and those of
$R_P,R_D$ are $o(\epsilon)$, also with derivatives, as
proved below. The remaining term with $4ux$ uses only
$I_y(t_b)=o(1)$.
\section{Returning the impulse to an earlier section}\label{s:delayed}

\subsection{Integration from the outgoing end}

We prove Theorem~\ref{t:addone}. Adjoin first spatial
derivatives of the positions as unknowns. Use the sum of
absolute Taylor coefficients times $s^{|\beta|}$ on a
polydisk, so $\sum_i\|\partial_i z\|_s=\partial_s\|z\|_s$.
Here $z$ denotes the remainder divided by a time weight
in each component. The negative logarithmic derivatives
of the weights give a nonnegative diagonal. If at norm
at most one the other terms are bounded by
$b(t)(1+\partial_s\|z\|_s)+f(t)\|z\|_s$, use $s'=2b$ to
obtain for $t<t_1$
\begin{equation}\label{e:add-cauchy}
 \|z(t)\|_{s(t)}\le
     \left(\|z(t_1)\|_{s(t_1)}+\int_t^{t_1} b\right)
                               \exp\int_t^{t_1} f .
\end{equation}
Projection after multiplication to Taylor polynomials of
bounded total degree preserves the estimate. Pass to a
normal limit on smaller disks, then send the right
endpoint to infinity with zero final remainder. The
adjoined variables agree with the derivatives by their
homogeneous difference equation at each finite endpoint
after removing the projection. For differences of solutions
shrink the disk once to bound first derivatives of one
solution. The constant term $b$ disappears and $f$ increases
by at most $C b$. This proves uniqueness when the normalized
remainders tend to zero at infinity, agreement on overlaps
and holomorphic dependence on bounded complex parameters
by the finite projections. We can allocate arbitrarily small
fixed losses of width to each of finitely many operations.

Put
\[
 \begin{gathered}
 n=\lceil8u\rceil,\quad h=2u/n,\quad \mu_i=ih,\quad
 t_i=R(1-\mu_i/(4u)),\qquad t_b=t_{n+1},\\
 \bar S=e^{-4u|\tau|},\quad \bar d=e^{-2t},\quad
          \bar E=e^{-2at},\qquad \bar M=\bar d/\bar S .
 \end{gathered}
\]
Then $2/9<h\le1/4$ and $t_b\ge4R/9$. The four weights are
comparable to the corresponding moduli on \eqref{e:add-model}
for $U$ in a small fixed complex ball about $4ux$.
Shrink the domain so $|\arg(J^2e^{4L_1})|<\pi/4$.
All positive order spatial derivatives of $\ell_*$ are
bounded. For $\tau\ge0$,
\[
       \bar d\bar E\bar M=e^{-2(1+u^2)R-2(u-1)^2\tau}.
\]
For $\tau\le0$ use $\bar S=e^{-\mu R}$,
$\bar M=e^{\mu R-2t}$ with $\mu=4u(R-t)/R$.

On $t\ge t_1$ subtract \eqref{e:add-model}. Set
$\eta=10^{-4}\min(1,a,(u-1)^2)$, $l_0=e^{-R/8}$,
$s_0=e^{-\eta\tau_+}$, $S_+=e^{-4u\tau_+}$,
$\tau_\pm=\max(\pm\tau,0)$. Use the weights
\begin{equation}\label{e:add-weights}
 \begin{array}{c|c@{\qquad}c|c}
 \ell & l_0(1+\tau_-)s_0^2 &\partial\ell& l_0^{1/2}s_0^2\\
 \nu &l_0s_0^3& Q,F,p_w &l_0^2s_0^2\\
 w &l_0\bar E s_0^{-1/2}& P& l_0^{1/2}(S_++\bar d\bar E)s_0^{-1}\\
 D&l_0^{1/2}(S_++\bar d)s_0^{-1}&&
 \end{array}
\end{equation}
and the position weight for any unlisted first derivative.
All are nonincreasing. We may take
\[
 b=C l_0^{1/3}s_0^{1/2},\qquad
 f=C\left(\frac{s_0}{1+\tau_-}+
                     (1+\tau_-)\bar S/s_0\right).
\]
Indeed $\dot\ell$ gives the first term in $f$, while
$\partial\nu$ enters with factor $l_0^{1/2}s_0$.
The difference in $HJ_0$ gives the second term in $f$.
In the $P,D$ equations the differences through
$\partial\ell$ have coefficient at most
$C(1+\tau_-)\bar S s_0^3/S_+$. Differentiating the
gradients in $H$ gives the small ratio
$l_0^2 s_0^2/(l_0^{1/2}s_0^{-1})$ in addition to
$\bar S/S_+$. For $\tau\ge0$ use
\[
   MK,EMD=O\big((\bar d+\bar d\bar E\bar M)s_0^{-3/2}\big)
\]
by $MS=d$ and $(P_*,D_*)=O(\bar S)$. On $[t_1,R]$ use
$\bar M\le e^{-(8/9-h)R}$. These bound the equations for
$Q,F$, their derivatives and the corresponding kinetic
terms. The normalized $E p_w$ costs at most
$C(\epsilon/l_0+l_0)s_0^{1/2}$. In \eqref{e:add-small}
take $\sigma=s_0^{1/2}$. The first two terms after
division cost at most $C\epsilon l_0^{-1/2}s_0^{1/2}$.
For the rest use the product $\bar d\bar E\bar M$ above
and $E p_w^2=O(\bar E(\epsilon^2+l_0^4s_0^4))$. In
second derivatives use the first derivative weight times
$\partial_s\|z\|_s$. The same bounds apply in Taylor norm
on a smaller fixed polydisk by the algebra inequality.

Since $\exp\int f$ costs only a power of $R$,
\eqref{e:add-cauchy} gives normalized error $O(l_0^{1/4})$
tending to zero as $\tau\to\infty$. Integrating $\dot w$
gives $w=O(\bar E)$. Also
\begin{equation}\label{e:add-first}
                 I(t_1)=J+O(e^{-0.1R}).
\end{equation}
Indeed $J_*(t_1)-J=O(e^{-hR})$ and the integrated
difference of the integrands is $O(l_0)$.

For fixed $R$ both constraints decay exponentially at
the end by \eqref{e:add-out}, the estimates for $MK,EMD$
and the bracket formulas. The directional squares of
$N^2\gamma^{-1}$ carry factors $\epsilon^2dEM,dE,d$.
Use the propagation equations
\[
 \dot\cH=-2\partial_i(N^2\gamma^{ij}\cM_j),\qquad
 \dot\cM_i=-\tfrac12\partial_i\cH .
\]
For small $\lambda>0$ apply the homogeneous estimate
to $(e^{\lambda t}\cH,\cM)$ from infinity. The constraints
vanish and remain zero on every subsequent extension.

\subsection{Successive choices of the outgoing function}

Write $I_i[U]=I(t_i)$ and
$T_*=1+\epsilon j$, $r_i=\mu_i-0.1$, $m_i=\mu_i-0.16$.
At each step choose $U_i$ vanishing at $x=0$ with
\begin{equation}\label{e:add-target}
             I_i[U_i]=T_*+O(e^{-\mu_iR}).
\end{equation}
For $1\le i\le n$, in the ball of radius $e^{-r_iR}$
about such a centre, $I_i=T_*+O(e^{-r_iR})$ by the
derivative bound below. Hence $P(t_i),D(t_i)=O(e^{-r_iR})$
by \eqref{e:add-impulse}, since $\epsilon\le e^{-\mu_iR}$,
$\int|J_0|$ is bounded and the first two remainders in
\eqref{e:add-small} integrate to $o(\epsilon)$.

Continue on $[t_{i+1},t_i]$ using \eqref{e:add-weights}
except that the actual $P,D$ are divided by $e^{-m_iR}$,
with normalized initial values $O(e^{-0.06R})$.
Throughout this interval
\[
 \bar S e^{m_iR},\ \epsilon e^{m_iR}\le e^{-0.16R},
 \qquad \bar M e^{-m_iR}\le e^{-(8/9-h-0.16)R}.
\]
The first estimates bound the curvature terms in $\dot P,\dot D$.
The last controls $\dot Q,\dot F$ and the two kinetic
terms containing $M$. For $R_\nu,R_w$ use
$\epsilon^2\bar d\bar E\bar M\le e^{(-2u+h-16/9)R}$.
Thus the same $b,f$ work and the normalized errors incur
only fixed polynomial losses. The absolute integral bounds
persist, and on the entire ball
\[
       (I_{i+1}-I_i)[U]=O(e^{-\mu_i R})
\]
by integration of $\bar S$.

Write $I_k=J+\mathcal E_k$. On the inner half of each
previous ball the Cauchy estimate on complex parameter
lines gives a derivative bound $C e^{-0.1R}$ for each
increment, and for $I_1-J$ on the original ball by
\eqref{e:add-first}. Allowing a small loss of spatial
domain, $\|\mathcal E_k'[U]V\|\le C e^{-0.1R}\|V\|$,
while $J'$ is bounded. Start at $V_0=U_{k-1}$ with
$U_0=4ux$ and use
\begin{equation}\label{e:add-update}
       V_{l+1}=4u\int_0^x
             \frac{\dd b}{(T_*-\mathcal E_k[V_l])(y,z,b)} .
\end{equation}
The new error is $\mathcal E_k[V_{l+1}]-\mathcal E_k[V_l]$.
Since the primitives vanish at zero, the change is at
most a constant times the old error. The initial error
is $O(e^{-0.1R})$ on the first step and $O(e^{-\mu_{k-1}R})$
thereafter. The iterates and the next ball stay inside the
previous half balls. Since $0.3>h$, three iterations
give \eqref{e:add-target} with $U_k=V_3$. The construction
requires only finitely many fixed domain losses, dividing
the available width for each evaluation of $I_k$ among
the first $k$ intervals and the indicated derivatives.
Uniqueness on overlaps preserves the estimates. This proves
the induction up to $n+1$, using only the centre at that
last step.

\subsection{Original units}

At $t_b$ one has $\bar S=\epsilon e^{-hR}$. The impulse
identities and \eqref{e:add-target} give
\[
 \begin{gathered}
 \ell_o-L-vt_b,\quad \nu_o-v,\quad p_o-(A,B,0)=O(e^{-0.1R}),\\
 (q_o,\chi_o)=O(\epsilon),\qquad
                      w=O(e^{-2a t_b-R/8}).
 \end{gathered}
\]
Here $Q-4ux,F,J-1=O(e^{-0.1R})$ on a smaller domain and
$e^{4ut_b}\epsilon=e^{-hR}$. On $[T,t_b]$ subtract
\eqref{e:add-in} in the original equations. For
$\lambda=1/25$ take the following weights, also on the
first position derivatives,
\[
 \begin{array}{c|ccccc}
  &\ell_o&\nu_o&p_o&q_o,\chi_o&w\\ \hline
  &e^{-\lambda t}&e^{-3\lambda t}&
 (e^{-\lambda t},e^{-\lambda t},e^{-2\lambda t})&
 e^{-(4u+3\lambda)t}& e^{-(2a+\lambda)t}.
 \end{array}
\]
Now $e^{2Y_o}=O(e^{-(4u+2)t})$ and
$e^{2Z_o}H_o=O(e^{-3\lambda t})$. In \eqref{e:add-system}
and \eqref{e:add-small} take $\epsilon=\sigma=1$.
The normalized $\dot w$ costs $O(e^{-\lambda t})$, the
term $E p_w^2$ in velocity costs $O(e^{-(2a+\lambda)t})$
and momentum derivatives in the first position equations
for $q_o,\chi_o$ cost $O(e^{-(2-3\lambda)t})$. The remaining
terms give $b,f\le C e^{-\lambda t}$.

First integrate from infinity with these weights to obtain
$g_0$. The normalized errors are $O(e^{-\lambda t})$.
For any given analytic end as in the theorem, integrate
the three position equations from infinity. The decay of
$p_w$ gives $w=O(e^{-(2a+c)t})$ for some $c>0$, and
$q_o,\chi_o=O(e^{-(4u+2)t})$. Reduce $\lambda$ if needed.
The normalized differences tend to zero,
proving uniqueness. With $\lambda=1/25$ the normalized
difference at $t_b$ is $O(e^{-0.04R}+e^{-\lambda t_b})$.
The homogeneous estimate down to fixed large $T$ gives
the claimed convergence.

The off-diagonal entries of $N\kappa$ in this frame carry $\sqrt E p_w,\sqrt M K,\sqrt{EM}D$.
The three optical directions are
$\epsilon\sqrt{dEM}\,\partial_y,\sqrt{dE}\,B_2,\sqrt d\,B_3$.
Apart from $e^Z H$, the brackets have the same small
factors or $\epsilon\sqrt{dM}w_y$, with $w_y=O(\bar E)$.
The estimates on the successive intervals therefore
give error $O(e^{-R/100})$ in the expansion, bracket,
optical frame and lapse gradient relative to the single
pulse on $t\ge t_b$, and $O(e^{-t/100})$ relative to the
incoming Kasner state on $[T,t_b]$. These include any fixed
spatial order and one time derivative by $MS=d$ and
\eqref{e:add-system}. The phase increases across the
transition with spatial error in the causal derivative
exponentially small. The unique transverse negative crossing
in \eqref{e:events} and the positive limiting values give
exactly one passage, also when the outgoing index tends
to one at $u=2$. Equations \eqref{e:add-order}--\eqref{e:add-again}
give the new end. This proves Theorem~\ref{t:addone}.
\section{A common open region with prescribed histories}\label{s:openregion}

The following construction on a compact surface allows any
irrational initial parameter, with no restriction on its
rational approximations. Count a transition at each negative
real crossing and end an era at strength greater than four.

\begin{theorem}\label{t:openregion}
For any infinite string $(d_j)$ of positive integers and
any $\epsilon>0$ there are smooth vacuum data
$G_n\to G_\infty$ in $C^\infty$ on one three-torus, starting
at $n=0$, and one connected open set $U$ of relative volume
greater than $1-\epsilon$ for all these data.
\begin{enumerate}
\item Every past inextendible causal curve from $U$ in
the development of $G_\infty$ sees precisely the prescribed
eras. In the development of $G_n$ every such curve sees
exactly the first $n$ \emph{transitions}, then a nonflat
Kasner end. The last era may be incomplete. The crossings
form smooth spacelike graphs and the two tests for an
ending, strength above four and a subsequent crossing
above one, agree.
\item At the $i$th passage one can choose a common depth
$V_i^*$ in any prescribed unbounded subset of $(0,\infty)$
and require, for arbitrary $\delta_i>0$,
\[
 \left|V/V_i^*-1\right|+
 \left|\SI+\frac{27u_i^4}{4(u_i^2-1)^3}\right|<\delta_i
\]
on all the curves, where $u_i$ are the successive incident
parameters. The pointed approximations \eqref{e:taub}
hold uniformly along this sequence.
\item On all these curves $|\II|\to\infty$. Causal geodesics
have finite past affine length. The observed regions have
no local conformal Killing fields and the developments have
no global Killing fields.
\item The data may agree with the same spatially flat
Kasner data outside a fixed box. On a sufficiently large
fixed rectangular torus they can be taken in any prescribed
smooth neighbourhood of those data.
\end{enumerate}
Fix a sufficiently large finite Sobolev order $p$ and any
positive sequence $b_n$. One may arrange
$\|G_n-G_\infty\|_{H^p\times H^{p-1}}<b_n$. Let $E_n$
count completed eras among the first $n$ transitions.
For some $Y_n\uparrow\infty$, whenever
\begin{equation}\label{e:openregion-range}
                           Y_n\le Y<Y_{n+1}
\end{equation}
every smooth vacuum perturbation of $G_\infty$ of size
less than $e^{-Y}$ preserves the first $E_n$ complete
digits for every launch in $U$. The same ball contains
$G_{n+1}$ with at most $E_n+1$ complete digits for all of
them. One may prescribe arbitrary lower bounds for $Y_n$
and, after each $Y_n$ is chosen, an arbitrarily large
$Z_n>Y_n$ with
\[
              \mathscr N_z(Y)=E_n\qquad(Y_n\le Y\le Z_n)
\]
simultaneously for all marks from $U$.
\end{theorem}

In particular for any nondecreasing $f(T)\to\infty$ one
can arrange, even when every $d_j=1$,
\[
 \inf_z\mathscr N_z(e^T)\longrightarrow\infty,\qquad
               \sup_z\mathscr N_z(e^T)\le f(T)
                       \quad\text{eventually}
\]
by requiring $f(\log Y_n)\ge n+1$. Here the marks range
over all particles and light rays from $U$. Arbitrary
waiting times can therefore change the prediction even
when the digits are fixed.

\subsection{Rigidity inherited by the next end}

Take in \eqref{e:add-in} the function
\[
 L=L_0+b|\xx|^2,\qquad \langle v,b\rangle=0,\quad
                       \langle b,b\rangle>0
\]
on a box centred at zero. This form is preserved in
\eqref{e:add-again} by reflection and permutation.
There is no nonzero local homothety in the connected
analytic region of such an end. Indeed a solution
$\lie_X\g=2\lambda\g$ with constant $\lambda$ is a
parallel section in the variables
$(X,\nabla_{[a}X_{b]},\lambda)$ by commuting derivatives.
A germ continues to the simply connected terminal box
by analytic continuation of radial parallel transport.
Set $h=-\sum v_i$ and $X=f\partial_t+\xi^i\partial_i$.
Since $N^2\cW$ tends to $\diag(v_i(-h-v_i))$,
\[
 V=ht-\sum L_i+\mathrm{const}+O(e^{-ct}),\qquad
 f=\frac{-\lambda-\xi^i\partial_i V}{\partial_t V},\qquad
               \partial_t\xi^i=N^2\gamma^{ij}\partial_j f .
\]
Here $XV=-\lambda$ and the last equation is the mixed
component of the homothety equation. All coefficients
in the resulting first order spatial system for
$(\xi,\lambda)$ decay exponentially. The initial analytic
width can be fixed on a sufficiently late slice, by
spatial continuation of the parallel equations in the
common complex domain. Only finiteness of the norm on
that slice is needed. The forward version of
\eqref{e:add-cauchy} gives a bounded solution and an
analytic limit $\zeta$ for $\xi$ on smaller boxes.
Zero terminal values imply zero solution by the reverse
estimate.

The position equations give
$w=O(e^{2X})$, $q=O(e^{2Y})$, $\chi=O(e^{2(X+Y)})$,
with $X$ here the root. Hence $\gamma_{ij}=O(e^{2\ell_j})$
for $i<j$. Divide the spatial equations in successive
rows by $e^{2\ell_i}$. Terms from previous rows vanish
by the upper triangular equations already obtained.
The limits are
\[
 \partial_j\zeta^i=0\ (j>i),\qquad
 \partial_i\zeta^i+2d_i\xx\cdot\zeta=\lambda(1+v_i/h),
             \qquad d=b+\frac{\sum b_i}{h}v .
\]
The vector $d$ is Euclidean orthogonal to $\mathbf1,v$
with squared length $\langle b,b\rangle$, so all its
entries are nonzero. The first diagonal equation makes
$\xx\cdot\zeta$ a function of $x_1$ alone. Thus
$x_3\zeta^3$ is independent of $x_3$ and vanishes.
The third equation at zero gives $\lambda=0$, and then
$\xx\cdot\zeta=0$. Setting $x_2=0$ gives $\zeta^1=0$
and consequently $\zeta^2=0$.

This exclusion is open in finite order on compact sets.
Otherwise at some point the curvature of the parallel
connection and all its derivatives would have a common
nonzero kernel vector. Its radial transport is annihilated
by curvature by analyticity, hence parallel by commuting
radial and transverse derivatives. Finite dimensionality
and a finite cover now give the open condition. In vacuum
the conformal factor of an infinitesimal conformal symmetry
has zero Hessian. Where the Weyl operator is invertible,
commuting derivatives makes its gradient zero. The test
therefore also excludes conformal Killing fields there.

\subsection{A fixed domain for all the transitions}

Start with $u_1=[d_1;d_2,\ldots]$, $L_0=0$, $A=B=0$
and $b=(v_2-v_3,v_3-v_1,v_1-v_2)^t$. Number parameters
here by transitions. Starting with $q_1=1$, now a time
multiplier, use $(q_{i+1},u_{i+1})=(c_i q_i,u_i')$ from
\eqref{e:add-order}. All parameters are irrational.
Construct the initial end on a box slightly larger than
$|\xx|_\infty\le2$ and use $s=q_i t$, metric $\g/q_i$
and the current permutation at step $i$.

In these units the model after $t_b$ has
\[
 \begin{gathered}
 k_*=\diag(-u F,u F-1,u F-u^2),\quad c_{23,*}^1=2u\sech w,\\
 F=\tanh w,\quad w=2u(s-R)+2(L_c)_1+\log J ,
 \end{gathered}
\]
up to orientation. Its matrix $G=k-(\tr k)I$ has diagonal
$(u^2+1-2u F,u^2,1)$, and $k_*\le h_* I/3$ for
$h_*=-\tr k_*$. Both follow directly at $F=\pm1$.
The normalized Weyl square trace and determinant have
modulus bounded below for the fixed $u$. By
\eqref{e:events} the model crosses the negative ray once,
at $\tanh(w-\log((u+1)/(u-1)))=1/(2u)$, with value
$-27u^4/(4(u^2-1)^3)$. The strength exceeds four exactly
for $u<2$, when the model subsequently crosses above one
at the value $u/2$ of the same hyperbolic tangent.
The two limiting Kasner values lie in $(0,1)$.
Choose a fixed interval $|s-R|\le C_i$ containing all
the model crossings in the box with strict margins.
Along the entire causal cone $\dd w/\dd s=2u+o(1)$.
Gauss and Codazzi and the last estimates of
Section~\ref{s:delayed} give the same crossing signs
and counts for the actual metric, with any prescribed
positive tolerance in the strength. Near each crossing
the derivative of the imaginary part has strict sign on
the entire causal cone in the observation direction.
Hence the crossing is a spacelike graph traversed once
even by absolutely continuous causal curves.

At $w=0$ put $\hat s=u(s-s_*)$ about the central event
and use the frame $N e_i/u$ in the current units. The
limiting bracket coefficient is two up to orientation,
and $k_*/u$ has entries
$-\tanh(2\hat s),\tanh(2\hat s)-1/u,\tanh(2\hat s)-u$.
The frame integration at the end of
Section~\ref{s:variableend} therefore gives
\eqref{e:taub}. At step $i$ take $R$ large enough for
error below $2^{-i}$ in $C^i$ on the box $[-i,i]^4$,
enlarging it to include the crossings and a cone margin.
Require also a length unit below $2^{-i}$. These are
strict conditions on a compact band, uniform over its
central events.

In the original units put $H=-\log N$, $h=-\tr k$,
$G=k+hI$, $D_i=N e_i$. Maintain
\begin{equation}\label{e:domain-bounds}
 \begin{gathered}
 G>2t^{-1/4}I,\quad k<hI/2,\quad |D\log N|<h/10,\quad
                  V>H/2,\quad H>0,\\
 G>I/2\qquad(t_0\le t\le 2t_0).
 \end{gathered}
\end{equation}
These hold initially for large $t_0$. At each fixed step
the new model has strictly positive smallest eigenvalue
of $G$ in original units, and $V-H=O_i(1)$. Take the
start $T_i$ of the replacement late enough, independently
of $R$, and retain the preceding strict bounds on the
compact earlier part by increasing $R$.

Indeed $\partial_t(N^2\gamma^{-1})=-2D^t G D$. Thus
all coordinate speeds are bounded by
\[
 b(t)=C e^{-t_0}\exp[-\tfrac83(t^{3/4}-t_0^{3/4})],
                  \qquad \int_{t_0}^\infty b<1/100 .
\]
On the finite interval up to $T_i$ use boxes of half width
$3/2-2\int_t^\infty b+2^{-i-3}$, retaining an analytic
tail on the box of half width $3/2+2^{-i-3}$.
Their boundary expands at $2b$, leaving a strict domain
of dependence inside the preceding boxes. Choose $T_i$
after all previously retained compact intervals.
Return the new data at $T_i$ by finite time vacuum
stability \cite[Chapters 14 and 15]{Cauchy}. Set the time
there to $T_i$ with normal derivative $1/\sqrt{\det\gamma}$,
solve its wave equation and transport the coordinates.
Then $\alpha=1$ and geometric uniqueness identifies the
charts. Only the difference of the successive extra
widths is spent at each step.

End each retained compact interval after the new crossing
band in a free region. Keep Weyl invertibility, the
crossing conditions, the pointed comparisons, the
intervening avoidance of the cuts,
\eqref{e:domain-bounds} and the finite rigidity
tests in strict finite order neighbourhoods. At step
$m>i$ take the change smaller than $2^{i-m-1}$ times
the chosen radius on interval $i$ and below $2^{-m}$ in
$C^m$ on earlier intervals. This is a finite list at
each step. The smooth limit has precisely the assigned
history, and one can add any finite initial accuracy
requirements at each step. The new crossing depth in
original units is $(1+u_i+u_i^2)R+O_i(1)$, uniformly in
the box. The fixed rescaling below only adds a constant.
Thus we may take $R=V_i^*/(1+u_i+u_i^2)$ with $V_i^*$
sufficiently large in the prescribed set.

By \eqref{e:domain-bounds}, $h>3t^{-1/4}$, so $V\to\infty$.
Curves from the inner half box stay inside and have terminal
labels. For an affinely parameterized geodesic put
$e=N\dd t/\dd\lambda$ and denote its normal frame velocity
by $v_{\rm sp}$. Then
\[
 \frac{\dd}{\dd t}\log(N/e)
     =-h+k(v_{\rm sp},v_{\rm sp})+2v_{\rm sp}\cdot D\log N
                                                    <-3h/10 ,
\]
giving finite affine length.

\subsection{The initial torus}

Put $h_0=1+u_1+u_1^2$. Multiply the metric by
$\mu^2$ and take coordinates
\[
 \mu=h_0 e^{h_0t_0},\qquad Z_i=h_0 e^{(h_0+v_i)t_0}x_i .
\]
Each $h_0+v_i>0$. On any fixed $Z$ box the initial data
of the seed tend smoothly to $(I,\diag(v)/h_0)$ by
$L(0)=0$ and the triangular estimates above. The
remaining data may then all be taken arbitrarily close
to the seed. The speed in $Z$ is bounded by
\[
 C\begin{cases}
 e^{-(t-t_0)/2},&t\le 2t_0,\\
 e^{-t_0/2-(8/3)(t^{3/4}-(2t_0)^{3/4})},&t\ge 2t_0
 \end{cases}
\]
by \eqref{e:domain-bounds}. Call this bound $b_*(t)$.
Its integral is less than a constant $C_0$ independent
of the box size for large enough $t_0$. Choose a torus
of side $2(L+3)$ and $U$ the open box of half width
$L-4C_0$. Choose $L$ first so the volume fraction exceeds
$1-\epsilon$ strictly, then $t_0$ to retain this margin.

Extend the seed across the shell between half widths
$L+1,L+2$ to the constant exterior. We detail the support
and continuity of the extension. For a connected cubical
shell the construction before the parity restriction in
Lemma~\ref{l:band} gives a supported inverse modulo the
three translation moments. Use the segment formula on
small boxes near each face, choosing the bump on the
shell side of all incident inner faces. Transfer the
remaining masses along chains inside the shell. The
eigenvalues are distinct. Thus for the constant data
$L_*R=\mathsf P$, the projection off the three momentum
integrals. The finite correction in Proposition~\ref{p:cube}
uses here just the three translations. In four disjoint
copies of each signed wave for each axis, take a unit
combination killing the derivative of the three remaining
equations. The quadratic values remain arbitrarily close
to $\pm e_i$ by disjoint support. With coefficients
$t(1+b_i),t$ on opposite signs, division by $t^2$ gives
$(2b_i+b_i^2)_i$ up to a small $C^1$ error for $t$ a
large fixed multiple of the square root of the source
norm. This solves the three equations after cutoff
interpolation. Translation conjugation gives smoothness
across the shell boundaries.

For all subsequent extensions use the shell between
$L,L+1$ to join to this fixed seed. In the supported
spaces of Section~\ref{s:kasner}, $s\ge4$, the
linearization $L_g$ at the seed has closed range of
codimension at most three since $\mathsf P L_gR$ is
invertible on the projected space. Any annihilator gives
distributional Killing initial data in the interior.
Elliptic regularity and the Killing initial data equations
\cite{KID,CIP} would give a local symmetry there. The
rigidity test excludes it, and smooth interior test tensors
are dense in the supported spaces by local inward translation
and smoothing. Thus the operator is onto. Supplement
the projected inverse by at most three smooth interior
directions to obtain a bounded right inverse. Its translation
conjugates are smooth in operator norm at fixed order,
using the series for $I+\mathsf P(L_g-L_*)R$ on the full
extension with cutoffs. The implicit function theorem
in the image of this right inverse gives corrections
continuous at the seed. Differentiating the translated
equation gives smooth dependence in every finite order
for smooth inputs. This fixes one extension map and
yields $G_n\to G_\infty$ smoothly.

In the box of half width $L$ use the region of distance
greater than $2\int_{t_0}^t b_*$ from its exterior. Its
past domains towards the initial slice stay inside and
curves from $\overline U$ have a uniform side margin.
The region embeds in the maximal development by Cauchy
uniqueness. Curvature divergence excludes continuation
there through $t=\infty$. A global Killing field would
vanish on this region, hence everywhere by transport.

For the solution with $n$ passages choose a finite section
past the last band. On the whole cone from $\overline U$
the crossings and thresholds have strict margins, and the
complement of small crossing neighbourhoods stays away
from the cuts. Finite time Cauchy stability gives a radius
$\rho_n>0$ preserving this prefix for all directions in
$H^p\times H^{p-1}$, $p\ge10$. Choose
$Y_n>Z_{n-1}+1$ for $n>0$, with $e^{-Y_n}<\rho_n/3$ and
any further lower bound at every step. Choose $Z_n>Y_n$.
Use continuity of the extension to require
all later changes together to keep
$\|G_\infty-G_n\|_p<\min(b_n,e^{-Z_n}/3)$, with the norm
of the pair understood. This is one of the finite
neighbourhood requirements above. In \eqref{e:openregion-range}
the entire perturbation ball is in the $\rho_n$ ball
and contains $G_{n+1}$. Up to $Z_n$ it even contains
$G_n$, which ends after exactly $E_n$ complete digits.
This proves Theorem~\ref{t:openregion}.
\section{Restarting an end with spatially varying speeds}\label{s:variableend}

Call an analytic end \emph{ordered} if in the variables of
Section~\ref{s:reflection} its free asymptote is
\[
 \ell=L+vt,\quad C=C_0,\quad \nu=\alpha v,\quad p=p^0,
 \qquad v_1>0>v_2>v_3,\quad\langle v,v\rangle=0,
\]
with integrable first form. The remainders decay exponentially
in a fixed complex neighbourhood. All entries, including the
positive density, can depend on the three labels.

\begin{theorem}\label{t:variableend}
At any point of an ordered end with $u=v_3/v_2\ne2$, on
a fixed late section there are analytic vacuum data converging
to the original data such that every inextendible causal curve
from a fixed inner neighbourhood sees exactly one further
transition and then an ordered end. The depth tends uniformly
to infinity. In common transported labels the new parameter
is exactly $u-1$ for $u>2$ and $1/(u-1)$ for $1<u<2$.
The geodesics have the full pointed limits \eqref{e:taub}
at the new transition, uniformly over initial directions.
\end{theorem}

\subsection{Coordinates for the impulse}

Integrate the first form to choose $y$, then the restriction
of the second on each leaf to choose $z$, and complete by
$x$. The old $C_0$ times the coordinate Jacobian is lower
triangular with positive diagonal. Strict ordering makes the
first $k$ rows dominant in the leading principal minors of
order $k$. Mixed minors give limiting triangular coframe
$I$. The limiting mixed density transforms by
$\cV\mapsto(\det J)J^{-1}\cV J$ and is lower triangular in
the new coordinates. The limits persist on smaller complex
domains by the strict order of the real parts.
Write $p^0=(A,B,W)$. Integrating \eqref{e:position} gives
$w=O(e^{2X})$, $q=O(e^{2Y})$, $\chi=O(e^{2(X+Y)})$,
allowing polynomial time factors after differentiation.
In particular $e^{2Z}\Omega$ is bounded by a polynomial
times $e^{2(v_1+v_2)t}$. Taking limits in the momentum
constraint gives
\[
 \begin{aligned}
 \langle\nu,L_y\rangle&=(\nu_1-\tr\nu)_y+(A_z+B_x)/2,\\
 \langle\nu,L_z\rangle&=(\nu_2-\tr\nu)_z+W_x/2,\\
 \langle\nu,L_x\rangle&=(\nu_3-\tr\nu)_x ,
 \end{aligned}
\]
where $\tr\nu$ denotes the sum of the entries.

Change only $x$ to $\xi=F(y,z,x)$ with $F_x>0$.
Then $\widetilde\nu_1=\nu_1/F_x$,
$\widetilde A=A/F_x$ and
$\widetilde B=B+A F_z/F_x+2(\nu_1-\nu_3)F_y/F_x$.
In particular
\[
 \begin{split}
 F_x(\partial_{z|\xi}\widetilde A+\partial_\xi\widetilde B
              +8\partial_{y|\xi}\widetilde\nu_1)
 =A_z+B_x+8(\nu_1)_y+
        \partial_x\left(2\nu_1(u-2)\frac{F_y}{F_x}\right).
 \end{split}
\]
Set $F_y=c F_x$ with $F(0,z,x)=x$, choosing $c$ as
minus the $x$ primitive from zero of $A_z+B_x+8(\nu_1)_y$
divided by $2\nu_1(u-2)$. Analytic characteristics give
a local solution with $F_x>0$. Drop the tildes.

To normalize the first speed, extend the asymptotics into
a sector $|\Im t|<c\Re t$ for $\Re t$ large. For clarity,
integrate from infinity on horizontal rays, using the weights
$\rho,\rho^2,\rho$ for the remainders in $\ell,\nu,p$,
$|e^{2Y^0(o,t)}|/\rho$ for $q,\chi$ and
$|e^{2X^0(o,t)}|/\rho$ for $w$, with $\rho=e^{-\lambda\Re t}$
and superscript zero denoting the free line. Take $\lambda$
small relative to $v_2-v_3,v_1-v_2,-v_1-v_2$ at the centre.
Restrict the complex domains so real parts of the roots vary
by less than $\lambda\Re t/10$ from that centre.
In \eqref{e:add-system} with density and original units,
$e^{2Z}\Omega$ is controlled by the weight for $q,\chi$.
After division the sources and derivative coefficients
are $O(e^{-\lambda\Re t/2})$, absorbing polynomial factors.
Apply \eqref{e:add-cauchy}. On a horizontal interval from
$t+M$ to $t$ the unweighted analytic evolution with free
final values is holomorphic in $t$. Normal limits as
$M\to\infty$ preserve holomorphy. The given real end
agrees by uniqueness. This argument also gives continuous
dependence at fixed late time on the analytic free data.

With $a=N^2\gamma^{-1}$, $\sigma=v_1$, solve
\[
 s_{tt}=\alpha^{-1}\partial_i(\alpha a^{ij}\partial_j s),
       \qquad s=\sigma(\xx)t+O(e^{-\lambda\Re t})
\]
using $\rho,\rho^2$ for the remainder and its derivative,
decreasing $\lambda$ if necessary. The coefficients $a$
decay exponentially. Integrate the new normal transport
$\dd\xx/\dd t=-a\partial s/s_t$ back from the old limiting
label $\bar x$. Then $\xx=\bar x+O(e^{-\lambda\Re t})$.
For real $s$ and complex $\bar x$ in a smaller neighbourhood,
$t=s/\sigma(\bar x)+O(e^{-cs})$ by inversion inside the
sector. With graph slope $\theta=-\partial s/s_t$ the
metric is $\gamma(I-a\theta\theta^t)$ before the label
change. Since $\gamma_{ij}=O(e^{2\ell_{\max(i,j)}})$,
the leading minors are unchanged to relative exponential
accuracy. The same is true for the mixed density. Indeed
the graph second form, apart from $N/\sqrt{1-\theta^ta\theta}$,
has components
\[
 \Gamma^t_{ij}+\partial_i^{\rm graph}\theta_j+
 \Gamma^t_{it}\theta_j+\Gamma^t_{tj}\theta_i+\Gamma^t_{tt}\theta_i\theta_j
 -\theta_k(\Gamma^k_{ij}+\Gamma^k_{it}\theta_j+
                  \Gamma^k_{tj}\theta_i+\Gamma^k_{tt}\theta_i\theta_j).
\]
After raising an index and multiplying by the volume the
first term gives the old density up to exponential error.
All other terms have a factor $a$ against polynomial
bounds, using
$a^{mi}\gamma^{kl}\partial_l\gamma_{ij}
=a^{kl}(\gamma^{-1}\partial_l\gamma)^m{}_j$.
The label Jacobian tends exponentially to identity.
Thus $L,\nu,A,B,W$ are preserved and the new density,
constant along the normals, is the old $\alpha\sigma$.
In these coordinates we have obtained
\begin{equation}\label{e:impulse-data}
 v=(1,-1-1/u,-1-u)^t,\qquad
                     \alpha=\nu_1,\qquad A_z+B_x=-8\alpha_y .
\end{equation}

\subsection{The two constraints and one primitive}

Use $b=1/u$, $a=u-b$, $\epsilon=e^{-2R}$,
$L_c=L+(0,-bR,-uR)^t$ and $\ell=\ell_o-Rr$.
Divide the position and kinetic equations in
\eqref{e:add-system} by $\alpha$ and take $J_0=SH/\alpha$.
The extra derivatives of $1/\alpha$ in the curvature
variation keep the four groups giving \eqref{e:add-small}.
Take $U$ near $U_0=4\int_0^x\alpha(y,z,\xi)\,\dd\xi$.
Use \eqref{e:add-out} with $\nu^+=s\nu$ and
\[
 p_w^+=W-2\epsilon\int_0^x
                    \partial_y((\nu_1^+-\nu_2^+)U)\,\dd\xi .
\]
Here $s$ again denotes reflection. Since
$\langle\nu,\partial_i v\rangle=0$,
$\langle\nu^+,\partial_i\ell^+\rangle=\langle\nu,\partial_iL\rangle$.
The second and third entries of $\nu-\mathbf1\tr\nu$
are unchanged, the first decreases by $4\alpha$.
Removing $(A_z+B_x)/2$ cancels the resulting change in
the first equation by \eqref{e:impulse-data}. The primitive
restores the second. Take $J=4\alpha/U_x$,
$\rho=J^2 e^{4L_1+4\tau}$ and $\nu_*=\alpha\dot\ell_*$
in \eqref{e:add-model}. In \eqref{e:add-impulse} require
\[
 I(t_b)=1+\epsilon j+o(\epsilon),\qquad
               j_x=-A,\qquad j_z=B+2(U_0)_y .
\]
Compatibility is exactly \eqref{e:impulse-data}.
The additional term cancels the limit of
$\int(Q\partial_y+2Q_y)J_0\,\dd t$.

\subsection{Uniform weights for variable exponents}

On a smaller complex box choose strict lower bounds
$b_0,a_0>0$ on $\Re b,\Re a$ with $a_0+2b_0>2$.
Take $\bar S=e^{-4|\tau|}$, $\bar d=e^{-2b_0t}$,
$\bar E=e^{-2a_0t}$, $\bar M=\bar d/\bar S$. On the
outgoing side
\[
       \bar d\bar E\bar M
          =e^{-2(a_0+2b_0)R-2(a_0+2b_0-2)\tau}.
\]
Put $n=\lceil8/b_0\rceil$, $h=2/n$, $\mu_i=ih$,
$t_i=R(1-\mu_i/4)$, $t_b=t_{n+1}$.
Then $4/9\le t_b/R<1/2$ and $2b_0/9<h\le b_0/4$.
Use \eqref{e:add-weights} with $S_+=e^{-4\tau_+}$,
$\eta=10^{-4}\min(1,a_0,b_0,a_0+2b_0-2)$,
$l_0=e^{-\eta R}$ and now weight
$l_0^{-1}\bar E s_0^{-1/2}$ on $w$, since $p_w^+$
can be of order one.

In \eqref{e:add-cauchy} take the same $f$ and
$b(t)=C l_0^{1/4}s_0^{1/3}$. Indeed $\partial\ell_{*,1}$
is bounded, as is $\partial J_*/\bar S$ on the outgoing
side. The normalized $E p_w$ costs $C l_0s_0^{1/2}$,
and $|E|/\bar E\le C e^{-ct}$ absorbs the linear
growth of spatial derivatives of $X$. The terms $MK,EMD$
are bounded on that side by
$C(\bar d+\bar d\bar E\bar M)l_0^{-1}s_0^{-3/2}$.
For $t_1\le t\le R$ use $\bar M\le e^{-(8b_0/9-h)R}$.
In the curvature groups substitute the barred upper
bounds and $\sigma=l_0s_0^{1/2}$. The normalized
$R_P,R_D$ cost at most $C(1+t)^C\epsilon l_0^{-3/2}s_0^{1/2}$,
and the other terms retain $\bar d$ or
$\epsilon^2\bar d\bar E\bar M/\sigma$. This includes
the second derivative coefficients. Thus $I_1-J=O(e^{-\kappa R})$
with $\kappa=\eta/2$, and propagation with the fixed
density again gives zero constraints.

On each incoming interval take $r_i=\mu_i-0.1b_0$,
$m_i=\mu_i-0.16b_0$. The normalized initial momenta
are $O(e^{-0.06b_0R})$, and
\[
 \bar S e^{m_iR},\ \epsilon e^{m_iR}\le e^{-0.16b_0R},
 \qquad \bar M e^{-m_iR}\le e^{-(8b_0/9-h-0.16b_0)R}.
\]
Also $\epsilon^2\bar d\bar E\bar M\le e^{(-2+h-16b_0/9)R}$.
The increment bound $O(e^{-\mu_i R})$ and derivative
bound $O(e^{-\kappa R})$ follow as before. In
\eqref{e:add-update} put $4\alpha$ inside the integral
in place of $4u$ and iterate a fixed number greater
than $h/\kappa+1$. At $t_b$ we have $\mu_{n+1}=2+h$,
giving exponentially small errors in momenta, velocity
and intercept after restoring the original units.
Use weights
\[
 e^{-\lambda t},\quad e^{-3\lambda t},\quad e^{-\lambda t},
 \quad e^{-(4+3\lambda)t},\quad \bar E e^{\lambda t}
\]
on $\ell_o,\nu_o,p_o,(q_o,\chi_o),w$ respectively,
with $\lambda$ small relative to $a_0,b_0,h$ and the
error exponent. The estimates
$|M_o|\lesssim e^{-(4+2b_0)t}$, $S_o H_o=O(e^{-3\lambda t})$,
$E p_w^2=O(\bar E)$ and $e^{4t_b}\epsilon=e^{-hR}$
give the same return to a fixed section. Reordering
now gives first form $\dd z$ with the asserted parameter.
The errors in physical fields decay as $O(e^{-ct})$
before $t_b$, and $O(e^{-cR-c(t-R)_+})$ afterwards.
In particular, for the matrix $D$ with rows $N e_i$
in the original units of the normalized clock,
\begin{equation}\label{e:restart-decay}
  \|D\|_{C^1_x}+\|N\|_{C^1_x}\le C e^{-ct}
\end{equation}
uniformly in the delay. For $N$ use the strictly negative
trace in the model and absorb the linear growth of the
logarithmic derivatives by decreasing $c$.
The cone argument of Section~\ref{s:openregion} applies
on a fixed box. The uniform integrable bound on travel
also gives convergence of the terminal labels for the
same initial phase by finite time dependence.

\subsection{The spacetime limit on a moving curve}

Use the unique centre with $2(t_*-R)+2L_1+\log J=0$
on the curve and put $N_*=N(t_*,o)$ at that event.
At $t_*$ flow successively along $D_3,D_2,D_1$ with
parameters $x,z,y$ and keep the resulting labels at
adjacent times. The triangular order makes this map
injective, one coordinate increasing at each step
and retained thereafter. On fixed boxes
$[D_2,D_3]=2D_1+o(1)_D$ and the other brackets are
$o(1)_D$, in this frame. The extra terms are optical
derivatives of the lapse logarithm. The rotation terms
carry $e^X p_w,e^Y K,e^{X+Y}D$ divided by $\alpha$,
exponentially small. Every positive order optical word
on these coefficients tends to zero. Fixed time derivatives
obey the same estimates by \eqref{e:add-system} since
$M,E,d$ are exponentially small on each fixed central
interval. Differentiating the flows by Lie brackets now
gives limiting fields
$\partial_y,\partial_z,\partial_x+2z\partial_y$ at $t_*$,
in all fixed orders. With $s=t-t_*$ and $d_*=u+1/u$,
integrating the frame equation and the trace, using
$k\to\diag(-\tanh(2s),\tanh(2s)-1/u,\tanh(2s)-u)$,
gives the limit of $N_*^{-2}\g$,
\[
 -e^{-2d_*s}\cosh(2s)\,\dd s^2+
 \frac{(\dd y-2z\,\dd x)^2}{\cosh(2s)}
        +\cosh(2s)(e^{-2s/u}\dd z^2+e^{-2us}\dd x^2).
\]
Put $v=d_*s$, $(z^1,z^2,z^3)=d_*(-y,x,z)$ and use length
$N_*/d_*\to0$ to obtain \eqref{e:taub}. On a fixed model
time interval the cone bounds the second and third
speeds first, then the first speed. A slightly larger
fixed box therefore contains the entire segment for all
launch directions, including light. This completes
Theorem~\ref{t:variableend}.

The construction also crosses $u=2$ in two cases. The
outgoing end then has equal contracting speeds on that
level. Only the choice of labels involved division by
$u-2$. At a simple zero in the $x$ direction take the
lower limit in the primitive defining $c$ at the analytic
root $x=x_*(y,z)$, making the quotient analytic. If
$u\equiv2$, the third free momentum equation gives
\[
 f=\langle v/v_1,L\rangle-\tfrac12\log\nu_1=f(y,z).
\]
Replace $z$ by $Z(y,z)$ with $Z_z=e^{2f/3}$. This divides
$\nu_1$ by $Z_z$ and subtracts $\log Z_z$ from $L_2$,
so $f$ becomes zero. The first momentum equation now
gives $A_z+B_x=-8(\nu_1)_y$. In either case the estimates
above apply on a whole box. Taking $\dd z$ first and
keeping the other two axes in the order $y,x$ gives an
analytic asymptote with speeds $(1-1/u,-1,1-u)$. Indeed
the residual shear in the formula preceding
\eqref{e:add-again} is $\chi_o-q_o w\to0$. The negative
crossing persists, with limiting strength four on $u=2$.
\section{A common change of many Kasner ends}\label{s:restartmany}

Fix a finite Borel measure $\mu$ on the marks
\eqref{e:ending-marks} and use the smooth topology on
vacuum data on a closed three-manifold. Let $T(G)$ consist
of marks reaching the interior of an ordered analytic end
of the datum $G$. It is open in the marks by the integrable
speed bound. Even if several charts are available, the
limiting parameter $u_G$ is determined by
\[
 \lim\SI=\frac{27u^2(1+u)^2}{4(1+u+u^2)^3},
\]
strictly decreasing on $u>1$. Write $\mathcal B$ for the
single step update in Theorem~\ref{t:variableend}.

\begin{proposition}\label{p:restartmany}
Let $K\subset T(G)$ be compact. In any initial data
neighbourhood one can choose $G'$ and a compact
$K'\subset K\cap T(G')$ with $\mu(K\setminus K')<\epsilon$
and either of the following properties.
\begin{enumerate}
\item The change of $u_G$ on $K'$ is arbitrarily small
and $u_{G'}$ lies in any given set of full Lebesgue measure
for every retained mark. One can have $\dd u\ne0$ at their
terminal labels and retain a final interval free of crossings.
\item If $u_G$ avoids two on $K$, each retained mark sees
one further transition of arbitrarily large depth and
$u_{G'}$ is arbitrarily close to $\mathcal B(u_G)$.
The negative crossing has value arbitrarily close to
$\Phi(u_G)=-27u_G^4/(4(u_G^2-1)^3)$. One may prescribe
the finite model box, derivative order, positive tolerance
and upper bound for the length unit. In common terminal
coordinates the field $u$ changes exactly to $\mathcal B u$.
For the same marks both the terminal positions and the
terminal spatial covectors can be kept arbitrarily close.
\end{enumerate}
All earlier strict finite observations can be preserved.
The choices can be made separately on separated terminal
regions.
\end{proposition}

\begin{proof}
Use finitely many interior charts with travel margins.
On each, $V=\tfrac14\log|\II|=h(x)t+O(1)$ with
$V_t\to h>0$, $\partial_x V=O(1+t)$ and $a=N^2\gamma^{-1}$
exponentially small in every fixed spatial order. The
gradient of $V$ is timelike. Project to a common sufficiently
large level $V_0$ by $\dot x=-a\partial_x V/V_t$.
The flow to the limiting labels has Jacobian arbitrarily
close to identity. The projections of each curve converge
uniformly. On overlaps a late common event has the same
projection by uniqueness. This defines a continuous
terminal map into the regular part of that one level.

Partition the image into Borel pieces subordinate to the
charts and take disjoint inner compact sets with arbitrarily
small mass loss. Use disjoint neighbourhoods with closures
still inside, small enough for the impulse coordinates
when required. Curves projecting into one of the compact
sets eventually lie in its chart, by following the gradient
line back from their projections. The travel margins are
uniform on the retained sets. Late sections at the different
positions, even with different clocks, are mutually acausal
since the remaining projected travel tends uniformly to zero.

At a late time $T$ in each chart set
\[
 r_i(o)=\frac{N(T,o)}{h(o)}e^{-\ell_i(T,o)},\qquad
                  Z_i=(x_i-o_i)/r_i(o).
\]
Multiply the metric by $(h(o)/N(T,o))^2$. On fixed boxes
the rescaled data converge in every fixed derivative order
to $(I,\diag(v(o))/h(o))$. Indeed $r_i\le C e^{-cT}$,
$|\partial\log r_i|\le C(1+T)$ and the coframe has the
triangular rates in Section~\ref{s:variableend}.
In the old and new ends $k-(\tr k)I\ge cI$, including
the inserted pulse. Thus the coordinate speed in these
units is bounded by $Ce^{-c(t-T)}$ by the equation for
$N^2\gamma^{-1}$. Write $C_0$ for a common travel bound.

First translate a coarse grid of side $(1+T)^{-2}$ so
the mass within $CL\max r_i$ of its faces is small.
In each coarse cell freeze representative scales $r_i^*$,
accurate to relative error $O(1/T)$. Independently translate
rectangular grids of sides $2L r_i^*$ within the cells.
Use only complete boxes and discard strips of widths
$10(1+C_0)r_i^*$ along the faces. By averaging translations
this costs at most $C(1+C_0)/L$ of the mass in each cell.
Choose $L$ large, then $T$ large, and take inner compact
sets. This works also for atomic measures. Slightly rounded
boxes with room for the joining shells lie on a single
smooth Cauchy surface on the observation side by \cite{BS}.

For the first choice, in a constant parameter chart replace
$u$ by $u+\eta x$ for small nonzero $\eta$, keeping
$\alpha,v_1,L_2,L_3,A$. In the free momentum equations
of Section~\ref{s:variableend} solve successively for
$\partial_x L_1,\partial_x W,\partial_x B$, using the old
integration constants. The first pivot $\nu_1-\tr\nu$ is
positive. Use analytic dependence at fixed time. In a
nonconstant chart leave the end unchanged for now.
For the second choice use Theorem~\ref{t:variableend}
with $R$ sufficiently large.

Join inside each shell by the finite correction of
Section~\ref{s:openregion}. The finite orders are chosen
first, then $T$ to enter
the Kasner neighbourhood, and finally the local change
so small that the total error, in finitely many boxes and
fixed coordinates, is as small as desired. Return to the
original slice by finite time stability. Arrivals retain
more than three travel lengths of margin. Consequently
the entire tails are in the prescribed solutions, with
limiting labels close to the original ones by the uniform
travel bound and continuous dependence up to a fixed late
time. This preserves the earlier observations and gives
the asserted transition for the second choice. The retained
label domains can be kept disjoint inside each old chart.
At a further insertion we may refine these domains, always
expressing terminal labels in the first chart by the limiting
coordinate changes of Section~\ref{s:variableend}.

\medskip\noindent\emph{Terminal phase volume.}
In each chart use $D$ with rows $N e_i$. For mass $m=0,1$
the Hamiltonian and its estimates are
\[
 H=\sqrt{m^2N^2+|Dp|^2},\qquad
 |\dot x|\le Ce^{-ct},\qquad
 H+|\dot p|\le Ce^{-ct}(m+|p|).
\]
Indeed $|\partial_x H|\le m|\partial_x N|+|\partial_x D|\,|p|$.
By \eqref{e:restart-decay} the bounds hold uniformly in the
delay. On compact phase sets $p$ stays bounded and
$(x,p)$ has a uniform limit $(o,p_\infty)$. The change
of clock contributes $-H\partial_{\bar x}t$ to the
transformed covector, tending to zero since
$\partial_{\bar x}t=O(1+t)$. Thus $p_\infty$ transforms
by the cotangent lift of the limiting label change.
Finite time dependence followed by the uniform integral
estimate proves the claimed closeness of both limits.

Write $\Lambda$ for phase volume on \eqref{e:ending-marks}.
On each mass shell, for a compact retained set $A$,
\begin{equation}\label{e:terminal-phase}
           (o,p_\infty)_*(\Lambda|_A)\le \dd o\,\dd p
\end{equation}
in the disjoint union of the original label domains.
Indeed the geodesic flow lies in
the kernel of the canonical two-form restricted to the
mass shell in spacetime. The maps to late spacelike
sections therefore preserve the canonical form on
spatial phase space. Use the disjoint label neighbourhoods
above and test against nonnegative continuous functions
of compact support before taking the limit. This proof
is independent of the number of subdivisions.

\medskip\noindent\emph{Changing the emission surface.}
For the first choice all parameter fields are now
nonconstant. Their critical sets and the preimages of null
parameter sets have zero label volume, hence zero phase
volume by \eqref{e:terminal-phase}. For general $\mu$ take
a small normal graph of the initial surface and a small
change of its labels. With parameters $\xi$ let
$\Psi_{G',\xi}$ send a mark on the moved surface to its
phase on the old one. At zero graph height the relabelling
value changes position freely and the graph gradient
changes the covector with coefficient the positive normal
energy, including at rest. Finitely many parameters suffice
for rank six on a compact set of marks. On a small closed
ball of parameters with normalized volume $\dd b$, we have
\begin{equation}\label{e:emission-average}
 \int \mathbf1_E(\Psi_{G',\xi}(z))\,\dd b(\xi)\le C\Lambda(E)
\end{equation}
uniformly there and for nearby data. Cover by finitely many
charts with six invertible parameter directions, change
variables in those six and integrate the others.
Fubini now gives the required avoidance for $\mu$ almost
every mark with all strict margins preserved. Take a
final inner compact set.
\end{proof}

\subsection{Two equal contracting speeds}

Enlarge $T$ to $T_{\rm an}$ by including all interior
ends of Theorem~\ref{t:end}. Its travel estimate again
gives openness in the marks. For every $G$ there are
arbitrarily close $G'$ with
\begin{equation}\label{e:restartsplit}
         \mu(T_{\rm an}(G)\setminus T(G'))<\epsilon .
\end{equation}
In fact at simple spectrum diagonalize analytically.
Within the symmetric block $L$ in \eqref{e:L} is scalar.
The estimate \eqref{e:end} makes
$e^{-G(K)t} LVL^{-1}e^{G(K)t}$ exponentially small,
retaining at least $z/2$ in the exponent after a small
restriction of the chart. Hence the mixed density has
an analytic limit. The coframe satisfies
\[
 N D^{-t}=N_0\sqrt{\det(I+P)}\,L^{-1}e^{Kt}(I+P)^{-t}(f^0)^{-t},
                  \qquad N_0^2=\alpha\det L\det f^0 .
\]
The first limiting direction is integrable by
\eqref{e:freeconstraints}. The minor argument of
Section~\ref{s:variableend} gives the ordered asymptote.
Where the discriminant is not identically zero, avoid
its null set by the same change of emission surface.

On a chart of identical roots first absorb $L$ into $f^0$,
replacing $P$ by $LPL^{-1}$. Indeed $L$ commutes with the
old $K$, and \eqref{e:freeM} preserves the free constraints.
Thus even if $\vartheta<1$ we can use identity scale
throughout the splitting, with constants depending on the
fixed chart. Normalize $f^0$ to identity at one point and
write
\[
 K=\diag\left(\frac{s(r-w^2)}{1+r},
                     -s\begin{pmatrix}1&w\\w&r\end{pmatrix}\right)
\]
starting at $r=1,w=0$. Solve the analytic free constraints
in direction three for $(f^0)_2{}^1,(f^0)_1{}^3,w,s$.
The first pivots are $-1,K_{11}+sr$, the remaining matrix
the derivative of $(-sw,s(1+w^2)/(1+r))$ with determinant
$-s(1-w^2)/(1+r)$. Change $r$ to $1+\xi$ for a small
nonzero constant $\xi$ with the remaining free and initial
functions fixed. The discriminant is now
$s^2((r-1)^2+4w^2)>0$. The integrations in \eqref{e:two}
on a sufficiently late tail have coefficients after removal
of the weights bounded by $C e^{-zt/2}$ uniformly for small
$\xi$, apart from the nonnegative diagonal. Here we can
take the two reference plane rates equal after shrinking
the chart. The normalized old errors tend to zero by
\eqref{e:ending-weight} and \eqref{e:end}. The difference
estimate on a smaller disk therefore identifies the old
solution at $\xi=0$ and gives continuous dependence at the
late slice without differentiating eigenvectors.

Use leafwise orthogonal coordinates for the limiting plane
metric. The first row error after anisotropic normalization
still decays by the factor $e^{-(2(p+m)+z/2)t}$ on $P_{A1}$
in \eqref{e:end}. The other two rows have vanishing first
components after scaling. Thus the same box selection
works at a repeated root. For gluing, decompose the negative
cutoff error by a partition on finitely many cubes interior
to the shell. Apply Proposition~\ref{p:cube} successively
to change the current constraints by each prescribed
summand. Allow three extra Sobolev orders per step, counted
backwards, and take the late slice first, then $\xi$ small.
The finite sum of corrections tends to zero. This proves
\eqref{e:restartsplit}. In particular $T_{\rm an}$ and
$T$ give the same closures of strict mass conditions and
the same upper limits of attainable mass.
\section{Recurrence after a possible last passage}\label{s:recurrence}

For a mark $z$ write $z\in P(G)$ if every finite admissible
list $u,\mathcal B u,\ldots,\mathcal B^{k-1}u$ recurs at
arbitrarily large curvature depth to arbitrary finite
precision. Admissibility here requires finite parameters
greater than one and different from two. We require
consecutive transverse negative crossings, correct threshold
classification and readings close to $\Phi$ of the list.
Between them $\II$ and $\SI$ stay nonzero, with just the
prescribed transverse endings and no other contact with
either cut.
Each crossing lies in its own pointed model box
\eqref{e:taub} on the geodesic. The boxes can exhaust
spacetime with arbitrarily high finite differentiability,
arbitrarily small length unit and disjoint model time
segments on the geodesic. In particular every finite
string of complete eras recurs, by including a preceding
ending. A single pointed limit with $u=2$ follows by
approximation.

\begin{theorem}\label{t:recurrence}
Fix $\mu$ as in Proposition~\ref{p:restartmany}.
In any smooth neighbourhood of $G$ there is a datum
$G_\infty$ with a compact $K\subset T_{\rm an}(G)$,
$\mu(T_{\rm an}(G)\setminus K)<\epsilon$, such that
$K\subset P(G_\infty)$. The entire tail on every retained
mark follows an exact irrational orbit in its classifications,
with errors in the readings tending to zero and full
pointed Bianchi II limits along the orbit. One can put
every parameter on these orbits in any prescribed set of
full Lebesgue measure in $(1,\infty)$ and require all
the Gauss word frequencies. The initial parameter is
continuous on $K$ and has bounded density for phase
volume restricted to $K$. Curvature
depth tends to infinity and affine length is finite. There
are $G_j\to G_\infty$ smoothly at any prescribed rates with
$K\subset T(G_j)$. From the same late start on each of
finitely many compact pieces, $G_j$ gives the same first
$j$ classifications and then an ordered end.

On a residual set of smooth vacuum data,
\begin{equation}\label{e:relative-recurrence}
         \lim_{G'\to G}\mu\big(T_{\rm an}(G')\setminus P(G)\big)=0 .
\end{equation}
This includes $G'=G$ and bounds the excess of terminating
over recurrent mass uniformly on all Borel sets of marks.
One can take $T_{\rm an}(G)=\varnothing$ on this residual
set. On the relative closure
\[
        \cC_\theta=\overline{\{G:\mu(T(G))>\theta\}}
                      \qquad(\theta\ge0)
\]
the estimate with approximants satisfying
$\mu(T(G'))>\theta$ holds on a relatively residual set.
There $\mu(T_{\rm an}(G))\le\theta\le\mu(P(G))$.
\end{theorem}

The first assertion also applies with any measurable
population that can be approximated in mass by such ends.
For finite lists of regular oscillatory marks take counting
measure and $\epsilon<1$, using Theorem~\ref{t:prediction}.
One can preserve every prescribed strict finite initial
observation and subsequently obtain full recurrence and
simultaneous termination along an approximating sequence.
For phase volume, smooth fields and the general measures
with \eqref{e:ending-gaps}, use Theorem~\ref{t:population}
and dominated convergence. These recurrence assertions
allow the emission surface to move.

\begin{proof}
The set of pairs $(G,z)$ with $z\in P(G)$ is a decreasing
intersection of open sets $P_l$. Use a countable dense
choice of parameters for each finite branch and rational
margins exhausting the model boxes, precision and depth.
Each observation has a compact witness, stable in the data
and the mark by finite time dependence. A small translation
within the chart centres it on the perturbed geodesic.
Take the first $l$ witnesses. Continuity of the model and
of each finite branch gives equivalence with the definition.
The gaps between these witnessed lists are unrestricted
in $P$.

\medskip\noindent\emph{A common initial parameter field.}
First use \eqref{e:restartsplit} and the first choice in
Proposition~\ref{p:restartmany}. For data $\widetilde G_0$
as close to $G$ as desired we obtain a compact
$K_0\subset T_{\rm an}(G)\cap T(\widetilde G_0)$, losing
less than $\epsilon/2$ of the original mass. Use finitely
many disjoint terminal regions as in the proposition. In
their labels the initial field $U$ of parameters has
$\dd U\ne0$ throughout, after restriction. Locally in
the marks we can choose a fixed affine starting point
after which no crossings remain, with a small collar
also free of crossings. Within the same loss take finitely
many separated compact pieces subordinate to these choices.
Thicken them to a compact neighbourhood $A_0$ of $K_0$
in phase space, keeping fixed travel margins.

Fix the parameter ball in \eqref{e:emission-average} so
that $\Psi_{\widetilde G,\xi}(K_0)\subset A_0$ for all
nearby $\widetilde G$ and the moved data stay in the
required neighbourhood. We first construct the entire
history for phase volume on $A_0$, allowing an arbitrarily
small total loss $\delta$. The bound in
\eqref{e:emission-average} is fixed before choosing $\delta$.

\medskip\noindent\emph{Following the same labels.}
After $j$ insertions write $(o_j,p_j)$ for the terminal
position and covector of a mark for $\widetilde G_j$,
in the labels of the first end. On the retained compact
$A_j$ the end parameter is exactly
\[
                       U_j(o_j),\qquad U_j=\mathcal B^j\circ U
\]
on the corresponding branches. For $j=0$ this holds by
construction. Since every branch has nonzero derivative,
the equality $U_j(o_j)=2$ holds on a set of phase volume zero by
\eqref{e:terminal-phase}. Restrict to compact pieces with
strict branch margins and use the second choice of
Proposition~\ref{p:restartmany} to obtain $\widetilde G_{j+1}$
and $A_{j+1}\subset A_j$. Use phase volume restricted to $A_0$ in
this step, spending less than $2^{-j-1}\delta$ including
the restrictions. The exact outgoing field gives the
induction for $U_{j+1}$.

At insertion $i=j+1$ take boxes containing $[-i,i]^4$
and the crossing, with $C^i$ error, reading error and
length unit below $2^{-i}$ for $U_j(o_j)$. Keep the
model time segments disjoint and exclude all other
crossings from the fixed starting points. Take the change
of terminal phase below $2^{-i}$. We can make the sum
of this and all subsequent changes small enough to keep
the labels in the same branch domains for steps through
$i$, with the same classifications, varying the model
in the given norm and $\Phi$ by less than $2^{-i}$.
Indeed each such requirement has a positive tolerance
by compactness. Spend at most half the remaining tolerance
at each step. Keep all strict finite observations in the
smooth limit $\widetilde G_\infty$ as in
Section~\ref{s:openregion}.

On $A=\bigcap A_j$ the continuous pairs $(o_j,p_j)$ converge
uniformly to $(o,p)$. The exact orbit starting at $U(o)$ therefore
gives all the classifications and the required approximations.
It avoids the branch endpoints forever and is irrational.
The bound \eqref{e:terminal-phase} passes to this limit on
$A$ by continuous tests. Since the covectors stay in a
fixed bounded set, the law of $o$ has bounded density.
Using $U$ as one coordinate on finitely many smaller
charts gives a bounded density also for $U(o)$. This is
why the small changes in position can be allowed through
an infinite sequence of reflections.

Require $V>i$ from insertion $i$ onwards. Indeed
$V+\log N$ is bounded for each new model independently
of its delay and $-\log N$ increases on verticals.
Preserve the bounds on compact prefixes and improve
them on the tail. The crossings are cofinal since $V$
is bounded above on regular compact intervals. In each
finite family of end charts the inequality for
$\log(N/e)$ in Section~\ref{s:openregion} gives a uniform
negative upper bound $-c$ on its derivative, including
the inserted pulse. The affine length from a late
section $T$ is at most $(N/e)(T)/c$. First choose $T$
to make this small on the old tails, then use continuous
dependence up to $T$. Thus increases in lifetime can be
made summable. The resulting finite bound applies to
every prefix in the limit.

\medskip\noindent\emph{Retaining the given population.}
Take a Borel set of full measure in the prescribed set
and intersect its preimages under all $\mathcal B^j$,
$j\ge0$. The result still has full measure by the smooth
inverse branches. Intersect also with the full measure set
of irrational parameters having all Gauss word frequencies,
using the ergodicity in Section~\ref{s:resolution} on
the reciprocal parameter. Every open interval of era
starts contains a continued fraction cylinder of positive
measure. Visits to these cylinders and continuity on
finite branches give all the witnesses for $P$.
Removing the exceptional parameters from $A$ therefore
leaves $A^*\subset P(\widetilde G_\infty)$ with
$\Lambda(A_0\setminus A^*)<\delta$.

By \eqref{e:emission-average} the mean lost $\mu$ mass on
$K_0$ under $\Psi_{\widetilde G_\infty,\xi}$ is at most
$C\delta\mu(K_0)$. Choose $\delta$ small enough, fix one
such change with loss below $\epsilon/2$ and take an inner
compact $K$ retaining the strict total bound. The change
preserves phase volume and shifts the affine origin on
each geodesic by less than the collar width, by the initial
choice of the ball. Apply it with the same $\xi$ to all
$\widetilde G_j$, giving $G_j$ and $G_\infty$.
At step $j$ each compact piece of $A_j$ with a given
classification lies in an open set of marks with the same
$j$ passages and an ordered end, by finite time dependence
and the travel margins. Require all later changes together
to move the maps $\Psi_{\widetilde G_j,\xi}$ on $K_0$
by less than this margin, uniformly in $\xi$. This and
the prescribed rates after the change of surface are
finite neighbourhood conditions at each step by smooth
Cauchy dependence. Hence $K\subset T(G_j)$ for every $j$.

\medskip\noindent\emph{The residual assertion.}
The smooth constraint space is completely metrizable,
being relatively closed among positive metrics and smooth
second forms. Write $P_l(G)$ for the sections of the
open sets above. At every continuity point of the lower
semicontinuous function $G\mapsto\mu(P_l(G))$ the sets
$P_l(G)$ are continuous in symmetric difference measure.
Indeed openness gives persistence of every point of
$P_l(G)$ and the masses converge. Take the common residual
set of continuity points.

At $G'$ the approximation just proved gives arbitrarily
nearby data with $P_l$ containing all but arbitrarily
small mass of $T_{\rm an}(G')$. In the relative case
work on $\cC_\theta$, start with $\mu(T(G'))>\theta$
and spend less than the excess. The approximants $G_j$
still satisfy the strict threshold and for large $j$
retain the finite witnesses by compactness. Hence at
a continuity point $G$ the upper limit in
\eqref{e:relative-recurrence} is at most
$\mu(P_l(G)\setminus P(G))$, which decreases to zero.
In the absolute case apply this argument with $\mu$
augmented by a finite measure of full support. The open
set $T_{\rm an}(G)$ is disjoint from $P(G)$, so it must
be empty. In the relative case approximation from the
defining set gives $\mu(P(G))\ge\theta$. If
$\mu(T_{\rm an}(G))>\theta$, \eqref{e:restartsplit}
gives such approximants retaining almost all of this
disjoint set, contradicting \eqref{e:relative-recurrence}.
\end{proof}

\readingpart{Conclusions and references}
\contentspart{Conclusions and references}
\clearpage
\section{Conclusions and the question of a last transition}
\label{s:discussion}

The occurrence of infinitely many curvature
transitions along a single incomplete geodesic
is stable on a nonempty open set of vacuum data
at finite Sobolev order. The geodesic can change
with the data. For every datum in this set and
every initial speed from rest to light we obtain
a continuum of such geodesics. The construction
works in a prescribed ball on any closed connected
oriented three-manifold
(Theorems~\ref{t:central-observers}, \ref{t:central-physics}
and~\ref{t:central-closed}).

The mechanism depends on the slow loss of optical
length near a flat Kasner state. In one direction
a wave can still travel far enough to sample both
sides of a reversal of the shear. The spatial
gradient it leaves behind changes the direction
of fastest contraction. A new reversal then
presents itself to waves travelling in a different
direction. The successive choices of reversal
are available within a single development. At
a fixed launch point and positive speed as in
Theorem~\ref{t:central-physics}, they allow us to
prescribe an infinite sequence of wave amplitudes
by varying only the initial direction.

\subsection{The record of one observer}

A single return can account for very different
readings of the speciality index. The first
oscillations are close to zero. A spatial
gradient in the limiting wave gives passages
of finite amplitude. As the geometry approaches
a flat state again, a cancellation in the
quadratic Weyl invariant can leave the cubic
invariant large in comparison. The index can
then grow without bound. By choosing the phases
we can make it approach every point of the
Riemann sphere along one geodesic which remains
of Petrov type I at all sufficiently late times.

The leading spacing of the tidal peaks in
Theorem~\ref{t:central-clock} is the same for
all the prescribed sequences. It comes from
the loss of optical length, which to leading
order is determined by one of the two actions
of the incident waves. The differences between
histories become visible in the bounded term
of the spacing. One can also read the amplitude
from the phases of $\II$ at two successive maxima
of $\Delta^{22/9}|\II|$. In the rapidity coordinate
\eqref{e:central-rapidity} the absolute phase
difference determines the amplitude through
\eqref{e:central-two-phases}.

In the length units of the wave, the limiting
spacetime has a regular extension
through two intersecting null planes. At the
intersection the agreement with this extension
breaks down first in the higher derivatives.
In a sector of bounded rapidity the curvature
already differs by order one at an area smaller
than the wave scale by a logarithmic factor.
The leading disturbance there is a solution of
the linearized vacuum equations
(Theorem~\ref{t:milne}). Farther in, the
curvature grows even on the two characteristics
where the leading quadratic trace vanishes.

The Jacobi volume records the effect of all these
changes. At each fixed order in iterated logarithms
its sharp decay rate still depends on the
compression in an earlier return. Meanwhile a
single separation can pass from arbitrarily
large to arbitrarily small, even for light.
Its size follows the height of the wave map.
The changes of height across successive waves
cancel in the product of the length factors,
leaving a fixed direction in the space of
initial variations that controls the stretching.
This is why the shape of one length curve can
distinguish the amplitudes of all the late waves.

One can magnify the tidal signal around any
sequence of times approaching the singularity.
In units of remaining time the limiting
profiles are all regular and each decays at
large affine distance. The strong focusing
comes from successive encounters separated by
arbitrarily large ratios of time scales. In
particular even on a single null geodesic
there need be no asymptotic coefficient of
the inverse square law for the Penrose limit
as in the power law examples of \cite{BBOP2}.

\subsection{What the endpoint determines}

The chronological past $P$ of an observer fixes
part of the record even for an observer free to
accelerate. At the endpoints of
Theorem~\ref{t:one-endpoint} there are spacelike
sections on which all arrivals register passages
or era endings in the same order. These include
arbitrarily long runs of passages. On every
geodesic to the endpoint the two real cuts are
sampled densely and the speciality index has the
same full range of limits. The affine parameter
and the real and imaginary parts of $\II$ and
$\cJ$ are algebraically independent on every
tail (Theorem~\ref{t:all-independent}).

The rate at which the curvature grows in affine
time retains information about the direction of
approach. The first two exponents $22/9$ and
$30/11$ for $|K|$ reflect different times at
which the geodesic changes direction. The third,
$4$, occurs when the longitudinal momentum almost
vanishes before the next wave. Each rate is
attained with both signs of $K$ at the endpoints
of Theorem~\ref{t:phase-growth}. For the tidal
force the upper exponent is always two. Every
transverse Jacobi volume collapses. Whether
conjugate points recur depends also on the
phases. In the family of Theorem~\ref{t:all-spectra},
every point of a geodesic with exponent four
has infinitely many future conjugate points
(Theorem~\ref{t:rest-conjugate}). For a different family
with alternating phases every geodesic has
a maximizing tail (Theorem~\ref{t:rest-max}).

There is a way to measure the same end without
choosing a direction. Consider the spacetime
region $I^+(p)\cap P$ that can receive a signal
from $p$ and send one to the endpoint. As $p$
runs through the successive entries of any
timelike geodesic arriving there, its four-volume
is asymptotic to $\pi T_P(p)^4/24$, the volume of
a Minkowski diamond of the same duration.
The curvature integral over the diamond has
a sharp threshold. For every $p\in P$ and $s>0$,
\[
       \int_{I^+(p)\cap P}|K|^s\,\dd V_{\g}<\infty
                     \quad\Longleftrightarrow\quad s\le5/6
\]
(Theorems~\ref{t:diamond-density} and~\ref{t:past-integrals}).
On the late entry surfaces the entire section of
$P$ can be enclosed by strictly future trapped
spheres of vanishing area and diameter. Their
Hawking masses can tend to zero, remain fixed
or grow without bound (Theorem~\ref{t:trapped}).

The oscillations can also occur behind a
Schwarzschild horizon. In Theorem~\ref{t:central-hole}
the number of causally separated regions in
which the construction is carried out can be
chosen arbitrarily large at fixed Schwarzschild
mass. The initial slice already contains the
throat. It would be of interest to trace the
formation of such oscillations in collapse from
a regular centre before a horizon is present.

\subsection{Ordinary transitions and the regularity of the data}

The twist that initiates an ordinary Bianchi II
transition also provides a test for the end of
the oscillations. A last
transition requires several components of the twist and
its spatial derivatives to vanish together in the Kasner
limit. In the construction of Theorem~\ref{t:main} at
least four of these conditions can be varied independently
by changing the vacuum data. The position of a possible
last transition supplies only three free parameters.
This is why a single generic choice of the data suffices
for an entire population of freely falling observers.

One can exclude a last transition on a set of positive
volume by testing what happens to a gravitational wave
on its way to the singularity. At large Kasner ratios
the wave can travel almost entirely in one direction
long after it has lost the ability to resolve structure
in the other two. On a short segment along that direction
we can successively remove the faster growing modes.
The response of the last mode still detects an incoming
polarization. This allows a single choice of finite
order in Theorem~\ref{t:all-octaves}. The lower bounds
on the radiation survive throughout the Besov ball of
that theorem. With bounded weak derivatives the total
energy in the high frequency bands tends to zero.
One can still protect the strength of the incident
wave locally. The distributions of observers in
Theorem~\ref{t:bounded-jets} allow a simultaneous
choice of where to put these waves, even after removing
a set of Hausdorff dimension below three.
Both constructions use balls separated from the
closure of smooth data. In $H^q\times H^{q-1}$ the
high frequency tail of any single datum can be removed
at arbitrarily small cost, including the correction
to the constraints.

An observer who has seen a long succession of curvature
pulses may have to wait much longer for the next one.
The velocity can already be close to a Kasner value
while a small spatial twist is still growing. The same
uncertainty has very different costs in space and in the
initial gravitational field. For almost every observer
of Theorem~\ref{t:accuracy}, resolving the first $n$ eras
on the initial surface requires spatial precision
$\exp(-h_G n+o(n))$. Predicting them at a fixed launch
requires accuracy $\exp(-\exp(h_G n+o(n)))$ in the data,
where $h_G=\pi^2/(6\log 2)$. The two logarithmic scales
have the same Brownian fluctuations.

A change in the observation can compensate for a change
of the data. The same contraction that separates adjacent
continued fraction histories makes the incident angle
a good coordinate for pairing observers. On the balls
of Theorems~\ref{t:ordinary-balls} and~\ref{t:clock-balls}
this gives equality of all digits even when the distance
between the two members is measured at the base Sobolev
order. Both members must stay in the ball. Allowing the
second datum to range over an entire finite order
neighbourhood changes the conclusion. Theorem~\ref{t:reliability}
gives the same first two terms in the number of predictable
eras for a fixed fraction of the population even if one
allows a small smooth rearrangement of the launches.

One perturbation can end the oscillations in every causal
direction from a connected open region of arbitrarily
large volume fraction (Theorem~\ref{t:openregion}).
Starting from analytic Kasner ends, one can also restore
an infinite sequence by a smooth perturbation with
arbitrarily small loss of the prescribed population.
Every retained observer can then have the Gauss frequencies
for all finite strings of era lengths. Smooth data
giving these same observers a last transition still
approximate the recurrent solution
(Theorem~\ref{t:recurrence}).

On any closed oriented three-manifold
Theorem~\ref{t:all-observers} gives an analytic
development with no exceptional observer for the
curvature test.
Each geodesic has only finite affine length in which to
see the excursions. For the stronger requirement of
ordinary Bianchi II profiles the conclusion holds at
almost every limiting position. These solutions allow
any single incident angle of bounded digits. Their
construction uses infinitely many derivatives of a
free coframe, even though one only needs to compare
a bounded number of consecutive determinants at a time.

\subsection{The open problem for ordinary tails}
\label{s:ordinary-question}

For a sufficiently large finite $q$, does there
exist a nonempty open set of vacuum data in
$H^q\times H^{q-1}$ on $\TT^3$ such that
\emph{every} datum admits a future incomplete
causal geodesic with an infinite ordinary
Bianchi II tail?

In Theorem~\ref{t:successive-pulses} one can
follow a Bianchi II profile in each late return
through the passage and far out on both Kasner
sides. Between these profiles a spatial gradient
produces the adjacent large crossings
\eqref{e:double-gap}. The three crossings of
Corollary~\ref{c:neighbouring-cuts} provide
another way to detect the spatial dynamics
using just the speciality index.

The geodesic in Theorem~\ref{t:repeated-spikes}
undergoes infinitely many curvature excursions and has
no ordinary tail. To retain it under perturbation
we can move the geodesic and adjust
three parameters of the initial data.
For the rotating signal of Theorem~\ref{t:rotating-light}
two parameters suffice. The local classification in
Theorem~\ref{t:rotating-rigidity} shows why even after
varying the position the condition of staying in the
specified neighbourhood has positive codimension.
An opposite shear can build up during the rotations
and determine the subsequent Kasner velocity.

In the open set of Theorem~\ref{t:main},
Theorem~\ref{t:range} lets us
specify a late harmonic time for any member and find
ordinary peaks at depths comparable to any value in the
range attained on the spatial circuit. Passing from these
peaks to one geodesic requires control of their positions.
In the local vacuum example of Theorem~\ref{t:flat-pulse}
a last pulse recedes to infinite time as its position
approaches the boundary of an arbitrary open set.
Two independent periods of the signed counts on a
closed angle surface are also compatible with a last
Kasner state for every observer near that surface.
In Section~\ref{s:compact-circuit} pairs of opposite
sign exchange their order at moving spikes. On an
entire initial three-torus, any prescribed finite
number of passages can occur on every geodesic
(Theorem~\ref{t:global-m}).

There is a concrete sufficient condition for obtaining
an infinite ordinary tail. In the coordinates of
Theorem~\ref{t:disk}, find a relatively open patch
where the count is unbounded in every nonempty
relatively open subpatch. Proposition~\ref{p:branch}
then yields infinite ordinary tails with full local
packing dimension. If this argument fails everywhere,
the change of counting origin on the circuit forces
two open pieces of different finite count at the same
angles. If every prescribed label has a last exit,
Theorem~\ref{t:fronts} finds a common final spectrum
along a separating set. Either the higher determinants
vanish there to high order or one finds a smooth
interface, with a sequence of ordinary peaks on both
sides under a transversality condition.

The momentum constraint restricts how such interfaces
can close up in space. For instance the two contracting
directions at a fixed angle can become parallel on a
closed surface. If their orders and those of the
determinant and the expanding form are constant,
the frame winding in Theorem~\ref{t:closed-surface}
excludes this configuration in a ball at constant speeds.
When the leading vector fields themselves can vanish,
the normal momentum can still force negative Euler
characteristic on every component of independence
(Theorem~\ref{t:surface-zeros}).
In that case one can test both sequences of earlier
states retaining one of the contracting directions.
On every component of independence the determinant
at any prescribed step of either sequence is nonzero
somewhere in the leading geometry
(Theorem~\ref{t:surface-rays}). The vanishing orders
form an indefinite integral binary quadratic form.
Comparing dilations of the original and leading jets
excludes discriminant one even when the intermediate
determinants have multiple zeros
(Theorem~\ref{t:surface-energy}).

There are global restrictions even when some intervening
volumes vanish. For instance the Hopf invariant of a
frame direction on the three-torus is conserved along
a finite path with regular ends
(Theorem~\ref{t:hopf-path}). At constant angle a regular
integrable final plane forces this invariant to vanish.
Allowing the angle to vary, even over an arbitrarily
short interval, permits a last passage in every frame
class (Theorem~\ref{t:hopf}). In the presence of two
translations and nonzero twist constant, winding on the
quotient circle gives a sufficient condition for an
infinite record at finite regularity, provided the
lifted angle stays in the prescribed Cantor set
(Theorem~\ref{t:orbit-winding}).

For analytic data the return on each prescribed
disk forces infinitely many exits almost everywhere.
In Theorem~\ref{t:sharp-returns} almost every transverse
coordinate works for all prescribed angles at once.
At finite Sobolev order the problem on the circuit
is to find one patch on which positions with a last
exit cannot separate successive returns.

The shear reversals give a different starting point.
Here one geodesic already visits infinitely many
Bianchi II profiles for every datum in the open set.
The remaining issue is the timing of the wave that
renews the twist. Can it act early enough for the
spatial gradient to decay before the next pulse,
while leaving enough twist to initiate that pulse?

\end{document}